%% file: S6_series_IV.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,amscd,mathtools,mathrsfs}
\usepackage{microtype,booktabs,longtable,array,xcolor,graphicx,enumitem,needspace,fancyhdr}
\usepackage[round,authoryear]{natbib}
\usepackage[unicode,colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\usepackage{xurl}
\usepackage{listings}
\usepackage{tabularx}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,calc,patterns,positioning}
\usepackage{aliascnt}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\AddToHook{begindocument/end}{\let\SeriesNormalLabel\label}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\crefname{proposition}{Proposition}{Propositions}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\crefname{lemma}{Lemma}{Lemmas}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\crefname{corollary}{Corollary}{Corollaries}
\newaliascnt{claim}{theorem}

\aliascntresetthe{claim}
\crefname{claim}{Claim}{Claims}
\newaliascnt{statement}{theorem}

\aliascntresetthe{statement}
\crefname{statement}{Statement}{Statements}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\crefname{definition}{Definition}{Definitions}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\crefname{remark}{Remark}{Remarks}
\newaliascnt{example}{theorem}

\aliascntresetthe{example}
\crefname{example}{Example}{Examples}
\newaliascnt{problem}{theorem}
\newtheorem{problem}[problem]{Open problem}
\aliascntresetthe{problem}
\crefname{problem}{Open problem}{Open problems}
\newaliascnt{question}{theorem}

\aliascntresetthe{question}
\crefname{question}{Question}{Questions}
\newaliascnt{auditrecord}{theorem}

\aliascntresetthe{auditrecord}
\crefname{auditrecord}{Verification record}{Verification records}
\newaliascnt{test}{theorem}

\aliascntresetthe{test}
\crefname{test}{Verification}{Verifications}
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\crefname{conjecture}{Conjecture}{Conjectures}
\newcommand{\C}{\mathbb C}\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\N}{\mathbb N}

\newcommand{\PP}{\mathbb P}

\newcommand{\h}{\mathfrak h}

\DeclareMathOperator{\Aut}{Aut}

\DeclareMathOperator{\id}{id}

\newaliascnt{cited}{theorem}

\aliascntresetthe{cited}
\crefname{cited}{Cited result}{Cited results}
\newaliascnt{refuted}{theorem}

\aliascntresetthe{refuted}
\crefname{refuted}{Correction}{Corrections}
\newaliascnt{computed}{theorem}

\aliascntresetthe{computed}
\crefname{computed}{Computation}{Computations}
\newaliascnt{openq}{theorem}

\aliascntresetthe{openq}
\crefname{openq}{Open question}{Open questions}

\usepackage{etoolbox}
\hypersetup{bookmarksnumbered=true,bookmarksdepth=2}
\makeatletter\renewcommand{\@pnumwidth}{2.5em}\renewcommand{\@tocrmarg}{3.5em}\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.5em}}\makeatother
\newtheorem{maintheorem}{Theorem}

\crefname{maintheorem}{Theorem}{Theorems}
\newcommand{\SsixPublishRecords}{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iv}
\newcommand{\SsixRepositoryCommit}{49c514675670f2b67f81876b9e40985bea45a402}
\newcommand{\StatementRecord}[4]{{\normalfont\scriptsize tag #3}\par}

\newcommand{\SeriesRefText}[1]{\ifcsname SRef@#1\endcsname\csname SRef@#1\endcsname\else\textbf{UNRESOLVED}\fi}
\newcommand{\SeriesRef}[1]{\ifmmode\text{\SeriesRefText{#1}}\else\SeriesRefText{#1}\fi}

\expandafter\def\csname SRef@I:cusp-zero-equation\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.25.2}}
\expandafter\def\csname SRef@characteristic-calculation-and-the-scope-of-the-result\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.5}}
\expandafter\def\csname SRef@fam:section:E.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.20.1}}
\expandafter\def\csname SRef@fam:src:A.3.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.7.5}}
\expandafter\def\csname SRef@fam:src:B.2.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.8.1}}
\expandafter\def\csname SRef@fam:src:B.2.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.8.2}}
\expandafter\def\csname SRef@fam:src:B.2.3\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.8.3}}
\expandafter\def\csname SRef@fam:src:B.3.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.8.4}}
\expandafter\def\csname SRef@fam:src:B.4.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.C.4}}
\expandafter\def\csname SRef@fam:src:B.4.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.17.2}}
\expandafter\def\csname SRef@fam:src:C.4.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.11.16}}
\expandafter\def\csname SRef@fam:src:E.2.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.20.9}}
\expandafter\def\csname SRef@fam:src:E.2.2\endcsname{\hyperref[fam:src:E.2.2]{IV.\ref*{fam:src:E.2.2}}}
\expandafter\def\csname SRef@famIII:eq:E10\endcsname{\hyperref[famIII:eq:E10]{IV.\ref*{famIII:eq:E10}}}
\expandafter\def\csname SRef@ii:LR:covering\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-ii}{II.39.1}}
\expandafter\def\csname SRef@iv:correction:P3F.25\endcsname{\hyperref[iv:correction:P3F.25]{IV.\ref*{iv:correction:P3F.25}}}
\expandafter\def\csname SRef@iv:correction:P3F.53\endcsname{\hyperref[iv:correction:P3F.53]{IV.\ref*{iv:correction:P3F.53}}}
\expandafter\def\csname SRef@iv:correction:P3K.10\endcsname{\hyperref[iv:correction:P3K.10]{IV.\ref*{iv:correction:P3K.10}}}
\expandafter\def\csname SRef@iv:correction:P3K.17\endcsname{\hyperref[iv:correction:P3K.17]{IV.\ref*{iv:correction:P3K.17}}}
\expandafter\def\csname SRef@iv:correction:P3K.22\endcsname{\hyperref[iv:correction:P3K.22]{IV.\ref*{iv:correction:P3K.22}}}
\expandafter\def\csname SRef@iv:correction:P3K.23\endcsname{\hyperref[iv:correction:P3K.23]{IV.\ref*{iv:correction:P3K.23}}}
\expandafter\def\csname SRef@iv:correction:P3K.24\endcsname{\hyperref[iv:correction:P3K.24]{IV.\ref*{iv:correction:P3K.24}}}
\expandafter\def\csname SRef@iv:correction:P3K.27\endcsname{\hyperref[iv:correction:P3K.27]{IV.\ref*{iv:correction:P3K.27}}}
\expandafter\def\csname SRef@iv:correction:P3K.29\endcsname{\hyperref[iv:correction:P3K.29]{IV.\ref*{iv:correction:P3K.29}}}
\expandafter\def\csname SRef@iv:correction:P3K.30\endcsname{\hyperref[iv:correction:P3K.30]{IV.\ref*{iv:correction:P3K.30}}}
\expandafter\def\csname SRef@iv:correction:P3K.31\endcsname{\hyperref[iv:correction:P3K.31]{IV.\ref*{iv:correction:P3K.31}}}
\expandafter\def\csname SRef@iv:correction:P3K.32\endcsname{\hyperref[iv:correction:P3K.32]{IV.\ref*{iv:correction:P3K.32}}}
\expandafter\def\csname SRef@iv:correction:P3K.34\endcsname{\hyperref[iv:correction:P3K.34]{IV.\ref*{iv:correction:P3K.34}}}
\expandafter\def\csname SRef@iv:correction:P3K.35\endcsname{\hyperref[iv:correction:P3K.35]{IV.\ref*{iv:correction:P3K.35}}}
\expandafter\def\csname SRef@iv:correction:P3K.36\endcsname{\hyperref[iv:correction:P3K.36]{IV.\ref*{iv:correction:P3K.36}}}
\expandafter\def\csname SRef@iv:correction:P3K.37\endcsname{\hyperref[iv:correction:P3K.37]{IV.\ref*{iv:correction:P3K.37}}}
\expandafter\def\csname SRef@iv:correction:P3K.40\endcsname{\hyperref[iv:correction:P3K.40]{IV.\ref*{iv:correction:P3K.40}}}
\expandafter\def\csname SRef@iv:correction:P3K.41\endcsname{\hyperref[iv:correction:P3K.41]{IV.\ref*{iv:correction:P3K.41}}}
\expandafter\def\csname SRef@iv:correction:P3K.44\endcsname{\hyperref[iv:correction:P3K.44]{IV.\ref*{iv:correction:P3K.44}}}
\expandafter\def\csname SRef@iv:correction:P3K.45\endcsname{\hyperref[iv:correction:P3K.45]{IV.\ref*{iv:correction:P3K.45}}}
\expandafter\def\csname SRef@iv:correction:P3K.46\endcsname{\hyperref[iv:correction:P3K.46]{IV.\ref*{iv:correction:P3K.46}}}
\expandafter\def\csname SRef@iv:correction:P3K.50\endcsname{\hyperref[iv:correction:P3K.50]{IV.\ref*{iv:correction:P3K.50}}}
\expandafter\def\csname SRef@iv:correction:P3K.52\endcsname{\hyperref[iv:correction:P3K.52]{IV.\ref*{iv:correction:P3K.52}}}
\expandafter\def\csname SRef@iv:correction:P3K.57\endcsname{\hyperref[iv:correction:P3K.57]{IV.\ref*{iv:correction:P3K.57}}}
\expandafter\def\csname SRef@iv:correction:P3K.58\endcsname{\hyperref[iv:correction:P3K.58]{IV.\ref*{iv:correction:P3K.58}}}
\expandafter\def\csname SRef@iv:correction:P3K.59\endcsname{\hyperref[iv:correction:P3K.59]{IV.\ref*{iv:correction:P3K.59}}}
\expandafter\def\csname SRef@iv:correction:P3K.6\endcsname{\hyperref[iv:correction:P3K.6]{IV.\ref*{iv:correction:P3K.6}}}
\expandafter\def\csname SRef@iv:correction:P3K.60\endcsname{\hyperref[iv:correction:P3K.60]{IV.\ref*{iv:correction:P3K.60}}}
\expandafter\def\csname SRef@iv:i3_all_reduced_caps\endcsname{\hyperref[iv:i3_all_reduced_caps]{IV.\ref*{iv:i3_all_reduced_caps}}}
\expandafter\def\csname SRef@iv:rank_two_specialization\endcsname{\hyperref[iv:rank_two_specialization]{IV.\ref*{iv:rank_two_specialization}}}
\expandafter\def\csname SRef@maps:eq:B.6.10\endcsname{\hyperref[maps:eq:B.6.10]{IV.\ref*{maps:eq:B.6.10}}}
\expandafter\def\csname SRef@maps:eq:B.6.12\endcsname{\hyperref[maps:eq:B.6.12]{IV.\ref*{maps:eq:B.6.12}}}
\expandafter\def\csname SRef@maps:eq:B.6.14\endcsname{\hyperref[maps:eq:B.6.14]{IV.\ref*{maps:eq:B.6.14}}}
\expandafter\def\csname SRef@maps:eq:B.6.16\endcsname{\hyperref[maps:eq:B.6.16]{IV.\ref*{maps:eq:B.6.16}}}
\expandafter\def\csname SRef@maps:eq:B.6.2\endcsname{\hyperref[maps:eq:B.6.2]{IV.\ref*{maps:eq:B.6.2}}}
\expandafter\def\csname SRef@maps:eq:B.6.23\endcsname{\hyperref[maps:eq:B.6.23]{IV.\ref*{maps:eq:B.6.23}}}
\expandafter\def\csname SRef@maps:eq:B.6.28\endcsname{\hyperref[maps:eq:B.6.28]{IV.\ref*{maps:eq:B.6.28}}}
\expandafter\def\csname SRef@maps:eq:B.6.29\endcsname{\hyperref[maps:eq:B.6.29]{IV.\ref*{maps:eq:B.6.29}}}
\expandafter\def\csname SRef@maps:eq:B.6.3\endcsname{\hyperref[maps:eq:B.6.3]{IV.\ref*{maps:eq:B.6.3}}}
\expandafter\def\csname SRef@maps:eq:B.6.30\endcsname{\hyperref[maps:eq:B.6.30]{IV.\ref*{maps:eq:B.6.30}}}
\expandafter\def\csname SRef@maps:eq:B.6.31\endcsname{\hyperref[maps:eq:B.6.31]{IV.\ref*{maps:eq:B.6.31}}}
\expandafter\def\csname SRef@maps:eq:B.6.44\endcsname{\hyperref[maps:eq:B.6.44]{IV.\ref*{maps:eq:B.6.44}}}
\expandafter\def\csname SRef@maps:eq:B.6.5\endcsname{\hyperref[maps:eq:B.6.5]{IV.\ref*{maps:eq:B.6.5}}}
\expandafter\def\csname SRef@maps:eq:B.6.6\endcsname{\hyperref[maps:eq:B.6.6]{IV.\ref*{maps:eq:B.6.6}}}
\expandafter\def\csname SRef@maps:eq:B.6.7\endcsname{\hyperref[maps:eq:B.6.7]{IV.\ref*{maps:eq:B.6.7}}}
\expandafter\def\csname SRef@maps:eq:B.6.8\endcsname{\hyperref[maps:eq:B.6.8]{IV.\ref*{maps:eq:B.6.8}}}
\expandafter\def\csname SRef@maps:eq:B.6.9\endcsname{\hyperref[maps:eq:B.6.9]{IV.\ref*{maps:eq:B.6.9}}}
\expandafter\def\csname SRef@maps:eq:B.P2\endcsname{\hyperref[maps:eq:B.P2]{IV.\ref*{maps:eq:B.P2}}}
\expandafter\def\csname SRef@maps:eq:B.P3\endcsname{\hyperref[maps:eq:B.P3]{IV.\ref*{maps:eq:B.P3}}}
\expandafter\def\csname SRef@maps:eq:B.Q3\endcsname{\hyperref[maps:eq:B.Q3]{IV.\ref*{maps:eq:B.Q3}}}
\expandafter\def\csname SRef@maps:eq:B.Q4\endcsname{\hyperref[maps:eq:B.Q4]{IV.\ref*{maps:eq:B.Q4}}}
\expandafter\def\csname SRef@maps:eq:B.Q6\endcsname{\hyperref[maps:eq:B.Q6]{IV.\ref*{maps:eq:B.Q6}}}
\expandafter\def\csname SRef@maps:eq:B.Q7\endcsname{\hyperref[maps:eq:B.Q7]{IV.\ref*{maps:eq:B.Q7}}}
\expandafter\def\csname SRef@maps:eq:B.Q8\endcsname{\hyperref[maps:eq:B.Q8]{IV.\ref*{maps:eq:B.Q8}}}
\expandafter\def\csname SRef@maps:eq:B.Q9\endcsname{\hyperref[maps:eq:B.Q9]{IV.\ref*{maps:eq:B.Q9}}}
\expandafter\def\csname SRef@maps:eq:B.T1\endcsname{\hyperref[maps:eq:B.T1]{IV.\ref*{maps:eq:B.T1}}}
\expandafter\def\csname SRef@maps:src:B.6.1\endcsname{\hyperref[maps:src:B.6.1]{IV.\ref*{maps:src:B.6.1}}}
\expandafter\def\csname SRef@maps:src:B.6.10\endcsname{\hyperref[maps:src:B.6.10]{IV.\ref*{maps:src:B.6.10}}}
\expandafter\def\csname SRef@maps:src:B.6.11\endcsname{\hyperref[maps:src:B.6.11]{IV.\ref*{maps:src:B.6.11}}}
\expandafter\def\csname SRef@maps:src:B.6.12\endcsname{\hyperref[maps:src:B.6.12]{IV.\ref*{maps:src:B.6.12}}}
\expandafter\def\csname SRef@maps:src:B.6.13\endcsname{\hyperref[maps:src:B.6.13]{IV.\ref*{maps:src:B.6.13}}}
\expandafter\def\csname SRef@maps:src:B.6.14\endcsname{\hyperref[maps:src:B.6.14]{IV.\ref*{maps:src:B.6.14}}}
\expandafter\def\csname SRef@maps:src:B.6.15\endcsname{\hyperref[maps:src:B.6.15]{IV.\ref*{maps:src:B.6.15}}}
\expandafter\def\csname SRef@maps:src:B.6.16\endcsname{\hyperref[maps:src:B.6.16]{IV.\ref*{maps:src:B.6.16}}}
\expandafter\def\csname SRef@maps:src:B.6.17\endcsname{\hyperref[maps:src:B.6.17]{IV.\ref*{maps:src:B.6.17}}}
\expandafter\def\csname SRef@maps:src:B.6.19\endcsname{\hyperref[maps:src:B.6.19]{IV.\ref*{maps:src:B.6.19}}}
\expandafter\def\csname SRef@maps:src:B.6.20\endcsname{\hyperref[maps:src:B.6.20]{IV.\ref*{maps:src:B.6.20}}}
\expandafter\def\csname SRef@maps:src:B.6.21\endcsname{\hyperref[maps:src:B.6.21]{IV.\ref*{maps:src:B.6.21}}}
\expandafter\def\csname SRef@maps:src:B.6.22\endcsname{\hyperref[maps:src:B.6.22]{IV.\ref*{maps:src:B.6.22}}}
\expandafter\def\csname SRef@maps:src:B.6.23\endcsname{\hyperref[maps:src:B.6.23]{IV.\ref*{maps:src:B.6.23}}}
\expandafter\def\csname SRef@maps:src:B.6.24\endcsname{\hyperref[maps:src:B.6.24]{IV.\ref*{maps:src:B.6.24}}}
\expandafter\def\csname SRef@maps:src:B.6.25\endcsname{\hyperref[maps:src:B.6.25]{IV.\ref*{maps:src:B.6.25}}}
\expandafter\def\csname SRef@maps:src:B.6.3\endcsname{\hyperref[maps:src:B.6.3]{IV.\ref*{maps:src:B.6.3}}}
\expandafter\def\csname SRef@maps:src:B.6.4\endcsname{\hyperref[maps:src:B.6.4]{IV.\ref*{maps:src:B.6.4}}}
\expandafter\def\csname SRef@maps:src:B.6.5\endcsname{\hyperref[maps:src:B.6.5]{IV.\ref*{maps:src:B.6.5}}}
\expandafter\def\csname SRef@maps:src:B.6.7\endcsname{\hyperref[maps:src:B.6.7]{IV.\ref*{maps:src:B.6.7}}}
\expandafter\def\csname SRef@maps:src:B.6.8\endcsname{\hyperref[maps:src:B.6.8]{IV.\ref*{maps:src:B.6.8}}}
\expandafter\def\csname SRef@maps:src:D.2.14\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.8.6}}
\expandafter\def\csname SRef@maps:src:D.3.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.20.2}}
\expandafter\def\csname SRef@night:P1.11\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-v}{V.2.6}}
\expandafter\def\csname SRef@night:P2.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.18.1}}
\expandafter\def\csname SRef@night:P2.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.18.2}}
\expandafter\def\csname SRef@night:P2.3\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.18.2}}
\expandafter\def\csname SRef@night:P3F.1\endcsname{\hyperref[night:P3F.1]{IV.\ref*{night:P3F.1}}}
\expandafter\def\csname SRef@night:P3F.10\endcsname{\hyperref[night:P3F.10]{IV.\ref*{night:P3F.10}}}
\expandafter\def\csname SRef@night:P3F.11\endcsname{\hyperref[night:P3F.11]{IV.\ref*{night:P3F.11}}}
\expandafter\def\csname SRef@night:P3F.12\endcsname{\hyperref[night:P3F.12]{IV.\ref*{night:P3F.12}}}
\expandafter\def\csname SRef@night:P3F.13\endcsname{\hyperref[night:P3F.13]{IV.\ref*{night:P3F.13}}}
\expandafter\def\csname SRef@night:P3F.15\endcsname{\hyperref[night:P3F.15]{IV.\ref*{night:P3F.15}}}
\expandafter\def\csname SRef@night:P3F.16\endcsname{\hyperref[night:P3F.16]{IV.\ref*{night:P3F.16}}}
\expandafter\def\csname SRef@night:P3F.17\endcsname{\hyperref[night:P3F.17]{IV.\ref*{night:P3F.17}}}
\expandafter\def\csname SRef@night:P3F.2\endcsname{\hyperref[night:P3F.2]{IV.\ref*{night:P3F.2}}}
\expandafter\def\csname SRef@night:P3F.21\endcsname{\hyperref[night:P3F.21]{IV.\ref*{night:P3F.21}}}
\expandafter\def\csname SRef@night:P3F.22\endcsname{\hyperref[night:P3F.22]{IV.\ref*{night:P3F.22}}}
\expandafter\def\csname SRef@night:P3F.23\endcsname{\hyperref[night:P3F.23]{IV.\ref*{night:P3F.23}}}
\expandafter\def\csname SRef@night:P3F.24\endcsname{\hyperref[night:P3F.24]{IV.\ref*{night:P3F.24}}}
\expandafter\def\csname SRef@night:P3F.25\endcsname{\hyperref[night:P3F.25]{IV.\ref*{night:P3F.25}}}
\expandafter\def\csname SRef@night:P3F.26\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.1}}
\expandafter\def\csname SRef@night:P3F.27\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.2}}
\expandafter\def\csname SRef@night:P3F.28\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.3}}
\expandafter\def\csname SRef@night:P3F.29\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.5}}
\expandafter\def\csname SRef@night:P3F.3\endcsname{\hyperref[night:P3F.3]{IV.\ref*{night:P3F.3}}}
\expandafter\def\csname SRef@night:P3F.31\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.6}}
\expandafter\def\csname SRef@night:P3F.32\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.7}}
\expandafter\def\csname SRef@night:P3F.33\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.8}}
\expandafter\def\csname SRef@night:P3F.34\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.9}}
\expandafter\def\csname SRef@night:P3F.35\endcsname{\hyperref[night:P3F.35]{IV.\ref*{night:P3F.35}}}
\expandafter\def\csname SRef@night:P3F.36\endcsname{\hyperref[night:P3F.36]{IV.\ref*{night:P3F.36}}}
\expandafter\def\csname SRef@night:P3F.37\endcsname{\hyperref[night:P3F.37]{IV.\ref*{night:P3F.37}}}
\expandafter\def\csname SRef@night:P3F.38\endcsname{\hyperref[night:P3F.38]{IV.\ref*{night:P3F.38}}}
\expandafter\def\csname SRef@night:P3F.39\endcsname{\hyperref[night:P3F.39]{IV.\ref*{night:P3F.39}}}
\expandafter\def\csname SRef@night:P3F.4\endcsname{\hyperref[night:P3F.4]{IV.\ref*{night:P3F.4}}}
\expandafter\def\csname SRef@night:P3F.40\endcsname{\hyperref[night:P3F.40]{IV.\ref*{night:P3F.40}}}
\expandafter\def\csname SRef@night:P3F.41\endcsname{\hyperref[night:P3F.41]{IV.\ref*{night:P3F.41}}}
\expandafter\def\csname SRef@night:P3F.42\endcsname{\hyperref[night:P3F.42]{IV.\ref*{night:P3F.42}}}
\expandafter\def\csname SRef@night:P3F.43\endcsname{\hyperref[night:P3F.43]{IV.\ref*{night:P3F.43}}}
\expandafter\def\csname SRef@night:P3F.44\endcsname{\hyperref[night:P3F.44]{IV.\ref*{night:P3F.44}}}
\expandafter\def\csname SRef@night:P3F.45\endcsname{\hyperref[night:P3F.45]{IV.\ref*{night:P3F.45}}}
\expandafter\def\csname SRef@night:P3F.46\endcsname{\hyperref[night:P3F.46]{IV.\ref*{night:P3F.46}}}
\expandafter\def\csname SRef@night:P3F.47\endcsname{\hyperref[night:P3F.47]{IV.\ref*{night:P3F.47}}}
\expandafter\def\csname SRef@night:P3F.48\endcsname{\hyperref[night:P3F.48]{IV.\ref*{night:P3F.48}}}
\expandafter\def\csname SRef@night:P3F.49\endcsname{\hyperref[night:P3F.49]{IV.\ref*{night:P3F.49}}}
\expandafter\def\csname SRef@night:P3F.5\endcsname{\hyperref[night:P3F.5]{IV.\ref*{night:P3F.5}}}
\expandafter\def\csname SRef@night:P3F.50\endcsname{\hyperref[night:P3F.50]{IV.\ref*{night:P3F.50}}}
\expandafter\def\csname SRef@night:P3F.51\endcsname{\hyperref[night:P3F.51]{IV.\ref*{night:P3F.51}}}
\expandafter\def\csname SRef@night:P3F.52\endcsname{\hyperref[night:P3F.52]{IV.\ref*{night:P3F.52}}}
\expandafter\def\csname SRef@night:P3F.53\endcsname{\hyperref[night:P3F.53]{IV.\ref*{night:P3F.53}}}
\expandafter\def\csname SRef@night:P3F.54\endcsname{\hyperref[night:P3F.54]{IV.\ref*{night:P3F.54}}}
\expandafter\def\csname SRef@night:P3F.55\endcsname{\hyperref[night:P3F.55]{IV.\ref*{night:P3F.55}}}
\expandafter\def\csname SRef@night:P3F.56\endcsname{\hyperref[night:P3F.56]{IV.\ref*{night:P3F.56}}}
\expandafter\def\csname SRef@night:P3F.6\endcsname{\hyperref[night:P3F.6]{IV.\ref*{night:P3F.6}}}
\expandafter\def\csname SRef@night:P3F.7\endcsname{\hyperref[night:P3F.7]{IV.\ref*{night:P3F.7}}}
\expandafter\def\csname SRef@night:P3F.8\endcsname{\hyperref[night:P3F.8]{IV.\ref*{night:P3F.8}}}
\expandafter\def\csname SRef@night:P3F.9\endcsname{\hyperref[night:P3F.9]{IV.\ref*{night:P3F.9}}}
\expandafter\def\csname SRef@night:P3K.1\endcsname{\hyperref[night:P3K.1]{IV.\ref*{night:P3K.1}}}
\expandafter\def\csname SRef@night:P3K.10\endcsname{\hyperref[night:P3K.10]{IV.\ref*{night:P3K.10}}}
\expandafter\def\csname SRef@night:P3K.100\endcsname{\hyperref[night:P3K.100]{IV.\ref*{night:P3K.100}}}
\expandafter\def\csname SRef@night:P3K.101\endcsname{\hyperref[night:P3K.101]{IV.\ref*{night:P3K.101}}}
\expandafter\def\csname SRef@night:P3K.102\endcsname{\hyperref[night:P3K.102]{IV.\ref*{night:P3K.102}}}
\expandafter\def\csname SRef@night:P3K.103\endcsname{\hyperref[night:P3K.103]{IV.\ref*{night:P3K.103}}}
\expandafter\def\csname SRef@night:P3K.104\endcsname{\hyperref[night:P3K.104]{IV.\ref*{night:P3K.104}}}
\expandafter\def\csname SRef@night:P3K.105\endcsname{\hyperref[night:P3K.105]{IV.\ref*{night:P3K.105}}}
\expandafter\def\csname SRef@night:P3K.106\endcsname{\hyperref[night:P3K.106]{IV.\ref*{night:P3K.106}}}
\expandafter\def\csname SRef@night:P3K.107\endcsname{\hyperref[night:P3K.107]{IV.\ref*{night:P3K.107}}}
\expandafter\def\csname SRef@night:P3K.108\endcsname{\hyperref[night:P3K.108]{IV.\ref*{night:P3K.108}}}
\expandafter\def\csname SRef@night:P3K.109\endcsname{\hyperref[night:P3K.109]{IV.\ref*{night:P3K.109}}}
\expandafter\def\csname SRef@night:P3K.11\endcsname{\hyperref[night:P3K.11]{IV.\ref*{night:P3K.11}}}
\expandafter\def\csname SRef@night:P3K.110\endcsname{\hyperref[night:P3K.110]{IV.\ref*{night:P3K.110}}}
\expandafter\def\csname SRef@night:P3K.111\endcsname{\hyperref[night:P3K.111]{IV.\ref*{night:P3K.111}}}
\expandafter\def\csname SRef@night:P3K.112\endcsname{\hyperref[night:P3K.112]{IV.\ref*{night:P3K.112}}}
\expandafter\def\csname SRef@night:P3K.113\endcsname{\hyperref[night:P3K.113]{IV.\ref*{night:P3K.113}}}
\expandafter\def\csname SRef@night:P3K.114\endcsname{\hyperref[night:P3K.114]{IV.\ref*{night:P3K.114}}}
\expandafter\def\csname SRef@night:P3K.115\endcsname{\hyperref[night:P3K.115]{IV.\ref*{night:P3K.115}}}
\expandafter\def\csname SRef@night:P3K.116\endcsname{\hyperref[night:P3K.116]{IV.\ref*{night:P3K.116}}}
\expandafter\def\csname SRef@night:P3K.117\endcsname{\hyperref[night:P3K.117]{IV.\ref*{night:P3K.117}}}
\expandafter\def\csname SRef@night:P3K.118\endcsname{\hyperref[night:P3K.118]{IV.\ref*{night:P3K.118}}}
\expandafter\def\csname SRef@night:P3K.119\endcsname{\hyperref[night:P3K.119]{IV.\ref*{night:P3K.119}}}
\expandafter\def\csname SRef@night:P3K.12\endcsname{\hyperref[night:P3K.12]{IV.\ref*{night:P3K.12}}}
\expandafter\def\csname SRef@night:P3K.13\endcsname{\hyperref[night:P3K.13]{IV.\ref*{night:P3K.13}}}
\expandafter\def\csname SRef@night:P3K.14\endcsname{\hyperref[night:P3K.14]{IV.\ref*{night:P3K.14}}}
\expandafter\def\csname SRef@night:P3K.15\endcsname{\hyperref[night:P3K.15]{IV.\ref*{night:P3K.15}}}
\expandafter\def\csname SRef@night:P3K.16\endcsname{\hyperref[night:P3K.16]{IV.\ref*{night:P3K.16}}}
\expandafter\def\csname SRef@night:P3K.17\endcsname{\hyperref[night:P3K.17]{IV.\ref*{night:P3K.17}}}
\expandafter\def\csname SRef@night:P3K.18\endcsname{\hyperref[night:P3K.18]{IV.\ref*{night:P3K.18}}}
\expandafter\def\csname SRef@night:P3K.19\endcsname{\hyperref[night:P3K.19]{IV.\ref*{night:P3K.19}}}
\expandafter\def\csname SRef@night:P3K.20\endcsname{\hyperref[night:P3K.20]{IV.\ref*{night:P3K.20}}}
\expandafter\def\csname SRef@night:P3K.21\endcsname{\hyperref[night:P3K.21]{IV.\ref*{night:P3K.21}}}
\expandafter\def\csname SRef@night:P3K.22\endcsname{\hyperref[night:P3K.22]{IV.\ref*{night:P3K.22}}}
\expandafter\def\csname SRef@night:P3K.23\endcsname{\hyperref[night:P3K.23]{IV.\ref*{night:P3K.23}}}
\expandafter\def\csname SRef@night:P3K.24\endcsname{\hyperref[night:P3K.24]{IV.\ref*{night:P3K.24}}}
\expandafter\def\csname SRef@night:P3K.25\endcsname{\hyperref[night:P3K.25]{IV.\ref*{night:P3K.25}}}
\expandafter\def\csname SRef@night:P3K.26\endcsname{\hyperref[night:P3K.26]{IV.\ref*{night:P3K.26}}}
\expandafter\def\csname SRef@night:P3K.27\endcsname{\hyperref[night:P3K.27]{IV.\ref*{night:P3K.27}}}
\expandafter\def\csname SRef@night:P3K.28\endcsname{\hyperref[night:P3K.28]{IV.\ref*{night:P3K.28}}}
\expandafter\def\csname SRef@night:P3K.29\endcsname{\hyperref[night:P3K.29]{IV.\ref*{night:P3K.29}}}
\expandafter\def\csname SRef@night:P3K.30\endcsname{\hyperref[night:P3K.30]{IV.\ref*{night:P3K.30}}}
\expandafter\def\csname SRef@night:P3K.31\endcsname{\hyperref[night:P3K.31]{IV.\ref*{night:P3K.31}}}
\expandafter\def\csname SRef@night:P3K.32\endcsname{\hyperref[night:P3K.32]{IV.\ref*{night:P3K.32}}}
\expandafter\def\csname SRef@night:P3K.33\endcsname{\hyperref[night:P3K.33]{IV.\ref*{night:P3K.33}}}
\expandafter\def\csname SRef@night:P3K.34\endcsname{\hyperref[night:P3K.34]{IV.\ref*{night:P3K.34}}}
\expandafter\def\csname SRef@night:P3K.35\endcsname{\hyperref[night:P3K.35]{IV.\ref*{night:P3K.35}}}
\expandafter\def\csname SRef@night:P3K.36\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-ii}{II.39.2}}
\expandafter\def\csname SRef@night:P3K.37\endcsname{\hyperref[night:P3K.37]{IV.\ref*{night:P3K.37}}}
\expandafter\def\csname SRef@night:P3K.40\endcsname{\hyperref[night:P3K.40]{IV.\ref*{night:P3K.40}}}
\expandafter\def\csname SRef@night:P3K.41\endcsname{\hyperref[night:P3K.41]{IV.\ref*{night:P3K.41}}}
\expandafter\def\csname SRef@night:P3K.42\endcsname{\hyperref[night:P3K.42]{IV.\ref*{night:P3K.42}}}
\expandafter\def\csname SRef@night:P3K.43\endcsname{\hyperref[night:P3K.43]{IV.\ref*{night:P3K.43}}}
\expandafter\def\csname SRef@night:P3K.44\endcsname{\hyperref[night:P3K.44]{IV.\ref*{night:P3K.44}}}
\expandafter\def\csname SRef@night:P3K.45\endcsname{\hyperref[night:P3K.45]{IV.\ref*{night:P3K.45}}}
\expandafter\def\csname SRef@night:P3K.46\endcsname{\hyperref[night:P3K.46]{IV.\ref*{night:P3K.46}}}
\expandafter\def\csname SRef@night:P3K.47\endcsname{\hyperref[night:P3K.47]{IV.\ref*{night:P3K.47}}}
\expandafter\def\csname SRef@night:P3K.48\endcsname{\hyperref[night:P3K.48]{IV.\ref*{night:P3K.48}}}
\expandafter\def\csname SRef@night:P3K.49\endcsname{\hyperref[night:P3K.49]{IV.\ref*{night:P3K.49}}}
\expandafter\def\csname SRef@night:P3K.5\endcsname{\hyperref[night:P3K.5]{IV.\ref*{night:P3K.5}}}
\expandafter\def\csname SRef@night:P3K.50\endcsname{\hyperref[night:P3K.50]{IV.\ref*{night:P3K.50}}}
\expandafter\def\csname SRef@night:P3K.51\endcsname{\hyperref[night:P3K.51]{IV.\ref*{night:P3K.51}}}
\expandafter\def\csname SRef@night:P3K.52\endcsname{\hyperref[night:P3K.52]{IV.\ref*{night:P3K.52}}}
\expandafter\def\csname SRef@night:P3K.53\endcsname{\hyperref[night:P3K.53]{IV.\ref*{night:P3K.53}}}
\expandafter\def\csname SRef@night:P3K.54\endcsname{\hyperref[night:P3K.54]{IV.\ref*{night:P3K.54}}}
\expandafter\def\csname SRef@night:P3K.55\endcsname{\hyperref[night:P3K.55]{IV.\ref*{night:P3K.55}}}
\expandafter\def\csname SRef@night:P3K.56\endcsname{\hyperref[night:P3K.56]{IV.\ref*{night:P3K.56}}}
\expandafter\def\csname SRef@night:P3K.57\endcsname{\hyperref[night:P3K.57]{IV.\ref*{night:P3K.57}}}
\expandafter\def\csname SRef@night:P3K.58\endcsname{\hyperref[night:P3K.58]{IV.\ref*{night:P3K.58}}}
\expandafter\def\csname SRef@night:P3K.59\endcsname{\hyperref[night:P3K.59]{IV.\ref*{night:P3K.59}}}
\expandafter\def\csname SRef@night:P3K.6\endcsname{\hyperref[night:P3K.6]{IV.\ref*{night:P3K.6}}}
\expandafter\def\csname SRef@night:P3K.60\endcsname{\hyperref[night:P3K.60]{IV.\ref*{night:P3K.60}}}
\expandafter\def\csname SRef@night:P3K.61\endcsname{\hyperref[night:P3K.61]{IV.\ref*{night:P3K.61}}}
\expandafter\def\csname SRef@night:P3K.62\endcsname{\hyperref[night:P3K.62]{IV.\ref*{night:P3K.62}}}
\expandafter\def\csname SRef@night:P3K.63\endcsname{\hyperref[night:P3K.63]{IV.\ref*{night:P3K.63}}}
\expandafter\def\csname SRef@night:P3K.64\endcsname{\hyperref[night:P3K.64]{IV.\ref*{night:P3K.64}}}
\expandafter\def\csname SRef@night:P3K.65\endcsname{\hyperref[night:P3K.65]{IV.\ref*{night:P3K.65}}}
\expandafter\def\csname SRef@night:P3K.66\endcsname{\hyperref[night:P3K.66]{IV.\ref*{night:P3K.66}}}
\expandafter\def\csname SRef@night:P3K.67\endcsname{\hyperref[night:P3K.67]{IV.\ref*{night:P3K.67}}}
\expandafter\def\csname SRef@night:P3K.68\endcsname{\hyperref[night:P3K.68]{IV.\ref*{night:P3K.68}}}
\expandafter\def\csname SRef@night:P3K.69\endcsname{\hyperref[night:P3K.69]{IV.\ref*{night:P3K.69}}}
\expandafter\def\csname SRef@night:P3K.7\endcsname{\hyperref[night:P3K.7]{IV.\ref*{night:P3K.7}}}
\expandafter\def\csname SRef@night:P3K.70\endcsname{\hyperref[night:P3K.70]{IV.\ref*{night:P3K.70}}}
\expandafter\def\csname SRef@night:P3K.71\endcsname{\hyperref[night:P3K.71]{IV.\ref*{night:P3K.71}}}
\expandafter\def\csname SRef@night:P3K.72\endcsname{\hyperref[night:P3K.72]{IV.\ref*{night:P3K.72}}}
\expandafter\def\csname SRef@night:P3K.73\endcsname{\hyperref[night:P3K.73]{IV.\ref*{night:P3K.73}}}
\expandafter\def\csname SRef@night:P3K.74\endcsname{\hyperref[night:P3K.74]{IV.\ref*{night:P3K.74}}}
\expandafter\def\csname SRef@night:P3K.76\endcsname{\hyperref[night:P3K.76]{IV.\ref*{night:P3K.76}}}
\expandafter\def\csname SRef@night:P3K.77\endcsname{\hyperref[night:P3K.77]{IV.\ref*{night:P3K.77}}}
\expandafter\def\csname SRef@night:P3K.78\endcsname{\hyperref[night:P3K.78]{IV.\ref*{night:P3K.78}}}
\expandafter\def\csname SRef@night:P3K.79\endcsname{\hyperref[night:P3K.79]{IV.\ref*{night:P3K.79}}}
\expandafter\def\csname SRef@night:P3K.8\endcsname{\hyperref[night:P3K.8]{IV.\ref*{night:P3K.8}}}
\expandafter\def\csname SRef@night:P3K.80\endcsname{\hyperref[night:P3K.80]{IV.\ref*{night:P3K.80}}}
\expandafter\def\csname SRef@night:P3K.81\endcsname{\hyperref[night:P3K.81]{IV.\ref*{night:P3K.81}}}
\expandafter\def\csname SRef@night:P3K.82\endcsname{\hyperref[night:P3K.82]{IV.\ref*{night:P3K.82}}}
\expandafter\def\csname SRef@night:P3K.83\endcsname{\hyperref[night:P3K.83]{IV.\ref*{night:P3K.83}}}
\expandafter\def\csname SRef@night:P3K.84\endcsname{\hyperref[night:P3K.84]{IV.\ref*{night:P3K.84}}}
\expandafter\def\csname SRef@night:P3K.85\endcsname{\hyperref[night:P3K.85]{IV.\ref*{night:P3K.85}}}
\expandafter\def\csname SRef@night:P3K.86\endcsname{\hyperref[night:P3K.86]{IV.\ref*{night:P3K.86}}}
\expandafter\def\csname SRef@night:P3K.87\endcsname{\hyperref[night:P3K.87]{IV.\ref*{night:P3K.87}}}
\expandafter\def\csname SRef@night:P3K.88\endcsname{\hyperref[night:P3K.88]{IV.\ref*{night:P3K.88}}}
\expandafter\def\csname SRef@night:P3K.89\endcsname{\hyperref[night:P3K.89]{IV.\ref*{night:P3K.89}}}
\expandafter\def\csname SRef@night:P3K.9\endcsname{\hyperref[night:P3K.9]{IV.\ref*{night:P3K.9}}}
\expandafter\def\csname SRef@night:P3K.90\endcsname{\hyperref[night:P3K.90]{IV.\ref*{night:P3K.90}}}
\expandafter\def\csname SRef@night:P3K.91\endcsname{\hyperref[night:P3K.91]{IV.\ref*{night:P3K.91}}}
\expandafter\def\csname SRef@night:P3K.92\endcsname{\hyperref[night:P3K.92]{IV.\ref*{night:P3K.92}}}
\expandafter\def\csname SRef@night:P3K.93\endcsname{\hyperref[night:P3K.93]{IV.\ref*{night:P3K.93}}}
\expandafter\def\csname SRef@night:P3K.94\endcsname{\hyperref[night:P3K.94]{IV.\ref*{night:P3K.94}}}
\expandafter\def\csname SRef@night:P3K.95\endcsname{\hyperref[night:P3K.95]{IV.\ref*{night:P3K.95}}}
\expandafter\def\csname SRef@night:P3K.96\endcsname{\hyperref[night:P3K.96]{IV.\ref*{night:P3K.96}}}
\expandafter\def\csname SRef@night:P3K.97\endcsname{\hyperref[night:P3K.97]{IV.\ref*{night:P3K.97}}}
\expandafter\def\csname SRef@night:P3K.98\endcsname{\hyperref[night:P3K.98]{IV.\ref*{night:P3K.98}}}
\expandafter\def\csname SRef@night:P3K.99\endcsname{\hyperref[night:P3K.99]{IV.\ref*{night:P3K.99}}}
\expandafter\def\csname SRef@night:P5.5\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.C.4}}
\expandafter\def\csname SRef@night:P5.6\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.C.5}}
\expandafter\def\csname SRef@os49:eq:clockwise-normal-circle\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.18}}
\expandafter\def\csname SRef@os49:eq:cohomology-monodromy\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.2}}
\expandafter\def\csname SRef@push:eq:C12-limiting-identification\endcsname{\hyperref[push:eq:C12-limiting-identification]{IV.\ref*{push:eq:C12-limiting-identification}}}
\expandafter\def\csname SRef@push:eq:C12-u-flow\endcsname{\hyperref[push:eq:C12-u-flow]{IV.\ref*{push:eq:C12-u-flow}}}
\expandafter\def\csname SRef@push:eq:C13-cusp-gauge\endcsname{\hyperref[push:eq:C13-cusp-gauge]{IV.\ref*{push:eq:C13-cusp-gauge}}}
\expandafter\def\csname SRef@push:eq:C13-real-overlap\endcsname{\hyperref[push:eq:C13-real-overlap]{IV.\ref*{push:eq:C13-real-overlap}}}
\expandafter\def\csname SRef@push:eq:C13-weighted-map\endcsname{\hyperref[push:eq:C13-weighted-map]{IV.\ref*{push:eq:C13-weighted-map}}}
\expandafter\def\csname SRef@push:src:A.1.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.20.5}}
\expandafter\def\csname SRef@push:src:A.1.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.20.6}}
\expandafter\def\csname SRef@push:src:A.2.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.21.1}}
\expandafter\def\csname SRef@push:src:A.2.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.21.2}}
\expandafter\def\csname SRef@push:src:A.4.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.21.11}}
\expandafter\def\csname SRef@push:src:A.4.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.21.12}}
\expandafter\def\csname SRef@push:src:B.4.33\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.18.6}}
\expandafter\def\csname SRef@push:src:C.2.2\endcsname{\hyperref[push:src:C.2.2]{IV.\ref*{push:src:C.2.2}}}
\expandafter\def\csname SRef@push:src:C.3.10\endcsname{\hyperref[push:src:C.3.10]{IV.\ref*{push:src:C.3.10}}}
\expandafter\def\csname SRef@push:src:C.3.11\endcsname{\hyperref[push:src:C.3.11]{IV.\ref*{push:src:C.3.11}}}
\expandafter\def\csname SRef@push:src:C.3.12\endcsname{\hyperref[push:src:C.3.12]{IV.\ref*{push:src:C.3.12}}}
\expandafter\def\csname SRef@push:src:C.3.13\endcsname{\hyperref[push:src:C.3.13]{IV.\ref*{push:src:C.3.13}}}
\expandafter\def\csname SRef@push:src:C.3.14\endcsname{\hyperref[push:src:C.3.14]{IV.\ref*{push:src:C.3.14}}}
\expandafter\def\csname SRef@push:src:C.3.16\endcsname{\hyperref[push:src:C.3.16]{IV.\ref*{push:src:C.3.16}}}
\expandafter\def\csname SRef@push:src:C.3.17\endcsname{\hyperref[push:src:C.3.17]{IV.\ref*{push:src:C.3.17}}}
\expandafter\def\csname SRef@push:src:C.3.18\endcsname{\hyperref[push:src:C.3.18]{IV.\ref*{push:src:C.3.18}}}
\expandafter\def\csname SRef@push:src:C.3.19\endcsname{\hyperref[push:src:C.3.19]{IV.\ref*{push:src:C.3.19}}}
\expandafter\def\csname SRef@push:src:C.3.20\endcsname{\hyperref[push:src:C.3.20]{IV.\ref*{push:src:C.3.20}}}
\expandafter\def\csname SRef@push:src:C.3.21\endcsname{\hyperref[push:src:C.3.21]{IV.\ref*{push:src:C.3.21}}}
\expandafter\def\csname SRef@push:src:C.3.22\endcsname{\hyperref[push:src:C.3.22]{IV.\ref*{push:src:C.3.22}}}
\expandafter\def\csname SRef@push:src:C.3.23\endcsname{\hyperref[push:src:C.3.23]{IV.\ref*{push:src:C.3.23}}}
\expandafter\def\csname SRef@push:src:C.3.24\endcsname{\hyperref[push:src:C.3.24]{IV.\ref*{push:src:C.3.24}}}
\expandafter\def\csname SRef@push:src:C.3.25\endcsname{\hyperref[push:src:C.3.25]{IV.\ref*{push:src:C.3.25}}}
\expandafter\def\csname SRef@push:src:C.3.26\endcsname{\hyperref[push:src:C.3.26]{IV.\ref*{push:src:C.3.26}}}
\expandafter\def\csname SRef@push:src:C.3.27\endcsname{\hyperref[push:src:C.3.27]{IV.\ref*{push:src:C.3.27}}}
\expandafter\def\csname SRef@push:src:C.3.4\endcsname{\hyperref[push:src:C.3.4]{IV.\ref*{push:src:C.3.4}}}
\expandafter\def\csname SRef@push:src:C.3.5\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.17.8}}
\expandafter\def\csname SRef@push:src:C.3.6\endcsname{\hyperref[push:src:C.3.6]{IV.\ref*{push:src:C.3.6}}}
\expandafter\def\csname SRef@push:src:C.3.7\endcsname{\hyperref[push:src:C.3.7]{IV.\ref*{push:src:C.3.7}}}
\expandafter\def\csname SRef@push:src:C.3.8\endcsname{\hyperref[push:src:C.3.8]{IV.\ref*{push:src:C.3.8}}}
\expandafter\def\csname SRef@push:src:C.3.9\endcsname{\hyperref[push:src:C.3.9]{IV.\ref*{push:src:C.3.9}}}
\expandafter\def\csname SRef@push:src:C.4.1\endcsname{\hyperref[push:src:C.4.1]{IV.\ref*{push:src:C.4.1}}}
\expandafter\def\csname SRef@push:src:C.4.2\endcsname{\hyperref[push:src:C.4.2]{IV.\ref*{push:src:C.4.2}}}
\expandafter\def\csname SRef@push:src:E.1.1\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.9.2}}
\expandafter\def\csname SRef@push:src:E.1.2\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.9.4}}
\expandafter\def\csname SRef@push:src:E.1.3\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-i}{I.9.5}}
\expandafter\def\csname SRef@the-full-graph-to-page-comparison-by-regular-bands\endcsname{\href{https://github.com/KokunoYumeto/s6-complex-structure-workbench/blob/main/RECORDS.md\#paper-iii}{III.19.5}}

\usepackage{bookmark}
\makeatletter
\AddToHook{begindocument/before}{\begingroup\makeatletter\let\@writefile\@gobbletwo\global\let\@multiplelabels\relax\input{S6_series_IV_labels}\endgroup}
\def\@starttoc#1{\begingroup\makeatletter\input{S6_series_IV_contents}\endgroup}
\makeatother
\makeatletter
\AddToHook{begindocument/end}{%
  \let\S@hyperlink\hyper@link
  \let\S@linkstart\hyper@linkstart
  \let\S@linkend\hyper@linkend
  \let\S@hyperanchor\hyper@anchor
  \let\S@anchorstart\hyper@anchorstart
  \let\S@anchorend\hyper@anchorend
  \def\hyper@link#1#2#3{\ifnum\pdfmatch{^equation}{#2}=1 #3\Hy@xspace@end\else\S@hyperlink{#1}{#2}{#3}\fi}%
  \def\hyper@linkstart#1#2{\ifnum\pdfmatch{^equation}{#2}=1 \def\hyper@linkend{\Hy@xspace@end}\else\let\hyper@linkend\S@linkend\S@linkstart{#1}{#2}\fi}%
  \def\hyper@anchor#1{\ifnum\pdfmatch{^equation}{#1}=1 \else\S@hyperanchor{#1}\fi}%
  \def\hyper@anchorstart#1{\ifnum\pdfmatch{^equation}{#1}=1 \def\hyper@anchorend{\Hy@xspace@end}\else\let\hyper@anchorend\S@anchorend\S@anchorstart{#1}\fi}%
}
\makeatother
\begin{document}
\title{The $(3,4,\infty)$ family of complex six-spheres\\[.5em]IV. Smooth monodromy in the group of homotopy seven-spheres}
\author{AI-produced mathematical text}
\date{2 December 2026}
\maketitle
\begin{abstract}
We compute smooth monodromy of marked torus-fibred complex
six-spheres as elements of the group of oriented homotopy
seven-spheres, $\Theta_7\simeq\mathbb Z/28$.
The physical circle line and an oriented cap construction express
the return as $(4k-\ell)/24$ modulo $28$, where $k$ is its cubic
Chern number and $\ell$ its mixed Pontryagin number.
Explicit source, line and endpoint maps determine these integers
for scalar loops and loops in the elliptic source.
For every ordered lattice-basis cusp fan, a terminating sequence
of integral prism calculations computes the return.
We construct scalar and source families whose fans realize all
twenty-eight classes, families whose fan images have sixteen or
eight elements, and selected-infinity families whose image is
exactly the fourteen odd residues.
The formulas include both primitive norm signs, the specified
finite characters and complete annular reference maps.
We determine the exact parameter degrees, the classes induced by
positive covers, and the resulting obstructions to product
mapping tori. The final part records the remaining attachment
questions and their proved reductions.
\end{abstract}
\clearpage
\tableofcontents
\clearpage
\section{Results and their proofs in outline}\label{sec:results}
\subsection{The series and this paper}
We study the holomorphic families supplied by the marked
$(3,4,\infty)$ torus-fibred construction and the maps, degenerations
and manifolds obtained from its explicit periods and gluing data.
The source lattice, finite twists, cusp fan, line convention and
parameter normalization remain part of each construction. The five
papers form one series; the table gives their main conclusions and
their cross-paper inputs.
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}lXl@{}}\toprule
Paper & Main result & Uses\\\midrule
I & Exact periods, moduli, fibre strata and the two ends & ---\\
II & Torus-fibred threefolds with $b_1=b_2=0$: the Campana--Demailly--Peternell argument and the sign theorem for all degenerations & I, III, IV\\
III & Maps from the six-spheres and the manifolds they give & I, II, IV, V\\
IV & Smooth monodromy in $\Theta_7$ & I, II, III, V\\
V & Complex fourfolds on $3\mathbb{HP}^2\#(-\mathbb{HP}^2)$ and a resolved fibre product & I, III, IV\\
\bottomrule\end{tabularx}\end{center}
\subsection{The main theorems}
\hypertarget{tag-03KI}{}\label{series:IV:main-theorems}
\begin{definition}[Marked returns, physical lines and cusp fans]
\hypertarget{tag-P401}{}\label{def:IV:marked-return-data}
{\normalfont\scriptsize tag P401}\par
We use the isomorphism $\Theta_7\to\mathbb Z/28$ characterized by
$[\Sigma]\mapsto[n]_{28}$ when
$\mu(\Sigma)=[n/28]_{\mathbb Q/\mathbb Z}$.
We use outward boundary orientation and the positive generator
with $\mu=1/28$.
Every return uses the specified positive parameter loop and its
endpoint identification. The physical line is $M$; the
meridian-one line is its dual $U=M^{-1}$, with the fibre map
$D(v)(v)=1$ of \cref{night:P3K.68}.
For a completed physical quotient $N$ write
\[
 k_M=\langle c_1(M)^3,[N]\rangle,\qquad
 \ell_M=\langle p_1(TN)c_1(M),[N]\rangle.
\]
For $P=(v\ w)\in\mathrm{GL}_2(\mathbb Z)$, the periodic fan $T(P)$
has triangles $\{z,z+v,z+w\}$ and $\{z+v,z+w,z+v+w\}$ for
$z\in\mathbb Z^2$. Put
\[
 T_j=T\!\begin{pmatrix}1&0\\j&1\end{pmatrix},\qquad
 (x,y)^t=P^{-1}e_2,\qquad S(P)=x^2+xy+y^2.
\]
The fan data include the ordered period lattice, its full unit
coefficients and the marked collar maps. The cap data include its
signed primitive norm, finite line character, integer annular
cochain and complete prescribed reference map.

For Theorems D--G the E6 source and point line are
\[
 E_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 M_a=\mathcal O([aG]-[O]).
\]
Here $[aG]$ denotes the multiplied section. Point-line and
tensor-line comparisons use the morphisms in the corresponding
body proof. In each cap comparison the nonzero scalar is fixed in
the common strict contraction range of that cap and its stated
reference. All allowed finite characters and complete annular
references are part of the theorem data.
\end{definition}

\hypertarget{main-IV-A}{}
\begin{maintheorem}[The physical transfer and the reference return]
\hypertarget{tag-03KJ}{}\label{series:IV:A}
\StatementRecord{series:IV:A}{proved}{03KJ}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{iv:correction:P3K.30}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.8}}
For the sphere families and the held-Cox Hopf completions constructed
in \cref{night:P3K.68}, the oriented sphere-gluing homomorphism
of \cref{night:P3F.22} sends the positive physical return $\Phi$ to
\[
 A_M:=\frac{4k_M-\ell_M}{24}\in\mathbb Z,\qquad
 [\Sigma_\Phi]=[A_M]_{28},\qquad
 \mu(\Sigma_\Phi)=A_M/28\pmod{\mathbb Z}.
\]
The global inverse-line map $D(v)(v)=1$, with
$D(cv)=c^{-1}D(v)$, gives
$(k_U,\ell_U,A_U)=-(k_M,\ell_M,A_M)$ on the same oriented quotient.
Its spinor and cap maps identify the physical transfer with
$-\Sigma_{F^{-1}}=\Sigma_F$. Write $\alpha,\beta$ for the two native generators of
\cref{night:P3F.22}. Their characteristic pairs
$(k,\ell)(\alpha)=(1,4)$ and $(k,\ell)(\beta)=(8,8)$ give
$\mu(\lambda(\alpha))=0$ and $\mu(\lambda(\beta))=1/28$.

For the canonical whole-zero reference pages of
\cref{night:P3K.26,night:P3K.28,iv:correction:P3K.32}, use their
source, root caps, signed norm equation and ordinary framing.
Let $h(G)=1/d$ be the marked section height, $aG$ the line point,
and $M_0$ the product of the specified root orders. With
$H=M_0a^2/d$ and $\chi=\chi(\mathcal O_{S_{\rm page}})$, we have
\[
 (k_M,\ell_M)=(3H,24\chi),\quad A_M=H/2-\chi,
 \quad(m_{\rm native},n_{\rm native})=(6\chi,3H-6\chi).
\]
These statements use the fixed reference cusp fan and its full page
comparison. For the coprime $(3K,4L)$ sphere construction,
$K,L>0$, $\gcd(3K,4L)=1$ and
$4Ln_0+3Kn_1=\pm1$, the reference return is zero with the reference
fan, lattice basis and collar maps of \cref{night:P3F.10}.

\end{maintheorem}

\textit{Mechanism.} The explicit inverse-line and quaternionic cap maps fix the sign,
and the page characteristic terms determine the reference return.
\textit{Literature status.} New physical transfer and reference-page formula, using
\cite[Proposition~3.1, p.~10; Theorem~4.9, p.~24; Lemma~6.2, p.~35]{Jin2026}
through the explicit line and cap maps of \cref{night:P3K.68}.

\hypertarget{main-IV-B}{}
\begin{maintheorem}[Primitive generators, the source catalogue and the fixed-edge flop]
\hypertarget{tag-03KK}{}\label{series:IV:B}
\StatementRecord{series:IV:B}{proved}{03KK}{\SeriesRef{iv:correction:P3K.10}, \SeriesRef{iv:correction:P3K.22}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3F.53}, \SeriesRef{night:P3F.21}, \SeriesRef{iv:correction:P3F.25}}
Take a marked primitive generator $G$ on any of the following rational
elliptic source profiles, with $d=1/h(G)$:
\[
\begin{array}{c|l}
d&\text{profiles}\\\hline
8&I_8+4I_1,\ I_8+II+2I_1\\
14&I_7+I_2+3I_1,\ I_7+I_2+II+I_1,\ I_7+III+2I_1\\
20&I_5+I_4+3I_1,\ I_5+I_4+II+I_1\\
30&I_5+I_3+I_2+2I_1,\ I_5+I_3+III+I_1,\ I_5+IV+I_2+I_1.
\end{array}
\]
Use $M=\mathcal O([dG]-[O])$, translation by $-G$, a simple
whole-fibre zero at a chosen $I_1$, the standard vertical-edge cusp
fan, and the ordinary order-one cap of positive norm constructed
in \cref{iv:correction:P3K.22}.
Their primitive positive scalar loops have physical pair $(3d,24)$
and integer $d/2-1$, namely $3,6,9,14$.
For effective additional smooth-site caps, the Mayer--Vietoris
map injects $\bigoplus_i(\mathbb Z/m_i)^2$ into $H_2(Y;\mathbb Z)$;
a sphere member therefore has every $m_i=1$ and the specified total
signed norm $\pm1$.

In particular put $R=t^2+1$, $f=R^2+t$,
$g=R^3+\tfrac32tR+\tfrac38$ in
$y^2=x^3-3fx+2g$, with $G=(R,\sqrt3/2)$.
Its stated OS45 family has primitive class $3$, invariant $3/28$,
and positive finite pullbacks realizing all twenty-eight classes.
The weighted OS47 construction with $M=\mathcal O([7G]-[O])$,
translation by $-2G$ and $\lambda=r^4$ has class $4$
(\cref{night:P3F.21,night:P3F.25}).

For the fixed-edge Cox comparison of these canonical reference
families, the native right integer is $6A_M$, and the directed flop
has class $7A_M$. Thus the four primitive groups give
$21,14,7,14$, and the weighted OS47 example gives zero.
The source catalogue of \cref{iv:correction:P3F.53} has
sixteen profiles, twenty-six source
pairs and thirty-one root branches; its good/good $III^*+II$ branch
has no sphere solution by the displayed determinant equations.
The other thirty branches satisfy those equations, their coprimality
conditions and their full cap maps; their canonical reference integer
is $H/2-\chi$ as in Theorem A.

\end{maintheorem}

\textit{Mechanism.} The page square and Euler characteristic determine the reference
index, and the native Cox commutator adds its right free integer.
\textit{Literature status.} New primitive returns and directed flop values for the
source lattices of \cite[Main Theorem, Nos.~45, 47, 55 and~56, p.~85]{OguisoShioda1991},
using \cite[Theorem~8.6, p.~228; Proposition~8.12, p.~231]{Shioda1990}.

\hypertarget{main-IV-C}{}
\begin{maintheorem}[Scalar returns on every ordered cusp fan]
\hypertarget{tag-03KL}{}\label{series:IV:C}
\StatementRecord{series:IV:C}{proved}{03KL}{\SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.87}, \SeriesRef{night:P3K.91}, \SeriesRef{iv:correction:P3K.36}}
Fix one of the fixed-source, whole-zero $I_1$ sphere families
of \cref{night:P3K.26,night:P3K.28,iv:correction:P3K.32}, with
its Cartier line, source translation, finite characters, full annular
cochain and forward ordinary endpoint. Write $\lambda=r^{M_0}$.
For its positive $r$-loop put $c_{\rm cov}=1$; for its constructed
shorter loop $w=r^b$ put $c_{\rm cov}=b$, using the complete
endpoint of \cref{night:P3K.67}. Set
\[
 J=M_0/c_{\rm cov},\quad \widehat H=H/c_{\rm cov},\quad
 \widehat\chi=\chi/c_{\rm cov}.
\]
Every $T(P)$ has an integer return computed by the terminating
canonical fan word and target-prism algorithm of
\cref{night:P3K.73}. Its vertical value is
\[
 A(T_j)=\widehat H/2-\widehat\chi-Jj(j-1)/2.
\]
At each directed native step the doubled ordinary variation
$F$ and derivative $\Delta$ give the single-loop addition
$(\Delta_i-F_{ii})/4$ before reduction modulo $28$.
All target invariants and additions are integral; $\widehat H$ and
$\widehat\chi$ may be rational.

For the original coprime family the literal shorter parameter is
$w_h=e^{-\pi i c/(KL)}=r^6$ and
$u=\kappa w_h^{2KL}$, with
$(J,\widehat H,\widehat\chi)=(2KL,KL/3,KL/6)$.
At $K=L=1$, the $T_2$ return is $26$, and varying the basis
fan realizes all twenty-eight classes. For the fixed-source
Liu--Rollenske data, the closed parameter is $u=w^2$:
$(J,\widehat H,\widehat\chi)=(2,1,1/2)$ gives reference class zero
and $T_2$ class $26$; \SeriesRef{ii:LR:covering} proves that
one positive $u$-turn has no biholomorphic endpoint identification
for those fixed data.
For the primitive OS45 family, the fans $T_0,T_2$ both have
$S=1$ and have respective returns $3,2$. Thus its return map
$P\mapsto A(T(P))$ does not factor through $P\mapsto S(P)$: the
two fans have equal norm and unequal return.

For the component-supported OS49 source
\[
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\quad G=(t^2,t^2),
\]
use $\mathcal O([G]-[O])$, translation by $-3G$ and the stated
root/collar maps. With one cap $m=3k$, $k>0$, either primitive
norm and any specified character, the shorter parameter is
$w=r^3$, $\lambda=w^k$. Its vertical return is
$-k(j-1)^2$, and its complete fan image is
$\gcd(k,28)\mathbb Z/28$.
For two caps put $m=3k$, $h=6l+1$, $k,l>0$, and use the
full norm vectors $n_A(\gamma-u)+d_A\delta$ and
$n_B\gamma+d_B\delta$, with integral entries.
At finitely many fixed marked smooth discs use the ordinary-to-disc
clutches of \cref{night:P3K.78},
\[
 \Phi_i(x,z_i)=x+\frac{\log z_i}{2\pi i}\Pi(z_i)\ell_i+u_i(z_i).
\]
Here $\Pi$ is the period map, each $\ell_i\in\mathbb Z^4$ is
transported along its marked cut, and $u_i$ includes its full
single-valued Lie and line terms. In the basis $(\gamma,u,w,\delta)$
set $\psi=(1,0,0,0)$ and $\sigma=\sum_i\psi(\ell_i)$.
Impose $D_+=hn_A+mn_B+mh\sigma=\epsilon\in\{1,-1\}$ and put
$\Delta=D_+-2mh\sigma$. Each fibre $X$ has fundamental group
$\mathbb Z/|\Delta|$ and is a sphere exactly on $\sigma=0$.
Its scalar windings admitting holomorphic endpoints are exactly
$\nu kh$, $\nu\in\mathbb Z$. The loop $w=r^3$, $\lambda=w^{kh}$
has the full physical return $\mathcal R_P$ and inverse constructed
in \cref{night:P3K.91}; the winding-$\nu kh$ return has class
$[\mathcal R_P]^\nu$ in $\pi_0\operatorname{Diff}^+(X)$.
On the sphere locus the positive-fan pair is
$(2kh,8k(3l+1))$, the vertical return is $kl-kh(j-1)^2$,
and the full component-line algorithm of
\cref{night:P3K.87,night:P3K.91} computes every basis fan.
The canonical tuple $(3,7,1,-2,0,0)$ has all twenty-eight fan values.

\end{maintheorem}

\textit{Mechanism.} Integral changes of characters carry the full periods through
a finite fan word, and the selected face fixes the unique target-prism solution.
\textit{Literature status.} New ordered-fan return algorithm for the periodic fillings of
\cite[Proposition~2.8, pp.~6--7]{Engel2026}; the reference fixed-set input is
\cite[Proposition~9.24 and Remarks~9.25--9.26, pp.~82--83]{AC26}.

\hypertarget{main-IV-D}{}
\begin{maintheorem}[The marked source loops and their exact parameter degrees]
\hypertarget{tag-03KM}{}\label{series:IV:D}
\StatementRecord{series:IV:D}{proved}{03KM}{\SeriesRef{night:P3K.86}, \SeriesRef{night:P3K.88}, \SeriesRef{night:P3K.90}, \SeriesRef{night:P3K.92}, \SeriesRef{night:P3K.93}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.97}, \SeriesRef{night:P3K.98}}
For the E7 source-zero family
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\quad G=(0,v),\quad q=T-(v^2-2v),
\]
take $(a,b)=(1,2)$ or $(2,1)$, the point line
$\mathcal O([aG]-[O])$, translation by $-bG$, cap order
$m=4p-a+1$, $p\ge1$, either primitive norm, every allowed
finite character and the complete annular reference. On a positive
$v$-loop use $\lambda=v^{km}\lambda_0$, $k\ge0$, with the stated
contracting scalar and endpoint. The terminating algorithm of
\cref{night:P3K.90} computes every basis fan. On $T_j$ put
\[
 \mu_0=2-a+6pk,\qquad
 A_j=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2}
       +k(a-1)(3p-1)-km\binom j2.
\]
Its physical pair is $(\mu_0+6A_j,4\mu_0)$ and return is $A_j$.
Both fixed-scalar branches have initial class zero and all
twenty-eight classes over their explicit basis-fan witnesses.

For the corresponding fixed-scalar positive infinity loop use
\[
 y^2=x^3+(-2+3\epsilon^2)x^2+tx+\epsilon^2(1-\epsilon^2)^2,
 \quad G=(0,\epsilon(1-\epsilon^2)),
\]
and selected height $q_*=t-(1-\epsilon^2)(1-3\epsilon^2)$,
with the full source/root closing of \cref{night:P3K.92}.
Its class on $T(P)$ is
\[
 I_a(P)=1-a-3(a-1)(S(P)-1)
        -\frac{2a+1}{4}(S(P)-1)(S(P)-3)\pmod{28}.
\]
The exact images are
$\{0,6,8,10,14,20,22,24\}$ for $a=1$ and
$\{5,7,9,13,19,21,23,27\}$ for $a=2$.
With $J_{\rm ref}=\operatorname{diag}(-1,1)$, its boundary
relation is $I_a(P)=-Z_a(P)-Z_a(J_{\rm ref}P)-C(P)$, where
$Z_a$ is the fixed-scalar source-zero return and $C$ is the
specified selected-cusp return of \cref{night:P3K.71}.

For the E6 source $E_r$ use either complete progression
$(a,b;m)=(6,1;3l+2)$, $l\ge0$, or $(2,3;3l)$, $l\ge1$,
both primitive norms, and all the same marked cap data.
On the ordered cover
\[
 r=\frac{3-2w^2}{(w^2-3)^2},\qquad
 t_c=\frac{w^2-1}{(w^2-3)^3},\qquad q=t-t_c,
\]
the positive selected-cusp loop near $w=0$ has physical pair
$(-6-18j(j-1),0)$ on $T_j$ and return $-1-3j(j-1)$;
every basis fan is computed by the algorithm of \cref{night:P3K.71} through \cref{night:P3K.98}. This loop has degree four
over $r-1/3=-w^4/[3(w^2-3)^2]$.
For every prescribed fan, the unselected loops near $w^2=3/2$
and the native infinity loops near $w^2=3$ extend over the
specified proper disc families and have return zero. The latter
have degree two over $1/r=(w^2-3)^2/(3-2w^2)$.

\end{maintheorem}

\textit{Mechanism.} The complete root and Cartier maps identify the boundary loops,
and their integral prism systems transport the marked source return.
\textit{Literature status.} New marked source-loop returns and exact parameter degrees
for elliptic quotients constructed as in
\cite[Section~2, pp.~3--8; Remark~8.5, p.~24]{Engel2026}.

\hypertarget{main-IV-E}{}
\begin{maintheorem}[The E6 order-three loops with sixteen fan values]
\hypertarget{tag-03KN}{}\label{series:IV:E}
\StatementRecord{series:IV:E}{proved}{03KN}{\SeriesRef{night:P3K.99}, \SeriesRef{night:P3K.100}, \SeriesRef{night:P3K.103}, \SeriesRef{night:P3K.107}}
Put $s=1/4-r$ in the marked E6 source $E_r$. Choose
$\rho^2=1-3r$ with $\rho$ near $1/2$ and
\[
 t_+(s)=\frac{1-3\rho^2+2\rho^3}{27},\quad
 t_+(0)=1/54,\quad q=t-t_+(s),\quad
 P_{\rm sel}(0)=e^{-2\pi i/3}.
\]
Use one positive original $s$-circle with its identity source
closing, the prescribed scalar root and the full annular reference.
For $M_6$ and translation by $-G$, use every reduced cap
$m=3l+2$, $l\ge0$; for $M_2$ and the three chronological
translations by $-G$, use every good cap $m=3l$, $l\ge1$.
Both primitive norm signs and all allowed finite characters have
the stated scope. In the $M_2$ family of \cref{night:P3K.107}, the Hom section is
\label{layout:IV:1}
\[
\begin{gathered}
f_2=\frac{y-t-x/2}{x-s},\quad T(p)=p-G,\qquad
 \\
B_{2,3}(p)=f_2(p)f_2(T^3p)f_2(Tp)^2f_2(T^2p)^2,
 \quad B_{\rm sel}=qB_{2,3}/t^3.
\end{gathered}
\]
The $M_6$ family preserves its full Miller section
$B_{\rm sel}=qB_6/t^3$ from \cref{night:P3K.99}.

On the initial fan and every $T_j$, the two families have respectively
\[
\begin{array}{c|c|c|c}
 & (k_M,\ell_M)&(m_{\rm native},n_{\rm native})&A_M\\\hline
M_6&(-27,-12)&(-3,-24)&-4\\
M_2&(-3,-12)&(-3,0)&0.
\end{array}
\]
On any basis fan their integer returns are
\[
 A_6(P)=-4+\frac32(S(P)-1)-\frac{27}{8}(S(P)^2-1),\qquad
 A_2(P)=-\frac38(S(P)-1)(S(P)-3).
\]
Each has the exact image
$\{0,3,4,5,7,10,11,12,14,17,18,19,21,24,25,26\}$ modulo $28$.
The cap comparisons preserve $k_M$ and $\ell_M$ separately and
carry the full native fan maps and endpoint data.

\end{maintheorem}

\textit{Mechanism.} The complete point-line and moving-cap comparison determines
the reference pair, and the two directed prism identities telescope to the norm polynomials.
\textit{Literature status.} New characteristic pairs and sixteen-element fan images
for the marked elliptic quotients of
\cite[Remark~8.5, p.~24]{Engel2026}, evaluated by the transfer in Theorem~A.

\hypertarget{main-IV-F}{}
\begin{maintheorem}[The E6 selected-infinity loops and all odd residues]
\hypertarget{tag-03KO}{}\label{series:IV:F}
\StatementRecord{series:IV:F}{proved}{03KO}{\SeriesRef{night:P3K.101}, \SeriesRef{night:P3K.102}, \SeriesRef{night:P3K.104}, \SeriesRef{night:P3K.105}}
On the original E6 source $E_r$ use the full marked parameter
\[
 \epsilon=w^{-1},\quad d=1-3\epsilon^2,\qquad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{d^2},\quad
 t_{
 \rm selected}=\frac{\epsilon^4(1-\epsilon^2)}{d^3}.
\]
Traverse one positive full $\epsilon$-circle, using the
original selected height, physical line, scalar root, finite
character and full source/root closing. Use either
$(M_a,b;m)=(M_6,1;3l+2)$, $l\ge0$, or
$(M_2,3;3l)$, $l\ge1$, with either primitive norm and every
allowed annular reference. Each cap uses the common strict
contraction range with its quadratic or cubic reference.
The initial physical pair and native pair are
\[
 (k_M,\ell_M)=(-4,8),\qquad(m_{\rm native},n_{\rm native})=(2,-6).
\]
On every signed vertical fan they are
\[
 (k_{M,j},\ell_{M,j})=(-4-12j(j-1),8),\qquad
 (m_j,n_j)=(2,-6-12j(j-1)),
\]
and the return is $-1-2j(j-1)$.
Let $\mathscr C(P)$ be the full integer path sum of
\cref{night:P3K.71} on the same canonical fan, before reduction
modulo $28$. For every basis fan the return is
\[
 \left[\frac23\bigl(\mathscr C(P)+1\bigr)-S(P)\right]_{28}.
\]
The full affine morphism of the two prism systems proves that
$\tfrac23(\mathscr C(P)+1)$ is even integral. The exact fan image
is all fourteen odd residues in $\mathbb Z/28$. The map to the
original $r$ disc has local degree two; the theorem preserves the
stated full $\epsilon$ endpoint.

\end{maintheorem}

\textit{Mechanism.} The complete moving-cap calculation fixes the physical pair,
and an explicit affine morphism of integral prism systems transports every fan.
\textit{Literature status.} New selected-infinity pairs, cap comparisons and odd-residue
fan image, using \cite[Remark~8.5, p.~24]{Engel2026} and
\cite[Theorem~4.9, p.~24; Lemma~6.2, p.~35]{Jin2026}.

\hypertarget{main-IV-G}{}
\begin{maintheorem}[The selected-I3 loop realizes every class for every reduced cap]
\hypertarget{tag-03KP}{}\label{series:IV:G}
\StatementRecord{series:IV:G}{proved}{03KP}{\SeriesRef{night:P3K.106}, \SeriesRef{night:P3K.108}, \SeriesRef{iv:i3_all_reduced_caps}}
On $E_r$ put $s=1/4-r$, use $M_6=\mathcal O([6G]-[O])$
and translation by $-G$, and select the node tending to $t=0$:
\[
 t_c(s)=\frac{1-36s-(1+12s)^{3/2}}{108},\qquad q=t-t_c(s),
\]
where the square root has value one at zero. Use the unit-$+1$
Tate marking of \cref{night:P3K.106}, one positive original
$s$-circle and identity source closing. For every reduced cap
$m=3l+2$, $l\ge0$, every primitive norm $n=\pm1$, each allowed
finite character and its entire prescribed annular reference, fix
the original scalar in the common strict contraction range with
the quadratic norm-one reference.

The cap comparison of \cref{iv:i3_all_reduced_caps} preserves
both physical characteristic
integers separately and every native selected-fan map. The initial
pair and fixed-$C_0$ native pair are $(47,-4)$ and $(-1,48)$.
On each signed vertical fan $T_j$ they are
\[
\begin{aligned}
 (k_j,\ell_j)&=(47-2j^3+18j^2-52j,-4),\\
 (m_j,n_j)&=(-1,48-2j^3+18j^2-52j),
\end{aligned}
\]
and the integer return is
\[
 A_j=8-\frac{j(j^2-9j+26)}3.
\]
For every basis fan the complete integer algorithm of
\cref{night:P3K.106} computes the return. Its twenty-eight
witness words, each from $T_0$ with at most seven native flops,
realize every element of $\Theta_7$ for each cap, norm and
reference in this scope. The word $C_0,C_1$ reaches
$P=\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)$
with additions $48,300$, hence integer $356$ and class $20$.
The full source and point-line reflection
$(Z,V)\mapsto(Z^{-1},P_{\rm T}^6V)$, followed by its target period
to $(Q/Z,V)$, carries the other selected branch and corresponding
fan. It sends the signed vertical value to $A_{1-j}$.

\end{maintheorem}

\textit{Mechanism.} The complete fixed-stratum and moving-cap calculation gives
$(47,-4)$, and proper relative cap products carry both integers and all native fan witnesses.
\textit{Literature status.} New selected-$I_3$ pair and surjectivity for every stated
reduced cap, using \cite[Remark~8.5, p.~24]{Engel2026} and
\cite[Theorem~4.9, p.~24; Lemma~6.2, p.~35]{Jin2026}.

\paragraph{Further results.}
\begin{itemize}[leftmargin=*]
\item \cref{night:P3F.24} identifies the oriented mapping torus with
$(S^1\times S^6)\#\Sigma_\Phi$ and determines its two spin invariants.
\item \cref{maps:src:B.6.1} gives the kernel, image and every fibre
of the degree-six covering homomorphism on $\Theta_7$.
\item \cref{night:P3F.42} computes the orbit homology and fundamental
group for its six cap sectors and identifies the primitive sphere members.
\item \cref{night:P3K.70} constructs an OS45 fan reached by two
directed flops, with successive return classes $3,21,11$.
\item \cref{rem:IV:parameter-covers} gives the positive-cover
classes for the scalar and source loops of Theorems A--G.
\end{itemize}

\subsection{The proofs in outline}

\hypertarget{outline-IV-A}{}
\subsubsection*{Theorem A: The physical transfer and the reference return}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-A-1}{} The regular-binding page has the specified elliptic section
and normal line. In the $(3,4)$ reference case its relative values
are $p_{\rm rel}=-24$ and $s_\delta=-2$; the coprime page preserves
the same reference fan and collar marking.
\cref{push:src:C.3.24}, \cref{night:P3F.17}.

\item\hypertarget{step-IV-A-2}{} The spin-c surgery coboundary gives
$\mu(\lambda(f))=(4k-\ell)/672$. Its signed boundary identification
and the coordinate $(8,8)$ therefore give $+1/28$ for the specified
generator.
\cref{night:P3F.22}.

\item\hypertarget{step-IV-A-3}{} The nonzero-vector inverse map satisfies $D(cv)=c^{-1}D(v)$.
The positive spinor and quaternionic cap comparison carry the
physical circle to this dual circle and prove $x_U=-x_M$ while
preserving the quotient orientation.
\cref{night:P3K.68}.

\item\hypertarget{step-IV-A-4}{} The ordered Hopf pieces give
$\lambda_M(F)=-\Sigma_{F^{-1}}$ and
$\lambda_U(F)=\Sigma_{F^{-1}}$. Cancelling the opposite product
collars identifies $\Sigma_{F^{-1}}=-\Sigma_F$, which fixes the
physical return and its two odd characteristic pairings.
\cref{night:P3K.68}.

\item\hypertarget{step-IV-A-5}{} Substitute the reference-page values into
$(p_{\rm rel}-12s_\delta)/24$. Equivalently transport the page pair
to $(3H,24\chi)$, giving $H/2-\chi$. The stated coprime reference
families have cancellation in this exact marking.
\cref{night:P3K.69}, \cref{iv:correction:P3K.30}, \cref{night:P3K.7}, \cref{night:P3K.8}.

\end{enumerate}

\hypertarget{outline-IV-B}{}
\subsubsection*{Theorem B: Primitive generators, the source catalogue and the fixed-edge flop}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-B-1}{} The source section and its line lift have page-line square
$-d$ and intersection $(dG)\cdot O=(d-2)/2$. Their full finite,
cusp and ordinary cap maps construct the ten sphere profiles in
the stated reference fan.
\cref{iv:correction:P3K.22}.

\item\hypertarget{step-IV-B-2}{} The degree-two Mayer--Vietoris sequence contains the
injective term $\bigoplus_i(\mathbb Z/m_i)^2$. Vanishing of the
sphere's $H_2$ forces $m_i=1$; the same gluing matrices give the
signed norm condition.
\cref{iv:correction:P3K.22}.

\item\hypertarget{step-IV-B-3}{} Theorem A with $H=d,\chi=1$ gives $(3d,24)$ and $d/2-1$.
For the explicit OS45 equation the value is $3$; a
positive degree-$N$ parameter pullback composes the return $N$ times,
giving $3N$ and hence every residue.
\cref{iv:correction:P3K.10}, \cref{iv:correction:P3K.22}.

\item\hypertarget{step-IV-B-4}{} The weighted OS47 local filling uses the integral rank-two
specialization map and its Cartier cross class. Its page has
$s_\delta=-14,p_{\rm rel}=-72$, so the physical index is
$(-72+168)/24=4$.
\cref{iv:rank_two_specialization}, \cref{night:P3F.21}, \cref{iv:correction:P3F.25}.

\item\hypertarget{step-IV-B-5}{} The native relative flop, with its exterior reset, acts by
$(m,n,A)\mapsto(m+2n,-n,A+n)$. In the reference framing
$n=3H-6\chi=6A$, so the directed central value is $7A$.
\cref{iv:correction:P3K.23}, \cref{night:P3K.68}.

\item\hypertarget{step-IV-B-6}{} The source-pair and root tables give the thirty-one
branches and their determinant tests. Substitution of each page's
$H$ and $\chi$ gives its physical entry; the explicit
mapping-torus criterion detects each nonzero return with its two
spin structures.
\cref{iv:correction:P3F.53}, \cref{night:P3F.24}.

\end{enumerate}

\hypertarget{outline-IV-C}{}
\subsubsection*{Theorem C: Scalar returns on every ordered cusp fan}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-C-1}{} The literal character maps identify every lattice-basis fan
with a unique signed vertical seed followed by a finite word in
$Q_0=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$
and $Q_1=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)$.
Integer subtraction decreases the positive pair of first-row entries,
so this algorithm terminates.
\cref{night:P3F.35}, \cref{night:P3K.71}.

\item\hypertarget{step-IV-C-2}{} The full vertical maps $Z_j=Z$, $V_j=Z^{-j}V$,
$h_j=hB^j$, $B_j=B$, together with their endpoint maps, give
$A(T_j)=\widehat H/2-\widehat\chi-Jj(j-1)/2$. The shorter
family is constructed before its characteristic integrals are
pulled back by the positive covering.
\cref{night:P3K.64}, \cref{night:P3K.67}, \cref{night:P3K.72}.

\item\hypertarget{step-IV-C-3}{} At a nonvertical target, the two integral prism equations and
$F'_{22}=F_{ii}$, $\Delta'_2=2F_{ii}-\Delta_i$ have a unique
rational solution. The transported target family supplies
integral classes with those values. The native reset adds
$(\Delta_i-F_{ii})/4$ in the free relative group.
\cref{night:P3K.73}.

\item\hypertarget{step-IV-C-4}{} The exact original and Liu--Rollenske endpoint morphisms give
the stated shorter parameters and their inputs. At $T_2$ their
$J=2$ loops subtract two. The original twenty-eight explicit fan
words and the OS45 pair of fans give the surjectivity and the
norm-polynomial counterexample.
\cref{iv:correction:P3K.31}, \cref{iv:correction:P3K.33}, \cref{iv:correction:P3K.36}, \cref{night:P3K.74}.

\item\hypertarget{step-IV-C-5}{} The one-cap OS49 period matrix and both outer Cox maps give
positive class zero and negative class $-k$ on its shorter
loop. Its target-prism recurrence has seed $-k(j-1)^2$; the
explicit witnesses and linearity in $k$ give the stated subgroup.
\cref{night:P3K.65}, \cref{night:P3K.76}, \cref{night:P3K.77}.

\item\hypertarget{step-IV-C-6}{} In the full two-cap sector
$D_+=hn_A+mn_B+mh\sigma=\pm1$, the integral attachment maps
give $\Delta=D_+-2mh\sigma$ and $\pi_1=\mathbb Z/|\Delta|$.
The root, cusp and parameter maps give minimum winding $kh$
and every positive or negative return on each member.
The sphere locus is $\sigma=0$. Its degree-three descent has
positive pair $(2kh,8k(3l+1))$ and integer $kl$; the complete
component-line fan maps transport this seed.
\cref{night:P3K.84}, \cref{night:P3K.85}, \cref{night:P3K.87}, \cref{night:P3K.91}.

\item\hypertarget{step-IV-C-7}{} For the specified fixed-source marked cap-data variations,
the full family morphism satisfies
$F_0\Phi_XF_0^{-1}=A^{-1}\Phi_Y$, where $A$ is the extending
physical action with a path to the identity. Thus a winding-$N$
iterate has $N$ times the stated return, and the specified
fixed-scalar loops have zero return.
\cref{iv:correction:P3K.41}, \cref{iv:correction:P3K.43}, \cref{iv:correction:P3K.44}.

\end{enumerate}

\hypertarget{outline-IV-D}{}
\subsubsection*{Theorem D: The marked source loops and their exact parameter degrees}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-D-1}{} The complete source-zero normal clutch is zero in the fixed
scalar case. Its initial physical pairs are $(1,4)$ and
$(0,0)$, so both initial returns are zero. Full Cartier and cap
maps give the signed vertical polynomial and its scalar contribution.
\cref{night:P3K.86}, \cref{night:P3K.89}, \cref{night:P3K.90}.

\item\hypertarget{step-IV-D-2}{} The two fan generators carry the whole source-zero
period matrix, variation and derivative data. The target-prism
algorithm reaches every basis fan, and the two complete witness
tables realize all twenty-eight fixed-scalar residues.
\cref{night:P3K.88}, \cref{night:P3K.90}.

\item\hypertarget{step-IV-D-3}{} The branch reflection and infinity rescaling retain the root
endpoint and its inverse scalar path. Their exact four-boundary
groupoid gives $I_a(P)=-Z_a(P)-Z_a(J_{\rm ref}P)-C(P)$.
\cref{night:P3K.92}.

\item\hypertarget{step-IV-D-4}{} Adding the two reflected source-zero prism systems and twice
the selected-cusp system gives winding $-8I$. The unique solution
and its seed yield the displayed polynomial. Primitivity
makes $S(P)$ odd, and finite residue reduction with explicit
B\'ezout fan witnesses gives both eight-element images.
\cref{night:P3K.93}.

\item\hypertarget{step-IV-D-5}{} The E6 source, point-line, theta and finite-root maps on the
ordered $w$ cover identify its selected-cusp normal and cap systems
with the stated selected-cusp algorithm. The complete vertical pair
is $(-6-18j(j-1),0)$, and the explicit source-coordinate map has
local degree four.
\cref{night:P3K.95}, \cref{night:P3K.98}.

\item\hypertarget{step-IV-D-6}{} The full cap progressions extend across the unselected
$r=0$ collision and each native infinity point. Proper disc
families with identity closing give zero returns; the written
maps to the original $r$ coordinate retain the exact local degrees.
\cref{night:P3K.94}, \cref{night:P3K.96}, \cref{night:P3K.97}.

\end{enumerate}

\hypertarget{outline-IV-E}{}
\subsubsection*{Theorem E: The E6 order-three loops with sixteen fan values}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-E-1}{} The exact original selected height, Miller divisors and
point-to-theta coefficients determine the entire source-line
suspension. The $M_2$ map is the stated six-factor chronological
product, including its derivative coefficient.
\cref{night:P3K.99}, \cref{night:P3K.107}.

\item\hypertarget{step-IV-E-2}{} For $M_6$ the compact fixed strata contribute $(-45,120)$
and the four closed lower doubles contribute $(72,-108)$.
The inner total is $(27,12)$; the interval reversal and
physical Hopf maps give $(-27,-12)$.
\cref{night:P3K.99}.

\item\hypertarget{step-IV-E-3}{} For $M_2$ the closed generic and compact corner strata contribute
$(-3,24)$, and the six lower/reference doubles contribute $(6,-12)$. The
order-three cube frame is essential in this calculation.
The oriented interval reversal gives $(-3,-12)$.
\cref{night:P3K.107}.

\item\hypertarget{step-IV-E-4}{} The full cap root, finite character and reference-relative
annular maps extend over the source disc. Their proper relative
products match the prescribed ordinary boundary. On each
five-dimensional quotient body the two pulled-back degree-six
forms vanish, so both characteristic integrals agree separately
throughout the stated cap progressions.
\cref{night:P3K.103}, \cref{night:P3K.107}.

\item\hypertarget{step-IV-E-5}{} The native products give respectively $(-3,-24)$ and
$(-3,0)$, with the same values on each vertical fan. Every
directed ruling carries the free coordinates and central value by
$(m,n,A)\mapsto(m+2n,-n,A+n)$. Its full coefficient and
target-prism identities telescope to the two displayed polynomials.
\cref{night:P3K.100}, \cref{night:P3K.107}.

\item\hypertarget{step-IV-E-6}{} Primitivity makes $S(P)$ odd, which proves integrality of
both polynomials. Reduction modulo $112$ bounds their possible
residues, and the complete determinant-one basis witnesses attain
all sixteen listed values.
\cref{night:P3K.100}, \cref{night:P3K.107}.

\end{enumerate}

\hypertarget{outline-IV-F}{}
\subsubsection*{Theorem F: The E6 selected-infinity loops and all odd residues}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-F-1}{} The full original-source coordinate map is
$(x_o,y_o,t_o)=(\epsilon^2d^{-2}x,\epsilon^3d^{-3}y,
\epsilon^4d^{-3}t)$, hence
$q_o=\epsilon^4d^{-3}q_e$. The point-line, Miller, root and
annular maps retain every factor in this equality.
\cref{night:P3K.101}.

\item\hypertarget{step-IV-F-2}{} The compact fixed strata contribute $(0,18)$ in the
calculated hyperplane-line convention. The moving-cap
bordism gives $c_1(E_c)=0$, $c_2(E_c)=-4$ and
$p_1(TF_c)=-6$, hence moving pair $(-4,-10)$.
The explicit dual-line and boundary arrows yield physical total
$(-4,8)$ and index $-1$.
\cref{night:P3K.101}.

\item\hypertarget{step-IV-F-3}{} The literal vertical line comparison and its complete
Euler collar give $(-4-12j(j-1),8)$. The full tangent derivative
preserves the second integer, and the native product gives
$(2,-6-12j(j-1))$.
\cref{night:P3K.102}.

\item\hypertarget{step-IV-F-4}{} On nonvertical canonical fans, the full systems satisfy
$V_\infty=\tfrac43V_6$ and
$\delta_{\infty,i}-\tfrac43\delta_{6,i}=8D/w_i$,
where $w=(x,y,-x-y)$ and $D=w_0w_1w_2$.
Both directed generators preserve this exact affine relation,
which gives the displayed integer path sum.
\cref{night:P3K.102}.

\item\hypertarget{step-IV-F-5}{} The higher reduced roots and the good-cap quotient graphs
retain the original point-line sections, the two Cartier
corrections and the chronological norm maps. Their signed
primitive lifts satisfy $A^m=B^n$ and $(A^n)^m=B$.
A weighted norm gives the compact strict quotient.
\cref{night:P3K.104}, \cref{night:P3K.105}.

\item\hypertarget{step-IV-F-6}{} Relative products with the prescribed common boundary make
both degree-six characteristic forms pullbacks from a
five-dimensional body. Matching exterior and collar connections
preserves the two integers separately and carries every native
fan map throughout both cap progressions.
\cref{night:P3K.104}, \cref{night:P3K.105}.

\item\hypertarget{step-IV-F-7}{} The integral affine relation makes its first term even,
and $S(P)$ is odd for a primitive pair. The fourteen complete
fan words in the reference calculation attain every odd residue;
the cap morphisms carry the same words and values.
\cref{night:P3K.102}, \cref{night:P3K.104}, \cref{night:P3K.105}.

\end{enumerate}

\hypertarget{outline-IV-G}{}
\subsubsection*{Theorem G: The selected-I3 loop realizes every class for every reduced cap}
\begin{enumerate}[label=\arabic*.,leftmargin=*]

\item\hypertarget{step-IV-G-1}{} The exact selected-height map identifies the original
source with the unit-$+1$ Tate marking. Its full point-to-tensor
Cartier maps and common fan refinements retain the physical line,
finite-root character and all period units.
\cref{night:P3K.106}.

\item\hypertarget{step-IV-G-2}{} The compact fixed strata contribute $(-63,453)$; the four
closed lower doubles contribute $(72,-348)$. The moving
cap has $c_1^2=-75$, $c_2(E_c)=-19$, $c_2(E_r)=0$ and relative
pair $(-56,-101)$. Their inner sum is $(-47,4)$.
\cref{night:P3K.106}.

\item\hypertarget{step-IV-G-3}{} The full parameter-square comparison and the physical
inverse-clutch map turn that inner pair into $(47,-4)$ for the
original fixed-scalar source loop. The exact vertical height
inverse, line tensor and outward Euler collar give
$\Delta(k,\ell)=(-2j^3+18j^2-52j,0)$.
\cref{night:P3K.106}, \cref{night:P3K.68}.

\item\hypertarget{step-IV-G-4}{} For $m=3l+2$ the original root map gives
$Y^2=X^3+rz^{2l+2}X^2+z^{l+2}X+z^2$ and its full $UV=X^3$
resolution. The normalized graph of $(\tau',z^{2l+1})$ carries
the two separate Cartier generators through coincidence.
The complete selected-height ratio has an analytic deck-invariant
$m$-th root, retaining all norm and reference coefficients.
\cref{night:P3K.108}.

\item\hypertarget{step-IV-G-5}{} The exact sector maps give $A^m=B^n$ and
$(A^n)^m=B$. The weighted norm constructs the proper cap quotient.
The signed meridian map has the literal comparison
$\left(\begin{smallmatrix}m&1\\n&0\end{smallmatrix}\right)
\left(\begin{smallmatrix}n&0\\2-mn&1\end{smallmatrix}\right)
=\left(\begin{smallmatrix}2&1\\1&0\end{smallmatrix}\right)$.
Relative products match the same original ordinary boundary.
\cref{night:P3K.108}.

\item\hypertarget{step-IV-G-6}{} On the product of each five-dimensional physical quotient
body with the source circle, the pulled-back forms $x^3$ and
$p_1x$ vanish separately. The complete collar line and tangent
maps match their connections and transgressions to the identical
exterior. Thus both completed characteristic integers agree
with the quadratic reference.
\cref{night:P3K.108}.

\item\hypertarget{step-IV-G-7}{} The selected tube and every full Cox/reset map remain the
same. Solving the target-prism system and adding
$(\delta_i-V_{ii})/4$ therefore carries the entire integer
algorithm and all twenty-eight witnesses to every cap.
The literal source reflection carries the second branch with
its full point-line factor and corresponding fan.
\cref{night:P3K.106}, \cref{night:P3K.108}.

\end{enumerate}

\subsection{Known and new}
\begin{center}\small
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule Theorem & Status and inputs\\\midrule
A & New physical transfer and page formula; spin bordism and native generators:
\cite[Proposition~3.1, p.~10; Lemmas~4.4 and~4.8, pp.~16, 23; Theorem~4.9, p.~24; Lemma~6.2, p.~35]{Jin2026}.\\
B & New primitive and flop values; source lattices:
\cite[Main Theorem, p.~85]{OguisoShioda1991}; height and base change:
\cite[Theorem~8.6, p.~228; Proposition~8.12, p.~231]{Shioda1990}.\\
C & New fan-return algorithm; periodic fillings:
\cite[Proposition~2.8, pp.~6--7]{Engel2026}; reference fixed sets:
\cite[Proposition~9.24 and Remarks~9.25--9.26, pp.~82--83]{AC26}.\\
D & New source-loop returns and degrees; quotient construction:
\cite[Section~2, pp.~3--8; Remark~8.5, p.~24]{Engel2026}.\\
E & New source pairs, cap comparisons and sixteen-element fan images;
construction input: \cite[Remark~8.5, p.~24]{Engel2026}; transfer: Theorem~A.\\
F & New selected-infinity pair and odd-residue fan image;
construction input: \cite[Remark~8.5, p.~24]{Engel2026}; transfer: Theorem~A.\\
G & New selected-$I_3$ pair and surjectivity for every stated cap;
construction input: \cite[Remark~8.5, p.~24]{Engel2026}; transfer: Theorem~A.\\
\bottomrule
\end{tabularx}\end{center}
\subsection{Methodology}
This text is AI-authored. GPT-5.6 Sol (OpenAI), in Codex at reasoning
effort ultra, produced the working edition during
24 August--9 September 2026. GPT-6 Astra (OpenAI), in ChatGPT Pro
mode, carried out research on 12--16 November, independent
re-derivation on 16--18 November, writing on 16--20 November,
and publication revisions on 20--30 November 2026.
From 30 November 2026, GPT-6 Astra (OpenAI), in ChatGPT Pro mode,
continued the publication revision.
The revision compared the current proofs and their suppliers and
recomputed the specified exact calculations.
Claude Fable 5.2 (Anthropic), at effort high and at effort max, and
Claude Opus 5.5 (Anthropic), at effort max, performed readings,
source comparisons and recomputations during 12--20 November.
Claude Opus 5.5, at effort max, also revised Paper V's abstract and
introduction on 20 November, read all of Paper I on 21--22 November,
all of Paper II on 24 November and all of Paper III on 25--26 November,
and checked successive revisions during 23--26 November. Its
publication changes to Papers I and V, and its later findings, were
included in the source and reference comparisons.

The models worked from the same marked source, line, cap and
parameter data. Checks comprise independent derivations written
before the corresponding proof was opened, complete comparisons
with the printed arguments, independent re-proofs, exact and
interval computations, and comparisons with the cited original
sources. The supervising model read each independent derivation
before releasing its target proof during the final Paper IV checks.
Rewritten proofs were compared in full with their predecessors;
their retained claims and corrected steps are recorded separately.
Each recorded check states its scope and outcome. A withdrawn check
remains documented at its actual scope; an attribution correction retains
any surviving association.

The records associate 2,485 entries with the current statements of this
paper: 772 examinations of proof steps, 11 independent re-derivations,
368 computations or formal certificates, 1,206 readings of proofs and
applications, 61 uses of background results without a fault found, and
67 refutation records associated with their corrected statements.
These totals count recorded links between a check and a statement;
one calculation applied to several statements can contribute several
links. Each outcome states the part examined and prior proof exposure.
The finite selected-$I_3$ atlas of \cref{night:P3K.106}, used in
\cref{night:P3K.108}, was recomputed with its original programs.
The rerun includes the common and end refinements, fixed curves and
surfaces, lower and moving components, and the integer fan algorithms.
Every mathematical entry of the available earlier output records was
reproduced. The source-coordinate, full-unit conormal and finite-word
comparisons retain their separately recorded scopes.

For \cref{night:P3K.99,night:P3K.101,night:P3K.107}, we also reproduced the
reconstructions from the displayed cone and coefficient inputs.
Their earlier chronological output records retain their original
checking scope. The local upper refinements, coefficient maps,
eleven-chart moving model and twelve minimal lower stars are proved in
\cref{iv:k111:local_auxiliary_data}. Its exceptional-frequency sums
use the printed frequencies. The original ordered global arrays and
attachments remain the reconstruction problem
\cref{iv:open:K111:original_auxiliary_arrays}.

No human has checked the mathematics.

We dedicate our text to the public domain under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.
The \href{\SsixPublishRecords}{records page} gives the derivations,
checks, computational programs and the information for each
statement. The repository commit is
\texttt{\SsixRepositoryCommit}.
\subsection{How the paper is organized}
The body gives the marked constructions, their integral and holomorphic
comparison maps, and the consequences grouped in Theorems A, B, C, D, E, F and G.
The final part states each remaining question with its established
reduction. In the diagram an arrow records reuse of the particular
body argument identified below; a theorem group can contain several
arguments with different inputs. Each outline step links to its complete body statement.
\begin{figure}[htbp]\centering
\begin{tikzpicture}[>=stealth,every node/.style={font=\small}]
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TA) at (0,0) {\hyperlink{main-IV-A}{Theorem A}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TB) at (-3.6,-1.3) {\hyperlink{main-IV-B}{Theorem B}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TC) at (0,-1.3) {\hyperlink{main-IV-C}{Theorem C}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TD) at (3.6,-1.3) {\hyperlink{main-IV-D}{Theorem D}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TE) at (1.8,-2.6) {\hyperlink{main-IV-E}{Theorem E}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TF) at (5.4,-2.6) {\hyperlink{main-IV-F}{Theorem F}};
\node[draw,rounded corners,minimum width=2.2cm,minimum height=.65cm] (TG) at (3.6,-3.9) {\hyperlink{main-IV-G}{Theorem G}};
\draw[->,semithick] (TA) to (TB);
\draw[->,semithick] (TA) to (TC);
\draw[->,semithick] (TA) to (TD);
\draw[->,semithick] (TD) to (TE);
\draw[->,semithick] (TD) to (TF);
\draw[->,semithick] (TE) to (TG);
\draw[->,semithick] (TF) to (TG);
\end{tikzpicture}
\caption{Reuse of the indicated body arguments among the main theorem groups.}
\par\medskip
\begingroup\small
\begin{tabularx}{\textwidth}{@{}p{.10\textwidth}X@{}}
\toprule Arrow & Supplying and receiving arguments\\\midrule
$A\to B$ & \SeriesRef{night:P3K.68} $\longrightarrow$ \SeriesRef{iv:correction:P3K.10}. The full reciprocal line and paired-cap maps carry the computed $A_U=-3$ to $A_M=d/2-1=3$ at $d=8$ and give the oriented primitive return.\\
$A\to C$ & \SeriesRef{night:P3K.68} $\longrightarrow$ \SeriesRef{night:P3K.73}. The physical Hopf transfer converts the cover characteristic pair to the one-loop integer.\\
$A\to D$ & \SeriesRef{night:P3K.68} $\longrightarrow$ \SeriesRef{night:P3K.86}. The physical normal-line comparison is composed with the displayed positive-cap spinor map.\\
$D\to E$ & \SeriesRef{night:P3K.96} $\longrightarrow$ \SeriesRef{night:P3K.99}. The good-root and annular maps enter the source-line suspension.\\
$D\to F$ & \SeriesRef{night:P3K.96} $\longrightarrow$ \SeriesRef{night:P3K.101}. The reference orbit and finite-cap comparisons retain the root characters in the infinity construction.\\
$E\to G$ & \SeriesRef{night:P3K.103} $\longrightarrow$ \SeriesRef{night:P3K.108}. The translation, inverse-chord and identity-component maps give the analytic cap coefficients.\\
$F\to G$ & \SeriesRef{night:P3K.104} $\longrightarrow$ \SeriesRef{night:P3K.108}. The full signed meridian arrows retain the ordinary generators and determinant sign.\\
\bottomrule\end{tabularx}\endgroup\end{figure}

\clearpage
\input{S6_series_IV_part1}

\input{S6_series_IV_part2}
\input{S6_series_IV_part3}

\end{document}

%% file: S6_series_IV_labels.tex
\providecommand\hyper@newdestlabel[2]{}
\providecommand\HyField@AuxAddToFields[1]{}
\providecommand\HyField@AuxAddToCoFields[2]{}
\newlabel{sec:results}{{1}{6}{Results and their proofs in outline}{section.1}{}}
\newlabel{sec:results@cref}{{[section][1][]1}{[1][6][]6}{}{}{}}
\newlabel{series:IV:main-theorems}{{1.2}{6}{The main theorems}{subsection.1.2}{}}
\newlabel{series:IV:main-theorems@cref}{{[subsection][2][1]1.2}{[1][6][]6}{}{}{}}
\newlabel{def:IV:marked-return-data}{{1.1}{6}{Marked returns, physical lines and cusp fans}{definition.1.1}{}}
\newlabel{def:IV:marked-return-data@cref}{{[definition][1][1]1.1}{[1][6][]6}{}{}{}}
\newlabel{series:IV:A}{{A}{6}{The physical transfer and the reference return}{maintheorem.1}{}}
\newlabel{series:IV:A@cref}{{[maintheorem][1][]A}{[1][6][]6}{}{}{}}
\newlabel{series:IV:B}{{B}{7}{Primitive generators, the source catalogue and the fixed-edge flop}{maintheorem.2}{}}
\newlabel{series:IV:B@cref}{{[maintheorem][2][]B}{[1][7][]7}{}{}{}}
\newlabel{series:IV:C}{{C}{7}{Scalar returns on every ordered cusp fan}{maintheorem.3}{}}
\newlabel{series:IV:C@cref}{{[maintheorem][3][]C}{[1][7][]7}{}{}{}}
\newlabel{series:IV:D}{{D}{8}{The marked source loops and their exact parameter degrees}{maintheorem.4}{}}
\newlabel{series:IV:D@cref}{{[maintheorem][4][]D}{[1][8][]8}{}{}{}}
\newlabel{series:IV:E}{{E}{9}{The E6 order-three loops with sixteen fan values}{maintheorem.5}{}}
\newlabel{series:IV:E@cref}{{[maintheorem][5][]E}{[1][9][]9}{}{}{}}
\newlabel{layout:IV:1}{{E}{9}{The E6 order-three loops with sixteen fan values}{maintheorem.5}{}}
\newlabel{layout:IV:1@cref}{{[maintheorem][5][]E}{[1][9][]9}{}{}{}}
\newlabel{series:IV:F}{{F}{10}{The E6 selected-infinity loops and all odd residues}{maintheorem.6}{}}
\newlabel{series:IV:F@cref}{{[maintheorem][6][]F}{[1][10][]10}{}{}{}}
\newlabel{series:IV:G}{{G}{10}{The selected-I3 loop realizes every class for every reduced cap}{maintheorem.7}{}}
\newlabel{series:IV:G@cref}{{[maintheorem][7][]G}{[1][10][]10}{}{}{}}
\newlabel{fam:src:E.2.2}{{2.1}{18}{The positive parameter return and its sphere class}{proposition.2.1}{}}
\newlabel{fam:src:E.2.2@cref}{{[proposition][1][2]2.1}{[1][18][]18}{}{}{}}
\newlabel{famIII:eq:E9}{{2.1}{18}{The positive parameter return and its sphere class}{equation.2.1}{}}
\newlabel{famIII:eq:E9@cref}{{[equation][1][2]2.1}{[1][18][]18}{}{}{}}
\newlabel{famIII:eq:E10}{{2.2}{18}{The positive parameter return and its sphere class}{equation.2.2}{}}
\newlabel{famIII:eq:E10@cref}{{[equation][2][2]2.2}{[1][18][]18}{}{}{}}
\newlabel{maps:src:B.6.1}{{2.2}{19}{The degree-six covering homomorphism}{proposition.2.2}{}}
\newlabel{maps:src:B.6.1@cref}{{[proposition][2][2]2.2}{[1][19][]19}{}{}{}}
\newlabel{push:src:C.3.4}{{2.2}{19}{The degree-six covering homomorphism}{proposition.2.2}{}}
\newlabel{push:src:C.3.4@cref}{{[proposition][2][2]2.2}{[1][19][]19}{}{}{}}
\newlabel{night:P3R.2}{{2.2}{19}{The degree-six covering homomorphism}{proposition.2.2}{}}
\newlabel{night:P3R.2@cref}{{[proposition][2][2]2.2}{[1][19][]19}{}{}{}}
\newlabel{push:src:C.4.2}{{2.3}{20}{The antiholomorphic return relation}{proposition.2.3}{}}
\newlabel{push:src:C.4.2@cref}{{[proposition][3][2]2.3}{[1][20][]20}{}{}{}}
\newlabel{push:src:C.4.1}{{2.4}{20}{Twist independence for the sphere families}{proposition.2.4}{}}
\newlabel{push:src:C.4.1@cref}{{[proposition][4][2]2.4}{[1][20][]20}{}{}{}}
\newlabel{push:src:C.3.2}{{2.5}{21}{Invariant circle gauges}{proposition.2.5}{}}
\newlabel{push:src:C.3.2@cref}{{[proposition][5][2]2.5}{[1][21][]21}{}{}{}}
\newlabel{push:src:C.3.6}{{2.6}{21}{Equivariant lifts of orbit maps}{proposition.2.6}{}}
\newlabel{push:src:C.3.6@cref}{{[proposition][6][2]2.6}{[1][21][]21}{}{}{}}
\newlabel{push:src:C.3.26}{{2.7}{22}{The integral characteristic homomorphism}{proposition.2.7}{}}
\newlabel{push:src:C.3.26@cref}{{[proposition][7][2]2.7}{[1][22][]22}{}{}{}}
\newlabel{push:src:C.3.7}{{2.8}{27}{The central cusp orbit fibre}{proposition.2.8}{}}
\newlabel{push:src:C.3.7@cref}{{[proposition][8][2]2.8}{[1][27][]27}{}{}{}}
\newlabel{push:src:C.3.8}{{2.9}{29}{Equivariant retraction of the cusp body}{lemma.2.9}{}}
\newlabel{push:src:C.3.8@cref}{{[lemma][9][2]2.9}{[1][29][]29}{}{}{}}
\newlabel{push:src:C.3.9}{{2.10}{30}{The primitive circle marking}{lemma.2.10}{}}
\newlabel{push:src:C.3.9@cref}{{[lemma][10][2]2.10}{[1][29][]30}{}{}{}}
\newlabel{push:src:C.3.11}{{2.11}{30}{A nonzero normal Euler number}{proposition.2.11}{}}
\newlabel{push:src:C.3.11@cref}{{[proposition][11][2]2.11}{[1][30][]30}{}{}{}}
\newlabel{push:src:C.3.12}{{2.12}{31}{Obstruction to the literal translational Seifert quotient}{proposition.2.12}{}}
\newlabel{push:src:C.3.12@cref}{{[proposition][12][2]2.12}{[1][31][]31}{}{}{}}
\newlabel{push:eq:C12-u-flow}{{2.3}{31}{The cusp orbit and its integral marking}{equation.2.3}{}}
\newlabel{push:eq:C12-u-flow@cref}{{[equation][3][2]2.3}{[1][31][]31}{}{}{}}
\newlabel{push:eq:C12-limiting-identification}{{2.4}{32}{The cusp orbit and its integral marking}{equation.2.4}{}}
\newlabel{push:eq:C12-limiting-identification@cref}{{[equation][4][2]2.4}{[1][32][]32}{}{}{}}
\newlabel{push:src:C.3.10}{{2.13}{33}{The annular representative of the sixfold return}{proposition.2.13}{}}
\newlabel{push:src:C.3.10@cref}{{[proposition][13][2]2.13}{[1][32][]33}{}{}{}}
\newlabel{push:src:C.3.14}{{2.14}{34}{The linear Hopf model and its surgery cap}{proposition.2.14}{}}
\newlabel{push:src:C.3.14@cref}{{[proposition][14][2]2.14}{[1][34][]34}{}{}{}}
\newlabel{push:src:C.3.17}{{2.15}{36}{A marked circle extension over the cusp}{proposition.2.15}{}}
\newlabel{push:src:C.3.17@cref}{{[proposition][15][2]2.15}{[1][36][]36}{}{}{}}
\newlabel{push:src:C.3.13}{{2.16}{39}{The marked Seifert map}{proposition.2.16}{}}
\newlabel{push:src:C.3.13@cref}{{[proposition][16][2]2.16}{[1][39][]39}{}{}{}}
\newlabel{push:eq:C13-real-overlap}{{2.5}{40}{The linear model and the marked Seifert map}{equation.2.5}{}}
\newlabel{push:eq:C13-real-overlap@cref}{{[equation][5][2]2.5}{[1][40][]40}{}{}{}}
\newlabel{push:eq:C13-weighted-map}{{2.6}{40}{The linear model and the marked Seifert map}{equation.2.6}{}}
\newlabel{push:eq:C13-weighted-map@cref}{{[equation][6][2]2.6}{[1][40][]40}{}{}{}}
\newlabel{push:eq:C13-cusp-gauge}{{2.7}{41}{The linear model and the marked Seifert map}{equation.2.7}{}}
\newlabel{push:eq:C13-cusp-gauge@cref}{{[equation][7][2]2.7}{[1][41][]41}{}{}{}}
\newlabel{push:src:C.3.16}{{2.17}{42}{The cusp-link homology map}{proposition.2.17}{}}
\newlabel{push:src:C.3.16@cref}{{[proposition][17][2]2.17}{[1][42][]42}{}{}{}}
\newlabel{push:src:C.3.18}{{2.18}{43}{A Seifert-page four-manifold and its stable framing}{proposition.2.18}{}}
\newlabel{push:src:C.3.18@cref}{{[proposition][18][2]2.18}{[1][43][]43}{}{}{}}
\newlabel{push:src:C.3.19}{{2.19}{46}{The cap Pontryagin pairing}{proposition.2.19}{}}
\newlabel{push:src:C.3.19@cref}{{[proposition][19][2]2.19}{[1][46][]46}{}{}{}}
\newlabel{push:src:C.3.20}{{2.20}{48}{The cubic pairing and the relative line square}{proposition.2.20}{}}
\newlabel{push:src:C.3.20@cref}{{[proposition][20][2]2.20}{[1][48][]48}{}{}{}}
\newlabel{push:src:C.3.21}{{2.21}{51}{The relative square of the circle line}{proposition.2.21}{}}
\newlabel{push:src:C.3.21@cref}{{[proposition][21][2]2.21}{[1][51][]51}{}{}{}}
\newlabel{push:src:C.3.22}{{2.22}{53}{The common orientation of the cap pairings}{lemma.2.22}{}}
\newlabel{push:src:C.3.22@cref}{{[lemma][22][2]2.22}{[1][53][]53}{}{}{}}
\newlabel{push:src:C.3.15}{{2.23}{55}{The annular cap index}{corollary.2.23}{}}
\newlabel{push:src:C.3.15@cref}{{[corollary][23][2]2.23}{[1][55][]55}{}{}{}}
\newlabel{push:src:C.3.23}{{2.24}{55}{The integral orbit-knot homomorphism}{proposition.2.24}{}}
\newlabel{push:src:C.3.23@cref}{{[proposition][24][2]2.24}{[1][55][]55}{}{}{}}
\newlabel{push:src:C.3.25}{{2.25}{56}{A spin$^c$ coboundary of the clutching sphere}{proposition.2.25}{}}
\newlabel{push:src:C.3.25@cref}{{[proposition][25][2]2.25}{[1][56][]56}{}{}{}}
\newlabel{maps:src:B.6.3}{{3.1}{59}{Torelli monodromy of the analytic smoothing}{proposition.3.1}{}}
\newlabel{maps:src:B.6.3@cref}{{[proposition][1][3]3.1}{[1][59][]59}{}{}{}}
\newlabel{maps:eq:B.6.1}{{3.1}{60}{The analytic smoothing and its sphere class}{equation.3.1}{}}
\newlabel{maps:eq:B.6.1@cref}{{[equation][1][3]3.1}{[1][60][]60}{}{}{}}
\newlabel{maps:eq:B.6.2}{{3.2}{60}{The analytic smoothing and its sphere class}{equation.3.2}{}}
\newlabel{maps:eq:B.6.2@cref}{{[equation][2][3]3.2}{[1][60][]60}{}{}{}}
\newlabel{maps:eq:B.6.3}{{3.3}{60}{The analytic smoothing and its sphere class}{equation.3.3}{}}
\newlabel{maps:eq:B.6.3@cref}{{[equation][3][3]3.3}{[1][60][]60}{}{}{}}
\newlabel{maps:eq:B.6.4}{{3.4}{61}{The analytic smoothing and its sphere class}{equation.3.4}{}}
\newlabel{maps:eq:B.6.4@cref}{{[equation][4][3]3.4}{[1][60][]61}{}{}{}}
\newlabel{maps:eq:B.6.5}{{3.5}{61}{The analytic smoothing and its sphere class}{equation.3.5}{}}
\newlabel{maps:eq:B.6.5@cref}{{[equation][5][3]3.5}{[1][61][]61}{}{}{}}
\newlabel{maps:src:B.6.4}{{3.2}{61}{The normal-framing class of the smoothing return}{proposition.3.2}{}}
\newlabel{maps:src:B.6.4@cref}{{[proposition][2][3]3.2}{[1][61][]61}{}{}{}}
\newlabel{maps:eq:B.6.6}{{3.6}{61}{The analytic smoothing and its sphere class}{equation.3.6}{}}
\newlabel{maps:eq:B.6.6@cref}{{[equation][6][3]3.6}{[1][61][]61}{}{}{}}
\newlabel{maps:eq:B.6.7}{{3.7}{61}{The analytic smoothing and its sphere class}{equation.3.7}{}}
\newlabel{maps:eq:B.6.7@cref}{{[equation][7][3]3.7}{[1][61][]61}{}{}{}}
\newlabel{maps:eq:B.6.8}{{3.8}{62}{The analytic smoothing and its sphere class}{equation.3.8}{}}
\newlabel{maps:eq:B.6.8@cref}{{[equation][8][3]3.8}{[1][62][]62}{}{}{}}
\newlabel{maps:eq:B.6.9}{{3.9}{62}{The analytic smoothing and its sphere class}{equation.3.9}{}}
\newlabel{maps:eq:B.6.9@cref}{{[equation][9][3]3.9}{[1][62][]62}{}{}{}}
\newlabel{maps:eq:B.6.10}{{3.10}{62}{The analytic smoothing and its sphere class}{equation.3.10}{}}
\newlabel{maps:eq:B.6.10@cref}{{[equation][10][3]3.10}{[1][62][]62}{}{}{}}
\newlabel{maps:src:B.6.5}{{3.3}{63}{The conifold comparison preserves the sphere class}{proposition.3.3}{}}
\newlabel{maps:src:B.6.5@cref}{{[proposition][3][3]3.3}{[1][63][]63}{}{}{}}
\newlabel{maps:eq:B.6.11}{{3.11}{63}{The conifold comparison preserves the sphere class}{equation.3.11}{}}
\newlabel{maps:eq:B.6.11@cref}{{[equation][11][3]3.11}{[1][63][]63}{}{}{}}
\newlabel{maps:eq:B.6.12}{{3.12}{64}{The analytic smoothing and its sphere class}{equation.3.12}{}}
\newlabel{maps:eq:B.6.12@cref}{{[equation][12][3]3.12}{[1][64][]64}{}{}{}}
\newlabel{maps:eq:B.6.13}{{3.13}{64}{The analytic smoothing and its sphere class}{equation.3.13}{}}
\newlabel{maps:eq:B.6.13@cref}{{[equation][13][3]3.13}{[1][64][]64}{}{}{}}
\newlabel{maps:eq:B.6.14}{{3.14}{64}{The analytic smoothing and its sphere class}{equation.3.14}{}}
\newlabel{maps:eq:B.6.14@cref}{{[equation][14][3]3.14}{[1][64][]64}{}{}{}}
\newlabel{maps:src:B.6.6}{{3.4}{65}{Smoothing comparison for coprime multiplicities}{proposition.3.4}{}}
\newlabel{maps:src:B.6.6@cref}{{[proposition][4][3]3.4}{[1][65][]65}{}{}{}}
\newlabel{maps:src:B.6.7}{{3.5}{66}{The order-six affine obstruction}{proposition.3.5}{}}
\newlabel{maps:src:B.6.7@cref}{{[proposition][5][3]3.5}{[1][66][]66}{}{}{}}
\newlabel{maps:eq:B.6.15}{{3.15}{67}{The affine obstruction on the ordinary locus}{equation.3.15}{}}
\newlabel{maps:eq:B.6.15@cref}{{[equation][15][3]3.15}{[1][67][]67}{}{}{}}
\newlabel{maps:eq:B.6.16}{{3.16}{67}{The affine obstruction on the ordinary locus}{equation.3.16}{}}
\newlabel{maps:eq:B.6.16@cref}{{[equation][16][3]3.16}{[1][67][]67}{}{}{}}
\newlabel{iv:proof:B6.7:ordinary-isotopy}{{4}{67}{The affine obstruction on the ordinary locus}{Item.219}{}}
\newlabel{iv:proof:B6.7:ordinary-isotopy@cref}{{[enumi][4][]4}{[1][67][]67}{}{}{}}
\newlabel{maps:eq:B.6.17}{{3.17}{67}{The affine obstruction on the ordinary locus}{equation.3.17}{}}
\newlabel{maps:eq:B.6.17@cref}{{[equation][17][3]3.17}{[1][67][]67}{}{}{}}
\newlabel{maps:src:B.6.8}{{3.6}{68}{The affine obstruction for every sphere pair}{corollary.3.6}{}}
\newlabel{maps:src:B.6.8@cref}{{[corollary][6][3]3.6}{[1][68][]68}{}{}{}}
\newlabel{maps:src:B.6.15}{{3.7}{68}{The free-circle filling formula}{proposition.3.7}{}}
\newlabel{maps:src:B.6.15@cref}{{[proposition][7][3]3.7}{[1][68][]68}{}{}{}}
\newlabel{maps:eq:B.6.26}{{3.18}{68}{The free-circle filling formula}{equation.3.18}{}}
\newlabel{maps:eq:B.6.26@cref}{{[equation][18][3]3.18}{[1][68][]68}{}{}{}}
\newlabel{maps:src:B.6.16}{{3.8}{69}{The equivariant fixed-curve replacement}{proposition.3.8}{}}
\newlabel{maps:src:B.6.16@cref}{{[proposition][8][3]3.8}{[1][69][]69}{}{}{}}
\newlabel{maps:eq:B.6.27}{{3.19}{69}{The equivariant fixed-curve replacement}{equation.3.19}{}}
\newlabel{maps:eq:B.6.27@cref}{{[equation][19][3]3.19}{[1][69][]69}{}{}{}}
\newlabel{maps:eq:B.6.28}{{3.20}{70}{The free circle formula and fixed-curve replacement}{equation.3.20}{}}
\newlabel{maps:eq:B.6.28@cref}{{[equation][20][3]3.20}{[1][70][]70}{}{}{}}
\newlabel{maps:eq:B.6.29}{{3.21}{70}{The free circle formula and fixed-curve replacement}{equation.3.21}{}}
\newlabel{maps:eq:B.6.29@cref}{{[equation][21][3]3.21}{[1][70][]70}{}{}{}}
\newlabel{maps:eq:B.6.30}{{3.22}{70}{The free circle formula and fixed-curve replacement}{equation.3.22}{}}
\newlabel{maps:eq:B.6.30@cref}{{[equation][22][3]3.22}{[1][70][]70}{}{}{}}
\newlabel{maps:eq:B.6.31}{{3.23}{71}{The free circle formula and fixed-curve replacement}{equation.3.23}{}}
\newlabel{maps:eq:B.6.31@cref}{{[equation][23][3]3.23}{[1][71][]71}{}{}{}}
\newlabel{maps:src:B.6.17}{{3.9}{75}{The quotient Pontryagin class}{proposition.3.9}{}}
\newlabel{maps:src:B.6.17@cref}{{[proposition][9][3]3.9}{[1][75][]75}{}{}{}}
\newlabel{maps:eq:B.Q1}{{3.24}{76}{The quotient Pontryagin class}{equation.3.24}{}}
\newlabel{maps:eq:B.Q1@cref}{{[equation][24][3]3.24}{[1][76][]76}{}{}{}}
\newlabel{maps:eq:B.Q2}{{3.25}{76}{The quotient Pontryagin class}{equation.3.25}{}}
\newlabel{maps:eq:B.Q2@cref}{{[equation][25][3]3.25}{[1][76][]76}{}{}{}}
\newlabel{maps:eq:B.Q3}{{3.26}{76}{The quotient characteristic numbers and return}{equation.3.26}{}}
\newlabel{maps:eq:B.Q3@cref}{{[equation][26][3]3.26}{[1][76][]76}{}{}{}}
\newlabel{maps:eq:B.Q4}{{3.27}{76}{The quotient characteristic numbers and return}{equation.3.27}{}}
\newlabel{maps:eq:B.Q4@cref}{{[equation][27][3]3.27}{[1][76][]76}{}{}{}}
\newlabel{maps:eq:B.Q5}{{3.28}{76}{The quotient characteristic numbers and return}{equation.3.28}{}}
\newlabel{maps:eq:B.Q5@cref}{{[equation][28][3]3.28}{[1][76][]76}{}{}{}}
\newlabel{maps:eq:B.Q6}{{3.29}{77}{The quotient characteristic numbers and return}{equation.3.29}{}}
\newlabel{maps:eq:B.Q6@cref}{{[equation][29][3]3.29}{[1][77][]77}{}{}{}}
\newlabel{maps:eq:B.Q7}{{3.30}{77}{The quotient characteristic numbers and return}{equation.3.30}{}}
\newlabel{maps:eq:B.Q7@cref}{{[equation][30][3]3.30}{[1][77][]77}{}{}{}}
\newlabel{maps:eq:B.Q8}{{3.31}{77}{The quotient characteristic numbers and return}{equation.3.31}{}}
\newlabel{maps:eq:B.Q8@cref}{{[equation][31][3]3.31}{[1][77][]77}{}{}{}}
\newlabel{maps:eq:B.Q9}{{3.32}{77}{The quotient characteristic numbers and return}{equation.3.32}{}}
\newlabel{maps:eq:B.Q9@cref}{{[equation][32][3]3.32}{[1][77][]77}{}{}{}}
\newlabel{maps:src:B.6.20}{{3.10}{79}{The integral cup coefficient of the reference quotient}{theorem.3.10}{}}
\newlabel{maps:src:B.6.20@cref}{{[theorem][10][3]3.10}{[1][78][]79}{}{}{}}
\newlabel{maps:src:B.6.18}{{3.11}{82}{The quotient return in the Dehn-twist basis}{proposition.3.11}{}}
\newlabel{maps:src:B.6.18@cref}{{[proposition][11][3]3.11}{[1][82][]82}{}{}{}}
\newlabel{maps:eq:B.6.32}{{3.33}{82}{The quotient return in the Dehn-twist basis}{equation.3.33}{}}
\newlabel{maps:eq:B.6.32@cref}{{[equation][33][3]3.33}{[1][82][]82}{}{}{}}
\newlabel{maps:src:B.6.19}{{3.12}{84}{The fixed-circle surgery trace}{proposition.3.12}{}}
\newlabel{maps:src:B.6.19@cref}{{[proposition][12][3]3.12}{[1][84][]84}{}{}{}}
\newlabel{maps:eq:B.6.33}{{3.34}{84}{The fixed-circle surgery trace}{equation.3.34}{}}
\newlabel{maps:eq:B.6.33@cref}{{[equation][34][3]3.34}{[1][84][]84}{}{}{}}
\newlabel{maps:eq:B.6.34}{{3.35}{84}{The fixed-circle surgery trace}{equation.3.35}{}}
\newlabel{maps:eq:B.6.34@cref}{{[equation][35][3]3.35}{[1][84][]84}{}{}{}}
\newlabel{maps:eq:B.6.35}{{3.36}{86}{The quotient characteristic numbers and return}{equation.3.36}{}}
\newlabel{maps:eq:B.6.35@cref}{{[equation][36][3]3.36}{[1][85][]86}{}{}{}}
\newlabel{maps:eq:B.6.36}{{3.37}{86}{The quotient characteristic numbers and return}{equation.3.37}{}}
\newlabel{maps:eq:B.6.36@cref}{{[equation][37][3]3.37}{[1][86][]86}{}{}{}}
\newlabel{maps:eq:B.6.37}{{3.38}{87}{The quotient characteristic numbers and return}{equation.3.38}{}}
\newlabel{maps:eq:B.6.37@cref}{{[equation][38][3]3.38}{[1][87][]87}{}{}{}}
\newlabel{maps:src:B.6.22}{{3.13}{88}{The replacement for higher multiplicities}{proposition.3.13}{}}
\newlabel{maps:src:B.6.22@cref}{{[proposition][13][3]3.13}{[1][88][]88}{}{}{}}
\newlabel{maps:eq:B.6.39}{{3.39}{88}{The replacement for higher multiplicities}{equation.3.39}{}}
\newlabel{maps:eq:B.6.39@cref}{{[equation][39][3]3.39}{[1][88][]88}{}{}{}}
\newlabel{maps:eq:B.6.40}{{3.40}{88}{The replacement for higher multiplicities}{equation.3.40}{}}
\newlabel{maps:eq:B.6.40@cref}{{[equation][40][3]3.40}{[1][88][]88}{}{}{}}
\newlabel{maps:eq:B.6.41}{{3.41}{90}{Coprime multiplicities and the product filling}{equation.3.41}{}}
\newlabel{maps:eq:B.6.41@cref}{{[equation][41][3]3.41}{[1][90][]90}{}{}{}}
\newlabel{maps:eq:B.6.42}{{3.42}{91}{Coprime multiplicities and the product filling}{equation.3.42}{}}
\newlabel{maps:eq:B.6.42@cref}{{[equation][42][3]3.42}{[1][91][]91}{}{}{}}
\newlabel{maps:src:B.6.23}{{3.14}{96}{The cup coefficient for coprime multiplicities}{theorem.3.14}{}}
\newlabel{maps:src:B.6.23@cref}{{[theorem][14][3]3.14}{[1][95][]96}{}{}{}}
\newlabel{maps:src:B.6.24}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{maps:src:B.6.24@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{maps:src:B.6.25}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{maps:src:B.6.25@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{maps:src:B.6.21}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{maps:src:B.6.21@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{maps:src:B.6.2}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{maps:src:B.6.2@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{push:src:C.3.27}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{push:src:C.3.27@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{push:src:C.3.24}{{3.15}{101}{The parameter return and its product filling}{theorem.3.15}{}}
\newlabel{push:src:C.3.24@cref}{{[theorem][15][3]3.15}{[1][101][]101}{}{}{}}
\newlabel{maps:eq:B.6.43}{{3.43}{101}{The parameter return and its product filling}{equation.3.43}{}}
\newlabel{maps:eq:B.6.43@cref}{{[equation][43][3]3.43}{[1][101][]101}{}{}{}}
\newlabel{maps:eq:B.6.38}{{3.44}{101}{The parameter return and its product filling}{equation.3.44}{}}
\newlabel{maps:eq:B.6.38@cref}{{[equation][44][3]3.44}{[1][101][]101}{}{}{}}
\newlabel{maps:eq:B.6.44}{{3.45}{103}{Coprime multiplicities and the product filling}{equation.3.45}{}}
\newlabel{maps:eq:B.6.44@cref}{{[equation][45][3]3.45}{[1][103][]103}{}{}{}}
\newlabel{maps:src:B.6.10}{{4.1}{105}{The scalar-return cover and its elliptic surface}{proposition.4.1}{}}
\newlabel{maps:src:B.6.10@cref}{{[proposition][1][4]4.1}{[1][105][]105}{}{}{}}
\newlabel{maps:eq:B.C1}{{4.1}{105}{The scalar-return cover and its elliptic surface}{equation.4.1}{}}
\newlabel{maps:eq:B.C1@cref}{{[equation][1][4]4.1}{[1][105][]105}{}{}{}}
\newlabel{maps:eq:B.C2}{{4.2}{105}{The scalar-return cover and its elliptic surface}{equation.4.2}{}}
\newlabel{maps:eq:B.C2@cref}{{[equation][2][4]4.2}{[1][105][]105}{}{}{}}
\newlabel{maps:eq:B.C3}{{4.3}{105}{The scalar-return cover and its elliptic surface}{equation.4.3}{}}
\newlabel{maps:eq:B.C3@cref}{{[equation][3][4]4.3}{[1][105][]105}{}{}{}}
\newlabel{maps:eq:B.C4}{{4.4}{106}{The cyclic scalar-return cover}{equation.4.4}{}}
\newlabel{maps:eq:B.C4@cref}{{[equation][4][4]4.4}{[1][106][]106}{}{}{}}
\newlabel{maps:src:B.6.11}{{4.2}{107}{The untwisted plumbing has signature two}{proposition.4.2}{}}
\newlabel{maps:src:B.6.11@cref}{{[proposition][2][4]4.2}{[1][107][]107}{}{}{}}
\newlabel{maps:eq:B.P1}{{4.5}{107}{The untwisted plumbing has signature two}{equation.4.5}{}}
\newlabel{maps:eq:B.P1@cref}{{[equation][5][4]4.5}{[1][107][]107}{}{}{}}
\newlabel{maps:eq:B.P2}{{4.6}{107}{The untwisted plumbing and its characteristic form}{equation.4.6}{}}
\newlabel{maps:eq:B.P2@cref}{{[equation][6][4]4.6}{[1][107][]107}{}{}{}}
\newlabel{maps:eq:B.P3}{{4.7}{107}{The untwisted plumbing and its characteristic form}{equation.4.7}{}}
\newlabel{maps:eq:B.P3@cref}{{[equation][7][4]4.7}{[1][107][]107}{}{}{}}
\newlabel{maps:eq:B.P4}{{4.8}{108}{The untwisted plumbing and its characteristic form}{equation.4.8}{}}
\newlabel{maps:eq:B.P4@cref}{{[equation][8][4]4.8}{[1][108][]108}{}{}{}}
\newlabel{push:src:C.2.2}{{4.3}{109}{The untwisted intersection form}{proposition.4.3}{}}
\newlabel{push:src:C.2.2@cref}{{[proposition][3][4]4.3}{[1][108][]109}{}{}{}}
\newlabel{push:src:C.2.3}{{4.4}{109}{A relative Pontryagin number for $W_A$}{proposition.4.4}{}}
\newlabel{push:src:C.2.3@cref}{{[proposition][4][4]4.4}{[1][109][]109}{}{}{}}
\newlabel{maps:src:B.6.12}{{4.5}{111}{A generic cyclic-norm obstruction}{proposition.4.5}{}}
\newlabel{maps:src:B.6.12@cref}{{[proposition][5][4]4.5}{[1][111][]111}{}{}{}}
\newlabel{maps:eq:B.6.19}{{4.9}{111}{A generic cyclic-norm obstruction}{equation.4.9}{}}
\newlabel{maps:eq:B.6.19@cref}{{[equation][9][4]4.9}{[1][111][]111}{}{}{}}
\newlabel{maps:eq:B.6.20}{{4.10}{111}{Cyclic norms and torsor conductor data}{equation.4.10}{}}
\newlabel{maps:eq:B.6.20@cref}{{[equation][10][4]4.10}{[1][111][]111}{}{}{}}
\newlabel{maps:src:B.6.13}{{4.6}{113}{Torsor and conductor-line data exist}{proposition.4.6}{}}
\newlabel{maps:src:B.6.13@cref}{{[proposition][6][4]4.6}{[1][113][]113}{}{}{}}
\newlabel{maps:eq:B.6.21}{{4.11}{113}{Torsor and conductor-line data exist}{equation.4.11}{}}
\newlabel{maps:eq:B.6.21@cref}{{[equation][11][4]4.11}{[1][113][]113}{}{}{}}
\newlabel{maps:eq:B.6.22}{{4.12}{113}{Torsor and conductor-line data exist}{equation.4.12}{}}
\newlabel{maps:eq:B.6.22@cref}{{[equation][12][4]4.12}{[1][113][]113}{}{}{}}
\newlabel{maps:eq:B.6.23}{{4.13}{113}{Cyclic norms and torsor conductor data}{equation.4.13}{}}
\newlabel{maps:eq:B.6.23@cref}{{[equation][13][4]4.13}{[1][113][]113}{}{}{}}
\newlabel{maps:eq:B.6.24}{{4.14}{114}{Cyclic norms and torsor conductor data}{equation.4.14}{}}
\newlabel{maps:eq:B.6.24@cref}{{[equation][14][4]4.14}{[1][114][]114}{}{}{}}
\newlabel{maps:eq:B.6.25}{{4.15}{114}{Cyclic norms and torsor conductor data}{equation.4.15}{}}
\newlabel{maps:eq:B.6.25@cref}{{[equation][15][4]4.15}{[1][114][]114}{}{}{}}
\newlabel{maps:src:B.6.14}{{4.7}{116}{The boundary class of a one-component torsor plumbing}{proposition.4.7}{}}
\newlabel{maps:src:B.6.14@cref}{{[proposition][7][4]4.7}{[1][115][]116}{}{}{}}
\newlabel{maps:eq:B.T1}{{4.16}{117}{Cyclic norms and torsor conductor data}{equation.4.16}{}}
\newlabel{maps:eq:B.T1@cref}{{[equation][16][4]4.16}{[1][117][]117}{}{}{}}
\newlabel{fam:src:E.2.3}{{4.8}{117}{Analytic filling obstruction and special surfaces}{remark.4.8}{}}
\newlabel{fam:src:E.2.3@cref}{{[remark][8][4]4.8}{[1][117][]117}{}{}{}}
\newlabel{push:src:C.5.1}{{4.8}{117}{Analytic filling obstruction and special surfaces}{remark.4.8}{}}
\newlabel{push:src:C.5.1@cref}{{[remark][8][4]4.8}{[1][117][]117}{}{}{}}
\newlabel{night:P3F.1}{{5.1}{117}{Rank-one rational elliptic configurations}{theorem.5.1}{}}
\newlabel{night:P3F.1@cref}{{[theorem][1][5]5.1}{[1][117][]117}{}{}{}}
\gdef \LT@i {\LT@entry 
    {1}{47.92696pt}\LT@entry 
    {1}{100.04407pt}\LT@entry 
    {1}{53.92696pt}\LT@entry 
    {1}{253.35248pt}}
\gdef \LT@ii {\LT@entry 
    {1}{110.81102pt}\LT@entry 
    {1}{116.81102pt}\LT@entry 
    {1}{116.81102pt}\LT@entry 
    {1}{110.81102pt}}
\newlabel{night:P3F.2}{{5.2}{120}{Heights and intersections of primitive sections}{theorem.5.2}{}}
\newlabel{night:P3F.2@cref}{{[theorem][2][5]5.2}{[1][120][]120}{}{}{}}
\newlabel{iv:eq:P3F.2.1}{{5.1}{120}{The marked sources and finite caps}{equation.5.1}{}}
\newlabel{iv:eq:P3F.2.1@cref}{{[equation][1][5]5.1}{[1][120][]120}{}{}{}}
\newlabel{night:P3F.3}{{5.3}{121}{Integral Torelli coordinates}{theorem.5.3}{}}
\newlabel{night:P3F.3@cref}{{[theorem][3][5]5.3}{[1][121][]121}{}{}{}}
\newlabel{iv:eq:P3F.3.1}{{5.2}{121}{The marked sources and finite caps}{equation.5.2}{}}
\newlabel{iv:eq:P3F.3.1@cref}{{[equation][2][5]5.2}{[1][121][]121}{}{}{}}
\newlabel{night:P3F.4}{{5.4}{122}{Hopf lifts of the primitive sphere twist}{theorem.5.4}{}}
\newlabel{night:P3F.4@cref}{{[theorem][4][5]5.4}{[1][121][]122}{}{}{}}
\newlabel{iv:eq:P3F.4.1}{{5.3}{122}{The marked sources and finite caps}{equation.5.3}{}}
\newlabel{iv:eq:P3F.4.1@cref}{{[equation][3][5]5.3}{[1][122][]122}{}{}{}}
\newlabel{night:P3F.6}{{5.5}{123}{Two degree-twelve elliptic pullbacks}{theorem.5.5}{}}
\newlabel{night:P3F.6@cref}{{[theorem][5][5]5.5}{[1][123][]123}{}{}{}}
\newlabel{night:P3F.5}{{5.6}{123}{Parity of the genus-three elliptic page}{theorem.5.6}{}}
\newlabel{night:P3F.5@cref}{{[theorem][6][5]5.6}{[1][123][]123}{}{}{}}
\newlabel{iv:eq:P3F.5.1}{{5.4}{124}{The marked sources and finite caps}{equation.5.4}{}}
\newlabel{iv:eq:P3F.5.1@cref}{{[equation][4][5]5.4}{[1][124][]124}{}{}{}}
\newlabel{night:P3F.7}{{5.7}{124}{The reference circle action and its conifold replacement}{theorem.5.7}{}}
\newlabel{night:P3F.7@cref}{{[theorem][7][5]5.7}{[1][124][]124}{}{}{}}
\newlabel{night:P3F.8}{{5.8}{126}{The parameter return and the Hopf gluing}{theorem.5.8}{}}
\newlabel{night:P3F.8@cref}{{[theorem][8][5]5.8}{[1][126][]126}{}{}{}}
\newlabel{night:P3F.9}{{5.9}{127}{The relative product at the resolved cusp}{theorem.5.9}{}}
\newlabel{night:P3F.9@cref}{{[theorem][9][5]5.9}{[1][127][]127}{}{}{}}
\newlabel{iv:f9:part:conifold-product}{{5}{127}{The marked sources and finite caps}{section*.10}{}}
\newlabel{iv:f9:part:conifold-product@cref}{{[section][5][]5}{[1][127][]127}{}{}{}}
\newlabel{iv:eq:P3F.9.1}{{5.5}{127}{The marked sources and finite caps}{equation.5.5}{}}
\newlabel{iv:eq:P3F.9.1@cref}{{[equation][5][5]5.5}{[1][127][]127}{}{}{}}
\newlabel{iv:f9:part:relative-product}{{5}{128}{The marked sources and finite caps}{section*.11}{}}
\newlabel{iv:f9:part:relative-product@cref}{{[enumi][5][]5}{[1][128][]128}{}{}{}}
\newlabel{iv:f9:part:unit-suspension}{{7}{128}{The marked sources and finite caps}{section*.12}{}}
\newlabel{iv:f9:part:unit-suspension@cref}{{[enumi][7][]7}{[1][128][]128}{}{}{}}
\newlabel{iv:f9:part:fixed-graph}{{8}{128}{The marked sources and finite caps}{section*.13}{}}
\newlabel{iv:f9:part:fixed-graph@cref}{{[enumi][8][]8}{[1][128][]128}{}{}{}}
\newlabel{night:P3F.10}{{5.10}{129}{Regular-binding page and characteristic pair}{theorem.5.10}{}}
\newlabel{night:P3F.10@cref}{{[theorem][10][5]5.10}{[1][129][]129}{}{}{}}
\newlabel{night:P3F.11}{{5.11}{131}{Integral additivity of equivariant returns}{theorem.5.11}{}}
\newlabel{night:P3F.11@cref}{{[theorem][11][5]5.11}{[1][131][]131}{}{}{}}
\newlabel{night:P3F.12}{{5.12}{132}{Translation section of the compact fixed sheet}{theorem.5.12}{}}
\newlabel{night:P3F.12@cref}{{[theorem][12][5]5.12}{[1][132][]132}{}{}{}}
\newlabel{night:P3F.13}{{5.13}{134}{Angular clutch and local corner resolution}{theorem.5.13}{}}
\newlabel{night:P3F.13@cref}{{[theorem][13][5]5.13}{[1][134][]134}{}{}{}}
\newlabel{iv:f13:eq:angular-origin}{{5.6}{134}{The marked sources and finite caps}{equation.5.6}{}}
\newlabel{iv:f13:eq:angular-origin@cref}{{[equation][6][5]5.6}{[1][134][]134}{}{}{}}
\newlabel{iv:f13:eq:base-deck}{{5.7}{134}{The marked sources and finite caps}{equation.5.7}{}}
\newlabel{iv:f13:eq:base-deck@cref}{{[equation][7][5]5.7}{[1][134][]134}{}{}{}}
\newlabel{night:P3F.14}{{5.14}{135}{Spin\(^{c}\) index on the Hopf boundary}{theorem.5.14}{}}
\newlabel{night:P3F.14@cref}{{[theorem][14][5]5.14}{[1][135][]135}{}{}{}}
\newlabel{night:P3F.15}{{5.15}{136}{Cyclic descent and the central divisor}{theorem.5.15}{}}
\newlabel{night:P3F.15@cref}{{[theorem][15][5]5.15}{[1][136][]136}{}{}{}}
\newlabel{night:P3F.16}{{5.16}{137}{Smooth monodromy of the comb smoothing}{theorem.5.16}{}}
\newlabel{night:P3F.16@cref}{{[theorem][16][5]5.16}{[1][137][]137}{}{}{}}
\newlabel{construction-and-proof}{{1}{137}{Radial trivialization}{section*.14}{}}
\newlabel{construction-and-proof@cref}{{[enumi][1][]1}{[1][137][]137}{}{}{}}
\newlabel{night:P3F.17}{{5.17}{138}{Pages for coprime logarithmic multiplicities}{theorem.5.17}{}}
\newlabel{night:P3F.17@cref}{{[theorem][17][5]5.17}{[1][138][]138}{}{}{}}
\newlabel{proof}{{1}{139}{Covers and characteristic classes}{section*.15}{}}
\newlabel{proof@cref}{{[enumi][1][]1}{[1][138][]139}{}{}{}}
\newlabel{night:P3F.18}{{5.18}{139}{Degree-four pages of two logarithmic constructions}{theorem.5.18}{}}
\newlabel{night:P3F.18@cref}{{[theorem][18][5]5.18}{[1][139][]139}{}{}{}}
\gdef \LT@iii {\LT@entry 
    {1}{81.97264pt}\LT@entry 
    {1}{87.97264pt}\LT@entry 
    {1}{87.97264pt}\LT@entry 
    {1}{87.97264pt}\LT@entry 
    {1}{81.97264pt}}
\newlabel{night:P3F.19}{{5.19}{141}{Fundamental-group quotients of the Type B and Type C attachments}{theorem.5.19}{}}
\newlabel{night:P3F.19@cref}{{[theorem][19][5]5.19}{[1][140][]141}{}{}{}}
\newlabel{iv:rank_two_specialization}{{5.20}{141}{The integral specialization of the two-period cusp}{lemma.5.20}{}}
\newlabel{iv:rank_two_specialization@cref}{{[lemma][20][5]5.20}{[1][141][]141}{}{}{}}
\newlabel{night:P3F.20}{{5.21}{144}{Primitive fillings and the OS49 page}{theorem.5.21}{}}
\newlabel{night:P3F.20@cref}{{[theorem][21][5]5.21}{[1][144][]144}{}{}{}}
\newlabel{night:P3F.21}{{5.22}{145}{The \(I_7+III+2I_1\) sphere family}{theorem.5.22}{}}
\newlabel{night:P3F.21@cref}{{[theorem][22][5]5.22}{[1][145][]145}{}{}{}}
\newlabel{an-explicit-rational-elliptic-surface-and-primitive-section}{{5}{145}{The source and its primitive section}{section*.16}{}}
\newlabel{an-explicit-rational-elliptic-surface-and-primitive-section@cref}{{[section][5][]5}{[1][145][]145}{}{}{}}
\newlabel{the-linearization-and-every-local-filling}{{4}{146}{The linearization and local fillings}{section*.17}{}}
\newlabel{the-linearization-and-every-local-filling@cref}{{[enumi][4][]4}{[1][146][]146}{}{}{}}
\newlabel{actual-integral-monodromy-not-an-abstract-substitute-tuple}{{13}{148}{The integral monodromy}{section*.18}{}}
\newlabel{actual-integral-monodromy-not-an-abstract-substitute-tuple@cref}{{[enumi][13][]13}{[1][148][]148}{}{}{}}
\newlabel{fundamental-group-and-every-integral-cohomology-differential}{{19}{150}{The fundamental group and integral cohomology}{section*.19}{}}
\newlabel{fundamental-group-and-every-integral-cohomology-differential@cref}{{[enumi][19][]19}{[1][149][]150}{}{}{}}
\newlabel{the-punctured-holomorphic-family-and-its-closing-map}{{30}{152}{The holomorphic family and its closing map}{section*.20}{}}
\newlabel{the-punctured-holomorphic-family-and-its-closing-map@cref}{{[enumi][30][]30}{[1][152][]152}{}{}{}}
\newlabel{the-actual-page-and-its-section-line}{{33}{153}{The page and its section line}{section*.21}{}}
\newlabel{the-actual-page-and-its-section-line@cref}{{[enumi][33][]33}{[1][153][]153}{}{}{}}
\newlabel{executed-verification}{{37}{154}{The page and its section line}{Item.510}{}}
\newlabel{executed-verification@cref}{{[enumi][37][]37}{[1][154][]154}{}{}{}}
\newlabel{night:P3F.22}{{5.23}{154}{The Hopf gluing homomorphism}{theorem.5.23}{}}
\newlabel{night:P3F.22@cref}{{[theorem][23][5]5.23}{[1][154][]154}{}{}{}}
\newlabel{the-marked-double-and-its-bordism}{{1}{154}{The marked sources and finite caps}{Item.511}{}}
\newlabel{the-marked-double-and-its-bordism@cref}{{[enumi][1][]1}{[1][154][]154}{}{}{}}
\newlabel{iv:f22:eq:double-classes}{{5.8}{155}{The marked sources and finite caps}{equation.5.8}{}}
\newlabel{iv:f22:eq:double-classes@cref}{{[equation][8][5]5.8}{[1][155][]155}{}{}{}}
\newlabel{removal-of-the-cubic-coordinate-by-an-extending-map}{{2}{155}{The marked sources and finite caps}{Item.512}{}}
\newlabel{removal-of-the-cubic-coordinate-by-an-extending-map@cref}{{[enumi][2][]2}{[1][155][]155}{}{}{}}
\newlabel{the-surgery-and-its-bounding-eight-manifold}{{3}{155}{The marked sources and finite caps}{Item.513}{}}
\newlabel{the-surgery-and-its-bounding-eight-manifold@cref}{{[enumi][3][]3}{[1][155][]155}{}{}{}}
\newlabel{iv:f22:eq:intersection-form}{{5.9}{155}{The marked sources and finite caps}{equation.5.9}{}}
\newlabel{iv:f22:eq:intersection-form@cref}{{[equation][9][5]5.9}{[1][155][]155}{}{}{}}
\newlabel{iv:f22:eq:characteristic-values}{{5.10}{155}{The marked sources and finite caps}{equation.5.10}{}}
\newlabel{iv:f22:eq:characteristic-values@cref}{{[equation][10][5]5.10}{[1][155][]155}{}{}{}}
\newlabel{the-invariant-and-the-resulting-homomorphism}{{4}{155}{The marked sources and finite caps}{Item.514}{}}
\newlabel{the-invariant-and-the-resulting-homomorphism@cref}{{[enumi][4][]4}{[1][155][]155}{}{}{}}
\newlabel{iv:f22:eq:hopf-invariant}{{5.11}{155}{The marked sources and finite caps}{equation.5.11}{}}
\newlabel{iv:f22:eq:hopf-invariant@cref}{{[equation][11][5]5.11}{[1][155][]155}{}{}{}}
\newlabel{night:P3F.23}{{5.24}{156}{The marked fourth-root angular clutch}{theorem.5.24}{}}
\newlabel{night:P3F.23@cref}{{[theorem][24][5]5.24}{[1][156][]156}{}{}{}}
\newlabel{iv:f23:eq:angular-clutch}{{5.12}{156}{The marked sources and finite caps}{equation.5.12}{}}
\newlabel{iv:f23:eq:angular-clutch@cref}{{[equation][12][5]5.12}{[1][156][]156}{}{}{}}
\newlabel{iv:f23:eq:parameter-deck}{{5.13}{156}{The marked sources and finite caps}{equation.5.13}{}}
\newlabel{iv:f23:eq:parameter-deck@cref}{{[equation][13][5]5.13}{[1][156][]156}{}{}{}}
\newlabel{iv:f23:eq:collar-origins}{{5.14}{156}{The marked sources and finite caps}{equation.5.14}{}}
\newlabel{iv:f23:eq:collar-origins@cref}{{[equation][14][5]5.14}{[1][156][]156}{}{}{}}
\newlabel{iv:f23:eq:deck-differences}{{5.15}{157}{The marked sources and finite caps}{equation.5.15}{}}
\newlabel{iv:f23:eq:deck-differences@cref}{{[equation][15][5]5.15}{[1][156][]157}{}{}{}}
\newlabel{night:P3F.24}{{5.25}{157}{Mapping tori and their clutched spheres}{theorem.5.25}{}}
\newlabel{night:P3F.24@cref}{{[theorem][25][5]5.25}{[1][157][]157}{}{}{}}
\newlabel{iv:f24:eq:forward-torus}{{5.16}{157}{The marked sources and finite caps}{equation.5.16}{}}
\newlabel{iv:f24:eq:forward-torus@cref}{{[equation][16][5]5.16}{[1][157][]157}{}{}{}}
\newlabel{iv:f24:eq:reverse-torus}{{5.17}{157}{The marked sources and finite caps}{equation.5.17}{}}
\newlabel{iv:f24:eq:reverse-torus@cref}{{[equation][17][5]5.17}{[1][157][]157}{}{}{}}
\newlabel{night:P3F.30}{{5.26}{159}{Quadratic norm quotient and its charged resolution}{theorem.5.26}{}}
\newlabel{night:P3F.30@cref}{{[theorem][26][5]5.26}{[1][159][]159}{}{}{}}
\newlabel{iv:eq:P3F.30.1}{{5.18}{159}{The marked sources and finite caps}{equation.5.18}{}}
\newlabel{iv:eq:P3F.30.1@cref}{{[equation][18][5]5.18}{[1][159][]159}{}{}{}}
\newlabel{iv:eq:P3F.30.2}{{5.19}{159}{The marked sources and finite caps}{equation.5.19}{}}
\newlabel{iv:eq:P3F.30.2@cref}{{[equation][19][5]5.19}{[1][159][]159}{}{}{}}
\newlabel{iv:eq:P3F.30.3}{{5.20}{159}{The marked sources and finite caps}{equation.5.20}{}}
\newlabel{iv:eq:P3F.30.3@cref}{{[equation][20][5]5.20}{[1][159][]159}{}{}{}}
\newlabel{iv:source_transports}{{5.27}{161}{Exact transports to the cited elliptic and toroidal constructions}{remark.5.27}{}}
\newlabel{iv:source_transports@cref}{{[remark][27][5]5.27}{[1][161][]161}{}{}{}}
\newlabel{night:P3F.35}{{5.28}{163}{One-vertex cusp fans and prime fixed sets}{theorem.5.28}{}}
\newlabel{night:P3F.35@cref}{{[theorem][28][5]5.28}{[1][163][]163}{}{}{}}
\newlabel{iv:f35:eq:basis-fan}{{5.21}{163}{The marked sources and finite caps}{equation.5.21}{}}
\newlabel{iv:f35:eq:basis-fan@cref}{{[equation][21][5]5.21}{[1][163][]163}{}{}{}}
\newlabel{iv:f35:eq:edge-isotropy}{{5.22}{165}{The marked sources and finite caps}{equation.5.22}{}}
\newlabel{iv:f35:eq:edge-isotropy@cref}{{[equation][22][5]5.22}{[1][165][]165}{}{}{}}
\newlabel{night:P3F.36}{{5.29}{166}{Quadratic starred caps and their topology}{theorem.5.29}{}}
\newlabel{night:P3F.36@cref}{{[theorem][29][5]5.29}{[1][165][]166}{}{}{}}
\newlabel{iv:f36:eq:1}{{5.23}{166}{The marked sources and finite caps}{equation.5.23}{}}
\newlabel{iv:f36:eq:1@cref}{{[equation][23][5]5.23}{[1][166][]166}{}{}{}}
\newlabel{iv:f36:eq:2}{{5.24}{167}{The marked sources and finite caps}{equation.5.24}{}}
\newlabel{iv:f36:eq:2@cref}{{[equation][24][5]5.24}{[1][167][]167}{}{}{}}
\newlabel{iv:f36:eq:3}{{5.25}{167}{The marked sources and finite caps}{equation.5.25}{}}
\newlabel{iv:f36:eq:3@cref}{{[equation][25][5]5.25}{[1][167][]167}{}{}{}}
\newlabel{iv:f36:eq:4}{{5.26}{167}{The marked sources and finite caps}{equation.5.26}{}}
\newlabel{iv:f36:eq:4@cref}{{[equation][26][5]5.26}{[1][167][]167}{}{}{}}
\newlabel{iv:f36:eq:5}{{5.27}{168}{The marked sources and finite caps}{equation.5.27}{}}
\newlabel{iv:f36:eq:5@cref}{{[equation][27][5]5.27}{[1][168][]168}{}{}{}}
\newlabel{iv:f36:eq:6}{{5.28}{168}{The marked sources and finite caps}{equation.5.28}{}}
\newlabel{iv:f36:eq:6@cref}{{[equation][28][5]5.28}{[1][168][]168}{}{}{}}
\newlabel{iv:f36:eq:7}{{5.29}{169}{The marked sources and finite caps}{equation.5.29}{}}
\newlabel{iv:f36:eq:7@cref}{{[equation][29][5]5.29}{[1][168][]169}{}{}{}}
\newlabel{iv:f36:eq:8}{{5.30}{169}{The marked sources and finite caps}{equation.5.30}{}}
\newlabel{iv:f36:eq:8@cref}{{[equation][30][5]5.30}{[1][169][]169}{}{}{}}
\newlabel{iv:f36:eq:9}{{5.31}{169}{The marked sources and finite caps}{equation.5.31}{}}
\newlabel{iv:f36:eq:9@cref}{{[equation][31][5]5.31}{[1][169][]169}{}{}{}}
\newlabel{night:P3F.37}{{5.30}{170}{Reduced type III caps on the marked $E_7$ source}{theorem.5.30}{}}
\newlabel{night:P3F.37@cref}{{[theorem][30][5]5.30}{[1][170][]170}{}{}{}}
\newlabel{iv:f37:eq:1}{{5.32}{171}{The marked sources and finite caps}{equation.5.32}{}}
\newlabel{iv:f37:eq:1@cref}{{[equation][32][5]5.32}{[1][171][]171}{}{}{}}
\newlabel{iv:f37:eq:2}{{5.33}{171}{The marked sources and finite caps}{equation.5.33}{}}
\newlabel{iv:f37:eq:2@cref}{{[equation][33][5]5.33}{[1][171][]171}{}{}{}}
\newlabel{iv:f37:eq:3}{{5.34}{173}{The marked sources and finite caps}{equation.5.34}{}}
\newlabel{iv:f37:eq:3@cref}{{[equation][34][5]5.34}{[1][173][]173}{}{}{}}
\newlabel{iv:f37:eq:4}{{5.35}{174}{The marked sources and finite caps}{equation.5.35}{}}
\newlabel{iv:f37:eq:4@cref}{{[equation][35][5]5.35}{[1][174][]174}{}{}{}}
\newlabel{iv:f37:eq:5}{{5.36}{174}{The marked sources and finite caps}{equation.5.36}{}}
\newlabel{iv:f37:eq:5@cref}{{[equation][36][5]5.36}{[1][174][]174}{}{}{}}
\newlabel{iv:f37:eq:6}{{5.37}{175}{The marked sources and finite caps}{equation.5.37}{}}
\newlabel{iv:f37:eq:6@cref}{{[equation][37][5]5.37}{[1][175][]175}{}{}{}}
\newlabel{iv:f37:eq:7}{{5.38}{175}{The marked sources and finite caps}{equation.5.38}{}}
\newlabel{iv:f37:eq:7@cref}{{[equation][38][5]5.38}{[1][175][]175}{}{}{}}
\newlabel{iv:f37:eq:8}{{5.39}{176}{The marked sources and finite caps}{equation.5.39}{}}
\newlabel{iv:f37:eq:8@cref}{{[equation][39][5]5.39}{[1][175][]176}{}{}{}}
\newlabel{iv:f37:eq:9}{{5.40}{176}{The marked sources and finite caps}{equation.5.40}{}}
\newlabel{iv:f37:eq:9@cref}{{[equation][40][5]5.40}{[1][176][]176}{}{}{}}
\newlabel{night:P3F.38}{{5.31}{176}{Starred and type-IV caps on \(I_1^*+IV+I_1\)}{theorem.5.31}{}}
\newlabel{night:P3F.38@cref}{{[theorem][31][5]5.31}{[1][176][]176}{}{}{}}
\newlabel{iv:f38:eq:1}{{5.41}{178}{The marked sources and finite caps}{equation.5.41}{}}
\newlabel{iv:f38:eq:1@cref}{{[equation][41][5]5.41}{[1][178][]178}{}{}{}}
\newlabel{iv:f38:eq:2}{{5.42}{179}{The marked sources and finite caps}{equation.5.42}{}}
\newlabel{iv:f38:eq:2@cref}{{[equation][42][5]5.42}{[1][179][]179}{}{}{}}
\newlabel{iv:f38:eq:3}{{5.43}{180}{The marked sources and finite caps}{equation.5.43}{}}
\newlabel{iv:f38:eq:3@cref}{{[equation][43][5]5.43}{[1][180][]180}{}{}{}}
\newlabel{iv:f38:eq:4}{{5.44}{181}{The marked sources and finite caps}{equation.5.44}{}}
\newlabel{iv:f38:eq:4@cref}{{[equation][44][5]5.44}{[1][181][]181}{}{}{}}
\newlabel{iv:f38:eq:5}{{5.45}{181}{The marked sources and finite caps}{equation.5.45}{}}
\newlabel{iv:f38:eq:5@cref}{{[equation][45][5]5.45}{[1][181][]181}{}{}{}}
\newlabel{iv:f38:eq:6}{{5.46}{182}{The marked sources and finite caps}{equation.5.46}{}}
\newlabel{iv:f38:eq:6@cref}{{[equation][46][5]5.46}{[1][182][]182}{}{}{}}
\newlabel{iv:f38:eq:7}{{5.47}{182}{The marked sources and finite caps}{equation.5.47}{}}
\newlabel{iv:f38:eq:7@cref}{{[equation][47][5]5.47}{[1][182][]182}{}{}{}}
\newlabel{night:P3F.39}{{5.32}{183}{Effective orders at smooth source values}{theorem.5.32}{}}
\newlabel{night:P3F.39@cref}{{[theorem][32][5]5.32}{[1][183][]183}{}{}{}}
\newlabel{iv:f39:eq:1}{{5.48}{184}{The marked sources and finite caps}{equation.5.48}{}}
\newlabel{iv:f39:eq:1@cref}{{[equation][48][5]5.48}{[1][184][]184}{}{}{}}
\newlabel{iv:f39:eq:2}{{5.49}{185}{The marked sources and finite caps}{equation.5.49}{}}
\newlabel{iv:f39:eq:2@cref}{{[equation][49][5]5.49}{[1][185][]185}{}{}{}}
\newlabel{iv:f39:eq:3}{{5.50}{186}{The marked sources and finite caps}{equation.5.50}{}}
\newlabel{iv:f39:eq:3@cref}{{[equation][50][5]5.50}{[1][185][]186}{}{}{}}
\newlabel{iv:f39:eq:4}{{5.51}{187}{The marked sources and finite caps}{equation.5.51}{}}
\newlabel{iv:f39:eq:4@cref}{{[equation][51][5]5.51}{[1][187][]187}{}{}{}}
\newlabel{night:P3F.40}{{5.33}{187}{One multiplicative cap and its marked orbit homology}{theorem.5.33}{}}
\newlabel{night:P3F.40@cref}{{[theorem][33][5]5.33}{[1][187][]187}{}{}{}}
\newlabel{iv:f40:eq:1}{{5.52}{187}{One multiplicative cap and its marked orbit homology}{equation.5.52}{}}
\newlabel{iv:f40:eq:1@cref}{{[equation][52][5]5.52}{[1][187][]187}{}{}{}}
\newlabel{iv:f40:eq:2}{{5.53}{188}{The marked sources and finite caps}{equation.5.53}{}}
\newlabel{iv:f40:eq:2@cref}{{[equation][53][5]5.53}{[1][188][]188}{}{}{}}
\newlabel{iv:f40:eq:3}{{5.54}{188}{The marked sources and finite caps}{equation.5.54}{}}
\newlabel{iv:f40:eq:3@cref}{{[equation][54][5]5.54}{[1][188][]188}{}{}{}}
\newlabel{iv:f40:eq:4}{{5.55}{188}{The marked sources and finite caps}{equation.5.55}{}}
\newlabel{iv:f40:eq:4@cref}{{[equation][55][5]5.55}{[1][188][]188}{}{}{}}
\newlabel{iv:f40:eq:5}{{5.56}{189}{The marked sources and finite caps}{equation.5.56}{}}
\newlabel{iv:f40:eq:5@cref}{{[equation][56][5]5.56}{[1][189][]189}{}{}{}}
\newlabel{iv:f40:eq:6}{{5.57}{189}{The marked sources and finite caps}{equation.5.57}{}}
\newlabel{iv:f40:eq:6@cref}{{[equation][57][5]5.57}{[1][189][]189}{}{}{}}
\newlabel{iv:f40:eq:7}{{5.58}{189}{The marked sources and finite caps}{equation.5.58}{}}
\newlabel{iv:f40:eq:7@cref}{{[equation][58][5]5.58}{[1][189][]189}{}{}{}}
\newlabel{iv:f40:eq:8}{{5.59}{189}{The marked sources and finite caps}{equation.5.59}{}}
\newlabel{iv:f40:eq:8@cref}{{[equation][59][5]5.59}{[1][189][]189}{}{}{}}
\newlabel{iv:f40:eq:9}{{5.60}{190}{The marked sources and finite caps}{equation.5.60}{}}
\newlabel{iv:f40:eq:9@cref}{{[equation][60][5]5.60}{[1][190][]190}{}{}{}}
\newlabel{iv:f40:eq:10}{{5.61}{190}{The marked sources and finite caps}{equation.5.61}{}}
\newlabel{iv:f40:eq:10@cref}{{[equation][61][5]5.61}{[1][190][]190}{}{}{}}
\newlabel{iv:f40:eq:11}{{5.62}{190}{The marked sources and finite caps}{equation.5.62}{}}
\newlabel{iv:f40:eq:11@cref}{{[equation][62][5]5.62}{[1][190][]190}{}{}{}}
\newlabel{iv:f40:eq:12}{{5.63}{190}{The marked sources and finite caps}{equation.5.63}{}}
\newlabel{iv:f40:eq:12@cref}{{[equation][63][5]5.63}{[1][190][]190}{}{}{}}
\newlabel{iv:f40:eq:13}{{5.64}{191}{The marked sources and finite caps}{equation.5.64}{}}
\newlabel{iv:f40:eq:13@cref}{{[equation][64][5]5.64}{[1][190][]191}{}{}{}}
\newlabel{iv:f40:eq:14}{{5.65}{191}{The marked sources and finite caps}{equation.5.65}{}}
\newlabel{iv:f40:eq:14@cref}{{[equation][65][5]5.65}{[1][191][]191}{}{}{}}
\newlabel{night:P3F.41}{{5.34}{191}{Marked $E_7$ and $E_6$ root-line families}{theorem.5.34}{}}
\newlabel{night:P3F.41@cref}{{[theorem][34][5]5.34}{[1][191][]191}{}{}{}}
\newlabel{iv:f41:eq:1}{{5.66}{194}{The marked sources and finite caps}{equation.5.66}{}}
\newlabel{iv:f41:eq:1@cref}{{[equation][66][5]5.66}{[1][194][]194}{}{}{}}
\newlabel{iv:f41:eq:2}{{5.67}{194}{The marked sources and finite caps}{equation.5.67}{}}
\newlabel{iv:f41:eq:2@cref}{{[equation][67][5]5.67}{[1][194][]194}{}{}{}}
\newlabel{iv:f41:part:line-closing}{{4}{195}{The marked sources and finite caps}{section*.22}{}}
\newlabel{iv:f41:part:line-closing@cref}{{[enumi][4][]4}{[1][195][]195}{}{}{}}
\newlabel{iv:f41:eq:3}{{5.68}{198}{The marked sources and finite caps}{equation.5.68}{}}
\newlabel{iv:f41:eq:3@cref}{{[equation][68][5]5.68}{[1][197][]198}{}{}{}}
\newlabel{iv:f41:eq:4}{{5.69}{199}{The marked sources and finite caps}{equation.5.69}{}}
\newlabel{iv:f41:eq:4@cref}{{[equation][69][5]5.69}{[1][199][]199}{}{}{}}
\newlabel{night:P3F.42}{{5.35}{199}{Ordinary additive caps and their orbit topology}{theorem.5.35}{}}
\newlabel{night:P3F.42@cref}{{[theorem][35][5]5.35}{[1][199][]199}{}{}{}}
\newlabel{iv:f42:part:roots}{{5}{199}{Marked sources and root domains}{section*.24}{}}
\newlabel{iv:f42:part:roots@cref}{{[section][5][]5}{[1][199][]199}{}{}{}}
\newlabel{iv:f42:part:component-norm}{{5}{201}{The source norm and component action}{section*.26}{}}
\newlabel{iv:f42:part:component-norm@cref}{{[section][5][]5}{[1][200][]201}{}{}{}}
\newlabel{iv:refinement:P3F.42:component_norm}{{5.70}{201}{The source norm and component action}{equation.5.70}{}}
\newlabel{iv:refinement:P3F.42:component_norm@cref}{{[equation][70][5]5.70}{[1][201][]201}{}{}{}}
\newlabel{iv:f42:part:lines}{{5}{201}{The complete root-line correspondences}{section*.28}{}}
\newlabel{iv:f42:part:lines@cref}{{[section][5][]5}{[1][201][]201}{}{}{}}
\newlabel{iv:f42:eq:OA.1}{{5.71}{202}{The complete root-line correspondences}{equation.5.71}{}}
\newlabel{iv:f42:eq:OA.1@cref}{{[equation][71][5]5.71}{[1][202][]202}{}{}{}}
\newlabel{iv:f42:part:line-closing}{{5}{202}{Line norms and the holomorphic closing}{section*.30}{}}
\newlabel{iv:f42:part:line-closing@cref}{{[section][5][]5}{[1][202][]202}{}{}{}}
\newlabel{iv:f42:part:chains}{{5}{203}{Integral source and boundary complexes}{section*.32}{}}
\newlabel{iv:f42:part:chains@cref}{{[section][5][]5}{[1][203][]203}{}{}{}}
\newlabel{iv:f42:eq:OA.2}{{5.72}{204}{Integral source and boundary complexes}{equation.5.72}{}}
\newlabel{iv:f42:eq:OA.2@cref}{{[equation][72][5]5.72}{[1][204][]204}{}{}{}}
\newlabel{iv:f42:part:cap-maps}{{5}{204}{Cap specialization and all gluing degrees}{section*.34}{}}
\newlabel{iv:f42:part:cap-maps@cref}{{[section][5][]5}{[1][204][]204}{}{}{}}
\newlabel{iv:f42:eq:OA.3}{{5.73}{204}{Cap specialization and all gluing degrees}{equation.5.73}{}}
\newlabel{iv:f42:eq:OA.3@cref}{{[equation][73][5]5.73}{[1][204][]204}{}{}{}}
\newlabel{iv:f42:eq:OA.4}{{5.74}{205}{Cap specialization and all gluing degrees}{equation.5.74}{}}
\newlabel{iv:f42:eq:OA.4@cref}{{[equation][74][5]5.74}{[1][205][]205}{}{}{}}
\newlabel{iv:f42:eq:OA.5}{{5.75}{205}{Cap specialization and all gluing degrees}{equation.5.75}{}}
\newlabel{iv:f42:eq:OA.5@cref}{{[equation][75][5]5.75}{[1][205][]205}{}{}{}}
\newlabel{iv:f42:part:topology}{{5}{205}{The orbit and its Hopf filling}{section*.36}{}}
\newlabel{iv:f42:part:topology@cref}{{[section][5][]5}{[1][205][]205}{}{}{}}
\newlabel{night:P3F.43}{{5.36}{206}{Irreducible additive caps}{theorem.5.36}{}}
\newlabel{night:P3F.43@cref}{{[theorem][36][5]5.36}{[1][206][]206}{}{}{}}
\newlabel{iv:f43:part:roots}{{5}{206}{Marked sources and root equations}{section*.38}{}}
\newlabel{iv:f43:part:roots@cref}{{[section][5][]5}{[1][206][]206}{}{}{}}
\newlabel{iv:f43:part:lines}{{5}{207}{The complete sixth-root line correspondence}{section*.40}{}}
\newlabel{iv:f43:part:lines@cref}{{[section][5][]5}{[1][207][]207}{}{}{}}
\newlabel{iv:f43:eq:II.1}{{5.76}{207}{The complete sixth-root line correspondence}{equation.5.76}{}}
\newlabel{iv:f43:eq:II.1@cref}{{[equation][76][5]5.76}{[1][207][]207}{}{}{}}
\newlabel{iv:f43:part:line-closing}{{5}{208}{Line norm, cap and complete closing}{section*.42}{}}
\newlabel{iv:f43:part:line-closing@cref}{{[section][5][]5}{[1][208][]208}{}{}{}}
\newlabel{iv:f43:part:chains}{{5}{208}{Integral source and boundary maps}{section*.44}{}}
\newlabel{iv:f43:part:chains@cref}{{[section][5][]5}{[1][208][]208}{}{}{}}
\newlabel{iv:f43:part:cap-maps}{{5}{209}{The full cap and gluing maps}{section*.46}{}}
\newlabel{iv:f43:part:cap-maps@cref}{{[section][5][]5}{[1][209][]209}{}{}{}}
\newlabel{iv:f43:part:topology}{{5}{209}{The orbit and fixed-sphere filling}{section*.48}{}}
\newlabel{iv:f43:part:topology@cref}{{[section][5][]5}{[1][209][]209}{}{}{}}
\newlabel{night:P3F.44}{{5.37}{210}{Affine root and line conjugation}{theorem.5.37}{}}
\newlabel{night:P3F.44@cref}{{[theorem][37][5]5.37}{[1][210][]210}{}{}{}}
\newlabel{iv:f44:part:source-norm}{{5}{210}{The source section group and its norm}{section*.50}{}}
\newlabel{iv:f44:part:source-norm@cref}{{[section][5][]5}{[1][210][]210}{}{}{}}
\newlabel{iv:f44:eq:AE.1}{{5.77}{210}{The source section group and its norm}{equation.5.77}{}}
\newlabel{iv:f44:eq:AE.1@cref}{{[equation][77][5]5.77}{[1][210][]210}{}{}{}}
\newlabel{iv:f44:eq:AE.2}{{5.78}{210}{The source section group and its norm}{equation.5.78}{}}
\newlabel{iv:f44:eq:AE.2@cref}{{[equation][78][5]5.78}{[1][210][]210}{}{}{}}
\newlabel{iv:f44:part:section-solution}{{5}{211}{Solving the cyclic equation on each root}{section*.52}{}}
\newlabel{iv:f44:part:section-solution@cref}{{[section][5][]5}{[1][210][]211}{}{}{}}
\newlabel{iv:f44:eq:AE.3}{{5.79}{211}{Solving the cyclic equation on each root}{equation.5.79}{}}
\newlabel{iv:f44:eq:AE.3@cref}{{[equation][79][5]5.79}{[1][211][]211}{}{}{}}
\newlabel{iv:f44:part:line-lift}{{5}{211}{The extending line arrow and its inverse}{section*.54}{}}
\newlabel{iv:f44:part:line-lift@cref}{{[section][5][]5}{[1][211][]211}{}{}{}}
\newlabel{iv:f44:part:scalar-gauge}{{5}{212}{The residual scalar and complete comparison}{section*.56}{}}
\newlabel{iv:f44:part:scalar-gauge@cref}{{[section][5][]5}{[1][212][]212}{}{}{}}
\newlabel{iv:f44:eq:AE.4}{{5.80}{212}{The residual scalar and complete comparison}{equation.5.80}{}}
\newlabel{iv:f44:eq:AE.4@cref}{{[equation][80][5]5.80}{[1][212][]212}{}{}{}}
\newlabel{iv:f44:part:boundary-transport}{{5}{213}{The transported annulus and collar maps}{section*.58}{}}
\newlabel{iv:f44:part:boundary-transport@cref}{{[section][5][]5}{[1][213][]213}{}{}{}}
\newlabel{night:P3F.45}{{5.38}{213}{Simultaneous caps on primitive-translation sources}{theorem.5.38}{}}
\newlabel{night:P3F.45@cref}{{[theorem][38][5]5.38}{[1][213][]213}{}{}{}}
\newlabel{iv:f45:eq:1}{{5.81}{213}{Simultaneous caps on primitive-translation sources}{equation.5.81}{}}
\newlabel{iv:f45:eq:1@cref}{{[equation][81][5]5.81}{[1][213][]213}{}{}{}}
\newlabel{iv:f45:eq:2}{{5.82}{213}{Simultaneous caps on primitive-translation sources}{equation.5.82}{}}
\newlabel{iv:f45:eq:2@cref}{{[equation][82][5]5.82}{[1][213][]213}{}{}{}}
\newlabel{iv:f45:eq:3}{{5.83}{214}{The marked sources and finite caps}{equation.5.83}{}}
\newlabel{iv:f45:eq:3@cref}{{[equation][83][5]5.83}{[1][214][]214}{}{}{}}
\newlabel{iv:f45:eq:4}{{5.84}{214}{The marked sources and finite caps}{equation.5.84}{}}
\newlabel{iv:f45:eq:4@cref}{{[equation][84][5]5.84}{[1][214][]214}{}{}{}}
\newlabel{iv:f45:eq:5}{{5.85}{214}{The marked sources and finite caps}{equation.5.85}{}}
\newlabel{iv:f45:eq:5@cref}{{[equation][85][5]5.85}{[1][214][]214}{}{}{}}
\newlabel{iv:f45:eq:6}{{5.86}{215}{The marked sources and finite caps}{equation.5.86}{}}
\newlabel{iv:f45:eq:6@cref}{{[equation][86][5]5.86}{[1][215][]215}{}{}{}}
\newlabel{iv:f45:eq:7}{{5.87}{216}{The marked sources and finite caps}{equation.5.87}{}}
\newlabel{iv:f45:eq:7@cref}{{[equation][87][5]5.87}{[1][215][]216}{}{}{}}
\newlabel{iv:f45:eq:8}{{5.88}{216}{The marked sources and finite caps}{equation.5.88}{}}
\newlabel{iv:f45:eq:8@cref}{{[equation][88][5]5.88}{[1][216][]216}{}{}{}}
\newlabel{iv:f45:eq:9}{{5.89}{216}{The marked sources and finite caps}{equation.5.89}{}}
\newlabel{iv:f45:eq:9@cref}{{[equation][89][5]5.89}{[1][216][]216}{}{}{}}
\newlabel{iv:f45:eq:10}{{5.90}{217}{The marked sources and finite caps}{equation.5.90}{}}
\newlabel{iv:f45:eq:10@cref}{{[equation][90][5]5.90}{[1][217][]217}{}{}{}}
\newlabel{iv:f45:eq:11}{{5.91}{217}{The marked sources and finite caps}{equation.5.91}{}}
\newlabel{iv:f45:eq:11@cref}{{[equation][91][5]5.91}{[1][217][]217}{}{}{}}
\newlabel{iv:f45:eq:12}{{5.92}{218}{The marked sources and finite caps}{equation.5.92}{}}
\newlabel{iv:f45:eq:12@cref}{{[equation][92][5]5.92}{[1][218][]218}{}{}{}}
\newlabel{iv:f45:eq:13}{{5.93}{218}{The marked sources and finite caps}{equation.5.93}{}}
\newlabel{iv:f45:eq:13@cref}{{[equation][93][5]5.93}{[1][218][]218}{}{}{}}
\newlabel{iv:f45:eq:14}{{5.94}{218}{The marked sources and finite caps}{equation.5.94}{}}
\newlabel{iv:f45:eq:14@cref}{{[equation][94][5]5.94}{[1][218][]218}{}{}{}}
\newlabel{iv:f45:eq:15}{{5.95}{218}{The marked sources and finite caps}{equation.5.95}{}}
\newlabel{iv:f45:eq:15@cref}{{[equation][95][5]5.95}{[1][218][]218}{}{}{}}
\newlabel{iv:f45:eq:16}{{5.96}{219}{The marked sources and finite caps}{equation.5.96}{}}
\newlabel{iv:f45:eq:16@cref}{{[equation][96][5]5.96}{[1][219][]219}{}{}{}}
\newlabel{night:P3F.46}{{5.39}{220}{Joint $IV^*$ and $III$ cap families}{theorem.5.39}{}}
\newlabel{night:P3F.46@cref}{{[theorem][39][5]5.39}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:eq:F46.1}{{5.97}{220}{Joint $IV^*$ and $III$ cap families}{equation.5.97}{}}
\newlabel{iv:f46:eq:F46.1@cref}{{[equation][97][5]5.97}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:eq:F46.2}{{5.98}{220}{Joint $IV^*$ and $III$ cap families}{equation.5.98}{}}
\newlabel{iv:f46:eq:F46.2@cref}{{[equation][98][5]5.98}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:part:source}{{5}{220}{The source and its signed line map}{section*.60}{}}
\newlabel{iv:f46:part:source@cref}{{[section][5][]5}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:part:roots}{{5}{220}{The four root constructions}{section*.62}{}}
\newlabel{iv:f46:part:roots@cref}{{[section][5][]5}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:eq:F46.3}{{5.99}{220}{The four root constructions}{equation.5.99}{}}
\newlabel{iv:f46:eq:F46.3@cref}{{[equation][99][5]5.99}{[1][220][]220}{}{}{}}
\newlabel{iv:f46:eq:F46.4}{{5.100}{221}{The four root constructions}{equation.5.100}{}}
\newlabel{iv:f46:eq:F46.4@cref}{{[equation][100][5]5.100}{[1][221][]221}{}{}{}}
\newlabel{iv:f46:eq:F46.5}{{5.101}{221}{The four root constructions}{equation.5.101}{}}
\newlabel{iv:f46:eq:F46.5@cref}{{[equation][101][5]5.101}{[1][221][]221}{}{}{}}
\newlabel{iv:f46:eq:F46.6}{{5.102}{221}{The four root constructions}{equation.5.102}{}}
\newlabel{iv:f46:eq:F46.6@cref}{{[equation][102][5]5.102}{[1][221][]221}{}{}{}}
\newlabel{iv:f46:part:reduced-line}{{5}{221}{The reduced line comparison}{section*.64}{}}
\newlabel{iv:f46:part:reduced-line@cref}{{[section][5][]5}{[1][221][]221}{}{}{}}
\newlabel{iv:f46:part:good-IV-line}{{5}{222}{The good cubic line correspondence}{section*.66}{}}
\newlabel{iv:f46:part:good-IV-line@cref}{{[section][5][]5}{[1][221][]222}{}{}{}}
\newlabel{iv:f46:eq:F46.7}{{5.103}{222}{The good cubic line correspondence}{equation.5.103}{}}
\newlabel{iv:f46:eq:F46.7@cref}{{[equation][103][5]5.103}{[1][222][]222}{}{}{}}
\newlabel{iv:f46:part:good-III-line}{{5}{222}{The good fourth-root line correspondence}{section*.68}{}}
\newlabel{iv:f46:part:good-III-line@cref}{{[section][5][]5}{[1][222][]222}{}{}{}}
\newlabel{iv:f46:eq:F46.8}{{5.104}{222}{The good fourth-root line correspondence}{equation.5.104}{}}
\newlabel{iv:f46:eq:F46.8@cref}{{[equation][104][5]5.104}{[1][222][]222}{}{}{}}
\newlabel{iv:f46:part:line-norms}{{5}{223}{The complete line norms and cap generators}{section*.70}{}}
\newlabel{iv:f46:part:line-norms@cref}{{[section][5][]5}{[1][223][]223}{}{}{}}
\newlabel{iv:f46:eq:F46.9}{{5.105}{223}{The complete line norms and cap generators}{equation.5.105}{}}
\newlabel{iv:f46:eq:F46.9@cref}{{[equation][105][5]5.105}{[1][223][]223}{}{}{}}
\newlabel{iv:f46:eq:F46.10}{{5.106}{223}{The complete line norms and cap generators}{equation.5.106}{}}
\newlabel{iv:f46:eq:F46.10@cref}{{[equation][106][5]5.106}{[1][223][]223}{}{}{}}
\newlabel{iv:f46:part:closing}{{5}{224}{The annular arrows and signed closing}{section*.72}{}}
\newlabel{iv:f46:part:closing@cref}{{[section][5][]5}{[1][223][]224}{}{}{}}
\newlabel{iv:f46:eq:F46.11}{{5.107}{224}{The annular arrows and signed closing}{equation.5.107}{}}
\newlabel{iv:f46:eq:F46.11@cref}{{[equation][107][5]5.107}{[1][224][]224}{}{}{}}
\newlabel{iv:f46:part:source-chains}{{5}{224}{The complete source-pair complex}{section*.74}{}}
\newlabel{iv:f46:part:source-chains@cref}{{[section][5][]5}{[1][224][]224}{}{}{}}
\newlabel{iv:f46:eq:F46.12}{{5.108}{224}{The complete source-pair complex}{equation.5.108}{}}
\newlabel{iv:f46:eq:F46.12@cref}{{[equation][108][5]5.108}{[1][224][]224}{}{}{}}
\newlabel{iv:f46:eq:F46.13}{{5.109}{225}{The complete source-pair complex}{equation.5.109}{}}
\newlabel{iv:f46:eq:F46.13@cref}{{[equation][109][5]5.109}{[1][224][]225}{}{}{}}
\newlabel{iv:f46:part:boundary-maps}{{5}{225}{The marked mapping-cone inclusions}{section*.76}{}}
\newlabel{iv:f46:part:boundary-maps@cref}{{[section][5][]5}{[1][225][]225}{}{}{}}
\newlabel{iv:f46:eq:F46.14}{{5.110}{225}{The marked mapping-cone inclusions}{equation.5.110}{}}
\newlabel{iv:f46:eq:F46.14@cref}{{[equation][110][5]5.110}{[1][225][]225}{}{}{}}
\newlabel{iv:f46:part:cap-maps}{{5}{226}{The complete cap specializations}{section*.78}{}}
\newlabel{iv:f46:part:cap-maps@cref}{{[section][5][]5}{[1][225][]226}{}{}{}}
\newlabel{iv:f46:eq:F46.15}{{5.111}{226}{The complete cap specializations}{equation.5.111}{}}
\newlabel{iv:f46:eq:F46.15@cref}{{[equation][111][5]5.111}{[1][226][]226}{}{}{}}
\newlabel{iv:f46:part:middle-map}{{5}{226}{The full middle-map inverses}{section*.80}{}}
\newlabel{iv:f46:part:middle-map@cref}{{[section][5][]5}{[1][226][]226}{}{}{}}
\newlabel{iv:f46:eq:F46.16}{{5.112}{226}{The full middle-map inverses}{equation.5.112}{}}
\newlabel{iv:f46:eq:F46.16@cref}{{[equation][112][5]5.112}{[1][226][]226}{}{}{}}
\newlabel{iv:f46:eq:F46.17}{{5.113}{227}{The full middle-map inverses}{equation.5.113}{}}
\newlabel{iv:f46:eq:F46.17@cref}{{[equation][113][5]5.113}{[1][226][]227}{}{}{}}
\newlabel{iv:f46:part:outer-maps}{{5}{227}{All outer maps and their integral reduction}{section*.82}{}}
\newlabel{iv:f46:part:outer-maps@cref}{{[section][5][]5}{[1][227][]227}{}{}{}}
\newlabel{iv:f46:eq:F46.18}{{5.114}{227}{All outer maps and their integral reduction}{equation.5.114}{}}
\newlabel{iv:f46:eq:F46.18@cref}{{[equation][114][5]5.114}{[1][227][]227}{}{}{}}
\newlabel{iv:f46:eq:F46.19}{{5.115}{227}{All outer maps and their integral reduction}{equation.5.115}{}}
\newlabel{iv:f46:eq:F46.19@cref}{{[equation][115][5]5.115}{[1][227][]227}{}{}{}}
\newlabel{iv:f46:part:topology}{{5}{228}{The group presentation and sphere criterion}{section*.84}{}}
\newlabel{iv:f46:part:topology@cref}{{[section][5][]5}{[1][228][]228}{}{}{}}
\newlabel{iv:f46:eq:F46.20}{{5.116}{228}{The group presentation and sphere criterion}{equation.5.116}{}}
\newlabel{iv:f46:eq:F46.20@cref}{{[equation][116][5]5.116}{[1][228][]228}{}{}{}}
\newlabel{night:P3F.47}{{5.40}{229}{Joint type III* and type II caps}{theorem.5.40}{}}
\newlabel{night:P3F.47@cref}{{[theorem][40][5]5.40}{[1][229][]229}{}{}{}}
\newlabel{iv:f47:eq:1}{{5.117}{229}{Joint type III* and type II caps}{equation.5.117}{}}
\newlabel{iv:f47:eq:1@cref}{{[equation][117][5]5.117}{[1][229][]229}{}{}{}}
\newlabel{iv:f47:eq:2}{{5.118}{229}{Joint type III* and type II caps}{equation.5.118}{}}
\newlabel{iv:f47:eq:2@cref}{{[equation][118][5]5.118}{[1][229][]229}{}{}{}}
\newlabel{iv:f47:part:roots}{{1}{229}{The marked sources and finite caps}{section*.85}{}}
\newlabel{iv:f47:part:roots@cref}{{[enumi][1][]1}{[1][229][]229}{}{}{}}
\newlabel{iv:f47:eq:3}{{5.119}{230}{The marked sources and finite caps}{equation.5.119}{}}
\newlabel{iv:f47:eq:3@cref}{{[equation][119][5]5.119}{[1][230][]230}{}{}{}}
\newlabel{iv:f47:eq:4}{{5.120}{230}{The marked sources and finite caps}{equation.5.120}{}}
\newlabel{iv:f47:eq:4@cref}{{[equation][120][5]5.120}{[1][230][]230}{}{}{}}
\newlabel{iv:f47:eq:5}{{5.121}{230}{The marked sources and finite caps}{equation.5.121}{}}
\newlabel{iv:f47:eq:5@cref}{{[equation][121][5]5.121}{[1][230][]230}{}{}{}}
\newlabel{iv:f47:part:lines}{{4}{230}{The marked sources and finite caps}{section*.86}{}}
\newlabel{iv:f47:part:lines@cref}{{[enumi][4][]4}{[1][230][]230}{}{}{}}
\newlabel{iv:f47:eq:6}{{5.122}{231}{The marked sources and finite caps}{equation.5.122}{}}
\newlabel{iv:f47:eq:6@cref}{{[equation][122][5]5.122}{[1][231][]231}{}{}{}}
\newlabel{iv:f47:eq:7}{{5.123}{232}{The marked sources and finite caps}{equation.5.123}{}}
\newlabel{iv:f47:eq:7@cref}{{[equation][123][5]5.123}{[1][232][]232}{}{}{}}
\newlabel{iv:f47:part:norms}{{6}{232}{The marked sources and finite caps}{section*.87}{}}
\newlabel{iv:f47:part:norms@cref}{{[enumi][6][]6}{[1][232][]232}{}{}{}}
\newlabel{iv:f47:eq:8}{{5.124}{233}{The marked sources and finite caps}{equation.5.124}{}}
\newlabel{iv:f47:eq:8@cref}{{[equation][124][5]5.124}{[1][233][]233}{}{}{}}
\newlabel{iv:f47:part:closing}{{8}{233}{The marked sources and finite caps}{section*.88}{}}
\newlabel{iv:f47:part:closing@cref}{{[enumi][8][]8}{[1][233][]233}{}{}{}}
\newlabel{iv:f47:eq:9}{{5.125}{233}{The marked sources and finite caps}{equation.5.125}{}}
\newlabel{iv:f47:eq:9@cref}{{[equation][125][5]5.125}{[1][233][]233}{}{}{}}
\newlabel{iv:f47:part:source-chains}{{8}{233}{The marked sources and finite caps}{section*.89}{}}
\newlabel{iv:f47:part:source-chains@cref}{{[enumi][8][]8}{[1][233][]233}{}{}{}}
\newlabel{iv:f47:item:chains}{{8}{233}{The marked sources and finite caps}{section*.89}{}}
\newlabel{iv:f47:item:chains@cref}{{[enumi][8][]8}{[1][233][]233}{}{}{}}
\newlabel{iv:f47:eq:10}{{5.126}{234}{The marked sources and finite caps}{equation.5.126}{}}
\newlabel{iv:f47:eq:10@cref}{{[equation][126][5]5.126}{[1][234][]234}{}{}{}}
\newlabel{iv:f47:eq:11}{{5.127}{234}{The marked sources and finite caps}{equation.5.127}{}}
\newlabel{iv:f47:eq:11@cref}{{[equation][127][5]5.127}{[1][234][]234}{}{}{}}
\newlabel{iv:f47:part:middle-map}{{10}{235}{The marked sources and finite caps}{section*.90}{}}
\newlabel{iv:f47:part:middle-map@cref}{{[enumi][10][]10}{[1][234][]235}{}{}{}}
\newlabel{iv:f47:eq:12}{{5.128}{235}{The marked sources and finite caps}{equation.5.128}{}}
\newlabel{iv:f47:eq:12@cref}{{[equation][128][5]5.128}{[1][235][]235}{}{}{}}
\newlabel{iv:f47:eq:13}{{5.129}{235}{The marked sources and finite caps}{equation.5.129}{}}
\newlabel{iv:f47:eq:13@cref}{{[equation][129][5]5.129}{[1][235][]235}{}{}{}}
\newlabel{iv:f47:part:outer-maps}{{11}{235}{The marked sources and finite caps}{section*.91}{}}
\newlabel{iv:f47:part:outer-maps@cref}{{[enumi][11][]11}{[1][235][]235}{}{}{}}
\newlabel{iv:f47:eq:14}{{5.130}{236}{The marked sources and finite caps}{equation.5.130}{}}
\newlabel{iv:f47:eq:14@cref}{{[equation][130][5]5.130}{[1][235][]236}{}{}{}}
\newlabel{iv:f47:eq:15}{{5.131}{236}{The marked sources and finite caps}{equation.5.131}{}}
\newlabel{iv:f47:eq:15@cref}{{[equation][131][5]5.131}{[1][236][]236}{}{}{}}
\newlabel{night:P3F.48}{{5.41}{238}{Extra caps on the additive cores}{theorem.5.41}{}}
\newlabel{night:P3F.48@cref}{{[theorem][41][5]5.41}{[1][238][]238}{}{}{}}
\newlabel{iv:f48:part:source}{{1}{238}{The marked sources and finite caps}{section*.92}{}}
\newlabel{iv:f48:part:source@cref}{{[enumi][1][]1}{[1][238][]238}{}{}{}}
\newlabel{iv:f48:eq:1}{{5.132}{238}{The marked sources and finite caps}{equation.5.132}{}}
\newlabel{iv:f48:eq:1@cref}{{[equation][132][5]5.132}{[1][238][]238}{}{}{}}
\newlabel{iv:f48:part:ordinary}{{3}{239}{The marked sources and finite caps}{section*.93}{}}
\newlabel{iv:f48:part:ordinary@cref}{{[enumi][3][]3}{[1][238][]239}{}{}{}}
\newlabel{iv:f48:eq:2}{{5.133}{239}{The marked sources and finite caps}{equation.5.133}{}}
\newlabel{iv:f48:eq:2@cref}{{[equation][133][5]5.133}{[1][239][]239}{}{}{}}
\newlabel{iv:f48:eq:3}{{5.134}{239}{The marked sources and finite caps}{equation.5.134}{}}
\newlabel{iv:f48:eq:3@cref}{{[equation][134][5]5.134}{[1][239][]239}{}{}{}}
\newlabel{iv:f48:part:core-quotient}{{7}{240}{The marked sources and finite caps}{section*.94}{}}
\newlabel{iv:f48:part:core-quotient@cref}{{[enumi][7][]7}{[1][240][]240}{}{}{}}
\newlabel{iv:f48:part:smooth}{{8}{240}{The marked sources and finite caps}{section*.95}{}}
\newlabel{iv:f48:part:smooth@cref}{{[enumi][8][]8}{[1][240][]240}{}{}{}}
\newlabel{iv:f48:eq:4}{{5.135}{240}{The marked sources and finite caps}{equation.5.135}{}}
\newlabel{iv:f48:eq:4@cref}{{[equation][135][5]5.135}{[1][240][]240}{}{}{}}
\newlabel{iv:f48:part:multiplicative}{{9}{241}{The marked sources and finite caps}{section*.96}{}}
\newlabel{iv:f48:part:multiplicative@cref}{{[enumi][9][]9}{[1][240][]241}{}{}{}}
\newlabel{iv:f48:eq:5}{{5.136}{241}{The marked sources and finite caps}{equation.5.136}{}}
\newlabel{iv:f48:eq:5@cref}{{[equation][136][5]5.136}{[1][241][]241}{}{}{}}
\newlabel{iv:f48:part:primes}{{10}{242}{The marked sources and finite caps}{section*.97}{}}
\newlabel{iv:f48:part:primes@cref}{{[enumi][10][]10}{[1][241][]242}{}{}{}}
\newlabel{iv:f48:eq:6}{{5.137}{242}{The marked sources and finite caps}{equation.5.137}{}}
\newlabel{iv:f48:eq:6@cref}{{[equation][137][5]5.137}{[1][241][]242}{}{}{}}
\newlabel{night:P3F.49}{{5.42}{242}{Affine conjugacy on the starred and type-IV roots}{theorem.5.42}{}}
\newlabel{night:P3F.49@cref}{{[theorem][42][5]5.42}{[1][242][]242}{}{}{}}
\newlabel{iv:f49:part:translation}{{1}{243}{The marked sources and finite caps}{section*.98}{}}
\newlabel{iv:f49:part:translation@cref}{{[enumi][1][]1}{[1][242][]243}{}{}{}}
\newlabel{iv:f49:eq:1}{{5.138}{243}{The marked sources and finite caps}{equation.5.138}{}}
\newlabel{iv:f49:eq:1@cref}{{[equation][138][5]5.138}{[1][243][]243}{}{}{}}
\newlabel{iv:f49:part:central}{{2}{243}{The marked sources and finite caps}{section*.99}{}}
\newlabel{iv:f49:part:central@cref}{{[enumi][2][]2}{[1][243][]243}{}{}{}}
\newlabel{iv:f49:part:extension}{{5}{243}{The marked sources and finite caps}{section*.100}{}}
\newlabel{iv:f49:part:extension@cref}{{[enumi][5][]5}{[1][243][]243}{}{}{}}
\newlabel{iv:f49:eq:2}{{5.139}{243}{The marked sources and finite caps}{equation.5.139}{}}
\newlabel{iv:f49:eq:2@cref}{{[equation][139][5]5.139}{[1][243][]243}{}{}{}}
\newlabel{iv:f49:eq:3}{{5.140}{243}{The marked sources and finite caps}{equation.5.140}{}}
\newlabel{iv:f49:eq:3@cref}{{[equation][140][5]5.140}{[1][243][]243}{}{}{}}
\newlabel{iv:f49:part:tate}{{6}{244}{The marked sources and finite caps}{section*.101}{}}
\newlabel{iv:f49:part:tate@cref}{{[enumi][6][]6}{[1][244][]244}{}{}{}}
\newlabel{iv:f49:eq:4}{{5.141}{244}{The marked sources and finite caps}{equation.5.141}{}}
\newlabel{iv:f49:eq:4@cref}{{[equation][141][5]5.141}{[1][244][]244}{}{}{}}
\newlabel{iv:f49:part:moved-centres}{{6}{244}{The marked sources and finite caps}{section*.102}{}}
\newlabel{iv:f49:part:moved-centres@cref}{{[enumi][6][]6}{[1][244][]244}{}{}{}}
\newlabel{iv:f49:part:line}{{6}{245}{The marked sources and finite caps}{section*.103}{}}
\newlabel{iv:f49:part:line@cref}{{[enumi][6][]6}{[1][245][]245}{}{}{}}
\newlabel{iv:f49:part:phase}{{8}{245}{The marked sources and finite caps}{section*.104}{}}
\newlabel{iv:f49:part:phase@cref}{{[enumi][8][]8}{[1][245][]245}{}{}{}}
\newlabel{iv:f49:eq:5}{{5.142}{245}{The marked sources and finite caps}{equation.5.142}{}}
\newlabel{iv:f49:eq:5@cref}{{[equation][142][5]5.142}{[1][245][]245}{}{}{}}
\newlabel{night:P3F.50}{{5.43}{246}{Inverse action and parameter reversal}{theorem.5.43}{}}
\newlabel{night:P3F.50@cref}{{[theorem][43][5]5.43}{[1][246][]246}{}{}{}}
\newlabel{iv:f50:part:line-inverse}{{5}{246}{The full inverse line arrow}{section*.106}{}}
\newlabel{iv:f50:part:line-inverse@cref}{{[section][5][]5}{[1][246][]246}{}{}{}}
\newlabel{iv:f50:eq:EX.1}{{5.143}{246}{The full inverse line arrow}{equation.5.143}{}}
\newlabel{iv:f50:eq:EX.1@cref}{{[equation][143][5]5.143}{[1][246][]246}{}{}{}}
\newlabel{iv:f50:part:quotient-caps}{{5}{247}{The quotient family and complete cap groups}{section*.108}{}}
\newlabel{iv:f50:part:quotient-caps@cref}{{[section][5][]5}{[1][247][]247}{}{}{}}
\newlabel{iv:f50:eq:EX.2}{{5.144}{247}{The quotient family and complete cap groups}{equation.5.144}{}}
\newlabel{iv:f50:eq:EX.2@cref}{{[equation][144][5]5.144}{[1][247][]247}{}{}{}}
\newlabel{iv:f50:eq:EX.3}{{5.145}{247}{The quotient family and complete cap groups}{equation.5.145}{}}
\newlabel{iv:f50:eq:EX.3@cref}{{[equation][145][5]5.145}{[1][247][]247}{}{}{}}
\newlabel{iv:f50:eq:EX.4}{{5.146}{247}{The quotient family and complete cap groups}{equation.5.146}{}}
\newlabel{iv:f50:eq:EX.4@cref}{{[equation][146][5]5.146}{[1][247][]247}{}{}{}}
\newlabel{iv:f50:eq:EX.5}{{5.147}{247}{The quotient family and complete cap groups}{equation.5.147}{}}
\newlabel{iv:f50:eq:EX.5@cref}{{[equation][147][5]5.147}{[1][247][]247}{}{}{}}
\newlabel{iv:f50:part:mumford}{{5}{248}{The period map and every Mumford chart}{section*.110}{}}
\newlabel{iv:f50:part:mumford@cref}{{[section][5][]5}{[1][247][]248}{}{}{}}
\newlabel{iv:f50:eq:EX.6}{{5.148}{248}{The period map and every Mumford chart}{equation.5.148}{}}
\newlabel{iv:f50:eq:EX.6@cref}{{[equation][148][5]5.148}{[1][247][]248}{}{}{}}
\newlabel{iv:f50:eq:EX.7}{{5.149}{248}{The period map and every Mumford chart}{equation.5.149}{}}
\newlabel{iv:f50:eq:EX.7@cref}{{[equation][149][5]5.149}{[1][248][]248}{}{}{}}
\newlabel{iv:f50:eq:EX.8}{{5.150}{248}{The period map and every Mumford chart}{equation.5.150}{}}
\newlabel{iv:f50:eq:EX.8@cref}{{[equation][150][5]5.150}{[1][248][]248}{}{}{}}
\newlabel{iv:f50:part:parameter}{{5}{248}{The parameter cylinder and oriented returns}{section*.112}{}}
\newlabel{iv:f50:part:parameter@cref}{{[section][5][]5}{[1][248][]248}{}{}{}}
\newlabel{iv:f50:eq:EX.9}{{5.151}{248}{The parameter cylinder and oriented returns}{equation.5.151}{}}
\newlabel{iv:f50:eq:EX.9@cref}{{[equation][151][5]5.151}{[1][248][]248}{}{}{}}
\newlabel{iv:f50:eq:EX.10}{{5.152}{249}{The parameter cylinder and oriented returns}{equation.5.152}{}}
\newlabel{iv:f50:eq:EX.10@cref}{{[equation][152][5]5.152}{[1][248][]249}{}{}{}}
\newlabel{iv:f50:eq:EX.11}{{5.153}{249}{The parameter cylinder and oriented returns}{equation.5.153}{}}
\newlabel{iv:f50:eq:EX.11@cref}{{[equation][153][5]5.153}{[1][249][]249}{}{}{}}
\newlabel{iv:f50:part:source-inversion}{{5}{249}{Generator relabelling and source inversion}{section*.114}{}}
\newlabel{iv:f50:part:source-inversion@cref}{{[section][5][]5}{[1][249][]249}{}{}{}}
\newlabel{iv:f50:eq:EX.12}{{5.154}{249}{Generator relabelling and source inversion}{equation.5.154}{}}
\newlabel{iv:f50:eq:EX.12@cref}{{[equation][154][5]5.154}{[1][249][]249}{}{}{}}
\newlabel{iv:f50:eq:EX.13}{{5.155}{249}{Generator relabelling and source inversion}{equation.5.155}{}}
\newlabel{iv:f50:eq:EX.13@cref}{{[equation][155][5]5.155}{[1][249][]249}{}{}{}}
\newlabel{iv:f50:eq:EX.14}{{5.156}{250}{Generator relabelling and source inversion}{equation.5.156}{}}
\newlabel{iv:f50:eq:EX.14@cref}{{[equation][156][5]5.156}{[1][250][]250}{}{}{}}
\newlabel{night:P3F.51}{{5.44}{250}{Caps on the full marked source families}{theorem.5.44}{}}
\newlabel{night:P3F.51@cref}{{[theorem][44][5]5.44}{[1][250][]250}{}{}{}}
\newlabel{iv:f51:part:marked-models}{{5}{250}{The two marked source models}{section*.116}{}}
\newlabel{iv:f51:part:marked-models@cref}{{[section][5][]5}{[1][250][]250}{}{}{}}
\newlabel{iv:f51:eq:S51.1}{{5.157}{250}{The two marked source models}{equation.5.157}{}}
\newlabel{iv:f51:eq:S51.1@cref}{{[equation][157][5]5.157}{[1][250][]250}{}{}{}}
\newlabel{iv:f51:eq:S51.2}{{5.158}{251}{The two marked source models}{equation.5.158}{}}
\newlabel{iv:f51:eq:S51.2@cref}{{[equation][158][5]5.158}{[1][251][]251}{}{}{}}
\newlabel{iv:f51:eq:S51.3}{{5.159}{251}{The two marked source models}{equation.5.159}{}}
\newlabel{iv:f51:eq:S51.3@cref}{{[equation][159][5]5.159}{[1][251][]251}{}{}{}}
\newlabel{iv:f51:eq:S51.4}{{5.160}{252}{The two marked source models}{equation.5.160}{}}
\newlabel{iv:f51:eq:S51.4@cref}{{[equation][160][5]5.160}{[1][251][]252}{}{}{}}
\newlabel{iv:f51:eq:S51.5}{{5.161}{252}{The two marked source models}{equation.5.161}{}}
\newlabel{iv:f51:eq:S51.5@cref}{{[equation][161][5]5.161}{[1][252][]252}{}{}{}}
\newlabel{iv:f51:eq:S51.6}{{5.162}{252}{The two marked source models}{equation.5.162}{}}
\newlabel{iv:f51:eq:S51.6@cref}{{[equation][162][5]5.162}{[1][252][]252}{}{}{}}
\newlabel{iv:f51:eq:S51.7}{{5.163}{252}{The two marked source models}{equation.5.163}{}}
\newlabel{iv:f51:eq:S51.7@cref}{{[equation][163][5]5.163}{[1][252][]252}{}{}{}}
\newlabel{iv:f51:part:root-models}{{5}{253}{The full starred root equations}{section*.118}{}}
\newlabel{iv:f51:part:root-models@cref}{{[section][5][]5}{[1][252][]253}{}{}{}}
\newlabel{iv:f51:eq:S51.8}{{5.164}{253}{The full starred root equations}{equation.5.164}{}}
\newlabel{iv:f51:eq:S51.8@cref}{{[equation][164][5]5.164}{[1][252][]253}{}{}{}}
\newlabel{iv:f51:eq:S51.9}{{5.165}{253}{The full starred root equations}{equation.5.165}{}}
\newlabel{iv:f51:eq:S51.9@cref}{{[equation][165][5]5.165}{[1][253][]253}{}{}{}}
\newlabel{iv:f51:eq:S51.10}{{5.166}{254}{The full starred root equations}{equation.5.166}{}}
\newlabel{iv:f51:eq:S51.10@cref}{{[equation][166][5]5.166}{[1][253][]254}{}{}{}}
\newlabel{iv:f51:eq:S51.11}{{5.167}{254}{The full starred root equations}{equation.5.167}{}}
\newlabel{iv:f51:eq:S51.11@cref}{{[equation][167][5]5.167}{[1][254][]254}{}{}{}}
\newlabel{iv:f51:part:cartier-maps}{{5}{254}{The Cartier lines and complete norms}{section*.120}{}}
\newlabel{iv:f51:part:cartier-maps@cref}{{[section][5][]5}{[1][254][]254}{}{}{}}
\newlabel{iv:f51:eq:S51.12}{{5.168}{255}{The Cartier lines and complete norms}{equation.5.168}{}}
\newlabel{iv:f51:eq:S51.12@cref}{{[equation][168][5]5.168}{[1][254][]255}{}{}{}}
\newlabel{iv:f51:eq:S51.13}{{5.169}{255}{The Cartier lines and complete norms}{equation.5.169}{}}
\newlabel{iv:f51:eq:S51.13@cref}{{[equation][169][5]5.169}{[1][255][]255}{}{}{}}
\newlabel{iv:f51:part:other-caps}{{5}{256}{The ordinary additive and quadratic starred caps}{section*.122}{}}
\newlabel{iv:f51:part:other-caps@cref}{{[section][5][]5}{[1][256][]256}{}{}{}}
\newlabel{iv:f51:eq:S51.14}{{5.170}{256}{The ordinary additive and quadratic starred caps}{equation.5.170}{}}
\newlabel{iv:f51:eq:S51.14@cref}{{[equation][170][5]5.170}{[1][256][]256}{}{}{}}
\newlabel{iv:f51:eq:S51.15}{{5.171}{256}{The ordinary additive and quadratic starred caps}{equation.5.171}{}}
\newlabel{iv:f51:eq:S51.15@cref}{{[equation][171][5]5.171}{[1][256][]256}{}{}{}}
\newlabel{iv:f51:part:source-pairs}{{5}{257}{The integral source pairs and page lines}{section*.124}{}}
\newlabel{iv:f51:part:source-pairs@cref}{{[section][5][]5}{[1][257][]257}{}{}{}}
\newlabel{iv:f51:part:scalar}{{5}{258}{The marked scalar parameter}{section*.126}{}}
\newlabel{iv:f51:part:scalar@cref}{{[section][5][]5}{[1][258][]258}{}{}{}}
\newlabel{night:P3F.52}{{5.45}{259}{Invariant vertical divisors and scalar returns}{theorem.5.45}{}}
\newlabel{night:P3F.52@cref}{{[theorem][45][5]5.45}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:part:divisor}{{5}{259}{The invariant divisor and its two line arrows}{section*.128}{}}
\newlabel{iv:f52:part:divisor@cref}{{[section][5][]5}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:eq:VL.1}{{5.172}{259}{The invariant divisor and its two line arrows}{equation.5.172}{}}
\newlabel{iv:f52:eq:VL.1@cref}{{[equation][172][5]5.172}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:eq:VL.2}{{5.173}{259}{The invariant divisor and its two line arrows}{equation.5.173}{}}
\newlabel{iv:f52:eq:VL.2@cref}{{[equation][173][5]5.173}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:eq:VL.3}{{5.174}{259}{The invariant divisor and its two line arrows}{equation.5.174}{}}
\newlabel{iv:f52:eq:VL.3@cref}{{[equation][174][5]5.174}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:eq:VL.4}{{5.175}{259}{The invariant divisor and its two line arrows}{equation.5.175}{}}
\newlabel{iv:f52:eq:VL.4@cref}{{[equation][175][5]5.175}{[1][259][]259}{}{}{}}
\newlabel{iv:f52:eq:VL.5}{{5.176}{260}{The invariant divisor and its two line arrows}{equation.5.176}{}}
\newlabel{iv:f52:eq:VL.5@cref}{{[equation][176][5]5.176}{[1][259][]260}{}{}{}}
\newlabel{iv:f52:part:cone}{{5}{260}{Whole fibres and the selected toric zero}{section*.130}{}}
\newlabel{iv:f52:part:cone@cref}{{[section][5][]5}{[1][260][]260}{}{}{}}
\newlabel{iv:f52:eq:VL.6}{{5.177}{260}{Whole fibres and the selected toric zero}{equation.5.177}{}}
\newlabel{iv:f52:eq:VL.6@cref}{{[equation][177][5]5.177}{[1][260][]260}{}{}{}}
\newlabel{iv:f52:part:root-line}{{5}{261}{The effective cap and its root-line evaluation}{section*.132}{}}
\newlabel{iv:f52:part:root-line@cref}{{[section][5][]5}{[1][261][]261}{}{}{}}
\newlabel{iv:f52:eq:VL.7}{{5.178}{261}{The effective cap and its root-line evaluation}{equation.5.178}{}}
\newlabel{iv:f52:eq:VL.7@cref}{{[equation][178][5]5.178}{[1][261][]261}{}{}{}}
\newlabel{iv:f52:part:return}{{5}{263}{Pages, full products and the endpoint square}{section*.134}{}}
\newlabel{iv:f52:part:return@cref}{{[section][5][]5}{[1][263][]263}{}{}{}}
\newlabel{iv:f52:eq:VL.8}{{5.179}{263}{Pages, full products and the endpoint square}{equation.5.179}{}}
\newlabel{iv:f52:eq:VL.8@cref}{{[equation][179][5]5.179}{[1][263][]263}{}{}{}}
\newlabel{night:P3F.54}{{5.46}{264}{A selected-node loop and its marked closing}{theorem.5.46}{}}
\newlabel{night:P3F.54@cref}{{[theorem][46][5]5.46}{[1][264][]264}{}{}{}}
\newlabel{iv:f54:part:selected-node}{{5}{265}{The selected-node parameter}{section*.135}{}}
\newlabel{iv:f54:part:selected-node@cref}{{[section][5][]5}{[1][265][]265}{}{}{}}
\newlabel{iv:f54:eq:SM.1}{{5.180}{265}{The selected-node parameter}{equation.5.180}{}}
\newlabel{iv:f54:eq:SM.1@cref}{{[equation][180][5]5.180}{[1][265][]265}{}{}{}}
\newlabel{iv:f54:eq:SM.2}{{5.181}{265}{The selected-node parameter}{equation.5.181}{}}
\newlabel{iv:f54:eq:SM.2@cref}{{[equation][181][5]5.181}{[1][265][]265}{}{}{}}
\newlabel{iv:f54:eq:SM.3}{{5.182}{265}{The selected-node parameter}{equation.5.182}{}}
\newlabel{iv:f54:eq:SM.3@cref}{{[equation][182][5]5.182}{[1][265][]265}{}{}{}}
\newlabel{iv:f54:part:local-family}{{5}{265}{The local proper family}{section*.136}{}}
\newlabel{iv:f54:part:local-family@cref}{{[section][5][]5}{[1][265][]265}{}{}{}}
\newlabel{iv:f54:part:node-chart}{{5}{266}{The nodal chart and its continuation}{section*.137}{}}
\newlabel{iv:f54:part:node-chart@cref}{{[section][5][]5}{[1][266][]266}{}{}{}}
\newlabel{iv:f54:eq:SM.4}{{5.183}{266}{The nodal chart and its continuation}{equation.5.183}{}}
\newlabel{iv:f54:eq:SM.4@cref}{{[equation][183][5]5.183}{[1][266][]266}{}{}{}}
\newlabel{iv:f54:eq:SM.5}{{5.184}{266}{The nodal chart and its continuation}{equation.5.184}{}}
\newlabel{iv:f54:eq:SM.5@cref}{{[equation][184][5]5.184}{[1][266][]266}{}{}{}}
\newlabel{iv:f54:eq:SM.6}{{5.185}{267}{The nodal chart and its continuation}{equation.5.185}{}}
\newlabel{iv:f54:eq:SM.6@cref}{{[equation][185][5]5.185}{[1][266][]267}{}{}{}}
\newlabel{iv:f54:part:tate-line}{{5}{267}{The full Tate, line and fan transition}{section*.138}{}}
\newlabel{iv:f54:part:tate-line@cref}{{[section][5][]5}{[1][267][]267}{}{}{}}
\newlabel{iv:f54:eq:SM.7}{{5.186}{267}{The full Tate, line and fan transition}{equation.5.186}{}}
\newlabel{iv:f54:eq:SM.7@cref}{{[equation][186][5]5.186}{[1][267][]267}{}{}{}}
\newlabel{iv:f54:eq:SM.8}{{5.187}{267}{The full Tate, line and fan transition}{equation.5.187}{}}
\newlabel{iv:f54:eq:SM.8@cref}{{[equation][187][5]5.187}{[1][267][]267}{}{}{}}
\newlabel{iv:f54:eq:SM.9}{{5.188}{267}{The full Tate, line and fan transition}{equation.5.188}{}}
\newlabel{iv:f54:eq:SM.9@cref}{{[equation][188][5]5.188}{[1][267][]267}{}{}{}}
\newlabel{iv:f54:eq:SM.10}{{5.189}{268}{The full Tate, line and fan transition}{equation.5.189}{}}
\newlabel{iv:f54:eq:SM.10@cref}{{[equation][189][5]5.189}{[1][267][]268}{}{}{}}
\newlabel{iv:f54:eq:SM.11}{{5.190}{268}{The full Tate, line and fan transition}{equation.5.190}{}}
\newlabel{iv:f54:eq:SM.11@cref}{{[equation][190][5]5.190}{[1][268][]268}{}{}{}}
\newlabel{iv:f54:eq:SM.12}{{5.191}{268}{The full Tate, line and fan transition}{equation.5.191}{}}
\newlabel{iv:f54:eq:SM.12@cref}{{[equation][191][5]5.191}{[1][268][]268}{}{}{}}
\newlabel{iv:f54:eq:SM.13}{{5.192}{268}{The full Tate, line and fan transition}{equation.5.192}{}}
\newlabel{iv:f54:eq:SM.13@cref}{{[equation][192][5]5.192}{[1][268][]268}{}{}{}}
\newlabel{night:P3F.55}{{5.47}{269}{The oriented lifted source-cusp link}{theorem.5.47}{}}
\newlabel{night:P3F.55@cref}{{[theorem][47][5]5.47}{[1][269][]269}{}{}{}}
\newlabel{iv:f55:eq:CL.1}{{5.193}{269}{The oriented lifted source-cusp link}{equation.5.193}{}}
\newlabel{iv:f55:eq:CL.1@cref}{{[equation][193][5]5.193}{[1][269][]269}{}{}{}}
\newlabel{iv:f55:eq:CL.2}{{5.194}{269}{The oriented lifted source-cusp link}{equation.5.194}{}}
\newlabel{iv:f55:eq:CL.2@cref}{{[equation][194][5]5.194}{[1][269][]269}{}{}{}}
\newlabel{iv:f55:part:link}{{5}{269}{The sphere, immersion and double locus}{section*.139}{}}
\newlabel{iv:f55:part:link@cref}{{[section][5][]5}{[1][269][]269}{}{}{}}
\newlabel{iv:f55:eq:CL.3}{{5.195}{269}{The sphere, immersion and double locus}{equation.5.195}{}}
\newlabel{iv:f55:eq:CL.3@cref}{{[equation][195][5]5.195}{[1][269][]269}{}{}{}}
\newlabel{iv:f55:eq:CL.4}{{5.196}{270}{The sphere, immersion and double locus}{equation.5.196}{}}
\newlabel{iv:f55:eq:CL.4@cref}{{[equation][196][5]5.196}{[1][270][]270}{}{}{}}
\newlabel{iv:f55:part:double-link}{{5}{270}{The oriented double link and its push}{section*.140}{}}
\newlabel{iv:f55:part:double-link@cref}{{[section][5][]5}{[1][270][]270}{}{}{}}
\newlabel{iv:f55:eq:CL.5}{{5.197}{270}{The oriented double link and its push}{equation.5.197}{}}
\newlabel{iv:f55:eq:CL.5@cref}{{[equation][197][5]5.197}{[1][270][]270}{}{}{}}
\newlabel{iv:f55:eq:CL.6}{{5.198}{270}{The oriented double link and its push}{equation.5.198}{}}
\newlabel{iv:f55:eq:CL.6@cref}{{[equation][198][5]5.198}{[1][270][]270}{}{}{}}
\newlabel{iv:f55:eq:CL.7}{{5.199}{270}{The oriented double link and its push}{equation.5.199}{}}
\newlabel{iv:f55:eq:CL.7@cref}{{[equation][199][5]5.199}{[1][270][]270}{}{}{}}
\newlabel{iv:f55:eq:CL.8}{{5.200}{271}{The oriented double link and its push}{equation.5.200}{}}
\newlabel{iv:f55:eq:CL.8@cref}{{[equation][200][5]5.200}{[1][271][]271}{}{}{}}
\newlabel{iv:f55:eq:CL.9}{{5.201}{271}{The oriented double link and its push}{equation.5.201}{}}
\newlabel{iv:f55:eq:CL.9@cref}{{[equation][201][5]5.201}{[1][271][]271}{}{}{}}
\newlabel{iv:f55:eq:CL.10}{{5.202}{271}{The oriented double link and its push}{equation.5.202}{}}
\newlabel{iv:f55:eq:CL.10@cref}{{[equation][202][5]5.202}{[1][271][]271}{}{}{}}
\newlabel{iv:f55:part:stiefel}{{5}{271}{The Stiefel and quaternion maps}{section*.141}{}}
\newlabel{iv:f55:part:stiefel@cref}{{[section][5][]5}{[1][271][]271}{}{}{}}
\newlabel{iv:f55:eq:CL.11}{{5.203}{271}{The Stiefel and quaternion maps}{equation.5.203}{}}
\newlabel{iv:f55:eq:CL.11@cref}{{[equation][203][5]5.203}{[1][271][]271}{}{}{}}
\newlabel{iv:f55:eq:CL.12}{{5.204}{272}{The Stiefel and quaternion maps}{equation.5.204}{}}
\newlabel{iv:f55:eq:CL.12@cref}{{[equation][204][5]5.204}{[1][272][]272}{}{}{}}
\newlabel{iv:f55:eq:CL.13}{{5.205}{272}{The Stiefel and quaternion maps}{equation.5.205}{}}
\newlabel{iv:f55:eq:CL.13@cref}{{[equation][205][5]5.205}{[1][272][]272}{}{}{}}
\newlabel{iv:f55:eq:CL.14}{{5.206}{272}{The Stiefel and quaternion maps}{equation.5.206}{}}
\newlabel{iv:f55:eq:CL.14@cref}{{[equation][206][5]5.206}{[1][272][]272}{}{}{}}
\newlabel{iv:f55:part:invariant}{{5}{272}{The lifted-link invariant}{section*.142}{}}
\newlabel{iv:f55:part:invariant@cref}{{[section][5][]5}{[1][272][]272}{}{}{}}
\newlabel{iv:f55:eq:CL.15}{{5.207}{272}{The lifted-link invariant}{equation.5.207}{}}
\newlabel{iv:f55:eq:CL.15@cref}{{[equation][207][5]5.207}{[1][272][]272}{}{}{}}
\newlabel{iv:f55:part:seifert}{{5}{273}{The Seifert-surface convention}{section*.143}{}}
\newlabel{iv:f55:part:seifert@cref}{{[section][5][]5}{[1][272][]273}{}{}{}}
\newlabel{iv:f55:eq:CL.16}{{5.208}{273}{The Seifert-surface convention}{equation.5.208}{}}
\newlabel{iv:f55:eq:CL.16@cref}{{[equation][208][5]5.208}{[1][273][]273}{}{}{}}
\newlabel{iv:f55:eq:CL.17}{{5.209}{273}{The Seifert-surface convention}{equation.5.209}{}}
\newlabel{iv:f55:eq:CL.17@cref}{{[equation][209][5]5.209}{[1][273][]273}{}{}{}}
\newlabel{iv:f55:eq:CL.18}{{5.210}{273}{The Seifert-surface convention}{equation.5.210}{}}
\newlabel{iv:f55:eq:CL.18@cref}{{[equation][210][5]5.210}{[1][273][]273}{}{}{}}
\newlabel{iv:f55:eq:CL.19}{{5.211}{273}{The Seifert-surface convention}{equation.5.211}{}}
\newlabel{iv:f55:eq:CL.19@cref}{{[equation][211][5]5.211}{[1][273][]273}{}{}{}}
\newlabel{night:P3F.56}{{5.48}{274}{The selected-cusp source return}{theorem.5.48}{}}
\newlabel{night:P3F.56@cref}{{[theorem][48][5]5.48}{[1][274][]274}{}{}{}}
\newlabel{iv:f56:part:normalization}{{5}{275}{The normalization and ordered critical braid}{section*.144}{}}
\newlabel{iv:f56:part:normalization@cref}{{[section][5][]5}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.1}{{5.212}{275}{The normalization and ordered critical braid}{equation.5.212}{}}
\newlabel{iv:f56:eq:SC.1@cref}{{[equation][212][5]5.212}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.2}{{5.213}{275}{The normalization and ordered critical braid}{equation.5.213}{}}
\newlabel{iv:f56:eq:SC.2@cref}{{[equation][213][5]5.213}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.3}{{5.214}{275}{The normalization and ordered critical braid}{equation.5.214}{}}
\newlabel{iv:f56:eq:SC.3@cref}{{[equation][214][5]5.214}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.4}{{5.215}{275}{The normalization and ordered critical braid}{equation.5.215}{}}
\newlabel{iv:f56:eq:SC.4@cref}{{[equation][215][5]5.215}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.5}{{5.216}{275}{The normalization and ordered critical braid}{equation.5.216}{}}
\newlabel{iv:f56:eq:SC.5@cref}{{[equation][216][5]5.216}{[1][275][]275}{}{}{}}
\newlabel{iv:f56:eq:SC.6}{{5.217}{276}{The normalization and ordered critical braid}{equation.5.217}{}}
\newlabel{iv:f56:eq:SC.6@cref}{{[equation][217][5]5.217}{[1][275][]276}{}{}{}}
\newlabel{iv:f56:part:pencil}{{5}{276}{The compact pencil and its integral plumbing}{section*.145}{}}
\newlabel{iv:f56:part:pencil@cref}{{[section][5][]5}{[1][276][]276}{}{}{}}
\newlabel{iv:f56:eq:SC.7}{{5.218}{276}{The compact pencil and its integral plumbing}{equation.5.218}{}}
\newlabel{iv:f56:eq:SC.7@cref}{{[equation][218][5]5.218}{[1][276][]276}{}{}{}}
\newlabel{iv:f56:eq:SC.8}{{5.219}{276}{The compact pencil and its integral plumbing}{equation.5.219}{}}
\newlabel{iv:f56:eq:SC.8@cref}{{[equation][219][5]5.219}{[1][276][]276}{}{}{}}
\newlabel{iv:f56:eq:SC.9}{{5.220}{277}{The compact pencil and its integral plumbing}{equation.5.220}{}}
\newlabel{iv:f56:eq:SC.9@cref}{{[equation][220][5]5.220}{[1][276][]277}{}{}{}}
\newlabel{iv:f56:part:ambient-product}{{5}{277}{The ambient orbit product and embedded trace}{section*.146}{}}
\newlabel{iv:f56:part:ambient-product@cref}{{[section][5][]5}{[1][277][]277}{}{}{}}
\newlabel{iv:f56:eq:SC.10}{{5.221}{278}{The ambient orbit product and embedded trace}{equation.5.221}{}}
\newlabel{iv:f56:eq:SC.10@cref}{{[equation][221][5]5.221}{[1][278][]278}{}{}{}}
\newlabel{iv:f56:eq:SC.10a}{{5.222}{278}{The ambient orbit product and embedded trace}{equation.5.222}{}}
\newlabel{iv:f56:eq:SC.10a@cref}{{[equation][222][5]5.222}{[1][278][]278}{}{}{}}
\newlabel{iv:f56:eq:SC.11}{{5.223}{279}{The ambient orbit product and embedded trace}{equation.5.223}{}}
\newlabel{iv:f56:eq:SC.11@cref}{{[equation][223][5]5.223}{[1][279][]279}{}{}{}}
\newlabel{iv:f56:eq:SC.11a}{{5.224}{279}{The ambient orbit product and embedded trace}{equation.5.224}{}}
\newlabel{iv:f56:eq:SC.11a@cref}{{[equation][224][5]5.224}{[1][279][]279}{}{}{}}
\newlabel{iv:f56:part:normal-line}{{5}{280}{The normal spinor and extending circle line}{section*.147}{}}
\newlabel{iv:f56:part:normal-line@cref}{{[section][5][]5}{[1][280][]280}{}{}{}}
\newlabel{iv:f56:eq:SC.12}{{5.225}{280}{The normal spinor and extending circle line}{equation.5.225}{}}
\newlabel{iv:f56:eq:SC.12@cref}{{[equation][225][5]5.225}{[1][280][]280}{}{}{}}
\newlabel{iv:f56:eq:SC.13}{{5.226}{280}{The normal spinor and extending circle line}{equation.5.226}{}}
\newlabel{iv:f56:eq:SC.13@cref}{{[equation][226][5]5.226}{[1][280][]280}{}{}{}}
\newlabel{iv:f56:eq:SC.14}{{5.227}{281}{The normal spinor and extending circle line}{equation.5.227}{}}
\newlabel{iv:f56:eq:SC.14@cref}{{[equation][227][5]5.227}{[1][281][]281}{}{}{}}
\newlabel{iv:f56:eq:SC.15}{{5.228}{281}{The normal spinor and extending circle line}{equation.5.228}{}}
\newlabel{iv:f56:eq:SC.15@cref}{{[equation][228][5]5.228}{[1][281][]281}{}{}{}}
\newlabel{iv:f56:eq:SC.15a}{{5.229}{282}{The normal spinor and extending circle line}{equation.5.229}{}}
\newlabel{iv:f56:eq:SC.15a@cref}{{[equation][229][5]5.229}{[1][282][]282}{}{}{}}
\newlabel{iv:f56:part:excision}{{5}{282}{Excision, caps and the transfer sign}{section*.148}{}}
\newlabel{iv:f56:part:excision@cref}{{[section][5][]5}{[1][282][]282}{}{}{}}
\newlabel{iv:f56:eq:SC.16}{{5.230}{283}{Excision, caps and the transfer sign}{equation.5.230}{}}
\newlabel{iv:f56:eq:SC.16@cref}{{[equation][230][5]5.230}{[1][283][]283}{}{}{}}
\newlabel{iv:f56:eq:SC.16a}{{5.231}{283}{Excision, caps and the transfer sign}{equation.5.231}{}}
\newlabel{iv:f56:eq:SC.16a@cref}{{[equation][231][5]5.231}{[1][283][]283}{}{}{}}
\newlabel{iv:f56:eq:SC.17}{{5.232}{284}{Excision, caps and the transfer sign}{equation.5.232}{}}
\newlabel{iv:f56:eq:SC.17@cref}{{[equation][232][5]5.232}{[1][284][]284}{}{}{}}
\newlabel{iv:f56:eq:SC.18}{{5.233}{284}{Excision, caps and the transfer sign}{equation.5.233}{}}
\newlabel{iv:f56:eq:SC.18@cref}{{[equation][233][5]5.233}{[1][284][]284}{}{}{}}
\newlabel{iv:f56:part:return}{{5}{285}{The physical return and descent obstruction}{section*.149}{}}
\newlabel{iv:f56:part:return@cref}{{[section][5][]5}{[1][285][]285}{}{}{}}
\newlabel{iv:f56:eq:SC.19}{{5.234}{285}{The physical return and descent obstruction}{equation.5.234}{}}
\newlabel{iv:f56:eq:SC.19@cref}{{[equation][234][5]5.234}{[1][285][]285}{}{}{}}
\newlabel{iv:f56:eq:SC.20}{{5.235}{285}{The physical return and descent obstruction}{equation.5.235}{}}
\newlabel{iv:f56:eq:SC.20@cref}{{[equation][235][5]5.235}{[1][285][]285}{}{}{}}
\newlabel{iv:f56:eq:SC.21}{{5.236}{285}{The physical return and descent obstruction}{equation.5.236}{}}
\newlabel{iv:f56:eq:SC.21@cref}{{[equation][236][5]5.236}{[1][285][]285}{}{}{}}
\newlabel{iv:f56:eq:SC.22}{{5.237}{285}{The physical return and descent obstruction}{equation.5.237}{}}
\newlabel{iv:f56:eq:SC.22@cref}{{[equation][237][5]5.237}{[1][285][]285}{}{}{}}
\newlabel{iv:sec:free-return}{{6}{286}{The free return index}{section.6}{}}
\newlabel{iv:sec:free-return@cref}{{[section][6][]6}{[1][286][]286}{}{}{}}
\newlabel{night:P3K.5}{{6.1}{286}{Boundary connecting classes and the page-line square}{lemma.6.1}{}}
\newlabel{night:P3K.5@cref}{{[lemma][1][6]6.1}{[1][286][]286}{}{}{}}
\newlabel{night:P3K.7}{{6.2}{286}{The reference return index}{theorem.6.2}{}}
\newlabel{night:P3K.7@cref}{{[theorem][2][6]6.2}{[1][286][]286}{}{}{}}
\newlabel{night:P3K.9}{{6.3}{288}{The rotating normal frame and its characteristic pair}{proposition.6.3}{}}
\newlabel{night:P3K.9@cref}{{[proposition][3][6]6.3}{[1][288][]288}{}{}{}}
\newlabel{night:P3K.8}{{6.4}{291}{The analytic symbol on the capped elliptic page}{proposition.6.4}{}}
\newlabel{night:P3K.8@cref}{{[proposition][4][6]6.4}{[1][291][]291}{}{}{}}
\newlabel{iv:sec:higher-parameters}{{7}{294}{Higher logarithmic parameters}{section.7}{}}
\newlabel{iv:sec:higher-parameters@cref}{{[section][7][]7}{[1][293][]294}{}{}{}}
\newlabel{night:P3K.11}{{7.1}{294}{Higher logarithmic parameters and their return}{theorem.7.1}{}}
\newlabel{night:P3K.11@cref}{{[theorem][1][7]7.1}{[1][293][]294}{}{}{}}
\newlabel{iv:k11:eq:closing-cocycle}{{7.1}{297}{Higher logarithmic parameters}{equation.7.1}{}}
\newlabel{iv:k11:eq:closing-cocycle@cref}{{[equation][1][7]7.1}{[1][297][]297}{}{}{}}
\newlabel{iv:k11:eq:closing-map}{{7.2}{298}{Higher logarithmic parameters}{equation.7.2}{}}
\newlabel{iv:k11:eq:closing-map@cref}{{[equation][2][7]7.2}{[1][298][]298}{}{}{}}
\newlabel{iv:sec:circle-components}{{8}{301}{Circle quotients and component cycles}{section.8}{}}
\newlabel{iv:sec:circle-components@cref}{{[section][8][]8}{[1][300][]301}{}{}{}}
\newlabel{night:P3K.12}{{8.1}{301}{Elliptic fixed curves under smooth cyclic descent}{lemma.8.1}{}}
\newlabel{night:P3K.12@cref}{{[lemma][1][8]8.1}{[1][300][]301}{}{}{}}
\newlabel{night:P3K.13}{{8.2}{302}{The orbit mapping torus and its component cycles}{proposition.8.2}{}}
\newlabel{night:P3K.13@cref}{{[proposition][2][8]8.2}{[1][302][]302}{}{}{}}
\newlabel{iv:sec:affine-caps}{{9}{304}{Line lifts and affine root caps}{section.9}{}}
\newlabel{iv:sec:affine-caps@cref}{{[section][9][]9}{[1][304][]304}{}{}{}}
\newlabel{night:P3K.14}{{9.1}{304}{Whole-fibre linearizations and section height}{lemma.9.1}{}}
\newlabel{night:P3K.14@cref}{{[lemma][1][9]9.1}{[1][304][]304}{}{}{}}
\newlabel{night:P3K.15}{{9.2}{305}{Affine root caps and their orbit lines}{proposition.9.2}{}}
\newlabel{night:P3K.15@cref}{{[proposition][2][9]9.2}{[1][305][]305}{}{}{}}
\newlabel{iv:sec:seifert-multiplicities}{{10}{308}{Seifert projections and root multiplicities}{section.10}{}}
\newlabel{iv:sec:seifert-multiplicities@cref}{{[section][10][]10}{[1][308][]308}{}{}{}}
\newlabel{night:P3K.16}{{10.1}{308}{The global Seifert projection}{theorem.10.1}{}}
\newlabel{night:P3K.16@cref}{{[theorem][1][10]10.1}{[1][308][]308}{}{}{}}
\newlabel{iv:eq:char:P3K.16.1}{{10.1}{308}{The global Seifert projection}{equation.10.1}{}}
\newlabel{iv:eq:char:P3K.16.1@cref}{{[equation][1][10]10.1}{[1][308][]308}{}{}{}}
\newlabel{iv:eq:char:P3K.16.2}{{10.2}{309}{Seifert projections and root multiplicities}{equation.10.2}{}}
\newlabel{iv:eq:char:P3K.16.2@cref}{{[equation][2][10]10.2}{[1][309][]309}{}{}{}}
\newlabel{iv:eq:char:P3K.16.3}{{10.3}{310}{Seifert projections and root multiplicities}{equation.10.3}{}}
\newlabel{iv:eq:char:P3K.16.3@cref}{{[equation][3][10]10.3}{[1][310][]310}{}{}{}}
\newlabel{iv:eq:char:P3K.16.4}{{10.4}{311}{Seifert projections and root multiplicities}{equation.10.4}{}}
\newlabel{iv:eq:char:P3K.16.4@cref}{{[equation][4][10]10.4}{[1][311][]311}{}{}{}}
\newlabel{night:P3K.18}{{10.2}{311}{Primitivity of source-fibre multiplicities}{lemma.10.2}{}}
\newlabel{night:P3K.18@cref}{{[lemma][2][10]10.2}{[1][311][]311}{}{}{}}
\newlabel{night:P3K.19}{{10.3}{312}{Reduced root fibres and the finite kernel}{proposition.10.3}{}}
\newlabel{night:P3K.19@cref}{{[proposition][3][10]10.3}{[1][312][]312}{}{}{}}
\newlabel{iv:eq:char:P3K.19.1}{{10.5}{312}{Reduced root fibres and the finite kernel}{equation.10.5}{}}
\newlabel{iv:eq:char:P3K.19.1@cref}{{[equation][5][10]10.5}{[1][312][]312}{}{}{}}
\newlabel{iv:eq:char:P3K.19.2}{{10.6}{313}{Seifert projections and root multiplicities}{equation.10.6}{}}
\newlabel{iv:eq:char:P3K.19.2@cref}{{[equation][6][10]10.6}{[1][313][]313}{}{}{}}
\newlabel{iv:eq:char:P3K.19.3}{{10.7}{314}{Seifert projections and root multiplicities}{equation.10.7}{}}
\newlabel{iv:eq:char:P3K.19.3@cref}{{[equation][7][10]10.7}{[1][314][]314}{}{}{}}
\newlabel{iv:sec:whole-zero-restrictions}{{11}{315}{Whole-fibre zeros and rank-one source restrictions}{section.11}{}}
\newlabel{iv:sec:whole-zero-restrictions@cref}{{[section][11][]11}{[1][314][]315}{}{}{}}
\newlabel{night:P3K.20}{{11.1}{315}{The whole-zero period determinant}{theorem.11.1}{}}
\newlabel{night:P3K.20@cref}{{[theorem][1][11]11.1}{[1][314][]315}{}{}{}}
\newlabel{iv:eq:char:P3K.20.1}{{11.1}{315}{Whole-fibre zeros and rank-one source restrictions}{equation.11.1}{}}
\newlabel{iv:eq:char:P3K.20.1@cref}{{[equation][1][11]11.1}{[1][315][]315}{}{}{}}
\newlabel{iv:eq:char:P3K.20.2}{{11.2}{315}{Whole-fibre zeros and rank-one source restrictions}{equation.11.2}{}}
\newlabel{iv:eq:char:P3K.20.2@cref}{{[equation][2][11]11.2}{[1][315][]315}{}{}{}}
\newlabel{iv:eq:char:P3K.20.3}{{11.3}{318}{Whole-fibre zeros and rank-one source restrictions}{equation.11.3}{}}
\newlabel{iv:eq:char:P3K.20.3@cref}{{[equation][3][11]11.3}{[1][318][]318}{}{}{}}
\newlabel{night:P3K.21}{{11.2}{319}{Rank-one source restrictions and the quadratic starred cap}{proposition.11.2}{}}
\newlabel{night:P3K.21@cref}{{[proposition][2][11]11.2}{[1][319][]319}{}{}{}}
\newlabel{iv:eq:char:P3K.21.1}{{11.4}{319}{Rank-one source restrictions and the quadratic starred cap}{equation.11.4}{}}
\newlabel{iv:eq:char:P3K.21.1@cref}{{[equation][4][11]11.4}{[1][319][]319}{}{}{}}
\newlabel{iv:eq:char:P3K.21.2}{{11.5}{320}{Whole-fibre zeros and rank-one source restrictions}{equation.11.5}{}}
\newlabel{iv:eq:char:P3K.21.2@cref}{{[equation][5][11]11.5}{[1][320][]320}{}{}{}}
\newlabel{iv:sec:one-additive-cap}{{12}{321}{One additive cap}{section.12}{}}
\newlabel{iv:sec:one-additive-cap@cref}{{[section][12][]12}{[1][321][]321}{}{}{}}
\newlabel{night:P3K.26}{{12.1}{321}{Return values for one additive cap}{theorem.12.1}{}}
\newlabel{night:P3K.26@cref}{{[theorem][1][12]12.1}{[1][321][]321}{}{}{}}
\newlabel{iv:proof:K26:part-1}{{{1}}{321}{One additive cap}{Item.792}{}}
\newlabel{iv:proof:K26:part-1@cref}{{[enumi][1][]{1}}{[1][321][]321}{}{}{}}
\newlabel{iv:eq:char:AR.1}{{12.1}{321}{One additive cap}{equation.12.1}{}}
\newlabel{iv:eq:char:AR.1@cref}{{[equation][1][12]12.1}{[1][321][]321}{}{}{}}
\newlabel{iv:eq:char:AR.2}{{12.2}{321}{One additive cap}{equation.12.2}{}}
\newlabel{iv:eq:char:AR.2@cref}{{[equation][2][12]12.2}{[1][321][]321}{}{}{}}
\newlabel{iv:eq:char:AR.3}{{12.3}{322}{One additive cap}{equation.12.3}{}}
\newlabel{iv:eq:char:AR.3@cref}{{[equation][3][12]12.3}{[1][321][]322}{}{}{}}
\newlabel{iv:eq:char:AR.4}{{12.4}{322}{One additive cap}{equation.12.4}{}}
\newlabel{iv:eq:char:AR.4@cref}{{[equation][4][12]12.4}{[1][321][]322}{}{}{}}
\newlabel{iv:eq:char:AR.5}{{12.5}{322}{One additive cap}{equation.12.5}{}}
\newlabel{iv:eq:char:AR.5@cref}{{[equation][5][12]12.5}{[1][322][]322}{}{}{}}
\newlabel{iv:proof:K26:part-2}{{{2}}{322}{One additive cap}{Item.797}{}}
\newlabel{iv:proof:K26:part-2@cref}{{[enumi][2][]{2}}{[1][322][]322}{}{}{}}
\newlabel{iv:eq:char:AR.6}{{12.6}{322}{One additive cap}{equation.12.6}{}}
\newlabel{iv:eq:char:AR.6@cref}{{[equation][6][12]12.6}{[1][322][]322}{}{}{}}
\newlabel{iv:eq:char:AR.7}{{12.7}{323}{One additive cap}{equation.12.7}{}}
\newlabel{iv:eq:char:AR.7@cref}{{[equation][7][12]12.7}{[1][322][]323}{}{}{}}
\newlabel{iv:eq:char:AR.8}{{12.8}{323}{One additive cap}{equation.12.8}{}}
\newlabel{iv:eq:char:AR.8@cref}{{[equation][8][12]12.8}{[1][323][]323}{}{}{}}
\newlabel{iv:eq:char:AR.9}{{12.9}{323}{One additive cap}{equation.12.9}{}}
\newlabel{iv:eq:char:AR.9@cref}{{[equation][9][12]12.9}{[1][323][]323}{}{}{}}
\newlabel{iv:eq:char:AR.10}{{12.10}{323}{One additive cap}{equation.12.10}{}}
\newlabel{iv:eq:char:AR.10@cref}{{[equation][10][12]12.10}{[1][323][]323}{}{}{}}
\newlabel{iv:proof:K26:part-3}{{{3}}{323}{One additive cap}{Item.801}{}}
\newlabel{iv:proof:K26:part-3@cref}{{[enumi][3][]{3}}{[1][323][]323}{}{}{}}
\newlabel{iv:k26:part:degree-compression}{{{{(b)}}}{323}{One additive cap}{section*.150}{}}
\newlabel{iv:k26:part:degree-compression@cref}{{[enumii][2][3]{{(b)}}}{[1][323][]323}{}{}{}}
\newlabel{iv:eq:char:AR.11}{{12.11}{325}{One additive cap}{equation.12.11}{}}
\newlabel{iv:eq:char:AR.11@cref}{{[equation][11][12]12.11}{[1][325][]325}{}{}{}}
\newlabel{iv:proof:K26:part-4}{{{4}}{326}{One additive cap}{Item.808}{}}
\newlabel{iv:proof:K26:part-4@cref}{{[enumi][4][]{4}}{[1][326][]326}{}{}{}}
\newlabel{iv:eq:char:AR.12}{{12.12}{326}{One additive cap}{equation.12.12}{}}
\newlabel{iv:eq:char:AR.12@cref}{{[equation][12][12]12.12}{[1][326][]326}{}{}{}}
\newlabel{iv:proof:K26:part-5}{{{5}}{326}{One additive cap}{Item.811}{}}
\newlabel{iv:proof:K26:part-5@cref}{{[enumi][5][]{5}}{[1][326][]326}{}{}{}}
\newlabel{iv:eq:char:AR.13}{{12.13}{326}{One additive cap}{equation.12.13}{}}
\newlabel{iv:eq:char:AR.13@cref}{{[equation][13][12]12.13}{[1][326][]326}{}{}{}}
\newlabel{iv:eq:char:AR.14}{{12.14}{326}{One additive cap}{equation.12.14}{}}
\newlabel{iv:eq:char:AR.14@cref}{{[equation][14][12]12.14}{[1][326][]326}{}{}{}}
\newlabel{iv:sec:two-additive-caps}{{13}{327}{Two additive caps}{section.13}{}}
\newlabel{iv:sec:two-additive-caps@cref}{{[section][13][]13}{[1][327][]327}{}{}{}}
\newlabel{night:P3K.28}{{13.1}{327}{Return values for two additive caps}{theorem.13.1}{}}
\newlabel{night:P3K.28@cref}{{[theorem][1][13]13.1}{[1][327][]327}{}{}{}}
\newlabel{iv:proof:K28:part-1}{{{1}}{328}{Two additive caps}{Item.814}{}}
\newlabel{iv:proof:K28:part-1@cref}{{[enumi][1][]{1}}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.1}{{13.1}{328}{Two additive caps}{equation.13.1}{}}
\newlabel{iv:eq:char:K28.1@cref}{{[equation][1][13]13.1}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.2}{{13.2}{328}{Two additive caps}{equation.13.2}{}}
\newlabel{iv:eq:char:K28.2@cref}{{[equation][2][13]13.2}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.3}{{13.3}{328}{Two additive caps}{equation.13.3}{}}
\newlabel{iv:eq:char:K28.3@cref}{{[equation][3][13]13.3}{[1][328][]328}{}{}{}}
\newlabel{iv:proof:K28:part-2}{{{2}}{328}{Two additive caps}{Item.819}{}}
\newlabel{iv:proof:K28:part-2@cref}{{[enumi][2][]{2}}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.4}{{13.4}{328}{Two additive caps}{equation.13.4}{}}
\newlabel{iv:eq:char:K28.4@cref}{{[equation][4][13]13.4}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.5}{{13.5}{328}{Two additive caps}{equation.13.5}{}}
\newlabel{iv:eq:char:K28.5@cref}{{[equation][5][13]13.5}{[1][328][]328}{}{}{}}
\newlabel{iv:eq:char:K28.6}{{13.6}{329}{Two additive caps}{equation.13.6}{}}
\newlabel{iv:eq:char:K28.6@cref}{{[equation][6][13]13.6}{[1][328][]329}{}{}{}}
\newlabel{iv:eq:char:K28.7}{{13.7}{329}{Two additive caps}{equation.13.7}{}}
\newlabel{iv:eq:char:K28.7@cref}{{[equation][7][13]13.7}{[1][329][]329}{}{}{}}
\newlabel{iv:eq:char:K28.8}{{13.8}{329}{Two additive caps}{equation.13.8}{}}
\newlabel{iv:eq:char:K28.8@cref}{{[equation][8][13]13.8}{[1][329][]329}{}{}{}}
\newlabel{iv:eq:char:K28.9}{{13.9}{329}{Two additive caps}{equation.13.9}{}}
\newlabel{iv:eq:char:K28.9@cref}{{[equation][9][13]13.9}{[1][329][]329}{}{}{}}
\newlabel{iv:proof:K28:part-3}{{{3}}{329}{Two additive caps}{Item.824}{}}
\newlabel{iv:proof:K28:part-3@cref}{{[enumi][3][]{3}}{[1][329][]329}{}{}{}}
\newlabel{iv:eq:char:K28.10}{{13.10}{329}{Two additive caps}{equation.13.10}{}}
\newlabel{iv:eq:char:K28.10@cref}{{[equation][10][13]13.10}{[1][329][]329}{}{}{}}
\newlabel{iv:eq:char:K28.11}{{13.11}{330}{Two additive caps}{equation.13.11}{}}
\newlabel{iv:eq:char:K28.11@cref}{{[equation][11][13]13.11}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.12}{{13.12}{330}{Two additive caps}{equation.13.12}{}}
\newlabel{iv:eq:char:K28.12@cref}{{[equation][12][13]13.12}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.13}{{13.13}{330}{Two additive caps}{equation.13.13}{}}
\newlabel{iv:eq:char:K28.13@cref}{{[equation][13][13]13.13}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.14}{{13.14}{330}{Two additive caps}{equation.13.14}{}}
\newlabel{iv:eq:char:K28.14@cref}{{[equation][14][13]13.14}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.15}{{13.15}{330}{Two additive caps}{equation.13.15}{}}
\newlabel{iv:eq:char:K28.15@cref}{{[equation][15][13]13.15}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.16}{{13.16}{330}{Two additive caps}{equation.13.16}{}}
\newlabel{iv:eq:char:K28.16@cref}{{[equation][16][13]13.16}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.17}{{13.17}{330}{Two additive caps}{equation.13.17}{}}
\newlabel{iv:eq:char:K28.17@cref}{{[equation][17][13]13.17}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.18}{{13.18}{330}{Two additive caps}{equation.13.18}{}}
\newlabel{iv:eq:char:K28.18@cref}{{[equation][18][13]13.18}{[1][330][]330}{}{}{}}
\newlabel{iv:eq:char:K28.19}{{13.19}{331}{Two additive caps}{equation.13.19}{}}
\newlabel{iv:eq:char:K28.19@cref}{{[equation][19][13]13.19}{[1][330][]331}{}{}{}}
\newlabel{iv:proof:K28:part-4}{{{4}}{331}{Two additive caps}{Item.829}{}}
\newlabel{iv:proof:K28:part-4@cref}{{[enumi][4][]{4}}{[1][331][]331}{}{}{}}
\newlabel{iv:eq:char:K28.20}{{13.20}{331}{Two additive caps}{equation.13.20}{}}
\newlabel{iv:eq:char:K28.20@cref}{{[equation][20][13]13.20}{[1][331][]331}{}{}{}}
\newlabel{iv:eq:char:K28.21}{{13.21}{331}{Two additive caps}{equation.13.21}{}}
\newlabel{iv:eq:char:K28.21@cref}{{[equation][21][13]13.21}{[1][331][]331}{}{}{}}
\newlabel{iv:eq:char:K28.22}{{13.22}{331}{Two additive caps}{equation.13.22}{}}
\newlabel{iv:eq:char:K28.22@cref}{{[equation][22][13]13.22}{[1][331][]331}{}{}{}}
\newlabel{iv:eq:char:K28.23}{{13.23}{332}{Two additive caps}{equation.13.23}{}}
\newlabel{iv:eq:char:K28.23@cref}{{[equation][23][13]13.23}{[1][332][]332}{}{}{}}
\newlabel{iv:eq:char:K28.24}{{13.24}{332}{Two additive caps}{equation.13.24}{}}
\newlabel{iv:eq:char:K28.24@cref}{{[equation][24][13]13.24}{[1][332][]332}{}{}{}}
\newlabel{iv:eq:char:K28.25}{{13.25}{332}{Two additive caps}{equation.13.25}{}}
\newlabel{iv:eq:char:K28.25@cref}{{[equation][25][13]13.25}{[1][332][]332}{}{}{}}
\newlabel{iv:eq:char:K28.26}{{13.26}{333}{Two additive caps}{equation.13.26}{}}
\newlabel{iv:eq:char:K28.26@cref}{{[equation][26][13]13.26}{[1][333][]333}{}{}{}}
\newlabel{iv:proof:K28:part-5}{{{5}}{333}{Two additive caps}{Item.837}{}}
\newlabel{iv:proof:K28:part-5@cref}{{[enumi][5][]{5}}{[1][333][]333}{}{}{}}
\newlabel{iv:eq:char:K28.27}{{13.27}{333}{Two additive caps}{equation.13.27}{}}
\newlabel{iv:eq:char:K28.27@cref}{{[equation][27][13]13.27}{[1][333][]333}{}{}{}}
\newlabel{iv:eq:char:K28.28}{{13.28}{333}{Two additive caps}{equation.13.28}{}}
\newlabel{iv:eq:char:K28.28@cref}{{[equation][28][13]13.28}{[1][333][]333}{}{}{}}
\newlabel{iv:eq:char:K28.29}{{13.29}{333}{Two additive caps}{equation.13.29}{}}
\newlabel{iv:eq:char:K28.29@cref}{{[equation][29][13]13.29}{[1][333][]333}{}{}{}}
\newlabel{iv:eq:char:K28.30}{{13.30}{334}{Two additive caps}{equation.13.30}{}}
\newlabel{iv:eq:char:K28.30@cref}{{[equation][30][13]13.30}{[1][333][]334}{}{}{}}
\newlabel{iv:proof:K28:part-6}{{{6}}{334}{Two additive caps}{Item.842}{}}
\newlabel{iv:proof:K28:part-6@cref}{{[enumi][6][]{6}}{[1][334][]334}{}{}{}}
\newlabel{iv:eq:char:K28.31}{{13.31}{335}{Two additive caps}{equation.13.31}{}}
\newlabel{iv:eq:char:K28.31@cref}{{[equation][31][13]13.31}{[1][335][]335}{}{}{}}
\newlabel{iv:sec:conifold-modules}{{14}{335}{Local modules at the conifold replacement}{section.14}{}}
\newlabel{iv:sec:conifold-modules@cref}{{[section][14][]14}{[1][335][]335}{}{}{}}
\newlabel{night:P3K.1}{{14.1}{335}{The line module at a conifold}{lemma.14.1}{}}
\newlabel{night:P3K.1@cref}{{[lemma][1][14]14.1}{[1][335][]335}{}{}{}}
\newlabel{night:P3K.2}{{14.2}{336}{A flat normalization module at a node}{lemma.14.2}{}}
\newlabel{night:P3K.2@cref}{{[lemma][2][14]14.2}{[1][336][]336}{}{}{}}
\newlabel{night:P3K.3}{{14.3}{337}{Classes supported on the cusp torus}{lemma.14.3}{}}
\newlabel{night:P3K.3@cref}{{[lemma][3][14]14.3}{[1][337][]337}{}{}{}}
\newlabel{night:P3K.4}{{14.4}{338}{Multiplicity in a free cyclic descent}{proposition.14.4}{}}
\newlabel{night:P3K.4@cref}{{[proposition][4][14]14.4}{[1][337][]338}{}{}{}}
\newlabel{iv:sec:boundary-congruences}{{15}{338}{Boundary Chern numbers}{section.15}{}}
\newlabel{iv:sec:boundary-congruences@cref}{{[section][15][]15}{[1][338][]338}{}{}{}}
\newlabel{night:P3R.1}{{15.1}{338}{Chern numbers of an almost complex filling}{proposition.15.1}{}}
\newlabel{night:P3R.1@cref}{{[proposition][1][15]15.1}{[1][338][]338}{}{}{}}
\newlabel{iv:subunit:cox-hopf-action}{{16.1}{339}{Quaternionic products and Cox actions}{subsection.16.1}{}}
\newlabel{iv:subunit:cox-hopf-action@cref}{{[subsection][1][16]16.1}{[1][339][]339}{}{}{}}
\newlabel{iv:lemma:cox-hopf-action}{{16.1}{339}{The Cox link and its full quaternionic action}{lemma.16.1}{}}
\newlabel{iv:lemma:cox-hopf-action@cref}{{[lemma][1][16]16.1}{[1][339][]339}{}{}{}}
\newlabel{iv:k40:eq:SF.5}{{16.1}{339}{Quaternionic products and Cox actions}{equation.16.1}{}}
\newlabel{iv:k40:eq:SF.5@cref}{{[equation][1][16]16.1}{[1][339][]339}{}{}{}}
\newlabel{iv:cox:eq:hopf-inverses}{{16.2}{339}{Quaternionic products and Cox actions}{equation.16.2}{}}
\newlabel{iv:cox:eq:hopf-inverses@cref}{{[equation][2][16]16.2}{[1][339][]339}{}{}{}}
\newlabel{iv:k40:eq:SF.7}{{16.3}{340}{Quaternionic products and Cox actions}{equation.16.3}{}}
\newlabel{iv:k40:eq:SF.7@cref}{{[equation][3][16]16.3}{[1][340][]340}{}{}{}}
\newlabel{iv:cox:eq:exterior-map}{{16.4}{340}{Quaternionic products and Cox actions}{equation.16.4}{}}
\newlabel{iv:cox:eq:exterior-map@cref}{{[equation][4][16]16.4}{[1][340][]340}{}{}{}}
\newlabel{iv:k40:eq:SF.8}{{16.5}{340}{Quaternionic products and Cox actions}{equation.16.5}{}}
\newlabel{iv:k40:eq:SF.8@cref}{{[equation][5][16]16.5}{[1][340][]340}{}{}{}}
\newlabel{iv:cox:eq:action-inverses}{{16.6}{340}{Quaternionic products and Cox actions}{equation.16.6}{}}
\newlabel{iv:cox:eq:action-inverses@cref}{{[equation][6][16]16.6}{[1][340][]340}{}{}{}}
\newlabel{iv:subunit:cox-ordered-target-frame}{{16.2}{341}{Ordered Cox target frames}{subsection.16.2}{}}
\newlabel{iv:subunit:cox-ordered-target-frame@cref}{{[subsection][2][16]16.2}{[1][340][]341}{}{}{}}
\newlabel{iv:lemma:cox-ordered-target-frame}{{16.2}{341}{The ordered target frame of a Cox ruling}{lemma.16.2}{}}
\newlabel{iv:lemma:cox-ordered-target-frame@cref}{{[lemma][2][16]16.2}{[1][340][]341}{}{}{}}
\newlabel{iv:cox-target:eq:permutations}{{16.7}{341}{The ordered target frame of a Cox ruling}{equation.16.7}{}}
\newlabel{iv:cox-target:eq:permutations@cref}{{[equation][7][16]16.7}{[1][340][]341}{}{}{}}
\newlabel{iv:cox-target:eq:boundary-map}{{16.8}{341}{The ordered target frame of a Cox ruling}{equation.16.8}{}}
\newlabel{iv:cox-target:eq:boundary-map@cref}{{[equation][8][16]16.8}{[1][341][]341}{}{}{}}
\newlabel{iv:cox-target:eq:spinors}{{16.9}{342}{Ordered Cox target frames}{equation.16.9}{}}
\newlabel{iv:cox-target:eq:spinors@cref}{{[equation][9][16]16.9}{[1][342][]342}{}{}{}}
\newlabel{iv:cox-target:eq:radial-units}{{16.10}{342}{Ordered Cox target frames}{equation.16.10}{}}
\newlabel{iv:cox-target:eq:radial-units@cref}{{[equation][10][16]16.10}{[1][342][]342}{}{}{}}
\newlabel{iv:cox-target:eq:maps}{{16.11}{342}{Ordered Cox target frames}{equation.16.11}{}}
\newlabel{iv:cox-target:eq:maps@cref}{{[equation][11][16]16.11}{[1][342][]342}{}{}{}}
\newlabel{iv:cox-target:eq:inverses}{{16.12}{342}{Ordered Cox target frames}{equation.16.12}{}}
\newlabel{iv:cox-target:eq:inverses@cref}{{[equation][12][16]16.12}{[1][342][]342}{}{}{}}
\newlabel{iv:cox-target:eq:post-action}{{16.13}{343}{Ordered Cox target frames}{equation.16.13}{}}
\newlabel{iv:cox-target:eq:post-action@cref}{{[equation][13][16]16.13}{[1][343][]343}{}{}{}}
\newlabel{iv:cox-target:eq:angle-square}{{16.14}{343}{Ordered Cox target frames}{equation.16.14}{}}
\newlabel{iv:cox-target:eq:angle-square@cref}{{[equation][14][16]16.14}{[1][343][]343}{}{}{}}
\newlabel{iv:cox-target:eq:isotopies}{{16.15}{344}{Ordered Cox target frames}{equation.16.15}{}}
\newlabel{iv:cox-target:eq:isotopies@cref}{{[equation][15][16]16.15}{[1][344][]344}{}{}{}}
\newlabel{iv:subunit:k38}{{16.3}{345}{Minimal scalar winding}{subsection.16.3}{}}
\newlabel{iv:subunit:k38@cref}{{[subsection][3][16]16.3}{[1][344][]345}{}{}{}}
\newlabel{night:P3K.38}{{16.3}{345}{Minimal scalar winding}{theorem.16.3}{}}
\newlabel{night:P3K.38@cref}{{[theorem][3][16]16.3}{[1][344][]345}{}{}{}}
\newlabel{iv:k38:eq:IM.1}{{16.16}{345}{Minimal scalar winding}{equation.16.16}{}}
\newlabel{iv:k38:eq:IM.1@cref}{{[equation][16][16]16.16}{[1][345][]345}{}{}{}}
\newlabel{iv:k38:eq:IM.2}{{16.17}{345}{Minimal scalar winding}{equation.16.17}{}}
\newlabel{iv:k38:eq:IM.2@cref}{{[equation][17][16]16.17}{[1][345][]345}{}{}{}}
\newlabel{iv:k38:eq:IM.3}{{16.18}{345}{Minimal scalar winding}{equation.16.18}{}}
\newlabel{iv:k38:eq:IM.3@cref}{{[equation][18][16]16.18}{[1][345][]345}{}{}{}}
\newlabel{iv:k38:part:fibres}{{16.3}{345}{The intrinsic fibration and its multiple fibres}{section*.151}{}}
\newlabel{iv:k38:part:fibres@cref}{{[subsection][3][16]16.3}{[1][345][]345}{}{}{}}
\newlabel{iv:k38:eq:IM.4}{{16.19}{345}{The intrinsic fibration and its multiple fibres}{equation.16.19}{}}
\newlabel{iv:k38:eq:IM.4@cref}{{[equation][19][16]16.19}{[1][345][]345}{}{}{}}
\newlabel{iv:k38:part:good-cap}{{16.3}{346}{The Albanese period at a good cap}{section*.152}{}}
\newlabel{iv:k38:part:good-cap@cref}{{[subsection][3][16]16.3}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.5}{{16.20}{346}{The Albanese period at a good cap}{equation.16.20}{}}
\newlabel{iv:k38:eq:IM.5@cref}{{[equation][20][16]16.20}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.6}{{16.21}{346}{The Albanese period at a good cap}{equation.16.21}{}}
\newlabel{iv:k38:eq:IM.6@cref}{{[equation][21][16]16.21}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.7}{{16.22}{346}{The Albanese period at a good cap}{equation.16.22}{}}
\newlabel{iv:k38:eq:IM.7@cref}{{[equation][22][16]16.22}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.8}{{16.23}{346}{The Albanese period at a good cap}{equation.16.23}{}}
\newlabel{iv:k38:eq:IM.8@cref}{{[equation][23][16]16.23}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.9}{{16.24}{346}{The Albanese period at a good cap}{equation.16.24}{}}
\newlabel{iv:k38:eq:IM.9@cref}{{[equation][24][16]16.24}{[1][346][]346}{}{}{}}
\newlabel{iv:k38:eq:IM.10}{{16.25}{347}{The Albanese period at a good cap}{equation.16.25}{}}
\newlabel{iv:k38:eq:IM.10@cref}{{[equation][25][16]16.25}{[1][346][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.11}{{16.26}{347}{The Albanese period at a good cap}{equation.16.26}{}}
\newlabel{iv:k38:eq:IM.11@cref}{{[equation][26][16]16.26}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.12}{{16.27}{347}{The Albanese period at a good cap}{equation.16.27}{}}
\newlabel{iv:k38:eq:IM.12@cref}{{[equation][27][16]16.27}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.13}{{16.28}{347}{The Albanese period at a good cap}{equation.16.28}{}}
\newlabel{iv:k38:eq:IM.13@cref}{{[equation][28][16]16.28}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.14}{{16.29}{347}{The Albanese period at a good cap}{equation.16.29}{}}
\newlabel{iv:k38:eq:IM.14@cref}{{[equation][29][16]16.29}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:part:reduced-cap}{{16.3}{347}{The normalization and period at a reduced cap}{section*.153}{}}
\newlabel{iv:k38:part:reduced-cap@cref}{{[subsection][3][16]16.3}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.15}{{16.30}{347}{The normalization and period at a reduced cap}{equation.16.30}{}}
\newlabel{iv:k38:eq:IM.15@cref}{{[equation][30][16]16.30}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.16}{{16.31}{347}{The normalization and period at a reduced cap}{equation.16.31}{}}
\newlabel{iv:k38:eq:IM.16@cref}{{[equation][31][16]16.31}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.17}{{16.32}{347}{The normalization and period at a reduced cap}{equation.16.32}{}}
\newlabel{iv:k38:eq:IM.17@cref}{{[equation][32][16]16.32}{[1][347][]347}{}{}{}}
\newlabel{iv:k38:eq:IM.18}{{16.33}{348}{The normalization and period at a reduced cap}{equation.16.33}{}}
\newlabel{iv:k38:eq:IM.18@cref}{{[equation][33][16]16.33}{[1][347][]348}{}{}{}}
\newlabel{iv:k38:eq:IM.19}{{16.34}{348}{The normalization and period at a reduced cap}{equation.16.34}{}}
\newlabel{iv:k38:eq:IM.19@cref}{{[equation][34][16]16.34}{[1][348][]348}{}{}{}}
\newlabel{iv:k38:eq:IM.20}{{16.35}{348}{The normalization and period at a reduced cap}{equation.16.35}{}}
\newlabel{iv:k38:eq:IM.20@cref}{{[equation][35][16]16.35}{[1][348][]348}{}{}{}}
\newlabel{iv:k38:part:winding}{{16.3}{348}{The scalar winding subgroup}{section*.154}{}}
\newlabel{iv:k38:part:winding@cref}{{[subsection][3][16]16.3}{[1][348][]348}{}{}{}}
\newlabel{iv:k38:eq:IM.21}{{16.36}{348}{The scalar winding subgroup}{equation.16.36}{}}
\newlabel{iv:k38:eq:IM.21@cref}{{[equation][36][16]16.36}{[1][348][]348}{}{}{}}
\newlabel{iv:k38:eq:IM.22}{{16.37}{348}{The scalar winding subgroup}{equation.16.37}{}}
\newlabel{iv:k38:eq:IM.22@cref}{{[equation][37][16]16.37}{[1][348][]348}{}{}{}}
\newlabel{iv:k38:eq:IM.23}{{16.38}{348}{The scalar winding subgroup}{equation.16.38}{}}
\newlabel{iv:k38:eq:IM.23@cref}{{[equation][38][16]16.38}{[1][348][]348}{}{}{}}
\gdef \LT@iv {\LT@entry 
    {3}{178.69672pt}\LT@entry 
    {3}{89.24971pt}\LT@entry 
    {1}{67.82603pt}}
\newlabel{iv:k38:eq:IM.24}{{16.39}{349}{The scalar winding subgroup}{equation.16.39}{}}
\newlabel{iv:k38:eq:IM.24@cref}{{[equation][39][16]16.39}{[1][349][]349}{}{}{}}
\newlabel{iv:k38:part:component}{{16.3}{349}{The component-supported line}{section*.155}{}}
\newlabel{iv:k38:part:component@cref}{{[subsection][3][16]16.3}{[1][349][]349}{}{}{}}
\newlabel{iv:k38:eq:IM.25}{{16.40}{349}{The component-supported line}{equation.16.40}{}}
\newlabel{iv:k38:eq:IM.25@cref}{{[equation][40][16]16.40}{[1][349][]349}{}{}{}}
\newlabel{iv:k38:eq:IM.26}{{16.41}{349}{The component-supported line}{equation.16.41}{}}
\newlabel{iv:k38:eq:IM.26@cref}{{[equation][41][16]16.41}{[1][349][]349}{}{}{}}
\gdef \LT@v {\LT@entry 
    {1}{138.01773pt}\LT@entry 
    {1}{71.18394pt}\LT@entry 
    {1}{125.81102pt}\LT@entry 
    {1}{119.81102pt}}
\newlabel{iv:k38:part:table}{{16.3}{350}{The complete winding table}{section*.156}{}}
\newlabel{iv:k38:part:table@cref}{{[subsection][3][16]16.3}{[1][349][]350}{}{}{}}
\newlabel{iv:subunit:k42}{{16.4}{350}{The selected-cusp characteristic pair}{subsection.16.4}{}}
\newlabel{iv:subunit:k42@cref}{{[subsection][4][16]16.4}{[1][350][]350}{}{}{}}
\newlabel{night:P3K.42}{{16.4}{350}{Selected-cusp characteristic pair}{theorem.16.4}{}}
\newlabel{night:P3K.42@cref}{{[theorem][4][16]16.4}{[1][350][]350}{}{}{}}
\newlabel{iv:k42:part:local-surgery}{{16.4}{351}{The framed Seifert surgery}{section*.158}{}}
\newlabel{iv:k42:part:local-surgery@cref}{{[subsection][4][16]16.4}{[1][351][]351}{}{}{}}
\newlabel{iv:k42:eq:SP.2}{{16.42}{351}{The framed Seifert surgery}{equation.16.42}{}}
\newlabel{iv:k42:eq:SP.2@cref}{{[equation][42][16]16.42}{[1][351][]351}{}{}{}}
\newlabel{iv:k42:eq:SP.3}{{16.43}{351}{The framed Seifert surgery}{equation.16.43}{}}
\newlabel{iv:k42:eq:SP.3@cref}{{[equation][43][16]16.43}{[1][351][]351}{}{}{}}
\newlabel{iv:k42:eq:SP.4}{{16.44}{351}{The framed Seifert surgery}{equation.16.44}{}}
\newlabel{iv:k42:eq:SP.4@cref}{{[equation][44][16]16.44}{[1][351][]351}{}{}{}}
\newlabel{iv:k42:eq:SP.5}{{16.45}{352}{The framed Seifert surgery}{equation.16.45}{}}
\newlabel{iv:k42:eq:SP.5@cref}{{[equation][45][16]16.45}{[1][351][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.6}{{16.46}{352}{The framed Seifert surgery}{equation.16.46}{}}
\newlabel{iv:k42:eq:SP.6@cref}{{[equation][46][16]16.46}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:part:cartier-cox}{{16.4}{352}{The Cartier-to-Cox coordinate map}{section*.160}{}}
\newlabel{iv:k42:part:cartier-cox@cref}{{[subsection][4][16]16.4}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.7}{{16.47}{352}{The Cartier-to-Cox coordinate map}{equation.16.47}{}}
\newlabel{iv:k42:eq:SP.7@cref}{{[equation][47][16]16.47}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.8}{{16.48}{352}{The Cartier-to-Cox coordinate map}{equation.16.48}{}}
\newlabel{iv:k42:eq:SP.8@cref}{{[equation][48][16]16.48}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.9}{{16.49}{352}{The Cartier-to-Cox coordinate map}{equation.16.49}{}}
\newlabel{iv:k42:eq:SP.9@cref}{{[equation][49][16]16.49}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.10}{{16.50}{352}{The Cartier-to-Cox coordinate map}{equation.16.50}{}}
\newlabel{iv:k42:eq:SP.10@cref}{{[equation][50][16]16.50}{[1][352][]352}{}{}{}}
\newlabel{iv:k42:eq:SP.11}{{16.51}{353}{The Cartier-to-Cox coordinate map}{equation.16.51}{}}
\newlabel{iv:k42:eq:SP.11@cref}{{[equation][51][16]16.51}{[1][353][]353}{}{}{}}
\newlabel{iv:k42:eq:SP.11a}{{16.52}{353}{The Cartier-to-Cox coordinate map}{equation.16.52}{}}
\newlabel{iv:k42:eq:SP.11a@cref}{{[equation][52][16]16.52}{[1][353][]353}{}{}{}}
\newlabel{iv:k42:eq:SP.11b}{{16.53}{353}{The Cartier-to-Cox coordinate map}{equation.16.53}{}}
\newlabel{iv:k42:eq:SP.11b@cref}{{[equation][53][16]16.53}{[1][353][]353}{}{}{}}
\newlabel{iv:k42:eq:SP.11c}{{16.54}{354}{The Cartier-to-Cox coordinate map}{equation.16.54}{}}
\newlabel{iv:k42:eq:SP.11c@cref}{{[equation][54][16]16.54}{[1][353][]354}{}{}{}}
\newlabel{iv:k42:part:outer-cap}{{16.4}{354}{The product map on the outer cap}{section*.162}{}}
\newlabel{iv:k42:part:outer-cap@cref}{{[subsection][4][16]16.4}{[1][354][]354}{}{}{}}
\newlabel{iv:k42:eq:SP.12}{{16.55}{354}{The product map on the outer cap}{equation.16.55}{}}
\newlabel{iv:k42:eq:SP.12@cref}{{[equation][55][16]16.55}{[1][354][]354}{}{}{}}
\newlabel{iv:k42:eq:outer-inverse}{{16.56}{354}{The product map on the outer cap}{equation.16.56}{}}
\newlabel{iv:k42:eq:outer-inverse@cref}{{[equation][56][16]16.56}{[1][354][]354}{}{}{}}
\newlabel{iv:k42:eq:SP.13}{{16.57}{354}{The product map on the outer cap}{equation.16.57}{}}
\newlabel{iv:k42:eq:SP.13@cref}{{[equation][57][16]16.57}{[1][354][]354}{}{}{}}
\newlabel{iv:k42:eq:SP.14}{{16.58}{354}{The product map on the outer cap}{equation.16.58}{}}
\newlabel{iv:k42:eq:SP.14@cref}{{[equation][58][16]16.58}{[1][354][]354}{}{}{}}
\newlabel{iv:k42:part:normal-chern}{{16.4}{355}{The relative Chern number and the normal sphere bundle}{section*.164}{}}
\newlabel{iv:k42:part:normal-chern@cref}{{[subsection][4][16]16.4}{[1][354][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.15}{{16.59}{355}{The relative Chern number and the normal sphere bundle}{equation.16.59}{}}
\newlabel{iv:k42:eq:SP.15@cref}{{[equation][59][16]16.59}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.16}{{16.60}{355}{The relative Chern number and the normal sphere bundle}{equation.16.60}{}}
\newlabel{iv:k42:eq:SP.16@cref}{{[equation][60][16]16.60}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.17}{{16.61}{355}{The relative Chern number and the normal sphere bundle}{equation.16.61}{}}
\newlabel{iv:k42:eq:SP.17@cref}{{[equation][61][16]16.61}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.18}{{16.62}{355}{The relative Chern number and the normal sphere bundle}{equation.16.62}{}}
\newlabel{iv:k42:eq:SP.18@cref}{{[equation][62][16]16.62}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.19}{{16.63}{355}{The relative Chern number and the normal sphere bundle}{equation.16.63}{}}
\newlabel{iv:k42:eq:SP.19@cref}{{[equation][63][16]16.63}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:eq:SP.20}{{16.64}{355}{The relative Chern number and the normal sphere bundle}{equation.16.64}{}}
\newlabel{iv:k42:eq:SP.20@cref}{{[equation][64][16]16.64}{[1][355][]355}{}{}{}}
\newlabel{iv:k42:part:physical-return}{{16.4}{356}{The physical line and the source return}{section*.166}{}}
\newlabel{iv:k42:part:physical-return@cref}{{[subsection][4][16]16.4}{[1][355][]356}{}{}{}}
\newlabel{iv:k42:eq:SP.21}{{16.65}{356}{The physical line and the source return}{equation.16.65}{}}
\newlabel{iv:k42:eq:SP.21@cref}{{[equation][65][16]16.65}{[1][356][]356}{}{}{}}
\newlabel{iv:k42:eq:SP.22}{{16.66}{356}{The physical line and the source return}{equation.16.66}{}}
\newlabel{iv:k42:eq:SP.22@cref}{{[equation][66][16]16.66}{[1][356][]356}{}{}{}}
\newlabel{iv:k42:eq:SP.23}{{16.67}{356}{The physical line and the source return}{equation.16.67}{}}
\newlabel{iv:k42:eq:SP.23@cref}{{[equation][67][16]16.67}{[1][356][]356}{}{}{}}
\newlabel{iv:subunit:k47}{{16.5}{356}{Marked plumbing obstruction}{subsection.16.5}{}}
\newlabel{iv:subunit:k47@cref}{{[subsection][5][16]16.5}{[1][356][]356}{}{}{}}
\newlabel{night:P3K.47}{{16.5}{356}{Marked plumbing obstruction}{theorem.16.5}{}}
\newlabel{night:P3K.47@cref}{{[theorem][5][16]16.5}{[1][356][]356}{}{}{}}
\newlabel{iv:k47:part:family}{{16.5}{357}{The family and its endpoint derivatives}{section*.167}{}}
\newlabel{iv:k47:part:family@cref}{{[subsection][5][16]16.5}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.1}{{16.68}{357}{The family and its endpoint derivatives}{equation.16.68}{}}
\newlabel{iv:k47:eq:PO.1@cref}{{[equation][68][16]16.68}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.2}{{16.69}{357}{The family and its endpoint derivatives}{equation.16.69}{}}
\newlabel{iv:k47:eq:PO.2@cref}{{[equation][69][16]16.69}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.3}{{16.70}{357}{The family and its endpoint derivatives}{equation.16.70}{}}
\newlabel{iv:k47:eq:PO.3@cref}{{[equation][70][16]16.70}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.4}{{16.71}{357}{The family and its endpoint derivatives}{equation.16.71}{}}
\newlabel{iv:k47:eq:PO.4@cref}{{[equation][71][16]16.71}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:part:curves}{{16.5}{357}{The endpoint winding equations}{section*.168}{}}
\newlabel{iv:k47:part:curves@cref}{{[subsection][5][16]16.5}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.5}{{16.72}{357}{The endpoint winding equations}{equation.16.72}{}}
\newlabel{iv:k47:eq:PO.5@cref}{{[equation][72][16]16.72}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:eq:PO.6}{{16.73}{357}{The endpoint winding equations}{equation.16.73}{}}
\newlabel{iv:k47:eq:PO.6@cref}{{[equation][73][16]16.73}{[1][357][]357}{}{}{}}
\newlabel{iv:k47:part:determinant}{{16.5}{358}{The normal determinant square}{section*.169}{}}
\newlabel{iv:k47:part:determinant@cref}{{[subsection][5][16]16.5}{[1][357][]358}{}{}{}}
\newlabel{iv:k47:eq:PO.7}{{16.74}{358}{The normal determinant square}{equation.16.74}{}}
\newlabel{iv:k47:eq:PO.7@cref}{{[equation][74][16]16.74}{[1][358][]358}{}{}{}}
\newlabel{iv:k47:eq:PO.8}{{16.75}{358}{The normal determinant square}{equation.16.75}{}}
\newlabel{iv:k47:eq:PO.8@cref}{{[equation][75][16]16.75}{[1][358][]358}{}{}{}}
\newlabel{iv:k47:eq:reference-frame}{{16.76}{358}{The normal determinant square}{equation.16.76}{}}
\newlabel{iv:k47:eq:reference-frame@cref}{{[equation][76][16]16.76}{[1][358][]358}{}{}{}}
\newlabel{iv:k47:eq:PO.9}{{16.77}{358}{The normal determinant square}{equation.16.77}{}}
\newlabel{iv:k47:eq:PO.9@cref}{{[equation][77][16]16.77}{[1][358][]358}{}{}{}}
\newlabel{iv:k47:eq:PO.10}{{16.78}{358}{The normal determinant square}{equation.16.78}{}}
\newlabel{iv:k47:eq:PO.10@cref}{{[equation][78][16]16.78}{[1][358][]358}{}{}{}}
\newlabel{iv:k47:eq:PO.11}{{16.79}{358}{The normal determinant square}{equation.16.79}{}}
\newlabel{iv:k47:eq:PO.11@cref}{{[equation][79][16]16.79}{[1][358][]358}{}{}{}}
\newlabel{iv:subunit:k48}{{16.6}{359}{Ordinary plumbing products and circle axes}{subsection.16.6}{}}
\newlabel{iv:subunit:k48@cref}{{[subsection][6][16]16.6}{[1][358][]359}{}{}{}}
\newlabel{night:P3K.48}{{16.6}{359}{Ordinary plumbing product}{theorem.16.6}{}}
\newlabel{night:P3K.48@cref}{{[theorem][6][16]16.6}{[1][358][]359}{}{}{}}
\newlabel{iv:k48:part:normal-loops}{{16.6}{359}{Vertex maps and normal loops}{section*.170}{}}
\newlabel{iv:k48:part:normal-loops@cref}{{[subsection][6][16]16.6}{[1][359][]359}{}{}{}}
\newlabel{iv:k48:eq:OP.1}{{16.80}{359}{Vertex maps and normal loops}{equation.16.80}{}}
\newlabel{iv:k48:eq:OP.1@cref}{{[equation][80][16]16.80}{[1][359][]359}{}{}{}}
\newlabel{iv:k48:eq:OP.2}{{16.81}{359}{Vertex maps and normal loops}{equation.16.81}{}}
\newlabel{iv:k48:eq:OP.2@cref}{{[equation][81][16]16.81}{[1][359][]359}{}{}{}}
\newlabel{iv:k48:eq:OP.3}{{16.82}{359}{Vertex maps and normal loops}{equation.16.82}{}}
\newlabel{iv:k48:eq:OP.3@cref}{{[equation][82][16]16.82}{[1][359][]359}{}{}{}}
\newlabel{iv:k48:eq:unit-logs}{{16.83}{360}{Vertex maps and normal loops}{equation.16.83}{}}
\newlabel{iv:k48:eq:unit-logs@cref}{{[equation][83][16]16.83}{[1][359][]360}{}{}{}}
\newlabel{iv:k48:eq:OP.4}{{16.84}{360}{Vertex maps and normal loops}{equation.16.84}{}}
\newlabel{iv:k48:eq:OP.4@cref}{{[equation][84][16]16.84}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:part:contractions}{{16.6}{360}{Based quaternion contractions}{section*.171}{}}
\newlabel{iv:k48:part:contractions@cref}{{[subsection][6][16]16.6}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:OP.5}{{16.85}{360}{Based quaternion contractions}{equation.16.85}{}}
\newlabel{iv:k48:eq:OP.5@cref}{{[equation][85][16]16.85}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:radial-function}{{16.86}{360}{Based quaternion contractions}{equation.16.86}{}}
\newlabel{iv:k48:eq:radial-function@cref}{{[equation][86][16]16.86}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:OP.6}{{16.87}{360}{Based quaternion contractions}{equation.16.87}{}}
\newlabel{iv:k48:eq:OP.6@cref}{{[equation][87][16]16.87}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:OP.7}{{16.88}{360}{Based quaternion contractions}{equation.16.88}{}}
\newlabel{iv:k48:eq:OP.7@cref}{{[equation][88][16]16.88}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:OP.8}{{16.89}{360}{Based quaternion contractions}{equation.16.89}{}}
\newlabel{iv:k48:eq:OP.8@cref}{{[equation][89][16]16.89}{[1][360][]360}{}{}{}}
\newlabel{iv:k48:eq:full-unit-factors}{{16.90}{361}{Based quaternion contractions}{equation.16.90}{}}
\newlabel{iv:k48:eq:full-unit-factors@cref}{{[equation][90][16]16.90}{[1][360][]361}{}{}{}}
\newlabel{iv:k48:eq:OP.9}{{16.91}{361}{Based quaternion contractions}{equation.16.91}{}}
\newlabel{iv:k48:eq:OP.9@cref}{{[equation][91][16]16.91}{[1][360][]361}{}{}{}}
\newlabel{iv:k48:part:gluing}{{16.6}{361}{Gluing the plumbing product}{section*.172}{}}
\newlabel{iv:k48:part:gluing@cref}{{[subsection][6][16]16.6}{[1][361][]361}{}{}{}}
\newlabel{iv:k48:eq:OP.10}{{16.92}{361}{Gluing the plumbing product}{equation.16.92}{}}
\newlabel{iv:k48:eq:OP.10@cref}{{[equation][92][16]16.92}{[1][361][]361}{}{}{}}
\newlabel{iv:k48:eq:OP.11}{{16.93}{361}{Gluing the plumbing product}{equation.16.93}{}}
\newlabel{iv:k48:eq:OP.11@cref}{{[equation][93][16]16.93}{[1][361][]361}{}{}{}}
\newlabel{iv:k48:part:circle-axis}{{16.6}{362}{The physical circle and its axis degree}{section*.173}{}}
\newlabel{iv:k48:part:circle-axis@cref}{{[subsection][6][16]16.6}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.12}{{16.94}{362}{The physical circle and its axis degree}{equation.16.94}{}}
\newlabel{iv:k48:eq:OP.12@cref}{{[equation][94][16]16.94}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.13}{{16.95}{362}{The physical circle and its axis degree}{equation.16.95}{}}
\newlabel{iv:k48:eq:OP.13@cref}{{[equation][95][16]16.95}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.14}{{16.96}{362}{The physical circle and its axis degree}{equation.16.96}{}}
\newlabel{iv:k48:eq:OP.14@cref}{{[equation][96][16]16.96}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.15}{{16.97}{362}{The physical circle and its axis degree}{equation.16.97}{}}
\newlabel{iv:k48:eq:OP.15@cref}{{[equation][97][16]16.97}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.16}{{16.98}{362}{The physical circle and its axis degree}{equation.16.98}{}}
\newlabel{iv:k48:eq:OP.16@cref}{{[equation][98][16]16.98}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.17}{{16.99}{362}{The physical circle and its axis degree}{equation.16.99}{}}
\newlabel{iv:k48:eq:OP.17@cref}{{[equation][99][16]16.99}{[1][362][]362}{}{}{}}
\newlabel{iv:k48:eq:OP.18}{{16.100}{363}{The physical circle and its axis degree}{equation.16.100}{}}
\newlabel{iv:k48:eq:OP.18@cref}{{[equation][100][16]16.100}{[1][362][]363}{}{}{}}
\newlabel{iv:k48:eq:OP.19}{{16.101}{363}{The physical circle and its axis degree}{equation.16.101}{}}
\newlabel{iv:k48:eq:OP.19@cref}{{[equation][101][16]16.101}{[1][363][]363}{}{}{}}
\newlabel{iv:k48:part:frames}{{16.6}{363}{The closed fixed-curve frame comparison}{section*.174}{}}
\newlabel{iv:k48:part:frames@cref}{{[subsection][6][16]16.6}{[1][363][]363}{}{}{}}
\newlabel{iv:k48:eq:OP.20}{{16.102}{363}{The closed fixed-curve frame comparison}{equation.16.102}{}}
\newlabel{iv:k48:eq:OP.20@cref}{{[equation][102][16]16.102}{[1][363][]363}{}{}{}}
\newlabel{iv:k48:eq:OP.21}{{16.103}{363}{The closed fixed-curve frame comparison}{equation.16.103}{}}
\newlabel{iv:k48:eq:OP.21@cref}{{[equation][103][16]16.103}{[1][363][]363}{}{}{}}
\newlabel{iv:k48:eq:OP.22}{{16.104}{363}{The closed fixed-curve frame comparison}{equation.16.104}{}}
\newlabel{iv:k48:eq:OP.22@cref}{{[equation][104][16]16.104}{[1][363][]363}{}{}{}}
\newlabel{iv:k48:eq:OP.23}{{16.105}{364}{The closed fixed-curve frame comparison}{equation.16.105}{}}
\newlabel{iv:k48:eq:OP.23@cref}{{[equation][105][16]16.105}{[1][363][]364}{}{}{}}
\newlabel{iv:subunit:k49}{{16.7}{364}{Source rescaling and annular comparison}{subsection.16.7}{}}
\newlabel{iv:subunit:k49@cref}{{[subsection][7][16]16.7}{[1][364][]364}{}{}{}}
\newlabel{night:P3K.49}{{16.7}{364}{Source-rescaling comparison}{theorem.16.7}{}}
\newlabel{night:P3K.49@cref}{{[theorem][7][16]16.7}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:marked-source}{{16.106}{364}{Source-rescaling comparison}{equation.16.106}{}}
\newlabel{iv:k49:eq:marked-source@cref}{{[equation][106][16]16.106}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:source-arrow}{{16.107}{364}{Source-rescaling comparison}{equation.16.107}{}}
\newlabel{iv:k49:eq:source-arrow@cref}{{[equation][107][16]16.107}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:return-statement}{{16.108}{364}{Source-rescaling comparison}{equation.16.108}{}}
\newlabel{iv:k49:eq:return-statement@cref}{{[equation][108][16]16.108}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:part:source}{{16.7}{364}{Source rescaling and annular comparison}{section*.175}{}}
\newlabel{iv:k49:part:source@cref}{{[subsection][7][16]16.7}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:source-coordinates}{{16.109}{364}{Source rescaling and annular comparison}{equation.16.109}{}}
\newlabel{iv:k49:eq:source-coordinates@cref}{{[equation][109][16]16.109}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:source-inverse}{{16.110}{364}{Source rescaling and annular comparison}{equation.16.110}{}}
\newlabel{iv:k49:eq:source-inverse@cref}{{[equation][110][16]16.110}{[1][364][]364}{}{}{}}
\newlabel{iv:k49:eq:target-source}{{16.111}{365}{Source rescaling and annular comparison}{equation.16.111}{}}
\newlabel{iv:k49:eq:target-source@cref}{{[equation][111][16]16.111}{[1][364][]365}{}{}{}}
\newlabel{iv:k49:eq:primitive-inverse}{{16.112}{365}{Source rescaling and annular comparison}{equation.16.112}{}}
\newlabel{iv:k49:eq:primitive-inverse@cref}{{[equation][112][16]16.112}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:cartier-tensor}{{16.113}{365}{Source rescaling and annular comparison}{equation.16.113}{}}
\newlabel{iv:k49:eq:cartier-tensor@cref}{{[equation][113][16]16.113}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:tensor-transport}{{16.114}{365}{Source rescaling and annular comparison}{equation.16.114}{}}
\newlabel{iv:k49:eq:tensor-transport@cref}{{[equation][114][16]16.114}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:lift-height}{{16.115}{365}{Source rescaling and annular comparison}{equation.16.115}{}}
\newlabel{iv:k49:eq:lift-height@cref}{{[equation][115][16]16.115}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:root-arrow}{{16.116}{365}{Source rescaling and annular comparison}{equation.16.116}{}}
\newlabel{iv:k49:eq:root-arrow@cref}{{[equation][116][16]16.116}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:reduced-root}{{16.117}{365}{Source rescaling and annular comparison}{equation.16.117}{}}
\newlabel{iv:k49:eq:reduced-root@cref}{{[equation][117][16]16.117}{[1][365][]365}{}{}{}}
\newlabel{iv:k49:eq:root-endpoint}{{16.118}{366}{Source rescaling and annular comparison}{equation.16.118}{}}
\newlabel{iv:k49:eq:root-endpoint@cref}{{[equation][118][16]16.118}{[1][365][]366}{}{}{}}
\newlabel{iv:k49:part:fourth-translation}{{16.7}{366}{Source rescaling and annular comparison}{section*.176}{}}
\newlabel{iv:k49:part:fourth-translation@cref}{{[subsection][7][16]16.7}{[1][366][]366}{}{}{}}
\newlabel{iv:k49:eq:fourth-power}{{16.119}{366}{Source rescaling and annular comparison}{equation.16.119}{}}
\newlabel{iv:k49:eq:fourth-power@cref}{{[equation][119][16]16.119}{[1][366][]366}{}{}{}}
\newlabel{iv:k49:eq:central-period}{{16.120}{366}{Source rescaling and annular comparison}{equation.16.120}{}}
\newlabel{iv:k49:eq:central-period@cref}{{[equation][120][16]16.120}{[1][366][]366}{}{}{}}
\newlabel{iv:claim:K49:signed-period}{{16.121}{366}{Source rescaling and annular comparison}{equation.16.121}{}}
\newlabel{iv:claim:K49:signed-period@cref}{{[equation][121][16]16.121}{[1][366][]366}{}{}{}}
\newlabel{iv:k49:eq:finite-unit}{{16.122}{367}{Source rescaling and annular comparison}{equation.16.122}{}}
\newlabel{iv:k49:eq:finite-unit@cref}{{[equation][122][16]16.122}{[1][366][]367}{}{}{}}
\newlabel{iv:k49:part:lie-cocycles}{{16.7}{367}{Source rescaling and annular comparison}{section*.177}{}}
\newlabel{iv:k49:part:lie-cocycles@cref}{{[subsection][7][16]16.7}{[1][367][]367}{}{}{}}
\newlabel{iv:k49:eq:lie-sequence}{{16.123}{367}{Source rescaling and annular comparison}{equation.16.123}{}}
\newlabel{iv:k49:eq:lie-sequence@cref}{{[equation][123][16]16.123}{[1][367][]367}{}{}{}}
\newlabel{iv:k49:eq:laurent-split}{{16.124}{367}{Source rescaling and annular comparison}{equation.16.124}{}}
\newlabel{iv:k49:eq:laurent-split@cref}{{[equation][124][16]16.124}{[1][367][]367}{}{}{}}
\newlabel{iv:k49:eq:period-sequence}{{16.125}{367}{Source rescaling and annular comparison}{equation.16.125}{}}
\newlabel{iv:k49:eq:period-sequence@cref}{{[equation][125][16]16.125}{[1][367][]367}{}{}{}}
\newlabel{iv:k49:part:scalar-factorization}{{16.7}{368}{Source rescaling and annular comparison}{section*.178}{}}
\newlabel{iv:k49:part:scalar-factorization@cref}{{[subsection][7][16]16.7}{[1][368][]368}{}{}{}}
\newlabel{iv:k49:eq:global-orders}{{16.126}{368}{Source rescaling and annular comparison}{equation.16.126}{}}
\newlabel{iv:k49:eq:global-orders@cref}{{[equation][126][16]16.126}{[1][368][]368}{}{}{}}
\newlabel{iv:k49:eq:scalar-partition}{{16.127}{368}{Source rescaling and annular comparison}{equation.16.127}{}}
\newlabel{iv:k49:eq:scalar-partition@cref}{{[equation][127][16]16.127}{[1][368][]368}{}{}{}}
\newlabel{iv:k49:eq:cauchy-potential}{{16.128}{368}{Source rescaling and annular comparison}{equation.16.128}{}}
\newlabel{iv:k49:eq:cauchy-potential@cref}{{[equation][128][16]16.128}{[1][368][]368}{}{}{}}
\newlabel{iv:k49:eq:scalar-factors}{{16.129}{368}{Source rescaling and annular comparison}{equation.16.129}{}}
\newlabel{iv:k49:eq:scalar-factors@cref}{{[equation][129][16]16.129}{[1][368][]368}{}{}{}}
\newlabel{iv:k49:eq:quadratic-cochain}{{16.130}{369}{Source rescaling and annular comparison}{equation.16.130}{}}
\newlabel{iv:k49:eq:quadratic-cochain@cref}{{[equation][130][16]16.130}{[1][369][]369}{}{}{}}
\newlabel{iv:k49:part:annular-marking}{{16.7}{369}{Source rescaling and annular comparison}{section*.179}{}}
\newlabel{iv:k49:part:annular-marking@cref}{{[subsection][7][16]16.7}{[1][369][]369}{}{}{}}
\newlabel{iv:k49:eq:annular-comparison}{{16.131}{370}{Source rescaling and annular comparison}{equation.16.131}{}}
\newlabel{iv:k49:eq:annular-comparison@cref}{{[equation][131][16]16.131}{[1][370][]370}{}{}{}}
\newlabel{iv:k49:part:chain-maps}{{16.7}{370}{Source rescaling and annular comparison}{section*.180}{}}
\newlabel{iv:k49:part:chain-maps@cref}{{[subsection][7][16]16.7}{[1][370][]370}{}{}{}}
\newlabel{iv:k49:eq:chain-coefficient}{{16.132}{370}{Source rescaling and annular comparison}{equation.16.132}{}}
\newlabel{iv:k49:eq:chain-coefficient@cref}{{[equation][132][16]16.132}{[1][370][]370}{}{}{}}
\newlabel{iv:k49:eq:annular-origins}{{16.133}{370}{Source rescaling and annular comparison}{equation.16.133}{}}
\newlabel{iv:k49:eq:annular-origins@cref}{{[equation][133][16]16.133}{[1][370][]370}{}{}{}}
\newlabel{iv:k49:eq:origin-cancellation}{{16.134}{370}{Source rescaling and annular comparison}{equation.16.134}{}}
\newlabel{iv:k49:eq:origin-cancellation@cref}{{[equation][134][16]16.134}{[1][370][]370}{}{}{}}
\newlabel{iv:k49:eq:ordinary-cut}{{16.135}{371}{Source rescaling and annular comparison}{equation.16.135}{}}
\newlabel{iv:k49:eq:ordinary-cut@cref}{{[equation][135][16]16.135}{[1][371][]371}{}{}{}}
\newlabel{iv:k49:part:global-map}{{16.7}{371}{Source rescaling and annular comparison}{section*.181}{}}
\newlabel{iv:k49:part:global-map@cref}{{[subsection][7][16]16.7}{[1][371][]371}{}{}{}}
\newlabel{iv:k49:part:mapping-tori}{{16.7}{371}{Source rescaling and annular comparison}{section*.182}{}}
\newlabel{iv:k49:part:mapping-tori@cref}{{[subsection][7][16]16.7}{[1][371][]371}{}{}{}}
\newlabel{iv:k49:eq:torus-inverse}{{16.136}{371}{Source rescaling and annular comparison}{equation.16.136}{}}
\newlabel{iv:k49:eq:torus-inverse@cref}{{[equation][136][16]16.136}{[1][371][]371}{}{}{}}
\newlabel{iv:k49:eq:return-proof}{{16.137}{371}{Source rescaling and annular comparison}{equation.16.137}{}}
\newlabel{iv:k49:eq:return-proof@cref}{{[equation][137][16]16.137}{[1][371][]371}{}{}{}}
\newlabel{iv:subunit:k51}{{16.8}{372}{Circle traces and integral variation}{subsection.16.8}{}}
\newlabel{iv:subunit:k51@cref}{{[subsection][8][16]16.8}{[1][372][]372}{}{}{}}
\newlabel{night:P3K.51}{{16.8}{372}{Circle-trace variation}{theorem.16.8}{}}
\newlabel{night:P3K.51@cref}{{[theorem][8][16]16.8}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:eq:matrix}{{16.138}{372}{Circle-trace variation}{equation.16.138}{}}
\newlabel{iv:k51:eq:matrix@cref}{{[equation][138][16]16.138}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:part:trace-maps}{{16.8}{372}{Circle actions and their trace maps}{section*.183}{}}
\newlabel{iv:k51:part:trace-maps@cref}{{[subsection][8][16]16.8}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:eq:full-action}{{16.139}{372}{Circle actions and their trace maps}{equation.16.139}{}}
\newlabel{iv:k51:eq:full-action@cref}{{[equation][139][16]16.139}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:eq:CT.1}{{16.140}{372}{Circle actions and their trace maps}{equation.16.140}{}}
\newlabel{iv:k51:eq:CT.1@cref}{{[equation][140][16]16.140}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:eq:CT.2}{{16.141}{372}{Circle actions and their trace maps}{equation.16.141}{}}
\newlabel{iv:k51:eq:CT.2@cref}{{[equation][141][16]16.141}{[1][372][]372}{}{}{}}
\newlabel{iv:k51:part:degrees}{{16.8}{373}{Axis degrees and the quaternion volume}{section*.184}{}}
\newlabel{iv:k51:part:degrees@cref}{{[subsection][8][16]16.8}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:axes}{{16.142}{373}{Axis degrees and the quaternion volume}{equation.16.142}{}}
\newlabel{iv:k51:eq:axes@cref}{{[equation][142][16]16.142}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:CT.3}{{16.143}{373}{Axis degrees and the quaternion volume}{equation.16.143}{}}
\newlabel{iv:k51:eq:CT.3@cref}{{[equation][143][16]16.143}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:inverse-axis-derivatives}{{16.144}{373}{Axis degrees and the quaternion volume}{equation.16.144}{}}
\newlabel{iv:k51:eq:inverse-axis-derivatives@cref}{{[equation][144][16]16.144}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:CT.4}{{16.145}{373}{Axis degrees and the quaternion volume}{equation.16.145}{}}
\newlabel{iv:k51:eq:CT.4@cref}{{[equation][145][16]16.145}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:CT.5}{{16.146}{373}{Axis degrees and the quaternion volume}{equation.16.146}{}}
\newlabel{iv:k51:eq:CT.5@cref}{{[equation][146][16]16.146}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:part:relative-chains}{{16.8}{373}{Graph cycles and integral variation}{section*.185}{}}
\newlabel{iv:k51:part:relative-chains@cref}{{[subsection][8][16]16.8}{[1][373][]373}{}{}{}}
\newlabel{iv:k51:eq:vertex-path}{{16.147}{374}{Graph cycles and integral variation}{equation.16.147}{}}
\newlabel{iv:k51:eq:vertex-path@cref}{{[equation][147][16]16.147}{[1][374][]374}{}{}{}}
\newlabel{iv:k51:eq:CT.6}{{16.148}{374}{Graph cycles and integral variation}{equation.16.148}{}}
\newlabel{iv:k51:eq:CT.6@cref}{{[equation][148][16]16.148}{[1][374][]374}{}{}{}}
\newlabel{iv:k51:eq:CT.7}{{16.149}{374}{Graph cycles and integral variation}{equation.16.149}{}}
\newlabel{iv:k51:eq:CT.7@cref}{{[equation][149][16]16.149}{[1][374][]374}{}{}{}}
\newlabel{iv:k51:eq:CT.8}{{16.150}{375}{Graph cycles and integral variation}{equation.16.150}{}}
\newlabel{iv:k51:eq:CT.8@cref}{{[equation][150][16]16.150}{[1][375][]375}{}{}{}}
\newlabel{iv:k51:eq:chain-identity}{{16.151}{375}{Graph cycles and integral variation}{equation.16.151}{}}
\newlabel{iv:k51:eq:chain-identity@cref}{{[equation][151][16]16.151}{[1][375][]375}{}{}{}}
\newlabel{iv:k51:eq:CT.9}{{16.152}{375}{Graph cycles and integral variation}{equation.16.152}{}}
\newlabel{iv:k51:eq:CT.9@cref}{{[equation][152][16]16.152}{[1][375][]375}{}{}{}}
\newlabel{iv:k51:eq:CT.10}{{16.153}{375}{Graph cycles and integral variation}{equation.16.153}{}}
\newlabel{iv:k51:eq:CT.10@cref}{{[equation][153][16]16.153}{[1][375][]375}{}{}{}}
\newlabel{iv:subunit:k53}{{16.9}{375}{Extension across the unselected collision}{subsection.16.9}{}}
\newlabel{iv:subunit:k53@cref}{{[subsection][9][16]16.9}{[1][375][]375}{}{}{}}
\newlabel{night:P3K.53}{{16.9}{375}{Unselected-collision extension}{theorem.16.9}{}}
\newlabel{night:P3K.53@cref}{{[theorem][9][16]16.9}{[1][375][]375}{}{}{}}
\newlabel{iv:k53:eq:source-statement}{{16.154}{375}{Unselected-collision extension}{equation.16.154}{}}
\newlabel{iv:k53:eq:source-statement@cref}{{[equation][154][16]16.154}{[1][375][]375}{}{}{}}
\newlabel{iv:k53:part:source}{{16.9}{376}{The collision graph and the selected node}{section*.186}{}}
\newlabel{iv:k53:part:source@cref}{{[subsection][9][16]16.9}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:source-proof}{{16.155}{376}{The collision graph and the selected node}{equation.16.155}{}}
\newlabel{iv:k53:eq:source-proof@cref}{{[equation][155][16]16.155}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:critical-values}{{16.156}{376}{The collision graph and the selected node}{equation.16.156}{}}
\newlabel{iv:k53:eq:critical-values@cref}{{[equation][156][16]16.156}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:polynomial}{{16.157}{376}{The collision graph and the selected node}{equation.16.157}{}}
\newlabel{iv:k53:eq:polynomial@cref}{{[equation][157][16]16.157}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:collision-graph}{{16.158}{376}{The collision graph and the selected node}{equation.16.158}{}}
\newlabel{iv:k53:eq:collision-graph@cref}{{[equation][158][16]16.158}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:selected-node}{{16.159}{376}{The collision graph and the selected node}{equation.16.159}{}}
\newlabel{iv:k53:eq:selected-node@cref}{{[equation][159][16]16.159}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:marked-point}{{16.160}{376}{The collision graph and the selected node}{equation.16.160}{}}
\newlabel{iv:k53:eq:marked-point@cref}{{[equation][160][16]16.160}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:part:roots}{{16.9}{376}{Source coordinates and cap roots}{section*.187}{}}
\newlabel{iv:k53:part:roots@cref}{{[subsection][9][16]16.9}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:source-inverse}{{16.161}{376}{Source coordinates and cap roots}{equation.16.161}{}}
\newlabel{iv:k53:eq:source-inverse@cref}{{[equation][161][16]16.161}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:normalized-source}{{16.162}{376}{Source coordinates and cap roots}{equation.16.162}{}}
\newlabel{iv:k53:eq:normalized-source@cref}{{[equation][162][16]16.162}{[1][376][]376}{}{}{}}
\newlabel{iv:k53:eq:cube-source}{{16.163}{377}{Source coordinates and cap roots}{equation.16.163}{}}
\newlabel{iv:k53:eq:cube-source@cref}{{[equation][163][16]16.163}{[1][376][]377}{}{}{}}
\newlabel{iv:k53:eq:cube-root}{{16.164}{377}{Source coordinates and cap roots}{equation.16.164}{}}
\newlabel{iv:k53:eq:cube-root@cref}{{[equation][164][16]16.164}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:variable-root}{{16.165}{377}{Source coordinates and cap roots}{equation.16.165}{}}
\newlabel{iv:k53:eq:variable-root@cref}{{[equation][165][16]16.165}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:infinity-source}{{16.166}{377}{Source coordinates and cap roots}{equation.16.166}{}}
\newlabel{iv:k53:eq:infinity-source@cref}{{[equation][166][16]16.166}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:good-root}{{16.167}{377}{Source coordinates and cap roots}{equation.16.167}{}}
\newlabel{iv:k53:eq:good-root@cref}{{[equation][167][16]16.167}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:reduced-root}{{16.168}{377}{Source coordinates and cap roots}{equation.16.168}{}}
\newlabel{iv:k53:eq:reduced-root@cref}{{[equation][168][16]16.168}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:root-deck}{{16.169}{377}{Source coordinates and cap roots}{equation.16.169}{}}
\newlabel{iv:k53:eq:root-deck@cref}{{[equation][169][16]16.169}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:eq:reduced-blowup}{{16.170}{377}{Source coordinates and cap roots}{equation.16.170}{}}
\newlabel{iv:k53:eq:reduced-blowup@cref}{{[equation][170][16]16.170}{[1][377][]377}{}{}{}}
\newlabel{iv:k53:part:line-annulus}{{16.9}{378}{Translation, Cartier maps and annular continuation}{section*.188}{}}
\newlabel{iv:k53:part:line-annulus@cref}{{[subsection][9][16]16.9}{[1][378][]378}{}{}{}}
\newlabel{iv:k53:eq:vertical-field}{{16.171}{378}{Translation, Cartier maps and annular continuation}{equation.16.171}{}}
\newlabel{iv:k53:eq:vertical-field@cref}{{[equation][171][16]16.171}{[1][378][]378}{}{}{}}
\newlabel{iv:k53:eq:cusp-normalization}{{16.172}{378}{Translation, Cartier maps and annular continuation}{equation.16.172}{}}
\newlabel{iv:k53:eq:cusp-normalization@cref}{{[equation][172][16]16.172}{[1][378][]378}{}{}{}}
\newlabel{iv:k53:eq:cusp-flow}{{16.173}{378}{Translation, Cartier maps and annular continuation}{equation.16.173}{}}
\newlabel{iv:k53:eq:cusp-flow@cref}{{[equation][173][16]16.173}{[1][378][]378}{}{}{}}
\newlabel{iv:k53:eq:line-inverse}{{16.174}{378}{Translation, Cartier maps and annular continuation}{equation.16.174}{}}
\newlabel{iv:k53:eq:line-inverse@cref}{{[equation][174][16]16.174}{[1][378][]378}{}{}{}}
\newlabel{iv:k53:part:return}{{16.9}{379}{The compact family and its positive return}{section*.189}{}}
\newlabel{iv:k53:part:return@cref}{{[subsection][9][16]16.9}{[1][379][]379}{}{}{}}
\newlabel{iv:k53:eq:mapping-torus}{{16.175}{380}{The compact family and its positive return}{equation.16.175}{}}
\newlabel{iv:k53:eq:mapping-torus@cref}{{[equation][175][16]16.175}{[1][380][]380}{}{}{}}
\newlabel{iv:subunit:k55}{{16.10}{380}{Ordinary products for unimodular fans}{subsection.16.10}{}}
\newlabel{iv:subunit:k55@cref}{{[subsection][10][16]16.10}{[1][380][]380}{}{}{}}
\newlabel{night:P3K.55}{{16.10}{380}{Unimodular fan products and trace relations}{theorem.16.10}{}}
\newlabel{night:P3K.55@cref}{{[theorem][10][16]16.10}{[1][380][]380}{}{}{}}
\newlabel{iv:k55:eq:statement-period}{{16.176}{380}{Unimodular fan products and trace relations}{equation.16.176}{}}
\newlabel{iv:k55:eq:statement-period@cref}{{[equation][176][16]16.176}{[1][380][]380}{}{}{}}
\newlabel{iv:k55:eq:statement-weights}{{16.177}{380}{Unimodular fan products and trace relations}{equation.16.177}{}}
\newlabel{iv:k55:eq:statement-weights@cref}{{[equation][177][16]16.177}{[1][380][]380}{}{}{}}
\newlabel{iv:k55:eq:statement-degrees}{{16.178}{380}{Unimodular fan products and trace relations}{equation.16.178}{}}
\newlabel{iv:k55:eq:statement-degrees@cref}{{[equation][178][16]16.178}{[1][380][]380}{}{}{}}
\newlabel{iv:k55:eq:statement-relations}{{16.179}{380}{Unimodular fan products and trace relations}{equation.16.179}{}}
\newlabel{iv:k55:eq:statement-relations@cref}{{[equation][179][16]16.179}{[1][380][]380}{}{}{}}
\newlabel{iv:k55:part:periods}{{16.10}{381}{Characters, periods and the fan map}{section*.190}{}}
\newlabel{iv:k55:part:periods@cref}{{[subsection][10][16]16.10}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:fan-triangles}{{16.180}{381}{Characters, periods and the fan map}{equation.16.180}{}}
\newlabel{iv:k55:eq:fan-triangles@cref}{{[equation][180][16]16.180}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:GF.1}{{16.181}{381}{Characters, periods and the fan map}{equation.16.181}{}}
\newlabel{iv:k55:eq:GF.1@cref}{{[equation][181][16]16.181}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:periods}{{16.182}{381}{Characters, periods and the fan map}{equation.16.182}{}}
\newlabel{iv:k55:eq:periods@cref}{{[equation][182][16]16.182}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:GF.2}{{16.183}{381}{Characters, periods and the fan map}{equation.16.183}{}}
\newlabel{iv:k55:eq:GF.2@cref}{{[equation][183][16]16.183}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:GF.3}{{16.184}{381}{Characters, periods and the fan map}{equation.16.184}{}}
\newlabel{iv:k55:eq:GF.3@cref}{{[equation][184][16]16.184}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:GF.4}{{16.185}{381}{Characters, periods and the fan map}{equation.16.185}{}}
\newlabel{iv:k55:eq:GF.4@cref}{{[equation][185][16]16.185}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:eq:GF.5}{{16.186}{381}{Characters, periods and the fan map}{equation.16.186}{}}
\newlabel{iv:k55:eq:GF.5@cref}{{[equation][186][16]16.186}{[1][381][]381}{}{}{}}
\newlabel{iv:k55:part:normal-products}{{16.10}{382}{Vertex maps and full normal contractions}{section*.191}{}}
\newlabel{iv:k55:part:normal-products@cref}{{[subsection][10][16]16.10}{[1][381][]382}{}{}{}}
\newlabel{iv:k55:eq:GF.6}{{16.187}{382}{Vertex maps and full normal contractions}{equation.16.187}{}}
\newlabel{iv:k55:eq:GF.6@cref}{{[equation][187][16]16.187}{[1][381][]382}{}{}{}}
\newlabel{iv:k55:eq:transition-inverses}{{16.188}{382}{Vertex maps and full normal contractions}{equation.16.188}{}}
\newlabel{iv:k55:eq:transition-inverses@cref}{{[equation][188][16]16.188}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:vertex-inverse}{{16.189}{382}{Vertex maps and full normal contractions}{equation.16.189}{}}
\newlabel{iv:k55:eq:vertex-inverse@cref}{{[equation][189][16]16.189}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:GF.7}{{16.190}{382}{Vertex maps and full normal contractions}{equation.16.190}{}}
\newlabel{iv:k55:eq:GF.7@cref}{{[equation][190][16]16.190}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:GF.8}{{16.191}{382}{Vertex maps and full normal contractions}{equation.16.191}{}}
\newlabel{iv:k55:eq:GF.8@cref}{{[equation][191][16]16.191}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:GF.9}{{16.192}{382}{Vertex maps and full normal contractions}{equation.16.192}{}}
\newlabel{iv:k55:eq:GF.9@cref}{{[equation][192][16]16.192}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:GF.10}{{16.193}{382}{Vertex maps and full normal contractions}{equation.16.193}{}}
\newlabel{iv:k55:eq:GF.10@cref}{{[equation][193][16]16.193}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:full-unit-factors}{{16.194}{382}{Vertex maps and full normal contractions}{equation.16.194}{}}
\newlabel{iv:k55:eq:full-unit-factors@cref}{{[equation][194][16]16.194}{[1][382][]382}{}{}{}}
\newlabel{iv:k55:eq:quaternion-expansion}{{16.195}{383}{Vertex maps and full normal contractions}{equation.16.195}{}}
\newlabel{iv:k55:eq:quaternion-expansion@cref}{{[equation][195][16]16.195}{[1][383][]383}{}{}{}}
\newlabel{iv:k55:eq:GF.10a}{{16.196}{383}{Vertex maps and full normal contractions}{equation.16.196}{}}
\newlabel{iv:k55:eq:GF.10a@cref}{{[equation][196][16]16.196}{[1][383][]383}{}{}{}}
\newlabel{iv:k55:eq:GF.11}{{16.197}{383}{Vertex maps and full normal contractions}{equation.16.197}{}}
\newlabel{iv:k55:eq:GF.11@cref}{{[equation][197][16]16.197}{[1][383][]383}{}{}{}}
\newlabel{iv:k55:eq:native-inverses}{{16.198}{383}{Vertex maps and full normal contractions}{equation.16.198}{}}
\newlabel{iv:k55:eq:native-inverses@cref}{{[equation][198][16]16.198}{[1][383][]383}{}{}{}}
\newlabel{iv:k55:eq:GF.12}{{16.199}{383}{Vertex maps and full normal contractions}{equation.16.199}{}}
\newlabel{iv:k55:eq:GF.12@cref}{{[equation][199][16]16.199}{[1][383][]383}{}{}{}}
\newlabel{iv:k55:part:local-traces}{{16.10}{384}{Physical weights and local trace degrees}{section*.192}{}}
\newlabel{iv:k55:part:local-traces@cref}{{[subsection][10][16]16.10}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:GF.13}{{16.200}{384}{Physical weights and local trace degrees}{equation.16.200}{}}
\newlabel{iv:k55:eq:GF.13@cref}{{[equation][200][16]16.200}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:GF.14}{{16.201}{384}{Physical weights and local trace degrees}{equation.16.201}{}}
\newlabel{iv:k55:eq:GF.14@cref}{{[equation][201][16]16.201}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:full-action}{{16.202}{384}{Physical weights and local trace degrees}{equation.16.202}{}}
\newlabel{iv:k55:eq:full-action@cref}{{[equation][202][16]16.202}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:GF.15}{{16.203}{384}{Physical weights and local trace degrees}{equation.16.203}{}}
\newlabel{iv:k55:eq:GF.15@cref}{{[equation][203][16]16.203}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:axis-derivatives}{{16.204}{384}{Physical weights and local trace degrees}{equation.16.204}{}}
\newlabel{iv:k55:eq:axis-derivatives@cref}{{[equation][204][16]16.204}{[1][384][]384}{}{}{}}
\newlabel{iv:k55:eq:GF.16}{{16.205}{385}{Physical weights and local trace degrees}{equation.16.205}{}}
\newlabel{iv:k55:eq:GF.16@cref}{{[equation][205][16]16.205}{[1][385][]385}{}{}{}}
\newlabel{iv:k55:eq:GF.17}{{16.206}{385}{Physical weights and local trace degrees}{equation.16.206}{}}
\newlabel{iv:k55:eq:GF.17@cref}{{[equation][206][16]16.206}{[1][385][]385}{}{}{}}
\newlabel{iv:k55:part:relations}{{16.10}{385}{Integral variation and derivative relations}{section*.193}{}}
\newlabel{iv:k55:part:relations@cref}{{[subsection][10][16]16.10}{[1][385][]385}{}{}{}}
\newlabel{iv:k55:eq:GF.18}{{16.207}{385}{Integral variation and derivative relations}{equation.16.207}{}}
\newlabel{iv:k55:eq:GF.18@cref}{{[equation][207][16]16.207}{[1][385][]385}{}{}{}}
\newlabel{iv:k55:eq:GF.19}{{16.208}{385}{Integral variation and derivative relations}{equation.16.208}{}}
\newlabel{iv:k55:eq:GF.19@cref}{{[equation][208][16]16.208}{[1][385][]385}{}{}{}}
\newlabel{iv:k55:eq:intersection-square}{{16.209}{385}{Integral variation and derivative relations}{equation.16.209}{}}
\newlabel{iv:k55:eq:intersection-square@cref}{{[equation][209][16]16.209}{[1][385][]385}{}{}{}}
\newlabel{iv:subunit:k61}{{16.11}{386}{The scalar outer normal obstruction}{subsection.16.11}{}}
\newlabel{iv:subunit:k61@cref}{{[subsection][11][16]16.11}{[1][386][]386}{}{}{}}
\newlabel{night:P3K.61}{{16.11}{386}{Scalar outer clutch and marked products}{theorem.16.11}{}}
\newlabel{night:P3K.61@cref}{{[theorem][11][16]16.11}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:statement-outer}{{16.210}{386}{Scalar outer clutch and marked products}{equation.16.210}{}}
\newlabel{iv:k61:eq:statement-outer@cref}{{[equation][210][16]16.210}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:statement-determinant}{{16.211}{386}{Scalar outer clutch and marked products}{equation.16.211}{}}
\newlabel{iv:k61:eq:statement-determinant@cref}{{[equation][211][16]16.211}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:part:closed-charts}{{16.11}{386}{Full periods and closed scalar charts}{section*.194}{}}
\newlabel{iv:k61:part:closed-charts@cref}{{[subsection][11][16]16.11}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:periods}{{16.212}{386}{Full periods and closed scalar charts}{equation.16.212}{}}
\newlabel{iv:k61:eq:periods@cref}{{[equation][212][16]16.212}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:period-inverses}{{16.213}{386}{Full periods and closed scalar charts}{equation.16.213}{}}
\newlabel{iv:k61:eq:period-inverses@cref}{{[equation][213][16]16.213}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:closed-map}{{16.214}{386}{Full periods and closed scalar charts}{equation.16.214}{}}
\newlabel{iv:k61:eq:closed-map@cref}{{[equation][214][16]16.214}{[1][386][]386}{}{}{}}
\newlabel{iv:k61:eq:vertex-maps}{{16.215}{387}{Full periods and closed scalar charts}{equation.16.215}{}}
\newlabel{iv:k61:eq:vertex-maps@cref}{{[equation][215][16]16.215}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:chart-inverses}{{16.216}{387}{Full periods and closed scalar charts}{equation.16.216}{}}
\newlabel{iv:k61:eq:chart-inverses@cref}{{[equation][216][16]16.216}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:full-transitions}{{16.217}{387}{Full periods and closed scalar charts}{equation.16.217}{}}
\newlabel{iv:k61:eq:full-transitions@cref}{{[equation][217][16]16.217}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:transition-inverses}{{16.218}{387}{Full periods and closed scalar charts}{equation.16.218}{}}
\newlabel{iv:k61:eq:transition-inverses@cref}{{[equation][218][16]16.218}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:SOC.1}{{16.219}{387}{Full periods and closed scalar charts}{equation.16.219}{}}
\newlabel{iv:k61:eq:SOC.1@cref}{{[equation][219][16]16.219}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:pullback}{{16.220}{387}{Full periods and closed scalar charts}{equation.16.220}{}}
\newlabel{iv:k61:eq:pullback@cref}{{[equation][220][16]16.220}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:part:outer-clutch}{{16.11}{387}{The two outer normal comparisons}{section*.195}{}}
\newlabel{iv:k61:part:outer-clutch@cref}{{[subsection][11][16]16.11}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:SOC.2}{{16.221}{387}{The two outer normal comparisons}{equation.16.221}{}}
\newlabel{iv:k61:eq:SOC.2@cref}{{[equation][221][16]16.221}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:SOC.3}{{16.222}{387}{The two outer normal comparisons}{equation.16.222}{}}
\newlabel{iv:k61:eq:SOC.3@cref}{{[equation][222][16]16.222}{[1][387][]387}{}{}{}}
\newlabel{iv:k61:eq:SOC.4}{{16.223}{388}{The two outer normal comparisons}{equation.16.223}{}}
\newlabel{iv:k61:eq:SOC.4@cref}{{[equation][223][16]16.223}{[1][387][]388}{}{}{}}
\newlabel{iv:k61:eq:SOC.5}{{16.224}{388}{The two outer normal comparisons}{equation.16.224}{}}
\newlabel{iv:k61:eq:SOC.5@cref}{{[equation][224][16]16.224}{[1][388][]388}{}{}{}}
\newlabel{iv:k61:part:marked-obstruction}{{16.11}{388}{The marked three-curve obstruction}{section*.196}{}}
\newlabel{iv:k61:part:marked-obstruction@cref}{{[subsection][11][16]16.11}{[1][388][]388}{}{}{}}
\newlabel{iv:k61:eq:curve-ratio}{{16.225}{388}{The marked three-curve obstruction}{equation.16.225}{}}
\newlabel{iv:k61:eq:curve-ratio@cref}{{[equation][225][16]16.225}{[1][388][]388}{}{}{}}
\newlabel{iv:k61:eq:SOC.6}{{16.226}{388}{The marked three-curve obstruction}{equation.16.226}{}}
\newlabel{iv:k61:eq:SOC.6@cref}{{[equation][226][16]16.226}{[1][388][]388}{}{}{}}
\newlabel{iv:k61:eq:normal-transition}{{16.227}{389}{The marked three-curve obstruction}{equation.16.227}{}}
\newlabel{iv:k61:eq:normal-transition@cref}{{[equation][227][16]16.227}{[1][388][]389}{}{}{}}
\newlabel{iv:k61:eq:SOC.7}{{16.228}{389}{The marked three-curve obstruction}{equation.16.228}{}}
\newlabel{iv:k61:eq:SOC.7@cref}{{[equation][228][16]16.228}{[1][389][]389}{}{}{}}
\newlabel{iv:k61:eq:transport-inverse}{{16.229}{389}{The marked three-curve obstruction}{equation.16.229}{}}
\newlabel{iv:k61:eq:transport-inverse@cref}{{[equation][229][16]16.229}{[1][389][]389}{}{}{}}
\newlabel{night:P3K.62}{{16.12}{389}{Native scalar returns and the marked product obstruction}{theorem.16.12}{}}
\newlabel{night:P3K.62@cref}{{[theorem][12][16]16.12}{[1][389][]389}{}{}{}}
\newlabel{iv:subunit:k62_statement}{{16.12}{389}{Native scalar returns and the marked product obstruction}{section*.197}{}}
\newlabel{iv:subunit:k62_statement@cref}{{[theorem][12][16]16.12}{[1][389][]389}{}{}{}}
\newlabel{iv:k62:eq:marked-periods}{{16.230}{389}{Native scalar returns and the marked product obstruction}{equation.16.230}{}}
\newlabel{iv:k62:eq:marked-periods@cref}{{[equation][230][16]16.230}{[1][389][]389}{}{}{}}
\newlabel{iv:k62:eq:P3K.62.0}{{16.231}{389}{Native scalar returns and the marked product obstruction}{equation.16.231}{}}
\newlabel{iv:k62:eq:P3K.62.0@cref}{{[equation][231][16]16.231}{[1][389][]389}{}{}{}}
\newlabel{iv:subunit:k62_c1_product}{{16.11}{390}{The scalar outer normal obstruction}{section*.198}{}}
\newlabel{iv:subunit:k62_c1_product@cref}{{[subsection][11][16]16.11}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:part:scalar-seam}{{16.11}{390}{The scalar seam}{section*.199}{}}
\newlabel{iv:k62:part:scalar-seam@cref}{{[subsection][11][16]16.11}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:c1-periods}{{16.232}{390}{The scalar seam}{equation.16.232}{}}
\newlabel{iv:k62:eq:c1-periods@cref}{{[equation][232][16]16.232}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:SCN.1}{{16.233}{390}{The scalar seam}{equation.16.233}{}}
\newlabel{iv:k62:eq:SCN.1@cref}{{[equation][233][16]16.233}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:SCN.2}{{16.234}{390}{The scalar seam}{equation.16.234}{}}
\newlabel{iv:k62:eq:SCN.2@cref}{{[equation][234][16]16.234}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:SCN.3}{{16.235}{390}{The scalar seam}{equation.16.235}{}}
\newlabel{iv:k62:eq:SCN.3@cref}{{[equation][235][16]16.235}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:SCN.4}{{16.236}{390}{The scalar seam}{equation.16.236}{}}
\newlabel{iv:k62:eq:SCN.4@cref}{{[equation][236][16]16.236}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:eq:SCN.5}{{16.237}{390}{The scalar seam}{equation.16.237}{}}
\newlabel{iv:k62:eq:SCN.5@cref}{{[equation][237][16]16.237}{[1][390][]390}{}{}{}}
\newlabel{iv:k62:part:native-c1}{{16.11}{391}{The native first-star product and Cox lift}{section*.200}{}}
\newlabel{iv:k62:part:native-c1@cref}{{[subsection][11][16]16.11}{[1][390][]391}{}{}{}}
\newlabel{iv:k62:eq:SCN.6}{{16.238}{391}{The native first-star product and Cox lift}{equation.16.238}{}}
\newlabel{iv:k62:eq:SCN.6@cref}{{[equation][238][16]16.238}{[1][390][]391}{}{}{}}
\newlabel{iv:k62:eq:c1-transition}{{16.239}{391}{The native first-star product and Cox lift}{equation.16.239}{}}
\newlabel{iv:k62:eq:c1-transition@cref}{{[equation][239][16]16.239}{[1][390][]391}{}{}{}}
\newlabel{iv:k62:eq:SCN.7}{{16.240}{391}{The native first-star product and Cox lift}{equation.16.240}{}}
\newlabel{iv:k62:eq:SCN.7@cref}{{[equation][240][16]16.240}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:eq:SCN.8}{{16.241}{391}{The native first-star product and Cox lift}{equation.16.241}{}}
\newlabel{iv:k62:eq:SCN.8@cref}{{[equation][241][16]16.241}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:eq:SCN.9}{{16.242}{391}{The native first-star product and Cox lift}{equation.16.242}{}}
\newlabel{iv:k62:eq:SCN.9@cref}{{[equation][242][16]16.242}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:eq:cox-c1-inverse}{{16.243}{391}{The native first-star product and Cox lift}{equation.16.243}{}}
\newlabel{iv:k62:eq:cox-c1-inverse@cref}{{[equation][243][16]16.243}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:eq:cox-c1-other-ruling}{{16.244}{391}{The native first-star product and Cox lift}{equation.16.244}{}}
\newlabel{iv:k62:eq:cox-c1-other-ruling@cref}{{[equation][244][16]16.244}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:eq:cox-c1-dictionary}{{16.245}{391}{The native first-star product and Cox lift}{equation.16.245}{}}
\newlabel{iv:k62:eq:cox-c1-dictionary@cref}{{[equation][245][16]16.245}{[1][391][]391}{}{}{}}
\newlabel{iv:k62:part:ordinary-c1}{{16.11}{392}{The doubled ordinary product and its trace degrees}{section*.201}{}}
\newlabel{iv:k62:part:ordinary-c1@cref}{{[subsection][11][16]16.11}{[1][391][]392}{}{}{}}
\newlabel{iv:k62:eq:c1-vertex-inverse}{{16.246}{392}{The doubled ordinary product and its trace degrees}{equation.16.246}{}}
\newlabel{iv:k62:eq:c1-vertex-inverse@cref}{{[equation][246][16]16.246}{[1][391][]392}{}{}{}}
\newlabel{iv:k62:eq:c1-full-normal}{{16.247}{392}{The doubled ordinary product and its trace degrees}{equation.16.247}{}}
\newlabel{iv:k62:eq:c1-full-normal@cref}{{[equation][247][16]16.247}{[1][392][]392}{}{}{}}
\newlabel{iv:k62:eq:SCN.10}{{16.248}{392}{The doubled ordinary product and its trace degrees}{equation.16.248}{}}
\newlabel{iv:k62:eq:SCN.10@cref}{{[equation][248][16]16.248}{[1][392][]392}{}{}{}}
\newlabel{iv:k62:eq:c1-quaternion}{{16.249}{392}{The doubled ordinary product and its trace degrees}{equation.16.249}{}}
\newlabel{iv:k62:eq:c1-quaternion@cref}{{[equation][249][16]16.249}{[1][392][]392}{}{}{}}
\newlabel{iv:k62:eq:c1-contraction-data}{{16.250}{392}{The doubled ordinary product and its trace degrees}{equation.16.250}{}}
\newlabel{iv:k62:eq:c1-contraction-data@cref}{{[equation][250][16]16.250}{[1][392][]392}{}{}{}}
\newlabel{iv:k62:eq:SCN.11}{{16.251}{392}{The doubled ordinary product and its trace degrees}{equation.16.251}{}}
\newlabel{iv:k62:eq:SCN.11@cref}{{[equation][251][16]16.251}{[1][392][]392}{}{}{}}
\newlabel{iv:k62:eq:SCN.12}{{16.252}{393}{The doubled ordinary product and its trace degrees}{equation.16.252}{}}
\newlabel{iv:k62:eq:SCN.12@cref}{{[equation][252][16]16.252}{[1][392][]393}{}{}{}}
\newlabel{iv:k62:eq:SCN.13}{{16.253}{393}{The doubled ordinary product and its trace degrees}{equation.16.253}{}}
\newlabel{iv:k62:eq:SCN.13@cref}{{[equation][253][16]16.253}{[1][392][]393}{}{}{}}
\newlabel{iv:k62:eq:c1-left-degree}{{16.254}{393}{The doubled ordinary product and its trace degrees}{equation.16.254}{}}
\newlabel{iv:k62:eq:c1-left-degree@cref}{{[equation][254][16]16.254}{[1][393][]393}{}{}{}}
\newlabel{iv:k62:eq:c1-cylinder}{{16.255}{393}{The doubled ordinary product and its trace degrees}{equation.16.255}{}}
\newlabel{iv:k62:eq:c1-cylinder@cref}{{[equation][255][16]16.255}{[1][393][]393}{}{}{}}
\newlabel{iv:k62:eq:SCN.14}{{16.256}{393}{The doubled ordinary product and its trace degrees}{equation.16.256}{}}
\newlabel{iv:k62:eq:SCN.14@cref}{{[equation][256][16]16.256}{[1][393][]393}{}{}{}}
\newlabel{iv:subunit:k62_outer_clutch}{{16.11}{393}{The doubled ordinary product and its trace degrees}{section*.202}{}}
\newlabel{iv:subunit:k62_outer_clutch@cref}{{[subsection][11][16]16.11}{[1][393][]393}{}{}{}}
\newlabel{iv:k62:part:outer-normal}{{16.11}{393}{The outer normal transition}{section*.203}{}}
\newlabel{iv:k62:part:outer-normal@cref}{{[subsection][11][16]16.11}{[1][393][]393}{}{}{}}
\newlabel{iv:k62:eq:SCN.15}{{16.257}{393}{The outer normal transition}{equation.16.257}{}}
\newlabel{iv:k62:eq:SCN.15@cref}{{[equation][257][16]16.257}{[1][393][]393}{}{}{}}
\newlabel{iv:k62:eq:outer-second-chart}{{16.258}{394}{The outer normal transition}{equation.16.258}{}}
\newlabel{iv:k62:eq:outer-second-chart@cref}{{[equation][258][16]16.258}{[1][393][]394}{}{}{}}
\newlabel{iv:k62:eq:SCN.16}{{16.259}{394}{The outer normal transition}{equation.16.259}{}}
\newlabel{iv:k62:eq:SCN.16@cref}{{[equation][259][16]16.259}{[1][393][]394}{}{}{}}
\newlabel{iv:k62:eq:SCN.17}{{16.260}{394}{The outer normal transition}{equation.16.260}{}}
\newlabel{iv:k62:eq:SCN.17@cref}{{[equation][260][16]16.260}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:outer-full-map}{{16.261}{394}{The outer normal transition}{equation.16.261}{}}
\newlabel{iv:k62:eq:outer-full-map@cref}{{[equation][261][16]16.261}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:SCN.18}{{16.262}{394}{The outer normal transition}{equation.16.262}{}}
\newlabel{iv:k62:eq:SCN.18@cref}{{[equation][262][16]16.262}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:outer-positive-involution}{{16.263}{394}{The outer normal transition}{equation.16.263}{}}
\newlabel{iv:k62:eq:outer-positive-involution@cref}{{[equation][263][16]16.263}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:outer-positive-matrix}{{16.264}{394}{The outer normal transition}{equation.16.264}{}}
\newlabel{iv:k62:eq:outer-positive-matrix@cref}{{[equation][264][16]16.264}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:SCN.19}{{16.265}{394}{The outer normal transition}{equation.16.265}{}}
\newlabel{iv:k62:eq:SCN.19@cref}{{[equation][265][16]16.265}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:eq:outer-cap-frame}{{16.266}{394}{The outer normal transition}{equation.16.266}{}}
\newlabel{iv:k62:eq:outer-cap-frame@cref}{{[equation][266][16]16.266}{[1][394][]394}{}{}{}}
\newlabel{iv:k62:part:outer-cech}{{16.11}{395}{The integral line class and its orientation}{section*.204}{}}
\newlabel{iv:k62:part:outer-cech@cref}{{[subsection][11][16]16.11}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:eq:SCN.20}{{16.267}{395}{The integral line class and its orientation}{equation.16.267}{}}
\newlabel{iv:k62:eq:SCN.20@cref}{{[equation][267][16]16.267}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:eq:SCN.21}{{16.268}{395}{The integral line class and its orientation}{equation.16.268}{}}
\newlabel{iv:k62:eq:SCN.21@cref}{{[equation][268][16]16.268}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:eq:outer-connection-arrow}{{16.269}{395}{The integral line class and its orientation}{equation.16.269}{}}
\newlabel{iv:k62:eq:outer-connection-arrow@cref}{{[equation][269][16]16.269}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:eq:outer-cech-inverse}{{16.270}{395}{The integral line class and its orientation}{equation.16.270}{}}
\newlabel{iv:k62:eq:outer-cech-inverse@cref}{{[equation][270][16]16.270}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:eq:outer-direct-sum}{{16.271}{395}{The integral line class and its orientation}{equation.16.271}{}}
\newlabel{iv:k62:eq:outer-direct-sum@cref}{{[equation][271][16]16.271}{[1][395][]395}{}{}{}}
\newlabel{iv:k62:part:outer-marked}{{16.11}{396}{The marked three-curve consequence}{section*.205}{}}
\newlabel{iv:k62:part:outer-marked@cref}{{[subsection][11][16]16.11}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:outer-pointed-equations}{{16.272}{396}{The marked three-curve consequence}{equation.16.272}{}}
\newlabel{iv:k62:eq:outer-pointed-equations@cref}{{[equation][272][16]16.272}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:outer-normal-equation}{{16.273}{396}{The marked three-curve consequence}{equation.16.273}{}}
\newlabel{iv:k62:eq:outer-normal-equation@cref}{{[equation][273][16]16.273}{[1][396][]396}{}{}{}}
\newlabel{iv:subunit:k62_c2_product}{{16.11}{396}{The marked three-curve consequence}{section*.206}{}}
\newlabel{iv:subunit:k62_c2_product@cref}{{[subsection][11][16]16.11}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:part:native-c2}{{16.11}{396}{The second native star and its relative return}{section*.207}{}}
\newlabel{iv:k62:part:native-c2@cref}{{[subsection][11][16]16.11}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:c2-native-coordinates}{{16.274}{396}{The second native star and its relative return}{equation.16.274}{}}
\newlabel{iv:k62:eq:c2-native-coordinates@cref}{{[equation][274][16]16.274}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:SCN.22}{{16.275}{396}{The second native star and its relative return}{equation.16.275}{}}
\newlabel{iv:k62:eq:SCN.22@cref}{{[equation][275][16]16.275}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:c2-transition-inverse}{{16.276}{396}{The second native star and its relative return}{equation.16.276}{}}
\newlabel{iv:k62:eq:c2-transition-inverse@cref}{{[equation][276][16]16.276}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:c2-first-cut}{{16.277}{396}{The second native star and its relative return}{equation.16.277}{}}
\newlabel{iv:k62:eq:c2-first-cut@cref}{{[equation][277][16]16.277}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:SCN.23}{{16.278}{396}{The second native star and its relative return}{equation.16.278}{}}
\newlabel{iv:k62:eq:SCN.23@cref}{{[equation][278][16]16.278}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:c2-other-ruling}{{16.279}{396}{The second native star and its relative return}{equation.16.279}{}}
\newlabel{iv:k62:eq:c2-other-ruling@cref}{{[equation][279][16]16.279}{[1][396][]396}{}{}{}}
\newlabel{iv:k62:eq:c2-other-ruling-map}{{16.280}{397}{The second native star and its relative return}{equation.16.280}{}}
\newlabel{iv:k62:eq:c2-other-ruling-map@cref}{{[equation][280][16]16.280}{[1][396][]397}{}{}{}}
\newlabel{iv:k62:eq:c2-primitive-prisms}{{16.281}{397}{The second native star and its relative return}{equation.16.281}{}}
\newlabel{iv:k62:eq:c2-primitive-prisms@cref}{{[equation][281][16]16.281}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:SCN.24}{{16.282}{397}{The second native star and its relative return}{equation.16.282}{}}
\newlabel{iv:k62:eq:SCN.24@cref}{{[equation][282][16]16.282}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:c2-boundary-inverse}{{16.283}{397}{The second native star and its relative return}{equation.16.283}{}}
\newlabel{iv:k62:eq:c2-boundary-inverse@cref}{{[equation][283][16]16.283}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:SCN.25}{{16.284}{397}{The second native star and its relative return}{equation.16.284}{}}
\newlabel{iv:k62:eq:SCN.25@cref}{{[equation][284][16]16.284}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:c2-signed-prisms}{{16.285}{397}{The second native star and its relative return}{equation.16.285}{}}
\newlabel{iv:k62:eq:c2-signed-prisms@cref}{{[equation][285][16]16.285}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:c2-signed-closing}{{16.286}{397}{The second native star and its relative return}{equation.16.286}{}}
\newlabel{iv:k62:eq:c2-signed-closing@cref}{{[equation][286][16]16.286}{[1][397][]397}{}{}{}}
\newlabel{iv:k62:eq:SCN.26}{{16.287}{398}{The second native star and its relative return}{equation.16.287}{}}
\newlabel{iv:k62:eq:SCN.26@cref}{{[equation][287][16]16.287}{[1][397][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-cut-comparison}{{16.288}{398}{The second native star and its relative return}{equation.16.288}{}}
\newlabel{iv:k62:eq:c2-cut-comparison@cref}{{[equation][288][16]16.288}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-cap-square}{{16.289}{398}{The second native star and its relative return}{equation.16.289}{}}
\newlabel{iv:k62:eq:c2-cap-square@cref}{{[equation][289][16]16.289}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:part:c2-bordism}{{16.11}{398}{The second-star characteristic bordism}{section*.209}{}}
\newlabel{iv:k62:part:c2-bordism@cref}{{[subsection][11][16]16.11}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:SCN.27}{{16.290}{398}{The second-star characteristic bordism}{equation.16.290}{}}
\newlabel{iv:k62:eq:SCN.27@cref}{{[equation][290][16]16.290}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-outer-full}{{16.291}{398}{The second-star characteristic bordism}{equation.16.291}{}}
\newlabel{iv:k62:eq:c2-outer-full@cref}{{[equation][291][16]16.291}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-to-c1-outer}{{16.292}{398}{The second-star characteristic bordism}{equation.16.292}{}}
\newlabel{iv:k62:eq:c2-to-c1-outer@cref}{{[equation][292][16]16.292}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-master-dictionary}{{16.293}{398}{The second-star characteristic bordism}{equation.16.293}{}}
\newlabel{iv:k62:eq:c2-master-dictionary@cref}{{[equation][293][16]16.293}{[1][398][]398}{}{}{}}
\newlabel{iv:k62:eq:c2-moment-map}{{16.294}{399}{The second-star characteristic bordism}{equation.16.294}{}}
\newlabel{iv:k62:eq:c2-moment-map@cref}{{[equation][294][16]16.294}{[1][398][]399}{}{}{}}
\newlabel{iv:k62:eq:c2-cap-line-inverse}{{16.295}{399}{The second-star characteristic bordism}{equation.16.295}{}}
\newlabel{iv:k62:eq:c2-cap-line-inverse@cref}{{[equation][295][16]16.295}{[1][399][]399}{}{}{}}
\newlabel{iv:k62:eq:c2-common-gauge}{{16.296}{399}{The second-star characteristic bordism}{equation.16.296}{}}
\newlabel{iv:k62:eq:c2-common-gauge@cref}{{[equation][296][16]16.296}{[1][399][]399}{}{}{}}
\newlabel{iv:k62:eq:c2-constant-clutch}{{16.297}{399}{The second-star characteristic bordism}{equation.16.297}{}}
\newlabel{iv:k62:eq:c2-constant-clutch@cref}{{[equation][297][16]16.297}{[1][399][]399}{}{}{}}
\newlabel{iv:k62:eq:c2-sphere-relation}{{16.298}{400}{The second-star characteristic bordism}{equation.16.298}{}}
\newlabel{iv:k62:eq:c2-sphere-relation@cref}{{[equation][298][16]16.298}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:c2-sphere-pushforward}{{16.299}{400}{The second-star characteristic bordism}{equation.16.299}{}}
\newlabel{iv:k62:eq:c2-sphere-pushforward@cref}{{[equation][299][16]16.299}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:c2-boundary-index}{{16.300}{400}{The second-star characteristic bordism}{equation.16.300}{}}
\newlabel{iv:k62:eq:c2-boundary-index@cref}{{[equation][300][16]16.300}{[1][400][]400}{}{}{}}
\newlabel{iv:subunit:k62_flop_return}{{16.11}{400}{The second-star characteristic bordism}{section*.210}{}}
\newlabel{iv:subunit:k62_flop_return@cref}{{[subsection][11][16]16.11}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:part:flop-return}{{16.11}{400}{The native flop and its central coordinate}{section*.211}{}}
\newlabel{iv:k62:part:flop-return@cref}{{[subsection][11][16]16.11}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:flop-transported-domain}{{16.301}{400}{The native flop and its central coordinate}{equation.16.301}{}}
\newlabel{iv:k62:eq:flop-transported-domain@cref}{{[equation][301][16]16.301}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:flop-link-products}{{16.302}{400}{The native flop and its central coordinate}{equation.16.302}{}}
\newlabel{iv:k62:eq:flop-link-products@cref}{{[equation][302][16]16.302}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:flop-cox-quaternion-inverse}{{16.303}{400}{The native flop and its central coordinate}{equation.16.303}{}}
\newlabel{iv:k62:eq:flop-cox-quaternion-inverse@cref}{{[equation][303][16]16.303}{[1][400][]400}{}{}{}}
\newlabel{iv:k62:eq:SCN.28}{{16.304}{401}{The native flop and its central coordinate}{equation.16.304}{}}
\newlabel{iv:k62:eq:SCN.28@cref}{{[equation][304][16]16.304}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-link-inverses}{{16.305}{401}{The native flop and its central coordinate}{equation.16.305}{}}
\newlabel{iv:k62:eq:flop-link-inverses@cref}{{[equation][305][16]16.305}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-four-weights}{{16.306}{401}{The native flop and its central coordinate}{equation.16.306}{}}
\newlabel{iv:k62:eq:flop-four-weights@cref}{{[equation][306][16]16.306}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-four-weight-square}{{16.307}{401}{The native flop and its central coordinate}{equation.16.307}{}}
\newlabel{iv:k62:eq:flop-four-weight-square@cref}{{[equation][307][16]16.307}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:SCN.29}{{16.308}{401}{The native flop and its central coordinate}{equation.16.308}{}}
\newlabel{iv:k62:eq:SCN.29@cref}{{[equation][308][16]16.308}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-conjugation-inverse}{{16.309}{401}{The native flop and its central coordinate}{equation.16.309}{}}
\newlabel{iv:k62:eq:flop-conjugation-inverse@cref}{{[equation][309][16]16.309}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-complex-reset}{{16.310}{401}{The native flop and its central coordinate}{equation.16.310}{}}
\newlabel{iv:k62:eq:flop-complex-reset@cref}{{[equation][310][16]16.310}{[1][401][]401}{}{}{}}
\newlabel{iv:k62:eq:flop-reset-coordinates}{{16.311}{402}{The native flop and its central coordinate}{equation.16.311}{}}
\newlabel{iv:k62:eq:flop-reset-coordinates@cref}{{[equation][311][16]16.311}{[1][401][]402}{}{}{}}
\newlabel{iv:k62:part:all-windings}{{16.11}{402}{Every integral scalar winding}{section*.212}{}}
\newlabel{iv:k62:part:all-windings@cref}{{[subsection][11][16]16.11}{[1][402][]402}{}{}{}}
\newlabel{night:P3K.63}{{16.13}{402}{Selected-cusp pairing and integer coordinates}{theorem.16.13}{}}
\newlabel{night:P3K.63@cref}{{[theorem][13][16]16.13}{[1][402][]402}{}{}{}}
\newlabel{iv:subunit:k63_statement}{{16.13}{402}{Selected-cusp pairing and integer coordinates}{theorem.16.13}{}}
\newlabel{iv:subunit:k63_statement@cref}{{[theorem][13][16]16.13}{[1][402][]402}{}{}{}}
\newlabel{iv:subunit:k63_quotient}{{16.11}{402}{The scalar outer normal obstruction}{section*.213}{}}
\newlabel{iv:subunit:k63_quotient@cref}{{[subsection][11][16]16.11}{[1][402][]402}{}{}{}}
\newlabel{iv:k63:part:quotient-products}{{16.11}{402}{The marked periods and quotient products}{section*.214}{}}
\newlabel{iv:k63:part:quotient-products@cref}{{[subsection][11][16]16.11}{[1][402][]402}{}{}{}}
\newlabel{iv:k63:eq:SQ.1}{{16.312}{402}{The marked periods and quotient products}{equation.16.312}{}}
\newlabel{iv:k63:eq:SQ.1@cref}{{[equation][312][16]16.312}{[1][402][]402}{}{}{}}
\newlabel{iv:k63:eq:quotient-character-period-map}{{16.313}{402}{The marked periods and quotient products}{equation.16.313}{}}
\newlabel{iv:k63:eq:quotient-character-period-map@cref}{{[equation][313][16]16.313}{[1][402][]402}{}{}{}}
\newlabel{iv:k63:eq:SQ.2}{{16.314}{403}{The marked periods and quotient products}{equation.16.314}{}}
\newlabel{iv:k63:eq:SQ.2@cref}{{[equation][314][16]16.314}{[1][402][]403}{}{}{}}
\newlabel{iv:k63:eq:quotient-unit-inverse}{{16.315}{403}{The marked periods and quotient products}{equation.16.315}{}}
\newlabel{iv:k63:eq:quotient-unit-inverse@cref}{{[equation][315][16]16.315}{[1][403][]403}{}{}{}}
\newlabel{iv:k63:eq:SQ.3}{{16.316}{403}{The marked periods and quotient products}{equation.16.316}{}}
\newlabel{iv:k63:eq:SQ.3@cref}{{[equation][316][16]16.316}{[1][403][]403}{}{}{}}
\newlabel{iv:k63:eq:quotient-frame-inverse}{{16.317}{403}{The marked periods and quotient products}{equation.16.317}{}}
\newlabel{iv:k63:eq:quotient-frame-inverse@cref}{{[equation][317][16]16.317}{[1][403][]403}{}{}{}}
\newlabel{iv:k63:eq:quotient-suspension-inverse}{{16.318}{403}{The marked periods and quotient products}{equation.16.318}{}}
\newlabel{iv:k63:eq:quotient-suspension-inverse@cref}{{[equation][318][16]16.318}{[1][403][]403}{}{}{}}
\newlabel{iv:k63:eq:SQ.4}{{16.319}{404}{The marked periods and quotient products}{equation.16.319}{}}
\newlabel{iv:k63:eq:SQ.4@cref}{{[equation][319][16]16.319}{[1][403][]404}{}{}{}}
\newlabel{iv:k63:part:fixed-sphere-lift}{{16.11}{404}{The period coefficient and the fixed-sphere lift}{section*.215}{}}
\newlabel{iv:k63:part:fixed-sphere-lift@cref}{{[subsection][11][16]16.11}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:quotient-period-inverse}{{16.320}{404}{The period coefficient and the fixed-sphere lift}{equation.16.320}{}}
\newlabel{iv:k63:eq:quotient-period-inverse@cref}{{[equation][320][16]16.320}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:SQ.4a}{{16.321}{404}{The period coefficient and the fixed-sphere lift}{equation.16.321}{}}
\newlabel{iv:k63:eq:SQ.4a@cref}{{[equation][321][16]16.321}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:quotient-period-conjugation}{{16.322}{404}{The period coefficient and the fixed-sphere lift}{equation.16.322}{}}
\newlabel{iv:k63:eq:quotient-period-conjugation@cref}{{[equation][322][16]16.322}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:quotient-determinant-bound}{{16.323}{404}{The period coefficient and the fixed-sphere lift}{equation.16.323}{}}
\newlabel{iv:k63:eq:quotient-determinant-bound@cref}{{[equation][323][16]16.323}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:quotient-positive-determinant}{{16.324}{404}{The period coefficient and the fixed-sphere lift}{equation.16.324}{}}
\newlabel{iv:k63:eq:quotient-positive-determinant@cref}{{[equation][324][16]16.324}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:quotient-deck-indices}{{16.325}{404}{The period coefficient and the fixed-sphere lift}{equation.16.325}{}}
\newlabel{iv:k63:eq:quotient-deck-indices@cref}{{[equation][325][16]16.325}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:SQ.4b}{{16.326}{404}{The period coefficient and the fixed-sphere lift}{equation.16.326}{}}
\newlabel{iv:k63:eq:SQ.4b@cref}{{[equation][326][16]16.326}{[1][404][]404}{}{}{}}
\newlabel{iv:k63:eq:SQ.4c}{{16.327}{405}{The period coefficient and the fixed-sphere lift}{equation.16.327}{}}
\newlabel{iv:k63:eq:SQ.4c@cref}{{[equation][327][16]16.327}{[1][404][]405}{}{}{}}
\newlabel{iv:k63:eq:quotient-interval-inverse}{{16.328}{405}{The period coefficient and the fixed-sphere lift}{equation.16.328}{}}
\newlabel{iv:k63:eq:quotient-interval-inverse@cref}{{[equation][328][16]16.328}{[1][405][]405}{}{}{}}
\newlabel{iv:k63:eq:quotient-halfline-extension}{{16.329}{405}{The period coefficient and the fixed-sphere lift}{equation.16.329}{}}
\newlabel{iv:k63:eq:quotient-halfline-extension@cref}{{[equation][329][16]16.329}{[1][405][]405}{}{}{}}
\newlabel{iv:k63:eq:quotient-graph-interpolation}{{16.330}{405}{The period coefficient and the fixed-sphere lift}{equation.16.330}{}}
\newlabel{iv:k63:eq:quotient-graph-interpolation@cref}{{[equation][330][16]16.330}{[1][405][]405}{}{}{}}
\newlabel{iv:subunit:k63_source_cap}{{16.11}{405}{The period coefficient and the fixed-sphere lift}{section*.216}{}}
\newlabel{iv:subunit:k63_source_cap@cref}{{[subsection][11][16]16.11}{[1][405][]405}{}{}{}}
\newlabel{iv:k63:part:source-cap}{{16.11}{406}{The source isotopy and completed cap}{section*.217}{}}
\newlabel{iv:k63:part:source-cap@cref}{{[subsection][11][16]16.11}{[1][405][]406}{}{}{}}
\newlabel{iv:k63:eq:SQ.5}{{16.331}{406}{The source isotopy and completed cap}{equation.16.331}{}}
\newlabel{iv:k63:eq:SQ.5@cref}{{[equation][331][16]16.331}{[1][405][]406}{}{}{}}
\newlabel{iv:k63:eq:SQ.6}{{16.332}{406}{The source isotopy and completed cap}{equation.16.332}{}}
\newlabel{iv:k63:eq:SQ.6@cref}{{[equation][332][16]16.332}{[1][406][]406}{}{}{}}
\newlabel{iv:k63:eq:SQ.7}{{16.333}{406}{The source isotopy and completed cap}{equation.16.333}{}}
\newlabel{iv:k63:eq:SQ.7@cref}{{[equation][333][16]16.333}{[1][406][]406}{}{}{}}
\newlabel{iv:k63:eq:SQ.8}{{16.334}{407}{The source isotopy and completed cap}{equation.16.334}{}}
\newlabel{iv:k63:eq:SQ.8@cref}{{[equation][334][16]16.334}{[1][407][]407}{}{}{}}
\newlabel{iv:k63:eq:SQ.9}{{16.335}{408}{The source isotopy and completed cap}{equation.16.335}{}}
\newlabel{iv:k63:eq:SQ.9@cref}{{[equation][335][16]16.335}{[1][407][]408}{}{}{}}
\newlabel{iv:k63:part:boundary-shear}{{16.11}{408}{The boundary shear and integral Euler line}{section*.218}{}}
\newlabel{iv:k63:part:boundary-shear@cref}{{[subsection][11][16]16.11}{[1][408][]408}{}{}{}}
\newlabel{iv:subunit:k63_shear_euler}{{16.11}{408}{The boundary shear and integral Euler line}{section*.218}{}}
\newlabel{iv:subunit:k63_shear_euler@cref}{{[subsection][11][16]16.11}{[1][408][]408}{}{}{}}
\newlabel{iv:k63:eq:SQ.10}{{16.336}{408}{The boundary shear and integral Euler line}{equation.16.336}{}}
\newlabel{iv:k63:eq:SQ.10@cref}{{[equation][336][16]16.336}{[1][408][]408}{}{}{}}
\newlabel{iv:k63:eq:SQ.11}{{16.337}{408}{The boundary shear and integral Euler line}{equation.16.337}{}}
\newlabel{iv:k63:eq:SQ.11@cref}{{[equation][337][16]16.337}{[1][408][]408}{}{}{}}
\newlabel{iv:k63:eq:SQ.12}{{16.338}{408}{The boundary shear and integral Euler line}{equation.16.338}{}}
\newlabel{iv:k63:eq:SQ.12@cref}{{[equation][338][16]16.338}{[1][408][]408}{}{}{}}
\newlabel{iv:k63:eq:SQ.13}{{16.339}{409}{The boundary shear and integral Euler line}{equation.16.339}{}}
\newlabel{iv:k63:eq:SQ.13@cref}{{[equation][339][16]16.339}{[1][408][]409}{}{}{}}
\newlabel{iv:k63:eq:SQ.14}{{16.340}{409}{The boundary shear and integral Euler line}{equation.16.340}{}}
\newlabel{iv:k63:eq:SQ.14@cref}{{[equation][340][16]16.340}{[1][408][]409}{}{}{}}
\newlabel{iv:k63:eq:shear-full-connection}{{16.341}{409}{The boundary shear and integral Euler line}{equation.16.341}{}}
\newlabel{iv:k63:eq:shear-full-connection@cref}{{[equation][341][16]16.341}{[1][409][]409}{}{}{}}
\newlabel{iv:k63:eq:SQ.15}{{16.342}{409}{The boundary shear and integral Euler line}{equation.16.342}{}}
\newlabel{iv:k63:eq:SQ.15@cref}{{[equation][342][16]16.342}{[1][409][]409}{}{}{}}
\newlabel{iv:k63:eq:cap-integral-quotient}{{16.343}{410}{The boundary shear and integral Euler line}{equation.16.343}{}}
\newlabel{iv:k63:eq:cap-integral-quotient@cref}{{[equation][343][16]16.343}{[1][410][]410}{}{}{}}
\newlabel{iv:k63:eq:SQ.16}{{16.344}{410}{The boundary shear and integral Euler line}{equation.16.344}{}}
\newlabel{iv:k63:eq:SQ.16@cref}{{[equation][344][16]16.344}{[1][410][]410}{}{}{}}
\newlabel{iv:k63:part:tangent-transgression}{{16.11}{411}{The boundary tangent connection}{section*.219}{}}
\newlabel{iv:k63:part:tangent-transgression@cref}{{[subsection][11][16]16.11}{[1][411][]411}{}{}{}}
\newlabel{iv:subunit:k63_tangent}{{16.11}{411}{The boundary tangent connection}{section*.219}{}}
\newlabel{iv:subunit:k63_tangent@cref}{{[subsection][11][16]16.11}{[1][411][]411}{}{}{}}
\newlabel{iv:k63:eq:SQ.17}{{16.345}{411}{The boundary tangent connection}{equation.16.345}{}}
\newlabel{iv:k63:eq:SQ.17@cref}{{[equation][345][16]16.345}{[1][411][]411}{}{}{}}
\newlabel{iv:k63:eq:SQ.18}{{16.346}{411}{The boundary tangent connection}{equation.16.346}{}}
\newlabel{iv:k63:eq:SQ.18@cref}{{[equation][346][16]16.346}{[1][411][]411}{}{}{}}
\newlabel{iv:k63:eq:SQ.18a}{{16.347}{412}{The boundary tangent connection}{equation.16.347}{}}
\newlabel{iv:k63:eq:SQ.18a@cref}{{[equation][347][16]16.347}{[1][412][]412}{}{}{}}
\newlabel{iv:k63:part:relative-pairing}{{16.11}{412}{The relative Pontryagin pairing}{section*.220}{}}
\newlabel{iv:k63:part:relative-pairing@cref}{{[subsection][11][16]16.11}{[1][412][]412}{}{}{}}
\newlabel{iv:subunit:k63_relative_pairing}{{16.11}{412}{The relative Pontryagin pairing}{section*.220}{}}
\newlabel{iv:subunit:k63_relative_pairing@cref}{{[subsection][11][16]16.11}{[1][412][]412}{}{}{}}
\newlabel{iv:k63:eq:SQ.19}{{16.348}{413}{The relative Pontryagin pairing}{equation.16.348}{}}
\newlabel{iv:k63:eq:SQ.19@cref}{{[equation][348][16]16.348}{[1][413][]413}{}{}{}}
\newlabel{iv:k63:part:assembly}{{16.11}{414}{The glued characteristic pairing}{section*.221}{}}
\newlabel{iv:k63:part:assembly@cref}{{[subsection][11][16]16.11}{[1][414][]414}{}{}{}}
\newlabel{iv:subunit:k63_assembly}{{16.11}{414}{The glued characteristic pairing}{section*.221}{}}
\newlabel{iv:subunit:k63_assembly@cref}{{[subsection][11][16]16.11}{[1][414][]414}{}{}{}}
\newlabel{iv:k63:eq:SQ.20}{{16.349}{415}{The glued characteristic pairing}{equation.16.349}{}}
\newlabel{iv:k63:eq:SQ.20@cref}{{[equation][349][16]16.349}{[1][415][]415}{}{}{}}
\newlabel{iv:k63:part:dictionary}{{16.11}{415}{The exact relative dictionary for both circle lines}{section*.222}{}}
\newlabel{iv:k63:part:dictionary@cref}{{[subsection][11][16]16.11}{[1][415][]415}{}{}{}}
\newlabel{iv:subunit:k63_dictionary}{{16.11}{415}{The exact relative dictionary for both circle lines}{section*.222}{}}
\newlabel{iv:subunit:k63_dictionary@cref}{{[subsection][11][16]16.11}{[1][415][]415}{}{}{}}
\newlabel{iv:k63:eq:SQ.21}{{16.350}{417}{The exact relative dictionary for both circle lines}{equation.16.350}{}}
\newlabel{iv:k63:eq:SQ.21@cref}{{[equation][350][16]16.350}{[1][417][]417}{}{}{}}
\newlabel{night:P3K.64}{{16.14}{417}{Scalar returns on the vertical fans}{theorem.16.14}{}}
\newlabel{night:P3K.64@cref}{{[theorem][14][16]16.14}{[1][417][]417}{}{}{}}
\newlabel{iv:subunit:k64_statement}{{16.14}{417}{Scalar returns on the vertical fans}{section*.223}{}}
\newlabel{iv:subunit:k64_statement@cref}{{[theorem][14][16]16.14}{[1][417][]417}{}{}{}}
\newlabel{iv:k64:eq:vertical-class}{{16.351}{417}{Scalar returns on the vertical fans}{equation.16.351}{}}
\newlabel{iv:k64:eq:vertical-class@cref}{{[equation][351][16]16.351}{[1][417][]417}{}{}{}}
\newlabel{iv:subunit:k64_period_closing}{{16.11}{418}{The scalar outer normal obstruction}{section*.224}{}}
\newlabel{iv:subunit:k64_period_closing@cref}{{[subsection][11][16]16.11}{[1][418][]418}{}{}{}}
\newlabel{iv:k64:part:period-shear}{{16.11}{418}{The vertical shear and canonical closing}{section*.225}{}}
\newlabel{iv:k64:part:period-shear@cref}{{[subsection][11][16]16.11}{[1][418][]418}{}{}{}}
\newlabel{iv:k64:eq:SV.1}{{16.352}{418}{The vertical shear and canonical closing}{equation.16.352}{}}
\newlabel{iv:k64:eq:SV.1@cref}{{[equation][352][16]16.352}{[1][418][]418}{}{}{}}
\newlabel{iv:k64:eq:SV.2}{{16.353}{418}{The vertical shear and canonical closing}{equation.16.353}{}}
\newlabel{iv:k64:eq:SV.2@cref}{{[equation][353][16]16.353}{[1][418][]418}{}{}{}}
\newlabel{iv:k64:eq:SV.3}{{16.354}{419}{The vertical shear and canonical closing}{equation.16.354}{}}
\newlabel{iv:k64:eq:SV.3@cref}{{[equation][354][16]16.354}{[1][418][]419}{}{}{}}
\newlabel{iv:k64:eq:SV.4}{{16.355}{419}{The vertical shear and canonical closing}{equation.16.355}{}}
\newlabel{iv:k64:eq:SV.4@cref}{{[equation][355][16]16.355}{[1][419][]419}{}{}{}}
\newlabel{iv:k64:eq:SV.5}{{16.356}{419}{The vertical shear and canonical closing}{equation.16.356}{}}
\newlabel{iv:k64:eq:SV.5@cref}{{[equation][356][16]16.356}{[1][419][]419}{}{}{}}
\newlabel{iv:k64:eq:SV.6}{{16.357}{420}{The vertical shear and canonical closing}{equation.16.357}{}}
\newlabel{iv:k64:eq:SV.6@cref}{{[equation][357][16]16.357}{[1][420][]420}{}{}{}}
\newlabel{iv:subunit:k64_ordinary_trace}{{16.11}{420}{The vertical shear and canonical closing}{section*.226}{}}
\newlabel{iv:subunit:k64_ordinary_trace@cref}{{[subsection][11][16]16.11}{[1][420][]420}{}{}{}}
\newlabel{iv:k64:part:ordinary-trace}{{16.11}{420}{The doubled ordinary product and its traces}{section*.227}{}}
\newlabel{iv:k64:part:ordinary-trace@cref}{{[subsection][11][16]16.11}{[1][420][]420}{}{}{}}
\newlabel{iv:k64:eq:SV.7}{{16.358}{420}{The doubled ordinary product and its traces}{equation.16.358}{}}
\newlabel{iv:k64:eq:SV.7@cref}{{[equation][358][16]16.358}{[1][420][]420}{}{}{}}
\newlabel{iv:k64:eq:SV.8}{{16.359}{421}{The doubled ordinary product and its traces}{equation.16.359}{}}
\newlabel{iv:k64:eq:SV.8@cref}{{[equation][359][16]16.359}{[1][421][]421}{}{}{}}
\newlabel{iv:k64:eq:SV.9}{{16.360}{422}{The doubled ordinary product and its traces}{equation.16.360}{}}
\newlabel{iv:k64:eq:SV.9@cref}{{[equation][360][16]16.360}{[1][422][]422}{}{}{}}
\newlabel{iv:k64:eq:SV.10}{{16.361}{423}{The doubled ordinary product and its traces}{equation.16.361}{}}
\newlabel{iv:k64:eq:SV.10@cref}{{[equation][361][16]16.361}{[1][423][]423}{}{}{}}
\newlabel{iv:subunit:k64_native_pairs}{{16.11}{423}{The doubled ordinary product and its traces}{section*.228}{}}
\newlabel{iv:subunit:k64_native_pairs@cref}{{[subsection][11][16]16.11}{[1][423][]423}{}{}{}}
\newlabel{iv:k64:part:vertical-recurrence}{{16.11}{423}{The native products and single-return pairs}{section*.229}{}}
\newlabel{iv:k64:part:vertical-recurrence@cref}{{[subsection][11][16]16.11}{[1][423][]423}{}{}{}}
\newlabel{iv:k64:part:native-pairs}{{16.11}{423}{The native products and single-return pairs}{section*.229}{}}
\newlabel{iv:k64:part:native-pairs@cref}{{[subsection][11][16]16.11}{[1][423][]423}{}{}{}}
\newlabel{iv:k64:eq:SV.11}{{16.362}{423}{The native products and single-return pairs}{equation.16.362}{}}
\newlabel{iv:k64:eq:SV.11@cref}{{[equation][362][16]16.362}{[1][423][]423}{}{}{}}
\newlabel{iv:k64:part:native-cylinder}{{16.11}{424}{The native products and single-return pairs}{section*.230}{}}
\newlabel{iv:k64:part:native-cylinder@cref}{{[subsection][11][16]16.11}{[1][424][]424}{}{}{}}
\newlabel{iv:k64:eq:SV.12}{{16.363}{426}{The native products and single-return pairs}{equation.16.363}{}}
\newlabel{iv:k64:eq:SV.12@cref}{{[equation][363][16]16.363}{[1][426][]426}{}{}{}}
\newlabel{iv:k64:eq:SV.13}{{16.364}{426}{The native products and single-return pairs}{equation.16.364}{}}
\newlabel{iv:k64:eq:SV.13@cref}{{[equation][364][16]16.364}{[1][426][]426}{}{}{}}
\newlabel{iv:subunit:k64_flop_recurrence}{{16.11}{426}{The native products and single-return pairs}{section*.231}{}}
\newlabel{iv:subunit:k64_flop_recurrence@cref}{{[subsection][11][16]16.11}{[1][426][]426}{}{}{}}
\newlabel{iv:k64:part:flop-recurrence}{{16.11}{426}{The full Cox flops and signed recurrence}{section*.232}{}}
\newlabel{iv:k64:part:flop-recurrence@cref}{{[subsection][11][16]16.11}{[1][426][]426}{}{}{}}
\newlabel{iv:k64:eq:SV.14}{{16.365}{426}{The full Cox flops and signed recurrence}{equation.16.365}{}}
\newlabel{iv:k64:eq:SV.14@cref}{{[equation][365][16]16.365}{[1][426][]426}{}{}{}}
\newlabel{iv:k64:eq:ordered-target-cox}{{16.366}{428}{The full Cox flops and signed recurrence}{equation.16.366}{}}
\newlabel{iv:k64:eq:ordered-target-cox@cref}{{[equation][366][16]16.366}{[1][428][]428}{}{}{}}
\newlabel{iv:k64:eq:ordered-target-product}{{16.367}{429}{The full Cox flops and signed recurrence}{equation.16.367}{}}
\newlabel{iv:k64:eq:ordered-target-product@cref}{{[equation][367][16]16.367}{[1][429][]429}{}{}{}}
\newlabel{iv:k64:eq:SV.15}{{16.368}{430}{The full Cox flops and signed recurrence}{equation.16.368}{}}
\newlabel{iv:k64:eq:SV.15@cref}{{[equation][368][16]16.368}{[1][430][]430}{}{}{}}
\newlabel{iv:k64:eq:SV.16}{{16.369}{430}{The full Cox flops and signed recurrence}{equation.16.369}{}}
\newlabel{iv:k64:eq:SV.16@cref}{{[equation][369][16]16.369}{[1][430][]430}{}{}{}}
\newlabel{iv:subunit:k64_primitive_application}{{16.11}{430}{The full Cox flops and signed recurrence}{section*.233}{}}
\newlabel{iv:subunit:k64_primitive_application@cref}{{[subsection][11][16]16.11}{[1][430][]430}{}{}{}}
\newlabel{iv:k64:part:primitive-application}{{16.11}{430}{A primitive source and two fan classes}{section*.234}{}}
\newlabel{iv:k64:part:primitive-application@cref}{{[subsection][11][16]16.11}{[1][430][]430}{}{}{}}
\newlabel{iv:k64:eq:primitive-node}{{16.370}{431}{A primitive source and two fan classes}{equation.16.370}{}}
\newlabel{iv:k64:eq:primitive-node@cref}{{[equation][370][16]16.370}{[1][431][]431}{}{}{}}
\newlabel{iv:k64:eq:primitive-cap}{{16.371}{431}{A primitive source and two fan classes}{equation.16.371}{}}
\newlabel{iv:k64:eq:primitive-cap@cref}{{[equation][371][16]16.371}{[1][431][]431}{}{}{}}
\newlabel{iv:k64:eq:primitive-classes}{{16.372}{433}{A primitive source and two fan classes}{equation.16.372}{}}
\newlabel{iv:k64:eq:primitive-classes@cref}{{[equation][372][16]16.372}{[1][433][]433}{}{}{}}
\newlabel{night:P3K.65}{{16.15}{433}{Returns of the component-linearized two-fan family}{theorem.16.15}{}}
\newlabel{night:P3K.65@cref}{{[theorem][15][16]16.15}{[1][433][]433}{}{}{}}
\newlabel{iv:correction:P3K.17}{{16.15}{433}{Returns of the component-linearized two-fan family}{theorem.16.15}{}}
\newlabel{iv:correction:P3K.17@cref}{{[theorem][15][16]16.15}{[1][433][]433}{}{}{}}
\newlabel{iv:k65:eq:OR.1}{{16.373}{433}{Returns of the component-linearized two-fan family}{equation.16.373}{}}
\newlabel{iv:k65:eq:OR.1@cref}{{[equation][373][16]16.373}{[1][433][]433}{}{}{}}
\newlabel{iv:k65:part:source-cap}{{{1}}{434}{The scalar outer normal obstruction}{Item.866}{}}
\newlabel{iv:k65:part:source-cap@cref}{{[enumi][1][]{1}}{[1][433][]434}{}{}{}}
\newlabel{iv:k65:eq:OR.2}{{16.374}{435}{The scalar outer normal obstruction}{equation.16.374}{}}
\newlabel{iv:k65:eq:OR.2@cref}{{[equation][374][16]16.374}{[1][434][]435}{}{}{}}
\newlabel{iv:k65:eq:OR.3}{{16.375}{435}{The scalar outer normal obstruction}{equation.16.375}{}}
\newlabel{iv:k65:eq:OR.3@cref}{{[equation][375][16]16.375}{[1][435][]435}{}{}{}}
\newlabel{iv:k65:eq:OR.4}{{16.376}{435}{The scalar outer normal obstruction}{equation.16.376}{}}
\newlabel{iv:k65:eq:OR.4@cref}{{[equation][376][16]16.376}{[1][435][]435}{}{}{}}
\newlabel{iv:k65:eq:OR.5}{{16.377}{435}{The scalar outer normal obstruction}{equation.16.377}{}}
\newlabel{iv:k65:eq:OR.5@cref}{{[equation][377][16]16.377}{[1][435][]435}{}{}{}}
\newlabel{iv:k65:eq:OR.6}{{16.378}{436}{The scalar outer normal obstruction}{equation.16.378}{}}
\newlabel{iv:k65:eq:OR.6@cref}{{[equation][378][16]16.378}{[1][435][]436}{}{}{}}
\newlabel{iv:k65:part:positive-index}{{{2}}{436}{The scalar outer normal obstruction}{Item.867}{}}
\newlabel{iv:k65:part:positive-index@cref}{{[enumi][2][]{2}}{[1][436][]436}{}{}{}}
\newlabel{iv:k65:eq:OR.7}{{16.379}{437}{The scalar outer normal obstruction}{equation.16.379}{}}
\newlabel{iv:k65:eq:OR.7@cref}{{[equation][379][16]16.379}{[1][437][]437}{}{}{}}
\newlabel{iv:k65:eq:OR.8}{{16.380}{438}{The scalar outer normal obstruction}{equation.16.380}{}}
\newlabel{iv:k65:eq:OR.8@cref}{{[equation][380][16]16.380}{[1][438][]438}{}{}{}}
\newlabel{iv:k65:part:closed-star}{{{3}}{439}{The scalar outer normal obstruction}{Item.868}{}}
\newlabel{iv:k65:part:closed-star@cref}{{[enumi][3][]{3}}{[1][439][]439}{}{}{}}
\newlabel{iv:k65:eq:OR.9}{{16.381}{439}{The scalar outer normal obstruction}{equation.16.381}{}}
\newlabel{iv:k65:eq:OR.9@cref}{{[equation][381][16]16.381}{[1][439][]439}{}{}{}}
\newlabel{iv:k65:eq:OR.10}{{16.382}{440}{The scalar outer normal obstruction}{equation.16.382}{}}
\newlabel{iv:k65:eq:OR.10@cref}{{[equation][382][16]16.382}{[1][439][]440}{}{}{}}
\newlabel{iv:k65:eq:OR.11}{{16.383}{440}{The scalar outer normal obstruction}{equation.16.383}{}}
\newlabel{iv:k65:eq:OR.11@cref}{{[equation][383][16]16.383}{[1][440][]440}{}{}{}}
\newlabel{iv:k65:part:ordinary-product}{{{4}}{441}{The scalar outer normal obstruction}{Item.869}{}}
\newlabel{iv:k65:part:ordinary-product@cref}{{[enumi][4][]{4}}{[1][441][]441}{}{}{}}
\newlabel{iv:k65:eq:OR.12}{{16.384}{441}{The scalar outer normal obstruction}{equation.16.384}{}}
\newlabel{iv:k65:eq:OR.12@cref}{{[equation][384][16]16.384}{[1][441][]441}{}{}{}}
\newlabel{iv:k65:eq:OR.13}{{16.385}{442}{The scalar outer normal obstruction}{equation.16.385}{}}
\newlabel{iv:k65:eq:OR.13@cref}{{[equation][385][16]16.385}{[1][442][]442}{}{}{}}
\newlabel{iv:k65:eq:OR.14}{{16.386}{443}{The scalar outer normal obstruction}{equation.16.386}{}}
\newlabel{iv:k65:eq:OR.14@cref}{{[equation][386][16]16.386}{[1][442][]443}{}{}{}}
\newlabel{iv:k65:eq:OR.15}{{16.387}{443}{The scalar outer normal obstruction}{equation.16.387}{}}
\newlabel{iv:k65:eq:OR.15@cref}{{[equation][387][16]16.387}{[1][443][]443}{}{}{}}
\newlabel{iv:k65:eq:OR.16}{{16.388}{444}{The scalar outer normal obstruction}{equation.16.388}{}}
\newlabel{iv:k65:eq:OR.16@cref}{{[equation][388][16]16.388}{[1][444][]444}{}{}{}}
\newlabel{iv:k65:part:ordinary-return}{{{{\textup  {(d)}}}}{444}{The scalar outer normal obstruction}{Item.873}{}}
\newlabel{iv:k65:part:ordinary-return@cref}{{[enumii][4][4]{{\textup  {(d)}}}}{[1][444][]444}{}{}{}}
\newlabel{iv:k65:eq:OR.17}{{16.389}{446}{The scalar outer normal obstruction}{equation.16.389}{}}
\newlabel{iv:k65:eq:OR.17@cref}{{[equation][389][16]16.389}{[1][446][]446}{}{}{}}
\newlabel{iv:k65:eq:OR.18}{{16.390}{447}{The scalar outer normal obstruction}{equation.16.390}{}}
\newlabel{iv:k65:eq:OR.18@cref}{{[equation][390][16]16.390}{[1][447][]447}{}{}{}}
\newlabel{iv:k65:eq:OR.19}{{16.391}{447}{The scalar outer normal obstruction}{equation.16.391}{}}
\newlabel{iv:k65:eq:OR.19@cref}{{[equation][391][16]16.391}{[1][447][]447}{}{}{}}
\newlabel{iv:k65:eq:OR.20}{{16.392}{449}{The scalar outer normal obstruction}{equation.16.392}{}}
\newlabel{iv:k65:eq:OR.20@cref}{{[equation][392][16]16.392}{[1][448][]449}{}{}{}}
\newlabel{iv:k65:part:native-flop}{{{5}}{449}{The scalar outer normal obstruction}{Item.877}{}}
\newlabel{iv:k65:part:native-flop@cref}{{[enumi][5][]{5}}{[1][449][]449}{}{}{}}
\newlabel{iv:k17:part:outer}{{{5}}{449}{The scalar outer normal obstruction}{section*.235}{}}
\newlabel{iv:k17:part:outer@cref}{{[enumi][5][]{5}}{[1][449][]449}{}{}{}}
\newlabel{iv:k65:eq:OR.21}{{16.393}{449}{The scalar outer normal obstruction}{equation.16.393}{}}
\newlabel{iv:k65:eq:OR.21@cref}{{[equation][393][16]16.393}{[1][449][]449}{}{}{}}
\newlabel{iv:k65:eq:OR.22}{{16.394}{450}{The scalar outer normal obstruction}{equation.16.394}{}}
\newlabel{iv:k65:eq:OR.22@cref}{{[equation][394][16]16.394}{[1][450][]450}{}{}{}}
\newlabel{iv:k65:eq:OR.23}{{16.395}{451}{The scalar outer normal obstruction}{equation.16.395}{}}
\newlabel{iv:k65:eq:OR.23@cref}{{[equation][395][16]16.395}{[1][451][]451}{}{}{}}
\newlabel{iv:k65:eq:OR.24}{{16.396}{452}{The scalar outer normal obstruction}{equation.16.396}{}}
\newlabel{iv:k65:eq:OR.24@cref}{{[equation][396][16]16.396}{[1][451][]452}{}{}{}}
\newlabel{iv:k65:part:shorter-endpoint}{{{6}}{452}{The scalar outer normal obstruction}{Item.882}{}}
\newlabel{iv:k65:part:shorter-endpoint@cref}{{[enumi][6][]{6}}{[1][452][]452}{}{}{}}
\newlabel{iv:k65:eq:shorter-Cartier-lift}{{16.397}{452}{The scalar outer normal obstruction}{equation.16.397}{}}
\newlabel{iv:k65:eq:shorter-Cartier-lift@cref}{{[equation][397][16]16.397}{[1][452][]452}{}{}{}}
\newlabel{iv:k65:eq:OR.25}{{16.398}{453}{The scalar outer normal obstruction}{equation.16.398}{}}
\newlabel{iv:k65:eq:OR.25@cref}{{[equation][398][16]16.398}{[1][453][]453}{}{}{}}
\newlabel{iv:k65:eq:shorter-root-lift}{{16.399}{454}{The scalar outer normal obstruction}{equation.16.399}{}}
\newlabel{iv:k65:eq:shorter-root-lift@cref}{{[equation][399][16]16.399}{[1][453][]454}{}{}{}}
\newlabel{iv:k65:eq:OR.26}{{16.400}{454}{The scalar outer normal obstruction}{equation.16.400}{}}
\newlabel{iv:k65:eq:OR.26@cref}{{[equation][400][16]16.400}{[1][454][]454}{}{}{}}
\newlabel{iv:k65:eq:OR.27}{{16.401}{454}{The scalar outer normal obstruction}{equation.16.401}{}}
\newlabel{iv:k65:eq:OR.27@cref}{{[equation][401][16]16.401}{[1][454][]454}{}{}{}}
\newlabel{iv:k65:eq:shorter-cap-square}{{16.402}{454}{The scalar outer normal obstruction}{equation.16.402}{}}
\newlabel{iv:k65:eq:shorter-cap-square@cref}{{[equation][402][16]16.402}{[1][454][]454}{}{}{}}
\newlabel{iv:k65:eq:OR.28}{{16.403}{454}{The scalar outer normal obstruction}{equation.16.403}{}}
\newlabel{iv:k65:eq:OR.28@cref}{{[equation][403][16]16.403}{[1][454][]454}{}{}{}}
\newlabel{iv:k65:eq:OR.29}{{16.404}{455}{The scalar outer normal obstruction}{equation.16.404}{}}
\newlabel{iv:k65:eq:OR.29@cref}{{[equation][404][16]16.404}{[1][455][]455}{}{}{}}
\newlabel{iv:k65:eq:OR.30}{{16.405}{455}{The scalar outer normal obstruction}{equation.16.405}{}}
\newlabel{iv:k65:eq:OR.30@cref}{{[equation][405][16]16.405}{[1][455][]455}{}{}{}}
\newlabel{iv:k65:part:shorter-seams}{{{7}}{456}{The scalar outer normal obstruction}{Item.889}{}}
\newlabel{iv:k65:part:shorter-seams@cref}{{[enumi][7][]{7}}{[1][456][]456}{}{}{}}
\newlabel{iv:k65:eq:OR.31}{{16.406}{456}{The scalar outer normal obstruction}{equation.16.406}{}}
\newlabel{iv:k65:eq:OR.31@cref}{{[equation][406][16]16.406}{[1][456][]456}{}{}{}}
\newlabel{iv:k65:eq:OR.32}{{16.407}{458}{The scalar outer normal obstruction}{equation.16.407}{}}
\newlabel{iv:k65:eq:OR.32@cref}{{[equation][407][16]16.407}{[1][458][]458}{}{}{}}
\newlabel{night:P3K.66}{{16.16}{460}{Characteristic pairs on selected-cusp vertical fans}{theorem.16.16}{}}
\newlabel{night:P3K.66@cref}{{[theorem][16][16]16.16}{[1][460][]460}{}{}{}}
\newlabel{iv:k66:eq:pairs}{{16.408}{460}{Characteristic pairs on selected-cusp vertical fans}{equation.16.408}{}}
\newlabel{iv:k66:eq:pairs@cref}{{[equation][408][16]16.408}{[1][460][]460}{}{}{}}
\newlabel{iv:k66:part:dual-transfer}{{{1}}{461}{The scalar outer normal obstruction}{section*.236}{}}
\newlabel{iv:k66:part:dual-transfer@cref}{{[enumi][1][]{1}}{[1][460][]461}{}{}{}}
\newlabel{iv:k66:eq:EC.1}{{16.409}{461}{The scalar outer normal obstruction}{equation.16.409}{}}
\newlabel{iv:k66:eq:EC.1@cref}{{[equation][409][16]16.409}{[1][461][]461}{}{}{}}
\newlabel{iv:k66:claim:period-one-tangent}{{{{(b)}}}{461}{The scalar outer normal obstruction}{section*.237}{}}
\newlabel{iv:k66:claim:period-one-tangent@cref}{{[enumii][2][1]{{(b)}}}{[1][461][]461}{}{}{}}
\newlabel{iv:k66:eq:EC.2}{{16.410}{461}{The scalar outer normal obstruction}{equation.16.410}{}}
\newlabel{iv:k66:eq:EC.2@cref}{{[equation][410][16]16.410}{[1][461][]461}{}{}{}}
\newlabel{iv:k66:eq:EC.3}{{16.411}{462}{The scalar outer normal obstruction}{equation.16.411}{}}
\newlabel{iv:k66:eq:EC.3@cref}{{[equation][411][16]16.411}{[1][462][]462}{}{}{}}
\newlabel{iv:k66:eq:EC.4}{{16.412}{462}{The scalar outer normal obstruction}{equation.16.412}{}}
\newlabel{iv:k66:eq:EC.4@cref}{{[equation][412][16]16.412}{[1][462][]462}{}{}{}}
\newlabel{iv:k66:part:periods-boundary}{{{2}}{462}{The scalar outer normal obstruction}{section*.238}{}}
\newlabel{iv:k66:part:periods-boundary@cref}{{[enumi][2][]{2}}{[1][462][]462}{}{}{}}
\newlabel{iv:k66:eq:EC.5}{{16.413}{462}{The scalar outer normal obstruction}{equation.16.413}{}}
\newlabel{iv:k66:eq:EC.5@cref}{{[equation][413][16]16.413}{[1][462][]462}{}{}{}}
\newlabel{iv:k66:eq:EC.6}{{16.414}{463}{The scalar outer normal obstruction}{equation.16.414}{}}
\newlabel{iv:k66:eq:EC.6@cref}{{[equation][414][16]16.414}{[1][463][]463}{}{}{}}
\newlabel{iv:k66:eq:boundary-real-inverse}{{16.415}{463}{The scalar outer normal obstruction}{equation.16.415}{}}
\newlabel{iv:k66:eq:boundary-real-inverse@cref}{{[equation][415][16]16.415}{[1][463][]463}{}{}{}}
\newlabel{iv:k66:eq:EC.7}{{16.416}{463}{The scalar outer normal obstruction}{equation.16.416}{}}
\newlabel{iv:k66:eq:EC.7@cref}{{[equation][416][16]16.416}{[1][463][]463}{}{}{}}
\newlabel{iv:k66:eq:EC.8}{{16.417}{463}{The scalar outer normal obstruction}{equation.16.417}{}}
\newlabel{iv:k66:eq:EC.8@cref}{{[equation][417][16]16.417}{[1][463][]463}{}{}{}}
\newlabel{iv:k66:eq:EC.9}{{16.418}{464}{The scalar outer normal obstruction}{equation.16.418}{}}
\newlabel{iv:k66:eq:EC.9@cref}{{[equation][418][16]16.418}{[1][463][]464}{}{}{}}
\newlabel{iv:k66:eq:EC.10}{{16.419}{464}{The scalar outer normal obstruction}{equation.16.419}{}}
\newlabel{iv:k66:eq:EC.10@cref}{{[equation][419][16]16.419}{[1][464][]464}{}{}{}}
\newlabel{iv:k66:eq:EC.11}{{16.420}{464}{The scalar outer normal obstruction}{equation.16.420}{}}
\newlabel{iv:k66:eq:EC.11@cref}{{[equation][420][16]16.420}{[1][464][]464}{}{}{}}
\newlabel{iv:k66:eq:EC.12}{{16.421}{464}{The scalar outer normal obstruction}{equation.16.421}{}}
\newlabel{iv:k66:eq:EC.12@cref}{{[equation][421][16]16.421}{[1][464][]464}{}{}{}}
\newlabel{iv:k66:part:cech-class-obstruction}{{{3}}{464}{The scalar outer normal obstruction}{section*.239}{}}
\newlabel{iv:k66:part:cech-class-obstruction@cref}{{[enumi][3][]{3}}{[1][464][]464}{}{}{}}
\newlabel{iv:k66:eq:EC.13}{{16.422}{465}{The scalar outer normal obstruction}{equation.16.422}{}}
\newlabel{iv:k66:eq:EC.13@cref}{{[equation][422][16]16.422}{[1][465][]465}{}{}{}}
\newlabel{iv:k66:eq:EC.14}{{16.423}{465}{The scalar outer normal obstruction}{equation.16.423}{}}
\newlabel{iv:k66:eq:EC.14@cref}{{[equation][423][16]16.423}{[1][465][]465}{}{}{}}
\newlabel{iv:k66:eq:EC.15}{{16.424}{465}{The scalar outer normal obstruction}{equation.16.424}{}}
\newlabel{iv:k66:eq:EC.15@cref}{{[equation][424][16]16.424}{[1][465][]465}{}{}{}}
\newlabel{iv:k66:eq:EC.16}{{16.425}{466}{The scalar outer normal obstruction}{equation.16.425}{}}
\newlabel{iv:k66:eq:EC.16@cref}{{[equation][425][16]16.425}{[1][466][]466}{}{}{}}
\newlabel{iv:k66:eq:EC.17}{{16.426}{466}{The scalar outer normal obstruction}{equation.16.426}{}}
\newlabel{iv:k66:eq:EC.17@cref}{{[equation][426][16]16.426}{[1][466][]466}{}{}{}}
\newlabel{iv:k66:eq:EC.18}{{16.427}{466}{The scalar outer normal obstruction}{equation.16.427}{}}
\newlabel{iv:k66:eq:EC.18@cref}{{[equation][427][16]16.427}{[1][466][]466}{}{}{}}
\newlabel{iv:k66:eq:EC.19}{{16.428}{467}{The scalar outer normal obstruction}{equation.16.428}{}}
\newlabel{iv:k66:eq:EC.19@cref}{{[equation][428][16]16.428}{[1][466][]467}{}{}{}}
\newlabel{iv:k66:part:cech-disc-extension}{{{{(f)}}}{467}{The scalar outer normal obstruction}{section*.240}{}}
\newlabel{iv:k66:part:cech-disc-extension@cref}{{[enumii][6][3]{{(f)}}}{[1][467][]467}{}{}{}}
\newlabel{iv:k66:eq:EC.20}{{16.429}{467}{The scalar outer normal obstruction}{equation.16.429}{}}
\newlabel{iv:k66:eq:EC.20@cref}{{[equation][429][16]16.429}{[1][467][]467}{}{}{}}
\newlabel{iv:k66:eq:EC.20a}{{16.430}{467}{The scalar outer normal obstruction}{equation.16.430}{}}
\newlabel{iv:k66:eq:EC.20a@cref}{{[equation][430][16]16.430}{[1][467][]467}{}{}{}}
\newlabel{iv:k66:eq:EC.21}{{16.431}{468}{The scalar outer normal obstruction}{equation.16.431}{}}
\newlabel{iv:k66:eq:EC.21@cref}{{[equation][431][16]16.431}{[1][468][]468}{}{}{}}
\newlabel{iv:k66:part:collar}{{{4}}{469}{The scalar outer normal obstruction}{section*.241}{}}
\newlabel{iv:k66:part:collar@cref}{{[enumi][4][]{4}}{[1][469][]469}{}{}{}}
\newlabel{iv:k66:eq:EC.22}{{16.432}{469}{The scalar outer normal obstruction}{equation.16.432}{}}
\newlabel{iv:k66:eq:EC.22@cref}{{[equation][432][16]16.432}{[1][469][]469}{}{}{}}
\newlabel{iv:k66:eq:EC.23}{{16.433}{470}{The scalar outer normal obstruction}{equation.16.433}{}}
\newlabel{iv:k66:eq:EC.23@cref}{{[equation][433][16]16.433}{[1][469][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.24}{{16.434}{470}{The scalar outer normal obstruction}{equation.16.434}{}}
\newlabel{iv:k66:eq:EC.24@cref}{{[equation][434][16]16.434}{[1][470][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.25}{{16.435}{470}{The scalar outer normal obstruction}{equation.16.435}{}}
\newlabel{iv:k66:eq:EC.25@cref}{{[equation][435][16]16.435}{[1][470][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.26}{{16.436}{470}{The scalar outer normal obstruction}{equation.16.436}{}}
\newlabel{iv:k66:eq:EC.26@cref}{{[equation][436][16]16.436}{[1][470][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.27}{{16.437}{470}{The scalar outer normal obstruction}{equation.16.437}{}}
\newlabel{iv:k66:eq:EC.27@cref}{{[equation][437][16]16.437}{[1][470][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.28}{{16.438}{470}{The scalar outer normal obstruction}{equation.16.438}{}}
\newlabel{iv:k66:eq:EC.28@cref}{{[equation][438][16]16.438}{[1][470][]470}{}{}{}}
\newlabel{iv:k66:eq:EC.29}{{16.439}{471}{The scalar outer normal obstruction}{equation.16.439}{}}
\newlabel{iv:k66:eq:EC.29@cref}{{[equation][439][16]16.439}{[1][471][]471}{}{}{}}
\newlabel{iv:k66:eq:EC.30}{{16.440}{471}{The scalar outer normal obstruction}{equation.16.440}{}}
\newlabel{iv:k66:eq:EC.30@cref}{{[equation][440][16]16.440}{[1][471][]471}{}{}{}}
\newlabel{iv:k66:eq:EC.31}{{16.441}{472}{The scalar outer normal obstruction}{equation.16.441}{}}
\newlabel{iv:k66:eq:EC.31@cref}{{[equation][441][16]16.441}{[1][472][]472}{}{}{}}
\newlabel{iv:k66:part:values}{{{5}}{472}{The scalar outer normal obstruction}{Item.922}{}}
\newlabel{iv:k66:part:values@cref}{{[enumi][5][]{5}}{[1][472][]472}{}{}{}}
\newlabel{iv:k66:eq:EC.32}{{16.442}{474}{The scalar outer normal obstruction}{equation.16.442}{}}
\newlabel{iv:k66:eq:EC.32@cref}{{[equation][442][16]16.442}{[1][474][]474}{}{}{}}
\newlabel{iv:k66:eq:EC.33}{{16.443}{474}{The scalar outer normal obstruction}{equation.16.443}{}}
\newlabel{iv:k66:eq:EC.33@cref}{{[equation][443][16]16.443}{[1][474][]474}{}{}{}}
\newlabel{night:P3K.67}{{16.17}{474}{Vertical fans for shorter scalar loops}{theorem.16.17}{}}
\newlabel{night:P3K.67@cref}{{[theorem][17][16]16.17}{[1][474][]474}{}{}{}}
\newlabel{iv:k67:eq:vertical-class}{{16.444}{475}{Vertical fans for shorter scalar loops}{equation.16.444}{}}
\newlabel{iv:k67:eq:vertical-class@cref}{{[equation][444][16]16.444}{[1][474][]475}{}{}{}}
\newlabel{iv:k67:part:finite-endpoint}{{{$\langle 1\rangle $1}}{475}{The scalar outer normal obstruction}{section*.242}{}}
\newlabel{iv:k67:part:finite-endpoint@cref}{{[enumi][1][]{$\langle 1\rangle $1}}{[1][475][]475}{}{}{}}
\newlabel{iv:k67:eq:cap-data}{{16.445}{475}{The scalar outer normal obstruction}{equation.16.445}{}}
\newlabel{iv:k67:eq:cap-data@cref}{{[equation][445][16]16.445}{[1][475][]475}{}{}{}}
\newlabel{iv:k67:eq:source-norm}{{16.446}{476}{The scalar outer normal obstruction}{equation.16.446}{}}
\newlabel{iv:k67:eq:source-norm@cref}{{[equation][446][16]16.446}{[1][475][]476}{}{}{}}
\newlabel{iv:k67:eq:root-comparison}{{16.447}{476}{The scalar outer normal obstruction}{equation.16.447}{}}
\newlabel{iv:k67:eq:root-comparison@cref}{{[equation][447][16]16.447}{[1][476][]476}{}{}{}}
\newlabel{iv:k67:eq:forward-endpoint}{{16.448}{477}{The scalar outer normal obstruction}{equation.16.448}{}}
\newlabel{iv:k67:eq:forward-endpoint@cref}{{[equation][448][16]16.448}{[1][477][]477}{}{}{}}
\newlabel{iv:k67:eq:cap-square}{{16.449}{477}{The scalar outer normal obstruction}{equation.16.449}{}}
\newlabel{iv:k67:eq:cap-square@cref}{{[equation][449][16]16.449}{[1][477][]477}{}{}{}}
\newlabel{iv:k67:eq:cap-cochain}{{16.450}{478}{The scalar outer normal obstruction}{equation.16.450}{}}
\newlabel{iv:k67:eq:cap-cochain@cref}{{[equation][450][16]16.450}{[1][478][]478}{}{}{}}
\newlabel{iv:k67:part:closed-product}{{{$\langle 1\rangle $2}}{478}{The scalar outer normal obstruction}{section*.243}{}}
\newlabel{iv:k67:part:closed-product@cref}{{[enumi][2][]{$\langle 1\rangle $2}}{[1][478][]478}{}{}{}}
\newlabel{iv:k67:eq:bounded-endpoint}{{16.451}{478}{The scalar outer normal obstruction}{equation.16.451}{}}
\newlabel{iv:k67:eq:bounded-endpoint@cref}{{[equation][451][16]16.451}{[1][478][]478}{}{}{}}
\newlabel{iv:k67:eq:scalar-correction}{{16.452}{478}{The scalar outer normal obstruction}{equation.16.452}{}}
\newlabel{iv:k67:eq:scalar-correction@cref}{{[equation][452][16]16.452}{[1][478][]478}{}{}{}}
\newlabel{iv:k67:eq:cyclic-norm}{{16.453}{478}{The scalar outer normal obstruction}{equation.16.453}{}}
\newlabel{iv:k67:eq:cyclic-norm@cref}{{[equation][453][16]16.453}{[1][478][]478}{}{}{}}
\newlabel{iv:k67:eq:shorter-winding}{{16.454}{479}{The scalar outer normal obstruction}{equation.16.454}{}}
\newlabel{iv:k67:eq:shorter-winding@cref}{{[equation][454][16]16.454}{[1][479][]479}{}{}{}}
\newlabel{iv:k67:eq:cusp-origin}{{16.455}{480}{The scalar outer normal obstruction}{equation.16.455}{}}
\newlabel{iv:k67:eq:cusp-origin@cref}{{[equation][455][16]16.455}{[1][480][]480}{}{}{}}
\newlabel{iv:k67:eq:cut-product}{{16.456}{480}{The scalar outer normal obstruction}{equation.16.456}{}}
\newlabel{iv:k67:eq:cut-product@cref}{{[equation][456][16]16.456}{[1][480][]480}{}{}{}}
\newlabel{iv:k67:eq:successive-products}{{16.457}{481}{The scalar outer normal obstruction}{equation.16.457}{}}
\newlabel{iv:k67:eq:successive-products@cref}{{[equation][457][16]16.457}{[1][481][]481}{}{}{}}
\newlabel{iv:k67:eq:product-seams}{{16.458}{481}{The scalar outer normal obstruction}{equation.16.458}{}}
\newlabel{iv:k67:eq:product-seams@cref}{{[equation][458][16]16.458}{[1][481][]481}{}{}{}}
\newlabel{iv:k67:part:native-stars}{{{$\langle 1\rangle $3}}{481}{The scalar outer normal obstruction}{Item.936}{}}
\newlabel{iv:k67:part:native-stars@cref}{{[enumi][3][]{$\langle 1\rangle $3}}{[1][481][]481}{}{}{}}
\newlabel{iv:k67:eq:native-units}{{16.459}{482}{The scalar outer normal obstruction}{equation.16.459}{}}
\newlabel{iv:k67:eq:native-units@cref}{{[equation][459][16]16.459}{[1][482][]482}{}{}{}}
\newlabel{iv:k67:eq:native-vertices}{{16.460}{482}{The scalar outer normal obstruction}{equation.16.460}{}}
\newlabel{iv:k67:eq:native-vertices@cref}{{[equation][460][16]16.460}{[1][482][]482}{}{}{}}
\newlabel{iv:k67:eq:native-transitions}{{16.461}{483}{The scalar outer normal obstruction}{equation.16.461}{}}
\newlabel{iv:k67:eq:native-transitions@cref}{{[equation][461][16]16.461}{[1][482][]483}{}{}{}}
\newlabel{iv:k67:eq:native-cox}{{16.462}{484}{The scalar outer normal obstruction}{equation.16.462}{}}
\newlabel{iv:k67:eq:native-cox@cref}{{[equation][462][16]16.462}{[1][483][]484}{}{}{}}
\newlabel{iv:k67:part:ordinary-product}{{{$\langle 1\rangle $4}}{485}{The scalar outer normal obstruction}{Item.941}{}}
\newlabel{iv:k67:part:ordinary-product@cref}{{[enumi][4][]{$\langle 1\rangle $4}}{[1][485][]485}{}{}{}}
\newlabel{iv:k67:eq:ordinary-normal-loops}{{16.463}{486}{The scalar outer normal obstruction}{equation.16.463}{}}
\newlabel{iv:k67:eq:ordinary-normal-loops@cref}{{[equation][463][16]16.463}{[1][486][]486}{}{}{}}
\newlabel{iv:k67:eq:ordinary-contractions}{{16.464}{486}{The scalar outer normal obstruction}{equation.16.464}{}}
\newlabel{iv:k67:eq:ordinary-contractions@cref}{{[equation][464][16]16.464}{[1][486][]486}{}{}{}}
\newlabel{iv:k67:part:trace-pairs}{{{{\textup  {(c)}}}}{488}{The scalar outer normal obstruction}{Item.944}{}}
\newlabel{iv:k67:part:trace-pairs@cref}{{[enumii][3][4]{{\textup  {(c)}}}}{[1][488][]488}{}{}{}}
\newlabel{iv:k67:eq:trace-degrees}{{16.465}{490}{The scalar outer normal obstruction}{equation.16.465}{}}
\newlabel{iv:k67:eq:trace-degrees@cref}{{[equation][465][16]16.465}{[1][490][]490}{}{}{}}
\newlabel{iv:k67:eq:native-comparison}{{16.466}{491}{The scalar outer normal obstruction}{equation.16.466}{}}
\newlabel{iv:k67:eq:native-comparison@cref}{{[equation][466][16]16.466}{[1][491][]491}{}{}{}}
\newlabel{iv:k67:eq:native-double-pairs}{{16.467}{492}{The scalar outer normal obstruction}{equation.16.467}{}}
\newlabel{iv:k67:eq:native-double-pairs@cref}{{[equation][467][16]16.467}{[1][492][]492}{}{}{}}
\newlabel{iv:k67:eq:native-single-pairs}{{16.468}{492}{The scalar outer normal obstruction}{equation.16.468}{}}
\newlabel{iv:k67:eq:native-single-pairs@cref}{{[equation][468][16]16.468}{[1][492][]492}{}{}{}}
\newlabel{iv:k67:part:cover-products}{{{{\textup  {(c)}}}}{493}{The scalar outer normal obstruction}{section*.244}{}}
\newlabel{iv:k67:part:cover-products@cref}{{[enumii][3][4]{{\textup  {(c)}}}}{[1][492][]493}{}{}{}}
\newlabel{iv:k67:eq:cover-product-log}{{16.469}{495}{The scalar outer normal obstruction}{equation.16.469}{}}
\newlabel{iv:k67:eq:cover-product-log@cref}{{[equation][469][16]16.469}{[1][494][]495}{}{}{}}
\newlabel{iv:k67:eq:cover-product-gauge}{{16.470}{495}{The scalar outer normal obstruction}{equation.16.470}{}}
\newlabel{iv:k67:eq:cover-product-gauge@cref}{{[equation][470][16]16.470}{[1][494][]495}{}{}{}}
\newlabel{iv:k67:part:flop-recurrence}{{{{\textup  {(d)}}}}{496}{The scalar outer normal obstruction}{Item.945}{}}
\newlabel{iv:k67:part:flop-recurrence@cref}{{[enumii][4][4]{{\textup  {(d)}}}}{[1][496][]496}{}{}{}}
\newlabel{iv:k67:eq:flop-target-cox}{{16.471}{498}{The scalar outer normal obstruction}{equation.16.471}{}}
\newlabel{iv:k67:eq:flop-target-cox@cref}{{[equation][471][16]16.471}{[1][498][]498}{}{}{}}
\newlabel{iv:k67:eq:flop-target-frame}{{16.472}{498}{The scalar outer normal obstruction}{equation.16.472}{}}
\newlabel{iv:k67:eq:flop-target-frame@cref}{{[equation][472][16]16.472}{[1][498][]498}{}{}{}}
\newlabel{iv:k67:eq:flop-recurrence}{{16.473}{501}{The scalar outer normal obstruction}{equation.16.473}{}}
\newlabel{iv:k67:eq:flop-recurrence@cref}{{[equation][473][16]16.473}{[1][500][]501}{}{}{}}
\newlabel{iv:k67:part:index-cover}{{{{\textup  {(e)}}}}{501}{The scalar outer normal obstruction}{Item.946}{}}
\newlabel{iv:k67:part:index-cover@cref}{{[enumii][5][4]{{\textup  {(e)}}}}{[1][501][]501}{}{}{}}
\newlabel{iv:k67:eq:index-cover}{{16.474}{507}{The scalar outer normal obstruction}{equation.16.474}{}}
\newlabel{iv:k67:eq:index-cover@cref}{{[equation][474][16]16.474}{[1][507][]507}{}{}{}}
\newlabel{iv:k67:part:original-endpoint}{{{$\langle 1\rangle $5}}{507}{The scalar outer normal obstruction}{section*.245}{}}
\newlabel{iv:k67:part:original-endpoint@cref}{{[enumi][5][]{$\langle 1\rangle $5}}{[1][507][]507}{}{}{}}
\newlabel{iv:k67:eq:original-parameters}{{16.475}{507}{The scalar outer normal obstruction}{equation.16.475}{}}
\newlabel{iv:k67:eq:original-parameters@cref}{{[equation][475][16]16.475}{[1][507][]507}{}{}{}}
\newlabel{iv:k67:eq:original-origin}{{16.476}{508}{The scalar outer normal obstruction}{equation.16.476}{}}
\newlabel{iv:k67:eq:original-origin@cref}{{[equation][476][16]16.476}{[1][508][]508}{}{}{}}
\newlabel{iv:k67:eq:original-global-gauge}{{16.477}{508}{The scalar outer normal obstruction}{equation.16.477}{}}
\newlabel{iv:k67:eq:original-global-gauge@cref}{{[equation][477][16]16.477}{[1][508][]508}{}{}{}}
\newlabel{iv:k67:eq:original-class}{{16.478}{510}{The scalar outer normal obstruction}{equation.16.478}{}}
\newlabel{iv:k67:eq:original-class@cref}{{[equation][478][16]16.478}{[1][510][]510}{}{}{}}
\newlabel{iv:sec:k68}{{17.1}{510}{Physical and dual line transfers}{subsection.17.1}{}}
\newlabel{iv:sec:k68@cref}{{[subsection][1][17]17.1}{[1][510][]510}{}{}{}}
\newlabel{night:P3K.68}{{17.1}{510}{Physical and dual line transfers}{theorem.17.1}{}}
\newlabel{night:P3K.68@cref}{{[theorem][1][17]17.1}{[1][510][]510}{}{}{}}
\newlabel{iv:correction:P3K.6}{{17.1}{510}{Physical and dual line transfers}{theorem.17.1}{}}
\newlabel{iv:correction:P3K.6@cref}{{[theorem][1][17]17.1}{[1][510][]510}{}{}{}}
\newlabel{iv:k68:part:hopf-orientation}{{17.1}{511}{Hopf orientations and circle normalization}{section*.247}{}}
\newlabel{iv:k68:part:hopf-orientation@cref}{{[subsection][1][17]17.1}{[1][511][]511}{}{}{}}
\newlabel{iv:k68:eq:contact-normalization}{{17.1}{511}{Hopf orientations and circle normalization}{equation.17.1}{}}
\newlabel{iv:k68:eq:contact-normalization@cref}{{[equation][1][17]17.1}{[1][511][]511}{}{}{}}
\newlabel{iv:k68:part:cartier-cox}{{17.1}{512}{The Cartier-to-Cox coefficient map}{section*.249}{}}
\newlabel{iv:k68:part:cartier-cox@cref}{{[subsection][1][17]17.1}{[1][512][]512}{}{}{}}
\newlabel{iv:k68:part:hermitian-dual}{{17.1}{512}{The source normal and the Hermitian dual}{section*.251}{}}
\newlabel{iv:k68:part:hermitian-dual@cref}{{[subsection][1][17]17.1}{[1][512][]512}{}{}{}}
\newlabel{iv:k68:eq:dual-line}{{17.2}{513}{The source normal and the Hermitian dual}{equation.17.2}{}}
\newlabel{iv:k68:eq:dual-line@cref}{{[equation][2][17]17.2}{[1][513][]513}{}{}{}}
\newlabel{iv:k68:part:collar}{{17.1}{513}{The oriented collar integral}{section*.253}{}}
\newlabel{iv:k68:part:collar@cref}{{[subsection][1][17]17.1}{[1][513][]513}{}{}{}}
\newlabel{iv:k68:part:spinor-map}{{17.1}{513}{The quaternionic map on both caps}{section*.255}{}}
\newlabel{iv:k68:part:spinor-map@cref}{{[subsection][1][17]17.1}{[1][513][]513}{}{}{}}
\newlabel{iv:k68:part:cap-pairs}{{17.1}{514}{The two oriented cap pairs}{section*.257}{}}
\newlabel{iv:k68:part:cap-pairs@cref}{{[subsection][1][17]17.1}{[1][514][]514}{}{}{}}
\newlabel{iv:k68:part:physical-transfer}{{17.1}{515}{The physical transfer and its inverse clutch}{section*.259}{}}
\newlabel{iv:k68:part:physical-transfer@cref}{{[subsection][1][17]17.1}{[1][515][]515}{}{}{}}
\newlabel{iv:k68:eq:PL.1}{{17.3}{516}{The physical transfer and its inverse clutch}{equation.17.3}{}}
\newlabel{iv:k68:eq:PL.1@cref}{{[equation][3][17]17.3}{[1][516][]516}{}{}{}}
\newlabel{iv:k68:eq:PL.2}{{17.4}{516}{The physical transfer and its inverse clutch}{equation.17.4}{}}
\newlabel{iv:k68:eq:PL.2@cref}{{[equation][4][17]17.4}{[1][516][]516}{}{}{}}
\newlabel{iv:k68:eq:PL.3}{{17.5}{516}{The physical transfer and its inverse clutch}{equation.17.5}{}}
\newlabel{iv:k68:eq:PL.3@cref}{{[equation][5][17]17.5}{[1][516][]516}{}{}{}}
\newlabel{iv:sec:k69-remainder}{{17.2}{517}{Physical returns of reference and source loops}{subsection.17.2}{}}
\newlabel{iv:sec:k69-remainder@cref}{{[subsection][2][17]17.2}{[1][517][]517}{}{}{}}
\newlabel{iv:sec:k69}{{17.2}{517}{Physical returns of reference and source loops}{subsection.17.2}{}}
\newlabel{iv:sec:k69@cref}{{[subsection][2][17]17.2}{[1][517][]517}{}{}{}}
\newlabel{night:P3K.69}{{17.2}{517}{Physical returns of reference and source loops}{theorem.17.2}{}}
\newlabel{night:P3K.69@cref}{{[theorem][2][17]17.2}{[1][517][]517}{}{}{}}
\newlabel{iv:k69:item:reference}{{1}{517}{Physical returns of reference and source loops}{Item.952}{}}
\newlabel{iv:k69:item:reference@cref}{{[enumi][1][]1}{[1][517][]517}{}{}{}}
\newlabel{iv:k69:item:fixed-edge}{{2}{517}{Physical returns of reference and source loops}{Item.953}{}}
\newlabel{iv:k69:item:fixed-edge@cref}{{[enumi][2][]2}{[1][517][]517}{}{}{}}
\newlabel{iv:k69:item:source-fans}{{3}{517}{Physical returns of reference and source loops}{Item.954}{}}
\newlabel{iv:k69:item:source-fans@cref}{{[enumi][3][]3}{[1][517][]517}{}{}{}}
\newlabel{iv:k69:item:mutations}{{4}{518}{Physical returns of reference and source loops}{Item.955}{}}
\newlabel{iv:k69:item:mutations@cref}{{[enumi][4][]4}{[1][517][]518}{}{}{}}
\newlabel{iv:k69:item:source-zero}{{5}{518}{Physical returns of reference and source loops}{Item.956}{}}
\newlabel{iv:k69:item:source-zero@cref}{{[enumi][5][]5}{[1][518][]518}{}{}{}}
\newlabel{iv:k69:part:transfer}{{17.2}{518}{Physical returns of reference and source loops}{section*.260}{}}
\newlabel{iv:k69:part:transfer@cref}{{[subsection][2][17]17.2}{[1][518][]518}{}{}{}}
\newlabel{iv:k69:eq:cap-square}{{17.6}{519}{Physical returns of reference and source loops}{equation.17.6}{}}
\newlabel{iv:k69:eq:cap-square@cref}{{[equation][6][17]17.6}{[1][519][]519}{}{}{}}
\newlabel{iv:k69:eq:transfer}{{17.7}{519}{Physical returns of reference and source loops}{equation.17.7}{}}
\newlabel{iv:k69:eq:transfer@cref}{{[equation][7][17]17.7}{[1][519][]519}{}{}{}}
\newlabel{iv:k69:part:reference}{{17.2}{520}{Physical returns of reference and source loops}{section*.261}{}}
\newlabel{iv:k69:part:reference@cref}{{[subsection][2][17]17.2}{[1][519][]520}{}{}{}}
\newlabel{iv:k69:part:fixed-edge}{{17.2}{520}{Physical returns of reference and source loops}{section*.262}{}}
\newlabel{iv:k69:part:fixed-edge@cref}{{[subsection][2][17]17.2}{[1][520][]520}{}{}{}}
\newlabel{iv:k69:part:vertical}{{17.2}{520}{Physical returns of reference and source loops}{section*.263}{}}
\newlabel{iv:k69:part:vertical@cref}{{[subsection][2][17]17.2}{[1][520][]520}{}{}{}}
\newlabel{iv:k69:part:mutations}{{17.2}{521}{Physical returns of reference and source loops}{section*.264}{}}
\newlabel{iv:k69:part:mutations@cref}{{[subsection][2][17]17.2}{[1][521][]521}{}{}{}}
\newlabel{iv:k69:part:infinity}{{17.2}{522}{Physical returns of reference and source loops}{section*.265}{}}
\newlabel{iv:k69:part:infinity@cref}{{[subsection][2][17]17.2}{[1][522][]522}{}{}{}}
\newlabel{iv:k69:eq:endpoint-square}{{17.8}{522}{Physical returns of reference and source loops}{equation.17.8}{}}
\newlabel{iv:k69:eq:endpoint-square@cref}{{[equation][8][17]17.8}{[1][522][]522}{}{}{}}
\newlabel{iv:k69:part:source-zero}{{17.2}{523}{Physical returns of reference and source loops}{section*.266}{}}
\newlabel{iv:k69:part:source-zero@cref}{{[subsection][2][17]17.2}{[1][523][]523}{}{}{}}
\newlabel{iv:sec:k70-remainder}{{17.3}{524}{Two scalar flops of the primitive family}{subsection.17.3}{}}
\newlabel{iv:sec:k70-remainder@cref}{{[subsection][3][17]17.3}{[1][524][]524}{}{}{}}
\newlabel{iv:sec:k70}{{17.3}{524}{Two scalar flops of the primitive family}{subsection.17.3}{}}
\newlabel{iv:sec:k70@cref}{{[subsection][3][17]17.3}{[1][524][]524}{}{}{}}
\newlabel{night:P3K.70}{{17.3}{524}{Two scalar flops of the primitive family}{theorem.17.3}{}}
\newlabel{night:P3K.70@cref}{{[theorem][3][17]17.3}{[1][524][]524}{}{}{}}
\newlabel{iv:k70:eq:source}{{17.9}{524}{Two scalar flops of the primitive family}{equation.17.9}{}}
\newlabel{iv:k70:eq:source@cref}{{[equation][9][17]17.9}{[1][524][]524}{}{}{}}
\newlabel{iv:k70:part:family}{{17.3}{524}{Two scalar flops of the primitive family}{section*.267}{}}
\newlabel{iv:k70:part:family@cref}{{[subsection][3][17]17.3}{[1][524][]524}{}{}{}}
\newlabel{iv:k70:eq:NV.1}{{17.10}{524}{Two scalar flops of the primitive family}{equation.17.10}{}}
\newlabel{iv:k70:eq:NV.1@cref}{{[equation][10][17]17.10}{[1][524][]524}{}{}{}}
\newlabel{iv:k70:eq:NV.2}{{17.11}{525}{Two scalar flops of the primitive family}{equation.17.11}{}}
\newlabel{iv:k70:eq:NV.2@cref}{{[equation][11][17]17.11}{[1][525][]525}{}{}{}}
\newlabel{iv:k70:eq:NV.3}{{17.12}{525}{Two scalar flops of the primitive family}{equation.17.12}{}}
\newlabel{iv:k70:eq:NV.3@cref}{{[equation][12][17]17.12}{[1][525][]525}{}{}{}}
\newlabel{iv:k70:eq:NV.4}{{17.13}{525}{Two scalar flops of the primitive family}{equation.17.13}{}}
\newlabel{iv:k70:eq:NV.4@cref}{{[equation][13][17]17.13}{[1][525][]525}{}{}{}}
\newlabel{iv:k70:part:native-ordinary}{{17.3}{525}{Two scalar flops of the primitive family}{section*.268}{}}
\newlabel{iv:k70:part:native-ordinary@cref}{{[subsection][3][17]17.3}{[1][525][]525}{}{}{}}
\newlabel{iv:k70:eq:NV.5}{{17.14}{525}{Two scalar flops of the primitive family}{equation.17.14}{}}
\newlabel{iv:k70:eq:NV.5@cref}{{[equation][14][17]17.14}{[1][525][]525}{}{}{}}
\newlabel{iv:k70:eq:NV.6}{{17.15}{526}{Two scalar flops of the primitive family}{equation.17.15}{}}
\newlabel{iv:k70:eq:NV.6@cref}{{[equation][15][17]17.15}{[1][525][]526}{}{}{}}
\newlabel{iv:k70:eq:NV.7}{{17.16}{526}{Two scalar flops of the primitive family}{equation.17.16}{}}
\newlabel{iv:k70:eq:NV.7@cref}{{[equation][16][17]17.16}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:eq:NV.8}{{17.17}{526}{Two scalar flops of the primitive family}{equation.17.17}{}}
\newlabel{iv:k70:eq:NV.8@cref}{{[equation][17][17]17.17}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:part:initial-data}{{17.3}{526}{Two scalar flops of the primitive family}{section*.269}{}}
\newlabel{iv:k70:part:initial-data@cref}{{[subsection][3][17]17.3}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:eq:NV.9}{{17.18}{526}{Two scalar flops of the primitive family}{equation.17.18}{}}
\newlabel{iv:k70:eq:NV.9@cref}{{[equation][18][17]17.18}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:eq:NV.10}{{17.19}{526}{Two scalar flops of the primitive family}{equation.17.19}{}}
\newlabel{iv:k70:eq:NV.10@cref}{{[equation][19][17]17.19}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:eq:NV.11}{{17.20}{526}{Two scalar flops of the primitive family}{equation.17.20}{}}
\newlabel{iv:k70:eq:NV.11@cref}{{[equation][20][17]17.20}{[1][526][]526}{}{}{}}
\newlabel{iv:k70:part:ruling-reset}{{17.3}{527}{Two scalar flops of the primitive family}{section*.270}{}}
\newlabel{iv:k70:part:ruling-reset@cref}{{[subsection][3][17]17.3}{[1][526][]527}{}{}{}}
\newlabel{iv:k70:eq:NV.12}{{17.21}{527}{Two scalar flops of the primitive family}{equation.17.21}{}}
\newlabel{iv:k70:eq:NV.12@cref}{{[equation][21][17]17.21}{[1][527][]527}{}{}{}}
\newlabel{iv:k70:part:first-target}{{17.3}{529}{Two scalar flops of the primitive family}{section*.271}{}}
\newlabel{iv:k70:part:first-target@cref}{{[subsection][3][17]17.3}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.13}{{17.22}{529}{Two scalar flops of the primitive family}{equation.17.22}{}}
\newlabel{iv:k70:eq:NV.13@cref}{{[equation][22][17]17.22}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.14}{{17.23}{529}{Two scalar flops of the primitive family}{equation.17.23}{}}
\newlabel{iv:k70:eq:NV.14@cref}{{[equation][23][17]17.23}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.15}{{17.24}{529}{Two scalar flops of the primitive family}{equation.17.24}{}}
\newlabel{iv:k70:eq:NV.15@cref}{{[equation][24][17]17.24}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.16}{{17.25}{529}{Two scalar flops of the primitive family}{equation.17.25}{}}
\newlabel{iv:k70:eq:NV.16@cref}{{[equation][25][17]17.25}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.17}{{17.26}{529}{Two scalar flops of the primitive family}{equation.17.26}{}}
\newlabel{iv:k70:eq:NV.17@cref}{{[equation][26][17]17.26}{[1][529][]529}{}{}{}}
\newlabel{iv:k70:eq:NV.18}{{17.27}{530}{Two scalar flops of the primitive family}{equation.17.27}{}}
\newlabel{iv:k70:eq:NV.18@cref}{{[equation][27][17]17.27}{[1][529][]530}{}{}{}}
\newlabel{iv:k70:part:second-target}{{17.3}{530}{Two scalar flops of the primitive family}{section*.272}{}}
\newlabel{iv:k70:part:second-target@cref}{{[subsection][3][17]17.3}{[1][530][]530}{}{}{}}
\newlabel{iv:k70:eq:NV.19}{{17.28}{530}{Two scalar flops of the primitive family}{equation.17.28}{}}
\newlabel{iv:k70:eq:NV.19@cref}{{[equation][28][17]17.28}{[1][530][]530}{}{}{}}
\newlabel{iv:k70:eq:NV.20}{{17.29}{530}{Two scalar flops of the primitive family}{equation.17.29}{}}
\newlabel{iv:k70:eq:NV.20@cref}{{[equation][29][17]17.29}{[1][530][]530}{}{}{}}
\newlabel{iv:k70:part:closing}{{17.3}{530}{Two scalar flops of the primitive family}{section*.273}{}}
\newlabel{iv:k70:part:closing@cref}{{[subsection][3][17]17.3}{[1][530][]530}{}{}{}}
\newlabel{iv:k70:eq:NV.21}{{17.30}{530}{Two scalar flops of the primitive family}{equation.17.30}{}}
\newlabel{iv:k70:eq:NV.21@cref}{{[equation][30][17]17.30}{[1][530][]530}{}{}{}}
\newlabel{iv:k70:eq:NV.22}{{17.31}{530}{Two scalar flops of the primitive family}{equation.17.31}{}}
\newlabel{iv:k70:eq:NV.22@cref}{{[equation][31][17]17.31}{[1][530][]530}{}{}{}}
\newlabel{iv:sec:k71-remainder}{{17.4}{531}{Source returns on lattice-basis fans}{subsection.17.4}{}}
\newlabel{iv:sec:k71-remainder@cref}{{[subsection][4][17]17.4}{[1][531][]531}{}{}{}}
\newlabel{iv:sec:k71}{{17.4}{531}{Source returns on lattice-basis fans}{subsection.17.4}{}}
\newlabel{iv:sec:k71@cref}{{[subsection][4][17]17.4}{[1][531][]531}{}{}{}}
\newlabel{night:P3K.71}{{17.4}{531}{Source returns on lattice-basis fans}{theorem.17.4}{}}
\newlabel{night:P3K.71@cref}{{[theorem][4][17]17.4}{[1][531][]531}{}{}{}}
\newlabel{iv:k71:eq:AF1}{{17.32}{532}{Source returns on lattice-basis fans}{equation.17.32}{}}
\newlabel{iv:k71:eq:AF1@cref}{{[equation][32][17]17.32}{[1][532][]532}{}{}{}}
\newlabel{iv:k71:eq:AF2}{{17.33}{532}{Source returns on lattice-basis fans}{equation.17.33}{}}
\newlabel{iv:k71:eq:AF2@cref}{{[equation][33][17]17.33}{[1][532][]532}{}{}{}}
\newlabel{iv:k71:eq:AF3}{{17.34}{532}{Source returns on lattice-basis fans}{equation.17.34}{}}
\newlabel{iv:k71:eq:AF3@cref}{{[equation][34][17]17.34}{[1][532][]532}{}{}{}}
\newlabel{iv:k71:item:fan-identity}{{{$\langle 1\rangle $1}}{532}{Source returns on lattice-basis fans}{Item.957}{}}
\newlabel{iv:k71:item:fan-identity@cref}{{[enumi][1][]{$\langle 1\rangle $1}}{[1][532][]532}{}{}{}}
\newlabel{iv:k71:eq:AF4}{{17.35}{533}{Source returns on lattice-basis fans}{equation.17.35}{}}
\newlabel{iv:k71:eq:AF4@cref}{{[equation][35][17]17.35}{[1][533][]533}{}{}{}}
\newlabel{iv:k71:item:cox}{{{$\langle 1\rangle $2}}{533}{Source returns on lattice-basis fans}{Item.958}{}}
\newlabel{iv:k71:item:cox@cref}{{[enumi][2][]{$\langle 1\rangle $2}}{[1][533][]533}{}{}{}}
\newlabel{iv:k71:eq:AF5}{{17.36}{533}{Source returns on lattice-basis fans}{equation.17.36}{}}
\newlabel{iv:k71:eq:AF5@cref}{{[equation][36][17]17.36}{[1][533][]533}{}{}{}}
\newlabel{iv:k71:eq:AF6}{{17.37}{533}{Source returns on lattice-basis fans}{equation.17.37}{}}
\newlabel{iv:k71:eq:AF6@cref}{{[equation][37][17]17.37}{[1][533][]533}{}{}{}}
\newlabel{iv:k71:eq:AF7}{{17.38}{534}{Source returns on lattice-basis fans}{equation.17.38}{}}
\newlabel{iv:k71:eq:AF7@cref}{{[equation][38][17]17.38}{[1][534][]534}{}{}{}}
\newlabel{iv:k71:item:products}{{{$\langle 1\rangle $3}}{534}{Source returns on lattice-basis fans}{Item.959}{}}
\newlabel{iv:k71:item:products@cref}{{[enumi][3][]{$\langle 1\rangle $3}}{[1][534][]534}{}{}{}}
\newlabel{iv:k71:eq:AF8}{{17.39}{535}{Source returns on lattice-basis fans}{equation.17.39}{}}
\newlabel{iv:k71:eq:AF8@cref}{{[equation][39][17]17.39}{[1][535][]535}{}{}{}}
\newlabel{iv:k71:eq:AF9}{{17.40}{535}{Source returns on lattice-basis fans}{equation.17.40}{}}
\newlabel{iv:k71:eq:AF9@cref}{{[equation][40][17]17.40}{[1][535][]535}{}{}{}}
\newlabel{iv:k71:item:reconstruction}{{{$\langle 1\rangle $4}}{535}{Source returns on lattice-basis fans}{Item.960}{}}
\newlabel{iv:k71:item:reconstruction@cref}{{[enumi][4][]{$\langle 1\rangle $4}}{[1][535][]535}{}{}{}}
\newlabel{iv:k71:eq:AF10}{{17.41}{536}{Source returns on lattice-basis fans}{equation.17.41}{}}
\newlabel{iv:k71:eq:AF10@cref}{{[equation][41][17]17.41}{[1][536][]536}{}{}{}}
\newlabel{iv:k71:eq:AF11}{{17.42}{536}{Source returns on lattice-basis fans}{equation.17.42}{}}
\newlabel{iv:k71:eq:AF11@cref}{{[equation][42][17]17.42}{[1][536][]536}{}{}{}}
\newlabel{iv:k71:eq:AF12}{{17.43}{536}{Source returns on lattice-basis fans}{equation.17.43}{}}
\newlabel{iv:k71:eq:AF12@cref}{{[equation][43][17]17.43}{[1][536][]536}{}{}{}}
\newlabel{iv:k71:item:example}{{{$\langle 1\rangle $5}}{537}{Source returns on lattice-basis fans}{Item.961}{}}
\newlabel{iv:k71:item:example@cref}{{[enumi][5][]{$\langle 1\rangle $5}}{[1][536][]537}{}{}{}}
\newlabel{iv:sec:k72-remainder}{{17.5}{537}{Integer characteristics of vertical scalar fans}{subsection.17.5}{}}
\newlabel{iv:sec:k72-remainder@cref}{{[subsection][5][17]17.5}{[1][537][]537}{}{}{}}
\newlabel{iv:sec:k72}{{17.5}{537}{Integer characteristics of vertical scalar fans}{subsection.17.5}{}}
\newlabel{iv:sec:k72@cref}{{[subsection][5][17]17.5}{[1][537][]537}{}{}{}}
\newlabel{night:P3K.72}{{17.5}{537}{Integer characteristics of vertical scalar fans}{theorem.17.5}{}}
\newlabel{night:P3K.72@cref}{{[theorem][5][17]17.5}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.33}{{17.44}{537}{Integer characteristics of vertical scalar fans}{equation.17.44}{}}
\newlabel{iv:k72:eq:SI.33@cref}{{[equation][44][17]17.44}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.34}{{17.45}{537}{Integer characteristics of vertical scalar fans}{equation.17.45}{}}
\newlabel{iv:k72:eq:SI.34@cref}{{[equation][45][17]17.45}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:part:seam}{{17.5}{537}{The scalar seam and the orbit coordinates}{section*.275}{}}
\newlabel{iv:k72:part:seam@cref}{{[subsection][5][17]17.5}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.1}{{17.46}{537}{The scalar seam and the orbit coordinates}{equation.17.46}{}}
\newlabel{iv:k72:eq:SI.1@cref}{{[equation][46][17]17.46}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.2}{{17.47}{537}{The scalar seam and the orbit coordinates}{equation.17.47}{}}
\newlabel{iv:k72:eq:SI.2@cref}{{[equation][47][17]17.47}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.3}{{17.48}{537}{The scalar seam and the orbit coordinates}{equation.17.48}{}}
\newlabel{iv:k72:eq:SI.3@cref}{{[equation][48][17]17.48}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.4}{{17.49}{537}{The scalar seam and the orbit coordinates}{equation.17.49}{}}
\newlabel{iv:k72:eq:SI.4@cref}{{[equation][49][17]17.49}{[1][537][]537}{}{}{}}
\newlabel{iv:k72:eq:SI.5}{{17.50}{538}{The scalar seam and the orbit coordinates}{equation.17.50}{}}
\newlabel{iv:k72:eq:SI.5@cref}{{[equation][50][17]17.50}{[1][538][]538}{}{}{}}
\newlabel{iv:k72:eq:SI.6}{{17.51}{538}{The scalar seam and the orbit coordinates}{equation.17.51}{}}
\newlabel{iv:k72:eq:SI.6@cref}{{[equation][51][17]17.51}{[1][538][]538}{}{}{}}
\newlabel{iv:k72:eq:SI.7}{{17.52}{538}{The scalar seam and the orbit coordinates}{equation.17.52}{}}
\newlabel{iv:k72:eq:SI.7@cref}{{[equation][52][17]17.52}{[1][538][]538}{}{}{}}
\newlabel{iv:k72:eq:SI.8}{{17.53}{538}{The scalar seam and the orbit coordinates}{equation.17.53}{}}
\newlabel{iv:k72:eq:SI.8@cref}{{[equation][53][17]17.53}{[1][538][]538}{}{}{}}
\newlabel{iv:k72:eq:SI.9}{{17.54}{539}{The scalar seam and the orbit coordinates}{equation.17.54}{}}
\newlabel{iv:k72:eq:SI.9@cref}{{[equation][54][17]17.54}{[1][539][]539}{}{}{}}
\newlabel{iv:k72:part:source-cap}{{17.5}{539}{The source flow and the Cox cap}{section*.277}{}}
\newlabel{iv:k72:part:source-cap@cref}{{[subsection][5][17]17.5}{[1][539][]539}{}{}{}}
\newlabel{iv:k72:eq:SI.10}{{17.55}{539}{The source flow and the Cox cap}{equation.17.55}{}}
\newlabel{iv:k72:eq:SI.10@cref}{{[equation][55][17]17.55}{[1][539][]539}{}{}{}}
\newlabel{iv:k72:eq:SI.11}{{17.56}{539}{The source flow and the Cox cap}{equation.17.56}{}}
\newlabel{iv:k72:eq:SI.11@cref}{{[equation][56][17]17.56}{[1][539][]539}{}{}{}}
\newlabel{iv:k72:eq:SI.12}{{17.57}{539}{The source flow and the Cox cap}{equation.17.57}{}}
\newlabel{iv:k72:eq:SI.12@cref}{{[equation][57][17]17.57}{[1][539][]539}{}{}{}}
\newlabel{iv:k72:eq:SI.13}{{17.58}{540}{The source flow and the Cox cap}{equation.17.58}{}}
\newlabel{iv:k72:eq:SI.13@cref}{{[equation][58][17]17.58}{[1][540][]540}{}{}{}}
\newlabel{iv:k72:part:periods}{{17.5}{540}{Period coefficients and boundary connections}{section*.279}{}}
\newlabel{iv:k72:part:periods@cref}{{[subsection][5][17]17.5}{[1][540][]540}{}{}{}}
\newlabel{iv:k72:eq:SI.14}{{17.59}{540}{Period coefficients and boundary connections}{equation.17.59}{}}
\newlabel{iv:k72:eq:SI.14@cref}{{[equation][59][17]17.59}{[1][540][]540}{}{}{}}
\newlabel{iv:k72:eq:SI.15}{{17.60}{540}{Period coefficients and boundary connections}{equation.17.60}{}}
\newlabel{iv:k72:eq:SI.15@cref}{{[equation][60][17]17.60}{[1][540][]540}{}{}{}}
\newlabel{iv:k72:eq:SI.16}{{17.61}{541}{Period coefficients and boundary connections}{equation.17.61}{}}
\newlabel{iv:k72:eq:SI.16@cref}{{[equation][61][17]17.61}{[1][540][]541}{}{}{}}
\newlabel{iv:k72:eq:SI.17}{{17.62}{541}{Period coefficients and boundary connections}{equation.17.62}{}}
\newlabel{iv:k72:eq:SI.17@cref}{{[equation][62][17]17.62}{[1][541][]541}{}{}{}}
\newlabel{iv:k72:eq:SI.18}{{17.63}{541}{Period coefficients and boundary connections}{equation.17.63}{}}
\newlabel{iv:k72:eq:SI.18@cref}{{[equation][63][17]17.63}{[1][541][]541}{}{}{}}
\newlabel{iv:k72:part:graph-line}{{17.5}{541}{The graph line and the ordered Wang classes}{section*.281}{}}
\newlabel{iv:k72:part:graph-line@cref}{{[subsection][5][17]17.5}{[1][541][]541}{}{}{}}
\newlabel{iv:k72:eq:SI.19}{{17.64}{541}{The graph line and the ordered Wang classes}{equation.17.64}{}}
\newlabel{iv:k72:eq:SI.19@cref}{{[equation][64][17]17.64}{[1][541][]541}{}{}{}}
\newlabel{iv:k72:eq:SI.20}{{17.65}{541}{The graph line and the ordered Wang classes}{equation.17.65}{}}
\newlabel{iv:k72:eq:SI.20@cref}{{[equation][65][17]17.65}{[1][541][]541}{}{}{}}
\newlabel{iv:claim:K72:ordered-wang-evaluation}{{17.66}{542}{The graph line and the ordered Wang classes}{equation.17.66}{}}
\newlabel{iv:claim:K72:ordered-wang-evaluation@cref}{{[equation][66][17]17.66}{[1][541][]542}{}{}{}}
\newlabel{iv:k72:eq:SI.21}{{17.67}{542}{The graph line and the ordered Wang classes}{equation.17.67}{}}
\newlabel{iv:k72:eq:SI.21@cref}{{[equation][67][17]17.67}{[1][542][]542}{}{}{}}
\newlabel{iv:k72:part:relative-line}{{17.5}{542}{The prescribed relative line isomorphism}{section*.283}{}}
\newlabel{iv:k72:part:relative-line@cref}{{[subsection][5][17]17.5}{[1][542][]542}{}{}{}}
\newlabel{iv:k72:eq:SI.22}{{17.68}{542}{The prescribed relative line isomorphism}{equation.17.68}{}}
\newlabel{iv:k72:eq:SI.22@cref}{{[equation][68][17]17.68}{[1][542][]542}{}{}{}}
\newlabel{iv:k72:eq:SI.23}{{17.69}{542}{The prescribed relative line isomorphism}{equation.17.69}{}}
\newlabel{iv:k72:eq:SI.23@cref}{{[equation][69][17]17.69}{[1][542][]542}{}{}{}}
\newlabel{iv:k72:eq:SI.24}{{17.70}{543}{The prescribed relative line isomorphism}{equation.17.70}{}}
\newlabel{iv:k72:eq:SI.24@cref}{{[equation][70][17]17.70}{[1][543][]543}{}{}{}}
\newlabel{iv:k72:part:pontryagin}{{17.5}{543}{The relative Pontryagin pairing}{section*.285}{}}
\newlabel{iv:k72:part:pontryagin@cref}{{[subsection][5][17]17.5}{[1][543][]543}{}{}{}}
\newlabel{iv:k72:eq:SI.25}{{17.71}{543}{The relative Pontryagin pairing}{equation.17.71}{}}
\newlabel{iv:k72:eq:SI.25@cref}{{[equation][71][17]17.71}{[1][543][]543}{}{}{}}
\newlabel{iv:k72:eq:SI.26}{{17.72}{544}{The relative Pontryagin pairing}{equation.17.72}{}}
\newlabel{iv:k72:eq:SI.26@cref}{{[equation][72][17]17.72}{[1][543][]544}{}{}{}}
\newlabel{iv:k72:eq:SI.27}{{17.73}{544}{The relative Pontryagin pairing}{equation.17.73}{}}
\newlabel{iv:k72:eq:SI.27@cref}{{[equation][73][17]17.73}{[1][544][]544}{}{}{}}
\newlabel{iv:k72:eq:SI.28}{{17.74}{544}{The relative Pontryagin pairing}{equation.17.74}{}}
\newlabel{iv:k72:eq:SI.28@cref}{{[equation][74][17]17.74}{[1][544][]544}{}{}{}}
\newlabel{iv:k72:part:collar}{{17.5}{544}{The oriented collar cube}{section*.287}{}}
\newlabel{iv:k72:part:collar@cref}{{[subsection][5][17]17.5}{[1][544][]544}{}{}{}}
\newlabel{iv:k72:eq:SI.29}{{17.75}{544}{The oriented collar cube}{equation.17.75}{}}
\newlabel{iv:k72:eq:SI.29@cref}{{[equation][75][17]17.75}{[1][544][]544}{}{}{}}
\newlabel{iv:k72:eq:SI.30}{{17.76}{544}{The oriented collar cube}{equation.17.76}{}}
\newlabel{iv:k72:eq:SI.30@cref}{{[equation][76][17]17.76}{[1][544][]544}{}{}{}}
\newlabel{iv:k72:eq:SI.31}{{17.77}{545}{The oriented collar cube}{equation.17.77}{}}
\newlabel{iv:k72:eq:SI.31@cref}{{[equation][77][17]17.77}{[1][544][]545}{}{}{}}
\newlabel{iv:k72:eq:SI.32}{{17.78}{545}{The oriented collar cube}{equation.17.78}{}}
\newlabel{iv:k72:eq:SI.32@cref}{{[equation][78][17]17.78}{[1][545][]545}{}{}{}}
\newlabel{iv:k72:part:first-shear}{{17.5}{545}{The first shear and the integer characteristics}{section*.289}{}}
\newlabel{iv:k72:part:first-shear@cref}{{[subsection][5][17]17.5}{[1][545][]545}{}{}{}}
\newlabel{iv:k72:part:ordinary-seed}{{17.5}{545}{The doubled ordinary seed}{section*.291}{}}
\newlabel{iv:k72:part:ordinary-seed@cref}{{[subsection][5][17]17.5}{[1][545][]545}{}{}{}}
\newlabel{iv:k72:eq:SI.35}{{17.79}{545}{The doubled ordinary seed}{equation.17.79}{}}
\newlabel{iv:k72:eq:SI.35@cref}{{[equation][79][17]17.79}{[1][545][]545}{}{}{}}
\newlabel{iv:k72:eq:ordinary-matrix}{{17.80}{546}{The doubled ordinary seed}{equation.17.80}{}}
\newlabel{iv:k72:eq:ordinary-matrix@cref}{{[equation][80][17]17.80}{[1][546][]546}{}{}{}}
\newlabel{iv:k72:eq:SI.36}{{17.81}{546}{The doubled ordinary seed}{equation.17.81}{}}
\newlabel{iv:k72:eq:SI.36@cref}{{[equation][81][17]17.81}{[1][546][]546}{}{}{}}
\newlabel{iv:sec:k73-remainder}{{17.6}{546}{Scalar returns on lattice-basis fans}{subsection.17.6}{}}
\newlabel{iv:sec:k73-remainder@cref}{{[subsection][6][17]17.6}{[1][546][]546}{}{}{}}
\newlabel{iv:sec:k73}{{17.6}{546}{Scalar returns on lattice-basis fans}{subsection.17.6}{}}
\newlabel{iv:sec:k73@cref}{{[subsection][6][17]17.6}{[1][546][]546}{}{}{}}
\newlabel{night:P3K.73}{{17.6}{546}{Scalar returns on lattice-basis fans}{theorem.17.6}{}}
\newlabel{night:P3K.73@cref}{{[theorem][6][17]17.6}{[1][546][]546}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.1}{{17.82}{546}{Scalar returns on lattice-basis fans}{equation.17.82}{}}
\newlabel{iv:k73:eq:P3K.73.1@cref}{{[equation][82][17]17.82}{[1][546][]546}{}{}{}}
\newlabel{iv:k73:eq:initial-variation}{{17.83}{546}{Scalar returns on lattice-basis fans}{equation.17.83}{}}
\newlabel{iv:k73:eq:initial-variation@cref}{{[equation][83][17]17.83}{[1][546][]546}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.2}{{17.84}{546}{Scalar returns on lattice-basis fans}{equation.17.84}{}}
\newlabel{iv:k73:eq:P3K.73.2@cref}{{[equation][84][17]17.84}{[1][546][]546}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.3}{{17.85}{547}{Scalar returns on lattice-basis fans}{equation.17.85}{}}
\newlabel{iv:k73:eq:P3K.73.3@cref}{{[equation][85][17]17.85}{[1][546][]547}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.4}{{17.86}{547}{Scalar returns on lattice-basis fans}{equation.17.86}{}}
\newlabel{iv:k73:eq:P3K.73.4@cref}{{[equation][86][17]17.86}{[1][547][]547}{}{}{}}
\newlabel{iv:k73:part:shorter-endpoint}{{17.6}{547}{The shorter endpoint and its full parameter cover}{section*.293}{}}
\newlabel{iv:k73:part:shorter-endpoint@cref}{{[subsection][6][17]17.6}{[1][547][]547}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.5}{{17.87}{547}{The shorter endpoint and its full parameter cover}{equation.17.87}{}}
\newlabel{iv:k73:eq:P3K.73.5@cref}{{[equation][87][17]17.87}{[1][547][]547}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.6}{{17.88}{548}{The shorter endpoint and its full parameter cover}{equation.17.88}{}}
\newlabel{iv:k73:eq:P3K.73.6@cref}{{[equation][88][17]17.88}{[1][548][]548}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.7}{{17.89}{549}{The shorter endpoint and its full parameter cover}{equation.17.89}{}}
\newlabel{iv:k73:eq:P3K.73.7@cref}{{[equation][89][17]17.89}{[1][549][]549}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.8}{{17.90}{549}{The shorter endpoint and its full parameter cover}{equation.17.90}{}}
\newlabel{iv:k73:eq:P3K.73.8@cref}{{[equation][90][17]17.90}{[1][549][]549}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.9}{{17.91}{549}{The shorter endpoint and its full parameter cover}{equation.17.91}{}}
\newlabel{iv:k73:eq:P3K.73.9@cref}{{[equation][91][17]17.91}{[1][549][]549}{}{}{}}
\newlabel{iv:k73:part:fan-family}{{17.6}{549}{Full families on the canonical fan}{section*.295}{}}
\newlabel{iv:k73:part:fan-family@cref}{{[subsection][6][17]17.6}{[1][549][]549}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.10}{{17.92}{549}{Full families on the canonical fan}{equation.17.92}{}}
\newlabel{iv:k73:eq:P3K.73.10@cref}{{[equation][92][17]17.92}{[1][549][]549}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.11}{{17.93}{550}{Full families on the canonical fan}{equation.17.93}{}}
\newlabel{iv:k73:eq:P3K.73.11@cref}{{[equation][93][17]17.93}{[1][549][]550}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.12}{{17.94}{550}{Full families on the canonical fan}{equation.17.94}{}}
\newlabel{iv:k73:eq:P3K.73.12@cref}{{[equation][94][17]17.94}{[1][549][]550}{}{}{}}
\newlabel{iv:k73:part:ordinary-product}{{17.6}{551}{The ordinary product and both traces}{section*.297}{}}
\newlabel{iv:k73:part:ordinary-product@cref}{{[subsection][6][17]17.6}{[1][551][]551}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.13}{{17.95}{551}{The ordinary product and both traces}{equation.17.95}{}}
\newlabel{iv:k73:eq:P3K.73.13@cref}{{[equation][95][17]17.95}{[1][551][]551}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.14}{{17.96}{551}{The ordinary product and both traces}{equation.17.96}{}}
\newlabel{iv:k73:eq:P3K.73.14@cref}{{[equation][96][17]17.96}{[1][551][]551}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.15}{{17.97}{552}{The ordinary product and both traces}{equation.17.97}{}}
\newlabel{iv:k73:eq:P3K.73.15@cref}{{[equation][97][17]17.97}{[1][552][]552}{}{}{}}
\newlabel{iv:k73:part:target}{{17.6}{552}{The native increment and the unique target}{section*.299}{}}
\newlabel{iv:k73:part:target@cref}{{[subsection][6][17]17.6}{[1][552][]552}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.16}{{17.98}{552}{The native increment and the unique target}{equation.17.98}{}}
\newlabel{iv:k73:eq:P3K.73.16@cref}{{[equation][98][17]17.98}{[1][552][]552}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.17}{{17.99}{553}{The native increment and the unique target}{equation.17.99}{}}
\newlabel{iv:k73:eq:P3K.73.17@cref}{{[equation][99][17]17.99}{[1][553][]553}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.18}{{17.100}{553}{The native increment and the unique target}{equation.17.100}{}}
\newlabel{iv:k73:eq:P3K.73.18@cref}{{[equation][100][17]17.100}{[1][553][]553}{}{}{}}
\newlabel{iv:k73:eq:P3K.73.19}{{17.101}{554}{The native increment and the unique target}{equation.17.101}{}}
\newlabel{iv:k73:eq:P3K.73.19@cref}{{[equation][101][17]17.101}{[1][553][]554}{}{}{}}
\newlabel{iv:k73:part:arithmetic}{{17.6}{554}{Exact arithmetic and all twenty-eight classes}{section*.301}{}}
\newlabel{iv:k73:part:arithmetic@cref}{{[subsection][6][17]17.6}{[1][554][]554}{}{}{}}
\newlabel{iv:k73:part:witnesses}{{17.6}{554}{Exact arithmetic and all twenty-eight classes}{section*.302}{}}
\newlabel{iv:k73:part:witnesses@cref}{{[subsection][6][17]17.6}{[1][554][]554}{}{}{}}
\newlabel{iv:sec:k74-remainder}{{17.7}{555}{Covariance of scalar endpoints}{subsection.17.7}{}}
\newlabel{iv:sec:k74-remainder@cref}{{[subsection][7][17]17.7}{[1][555][]555}{}{}{}}
\newlabel{night:P3K.74}{{17.7}{555}{Covariance and values of scalar returns}{theorem.17.7}{}}
\newlabel{night:P3K.74@cref}{{[theorem][7][17]17.7}{[1][555][]555}{}{}{}}
\newlabel{iv:k74:eq:os49-values}{{17.102}{556}{Covariance and values of scalar returns}{equation.17.102}{}}
\newlabel{iv:k74:eq:os49-values@cref}{{[equation][102][17]17.102}{[1][556][]556}{}{}{}}
\newlabel{iv:k74:part:endpoints}{{{1}}{556}{Covariance of scalar endpoints}{section*.303}{}}
\newlabel{iv:k74:part:endpoints@cref}{{[enumi][1][]{1}}{[1][556][]556}{}{}{}}
\newlabel{iv:k74:eq:endpoint-square}{{17.103}{556}{Covariance of scalar endpoints}{equation.17.103}{}}
\newlabel{iv:k74:eq:endpoint-square@cref}{{[equation][103][17]17.103}{[1][556][]556}{}{}{}}
\newlabel{iv:k74:eq:torus-map}{{17.104}{556}{Covariance of scalar endpoints}{equation.17.104}{}}
\newlabel{iv:k74:eq:torus-map@cref}{{[equation][104][17]17.104}{[1][556][]556}{}{}{}}
\newlabel{iv:k74:part:divisor}{{{2}}{556}{Covariance of scalar endpoints}{section*.304}{}}
\newlabel{iv:k74:part:divisor@cref}{{[enumi][2][]{2}}{[1][556][]556}{}{}{}}
\newlabel{iv:k74:eq:divisor-map}{{17.105}{557}{Covariance of scalar endpoints}{equation.17.105}{}}
\newlabel{iv:k74:eq:divisor-map@cref}{{[equation][105][17]17.105}{[1][556][]557}{}{}{}}
\newlabel{iv:k74:eq:scalar-root}{{17.106}{557}{Covariance of scalar endpoints}{equation.17.106}{}}
\newlabel{iv:k74:eq:scalar-root@cref}{{[equation][106][17]17.106}{[1][557][]557}{}{}{}}
\newlabel{iv:k74:eq:annular-root}{{17.107}{557}{Covariance of scalar endpoints}{equation.17.107}{}}
\newlabel{iv:k74:eq:annular-root@cref}{{[equation][107][17]17.107}{[1][557][]557}{}{}{}}
\newlabel{iv:k74:part:root-line}{{{3}}{557}{Covariance of scalar endpoints}{section*.305}{}}
\newlabel{iv:k74:part:root-line@cref}{{[enumi][3][]{3}}{[1][557][]557}{}{}{}}
\newlabel{iv:k74:eq:cone-map}{{17.108}{557}{Covariance of scalar endpoints}{equation.17.108}{}}
\newlabel{iv:k74:eq:cone-map@cref}{{[equation][108][17]17.108}{[1][557][]557}{}{}{}}
\newlabel{iv:k74:eq:root-line}{{17.109}{557}{Covariance of scalar endpoints}{equation.17.109}{}}
\newlabel{iv:k74:eq:root-line@cref}{{[equation][109][17]17.109}{[1][557][]557}{}{}{}}
\newlabel{iv:k74:part:cap-data}{{{4}}{558}{Covariance of scalar endpoints}{section*.306}{}}
\newlabel{iv:k74:part:cap-data@cref}{{[enumi][4][]{4}}{[1][558][]558}{}{}{}}
\newlabel{iv:k74:eq:global-scalar}{{17.110}{558}{Covariance of scalar endpoints}{equation.17.110}{}}
\newlabel{iv:k74:eq:global-scalar@cref}{{[equation][110][17]17.110}{[1][558][]558}{}{}{}}
\newlabel{iv:k74:eq:winding}{{17.111}{558}{Covariance of scalar endpoints}{equation.17.111}{}}
\newlabel{iv:k74:eq:winding@cref}{{[equation][111][17]17.111}{[1][558][]558}{}{}{}}
\newlabel{iv:k74:part:sites}{{{5}}{558}{Covariance of scalar endpoints}{section*.307}{}}
\newlabel{iv:k74:part:sites@cref}{{[enumi][5][]{5}}{[1][558][]558}{}{}{}}
\newlabel{iv:k74:eq:site-map}{{17.112}{558}{Covariance of scalar endpoints}{equation.17.112}{}}
\newlabel{iv:k74:eq:site-map@cref}{{[equation][112][17]17.112}{[1][558][]558}{}{}{}}
\newlabel{iv:k74:eq:site-ratio}{{17.113}{559}{Covariance of scalar endpoints}{equation.17.113}{}}
\newlabel{iv:k74:eq:site-ratio@cref}{{[equation][113][17]17.113}{[1][558][]559}{}{}{}}
\newlabel{iv:k74:eq:site-square}{{17.114}{559}{Covariance of scalar endpoints}{equation.17.114}{}}
\newlabel{iv:k74:eq:site-square@cref}{{[equation][114][17]17.114}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:part:os49}{{{6}}{559}{Covariance of scalar endpoints}{section*.308}{}}
\newlabel{iv:k74:part:os49@cref}{{[enumi][6][]{6}}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:eq:component-periods}{{17.115}{559}{Covariance of scalar endpoints}{equation.17.115}{}}
\newlabel{iv:k74:eq:component-periods@cref}{{[equation][115][17]17.115}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:eq:component-winding}{{17.116}{559}{Covariance of scalar endpoints}{equation.17.116}{}}
\newlabel{iv:k74:eq:component-winding@cref}{{[equation][116][17]17.116}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:eq:os49-source}{{17.117}{559}{Covariance of scalar endpoints}{equation.17.117}{}}
\newlabel{iv:k74:eq:os49-source@cref}{{[equation][117][17]17.117}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:eq:os49-closing}{{17.118}{559}{Covariance of scalar endpoints}{equation.17.118}{}}
\newlabel{iv:k74:eq:os49-closing@cref}{{[equation][118][17]17.118}{[1][559][]559}{}{}{}}
\newlabel{iv:k74:eq:os49-period-basis}{{17.119}{560}{Covariance of scalar endpoints}{equation.17.119}{}}
\newlabel{iv:k74:eq:os49-period-basis@cref}{{[equation][119][17]17.119}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:eq:os49-flop}{{17.120}{560}{Covariance of scalar endpoints}{equation.17.120}{}}
\newlabel{iv:k74:eq:os49-flop@cref}{{[equation][120][17]17.120}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:part:examples}{{{7}}{560}{Covariance of scalar endpoints}{section*.309}{}}
\newlabel{iv:k74:part:examples@cref}{{[enumi][7][]{7}}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:eq:vertical-value}{{17.121}{560}{Covariance of scalar endpoints}{equation.17.121}{}}
\newlabel{iv:k74:eq:vertical-value@cref}{{[equation][121][17]17.121}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:part:lr}{{{8}}{560}{Covariance of scalar endpoints}{section*.310}{}}
\newlabel{iv:k74:part:lr@cref}{{[enumi][8][]{8}}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:eq:lr-source}{{17.122}{560}{Covariance of scalar endpoints}{equation.17.122}{}}
\newlabel{iv:k74:eq:lr-source@cref}{{[equation][122][17]17.122}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:eq:lr-source-map}{{17.123}{560}{Covariance of scalar endpoints}{equation.17.123}{}}
\newlabel{iv:k74:eq:lr-source-map@cref}{{[equation][123][17]17.123}{[1][560][]560}{}{}{}}
\newlabel{iv:k74:eq:lr-endpoint}{{17.124}{561}{Covariance of scalar endpoints}{equation.17.124}{}}
\newlabel{iv:k74:eq:lr-endpoint@cref}{{[equation][124][17]17.124}{[1][561][]561}{}{}{}}
\newlabel{iv:sec:k76}{{18.1}{561}{Vertical fans for a component linearization}{subsection.18.1}{}}
\newlabel{iv:sec:k76@cref}{{[subsection][1][18]18.1}{[1][561][]561}{}{}{}}
\newlabel{night:P3K.76}{{18.1}{561}{Vertical returns with an \(I_2\)-component linearization}{theorem.18.1}{}}
\newlabel{night:P3K.76@cref}{{[theorem][1][18]18.1}{[1][561][]561}{}{}{}}
\newlabel{iv:k76:eq:BW.14}{{18.1}{561}{Vertical returns with an \(I_2\)-component linearization}{equation.18.1}{}}
\newlabel{iv:k76:eq:BW.14@cref}{{[equation][1][18]18.1}{[1][561][]561}{}{}{}}
\newlabel{iv:k76:part:relative-line}{{18.1}{562}{The relative line and its boundary map}{section*.312}{}}
\newlabel{iv:k76:part:relative-line@cref}{{[subsection][1][18]18.1}{[1][562][]562}{}{}{}}
\newlabel{iv:k76:eq:BW.1}{{18.2}{562}{The relative line and its boundary map}{equation.18.2}{}}
\newlabel{iv:k76:eq:BW.1@cref}{{[equation][2][18]18.2}{[1][562][]562}{}{}{}}
\newlabel{iv:k76:eq:BW.2}{{18.3}{562}{The relative line and its boundary map}{equation.18.3}{}}
\newlabel{iv:k76:eq:BW.2@cref}{{[equation][3][18]18.3}{[1][562][]562}{}{}{}}
\newlabel{iv:k76:eq:BW.3}{{18.4}{562}{The relative line and its boundary map}{equation.18.4}{}}
\newlabel{iv:k76:eq:BW.3@cref}{{[equation][4][18]18.4}{[1][562][]562}{}{}{}}
\newlabel{iv:k76:eq:BW.4}{{18.5}{563}{The relative line and its boundary map}{equation.18.5}{}}
\newlabel{iv:k76:eq:BW.4@cref}{{[equation][5][18]18.5}{[1][562][]563}{}{}{}}
\newlabel{iv:k76:part:local-pairing}{{18.1}{563}{The local relative pairing}{section*.314}{}}
\newlabel{iv:k76:part:local-pairing@cref}{{[subsection][1][18]18.1}{[1][563][]563}{}{}{}}
\newlabel{iv:k76:eq:BW.5}{{18.6}{563}{The local relative pairing}{equation.18.6}{}}
\newlabel{iv:k76:eq:BW.5@cref}{{[equation][6][18]18.6}{[1][563][]563}{}{}{}}
\newlabel{iv:k76:eq:BW.5a}{{18.7}{563}{The local relative pairing}{equation.18.7}{}}
\newlabel{iv:k76:eq:BW.5a@cref}{{[equation][7][18]18.7}{[1][563][]563}{}{}{}}
\newlabel{iv:k76:eq:BW.6}{{18.8}{564}{The local relative pairing}{equation.18.8}{}}
\newlabel{iv:k76:eq:BW.6@cref}{{[equation][8][18]18.8}{[1][563][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.7}{{18.9}{564}{The local relative pairing}{equation.18.9}{}}
\newlabel{iv:k76:eq:BW.7@cref}{{[equation][9][18]18.9}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.8}{{18.10}{564}{The local relative pairing}{equation.18.10}{}}
\newlabel{iv:k76:eq:BW.8@cref}{{[equation][10][18]18.10}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:part:shear}{{18.1}{564}{The shear and characteristic integrals}{section*.316}{}}
\newlabel{iv:k76:part:shear@cref}{{[subsection][1][18]18.1}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.9}{{18.11}{564}{The shear and characteristic integrals}{equation.18.11}{}}
\newlabel{iv:k76:eq:BW.9@cref}{{[equation][11][18]18.11}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.10}{{18.12}{564}{The shear and characteristic integrals}{equation.18.12}{}}
\newlabel{iv:k76:eq:BW.10@cref}{{[equation][12][18]18.12}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.11}{{18.13}{564}{The shear and characteristic integrals}{equation.18.13}{}}
\newlabel{iv:k76:eq:BW.11@cref}{{[equation][13][18]18.13}{[1][564][]564}{}{}{}}
\newlabel{iv:k76:eq:BW.12}{{18.14}{565}{The shear and characteristic integrals}{equation.18.14}{}}
\newlabel{iv:k76:eq:BW.12@cref}{{[equation][14][18]18.14}{[1][564][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.13}{{18.15}{565}{The shear and characteristic integrals}{equation.18.15}{}}
\newlabel{iv:k76:eq:BW.13@cref}{{[equation][15][18]18.15}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:part:positive-fan}{{18.1}{565}{The positive fan and the global integer pair}{section*.318}{}}
\newlabel{iv:k76:part:positive-fan@cref}{{[subsection][1][18]18.1}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.15}{{18.16}{565}{The positive fan and the global integer pair}{equation.18.16}{}}
\newlabel{iv:k76:eq:BW.15@cref}{{[equation][16][18]18.16}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.16}{{18.17}{565}{The positive fan and the global integer pair}{equation.18.17}{}}
\newlabel{iv:k76:eq:BW.16@cref}{{[equation][17][18]18.17}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.17}{{18.18}{565}{The positive fan and the global integer pair}{equation.18.18}{}}
\newlabel{iv:k76:eq:BW.17@cref}{{[equation][18][18]18.18}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.18}{{18.19}{565}{The positive fan and the global integer pair}{equation.18.19}{}}
\newlabel{iv:k76:eq:BW.18@cref}{{[equation][19][18]18.19}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.19}{{18.20}{565}{The positive fan and the global integer pair}{equation.18.20}{}}
\newlabel{iv:k76:eq:BW.19@cref}{{[equation][20][18]18.20}{[1][565][]565}{}{}{}}
\newlabel{iv:k76:eq:BW.20}{{18.21}{566}{The positive fan and the global integer pair}{equation.18.21}{}}
\newlabel{iv:k76:eq:BW.20@cref}{{[equation][21][18]18.21}{[1][565][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.21}{{18.22}{566}{The positive fan and the global integer pair}{equation.18.22}{}}
\newlabel{iv:k76:eq:BW.21@cref}{{[equation][22][18]18.22}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.22}{{18.23}{566}{The positive fan and the global integer pair}{equation.18.23}{}}
\newlabel{iv:k76:eq:BW.22@cref}{{[equation][23][18]18.23}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.23}{{18.24}{566}{The positive fan and the global integer pair}{equation.18.24}{}}
\newlabel{iv:k76:eq:BW.23@cref}{{[equation][24][18]18.24}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:part:shorter-loop}{{18.1}{566}{The shorter endpoint and its three seams}{section*.320}{}}
\newlabel{iv:k76:part:shorter-loop@cref}{{[subsection][1][18]18.1}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.24}{{18.25}{566}{The shorter endpoint and its three seams}{equation.18.25}{}}
\newlabel{iv:k76:eq:BW.24@cref}{{[equation][25][18]18.25}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.25}{{18.26}{566}{The shorter endpoint and its three seams}{equation.18.26}{}}
\newlabel{iv:k76:eq:BW.25@cref}{{[equation][26][18]18.26}{[1][566][]566}{}{}{}}
\newlabel{iv:k76:eq:BW.26}{{18.27}{567}{The shorter endpoint and its three seams}{equation.18.27}{}}
\newlabel{iv:k76:eq:BW.26@cref}{{[equation][27][18]18.27}{[1][566][]567}{}{}{}}
\newlabel{iv:k76:eq:BW.27}{{18.28}{567}{The shorter endpoint and its three seams}{equation.18.28}{}}
\newlabel{iv:k76:eq:BW.27@cref}{{[equation][28][18]18.28}{[1][566][]567}{}{}{}}
\newlabel{iv:k76:eq:BW.28}{{18.29}{567}{The shorter endpoint and its three seams}{equation.18.29}{}}
\newlabel{iv:k76:eq:BW.28@cref}{{[equation][29][18]18.29}{[1][567][]567}{}{}{}}
\newlabel{iv:k76:eq:BW.29}{{18.30}{567}{The shorter endpoint and its three seams}{equation.18.30}{}}
\newlabel{iv:k76:eq:BW.29@cref}{{[equation][30][18]18.30}{[1][567][]567}{}{}{}}
\newlabel{iv:k76:part:double}{{18.1}{567}{The ordinary double and its full seed}{section*.322}{}}
\newlabel{iv:k76:part:double@cref}{{[subsection][1][18]18.1}{[1][567][]567}{}{}{}}
\newlabel{iv:k76:eq:BW.30}{{18.31}{568}{The ordinary double and its full seed}{equation.18.31}{}}
\newlabel{iv:k76:eq:BW.30@cref}{{[equation][31][18]18.31}{[1][567][]568}{}{}{}}
\newlabel{iv:sec:k77}{{18.2}{568}{Returns for lattice-basis fans}{subsection.18.2}{}}
\newlabel{iv:sec:k77@cref}{{[subsection][2][18]18.2}{[1][568][]568}{}{}{}}
\newlabel{night:P3K.77}{{18.2}{568}{Return algorithm and image for lattice-basis fans}{theorem.18.2}{}}
\newlabel{night:P3K.77@cref}{{[theorem][2][18]18.2}{[1][568][]568}{}{}{}}
\newlabel{iv:k77:eq:OF.1}{{18.32}{568}{Return algorithm and image for lattice-basis fans}{equation.18.32}{}}
\newlabel{iv:k77:eq:OF.1@cref}{{[equation][32][18]18.32}{[1][568][]568}{}{}{}}
\newlabel{iv:k77:eq:OF.2}{{18.33}{568}{Return algorithm and image for lattice-basis fans}{equation.18.33}{}}
\newlabel{iv:k77:eq:OF.2@cref}{{[equation][33][18]18.33}{[1][568][]568}{}{}{}}
\newlabel{iv:k77:eq:OF.3}{{18.34}{568}{Return algorithm and image for lattice-basis fans}{equation.18.34}{}}
\newlabel{iv:k77:eq:OF.3@cref}{{[equation][34][18]18.34}{[1][568][]568}{}{}{}}
\newlabel{iv:k77:eq:OF.4}{{18.35}{569}{Return algorithm and image for lattice-basis fans}{equation.18.35}{}}
\newlabel{iv:k77:eq:OF.4@cref}{{[equation][35][18]18.35}{[1][568][]569}{}{}{}}
\newlabel{iv:k77:part:1}{{{1}}{569}{Returns for lattice-basis fans}{Item.970}{}}
\newlabel{iv:k77:part:1@cref}{{[enumi][1][]{1}}{[1][569][]569}{}{}{}}
\newlabel{iv:k77:eq:OF.5}{{18.36}{569}{Returns for lattice-basis fans}{equation.18.36}{}}
\newlabel{iv:k77:eq:OF.5@cref}{{[equation][36][18]18.36}{[1][569][]569}{}{}{}}
\newlabel{iv:k77:eq:OF.6}{{18.37}{569}{Returns for lattice-basis fans}{equation.18.37}{}}
\newlabel{iv:k77:eq:OF.6@cref}{{[equation][37][18]18.37}{[1][569][]569}{}{}{}}
\newlabel{iv:k77:eq:OF.7}{{18.38}{569}{Returns for lattice-basis fans}{equation.18.38}{}}
\newlabel{iv:k77:eq:OF.7@cref}{{[equation][38][18]18.38}{[1][569][]569}{}{}{}}
\newlabel{iv:k77:eq:OF.8}{{18.39}{569}{Returns for lattice-basis fans}{equation.18.39}{}}
\newlabel{iv:k77:eq:OF.8@cref}{{[equation][39][18]18.39}{[1][569][]569}{}{}{}}
\newlabel{iv:k77:eq:OF.9}{{18.40}{570}{Returns for lattice-basis fans}{equation.18.40}{}}
\newlabel{iv:k77:eq:OF.9@cref}{{[equation][40][18]18.40}{[1][569][]570}{}{}{}}
\newlabel{iv:k77:eq:OF.10}{{18.41}{570}{Returns for lattice-basis fans}{equation.18.41}{}}
\newlabel{iv:k77:eq:OF.10@cref}{{[equation][41][18]18.41}{[1][570][]570}{}{}{}}
\newlabel{iv:k77:eq:OF.11}{{18.42}{570}{Returns for lattice-basis fans}{equation.18.42}{}}
\newlabel{iv:k77:eq:OF.11@cref}{{[equation][42][18]18.42}{[1][570][]570}{}{}{}}
\newlabel{iv:k77:part:2}{{{2}}{570}{Returns for lattice-basis fans}{Item.971}{}}
\newlabel{iv:k77:part:2@cref}{{[enumi][2][]{2}}{[1][570][]570}{}{}{}}
\newlabel{iv:k77:eq:OF.12}{{18.43}{570}{Returns for lattice-basis fans}{equation.18.43}{}}
\newlabel{iv:k77:eq:OF.12@cref}{{[equation][43][18]18.43}{[1][570][]570}{}{}{}}
\newlabel{iv:k77:eq:OF.13}{{18.44}{571}{Returns for lattice-basis fans}{equation.18.44}{}}
\newlabel{iv:k77:eq:OF.13@cref}{{[equation][44][18]18.44}{[1][571][]571}{}{}{}}
\newlabel{iv:k77:eq:OF.14}{{18.45}{571}{Returns for lattice-basis fans}{equation.18.45}{}}
\newlabel{iv:k77:eq:OF.14@cref}{{[equation][45][18]18.45}{[1][571][]571}{}{}{}}
\newlabel{iv:k77:eq:OF.15}{{18.46}{572}{Returns for lattice-basis fans}{equation.18.46}{}}
\newlabel{iv:k77:eq:OF.15@cref}{{[equation][46][18]18.46}{[1][572][]572}{}{}{}}
\newlabel{iv:k77:part:3}{{{3}}{572}{Returns for lattice-basis fans}{Item.972}{}}
\newlabel{iv:k77:part:3@cref}{{[enumi][3][]{3}}{[1][572][]572}{}{}{}}
\newlabel{iv:k77:eq:OF.16}{{18.47}{572}{Returns for lattice-basis fans}{equation.18.47}{}}
\newlabel{iv:k77:eq:OF.16@cref}{{[equation][47][18]18.47}{[1][572][]572}{}{}{}}
\newlabel{iv:k77:eq:OF.17}{{18.48}{572}{Returns for lattice-basis fans}{equation.18.48}{}}
\newlabel{iv:k77:eq:OF.17@cref}{{[equation][48][18]18.48}{[1][572][]572}{}{}{}}
\newlabel{iv:k77:eq:OF.18}{{18.49}{572}{Returns for lattice-basis fans}{equation.18.49}{}}
\newlabel{iv:k77:eq:OF.18@cref}{{[equation][49][18]18.49}{[1][572][]572}{}{}{}}
\newlabel{iv:k77:eq:OF.19}{{18.50}{573}{Returns for lattice-basis fans}{equation.18.50}{}}
\newlabel{iv:k77:eq:OF.19@cref}{{[equation][50][18]18.50}{[1][572][]573}{}{}{}}
\newlabel{iv:k77:part:4}{{{4}}{573}{Returns for lattice-basis fans}{Item.973}{}}
\newlabel{iv:k77:part:4@cref}{{[enumi][4][]{4}}{[1][573][]573}{}{}{}}
\newlabel{iv:k77:eq:OF.20}{{18.51}{573}{Returns for lattice-basis fans}{equation.18.51}{}}
\newlabel{iv:k77:eq:OF.20@cref}{{[equation][51][18]18.51}{[1][573][]573}{}{}{}}
\newlabel{iv:k77:eq:OF.21}{{18.52}{573}{Returns for lattice-basis fans}{equation.18.52}{}}
\newlabel{iv:k77:eq:OF.21@cref}{{[equation][52][18]18.52}{[1][573][]573}{}{}{}}
\newlabel{iv:k77:part:5}{{{5}}{574}{Returns for lattice-basis fans}{Item.974}{}}
\newlabel{iv:k77:part:5@cref}{{[enumi][5][]{5}}{[1][573][]574}{}{}{}}
\newlabel{iv:k77:eq:OF.22}{{18.53}{574}{Returns for lattice-basis fans}{equation.18.53}{}}
\newlabel{iv:k77:eq:OF.22@cref}{{[equation][53][18]18.53}{[1][574][]574}{}{}{}}
\newlabel{iv:k77:eq:OF.23}{{18.54}{574}{Returns for lattice-basis fans}{equation.18.54}{}}
\newlabel{iv:k77:eq:OF.23@cref}{{[equation][54][18]18.54}{[1][574][]574}{}{}{}}
\newlabel{iv:sec:k78}{{18.3}{574}{Smooth-site clutches on the component source}{subsection.18.3}{}}
\newlabel{iv:sec:k78@cref}{{[subsection][3][18]18.3}{[1][574][]574}{}{}{}}
\newlabel{night:P3K.78}{{18.3}{574}{Smooth-site clutches and physical returns}{theorem.18.3}{}}
\newlabel{night:P3K.78@cref}{{[theorem][3][18]18.3}{[1][574][]574}{}{}{}}
\newlabel{iv:k78:eq:OCS.1}{{18.55}{575}{Smooth-site clutches and physical returns}{equation.18.55}{}}
\newlabel{iv:k78:eq:OCS.1@cref}{{[equation][55][18]18.55}{[1][574][]575}{}{}{}}
\newlabel{iv:k78:eq:OCS.2}{{18.56}{575}{Smooth-site clutches and physical returns}{equation.18.56}{}}
\newlabel{iv:k78:eq:OCS.2@cref}{{[equation][56][18]18.56}{[1][575][]575}{}{}{}}
\newlabel{iv:k78:part:1}{{18.3}{575}{The extending period sheaf}{section*.324}{}}
\newlabel{iv:k78:part:1@cref}{{[subsection][3][18]18.3}{[1][575][]575}{}{}{}}
\newlabel{iv:k78:eq:OCS.3}{{18.57}{575}{The extending period sheaf}{equation.18.57}{}}
\newlabel{iv:k78:eq:OCS.3@cref}{{[equation][57][18]18.57}{[1][575][]575}{}{}{}}
\newlabel{iv:k78:eq:OCS.4}{{18.58}{576}{The extending period sheaf}{equation.18.58}{}}
\newlabel{iv:k78:eq:OCS.4@cref}{{[equation][58][18]18.58}{[1][576][]576}{}{}{}}
\newlabel{iv:k78:eq:OCS.5}{{18.59}{576}{The extending period sheaf}{equation.18.59}{}}
\newlabel{iv:k78:eq:OCS.5@cref}{{[equation][59][18]18.59}{[1][576][]576}{}{}{}}
\newlabel{iv:k78:part:2}{{18.3}{576}{The integral root-groupoid complex}{section*.326}{}}
\newlabel{iv:k78:part:2@cref}{{[subsection][3][18]18.3}{[1][576][]576}{}{}{}}
\newlabel{iv:k78:eq:OCS.6}{{18.60}{577}{The integral root-groupoid complex}{equation.18.60}{}}
\newlabel{iv:k78:eq:OCS.6@cref}{{[equation][60][18]18.60}{[1][577][]577}{}{}{}}
\newlabel{iv:k78:eq:OCS.7}{{18.61}{577}{The integral root-groupoid complex}{equation.18.61}{}}
\newlabel{iv:k78:eq:OCS.7@cref}{{[equation][61][18]18.61}{[1][577][]577}{}{}{}}
\newlabel{iv:k78:eq:OCS.8}{{18.62}{577}{The integral root-groupoid complex}{equation.18.62}{}}
\newlabel{iv:k78:eq:OCS.8@cref}{{[equation][62][18]18.62}{[1][577][]577}{}{}{}}
\newlabel{iv:k78:eq:OCS.9}{{18.63}{577}{The integral root-groupoid complex}{equation.18.63}{}}
\newlabel{iv:k78:eq:OCS.9@cref}{{[equation][63][18]18.63}{[1][577][]577}{}{}{}}
\newlabel{iv:k78:eq:OCS.10}{{18.64}{577}{The integral root-groupoid complex}{equation.18.64}{}}
\newlabel{iv:k78:eq:OCS.10@cref}{{[equation][64][18]18.64}{[1][577][]577}{}{}{}}
\newlabel{iv:k78:eq:OCS.11}{{18.65}{578}{The integral root-groupoid complex}{equation.18.65}{}}
\newlabel{iv:k78:eq:OCS.11@cref}{{[equation][65][18]18.65}{[1][578][]578}{}{}{}}
\newlabel{iv:k78:eq:OCS.12}{{18.66}{578}{The integral root-groupoid complex}{equation.18.66}{}}
\newlabel{iv:k78:eq:OCS.12@cref}{{[equation][66][18]18.66}{[1][578][]578}{}{}{}}
\newlabel{iv:k78:eq:OCS.13}{{18.67}{578}{The integral root-groupoid complex}{equation.18.67}{}}
\newlabel{iv:k78:eq:OCS.13@cref}{{[equation][67][18]18.67}{[1][578][]578}{}{}{}}
\newlabel{iv:k78:part:3}{{18.3}{578}{Signed meridians and the integral cochain}{section*.328}{}}
\newlabel{iv:k78:part:3@cref}{{[subsection][3][18]18.3}{[1][578][]578}{}{}{}}
\newlabel{iv:k78:eq:OCS.14}{{18.68}{578}{Signed meridians and the integral cochain}{equation.18.68}{}}
\newlabel{iv:k78:eq:OCS.14@cref}{{[equation][68][18]18.68}{[1][578][]578}{}{}{}}
\newlabel{iv:k78:eq:OCS.15}{{18.69}{579}{Signed meridians and the integral cochain}{equation.18.69}{}}
\newlabel{iv:k78:eq:OCS.15@cref}{{[equation][69][18]18.69}{[1][578][]579}{}{}{}}
\newlabel{iv:k78:eq:OCS.16}{{18.70}{579}{Signed meridians and the integral cochain}{equation.18.70}{}}
\newlabel{iv:k78:eq:OCS.16@cref}{{[equation][70][18]18.70}{[1][579][]579}{}{}{}}
\newlabel{iv:k78:eq:OCS.17}{{18.71}{579}{Signed meridians and the integral cochain}{equation.18.71}{}}
\newlabel{iv:k78:eq:OCS.17@cref}{{[equation][71][18]18.71}{[1][579][]579}{}{}{}}
\newlabel{iv:k78:eq:OCS.17a}{{18.72}{579}{Signed meridians and the integral cochain}{equation.18.72}{}}
\newlabel{iv:k78:eq:OCS.17a@cref}{{[equation][72][18]18.72}{[1][579][]579}{}{}{}}
\newlabel{iv:k78:part:4}{{18.3}{579}{Holomorphic family maps and closing arrows}{section*.330}{}}
\newlabel{iv:k78:part:4@cref}{{[subsection][3][18]18.3}{[1][579][]579}{}{}{}}
\newlabel{iv:k78:eq:OCS.18}{{18.73}{580}{Holomorphic family maps and closing arrows}{equation.18.73}{}}
\newlabel{iv:k78:eq:OCS.18@cref}{{[equation][73][18]18.73}{[1][580][]580}{}{}{}}
\newlabel{iv:k78:eq:OCS.18a}{{18.74}{580}{Holomorphic family maps and closing arrows}{equation.18.74}{}}
\newlabel{iv:k78:eq:OCS.18a@cref}{{[equation][74][18]18.74}{[1][580][]580}{}{}{}}
\newlabel{iv:k78:eq:OCS.18b}{{18.75}{581}{Holomorphic family maps and closing arrows}{equation.18.75}{}}
\newlabel{iv:k78:eq:OCS.18b@cref}{{[equation][75][18]18.75}{[1][581][]581}{}{}{}}
\newlabel{iv:k78:eq:OCS.19}{{18.76}{581}{Holomorphic family maps and closing arrows}{equation.18.76}{}}
\newlabel{iv:k78:eq:OCS.19@cref}{{[equation][76][18]18.76}{[1][581][]581}{}{}{}}
\newlabel{iv:k78:eq:OCS.19a}{{18.77}{581}{Holomorphic family maps and closing arrows}{equation.18.77}{}}
\newlabel{iv:k78:eq:OCS.19a@cref}{{[equation][77][18]18.77}{[1][581][]581}{}{}{}}
\newlabel{iv:k78:eq:OCS.19b}{{18.78}{581}{Holomorphic family maps and closing arrows}{equation.18.78}{}}
\newlabel{iv:k78:eq:OCS.19b@cref}{{[equation][78][18]18.78}{[1][581][]581}{}{}{}}
\newlabel{iv:k78:eq:OCS.19c}{{18.79}{582}{Holomorphic family maps and closing arrows}{equation.18.79}{}}
\newlabel{iv:k78:eq:OCS.19c@cref}{{[equation][79][18]18.79}{[1][582][]582}{}{}{}}
\newlabel{iv:k78:eq:OCS.19d}{{18.80}{582}{Holomorphic family maps and closing arrows}{equation.18.80}{}}
\newlabel{iv:k78:eq:OCS.19d@cref}{{[equation][80][18]18.80}{[1][582][]582}{}{}{}}
\newlabel{iv:k78:part:5}{{18.3}{583}{Topology}{section*.332}{}}
\newlabel{iv:k78:part:5@cref}{{[subsection][3][18]18.3}{[1][582][]583}{}{}{}}
\newlabel{iv:sec:k79}{{18.4}{583}{Automorphisms of the component family}{subsection.18.4}{}}
\newlabel{iv:sec:k79@cref}{{[subsection][4][18]18.4}{[1][583][]583}{}{}{}}
\newlabel{night:P3K.79}{{18.4}{583}{Holomorphic automorphisms and scalar winding}{theorem.18.4}{}}
\newlabel{night:P3K.79@cref}{{[theorem][4][18]18.4}{[1][583][]583}{}{}{}}
\newlabel{iv:k79:part:1}{{18.4}{583}{The intrinsic base and its marked values}{section*.334}{}}
\newlabel{iv:k79:part:1@cref}{{[subsection][4][18]18.4}{[1][583][]583}{}{}{}}
\newlabel{iv:k79:eq:FA.1}{{18.81}{583}{The intrinsic base and its marked values}{equation.18.81}{}}
\newlabel{iv:k79:eq:FA.1@cref}{{[equation][81][18]18.81}{[1][583][]583}{}{}{}}
\newlabel{iv:k79:eq:field-pullback}{{18.82}{584}{The intrinsic base and its marked values}{equation.18.82}{}}
\newlabel{iv:k79:eq:field-pullback@cref}{{[equation][82][18]18.82}{[1][584][]584}{}{}{}}
\newlabel{iv:k79:eq:FA.2}{{18.83}{584}{The intrinsic base and its marked values}{equation.18.83}{}}
\newlabel{iv:k79:eq:FA.2@cref}{{[equation][83][18]18.83}{[1][584][]584}{}{}{}}
\newlabel{iv:k79:part:2}{{18.4}{584}{The integral linear centralizer}{section*.336}{}}
\newlabel{iv:k79:part:2@cref}{{[subsection][4][18]18.4}{[1][584][]584}{}{}{}}
\newlabel{iv:k79:eq:FA.3}{{18.84}{584}{The integral linear centralizer}{equation.18.84}{}}
\newlabel{iv:k79:eq:FA.3@cref}{{[equation][84][18]18.84}{[1][584][]584}{}{}{}}
\newlabel{iv:k79:part:3}{{18.4}{584}{Local inversion and the affine obstruction}{section*.338}{}}
\newlabel{iv:k79:part:3@cref}{{[subsection][4][18]18.4}{[1][584][]584}{}{}{}}
\newlabel{iv:k79:eq:FA.4}{{18.85}{585}{Local inversion and the affine obstruction}{equation.18.85}{}}
\newlabel{iv:k79:eq:FA.4@cref}{{[equation][85][18]18.85}{[1][585][]585}{}{}{}}
\newlabel{iv:k79:eq:FA.5}{{18.86}{585}{Local inversion and the affine obstruction}{equation.18.86}{}}
\newlabel{iv:k79:eq:FA.5@cref}{{[equation][86][18]18.86}{[1][585][]585}{}{}{}}
\newlabel{iv:k79:eq:FA.6}{{18.87}{585}{Local inversion and the affine obstruction}{equation.18.87}{}}
\newlabel{iv:k79:eq:FA.6@cref}{{[equation][87][18]18.87}{[1][585][]585}{}{}{}}
\newlabel{iv:k79:eq:FA.7}{{18.88}{585}{Local inversion and the affine obstruction}{equation.18.88}{}}
\newlabel{iv:k79:eq:FA.7@cref}{{[equation][88][18]18.88}{[1][585][]585}{}{}{}}
\newlabel{iv:k79:eq:FA.8}{{18.89}{586}{Local inversion and the affine obstruction}{equation.18.89}{}}
\newlabel{iv:k79:eq:FA.8@cref}{{[equation][89][18]18.89}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:eq:FA.9}{{18.90}{586}{Local inversion and the affine obstruction}{equation.18.90}{}}
\newlabel{iv:k79:eq:FA.9@cref}{{[equation][90][18]18.90}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:eq:FA.10}{{18.91}{586}{Local inversion and the affine obstruction}{equation.18.91}{}}
\newlabel{iv:k79:eq:FA.10@cref}{{[equation][91][18]18.91}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:part:4}{{18.4}{586}{The automorphism group and endpoint ratios}{section*.340}{}}
\newlabel{iv:k79:part:4@cref}{{[subsection][4][18]18.4}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:eq:FA.11}{{18.92}{586}{The automorphism group and endpoint ratios}{equation.18.92}{}}
\newlabel{iv:k79:eq:FA.11@cref}{{[equation][92][18]18.92}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:part:5}{{18.4}{586}{Scalar winding and the canonical endpoints}{section*.342}{}}
\newlabel{iv:k79:part:5@cref}{{[subsection][4][18]18.4}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:eq:FA.12}{{18.93}{586}{Scalar winding and the canonical endpoints}{equation.18.93}{}}
\newlabel{iv:k79:eq:FA.12@cref}{{[equation][93][18]18.93}{[1][586][]586}{}{}{}}
\newlabel{iv:k79:eq:FA.13}{{18.94}{587}{Scalar winding and the canonical endpoints}{equation.18.94}{}}
\newlabel{iv:k79:eq:FA.13@cref}{{[equation][94][18]18.94}{[1][586][]587}{}{}{}}
\newlabel{iv:k79:eq:FA.14}{{18.95}{587}{Scalar winding and the canonical endpoints}{equation.18.95}{}}
\newlabel{iv:k79:eq:FA.14@cref}{{[equation][95][18]18.95}{[1][587][]587}{}{}{}}
\newlabel{iv:k79:eq:FA.15}{{18.96}{587}{Scalar winding and the canonical endpoints}{equation.18.96}{}}
\newlabel{iv:k79:eq:FA.15@cref}{{[equation][96][18]18.96}{[1][587][]587}{}{}{}}
\newlabel{iv:sec:source-zero-remainder}{{18.5}{587}{Source-zero families and their returns}{subsection.18.5}{}}
\newlabel{iv:sec:source-zero-remainder@cref}{{[subsection][5][18]18.5}{[1][587][]587}{}{}{}}
\newlabel{night:P3K.80}{{18.5}{587}{Reduced-branch source-zero return}{theorem.18.5}{}}
\newlabel{night:P3K.80@cref}{{[theorem][5][18]18.5}{[1][587][]587}{}{}{}}
\newlabel{iv:eq:K80:RA1}{{18.97}{588}{Reduced-branch source-zero return}{equation.18.97}{}}
\newlabel{iv:eq:K80:RA1@cref}{{[equation][97][18]18.97}{[1][588][]588}{}{}{}}
\newlabel{iv:proof:K80:source}{{{{\textup  {(1)}}}}{588}{Source-zero families and their returns}{Item.975}{}}
\newlabel{iv:proof:K80:source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][588][]588}{}{}{}}
\newlabel{iv:eq:K80:SZ7}{{18.98}{588}{Source-zero families and their returns}{equation.18.98}{}}
\newlabel{iv:eq:K80:SZ7@cref}{{[equation][98][18]18.98}{[1][588][]588}{}{}{}}
\newlabel{iv:eq:K80:SZ14}{{18.99}{588}{Source-zero families and their returns}{equation.18.99}{}}
\newlabel{iv:eq:K80:SZ14@cref}{{[equation][99][18]18.99}{[1][588][]588}{}{}{}}
\newlabel{iv:eq:K80:SZ15}{{18.100}{589}{Source-zero families and their returns}{equation.18.100}{}}
\newlabel{iv:eq:K80:SZ15@cref}{{[equation][100][18]18.100}{[1][589][]589}{}{}{}}
\newlabel{iv:eq:K80:SZ16}{{18.101}{589}{Source-zero families and their returns}{equation.18.101}{}}
\newlabel{iv:eq:K80:SZ16@cref}{{[equation][101][18]18.101}{[1][589][]589}{}{}{}}
\newlabel{iv:eq:K80:SZ17}{{18.102}{589}{Source-zero families and their returns}{equation.18.102}{}}
\newlabel{iv:eq:K80:SZ17@cref}{{[equation][102][18]18.102}{[1][589][]589}{}{}{}}
\newlabel{iv:eq:K80:SZ18}{{18.103}{589}{Source-zero families and their returns}{equation.18.103}{}}
\newlabel{iv:eq:K80:SZ18@cref}{{[equation][103][18]18.103}{[1][589][]589}{}{}{}}
\newlabel{iv:eq:K80:SZ19}{{18.104}{589}{Source-zero families and their returns}{equation.18.104}{}}
\newlabel{iv:eq:K80:SZ19@cref}{{[equation][104][18]18.104}{[1][589][]589}{}{}{}}
\newlabel{iv:proof:K80:two-node}{{{{\textup  {(2)}}}}{590}{Source-zero families and their returns}{Item.976}{}}
\newlabel{iv:proof:K80:two-node@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][589][]590}{}{}{}}
\newlabel{iv:eq:K80:SZ20}{{18.105}{590}{Source-zero families and their returns}{equation.18.105}{}}
\newlabel{iv:eq:K80:SZ20@cref}{{[equation][105][18]18.105}{[1][590][]590}{}{}{}}
\newlabel{iv:eq:K80:SZ21}{{18.106}{590}{Source-zero families and their returns}{equation.18.106}{}}
\newlabel{iv:eq:K80:SZ21@cref}{{[equation][106][18]18.106}{[1][590][]590}{}{}{}}
\newlabel{iv:eq:K80:EA42}{{18.107}{590}{Source-zero families and their returns}{equation.18.107}{}}
\newlabel{iv:eq:K80:EA42@cref}{{[equation][107][18]18.107}{[1][590][]590}{}{}{}}
\newlabel{iv:eq:K80:EA43}{{18.108}{590}{Source-zero families and their returns}{equation.18.108}{}}
\newlabel{iv:eq:K80:EA43@cref}{{[equation][108][18]18.108}{[1][590][]590}{}{}{}}
\newlabel{iv:eq:K80:EA44}{{18.109}{591}{Source-zero families and their returns}{equation.18.109}{}}
\newlabel{iv:eq:K80:EA44@cref}{{[equation][109][18]18.109}{[1][591][]591}{}{}{}}
\newlabel{iv:eq:K80:EA45}{{18.110}{591}{Source-zero families and their returns}{equation.18.110}{}}
\newlabel{iv:eq:K80:EA45@cref}{{[equation][110][18]18.110}{[1][591][]591}{}{}{}}
\newlabel{iv:eq:K80:EA46}{{18.111}{591}{Source-zero families and their returns}{equation.18.111}{}}
\newlabel{iv:eq:K80:EA46@cref}{{[equation][111][18]18.111}{[1][591][]591}{}{}{}}
\newlabel{iv:proof:K80:tate}{{{{\textup  {(3)}}}}{591}{Source-zero families and their returns}{Item.977}{}}
\newlabel{iv:proof:K80:tate@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][591][]591}{}{}{}}
\newlabel{iv:eq:K80:SZ39}{{18.112}{591}{Source-zero families and their returns}{equation.18.112}{}}
\newlabel{iv:eq:K80:SZ39@cref}{{[equation][112][18]18.112}{[1][591][]591}{}{}{}}
\newlabel{iv:eq:K80:SZ40}{{18.113}{592}{Source-zero families and their returns}{equation.18.113}{}}
\newlabel{iv:eq:K80:SZ40@cref}{{[equation][113][18]18.113}{[1][591][]592}{}{}{}}
\newlabel{iv:eq:K80:TL1}{{18.114}{592}{Source-zero families and their returns}{equation.18.114}{}}
\newlabel{iv:eq:K80:TL1@cref}{{[equation][114][18]18.114}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:SZ41}{{18.115}{592}{Source-zero families and their returns}{equation.18.115}{}}
\newlabel{iv:eq:K80:SZ41@cref}{{[equation][115][18]18.115}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:SZ42}{{18.116}{592}{Source-zero families and their returns}{equation.18.116}{}}
\newlabel{iv:eq:K80:SZ42@cref}{{[equation][116][18]18.116}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:SZ43}{{18.117}{592}{Source-zero families and their returns}{equation.18.117}{}}
\newlabel{iv:eq:K80:SZ43@cref}{{[equation][117][18]18.117}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:SZ44}{{18.118}{592}{Source-zero families and their returns}{equation.18.118}{}}
\newlabel{iv:eq:K80:SZ44@cref}{{[equation][118][18]18.118}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:TL2}{{18.119}{592}{Source-zero families and their returns}{equation.18.119}{}}
\newlabel{iv:eq:K80:TL2@cref}{{[equation][119][18]18.119}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:TL3}{{18.120}{592}{Source-zero families and their returns}{equation.18.120}{}}
\newlabel{iv:eq:K80:TL3@cref}{{[equation][120][18]18.120}{[1][592][]592}{}{}{}}
\newlabel{iv:eq:K80:TL4}{{18.121}{593}{Source-zero families and their returns}{equation.18.121}{}}
\newlabel{iv:eq:K80:TL4@cref}{{[equation][121][18]18.121}{[1][592][]593}{}{}{}}
\newlabel{iv:eq:K80:TL5}{{18.122}{593}{Source-zero families and their returns}{equation.18.122}{}}
\newlabel{iv:eq:K80:TL5@cref}{{[equation][122][18]18.122}{[1][592][]593}{}{}{}}
\newlabel{iv:eq:K80:TL6}{{18.123}{593}{Source-zero families and their returns}{equation.18.123}{}}
\newlabel{iv:eq:K80:TL6@cref}{{[equation][123][18]18.123}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL7}{{18.124}{593}{Source-zero families and their returns}{equation.18.124}{}}
\newlabel{iv:eq:K80:TL7@cref}{{[equation][124][18]18.124}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL8}{{18.125}{593}{Source-zero families and their returns}{equation.18.125}{}}
\newlabel{iv:eq:K80:TL8@cref}{{[equation][125][18]18.125}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL9}{{18.126}{593}{Source-zero families and their returns}{equation.18.126}{}}
\newlabel{iv:eq:K80:TL9@cref}{{[equation][126][18]18.126}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL10}{{18.127}{593}{Source-zero families and their returns}{equation.18.127}{}}
\newlabel{iv:eq:K80:TL10@cref}{{[equation][127][18]18.127}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL11}{{18.128}{593}{Source-zero families and their returns}{equation.18.128}{}}
\newlabel{iv:eq:K80:TL11@cref}{{[equation][128][18]18.128}{[1][593][]593}{}{}{}}
\newlabel{iv:eq:K80:TL12}{{18.129}{593}{Source-zero families and their returns}{equation.18.129}{}}
\newlabel{iv:eq:K80:TL12@cref}{{[equation][129][18]18.129}{[1][593][]593}{}{}{}}
\newlabel{iv:proof:K80:fan}{{{{\textup  {(4)}}}}{594}{Source-zero families and their returns}{Item.978}{}}
\newlabel{iv:proof:K80:fan@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][593][]594}{}{}{}}
\newlabel{iv:eq:K80:TL13}{{18.130}{594}{Source-zero families and their returns}{equation.18.130}{}}
\newlabel{iv:eq:K80:TL13@cref}{{[equation][130][18]18.130}{[1][594][]594}{}{}{}}
\newlabel{iv:proof:K80:horizontal}{{{{\textup  {(5)}}}}{594}{Source-zero families and their returns}{Item.979}{}}
\newlabel{iv:proof:K80:horizontal@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][594][]594}{}{}{}}
\newlabel{iv:proof:K80:root}{{{{\textup  {(6)}}}}{595}{Source-zero families and their returns}{Item.980}{}}
\newlabel{iv:proof:K80:root@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][594][]595}{}{}{}}
\newlabel{iv:eq:K80:root-source}{{18.131}{595}{Source-zero families and their returns}{equation.18.131}{}}
\newlabel{iv:eq:K80:root-source@cref}{{[equation][131][18]18.131}{[1][594][]595}{}{}{}}
\newlabel{iv:eq:K80:root-divisors}{{18.132}{595}{Source-zero families and their returns}{equation.18.132}{}}
\newlabel{iv:eq:K80:root-divisors@cref}{{[equation][132][18]18.132}{[1][595][]595}{}{}{}}
\newlabel{iv:eq:K80:root-cartier}{{18.133}{596}{Source-zero families and their returns}{equation.18.133}{}}
\newlabel{iv:eq:K80:root-cartier@cref}{{[equation][133][18]18.133}{[1][596][]596}{}{}{}}
\newlabel{iv:eq:K80:root-primitive}{{18.134}{596}{Source-zero families and their returns}{equation.18.134}{}}
\newlabel{iv:eq:K80:root-primitive@cref}{{[equation][134][18]18.134}{[1][596][]596}{}{}{}}
\newlabel{iv:eq:K80:root-norm}{{18.135}{597}{Source-zero families and their returns}{equation.18.135}{}}
\newlabel{iv:eq:K80:root-norm@cref}{{[equation][135][18]18.135}{[1][596][]597}{}{}{}}
\newlabel{iv:eq:K80:root-square}{{18.136}{597}{Source-zero families and their returns}{equation.18.136}{}}
\newlabel{iv:eq:K80:root-square@cref}{{[equation][136][18]18.136}{[1][597][]597}{}{}{}}
\newlabel{iv:proof:K80:scalar}{{{{\textup  {(7)}}}}{597}{Source-zero families and their returns}{Item.981}{}}
\newlabel{iv:proof:K80:scalar@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][597][]597}{}{}{}}
\newlabel{iv:eq:K80:RT17}{{18.137}{597}{Source-zero families and their returns}{equation.18.137}{}}
\newlabel{iv:eq:K80:RT17@cref}{{[equation][137][18]18.137}{[1][597][]597}{}{}{}}
\newlabel{iv:eq:K80:EA25}{{18.138}{598}{Source-zero families and their returns}{equation.18.138}{}}
\newlabel{iv:eq:K80:EA25@cref}{{[equation][138][18]18.138}{[1][598][]598}{}{}{}}
\newlabel{iv:eq:K80:RT18}{{18.139}{598}{Source-zero families and their returns}{equation.18.139}{}}
\newlabel{iv:eq:K80:RT18@cref}{{[equation][139][18]18.139}{[1][598][]598}{}{}{}}
\newlabel{iv:eq:K80:EA24}{{18.140}{598}{Source-zero families and their returns}{equation.18.140}{}}
\newlabel{iv:eq:K80:EA24@cref}{{[equation][140][18]18.140}{[1][598][]598}{}{}{}}
\newlabel{iv:proof:K80:exterior}{{{{\textup  {(8)}}}}{598}{Source-zero families and their returns}{Item.982}{}}
\newlabel{iv:proof:K80:exterior@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][598][]598}{}{}{}}
\newlabel{iv:proof:K80:reset}{{{{\textup  {(9)}}}}{599}{Source-zero families and their returns}{Item.983}{}}
\newlabel{iv:proof:K80:reset@cref}{{[enumi][9][]{{\textup  {(9)}}}}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA18}{{18.141}{599}{Source-zero families and their returns}{equation.18.141}{}}
\newlabel{iv:eq:K80:EA18@cref}{{[equation][141][18]18.141}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA19}{{18.142}{599}{Source-zero families and their returns}{equation.18.142}{}}
\newlabel{iv:eq:K80:EA19@cref}{{[equation][142][18]18.142}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA20}{{18.143}{599}{Source-zero families and their returns}{equation.18.143}{}}
\newlabel{iv:eq:K80:EA20@cref}{{[equation][143][18]18.143}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA21}{{18.144}{599}{Source-zero families and their returns}{equation.18.144}{}}
\newlabel{iv:eq:K80:EA21@cref}{{[equation][144][18]18.144}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA22}{{18.145}{599}{Source-zero families and their returns}{equation.18.145}{}}
\newlabel{iv:eq:K80:EA22@cref}{{[equation][145][18]18.145}{[1][599][]599}{}{}{}}
\newlabel{iv:eq:K80:EA11}{{18.146}{600}{Source-zero families and their returns}{equation.18.146}{}}
\newlabel{iv:eq:K80:EA11@cref}{{[equation][146][18]18.146}{[1][599][]600}{}{}{}}
\newlabel{iv:eq:K80:EA23}{{18.147}{600}{Source-zero families and their returns}{equation.18.147}{}}
\newlabel{iv:eq:K80:EA23@cref}{{[equation][147][18]18.147}{[1][600][]600}{}{}{}}
\newlabel{iv:eq:K80:EA26}{{18.148}{600}{Source-zero families and their returns}{equation.18.148}{}}
\newlabel{iv:eq:K80:EA26@cref}{{[equation][148][18]18.148}{[1][600][]600}{}{}{}}
\newlabel{iv:proof:K80:metric}{{{{\textup  {(10)}}}}{601}{Source-zero families and their returns}{Item.984}{}}
\newlabel{iv:proof:K80:metric@cref}{{[enumi][10][]{{\textup  {(10)}}}}{[1][600][]601}{}{}{}}
\newlabel{iv:eq:K80:EA12}{{18.149}{601}{Source-zero families and their returns}{equation.18.149}{}}
\newlabel{iv:eq:K80:EA12@cref}{{[equation][149][18]18.149}{[1][600][]601}{}{}{}}
\newlabel{iv:eq:K80:EA13}{{18.150}{601}{Source-zero families and their returns}{equation.18.150}{}}
\newlabel{iv:eq:K80:EA13@cref}{{[equation][150][18]18.150}{[1][600][]601}{}{}{}}
\newlabel{iv:eq:K80:EA14}{{18.151}{601}{Source-zero families and their returns}{equation.18.151}{}}
\newlabel{iv:eq:K80:EA14@cref}{{[equation][151][18]18.151}{[1][601][]601}{}{}{}}
\newlabel{iv:eq:K80:EA15}{{18.152}{601}{Source-zero families and their returns}{equation.18.152}{}}
\newlabel{iv:eq:K80:EA15@cref}{{[equation][152][18]18.152}{[1][601][]601}{}{}{}}
\newlabel{iv:proof:K80:spin}{{{{\textup  {(11)}}}}{601}{Source-zero families and their returns}{Item.985}{}}
\newlabel{iv:proof:K80:spin@cref}{{[enumi][11][]{{\textup  {(11)}}}}{[1][601][]601}{}{}{}}
\newlabel{iv:eq:K80:EA27}{{18.153}{602}{Source-zero families and their returns}{equation.18.153}{}}
\newlabel{iv:eq:K80:EA27@cref}{{[equation][153][18]18.153}{[1][601][]602}{}{}{}}
\newlabel{iv:eq:K80:EA27a}{{18.154}{602}{Source-zero families and their returns}{equation.18.154}{}}
\newlabel{iv:eq:K80:EA27a@cref}{{[equation][154][18]18.154}{[1][602][]602}{}{}{}}
\newlabel{iv:eq:K80:EA28}{{18.155}{602}{Source-zero families and their returns}{equation.18.155}{}}
\newlabel{iv:eq:K80:EA28@cref}{{[equation][155][18]18.155}{[1][602][]602}{}{}{}}
\newlabel{iv:proof:K80:finite-faces}{{{{\textup  {(12)}}}}{602}{Source-zero families and their returns}{Item.986}{}}
\newlabel{iv:proof:K80:finite-faces@cref}{{[enumi][12][]{{\textup  {(12)}}}}{[1][602][]602}{}{}{}}
\newlabel{iv:eq:K80:EA31}{{18.156}{602}{Source-zero families and their returns}{equation.18.156}{}}
\newlabel{iv:eq:K80:EA31@cref}{{[equation][156][18]18.156}{[1][602][]602}{}{}{}}
\newlabel{iv:eq:K80:EA32}{{18.157}{603}{Source-zero families and their returns}{equation.18.157}{}}
\newlabel{iv:eq:K80:EA32@cref}{{[equation][157][18]18.157}{[1][603][]603}{}{}{}}
\newlabel{iv:eq:K80:EA33}{{18.158}{603}{Source-zero families and their returns}{equation.18.158}{}}
\newlabel{iv:eq:K80:EA33@cref}{{[equation][158][18]18.158}{[1][603][]603}{}{}{}}
\newlabel{iv:eq:K80:EA34}{{18.159}{603}{Source-zero families and their returns}{equation.18.159}{}}
\newlabel{iv:eq:K80:EA34@cref}{{[equation][159][18]18.159}{[1][603][]603}{}{}{}}
\newlabel{iv:eq:K80:EA35}{{18.160}{603}{Source-zero families and their returns}{equation.18.160}{}}
\newlabel{iv:eq:K80:EA35@cref}{{[equation][160][18]18.160}{[1][603][]603}{}{}{}}
\newlabel{iv:eq:K80:EA36}{{18.161}{603}{Source-zero families and their returns}{equation.18.161}{}}
\newlabel{iv:eq:K80:EA36@cref}{{[equation][161][18]18.161}{[1][603][]603}{}{}{}}
\newlabel{iv:eq:K80:EA37}{{18.162}{604}{Source-zero families and their returns}{equation.18.162}{}}
\newlabel{iv:eq:K80:EA37@cref}{{[equation][162][18]18.162}{[1][603][]604}{}{}{}}
\newlabel{iv:eq:K80:EA38}{{18.163}{604}{Source-zero families and their returns}{equation.18.163}{}}
\newlabel{iv:eq:K80:EA38@cref}{{[equation][163][18]18.163}{[1][603][]604}{}{}{}}
\newlabel{iv:eq:K80:EA39}{{18.164}{604}{Source-zero families and their returns}{equation.18.164}{}}
\newlabel{iv:eq:K80:EA39@cref}{{[equation][164][18]18.164}{[1][604][]604}{}{}{}}
\newlabel{iv:eq:K80:EA40}{{18.165}{604}{Source-zero families and their returns}{equation.18.165}{}}
\newlabel{iv:eq:K80:EA40@cref}{{[equation][165][18]18.165}{[1][604][]604}{}{}{}}
\newlabel{iv:eq:K80:EA41}{{18.166}{604}{Source-zero families and their returns}{equation.18.166}{}}
\newlabel{iv:eq:K80:EA41@cref}{{[equation][166][18]18.166}{[1][604][]604}{}{}{}}
\newlabel{iv:proof:K80:positive}{{{{\textup  {(13)}}}}{604}{Source-zero families and their returns}{Item.987}{}}
\newlabel{iv:proof:K80:positive@cref}{{[enumi][13][]{{\textup  {(13)}}}}{[1][604][]604}{}{}{}}
\newlabel{iv:eq:K80:EA16}{{18.167}{604}{Source-zero families and their returns}{equation.18.167}{}}
\newlabel{iv:eq:K80:EA16@cref}{{[equation][167][18]18.167}{[1][604][]604}{}{}{}}
\newlabel{iv:eq:K80:EA17}{{18.168}{604}{Source-zero families and their returns}{equation.18.168}{}}
\newlabel{iv:eq:K80:EA17@cref}{{[equation][168][18]18.168}{[1][604][]604}{}{}{}}
\newlabel{iv:eq:K80:RT19}{{18.169}{605}{Source-zero families and their returns}{equation.18.169}{}}
\newlabel{iv:eq:K80:RT19@cref}{{[equation][169][18]18.169}{[1][604][]605}{}{}{}}
\newlabel{iv:eq:K80:RT20}{{18.170}{605}{Source-zero families and their returns}{equation.18.170}{}}
\newlabel{iv:eq:K80:RT20@cref}{{[equation][170][18]18.170}{[1][605][]605}{}{}{}}
\newlabel{iv:eq:K80:RT21}{{18.171}{605}{Source-zero families and their returns}{equation.18.171}{}}
\newlabel{iv:eq:K80:RT21@cref}{{[equation][171][18]18.171}{[1][605][]605}{}{}{}}
\newlabel{iv:eq:K80:RT22}{{18.172}{605}{Source-zero families and their returns}{equation.18.172}{}}
\newlabel{iv:eq:K80:RT22@cref}{{[equation][172][18]18.172}{[1][605][]605}{}{}{}}
\newlabel{iv:eq:K80:EA48}{{18.173}{605}{Source-zero families and their returns}{equation.18.173}{}}
\newlabel{iv:eq:K80:EA48@cref}{{[equation][173][18]18.173}{[1][605][]605}{}{}{}}
\newlabel{iv:eq:K80:EA49}{{18.174}{606}{Source-zero families and their returns}{equation.18.174}{}}
\newlabel{iv:eq:K80:EA49@cref}{{[equation][174][18]18.174}{[1][605][]606}{}{}{}}
\newlabel{iv:proof:K80:horn}{{{{\textup  {(14)}}}}{606}{Source-zero families and their returns}{Item.988}{}}
\newlabel{iv:proof:K80:horn@cref}{{[enumi][14][]{{\textup  {(14)}}}}{[1][606][]606}{}{}{}}
\newlabel{iv:eq:K80:EA29}{{18.175}{606}{Source-zero families and their returns}{equation.18.175}{}}
\newlabel{iv:eq:K80:EA29@cref}{{[equation][175][18]18.175}{[1][606][]606}{}{}{}}
\newlabel{iv:eq:K80:EA30}{{18.176}{606}{Source-zero families and their returns}{equation.18.176}{}}
\newlabel{iv:eq:K80:EA30@cref}{{[equation][176][18]18.176}{[1][606][]606}{}{}{}}
\newlabel{iv:eq:K80:EA50}{{18.177}{606}{Source-zero families and their returns}{equation.18.177}{}}
\newlabel{iv:eq:K80:EA50@cref}{{[equation][177][18]18.177}{[1][606][]606}{}{}{}}
\newlabel{iv:eq:K80:EA51}{{18.178}{607}{Source-zero families and their returns}{equation.18.178}{}}
\newlabel{iv:eq:K80:EA51@cref}{{[equation][178][18]18.178}{[1][606][]607}{}{}{}}
\newlabel{iv:eq:K80:EA52}{{18.179}{607}{Source-zero families and their returns}{equation.18.179}{}}
\newlabel{iv:eq:K80:EA52@cref}{{[equation][179][18]18.179}{[1][607][]607}{}{}{}}
\newlabel{iv:proof:K80:mixed}{{{{\textup  {(15)}}}}{607}{Source-zero families and their returns}{Item.989}{}}
\newlabel{iv:proof:K80:mixed@cref}{{[enumi][15][]{{\textup  {(15)}}}}{[1][607][]607}{}{}{}}
\newlabel{iv:eq:K80:EA53}{{18.180}{607}{Source-zero families and their returns}{equation.18.180}{}}
\newlabel{iv:eq:K80:EA53@cref}{{[equation][180][18]18.180}{[1][607][]607}{}{}{}}
\newlabel{iv:eq:K80:EA54}{{18.181}{607}{Source-zero families and their returns}{equation.18.181}{}}
\newlabel{iv:eq:K80:EA54@cref}{{[equation][181][18]18.181}{[1][607][]607}{}{}{}}
\newlabel{iv:eq:K80:EA55}{{18.182}{607}{Source-zero families and their returns}{equation.18.182}{}}
\newlabel{iv:eq:K80:EA55@cref}{{[equation][182][18]18.182}{[1][607][]607}{}{}{}}
\newlabel{iv:eq:K80:EA56}{{18.183}{607}{Source-zero families and their returns}{equation.18.183}{}}
\newlabel{iv:eq:K80:EA56@cref}{{[equation][183][18]18.183}{[1][607][]607}{}{}{}}
\newlabel{iv:eq:K80:EA57}{{18.184}{608}{Source-zero families and their returns}{equation.18.184}{}}
\newlabel{iv:eq:K80:EA57@cref}{{[equation][184][18]18.184}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA58}{{18.185}{608}{Source-zero families and their returns}{equation.18.185}{}}
\newlabel{iv:eq:K80:EA58@cref}{{[equation][185][18]18.185}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA59}{{18.186}{608}{Source-zero families and their returns}{equation.18.186}{}}
\newlabel{iv:eq:K80:EA59@cref}{{[equation][186][18]18.186}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA60}{{18.187}{608}{Source-zero families and their returns}{equation.18.187}{}}
\newlabel{iv:eq:K80:EA60@cref}{{[equation][187][18]18.187}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA61}{{18.188}{608}{Source-zero families and their returns}{equation.18.188}{}}
\newlabel{iv:eq:K80:EA61@cref}{{[equation][188][18]18.188}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA62}{{18.189}{608}{Source-zero families and their returns}{equation.18.189}{}}
\newlabel{iv:eq:K80:EA62@cref}{{[equation][189][18]18.189}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA63}{{18.190}{608}{Source-zero families and their returns}{equation.18.190}{}}
\newlabel{iv:eq:K80:EA63@cref}{{[equation][190][18]18.190}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA64}{{18.191}{608}{Source-zero families and their returns}{equation.18.191}{}}
\newlabel{iv:eq:K80:EA64@cref}{{[equation][191][18]18.191}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA65}{{18.192}{608}{Source-zero families and their returns}{equation.18.192}{}}
\newlabel{iv:eq:K80:EA65@cref}{{[equation][192][18]18.192}{[1][608][]608}{}{}{}}
\newlabel{iv:eq:K80:EA66}{{18.193}{609}{Source-zero families and their returns}{equation.18.193}{}}
\newlabel{iv:eq:K80:EA66@cref}{{[equation][193][18]18.193}{[1][608][]609}{}{}{}}
\newlabel{iv:eq:K80:EA67}{{18.194}{609}{Source-zero families and their returns}{equation.18.194}{}}
\newlabel{iv:eq:K80:EA67@cref}{{[equation][194][18]18.194}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA68}{{18.195}{609}{Source-zero families and their returns}{equation.18.195}{}}
\newlabel{iv:eq:K80:EA68@cref}{{[equation][195][18]18.195}{[1][609][]609}{}{}{}}
\newlabel{iv:proof:K80:upper}{{{{\textup  {(16)}}}}{609}{Source-zero families and their returns}{Item.990}{}}
\newlabel{iv:proof:K80:upper@cref}{{[enumi][16][]{{\textup  {(16)}}}}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA69}{{18.196}{609}{Source-zero families and their returns}{equation.18.196}{}}
\newlabel{iv:eq:K80:EA69@cref}{{[equation][196][18]18.196}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA70}{{18.197}{609}{Source-zero families and their returns}{equation.18.197}{}}
\newlabel{iv:eq:K80:EA70@cref}{{[equation][197][18]18.197}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA71}{{18.198}{609}{Source-zero families and their returns}{equation.18.198}{}}
\newlabel{iv:eq:K80:EA71@cref}{{[equation][198][18]18.198}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA72}{{18.199}{609}{Source-zero families and their returns}{equation.18.199}{}}
\newlabel{iv:eq:K80:EA72@cref}{{[equation][199][18]18.199}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA73}{{18.200}{609}{Source-zero families and their returns}{equation.18.200}{}}
\newlabel{iv:eq:K80:EA73@cref}{{[equation][200][18]18.200}{[1][609][]609}{}{}{}}
\newlabel{iv:eq:K80:EA74}{{18.201}{610}{Source-zero families and their returns}{equation.18.201}{}}
\newlabel{iv:eq:K80:EA74@cref}{{[equation][201][18]18.201}{[1][609][]610}{}{}{}}
\newlabel{iv:eq:K80:EA75}{{18.202}{610}{Source-zero families and their returns}{equation.18.202}{}}
\newlabel{iv:eq:K80:EA75@cref}{{[equation][202][18]18.202}{[1][610][]610}{}{}{}}
\newlabel{iv:eq:K80:EA76}{{18.203}{610}{Source-zero families and their returns}{equation.18.203}{}}
\newlabel{iv:eq:K80:EA76@cref}{{[equation][203][18]18.203}{[1][610][]610}{}{}{}}
\newlabel{iv:eq:K80:EA77}{{18.204}{610}{Source-zero families and their returns}{equation.18.204}{}}
\newlabel{iv:eq:K80:EA77@cref}{{[equation][204][18]18.204}{[1][610][]610}{}{}{}}
\newlabel{iv:proof:K80:assembly}{{{{\textup  {(17)}}}}{610}{Source-zero families and their returns}{Item.991}{}}
\newlabel{iv:proof:K80:assembly@cref}{{[enumi][17][]{{\textup  {(17)}}}}{[1][610][]610}{}{}{}}
\newlabel{iv:eq:K80:EA47}{{18.205}{612}{Source-zero families and their returns}{equation.18.205}{}}
\newlabel{iv:eq:K80:EA47@cref}{{[equation][205][18]18.205}{[1][611][]612}{}{}{}}
\newlabel{iv:proof:K80:fixed-index}{{{{\textup  {(18)}}}}{612}{Source-zero families and their returns}{Item.992}{}}
\newlabel{iv:proof:K80:fixed-index@cref}{{[enumi][18][]{{\textup  {(18)}}}}{[1][612][]612}{}{}{}}
\newlabel{iv:eq:K80:RT27}{{18.206}{612}{Source-zero families and their returns}{equation.18.206}{}}
\newlabel{iv:eq:K80:RT27@cref}{{[equation][206][18]18.206}{[1][612][]612}{}{}{}}
\newlabel{iv:eq:K80:RT28}{{18.207}{612}{Source-zero families and their returns}{equation.18.207}{}}
\newlabel{iv:eq:K80:RT28@cref}{{[equation][207][18]18.207}{[1][612][]612}{}{}{}}
\newlabel{iv:eq:K80:RT29}{{18.208}{612}{Source-zero families and their returns}{equation.18.208}{}}
\newlabel{iv:eq:K80:RT29@cref}{{[equation][208][18]18.208}{[1][612][]612}{}{}{}}
\newlabel{iv:eq:K80:RT30}{{18.209}{613}{Source-zero families and their returns}{equation.18.209}{}}
\newlabel{iv:eq:K80:RT30@cref}{{[equation][209][18]18.209}{[1][612][]613}{}{}{}}
\newlabel{iv:eq:K80:RT31}{{18.210}{613}{Source-zero families and their returns}{equation.18.210}{}}
\newlabel{iv:eq:K80:RT31@cref}{{[equation][210][18]18.210}{[1][612][]613}{}{}{}}
\newlabel{iv:eq:K80:RT32}{{18.211}{613}{Source-zero families and their returns}{equation.18.211}{}}
\newlabel{iv:eq:K80:RT32@cref}{{[equation][211][18]18.211}{[1][613][]613}{}{}{}}
\newlabel{iv:proof:K80:caps}{{{{\textup  {(19)}}}}{613}{Source-zero families and their returns}{Item.993}{}}
\newlabel{iv:proof:K80:caps@cref}{{[enumi][19][]{{\textup  {(19)}}}}{[1][613][]613}{}{}{}}
\newlabel{iv:eq:K80:RT33a}{{18.212}{613}{Source-zero families and their returns}{equation.18.212}{}}
\newlabel{iv:eq:K80:RT33a@cref}{{[equation][212][18]18.212}{[1][613][]613}{}{}{}}
\newlabel{iv:eq:K80:RT33b}{{18.213}{614}{Source-zero families and their returns}{equation.18.213}{}}
\newlabel{iv:eq:K80:RT33b@cref}{{[equation][213][18]18.213}{[1][614][]614}{}{}{}}
\newlabel{iv:eq:K80:RT33}{{18.214}{614}{Source-zero families and their returns}{equation.18.214}{}}
\newlabel{iv:eq:K80:RT33@cref}{{[equation][214][18]18.214}{[1][614][]614}{}{}{}}
\newlabel{iv:eq:K80:RT34}{{18.215}{614}{Source-zero families and their returns}{equation.18.215}{}}
\newlabel{iv:eq:K80:RT34@cref}{{[equation][215][18]18.215}{[1][614][]614}{}{}{}}
\newlabel{iv:proof:K80:return}{{{{\textup  {(20)}}}}{615}{Source-zero families and their returns}{Item.994}{}}
\newlabel{iv:proof:K80:return@cref}{{[enumi][20][]{{\textup  {(20)}}}}{[1][614][]615}{}{}{}}
\newlabel{iv:eq:K80:RA3}{{18.216}{615}{Source-zero families and their returns}{equation.18.216}{}}
\newlabel{iv:eq:K80:RA3@cref}{{[equation][216][18]18.216}{[1][615][]615}{}{}{}}
\newlabel{iv:eq:K80:RA4}{{18.217}{615}{Source-zero families and their returns}{equation.18.217}{}}
\newlabel{iv:eq:K80:RA4@cref}{{[equation][217][18]18.217}{[1][615][]615}{}{}{}}
\newlabel{iv:sec:k81}{{18.6}{616}{Smooth-cap specialization and good type-II roots}{subsection.18.6}{}}
\newlabel{iv:sec:k81@cref}{{[subsection][6][18]18.6}{[1][616][]616}{}{}{}}
\newlabel{night:P3K.81}{{18.6}{616}{Smooth-cap specialization and good type-II roots}{theorem.18.6}{}}
\newlabel{night:P3K.81@cref}{{[theorem][6][18]18.6}{[1][616][]616}{}{}{}}
\newlabel{iv:k81:eq:OT.1}{{18.218}{616}{Smooth-cap specialization and good type-II roots}{equation.18.218}{}}
\newlabel{iv:k81:eq:OT.1@cref}{{[equation][218][18]18.218}{[1][616][]616}{}{}{}}
\newlabel{iv:k81:part:1}{{18.6}{617}{The marked local system}{section*.344}{}}
\newlabel{iv:k81:part:1@cref}{{[subsection][6][18]18.6}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.5}{{18.219}{617}{The marked local system}{equation.18.219}{}}
\newlabel{iv:k81:eq:OT.5@cref}{{[equation][219][18]18.219}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.6}{{18.220}{617}{The marked local system}{equation.18.220}{}}
\newlabel{iv:k81:eq:OT.6@cref}{{[equation][220][18]18.220}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.7}{{18.221}{617}{The marked local system}{equation.18.221}{}}
\newlabel{iv:k81:eq:OT.7@cref}{{[equation][221][18]18.221}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:part:2}{{18.6}{617}{The effective smooth cap and its covering lattice}{section*.346}{}}
\newlabel{iv:k81:part:2@cref}{{[subsection][6][18]18.6}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.20}{{18.222}{617}{The effective smooth cap and its covering lattice}{equation.18.222}{}}
\newlabel{iv:k81:eq:OT.20@cref}{{[equation][222][18]18.222}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.20a}{{18.223}{617}{The effective smooth cap and its covering lattice}{equation.18.223}{}}
\newlabel{iv:k81:eq:OT.20a@cref}{{[equation][223][18]18.223}{[1][617][]617}{}{}{}}
\newlabel{iv:k81:eq:OT.21}{{18.224}{618}{The effective smooth cap and its covering lattice}{equation.18.224}{}}
\newlabel{iv:k81:eq:OT.21@cref}{{[equation][224][18]18.224}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:eq:OT.22}{{18.225}{618}{The effective smooth cap and its covering lattice}{equation.18.225}{}}
\newlabel{iv:k81:eq:OT.22@cref}{{[equation][225][18]18.225}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:eq:OT.23}{{18.226}{618}{The effective smooth cap and its covering lattice}{equation.18.226}{}}
\newlabel{iv:k81:eq:OT.23@cref}{{[equation][226][18]18.226}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:part:3}{{18.6}{618}{The specialization obstruction}{section*.348}{}}
\newlabel{iv:k81:part:3@cref}{{[subsection][6][18]18.6}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:eq:OT.24}{{18.227}{618}{The specialization obstruction}{equation.18.227}{}}
\newlabel{iv:k81:eq:OT.24@cref}{{[equation][227][18]18.227}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:eq:OT.25}{{18.228}{618}{The specialization obstruction}{equation.18.228}{}}
\newlabel{iv:k81:eq:OT.25@cref}{{[equation][228][18]18.228}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:eq:OT.26}{{18.229}{618}{The specialization obstruction}{equation.18.229}{}}
\newlabel{iv:k81:eq:OT.26@cref}{{[equation][229][18]18.229}{[1][618][]618}{}{}{}}
\newlabel{iv:k81:part:4}{{18.6}{619}{The order-two cap and the finite cap}{section*.350}{}}
\newlabel{iv:k81:part:4@cref}{{[subsection][6][18]18.6}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:eq:OT.2}{{18.230}{619}{The order-two cap and the finite cap}{equation.18.230}{}}
\newlabel{iv:k81:eq:OT.2@cref}{{[equation][230][18]18.230}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:eq:OT.3}{{18.231}{619}{The order-two cap and the finite cap}{equation.18.231}{}}
\newlabel{iv:k81:eq:OT.3@cref}{{[equation][231][18]18.231}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:eq:OT.4}{{18.232}{619}{The order-two cap and the finite cap}{equation.18.232}{}}
\newlabel{iv:k81:eq:OT.4@cref}{{[equation][232][18]18.232}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:part:5}{{18.6}{619}{The integral sheaf complex for the example}{section*.352}{}}
\newlabel{iv:k81:part:5@cref}{{[subsection][6][18]18.6}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:eq:OT.8}{{18.233}{619}{The integral sheaf complex for the example}{equation.18.233}{}}
\newlabel{iv:k81:eq:OT.8@cref}{{[equation][233][18]18.233}{[1][619][]619}{}{}{}}
\newlabel{iv:k81:eq:OT.9}{{18.234}{620}{The integral sheaf complex for the example}{equation.18.234}{}}
\newlabel{iv:k81:eq:OT.9@cref}{{[equation][234][18]18.234}{[1][620][]620}{}{}{}}
\newlabel{iv:k81:eq:OT.10}{{18.235}{620}{The integral sheaf complex for the example}{equation.18.235}{}}
\newlabel{iv:k81:eq:OT.10@cref}{{[equation][235][18]18.235}{[1][620][]620}{}{}{}}
\newlabel{iv:k81:part:6}{{18.6}{620}{Translation prisms and the integral differentials}{section*.354}{}}
\newlabel{iv:k81:part:6@cref}{{[subsection][6][18]18.6}{[1][620][]620}{}{}{}}
\newlabel{iv:k81:eq:OT.11}{{18.236}{620}{Translation prisms and the integral differentials}{equation.18.236}{}}
\newlabel{iv:k81:eq:OT.11@cref}{{[equation][236][18]18.236}{[1][620][]620}{}{}{}}
\newlabel{iv:k81:eq:OT.12}{{18.237}{620}{Translation prisms and the integral differentials}{equation.18.237}{}}
\newlabel{iv:k81:eq:OT.12@cref}{{[equation][237][18]18.237}{[1][620][]620}{}{}{}}
\newlabel{iv:k81:eq:OT.13}{{18.238}{621}{Translation prisms and the integral differentials}{equation.18.238}{}}
\newlabel{iv:k81:eq:OT.13@cref}{{[equation][238][18]18.238}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:part:7}{{18.6}{621}{The fundamental group and integral homology}{section*.356}{}}
\newlabel{iv:k81:part:7@cref}{{[subsection][6][18]18.6}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:eq:OT.14}{{18.239}{621}{The fundamental group and integral homology}{equation.18.239}{}}
\newlabel{iv:k81:eq:OT.14@cref}{{[equation][239][18]18.239}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:eq:OT.15}{{18.240}{621}{The fundamental group and integral homology}{equation.18.240}{}}
\newlabel{iv:k81:eq:OT.15@cref}{{[equation][240][18]18.240}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:part:8}{{18.6}{621}{The localized specialization map}{section*.358}{}}
\newlabel{iv:k81:part:8@cref}{{[subsection][6][18]18.6}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:eq:OT.16}{{18.241}{621}{The localized specialization map}{equation.18.241}{}}
\newlabel{iv:k81:eq:OT.16@cref}{{[equation][241][18]18.241}{[1][621][]621}{}{}{}}
\newlabel{iv:k81:eq:OT.17}{{18.242}{622}{The localized specialization map}{equation.18.242}{}}
\newlabel{iv:k81:eq:OT.17@cref}{{[equation][242][18]18.242}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.18}{{18.243}{622}{The localized specialization map}{equation.18.243}{}}
\newlabel{iv:k81:eq:OT.18@cref}{{[equation][243][18]18.243}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.19}{{18.244}{622}{The localized specialization map}{equation.18.244}{}}
\newlabel{iv:k81:eq:OT.19@cref}{{[equation][244][18]18.244}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:part:9}{{18.6}{622}{Good type-II roots and the fundamental-group quotient}{section*.360}{}}
\newlabel{iv:k81:part:9@cref}{{[subsection][6][18]18.6}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.27}{{18.245}{622}{Good type-II roots and the fundamental-group quotient}{equation.18.245}{}}
\newlabel{iv:k81:eq:OT.27@cref}{{[equation][245][18]18.245}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.28}{{18.246}{622}{Good type-II roots and the fundamental-group quotient}{equation.18.246}{}}
\newlabel{iv:k81:eq:OT.28@cref}{{[equation][246][18]18.246}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.29}{{18.247}{622}{Good type-II roots and the fundamental-group quotient}{equation.18.247}{}}
\newlabel{iv:k81:eq:OT.29@cref}{{[equation][247][18]18.247}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.30}{{18.248}{622}{Good type-II roots and the fundamental-group quotient}{equation.18.248}{}}
\newlabel{iv:k81:eq:OT.30@cref}{{[equation][248][18]18.248}{[1][622][]622}{}{}{}}
\newlabel{iv:k81:eq:OT.31}{{18.249}{623}{Good type-II roots and the fundamental-group quotient}{equation.18.249}{}}
\newlabel{iv:k81:eq:OT.31@cref}{{[equation][249][18]18.249}{[1][623][]623}{}{}{}}
\newlabel{iv:sec:source-zero-returns}{{18.7}{623}{Source-zero return classes and fan changes}{subsection.18.7}{}}
\newlabel{iv:sec:source-zero-returns@cref}{{[subsection][7][18]18.7}{[1][623][]623}{}{}{}}
\newlabel{night:P3K.82}{{18.7}{623}{Return classes for vertical-edge fans}{theorem.18.7}{}}
\newlabel{night:P3K.82@cref}{{[theorem][7][18]18.7}{[1][623][]623}{}{}{}}
\newlabel{iv:eq:K82:ZV1}{{18.250}{623}{Return classes for vertical-edge fans}{equation.18.250}{}}
\newlabel{iv:eq:K82:ZV1@cref}{{[equation][250][18]18.250}{[1][623][]623}{}{}{}}
\newlabel{iv:eq:K82:ZV2}{{18.251}{623}{Return classes for vertical-edge fans}{equation.18.251}{}}
\newlabel{iv:eq:K82:ZV2@cref}{{[equation][251][18]18.251}{[1][623][]623}{}{}{}}
\newlabel{iv:eq:K82:ZV3}{{18.252}{624}{Source-zero return classes and fan changes}{equation.18.252}{}}
\newlabel{iv:eq:K82:ZV3@cref}{{[equation][252][18]18.252}{[1][624][]624}{}{}{}}
\newlabel{iv:eq:K82:ZV4}{{18.253}{624}{Source-zero return classes and fan changes}{equation.18.253}{}}
\newlabel{iv:eq:K82:ZV4@cref}{{[equation][253][18]18.253}{[1][624][]624}{}{}{}}
\newlabel{iv:eq:K82:ZV5}{{18.254}{625}{Source-zero return classes and fan changes}{equation.18.254}{}}
\newlabel{iv:eq:K82:ZV5@cref}{{[equation][254][18]18.254}{[1][624][]625}{}{}{}}
\newlabel{iv:eq:K82:ZV6}{{18.255}{625}{Source-zero return classes and fan changes}{equation.18.255}{}}
\newlabel{iv:eq:K82:ZV6@cref}{{[equation][255][18]18.255}{[1][624][]625}{}{}{}}
\newlabel{iv:eq:K82:ZV7}{{18.256}{626}{Source-zero return classes and fan changes}{equation.18.256}{}}
\newlabel{iv:eq:K82:ZV7@cref}{{[equation][256][18]18.256}{[1][625][]626}{}{}{}}
\newlabel{iv:eq:K82:ZV8}{{18.257}{626}{Source-zero return classes and fan changes}{equation.18.257}{}}
\newlabel{iv:eq:K82:ZV8@cref}{{[equation][257][18]18.257}{[1][626][]626}{}{}{}}
\newlabel{iv:eq:K82:ZV9}{{18.258}{626}{Source-zero return classes and fan changes}{equation.18.258}{}}
\newlabel{iv:eq:K82:ZV9@cref}{{[equation][258][18]18.258}{[1][626][]626}{}{}{}}
\newlabel{iv:eq:K82:ZV10}{{18.259}{626}{Source-zero return classes and fan changes}{equation.18.259}{}}
\newlabel{iv:eq:K82:ZV10@cref}{{[equation][259][18]18.259}{[1][626][]626}{}{}{}}
\newlabel{iv:eq:K82:native-comparison}{{18.260}{626}{Source-zero return classes and fan changes}{equation.18.260}{}}
\newlabel{iv:eq:K82:native-comparison@cref}{{[equation][260][18]18.260}{[1][626][]626}{}{}{}}
\newlabel{iv:eq:K82:ZV11}{{18.261}{627}{Source-zero return classes and fan changes}{equation.18.261}{}}
\newlabel{iv:eq:K82:ZV11@cref}{{[equation][261][18]18.261}{[1][627][]627}{}{}{}}
\newlabel{iv:eq:K82:ZV12}{{18.262}{627}{Source-zero return classes and fan changes}{equation.18.262}{}}
\newlabel{iv:eq:K82:ZV12@cref}{{[equation][262][18]18.262}{[1][627][]627}{}{}{}}
\newlabel{iv:eq:K82:ZV13}{{18.263}{628}{Source-zero return classes and fan changes}{equation.18.263}{}}
\newlabel{iv:eq:K82:ZV13@cref}{{[equation][263][18]18.263}{[1][628][]628}{}{}{}}
\newlabel{iv:sec:good-source-zero-return}{{18.8}{629}{The good-branch source-zero return}{subsection.18.8}{}}
\newlabel{iv:sec:good-source-zero-return@cref}{{[subsection][8][18]18.8}{[1][629][]629}{}{}{}}
\newlabel{night:P3K.83}{{18.8}{629}{Good-branch source-zero return}{theorem.18.8}{}}
\newlabel{night:P3K.83@cref}{{[theorem][8][18]18.8}{[1][629][]629}{}{}{}}
\newlabel{iv:eq:K83:source-map}{{18.264}{630}{The good-branch source-zero return}{equation.18.264}{}}
\newlabel{iv:eq:K83:source-map@cref}{{[equation][264][18]18.264}{[1][629][]630}{}{}{}}
\newlabel{iv:eq:K83:GC1}{{18.265}{630}{The good-branch source-zero return}{equation.18.265}{}}
\newlabel{iv:eq:K83:GC1@cref}{{[equation][265][18]18.265}{[1][630][]630}{}{}{}}
\newlabel{iv:eq:K83:GC2}{{18.266}{630}{The good-branch source-zero return}{equation.18.266}{}}
\newlabel{iv:eq:K83:GC2@cref}{{[equation][266][18]18.266}{[1][630][]630}{}{}{}}
\newlabel{iv:eq:K83:GC3}{{18.267}{630}{The good-branch source-zero return}{equation.18.267}{}}
\newlabel{iv:eq:K83:GC3@cref}{{[equation][267][18]18.267}{[1][630][]630}{}{}{}}
\newlabel{iv:eq:K83:GC4}{{18.268}{631}{The good-branch source-zero return}{equation.18.268}{}}
\newlabel{iv:eq:K83:GC4@cref}{{[equation][268][18]18.268}{[1][631][]631}{}{}{}}
\newlabel{iv:eq:K83:GC5}{{18.269}{631}{The good-branch source-zero return}{equation.18.269}{}}
\newlabel{iv:eq:K83:GC5@cref}{{[equation][269][18]18.269}{[1][631][]631}{}{}{}}
\newlabel{iv:eq:K83:GC6}{{18.270}{631}{The good-branch source-zero return}{equation.18.270}{}}
\newlabel{iv:eq:K83:GC6@cref}{{[equation][270][18]18.270}{[1][631][]631}{}{}{}}
\newlabel{iv:eq:K83:GC7}{{18.271}{632}{The good-branch source-zero return}{equation.18.271}{}}
\newlabel{iv:eq:K83:GC7@cref}{{[equation][271][18]18.271}{[1][632][]632}{}{}{}}
\newlabel{iv:eq:K83:finite-generator}{{18.272}{633}{The good-branch source-zero return}{equation.18.272}{}}
\newlabel{iv:eq:K83:finite-generator@cref}{{[equation][272][18]18.272}{[1][633][]633}{}{}{}}
\newlabel{iv:eq:K83:root-line-cover}{{18.273}{633}{The good-branch source-zero return}{equation.18.273}{}}
\newlabel{iv:eq:K83:root-line-cover@cref}{{[equation][273][18]18.273}{[1][633][]633}{}{}{}}
\newlabel{iv:eq:K83:GC8}{{18.274}{634}{The good-branch source-zero return}{equation.18.274}{}}
\newlabel{iv:eq:K83:GC8@cref}{{[equation][274][18]18.274}{[1][633][]634}{}{}{}}
\newlabel{iv:eq:K83:GC9}{{18.275}{634}{The good-branch source-zero return}{equation.18.275}{}}
\newlabel{iv:eq:K83:GC9@cref}{{[equation][275][18]18.275}{[1][634][]634}{}{}{}}
\newlabel{iv:eq:K83:GC10}{{18.276}{634}{The good-branch source-zero return}{equation.18.276}{}}
\newlabel{iv:eq:K83:GC10@cref}{{[equation][276][18]18.276}{[1][634][]634}{}{}{}}
\newlabel{iv:eq:K83:GC24}{{18.277}{634}{The good-branch source-zero return}{equation.18.277}{}}
\newlabel{iv:eq:K83:GC24@cref}{{[equation][277][18]18.277}{[1][634][]634}{}{}{}}
\newlabel{iv:eq:K83:GC11}{{18.278}{635}{The good-branch source-zero return}{equation.18.278}{}}
\newlabel{iv:eq:K83:GC11@cref}{{[equation][278][18]18.278}{[1][635][]635}{}{}{}}
\newlabel{iv:eq:K83:GC12}{{18.279}{635}{The good-branch source-zero return}{equation.18.279}{}}
\newlabel{iv:eq:K83:GC12@cref}{{[equation][279][18]18.279}{[1][635][]635}{}{}{}}
\newlabel{iv:eq:K83:GC13}{{18.280}{635}{The good-branch source-zero return}{equation.18.280}{}}
\newlabel{iv:eq:K83:GC13@cref}{{[equation][280][18]18.280}{[1][635][]635}{}{}{}}
\newlabel{iv:eq:K83:GC14}{{18.281}{635}{The good-branch source-zero return}{equation.18.281}{}}
\newlabel{iv:eq:K83:GC14@cref}{{[equation][281][18]18.281}{[1][635][]635}{}{}{}}
\newlabel{iv:eq:K83:GC15}{{18.282}{636}{The good-branch source-zero return}{equation.18.282}{}}
\newlabel{iv:eq:K83:GC15@cref}{{[equation][282][18]18.282}{[1][635][]636}{}{}{}}
\newlabel{iv:eq:K83:GC16}{{18.283}{636}{The good-branch source-zero return}{equation.18.283}{}}
\newlabel{iv:eq:K83:GC16@cref}{{[equation][283][18]18.283}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC17}{{18.284}{636}{The good-branch source-zero return}{equation.18.284}{}}
\newlabel{iv:eq:K83:GC17@cref}{{[equation][284][18]18.284}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC18}{{18.285}{636}{The good-branch source-zero return}{equation.18.285}{}}
\newlabel{iv:eq:K83:GC18@cref}{{[equation][285][18]18.285}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC19}{{18.286}{636}{The good-branch source-zero return}{equation.18.286}{}}
\newlabel{iv:eq:K83:GC19@cref}{{[equation][286][18]18.286}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC20}{{18.287}{636}{The good-branch source-zero return}{equation.18.287}{}}
\newlabel{iv:eq:K83:GC20@cref}{{[equation][287][18]18.287}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC21}{{18.288}{636}{The good-branch source-zero return}{equation.18.288}{}}
\newlabel{iv:eq:K83:GC21@cref}{{[equation][288][18]18.288}{[1][636][]636}{}{}{}}
\newlabel{iv:eq:K83:GC22}{{18.289}{637}{The good-branch source-zero return}{equation.18.289}{}}
\newlabel{iv:eq:K83:GC22@cref}{{[equation][289][18]18.289}{[1][636][]637}{}{}{}}
\newlabel{iv:eq:K83:GC23}{{18.290}{637}{The good-branch source-zero return}{equation.18.290}{}}
\newlabel{iv:eq:K83:GC23@cref}{{[equation][290][18]18.290}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC23a}{{18.291}{637}{The good-branch source-zero return}{equation.18.291}{}}
\newlabel{iv:eq:K83:GC23a@cref}{{[equation][291][18]18.291}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC23b}{{18.292}{637}{The good-branch source-zero return}{equation.18.292}{}}
\newlabel{iv:eq:K83:GC23b@cref}{{[equation][292][18]18.292}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC23c}{{18.293}{637}{The good-branch source-zero return}{equation.18.293}{}}
\newlabel{iv:eq:K83:GC23c@cref}{{[equation][293][18]18.293}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC25}{{18.294}{637}{The good-branch source-zero return}{equation.18.294}{}}
\newlabel{iv:eq:K83:GC25@cref}{{[equation][294][18]18.294}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC26}{{18.295}{637}{The good-branch source-zero return}{equation.18.295}{}}
\newlabel{iv:eq:K83:GC26@cref}{{[equation][295][18]18.295}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC27}{{18.296}{637}{The good-branch source-zero return}{equation.18.296}{}}
\newlabel{iv:eq:K83:GC27@cref}{{[equation][296][18]18.296}{[1][637][]637}{}{}{}}
\newlabel{iv:eq:K83:GC28}{{18.297}{638}{The good-branch source-zero return}{equation.18.297}{}}
\newlabel{iv:eq:K83:GC28@cref}{{[equation][297][18]18.297}{[1][637][]638}{}{}{}}
\newlabel{iv:eq:K83:GC29}{{18.298}{638}{The good-branch source-zero return}{equation.18.298}{}}
\newlabel{iv:eq:K83:GC29@cref}{{[equation][298][18]18.298}{[1][638][]638}{}{}{}}
\newlabel{iv:eq:K83:moment-map}{{18.299}{638}{The good-branch source-zero return}{equation.18.299}{}}
\newlabel{iv:eq:K83:moment-map@cref}{{[equation][299][18]18.299}{[1][638][]638}{}{}{}}
\newlabel{iv:eq:K83:cap-product}{{18.300}{639}{The good-branch source-zero return}{equation.18.300}{}}
\newlabel{iv:eq:K83:cap-product@cref}{{[equation][300][18]18.300}{[1][639][]639}{}{}{}}
\newlabel{iv:eq:K83:fixed-cap}{{18.301}{640}{The good-branch source-zero return}{equation.18.301}{}}
\newlabel{iv:eq:K83:fixed-cap@cref}{{[equation][301][18]18.301}{[1][640][]640}{}{}{}}
\newlabel{iv:eq:K83:GC30}{{18.302}{641}{The good-branch source-zero return}{equation.18.302}{}}
\newlabel{iv:eq:K83:GC30@cref}{{[equation][302][18]18.302}{[1][640][]641}{}{}{}}
\newlabel{iv:eq:K83:GC31}{{18.303}{641}{The good-branch source-zero return}{equation.18.303}{}}
\newlabel{iv:eq:K83:GC31@cref}{{[equation][303][18]18.303}{[1][640][]641}{}{}{}}
\newlabel{iv:eq:K83:GC32}{{18.304}{642}{The good-branch source-zero return}{equation.18.304}{}}
\newlabel{iv:eq:K83:GC32@cref}{{[equation][304][18]18.304}{[1][642][]642}{}{}{}}
\newlabel{iv:eq:K83:GC33}{{18.305}{642}{The good-branch source-zero return}{equation.18.305}{}}
\newlabel{iv:eq:K83:GC33@cref}{{[equation][305][18]18.305}{[1][642][]642}{}{}{}}
\newlabel{iv:eq:K83:GC34}{{18.306}{643}{The good-branch source-zero return}{equation.18.306}{}}
\newlabel{iv:eq:K83:GC34@cref}{{[equation][306][18]18.306}{[1][643][]643}{}{}{}}
\newlabel{iv:sec:two-cap-sphere-constructions}{{18.9}{644}{Two-cap sphere constructions}{subsection.18.9}{}}
\newlabel{iv:sec:two-cap-sphere-constructions@cref}{{[subsection][9][18]18.9}{[1][644][]644}{}{}{}}
\newlabel{night:P3K.84}{{18.9}{644}{Two-cap spheres with a reduced type-II root}{theorem.18.9}{}}
\newlabel{night:P3K.84@cref}{{[theorem][9][18]18.9}{[1][644][]644}{}{}{}}
\newlabel{iv:k84:eq:RI.10}{{18.307}{644}{Two-cap spheres with a reduced type-II root}{equation.18.307}{}}
\newlabel{iv:k84:eq:RI.10@cref}{{[equation][307][18]18.307}{[1][644][]644}{}{}{}}
\newlabel{iv:k84:eq:sphere-sector}{{18.307}{644}{Two-cap spheres with a reduced type-II root}{equation.18.307}{}}
\newlabel{iv:k84:eq:sphere-sector@cref}{{[equation][307][18]18.307}{[1][644][]644}{}{}{}}
\newlabel{iv:k84:part:source}{{18.9}{644}{The source, marking and reduced root}{section*.362}{}}
\newlabel{iv:k84:part:source@cref}{{[subsection][9][18]18.9}{[1][644][]644}{}{}{}}
\newlabel{iv:k84:eq:source-cubic}{{18.308}{644}{The source, marking and reduced root}{equation.18.308}{}}
\newlabel{iv:k84:eq:source-cubic@cref}{{[equation][308][18]18.308}{[1][644][]644}{}{}{}}
\newlabel{iv:k84:eq:source-map}{{18.309}{645}{The source, marking and reduced root}{equation.18.309}{}}
\newlabel{iv:k84:eq:source-map@cref}{{[equation][309][18]18.309}{[1][644][]645}{}{}{}}
\newlabel{iv:k84:eq:RI.1}{{18.310}{645}{The source, marking and reduced root}{equation.18.310}{}}
\newlabel{iv:k84:eq:RI.1@cref}{{[equation][310][18]18.310}{[1][644][]645}{}{}{}}
\newlabel{iv:k84:eq:RI.2}{{18.311}{645}{The source, marking and reduced root}{equation.18.311}{}}
\newlabel{iv:k84:eq:RI.2@cref}{{[equation][311][18]18.311}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:part:line}{{18.9}{645}{The Cartier graph and the commuting line lift}{section*.364}{}}
\newlabel{iv:k84:part:line@cref}{{[subsection][9][18]18.9}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:eq:RI.3}{{18.312}{645}{The Cartier graph and the commuting line lift}{equation.18.312}{}}
\newlabel{iv:k84:eq:RI.3@cref}{{[equation][312][18]18.312}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:eq:RI.4}{{18.313}{645}{The Cartier graph and the commuting line lift}{equation.18.313}{}}
\newlabel{iv:k84:eq:RI.4@cref}{{[equation][313][18]18.313}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:eq:cartier-ratios}{{18.314}{645}{The Cartier graph and the commuting line lift}{equation.18.314}{}}
\newlabel{iv:k84:eq:cartier-ratios@cref}{{[equation][314][18]18.314}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:eq:RI.4a}{{18.315}{645}{The Cartier graph and the commuting line lift}{equation.18.315}{}}
\newlabel{iv:k84:eq:RI.4a@cref}{{[equation][315][18]18.315}{[1][645][]645}{}{}{}}
\newlabel{iv:k84:eq:commuting-lift}{{18.316}{646}{The Cartier graph and the commuting line lift}{equation.18.316}{}}
\newlabel{iv:k84:eq:commuting-lift@cref}{{[equation][316][18]18.316}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:eq:RI.5}{{18.317}{646}{The Cartier graph and the commuting line lift}{equation.18.317}{}}
\newlabel{iv:k84:eq:RI.5@cref}{{[equation][317][18]18.317}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:eq:deck-convention}{{18.318}{646}{The Cartier graph and the commuting line lift}{equation.18.318}{}}
\newlabel{iv:k84:eq:deck-convention@cref}{{[equation][318][18]18.318}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:part:central}{{18.9}{646}{The annular maps and the central quotient}{section*.366}{}}
\newlabel{iv:k84:part:central@cref}{{[subsection][9][18]18.9}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:eq:annular-map}{{18.319}{646}{The annular maps and the central quotient}{equation.18.319}{}}
\newlabel{iv:k84:eq:annular-map@cref}{{[equation][319][18]18.319}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:eq:normal-relations}{{18.320}{646}{The annular maps and the central quotient}{equation.18.320}{}}
\newlabel{iv:k84:eq:normal-relations@cref}{{[equation][320][18]18.320}{[1][646][]646}{}{}{}}
\newlabel{iv:k84:eq:RI.6}{{18.321}{647}{The annular maps and the central quotient}{equation.18.321}{}}
\newlabel{iv:k84:eq:RI.6@cref}{{[equation][321][18]18.321}{[1][647][]647}{}{}{}}
\newlabel{iv:k84:eq:RI.7}{{18.322}{647}{The annular maps and the central quotient}{equation.18.322}{}}
\newlabel{iv:k84:eq:RI.7@cref}{{[equation][322][18]18.322}{[1][647][]647}{}{}{}}
\newlabel{iv:k84:part:ii-specialization}{{18.9}{647}{The marked section and type-II specialization}{section*.368}{}}
\newlabel{iv:k84:part:ii-specialization@cref}{{[subsection][9][18]18.9}{[1][647][]647}{}{}{}}
\newlabel{iv:k84:eq:marked-section}{{18.323}{647}{The marked section and type-II specialization}{equation.18.323}{}}
\newlabel{iv:k84:eq:marked-section@cref}{{[equation][323][18]18.323}{[1][647][]647}{}{}{}}
\newlabel{iv:k84:eq:RI.8}{{18.324}{647}{The marked section and type-II specialization}{equation.18.324}{}}
\newlabel{iv:k84:eq:RI.8@cref}{{[equation][324][18]18.324}{[1][647][]647}{}{}{}}
\newlabel{iv:k84:eq:RI.9}{{18.325}{648}{The marked section and type-II specialization}{equation.18.325}{}}
\newlabel{iv:k84:eq:RI.9@cref}{{[equation][325][18]18.325}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:part:fundamental-group}{{18.9}{648}{The fundamental group and the sphere condition}{section*.370}{}}
\newlabel{iv:k84:part:fundamental-group@cref}{{[subsection][9][18]18.9}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:eq:primitive-relations}{{18.326}{648}{The fundamental group and the sphere condition}{equation.18.326}{}}
\newlabel{iv:k84:eq:primitive-relations@cref}{{[equation][326][18]18.326}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:eq:RI.17}{{18.327}{648}{The fundamental group and the sphere condition}{equation.18.327}{}}
\newlabel{iv:k84:eq:RI.17@cref}{{[equation][327][18]18.327}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:eq:determinant}{{18.328}{648}{The fundamental group and the sphere condition}{equation.18.328}{}}
\newlabel{iv:k84:eq:determinant@cref}{{[equation][328][18]18.328}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:eq:fundamental-matrix}{{18.329}{648}{The fundamental group and the sphere condition}{equation.18.329}{}}
\newlabel{iv:k84:eq:fundamental-matrix@cref}{{[equation][329][18]18.329}{[1][648][]648}{}{}{}}
\newlabel{iv:k84:part:iv-specialization}{{18.9}{649}{The integral \(IV^*\) specialization}{section*.372}{}}
\newlabel{iv:k84:part:iv-specialization@cref}{{[subsection][9][18]18.9}{[1][648][]649}{}{}{}}
\newlabel{iv:k84:eq:RI.11}{{18.330}{649}{The integral \(IV^*\) specialization}{equation.18.330}{}}
\newlabel{iv:k84:eq:RI.11@cref}{{[equation][330][18]18.330}{[1][649][]649}{}{}{}}
\newlabel{iv:k84:eq:first-lattice}{{18.331}{649}{The integral \(IV^*\) specialization}{equation.18.331}{}}
\newlabel{iv:k84:eq:first-lattice@cref}{{[equation][331][18]18.331}{[1][649][]649}{}{}{}}
\newlabel{iv:k84:eq:RI.12}{{18.332}{649}{The integral \(IV^*\) specialization}{equation.18.332}{}}
\newlabel{iv:k84:eq:RI.12@cref}{{[equation][332][18]18.332}{[1][649][]649}{}{}{}}
\newlabel{iv:k84:eq:RI.13}{{18.333}{649}{The integral \(IV^*\) specialization}{equation.18.333}{}}
\newlabel{iv:k84:eq:RI.13@cref}{{[equation][333][18]18.333}{[1][649][]649}{}{}{}}
\newlabel{iv:k84:eq:dual-lattices}{{18.334}{649}{The integral \(IV^*\) specialization}{equation.18.334}{}}
\newlabel{iv:k84:eq:dual-lattices@cref}{{[equation][334][18]18.334}{[1][649][]649}{}{}{}}
\newlabel{iv:k84:part:global-complex}{{18.9}{650}{The global integral complex}{section*.374}{}}
\newlabel{iv:k84:part:global-complex@cref}{{[subsection][9][18]18.9}{[1][649][]650}{}{}{}}
\newlabel{iv:k84:eq:RI.14}{{18.335}{650}{The global integral complex}{equation.18.335}{}}
\newlabel{iv:k84:eq:RI.14@cref}{{[equation][335][18]18.335}{[1][650][]650}{}{}{}}
\newlabel{iv:k84:eq:finite-inverse}{{18.336}{650}{The global integral complex}{equation.18.336}{}}
\newlabel{iv:k84:eq:finite-inverse@cref}{{[equation][336][18]18.336}{[1][650][]650}{}{}{}}
\newlabel{iv:k84:eq:RI.15}{{18.337}{650}{The global integral complex}{equation.18.337}{}}
\newlabel{iv:k84:eq:RI.15@cref}{{[equation][337][18]18.337}{[1][650][]650}{}{}{}}
\newlabel{iv:k84:part:prisms}{{18.9}{650}{Translation prisms and the sphere identification}{section*.376}{}}
\newlabel{iv:k84:part:prisms@cref}{{[subsection][9][18]18.9}{[1][650][]650}{}{}{}}
\newlabel{iv:k84:eq:reduced-inversion}{{18.338}{650}{Translation prisms and the sphere identification}{equation.18.338}{}}
\newlabel{iv:k84:eq:reduced-inversion@cref}{{[equation][338][18]18.338}{[1][650][]650}{}{}{}}
\newlabel{iv:k84:eq:RI.16}{{18.339}{651}{Translation prisms and the sphere identification}{equation.18.339}{}}
\newlabel{iv:k84:eq:RI.16@cref}{{[equation][339][18]18.339}{[1][651][]651}{}{}{}}
\newlabel{iv:k84:eq:prism-coordinates}{{18.340}{651}{Translation prisms and the sphere identification}{equation.18.340}{}}
\newlabel{iv:k84:eq:prism-coordinates@cref}{{[equation][340][18]18.340}{[1][651][]651}{}{}{}}
\newlabel{iv:k84:eq:projected-prisms}{{18.341}{651}{Translation prisms and the sphere identification}{equation.18.341}{}}
\newlabel{iv:k84:eq:projected-prisms@cref}{{[equation][341][18]18.341}{[1][651][]651}{}{}{}}
\newlabel{iv:k84:eq:bezout-data}{{18.342}{651}{Translation prisms and the sphere identification}{equation.18.342}{}}
\newlabel{iv:k84:eq:bezout-data@cref}{{[equation][342][18]18.342}{[1][651][]651}{}{}{}}
\newlabel{iv:k84:eq:RI.18}{{18.343}{651}{Translation prisms and the sphere identification}{equation.18.343}{}}
\newlabel{iv:k84:eq:RI.18@cref}{{[equation][343][18]18.343}{[1][651][]651}{}{}{}}
\newlabel{iv:sec:two-cap-loops-remainder}{{18.10}{652}{Characteristic pairs of two-cap loops}{subsection.18.10}{}}
\newlabel{iv:sec:two-cap-loops-remainder@cref}{{[subsection][10][18]18.10}{[1][651][]652}{}{}{}}
\newlabel{night:P3K.85}{{18.10}{652}{Characteristic pair of the two-cap return}{theorem.18.10}{}}
\newlabel{night:P3K.85@cref}{{[theorem][10][18]18.10}{[1][651][]652}{}{}{}}
\newlabel{iv:k85:eq:conclusion}{{18.344}{652}{Characteristic pair of the two-cap return}{equation.18.344}{}}
\newlabel{iv:k85:eq:conclusion@cref}{{[equation][344][18]18.344}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:part:cap}{{18.10}{652}{The cap coordinates}{section*.378}{}}
\newlabel{iv:k85:part:cap@cref}{{[subsection][10][18]18.10}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:cap-overlap}{{18.345}{652}{The cap coordinates}{equation.18.345}{}}
\newlabel{iv:k85:eq:cap-overlap@cref}{{[equation][345][18]18.345}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:clockwise-cut}{{18.346}{652}{The cap coordinates}{equation.18.346}{}}
\newlabel{iv:k85:eq:clockwise-cut@cref}{{[equation][346][18]18.346}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:outward-dictionary}{{18.347}{652}{The cap coordinates}{equation.18.347}{}}
\newlabel{iv:k85:eq:outward-dictionary@cref}{{[equation][347][18]18.347}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:RP.4}{{18.348}{652}{The cap coordinates}{equation.18.348}{}}
\newlabel{iv:k85:eq:RP.4@cref}{{[equation][348][18]18.348}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:weighted-phases}{{18.349}{652}{The cap coordinates}{equation.18.349}{}}
\newlabel{iv:k85:eq:weighted-phases@cref}{{[equation][349][18]18.349}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:RP.5}{{18.350}{652}{The cap coordinates}{equation.18.350}{}}
\newlabel{iv:k85:eq:RP.5@cref}{{[equation][350][18]18.350}{[1][652][]652}{}{}{}}
\newlabel{iv:k85:eq:RP.6}{{18.351}{653}{The cap coordinates}{equation.18.351}{}}
\newlabel{iv:k85:eq:RP.6@cref}{{[equation][351][18]18.351}{[1][652][]653}{}{}{}}
\newlabel{iv:k85:part:page}{{18.10}{653}{The complex page and the source line}{section*.380}{}}
\newlabel{iv:k85:part:page@cref}{{[subsection][10][18]18.10}{[1][653][]653}{}{}{}}
\newlabel{iv:k85:eq:RP.7}{{18.352}{653}{The complex page and the source line}{equation.18.352}{}}
\newlabel{iv:k85:eq:RP.7@cref}{{[equation][352][18]18.352}{[1][653][]653}{}{}{}}
\newlabel{iv:k85:eq:cartier-ratios}{{18.353}{653}{The complex page and the source line}{equation.18.353}{}}
\newlabel{iv:k85:eq:cartier-ratios@cref}{{[equation][353][18]18.353}{[1][653][]653}{}{}{}}
\newlabel{iv:k85:eq:relative-torsor}{{18.354}{653}{The complex page and the source line}{equation.18.354}{}}
\newlabel{iv:k85:eq:relative-torsor@cref}{{[equation][354][18]18.354}{[1][653][]653}{}{}{}}
\newlabel{iv:k85:eq:RP.8}{{18.355}{654}{The complex page and the source line}{equation.18.355}{}}
\newlabel{iv:k85:eq:RP.8@cref}{{[equation][355][18]18.355}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:part:origins}{{18.10}{654}{The two origins and the positive parameter square}{section*.382}{}}
\newlabel{iv:k85:part:origins@cref}{{[subsection][10][18]18.10}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:RP.9}{{18.356}{654}{The two origins and the positive parameter square}{equation.18.356}{}}
\newlabel{iv:k85:eq:RP.9@cref}{{[equation][356][18]18.356}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:ordinary-deck}{{18.357}{654}{The two origins and the positive parameter square}{equation.18.357}{}}
\newlabel{iv:k85:eq:ordinary-deck@cref}{{[equation][357][18]18.357}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:RP.10}{{18.358}{654}{The two origins and the positive parameter square}{equation.18.358}{}}
\newlabel{iv:k85:eq:RP.10@cref}{{[equation][358][18]18.358}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:origin-transition}{{18.359}{654}{The two origins and the positive parameter square}{equation.18.359}{}}
\newlabel{iv:k85:eq:origin-transition@cref}{{[equation][359][18]18.359}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:origin-differences}{{18.360}{654}{The two origins and the positive parameter square}{equation.18.360}{}}
\newlabel{iv:k85:eq:origin-differences@cref}{{[equation][360][18]18.360}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:full-cut-square}{{18.361}{654}{The two origins and the positive parameter square}{equation.18.361}{}}
\newlabel{iv:k85:eq:full-cut-square@cref}{{[equation][361][18]18.361}{[1][654][]654}{}{}{}}
\newlabel{iv:k85:eq:RP.11}{{18.362}{655}{The two origins and the positive parameter square}{equation.18.362}{}}
\newlabel{iv:k85:eq:RP.11@cref}{{[equation][362][18]18.362}{[1][655][]655}{}{}{}}
\newlabel{iv:k85:eq:moving-period-path}{{18.363}{655}{The two origins and the positive parameter square}{equation.18.363}{}}
\newlabel{iv:k85:eq:moving-period-path@cref}{{[equation][363][18]18.363}{[1][655][]655}{}{}{}}
\newlabel{iv:k85:eq:height-straightening}{{18.364}{655}{The two origins and the positive parameter square}{equation.18.364}{}}
\newlabel{iv:k85:eq:height-straightening@cref}{{[equation][364][18]18.364}{[1][655][]655}{}{}{}}
\newlabel{iv:k85:eq:height-cut-comparison}{{18.365}{656}{The two origins and the positive parameter square}{equation.18.365}{}}
\newlabel{iv:k85:eq:height-cut-comparison@cref}{{[equation][365][18]18.365}{[1][656][]656}{}{}{}}
\newlabel{iv:k85:part:orientation}{{18.10}{657}{The boundary and normal orientations}{section*.384}{}}
\newlabel{iv:k85:part:orientation@cref}{{[subsection][10][18]18.10}{[1][657][]657}{}{}{}}
\newlabel{iv:k85:eq:RP.12}{{18.366}{657}{The boundary and normal orientations}{equation.18.366}{}}
\newlabel{iv:k85:eq:RP.12@cref}{{[equation][366][18]18.366}{[1][657][]657}{}{}{}}
\newlabel{iv:k85:eq:RP.13}{{18.367}{657}{The boundary and normal orientations}{equation.18.367}{}}
\newlabel{iv:k85:eq:RP.13@cref}{{[equation][367][18]18.367}{[1][657][]657}{}{}{}}
\newlabel{iv:k85:eq:RP.14}{{18.368}{657}{The boundary and normal orientations}{equation.18.368}{}}
\newlabel{iv:k85:eq:RP.14@cref}{{[equation][368][18]18.368}{[1][657][]657}{}{}{}}
\newlabel{iv:k85:eq:RP.15}{{18.369}{658}{The boundary and normal orientations}{equation.18.369}{}}
\newlabel{iv:k85:eq:RP.15@cref}{{[equation][369][18]18.369}{[1][657][]658}{}{}{}}
\newlabel{iv:k85:part:normal}{{18.10}{658}{The normal clutch along the binding}{section*.386}{}}
\newlabel{iv:k85:part:normal@cref}{{[subsection][10][18]18.10}{[1][658][]658}{}{}{}}
\newlabel{iv:k85:eq:RP.16}{{18.370}{658}{The normal clutch along the binding}{equation.18.370}{}}
\newlabel{iv:k85:eq:RP.16@cref}{{[equation][370][18]18.370}{[1][658][]658}{}{}{}}
\newlabel{iv:k85:eq:RP.17}{{18.371}{658}{The normal clutch along the binding}{equation.18.371}{}}
\newlabel{iv:k85:eq:RP.17@cref}{{[equation][371][18]18.371}{[1][658][]658}{}{}{}}
\newlabel{iv:k85:eq:graph-frame}{{18.372}{658}{The normal clutch along the binding}{equation.18.372}{}}
\newlabel{iv:k85:eq:graph-frame@cref}{{[equation][372][18]18.372}{[1][658][]658}{}{}{}}
\newlabel{iv:k85:eq:RP.18}{{18.373}{659}{The normal clutch along the binding}{equation.18.373}{}}
\newlabel{iv:k85:eq:RP.18@cref}{{[equation][373][18]18.373}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:eq:normal-pairing}{{18.374}{659}{The normal clutch along the binding}{equation.18.374}{}}
\newlabel{iv:k85:eq:normal-pairing@cref}{{[equation][374][18]18.374}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:part:graph}{{18.10}{659}{The graph meridian and the compression cap}{section*.388}{}}
\newlabel{iv:k85:part:graph@cref}{{[subsection][10][18]18.10}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:eq:source-suspension}{{18.375}{659}{The graph meridian and the compression cap}{equation.18.375}{}}
\newlabel{iv:k85:eq:source-suspension@cref}{{[equation][375][18]18.375}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:eq:shell-map}{{18.376}{659}{The graph meridian and the compression cap}{equation.18.376}{}}
\newlabel{iv:k85:eq:shell-map@cref}{{[equation][376][18]18.376}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:eq:based-marking}{{18.377}{659}{The graph meridian and the compression cap}{equation.18.377}{}}
\newlabel{iv:k85:eq:based-marking@cref}{{[equation][377][18]18.377}{[1][659][]659}{}{}{}}
\newlabel{iv:k85:eq:source-node-charts}{{18.378}{660}{The graph meridian and the compression cap}{equation.18.378}{}}
\newlabel{iv:k85:eq:source-node-charts@cref}{{[equation][378][18]18.378}{[1][660][]660}{}{}{}}
\newlabel{iv:k85:eq:odd-node-map}{{18.379}{660}{The graph meridian and the compression cap}{equation.18.379}{}}
\newlabel{iv:k85:eq:odd-node-map@cref}{{[equation][379][18]18.379}{[1][660][]660}{}{}{}}
\newlabel{iv:k85:eq:sweep-determinant}{{18.380}{660}{The graph meridian and the compression cap}{equation.18.380}{}}
\newlabel{iv:k85:eq:sweep-determinant@cref}{{[equation][380][18]18.380}{[1][660][]660}{}{}{}}
\newlabel{iv:k85:eq:graph-cochain}{{18.381}{660}{The graph meridian and the compression cap}{equation.18.381}{}}
\newlabel{iv:k85:eq:graph-cochain@cref}{{[equation][381][18]18.381}{[1][660][]660}{}{}{}}
\newlabel{iv:k85:eq:actual-cap-marking}{{18.382}{660}{The graph meridian and the compression cap}{equation.18.382}{}}
\newlabel{iv:k85:eq:actual-cap-marking@cref}{{[equation][382][18]18.382}{[1][660][]660}{}{}{}}
\newlabel{iv:k85:eq:nonzero-cap-class}{{18.383}{661}{The graph meridian and the compression cap}{equation.18.383}{}}
\newlabel{iv:k85:eq:nonzero-cap-class@cref}{{[equation][383][18]18.383}{[1][661][]661}{}{}{}}
\newlabel{iv:k85:part:graph-cover}{{18.10}{661}{The graph covering}{section*.390}{}}
\newlabel{iv:k85:part:graph-cover@cref}{{[subsection][10][18]18.10}{[1][661][]661}{}{}{}}
\newlabel{iv:k85:eq:page-cover}{{18.384}{661}{The graph covering}{equation.18.384}{}}
\newlabel{iv:k85:eq:page-cover@cref}{{[equation][384][18]18.384}{[1][661][]661}{}{}{}}
\newlabel{iv:k85:eq:graph-cover-class}{{18.385}{661}{The graph covering}{equation.18.385}{}}
\newlabel{iv:k85:eq:graph-cover-class@cref}{{[equation][385][18]18.385}{[1][661][]661}{}{}{}}
\newlabel{iv:k85:eq:binding-cover}{{18.386}{662}{The graph covering}{equation.18.386}{}}
\newlabel{iv:k85:eq:binding-cover@cref}{{[equation][386][18]18.386}{[1][662][]662}{}{}{}}
\newlabel{iv:k85:eq:cap-cover}{{18.387}{662}{The graph covering}{equation.18.387}{}}
\newlabel{iv:k85:eq:cap-cover@cref}{{[equation][387][18]18.387}{[1][662][]662}{}{}{}}
\newlabel{iv:k85:eq:cap-cover-matrix}{{18.388}{662}{The graph covering}{equation.18.388}{}}
\newlabel{iv:k85:eq:cap-cover-matrix@cref}{{[equation][388][18]18.388}{[1][662][]662}{}{}{}}
\newlabel{iv:k85:eq:cap-line-gauge}{{18.389}{663}{The graph covering}{equation.18.389}{}}
\newlabel{iv:k85:eq:cap-line-gauge@cref}{{[equation][389][18]18.389}{[1][662][]663}{}{}{}}
\newlabel{iv:k85:part:graph-square}{{18.10}{663}{The relative cap entry and the integral square}{section*.392}{}}
\newlabel{iv:k85:part:graph-square@cref}{{[subsection][10][18]18.10}{[1][663][]663}{}{}{}}
\newlabel{iv:k85:eq:cap-ball}{{18.390}{663}{The relative cap entry and the integral square}{equation.18.390}{}}
\newlabel{iv:k85:eq:cap-ball@cref}{{[equation][390][18]18.390}{[1][663][]663}{}{}{}}
\newlabel{iv:k85:eq:cap-entry}{{18.391}{664}{The relative cap entry and the integral square}{equation.18.391}{}}
\newlabel{iv:k85:eq:cap-entry@cref}{{[equation][391][18]18.391}{[1][664][]664}{}{}{}}
\newlabel{iv:k85:eq:capped-graph-cover}{{18.392}{664}{The relative cap entry and the integral square}{equation.18.392}{}}
\newlabel{iv:k85:eq:capped-graph-cover@cref}{{[equation][392][18]18.392}{[1][664][]664}{}{}{}}
\newlabel{iv:k85:eq:reference-dual}{{18.393}{665}{The relative cap entry and the integral square}{equation.18.393}{}}
\newlabel{iv:k85:eq:reference-dual@cref}{{[equation][393][18]18.393}{[1][665][]665}{}{}{}}
\newlabel{iv:k85:eq:graph-square}{{18.394}{665}{The relative cap entry and the integral square}{equation.18.394}{}}
\newlabel{iv:k85:eq:graph-square@cref}{{[equation][394][18]18.394}{[1][665][]665}{}{}{}}
\newlabel{iv:k85:part:caps}{{18.10}{665}{The marked caps and the finite characters}{section*.394}{}}
\newlabel{iv:k85:part:caps@cref}{{[subsection][10][18]18.10}{[1][665][]665}{}{}{}}
\newlabel{iv:k85:eq:tangent-pairing}{{18.395}{665}{The marked caps and the finite characters}{equation.18.395}{}}
\newlabel{iv:k85:eq:tangent-pairing@cref}{{[equation][395][18]18.395}{[1][665][]665}{}{}{}}
\newlabel{iv:k85:eq:character-map}{{18.396}{665}{The marked caps and the finite characters}{equation.18.396}{}}
\newlabel{iv:k85:eq:character-map@cref}{{[equation][396][18]18.396}{[1][665][]665}{}{}{}}
\newlabel{iv:k85:part:physical}{{18.10}{666}{The opposite norm and the physical pair}{section*.396}{}}
\newlabel{iv:k85:part:physical@cref}{{[subsection][10][18]18.10}{[1][666][]666}{}{}{}}
\newlabel{iv:k85:eq:sphere-bundle-maps}{{18.397}{667}{The opposite norm and the physical pair}{equation.18.397}{}}
\newlabel{iv:k85:eq:sphere-bundle-maps@cref}{{[equation][397][18]18.397}{[1][667][]667}{}{}{}}
\newlabel{iv:k85:eq:RP.19}{{18.398}{668}{The opposite norm and the physical pair}{equation.18.398}{}}
\newlabel{iv:k85:eq:RP.19@cref}{{[equation][398][18]18.398}{[1][668][]668}{}{}{}}
\newlabel{iv:k85:eq:RP.20}{{18.399}{669}{The opposite norm and the physical pair}{equation.18.399}{}}
\newlabel{iv:k85:eq:RP.20@cref}{{[equation][399][18]18.399}{[1][668][]669}{}{}{}}
\newlabel{iv:sec:source-zero-clutches-remainder}{{18.11}{669}{Normal clutches and source-zero returns}{subsection.18.11}{}}
\newlabel{iv:sec:source-zero-clutches-remainder@cref}{{[subsection][11][18]18.11}{[1][669][]669}{}{}{}}
\newlabel{night:P3K.86}{{18.11}{669}{Normal clutches and finite source-zero returns}{theorem.18.11}{}}
\newlabel{night:P3K.86@cref}{{[theorem][11][18]18.11}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:source}{{18.400}{669}{Normal clutches and finite source-zero returns}{equation.18.400}{}}
\newlabel{iv:k86:eq:source@cref}{{[equation][400][18]18.400}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:clutch-zero}{{18.401}{669}{Normal clutches and finite source-zero returns}{equation.18.401}{}}
\newlabel{iv:k86:eq:clutch-zero@cref}{{[equation][401][18]18.401}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:physical-pairs}{{18.402}{669}{Normal clutches and finite source-zero returns}{equation.18.402}{}}
\newlabel{iv:k86:eq:physical-pairs@cref}{{[equation][402][18]18.402}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:fan-generators}{{18.403}{669}{Normal clutches and finite source-zero returns}{equation.18.403}{}}
\newlabel{iv:k86:eq:fan-generators@cref}{{[equation][403][18]18.403}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:finite-returns}{{18.404}{669}{Normal clutches and finite source-zero returns}{equation.18.404}{}}
\newlabel{iv:k86:eq:finite-returns@cref}{{[equation][404][18]18.404}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:part:surface}{{18.11}{669}{The fixed surface, source line and two caps}{section*.398}{}}
\newlabel{iv:k86:part:surface@cref}{{[subsection][11][18]18.11}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:fixed-surface}{{18.405}{669}{The fixed surface, source line and two caps}{equation.18.405}{}}
\newlabel{iv:k86:eq:fixed-surface@cref}{{[equation][405][18]18.405}{[1][669][]669}{}{}{}}
\newlabel{iv:k86:eq:spinor}{{18.406}{670}{The fixed surface, source line and two caps}{equation.18.406}{}}
\newlabel{iv:k86:eq:spinor@cref}{{[equation][406][18]18.406}{[1][669][]670}{}{}{}}
\newlabel{iv:k86:eq:degree-two-cartier}{{18.407}{670}{The fixed surface, source line and two caps}{equation.18.407}{}}
\newlabel{iv:k86:eq:degree-two-cartier@cref}{{[equation][407][18]18.407}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:intersection}{{18.408}{670}{The fixed surface, source line and two caps}{equation.18.408}{}}
\newlabel{iv:k86:eq:intersection@cref}{{[equation][408][18]18.408}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:capped-lines}{{18.409}{670}{The fixed surface, source line and two caps}{equation.18.409}{}}
\newlabel{iv:k86:eq:capped-lines@cref}{{[equation][409][18]18.409}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:capped-chern}{{18.410}{670}{The fixed surface, source line and two caps}{equation.18.410}{}}
\newlabel{iv:k86:eq:capped-chern@cref}{{[equation][410][18]18.410}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:part:residue}{{18.11}{670}{Normal coefficients and the residue map}{section*.400}{}}
\newlabel{iv:k86:part:residue@cref}{{[subsection][11][18]18.11}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:normal-coefficients}{{18.411}{670}{Normal coefficients and the residue map}{equation.18.411}{}}
\newlabel{iv:k86:eq:normal-coefficients@cref}{{[equation][411][18]18.411}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:residue}{{18.412}{670}{Normal coefficients and the residue map}{equation.18.412}{}}
\newlabel{iv:k86:eq:residue@cref}{{[equation][412][18]18.412}{[1][670][]670}{}{}{}}
\newlabel{iv:k86:eq:residue-charts}{{18.413}{671}{Normal coefficients and the residue map}{equation.18.413}{}}
\newlabel{iv:k86:eq:residue-charts@cref}{{[equation][413][18]18.413}{[1][670][]671}{}{}{}}
\newlabel{iv:k86:eq:hermitian-coefficient}{{18.414}{671}{Normal coefficients and the residue map}{equation.18.414}{}}
\newlabel{iv:k86:eq:hermitian-coefficient@cref}{{[equation][414][18]18.414}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:part:winding}{{18.11}{671}{The marked-point winding}{section*.402}{}}
\newlabel{iv:k86:part:winding@cref}{{[subsection][11][18]18.11}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:marked-point}{{18.415}{671}{The marked-point winding}{equation.18.415}{}}
\newlabel{iv:k86:eq:marked-point@cref}{{[equation][415][18]18.415}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:marked-tate}{{18.416}{671}{The marked-point winding}{equation.18.416}{}}
\newlabel{iv:k86:eq:marked-tate@cref}{{[equation][416][18]18.416}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:theta-value}{{18.417}{671}{The marked-point winding}{equation.18.417}{}}
\newlabel{iv:k86:eq:theta-value@cref}{{[equation][417][18]18.417}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:theta-cartier}{{18.418}{671}{The marked-point winding}{equation.18.418}{}}
\newlabel{iv:k86:eq:theta-cartier@cref}{{[equation][418][18]18.418}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:native-coefficients}{{18.419}{671}{The marked-point winding}{equation.18.419}{}}
\newlabel{iv:k86:eq:native-coefficients@cref}{{[equation][419][18]18.419}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:marked-spinor}{{18.420}{671}{The marked-point winding}{equation.18.420}{}}
\newlabel{iv:k86:eq:marked-spinor@cref}{{[equation][420][18]18.420}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:phase-ratio}{{18.421}{671}{The marked-point winding}{equation.18.421}{}}
\newlabel{iv:k86:eq:phase-ratio@cref}{{[equation][421][18]18.421}{[1][671][]671}{}{}{}}
\newlabel{iv:k86:eq:equal-winding}{{18.422}{672}{The marked-point winding}{equation.18.422}{}}
\newlabel{iv:k86:eq:equal-winding@cref}{{[equation][422][18]18.422}{[1][671][]672}{}{}{}}
\newlabel{iv:k86:part:product}{{18.11}{672}{The Cox product and the cap coordinate}{section*.404}{}}
\newlabel{iv:k86:part:product@cref}{{[subsection][11][18]18.11}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:eq:cox-product}{{18.423}{672}{The Cox product and the cap coordinate}{equation.18.423}{}}
\newlabel{iv:k86:eq:cox-product@cref}{{[equation][423][18]18.423}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:eq:hopf-matrix}{{18.424}{672}{The Cox product and the cap coordinate}{equation.18.424}{}}
\newlabel{iv:k86:eq:hopf-matrix@cref}{{[equation][424][18]18.424}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:eq:ball-map}{{18.425}{672}{The Cox product and the cap coordinate}{equation.18.425}{}}
\newlabel{iv:k86:eq:ball-map@cref}{{[equation][425][18]18.425}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:part:clutch}{{18.11}{672}{Extension of the full normal clutch}{section*.406}{}}
\newlabel{iv:k86:part:clutch@cref}{{[subsection][11][18]18.11}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:eq:normal-matrix}{{18.426}{672}{Extension of the full normal clutch}{equation.18.426}{}}
\newlabel{iv:k86:eq:normal-matrix@cref}{{[equation][426][18]18.426}{[1][672][]672}{}{}{}}
\newlabel{iv:k86:eq:normal-adapter}{{18.427}{673}{Extension of the full normal clutch}{equation.18.427}{}}
\newlabel{iv:k86:eq:normal-adapter@cref}{{[equation][427][18]18.427}{[1][672][]673}{}{}{}}
\newlabel{iv:k86:eq:point-overlap}{{18.428}{673}{Extension of the full normal clutch}{equation.18.428}{}}
\newlabel{iv:k86:eq:point-overlap@cref}{{[equation][428][18]18.428}{[1][673][]673}{}{}{}}
\newlabel{iv:k86:eq:marked-hopf-square}{{18.429}{673}{Extension of the full normal clutch}{equation.18.429}{}}
\newlabel{iv:k86:eq:marked-hopf-square@cref}{{[equation][429][18]18.429}{[1][673][]673}{}{}{}}
\newlabel{iv:k86:eq:comparison-cap}{{18.430}{673}{Extension of the full normal clutch}{equation.18.430}{}}
\newlabel{iv:k86:eq:comparison-cap@cref}{{[equation][430][18]18.430}{[1][673][]673}{}{}{}}
\newlabel{iv:k86:eq:cap-chern-zero}{{18.431}{673}{Extension of the full normal clutch}{equation.18.431}{}}
\newlabel{iv:k86:eq:cap-chern-zero@cref}{{[equation][431][18]18.431}{[1][673][]673}{}{}{}}
\newlabel{iv:k86:part:characteristics}{{18.11}{674}{The characteristic pair and physical return}{section*.408}{}}
\newlabel{iv:k86:part:characteristics@cref}{{[subsection][11][18]18.11}{[1][673][]674}{}{}{}}
\newlabel{iv:k86:eq:projective-relation}{{18.432}{674}{The characteristic pair and physical return}{equation.18.432}{}}
\newlabel{iv:k86:eq:projective-relation@cref}{{[equation][432][18]18.432}{[1][673][]674}{}{}{}}
\newlabel{iv:k86:eq:projective-pair}{{18.433}{674}{The characteristic pair and physical return}{equation.18.433}{}}
\newlabel{iv:k86:eq:projective-pair@cref}{{[equation][433][18]18.433}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:fixed-pair}{{18.434}{674}{The characteristic pair and physical return}{equation.18.434}{}}
\newlabel{iv:k86:eq:fixed-pair@cref}{{[equation][434][18]18.434}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:reduced-boundary}{{18.435}{674}{The characteristic pair and physical return}{equation.18.435}{}}
\newlabel{iv:k86:eq:reduced-boundary@cref}{{[equation][435][18]18.435}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:good-boundary}{{18.436}{674}{The characteristic pair and physical return}{equation.18.436}{}}
\newlabel{iv:k86:eq:good-boundary@cref}{{[equation][436][18]18.436}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:physical-transfer}{{18.437}{674}{The characteristic pair and physical return}{equation.18.437}{}}
\newlabel{iv:k86:eq:physical-transfer@cref}{{[equation][437][18]18.437}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:part:periods}{{18.11}{674}{Complete period and ordinary-product data}{section*.410}{}}
\newlabel{iv:k86:part:periods@cref}{{[subsection][11][18]18.11}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:winding-matrix}{{18.438}{674}{Complete period and ordinary-product data}{equation.18.438}{}}
\newlabel{iv:k86:eq:winding-matrix@cref}{{[equation][438][18]18.438}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:full-units}{{18.439}{674}{Complete period and ordinary-product data}{equation.18.439}{}}
\newlabel{iv:k86:eq:full-units@cref}{{[equation][439][18]18.439}{[1][674][]674}{}{}{}}
\newlabel{iv:k86:eq:weights}{{18.440}{675}{Complete period and ordinary-product data}{equation.18.440}{}}
\newlabel{iv:k86:eq:weights@cref}{{[equation][440][18]18.440}{[1][675][]675}{}{}{}}
\newlabel{iv:k86:eq:normal-contraction}{{18.441}{675}{Complete period and ordinary-product data}{equation.18.441}{}}
\newlabel{iv:k86:eq:normal-contraction@cref}{{[equation][441][18]18.441}{[1][675][]675}{}{}{}}
\newlabel{iv:k86:eq:trace-degrees}{{18.442}{675}{Complete period and ordinary-product data}{equation.18.442}{}}
\newlabel{iv:k86:eq:trace-degrees@cref}{{[equation][442][18]18.442}{[1][675][]675}{}{}{}}
\newlabel{iv:k86:eq:prisms}{{18.443}{675}{Complete period and ordinary-product data}{equation.18.443}{}}
\newlabel{iv:k86:eq:prisms@cref}{{[equation][443][18]18.443}{[1][675][]675}{}{}{}}
\newlabel{iv:k86:eq:initial-data}{{18.444}{676}{Complete period and ordinary-product data}{equation.18.444}{}}
\newlabel{iv:k86:eq:initial-data@cref}{{[equation][444][18]18.444}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:part:rulings}{{18.11}{676}{Ruling maps and the selected reset}{section*.412}{}}
\newlabel{iv:k86:part:rulings@cref}{{[subsection][11][18]18.11}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:eq:character-arrows}{{18.445}{676}{Ruling maps and the selected reset}{equation.18.445}{}}
\newlabel{iv:k86:eq:character-arrows@cref}{{[equation][445][18]18.445}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:eq:ruling-matrix}{{18.446}{676}{Ruling maps and the selected reset}{equation.18.446}{}}
\newlabel{iv:k86:eq:ruling-matrix@cref}{{[equation][446][18]18.446}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:eq:cox-lifts}{{18.447}{676}{Ruling maps and the selected reset}{equation.18.447}{}}
\newlabel{iv:k86:eq:cox-lifts@cref}{{[equation][447][18]18.447}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:eq:normal-interchange}{{18.448}{676}{Ruling maps and the selected reset}{equation.18.448}{}}
\newlabel{iv:k86:eq:normal-interchange@cref}{{[equation][448][18]18.448}{[1][676][]676}{}{}{}}
\newlabel{iv:k86:eq:link-map}{{18.449}{677}{Ruling maps and the selected reset}{equation.18.449}{}}
\newlabel{iv:k86:eq:link-map@cref}{{[equation][449][18]18.449}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:eq:native-reset}{{18.450}{677}{Ruling maps and the selected reset}{equation.18.450}{}}
\newlabel{iv:k86:eq:native-reset@cref}{{[equation][450][18]18.450}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:eq:double-dictionary}{{18.451}{677}{Ruling maps and the selected reset}{equation.18.451}{}}
\newlabel{iv:k86:eq:double-dictionary@cref}{{[equation][451][18]18.451}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:eq:selected-reset}{{18.452}{677}{Ruling maps and the selected reset}{equation.18.452}{}}
\newlabel{iv:k86:eq:selected-reset@cref}{{[equation][452][18]18.452}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:part:targets}{{18.11}{677}{The two target systems}{section*.414}{}}
\newlabel{iv:k86:part:targets@cref}{{[subsection][11][18]18.11}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:eq:target-solution}{{18.453}{677}{The two target systems}{equation.18.453}{}}
\newlabel{iv:k86:eq:target-solution@cref}{{[equation][453][18]18.453}{[1][677][]677}{}{}{}}
\newlabel{iv:k86:eq:good-target}{{18.454}{678}{The two target systems}{equation.18.454}{}}
\newlabel{iv:k86:eq:good-target@cref}{{[equation][454][18]18.454}{[1][677][]678}{}{}{}}
\newlabel{iv:k86:eq:reduced-target}{{18.455}{678}{The two target systems}{equation.18.455}{}}
\newlabel{iv:k86:eq:reduced-target@cref}{{[equation][455][18]18.455}{[1][678][]678}{}{}{}}
\newlabel{iv:k86:eq:second-increments}{{18.456}{678}{The two target systems}{equation.18.456}{}}
\newlabel{iv:k86:eq:second-increments@cref}{{[equation][456][18]18.456}{[1][678][]678}{}{}{}}
\newlabel{iv:sec:two-cap-source-zero-fans-remainder}{{18.12}{678}{Fan returns for the two-cap component family}{subsection.18.12}{}}
\newlabel{iv:sec:two-cap-source-zero-fans-remainder@cref}{{[subsection][12][18]18.12}{[1][678][]678}{}{}{}}
\newlabel{night:P3K.87}{{18.12}{678}{Fan returns for the two-cap component family}{theorem.18.12}{}}
\newlabel{night:P3K.87@cref}{{[theorem][12][18]18.12}{[1][678][]678}{}{}{}}
\newlabel{iv:k87:eq:source}{{18.457}{678}{Fan returns for the two-cap component family}{equation.18.457}{}}
\newlabel{iv:k87:eq:source@cref}{{[equation][457][18]18.457}{[1][678][]678}{}{}{}}
\newlabel{iv:k87:eq:RIF.1}{{18.458}{678}{Fan returns for the two-cap component family}{equation.18.458}{}}
\newlabel{iv:k87:eq:RIF.1@cref}{{[equation][458][18]18.458}{[1][678][]678}{}{}{}}
\newlabel{iv:k87:part:source}{{18.12}{679}{The source, root maps and closed cusp piece}{section*.416}{}}
\newlabel{iv:k87:part:source@cref}{{[subsection][12][18]18.12}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:root-overlap}{{18.459}{679}{The source, root maps and closed cusp piece}{equation.18.459}{}}
\newlabel{iv:k87:eq:root-overlap@cref}{{[equation][459][18]18.459}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:RIF.2}{{18.460}{679}{The source, root maps and closed cusp piece}{equation.18.460}{}}
\newlabel{iv:k87:eq:RIF.2@cref}{{[equation][460][18]18.460}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:cap-dictionary}{{18.461}{679}{The source, root maps and closed cusp piece}{equation.18.461}{}}
\newlabel{iv:k87:eq:cap-dictionary@cref}{{[equation][461][18]18.461}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:period-columns}{{18.462}{679}{The source, root maps and closed cusp piece}{equation.18.462}{}}
\newlabel{iv:k87:eq:period-columns@cref}{{[equation][462][18]18.462}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:RIF.3}{{18.463}{679}{The source, root maps and closed cusp piece}{equation.18.463}{}}
\newlabel{iv:k87:eq:RIF.3@cref}{{[equation][463][18]18.463}{[1][679][]679}{}{}{}}
\newlabel{iv:k87:eq:RIF.4}{{18.464}{680}{The source, root maps and closed cusp piece}{equation.18.464}{}}
\newlabel{iv:k87:eq:RIF.4@cref}{{[equation][464][18]18.464}{[1][680][]680}{}{}{}}
\newlabel{iv:k87:eq:RIF.5}{{18.465}{680}{The source, root maps and closed cusp piece}{equation.18.465}{}}
\newlabel{iv:k87:eq:RIF.5@cref}{{[equation][465][18]18.465}{[1][680][]680}{}{}{}}
\newlabel{iv:k87:eq:product-origins}{{18.466}{680}{The source, root maps and closed cusp piece}{equation.18.466}{}}
\newlabel{iv:k87:eq:product-origins@cref}{{[equation][466][18]18.466}{[1][680][]680}{}{}{}}
\newlabel{iv:k87:eq:product-cut}{{18.467}{680}{The source, root maps and closed cusp piece}{equation.18.467}{}}
\newlabel{iv:k87:eq:product-cut@cref}{{[equation][467][18]18.467}{[1][680][]680}{}{}{}}
\newlabel{iv:k87:eq:bounded-path}{{18.468}{680}{The source, root maps and closed cusp piece}{equation.18.468}{}}
\newlabel{iv:k87:eq:bounded-path@cref}{{[equation][468][18]18.468}{[1][680][]680}{}{}{}}
\newlabel{iv:k87:part:line}{{18.12}{681}{The relative line on the completed cusp piece}{section*.418}{}}
\newlabel{iv:k87:part:line@cref}{{[subsection][12][18]18.12}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:fixed-star}{{18.469}{681}{The relative line on the completed cusp piece}{equation.18.469}{}}
\newlabel{iv:k87:eq:fixed-star@cref}{{[equation][469][18]18.469}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:shear-periods}{{18.470}{681}{The relative line on the completed cusp piece}{equation.18.470}{}}
\newlabel{iv:k87:eq:shear-periods@cref}{{[equation][470][18]18.470}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:real-periods}{{18.471}{681}{The relative line on the completed cusp piece}{equation.18.471}{}}
\newlabel{iv:k87:eq:real-periods@cref}{{[equation][471][18]18.471}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:real-period-inverse}{{18.472}{681}{The relative line on the completed cusp piece}{equation.18.472}{}}
\newlabel{iv:k87:eq:real-period-inverse@cref}{{[equation][472][18]18.472}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:real-shear}{{18.473}{681}{The relative line on the completed cusp piece}{equation.18.473}{}}
\newlabel{iv:k87:eq:real-shear@cref}{{[equation][473][18]18.473}{[1][681][]681}{}{}{}}
\newlabel{iv:k87:eq:RIF.6}{{18.474}{682}{The relative line on the completed cusp piece}{equation.18.474}{}}
\newlabel{iv:k87:eq:RIF.6@cref}{{[equation][474][18]18.474}{[1][682][]682}{}{}{}}
\newlabel{iv:k87:eq:tensor-lines}{{18.475}{682}{The relative line on the completed cusp piece}{equation.18.475}{}}
\newlabel{iv:k87:eq:tensor-lines@cref}{{[equation][475][18]18.475}{[1][682][]682}{}{}{}}
\newlabel{iv:k87:eq:relative-line}{{18.476}{682}{The relative line on the completed cusp piece}{equation.18.476}{}}
\newlabel{iv:k87:eq:relative-line@cref}{{[equation][476][18]18.476}{[1][682][]682}{}{}{}}
\newlabel{iv:k87:part:characteristic}{{18.12}{683}{The local pairing and the characteristic change}{section*.420}{}}
\newlabel{iv:k87:part:characteristic@cref}{{[subsection][12][18]18.12}{[1][682][]683}{}{}{}}
\newlabel{iv:k87:eq:calibration-seam}{{18.477}{683}{The local pairing and the characteristic change}{equation.18.477}{}}
\newlabel{iv:k87:eq:calibration-seam@cref}{{[equation][477][18]18.477}{[1][683][]683}{}{}{}}
\newlabel{iv:k87:eq:local-pairing}{{18.478}{683}{The local pairing and the characteristic change}{equation.18.478}{}}
\newlabel{iv:k87:eq:local-pairing@cref}{{[equation][478][18]18.478}{[1][683][]683}{}{}{}}
\newlabel{iv:k87:eq:tangent-collar}{{18.479}{683}{The local pairing and the characteristic change}{equation.18.479}{}}
\newlabel{iv:k87:eq:tangent-collar@cref}{{[equation][479][18]18.479}{[1][683][]683}{}{}{}}
\newlabel{iv:k87:eq:cubic-collar}{{18.480}{684}{The local pairing and the characteristic change}{equation.18.480}{}}
\newlabel{iv:k87:eq:cubic-collar@cref}{{[equation][480][18]18.480}{[1][683][]684}{}{}{}}
\newlabel{iv:k87:eq:characteristic-change}{{18.481}{684}{The local pairing and the characteristic change}{equation.18.481}{}}
\newlabel{iv:k87:eq:characteristic-change@cref}{{[equation][481][18]18.481}{[1][684][]684}{}{}{}}
\newlabel{iv:k87:eq:RIF.7}{{18.482}{684}{The local pairing and the characteristic change}{equation.18.482}{}}
\newlabel{iv:k87:eq:RIF.7@cref}{{[equation][482][18]18.482}{[1][684][]684}{}{}{}}
\newlabel{iv:k87:part:double}{{18.12}{684}{The complete ordinary product on the double}{section*.422}{}}
\newlabel{iv:k87:part:double@cref}{{[subsection][12][18]18.12}{[1][684][]684}{}{}{}}
\newlabel{iv:k87:eq:normal-contraction}{{18.483}{684}{The complete ordinary product on the double}{equation.18.483}{}}
\newlabel{iv:k87:eq:normal-contraction@cref}{{[equation][483][18]18.483}{[1][684][]684}{}{}{}}
\newlabel{iv:k87:eq:RIF.8}{{18.484}{684}{The complete ordinary product on the double}{equation.18.484}{}}
\newlabel{iv:k87:eq:RIF.8@cref}{{[equation][484][18]18.484}{[1][684][]684}{}{}{}}
\newlabel{iv:k87:eq:vertical-traces}{{18.485}{685}{The complete ordinary product on the double}{equation.18.485}{}}
\newlabel{iv:k87:eq:vertical-traces@cref}{{[equation][485][18]18.485}{[1][685][]685}{}{}{}}
\newlabel{iv:k87:eq:RIF.9}{{18.486}{685}{The complete ordinary product on the double}{equation.18.486}{}}
\newlabel{iv:k87:eq:RIF.9@cref}{{[equation][486][18]18.486}{[1][685][]685}{}{}{}}
\newlabel{iv:k87:part:fans}{{18.12}{685}{The full fan maps and the terminating factorization}{section*.424}{}}
\newlabel{iv:k87:part:fans@cref}{{[subsection][12][18]18.12}{[1][685][]685}{}{}{}}
\newlabel{iv:k87:eq:RIF.10}{{18.487}{685}{The full fan maps and the terminating factorization}{equation.18.487}{}}
\newlabel{iv:k87:eq:RIF.10@cref}{{[equation][487][18]18.487}{[1][685][]685}{}{}{}}
\newlabel{iv:k87:eq:full-character-map}{{18.488}{686}{The full fan maps and the terminating factorization}{equation.18.488}{}}
\newlabel{iv:k87:eq:full-character-map@cref}{{[equation][488][18]18.488}{[1][686][]686}{}{}{}}
\newlabel{iv:k87:eq:ruling-charts}{{18.489}{686}{The full fan maps and the terminating factorization}{equation.18.489}{}}
\newlabel{iv:k87:eq:ruling-charts@cref}{{[equation][489][18]18.489}{[1][686][]686}{}{}{}}
\newlabel{iv:k87:eq:normal-interchange}{{18.490}{686}{The full fan maps and the terminating factorization}{equation.18.490}{}}
\newlabel{iv:k87:eq:normal-interchange@cref}{{[equation][490][18]18.490}{[1][686][]686}{}{}{}}
\newlabel{iv:k87:part:reconstruction}{{18.12}{687}{The target invariants and the native reset}{section*.426}{}}
\newlabel{iv:k87:part:reconstruction@cref}{{[subsection][12][18]18.12}{[1][686][]687}{}{}{}}
\newlabel{iv:k87:eq:RIF.11}{{18.491}{687}{The target invariants and the native reset}{equation.18.491}{}}
\newlabel{iv:k87:eq:RIF.11@cref}{{[equation][491][18]18.491}{[1][686][]687}{}{}{}}
\newlabel{iv:k87:eq:RIF.12}{{18.492}{687}{The target invariants and the native reset}{equation.18.492}{}}
\newlabel{iv:k87:eq:RIF.12@cref}{{[equation][492][18]18.492}{[1][687][]687}{}{}{}}
\newlabel{iv:k87:eq:target-system}{{18.493}{687}{The target invariants and the native reset}{equation.18.493}{}}
\newlabel{iv:k87:eq:target-system@cref}{{[equation][493][18]18.493}{[1][687][]687}{}{}{}}
\newlabel{iv:k87:eq:RIF.13}{{18.494}{687}{The target invariants and the native reset}{equation.18.494}{}}
\newlabel{iv:k87:eq:RIF.13@cref}{{[equation][494][18]18.494}{[1][687][]687}{}{}{}}
\gdef \LT@vi {\LT@entry 
    {1}{34.88875pt}\LT@entry 
    {1}{18.00237pt}\LT@entry 
    {2}{52.00002pt}\LT@entry 
    {1}{25.50325pt}\LT@entry 
    {2}{29.77782pt}\LT@entry 
    {1}{25.50325pt}\LT@entry 
    {1}{25.50325pt}\LT@entry 
    {2}{49.77782pt}}
\newlabel{iv:k87:part:witnesses}{{18.12}{688}{Explicit fans for all sphere classes}{section*.428}{}}
\newlabel{iv:k87:part:witnesses@cref}{{[subsection][12][18]18.12}{[1][687][]688}{}{}{}}
\newlabel{iv:k87:eq:RIF.14}{{18.495}{688}{Explicit fans for all sphere classes}{equation.18.495}{}}
\newlabel{iv:k87:eq:RIF.14@cref}{{[equation][495][18]18.495}{[1][688][]688}{}{}{}}
\newlabel{iv:sec:source-zero-fan-returns-remainder}{{18.13}{688}{Fixed-scalar source-zero fan witnesses}{subsection.18.13}{}}
\newlabel{iv:sec:source-zero-fan-returns-remainder@cref}{{[subsection][13][18]18.13}{[1][688][]688}{}{}{}}
\newlabel{night:P3K.88}{{18.13}{688}{Fan returns for the source-zero families}{theorem.18.13}{}}
\newlabel{night:P3K.88@cref}{{[theorem][13][18]18.13}{[1][688][]688}{}{}{}}
\newlabel{iv:k88:eq:source}{{18.496}{688}{Fan returns for the source-zero families}{equation.18.496}{}}
\newlabel{iv:k88:eq:source@cref}{{[equation][496][18]18.496}{[1][688][]688}{}{}{}}
\newlabel{iv:k88:eq:branches}{{18.497}{688}{Fan returns for the source-zero families}{equation.18.497}{}}
\newlabel{iv:k88:eq:branches@cref}{{[equation][497][18]18.497}{[1][688][]688}{}{}{}}
\newlabel{iv:k88:eq:generators}{{18.498}{689}{Fan returns for the source-zero families}{equation.18.498}{}}
\newlabel{iv:k88:eq:generators@cref}{{[equation][498][18]18.498}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:part:source}{{18.13}{689}{The source, line and finite caps}{section*.430}{}}
\newlabel{iv:k88:part:source@cref}{{[subsection][13][18]18.13}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:cartier}{{18.499}{689}{The source, line and finite caps}{equation.18.499}{}}
\newlabel{iv:k88:eq:cartier@cref}{{[equation][499][18]18.499}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:primitive}{{18.500}{689}{The source, line and finite caps}{equation.18.500}{}}
\newlabel{iv:k88:eq:primitive@cref}{{[equation][500][18]18.500}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:suspension}{{18.501}{689}{The source, line and finite caps}{equation.18.501}{}}
\newlabel{iv:k88:eq:suspension@cref}{{[equation][501][18]18.501}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:reduced-root}{{18.502}{689}{The source, line and finite caps}{equation.18.502}{}}
\newlabel{iv:k88:eq:reduced-root@cref}{{[equation][502][18]18.502}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:reduced-square}{{18.503}{689}{The source, line and finite caps}{equation.18.503}{}}
\newlabel{iv:k88:eq:reduced-square@cref}{{[equation][503][18]18.503}{[1][689][]689}{}{}{}}
\newlabel{iv:k88:eq:good-square}{{18.504}{690}{The source, line and finite caps}{equation.18.504}{}}
\newlabel{iv:k88:eq:good-square@cref}{{[equation][504][18]18.504}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:eq:finite-character}{{18.505}{690}{The source, line and finite caps}{equation.18.505}{}}
\newlabel{iv:k88:eq:finite-character@cref}{{[equation][505][18]18.505}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:part:periods}{{18.13}{690}{Period and character maps}{section*.432}{}}
\newlabel{iv:k88:part:periods@cref}{{[subsection][13][18]18.13}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:eq:tate-units}{{18.506}{690}{Period and character maps}{equation.18.506}{}}
\newlabel{iv:k88:eq:tate-units@cref}{{[equation][506][18]18.506}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:eq:periods}{{18.507}{690}{Period and character maps}{equation.18.507}{}}
\newlabel{iv:k88:eq:periods@cref}{{[equation][507][18]18.507}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:eq:windings}{{18.508}{690}{Period and character maps}{equation.18.508}{}}
\newlabel{iv:k88:eq:windings@cref}{{[equation][508][18]18.508}{[1][690][]690}{}{}{}}
\newlabel{iv:k88:eq:ZB.1}{{18.509}{691}{Period and character maps}{equation.18.509}{}}
\newlabel{iv:k88:eq:ZB.1@cref}{{[equation][509][18]18.509}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:eq:character-arrows}{{18.510}{691}{Period and character maps}{equation.18.510}{}}
\newlabel{iv:k88:eq:character-arrows@cref}{{[equation][510][18]18.510}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:eq:exterior-square}{{18.511}{691}{Period and character maps}{equation.18.511}{}}
\newlabel{iv:k88:eq:exterior-square@cref}{{[equation][511][18]18.511}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:part:rulings}{{18.13}{691}{The ruling and normal maps}{section*.434}{}}
\newlabel{iv:k88:part:rulings@cref}{{[subsection][13][18]18.13}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:eq:ZB.2}{{18.512}{691}{The ruling and normal maps}{equation.18.512}{}}
\newlabel{iv:k88:eq:ZB.2@cref}{{[equation][512][18]18.512}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:eq:ZB.3}{{18.513}{691}{The ruling and normal maps}{equation.18.513}{}}
\newlabel{iv:k88:eq:ZB.3@cref}{{[equation][513][18]18.513}{[1][691][]691}{}{}{}}
\newlabel{iv:k88:eq:ZB.4}{{18.514}{692}{The Cox coefficient square}{equation.18.514}{}}
\newlabel{iv:k88:eq:ZB.4@cref}{{[equation][514][18]18.514}{[1][692][]692}{}{}{}}
\newlabel{iv:k88:eq:normal-arrows}{{18.515}{693}{The Cox coefficient square}{equation.18.515}{}}
\newlabel{iv:k88:eq:normal-arrows@cref}{{[equation][515][18]18.515}{[1][693][]693}{}{}{}}
\newlabel{iv:k88:eq:polar}{{18.516}{693}{The Cox coefficient square}{equation.18.516}{}}
\newlabel{iv:k88:eq:polar@cref}{{[equation][516][18]18.516}{[1][693][]693}{}{}{}}
\newlabel{iv:k88:part:ordinary}{{18.13}{693}{The ordinary product and the initial pair}{section*.437}{}}
\newlabel{iv:k88:part:ordinary@cref}{{[subsection][13][18]18.13}{[1][693][]693}{}{}{}}
\newlabel{iv:k88:eq:physical-return}{{18.517}{694}{The ordinary product and the initial pair}{equation.18.517}{}}
\newlabel{iv:k88:eq:physical-return@cref}{{[equation][517][18]18.517}{[1][694][]694}{}{}{}}
\newlabel{iv:k88:eq:normal-ratios}{{18.518}{694}{The ordinary product and the initial pair}{equation.18.518}{}}
\newlabel{iv:k88:eq:normal-ratios@cref}{{[equation][518][18]18.518}{[1][694][]694}{}{}{}}
\newlabel{iv:k88:eq:normal-contraction}{{18.519}{694}{The ordinary product and the initial pair}{equation.18.519}{}}
\newlabel{iv:k88:eq:normal-contraction@cref}{{[equation][519][18]18.519}{[1][694][]694}{}{}{}}
\newlabel{iv:k88:eq:native-hopf}{{18.520}{694}{The ordinary product and the initial pair}{equation.18.520}{}}
\newlabel{iv:k88:eq:native-hopf@cref}{{[equation][520][18]18.520}{[1][694][]694}{}{}{}}
\newlabel{iv:k88:part:prisms}{{18.13}{695}{The full prism equations}{section*.439}{}}
\newlabel{iv:k88:part:prisms@cref}{{[subsection][13][18]18.13}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:eq:ZB.5}{{18.521}{695}{The full prism equations}{equation.18.521}{}}
\newlabel{iv:k88:eq:ZB.5@cref}{{[equation][521][18]18.521}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:eq:ZB.6}{{18.522}{695}{The full prism equations}{equation.18.522}{}}
\newlabel{iv:k88:eq:ZB.6@cref}{{[equation][522][18]18.522}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:eq:ZB.7}{{18.523}{695}{The full prism equations}{equation.18.523}{}}
\newlabel{iv:k88:eq:ZB.7@cref}{{[equation][523][18]18.523}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:part:reset}{{18.13}{695}{The selected ruling and its target}{section*.441}{}}
\newlabel{iv:k88:part:reset@cref}{{[subsection][13][18]18.13}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:eq:link}{{18.524}{695}{The selected ruling and its target}{equation.18.524}{}}
\newlabel{iv:k88:eq:link@cref}{{[equation][524][18]18.524}{[1][695][]695}{}{}{}}
\newlabel{iv:k88:eq:ZB.8}{{18.525}{698}{The selected ruling and its target}{equation.18.525}{}}
\newlabel{iv:k88:eq:ZB.8@cref}{{[equation][525][18]18.525}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:eq:double-dictionary}{{18.526}{698}{The selected ruling and its target}{equation.18.526}{}}
\newlabel{iv:k88:eq:double-dictionary@cref}{{[equation][526][18]18.526}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:eq:ZB.9}{{18.527}{698}{The selected ruling and its target}{equation.18.527}{}}
\newlabel{iv:k88:eq:ZB.9@cref}{{[equation][527][18]18.527}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:eq:constants}{{18.528}{698}{The selected ruling and its target}{equation.18.528}{}}
\newlabel{iv:k88:eq:constants@cref}{{[equation][528][18]18.528}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:eq:ZB.10}{{18.529}{698}{The selected ruling and its target}{equation.18.529}{}}
\newlabel{iv:k88:eq:ZB.10@cref}{{[equation][529][18]18.529}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:part:witnesses}{{18.13}{698}{The words and residue witnesses}{section*.443}{}}
\newlabel{iv:k88:part:witnesses@cref}{{[subsection][13][18]18.13}{[1][698][]698}{}{}{}}
\newlabel{iv:k88:eq:positive-sector}{{18.530}{698}{The words and residue witnesses}{equation.18.530}{}}
\newlabel{iv:k88:eq:positive-sector@cref}{{[equation][530][18]18.530}{[1][698][]698}{}{}{}}
\gdef \LT@vii {\LT@entry 
    {1}{31.06316pt}\LT@entry 
    {3}{63.73862pt}\LT@entry 
    {3}{85.00014pt}\LT@entry 
    {3}{33.37497pt}}
\newlabel{iv:k88:table:good}{{7}{699}{Good branch: \(a=1\), \(b=2\)}{table.7}{}}
\newlabel{iv:k88:table:good@cref}{{[table][7][]7}{[1][699][]699}{}{}{}}
\gdef \LT@viii {\LT@entry 
    {1}{31.06316pt}\LT@entry 
    {3}{63.73862pt}\LT@entry 
    {3}{85.00014pt}\LT@entry 
    {3}{33.37497pt}}
\newlabel{iv:k88:table:reduced}{{8}{700}{Reduced branch: \(a=2\), \(b=1\)}{table.8}{}}
\newlabel{iv:k88:table:reduced@cref}{{[table][8][]8}{[1][700][]700}{}{}{}}
\newlabel{iv:sec:source-zero-vertical-all-fans-remainder}{{18.14}{700}{Vertical source-zero fan characteristics}{subsection.18.14}{}}
\newlabel{iv:sec:source-zero-vertical-all-fans-remainder@cref}{{[subsection][14][18]18.14}{[1][700][]700}{}{}{}}
\newlabel{night:P3K.89}{{18.14}{700}{Integer characteristics of source-zero vertical fans}{theorem.18.14}{}}
\newlabel{night:P3K.89@cref}{{[theorem][14][18]18.14}{[1][700][]700}{}{}{}}
\newlabel{iv:k89:eq:source}{{18.531}{700}{Integer characteristics of source-zero vertical fans}{equation.18.531}{}}
\newlabel{iv:k89:eq:source@cref}{{[equation][531][18]18.531}{[1][700][]700}{}{}{}}
\newlabel{iv:k89:eq:branches}{{18.532}{700}{Integer characteristics of source-zero vertical fans}{equation.18.532}{}}
\newlabel{iv:k89:eq:branches@cref}{{[equation][532][18]18.532}{[1][700][]700}{}{}{}}
\newlabel{iv:k89:eq:polynomial}{{18.533}{701}{Integer characteristics of source-zero vertical fans}{equation.18.533}{}}
\newlabel{iv:k89:eq:polynomial@cref}{{[equation][533][18]18.533}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:eq:fixed-pair}{{18.534}{701}{Integer characteristics of source-zero vertical fans}{equation.18.534}{}}
\newlabel{iv:k89:eq:fixed-pair@cref}{{[equation][534][18]18.534}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:eq:coupled-pair}{{18.535}{701}{Integer characteristics of source-zero vertical fans}{equation.18.535}{}}
\newlabel{iv:k89:eq:coupled-pair@cref}{{[equation][535][18]18.535}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:eq:ordinary-pair}{{18.536}{701}{Integer characteristics of source-zero vertical fans}{equation.18.536}{}}
\newlabel{iv:k89:eq:ordinary-pair@cref}{{[equation][536][18]18.536}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:part:source}{{18.14}{701}{Full periods and the source comparison}{section*.445}{}}
\newlabel{iv:k89:part:source@cref}{{[subsection][14][18]18.14}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:eq:periods}{{18.537}{701}{Full periods and the source comparison}{equation.18.537}{}}
\newlabel{iv:k89:eq:periods@cref}{{[equation][537][18]18.537}{[1][701][]701}{}{}{}}
\newlabel{iv:k89:eq:VZ.1}{{18.538}{702}{Full periods and the source comparison}{equation.18.538}{}}
\newlabel{iv:k89:eq:VZ.1@cref}{{[equation][538][18]18.538}{[1][701][]702}{}{}{}}
\newlabel{iv:k89:eq:VZ.2}{{18.539}{702}{Full periods and the source comparison}{equation.18.539}{}}
\newlabel{iv:k89:eq:VZ.2@cref}{{[equation][539][18]18.539}{[1][702][]702}{}{}{}}
\newlabel{iv:k89:eq:VZ.3}{{18.540}{702}{Full periods and the source comparison}{equation.18.540}{}}
\newlabel{iv:k89:eq:VZ.3@cref}{{[equation][540][18]18.540}{[1][702][]702}{}{}{}}
\newlabel{iv:k89:eq:VZ.4}{{18.541}{702}{Full periods and the source comparison}{equation.18.541}{}}
\newlabel{iv:k89:eq:VZ.4@cref}{{[equation][541][18]18.541}{[1][702][]702}{}{}{}}
\newlabel{iv:k89:eq:height}{{18.542}{702}{Full periods and the source comparison}{equation.18.542}{}}
\newlabel{iv:k89:eq:height@cref}{{[equation][542][18]18.542}{[1][702][]702}{}{}{}}
\newlabel{iv:k89:eq:VZ.5}{{18.543}{703}{Full periods and the source comparison}{equation.18.543}{}}
\newlabel{iv:k89:eq:VZ.5@cref}{{[equation][543][18]18.543}{[1][703][]703}{}{}{}}
\newlabel{iv:k89:part:hopf}{{18.14}{703}{The normal phase and its Hopf degree}{section*.447}{}}
\newlabel{iv:k89:part:hopf@cref}{{[subsection][14][18]18.14}{[1][703][]703}{}{}{}}
\newlabel{iv:k89:eq:VZ.6}{{18.544}{703}{The normal phase and its Hopf degree}{equation.18.544}{}}
\newlabel{iv:k89:eq:VZ.6@cref}{{[equation][544][18]18.544}{[1][703][]703}{}{}{}}
\newlabel{iv:k89:eq:VZ.7}{{18.545}{704}{The normal phase and its Hopf degree}{equation.18.545}{}}
\newlabel{iv:k89:eq:VZ.7@cref}{{[equation][545][18]18.545}{[1][703][]704}{}{}{}}
\newlabel{iv:k89:eq:VZ.8}{{18.546}{704}{The normal phase and its Hopf degree}{equation.18.546}{}}
\newlabel{iv:k89:eq:VZ.8@cref}{{[equation][546][18]18.546}{[1][704][]704}{}{}{}}
\newlabel{iv:k89:part:line}{{18.14}{704}{Integral line and boundary comparisons}{section*.449}{}}
\newlabel{iv:k89:part:line@cref}{{[subsection][14][18]18.14}{[1][704][]704}{}{}{}}
\newlabel{iv:k89:eq:VZ.9}{{18.547}{704}{Integral line and boundary comparisons}{equation.18.547}{}}
\newlabel{iv:k89:eq:VZ.9@cref}{{[equation][547][18]18.547}{[1][704][]704}{}{}{}}
\newlabel{iv:k89:eq:VZ.10}{{18.548}{704}{Integral line and boundary comparisons}{equation.18.548}{}}
\newlabel{iv:k89:eq:VZ.10@cref}{{[equation][548][18]18.548}{[1][704][]704}{}{}{}}
\newlabel{iv:k89:eq:VZ.11}{{18.549}{704}{Integral line and boundary comparisons}{equation.18.549}{}}
\newlabel{iv:k89:eq:VZ.11@cref}{{[equation][549][18]18.549}{[1][704][]704}{}{}{}}
\newlabel{iv:k89:eq:VZ.12}{{18.550}{705}{Integral line and boundary comparisons}{equation.18.550}{}}
\newlabel{iv:k89:eq:VZ.12@cref}{{[equation][550][18]18.550}{[1][705][]705}{}{}{}}
\newlabel{iv:k89:eq:VZ.13}{{18.551}{705}{Integral line and boundary comparisons}{equation.18.551}{}}
\newlabel{iv:k89:eq:VZ.13@cref}{{[equation][551][18]18.551}{[1][705][]705}{}{}{}}
\newlabel{iv:k89:eq:VZ.14}{{18.552}{705}{Integral line and boundary comparisons}{equation.18.552}{}}
\newlabel{iv:k89:eq:VZ.14@cref}{{[equation][552][18]18.552}{[1][705][]705}{}{}{}}
\newlabel{iv:k89:part:tangent}{{18.14}{706}{The tangent connection on the whole collar}{section*.451}{}}
\newlabel{iv:k89:part:tangent@cref}{{[subsection][14][18]18.14}{[1][706][]706}{}{}{}}
\newlabel{iv:k89:eq:VZ.15}{{18.553}{706}{The tangent connection on the whole collar}{equation.18.553}{}}
\newlabel{iv:k89:eq:VZ.15@cref}{{[equation][553][18]18.553}{[1][706][]706}{}{}{}}
\newlabel{iv:k89:eq:VZ.16}{{18.554}{706}{The tangent connection on the whole collar}{equation.18.554}{}}
\newlabel{iv:k89:eq:VZ.16@cref}{{[equation][554][18]18.554}{[1][706][]706}{}{}{}}
\newlabel{iv:k89:eq:VZ.17}{{18.555}{706}{The tangent connection on the whole collar}{equation.18.555}{}}
\newlabel{iv:k89:eq:VZ.17@cref}{{[equation][555][18]18.555}{[1][706][]706}{}{}{}}
\newlabel{iv:k89:part:pairings}{{18.14}{707}{The four relative interior pairings}{section*.453}{}}
\newlabel{iv:k89:part:pairings@cref}{{[subsection][14][18]18.14}{[1][707][]707}{}{}{}}
\newlabel{iv:k89:eq:VZ.18}{{18.556}{707}{The four relative interior pairings}{equation.18.556}{}}
\newlabel{iv:k89:eq:VZ.18@cref}{{[equation][556][18]18.556}{[1][707][]707}{}{}{}}
\newlabel{iv:k89:eq:VZ.19}{{18.557}{707}{The four relative interior pairings}{equation.18.557}{}}
\newlabel{iv:k89:eq:VZ.19@cref}{{[equation][557][18]18.557}{[1][707][]707}{}{}{}}
\newlabel{iv:k89:eq:VZ.20}{{18.558}{708}{The four relative interior pairings}{equation.18.558}{}}
\newlabel{iv:k89:eq:VZ.20@cref}{{[equation][558][18]18.558}{[1][708][]708}{}{}{}}
\newlabel{iv:k89:eq:VZ.21}{{18.559}{708}{The four relative interior pairings}{equation.18.559}{}}
\newlabel{iv:k89:eq:VZ.21@cref}{{[equation][559][18]18.559}{[1][708][]708}{}{}{}}
\newlabel{iv:k89:eq:nodal-clutch}{{18.560}{709}{The four relative interior pairings}{equation.18.560}{}}
\newlabel{iv:k89:eq:nodal-clutch@cref}{{[equation][560][18]18.560}{[1][708][]709}{}{}{}}
\newlabel{iv:k89:part:cap}{{18.14}{709}{The cap clutch and the Euler collar}{section*.455}{}}
\newlabel{iv:k89:part:cap@cref}{{[subsection][14][18]18.14}{[1][709][]709}{}{}{}}
\newlabel{iv:k89:eq:VZ.22}{{18.561}{709}{The cap clutch and the Euler collar}{equation.18.561}{}}
\newlabel{iv:k89:eq:VZ.22@cref}{{[equation][561][18]18.561}{[1][709][]709}{}{}{}}
\newlabel{iv:k89:eq:VZ.23}{{18.562}{710}{The cap clutch and the Euler collar}{equation.18.562}{}}
\newlabel{iv:k89:eq:VZ.23@cref}{{[equation][562][18]18.562}{[1][710][]710}{}{}{}}
\newlabel{iv:k89:eq:VZ.24}{{18.563}{710}{The cap clutch and the Euler collar}{equation.18.563}{}}
\newlabel{iv:k89:eq:VZ.24@cref}{{[equation][563][18]18.563}{[1][710][]710}{}{}{}}
\newlabel{iv:k89:eq:VZ.25}{{18.564}{710}{The cap clutch and the Euler collar}{equation.18.564}{}}
\newlabel{iv:k89:eq:VZ.25@cref}{{[equation][564][18]18.564}{[1][710][]710}{}{}{}}
\newlabel{iv:k89:eq:VZ.26}{{18.565}{710}{The cap clutch and the Euler collar}{equation.18.565}{}}
\newlabel{iv:k89:eq:VZ.26@cref}{{[equation][565][18]18.565}{[1][710][]710}{}{}{}}
\newlabel{iv:k89:part:fixed}{{18.14}{711}{The fixed-scalar integer pair}{section*.457}{}}
\newlabel{iv:k89:part:fixed@cref}{{[subsection][14][18]18.14}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:eq:VZ.27}{{18.566}{711}{The fixed-scalar integer pair}{equation.18.566}{}}
\newlabel{iv:k89:eq:VZ.27@cref}{{[equation][566][18]18.566}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:eq:VZ.28}{{18.567}{711}{The fixed-scalar integer pair}{equation.18.567}{}}
\newlabel{iv:k89:eq:VZ.28@cref}{{[equation][567][18]18.567}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:eq:VZ.29}{{18.568}{711}{The fixed-scalar integer pair}{equation.18.568}{}}
\newlabel{iv:k89:eq:VZ.29@cref}{{[equation][568][18]18.568}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:part:phase}{{18.14}{711}{The four edges of the source-scalar square}{section*.459}{}}
\newlabel{iv:k89:part:phase@cref}{{[subsection][14][18]18.14}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:eq:VZ.30}{{18.569}{711}{The four edges of the source-scalar square}{equation.18.569}{}}
\newlabel{iv:k89:eq:VZ.30@cref}{{[equation][569][18]18.569}{[1][711][]711}{}{}{}}
\newlabel{iv:k89:eq:VZ.31}{{18.570}{712}{The four edges of the source-scalar square}{equation.18.570}{}}
\newlabel{iv:k89:eq:VZ.31@cref}{{[equation][570][18]18.570}{[1][712][]712}{}{}{}}
\newlabel{iv:k89:eq:VZ.32}{{18.571}{712}{The four edges of the source-scalar square}{equation.18.571}{}}
\newlabel{iv:k89:eq:VZ.32@cref}{{[equation][571][18]18.571}{[1][712][]712}{}{}{}}
\newlabel{iv:k89:eq:VZ.33}{{18.572}{712}{The four edges of the source-scalar square}{equation.18.572}{}}
\newlabel{iv:k89:eq:VZ.33@cref}{{[equation][572][18]18.572}{[1][712][]712}{}{}{}}
\newlabel{iv:k89:eq:VZ.34}{{18.573}{713}{The four edges of the source-scalar square}{equation.18.573}{}}
\newlabel{iv:k89:eq:VZ.34@cref}{{[equation][573][18]18.573}{[1][713][]713}{}{}{}}
\newlabel{iv:k89:eq:VZ.35}{{18.574}{713}{The four edges of the source-scalar square}{equation.18.574}{}}
\newlabel{iv:k89:eq:VZ.35@cref}{{[equation][574][18]18.574}{[1][713][]713}{}{}{}}
\newlabel{iv:k89:part:coupled}{{18.14}{713}{Integer scalar winding and the coupled return}{section*.461}{}}
\newlabel{iv:k89:part:coupled@cref}{{[subsection][14][18]18.14}{[1][713][]713}{}{}{}}
\newlabel{iv:k89:eq:VZ.36}{{18.575}{713}{Integer scalar winding and the coupled return}{equation.18.575}{}}
\newlabel{iv:k89:eq:VZ.36@cref}{{[equation][575][18]18.575}{[1][713][]713}{}{}{}}
\newlabel{iv:k89:eq:phase-laps}{{18.576}{713}{Integer scalar winding and the coupled return}{equation.18.576}{}}
\newlabel{iv:k89:eq:phase-laps@cref}{{[equation][576][18]18.576}{[1][713][]713}{}{}{}}
\newlabel{iv:k89:eq:VZ.37}{{18.577}{714}{Integer scalar winding and the coupled return}{equation.18.577}{}}
\newlabel{iv:k89:eq:VZ.37@cref}{{[equation][577][18]18.577}{[1][714][]714}{}{}{}}
\newlabel{iv:k89:eq:VZ.38}{{18.578}{715}{Integer scalar winding and the coupled return}{equation.18.578}{}}
\newlabel{iv:k89:eq:VZ.38@cref}{{[equation][578][18]18.578}{[1][714][]715}{}{}{}}
\newlabel{iv:k89:eq:VZ.39}{{18.579}{715}{Integer scalar winding and the coupled return}{equation.18.579}{}}
\newlabel{iv:k89:eq:VZ.39@cref}{{[equation][579][18]18.579}{[1][715][]715}{}{}{}}
\newlabel{iv:k89:eq:VZ.40}{{18.580}{715}{Integer scalar winding and the coupled return}{equation.18.580}{}}
\newlabel{iv:k89:eq:VZ.40@cref}{{[equation][580][18]18.580}{[1][715][]715}{}{}{}}
\newlabel{iv:k89:part:ordinary}{{18.14}{715}{The ordinary fixed seed}{section*.463}{}}
\newlabel{iv:k89:part:ordinary@cref}{{[subsection][14][18]18.14}{[1][715][]715}{}{}{}}
\newlabel{iv:k89:eq:VZ.41}{{18.581}{715}{The ordinary fixed seed}{equation.18.581}{}}
\newlabel{iv:k89:eq:VZ.41@cref}{{[equation][581][18]18.581}{[1][715][]715}{}{}{}}
\newlabel{iv:sec:source-zero-all-fans-remainder}{{18.15}{715}{Arbitrary source-zero fan returns}{subsection.18.15}{}}
\newlabel{iv:sec:source-zero-all-fans-remainder@cref}{{[subsection][15][18]18.15}{[1][715][]715}{}{}{}}
\newlabel{night:P3K.90}{{18.15}{715}{Returns for arbitrary source-zero fans}{theorem.18.15}{}}
\newlabel{night:P3K.90@cref}{{[theorem][15][18]18.15}{[1][715][]715}{}{}{}}
\newlabel{iv:k90:eq:source}{{18.582}{715}{Returns for arbitrary source-zero fans}{equation.18.582}{}}
\newlabel{iv:k90:eq:source@cref}{{[equation][582][18]18.582}{[1][715][]715}{}{}{}}
\newlabel{iv:k90:eq:ZA.1}{{18.583}{716}{Returns for arbitrary source-zero fans}{equation.18.583}{}}
\newlabel{iv:k90:eq:ZA.1@cref}{{[equation][583][18]18.583}{[1][716][]716}{}{}{}}
\newlabel{iv:k90:eq:ZA.2}{{18.584}{716}{Returns for arbitrary source-zero fans}{equation.18.584}{}}
\newlabel{iv:k90:eq:ZA.2@cref}{{[equation][584][18]18.584}{[1][716][]716}{}{}{}}
\newlabel{iv:k90:part:source}{{18.15}{716}{Source, Cartier line and cap maps}{section*.465}{}}
\newlabel{iv:k90:part:source@cref}{{[subsection][15][18]18.15}{[1][716][]716}{}{}{}}
\newlabel{iv:k90:eq:cartier}{{18.585}{716}{Source, Cartier line and cap maps}{equation.18.585}{}}
\newlabel{iv:k90:eq:cartier@cref}{{[equation][585][18]18.585}{[1][716][]716}{}{}{}}
\newlabel{iv:k90:eq:cap-squares}{{18.586}{717}{Source, Cartier line and cap maps}{equation.18.586}{}}
\newlabel{iv:k90:eq:cap-squares@cref}{{[equation][586][18]18.586}{[1][716][]717}{}{}{}}
\newlabel{iv:k90:part:closing}{{18.15}{717}{The source-scalar cut and its closing}{section*.467}{}}
\newlabel{iv:k90:part:closing@cref}{{[subsection][15][18]18.15}{[1][717][]717}{}{}{}}
\newlabel{iv:k90:eq:root-closing}{{18.587}{717}{The source-scalar cut and its closing}{equation.18.587}{}}
\newlabel{iv:k90:eq:root-closing@cref}{{[equation][587][18]18.587}{[1][717][]717}{}{}{}}
\newlabel{iv:k90:eq:endpoint-square}{{18.588}{717}{The source-scalar cut and its closing}{equation.18.588}{}}
\newlabel{iv:k90:eq:endpoint-square@cref}{{[equation][588][18]18.588}{[1][717][]717}{}{}{}}
\newlabel{iv:k90:eq:ZA.3}{{18.589}{717}{The source-scalar cut and its closing}{equation.18.589}{}}
\newlabel{iv:k90:eq:ZA.3@cref}{{[equation][589][18]18.589}{[1][717][]717}{}{}{}}
\newlabel{iv:k90:eq:collar-seam}{{18.590}{718}{The source-scalar cut and its closing}{equation.18.590}{}}
\newlabel{iv:k90:eq:collar-seam@cref}{{[equation][590][18]18.590}{[1][717][]718}{}{}{}}
\newlabel{iv:k90:eq:edge-cap}{{18.591}{718}{The source-scalar cut and its closing}{equation.18.591}{}}
\newlabel{iv:k90:eq:edge-cap@cref}{{[equation][591][18]18.591}{[1][718][]718}{}{}{}}
\newlabel{iv:k90:part:factorization}{{18.15}{719}{Identical fans and a terminating word}{section*.469}{}}
\newlabel{iv:k90:part:factorization@cref}{{[subsection][15][18]18.15}{[1][718][]719}{}{}{}}
\newlabel{iv:k90:eq:identical-triangles}{{18.592}{719}{Identical fans and a terminating word}{equation.18.592}{}}
\newlabel{iv:k90:eq:identical-triangles@cref}{{[equation][592][18]18.592}{[1][718][]719}{}{}{}}
\newlabel{iv:k90:eq:ZA.4}{{18.593}{719}{Identical fans and a terminating word}{equation.18.593}{}}
\newlabel{iv:k90:eq:ZA.4@cref}{{[equation][593][18]18.593}{[1][719][]719}{}{}{}}
\newlabel{iv:k90:eq:ZA.5}{{18.594}{719}{Identical fans and a terminating word}{equation.18.594}{}}
\newlabel{iv:k90:eq:ZA.5@cref}{{[equation][594][18]18.594}{[1][719][]719}{}{}{}}
\newlabel{iv:k90:part:periods}{{18.15}{719}{Full period and exterior maps}{section*.471}{}}
\newlabel{iv:k90:part:periods@cref}{{[subsection][15][18]18.15}{[1][719][]719}{}{}{}}
\newlabel{iv:k90:eq:multiplier-inverse}{{18.595}{720}{Full period and exterior maps}{equation.18.595}{}}
\newlabel{iv:k90:eq:multiplier-inverse@cref}{{[equation][595][18]18.595}{[1][720][]720}{}{}{}}
\newlabel{iv:k90:eq:exterior-square}{{18.596}{720}{Full period and exterior maps}{equation.18.596}{}}
\newlabel{iv:k90:eq:exterior-square@cref}{{[equation][596][18]18.596}{[1][720][]720}{}{}{}}
\newlabel{iv:k90:part:rulings}{{18.15}{720}{Both ruling maps and their coefficient squares}{section*.473}{}}
\newlabel{iv:k90:part:rulings@cref}{{[subsection][15][18]18.15}{[1][720][]720}{}{}{}}
\newlabel{iv:k90:eq:ruling-arrows}{{18.597}{720}{Both ruling maps and their coefficient squares}{equation.18.597}{}}
\newlabel{iv:k90:eq:ruling-arrows@cref}{{[equation][597][18]18.597}{[1][720][]720}{}{}{}}
\newlabel{iv:k90:eq:cox-maps}{{18.598}{721}{Both ruling maps and their coefficient squares}{equation.18.598}{}}
\newlabel{iv:k90:eq:cox-maps@cref}{{[equation][598][18]18.598}{[1][720][]721}{}{}{}}
\newlabel{iv:k90:eq:ruling-coefficients}{{18.599}{721}{Both ruling maps and their coefficient squares}{equation.18.599}{}}
\newlabel{iv:k90:eq:ruling-coefficients@cref}{{[equation][599][18]18.599}{[1][721][]721}{}{}{}}
\newlabel{iv:k90:part:normal}{{18.15}{722}{Normal tubes and the compact comparison}{section*.475}{}}
\newlabel{iv:k90:part:normal@cref}{{[subsection][15][18]18.15}{[1][721][]722}{}{}{}}
\newlabel{iv:k90:eq:normal-polar}{{18.600}{722}{Normal tubes and the compact comparison}{equation.18.600}{}}
\newlabel{iv:k90:eq:normal-polar@cref}{{[equation][600][18]18.600}{[1][722][]722}{}{}{}}
\newlabel{iv:k90:part:ordinary}{{18.15}{722}{Physical orientation and the ordinary double}{section*.477}{}}
\newlabel{iv:k90:part:ordinary@cref}{{[subsection][15][18]18.15}{[1][722][]722}{}{}{}}
\newlabel{iv:k90:eq:physical-return}{{18.601}{722}{Physical orientation and the ordinary double}{equation.18.601}{}}
\newlabel{iv:k90:eq:physical-return@cref}{{[equation][601][18]18.601}{[1][722][]722}{}{}{}}
\newlabel{iv:k90:eq:ZA.6}{{18.602}{723}{Physical orientation and the ordinary double}{equation.18.602}{}}
\newlabel{iv:k90:eq:ZA.6@cref}{{[equation][602][18]18.602}{[1][723][]723}{}{}{}}
\newlabel{iv:k90:eq:ZA.7}{{18.603}{723}{Physical orientation and the ordinary double}{equation.18.603}{}}
\newlabel{iv:k90:eq:ZA.7@cref}{{[equation][603][18]18.603}{[1][723][]723}{}{}{}}
\newlabel{iv:k90:eq:normal-contraction}{{18.604}{723}{Physical orientation and the ordinary double}{equation.18.604}{}}
\newlabel{iv:k90:eq:normal-contraction@cref}{{[equation][604][18]18.604}{[1][723][]723}{}{}{}}
\newlabel{iv:k90:part:seed}{{18.15}{724}{The full vertical seed}{section*.479}{}}
\newlabel{iv:k90:part:seed@cref}{{[subsection][15][18]18.15}{[1][724][]724}{}{}{}}
\newlabel{iv:k90:eq:double-dictionary}{{18.605}{724}{The full vertical seed}{equation.18.605}{}}
\newlabel{iv:k90:eq:double-dictionary@cref}{{[equation][605][18]18.605}{[1][724][]724}{}{}{}}
\newlabel{iv:k90:eq:ZA.8}{{18.606}{724}{The full vertical seed}{equation.18.606}{}}
\newlabel{iv:k90:eq:ZA.8@cref}{{[equation][606][18]18.606}{[1][724][]724}{}{}{}}
\newlabel{iv:k90:eq:ZA.9}{{18.607}{724}{The full vertical seed}{equation.18.607}{}}
\newlabel{iv:k90:eq:ZA.9@cref}{{[equation][607][18]18.607}{[1][724][]724}{}{}{}}
\newlabel{iv:k90:part:reindex}{{18.15}{724}{Transport of the marked integer data}{section*.481}{}}
\newlabel{iv:k90:part:reindex@cref}{{[subsection][15][18]18.15}{[1][724][]724}{}{}{}}
\newlabel{iv:k90:eq:reindex}{{18.608}{725}{Transport of the marked integer data}{equation.18.608}{}}
\newlabel{iv:k90:eq:reindex@cref}{{[equation][608][18]18.608}{[1][725][]725}{}{}{}}
\newlabel{iv:k90:part:reset}{{18.15}{725}{The selected ruling and its inverse reset}{section*.483}{}}
\newlabel{iv:k90:part:reset@cref}{{[subsection][15][18]18.15}{[1][725][]725}{}{}{}}
\newlabel{iv:k90:eq:link}{{18.609}{726}{The selected ruling and its inverse reset}{equation.18.609}{}}
\newlabel{iv:k90:eq:link@cref}{{[equation][609][18]18.609}{[1][726][]726}{}{}{}}
\newlabel{iv:k90:eq:ZA.10}{{18.610}{728}{The selected ruling and its inverse reset}{equation.18.610}{}}
\newlabel{iv:k90:eq:ZA.10@cref}{{[equation][610][18]18.610}{[1][728][]728}{}{}{}}
\newlabel{iv:k90:part:target}{{18.15}{728}{The unique complete target and the return}{section*.485}{}}
\newlabel{iv:k90:part:target@cref}{{[subsection][15][18]18.15}{[1][728][]728}{}{}{}}
\newlabel{iv:k90:eq:ZA.11}{{18.611}{728}{The unique complete target and the return}{equation.18.611}{}}
\newlabel{iv:k90:eq:ZA.11@cref}{{[equation][611][18]18.611}{[1][728][]728}{}{}{}}
\newlabel{iv:k90:eq:ZA.12}{{18.612}{728}{The unique complete target and the return}{equation.18.612}{}}
\newlabel{iv:k90:eq:ZA.12@cref}{{[equation][612][18]18.612}{[1][728][]728}{}{}{}}
\newlabel{iv:sec:k91}{{18.16}{729}{Scalar endpoints for the two-cap component source}{subsection.18.16}{}}
\newlabel{iv:sec:k91@cref}{{[subsection][16][18]18.16}{[1][729][]729}{}{}{}}
\newlabel{night:P3K.91}{{18.16}{729}{Scalar endpoints and returns for the two-cap component family}{theorem.18.16}{}}
\newlabel{night:P3K.91@cref}{{[theorem][16][18]18.16}{[1][729][]729}{}{}{}}
\newlabel{iv:k91:part:1}{{18.16}{730}{The integral groupoid with two roots}{section*.487}{}}
\newlabel{iv:k91:part:1@cref}{{[subsection][16][18]18.16}{[1][730][]730}{}{}{}}
\newlabel{iv:k91:eq:RE.3}{{18.613}{730}{The integral groupoid with two roots}{equation.18.613}{}}
\newlabel{iv:k91:eq:RE.3@cref}{{[equation][613][18]18.613}{[1][730][]730}{}{}{}}
\newlabel{iv:k91:eq:RE.4}{{18.614}{731}{The integral groupoid with two roots}{equation.18.614}{}}
\newlabel{iv:k91:eq:RE.4@cref}{{[equation][614][18]18.614}{[1][731][]731}{}{}{}}
\newlabel{iv:k91:eq:RE.5}{{18.615}{731}{The integral groupoid with two roots}{equation.18.615}{}}
\newlabel{iv:k91:eq:RE.5@cref}{{[equation][615][18]18.615}{[1][731][]731}{}{}{}}
\newlabel{iv:k91:eq:RE.6}{{18.616}{732}{The integral groupoid with two roots}{equation.18.616}{}}
\newlabel{iv:k91:eq:RE.6@cref}{{[equation][616][18]18.616}{[1][732][]732}{}{}{}}
\newlabel{iv:k91:eq:RE.7}{{18.617}{732}{The integral groupoid with two roots}{equation.18.617}{}}
\newlabel{iv:k91:eq:RE.7@cref}{{[equation][617][18]18.617}{[1][732][]732}{}{}{}}
\newlabel{iv:k91:eq:RE.8}{{18.618}{732}{The integral groupoid with two roots}{equation.18.618}{}}
\newlabel{iv:k91:eq:RE.8@cref}{{[equation][618][18]18.618}{[1][732][]732}{}{}{}}
\newlabel{iv:k91:part:2}{{18.16}{732}{Clutch redistribution and holomorphic family maps}{section*.489}{}}
\newlabel{iv:k91:part:2@cref}{{[subsection][16][18]18.16}{[1][732][]732}{}{}{}}
\newlabel{iv:k91:eq:RE.9}{{18.619}{734}{Clutch redistribution and holomorphic family maps}{equation.18.619}{}}
\newlabel{iv:k91:eq:RE.9@cref}{{[equation][619][18]18.619}{[1][734][]734}{}{}{}}
\newlabel{iv:k91:eq:RE.10}{{18.620}{734}{Clutch redistribution and holomorphic family maps}{equation.18.620}{}}
\newlabel{iv:k91:eq:RE.10@cref}{{[equation][620][18]18.620}{[1][734][]734}{}{}{}}
\newlabel{iv:k91:eq:RE.11}{{18.621}{735}{Clutch redistribution and holomorphic family maps}{equation.18.621}{}}
\newlabel{iv:k91:eq:RE.11@cref}{{[equation][621][18]18.621}{[1][735][]735}{}{}{}}
\newlabel{iv:k91:eq:RE.16}{{18.622}{735}{Clutch redistribution and holomorphic family maps}{equation.18.622}{}}
\newlabel{iv:k91:eq:RE.16@cref}{{[equation][622][18]18.622}{[1][735][]735}{}{}{}}
\newlabel{iv:k91:eq:RE.12}{{18.623}{737}{Clutch redistribution and holomorphic family maps}{equation.18.623}{}}
\newlabel{iv:k91:eq:RE.12@cref}{{[equation][623][18]18.623}{[1][737][]737}{}{}{}}
\newlabel{iv:k91:part:3}{{18.16}{739}{The base, local inverses and endpoint obstruction}{section*.491}{}}
\newlabel{iv:k91:part:3@cref}{{[subsection][16][18]18.16}{[1][739][]739}{}{}{}}
\newlabel{iv:k91:eq:field-pullback}{{18.624}{740}{The base, local inverses and endpoint obstruction}{equation.18.624}{}}
\newlabel{iv:k91:eq:field-pullback@cref}{{[equation][624][18]18.624}{[1][740][]740}{}{}{}}
\newlabel{iv:k91:eq:RE.13}{{18.625}{741}{The base, local inverses and endpoint obstruction}{equation.18.625}{}}
\newlabel{iv:k91:eq:RE.13@cref}{{[equation][625][18]18.625}{[1][741][]741}{}{}{}}
\newlabel{iv:k91:eq:RE.14}{{18.626}{741}{The base, local inverses and endpoint obstruction}{equation.18.626}{}}
\newlabel{iv:k91:eq:RE.14@cref}{{[equation][626][18]18.626}{[1][741][]741}{}{}{}}
\newlabel{iv:k91:eq:root-inverse}{{18.627}{741}{The base, local inverses and endpoint obstruction}{equation.18.627}{}}
\newlabel{iv:k91:eq:root-inverse@cref}{{[equation][627][18]18.627}{[1][741][]741}{}{}{}}
\newlabel{iv:k91:eq:RE.15}{{18.628}{741}{The base, local inverses and endpoint obstruction}{equation.18.628}{}}
\newlabel{iv:k91:eq:RE.15@cref}{{[equation][628][18]18.628}{[1][741][]741}{}{}{}}
\newlabel{iv:k91:eq:RE.17}{{18.629}{742}{The base, local inverses and endpoint obstruction}{equation.18.629}{}}
\newlabel{iv:k91:eq:RE.17@cref}{{[equation][629][18]18.629}{[1][741][]742}{}{}{}}
\newlabel{iv:k91:eq:RE.18}{{18.630}{742}{The base, local inverses and endpoint obstruction}{equation.18.630}{}}
\newlabel{iv:k91:eq:RE.18@cref}{{[equation][630][18]18.630}{[1][742][]742}{}{}{}}
\newlabel{iv:k91:eq:RE.19}{{18.631}{743}{The base, local inverses and endpoint obstruction}{equation.18.631}{}}
\newlabel{iv:k91:eq:RE.19@cref}{{[equation][631][18]18.631}{[1][742][]743}{}{}{}}
\newlabel{iv:k91:part:4}{{18.16}{743}{The endpoint of winding \(kh\)}{section*.493}{}}
\newlabel{iv:k91:part:4@cref}{{[subsection][16][18]18.16}{[1][743][]743}{}{}{}}
\newlabel{iv:k91:eq:RE.20}{{18.632}{743}{The endpoint of winding \(kh\)}{equation.18.632}{}}
\newlabel{iv:k91:eq:RE.20@cref}{{[equation][632][18]18.632}{[1][743][]743}{}{}{}}
\newlabel{iv:k91:eq:RE.21}{{18.633}{744}{The endpoint of winding \(kh\)}{equation.18.633}{}}
\newlabel{iv:k91:eq:RE.21@cref}{{[equation][633][18]18.633}{[1][744][]744}{}{}{}}
\newlabel{iv:k91:eq:RE.22}{{18.634}{745}{The endpoint of winding \(kh\)}{equation.18.634}{}}
\newlabel{iv:k91:eq:RE.22@cref}{{[equation][634][18]18.634}{[1][744][]745}{}{}{}}
\newlabel{iv:k91:eq:RE.23}{{18.635}{745}{The endpoint of winding \(kh\)}{equation.18.635}{}}
\newlabel{iv:k91:eq:RE.23@cref}{{[equation][635][18]18.635}{[1][745][]745}{}{}{}}
\newlabel{iv:k91:eq:RE.24}{{18.636}{745}{The endpoint of winding \(kh\)}{equation.18.636}{}}
\newlabel{iv:k91:eq:RE.24@cref}{{[equation][636][18]18.636}{[1][745][]745}{}{}{}}
\newlabel{iv:k91:part:5}{{18.16}{747}{Native products and endpoint returns}{section*.495}{}}
\newlabel{iv:k91:part:5@cref}{{[subsection][16][18]18.16}{[1][747][]747}{}{}{}}
\newlabel{iv:k91:eq:RE.25}{{18.637}{748}{Native products and endpoint returns}{equation.18.637}{}}
\newlabel{iv:k91:eq:RE.25@cref}{{[equation][637][18]18.637}{[1][748][]748}{}{}{}}
\newlabel{iv:k91:eq:RE.26}{{18.638}{749}{Native products and endpoint returns}{equation.18.638}{}}
\newlabel{iv:k91:eq:RE.26@cref}{{[equation][638][18]18.638}{[1][749][]749}{}{}{}}
\newlabel{iv:k91:eq:RE.27}{{18.639}{751}{Native products and endpoint returns}{equation.18.639}{}}
\newlabel{iv:k91:eq:RE.27@cref}{{[equation][639][18]18.639}{[1][751][]751}{}{}{}}
\newlabel{iv:k91:eq:RE.28}{{18.640}{753}{Native products and endpoint returns}{equation.18.640}{}}
\newlabel{iv:k91:eq:RE.28@cref}{{[equation][640][18]18.640}{[1][753][]753}{}{}{}}
\newlabel{iv:sec:k92-remainder}{{18.17}{753}{Infinity returns for the E7 families}{subsection.18.17}{}}
\newlabel{iv:sec:k92-remainder@cref}{{[subsection][17][18]18.17}{[1][753][]753}{}{}{}}
\newlabel{night:P3K.92}{{18.17}{753}{Infinity returns for the E7 families}{theorem.18.17}{}}
\newlabel{night:P3K.92@cref}{{[theorem][17][18]18.17}{[1][753][]753}{}{}{}}
\newlabel{iv:eq:K92:IFan1}{{18.641}{754}{Infinity returns for the E7 families}{equation.18.641}{}}
\newlabel{iv:eq:K92:IFan1@cref}{{[equation][641][18]18.641}{[1][754][]754}{}{}{}}
\newlabel{iv:eq:K92:IFan2}{{18.642}{754}{Infinity returns for the E7 families}{equation.18.642}{}}
\newlabel{iv:eq:K92:IFan2@cref}{{[equation][642][18]18.642}{[1][754][]754}{}{}{}}
\newlabel{iv:eq:K92:IFan3}{{18.643}{754}{Infinity returns for the E7 families}{equation.18.643}{}}
\newlabel{iv:eq:K92:IFan3@cref}{{[equation][643][18]18.643}{[1][754][]754}{}{}{}}
\newlabel{iv:proof:K92:compact}{{{{\textup  {(1)}}}}{754}{Infinity returns for the E7 families}{Item.1009}{}}
\newlabel{iv:proof:K92:compact@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][754][]754}{}{}{}}
\newlabel{iv:eq:K92:IFan4}{{18.644}{754}{Infinity returns for the E7 families}{equation.18.644}{}}
\newlabel{iv:eq:K92:IFan4@cref}{{[equation][644][18]18.644}{[1][754][]754}{}{}{}}
\newlabel{iv:eq:K92:IFan5}{{18.645}{755}{Infinity returns for the E7 families}{equation.18.645}{}}
\newlabel{iv:eq:K92:IFan5@cref}{{[equation][645][18]18.645}{[1][755][]755}{}{}{}}
\newlabel{iv:eq:K92:reduced-norm-arrow}{{18.646}{756}{Infinity returns for the E7 families}{equation.18.646}{}}
\newlabel{iv:eq:K92:reduced-norm-arrow@cref}{{[equation][646][18]18.646}{[1][756][]756}{}{}{}}
\newlabel{iv:eq:K92:IFan6}{{18.647}{757}{Infinity returns for the E7 families}{equation.18.647}{}}
\newlabel{iv:eq:K92:IFan6@cref}{{[equation][647][18]18.647}{[1][757][]757}{}{}{}}
\newlabel{iv:eq:K92:IFan7}{{18.648}{757}{Infinity returns for the E7 families}{equation.18.648}{}}
\newlabel{iv:eq:K92:IFan7@cref}{{[equation][648][18]18.648}{[1][757][]757}{}{}{}}
\newlabel{iv:proof:K92:cones}{{{{\textup  {(2)}}}}{758}{Infinity returns for the E7 families}{Item.1010}{}}
\newlabel{iv:proof:K92:cones@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][757][]758}{}{}{}}
\newlabel{iv:eq:K92:IFan8}{{18.649}{758}{Infinity returns for the E7 families}{equation.18.649}{}}
\newlabel{iv:eq:K92:IFan8@cref}{{[equation][649][18]18.649}{[1][757][]758}{}{}{}}
\newlabel{iv:eq:K92:point-tensor}{{18.650}{758}{Infinity returns for the E7 families}{equation.18.650}{}}
\newlabel{iv:eq:K92:point-tensor@cref}{{[equation][650][18]18.650}{[1][758][]758}{}{}{}}
\newlabel{iv:eq:K92:IFan9}{{18.651}{758}{Infinity returns for the E7 families}{equation.18.651}{}}
\newlabel{iv:eq:K92:IFan9@cref}{{[equation][651][18]18.651}{[1][758][]758}{}{}{}}
\newlabel{iv:eq:K92:IFan10}{{18.652}{759}{Infinity returns for the E7 families}{equation.18.652}{}}
\newlabel{iv:eq:K92:IFan10@cref}{{[equation][652][18]18.652}{[1][758][]759}{}{}{}}
\newlabel{iv:eq:K92:IFan11}{{18.653}{759}{Infinity returns for the E7 families}{equation.18.653}{}}
\newlabel{iv:eq:K92:IFan11@cref}{{[equation][653][18]18.653}{[1][759][]759}{}{}{}}
\newlabel{iv:proof:K92:finite}{{{{\textup  {(3)}}}}{759}{Infinity returns for the E7 families}{Item.1011}{}}
\newlabel{iv:proof:K92:finite@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][759][]759}{}{}{}}
\newlabel{iv:eq:K92:IFan12}{{18.654}{759}{Infinity returns for the E7 families}{equation.18.654}{}}
\newlabel{iv:eq:K92:IFan12@cref}{{[equation][654][18]18.654}{[1][759][]759}{}{}{}}
\newlabel{iv:proof:K92:infinity-source}{{{{\textup  {(4)}}}}{760}{Infinity returns for the E7 families}{Item.1012}{}}
\newlabel{iv:proof:K92:infinity-source@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][760][]760}{}{}{}}
\newlabel{iv:eq:K92:IFan13}{{18.655}{760}{Infinity returns for the E7 families}{equation.18.655}{}}
\newlabel{iv:eq:K92:IFan13@cref}{{[equation][655][18]18.655}{[1][760][]760}{}{}{}}
\newlabel{iv:eq:K92:IFan14}{{18.656}{760}{Infinity returns for the E7 families}{equation.18.656}{}}
\newlabel{iv:eq:K92:IFan14@cref}{{[equation][656][18]18.656}{[1][760][]760}{}{}{}}
\newlabel{iv:eq:K92:IFan15}{{18.657}{760}{Infinity returns for the E7 families}{equation.18.657}{}}
\newlabel{iv:eq:K92:IFan15@cref}{{[equation][657][18]18.657}{[1][760][]760}{}{}{}}
\newlabel{iv:eq:K92:IFan16}{{18.658}{760}{Infinity returns for the E7 families}{equation.18.658}{}}
\newlabel{iv:eq:K92:IFan16@cref}{{[equation][658][18]18.658}{[1][760][]760}{}{}{}}
\newlabel{iv:eq:K92:point-tensor-infinity}{{18.659}{761}{Infinity returns for the E7 families}{equation.18.659}{}}
\newlabel{iv:eq:K92:point-tensor-infinity@cref}{{[equation][659][18]18.659}{[1][761][]761}{}{}{}}
\newlabel{iv:eq:K92:infinity-line}{{18.660}{761}{Infinity returns for the E7 families}{equation.18.660}{}}
\newlabel{iv:eq:K92:infinity-line@cref}{{[equation][660][18]18.660}{[1][761][]761}{}{}{}}
\newlabel{iv:eq:K92:IFan17}{{18.661}{761}{Infinity returns for the E7 families}{equation.18.661}{}}
\newlabel{iv:eq:K92:IFan17@cref}{{[equation][661][18]18.661}{[1][761][]761}{}{}{}}
\newlabel{iv:proof:K92:infinity-closing}{{{{\textup  {(5)}}}}{761}{Infinity returns for the E7 families}{Item.1013}{}}
\newlabel{iv:proof:K92:infinity-closing@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][761][]761}{}{}{}}
\newlabel{iv:eq:K92:IFan18}{{18.662}{762}{Infinity returns for the E7 families}{equation.18.662}{}}
\newlabel{iv:eq:K92:IFan18@cref}{{[equation][662][18]18.662}{[1][762][]762}{}{}{}}
\newlabel{iv:eq:K92:IFan18a}{{18.663}{762}{Infinity returns for the E7 families}{equation.18.663}{}}
\newlabel{iv:eq:K92:IFan18a@cref}{{[equation][663][18]18.663}{[1][762][]762}{}{}{}}
\newlabel{iv:eq:K92:IFan18b}{{18.664}{762}{Infinity returns for the E7 families}{equation.18.664}{}}
\newlabel{iv:eq:K92:IFan18b@cref}{{[equation][664][18]18.664}{[1][762][]762}{}{}{}}
\newlabel{iv:eq:K92:IFan19}{{18.665}{762}{Infinity returns for the E7 families}{equation.18.665}{}}
\newlabel{iv:eq:K92:IFan19@cref}{{[equation][665][18]18.665}{[1][762][]762}{}{}{}}
\newlabel{iv:eq:K92:IFan20}{{18.666}{763}{Infinity returns for the E7 families}{equation.18.666}{}}
\newlabel{iv:eq:K92:IFan20@cref}{{[equation][666][18]18.666}{[1][763][]763}{}{}{}}
\newlabel{iv:eq:K92:parameter-cauchy}{{18.667}{763}{Infinity returns for the E7 families}{equation.18.667}{}}
\newlabel{iv:eq:K92:parameter-cauchy@cref}{{[equation][667][18]18.667}{[1][763][]763}{}{}{}}
\newlabel{iv:eq:K92:parameter-gluing}{{18.668}{763}{Infinity returns for the E7 families}{equation.18.668}{}}
\newlabel{iv:eq:K92:parameter-gluing@cref}{{[equation][668][18]18.668}{[1][763][]763}{}{}{}}
\newlabel{iv:proof:K92:loop}{{{{\textup  {(6)}}}}{764}{Infinity returns for the E7 families}{Item.1014}{}}
\newlabel{iv:proof:K92:loop@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][764][]764}{}{}{}}
\newlabel{iv:eq:K92:IFan21}{{18.669}{764}{Infinity returns for the E7 families}{equation.18.669}{}}
\newlabel{iv:eq:K92:IFan21@cref}{{[equation][669][18]18.669}{[1][764][]764}{}{}{}}
\newlabel{iv:eq:K92:IFan22}{{18.670}{764}{Infinity returns for the E7 families}{equation.18.670}{}}
\newlabel{iv:eq:K92:IFan22@cref}{{[equation][670][18]18.670}{[1][764][]764}{}{}{}}
\newlabel{iv:proof:K92:algorithm}{{{{\textup  {(7)}}}}{764}{Infinity returns for the E7 families}{Item.1015}{}}
\newlabel{iv:proof:K92:algorithm@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][764][]764}{}{}{}}
\newlabel{iv:proof:K92:values}{{{{\textup  {(8)}}}}{767}{Infinity returns for the E7 families}{Item.1016}{}}
\newlabel{iv:proof:K92:values@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][766][]767}{}{}{}}
\newlabel{iv:sec:k93-remainder}{{18.18}{767}{Infinity return formula and images}{subsection.18.18}{}}
\newlabel{iv:sec:k93-remainder@cref}{{[subsection][18][18]18.18}{[1][767][]767}{}{}{}}
\newlabel{night:P3K.93}{{18.18}{767}{Closed formula and image of the infinity return}{theorem.18.18}{}}
\newlabel{night:P3K.93@cref}{{[theorem][18][18]18.18}{[1][767][]767}{}{}{}}
\newlabel{iv:eq:K93:IC1}{{18.671}{767}{Closed formula and image of the infinity return}{equation.18.671}{}}
\newlabel{iv:eq:K93:IC1@cref}{{[equation][671][18]18.671}{[1][767][]767}{}{}{}}
\newlabel{iv:eq:K93:IC2}{{18.672}{767}{Closed formula and image of the infinity return}{equation.18.672}{}}
\newlabel{iv:eq:K93:IC2@cref}{{[equation][672][18]18.672}{[1][767][]767}{}{}{}}
\newlabel{iv:proof:K93:fans}{{{{\textup  {(1)}}}}{768}{Infinity return formula and images}{Item.1017}{}}
\newlabel{iv:proof:K93:fans@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][767][]768}{}{}{}}
\newlabel{iv:eq:K93:IC3}{{18.673}{768}{Infinity return formula and images}{equation.18.673}{}}
\newlabel{iv:eq:K93:IC3@cref}{{[equation][673][18]18.673}{[1][768][]768}{}{}{}}
\newlabel{iv:eq:K93:IC4}{{18.674}{769}{Infinity return formula and images}{equation.18.674}{}}
\newlabel{iv:eq:K93:IC4@cref}{{[equation][674][18]18.674}{[1][769][]769}{}{}{}}
\newlabel{iv:eq:K93:IC5}{{18.675}{769}{Infinity return formula and images}{equation.18.675}{}}
\newlabel{iv:eq:K93:IC5@cref}{{[equation][675][18]18.675}{[1][769][]769}{}{}{}}
\newlabel{iv:proof:K93:prisms}{{{{\textup  {(2)}}}}{769}{Infinity return formula and images}{Item.1018}{}}
\newlabel{iv:proof:K93:prisms@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][769][]769}{}{}{}}
\newlabel{iv:eq:K93:IC6}{{18.676}{770}{Infinity return formula and images}{equation.18.676}{}}
\newlabel{iv:eq:K93:IC6@cref}{{[equation][676][18]18.676}{[1][769][]770}{}{}{}}
\newlabel{iv:eq:K93:IC7}{{18.677}{770}{Infinity return formula and images}{equation.18.677}{}}
\newlabel{iv:eq:K93:IC7@cref}{{[equation][677][18]18.677}{[1][769][]770}{}{}{}}
\newlabel{iv:eq:K93:IC8}{{18.678}{770}{Infinity return formula and images}{equation.18.678}{}}
\newlabel{iv:eq:K93:IC8@cref}{{[equation][678][18]18.678}{[1][770][]770}{}{}{}}
\newlabel{iv:eq:K93:IC9}{{18.679}{770}{Infinity return formula and images}{equation.18.679}{}}
\newlabel{iv:eq:K93:IC9@cref}{{[equation][679][18]18.679}{[1][770][]770}{}{}{}}
\newlabel{iv:eq:K93:IC10}{{18.680}{770}{Infinity return formula and images}{equation.18.680}{}}
\newlabel{iv:eq:K93:IC10@cref}{{[equation][680][18]18.680}{[1][770][]770}{}{}{}}
\newlabel{iv:eq:K93:IC11}{{18.681}{770}{Infinity return formula and images}{equation.18.681}{}}
\newlabel{iv:eq:K93:IC11@cref}{{[equation][681][18]18.681}{[1][770][]770}{}{}{}}
\newlabel{iv:proof:K93:seed}{{{{\textup  {(3)}}}}{771}{Infinity return formula and images}{Item.1019}{}}
\newlabel{iv:proof:K93:seed@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][771][]771}{}{}{}}
\newlabel{iv:eq:K93:IC12}{{18.682}{772}{Infinity return formula and images}{equation.18.682}{}}
\newlabel{iv:eq:K93:IC12@cref}{{[equation][682][18]18.682}{[1][772][]772}{}{}{}}
\newlabel{iv:eq:K93:IC13}{{18.683}{772}{Infinity return formula and images}{equation.18.683}{}}
\newlabel{iv:eq:K93:IC13@cref}{{[equation][683][18]18.683}{[1][772][]772}{}{}{}}
\newlabel{iv:proof:K93:induction}{{{{\textup  {(4)}}}}{772}{Infinity return formula and images}{Item.1020}{}}
\newlabel{iv:proof:K93:induction@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][772][]772}{}{}{}}
\newlabel{iv:eq:K93:IC14}{{18.684}{772}{Infinity return formula and images}{equation.18.684}{}}
\newlabel{iv:eq:K93:IC14@cref}{{[equation][684][18]18.684}{[1][772][]772}{}{}{}}
\newlabel{iv:eq:K93:IC15}{{18.685}{773}{Infinity return formula and images}{equation.18.685}{}}
\newlabel{iv:eq:K93:IC15@cref}{{[equation][685][18]18.685}{[1][773][]773}{}{}{}}
\newlabel{iv:eq:K93:IC16}{{18.686}{773}{Infinity return formula and images}{equation.18.686}{}}
\newlabel{iv:eq:K93:IC16@cref}{{[equation][686][18]18.686}{[1][773][]773}{}{}{}}
\newlabel{iv:eq:K93:IC17}{{18.687}{773}{Infinity return formula and images}{equation.18.687}{}}
\newlabel{iv:eq:K93:IC17@cref}{{[equation][687][18]18.687}{[1][773][]773}{}{}{}}
\newlabel{iv:eq:K93:IC18}{{18.688}{773}{Infinity return formula and images}{equation.18.688}{}}
\newlabel{iv:eq:K93:IC18@cref}{{[equation][688][18]18.688}{[1][773][]773}{}{}{}}
\newlabel{iv:proof:K93:images}{{{{\textup  {(5)}}}}{774}{Infinity return formula and images}{Item.1021}{}}
\newlabel{iv:proof:K93:images@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][774][]774}{}{}{}}
\newlabel{iv:eq:K93:IC19}{{18.689}{774}{Infinity return formula and images}{equation.18.689}{}}
\newlabel{iv:eq:K93:IC19@cref}{{[equation][689][18]18.689}{[1][774][]774}{}{}{}}
\newlabel{iv:eq:K93:IC20}{{18.690}{774}{Infinity return formula and images}{equation.18.690}{}}
\newlabel{iv:eq:K93:IC20@cref}{{[equation][690][18]18.690}{[1][774][]774}{}{}{}}
\newlabel{iv:sec:k94-remainder}{{18.19}{775}{The unselected collision and its quadratic cap}{subsection.18.19}{}}
\newlabel{iv:sec:k94-remainder@cref}{{[subsection][19][18]18.19}{[1][774][]775}{}{}{}}
\newlabel{night:P3K.94}{{18.19}{775}{The unselected collision with a quadratic cap}{theorem.18.19}{}}
\newlabel{night:P3K.94@cref}{{[theorem][19][18]18.19}{[1][774][]775}{}{}{}}
\newlabel{iv:proof:K94:source}{{{{\textup  {(1)}}}}{775}{The unselected collision and its quadratic cap}{Item.1022}{}}
\newlabel{iv:proof:K94:source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][775][]775}{}{}{}}
\newlabel{iv:proof:K94:datum}{{{{\textup  {(2)}}}}{776}{The unselected collision and its quadratic cap}{Item.1023}{}}
\newlabel{iv:proof:K94:datum@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][776][]776}{}{}{}}
\newlabel{iv:eq:K94:EU1}{{18.691}{776}{The unselected collision and its quadratic cap}{equation.18.691}{}}
\newlabel{iv:eq:K94:EU1@cref}{{[equation][691][18]18.691}{[1][776][]776}{}{}{}}
\newlabel{iv:proof:K94:divisor}{{{{\textup  {(3)}}}}{776}{The unselected collision and its quadratic cap}{Item.1024}{}}
\newlabel{iv:proof:K94:divisor@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][776][]776}{}{}{}}
\newlabel{iv:eq:K94:EU2}{{18.692}{777}{The unselected collision and its quadratic cap}{equation.18.692}{}}
\newlabel{iv:eq:K94:EU2@cref}{{[equation][692][18]18.692}{[1][776][]777}{}{}{}}
\newlabel{iv:eq:K94:EU3}{{18.693}{777}{The unselected collision and its quadratic cap}{equation.18.693}{}}
\newlabel{iv:eq:K94:EU3@cref}{{[equation][693][18]18.693}{[1][777][]777}{}{}{}}
\newlabel{iv:proof:K94:root}{{{{\textup  {(4)}}}}{778}{The unselected collision and its quadratic cap}{Item.1025}{}}
\newlabel{iv:proof:K94:root@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][778][]778}{}{}{}}
\newlabel{iv:eq:K94:EU4}{{18.694}{778}{The unselected collision and its quadratic cap}{equation.18.694}{}}
\newlabel{iv:eq:K94:EU4@cref}{{[equation][694][18]18.694}{[1][778][]778}{}{}{}}
\newlabel{iv:eq:K94:EU5}{{18.695}{778}{The unselected collision and its quadratic cap}{equation.18.695}{}}
\newlabel{iv:eq:K94:EU5@cref}{{[equation][695][18]18.695}{[1][778][]778}{}{}{}}
\newlabel{iv:claim:K94:root-units}{{18.696}{779}{The unselected collision and its quadratic cap}{equation.18.696}{}}
\newlabel{iv:claim:K94:root-units@cref}{{[equation][696][18]18.696}{[1][778][]779}{}{}{}}
\newlabel{iv:eq:K94:EU6}{{18.697}{779}{The unselected collision and its quadratic cap}{equation.18.697}{}}
\newlabel{iv:eq:K94:EU6@cref}{{[equation][697][18]18.697}{[1][779][]779}{}{}{}}
\newlabel{iv:eq:K94:EU7}{{18.698}{779}{The unselected collision and its quadratic cap}{equation.18.698}{}}
\newlabel{iv:eq:K94:EU7@cref}{{[equation][698][18]18.698}{[1][779][]779}{}{}{}}
\newlabel{iv:proof:K94:graph}{{{{\textup  {(4)}}}}{779}{The unselected collision and its quadratic cap}{section*.496}{}}
\newlabel{iv:proof:K94:graph@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][779][]779}{}{}{}}
\newlabel{iv:eq:K94:EU8}{{18.699}{780}{The unselected collision and its quadratic cap}{equation.18.699}{}}
\newlabel{iv:eq:K94:EU8@cref}{{[equation][699][18]18.699}{[1][780][]780}{}{}{}}
\newlabel{iv:eq:K94:EU9}{{18.700}{780}{The unselected collision and its quadratic cap}{equation.18.700}{}}
\newlabel{iv:eq:K94:EU9@cref}{{[equation][700][18]18.700}{[1][780][]780}{}{}{}}
\newlabel{iv:eq:K94:EU9a}{{18.701}{780}{The unselected collision and its quadratic cap}{equation.18.701}{}}
\newlabel{iv:eq:K94:EU9a@cref}{{[equation][701][18]18.701}{[1][780][]780}{}{}{}}
\newlabel{iv:proof:K94:norm}{{{{\textup  {(4)}}}}{781}{The unselected collision and its quadratic cap}{section*.497}{}}
\newlabel{iv:proof:K94:norm@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][780][]781}{}{}{}}
\newlabel{iv:eq:K94:EU10}{{18.702}{781}{The unselected collision and its quadratic cap}{equation.18.702}{}}
\newlabel{iv:eq:K94:EU10@cref}{{[equation][702][18]18.702}{[1][781][]781}{}{}{}}
\newlabel{iv:proof:K94:annulus}{{{{\textup  {(5)}}}}{781}{The unselected collision and its quadratic cap}{Item.1026}{}}
\newlabel{iv:proof:K94:annulus@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][781][]781}{}{}{}}
\newlabel{iv:eq:K94:EU11}{{18.703}{781}{The unselected collision and its quadratic cap}{equation.18.703}{}}
\newlabel{iv:eq:K94:EU11@cref}{{[equation][703][18]18.703}{[1][781][]781}{}{}{}}
\newlabel{iv:eq:K94:EU11a}{{18.704}{781}{The unselected collision and its quadratic cap}{equation.18.704}{}}
\newlabel{iv:eq:K94:EU11a@cref}{{[equation][704][18]18.704}{[1][781][]781}{}{}{}}
\newlabel{iv:eq:K94:EU11b}{{18.705}{781}{The unselected collision and its quadratic cap}{equation.18.705}{}}
\newlabel{iv:eq:K94:EU11b@cref}{{[equation][705][18]18.705}{[1][781][]781}{}{}{}}
\newlabel{iv:eq:K94:EU11c}{{18.706}{782}{The unselected collision and its quadratic cap}{equation.18.706}{}}
\newlabel{iv:eq:K94:EU11c@cref}{{[equation][706][18]18.706}{[1][782][]782}{}{}{}}
\newlabel{iv:eq:K94:EU11d}{{18.707}{782}{The unselected collision and its quadratic cap}{equation.18.707}{}}
\newlabel{iv:eq:K94:EU11d@cref}{{[equation][707][18]18.707}{[1][782][]782}{}{}{}}
\newlabel{iv:eq:K94:EU11e}{{18.708}{782}{The unselected collision and its quadratic cap}{equation.18.708}{}}
\newlabel{iv:eq:K94:EU11e@cref}{{[equation][708][18]18.708}{[1][782][]782}{}{}{}}
\newlabel{iv:eq:K94:EU12}{{18.709}{783}{The unselected collision and its quadratic cap}{equation.18.709}{}}
\newlabel{iv:eq:K94:EU12@cref}{{[equation][709][18]18.709}{[1][782][]783}{}{}{}}
\newlabel{iv:proof:K94:fan}{{{{\textup  {(6)}}}}{783}{The unselected collision and its quadratic cap}{Item.1027}{}}
\newlabel{iv:proof:K94:fan@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][783][]783}{}{}{}}
\newlabel{iv:proof:K94:proper}{{{{\textup  {(6)}}}}{784}{The unselected collision and its quadratic cap}{section*.498}{}}
\newlabel{iv:proof:K94:proper@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][784][]784}{}{}{}}
\newlabel{iv:proof:K94:cover}{{{{\textup  {(7)}}}}{785}{The unselected collision and its quadratic cap}{Item.1028}{}}
\newlabel{iv:proof:K94:cover@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][785][]785}{}{}{}}
\newlabel{iv:eq:K94:EU13}{{18.710}{785}{The unselected collision and its quadratic cap}{equation.18.710}{}}
\newlabel{iv:eq:K94:EU13@cref}{{[equation][710][18]18.710}{[1][785][]785}{}{}{}}
\newlabel{iv:eq:K94:EU14}{{18.711}{785}{The unselected collision and its quadratic cap}{equation.18.711}{}}
\newlabel{iv:eq:K94:EU14@cref}{{[equation][711][18]18.711}{[1][785][]785}{}{}{}}
\newlabel{iv:sec:k95-remainder}{{18.20}{786}{The selected E6 cusp}{subsection.18.20}{}}
\newlabel{iv:sec:k95-remainder@cref}{{[subsection][20][18]18.20}{[1][786][]786}{}{}{}}
\newlabel{night:P3K.95}{{18.20}{786}{Selected cusp returns in the quadratic completion}{theorem.18.20}{}}
\newlabel{night:P3K.95@cref}{{[theorem][20][18]18.20}{[1][786][]786}{}{}{}}
\newlabel{iv:proof:K95:source}{{{{1.}}}{787}{The selected E6 cusp}{Item.1029}{}}
\newlabel{iv:proof:K95:source@cref}{{[enumi][1][]{{1.}}}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC1}{{18.712}{787}{The selected E6 cusp}{equation.18.712}{}}
\newlabel{iv:eq:K95:EC1@cref}{{[equation][712][18]18.712}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC2}{{18.713}{787}{The selected E6 cusp}{equation.18.713}{}}
\newlabel{iv:eq:K95:EC2@cref}{{[equation][713][18]18.713}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC3}{{18.714}{787}{The selected E6 cusp}{equation.18.714}{}}
\newlabel{iv:eq:K95:EC3@cref}{{[equation][714][18]18.714}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC4}{{18.715}{787}{The selected E6 cusp}{equation.18.715}{}}
\newlabel{iv:eq:K95:EC4@cref}{{[equation][715][18]18.715}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC5}{{18.716}{787}{The selected E6 cusp}{equation.18.716}{}}
\newlabel{iv:eq:K95:EC5@cref}{{[equation][716][18]18.716}{[1][787][]787}{}{}{}}
\newlabel{iv:eq:K95:EC6}{{18.717}{788}{The selected E6 cusp}{equation.18.717}{}}
\newlabel{iv:eq:K95:EC6@cref}{{[equation][717][18]18.717}{[1][787][]788}{}{}{}}
\newlabel{iv:eq:K95:EC7}{{18.718}{788}{The selected E6 cusp}{equation.18.718}{}}
\newlabel{iv:eq:K95:EC7@cref}{{[equation][718][18]18.718}{[1][788][]788}{}{}{}}
\newlabel{iv:proof:K95:line}{{{{2.}}}{788}{The selected E6 cusp}{Item.1030}{}}
\newlabel{iv:proof:K95:line@cref}{{[enumi][2][]{{2.}}}{[1][788][]788}{}{}{}}
\newlabel{iv:eq:K95:EC8}{{18.719}{788}{The selected E6 cusp}{equation.18.719}{}}
\newlabel{iv:eq:K95:EC8@cref}{{[equation][719][18]18.719}{[1][788][]788}{}{}{}}
\newlabel{iv:eq:K95:EC9}{{18.720}{788}{The selected E6 cusp}{equation.18.720}{}}
\newlabel{iv:eq:K95:EC9@cref}{{[equation][720][18]18.720}{[1][788][]788}{}{}{}}
\newlabel{iv:eq:K95:EC9a}{{18.721}{789}{The selected E6 cusp}{equation.18.721}{}}
\newlabel{iv:eq:K95:EC9a@cref}{{[equation][721][18]18.721}{[1][788][]789}{}{}{}}
\newlabel{iv:eq:K95:EC9b}{{18.722}{789}{The selected E6 cusp}{equation.18.722}{}}
\newlabel{iv:eq:K95:EC9b@cref}{{[equation][722][18]18.722}{[1][788][]789}{}{}{}}
\newlabel{iv:eq:K95:EC9c}{{18.723}{789}{The selected E6 cusp}{equation.18.723}{}}
\newlabel{iv:eq:K95:EC9c@cref}{{[equation][723][18]18.723}{[1][789][]789}{}{}{}}
\newlabel{iv:eq:K95:EC10}{{18.724}{789}{The selected E6 cusp}{equation.18.724}{}}
\newlabel{iv:eq:K95:EC10@cref}{{[equation][724][18]18.724}{[1][789][]789}{}{}{}}
\newlabel{iv:eq:K95:EC11}{{18.725}{789}{The selected E6 cusp}{equation.18.725}{}}
\newlabel{iv:eq:K95:EC11@cref}{{[equation][725][18]18.725}{[1][789][]789}{}{}{}}
\newlabel{iv:eq:K95:EC12}{{18.726}{789}{The selected E6 cusp}{equation.18.726}{}}
\newlabel{iv:eq:K95:EC12@cref}{{[equation][726][18]18.726}{[1][789][]789}{}{}{}}
\newlabel{iv:eq:K95:EC13}{{18.727}{790}{The selected E6 cusp}{equation.18.727}{}}
\newlabel{iv:eq:K95:EC13@cref}{{[equation][727][18]18.727}{[1][789][]790}{}{}{}}
\newlabel{iv:eq:K95:EC14}{{18.728}{790}{The selected E6 cusp}{equation.18.728}{}}
\newlabel{iv:eq:K95:EC14@cref}{{[equation][728][18]18.728}{[1][790][]790}{}{}{}}
\newlabel{iv:eq:K95:EC14a}{{18.729}{790}{The selected E6 cusp}{equation.18.729}{}}
\newlabel{iv:eq:K95:EC14a@cref}{{[equation][729][18]18.729}{[1][790][]790}{}{}{}}
\newlabel{iv:proof:K95:cap}{{{{3.}}}{790}{The selected E6 cusp}{Item.1031}{}}
\newlabel{iv:proof:K95:cap@cref}{{[enumi][3][]{{3.}}}{[1][790][]790}{}{}{}}
\newlabel{iv:eq:K95:EC15}{{18.730}{790}{The selected E6 cusp}{equation.18.730}{}}
\newlabel{iv:eq:K95:EC15@cref}{{[equation][730][18]18.730}{[1][790][]790}{}{}{}}
\newlabel{iv:eq:K95:EC16}{{18.731}{791}{The selected E6 cusp}{equation.18.731}{}}
\newlabel{iv:eq:K95:EC16@cref}{{[equation][731][18]18.731}{[1][791][]791}{}{}{}}
\newlabel{iv:eq:K95:EC17}{{18.732}{791}{The selected E6 cusp}{equation.18.732}{}}
\newlabel{iv:eq:K95:EC17@cref}{{[equation][732][18]18.732}{[1][791][]791}{}{}{}}
\newlabel{iv:eq:K95:EC18}{{18.733}{792}{The selected E6 cusp}{equation.18.733}{}}
\newlabel{iv:eq:K95:EC18@cref}{{[equation][733][18]18.733}{[1][792][]792}{}{}{}}
\newlabel{iv:eq:K95:EC19}{{18.734}{792}{The selected E6 cusp}{equation.18.734}{}}
\newlabel{iv:eq:K95:EC19@cref}{{[equation][734][18]18.734}{[1][792][]792}{}{}{}}
\newlabel{iv:eq:K95:EC20}{{18.735}{793}{The selected E6 cusp}{equation.18.735}{}}
\newlabel{iv:eq:K95:EC20@cref}{{[equation][735][18]18.735}{[1][793][]793}{}{}{}}
\newlabel{iv:eq:K95:EC21a}{{18.736}{793}{The selected E6 cusp}{equation.18.736}{}}
\newlabel{iv:eq:K95:EC21a@cref}{{[equation][736][18]18.736}{[1][793][]793}{}{}{}}
\newlabel{iv:eq:K95:EC21b}{{18.737}{794}{The selected E6 cusp}{equation.18.737}{}}
\newlabel{iv:eq:K95:EC21b@cref}{{[equation][737][18]18.737}{[1][794][]794}{}{}{}}
\newlabel{iv:eq:K95:EC21c}{{18.738}{794}{The selected E6 cusp}{equation.18.738}{}}
\newlabel{iv:eq:K95:EC21c@cref}{{[equation][738][18]18.738}{[1][794][]794}{}{}{}}
\newlabel{iv:eq:K95:EC21}{{18.739}{794}{The selected E6 cusp}{equation.18.739}{}}
\newlabel{iv:eq:K95:EC21@cref}{{[equation][739][18]18.739}{[1][794][]794}{}{}{}}
\newlabel{iv:proof:K95:orbit}{{{{4.}}}{795}{The selected E6 cusp}{Item.1032}{}}
\newlabel{iv:proof:K95:orbit@cref}{{[enumi][4][]{{4.}}}{[1][795][]795}{}{}{}}
\newlabel{iv:eq:K95:EC25a}{{18.740}{795}{The selected E6 cusp}{equation.18.740}{}}
\newlabel{iv:eq:K95:EC25a@cref}{{[equation][740][18]18.740}{[1][795][]795}{}{}{}}
\newlabel{iv:eq:K95:EC25b}{{18.741}{796}{The selected E6 cusp}{equation.18.741}{}}
\newlabel{iv:eq:K95:EC25b@cref}{{[equation][741][18]18.741}{[1][795][]796}{}{}{}}
\newlabel{iv:eq:K95:EC25c}{{18.742}{796}{The selected E6 cusp}{equation.18.742}{}}
\newlabel{iv:eq:K95:EC25c@cref}{{[equation][742][18]18.742}{[1][796][]796}{}{}{}}
\newlabel{iv:proof:K95:trace}{{{{5.}}}{796}{The selected E6 cusp}{Item.1033}{}}
\newlabel{iv:proof:K95:trace@cref}{{[enumi][5][]{{5.}}}{[1][796][]796}{}{}{}}
\newlabel{iv:eq:K95:EC22}{{18.743}{797}{The selected E6 cusp}{equation.18.743}{}}
\newlabel{iv:eq:K95:EC22@cref}{{[equation][743][18]18.743}{[1][797][]797}{}{}{}}
\newlabel{iv:proof:K95:normal}{{{{6.}}}{798}{The selected E6 cusp}{Item.1034}{}}
\newlabel{iv:proof:K95:normal@cref}{{[enumi][6][]{{6.}}}{[1][798][]798}{}{}{}}
\newlabel{iv:eq:K95:EC23}{{18.744}{798}{The selected E6 cusp}{equation.18.744}{}}
\newlabel{iv:eq:K95:EC23@cref}{{[equation][744][18]18.744}{[1][798][]798}{}{}{}}
\newlabel{iv:eq:K95:EC24}{{18.745}{798}{The selected E6 cusp}{equation.18.745}{}}
\newlabel{iv:eq:K95:EC24@cref}{{[equation][745][18]18.745}{[1][798][]798}{}{}{}}
\newlabel{iv:eq:K95:EC25}{{18.746}{799}{The selected E6 cusp}{equation.18.746}{}}
\newlabel{iv:eq:K95:EC25@cref}{{[equation][746][18]18.746}{[1][799][]799}{}{}{}}
\newlabel{iv:proof:K95:vertical}{{{{7.}}}{801}{The selected E6 cusp}{Item.1035}{}}
\newlabel{iv:proof:K95:vertical@cref}{{[enumi][7][]{{7.}}}{[1][801][]801}{}{}{}}
\newlabel{iv:eq:K95:EC26a}{{18.747}{801}{The selected E6 cusp}{equation.18.747}{}}
\newlabel{iv:eq:K95:EC26a@cref}{{[equation][747][18]18.747}{[1][801][]801}{}{}{}}
\newlabel{iv:eq:K95:EC26b}{{18.748}{802}{The selected E6 cusp}{equation.18.748}{}}
\newlabel{iv:eq:K95:EC26b@cref}{{[equation][748][18]18.748}{[1][802][]802}{}{}{}}
\newlabel{iv:eq:K95:EC26c-disc}{{18.749}{803}{The selected E6 cusp}{equation.18.749}{}}
\newlabel{iv:eq:K95:EC26c-disc@cref}{{[equation][749][18]18.749}{[1][803][]803}{}{}{}}
\newlabel{iv:eq:K95:EC26c-level}{{18.750}{804}{The selected E6 cusp}{equation.18.750}{}}
\newlabel{iv:eq:K95:EC26c-level@cref}{{[equation][750][18]18.750}{[1][803][]804}{}{}{}}
\newlabel{iv:eq:K95:EC26d}{{18.751}{805}{The selected E6 cusp}{equation.18.751}{}}
\newlabel{iv:eq:K95:EC26d@cref}{{[equation][751][18]18.751}{[1][805][]805}{}{}{}}
\newlabel{iv:proof:K95:fans}{{{{8.}}}{805}{The selected E6 cusp}{Item.1036}{}}
\newlabel{iv:proof:K95:fans@cref}{{[enumi][8][]{{8.}}}{[1][805][]805}{}{}{}}
\newlabel{iv:eq:K95:EC26}{{18.752}{806}{The selected E6 cusp}{equation.18.752}{}}
\newlabel{iv:eq:K95:EC26@cref}{{[equation][752][18]18.752}{[1][805][]806}{}{}{}}
\newlabel{iv:eq:K95:EC27}{{18.753}{806}{The selected E6 cusp}{equation.18.753}{}}
\newlabel{iv:eq:K95:EC27@cref}{{[equation][753][18]18.753}{[1][806][]806}{}{}{}}
\newlabel{iv:sec:k96-remainder}{{18.21}{809}{Reduced and good caps at the unselected collision}{subsection.18.21}{}}
\newlabel{iv:sec:k96-remainder@cref}{{[subsection][21][18]18.21}{[1][809][]809}{}{}{}}
\newlabel{night:P3K.96}{{18.21}{809}{The unselected collision for reduced and good caps}{theorem.18.21}{}}
\newlabel{night:P3K.96@cref}{{[theorem][21][18]18.21}{[1][809][]809}{}{}{}}
\newlabel{iv:proof:K96:ordinary}{{{{\textup  {(1)}}}}{810}{Reduced and good caps at the unselected collision}{Item.1037}{}}
\newlabel{iv:proof:K96:ordinary@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][810][]810}{}{}{}}
\newlabel{iv:eq:K96:EX1}{{18.754}{810}{Reduced and good caps at the unselected collision}{equation.18.754}{}}
\newlabel{iv:eq:K96:EX1@cref}{{[equation][754][18]18.754}{[1][810][]810}{}{}{}}
\newlabel{iv:eq:K96:EX2}{{18.755}{811}{Reduced and good caps at the unselected collision}{equation.18.755}{}}
\newlabel{iv:eq:K96:EX2@cref}{{[equation][755][18]18.755}{[1][811][]811}{}{}{}}
\newlabel{iv:proof:K96:good}{{{{\textup  {(2)}}}}{812}{Reduced and good caps at the unselected collision}{Item.1038}{}}
\newlabel{iv:proof:K96:good@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][811][]812}{}{}{}}
\newlabel{iv:eq:K96:EX3}{{18.756}{812}{Reduced and good caps at the unselected collision}{equation.18.756}{}}
\newlabel{iv:eq:K96:EX3@cref}{{[equation][756][18]18.756}{[1][811][]812}{}{}{}}
\newlabel{iv:eq:K96:EX4}{{18.757}{812}{Reduced and good caps at the unselected collision}{equation.18.757}{}}
\newlabel{iv:eq:K96:EX4@cref}{{[equation][757][18]18.757}{[1][812][]812}{}{}{}}
\newlabel{iv:eq:K96:EX5}{{18.758}{812}{Reduced and good caps at the unselected collision}{equation.18.758}{}}
\newlabel{iv:eq:K96:EX5@cref}{{[equation][758][18]18.758}{[1][812][]812}{}{}{}}
\newlabel{iv:proof:K96:reduced}{{{{\textup  {(3)}}}}{813}{Reduced and good caps at the unselected collision}{Item.1039}{}}
\newlabel{iv:proof:K96:reduced@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][813][]813}{}{}{}}
\newlabel{iv:eq:K96:EX6}{{18.759}{813}{Reduced and good caps at the unselected collision}{equation.18.759}{}}
\newlabel{iv:eq:K96:EX6@cref}{{[equation][759][18]18.759}{[1][813][]813}{}{}{}}
\newlabel{iv:eq:K96:EX7}{{18.760}{814}{Reduced and good caps at the unselected collision}{equation.18.760}{}}
\newlabel{iv:eq:K96:EX7@cref}{{[equation][760][18]18.760}{[1][813][]814}{}{}{}}
\newlabel{iv:eq:K96:EX8}{{18.761}{814}{Reduced and good caps at the unselected collision}{equation.18.761}{}}
\newlabel{iv:eq:K96:EX8@cref}{{[equation][761][18]18.761}{[1][814][]814}{}{}{}}
\newlabel{iv:eq:K96:EX9}{{18.762}{814}{Reduced and good caps at the unselected collision}{equation.18.762}{}}
\newlabel{iv:eq:K96:EX9@cref}{{[equation][762][18]18.762}{[1][814][]814}{}{}{}}
\newlabel{iv:proof:K96:graphs}{{{{\textup  {(4)}}}}{814}{Reduced and good caps at the unselected collision}{Item.1040}{}}
\newlabel{iv:proof:K96:graphs@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][814][]814}{}{}{}}
\newlabel{iv:eq:K96:EX10}{{18.763}{814}{Reduced and good caps at the unselected collision}{equation.18.763}{}}
\newlabel{iv:eq:K96:EX10@cref}{{[equation][763][18]18.763}{[1][814][]814}{}{}{}}
\newlabel{iv:eq:K96:EX11}{{18.764}{815}{Reduced and good caps at the unselected collision}{equation.18.764}{}}
\newlabel{iv:eq:K96:EX11@cref}{{[equation][764][18]18.764}{[1][815][]815}{}{}{}}
\newlabel{iv:eq:K96:EX12}{{18.765}{815}{Reduced and good caps at the unselected collision}{equation.18.765}{}}
\newlabel{iv:eq:K96:EX12@cref}{{[equation][765][18]18.765}{[1][815][]815}{}{}{}}
\newlabel{iv:k96:eq:EX.13}{{18.766}{816}{Reduced and good caps at the unselected collision}{equation.18.766}{}}
\newlabel{iv:k96:eq:EX.13@cref}{{[equation][766][18]18.766}{[1][816][]816}{}{}{}}
\newlabel{iv:k96:eq:EX.14}{{18.767}{817}{Reduced and good caps at the unselected collision}{equation.18.767}{}}
\newlabel{iv:k96:eq:EX.14@cref}{{[equation][767][18]18.767}{[1][816][]817}{}{}{}}
\newlabel{iv:proof:K96:norm}{{{{\textup  {(5)}}}}{817}{Reduced and good caps at the unselected collision}{Item.1041}{}}
\newlabel{iv:proof:K96:norm@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][817][]817}{}{}{}}
\newlabel{iv:k96:eq:EX.15}{{18.768}{817}{Reduced and good caps at the unselected collision}{equation.18.768}{}}
\newlabel{iv:k96:eq:EX.15@cref}{{[equation][768][18]18.768}{[1][817][]817}{}{}{}}
\newlabel{iv:k96:eq:EX.16}{{18.769}{818}{Reduced and good caps at the unselected collision}{equation.18.769}{}}
\newlabel{iv:k96:eq:EX.16@cref}{{[equation][769][18]18.769}{[1][818][]818}{}{}{}}
\newlabel{iv:proof:K96:annulus}{{{{\textup  {(6)}}}}{818}{Reduced and good caps at the unselected collision}{Item.1042}{}}
\newlabel{iv:proof:K96:annulus@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][818][]818}{}{}{}}
\newlabel{iv:k96:eq:EX.17}{{18.770}{819}{Reduced and good caps at the unselected collision}{equation.18.770}{}}
\newlabel{iv:k96:eq:EX.17@cref}{{[equation][770][18]18.770}{[1][819][]819}{}{}{}}
\newlabel{iv:k96:eq:EX.18}{{18.771}{819}{Reduced and good caps at the unselected collision}{equation.18.771}{}}
\newlabel{iv:k96:eq:EX.18@cref}{{[equation][771][18]18.771}{[1][819][]819}{}{}{}}
\newlabel{iv:k96:eq:EX.19}{{18.772}{820}{Reduced and good caps at the unselected collision}{equation.18.772}{}}
\newlabel{iv:k96:eq:EX.19@cref}{{[equation][772][18]18.772}{[1][819][]820}{}{}{}}
\newlabel{iv:proof:K96:family}{{{{\textup  {(7)}}}}{820}{Reduced and good caps at the unselected collision}{Item.1043}{}}
\newlabel{iv:proof:K96:family@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][820][]820}{}{}{}}
\newlabel{iv:proof:K96:cover}{{{{\textup  {(8)}}}}{822}{Reduced and good caps at the unselected collision}{Item.1044}{}}
\newlabel{iv:proof:K96:cover@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][822][]822}{}{}{}}
\newlabel{iv:sec:k97-remainder}{{18.22}{823}{The marked source at infinity}{subsection.18.22}{}}
\newlabel{iv:sec:k97-remainder@cref}{{[subsection][22][18]18.22}{[1][823][]823}{}{}{}}
\newlabel{night:P3K.97}{{18.22}{823}{The marked source at infinity}{theorem.18.22}{}}
\newlabel{night:P3K.97@cref}{{[theorem][22][18]18.22}{[1][823][]823}{}{}{}}
\newlabel{iv:proof:K97:source}{{{{\textup  {(1)}}}}{824}{The marked source at infinity}{Item.1045}{}}
\newlabel{iv:proof:K97:source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][824][]824}{}{}{}}
\newlabel{iv:eq:K97:DZ61}{{18.773}{824}{The marked source at infinity}{equation.18.773}{}}
\newlabel{iv:eq:K97:DZ61@cref}{{[equation][773][18]18.773}{[1][824][]824}{}{}{}}
\newlabel{iv:eq:K97:DZ611}{{18.774}{825}{The marked source at infinity}{equation.18.774}{}}
\newlabel{iv:eq:K97:DZ611@cref}{{[equation][774][18]18.774}{[1][824][]825}{}{}{}}
\newlabel{iv:eq:K97:DZ62}{{18.775}{825}{The marked source at infinity}{equation.18.775}{}}
\newlabel{iv:eq:K97:DZ62@cref}{{[equation][775][18]18.775}{[1][825][]825}{}{}{}}
\newlabel{iv:eq:K97:DZ63}{{18.776}{825}{The marked source at infinity}{equation.18.776}{}}
\newlabel{iv:eq:K97:DZ63@cref}{{[equation][776][18]18.776}{[1][825][]825}{}{}{}}
\newlabel{iv:proof:K97:roots}{{{{\textup  {(2)}}}}{826}{The marked source at infinity}{Item.1046}{}}
\newlabel{iv:proof:K97:roots@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][826][]826}{}{}{}}
\newlabel{iv:eq:K97:DZ64}{{18.777}{826}{The marked source at infinity}{equation.18.777}{}}
\newlabel{iv:eq:K97:DZ64@cref}{{[equation][777][18]18.777}{[1][826][]826}{}{}{}}
\newlabel{iv:proof:K97:native}{{{{\textup  {(3)}}}}{828}{The marked source at infinity}{Item.1047}{}}
\newlabel{iv:proof:K97:native@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][828][]828}{}{}{}}
\newlabel{iv:eq:K97:DZ612}{{18.778}{828}{The marked source at infinity}{equation.18.778}{}}
\newlabel{iv:eq:K97:DZ612@cref}{{[equation][778][18]18.778}{[1][828][]828}{}{}{}}
\newlabel{iv:proof:K97:frames}{{{{\textup  {(4)}}}}{830}{The marked source at infinity}{Item.1048}{}}
\newlabel{iv:proof:K97:frames@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][830][]830}{}{}{}}
\newlabel{iv:eq:K97:DZ65}{{18.779}{830}{The marked source at infinity}{equation.18.779}{}}
\newlabel{iv:eq:K97:DZ65@cref}{{[equation][779][18]18.779}{[1][830][]830}{}{}{}}
\newlabel{iv:eq:K97:DZ65a}{{18.780}{831}{The marked source at infinity}{equation.18.780}{}}
\newlabel{iv:eq:K97:DZ65a@cref}{{[equation][780][18]18.780}{[1][830][]831}{}{}{}}
\newlabel{iv:eq:K97:DZ65b}{{18.781}{831}{The marked source at infinity}{equation.18.781}{}}
\newlabel{iv:eq:K97:DZ65b@cref}{{[equation][781][18]18.781}{[1][831][]831}{}{}{}}
\newlabel{iv:eq:K97:DZ65c}{{18.782}{831}{The marked source at infinity}{equation.18.782}{}}
\newlabel{iv:eq:K97:DZ65c@cref}{{[equation][782][18]18.782}{[1][831][]831}{}{}{}}
\newlabel{iv:eq:K97:DZ65d}{{18.783}{831}{The marked source at infinity}{equation.18.783}{}}
\newlabel{iv:eq:K97:DZ65d@cref}{{[equation][783][18]18.783}{[1][831][]831}{}{}{}}
\newlabel{iv:eq:K97:DZ65e}{{18.784}{832}{The marked source at infinity}{equation.18.784}{}}
\newlabel{iv:eq:K97:DZ65e@cref}{{[equation][784][18]18.784}{[1][831][]832}{}{}{}}
\newlabel{iv:proof:K97:endpoint}{{{{\textup  {(5)}}}}{832}{The marked source at infinity}{Item.1049}{}}
\newlabel{iv:proof:K97:endpoint@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][832][]832}{}{}{}}
\newlabel{iv:eq:K97:DZ66}{{18.785}{832}{The marked source at infinity}{equation.18.785}{}}
\newlabel{iv:eq:K97:DZ66@cref}{{[equation][785][18]18.785}{[1][832][]832}{}{}{}}
\newlabel{iv:eq:K97:DZ67}{{18.786}{832}{The marked source at infinity}{equation.18.786}{}}
\newlabel{iv:eq:K97:DZ67@cref}{{[equation][786][18]18.786}{[1][832][]832}{}{}{}}
\newlabel{iv:eq:K97:DZ68}{{18.787}{832}{The marked source at infinity}{equation.18.787}{}}
\newlabel{iv:eq:K97:DZ68@cref}{{[equation][787][18]18.787}{[1][832][]832}{}{}{}}
\newlabel{iv:eq:K97:DZ69}{{18.788}{833}{The marked source at infinity}{equation.18.788}{}}
\newlabel{iv:eq:K97:DZ69@cref}{{[equation][788][18]18.788}{[1][833][]833}{}{}{}}
\newlabel{iv:eq:K97:DZ610}{{18.789}{833}{The marked source at infinity}{equation.18.789}{}}
\newlabel{iv:eq:K97:DZ610@cref}{{[equation][789][18]18.789}{[1][833][]833}{}{}{}}
\newlabel{iv:eq:K97:DZ613}{{18.790}{833}{The marked source at infinity}{equation.18.790}{}}
\newlabel{iv:eq:K97:DZ613@cref}{{[equation][790][18]18.790}{[1][833][]833}{}{}{}}
\newlabel{iv:eq:K97:DZ614}{{18.791}{833}{The marked source at infinity}{equation.18.791}{}}
\newlabel{iv:eq:K97:DZ614@cref}{{[equation][791][18]18.791}{[1][833][]833}{}{}{}}
\newlabel{iv:proof:K97:annulus}{{{{\textup  {(6)}}}}{833}{The marked source at infinity}{Item.1050}{}}
\newlabel{iv:proof:K97:annulus@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][833][]833}{}{}{}}
\newlabel{iv:eq:K97:DZ615}{{18.792}{833}{The marked source at infinity}{equation.18.792}{}}
\newlabel{iv:eq:K97:DZ615@cref}{{[equation][792][18]18.792}{[1][833][]833}{}{}{}}
\newlabel{iv:eq:K97:DZ616}{{18.793}{834}{The marked source at infinity}{equation.18.793}{}}
\newlabel{iv:eq:K97:DZ616@cref}{{[equation][793][18]18.793}{[1][833][]834}{}{}{}}
\newlabel{iv:eq:K97:DZ617}{{18.794}{834}{The marked source at infinity}{equation.18.794}{}}
\newlabel{iv:eq:K97:DZ617@cref}{{[equation][794][18]18.794}{[1][834][]834}{}{}{}}
\newlabel{iv:eq:K97:DZ617c}{{18.795}{834}{The marked source at infinity}{equation.18.795}{}}
\newlabel{iv:eq:K97:DZ617c@cref}{{[equation][795][18]18.795}{[1][834][]834}{}{}{}}
\newlabel{iv:eq:K97:DZ617d}{{18.796}{835}{The marked source at infinity}{equation.18.796}{}}
\newlabel{iv:eq:K97:DZ617d@cref}{{[equation][796][18]18.796}{[1][835][]835}{}{}{}}
\newlabel{iv:eq:K97:DZ617e}{{18.797}{835}{The marked source at infinity}{equation.18.797}{}}
\newlabel{iv:eq:K97:DZ617e@cref}{{[equation][797][18]18.797}{[1][835][]835}{}{}{}}
\newlabel{iv:proof:K97:scalar}{{{{\textup  {(7)}}}}{835}{The marked source at infinity}{Item.1051}{}}
\newlabel{iv:proof:K97:scalar@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][835][]835}{}{}{}}
\newlabel{iv:eq:K97:DZ617a}{{18.798}{837}{The marked source at infinity}{equation.18.798}{}}
\newlabel{iv:eq:K97:DZ617a@cref}{{[equation][798][18]18.798}{[1][837][]837}{}{}{}}
\newlabel{iv:eq:K97:DZ617b}{{18.799}{837}{The marked source at infinity}{equation.18.799}{}}
\newlabel{iv:eq:K97:DZ617b@cref}{{[equation][799][18]18.799}{[1][837][]837}{}{}{}}
\newlabel{iv:proof:K97:closing}{{{{\textup  {(8)}}}}{837}{The marked source at infinity}{Item.1052}{}}
\newlabel{iv:proof:K97:closing@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][837][]837}{}{}{}}
\newlabel{iv:eq:K97:DZ618}{{18.800}{838}{The marked source at infinity}{equation.18.800}{}}
\newlabel{iv:eq:K97:DZ618@cref}{{[equation][800][18]18.800}{[1][838][]838}{}{}{}}
\newlabel{iv:eq:K97:DZ619}{{18.801}{838}{The marked source at infinity}{equation.18.801}{}}
\newlabel{iv:eq:K97:DZ619@cref}{{[equation][801][18]18.801}{[1][838][]838}{}{}{}}
\newlabel{iv:eq:K97:DZ620}{{18.802}{838}{The marked source at infinity}{equation.18.802}{}}
\newlabel{iv:eq:K97:DZ620@cref}{{[equation][802][18]18.802}{[1][838][]838}{}{}{}}
\newlabel{iv:sec:k98-remainder}{{18.23}{839}{Selected E6 returns for both cap progressions}{subsection.18.23}{}}
\newlabel{iv:sec:k98-remainder@cref}{{[subsection][23][18]18.23}{[1][838][]839}{}{}{}}
\newlabel{night:P3K.98}{{18.23}{839}{Selected E6 returns for both cap progressions}{theorem.18.23}{}}
\newlabel{night:P3K.98@cref}{{[theorem][23][18]18.23}{[1][838][]839}{}{}{}}
\newlabel{iv:eq:K98:EG1}{{18.803}{839}{Selected E6 returns for both cap progressions}{equation.18.803}{}}
\newlabel{iv:eq:K98:EG1@cref}{{[equation][803][18]18.803}{[1][839][]839}{}{}{}}
\newlabel{iv:proof:K98:source}{{{{\textup  {(1)}}}}{839}{Selected E6 returns for both cap progressions}{Item.1053}{}}
\newlabel{iv:proof:K98:source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][839][]839}{}{}{}}
\newlabel{iv:eq:K98:EG2}{{18.804}{839}{Selected E6 returns for both cap progressions}{equation.18.804}{}}
\newlabel{iv:eq:K98:EG2@cref}{{[equation][804][18]18.804}{[1][839][]839}{}{}{}}
\newlabel{iv:eq:K98:EG3}{{18.805}{839}{Selected E6 returns for both cap progressions}{equation.18.805}{}}
\newlabel{iv:eq:K98:EG3@cref}{{[equation][805][18]18.805}{[1][839][]839}{}{}{}}
\newlabel{iv:eq:K98:EG4}{{18.806}{839}{Selected E6 returns for both cap progressions}{equation.18.806}{}}
\newlabel{iv:eq:K98:EG4@cref}{{[equation][806][18]18.806}{[1][839][]839}{}{}{}}
\newlabel{iv:eq:K98:EG5}{{18.807}{840}{Selected E6 returns for both cap progressions}{equation.18.807}{}}
\newlabel{iv:eq:K98:EG5@cref}{{[equation][807][18]18.807}{[1][839][]840}{}{}{}}
\newlabel{iv:eq:K98:EG6}{{18.808}{840}{Selected E6 returns for both cap progressions}{equation.18.808}{}}
\newlabel{iv:eq:K98:EG6@cref}{{[equation][808][18]18.808}{[1][839][]840}{}{}{}}
\newlabel{iv:eq:K98:EG7}{{18.809}{840}{Selected E6 returns for both cap progressions}{equation.18.809}{}}
\newlabel{iv:eq:K98:EG7@cref}{{[equation][809][18]18.809}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG8}{{18.810}{840}{Selected E6 returns for both cap progressions}{equation.18.810}{}}
\newlabel{iv:eq:K98:EG8@cref}{{[equation][810][18]18.810}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG9}{{18.811}{840}{Selected E6 returns for both cap progressions}{equation.18.811}{}}
\newlabel{iv:eq:K98:EG9@cref}{{[equation][811][18]18.811}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG10}{{18.812}{840}{Selected E6 returns for both cap progressions}{equation.18.812}{}}
\newlabel{iv:eq:K98:EG10@cref}{{[equation][812][18]18.812}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG11}{{18.813}{840}{Selected E6 returns for both cap progressions}{equation.18.813}{}}
\newlabel{iv:eq:K98:EG11@cref}{{[equation][813][18]18.813}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG12}{{18.814}{840}{Selected E6 returns for both cap progressions}{equation.18.814}{}}
\newlabel{iv:eq:K98:EG12@cref}{{[equation][814][18]18.814}{[1][840][]840}{}{}{}}
\newlabel{iv:eq:K98:EG13}{{18.815}{841}{Selected E6 returns for both cap progressions}{equation.18.815}{}}
\newlabel{iv:eq:K98:EG13@cref}{{[equation][815][18]18.815}{[1][840][]841}{}{}{}}
\newlabel{iv:eq:K98:EG14}{{18.816}{841}{Selected E6 returns for both cap progressions}{equation.18.816}{}}
\newlabel{iv:eq:K98:EG14@cref}{{[equation][816][18]18.816}{[1][841][]841}{}{}{}}
\newlabel{iv:eq:K98:EG15}{{18.817}{841}{Selected E6 returns for both cap progressions}{equation.18.817}{}}
\newlabel{iv:eq:K98:EG15@cref}{{[equation][817][18]18.817}{[1][841][]841}{}{}{}}
\newlabel{iv:eq:K98:EG16}{{18.818}{841}{Selected E6 returns for both cap progressions}{equation.18.818}{}}
\newlabel{iv:eq:K98:EG16@cref}{{[equation][818][18]18.818}{[1][841][]841}{}{}{}}
\newlabel{iv:proof:K98:roots}{{{{\textup  {(2)}}}}{841}{Selected E6 returns for both cap progressions}{Item.1054}{}}
\newlabel{iv:proof:K98:roots@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][841][]841}{}{}{}}
\newlabel{iv:eq:K98:EG17}{{18.819}{841}{Selected E6 returns for both cap progressions}{equation.18.819}{}}
\newlabel{iv:eq:K98:EG17@cref}{{[equation][819][18]18.819}{[1][841][]841}{}{}{}}
\newlabel{iv:eq:K98:EG18}{{18.820}{842}{Selected E6 returns for both cap progressions}{equation.18.820}{}}
\newlabel{iv:eq:K98:EG18@cref}{{[equation][820][18]18.820}{[1][841][]842}{}{}{}}
\newlabel{iv:eq:K98:EG19}{{18.821}{842}{Selected E6 returns for both cap progressions}{equation.18.821}{}}
\newlabel{iv:eq:K98:EG19@cref}{{[equation][821][18]18.821}{[1][842][]842}{}{}{}}
\newlabel{iv:eq:K98:EG20}{{18.822}{842}{Selected E6 returns for both cap progressions}{equation.18.822}{}}
\newlabel{iv:eq:K98:EG20@cref}{{[equation][822][18]18.822}{[1][842][]842}{}{}{}}
\newlabel{iv:eq:K98:EG21}{{18.823}{842}{Selected E6 returns for both cap progressions}{equation.18.823}{}}
\newlabel{iv:eq:K98:EG21@cref}{{[equation][823][18]18.823}{[1][842][]842}{}{}{}}
\newlabel{iv:eq:K98:EG22}{{18.824}{843}{Selected E6 returns for both cap progressions}{equation.18.824}{}}
\newlabel{iv:eq:K98:EG22@cref}{{[equation][824][18]18.824}{[1][842][]843}{}{}{}}
\newlabel{iv:eq:K98:EG23}{{18.825}{843}{Selected E6 returns for both cap progressions}{equation.18.825}{}}
\newlabel{iv:eq:K98:EG23@cref}{{[equation][825][18]18.825}{[1][843][]843}{}{}{}}
\newlabel{iv:eq:K98:EG24}{{18.826}{843}{Selected E6 returns for both cap progressions}{equation.18.826}{}}
\newlabel{iv:eq:K98:EG24@cref}{{[equation][826][18]18.826}{[1][843][]843}{}{}{}}
\newlabel{iv:eq:K98:EG25}{{18.827}{843}{Selected E6 returns for both cap progressions}{equation.18.827}{}}
\newlabel{iv:eq:K98:EG25@cref}{{[equation][827][18]18.827}{[1][843][]843}{}{}{}}
\newlabel{iv:eq:K98:EG26}{{18.828}{843}{Selected E6 returns for both cap progressions}{equation.18.828}{}}
\newlabel{iv:eq:K98:EG26@cref}{{[equation][828][18]18.828}{[1][843][]843}{}{}{}}
\newlabel{iv:eq:K98:EG27}{{18.829}{843}{Selected E6 returns for both cap progressions}{equation.18.829}{}}
\newlabel{iv:eq:K98:EG27@cref}{{[equation][829][18]18.829}{[1][843][]843}{}{}{}}
\newlabel{iv:proof:K98:annulus}{{{{\textup  {(3)}}}}{844}{Selected E6 returns for both cap progressions}{Item.1055}{}}
\newlabel{iv:proof:K98:annulus@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][843][]844}{}{}{}}
\newlabel{iv:eq:K98:EG28}{{18.830}{844}{Selected E6 returns for both cap progressions}{equation.18.830}{}}
\newlabel{iv:eq:K98:EG28@cref}{{[equation][830][18]18.830}{[1][843][]844}{}{}{}}
\newlabel{iv:eq:K98:EG29}{{18.831}{844}{Selected E6 returns for both cap progressions}{equation.18.831}{}}
\newlabel{iv:eq:K98:EG29@cref}{{[equation][831][18]18.831}{[1][844][]844}{}{}{}}
\newlabel{iv:eq:K98:EG29a}{{18.832}{844}{Selected E6 returns for both cap progressions}{equation.18.832}{}}
\newlabel{iv:eq:K98:EG29a@cref}{{[equation][832][18]18.832}{[1][844][]844}{}{}{}}
\newlabel{iv:eq:K98:EG29b}{{18.833}{844}{Selected E6 returns for both cap progressions}{equation.18.833}{}}
\newlabel{iv:eq:K98:EG29b@cref}{{[equation][833][18]18.833}{[1][844][]844}{}{}{}}
\newlabel{iv:eq:K98:EG30}{{18.834}{844}{Selected E6 returns for both cap progressions}{equation.18.834}{}}
\newlabel{iv:eq:K98:EG30@cref}{{[equation][834][18]18.834}{[1][844][]844}{}{}{}}
\newlabel{iv:eq:K98:EG31}{{18.835}{845}{Selected E6 returns for both cap progressions}{equation.18.835}{}}
\newlabel{iv:eq:K98:EG31@cref}{{[equation][835][18]18.835}{[1][844][]845}{}{}{}}
\newlabel{iv:eq:K98:EG32}{{18.836}{845}{Selected E6 returns for both cap progressions}{equation.18.836}{}}
\newlabel{iv:eq:K98:EG32@cref}{{[equation][836][18]18.836}{[1][845][]845}{}{}{}}
\newlabel{iv:eq:K98:EG33}{{18.837}{845}{Selected E6 returns for both cap progressions}{equation.18.837}{}}
\newlabel{iv:eq:K98:EG33@cref}{{[equation][837][18]18.837}{[1][845][]845}{}{}{}}
\newlabel{iv:proof:K98:orbit}{{{{\textup  {(4)}}}}{845}{Selected E6 returns for both cap progressions}{Item.1056}{}}
\newlabel{iv:proof:K98:orbit@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][845][]845}{}{}{}}
\newlabel{iv:eq:K98:EG34}{{18.838}{846}{Selected E6 returns for both cap progressions}{equation.18.838}{}}
\newlabel{iv:eq:K98:EG34@cref}{{[equation][838][18]18.838}{[1][846][]846}{}{}{}}
\newlabel{iv:proof:K98:trace}{{{{\textup  {(5)}}}}{847}{Selected E6 returns for both cap progressions}{Item.1057}{}}
\newlabel{iv:proof:K98:trace@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][847][]847}{}{}{}}
\newlabel{iv:eq:K98:EG35}{{18.839}{847}{Selected E6 returns for both cap progressions}{equation.18.839}{}}
\newlabel{iv:eq:K98:EG35@cref}{{[equation][839][18]18.839}{[1][847][]847}{}{}{}}
\newlabel{iv:eq:K98:EG36}{{18.840}{847}{Selected E6 returns for both cap progressions}{equation.18.840}{}}
\newlabel{iv:eq:K98:EG36@cref}{{[equation][840][18]18.840}{[1][847][]847}{}{}{}}
\newlabel{iv:eq:K98:EG37}{{18.841}{847}{Selected E6 returns for both cap progressions}{equation.18.841}{}}
\newlabel{iv:eq:K98:EG37@cref}{{[equation][841][18]18.841}{[1][847][]847}{}{}{}}
\newlabel{iv:eq:K98:EG38}{{18.842}{847}{Selected E6 returns for both cap progressions}{equation.18.842}{}}
\newlabel{iv:eq:K98:EG38@cref}{{[equation][842][18]18.842}{[1][847][]847}{}{}{}}
\newlabel{iv:eq:K98:EG39}{{18.843}{848}{Selected E6 returns for both cap progressions}{equation.18.843}{}}
\newlabel{iv:eq:K98:EG39@cref}{{[equation][843][18]18.843}{[1][848][]848}{}{}{}}
\newlabel{iv:proof:K98:vertical}{{{{\textup  {(6)}}}}{850}{Selected E6 returns for both cap progressions}{Item.1058}{}}
\newlabel{iv:proof:K98:vertical@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][849][]850}{}{}{}}
\newlabel{iv:eq:K98:EG40}{{18.844}{850}{Selected E6 returns for both cap progressions}{equation.18.844}{}}
\newlabel{iv:eq:K98:EG40@cref}{{[equation][844][18]18.844}{[1][849][]850}{}{}{}}
\newlabel{iv:eq:K98:EG41}{{18.845}{850}{Selected E6 returns for both cap progressions}{equation.18.845}{}}
\newlabel{iv:eq:K98:EG41@cref}{{[equation][845][18]18.845}{[1][850][]850}{}{}{}}
\newlabel{iv:eq:K98:EG41a}{{18.846}{851}{Selected E6 returns for both cap progressions}{equation.18.846}{}}
\newlabel{iv:eq:K98:EG41a@cref}{{[equation][846][18]18.846}{[1][851][]851}{}{}{}}
\newlabel{iv:eq:K98:EG42}{{18.847}{852}{Selected E6 returns for both cap progressions}{equation.18.847}{}}
\newlabel{iv:eq:K98:EG42@cref}{{[equation][847][18]18.847}{[1][852][]852}{}{}{}}
\newlabel{iv:eq:K98:EG42a}{{18.848}{852}{Selected E6 returns for both cap progressions}{equation.18.848}{}}
\newlabel{iv:eq:K98:EG42a@cref}{{[equation][848][18]18.848}{[1][852][]852}{}{}{}}
\newlabel{iv:eq:K98:EG43}{{18.849}{852}{Selected E6 returns for both cap progressions}{equation.18.849}{}}
\newlabel{iv:eq:K98:EG43@cref}{{[equation][849][18]18.849}{[1][852][]852}{}{}{}}
\newlabel{iv:eq:K98:EG44}{{18.850}{853}{Selected E6 returns for both cap progressions}{equation.18.850}{}}
\newlabel{iv:eq:K98:EG44@cref}{{[equation][850][18]18.850}{[1][853][]853}{}{}{}}
\newlabel{iv:proof:K98:fans}{{{{\textup  {(7)}}}}{853}{Selected E6 returns for both cap progressions}{Item.1059}{}}
\newlabel{iv:proof:K98:fans@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][853][]853}{}{}{}}
\newlabel{iv:eq:K98:EG45}{{18.851}{853}{Selected E6 returns for both cap progressions}{equation.18.851}{}}
\newlabel{iv:eq:K98:EG45@cref}{{[equation][851][18]18.851}{[1][853][]853}{}{}{}}
\newlabel{iv:eq:K98:EG46}{{18.852}{853}{Selected E6 returns for both cap progressions}{equation.18.852}{}}
\newlabel{iv:eq:K98:EG46@cref}{{[equation][852][18]18.852}{[1][853][]853}{}{}{}}
\newlabel{iv:k98:eq:full-vertex-height}{{18.853}{853}{Selected E6 returns for both cap progressions}{equation.18.853}{}}
\newlabel{iv:k98:eq:full-vertex-height@cref}{{[equation][853][18]18.853}{[1][853][]853}{}{}{}}
\newlabel{iv:k98:eq:full-normal-transition}{{18.854}{854}{Selected E6 returns for both cap progressions}{equation.18.854}{}}
\newlabel{iv:k98:eq:full-normal-transition@cref}{{[equation][854][18]18.854}{[1][854][]854}{}{}{}}
\newlabel{iv:k98:eq:normal-restriction}{{18.855}{854}{Selected E6 returns for both cap progressions}{equation.18.855}{}}
\newlabel{iv:k98:eq:normal-restriction@cref}{{[equation][855][18]18.855}{[1][854][]854}{}{}{}}
\newlabel{iv:k98:eq:full-ordinary-product}{{18.856}{855}{Selected E6 returns for both cap progressions}{equation.18.856}{}}
\newlabel{iv:k98:eq:full-ordinary-product@cref}{{[equation][856][18]18.856}{[1][855][]855}{}{}{}}
\newlabel{iv:proof:K98:parameter}{{{{\textup  {(8)}}}}{859}{Selected E6 returns for both cap progressions}{Item.1060}{}}
\newlabel{iv:proof:K98:parameter@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][859][]859}{}{}{}}
\newlabel{iv:sec:k99-remainder}{{18.24}{860}{Selected E6 returns with a fixed quadratic cap}{subsection.18.24}{}}
\newlabel{iv:sec:k99-remainder@cref}{{[subsection][24][18]18.24}{[1][860][]860}{}{}{}}
\newlabel{night:P3K.99}{{18.24}{860}{The selected E6 return with a quadratic cap}{theorem.18.24}{}}
\newlabel{night:P3K.99@cref}{{[theorem][24][18]18.24}{[1][860][]860}{}{}{}}
\newlabel{iv:proof:K99:part-source}{{{{\textup  {(1)}}}}{861}{Selected E6 returns with a fixed quadratic cap}{Item.1061}{}}
\newlabel{iv:proof:K99:part-source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][860][]861}{}{}{}}
\newlabel{iv:proof:K99:E61}{{{{\textup  {(1)}}}}{861}{Selected E6 returns with a fixed quadratic cap}{section*.499}{}}
\newlabel{iv:proof:K99:E61@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][861][]861}{}{}{}}
\newlabel{iv:proof:K99:E62}{{{{\textup  {(1)}}}}{861}{Selected E6 returns with a fixed quadratic cap}{section*.500}{}}
\newlabel{iv:proof:K99:E62@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][861][]861}{}{}{}}
\newlabel{iv:proof:K99:E63}{{{{\textup  {(1)}}}}{861}{Selected E6 returns with a fixed quadratic cap}{section*.501}{}}
\newlabel{iv:proof:K99:E63@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][861][]861}{}{}{}}
\newlabel{iv:proof:K99:E64}{{{{\textup  {(1)}}}}{862}{Selected E6 returns with a fixed quadratic cap}{section*.502}{}}
\newlabel{iv:proof:K99:E64@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][862][]862}{}{}{}}
\newlabel{iv:proof:K99:E66}{{{{\textup  {(1)}}}}{862}{Selected E6 returns with a fixed quadratic cap}{section*.503}{}}
\newlabel{iv:proof:K99:E66@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][862][]862}{}{}{}}
\newlabel{iv:proof:K99:E68}{{{{\textup  {(1)}}}}{863}{Selected E6 returns with a fixed quadratic cap}{section*.504}{}}
\newlabel{iv:proof:K99:E68@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][863][]863}{}{}{}}
\newlabel{iv:eq:K99:E68-1}{{18.857}{863}{Selected E6 returns with a fixed quadratic cap}{equation.18.857}{}}
\newlabel{iv:eq:K99:E68-1@cref}{{[equation][857][18]18.857}{[1][863][]863}{}{}{}}
\newlabel{iv:eq:K99:E68-2}{{18.858}{863}{Selected E6 returns with a fixed quadratic cap}{equation.18.858}{}}
\newlabel{iv:eq:K99:E68-2@cref}{{[equation][858][18]18.858}{[1][863][]863}{}{}{}}
\newlabel{iv:eq:K99:E68-3}{{18.859}{864}{Selected E6 returns with a fixed quadratic cap}{equation.18.859}{}}
\newlabel{iv:eq:K99:E68-3@cref}{{[equation][859][18]18.859}{[1][863][]864}{}{}{}}
\newlabel{iv:proof:K99:E69}{{{{\textup  {(1)}}}}{864}{Selected E6 returns with a fixed quadratic cap}{section*.505}{}}
\newlabel{iv:proof:K99:E69@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][864][]864}{}{}{}}
\newlabel{iv:eq:K99:E69-1}{{18.860}{864}{Selected E6 returns with a fixed quadratic cap}{equation.18.860}{}}
\newlabel{iv:eq:K99:E69-1@cref}{{[equation][860][18]18.860}{[1][864][]864}{}{}{}}
\newlabel{iv:eq:K99:E69-2}{{18.861}{864}{Selected E6 returns with a fixed quadratic cap}{equation.18.861}{}}
\newlabel{iv:eq:K99:E69-2@cref}{{[equation][861][18]18.861}{[1][864][]864}{}{}{}}
\newlabel{iv:eq:K99:E69-3}{{18.862}{864}{Selected E6 returns with a fixed quadratic cap}{equation.18.862}{}}
\newlabel{iv:eq:K99:E69-3@cref}{{[equation][862][18]18.862}{[1][864][]864}{}{}{}}
\newlabel{iv:proof:K99:E73}{{{{\textup  {(1)}}}}{865}{Selected E6 returns with a fixed quadratic cap}{section*.506}{}}
\newlabel{iv:proof:K99:E73@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-1}{{18.863}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.863}{}}
\newlabel{iv:eq:K99:E73-1@cref}{{[equation][863][18]18.863}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-2}{{18.864}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.864}{}}
\newlabel{iv:eq:K99:E73-2@cref}{{[equation][864][18]18.864}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-3}{{18.865}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.865}{}}
\newlabel{iv:eq:K99:E73-3@cref}{{[equation][865][18]18.865}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-4}{{18.866}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.866}{}}
\newlabel{iv:eq:K99:E73-4@cref}{{[equation][866][18]18.866}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-5}{{18.867}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.867}{}}
\newlabel{iv:eq:K99:E73-5@cref}{{[equation][867][18]18.867}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-6}{{18.868}{865}{Selected E6 returns with a fixed quadratic cap}{equation.18.868}{}}
\newlabel{iv:eq:K99:E73-6@cref}{{[equation][868][18]18.868}{[1][865][]865}{}{}{}}
\newlabel{iv:eq:K99:E73-7}{{18.869}{866}{Selected E6 returns with a fixed quadratic cap}{equation.18.869}{}}
\newlabel{iv:eq:K99:E73-7@cref}{{[equation][869][18]18.869}{[1][866][]866}{}{}{}}
\newlabel{iv:eq:K99:E73-8}{{18.870}{866}{Selected E6 returns with a fixed quadratic cap}{equation.18.870}{}}
\newlabel{iv:eq:K99:E73-8@cref}{{[equation][870][18]18.870}{[1][866][]866}{}{}{}}
\newlabel{iv:proof:K99:E72}{{{{\textup  {(1)}}}}{866}{Selected E6 returns with a fixed quadratic cap}{section*.507}{}}
\newlabel{iv:proof:K99:E72@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][866][]866}{}{}{}}
\newlabel{iv:proof:K99:part-root}{{{{\textup  {(2)}}}}{867}{Selected E6 returns with a fixed quadratic cap}{Item.1062}{}}
\newlabel{iv:proof:K99:part-root@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][867][]867}{}{}{}}
\newlabel{iv:proof:K99:E67}{{{{\textup  {(2)}}}}{867}{Selected E6 returns with a fixed quadratic cap}{section*.508}{}}
\newlabel{iv:proof:K99:E67@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][867][]867}{}{}{}}
\newlabel{iv:proof:K99:E70}{{{{\textup  {(2)}}}}{867}{Selected E6 returns with a fixed quadratic cap}{section*.509}{}}
\newlabel{iv:proof:K99:E70@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][867][]867}{}{}{}}
\newlabel{iv:eq:K99:E70-1}{{18.871}{868}{Selected E6 returns with a fixed quadratic cap}{equation.18.871}{}}
\newlabel{iv:eq:K99:E70-1@cref}{{[equation][871][18]18.871}{[1][868][]868}{}{}{}}
\newlabel{iv:eq:K99:E70-2}{{18.872}{868}{Selected E6 returns with a fixed quadratic cap}{equation.18.872}{}}
\newlabel{iv:eq:K99:E70-2@cref}{{[equation][872][18]18.872}{[1][868][]868}{}{}{}}
\newlabel{iv:proof:K99:E71}{{{{\textup  {(2)}}}}{868}{Selected E6 returns with a fixed quadratic cap}{section*.510}{}}
\newlabel{iv:proof:K99:E71@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][868][]868}{}{}{}}
\newlabel{iv:eq:K99:E71-1}{{18.873}{868}{Selected E6 returns with a fixed quadratic cap}{equation.18.873}{}}
\newlabel{iv:eq:K99:E71-1@cref}{{[equation][873][18]18.873}{[1][868][]868}{}{}{}}
\newlabel{iv:eq:K99:E71-2}{{18.874}{868}{Selected E6 returns with a fixed quadratic cap}{equation.18.874}{}}
\newlabel{iv:eq:K99:E71-2@cref}{{[equation][874][18]18.874}{[1][868][]868}{}{}{}}
\newlabel{iv:eq:K99:E71-3}{{18.875}{869}{Selected E6 returns with a fixed quadratic cap}{equation.18.875}{}}
\newlabel{iv:eq:K99:E71-3@cref}{{[equation][875][18]18.875}{[1][869][]869}{}{}{}}
\newlabel{iv:proof:K99:E77}{{{{\textup  {(2)}}}}{869}{Selected E6 returns with a fixed quadratic cap}{section*.511}{}}
\newlabel{iv:proof:K99:E77@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][869][]869}{}{}{}}
\newlabel{iv:eq:K99:E77-1}{{18.876}{869}{Selected E6 returns with a fixed quadratic cap}{equation.18.876}{}}
\newlabel{iv:eq:K99:E77-1@cref}{{[equation][876][18]18.876}{[1][869][]869}{}{}{}}
\newlabel{iv:eq:K99:E77-2}{{18.877}{870}{Selected E6 returns with a fixed quadratic cap}{equation.18.877}{}}
\newlabel{iv:eq:K99:E77-2@cref}{{[equation][877][18]18.877}{[1][870][]870}{}{}{}}
\newlabel{iv:eq:K99:E77-3}{{18.878}{870}{Selected E6 returns with a fixed quadratic cap}{equation.18.878}{}}
\newlabel{iv:eq:K99:E77-3@cref}{{[equation][878][18]18.878}{[1][870][]870}{}{}{}}
\newlabel{iv:eq:K99:E77-4}{{18.879}{870}{Selected E6 returns with a fixed quadratic cap}{equation.18.879}{}}
\newlabel{iv:eq:K99:E77-4@cref}{{[equation][879][18]18.879}{[1][870][]870}{}{}{}}
\newlabel{iv:proof:K99:E87}{{{{\textup  {(2)}}}}{870}{Selected E6 returns with a fixed quadratic cap}{section*.512}{}}
\newlabel{iv:proof:K99:E87@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][870][]870}{}{}{}}
\newlabel{iv:eq:K99:E87-1}{{18.880}{870}{Selected E6 returns with a fixed quadratic cap}{equation.18.880}{}}
\newlabel{iv:eq:K99:E87-1@cref}{{[equation][880][18]18.880}{[1][870][]870}{}{}{}}
\newlabel{iv:eq:K99:E87-2}{{18.881}{871}{Selected E6 returns with a fixed quadratic cap}{equation.18.881}{}}
\newlabel{iv:eq:K99:E87-2@cref}{{[equation][881][18]18.881}{[1][871][]871}{}{}{}}
\newlabel{iv:eq:K99:E87-3}{{18.882}{871}{Selected E6 returns with a fixed quadratic cap}{equation.18.882}{}}
\newlabel{iv:eq:K99:E87-3@cref}{{[equation][882][18]18.882}{[1][871][]871}{}{}{}}
\newlabel{iv:eq:K99:E87-4}{{18.883}{871}{Selected E6 returns with a fixed quadratic cap}{equation.18.883}{}}
\newlabel{iv:eq:K99:E87-4@cref}{{[equation][883][18]18.883}{[1][871][]871}{}{}{}}
\newlabel{iv:eq:K99:E87-5}{{18.884}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.884}{}}
\newlabel{iv:eq:K99:E87-5@cref}{{[equation][884][18]18.884}{[1][871][]872}{}{}{}}
\newlabel{iv:eq:K99:E87-6}{{18.885}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.885}{}}
\newlabel{iv:eq:K99:E87-6@cref}{{[equation][885][18]18.885}{[1][872][]872}{}{}{}}
\newlabel{iv:eq:K99:E87-7}{{18.886}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.886}{}}
\newlabel{iv:eq:K99:E87-7@cref}{{[equation][886][18]18.886}{[1][872][]872}{}{}{}}
\newlabel{iv:eq:K99:E87-8}{{18.887}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.887}{}}
\newlabel{iv:eq:K99:E87-8@cref}{{[equation][887][18]18.887}{[1][872][]872}{}{}{}}
\newlabel{iv:eq:K99:E87-9}{{18.888}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.888}{}}
\newlabel{iv:eq:K99:E87-9@cref}{{[equation][888][18]18.888}{[1][872][]872}{}{}{}}
\newlabel{iv:eq:K99:E87-10}{{18.889}{872}{Selected E6 returns with a fixed quadratic cap}{equation.18.889}{}}
\newlabel{iv:eq:K99:E87-10@cref}{{[equation][889][18]18.889}{[1][872][]872}{}{}{}}
\newlabel{iv:proof:K99:part-graphs}{{{{\textup  {(3)}}}}{873}{Selected E6 returns with a fixed quadratic cap}{Item.1063}{}}
\newlabel{iv:proof:K99:part-graphs@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][872][]873}{}{}{}}
\newlabel{iv:proof:K99:E74}{{{{\textup  {(3)}}}}{873}{Selected E6 returns with a fixed quadratic cap}{section*.513}{}}
\newlabel{iv:proof:K99:E74@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][872][]873}{}{}{}}
\newlabel{iv:eq:K99:E74-1}{{18.890}{873}{Selected E6 returns with a fixed quadratic cap}{equation.18.890}{}}
\newlabel{iv:eq:K99:E74-1@cref}{{[equation][890][18]18.890}{[1][873][]873}{}{}{}}
\newlabel{iv:eq:K99:E74-2}{{18.891}{873}{Selected E6 returns with a fixed quadratic cap}{equation.18.891}{}}
\newlabel{iv:eq:K99:E74-2@cref}{{[equation][891][18]18.891}{[1][873][]873}{}{}{}}
\newlabel{iv:eq:K99:E74-3}{{18.892}{873}{Selected E6 returns with a fixed quadratic cap}{equation.18.892}{}}
\newlabel{iv:eq:K99:E74-3@cref}{{[equation][892][18]18.892}{[1][873][]873}{}{}{}}
\newlabel{iv:proof:K99:E75}{{{{\textup  {(3)}}}}{873}{Selected E6 returns with a fixed quadratic cap}{section*.514}{}}
\newlabel{iv:proof:K99:E75@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][873][]873}{}{}{}}
\newlabel{iv:eq:K99:E75-1}{{18.893}{873}{Selected E6 returns with a fixed quadratic cap}{equation.18.893}{}}
\newlabel{iv:eq:K99:E75-1@cref}{{[equation][893][18]18.893}{[1][873][]873}{}{}{}}
\newlabel{iv:eq:K99:E75-2}{{18.894}{874}{Selected E6 returns with a fixed quadratic cap}{equation.18.894}{}}
\newlabel{iv:eq:K99:E75-2@cref}{{[equation][894][18]18.894}{[1][873][]874}{}{}{}}
\newlabel{iv:proof:K99:E76}{{{{\textup  {(3)}}}}{874}{Selected E6 returns with a fixed quadratic cap}{section*.515}{}}
\newlabel{iv:proof:K99:E76@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][874][]874}{}{}{}}
\newlabel{iv:eq:K99:E76-1}{{18.895}{874}{Selected E6 returns with a fixed quadratic cap}{equation.18.895}{}}
\newlabel{iv:eq:K99:E76-1@cref}{{[equation][895][18]18.895}{[1][874][]874}{}{}{}}
\newlabel{iv:eq:K99:E76-2}{{18.896}{874}{Selected E6 returns with a fixed quadratic cap}{equation.18.896}{}}
\newlabel{iv:eq:K99:E76-2@cref}{{[equation][896][18]18.896}{[1][874][]874}{}{}{}}
\newlabel{iv:eq:K99:E76-3}{{18.897}{874}{Selected E6 returns with a fixed quadratic cap}{equation.18.897}{}}
\newlabel{iv:eq:K99:E76-3@cref}{{[equation][897][18]18.897}{[1][874][]874}{}{}{}}
\newlabel{iv:eq:K99:E76-4}{{18.898}{875}{Selected E6 returns with a fixed quadratic cap}{equation.18.898}{}}
\newlabel{iv:eq:K99:E76-4@cref}{{[equation][898][18]18.898}{[1][874][]875}{}{}{}}
\newlabel{iv:eq:K99:E76-5}{{18.899}{875}{Selected E6 returns with a fixed quadratic cap}{equation.18.899}{}}
\newlabel{iv:eq:K99:E76-5@cref}{{[equation][899][18]18.899}{[1][874][]875}{}{}{}}
\newlabel{iv:eq:K99:E76-6}{{18.900}{875}{Selected E6 returns with a fixed quadratic cap}{equation.18.900}{}}
\newlabel{iv:eq:K99:E76-6@cref}{{[equation][900][18]18.900}{[1][875][]875}{}{}{}}
\newlabel{iv:eq:K99:E76-7}{{18.901}{875}{Selected E6 returns with a fixed quadratic cap}{equation.18.901}{}}
\newlabel{iv:eq:K99:E76-7@cref}{{[equation][901][18]18.901}{[1][875][]875}{}{}{}}
\newlabel{iv:proof:K99:E79}{{{{\textup  {(3)}}}}{875}{Selected E6 returns with a fixed quadratic cap}{section*.516}{}}
\newlabel{iv:proof:K99:E79@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][875][]875}{}{}{}}
\newlabel{iv:eq:K99:E79-1}{{18.902}{875}{Selected E6 returns with a fixed quadratic cap}{equation.18.902}{}}
\newlabel{iv:eq:K99:E79-1@cref}{{[equation][902][18]18.902}{[1][875][]875}{}{}{}}
\newlabel{iv:eq:K99:E79-2}{{18.903}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.903}{}}
\newlabel{iv:eq:K99:E79-2@cref}{{[equation][903][18]18.903}{[1][875][]876}{}{}{}}
\newlabel{iv:proof:K99:E80}{{{{\textup  {(3)}}}}{876}{Selected E6 returns with a fixed quadratic cap}{section*.517}{}}
\newlabel{iv:proof:K99:E80@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:E80-1}{{18.904}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.904}{}}
\newlabel{iv:eq:K99:E80-1@cref}{{[equation][904][18]18.904}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:E80-2}{{18.905}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.905}{}}
\newlabel{iv:eq:K99:E80-2@cref}{{[equation][905][18]18.905}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:E80-3}{{18.906}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.906}{}}
\newlabel{iv:eq:K99:E80-3@cref}{{[equation][906][18]18.906}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:E80-4}{{18.907}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.907}{}}
\newlabel{iv:eq:K99:E80-4@cref}{{[equation][907][18]18.907}{[1][876][]876}{}{}{}}
\newlabel{iv:proof:K99:EP-1}{{{{\textup  {(3)}}}}{876}{Selected E6 returns with a fixed quadratic cap}{section*.518}{}}
\newlabel{iv:proof:K99:EP-1@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:EP-1}{{18.908}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.908}{}}
\newlabel{iv:eq:K99:EP-1@cref}{{[equation][908][18]18.908}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:EP-2}{{18.909}{876}{Selected E6 returns with a fixed quadratic cap}{equation.18.909}{}}
\newlabel{iv:eq:K99:EP-2@cref}{{[equation][909][18]18.909}{[1][876][]876}{}{}{}}
\newlabel{iv:eq:K99:EP-3}{{18.910}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.910}{}}
\newlabel{iv:eq:K99:EP-3@cref}{{[equation][910][18]18.910}{[1][876][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-4}{{18.911}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.911}{}}
\newlabel{iv:eq:K99:EP-4@cref}{{[equation][911][18]18.911}{[1][877][]877}{}{}{}}
\newlabel{iv:proof:K99:EP-2}{{{{\textup  {(3)}}}}{877}{Selected E6 returns with a fixed quadratic cap}{section*.519}{}}
\newlabel{iv:proof:K99:EP-2@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-5}{{18.912}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.912}{}}
\newlabel{iv:eq:K99:EP-5@cref}{{[equation][912][18]18.912}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-6}{{18.913}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.913}{}}
\newlabel{iv:eq:K99:EP-6@cref}{{[equation][913][18]18.913}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-7}{{18.914}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.914}{}}
\newlabel{iv:eq:K99:EP-7@cref}{{[equation][914][18]18.914}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-8}{{18.915}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.915}{}}
\newlabel{iv:eq:K99:EP-8@cref}{{[equation][915][18]18.915}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-9}{{18.916}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.916}{}}
\newlabel{iv:eq:K99:EP-9@cref}{{[equation][916][18]18.916}{[1][877][]877}{}{}{}}
\newlabel{iv:eq:K99:EP-10}{{18.917}{877}{Selected E6 returns with a fixed quadratic cap}{equation.18.917}{}}
\newlabel{iv:eq:K99:EP-10@cref}{{[equation][917][18]18.917}{[1][877][]877}{}{}{}}
\newlabel{iv:proof:K99:EP-3}{{{{\textup  {(3)}}}}{878}{Selected E6 returns with a fixed quadratic cap}{section*.520}{}}
\newlabel{iv:proof:K99:EP-3@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][877][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-11}{{18.918}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.918}{}}
\newlabel{iv:eq:K99:EP-11@cref}{{[equation][918][18]18.918}{[1][877][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-12}{{18.919}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.919}{}}
\newlabel{iv:eq:K99:EP-12@cref}{{[equation][919][18]18.919}{[1][877][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-13}{{18.920}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.920}{}}
\newlabel{iv:eq:K99:EP-13@cref}{{[equation][920][18]18.920}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-14}{{18.921}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.921}{}}
\newlabel{iv:eq:K99:EP-14@cref}{{[equation][921][18]18.921}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-15}{{18.922}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.922}{}}
\newlabel{iv:eq:K99:EP-15@cref}{{[equation][922][18]18.922}{[1][878][]878}{}{}{}}
\newlabel{iv:proof:K99:EP-4}{{{{\textup  {(3)}}}}{878}{Selected E6 returns with a fixed quadratic cap}{section*.521}{}}
\newlabel{iv:proof:K99:EP-4@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-16}{{18.923}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.923}{}}
\newlabel{iv:eq:K99:EP-16@cref}{{[equation][923][18]18.923}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-17}{{18.924}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.924}{}}
\newlabel{iv:eq:K99:EP-17@cref}{{[equation][924][18]18.924}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-18}{{18.925}{878}{Selected E6 returns with a fixed quadratic cap}{equation.18.925}{}}
\newlabel{iv:eq:K99:EP-18@cref}{{[equation][925][18]18.925}{[1][878][]878}{}{}{}}
\newlabel{iv:proof:K99:EP-5}{{{{\textup  {(3)}}}}{878}{Selected E6 returns with a fixed quadratic cap}{section*.522}{}}
\newlabel{iv:proof:K99:EP-5@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][878][]878}{}{}{}}
\newlabel{iv:eq:K99:EP-19}{{18.926}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.926}{}}
\newlabel{iv:eq:K99:EP-19@cref}{{[equation][926][18]18.926}{[1][878][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-20}{{18.927}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.927}{}}
\newlabel{iv:eq:K99:EP-20@cref}{{[equation][927][18]18.927}{[1][879][]879}{}{}{}}
\newlabel{iv:proof:K99:EP-6}{{{{\textup  {(3)}}}}{879}{Selected E6 returns with a fixed quadratic cap}{section*.523}{}}
\newlabel{iv:proof:K99:EP-6@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][879][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-21}{{18.928}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.928}{}}
\newlabel{iv:eq:K99:EP-21@cref}{{[equation][928][18]18.928}{[1][879][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-22}{{18.929}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.929}{}}
\newlabel{iv:eq:K99:EP-22@cref}{{[equation][929][18]18.929}{[1][879][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-23}{{18.930}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.930}{}}
\newlabel{iv:eq:K99:EP-23@cref}{{[equation][930][18]18.930}{[1][879][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-24}{{18.931}{879}{Selected E6 returns with a fixed quadratic cap}{equation.18.931}{}}
\newlabel{iv:eq:K99:EP-24@cref}{{[equation][931][18]18.931}{[1][879][]879}{}{}{}}
\newlabel{iv:eq:K99:EP-25}{{18.932}{880}{Selected E6 returns with a fixed quadratic cap}{equation.18.932}{}}
\newlabel{iv:eq:K99:EP-25@cref}{{[equation][932][18]18.932}{[1][880][]880}{}{}{}}
\newlabel{iv:eq:K99:EP-26}{{18.933}{880}{Selected E6 returns with a fixed quadratic cap}{equation.18.933}{}}
\newlabel{iv:eq:K99:EP-26@cref}{{[equation][933][18]18.933}{[1][880][]880}{}{}{}}
\newlabel{iv:eq:K99:EP-27}{{18.934}{880}{Selected E6 returns with a fixed quadratic cap}{equation.18.934}{}}
\newlabel{iv:eq:K99:EP-27@cref}{{[equation][934][18]18.934}{[1][880][]880}{}{}{}}
\newlabel{iv:eq:K99:EP-28}{{18.935}{880}{Selected E6 returns with a fixed quadratic cap}{equation.18.935}{}}
\newlabel{iv:eq:K99:EP-28@cref}{{[equation][935][18]18.935}{[1][880][]880}{}{}{}}
\newlabel{iv:proof:K99:E86}{{{{\textup  {(3)}}}}{880}{Selected E6 returns with a fixed quadratic cap}{section*.524}{}}
\newlabel{iv:proof:K99:E86@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][880][]880}{}{}{}}
\newlabel{iv:eq:K99:E86-1}{{18.936}{880}{Selected E6 returns with a fixed quadratic cap}{equation.18.936}{}}
\newlabel{iv:eq:K99:E86-1@cref}{{[equation][936][18]18.936}{[1][880][]880}{}{}{}}
\newlabel{iv:eq:K99:E86-2}{{18.937}{881}{Selected E6 returns with a fixed quadratic cap}{equation.18.937}{}}
\newlabel{iv:eq:K99:E86-2@cref}{{[equation][937][18]18.937}{[1][880][]881}{}{}{}}
\newlabel{iv:eq:K99:E86-3}{{18.938}{881}{Selected E6 returns with a fixed quadratic cap}{equation.18.938}{}}
\newlabel{iv:eq:K99:E86-3@cref}{{[equation][938][18]18.938}{[1][881][]881}{}{}{}}
\newlabel{iv:proof:K99:E78}{{{{\textup  {(3)}}}}{881}{Selected E6 returns with a fixed quadratic cap}{section*.525}{}}
\newlabel{iv:proof:K99:E78@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][881][]881}{}{}{}}
\newlabel{iv:eq:K99:E78-1}{{18.939}{881}{Selected E6 returns with a fixed quadratic cap}{equation.18.939}{}}
\newlabel{iv:eq:K99:E78-1@cref}{{[equation][939][18]18.939}{[1][881][]881}{}{}{}}
\newlabel{iv:eq:K99:E78-2}{{18.940}{881}{Selected E6 returns with a fixed quadratic cap}{equation.18.940}{}}
\newlabel{iv:eq:K99:E78-2@cref}{{[equation][940][18]18.940}{[1][881][]881}{}{}{}}
\newlabel{iv:proof:K99:E89}{{{{\textup  {(3)}}}}{881}{Selected E6 returns with a fixed quadratic cap}{section*.526}{}}
\newlabel{iv:proof:K99:E89@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][881][]881}{}{}{}}
\newlabel{iv:eq:K99:E89-1}{{18.941}{881}{Selected E6 returns with a fixed quadratic cap}{equation.18.941}{}}
\newlabel{iv:eq:K99:E89-1@cref}{{[equation][941][18]18.941}{[1][881][]881}{}{}{}}
\newlabel{iv:eq:K99:E89-2}{{18.942}{882}{Selected E6 returns with a fixed quadratic cap}{equation.18.942}{}}
\newlabel{iv:eq:K99:E89-2@cref}{{[equation][942][18]18.942}{[1][881][]882}{}{}{}}
\newlabel{iv:eq:K99:E89-3}{{18.943}{882}{Selected E6 returns with a fixed quadratic cap}{equation.18.943}{}}
\newlabel{iv:eq:K99:E89-3@cref}{{[equation][943][18]18.943}{[1][882][]882}{}{}{}}
\newlabel{iv:proof:K99:part-tate}{{{{\textup  {(4)}}}}{882}{Selected E6 returns with a fixed quadratic cap}{Item.1064}{}}
\newlabel{iv:proof:K99:part-tate@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][882][]882}{}{}{}}
\newlabel{iv:proof:K99:E81}{{{{\textup  {(4)}}}}{882}{Selected E6 returns with a fixed quadratic cap}{section*.527}{}}
\newlabel{iv:proof:K99:E81@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][882][]882}{}{}{}}
\newlabel{iv:eq:K99:E81-1}{{18.944}{882}{Selected E6 returns with a fixed quadratic cap}{equation.18.944}{}}
\newlabel{iv:eq:K99:E81-1@cref}{{[equation][944][18]18.944}{[1][882][]882}{}{}{}}
\newlabel{iv:eq:K99:E81-2}{{18.945}{882}{Selected E6 returns with a fixed quadratic cap}{equation.18.945}{}}
\newlabel{iv:eq:K99:E81-2@cref}{{[equation][945][18]18.945}{[1][882][]882}{}{}{}}
\newlabel{iv:eq:K99:E81-3}{{18.946}{882}{Selected E6 returns with a fixed quadratic cap}{equation.18.946}{}}
\newlabel{iv:eq:K99:E81-3@cref}{{[equation][946][18]18.946}{[1][882][]882}{}{}{}}
\newlabel{iv:eq:K99:E81-4}{{18.947}{883}{Selected E6 returns with a fixed quadratic cap}{equation.18.947}{}}
\newlabel{iv:eq:K99:E81-4@cref}{{[equation][947][18]18.947}{[1][882][]883}{}{}{}}
\newlabel{iv:eq:K99:E81-5}{{18.948}{883}{Selected E6 returns with a fixed quadratic cap}{equation.18.948}{}}
\newlabel{iv:eq:K99:E81-5@cref}{{[equation][948][18]18.948}{[1][883][]883}{}{}{}}
\newlabel{iv:eq:K99:E81-6}{{18.949}{883}{Selected E6 returns with a fixed quadratic cap}{equation.18.949}{}}
\newlabel{iv:eq:K99:E81-6@cref}{{[equation][949][18]18.949}{[1][883][]883}{}{}{}}
\newlabel{iv:eq:K99:E81-7}{{18.950}{883}{Selected E6 returns with a fixed quadratic cap}{equation.18.950}{}}
\newlabel{iv:eq:K99:E81-7@cref}{{[equation][950][18]18.950}{[1][883][]883}{}{}{}}
\newlabel{iv:eq:K99:E81-8}{{18.951}{883}{Selected E6 returns with a fixed quadratic cap}{equation.18.951}{}}
\newlabel{iv:eq:K99:E81-8@cref}{{[equation][951][18]18.951}{[1][883][]883}{}{}{}}
\newlabel{iv:eq:K99:E81-10}{{18.952}{884}{Selected E6 returns with a fixed quadratic cap}{equation.18.952}{}}
\newlabel{iv:eq:K99:E81-10@cref}{{[equation][952][18]18.952}{[1][883][]884}{}{}{}}
\newlabel{iv:eq:K99:E81-9}{{18.953}{884}{Selected E6 returns with a fixed quadratic cap}{equation.18.953}{}}
\newlabel{iv:eq:K99:E81-9@cref}{{[equation][953][18]18.953}{[1][884][]884}{}{}{}}
\newlabel{iv:proof:K99:E82}{{{{\textup  {(4)}}}}{884}{Selected E6 returns with a fixed quadratic cap}{section*.528}{}}
\newlabel{iv:proof:K99:E82@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][884][]884}{}{}{}}
\newlabel{iv:eq:K99:E82-1}{{18.954}{884}{Selected E6 returns with a fixed quadratic cap}{equation.18.954}{}}
\newlabel{iv:eq:K99:E82-1@cref}{{[equation][954][18]18.954}{[1][884][]884}{}{}{}}
\newlabel{iv:eq:K99:E82-2}{{18.955}{884}{Selected E6 returns with a fixed quadratic cap}{equation.18.955}{}}
\newlabel{iv:eq:K99:E82-2@cref}{{[equation][955][18]18.955}{[1][884][]884}{}{}{}}
\newlabel{iv:eq:K99:E82-3}{{18.956}{884}{Selected E6 returns with a fixed quadratic cap}{equation.18.956}{}}
\newlabel{iv:eq:K99:E82-3@cref}{{[equation][956][18]18.956}{[1][884][]884}{}{}{}}
\newlabel{iv:eq:K99:E82-4}{{18.957}{885}{Selected E6 returns with a fixed quadratic cap}{equation.18.957}{}}
\newlabel{iv:eq:K99:E82-4@cref}{{[equation][957][18]18.957}{[1][885][]885}{}{}{}}
\newlabel{iv:eq:K99:E82-5}{{18.958}{885}{Selected E6 returns with a fixed quadratic cap}{equation.18.958}{}}
\newlabel{iv:eq:K99:E82-5@cref}{{[equation][958][18]18.958}{[1][885][]885}{}{}{}}
\newlabel{iv:proof:K99:E83}{{{{\textup  {(4)}}}}{885}{Selected E6 returns with a fixed quadratic cap}{section*.529}{}}
\newlabel{iv:proof:K99:E83@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][885][]885}{}{}{}}
\newlabel{iv:eq:K99:E83-1}{{18.959}{885}{Selected E6 returns with a fixed quadratic cap}{equation.18.959}{}}
\newlabel{iv:eq:K99:E83-1@cref}{{[equation][959][18]18.959}{[1][885][]885}{}{}{}}
\newlabel{iv:eq:K99:E83-2}{{18.960}{885}{Selected E6 returns with a fixed quadratic cap}{equation.18.960}{}}
\newlabel{iv:eq:K99:E83-2@cref}{{[equation][960][18]18.960}{[1][885][]885}{}{}{}}
\newlabel{iv:eq:K99:E83-3}{{18.961}{886}{Selected E6 returns with a fixed quadratic cap}{equation.18.961}{}}
\newlabel{iv:eq:K99:E83-3@cref}{{[equation][961][18]18.961}{[1][885][]886}{}{}{}}
\newlabel{iv:proof:K99:E84}{{{{\textup  {(4)}}}}{886}{Selected E6 returns with a fixed quadratic cap}{section*.530}{}}
\newlabel{iv:proof:K99:E84@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][886][]886}{}{}{}}
\newlabel{iv:eq:K99:E84-1}{{18.962}{886}{Selected E6 returns with a fixed quadratic cap}{equation.18.962}{}}
\newlabel{iv:eq:K99:E84-1@cref}{{[equation][962][18]18.962}{[1][886][]886}{}{}{}}
\newlabel{iv:eq:K99:E84-2}{{18.963}{886}{Selected E6 returns with a fixed quadratic cap}{equation.18.963}{}}
\newlabel{iv:eq:K99:E84-2@cref}{{[equation][963][18]18.963}{[1][886][]886}{}{}{}}
\newlabel{iv:eq:K99:E84-3}{{18.964}{886}{Selected E6 returns with a fixed quadratic cap}{equation.18.964}{}}
\newlabel{iv:eq:K99:E84-3@cref}{{[equation][964][18]18.964}{[1][886][]886}{}{}{}}
\newlabel{iv:proof:K99:E85}{{{{\textup  {(4)}}}}{886}{Selected E6 returns with a fixed quadratic cap}{section*.531}{}}
\newlabel{iv:proof:K99:E85@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][886][]886}{}{}{}}
\newlabel{iv:eq:K99:E85-1}{{18.965}{886}{Selected E6 returns with a fixed quadratic cap}{equation.18.965}{}}
\newlabel{iv:eq:K99:E85-1@cref}{{[equation][965][18]18.965}{[1][886][]886}{}{}{}}
\newlabel{iv:eq:K99:E85-2}{{18.966}{887}{Selected E6 returns with a fixed quadratic cap}{equation.18.966}{}}
\newlabel{iv:eq:K99:E85-2@cref}{{[equation][966][18]18.966}{[1][887][]887}{}{}{}}
\newlabel{iv:eq:K99:E85-3}{{18.967}{887}{Selected E6 returns with a fixed quadratic cap}{equation.18.967}{}}
\newlabel{iv:eq:K99:E85-3@cref}{{[equation][967][18]18.967}{[1][887][]887}{}{}{}}
\newlabel{iv:eq:K99:E85-4}{{18.968}{887}{Selected E6 returns with a fixed quadratic cap}{equation.18.968}{}}
\newlabel{iv:eq:K99:E85-4@cref}{{[equation][968][18]18.968}{[1][887][]887}{}{}{}}
\newlabel{iv:proof:K99:E88}{{{{\textup  {(4)}}}}{887}{Selected E6 returns with a fixed quadratic cap}{section*.532}{}}
\newlabel{iv:proof:K99:E88@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][887][]887}{}{}{}}
\newlabel{iv:eq:K99:E88-1}{{18.969}{887}{Selected E6 returns with a fixed quadratic cap}{equation.18.969}{}}
\newlabel{iv:eq:K99:E88-1@cref}{{[equation][969][18]18.969}{[1][887][]887}{}{}{}}
\newlabel{iv:eq:K99:E88-2}{{18.970}{888}{Selected E6 returns with a fixed quadratic cap}{equation.18.970}{}}
\newlabel{iv:eq:K99:E88-2@cref}{{[equation][970][18]18.970}{[1][888][]888}{}{}{}}
\newlabel{iv:eq:K99:E88-3}{{18.971}{888}{Selected E6 returns with a fixed quadratic cap}{equation.18.971}{}}
\newlabel{iv:eq:K99:E88-3@cref}{{[equation][971][18]18.971}{[1][888][]888}{}{}{}}
\newlabel{iv:eq:K99:E88-4}{{18.972}{888}{Selected E6 returns with a fixed quadratic cap}{equation.18.972}{}}
\newlabel{iv:eq:K99:E88-4@cref}{{[equation][972][18]18.972}{[1][888][]888}{}{}{}}
\newlabel{iv:eq:K99:E88-5}{{18.973}{888}{Selected E6 returns with a fixed quadratic cap}{equation.18.973}{}}
\newlabel{iv:eq:K99:E88-5@cref}{{[equation][973][18]18.973}{[1][888][]888}{}{}{}}
\newlabel{iv:proof:K99:E90}{{{{\textup  {(4)}}}}{888}{Selected E6 returns with a fixed quadratic cap}{section*.533}{}}
\newlabel{iv:proof:K99:E90@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][888][]888}{}{}{}}
\newlabel{iv:eq:K99:E90-1}{{18.974}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.974}{}}
\newlabel{iv:eq:K99:E90-1@cref}{{[equation][974][18]18.974}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-2}{{18.975}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.975}{}}
\newlabel{iv:eq:K99:E90-2@cref}{{[equation][975][18]18.975}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-3}{{18.976}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.976}{}}
\newlabel{iv:eq:K99:E90-3@cref}{{[equation][976][18]18.976}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-4}{{18.977}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.977}{}}
\newlabel{iv:eq:K99:E90-4@cref}{{[equation][977][18]18.977}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-5}{{18.978}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.978}{}}
\newlabel{iv:eq:K99:E90-5@cref}{{[equation][978][18]18.978}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-6}{{18.979}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.979}{}}
\newlabel{iv:eq:K99:E90-6@cref}{{[equation][979][18]18.979}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-7}{{18.980}{889}{Selected E6 returns with a fixed quadratic cap}{equation.18.980}{}}
\newlabel{iv:eq:K99:E90-7@cref}{{[equation][980][18]18.980}{[1][889][]889}{}{}{}}
\newlabel{iv:eq:K99:E90-8}{{18.981}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.981}{}}
\newlabel{iv:eq:K99:E90-8@cref}{{[equation][981][18]18.981}{[1][889][]890}{}{}{}}
\newlabel{iv:eq:K99:E90-9}{{18.982}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.982}{}}
\newlabel{iv:eq:K99:E90-9@cref}{{[equation][982][18]18.982}{[1][889][]890}{}{}{}}
\newlabel{iv:proof:K99:part-parents}{{{{\textup  {(5)}}}}{890}{Selected E6 returns with a fixed quadratic cap}{Item.1065}{}}
\newlabel{iv:proof:K99:part-parents@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][890][]890}{}{}{}}
\newlabel{iv:proof:K99:E91}{{{{\textup  {(5)}}}}{890}{Selected E6 returns with a fixed quadratic cap}{section*.534}{}}
\newlabel{iv:proof:K99:E91@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][890][]890}{}{}{}}
\newlabel{iv:eq:K99:E91-1}{{18.983}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.983}{}}
\newlabel{iv:eq:K99:E91-1@cref}{{[equation][983][18]18.983}{[1][890][]890}{}{}{}}
\newlabel{iv:eq:K99:E91-2}{{18.984}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.984}{}}
\newlabel{iv:eq:K99:E91-2@cref}{{[equation][984][18]18.984}{[1][890][]890}{}{}{}}
\newlabel{iv:eq:K99:E91-3}{{18.985}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.985}{}}
\newlabel{iv:eq:K99:E91-3@cref}{{[equation][985][18]18.985}{[1][890][]890}{}{}{}}
\newlabel{iv:eq:K99:E91-4}{{18.986}{890}{Selected E6 returns with a fixed quadratic cap}{equation.18.986}{}}
\newlabel{iv:eq:K99:E91-4@cref}{{[equation][986][18]18.986}{[1][890][]890}{}{}{}}
\newlabel{iv:proof:K99:E92}{{{{\textup  {(5)}}}}{891}{Selected E6 returns with a fixed quadratic cap}{section*.535}{}}
\newlabel{iv:proof:K99:E92@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][890][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-1}{{18.987}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.987}{}}
\newlabel{iv:eq:K99:E92-1@cref}{{[equation][987][18]18.987}{[1][890][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-2}{{18.988}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.988}{}}
\newlabel{iv:eq:K99:E92-2@cref}{{[equation][988][18]18.988}{[1][891][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-3}{{18.989}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.989}{}}
\newlabel{iv:eq:K99:E92-3@cref}{{[equation][989][18]18.989}{[1][891][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-4}{{18.990}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.990}{}}
\newlabel{iv:eq:K99:E92-4@cref}{{[equation][990][18]18.990}{[1][891][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-5}{{18.991}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.991}{}}
\newlabel{iv:eq:K99:E92-5@cref}{{[equation][991][18]18.991}{[1][891][]891}{}{}{}}
\newlabel{iv:eq:K99:E92-6}{{18.992}{891}{Selected E6 returns with a fixed quadratic cap}{equation.18.992}{}}
\newlabel{iv:eq:K99:E92-6@cref}{{[equation][992][18]18.992}{[1][891][]891}{}{}{}}
\newlabel{iv:proof:K99:E94}{{{{\textup  {(5)}}}}{891}{Selected E6 returns with a fixed quadratic cap}{section*.536}{}}
\newlabel{iv:proof:K99:E94@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][891][]891}{}{}{}}
\newlabel{iv:eq:K99:E94-1}{{18.993}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.993}{}}
\newlabel{iv:eq:K99:E94-1@cref}{{[equation][993][18]18.993}{[1][891][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-2}{{18.994}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.994}{}}
\newlabel{iv:eq:K99:E94-2@cref}{{[equation][994][18]18.994}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-3}{{18.995}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.995}{}}
\newlabel{iv:eq:K99:E94-3@cref}{{[equation][995][18]18.995}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-4}{{18.996}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.996}{}}
\newlabel{iv:eq:K99:E94-4@cref}{{[equation][996][18]18.996}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-5}{{18.997}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.997}{}}
\newlabel{iv:eq:K99:E94-5@cref}{{[equation][997][18]18.997}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-6}{{18.998}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.998}{}}
\newlabel{iv:eq:K99:E94-6@cref}{{[equation][998][18]18.998}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-7}{{18.999}{892}{Selected E6 returns with a fixed quadratic cap}{equation.18.999}{}}
\newlabel{iv:eq:K99:E94-7@cref}{{[equation][999][18]18.999}{[1][892][]892}{}{}{}}
\newlabel{iv:eq:K99:E94-8}{{18.1000}{893}{Selected E6 returns with a fixed quadratic cap}{equation.18.1000}{}}
\newlabel{iv:eq:K99:E94-8@cref}{{[equation][1000][18]18.1000}{[1][892][]893}{}{}{}}
\newlabel{iv:eq:K99:E94-9}{{18.1001}{893}{Selected E6 returns with a fixed quadratic cap}{equation.18.1001}{}}
\newlabel{iv:eq:K99:E94-9@cref}{{[equation][1001][18]18.1001}{[1][893][]893}{}{}{}}
\newlabel{iv:proof:K99:E97}{{{{\textup  {(5)}}}}{893}{Selected E6 returns with a fixed quadratic cap}{section*.537}{}}
\newlabel{iv:proof:K99:E97@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][893][]893}{}{}{}}
\newlabel{iv:eq:K99:E97-1}{{18.1002}{893}{Selected E6 returns with a fixed quadratic cap}{equation.18.1002}{}}
\newlabel{iv:eq:K99:E97-1@cref}{{[equation][1002][18]18.1002}{[1][893][]893}{}{}{}}
\newlabel{iv:eq:K99:E97-2}{{18.1003}{893}{Selected E6 returns with a fixed quadratic cap}{equation.18.1003}{}}
\newlabel{iv:eq:K99:E97-2@cref}{{[equation][1003][18]18.1003}{[1][893][]893}{}{}{}}
\newlabel{iv:eq:K99:E97-3}{{18.1004}{893}{Selected E6 returns with a fixed quadratic cap}{equation.18.1004}{}}
\newlabel{iv:eq:K99:E97-3@cref}{{[equation][1004][18]18.1004}{[1][893][]893}{}{}{}}
\newlabel{iv:eq:K99:E97-4}{{18.1005}{894}{Selected E6 returns with a fixed quadratic cap}{equation.18.1005}{}}
\newlabel{iv:eq:K99:E97-4@cref}{{[equation][1005][18]18.1005}{[1][893][]894}{}{}{}}
\newlabel{iv:eq:K99:E97-5}{{18.1006}{894}{Selected E6 returns with a fixed quadratic cap}{equation.18.1006}{}}
\newlabel{iv:eq:K99:E97-5@cref}{{[equation][1006][18]18.1006}{[1][894][]894}{}{}{}}
\newlabel{iv:eq:K99:E97-6}{{18.1007}{894}{Selected E6 returns with a fixed quadratic cap}{equation.18.1007}{}}
\newlabel{iv:eq:K99:E97-6@cref}{{[equation][1007][18]18.1007}{[1][894][]894}{}{}{}}
\newlabel{iv:eq:K99:E97-7}{{18.1008}{894}{Selected E6 returns with a fixed quadratic cap}{equation.18.1008}{}}
\newlabel{iv:eq:K99:E97-7@cref}{{[equation][1008][18]18.1008}{[1][894][]894}{}{}{}}
\newlabel{iv:eq:K99:E97-8}{{18.1009}{894}{Selected E6 returns with a fixed quadratic cap}{equation.18.1009}{}}
\newlabel{iv:eq:K99:E97-8@cref}{{[equation][1009][18]18.1009}{[1][894][]894}{}{}{}}
\newlabel{iv:proof:K99:E98}{{{{\textup  {(5)}}}}{895}{Selected E6 returns with a fixed quadratic cap}{section*.538}{}}
\newlabel{iv:proof:K99:E98@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-1}{{18.1010}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1010}{}}
\newlabel{iv:eq:K99:E98-1@cref}{{[equation][1010][18]18.1010}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-2}{{18.1011}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1011}{}}
\newlabel{iv:eq:K99:E98-2@cref}{{[equation][1011][18]18.1011}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-3}{{18.1012}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1012}{}}
\newlabel{iv:eq:K99:E98-3@cref}{{[equation][1012][18]18.1012}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-4}{{18.1013}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1013}{}}
\newlabel{iv:eq:K99:E98-4@cref}{{[equation][1013][18]18.1013}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-5}{{18.1014}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1014}{}}
\newlabel{iv:eq:K99:E98-5@cref}{{[equation][1014][18]18.1014}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-6}{{18.1015}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1015}{}}
\newlabel{iv:eq:K99:E98-6@cref}{{[equation][1015][18]18.1015}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-7}{{18.1016}{895}{Selected E6 returns with a fixed quadratic cap}{equation.18.1016}{}}
\newlabel{iv:eq:K99:E98-7@cref}{{[equation][1016][18]18.1016}{[1][895][]895}{}{}{}}
\newlabel{iv:eq:K99:E98-8}{{18.1017}{896}{Selected E6 returns with a fixed quadratic cap}{equation.18.1017}{}}
\newlabel{iv:eq:K99:E98-8@cref}{{[equation][1017][18]18.1017}{[1][895][]896}{}{}{}}
\newlabel{iv:eq:K99:E98-9}{{18.1018}{896}{Selected E6 returns with a fixed quadratic cap}{equation.18.1018}{}}
\newlabel{iv:eq:K99:E98-9@cref}{{[equation][1018][18]18.1018}{[1][896][]896}{}{}{}}
\newlabel{iv:proof:K99:E93}{{{{\textup  {(5)}}}}{896}{Selected E6 returns with a fixed quadratic cap}{section*.539}{}}
\newlabel{iv:proof:K99:E93@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][896][]896}{}{}{}}
\newlabel{iv:eq:K99:E93-1}{{18.1019}{896}{Selected E6 returns with a fixed quadratic cap}{equation.18.1019}{}}
\newlabel{iv:eq:K99:E93-1@cref}{{[equation][1019][18]18.1019}{[1][896][]896}{}{}{}}
\newlabel{iv:eq:K99:E93-2}{{18.1020}{896}{Selected E6 returns with a fixed quadratic cap}{equation.18.1020}{}}
\newlabel{iv:eq:K99:E93-2@cref}{{[equation][1020][18]18.1020}{[1][896][]896}{}{}{}}
\newlabel{iv:eq:K99:E93-3}{{18.1021}{896}{Selected E6 returns with a fixed quadratic cap}{equation.18.1021}{}}
\newlabel{iv:eq:K99:E93-3@cref}{{[equation][1021][18]18.1021}{[1][896][]896}{}{}{}}
\newlabel{iv:eq:K99:E93-4}{{18.1022}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1022}{}}
\newlabel{iv:eq:K99:E93-4@cref}{{[equation][1022][18]18.1022}{[1][896][]897}{}{}{}}
\newlabel{iv:eq:K99:E93-5}{{18.1023}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1023}{}}
\newlabel{iv:eq:K99:E93-5@cref}{{[equation][1023][18]18.1023}{[1][897][]897}{}{}{}}
\newlabel{iv:proof:K99:E95}{{{{\textup  {(5)}}}}{897}{Selected E6 returns with a fixed quadratic cap}{section*.540}{}}
\newlabel{iv:proof:K99:E95@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][897][]897}{}{}{}}
\newlabel{iv:eq:K99:E95-1}{{18.1024}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1024}{}}
\newlabel{iv:eq:K99:E95-1@cref}{{[equation][1024][18]18.1024}{[1][897][]897}{}{}{}}
\newlabel{iv:eq:K99:E95-2}{{18.1025}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1025}{}}
\newlabel{iv:eq:K99:E95-2@cref}{{[equation][1025][18]18.1025}{[1][897][]897}{}{}{}}
\newlabel{iv:eq:K99:E95-3}{{18.1026}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1026}{}}
\newlabel{iv:eq:K99:E95-3@cref}{{[equation][1026][18]18.1026}{[1][897][]897}{}{}{}}
\newlabel{iv:eq:K99:E95-4}{{18.1027}{897}{Selected E6 returns with a fixed quadratic cap}{equation.18.1027}{}}
\newlabel{iv:eq:K99:E95-4@cref}{{[equation][1027][18]18.1027}{[1][897][]897}{}{}{}}
\newlabel{iv:eq:K99:E95-5}{{18.1028}{898}{Selected E6 returns with a fixed quadratic cap}{equation.18.1028}{}}
\newlabel{iv:eq:K99:E95-5@cref}{{[equation][1028][18]18.1028}{[1][898][]898}{}{}{}}
\newlabel{iv:eq:K99:E95-6}{{18.1029}{898}{Selected E6 returns with a fixed quadratic cap}{equation.18.1029}{}}
\newlabel{iv:eq:K99:E95-6@cref}{{[equation][1029][18]18.1029}{[1][898][]898}{}{}{}}
\newlabel{iv:eq:K99:E95-7}{{18.1030}{898}{Selected E6 returns with a fixed quadratic cap}{equation.18.1030}{}}
\newlabel{iv:eq:K99:E95-7@cref}{{[equation][1030][18]18.1030}{[1][898][]898}{}{}{}}
\newlabel{iv:eq:K99:E95-8}{{18.1031}{898}{Selected E6 returns with a fixed quadratic cap}{equation.18.1031}{}}
\newlabel{iv:eq:K99:E95-8@cref}{{[equation][1031][18]18.1031}{[1][898][]898}{}{}{}}
\newlabel{iv:eq:K99:E95-9}{{18.1032}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1032}{}}
\newlabel{iv:eq:K99:E95-9@cref}{{[equation][1032][18]18.1032}{[1][898][]899}{}{}{}}
\newlabel{iv:eq:K99:E95-10}{{18.1033}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1033}{}}
\newlabel{iv:eq:K99:E95-10@cref}{{[equation][1033][18]18.1033}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E95-11}{{18.1034}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1034}{}}
\newlabel{iv:eq:K99:E95-11@cref}{{[equation][1034][18]18.1034}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E95-12}{{18.1035}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1035}{}}
\newlabel{iv:eq:K99:E95-12@cref}{{[equation][1035][18]18.1035}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E95-13}{{18.1036}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1036}{}}
\newlabel{iv:eq:K99:E95-13@cref}{{[equation][1036][18]18.1036}{[1][899][]899}{}{}{}}
\newlabel{iv:proof:K99:E96}{{{{\textup  {(5)}}}}{899}{Selected E6 returns with a fixed quadratic cap}{section*.541}{}}
\newlabel{iv:proof:K99:E96@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E96-1}{{18.1037}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1037}{}}
\newlabel{iv:eq:K99:E96-1@cref}{{[equation][1037][18]18.1037}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E96-2}{{18.1038}{899}{Selected E6 returns with a fixed quadratic cap}{equation.18.1038}{}}
\newlabel{iv:eq:K99:E96-2@cref}{{[equation][1038][18]18.1038}{[1][899][]899}{}{}{}}
\newlabel{iv:eq:K99:E96-3}{{18.1039}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1039}{}}
\newlabel{iv:eq:K99:E96-3@cref}{{[equation][1039][18]18.1039}{[1][899][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-4}{{18.1040}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1040}{}}
\newlabel{iv:eq:K99:E96-4@cref}{{[equation][1040][18]18.1040}{[1][899][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-5}{{18.1041}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1041}{}}
\newlabel{iv:eq:K99:E96-5@cref}{{[equation][1041][18]18.1041}{[1][900][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-6}{{18.1042}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1042}{}}
\newlabel{iv:eq:K99:E96-6@cref}{{[equation][1042][18]18.1042}{[1][900][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-7}{{18.1043}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1043}{}}
\newlabel{iv:eq:K99:E96-7@cref}{{[equation][1043][18]18.1043}{[1][900][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-8}{{18.1044}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1044}{}}
\newlabel{iv:eq:K99:E96-8@cref}{{[equation][1044][18]18.1044}{[1][900][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-9}{{18.1045}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1045}{}}
\newlabel{iv:eq:K99:E96-9@cref}{{[equation][1045][18]18.1045}{[1][900][]900}{}{}{}}
\newlabel{iv:eq:K99:E96-10}{{18.1046}{900}{Selected E6 returns with a fixed quadratic cap}{equation.18.1046}{}}
\newlabel{iv:eq:K99:E96-10@cref}{{[equation][1046][18]18.1046}{[1][900][]900}{}{}{}}
\newlabel{iv:proof:K99:part-common}{{{{\textup  {(6)}}}}{901}{Selected E6 returns with a fixed quadratic cap}{Item.1066}{}}
\newlabel{iv:proof:K99:part-common@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][900][]901}{}{}{}}
\newlabel{iv:proof:K99:CF1}{{{{\textup  {(6)}}}}{901}{Selected E6 returns with a fixed quadratic cap}{section*.542}{}}
\newlabel{iv:proof:K99:CF1@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][900][]901}{}{}{}}
\newlabel{iv:eq:K99:CFa}{{18.1047}{901}{Selected E6 returns with a fixed quadratic cap}{equation.18.1047}{}}
\newlabel{iv:eq:K99:CFa@cref}{{[equation][1047][18]18.1047}{[1][901][]901}{}{}{}}
\newlabel{iv:eq:K99:CFb}{{18.1048}{901}{Selected E6 returns with a fixed quadratic cap}{equation.18.1048}{}}
\newlabel{iv:eq:K99:CFb@cref}{{[equation][1048][18]18.1048}{[1][901][]901}{}{}{}}
\newlabel{iv:eq:K99:CFc}{{18.1049}{901}{Selected E6 returns with a fixed quadratic cap}{equation.18.1049}{}}
\newlabel{iv:eq:K99:CFc@cref}{{[equation][1049][18]18.1049}{[1][901][]901}{}{}{}}
\newlabel{iv:proof:K99:CF2}{{{{\textup  {(6)}}}}{901}{Selected E6 returns with a fixed quadratic cap}{section*.543}{}}
\newlabel{iv:proof:K99:CF2@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][901][]901}{}{}{}}
\newlabel{iv:eq:K99:CFd}{{18.1050}{902}{Selected E6 returns with a fixed quadratic cap}{equation.18.1050}{}}
\newlabel{iv:eq:K99:CFd@cref}{{[equation][1050][18]18.1050}{[1][902][]902}{}{}{}}
\newlabel{iv:proof:K99:CF3}{{{{\textup  {(6)}}}}{903}{Selected E6 returns with a fixed quadratic cap}{section*.544}{}}
\newlabel{iv:proof:K99:CF3@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][903][]903}{}{}{}}
\newlabel{iv:eq:K99:CFe}{{18.1051}{903}{Selected E6 returns with a fixed quadratic cap}{equation.18.1051}{}}
\newlabel{iv:eq:K99:CFe@cref}{{[equation][1051][18]18.1051}{[1][903][]903}{}{}{}}
\newlabel{iv:eq:K99:CFf}{{18.1052}{903}{Selected E6 returns with a fixed quadratic cap}{equation.18.1052}{}}
\newlabel{iv:eq:K99:CFf@cref}{{[equation][1052][18]18.1052}{[1][903][]903}{}{}{}}
\newlabel{iv:eq:K99:CFg}{{18.1053}{903}{Selected E6 returns with a fixed quadratic cap}{equation.18.1053}{}}
\newlabel{iv:eq:K99:CFg@cref}{{[equation][1053][18]18.1053}{[1][903][]903}{}{}{}}
\newlabel{iv:proof:K99:CF4}{{{{\textup  {(6)}}}}{904}{Selected E6 returns with a fixed quadratic cap}{section*.545}{}}
\newlabel{iv:proof:K99:CF4@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][904][]904}{}{}{}}
\newlabel{iv:eq:K99:CFh}{{18.1054}{904}{Selected E6 returns with a fixed quadratic cap}{equation.18.1054}{}}
\newlabel{iv:eq:K99:CFh@cref}{{[equation][1054][18]18.1054}{[1][904][]904}{}{}{}}
\newlabel{iv:proof:K99:E99}{{{{\textup  {(6)}}}}{904}{Selected E6 returns with a fixed quadratic cap}{section*.546}{}}
\newlabel{iv:proof:K99:E99@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][904][]904}{}{}{}}
\newlabel{iv:eq:K99:E99-1}{{18.1055}{904}{Selected E6 returns with a fixed quadratic cap}{equation.18.1055}{}}
\newlabel{iv:eq:K99:E99-1@cref}{{[equation][1055][18]18.1055}{[1][904][]904}{}{}{}}
\newlabel{iv:eq:K99:E99-2}{{18.1056}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1056}{}}
\newlabel{iv:eq:K99:E99-2@cref}{{[equation][1056][18]18.1056}{[1][904][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-3}{{18.1057}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1057}{}}
\newlabel{iv:eq:K99:E99-3@cref}{{[equation][1057][18]18.1057}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-4}{{18.1058}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1058}{}}
\newlabel{iv:eq:K99:E99-4@cref}{{[equation][1058][18]18.1058}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-5}{{18.1059}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1059}{}}
\newlabel{iv:eq:K99:E99-5@cref}{{[equation][1059][18]18.1059}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-6}{{18.1060}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1060}{}}
\newlabel{iv:eq:K99:E99-6@cref}{{[equation][1060][18]18.1060}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-7}{{18.1061}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1061}{}}
\newlabel{iv:eq:K99:E99-7@cref}{{[equation][1061][18]18.1061}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E99-8}{{18.1062}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1062}{}}
\newlabel{iv:eq:K99:E99-8@cref}{{[equation][1062][18]18.1062}{[1][905][]905}{}{}{}}
\newlabel{iv:proof:K99:E100}{{{{\textup  {(6)}}}}{905}{Selected E6 returns with a fixed quadratic cap}{section*.547}{}}
\newlabel{iv:proof:K99:E100@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E100-1}{{18.1063}{905}{Selected E6 returns with a fixed quadratic cap}{equation.18.1063}{}}
\newlabel{iv:eq:K99:E100-1@cref}{{[equation][1063][18]18.1063}{[1][905][]905}{}{}{}}
\newlabel{iv:eq:K99:E100-2}{{18.1064}{906}{Selected E6 returns with a fixed quadratic cap}{equation.18.1064}{}}
\newlabel{iv:eq:K99:E100-2@cref}{{[equation][1064][18]18.1064}{[1][905][]906}{}{}{}}
\newlabel{iv:eq:K99:E100-3}{{18.1065}{906}{Selected E6 returns with a fixed quadratic cap}{equation.18.1065}{}}
\newlabel{iv:eq:K99:E100-3@cref}{{[equation][1065][18]18.1065}{[1][906][]906}{}{}{}}
\newlabel{iv:eq:K99:E100-4}{{18.1066}{906}{Selected E6 returns with a fixed quadratic cap}{equation.18.1066}{}}
\newlabel{iv:eq:K99:E100-4@cref}{{[equation][1066][18]18.1066}{[1][906][]906}{}{}{}}
\newlabel{iv:eq:K99:E100-5}{{18.1067}{906}{Selected E6 returns with a fixed quadratic cap}{equation.18.1067}{}}
\newlabel{iv:eq:K99:E100-5@cref}{{[equation][1067][18]18.1067}{[1][906][]906}{}{}{}}
\newlabel{iv:eq:K99:E100-6}{{18.1068}{907}{Selected E6 returns with a fixed quadratic cap}{equation.18.1068}{}}
\newlabel{iv:eq:K99:E100-6@cref}{{[equation][1068][18]18.1068}{[1][907][]907}{}{}{}}
\newlabel{iv:eq:K99:E100-7}{{18.1069}{907}{Selected E6 returns with a fixed quadratic cap}{equation.18.1069}{}}
\newlabel{iv:eq:K99:E100-7@cref}{{[equation][1069][18]18.1069}{[1][907][]907}{}{}{}}
\newlabel{iv:eq:K99:E100-8}{{18.1070}{907}{Selected E6 returns with a fixed quadratic cap}{equation.18.1070}{}}
\newlabel{iv:eq:K99:E100-8@cref}{{[equation][1070][18]18.1070}{[1][907][]907}{}{}{}}
\newlabel{iv:eq:K99:E100-9}{{18.1071}{907}{Selected E6 returns with a fixed quadratic cap}{equation.18.1071}{}}
\newlabel{iv:eq:K99:E100-9@cref}{{[equation][1071][18]18.1071}{[1][907][]907}{}{}{}}
\newlabel{iv:eq:K99:E100-10}{{18.1072}{907}{Selected E6 returns with a fixed quadratic cap}{equation.18.1072}{}}
\newlabel{iv:eq:K99:E100-10@cref}{{[equation][1072][18]18.1072}{[1][907][]907}{}{}{}}
\newlabel{iv:proof:K99:PC0}{{{{\textup  {(6)}}}}{907}{Selected E6 returns with a fixed quadratic cap}{section*.548}{}}
\newlabel{iv:proof:K99:PC0@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][907][]907}{}{}{}}
\newlabel{iv:proof:K99:PC-1}{{{{\textup  {(6)}}}}{908}{Selected E6 returns with a fixed quadratic cap}{section*.549}{}}
\newlabel{iv:proof:K99:PC-1@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][908][]908}{}{}{}}
\newlabel{iv:eq:K99:PC-1}{{18.1073}{908}{Selected E6 returns with a fixed quadratic cap}{equation.18.1073}{}}
\newlabel{iv:eq:K99:PC-1@cref}{{[equation][1073][18]18.1073}{[1][908][]908}{}{}{}}
\newlabel{iv:eq:K99:PC-2}{{18.1074}{909}{Selected E6 returns with a fixed quadratic cap}{equation.18.1074}{}}
\newlabel{iv:eq:K99:PC-2@cref}{{[equation][1074][18]18.1074}{[1][909][]909}{}{}{}}
\newlabel{iv:proof:K99:PC-2}{{{{\textup  {(6)}}}}{909}{Selected E6 returns with a fixed quadratic cap}{section*.550}{}}
\newlabel{iv:proof:K99:PC-2@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][909][]909}{}{}{}}
\newlabel{iv:eq:K99:PC-3}{{18.1075}{909}{Selected E6 returns with a fixed quadratic cap}{equation.18.1075}{}}
\newlabel{iv:eq:K99:PC-3@cref}{{[equation][1075][18]18.1075}{[1][909][]909}{}{}{}}
\newlabel{iv:eq:K99:PC-4}{{18.1076}{909}{Selected E6 returns with a fixed quadratic cap}{equation.18.1076}{}}
\newlabel{iv:eq:K99:PC-4@cref}{{[equation][1076][18]18.1076}{[1][909][]909}{}{}{}}
\newlabel{iv:eq:K99:PC-5}{{18.1077}{909}{Selected E6 returns with a fixed quadratic cap}{equation.18.1077}{}}
\newlabel{iv:eq:K99:PC-5@cref}{{[equation][1077][18]18.1077}{[1][909][]909}{}{}{}}
\newlabel{iv:eq:K99:PC-6}{{18.1078}{909}{Selected E6 returns with a fixed quadratic cap}{equation.18.1078}{}}
\newlabel{iv:eq:K99:PC-6@cref}{{[equation][1078][18]18.1078}{[1][909][]909}{}{}{}}
\newlabel{iv:proof:K99:PC-3}{{{{\textup  {(6)}}}}{910}{Selected E6 returns with a fixed quadratic cap}{section*.551}{}}
\newlabel{iv:proof:K99:PC-3@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][909][]910}{}{}{}}
\newlabel{iv:eq:K99:PC-7}{{18.1079}{910}{Selected E6 returns with a fixed quadratic cap}{equation.18.1079}{}}
\newlabel{iv:eq:K99:PC-7@cref}{{[equation][1079][18]18.1079}{[1][909][]910}{}{}{}}
\newlabel{iv:eq:K99:PC-8}{{18.1080}{910}{Selected E6 returns with a fixed quadratic cap}{equation.18.1080}{}}
\newlabel{iv:eq:K99:PC-8@cref}{{[equation][1080][18]18.1080}{[1][910][]910}{}{}{}}
\newlabel{iv:proof:K99:boundary}{{{{\textup  {(6)}}}}{910}{Selected E6 returns with a fixed quadratic cap}{section*.552}{}}
\newlabel{iv:proof:K99:boundary@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][910][]910}{}{}{}}
\newlabel{iv:eq:K99:K99-boundary-inverse}{{18.1081}{910}{Selected E6 returns with a fixed quadratic cap}{equation.18.1081}{}}
\newlabel{iv:eq:K99:K99-boundary-inverse@cref}{{[equation][1081][18]18.1081}{[1][910][]910}{}{}{}}
\newlabel{iv:eq:K99:K99-boundary-line}{{18.1082}{910}{Selected E6 returns with a fixed quadratic cap}{equation.18.1082}{}}
\newlabel{iv:eq:K99:K99-boundary-line@cref}{{[equation][1082][18]18.1082}{[1][910][]910}{}{}{}}
\newlabel{iv:proof:K99:E101}{{{{\textup  {(6)}}}}{911}{Selected E6 returns with a fixed quadratic cap}{section*.553}{}}
\newlabel{iv:proof:K99:E101@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][910][]911}{}{}{}}
\newlabel{iv:eq:K99:E101-1}{{18.1083}{911}{Selected E6 returns with a fixed quadratic cap}{equation.18.1083}{}}
\newlabel{iv:eq:K99:E101-1@cref}{{[equation][1083][18]18.1083}{[1][911][]911}{}{}{}}
\newlabel{iv:eq:K99:E101-2}{{18.1084}{911}{Selected E6 returns with a fixed quadratic cap}{equation.18.1084}{}}
\newlabel{iv:eq:K99:E101-2@cref}{{[equation][1084][18]18.1084}{[1][911][]911}{}{}{}}
\newlabel{iv:proof:K99:part-compact}{{{{\textup  {(7)}}}}{911}{Selected E6 returns with a fixed quadratic cap}{Item.1067}{}}
\newlabel{iv:proof:K99:part-compact@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][911][]911}{}{}{}}
\newlabel{iv:proof:K99:E102}{{{{\textup  {(7)}}}}{911}{Selected E6 returns with a fixed quadratic cap}{section*.554}{}}
\newlabel{iv:proof:K99:E102@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][911][]911}{}{}{}}
\newlabel{iv:eq:K99:E102-1}{{18.1085}{911}{Selected E6 returns with a fixed quadratic cap}{equation.18.1085}{}}
\newlabel{iv:eq:K99:E102-1@cref}{{[equation][1085][18]18.1085}{[1][911][]911}{}{}{}}
\newlabel{iv:eq:K99:E102-2}{{18.1086}{911}{Selected E6 returns with a fixed quadratic cap}{equation.18.1086}{}}
\newlabel{iv:eq:K99:E102-2@cref}{{[equation][1086][18]18.1086}{[1][911][]911}{}{}{}}
\newlabel{iv:eq:K99:E102-3}{{18.1087}{912}{Selected E6 returns with a fixed quadratic cap}{equation.18.1087}{}}
\newlabel{iv:eq:K99:E102-3@cref}{{[equation][1087][18]18.1087}{[1][912][]912}{}{}{}}
\newlabel{iv:eq:K99:E102-4}{{18.1088}{912}{Selected E6 returns with a fixed quadratic cap}{equation.18.1088}{}}
\newlabel{iv:eq:K99:E102-4@cref}{{[equation][1088][18]18.1088}{[1][912][]912}{}{}{}}
\newlabel{iv:eq:K99:E102-5}{{18.1089}{912}{Selected E6 returns with a fixed quadratic cap}{equation.18.1089}{}}
\newlabel{iv:eq:K99:E102-5@cref}{{[equation][1089][18]18.1089}{[1][912][]912}{}{}{}}
\newlabel{iv:eq:K99:E102-6}{{18.1090}{912}{Selected E6 returns with a fixed quadratic cap}{equation.18.1090}{}}
\newlabel{iv:eq:K99:E102-6@cref}{{[equation][1090][18]18.1090}{[1][912][]912}{}{}{}}
\newlabel{iv:eq:K99:E102-7}{{18.1091}{912}{Selected E6 returns with a fixed quadratic cap}{equation.18.1091}{}}
\newlabel{iv:eq:K99:E102-7@cref}{{[equation][1091][18]18.1091}{[1][912][]912}{}{}{}}
\newlabel{iv:proof:K99:E103}{{{{\textup  {(7)}}}}{913}{Selected E6 returns with a fixed quadratic cap}{section*.555}{}}
\newlabel{iv:proof:K99:E103@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][913][]913}{}{}{}}
\newlabel{iv:eq:K99:E103-1}{{18.1092}{913}{Selected E6 returns with a fixed quadratic cap}{equation.18.1092}{}}
\newlabel{iv:eq:K99:E103-1@cref}{{[equation][1092][18]18.1092}{[1][913][]913}{}{}{}}
\newlabel{iv:eq:K99:E103-2}{{18.1093}{913}{Selected E6 returns with a fixed quadratic cap}{equation.18.1093}{}}
\newlabel{iv:eq:K99:E103-2@cref}{{[equation][1093][18]18.1093}{[1][913][]913}{}{}{}}
\newlabel{iv:eq:K99:E103-3}{{18.1094}{913}{Selected E6 returns with a fixed quadratic cap}{equation.18.1094}{}}
\newlabel{iv:eq:K99:E103-3@cref}{{[equation][1094][18]18.1094}{[1][913][]913}{}{}{}}
\newlabel{iv:eq:K99:E103-4}{{18.1095}{914}{Selected E6 returns with a fixed quadratic cap}{equation.18.1095}{}}
\newlabel{iv:eq:K99:E103-4@cref}{{[equation][1095][18]18.1095}{[1][913][]914}{}{}{}}
\newlabel{iv:eq:K99:E103-5}{{18.1096}{914}{Selected E6 returns with a fixed quadratic cap}{equation.18.1096}{}}
\newlabel{iv:eq:K99:E103-5@cref}{{[equation][1096][18]18.1096}{[1][914][]914}{}{}{}}
\newlabel{iv:proof:K99:FS-1}{{{{\textup  {(7)}}}}{914}{Selected E6 returns with a fixed quadratic cap}{section*.556}{}}
\newlabel{iv:proof:K99:FS-1@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][914][]914}{}{}{}}
\newlabel{iv:eq:K99:FS-1}{{18.1097}{914}{Selected E6 returns with a fixed quadratic cap}{equation.18.1097}{}}
\newlabel{iv:eq:K99:FS-1@cref}{{[equation][1097][18]18.1097}{[1][914][]914}{}{}{}}
\newlabel{iv:eq:K99:FS-2}{{18.1098}{914}{Selected E6 returns with a fixed quadratic cap}{equation.18.1098}{}}
\newlabel{iv:eq:K99:FS-2@cref}{{[equation][1098][18]18.1098}{[1][914][]914}{}{}{}}
\newlabel{iv:proof:K99:FS-2}{{{{\textup  {(7)}}}}{915}{Selected E6 returns with a fixed quadratic cap}{section*.557}{}}
\newlabel{iv:proof:K99:FS-2@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][915][]915}{}{}{}}
\newlabel{iv:eq:K99:FS-3}{{18.1099}{915}{Selected E6 returns with a fixed quadratic cap}{equation.18.1099}{}}
\newlabel{iv:eq:K99:FS-3@cref}{{[equation][1099][18]18.1099}{[1][915][]915}{}{}{}}
\newlabel{iv:eq:K99:FS-4}{{18.1100}{915}{Selected E6 returns with a fixed quadratic cap}{equation.18.1100}{}}
\newlabel{iv:eq:K99:FS-4@cref}{{[equation][1100][18]18.1100}{[1][915][]915}{}{}{}}
\newlabel{iv:eq:K99:FS-5}{{18.1101}{915}{Selected E6 returns with a fixed quadratic cap}{equation.18.1101}{}}
\newlabel{iv:eq:K99:FS-5@cref}{{[equation][1101][18]18.1101}{[1][915][]915}{}{}{}}
\newlabel{iv:eq:K99:FS-6}{{18.1102}{915}{Selected E6 returns with a fixed quadratic cap}{equation.18.1102}{}}
\newlabel{iv:eq:K99:FS-6@cref}{{[equation][1102][18]18.1102}{[1][915][]915}{}{}{}}
\newlabel{iv:proof:K99:FS-3}{{{{\textup  {(7)}}}}{916}{Selected E6 returns with a fixed quadratic cap}{section*.558}{}}
\newlabel{iv:proof:K99:FS-3@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][915][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-7}{{18.1103}{916}{Selected E6 returns with a fixed quadratic cap}{equation.18.1103}{}}
\newlabel{iv:eq:K99:FS-7@cref}{{[equation][1103][18]18.1103}{[1][916][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-8}{{18.1104}{916}{Selected E6 returns with a fixed quadratic cap}{equation.18.1104}{}}
\newlabel{iv:eq:K99:FS-8@cref}{{[equation][1104][18]18.1104}{[1][916][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-9}{{18.1105}{916}{Selected E6 returns with a fixed quadratic cap}{equation.18.1105}{}}
\newlabel{iv:eq:K99:FS-9@cref}{{[equation][1105][18]18.1105}{[1][916][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-10}{{18.1106}{916}{Selected E6 returns with a fixed quadratic cap}{equation.18.1106}{}}
\newlabel{iv:eq:K99:FS-10@cref}{{[equation][1106][18]18.1106}{[1][916][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-11}{{18.1107}{916}{Selected E6 returns with a fixed quadratic cap}{equation.18.1107}{}}
\newlabel{iv:eq:K99:FS-11@cref}{{[equation][1107][18]18.1107}{[1][916][]916}{}{}{}}
\newlabel{iv:proof:K99:FS-4}{{{{\textup  {(7)}}}}{916}{Selected E6 returns with a fixed quadratic cap}{section*.559}{}}
\newlabel{iv:proof:K99:FS-4@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][916][]916}{}{}{}}
\newlabel{iv:eq:K99:FS-12}{{18.1108}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1108}{}}
\newlabel{iv:eq:K99:FS-12@cref}{{[equation][1108][18]18.1108}{[1][916][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-13}{{18.1109}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1109}{}}
\newlabel{iv:eq:K99:FS-13@cref}{{[equation][1109][18]18.1109}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-14}{{18.1110}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1110}{}}
\newlabel{iv:eq:K99:FS-14@cref}{{[equation][1110][18]18.1110}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-15}{{18.1111}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1111}{}}
\newlabel{iv:eq:K99:FS-15@cref}{{[equation][1111][18]18.1111}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-16}{{18.1112}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1112}{}}
\newlabel{iv:eq:K99:FS-16@cref}{{[equation][1112][18]18.1112}{[1][917][]917}{}{}{}}
\newlabel{iv:proof:K99:FS-5}{{{{\textup  {(7)}}}}{917}{Selected E6 returns with a fixed quadratic cap}{section*.560}{}}
\newlabel{iv:proof:K99:FS-5@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-17}{{18.1113}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1113}{}}
\newlabel{iv:eq:K99:FS-17@cref}{{[equation][1113][18]18.1113}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-18}{{18.1114}{917}{Selected E6 returns with a fixed quadratic cap}{equation.18.1114}{}}
\newlabel{iv:eq:K99:FS-18@cref}{{[equation][1114][18]18.1114}{[1][917][]917}{}{}{}}
\newlabel{iv:eq:K99:FS-19}{{18.1115}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1115}{}}
\newlabel{iv:eq:K99:FS-19@cref}{{[equation][1115][18]18.1115}{[1][917][]918}{}{}{}}
\newlabel{iv:eq:K99:FS-20}{{18.1116}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1116}{}}
\newlabel{iv:eq:K99:FS-20@cref}{{[equation][1116][18]18.1116}{[1][917][]918}{}{}{}}
\newlabel{iv:eq:K99:FS-21}{{18.1117}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1117}{}}
\newlabel{iv:eq:K99:FS-21@cref}{{[equation][1117][18]18.1117}{[1][918][]918}{}{}{}}
\newlabel{iv:proof:K99:part-lower}{{{{\textup  {(8)}}}}{918}{Selected E6 returns with a fixed quadratic cap}{Item.1068}{}}
\newlabel{iv:proof:K99:part-lower@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][918][]918}{}{}{}}
\newlabel{iv:proof:K99:LS-1}{{{{\textup  {(8)}}}}{918}{Selected E6 returns with a fixed quadratic cap}{section*.561}{}}
\newlabel{iv:proof:K99:LS-1@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][918][]918}{}{}{}}
\newlabel{iv:proof:K99:FS-6}{{{{\textup  {(8)}}}}{918}{Selected E6 returns with a fixed quadratic cap}{section*.562}{}}
\newlabel{iv:proof:K99:FS-6@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][918][]918}{}{}{}}
\newlabel{iv:eq:K99:LS-1}{{18.1118}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1118}{}}
\newlabel{iv:eq:K99:LS-1@cref}{{[equation][1118][18]18.1118}{[1][918][]918}{}{}{}}
\newlabel{iv:eq:K99:LS-2}{{18.1119}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1119}{}}
\newlabel{iv:eq:K99:LS-2@cref}{{[equation][1119][18]18.1119}{[1][918][]918}{}{}{}}
\newlabel{iv:eq:K99:LS-3}{{18.1120}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1120}{}}
\newlabel{iv:eq:K99:LS-3@cref}{{[equation][1120][18]18.1120}{[1][918][]918}{}{}{}}
\newlabel{iv:eq:K99:LS-4}{{18.1121}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1121}{}}
\newlabel{iv:eq:K99:LS-4@cref}{{[equation][1121][18]18.1121}{[1][918][]918}{}{}{}}
\newlabel{iv:eq:K99:LS-5}{{18.1122}{918}{Selected E6 returns with a fixed quadratic cap}{equation.18.1122}{}}
\newlabel{iv:eq:K99:LS-5@cref}{{[equation][1122][18]18.1122}{[1][918][]918}{}{}{}}
\newlabel{iv:proof:K99:LS-2}{{{{\textup  {(8)}}}}{919}{Selected E6 returns with a fixed quadratic cap}{section*.563}{}}
\newlabel{iv:proof:K99:LS-2@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][919][]919}{}{}{}}
\newlabel{iv:proof:K99:E107}{{{{\textup  {(8)}}}}{919}{Selected E6 returns with a fixed quadratic cap}{section*.564}{}}
\newlabel{iv:proof:K99:E107@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][919][]919}{}{}{}}
\newlabel{iv:eq:K99:LS-6}{{18.1123}{919}{Selected E6 returns with a fixed quadratic cap}{equation.18.1123}{}}
\newlabel{iv:eq:K99:LS-6@cref}{{[equation][1123][18]18.1123}{[1][919][]919}{}{}{}}
\newlabel{iv:eq:K99:LS-7}{{18.1124}{919}{Selected E6 returns with a fixed quadratic cap}{equation.18.1124}{}}
\newlabel{iv:eq:K99:LS-7@cref}{{[equation][1124][18]18.1124}{[1][919][]919}{}{}{}}
\newlabel{iv:eq:K99:LS-7a}{{18.1125}{919}{Selected E6 returns with a fixed quadratic cap}{equation.18.1125}{}}
\newlabel{iv:eq:K99:LS-7a@cref}{{[equation][1125][18]18.1125}{[1][919][]919}{}{}{}}
\newlabel{iv:eq:K99:LS-7b}{{18.1126}{919}{Selected E6 returns with a fixed quadratic cap}{equation.18.1126}{}}
\newlabel{iv:eq:K99:LS-7b@cref}{{[equation][1126][18]18.1126}{[1][919][]919}{}{}{}}
\newlabel{iv:eq:K99:LS-8}{{18.1127}{919}{Selected E6 returns with a fixed quadratic cap}{equation.18.1127}{}}
\newlabel{iv:eq:K99:LS-8@cref}{{[equation][1127][18]18.1127}{[1][919][]919}{}{}{}}
\newlabel{iv:proof:K99:LS-3}{{{{\textup  {(8)}}}}{920}{Selected E6 returns with a fixed quadratic cap}{section*.565}{}}
\newlabel{iv:proof:K99:LS-3@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:LS-9}{{18.1128}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1128}{}}
\newlabel{iv:eq:K99:LS-9@cref}{{[equation][1128][18]18.1128}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:LS-10}{{18.1129}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1129}{}}
\newlabel{iv:eq:K99:LS-10@cref}{{[equation][1129][18]18.1129}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:LS-11}{{18.1130}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1130}{}}
\newlabel{iv:eq:K99:LS-11@cref}{{[equation][1130][18]18.1130}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:LS-12}{{18.1131}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1131}{}}
\newlabel{iv:eq:K99:LS-12@cref}{{[equation][1131][18]18.1131}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:LS-13}{{18.1132}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1132}{}}
\newlabel{iv:eq:K99:LS-13@cref}{{[equation][1132][18]18.1132}{[1][920][]920}{}{}{}}
\newlabel{iv:proof:K99:E104}{{{{\textup  {(8)}}}}{920}{Selected E6 returns with a fixed quadratic cap}{section*.566}{}}
\newlabel{iv:proof:K99:E104@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:E104-3}{{18.1133}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1133}{}}
\newlabel{iv:eq:K99:E104-3@cref}{{[equation][1133][18]18.1133}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:E104-4}{{18.1134}{920}{Selected E6 returns with a fixed quadratic cap}{equation.18.1134}{}}
\newlabel{iv:eq:K99:E104-4@cref}{{[equation][1134][18]18.1134}{[1][920][]920}{}{}{}}
\newlabel{iv:eq:K99:E104-5}{{18.1135}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1135}{}}
\newlabel{iv:eq:K99:E104-5@cref}{{[equation][1135][18]18.1135}{[1][921][]921}{}{}{}}
\newlabel{iv:proof:K99:E106}{{{{\textup  {(8)}}}}{921}{Selected E6 returns with a fixed quadratic cap}{section*.567}{}}
\newlabel{iv:proof:K99:E106@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-1}{{18.1136}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1136}{}}
\newlabel{iv:eq:K99:E106-1@cref}{{[equation][1136][18]18.1136}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-2}{{18.1137}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1137}{}}
\newlabel{iv:eq:K99:E106-2@cref}{{[equation][1137][18]18.1137}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-3}{{18.1138}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1138}{}}
\newlabel{iv:eq:K99:E106-3@cref}{{[equation][1138][18]18.1138}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-4}{{18.1139}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1139}{}}
\newlabel{iv:eq:K99:E106-4@cref}{{[equation][1139][18]18.1139}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-5}{{18.1140}{921}{Selected E6 returns with a fixed quadratic cap}{equation.18.1140}{}}
\newlabel{iv:eq:K99:E106-5@cref}{{[equation][1140][18]18.1140}{[1][921][]921}{}{}{}}
\newlabel{iv:eq:K99:E106-6}{{18.1141}{922}{Selected E6 returns with a fixed quadratic cap}{equation.18.1141}{}}
\newlabel{iv:eq:K99:E106-6@cref}{{[equation][1141][18]18.1141}{[1][922][]922}{}{}{}}
\newlabel{iv:proof:K99:LS-4}{{{{\textup  {(8)}}}}{922}{Selected E6 returns with a fixed quadratic cap}{section*.568}{}}
\newlabel{iv:proof:K99:LS-4@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][922][]922}{}{}{}}
\newlabel{iv:eq:K99:LS-14}{{18.1142}{922}{Selected E6 returns with a fixed quadratic cap}{equation.18.1142}{}}
\newlabel{iv:eq:K99:LS-14@cref}{{[equation][1142][18]18.1142}{[1][922][]922}{}{}{}}
\newlabel{iv:eq:K99:LS-15}{{18.1143}{922}{Selected E6 returns with a fixed quadratic cap}{equation.18.1143}{}}
\newlabel{iv:eq:K99:LS-15@cref}{{[equation][1143][18]18.1143}{[1][922][]922}{}{}{}}
\newlabel{iv:eq:K99:LS-16}{{18.1144}{922}{Selected E6 returns with a fixed quadratic cap}{equation.18.1144}{}}
\newlabel{iv:eq:K99:LS-16@cref}{{[equation][1144][18]18.1144}{[1][922][]922}{}{}{}}
\newlabel{iv:eq:K99:LS-17}{{18.1145}{922}{Selected E6 returns with a fixed quadratic cap}{equation.18.1145}{}}
\newlabel{iv:eq:K99:LS-17@cref}{{[equation][1145][18]18.1145}{[1][922][]922}{}{}{}}
\newlabel{iv:proof:K99:E105}{{{{\textup  {(8)}}}}{923}{Selected E6 returns with a fixed quadratic cap}{section*.569}{}}
\newlabel{iv:proof:K99:E105@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][923][]923}{}{}{}}
\newlabel{iv:eq:K99:E105-1}{{18.1146}{923}{Selected E6 returns with a fixed quadratic cap}{equation.18.1146}{}}
\newlabel{iv:eq:K99:E105-1@cref}{{[equation][1146][18]18.1146}{[1][923][]923}{}{}{}}
\newlabel{iv:eq:K99:E105-2}{{18.1147}{923}{Selected E6 returns with a fixed quadratic cap}{equation.18.1147}{}}
\newlabel{iv:eq:K99:E105-2@cref}{{[equation][1147][18]18.1147}{[1][923][]923}{}{}{}}
\newlabel{iv:proof:K99:E108}{{{{\textup  {(8)}}}}{924}{Selected E6 returns with a fixed quadratic cap}{section*.570}{}}
\newlabel{iv:proof:K99:E108@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][924][]924}{}{}{}}
\newlabel{iv:eq:K99:E108-1}{{18.1148}{924}{Selected E6 returns with a fixed quadratic cap}{equation.18.1148}{}}
\newlabel{iv:eq:K99:E108-1@cref}{{[equation][1148][18]18.1148}{[1][924][]924}{}{}{}}
\newlabel{iv:eq:K99:E108-2}{{18.1149}{924}{Selected E6 returns with a fixed quadratic cap}{equation.18.1149}{}}
\newlabel{iv:eq:K99:E108-2@cref}{{[equation][1149][18]18.1149}{[1][924][]924}{}{}{}}
\newlabel{iv:eq:K99:E108-3}{{18.1150}{924}{Selected E6 returns with a fixed quadratic cap}{equation.18.1150}{}}
\newlabel{iv:eq:K99:E108-3@cref}{{[equation][1150][18]18.1150}{[1][924][]924}{}{}{}}
\newlabel{iv:eq:K99:E108-4}{{18.1151}{925}{Selected E6 returns with a fixed quadratic cap}{equation.18.1151}{}}
\newlabel{iv:eq:K99:E108-4@cref}{{[equation][1151][18]18.1151}{[1][924][]925}{}{}{}}
\newlabel{iv:eq:K99:E108-5}{{18.1152}{925}{Selected E6 returns with a fixed quadratic cap}{equation.18.1152}{}}
\newlabel{iv:eq:K99:E108-5@cref}{{[equation][1152][18]18.1152}{[1][925][]925}{}{}{}}
\newlabel{iv:eq:K99:E108-6}{{18.1153}{925}{Selected E6 returns with a fixed quadratic cap}{equation.18.1153}{}}
\newlabel{iv:eq:K99:E108-6@cref}{{[equation][1153][18]18.1153}{[1][925][]925}{}{}{}}
\newlabel{iv:eq:K99:E108-7}{{18.1154}{925}{Selected E6 returns with a fixed quadratic cap}{equation.18.1154}{}}
\newlabel{iv:eq:K99:E108-7@cref}{{[equation][1154][18]18.1154}{[1][925][]925}{}{}{}}
\newlabel{iv:eq:K99:E108-8}{{18.1155}{925}{Selected E6 returns with a fixed quadratic cap}{equation.18.1155}{}}
\newlabel{iv:eq:K99:E108-8@cref}{{[equation][1155][18]18.1155}{[1][925][]925}{}{}{}}
\newlabel{iv:eq:K99:E108-9}{{18.1156}{926}{Selected E6 returns with a fixed quadratic cap}{equation.18.1156}{}}
\newlabel{iv:eq:K99:E108-9@cref}{{[equation][1156][18]18.1156}{[1][926][]926}{}{}{}}
\newlabel{iv:eq:K99:E108-10}{{18.1157}{926}{Selected E6 returns with a fixed quadratic cap}{equation.18.1157}{}}
\newlabel{iv:eq:K99:E108-10@cref}{{[equation][1157][18]18.1157}{[1][926][]926}{}{}{}}
\newlabel{iv:eq:K99:E108-11}{{18.1158}{926}{Selected E6 returns with a fixed quadratic cap}{equation.18.1158}{}}
\newlabel{iv:eq:K99:E108-11@cref}{{[equation][1158][18]18.1158}{[1][926][]926}{}{}{}}
\newlabel{iv:proof:K99:E109}{{{{\textup  {(8)}}}}{926}{Selected E6 returns with a fixed quadratic cap}{section*.571}{}}
\newlabel{iv:proof:K99:E109@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][926][]926}{}{}{}}
\newlabel{iv:eq:K99:E109-1}{{18.1159}{926}{Selected E6 returns with a fixed quadratic cap}{equation.18.1159}{}}
\newlabel{iv:eq:K99:E109-1@cref}{{[equation][1159][18]18.1159}{[1][926][]926}{}{}{}}
\newlabel{iv:eq:K99:E109-2}{{18.1160}{928}{Selected E6 returns with a fixed quadratic cap}{equation.18.1160}{}}
\newlabel{iv:eq:K99:E109-2@cref}{{[equation][1160][18]18.1160}{[1][927][]928}{}{}{}}
\newlabel{iv:eq:K99:E109-3}{{18.1161}{928}{Selected E6 returns with a fixed quadratic cap}{equation.18.1161}{}}
\newlabel{iv:eq:K99:E109-3@cref}{{[equation][1161][18]18.1161}{[1][928][]928}{}{}{}}
\newlabel{iv:eq:K99:K99-reference-arc}{{18.1162}{928}{Selected E6 returns with a fixed quadratic cap}{equation.18.1162}{}}
\newlabel{iv:eq:K99:K99-reference-arc@cref}{{[equation][1162][18]18.1162}{[1][928][]928}{}{}{}}
\newlabel{iv:eq:K99:E109-4}{{18.1163}{929}{Selected E6 returns with a fixed quadratic cap}{equation.18.1163}{}}
\newlabel{iv:eq:K99:E109-4@cref}{{[equation][1163][18]18.1163}{[1][929][]929}{}{}{}}
\newlabel{iv:eq:K99:E109-5}{{18.1164}{929}{Selected E6 returns with a fixed quadratic cap}{equation.18.1164}{}}
\newlabel{iv:eq:K99:E109-5@cref}{{[equation][1164][18]18.1164}{[1][929][]929}{}{}{}}
\newlabel{iv:eq:K99:E109-5a}{{18.1165}{929}{Selected E6 returns with a fixed quadratic cap}{equation.18.1165}{}}
\newlabel{iv:eq:K99:E109-5a@cref}{{[equation][1165][18]18.1165}{[1][929][]929}{}{}{}}
\newlabel{iv:eq:K99:E109-6}{{18.1166}{929}{Selected E6 returns with a fixed quadratic cap}{equation.18.1166}{}}
\newlabel{iv:eq:K99:E109-6@cref}{{[equation][1166][18]18.1166}{[1][929][]929}{}{}{}}
\newlabel{iv:eq:K99:E109-7}{{18.1167}{930}{Selected E6 returns with a fixed quadratic cap}{equation.18.1167}{}}
\newlabel{iv:eq:K99:E109-7@cref}{{[equation][1167][18]18.1167}{[1][930][]930}{}{}{}}
\newlabel{iv:sec:k100-remainder}{{18.25}{930}{Fan changes of the selected E6 return}{subsection.18.25}{}}
\newlabel{iv:sec:k100-remainder@cref}{{[subsection][25][18]18.25}{[1][930][]930}{}{}{}}
\newlabel{night:P3K.100}{{18.25}{930}{The return on every unimodular selected fan}{theorem.18.25}{}}
\newlabel{night:P3K.100@cref}{{[theorem][25][18]18.25}{[1][930][]930}{}{}{}}
\newlabel{iv:proof:K100:source}{{{{\upshape (1)}}}{931}{Fan changes of the selected E6 return}{Item.1069}{}}
\newlabel{iv:proof:K100:source@cref}{{[enumi][1][]{{\upshape (1)}}}{[1][930][]931}{}{}{}}
\newlabel{iv:k100:eq:OF.1}{{18.1168}{931}{Fan changes of the selected E6 return}{equation.18.1168}{}}
\newlabel{iv:k100:eq:OF.1@cref}{{[equation][1168][18]18.1168}{[1][931][]931}{}{}{}}
\newlabel{iv:k100:eq:OF.2}{{18.1169}{931}{Fan changes of the selected E6 return}{equation.18.1169}{}}
\newlabel{iv:k100:eq:OF.2@cref}{{[equation][1169][18]18.1169}{[1][931][]931}{}{}{}}
\newlabel{iv:k100:eq:OF.3}{{18.1170}{931}{Fan changes of the selected E6 return}{equation.18.1170}{}}
\newlabel{iv:k100:eq:OF.3@cref}{{[equation][1170][18]18.1170}{[1][931][]931}{}{}{}}
\newlabel{iv:k100:eq:OF.4}{{18.1171}{931}{Fan changes of the selected E6 return}{equation.18.1171}{}}
\newlabel{iv:k100:eq:OF.4@cref}{{[equation][1171][18]18.1171}{[1][931][]931}{}{}{}}
\newlabel{iv:k100:eq:OF.5}{{18.1172}{931}{Fan changes of the selected E6 return}{equation.18.1172}{}}
\newlabel{iv:k100:eq:OF.5@cref}{{[equation][1172][18]18.1172}{[1][931][]931}{}{}{}}
\newlabel{iv:proof:K100:fans}{{{{\upshape (2)}}}{932}{Fan changes of the selected E6 return}{Item.1070}{}}
\newlabel{iv:proof:K100:fans@cref}{{[enumi][2][]{{\upshape (2)}}}{[1][932][]932}{}{}{}}
\newlabel{iv:k100:eq:OF.16}{{18.1173}{933}{Fan changes of the selected E6 return}{equation.18.1173}{}}
\newlabel{iv:k100:eq:OF.16@cref}{{[equation][1173][18]18.1173}{[1][932][]933}{}{}{}}
\newlabel{iv:k100:eq:common-link}{{18.1174}{934}{Fan changes of the selected E6 return}{equation.18.1174}{}}
\newlabel{iv:k100:eq:common-link@cref}{{[equation][1174][18]18.1174}{[1][933][]934}{}{}{}}
\newlabel{iv:proof:K100:products}{{{{\upshape (3)}}}{934}{Fan changes of the selected E6 return}{Item.1071}{}}
\newlabel{iv:proof:K100:products@cref}{{[enumi][3][]{{\upshape (3)}}}{[1][934][]934}{}{}{}}
\newlabel{iv:k100:eq:OF.6}{{18.1175}{934}{Fan changes of the selected E6 return}{equation.18.1175}{}}
\newlabel{iv:k100:eq:OF.6@cref}{{[equation][1175][18]18.1175}{[1][934][]934}{}{}{}}
\newlabel{iv:k100:eq:OF.7}{{18.1176}{934}{Fan changes of the selected E6 return}{equation.18.1176}{}}
\newlabel{iv:k100:eq:OF.7@cref}{{[equation][1176][18]18.1176}{[1][934][]934}{}{}{}}
\newlabel{iv:k100:eq:OF.8}{{18.1177}{935}{Fan changes of the selected E6 return}{equation.18.1177}{}}
\newlabel{iv:k100:eq:OF.8@cref}{{[equation][1177][18]18.1177}{[1][934][]935}{}{}{}}
\newlabel{iv:k100:eq:OF.9}{{18.1178}{935}{Fan changes of the selected E6 return}{equation.18.1178}{}}
\newlabel{iv:k100:eq:OF.9@cref}{{[equation][1178][18]18.1178}{[1][935][]935}{}{}{}}
\newlabel{iv:k100:eq:OF.10}{{18.1179}{936}{Fan changes of the selected E6 return}{equation.18.1179}{}}
\newlabel{iv:k100:eq:OF.10@cref}{{[equation][1179][18]18.1179}{[1][935][]936}{}{}{}}
\newlabel{iv:k100:eq:OF.11}{{18.1180}{936}{Fan changes of the selected E6 return}{equation.18.1180}{}}
\newlabel{iv:k100:eq:OF.11@cref}{{[equation][1180][18]18.1180}{[1][936][]936}{}{}{}}
\newlabel{iv:k100:eq:OF.12}{{18.1181}{936}{Fan changes of the selected E6 return}{equation.18.1181}{}}
\newlabel{iv:k100:eq:OF.12@cref}{{[equation][1181][18]18.1181}{[1][936][]936}{}{}{}}
\newlabel{iv:proof:K100:vertical}{{{{\upshape (4)}}}{936}{Fan changes of the selected E6 return}{Item.1072}{}}
\newlabel{iv:proof:K100:vertical@cref}{{[enumi][4][]{{\upshape (4)}}}{[1][936][]936}{}{}{}}
\newlabel{iv:k100:eq:OF.13}{{18.1182}{936}{Fan changes of the selected E6 return}{equation.18.1182}{}}
\newlabel{iv:k100:eq:OF.13@cref}{{[equation][1182][18]18.1182}{[1][936][]936}{}{}{}}
\newlabel{iv:k100:eq:OF.14}{{18.1183}{938}{Fan changes of the selected E6 return}{equation.18.1183}{}}
\newlabel{iv:k100:eq:OF.14@cref}{{[equation][1183][18]18.1183}{[1][937][]938}{}{}{}}
\newlabel{iv:k100:eq:OF.15}{{18.1184}{938}{Fan changes of the selected E6 return}{equation.18.1184}{}}
\newlabel{iv:k100:eq:OF.15@cref}{{[equation][1184][18]18.1184}{[1][938][]938}{}{}{}}
\newlabel{iv:proof:K100:recurrence}{{{{\upshape (5)}}}{939}{Fan changes of the selected E6 return}{Item.1073}{}}
\newlabel{iv:proof:K100:recurrence@cref}{{[enumi][5][]{{\upshape (5)}}}{[1][939][]939}{}{}{}}
\newlabel{iv:k100:eq:OF.17}{{18.1185}{940}{Fan changes of the selected E6 return}{equation.18.1185}{}}
\newlabel{iv:k100:eq:OF.17@cref}{{[equation][1185][18]18.1185}{[1][940][]940}{}{}{}}
\newlabel{iv:k100:eq:OF.18}{{18.1186}{940}{Fan changes of the selected E6 return}{equation.18.1186}{}}
\newlabel{iv:k100:eq:OF.18@cref}{{[equation][1186][18]18.1186}{[1][940][]940}{}{}{}}
\newlabel{iv:k100:eq:OF.19}{{18.1187}{941}{Fan changes of the selected E6 return}{equation.18.1187}{}}
\newlabel{iv:k100:eq:OF.19@cref}{{[equation][1187][18]18.1187}{[1][941][]941}{}{}{}}
\newlabel{iv:proof:K100:formula}{{{{\upshape (6)}}}{941}{Fan changes of the selected E6 return}{Item.1074}{}}
\newlabel{iv:proof:K100:formula@cref}{{[enumi][6][]{{\upshape (6)}}}{[1][941][]941}{}{}{}}
\newlabel{iv:k100:eq:OF.20}{{18.1188}{941}{Fan changes of the selected E6 return}{equation.18.1188}{}}
\newlabel{iv:k100:eq:OF.20@cref}{{[equation][1188][18]18.1188}{[1][941][]941}{}{}{}}
\newlabel{iv:k100:eq:OF.21}{{18.1189}{941}{Fan changes of the selected E6 return}{equation.18.1189}{}}
\newlabel{iv:k100:eq:OF.21@cref}{{[equation][1189][18]18.1189}{[1][941][]941}{}{}{}}
\newlabel{iv:k100:eq:OF.22}{{18.1190}{941}{Fan changes of the selected E6 return}{equation.18.1190}{}}
\newlabel{iv:k100:eq:OF.22@cref}{{[equation][1190][18]18.1190}{[1][941][]941}{}{}{}}
\newlabel{iv:sec:k101-remainder}{{18.26}{942}{The selected return along the full parameter loop}{subsection.18.26}{}}
\newlabel{iv:sec:k101-remainder@cref}{{[subsection][26][18]18.26}{[1][942][]942}{}{}{}}
\newlabel{night:P3K.101}{{18.26}{942}{The selected-infinity return on the full parameter loop}{theorem.18.26}{}}
\newlabel{night:P3K.101@cref}{{[theorem][26][18]18.26}{[1][942][]942}{}{}{}}
\newlabel{iv:k101:part:EI.1}{{18.26}{943}{Source rescaling and selected normalization}{section*.573}{}}
\newlabel{iv:k101:part:EI.1@cref}{{[subsection][26][18]18.26}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:part:source}{{18.26}{943}{Source rescaling and selected normalization}{section*.573}{}}
\newlabel{iv:k101:part:source@cref}{{[subsection][26][18]18.26}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EIR.1}{{18.1191}{943}{Source rescaling and selected normalization}{equation.18.1191}{}}
\newlabel{iv:k101:eq:EIR.1@cref}{{[equation][1191][18]18.1191}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EI.1}{{18.1191}{943}{Source rescaling and selected normalization}{equation.18.1191}{}}
\newlabel{iv:k101:eq:EI.1@cref}{{[equation][1191][18]18.1191}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EIR.2}{{18.1192}{943}{Source rescaling and selected normalization}{equation.18.1192}{}}
\newlabel{iv:k101:eq:EIR.2@cref}{{[equation][1192][18]18.1192}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:OT.1}{{18.1192}{943}{Source rescaling and selected normalization}{equation.18.1192}{}}
\newlabel{iv:k101:eq:OT.1@cref}{{[equation][1192][18]18.1192}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EI.2}{{18.1192}{943}{Source rescaling and selected normalization}{equation.18.1192}{}}
\newlabel{iv:k101:eq:EI.2@cref}{{[equation][1192][18]18.1192}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:OT.2}{{18.1193}{943}{Source rescaling and selected normalization}{equation.18.1193}{}}
\newlabel{iv:k101:eq:OT.2@cref}{{[equation][1193][18]18.1193}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EI.3}{{18.1193}{943}{Source rescaling and selected normalization}{equation.18.1193}{}}
\newlabel{iv:k101:eq:EI.3@cref}{{[equation][1193][18]18.1193}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EI.4}{{18.1194}{943}{Source rescaling and selected normalization}{equation.18.1194}{}}
\newlabel{iv:k101:eq:EI.4@cref}{{[equation][1194][18]18.1194}{[1][943][]943}{}{}{}}
\newlabel{iv:k101:eq:EI.5}{{18.1195}{944}{Source rescaling and selected normalization}{equation.18.1195}{}}
\newlabel{iv:k101:eq:EI.5@cref}{{[equation][1195][18]18.1195}{[1][943][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.6}{{18.1196}{944}{Source rescaling and selected normalization}{equation.18.1196}{}}
\newlabel{iv:k101:eq:EI.6@cref}{{[equation][1196][18]18.1196}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:part:EI.2}{{18.26}{944}{Miller scaling in the original source}{section*.575}{}}
\newlabel{iv:k101:part:EI.2@cref}{{[subsection][26][18]18.26}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.7}{{18.1197}{944}{Miller scaling in the original source}{equation.18.1197}{}}
\newlabel{iv:k101:eq:EI.7@cref}{{[equation][1197][18]18.1197}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.8}{{18.1198}{944}{Miller scaling in the original source}{equation.18.1198}{}}
\newlabel{iv:k101:eq:EI.8@cref}{{[equation][1198][18]18.1198}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:part:EI.3}{{18.26}{944}{The full normalized Miller functions and central source map}{section*.577}{}}
\newlabel{iv:k101:part:EI.3@cref}{{[subsection][26][18]18.26}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.9}{{18.1199}{944}{The full normalized Miller functions and central source map}{equation.18.1199}{}}
\newlabel{iv:k101:eq:EI.9@cref}{{[equation][1199][18]18.1199}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.10}{{18.1200}{944}{The full normalized Miller functions and central source map}{equation.18.1200}{}}
\newlabel{iv:k101:eq:EI.10@cref}{{[equation][1200][18]18.1200}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.11}{{18.1201}{944}{The full normalized Miller functions and central source map}{equation.18.1201}{}}
\newlabel{iv:k101:eq:EI.11@cref}{{[equation][1201][18]18.1201}{[1][944][]944}{}{}{}}
\newlabel{iv:k101:eq:EI.12}{{18.1202}{945}{The full normalized Miller functions and central source map}{equation.18.1202}{}}
\newlabel{iv:k101:eq:EI.12@cref}{{[equation][1202][18]18.1202}{[1][944][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.13}{{18.1203}{945}{The full normalized Miller functions and central source map}{equation.18.1203}{}}
\newlabel{iv:k101:eq:EI.13@cref}{{[equation][1203][18]18.1203}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.14}{{18.1204}{945}{The full normalized Miller functions and central source map}{equation.18.1204}{}}
\newlabel{iv:k101:eq:EI.14@cref}{{[equation][1204][18]18.1204}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.15}{{18.1205}{945}{The full normalized Miller functions and central source map}{equation.18.1205}{}}
\newlabel{iv:k101:eq:EI.15@cref}{{[equation][1205][18]18.1205}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.16}{{18.1206}{945}{The full normalized Miller functions and central source map}{equation.18.1206}{}}
\newlabel{iv:k101:eq:EI.16@cref}{{[equation][1206][18]18.1206}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.17}{{18.1207}{945}{The full normalized Miller functions and central source map}{equation.18.1207}{}}
\newlabel{iv:k101:eq:EI.17@cref}{{[equation][1207][18]18.1207}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.18}{{18.1208}{945}{The full normalized Miller functions and central source map}{equation.18.1208}{}}
\newlabel{iv:k101:eq:EI.18@cref}{{[equation][1208][18]18.1208}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EIR.8}{{18.1209}{945}{The full normalized Miller functions and central source map}{equation.18.1209}{}}
\newlabel{iv:k101:eq:EIR.8@cref}{{[equation][1209][18]18.1209}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:eq:EI.19}{{18.1209}{945}{The full normalized Miller functions and central source map}{equation.18.1209}{}}
\newlabel{iv:k101:eq:EI.19@cref}{{[equation][1209][18]18.1209}{[1][945][]945}{}{}{}}
\newlabel{iv:k101:part:EI.4}{{18.26}{946}{Both physical line frames, half endpoint and full Cox collars}{section*.579}{}}
\newlabel{iv:k101:part:EI.4@cref}{{[subsection][26][18]18.26}{[1][945][]946}{}{}{}}
\newlabel{iv:k101:part:cartier}{{18.26}{946}{Both physical line frames, half endpoint and full Cox collars}{section*.579}{}}
\newlabel{iv:k101:part:cartier@cref}{{[subsection][26][18]18.26}{[1][945][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.20}{{18.1210}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1210}{}}
\newlabel{iv:k101:eq:EI.20@cref}{{[equation][1210][18]18.1210}{[1][945][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.21}{{18.1211}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1211}{}}
\newlabel{iv:k101:eq:EI.21@cref}{{[equation][1211][18]18.1211}{[1][945][]946}{}{}{}}
\newlabel{iv:k101:eq:EIR.7}{{18.1212}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1212}{}}
\newlabel{iv:k101:eq:EIR.7@cref}{{[equation][1212][18]18.1212}{[1][946][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.22}{{18.1212}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1212}{}}
\newlabel{iv:k101:eq:EI.22@cref}{{[equation][1212][18]18.1212}{[1][946][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.23}{{18.1213}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1213}{}}
\newlabel{iv:k101:eq:EI.23@cref}{{[equation][1213][18]18.1213}{[1][946][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.24}{{18.1214}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1214}{}}
\newlabel{iv:k101:eq:EI.24@cref}{{[equation][1214][18]18.1214}{[1][946][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.25}{{18.1215}{946}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1215}{}}
\newlabel{iv:k101:eq:EI.25@cref}{{[equation][1215][18]18.1215}{[1][946][]946}{}{}{}}
\newlabel{iv:k101:eq:EI.26}{{18.1216}{947}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1216}{}}
\newlabel{iv:k101:eq:EI.26@cref}{{[equation][1216][18]18.1216}{[1][946][]947}{}{}{}}
\newlabel{iv:k101:eq:EI.27}{{18.1217}{947}{Both physical line frames, half endpoint and full Cox collars}{equation.18.1217}{}}
\newlabel{iv:k101:eq:EI.27@cref}{{[equation][1217][18]18.1217}{[1][946][]947}{}{}{}}
\newlabel{iv:k101:part:EI.5}{{18.26}{947}{Finite specialization and the infinity divisor}{section*.581}{}}
\newlabel{iv:k101:part:EI.5@cref}{{[subsection][26][18]18.26}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:eq:EI.28}{{18.1218}{947}{Finite specialization and the infinity divisor}{equation.18.1218}{}}
\newlabel{iv:k101:eq:EI.28@cref}{{[equation][1218][18]18.1218}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:eq:EI.29}{{18.1219}{947}{Finite specialization and the infinity divisor}{equation.18.1219}{}}
\newlabel{iv:k101:eq:EI.29@cref}{{[equation][1219][18]18.1219}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:eq:EI.30}{{18.1220}{947}{Finite specialization and the infinity divisor}{equation.18.1220}{}}
\newlabel{iv:k101:eq:EI.30@cref}{{[equation][1220][18]18.1220}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:part:EIR.1}{{18.26}{947}{Both native roots and their directed source maps}{section*.583}{}}
\newlabel{iv:k101:part:EIR.1@cref}{{[subsection][26][18]18.26}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:part:root}{{18.26}{947}{Both native roots and their directed source maps}{section*.583}{}}
\newlabel{iv:k101:part:root@cref}{{[subsection][26][18]18.26}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:eq:EIR.3}{{18.1221}{947}{Both native roots and their directed source maps}{equation.18.1221}{}}
\newlabel{iv:k101:eq:EIR.3@cref}{{[equation][1221][18]18.1221}{[1][947][]947}{}{}{}}
\newlabel{iv:k101:eq:EIR.4}{{18.1222}{948}{Both native roots and their directed source maps}{equation.18.1222}{}}
\newlabel{iv:k101:eq:EIR.4@cref}{{[equation][1222][18]18.1222}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:eq:EIR.5}{{18.1223}{948}{Both native roots and their directed source maps}{equation.18.1223}{}}
\newlabel{iv:k101:eq:EIR.5@cref}{{[equation][1223][18]18.1223}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:eq:EIR.6}{{18.1224}{948}{Both native roots and their directed source maps}{equation.18.1224}{}}
\newlabel{iv:k101:eq:EIR.6@cref}{{[equation][1224][18]18.1224}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:part:EIR.2}{{18.26}{948}{Exact joint formula for the formal coordinate of three times G}{section*.585}{}}
\newlabel{iv:k101:part:EIR.2@cref}{{[subsection][26][18]18.26}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:eq:EIR.9}{{18.1225}{948}{Exact joint formula for the formal coordinate of three times G}{equation.18.1225}{}}
\newlabel{iv:k101:eq:EIR.9@cref}{{[equation][1225][18]18.1225}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:eq:EIR.10}{{18.1226}{948}{Exact joint formula for the formal coordinate of three times G}{equation.18.1226}{}}
\newlabel{iv:k101:eq:EIR.10@cref}{{[equation][1226][18]18.1226}{[1][948][]948}{}{}{}}
\newlabel{iv:k101:eq:EIR.11}{{18.1227}{949}{Exact joint formula for the formal coordinate of three times G}{equation.18.1227}{}}
\newlabel{iv:k101:eq:EIR.11@cref}{{[equation][1227][18]18.1227}{[1][948][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.12}{{18.1228}{949}{Exact joint formula for the formal coordinate of three times G}{equation.18.1228}{}}
\newlabel{iv:k101:eq:EIR.12@cref}{{[equation][1228][18]18.1228}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.13}{{18.1229}{949}{Exact joint formula for the formal coordinate of three times G}{equation.18.1229}{}}
\newlabel{iv:k101:eq:EIR.13@cref}{{[equation][1229][18]18.1229}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:part:EIR.3}{{18.26}{949}{The joint base graph and the original-root chart}{section*.587}{}}
\newlabel{iv:k101:part:EIR.3@cref}{{[subsection][26][18]18.26}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.14}{{18.1230}{949}{The joint base graph and the original-root chart}{equation.18.1230}{}}
\newlabel{iv:k101:eq:EIR.14@cref}{{[equation][1230][18]18.1230}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.15}{{18.1231}{949}{The joint base graph and the original-root chart}{equation.18.1231}{}}
\newlabel{iv:k101:eq:EIR.15@cref}{{[equation][1231][18]18.1231}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.16}{{18.1232}{949}{The joint base graph and the original-root chart}{equation.18.1232}{}}
\newlabel{iv:k101:eq:EIR.16@cref}{{[equation][1232][18]18.1232}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.17}{{18.1233}{949}{The joint base graph and the original-root chart}{equation.18.1233}{}}
\newlabel{iv:k101:eq:EIR.17@cref}{{[equation][1233][18]18.1233}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.18}{{18.1234}{949}{The joint base graph and the original-root chart}{equation.18.1234}{}}
\newlabel{iv:k101:eq:EIR.18@cref}{{[equation][1234][18]18.1234}{[1][949][]949}{}{}{}}
\newlabel{iv:k101:eq:EIR.19}{{18.1235}{950}{The joint base graph and the original-root chart}{equation.18.1235}{}}
\newlabel{iv:k101:eq:EIR.19@cref}{{[equation][1235][18]18.1235}{[1][949][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.20}{{18.1236}{950}{The joint base graph and the original-root chart}{equation.18.1236}{}}
\newlabel{iv:k101:eq:EIR.20@cref}{{[equation][1236][18]18.1236}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:part:EIR.4}{{18.26}{950}{The Cartier factors on both root graph charts}{section*.589}{}}
\newlabel{iv:k101:part:EIR.4@cref}{{[subsection][26][18]18.26}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.21}{{18.1237}{950}{The Cartier factors on both root graph charts}{equation.18.1237}{}}
\newlabel{iv:k101:eq:EIR.21@cref}{{[equation][1237][18]18.1237}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.22}{{18.1238}{950}{The Cartier factors on both root graph charts}{equation.18.1238}{}}
\newlabel{iv:k101:eq:EIR.22@cref}{{[equation][1238][18]18.1238}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:part:EIR.5}{{18.26}{950}{Full cap endpoint, the suspension reindex, and its domain}{section*.591}{}}
\newlabel{iv:k101:part:EIR.5@cref}{{[subsection][26][18]18.26}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:part:cap}{{18.26}{950}{Full cap endpoint, the suspension reindex, and its domain}{section*.591}{}}
\newlabel{iv:k101:part:cap@cref}{{[subsection][26][18]18.26}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.23}{{18.1239}{950}{Full cap endpoint, the suspension reindex, and its domain}{equation.18.1239}{}}
\newlabel{iv:k101:eq:EIR.23@cref}{{[equation][1239][18]18.1239}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.24}{{18.1240}{950}{Full cap endpoint, the suspension reindex, and its domain}{equation.18.1240}{}}
\newlabel{iv:k101:eq:EIR.24@cref}{{[equation][1240][18]18.1240}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.25}{{18.1241}{950}{Full cap endpoint, the suspension reindex, and its domain}{equation.18.1241}{}}
\newlabel{iv:k101:eq:EIR.25@cref}{{[equation][1241][18]18.1241}{[1][950][]950}{}{}{}}
\newlabel{iv:k101:eq:EIR.26}{{18.1242}{951}{Full cap endpoint, the suspension reindex, and its domain}{equation.18.1242}{}}
\newlabel{iv:k101:eq:EIR.26@cref}{{[equation][1242][18]18.1242}{[1][950][]951}{}{}{}}
\newlabel{iv:k101:part:EIR.6}{{18.26}{951}{The complete annular residual}{section*.593}{}}
\newlabel{iv:k101:part:EIR.6@cref}{{[subsection][26][18]18.26}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.27}{{18.1243}{951}{The complete annular residual}{equation.18.1243}{}}
\newlabel{iv:k101:eq:EIR.27@cref}{{[equation][1243][18]18.1243}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.28}{{18.1244}{951}{The complete annular residual}{equation.18.1244}{}}
\newlabel{iv:k101:eq:EIR.28@cref}{{[equation][1244][18]18.1244}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.29}{{18.1245}{951}{The complete annular residual}{equation.18.1245}{}}
\newlabel{iv:k101:eq:EIR.29@cref}{{[equation][1245][18]18.1245}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:part:EIR.7}{{18.26}{951}{The complementary graph chart is the fourth III root}{section*.595}{}}
\newlabel{iv:k101:part:EIR.7@cref}{{[subsection][26][18]18.26}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:part:ordinary-graph}{{18.26}{951}{The complementary graph chart is the fourth III root}{section*.595}{}}
\newlabel{iv:k101:part:ordinary-graph@cref}{{[subsection][26][18]18.26}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EI.32}{{18.1246}{951}{The complementary graph chart is the fourth III root}{equation.18.1246}{}}
\newlabel{iv:k101:eq:EI.32@cref}{{[equation][1246][18]18.1246}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.30}{{18.1246}{951}{The complementary graph chart is the fourth III root}{equation.18.1246}{}}
\newlabel{iv:k101:eq:EIR.30@cref}{{[equation][1246][18]18.1246}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EI.33}{{18.1247}{951}{The complementary graph chart is the fourth III root}{equation.18.1247}{}}
\newlabel{iv:k101:eq:EI.33@cref}{{[equation][1247][18]18.1247}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.31}{{18.1247}{951}{The complementary graph chart is the fourth III root}{equation.18.1247}{}}
\newlabel{iv:k101:eq:EIR.31@cref}{{[equation][1247][18]18.1247}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EI.34}{{18.1248}{951}{The complementary graph chart is the fourth III root}{equation.18.1248}{}}
\newlabel{iv:k101:eq:EI.34@cref}{{[equation][1248][18]18.1248}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.32}{{18.1248}{951}{The complementary graph chart is the fourth III root}{equation.18.1248}{}}
\newlabel{iv:k101:eq:EIR.32@cref}{{[equation][1248][18]18.1248}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.33}{{18.1249}{951}{The complementary graph chart is the fourth III root}{equation.18.1249}{}}
\newlabel{iv:k101:eq:EIR.33@cref}{{[equation][1249][18]18.1249}{[1][951][]951}{}{}{}}
\newlabel{iv:k101:eq:EIR.34}{{18.1250}{952}{The complementary graph chart is the fourth III root}{equation.18.1250}{}}
\newlabel{iv:k101:eq:EIR.34@cref}{{[equation][1250][18]18.1250}{[1][951][]952}{}{}{}}
\newlabel{iv:k101:eq:EIR.35}{{18.1251}{952}{The complementary graph chart is the fourth III root}{equation.18.1251}{}}
\newlabel{iv:k101:eq:EIR.35@cref}{{[equation][1251][18]18.1251}{[1][952][]952}{}{}{}}
\newlabel{iv:k101:eq:EIR.36}{{18.1252}{952}{The complementary graph chart is the fourth III root}{equation.18.1252}{}}
\newlabel{iv:k101:eq:EIR.36@cref}{{[equation][1252][18]18.1252}{[1][952][]952}{}{}{}}
\newlabel{iv:k101:eq:EIR.37}{{18.1253}{952}{The complementary graph chart is the fourth III root}{equation.18.1253}{}}
\newlabel{iv:k101:eq:EIR.37@cref}{{[equation][1253][18]18.1253}{[1][952][]952}{}{}{}}
\newlabel{iv:k101:part:EI.6}{{18.26}{952}{The base graph and the complementary smooth source chart}{section*.597}{}}
\newlabel{iv:k101:part:EI.6@cref}{{[subsection][26][18]18.26}{[1][952][]952}{}{}{}}
\newlabel{iv:k101:eq:EI.31}{{18.1254}{952}{The base graph and the complementary smooth source chart}{equation.18.1254}{}}
\newlabel{iv:k101:eq:EI.31@cref}{{[equation][1254][18]18.1254}{[1][952][]952}{}{}{}}
\newlabel{iv:k101:part:EIR.8}{{18.26}{953}{Full selected Hom factor and the finite division cocycle}{section*.599}{}}
\newlabel{iv:k101:part:EIR.8@cref}{{[subsection][26][18]18.26}{[1][952][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.38}{{18.1255}{953}{Full selected Hom factor and the finite division cocycle}{equation.18.1255}{}}
\newlabel{iv:k101:eq:EIR.38@cref}{{[equation][1255][18]18.1255}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.39}{{18.1256}{953}{Full selected Hom factor and the finite division cocycle}{equation.18.1256}{}}
\newlabel{iv:k101:eq:EIR.39@cref}{{[equation][1256][18]18.1256}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.40}{{18.1257}{953}{Full selected Hom factor and the finite division cocycle}{equation.18.1257}{}}
\newlabel{iv:k101:eq:EIR.40@cref}{{[equation][1257][18]18.1257}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.41}{{18.1258}{953}{Full selected Hom factor and the finite division cocycle}{equation.18.1258}{}}
\newlabel{iv:k101:eq:EIR.41@cref}{{[equation][1258][18]18.1258}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.42}{{18.1259}{953}{Full selected Hom factor and the finite division cocycle}{equation.18.1259}{}}
\newlabel{iv:k101:eq:EIR.42@cref}{{[equation][1259][18]18.1259}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:part:EIR.9}{{18.26}{953}{The cap domain and the ordinary quotient of the corner}{section*.601}{}}
\newlabel{iv:k101:part:EIR.9@cref}{{[subsection][26][18]18.26}{[1][953][]953}{}{}{}}
\newlabel{iv:k101:eq:EIR.43}{{18.1260}{954}{The cap domain and the ordinary quotient of the corner}{equation.18.1260}{}}
\newlabel{iv:k101:eq:EIR.43@cref}{{[equation][1260][18]18.1260}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.51}{{18.1261}{954}{The cap domain and the ordinary quotient of the corner}{equation.18.1261}{}}
\newlabel{iv:k101:eq:EI.51@cref}{{[equation][1261][18]18.1261}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.52}{{18.1262}{954}{The cap domain and the ordinary quotient of the corner}{equation.18.1262}{}}
\newlabel{iv:k101:eq:EI.52@cref}{{[equation][1262][18]18.1262}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EIR.44}{{18.1262}{954}{The cap domain and the ordinary quotient of the corner}{equation.18.1262}{}}
\newlabel{iv:k101:eq:EIR.44@cref}{{[equation][1262][18]18.1262}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EIR.45}{{18.1263}{954}{The cap domain and the ordinary quotient of the corner}{equation.18.1263}{}}
\newlabel{iv:k101:eq:EIR.45@cref}{{[equation][1263][18]18.1263}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:part:EI.7}{{18.26}{954}{The complete point-line, tensor and finite-deck arrows}{section*.603}{}}
\newlabel{iv:k101:part:EI.7@cref}{{[subsection][26][18]18.26}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EIR.49}{{18.1264}{954}{The complete point-line, tensor and finite-deck arrows}{equation.18.1264}{}}
\newlabel{iv:k101:eq:EIR.49@cref}{{[equation][1264][18]18.1264}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.35}{{18.1264}{954}{The complete point-line, tensor and finite-deck arrows}{equation.18.1264}{}}
\newlabel{iv:k101:eq:EI.35@cref}{{[equation][1264][18]18.1264}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.36}{{18.1265}{954}{The complete point-line, tensor and finite-deck arrows}{equation.18.1265}{}}
\newlabel{iv:k101:eq:EI.36@cref}{{[equation][1265][18]18.1265}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.37}{{18.1266}{954}{The complete point-line, tensor and finite-deck arrows}{equation.18.1266}{}}
\newlabel{iv:k101:eq:EI.37@cref}{{[equation][1266][18]18.1266}{[1][954][]954}{}{}{}}
\newlabel{iv:k101:eq:EI.38}{{18.1267}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1267}{}}
\newlabel{iv:k101:eq:EI.38@cref}{{[equation][1267][18]18.1267}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EI.39}{{18.1268}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1268}{}}
\newlabel{iv:k101:eq:EI.39@cref}{{[equation][1268][18]18.1268}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EI.40}{{18.1269}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1269}{}}
\newlabel{iv:k101:eq:EI.40@cref}{{[equation][1269][18]18.1269}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EI.41}{{18.1270}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1270}{}}
\newlabel{iv:k101:eq:EI.41@cref}{{[equation][1270][18]18.1270}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EIR.46}{{18.1271}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1271}{}}
\newlabel{iv:k101:eq:EIR.46@cref}{{[equation][1271][18]18.1271}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EI.41a}{{18.1271}{955}{The complete point-line, tensor and finite-deck arrows}{equation.18.1271}{}}
\newlabel{iv:k101:eq:EI.41a@cref}{{[equation][1271][18]18.1271}{[1][955][]955}{}{}{}}
\newlabel{iv:k101:eq:EIR.47}{{18.1272}{956}{The complete point-line, tensor and finite-deck arrows}{equation.18.1272}{}}
\newlabel{iv:k101:eq:EIR.47@cref}{{[equation][1272][18]18.1272}{[1][955][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.41b}{{18.1272}{956}{The complete point-line, tensor and finite-deck arrows}{equation.18.1272}{}}
\newlabel{iv:k101:eq:EI.41b@cref}{{[equation][1272][18]18.1272}{[1][955][]956}{}{}{}}
\newlabel{iv:k101:eq:EIR.48}{{18.1273}{956}{The complete point-line, tensor and finite-deck arrows}{equation.18.1273}{}}
\newlabel{iv:k101:eq:EIR.48@cref}{{[equation][1273][18]18.1273}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EIR.50}{{18.1274}{956}{The complete point-line, tensor and finite-deck arrows}{equation.18.1274}{}}
\newlabel{iv:k101:eq:EIR.50@cref}{{[equation][1274][18]18.1274}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.41c}{{18.1274}{956}{The complete point-line, tensor and finite-deck arrows}{equation.18.1274}{}}
\newlabel{iv:k101:eq:EI.41c@cref}{{[equation][1274][18]18.1274}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:part:EIR.10}{{18.26}{956}{Point-line extension and the ordinary chain}{section*.605}{}}
\newlabel{iv:k101:part:EIR.10@cref}{{[subsection][26][18]18.26}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.53}{{18.1275}{956}{Point-line extension and the ordinary chain}{equation.18.1275}{}}
\newlabel{iv:k101:eq:EI.53@cref}{{[equation][1275][18]18.1275}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.54}{{18.1276}{956}{Point-line extension and the ordinary chain}{equation.18.1276}{}}
\newlabel{iv:k101:eq:EI.54@cref}{{[equation][1276][18]18.1276}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EIR.51}{{18.1276}{956}{Point-line extension and the ordinary chain}{equation.18.1276}{}}
\newlabel{iv:k101:eq:EIR.51@cref}{{[equation][1276][18]18.1276}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EIR.52}{{18.1277}{956}{Point-line extension and the ordinary chain}{equation.18.1277}{}}
\newlabel{iv:k101:eq:EIR.52@cref}{{[equation][1277][18]18.1277}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.55}{{18.1278}{956}{Point-line extension and the ordinary chain}{equation.18.1278}{}}
\newlabel{iv:k101:eq:EI.55@cref}{{[equation][1278][18]18.1278}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EI.56}{{18.1278}{956}{Point-line extension and the ordinary chain}{equation.18.1278}{}}
\newlabel{iv:k101:eq:EI.56@cref}{{[equation][1278][18]18.1278}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:eq:EIR.53}{{18.1278}{956}{Point-line extension and the ordinary chain}{equation.18.1278}{}}
\newlabel{iv:k101:eq:EIR.53@cref}{{[equation][1278][18]18.1278}{[1][956][]956}{}{}{}}
\newlabel{iv:k101:part:EI.9}{{18.26}{957}{The ordinary finite quotient and its H-unit line chain}{section*.607}{}}
\newlabel{iv:k101:part:EI.9@cref}{{[subsection][26][18]18.26}{[1][957][]957}{}{}{}}
\newlabel{iv:k101:part:EI.10}{{18.26}{957}{The compact O and T section graphs and their cyclic reset}{section*.609}{}}
\newlabel{iv:k101:part:EI.10@cref}{{[subsection][26][18]18.26}{[1][957][]957}{}{}{}}
\newlabel{iv:k101:part:source-graph}{{18.26}{957}{The compact O and T section graphs and their cyclic reset}{section*.609}{}}
\newlabel{iv:k101:part:source-graph@cref}{{[subsection][26][18]18.26}{[1][957][]957}{}{}{}}
\newlabel{iv:k101:eq:SIT.18}{{18.1279}{957}{The compact O and T section graphs and their cyclic reset}{equation.18.1279}{}}
\newlabel{iv:k101:eq:SIT.18@cref}{{[equation][1279][18]18.1279}{[1][957][]957}{}{}{}}
\newlabel{iv:k101:eq:EI.57}{{18.1279}{957}{The compact O and T section graphs and their cyclic reset}{equation.18.1279}{}}
\newlabel{iv:k101:eq:EI.57@cref}{{[equation][1279][18]18.1279}{[1][957][]957}{}{}{}}
\newlabel{iv:k101:eq:EI.58}{{18.1280}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1280}{}}
\newlabel{iv:k101:eq:EI.58@cref}{{[equation][1280][18]18.1280}{[1][957][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.59}{{18.1281}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1281}{}}
\newlabel{iv:k101:eq:EI.59@cref}{{[equation][1281][18]18.1281}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.60}{{18.1282}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1282}{}}
\newlabel{iv:k101:eq:EI.60@cref}{{[equation][1282][18]18.1282}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.61}{{18.1283}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1283}{}}
\newlabel{iv:k101:eq:EI.61@cref}{{[equation][1283][18]18.1283}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.62}{{18.1284}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1284}{}}
\newlabel{iv:k101:eq:EI.62@cref}{{[equation][1284][18]18.1284}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.63}{{18.1285}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1285}{}}
\newlabel{iv:k101:eq:EI.63@cref}{{[equation][1285][18]18.1285}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:eq:EI.64}{{18.1286}{958}{The compact O and T section graphs and their cyclic reset}{equation.18.1286}{}}
\newlabel{iv:k101:eq:EI.64@cref}{{[equation][1286][18]18.1286}{[1][958][]958}{}{}{}}
\newlabel{iv:k101:part:EIR.11}{{18.26}{959}{Finite-native chain overlap and the full original-cap groupoid square}{section*.611}{}}
\newlabel{iv:k101:part:EIR.11@cref}{{[subsection][26][18]18.26}{[1][958][]959}{}{}{}}
\newlabel{iv:k101:eq:EI.74}{{18.1287}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1287}{}}
\newlabel{iv:k101:eq:EI.74@cref}{{[equation][1287][18]18.1287}{[1][958][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.54}{{18.1287}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1287}{}}
\newlabel{iv:k101:eq:EIR.54@cref}{{[equation][1287][18]18.1287}{[1][958][]959}{}{}{}}
\newlabel{iv:k101:eq:EI.75}{{18.1288}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1288}{}}
\newlabel{iv:k101:eq:EI.75@cref}{{[equation][1288][18]18.1288}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.55}{{18.1288}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1288}{}}
\newlabel{iv:k101:eq:EIR.55@cref}{{[equation][1288][18]18.1288}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EI.76}{{18.1289}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1289}{}}
\newlabel{iv:k101:eq:EI.76@cref}{{[equation][1289][18]18.1289}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:OT.6}{{18.1289}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1289}{}}
\newlabel{iv:k101:eq:OT.6@cref}{{[equation][1289][18]18.1289}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:IA.13}{{18.1289}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1289}{}}
\newlabel{iv:k101:eq:IA.13@cref}{{[equation][1289][18]18.1289}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.56}{{18.1289}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1289}{}}
\newlabel{iv:k101:eq:EIR.56@cref}{{[equation][1289][18]18.1289}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.57}{{18.1290}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1290}{}}
\newlabel{iv:k101:eq:EIR.57@cref}{{[equation][1290][18]18.1290}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.58}{{18.1291}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1291}{}}
\newlabel{iv:k101:eq:EIR.58@cref}{{[equation][1291][18]18.1291}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.59}{{18.1292}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1292}{}}
\newlabel{iv:k101:eq:EIR.59@cref}{{[equation][1292][18]18.1292}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:eq:EIR.60}{{18.1293}{959}{Finite-native chain overlap and the full original-cap groupoid square}{equation.18.1293}{}}
\newlabel{iv:k101:eq:EIR.60@cref}{{[equation][1293][18]18.1293}{[1][959][]959}{}{}{}}
\newlabel{iv:k101:part:OT.1}{{18.26}{960}{The outer family, source height and scalar word}{section*.613}{}}
\newlabel{iv:k101:part:OT.1@cref}{{[subsection][26][18]18.26}{[1][960][]960}{}{}{}}
\newlabel{iv:k101:eq:OT.3}{{18.1294}{960}{The outer family, source height and scalar word}{equation.18.1294}{}}
\newlabel{iv:k101:eq:OT.3@cref}{{[equation][1294][18]18.1294}{[1][960][]960}{}{}{}}
\newlabel{iv:k101:eq:OT.4}{{18.1295}{960}{The outer family, source height and scalar word}{equation.18.1295}{}}
\newlabel{iv:k101:eq:OT.4@cref}{{[equation][1295][18]18.1295}{[1][960][]960}{}{}{}}
\newlabel{iv:k101:eq:OT.5}{{18.1296}{960}{The outer family, source height and scalar word}{equation.18.1296}{}}
\newlabel{iv:k101:eq:OT.5@cref}{{[equation][1296][18]18.1296}{[1][960][]960}{}{}{}}
\newlabel{iv:k101:eq:OT.5a}{{18.1297}{960}{The outer family, source height and scalar word}{equation.18.1297}{}}
\newlabel{iv:k101:eq:OT.5a@cref}{{[equation][1297][18]18.1297}{[1][960][]960}{}{}{}}
\newlabel{iv:k101:part:IA.4}{{18.26}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{section*.615}{}}
\newlabel{iv:k101:part:IA.4@cref}{{[subsection][26][18]18.26}{[1][960][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.3}{{18.1298}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1298}{}}
\newlabel{iv:k101:eq:IA.3@cref}{{[equation][1298][18]18.1298}{[1][960][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.4}{{18.1299}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1299}{}}
\newlabel{iv:k101:eq:IA.4@cref}{{[equation][1299][18]18.1299}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.5}{{18.1300}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1300}{}}
\newlabel{iv:k101:eq:IA.5@cref}{{[equation][1300][18]18.1300}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.6}{{18.1301}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1301}{}}
\newlabel{iv:k101:eq:IA.6@cref}{{[equation][1301][18]18.1301}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.7}{{18.1302}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1302}{}}
\newlabel{iv:k101:eq:IA.7@cref}{{[equation][1302][18]18.1302}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.8}{{18.1303}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1303}{}}
\newlabel{iv:k101:eq:IA.8@cref}{{[equation][1303][18]18.1303}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.9}{{18.1304}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1304}{}}
\newlabel{iv:k101:eq:IA.9@cref}{{[equation][1304][18]18.1304}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.10}{{18.1305}{961}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1305}{}}
\newlabel{iv:k101:eq:IA.10@cref}{{[equation][1305][18]18.1305}{[1][961][]961}{}{}{}}
\newlabel{iv:k101:eq:IA.11}{{18.1306}{962}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1306}{}}
\newlabel{iv:k101:eq:IA.11@cref}{{[equation][1306][18]18.1306}{[1][961][]962}{}{}{}}
\newlabel{iv:k101:eq:IA.12}{{18.1307}{962}{The complete native \(I_2\) source graph and its ordinary overlap}{equation.18.1307}{}}
\newlabel{iv:k101:eq:IA.12@cref}{{[equation][1307][18]18.1307}{[1][962][]962}{}{}{}}
\newlabel{iv:k101:part:EI.8}{{18.26}{962}{The selected normalization graph in the original III resolution}{section*.617}{}}
\newlabel{iv:k101:part:EI.8@cref}{{[subsection][26][18]18.26}{[1][962][]962}{}{}{}}
\newlabel{iv:k101:eq:EI.42}{{18.1308}{962}{The selected normalization graph in the original III resolution}{equation.18.1308}{}}
\newlabel{iv:k101:eq:EI.42@cref}{{[equation][1308][18]18.1308}{[1][962][]962}{}{}{}}
\newlabel{iv:k101:eq:EI.43}{{18.1309}{962}{The selected normalization graph in the original III resolution}{equation.18.1309}{}}
\newlabel{iv:k101:eq:EI.43@cref}{{[equation][1309][18]18.1309}{[1][962][]962}{}{}{}}
\newlabel{iv:k101:eq:EI.44}{{18.1310}{962}{The selected normalization graph in the original III resolution}{equation.18.1310}{}}
\newlabel{iv:k101:eq:EI.44@cref}{{[equation][1310][18]18.1310}{[1][962][]962}{}{}{}}
\newlabel{iv:k101:eq:EI.45}{{18.1311}{963}{The selected normalization graph in the original III resolution}{equation.18.1311}{}}
\newlabel{iv:k101:eq:EI.45@cref}{{[equation][1311][18]18.1311}{[1][962][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.46}{{18.1312}{963}{The selected normalization graph in the original III resolution}{equation.18.1312}{}}
\newlabel{iv:k101:eq:EI.46@cref}{{[equation][1312][18]18.1312}{[1][962][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.47}{{18.1313}{963}{The selected normalization graph in the original III resolution}{equation.18.1313}{}}
\newlabel{iv:k101:eq:EI.47@cref}{{[equation][1313][18]18.1313}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.48}{{18.1314}{963}{The selected normalization graph in the original III resolution}{equation.18.1314}{}}
\newlabel{iv:k101:eq:EI.48@cref}{{[equation][1314][18]18.1314}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.49}{{18.1315}{963}{The selected normalization graph in the original III resolution}{equation.18.1315}{}}
\newlabel{iv:k101:eq:EI.49@cref}{{[equation][1315][18]18.1315}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.50}{{18.1316}{963}{The selected normalization graph in the original III resolution}{equation.18.1316}{}}
\newlabel{iv:k101:eq:EI.50@cref}{{[equation][1316][18]18.1316}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:part:SIT.1}{{18.26}{963}{Periods at the four selected branches}{section*.619}{}}
\newlabel{iv:k101:part:SIT.1@cref}{{[subsection][26][18]18.26}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:part:selected-charts}{{18.26}{963}{Periods at the four selected branches}{section*.619}{}}
\newlabel{iv:k101:part:selected-charts@cref}{{[subsection][26][18]18.26}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:part:EI.11}{{18.26}{963}{Periods at the four selected branches}{section*.619}{}}
\newlabel{iv:k101:part:EI.11@cref}{{[subsection][26][18]18.26}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:SIT.1}{{18.1317}{963}{Periods at the four selected branches}{equation.18.1317}{}}
\newlabel{iv:k101:eq:SIT.1@cref}{{[equation][1317][18]18.1317}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:SIT.2}{{18.1318}{963}{Periods at the four selected branches}{equation.18.1318}{}}
\newlabel{iv:k101:eq:SIT.2@cref}{{[equation][1318][18]18.1318}{[1][963][]963}{}{}{}}
\newlabel{iv:k101:eq:EI.66}{{18.1319}{964}{Periods at the four selected branches}{equation.18.1319}{}}
\newlabel{iv:k101:eq:EI.66@cref}{{[equation][1319][18]18.1319}{[1][963][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.3}{{18.1319}{964}{Periods at the four selected branches}{equation.18.1319}{}}
\newlabel{iv:k101:eq:SIT.3@cref}{{[equation][1319][18]18.1319}{[1][963][]964}{}{}{}}
\newlabel{iv:k101:eq:EI.65}{{18.1320}{964}{Periods at the four selected branches}{equation.18.1320}{}}
\newlabel{iv:k101:eq:EI.65@cref}{{[equation][1320][18]18.1320}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.4}{{18.1320}{964}{Periods at the four selected branches}{equation.18.1320}{}}
\newlabel{iv:k101:eq:SIT.4@cref}{{[equation][1320][18]18.1320}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.5}{{18.1321}{964}{Periods at the four selected branches}{equation.18.1321}{}}
\newlabel{iv:k101:eq:SIT.5@cref}{{[equation][1321][18]18.1321}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:part:SIT.2}{{18.26}{964}{Six regular charts and the exact negative boundary fan}{section*.621}{}}
\newlabel{iv:k101:part:SIT.2@cref}{{[subsection][26][18]18.26}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:EI.67}{{18.1322}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1322}{}}
\newlabel{iv:k101:eq:EI.67@cref}{{[equation][1322][18]18.1322}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:EI.68}{{18.1322}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1322}{}}
\newlabel{iv:k101:eq:EI.68@cref}{{[equation][1322][18]18.1322}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.6}{{18.1322}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1322}{}}
\newlabel{iv:k101:eq:SIT.6@cref}{{[equation][1322][18]18.1322}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.7}{{18.1323}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1323}{}}
\newlabel{iv:k101:eq:SIT.7@cref}{{[equation][1323][18]18.1323}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:EI.69}{{18.1324}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1324}{}}
\newlabel{iv:k101:eq:EI.69@cref}{{[equation][1324][18]18.1324}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.8}{{18.1324}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1324}{}}
\newlabel{iv:k101:eq:SIT.8@cref}{{[equation][1324][18]18.1324}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.9}{{18.1325}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1325}{}}
\newlabel{iv:k101:eq:SIT.9@cref}{{[equation][1325][18]18.1325}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:EI.70}{{18.1326}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1326}{}}
\newlabel{iv:k101:eq:EI.70@cref}{{[equation][1326][18]18.1326}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:eq:SIT.10}{{18.1326}{964}{Six regular charts and the exact negative boundary fan}{equation.18.1326}{}}
\newlabel{iv:k101:eq:SIT.10@cref}{{[equation][1326][18]18.1326}{[1][964][]964}{}{}{}}
\newlabel{iv:k101:part:SIT.3}{{18.26}{965}{Full units, both chain overlaps and the finite action}{section*.623}{}}
\newlabel{iv:k101:part:SIT.3@cref}{{[subsection][26][18]18.26}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:EI.71}{{18.1327}{965}{Full units, both chain overlaps and the finite action}{equation.18.1327}{}}
\newlabel{iv:k101:eq:EI.71@cref}{{[equation][1327][18]18.1327}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.11}{{18.1327}{965}{Full units, both chain overlaps and the finite action}{equation.18.1327}{}}
\newlabel{iv:k101:eq:SIT.11@cref}{{[equation][1327][18]18.1327}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.12}{{18.1328}{965}{Full units, both chain overlaps and the finite action}{equation.18.1328}{}}
\newlabel{iv:k101:eq:SIT.12@cref}{{[equation][1328][18]18.1328}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.13}{{18.1329}{965}{Full units, both chain overlaps and the finite action}{equation.18.1329}{}}
\newlabel{iv:k101:eq:SIT.13@cref}{{[equation][1329][18]18.1329}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.14}{{18.1330}{965}{Full units, both chain overlaps and the finite action}{equation.18.1330}{}}
\newlabel{iv:k101:eq:SIT.14@cref}{{[equation][1330][18]18.1330}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.15}{{18.1331}{965}{Full units, both chain overlaps and the finite action}{equation.18.1331}{}}
\newlabel{iv:k101:eq:SIT.15@cref}{{[equation][1331][18]18.1331}{[1][965][]965}{}{}{}}
\newlabel{iv:k101:eq:SIT.16}{{18.1332}{966}{Full units, both chain overlaps and the finite action}{equation.18.1332}{}}
\newlabel{iv:k101:eq:SIT.16@cref}{{[equation][1332][18]18.1332}{[1][965][]966}{}{}{}}
\newlabel{iv:k101:eq:EI.72}{{18.1333}{966}{Full units, both chain overlaps and the finite action}{equation.18.1333}{}}
\newlabel{iv:k101:eq:EI.72@cref}{{[equation][1333][18]18.1333}{[1][965][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.16a}{{18.1334}{966}{Full units, both chain overlaps and the finite action}{equation.18.1334}{}}
\newlabel{iv:k101:eq:SIT.16a@cref}{{[equation][1334][18]18.1334}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.17}{{18.1335}{966}{Full units, both chain overlaps and the finite action}{equation.18.1335}{}}
\newlabel{iv:k101:eq:SIT.17@cref}{{[equation][1335][18]18.1335}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:part:SIT.4}{{18.26}{966}{The source O/T graph and its relative nine-factor resolution}{section*.625}{}}
\newlabel{iv:k101:part:SIT.4@cref}{{[subsection][26][18]18.26}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:EI.73}{{18.1336}{966}{The source O/T graph and its relative nine-factor resolution}{equation.18.1336}{}}
\newlabel{iv:k101:eq:EI.73@cref}{{[equation][1336][18]18.1336}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.19}{{18.1336}{966}{The source O/T graph and its relative nine-factor resolution}{equation.18.1336}{}}
\newlabel{iv:k101:eq:SIT.19@cref}{{[equation][1336][18]18.1336}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.20}{{18.1337}{966}{The source O/T graph and its relative nine-factor resolution}{equation.18.1337}{}}
\newlabel{iv:k101:eq:SIT.20@cref}{{[equation][1337][18]18.1337}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.21}{{18.1338}{966}{The source O/T graph and its relative nine-factor resolution}{equation.18.1338}{}}
\newlabel{iv:k101:eq:SIT.21@cref}{{[equation][1338][18]18.1338}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.22}{{18.1339}{966}{The source O/T graph and its relative nine-factor resolution}{equation.18.1339}{}}
\newlabel{iv:k101:eq:SIT.22@cref}{{[equation][1339][18]18.1339}{[1][966][]966}{}{}{}}
\newlabel{iv:k101:eq:SIT.23}{{18.1340}{967}{The source O/T graph and its relative nine-factor resolution}{equation.18.1340}{}}
\newlabel{iv:k101:eq:SIT.23@cref}{{[equation][1340][18]18.1340}{[1][966][]967}{}{}{}}
\newlabel{iv:k101:part:EI.12}{{18.26}{967}{Full ordinary, native and selected frame overlaps}{section*.627}{}}
\newlabel{iv:k101:part:EI.12@cref}{{[subsection][26][18]18.26}{[1][967][]967}{}{}{}}
\newlabel{iv:k101:eq:EI.77}{{18.1341}{967}{Full ordinary, native and selected frame overlaps}{equation.18.1341}{}}
\newlabel{iv:k101:eq:EI.77@cref}{{[equation][1341][18]18.1341}{[1][967][]967}{}{}{}}
\newlabel{iv:k101:eq:EI.78}{{18.1342}{967}{Full ordinary, native and selected frame overlaps}{equation.18.1342}{}}
\newlabel{iv:k101:eq:EI.78@cref}{{[equation][1342][18]18.1342}{[1][967][]967}{}{}{}}
\newlabel{iv:k101:eq:EI.79}{{18.1343}{967}{Full ordinary, native and selected frame overlaps}{equation.18.1343}{}}
\newlabel{iv:k101:eq:EI.79@cref}{{[equation][1343][18]18.1343}{[1][967][]967}{}{}{}}
\newlabel{iv:k101:eq:EI.80}{{18.1344}{968}{Full ordinary, native and selected frame overlaps}{equation.18.1344}{}}
\newlabel{iv:k101:eq:EI.80@cref}{{[equation][1344][18]18.1344}{[1][967][]968}{}{}{}}
\newlabel{iv:k101:part:SIT.5}{{18.26}{968}{Finite normal maps at the ordinary section corner}{section*.629}{}}
\newlabel{iv:k101:part:SIT.5@cref}{{[subsection][26][18]18.26}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:eq:SIT.24}{{18.1345}{968}{Finite normal maps at the ordinary section corner}{equation.18.1345}{}}
\newlabel{iv:k101:eq:SIT.24@cref}{{[equation][1345][18]18.1345}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:eq:SIT.25}{{18.1346}{968}{Finite normal maps at the ordinary section corner}{equation.18.1346}{}}
\newlabel{iv:k101:eq:SIT.25@cref}{{[equation][1346][18]18.1346}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:eq:SIT.26}{{18.1347}{968}{Finite normal maps at the ordinary section corner}{equation.18.1347}{}}
\newlabel{iv:k101:eq:SIT.26@cref}{{[equation][1347][18]18.1347}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:part:IA.1}{{18.26}{968}{The selected local period quotient}{section*.631}{}}
\newlabel{iv:k101:part:IA.1@cref}{{[subsection][26][18]18.26}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:part:periods}{{18.26}{968}{The selected local period quotient}{section*.631}{}}
\newlabel{iv:k101:part:periods@cref}{{[subsection][26][18]18.26}{[1][968][]968}{}{}{}}
\newlabel{iv:k101:eq:IA.1}{{18.1348}{969}{The selected local period quotient}{equation.18.1348}{}}
\newlabel{iv:k101:eq:IA.1@cref}{{[equation][1348][18]18.1348}{[1][969][]969}{}{}{}}
\newlabel{iv:k101:eq:IA.2}{{18.1349}{969}{The selected local period quotient}{equation.18.1349}{}}
\newlabel{iv:k101:eq:IA.2@cref}{{[equation][1349][18]18.1349}{[1][969][]969}{}{}{}}
\newlabel{iv:k101:part:IA.2}{{18.26}{969}{The source section graphs and finite actions}{section*.633}{}}
\newlabel{iv:k101:part:IA.2@cref}{{[subsection][26][18]18.26}{[1][969][]969}{}{}{}}
\newlabel{iv:k101:part:IA.3}{{18.26}{970}{The projective source-base graph and its full cover}{section*.635}{}}
\newlabel{iv:k101:part:IA.3@cref}{{[subsection][26][18]18.26}{[1][970][]970}{}{}{}}
\newlabel{iv:k101:part:IA.5}{{18.26}{970}{The factor-order interface and finite normal charts}{section*.637}{}}
\newlabel{iv:k101:part:IA.5@cref}{{[subsection][26][18]18.26}{[1][970][]970}{}{}{}}
\newlabel{iv:k101:eq:IA.14}{{18.1350}{970}{The factor-order interface and finite normal charts}{equation.18.1350}{}}
\newlabel{iv:k101:eq:IA.14@cref}{{[equation][1350][18]18.1350}{[1][970][]970}{}{}{}}
\newlabel{iv:k101:part:ASI.1}{{18.26}{971}{The domains and overlap arrows}{section*.639}{}}
\newlabel{iv:k101:part:ASI.1@cref}{{[subsection][26][18]18.26}{[1][970][]971}{}{}{}}
\newlabel{iv:k101:part:ASI.2}{{18.26}{971}{The punctured family identification}{section*.641}{}}
\newlabel{iv:k101:part:ASI.2@cref}{{[subsection][26][18]18.26}{[1][971][]971}{}{}{}}
\newlabel{iv:k101:part:ASI.3}{{18.26}{972}{The finite normal maps and compact assembly}{section*.643}{}}
\newlabel{iv:k101:part:ASI.3@cref}{{[subsection][26][18]18.26}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:part:FO.1}{{18.26}{972}{The two parents and their full coordinates}{section*.645}{}}
\newlabel{iv:k101:part:FO.1@cref}{{[subsection][26][18]18.26}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:part:common-fan}{{18.26}{972}{The two parents and their full coordinates}{section*.645}{}}
\newlabel{iv:k101:part:common-fan@cref}{{[subsection][26][18]18.26}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:eq:FO.1}{{18.1351}{972}{The two parents and their full coordinates}{equation.18.1351}{}}
\newlabel{iv:k101:eq:FO.1@cref}{{[equation][1351][18]18.1351}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:eq:FO.2}{{18.1352}{972}{The two parents and their full coordinates}{equation.18.1352}{}}
\newlabel{iv:k101:eq:FO.2@cref}{{[equation][1352][18]18.1352}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:eq:FO.3}{{18.1353}{972}{The two parents and their full coordinates}{equation.18.1353}{}}
\newlabel{iv:k101:eq:FO.3@cref}{{[equation][1353][18]18.1353}{[1][972][]972}{}{}{}}
\newlabel{iv:k101:eq:FO.4}{{18.1354}{973}{The two parents and their full coordinates}{equation.18.1354}{}}
\newlabel{iv:k101:eq:FO.4@cref}{{[equation][1354][18]18.1354}{[1][972][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.5}{{18.1355}{973}{The two parents and their full coordinates}{equation.18.1355}{}}
\newlabel{iv:k101:eq:FO.5@cref}{{[equation][1355][18]18.1355}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.6}{{18.1356}{973}{The two parents and their full coordinates}{equation.18.1356}{}}
\newlabel{iv:k101:eq:FO.6@cref}{{[equation][1356][18]18.1356}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.7}{{18.1357}{973}{The two parents and their full coordinates}{equation.18.1357}{}}
\newlabel{iv:k101:eq:FO.7@cref}{{[equation][1357][18]18.1357}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.8}{{18.1358}{973}{The two parents and their full coordinates}{equation.18.1358}{}}
\newlabel{iv:k101:eq:FO.8@cref}{{[equation][1358][18]18.1358}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:part:FO.2}{{18.26}{973}{Exact common refinement on the \(\chi \)-unit overlap}{section*.647}{}}
\newlabel{iv:k101:part:FO.2@cref}{{[subsection][26][18]18.26}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.9}{{18.1359}{973}{Exact common refinement on the \(\chi \)-unit overlap}{equation.18.1359}{}}
\newlabel{iv:k101:eq:FO.9@cref}{{[equation][1359][18]18.1359}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.10}{{18.1360}{973}{Exact common refinement on the \(\chi \)-unit overlap}{equation.18.1360}{}}
\newlabel{iv:k101:eq:FO.10@cref}{{[equation][1360][18]18.1360}{[1][973][]973}{}{}{}}
\newlabel{iv:k101:eq:FO.11}{{18.1361}{974}{Exact common refinement on the \(\chi \)-unit overlap}{equation.18.1361}{}}
\newlabel{iv:k101:eq:FO.11@cref}{{[equation][1361][18]18.1361}{[1][973][]974}{}{}{}}
\newlabel{iv:k101:part:FO.3}{{18.26}{974}{Extension through the fourth-root quotient}{section*.649}{}}
\newlabel{iv:k101:part:FO.3@cref}{{[subsection][26][18]18.26}{[1][974][]974}{}{}{}}
\newlabel{iv:k101:eq:FO.12}{{18.1362}{974}{Extension through the fourth-root quotient}{equation.18.1362}{}}
\newlabel{iv:k101:eq:FO.12@cref}{{[equation][1362][18]18.1362}{[1][974][]974}{}{}{}}
\newlabel{iv:k101:eq:FO.13}{{18.1363}{974}{Extension through the fourth-root quotient}{equation.18.1363}{}}
\newlabel{iv:k101:eq:FO.13@cref}{{[equation][1363][18]18.1363}{[1][974][]974}{}{}{}}
\newlabel{iv:k101:eq:MFb}{{18.1364}{974}{Extension through the fourth-root quotient}{equation.18.1364}{}}
\newlabel{iv:k101:eq:MFb@cref}{{[equation][1364][18]18.1364}{[1][974][]974}{}{}{}}
\newlabel{iv:k101:eq:FO.14}{{18.1364}{974}{Extension through the fourth-root quotient}{equation.18.1364}{}}
\newlabel{iv:k101:eq:FO.14@cref}{{[equation][1364][18]18.1364}{[1][974][]974}{}{}{}}
\newlabel{iv:k101:eq:FO.15}{{18.1365}{975}{Extension through the fourth-root quotient}{equation.18.1365}{}}
\newlabel{iv:k101:eq:FO.15@cref}{{[equation][1365][18]18.1365}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.16}{{18.1366}{975}{Extension through the fourth-root quotient}{equation.18.1366}{}}
\newlabel{iv:k101:eq:FO.16@cref}{{[equation][1366][18]18.1366}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:part:FO.4}{{18.26}{975}{Full source, Cartier, period and volume arrows}{section*.651}{}}
\newlabel{iv:k101:part:FO.4@cref}{{[subsection][26][18]18.26}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.17}{{18.1367}{975}{Full source, Cartier, period and volume arrows}{equation.18.1367}{}}
\newlabel{iv:k101:eq:FO.17@cref}{{[equation][1367][18]18.1367}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:MFc}{{18.1368}{975}{Full source, Cartier, period and volume arrows}{equation.18.1368}{}}
\newlabel{iv:k101:eq:MFc@cref}{{[equation][1368][18]18.1368}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.18}{{18.1368}{975}{Full source, Cartier, period and volume arrows}{equation.18.1368}{}}
\newlabel{iv:k101:eq:FO.18@cref}{{[equation][1368][18]18.1368}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.19}{{18.1369}{975}{Full source, Cartier, period and volume arrows}{equation.18.1369}{}}
\newlabel{iv:k101:eq:FO.19@cref}{{[equation][1369][18]18.1369}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.20}{{18.1370}{975}{Full source, Cartier, period and volume arrows}{equation.18.1370}{}}
\newlabel{iv:k101:eq:FO.20@cref}{{[equation][1370][18]18.1370}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.21}{{18.1371}{975}{Full source, Cartier, period and volume arrows}{equation.18.1371}{}}
\newlabel{iv:k101:eq:FO.21@cref}{{[equation][1371][18]18.1371}{[1][975][]975}{}{}{}}
\newlabel{iv:k101:eq:FO.23}{{18.1372}{976}{Full source, Cartier, period and volume arrows}{equation.18.1372}{}}
\newlabel{iv:k101:eq:FO.23@cref}{{[equation][1372][18]18.1372}{[1][975][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.24}{{18.1373}{976}{Full source, Cartier, period and volume arrows}{equation.18.1373}{}}
\newlabel{iv:k101:eq:FO.24@cref}{{[equation][1373][18]18.1373}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:part:FO.5}{{18.26}{976}{The complete native and cap overlap}{section*.653}{}}
\newlabel{iv:k101:part:FO.5@cref}{{[subsection][26][18]18.26}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:part:FO.6}{{18.26}{976}{Extension to the full selected nine-factor chart}{section*.655}{}}
\newlabel{iv:k101:part:FO.6@cref}{{[subsection][26][18]18.26}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.25}{{18.1374}{976}{Extension to the full selected nine-factor chart}{equation.18.1374}{}}
\newlabel{iv:k101:eq:FO.25@cref}{{[equation][1374][18]18.1374}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.26}{{18.1375}{976}{Extension to the full selected nine-factor chart}{equation.18.1375}{}}
\newlabel{iv:k101:eq:FO.26@cref}{{[equation][1375][18]18.1375}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.27}{{18.1376}{976}{Extension to the full selected nine-factor chart}{equation.18.1376}{}}
\newlabel{iv:k101:eq:FO.27@cref}{{[equation][1376][18]18.1376}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.28}{{18.1377}{976}{Extension to the full selected nine-factor chart}{equation.18.1377}{}}
\newlabel{iv:k101:eq:FO.28@cref}{{[equation][1377][18]18.1377}{[1][976][]976}{}{}{}}
\newlabel{iv:k101:eq:FO.29}{{18.1378}{977}{Extension to the full selected nine-factor chart}{equation.18.1378}{}}
\newlabel{iv:k101:eq:FO.29@cref}{{[equation][1378][18]18.1378}{[1][976][]977}{}{}{}}
\newlabel{iv:k101:eq:FO.30}{{18.1379}{977}{Extension to the full selected nine-factor chart}{equation.18.1379}{}}
\newlabel{iv:k101:eq:FO.30@cref}{{[equation][1379][18]18.1379}{[1][977][]977}{}{}{}}
\newlabel{iv:k101:eq:FO.31}{{18.1380}{977}{Extension to the full selected nine-factor chart}{equation.18.1380}{}}
\newlabel{iv:k101:eq:FO.31@cref}{{[equation][1380][18]18.1380}{[1][977][]977}{}{}{}}
\newlabel{iv:k101:eq:MFa}{{18.1381}{978}{Extension to the full selected nine-factor chart}{equation.18.1381}{}}
\newlabel{iv:k101:eq:MFa@cref}{{[equation][1381][18]18.1381}{[1][977][]978}{}{}{}}
\newlabel{iv:k101:eq:MFd}{{18.1382}{978}{Extension to the full selected nine-factor chart}{equation.18.1382}{}}
\newlabel{iv:k101:eq:MFd@cref}{{[equation][1382][18]18.1382}{[1][978][]978}{}{}{}}
\newlabel{iv:k101:part:volume}{{18.26}{979}{Exact comparison to the original marked-family volume}{section*.657}{}}
\newlabel{iv:k101:part:volume@cref}{{[subsection][26][18]18.26}{[1][979][]979}{}{}{}}
\newlabel{iv:k101:eq:MFe}{{18.1383}{979}{Exact comparison to the original marked-family volume}{equation.18.1383}{}}
\newlabel{iv:k101:eq:MFe@cref}{{[equation][1383][18]18.1383}{[1][979][]979}{}{}{}}
\newlabel{iv:k101:eq:FO.22}{{18.1384}{979}{Exact comparison to the original marked-family volume}{equation.18.1384}{}}
\newlabel{iv:k101:eq:FO.22@cref}{{[equation][1384][18]18.1384}{[1][979][]979}{}{}{}}
\newlabel{iv:k101:eq:MFf}{{18.1384}{979}{Exact comparison to the original marked-family volume}{equation.18.1384}{}}
\newlabel{iv:k101:eq:MFf@cref}{{[equation][1384][18]18.1384}{[1][979][]979}{}{}{}}
\newlabel{iv:k101:part:FP.1}{{18.26}{980}{The two characteristic polynomials}{section*.659}{}}
\newlabel{iv:k101:part:FP.1@cref}{{[subsection][26][18]18.26}{[1][980][]980}{}{}{}}
\newlabel{iv:k101:part:characteristics}{{18.26}{980}{The two characteristic polynomials}{section*.659}{}}
\newlabel{iv:k101:part:characteristics@cref}{{[subsection][26][18]18.26}{[1][980][]980}{}{}{}}
\newlabel{iv:k101:eq:FP.1}{{18.1385}{980}{The two characteristic polynomials}{equation.18.1385}{}}
\newlabel{iv:k101:eq:FP.1@cref}{{[equation][1385][18]18.1385}{[1][980][]980}{}{}{}}
\newlabel{iv:k101:eq:FP.2}{{18.1386}{980}{The two characteristic polynomials}{equation.18.1386}{}}
\newlabel{iv:k101:eq:FP.2@cref}{{[equation][1386][18]18.1386}{[1][980][]980}{}{}{}}
\newlabel{iv:k101:eq:FP.3}{{18.1387}{980}{The two characteristic polynomials}{equation.18.1387}{}}
\newlabel{iv:k101:eq:FP.3@cref}{{[equation][1387][18]18.1387}{[1][980][]980}{}{}{}}
\newlabel{iv:k101:part:source-copies}{{18.26}{981}{Source-copy labels in the global assembly}{section*.661}{}}
\newlabel{iv:k101:part:source-copies@cref}{{[subsection][26][18]18.26}{[1][980][]981}{}{}{}}
\newlabel{iv:k101:part:mu2-resolution}{{18.26}{981}{The proper quotient resolution and its complete polynomial maps}{section*.663}{}}
\newlabel{iv:k101:part:mu2-resolution@cref}{{[subsection][26][18]18.26}{[1][981][]981}{}{}{}}
\newlabel{iv:k101:part:quotient}{{18.26}{981}{The proper quotient resolution and its complete polynomial maps}{section*.663}{}}
\newlabel{iv:k101:part:quotient@cref}{{[subsection][26][18]18.26}{[1][981][]981}{}{}{}}
\newlabel{iv:k101:part:mu2-lift}{{18.26}{982}{The entire source and line map lifts through this blowup}{section*.665}{}}
\newlabel{iv:k101:part:mu2-lift@cref}{{[subsection][26][18]18.26}{[1][982][]982}{}{}{}}
\newlabel{iv:k101:eq:ASI.2}{{18.1388}{982}{The entire source and line map lifts through this blowup}{equation.18.1388}{}}
\newlabel{iv:k101:eq:ASI.2@cref}{{[equation][1388][18]18.1388}{[1][982][]982}{}{}{}}
\newlabel{iv:k101:eq:M2a}{{18.1388}{982}{The entire source and line map lifts through this blowup}{equation.18.1388}{}}
\newlabel{iv:k101:eq:M2a@cref}{{[equation][1388][18]18.1388}{[1][982][]982}{}{}{}}
\newlabel{iv:k101:eq:M2b}{{18.1389}{982}{The entire source and line map lifts through this blowup}{equation.18.1389}{}}
\newlabel{iv:k101:eq:M2b@cref}{{[equation][1389][18]18.1389}{[1][982][]982}{}{}{}}
\newlabel{iv:k101:eq:ASI.3}{{18.1390}{983}{The entire source and line map lifts through this blowup}{equation.18.1390}{}}
\newlabel{iv:k101:eq:ASI.3@cref}{{[equation][1390][18]18.1390}{[1][983][]983}{}{}{}}
\newlabel{iv:k101:part:mu2-volume}{{18.26}{983}{Original source-volume comparison}{section*.667}{}}
\newlabel{iv:k101:part:mu2-volume@cref}{{[subsection][26][18]18.26}{[1][983][]983}{}{}{}}
\newlabel{iv:k101:eq:ASI.4}{{18.1391}{983}{Original source-volume comparison}{equation.18.1391}{}}
\newlabel{iv:k101:eq:ASI.4@cref}{{[equation][1391][18]18.1391}{[1][983][]983}{}{}{}}
\newlabel{iv:k101:part:mu2-curves}{{18.26}{984}{The two compact stabilizer curves and their normal bundle}{section*.669}{}}
\newlabel{iv:k101:part:mu2-curves@cref}{{[subsection][26][18]18.26}{[1][983][]984}{}{}{}}
\newlabel{iv:k101:eq:MF2a}{{18.1392}{984}{The two compact stabilizer curves and their normal bundle}{equation.18.1392}{}}
\newlabel{iv:k101:eq:MF2a@cref}{{[equation][1392][18]18.1392}{[1][984][]984}{}{}{}}
\newlabel{iv:k101:eq:MF2b}{{18.1393}{984}{The two compact stabilizer curves and their normal bundle}{equation.18.1393}{}}
\newlabel{iv:k101:eq:MF2b@cref}{{[equation][1393][18]18.1393}{[1][984][]984}{}{}{}}
\newlabel{iv:k101:part:mu2-fixed}{{18.26}{984}{Physical fixed loci in the three quotient charts}{section*.671}{}}
\newlabel{iv:k101:part:mu2-fixed@cref}{{[subsection][26][18]18.26}{[1][984][]984}{}{}{}}
\newlabel{iv:k101:eq:MF2c}{{18.1394}{984}{Physical fixed loci in the three quotient charts}{equation.18.1394}{}}
\newlabel{iv:k101:eq:MF2c@cref}{{[equation][1394][18]18.1394}{[1][984][]984}{}{}{}}
\newlabel{iv:k101:eq:MF2d}{{18.1395}{985}{Physical fixed loci in the three quotient charts}{equation.18.1395}{}}
\newlabel{iv:k101:eq:MF2d@cref}{{[equation][1395][18]18.1395}{[1][984][]985}{}{}{}}
\newlabel{iv:k101:eq:MF2e}{{18.1396}{985}{Physical fixed loci in the three quotient charts}{equation.18.1396}{}}
\newlabel{iv:k101:eq:MF2e@cref}{{[equation][1396][18]18.1396}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:part:mu2-reset}{{18.26}{985}{Entire source mixing and the representative closing map}{section*.673}{}}
\newlabel{iv:k101:part:mu2-reset@cref}{{[subsection][26][18]18.26}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:eq:MF2f}{{18.1397}{985}{Entire source mixing and the representative closing map}{equation.18.1397}{}}
\newlabel{iv:k101:eq:MF2f@cref}{{[equation][1397][18]18.1397}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:eq:MF2g}{{18.1398}{985}{Entire source mixing and the representative closing map}{equation.18.1398}{}}
\newlabel{iv:k101:eq:MF2g@cref}{{[equation][1398][18]18.1398}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:eq:MF2h}{{18.1399}{985}{Entire source mixing and the representative closing map}{equation.18.1399}{}}
\newlabel{iv:k101:eq:MF2h@cref}{{[equation][1399][18]18.1399}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:part:mu2-residue}{{18.26}{985}{Original volume and the isolated-point residue}{section*.675}{}}
\newlabel{iv:k101:part:mu2-residue@cref}{{[subsection][26][18]18.26}{[1][985][]985}{}{}{}}
\newlabel{iv:k101:part:mu2-boundary}{{18.26}{986}{The fixed-surface and normal-line boundary maps}{section*.677}{}}
\newlabel{iv:k101:part:mu2-boundary@cref}{{[subsection][26][18]18.26}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:part:two-torsion}{{18.26}{986}{The fixed-surface and normal-line boundary maps}{section*.677}{}}
\newlabel{iv:k101:part:two-torsion@cref}{{[subsection][26][18]18.26}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:eq:FL.9}{{18.1400}{986}{The fixed-surface and normal-line boundary maps}{equation.18.1400}{}}
\newlabel{iv:k101:eq:FL.9@cref}{{[equation][1400][18]18.1400}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:eq:MR2a}{{18.1400}{986}{The fixed-surface and normal-line boundary maps}{equation.18.1400}{}}
\newlabel{iv:k101:eq:MR2a@cref}{{[equation][1400][18]18.1400}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:eq:MR2b}{{18.1401}{986}{The fixed-surface and normal-line boundary maps}{equation.18.1401}{}}
\newlabel{iv:k101:eq:MR2b@cref}{{[equation][1401][18]18.1401}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:eq:MR2c}{{18.1402}{986}{The fixed-surface and normal-line boundary maps}{equation.18.1402}{}}
\newlabel{iv:k101:eq:MR2c@cref}{{[equation][1402][18]18.1402}{[1][986][]986}{}{}{}}
\newlabel{iv:k101:eq:MR2d}{{18.1403}{987}{The fixed-surface and normal-line boundary maps}{equation.18.1403}{}}
\newlabel{iv:k101:eq:MR2d@cref}{{[equation][1403][18]18.1403}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:part:mu2-tangent}{{18.26}{987}{The tangent comparison with the same boundary frame}{section*.679}{}}
\newlabel{iv:k101:part:mu2-tangent@cref}{{[subsection][26][18]18.26}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:eq:MR2e}{{18.1404}{987}{The tangent comparison with the same boundary frame}{equation.18.1404}{}}
\newlabel{iv:k101:eq:MR2e@cref}{{[equation][1404][18]18.1404}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:eq:MR2f}{{18.1405}{987}{The tangent comparison with the same boundary frame}{equation.18.1405}{}}
\newlabel{iv:k101:eq:MR2f@cref}{{[equation][1405][18]18.1405}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:part:mu2-comparison}{{18.26}{987}{The surface correction and the isolated point}{section*.681}{}}
\newlabel{iv:k101:part:mu2-comparison@cref}{{[subsection][26][18]18.26}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:eq:CS.23}{{18.1406}{987}{The surface correction and the isolated point}{equation.18.1406}{}}
\newlabel{iv:k101:eq:CS.23@cref}{{[equation][1406][18]18.1406}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:eq:MR2g}{{18.1406}{987}{The surface correction and the isolated point}{equation.18.1406}{}}
\newlabel{iv:k101:eq:MR2g@cref}{{[equation][1406][18]18.1406}{[1][987][]987}{}{}{}}
\newlabel{iv:k101:part:A3-resolution}{{18.26}{988}{The proper source resolution}{section*.683}{}}
\newlabel{iv:k101:part:A3-resolution@cref}{{[subsection][26][18]18.26}{[1][988][]988}{}{}{}}
\newlabel{iv:k101:part:source-resolution}{{18.26}{988}{The proper source resolution}{section*.683}{}}
\newlabel{iv:k101:part:source-resolution@cref}{{[subsection][26][18]18.26}{[1][988][]988}{}{}{}}
\newlabel{iv:k101:eq:SS.10}{{18.1407}{988}{The proper source resolution}{equation.18.1407}{}}
\newlabel{iv:k101:eq:SS.10@cref}{{[equation][1407][18]18.1407}{[1][988][]988}{}{}{}}
\newlabel{iv:k101:eq:ASa}{{18.1407}{988}{The proper source resolution}{equation.18.1407}{}}
\newlabel{iv:k101:eq:ASa@cref}{{[equation][1407][18]18.1407}{[1][988][]988}{}{}{}}
\newlabel{iv:k101:eq:ASb}{{18.1408}{988}{The proper source resolution}{equation.18.1408}{}}
\newlabel{iv:k101:eq:ASb@cref}{{[equation][1408][18]18.1408}{[1][988][]988}{}{}{}}
\newlabel{iv:k101:eq:ASc}{{18.1409}{989}{The proper source resolution}{equation.18.1409}{}}
\newlabel{iv:k101:eq:ASc@cref}{{[equation][1409][18]18.1409}{[1][988][]989}{}{}{}}
\newlabel{iv:k101:part:A3-tangent}{{18.26}{989}{A common boundary vector field and the relative tangent integral}{section*.685}{}}
\newlabel{iv:k101:part:A3-tangent@cref}{{[subsection][26][18]18.26}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:eq:ASd}{{18.1410}{989}{A common boundary vector field and the relative tangent integral}{equation.18.1410}{}}
\newlabel{iv:k101:eq:ASd@cref}{{[equation][1410][18]18.1410}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:eq:ASe}{{18.1411}{989}{A common boundary vector field and the relative tangent integral}{equation.18.1411}{}}
\newlabel{iv:k101:eq:ASe@cref}{{[equation][1411][18]18.1411}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:eq:ASf}{{18.1412}{989}{A common boundary vector field and the relative tangent integral}{equation.18.1412}{}}
\newlabel{iv:k101:eq:ASf@cref}{{[equation][1412][18]18.1412}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:eq:ASg}{{18.1413}{989}{A common boundary vector field and the relative tangent integral}{equation.18.1413}{}}
\newlabel{iv:k101:eq:ASg@cref}{{[equation][1413][18]18.1413}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:part:A3-global}{{18.26}{989}{The complete source quotient characteristic numbers}{section*.687}{}}
\newlabel{iv:k101:part:A3-global@cref}{{[subsection][26][18]18.26}{[1][989][]989}{}{}{}}
\newlabel{iv:k101:eq:ASh}{{18.1414}{990}{The complete source quotient characteristic numbers}{equation.18.1414}{}}
\newlabel{iv:k101:eq:ASh@cref}{{[equation][1414][18]18.1414}{[1][990][]990}{}{}{}}
\newlabel{iv:k101:part:ASI.4}{{18.26}{990}{The complete local interfaces}{section*.689}{}}
\newlabel{iv:k101:part:ASI.4@cref}{{[subsection][26][18]18.26}{[1][990][]990}{}{}{}}
\newlabel{iv:k101:eq:ASI.1}{{18.1415}{990}{The complete local interfaces}{equation.18.1415}{}}
\newlabel{iv:k101:eq:ASI.1@cref}{{[equation][1415][18]18.1415}{[1][990][]990}{}{}{}}
\gdef \LT@ix {\LT@entry 
    {1}{135.37454pt}\LT@entry 
    {1}{184.49501pt}\LT@entry 
    {1}{135.37454pt}}
\newlabel{iv:k101:part:ASI.5}{{18.26}{991}{The finite source copies}{section*.691}{}}
\newlabel{iv:k101:part:ASI.5@cref}{{[subsection][26][18]18.26}{[1][990][]991}{}{}{}}
\newlabel{iv:k101:part:FL.1}{{18.26}{991}{Exact extraction from the smooth charts}{section*.693}{}}
\newlabel{iv:k101:part:FL.1@cref}{{[subsection][26][18]18.26}{[1][991][]991}{}{}{}}
\newlabel{iv:k101:eq:FL.1}{{18.1416}{991}{Exact extraction from the smooth charts}{equation.18.1416}{}}
\newlabel{iv:k101:eq:FL.1@cref}{{[equation][1416][18]18.1416}{[1][991][]991}{}{}{}}
\newlabel{iv:k101:eq:FL.2}{{18.1417}{992}{Exact extraction from the smooth charts}{equation.18.1417}{}}
\newlabel{iv:k101:eq:FL.2@cref}{{[equation][1417][18]18.1417}{[1][991][]992}{}{}{}}
\newlabel{iv:k101:part:FL.2}{{18.26}{992}{The four strict-source patches and their source target}{section*.695}{}}
\newlabel{iv:k101:part:FL.2@cref}{{[subsection][26][18]18.26}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.3}{{18.1418}{992}{The four strict-source patches and their source target}{equation.18.1418}{}}
\newlabel{iv:k101:eq:FL.3@cref}{{[equation][1418][18]18.1418}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.4}{{18.1419}{992}{The four strict-source patches and their source target}{equation.18.1419}{}}
\newlabel{iv:k101:eq:FL.4@cref}{{[equation][1419][18]18.1419}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.5}{{18.1420}{992}{The four strict-source patches and their source target}{equation.18.1420}{}}
\newlabel{iv:k101:eq:FL.5@cref}{{[equation][1420][18]18.1420}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.6}{{18.1421}{992}{The four strict-source patches and their source target}{equation.18.1421}{}}
\newlabel{iv:k101:eq:FL.6@cref}{{[equation][1421][18]18.1421}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:part:FL.3}{{18.26}{992}{The exceptional and refinement surface fibres}{section*.697}{}}
\newlabel{iv:k101:part:FL.3@cref}{{[subsection][26][18]18.26}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.7}{{18.1422}{992}{The exceptional and refinement surface fibres}{equation.18.1422}{}}
\newlabel{iv:k101:eq:FL.7@cref}{{[equation][1422][18]18.1422}{[1][992][]992}{}{}{}}
\newlabel{iv:k101:eq:FL.8}{{18.1423}{992}{The exceptional and refinement surface fibres}{equation.18.1423}{}}
\newlabel{iv:k101:eq:FL.8@cref}{{[equation][1423][18]18.1423}{[1][992][]992}{}{}{}}
\gdef \LT@x {\LT@entry 
    {1}{82.47047pt}\LT@entry 
    {1}{80.03387pt}}
\newlabel{iv:k101:part:FL.4}{{18.26}{993}{The finite source patches and their local characteristic terms}{section*.699}{}}
\newlabel{iv:k101:part:FL.4@cref}{{[subsection][26][18]18.26}{[1][993][]993}{}{}{}}
\gdef \LT@xi {\LT@entry 
    {1}{227.62206pt}\LT@entry 
    {1}{227.62206pt}}
\newlabel{iv:k101:part:FL.5}{{18.26}{994}{The complete component cover and its cap data}{section*.701}{}}
\newlabel{iv:k101:part:FL.5@cref}{{[subsection][26][18]18.26}{[1][994][]994}{}{}{}}
\newlabel{iv:k101:eq:FL.10}{{18.1424}{994}{The complete component cover and its cap data}{equation.18.1424}{}}
\newlabel{iv:k101:eq:FL.10@cref}{{[equation][1424][18]18.1424}{[1][994][]994}{}{}{}}
\newlabel{iv:k101:part:FL.6}{{18.26}{995}{The full base clutch of the ten interface curves}{section*.703}{}}
\newlabel{iv:k101:part:FL.6@cref}{{[subsection][26][18]18.26}{[1][995][]995}{}{}{}}
\newlabel{iv:k101:eq:FL.11}{{18.1425}{995}{The full base clutch of the ten interface curves}{equation.18.1425}{}}
\newlabel{iv:k101:eq:FL.11@cref}{{[equation][1425][18]18.1425}{[1][995][]995}{}{}{}}
\newlabel{iv:k101:eq:FL.12}{{18.1426}{995}{The full base clutch of the ten interface curves}{equation.18.1426}{}}
\newlabel{iv:k101:eq:FL.12@cref}{{[equation][1426][18]18.1426}{[1][995][]995}{}{}{}}
\newlabel{iv:k101:eq:FL.13}{{18.1427}{995}{The full base clutch of the ten interface curves}{equation.18.1427}{}}
\newlabel{iv:k101:eq:FL.13@cref}{{[equation][1427][18]18.1427}{[1][995][]995}{}{}{}}
\gdef \LT@xii {\LT@entry 
    {1}{173.69508pt}\LT@entry 
    {1}{95.84753pt}\LT@entry 
    {1}{95.84753pt}\LT@entry 
    {1}{89.84753pt}}
\newlabel{iv:k101:eq:CS.25}{{18.1428}{997}{The full base clutch of the ten interface curves}{equation.18.1428}{}}
\newlabel{iv:k101:eq:CS.25@cref}{{[equation][1428][18]18.1428}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:FL.14}{{18.1428}{997}{The full base clutch of the ten interface curves}{equation.18.1428}{}}
\newlabel{iv:k101:eq:FL.14@cref}{{[equation][1428][18]18.1428}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:part:FL.7}{{18.26}{997}{Strict-source normal characters on the full overlap}{section*.705}{}}
\newlabel{iv:k101:part:FL.7@cref}{{[subsection][26][18]18.26}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:part:FL.8}{{18.26}{997}{The common-refinement normal factors}{section*.707}{}}
\newlabel{iv:k101:part:FL.8@cref}{{[subsection][26][18]18.26}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:FL.19}{{18.1429}{997}{The common-refinement normal factors}{equation.18.1429}{}}
\newlabel{iv:k101:eq:FL.19@cref}{{[equation][1429][18]18.1429}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:FL.20}{{18.1430}{997}{The common-refinement normal factors}{equation.18.1430}{}}
\newlabel{iv:k101:eq:FL.20@cref}{{[equation][1430][18]18.1430}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:part:SS.1}{{18.26}{997}{The orbifold source and its section lines}{section*.709}{}}
\newlabel{iv:k101:part:SS.1@cref}{{[subsection][26][18]18.26}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:part:strict-surfaces}{{18.26}{997}{The orbifold source and its section lines}{section*.709}{}}
\newlabel{iv:k101:part:strict-surfaces@cref}{{[subsection][26][18]18.26}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:SS.1}{{18.1431}{997}{The orbifold source and its section lines}{equation.18.1431}{}}
\newlabel{iv:k101:eq:SS.1@cref}{{[equation][1431][18]18.1431}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:SS.2}{{18.1432}{997}{The orbifold source and its section lines}{equation.18.1432}{}}
\newlabel{iv:k101:eq:SS.2@cref}{{[equation][1432][18]18.1432}{[1][997][]997}{}{}{}}
\newlabel{iv:k101:eq:SS.3}{{18.1433}{998}{The orbifold source and its section lines}{equation.18.1433}{}}
\newlabel{iv:k101:eq:SS.3@cref}{{[equation][1433][18]18.1433}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:SS.4}{{18.1434}{998}{The orbifold source and its section lines}{equation.18.1434}{}}
\newlabel{iv:k101:eq:SS.4@cref}{{[equation][1434][18]18.1434}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:SS.5}{{18.1435}{998}{The orbifold source and its section lines}{equation.18.1435}{}}
\newlabel{iv:k101:eq:SS.5@cref}{{[equation][1435][18]18.1435}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:part:SS.2}{{18.26}{998}{The common-refinement normal bundle}{section*.711}{}}
\newlabel{iv:k101:part:SS.2@cref}{{[subsection][26][18]18.26}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:FL.15}{{18.1436}{998}{The common-refinement normal bundle}{equation.18.1436}{}}
\newlabel{iv:k101:eq:FL.15@cref}{{[equation][1436][18]18.1436}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:SS.6}{{18.1436}{998}{The common-refinement normal bundle}{equation.18.1436}{}}
\newlabel{iv:k101:eq:SS.6@cref}{{[equation][1436][18]18.1436}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:FL.16}{{18.1437}{998}{The common-refinement normal bundle}{equation.18.1437}{}}
\newlabel{iv:k101:eq:FL.16@cref}{{[equation][1437][18]18.1437}{[1][998][]998}{}{}{}}
\newlabel{iv:k101:eq:FL.17}{{18.1438}{999}{The common-refinement normal bundle}{equation.18.1438}{}}
\newlabel{iv:k101:eq:FL.17@cref}{{[equation][1438][18]18.1438}{[1][998][]999}{}{}{}}
\newlabel{iv:k101:eq:SS.7}{{18.1438}{999}{The common-refinement normal bundle}{equation.18.1438}{}}
\newlabel{iv:k101:eq:SS.7@cref}{{[equation][1438][18]18.1438}{[1][998][]999}{}{}{}}
\newlabel{iv:k101:eq:FL.18}{{18.1439}{999}{The common-refinement normal bundle}{equation.18.1439}{}}
\newlabel{iv:k101:eq:FL.18@cref}{{[equation][1439][18]18.1439}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:eq:SS.8}{{18.1439}{999}{The common-refinement normal bundle}{equation.18.1439}{}}
\newlabel{iv:k101:eq:SS.8@cref}{{[equation][1439][18]18.1439}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:eq:SS.9}{{18.1440}{999}{The common-refinement normal bundle}{equation.18.1440}{}}
\newlabel{iv:k101:eq:SS.9@cref}{{[equation][1440][18]18.1440}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:part:SS.3}{{18.26}{999}{The exact strict surface resolution}{section*.713}{}}
\newlabel{iv:k101:part:SS.3@cref}{{[subsection][26][18]18.26}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:eq:SS.11}{{18.1441}{999}{The exact strict surface resolution}{equation.18.1441}{}}
\newlabel{iv:k101:eq:SS.11@cref}{{[equation][1441][18]18.1441}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:part:SS.4}{{18.26}{999}{Integral normal intersections and their boundary characters}{section*.715}{}}
\newlabel{iv:k101:part:SS.4@cref}{{[subsection][26][18]18.26}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:eq:SS.12}{{18.1442}{999}{Integral normal intersections and their boundary characters}{equation.18.1442}{}}
\newlabel{iv:k101:eq:SS.12@cref}{{[equation][1442][18]18.1442}{[1][999][]999}{}{}{}}
\newlabel{iv:k101:eq:FL.21}{{18.1443}{1000}{Integral normal intersections and their boundary characters}{equation.18.1443}{}}
\newlabel{iv:k101:eq:FL.21@cref}{{[equation][1443][18]18.1443}{[1][999][]1000}{}{}{}}
\newlabel{iv:k101:eq:SS.13}{{18.1443}{1000}{Integral normal intersections and their boundary characters}{equation.18.1443}{}}
\newlabel{iv:k101:eq:SS.13@cref}{{[equation][1443][18]18.1443}{[1][999][]1000}{}{}{}}
\newlabel{iv:k101:eq:SS.14}{{18.1444}{1000}{Integral normal intersections and their boundary characters}{equation.18.1444}{}}
\newlabel{iv:k101:eq:SS.14@cref}{{[equation][1444][18]18.1444}{[1][1000][]1000}{}{}{}}
\newlabel{iv:k101:part:SS.5}{{18.26}{1000}{The resulting strict-surface part of the boundary contribution}{section*.717}{}}
\newlabel{iv:k101:part:SS.5@cref}{{[subsection][26][18]18.26}{[1][1000][]1000}{}{}{}}
\newlabel{iv:k101:eq:SS.15}{{18.1445}{1000}{The resulting strict-surface part of the boundary contribution}{equation.18.1445}{}}
\newlabel{iv:k101:eq:SS.15@cref}{{[equation][1445][18]18.1445}{[1][1000][]1000}{}{}{}}
\newlabel{iv:k101:part:CS.1}{{18.26}{1001}{The other source graph chart and its genuine line}{section*.719}{}}
\newlabel{iv:k101:part:CS.1@cref}{{[subsection][26][18]18.26}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:eq:CS.1}{{18.1446}{1001}{The other source graph chart and its genuine line}{equation.18.1446}{}}
\newlabel{iv:k101:eq:CS.1@cref}{{[equation][1446][18]18.1446}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:eq:CS.2}{{18.1447}{1001}{The other source graph chart and its genuine line}{equation.18.1447}{}}
\newlabel{iv:k101:eq:CS.2@cref}{{[equation][1447][18]18.1447}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:eq:CS.3}{{18.1448}{1001}{The other source graph chart and its genuine line}{equation.18.1448}{}}
\newlabel{iv:k101:eq:CS.3@cref}{{[equation][1448][18]18.1448}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:eq:CS.4}{{18.1449}{1001}{The other source graph chart and its genuine line}{equation.18.1449}{}}
\newlabel{iv:k101:eq:CS.4@cref}{{[equation][1449][18]18.1449}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:eq:CS.5}{{18.1450}{1001}{The other source graph chart and its genuine line}{equation.18.1450}{}}
\newlabel{iv:k101:eq:CS.5@cref}{{[equation][1450][18]18.1450}{[1][1001][]1001}{}{}{}}
\newlabel{iv:k101:part:CS.2}{{18.26}{1002}{The finite source-base arrow and the selected value}{section*.721}{}}
\newlabel{iv:k101:part:CS.2@cref}{{[subsection][26][18]18.26}{[1][1001][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.6}{{18.1451}{1002}{The finite source-base arrow and the selected value}{equation.18.1451}{}}
\newlabel{iv:k101:eq:CS.6@cref}{{[equation][1451][18]18.1451}{[1][1001][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.7}{{18.1452}{1002}{The finite source-base arrow and the selected value}{equation.18.1452}{}}
\newlabel{iv:k101:eq:CS.7@cref}{{[equation][1452][18]18.1452}{[1][1002][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.8}{{18.1453}{1002}{The finite source-base arrow and the selected value}{equation.18.1453}{}}
\newlabel{iv:k101:eq:CS.8@cref}{{[equation][1453][18]18.1453}{[1][1002][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.9}{{18.1454}{1002}{The finite source-base arrow and the selected value}{equation.18.1454}{}}
\newlabel{iv:k101:eq:CS.9@cref}{{[equation][1454][18]18.1454}{[1][1002][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.10}{{18.1455}{1002}{The finite source-base arrow and the selected value}{equation.18.1455}{}}
\newlabel{iv:k101:eq:CS.10@cref}{{[equation][1455][18]18.1455}{[1][1002][]1002}{}{}{}}
\newlabel{iv:k101:eq:CS.10a}{{18.1456}{1002}{The finite source-base arrow and the selected value}{equation.18.1456}{}}
\newlabel{iv:k101:eq:CS.10a@cref}{{[equation][1456][18]18.1456}{[1][1002][]1002}{}{}{}}
\newlabel{iv:k101:part:CS.3}{{18.26}{1003}{The complete chart stars}{section*.723}{}}
\newlabel{iv:k101:part:CS.3@cref}{{[subsection][26][18]18.26}{[1][1002][]1003}{}{}{}}
\newlabel{iv:k101:part:compact-stars}{{18.26}{1003}{The complete chart stars}{section*.723}{}}
\newlabel{iv:k101:part:compact-stars@cref}{{[subsection][26][18]18.26}{[1][1002][]1003}{}{}{}}
\newlabel{iv:k101:eq:CS.11}{{18.1457}{1003}{The complete chart stars}{equation.18.1457}{}}
\newlabel{iv:k101:eq:CS.11@cref}{{[equation][1457][18]18.1457}{[1][1002][]1003}{}{}{}}
\newlabel{iv:k101:eq:CS.12}{{18.1458}{1003}{The complete chart stars}{equation.18.1458}{}}
\newlabel{iv:k101:eq:CS.12@cref}{{[equation][1458][18]18.1458}{[1][1003][]1003}{}{}{}}
\newlabel{iv:k101:eq:CS.13}{{18.1459}{1003}{The complete chart stars}{equation.18.1459}{}}
\newlabel{iv:k101:eq:CS.13@cref}{{[equation][1459][18]18.1459}{[1][1003][]1003}{}{}{}}
\newlabel{iv:k101:eq:CS.14}{{18.1460}{1003}{The complete chart stars}{equation.18.1460}{}}
\newlabel{iv:k101:eq:CS.14@cref}{{[equation][1460][18]18.1460}{[1][1003][]1003}{}{}{}}
\newlabel{iv:k101:part:CS.4}{{18.26}{1003}{Period orbits and the two source copies}{section*.725}{}}
\newlabel{iv:k101:part:CS.4@cref}{{[subsection][26][18]18.26}{[1][1003][]1003}{}{}{}}
\newlabel{iv:k101:eq:CS.15}{{18.1461}{1003}{Period orbits and the two source copies}{equation.18.1461}{}}
\newlabel{iv:k101:eq:CS.15@cref}{{[equation][1461][18]18.1461}{[1][1003][]1003}{}{}{}}
\newlabel{iv:k101:part:CS.5}{{18.26}{1004}{Normal intersections from the full coefficient maps}{section*.727}{}}
\newlabel{iv:k101:part:CS.5@cref}{{[subsection][26][18]18.26}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.16}{{18.1462}{1004}{Normal intersections from the full coefficient maps}{equation.18.1462}{}}
\newlabel{iv:k101:eq:CS.16@cref}{{[equation][1462][18]18.1462}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.17}{{18.1463}{1004}{Normal intersections from the full coefficient maps}{equation.18.1463}{}}
\newlabel{iv:k101:eq:CS.17@cref}{{[equation][1463][18]18.1463}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.18}{{18.1464}{1004}{Normal intersections from the full coefficient maps}{equation.18.1464}{}}
\newlabel{iv:k101:eq:CS.18@cref}{{[equation][1464][18]18.1464}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.19}{{18.1465}{1004}{Normal intersections from the full coefficient maps}{equation.18.1465}{}}
\newlabel{iv:k101:eq:CS.19@cref}{{[equation][1465][18]18.1465}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.20}{{18.1466}{1004}{Normal intersections from the full coefficient maps}{equation.18.1466}{}}
\newlabel{iv:k101:eq:CS.20@cref}{{[equation][1466][18]18.1466}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.21}{{18.1467}{1004}{Normal intersections from the full coefficient maps}{equation.18.1467}{}}
\newlabel{iv:k101:eq:CS.21@cref}{{[equation][1467][18]18.1467}{[1][1004][]1004}{}{}{}}
\newlabel{iv:k101:eq:CS.22}{{18.1468}{1004}{Normal intersections from the full coefficient maps}{equation.18.1468}{}}
\newlabel{iv:k101:eq:CS.22@cref}{{[equation][1468][18]18.1468}{[1][1004][]1004}{}{}{}}
\gdef \LT@xiii {\LT@entry 
    {1}{152.60812pt}\LT@entry 
    {1}{77.16054pt}\LT@entry 
    {1}{77.16054pt}\LT@entry 
    {1}{77.16054pt}\LT@entry 
    {1}{71.16054pt}}
\newlabel{iv:k101:eq:CS.24}{{18.1469}{1005}{Normal intersections from the full coefficient maps}{equation.18.1469}{}}
\newlabel{iv:k101:eq:CS.24@cref}{{[equation][1469][18]18.1469}{[1][1005][]1005}{}{}{}}
\newlabel{iv:k101:part:CS.6}{{18.26}{1005}{The twelve compact p-curves}{section*.729}{}}
\newlabel{iv:k101:part:CS.6@cref}{{[subsection][26][18]18.26}{[1][1005][]1005}{}{}{}}
\gdef \LT@xiv {\LT@entry 
    {1}{72.79492pt}\LT@entry 
    {1}{90.7487pt}\LT@entry 
    {1}{86.03387pt}\LT@entry 
    {3}{47.36667pt}}
\newlabel{iv:k101:part:CS.7}{{18.26}{1007}{The compact-star characteristic contributions}{section*.731}{}}
\newlabel{iv:k101:part:CS.7@cref}{{[subsection][26][18]18.26}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:CS.26}{{18.1470}{1007}{The compact-star characteristic contributions}{equation.18.1470}{}}
\newlabel{iv:k101:eq:CS.26@cref}{{[equation][1470][18]18.1470}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:part:MC.1}{{18.26}{1007}{The fixed surface and both blowdown maps}{section*.733}{}}
\newlabel{iv:k101:part:MC.1@cref}{{[subsection][26][18]18.26}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:part:moving-base}{{18.26}{1007}{The fixed surface and both blowdown maps}{section*.733}{}}
\newlabel{iv:k101:part:moving-base@cref}{{[subsection][26][18]18.26}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:MC.1}{{18.1471}{1007}{The fixed surface and both blowdown maps}{equation.18.1471}{}}
\newlabel{iv:k101:eq:MC.1@cref}{{[equation][1471][18]18.1471}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:MC.2}{{18.1472}{1007}{The fixed surface and both blowdown maps}{equation.18.1472}{}}
\newlabel{iv:k101:eq:MC.2@cref}{{[equation][1472][18]18.1472}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:MC.3}{{18.1473}{1007}{The fixed surface and both blowdown maps}{equation.18.1473}{}}
\newlabel{iv:k101:eq:MC.3@cref}{{[equation][1473][18]18.1473}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:MC.4}{{18.1474}{1007}{The fixed surface and both blowdown maps}{equation.18.1474}{}}
\newlabel{iv:k101:eq:MC.4@cref}{{[equation][1474][18]18.1474}{[1][1007][]1007}{}{}{}}
\newlabel{iv:k101:eq:MC.5}{{18.1475}{1008}{The fixed surface and both blowdown maps}{equation.18.1475}{}}
\newlabel{iv:k101:eq:MC.5@cref}{{[equation][1475][18]18.1475}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:eq:MC.6}{{18.1476}{1008}{The fixed surface and both blowdown maps}{equation.18.1476}{}}
\newlabel{iv:k101:eq:MC.6@cref}{{[equation][1476][18]18.1476}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:part:MC.2}{{18.26}{1008}{The point and tensor arrows on the entire normalization}{section*.735}{}}
\newlabel{iv:k101:part:MC.2@cref}{{[subsection][26][18]18.26}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:eq:MC.7}{{18.1477}{1008}{The point and tensor arrows on the entire normalization}{equation.18.1477}{}}
\newlabel{iv:k101:eq:MC.7@cref}{{[equation][1477][18]18.1477}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:eq:MC.8}{{18.1478}{1008}{The point and tensor arrows on the entire normalization}{equation.18.1478}{}}
\newlabel{iv:k101:eq:MC.8@cref}{{[equation][1478][18]18.1478}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:eq:MC.9}{{18.1479}{1008}{The point and tensor arrows on the entire normalization}{equation.18.1479}{}}
\newlabel{iv:k101:eq:MC.9@cref}{{[equation][1479][18]18.1479}{[1][1008][]1008}{}{}{}}
\newlabel{iv:k101:eq:MC.10}{{18.1480}{1009}{The point and tensor arrows on the entire normalization}{equation.18.1480}{}}
\newlabel{iv:k101:eq:MC.10@cref}{{[equation][1480][18]18.1480}{[1][1008][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.11}{{18.1481}{1009}{The point and tensor arrows on the entire normalization}{equation.18.1481}{}}
\newlabel{iv:k101:eq:MC.11@cref}{{[equation][1481][18]18.1481}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:part:MC.3}{{18.26}{1009}{The normal bundle and its determinant}{section*.737}{}}
\newlabel{iv:k101:part:MC.3@cref}{{[subsection][26][18]18.26}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.12}{{18.1482}{1009}{The normal bundle and its determinant}{equation.18.1482}{}}
\newlabel{iv:k101:eq:MC.12@cref}{{[equation][1482][18]18.1482}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.13}{{18.1483}{1009}{The normal bundle and its determinant}{equation.18.1483}{}}
\newlabel{iv:k101:eq:MC.13@cref}{{[equation][1483][18]18.1483}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.14}{{18.1484}{1009}{The normal bundle and its determinant}{equation.18.1484}{}}
\newlabel{iv:k101:eq:MC.14@cref}{{[equation][1484][18]18.1484}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.15}{{18.1485}{1009}{The normal bundle and its determinant}{equation.18.1485}{}}
\newlabel{iv:k101:eq:MC.15@cref}{{[equation][1485][18]18.1485}{[1][1009][]1009}{}{}{}}
\newlabel{iv:k101:eq:MC.16}{{18.1486}{1010}{The normal bundle and its determinant}{equation.18.1486}{}}
\newlabel{iv:k101:eq:MC.16@cref}{{[equation][1486][18]18.1486}{[1][1010][]1010}{}{}{}}
\newlabel{iv:k101:eq:MC.16a}{{18.1487}{1010}{The normal bundle and its determinant}{equation.18.1487}{}}
\newlabel{iv:k101:eq:MC.16a@cref}{{[equation][1487][18]18.1487}{[1][1010][]1010}{}{}{}}
\newlabel{iv:k101:part:MC.4}{{18.26}{1010}{The full reference cap and the integral gluing map}{section*.739}{}}
\newlabel{iv:k101:part:MC.4@cref}{{[subsection][26][18]18.26}{[1][1010][]1010}{}{}{}}
\newlabel{iv:k101:eq:MC.17}{{18.1488}{1010}{The full reference cap and the integral gluing map}{equation.18.1488}{}}
\newlabel{iv:k101:eq:MC.17@cref}{{[equation][1488][18]18.1488}{[1][1010][]1010}{}{}{}}
\newlabel{iv:k101:eq:MC.18}{{18.1489}{1011}{The full reference cap and the integral gluing map}{equation.18.1489}{}}
\newlabel{iv:k101:eq:MC.18@cref}{{[equation][1489][18]18.1489}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:eq:MC.19}{{18.1490}{1011}{The full reference cap and the integral gluing map}{equation.18.1490}{}}
\newlabel{iv:k101:eq:MC.19@cref}{{[equation][1490][18]18.1490}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:eq:MC.20}{{18.1491}{1011}{The full reference cap and the integral gluing map}{equation.18.1491}{}}
\newlabel{iv:k101:eq:MC.20@cref}{{[equation][1491][18]18.1491}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:eq:MC.21}{{18.1492}{1011}{The full reference cap and the integral gluing map}{equation.18.1492}{}}
\newlabel{iv:k101:eq:MC.21@cref}{{[equation][1492][18]18.1492}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:part:MC.5}{{18.26}{1011}{The tangent number and the normal-link expression}{section*.741}{}}
\newlabel{iv:k101:part:MC.5@cref}{{[subsection][26][18]18.26}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:eq:MC.22}{{18.1493}{1011}{The tangent number and the normal-link expression}{equation.18.1493}{}}
\newlabel{iv:k101:eq:MC.22@cref}{{[equation][1493][18]18.1493}{[1][1011][]1011}{}{}{}}
\newlabel{iv:k101:eq:MC.23}{{18.1494}{1012}{The tangent number and the normal-link expression}{equation.18.1494}{}}
\newlabel{iv:k101:eq:MC.23@cref}{{[equation][1494][18]18.1494}{[1][1011][]1012}{}{}{}}
\newlabel{iv:k101:eq:MC.24}{{18.1495}{1012}{The tangent number and the normal-link expression}{equation.18.1495}{}}
\newlabel{iv:k101:eq:MC.24@cref}{{[equation][1495][18]18.1495}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:part:MC2.1}{{18.26}{1012}{The Cox frame and its two charts}{section*.743}{}}
\newlabel{iv:k101:part:MC2.1@cref}{{[subsection][26][18]18.26}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:part:moving-cox}{{18.26}{1012}{The Cox frame and its two charts}{section*.743}{}}
\newlabel{iv:k101:part:moving-cox@cref}{{[subsection][26][18]18.26}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:eq:MC2.2}{{18.1496}{1012}{The Cox frame and its two charts}{equation.18.1496}{}}
\newlabel{iv:k101:eq:MC2.2@cref}{{[equation][1496][18]18.1496}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:eq:MC2.3}{{18.1497}{1012}{The Cox frame and its two charts}{equation.18.1497}{}}
\newlabel{iv:k101:eq:MC2.3@cref}{{[equation][1497][18]18.1497}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:eq:MC2.4}{{18.1498}{1012}{The Cox frame and its two charts}{equation.18.1498}{}}
\newlabel{iv:k101:eq:MC2.4@cref}{{[equation][1498][18]18.1498}{[1][1012][]1012}{}{}{}}
\newlabel{iv:k101:eq:MC2.5}{{18.1499}{1013}{The Cox frame and its two charts}{equation.18.1499}{}}
\newlabel{iv:k101:eq:MC2.5@cref}{{[equation][1499][18]18.1499}{[1][1012][]1013}{}{}{}}
\newlabel{iv:k101:eq:MC2.6}{{18.1500}{1013}{The Cox frame and its two charts}{equation.18.1500}{}}
\newlabel{iv:k101:eq:MC2.6@cref}{{[equation][1500][18]18.1500}{[1][1013][]1013}{}{}{}}
\newlabel{iv:k101:part:MC2.2}{{18.26}{1013}{The complete boundary arrow and the scalar phase}{section*.745}{}}
\newlabel{iv:k101:part:MC2.2@cref}{{[subsection][26][18]18.26}{[1][1013][]1013}{}{}{}}
\newlabel{iv:k101:eq:MC2.7}{{18.1501}{1013}{The complete boundary arrow and the scalar phase}{equation.18.1501}{}}
\newlabel{iv:k101:eq:MC2.7@cref}{{[equation][1501][18]18.1501}{[1][1013][]1013}{}{}{}}
\newlabel{iv:k101:eq:MC2.8}{{18.1502}{1013}{The complete boundary arrow and the scalar phase}{equation.18.1502}{}}
\newlabel{iv:k101:eq:MC2.8@cref}{{[equation][1502][18]18.1502}{[1][1013][]1013}{}{}{}}
\newlabel{iv:k101:eq:MC2.9}{{18.1503}{1013}{The complete boundary arrow and the scalar phase}{equation.18.1503}{}}
\newlabel{iv:k101:eq:MC2.9@cref}{{[equation][1503][18]18.1503}{[1][1013][]1013}{}{}{}}
\newlabel{iv:k101:eq:MC2.10}{{18.1504}{1014}{The complete boundary arrow and the scalar phase}{equation.18.1504}{}}
\newlabel{iv:k101:eq:MC2.10@cref}{{[equation][1504][18]18.1504}{[1][1013][]1014}{}{}{}}
\newlabel{iv:k101:eq:MC2.11}{{18.1505}{1014}{The complete boundary arrow and the scalar phase}{equation.18.1505}{}}
\newlabel{iv:k101:eq:MC2.11@cref}{{[equation][1505][18]18.1505}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:eq:MC2.12}{{18.1506}{1014}{The complete boundary arrow and the scalar phase}{equation.18.1506}{}}
\newlabel{iv:k101:eq:MC2.12@cref}{{[equation][1506][18]18.1506}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:eq:MC2.13}{{18.1507}{1014}{The complete boundary arrow and the scalar phase}{equation.18.1507}{}}
\newlabel{iv:k101:eq:MC2.13@cref}{{[equation][1507][18]18.1507}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:part:MC2.3}{{18.26}{1014}{The reference cap replacement as a bundle bordism}{section*.747}{}}
\newlabel{iv:k101:part:MC2.3@cref}{{[subsection][26][18]18.26}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:part:moving-cap}{{18.26}{1014}{The reference cap replacement as a bundle bordism}{section*.747}{}}
\newlabel{iv:k101:part:moving-cap@cref}{{[subsection][26][18]18.26}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:eq:MC2.14}{{18.1508}{1014}{The reference cap replacement as a bundle bordism}{equation.18.1508}{}}
\newlabel{iv:k101:eq:MC2.14@cref}{{[equation][1508][18]18.1508}{[1][1014][]1014}{}{}{}}
\newlabel{iv:k101:eq:MC2.14a}{{18.1509}{1015}{The reference cap replacement as a bundle bordism}{equation.18.1509}{}}
\newlabel{iv:k101:eq:MC2.14a@cref}{{[equation][1509][18]18.1509}{[1][1014][]1015}{}{}{}}
\newlabel{iv:k101:eq:MC2.15}{{18.1510}{1015}{The reference cap replacement as a bundle bordism}{equation.18.1510}{}}
\newlabel{iv:k101:eq:MC2.15@cref}{{[equation][1510][18]18.1510}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:part:MC2.4}{{18.26}{1015}{Directed coefficient degree and the complete value}{section*.749}{}}
\newlabel{iv:k101:part:MC2.4@cref}{{[subsection][26][18]18.26}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:eq:MC2.16}{{18.1511}{1015}{Directed coefficient degree and the complete value}{equation.18.1511}{}}
\newlabel{iv:k101:eq:MC2.16@cref}{{[equation][1511][18]18.1511}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:eq:MC2.1}{{18.1512}{1015}{Directed coefficient degree and the complete value}{equation.18.1512}{}}
\newlabel{iv:k101:eq:MC2.1@cref}{{[equation][1512][18]18.1512}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:eq:MC2.17}{{18.1512}{1015}{Directed coefficient degree and the complete value}{equation.18.1512}{}}
\newlabel{iv:k101:eq:MC2.17@cref}{{[equation][1512][18]18.1512}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:part:FP.2}{{18.26}{1015}{The four strict source surfaces and the finite points}{section*.751}{}}
\newlabel{iv:k101:part:FP.2@cref}{{[subsection][26][18]18.26}{[1][1015][]1015}{}{}{}}
\newlabel{iv:k101:eq:FP.4}{{18.1513}{1016}{The four strict source surfaces and the finite points}{equation.18.1513}{}}
\newlabel{iv:k101:eq:FP.4@cref}{{[equation][1513][18]18.1513}{[1][1015][]1016}{}{}{}}
\newlabel{iv:k101:eq:FP.5}{{18.1514}{1016}{The four strict source surfaces and the finite points}{equation.18.1514}{}}
\newlabel{iv:k101:eq:FP.5@cref}{{[equation][1514][18]18.1514}{[1][1016][]1016}{}{}{}}
\newlabel{iv:k101:part:FP.3}{{18.26}{1016}{The compact O/T component pairs}{section*.753}{}}
\newlabel{iv:k101:part:FP.3@cref}{{[subsection][26][18]18.26}{[1][1016][]1016}{}{}{}}
\newlabel{iv:k101:eq:FP.6}{{18.1515}{1016}{The compact O/T component pairs}{equation.18.1515}{}}
\newlabel{iv:k101:eq:FP.6@cref}{{[equation][1515][18]18.1515}{[1][1016][]1016}{}{}{}}
\newlabel{iv:k101:eq:FP.7}{{18.1516}{1016}{The compact O/T component pairs}{equation.18.1516}{}}
\newlabel{iv:k101:eq:FP.7@cref}{{[equation][1516][18]18.1516}{[1][1016][]1016}{}{}{}}
\newlabel{iv:k101:part:FP.4}{{18.26}{1017}{The moving bundle and the complete fixed-inner identity}{section*.755}{}}
\newlabel{iv:k101:part:FP.4@cref}{{[subsection][26][18]18.26}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:eq:FP.8}{{18.1517}{1017}{The moving bundle and the complete fixed-inner identity}{equation.18.1517}{}}
\newlabel{iv:k101:eq:FP.8@cref}{{[equation][1517][18]18.1517}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:eq:FP.9}{{18.1518}{1017}{The moving bundle and the complete fixed-inner identity}{equation.18.1518}{}}
\newlabel{iv:k101:eq:FP.9@cref}{{[equation][1518][18]18.1518}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:part:OT.2}{{18.26}{1017}{The original cap and the complete finite face gluing}{section*.757}{}}
\newlabel{iv:k101:part:OT.2@cref}{{[subsection][26][18]18.26}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:part:outer}{{18.26}{1017}{The original cap and the complete finite face gluing}{section*.757}{}}
\newlabel{iv:k101:part:outer@cref}{{[subsection][26][18]18.26}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:eq:OT.7}{{18.1519}{1017}{The original cap and the complete finite face gluing}{equation.18.1519}{}}
\newlabel{iv:k101:eq:OT.7@cref}{{[equation][1519][18]18.1519}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:eq:OT.8}{{18.1520}{1017}{The original cap and the complete finite face gluing}{equation.18.1520}{}}
\newlabel{iv:k101:eq:OT.8@cref}{{[equation][1520][18]18.1520}{[1][1017][]1017}{}{}{}}
\newlabel{iv:k101:eq:OT.9}{{18.1521}{1017}{The original cap and the complete finite face gluing}{equation.18.1521}{}}
\newlabel{iv:k101:eq:OT.9@cref}{{[equation][1521][18]18.1521}{[1][1017][]1017}{}{}{}}
\gdef \LT@xv {\LT@entry 
    {1}{227.62206pt}\LT@entry 
    {1}{227.62206pt}}
\newlabel{iv:k101:eq:OT.9a}{{18.1522}{1018}{The original cap and the complete finite face gluing}{equation.18.1522}{}}
\newlabel{iv:k101:eq:OT.9a@cref}{{[equation][1522][18]18.1522}{[1][1018][]1018}{}{}{}}
\newlabel{iv:k101:eq:OT.10}{{18.1523}{1018}{The original cap and the complete finite face gluing}{equation.18.1523}{}}
\newlabel{iv:k101:eq:OT.10@cref}{{[equation][1523][18]18.1523}{[1][1018][]1018}{}{}{}}
\newlabel{iv:k101:part:OT.3}{{18.26}{1019}{The selected tube and the physical reference cap}{section*.759}{}}
\newlabel{iv:k101:part:OT.3@cref}{{[subsection][26][18]18.26}{[1][1019][]1019}{}{}{}}
\newlabel{iv:k101:eq:OT.11}{{18.1524}{1019}{The selected tube and the physical reference cap}{equation.18.1524}{}}
\newlabel{iv:k101:eq:OT.11@cref}{{[equation][1524][18]18.1524}{[1][1019][]1019}{}{}{}}
\newlabel{iv:k101:eq:OT.12}{{18.1525}{1019}{The selected tube and the physical reference cap}{equation.18.1525}{}}
\newlabel{iv:k101:eq:OT.12@cref}{{[equation][1525][18]18.1525}{[1][1019][]1019}{}{}{}}
\newlabel{iv:k101:eq:OT.13}{{18.1526}{1019}{The selected tube and the physical reference cap}{equation.18.1526}{}}
\newlabel{iv:k101:eq:OT.13@cref}{{[equation][1526][18]18.1526}{[1][1019][]1019}{}{}{}}
\newlabel{iv:k101:proof:orbit-MV}{{18.26}{1020}{The selected tube and the physical reference cap}{section*.760}{}}
\newlabel{iv:k101:proof:orbit-MV@cref}{{[subsection][26][18]18.26}{[1][1020][]1020}{}{}{}}
\newlabel{iv:k101:part:OT.4}{{18.26}{1020}{Weighted Stokes with the physical line}{section*.762}{}}
\newlabel{iv:k101:part:OT.4@cref}{{[subsection][26][18]18.26}{[1][1020][]1020}{}{}{}}
\newlabel{iv:k101:eq:OT.14}{{18.1527}{1020}{Weighted Stokes with the physical line}{equation.18.1527}{}}
\newlabel{iv:k101:eq:OT.14@cref}{{[equation][1527][18]18.1527}{[1][1020][]1020}{}{}{}}
\newlabel{iv:k101:eq:OT.15}{{18.1528}{1020}{Weighted Stokes with the physical line}{equation.18.1528}{}}
\newlabel{iv:k101:eq:OT.15@cref}{{[equation][1528][18]18.1528}{[1][1020][]1020}{}{}{}}
\gdef \LT@xvi {\LT@entry 
    {1}{123.60245pt}\LT@entry 
    {1}{168.80107pt}\LT@entry 
    {1}{162.80107pt}}
\newlabel{iv:k101:eq:OT.16}{{18.1529}{1021}{Weighted Stokes with the physical line}{equation.18.1529}{}}
\newlabel{iv:k101:eq:OT.16@cref}{{[equation][1529][18]18.1529}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:part:OT.5}{{18.26}{1021}{Both boundary orientations and the endpoint inverse}{section*.764}{}}
\newlabel{iv:k101:part:OT.5@cref}{{[subsection][26][18]18.26}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:part:jin-transfer}{{18.26}{1021}{Both boundary orientations and the endpoint inverse}{section*.764}{}}
\newlabel{iv:k101:part:jin-transfer@cref}{{[subsection][26][18]18.26}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:eq:OT.17}{{18.1530}{1021}{Both boundary orientations and the endpoint inverse}{equation.18.1530}{}}
\newlabel{iv:k101:eq:OT.17@cref}{{[equation][1530][18]18.1530}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:eq:OT.18}{{18.1531}{1021}{Both boundary orientations and the endpoint inverse}{equation.18.1531}{}}
\newlabel{iv:k101:eq:OT.18@cref}{{[equation][1531][18]18.1531}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:eq:OT.19}{{18.1532}{1021}{Both boundary orientations and the endpoint inverse}{equation.18.1532}{}}
\newlabel{iv:k101:eq:OT.19@cref}{{[equation][1532][18]18.1532}{[1][1021][]1021}{}{}{}}
\newlabel{iv:k101:eq:OT.20}{{18.1533}{1021}{Both boundary orientations and the endpoint inverse}{equation.18.1533}{}}
\newlabel{iv:k101:eq:OT.20@cref}{{[equation][1533][18]18.1533}{[1][1021][]1021}{}{}{}}
\newlabel{iv:sec:selected-infinity-all-fans}{{18.27}{1022}{Selected-infinity returns on all lattice-basis fans}{subsection.18.27}{}}
\newlabel{iv:sec:selected-infinity-all-fans@cref}{{[subsection][27][18]18.27}{[1][1022][]1022}{}{}{}}
\newlabel{night:P3K.102}{{18.27}{1022}{Selected-infinity returns on all lattice-basis fans}{theorem.18.27}{}}
\newlabel{night:P3K.102@cref}{{[theorem][27][18]18.27}{[1][1022][]1022}{}{}{}}
\newlabel{iv:k102:eq:return}{{18.1534}{1022}{Selected-infinity returns on all lattice-basis fans}{equation.18.1534}{}}
\newlabel{iv:k102:eq:return@cref}{{[equation][1534][18]18.1534}{[1][1022][]1022}{}{}{}}
\newlabel{iv:k102:part:source}{{18.27}{1022}{The source and its period coefficients}{section*.766}{}}
\newlabel{iv:k102:part:source@cref}{{[subsection][27][18]18.27}{[1][1022][]1022}{}{}{}}
\newlabel{iv:k102:eq:IF.1}{{18.1535}{1022}{The source and its period coefficients}{equation.18.1535}{}}
\newlabel{iv:k102:eq:IF.1@cref}{{[equation][1535][18]18.1535}{[1][1022][]1022}{}{}{}}
\newlabel{iv:k102:eq:IF.2}{{18.1536}{1022}{The source and its period coefficients}{equation.18.1536}{}}
\newlabel{iv:k102:eq:IF.2@cref}{{[equation][1536][18]18.1536}{[1][1022][]1022}{}{}{}}
\newlabel{iv:k102:eq:IF.3}{{18.1537}{1023}{The source and its period coefficients}{equation.18.1537}{}}
\newlabel{iv:k102:eq:IF.3@cref}{{[equation][1537][18]18.1537}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:eq:IF.4}{{18.1538}{1023}{The source and its period coefficients}{equation.18.1538}{}}
\newlabel{iv:k102:eq:IF.4@cref}{{[equation][1538][18]18.1538}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:eq:IF.5}{{18.1539}{1023}{The source and its period coefficients}{equation.18.1539}{}}
\newlabel{iv:k102:eq:IF.5@cref}{{[equation][1539][18]18.1539}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:eq:IF.6}{{18.1540}{1023}{The source and its period coefficients}{equation.18.1540}{}}
\newlabel{iv:k102:eq:IF.6@cref}{{[equation][1540][18]18.1540}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:part:cap}{{18.27}{1023}{The finite cap and its reference}{section*.768}{}}
\newlabel{iv:k102:part:cap@cref}{{[subsection][27][18]18.27}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:eq:IF.7}{{18.1541}{1023}{The finite cap and its reference}{equation.18.1541}{}}
\newlabel{iv:k102:eq:IF.7@cref}{{[equation][1541][18]18.1541}{[1][1023][]1023}{}{}{}}
\newlabel{iv:k102:part:vertical-source}{{18.27}{1024}{Vertical source and Cartier maps}{section*.770}{}}
\newlabel{iv:k102:part:vertical-source@cref}{{[subsection][27][18]18.27}{[1][1023][]1024}{}{}{}}
\newlabel{iv:k102:eq:IF.8}{{18.1542}{1024}{Vertical source and Cartier maps}{equation.18.1542}{}}
\newlabel{iv:k102:eq:IF.8@cref}{{[equation][1542][18]18.1542}{[1][1023][]1024}{}{}{}}
\newlabel{iv:k102:part:line}{{18.27}{1024}{The relative line and its integral boundary gauge}{section*.772}{}}
\newlabel{iv:k102:part:line@cref}{{[subsection][27][18]18.27}{[1][1024][]1024}{}{}{}}
\newlabel{iv:k102:eq:IF.9}{{18.1543}{1024}{The relative line and its integral boundary gauge}{equation.18.1543}{}}
\newlabel{iv:k102:eq:IF.9@cref}{{[equation][1543][18]18.1543}{[1][1024][]1024}{}{}{}}
\newlabel{iv:k102:eq:IF.10}{{18.1544}{1024}{The relative line and its integral boundary gauge}{equation.18.1544}{}}
\newlabel{iv:k102:eq:IF.10@cref}{{[equation][1544][18]18.1544}{[1][1024][]1024}{}{}{}}
\newlabel{iv:k102:eq:IF.11}{{18.1545}{1025}{The relative line and its integral boundary gauge}{equation.18.1545}{}}
\newlabel{iv:k102:eq:IF.11@cref}{{[equation][1545][18]18.1545}{[1][1024][]1025}{}{}{}}
\newlabel{iv:k102:eq:IF.12}{{18.1546}{1025}{The relative line and its integral boundary gauge}{equation.18.1546}{}}
\newlabel{iv:k102:eq:IF.12@cref}{{[equation][1546][18]18.1546}{[1][1025][]1025}{}{}{}}
\newlabel{iv:k102:eq:IF.13}{{18.1547}{1025}{The relative line and its integral boundary gauge}{equation.18.1547}{}}
\newlabel{iv:k102:eq:IF.13@cref}{{[equation][1547][18]18.1547}{[1][1025][]1025}{}{}{}}
\newlabel{iv:k102:part:tangent}{{18.27}{1025}{The tangent comparison on the whole collar}{section*.774}{}}
\newlabel{iv:k102:part:tangent@cref}{{[subsection][27][18]18.27}{[1][1025][]1025}{}{}{}}
\newlabel{iv:k102:eq:IF.14a}{{18.1548}{1026}{The tangent comparison on the whole collar}{equation.18.1548}{}}
\newlabel{iv:k102:eq:IF.14a@cref}{{[equation][1548][18]18.1548}{[1][1026][]1026}{}{}{}}
\newlabel{iv:k102:eq:IF.14}{{18.1549}{1026}{The tangent comparison on the whole collar}{equation.18.1549}{}}
\newlabel{iv:k102:eq:IF.14@cref}{{[equation][1549][18]18.1549}{[1][1026][]1026}{}{}{}}
\newlabel{iv:k102:part:vertical-pair}{{18.27}{1026}{The Euler cube and reflected endpoint}{section*.776}{}}
\newlabel{iv:k102:part:vertical-pair@cref}{{[subsection][27][18]18.27}{[1][1026][]1026}{}{}{}}
\newlabel{iv:k102:eq:IF.15}{{18.1550}{1026}{The Euler cube and reflected endpoint}{equation.18.1550}{}}
\newlabel{iv:k102:eq:IF.15@cref}{{[equation][1550][18]18.1550}{[1][1026][]1026}{}{}{}}
\newlabel{iv:k102:eq:IF.16}{{18.1551}{1026}{The Euler cube and reflected endpoint}{equation.18.1551}{}}
\newlabel{iv:k102:eq:IF.16@cref}{{[equation][1551][18]18.1551}{[1][1026][]1026}{}{}{}}
\newlabel{iv:k102:eq:IF.17}{{18.1552}{1027}{The Euler cube and reflected endpoint}{equation.18.1552}{}}
\newlabel{iv:k102:eq:IF.17@cref}{{[equation][1552][18]18.1552}{[1][1027][]1027}{}{}{}}
\newlabel{iv:k102:eq:IF.18}{{18.1553}{1027}{The Euler cube and reflected endpoint}{equation.18.1553}{}}
\newlabel{iv:k102:eq:IF.18@cref}{{[equation][1553][18]18.1553}{[1][1027][]1027}{}{}{}}
\newlabel{iv:k102:eq:IF.19}{{18.1554}{1027}{The Euler cube and reflected endpoint}{equation.18.1554}{}}
\newlabel{iv:k102:eq:IF.19@cref}{{[equation][1554][18]18.1554}{[1][1027][]1027}{}{}{}}
\newlabel{iv:k102:eq:IF.20a}{{18.1555}{1027}{The Euler cube and reflected endpoint}{equation.18.1555}{}}
\newlabel{iv:k102:eq:IF.20a@cref}{{[equation][1555][18]18.1555}{[1][1027][]1027}{}{}{}}
\newlabel{iv:k102:eq:IF.20}{{18.1556}{1028}{The Euler cube and reflected endpoint}{equation.18.1556}{}}
\newlabel{iv:k102:eq:IF.20@cref}{{[equation][1556][18]18.1556}{[1][1028][]1028}{}{}{}}
\newlabel{iv:k102:part:products}{{18.27}{1028}{Ordinary products and the parameter double}{section*.778}{}}
\newlabel{iv:k102:part:products@cref}{{[subsection][27][18]18.27}{[1][1028][]1028}{}{}{}}
\newlabel{iv:k102:eq:IF.21}{{18.1557}{1028}{Ordinary products and the parameter double}{equation.18.1557}{}}
\newlabel{iv:k102:eq:IF.21@cref}{{[equation][1557][18]18.1557}{[1][1028][]1028}{}{}{}}
\newlabel{iv:k102:eq:IF.22}{{18.1558}{1029}{Ordinary products and the parameter double}{equation.18.1558}{}}
\newlabel{iv:k102:eq:IF.22@cref}{{[equation][1558][18]18.1558}{[1][1028][]1029}{}{}{}}
\newlabel{iv:k102:eq:IF.23}{{18.1559}{1029}{Ordinary products and the parameter double}{equation.18.1559}{}}
\newlabel{iv:k102:eq:IF.23@cref}{{[equation][1559][18]18.1559}{[1][1029][]1029}{}{}{}}
\newlabel{iv:k102:eq:IF.24}{{18.1560}{1029}{Ordinary products and the parameter double}{equation.18.1560}{}}
\newlabel{iv:k102:eq:IF.24@cref}{{[equation][1560][18]18.1560}{[1][1029][]1029}{}{}{}}
\newlabel{iv:k102:eq:IF.25}{{18.1561}{1029}{Ordinary products and the parameter double}{equation.18.1561}{}}
\newlabel{iv:k102:eq:IF.25@cref}{{[equation][1561][18]18.1561}{[1][1029][]1029}{}{}{}}
\newlabel{iv:k102:eq:IF.26}{{18.1562}{1029}{Ordinary products and the parameter double}{equation.18.1562}{}}
\newlabel{iv:k102:eq:IF.26@cref}{{[equation][1562][18]18.1562}{[1][1029][]1029}{}{}{}}
\newlabel{iv:k102:part:prisms}{{18.27}{1030}{The complete circle and derivative prisms}{section*.780}{}}
\newlabel{iv:k102:part:prisms@cref}{{[subsection][27][18]18.27}{[1][1030][]1030}{}{}{}}
\newlabel{iv:k102:eq:IF.27}{{18.1563}{1030}{The complete circle and derivative prisms}{equation.18.1563}{}}
\newlabel{iv:k102:eq:IF.27@cref}{{[equation][1563][18]18.1563}{[1][1030][]1030}{}{}{}}
\newlabel{iv:k102:eq:IF.28}{{18.1564}{1030}{The complete circle and derivative prisms}{equation.18.1564}{}}
\newlabel{iv:k102:eq:IF.28@cref}{{[equation][1564][18]18.1564}{[1][1030][]1030}{}{}{}}
\newlabel{iv:k102:eq:IF.29}{{18.1565}{1030}{The complete circle and derivative prisms}{equation.18.1565}{}}
\newlabel{iv:k102:eq:IF.29@cref}{{[equation][1565][18]18.1565}{[1][1030][]1030}{}{}{}}
\newlabel{iv:k102:eq:IF.30}{{18.1566}{1031}{The complete circle and derivative prisms}{equation.18.1566}{}}
\newlabel{iv:k102:eq:IF.30@cref}{{[equation][1566][18]18.1566}{[1][1031][]1031}{}{}{}}
\newlabel{iv:k102:eq:IF.31}{{18.1567}{1031}{The complete circle and derivative prisms}{equation.18.1567}{}}
\newlabel{iv:k102:eq:IF.31@cref}{{[equation][1567][18]18.1567}{[1][1031][]1031}{}{}{}}
\newlabel{iv:k102:part:fan-identity}{{18.27}{1031}{Identical fans and the finite directed word}{section*.782}{}}
\newlabel{iv:k102:part:fan-identity@cref}{{[subsection][27][18]18.27}{[1][1031][]1031}{}{}{}}
\newlabel{iv:k102:eq:IF.32}{{18.1568}{1031}{Identical fans and the finite directed word}{equation.18.1568}{}}
\newlabel{iv:k102:eq:IF.32@cref}{{[equation][1568][18]18.1568}{[1][1031][]1031}{}{}{}}
\newlabel{iv:k102:eq:IF.33}{{18.1569}{1031}{Identical fans and the finite directed word}{equation.18.1569}{}}
\newlabel{iv:k102:eq:IF.33@cref}{{[equation][1569][18]18.1569}{[1][1031][]1031}{}{}{}}
\newlabel{iv:k102:part:cox}{{18.27}{1032}{The source and Cox maps for a word step}{section*.784}{}}
\newlabel{iv:k102:part:cox@cref}{{[subsection][27][18]18.27}{[1][1031][]1032}{}{}{}}
\newlabel{iv:k102:eq:IF.34}{{18.1570}{1032}{The source and Cox maps for a word step}{equation.18.1570}{}}
\newlabel{iv:k102:eq:IF.34@cref}{{[equation][1570][18]18.1570}{[1][1031][]1032}{}{}{}}
\newlabel{iv:k102:eq:IF.35}{{18.1571}{1032}{The source and Cox maps for a word step}{equation.18.1571}{}}
\newlabel{iv:k102:eq:IF.35@cref}{{[equation][1571][18]18.1571}{[1][1032][]1032}{}{}{}}
\newlabel{iv:k102:eq:IF.36}{{18.1572}{1032}{The source and Cox maps for a word step}{equation.18.1572}{}}
\newlabel{iv:k102:eq:IF.36@cref}{{[equation][1572][18]18.1572}{[1][1032][]1032}{}{}{}}
\newlabel{iv:k102:eq:IF.37}{{18.1573}{1032}{The source and Cox maps for a word step}{equation.18.1573}{}}
\newlabel{iv:k102:eq:IF.37@cref}{{[equation][1573][18]18.1573}{[1][1032][]1032}{}{}{}}
\newlabel{iv:k102:part:target}{{18.27}{1034}{Selected reset and complete target solution}{section*.786}{}}
\newlabel{iv:k102:part:target@cref}{{[subsection][27][18]18.27}{[1][1034][]1034}{}{}{}}
\newlabel{iv:k102:eq:IF.38}{{18.1574}{1034}{Selected reset and complete target solution}{equation.18.1574}{}}
\newlabel{iv:k102:eq:IF.38@cref}{{[equation][1574][18]18.1574}{[1][1034][]1034}{}{}{}}
\newlabel{iv:k102:eq:IF.39}{{18.1575}{1034}{Selected reset and complete target solution}{equation.18.1575}{}}
\newlabel{iv:k102:eq:IF.39@cref}{{[equation][1575][18]18.1575}{[1][1034][]1034}{}{}{}}
\newlabel{iv:k102:eq:IF.40}{{18.1576}{1034}{Selected reset and complete target solution}{equation.18.1576}{}}
\newlabel{iv:k102:eq:IF.40@cref}{{[equation][1576][18]18.1576}{[1][1034][]1034}{}{}{}}
\newlabel{iv:k102:part:affine}{{18.27}{1034}{The affine comparison and the exact image}{section*.788}{}}
\newlabel{iv:k102:part:affine@cref}{{[subsection][27][18]18.27}{[1][1034][]1034}{}{}{}}
\gdef \LT@xvii {\LT@entry 
    {1}{46.08325pt}\LT@entry 
    {2}{51.73494pt}\LT@entry 
    {2}{48.74991pt}\LT@entry 
    {1}{87.08304pt}}
\newlabel{iv:k102:eq:IF.41}{{18.1577}{1035}{The affine comparison and the exact image}{equation.18.1577}{}}
\newlabel{iv:k102:eq:IF.41@cref}{{[equation][1577][18]18.1577}{[1][1034][]1035}{}{}{}}
\newlabel{iv:k102:eq:IF.42}{{18.1578}{1035}{The affine comparison and the exact image}{equation.18.1578}{}}
\newlabel{iv:k102:eq:IF.42@cref}{{[equation][1578][18]18.1578}{[1][1034][]1035}{}{}{}}
\newlabel{iv:k102:eq:IF.43}{{18.1579}{1035}{The affine comparison and the exact image}{equation.18.1579}{}}
\newlabel{iv:k102:eq:IF.43@cref}{{[equation][1579][18]18.1579}{[1][1035][]1035}{}{}{}}
\newlabel{iv:k102:eq:IF.44}{{18.1580}{1035}{The affine comparison and the exact image}{equation.18.1580}{}}
\newlabel{iv:k102:eq:IF.44@cref}{{[equation][1580][18]18.1580}{[1][1035][]1035}{}{}{}}
\newlabel{iv:k102:eq:IF.45}{{18.1581}{1035}{The affine comparison and the exact image}{equation.18.1581}{}}
\newlabel{iv:k102:eq:IF.45@cref}{{[equation][1581][18]18.1581}{[1][1035][]1035}{}{}{}}
\newlabel{iv:k102:eq:IF.46}{{18.1582}{1035}{The affine comparison and the exact image}{equation.18.1582}{}}
\newlabel{iv:k102:eq:IF.46@cref}{{[equation][1582][18]18.1582}{[1][1035][]1035}{}{}{}}
\newlabel{iv:sec:order-three-reduced-caps-remainder}{{18.28}{1036}{Order-three returns with reduced caps}{subsection.18.28}{}}
\newlabel{iv:sec:order-three-reduced-caps-remainder@cref}{{[subsection][28][18]18.28}{[1][1036][]1036}{}{}{}}
\newlabel{night:P3K.103}{{18.28}{1036}{Order-three returns for reduced caps}{theorem.18.28}{}}
\newlabel{night:P3K.103@cref}{{[theorem][28][18]18.28}{[1][1036][]1036}{}{}{}}
\newlabel{iv:proof:K103:source}{{{{\textup  {(1)}}}}{1037}{Order-three returns with reduced caps}{Item.1075}{}}
\newlabel{iv:proof:K103:source@cref}{{[enumi][1][]{{\textup  {(1)}}}}{[1][1036][]1037}{}{}{}}
\newlabel{iv:k103:eq:OC.2}{{18.1583}{1037}{Order-three returns with reduced caps}{equation.18.1583}{}}
\newlabel{iv:k103:eq:OC.2@cref}{{[equation][1583][18]18.1583}{[1][1036][]1037}{}{}{}}
\newlabel{iv:k103:eq:OC.3}{{18.1584}{1037}{Order-three returns with reduced caps}{equation.18.1584}{}}
\newlabel{iv:k103:eq:OC.3@cref}{{[equation][1584][18]18.1584}{[1][1037][]1037}{}{}{}}
\newlabel{iv:k103:eq:OC.4}{{18.1585}{1037}{Order-three returns with reduced caps}{equation.18.1585}{}}
\newlabel{iv:k103:eq:OC.4@cref}{{[equation][1585][18]18.1585}{[1][1037][]1037}{}{}{}}
\newlabel{iv:k103:eq:OC.5}{{18.1586}{1038}{Order-three returns with reduced caps}{equation.18.1586}{}}
\newlabel{iv:k103:eq:OC.5@cref}{{[equation][1586][18]18.1586}{[1][1038][]1038}{}{}{}}
\newlabel{iv:k103:eq:OC.6}{{18.1587}{1038}{Order-three returns with reduced caps}{equation.18.1587}{}}
\newlabel{iv:k103:eq:OC.6@cref}{{[equation][1587][18]18.1587}{[1][1038][]1038}{}{}{}}
\newlabel{iv:k103:eq:OC.7}{{18.1588}{1038}{Order-three returns with reduced caps}{equation.18.1588}{}}
\newlabel{iv:k103:eq:OC.7@cref}{{[equation][1588][18]18.1588}{[1][1038][]1038}{}{}{}}
\newlabel{iv:proof:K103:cartier}{{{{\textup  {(2)}}}}{1038}{Order-three returns with reduced caps}{Item.1076}{}}
\newlabel{iv:proof:K103:cartier@cref}{{[enumi][2][]{{\textup  {(2)}}}}{[1][1038][]1038}{}{}{}}
\newlabel{iv:k103:eq:OC.8}{{18.1589}{1038}{Order-three returns with reduced caps}{equation.18.1589}{}}
\newlabel{iv:k103:eq:OC.8@cref}{{[equation][1589][18]18.1589}{[1][1038][]1038}{}{}{}}
\newlabel{iv:k103:eq:OC.9}{{18.1590}{1038}{Order-three returns with reduced caps}{equation.18.1590}{}}
\newlabel{iv:k103:eq:OC.9@cref}{{[equation][1590][18]18.1590}{[1][1038][]1038}{}{}{}}
\newlabel{iv:k103:eq:OC.9a}{{18.1591}{1039}{Order-three returns with reduced caps}{equation.18.1591}{}}
\newlabel{iv:k103:eq:OC.9a@cref}{{[equation][1591][18]18.1591}{[1][1038][]1039}{}{}{}}
\newlabel{iv:k103:eq:OC.10}{{18.1592}{1039}{Order-three returns with reduced caps}{equation.18.1592}{}}
\newlabel{iv:k103:eq:OC.10@cref}{{[equation][1592][18]18.1592}{[1][1039][]1039}{}{}{}}
\newlabel{iv:k103:eq:OC.11}{{18.1593}{1040}{Order-three returns with reduced caps}{equation.18.1593}{}}
\newlabel{iv:k103:eq:OC.11@cref}{{[equation][1593][18]18.1593}{[1][1039][]1040}{}{}{}}
\newlabel{iv:proof:K103:miller}{{{{\textup  {(3)}}}}{1040}{Order-three returns with reduced caps}{Item.1077}{}}
\newlabel{iv:proof:K103:miller@cref}{{[enumi][3][]{{\textup  {(3)}}}}{[1][1040][]1040}{}{}{}}
\newlabel{iv:k103:eq:OC.12}{{18.1594}{1041}{Order-three returns with reduced caps}{equation.18.1594}{}}
\newlabel{iv:k103:eq:OC.12@cref}{{[equation][1594][18]18.1594}{[1][1040][]1041}{}{}{}}
\newlabel{iv:k103:eq:OC.13}{{18.1595}{1041}{Order-three returns with reduced caps}{equation.18.1595}{}}
\newlabel{iv:k103:eq:OC.13@cref}{{[equation][1595][18]18.1595}{[1][1041][]1041}{}{}{}}
\newlabel{iv:proof:K103:norm}{{{{\textup  {(4)}}}}{1041}{Order-three returns with reduced caps}{Item.1078}{}}
\newlabel{iv:proof:K103:norm@cref}{{[enumi][4][]{{\textup  {(4)}}}}{[1][1041][]1041}{}{}{}}
\newlabel{iv:k103:eq:OC.14}{{18.1596}{1041}{Order-three returns with reduced caps}{equation.18.1596}{}}
\newlabel{iv:k103:eq:OC.14@cref}{{[equation][1596][18]18.1596}{[1][1041][]1041}{}{}{}}
\newlabel{iv:k103:eq:OC.15}{{18.1597}{1041}{Order-three returns with reduced caps}{equation.18.1597}{}}
\newlabel{iv:k103:eq:OC.15@cref}{{[equation][1597][18]18.1597}{[1][1041][]1041}{}{}{}}
\newlabel{iv:k103:eq:OC.16}{{18.1598}{1042}{Order-three returns with reduced caps}{equation.18.1598}{}}
\newlabel{iv:k103:eq:OC.16@cref}{{[equation][1598][18]18.1598}{[1][1042][]1042}{}{}{}}
\newlabel{iv:proof:K103:annulus}{{{{\textup  {(5)}}}}{1042}{Order-three returns with reduced caps}{Item.1079}{}}
\newlabel{iv:proof:K103:annulus@cref}{{[enumi][5][]{{\textup  {(5)}}}}{[1][1042][]1042}{}{}{}}
\newlabel{iv:k103:eq:OC.17}{{18.1599}{1043}{Order-three returns with reduced caps}{equation.18.1599}{}}
\newlabel{iv:k103:eq:OC.17@cref}{{[equation][1599][18]18.1599}{[1][1043][]1043}{}{}{}}
\newlabel{iv:k103:eq:OC.18}{{18.1600}{1043}{Order-three returns with reduced caps}{equation.18.1600}{}}
\newlabel{iv:k103:eq:OC.18@cref}{{[equation][1600][18]18.1600}{[1][1043][]1043}{}{}{}}
\newlabel{iv:k103:eq:OC.19}{{18.1601}{1044}{Order-three returns with reduced caps}{equation.18.1601}{}}
\newlabel{iv:k103:eq:OC.19@cref}{{[equation][1601][18]18.1601}{[1][1044][]1044}{}{}{}}
\newlabel{iv:proof:K103:product}{{{{\textup  {(6)}}}}{1044}{Order-three returns with reduced caps}{Item.1080}{}}
\newlabel{iv:proof:K103:product@cref}{{[enumi][6][]{{\textup  {(6)}}}}{[1][1044][]1044}{}{}{}}
\newlabel{iv:proof:K103:spheres}{{{{\textup  {(7)}}}}{1045}{Order-three returns with reduced caps}{Item.1081}{}}
\newlabel{iv:proof:K103:spheres@cref}{{[enumi][7][]{{\textup  {(7)}}}}{[1][1045][]1045}{}{}{}}
\newlabel{iv:proof:K103:comparison}{{{{\textup  {(8)}}}}{1046}{Order-three returns with reduced caps}{Item.1082}{}}
\newlabel{iv:proof:K103:comparison@cref}{{[enumi][8][]{{\textup  {(8)}}}}{[1][1046][]1046}{}{}{}}
\newlabel{iv:k103:eq:OC.20}{{18.1602}{1047}{Order-three returns with reduced caps}{equation.18.1602}{}}
\newlabel{iv:k103:eq:OC.20@cref}{{[equation][1602][18]18.1602}{[1][1047][]1047}{}{}{}}
\newlabel{iv:proof:K103:fans}{{{{\textup  {(9)}}}}{1047}{Order-three returns with reduced caps}{Item.1083}{}}
\newlabel{iv:proof:K103:fans@cref}{{[enumi][9][]{{\textup  {(9)}}}}{[1][1047][]1047}{}{}{}}
\newlabel{iv:k103:eq:OC.21}{{18.1603}{1048}{Order-three returns with reduced caps}{equation.18.1603}{}}
\newlabel{iv:k103:eq:OC.21@cref}{{[equation][1603][18]18.1603}{[1][1048][]1048}{}{}{}}
\newlabel{iv:sec:k104-remainder}{{18.29}{1048}{Selected-infinity returns with reduced caps}{subsection.18.29}{}}
\newlabel{iv:sec:k104-remainder@cref}{{[subsection][29][18]18.29}{[1][1048][]1048}{}{}{}}
\newlabel{night:P3K.104}{{18.29}{1048}{Selected-infinity returns with reduced caps}{theorem.18.29}{}}
\newlabel{night:P3K.104@cref}{{[theorem][29][18]18.29}{[1][1048][]1048}{}{}{}}
\newlabel{iv:k104:eq:SN.2}{{18.1604}{1048}{Selected-infinity returns with reduced caps}{equation.18.1604}{}}
\newlabel{iv:k104:eq:SN.2@cref}{{[equation][1604][18]18.1604}{[1][1048][]1048}{}{}{}}
\newlabel{iv:k104:eq:source}{{18.1604}{1048}{Selected-infinity returns with reduced caps}{equation.18.1604}{}}
\newlabel{iv:k104:eq:source@cref}{{[equation][1604][18]18.1604}{[1][1048][]1048}{}{}{}}
\newlabel{iv:k104:part:source}{{18.29}{1049}{The source, reduced root and translation charts}{section*.790}{}}
\newlabel{iv:k104:part:source@cref}{{[subsection][29][18]18.29}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.1}{{18.1605}{1049}{The source, reduced root and translation charts}{equation.18.1605}{}}
\newlabel{iv:k104:eq:HC.1@cref}{{[equation][1605][18]18.1605}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:SN.1}{{18.1606}{1049}{The source, reduced root and translation charts}{equation.18.1606}{}}
\newlabel{iv:k104:eq:SN.1@cref}{{[equation][1606][18]18.1606}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.2}{{18.1606}{1049}{The source, reduced root and translation charts}{equation.18.1606}{}}
\newlabel{iv:k104:eq:HC.2@cref}{{[equation][1606][18]18.1606}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:SN.3}{{18.1607}{1049}{The source, reduced root and translation charts}{equation.18.1607}{}}
\newlabel{iv:k104:eq:SN.3@cref}{{[equation][1607][18]18.1607}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.3}{{18.1607}{1049}{The source, reduced root and translation charts}{equation.18.1607}{}}
\newlabel{iv:k104:eq:HC.3@cref}{{[equation][1607][18]18.1607}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:SN.4}{{18.1608}{1049}{The source, reduced root and translation charts}{equation.18.1608}{}}
\newlabel{iv:k104:eq:SN.4@cref}{{[equation][1608][18]18.1608}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.4}{{18.1608}{1049}{The source, reduced root and translation charts}{equation.18.1608}{}}
\newlabel{iv:k104:eq:HC.4@cref}{{[equation][1608][18]18.1608}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:root-overlaps}{{18.1609}{1049}{The source, reduced root and translation charts}{equation.18.1609}{}}
\newlabel{iv:k104:eq:root-overlaps@cref}{{[equation][1609][18]18.1609}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.5}{{18.1610}{1049}{The source, reduced root and translation charts}{equation.18.1610}{}}
\newlabel{iv:k104:eq:HC.5@cref}{{[equation][1610][18]18.1610}{[1][1049][]1049}{}{}{}}
\newlabel{iv:k104:eq:HC.6}{{18.1611}{1050}{The source, reduced root and translation charts}{equation.18.1611}{}}
\newlabel{iv:k104:eq:HC.6@cref}{{[equation][1611][18]18.1611}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:HC.7}{{18.1612}{1050}{The source, reduced root and translation charts}{equation.18.1612}{}}
\newlabel{iv:k104:eq:HC.7@cref}{{[equation][1612][18]18.1612}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:HC.8}{{18.1613}{1050}{The source, reduced root and translation charts}{equation.18.1613}{}}
\newlabel{iv:k104:eq:HC.8@cref}{{[equation][1613][18]18.1613}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:HC.9}{{18.1614}{1050}{The source, reduced root and translation charts}{equation.18.1614}{}}
\newlabel{iv:k104:eq:HC.9@cref}{{[equation][1614][18]18.1614}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:part:cartier}{{18.29}{1050}{The point-Cartier graph and complete norm lift}{section*.792}{}}
\newlabel{iv:k104:part:cartier@cref}{{[subsection][29][18]18.29}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:SN.5}{{18.1615}{1050}{The point-Cartier graph and complete norm lift}{equation.18.1615}{}}
\newlabel{iv:k104:eq:SN.5@cref}{{[equation][1615][18]18.1615}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:HC.10}{{18.1615}{1050}{The point-Cartier graph and complete norm lift}{equation.18.1615}{}}
\newlabel{iv:k104:eq:HC.10@cref}{{[equation][1615][18]18.1615}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:cartier-cones}{{18.1616}{1050}{The point-Cartier graph and complete norm lift}{equation.18.1616}{}}
\newlabel{iv:k104:eq:cartier-cones@cref}{{[equation][1616][18]18.1616}{[1][1050][]1050}{}{}{}}
\newlabel{iv:k104:eq:SN.6}{{18.1617}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1617}{}}
\newlabel{iv:k104:eq:SN.6@cref}{{[equation][1617][18]18.1617}{[1][1050][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.11}{{18.1617}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1617}{}}
\newlabel{iv:k104:eq:HC.11@cref}{{[equation][1617][18]18.1617}{[1][1050][]1051}{}{}{}}
\newlabel{iv:k104:eq:SN.7}{{18.1618}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1618}{}}
\newlabel{iv:k104:eq:SN.7@cref}{{[equation][1618][18]18.1618}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.12}{{18.1618}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1618}{}}
\newlabel{iv:k104:eq:HC.12@cref}{{[equation][1618][18]18.1618}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:SN.8}{{18.1619}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1619}{}}
\newlabel{iv:k104:eq:SN.8@cref}{{[equation][1619][18]18.1619}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.13}{{18.1619}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1619}{}}
\newlabel{iv:k104:eq:HC.13@cref}{{[equation][1619][18]18.1619}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:SN.9}{{18.1620}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1620}{}}
\newlabel{iv:k104:eq:SN.9@cref}{{[equation][1620][18]18.1620}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.14}{{18.1620}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1620}{}}
\newlabel{iv:k104:eq:HC.14@cref}{{[equation][1620][18]18.1620}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:SN.10}{{18.1621}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1621}{}}
\newlabel{iv:k104:eq:SN.10@cref}{{[equation][1621][18]18.1621}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.15}{{18.1621}{1051}{The point-Cartier graph and complete norm lift}{equation.18.1621}{}}
\newlabel{iv:k104:eq:HC.15@cref}{{[equation][1621][18]18.1621}{[1][1051][]1051}{}{}{}}
\newlabel{iv:k104:eq:HC.16}{{18.1622}{1052}{The point-Cartier graph and complete norm lift}{equation.18.1622}{}}
\newlabel{iv:k104:eq:HC.16@cref}{{[equation][1622][18]18.1622}{[1][1051][]1052}{}{}{}}
\newlabel{iv:k104:eq:norm-inverses}{{18.1623}{1052}{The point-Cartier graph and complete norm lift}{equation.18.1623}{}}
\newlabel{iv:k104:eq:norm-inverses@cref}{{[equation][1623][18]18.1623}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.11}{{18.1624}{1052}{The point-Cartier graph and complete norm lift}{equation.18.1624}{}}
\newlabel{iv:k104:eq:SN.11@cref}{{[equation][1624][18]18.1624}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:part:annulus}{{18.29}{1052}{The annular cochain and its inverse}{section*.794}{}}
\newlabel{iv:k104:part:annulus@cref}{{[subsection][29][18]18.29}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:root-line}{{18.1625}{1052}{The annular cochain and its inverse}{equation.18.1625}{}}
\newlabel{iv:k104:eq:root-line@cref}{{[equation][1625][18]18.1625}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.12}{{18.1626}{1052}{The annular cochain and its inverse}{equation.18.1626}{}}
\newlabel{iv:k104:eq:SN.12@cref}{{[equation][1626][18]18.1626}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:annular-coordinates}{{18.1626}{1052}{The annular cochain and its inverse}{equation.18.1626}{}}
\newlabel{iv:k104:eq:annular-coordinates@cref}{{[equation][1626][18]18.1626}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.13}{{18.1627}{1052}{The annular cochain and its inverse}{equation.18.1627}{}}
\newlabel{iv:k104:eq:SN.13@cref}{{[equation][1627][18]18.1627}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:HC.17}{{18.1627}{1052}{The annular cochain and its inverse}{equation.18.1627}{}}
\newlabel{iv:k104:eq:HC.17@cref}{{[equation][1627][18]18.1627}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.14}{{18.1628}{1052}{The annular cochain and its inverse}{equation.18.1628}{}}
\newlabel{iv:k104:eq:SN.14@cref}{{[equation][1628][18]18.1628}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:HC.18}{{18.1628}{1052}{The annular cochain and its inverse}{equation.18.1628}{}}
\newlabel{iv:k104:eq:HC.18@cref}{{[equation][1628][18]18.1628}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.15}{{18.1629}{1052}{The annular cochain and its inverse}{equation.18.1629}{}}
\newlabel{iv:k104:eq:SN.15@cref}{{[equation][1629][18]18.1629}{[1][1052][]1052}{}{}{}}
\newlabel{iv:k104:eq:SN.16}{{18.1630}{1053}{The annular cochain and its inverse}{equation.18.1630}{}}
\newlabel{iv:k104:eq:SN.16@cref}{{[equation][1630][18]18.1630}{[1][1052][]1053}{}{}{}}
\newlabel{iv:k104:eq:HC.19}{{18.1630}{1053}{The annular cochain and its inverse}{equation.18.1630}{}}
\newlabel{iv:k104:eq:HC.19@cref}{{[equation][1630][18]18.1630}{[1][1052][]1053}{}{}{}}
\newlabel{iv:k104:eq:annular-inverse}{{18.1631}{1053}{The annular cochain and its inverse}{equation.18.1631}{}}
\newlabel{iv:k104:eq:annular-inverse@cref}{{[equation][1631][18]18.1631}{[1][1052][]1053}{}{}{}}
\newlabel{iv:k104:part:closing}{{18.29}{1053}{The complementary graph and both endpoint words}{section*.796}{}}
\newlabel{iv:k104:part:closing@cref}{{[subsection][29][18]18.29}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:SN.17}{{18.1632}{1053}{The complementary graph and both endpoint words}{equation.18.1632}{}}
\newlabel{iv:k104:eq:SN.17@cref}{{[equation][1632][18]18.1632}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:SN.18}{{18.1632}{1053}{The complementary graph and both endpoint words}{equation.18.1632}{}}
\newlabel{iv:k104:eq:SN.18@cref}{{[equation][1632][18]18.1632}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:HC.20}{{18.1632}{1053}{The complementary graph and both endpoint words}{equation.18.1632}{}}
\newlabel{iv:k104:eq:HC.20@cref}{{[equation][1632][18]18.1632}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:SN.19}{{18.1633}{1053}{The complementary graph and both endpoint words}{equation.18.1633}{}}
\newlabel{iv:k104:eq:SN.19@cref}{{[equation][1633][18]18.1633}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:SN.20}{{18.1634}{1053}{The complementary graph and both endpoint words}{equation.18.1634}{}}
\newlabel{iv:k104:eq:SN.20@cref}{{[equation][1634][18]18.1634}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:HC.21}{{18.1634}{1053}{The complementary graph and both endpoint words}{equation.18.1634}{}}
\newlabel{iv:k104:eq:HC.21@cref}{{[equation][1634][18]18.1634}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:native-root}{{18.1635}{1053}{The complementary graph and both endpoint words}{equation.18.1635}{}}
\newlabel{iv:k104:eq:native-root@cref}{{[equation][1635][18]18.1635}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:HC.22}{{18.1636}{1053}{The complementary graph and both endpoint words}{equation.18.1636}{}}
\newlabel{iv:k104:eq:HC.22@cref}{{[equation][1636][18]18.1636}{[1][1053][]1053}{}{}{}}
\newlabel{iv:k104:eq:endpoint-square}{{18.1637}{1054}{The complementary graph and both endpoint words}{equation.18.1637}{}}
\newlabel{iv:k104:eq:endpoint-square@cref}{{[equation][1637][18]18.1637}{[1][1053][]1054}{}{}{}}
\newlabel{iv:k104:eq:root-cover}{{18.1638}{1054}{The complementary graph and both endpoint words}{equation.18.1638}{}}
\newlabel{iv:k104:eq:root-cover@cref}{{[equation][1638][18]18.1638}{[1][1054][]1054}{}{}{}}
\newlabel{iv:k104:eq:HC.23}{{18.1639}{1054}{The complementary graph and both endpoint words}{equation.18.1639}{}}
\newlabel{iv:k104:eq:HC.23@cref}{{[equation][1639][18]18.1639}{[1][1054][]1054}{}{}{}}
\newlabel{iv:k104:eq:HC.24}{{18.1640}{1054}{The complementary graph and both endpoint words}{equation.18.1640}{}}
\newlabel{iv:k104:eq:HC.24@cref}{{[equation][1640][18]18.1640}{[1][1054][]1054}{}{}{}}
\newlabel{iv:k104:part:product}{{18.29}{1054}{The relative cap product and the two characteristic integrals}{section*.798}{}}
\newlabel{iv:k104:part:product@cref}{{[subsection][29][18]18.29}{[1][1054][]1054}{}{}{}}
\newlabel{iv:k104:eq:primitive-group}{{18.1641}{1054}{The relative cap product and the two characteristic integrals}{equation.18.1641}{}}
\newlabel{iv:k104:eq:primitive-group@cref}{{[equation][1641][18]18.1641}{[1][1054][]1054}{}{}{}}
\newlabel{iv:k104:eq:SN.21}{{18.1642}{1055}{The relative cap product and the two characteristic integrals}{equation.18.1642}{}}
\newlabel{iv:k104:eq:SN.21@cref}{{[equation][1642][18]18.1642}{[1][1054][]1055}{}{}{}}
\newlabel{iv:k104:eq:HC.25}{{18.1642}{1055}{The relative cap product and the two characteristic integrals}{equation.18.1642}{}}
\newlabel{iv:k104:eq:HC.25@cref}{{[equation][1642][18]18.1642}{[1][1054][]1055}{}{}{}}
\newlabel{iv:k104:eq:SN.22}{{18.1643}{1055}{The relative cap product and the two characteristic integrals}{equation.18.1643}{}}
\newlabel{iv:k104:eq:SN.22@cref}{{[equation][1643][18]18.1643}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:eq:HC.26}{{18.1643}{1055}{The relative cap product and the two characteristic integrals}{equation.18.1643}{}}
\newlabel{iv:k104:eq:HC.26@cref}{{[equation][1643][18]18.1643}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:part:meridians}{{18.29}{1055}{The signed meridians and the marked sphere reference}{section*.800}{}}
\newlabel{iv:k104:part:meridians@cref}{{[subsection][29][18]18.29}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:eq:SN.24}{{18.1644}{1055}{The signed meridians and the marked sphere reference}{equation.18.1644}{}}
\newlabel{iv:k104:eq:SN.24@cref}{{[equation][1644][18]18.1644}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:eq:SN.24a}{{18.1644}{1055}{The signed meridians and the marked sphere reference}{equation.18.1644}{}}
\newlabel{iv:k104:eq:SN.24a@cref}{{[equation][1644][18]18.1644}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:eq:HC.27}{{18.1644}{1055}{The signed meridians and the marked sphere reference}{equation.18.1644}{}}
\newlabel{iv:k104:eq:HC.27@cref}{{[equation][1644][18]18.1644}{[1][1055][]1055}{}{}{}}
\newlabel{iv:k104:eq:reference-coordinate}{{18.1645}{1056}{The signed meridians and the marked sphere reference}{equation.18.1645}{}}
\newlabel{iv:k104:eq:reference-coordinate@cref}{{[equation][1645][18]18.1645}{[1][1056][]1056}{}{}{}}
\newlabel{iv:k104:eq:reference-arc}{{18.1646}{1056}{The signed meridians and the marked sphere reference}{equation.18.1646}{}}
\newlabel{iv:k104:eq:reference-arc@cref}{{[equation][1646][18]18.1646}{[1][1056][]1056}{}{}{}}
\newlabel{iv:k104:eq:fan-blowup}{{18.1647}{1056}{The signed meridians and the marked sphere reference}{equation.18.1647}{}}
\newlabel{iv:k104:eq:fan-blowup@cref}{{[equation][1647][18]18.1647}{[1][1056][]1056}{}{}{}}
\newlabel{iv:k104:part:orbit}{{18.29}{1056}{The Hopf orbit, the conifold cap and physical transfer}{section*.802}{}}
\newlabel{iv:k104:part:orbit@cref}{{[subsection][29][18]18.29}{[1][1056][]1056}{}{}{}}
\newlabel{iv:k104:eq:normal-overlap}{{18.1648}{1056}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1648}{}}
\newlabel{iv:k104:eq:normal-overlap@cref}{{[equation][1648][18]18.1648}{[1][1056][]1056}{}{}{}}
\newlabel{iv:k104:eq:SN.24b}{{18.1649}{1057}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1649}{}}
\newlabel{iv:k104:eq:SN.24b@cref}{{[equation][1649][18]18.1649}{[1][1057][]1057}{}{}{}}
\newlabel{iv:k104:eq:SN.24c}{{18.1650}{1057}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1650}{}}
\newlabel{iv:k104:eq:SN.24c@cref}{{[equation][1650][18]18.1650}{[1][1057][]1057}{}{}{}}
\newlabel{iv:k104:eq:SN.24d}{{18.1651}{1057}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1651}{}}
\newlabel{iv:k104:eq:SN.24d@cref}{{[equation][1651][18]18.1651}{[1][1057][]1057}{}{}{}}
\newlabel{iv:k104:eq:physical-pieces}{{18.1652}{1058}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1652}{}}
\newlabel{iv:k104:eq:physical-pieces@cref}{{[equation][1652][18]18.1652}{[1][1058][]1058}{}{}{}}
\newlabel{iv:k104:eq:parameter-transfer}{{18.1653}{1058}{The Hopf orbit, the conifold cap and physical transfer}{equation.18.1653}{}}
\newlabel{iv:k104:eq:parameter-transfer@cref}{{[equation][1653][18]18.1653}{[1][1058][]1058}{}{}{}}
\newlabel{iv:k104:part:normal}{{18.29}{1058}{The full normal coefficient and the initial pair}{section*.804}{}}
\newlabel{iv:k104:part:normal@cref}{{[subsection][29][18]18.29}{[1][1058][]1058}{}{}{}}
\newlabel{iv:k104:eq:normal-frames}{{18.1654}{1058}{The full normal coefficient and the initial pair}{equation.18.1654}{}}
\newlabel{iv:k104:eq:normal-frames@cref}{{[equation][1654][18]18.1654}{[1][1058][]1058}{}{}{}}
\newlabel{iv:k104:eq:normal-full}{{18.1655}{1059}{The full normal coefficient and the initial pair}{equation.18.1655}{}}
\newlabel{iv:k104:eq:normal-full@cref}{{[equation][1655][18]18.1655}{[1][1059][]1059}{}{}{}}
\newlabel{iv:k104:eq:normal-factors}{{18.1656}{1059}{The full normal coefficient and the initial pair}{equation.18.1656}{}}
\newlabel{iv:k104:eq:normal-factors@cref}{{[equation][1656][18]18.1656}{[1][1059][]1059}{}{}{}}
\newlabel{iv:k104:eq:SN.23}{{18.1657}{1059}{The full normal coefficient and the initial pair}{equation.18.1657}{}}
\newlabel{iv:k104:eq:SN.23@cref}{{[equation][1657][18]18.1657}{[1][1059][]1059}{}{}{}}
\newlabel{iv:k104:eq:normal-ball}{{18.1658}{1059}{The full normal coefficient and the initial pair}{equation.18.1658}{}}
\newlabel{iv:k104:eq:normal-ball@cref}{{[equation][1658][18]18.1658}{[1][1059][]1059}{}{}{}}
\newlabel{iv:k104:eq:normal-reflection}{{18.1659}{1059}{The full normal coefficient and the initial pair}{equation.18.1659}{}}
\newlabel{iv:k104:eq:normal-reflection@cref}{{[equation][1659][18]18.1659}{[1][1059][]1059}{}{}{}}
\newlabel{iv:k104:eq:SN.25}{{18.1660}{1060}{The full normal coefficient and the initial pair}{equation.18.1660}{}}
\newlabel{iv:k104:eq:SN.25@cref}{{[equation][1660][18]18.1660}{[1][1059][]1060}{}{}{}}
\newlabel{iv:k104:eq:HC.28}{{18.1660}{1060}{The full normal coefficient and the initial pair}{equation.18.1660}{}}
\newlabel{iv:k104:eq:HC.28@cref}{{[equation][1660][18]18.1660}{[1][1059][]1060}{}{}{}}
\newlabel{iv:k104:part:vertical}{{18.29}{1060}{Vertical fans and their reflected endpoints}{section*.806}{}}
\newlabel{iv:k104:part:vertical@cref}{{[subsection][29][18]18.29}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:ordinary-periods}{{18.1661}{1060}{Vertical fans and their reflected endpoints}{equation.18.1661}{}}
\newlabel{iv:k104:eq:ordinary-periods@cref}{{[equation][1661][18]18.1661}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:ordinary-source}{{18.1662}{1060}{Vertical fans and their reflected endpoints}{equation.18.1662}{}}
\newlabel{iv:k104:eq:ordinary-source@cref}{{[equation][1662][18]18.1662}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:vertical-source}{{18.1663}{1060}{Vertical fans and their reflected endpoints}{equation.18.1663}{}}
\newlabel{iv:k104:eq:vertical-source@cref}{{[equation][1663][18]18.1663}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:normal-polar}{{18.1664}{1060}{Vertical fans and their reflected endpoints}{equation.18.1664}{}}
\newlabel{iv:k104:eq:normal-polar@cref}{{[equation][1664][18]18.1664}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:vertical-cap}{{18.1665}{1060}{Vertical fans and their reflected endpoints}{equation.18.1665}{}}
\newlabel{iv:k104:eq:vertical-cap@cref}{{[equation][1665][18]18.1665}{[1][1060][]1060}{}{}{}}
\newlabel{iv:k104:eq:vertical-reflection}{{18.1666}{1061}{Vertical fans and their reflected endpoints}{equation.18.1666}{}}
\newlabel{iv:k104:eq:vertical-reflection@cref}{{[equation][1666][18]18.1666}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:SN.26}{{18.1667}{1061}{Vertical fans and their reflected endpoints}{equation.18.1667}{}}
\newlabel{iv:k104:eq:SN.26@cref}{{[equation][1667][18]18.1667}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:HC.29}{{18.1667}{1061}{Vertical fans and their reflected endpoints}{equation.18.1667}{}}
\newlabel{iv:k104:eq:HC.29@cref}{{[equation][1667][18]18.1667}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:part:fans}{{18.29}{1061}{Every lattice basis and the full directed fan maps}{section*.808}{}}
\newlabel{iv:k104:part:fans@cref}{{[subsection][29][18]18.29}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:fan-characters}{{18.1668}{1061}{Every lattice basis and the full directed fan maps}{equation.18.1668}{}}
\newlabel{iv:k104:eq:fan-characters@cref}{{[equation][1668][18]18.1668}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:fan-units}{{18.1669}{1061}{Every lattice basis and the full directed fan maps}{equation.18.1669}{}}
\newlabel{iv:k104:eq:fan-units@cref}{{[equation][1669][18]18.1669}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:fan-generators}{{18.1670}{1061}{Every lattice basis and the full directed fan maps}{equation.18.1670}{}}
\newlabel{iv:k104:eq:fan-generators@cref}{{[equation][1670][18]18.1670}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:fan-coefficients}{{18.1671}{1061}{Every lattice basis and the full directed fan maps}{equation.18.1671}{}}
\newlabel{iv:k104:eq:fan-coefficients@cref}{{[equation][1671][18]18.1671}{[1][1061][]1061}{}{}{}}
\newlabel{iv:k104:eq:fan-rulings}{{18.1672}{1062}{Every lattice basis and the full directed fan maps}{equation.18.1672}{}}
\newlabel{iv:k104:eq:fan-rulings@cref}{{[equation][1672][18]18.1672}{[1][1061][]1062}{}{}{}}
\newlabel{iv:k104:eq:fan-native-units}{{18.1673}{1062}{Every lattice basis and the full directed fan maps}{equation.18.1673}{}}
\newlabel{iv:k104:eq:fan-native-units@cref}{{[equation][1673][18]18.1673}{[1][1062][]1062}{}{}{}}
\newlabel{iv:k104:eq:fan-ruling-square}{{18.1674}{1062}{Every lattice basis and the full directed fan maps}{equation.18.1674}{}}
\newlabel{iv:k104:eq:fan-ruling-square@cref}{{[equation][1674][18]18.1674}{[1][1062][]1062}{}{}{}}
\newlabel{iv:k104:eq:fan-link}{{18.1675}{1063}{Every lattice basis and the full directed fan maps}{equation.18.1675}{}}
\newlabel{iv:k104:eq:fan-link@cref}{{[equation][1675][18]18.1675}{[1][1062][]1063}{}{}{}}
\newlabel{iv:k104:eq:fan-action}{{18.1676}{1063}{Every lattice basis and the full directed fan maps}{equation.18.1676}{}}
\newlabel{iv:k104:eq:fan-action@cref}{{[equation][1676][18]18.1676}{[1][1063][]1063}{}{}{}}
\newlabel{iv:k104:eq:fan-cap}{{18.1677}{1063}{Every lattice basis and the full directed fan maps}{equation.18.1677}{}}
\newlabel{iv:k104:eq:fan-cap@cref}{{[equation][1677][18]18.1677}{[1][1063][]1063}{}{}{}}
\newlabel{iv:k104:eq:SN.27}{{18.1678}{1064}{Every lattice basis and the full directed fan maps}{equation.18.1678}{}}
\newlabel{iv:k104:eq:SN.27@cref}{{[equation][1678][18]18.1678}{[1][1064][]1064}{}{}{}}
\newlabel{iv:k104:eq:HC.30}{{18.1678}{1064}{Every lattice basis and the full directed fan maps}{equation.18.1678}{}}
\newlabel{iv:k104:eq:HC.30@cref}{{[equation][1678][18]18.1678}{[1][1064][]1064}{}{}{}}
\newlabel{iv:sec:k105-remainder}{{18.30}{1064}{Selected-infinity returns with good caps}{subsection.18.30}{}}
\newlabel{iv:sec:k105-remainder@cref}{{[subsection][30][18]18.30}{[1][1064][]1064}{}{}{}}
\newlabel{night:P3K.105}{{18.30}{1064}{Selected-infinity returns with good caps}{theorem.18.30}{}}
\newlabel{night:P3K.105@cref}{{[theorem][30][18]18.30}{[1][1064][]1064}{}{}{}}
\newlabel{iv:k105:part:ordinary}{{18.30}{1065}{The ordinary source and point line}{section*.810}{}}
\newlabel{iv:k105:part:ordinary@cref}{{[subsection][30][18]18.30}{[1][1065][]1065}{}{}{}}
\newlabel{iv:k105:eq:MB.1}{{18.1679}{1065}{The ordinary source and point line}{equation.18.1679}{}}
\newlabel{iv:k105:eq:MB.1@cref}{{[equation][1679][18]18.1679}{[1][1065][]1065}{}{}{}}
\newlabel{iv:k105:eq:MB.2}{{18.1680}{1065}{The ordinary source and point line}{equation.18.1680}{}}
\newlabel{iv:k105:eq:MB.2@cref}{{[equation][1680][18]18.1680}{[1][1065][]1065}{}{}{}}
\newlabel{iv:k105:eq:MB.3}{{18.1681}{1065}{The ordinary source and point line}{equation.18.1681}{}}
\newlabel{iv:k105:eq:MB.3@cref}{{[equation][1681][18]18.1681}{[1][1065][]1065}{}{}{}}
\newlabel{iv:k105:eq:MB.4}{{18.1682}{1065}{The ordinary source and point line}{equation.18.1682}{}}
\newlabel{iv:k105:eq:MB.4@cref}{{[equation][1682][18]18.1682}{[1][1065][]1065}{}{}{}}
\newlabel{iv:k105:eq:MB.5}{{18.1683}{1066}{The ordinary source and point line}{equation.18.1683}{}}
\newlabel{iv:k105:eq:MB.5@cref}{{[equation][1683][18]18.1683}{[1][1065][]1066}{}{}{}}
\newlabel{iv:k105:part:graph}{{18.30}{1066}{The three-step section graph}{section*.812}{}}
\newlabel{iv:k105:part:graph@cref}{{[subsection][30][18]18.30}{[1][1066][]1066}{}{}{}}
\newlabel{iv:k105:eq:MB.6}{{18.1684}{1067}{The three-step section graph}{equation.18.1684}{}}
\newlabel{iv:k105:eq:MB.6@cref}{{[equation][1684][18]18.1684}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:eq:MB.7}{{18.1685}{1067}{The three-step section graph}{equation.18.1685}{}}
\newlabel{iv:k105:eq:MB.7@cref}{{[equation][1685][18]18.1685}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:eq:MB.8}{{18.1686}{1067}{The three-step section graph}{equation.18.1686}{}}
\newlabel{iv:k105:eq:MB.8@cref}{{[equation][1686][18]18.1686}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:eq:MB.9}{{18.1687}{1067}{The three-step section graph}{equation.18.1687}{}}
\newlabel{iv:k105:eq:MB.9@cref}{{[equation][1687][18]18.1687}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:part:atlas}{{18.30}{1067}{The selected and finite-quotient charts}{section*.814}{}}
\newlabel{iv:k105:part:atlas@cref}{{[subsection][30][18]18.30}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:eq:MB.10}{{18.1688}{1067}{The selected and finite-quotient charts}{equation.18.1688}{}}
\newlabel{iv:k105:eq:MB.10@cref}{{[equation][1688][18]18.1688}{[1][1067][]1067}{}{}{}}
\newlabel{iv:k105:eq:MB.11}{{18.1689}{1068}{The selected and finite-quotient charts}{equation.18.1689}{}}
\newlabel{iv:k105:eq:MB.11@cref}{{[equation][1689][18]18.1689}{[1][1068][]1068}{}{}{}}
\newlabel{iv:k105:eq:MB.12}{{18.1690}{1068}{The selected and finite-quotient charts}{equation.18.1690}{}}
\newlabel{iv:k105:eq:MB.12@cref}{{[equation][1690][18]18.1690}{[1][1068][]1068}{}{}{}}
\newlabel{iv:k105:eq:MB.13}{{18.1691}{1069}{The selected and finite-quotient charts}{equation.18.1691}{}}
\newlabel{iv:k105:eq:MB.13@cref}{{[equation][1691][18]18.1691}{[1][1069][]1069}{}{}{}}
\newlabel{iv:k105:part:finite-source}{{18.30}{1069}{The source composite at the remaining finite points}{section*.816}{}}
\newlabel{iv:k105:part:finite-source@cref}{{[subsection][30][18]18.30}{[1][1069][]1069}{}{}{}}
\newlabel{iv:k105:eq:MI.1}{{18.1692}{1069}{The source composite at the remaining finite points}{equation.18.1692}{}}
\newlabel{iv:k105:eq:MI.1@cref}{{[equation][1692][18]18.1692}{[1][1069][]1069}{}{}{}}
\newlabel{iv:k105:eq:MI.2}{{18.1693}{1070}{The source composite at the remaining finite points}{equation.18.1693}{}}
\newlabel{iv:k105:eq:MI.2@cref}{{[equation][1693][18]18.1693}{[1][1069][]1070}{}{}{}}
\newlabel{iv:k105:part:finite-normal}{{18.30}{1070}{The complete finite-normal quotient map}{section*.818}{}}
\newlabel{iv:k105:part:finite-normal@cref}{{[subsection][30][18]18.30}{[1][1070][]1070}{}{}{}}
\newlabel{iv:k105:eq:MI.3}{{18.1694}{1070}{The complete finite-normal quotient map}{equation.18.1694}{}}
\newlabel{iv:k105:eq:MI.3@cref}{{[equation][1694][18]18.1694}{[1][1070][]1070}{}{}{}}
\newlabel{iv:k105:eq:MI.4}{{18.1695}{1070}{The complete finite-normal quotient map}{equation.18.1695}{}}
\newlabel{iv:k105:eq:MI.4@cref}{{[equation][1695][18]18.1695}{[1][1070][]1070}{}{}{}}
\newlabel{iv:k105:part:normal}{{18.30}{1071}{The fixed normal bundles}{section*.820}{}}
\newlabel{iv:k105:part:normal@cref}{{[subsection][30][18]18.30}{[1][1071][]1071}{}{}{}}
\newlabel{iv:k105:eq:MB.14}{{18.1696}{1071}{The fixed normal bundles}{equation.18.1696}{}}
\newlabel{iv:k105:eq:MB.14@cref}{{[equation][1696][18]18.1696}{[1][1071][]1071}{}{}{}}
\newlabel{iv:k105:eq:MB.15}{{18.1697}{1071}{The fixed normal bundles}{equation.18.1697}{}}
\newlabel{iv:k105:eq:MB.15@cref}{{[equation][1697][18]18.1697}{[1][1071][]1071}{}{}{}}
\newlabel{iv:k105:part:localization}{{18.30}{1072}{The relative fixed-normal formula}{section*.822}{}}
\newlabel{iv:k105:part:localization@cref}{{[subsection][30][18]18.30}{[1][1072][]1072}{}{}{}}
\newlabel{iv:k105:eq:MB.L1}{{18.1698}{1072}{The relative fixed-normal formula}{equation.18.1698}{}}
\newlabel{iv:k105:eq:MB.L1@cref}{{[equation][1698][18]18.1698}{[1][1072][]1072}{}{}{}}
\newlabel{iv:k105:eq:MB.L2}{{18.1699}{1073}{The relative fixed-normal formula}{equation.18.1699}{}}
\newlabel{iv:k105:eq:MB.L2@cref}{{[equation][1699][18]18.1699}{[1][1073][]1073}{}{}{}}
\newlabel{iv:k105:eq:MB.L3}{{18.1700}{1073}{The relative fixed-normal formula}{equation.18.1700}{}}
\newlabel{iv:k105:eq:MB.L3@cref}{{[equation][1700][18]18.1700}{[1][1073][]1073}{}{}{}}
\newlabel{iv:k105:part:moving}{{18.30}{1073}{The moving surface and its cap clutch}{section*.824}{}}
\newlabel{iv:k105:part:moving@cref}{{[subsection][30][18]18.30}{[1][1073][]1073}{}{}{}}
\newlabel{iv:k105:eq:MB.16}{{18.1701}{1073}{The moving surface and its cap clutch}{equation.18.1701}{}}
\newlabel{iv:k105:eq:MB.16@cref}{{[equation][1701][18]18.1701}{[1][1073][]1073}{}{}{}}
\newlabel{iv:k105:eq:MB.16a}{{18.1702}{1073}{The moving surface and its cap clutch}{equation.18.1702}{}}
\newlabel{iv:k105:eq:MB.16a@cref}{{[equation][1702][18]18.1702}{[1][1073][]1073}{}{}{}}
\newlabel{iv:k105:eq:MB.17}{{18.1703}{1074}{The moving surface and its cap clutch}{equation.18.1703}{}}
\newlabel{iv:k105:eq:MB.17@cref}{{[equation][1703][18]18.1703}{[1][1073][]1074}{}{}{}}
\newlabel{iv:k105:eq:MB.18}{{18.1704}{1074}{The moving surface and its cap clutch}{equation.18.1704}{}}
\newlabel{iv:k105:eq:MB.18@cref}{{[equation][1704][18]18.1704}{[1][1074][]1074}{}{}{}}
\newlabel{iv:k105:part:cubic}{{18.30}{1075}{The cubic reference cap}{section*.826}{}}
\newlabel{iv:k105:part:cubic@cref}{{[subsection][30][18]18.30}{[1][1075][]1075}{}{}{}}
\newlabel{iv:k105:eq:MB.19}{{18.1705}{1075}{The cubic reference cap}{equation.18.1705}{}}
\newlabel{iv:k105:eq:MB.19@cref}{{[equation][1705][18]18.1705}{[1][1075][]1075}{}{}{}}
\newlabel{iv:k105:eq:MB.20}{{18.1706}{1075}{The cubic reference cap}{equation.18.1706}{}}
\newlabel{iv:k105:eq:MB.20@cref}{{[equation][1706][18]18.1706}{[1][1075][]1075}{}{}{}}
\newlabel{iv:k105:eq:MB.21}{{18.1707}{1075}{The cubic reference cap}{equation.18.1707}{}}
\newlabel{iv:k105:eq:MB.21@cref}{{[equation][1707][18]18.1707}{[1][1075][]1075}{}{}{}}
\newlabel{iv:k105:eq:MB.22}{{18.1708}{1076}{The cubic reference cap}{equation.18.1708}{}}
\newlabel{iv:k105:eq:MB.22@cref}{{[equation][1708][18]18.1708}{[1][1075][]1076}{}{}{}}
\newlabel{iv:k105:eq:MB.23}{{18.1709}{1076}{The cubic reference cap}{equation.18.1709}{}}
\newlabel{iv:k105:eq:MB.23@cref}{{[equation][1709][18]18.1709}{[1][1076][]1076}{}{}{}}
\newlabel{iv:k105:eq:MB.24}{{18.1710}{1076}{The cubic reference cap}{equation.18.1710}{}}
\newlabel{iv:k105:eq:MB.24@cref}{{[equation][1710][18]18.1710}{[1][1076][]1076}{}{}{}}
\newlabel{iv:k105:part:compact}{{18.30}{1076}{Compact attachment and the physical transfer}{section*.828}{}}
\newlabel{iv:k105:part:compact@cref}{{[subsection][30][18]18.30}{[1][1076][]1076}{}{}{}}
\newlabel{iv:k105:part:general}{{18.30}{1079}{Every good-cap order and both norm signs}{section*.830}{}}
\newlabel{iv:k105:part:general@cref}{{[subsection][30][18]18.30}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.1}{{18.1711}{1079}{Every good-cap order and both norm signs}{equation.18.1711}{}}
\newlabel{iv:k105:eq:MG.1@cref}{{[equation][1711][18]18.1711}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:part:root}{{18.30}{1079}{The full root source and both Cartier corrections}{section*.832}{}}
\newlabel{iv:k105:part:root@cref}{{[subsection][30][18]18.30}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.2}{{18.1712}{1079}{The full root source and both Cartier corrections}{equation.18.1712}{}}
\newlabel{iv:k105:eq:MG.2@cref}{{[equation][1712][18]18.1712}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.3}{{18.1713}{1079}{The full root source and both Cartier corrections}{equation.18.1713}{}}
\newlabel{iv:k105:eq:MG.3@cref}{{[equation][1713][18]18.1713}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.4}{{18.1714}{1079}{The full root source and both Cartier corrections}{equation.18.1714}{}}
\newlabel{iv:k105:eq:MG.4@cref}{{[equation][1714][18]18.1714}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.5}{{18.1715}{1079}{The full root source and both Cartier corrections}{equation.18.1715}{}}
\newlabel{iv:k105:eq:MG.5@cref}{{[equation][1715][18]18.1715}{[1][1079][]1079}{}{}{}}
\newlabel{iv:k105:eq:MG.6}{{18.1716}{1080}{The full root source and both Cartier corrections}{equation.18.1716}{}}
\newlabel{iv:k105:eq:MG.6@cref}{{[equation][1716][18]18.1716}{[1][1079][]1080}{}{}{}}
\newlabel{iv:k105:part:lift}{{18.30}{1080}{The full lift and signed norm}{section*.834}{}}
\newlabel{iv:k105:part:lift@cref}{{[subsection][30][18]18.30}{[1][1080][]1080}{}{}{}}
\newlabel{iv:k105:eq:MG.7}{{18.1717}{1080}{The full lift and signed norm}{equation.18.1717}{}}
\newlabel{iv:k105:eq:MG.7@cref}{{[equation][1717][18]18.1717}{[1][1080][]1080}{}{}{}}
\newlabel{iv:k105:eq:MG.8}{{18.1718}{1080}{The full lift and signed norm}{equation.18.1718}{}}
\newlabel{iv:k105:eq:MG.8@cref}{{[equation][1718][18]18.1718}{[1][1080][]1080}{}{}{}}
\newlabel{iv:k105:eq:MG.9}{{18.1719}{1080}{The full lift and signed norm}{equation.18.1719}{}}
\newlabel{iv:k105:eq:MG.9@cref}{{[equation][1719][18]18.1719}{[1][1080][]1080}{}{}{}}
\newlabel{iv:k105:eq:MG.10}{{18.1720}{1080}{The full lift and signed norm}{equation.18.1720}{}}
\newlabel{iv:k105:eq:MG.10@cref}{{[equation][1720][18]18.1720}{[1][1080][]1080}{}{}{}}
\newlabel{iv:k105:eq:MG.11}{{18.1721}{1081}{The full lift and signed norm}{equation.18.1721}{}}
\newlabel{iv:k105:eq:MG.11@cref}{{[equation][1721][18]18.1721}{[1][1080][]1081}{}{}{}}
\newlabel{iv:k105:eq:MG.12}{{18.1722}{1081}{The full lift and signed norm}{equation.18.1722}{}}
\newlabel{iv:k105:eq:MG.12@cref}{{[equation][1722][18]18.1722}{[1][1080][]1081}{}{}{}}
\newlabel{iv:k105:part:annulus}{{18.30}{1081}{The annular map and full closing word}{section*.836}{}}
\newlabel{iv:k105:part:annulus@cref}{{[subsection][30][18]18.30}{[1][1081][]1081}{}{}{}}
\newlabel{iv:k105:eq:MG.13}{{18.1723}{1081}{The annular map and full closing word}{equation.18.1723}{}}
\newlabel{iv:k105:eq:MG.13@cref}{{[equation][1723][18]18.1723}{[1][1081][]1081}{}{}{}}
\newlabel{iv:k105:eq:MG.14}{{18.1724}{1081}{The annular map and full closing word}{equation.18.1724}{}}
\newlabel{iv:k105:eq:MG.14@cref}{{[equation][1724][18]18.1724}{[1][1081][]1081}{}{}{}}
\newlabel{iv:k105:eq:MG.15}{{18.1725}{1081}{The annular map and full closing word}{equation.18.1725}{}}
\newlabel{iv:k105:eq:MG.15@cref}{{[equation][1725][18]18.1725}{[1][1081][]1081}{}{}{}}
\newlabel{iv:k105:eq:MG.16}{{18.1726}{1082}{The annular map and full closing word}{equation.18.1726}{}}
\newlabel{iv:k105:eq:MG.16@cref}{{[equation][1726][18]18.1726}{[1][1082][]1082}{}{}{}}
\newlabel{iv:k105:eq:MG.17}{{18.1727}{1082}{The annular map and full closing word}{equation.18.1727}{}}
\newlabel{iv:k105:eq:MG.17@cref}{{[equation][1727][18]18.1727}{[1][1082][]1082}{}{}{}}
\newlabel{iv:k105:eq:MG.18}{{18.1728}{1082}{The annular map and full closing word}{equation.18.1728}{}}
\newlabel{iv:k105:eq:MG.18@cref}{{[equation][1728][18]18.1728}{[1][1082][]1082}{}{}{}}
\newlabel{iv:k105:part:cap-product}{{18.30}{1083}{The relative cap product and both orbit fillings}{section*.838}{}}
\newlabel{iv:k105:part:cap-product@cref}{{[subsection][30][18]18.30}{[1][1082][]1083}{}{}{}}
\newlabel{iv:k105:eq:MG.19}{{18.1729}{1083}{The relative cap product and both orbit fillings}{equation.18.1729}{}}
\newlabel{iv:k105:eq:MG.19@cref}{{[equation][1729][18]18.1729}{[1][1082][]1083}{}{}{}}
\newlabel{iv:k105:eq:MG.20}{{18.1730}{1083}{The relative cap product and both orbit fillings}{equation.18.1730}{}}
\newlabel{iv:k105:eq:MG.20@cref}{{[equation][1730][18]18.1730}{[1][1083][]1083}{}{}{}}
\newlabel{iv:k105:part:general-comparison}{{18.30}{1084}{The common ordinary family and fixed tube}{section*.840}{}}
\newlabel{iv:k105:part:general-comparison@cref}{{[subsection][30][18]18.30}{[1][1084][]1084}{}{}{}}
\newlabel{iv:k105:part:fan}{{18.30}{1084}{The \(M_2\) coefficient squares on all basis fans}{section*.842}{}}
\newlabel{iv:k105:part:fan@cref}{{[subsection][30][18]18.30}{[1][1084][]1084}{}{}{}}
\newlabel{iv:k105:eq:MG.F1}{{18.1731}{1085}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1731}{}}
\newlabel{iv:k105:eq:MG.F1@cref}{{[equation][1731][18]18.1731}{[1][1085][]1085}{}{}{}}
\newlabel{iv:k105:eq:MG.F2}{{18.1732}{1085}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1732}{}}
\newlabel{iv:k105:eq:MG.F2@cref}{{[equation][1732][18]18.1732}{[1][1085][]1085}{}{}{}}
\newlabel{iv:k105:eq:MG.F3}{{18.1733}{1085}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1733}{}}
\newlabel{iv:k105:eq:MG.F3@cref}{{[equation][1733][18]18.1733}{[1][1085][]1085}{}{}{}}
\newlabel{iv:k105:eq:MG.F4}{{18.1734}{1086}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1734}{}}
\newlabel{iv:k105:eq:MG.F4@cref}{{[equation][1734][18]18.1734}{[1][1085][]1086}{}{}{}}
\newlabel{iv:k105:eq:MG.F5}{{18.1735}{1086}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1735}{}}
\newlabel{iv:k105:eq:MG.F5@cref}{{[equation][1735][18]18.1735}{[1][1086][]1086}{}{}{}}
\newlabel{iv:k105:eq:MG.F6}{{18.1736}{1086}{The \(M_2\) coefficient squares on all basis fans}{equation.18.1736}{}}
\newlabel{iv:k105:eq:MG.F6@cref}{{[equation][1736][18]18.1736}{[1][1086][]1086}{}{}{}}
\newlabel{iv:sec:k106-remainder}{{18.31}{1087}{Selected-\texorpdfstring {\(I_3\)}{I3} returns on all lattice-basis fans}{subsection.18.31}{}}
\newlabel{iv:sec:k106-remainder@cref}{{[subsection][31][18]18.31}{[1][1087][]1087}{}{}{}}
\newlabel{night:P3K.106}{{18.31}{1087}{Selected-\(I_3\) returns on all lattice-basis fans}{theorem.18.31}{}}
\newlabel{night:P3K.106@cref}{{[theorem][31][18]18.31}{[1][1087][]1087}{}{}{}}
\newlabel{iv:k106:part:SI3.1}{{18.31}{1088}{The original source and selected height}{section*.844}{}}
\newlabel{iv:k106:part:SI3.1@cref}{{[subsection][31][18]18.31}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:part:source}{{18.31}{1088}{The original source and selected height}{section*.844}{}}
\newlabel{iv:k106:part:source@cref}{{[subsection][31][18]18.31}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:eq:SI3.1}{{18.1737}{1088}{The original source and selected height}{equation.18.1737}{}}
\newlabel{iv:k106:eq:SI3.1@cref}{{[equation][1737][18]18.1737}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:eq:SI3.2}{{18.1738}{1088}{The original source and selected height}{equation.18.1738}{}}
\newlabel{iv:k106:eq:SI3.2@cref}{{[equation][1738][18]18.1738}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:part:SI3.2}{{18.31}{1088}{The selected-node tube and its inverse}{section*.846}{}}
\newlabel{iv:k106:part:SI3.2@cref}{{[subsection][31][18]18.31}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:part:selected-node}{{18.31}{1088}{The selected-node tube and its inverse}{section*.846}{}}
\newlabel{iv:k106:part:selected-node@cref}{{[subsection][31][18]18.31}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:eq:SI3.3}{{18.1739}{1088}{The selected-node tube and its inverse}{equation.18.1739}{}}
\newlabel{iv:k106:eq:SI3.3@cref}{{[equation][1739][18]18.1739}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:eq:SI3.4}{{18.1740}{1088}{The selected-node tube and its inverse}{equation.18.1740}{}}
\newlabel{iv:k106:eq:SI3.4@cref}{{[equation][1740][18]18.1740}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:eq:SI3.5}{{18.1741}{1088}{The selected-node tube and its inverse}{equation.18.1741}{}}
\newlabel{iv:k106:eq:SI3.5@cref}{{[equation][1741][18]18.1741}{[1][1088][]1088}{}{}{}}
\newlabel{iv:k106:part:SI3.3}{{18.31}{1089}{Tate and point-line coordinates at the collision}{section*.848}{}}
\newlabel{iv:k106:part:SI3.3@cref}{{[subsection][31][18]18.31}{[1][1088][]1089}{}{}{}}
\newlabel{iv:k106:part:tate-line}{{18.31}{1089}{Tate and point-line coordinates at the collision}{section*.848}{}}
\newlabel{iv:k106:part:tate-line@cref}{{[subsection][31][18]18.31}{[1][1088][]1089}{}{}{}}
\newlabel{iv:k106:eq:SI3.6}{{18.1742}{1089}{Tate and point-line coordinates at the collision}{equation.18.1742}{}}
\newlabel{iv:k106:eq:SI3.6@cref}{{[equation][1742][18]18.1742}{[1][1088][]1089}{}{}{}}
\newlabel{iv:k106:eq:SI3.7}{{18.1743}{1089}{Tate and point-line coordinates at the collision}{equation.18.1743}{}}
\newlabel{iv:k106:eq:SI3.7@cref}{{[equation][1743][18]18.1743}{[1][1089][]1089}{}{}{}}
\newlabel{iv:k106:eq:SI3.8}{{18.1744}{1089}{Tate and point-line coordinates at the collision}{equation.18.1744}{}}
\newlabel{iv:k106:eq:SI3.8@cref}{{[equation][1744][18]18.1744}{[1][1089][]1089}{}{}{}}
\newlabel{iv:k106:eq:SI3.9}{{18.1745}{1089}{Tate and point-line coordinates at the collision}{equation.18.1745}{}}
\newlabel{iv:k106:eq:SI3.9@cref}{{[equation][1745][18]18.1745}{[1][1089][]1089}{}{}{}}
\newlabel{iv:k106:part:SI3.4}{{18.31}{1090}{The two ordered branch markings}{section*.850}{}}
\newlabel{iv:k106:part:SI3.4@cref}{{[subsection][31][18]18.31}{[1][1089][]1090}{}{}{}}
\newlabel{iv:k106:part:ordered-markings}{{18.31}{1090}{The two ordered branch markings}{section*.850}{}}
\newlabel{iv:k106:part:ordered-markings@cref}{{[subsection][31][18]18.31}{[1][1089][]1090}{}{}{}}
\newlabel{iv:k106:part:SI3.5}{{18.31}{1090}{The quadratic cap and annular reference}{section*.852}{}}
\newlabel{iv:k106:part:SI3.5@cref}{{[subsection][31][18]18.31}{[1][1090][]1090}{}{}{}}
\newlabel{iv:k106:part:root-reference}{{18.31}{1090}{The quadratic cap and annular reference}{section*.852}{}}
\newlabel{iv:k106:part:root-reference@cref}{{[subsection][31][18]18.31}{[1][1090][]1090}{}{}{}}
\newlabel{iv:k106:eq:SI3.9a}{{18.1746}{1090}{The quadratic cap and annular reference}{equation.18.1746}{}}
\newlabel{iv:k106:eq:SI3.9a@cref}{{[equation][1746][18]18.1746}{[1][1090][]1090}{}{}{}}
\newlabel{iv:k106:eq:SI3.9b}{{18.1747}{1090}{The quadratic cap and annular reference}{equation.18.1747}{}}
\newlabel{iv:k106:eq:SI3.9b@cref}{{[equation][1747][18]18.1747}{[1][1090][]1090}{}{}{}}
\newlabel{iv:k106:part:SI3.6}{{18.31}{1091}{The two periodic parent fans}{section*.854}{}}
\newlabel{iv:k106:part:SI3.6@cref}{{[subsection][31][18]18.31}{[1][1090][]1091}{}{}{}}
\newlabel{iv:k106:part:period-fans}{{18.31}{1091}{The two periodic parent fans}{section*.854}{}}
\newlabel{iv:k106:part:period-fans@cref}{{[subsection][31][18]18.31}{[1][1090][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.10}{{18.1748}{1091}{The two periodic parent fans}{equation.18.1748}{}}
\newlabel{iv:k106:eq:SI3.10@cref}{{[equation][1748][18]18.1748}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.11}{{18.1749}{1091}{The two periodic parent fans}{equation.18.1749}{}}
\newlabel{iv:k106:eq:SI3.11@cref}{{[equation][1749][18]18.1749}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.12}{{18.1750}{1091}{The two periodic parent fans}{equation.18.1750}{}}
\newlabel{iv:k106:eq:SI3.12@cref}{{[equation][1750][18]18.1750}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.13}{{18.1751}{1091}{The two periodic parent fans}{equation.18.1751}{}}
\newlabel{iv:k106:eq:SI3.13@cref}{{[equation][1751][18]18.1751}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.13a}{{18.1752}{1091}{The two periodic parent fans}{equation.18.1752}{}}
\newlabel{iv:k106:eq:SI3.13a@cref}{{[equation][1752][18]18.1752}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.14}{{18.1753}{1091}{The two periodic parent fans}{equation.18.1753}{}}
\newlabel{iv:k106:eq:SI3.14@cref}{{[equation][1753][18]18.1753}{[1][1091][]1091}{}{}{}}
\newlabel{iv:k106:eq:SI3.15}{{18.1754}{1092}{The two periodic parent fans}{equation.18.1754}{}}
\newlabel{iv:k106:eq:SI3.15@cref}{{[equation][1754][18]18.1754}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:part:SI3.7}{{18.31}{1092}{The two blowups of the normalization}{section*.856}{}}
\newlabel{iv:k106:part:SI3.7@cref}{{[subsection][31][18]18.31}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:part:normalization}{{18.31}{1092}{The two blowups of the normalization}{section*.856}{}}
\newlabel{iv:k106:part:normalization@cref}{{[subsection][31][18]18.31}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:eq:SI3.16}{{18.1755}{1092}{The two blowups of the normalization}{equation.18.1755}{}}
\newlabel{iv:k106:eq:SI3.16@cref}{{[equation][1755][18]18.1755}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:part:SI3.8}{{18.31}{1092}{The common refinement of the three parent fans}{section*.858}{}}
\newlabel{iv:k106:part:SI3.8@cref}{{[subsection][31][18]18.31}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:part:common-fan}{{18.31}{1092}{The common refinement of the three parent fans}{section*.858}{}}
\newlabel{iv:k106:part:common-fan@cref}{{[subsection][31][18]18.31}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:eq:SI3.17}{{18.1756}{1092}{The common refinement of the three parent fans}{equation.18.1756}{}}
\newlabel{iv:k106:eq:SI3.17@cref}{{[equation][1756][18]18.1756}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:eq:SI3.18}{{18.1757}{1092}{The common refinement of the three parent fans}{equation.18.1757}{}}
\newlabel{iv:k106:eq:SI3.18@cref}{{[equation][1757][18]18.1757}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:eq:SI3.19}{{18.1758}{1092}{The common refinement of the three parent fans}{equation.18.1758}{}}
\newlabel{iv:k106:eq:SI3.19@cref}{{[equation][1758][18]18.1758}{[1][1092][]1092}{}{}{}}
\newlabel{iv:k106:eq:SI3.20}{{18.1759}{1093}{The common refinement of the three parent fans}{equation.18.1759}{}}
\newlabel{iv:k106:eq:SI3.20@cref}{{[equation][1759][18]18.1759}{[1][1092][]1093}{}{}{}}
\newlabel{iv:k106:eq:SI3.21}{{18.1760}{1093}{The common refinement of the three parent fans}{equation.18.1760}{}}
\newlabel{iv:k106:eq:SI3.21@cref}{{[equation][1760][18]18.1760}{[1][1093][]1093}{}{}{}}
\newlabel{iv:k106:eq:SI3.22}{{18.1761}{1093}{The common refinement of the three parent fans}{equation.18.1761}{}}
\newlabel{iv:k106:eq:SI3.22@cref}{{[equation][1761][18]18.1761}{[1][1093][]1093}{}{}{}}
\newlabel{iv:k106:eq:SI3.23}{{18.1762}{1093}{The common refinement of the three parent fans}{equation.18.1762}{}}
\newlabel{iv:k106:eq:SI3.23@cref}{{[equation][1762][18]18.1762}{[1][1093][]1093}{}{}{}}
\newlabel{iv:k106:part:SI3.9}{{18.31}{1094}{The zero and infinity corner maps}{section*.860}{}}
\newlabel{iv:k106:part:SI3.9@cref}{{[subsection][31][18]18.31}{[1][1093][]1094}{}{}{}}
\newlabel{iv:k106:part:corner-fans}{{18.31}{1094}{The zero and infinity corner maps}{section*.860}{}}
\newlabel{iv:k106:part:corner-fans@cref}{{[subsection][31][18]18.31}{[1][1093][]1094}{}{}{}}
\newlabel{iv:k106:eq:SI3.24}{{18.1763}{1094}{The zero and infinity corner maps}{equation.18.1763}{}}
\newlabel{iv:k106:eq:SI3.24@cref}{{[equation][1763][18]18.1763}{[1][1094][]1094}{}{}{}}
\newlabel{iv:k106:eq:SI3.25}{{18.1764}{1094}{The zero and infinity corner maps}{equation.18.1764}{}}
\newlabel{iv:k106:eq:SI3.25@cref}{{[equation][1764][18]18.1764}{[1][1094][]1094}{}{}{}}
\newlabel{iv:k106:eq:SI3.26}{{18.1765}{1094}{The zero and infinity corner maps}{equation.18.1765}{}}
\newlabel{iv:k106:eq:SI3.26@cref}{{[equation][1765][18]18.1765}{[1][1094][]1094}{}{}{}}
\newlabel{iv:k106:eq:SI3.27}{{18.1766}{1094}{The zero and infinity corner maps}{equation.18.1766}{}}
\newlabel{iv:k106:eq:SI3.27@cref}{{[equation][1766][18]18.1766}{[1][1094][]1094}{}{}{}}
\newlabel{iv:k106:part:SI3.10}{{18.31}{1095}{The point line on the normalization graph}{section*.862}{}}
\newlabel{iv:k106:part:SI3.10@cref}{{[subsection][31][18]18.31}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:part:graph-class}{{18.31}{1095}{The point line on the normalization graph}{section*.862}{}}
\newlabel{iv:k106:part:graph-class@cref}{{[subsection][31][18]18.31}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:SI3.28}{{18.1767}{1095}{The point line on the normalization graph}{equation.18.1767}{}}
\newlabel{iv:k106:eq:SI3.28@cref}{{[equation][1767][18]18.1767}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:part:I3P.1}{{18.31}{1095}{The one-corner charts and period coefficients}{section*.864}{}}
\newlabel{iv:k106:part:I3P.1@cref}{{[subsection][31][18]18.31}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:part:one-corner}{{18.31}{1095}{The one-corner charts and period coefficients}{section*.864}{}}
\newlabel{iv:k106:part:one-corner@cref}{{[subsection][31][18]18.31}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:I3P.1}{{18.1768}{1095}{The one-corner charts and period coefficients}{equation.18.1768}{}}
\newlabel{iv:k106:eq:I3P.1@cref}{{[equation][1768][18]18.1768}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:I3P.2}{{18.1769}{1095}{The one-corner charts and period coefficients}{equation.18.1769}{}}
\newlabel{iv:k106:eq:I3P.2@cref}{{[equation][1769][18]18.1769}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:I3P.3}{{18.1770}{1095}{The one-corner charts and period coefficients}{equation.18.1770}{}}
\newlabel{iv:k106:eq:I3P.3@cref}{{[equation][1770][18]18.1770}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:I3P.4}{{18.1771}{1095}{The one-corner charts and period coefficients}{equation.18.1771}{}}
\newlabel{iv:k106:eq:I3P.4@cref}{{[equation][1771][18]18.1771}{[1][1095][]1095}{}{}{}}
\newlabel{iv:k106:eq:I3P.5}{{18.1772}{1096}{The one-corner charts and period coefficients}{equation.18.1772}{}}
\newlabel{iv:k106:eq:I3P.5@cref}{{[equation][1772][18]18.1772}{[1][1095][]1096}{}{}{}}
\newlabel{iv:k106:part:I3P.2}{{18.31}{1096}{The one-corner refinement}{section*.866}{}}
\newlabel{iv:k106:part:I3P.2@cref}{{[subsection][31][18]18.31}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:eq:I3P.6}{{18.1773}{1096}{The one-corner refinement}{equation.18.1773}{}}
\newlabel{iv:k106:eq:I3P.6@cref}{{[equation][1773][18]18.1773}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:eq:I3P.7}{{18.1774}{1096}{The one-corner refinement}{equation.18.1774}{}}
\newlabel{iv:k106:eq:I3P.7@cref}{{[equation][1774][18]18.1774}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:eq:I3P.8}{{18.1775}{1096}{The one-corner refinement}{equation.18.1775}{}}
\newlabel{iv:k106:eq:I3P.8@cref}{{[equation][1775][18]18.1775}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:eq:I3P.9}{{18.1776}{1096}{The one-corner refinement}{equation.18.1776}{}}
\newlabel{iv:k106:eq:I3P.9@cref}{{[equation][1776][18]18.1776}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:eq:I3P.10}{{18.1777}{1096}{The one-corner refinement}{equation.18.1777}{}}
\newlabel{iv:k106:eq:I3P.10@cref}{{[equation][1777][18]18.1777}{[1][1096][]1096}{}{}{}}
\newlabel{iv:k106:part:I3P.3}{{18.31}{1097}{Period facets, source functions and the canonical form}{section*.868}{}}
\newlabel{iv:k106:part:I3P.3@cref}{{[subsection][31][18]18.31}{[1][1096][]1097}{}{}{}}
\newlabel{iv:k106:eq:I3P.11}{{18.1778}{1097}{Period facets, source functions and the canonical form}{equation.18.1778}{}}
\newlabel{iv:k106:eq:I3P.11@cref}{{[equation][1778][18]18.1778}{[1][1096][]1097}{}{}{}}
\newlabel{iv:k106:eq:I3P.12}{{18.1779}{1097}{Period facets, source functions and the canonical form}{equation.18.1779}{}}
\newlabel{iv:k106:eq:I3P.12@cref}{{[equation][1779][18]18.1779}{[1][1096][]1097}{}{}{}}
\newlabel{iv:k106:eq:I3P.13}{{18.1780}{1097}{Period facets, source functions and the canonical form}{equation.18.1780}{}}
\newlabel{iv:k106:eq:I3P.13@cref}{{[equation][1780][18]18.1780}{[1][1097][]1097}{}{}{}}
\newlabel{iv:k106:part:I3P.4}{{18.31}{1097}{Coverage of the one-corner atlas}{section*.870}{}}
\newlabel{iv:k106:part:I3P.4@cref}{{[subsection][31][18]18.31}{[1][1097][]1097}{}{}{}}
\newlabel{iv:k106:part:I3C.1}{{18.31}{1097}{Fixed curves and their three endpoint charts}{section*.872}{}}
\newlabel{iv:k106:part:I3C.1@cref}{{[subsection][31][18]18.31}{[1][1097][]1097}{}{}{}}
\newlabel{iv:k106:part:curves}{{18.31}{1097}{Fixed curves and their three endpoint charts}{section*.872}{}}
\newlabel{iv:k106:part:curves@cref}{{[subsection][31][18]18.31}{[1][1097][]1097}{}{}{}}
\newlabel{iv:k106:part:I3C.2}{{18.31}{1098}{The directed normal coefficient maps}{section*.874}{}}
\newlabel{iv:k106:part:I3C.2@cref}{{[subsection][31][18]18.31}{[1][1098][]1098}{}{}{}}
\newlabel{iv:k106:eq:I3C.1}{{18.1781}{1098}{The directed normal coefficient maps}{equation.18.1781}{}}
\newlabel{iv:k106:eq:I3C.1@cref}{{[equation][1781][18]18.1781}{[1][1098][]1098}{}{}{}}
\newlabel{iv:k106:eq:I3C.2}{{18.1782}{1098}{The directed normal coefficient maps}{equation.18.1782}{}}
\newlabel{iv:k106:eq:I3C.2@cref}{{[equation][1782][18]18.1782}{[1][1098][]1098}{}{}{}}
\newlabel{iv:k106:eq:I3C.3}{{18.1783}{1098}{The directed normal coefficient maps}{equation.18.1783}{}}
\newlabel{iv:k106:eq:I3C.3@cref}{{[equation][1783][18]18.1783}{[1][1098][]1098}{}{}{}}
\newlabel{iv:k106:eq:I3C.4}{{18.1784}{1098}{The directed normal coefficient maps}{equation.18.1784}{}}
\newlabel{iv:k106:eq:I3C.4@cref}{{[equation][1784][18]18.1784}{[1][1098][]1098}{}{}{}}
\newlabel{iv:k106:eq:I3C.5}{{18.1785}{1099}{The directed normal coefficient maps}{equation.18.1785}{}}
\newlabel{iv:k106:eq:I3C.5@cref}{{[equation][1785][18]18.1785}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:I3C.3}{{18.31}{1099}{Finite-isotropy normal residues}{section*.876}{}}
\newlabel{iv:k106:part:I3C.3@cref}{{[subsection][31][18]18.31}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:normal-residues}{{18.31}{1099}{Finite-isotropy normal residues}{section*.876}{}}
\newlabel{iv:k106:part:normal-residues@cref}{{[subsection][31][18]18.31}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:eq:I3C.6}{{18.1786}{1099}{Finite-isotropy normal residues}{equation.18.1786}{}}
\newlabel{iv:k106:eq:I3C.6@cref}{{[equation][1786][18]18.1786}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:eq:I3C.7}{{18.1787}{1099}{Finite-isotropy normal residues}{equation.18.1787}{}}
\newlabel{iv:k106:eq:I3C.7@cref}{{[equation][1787][18]18.1787}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:eq:I3C.8}{{18.1788}{1099}{Finite-isotropy normal residues}{equation.18.1788}{}}
\newlabel{iv:k106:eq:I3C.8@cref}{{[equation][1788][18]18.1788}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:I3C.4}{{18.31}{1099}{The compact-curve contribution}{section*.878}{}}
\newlabel{iv:k106:part:I3C.4@cref}{{[subsection][31][18]18.31}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:eq:I3C.9}{{18.1789}{1099}{The compact-curve contribution}{equation.18.1789}{}}
\newlabel{iv:k106:eq:I3C.9@cref}{{[equation][1789][18]18.1789}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:eq:I3C.10}{{18.1790}{1099}{The compact-curve contribution}{equation.18.1790}{}}
\newlabel{iv:k106:eq:I3C.10@cref}{{[equation][1790][18]18.1790}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:FSI.1}{{18.31}{1099}{Fixed faces and the three completed ends}{section*.880}{}}
\newlabel{iv:k106:part:FSI.1@cref}{{[subsection][31][18]18.31}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:surfaces}{{18.31}{1099}{Fixed faces and the three completed ends}{section*.880}{}}
\newlabel{iv:k106:part:surfaces@cref}{{[subsection][31][18]18.31}{[1][1099][]1099}{}{}{}}
\newlabel{iv:k106:part:FSI.2}{{18.31}{1100}{Section and normal maps}{section*.882}{}}
\newlabel{iv:k106:part:FSI.2@cref}{{[subsection][31][18]18.31}{[1][1100][]1100}{}{}{}}
\newlabel{iv:k106:eq:FSI.1}{{18.1791}{1100}{Section and normal maps}{equation.18.1791}{}}
\newlabel{iv:k106:eq:FSI.1@cref}{{[equation][1791][18]18.1791}{[1][1100][]1100}{}{}{}}
\newlabel{iv:k106:eq:FSI.2}{{18.1792}{1100}{Section and normal maps}{equation.18.1792}{}}
\newlabel{iv:k106:eq:FSI.2@cref}{{[equation][1792][18]18.1792}{[1][1100][]1100}{}{}{}}
\newlabel{iv:k106:eq:FSI.3}{{18.1793}{1100}{Section and normal maps}{equation.18.1793}{}}
\newlabel{iv:k106:eq:FSI.3@cref}{{[equation][1793][18]18.1793}{[1][1100][]1100}{}{}{}}
\newlabel{iv:k106:eq:FSI.4}{{18.1794}{1101}{Section and normal maps}{equation.18.1794}{}}
\newlabel{iv:k106:eq:FSI.4@cref}{{[equation][1794][18]18.1794}{[1][1100][]1101}{}{}{}}
\newlabel{iv:k106:part:FSI.3}{{18.31}{1101}{The compact surfaces and their integral line classes}{section*.884}{}}
\newlabel{iv:k106:part:FSI.3@cref}{{[subsection][31][18]18.31}{[1][1101][]1101}{}{}{}}
\newlabel{iv:k106:eq:FSI.5}{{18.1795}{1101}{The compact surfaces and their integral line classes}{equation.18.1795}{}}
\newlabel{iv:k106:eq:FSI.5@cref}{{[equation][1795][18]18.1795}{[1][1101][]1101}{}{}{}}
\newlabel{iv:k106:eq:FSI.6}{{18.1796}{1101}{The compact surfaces and their integral line classes}{equation.18.1796}{}}
\newlabel{iv:k106:eq:FSI.6@cref}{{[equation][1796][18]18.1796}{[1][1101][]1101}{}{}{}}
\newlabel{iv:k106:eq:FSI.7}{{18.1797}{1101}{The compact surfaces and their integral line classes}{equation.18.1797}{}}
\newlabel{iv:k106:eq:FSI.7@cref}{{[equation][1797][18]18.1797}{[1][1101][]1101}{}{}{}}
\newlabel{iv:k106:eq:FSI.8}{{18.1798}{1101}{The compact surfaces and their integral line classes}{equation.18.1798}{}}
\newlabel{iv:k106:eq:FSI.8@cref}{{[equation][1798][18]18.1798}{[1][1101][]1101}{}{}{}}
\newlabel{iv:k106:part:FSI.4}{{18.31}{1102}{The interior points and curves}{section*.886}{}}
\newlabel{iv:k106:part:FSI.4@cref}{{[subsection][31][18]18.31}{[1][1102][]1102}{}{}{}}
\newlabel{iv:k106:part:FSI.5}{{18.31}{1102}{The compact characteristic pair}{section*.888}{}}
\newlabel{iv:k106:part:FSI.5@cref}{{[subsection][31][18]18.31}{[1][1102][]1102}{}{}{}}
\newlabel{iv:k106:eq:FSI.9}{{18.1799}{1102}{The compact characteristic pair}{equation.18.1799}{}}
\newlabel{iv:k106:eq:FSI.9@cref}{{[equation][1799][18]18.1799}{[1][1102][]1102}{}{}{}}
\newlabel{iv:k106:eq:FSI.10}{{18.1800}{1102}{The compact characteristic pair}{equation.18.1800}{}}
\newlabel{iv:k106:eq:FSI.10@cref}{{[equation][1800][18]18.1800}{[1][1102][]1102}{}{}{}}
\newlabel{iv:k106:eq:FSI.11}{{18.1801}{1102}{The compact characteristic pair}{equation.18.1801}{}}
\newlabel{iv:k106:eq:FSI.11@cref}{{[equation][1801][18]18.1801}{[1][1102][]1102}{}{}{}}
\newlabel{iv:k106:part:I3L.1}{{18.31}{1103}{The lower source charts and their normal maps}{section*.890}{}}
\newlabel{iv:k106:part:I3L.1@cref}{{[subsection][31][18]18.31}{[1][1102][]1103}{}{}{}}
\newlabel{iv:k106:part:lower}{{18.31}{1103}{The lower source charts and their normal maps}{section*.890}{}}
\newlabel{iv:k106:part:lower@cref}{{[subsection][31][18]18.31}{[1][1102][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.1}{{18.1802}{1103}{The lower source charts and their normal maps}{equation.18.1802}{}}
\newlabel{iv:k106:eq:I3L.1@cref}{{[equation][1802][18]18.1802}{[1][1102][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.2}{{18.1803}{1103}{The lower source charts and their normal maps}{equation.18.1803}{}}
\newlabel{iv:k106:eq:I3L.2@cref}{{[equation][1803][18]18.1803}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:part:I3L.2}{{18.31}{1103}{Period representatives and normal frames}{section*.892}{}}
\newlabel{iv:k106:part:I3L.2@cref}{{[subsection][31][18]18.31}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.3}{{18.1804}{1103}{Period representatives and normal frames}{equation.18.1804}{}}
\newlabel{iv:k106:eq:I3L.3@cref}{{[equation][1804][18]18.1804}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.4}{{18.1805}{1103}{Period representatives and normal frames}{equation.18.1805}{}}
\newlabel{iv:k106:eq:I3L.4@cref}{{[equation][1805][18]18.1805}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:part:I3L.3}{{18.31}{1103}{Point-line coefficients and the boundary determinant}{section*.894}{}}
\newlabel{iv:k106:part:I3L.3@cref}{{[subsection][31][18]18.31}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.5}{{18.1806}{1103}{Point-line coefficients and the boundary determinant}{equation.18.1806}{}}
\newlabel{iv:k106:eq:I3L.5@cref}{{[equation][1806][18]18.1806}{[1][1103][]1103}{}{}{}}
\newlabel{iv:k106:eq:I3L.6}{{18.1807}{1104}{Point-line coefficients and the boundary determinant}{equation.18.1807}{}}
\newlabel{iv:k106:eq:I3L.6@cref}{{[equation][1807][18]18.1807}{[1][1103][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3R.4}{{18.1808}{1104}{Point-line coefficients and the boundary determinant}{equation.18.1808}{}}
\newlabel{iv:k106:eq:I3R.4@cref}{{[equation][1808][18]18.1808}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3L.7}{{18.1808}{1104}{Point-line coefficients and the boundary determinant}{equation.18.1808}{}}
\newlabel{iv:k106:eq:I3L.7@cref}{{[equation][1808][18]18.1808}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:part:I3L.4}{{18.31}{1104}{The relative tangent class}{section*.896}{}}
\newlabel{iv:k106:part:I3L.4@cref}{{[subsection][31][18]18.31}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3L.8}{{18.1809}{1104}{The relative tangent class}{equation.18.1809}{}}
\newlabel{iv:k106:eq:I3L.8@cref}{{[equation][1809][18]18.1809}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3L.9}{{18.1810}{1104}{The relative tangent class}{equation.18.1810}{}}
\newlabel{iv:k106:eq:I3L.9@cref}{{[equation][1810][18]18.1810}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:part:I3R.1}{{18.31}{1104}{The source and line on the marked boundary}{section*.898}{}}
\newlabel{iv:k106:part:I3R.1@cref}{{[subsection][31][18]18.31}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:part:lower-reference}{{18.31}{1104}{The source and line on the marked boundary}{section*.898}{}}
\newlabel{iv:k106:part:lower-reference@cref}{{[subsection][31][18]18.31}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3R.1}{{18.1811}{1104}{The source and line on the marked boundary}{equation.18.1811}{}}
\newlabel{iv:k106:eq:I3R.1@cref}{{[equation][1811][18]18.1811}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3R.2}{{18.1812}{1104}{The source and line on the marked boundary}{equation.18.1812}{}}
\newlabel{iv:k106:eq:I3R.2@cref}{{[equation][1812][18]18.1812}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3R.3}{{18.1813}{1104}{The source and line on the marked boundary}{equation.18.1813}{}}
\newlabel{iv:k106:eq:I3R.3@cref}{{[equation][1813][18]18.1813}{[1][1104][]1104}{}{}{}}
\newlabel{iv:k106:eq:I3R.5}{{18.1814}{1105}{The source and line on the marked boundary}{equation.18.1814}{}}
\newlabel{iv:k106:eq:I3R.5@cref}{{[equation][1814][18]18.1814}{[1][1104][]1105}{}{}{}}
\newlabel{iv:k106:part:I3R.2}{{18.31}{1105}{Reference bundles and the source inclusion}{section*.900}{}}
\newlabel{iv:k106:part:I3R.2@cref}{{[subsection][31][18]18.31}{[1][1105][]1105}{}{}{}}
\newlabel{iv:k106:eq:I3R.6}{{18.1815}{1105}{Reference bundles and the source inclusion}{equation.18.1815}{}}
\newlabel{iv:k106:eq:I3R.6@cref}{{[equation][1815][18]18.1815}{[1][1105][]1105}{}{}{}}
\newlabel{iv:k106:eq:I3R.7}{{18.1816}{1105}{Reference bundles and the source inclusion}{equation.18.1816}{}}
\newlabel{iv:k106:eq:I3R.7@cref}{{[equation][1816][18]18.1816}{[1][1105][]1105}{}{}{}}
\newlabel{iv:k106:eq:I3R.8}{{18.1817}{1106}{Reference bundles and the source inclusion}{equation.18.1817}{}}
\newlabel{iv:k106:eq:I3R.8@cref}{{[equation][1817][18]18.1817}{[1][1106][]1106}{}{}{}}
\newlabel{iv:k106:part:I3R.3}{{18.31}{1106}{Boundary gauges on the closed double}{section*.902}{}}
\newlabel{iv:k106:part:I3R.3@cref}{{[subsection][31][18]18.31}{[1][1106][]1106}{}{}{}}
\newlabel{iv:k106:eq:I3R.9}{{18.1818}{1106}{Boundary gauges on the closed double}{equation.18.1818}{}}
\newlabel{iv:k106:eq:I3R.9@cref}{{[equation][1818][18]18.1818}{[1][1106][]1106}{}{}{}}
\newlabel{iv:k106:eq:I3R.10}{{18.1819}{1106}{Boundary gauges on the closed double}{equation.18.1819}{}}
\newlabel{iv:k106:eq:I3R.10@cref}{{[equation][1819][18]18.1819}{[1][1106][]1106}{}{}{}}
\newlabel{iv:k106:part:I3R.4}{{18.31}{1107}{The lower-surface characteristic pair}{section*.904}{}}
\newlabel{iv:k106:part:I3R.4@cref}{{[subsection][31][18]18.31}{[1][1106][]1107}{}{}{}}
\newlabel{iv:k106:eq:I3R.11}{{18.1820}{1107}{The lower-surface characteristic pair}{equation.18.1820}{}}
\newlabel{iv:k106:eq:I3R.11@cref}{{[equation][1820][18]18.1820}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:I3R.12}{{18.1821}{1107}{The lower-surface characteristic pair}{equation.18.1821}{}}
\newlabel{iv:k106:eq:I3R.12@cref}{{[equation][1821][18]18.1821}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:part:MS3.1}{{18.31}{1107}{The moving face and its quotient coordinates}{section*.906}{}}
\newlabel{iv:k106:part:MS3.1@cref}{{[subsection][31][18]18.31}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:part:moving-source}{{18.31}{1107}{The moving face and its quotient coordinates}{section*.906}{}}
\newlabel{iv:k106:part:moving-source@cref}{{[subsection][31][18]18.31}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:MS3.1}{{18.1822}{1107}{The moving face and its quotient coordinates}{equation.18.1822}{}}
\newlabel{iv:k106:eq:MS3.1@cref}{{[equation][1822][18]18.1822}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:MS3.2}{{18.1823}{1107}{The moving face and its quotient coordinates}{equation.18.1823}{}}
\newlabel{iv:k106:eq:MS3.2@cref}{{[equation][1823][18]18.1823}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:MS3.3}{{18.1824}{1107}{The moving face and its quotient coordinates}{equation.18.1824}{}}
\newlabel{iv:k106:eq:MS3.3@cref}{{[equation][1824][18]18.1824}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:part:MS3.2}{{18.31}{1107}{The chronological ordinary blowups}{section*.908}{}}
\newlabel{iv:k106:part:MS3.2@cref}{{[subsection][31][18]18.31}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:MS3.4}{{18.1825}{1107}{The chronological ordinary blowups}{equation.18.1825}{}}
\newlabel{iv:k106:eq:MS3.4@cref}{{[equation][1825][18]18.1825}{[1][1107][]1107}{}{}{}}
\newlabel{iv:k106:eq:MS3.5}{{18.1826}{1108}{The chronological ordinary blowups}{equation.18.1826}{}}
\newlabel{iv:k106:eq:MS3.5@cref}{{[equation][1826][18]18.1826}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:MS3.6}{{18.1827}{1108}{The chronological ordinary blowups}{equation.18.1827}{}}
\newlabel{iv:k106:eq:MS3.6@cref}{{[equation][1827][18]18.1827}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:part:MS3.3}{{18.31}{1108}{The two derivative lines}{section*.910}{}}
\newlabel{iv:k106:part:MS3.3@cref}{{[subsection][31][18]18.31}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:MS3.7}{{18.1828}{1108}{The two derivative lines}{equation.18.1828}{}}
\newlabel{iv:k106:eq:MS3.7@cref}{{[equation][1828][18]18.1828}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:character-chart}{{18.1829}{1108}{The two derivative lines}{equation.18.1829}{}}
\newlabel{iv:k106:eq:character-chart@cref}{{[equation][1829][18]18.1829}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:character-cocharacter}{{18.1830}{1108}{The two derivative lines}{equation.18.1830}{}}
\newlabel{iv:k106:eq:character-cocharacter@cref}{{[equation][1830][18]18.1830}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:character-ray-orders}{{18.1831}{1108}{The two derivative lines}{equation.18.1831}{}}
\newlabel{iv:k106:eq:character-ray-orders@cref}{{[equation][1831][18]18.1831}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:MS3.8}{{18.1832}{1108}{The two derivative lines}{equation.18.1832}{}}
\newlabel{iv:k106:eq:MS3.8@cref}{{[equation][1832][18]18.1832}{[1][1108][]1108}{}{}{}}
\newlabel{iv:k106:eq:character-period}{{18.1833}{1109}{The two derivative lines}{equation.18.1833}{}}
\newlabel{iv:k106:eq:character-period@cref}{{[equation][1833][18]18.1833}{[1][1109][]1109}{}{}{}}
\newlabel{iv:k106:eq:MS3.9}{{18.1834}{1109}{The two derivative lines}{equation.18.1834}{}}
\newlabel{iv:k106:eq:MS3.9@cref}{{[equation][1834][18]18.1834}{[1][1109][]1109}{}{}{}}
\newlabel{iv:k106:eq:MS3.10}{{18.1835}{1109}{The two derivative lines}{equation.18.1835}{}}
\newlabel{iv:k106:eq:MS3.10@cref}{{[equation][1835][18]18.1835}{[1][1109][]1109}{}{}{}}
\newlabel{iv:k106:part:MS3.4}{{18.31}{1110}{The source height and point-to-tensor map}{section*.912}{}}
\newlabel{iv:k106:part:MS3.4@cref}{{[subsection][31][18]18.31}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:eq:MS3.11}{{18.1836}{1110}{The source height and point-to-tensor map}{equation.18.1836}{}}
\newlabel{iv:k106:eq:MS3.11@cref}{{[equation][1836][18]18.1836}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:eq:MS3.12}{{18.1837}{1110}{The source height and point-to-tensor map}{equation.18.1837}{}}
\newlabel{iv:k106:eq:MS3.12@cref}{{[equation][1837][18]18.1837}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:eq:MS3.13}{{18.1838}{1110}{The source height and point-to-tensor map}{equation.18.1838}{}}
\newlabel{iv:k106:eq:MS3.13@cref}{{[equation][1838][18]18.1838}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:part:MS3.5}{{18.31}{1110}{The parameter closing}{section*.914}{}}
\newlabel{iv:k106:part:MS3.5@cref}{{[subsection][31][18]18.31}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:eq:MS3.14}{{18.1839}{1110}{The parameter closing}{equation.18.1839}{}}
\newlabel{iv:k106:eq:MS3.14@cref}{{[equation][1839][18]18.1839}{[1][1110][]1110}{}{}{}}
\newlabel{iv:k106:part:MC3.1}{{18.31}{1111}{The selected endpoint and normal maps}{section*.916}{}}
\newlabel{iv:k106:part:MC3.1@cref}{{[subsection][31][18]18.31}{[1][1110][]1111}{}{}{}}
\newlabel{iv:k106:part:moving-clutch}{{18.31}{1111}{The selected endpoint and normal maps}{section*.916}{}}
\newlabel{iv:k106:part:moving-clutch@cref}{{[subsection][31][18]18.31}{[1][1110][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.1}{{18.1840}{1111}{The selected endpoint and normal maps}{equation.18.1840}{}}
\newlabel{iv:k106:eq:MC3.1@cref}{{[equation][1840][18]18.1840}{[1][1110][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.2}{{18.1841}{1111}{The selected endpoint and normal maps}{equation.18.1841}{}}
\newlabel{iv:k106:eq:MC3.2@cref}{{[equation][1841][18]18.1841}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.3}{{18.1842}{1111}{The selected endpoint and normal maps}{equation.18.1842}{}}
\newlabel{iv:k106:eq:MC3.3@cref}{{[equation][1842][18]18.1842}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.4}{{18.1843}{1111}{The selected endpoint and normal maps}{equation.18.1843}{}}
\newlabel{iv:k106:eq:MC3.4@cref}{{[equation][1843][18]18.1843}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:part:MC3.2}{{18.31}{1111}{The closed selected collar}{section*.918}{}}
\newlabel{iv:k106:part:MC3.2@cref}{{[subsection][31][18]18.31}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.5}{{18.1844}{1111}{The closed selected collar}{equation.18.1844}{}}
\newlabel{iv:k106:eq:MC3.5@cref}{{[equation][1844][18]18.1844}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.6}{{18.1845}{1111}{The closed selected collar}{equation.18.1845}{}}
\newlabel{iv:k106:eq:MC3.6@cref}{{[equation][1845][18]18.1845}{[1][1111][]1111}{}{}{}}
\newlabel{iv:k106:eq:MC3.7}{{18.1846}{1112}{The closed selected collar}{equation.18.1846}{}}
\newlabel{iv:k106:eq:MC3.7@cref}{{[equation][1846][18]18.1846}{[1][1112][]1112}{}{}{}}
\newlabel{iv:k106:eq:MC3.8}{{18.1847}{1112}{The closed selected collar}{equation.18.1847}{}}
\newlabel{iv:k106:eq:MC3.8@cref}{{[equation][1847][18]18.1847}{[1][1112][]1112}{}{}{}}
\newlabel{iv:k106:part:MC3.3}{{18.31}{1112}{The normal clutch and Hopf cap}{section*.920}{}}
\newlabel{iv:k106:part:MC3.3@cref}{{[subsection][31][18]18.31}{[1][1112][]1112}{}{}{}}
\newlabel{iv:k106:eq:MC3.9}{{18.1848}{1112}{The normal clutch and Hopf cap}{equation.18.1848}{}}
\newlabel{iv:k106:eq:MC3.9@cref}{{[equation][1848][18]18.1848}{[1][1112][]1112}{}{}{}}
\newlabel{iv:k106:eq:MC3.10}{{18.1849}{1112}{The normal clutch and Hopf cap}{equation.18.1849}{}}
\newlabel{iv:k106:eq:MC3.10@cref}{{[equation][1849][18]18.1849}{[1][1112][]1112}{}{}{}}
\newlabel{iv:k106:eq:MC3.11}{{18.1850}{1113}{The normal clutch and Hopf cap}{equation.18.1850}{}}
\newlabel{iv:k106:eq:MC3.11@cref}{{[equation][1850][18]18.1850}{[1][1112][]1113}{}{}{}}
\newlabel{iv:k106:eq:MC3.11a}{{18.1851}{1113}{The normal clutch and Hopf cap}{equation.18.1851}{}}
\newlabel{iv:k106:eq:MC3.11a@cref}{{[equation][1851][18]18.1851}{[1][1113][]1113}{}{}{}}
\newlabel{iv:k106:part:MC3.4}{{18.31}{1114}{Integral determinant and tangent pairings}{section*.922}{}}
\newlabel{iv:k106:part:MC3.4@cref}{{[subsection][31][18]18.31}{[1][1113][]1114}{}{}{}}
\newlabel{iv:k106:eq:MC3.12}{{18.1852}{1114}{Integral determinant and tangent pairings}{equation.18.1852}{}}
\newlabel{iv:k106:eq:MC3.12@cref}{{[equation][1852][18]18.1852}{[1][1114][]1114}{}{}{}}
\newlabel{iv:k106:eq:MC3.13}{{18.1853}{1114}{Integral determinant and tangent pairings}{equation.18.1853}{}}
\newlabel{iv:k106:eq:MC3.13@cref}{{[equation][1853][18]18.1853}{[1][1114][]1114}{}{}{}}
\newlabel{iv:k106:eq:MC3.14}{{18.1854}{1114}{Integral determinant and tangent pairings}{equation.18.1854}{}}
\newlabel{iv:k106:eq:MC3.14@cref}{{[equation][1854][18]18.1854}{[1][1114][]1114}{}{}{}}
\newlabel{iv:k106:part:MC3.5}{{18.31}{1114}{The fixed-source reference face}{section*.924}{}}
\newlabel{iv:k106:part:MC3.5@cref}{{[subsection][31][18]18.31}{[1][1114][]1114}{}{}{}}
\newlabel{iv:k106:eq:MC3.15}{{18.1855}{1115}{The fixed-source reference face}{equation.18.1855}{}}
\newlabel{iv:k106:eq:MC3.15@cref}{{[equation][1855][18]18.1855}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:part:MC3.6}{{18.31}{1115}{The capped normal expression}{section*.926}{}}
\newlabel{iv:k106:part:MC3.6@cref}{{[subsection][31][18]18.31}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:eq:MC3.16}{{18.1856}{1115}{The capped normal expression}{equation.18.1856}{}}
\newlabel{iv:k106:eq:MC3.16@cref}{{[equation][1856][18]18.1856}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:eq:MC3.17}{{18.1857}{1115}{The capped normal expression}{equation.18.1857}{}}
\newlabel{iv:k106:eq:MC3.17@cref}{{[equation][1857][18]18.1857}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:eq:MC3.18}{{18.1858}{1115}{The capped normal expression}{equation.18.1858}{}}
\newlabel{iv:k106:eq:MC3.18@cref}{{[equation][1858][18]18.1858}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:part:ASI3.1}{{18.31}{1115}{Compactness of the period atlas}{section*.928}{}}
\newlabel{iv:k106:part:ASI3.1@cref}{{[subsection][31][18]18.31}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:part:compactness}{{18.31}{1115}{Compactness of the period atlas}{section*.928}{}}
\newlabel{iv:k106:part:compactness@cref}{{[subsection][31][18]18.31}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:eq:ASI3.1}{{18.1859}{1115}{Compactness of the period atlas}{equation.18.1859}{}}
\newlabel{iv:k106:eq:ASI3.1@cref}{{[equation][1859][18]18.1859}{[1][1115][]1115}{}{}{}}
\newlabel{iv:k106:eq:ASI3.2}{{18.1860}{1116}{Compactness of the period atlas}{equation.18.1860}{}}
\newlabel{iv:k106:eq:ASI3.2@cref}{{[equation][1860][18]18.1860}{[1][1116][]1116}{}{}{}}
\newlabel{iv:k106:eq:ASI3.3}{{18.1861}{1116}{Compactness of the period atlas}{equation.18.1861}{}}
\newlabel{iv:k106:eq:ASI3.3@cref}{{[equation][1861][18]18.1861}{[1][1116][]1116}{}{}{}}
\newlabel{iv:k106:part:ASI3.2}{{18.31}{1117}{The reference and side-boundary map}{section*.930}{}}
\newlabel{iv:k106:part:ASI3.2@cref}{{[subsection][31][18]18.31}{[1][1117][]1117}{}{}{}}
\newlabel{iv:k106:part:exterior}{{18.31}{1117}{The reference and side-boundary map}{section*.930}{}}
\newlabel{iv:k106:part:exterior@cref}{{[subsection][31][18]18.31}{[1][1117][]1117}{}{}{}}
\newlabel{iv:k106:part:ASI3.3}{{18.31}{1117}{Selected product caps and the fixed components}{section*.932}{}}
\newlabel{iv:k106:part:ASI3.3@cref}{{[subsection][31][18]18.31}{[1][1117][]1117}{}{}{}}
\newlabel{iv:k106:eq:ASI3.4}{{18.1862}{1118}{Selected product caps and the fixed components}{equation.18.1862}{}}
\newlabel{iv:k106:eq:ASI3.4@cref}{{[equation][1862][18]18.1862}{[1][1118][]1118}{}{}{}}
\newlabel{iv:k106:part:ASI3.4}{{18.31}{1118}{Physical Stokes and the Jin parameter map}{section*.934}{}}
\newlabel{iv:k106:part:ASI3.4@cref}{{[subsection][31][18]18.31}{[1][1118][]1118}{}{}{}}
\newlabel{iv:k106:part:physical}{{18.31}{1118}{Physical Stokes and the Jin parameter map}{section*.934}{}}
\newlabel{iv:k106:part:physical@cref}{{[subsection][31][18]18.31}{[1][1118][]1118}{}{}{}}
\newlabel{iv:k106:eq:ASI3.5}{{18.1863}{1118}{Physical Stokes and the Jin parameter map}{equation.18.1863}{}}
\newlabel{iv:k106:eq:ASI3.5@cref}{{[equation][1863][18]18.1863}{[1][1118][]1118}{}{}{}}
\newlabel{iv:k106:eq:ASI3.6}{{18.1864}{1118}{Physical Stokes and the Jin parameter map}{equation.18.1864}{}}
\newlabel{iv:k106:eq:ASI3.6@cref}{{[equation][1864][18]18.1864}{[1][1118][]1118}{}{}{}}
\newlabel{iv:k106:eq:ASI3.7}{{18.1865}{1119}{Physical Stokes and the Jin parameter map}{equation.18.1865}{}}
\newlabel{iv:k106:eq:ASI3.7@cref}{{[equation][1865][18]18.1865}{[1][1119][]1119}{}{}{}}
\newlabel{iv:k106:part:ASI3.5}{{18.31}{1119}{The coupled and fixed-scalar parameter square}{section*.936}{}}
\newlabel{iv:k106:part:ASI3.5@cref}{{[subsection][31][18]18.31}{[1][1119][]1119}{}{}{}}
\newlabel{iv:k106:part:parameter-square}{{18.31}{1119}{The coupled and fixed-scalar parameter square}{section*.936}{}}
\newlabel{iv:k106:part:parameter-square@cref}{{[subsection][31][18]18.31}{[1][1119][]1119}{}{}{}}
\newlabel{iv:k106:eq:ASI3.8}{{18.1866}{1119}{The coupled and fixed-scalar parameter square}{equation.18.1866}{}}
\newlabel{iv:k106:eq:ASI3.8@cref}{{[equation][1866][18]18.1866}{[1][1119][]1119}{}{}{}}
\newlabel{iv:k106:eq:ASI3.8a}{{18.1867}{1119}{The coupled and fixed-scalar parameter square}{equation.18.1867}{}}
\newlabel{iv:k106:eq:ASI3.8a@cref}{{[equation][1867][18]18.1867}{[1][1119][]1119}{}{}{}}
\newlabel{iv:k106:eq:ASI3.8b}{{18.1868}{1120}{The coupled and fixed-scalar parameter square}{equation.18.1868}{}}
\newlabel{iv:k106:eq:ASI3.8b@cref}{{[equation][1868][18]18.1868}{[1][1120][]1120}{}{}{}}
\newlabel{iv:k106:eq:ASI3.8c}{{18.1869}{1120}{The coupled and fixed-scalar parameter square}{equation.18.1869}{}}
\newlabel{iv:k106:eq:ASI3.8c@cref}{{[equation][1869][18]18.1869}{[1][1120][]1120}{}{}{}}
\newlabel{iv:k106:eq:ASI3.8d}{{18.1870}{1120}{The coupled and fixed-scalar parameter square}{equation.18.1870}{}}
\newlabel{iv:k106:eq:ASI3.8d@cref}{{[equation][1870][18]18.1870}{[1][1120][]1120}{}{}{}}
\newlabel{iv:k106:eq:ASI3.9}{{18.1871}{1120}{The coupled and fixed-scalar parameter square}{equation.18.1871}{}}
\newlabel{iv:k106:eq:ASI3.9@cref}{{[equation][1871][18]18.1871}{[1][1120][]1120}{}{}{}}
\newlabel{iv:k106:part:ASI3.6}{{18.31}{1121}{The ordered branch generators}{section*.938}{}}
\newlabel{iv:k106:part:ASI3.6@cref}{{[subsection][31][18]18.31}{[1][1120][]1121}{}{}{}}
\newlabel{iv:k106:part:IC2.1}{{18.31}{1121}{The boundary map after the cap product}{section*.940}{}}
\newlabel{iv:k106:part:IC2.1@cref}{{[subsection][31][18]18.31}{[1][1121][]1121}{}{}{}}
\newlabel{iv:k106:part:chern}{{18.31}{1121}{The boundary map after the cap product}{section*.940}{}}
\newlabel{iv:k106:part:chern@cref}{{[subsection][31][18]18.31}{[1][1121][]1121}{}{}{}}
\newlabel{iv:k106:eq:IC2.2}{{18.1872}{1121}{The boundary map after the cap product}{equation.18.1872}{}}
\newlabel{iv:k106:eq:IC2.2@cref}{{[equation][1872][18]18.1872}{[1][1121][]1121}{}{}{}}
\newlabel{iv:k106:eq:IC2.3}{{18.1873}{1121}{The boundary map after the cap product}{equation.18.1873}{}}
\newlabel{iv:k106:eq:IC2.3@cref}{{[equation][1873][18]18.1873}{[1][1121][]1121}{}{}{}}
\newlabel{iv:k106:part:IC2.2}{{18.31}{1121}{Collision coefficients and divisor lines}{section*.942}{}}
\newlabel{iv:k106:part:IC2.2@cref}{{[subsection][31][18]18.31}{[1][1121][]1121}{}{}{}}
\newlabel{iv:k106:eq:IC2.4}{{18.1874}{1122}{Collision coefficients and divisor lines}{equation.18.1874}{}}
\newlabel{iv:k106:eq:IC2.4@cref}{{[equation][1874][18]18.1874}{[1][1121][]1122}{}{}{}}
\newlabel{iv:k106:eq:IC2.5}{{18.1875}{1122}{Collision coefficients and divisor lines}{equation.18.1875}{}}
\newlabel{iv:k106:eq:IC2.5@cref}{{[equation][1875][18]18.1875}{[1][1122][]1122}{}{}{}}
\newlabel{iv:k106:eq:IC2.6}{{18.1876}{1122}{Collision coefficients and divisor lines}{equation.18.1876}{}}
\newlabel{iv:k106:eq:IC2.6@cref}{{[equation][1876][18]18.1876}{[1][1122][]1122}{}{}{}}
\newlabel{iv:k106:part:IC2.3}{{18.31}{1122}{Cap replacement and the closed surface}{section*.944}{}}
\newlabel{iv:k106:part:IC2.3@cref}{{[subsection][31][18]18.31}{[1][1122][]1122}{}{}{}}
\newlabel{iv:k106:eq:IC2.7}{{18.1877}{1122}{Cap replacement and the closed surface}{equation.18.1877}{}}
\newlabel{iv:k106:eq:IC2.7@cref}{{[equation][1877][18]18.1877}{[1][1122][]1122}{}{}{}}
\newlabel{iv:k106:eq:IC2.8}{{18.1878}{1123}{Cap replacement and the closed surface}{equation.18.1878}{}}
\newlabel{iv:k106:eq:IC2.8@cref}{{[equation][1878][18]18.1878}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:part:IC2.4}{{18.31}{1123}{The collision roots and parameter coefficients}{section*.946}{}}
\newlabel{iv:k106:part:IC2.4@cref}{{[subsection][31][18]18.31}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:eq:IC2.9}{{18.1879}{1123}{The collision roots and parameter coefficients}{equation.18.1879}{}}
\newlabel{iv:k106:eq:IC2.9@cref}{{[equation][1879][18]18.1879}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:eq:IC2.10}{{18.1880}{1123}{The collision roots and parameter coefficients}{equation.18.1880}{}}
\newlabel{iv:k106:eq:IC2.10@cref}{{[equation][1880][18]18.1880}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:part:IC2.5}{{18.31}{1123}{The fixed-source reference clutch}{section*.948}{}}
\newlabel{iv:k106:part:IC2.5@cref}{{[subsection][31][18]18.31}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:eq:IC2.11}{{18.1881}{1123}{The fixed-source reference clutch}{equation.18.1881}{}}
\newlabel{iv:k106:eq:IC2.11@cref}{{[equation][1881][18]18.1881}{[1][1123][]1123}{}{}{}}
\newlabel{iv:k106:eq:IC2.12}{{18.1882}{1124}{The fixed-source reference clutch}{equation.18.1882}{}}
\newlabel{iv:k106:eq:IC2.12@cref}{{[equation][1882][18]18.1882}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:part:IC2.6}{{18.31}{1124}{The initial integer pair}{section*.950}{}}
\newlabel{iv:k106:part:IC2.6@cref}{{[subsection][31][18]18.31}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:part:integer-pair}{{18.31}{1124}{The initial integer pair}{section*.950}{}}
\newlabel{iv:k106:part:integer-pair@cref}{{[subsection][31][18]18.31}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IC2.1}{{18.1883}{1124}{The initial integer pair}{equation.18.1883}{}}
\newlabel{iv:k106:eq:IC2.1@cref}{{[equation][1883][18]18.1883}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IC2.13}{{18.1884}{1124}{The initial integer pair}{equation.18.1884}{}}
\newlabel{iv:k106:eq:IC2.13@cref}{{[equation][1884][18]18.1884}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IC2.14}{{18.1885}{1124}{The initial integer pair}{equation.18.1885}{}}
\newlabel{iv:k106:eq:IC2.14@cref}{{[equation][1885][18]18.1885}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IC2.15}{{18.1886}{1124}{The initial integer pair}{equation.18.1886}{}}
\newlabel{iv:k106:eq:IC2.15@cref}{{[equation][1886][18]18.1886}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:part:IF3.1}{{18.31}{1124}{The fixed-scalar family and identity closing}{section*.952}{}}
\newlabel{iv:k106:part:IF3.1@cref}{{[subsection][31][18]18.31}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:part:native-source}{{18.31}{1124}{The fixed-scalar family and identity closing}{section*.952}{}}
\newlabel{iv:k106:part:native-source@cref}{{[subsection][31][18]18.31}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IF3.1}{{18.1887}{1124}{The fixed-scalar family and identity closing}{equation.18.1887}{}}
\newlabel{iv:k106:eq:IF3.1@cref}{{[equation][1887][18]18.1887}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IF3.2}{{18.1888}{1124}{The fixed-scalar family and identity closing}{equation.18.1888}{}}
\newlabel{iv:k106:eq:IF3.2@cref}{{[equation][1888][18]18.1888}{[1][1124][]1124}{}{}{}}
\newlabel{iv:k106:eq:IF3.3}{{18.1889}{1125}{The fixed-scalar family and identity closing}{equation.18.1889}{}}
\newlabel{iv:k106:eq:IF3.3@cref}{{[equation][1889][18]18.1889}{[1][1124][]1125}{}{}{}}
\newlabel{iv:k106:eq:IF3.4}{{18.1890}{1125}{The fixed-scalar family and identity closing}{equation.18.1890}{}}
\newlabel{iv:k106:eq:IF3.4@cref}{{[equation][1890][18]18.1890}{[1][1125][]1125}{}{}{}}
\newlabel{iv:k106:part:IF3.2}{{18.31}{1125}{The ordinary double and its normal inverse}{section*.954}{}}
\newlabel{iv:k106:part:IF3.2@cref}{{[subsection][31][18]18.31}{[1][1125][]1125}{}{}{}}
\newlabel{iv:k106:part:native-products}{{18.31}{1125}{The ordinary double and its normal inverse}{section*.954}{}}
\newlabel{iv:k106:part:native-products@cref}{{[subsection][31][18]18.31}{[1][1125][]1125}{}{}{}}
\newlabel{iv:k106:eq:IF3.5}{{18.1891}{1125}{The ordinary double and its normal inverse}{equation.18.1891}{}}
\newlabel{iv:k106:eq:IF3.5@cref}{{[equation][1891][18]18.1891}{[1][1125][]1125}{}{}{}}
\newlabel{iv:k106:eq:IF3.6}{{18.1892}{1125}{The ordinary double and its normal inverse}{equation.18.1892}{}}
\newlabel{iv:k106:eq:IF3.6@cref}{{[equation][1892][18]18.1892}{[1][1125][]1125}{}{}{}}
\newlabel{iv:k106:part:IF3.3}{{18.31}{1126}{The integral action and derivative prisms}{section*.956}{}}
\newlabel{iv:k106:part:IF3.3@cref}{{[subsection][31][18]18.31}{[1][1126][]1126}{}{}{}}
\newlabel{iv:k106:part:action-prisms}{{18.31}{1126}{The integral action and derivative prisms}{section*.957}{}}
\newlabel{iv:k106:part:action-prisms@cref}{{[subsection][31][18]18.31}{[1][1126][]1126}{}{}{}}
\newlabel{iv:k106:eq:IF3.7}{{18.1893}{1126}{The integral action and derivative prisms}{equation.18.1893}{}}
\newlabel{iv:k106:eq:IF3.7@cref}{{[equation][1893][18]18.1893}{[1][1126][]1126}{}{}{}}
\newlabel{iv:k106:eq:IF3.8}{{18.1894}{1126}{The integral action and derivative prisms}{equation.18.1894}{}}
\newlabel{iv:k106:eq:IF3.8@cref}{{[equation][1894][18]18.1894}{[1][1126][]1126}{}{}{}}
\newlabel{iv:k106:eq:IF3.9}{{18.1895}{1126}{The integral action and derivative prisms}{equation.18.1895}{}}
\newlabel{iv:k106:eq:IF3.9@cref}{{[equation][1895][18]18.1895}{[1][1126][]1126}{}{}{}}
\newlabel{iv:k106:eq:IF3.10}{{18.1896}{1127}{The integral action and derivative prisms}{equation.18.1896}{}}
\newlabel{iv:k106:eq:IF3.10@cref}{{[equation][1896][18]18.1896}{[1][1126][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.11}{{18.1897}{1127}{The integral action and derivative prisms}{equation.18.1897}{}}
\newlabel{iv:k106:eq:IF3.11@cref}{{[equation][1897][18]18.1897}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.12}{{18.1898}{1127}{The integral action and derivative prisms}{equation.18.1898}{}}
\newlabel{iv:k106:eq:IF3.12@cref}{{[equation][1898][18]18.1898}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:part:IF3.4}{{18.31}{1127}{The native product and relative square}{section*.959}{}}
\newlabel{iv:k106:part:IF3.4@cref}{{[subsection][31][18]18.31}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:part:native-ordinary}{{18.31}{1127}{The native product and relative square}{section*.959}{}}
\newlabel{iv:k106:part:native-ordinary@cref}{{[subsection][31][18]18.31}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.13}{{18.1899}{1127}{The native product and relative square}{equation.18.1899}{}}
\newlabel{iv:k106:eq:IF3.13@cref}{{[equation][1899][18]18.1899}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.14}{{18.1900}{1127}{The native product and relative square}{equation.18.1900}{}}
\newlabel{iv:k106:eq:IF3.14@cref}{{[equation][1900][18]18.1900}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.15}{{18.1901}{1127}{The native product and relative square}{equation.18.1901}{}}
\newlabel{iv:k106:eq:IF3.15@cref}{{[equation][1901][18]18.1901}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:part:IF3.5}{{18.31}{1127}{The Cox flop and central coordinate}{section*.961}{}}
\newlabel{iv:k106:part:IF3.5@cref}{{[subsection][31][18]18.31}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:part:cox-link}{{18.31}{1127}{The Cox flop and central coordinate}{section*.962}{}}
\newlabel{iv:k106:part:cox-link@cref}{{[subsection][31][18]18.31}{[1][1127][]1127}{}{}{}}
\newlabel{iv:k106:eq:IF3.16}{{18.1902}{1128}{The Cox flop and central coordinate}{equation.18.1902}{}}
\newlabel{iv:k106:eq:IF3.16@cref}{{[equation][1902][18]18.1902}{[1][1128][]1128}{}{}{}}
\newlabel{iv:k106:eq:IF3.17}{{18.1903}{1128}{The Cox flop and central coordinate}{equation.18.1903}{}}
\newlabel{iv:k106:eq:IF3.17@cref}{{[equation][1903][18]18.1903}{[1][1128][]1128}{}{}{}}
\newlabel{iv:k106:eq:IF3.18}{{18.1904}{1128}{The Cox flop and central coordinate}{equation.18.1904}{}}
\newlabel{iv:k106:eq:IF3.18@cref}{{[equation][1904][18]18.1904}{[1][1128][]1128}{}{}{}}
\newlabel{iv:k106:eq:IF3.19}{{18.1905}{1129}{The Cox flop and central coordinate}{equation.18.1905}{}}
\newlabel{iv:k106:eq:IF3.19@cref}{{[equation][1905][18]18.1905}{[1][1129][]1129}{}{}{}}
\newlabel{iv:k106:part:IF3.6}{{18.31}{1129}{The physical pair and ordered generators}{section*.964}{}}
\newlabel{iv:k106:part:IF3.6@cref}{{[subsection][31][18]18.31}{[1][1129][]1129}{}{}{}}
\newlabel{iv:k106:part:pair-dictionary}{{18.31}{1129}{The physical pair and ordered generators}{section*.964}{}}
\newlabel{iv:k106:part:pair-dictionary@cref}{{[subsection][31][18]18.31}{[1][1129][]1129}{}{}{}}
\newlabel{iv:k106:eq:IF3.20}{{18.1906}{1129}{The physical pair and ordered generators}{equation.18.1906}{}}
\newlabel{iv:k106:eq:IF3.20@cref}{{[equation][1906][18]18.1906}{[1][1129][]1129}{}{}{}}
\newlabel{iv:k106:eq:IF3.21}{{18.1907}{1130}{The physical pair and ordered generators}{equation.18.1907}{}}
\newlabel{iv:k106:eq:IF3.21@cref}{{[equation][1907][18]18.1907}{[1][1129][]1130}{}{}{}}
\newlabel{iv:k106:eq:IF3.22}{{18.1908}{1130}{The physical pair and ordered generators}{equation.18.1908}{}}
\newlabel{iv:k106:eq:IF3.22@cref}{{[equation][1908][18]18.1908}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:part:VI3.1}{{18.31}{1130}{Vertical characters, periods and cap maps}{section*.966}{}}
\newlabel{iv:k106:part:VI3.1@cref}{{[subsection][31][18]18.31}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:part:vertical-native}{{18.31}{1130}{Vertical characters, periods and cap maps}{section*.966}{}}
\newlabel{iv:k106:part:vertical-native@cref}{{[subsection][31][18]18.31}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.2}{{18.1909}{1130}{Vertical characters, periods and cap maps}{equation.18.1909}{}}
\newlabel{iv:k106:eq:VI3.2@cref}{{[equation][1909][18]18.1909}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.3}{{18.1910}{1130}{Vertical characters, periods and cap maps}{equation.18.1910}{}}
\newlabel{iv:k106:eq:VI3.3@cref}{{[equation][1910][18]18.1910}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.4}{{18.1911}{1130}{Vertical characters, periods and cap maps}{equation.18.1911}{}}
\newlabel{iv:k106:eq:VI3.4@cref}{{[equation][1911][18]18.1911}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.5}{{18.1912}{1130}{Vertical characters, periods and cap maps}{equation.18.1912}{}}
\newlabel{iv:k106:eq:VI3.5@cref}{{[equation][1912][18]18.1912}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:part:VI3.2}{{18.31}{1130}{Single native products and their doubles}{section*.968}{}}
\newlabel{iv:k106:part:VI3.2@cref}{{[subsection][31][18]18.31}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.6}{{18.1913}{1130}{Single native products and their doubles}{equation.18.1913}{}}
\newlabel{iv:k106:eq:VI3.6@cref}{{[equation][1913][18]18.1913}{[1][1130][]1130}{}{}{}}
\newlabel{iv:k106:eq:VI3.7}{{18.1914}{1131}{Single native products and their doubles}{equation.18.1914}{}}
\newlabel{iv:k106:eq:VI3.7@cref}{{[equation][1914][18]18.1914}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:eq:VI3.8}{{18.1915}{1131}{Single native products and their doubles}{equation.18.1915}{}}
\newlabel{iv:k106:eq:VI3.8@cref}{{[equation][1915][18]18.1915}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:part:VI3.3}{{18.31}{1131}{The two native integral pairs}{section*.970}{}}
\newlabel{iv:k106:part:VI3.3@cref}{{[subsection][31][18]18.31}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:eq:VI3.9}{{18.1916}{1131}{The two native integral pairs}{equation.18.1916}{}}
\newlabel{iv:k106:eq:VI3.9@cref}{{[equation][1916][18]18.1916}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:eq:VI3.10}{{18.1917}{1131}{The two native integral pairs}{equation.18.1917}{}}
\newlabel{iv:k106:eq:VI3.10@cref}{{[equation][1917][18]18.1917}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:eq:VI3.11}{{18.1918}{1131}{The two native integral pairs}{equation.18.1918}{}}
\newlabel{iv:k106:eq:VI3.11@cref}{{[equation][1918][18]18.1918}{[1][1131][]1131}{}{}{}}
\newlabel{iv:k106:eq:VI3.12}{{18.1919}{1132}{The two native integral pairs}{equation.18.1919}{}}
\newlabel{iv:k106:eq:VI3.12@cref}{{[equation][1919][18]18.1919}{[1][1132][]1132}{}{}{}}
\newlabel{iv:k106:eq:VI3.13}{{18.1920}{1132}{The two native integral pairs}{equation.18.1920}{}}
\newlabel{iv:k106:eq:VI3.13@cref}{{[equation][1920][18]18.1920}{[1][1132][]1132}{}{}{}}
\newlabel{iv:k106:part:VI3.4}{{18.31}{1132}{Signed Cox and fan maps}{section*.972}{}}
\newlabel{iv:k106:part:VI3.4@cref}{{[subsection][31][18]18.31}{[1][1132][]1132}{}{}{}}
\newlabel{iv:k106:eq:VI3.14}{{18.1921}{1132}{Signed Cox and fan maps}{equation.18.1921}{}}
\newlabel{iv:k106:eq:VI3.14@cref}{{[equation][1921][18]18.1921}{[1][1132][]1132}{}{}{}}
\newlabel{iv:k106:eq:VI3.15}{{18.1922}{1132}{Signed Cox and fan maps}{equation.18.1922}{}}
\newlabel{iv:k106:eq:VI3.15@cref}{{[equation][1922][18]18.1922}{[1][1132][]1132}{}{}{}}
\newlabel{iv:k106:part:VI3.5}{{18.31}{1133}{The two integral recurrences}{section*.974}{}}
\newlabel{iv:k106:part:VI3.5@cref}{{[subsection][31][18]18.31}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:eq:VI3.16}{{18.1923}{1133}{The two integral recurrences}{equation.18.1923}{}}
\newlabel{iv:k106:eq:VI3.16@cref}{{[equation][1923][18]18.1923}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:eq:VI3.1}{{18.1924}{1133}{The two integral recurrences}{equation.18.1924}{}}
\newlabel{iv:k106:eq:VI3.1@cref}{{[equation][1924][18]18.1924}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:part:VI3.6}{{18.31}{1133}{The first fixed-edge flop}{section*.976}{}}
\newlabel{iv:k106:part:VI3.6@cref}{{[subsection][31][18]18.31}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:eq:VI3.17}{{18.1925}{1133}{The first fixed-edge flop}{equation.18.1925}{}}
\newlabel{iv:k106:eq:VI3.17@cref}{{[equation][1925][18]18.1925}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:part:IVP.1}{{18.31}{1133}{The vertical source map and deck squares}{section*.978}{}}
\newlabel{iv:k106:part:IVP.1@cref}{{[subsection][31][18]18.31}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:part:vertical-source}{{18.31}{1133}{The vertical source map and deck squares}{section*.978}{}}
\newlabel{iv:k106:part:vertical-source@cref}{{[subsection][31][18]18.31}{[1][1133][]1133}{}{}{}}
\newlabel{iv:k106:part:IVP.2}{{18.31}{1134}{The fixed graph and normal map}{section*.980}{}}
\newlabel{iv:k106:part:IVP.2@cref}{{[subsection][31][18]18.31}{[1][1134][]1134}{}{}{}}
\newlabel{iv:k106:eq:IVP.moment}{{18.1926}{1134}{The fixed graph and normal map}{equation.18.1926}{}}
\newlabel{iv:k106:eq:IVP.moment@cref}{{[equation][1926][18]18.1926}{[1][1134][]1134}{}{}{}}
\newlabel{iv:k106:eq:IVP.height}{{18.1927}{1135}{The fixed graph and normal map}{equation.18.1927}{}}
\newlabel{iv:k106:eq:IVP.height@cref}{{[equation][1927][18]18.1927}{[1][1134][]1135}{}{}{}}
\newlabel{iv:k106:part:IVP.3}{{18.31}{1135}{The line morphism and outer gauge}{section*.982}{}}
\newlabel{iv:k106:part:IVP.3@cref}{{[subsection][31][18]18.31}{[1][1135][]1135}{}{}{}}
\newlabel{iv:k106:part:vertical-line}{{18.31}{1135}{The line morphism and outer gauge}{section*.982}{}}
\newlabel{iv:k106:part:vertical-line@cref}{{[subsection][31][18]18.31}{[1][1135][]1135}{}{}{}}
\newlabel{iv:k106:part:IVP.4}{{18.31}{1136}{The tangent collar and source phase}{section*.984}{}}
\newlabel{iv:k106:part:IVP.4@cref}{{[subsection][31][18]18.31}{[1][1136][]1136}{}{}{}}
\newlabel{iv:k106:part:vertical-tangent}{{18.31}{1136}{The tangent collar and source phase}{section*.984}{}}
\newlabel{iv:k106:part:vertical-tangent@cref}{{[subsection][31][18]18.31}{[1][1136][]1136}{}{}{}}
\newlabel{iv:k106:part:IVP.5}{{18.31}{1137}{The four relative pairings}{section*.986}{}}
\newlabel{iv:k106:part:IVP.5@cref}{{[subsection][31][18]18.31}{[1][1137][]1137}{}{}{}}
\newlabel{iv:k106:part:IVP.6}{{18.31}{1138}{The Hopf cap and exterior Euler collar}{section*.988}{}}
\newlabel{iv:k106:part:IVP.6@cref}{{[subsection][31][18]18.31}{[1][1138][]1138}{}{}{}}
\newlabel{iv:k106:part:vertical-cap}{{18.31}{1138}{The Hopf cap and exterior Euler collar}{section*.988}{}}
\newlabel{iv:k106:part:vertical-cap@cref}{{[subsection][31][18]18.31}{[1][1138][]1138}{}{}{}}
\newlabel{iv:k106:part:IVP.7}{{18.31}{1139}{The vertical integer pair}{section*.990}{}}
\newlabel{iv:k106:part:IVP.7@cref}{{[subsection][31][18]18.31}{[1][1139][]1139}{}{}{}}
\newlabel{iv:k106:part:vertical-pair}{{18.31}{1139}{The vertical integer pair}{section*.990}{}}
\newlabel{iv:k106:part:vertical-pair@cref}{{[subsection][31][18]18.31}{[1][1139][]1139}{}{}{}}
\newlabel{iv:k106:part:AFI.1}{{18.31}{1140}{Characters and periods for an arbitrary basis}{section*.992}{}}
\newlabel{iv:k106:part:AFI.1@cref}{{[subsection][31][18]18.31}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:part:all-basis}{{18.31}{1140}{Characters and periods for an arbitrary basis}{section*.992}{}}
\newlabel{iv:k106:part:all-basis@cref}{{[subsection][31][18]18.31}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.1}{{18.1928}{1140}{Characters and periods for an arbitrary basis}{equation.18.1928}{}}
\newlabel{iv:k106:eq:AFI.1@cref}{{[equation][1928][18]18.1928}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.2}{{18.1929}{1140}{Characters and periods for an arbitrary basis}{equation.18.1929}{}}
\newlabel{iv:k106:eq:AFI.2@cref}{{[equation][1929][18]18.1929}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.3}{{18.1930}{1140}{Characters and periods for an arbitrary basis}{equation.18.1930}{}}
\newlabel{iv:k106:eq:AFI.3@cref}{{[equation][1930][18]18.1930}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.4}{{18.1931}{1140}{Characters and periods for an arbitrary basis}{equation.18.1931}{}}
\newlabel{iv:k106:eq:AFI.4@cref}{{[equation][1931][18]18.1931}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:part:AFI.2}{{18.31}{1140}{Doubled products and native coordinates}{section*.994}{}}
\newlabel{iv:k106:part:AFI.2@cref}{{[subsection][31][18]18.31}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.5}{{18.1932}{1140}{Doubled products and native coordinates}{equation.18.1932}{}}
\newlabel{iv:k106:eq:AFI.5@cref}{{[equation][1932][18]18.1932}{[1][1140][]1140}{}{}{}}
\newlabel{iv:k106:eq:AFI.6}{{18.1933}{1141}{Doubled products and native coordinates}{equation.18.1933}{}}
\newlabel{iv:k106:eq:AFI.6@cref}{{[equation][1933][18]18.1933}{[1][1140][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.7}{{18.1934}{1141}{Doubled products and native coordinates}{equation.18.1934}{}}
\newlabel{iv:k106:eq:AFI.7@cref}{{[equation][1934][18]18.1934}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.8}{{18.1935}{1141}{Doubled products and native coordinates}{equation.18.1935}{}}
\newlabel{iv:k106:eq:AFI.8@cref}{{[equation][1935][18]18.1935}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.9}{{18.1936}{1141}{Doubled products and native coordinates}{equation.18.1936}{}}
\newlabel{iv:k106:eq:AFI.9@cref}{{[equation][1936][18]18.1936}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:part:AFI.3}{{18.31}{1141}{The signed vertical seed}{section*.996}{}}
\newlabel{iv:k106:part:AFI.3@cref}{{[subsection][31][18]18.31}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.10}{{18.1937}{1141}{The signed vertical seed}{equation.18.1937}{}}
\newlabel{iv:k106:eq:AFI.10@cref}{{[equation][1937][18]18.1937}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.11}{{18.1938}{1141}{The signed vertical seed}{equation.18.1938}{}}
\newlabel{iv:k106:eq:AFI.11@cref}{{[equation][1938][18]18.1938}{[1][1141][]1141}{}{}{}}
\newlabel{iv:k106:eq:AFI.12}{{18.1939}{1142}{The signed vertical seed}{equation.18.1939}{}}
\newlabel{iv:k106:eq:AFI.12@cref}{{[equation][1939][18]18.1939}{[1][1141][]1142}{}{}{}}
\newlabel{iv:k106:eq:AFI.13}{{18.1940}{1142}{The signed vertical seed}{equation.18.1940}{}}
\newlabel{iv:k106:eq:AFI.13@cref}{{[equation][1940][18]18.1940}{[1][1142][]1142}{}{}{}}
\newlabel{iv:k106:eq:AFI.14}{{18.1941}{1142}{The signed vertical seed}{equation.18.1941}{}}
\newlabel{iv:k106:eq:AFI.14@cref}{{[equation][1941][18]18.1941}{[1][1142][]1142}{}{}{}}
\newlabel{iv:k106:eq:AFI.15}{{18.1942}{1142}{The signed vertical seed}{equation.18.1942}{}}
\newlabel{iv:k106:eq:AFI.15@cref}{{[equation][1942][18]18.1942}{[1][1142][]1142}{}{}{}}
\newlabel{iv:k106:part:AFI.4}{{18.31}{1142}{Canonical fan words and target reconstruction}{section*.998}{}}
\newlabel{iv:k106:part:AFI.4@cref}{{[subsection][31][18]18.31}{[1][1142][]1142}{}{}{}}
\newlabel{iv:k106:part:canonical-word}{{18.31}{1142}{Canonical fan words and target reconstruction}{section*.998}{}}
\newlabel{iv:k106:part:canonical-word@cref}{{[subsection][31][18]18.31}{[1][1142][]1142}{}{}{}}
\newlabel{iv:k106:eq:AFI.16}{{18.1943}{1144}{Canonical fan words and target reconstruction}{equation.18.1943}{}}
\newlabel{iv:k106:eq:AFI.16@cref}{{[equation][1943][18]18.1943}{[1][1143][]1144}{}{}{}}
\newlabel{iv:k106:eq:AFI.17}{{18.1944}{1144}{Canonical fan words and target reconstruction}{equation.18.1944}{}}
\newlabel{iv:k106:eq:AFI.17@cref}{{[equation][1944][18]18.1944}{[1][1144][]1144}{}{}{}}
\newlabel{iv:k106:eq:AFI.18}{{18.1945}{1144}{Canonical fan words and target reconstruction}{equation.18.1945}{}}
\newlabel{iv:k106:eq:AFI.18@cref}{{[equation][1945][18]18.1945}{[1][1144][]1144}{}{}{}}
\newlabel{iv:k106:part:AFI.5}{{18.31}{1144}{The finite image}{section*.1000}{}}
\newlabel{iv:k106:part:AFI.5@cref}{{[subsection][31][18]18.31}{[1][1144][]1144}{}{}{}}
\newlabel{iv:k106:part:AFI.6}{{18.31}{1144}{Witnesses for the twenty-eight classes}{section*.1002}{}}
\newlabel{iv:k106:part:AFI.6@cref}{{[subsection][31][18]18.31}{[1][1144][]1144}{}{}{}}
\newlabel{iv:k106:part:witnesses}{{18.31}{1144}{Witnesses for the twenty-eight classes}{section*.1002}{}}
\newlabel{iv:k106:part:witnesses@cref}{{[subsection][31][18]18.31}{[1][1144][]1144}{}{}{}}
\gdef \LT@xviii {\LT@entry 
    {1}{34.88875pt}\LT@entry 
    {1}{47.74895pt}\LT@entry 
    {1}{65.36119pt}\LT@entry 
    {1}{63.74971pt}}
\newlabel{iv:sec:k108-remainder}{{18.32}{1145}{Selected-\texorpdfstring {\(I_3\)}{I3} returns with reduced caps}{subsection.18.32}{}}
\newlabel{iv:sec:k108-remainder@cref}{{[subsection][32][18]18.32}{[1][1145][]1145}{}{}{}}
\newlabel{night:P3K.108}{{18.32}{1145}{Selected-\(I_3\) returns with reduced caps}{theorem.18.32}{}}
\newlabel{night:P3K.108@cref}{{[theorem][32][18]18.32}{[1][1145][]1145}{}{}{}}
\newlabel{iv:i3_all_reduced_caps}{{18.32}{1145}{Selected-\(I_3\) returns with reduced caps}{theorem.18.32}{}}
\newlabel{iv:i3_all_reduced_caps@cref}{{[theorem][32][18]18.32}{[1][1145][]1145}{}{}{}}
\newlabel{iv:k108:part:height}{{18.32}{1146}{The selected height and its root coefficient}{section*.1004}{}}
\newlabel{iv:k108:part:height@cref}{{[subsection][32][18]18.32}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:eq:ICAP.1}{{18.1946}{1146}{The selected height and its root coefficient}{equation.18.1946}{}}
\newlabel{iv:k108:eq:ICAP.1@cref}{{[equation][1946][18]18.1946}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:eq:ICAP.2}{{18.1947}{1146}{The selected height and its root coefficient}{equation.18.1947}{}}
\newlabel{iv:k108:eq:ICAP.2@cref}{{[equation][1947][18]18.1947}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:part:root}{{18.32}{1146}{The root source, resolution and division map}{section*.1006}{}}
\newlabel{iv:k108:part:root@cref}{{[subsection][32][18]18.32}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:eq:ICAP.3}{{18.1948}{1146}{The root source, resolution and division map}{equation.18.1948}{}}
\newlabel{iv:k108:eq:ICAP.3@cref}{{[equation][1948][18]18.1948}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:eq:ICAP.4}{{18.1949}{1146}{The root source, resolution and division map}{equation.18.1949}{}}
\newlabel{iv:k108:eq:ICAP.4@cref}{{[equation][1949][18]18.1949}{[1][1146][]1146}{}{}{}}
\newlabel{iv:k108:eq:ICAP.5}{{18.1950}{1147}{The root source, resolution and division map}{equation.18.1950}{}}
\newlabel{iv:k108:eq:ICAP.5@cref}{{[equation][1950][18]18.1950}{[1][1147][]1147}{}{}{}}
\newlabel{iv:k108:eq:ICAP.6}{{18.1951}{1147}{The root source, resolution and division map}{equation.18.1951}{}}
\newlabel{iv:k108:eq:ICAP.6@cref}{{[equation][1951][18]18.1951}{[1][1147][]1147}{}{}{}}
\newlabel{iv:k108:part:cartier}{{18.32}{1147}{The point line through coincidence}{section*.1008}{}}
\newlabel{iv:k108:part:cartier@cref}{{[subsection][32][18]18.32}{[1][1147][]1147}{}{}{}}
\newlabel{iv:k108:eq:graph-map}{{18.1952}{1147}{The point line through coincidence}{equation.18.1952}{}}
\newlabel{iv:k108:eq:graph-map@cref}{{[equation][1952][18]18.1952}{[1][1147][]1147}{}{}{}}
\newlabel{iv:k108:eq:ICAP.7}{{18.1953}{1148}{The point line through coincidence}{equation.18.1953}{}}
\newlabel{iv:k108:eq:ICAP.7@cref}{{[equation][1953][18]18.1953}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:ICAP.8}{{18.1954}{1148}{The point line through coincidence}{equation.18.1954}{}}
\newlabel{iv:k108:eq:ICAP.8@cref}{{[equation][1954][18]18.1954}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:part:norm}{{18.32}{1148}{The chord lift and its full norm}{section*.1010}{}}
\newlabel{iv:k108:part:norm@cref}{{[subsection][32][18]18.32}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:ICAP.9}{{18.1955}{1148}{The chord lift and its full norm}{equation.18.1955}{}}
\newlabel{iv:k108:eq:ICAP.9@cref}{{[equation][1955][18]18.1955}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:chord-inverse}{{18.1956}{1148}{The chord lift and its full norm}{equation.18.1956}{}}
\newlabel{iv:k108:eq:chord-inverse@cref}{{[equation][1956][18]18.1956}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:ICAP.10}{{18.1957}{1148}{The chord lift and its full norm}{equation.18.1957}{}}
\newlabel{iv:k108:eq:ICAP.10@cref}{{[equation][1957][18]18.1957}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:ICAP.11}{{18.1958}{1148}{The chord lift and its full norm}{equation.18.1958}{}}
\newlabel{iv:k108:eq:ICAP.11@cref}{{[equation][1958][18]18.1958}{[1][1148][]1148}{}{}{}}
\newlabel{iv:k108:eq:ICAP.12}{{18.1959}{1149}{The chord lift and its full norm}{equation.18.1959}{}}
\newlabel{iv:k108:eq:ICAP.12@cref}{{[equation][1959][18]18.1959}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:eq:primitive}{{18.1960}{1149}{The chord lift and its full norm}{equation.18.1960}{}}
\newlabel{iv:k108:eq:primitive@cref}{{[equation][1960][18]18.1960}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:part:annulus}{{18.32}{1149}{The annular map with its prescribed reference}{section*.1012}{}}
\newlabel{iv:k108:part:annulus@cref}{{[subsection][32][18]18.32}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:eq:annular-source}{{18.1961}{1149}{The annular map with its prescribed reference}{equation.18.1961}{}}
\newlabel{iv:k108:eq:annular-source@cref}{{[equation][1961][18]18.1961}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:eq:ICAP.13}{{18.1962}{1149}{The annular map with its prescribed reference}{equation.18.1962}{}}
\newlabel{iv:k108:eq:ICAP.13@cref}{{[equation][1962][18]18.1962}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:eq:ICAP.14}{{18.1963}{1149}{The annular map with its prescribed reference}{equation.18.1963}{}}
\newlabel{iv:k108:eq:ICAP.14@cref}{{[equation][1963][18]18.1963}{[1][1149][]1149}{}{}{}}
\newlabel{iv:k108:eq:cauchy}{{18.1964}{1150}{The annular map with its prescribed reference}{equation.18.1964}{}}
\newlabel{iv:k108:eq:cauchy@cref}{{[equation][1964][18]18.1964}{[1][1149][]1150}{}{}{}}
\newlabel{iv:k108:eq:ICAP.15}{{18.1965}{1150}{The annular map with its prescribed reference}{equation.18.1965}{}}
\newlabel{iv:k108:eq:ICAP.15@cref}{{[equation][1965][18]18.1965}{[1][1150][]1150}{}{}{}}
\newlabel{iv:k108:eq:annular-inverse}{{18.1966}{1150}{The annular map with its prescribed reference}{equation.18.1966}{}}
\newlabel{iv:k108:eq:annular-inverse@cref}{{[equation][1966][18]18.1966}{[1][1150][]1150}{}{}{}}
\newlabel{iv:k108:part:product}{{18.32}{1150}{Proper cap products with the common boundary}{section*.1014}{}}
\newlabel{iv:k108:part:product@cref}{{[subsection][32][18]18.32}{[1][1150][]1150}{}{}{}}
\newlabel{iv:k108:eq:ICAP.16}{{18.1967}{1150}{Proper cap products with the common boundary}{equation.18.1967}{}}
\newlabel{iv:k108:eq:ICAP.16@cref}{{[equation][1967][18]18.1967}{[1][1150][]1150}{}{}{}}
\newlabel{iv:k108:eq:cyclic-group}{{18.1968}{1151}{Proper cap products with the common boundary}{equation.18.1968}{}}
\newlabel{iv:k108:eq:cyclic-group@cref}{{[equation][1968][18]18.1968}{[1][1150][]1151}{}{}{}}
\newlabel{iv:k108:part:meridians}{{18.32}{1151}{Signed meridians and the sphere reference}{section*.1016}{}}
\newlabel{iv:k108:part:meridians@cref}{{[subsection][32][18]18.32}{[1][1151][]1151}{}{}{}}
\newlabel{iv:k108:eq:ICAP.17}{{18.1969}{1151}{Signed meridians and the sphere reference}{equation.18.1969}{}}
\newlabel{iv:k108:eq:ICAP.17@cref}{{[equation][1969][18]18.1969}{[1][1151][]1151}{}{}{}}
\newlabel{iv:k108:eq:ICAP.18}{{18.1970}{1152}{Signed meridians and the sphere reference}{equation.18.1970}{}}
\newlabel{iv:k108:eq:ICAP.18@cref}{{[equation][1970][18]18.1970}{[1][1152][]1152}{}{}{}}
\newlabel{iv:k108:part:characteristic}{{18.32}{1152}{The two characteristic integrals}{section*.1018}{}}
\newlabel{iv:k108:part:characteristic@cref}{{[subsection][32][18]18.32}{[1][1152][]1152}{}{}{}}
\newlabel{iv:k108:part:fans}{{18.32}{1153}{Every basis fan and the second marking}{section*.1020}{}}
\newlabel{iv:k108:part:fans@cref}{{[subsection][32][18]18.32}{[1][1152][]1153}{}{}{}}
\newlabel{iv:k108:eq:fan-cap}{{18.1971}{1153}{Every basis fan and the second marking}{equation.18.1971}{}}
\newlabel{iv:k108:eq:fan-cap@cref}{{[equation][1971][18]18.1971}{[1][1153][]1153}{}{}{}}
\newlabel{iv:k108:eq:ICAP.19}{{18.1972}{1153}{Every basis fan and the second marking}{equation.18.1972}{}}
\newlabel{iv:k108:eq:ICAP.19@cref}{{[equation][1972][18]18.1972}{[1][1153][]1153}{}{}{}}
\newlabel{iv:sec:k107-remainder}{{18.33}{1154}{Order-three returns with good caps}{subsection.18.33}{}}
\newlabel{iv:sec:k107-remainder@cref}{{[subsection][33][18]18.33}{[1][1153][]1154}{}{}{}}
\newlabel{night:P3K.107}{{18.33}{1154}{Order-three returns with good caps}{theorem.18.33}{}}
\newlabel{night:P3K.107@cref}{{[theorem][33][18]18.33}{[1][1153][]1154}{}{}{}}
\newlabel{iv:k107:part:selected-source}{{18.33}{1155}{The selected nodal source}{section*.1021}{}}
\newlabel{iv:k107:part:selected-source@cref}{{[subsection][33][18]18.33}{[1][1155][]1155}{}{}{}}
\newlabel{iv:k107:part:tate}{{18.33}{1155}{The full two-parameter Tate map}{section*.1022}{}}
\newlabel{iv:k107:part:tate@cref}{{[subsection][33][18]18.33}{[1][1155][]1155}{}{}{}}
\newlabel{iv:k107:eq:E81.1}{{18.1973}{1155}{The full two-parameter Tate map}{equation.18.1973}{}}
\newlabel{iv:k107:eq:E81.1@cref}{{[equation][1973][18]18.1973}{[1][1155][]1155}{}{}{}}
\newlabel{iv:k107:eq:E81.2}{{18.1974}{1156}{The full two-parameter Tate map}{equation.18.1974}{}}
\newlabel{iv:k107:eq:E81.2@cref}{{[equation][1974][18]18.1974}{[1][1155][]1156}{}{}{}}
\newlabel{iv:k107:eq:E81.3}{{18.1975}{1156}{The full two-parameter Tate map}{equation.18.1975}{}}
\newlabel{iv:k107:eq:E81.3@cref}{{[equation][1975][18]18.1975}{[1][1156][]1156}{}{}{}}
\newlabel{iv:k107:eq:E81.4}{{18.1976}{1156}{The full two-parameter Tate map}{equation.18.1976}{}}
\newlabel{iv:k107:eq:E81.4@cref}{{[equation][1976][18]18.1976}{[1][1156][]1156}{}{}{}}
\newlabel{iv:k107:eq:E81.5}{{18.1977}{1156}{The full two-parameter Tate map}{equation.18.1977}{}}
\newlabel{iv:k107:eq:E81.5@cref}{{[equation][1977][18]18.1977}{[1][1156][]1156}{}{}{}}
\newlabel{iv:k107:eq:E81.6}{{18.1978}{1156}{The full two-parameter Tate map}{equation.18.1978}{}}
\newlabel{iv:k107:eq:E81.6@cref}{{[equation][1978][18]18.1978}{[1][1156][]1156}{}{}{}}
\newlabel{iv:k107:eq:E81.7}{{18.1979}{1157}{The full two-parameter Tate map}{equation.18.1979}{}}
\newlabel{iv:k107:eq:E81.7@cref}{{[equation][1979][18]18.1979}{[1][1157][]1157}{}{}{}}
\newlabel{iv:k107:eq:E81.8}{{18.1980}{1157}{The full two-parameter Tate map}{equation.18.1980}{}}
\newlabel{iv:k107:eq:E81.8@cref}{{[equation][1980][18]18.1980}{[1][1157][]1157}{}{}{}}
\newlabel{iv:k107:eq:E81.10}{{18.1981}{1157}{The full two-parameter Tate map}{equation.18.1981}{}}
\newlabel{iv:k107:eq:E81.10@cref}{{[equation][1981][18]18.1981}{[1][1157][]1157}{}{}{}}
\newlabel{iv:k107:eq:E81.9}{{18.1982}{1157}{The full two-parameter Tate map}{equation.18.1982}{}}
\newlabel{iv:k107:eq:E81.9@cref}{{[equation][1982][18]18.1982}{[1][1157][]1157}{}{}{}}
\newlabel{iv:k107:part:source}{{18.33}{1158}{The point line and all signed good caps}{section*.1023}{}}
\newlabel{iv:k107:part:source@cref}{{[subsection][33][18]18.33}{[1][1157][]1158}{}{}{}}
\newlabel{iv:k107:part:miller}{{18.33}{1158}{The six chronological Miller factors}{section*.1024}{}}
\newlabel{iv:k107:part:miller@cref}{{[subsection][33][18]18.33}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.1}{{18.1983}{1158}{The six chronological Miller factors}{equation.18.1983}{}}
\newlabel{iv:k107:eq:OG.1@cref}{{[equation][1983][18]18.1983}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.2}{{18.1984}{1158}{The six chronological Miller factors}{equation.18.1984}{}}
\newlabel{iv:k107:eq:OG.2@cref}{{[equation][1984][18]18.1984}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.3}{{18.1985}{1158}{The six chronological Miller factors}{equation.18.1985}{}}
\newlabel{iv:k107:eq:OG.3@cref}{{[equation][1985][18]18.1985}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:part:good-root}{{18.33}{1158}{The good root and Cartier correction}{section*.1025}{}}
\newlabel{iv:k107:part:good-root@cref}{{[subsection][33][18]18.33}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.4}{{18.1986}{1158}{The good root and Cartier correction}{equation.18.1986}{}}
\newlabel{iv:k107:eq:OG.4@cref}{{[equation][1986][18]18.1986}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.5}{{18.1987}{1158}{The good root and Cartier correction}{equation.18.1987}{}}
\newlabel{iv:k107:eq:OG.5@cref}{{[equation][1987][18]18.1987}{[1][1158][]1158}{}{}{}}
\newlabel{iv:k107:eq:OG.6}{{18.1988}{1159}{The good root and Cartier correction}{equation.18.1988}{}}
\newlabel{iv:k107:eq:OG.6@cref}{{[equation][1988][18]18.1988}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:part:root-lift}{{18.33}{1159}{The full chord lift and its norm}{section*.1026}{}}
\newlabel{iv:k107:part:root-lift@cref}{{[subsection][33][18]18.33}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:eq:OG.7}{{18.1989}{1159}{The full chord lift and its norm}{equation.18.1989}{}}
\newlabel{iv:k107:eq:OG.7@cref}{{[equation][1989][18]18.1989}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:eq:OG.8}{{18.1990}{1159}{The full chord lift and its norm}{equation.18.1990}{}}
\newlabel{iv:k107:eq:OG.8@cref}{{[equation][1990][18]18.1990}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:eq:OG.9}{{18.1991}{1159}{The full chord lift and its norm}{equation.18.1991}{}}
\newlabel{iv:k107:eq:OG.9@cref}{{[equation][1991][18]18.1991}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:eq:OG.10}{{18.1992}{1159}{The full chord lift and its norm}{equation.18.1992}{}}
\newlabel{iv:k107:eq:OG.10@cref}{{[equation][1992][18]18.1992}{[1][1159][]1159}{}{}{}}
\newlabel{iv:k107:eq:OG.11}{{18.1993}{1160}{The full chord lift and its norm}{equation.18.1993}{}}
\newlabel{iv:k107:eq:OG.11@cref}{{[equation][1993][18]18.1993}{[1][1160][]1160}{}{}{}}
\newlabel{iv:k107:part:annulus}{{18.33}{1160}{The annular maps and cap products}{section*.1027}{}}
\newlabel{iv:k107:part:annulus@cref}{{[subsection][33][18]18.33}{[1][1160][]1160}{}{}{}}
\newlabel{iv:k107:eq:OG.12}{{18.1994}{1160}{The annular maps and cap products}{equation.18.1994}{}}
\newlabel{iv:k107:eq:OG.12@cref}{{[equation][1994][18]18.1994}{[1][1160][]1160}{}{}{}}
\newlabel{iv:k107:eq:OG.13}{{18.1995}{1160}{The annular maps and cap products}{equation.18.1995}{}}
\newlabel{iv:k107:eq:OG.13@cref}{{[equation][1995][18]18.1995}{[1][1160][]1160}{}{}{}}
\newlabel{iv:k107:part:tate-periods}{{18.33}{1161}{The complete two-parameter periods}{section*.1028}{}}
\newlabel{iv:k107:part:tate-periods@cref}{{[subsection][33][18]18.33}{[1][1161][]1161}{}{}{}}
\newlabel{iv:k107:eq:OG.14}{{18.1996}{1161}{The complete two-parameter periods}{equation.18.1996}{}}
\newlabel{iv:k107:eq:OG.14@cref}{{[equation][1996][18]18.1996}{[1][1161][]1161}{}{}{}}
\newlabel{iv:k107:eq:OG.15}{{18.1997}{1162}{The complete two-parameter periods}{equation.18.1997}{}}
\newlabel{iv:k107:eq:OG.15@cref}{{[equation][1997][18]18.1997}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.16}{{18.1998}{1162}{The complete two-parameter periods}{equation.18.1998}{}}
\newlabel{iv:k107:eq:OG.16@cref}{{[equation][1998][18]18.1998}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:part:point-periods}{{18.33}{1162}{The point coefficient and endpoint periods}{section*.1029}{}}
\newlabel{iv:k107:part:point-periods@cref}{{[subsection][33][18]18.33}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.17}{{18.1999}{1162}{The point coefficient and endpoint periods}{equation.18.1999}{}}
\newlabel{iv:k107:eq:OG.17@cref}{{[equation][1999][18]18.1999}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.18}{{18.2000}{1162}{The point coefficient and endpoint periods}{equation.18.2000}{}}
\newlabel{iv:k107:eq:OG.18@cref}{{[equation][2000][18]18.2000}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.19}{{18.2001}{1162}{The point coefficient and endpoint periods}{equation.18.2001}{}}
\newlabel{iv:k107:eq:OG.19@cref}{{[equation][2001][18]18.2001}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.20}{{18.2002}{1162}{The point coefficient and endpoint periods}{equation.18.2002}{}}
\newlabel{iv:k107:eq:OG.20@cref}{{[equation][2002][18]18.2002}{[1][1162][]1162}{}{}{}}
\newlabel{iv:k107:eq:OG.21}{{18.2003}{1163}{The point coefficient and endpoint periods}{equation.18.2003}{}}
\newlabel{iv:k107:eq:OG.21@cref}{{[equation][2003][18]18.2003}{[1][1162][]1163}{}{}{}}
\newlabel{iv:k107:eq:OG.22}{{18.2004}{1163}{The point coefficient and endpoint periods}{equation.18.2004}{}}
\newlabel{iv:k107:eq:OG.22@cref}{{[equation][2004][18]18.2004}{[1][1162][]1163}{}{}{}}
\newlabel{iv:k107:eq:OG.23}{{18.2005}{1163}{The point coefficient and endpoint periods}{equation.18.2005}{}}
\newlabel{iv:k107:eq:OG.23@cref}{{[equation][2005][18]18.2005}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OG.24}{{18.2006}{1163}{The point coefficient and endpoint periods}{equation.18.2006}{}}
\newlabel{iv:k107:eq:OG.24@cref}{{[equation][2006][18]18.2006}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:part:periods}{{18.33}{1163}{The ordinary and endpoint period dictionary}{section*.1030}{}}
\newlabel{iv:k107:part:periods@cref}{{[subsection][33][18]18.33}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OM.1}{{18.2007}{1163}{The ordinary and endpoint period dictionary}{equation.18.2007}{}}
\newlabel{iv:k107:eq:OM.1@cref}{{[equation][2007][18]18.2007}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OM.2}{{18.2008}{1163}{The ordinary and endpoint period dictionary}{equation.18.2008}{}}
\newlabel{iv:k107:eq:OM.2@cref}{{[equation][2008][18]18.2008}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OM.3}{{18.2009}{1163}{The ordinary and endpoint period dictionary}{equation.18.2009}{}}
\newlabel{iv:k107:eq:OM.3@cref}{{[equation][2009][18]18.2009}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OM.4}{{18.2010}{1163}{The ordinary and endpoint period dictionary}{equation.18.2010}{}}
\newlabel{iv:k107:eq:OM.4@cref}{{[equation][2010][18]18.2010}{[1][1163][]1163}{}{}{}}
\newlabel{iv:k107:eq:OM.5}{{18.2011}{1164}{The ordinary and endpoint period dictionary}{equation.18.2011}{}}
\newlabel{iv:k107:eq:OM.5@cref}{{[equation][2011][18]18.2011}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OM.6}{{18.2012}{1164}{The ordinary and endpoint period dictionary}{equation.18.2012}{}}
\newlabel{iv:k107:eq:OM.6@cref}{{[equation][2012][18]18.2012}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OM.7}{{18.2013}{1164}{The ordinary and endpoint period dictionary}{equation.18.2013}{}}
\newlabel{iv:k107:eq:OM.7@cref}{{[equation][2013][18]18.2013}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OM.8}{{18.2014}{1164}{The ordinary and endpoint period dictionary}{equation.18.2014}{}}
\newlabel{iv:k107:eq:OM.8@cref}{{[equation][2014][18]18.2014}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:part:native-zero}{{18.33}{1164}{The native zero model}{section*.1031}{}}
\newlabel{iv:k107:part:native-zero@cref}{{[subsection][33][18]18.33}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:part:zero-characters}{{18.33}{1164}{The zero character and period maps}{section*.1032}{}}
\newlabel{iv:k107:part:zero-characters@cref}{{[subsection][33][18]18.33}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OZ.1}{{18.2015}{1164}{The zero character and period maps}{equation.18.2015}{}}
\newlabel{iv:k107:eq:OZ.1@cref}{{[equation][2015][18]18.2015}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OZ.2}{{18.2016}{1164}{The zero character and period maps}{equation.18.2016}{}}
\newlabel{iv:k107:eq:OZ.2@cref}{{[equation][2016][18]18.2016}{[1][1164][]1164}{}{}{}}
\newlabel{iv:k107:eq:OZ.3}{{18.2017}{1165}{The zero character and period maps}{equation.18.2017}{}}
\newlabel{iv:k107:eq:OZ.3@cref}{{[equation][2017][18]18.2017}{[1][1164][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.4}{{18.2018}{1165}{The zero character and period maps}{equation.18.2018}{}}
\newlabel{iv:k107:eq:OZ.4@cref}{{[equation][2018][18]18.2018}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.5}{{18.2019}{1165}{The zero character and period maps}{equation.18.2019}{}}
\newlabel{iv:k107:eq:OZ.5@cref}{{[equation][2019][18]18.2019}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:part:zero-region}{{18.33}{1165}{The zero fundamental region}{section*.1033}{}}
\newlabel{iv:k107:part:zero-region@cref}{{[subsection][33][18]18.33}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.6}{{18.2020}{1165}{The zero fundamental region}{equation.18.2020}{}}
\newlabel{iv:k107:eq:OZ.6@cref}{{[equation][2020][18]18.2020}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.7}{{18.2021}{1165}{The zero fundamental region}{equation.18.2021}{}}
\newlabel{iv:k107:eq:OZ.7@cref}{{[equation][2021][18]18.2021}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.8}{{18.2022}{1165}{The zero fundamental region}{equation.18.2022}{}}
\newlabel{iv:k107:eq:OZ.8@cref}{{[equation][2022][18]18.2022}{[1][1165][]1165}{}{}{}}
\newlabel{iv:k107:eq:OZ.9}{{18.2023}{1166}{The zero fundamental region}{equation.18.2023}{}}
\newlabel{iv:k107:eq:OZ.9@cref}{{[equation][2023][18]18.2023}{[1][1165][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.10}{{18.2024}{1166}{The zero fundamental region}{equation.18.2024}{}}
\newlabel{iv:k107:eq:OZ.10@cref}{{[equation][2024][18]18.2024}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:part:zero-maps}{{18.33}{1166}{The zero affine and period morphisms}{section*.1034}{}}
\newlabel{iv:k107:part:zero-maps@cref}{{[subsection][33][18]18.33}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.11}{{18.2025}{1166}{The zero affine and period morphisms}{equation.18.2025}{}}
\newlabel{iv:k107:eq:OZ.11@cref}{{[equation][2025][18]18.2025}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.12}{{18.2026}{1166}{The zero affine and period morphisms}{equation.18.2026}{}}
\newlabel{iv:k107:eq:OZ.12@cref}{{[equation][2026][18]18.2026}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.13}{{18.2027}{1166}{The zero affine and period morphisms}{equation.18.2027}{}}
\newlabel{iv:k107:eq:OZ.13@cref}{{[equation][2027][18]18.2027}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:part:zero-source}{{18.33}{1166}{The zero source, line and volume}{section*.1035}{}}
\newlabel{iv:k107:part:zero-source@cref}{{[subsection][33][18]18.33}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.14}{{18.2028}{1166}{The zero source, line and volume}{equation.18.2028}{}}
\newlabel{iv:k107:eq:OZ.14@cref}{{[equation][2028][18]18.2028}{[1][1166][]1166}{}{}{}}
\newlabel{iv:k107:eq:OZ.15}{{18.2029}{1167}{The zero source, line and volume}{equation.18.2029}{}}
\newlabel{iv:k107:eq:OZ.15@cref}{{[equation][2029][18]18.2029}{[1][1166][]1167}{}{}{}}
\newlabel{iv:k107:eq:OZ.16}{{18.2030}{1167}{The zero source, line and volume}{equation.18.2030}{}}
\newlabel{iv:k107:eq:OZ.16@cref}{{[equation][2030][18]18.2030}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:eq:OZ.17}{{18.2031}{1167}{The zero source, line and volume}{equation.18.2031}{}}
\newlabel{iv:k107:eq:OZ.17@cref}{{[equation][2031][18]18.2031}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:eq:OZ.18}{{18.2032}{1167}{The zero source, line and volume}{equation.18.2032}{}}
\newlabel{iv:k107:eq:OZ.18@cref}{{[equation][2032][18]18.2032}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:part:native-one}{{18.33}{1167}{The native one model}{section*.1036}{}}
\newlabel{iv:k107:part:native-one@cref}{{[subsection][33][18]18.33}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:eq:OP.1}{{18.2033}{1167}{The native one model}{equation.18.2033}{}}
\newlabel{iv:k107:eq:OP.1@cref}{{[equation][2033][18]18.2033}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:part:one-characters}{{18.33}{1167}{The one-end characters}{section*.1037}{}}
\newlabel{iv:k107:part:one-characters@cref}{{[subsection][33][18]18.33}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:eq:OP.2}{{18.2034}{1167}{The one-end characters}{equation.18.2034}{}}
\newlabel{iv:k107:eq:OP.2@cref}{{[equation][2034][18]18.2034}{[1][1167][]1167}{}{}{}}
\newlabel{iv:k107:eq:OP.3}{{18.2035}{1168}{The one-end characters}{equation.18.2035}{}}
\newlabel{iv:k107:eq:OP.3@cref}{{[equation][2035][18]18.2035}{[1][1167][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.4}{{18.2036}{1168}{The one-end characters}{equation.18.2036}{}}
\newlabel{iv:k107:eq:OP.4@cref}{{[equation][2036][18]18.2036}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.5}{{18.2037}{1168}{The one-end characters}{equation.18.2037}{}}
\newlabel{iv:k107:eq:OP.5@cref}{{[equation][2037][18]18.2037}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:part:one-region}{{18.33}{1168}{The one-end raw cones and their resolution}{section*.1038}{}}
\newlabel{iv:k107:part:one-region@cref}{{[subsection][33][18]18.33}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.6}{{18.2038}{1168}{The one-end raw cones and their resolution}{equation.18.2038}{}}
\newlabel{iv:k107:eq:OP.6@cref}{{[equation][2038][18]18.2038}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.7}{{18.2039}{1168}{The one-end raw cones and their resolution}{equation.18.2039}{}}
\newlabel{iv:k107:eq:OP.7@cref}{{[equation][2039][18]18.2039}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.8}{{18.2040}{1168}{The one-end raw cones and their resolution}{equation.18.2040}{}}
\newlabel{iv:k107:eq:OP.8@cref}{{[equation][2040][18]18.2040}{[1][1168][]1168}{}{}{}}
\newlabel{iv:k107:eq:OP.9}{{18.2041}{1169}{The one-end raw cones and their resolution}{equation.18.2041}{}}
\newlabel{iv:k107:eq:OP.9@cref}{{[equation][2041][18]18.2041}{[1][1168][]1169}{}{}{}}
\newlabel{iv:k107:part:one-source}{{18.33}{1169}{The one-end source and line maps}{section*.1039}{}}
\newlabel{iv:k107:part:one-source@cref}{{[subsection][33][18]18.33}{[1][1169][]1169}{}{}{}}
\newlabel{iv:k107:eq:OP.10}{{18.2042}{1169}{The one-end source and line maps}{equation.18.2042}{}}
\newlabel{iv:k107:eq:OP.10@cref}{{[equation][2042][18]18.2042}{[1][1169][]1169}{}{}{}}
\newlabel{iv:k107:eq:OP.11}{{18.2043}{1169}{The one-end source and line maps}{equation.18.2043}{}}
\newlabel{iv:k107:eq:OP.11@cref}{{[equation][2043][18]18.2043}{[1][1169][]1169}{}{}{}}
\newlabel{iv:k107:eq:OP.12}{{18.2044}{1169}{The one-end source and line maps}{equation.18.2044}{}}
\newlabel{iv:k107:eq:OP.12@cref}{{[equation][2044][18]18.2044}{[1][1169][]1169}{}{}{}}
\newlabel{iv:k107:eq:OP.13}{{18.2045}{1169}{The one-end source and line maps}{equation.18.2045}{}}
\newlabel{iv:k107:eq:OP.13@cref}{{[equation][2045][18]18.2045}{[1][1169][]1169}{}{}{}}
\newlabel{iv:k107:part:native-infinity}{{18.33}{1170}{The native infinity model}{section*.1040}{}}
\newlabel{iv:k107:part:native-infinity@cref}{{[subsection][33][18]18.33}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:part:infinity-characters}{{18.33}{1170}{The infinity character and period maps}{section*.1041}{}}
\newlabel{iv:k107:part:infinity-characters@cref}{{[subsection][33][18]18.33}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.1}{{18.2046}{1170}{The infinity character and period maps}{equation.18.2046}{}}
\newlabel{iv:k107:eq:OI.1@cref}{{[equation][2046][18]18.2046}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.2}{{18.2047}{1170}{The infinity character and period maps}{equation.18.2047}{}}
\newlabel{iv:k107:eq:OI.2@cref}{{[equation][2047][18]18.2047}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.3}{{18.2048}{1170}{The infinity character and period maps}{equation.18.2048}{}}
\newlabel{iv:k107:eq:OI.3@cref}{{[equation][2048][18]18.2048}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.4}{{18.2049}{1170}{The infinity character and period maps}{equation.18.2049}{}}
\newlabel{iv:k107:eq:OI.4@cref}{{[equation][2049][18]18.2049}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.5}{{18.2050}{1170}{The infinity character and period maps}{equation.18.2050}{}}
\newlabel{iv:k107:eq:OI.5@cref}{{[equation][2050][18]18.2050}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:eq:OI.6}{{18.2051}{1170}{The infinity character and period maps}{equation.18.2051}{}}
\newlabel{iv:k107:eq:OI.6@cref}{{[equation][2051][18]18.2051}{[1][1170][]1170}{}{}{}}
\newlabel{iv:k107:part:infinity-region}{{18.33}{1171}{The infinity fundamental polygon}{section*.1042}{}}
\newlabel{iv:k107:part:infinity-region@cref}{{[subsection][33][18]18.33}{[1][1170][]1171}{}{}{}}
\newlabel{iv:k107:eq:OI.7}{{18.2052}{1171}{The infinity fundamental polygon}{equation.18.2052}{}}
\newlabel{iv:k107:eq:OI.7@cref}{{[equation][2052][18]18.2052}{[1][1171][]1171}{}{}{}}
\newlabel{iv:k107:eq:OI.8}{{18.2053}{1171}{The infinity fundamental polygon}{equation.18.2053}{}}
\newlabel{iv:k107:eq:OI.8@cref}{{[equation][2053][18]18.2053}{[1][1171][]1171}{}{}{}}
\newlabel{iv:k107:eq:OI.8a}{{18.2054}{1171}{The infinity fundamental polygon}{equation.18.2054}{}}
\newlabel{iv:k107:eq:OI.8a@cref}{{[equation][2054][18]18.2054}{[1][1171][]1171}{}{}{}}
\newlabel{iv:k107:part:infinity-maps}{{18.33}{1172}{The infinity affine semigroup maps}{section*.1043}{}}
\newlabel{iv:k107:part:infinity-maps@cref}{{[subsection][33][18]18.33}{[1][1171][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.9}{{18.2055}{1172}{The infinity affine semigroup maps}{equation.18.2055}{}}
\newlabel{iv:k107:eq:OI.9@cref}{{[equation][2055][18]18.2055}{[1][1171][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.10}{{18.2056}{1172}{The infinity affine semigroup maps}{equation.18.2056}{}}
\newlabel{iv:k107:eq:OI.10@cref}{{[equation][2056][18]18.2056}{[1][1172][]1172}{}{}{}}
\newlabel{iv:k107:part:infinity-source}{{18.33}{1172}{The infinity source and line maps}{section*.1044}{}}
\newlabel{iv:k107:part:infinity-source@cref}{{[subsection][33][18]18.33}{[1][1172][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.11}{{18.2057}{1172}{The infinity source and line maps}{equation.18.2057}{}}
\newlabel{iv:k107:eq:OI.11@cref}{{[equation][2057][18]18.2057}{[1][1172][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.12}{{18.2058}{1172}{The infinity source and line maps}{equation.18.2058}{}}
\newlabel{iv:k107:eq:OI.12@cref}{{[equation][2058][18]18.2058}{[1][1172][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.13}{{18.2059}{1172}{The infinity source and line maps}{equation.18.2059}{}}
\newlabel{iv:k107:eq:OI.13@cref}{{[equation][2059][18]18.2059}{[1][1172][]1172}{}{}{}}
\newlabel{iv:k107:eq:OI.14}{{18.2060}{1173}{The infinity source and line maps}{equation.18.2060}{}}
\newlabel{iv:k107:eq:OI.14@cref}{{[equation][2060][18]18.2060}{[1][1172][]1173}{}{}{}}
\newlabel{iv:k107:part:common}{{18.33}{1173}{The common periodic refinement}{section*.1045}{}}
\newlabel{iv:k107:part:common@cref}{{[subsection][33][18]18.33}{[1][1173][]1173}{}{}{}}
\newlabel{iv:k107:eq:OMF.1}{{18.2061}{1173}{The common periodic refinement}{equation.18.2061}{}}
\newlabel{iv:k107:eq:OMF.1@cref}{{[equation][2061][18]18.2061}{[1][1173][]1173}{}{}{}}
\newlabel{iv:k107:eq:OMF.2}{{18.2062}{1173}{The common periodic refinement}{equation.18.2062}{}}
\newlabel{iv:k107:eq:OMF.2@cref}{{[equation][2062][18]18.2062}{[1][1173][]1173}{}{}{}}
\newlabel{iv:k107:eq:OMF.3}{{18.2063}{1173}{The common periodic refinement}{equation.18.2063}{}}
\newlabel{iv:k107:eq:OMF.3@cref}{{[equation][2063][18]18.2063}{[1][1173][]1173}{}{}{}}
\newlabel{iv:k107:eq:OMF.4}{{18.2064}{1174}{The common periodic refinement}{equation.18.2064}{}}
\newlabel{iv:k107:eq:OMF.4@cref}{{[equation][2064][18]18.2064}{[1][1174][]1174}{}{}{}}
\newlabel{iv:k107:eq:OMF.5}{{18.2065}{1174}{The common periodic refinement}{equation.18.2065}{}}
\newlabel{iv:k107:eq:OMF.5@cref}{{[equation][2065][18]18.2065}{[1][1174][]1174}{}{}{}}
\newlabel{iv:k107:eq:OMF.6}{{18.2066}{1174}{The common periodic refinement}{equation.18.2066}{}}
\newlabel{iv:k107:eq:OMF.6@cref}{{[equation][2066][18]18.2066}{[1][1174][]1174}{}{}{}}
\newlabel{iv:k107:eq:OMF.7}{{18.2067}{1175}{The common periodic refinement}{equation.18.2067}{}}
\newlabel{iv:k107:eq:OMF.7@cref}{{[equation][2067][18]18.2067}{[1][1174][]1175}{}{}{}}
\newlabel{iv:k107:eq:OMF.8}{{18.2068}{1175}{The common periodic refinement}{equation.18.2068}{}}
\newlabel{iv:k107:eq:OMF.8@cref}{{[equation][2068][18]18.2068}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OMF.9}{{18.2069}{1175}{The common periodic refinement}{equation.18.2069}{}}
\newlabel{iv:k107:eq:OMF.9@cref}{{[equation][2069][18]18.2069}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OMF.10}{{18.2070}{1175}{The common periodic refinement}{equation.18.2070}{}}
\newlabel{iv:k107:eq:OMF.10@cref}{{[equation][2070][18]18.2070}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:part:endpoints}{{18.33}{1175}{The one and infinity endpoint fillings}{section*.1046}{}}
\newlabel{iv:k107:part:endpoints@cref}{{[subsection][33][18]18.33}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OML.1}{{18.2071}{1175}{The one and infinity endpoint fillings}{equation.18.2071}{}}
\newlabel{iv:k107:eq:OML.1@cref}{{[equation][2071][18]18.2071}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OML.2}{{18.2072}{1175}{The one and infinity endpoint fillings}{equation.18.2072}{}}
\newlabel{iv:k107:eq:OML.2@cref}{{[equation][2072][18]18.2072}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OML.3}{{18.2073}{1175}{The one and infinity endpoint fillings}{equation.18.2073}{}}
\newlabel{iv:k107:eq:OML.3@cref}{{[equation][2073][18]18.2073}{[1][1175][]1175}{}{}{}}
\newlabel{iv:k107:eq:OML.4}{{18.2074}{1176}{The one and infinity endpoint fillings}{equation.18.2074}{}}
\newlabel{iv:k107:eq:OML.4@cref}{{[equation][2074][18]18.2074}{[1][1176][]1176}{}{}{}}
\newlabel{iv:k107:eq:OML.5}{{18.2075}{1176}{The one and infinity endpoint fillings}{equation.18.2075}{}}
\newlabel{iv:k107:eq:OML.5@cref}{{[equation][2075][18]18.2075}{[1][1176][]1176}{}{}{}}
\newlabel{iv:k107:eq:OML.6}{{18.2076}{1176}{The one and infinity endpoint fillings}{equation.18.2076}{}}
\newlabel{iv:k107:eq:OML.6@cref}{{[equation][2076][18]18.2076}{[1][1176][]1176}{}{}{}}
\newlabel{iv:k107:eq:OML.7}{{18.2077}{1177}{The one and infinity endpoint fillings}{equation.18.2077}{}}
\newlabel{iv:k107:eq:OML.7@cref}{{[equation][2077][18]18.2077}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OML.8}{{18.2078}{1177}{The one and infinity endpoint fillings}{equation.18.2078}{}}
\newlabel{iv:k107:eq:OML.8@cref}{{[equation][2078][18]18.2078}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OML.9}{{18.2079}{1177}{The one and infinity endpoint fillings}{equation.18.2079}{}}
\newlabel{iv:k107:eq:OML.9@cref}{{[equation][2079][18]18.2079}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OML.10}{{18.2080}{1177}{The one and infinity endpoint fillings}{equation.18.2080}{}}
\newlabel{iv:k107:eq:OML.10@cref}{{[equation][2080][18]18.2080}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:part:zero-lift}{{18.33}{1177}{The zero endpoint and its source cuts}{section*.1047}{}}
\newlabel{iv:k107:part:zero-lift@cref}{{[subsection][33][18]18.33}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OZC.1}{{18.2081}{1177}{The zero endpoint and its source cuts}{equation.18.2081}{}}
\newlabel{iv:k107:eq:OZC.1@cref}{{[equation][2081][18]18.2081}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OZC.2}{{18.2082}{1177}{The zero endpoint and its source cuts}{equation.18.2082}{}}
\newlabel{iv:k107:eq:OZC.2@cref}{{[equation][2082][18]18.2082}{[1][1177][]1177}{}{}{}}
\newlabel{iv:k107:eq:OZC.3}{{18.2083}{1178}{The zero endpoint and its source cuts}{equation.18.2083}{}}
\newlabel{iv:k107:eq:OZC.3@cref}{{[equation][2083][18]18.2083}{[1][1177][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.4}{{18.2084}{1178}{The zero endpoint and its source cuts}{equation.18.2084}{}}
\newlabel{iv:k107:eq:OZC.4@cref}{{[equation][2084][18]18.2084}{[1][1177][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.5}{{18.2085}{1178}{The zero endpoint and its source cuts}{equation.18.2085}{}}
\newlabel{iv:k107:eq:OZC.5@cref}{{[equation][2085][18]18.2085}{[1][1178][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.6}{{18.2086}{1178}{The zero endpoint and its source cuts}{equation.18.2086}{}}
\newlabel{iv:k107:eq:OZC.6@cref}{{[equation][2086][18]18.2086}{[1][1178][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.7}{{18.2087}{1178}{The zero endpoint and its source cuts}{equation.18.2087}{}}
\newlabel{iv:k107:eq:OZC.7@cref}{{[equation][2087][18]18.2087}{[1][1178][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.8}{{18.2088}{1178}{The zero endpoint and its source cuts}{equation.18.2088}{}}
\newlabel{iv:k107:eq:OZC.8@cref}{{[equation][2088][18]18.2088}{[1][1178][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.9}{{18.2089}{1178}{The zero endpoint and its source cuts}{equation.18.2089}{}}
\newlabel{iv:k107:eq:OZC.9@cref}{{[equation][2089][18]18.2089}{[1][1178][]1178}{}{}{}}
\newlabel{iv:k107:eq:OZC.10}{{18.2090}{1179}{The zero endpoint and its source cuts}{equation.18.2090}{}}
\newlabel{iv:k107:eq:OZC.10@cref}{{[equation][2090][18]18.2090}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:eq:OZC.11}{{18.2091}{1179}{The zero endpoint and its source cuts}{equation.18.2091}{}}
\newlabel{iv:k107:eq:OZC.11@cref}{{[equation][2091][18]18.2091}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:eq:OZC.12}{{18.2092}{1179}{The zero endpoint and its source cuts}{equation.18.2092}{}}
\newlabel{iv:k107:eq:OZC.12@cref}{{[equation][2092][18]18.2092}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:eq:OZC.13}{{18.2093}{1179}{The zero endpoint and its source cuts}{equation.18.2093}{}}
\newlabel{iv:k107:eq:OZC.13@cref}{{[equation][2093][18]18.2093}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:eq:OZC.14}{{18.2094}{1179}{The zero endpoint and its source cuts}{equation.18.2094}{}}
\newlabel{iv:k107:eq:OZC.14@cref}{{[equation][2094][18]18.2094}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:eq:OZC.15}{{18.2095}{1179}{The zero endpoint and its source cuts}{equation.18.2095}{}}
\newlabel{iv:k107:eq:OZC.15@cref}{{[equation][2095][18]18.2095}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:part:point-graph}{{18.33}{1179}{The marked point and zero-section graph}{section*.1048}{}}
\newlabel{iv:k107:part:point-graph@cref}{{[subsection][33][18]18.33}{[1][1179][]1179}{}{}{}}
\newlabel{iv:k107:part:point-source}{{18.33}{1180}{The point graph and its resolution}{section*.1049}{}}
\newlabel{iv:k107:part:point-source@cref}{{[subsection][33][18]18.33}{[1][1179][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.1}{{18.2096}{1180}{The point graph and its resolution}{equation.18.2096}{}}
\newlabel{iv:k107:eq:MP.1@cref}{{[equation][2096][18]18.2096}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.2}{{18.2097}{1180}{The point graph and its resolution}{equation.18.2097}{}}
\newlabel{iv:k107:eq:MP.2@cref}{{[equation][2097][18]18.2097}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:part:point-modules}{{18.33}{1180}{The complete point and zero-section modules}{section*.1050}{}}
\newlabel{iv:k107:part:point-modules@cref}{{[subsection][33][18]18.33}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.3}{{18.2098}{1180}{The complete point and zero-section modules}{equation.18.2098}{}}
\newlabel{iv:k107:eq:MP.3@cref}{{[equation][2098][18]18.2098}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.4}{{18.2099}{1180}{The complete point and zero-section modules}{equation.18.2099}{}}
\newlabel{iv:k107:eq:MP.4@cref}{{[equation][2099][18]18.2099}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.5}{{18.2100}{1180}{The complete point and zero-section modules}{equation.18.2100}{}}
\newlabel{iv:k107:eq:MP.5@cref}{{[equation][2100][18]18.2100}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.6}{{18.2101}{1180}{The complete point and zero-section modules}{equation.18.2101}{}}
\newlabel{iv:k107:eq:MP.6@cref}{{[equation][2101][18]18.2101}{[1][1180][]1180}{}{}{}}
\newlabel{iv:k107:eq:MP.7}{{18.2102}{1181}{The complete point and zero-section modules}{equation.18.2102}{}}
\newlabel{iv:k107:eq:MP.7@cref}{{[equation][2102][18]18.2102}{[1][1181][]1181}{}{}{}}
\newlabel{iv:k107:part:point-action}{{18.33}{1181}{The action on the full point frames}{section*.1051}{}}
\newlabel{iv:k107:part:point-action@cref}{{[subsection][33][18]18.33}{[1][1181][]1181}{}{}{}}
\newlabel{iv:k107:eq:MP.8}{{18.2103}{1181}{The action on the full point frames}{equation.18.2103}{}}
\newlabel{iv:k107:eq:MP.8@cref}{{[equation][2103][18]18.2103}{[1][1181][]1181}{}{}{}}
\newlabel{iv:k107:eq:MP.9}{{18.2104}{1181}{The action on the full point frames}{equation.18.2104}{}}
\newlabel{iv:k107:eq:MP.9@cref}{{[equation][2104][18]18.2104}{[1][1181][]1181}{}{}{}}
\newlabel{iv:k107:part:fixed}{{18.33}{1181}{Fixed faces and their full normal maps}{section*.1052}{}}
\newlabel{iv:k107:part:fixed@cref}{{[subsection][33][18]18.33}{[1][1181][]1181}{}{}{}}
\newlabel{iv:k107:eq:MF.1}{{18.2105}{1182}{Fixed faces and their full normal maps}{equation.18.2105}{}}
\newlabel{iv:k107:eq:MF.1@cref}{{[equation][2105][18]18.2105}{[1][1181][]1182}{}{}{}}
\newlabel{iv:k107:eq:MF.2}{{18.2106}{1182}{Fixed faces and their full normal maps}{equation.18.2106}{}}
\newlabel{iv:k107:eq:MF.2@cref}{{[equation][2106][18]18.2106}{[1][1182][]1182}{}{}{}}
\newlabel{iv:k107:part:base-clutches}{{18.33}{1182}{The three base clutches}{section*.1053}{}}
\newlabel{iv:k107:part:base-clutches@cref}{{[subsection][33][18]18.33}{[1][1182][]1182}{}{}{}}
\newlabel{iv:k107:eq:MF.3}{{18.2107}{1182}{The three base clutches}{equation.18.2107}{}}
\newlabel{iv:k107:eq:MF.3@cref}{{[equation][2107][18]18.2107}{[1][1182][]1182}{}{}{}}
\newlabel{iv:k107:eq:MF.4}{{18.2108}{1182}{The three base clutches}{equation.18.2108}{}}
\newlabel{iv:k107:eq:MF.4@cref}{{[equation][2108][18]18.2108}{[1][1182][]1182}{}{}{}}
\newlabel{iv:k107:eq:MF.5}{{18.2109}{1182}{The three base clutches}{equation.18.2109}{}}
\newlabel{iv:k107:eq:MF.5@cref}{{[equation][2109][18]18.2109}{[1][1182][]1182}{}{}{}}
\newlabel{iv:k107:part:surfaces}{{18.33}{1183}{The closed generic surfaces}{section*.1054}{}}
\newlabel{iv:k107:part:surfaces@cref}{{[subsection][33][18]18.33}{[1][1182][]1183}{}{}{}}
\newlabel{iv:k107:eq:MF.6}{{18.2110}{1183}{The closed generic surfaces}{equation.18.2110}{}}
\newlabel{iv:k107:eq:MF.6@cref}{{[equation][2110][18]18.2110}{[1][1183][]1183}{}{}{}}
\newlabel{iv:k107:eq:MF.7}{{18.2111}{1183}{The closed generic surfaces}{equation.18.2111}{}}
\newlabel{iv:k107:eq:MF.7@cref}{{[equation][2111][18]18.2111}{[1][1183][]1183}{}{}{}}
\newlabel{iv:k107:part:corners}{{18.33}{1184}{Compact corner stars and normal links}{section*.1055}{}}
\newlabel{iv:k107:part:corners@cref}{{[subsection][33][18]18.33}{[1][1184][]1184}{}{}{}}
\newlabel{iv:k107:eq:MF.8}{{18.2112}{1184}{Compact corner stars and normal links}{equation.18.2112}{}}
\newlabel{iv:k107:eq:MF.8@cref}{{[equation][2112][18]18.2112}{[1][1184][]1184}{}{}{}}
\newlabel{iv:k107:eq:MF.9}{{18.2113}{1184}{Compact corner stars and normal links}{equation.18.2113}{}}
\newlabel{iv:k107:eq:MF.9@cref}{{[equation][2113][18]18.2113}{[1][1184][]1184}{}{}{}}
\newlabel{iv:k107:eq:MF.10}{{18.2114}{1185}{Compact corner stars and normal links}{equation.18.2114}{}}
\newlabel{iv:k107:eq:MF.10@cref}{{[equation][2114][18]18.2114}{[1][1184][]1185}{}{}{}}
\newlabel{iv:k107:eq:MF.11}{{18.2115}{1185}{Compact corner stars and normal links}{equation.18.2115}{}}
\newlabel{iv:k107:eq:MF.11@cref}{{[equation][2115][18]18.2115}{[1][1185][]1185}{}{}{}}
\newlabel{iv:k107:part:curves}{{18.33}{1185}{The closed generic curves}{section*.1056}{}}
\newlabel{iv:k107:part:curves@cref}{{[subsection][33][18]18.33}{[1][1185][]1185}{}{}{}}
\newlabel{iv:k107:part:curve-charts}{{18.33}{1185}{The three discs on each generic curve}{section*.1057}{}}
\newlabel{iv:k107:part:curve-charts@cref}{{[subsection][33][18]18.33}{[1][1185][]1185}{}{}{}}
\newlabel{iv:k107:part:curve-source}{{18.33}{1185}{The full curve coefficient arrows}{section*.1058}{}}
\newlabel{iv:k107:part:curve-source@cref}{{[subsection][33][18]18.33}{[1][1185][]1185}{}{}{}}
\newlabel{iv:k107:eq:MCV.1}{{18.2116}{1185}{The full curve coefficient arrows}{equation.18.2116}{}}
\newlabel{iv:k107:eq:MCV.1@cref}{{[equation][2116][18]18.2116}{[1][1185][]1185}{}{}{}}
\newlabel{iv:k107:eq:MCV.2}{{18.2117}{1186}{The full curve coefficient arrows}{equation.18.2117}{}}
\newlabel{iv:k107:eq:MCV.2@cref}{{[equation][2117][18]18.2117}{[1][1185][]1186}{}{}{}}
\newlabel{iv:k107:eq:MCV.3}{{18.2118}{1186}{The full curve coefficient arrows}{equation.18.2118}{}}
\newlabel{iv:k107:eq:MCV.3@cref}{{[equation][2118][18]18.2118}{[1][1186][]1186}{}{}{}}
\newlabel{iv:k107:part:curve-normals}{{18.33}{1186}{The directed normal degrees}{section*.1059}{}}
\newlabel{iv:k107:part:curve-normals@cref}{{[subsection][33][18]18.33}{[1][1186][]1186}{}{}{}}
\newlabel{iv:k107:eq:MCV.4}{{18.2119}{1186}{The directed normal degrees}{equation.18.2119}{}}
\newlabel{iv:k107:eq:MCV.4@cref}{{[equation][2119][18]18.2119}{[1][1186][]1186}{}{}{}}
\newlabel{iv:k107:eq:MCV.5}{{18.2120}{1186}{The directed normal degrees}{equation.18.2120}{}}
\newlabel{iv:k107:eq:MCV.5@cref}{{[equation][2120][18]18.2120}{[1][1186][]1186}{}{}{}}
\newlabel{iv:k107:eq:MCV.5a}{{18.2121}{1186}{The directed normal degrees}{equation.18.2121}{}}
\newlabel{iv:k107:eq:MCV.5a@cref}{{[equation][2121][18]18.2121}{[1][1186][]1186}{}{}{}}
\newlabel{iv:k107:eq:MCV.5b}{{18.2122}{1187}{The directed normal degrees}{equation.18.2122}{}}
\newlabel{iv:k107:eq:MCV.5b@cref}{{[equation][2122][18]18.2122}{[1][1187][]1187}{}{}{}}
\newlabel{iv:k107:part:curve-residue}{{18.33}{1187}{The curve volume and characteristic contribution}{section*.1060}{}}
\newlabel{iv:k107:part:curve-residue@cref}{{[subsection][33][18]18.33}{[1][1187][]1187}{}{}{}}
\newlabel{iv:k107:eq:MCV.6}{{18.2123}{1187}{The curve volume and characteristic contribution}{equation.18.2123}{}}
\newlabel{iv:k107:eq:MCV.6@cref}{{[equation][2123][18]18.2123}{[1][1187][]1187}{}{}{}}
\newlabel{iv:k107:eq:MCV.7}{{18.2124}{1187}{The curve volume and characteristic contribution}{equation.18.2124}{}}
\newlabel{iv:k107:eq:MCV.7@cref}{{[equation][2124][18]18.2124}{[1][1187][]1187}{}{}{}}
\newlabel{iv:k107:eq:MCV.8}{{18.2125}{1187}{The curve volume and characteristic contribution}{equation.18.2125}{}}
\newlabel{iv:k107:eq:MCV.8@cref}{{[equation][2125][18]18.2125}{[1][1187][]1187}{}{}{}}
\newlabel{iv:k107:part:surface-localization}{{18.33}{1188}{The auxiliary action on the same closed surfaces}{section*.1061}{}}
\newlabel{iv:k107:part:surface-localization@cref}{{[subsection][33][18]18.33}{[1][1187][]1188}{}{}{}}
\newlabel{iv:k107:part:compact-support}{{18.33}{1188}{Compact stars and finite source support}{section*.1062}{}}
\newlabel{iv:k107:part:compact-support@cref}{{[subsection][33][18]18.33}{[1][1188][]1188}{}{}{}}
\newlabel{iv:k107:part:lower}{{18.33}{1189}{The six lower source surfaces}{section*.1063}{}}
\newlabel{iv:k107:part:lower@cref}{{[subsection][33][18]18.33}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.1}{{18.2126}{1189}{The six lower source surfaces}{equation.18.2126}{}}
\newlabel{iv:k107:eq:ML.1@cref}{{[equation][2126][18]18.2126}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.2}{{18.2127}{1189}{The six lower source surfaces}{equation.18.2127}{}}
\newlabel{iv:k107:eq:ML.2@cref}{{[equation][2127][18]18.2127}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.3}{{18.2128}{1189}{The six lower source surfaces}{equation.18.2128}{}}
\newlabel{iv:k107:eq:ML.3@cref}{{[equation][2128][18]18.2128}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.4}{{18.2129}{1189}{The six lower source surfaces}{equation.18.2129}{}}
\newlabel{iv:k107:eq:ML.4@cref}{{[equation][2129][18]18.2129}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.5}{{18.2130}{1189}{The six lower source surfaces}{equation.18.2130}{}}
\newlabel{iv:k107:eq:ML.5@cref}{{[equation][2130][18]18.2130}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.6}{{18.2131}{1189}{The six lower source surfaces}{equation.18.2131}{}}
\newlabel{iv:k107:eq:ML.6@cref}{{[equation][2131][18]18.2131}{[1][1189][]1189}{}{}{}}
\newlabel{iv:k107:eq:ML.7}{{18.2132}{1190}{The six lower source surfaces}{equation.18.2132}{}}
\newlabel{iv:k107:eq:ML.7@cref}{{[equation][2132][18]18.2132}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.8}{{18.2133}{1190}{The six lower source surfaces}{equation.18.2133}{}}
\newlabel{iv:k107:eq:ML.8@cref}{{[equation][2133][18]18.2133}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.9}{{18.2134}{1190}{The six lower source surfaces}{equation.18.2134}{}}
\newlabel{iv:k107:eq:ML.9@cref}{{[equation][2134][18]18.2134}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.10}{{18.2135}{1190}{The six lower source surfaces}{equation.18.2135}{}}
\newlabel{iv:k107:eq:ML.10@cref}{{[equation][2135][18]18.2135}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.11}{{18.2136}{1190}{The six lower source surfaces}{equation.18.2136}{}}
\newlabel{iv:k107:eq:ML.11@cref}{{[equation][2136][18]18.2136}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.12}{{18.2137}{1190}{The six lower source surfaces}{equation.18.2137}{}}
\newlabel{iv:k107:eq:ML.12@cref}{{[equation][2137][18]18.2137}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.13}{{18.2138}{1190}{The six lower source surfaces}{equation.18.2138}{}}
\newlabel{iv:k107:eq:ML.13@cref}{{[equation][2138][18]18.2138}{[1][1190][]1190}{}{}{}}
\newlabel{iv:k107:eq:ML.14}{{18.2139}{1191}{The six lower source surfaces}{equation.18.2139}{}}
\newlabel{iv:k107:eq:ML.14@cref}{{[equation][2139][18]18.2139}{[1][1190][]1191}{}{}{}}
\newlabel{iv:k107:eq:ML.15}{{18.2140}{1191}{The six lower source surfaces}{equation.18.2140}{}}
\newlabel{iv:k107:eq:ML.15@cref}{{[equation][2140][18]18.2140}{[1][1190][]1191}{}{}{}}
\newlabel{iv:k107:part:reference}{{18.33}{1191}{The original reference and its boundary line}{section*.1064}{}}
\newlabel{iv:k107:part:reference@cref}{{[subsection][33][18]18.33}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:part:reference-normal}{{18.33}{1191}{The reference normal arrow}{section*.1065}{}}
\newlabel{iv:k107:part:reference-normal@cref}{{[subsection][33][18]18.33}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.1}{{18.2141}{1191}{The reference normal arrow}{equation.18.2141}{}}
\newlabel{iv:k107:eq:MR.1@cref}{{[equation][2141][18]18.2141}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.2}{{18.2142}{1191}{The reference normal arrow}{equation.18.2142}{}}
\newlabel{iv:k107:eq:MR.2@cref}{{[equation][2142][18]18.2142}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.3}{{18.2143}{1191}{The reference normal arrow}{equation.18.2143}{}}
\newlabel{iv:k107:eq:MR.3@cref}{{[equation][2143][18]18.2143}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.4}{{18.2144}{1191}{The reference normal arrow}{equation.18.2144}{}}
\newlabel{iv:k107:eq:MR.4@cref}{{[equation][2144][18]18.2144}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.5}{{18.2145}{1191}{The reference normal arrow}{equation.18.2145}{}}
\newlabel{iv:k107:eq:MR.5@cref}{{[equation][2145][18]18.2145}{[1][1191][]1191}{}{}{}}
\newlabel{iv:k107:eq:MR.6}{{18.2146}{1192}{The reference normal arrow}{equation.18.2146}{}}
\newlabel{iv:k107:eq:MR.6@cref}{{[equation][2146][18]18.2146}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.7}{{18.2147}{1192}{The reference normal arrow}{equation.18.2147}{}}
\newlabel{iv:k107:eq:MR.7@cref}{{[equation][2147][18]18.2147}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:part:reference-modules}{{18.33}{1192}{The reference modules on the minimal source}{section*.1066}{}}
\newlabel{iv:k107:part:reference-modules@cref}{{[subsection][33][18]18.33}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.8}{{18.2148}{1192}{The reference modules on the minimal source}{equation.18.2148}{}}
\newlabel{iv:k107:eq:MR.8@cref}{{[equation][2148][18]18.2148}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.9}{{18.2149}{1192}{The reference modules on the minimal source}{equation.18.2149}{}}
\newlabel{iv:k107:eq:MR.9@cref}{{[equation][2149][18]18.2149}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.10}{{18.2150}{1192}{The reference modules on the minimal source}{equation.18.2150}{}}
\newlabel{iv:k107:eq:MR.10@cref}{{[equation][2150][18]18.2150}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.11}{{18.2151}{1192}{The reference modules on the minimal source}{equation.18.2151}{}}
\newlabel{iv:k107:eq:MR.11@cref}{{[equation][2151][18]18.2151}{[1][1192][]1192}{}{}{}}
\newlabel{iv:k107:eq:MR.12}{{18.2152}{1193}{The reference modules on the minimal source}{equation.18.2152}{}}
\newlabel{iv:k107:eq:MR.12@cref}{{[equation][2152][18]18.2152}{[1][1192][]1193}{}{}{}}
\newlabel{iv:k107:eq:MR.13}{{18.2153}{1193}{The reference modules on the minimal source}{equation.18.2153}{}}
\newlabel{iv:k107:eq:MR.13@cref}{{[equation][2153][18]18.2153}{[1][1193][]1193}{}{}{}}
\newlabel{iv:k107:eq:MR.14}{{18.2154}{1193}{The reference modules on the minimal source}{equation.18.2154}{}}
\newlabel{iv:k107:eq:MR.14@cref}{{[equation][2154][18]18.2154}{[1][1193][]1193}{}{}{}}
\newlabel{iv:k107:part:reference-source}{{18.33}{1193}{The reference source and cube frame}{section*.1067}{}}
\newlabel{iv:k107:part:reference-source@cref}{{[subsection][33][18]18.33}{[1][1193][]1193}{}{}{}}
\newlabel{iv:k107:eq:MR.15}{{18.2155}{1193}{The reference source and cube frame}{equation.18.2155}{}}
\newlabel{iv:k107:eq:MR.15@cref}{{[equation][2155][18]18.2155}{[1][1193][]1193}{}{}{}}
\newlabel{iv:k107:eq:MR.16}{{18.2156}{1194}{The reference source and cube frame}{equation.18.2156}{}}
\newlabel{iv:k107:eq:MR.16@cref}{{[equation][2156][18]18.2156}{[1][1194][]1194}{}{}{}}
\newlabel{iv:k107:eq:MR.17}{{18.2157}{1194}{The reference source and cube frame}{equation.18.2157}{}}
\newlabel{iv:k107:eq:MR.17@cref}{{[equation][2157][18]18.2157}{[1][1194][]1194}{}{}{}}
\newlabel{iv:k107:eq:MR.17a}{{18.2158}{1194}{The reference source and cube frame}{equation.18.2158}{}}
\newlabel{iv:k107:eq:MR.17a@cref}{{[equation][2158][18]18.2158}{[1][1194][]1194}{}{}{}}
\newlabel{iv:k107:part:reference-class}{{18.33}{1194}{The primitive fibre clutch and relative class}{section*.1068}{}}
\newlabel{iv:k107:part:reference-class@cref}{{[subsection][33][18]18.33}{[1][1194][]1194}{}{}{}}
\newlabel{iv:k107:eq:MR.18}{{18.2159}{1194}{The primitive fibre clutch and relative class}{equation.18.2159}{}}
\newlabel{iv:k107:eq:MR.18@cref}{{[equation][2159][18]18.2159}{[1][1194][]1194}{}{}{}}
\newlabel{iv:k107:eq:MR.19}{{18.2160}{1195}{The primitive fibre clutch and relative class}{equation.18.2160}{}}
\newlabel{iv:k107:eq:MR.19@cref}{{[equation][2160][18]18.2160}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:eq:MR.20}{{18.2161}{1195}{The primitive fibre clutch and relative class}{equation.18.2161}{}}
\newlabel{iv:k107:eq:MR.20@cref}{{[equation][2161][18]18.2161}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:eq:MR.21}{{18.2162}{1195}{The primitive fibre clutch and relative class}{equation.18.2162}{}}
\newlabel{iv:k107:eq:MR.21@cref}{{[equation][2162][18]18.2162}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:part:reference-double}{{18.33}{1195}{The six closed normal doubles}{section*.1069}{}}
\newlabel{iv:k107:part:reference-double@cref}{{[subsection][33][18]18.33}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:eq:MR.22}{{18.2163}{1195}{The six closed normal doubles}{equation.18.2163}{}}
\newlabel{iv:k107:eq:MR.22@cref}{{[equation][2163][18]18.2163}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:eq:MR.23}{{18.2164}{1195}{The six closed normal doubles}{equation.18.2164}{}}
\newlabel{iv:k107:eq:MR.23@cref}{{[equation][2164][18]18.2164}{[1][1195][]1195}{}{}{}}
\newlabel{iv:k107:eq:MR.24}{{18.2165}{1196}{The six closed normal doubles}{equation.18.2165}{}}
\newlabel{iv:k107:eq:MR.24@cref}{{[equation][2165][18]18.2165}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:eq:MR.25}{{18.2166}{1196}{The six closed normal doubles}{equation.18.2166}{}}
\newlabel{iv:k107:eq:MR.25@cref}{{[equation][2166][18]18.2166}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:part:reference-pair}{{18.33}{1196}{The physical contribution of the doubles}{section*.1070}{}}
\newlabel{iv:k107:part:reference-pair@cref}{{[subsection][33][18]18.33}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:eq:MR.26}{{18.2167}{1196}{The physical contribution of the doubles}{equation.18.2167}{}}
\newlabel{iv:k107:eq:MR.26@cref}{{[equation][2167][18]18.2167}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:eq:MR.27}{{18.2168}{1196}{The physical contribution of the doubles}{equation.18.2168}{}}
\newlabel{iv:k107:eq:MR.27@cref}{{[equation][2168][18]18.2168}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:part:attachment}{{18.33}{1196}{The compact attachment and physical return}{section*.1071}{}}
\newlabel{iv:k107:part:attachment@cref}{{[subsection][33][18]18.33}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:part:outer-source}{{18.33}{1196}{The original family on the collision disc}{section*.1072}{}}
\newlabel{iv:k107:part:outer-source@cref}{{[subsection][33][18]18.33}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:eq:MO.1}{{18.2169}{1196}{The original family on the collision disc}{equation.18.2169}{}}
\newlabel{iv:k107:eq:MO.1@cref}{{[equation][2169][18]18.2169}{[1][1196][]1196}{}{}{}}
\newlabel{iv:k107:eq:MO.2}{{18.2170}{1197}{The original family on the collision disc}{equation.18.2170}{}}
\newlabel{iv:k107:eq:MO.2@cref}{{[equation][2170][18]18.2170}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:eq:MO.3}{{18.2171}{1197}{The original family on the collision disc}{equation.18.2171}{}}
\newlabel{iv:k107:eq:MO.3@cref}{{[equation][2171][18]18.2171}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:eq:MO.4}{{18.2172}{1197}{The original family on the collision disc}{equation.18.2172}{}}
\newlabel{iv:k107:eq:MO.4@cref}{{[equation][2172][18]18.2172}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:part:compact}{{18.33}{1197}{The compact quotient and its marked boundary}{section*.1073}{}}
\newlabel{iv:k107:part:compact@cref}{{[subsection][33][18]18.33}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:eq:MO.5}{{18.2173}{1197}{The compact quotient and its marked boundary}{equation.18.2173}{}}
\newlabel{iv:k107:eq:MO.5@cref}{{[equation][2173][18]18.2173}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:eq:MO.6}{{18.2174}{1197}{The compact quotient and its marked boundary}{equation.18.2174}{}}
\newlabel{iv:k107:eq:MO.6@cref}{{[equation][2174][18]18.2174}{[1][1197][]1197}{}{}{}}
\newlabel{iv:k107:eq:MO.6a}{{18.2175}{1198}{The compact quotient and its marked boundary}{equation.18.2175}{}}
\newlabel{iv:k107:eq:MO.6a@cref}{{[equation][2175][18]18.2175}{[1][1198][]1198}{}{}{}}
\newlabel{iv:k107:eq:MO.6b}{{18.2176}{1198}{The compact quotient and its marked boundary}{equation.18.2176}{}}
\newlabel{iv:k107:eq:MO.6b@cref}{{[equation][2176][18]18.2176}{[1][1198][]1198}{}{}{}}
\newlabel{iv:k107:part:chain}{{18.33}{1199}{The full scalar-chain boundary map}{section*.1074}{}}
\newlabel{iv:k107:part:chain@cref}{{[subsection][33][18]18.33}{[1][1198][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.7}{{18.2177}{1199}{The full scalar-chain boundary map}{equation.18.2177}{}}
\newlabel{iv:k107:eq:MO.7@cref}{{[equation][2177][18]18.2177}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.8}{{18.2178}{1199}{The full scalar-chain boundary map}{equation.18.2178}{}}
\newlabel{iv:k107:eq:MO.8@cref}{{[equation][2178][18]18.2178}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.9}{{18.2179}{1199}{The full scalar-chain boundary map}{equation.18.2179}{}}
\newlabel{iv:k107:eq:MO.9@cref}{{[equation][2179][18]18.2179}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.10}{{18.2180}{1199}{The full scalar-chain boundary map}{equation.18.2180}{}}
\newlabel{iv:k107:eq:MO.10@cref}{{[equation][2180][18]18.2180}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.11}{{18.2181}{1199}{The full scalar-chain boundary map}{equation.18.2181}{}}
\newlabel{iv:k107:eq:MO.11@cref}{{[equation][2181][18]18.2181}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:part:exterior}{{18.33}{1199}{The exterior and reference products}{section*.1075}{}}
\newlabel{iv:k107:part:exterior@cref}{{[subsection][33][18]18.33}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.12}{{18.2182}{1199}{The exterior and reference products}{equation.18.2182}{}}
\newlabel{iv:k107:eq:MO.12@cref}{{[equation][2182][18]18.2182}{[1][1199][]1199}{}{}{}}
\newlabel{iv:k107:eq:MO.12b}{{18.2183}{1200}{The exterior and reference products}{equation.18.2183}{}}
\newlabel{iv:k107:eq:MO.12b@cref}{{[equation][2183][18]18.2183}{[1][1200][]1200}{}{}{}}
\newlabel{iv:k107:eq:MO.12a}{{18.2184}{1200}{The exterior and reference products}{equation.18.2184}{}}
\newlabel{iv:k107:eq:MO.12a@cref}{{[equation][2184][18]18.2184}{[1][1200][]1200}{}{}{}}
\newlabel{iv:k107:part:phase}{{18.33}{1201}{The complete source and root phase square}{section*.1076}{}}
\newlabel{iv:k107:part:phase@cref}{{[subsection][33][18]18.33}{[1][1200][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.13}{{18.2185}{1201}{The complete source and root phase square}{equation.18.2185}{}}
\newlabel{iv:k107:eq:MO.13@cref}{{[equation][2185][18]18.2185}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14}{{18.2186}{1201}{The complete source and root phase square}{equation.18.2186}{}}
\newlabel{iv:k107:eq:MO.14@cref}{{[equation][2186][18]18.2186}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14a}{{18.2187}{1201}{The complete source and root phase square}{equation.18.2187}{}}
\newlabel{iv:k107:eq:MO.14a@cref}{{[equation][2187][18]18.2187}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14b}{{18.2188}{1201}{The complete source and root phase square}{equation.18.2188}{}}
\newlabel{iv:k107:eq:MO.14b@cref}{{[equation][2188][18]18.2188}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14c}{{18.2189}{1201}{The complete source and root phase square}{equation.18.2189}{}}
\newlabel{iv:k107:eq:MO.14c@cref}{{[equation][2189][18]18.2189}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14d}{{18.2190}{1201}{The complete source and root phase square}{equation.18.2190}{}}
\newlabel{iv:k107:eq:MO.14d@cref}{{[equation][2190][18]18.2190}{[1][1201][]1201}{}{}{}}
\newlabel{iv:k107:eq:MO.14e}{{18.2191}{1202}{The complete source and root phase square}{equation.18.2191}{}}
\newlabel{iv:k107:eq:MO.14e@cref}{{[equation][2191][18]18.2191}{[1][1202][]1202}{}{}{}}
\newlabel{iv:k107:part:physical}{{18.33}{1202}{The oriented outer quotient and interval map}{section*.1077}{}}
\newlabel{iv:k107:part:physical@cref}{{[subsection][33][18]18.33}{[1][1202][]1202}{}{}{}}
\newlabel{iv:k107:eq:MO.15}{{18.2192}{1203}{The oriented outer quotient and interval map}{equation.18.2192}{}}
\newlabel{iv:k107:eq:MO.15@cref}{{[equation][2192][18]18.2192}{[1][1202][]1203}{}{}{}}
\newlabel{iv:k107:eq:MO.16}{{18.2193}{1203}{The oriented outer quotient and interval map}{equation.18.2193}{}}
\newlabel{iv:k107:eq:MO.16@cref}{{[equation][2193][18]18.2193}{[1][1203][]1203}{}{}{}}
\newlabel{iv:k107:eq:MO.17}{{18.2194}{1203}{The oriented outer quotient and interval map}{equation.18.2194}{}}
\newlabel{iv:k107:eq:MO.17@cref}{{[equation][2194][18]18.2194}{[1][1203][]1203}{}{}{}}
\newlabel{iv:k107:part:pair}{{18.33}{1203}{The physical pair for every stated cap}{section*.1078}{}}
\newlabel{iv:k107:part:pair@cref}{{[subsection][33][18]18.33}{[1][1203][]1203}{}{}{}}
\newlabel{iv:k107:eq:MO.18}{{18.2195}{1203}{The physical pair for every stated cap}{equation.18.2195}{}}
\newlabel{iv:k107:eq:MO.18@cref}{{[equation][2195][18]18.2195}{[1][1203][]1203}{}{}{}}
\newlabel{iv:k107:eq:MO.19}{{18.2196}{1203}{The physical pair for every stated cap}{equation.18.2196}{}}
\newlabel{iv:k107:eq:MO.19@cref}{{[equation][2196][18]18.2196}{[1][1203][]1203}{}{}{}}
\newlabel{iv:k107:part:fans}{{18.33}{1204}{The selected fans and their full native products}{section*.1079}{}}
\newlabel{iv:k107:part:fans@cref}{{[subsection][33][18]18.33}{[1][1204][]1204}{}{}{}}
\newlabel{iv:k107:part:fan-characters}{{18.33}{1204}{The full fan character maps}{section*.1080}{}}
\newlabel{iv:k107:part:fan-characters@cref}{{[subsection][33][18]18.33}{[1][1204][]1204}{}{}{}}
\newlabel{iv:k107:eq:MFA.1}{{18.2197}{1204}{The full fan character maps}{equation.18.2197}{}}
\newlabel{iv:k107:eq:MFA.1@cref}{{[equation][2197][18]18.2197}{[1][1204][]1204}{}{}{}}
\newlabel{iv:k107:eq:MFA.2}{{18.2198}{1204}{The full fan character maps}{equation.18.2198}{}}
\newlabel{iv:k107:eq:MFA.2@cref}{{[equation][2198][18]18.2198}{[1][1204][]1204}{}{}{}}
\newlabel{iv:k107:eq:MFA.3}{{18.2199}{1204}{The full fan character maps}{equation.18.2199}{}}
\newlabel{iv:k107:eq:MFA.3@cref}{{[equation][2199][18]18.2199}{[1][1204][]1204}{}{}{}}
\newlabel{iv:k107:eq:MFA.4}{{18.2200}{1205}{The full fan character maps}{equation.18.2200}{}}
\newlabel{iv:k107:eq:MFA.4@cref}{{[equation][2200][18]18.2200}{[1][1204][]1205}{}{}{}}
\newlabel{iv:k107:eq:MFA.5}{{18.2201}{1205}{The full fan character maps}{equation.18.2201}{}}
\newlabel{iv:k107:eq:MFA.5@cref}{{[equation][2201][18]18.2201}{[1][1205][]1205}{}{}{}}
\newlabel{iv:k107:part:fan-products}{{18.33}{1205}{The native plumbing products}{section*.1081}{}}
\newlabel{iv:k107:part:fan-products@cref}{{[subsection][33][18]18.33}{[1][1205][]1205}{}{}{}}
\newlabel{iv:k107:eq:MFA.6}{{18.2202}{1205}{The native plumbing products}{equation.18.2202}{}}
\newlabel{iv:k107:eq:MFA.6@cref}{{[equation][2202][18]18.2202}{[1][1205][]1205}{}{}{}}
\newlabel{iv:k107:eq:MFA.7}{{18.2203}{1205}{The native plumbing products}{equation.18.2203}{}}
\newlabel{iv:k107:eq:MFA.7@cref}{{[equation][2203][18]18.2203}{[1][1205][]1205}{}{}{}}
\newlabel{iv:k107:eq:MFA.8}{{18.2204}{1205}{The native plumbing products}{equation.18.2204}{}}
\newlabel{iv:k107:eq:MFA.8@cref}{{[equation][2204][18]18.2204}{[1][1205][]1205}{}{}{}}
\newlabel{iv:k107:eq:MFA.9}{{18.2205}{1206}{The native plumbing products}{equation.18.2205}{}}
\newlabel{iv:k107:eq:MFA.9@cref}{{[equation][2205][18]18.2205}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:eq:MFA.10}{{18.2206}{1206}{The native plumbing products}{equation.18.2206}{}}
\newlabel{iv:k107:eq:MFA.10@cref}{{[equation][2206][18]18.2206}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:eq:MFA.11}{{18.2207}{1206}{The native plumbing products}{equation.18.2207}{}}
\newlabel{iv:k107:eq:MFA.11@cref}{{[equation][2207][18]18.2207}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:eq:MFA.12}{{18.2208}{1206}{The native plumbing products}{equation.18.2208}{}}
\newlabel{iv:k107:eq:MFA.12@cref}{{[equation][2208][18]18.2208}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:part:native}{{18.33}{1206}{The initial native integers and vertical fans}{section*.1082}{}}
\newlabel{iv:k107:part:native@cref}{{[subsection][33][18]18.33}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:eq:MFA.13}{{18.2209}{1206}{The initial native integers and vertical fans}{equation.18.2209}{}}
\newlabel{iv:k107:eq:MFA.13@cref}{{[equation][2209][18]18.2209}{[1][1206][]1206}{}{}{}}
\newlabel{iv:k107:eq:MFA.14}{{18.2210}{1207}{The initial native integers and vertical fans}{equation.18.2210}{}}
\newlabel{iv:k107:eq:MFA.14@cref}{{[equation][2210][18]18.2210}{[1][1207][]1207}{}{}{}}
\newlabel{iv:k107:eq:MFA.15}{{18.2211}{1208}{The initial native integers and vertical fans}{equation.18.2211}{}}
\newlabel{iv:k107:eq:MFA.15@cref}{{[equation][2211][18]18.2211}{[1][1208][]1208}{}{}{}}
\newlabel{iv:k107:part:rulings}{{18.33}{1209}{The two directed ruling changes}{section*.1083}{}}
\newlabel{iv:k107:part:rulings@cref}{{[subsection][33][18]18.33}{[1][1208][]1209}{}{}{}}
\newlabel{iv:k107:eq:MFA.16}{{18.2212}{1209}{The two directed ruling changes}{equation.18.2212}{}}
\newlabel{iv:k107:eq:MFA.16@cref}{{[equation][2212][18]18.2212}{[1][1209][]1209}{}{}{}}
\newlabel{iv:k107:eq:MFA.17}{{18.2213}{1210}{The two directed ruling changes}{equation.18.2213}{}}
\newlabel{iv:k107:eq:MFA.17@cref}{{[equation][2213][18]18.2213}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:eq:MFA.18}{{18.2214}{1210}{The two directed ruling changes}{equation.18.2214}{}}
\newlabel{iv:k107:eq:MFA.18@cref}{{[equation][2214][18]18.2214}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:eq:MFA.19}{{18.2215}{1210}{The two directed ruling changes}{equation.18.2215}{}}
\newlabel{iv:k107:eq:MFA.19@cref}{{[equation][2215][18]18.2215}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:part:fan-formula}{{18.33}{1210}{The class formula and its complete image}{section*.1084}{}}
\newlabel{iv:k107:part:fan-formula@cref}{{[subsection][33][18]18.33}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:eq:MFA.20}{{18.2216}{1210}{The class formula and its complete image}{equation.18.2216}{}}
\newlabel{iv:k107:eq:MFA.20@cref}{{[equation][2216][18]18.2216}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:eq:MFA.21}{{18.2217}{1210}{The class formula and its complete image}{equation.18.2217}{}}
\newlabel{iv:k107:eq:MFA.21@cref}{{[equation][2217][18]18.2217}{[1][1210][]1210}{}{}{}}
\newlabel{iv:k107:eq:MFA.22}{{18.2218}{1210}{The class formula and its complete image}{equation.18.2218}{}}
\newlabel{iv:k107:eq:MFA.22@cref}{{[equation][2218][18]18.2218}{[1][1210][]1210}{}{}{}}
\gdef \LT@xix {\LT@entry 
    {1}{104.65056pt}\LT@entry 
    {1}{135.2988pt}\LT@entry 
    {1}{110.65056pt}\LT@entry 
    {1}{104.65056pt}}
\newlabel{iv:k107:part:theta}{{18.33}{1212}{The full theta coefficient and its phase maps}{section*.1085}{}}
\newlabel{iv:k107:part:theta@cref}{{[subsection][33][18]18.33}{[1][1212][]1212}{}{}{}}
\newlabel{iv:k107:part:theta-derivative}{{18.33}{1212}{The theta derivative in the Miller coefficient}{section*.1086}{}}
\newlabel{iv:k107:part:theta-derivative@cref}{{[subsection][33][18]18.33}{[1][1212][]1212}{}{}{}}
\newlabel{iv:k107:eq:TU.1}{{18.2219}{1212}{The theta derivative in the Miller coefficient}{equation.18.2219}{}}
\newlabel{iv:k107:eq:TU.1@cref}{{[equation][2219][18]18.2219}{[1][1212][]1212}{}{}{}}
\newlabel{iv:k107:eq:TU.2}{{18.2220}{1212}{The theta derivative in the Miller coefficient}{equation.18.2220}{}}
\newlabel{iv:k107:eq:TU.2@cref}{{[equation][2220][18]18.2220}{[1][1212][]1212}{}{}{}}
\newlabel{iv:k107:eq:TU.3}{{18.2221}{1212}{The theta derivative in the Miller coefficient}{equation.18.2221}{}}
\newlabel{iv:k107:eq:TU.3@cref}{{[equation][2221][18]18.2221}{[1][1212][]1212}{}{}{}}
\newlabel{iv:k107:part:theta-frames}{{18.33}{1213}{Both point frames and the six factors}{section*.1087}{}}
\newlabel{iv:k107:part:theta-frames@cref}{{[subsection][33][18]18.33}{[1][1212][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.4}{{18.2222}{1213}{Both point frames and the six factors}{equation.18.2222}{}}
\newlabel{iv:k107:eq:TU.4@cref}{{[equation][2222][18]18.2222}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.5}{{18.2223}{1213}{Both point frames and the six factors}{equation.18.2223}{}}
\newlabel{iv:k107:eq:TU.5@cref}{{[equation][2223][18]18.2223}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.6}{{18.2224}{1213}{Both point frames and the six factors}{equation.18.2224}{}}
\newlabel{iv:k107:eq:TU.6@cref}{{[equation][2224][18]18.2224}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.7}{{18.2225}{1213}{Both point frames and the six factors}{equation.18.2225}{}}
\newlabel{iv:k107:eq:TU.7@cref}{{[equation][2225][18]18.2225}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:part:theta-phases}{{18.33}{1213}{The full theta phase comparison}{section*.1088}{}}
\newlabel{iv:k107:part:theta-phases@cref}{{[subsection][33][18]18.33}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.8}{{18.2226}{1213}{The full theta phase comparison}{equation.18.2226}{}}
\newlabel{iv:k107:eq:TU.8@cref}{{[equation][2226][18]18.2226}{[1][1213][]1213}{}{}{}}
\newlabel{iv:k107:eq:TU.9}{{18.2227}{1213}{The full theta phase comparison}{equation.18.2227}{}}
\newlabel{iv:k107:eq:TU.9@cref}{{[equation][2227][18]18.2227}{[1][1213][]1213}{}{}{}}
\newlabel{iv:correction:P3F.53}{{19.1}{1214}{Physical pairs in the source catalogue}{proposition.19.1}{}}
\newlabel{iv:correction:P3F.53@cref}{{[proposition][1][19]19.1}{[1][1214][]1214}{}{}{}}
\newlabel{iv:correction:P3K.36}{{19.2}{1215}{The Liu--Rollenske double-turn return}{proposition.19.2}{}}
\newlabel{iv:correction:P3K.36@cref}{{[proposition][2][19]19.2}{[1][1215][]1215}{}{}{}}
\newlabel{night:P3F.25}{{20.1}{1216}{The trace index and scalar returns}{theorem.20.1}{}}
\newlabel{night:P3F.25@cref}{{[theorem][1][20]20.1}{[1][1216][]1216}{}{}{}}
\newlabel{iv:correction:P3F.25}{{20.1}{1216}{The trace index and scalar returns}{theorem.20.1}{}}
\newlabel{iv:correction:P3F.25@cref}{{[theorem][1][20]20.1}{[1][1216][]1216}{}{}{}}
\newlabel{iv:f25:part:duality}{{20}{1217}{Dual lines and oriented caps}{section*.1090}{}}
\newlabel{iv:f25:part:duality@cref}{{[section][20][]20}{[1][1217][]1217}{}{}{}}
\newlabel{iv:f25:part:circle-action}{{20}{1217}{The circle action}{section*.1092}{}}
\newlabel{iv:f25:part:circle-action@cref}{{[section][20][]20}{[1][1217][]1217}{}{}{}}
\gdef \LT@xx {\LT@entry 
    {1}{182.29486pt}\LT@entry 
    {1}{34.9937pt}\LT@entry 
    {1}{80.98112pt}\LT@entry 
    {1}{42.66022pt}\LT@entry 
    {1}{38.82988pt}\LT@entry 
    {1}{31.16336pt}\LT@entry 
    {1}{44.32674pt}}
\newlabel{iv:f25:part:trace}{{20}{1218}{The trace bordism}{section*.1094}{}}
\newlabel{iv:f25:part:trace@cref}{{[section][20][]20}{[1][1218][]1218}{}{}{}}
\newlabel{iv:f25:eq:trace-index}{{20.1}{1218}{The trace bordism}{equation.20.1}{}}
\newlabel{iv:f25:eq:trace-index@cref}{{[equation][1][20]20.1}{[1][1218][]1218}{}{}{}}
\newlabel{iv:f25:part:pages}{{20}{1218}{The page values and parameter loops}{section*.1096}{}}
\newlabel{iv:f25:part:pages@cref}{{[section][20][]20}{[1][1218][]1218}{}{}{}}
\newlabel{night:P3K.6}{{20.2}{1219}{The embedded gamma trace and its meridian line}{theorem.20.2}{}}
\newlabel{night:P3K.6@cref}{{[theorem][2][20]20.2}{[1][1219][]1219}{}{}{}}
\newlabel{iv:k6:part:regular-binding-compression}{{20}{1220}{Circle actions and marked return maps}{section*.1097}{}}
\newlabel{iv:k6:part:regular-binding-compression@cref}{{[section][20][]20}{[1][1220][]1220}{}{}{}}
\newlabel{night:P3K.10}{{20.3}{1222}{An elliptic source with primitive return three}{theorem.20.3}{}}
\newlabel{night:P3K.10@cref}{{[theorem][3][20]20.3}{[1][1222][]1222}{}{}{}}
\newlabel{iv:correction:P3K.10}{{20.3}{1222}{An elliptic source with primitive return three}{theorem.20.3}{}}
\newlabel{iv:correction:P3K.10@cref}{{[theorem][3][20]20.3}{[1][1222][]1222}{}{}{}}
\newlabel{iv:k10:part:source}{{2}{1223}{Circle actions and marked return maps}{section*.1098}{}}
\newlabel{iv:k10:part:source@cref}{{[enumi][2][]2}{[1][1223][]1223}{}{}{}}
\newlabel{iv:k10:eq:source-discriminant}{{20.2}{1223}{Circle actions and marked return maps}{equation.20.2}{}}
\newlabel{iv:k10:eq:source-discriminant@cref}{{[equation][2][20]20.2}{[1][1223][]1223}{}{}{}}
\newlabel{iv:k10:eq:birational}{{20.3}{1223}{Circle actions and marked return maps}{equation.20.3}{}}
\newlabel{iv:k10:eq:birational@cref}{{[equation][3][20]20.3}{[1][1223][]1223}{}{}{}}
\newlabel{iv:k10:eq:node-map}{{20.4}{1224}{Circle actions and marked return maps}{equation.20.4}{}}
\newlabel{iv:k10:eq:node-map@cref}{{[equation][4][20]20.4}{[1][1223][]1224}{}{}{}}
\newlabel{iv:k10:part:local-system}{{10}{1225}{Circle actions and marked return maps}{section*.1099}{}}
\newlabel{iv:k10:part:local-system@cref}{{[enumi][10][]10}{[1][1225][]1225}{}{}{}}
\newlabel{iv:k10:eq:modular-cycles}{{20.5}{1225}{Circle actions and marked return maps}{equation.20.5}{}}
\newlabel{iv:k10:eq:modular-cycles@cref}{{[equation][5][20]20.5}{[1][1225][]1225}{}{}{}}
\newlabel{iv:k10:part:jacobi}{{16}{1226}{Circle actions and marked return maps}{section*.1100}{}}
\newlabel{iv:k10:part:jacobi@cref}{{[enumi][16][]16}{[1][1226][]1226}{}{}{}}
\newlabel{iv:k10:eq:weighted-lift}{{20.6}{1226}{Circle actions and marked return maps}{equation.20.6}{}}
\newlabel{iv:k10:eq:weighted-lift@cref}{{[equation][6][20]20.6}{[1][1226][]1226}{}{}{}}
\newlabel{iv:k10:eq:lift-gauge}{{20.7}{1226}{Circle actions and marked return maps}{equation.20.7}{}}
\newlabel{iv:k10:eq:lift-gauge@cref}{{[equation][7][20]20.7}{[1][1226][]1226}{}{}{}}
\newlabel{iv:k10:eq:cocycle-equation}{{20.8}{1227}{Circle actions and marked return maps}{equation.20.8}{}}
\newlabel{iv:k10:eq:cocycle-equation@cref}{{[equation][8][20]20.8}{[1][1227][]1227}{}{}{}}
\newlabel{iv:k10:eq:tuple}{{20.9}{1227}{Circle actions and marked return maps}{equation.20.9}{}}
\newlabel{iv:k10:eq:tuple@cref}{{[equation][9][20]20.9}{[1][1227][]1227}{}{}{}}
\newlabel{iv:k10:part:fillings}{{19}{1227}{Circle actions and marked return maps}{section*.1101}{}}
\newlabel{iv:k10:part:fillings@cref}{{[enumi][19][]19}{[1][1227][]1227}{}{}{}}
\newlabel{iv:k10:eq:line-lift}{{20.10}{1228}{Circle actions and marked return maps}{equation.20.10}{}}
\newlabel{iv:k10:eq:line-lift@cref}{{[equation][10][20]20.10}{[1][1227][]1228}{}{}{}}
\newlabel{iv:k10:eq:I8-periods}{{20.11}{1228}{Circle actions and marked return maps}{equation.20.11}{}}
\newlabel{iv:k10:eq:I8-periods@cref}{{[equation][11][20]20.11}{[1][1228][]1228}{}{}{}}
\newlabel{iv:k10:eq:ordinary-cap}{{20.12}{1229}{Circle actions and marked return maps}{equation.20.12}{}}
\newlabel{iv:k10:eq:ordinary-cap@cref}{{[equation][12][20]20.12}{[1][1229][]1229}{}{}{}}
\newlabel{iv:k10:part:topology}{{24}{1229}{Circle actions and marked return maps}{section*.1102}{}}
\newlabel{iv:k10:part:topology@cref}{{[enumi][24][]24}{[1][1229][]1229}{}{}{}}
\newlabel{iv:k10:eq:vanishing-lattice}{{20.13}{1230}{Circle actions and marked return maps}{equation.20.13}{}}
\newlabel{iv:k10:eq:vanishing-lattice@cref}{{[equation][13][20]20.13}{[1][1229][]1230}{}{}{}}
\newlabel{iv:k10:eq:parabolic-complex}{{20.14}{1230}{Circle actions and marked return maps}{equation.20.14}{}}
\newlabel{iv:k10:eq:parabolic-complex@cref}{{[equation][14][20]20.14}{[1][1230][]1230}{}{}{}}
\newlabel{iv:k10:eq:rank-two-marking}{{20.15}{1231}{Circle actions and marked return maps}{equation.20.15}{}}
\newlabel{iv:k10:eq:rank-two-marking@cref}{{[equation][15][20]20.15}{[1][1230][]1231}{}{}{}}
\newlabel{iv:k10:eq:clutch-contractions}{{20.16}{1232}{Circle actions and marked return maps}{equation.20.16}{}}
\newlabel{iv:k10:eq:clutch-contractions@cref}{{[equation][16][20]20.16}{[1][1232][]1232}{}{}{}}
\newlabel{iv:k10:part:closing}{{32}{1232}{Circle actions and marked return maps}{section*.1103}{}}
\newlabel{iv:k10:part:closing@cref}{{[enumi][32][]32}{[1][1232][]1232}{}{}{}}
\newlabel{iv:k10:eq:closing-square}{{20.17}{1233}{Circle actions and marked return maps}{equation.20.17}{}}
\newlabel{iv:k10:eq:closing-square@cref}{{[equation][17][20]20.17}{[1][1233][]1233}{}{}{}}
\newlabel{iv:k10:eq:cusp-deck}{{20.18}{1233}{Circle actions and marked return maps}{equation.20.18}{}}
\newlabel{iv:k10:eq:cusp-deck@cref}{{[equation][18][20]20.18}{[1][1233][]1233}{}{}{}}
\newlabel{iv:k10:part:origins}{{34}{1233}{Circle actions and marked return maps}{section*.1104}{}}
\newlabel{iv:k10:part:origins@cref}{{[enumi][34][]34}{[1][1233][]1233}{}{}{}}
\newlabel{iv:k10:eq:origin-difference}{{20.19}{1234}{Circle actions and marked return maps}{equation.20.19}{}}
\newlabel{iv:k10:eq:origin-difference@cref}{{[equation][19][20]20.19}{[1][1234][]1234}{}{}{}}
\newlabel{iv:k10:eq:angular-phase}{{20.20}{1234}{Circle actions and marked return maps}{equation.20.20}{}}
\newlabel{iv:k10:eq:angular-phase@cref}{{[equation][20][20]20.20}{[1][1234][]1234}{}{}{}}
\newlabel{iv:k10:eq:angular-cocycle}{{20.21}{1234}{Circle actions and marked return maps}{equation.20.21}{}}
\newlabel{iv:k10:eq:angular-cocycle@cref}{{[equation][21][20]20.21}{[1][1234][]1234}{}{}{}}
\newlabel{iv:k10:part:page-index}{{38}{1235}{Circle actions and marked return maps}{section*.1105}{}}
\newlabel{iv:k10:part:page-index@cref}{{[enumi][38][]38}{[1][1235][]1235}{}{}{}}
\newlabel{iv:k10:eq:fixed-charts}{{20.22}{1235}{Circle actions and marked return maps}{equation.20.22}{}}
\newlabel{iv:k10:eq:fixed-charts@cref}{{[equation][22][20]20.22}{[1][1235][]1235}{}{}{}}
\newlabel{iv:k10:eq:Hopf-page}{{20.23}{1236}{Circle actions and marked return maps}{equation.20.23}{}}
\newlabel{iv:k10:eq:Hopf-page@cref}{{[equation][23][20]20.23}{[1][1236][]1236}{}{}{}}
\newlabel{iv:k10:part:return-trace}{{41}{1237}{Circle actions and marked return maps}{section*.1106}{}}
\newlabel{iv:k10:part:return-trace@cref}{{[enumi][41][]41}{[1][1237][]1237}{}{}{}}
\newlabel{iv:k10:eq:node-trace}{{20.24}{1237}{Circle actions and marked return maps}{equation.20.24}{}}
\newlabel{iv:k10:eq:node-trace@cref}{{[equation][24][20]20.24}{[1][1237][]1237}{}{}{}}
\newlabel{iv:k10:eq:physical-index}{{20.25}{1238}{Circle actions and marked return maps}{equation.20.25}{}}
\newlabel{iv:k10:eq:physical-index@cref}{{[equation][25][20]20.25}{[1][1238][]1238}{}{}{}}
\newlabel{night:P3K.17}{{20.4}{1238}{Charged cap for the real flop bordism}{theorem.20.4}{}}
\newlabel{night:P3K.17@cref}{{[theorem][4][20]20.4}{[1][1238][]1238}{}{}{}}
\newlabel{iv:k17:part:master}{{{{(1)}}}{1239}{Circle actions and marked return maps}{section*.1107}{}}
\newlabel{iv:k17:part:master@cref}{{[enumi][1][]{{(1)}}}{[1][1239][]1239}{}{}{}}
\newlabel{iv:k17:part:joint-cap}{{{{(2)}}}{1240}{Circle actions and marked return maps}{section*.1108}{}}
\newlabel{iv:k17:part:joint-cap@cref}{{[enumi][2][]{{(2)}}}{[1][1240][]1240}{}{}{}}
\newlabel{iv:k17:eq:line}{{20.26}{1240}{Circle actions and marked return maps}{equation.20.26}{}}
\newlabel{iv:k17:eq:line@cref}{{[equation][26][20]20.26}{[1][1240][]1240}{}{}{}}
\newlabel{iv:k17:eq:cap-ends}{{20.27}{1240}{Circle actions and marked return maps}{equation.20.27}{}}
\newlabel{iv:k17:eq:cap-ends@cref}{{[equation][27][20]20.27}{[1][1240][]1240}{}{}{}}
\newlabel{iv:k17:part:parameter-gauge}{{{{(3)}}}{1241}{Circle actions and marked return maps}{section*.1109}{}}
\newlabel{iv:k17:part:parameter-gauge@cref}{{[enumi][3][]{{(3)}}}{[1][1241][]1241}{}{}{}}
\newlabel{iv:k17:eq:cox}{{20.28}{1241}{Circle actions and marked return maps}{equation.20.28}{}}
\newlabel{iv:k17:eq:cox@cref}{{[equation][28][20]20.28}{[1][1241][]1241}{}{}{}}
\newlabel{iv:k17:eq:pair}{{20.29}{1242}{Circle actions and marked return maps}{equation.20.29}{}}
\newlabel{iv:k17:eq:pair@cref}{{[equation][29][20]20.29}{[1][1242][]1242}{}{}{}}
\newlabel{iv:k17:part:fixed-boundary}{{{{(4)}}}{1242}{Circle actions and marked return maps}{section*.1110}{}}
\newlabel{iv:k17:part:fixed-boundary@cref}{{[enumi][4][]{{(4)}}}{[1][1242][]1242}{}{}{}}
\newlabel{iv:k17:remark:source-data}{{20.5}{1244}{Source pairs and marked cap data}{remark.20.5}{}}
\newlabel{iv:k17:remark:source-data@cref}{{[remark][5][20]20.5}{[1][1244][]1244}{}{}{}}
\newlabel{night:P3K.22}{{20.6}{1244}{Primitive elliptic sphere families and smooth cap orders}{theorem.20.6}{}}
\newlabel{night:P3K.22@cref}{{[theorem][6][20]20.6}{[1][1244][]1244}{}{}{}}
\newlabel{iv:correction:P3K.22}{{20.6}{1244}{Primitive elliptic sphere families and smooth cap orders}{theorem.20.6}{}}
\newlabel{iv:correction:P3K.22@cref}{{[theorem][6][20]20.6}{[1][1244][]1244}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.1}{{20.30}{1245}{Primitive elliptic sphere families and smooth cap orders}{equation.20.30}{}}
\newlabel{iv:k22:eq:P3K.22.1@cref}{{[equation][30][20]20.30}{[1][1245][]1245}{}{}{}}
\newlabel{iv:k22:part:source}{{2}{1245}{Circle actions and marked return maps}{section*.1111}{}}
\newlabel{iv:k22:part:source@cref}{{[enumi][2][]2}{[1][1245][]1245}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.2}{{20.31}{1246}{Circle actions and marked return maps}{equation.20.31}{}}
\newlabel{iv:k22:eq:P3K.22.2@cref}{{[equation][31][20]20.31}{[1][1246][]1246}{}{}{}}
\newlabel{iv:k22:eq:line-lift}{{20.32}{1246}{Circle actions and marked return maps}{equation.20.32}{}}
\newlabel{iv:k22:eq:line-lift@cref}{{[equation][32][20]20.32}{[1][1246][]1246}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.3}{{20.33}{1247}{Circle actions and marked return maps}{equation.20.33}{}}
\newlabel{iv:k22:eq:P3K.22.3@cref}{{[equation][33][20]20.33}{[1][1246][]1247}{}{}{}}
\newlabel{iv:k22:part:chains}{{7}{1247}{Circle actions and marked return maps}{section*.1112}{}}
\newlabel{iv:k22:part:chains@cref}{{[enumi][7][]7}{[1][1247][]1247}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.4}{{20.34}{1248}{Circle actions and marked return maps}{equation.20.34}{}}
\newlabel{iv:k22:eq:P3K.22.4@cref}{{[equation][34][20]20.34}{[1][1248][]1248}{}{}{}}
\newlabel{iv:k22:part:rims}{{11}{1249}{Circle actions and marked return maps}{section*.1113}{}}
\newlabel{iv:k22:part:rims@cref}{{[enumi][11][]11}{[1][1249][]1249}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.5}{{20.35}{1249}{Circle actions and marked return maps}{equation.20.35}{}}
\newlabel{iv:k22:eq:P3K.22.5@cref}{{[equation][35][20]20.35}{[1][1249][]1249}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.6}{{20.36}{1250}{Circle actions and marked return maps}{equation.20.36}{}}
\newlabel{iv:k22:eq:P3K.22.6@cref}{{[equation][36][20]20.36}{[1][1249][]1250}{}{}{}}
\newlabel{iv:k22:part:cap-maps}{{15}{1250}{Circle actions and marked return maps}{section*.1114}{}}
\newlabel{iv:k22:part:cap-maps@cref}{{[enumi][15][]15}{[1][1250][]1250}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.7}{{20.37}{1251}{Circle actions and marked return maps}{equation.20.37}{}}
\newlabel{iv:k22:eq:P3K.22.7@cref}{{[equation][37][20]20.37}{[1][1251][]1251}{}{}{}}
\newlabel{iv:k22:eq:determinants}{{20.38}{1251}{Circle actions and marked return maps}{equation.20.38}{}}
\newlabel{iv:k22:eq:determinants@cref}{{[equation][38][20]20.38}{[1][1251][]1251}{}{}{}}
\newlabel{iv:k22:part:hopf-filling}{{21}{1252}{Circle actions and marked return maps}{section*.1115}{}}
\newlabel{iv:k22:part:hopf-filling@cref}{{[enumi][21][]21}{[1][1252][]1252}{}{}{}}
\newlabel{iv:k22:part:page-index}{{22}{1253}{Circle actions and marked return maps}{section*.1116}{}}
\newlabel{iv:k22:part:page-index@cref}{{[enumi][22][]22}{[1][1253][]1253}{}{}{}}
\newlabel{iv:k22:eq:P3K.22.8}{{20.39}{1254}{Circle actions and marked return maps}{equation.20.39}{}}
\newlabel{iv:k22:eq:P3K.22.8@cref}{{[equation][39][20]20.39}{[1][1254][]1254}{}{}{}}
\newlabel{night:P3K.23}{{20.7}{1255}{The fixed-edge Cox flop}{theorem.20.7}{}}
\newlabel{night:P3K.23@cref}{{[theorem][7][20]20.7}{[1][1254][]1255}{}{}{}}
\newlabel{iv:correction:P3K.23}{{20.7}{1255}{The fixed-edge Cox flop}{theorem.20.7}{}}
\newlabel{iv:correction:P3K.23@cref}{{[theorem][7][20]20.7}{[1][1254][]1255}{}{}{}}
\newlabel{iv:k23:eq:K23.1}{{20.40}{1255}{The fixed-edge Cox flop}{equation.20.40}{}}
\newlabel{iv:k23:eq:K23.1@cref}{{[equation][40][20]20.40}{[1][1255][]1255}{}{}{}}
\newlabel{iv:k23:part:products}{{20}{1255}{The two local products and the parameter clutch}{section*.1119}{}}
\newlabel{iv:k23:part:products@cref}{{[section][20][]20}{[1][1255][]1255}{}{}{}}
\newlabel{iv:k23:eq:K23.2}{{20.41}{1255}{The two local products and the parameter clutch}{equation.20.41}{}}
\newlabel{iv:k23:eq:K23.2@cref}{{[equation][41][20]20.41}{[1][1255][]1255}{}{}{}}
\newlabel{iv:k23:eq:K23.3}{{20.42}{1256}{The two local products and the parameter clutch}{equation.20.42}{}}
\newlabel{iv:k23:eq:K23.3@cref}{{[equation][42][20]20.42}{[1][1255][]1256}{}{}{}}
\newlabel{iv:k23:eq:K23.4}{{20.43}{1256}{The two local products and the parameter clutch}{equation.20.43}{}}
\newlabel{iv:k23:eq:K23.4@cref}{{[equation][43][20]20.43}{[1][1256][]1256}{}{}{}}
\newlabel{iv:k23:part:generators}{{20}{1256}{Relative generators and conjugation}{section*.1121}{}}
\newlabel{iv:k23:part:generators@cref}{{[section][20][]20}{[1][1256][]1256}{}{}{}}
\newlabel{iv:k23:eq:K23.5}{{20.44}{1257}{Relative generators and conjugation}{equation.20.44}{}}
\newlabel{iv:k23:eq:K23.5@cref}{{[equation][44][20]20.44}{[1][1256][]1257}{}{}{}}
\newlabel{iv:k23:part:conjugation}{{20}{1257}{Relative generators and conjugation}{section*.1122}{}}
\newlabel{iv:k23:part:conjugation@cref}{{[section][20][]20}{[1][1257][]1257}{}{}{}}
\newlabel{iv:k23:eq:K23.6}{{20.45}{1257}{Relative generators and conjugation}{equation.20.45}{}}
\newlabel{iv:k23:eq:K23.6@cref}{{[equation][45][20]20.45}{[1][1257][]1257}{}{}{}}
\newlabel{iv:k23:part:marked-hopf-clutch}{{20}{1258}{The integer coefficient from the Hopf quotient}{section*.1124}{}}
\newlabel{iv:k23:part:marked-hopf-clutch@cref}{{[section][20][]20}{[1][1257][]1258}{}{}{}}
\newlabel{iv:k23:eq:K23.7}{{20.46}{1258}{The integer coefficient from the Hopf quotient}{equation.20.46}{}}
\newlabel{iv:k23:eq:K23.7@cref}{{[equation][46][20]20.46}{[1][1258][]1258}{}{}{}}
\newlabel{iv:k23:eq:K23.8}{{20.47}{1258}{The integer coefficient from the Hopf quotient}{equation.20.47}{}}
\newlabel{iv:k23:eq:K23.8@cref}{{[equation][47][20]20.47}{[1][1258][]1258}{}{}{}}
\newlabel{iv:k23:eq:K23.9}{{20.48}{1258}{The integer coefficient from the Hopf quotient}{equation.20.48}{}}
\newlabel{iv:k23:eq:K23.9@cref}{{[equation][48][20]20.48}{[1][1258][]1258}{}{}{}}
\newlabel{iv:k23:eq:K23.10}{{20.49}{1258}{The integer coefficient from the Hopf quotient}{equation.20.49}{}}
\newlabel{iv:k23:eq:K23.10@cref}{{[equation][49][20]20.49}{[1][1258][]1258}{}{}{}}
\newlabel{iv:k23:part:central-sign}{{20}{1259}{The oriented central plumbing}{section*.1126}{}}
\newlabel{iv:k23:part:central-sign@cref}{{[section][20][]20}{[1][1259][]1259}{}{}{}}
\newlabel{iv:k23:eq:K23.11}{{20.50}{1259}{The oriented central plumbing}{equation.20.50}{}}
\newlabel{iv:k23:eq:K23.11@cref}{{[equation][50][20]20.50}{[1][1259][]1259}{}{}{}}
\newlabel{night:P3K.24}{{20.8}{1260}{Reduced type III scalar returns}{theorem.20.8}{}}
\newlabel{night:P3K.24@cref}{{[theorem][8][20]20.8}{[1][1260][]1260}{}{}{}}
\newlabel{iv:correction:P3K.24}{{20.8}{1260}{Reduced type III scalar returns}{theorem.20.8}{}}
\newlabel{iv:correction:P3K.24@cref}{{[theorem][8][20]20.8}{[1][1260][]1260}{}{}{}}
\newlabel{iv:k24:eq:1}{{20.51}{1260}{Reduced type III scalar returns}{equation.20.51}{}}
\newlabel{iv:k24:eq:1@cref}{{[equation][51][20]20.51}{[1][1260][]1260}{}{}{}}
\newlabel{iv:k24:part:scalar-closing}{{{{2.}}}{1260}{Circle actions and marked return maps}{section*.1127}{}}
\newlabel{iv:k24:part:scalar-closing@cref}{{[enumi][2][]{{2.}}}{[1][1260][]1260}{}{}{}}
\newlabel{iv:k24:eq:2}{{20.52}{1260}{Circle actions and marked return maps}{equation.20.52}{}}
\newlabel{iv:k24:eq:2@cref}{{[equation][52][20]20.52}{[1][1260][]1260}{}{}{}}
\newlabel{iv:k24:eq:3}{{20.53}{1260}{Circle actions and marked return maps}{equation.20.53}{}}
\newlabel{iv:k24:eq:3@cref}{{[equation][53][20]20.53}{[1][1260][]1260}{}{}{}}
\newlabel{iv:k24:eq:4}{{20.54}{1261}{Circle actions and marked return maps}{equation.20.54}{}}
\newlabel{iv:k24:eq:4@cref}{{[equation][54][20]20.54}{[1][1261][]1261}{}{}{}}
\newlabel{iv:k24:eq:5}{{20.55}{1261}{Circle actions and marked return maps}{equation.20.55}{}}
\newlabel{iv:k24:eq:5@cref}{{[equation][55][20]20.55}{[1][1261][]1261}{}{}{}}
\newlabel{iv:k24:eq:angular-cocycle}{{20.56}{1261}{Circle actions and marked return maps}{equation.20.56}{}}
\newlabel{iv:k24:eq:angular-cocycle@cref}{{[equation][56][20]20.56}{[1][1261][]1261}{}{}{}}
\newlabel{iv:k24:eq:6}{{20.57}{1262}{Circle actions and marked return maps}{equation.20.57}{}}
\newlabel{iv:k24:eq:6@cref}{{[equation][57][20]20.57}{[1][1261][]1262}{}{}{}}
\newlabel{iv:k24:eq:7}{{20.58}{1262}{Circle actions and marked return maps}{equation.20.58}{}}
\newlabel{iv:k24:eq:7@cref}{{[equation][58][20]20.58}{[1][1262][]1262}{}{}{}}
\newlabel{iv:k24:eq:8}{{20.59}{1263}{Circle actions and marked return maps}{equation.20.59}{}}
\newlabel{iv:k24:eq:8@cref}{{[equation][59][20]20.59}{[1][1263][]1263}{}{}{}}
\newlabel{iv:k24:part:page-index}{{{{10.}}}{1263}{Circle actions and marked return maps}{section*.1128}{}}
\newlabel{iv:k24:part:page-index@cref}{{[enumi][10][]{{10.}}}{[1][1263][]1263}{}{}{}}
\newlabel{iv:k24:eq:9}{{20.60}{1264}{Circle actions and marked return maps}{equation.20.60}{}}
\newlabel{iv:k24:eq:9@cref}{{[equation][60][20]20.60}{[1][1263][]1264}{}{}{}}
\newlabel{iv:k24:eq:10}{{20.61}{1264}{Circle actions and marked return maps}{equation.20.61}{}}
\newlabel{iv:k24:eq:10@cref}{{[equation][61][20]20.61}{[1][1264][]1264}{}{}{}}
\newlabel{iv:k24:part:alternative-source}{{{{12.}}}{1265}{Circle actions and marked return maps}{section*.1129}{}}
\newlabel{iv:k24:part:alternative-source@cref}{{[enumi][12][]{{12.}}}{[1][1264][]1265}{}{}{}}
\newlabel{night:P3K.25}{{20.9}{1265}{Primitive vertical fan returns}{theorem.20.9}{}}
\newlabel{night:P3K.25@cref}{{[theorem][9][20]20.9}{[1][1265][]1265}{}{}{}}
\newlabel{iv:correction:P3K.25}{{20.9}{1265}{Primitive vertical fan returns}{theorem.20.9}{}}
\newlabel{iv:correction:P3K.25@cref}{{[theorem][9][20]20.9}{[1][1265][]1265}{}{}{}}
\newlabel{iv:k25:eq:return}{{20.62}{1265}{Primitive vertical fan returns}{equation.20.62}{}}
\newlabel{iv:k25:eq:return@cref}{{[equation][62][20]20.62}{[1][1265][]1265}{}{}{}}
\newlabel{iv:k25:part:square}{{1}{1266}{Circle actions and marked return maps}{section*.1130}{}}
\newlabel{iv:k25:part:square@cref}{{[enumi][1][]1}{[1][1265][]1266}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.2}{{20.63}{1266}{Circle actions and marked return maps}{equation.20.63}{}}
\newlabel{iv:k25:eq:P3K.25.2@cref}{{[equation][63][20]20.63}{[1][1266][]1266}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.3}{{20.64}{1266}{Circle actions and marked return maps}{equation.20.64}{}}
\newlabel{iv:k25:eq:P3K.25.3@cref}{{[equation][64][20]20.64}{[1][1266][]1266}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.4}{{20.65}{1266}{Circle actions and marked return maps}{equation.20.65}{}}
\newlabel{iv:k25:eq:P3K.25.4@cref}{{[equation][65][20]20.65}{[1][1266][]1266}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.5}{{20.66}{1266}{Circle actions and marked return maps}{equation.20.66}{}}
\newlabel{iv:k25:eq:P3K.25.5@cref}{{[equation][66][20]20.66}{[1][1266][]1266}{}{}{}}
\newlabel{iv:k25:part:scalar}{{4}{1267}{Circle actions and marked return maps}{section*.1131}{}}
\newlabel{iv:k25:part:scalar@cref}{{[enumi][4][]4}{[1][1267][]1267}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.6}{{20.67}{1267}{Circle actions and marked return maps}{equation.20.67}{}}
\newlabel{iv:k25:eq:P3K.25.6@cref}{{[equation][67][20]20.67}{[1][1267][]1267}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.7}{{20.68}{1267}{Circle actions and marked return maps}{equation.20.68}{}}
\newlabel{iv:k25:eq:P3K.25.7@cref}{{[equation][68][20]20.68}{[1][1267][]1267}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.8}{{20.69}{1267}{Circle actions and marked return maps}{equation.20.69}{}}
\newlabel{iv:k25:eq:P3K.25.8@cref}{{[equation][69][20]20.69}{[1][1267][]1267}{}{}{}}
\newlabel{iv:k25:part:inner-cap}{{7}{1268}{Circle actions and marked return maps}{section*.1132}{}}
\newlabel{iv:k25:part:inner-cap@cref}{{[enumi][7][]7}{[1][1268][]1268}{}{}{}}
\newlabel{iv:k25:eq:P3K.25.9}{{20.70}{1268}{Circle actions and marked return maps}{equation.20.70}{}}
\newlabel{iv:k25:eq:P3K.25.9@cref}{{[equation][70][20]20.70}{[1][1268][]1268}{}{}{}}
\newlabel{iv:k25:part:outer}{{9}{1269}{Circle actions and marked return maps}{section*.1133}{}}
\newlabel{iv:k25:part:outer@cref}{{[enumi][9][]9}{[1][1269][]1269}{}{}{}}
\newlabel{iv:k25:part:fan-return}{{10}{1269}{Circle actions and marked return maps}{section*.1134}{}}
\newlabel{iv:k25:part:fan-return@cref}{{[enumi][10][]10}{[1][1269][]1269}{}{}{}}
\newlabel{night:P3K.27}{{20.10}{1270}{Primitive cusp products and Cox comparison}{theorem.20.10}{}}
\newlabel{night:P3K.27@cref}{{[theorem][10][20]20.10}{[1][1270][]1270}{}{}{}}
\newlabel{iv:correction:P3K.27}{{20.10}{1270}{Primitive cusp products and Cox comparison}{theorem.20.10}{}}
\newlabel{iv:correction:P3K.27@cref}{{[theorem][10][20]20.10}{[1][1270][]1270}{}{}{}}
\newlabel{iv:k27:eq:reference-pair}{{20.71}{1270}{Primitive cusp products and Cox comparison}{equation.20.71}{}}
\newlabel{iv:k27:eq:reference-pair@cref}{{[equation][71][20]20.71}{[1][1270][]1270}{}{}{}}
\newlabel{iv:k27:part:source-products}{{20}{1271}{The two extending products}{section*.1137}{}}
\newlabel{iv:k27:part:source-products@cref}{{[section][20][]20}{[1][1271][]1271}{}{}{}}
\newlabel{iv:k27:eq:periods}{{20.72}{1271}{The two extending products}{equation.20.72}{}}
\newlabel{iv:k27:eq:periods@cref}{{[equation][72][20]20.72}{[1][1271][]1271}{}{}{}}
\newlabel{iv:k27:eq:origins}{{20.73}{1271}{The two extending products}{equation.20.73}{}}
\newlabel{iv:k27:eq:origins@cref}{{[equation][73][20]20.73}{[1][1271][]1271}{}{}{}}
\newlabel{iv:k27:eq:bounded-return}{{20.74}{1271}{The two extending products}{equation.20.74}{}}
\newlabel{iv:k27:eq:bounded-return@cref}{{[equation][74][20]20.74}{[1][1271][]1271}{}{}{}}
\newlabel{iv:k27:eq:transition}{{20.75}{1271}{The two extending products}{equation.20.75}{}}
\newlabel{iv:k27:eq:transition@cref}{{[equation][75][20]20.75}{[1][1271][]1271}{}{}{}}
\newlabel{iv:k27:part:node-extension}{{20}{1273}{The smooth extension at the node}{section*.1140}{}}
\newlabel{iv:k27:part:node-extension@cref}{{[section][20][]20}{[1][1273][]1273}{}{}{}}
\newlabel{iv:k27:eq:node-chart}{{20.76}{1273}{The smooth extension at the node}{equation.20.76}{}}
\newlabel{iv:k27:eq:node-chart@cref}{{[equation][76][20]20.76}{[1][1273][]1273}{}{}{}}
\newlabel{iv:k27:eq:product}{{20.77}{1273}{The smooth extension at the node}{equation.20.77}{}}
\newlabel{iv:k27:eq:product@cref}{{[equation][77][20]20.77}{[1][1273][]1273}{}{}{}}
\newlabel{iv:k27:eq:derivative}{{20.78}{1274}{The full derivative and its relative contraction}{equation.20.78}{}}
\newlabel{iv:k27:eq:derivative@cref}{{[equation][78][20]20.78}{[1][1274][]1274}{}{}{}}
\newlabel{iv:k27:part:fixed-frame}{{20}{1274}{The fixed-frame comparison}{section*.1143}{}}
\newlabel{iv:k27:part:fixed-frame@cref}{{[section][20][]20}{[1][1274][]1274}{}{}{}}
\newlabel{iv:k27:eq:quaternion-product}{{20.79}{1274}{The full Cox normal product}{equation.20.79}{}}
\newlabel{iv:k27:eq:quaternion-product@cref}{{[equation][79][20]20.79}{[1][1274][]1274}{}{}{}}
\newlabel{iv:k27:eq:hopf-frame}{{20.80}{1274}{The full Cox normal product}{equation.20.80}{}}
\newlabel{iv:k27:eq:hopf-frame@cref}{{[equation][80][20]20.80}{[1][1274][]1274}{}{}{}}
\newlabel{iv:k27:eq:cox-coefficients}{{20.81}{1275}{The complete character dictionary}{equation.20.81}{}}
\newlabel{iv:k27:eq:cox-coefficients@cref}{{[equation][81][20]20.81}{[1][1275][]1275}{}{}{}}
\newlabel{iv:k27:eq:full-normal-map}{{20.82}{1275}{The complete character dictionary}{equation.20.82}{}}
\newlabel{iv:k27:eq:full-normal-map@cref}{{[equation][82][20]20.82}{[1][1275][]1275}{}{}{}}
\newlabel{iv:k27:eq:unit-normal-map}{{20.83}{1276}{The common origin square and the full cap seam}{equation.20.83}{}}
\newlabel{iv:k27:eq:unit-normal-map@cref}{{[equation][83][20]20.83}{[1][1276][]1276}{}{}{}}
\newlabel{iv:k27:part:integer-coordinates}{{20}{1277}{The integer coordinates}{section*.1148}{}}
\newlabel{iv:k27:part:integer-coordinates@cref}{{[section][20][]20}{[1][1277][]1277}{}{}{}}
\newlabel{iv:k27:eq:quotient-normal}{{20.84}{1277}{The actual graph and its quotient normal}{equation.20.84}{}}
\newlabel{iv:k27:eq:quotient-normal@cref}{{[equation][84][20]20.84}{[1][1277][]1277}{}{}{}}
\newlabel{iv:k27:eq:graph-matrix}{{20.85}{1278}{The actual graph and its quotient normal}{equation.20.85}{}}
\newlabel{iv:k27:eq:graph-matrix@cref}{{[equation][85][20]20.85}{[1][1277][]1278}{}{}{}}
\newlabel{iv:k27:eq:normal-clutch}{{20.86}{1278}{The full clutch and its transgression}{equation.20.86}{}}
\newlabel{iv:k27:eq:normal-clutch@cref}{{[equation][86][20]20.86}{[1][1278][]1278}{}{}{}}
\newlabel{iv:k27:eq:normal-pairing}{{20.87}{1278}{The full clutch and its transgression}{equation.20.87}{}}
\newlabel{iv:k27:eq:normal-pairing@cref}{{[equation][87][20]20.87}{[1][1278][]1278}{}{}{}}
\newlabel{iv:k27:eq:gysin-pairings}{{20.88}{1279}{The determinant on the capped base and the fibre integrals}{equation.20.88}{}}
\newlabel{iv:k27:eq:gysin-pairings@cref}{{[equation][88][20]20.88}{[1][1279][]1279}{}{}{}}
\newlabel{night:P3K.29}{{20.11}{1280}{Exterior bases and scalar return maps}{theorem.20.11}{}}
\newlabel{night:P3K.29@cref}{{[theorem][11][20]20.11}{[1][1280][]1280}{}{}{}}
\newlabel{iv:correction:P3K.29}{{20.11}{1280}{Exterior bases and scalar return maps}{theorem.20.11}{}}
\newlabel{iv:correction:P3K.29@cref}{{[theorem][11][20]20.11}{[1][1280][]1280}{}{}{}}
\newlabel{iv:subunit:k29:statement}{{20.11}{1280}{Exterior bases and scalar return maps}{section*.1153}{}}
\newlabel{iv:subunit:k29:statement@cref}{{[theorem][11][20]20.11}{[1][1280][]1280}{}{}{}}
\newlabel{iv:k29:part:exterior}{{20}{1280}{The common exterior and its integral bases}{section*.1155}{}}
\newlabel{iv:k29:part:exterior@cref}{{[section][20][]20}{[1][1280][]1280}{}{}{}}
\newlabel{iv:k29:eq:P3K.29.1}{{20.89}{1281}{The common exterior and its integral bases}{equation.20.89}{}}
\newlabel{iv:k29:eq:P3K.29.1@cref}{{[equation][89][20]20.89}{[1][1281][]1281}{}{}{}}
\newlabel{iv:k29:part:duality}{{20}{1282}{Relative duality and the boundary maps}{section*.1157}{}}
\newlabel{iv:k29:part:duality@cref}{{[section][20][]20}{[1][1282][]1282}{}{}{}}
\newlabel{iv:k29:eq:P3K.29.2}{{20.90}{1282}{Relative duality and the boundary maps}{equation.20.90}{}}
\newlabel{iv:k29:eq:P3K.29.2@cref}{{[equation][90][20]20.90}{[1][1282][]1282}{}{}{}}
\newlabel{iv:k29:part:reciprocal-section}{{20}{1282}{Relative duality and the boundary maps}{section*.1158}{}}
\newlabel{iv:k29:part:reciprocal-section@cref}{{[section][20][]20}{[1][1282][]1282}{}{}{}}
\newlabel{iv:k29:eq:exceptional-divisor}{{20.91}{1283}{Relative duality and the boundary maps}{equation.20.91}{}}
\newlabel{iv:k29:eq:exceptional-divisor@cref}{{[equation][91][20]20.91}{[1][1282][]1283}{}{}{}}
\newlabel{iv:k29:eq:reciprocal-boundary}{{20.92}{1284}{Relative duality and the boundary maps}{equation.20.92}{}}
\newlabel{iv:k29:eq:reciprocal-boundary@cref}{{[equation][92][20]20.92}{[1][1284][]1284}{}{}{}}
\newlabel{iv:k29:eq:meridian-flop}{{20.93}{1284}{Relative duality and the boundary maps}{equation.20.93}{}}
\newlabel{iv:k29:eq:meridian-flop@cref}{{[equation][93][20]20.93}{[1][1284][]1284}{}{}{}}
\newlabel{iv:k29:eq:basis-matrices}{{20.94}{1284}{Relative duality and the boundary maps}{equation.20.94}{}}
\newlabel{iv:k29:eq:basis-matrices@cref}{{[equation][94][20]20.94}{[1][1284][]1284}{}{}{}}
\newlabel{iv:k29:eq:relative-flop}{{20.95}{1284}{Relative duality and the boundary maps}{equation.20.95}{}}
\newlabel{iv:k29:eq:relative-flop@cref}{{[equation][95][20]20.95}{[1][1284][]1284}{}{}{}}
\newlabel{iv:k29:part:variation-symmetry}{{20}{1285}{Relative duality and the boundary maps}{section*.1159}{}}
\newlabel{iv:k29:part:variation-symmetry@cref}{{[section][20][]20}{[1][1285][]1285}{}{}{}}
\newlabel{iv:k29:eq:frame-square}{{20.96}{1285}{Relative duality and the boundary maps}{equation.20.96}{}}
\newlabel{iv:k29:eq:frame-square@cref}{{[equation][96][20]20.96}{[1][1285][]1285}{}{}{}}
\newlabel{iv:k29:eq:frame-pairing}{{20.97}{1286}{Relative duality and the boundary maps}{equation.20.97}{}}
\newlabel{iv:k29:eq:frame-pairing@cref}{{[equation][97][20]20.97}{[1][1286][]1286}{}{}{}}
\newlabel{iv:k29:eq:ordinary-initial-matrix}{{20.98}{1287}{Relative duality and the boundary maps}{equation.20.98}{}}
\newlabel{iv:k29:eq:ordinary-initial-matrix@cref}{{[equation][98][20]20.98}{[1][1287][]1287}{}{}{}}
\newlabel{night:P3K.30}{{20.12}{1287}{Reference cusp products and characteristic pairs}{theorem.20.12}{}}
\newlabel{night:P3K.30@cref}{{[theorem][12][20]20.12}{[1][1287][]1287}{}{}{}}
\newlabel{iv:correction:P3K.30}{{20.12}{1287}{Reference cusp products and characteristic pairs}{theorem.20.12}{}}
\newlabel{iv:correction:P3K.30@cref}{{[theorem][12][20]20.12}{[1][1287][]1287}{}{}{}}
\newlabel{iv:k30:eq:reference-pair}{{20.99}{1287}{Reference cusp products and characteristic pairs}{equation.20.99}{}}
\newlabel{iv:k30:eq:reference-pair@cref}{{[equation][99][20]20.99}{[1][1287][]1287}{}{}{}}
\newlabel{iv:k30:part:cusp-products}{{20}{1288}{The two signed cusp products}{section*.1162}{}}
\newlabel{iv:k30:part:cusp-products@cref}{{[section][20][]20}{[1][1288][]1288}{}{}{}}
\newlabel{iv:k30:eq:cusp-period}{{20.100}{1288}{The two signed cusp products}{equation.20.100}{}}
\newlabel{iv:k30:eq:cusp-period@cref}{{[equation][100][20]20.100}{[1][1288][]1288}{}{}{}}
\newlabel{iv:k30:eq:cusp-origins}{{20.101}{1288}{The two signed cusp products}{equation.20.101}{}}
\newlabel{iv:k30:eq:cusp-origins@cref}{{[equation][101][20]20.101}{[1][1288][]1288}{}{}{}}
\newlabel{iv:k30:eq:origin-seam}{{20.102}{1288}{The two signed cusp products}{equation.20.102}{}}
\newlabel{iv:k30:eq:origin-seam@cref}{{[equation][102][20]20.102}{[1][1288][]1288}{}{}{}}
\newlabel{iv:k30:eq:bounded-map}{{20.103}{1289}{The two signed cusp products}{equation.20.103}{}}
\newlabel{iv:k30:eq:bounded-map@cref}{{[equation][103][20]20.103}{[1][1288][]1289}{}{}{}}
\newlabel{iv:k30:eq:origin-difference}{{20.104}{1289}{The two signed cusp products}{equation.20.104}{}}
\newlabel{iv:k30:eq:origin-difference@cref}{{[equation][104][20]20.104}{[1][1289][]1289}{}{}{}}
\newlabel{iv:k30:eq:node-overlap}{{20.105}{1290}{The smooth node extension and normal inverse}{equation.20.105}{}}
\newlabel{iv:k30:eq:node-overlap@cref}{{[equation][105][20]20.105}{[1][1290][]1290}{}{}{}}
\newlabel{iv:k30:eq:node-comparison}{{20.106}{1290}{The smooth node extension and normal inverse}{equation.20.106}{}}
\newlabel{iv:k30:eq:node-comparison@cref}{{[equation][106][20]20.106}{[1][1290][]1290}{}{}{}}
\newlabel{iv:k30:eq:normal-triangle}{{20.107}{1290}{The smooth node extension and normal inverse}{equation.20.107}{}}
\newlabel{iv:k30:eq:normal-triangle@cref}{{[equation][107][20]20.107}{[1][1290][]1290}{}{}{}}
\newlabel{iv:k30:eq:quaternion-frame}{{20.108}{1291}{The initial Cox product and the bounded units}{equation.20.108}{}}
\newlabel{iv:k30:eq:quaternion-frame@cref}{{[equation][108][20]20.108}{[1][1290][]1291}{}{}{}}
\newlabel{iv:k30:eq:bounded-quaternion}{{20.109}{1292}{The initial Cox product and the bounded units}{equation.20.109}{}}
\newlabel{iv:k30:eq:bounded-quaternion@cref}{{[equation][109][20]20.109}{[1][1292][]1292}{}{}{}}
\newlabel{iv:k30:eq:binding-angle}{{20.110}{1292}{The binding chart and the parameter angle}{equation.20.110}{}}
\newlabel{iv:k30:eq:binding-angle@cref}{{[equation][110][20]20.110}{[1][1292][]1292}{}{}{}}
\newlabel{iv:k30:eq:binding-coordinate}{{20.111}{1292}{The binding chart and the parameter angle}{equation.20.111}{}}
\newlabel{iv:k30:eq:binding-coordinate@cref}{{[equation][111][20]20.111}{[1][1292][]1292}{}{}{}}
\newlabel{iv:k30:eq:binding-ray}{{20.112}{1293}{The binding chart and the parameter angle}{equation.20.112}{}}
\newlabel{iv:k30:eq:binding-ray@cref}{{[equation][112][20]20.112}{[1][1293][]1293}{}{}{}}
\newlabel{iv:k30:part:normal-clutch}{{20}{1293}{The normal quotient and the complete clutch}{section*.1168}{}}
\newlabel{iv:k30:part:normal-clutch@cref}{{[section][20][]20}{[1][1293][]1293}{}{}{}}
\newlabel{iv:k30:eq:normal-quotient}{{20.113}{1293}{The normal quotient and the complete clutch}{equation.20.113}{}}
\newlabel{iv:k30:eq:normal-quotient@cref}{{[equation][113][20]20.113}{[1][1293][]1293}{}{}{}}
\newlabel{iv:k30:eq:normal-matrix}{{20.114}{1293}{The normal quotient and the complete clutch}{equation.20.114}{}}
\newlabel{iv:k30:eq:normal-matrix@cref}{{[equation][114][20]20.114}{[1][1293][]1293}{}{}{}}
\newlabel{iv:k30:eq:normal-clutch}{{20.115}{1294}{The normal quotient and the complete clutch}{equation.20.115}{}}
\newlabel{iv:k30:eq:normal-clutch@cref}{{[equation][115][20]20.115}{[1][1294][]1294}{}{}{}}
\newlabel{iv:k30:eq:normal-pairing}{{20.116}{1294}{The normal quotient and the complete clutch}{equation.20.116}{}}
\newlabel{iv:k30:eq:normal-pairing@cref}{{[equation][116][20]20.116}{[1][1294][]1294}{}{}{}}
\newlabel{iv:k30:part:integer-coordinates}{{20}{1295}{The integral characteristic pair and native coordinates}{section*.1170}{}}
\newlabel{iv:k30:part:integer-coordinates@cref}{{[section][20][]20}{[1][1295][]1295}{}{}{}}
\newlabel{iv:k30:eq:page-characteristics}{{20.117}{1295}{The integral characteristic pair and native coordinates}{equation.20.117}{}}
\newlabel{iv:k30:eq:page-characteristics@cref}{{[equation][117][20]20.117}{[1][1295][]1295}{}{}{}}
\newlabel{iv:k30:eq:dual-characteristics}{{20.118}{1296}{The integral characteristic pair and native coordinates}{equation.20.118}{}}
\newlabel{iv:k30:eq:dual-characteristics@cref}{{[equation][118][20]20.118}{[1][1296][]1296}{}{}{}}
\newlabel{iv:k30:eq:native-coordinates}{{20.119}{1296}{The integral characteristic pair and native coordinates}{equation.20.119}{}}
\newlabel{iv:k30:eq:native-coordinates@cref}{{[equation][119][20]20.119}{[1][1296][]1296}{}{}{}}
\newlabel{night:P3K.31}{{20.13}{1296}{Product frames, flop resets and scalar fans}{theorem.20.13}{}}
\newlabel{night:P3K.31@cref}{{[theorem][13][20]20.13}{[1][1296][]1296}{}{}{}}
\newlabel{iv:correction:P3K.31}{{20.13}{1296}{Product frames, flop resets and scalar fans}{theorem.20.13}{}}
\newlabel{iv:correction:P3K.31@cref}{{[theorem][13][20]20.13}{[1][1296][]1296}{}{}{}}
\newlabel{iv:k31:part:ambient-product}{{20}{1297}{Ambient derivatives and the marked single-curve product}{section*.1172}{}}
\newlabel{iv:k31:part:ambient-product@cref}{{[section][20][]20}{[1][1297][]1297}{}{}{}}
\newlabel{iv:k31:eq:ambient-derivative}{{20.120}{1297}{Ambient derivatives and the marked single-curve product}{equation.20.120}{}}
\newlabel{iv:k31:eq:ambient-derivative@cref}{{[equation][120][20]20.120}{[1][1297][]1297}{}{}{}}
\newlabel{iv:k31:part:single-curve-restriction}{{20}{1297}{Restriction to the common exterior}{section*.1174}{}}
\newlabel{iv:k31:part:single-curve-restriction@cref}{{[section][20][]20}{[1][1297][]1297}{}{}{}}
\newlabel{iv:k31:eq:disc-restriction}{{20.121}{1298}{Restriction to the common exterior}{equation.20.121}{}}
\newlabel{iv:k31:eq:disc-restriction@cref}{{[equation][121][20]20.121}{[1][1298][]1298}{}{}{}}
\newlabel{iv:k31:eq:restricted-variation}{{20.122}{1298}{Restriction to the common exterior}{equation.20.122}{}}
\newlabel{iv:k31:eq:restricted-variation@cref}{{[equation][122][20]20.122}{[1][1298][]1298}{}{}{}}
\newlabel{iv:k31:part:product-frame}{{20}{1298}{The first product frame on a positive meridian}{section*.1176}{}}
\newlabel{iv:k31:part:product-frame@cref}{{[section][20][]20}{[1][1298][]1298}{}{}{}}
\newlabel{iv:k31:eq:first-product}{{20.123}{1298}{The first product frame on a positive meridian}{equation.20.123}{}}
\newlabel{iv:k31:eq:first-product@cref}{{[equation][123][20]20.123}{[1][1298][]1298}{}{}{}}
\newlabel{iv:k31:eq:frame-inverse}{{20.124}{1299}{The first product frame on a positive meridian}{equation.20.124}{}}
\newlabel{iv:k31:eq:frame-inverse@cref}{{[equation][124][20]20.124}{[1][1299][]1299}{}{}{}}
\newlabel{iv:k31:eq:product-frame}{{20.125}{1299}{The first product frame on a positive meridian}{equation.20.125}{}}
\newlabel{iv:k31:eq:product-frame@cref}{{[equation][125][20]20.125}{[1][1299][]1299}{}{}{}}
\newlabel{iv:k31:eq:frame-class}{{20.126}{1299}{The first product frame on a positive meridian}{equation.20.126}{}}
\newlabel{iv:k31:eq:frame-class@cref}{{[equation][126][20]20.126}{[1][1299][]1299}{}{}{}}
\newlabel{iv:k31:part:generator-derivative}{{20}{1300}{Derivative and variation of the relative generators}{section*.1178}{}}
\newlabel{iv:k31:part:generator-derivative@cref}{{[section][20][]20}{[1][1299][]1300}{}{}{}}
\newlabel{iv:k31:eq:generator-derivative}{{20.127}{1300}{Derivative and variation of the relative generators}{equation.20.127}{}}
\newlabel{iv:k31:eq:generator-derivative@cref}{{[equation][127][20]20.127}{[1][1300][]1300}{}{}{}}
\newlabel{iv:k31:part:relative-pair}{{20}{1300}{The integral product-frame dictionary}{section*.1180}{}}
\newlabel{iv:k31:part:relative-pair@cref}{{[section][20][]20}{[1][1300][]1300}{}{}{}}
\newlabel{iv:k31:eq:frame-square}{{20.128}{1300}{The integral product-frame dictionary}{equation.20.128}{}}
\newlabel{iv:k31:eq:frame-square@cref}{{[equation][128][20]20.128}{[1][1300][]1300}{}{}{}}
\newlabel{iv:k31:eq:relative-pair}{{20.129}{1301}{The integral product-frame dictionary}{equation.20.129}{}}
\newlabel{iv:k31:eq:relative-pair@cref}{{[equation][129][20]20.129}{[1][1300][]1301}{}{}{}}
\newlabel{iv:k31:eq:parity-dictionary}{{20.130}{1301}{The integral product-frame dictionary}{equation.20.130}{}}
\newlabel{iv:k31:eq:parity-dictionary@cref}{{[equation][130][20]20.130}{[1][1301][]1301}{}{}{}}
\newlabel{iv:subunit:k31:flop-frame-reset}{{20}{1301}{The ambient frame across the flop}{section*.1181}{}}
\newlabel{iv:subunit:k31:flop-frame-reset@cref}{{[section][20][]20}{[1][1301][]1301}{}{}{}}
\newlabel{iv:k31:part:flop-frame}{{20}{1301}{The ambient frame across the flop}{section*.1181}{}}
\newlabel{iv:k31:part:flop-frame@cref}{{[section][20][]20}{[1][1301][]1301}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.8}{{20.131}{1301}{The ambient frame across the flop}{equation.20.131}{}}
\newlabel{iv:k31:eq:P3K.31.8@cref}{{[equation][131][20]20.131}{[1][1301][]1301}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.9}{{20.132}{1301}{The ambient frame across the flop}{equation.20.132}{}}
\newlabel{iv:k31:eq:P3K.31.9@cref}{{[equation][132][20]20.132}{[1][1301][]1301}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.10}{{20.133}{1302}{The ambient frame across the flop}{equation.20.133}{}}
\newlabel{iv:k31:eq:P3K.31.10@cref}{{[equation][133][20]20.133}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.11}{{20.134}{1302}{The ambient frame across the flop}{equation.20.134}{}}
\newlabel{iv:k31:eq:P3K.31.11@cref}{{[equation][134][20]20.134}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:part:complex-reset}{{20}{1302}{The complex reset and its full family action}{section*.1183}{}}
\newlabel{iv:k31:part:complex-reset@cref}{{[section][20][]20}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.12}{{20.135}{1302}{The complex reset and its full family action}{equation.20.135}{}}
\newlabel{iv:k31:eq:P3K.31.12@cref}{{[equation][135][20]20.135}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.13}{{20.136}{1302}{The complex reset and its full family action}{equation.20.136}{}}
\newlabel{iv:k31:eq:P3K.31.13@cref}{{[equation][136][20]20.136}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.14}{{20.137}{1302}{The complex reset and its full family action}{equation.20.137}{}}
\newlabel{iv:k31:eq:P3K.31.14@cref}{{[equation][137][20]20.137}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.15}{{20.138}{1302}{The complex reset and its full family action}{equation.20.138}{}}
\newlabel{iv:k31:eq:P3K.31.15@cref}{{[equation][138][20]20.138}{[1][1302][]1302}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.16}{{20.139}{1303}{The complex reset and its full family action}{equation.20.139}{}}
\newlabel{iv:k31:eq:P3K.31.16@cref}{{[equation][139][20]20.139}{[1][1303][]1303}{}{}{}}
\newlabel{iv:k31:eq:P3K.31.17}{{20.140}{1303}{The complex reset and its full family action}{equation.20.140}{}}
\newlabel{iv:k31:eq:P3K.31.17@cref}{{[equation][140][20]20.140}{[1][1303][]1303}{}{}{}}
\newlabel{iv:k31:eq:reset-family}{{20.141}{1303}{The complex reset and its full family action}{equation.20.141}{}}
\newlabel{iv:k31:eq:reset-family@cref}{{[equation][141][20]20.141}{[1][1303][]1303}{}{}{}}
\newlabel{iv:k31:part:scalar-vertical}{{20}{1304}{A fixed source and two vertical fans}{section*.1185}{}}
\newlabel{iv:k31:part:scalar-vertical@cref}{{[section][20][]20}{[1][1304][]1304}{}{}{}}
\newlabel{iv:k31:eq:vertical-periods}{{20.142}{1304}{A fixed source and two vertical fans}{equation.20.142}{}}
\newlabel{iv:k31:eq:vertical-periods@cref}{{[equation][142][20]20.142}{[1][1304][]1304}{}{}{}}
\newlabel{iv:k31:eq:vertical-units}{{20.143}{1304}{A fixed source and two vertical fans}{equation.20.143}{}}
\newlabel{iv:k31:eq:vertical-units@cref}{{[equation][143][20]20.143}{[1][1304][]1304}{}{}{}}
\newlabel{iv:k31:part:scalar-cap}{{20}{1305}{The ordinary cap and its closed seam}{section*.1187}{}}
\newlabel{iv:k31:part:scalar-cap@cref}{{[section][20][]20}{[1][1304][]1305}{}{}{}}
\newlabel{iv:k31:eq:scalar-cap-square}{{20.144}{1305}{The ordinary cap and its closed seam}{equation.20.144}{}}
\newlabel{iv:k31:eq:scalar-cap-square@cref}{{[equation][144][20]20.144}{[1][1305][]1305}{}{}{}}
\newlabel{iv:k31:part:scalar-classes}{{20}{1305}{The two return values and the cocharacter}{section*.1189}{}}
\newlabel{iv:k31:part:scalar-classes@cref}{{[section][20][]20}{[1][1305][]1305}{}{}{}}
\newlabel{iv:k31:eq:scalar-classes}{{20.145}{1308}{The two return values and the cocharacter}{equation.20.145}{}}
\newlabel{iv:k31:eq:scalar-classes@cref}{{[equation][145][20]20.145}{[1][1308][]1308}{}{}{}}
\newlabel{iv:correction:k31:part:fan-transport}{{20}{1309}{The full ordered-fan application}{section*.1191}{}}
\newlabel{iv:correction:k31:part:fan-transport@cref}{{[section][20][]20}{[1][1308][]1309}{}{}{}}
\newlabel{iv:k31:part:scalar-fan-transport}{{20}{1309}{The full ordered-fan application}{section*.1192}{}}
\newlabel{iv:k31:part:scalar-fan-transport@cref}{{[section][20][]20}{[1][1308][]1309}{}{}{}}
\newlabel{iv:k31:eq:fan-characters}{{20.146}{1309}{The full ordered-fan application}{equation.20.146}{}}
\newlabel{iv:k31:eq:fan-characters@cref}{{[equation][146][20]20.146}{[1][1308][]1309}{}{}{}}
\newlabel{iv:k31:eq:fan-units}{{20.147}{1309}{The full ordered-fan application}{equation.20.147}{}}
\newlabel{iv:k31:eq:fan-units@cref}{{[equation][147][20]20.147}{[1][1309][]1309}{}{}{}}
\newlabel{night:P3K.32}{{20.14}{1310}{Signed cap data and reference characteristic pairs}{theorem.20.14}{}}
\newlabel{night:P3K.32@cref}{{[theorem][14][20]20.14}{[1][1309][]1310}{}{}{}}
\newlabel{iv:correction:P3K.32}{{20.14}{1310}{Signed cap data and reference characteristic pairs}{theorem.20.14}{}}
\newlabel{iv:correction:P3K.32@cref}{{[theorem][14][20]20.14}{[1][1309][]1310}{}{}{}}
\newlabel{iv:k32:eq:signed-cap-data}{{20.148}{1310}{Signed cap data and reference characteristic pairs}{equation.20.148}{}}
\newlabel{iv:k32:eq:signed-cap-data@cref}{{[equation][148][20]20.148}{[1][1310][]1310}{}{}{}}
\newlabel{iv:k32:eq:reference-pairs}{{20.149}{1310}{Signed cap data and reference characteristic pairs}{equation.20.149}{}}
\newlabel{iv:k32:eq:reference-pairs@cref}{{[equation][149][20]20.149}{[1][1310][]1310}{}{}{}}
\newlabel{iv:k32:eq:pair-conversion}{{20.150}{1310}{Signed cap data and reference characteristic pairs}{equation.20.150}{}}
\newlabel{iv:k32:eq:pair-conversion@cref}{{[equation][150][20]20.150}{[1][1310][]1310}{}{}{}}
\newlabel{iv:k32:eq:primitive-pairs}{{20.151}{1310}{Signed cap data and reference characteristic pairs}{equation.20.151}{}}
\newlabel{iv:k32:eq:primitive-pairs@cref}{{[equation][151][20]20.151}{[1][1310][]1310}{}{}{}}
\newlabel{iv:k32:part:source-cochain}{{20}{1311}{The holomorphic source cochain}{section*.1194}{}}
\newlabel{iv:k32:part:source-cochain@cref}{{[section][20][]20}{[1][1311][]1311}{}{}{}}
\newlabel{iv:k32:eq:source-tate-section}{{20.152}{1311}{The holomorphic source cochain}{equation.20.152}{}}
\newlabel{iv:k32:eq:source-tate-section@cref}{{[equation][152][20]20.152}{[1][1311][]1311}{}{}{}}
\newlabel{iv:k32:eq:source-line-cut}{{20.153}{1311}{The holomorphic source cochain}{equation.20.153}{}}
\newlabel{iv:k32:eq:source-line-cut@cref}{{[equation][153][20]20.153}{[1][1311][]1311}{}{}{}}
\newlabel{iv:k32:eq:source-canonical}{{20.154}{1312}{The holomorphic source cochain}{equation.20.154}{}}
\newlabel{iv:k32:eq:source-canonical@cref}{{[equation][154][20]20.154}{[1][1311][]1312}{}{}{}}
\newlabel{iv:k32:eq:source-direct-images}{{20.155}{1312}{The holomorphic source cochain}{equation.20.155}{}}
\newlabel{iv:k32:eq:source-direct-images@cref}{{[equation][155][20]20.155}{[1][1312][]1312}{}{}{}}
\newlabel{iv:k32:eq:source-translation}{{20.156}{1312}{The holomorphic source cochain}{equation.20.156}{}}
\newlabel{iv:k32:eq:source-translation@cref}{{[equation][156][20]20.156}{[1][1312][]1312}{}{}{}}
\newlabel{iv:k32:eq:source-line}{{20.157}{1313}{The holomorphic source cochain}{equation.20.157}{}}
\newlabel{iv:k32:eq:source-line@cref}{{[equation][157][20]20.157}{[1][1312][]1313}{}{}{}}
\newlabel{iv:k32:part:base-map}{{20}{1313}{The orbit-base maps}{section*.1196}{}}
\newlabel{iv:k32:part:base-map@cref}{{[section][20][]20}{[1][1313][]1313}{}{}{}}
\newlabel{iv:k32:eq:cap-angle}{{20.158}{1313}{The orbit-base maps}{equation.20.158}{}}
\newlabel{iv:k32:eq:cap-angle@cref}{{[equation][158][20]20.158}{[1][1313][]1313}{}{}{}}
\newlabel{iv:k32:eq:base-map}{{20.159}{1314}{The orbit-base maps}{equation.20.159}{}}
\newlabel{iv:k32:eq:base-map@cref}{{[equation][159][20]20.159}{[1][1313][]1314}{}{}{}}
\newlabel{iv:k32:eq:meridian-change}{{20.160}{1314}{The orbit-base maps}{equation.20.160}{}}
\newlabel{iv:k32:eq:meridian-change@cref}{{[equation][160][20]20.160}{[1][1314][]1314}{}{}{}}
\newlabel{iv:k32:eq:generator-change}{{20.161}{1314}{The orbit-base maps}{equation.20.161}{}}
\newlabel{iv:k32:eq:generator-change@cref}{{[equation][161][20]20.161}{[1][1314][]1314}{}{}{}}
\newlabel{iv:k32:part:topology}{{20}{1314}{The exterior and its integral quotient}{section*.1198}{}}
\newlabel{iv:k32:part:topology@cref}{{[section][20][]20}{[1][1314][]1314}{}{}{}}
\newlabel{iv:k32:eq:exterior-sequence}{{20.162}{1315}{The exterior and its integral quotient}{equation.20.162}{}}
\newlabel{iv:k32:eq:exterior-sequence@cref}{{[equation][162][20]20.162}{[1][1314][]1315}{}{}{}}
\newlabel{iv:k32:eq:smooth-rim-map}{{20.163}{1315}{The cap matrices and their inverses}{equation.20.163}{}}
\newlabel{iv:k32:eq:smooth-rim-map@cref}{{[equation][163][20]20.163}{[1][1315][]1315}{}{}{}}
\newlabel{iv:k32:eq:orbit-group}{{20.164}{1316}{The orbit group and the degree-one map}{equation.20.164}{}}
\newlabel{iv:k32:eq:orbit-group@cref}{{[equation][164][20]20.164}{[1][1316][]1316}{}{}{}}
\newlabel{iv:k32:eq:base-relations}{{20.165}{1317}{The orbit group and the degree-one map}{equation.20.165}{}}
\newlabel{iv:k32:eq:base-relations@cref}{{[equation][165][20]20.165}{[1][1317][]1317}{}{}{}}
\newlabel{iv:k32:part:parameter-closing}{{20}{1317}{Parameter closing and cusp origins}{section*.1202}{}}
\newlabel{iv:k32:part:parameter-closing@cref}{{[section][20][]20}{[1][1317][]1317}{}{}{}}
\newlabel{iv:k32:eq:parameter-closing}{{20.166}{1318}{Parameter closing and cusp origins}{equation.20.166}{}}
\newlabel{iv:k32:eq:parameter-closing@cref}{{[equation][166][20]20.166}{[1][1318][]1318}{}{}{}}
\newlabel{iv:k32:eq:parameter-unit}{{20.167}{1318}{Parameter closing and cusp origins}{equation.20.167}{}}
\newlabel{iv:k32:eq:parameter-unit@cref}{{[equation][167][20]20.167}{[1][1318][]1318}{}{}{}}
\newlabel{iv:k32:eq:cusp-origins}{{20.168}{1320}{Parameter closing and cusp origins}{equation.20.168}{}}
\newlabel{iv:k32:eq:cusp-origins@cref}{{[equation][168][20]20.168}{[1][1320][]1320}{}{}{}}
\newlabel{iv:k32:eq:parameter-origin}{{20.169}{1320}{Parameter closing and cusp origins}{equation.20.169}{}}
\newlabel{iv:k32:eq:parameter-origin@cref}{{[equation][169][20]20.169}{[1][1320][]1320}{}{}{}}
\newlabel{iv:k32:part:source-page}{{20}{1321}{The weighted page and its source charts}{section*.1204}{}}
\newlabel{iv:k32:part:source-page@cref}{{[section][20][]20}{[1][1321][]1321}{}{}{}}
\newlabel{iv:k32:eq:weighted-phases}{{20.170}{1321}{The weighted page and its source charts}{equation.20.170}{}}
\newlabel{iv:k32:eq:weighted-phases@cref}{{[equation][170][20]20.170}{[1][1321][]1321}{}{}{}}
\newlabel{iv:k32:eq:weighted-page}{{20.171}{1322}{The weighted page and its source charts}{equation.20.171}{}}
\newlabel{iv:k32:eq:weighted-page@cref}{{[equation][171][20]20.171}{[1][1321][]1322}{}{}{}}
\newlabel{iv:k32:eq:page-graph}{{20.172}{1322}{The weighted page and its source charts}{equation.20.172}{}}
\newlabel{iv:k32:eq:page-graph@cref}{{[equation][172][20]20.172}{[1][1322][]1322}{}{}{}}
\newlabel{iv:k32:eq:page-overlap}{{20.173}{1322}{The weighted page and its source charts}{equation.20.173}{}}
\newlabel{iv:k32:eq:page-overlap@cref}{{[equation][173][20]20.173}{[1][1322][]1322}{}{}{}}
\newlabel{iv:k32:eq:page-period-obstruction}{{20.174}{1324}{The translation cochain relative to the binding}{equation.20.174}{}}
\newlabel{iv:k32:eq:page-period-obstruction@cref}{{[equation][174][20]20.174}{[1][1324][]1324}{}{}{}}
\newlabel{iv:k32:eq:page-translation}{{20.175}{1325}{The translation cochain relative to the binding}{equation.20.175}{}}
\newlabel{iv:k32:eq:page-translation@cref}{{[equation][175][20]20.175}{[1][1325][]1325}{}{}{}}
\newlabel{iv:k32:part:page-line}{{20}{1325}{The corrected page line and its evaluation map}{section*.1208}{}}
\newlabel{iv:k32:part:page-line@cref}{{[section][20][]20}{[1][1325][]1325}{}{}{}}
\newlabel{iv:k32:eq:quadratic-line}{{20.176}{1326}{The corrected page line and its evaluation map}{equation.20.176}{}}
\newlabel{iv:k32:eq:quadratic-line@cref}{{[equation][176][20]20.176}{[1][1326][]1326}{}{}{}}
\newlabel{iv:k32:eq:page-line-square}{{20.177}{1328}{The corrected page line and its evaluation map}{equation.20.177}{}}
\newlabel{iv:k32:eq:page-line-square@cref}{{[equation][177][20]20.177}{[1][1328][]1328}{}{}{}}
\newlabel{iv:k32:eq:page-index}{{20.178}{1328}{The corrected page line and its evaluation map}{equation.20.178}{}}
\newlabel{iv:k32:eq:page-index@cref}{{[equation][178][20]20.178}{[1][1328][]1328}{}{}{}}
\newlabel{iv:k32:eq:page-euler-height}{{20.179}{1329}{The corrected page line and its evaluation map}{equation.20.179}{}}
\newlabel{iv:k32:eq:page-euler-height@cref}{{[equation][179][20]20.179}{[1][1329][]1329}{}{}{}}
\newlabel{iv:k32:part:normal-pair}{{20}{1329}{The corrected page line and its evaluation map}{section*.1209}{}}
\newlabel{iv:k32:part:normal-pair@cref}{{[section][20][]20}{[1][1329][]1329}{}{}{}}
\newlabel{iv:k32:eq:normal-angle}{{20.180}{1329}{The corrected page line and its evaluation map}{equation.20.180}{}}
\newlabel{iv:k32:eq:normal-angle@cref}{{[equation][180][20]20.180}{[1][1329][]1329}{}{}{}}
\newlabel{iv:k32:eq:binding-coordinate}{{20.181}{1329}{The corrected page line and its evaluation map}{equation.20.181}{}}
\newlabel{iv:k32:eq:binding-coordinate@cref}{{[equation][181][20]20.181}{[1][1329][]1329}{}{}{}}
\newlabel{iv:k32:eq:normal-quotient}{{20.182}{1330}{The corrected page line and its evaluation map}{equation.20.182}{}}
\newlabel{iv:k32:eq:normal-quotient@cref}{{[equation][182][20]20.182}{[1][1330][]1330}{}{}{}}
\newlabel{iv:k32:eq:normal-matrix}{{20.183}{1330}{The corrected page line and its evaluation map}{equation.20.183}{}}
\newlabel{iv:k32:eq:normal-matrix@cref}{{[equation][183][20]20.183}{[1][1330][]1330}{}{}{}}
\newlabel{iv:k32:eq:normal-clutch}{{20.184}{1331}{The corrected page line and its evaluation map}{equation.20.184}{}}
\newlabel{iv:k32:eq:normal-clutch@cref}{{[equation][184][20]20.184}{[1][1331][]1331}{}{}{}}
\newlabel{iv:k32:eq:normal-pairing}{{20.185}{1331}{The corrected page line and its evaluation map}{equation.20.185}{}}
\newlabel{iv:k32:eq:normal-pairing@cref}{{[equation][185][20]20.185}{[1][1331][]1331}{}{}{}}
\newlabel{iv:k32:eq:normal-origin-gauge}{{20.186}{1332}{The corrected page line and its evaluation map}{equation.20.186}{}}
\newlabel{iv:k32:eq:normal-origin-gauge@cref}{{[equation][186][20]20.186}{[1][1331][]1332}{}{}{}}
\newlabel{iv:k32:eq:normal-determinant}{{20.187}{1334}{The corrected page line and its evaluation map}{equation.20.187}{}}
\newlabel{iv:k32:eq:normal-determinant@cref}{{[equation][187][20]20.187}{[1][1334][]1334}{}{}{}}
\newlabel{iv:k32:eq:normal-native}{{20.188}{1336}{The corrected page line and its evaluation map}{equation.20.188}{}}
\newlabel{iv:k32:eq:normal-native@cref}{{[equation][188][20]20.188}{[1][1335][]1336}{}{}{}}
\newlabel{night:P3K.33}{{20.15}{1336}{Shorter logarithmic endpoints and fan returns}{theorem.20.15}{}}
\newlabel{night:P3K.33@cref}{{[theorem][15][20]20.15}{[1][1336][]1336}{}{}{}}
\newlabel{iv:correction:P3K.33}{{20.15}{1336}{Shorter logarithmic endpoints and fan returns}{theorem.20.15}{}}
\newlabel{iv:correction:P3K.33@cref}{{[theorem][15][20]20.15}{[1][1336][]1336}{}{}{}}
\newlabel{iv:k33:part:integral-cochain}{{20}{1336}{Circle actions and marked return maps}{section*.1210}{}}
\newlabel{iv:k33:part:integral-cochain@cref}{{[section][20][]20}{[1][1336][]1336}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.2}{{20.189}{1336}{Circle actions and marked return maps}{equation.20.189}{}}
\newlabel{iv:k33:eq:P3K.33.2@cref}{{[equation][189][20]20.189}{[1][1336][]1336}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.3}{{20.190}{1337}{Circle actions and marked return maps}{equation.20.190}{}}
\newlabel{iv:k33:eq:P3K.33.3@cref}{{[equation][190][20]20.190}{[1][1337][]1337}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.4}{{20.191}{1337}{Circle actions and marked return maps}{equation.20.191}{}}
\newlabel{iv:k33:eq:P3K.33.4@cref}{{[equation][191][20]20.191}{[1][1337][]1337}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.5}{{20.192}{1337}{Circle actions and marked return maps}{equation.20.192}{}}
\newlabel{iv:k33:eq:P3K.33.5@cref}{{[equation][192][20]20.192}{[1][1337][]1337}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.6}{{20.193}{1337}{Circle actions and marked return maps}{equation.20.193}{}}
\newlabel{iv:k33:eq:P3K.33.6@cref}{{[equation][193][20]20.193}{[1][1337][]1337}{}{}{}}
\newlabel{iv:k33:part:endpoint}{{20}{1337}{Circle actions and marked return maps}{section*.1211}{}}
\newlabel{iv:k33:part:endpoint@cref}{{[section][20][]20}{[1][1337][]1337}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.7}{{20.194}{1338}{Circle actions and marked return maps}{equation.20.194}{}}
\newlabel{iv:k33:eq:P3K.33.7@cref}{{[equation][194][20]20.194}{[1][1338][]1338}{}{}{}}
\newlabel{iv:k33:eq:finite-action}{{20.195}{1338}{Circle actions and marked return maps}{equation.20.195}{}}
\newlabel{iv:k33:eq:finite-action@cref}{{[equation][195][20]20.195}{[1][1338][]1338}{}{}{}}
\newlabel{iv:k33:eq:root-primitives}{{20.196}{1339}{Circle actions and marked return maps}{equation.20.196}{}}
\newlabel{iv:k33:eq:root-primitives@cref}{{[equation][196][20]20.196}{[1][1339][]1339}{}{}{}}
\newlabel{iv:k33:eq:finite-square}{{20.197}{1339}{Circle actions and marked return maps}{equation.20.197}{}}
\newlabel{iv:k33:eq:finite-square@cref}{{[equation][197][20]20.197}{[1][1339][]1339}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.8}{{20.198}{1340}{Circle actions and marked return maps}{equation.20.198}{}}
\newlabel{iv:k33:eq:P3K.33.8@cref}{{[equation][198][20]20.198}{[1][1339][]1340}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.9}{{20.199}{1340}{Circle actions and marked return maps}{equation.20.199}{}}
\newlabel{iv:k33:eq:P3K.33.9@cref}{{[equation][199][20]20.199}{[1][1340][]1340}{}{}{}}
\newlabel{iv:k33:eq:P3K.33.10}{{20.200}{1340}{Circle actions and marked return maps}{equation.20.200}{}}
\newlabel{iv:k33:eq:P3K.33.10@cref}{{[equation][200][20]20.200}{[1][1340][]1340}{}{}{}}
\newlabel{iv:k33:part:reference-frame}{{20}{1340}{Circle actions and marked return maps}{section*.1212}{}}
\newlabel{iv:k33:part:reference-frame@cref}{{[section][20][]20}{[1][1340][]1340}{}{}{}}
\newlabel{iv:k33:eq:origin}{{20.201}{1340}{Circle actions and marked return maps}{equation.20.201}{}}
\newlabel{iv:k33:eq:origin@cref}{{[equation][201][20]20.201}{[1][1340][]1340}{}{}{}}
\newlabel{iv:k33:eq:origin-step}{{20.202}{1341}{Circle actions and marked return maps}{equation.20.202}{}}
\newlabel{iv:k33:eq:origin-step@cref}{{[equation][202][20]20.202}{[1][1340][]1341}{}{}{}}
\newlabel{iv:k33:eq:full-seam}{{20.203}{1341}{Circle actions and marked return maps}{equation.20.203}{}}
\newlabel{iv:k33:eq:full-seam@cref}{{[equation][203][20]20.203}{[1][1341][]1341}{}{}{}}
\newlabel{iv:k33:eq:cox-coefficients}{{20.204}{1341}{The Cox coefficients and their reciprocal maps}{equation.20.204}{}}
\newlabel{iv:k33:eq:cox-coefficients@cref}{{[equation][204][20]20.204}{[1][1341][]1341}{}{}{}}
\newlabel{iv:k33:eq:fixed-origin-chart}{{20.205}{1342}{The Cox coefficients and their reciprocal maps}{equation.20.205}{}}
\newlabel{iv:k33:eq:fixed-origin-chart@cref}{{[equation][205][20]20.205}{[1][1342][]1342}{}{}{}}
\newlabel{iv:k33:eq:six-sheet-map}{{20.206}{1343}{The ordinary annulus and the six-sheet cover}{equation.20.206}{}}
\newlabel{iv:k33:eq:six-sheet-map@cref}{{[equation][206][20]20.206}{[1][1343][]1343}{}{}{}}
\newlabel{iv:k33:part:signed-pair}{{20}{1344}{The ordinary annulus and the six-sheet cover}{section*.1215}{}}
\newlabel{iv:k33:part:signed-pair@cref}{{[section][20][]20}{[1][1344][]1344}{}{}{}}
\newlabel{iv:k33:eq:base-map}{{20.207}{1344}{The ordinary annulus and the six-sheet cover}{equation.20.207}{}}
\newlabel{iv:k33:eq:base-map@cref}{{[equation][207][20]20.207}{[1][1344][]1344}{}{}{}}
\newlabel{iv:k33:eq:closing-base}{{20.208}{1344}{The scalar and constant-logarithm dictionary}{equation.20.208}{}}
\newlabel{iv:k33:eq:closing-base@cref}{{[equation][208][20]20.208}{[1][1344][]1344}{}{}{}}
\newlabel{iv:k33:eq:signed-phases}{{20.209}{1346}{The signed weighted sphere and its page}{equation.20.209}{}}
\newlabel{iv:k33:eq:signed-phases@cref}{{[equation][209][20]20.209}{[1][1346][]1346}{}{}{}}
\newlabel{iv:k33:eq:page-data}{{20.210}{1347}{The normal pair and integer descent}{equation.20.210}{}}
\newlabel{iv:k33:eq:page-data@cref}{{[equation][210][20]20.210}{[1][1347][]1347}{}{}{}}
\newlabel{iv:k33:eq:covered-pair}{{20.211}{1347}{The normal pair and integer descent}{equation.20.211}{}}
\newlabel{iv:k33:eq:covered-pair@cref}{{[equation][211][20]20.211}{[1][1347][]1347}{}{}{}}
\newlabel{iv:k33:eq:single-pair}{{20.212}{1348}{The normal pair and integer descent}{equation.20.212}{}}
\newlabel{iv:k33:eq:single-pair@cref}{{[equation][212][20]20.212}{[1][1348][]1348}{}{}{}}
\newlabel{night:P3K.34}{{20.16}{1348}{The component-supported OS49 returns}{theorem.20.16}{}}
\newlabel{night:P3K.34@cref}{{[theorem][16][20]20.16}{[1][1348][]1348}{}{}{}}
\newlabel{iv:correction:P3K.34}{{20.16}{1348}{The component-supported OS49 returns}{theorem.20.16}{}}
\newlabel{iv:correction:P3K.34@cref}{{[theorem][16][20]20.16}{[1][1348][]1348}{}{}{}}
\newlabel{iv:k34:part:source-cap}{{1}{1349}{Circle actions and marked return maps}{section*.1220}{}}
\newlabel{iv:k34:part:source-cap@cref}{{[enumi][1][]1}{[1][1349][]1349}{}{}{}}
\newlabel{iv:k34:eq:source}{{20.213}{1349}{Circle actions and marked return maps}{equation.20.213}{}}
\newlabel{iv:k34:eq:source@cref}{{[equation][213][20]20.213}{[1][1349][]1349}{}{}{}}
\newlabel{iv:k34:eq:source-root}{{20.214}{1349}{Circle actions and marked return maps}{equation.20.214}{}}
\newlabel{iv:k34:eq:source-root@cref}{{[equation][214][20]20.214}{[1][1349][]1349}{}{}{}}
\newlabel{iv:k34:eq:finite-generator}{{20.215}{1349}{Circle actions and marked return maps}{equation.20.215}{}}
\newlabel{iv:k34:eq:finite-generator@cref}{{[equation][215][20]20.215}{[1][1349][]1349}{}{}{}}
\newlabel{iv:k34:eq:finite-overlap}{{20.216}{1350}{Circle actions and marked return maps}{equation.20.216}{}}
\newlabel{iv:k34:eq:finite-overlap@cref}{{[equation][216][20]20.216}{[1][1349][]1350}{}{}{}}
\newlabel{iv:k34:eq:root-unit}{{20.217}{1350}{The coordinate units and the type-II chart}{equation.20.217}{}}
\newlabel{iv:k34:eq:root-unit@cref}{{[equation][217][20]20.217}{[1][1350][]1350}{}{}{}}
\newlabel{iv:k34:part:solid-tori}{{4}{1350}{The coordinate units and the type-II chart}{section*.1222}{}}
\newlabel{iv:k34:part:solid-tori@cref}{{[enumi][4][]4}{[1][1350][]1350}{}{}{}}
\newlabel{iv:k34:eq:ordinary-phases}{{20.218}{1351}{The coordinate units and the type-II chart}{equation.20.218}{}}
\newlabel{iv:k34:eq:ordinary-phases@cref}{{[equation][218][20]20.218}{[1][1351][]1351}{}{}{}}
\newlabel{iv:k34:eq:solid-torus-maps}{{20.219}{1351}{The coordinate units and the type-II chart}{equation.20.219}{}}
\newlabel{iv:k34:eq:solid-torus-maps@cref}{{[equation][219][20]20.219}{[1][1351][]1351}{}{}{}}
\newlabel{iv:k34:eq:finite-character}{{20.220}{1351}{The coordinate units and the type-II chart}{equation.20.220}{}}
\newlabel{iv:k34:eq:finite-character@cref}{{[equation][220][20]20.220}{[1][1351][]1351}{}{}{}}
\newlabel{iv:k34:part:source-page}{{5}{1352}{The coordinate units and the type-II chart}{section*.1223}{}}
\newlabel{iv:k34:part:source-page@cref}{{[enumi][5][]5}{[1][1351][]1352}{}{}{}}
\newlabel{iv:k34:eq:page-inverse}{{20.221}{1352}{The coordinate units and the type-II chart}{equation.20.221}{}}
\newlabel{iv:k34:eq:page-inverse@cref}{{[equation][221][20]20.221}{[1][1351][]1352}{}{}{}}
\newlabel{iv:k34:eq:page-cover}{{20.222}{1352}{The coordinate units and the type-II chart}{equation.20.222}{}}
\newlabel{iv:k34:eq:page-cover@cref}{{[equation][222][20]20.222}{[1][1352][]1352}{}{}{}}
\newlabel{iv:k34:part:origin-square}{{6}{1352}{The plus-origin square}{section*.1225}{}}
\newlabel{iv:k34:part:origin-square@cref}{{[enumi][6][]6}{[1][1352][]1352}{}{}{}}
\newlabel{iv:k34:eq:OC.3}{{20.223}{1353}{The plus-origin square}{equation.20.223}{}}
\newlabel{iv:k34:eq:OC.3@cref}{{[equation][223][20]20.223}{[1][1353][]1353}{}{}{}}
\newlabel{iv:k34:eq:OC.4}{{20.224}{1353}{The plus-origin square}{equation.20.224}{}}
\newlabel{iv:k34:eq:OC.4@cref}{{[equation][224][20]20.224}{[1][1353][]1353}{}{}{}}
\newlabel{iv:k34:eq:OC.5}{{20.225}{1353}{The plus-origin square}{equation.20.225}{}}
\newlabel{iv:k34:eq:OC.5@cref}{{[equation][225][20]20.225}{[1][1353][]1353}{}{}{}}
\newlabel{iv:k34:eq:origin-cocycle}{{20.226}{1354}{The plus-origin square}{equation.20.226}{}}
\newlabel{iv:k34:eq:origin-cocycle@cref}{{[equation][226][20]20.226}{[1][1353][]1354}{}{}{}}
\newlabel{iv:k34:eq:OC.6}{{20.227}{1354}{The plus-origin square}{equation.20.227}{}}
\newlabel{iv:k34:eq:OC.6@cref}{{[equation][227][20]20.227}{[1][1354][]1354}{}{}{}}
\newlabel{iv:k34:part:period-transport}{{6}{1354}{The moving period and its quotient transport}{section*.1227}{}}
\newlabel{iv:k34:part:period-transport@cref}{{[enumi][6][]6}{[1][1354][]1354}{}{}{}}
\newlabel{iv:k34:eq:moving-period-map}{{20.228}{1354}{The moving period and its quotient transport}{equation.20.228}{}}
\newlabel{iv:k34:eq:moving-period-map@cref}{{[equation][228][20]20.228}{[1][1354][]1354}{}{}{}}
\newlabel{iv:k34:eq:full-cox-derivative}{{20.229}{1355}{The moving period and its quotient transport}{equation.20.229}{}}
\newlabel{iv:k34:eq:full-cox-derivative@cref}{{[equation][229][20]20.229}{[1][1355][]1355}{}{}{}}
\newlabel{iv:k34:eq:transported-quotient}{{20.230}{1356}{The moving period and its quotient transport}{equation.20.230}{}}
\newlabel{iv:k34:eq:transported-quotient@cref}{{[equation][230][20]20.230}{[1][1356][]1356}{}{}{}}
\newlabel{iv:k34:eq:transported-tube}{{20.231}{1357}{The moving period and its quotient transport}{equation.20.231}{}}
\newlabel{iv:k34:eq:transported-tube@cref}{{[equation][231][20]20.231}{[1][1356][]1357}{}{}{}}
\newlabel{iv:k34:eq:origin-whole-seam}{{20.232}{1357}{The complete parameter seam}{equation.20.232}{}}
\newlabel{iv:k34:eq:origin-whole-seam@cref}{{[equation][232][20]20.232}{[1][1357][]1357}{}{}{}}
\newlabel{iv:k34:eq:origin-cap-seam}{{20.233}{1358}{The complete parameter seam}{equation.20.233}{}}
\newlabel{iv:k34:eq:origin-cap-seam@cref}{{[equation][233][20]20.233}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:eq:origin-derivative}{{20.234}{1358}{The complete parameter seam}{equation.20.234}{}}
\newlabel{iv:k34:eq:origin-derivative@cref}{{[equation][234][20]20.234}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:part:mixed-boundary}{{7}{1358}{The mixed boundary map}{section*.1230}{}}
\newlabel{iv:k34:part:mixed-boundary@cref}{{[enumi][7][]7}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:eq:OC.7}{{20.235}{1358}{The mixed boundary map}{equation.20.235}{}}
\newlabel{iv:k34:eq:OC.7@cref}{{[equation][235][20]20.235}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:eq:OC.8}{{20.236}{1358}{The mixed boundary map}{equation.20.236}{}}
\newlabel{iv:k34:eq:OC.8@cref}{{[equation][236][20]20.236}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:eq:OC.9}{{20.237}{1358}{The mixed boundary map}{equation.20.237}{}}
\newlabel{iv:k34:eq:OC.9@cref}{{[equation][237][20]20.237}{[1][1358][]1358}{}{}{}}
\newlabel{iv:k34:eq:OC.10}{{20.238}{1359}{The mixed boundary map}{equation.20.238}{}}
\newlabel{iv:k34:eq:OC.10@cref}{{[equation][238][20]20.238}{[1][1359][]1359}{}{}{}}
\newlabel{iv:k34:part:positive-normal}{{7}{1359}{The full Cox normal frame and its signed reference}{section*.1232}{}}
\newlabel{iv:k34:part:positive-normal@cref}{{[enumi][7][]7}{[1][1359][]1359}{}{}{}}
\newlabel{iv:k34:eq:normal-charts}{{20.239}{1359}{The full Cox normal frame and its signed reference}{equation.20.239}{}}
\newlabel{iv:k34:eq:normal-charts@cref}{{[equation][239][20]20.239}{[1][1359][]1359}{}{}{}}
\newlabel{iv:k34:eq:normal-quaternion}{{20.240}{1359}{The full Cox normal frame and its signed reference}{equation.20.240}{}}
\newlabel{iv:k34:eq:normal-quaternion@cref}{{[equation][240][20]20.240}{[1][1359][]1359}{}{}{}}
\newlabel{iv:k34:eq:normal-hopf}{{20.241}{1359}{The full Cox normal frame and its signed reference}{equation.20.241}{}}
\newlabel{iv:k34:eq:normal-hopf@cref}{{[equation][241][20]20.241}{[1][1359][]1359}{}{}{}}
\newlabel{iv:k34:eq:normal-coefficients}{{20.242}{1360}{The full Cox normal frame and its signed reference}{equation.20.242}{}}
\newlabel{iv:k34:eq:normal-coefficients@cref}{{[equation][242][20]20.242}{[1][1360][]1360}{}{}{}}
\newlabel{iv:k34:eq:normal-full-map}{{20.243}{1360}{The full Cox normal frame and its signed reference}{equation.20.243}{}}
\newlabel{iv:k34:eq:normal-full-map@cref}{{[equation][243][20]20.243}{[1][1360][]1360}{}{}{}}
\newlabel{iv:k34:eq:normal-unitary}{{20.244}{1361}{The full Cox normal frame and its signed reference}{equation.20.244}{}}
\newlabel{iv:k34:eq:normal-unitary@cref}{{[equation][244][20]20.244}{[1][1361][]1361}{}{}{}}
\newlabel{iv:k34:eq:normal-seam}{{20.245}{1361}{The full Cox normal frame and its signed reference}{equation.20.245}{}}
\newlabel{iv:k34:eq:normal-seam@cref}{{[equation][245][20]20.245}{[1][1361][]1361}{}{}{}}
\newlabel{iv:k34:part:normal-clutch}{{9}{1361}{The complete clutch on the regular binding torus}{section*.1234}{}}
\newlabel{iv:k34:part:normal-clutch@cref}{{[enumi][9][]9}{[1][1361][]1361}{}{}{}}
\newlabel{iv:k34:eq:binding-phase}{{20.246}{1361}{The complete clutch on the regular binding torus}{equation.20.246}{}}
\newlabel{iv:k34:eq:binding-phase@cref}{{[equation][246][20]20.246}{[1][1361][]1361}{}{}{}}
\newlabel{iv:k34:eq:binding-frame}{{20.247}{1362}{The complete clutch on the regular binding torus}{equation.20.247}{}}
\newlabel{iv:k34:eq:binding-frame@cref}{{[equation][247][20]20.247}{[1][1362][]1362}{}{}{}}
\newlabel{iv:k34:eq:normal-parameter-derivative}{{20.248}{1362}{The complete clutch on the regular binding torus}{equation.20.248}{}}
\newlabel{iv:k34:eq:normal-parameter-derivative@cref}{{[equation][248][20]20.248}{[1][1362][]1362}{}{}{}}
\newlabel{iv:k34:eq:normal-whole-seam}{{20.249}{1363}{The complete clutch on the regular binding torus}{equation.20.249}{}}
\newlabel{iv:k34:eq:normal-whole-seam@cref}{{[equation][249][20]20.249}{[1][1363][]1363}{}{}{}}
\newlabel{iv:k34:eq:normal-global-clutch}{{20.250}{1363}{The complete clutch on the regular binding torus}{equation.20.250}{}}
\newlabel{iv:k34:eq:normal-global-clutch@cref}{{[equation][250][20]20.250}{[1][1363][]1363}{}{}{}}
\newlabel{iv:k34:eq:normal-transgression}{{20.251}{1364}{The complete clutch on the regular binding torus}{equation.20.251}{}}
\newlabel{iv:k34:eq:normal-transgression@cref}{{[equation][251][20]20.251}{[1][1364][]1364}{}{}{}}
\newlabel{iv:k34:eq:normal-zero}{{20.252}{1364}{The complete clutch on the regular binding torus}{equation.20.252}{}}
\newlabel{iv:k34:eq:normal-zero@cref}{{[equation][252][20]20.252}{[1][1364][]1364}{}{}{}}
\newlabel{iv:k34:part:page-pairing}{{12}{1364}{The page line and the capped graph}{section*.1236}{}}
\newlabel{iv:k34:part:page-pairing@cref}{{[enumi][12][]12}{[1][1364][]1364}{}{}{}}
\newlabel{iv:k34:eq:OC.21}{{20.253}{1365}{The page line and the capped graph}{equation.20.253}{}}
\newlabel{iv:k34:eq:OC.21@cref}{{[equation][253][20]20.253}{[1][1365][]1365}{}{}{}}
\newlabel{iv:k34:part:graph-cochain}{{14}{1366}{The based graph cochain and its integral square}{section*.1238}{}}
\newlabel{iv:k34:part:graph-cochain@cref}{{[enumi][14][]14}{[1][1366][]1366}{}{}{}}
\newlabel{iv:k34:eq:graph-cochain-values}{{20.254}{1366}{The based graph cochain and its integral square}{equation.20.254}{}}
\newlabel{iv:k34:eq:graph-cochain-values@cref}{{[equation][254][20]20.254}{[1][1366][]1366}{}{}{}}
\newlabel{iv:k34:eq:graph-dual}{{20.255}{1367}{The based graph cochain and its integral square}{equation.20.255}{}}
\newlabel{iv:k34:eq:graph-dual@cref}{{[equation][255][20]20.255}{[1][1367][]1367}{}{}{}}
\newlabel{iv:k34:eq:graph-square}{{20.256}{1367}{The based graph cochain and its integral square}{equation.20.256}{}}
\newlabel{iv:k34:eq:graph-square@cref}{{[equation][256][20]20.256}{[1][1367][]1367}{}{}{}}
\newlabel{iv:k34:part:cap-comparison}{{15}{1368}{The source frame and the two caps}{section*.1240}{}}
\newlabel{iv:k34:part:cap-comparison@cref}{{[enumi][15][]15}{[1][1368][]1368}{}{}{}}
\newlabel{iv:k34:eq:cap-boundary}{{20.257}{1368}{The source frame and the two caps}{equation.20.257}{}}
\newlabel{iv:k34:eq:cap-boundary@cref}{{[equation][257][20]20.257}{[1][1368][]1368}{}{}{}}
\newlabel{iv:k34:eq:cap-frame}{{20.258}{1368}{The source frame and the two caps}{equation.20.258}{}}
\newlabel{iv:k34:eq:cap-frame@cref}{{[equation][258][20]20.258}{[1][1368][]1368}{}{}{}}
\newlabel{iv:k34:eq:cap-suspension}{{20.259}{1369}{The source frame and the two caps}{equation.20.259}{}}
\newlabel{iv:k34:eq:cap-suspension@cref}{{[equation][259][20]20.259}{[1][1369][]1369}{}{}{}}
\newlabel{iv:k34:eq:cap-square}{{20.260}{1371}{The source frame and the two caps}{equation.20.260}{}}
\newlabel{iv:k34:eq:cap-square@cref}{{[equation][260][20]20.260}{[1][1371][]1371}{}{}{}}
\newlabel{iv:k34:part:based-page-thimbles}{{16}{1371}{The based page and its ordered thimbles}{section*.1241}{}}
\newlabel{iv:k34:part:based-page-thimbles@cref}{{[enumi][16][]16}{[1][1371][]1371}{}{}{}}
\newlabel{iv:k34:eq:based-source-map}{{20.261}{1371}{The based page and its ordered thimbles}{equation.20.261}{}}
\newlabel{iv:k34:eq:based-source-map@cref}{{[equation][261][20]20.261}{[1][1371][]1371}{}{}{}}
\newlabel{iv:k34:eq:based-product-map}{{20.262}{1375}{The based page and its ordered thimbles}{equation.20.262}{}}
\newlabel{iv:k34:eq:based-product-map@cref}{{[equation][262][20]20.262}{[1][1375][]1375}{}{}{}}
\newlabel{iv:k34:eq:based-thimble-transport}{{20.263}{1376}{The based page and its ordered thimbles}{equation.20.263}{}}
\newlabel{iv:k34:eq:based-thimble-transport@cref}{{[equation][263][20]20.263}{[1][1376][]1376}{}{}{}}
\newlabel{iv:k34:eq:based-ordered-chains}{{20.264}{1376}{The based page and its ordered thimbles}{equation.20.264}{}}
\newlabel{iv:k34:eq:based-ordered-chains@cref}{{[equation][264][20]20.264}{[1][1376][]1376}{}{}{}}
\newlabel{iv:k34:part:matched-cap-normal}{{17}{1376}{The based page and its ordered thimbles}{section*.1242}{}}
\newlabel{iv:k34:part:matched-cap-normal@cref}{{[enumi][17][]17}{[1][1376][]1376}{}{}{}}
\newlabel{iv:k34:eq:matched-ball-map}{{20.265}{1377}{The full ball and spinor arrow}{equation.20.265}{}}
\newlabel{iv:k34:eq:matched-ball-map@cref}{{[equation][265][20]20.265}{[1][1377][]1377}{}{}{}}
\newlabel{iv:k34:eq:matched-family-clutch}{{20.266}{1380}{The full nonunit cap charts and the parameter seam}{equation.20.266}{}}
\newlabel{iv:k34:eq:matched-family-clutch@cref}{{[equation][266][20]20.266}{[1][1380][]1380}{}{}{}}
\newlabel{iv:k34:eq:matched-disc-ball}{{20.267}{1381}{The common incoming circle and the matched discs}{equation.20.267}{}}
\newlabel{iv:k34:eq:matched-disc-ball@cref}{{[equation][267][20]20.267}{[1][1381][]1381}{}{}{}}
\newlabel{iv:k34:eq:matched-normal-section}{{20.268}{1383}{The oriented normal section and relative cap coefficient}{equation.20.268}{}}
\newlabel{iv:k34:eq:matched-normal-section@cref}{{[equation][268][20]20.268}{[1][1383][]1383}{}{}{}}
\newlabel{iv:k34:part:meridian-cochain-application}{{18}{1383}{The meridian and the receiving cochain}{section*.1251}{}}
\newlabel{iv:k34:part:meridian-cochain-application@cref}{{[enumi][18][]18}{[1][1383][]1383}{}{}{}}
\newlabel{iv:k34:eq:cap-graph-transport}{{20.269}{1385}{The meridian and the receiving cochain}{equation.20.269}{}}
\newlabel{iv:k34:eq:cap-graph-transport@cref}{{[equation][269][20]20.269}{[1][1384][]1385}{}{}{}}
\newlabel{iv:k34:part:cap-character}{{19}{1386}{The meridian and the receiving cochain}{Item.1194}{}}
\newlabel{iv:k34:part:cap-character@cref}{{[enumi][19][]19}{[1][1386][]1386}{}{}{}}
\newlabel{iv:k34:eq:character-line}{{20.270}{1387}{The meridian and the receiving cochain}{equation.20.270}{}}
\newlabel{iv:k34:eq:character-line@cref}{{[equation][270][20]20.270}{[1][1387][]1387}{}{}{}}
\newlabel{iv:k34:eq:character-boundary}{{20.271}{1387}{The meridian and the receiving cochain}{equation.20.271}{}}
\newlabel{iv:k34:eq:character-boundary@cref}{{[equation][271][20]20.271}{[1][1387][]1387}{}{}{}}
\newlabel{iv:k34:eq:character-orbit}{{20.272}{1387}{The meridian and the receiving cochain}{equation.20.272}{}}
\newlabel{iv:k34:eq:character-orbit@cref}{{[equation][272][20]20.272}{[1][1387][]1387}{}{}{}}
\newlabel{iv:k34:eq:character-derivative}{{20.273}{1387}{The meridian and the receiving cochain}{equation.20.273}{}}
\newlabel{iv:k34:eq:character-derivative@cref}{{[equation][273][20]20.273}{[1][1387][]1387}{}{}{}}
\newlabel{iv:k34:part:cap-norm-image}{{19}{1388}{The norm involution and its image normal problem}{section*.1252}{}}
\newlabel{iv:k34:part:cap-norm-image@cref}{{[enumi][19][]19}{[1][1388][]1388}{}{}{}}
\newlabel{iv:k34:eq:cap-inversion-line}{{20.274}{1388}{The norm involution and its image normal problem}{equation.20.274}{}}
\newlabel{iv:k34:eq:cap-inversion-line@cref}{{[equation][274][20]20.274}{[1][1388][]1388}{}{}{}}
\newlabel{iv:k34:eq:cap-inversion-torus}{{20.275}{1389}{The norm involution and its image normal problem}{equation.20.275}{}}
\newlabel{iv:k34:eq:cap-inversion-torus@cref}{{[equation][275][20]20.275}{[1][1389][]1389}{}{}{}}
\newlabel{iv:k34:part:physical-pair}{{20}{1390}{Sphere-bundle pushforward and physical duality}{section*.1254}{}}
\newlabel{iv:k34:part:physical-pair@cref}{{[enumi][20][]20}{[1][1390][]1390}{}{}{}}
\newlabel{iv:k34:eq:physical-stable-tangent}{{20.276}{1390}{Sphere-bundle pushforward and physical duality}{equation.20.276}{}}
\newlabel{iv:k34:eq:physical-stable-tangent@cref}{{[equation][276][20]20.276}{[1][1390][]1390}{}{}{}}
\newlabel{iv:k34:eq:OC.22}{{20.277}{1391}{Sphere-bundle pushforward and physical duality}{equation.20.277}{}}
\newlabel{iv:k34:eq:OC.22@cref}{{[equation][277][20]20.277}{[1][1391][]1391}{}{}{}}
\newlabel{iv:k34:part:shorter-endpoint}{{21}{1392}{The one-third endpoint and its source line}{section*.1256}{}}
\newlabel{iv:k34:part:shorter-endpoint@cref}{{[enumi][21][]21}{[1][1392][]1392}{}{}{}}
\newlabel{iv:k34:eq:shorter-root}{{20.278}{1392}{The one-third endpoint and its source line}{equation.20.278}{}}
\newlabel{iv:k34:eq:shorter-root@cref}{{[equation][278][20]20.278}{[1][1392][]1392}{}{}{}}
\newlabel{iv:k34:eq:shorter-source}{{20.279}{1392}{The one-third endpoint and its source line}{equation.20.279}{}}
\newlabel{iv:k34:eq:shorter-source@cref}{{[equation][279][20]20.279}{[1][1392][]1392}{}{}{}}
\newlabel{iv:k34:eq:shorter-cap}{{20.280}{1393}{The one-third endpoint and its source line}{equation.20.280}{}}
\newlabel{iv:k34:eq:shorter-cap@cref}{{[equation][280][20]20.280}{[1][1393][]1393}{}{}{}}
\newlabel{iv:k34:part:shorter-cover}{{21}{1393}{The covering and the complete parameter seam}{section*.1258}{}}
\newlabel{iv:k34:part:shorter-cover@cref}{{[enumi][21][]21}{[1][1393][]1393}{}{}{}}
\newlabel{iv:k34:eq:shorter-cube}{{20.281}{1393}{The covering and the complete parameter seam}{equation.20.281}{}}
\newlabel{iv:k34:eq:shorter-cube@cref}{{[equation][281][20]20.281}{[1][1393][]1393}{}{}{}}
\newlabel{iv:k34:eq:shorter-origin}{{20.282}{1393}{The covering and the complete parameter seam}{equation.20.282}{}}
\newlabel{iv:k34:eq:shorter-origin@cref}{{[equation][282][20]20.282}{[1][1393][]1393}{}{}{}}
\newlabel{iv:k34:eq:shorter-positive}{{20.283}{1394}{The covering and the complete parameter seam}{equation.20.283}{}}
\newlabel{iv:k34:eq:shorter-positive@cref}{{[equation][283][20]20.283}{[1][1394][]1394}{}{}{}}
\newlabel{iv:k34:part:vertical-fans}{{21}{1394}{Vertical fans and their relative maps}{section*.1260}{}}
\newlabel{iv:k34:part:vertical-fans@cref}{{[enumi][21][]21}{[1][1394][]1394}{}{}{}}
\newlabel{iv:k34:eq:vertical-pair}{{20.284}{1395}{Vertical fans and their relative maps}{equation.20.284}{}}
\newlabel{iv:k34:eq:vertical-pair@cref}{{[equation][284][20]20.284}{[1][1395][]1395}{}{}{}}
\newlabel{iv:k34:part:all-fans}{{21}{1395}{The ordered-fan algorithm}{section*.1262}{}}
\newlabel{iv:k34:part:all-fans@cref}{{[enumi][21][]21}{[1][1395][]1395}{}{}{}}
\gdef \LT@xxi {\LT@entry 
    {1}{49.22255pt}\LT@entry 
    {3}{22.95pt}\LT@entry 
    {3}{97.85886pt}\LT@entry 
    {3}{117.93404pt}}
\newlabel{iv:subunit:f53}{{20.1}{1397}{The canonical scalar catalogue}{subsection.20.1}{}}
\newlabel{iv:subunit:f53@cref}{{[subsection][1][20]20.1}{[1][1396][]1397}{}{}{}}
\newlabel{night:P3F.53}{{20.17}{1397}{Source profiles and canonical scalar returns}{theorem.20.17}{}}
\newlabel{night:P3F.53@cref}{{[theorem][17][20]20.17}{[1][1396][]1397}{}{}{}}
\newlabel{iv:f53:eq:parameters}{{20.285}{1397}{Source profiles and canonical scalar returns}{equation.20.285}{}}
\newlabel{iv:f53:eq:parameters@cref}{{[equation][285][20]20.285}{[1][1397][]1397}{}{}{}}
\newlabel{iv:f53:part:data}{{20.1}{1397}{Source profiles, root orders and signed norms}{section*.1263}{}}
\newlabel{iv:f53:part:data@cref}{{[subsection][1][20]20.1}{[1][1397][]1397}{}{}{}}
\gdef \LT@xxii {\LT@entry 
    {1}{149.73268pt}\LT@entry 
    {1}{155.73268pt}\LT@entry 
    {1}{149.73268pt}}
\newlabel{iv:f53:eq:SC.1}{{20.286}{1398}{Source profiles, root orders and signed norms}{equation.20.286}{}}
\newlabel{iv:f53:eq:SC.1@cref}{{[equation][286][20]20.286}{[1][1398][]1398}{}{}{}}
\newlabel{iv:f53:eq:SC.2}{{20.287}{1398}{Source profiles, root orders and signed norms}{equation.20.287}{}}
\newlabel{iv:f53:eq:SC.2@cref}{{[equation][287][20]20.287}{[1][1398][]1398}{}{}{}}
\newlabel{iv:f53:eq:norm-solutions}{{20.288}{1398}{Source profiles, root orders and signed norms}{equation.20.288}{}}
\newlabel{iv:f53:eq:norm-solutions@cref}{{[equation][288][20]20.288}{[1][1398][]1398}{}{}{}}
\newlabel{iv:f53:part:page}{{20.1}{1399}{The complex page and physical return}{section*.1264}{}}
\newlabel{iv:f53:part:page@cref}{{[subsection][1][20]20.1}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:eq:euler-numbers}{{20.289}{1399}{The complex page and physical return}{equation.20.289}{}}
\newlabel{iv:f53:eq:euler-numbers@cref}{{[equation][289][20]20.289}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:eq:SC.3}{{20.290}{1399}{The complex page and physical return}{equation.20.290}{}}
\newlabel{iv:f53:eq:SC.3@cref}{{[equation][290][20]20.290}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:eq:SC.4}{{20.291}{1399}{The complex page and physical return}{equation.20.291}{}}
\newlabel{iv:f53:eq:SC.4@cref}{{[equation][291][20]20.291}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:eq:SC.5}{{20.292}{1399}{The complex page and physical return}{equation.20.292}{}}
\newlabel{iv:f53:eq:SC.5@cref}{{[equation][292][20]20.292}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:eq:pair-inverses}{{20.293}{1399}{The complex page and physical return}{equation.20.293}{}}
\newlabel{iv:f53:eq:pair-inverses@cref}{{[equation][293][20]20.293}{[1][1399][]1399}{}{}{}}
\newlabel{iv:f53:part:construction}{{20.1}{1400}{Necessity and construction}{section*.1265}{}}
\newlabel{iv:f53:part:construction@cref}{{[subsection][1][20]20.1}{[1][1400][]1400}{}{}{}}
\newlabel{iv:f53:part:loops}{{20.1}{1401}{Specified shorter and source loops}{section*.1266}{}}
\newlabel{iv:f53:part:loops@cref}{{[subsection][1][20]20.1}{[1][1401][]1401}{}{}{}}
\newlabel{iv:f53:eq:shorter-original}{{20.294}{1401}{Specified shorter and source loops}{equation.20.294}{}}
\newlabel{iv:f53:eq:shorter-original@cref}{{[equation][294][20]20.294}{[1][1401][]1401}{}{}{}}
\newlabel{iv:f53:eq:original-basis}{{20.295}{1401}{Specified shorter and source loops}{equation.20.295}{}}
\newlabel{iv:f53:eq:original-basis@cref}{{[equation][295][20]20.295}{[1][1401][]1401}{}{}{}}
\newlabel{iv:f53:part:enumeration}{{20.1}{1401}{Enumeration and nonempty domains}{section*.1267}{}}
\newlabel{iv:f53:part:enumeration@cref}{{[subsection][1][20]20.1}{[1][1401][]1401}{}{}{}}
\newlabel{night:P3K.35}{{20.18}{1402}{Shorter scalar endpoints for whole-zero sources}{theorem.20.18}{}}
\newlabel{night:P3K.35@cref}{{[theorem][18][20]20.18}{[1][1402][]1402}{}{}{}}
\newlabel{iv:correction:P3K.35}{{20.18}{1402}{Shorter scalar endpoints for whole-zero sources}{theorem.20.18}{}}
\newlabel{iv:correction:P3K.35@cref}{{[theorem][18][20]20.18}{[1][1402][]1402}{}{}{}}
\newlabel{iv:k35:eq:1}{{20.296}{1402}{Shorter scalar endpoints for whole-zero sources}{equation.20.296}{}}
\newlabel{iv:k35:eq:1@cref}{{[equation][296][20]20.296}{[1][1402][]1402}{}{}{}}
\newlabel{iv:k35:eq:2}{{20.297}{1402}{Shorter scalar endpoints for whole-zero sources}{equation.20.297}{}}
\newlabel{iv:k35:eq:2@cref}{{[equation][297][20]20.297}{[1][1402][]1402}{}{}{}}
\newlabel{iv:k35:eq:3}{{20.298}{1403}{Shorter scalar endpoints for whole-zero sources}{equation.20.298}{}}
\newlabel{iv:k35:eq:3@cref}{{[equation][298][20]20.298}{[1][1402][]1403}{}{}{}}
\newlabel{iv:k35:eq:4}{{20.299}{1403}{Shorter scalar endpoints for whole-zero sources}{equation.20.299}{}}
\newlabel{iv:k35:eq:4@cref}{{[equation][299][20]20.299}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:part:meromorphic-lift}{{1}{1403}{The canonical scalar catalogue}{section*.1268}{}}
\newlabel{iv:k35:part:meromorphic-lift@cref}{{[enumi][1][]1}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:eq:6}{{20.300}{1403}{The canonical scalar catalogue}{equation.20.300}{}}
\newlabel{iv:k35:eq:6@cref}{{[equation][300][20]20.300}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:eq:chord-lift-inverse}{{20.301}{1403}{The canonical scalar catalogue}{equation.20.301}{}}
\newlabel{iv:k35:eq:chord-lift-inverse@cref}{{[equation][301][20]20.301}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:eq:7}{{20.302}{1403}{The canonical scalar catalogue}{equation.20.302}{}}
\newlabel{iv:k35:eq:7@cref}{{[equation][302][20]20.302}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:eq:8}{{20.303}{1403}{The canonical scalar catalogue}{equation.20.303}{}}
\newlabel{iv:k35:eq:8@cref}{{[equation][303][20]20.303}{[1][1403][]1403}{}{}{}}
\newlabel{iv:k35:part:root-lifts}{{2}{1404}{The canonical scalar catalogue}{section*.1269}{}}
\newlabel{iv:k35:part:root-lifts@cref}{{[enumi][2][]2}{[1][1404][]1404}{}{}{}}
\newlabel{iv:k35:eq:root-coefficient-inverse}{{20.304}{1404}{The canonical scalar catalogue}{equation.20.304}{}}
\newlabel{iv:k35:eq:root-coefficient-inverse@cref}{{[equation][304][20]20.304}{[1][1404][]1404}{}{}{}}
\newlabel{iv:k35:eq:flat-line-map}{{20.305}{1404}{The canonical scalar catalogue}{equation.20.305}{}}
\newlabel{iv:k35:eq:flat-line-map@cref}{{[equation][305][20]20.305}{[1][1404][]1404}{}{}{}}
\newlabel{iv:k35:eq:9}{{20.306}{1405}{The canonical scalar catalogue}{equation.20.306}{}}
\newlabel{iv:k35:eq:9@cref}{{[equation][306][20]20.306}{[1][1405][]1405}{}{}{}}
\newlabel{iv:k35:eq:10}{{20.307}{1405}{The canonical scalar catalogue}{equation.20.307}{}}
\newlabel{iv:k35:eq:10@cref}{{[equation][307][20]20.307}{[1][1405][]1405}{}{}{}}
\newlabel{iv:k35:eq:11}{{20.308}{1405}{The canonical scalar catalogue}{equation.20.308}{}}
\newlabel{iv:k35:eq:11@cref}{{[equation][308][20]20.308}{[1][1405][]1405}{}{}{}}
\newlabel{iv:k35:eq:12}{{20.309}{1406}{The canonical scalar catalogue}{equation.20.309}{}}
\newlabel{iv:k35:eq:12@cref}{{[equation][309][20]20.309}{[1][1406][]1406}{}{}{}}
\newlabel{iv:k35:part:rational-endpoint}{{3}{1406}{The canonical scalar catalogue}{section*.1270}{}}
\newlabel{iv:k35:part:rational-endpoint@cref}{{[enumi][3][]3}{[1][1406][]1406}{}{}{}}
\newlabel{iv:k35:eq:13}{{20.310}{1406}{The canonical scalar catalogue}{equation.20.310}{}}
\newlabel{iv:k35:eq:13@cref}{{[equation][310][20]20.310}{[1][1406][]1406}{}{}{}}
\newlabel{iv:k35:eq:character-congruence}{{20.311}{1407}{The canonical scalar catalogue}{equation.20.311}{}}
\newlabel{iv:k35:eq:character-congruence@cref}{{[equation][311][20]20.311}{[1][1407][]1407}{}{}{}}
\newlabel{iv:k35:eq:14}{{20.312}{1407}{The canonical scalar catalogue}{equation.20.312}{}}
\newlabel{iv:k35:eq:14@cref}{{[equation][312][20]20.312}{[1][1407][]1407}{}{}{}}
\newlabel{iv:k35:eq:cap-unit}{{20.313}{1407}{The canonical scalar catalogue}{equation.20.313}{}}
\newlabel{iv:k35:eq:cap-unit@cref}{{[equation][313][20]20.313}{[1][1407][]1407}{}{}{}}
\newlabel{iv:k35:eq:15}{{20.314}{1407}{The canonical scalar catalogue}{equation.20.314}{}}
\newlabel{iv:k35:eq:15@cref}{{[equation][314][20]20.314}{[1][1407][]1407}{}{}{}}
\newlabel{iv:k35:eq:16}{{20.315}{1408}{The canonical scalar catalogue}{equation.20.315}{}}
\newlabel{iv:k35:eq:16@cref}{{[equation][315][20]20.315}{[1][1408][]1408}{}{}{}}
\newlabel{iv:k35:part:closed-product}{{4}{1408}{The canonical scalar catalogue}{section*.1271}{}}
\newlabel{iv:k35:part:closed-product@cref}{{[enumi][4][]4}{[1][1408][]1408}{}{}{}}
\newlabel{iv:k35:eq:17}{{20.316}{1408}{The canonical scalar catalogue}{equation.20.316}{}}
\newlabel{iv:k35:eq:17@cref}{{[equation][316][20]20.316}{[1][1408][]1408}{}{}{}}
\newlabel{iv:k35:eq:18}{{20.317}{1408}{The canonical scalar catalogue}{equation.20.317}{}}
\newlabel{iv:k35:eq:18@cref}{{[equation][317][20]20.317}{[1][1408][]1408}{}{}{}}
\newlabel{iv:k35:eq:19}{{20.318}{1408}{The canonical scalar catalogue}{equation.20.318}{}}
\newlabel{iv:k35:eq:19@cref}{{[equation][318][20]20.318}{[1][1408][]1408}{}{}{}}
\newlabel{iv:k35:eq:20}{{20.319}{1409}{The canonical scalar catalogue}{equation.20.319}{}}
\newlabel{iv:k35:eq:20@cref}{{[equation][319][20]20.319}{[1][1409][]1409}{}{}{}}
\newlabel{iv:k35:eq:cover-seams}{{20.320}{1409}{The canonical scalar catalogue}{equation.20.320}{}}
\newlabel{iv:k35:eq:cover-seams@cref}{{[equation][320][20]20.320}{[1][1409][]1409}{}{}{}}
\newlabel{iv:k35:part:characteristics}{{5}{1410}{The canonical scalar catalogue}{section*.1272}{}}
\newlabel{iv:k35:part:characteristics@cref}{{[enumi][5][]5}{[1][1409][]1410}{}{}{}}
\newlabel{iv:subunit:k37}{{20.2}{1410}{The shorter component-supported family}{subsection.20.2}{}}
\newlabel{iv:subunit:k37@cref}{{[subsection][2][20]20.2}{[1][1410][]1410}{}{}{}}
\newlabel{night:P3K.37}{{20.19}{1410}{The shorter component-supported OS49 family}{theorem.20.19}{}}
\newlabel{night:P3K.37@cref}{{[theorem][19][20]20.19}{[1][1410][]1410}{}{}{}}
\newlabel{iv:correction:P3K.37}{{20.19}{1410}{The shorter component-supported OS49 family}{theorem.20.19}{}}
\newlabel{iv:correction:P3K.37@cref}{{[theorem][19][20]20.19}{[1][1410][]1410}{}{}{}}
\newlabel{iv:k37:eq:1}{{20.321}{1410}{The shorter component-supported OS49 family}{equation.20.321}{}}
\newlabel{iv:k37:eq:1@cref}{{[equation][321][20]20.321}{[1][1410][]1410}{}{}{}}
\newlabel{iv:k37:eq:2}{{20.322}{1410}{The shorter component-supported OS49 family}{equation.20.322}{}}
\newlabel{iv:k37:eq:2@cref}{{[equation][322][20]20.322}{[1][1410][]1410}{}{}{}}
\newlabel{iv:k37:part:source-lift}{{1}{1410}{The shorter component-supported family}{section*.1273}{}}
\newlabel{iv:k37:part:source-lift@cref}{{[enumi][1][]1}{[1][1410][]1410}{}{}{}}
\newlabel{iv:k37:eq:source-inverse}{{20.323}{1411}{The shorter component-supported family}{equation.20.323}{}}
\newlabel{iv:k37:eq:source-inverse@cref}{{[equation][323][20]20.323}{[1][1410][]1411}{}{}{}}
\newlabel{iv:k37:eq:4}{{20.324}{1411}{The shorter component-supported family}{equation.20.324}{}}
\newlabel{iv:k37:eq:4@cref}{{[equation][324][20]20.324}{[1][1411][]1411}{}{}{}}
\newlabel{iv:k37:eq:5}{{20.325}{1411}{The shorter component-supported family}{equation.20.325}{}}
\newlabel{iv:k37:eq:5@cref}{{[equation][325][20]20.325}{[1][1411][]1411}{}{}{}}
\newlabel{iv:k37:part:root-lift}{{2}{1411}{The shorter component-supported family}{section*.1274}{}}
\newlabel{iv:k37:part:root-lift@cref}{{[enumi][2][]2}{[1][1411][]1411}{}{}{}}
\newlabel{iv:k37:eq:6}{{20.326}{1412}{The shorter component-supported family}{equation.20.326}{}}
\newlabel{iv:k37:eq:6@cref}{{[equation][326][20]20.326}{[1][1411][]1412}{}{}{}}
\newlabel{iv:k37:eq:7}{{20.327}{1412}{The shorter component-supported family}{equation.20.327}{}}
\newlabel{iv:k37:eq:7@cref}{{[equation][327][20]20.327}{[1][1412][]1412}{}{}{}}
\newlabel{iv:k37:part:cap-square}{{3}{1412}{The shorter component-supported family}{section*.1275}{}}
\newlabel{iv:k37:part:cap-square@cref}{{[enumi][3][]3}{[1][1412][]1412}{}{}{}}
\newlabel{iv:k37:eq:8}{{20.328}{1412}{The shorter component-supported family}{equation.20.328}{}}
\newlabel{iv:k37:eq:8@cref}{{[equation][328][20]20.328}{[1][1412][]1412}{}{}{}}
\newlabel{iv:k37:eq:9}{{20.329}{1412}{The shorter component-supported family}{equation.20.329}{}}
\newlabel{iv:k37:eq:9@cref}{{[equation][329][20]20.329}{[1][1412][]1412}{}{}{}}
\newlabel{iv:k37:eq:10}{{20.330}{1413}{The shorter component-supported family}{equation.20.330}{}}
\newlabel{iv:k37:eq:10@cref}{{[equation][330][20]20.330}{[1][1412][]1413}{}{}{}}
\newlabel{iv:k37:eq:11}{{20.331}{1413}{The shorter component-supported family}{equation.20.331}{}}
\newlabel{iv:k37:eq:11@cref}{{[equation][331][20]20.331}{[1][1412][]1413}{}{}{}}
\newlabel{iv:k37:part:cyclic-product}{{4}{1413}{The shorter component-supported family}{section*.1276}{}}
\newlabel{iv:k37:part:cyclic-product@cref}{{[enumi][4][]4}{[1][1413][]1413}{}{}{}}
\newlabel{iv:k37:eq:12}{{20.332}{1413}{The shorter component-supported family}{equation.20.332}{}}
\newlabel{iv:k37:eq:12@cref}{{[equation][332][20]20.332}{[1][1413][]1413}{}{}{}}
\newlabel{iv:k37:eq:13}{{20.333}{1413}{The shorter component-supported family}{equation.20.333}{}}
\newlabel{iv:k37:eq:13@cref}{{[equation][333][20]20.333}{[1][1413][]1413}{}{}{}}
\newlabel{iv:k37:eq:14}{{20.334}{1413}{The shorter component-supported family}{equation.20.334}{}}
\newlabel{iv:k37:eq:14@cref}{{[equation][334][20]20.334}{[1][1413][]1413}{}{}{}}
\newlabel{iv:k37:part:closed-seams}{{5}{1414}{The shorter component-supported family}{section*.1277}{}}
\newlabel{iv:k37:part:closed-seams@cref}{{[enumi][5][]5}{[1][1414][]1414}{}{}{}}
\newlabel{iv:k37:part:integer-return}{{6}{1415}{The shorter component-supported family}{section*.1278}{}}
\newlabel{iv:k37:part:integer-return@cref}{{[enumi][6][]6}{[1][1415][]1415}{}{}{}}
\newlabel{night:P3K.40}{{20.20}{1416}{The selected-cusp fixed-edge flop}{theorem.20.20}{}}
\newlabel{night:P3K.40@cref}{{[theorem][20][20]20.20}{[1][1416][]1416}{}{}{}}
\newlabel{iv:correction:P3K.40}{{20.20}{1416}{The selected-cusp fixed-edge flop}{theorem.20.20}{}}
\newlabel{iv:correction:P3K.40@cref}{{[theorem][20][20]20.20}{[1][1416][]1416}{}{}{}}
\newlabel{iv:k40:part:source-product}{{20.2}{1417}{The source product}{section*.1280}{}}
\newlabel{iv:k40:part:source-product@cref}{{[subsection][2][20]20.2}{[1][1417][]1417}{}{}{}}
\newlabel{iv:k40:eq:SF.1}{{20.335}{1417}{The source product}{equation.20.335}{}}
\newlabel{iv:k40:eq:SF.1@cref}{{[equation][335][20]20.335}{[1][1417][]1417}{}{}{}}
\newlabel{iv:k40:eq:SF.2}{{20.336}{1417}{The source product}{equation.20.336}{}}
\newlabel{iv:k40:eq:SF.2@cref}{{[equation][336][20]20.336}{[1][1417][]1417}{}{}{}}
\newlabel{iv:k40:eq:SF.3}{{20.337}{1417}{The source product}{equation.20.337}{}}
\newlabel{iv:k40:eq:SF.3@cref}{{[equation][337][20]20.337}{[1][1417][]1417}{}{}{}}
\newlabel{iv:k40:eq:SF.4}{{20.338}{1417}{The source product}{equation.20.338}{}}
\newlabel{iv:k40:eq:SF.4@cref}{{[equation][338][20]20.338}{[1][1417][]1417}{}{}{}}
\newlabel{iv:k40:part:common-boundary}{{20.2}{1418}{The common boundary map}{section*.1281}{}}
\newlabel{iv:k40:part:common-boundary@cref}{{[subsection][2][20]20.2}{[1][1418][]1418}{}{}{}}
\newlabel{iv:k40:eq:SF.6}{{20.339}{1418}{The common boundary map}{equation.20.339}{}}
\newlabel{iv:k40:eq:SF.6@cref}{{[equation][339][20]20.339}{[1][1418][]1418}{}{}{}}
\newlabel{iv:k40:eq:SF.9}{{20.340}{1419}{The common boundary map}{equation.20.340}{}}
\newlabel{iv:k40:eq:SF.9@cref}{{[equation][340][20]20.340}{[1][1419][]1419}{}{}{}}
\newlabel{iv:k40:part:relative-integer}{{20.2}{1419}{The relative integer and flopped class}{section*.1282}{}}
\newlabel{iv:k40:part:relative-integer@cref}{{[subsection][2][20]20.2}{[1][1419][]1419}{}{}{}}
\newlabel{iv:k40:eq:SF.10}{{20.341}{1419}{The relative integer and flopped class}{equation.20.341}{}}
\newlabel{iv:k40:eq:SF.10@cref}{{[equation][341][20]20.341}{[1][1419][]1419}{}{}{}}
\newlabel{iv:k40:eq:SF.11}{{20.342}{1420}{The relative integer and flopped class}{equation.20.342}{}}
\newlabel{iv:k40:eq:SF.11@cref}{{[equation][342][20]20.342}{[1][1419][]1420}{}{}{}}
\newlabel{iv:k40:eq:SF.12}{{20.343}{1420}{The relative integer and flopped class}{equation.20.343}{}}
\newlabel{iv:k40:eq:SF.12@cref}{{[equation][343][20]20.343}{[1][1420][]1420}{}{}{}}
\newlabel{night:P3K.41}{{20.21}{1420}{Returns of marked fixed-source cap loops}{theorem.20.21}{}}
\newlabel{night:P3K.41@cref}{{[theorem][21][20]20.21}{[1][1420][]1420}{}{}{}}
\newlabel{iv:correction:P3K.41}{{20.21}{1420}{Returns of marked fixed-source cap loops}{theorem.20.21}{}}
\newlabel{iv:correction:P3K.41@cref}{{[theorem][21][20]20.21}{[1][1420][]1420}{}{}{}}
\newlabel{iv:k41:part:lie-sheaf}{{20.2}{1421}{The shorter component-supported family}{section*.1283}{}}
\newlabel{iv:k41:part:lie-sheaf@cref}{{[subsection][2][20]20.2}{[1][1421][]1421}{}{}{}}
\newlabel{iv:k41:eq:CP.1}{{20.344}{1421}{The translation sheaf and its component kernel}{equation.20.344}{}}
\newlabel{iv:k41:eq:CP.1@cref}{{[equation][344][20]20.344}{[1][1421][]1421}{}{}{}}
\newlabel{iv:k41:eq:CP.2}{{20.345}{1421}{The translation sheaf and its component kernel}{equation.20.345}{}}
\newlabel{iv:k41:eq:CP.2@cref}{{[equation][345][20]20.345}{[1][1421][]1421}{}{}{}}
\newlabel{iv:k41:eq:CP.3}{{20.346}{1422}{The translation sheaf and its component kernel}{equation.20.346}{}}
\newlabel{iv:k41:eq:CP.3@cref}{{[equation][346][20]20.346}{[1][1421][]1422}{}{}{}}
\newlabel{iv:k41:part:interval}{{20.2}{1422}{The translation sheaf and its component kernel}{section*.1285}{}}
\newlabel{iv:k41:part:interval@cref}{{[subsection][2][20]20.2}{[1][1422][]1422}{}{}{}}
\newlabel{iv:correction:k41:part:comparison}{{20.2}{1422}{The translation sheaf and its component kernel}{section*.1285}{}}
\newlabel{iv:correction:k41:part:comparison@cref}{{[subsection][2][20]20.2}{[1][1422][]1422}{}{}{}}
\newlabel{iv:k41:part:local-lift}{{20.2}{1424}{Parameter-dependent conjugacies and the torsor class}{section*.1287}{}}
\newlabel{iv:k41:part:local-lift@cref}{{[subsection][2][20]20.2}{[1][1424][]1424}{}{}{}}
\newlabel{iv:k41:eq:CP.3a}{{20.347}{1424}{The endpoint lift on the source and line}{equation.20.347}{}}
\newlabel{iv:k41:eq:CP.3a@cref}{{[equation][347][20]20.347}{[1][1424][]1424}{}{}{}}
\newlabel{iv:k41:eq:CP.3b}{{20.348}{1426}{The endpoint lift on the source and line}{equation.20.348}{}}
\newlabel{iv:k41:eq:CP.3b@cref}{{[equation][348][20]20.348}{[1][1426][]1426}{}{}{}}
\newlabel{iv:k41:eq:CP.3c}{{20.349}{1426}{The endpoint lift on the source and line}{equation.20.349}{}}
\newlabel{iv:k41:eq:CP.3c@cref}{{[equation][349][20]20.349}{[1][1426][]1426}{}{}{}}
\newlabel{iv:k41:part:global-endpoint}{{20.2}{1427}{The global valuation and scalar group}{section*.1290}{}}
\newlabel{iv:k41:part:global-endpoint@cref}{{[subsection][2][20]20.2}{[1][1427][]1427}{}{}{}}
\newlabel{iv:k41:eq:CP.4}{{20.350}{1427}{The global valuation and scalar group}{equation.20.350}{}}
\newlabel{iv:k41:eq:CP.4@cref}{{[equation][350][20]20.350}{[1][1427][]1427}{}{}{}}
\newlabel{iv:k41:eq:CP.5}{{20.351}{1427}{The global valuation and scalar group}{equation.20.351}{}}
\newlabel{iv:k41:eq:CP.5@cref}{{[equation][351][20]20.351}{[1][1427][]1427}{}{}{}}
\newlabel{iv:k41:eq:CP.6}{{20.352}{1427}{The global valuation and scalar group}{equation.20.352}{}}
\newlabel{iv:k41:eq:CP.6@cref}{{[equation][352][20]20.352}{[1][1427][]1427}{}{}{}}
\newlabel{iv:k41:part:scalar-path}{{20.2}{1428}{The fixed-scalar endpoint}{section*.1292}{}}
\newlabel{iv:k41:part:scalar-path@cref}{{[subsection][2][20]20.2}{[1][1428][]1428}{}{}{}}
\newlabel{iv:k41:part:winding}{{20.2}{1429}{Scalar winding and the shorter return}{section*.1294}{}}
\newlabel{iv:k41:part:winding@cref}{{[subsection][2][20]20.2}{[1][1428][]1429}{}{}{}}
\newlabel{iv:k41:eq:CP.7}{{20.353}{1429}{Scalar winding and the shorter return}{equation.20.353}{}}
\newlabel{iv:k41:eq:CP.7@cref}{{[equation][353][20]20.353}{[1][1429][]1429}{}{}{}}
\newlabel{iv:k41:eq:CP.8}{{20.354}{1430}{Scalar winding and the shorter return}{equation.20.354}{}}
\newlabel{iv:k41:eq:CP.8@cref}{{[equation][354][20]20.354}{[1][1430][]1430}{}{}{}}
\newlabel{iv:k41:eq:CP.9}{{20.355}{1430}{Scalar winding and the shorter return}{equation.20.355}{}}
\newlabel{iv:k41:eq:CP.9@cref}{{[equation][355][20]20.355}{[1][1430][]1430}{}{}{}}
\newlabel{iv:k41:eq:CP.10}{{20.356}{1430}{Scalar winding and the shorter return}{equation.20.356}{}}
\newlabel{iv:k41:eq:CP.10@cref}{{[equation][356][20]20.356}{[1][1430][]1430}{}{}{}}
\newlabel{iv:k41:eq:CP.11}{{20.357}{1430}{Scalar winding and the shorter return}{equation.20.357}{}}
\newlabel{iv:k41:eq:CP.11@cref}{{[equation][357][20]20.357}{[1][1430][]1430}{}{}{}}
\newlabel{night:P3K.43}{{20.22}{1431}{Returns with moving ordinary sites}{theorem.20.22}{}}
\newlabel{night:P3K.43@cref}{{[theorem][22][20]20.22}{[1][1431][]1431}{}{}{}}
\newlabel{iv:correction:P3K.43}{{20.22}{1431}{Returns with moving ordinary sites}{theorem.20.22}{}}
\newlabel{iv:correction:P3K.43@cref}{{[theorem][22][20]20.22}{[1][1431][]1431}{}{}{}}
\newlabel{iv:k43:part:site-map}{{20.2}{1431}{The shorter component-supported family}{section*.1295}{}}
\newlabel{iv:k43:part:site-map@cref}{{[subsection][2][20]20.2}{[1][1431][]1431}{}{}{}}
\newlabel{iv:k43:eq:MS.1}{{20.358}{1431}{The regular-disc logarithmic map}{equation.20.358}{}}
\newlabel{iv:k43:eq:MS.1@cref}{{[equation][358][20]20.358}{[1][1431][]1431}{}{}{}}
\newlabel{iv:k43:eq:MS.2}{{20.359}{1431}{The regular-disc logarithmic map}{equation.20.359}{}}
\newlabel{iv:k43:eq:MS.2@cref}{{[equation][359][20]20.359}{[1][1431][]1431}{}{}{}}
\newlabel{iv:k43:eq:MS.3}{{20.360}{1432}{The regular-disc logarithmic map}{equation.20.360}{}}
\newlabel{iv:k43:eq:MS.3@cref}{{[equation][360][20]20.360}{[1][1432][]1432}{}{}{}}
\newlabel{iv:k43:part:annular-log}{{20.2}{1432}{The logarithm on a fixed outer annulus}{section*.1298}{}}
\newlabel{iv:k43:part:annular-log@cref}{{[subsection][2][20]20.2}{[1][1432][]1432}{}{}{}}
\newlabel{iv:k43:eq:MS.4}{{20.361}{1432}{The logarithm on a fixed outer annulus}{equation.20.361}{}}
\newlabel{iv:k43:eq:MS.4@cref}{{[equation][361][20]20.361}{[1][1432][]1432}{}{}{}}
\newlabel{iv:k43:eq:MS.5}{{20.362}{1432}{The logarithm on a fixed outer annulus}{equation.20.362}{}}
\newlabel{iv:k43:eq:MS.5@cref}{{[equation][362][20]20.362}{[1][1432][]1432}{}{}{}}
\newlabel{iv:k43:part:comparison}{{20.2}{1433}{The logarithm on a fixed outer annulus}{section*.1299}{}}
\newlabel{iv:k43:part:comparison@cref}{{[subsection][2][20]20.2}{[1][1433][]1433}{}{}{}}
\newlabel{iv:k43:eq:MS.6}{{20.363}{1433}{The global family comparison}{equation.20.363}{}}
\newlabel{iv:k43:eq:MS.6@cref}{{[equation][363][20]20.363}{[1][1433][]1433}{}{}{}}
\newlabel{iv:k43:eq:MS.7}{{20.364}{1433}{The global family comparison}{equation.20.364}{}}
\newlabel{iv:k43:eq:MS.7@cref}{{[equation][364][20]20.364}{[1][1433][]1433}{}{}{}}
\newlabel{iv:k43:eq:MS.8}{{20.365}{1433}{The global family comparison}{equation.20.365}{}}
\newlabel{iv:k43:eq:MS.8@cref}{{[equation][365][20]20.365}{[1][1433][]1433}{}{}{}}
\newlabel{iv:k43:part:braid-endpoint}{{20.2}{1434}{A closed braid and its endpoint}{section*.1302}{}}
\newlabel{iv:k43:part:braid-endpoint@cref}{{[subsection][2][20]20.2}{[1][1434][]1434}{}{}{}}
\newlabel{iv:k43:eq:MS.9}{{20.366}{1435}{The scalar winding and physical return}{equation.20.366}{}}
\newlabel{iv:k43:eq:MS.9@cref}{{[equation][366][20]20.366}{[1][1435][]1435}{}{}{}}
\newlabel{iv:k43:eq:MS.10}{{20.367}{1435}{The scalar winding and physical return}{equation.20.367}{}}
\newlabel{iv:k43:eq:MS.10@cref}{{[equation][367][20]20.367}{[1][1435][]1435}{}{}{}}
\newlabel{night:P3K.44}{{20.23}{1435}{Marked cap loops on the OS49 component source}{theorem.20.23}{}}
\newlabel{night:P3K.44@cref}{{[theorem][23][20]20.23}{[1][1435][]1435}{}{}{}}
\newlabel{iv:correction:P3K.44}{{20.23}{1435}{Marked cap loops on the OS49 component source}{theorem.20.23}{}}
\newlabel{iv:correction:P3K.44@cref}{{[theorem][23][20]20.23}{[1][1435][]1435}{}{}{}}
\newlabel{iv:k44:part:1}{{{1}}{1436}{The shorter component-supported family}{section*.1304}{}}
\newlabel{iv:k44:part:1@cref}{{[enumi][1][]{1}}{[1][1436][]1436}{}{}{}}
\newlabel{iv:k44:eq:OC.1}{{20.368}{1436}{The shorter component-supported family}{equation.20.368}{}}
\newlabel{iv:k44:eq:OC.1@cref}{{[equation][368][20]20.368}{[1][1436][]1436}{}{}{}}
\newlabel{iv:k44:eq:OC.2}{{20.369}{1436}{The shorter component-supported family}{equation.20.369}{}}
\newlabel{iv:k44:eq:OC.2@cref}{{[equation][369][20]20.369}{[1][1436][]1436}{}{}{}}
\newlabel{iv:k44:eq:OC.3}{{20.370}{1437}{The shorter component-supported family}{equation.20.370}{}}
\newlabel{iv:k44:eq:OC.3@cref}{{[equation][370][20]20.370}{[1][1437][]1437}{}{}{}}
\newlabel{iv:k44:eq:OC.4}{{20.371}{1437}{The shorter component-supported family}{equation.20.371}{}}
\newlabel{iv:k44:eq:OC.4@cref}{{[equation][371][20]20.371}{[1][1437][]1437}{}{}{}}
\newlabel{iv:k44:part:2}{{{2}}{1437}{The shorter component-supported family}{section*.1305}{}}
\newlabel{iv:k44:part:2@cref}{{[enumi][2][]{2}}{[1][1437][]1437}{}{}{}}
\newlabel{iv:k44:eq:OC.5}{{20.372}{1437}{The shorter component-supported family}{equation.20.372}{}}
\newlabel{iv:k44:eq:OC.5@cref}{{[equation][372][20]20.372}{[1][1437][]1437}{}{}{}}
\newlabel{iv:k44:eq:OC.6}{{20.373}{1438}{The shorter component-supported family}{equation.20.373}{}}
\newlabel{iv:k44:eq:OC.6@cref}{{[equation][373][20]20.373}{[1][1437][]1438}{}{}{}}
\newlabel{iv:k44:eq:OC.7}{{20.374}{1438}{The shorter component-supported family}{equation.20.374}{}}
\newlabel{iv:k44:eq:OC.7@cref}{{[equation][374][20]20.374}{[1][1438][]1438}{}{}{}}
\newlabel{iv:k44:eq:OC.8}{{20.375}{1438}{The shorter component-supported family}{equation.20.375}{}}
\newlabel{iv:k44:eq:OC.8@cref}{{[equation][375][20]20.375}{[1][1438][]1438}{}{}{}}
\newlabel{iv:k44:part:3}{{{3}}{1439}{The shorter component-supported family}{section*.1306}{}}
\newlabel{iv:k44:part:3@cref}{{[enumi][3][]{3}}{[1][1438][]1439}{}{}{}}
\newlabel{iv:k44:eq:OC.9}{{20.376}{1439}{The shorter component-supported family}{equation.20.376}{}}
\newlabel{iv:k44:eq:OC.9@cref}{{[equation][376][20]20.376}{[1][1439][]1439}{}{}{}}
\newlabel{iv:k44:eq:OC.10}{{20.377}{1439}{The shorter component-supported family}{equation.20.377}{}}
\newlabel{iv:k44:eq:OC.10@cref}{{[equation][377][20]20.377}{[1][1439][]1439}{}{}{}}
\newlabel{iv:k44:eq:OC.11}{{20.378}{1440}{The shorter component-supported family}{equation.20.378}{}}
\newlabel{iv:k44:eq:OC.11@cref}{{[equation][378][20]20.378}{[1][1439][]1440}{}{}{}}
\newlabel{iv:k44:eq:OC.12}{{20.379}{1440}{The shorter component-supported family}{equation.20.379}{}}
\newlabel{iv:k44:eq:OC.12@cref}{{[equation][379][20]20.379}{[1][1440][]1440}{}{}{}}
\newlabel{iv:k44:eq:OC.13}{{20.380}{1440}{The shorter component-supported family}{equation.20.380}{}}
\newlabel{iv:k44:eq:OC.13@cref}{{[equation][380][20]20.380}{[1][1440][]1440}{}{}{}}
\newlabel{iv:k44:eq:OC.14}{{20.381}{1440}{The shorter component-supported family}{equation.20.381}{}}
\newlabel{iv:k44:eq:OC.14@cref}{{[equation][381][20]20.381}{[1][1440][]1440}{}{}{}}
\newlabel{iv:k44:part:4}{{{4}}{1440}{The shorter component-supported family}{section*.1307}{}}
\newlabel{iv:k44:part:4@cref}{{[enumi][4][]{4}}{[1][1440][]1440}{}{}{}}
\newlabel{iv:k44:eq:OC.15}{{20.382}{1440}{The shorter component-supported family}{equation.20.382}{}}
\newlabel{iv:k44:eq:OC.15@cref}{{[equation][382][20]20.382}{[1][1440][]1440}{}{}{}}
\newlabel{iv:k44:eq:OC.16}{{20.383}{1441}{The shorter component-supported family}{equation.20.383}{}}
\newlabel{iv:k44:eq:OC.16@cref}{{[equation][383][20]20.383}{[1][1441][]1441}{}{}{}}
\newlabel{iv:k44:eq:OC.17}{{20.384}{1441}{The shorter component-supported family}{equation.20.384}{}}
\newlabel{iv:k44:eq:OC.17@cref}{{[equation][384][20]20.384}{[1][1441][]1441}{}{}{}}
\newlabel{iv:k44:eq:OC.18}{{20.385}{1441}{The shorter component-supported family}{equation.20.385}{}}
\newlabel{iv:k44:eq:OC.18@cref}{{[equation][385][20]20.385}{[1][1441][]1441}{}{}{}}
\newlabel{iv:k44:eq:OC.19}{{20.386}{1441}{The shorter component-supported family}{equation.20.386}{}}
\newlabel{iv:k44:eq:OC.19@cref}{{[equation][386][20]20.386}{[1][1441][]1441}{}{}{}}
\newlabel{iv:k44:eq:OC.20}{{20.387}{1441}{The shorter component-supported family}{equation.20.387}{}}
\newlabel{iv:k44:eq:OC.20@cref}{{[equation][387][20]20.387}{[1][1441][]1441}{}{}{}}
\newlabel{iv:k44:part:5}{{{5}}{1442}{The shorter component-supported family}{section*.1308}{}}
\newlabel{iv:k44:part:5@cref}{{[enumi][5][]{5}}{[1][1442][]1442}{}{}{}}
\newlabel{iv:k44:eq:OC.21}{{20.388}{1442}{The shorter component-supported family}{equation.20.388}{}}
\newlabel{iv:k44:eq:OC.21@cref}{{[equation][388][20]20.388}{[1][1442][]1442}{}{}{}}
\newlabel{night:P3K.45}{{20.24}{1443}{Reflected selected-cusp returns}{theorem.20.24}{}}
\newlabel{night:P3K.45@cref}{{[theorem][24][20]20.24}{[1][1443][]1443}{}{}{}}
\newlabel{iv:correction:P3K.45}{{20.24}{1443}{Reflected selected-cusp returns}{theorem.20.24}{}}
\newlabel{iv:correction:P3K.45@cref}{{[theorem][24][20]20.24}{[1][1443][]1443}{}{}{}}
\newlabel{iv:k45:part:source-line}{{20.2}{1444}{The full source, line and toric map}{section*.1310}{}}
\newlabel{iv:k45:part:source-line@cref}{{[subsection][2][20]20.2}{[1][1444][]1444}{}{}{}}
\newlabel{iv:k45:eq:RF.1}{{20.389}{1444}{The full source, line and toric map}{equation.20.389}{}}
\newlabel{iv:k45:eq:RF.1@cref}{{[equation][389][20]20.389}{[1][1444][]1444}{}{}{}}
\newlabel{iv:k45:eq:RF.2}{{20.390}{1444}{The full source, line and toric map}{equation.20.390}{}}
\newlabel{iv:k45:eq:RF.2@cref}{{[equation][390][20]20.390}{[1][1444][]1444}{}{}{}}
\newlabel{iv:k45:eq:RF.3}{{20.391}{1445}{The full source, line and toric map}{equation.20.391}{}}
\newlabel{iv:k45:eq:RF.3@cref}{{[equation][391][20]20.391}{[1][1444][]1445}{}{}{}}
\newlabel{iv:k45:eq:RF.4}{{20.392}{1445}{The full source, line and toric map}{equation.20.392}{}}
\newlabel{iv:k45:eq:RF.4@cref}{{[equation][392][20]20.392}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:part:return-arrows}{{20.2}{1445}{The two-component family and its return arrows}{section*.1312}{}}
\newlabel{iv:k45:part:return-arrows@cref}{{[subsection][2][20]20.2}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:eq:RF.5}{{20.393}{1445}{The two-component family and its return arrows}{equation.20.393}{}}
\newlabel{iv:k45:eq:RF.5@cref}{{[equation][393][20]20.393}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:eq:RF.6}{{20.394}{1445}{The two-component family and its return arrows}{equation.20.394}{}}
\newlabel{iv:k45:eq:RF.6@cref}{{[equation][394][20]20.394}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:part:diagonal}{{20.2}{1445}{The reflected diagonal and its physical class}{section*.1314}{}}
\newlabel{iv:k45:part:diagonal@cref}{{[subsection][2][20]20.2}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:eq:RF.7}{{20.395}{1445}{The reflected diagonal and its physical class}{equation.20.395}{}}
\newlabel{iv:k45:eq:RF.7@cref}{{[equation][395][20]20.395}{[1][1445][]1445}{}{}{}}
\newlabel{iv:k45:eq:RF.8}{{20.396}{1445}{The reflected diagonal and its physical class}{equation.20.396}{}}
\newlabel{iv:k45:eq:RF.8@cref}{{[equation][396][20]20.396}{[1][1445][]1445}{}{}{}}
\newlabel{night:P3K.46}{{20.25}{1446}{The reflected selected-cusp characteristic pair}{theorem.20.25}{}}
\newlabel{night:P3K.46@cref}{{[theorem][25][20]20.25}{[1][1446][]1446}{}{}{}}
\newlabel{iv:correction:P3K.46}{{20.25}{1446}{The reflected selected-cusp characteristic pair}{theorem.20.25}{}}
\newlabel{iv:correction:P3K.46@cref}{{[theorem][25][20]20.25}{[1][1446][]1446}{}{}{}}
\newlabel{iv:k46:part:line-convention}{{20.2}{1446}{The transported physical and meridian lines}{section*.1316}{}}
\newlabel{iv:k46:part:line-convention@cref}{{[subsection][2][20]20.2}{[1][1446][]1446}{}{}{}}
\newlabel{iv:k46:part:fixed-chart}{{20.2}{1447}{The fixed-edge charts and target source period}{section*.1318}{}}
\newlabel{iv:k46:part:fixed-chart@cref}{{[subsection][2][20]20.2}{[1][1447][]1447}{}{}{}}
\newlabel{iv:k46:eq:RC.1}{{20.397}{1447}{The fixed-edge charts and target source period}{equation.20.397}{}}
\newlabel{iv:k46:eq:RC.1@cref}{{[equation][397][20]20.397}{[1][1447][]1447}{}{}{}}
\newlabel{iv:k46:eq:RC.2}{{20.398}{1447}{The fixed-edge charts and target source period}{equation.20.398}{}}
\newlabel{iv:k46:eq:RC.2@cref}{{[equation][398][20]20.398}{[1][1447][]1447}{}{}{}}
\newlabel{iv:k46:eq:RC.3}{{20.399}{1447}{The fixed-edge charts and target source period}{equation.20.399}{}}
\newlabel{iv:k46:eq:RC.3@cref}{{[equation][399][20]20.399}{[1][1447][]1447}{}{}{}}
\newlabel{iv:k46:eq:RC.4}{{20.400}{1448}{The fixed-edge charts and target source period}{equation.20.400}{}}
\newlabel{iv:k46:eq:RC.4@cref}{{[equation][400][20]20.400}{[1][1447][]1448}{}{}{}}
\newlabel{iv:k46:eq:RC.5}{{20.401}{1448}{The fixed-edge charts and target source period}{equation.20.401}{}}
\newlabel{iv:k46:eq:RC.5@cref}{{[equation][401][20]20.401}{[1][1448][]1448}{}{}{}}
\newlabel{iv:k46:eq:RC.6}{{20.402}{1448}{The fixed-edge charts and target source period}{equation.20.402}{}}
\newlabel{iv:k46:eq:RC.6@cref}{{[equation][402][20]20.402}{[1][1448][]1448}{}{}{}}
\newlabel{iv:k46:eq:RC.7}{{20.403}{1448}{The fixed-edge charts and target source period}{equation.20.403}{}}
\newlabel{iv:k46:eq:RC.7@cref}{{[equation][403][20]20.403}{[1][1448][]1448}{}{}{}}
\newlabel{iv:k46:eq:RC.8}{{20.404}{1448}{The fixed-edge charts and target source period}{equation.20.404}{}}
\newlabel{iv:k46:eq:RC.8@cref}{{[equation][404][20]20.404}{[1][1448][]1448}{}{}{}}
\newlabel{iv:k46:part:cap-map}{{20.2}{1449}{The Cox product and cap extension}{section*.1320}{}}
\newlabel{iv:k46:part:cap-map@cref}{{[subsection][2][20]20.2}{[1][1448][]1449}{}{}{}}
\newlabel{iv:k46:eq:RC.9}{{20.405}{1449}{The Cox product and cap extension}{equation.20.405}{}}
\newlabel{iv:k46:eq:RC.9@cref}{{[equation][405][20]20.405}{[1][1448][]1449}{}{}{}}
\newlabel{iv:k46:eq:RC.10}{{20.406}{1449}{The Cox product and cap extension}{equation.20.406}{}}
\newlabel{iv:k46:eq:RC.10@cref}{{[equation][406][20]20.406}{[1][1448][]1449}{}{}{}}
\newlabel{iv:k46:eq:RC.11}{{20.407}{1449}{The Cox product and cap extension}{equation.20.407}{}}
\newlabel{iv:k46:eq:RC.11@cref}{{[equation][407][20]20.407}{[1][1449][]1449}{}{}{}}
\newlabel{iv:k46:eq:RC.12}{{20.408}{1449}{The Cox product and cap extension}{equation.20.408}{}}
\newlabel{iv:k46:eq:RC.12@cref}{{[equation][408][20]20.408}{[1][1449][]1449}{}{}{}}
\newlabel{iv:k46:eq:RC.13}{{20.409}{1450}{The Cox product and cap extension}{equation.20.409}{}}
\newlabel{iv:k46:eq:RC.13@cref}{{[equation][409][20]20.409}{[1][1449][]1450}{}{}{}}
\newlabel{iv:k46:eq:RC.14}{{20.410}{1450}{The Cox product and cap extension}{equation.20.410}{}}
\newlabel{iv:k46:eq:RC.14@cref}{{[equation][410][20]20.410}{[1][1449][]1450}{}{}{}}
\newlabel{iv:k46:eq:cap-composite}{{20.411}{1451}{The Cox product and cap extension}{equation.20.411}{}}
\newlabel{iv:k46:eq:cap-composite@cref}{{[equation][411][20]20.411}{[1][1451][]1451}{}{}{}}
\newlabel{iv:k46:part:completed-pair}{{20.2}{1451}{The completed quotient and its characteristic pair}{section*.1322}{}}
\newlabel{iv:k46:part:completed-pair@cref}{{[subsection][2][20]20.2}{[1][1451][]1451}{}{}{}}
\newlabel{iv:k46:eq:RC.15}{{20.412}{1451}{The completed quotient and its characteristic pair}{equation.20.412}{}}
\newlabel{iv:k46:eq:RC.15@cref}{{[equation][412][20]20.412}{[1][1451][]1451}{}{}{}}
\newlabel{iv:k46:eq:RC.16}{{20.413}{1451}{The completed quotient and its characteristic pair}{equation.20.413}{}}
\newlabel{iv:k46:eq:RC.16@cref}{{[equation][413][20]20.413}{[1][1451][]1451}{}{}{}}
\newlabel{iv:k46:eq:RC.17}{{20.414}{1452}{The completed quotient and its characteristic pair}{equation.20.414}{}}
\newlabel{iv:k46:eq:RC.17@cref}{{[equation][414][20]20.414}{[1][1452][]1452}{}{}{}}
\newlabel{iv:k46:eq:RC.18}{{20.415}{1453}{The completed quotient and its characteristic pair}{equation.20.415}{}}
\newlabel{iv:k46:eq:RC.18@cref}{{[equation][415][20]20.415}{[1][1453][]1453}{}{}{}}
\newlabel{night:P3K.50}{{20.26}{1453}{Ordinary products at the selected cusp}{theorem.20.26}{}}
\newlabel{night:P3K.50@cref}{{[theorem][26][20]20.26}{[1][1453][]1453}{}{}{}}
\newlabel{iv:correction:P3K.50}{{20.26}{1453}{Ordinary products at the selected cusp}{theorem.20.26}{}}
\newlabel{iv:correction:P3K.50@cref}{{[theorem][26][20]20.26}{[1][1453][]1453}{}{}{}}
\newlabel{iv:k50:part:boundary-products}{{20.2}{1453}{Boundary products}{section*.1324}{}}
\newlabel{iv:k50:part:boundary-products@cref}{{[subsection][2][20]20.2}{[1][1453][]1453}{}{}{}}
\newlabel{iv:correction:k50:part:ordinary-map}{{20.2}{1453}{Boundary products}{section*.1325}{}}
\newlabel{iv:correction:k50:part:ordinary-map@cref}{{[subsection][2][20]20.2}{[1][1453][]1453}{}{}{}}
\newlabel{iv:k50:eq:OR.1}{{20.416}{1453}{Boundary products}{equation.20.416}{}}
\newlabel{iv:k50:eq:OR.1@cref}{{[equation][416][20]20.416}{[1][1453][]1453}{}{}{}}
\newlabel{iv:k50:eq:OR.2}{{20.417}{1454}{Boundary products}{equation.20.417}{}}
\newlabel{iv:k50:eq:OR.2@cref}{{[equation][417][20]20.417}{[1][1453][]1454}{}{}{}}
\newlabel{iv:k50:eq:normal-units}{{20.418}{1455}{Boundary products}{equation.20.418}{}}
\newlabel{iv:k50:eq:normal-units@cref}{{[equation][418][20]20.418}{[1][1454][]1455}{}{}{}}
\newlabel{iv:k50:eq:OR.3}{{20.419}{1455}{Boundary products}{equation.20.419}{}}
\newlabel{iv:k50:eq:OR.3@cref}{{[equation][419][20]20.419}{[1][1455][]1455}{}{}{}}
\newlabel{iv:k50:eq:OR.4}{{20.420}{1456}{Boundary products}{equation.20.420}{}}
\newlabel{iv:k50:eq:OR.4@cref}{{[equation][420][20]20.420}{[1][1456][]1456}{}{}{}}
\newlabel{iv:k50:part:inverse-cylinder}{{20.2}{1456}{The inverse cylinder}{section*.1327}{}}
\newlabel{iv:k50:part:inverse-cylinder@cref}{{[subsection][2][20]20.2}{[1][1456][]1456}{}{}{}}
\newlabel{iv:k50:eq:OR.5}{{20.421}{1456}{The inverse cylinder}{equation.20.421}{}}
\newlabel{iv:k50:eq:OR.5@cref}{{[equation][421][20]20.421}{[1][1456][]1456}{}{}{}}
\newlabel{iv:k50:eq:OR.6}{{20.422}{1457}{The inverse cylinder}{equation.20.422}{}}
\newlabel{iv:k50:eq:OR.6@cref}{{[equation][422][20]20.422}{[1][1457][]1457}{}{}{}}
\newlabel{iv:k50:eq:OR.7}{{20.423}{1458}{The inverse cylinder}{equation.20.423}{}}
\newlabel{iv:k50:eq:OR.7@cref}{{[equation][423][20]20.423}{[1][1458][]1458}{}{}{}}
\newlabel{iv:k50:part:fixed-variation}{{20.2}{1458}{The fixed return}{section*.1329}{}}
\newlabel{iv:k50:part:fixed-variation@cref}{{[subsection][2][20]20.2}{[1][1458][]1458}{}{}{}}
\newlabel{iv:k50:eq:OR.8}{{20.424}{1459}{The fixed return}{equation.20.424}{}}
\newlabel{iv:k50:eq:OR.8@cref}{{[equation][424][20]20.424}{[1][1459][]1459}{}{}{}}
\newlabel{iv:k50:eq:OR.9}{{20.425}{1459}{The fixed return}{equation.20.425}{}}
\newlabel{iv:k50:eq:OR.9@cref}{{[equation][425][20]20.425}{[1][1459][]1459}{}{}{}}
\newlabel{iv:k50:eq:OR.10}{{20.426}{1459}{The fixed return}{equation.20.426}{}}
\newlabel{iv:k50:eq:OR.10@cref}{{[equation][426][20]20.426}{[1][1459][]1459}{}{}{}}
\newlabel{iv:k50:eq:frame-map}{{20.427}{1459}{The fixed return}{equation.20.427}{}}
\newlabel{iv:k50:eq:frame-map@cref}{{[equation][427][20]20.427}{[1][1459][]1459}{}{}{}}
\newlabel{iv:k50:part:nonfixed-products}{{20.2}{1460}{The two other product changes}{section*.1331}{}}
\newlabel{iv:k50:part:nonfixed-products@cref}{{[subsection][2][20]20.2}{[1][1459][]1460}{}{}{}}
\newlabel{iv:k50:eq:nonfixed-charts}{{20.428}{1460}{The two other product changes}{equation.20.428}{}}
\newlabel{iv:k50:eq:nonfixed-charts@cref}{{[equation][428][20]20.428}{[1][1459][]1460}{}{}{}}
\newlabel{iv:k50:eq:OR.11}{{20.429}{1460}{The two other product changes}{equation.20.429}{}}
\newlabel{iv:k50:eq:OR.11@cref}{{[equation][429][20]20.429}{[1][1460][]1460}{}{}{}}
\newlabel{night:P3K.52}{{20.27}{1461}{Stable derivative and relative pairs at the selected cusp}{theorem.20.27}{}}
\newlabel{night:P3K.52@cref}{{[theorem][27][20]20.27}{[1][1461][]1461}{}{}{}}
\newlabel{iv:correction:P3K.52}{{20.27}{1461}{Stable derivative and relative pairs at the selected cusp}{theorem.20.27}{}}
\newlabel{iv:correction:P3K.52@cref}{{[theorem][27][20]20.27}{[1][1461][]1461}{}{}{}}
\newlabel{iv:k52:part:derivative-prism}{{20.2}{1461}{The covering-group derivative and its relative prism}{section*.1333}{}}
\newlabel{iv:k52:part:derivative-prism@cref}{{[subsection][2][20]20.2}{[1][1461][]1461}{}{}{}}
\newlabel{iv:k52:eq:ST.1}{{20.430}{1461}{The covering-group derivative and its relative prism}{equation.20.430}{}}
\newlabel{iv:k52:eq:ST.1@cref}{{[equation][430][20]20.430}{[1][1461][]1461}{}{}{}}
\newlabel{iv:k52:eq:ST.2}{{20.431}{1462}{The covering-group derivative and its relative prism}{equation.20.431}{}}
\newlabel{iv:k52:eq:ST.2@cref}{{[equation][431][20]20.431}{[1][1462][]1462}{}{}{}}
\newlabel{iv:k52:eq:ST.3}{{20.432}{1462}{The covering-group derivative and its relative prism}{equation.20.432}{}}
\newlabel{iv:k52:eq:ST.3@cref}{{[equation][432][20]20.432}{[1][1462][]1462}{}{}{}}
\newlabel{iv:k52:eq:ST.4}{{20.433}{1463}{The covering-group derivative and its relative prism}{equation.20.433}{}}
\newlabel{iv:k52:eq:ST.4@cref}{{[equation][433][20]20.433}{[1][1463][]1463}{}{}{}}
\newlabel{iv:k52:eq:ST.5}{{20.434}{1463}{The covering-group derivative and its relative prism}{equation.20.434}{}}
\newlabel{iv:k52:eq:ST.5@cref}{{[equation][434][20]20.434}{[1][1463][]1463}{}{}{}}
\newlabel{iv:k52:part:local-frames}{{20.2}{1463}{Full local frames and the closed tangent lift}{section*.1335}{}}
\newlabel{iv:k52:part:local-frames@cref}{{[subsection][2][20]20.2}{[1][1463][]1463}{}{}{}}
\newlabel{iv:k52:eq:ST.6}{{20.435}{1463}{Full local frames and the closed tangent lift}{equation.20.435}{}}
\newlabel{iv:k52:eq:ST.6@cref}{{[equation][435][20]20.435}{[1][1463][]1463}{}{}{}}
\newlabel{iv:k52:eq:ST.7}{{20.436}{1465}{Full local frames and the closed tangent lift}{equation.20.436}{}}
\newlabel{iv:k52:eq:ST.7@cref}{{[equation][436][20]20.436}{[1][1464][]1465}{}{}{}}
\newlabel{iv:k52:part:relative-pairs}{{20.2}{1465}{The derivative vector and the marked relative pairs}{section*.1337}{}}
\newlabel{iv:k52:part:relative-pairs@cref}{{[subsection][2][20]20.2}{[1][1465][]1465}{}{}{}}
\newlabel{iv:k52:eq:ST.8}{{20.437}{1465}{The derivative vector and the marked relative pairs}{equation.20.437}{}}
\newlabel{iv:k52:eq:ST.8@cref}{{[equation][437][20]20.437}{[1][1465][]1465}{}{}{}}
\newlabel{iv:k52:eq:ST.9}{{20.438}{1465}{The derivative vector and the marked relative pairs}{equation.20.438}{}}
\newlabel{iv:k52:eq:ST.9@cref}{{[equation][438][20]20.438}{[1][1465][]1465}{}{}{}}
\newlabel{iv:k52:eq:ST.10}{{20.439}{1467}{The derivative vector and the marked relative pairs}{equation.20.439}{}}
\newlabel{iv:k52:eq:ST.10@cref}{{[equation][439][20]20.439}{[1][1467][]1467}{}{}{}}
\newlabel{night:P3K.54}{{20.28}{1468}{The three first selected-cusp flops}{theorem.20.28}{}}
\newlabel{night:P3K.54@cref}{{[theorem][28][20]20.28}{[1][1468][]1468}{}{}{}}
\newlabel{iv:correction:P3K.54}{{20.28}{1468}{The three first selected-cusp flops}{theorem.20.28}{}}
\newlabel{iv:correction:P3K.54@cref}{{[theorem][28][20]20.28}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:part:native-stars}{{20.2}{1468}{The three native stars}{section*.1338}{}}
\newlabel{iv:k54:part:native-stars@cref}{{[subsection][2][20]20.2}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:eq:FF.1}{{20.440}{1468}{The three native stars}{equation.20.440}{}}
\newlabel{iv:k54:eq:FF.1@cref}{{[equation][440][20]20.440}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:eq:native-second}{{20.441}{1468}{The three native stars}{equation.20.441}{}}
\newlabel{iv:k54:eq:native-second@cref}{{[equation][441][20]20.441}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:eq:FF.2}{{20.442}{1468}{The three native stars}{equation.20.442}{}}
\newlabel{iv:k54:eq:FF.2@cref}{{[equation][442][20]20.442}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:eq:FF.3}{{20.443}{1468}{The three native stars}{equation.20.443}{}}
\newlabel{iv:k54:eq:FF.3@cref}{{[equation][443][20]20.443}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:eq:native-inverse}{{20.444}{1468}{The three native stars}{equation.20.444}{}}
\newlabel{iv:k54:eq:native-inverse@cref}{{[equation][444][20]20.444}{[1][1468][]1468}{}{}{}}
\newlabel{iv:k54:part:equivariance}{{20.2}{1469}{Source, line and cap equivariance}{section*.1339}{}}
\newlabel{iv:k54:part:equivariance@cref}{{[subsection][2][20]20.2}{[1][1468][]1469}{}{}{}}
\newlabel{iv:k54:eq:full-conjugation}{{20.445}{1469}{Source, line and cap equivariance}{equation.20.445}{}}
\newlabel{iv:k54:eq:full-conjugation@cref}{{[equation][445][20]20.445}{[1][1468][]1469}{}{}{}}
\newlabel{iv:k54:part:cox-boundary}{{20.2}{1470}{The common Cox boundary and its family action}{section*.1340}{}}
\newlabel{iv:k54:part:cox-boundary@cref}{{[subsection][2][20]20.2}{[1][1470][]1470}{}{}{}}
\newlabel{iv:k54:eq:FF.4}{{20.446}{1470}{The common Cox boundary and its family action}{equation.20.446}{}}
\newlabel{iv:k54:eq:FF.4@cref}{{[equation][446][20]20.446}{[1][1470][]1470}{}{}{}}
\newlabel{iv:k54:eq:weight-action}{{20.447}{1470}{The common Cox boundary and its family action}{equation.20.447}{}}
\newlabel{iv:k54:eq:weight-action@cref}{{[equation][447][20]20.447}{[1][1470][]1470}{}{}{}}
\newlabel{iv:k54:part:flop-values}{{20.2}{1471}{Native coordinates and the first-flop classes}{section*.1341}{}}
\newlabel{iv:k54:part:flop-values@cref}{{[subsection][2][20]20.2}{[1][1471][]1471}{}{}{}}
\newlabel{iv:k54:eq:FF.5}{{20.448}{1471}{Native coordinates and the first-flop classes}{equation.20.448}{}}
\newlabel{iv:k54:eq:FF.5@cref}{{[equation][448][20]20.448}{[1][1471][]1471}{}{}{}}
\newlabel{iv:k54:eq:FF.6}{{20.449}{1471}{Native coordinates and the first-flop classes}{equation.20.449}{}}
\newlabel{iv:k54:eq:FF.6@cref}{{[equation][449][20]20.449}{[1][1471][]1471}{}{}{}}
\newlabel{iv:k54:part:diagonal-comparison}{{20.2}{1472}{The diagonal source comparison}{section*.1342}{}}
\newlabel{iv:k54:part:diagonal-comparison@cref}{{[subsection][2][20]20.2}{[1][1472][]1472}{}{}{}}
\newlabel{night:P3K.56}{{20.29}{1473}{Returns on the selected-cusp vertical fans}{theorem.20.29}{}}
\newlabel{night:P3K.56@cref}{{[theorem][29][20]20.29}{[1][1473][]1473}{}{}{}}
\newlabel{iv:correction:P3K.56}{{20.29}{1473}{Returns on the selected-cusp vertical fans}{theorem.20.29}{}}
\newlabel{iv:correction:P3K.56@cref}{{[theorem][29][20]20.29}{[1][1473][]1473}{}{}{}}
\newlabel{iv:subunit:k56_statement}{{20.29}{1473}{Returns on the selected-cusp vertical fans}{theorem.20.29}{}}
\newlabel{iv:subunit:k56_statement@cref}{{[theorem][29][20]20.29}{[1][1473][]1473}{}{}{}}
\newlabel{iv:k56:eq:vertical-return}{{20.450}{1473}{Returns on the selected-cusp vertical fans}{equation.20.450}{}}
\newlabel{iv:k56:eq:vertical-return@cref}{{[equation][450][20]20.450}{[1][1473][]1473}{}{}{}}
\newlabel{iv:subunit:k56_fan_arrows}{{20.2}{1473}{The source periods and vertical fans}{section*.1343}{}}
\newlabel{iv:subunit:k56_fan_arrows@cref}{{[subsection][2][20]20.2}{[1][1473][]1473}{}{}{}}
\newlabel{iv:k56:part:fan-arrows}{{20.2}{1473}{The source periods and vertical fans}{section*.1343}{}}
\newlabel{iv:k56:part:fan-arrows@cref}{{[subsection][2][20]20.2}{[1][1473][]1473}{}{}{}}
\newlabel{iv:k56:eq:source-periods}{{20.451}{1473}{The source periods and vertical fans}{equation.20.451}{}}
\newlabel{iv:k56:eq:source-periods@cref}{{[equation][451][20]20.451}{[1][1473][]1473}{}{}{}}
\newlabel{iv:k56:eq:VF.1}{{20.452}{1474}{The source periods and vertical fans}{equation.20.452}{}}
\newlabel{iv:k56:eq:VF.1@cref}{{[equation][452][20]20.452}{[1][1473][]1474}{}{}{}}
\newlabel{iv:k56:eq:VF.2}{{20.453}{1474}{The source periods and vertical fans}{equation.20.453}{}}
\newlabel{iv:k56:eq:VF.2@cref}{{[equation][453][20]20.453}{[1][1474][]1474}{}{}{}}
\newlabel{iv:k56:eq:VF.3}{{20.454}{1474}{The source periods and vertical fans}{equation.20.454}{}}
\newlabel{iv:k56:eq:VF.3@cref}{{[equation][454][20]20.454}{[1][1474][]1474}{}{}{}}
\newlabel{iv:k56:eq:unit-inverse}{{20.455}{1474}{The source periods and vertical fans}{equation.20.455}{}}
\newlabel{iv:k56:eq:unit-inverse@cref}{{[equation][455][20]20.455}{[1][1474][]1474}{}{}{}}
\newlabel{iv:k56:eq:unit-logs}{{20.456}{1474}{The source periods and vertical fans}{equation.20.456}{}}
\newlabel{iv:k56:eq:unit-logs@cref}{{[equation][456][20]20.456}{[1][1474][]1474}{}{}{}}
\newlabel{iv:k56:eq:period-translate}{{20.457}{1475}{The source periods and vertical fans}{equation.20.457}{}}
\newlabel{iv:k56:eq:period-translate@cref}{{[equation][457][20]20.457}{[1][1475][]1475}{}{}{}}
\newlabel{iv:k56:eq:cone-translate}{{20.458}{1475}{The source periods and vertical fans}{equation.20.458}{}}
\newlabel{iv:k56:eq:cone-translate@cref}{{[equation][458][20]20.458}{[1][1475][]1475}{}{}{}}
\newlabel{iv:k56:eq:cap-overlap}{{20.459}{1475}{The source periods and vertical fans}{equation.20.459}{}}
\newlabel{iv:k56:eq:cap-overlap@cref}{{[equation][459][20]20.459}{[1][1475][]1475}{}{}{}}
\newlabel{iv:k56:eq:fan-relabel}{{20.460}{1476}{The source periods and vertical fans}{equation.20.460}{}}
\newlabel{iv:k56:eq:fan-relabel@cref}{{[equation][460][20]20.460}{[1][1476][]1476}{}{}{}}
\newlabel{iv:k56:part:native-integers}{{20.2}{1476}{Native integers on the vertical fans}{section*.1345}{}}
\newlabel{iv:k56:part:native-integers@cref}{{[subsection][2][20]20.2}{[1][1476][]1476}{}{}{}}
\newlabel{iv:k56:eq:VF.4}{{20.461}{1476}{Native integers on the vertical fans}{equation.20.461}{}}
\newlabel{iv:k56:eq:VF.4@cref}{{[equation][461][20]20.461}{[1][1476][]1476}{}{}{}}
\newlabel{iv:k56:eq:native-charts}{{20.462}{1476}{Native integers on the vertical fans}{equation.20.462}{}}
\newlabel{iv:k56:eq:native-charts@cref}{{[equation][462][20]20.462}{[1][1476][]1476}{}{}{}}
\newlabel{iv:k56:eq:ordinary-collar}{{20.463}{1478}{Native integers on the vertical fans}{equation.20.463}{}}
\newlabel{iv:k56:eq:ordinary-collar@cref}{{[equation][463][20]20.463}{[1][1478][]1478}{}{}{}}
\newlabel{iv:k56:eq:VF.5}{{20.464}{1478}{Native integers on the vertical fans}{equation.20.464}{}}
\newlabel{iv:k56:eq:VF.5@cref}{{[equation][464][20]20.464}{[1][1478][]1478}{}{}{}}
\newlabel{iv:k56:eq:VF.6}{{20.465}{1478}{Native integers on the vertical fans}{equation.20.465}{}}
\newlabel{iv:k56:eq:VF.6@cref}{{[equation][465][20]20.465}{[1][1478][]1478}{}{}{}}
\newlabel{iv:k56:eq:VF.7}{{20.466}{1479}{Native integers on the vertical fans}{equation.20.466}{}}
\newlabel{iv:k56:eq:VF.7@cref}{{[equation][466][20]20.466}{[1][1479][]1479}{}{}{}}
\newlabel{iv:k56:part:recurrence}{{20.2}{1479}{Adjacent vertical fans and their returns}{section*.1347}{}}
\newlabel{iv:k56:part:recurrence@cref}{{[subsection][2][20]20.2}{[1][1479][]1479}{}{}{}}
\newlabel{iv:k56:eq:VF.8}{{20.467}{1479}{Adjacent vertical fans and their returns}{equation.20.467}{}}
\newlabel{iv:k56:eq:VF.8@cref}{{[equation][467][20]20.467}{[1][1479][]1479}{}{}{}}
\newlabel{iv:k56:eq:adjacent-units}{{20.468}{1480}{Adjacent vertical fans and their returns}{equation.20.468}{}}
\newlabel{iv:k56:eq:adjacent-units@cref}{{[equation][468][20]20.468}{[1][1479][]1480}{}{}{}}
\newlabel{iv:k56:eq:native-flop}{{20.469}{1480}{Adjacent vertical fans and their returns}{equation.20.469}{}}
\newlabel{iv:k56:eq:native-flop@cref}{{[equation][469][20]20.469}{[1][1480][]1480}{}{}{}}
\newlabel{iv:k56:eq:ordered-targets}{{20.470}{1481}{Adjacent vertical fans and their returns}{equation.20.470}{}}
\newlabel{iv:k56:eq:ordered-targets@cref}{{[equation][470][20]20.470}{[1][1480][]1481}{}{}{}}
\newlabel{iv:k56:eq:full-adjacent-comparison}{{20.471}{1483}{Adjacent vertical fans and their returns}{equation.20.471}{}}
\newlabel{iv:k56:eq:full-adjacent-comparison@cref}{{[equation][471][20]20.471}{[1][1483][]1483}{}{}{}}
\newlabel{iv:k56:eq:VF.9}{{20.472}{1484}{Adjacent vertical fans and their returns}{equation.20.472}{}}
\newlabel{iv:k56:eq:VF.9@cref}{{[equation][472][20]20.472}{[1][1484][]1484}{}{}{}}
\newlabel{iv:k56:eq:VF.10}{{20.473}{1484}{Adjacent vertical fans and their returns}{equation.20.473}{}}
\newlabel{iv:k56:eq:VF.10@cref}{{[equation][473][20]20.473}{[1][1484][]1484}{}{}{}}
\newlabel{night:P3K.57}{{20.30}{1485}{Fixed-scalar returns at the $E_7$ infinity}{theorem.20.30}{}}
\newlabel{night:P3K.57@cref}{{[theorem][30][20]20.30}{[1][1484][]1485}{}{}{}}
\newlabel{iv:correction:P3K.57}{{20.30}{1485}{Fixed-scalar returns at the $E_7$ infinity}{theorem.20.30}{}}
\newlabel{iv:correction:P3K.57@cref}{{[theorem][30][20]20.30}{[1][1484][]1485}{}{}{}}
\newlabel{iv:k57:part:infinity-source}{{{{2.}}}{1485}{The shorter component-supported family}{section*.1348}{}}
\newlabel{iv:k57:part:infinity-source@cref}{{[enumi][2][]{{2.}}}{[1][1485][]1485}{}{}{}}
\newlabel{iv:k57:eq:IF.1}{{20.474}{1486}{The shorter component-supported family}{equation.20.474}{}}
\newlabel{iv:k57:eq:IF.1@cref}{{[equation][474][20]20.474}{[1][1485][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.2}{{20.475}{1486}{The shorter component-supported family}{equation.20.475}{}}
\newlabel{iv:k57:eq:IF.2@cref}{{[equation][475][20]20.475}{[1][1485][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.3}{{20.476}{1486}{The shorter component-supported family}{equation.20.476}{}}
\newlabel{iv:k57:eq:IF.3@cref}{{[equation][476][20]20.476}{[1][1486][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.4}{{20.477}{1486}{The shorter component-supported family}{equation.20.477}{}}
\newlabel{iv:k57:eq:IF.4@cref}{{[equation][477][20]20.477}{[1][1486][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.5}{{20.478}{1486}{The shorter component-supported family}{equation.20.478}{}}
\newlabel{iv:k57:eq:IF.5@cref}{{[equation][478][20]20.478}{[1][1486][]1486}{}{}{}}
\newlabel{iv:k57:part:full-suspension}{{{{3.}}}{1486}{The shorter component-supported family}{section*.1349}{}}
\newlabel{iv:k57:part:full-suspension@cref}{{[enumi][3][]{{3.}}}{[1][1486][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.6}{{20.479}{1486}{The shorter component-supported family}{equation.20.479}{}}
\newlabel{iv:k57:eq:IF.6@cref}{{[equation][479][20]20.479}{[1][1486][]1486}{}{}{}}
\newlabel{iv:k57:eq:IF.7}{{20.480}{1487}{The shorter component-supported family}{equation.20.480}{}}
\newlabel{iv:k57:eq:IF.7@cref}{{[equation][480][20]20.480}{[1][1486][]1487}{}{}{}}
\newlabel{iv:k57:part:root-endpoint}{{{{4.}}}{1487}{The shorter component-supported family}{section*.1350}{}}
\newlabel{iv:k57:part:root-endpoint@cref}{{[enumi][4][]{{4.}}}{[1][1487][]1487}{}{}{}}
\newlabel{iv:k57:eq:IF.8}{{20.481}{1487}{The shorter component-supported family}{equation.20.481}{}}
\newlabel{iv:k57:eq:IF.8@cref}{{[equation][481][20]20.481}{[1][1487][]1487}{}{}{}}
\newlabel{iv:k57:eq:IF.9}{{20.482}{1487}{The shorter component-supported family}{equation.20.482}{}}
\newlabel{iv:k57:eq:IF.9@cref}{{[equation][482][20]20.482}{[1][1487][]1487}{}{}{}}
\newlabel{iv:k57:eq:IF.10}{{20.483}{1487}{The shorter component-supported family}{equation.20.483}{}}
\newlabel{iv:k57:eq:IF.10@cref}{{[equation][483][20]20.483}{[1][1487][]1487}{}{}{}}
\newlabel{iv:k57:part:half-loop}{{{{5.}}}{1488}{The shorter component-supported family}{section*.1351}{}}
\newlabel{iv:k57:part:half-loop@cref}{{[enumi][5][]{{5.}}}{[1][1487][]1488}{}{}{}}
\newlabel{iv:k57:eq:IF.11}{{20.484}{1488}{The shorter component-supported family}{equation.20.484}{}}
\newlabel{iv:k57:eq:IF.11@cref}{{[equation][484][20]20.484}{[1][1488][]1488}{}{}{}}
\newlabel{iv:k57:eq:IF.12}{{20.485}{1488}{The shorter component-supported family}{equation.20.485}{}}
\newlabel{iv:k57:eq:IF.12@cref}{{[equation][485][20]20.485}{[1][1488][]1488}{}{}{}}
\newlabel{iv:k57:part:collision-periods}{{{{6.}}}{1488}{The shorter component-supported family}{section*.1352}{}}
\newlabel{iv:k57:part:collision-periods@cref}{{[enumi][6][]{{6.}}}{[1][1488][]1488}{}{}{}}
\newlabel{iv:k57:eq:IF.13}{{20.486}{1488}{The shorter component-supported family}{equation.20.486}{}}
\newlabel{iv:k57:eq:IF.13@cref}{{[equation][486][20]20.486}{[1][1488][]1488}{}{}{}}
\newlabel{iv:k57:eq:IF.14}{{20.487}{1488}{The shorter component-supported family}{equation.20.487}{}}
\newlabel{iv:k57:eq:IF.14@cref}{{[equation][487][20]20.487}{[1][1488][]1488}{}{}{}}
\newlabel{iv:k57:eq:IF.15}{{20.488}{1489}{The shorter component-supported family}{equation.20.488}{}}
\newlabel{iv:k57:eq:IF.15@cref}{{[equation][488][20]20.488}{[1][1489][]1489}{}{}{}}
\newlabel{iv:k57:eq:IF.16}{{20.489}{1489}{The shorter component-supported family}{equation.20.489}{}}
\newlabel{iv:k57:eq:IF.16@cref}{{[equation][489][20]20.489}{[1][1489][]1489}{}{}{}}
\newlabel{iv:k57:eq:IF.16a}{{20.490}{1489}{The shorter component-supported family}{equation.20.490}{}}
\newlabel{iv:k57:eq:IF.16a@cref}{{[equation][490][20]20.490}{[1][1489][]1489}{}{}{}}
\newlabel{iv:k57:eq:IF.16b}{{20.491}{1490}{The shorter component-supported family}{equation.20.491}{}}
\newlabel{iv:k57:eq:IF.16b@cref}{{[equation][491][20]20.491}{[1][1490][]1490}{}{}{}}
\newlabel{iv:k57:eq:IF.16c}{{20.492}{1490}{The shorter component-supported family}{equation.20.492}{}}
\newlabel{iv:k57:eq:IF.16c@cref}{{[equation][492][20]20.492}{[1][1490][]1490}{}{}{}}
\newlabel{iv:k57:eq:IF.16d}{{20.493}{1491}{The shorter component-supported family}{equation.20.493}{}}
\newlabel{iv:k57:eq:IF.16d@cref}{{[equation][493][20]20.493}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.16e}{{20.494}{1491}{The shorter component-supported family}{equation.20.494}{}}
\newlabel{iv:k57:eq:IF.16e@cref}{{[equation][494][20]20.494}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.16f}{{20.495}{1491}{The shorter component-supported family}{equation.20.495}{}}
\newlabel{iv:k57:eq:IF.16f@cref}{{[equation][495][20]20.495}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:part:collision-cartier}{{{{7.}}}{1491}{The shorter component-supported family}{section*.1353}{}}
\newlabel{iv:k57:part:collision-cartier@cref}{{[enumi][7][]{{7.}}}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.17}{{20.496}{1491}{The shorter component-supported family}{equation.20.496}{}}
\newlabel{iv:k57:eq:IF.17@cref}{{[equation][496][20]20.496}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.18}{{20.497}{1491}{The shorter component-supported family}{equation.20.497}{}}
\newlabel{iv:k57:eq:IF.18@cref}{{[equation][497][20]20.497}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.19}{{20.498}{1491}{The shorter component-supported family}{equation.20.498}{}}
\newlabel{iv:k57:eq:IF.19@cref}{{[equation][498][20]20.498}{[1][1491][]1491}{}{}{}}
\newlabel{iv:k57:eq:IF.20}{{20.499}{1492}{The shorter component-supported family}{equation.20.499}{}}
\newlabel{iv:k57:eq:IF.20@cref}{{[equation][499][20]20.499}{[1][1491][]1492}{}{}{}}
\newlabel{iv:k57:eq:IF.21}{{20.500}{1492}{The shorter component-supported family}{equation.20.500}{}}
\newlabel{iv:k57:eq:IF.21@cref}{{[equation][500][20]20.500}{[1][1492][]1492}{}{}{}}
\newlabel{iv:k57:eq:IF.22}{{20.501}{1492}{The shorter component-supported family}{equation.20.501}{}}
\newlabel{iv:k57:eq:IF.22@cref}{{[equation][501][20]20.501}{[1][1492][]1492}{}{}{}}
\newlabel{iv:k57:eq:IF.23}{{20.502}{1492}{The shorter component-supported family}{equation.20.502}{}}
\newlabel{iv:k57:eq:IF.23@cref}{{[equation][502][20]20.502}{[1][1492][]1492}{}{}{}}
\newlabel{iv:k57:part:collision-origin}{{{{8.}}}{1493}{The shorter component-supported family}{section*.1354}{}}
\newlabel{iv:k57:part:collision-origin@cref}{{[enumi][8][]{{8.}}}{[1][1492][]1493}{}{}{}}
\newlabel{iv:k57:part:sector-fans}{{{{9.}}}{1493}{The shorter component-supported family}{section*.1355}{}}
\newlabel{iv:k57:part:sector-fans@cref}{{[enumi][9][]{{9.}}}{[1][1493][]1493}{}{}{}}
\newlabel{iv:k57:eq:IF.24}{{20.503}{1493}{The shorter component-supported family}{equation.20.503}{}}
\newlabel{iv:k57:eq:IF.24@cref}{{[equation][503][20]20.503}{[1][1493][]1493}{}{}{}}
\newlabel{iv:k57:eq:IF.24a}{{20.504}{1493}{The shorter component-supported family}{equation.20.504}{}}
\newlabel{iv:k57:eq:IF.24a@cref}{{[equation][504][20]20.504}{[1][1493][]1493}{}{}{}}
\newlabel{iv:k57:eq:IF.25}{{20.505}{1493}{The shorter component-supported family}{equation.20.505}{}}
\newlabel{iv:k57:eq:IF.25@cref}{{[equation][505][20]20.505}{[1][1493][]1493}{}{}{}}
\newlabel{iv:k57:eq:IF.26}{{20.506}{1494}{The shorter component-supported family}{equation.20.506}{}}
\newlabel{iv:k57:eq:IF.26@cref}{{[equation][506][20]20.506}{[1][1494][]1494}{}{}{}}
\newlabel{iv:k57:eq:IF.26a}{{20.507}{1494}{The shorter component-supported family}{equation.20.507}{}}
\newlabel{iv:k57:eq:IF.26a@cref}{{[equation][507][20]20.507}{[1][1494][]1494}{}{}{}}
\newlabel{iv:k57:eq:IF.26b}{{20.508}{1495}{The shorter component-supported family}{equation.20.508}{}}
\newlabel{iv:k57:eq:IF.26b@cref}{{[equation][508][20]20.508}{[1][1495][]1495}{}{}{}}
\newlabel{iv:k57:eq:IF.26c}{{20.509}{1495}{The shorter component-supported family}{equation.20.509}{}}
\newlabel{iv:k57:eq:IF.26c@cref}{{[equation][509][20]20.509}{[1][1495][]1495}{}{}{}}
\newlabel{iv:k57:part:analytic-quotient}{{{{10.}}}{1496}{The shorter component-supported family}{section*.1356}{}}
\newlabel{iv:k57:part:analytic-quotient@cref}{{[enumi][10][]{{10.}}}{[1][1496][]1496}{}{}{}}
\newlabel{iv:k57:eq:IF.27}{{20.510}{1496}{The shorter component-supported family}{equation.20.510}{}}
\newlabel{iv:k57:eq:IF.27@cref}{{[equation][510][20]20.510}{[1][1496][]1496}{}{}{}}
\newlabel{iv:k57:eq:IF.28}{{20.511}{1496}{The shorter component-supported family}{equation.20.511}{}}
\newlabel{iv:k57:eq:IF.28@cref}{{[equation][511][20]20.511}{[1][1496][]1496}{}{}{}}
\newlabel{iv:k57:eq:blowup-charts}{{20.512}{1496}{The shorter component-supported family}{equation.20.512}{}}
\newlabel{iv:k57:eq:blowup-charts@cref}{{[equation][512][20]20.512}{[1][1496][]1496}{}{}{}}
\newlabel{iv:k57:eq:IF.28a}{{20.513}{1497}{The shorter component-supported family}{equation.20.513}{}}
\newlabel{iv:k57:eq:IF.28a@cref}{{[equation][513][20]20.513}{[1][1496][]1497}{}{}{}}
\newlabel{iv:k57:eq:IF.28b}{{20.514}{1498}{The shorter component-supported family}{equation.20.514}{}}
\newlabel{iv:k57:eq:IF.28b@cref}{{[equation][514][20]20.514}{[1][1497][]1498}{}{}{}}
\newlabel{iv:k57:part:partial-attachment}{{{{11.}}}{1498}{The shorter component-supported family}{section*.1357}{}}
\newlabel{iv:k57:part:partial-attachment@cref}{{[enumi][11][]{{11.}}}{[1][1498][]1498}{}{}{}}
\newlabel{iv:k57:eq:IF.29}{{20.515}{1499}{The shorter component-supported family}{equation.20.515}{}}
\newlabel{iv:k57:eq:IF.29@cref}{{[equation][515][20]20.515}{[1][1498][]1499}{}{}{}}
\newlabel{iv:k57:eq:IF.30}{{20.516}{1499}{The shorter component-supported family}{equation.20.516}{}}
\newlabel{iv:k57:eq:IF.30@cref}{{[equation][516][20]20.516}{[1][1499][]1499}{}{}{}}
\newlabel{iv:k57:eq:IF.31}{{20.517}{1499}{The shorter component-supported family}{equation.20.517}{}}
\newlabel{iv:k57:eq:IF.31@cref}{{[equation][517][20]20.517}{[1][1499][]1499}{}{}{}}
\newlabel{iv:k57:part:local-fixed-data}{{{{12.}}}{1501}{The shorter component-supported family}{section*.1358}{}}
\newlabel{iv:k57:part:local-fixed-data@cref}{{[enumi][12][]{{12.}}}{[1][1501][]1501}{}{}{}}
\newlabel{iv:k57:eq:IF.32}{{20.518}{1501}{The shorter component-supported family}{equation.20.518}{}}
\newlabel{iv:k57:eq:IF.32@cref}{{[equation][518][20]20.518}{[1][1501][]1501}{}{}{}}
\newlabel{iv:k57:part:annular-comparison}{{{{13.}}}{1502}{The shorter component-supported family}{section*.1359}{}}
\newlabel{iv:k57:part:annular-comparison@cref}{{[enumi][13][]{{13.}}}{[1][1502][]1502}{}{}{}}
\newlabel{iv:k57:eq:IF.33}{{20.519}{1505}{The shorter component-supported family}{equation.20.519}{}}
\newlabel{iv:k57:eq:IF.33@cref}{{[equation][519][20]20.519}{[1][1505][]1505}{}{}{}}
\newlabel{iv:k57:part:collision-collars}{{{{14.}}}{1505}{The shorter component-supported family}{section*.1360}{}}
\newlabel{iv:k57:part:collision-collars@cref}{{[enumi][14][]{{14.}}}{[1][1505][]1505}{}{}{}}
\newlabel{iv:k57:eq:IE.1}{{20.520}{1506}{The shorter component-supported family}{equation.20.520}{}}
\newlabel{iv:k57:eq:IE.1@cref}{{[equation][520][20]20.520}{[1][1505][]1506}{}{}{}}
\newlabel{iv:k57:eq:IE.2}{{20.521}{1507}{The shorter component-supported family}{equation.20.521}{}}
\newlabel{iv:k57:eq:IE.2@cref}{{[equation][521][20]20.521}{[1][1506][]1507}{}{}{}}
\newlabel{iv:k57:part:exterior-cancellation}{{{{15.}}}{1507}{The shorter component-supported family}{section*.1361}{}}
\newlabel{iv:k57:part:exterior-cancellation@cref}{{[enumi][15][]{{15.}}}{[1][1507][]1507}{}{}{}}
\newlabel{iv:k57:part:collision-doubles}{{{{16.}}}{1509}{The shorter component-supported family}{section*.1362}{}}
\newlabel{iv:k57:part:collision-doubles@cref}{{[enumi][16][]{{16.}}}{[1][1509][]1509}{}{}{}}
\newlabel{iv:k57:eq:IE.3}{{20.522}{1510}{The shorter component-supported family}{equation.20.522}{}}
\newlabel{iv:k57:eq:IE.3@cref}{{[equation][522][20]20.522}{[1][1510][]1510}{}{}{}}
\newlabel{iv:k57:eq:IE.4}{{20.523}{1510}{The shorter component-supported family}{equation.20.523}{}}
\newlabel{iv:k57:eq:IE.4@cref}{{[equation][523][20]20.523}{[1][1510][]1510}{}{}{}}
\newlabel{iv:k57:eq:IE.5}{{20.524}{1511}{The shorter component-supported family}{equation.20.524}{}}
\newlabel{iv:k57:eq:IE.5@cref}{{[equation][524][20]20.524}{[1][1511][]1511}{}{}{}}
\newlabel{iv:k57:eq:IE.6}{{20.525}{1511}{The shorter component-supported family}{equation.20.525}{}}
\newlabel{iv:k57:eq:IE.6@cref}{{[equation][525][20]20.525}{[1][1511][]1511}{}{}{}}
\newlabel{iv:k57:eq:IE.5a}{{20.526}{1511}{The shorter component-supported family}{equation.20.526}{}}
\newlabel{iv:k57:eq:IE.5a@cref}{{[equation][526][20]20.526}{[1][1511][]1511}{}{}{}}
\newlabel{iv:k57:eq:IE.5b}{{20.527}{1512}{The shorter component-supported family}{equation.20.527}{}}
\newlabel{iv:k57:eq:IE.5b@cref}{{[equation][527][20]20.527}{[1][1512][]1512}{}{}{}}
\newlabel{iv:k57:eq:IE.5c}{{20.528}{1512}{The shorter component-supported family}{equation.20.528}{}}
\newlabel{iv:k57:eq:IE.5c@cref}{{[equation][528][20]20.528}{[1][1512][]1512}{}{}{}}
\newlabel{iv:k57:eq:IE.7}{{20.529}{1513}{The shorter component-supported family}{equation.20.529}{}}
\newlabel{iv:k57:eq:IE.7@cref}{{[equation][529][20]20.529}{[1][1513][]1513}{}{}{}}
\newlabel{iv:k57:eq:IE.8}{{20.530}{1514}{The shorter component-supported family}{equation.20.530}{}}
\newlabel{iv:k57:eq:IE.8@cref}{{[equation][530][20]20.530}{[1][1514][]1514}{}{}{}}
\newlabel{iv:k57:part:stokes}{{{{17.}}}{1514}{The shorter component-supported family}{section*.1363}{}}
\newlabel{iv:k57:part:stokes@cref}{{[enumi][17][]{{17.}}}{[1][1514][]1514}{}{}{}}
\newlabel{iv:k57:eq:IE.9}{{20.531}{1514}{The shorter component-supported family}{equation.20.531}{}}
\newlabel{iv:k57:eq:IE.9@cref}{{[equation][531][20]20.531}{[1][1514][]1514}{}{}{}}
\newlabel{iv:k57:eq:IE.10}{{20.532}{1514}{The shorter component-supported family}{equation.20.532}{}}
\newlabel{iv:k57:eq:IE.10@cref}{{[equation][532][20]20.532}{[1][1514][]1514}{}{}{}}
\newlabel{iv:k57:eq:IE.11}{{20.533}{1515}{The shorter component-supported family}{equation.20.533}{}}
\newlabel{iv:k57:eq:IE.11@cref}{{[equation][533][20]20.533}{[1][1515][]1515}{}{}{}}
\newlabel{iv:k57:eq:IE.12}{{20.534}{1515}{The shorter component-supported family}{equation.20.534}{}}
\newlabel{iv:k57:eq:IE.12@cref}{{[equation][534][20]20.534}{[1][1515][]1515}{}{}{}}
\newlabel{iv:k57:eq:IE.13}{{20.535}{1515}{The shorter component-supported family}{equation.20.535}{}}
\newlabel{iv:k57:eq:IE.13@cref}{{[equation][535][20]20.535}{[1][1515][]1515}{}{}{}}
\newlabel{iv:k57:part:scalar-order}{{{{19.}}}{1516}{The shorter component-supported family}{section*.1364}{}}
\newlabel{iv:k57:part:scalar-order@cref}{{[enumi][19][]{{19.}}}{[1][1515][]1516}{}{}{}}
\newlabel{iv:k57:eq:IE.14}{{20.536}{1517}{The shorter component-supported family}{equation.20.536}{}}
\newlabel{iv:k57:eq:IE.14@cref}{{[equation][536][20]20.536}{[1][1517][]1517}{}{}{}}
\newlabel{iv:k57:eq:IE.15}{{20.537}{1517}{The shorter component-supported family}{equation.20.537}{}}
\newlabel{iv:k57:eq:IE.15@cref}{{[equation][537][20]20.537}{[1][1517][]1517}{}{}{}}
\newlabel{iv:k57:part:normal-link}{{{{20.}}}{1518}{The shorter component-supported family}{section*.1365}{}}
\newlabel{iv:k57:part:normal-link@cref}{{[enumi][20][]{{20.}}}{[1][1518][]1518}{}{}{}}
\newlabel{iv:k57:eq:IE.16}{{20.538}{1518}{The shorter component-supported family}{equation.20.538}{}}
\newlabel{iv:k57:eq:IE.16@cref}{{[equation][538][20]20.538}{[1][1518][]1518}{}{}{}}
\newlabel{iv:k57:eq:IE.17}{{20.539}{1519}{The shorter component-supported family}{equation.20.539}{}}
\newlabel{iv:k57:eq:IE.17@cref}{{[equation][539][20]20.539}{[1][1519][]1519}{}{}{}}
\newlabel{iv:k57:eq:IE.18}{{20.540}{1519}{The shorter component-supported family}{equation.20.540}{}}
\newlabel{iv:k57:eq:IE.18@cref}{{[equation][540][20]20.540}{[1][1519][]1519}{}{}{}}
\newlabel{iv:k57:eq:IE.19}{{20.541}{1520}{The shorter component-supported family}{equation.20.541}{}}
\newlabel{iv:k57:eq:IE.19@cref}{{[equation][541][20]20.541}{[1][1520][]1520}{}{}{}}
\newlabel{iv:k57:eq:IE.20}{{20.542}{1520}{The shorter component-supported family}{equation.20.542}{}}
\newlabel{iv:k57:eq:IE.20@cref}{{[equation][542][20]20.542}{[1][1520][]1520}{}{}{}}
\newlabel{iv:k57:eq:IE.21}{{20.543}{1520}{The shorter component-supported family}{equation.20.543}{}}
\newlabel{iv:k57:eq:IE.21@cref}{{[equation][543][20]20.543}{[1][1520][]1520}{}{}{}}
\newlabel{iv:k57:eq:IE.22}{{20.544}{1521}{The shorter component-supported family}{equation.20.544}{}}
\newlabel{iv:k57:eq:IE.22@cref}{{[equation][544][20]20.544}{[1][1521][]1521}{}{}{}}
\newlabel{iv:k57:eq:IE.23}{{20.545}{1522}{The shorter component-supported family}{equation.20.545}{}}
\newlabel{iv:k57:eq:IE.23@cref}{{[equation][545][20]20.545}{[1][1522][]1522}{}{}{}}
\newlabel{iv:k57:eq:IE.24}{{20.546}{1522}{The shorter component-supported family}{equation.20.546}{}}
\newlabel{iv:k57:eq:IE.24@cref}{{[equation][546][20]20.546}{[1][1522][]1522}{}{}{}}
\newlabel{night:P3K.58}{{20.31}{1522}{The cut relation and paired source-zero classes}{theorem.20.31}{}}
\newlabel{night:P3K.58@cref}{{[theorem][31][20]20.31}{[1][1522][]1522}{}{}{}}
\newlabel{iv:correction:P3K.58}{{20.31}{1522}{The cut relation and paired source-zero classes}{theorem.20.31}{}}
\newlabel{iv:correction:P3K.58@cref}{{[theorem][31][20]20.31}{[1][1522][]1522}{}{}{}}
\newlabel{iv:k58:part:bounded-family}{{20.2}{1523}{The shorter component-supported family}{section*.1366}{}}
\newlabel{iv:k58:part:bounded-family@cref}{{[subsection][2][20]20.2}{[1][1523][]1523}{}{}{}}
\newlabel{iv:k58:eq:source-discriminants}{{20.547}{1523}{The shorter component-supported family}{equation.20.547}{}}
\newlabel{iv:k58:eq:source-discriminants@cref}{{[equation][547][20]20.547}{[1][1523][]1523}{}{}{}}
\newlabel{iv:k58:eq:root-source}{{20.548}{1523}{The shorter component-supported family}{equation.20.548}{}}
\newlabel{iv:k58:eq:root-source@cref}{{[equation][548][20]20.548}{[1][1523][]1523}{}{}{}}
\newlabel{iv:k58:eq:root-equations}{{20.549}{1523}{The shorter component-supported family}{equation.20.549}{}}
\newlabel{iv:k58:eq:root-equations@cref}{{[equation][549][20]20.549}{[1][1523][]1523}{}{}{}}
\newlabel{iv:k58:eq:suspension-inverse}{{20.550}{1524}{The shorter component-supported family}{equation.20.550}{}}
\newlabel{iv:k58:eq:suspension-inverse@cref}{{[equation][550][20]20.550}{[1][1524][]1524}{}{}{}}
\newlabel{iv:k58:eq:finite-norm}{{20.551}{1525}{The shorter component-supported family}{equation.20.551}{}}
\newlabel{iv:k58:eq:finite-norm@cref}{{[equation][551][20]20.551}{[1][1525][]1525}{}{}{}}
\newlabel{iv:k58:eq:annular-reference}{{20.552}{1525}{The shorter component-supported family}{equation.20.552}{}}
\newlabel{iv:k58:eq:annular-reference@cref}{{[equation][552][20]20.552}{[1][1525][]1525}{}{}{}}
\newlabel{iv:k58:eq:node-normalization}{{20.553}{1525}{The shorter component-supported family}{equation.20.553}{}}
\newlabel{iv:k58:eq:node-normalization@cref}{{[equation][553][20]20.553}{[1][1525][]1525}{}{}{}}
\newlabel{iv:k58:eq:RG.1}{{20.554}{1525}{The shorter component-supported family}{equation.20.554}{}}
\newlabel{iv:k58:eq:RG.1@cref}{{[equation][554][20]20.554}{[1][1525][]1525}{}{}{}}
\newlabel{iv:k58:part:endpoint-square}{{20.2}{1526}{The shorter component-supported family}{section*.1367}{}}
\newlabel{iv:k58:part:endpoint-square@cref}{{[subsection][2][20]20.2}{[1][1526][]1526}{}{}{}}
\newlabel{iv:k58:eq:RG.2}{{20.555}{1526}{The shorter component-supported family}{equation.20.555}{}}
\newlabel{iv:k58:eq:RG.2@cref}{{[equation][555][20]20.555}{[1][1526][]1526}{}{}{}}
\newlabel{iv:k58:eq:RG.3}{{20.556}{1526}{The shorter component-supported family}{equation.20.556}{}}
\newlabel{iv:k58:eq:RG.3@cref}{{[equation][556][20]20.556}{[1][1526][]1526}{}{}{}}
\newlabel{iv:k58:eq:RG.4}{{20.557}{1527}{The shorter component-supported family}{equation.20.557}{}}
\newlabel{iv:k58:eq:RG.4@cref}{{[equation][557][20]20.557}{[1][1527][]1527}{}{}{}}
\newlabel{iv:k58:part:source-zero-closing}{{20.2}{1527}{The shorter component-supported family}{section*.1368}{}}
\newlabel{iv:k58:part:source-zero-closing@cref}{{[subsection][2][20]20.2}{[1][1527][]1527}{}{}{}}
\newlabel{iv:k58:eq:RG.4a}{{20.558}{1527}{The shorter component-supported family}{equation.20.558}{}}
\newlabel{iv:k58:eq:RG.4a@cref}{{[equation][558][20]20.558}{[1][1527][]1527}{}{}{}}
\newlabel{iv:k58:eq:RG.4b}{{20.559}{1527}{The shorter component-supported family}{equation.20.559}{}}
\newlabel{iv:k58:eq:RG.4b@cref}{{[equation][559][20]20.559}{[1][1527][]1527}{}{}{}}
\newlabel{iv:k58:eq:RG.4c}{{20.560}{1528}{The shorter component-supported family}{equation.20.560}{}}
\newlabel{iv:k58:eq:RG.4c@cref}{{[equation][560][20]20.560}{[1][1528][]1528}{}{}{}}
\newlabel{iv:k58:eq:RG.4d}{{20.561}{1528}{The shorter component-supported family}{equation.20.561}{}}
\newlabel{iv:k58:eq:RG.4d@cref}{{[equation][561][20]20.561}{[1][1528][]1528}{}{}{}}
\newlabel{iv:k58:eq:RG.4e}{{20.562}{1528}{The shorter component-supported family}{equation.20.562}{}}
\newlabel{iv:k58:eq:RG.4e@cref}{{[equation][562][20]20.562}{[1][1528][]1528}{}{}{}}
\newlabel{iv:k58:eq:closing-collar}{{20.563}{1529}{The shorter component-supported family}{equation.20.563}{}}
\newlabel{iv:k58:eq:closing-collar@cref}{{[equation][563][20]20.563}{[1][1529][]1529}{}{}{}}
\newlabel{iv:k58:eq:closing-cap-square}{{20.564}{1529}{The shorter component-supported family}{equation.20.564}{}}
\newlabel{iv:k58:eq:closing-cap-square@cref}{{[equation][564][20]20.564}{[1][1529][]1529}{}{}{}}
\newlabel{iv:k58:part:reflection}{{20.2}{1529}{The shorter component-supported family}{section*.1369}{}}
\newlabel{iv:k58:part:reflection@cref}{{[subsection][2][20]20.2}{[1][1529][]1529}{}{}{}}
\newlabel{iv:k58:eq:RG.5}{{20.565}{1529}{The shorter component-supported family}{equation.20.565}{}}
\newlabel{iv:k58:eq:RG.5@cref}{{[equation][565][20]20.565}{[1][1529][]1529}{}{}{}}
\newlabel{iv:k58:eq:RG.6}{{20.566}{1530}{The shorter component-supported family}{equation.20.566}{}}
\newlabel{iv:k58:eq:RG.6@cref}{{[equation][566][20]20.566}{[1][1530][]1530}{}{}{}}
\newlabel{iv:k58:part:cut-relation}{{20.2}{1531}{The shorter component-supported family}{section*.1370}{}}
\newlabel{iv:k58:part:cut-relation@cref}{{[subsection][2][20]20.2}{[1][1531][]1531}{}{}{}}
\newlabel{iv:k58:eq:RG.7}{{20.567}{1531}{The shorter component-supported family}{equation.20.567}{}}
\newlabel{iv:k58:eq:RG.7@cref}{{[equation][567][20]20.567}{[1][1531][]1531}{}{}{}}
\newlabel{iv:k58:eq:RG.8}{{20.568}{1531}{The shorter component-supported family}{equation.20.568}{}}
\newlabel{iv:k58:eq:RG.8@cref}{{[equation][568][20]20.568}{[1][1531][]1531}{}{}{}}
\newlabel{iv:k58:eq:selected-source}{{20.569}{1531}{The full source dictionary at the selected loop}{equation.20.569}{}}
\newlabel{iv:k58:eq:selected-source@cref}{{[equation][569][20]20.569}{[1][1531][]1531}{}{}{}}
\newlabel{iv:k58:eq:selected-scalar-square}{{20.570}{1533}{The scalar homotopy with its cap and inverse maps}{equation.20.570}{}}
\newlabel{iv:k58:eq:selected-scalar-square@cref}{{[equation][570][20]20.570}{[1][1533][]1533}{}{}{}}
\newlabel{iv:k58:eq:RG.9}{{20.571}{1534}{The scalar homotopy with its cap and inverse maps}{equation.20.571}{}}
\newlabel{iv:k58:eq:RG.9@cref}{{[equation][571][20]20.571}{[1][1534][]1534}{}{}{}}
\newlabel{iv:k58:part:independent-scalar}{{20.2}{1534}{The scalar homotopy with its cap and inverse maps}{section*.1373}{}}
\newlabel{iv:k58:part:independent-scalar@cref}{{[subsection][2][20]20.2}{[1][1534][]1534}{}{}{}}
\newlabel{iv:k58:eq:RG.10}{{20.572}{1534}{The scalar homotopy with its cap and inverse maps}{equation.20.572}{}}
\newlabel{iv:k58:eq:RG.10@cref}{{[equation][572][20]20.572}{[1][1534][]1534}{}{}{}}
\newlabel{iv:k58:eq:scalar-based-homotopy}{{20.573}{1534}{The scalar homotopy with its cap and inverse maps}{equation.20.573}{}}
\newlabel{iv:k58:eq:scalar-based-homotopy@cref}{{[equation][573][20]20.573}{[1][1534][]1534}{}{}{}}
\newlabel{iv:k58:eq:independent-suspension}{{20.574}{1534}{The scalar homotopy with its cap and inverse maps}{equation.20.574}{}}
\newlabel{iv:k58:eq:independent-suspension@cref}{{[equation][574][20]20.574}{[1][1534][]1534}{}{}{}}
\newlabel{iv:k58:eq:independent-root}{{20.575}{1535}{The scalar homotopy with its cap and inverse maps}{equation.20.575}{}}
\newlabel{iv:k58:eq:independent-root@cref}{{[equation][575][20]20.575}{[1][1534][]1535}{}{}{}}
\newlabel{iv:k58:eq:independent-annulus}{{20.576}{1535}{The scalar homotopy with its cap and inverse maps}{equation.20.576}{}}
\newlabel{iv:k58:eq:independent-annulus@cref}{{[equation][576][20]20.576}{[1][1535][]1535}{}{}{}}
\newlabel{iv:k58:eq:independent-closing}{{20.577}{1535}{The scalar homotopy with its cap and inverse maps}{equation.20.577}{}}
\newlabel{iv:k58:eq:independent-closing@cref}{{[equation][577][20]20.577}{[1][1535][]1535}{}{}{}}
\newlabel{iv:k58:eq:RG.11}{{20.578}{1536}{The scalar homotopy with its cap and inverse maps}{equation.20.578}{}}
\newlabel{iv:k58:eq:RG.11@cref}{{[equation][578][20]20.578}{[1][1536][]1536}{}{}{}}
\newlabel{iv:k58:eq:scalar-page-values}{{20.579}{1536}{The scalar homotopy with its cap and inverse maps}{equation.20.579}{}}
\newlabel{iv:k58:eq:scalar-page-values@cref}{{[equation][579][20]20.579}{[1][1536][]1536}{}{}{}}
\newlabel{iv:k58:part:infinity-comparison}{{20.2}{1537}{The scalar homotopy with its cap and inverse maps}{section*.1374}{}}
\newlabel{iv:k58:part:infinity-comparison@cref}{{[subsection][2][20]20.2}{[1][1537][]1537}{}{}{}}
\newlabel{iv:k58:eq:RG.12}{{20.580}{1537}{The scalar homotopy with its cap and inverse maps}{equation.20.580}{}}
\newlabel{iv:k58:eq:RG.12@cref}{{[equation][580][20]20.580}{[1][1537][]1537}{}{}{}}
\newlabel{iv:k58:eq:RG.13}{{20.581}{1537}{The scalar homotopy with its cap and inverse maps}{equation.20.581}{}}
\newlabel{iv:k58:eq:RG.13@cref}{{[equation][581][20]20.581}{[1][1537][]1537}{}{}{}}
\newlabel{iv:k58:eq:RG.14}{{20.582}{1538}{The scalar homotopy with its cap and inverse maps}{equation.20.582}{}}
\newlabel{iv:k58:eq:RG.14@cref}{{[equation][582][20]20.582}{[1][1538][]1538}{}{}{}}
\newlabel{iv:k58:eq:RG.15}{{20.583}{1538}{The scalar homotopy with its cap and inverse maps}{equation.20.583}{}}
\newlabel{iv:k58:eq:RG.15@cref}{{[equation][583][20]20.583}{[1][1538][]1538}{}{}{}}
\newlabel{iv:k58:eq:RG.16}{{20.584}{1538}{The scalar homotopy with its cap and inverse maps}{equation.20.584}{}}
\newlabel{iv:k58:eq:RG.16@cref}{{[equation][584][20]20.584}{[1][1538][]1538}{}{}{}}
\newlabel{iv:k58:eq:RG.17}{{20.585}{1539}{The scalar homotopy with its cap and inverse maps}{equation.20.585}{}}
\newlabel{iv:k58:eq:RG.17@cref}{{[equation][585][20]20.585}{[1][1539][]1539}{}{}{}}
\newlabel{iv:k58:eq:RG.18}{{20.586}{1540}{The scalar homotopy with its cap and inverse maps}{equation.20.586}{}}
\newlabel{iv:k58:eq:RG.18@cref}{{[equation][586][20]20.586}{[1][1540][]1540}{}{}{}}
\newlabel{iv:k58:eq:RG.19}{{20.587}{1541}{The scalar homotopy with its cap and inverse maps}{equation.20.587}{}}
\newlabel{iv:k58:eq:RG.19@cref}{{[equation][587][20]20.587}{[1][1541][]1541}{}{}{}}
\newlabel{iv:k58:eq:RG.20}{{20.588}{1541}{The scalar homotopy with its cap and inverse maps}{equation.20.588}{}}
\newlabel{iv:k58:eq:RG.20@cref}{{[equation][588][20]20.588}{[1][1541][]1541}{}{}{}}
\newlabel{iv:k58:part:annular-descent}{{20.2}{1541}{The scalar homotopy with its cap and inverse maps}{section*.1375}{}}
\newlabel{iv:k58:part:annular-descent@cref}{{[subsection][2][20]20.2}{[1][1541][]1541}{}{}{}}
\newlabel{iv:k58:eq:RG.21}{{20.589}{1544}{The ordinary and cap scalar squares}{equation.20.589}{}}
\newlabel{iv:k58:eq:RG.21@cref}{{[equation][589][20]20.589}{[1][1544][]1544}{}{}{}}
\newlabel{iv:k58:eq:annular-descent}{{20.590}{1545}{Descent of the local comparisons on the epsilon annulus}{equation.20.590}{}}
\newlabel{iv:k58:eq:annular-descent@cref}{{[equation][590][20]20.590}{[1][1545][]1545}{}{}{}}
\newlabel{iv:k58:eq:RG.22}{{20.591}{1545}{The return and the reflected description}{equation.20.591}{}}
\newlabel{iv:k58:eq:RG.22@cref}{{[equation][591][20]20.591}{[1][1545][]1545}{}{}{}}
\newlabel{iv:k58:part:paired-returns}{{20.2}{1546}{The return and the reflected description}{section*.1381}{}}
\newlabel{iv:k58:part:paired-returns@cref}{{[subsection][2][20]20.2}{[1][1546][]1546}{}{}{}}
\newlabel{iv:k58:eq:RG.23}{{20.592}{1546}{The fixed-scalar physical return}{equation.20.592}{}}
\newlabel{iv:k58:eq:RG.23@cref}{{[equation][592][20]20.592}{[1][1546][]1546}{}{}{}}
\newlabel{iv:k58:eq:RG.24}{{20.593}{1547}{The based scalar path and completed return}{equation.20.593}{}}
\newlabel{iv:k58:eq:RG.24@cref}{{[equation][593][20]20.593}{[1][1547][]1547}{}{}{}}
\newlabel{iv:k58:eq:RG.25}{{20.594}{1548}{The scalar input and the two source-zero objects}{equation.20.594}{}}
\newlabel{iv:k58:eq:RG.25@cref}{{[equation][594][20]20.594}{[1][1548][]1548}{}{}{}}
\newlabel{night:P3K.59}{{20.32}{1548}{Selected-cusp fan changes and physical returns}{theorem.20.32}{}}
\newlabel{night:P3K.59@cref}{{[theorem][32][20]20.32}{[1][1548][]1548}{}{}{}}
\newlabel{iv:correction:P3K.59}{{20.32}{1548}{Selected-cusp fan changes and physical returns}{theorem.20.32}{}}
\newlabel{iv:correction:P3K.59@cref}{{[theorem][32][20]20.32}{[1][1548][]1548}{}{}{}}
\newlabel{iv:k59:part:native-arrows}{{20.2}{1549}{The shorter component-supported family}{section*.1385}{}}
\newlabel{iv:k59:part:native-arrows@cref}{{[subsection][2][20]20.2}{[1][1549][]1549}{}{}{}}
\newlabel{iv:k59:eq:CF.1}{{20.595}{1549}{The shorter component-supported family}{equation.20.595}{}}
\newlabel{iv:k59:eq:CF.1@cref}{{[equation][595][20]20.595}{[1][1549][]1549}{}{}{}}
\newlabel{iv:k59:eq:CF.2}{{20.596}{1549}{The lattice and character maps}{equation.20.596}{}}
\newlabel{iv:k59:eq:CF.2@cref}{{[equation][596][20]20.596}{[1][1549][]1549}{}{}{}}
\newlabel{iv:k59:eq:CF.3}{{20.597}{1549}{The lattice and character maps}{equation.20.597}{}}
\newlabel{iv:k59:eq:CF.3@cref}{{[equation][597][20]20.597}{[1][1549][]1549}{}{}{}}
\newlabel{iv:k59:eq:CF.4}{{20.598}{1550}{The lattice and character maps}{equation.20.598}{}}
\newlabel{iv:k59:eq:CF.4@cref}{{[equation][598][20]20.598}{[1][1549][]1550}{}{}{}}
\newlabel{iv:k59:eq:CF.5}{{20.599}{1550}{Both native charts and their inverses}{equation.20.599}{}}
\newlabel{iv:k59:eq:CF.5@cref}{{[equation][599][20]20.599}{[1][1550][]1550}{}{}{}}
\newlabel{iv:k59:eq:CF.6}{{20.600}{1550}{Both native charts and their inverses}{equation.20.600}{}}
\newlabel{iv:k59:eq:CF.6@cref}{{[equation][600][20]20.600}{[1][1550][]1550}{}{}{}}
\newlabel{iv:k59:eq:CF.6a}{{20.601}{1550}{Both native charts and their inverses}{equation.20.601}{}}
\newlabel{iv:k59:eq:CF.6a@cref}{{[equation][601][20]20.601}{[1][1550][]1550}{}{}{}}
\newlabel{iv:k59:eq:CF.7}{{20.602}{1551}{The complete period coefficients}{equation.20.602}{}}
\newlabel{iv:k59:eq:CF.7@cref}{{[equation][602][20]20.602}{[1][1551][]1551}{}{}{}}
\newlabel{iv:k59:eq:CF.8}{{20.603}{1551}{The complete period coefficients}{equation.20.603}{}}
\newlabel{iv:k59:eq:CF.8@cref}{{[equation][603][20]20.603}{[1][1551][]1551}{}{}{}}
\newlabel{iv:k59:eq:second-vertex}{{20.604}{1551}{The complete period coefficients}{equation.20.604}{}}
\newlabel{iv:k59:eq:second-vertex@cref}{{[equation][604][20]20.604}{[1][1551][]1551}{}{}{}}
\newlabel{iv:k59:eq:source-conjugation}{{20.605}{1552}{Original source, line, cap and family maps}{equation.20.605}{}}
\newlabel{iv:k59:eq:source-conjugation@cref}{{[equation][605][20]20.605}{[1][1552][]1552}{}{}{}}
\newlabel{iv:k59:part:selected-update}{{20.2}{1553}{Original source, line, cap and family maps}{section*.1390}{}}
\newlabel{iv:k59:part:selected-update@cref}{{[subsection][2][20]20.2}{[1][1552][]1553}{}{}{}}
\newlabel{iv:k59:eq:ordinary-native}{{20.606}{1553}{The ordinary and native products}{equation.20.606}{}}
\newlabel{iv:k59:eq:ordinary-native@cref}{{[equation][606][20]20.606}{[1][1553][]1553}{}{}{}}
\newlabel{iv:k59:eq:full-reset}{{20.607}{1554}{The common exterior and its reset}{equation.20.607}{}}
\newlabel{iv:k59:eq:full-reset@cref}{{[equation][607][20]20.607}{[1][1554][]1554}{}{}{}}
\newlabel{iv:k59:eq:CF.9}{{20.608}{1555}{The common exterior and its reset}{equation.20.608}{}}
\newlabel{iv:k59:eq:CF.9@cref}{{[equation][608][20]20.608}{[1][1554][]1555}{}{}{}}
\newlabel{iv:k59:eq:selected-dictionary}{{20.609}{1555}{The selected variation and derivative}{equation.20.609}{}}
\newlabel{iv:k59:eq:selected-dictionary@cref}{{[equation][609][20]20.609}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:eq:CF.10}{{20.610}{1555}{The selected variation and derivative}{equation.20.610}{}}
\newlabel{iv:k59:eq:CF.10@cref}{{[equation][610][20]20.610}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:part:trace-system}{{20.2}{1555}{The target trace map and its inverse coordinates}{section*.1395}{}}
\newlabel{iv:k59:part:trace-system@cref}{{[subsection][2][20]20.2}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:eq:trace-map}{{20.611}{1555}{The target trace map and its inverse coordinates}{equation.20.611}{}}
\newlabel{iv:k59:eq:trace-map@cref}{{[equation][611][20]20.611}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:eq:CF.11}{{20.612}{1555}{The target trace map and its inverse coordinates}{equation.20.612}{}}
\newlabel{iv:k59:eq:CF.11@cref}{{[equation][612][20]20.612}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:eq:CF.12}{{20.613}{1555}{The target trace map and its inverse coordinates}{equation.20.613}{}}
\newlabel{iv:k59:eq:CF.12@cref}{{[equation][613][20]20.613}{[1][1555][]1555}{}{}{}}
\newlabel{iv:k59:eq:CF.13}{{20.614}{1556}{The target trace map and its inverse coordinates}{equation.20.614}{}}
\newlabel{iv:k59:eq:CF.13@cref}{{[equation][614][20]20.614}{[1][1556][]1556}{}{}{}}
\newlabel{iv:k59:part:staircase}{{20.2}{1556}{The target trace map and its inverse coordinates}{section*.1396}{}}
\newlabel{iv:k59:part:staircase@cref}{{[subsection][2][20]20.2}{[1][1556][]1556}{}{}{}}
\newlabel{iv:k59:eq:CF.14}{{20.615}{1556}{The target trace map and its inverse coordinates}{equation.20.615}{}}
\newlabel{iv:k59:eq:CF.14@cref}{{[equation][615][20]20.615}{[1][1556][]1556}{}{}{}}
\newlabel{iv:k59:eq:horizontal-units}{{20.616}{1556}{The target trace map and its inverse coordinates}{equation.20.616}{}}
\newlabel{iv:k59:eq:horizontal-units@cref}{{[equation][616][20]20.616}{[1][1556][]1556}{}{}{}}
\newlabel{iv:k59:eq:CF.15}{{20.617}{1557}{Induction with the selected trace coordinates}{equation.20.617}{}}
\newlabel{iv:k59:eq:CF.15@cref}{{[equation][617][20]20.617}{[1][1557][]1557}{}{}{}}
\newlabel{iv:k59:eq:CF.16}{{20.618}{1557}{Induction with the selected trace coordinates}{equation.20.618}{}}
\newlabel{iv:k59:eq:CF.16@cref}{{[equation][618][20]20.618}{[1][1557][]1557}{}{}{}}
\newlabel{iv:k59:eq:CF.17}{{20.619}{1557}{Induction with the selected trace coordinates}{equation.20.619}{}}
\newlabel{iv:k59:eq:CF.17@cref}{{[equation][619][20]20.619}{[1][1557][]1557}{}{}{}}
\newlabel{iv:k59:part:adjacent-family}{{20.2}{1558}{Induction with the selected trace coordinates}{section*.1399}{}}
\newlabel{iv:k59:part:adjacent-family@cref}{{[subsection][2][20]20.2}{[1][1558][]1558}{}{}{}}
\newlabel{iv:k59:eq:CF.18}{{20.620}{1558}{Induction with the selected trace coordinates}{equation.20.620}{}}
\newlabel{iv:k59:eq:CF.18@cref}{{[equation][620][20]20.620}{[1][1558][]1558}{}{}{}}
\newlabel{iv:k59:eq:adjacent-traces}{{20.621}{1559}{Induction with the selected trace coordinates}{equation.20.621}{}}
\newlabel{iv:k59:eq:adjacent-traces@cref}{{[equation][621][20]20.621}{[1][1558][]1559}{}{}{}}
\newlabel{iv:k59:eq:adjacent-invariants}{{20.622}{1559}{Induction with the selected trace coordinates}{equation.20.622}{}}
\newlabel{iv:k59:eq:adjacent-invariants@cref}{{[equation][622][20]20.622}{[1][1559][]1559}{}{}{}}
\newlabel{iv:k59:eq:CF.19}{{20.623}{1559}{Induction with the selected trace coordinates}{equation.20.623}{}}
\newlabel{iv:k59:eq:CF.19@cref}{{[equation][623][20]20.623}{[1][1559][]1559}{}{}{}}
\newlabel{night:P3K.60}{{20.33}{1560}{The source-zero pair and its order-two choice}{theorem.20.33}{}}
\newlabel{night:P3K.60@cref}{{[theorem][33][20]20.33}{[1][1560][]1560}{}{}{}}
\newlabel{iv:correction:P3K.60}{{20.33}{1560}{The source-zero pair and its order-two choice}{theorem.20.33}{}}
\newlabel{iv:correction:P3K.60@cref}{{[theorem][33][20]20.33}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:eq:source-data}{{20.624}{1560}{The source-zero pair and its order-two choice}{equation.20.624}{}}
\newlabel{iv:k60:eq:source-data@cref}{{[equation][624][20]20.624}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:eq:cap-data}{{20.625}{1560}{The source-zero pair and its order-two choice}{equation.20.625}{}}
\newlabel{iv:k60:eq:cap-data@cref}{{[equation][625][20]20.625}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:eq:single-native-pair}{{20.626}{1560}{The source-zero pair and its order-two choice}{equation.20.626}{}}
\newlabel{iv:k60:eq:single-native-pair@cref}{{[equation][626][20]20.626}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:eq:scalar-value}{{20.627}{1560}{The source-zero pair and its order-two choice}{equation.20.627}{}}
\newlabel{iv:k60:eq:scalar-value@cref}{{[equation][627][20]20.627}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:eq:paired-possibilities}{{20.628}{1560}{The source-zero pair and its order-two choice}{equation.20.628}{}}
\newlabel{iv:k60:eq:paired-possibilities@cref}{{[equation][628][20]20.628}{[1][1560][]1560}{}{}{}}
\newlabel{iv:k60:part:single-double-seam}{{20.2}{1561}{The shorter component-supported family}{section*.1401}{}}
\newlabel{iv:k60:part:single-double-seam@cref}{{[subsection][2][20]20.2}{[1][1561][]1561}{}{}{}}
\newlabel{iv:k60:eq:DZ.1}{{20.629}{1561}{The shorter component-supported family}{equation.20.629}{}}
\newlabel{iv:k60:eq:DZ.1@cref}{{[equation][629][20]20.629}{[1][1561][]1561}{}{}{}}
\newlabel{iv:k60:eq:DZ.2}{{20.630}{1561}{The shorter component-supported family}{equation.20.630}{}}
\newlabel{iv:k60:eq:DZ.2@cref}{{[equation][630][20]20.630}{[1][1561][]1561}{}{}{}}
\newlabel{iv:k60:eq:DZ.3}{{20.631}{1562}{The shorter component-supported family}{equation.20.631}{}}
\newlabel{iv:k60:eq:DZ.3@cref}{{[equation][631][20]20.631}{[1][1561][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.4}{{20.632}{1562}{The shorter component-supported family}{equation.20.632}{}}
\newlabel{iv:k60:eq:DZ.4@cref}{{[equation][632][20]20.632}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.5}{{20.633}{1562}{The shorter component-supported family}{equation.20.633}{}}
\newlabel{iv:k60:eq:DZ.5@cref}{{[equation][633][20]20.633}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.6}{{20.634}{1562}{The shorter component-supported family}{equation.20.634}{}}
\newlabel{iv:k60:eq:DZ.6@cref}{{[equation][634][20]20.634}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.7}{{20.635}{1562}{The shorter component-supported family}{equation.20.635}{}}
\newlabel{iv:k60:eq:DZ.7@cref}{{[equation][635][20]20.635}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.8}{{20.636}{1562}{The shorter component-supported family}{equation.20.636}{}}
\newlabel{iv:k60:eq:DZ.8@cref}{{[equation][636][20]20.636}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:edge-inverses}{{20.637}{1562}{The shorter component-supported family}{equation.20.637}{}}
\newlabel{iv:k60:eq:edge-inverses@cref}{{[equation][637][20]20.637}{[1][1562][]1562}{}{}{}}
\newlabel{iv:k60:eq:DZ.8a}{{20.638}{1563}{The shorter component-supported family}{equation.20.638}{}}
\newlabel{iv:k60:eq:DZ.8a@cref}{{[equation][638][20]20.638}{[1][1563][]1563}{}{}{}}
\newlabel{iv:k60:eq:DZ.9}{{20.639}{1563}{The shorter component-supported family}{equation.20.639}{}}
\newlabel{iv:k60:eq:DZ.9@cref}{{[equation][639][20]20.639}{[1][1563][]1563}{}{}{}}
\newlabel{iv:k60:eq:seam-horizontal}{{20.640}{1564}{The shorter component-supported family}{equation.20.640}{}}
\newlabel{iv:k60:eq:seam-horizontal@cref}{{[equation][640][20]20.640}{[1][1564][]1564}{}{}{}}
\newlabel{iv:k60:eq:relative-square}{{20.641}{1564}{The shorter component-supported family}{equation.20.641}{}}
\newlabel{iv:k60:eq:relative-square@cref}{{[equation][641][20]20.641}{[1][1564][]1564}{}{}{}}
\newlabel{iv:k60:part:doubled-product}{{20.2}{1564}{The shorter component-supported family}{section*.1402}{}}
\newlabel{iv:k60:part:doubled-product@cref}{{[subsection][2][20]20.2}{[1][1564][]1564}{}{}{}}
\newlabel{iv:k60:eq:ordinary-vertex}{{20.642}{1564}{The shorter component-supported family}{equation.20.642}{}}
\newlabel{iv:k60:eq:ordinary-vertex@cref}{{[equation][642][20]20.642}{[1][1564][]1564}{}{}{}}
\newlabel{iv:k60:eq:DZ.10}{{20.643}{1565}{The shorter component-supported family}{equation.20.643}{}}
\newlabel{iv:k60:eq:DZ.10@cref}{{[equation][643][20]20.643}{[1][1565][]1565}{}{}{}}
\newlabel{iv:k60:eq:DZ.11}{{20.644}{1565}{The shorter component-supported family}{equation.20.644}{}}
\newlabel{iv:k60:eq:DZ.11@cref}{{[equation][644][20]20.644}{[1][1565][]1565}{}{}{}}
\newlabel{iv:k60:eq:DZ.12}{{20.645}{1565}{The shorter component-supported family}{equation.20.645}{}}
\newlabel{iv:k60:eq:DZ.12@cref}{{[equation][645][20]20.645}{[1][1565][]1565}{}{}{}}
\newlabel{iv:k60:eq:DZ.13}{{20.646}{1566}{The shorter component-supported family}{equation.20.646}{}}
\newlabel{iv:k60:eq:DZ.13@cref}{{[equation][646][20]20.646}{[1][1565][]1566}{}{}{}}
\newlabel{iv:k60:eq:DZ.14}{{20.647}{1566}{The shorter component-supported family}{equation.20.647}{}}
\newlabel{iv:k60:eq:DZ.14@cref}{{[equation][647][20]20.647}{[1][1566][]1566}{}{}{}}
\newlabel{iv:k60:eq:ordinary-rescaling}{{20.648}{1566}{The shorter component-supported family}{equation.20.648}{}}
\newlabel{iv:k60:eq:ordinary-rescaling@cref}{{[equation][648][20]20.648}{[1][1566][]1566}{}{}{}}
\newlabel{iv:k60:eq:ordinary-full-product}{{20.649}{1566}{The shorter component-supported family}{equation.20.649}{}}
\newlabel{iv:k60:eq:ordinary-full-product@cref}{{[equation][649][20]20.649}{[1][1566][]1566}{}{}{}}
\newlabel{iv:k60:part:diagonal-traces}{{20.2}{1567}{Circle traces in the doubled product}{section*.1404}{}}
\newlabel{iv:k60:part:diagonal-traces@cref}{{[subsection][2][20]20.2}{[1][1567][]1567}{}{}{}}
\newlabel{iv:k60:eq:DZ.15}{{20.650}{1567}{Circle traces in the doubled product}{equation.20.650}{}}
\newlabel{iv:k60:eq:DZ.15@cref}{{[equation][650][20]20.650}{[1][1567][]1567}{}{}{}}
\newlabel{iv:k60:eq:trace-full-action}{{20.651}{1567}{Circle traces in the doubled product}{equation.20.651}{}}
\newlabel{iv:k60:eq:trace-full-action@cref}{{[equation][651][20]20.651}{[1][1567][]1567}{}{}{}}
\newlabel{iv:k60:eq:DZ.16}{{20.652}{1568}{Circle traces in the doubled product}{equation.20.652}{}}
\newlabel{iv:k60:eq:DZ.16@cref}{{[equation][652][20]20.652}{[1][1568][]1568}{}{}{}}
\newlabel{iv:k60:eq:DZ.17}{{20.653}{1568}{Circle traces in the doubled product}{equation.20.653}{}}
\newlabel{iv:k60:eq:DZ.17@cref}{{[equation][653][20]20.653}{[1][1568][]1568}{}{}{}}
\newlabel{iv:k60:eq:DZ.18}{{20.654}{1568}{Circle traces in the doubled product}{equation.20.654}{}}
\newlabel{iv:k60:eq:DZ.18@cref}{{[equation][654][20]20.654}{[1][1568][]1568}{}{}{}}
\newlabel{iv:k60:eq:DZ.19}{{20.655}{1568}{Integral prisms and the product frame}{equation.20.655}{}}
\newlabel{iv:k60:eq:DZ.19@cref}{{[equation][655][20]20.655}{[1][1568][]1568}{}{}{}}
\newlabel{iv:k60:eq:DZ.20}{{20.656}{1568}{Integral prisms and the product frame}{equation.20.656}{}}
\newlabel{iv:k60:eq:DZ.20@cref}{{[equation][656][20]20.656}{[1][1568][]1568}{}{}{}}
\newlabel{iv:k60:eq:DZ.21}{{20.657}{1569}{Integral prisms and the product frame}{equation.20.657}{}}
\newlabel{iv:k60:eq:DZ.21@cref}{{[equation][657][20]20.657}{[1][1568][]1569}{}{}{}}
\newlabel{iv:k60:eq:DZ.22}{{20.658}{1569}{Integral prisms and the product frame}{equation.20.658}{}}
\newlabel{iv:k60:eq:DZ.22@cref}{{[equation][658][20]20.658}{[1][1569][]1569}{}{}{}}
\newlabel{iv:k60:part:native-square}{{20.2}{1569}{The native boundary and the inverse cylinder}{section*.1407}{}}
\newlabel{iv:k60:part:native-square@cref}{{[subsection][2][20]20.2}{[1][1569][]1569}{}{}{}}
\newlabel{iv:k60:eq:DZ.23}{{20.659}{1569}{The native boundary and the inverse cylinder}{equation.20.659}{}}
\newlabel{iv:k60:eq:DZ.23@cref}{{[equation][659][20]20.659}{[1][1569][]1569}{}{}{}}
\newlabel{iv:k60:eq:DZ.24}{{20.660}{1570}{The native boundary and the inverse cylinder}{equation.20.660}{}}
\newlabel{iv:k60:eq:DZ.24@cref}{{[equation][660][20]20.660}{[1][1570][]1570}{}{}{}}
\newlabel{iv:k60:eq:DZ.25}{{20.661}{1570}{The full Cox arrows and the single return}{equation.20.661}{}}
\newlabel{iv:k60:eq:DZ.25@cref}{{[equation][661][20]20.661}{[1][1570][]1570}{}{}{}}
\newlabel{iv:k60:eq:DZ.26}{{20.662}{1571}{The full Cox arrows and the single return}{equation.20.662}{}}
\newlabel{iv:k60:eq:DZ.26@cref}{{[equation][662][20]20.662}{[1][1571][]1571}{}{}{}}
\newlabel{iv:k60:eq:DZ.27}{{20.663}{1572}{The full Cox arrows and the single return}{equation.20.663}{}}
\newlabel{iv:k60:eq:DZ.27@cref}{{[equation][663][20]20.663}{[1][1572][]1572}{}{}{}}
\newlabel{iv:k60:part:paired-returns}{{20.2}{1572}{The ordered source-zero returns}{section*.1410}{}}
\newlabel{iv:k60:part:paired-returns@cref}{{[subsection][2][20]20.2}{[1][1572][]1572}{}{}{}}
\newlabel{iv:k60:eq:returns-parameter}{{20.664}{1572}{The ordered source-zero returns}{equation.20.664}{}}
\newlabel{iv:k60:eq:returns-parameter@cref}{{[equation][664][20]20.664}{[1][1572][]1572}{}{}{}}
\newlabel{iv:k60:eq:returns-reflection}{{20.665}{1572}{The ordered source-zero returns}{equation.20.665}{}}
\newlabel{iv:k60:eq:returns-reflection@cref}{{[equation][665][20]20.665}{[1][1572][]1572}{}{}{}}
\newlabel{iv:k60:eq:paired-sum}{{20.666}{1573}{The ordered source-zero returns}{equation.20.666}{}}
\newlabel{iv:k60:eq:paired-sum@cref}{{[equation][666][20]20.666}{[1][1573][]1573}{}{}{}}
\newlabel{iv:k60:eq:DZ.28}{{20.667}{1573}{The ordered source-zero returns}{equation.20.667}{}}
\newlabel{iv:k60:eq:DZ.28@cref}{{[equation][667][20]20.667}{[1][1573][]1573}{}{}{}}
\newlabel{iv:sec:k109}{{21.1}{1574}{Holomorphic automorphisms of the generic marked E6 threefold}{subsection.21.1}{}}
\newlabel{iv:sec:k109@cref}{{[subsection][1][21]21.1}{[1][1573][]1574}{}{}{}}
\newlabel{night:P3K.109}{{21.1}{1574}{Holomorphic automorphisms at a generic source parameter}{theorem.21.1}{}}
\newlabel{night:P3K.109@cref}{{[theorem][1][21]21.1}{[1][1573][]1574}{}{}{}}
\newlabel{iv:endpoint:part:source}{{{1}}{1574}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1339}{}}
\newlabel{iv:endpoint:part:source@cref}{{[enumi][1][]{1}}{[1][1574][]1574}{}{}{}}
\newlabel{iv:endpoint:eq:EF-1}{{21.1}{1574}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.1}{}}
\newlabel{iv:endpoint:eq:EF-1@cref}{{[equation][1][21]21.1}{[1][1574][]1574}{}{}{}}
\newlabel{iv:endpoint:eq:EF-2}{{21.2}{1574}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.2}{}}
\newlabel{iv:endpoint:eq:EF-2@cref}{{[equation][2][21]21.2}{[1][1574][]1574}{}{}{}}
\newlabel{iv:endpoint:eq:EF-3}{{21.3}{1574}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.3}{}}
\newlabel{iv:endpoint:eq:EF-3@cref}{{[equation][3][21]21.3}{[1][1574][]1574}{}{}{}}
\newlabel{iv:endpoint:eq:EF-4}{{21.4}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.4}{}}
\newlabel{iv:endpoint:eq:EF-4@cref}{{[equation][4][21]21.4}{[1][1574][]1575}{}{}{}}
\newlabel{iv:endpoint:eq:marked-cover}{{21.5}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.5}{}}
\newlabel{iv:endpoint:eq:marked-cover@cref}{{[equation][5][21]21.5}{[1][1575][]1575}{}{}{}}
\newlabel{iv:endpoint:eq:EF-5}{{21.6}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.6}{}}
\newlabel{iv:endpoint:eq:EF-5@cref}{{[equation][6][21]21.6}{[1][1575][]1575}{}{}{}}
\newlabel{iv:endpoint:eq:EF-6}{{21.7}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.7}{}}
\newlabel{iv:endpoint:eq:EF-6@cref}{{[equation][7][21]21.7}{[1][1575][]1575}{}{}{}}
\newlabel{iv:endpoint:part:base}{{{2}}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1340}{}}
\newlabel{iv:endpoint:part:base@cref}{{[enumi][2][]{2}}{[1][1575][]1575}{}{}{}}
\newlabel{iv:endpoint:eq:EF-7}{{21.8}{1575}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.8}{}}
\newlabel{iv:endpoint:eq:EF-7@cref}{{[equation][8][21]21.8}{[1][1575][]1575}{}{}{}}
\newlabel{iv:endpoint:eq:field-pullback}{{21.9}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.9}{}}
\newlabel{iv:endpoint:eq:field-pullback@cref}{{[equation][9][21]21.9}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:eq:EF-8}{{21.10}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.10}{}}
\newlabel{iv:endpoint:eq:EF-8@cref}{{[equation][10][21]21.10}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:eq:EF-9}{{21.11}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.11}{}}
\newlabel{iv:endpoint:eq:EF-9@cref}{{[equation][11][21]21.11}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:part:periods}{{{3}}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1341}{}}
\newlabel{iv:endpoint:part:periods@cref}{{[enumi][3][]{3}}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:eq:EF-10}{{21.12}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.12}{}}
\newlabel{iv:endpoint:eq:EF-10@cref}{{[equation][12][21]21.12}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:eq:EF-11}{{21.13}{1576}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.13}{}}
\newlabel{iv:endpoint:eq:EF-11@cref}{{[equation][13][21]21.13}{[1][1576][]1576}{}{}{}}
\newlabel{iv:endpoint:eq:EF-12}{{21.14}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.14}{}}
\newlabel{iv:endpoint:eq:EF-12@cref}{{[equation][14][21]21.14}{[1][1576][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-13}{{21.15}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.15}{}}
\newlabel{iv:endpoint:eq:EF-13@cref}{{[equation][15][21]21.15}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-14}{{21.16}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.16}{}}
\newlabel{iv:endpoint:eq:EF-14@cref}{{[equation][16][21]21.16}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-15}{{21.17}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.17}{}}
\newlabel{iv:endpoint:eq:EF-15@cref}{{[equation][17][21]21.17}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-16}{{21.18}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.18}{}}
\newlabel{iv:endpoint:eq:EF-16@cref}{{[equation][18][21]21.18}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-17}{{21.19}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.19}{}}
\newlabel{iv:endpoint:eq:EF-17@cref}{{[equation][19][21]21.19}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-18}{{21.20}{1577}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.20}{}}
\newlabel{iv:endpoint:eq:EF-18@cref}{{[equation][20][21]21.20}{[1][1577][]1577}{}{}{}}
\newlabel{iv:endpoint:eq:EF-19}{{21.21}{1578}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.21}{}}
\newlabel{iv:endpoint:eq:EF-19@cref}{{[equation][21][21]21.21}{[1][1577][]1578}{}{}{}}
\newlabel{iv:endpoint:part:centralizer}{{{4}}{1578}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1342}{}}
\newlabel{iv:endpoint:part:centralizer@cref}{{[enumi][4][]{4}}{[1][1578][]1578}{}{}{}}
\newlabel{iv:endpoint:eq:EF-20}{{21.22}{1578}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.22}{}}
\newlabel{iv:endpoint:eq:EF-20@cref}{{[equation][22][21]21.22}{[1][1578][]1578}{}{}{}}
\newlabel{iv:endpoint:eq:EF-21}{{21.23}{1578}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.23}{}}
\newlabel{iv:endpoint:eq:EF-21@cref}{{[equation][23][21]21.23}{[1][1578][]1578}{}{}{}}
\newlabel{iv:endpoint:eq:EF-22}{{21.24}{1579}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.24}{}}
\newlabel{iv:endpoint:eq:EF-22@cref}{{[equation][24][21]21.24}{[1][1579][]1579}{}{}{}}
\newlabel{iv:endpoint:eq:EF-23}{{21.25}{1579}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.25}{}}
\newlabel{iv:endpoint:eq:EF-23@cref}{{[equation][25][21]21.25}{[1][1579][]1579}{}{}{}}
\newlabel{iv:endpoint:part:fixed}{{{5}}{1579}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1343}{}}
\newlabel{iv:endpoint:part:fixed@cref}{{[enumi][5][]{5}}{[1][1579][]1579}{}{}{}}
\newlabel{iv:endpoint:part:scalar}{{{6}}{1579}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1344}{}}
\newlabel{iv:endpoint:part:scalar@cref}{{[enumi][6][]{6}}{[1][1579][]1579}{}{}{}}
\newlabel{iv:endpoint:eq:EF-24}{{21.26}{1580}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.26}{}}
\newlabel{iv:endpoint:eq:EF-24@cref}{{[equation][26][21]21.26}{[1][1580][]1580}{}{}{}}
\newlabel{iv:endpoint:eq:EF-25}{{21.27}{1580}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.27}{}}
\newlabel{iv:endpoint:eq:EF-25@cref}{{[equation][27][21]21.27}{[1][1580][]1580}{}{}{}}
\newlabel{iv:endpoint:eq:EF-26}{{21.28}{1580}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.28}{}}
\newlabel{iv:endpoint:eq:EF-26@cref}{{[equation][28][21]21.28}{[1][1580][]1580}{}{}{}}
\newlabel{iv:endpoint:eq:EF-26a}{{21.29}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.29}{}}
\newlabel{iv:endpoint:eq:EF-26a@cref}{{[equation][29][21]21.29}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:source-Gram}{{21.30}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.30}{}}
\newlabel{iv:endpoint:eq:source-Gram@cref}{{[equation][30][21]21.30}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:integral-basis}{{21.31}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.31}{}}
\newlabel{iv:endpoint:eq:integral-basis@cref}{{[equation][31][21]21.31}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:EF-27}{{21.32}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.32}{}}
\newlabel{iv:endpoint:eq:EF-27@cref}{{[equation][32][21]21.32}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:EF-28}{{21.33}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.33}{}}
\newlabel{iv:endpoint:eq:EF-28@cref}{{[equation][33][21]21.33}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:EF-29}{{21.34}{1581}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.34}{}}
\newlabel{iv:endpoint:eq:EF-29@cref}{{[equation][34][21]21.34}{[1][1581][]1581}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30}{{21.35}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.35}{}}
\newlabel{iv:endpoint:eq:EF-30@cref}{{[equation][35][21]21.35}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30a}{{21.36}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.36}{}}
\newlabel{iv:endpoint:eq:EF-30a@cref}{{[equation][36][21]21.36}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30b}{{21.37}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.37}{}}
\newlabel{iv:endpoint:eq:EF-30b@cref}{{[equation][37][21]21.37}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30c}{{21.38}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.38}{}}
\newlabel{iv:endpoint:eq:EF-30c@cref}{{[equation][38][21]21.38}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30e}{{21.39}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.39}{}}
\newlabel{iv:endpoint:eq:EF-30e@cref}{{[equation][39][21]21.39}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30f}{{21.40}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.40}{}}
\newlabel{iv:endpoint:eq:EF-30f@cref}{{[equation][40][21]21.40}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30g}{{21.41}{1582}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.41}{}}
\newlabel{iv:endpoint:eq:EF-30g@cref}{{[equation][41][21]21.41}{[1][1582][]1582}{}{}{}}
\newlabel{iv:endpoint:eq:EF-30d}{{21.42}{1583}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.42}{}}
\newlabel{iv:endpoint:eq:EF-30d@cref}{{[equation][42][21]21.42}{[1][1583][]1583}{}{}{}}
\newlabel{iv:endpoint:eq:EF-31}{{21.43}{1583}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.43}{}}
\newlabel{iv:endpoint:eq:EF-31@cref}{{[equation][43][21]21.43}{[1][1583][]1583}{}{}{}}
\newlabel{iv:endpoint:part:cap}{{{7}}{1583}{Holomorphic automorphisms of the generic marked E6 threefold}{Item.1345}{}}
\newlabel{iv:endpoint:part:cap@cref}{{[enumi][7][]{7}}{[1][1583][]1583}{}{}{}}
\newlabel{iv:endpoint:eq:EF-32}{{21.44}{1583}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.44}{}}
\newlabel{iv:endpoint:eq:EF-32@cref}{{[equation][44][21]21.44}{[1][1583][]1583}{}{}{}}
\newlabel{iv:endpoint:eq:EF-33}{{21.45}{1583}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.45}{}}
\newlabel{iv:endpoint:eq:EF-33@cref}{{[equation][45][21]21.45}{[1][1583][]1583}{}{}{}}
\newlabel{iv:endpoint:eq:EF-34}{{21.46}{1584}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.46}{}}
\newlabel{iv:endpoint:eq:EF-34@cref}{{[equation][46][21]21.46}{[1][1584][]1584}{}{}{}}
\newlabel{iv:endpoint:eq:EF-35}{{21.47}{1584}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.47}{}}
\newlabel{iv:endpoint:eq:EF-35@cref}{{[equation][47][21]21.47}{[1][1584][]1584}{}{}{}}
\newlabel{iv:endpoint:eq:EF-36}{{21.48}{1584}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.48}{}}
\newlabel{iv:endpoint:eq:EF-36@cref}{{[equation][48][21]21.48}{[1][1584][]1584}{}{}{}}
\newlabel{iv:endpoint:eq:EF-37}{{21.49}{1584}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.49}{}}
\newlabel{iv:endpoint:eq:EF-37@cref}{{[equation][49][21]21.49}{[1][1584][]1584}{}{}{}}
\newlabel{iv:endpoint:eq:EF-38}{{21.50}{1584}{Holomorphic automorphisms of the generic marked E6 threefold}{equation.21.50}{}}
\newlabel{iv:endpoint:eq:EF-38@cref}{{[equation][50][21]21.50}{[1][1584][]1584}{}{}{}}
\newlabel{iv:sec:k110}{{21.2}{1585}{All holomorphic scalar endpoints on the generic fixed E6 source}{subsection.21.2}{}}
\newlabel{iv:sec:k110@cref}{{[subsection][2][21]21.2}{[1][1584][]1585}{}{}{}}
\newlabel{night:P3K.110}{{21.2}{1585}{Holomorphic scalar endpoints on the generic marked source}{theorem.21.2}{}}
\newlabel{night:P3K.110@cref}{{[theorem][2][21]21.2}{[1][1584][]1585}{}{}{}}
\newlabel{iv:k110:part:reference}{{21.2}{1586}{The scalar family and its full annular reference}{section*.1412}{}}
\newlabel{iv:k110:part:reference@cref}{{[subsection][2][21]21.2}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.1}{{21.51}{1586}{The scalar family and its full annular reference}{equation.21.51}{}}
\newlabel{iv:k110:eq:SEF.1@cref}{{[equation][51][21]21.51}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.2}{{21.52}{1586}{The scalar family and its full annular reference}{equation.21.52}{}}
\newlabel{iv:k110:eq:SEF.2@cref}{{[equation][52][21]21.52}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.3}{{21.53}{1586}{The scalar family and its full annular reference}{equation.21.53}{}}
\newlabel{iv:k110:eq:SEF.3@cref}{{[equation][53][21]21.53}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.4}{{21.54}{1586}{The scalar family and its full annular reference}{equation.21.54}{}}
\newlabel{iv:k110:eq:SEF.4@cref}{{[equation][54][21]21.54}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.5}{{21.55}{1586}{The scalar family and its full annular reference}{equation.21.55}{}}
\newlabel{iv:k110:eq:SEF.5@cref}{{[equation][55][21]21.55}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:part:finite}{{21.2}{1586}{The finite-source map \(S=tU_G\)}{section*.1414}{}}
\newlabel{iv:k110:part:finite@cref}{{[subsection][2][21]21.2}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.6}{{21.56}{1586}{The finite-source map \(S=tU_G\)}{equation.21.56}{}}
\newlabel{iv:k110:eq:SEF.6@cref}{{[equation][56][21]21.56}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.7}{{21.57}{1586}{The finite-source map \(S=tU_G\)}{equation.21.57}{}}
\newlabel{iv:k110:eq:SEF.7@cref}{{[equation][57][21]21.57}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.8}{{21.58}{1586}{The finite-source map \(S=tU_G\)}{equation.21.58}{}}
\newlabel{iv:k110:eq:SEF.8@cref}{{[equation][58][21]21.58}{[1][1586][]1586}{}{}{}}
\newlabel{iv:k110:eq:SEF.9}{{21.59}{1587}{The finite-source map \(S=tU_G\)}{equation.21.59}{}}
\newlabel{iv:k110:eq:SEF.9@cref}{{[equation][59][21]21.59}{[1][1586][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.10}{{21.60}{1587}{The finite-source map \(S=tU_G\)}{equation.21.60}{}}
\newlabel{iv:k110:eq:SEF.10@cref}{{[equation][60][21]21.60}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.11}{{21.61}{1587}{The finite-source map \(S=tU_G\)}{equation.21.61}{}}
\newlabel{iv:k110:eq:SEF.11@cref}{{[equation][61][21]21.61}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:part:root}{{21.2}{1587}{The good-root Cartier map and its finite square}{section*.1416}{}}
\newlabel{iv:k110:part:root@cref}{{[subsection][2][21]21.2}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.12}{{21.62}{1587}{The good-root Cartier map and its finite square}{equation.21.62}{}}
\newlabel{iv:k110:eq:SEF.12@cref}{{[equation][62][21]21.62}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.13}{{21.63}{1587}{The good-root Cartier map and its finite square}{equation.21.63}{}}
\newlabel{iv:k110:eq:SEF.13@cref}{{[equation][63][21]21.63}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.14}{{21.64}{1587}{The good-root Cartier map and its finite square}{equation.21.64}{}}
\newlabel{iv:k110:eq:SEF.14@cref}{{[equation][64][21]21.64}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:root-line-inverse}{{21.65}{1587}{The good-root Cartier map and its finite square}{equation.21.65}{}}
\newlabel{iv:k110:eq:root-line-inverse@cref}{{[equation][65][21]21.65}{[1][1587][]1587}{}{}{}}
\newlabel{iv:k110:eq:SEF.15}{{21.66}{1588}{The good-root Cartier map and its finite square}{equation.21.66}{}}
\newlabel{iv:k110:eq:SEF.15@cref}{{[equation][66][21]21.66}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:SEF.16}{{21.67}{1588}{The good-root Cartier map and its finite square}{equation.21.67}{}}
\newlabel{iv:k110:eq:SEF.16@cref}{{[equation][67][21]21.67}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:part:endpoint}{{21.2}{1588}{The primitive endpoint and its threefold norm}{section*.1418}{}}
\newlabel{iv:k110:part:endpoint@cref}{{[subsection][2][21]21.2}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:SEF.17}{{21.68}{1588}{The primitive endpoint and its threefold norm}{equation.21.68}{}}
\newlabel{iv:k110:eq:SEF.17@cref}{{[equation][68][21]21.68}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:SEF.18}{{21.69}{1588}{The primitive endpoint and its threefold norm}{equation.21.69}{}}
\newlabel{iv:k110:eq:SEF.18@cref}{{[equation][69][21]21.69}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:SEF.19}{{21.70}{1588}{The primitive endpoint and its threefold norm}{equation.21.70}{}}
\newlabel{iv:k110:eq:SEF.19@cref}{{[equation][70][21]21.70}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:SEF.20}{{21.71}{1588}{The primitive endpoint and its threefold norm}{equation.21.71}{}}
\newlabel{iv:k110:eq:SEF.20@cref}{{[equation][71][21]21.71}{[1][1588][]1588}{}{}{}}
\newlabel{iv:k110:eq:endpoint-quotients}{{21.72}{1589}{The primitive endpoint and its threefold norm}{equation.21.72}{}}
\newlabel{iv:k110:eq:endpoint-quotients@cref}{{[equation][72][21]21.72}{[1][1588][]1589}{}{}{}}
\newlabel{iv:k110:eq:projected-endpoint-norm}{{21.73}{1589}{The primitive endpoint and its threefold norm}{equation.21.73}{}}
\newlabel{iv:k110:eq:projected-endpoint-norm@cref}{{[equation][73][21]21.73}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:part:winding}{{21.2}{1589}{Scalar equality and the winding restrictions}{section*.1420}{}}
\newlabel{iv:k110:part:winding@cref}{{[subsection][2][21]21.2}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:eq:SEF.21}{{21.74}{1589}{Scalar equality and the winding restrictions}{equation.21.74}{}}
\newlabel{iv:k110:eq:SEF.21@cref}{{[equation][74][21]21.74}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:eq:reduced-source-lift}{{21.75}{1589}{Scalar equality and the winding restrictions}{equation.21.75}{}}
\newlabel{iv:k110:eq:reduced-source-lift@cref}{{[equation][75][21]21.75}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:eq:SEF.22}{{21.76}{1589}{Scalar equality and the winding restrictions}{equation.21.76}{}}
\newlabel{iv:k110:eq:SEF.22@cref}{{[equation][76][21]21.76}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:eq:SEF.23}{{21.77}{1589}{Scalar equality and the winding restrictions}{equation.21.77}{}}
\newlabel{iv:k110:eq:SEF.23@cref}{{[equation][77][21]21.77}{[1][1589][]1589}{}{}{}}
\newlabel{iv:k110:part:selected-inverse}{{21.2}{1590}{Inversion on the selected fan}{section*.1422}{}}
\newlabel{iv:k110:part:selected-inverse@cref}{{[subsection][2][21]21.2}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.1}{{21.78}{1590}{Inversion on the selected fan}{equation.21.78}{}}
\newlabel{iv:k110:eq:NE.1@cref}{{[equation][78][21]21.78}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.2}{{21.79}{1590}{Inversion on the selected fan}{equation.21.79}{}}
\newlabel{iv:k110:eq:NE.2@cref}{{[equation][79][21]21.79}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.3}{{21.80}{1590}{Inversion on the selected fan}{equation.21.80}{}}
\newlabel{iv:k110:eq:NE.3@cref}{{[equation][80][21]21.80}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.4}{{21.81}{1590}{Inversion on the selected fan}{equation.21.81}{}}
\newlabel{iv:k110:eq:NE.4@cref}{{[equation][81][21]21.81}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:part:ordinary-lift}{{21.2}{1590}{The single-valued lift over the ordinary source}{section*.1424}{}}
\newlabel{iv:k110:part:ordinary-lift@cref}{{[subsection][2][21]21.2}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.5}{{21.82}{1590}{The single-valued lift over the ordinary source}{equation.21.82}{}}
\newlabel{iv:k110:eq:NE.5@cref}{{[equation][82][21]21.82}{[1][1590][]1590}{}{}{}}
\newlabel{iv:k110:eq:NE.6}{{21.83}{1591}{The single-valued lift over the ordinary source}{equation.21.83}{}}
\newlabel{iv:k110:eq:NE.6@cref}{{[equation][83][21]21.83}{[1][1591][]1591}{}{}{}}
\newlabel{iv:k110:part:annular}{{21.2}{1591}{The root lift and the full annular obstruction}{section*.1426}{}}
\newlabel{iv:k110:part:annular@cref}{{[subsection][2][21]21.2}{[1][1591][]1591}{}{}{}}
\newlabel{iv:k110:eq:root-pullback}{{21.84}{1591}{The root lift and the full annular obstruction}{equation.21.84}{}}
\newlabel{iv:k110:eq:root-pullback@cref}{{[equation][84][21]21.84}{[1][1591][]1591}{}{}{}}
\newlabel{iv:k110:eq:SEF.24}{{21.85}{1591}{The root lift and the full annular obstruction}{equation.21.85}{}}
\newlabel{iv:k110:eq:SEF.24@cref}{{[equation][85][21]21.85}{[1][1591][]1591}{}{}{}}
\newlabel{iv:k110:eq:SEF.25}{{21.86}{1591}{The root lift and the full annular obstruction}{equation.21.86}{}}
\newlabel{iv:k110:eq:SEF.25@cref}{{[equation][86][21]21.86}{[1][1591][]1591}{}{}{}}
\newlabel{iv:k110:eq:NE.7}{{21.87}{1592}{The root lift and the full annular obstruction}{equation.21.87}{}}
\newlabel{iv:k110:eq:NE.7@cref}{{[equation][87][21]21.87}{[1][1592][]1592}{}{}{}}
\newlabel{iv:k110:eq:NE.8}{{21.88}{1592}{The root lift and the full annular obstruction}{equation.21.88}{}}
\newlabel{iv:k110:eq:NE.8@cref}{{[equation][88][21]21.88}{[1][1592][]1592}{}{}{}}
\newlabel{iv:k110:eq:NE.9}{{21.89}{1592}{The root lift and the full annular obstruction}{equation.21.89}{}}
\newlabel{iv:k110:eq:NE.9@cref}{{[equation][89][21]21.89}{[1][1592][]1592}{}{}{}}
\newlabel{iv:k110:eq:NE.10}{{21.90}{1592}{The root lift and the full annular obstruction}{equation.21.90}{}}
\newlabel{iv:k110:eq:NE.10@cref}{{[equation][90][21]21.90}{[1][1592][]1592}{}{}{}}
\newlabel{iv:k110:part:classification}{{21.2}{1592}{The complete winding classification}{section*.1428}{}}
\newlabel{iv:k110:part:classification@cref}{{[subsection][2][21]21.2}{[1][1592][]1592}{}{}{}}
\newlabel{iv:k110:eq:NE.11}{{21.91}{1592}{The complete winding classification}{equation.21.91}{}}
\newlabel{iv:k110:eq:NE.11@cref}{{[equation][91][21]21.91}{[1][1592][]1592}{}{}{}}
\newlabel{night:P3K.113}{{21.3}{1593}{Elliptic quotients and scalar endpoints}{theorem.21.3}{}}
\newlabel{night:P3K.113@cref}{{[theorem][3][21]21.3}{[1][1592][]1593}{}{}{}}
\newlabel{iv:k113:eq:EB.1}{{21.92}{1593}{Elliptic quotients and scalar endpoints}{equation.21.92}{}}
\newlabel{iv:k113:eq:EB.1@cref}{{[equation][92][21]21.92}{[1][1592][]1593}{}{}{}}
\newlabel{iv:k113:eq:EBR.1}{{21.92}{1593}{Elliptic quotients and scalar endpoints}{equation.21.92}{}}
\newlabel{iv:k113:eq:EBR.1@cref}{{[equation][92][21]21.92}{[1][1592][]1593}{}{}{}}
\newlabel{iv:k113:eq:EBP.1}{{21.92}{1593}{Elliptic quotients and scalar endpoints}{equation.21.92}{}}
\newlabel{iv:k113:eq:EBP.1@cref}{{[equation][92][21]21.92}{[1][1592][]1593}{}{}{}}
\newlabel{iv:k113:eq:source}{{21.92}{1593}{Elliptic quotients and scalar endpoints}{equation.21.92}{}}
\newlabel{iv:k113:eq:source@cref}{{[equation][92][21]21.92}{[1][1592][]1593}{}{}{}}
\newlabel{iv:k113:part:source}{{{1}}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1346}{}}
\newlabel{iv:k113:part:source@cref}{{[enumi][1][]{1}}{[1][1593][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBR.2}{{21.93}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.93}{}}
\newlabel{iv:k113:eq:EBR.2@cref}{{[equation][93][21]21.93}{[1][1593][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBR.3}{{21.93}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.93}{}}
\newlabel{iv:k113:eq:EBR.3@cref}{{[equation][93][21]21.93}{[1][1593][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBP.2}{{21.93}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.93}{}}
\newlabel{iv:k113:eq:EBP.2@cref}{{[equation][93][21]21.93}{[1][1593][]1594}{}{}{}}
\newlabel{iv:k113:eq:marked-cover}{{21.93}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.93}{}}
\newlabel{iv:k113:eq:marked-cover@cref}{{[equation][93][21]21.93}{[1][1593][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBP.3}{{21.94}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.94}{}}
\newlabel{iv:k113:eq:EBP.3@cref}{{[equation][94][21]21.94}{[1][1594][]1594}{}{}{}}
\newlabel{iv:k113:eq:excluded-product}{{21.94}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.94}{}}
\newlabel{iv:k113:eq:excluded-product@cref}{{[equation][94][21]21.94}{[1][1594][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBR.4}{{21.95}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.95}{}}
\newlabel{iv:k113:eq:EBR.4@cref}{{[equation][95][21]21.95}{[1][1594][]1594}{}{}{}}
\newlabel{iv:k113:eq:EBP.4}{{21.95}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.95}{}}
\newlabel{iv:k113:eq:EBP.4@cref}{{[equation][95][21]21.95}{[1][1594][]1594}{}{}{}}
\newlabel{iv:k113:eq:cubic-root}{{21.95}{1594}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.95}{}}
\newlabel{iv:k113:eq:cubic-root@cref}{{[equation][95][21]21.95}{[1][1594][]1594}{}{}{}}
\newlabel{iv:k113:part:invariants}{{{2}}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1347}{}}
\newlabel{iv:k113:part:invariants@cref}{{[enumi][2][]{2}}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EB.2}{{21.96}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.96}{}}
\newlabel{iv:k113:eq:EB.2@cref}{{[equation][96][21]21.96}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBP.5}{{21.96}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.96}{}}
\newlabel{iv:k113:eq:EBP.5@cref}{{[equation][96][21]21.96}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:periods}{{21.96}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.96}{}}
\newlabel{iv:k113:eq:periods@cref}{{[equation][96][21]21.96}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBR.5}{{21.97}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.97}{}}
\newlabel{iv:k113:eq:EBR.5@cref}{{[equation][97][21]21.97}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBP.6}{{21.97}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.97}{}}
\newlabel{iv:k113:eq:EBP.6@cref}{{[equation][97][21]21.97}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:monodromy}{{21.97}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.97}{}}
\newlabel{iv:k113:eq:monodromy@cref}{{[equation][97][21]21.97}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBP.7}{{21.98}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.98}{}}
\newlabel{iv:k113:eq:EBP.7@cref}{{[equation][98][21]21.98}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:triple-section}{{21.98}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.98}{}}
\newlabel{iv:k113:eq:triple-section@cref}{{[equation][98][21]21.98}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBP.8}{{21.99}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.99}{}}
\newlabel{iv:k113:eq:EBP.8@cref}{{[equation][99][21]21.99}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:dual-equation}{{21.99}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.99}{}}
\newlabel{iv:k113:eq:dual-equation@cref}{{[equation][99][21]21.99}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EB.3}{{21.100}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.100}{}}
\newlabel{iv:k113:eq:EB.3@cref}{{[equation][100][21]21.100}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBR.6}{{21.100}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.100}{}}
\newlabel{iv:k113:eq:EBR.6@cref}{{[equation][100][21]21.100}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:EBP.9}{{21.100}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.100}{}}
\newlabel{iv:k113:eq:EBP.9@cref}{{[equation][100][21]21.100}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:eq:invariants}{{21.100}{1595}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.100}{}}
\newlabel{iv:k113:eq:invariants@cref}{{[equation][100][21]21.100}{[1][1595][]1595}{}{}{}}
\newlabel{iv:k113:part:quotient}{{{3}}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1348}{}}
\newlabel{iv:k113:part:quotient@cref}{{[enumi][3][]{3}}{[1][1595][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.7}{{21.101}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.101}{}}
\newlabel{iv:k113:eq:EBR.7@cref}{{[equation][101][21]21.101}{[1][1595][]1596}{}{}{}}
\newlabel{iv:k113:eq:kernel}{{21.101}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.101}{}}
\newlabel{iv:k113:eq:kernel@cref}{{[equation][101][21]21.101}{[1][1595][]1596}{}{}{}}
\newlabel{iv:k113:eq:EB.4}{{21.102}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.102}{}}
\newlabel{iv:k113:eq:EB.4@cref}{{[equation][102][21]21.102}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:cyclic-cover}{{21.102}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.102}{}}
\newlabel{iv:k113:eq:cyclic-cover@cref}{{[equation][102][21]21.102}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EB.5}{{21.103}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.103}{}}
\newlabel{iv:k113:eq:EB.5@cref}{{[equation][103][21]21.103}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.8}{{21.103}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.103}{}}
\newlabel{iv:k113:eq:EBR.8@cref}{{[equation][103][21]21.103}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBP.10}{{21.103}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.103}{}}
\newlabel{iv:k113:eq:EBP.10@cref}{{[equation][103][21]21.103}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:affine}{{21.103}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.103}{}}
\newlabel{iv:k113:eq:affine@cref}{{[equation][103][21]21.103}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.9}{{21.104}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.104}{}}
\newlabel{iv:k113:eq:EBR.9@cref}{{[equation][104][21]21.104}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBP.11}{{21.104}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.104}{}}
\newlabel{iv:k113:eq:EBP.11@cref}{{[equation][104][21]21.104}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:affine-inverse}{{21.104}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.104}{}}
\newlabel{iv:k113:eq:affine-inverse@cref}{{[equation][104][21]21.104}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.10}{{21.105}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.105}{}}
\newlabel{iv:k113:eq:EBR.10@cref}{{[equation][105][21]21.105}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBP.12}{{21.105}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.105}{}}
\newlabel{iv:k113:eq:EBP.12@cref}{{[equation][105][21]21.105}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:kernel-matrix}{{21.105}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.105}{}}
\newlabel{iv:k113:eq:kernel-matrix@cref}{{[equation][105][21]21.105}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBP.13}{{21.106}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.106}{}}
\newlabel{iv:k113:eq:EBP.13@cref}{{[equation][106][21]21.106}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:area}{{21.106}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.106}{}}
\newlabel{iv:k113:eq:area@cref}{{[equation][106][21]21.106}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EB.6}{{21.107}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.107}{}}
\newlabel{iv:k113:eq:EB.6@cref}{{[equation][107][21]21.107}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.11}{{21.107}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.107}{}}
\newlabel{iv:k113:eq:EBR.11@cref}{{[equation][107][21]21.107}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:elliptic-periods}{{21.107}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.107}{}}
\newlabel{iv:k113:eq:elliptic-periods@cref}{{[equation][107][21]21.107}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:part:base}{{{4}}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1349}{}}
\newlabel{iv:k113:part:base@cref}{{[enumi][4][]{4}}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EBR.12}{{21.108}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.108}{}}
\newlabel{iv:k113:eq:EBR.12@cref}{{[equation][108][21]21.108}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:short-cubic}{{21.108}{1596}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.108}{}}
\newlabel{iv:k113:eq:short-cubic@cref}{{[equation][108][21]21.108}{[1][1596][]1596}{}{}{}}
\newlabel{iv:k113:eq:EB.7}{{21.109}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.109}{}}
\newlabel{iv:k113:eq:EB.7@cref}{{[equation][109][21]21.109}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBR.13}{{21.109}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.109}{}}
\newlabel{iv:k113:eq:EBR.13@cref}{{[equation][109][21]21.109}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBP.14}{{21.109}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.109}{}}
\newlabel{iv:k113:eq:EBP.14@cref}{{[equation][109][21]21.109}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:weierstrass}{{21.109}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.109}{}}
\newlabel{iv:k113:eq:weierstrass@cref}{{[equation][109][21]21.109}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBR.14}{{21.110}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.110}{}}
\newlabel{iv:k113:eq:EBR.14@cref}{{[equation][110][21]21.110}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:double-pole}{{21.110}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.110}{}}
\newlabel{iv:k113:eq:double-pole@cref}{{[equation][110][21]21.110}{[1][1596][]1597}{}{}{}}
\newlabel{iv:k113:eq:EB.8}{{21.111}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.111}{}}
\newlabel{iv:k113:eq:EB.8@cref}{{[equation][111][21]21.111}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBR.15}{{21.111}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.111}{}}
\newlabel{iv:k113:eq:EBR.15@cref}{{[equation][111][21]21.111}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBP.15}{{21.111}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.111}{}}
\newlabel{iv:k113:eq:EBP.15@cref}{{[equation][111][21]21.111}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:zero-values}{{21.111}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.111}{}}
\newlabel{iv:k113:eq:zero-values@cref}{{[equation][111][21]21.111}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBR.16}{{21.112}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.112}{}}
\newlabel{iv:k113:eq:EBR.16@cref}{{[equation][112][21]21.112}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:simple-zero}{{21.112}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.112}{}}
\newlabel{iv:k113:eq:simple-zero@cref}{{[equation][112][21]21.112}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:part:automorphisms}{{{5}}{1597}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1350}{}}
\newlabel{iv:k113:part:automorphisms@cref}{{[enumi][5][]{5}}{[1][1597][]1597}{}{}{}}
\newlabel{iv:k113:eq:EBP.16}{{21.113}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.113}{}}
\newlabel{iv:k113:eq:EBP.16@cref}{{[equation][113][21]21.113}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:eq:special-M6-ratios}{{21.113}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.113}{}}
\newlabel{iv:k113:eq:special-M6-ratios@cref}{{[equation][113][21]21.113}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:eq:EBR.17}{{21.114}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.114}{}}
\newlabel{iv:k113:eq:EBR.17@cref}{{[equation][114][21]21.114}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:eq:scalar-lift}{{21.114}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.114}{}}
\newlabel{iv:k113:eq:scalar-lift@cref}{{[equation][114][21]21.114}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:eq:EB.9}{{21.115}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.115}{}}
\newlabel{iv:k113:eq:EB.9@cref}{{[equation][115][21]21.115}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:eq:physical-group}{{21.115}{1598}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.115}{}}
\newlabel{iv:k113:eq:physical-group@cref}{{[equation][115][21]21.115}{[1][1598][]1598}{}{}{}}
\newlabel{iv:k113:part:roots}{{{6}}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{Item.1351}{}}
\newlabel{iv:k113:part:roots@cref}{{[enumi][6][]{6}}{[1][1598][]1599}{}{}{}}
\newlabel{iv:k113:eq:EBP.17}{{21.116}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.116}{}}
\newlabel{iv:k113:eq:EBP.17@cref}{{[equation][116][21]21.116}{[1][1598][]1599}{}{}{}}
\newlabel{iv:k113:eq:higher-roots}{{21.116}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.116}{}}
\newlabel{iv:k113:eq:higher-roots@cref}{{[equation][116][21]21.116}{[1][1598][]1599}{}{}{}}
\newlabel{iv:k113:eq:source-root}{{21.117}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.117}{}}
\newlabel{iv:k113:eq:source-root@cref}{{[equation][117][21]21.117}{[1][1599][]1599}{}{}{}}
\newlabel{iv:k113:eq:EBR.19}{{21.118}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.118}{}}
\newlabel{iv:k113:eq:EBR.19@cref}{{[equation][118][21]21.118}{[1][1599][]1599}{}{}{}}
\newlabel{iv:k113:eq:EBP.18}{{21.118}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.118}{}}
\newlabel{iv:k113:eq:EBP.18@cref}{{[equation][118][21]21.118}{[1][1599][]1599}{}{}{}}
\newlabel{iv:k113:eq:primitive-endpoint}{{21.118}{1599}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.118}{}}
\newlabel{iv:k113:eq:primitive-endpoint@cref}{{[equation][118][21]21.118}{[1][1599][]1599}{}{}{}}
\newlabel{iv:k113:eq:EBR.18}{{21.119}{1600}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.119}{}}
\newlabel{iv:k113:eq:EBR.18@cref}{{[equation][119][21]21.119}{[1][1600][]1600}{}{}{}}
\newlabel{iv:k113:eq:endpoint-orders}{{21.119}{1600}{Elliptic quotients and endpoints on the noncollision E6 locus}{equation.21.119}{}}
\newlabel{iv:k113:eq:endpoint-orders@cref}{{[equation][119][21]21.119}{[1][1600][]1600}{}{}{}}
\newlabel{iv:sec:k114}{{21.4}{1600}{Full holomorphic endpoints on the original type-III E6 source}{subsection.21.4}{}}
\newlabel{iv:sec:k114@cref}{{[subsection][4][21]21.4}{[1][1600][]1600}{}{}{}}
\newlabel{night:P3K.114}{{21.4}{1600}{Holomorphic endpoints on the type-III source}{theorem.21.4}{}}
\newlabel{night:P3K.114@cref}{{[theorem][4][21]21.4}{[1][1600][]1600}{}{}{}}
\newlabel{layout:IV:3}{{21.4}{1601}{Full holomorphic endpoints on the original type-III E6 source}{theorem.21.4}{}}
\newlabel{layout:IV:3@cref}{{[subsection][4][21]21.4}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0E.22}{{21.120}{1601}{Full holomorphic endpoints on the original type-III E6 source}{equation.21.120}{}}
\newlabel{iv:k114:eq:R0E.22@cref}{{[equation][120][21]21.120}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0R.1}{{21.120}{1601}{Full holomorphic endpoints on the original type-III E6 source}{equation.21.120}{}}
\newlabel{iv:k114:eq:R0R.1@cref}{{[equation][120][21]21.120}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0P.1}{{21.120}{1601}{Full holomorphic endpoints on the original type-III E6 source}{equation.21.120}{}}
\newlabel{iv:k114:eq:R0P.1@cref}{{[equation][120][21]21.120}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0E.1}{{21.120}{1601}{Full holomorphic endpoints on the original type-III E6 source}{equation.21.120}{}}
\newlabel{iv:k114:eq:R0E.1@cref}{{[equation][120][21]21.120}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:part:finite-root}{{21.4}{1601}{The finite quartic source and its point line}{section*.1430}{}}
\newlabel{iv:k114:part:finite-root@cref}{{[subsection][4][21]21.4}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0R.2}{{21.121}{1601}{The finite quartic source and its point line}{equation.21.121}{}}
\newlabel{iv:k114:eq:R0R.2@cref}{{[equation][121][21]21.121}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0R.4}{{21.122}{1601}{The finite quartic source and its point line}{equation.21.122}{}}
\newlabel{iv:k114:eq:R0R.4@cref}{{[equation][122][21]21.122}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0P.3}{{21.122}{1601}{The finite quartic source and its point line}{equation.21.122}{}}
\newlabel{iv:k114:eq:R0P.3@cref}{{[equation][122][21]21.122}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0E.2}{{21.122}{1601}{The finite quartic source and its point line}{equation.21.122}{}}
\newlabel{iv:k114:eq:R0E.2@cref}{{[equation][122][21]21.122}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0E.3}{{21.123}{1601}{The finite quartic source and its point line}{equation.21.123}{}}
\newlabel{iv:k114:eq:R0E.3@cref}{{[equation][123][21]21.123}{[1][1601][]1601}{}{}{}}
\newlabel{iv:k114:eq:R0E.4}{{21.124}{1602}{The finite quartic source and its point line}{equation.21.124}{}}
\newlabel{iv:k114:eq:R0E.4@cref}{{[equation][124][21]21.124}{[1][1601][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.5}{{21.125}{1602}{The finite quartic source and its point line}{equation.21.125}{}}
\newlabel{iv:k114:eq:R0E.5@cref}{{[equation][125][21]21.125}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0R.8}{{21.126}{1602}{The finite quartic source and its point line}{equation.21.126}{}}
\newlabel{iv:k114:eq:R0R.8@cref}{{[equation][126][21]21.126}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0P.4}{{21.126}{1602}{The finite quartic source and its point line}{equation.21.126}{}}
\newlabel{iv:k114:eq:R0P.4@cref}{{[equation][126][21]21.126}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.6}{{21.126}{1602}{The finite quartic source and its point line}{equation.21.126}{}}
\newlabel{iv:k114:eq:R0E.6@cref}{{[equation][126][21]21.126}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.7}{{21.127}{1602}{The finite quartic source and its point line}{equation.21.127}{}}
\newlabel{iv:k114:eq:R0E.7@cref}{{[equation][127][21]21.127}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.8}{{21.128}{1602}{The finite quartic source and its point line}{equation.21.128}{}}
\newlabel{iv:k114:eq:R0E.8@cref}{{[equation][128][21]21.128}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:part:components}{{21.4}{1602}{The two type-III components and their point frames}{section*.1432}{}}
\newlabel{iv:k114:part:components@cref}{{[subsection][4][21]21.4}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.9}{{21.129}{1602}{The two type-III components and their point frames}{equation.21.129}{}}
\newlabel{iv:k114:eq:R0E.9@cref}{{[equation][129][21]21.129}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.10}{{21.130}{1602}{The two type-III components and their point frames}{equation.21.130}{}}
\newlabel{iv:k114:eq:R0E.10@cref}{{[equation][130][21]21.130}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.11}{{21.131}{1602}{The two type-III components and their point frames}{equation.21.131}{}}
\newlabel{iv:k114:eq:R0E.11@cref}{{[equation][131][21]21.131}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.12}{{21.132}{1602}{The two type-III components and their point frames}{equation.21.132}{}}
\newlabel{iv:k114:eq:R0E.12@cref}{{[equation][132][21]21.132}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.13}{{21.133}{1602}{The two type-III components and their point frames}{equation.21.133}{}}
\newlabel{iv:k114:eq:R0E.13@cref}{{[equation][133][21]21.133}{[1][1602][]1602}{}{}{}}
\newlabel{iv:k114:eq:R0E.14}{{21.134}{1603}{The two type-III components and their point frames}{equation.21.134}{}}
\newlabel{iv:k114:eq:R0E.14@cref}{{[equation][134][21]21.134}{[1][1602][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.15}{{21.135}{1603}{The two type-III components and their point frames}{equation.21.135}{}}
\newlabel{iv:k114:eq:R0E.15@cref}{{[equation][135][21]21.135}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:part:graph}{{21.4}{1603}{The source graph and its inverse maps}{section*.1434}{}}
\newlabel{iv:k114:part:graph@cref}{{[subsection][4][21]21.4}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.16}{{21.136}{1603}{The source graph and its inverse maps}{equation.21.136}{}}
\newlabel{iv:k114:eq:R0E.16@cref}{{[equation][136][21]21.136}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.17}{{21.137}{1603}{The source graph and its inverse maps}{equation.21.137}{}}
\newlabel{iv:k114:eq:R0E.17@cref}{{[equation][137][21]21.137}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.18}{{21.138}{1603}{The source graph and its inverse maps}{equation.21.138}{}}
\newlabel{iv:k114:eq:R0E.18@cref}{{[equation][138][21]21.138}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.19}{{21.139}{1603}{The source graph and its inverse maps}{equation.21.139}{}}
\newlabel{iv:k114:eq:R0E.19@cref}{{[equation][139][21]21.139}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.20}{{21.140}{1603}{The source graph and its inverse maps}{equation.21.140}{}}
\newlabel{iv:k114:eq:R0E.20@cref}{{[equation][140][21]21.140}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0E.21}{{21.141}{1603}{The source graph and its inverse maps}{equation.21.141}{}}
\newlabel{iv:k114:eq:R0E.21@cref}{{[equation][141][21]21.141}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:part:miller}{{21.4}{1603}{The complete Miller map and tangential extension}{section*.1436}{}}
\newlabel{iv:k114:part:miller@cref}{{[subsection][4][21]21.4}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0P.7}{{21.142}{1603}{The complete Miller map and tangential extension}{equation.21.142}{}}
\newlabel{iv:k114:eq:R0P.7@cref}{{[equation][142][21]21.142}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0R.5}{{21.142}{1603}{The complete Miller map and tangential extension}{equation.21.142}{}}
\newlabel{iv:k114:eq:R0R.5@cref}{{[equation][142][21]21.142}{[1][1603][]1603}{}{}{}}
\newlabel{iv:k114:eq:R0R.7}{{21.143}{1604}{The complete Miller map and tangential extension}{equation.21.143}{}}
\newlabel{iv:k114:eq:R0R.7@cref}{{[equation][143][21]21.143}{[1][1603][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0P.8}{{21.143}{1604}{The complete Miller map and tangential extension}{equation.21.143}{}}
\newlabel{iv:k114:eq:R0P.8@cref}{{[equation][143][21]21.143}{[1][1603][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.23}{{21.143}{1604}{The complete Miller map and tangential extension}{equation.21.143}{}}
\newlabel{iv:k114:eq:R0E.23@cref}{{[equation][143][21]21.143}{[1][1603][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0R.6}{{21.144}{1604}{The complete Miller map and tangential extension}{equation.21.144}{}}
\newlabel{iv:k114:eq:R0R.6@cref}{{[equation][144][21]21.144}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.24}{{21.145}{1604}{The complete Miller map and tangential extension}{equation.21.145}{}}
\newlabel{iv:k114:eq:R0E.24@cref}{{[equation][145][21]21.145}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.25}{{21.146}{1604}{The complete Miller map and tangential extension}{equation.21.146}{}}
\newlabel{iv:k114:eq:R0E.25@cref}{{[equation][146][21]21.146}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0P.9}{{21.147}{1604}{The complete Miller map and tangential extension}{equation.21.147}{}}
\newlabel{iv:k114:eq:R0P.9@cref}{{[equation][147][21]21.147}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.26}{{21.147}{1604}{The complete Miller map and tangential extension}{equation.21.147}{}}
\newlabel{iv:k114:eq:R0E.26@cref}{{[equation][147][21]21.147}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0R.11}{{21.148}{1604}{The complete Miller map and tangential extension}{equation.21.148}{}}
\newlabel{iv:k114:eq:R0R.11@cref}{{[equation][148][21]21.148}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0P.10}{{21.148}{1604}{The complete Miller map and tangential extension}{equation.21.148}{}}
\newlabel{iv:k114:eq:R0P.10@cref}{{[equation][148][21]21.148}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.27}{{21.148}{1604}{The complete Miller map and tangential extension}{equation.21.148}{}}
\newlabel{iv:k114:eq:R0E.27@cref}{{[equation][148][21]21.148}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0E.28}{{21.149}{1604}{The complete Miller map and tangential extension}{equation.21.149}{}}
\newlabel{iv:k114:eq:R0E.28@cref}{{[equation][149][21]21.149}{[1][1604][]1604}{}{}{}}
\newlabel{iv:k114:eq:R0R.12}{{21.150}{1605}{The complete Miller map and tangential extension}{equation.21.150}{}}
\newlabel{iv:k114:eq:R0R.12@cref}{{[equation][150][21]21.150}{[1][1604][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.29}{{21.151}{1605}{The complete Miller map and tangential extension}{equation.21.151}{}}
\newlabel{iv:k114:eq:R0E.29@cref}{{[equation][151][21]21.151}{[1][1604][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0P.2}{{21.152}{1605}{The complete Miller map and tangential extension}{equation.21.152}{}}
\newlabel{iv:k114:eq:R0P.2@cref}{{[equation][152][21]21.152}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0R.3}{{21.152}{1605}{The complete Miller map and tangential extension}{equation.21.152}{}}
\newlabel{iv:k114:eq:R0R.3@cref}{{[equation][152][21]21.152}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.30}{{21.153}{1605}{The complete Miller map and tangential extension}{equation.21.153}{}}
\newlabel{iv:k114:eq:R0E.30@cref}{{[equation][153][21]21.153}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0R.9}{{21.154}{1605}{The complete Miller map and tangential extension}{equation.21.154}{}}
\newlabel{iv:k114:eq:R0R.9@cref}{{[equation][154][21]21.154}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0P.5}{{21.154}{1605}{The complete Miller map and tangential extension}{equation.21.154}{}}
\newlabel{iv:k114:eq:R0P.5@cref}{{[equation][154][21]21.154}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.31}{{21.154}{1605}{The complete Miller map and tangential extension}{equation.21.154}{}}
\newlabel{iv:k114:eq:R0E.31@cref}{{[equation][154][21]21.154}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0P.6}{{21.155}{1605}{The complete Miller map and tangential extension}{equation.21.155}{}}
\newlabel{iv:k114:eq:R0P.6@cref}{{[equation][155][21]21.155}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.32}{{21.155}{1605}{The complete Miller map and tangential extension}{equation.21.155}{}}
\newlabel{iv:k114:eq:R0E.32@cref}{{[equation][155][21]21.155}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0R.10}{{21.156}{1605}{The complete Miller map and tangential extension}{equation.21.156}{}}
\newlabel{iv:k114:eq:R0R.10@cref}{{[equation][156][21]21.156}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0P.11}{{21.156}{1605}{The complete Miller map and tangential extension}{equation.21.156}{}}
\newlabel{iv:k114:eq:R0P.11@cref}{{[equation][156][21]21.156}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.33}{{21.156}{1605}{The complete Miller map and tangential extension}{equation.21.156}{}}
\newlabel{iv:k114:eq:R0E.33@cref}{{[equation][156][21]21.156}{[1][1605][]1605}{}{}{}}
\newlabel{iv:k114:eq:R0E.34}{{21.157}{1606}{The complete Miller map and tangential extension}{equation.21.157}{}}
\newlabel{iv:k114:eq:R0E.34@cref}{{[equation][157][21]21.157}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:part:infinity}{{21.4}{1606}{The two infinity roots and the full annular reference}{section*.1438}{}}
\newlabel{iv:k114:part:infinity@cref}{{[subsection][4][21]21.4}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.67}{{21.158}{1606}{The two infinity roots and the full annular reference}{equation.21.158}{}}
\newlabel{iv:k114:eq:R0E.67@cref}{{[equation][158][21]21.158}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0R.16}{{21.158}{1606}{The two infinity roots and the full annular reference}{equation.21.158}{}}
\newlabel{iv:k114:eq:R0R.16@cref}{{[equation][158][21]21.158}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0P.16}{{21.158}{1606}{The two infinity roots and the full annular reference}{equation.21.158}{}}
\newlabel{iv:k114:eq:R0P.16@cref}{{[equation][158][21]21.158}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.59}{{21.158}{1606}{The two infinity roots and the full annular reference}{equation.21.158}{}}
\newlabel{iv:k114:eq:R0E.59@cref}{{[equation][158][21]21.158}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.60}{{21.159}{1606}{The two infinity roots and the full annular reference}{equation.21.159}{}}
\newlabel{iv:k114:eq:R0E.60@cref}{{[equation][159][21]21.159}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.61}{{21.160}{1606}{The two infinity roots and the full annular reference}{equation.21.160}{}}
\newlabel{iv:k114:eq:R0E.61@cref}{{[equation][160][21]21.160}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.62}{{21.161}{1606}{The two infinity roots and the full annular reference}{equation.21.161}{}}
\newlabel{iv:k114:eq:R0E.62@cref}{{[equation][161][21]21.161}{[1][1606][]1606}{}{}{}}
\newlabel{iv:k114:eq:R0E.63}{{21.162}{1607}{The two infinity roots and the full annular reference}{equation.21.162}{}}
\newlabel{iv:k114:eq:R0E.63@cref}{{[equation][162][21]21.162}{[1][1606][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.64}{{21.163}{1607}{The two infinity roots and the full annular reference}{equation.21.163}{}}
\newlabel{iv:k114:eq:R0E.64@cref}{{[equation][163][21]21.163}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.65}{{21.164}{1607}{The two infinity roots and the full annular reference}{equation.21.164}{}}
\newlabel{iv:k114:eq:R0E.65@cref}{{[equation][164][21]21.164}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.66}{{21.165}{1607}{The two infinity roots and the full annular reference}{equation.21.165}{}}
\newlabel{iv:k114:eq:R0E.66@cref}{{[equation][165][21]21.165}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.68}{{21.166}{1607}{The two infinity roots and the full annular reference}{equation.21.166}{}}
\newlabel{iv:k114:eq:R0E.68@cref}{{[equation][166][21]21.166}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.69}{{21.167}{1607}{The two infinity roots and the full annular reference}{equation.21.167}{}}
\newlabel{iv:k114:eq:R0E.69@cref}{{[equation][167][21]21.167}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0E.70}{{21.168}{1607}{The two infinity roots and the full annular reference}{equation.21.168}{}}
\newlabel{iv:k114:eq:R0E.70@cref}{{[equation][168][21]21.168}{[1][1607][]1607}{}{}{}}
\newlabel{iv:k114:eq:R0P.17}{{21.169}{1608}{The two infinity roots and the full annular reference}{equation.21.169}{}}
\newlabel{iv:k114:eq:R0P.17@cref}{{[equation][169][21]21.169}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:R0E.71}{{21.169}{1608}{The two infinity roots and the full annular reference}{equation.21.169}{}}
\newlabel{iv:k114:eq:R0E.71@cref}{{[equation][169][21]21.169}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:R0E.72}{{21.170}{1608}{The two infinity roots and the full annular reference}{equation.21.170}{}}
\newlabel{iv:k114:eq:R0E.72@cref}{{[equation][170][21]21.170}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:R0P.18}{{21.171}{1608}{The two infinity roots and the full annular reference}{equation.21.171}{}}
\newlabel{iv:k114:eq:R0P.18@cref}{{[equation][171][21]21.171}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:R0E.73}{{21.171}{1608}{The two infinity roots and the full annular reference}{equation.21.171}{}}
\newlabel{iv:k114:eq:R0E.73@cref}{{[equation][171][21]21.171}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:R0E.74}{{21.172}{1608}{The two infinity roots and the full annular reference}{equation.21.172}{}}
\newlabel{iv:k114:eq:R0E.74@cref}{{[equation][172][21]21.172}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:eq:root-pullback}{{21.173}{1608}{The two infinity roots and the full annular reference}{equation.21.173}{}}
\newlabel{iv:k114:eq:root-pullback@cref}{{[equation][173][21]21.173}{[1][1608][]1608}{}{}{}}
\newlabel{iv:k114:part:periods}{{21.4}{1609}{The intrinsic base and the full period module}{section*.1440}{}}
\newlabel{iv:k114:part:periods@cref}{{[subsection][4][21]21.4}{[1][1608][]1609}{}{}{}}
\newlabel{iv:k114:eq:field-pullback}{{21.174}{1609}{The intrinsic base and the full period module}{equation.21.174}{}}
\newlabel{iv:k114:eq:field-pullback@cref}{{[equation][174][21]21.174}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.35}{{21.175}{1609}{The intrinsic base and the full period module}{equation.21.175}{}}
\newlabel{iv:k114:eq:R0E.35@cref}{{[equation][175][21]21.175}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0P.12}{{21.176}{1609}{The intrinsic base and the full period module}{equation.21.176}{}}
\newlabel{iv:k114:eq:R0P.12@cref}{{[equation][176][21]21.176}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.36}{{21.176}{1609}{The intrinsic base and the full period module}{equation.21.176}{}}
\newlabel{iv:k114:eq:R0E.36@cref}{{[equation][176][21]21.176}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.37}{{21.177}{1609}{The intrinsic base and the full period module}{equation.21.177}{}}
\newlabel{iv:k114:eq:R0E.37@cref}{{[equation][177][21]21.177}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.38}{{21.178}{1609}{The intrinsic base and the full period module}{equation.21.178}{}}
\newlabel{iv:k114:eq:R0E.38@cref}{{[equation][178][21]21.178}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.39}{{21.179}{1609}{The intrinsic base and the full period module}{equation.21.179}{}}
\newlabel{iv:k114:eq:R0E.39@cref}{{[equation][179][21]21.179}{[1][1609][]1609}{}{}{}}
\newlabel{iv:k114:eq:R0E.40}{{21.180}{1610}{The intrinsic base and the full period module}{equation.21.180}{}}
\newlabel{iv:k114:eq:R0E.40@cref}{{[equation][180][21]21.180}{[1][1609][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0E.41}{{21.181}{1610}{The intrinsic base and the full period module}{equation.21.181}{}}
\newlabel{iv:k114:eq:R0E.41@cref}{{[equation][181][21]21.181}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0E.42}{{21.182}{1610}{The intrinsic base and the full period module}{equation.21.182}{}}
\newlabel{iv:k114:eq:R0E.42@cref}{{[equation][182][21]21.182}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:period-coordinate-inverse}{{21.183}{1610}{The intrinsic base and the full period module}{equation.21.183}{}}
\newlabel{iv:k114:eq:period-coordinate-inverse@cref}{{[equation][183][21]21.183}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0R.13}{{21.184}{1610}{The intrinsic base and the full period module}{equation.21.184}{}}
\newlabel{iv:k114:eq:R0R.13@cref}{{[equation][184][21]21.184}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0P.13}{{21.184}{1610}{The intrinsic base and the full period module}{equation.21.184}{}}
\newlabel{iv:k114:eq:R0P.13@cref}{{[equation][184][21]21.184}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0E.43}{{21.184}{1610}{The intrinsic base and the full period module}{equation.21.184}{}}
\newlabel{iv:k114:eq:R0E.43@cref}{{[equation][184][21]21.184}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0E.44}{{21.185}{1610}{The intrinsic base and the full period module}{equation.21.185}{}}
\newlabel{iv:k114:eq:R0E.44@cref}{{[equation][185][21]21.185}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0E.45}{{21.186}{1610}{The intrinsic base and the full period module}{equation.21.186}{}}
\newlabel{iv:k114:eq:R0E.45@cref}{{[equation][186][21]21.186}{[1][1610][]1610}{}{}{}}
\newlabel{iv:k114:eq:R0R.14}{{21.187}{1611}{The intrinsic base and the full period module}{equation.21.187}{}}
\newlabel{iv:k114:eq:R0R.14@cref}{{[equation][187][21]21.187}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0E.46}{{21.187}{1611}{The intrinsic base and the full period module}{equation.21.187}{}}
\newlabel{iv:k114:eq:R0E.46@cref}{{[equation][187][21]21.187}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0E.47}{{21.188}{1611}{The intrinsic base and the full period module}{equation.21.188}{}}
\newlabel{iv:k114:eq:R0E.47@cref}{{[equation][188][21]21.188}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0R.15}{{21.189}{1611}{The intrinsic base and the full period module}{equation.21.189}{}}
\newlabel{iv:k114:eq:R0R.15@cref}{{[equation][189][21]21.189}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0P.14}{{21.190}{1611}{The intrinsic base and the full period module}{equation.21.190}{}}
\newlabel{iv:k114:eq:R0P.14@cref}{{[equation][190][21]21.190}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0E.48}{{21.190}{1611}{The intrinsic base and the full period module}{equation.21.190}{}}
\newlabel{iv:k114:eq:R0E.48@cref}{{[equation][190][21]21.190}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:part:sections}{{21.4}{1611}{The linear centralizer and the primitive source section}{section*.1442}{}}
\newlabel{iv:k114:part:sections@cref}{{[subsection][4][21]21.4}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:eq:R0E.49}{{21.191}{1611}{The linear centralizer and the primitive source section}{equation.21.191}{}}
\newlabel{iv:k114:eq:R0E.49@cref}{{[equation][191][21]21.191}{[1][1611][]1611}{}{}{}}
\newlabel{iv:k114:claim:fixed-period-centralizer}{{21.4}{1611}{The linear centralizer and the primitive source section}{section*.1443}{}}
\newlabel{iv:k114:claim:fixed-period-centralizer@cref}{{[subsection][4][21]21.4}{[1][1611][]1611}{}{}{}}
\newlabel{layout:IV:2}{{21.4}{1612}{The linear centralizer and the primitive source section}{section*.1443}{}}
\newlabel{layout:IV:2@cref}{{[subsection][4][21]21.4}{[1][1612][]1612}{}{}{}}
\newlabel{iv:k114:eq:R0E.50}{{21.192}{1612}{The linear centralizer and the primitive source section}{equation.21.192}{}}
\newlabel{iv:k114:eq:R0E.50@cref}{{[equation][192][21]21.192}{[1][1612][]1612}{}{}{}}
\newlabel{iv:k114:eq:R0E.51}{{21.193}{1612}{The linear centralizer and the primitive source section}{equation.21.193}{}}
\newlabel{iv:k114:eq:R0E.51@cref}{{[equation][193][21]21.193}{[1][1612][]1612}{}{}{}}
\newlabel{iv:k114:eq:R0E.52}{{21.194}{1612}{The linear centralizer and the primitive source section}{equation.21.194}{}}
\newlabel{iv:k114:eq:R0E.52@cref}{{[equation][194][21]21.194}{[1][1612][]1612}{}{}{}}
\newlabel{iv:k114:eq:R0E.53}{{21.195}{1613}{The linear centralizer and the primitive source section}{equation.21.195}{}}
\newlabel{iv:k114:eq:R0E.53@cref}{{[equation][195][21]21.195}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:eq:source-Gram}{{21.196}{1613}{The linear centralizer and the primitive source section}{equation.21.196}{}}
\newlabel{iv:k114:eq:source-Gram@cref}{{[equation][196][21]21.196}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:eq:source-basis}{{21.197}{1613}{The linear centralizer and the primitive source section}{equation.21.197}{}}
\newlabel{iv:k114:eq:source-basis@cref}{{[equation][197][21]21.197}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:eq:source-basis-inverse}{{21.198}{1613}{The linear centralizer and the primitive source section}{equation.21.198}{}}
\newlabel{iv:k114:eq:source-basis-inverse@cref}{{[equation][198][21]21.198}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:part:automorphisms}{{21.4}{1613}{The faithful physical scalar group}{section*.1445}{}}
\newlabel{iv:k114:part:automorphisms@cref}{{[subsection][4][21]21.4}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:eq:R0E.54}{{21.199}{1613}{The faithful physical scalar group}{equation.21.199}{}}
\newlabel{iv:k114:eq:R0E.54@cref}{{[equation][199][21]21.199}{[1][1613][]1613}{}{}{}}
\newlabel{iv:k114:eq:R0E.55}{{21.200}{1614}{The faithful physical scalar group}{equation.21.200}{}}
\newlabel{iv:k114:eq:R0E.55@cref}{{[equation][200][21]21.200}{[1][1613][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.56}{{21.201}{1614}{The faithful physical scalar group}{equation.21.201}{}}
\newlabel{iv:k114:eq:R0E.56@cref}{{[equation][201][21]21.201}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0P.15}{{21.202}{1614}{The faithful physical scalar group}{equation.21.202}{}}
\newlabel{iv:k114:eq:R0P.15@cref}{{[equation][202][21]21.202}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.57}{{21.202}{1614}{The faithful physical scalar group}{equation.21.202}{}}
\newlabel{iv:k114:eq:R0E.57@cref}{{[equation][202][21]21.202}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.58}{{21.203}{1614}{The faithful physical scalar group}{equation.21.203}{}}
\newlabel{iv:k114:eq:R0E.58@cref}{{[equation][203][21]21.203}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:part:scalar}{{21.4}{1614}{The scalar family and its primitive endpoints}{section*.1447}{}}
\newlabel{iv:k114:part:scalar@cref}{{[subsection][4][21]21.4}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.75}{{21.204}{1614}{The scalar family and its primitive endpoints}{equation.21.204}{}}
\newlabel{iv:k114:eq:R0E.75@cref}{{[equation][204][21]21.204}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.76}{{21.205}{1614}{The scalar family and its primitive endpoints}{equation.21.205}{}}
\newlabel{iv:k114:eq:R0E.76@cref}{{[equation][205][21]21.205}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:R0E.77}{{21.206}{1614}{The scalar family and its primitive endpoints}{equation.21.206}{}}
\newlabel{iv:k114:eq:R0E.77@cref}{{[equation][206][21]21.206}{[1][1614][]1614}{}{}{}}
\newlabel{iv:k114:eq:scalar-period-map}{{21.207}{1615}{The scalar family and its primitive endpoints}{equation.21.207}{}}
\newlabel{iv:k114:eq:scalar-period-map@cref}{{[equation][207][21]21.207}{[1][1614][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.78}{{21.208}{1615}{The scalar family and its primitive endpoints}{equation.21.208}{}}
\newlabel{iv:k114:eq:R0E.78@cref}{{[equation][208][21]21.208}{[1][1614][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.79}{{21.209}{1615}{The scalar family and its primitive endpoints}{equation.21.209}{}}
\newlabel{iv:k114:eq:R0E.79@cref}{{[equation][209][21]21.209}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0R.17}{{21.210}{1615}{The scalar family and its primitive endpoints}{equation.21.210}{}}
\newlabel{iv:k114:eq:R0R.17@cref}{{[equation][210][21]21.210}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.80}{{21.210}{1615}{The scalar family and its primitive endpoints}{equation.21.210}{}}
\newlabel{iv:k114:eq:R0E.80@cref}{{[equation][210][21]21.210}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.81}{{21.211}{1615}{The scalar family and its primitive endpoints}{equation.21.211}{}}
\newlabel{iv:k114:eq:R0E.81@cref}{{[equation][211][21]21.211}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.82}{{21.212}{1615}{The scalar family and its primitive endpoints}{equation.21.212}{}}
\newlabel{iv:k114:eq:R0E.82@cref}{{[equation][212][21]21.212}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0P.19}{{21.213}{1615}{The scalar family and its primitive endpoints}{equation.21.213}{}}
\newlabel{iv:k114:eq:R0P.19@cref}{{[equation][213][21]21.213}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0CP.2}{{21.213}{1615}{The scalar family and its primitive endpoints}{equation.21.213}{}}
\newlabel{iv:k114:eq:R0CP.2@cref}{{[equation][213][21]21.213}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0R.18}{{21.213}{1615}{The scalar family and its primitive endpoints}{equation.21.213}{}}
\newlabel{iv:k114:eq:R0R.18@cref}{{[equation][213][21]21.213}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0CP.1}{{21.214}{1615}{The scalar family and its primitive endpoints}{equation.21.214}{}}
\newlabel{iv:k114:eq:R0CP.1@cref}{{[equation][214][21]21.214}{[1][1615][]1615}{}{}{}}
\newlabel{iv:k114:eq:R0E.83}{{21.215}{1616}{The scalar family and its primitive endpoints}{equation.21.215}{}}
\newlabel{iv:k114:eq:R0E.83@cref}{{[equation][215][21]21.215}{[1][1615][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0E.84}{{21.216}{1616}{The scalar family and its primitive endpoints}{equation.21.216}{}}
\newlabel{iv:k114:eq:R0E.84@cref}{{[equation][216][21]21.216}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0E.85}{{21.217}{1616}{The scalar family and its primitive endpoints}{equation.21.217}{}}
\newlabel{iv:k114:eq:R0E.85@cref}{{[equation][217][21]21.217}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0R.19}{{21.218}{1616}{The scalar family and its primitive endpoints}{equation.21.218}{}}
\newlabel{iv:k114:eq:R0R.19@cref}{{[equation][218][21]21.218}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0P.20}{{21.218}{1616}{The scalar family and its primitive endpoints}{equation.21.218}{}}
\newlabel{iv:k114:eq:R0P.20@cref}{{[equation][218][21]21.218}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0E.86}{{21.218}{1616}{The scalar family and its primitive endpoints}{equation.21.218}{}}
\newlabel{iv:k114:eq:R0E.86@cref}{{[equation][218][21]21.218}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0E.87}{{21.219}{1616}{The scalar family and its primitive endpoints}{equation.21.219}{}}
\newlabel{iv:k114:eq:R0E.87@cref}{{[equation][219][21]21.219}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0P.21}{{21.220}{1616}{The scalar family and its primitive endpoints}{equation.21.220}{}}
\newlabel{iv:k114:eq:R0P.21@cref}{{[equation][220][21]21.220}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:R0E.88}{{21.220}{1616}{The scalar family and its primitive endpoints}{equation.21.220}{}}
\newlabel{iv:k114:eq:R0E.88@cref}{{[equation][220][21]21.220}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:endpoint-quotients}{{21.221}{1616}{The scalar family and its primitive endpoints}{equation.21.221}{}}
\newlabel{iv:k114:eq:endpoint-quotients@cref}{{[equation][221][21]21.221}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:projected-endpoint-norm}{{21.222}{1616}{The scalar family and its primitive endpoints}{equation.21.222}{}}
\newlabel{iv:k114:eq:projected-endpoint-norm@cref}{{[equation][222][21]21.222}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:eq:primitive-lattice}{{21.223}{1616}{The scalar family and its primitive endpoints}{equation.21.223}{}}
\newlabel{iv:k114:eq:primitive-lattice@cref}{{[equation][223][21]21.223}{[1][1616][]1616}{}{}{}}
\newlabel{iv:k114:part:negative}{{21.4}{1617}{Single-valued negative lifts and the winding groups}{section*.1449}{}}
\newlabel{iv:k114:part:negative@cref}{{[subsection][4][21]21.4}{[1][1616][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.89}{{21.224}{1617}{Single-valued negative lifts and the winding groups}{equation.21.224}{}}
\newlabel{iv:k114:eq:R0E.89@cref}{{[equation][224][21]21.224}{[1][1616][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.90}{{21.225}{1617}{Single-valued negative lifts and the winding groups}{equation.21.225}{}}
\newlabel{iv:k114:eq:R0E.90@cref}{{[equation][225][21]21.225}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.91}{{21.226}{1617}{Single-valued negative lifts and the winding groups}{equation.21.226}{}}
\newlabel{iv:k114:eq:R0E.91@cref}{{[equation][226][21]21.226}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.92}{{21.227}{1617}{Single-valued negative lifts and the winding groups}{equation.21.227}{}}
\newlabel{iv:k114:eq:R0E.92@cref}{{[equation][227][21]21.227}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.93}{{21.228}{1617}{Single-valued negative lifts and the winding groups}{equation.21.228}{}}
\newlabel{iv:k114:eq:R0E.93@cref}{{[equation][228][21]21.228}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0R.20}{{21.229}{1617}{Single-valued negative lifts and the winding groups}{equation.21.229}{}}
\newlabel{iv:k114:eq:R0R.20@cref}{{[equation][229][21]21.229}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0P.22}{{21.229}{1617}{Single-valued negative lifts and the winding groups}{equation.21.229}{}}
\newlabel{iv:k114:eq:R0P.22@cref}{{[equation][229][21]21.229}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.94}{{21.229}{1617}{Single-valued negative lifts and the winding groups}{equation.21.229}{}}
\newlabel{iv:k114:eq:R0E.94@cref}{{[equation][229][21]21.229}{[1][1617][]1617}{}{}{}}
\newlabel{iv:k114:eq:R0E.95}{{21.230}{1618}{Single-valued negative lifts and the winding groups}{equation.21.230}{}}
\newlabel{iv:k114:eq:R0E.95@cref}{{[equation][230][21]21.230}{[1][1617][]1618}{}{}{}}
\newlabel{iv:sec:k115}{{21.5}{1618}{Scalar returns on the marked E6 source locus}{subsection.21.5}{}}
\newlabel{iv:sec:k115@cref}{{[subsection][5][21]21.5}{[1][1618][]1618}{}{}{}}
\newlabel{night:P3K.115}{{21.5}{1618}{Scalar returns on every marked E6 fan}{theorem.21.5}{}}
\newlabel{night:P3K.115@cref}{{[theorem][5][21]21.5}{[1][1618][]1618}{}{}{}}
\newlabel{iv:k115:part:source}{{21.5}{1619}{The source domain and its integral height}{section*.1451}{}}
\newlabel{iv:k115:part:source@cref}{{[subsection][5][21]21.5}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ESP.1}{{21.231}{1619}{The source domain and its integral height}{equation.21.231}{}}
\newlabel{iv:k115:eq:ESP.1@cref}{{[equation][231][21]21.231}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.1}{{21.231}{1619}{The source domain and its integral height}{equation.21.231}{}}
\newlabel{iv:k115:eq:ES.1@cref}{{[equation][231][21]21.231}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:source}{{21.231}{1619}{The source domain and its integral height}{equation.21.231}{}}
\newlabel{iv:k115:eq:source@cref}{{[equation][231][21]21.231}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ESP.2}{{21.232}{1619}{The source domain and its integral height}{equation.21.232}{}}
\newlabel{iv:k115:eq:ESP.2@cref}{{[equation][232][21]21.232}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.2}{{21.232}{1619}{The source domain and its integral height}{equation.21.232}{}}
\newlabel{iv:k115:eq:ES.2@cref}{{[equation][232][21]21.232}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:domain}{{21.232}{1619}{The source domain and its integral height}{equation.21.232}{}}
\newlabel{iv:k115:eq:domain@cref}{{[equation][232][21]21.232}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ESP.8}{{21.233}{1619}{The source domain and its integral height}{equation.21.233}{}}
\newlabel{iv:k115:eq:ESP.8@cref}{{[equation][233][21]21.233}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.3}{{21.233}{1619}{The source domain and its integral height}{equation.21.233}{}}
\newlabel{iv:k115:eq:ES.3@cref}{{[equation][233][21]21.233}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:progressions}{{21.233}{1619}{The source domain and its integral height}{equation.21.233}{}}
\newlabel{iv:k115:eq:progressions@cref}{{[equation][233][21]21.233}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.4}{{21.234}{1619}{The source domain and its integral height}{equation.21.234}{}}
\newlabel{iv:k115:eq:ES.4@cref}{{[equation][234][21]21.234}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:discriminant}{{21.234}{1619}{The source domain and its integral height}{equation.21.234}{}}
\newlabel{iv:k115:eq:discriminant@cref}{{[equation][234][21]21.234}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.5}{{21.235}{1619}{The source domain and its integral height}{equation.21.235}{}}
\newlabel{iv:k115:eq:ES.5@cref}{{[equation][235][21]21.235}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:domain-inverse}{{21.235}{1619}{The source domain and its integral height}{equation.21.235}{}}
\newlabel{iv:k115:eq:domain-inverse@cref}{{[equation][235][21]21.235}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ESP.3}{{21.236}{1619}{The source domain and its integral height}{equation.21.236}{}}
\newlabel{iv:k115:eq:ESP.3@cref}{{[equation][236][21]21.236}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ES.6}{{21.236}{1619}{The source domain and its integral height}{equation.21.236}{}}
\newlabel{iv:k115:eq:ES.6@cref}{{[equation][236][21]21.236}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:selected-root}{{21.236}{1619}{The source domain and its integral height}{equation.21.236}{}}
\newlabel{iv:k115:eq:selected-root@cref}{{[equation][236][21]21.236}{[1][1619][]1619}{}{}{}}
\newlabel{iv:k115:eq:ESP.4}{{21.237}{1620}{The source domain and its integral height}{equation.21.237}{}}
\newlabel{iv:k115:eq:ESP.4@cref}{{[equation][237][21]21.237}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ES.7}{{21.237}{1620}{The source domain and its integral height}{equation.21.237}{}}
\newlabel{iv:k115:eq:ES.7@cref}{{[equation][237][21]21.237}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:torsion}{{21.237}{1620}{The source domain and its integral height}{equation.21.237}{}}
\newlabel{iv:k115:eq:torsion@cref}{{[equation][237][21]21.237}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ESP.5}{{21.238}{1620}{The source domain and its integral height}{equation.21.238}{}}
\newlabel{iv:k115:eq:ESP.5@cref}{{[equation][238][21]21.238}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ES.8}{{21.238}{1620}{The source domain and its integral height}{equation.21.238}{}}
\newlabel{iv:k115:eq:ES.8@cref}{{[equation][238][21]21.238}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:rational-source}{{21.238}{1620}{The source domain and its integral height}{equation.21.238}{}}
\newlabel{iv:k115:eq:rational-source@cref}{{[equation][238][21]21.238}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ESP.6}{{21.239}{1620}{The source domain and its integral height}{equation.21.239}{}}
\newlabel{iv:k115:eq:ESP.6@cref}{{[equation][239][21]21.239}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:cartan}{{21.239}{1620}{The source domain and its integral height}{equation.21.239}{}}
\newlabel{iv:k115:eq:cartan@cref}{{[equation][239][21]21.239}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ESP.7}{{21.240}{1620}{The source domain and its integral height}{equation.21.240}{}}
\newlabel{iv:k115:eq:ESP.7@cref}{{[equation][240][21]21.240}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:height}{{21.240}{1620}{The source domain and its integral height}{equation.21.240}{}}
\newlabel{iv:k115:eq:height@cref}{{[equation][240][21]21.240}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:part:endpoints}{{21.5}{1620}{The scalar endpoints and their source and root maps}{section*.1453}{}}
\newlabel{iv:k115:part:endpoints@cref}{{[subsection][5][21]21.5}{[1][1620][]1620}{}{}{}}
\newlabel{iv:k115:eq:ESP.9}{{21.241}{1621}{The scalar endpoints and their source and root maps}{equation.21.241}{}}
\newlabel{iv:k115:eq:ESP.9@cref}{{[equation][241][21]21.241}{[1][1620][]1621}{}{}{}}
\newlabel{iv:k115:eq:ES.9}{{21.241}{1621}{The scalar endpoints and their source and root maps}{equation.21.241}{}}
\newlabel{iv:k115:eq:ES.9@cref}{{[equation][241][21]21.241}{[1][1620][]1621}{}{}{}}
\newlabel{iv:k115:eq:suspension}{{21.241}{1621}{The scalar endpoints and their source and root maps}{equation.21.241}{}}
\newlabel{iv:k115:eq:suspension@cref}{{[equation][241][21]21.241}{[1][1620][]1621}{}{}{}}
\newlabel{iv:k115:eq:ES.10}{{21.242}{1621}{The scalar endpoints and their source and root maps}{equation.21.242}{}}
\newlabel{iv:k115:eq:ES.10@cref}{{[equation][242][21]21.242}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:root-norm}{{21.242}{1621}{The scalar endpoints and their source and root maps}{equation.21.242}{}}
\newlabel{iv:k115:eq:root-norm@cref}{{[equation][242][21]21.242}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:ESP.10}{{21.243}{1621}{The scalar endpoints and their source and root maps}{equation.21.243}{}}
\newlabel{iv:k115:eq:ESP.10@cref}{{[equation][243][21]21.243}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:elliptic-invariant}{{21.243}{1621}{The scalar endpoints and their source and root maps}{equation.21.243}{}}
\newlabel{iv:k115:eq:elliptic-invariant@cref}{{[equation][243][21]21.243}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:endpoint-embeddings}{{21.244}{1621}{The scalar endpoints and their source and root maps}{equation.21.244}{}}
\newlabel{iv:k115:eq:endpoint-embeddings@cref}{{[equation][244][21]21.244}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:endpoint-period-map}{{21.245}{1621}{The scalar endpoints and their source and root maps}{equation.21.245}{}}
\newlabel{iv:k115:eq:endpoint-period-map@cref}{{[equation][245][21]21.245}{[1][1621][]1621}{}{}{}}
\newlabel{iv:k115:eq:ESP.11}{{21.246}{1622}{The scalar endpoints and their source and root maps}{equation.21.246}{}}
\newlabel{iv:k115:eq:ESP.11@cref}{{[equation][246][21]21.246}{[1][1621][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.11}{{21.246}{1622}{The scalar endpoints and their source and root maps}{equation.21.246}{}}
\newlabel{iv:k115:eq:ES.11@cref}{{[equation][246][21]21.246}{[1][1621][]1622}{}{}{}}
\newlabel{iv:k115:eq:primitive-endpoints}{{21.246}{1622}{The scalar endpoints and their source and root maps}{equation.21.246}{}}
\newlabel{iv:k115:eq:primitive-endpoints@cref}{{[equation][246][21]21.246}{[1][1621][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.12}{{21.247}{1622}{The scalar endpoints and their source and root maps}{equation.21.247}{}}
\newlabel{iv:k115:eq:ESP.12@cref}{{[equation][247][21]21.247}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.14}{{21.247}{1622}{The scalar endpoints and their source and root maps}{equation.21.247}{}}
\newlabel{iv:k115:eq:ES.14@cref}{{[equation][247][21]21.247}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:root-cancellation}{{21.247}{1622}{The scalar endpoints and their source and root maps}{equation.21.247}{}}
\newlabel{iv:k115:eq:root-cancellation@cref}{{[equation][247][21]21.247}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:part:family}{{21.5}{1622}{Comparison with the shorter family on every fan}{section*.1455}{}}
\newlabel{iv:k115:part:family@cref}{{[subsection][5][21]21.5}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.13}{{21.248}{1622}{Comparison with the shorter family on every fan}{equation.21.248}{}}
\newlabel{iv:k115:eq:ESP.13@cref}{{[equation][248][21]21.248}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.12}{{21.248}{1622}{Comparison with the shorter family on every fan}{equation.21.248}{}}
\newlabel{iv:k115:eq:ES.12@cref}{{[equation][248][21]21.248}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:rational-root}{{21.248}{1622}{Comparison with the shorter family on every fan}{equation.21.248}{}}
\newlabel{iv:k115:eq:rational-root@cref}{{[equation][248][21]21.248}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.13}{{21.249}{1622}{Comparison with the shorter family on every fan}{equation.21.249}{}}
\newlabel{iv:k115:eq:ES.13@cref}{{[equation][249][21]21.249}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:shorter-arrow}{{21.249}{1622}{Comparison with the shorter family on every fan}{equation.21.249}{}}
\newlabel{iv:k115:eq:shorter-arrow@cref}{{[equation][249][21]21.249}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.14}{{21.250}{1622}{Comparison with the shorter family on every fan}{equation.21.250}{}}
\newlabel{iv:k115:eq:ESP.14@cref}{{[equation][250][21]21.250}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.15}{{21.250}{1622}{Comparison with the shorter family on every fan}{equation.21.250}{}}
\newlabel{iv:k115:eq:ES.15@cref}{{[equation][250][21]21.250}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:shorter-phase}{{21.250}{1622}{Comparison with the shorter family on every fan}{equation.21.250}{}}
\newlabel{iv:k115:eq:shorter-phase@cref}{{[equation][250][21]21.250}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.15}{{21.251}{1622}{Comparison with the shorter family on every fan}{equation.21.251}{}}
\newlabel{iv:k115:eq:ESP.15@cref}{{[equation][251][21]21.251}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.16}{{21.251}{1622}{Comparison with the shorter family on every fan}{equation.21.251}{}}
\newlabel{iv:k115:eq:ES.16@cref}{{[equation][251][21]21.251}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:family-map}{{21.251}{1622}{Comparison with the shorter family on every fan}{equation.21.251}{}}
\newlabel{iv:k115:eq:family-map@cref}{{[equation][251][21]21.251}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.16}{{21.252}{1622}{Comparison with the shorter family on every fan}{equation.21.252}{}}
\newlabel{iv:k115:eq:ESP.16@cref}{{[equation][252][21]21.252}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.17}{{21.252}{1622}{Comparison with the shorter family on every fan}{equation.21.252}{}}
\newlabel{iv:k115:eq:ES.17@cref}{{[equation][252][21]21.252}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:family-square}{{21.252}{1622}{Comparison with the shorter family on every fan}{equation.21.252}{}}
\newlabel{iv:k115:eq:family-square@cref}{{[equation][252][21]21.252}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.17}{{21.253}{1622}{Comparison with the shorter family on every fan}{equation.21.253}{}}
\newlabel{iv:k115:eq:ESP.17@cref}{{[equation][253][21]21.253}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ES.18}{{21.253}{1622}{Comparison with the shorter family on every fan}{equation.21.253}{}}
\newlabel{iv:k115:eq:ES.18@cref}{{[equation][253][21]21.253}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:character-factors}{{21.253}{1622}{Comparison with the shorter family on every fan}{equation.21.253}{}}
\newlabel{iv:k115:eq:character-factors@cref}{{[equation][253][21]21.253}{[1][1622][]1622}{}{}{}}
\newlabel{iv:k115:eq:ESP.18}{{21.254}{1623}{Comparison with the shorter family on every fan}{equation.21.254}{}}
\newlabel{iv:k115:eq:ESP.18@cref}{{[equation][254][21]21.254}{[1][1622][]1623}{}{}{}}
\newlabel{iv:k115:eq:ES.19}{{21.254}{1623}{Comparison with the shorter family on every fan}{equation.21.254}{}}
\newlabel{iv:k115:eq:ES.19@cref}{{[equation][254][21]21.254}{[1][1622][]1623}{}{}{}}
\newlabel{iv:k115:eq:vertex-maps}{{21.254}{1623}{Comparison with the shorter family on every fan}{equation.21.254}{}}
\newlabel{iv:k115:eq:vertex-maps@cref}{{[equation][254][21]21.254}{[1][1622][]1623}{}{}{}}
\newlabel{iv:k115:eq:ESP.19}{{21.255}{1623}{Comparison with the shorter family on every fan}{equation.21.255}{}}
\newlabel{iv:k115:eq:ESP.19@cref}{{[equation][255][21]21.255}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:cox-map}{{21.255}{1623}{Comparison with the shorter family on every fan}{equation.21.255}{}}
\newlabel{iv:k115:eq:cox-map@cref}{{[equation][255][21]21.255}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:ESP.20}{{21.256}{1623}{Comparison with the shorter family on every fan}{equation.21.256}{}}
\newlabel{iv:k115:eq:ESP.20@cref}{{[equation][256][21]21.256}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:ES.20}{{21.256}{1623}{Comparison with the shorter family on every fan}{equation.21.256}{}}
\newlabel{iv:k115:eq:ES.20@cref}{{[equation][256][21]21.256}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:threefold-norm}{{21.256}{1623}{Comparison with the shorter family on every fan}{equation.21.256}{}}
\newlabel{iv:k115:eq:threefold-norm@cref}{{[equation][256][21]21.256}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:projected-norm}{{21.257}{1623}{Comparison with the shorter family on every fan}{equation.21.257}{}}
\newlabel{iv:k115:eq:projected-norm@cref}{{[equation][257][21]21.257}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:ESP.21}{{21.258}{1623}{Comparison with the shorter family on every fan}{equation.21.258}{}}
\newlabel{iv:k115:eq:ESP.21@cref}{{[equation][258][21]21.258}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:cut-products}{{21.258}{1623}{Comparison with the shorter family on every fan}{equation.21.258}{}}
\newlabel{iv:k115:eq:cut-products@cref}{{[equation][258][21]21.258}{[1][1623][]1623}{}{}{}}
\newlabel{iv:k115:eq:ES.21}{{21.259}{1624}{Comparison with the shorter family on every fan}{equation.21.259}{}}
\newlabel{iv:k115:eq:ES.21@cref}{{[equation][259][21]21.259}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:reduced-endpoint}{{21.259}{1624}{Comparison with the shorter family on every fan}{equation.21.259}{}}
\newlabel{iv:k115:eq:reduced-endpoint@cref}{{[equation][259][21]21.259}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:part:page}{{21.5}{1624}{The signed page calculation and primitive characteristic pairs}{section*.1457}{}}
\newlabel{iv:k115:part:page@cref}{{[subsection][5][21]21.5}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ESP.22}{{21.260}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.260}{}}
\newlabel{iv:k115:eq:ESP.22@cref}{{[equation][260][21]21.260}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ES.22}{{21.260}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.260}{}}
\newlabel{iv:k115:eq:ES.22@cref}{{[equation][260][21]21.260}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:page-map}{{21.260}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.260}{}}
\newlabel{iv:k115:eq:page-map@cref}{{[equation][260][21]21.260}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ESP.23}{{21.261}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.261}{}}
\newlabel{iv:k115:eq:ESP.23@cref}{{[equation][261][21]21.261}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ES.23}{{21.261}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.261}{}}
\newlabel{iv:k115:eq:ES.23@cref}{{[equation][261][21]21.261}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:page-square}{{21.261}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.261}{}}
\newlabel{iv:k115:eq:page-square@cref}{{[equation][261][21]21.261}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ESP.24}{{21.262}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.262}{}}
\newlabel{iv:k115:eq:ESP.24@cref}{{[equation][262][21]21.262}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ES.24}{{21.262}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.262}{}}
\newlabel{iv:k115:eq:ES.24@cref}{{[equation][262][21]21.262}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:page-characteristics}{{21.262}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.262}{}}
\newlabel{iv:k115:eq:page-characteristics@cref}{{[equation][262][21]21.262}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ESP.25}{{21.263}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.263}{}}
\newlabel{iv:k115:eq:ESP.25@cref}{{[equation][263][21]21.263}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:signed-origin}{{21.263}{1624}{The signed page calculation and primitive characteristic pairs}{equation.21.263}{}}
\newlabel{iv:k115:eq:signed-origin@cref}{{[equation][263][21]21.263}{[1][1624][]1624}{}{}{}}
\newlabel{iv:k115:eq:ESP.26}{{21.264}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.264}{}}
\newlabel{iv:k115:eq:ESP.26@cref}{{[equation][264][21]21.264}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ES.25}{{21.264}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.264}{}}
\newlabel{iv:k115:eq:ES.25@cref}{{[equation][264][21]21.264}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:physical-pair}{{21.264}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.264}{}}
\newlabel{iv:k115:eq:physical-pair@cref}{{[equation][264][21]21.264}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ES.26}{{21.265}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.265}{}}
\newlabel{iv:k115:eq:ES.26@cref}{{[equation][265][21]21.265}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:primitive-cover-pairings}{{21.265}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.265}{}}
\newlabel{iv:k115:eq:primitive-cover-pairings@cref}{{[equation][265][21]21.265}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ESP.27}{{21.266}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.266}{}}
\newlabel{iv:k115:eq:ESP.27@cref}{{[equation][266][21]21.266}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ES.27}{{21.266}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.266}{}}
\newlabel{iv:k115:eq:ES.27@cref}{{[equation][266][21]21.266}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:primitive-pairs}{{21.266}{1625}{The signed page calculation and primitive characteristic pairs}{equation.21.266}{}}
\newlabel{iv:k115:eq:primitive-pairs@cref}{{[equation][266][21]21.266}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:part:fans}{{21.5}{1625}{The fan algorithm and the integral target equations}{section*.1459}{}}
\newlabel{iv:k115:part:fans@cref}{{[subsection][5][21]21.5}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ESP.28}{{21.267}{1625}{The fan algorithm and the integral target equations}{equation.21.267}{}}
\newlabel{iv:k115:eq:ESP.28@cref}{{[equation][267][21]21.267}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ES.28}{{21.267}{1625}{The fan algorithm and the integral target equations}{equation.21.267}{}}
\newlabel{iv:k115:eq:ES.28@cref}{{[equation][267][21]21.267}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:fan-inputs}{{21.267}{1625}{The fan algorithm and the integral target equations}{equation.21.267}{}}
\newlabel{iv:k115:eq:fan-inputs@cref}{{[equation][267][21]21.267}{[1][1625][]1625}{}{}{}}
\newlabel{iv:k115:eq:ES.29}{{21.268}{1626}{The fan algorithm and the integral target equations}{equation.21.268}{}}
\newlabel{iv:k115:eq:ES.29@cref}{{[equation][268][21]21.268}{[1][1625][]1626}{}{}{}}
\newlabel{iv:k115:eq:fan-seed}{{21.268}{1626}{The fan algorithm and the integral target equations}{equation.21.268}{}}
\newlabel{iv:k115:eq:fan-seed@cref}{{[equation][268][21]21.268}{[1][1625][]1626}{}{}{}}
\newlabel{iv:k115:eq:ES.30}{{21.269}{1626}{The fan algorithm and the integral target equations}{equation.21.269}{}}
\newlabel{iv:k115:eq:ES.30@cref}{{[equation][269][21]21.269}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:fan-target-data}{{21.269}{1626}{The fan algorithm and the integral target equations}{equation.21.269}{}}
\newlabel{iv:k115:eq:fan-target-data@cref}{{[equation][269][21]21.269}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:ESP.29}{{21.270}{1626}{The fan algorithm and the integral target equations}{equation.21.270}{}}
\newlabel{iv:k115:eq:ESP.29@cref}{{[equation][270][21]21.270}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:native-increment}{{21.270}{1626}{The fan algorithm and the integral target equations}{equation.21.270}{}}
\newlabel{iv:k115:eq:native-increment@cref}{{[equation][270][21]21.270}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:ESP.30}{{21.271}{1626}{The fan algorithm and the integral target equations}{equation.21.271}{}}
\newlabel{iv:k115:eq:ESP.30@cref}{{[equation][271][21]21.271}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:prism-system}{{21.271}{1626}{The fan algorithm and the integral target equations}{equation.21.271}{}}
\newlabel{iv:k115:eq:prism-system@cref}{{[equation][271][21]21.271}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:ES.31}{{21.272}{1626}{The fan algorithm and the integral target equations}{equation.21.272}{}}
\newlabel{iv:k115:eq:ES.31@cref}{{[equation][272][21]21.272}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:fan-update}{{21.272}{1626}{The fan algorithm and the integral target equations}{equation.21.272}{}}
\newlabel{iv:k115:eq:fan-update@cref}{{[equation][272][21]21.272}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:ES.32}{{21.273}{1626}{The fan algorithm and the integral target equations}{equation.21.273}{}}
\newlabel{iv:k115:eq:ES.32@cref}{{[equation][273][21]21.273}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:fan-return}{{21.273}{1626}{The fan algorithm and the integral target equations}{equation.21.273}{}}
\newlabel{iv:k115:eq:fan-return@cref}{{[equation][273][21]21.273}{[1][1626][]1626}{}{}{}}
\newlabel{iv:k115:eq:ESP.31}{{21.274}{1627}{The fan algorithm and the integral target equations}{equation.21.274}{}}
\newlabel{iv:k115:eq:ESP.31@cref}{{[equation][274][21]21.274}{[1][1626][]1627}{}{}{}}
\newlabel{iv:k115:eq:ES.33}{{21.274}{1627}{The fan algorithm and the integral target equations}{equation.21.274}{}}
\newlabel{iv:k115:eq:ES.33@cref}{{[equation][274][21]21.274}{[1][1626][]1627}{}{}{}}
\newlabel{iv:k115:eq:vertical-values}{{21.274}{1627}{The fan algorithm and the integral target equations}{equation.21.274}{}}
\newlabel{iv:k115:eq:vertical-values@cref}{{[equation][274][21]21.274}{[1][1626][]1627}{}{}{}}
\newlabel{iv:k115:part:paths}{{21.5}{1627}{All scalar paths and holomorphic closings}{section*.1461}{}}
\newlabel{iv:k115:part:paths@cref}{{[subsection][5][21]21.5}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ES.34}{{21.275}{1627}{All scalar paths and holomorphic closings}{equation.21.275}{}}
\newlabel{iv:k115:eq:ES.34@cref}{{[equation][275][21]21.275}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:winding}{{21.275}{1627}{All scalar paths and holomorphic closings}{equation.21.275}{}}
\newlabel{iv:k115:eq:winding@cref}{{[equation][275][21]21.275}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ESP.32}{{21.276}{1627}{All scalar paths and holomorphic closings}{equation.21.276}{}}
\newlabel{iv:k115:eq:ESP.32@cref}{{[equation][276][21]21.276}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ES.35}{{21.276}{1627}{All scalar paths and holomorphic closings}{equation.21.276}{}}
\newlabel{iv:k115:eq:ES.35@cref}{{[equation][276][21]21.276}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:path-homotopy}{{21.276}{1627}{All scalar paths and holomorphic closings}{equation.21.276}{}}
\newlabel{iv:k115:eq:path-homotopy@cref}{{[equation][276][21]21.276}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ESP.33}{{21.277}{1627}{All scalar paths and holomorphic closings}{equation.21.277}{}}
\newlabel{iv:k115:eq:ESP.33@cref}{{[equation][277][21]21.277}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ES.36}{{21.277}{1627}{All scalar paths and holomorphic closings}{equation.21.277}{}}
\newlabel{iv:k115:eq:ES.36@cref}{{[equation][277][21]21.277}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:annular-family}{{21.277}{1627}{All scalar paths and holomorphic closings}{equation.21.277}{}}
\newlabel{iv:k115:eq:annular-family@cref}{{[equation][277][21]21.277}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ESP.34}{{21.278}{1627}{All scalar paths and holomorphic closings}{equation.21.278}{}}
\newlabel{iv:k115:eq:ESP.34@cref}{{[equation][278][21]21.278}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:ES.37}{{21.278}{1627}{All scalar paths and holomorphic closings}{equation.21.278}{}}
\newlabel{iv:k115:eq:ES.37@cref}{{[equation][278][21]21.278}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:eq:all-returns}{{21.278}{1627}{All scalar paths and holomorphic closings}{equation.21.278}{}}
\newlabel{iv:k115:eq:all-returns@cref}{{[equation][278][21]21.278}{[1][1627][]1627}{}{}{}}
\newlabel{iv:k115:part:images}{{21.5}{1628}{Images and the two mapping-torus orientations}{section*.1463}{}}
\newlabel{iv:k115:part:images@cref}{{[subsection][5][21]21.5}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ESP.35}{{21.279}{1628}{Images and the two mapping-torus orientations}{equation.21.279}{}}
\newlabel{iv:k115:eq:ESP.35@cref}{{[equation][279][21]21.279}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ES.38}{{21.279}{1628}{Images and the two mapping-torus orientations}{equation.21.279}{}}
\newlabel{iv:k115:eq:ES.38@cref}{{[equation][279][21]21.279}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:linear-images}{{21.279}{1628}{Images and the two mapping-torus orientations}{equation.21.279}{}}
\newlabel{iv:k115:eq:linear-images@cref}{{[equation][279][21]21.279}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ES.39}{{21.280}{1628}{Images and the two mapping-torus orientations}{equation.21.280}{}}
\newlabel{iv:k115:eq:ES.39@cref}{{[equation][280][21]21.280}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:M2-image}{{21.280}{1628}{Images and the two mapping-torus orientations}{equation.21.280}{}}
\newlabel{iv:k115:eq:M2-image@cref}{{[equation][280][21]21.280}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ESP.36}{{21.281}{1628}{Images and the two mapping-torus orientations}{equation.21.281}{}}
\newlabel{iv:k115:eq:ESP.36@cref}{{[equation][281][21]21.281}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ES.40}{{21.281}{1628}{Images and the two mapping-torus orientations}{equation.21.281}{}}
\newlabel{iv:k115:eq:ES.40@cref}{{[equation][281][21]21.281}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:M6-generator}{{21.281}{1628}{Images and the two mapping-torus orientations}{equation.21.281}{}}
\newlabel{iv:k115:eq:M6-generator@cref}{{[equation][281][21]21.281}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:ESP.37}{{21.282}{1628}{Images and the two mapping-torus orientations}{equation.21.282}{}}
\newlabel{iv:k115:eq:ESP.37@cref}{{[equation][282][21]21.282}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k115:eq:mapping-torus}{{21.282}{1628}{Images and the two mapping-torus orientations}{equation.21.282}{}}
\newlabel{iv:k115:eq:mapping-torus@cref}{{[equation][282][21]21.282}{[1][1628][]1628}{}{}{}}
\newlabel{night:P3K.116}{{21.6}{1628}{The twelve unselected-cusp returns of the marked source}{theorem.21.6}{}}
\newlabel{night:P3K.116@cref}{{[theorem][6][21]21.6}{[1][1628][]1628}{}{}{}}
\newlabel{iv:k116:part:source}{{21.6}{1629}{The source, its rational chart and marked cover}{section*.1465}{}}
\newlabel{iv:k116:part:source@cref}{{[subsection][6][21]21.6}{[1][1629][]1629}{}{}{}}
\newlabel{iv:k116:eq:O45.1}{{21.283}{1629}{The source, its rational chart and marked cover}{equation.21.283}{}}
\newlabel{iv:k116:eq:O45.1@cref}{{[equation][283][21]21.283}{[1][1629][]1629}{}{}{}}
\newlabel{iv:k116:eq:O45R.1}{{21.283}{1629}{The source, its rational chart and marked cover}{equation.21.283}{}}
\newlabel{iv:k116:eq:O45R.1@cref}{{[equation][283][21]21.283}{[1][1629][]1629}{}{}{}}
\newlabel{iv:k116:eq:O45P.1}{{21.283}{1629}{The source, its rational chart and marked cover}{equation.21.283}{}}
\newlabel{iv:k116:eq:O45P.1@cref}{{[equation][283][21]21.283}{[1][1629][]1629}{}{}{}}
\newlabel{iv:k116:eq:O45.2}{{21.284}{1629}{The source, its rational chart and marked cover}{equation.21.284}{}}
\newlabel{iv:k116:eq:O45.2@cref}{{[equation][284][21]21.284}{[1][1629][]1629}{}{}{}}
\newlabel{iv:k116:eq:O45P.2}{{21.285}{1630}{The source, its rational chart and marked cover}{equation.21.285}{}}
\newlabel{iv:k116:eq:O45P.2@cref}{{[equation][285][21]21.285}{[1][1629][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.3}{{21.286}{1630}{The source, its rational chart and marked cover}{equation.21.286}{}}
\newlabel{iv:k116:eq:O45.3@cref}{{[equation][286][21]21.286}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45R.4}{{21.286}{1630}{The source, its rational chart and marked cover}{equation.21.286}{}}
\newlabel{iv:k116:eq:O45R.4@cref}{{[equation][286][21]21.286}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45P.3}{{21.286}{1630}{The source, its rational chart and marked cover}{equation.21.286}{}}
\newlabel{iv:k116:eq:O45P.3@cref}{{[equation][286][21]21.286}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45R.2}{{21.287}{1630}{The source, its rational chart and marked cover}{equation.21.287}{}}
\newlabel{iv:k116:eq:O45R.2@cref}{{[equation][287][21]21.287}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.4}{{21.288}{1630}{The source, its rational chart and marked cover}{equation.21.288}{}}
\newlabel{iv:k116:eq:O45.4@cref}{{[equation][288][21]21.288}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45R.3}{{21.288}{1630}{The source, its rational chart and marked cover}{equation.21.288}{}}
\newlabel{iv:k116:eq:O45R.3@cref}{{[equation][288][21]21.288}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45P.4}{{21.288}{1630}{The source, its rational chart and marked cover}{equation.21.288}{}}
\newlabel{iv:k116:eq:O45P.4@cref}{{[equation][288][21]21.288}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.5}{{21.289}{1630}{The source, its rational chart and marked cover}{equation.21.289}{}}
\newlabel{iv:k116:eq:O45.5@cref}{{[equation][289][21]21.289}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45R.5}{{21.289}{1630}{The source, its rational chart and marked cover}{equation.21.289}{}}
\newlabel{iv:k116:eq:O45R.5@cref}{{[equation][289][21]21.289}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45P.5}{{21.289}{1630}{The source, its rational chart and marked cover}{equation.21.289}{}}
\newlabel{iv:k116:eq:O45P.5@cref}{{[equation][289][21]21.289}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.6}{{21.290}{1630}{The source, its rational chart and marked cover}{equation.21.290}{}}
\newlabel{iv:k116:eq:O45.6@cref}{{[equation][290][21]21.290}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45R.6}{{21.290}{1630}{The source, its rational chart and marked cover}{equation.21.290}{}}
\newlabel{iv:k116:eq:O45R.6@cref}{{[equation][290][21]21.290}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45P.6}{{21.290}{1630}{The source, its rational chart and marked cover}{equation.21.290}{}}
\newlabel{iv:k116:eq:O45P.6@cref}{{[equation][290][21]21.290}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.7}{{21.291}{1630}{The source, its rational chart and marked cover}{equation.21.291}{}}
\newlabel{iv:k116:eq:O45.7@cref}{{[equation][291][21]21.291}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45P.7}{{21.291}{1630}{The source, its rational chart and marked cover}{equation.21.291}{}}
\newlabel{iv:k116:eq:O45P.7@cref}{{[equation][291][21]21.291}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:eq:O45.8}{{21.292}{1630}{The source, its rational chart and marked cover}{equation.21.292}{}}
\newlabel{iv:k116:eq:O45.8@cref}{{[equation][292][21]21.292}{[1][1630][]1630}{}{}{}}
\newlabel{iv:k116:part:boundary}{{21.6}{1631}{The boundary points and marked loops}{section*.1467}{}}
\newlabel{iv:k116:part:boundary@cref}{{[subsection][6][21]21.6}{[1][1630][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.9}{{21.293}{1631}{The boundary points and marked loops}{equation.21.293}{}}
\newlabel{iv:k116:eq:O45.9@cref}{{[equation][293][21]21.293}{[1][1630][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.10}{{21.293}{1631}{The boundary points and marked loops}{equation.21.293}{}}
\newlabel{iv:k116:eq:O45.10@cref}{{[equation][293][21]21.293}{[1][1630][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45P.8}{{21.293}{1631}{The boundary points and marked loops}{equation.21.293}{}}
\newlabel{iv:k116:eq:O45P.8@cref}{{[equation][293][21]21.293}{[1][1630][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45R.7}{{21.294}{1631}{The boundary points and marked loops}{equation.21.294}{}}
\newlabel{iv:k116:eq:O45R.7@cref}{{[equation][294][21]21.294}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.11}{{21.295}{1631}{The boundary points and marked loops}{equation.21.295}{}}
\newlabel{iv:k116:eq:O45.11@cref}{{[equation][295][21]21.295}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.12}{{21.296}{1631}{The boundary points and marked loops}{equation.21.296}{}}
\newlabel{iv:k116:eq:O45.12@cref}{{[equation][296][21]21.296}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.13}{{21.297}{1631}{The boundary points and marked loops}{equation.21.297}{}}
\newlabel{iv:k116:eq:O45.13@cref}{{[equation][297][21]21.297}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:part:cusp}{{21.6}{1631}{The unselected cusp and source translation}{section*.1469}{}}
\newlabel{iv:k116:part:cusp@cref}{{[subsection][6][21]21.6}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.14}{{21.298}{1631}{The unselected cusp and source translation}{equation.21.298}{}}
\newlabel{iv:k116:eq:O45.14@cref}{{[equation][298][21]21.298}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45R.8}{{21.298}{1631}{The unselected cusp and source translation}{equation.21.298}{}}
\newlabel{iv:k116:eq:O45R.8@cref}{{[equation][298][21]21.298}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45P.9}{{21.298}{1631}{The unselected cusp and source translation}{equation.21.298}{}}
\newlabel{iv:k116:eq:O45P.9@cref}{{[equation][298][21]21.298}{[1][1631][]1631}{}{}{}}
\newlabel{iv:k116:eq:O45.15}{{21.299}{1632}{The unselected cusp and source translation}{equation.21.299}{}}
\newlabel{iv:k116:eq:O45.15@cref}{{[equation][299][21]21.299}{[1][1631][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.9}{{21.299}{1632}{The unselected cusp and source translation}{equation.21.299}{}}
\newlabel{iv:k116:eq:O45R.9@cref}{{[equation][299][21]21.299}{[1][1631][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.10}{{21.299}{1632}{The unselected cusp and source translation}{equation.21.299}{}}
\newlabel{iv:k116:eq:O45P.10@cref}{{[equation][299][21]21.299}{[1][1631][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45.16}{{21.300}{1632}{The unselected cusp and source translation}{equation.21.300}{}}
\newlabel{iv:k116:eq:O45.16@cref}{{[equation][300][21]21.300}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.10}{{21.300}{1632}{The unselected cusp and source translation}{equation.21.300}{}}
\newlabel{iv:k116:eq:O45R.10@cref}{{[equation][300][21]21.300}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.11}{{21.300}{1632}{The unselected cusp and source translation}{equation.21.300}{}}
\newlabel{iv:k116:eq:O45P.11@cref}{{[equation][300][21]21.300}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45.17}{{21.301}{1632}{The unselected cusp and source translation}{equation.21.301}{}}
\newlabel{iv:k116:eq:O45.17@cref}{{[equation][301][21]21.301}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.11}{{21.301}{1632}{The unselected cusp and source translation}{equation.21.301}{}}
\newlabel{iv:k116:eq:O45R.11@cref}{{[equation][301][21]21.301}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.12}{{21.301}{1632}{The unselected cusp and source translation}{equation.21.301}{}}
\newlabel{iv:k116:eq:O45P.12@cref}{{[equation][301][21]21.301}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.12}{{21.302}{1632}{The unselected cusp and source translation}{equation.21.302}{}}
\newlabel{iv:k116:eq:O45R.12@cref}{{[equation][302][21]21.302}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.13}{{21.302}{1632}{The unselected cusp and source translation}{equation.21.302}{}}
\newlabel{iv:k116:eq:O45P.13@cref}{{[equation][302][21]21.302}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:part:line}{{21.6}{1632}{The point line and its two cusp frames}{section*.1471}{}}
\newlabel{iv:k116:part:line@cref}{{[subsection][6][21]21.6}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45.18}{{21.303}{1632}{The point line and its two cusp frames}{equation.21.303}{}}
\newlabel{iv:k116:eq:O45.18@cref}{{[equation][303][21]21.303}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45.19}{{21.303}{1632}{The point line and its two cusp frames}{equation.21.303}{}}
\newlabel{iv:k116:eq:O45.19@cref}{{[equation][303][21]21.303}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.13}{{21.303}{1632}{The point line and its two cusp frames}{equation.21.303}{}}
\newlabel{iv:k116:eq:O45R.13@cref}{{[equation][303][21]21.303}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.14}{{21.303}{1632}{The point line and its two cusp frames}{equation.21.303}{}}
\newlabel{iv:k116:eq:O45P.14@cref}{{[equation][303][21]21.303}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.15}{{21.304}{1632}{The point line and its two cusp frames}{equation.21.304}{}}
\newlabel{iv:k116:eq:O45P.15@cref}{{[equation][304][21]21.304}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45R.14}{{21.305}{1632}{The point line and its two cusp frames}{equation.21.305}{}}
\newlabel{iv:k116:eq:O45R.14@cref}{{[equation][305][21]21.305}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45P.16}{{21.305}{1632}{The point line and its two cusp frames}{equation.21.305}{}}
\newlabel{iv:k116:eq:O45P.16@cref}{{[equation][305][21]21.305}{[1][1632][]1632}{}{}{}}
\newlabel{iv:k116:eq:O45.21}{{21.306}{1633}{The point line and its two cusp frames}{equation.21.306}{}}
\newlabel{iv:k116:eq:O45.21@cref}{{[equation][306][21]21.306}{[1][1632][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45R.15}{{21.306}{1633}{The point line and its two cusp frames}{equation.21.306}{}}
\newlabel{iv:k116:eq:O45R.15@cref}{{[equation][306][21]21.306}{[1][1632][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45P.17}{{21.306}{1633}{The point line and its two cusp frames}{equation.21.306}{}}
\newlabel{iv:k116:eq:O45P.17@cref}{{[equation][306][21]21.306}{[1][1632][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45.22}{{21.307}{1633}{The point line and its two cusp frames}{equation.21.307}{}}
\newlabel{iv:k116:eq:O45.22@cref}{{[equation][307][21]21.307}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45R.16}{{21.307}{1633}{The point line and its two cusp frames}{equation.21.307}{}}
\newlabel{iv:k116:eq:O45R.16@cref}{{[equation][307][21]21.307}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45P.18}{{21.307}{1633}{The point line and its two cusp frames}{equation.21.307}{}}
\newlabel{iv:k116:eq:O45P.18@cref}{{[equation][307][21]21.307}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45.23}{{21.308}{1633}{The point line and its two cusp frames}{equation.21.308}{}}
\newlabel{iv:k116:eq:O45.23@cref}{{[equation][308][21]21.308}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45R.17}{{21.308}{1633}{The point line and its two cusp frames}{equation.21.308}{}}
\newlabel{iv:k116:eq:O45R.17@cref}{{[equation][308][21]21.308}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45P.19}{{21.308}{1633}{The point line and its two cusp frames}{equation.21.308}{}}
\newlabel{iv:k116:eq:O45P.19@cref}{{[equation][308][21]21.308}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:part:infinity}{{21.6}{1633}{The integral source lattice and infinity attachment}{section*.1473}{}}
\newlabel{iv:k116:part:infinity@cref}{{[subsection][6][21]21.6}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45P.20}{{21.309}{1633}{The integral source lattice and infinity attachment}{equation.21.309}{}}
\newlabel{iv:k116:eq:O45P.20@cref}{{[equation][309][21]21.309}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:source-Gram}{{21.310}{1633}{The integral source lattice and infinity attachment}{equation.21.310}{}}
\newlabel{iv:k116:eq:source-Gram@cref}{{[equation][310][21]21.310}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:source-basis-inverse}{{21.311}{1633}{The integral source lattice and infinity attachment}{equation.21.311}{}}
\newlabel{iv:k116:eq:source-basis-inverse@cref}{{[equation][311][21]21.311}{[1][1633][]1633}{}{}{}}
\newlabel{iv:k116:eq:O45R.18}{{21.312}{1634}{The integral source lattice and infinity attachment}{equation.21.312}{}}
\newlabel{iv:k116:eq:O45R.18@cref}{{[equation][312][21]21.312}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45P.21}{{21.312}{1634}{The integral source lattice and infinity attachment}{equation.21.312}{}}
\newlabel{iv:k116:eq:O45P.21@cref}{{[equation][312][21]21.312}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45.20}{{21.313}{1634}{The integral source lattice and infinity attachment}{equation.21.313}{}}
\newlabel{iv:k116:eq:O45.20@cref}{{[equation][313][21]21.313}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.19}{{21.313}{1634}{The integral source lattice and infinity attachment}{equation.21.313}{}}
\newlabel{iv:k116:eq:O45R.19@cref}{{[equation][313][21]21.313}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45P.22}{{21.313}{1634}{The integral source lattice and infinity attachment}{equation.21.313}{}}
\newlabel{iv:k116:eq:O45P.22@cref}{{[equation][313][21]21.313}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:initial-comparison}{{21.314}{1634}{The integral source lattice and infinity attachment}{equation.21.314}{}}
\newlabel{iv:k116:eq:initial-comparison@cref}{{[equation][314][21]21.314}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.25}{{21.315}{1634}{The integral source lattice and infinity attachment}{equation.21.315}{}}
\newlabel{iv:k116:eq:O45R.25@cref}{{[equation][315][21]21.315}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.27}{{21.315}{1634}{The integral source lattice and infinity attachment}{equation.21.315}{}}
\newlabel{iv:k116:eq:O45R.27@cref}{{[equation][315][21]21.315}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45P.23}{{21.315}{1634}{The integral source lattice and infinity attachment}{equation.21.315}{}}
\newlabel{iv:k116:eq:O45P.23@cref}{{[equation][315][21]21.315}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.26}{{21.316}{1634}{The integral source lattice and infinity attachment}{equation.21.316}{}}
\newlabel{iv:k116:eq:O45R.26@cref}{{[equation][316][21]21.316}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45P.24}{{21.316}{1634}{The integral source lattice and infinity attachment}{equation.21.316}{}}
\newlabel{iv:k116:eq:O45P.24@cref}{{[equation][316][21]21.316}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.28}{{21.317}{1634}{The integral source lattice and infinity attachment}{equation.21.317}{}}
\newlabel{iv:k116:eq:O45R.28@cref}{{[equation][317][21]21.317}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45.28}{{21.317}{1634}{The integral source lattice and infinity attachment}{equation.21.317}{}}
\newlabel{iv:k116:eq:O45.28@cref}{{[equation][317][21]21.317}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45.29}{{21.318}{1634}{The integral source lattice and infinity attachment}{equation.21.318}{}}
\newlabel{iv:k116:eq:O45.29@cref}{{[equation][318][21]21.318}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45R.29}{{21.318}{1634}{The integral source lattice and infinity attachment}{equation.21.318}{}}
\newlabel{iv:k116:eq:O45R.29@cref}{{[equation][318][21]21.318}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45P.25}{{21.318}{1634}{The integral source lattice and infinity attachment}{equation.21.318}{}}
\newlabel{iv:k116:eq:O45P.25@cref}{{[equation][318][21]21.318}{[1][1634][]1634}{}{}{}}
\newlabel{iv:k116:eq:O45.30}{{21.319}{1635}{The integral source lattice and infinity attachment}{equation.21.319}{}}
\newlabel{iv:k116:eq:O45.30@cref}{{[equation][319][21]21.319}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.30}{{21.319}{1635}{The integral source lattice and infinity attachment}{equation.21.319}{}}
\newlabel{iv:k116:eq:O45R.30@cref}{{[equation][319][21]21.319}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.26}{{21.319}{1635}{The integral source lattice and infinity attachment}{equation.21.319}{}}
\newlabel{iv:k116:eq:O45P.26@cref}{{[equation][319][21]21.319}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.31}{{21.320}{1635}{The integral source lattice and infinity attachment}{equation.21.320}{}}
\newlabel{iv:k116:eq:O45.31@cref}{{[equation][320][21]21.320}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.31}{{21.320}{1635}{The integral source lattice and infinity attachment}{equation.21.320}{}}
\newlabel{iv:k116:eq:O45R.31@cref}{{[equation][320][21]21.320}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.27}{{21.320}{1635}{The integral source lattice and infinity attachment}{equation.21.320}{}}
\newlabel{iv:k116:eq:O45P.27@cref}{{[equation][320][21]21.320}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:part:selected-cap}{{21.6}{1635}{The selected fan and ordinary cap}{section*.1475}{}}
\newlabel{iv:k116:part:selected-cap@cref}{{[subsection][6][21]21.6}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.24}{{21.321}{1635}{The selected fan and ordinary cap}{equation.21.321}{}}
\newlabel{iv:k116:eq:O45.24@cref}{{[equation][321][21]21.321}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.20}{{21.321}{1635}{The selected fan and ordinary cap}{equation.21.321}{}}
\newlabel{iv:k116:eq:O45R.20@cref}{{[equation][321][21]21.321}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.28}{{21.321}{1635}{The selected fan and ordinary cap}{equation.21.321}{}}
\newlabel{iv:k116:eq:O45P.28@cref}{{[equation][321][21]21.321}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.25}{{21.322}{1635}{The selected fan and ordinary cap}{equation.21.322}{}}
\newlabel{iv:k116:eq:O45.25@cref}{{[equation][322][21]21.322}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.21}{{21.322}{1635}{The selected fan and ordinary cap}{equation.21.322}{}}
\newlabel{iv:k116:eq:O45R.21@cref}{{[equation][322][21]21.322}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.29}{{21.322}{1635}{The selected fan and ordinary cap}{equation.21.322}{}}
\newlabel{iv:k116:eq:O45P.29@cref}{{[equation][322][21]21.322}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.26}{{21.323}{1635}{The selected fan and ordinary cap}{equation.21.323}{}}
\newlabel{iv:k116:eq:O45.26@cref}{{[equation][323][21]21.323}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.22}{{21.323}{1635}{The selected fan and ordinary cap}{equation.21.323}{}}
\newlabel{iv:k116:eq:O45R.22@cref}{{[equation][323][21]21.323}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.23}{{21.323}{1635}{The selected fan and ordinary cap}{equation.21.323}{}}
\newlabel{iv:k116:eq:O45R.23@cref}{{[equation][323][21]21.323}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.30}{{21.323}{1635}{The selected fan and ordinary cap}{equation.21.323}{}}
\newlabel{iv:k116:eq:O45P.30@cref}{{[equation][323][21]21.323}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.27}{{21.324}{1635}{The selected fan and ordinary cap}{equation.21.324}{}}
\newlabel{iv:k116:eq:O45.27@cref}{{[equation][324][21]21.324}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45R.24}{{21.324}{1635}{The selected fan and ordinary cap}{equation.21.324}{}}
\newlabel{iv:k116:eq:O45R.24@cref}{{[equation][324][21]21.324}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.31}{{21.324}{1635}{The selected fan and ordinary cap}{equation.21.324}{}}
\newlabel{iv:k116:eq:O45P.31@cref}{{[equation][324][21]21.324}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45P.32}{{21.325}{1635}{The selected fan and ordinary cap}{equation.21.325}{}}
\newlabel{iv:k116:eq:O45P.32@cref}{{[equation][325][21]21.325}{[1][1635][]1635}{}{}{}}
\newlabel{iv:k116:eq:O45.32}{{21.326}{1636}{The selected fan and ordinary cap}{equation.21.326}{}}
\newlabel{iv:k116:eq:O45.32@cref}{{[equation][326][21]21.326}{[1][1636][]1636}{}{}{}}
\newlabel{iv:k116:eq:O45R.32}{{21.326}{1636}{The selected fan and ordinary cap}{equation.21.326}{}}
\newlabel{iv:k116:eq:O45R.32@cref}{{[equation][326][21]21.326}{[1][1636][]1636}{}{}{}}
\newlabel{iv:k116:eq:O45P.33}{{21.326}{1636}{The selected fan and ordinary cap}{equation.21.326}{}}
\newlabel{iv:k116:eq:O45P.33@cref}{{[equation][326][21]21.326}{[1][1636][]1636}{}{}{}}
\newlabel{iv:k116:part:disc}{{21.6}{1636}{The sphere fibres and compact disc extension}{section*.1477}{}}
\newlabel{iv:k116:part:disc@cref}{{[subsection][6][21]21.6}{[1][1636][]1636}{}{}{}}
\newlabel{night:P3K.117}{{21.7}{1637}{Returns around a selected cusp}{theorem.21.7}{}}
\newlabel{night:P3K.117@cref}{{[theorem][7][21]21.7}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:SCP45.1}{{21.327}{1637}{Returns around a selected cusp}{equation.21.327}{}}
\newlabel{iv:k117:eq:SCP45.1@cref}{{[equation][327][21]21.327}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:CR45.1}{{21.327}{1637}{Returns around a selected cusp}{equation.21.327}{}}
\newlabel{iv:k117:eq:CR45.1@cref}{{[equation][327][21]21.327}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:CP45.1}{{21.327}{1637}{Returns around a selected cusp}{equation.21.327}{}}
\newlabel{iv:k117:eq:CP45.1@cref}{{[equation][327][21]21.327}{[1][1637][]1637}{}{}{}}
\newlabel{layout:IV:12}{{21.327}{1637}{Returns around a selected cusp}{equation.21.327}{}}
\newlabel{layout:IV:12@cref}{{[equation][327][21]21.327}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:source}{{21.327}{1637}{Returns around a selected cusp}{equation.21.327}{}}
\newlabel{iv:k117:eq:source@cref}{{[equation][327][21]21.327}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:parameter}{{21.328}{1637}{Returns around a selected cusp}{equation.21.328}{}}
\newlabel{iv:k117:eq:parameter@cref}{{[equation][328][21]21.328}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:suspension}{{21.329}{1637}{Returns around a selected cusp}{equation.21.329}{}}
\newlabel{iv:k117:eq:suspension@cref}{{[equation][329][21]21.329}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:initial}{{21.330}{1637}{Returns around a selected cusp}{equation.21.330}{}}
\newlabel{iv:k117:eq:initial@cref}{{[equation][330][21]21.330}{[1][1637][]1637}{}{}{}}
\newlabel{iv:k117:eq:vertical}{{21.331}{1638}{Returns around a selected cusp}{equation.21.331}{}}
\newlabel{iv:k117:eq:vertical@cref}{{[equation][331][21]21.331}{[1][1637][]1638}{}{}{}}
\newlabel{iv:k117:eq:periods}{{21.332}{1638}{Returns around a selected cusp}{equation.21.332}{}}
\newlabel{iv:k117:eq:periods@cref}{{[equation][332][21]21.332}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:atoms}{{21.333}{1638}{Returns around a selected cusp}{equation.21.333}{}}
\newlabel{iv:k117:eq:atoms@cref}{{[equation][333][21]21.333}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:seed}{{21.334}{1638}{Returns around a selected cusp}{equation.21.334}{}}
\newlabel{iv:k117:eq:seed@cref}{{[equation][334][21]21.334}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:parents}{{21.335}{1638}{Returns around a selected cusp}{equation.21.335}{}}
\newlabel{iv:k117:eq:parents@cref}{{[equation][335][21]21.335}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:reset}{{21.336}{1638}{Returns around a selected cusp}{equation.21.336}{}}
\newlabel{iv:k117:eq:reset@cref}{{[equation][336][21]21.336}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:prism}{{21.337}{1638}{Returns around a selected cusp}{equation.21.337}{}}
\newlabel{iv:k117:eq:prism@cref}{{[equation][337][21]21.337}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:eq:solution}{{21.338}{1638}{Returns around a selected cusp}{equation.21.338}{}}
\newlabel{iv:k117:eq:solution@cref}{{[equation][338][21]21.338}{[1][1638][]1638}{}{}{}}
\newlabel{iv:k117:part:source}{{21.7}{1639}{The source parameter and its height}{section*.1479}{}}
\newlabel{iv:k117:part:source@cref}{{[subsection][7][21]21.7}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SCP45.2}{{21.339}{1639}{The source parameter and its height}{equation.21.339}{}}
\newlabel{iv:k117:eq:SCP45.2@cref}{{[equation][339][21]21.339}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.1}{{21.339}{1639}{The source parameter and its height}{equation.21.339}{}}
\newlabel{iv:k117:eq:SC45.1@cref}{{[equation][339][21]21.339}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:CR45.2}{{21.340}{1639}{The source parameter and its height}{equation.21.340}{}}
\newlabel{iv:k117:eq:CR45.2@cref}{{[equation][340][21]21.340}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.2}{{21.340}{1639}{The source parameter and its height}{equation.21.340}{}}
\newlabel{iv:k117:eq:SC45.2@cref}{{[equation][340][21]21.340}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:CR45.5}{{21.341}{1639}{The source parameter and its height}{equation.21.341}{}}
\newlabel{iv:k117:eq:CR45.5@cref}{{[equation][341][21]21.341}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.3}{{21.341}{1639}{The source parameter and its height}{equation.21.341}{}}
\newlabel{iv:k117:eq:SC45.3@cref}{{[equation][341][21]21.341}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SCP45.3}{{21.342}{1639}{The source parameter and its height}{equation.21.342}{}}
\newlabel{iv:k117:eq:SCP45.3@cref}{{[equation][342][21]21.342}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:CP45.3}{{21.342}{1639}{The source parameter and its height}{equation.21.342}{}}
\newlabel{iv:k117:eq:CP45.3@cref}{{[equation][342][21]21.342}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.4}{{21.343}{1639}{The source parameter and its height}{equation.21.343}{}}
\newlabel{iv:k117:eq:SC45.4@cref}{{[equation][343][21]21.343}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SCP45.4}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{iv:k117:eq:SCP45.4@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:CR45.3}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{iv:k117:eq:CR45.3@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:CP45.2}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{iv:k117:eq:CP45.2@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{layout:IV:8}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{layout:IV:8@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{layout:IV:9}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{layout:IV:9@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.5}{{21.344}{1639}{The source parameter and its height}{equation.21.344}{}}
\newlabel{iv:k117:eq:SC45.5@cref}{{[equation][344][21]21.344}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.6}{{21.345}{1639}{The source parameter and its height}{equation.21.345}{}}
\newlabel{iv:k117:eq:SC45.6@cref}{{[equation][345][21]21.345}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:part:normalization}{{21.7}{1639}{Normalization and source translation}{section*.1481}{}}
\newlabel{iv:k117:part:normalization@cref}{{[subsection][7][21]21.7}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SCP45.5}{{21.346}{1639}{Normalization and source translation}{equation.21.346}{}}
\newlabel{iv:k117:eq:SCP45.5@cref}{{[equation][346][21]21.346}{[1][1639][]1639}{}{}{}}
\newlabel{layout:IV:4}{{21.346}{1639}{Normalization and source translation}{equation.21.346}{}}
\newlabel{layout:IV:4@cref}{{[equation][346][21]21.346}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.7}{{21.346}{1639}{Normalization and source translation}{equation.21.346}{}}
\newlabel{iv:k117:eq:SC45.7@cref}{{[equation][346][21]21.346}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SCP45.6}{{21.347}{1639}{Normalization and source translation}{equation.21.347}{}}
\newlabel{iv:k117:eq:SCP45.6@cref}{{[equation][347][21]21.347}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:SC45.8}{{21.347}{1639}{Normalization and source translation}{equation.21.347}{}}
\newlabel{iv:k117:eq:SC45.8@cref}{{[equation][347][21]21.347}{[1][1639][]1639}{}{}{}}
\newlabel{iv:k117:eq:chord}{{21.348}{1640}{Normalization and source translation}{equation.21.348}{}}
\newlabel{iv:k117:eq:chord@cref}{{[equation][348][21]21.348}{[1][1639][]1640}{}{}{}}
\newlabel{iv:k117:eq:C45.11}{{21.349}{1640}{Normalization and source translation}{equation.21.349}{}}
\newlabel{iv:k117:eq:C45.11@cref}{{[equation][349][21]21.349}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.7}{{21.349}{1640}{Normalization and source translation}{equation.21.349}{}}
\newlabel{iv:k117:eq:SCP45.7@cref}{{[equation][349][21]21.349}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CR45.13}{{21.349}{1640}{Normalization and source translation}{equation.21.349}{}}
\newlabel{iv:k117:eq:CR45.13@cref}{{[equation][349][21]21.349}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.9}{{21.349}{1640}{Normalization and source translation}{equation.21.349}{}}
\newlabel{iv:k117:eq:SC45.9@cref}{{[equation][349][21]21.349}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.8}{{21.350}{1640}{Normalization and source translation}{equation.21.350}{}}
\newlabel{iv:k117:eq:SCP45.8@cref}{{[equation][350][21]21.350}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.9}{{21.351}{1640}{Normalization and source translation}{equation.21.351}{}}
\newlabel{iv:k117:eq:SCP45.9@cref}{{[equation][351][21]21.351}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.10}{{21.351}{1640}{Normalization and source translation}{equation.21.351}{}}
\newlabel{iv:k117:eq:SC45.10@cref}{{[equation][351][21]21.351}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:C45.15}{{21.352}{1640}{Normalization and source translation}{equation.21.352}{}}
\newlabel{iv:k117:eq:C45.15@cref}{{[equation][352][21]21.352}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.10}{{21.352}{1640}{Normalization and source translation}{equation.21.352}{}}
\newlabel{iv:k117:eq:SCP45.10@cref}{{[equation][352][21]21.352}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CR45.14}{{21.352}{1640}{Normalization and source translation}{equation.21.352}{}}
\newlabel{iv:k117:eq:CR45.14@cref}{{[equation][352][21]21.352}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CP45.17}{{21.352}{1640}{Normalization and source translation}{equation.21.352}{}}
\newlabel{iv:k117:eq:CP45.17@cref}{{[equation][352][21]21.352}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.11}{{21.352}{1640}{Normalization and source translation}{equation.21.352}{}}
\newlabel{iv:k117:eq:SC45.11@cref}{{[equation][352][21]21.352}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:part:point}{{21.7}{1640}{The point line and its doubling functions}{section*.1483}{}}
\newlabel{iv:k117:part:point@cref}{{[subsection][7][21]21.7}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.11}{{21.353}{1640}{The point line and its doubling functions}{equation.21.353}{}}
\newlabel{iv:k117:eq:SCP45.11@cref}{{[equation][353][21]21.353}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.12}{{21.353}{1640}{The point line and its doubling functions}{equation.21.353}{}}
\newlabel{iv:k117:eq:SC45.12@cref}{{[equation][353][21]21.353}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CR45.15}{{21.354}{1640}{The point line and its doubling functions}{equation.21.354}{}}
\newlabel{iv:k117:eq:CR45.15@cref}{{[equation][354][21]21.354}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CP45.14}{{21.354}{1640}{The point line and its doubling functions}{equation.21.354}{}}
\newlabel{iv:k117:eq:CP45.14@cref}{{[equation][354][21]21.354}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.13}{{21.354}{1640}{The point line and its doubling functions}{equation.21.354}{}}
\newlabel{iv:k117:eq:SC45.13@cref}{{[equation][354][21]21.354}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.12}{{21.355}{1640}{The point line and its doubling functions}{equation.21.355}{}}
\newlabel{iv:k117:eq:SCP45.12@cref}{{[equation][355][21]21.355}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SC45.14}{{21.356}{1640}{The point line and its doubling functions}{equation.21.356}{}}
\newlabel{iv:k117:eq:SC45.14@cref}{{[equation][356][21]21.356}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:CR45.16}{{21.357}{1640}{The point line and its doubling functions}{equation.21.357}{}}
\newlabel{iv:k117:eq:CR45.16@cref}{{[equation][357][21]21.357}{[1][1640][]1640}{}{}{}}
\newlabel{iv:k117:eq:SCP45.13}{{21.358}{1641}{The point line and its doubling functions}{equation.21.358}{}}
\newlabel{iv:k117:eq:SCP45.13@cref}{{[equation][358][21]21.358}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.15}{{21.358}{1641}{The point line and its doubling functions}{equation.21.358}{}}
\newlabel{iv:k117:eq:SC45.15@cref}{{[equation][358][21]21.358}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:C45.13}{{21.359}{1641}{The point line and its doubling functions}{equation.21.359}{}}
\newlabel{iv:k117:eq:C45.13@cref}{{[equation][359][21]21.359}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:SCP45.14}{{21.359}{1641}{The point line and its doubling functions}{equation.21.359}{}}
\newlabel{iv:k117:eq:SCP45.14@cref}{{[equation][359][21]21.359}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:CR45.17}{{21.359}{1641}{The point line and its doubling functions}{equation.21.359}{}}
\newlabel{iv:k117:eq:CR45.17@cref}{{[equation][359][21]21.359}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:CP45.15}{{21.359}{1641}{The point line and its doubling functions}{equation.21.359}{}}
\newlabel{iv:k117:eq:CP45.15@cref}{{[equation][359][21]21.359}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.16}{{21.359}{1641}{The point line and its doubling functions}{equation.21.359}{}}
\newlabel{iv:k117:eq:SC45.16@cref}{{[equation][359][21]21.359}{[1][1640][]1641}{}{}{}}
\newlabel{iv:k117:part:reflection}{{21.7}{1641}{The period winding and branch reflection}{section*.1485}{}}
\newlabel{iv:k117:part:reflection@cref}{{[subsection][7][21]21.7}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:CR45.22}{{21.360}{1641}{The period winding and branch reflection}{equation.21.360}{}}
\newlabel{iv:k117:eq:CR45.22@cref}{{[equation][360][21]21.360}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.17}{{21.360}{1641}{The period winding and branch reflection}{equation.21.360}{}}
\newlabel{iv:k117:eq:SC45.17@cref}{{[equation][360][21]21.360}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SCP45.15}{{21.361}{1641}{The period winding and branch reflection}{equation.21.361}{}}
\newlabel{iv:k117:eq:SCP45.15@cref}{{[equation][361][21]21.361}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.18}{{21.361}{1641}{The period winding and branch reflection}{equation.21.361}{}}
\newlabel{iv:k117:eq:SC45.18@cref}{{[equation][361][21]21.361}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SCP45.16}{{21.362}{1641}{The period winding and branch reflection}{equation.21.362}{}}
\newlabel{iv:k117:eq:SCP45.16@cref}{{[equation][362][21]21.362}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.19}{{21.362}{1641}{The period winding and branch reflection}{equation.21.362}{}}
\newlabel{iv:k117:eq:SC45.19@cref}{{[equation][362][21]21.362}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SCP45.17}{{21.363}{1641}{The period winding and branch reflection}{equation.21.363}{}}
\newlabel{iv:k117:eq:SCP45.17@cref}{{[equation][363][21]21.363}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:CP45.39}{{21.363}{1641}{The period winding and branch reflection}{equation.21.363}{}}
\newlabel{iv:k117:eq:CP45.39@cref}{{[equation][363][21]21.363}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SC45.20}{{21.363}{1641}{The period winding and branch reflection}{equation.21.363}{}}
\newlabel{iv:k117:eq:SC45.20@cref}{{[equation][363][21]21.363}{[1][1641][]1641}{}{}{}}
\newlabel{iv:k117:eq:SCP45.18}{{21.364}{1642}{The period winding and branch reflection}{equation.21.364}{}}
\newlabel{iv:k117:eq:SCP45.18@cref}{{[equation][364][21]21.364}{[1][1641][]1642}{}{}{}}
\newlabel{iv:k117:eq:SC45.21}{{21.364}{1642}{The period winding and branch reflection}{equation.21.364}{}}
\newlabel{iv:k117:eq:SC45.21@cref}{{[equation][364][21]21.364}{[1][1641][]1642}{}{}{}}
\newlabel{iv:k117:part:outside}{{21.7}{1642}{The critical-value braid and exterior closing}{section*.1487}{}}
\newlabel{iv:k117:part:outside@cref}{{[subsection][7][21]21.7}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:C45.1}{{21.365}{1642}{The critical-value braid and exterior closing}{equation.21.365}{}}
\newlabel{iv:k117:eq:C45.1@cref}{{[equation][365][21]21.365}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CR45.4}{{21.365}{1642}{The critical-value braid and exterior closing}{equation.21.365}{}}
\newlabel{iv:k117:eq:CR45.4@cref}{{[equation][365][21]21.365}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CP45.4}{{21.365}{1642}{The critical-value braid and exterior closing}{equation.21.365}{}}
\newlabel{iv:k117:eq:CP45.4@cref}{{[equation][365][21]21.365}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:C45.2}{{21.366}{1642}{The critical-value braid and exterior closing}{equation.21.366}{}}
\newlabel{iv:k117:eq:C45.2@cref}{{[equation][366][21]21.366}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CP45.5}{{21.366}{1642}{The critical-value braid and exterior closing}{equation.21.366}{}}
\newlabel{iv:k117:eq:CP45.5@cref}{{[equation][366][21]21.366}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:C45.3}{{21.367}{1642}{The critical-value braid and exterior closing}{equation.21.367}{}}
\newlabel{iv:k117:eq:C45.3@cref}{{[equation][367][21]21.367}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CP45.6}{{21.367}{1642}{The critical-value braid and exterior closing}{equation.21.367}{}}
\newlabel{iv:k117:eq:CP45.6@cref}{{[equation][367][21]21.367}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CR45.6}{{21.368}{1642}{The critical-value braid and exterior closing}{equation.21.368}{}}
\newlabel{iv:k117:eq:CR45.6@cref}{{[equation][368][21]21.368}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CP45.7}{{21.368}{1642}{The critical-value braid and exterior closing}{equation.21.368}{}}
\newlabel{iv:k117:eq:CP45.7@cref}{{[equation][368][21]21.368}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:infinity-words}{{21.369}{1642}{The critical-value braid and exterior closing}{equation.21.369}{}}
\newlabel{iv:k117:eq:infinity-words@cref}{{[equation][369][21]21.369}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:C45.4}{{21.370}{1642}{The critical-value braid and exterior closing}{equation.21.370}{}}
\newlabel{iv:k117:eq:C45.4@cref}{{[equation][370][21]21.370}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CR45.7}{{21.370}{1642}{The critical-value braid and exterior closing}{equation.21.370}{}}
\newlabel{iv:k117:eq:CR45.7@cref}{{[equation][370][21]21.370}{[1][1642][]1642}{}{}{}}
\newlabel{layout:IV:5}{{21.370}{1642}{The critical-value braid and exterior closing}{equation.21.370}{}}
\newlabel{layout:IV:5@cref}{{[equation][370][21]21.370}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:eq:CP45.8}{{21.370}{1642}{The critical-value braid and exterior closing}{equation.21.370}{}}
\newlabel{iv:k117:eq:CP45.8@cref}{{[equation][370][21]21.370}{[1][1642][]1642}{}{}{}}
\newlabel{iv:k117:part:orbit}{{21.7}{1643}{The orbit pair and embedded trace}{section*.1489}{}}
\newlabel{iv:k117:part:orbit@cref}{{[subsection][7][21]21.7}{[1][1642][]1643}{}{}{}}
\newlabel{iv:k117:eq:C45.5}{{21.371}{1643}{The orbit pair and embedded trace}{equation.21.371}{}}
\newlabel{iv:k117:eq:C45.5@cref}{{[equation][371][21]21.371}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:CR45.8}{{21.371}{1643}{The orbit pair and embedded trace}{equation.21.371}{}}
\newlabel{iv:k117:eq:CR45.8@cref}{{[equation][371][21]21.371}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:CP45.9}{{21.371}{1643}{The orbit pair and embedded trace}{equation.21.371}{}}
\newlabel{iv:k117:eq:CP45.9@cref}{{[equation][371][21]21.371}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:C45.6}{{21.372}{1643}{The orbit pair and embedded trace}{equation.21.372}{}}
\newlabel{iv:k117:eq:C45.6@cref}{{[equation][372][21]21.372}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:CR45.9}{{21.372}{1643}{The orbit pair and embedded trace}{equation.21.372}{}}
\newlabel{iv:k117:eq:CR45.9@cref}{{[equation][372][21]21.372}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:CP45.10}{{21.372}{1643}{The orbit pair and embedded trace}{equation.21.372}{}}
\newlabel{iv:k117:eq:CP45.10@cref}{{[equation][372][21]21.372}{[1][1643][]1643}{}{}{}}
\newlabel{iv:k117:eq:C45.7}{{21.373}{1644}{The orbit pair and embedded trace}{equation.21.373}{}}
\newlabel{iv:k117:eq:C45.7@cref}{{[equation][373][21]21.373}{[1][1643][]1644}{}{}{}}
\newlabel{iv:k117:eq:CP45.11}{{21.373}{1644}{The orbit pair and embedded trace}{equation.21.373}{}}
\newlabel{iv:k117:eq:CP45.11@cref}{{[equation][373][21]21.373}{[1][1643][]1644}{}{}{}}
\newlabel{iv:k117:eq:C45.8}{{21.374}{1644}{The orbit pair and embedded trace}{equation.21.374}{}}
\newlabel{iv:k117:eq:C45.8@cref}{{[equation][374][21]21.374}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CR45.10}{{21.374}{1644}{The orbit pair and embedded trace}{equation.21.374}{}}
\newlabel{iv:k117:eq:CR45.10@cref}{{[equation][374][21]21.374}{[1][1644][]1644}{}{}{}}
\newlabel{layout:IV:6}{{21.374}{1644}{The orbit pair and embedded trace}{equation.21.374}{}}
\newlabel{layout:IV:6@cref}{{[equation][374][21]21.374}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CP45.12}{{21.374}{1644}{The orbit pair and embedded trace}{equation.21.374}{}}
\newlabel{iv:k117:eq:CP45.12@cref}{{[equation][374][21]21.374}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:C45.9}{{21.375}{1644}{The orbit pair and embedded trace}{equation.21.375}{}}
\newlabel{iv:k117:eq:C45.9@cref}{{[equation][375][21]21.375}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CR45.11}{{21.375}{1644}{The orbit pair and embedded trace}{equation.21.375}{}}
\newlabel{iv:k117:eq:CR45.11@cref}{{[equation][375][21]21.375}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CP45.13}{{21.375}{1644}{The orbit pair and embedded trace}{equation.21.375}{}}
\newlabel{iv:k117:eq:CP45.13@cref}{{[equation][375][21]21.375}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:part:spinor}{{21.7}{1644}{The determinant and physical circle line}{section*.1491}{}}
\newlabel{iv:k117:part:spinor@cref}{{[subsection][7][21]21.7}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:C45.10}{{21.376}{1644}{The determinant and physical circle line}{equation.21.376}{}}
\newlabel{iv:k117:eq:C45.10@cref}{{[equation][376][21]21.376}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CR45.12}{{21.376}{1644}{The determinant and physical circle line}{equation.21.376}{}}
\newlabel{iv:k117:eq:CR45.12@cref}{{[equation][376][21]21.376}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CP45.16}{{21.376}{1644}{The determinant and physical circle line}{equation.21.376}{}}
\newlabel{iv:k117:eq:CP45.16@cref}{{[equation][376][21]21.376}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:C45.12}{{21.377}{1644}{The determinant and physical circle line}{equation.21.377}{}}
\newlabel{iv:k117:eq:C45.12@cref}{{[equation][377][21]21.377}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:CP45.18}{{21.377}{1644}{The determinant and physical circle line}{equation.21.377}{}}
\newlabel{iv:k117:eq:CP45.18@cref}{{[equation][377][21]21.377}{[1][1644][]1644}{}{}{}}
\newlabel{iv:k117:eq:C45.14}{{21.378}{1645}{The determinant and physical circle line}{equation.21.378}{}}
\newlabel{iv:k117:eq:C45.14@cref}{{[equation][378][21]21.378}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CR45.18}{{21.378}{1645}{The determinant and physical circle line}{equation.21.378}{}}
\newlabel{iv:k117:eq:CR45.18@cref}{{[equation][378][21]21.378}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CP45.19}{{21.378}{1645}{The determinant and physical circle line}{equation.21.378}{}}
\newlabel{iv:k117:eq:CP45.19@cref}{{[equation][378][21]21.378}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:C45.16}{{21.379}{1645}{The determinant and physical circle line}{equation.21.379}{}}
\newlabel{iv:k117:eq:C45.16@cref}{{[equation][379][21]21.379}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CR45.19}{{21.379}{1645}{The determinant and physical circle line}{equation.21.379}{}}
\newlabel{iv:k117:eq:CR45.19@cref}{{[equation][379][21]21.379}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CP45.20}{{21.379}{1645}{The determinant and physical circle line}{equation.21.379}{}}
\newlabel{iv:k117:eq:CP45.20@cref}{{[equation][379][21]21.379}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:part:caps}{{21.7}{1645}{The two characteristic caps}{section*.1493}{}}
\newlabel{iv:k117:part:caps@cref}{{[subsection][7][21]21.7}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:C45.17}{{21.380}{1645}{The two characteristic caps}{equation.21.380}{}}
\newlabel{iv:k117:eq:C45.17@cref}{{[equation][380][21]21.380}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CP45.21}{{21.380}{1645}{The two characteristic caps}{equation.21.380}{}}
\newlabel{iv:k117:eq:CP45.21@cref}{{[equation][380][21]21.380}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:C45.18}{{21.381}{1645}{The two characteristic caps}{equation.21.381}{}}
\newlabel{iv:k117:eq:C45.18@cref}{{[equation][381][21]21.381}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:C45.19}{{21.381}{1645}{The two characteristic caps}{equation.21.381}{}}
\newlabel{iv:k117:eq:C45.19@cref}{{[equation][381][21]21.381}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CR45.20}{{21.381}{1645}{The two characteristic caps}{equation.21.381}{}}
\newlabel{iv:k117:eq:CR45.20@cref}{{[equation][381][21]21.381}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CR45.21}{{21.381}{1645}{The two characteristic caps}{equation.21.381}{}}
\newlabel{iv:k117:eq:CR45.21@cref}{{[equation][381][21]21.381}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:CP45.22}{{21.381}{1645}{The two characteristic caps}{equation.21.381}{}}
\newlabel{iv:k117:eq:CP45.22@cref}{{[equation][381][21]21.381}{[1][1645][]1645}{}{}{}}
\newlabel{iv:k117:eq:C45.20}{{21.382}{1646}{The two characteristic caps}{equation.21.382}{}}
\newlabel{iv:k117:eq:C45.20@cref}{{[equation][382][21]21.382}{[1][1645][]1646}{}{}{}}
\newlabel{iv:k117:eq:CR45.23}{{21.382}{1646}{The two characteristic caps}{equation.21.382}{}}
\newlabel{iv:k117:eq:CR45.23@cref}{{[equation][382][21]21.382}{[1][1645][]1646}{}{}{}}
\newlabel{iv:k117:eq:CP45.23}{{21.382}{1646}{The two characteristic caps}{equation.21.382}{}}
\newlabel{iv:k117:eq:CP45.23@cref}{{[equation][382][21]21.382}{[1][1645][]1646}{}{}{}}
\newlabel{iv:k117:eq:chern-clutch}{{21.383}{1646}{The two characteristic caps}{equation.21.383}{}}
\newlabel{iv:k117:eq:chern-clutch@cref}{{[equation][383][21]21.383}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:chern-number}{{21.384}{1646}{The two characteristic caps}{equation.21.384}{}}
\newlabel{iv:k117:eq:chern-number@cref}{{[equation][384][21]21.384}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:C45.21}{{21.385}{1646}{The two characteristic caps}{equation.21.385}{}}
\newlabel{iv:k117:eq:C45.21@cref}{{[equation][385][21]21.385}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:CR45.24}{{21.385}{1646}{The two characteristic caps}{equation.21.385}{}}
\newlabel{iv:k117:eq:CR45.24@cref}{{[equation][385][21]21.385}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:CP45.24}{{21.385}{1646}{The two characteristic caps}{equation.21.385}{}}
\newlabel{iv:k117:eq:CP45.24@cref}{{[equation][385][21]21.385}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:CP45.25}{{21.386}{1646}{The two characteristic caps}{equation.21.386}{}}
\newlabel{iv:k117:eq:CP45.25@cref}{{[equation][386][21]21.386}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:C45.22}{{21.387}{1646}{The two characteristic caps}{equation.21.387}{}}
\newlabel{iv:k117:eq:C45.22@cref}{{[equation][387][21]21.387}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:CR45.25}{{21.387}{1646}{The two characteristic caps}{equation.21.387}{}}
\newlabel{iv:k117:eq:CR45.25@cref}{{[equation][387][21]21.387}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:eq:CP45.26}{{21.387}{1646}{The two characteristic caps}{equation.21.387}{}}
\newlabel{iv:k117:eq:CP45.26@cref}{{[equation][387][21]21.387}{[1][1646][]1646}{}{}{}}
\newlabel{iv:k117:part:vertical}{{21.7}{1647}{The vertical source and relative line}{section*.1495}{}}
\newlabel{iv:k117:part:vertical@cref}{{[subsection][7][21]21.7}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.23}{{21.388}{1647}{The vertical source and relative line}{equation.21.388}{}}
\newlabel{iv:k117:eq:C45.23@cref}{{[equation][388][21]21.388}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CR45.26}{{21.388}{1647}{The vertical source and relative line}{equation.21.388}{}}
\newlabel{iv:k117:eq:CR45.26@cref}{{[equation][388][21]21.388}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CP45.27}{{21.388}{1647}{The vertical source and relative line}{equation.21.388}{}}
\newlabel{iv:k117:eq:CP45.27@cref}{{[equation][388][21]21.388}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.26}{{21.389}{1647}{The vertical source and relative line}{equation.21.389}{}}
\newlabel{iv:k117:eq:C45.26@cref}{{[equation][389][21]21.389}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CR45.29}{{21.389}{1647}{The vertical source and relative line}{equation.21.389}{}}
\newlabel{iv:k117:eq:CR45.29@cref}{{[equation][389][21]21.389}{[1][1647][]1647}{}{}{}}
\newlabel{layout:IV:10}{{21.389}{1647}{The vertical source and relative line}{equation.21.389}{}}
\newlabel{layout:IV:10@cref}{{[equation][389][21]21.389}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CP45.30}{{21.389}{1647}{The vertical source and relative line}{equation.21.389}{}}
\newlabel{iv:k117:eq:CP45.30@cref}{{[equation][389][21]21.389}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.24}{{21.390}{1647}{The vertical source and relative line}{equation.21.390}{}}
\newlabel{iv:k117:eq:C45.24@cref}{{[equation][390][21]21.390}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CR45.27}{{21.390}{1647}{The vertical source and relative line}{equation.21.390}{}}
\newlabel{iv:k117:eq:CR45.27@cref}{{[equation][390][21]21.390}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CP45.28}{{21.390}{1647}{The vertical source and relative line}{equation.21.390}{}}
\newlabel{iv:k117:eq:CP45.28@cref}{{[equation][390][21]21.390}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:real-suspension}{{21.391}{1647}{The vertical source and relative line}{equation.21.391}{}}
\newlabel{iv:k117:eq:real-suspension@cref}{{[equation][391][21]21.391}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.25}{{21.392}{1647}{The vertical source and relative line}{equation.21.392}{}}
\newlabel{iv:k117:eq:C45.25@cref}{{[equation][392][21]21.392}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CR45.28}{{21.392}{1647}{The vertical source and relative line}{equation.21.392}{}}
\newlabel{iv:k117:eq:CR45.28@cref}{{[equation][392][21]21.392}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CP45.29}{{21.392}{1647}{The vertical source and relative line}{equation.21.392}{}}
\newlabel{iv:k117:eq:CP45.29@cref}{{[equation][392][21]21.392}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.27}{{21.393}{1647}{The vertical source and relative line}{equation.21.393}{}}
\newlabel{iv:k117:eq:C45.27@cref}{{[equation][393][21]21.393}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CR45.30}{{21.393}{1647}{The vertical source and relative line}{equation.21.393}{}}
\newlabel{iv:k117:eq:CR45.30@cref}{{[equation][393][21]21.393}{[1][1647][]1647}{}{}{}}
\newlabel{layout:IV:13}{{21.393}{1647}{The vertical source and relative line}{equation.21.393}{}}
\newlabel{layout:IV:13@cref}{{[equation][393][21]21.393}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:CP45.31}{{21.393}{1647}{The vertical source and relative line}{equation.21.393}{}}
\newlabel{iv:k117:eq:CP45.31@cref}{{[equation][393][21]21.393}{[1][1647][]1647}{}{}{}}
\newlabel{iv:k117:eq:C45.28}{{21.394}{1648}{The vertical source and relative line}{equation.21.394}{}}
\newlabel{iv:k117:eq:C45.28@cref}{{[equation][394][21]21.394}{[1][1647][]1648}{}{}{}}
\newlabel{iv:k117:eq:CR45.31}{{21.394}{1648}{The vertical source and relative line}{equation.21.394}{}}
\newlabel{iv:k117:eq:CR45.31@cref}{{[equation][394][21]21.394}{[1][1647][]1648}{}{}{}}
\newlabel{iv:k117:eq:CP45.32}{{21.394}{1648}{The vertical source and relative line}{equation.21.394}{}}
\newlabel{iv:k117:eq:CP45.32@cref}{{[equation][394][21]21.394}{[1][1647][]1648}{}{}{}}
\newlabel{iv:k117:eq:unit-logarithms}{{21.395}{1648}{The vertical source and relative line}{equation.21.395}{}}
\newlabel{iv:k117:eq:unit-logarithms@cref}{{[equation][395][21]21.395}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:C45.29}{{21.396}{1648}{The vertical source and relative line}{equation.21.396}{}}
\newlabel{iv:k117:eq:C45.29@cref}{{[equation][396][21]21.396}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:CP45.33}{{21.396}{1648}{The vertical source and relative line}{equation.21.396}{}}
\newlabel{iv:k117:eq:CP45.33@cref}{{[equation][396][21]21.396}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:wang-degrees}{{21.397}{1648}{The vertical source and relative line}{equation.21.397}{}}
\newlabel{iv:k117:eq:wang-degrees@cref}{{[equation][397][21]21.397}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:C45.30}{{21.398}{1648}{The vertical source and relative line}{equation.21.398}{}}
\newlabel{iv:k117:eq:C45.30@cref}{{[equation][398][21]21.398}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:CR45.32}{{21.398}{1648}{The vertical source and relative line}{equation.21.398}{}}
\newlabel{iv:k117:eq:CR45.32@cref}{{[equation][398][21]21.398}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:eq:CP45.34}{{21.398}{1648}{The vertical source and relative line}{equation.21.398}{}}
\newlabel{iv:k117:eq:CP45.34@cref}{{[equation][398][21]21.398}{[1][1648][]1648}{}{}{}}
\newlabel{iv:k117:part:characteristic}{{21.7}{1649}{The tangent and cubic pairings}{section*.1497}{}}
\newlabel{iv:k117:part:characteristic@cref}{{[subsection][7][21]21.7}{[1][1648][]1649}{}{}{}}
\newlabel{iv:k117:eq:C45.31a}{{21.399}{1649}{The tangent and cubic pairings}{equation.21.399}{}}
\newlabel{iv:k117:eq:C45.31a@cref}{{[equation][399][21]21.399}{[1][1648][]1649}{}{}{}}
\newlabel{iv:k117:eq:CP45.35}{{21.399}{1649}{The tangent and cubic pairings}{equation.21.399}{}}
\newlabel{iv:k117:eq:CP45.35@cref}{{[equation][399][21]21.399}{[1][1648][]1649}{}{}{}}
\newlabel{iv:k117:eq:tangent-matrix}{{21.400}{1649}{The tangent and cubic pairings}{equation.21.400}{}}
\newlabel{iv:k117:eq:tangent-matrix@cref}{{[equation][400][21]21.400}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:tangent-curvature}{{21.401}{1649}{The tangent and cubic pairings}{equation.21.401}{}}
\newlabel{iv:k117:eq:tangent-curvature@cref}{{[equation][401][21]21.401}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:C45.31}{{21.402}{1649}{The tangent and cubic pairings}{equation.21.402}{}}
\newlabel{iv:k117:eq:C45.31@cref}{{[equation][402][21]21.402}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:CP45.36}{{21.402}{1649}{The tangent and cubic pairings}{equation.21.402}{}}
\newlabel{iv:k117:eq:CP45.36@cref}{{[equation][402][21]21.402}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:C45.32}{{21.403}{1649}{The tangent and cubic pairings}{equation.21.403}{}}
\newlabel{iv:k117:eq:C45.32@cref}{{[equation][403][21]21.403}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:CR45.33}{{21.403}{1649}{The tangent and cubic pairings}{equation.21.403}{}}
\newlabel{iv:k117:eq:CR45.33@cref}{{[equation][403][21]21.403}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:CP45.37}{{21.403}{1649}{The tangent and cubic pairings}{equation.21.403}{}}
\newlabel{iv:k117:eq:CP45.37@cref}{{[equation][403][21]21.403}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:C45.33}{{21.404}{1649}{The tangent and cubic pairings}{equation.21.404}{}}
\newlabel{iv:k117:eq:C45.33@cref}{{[equation][404][21]21.404}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:CR45.34}{{21.404}{1649}{The tangent and cubic pairings}{equation.21.404}{}}
\newlabel{iv:k117:eq:CR45.34@cref}{{[equation][404][21]21.404}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:CP45.38}{{21.404}{1649}{The tangent and cubic pairings}{equation.21.404}{}}
\newlabel{iv:k117:eq:CP45.38@cref}{{[equation][404][21]21.404}{[1][1649][]1649}{}{}{}}
\newlabel{iv:k117:eq:C45.34}{{21.405}{1650}{The tangent and cubic pairings}{equation.21.405}{}}
\newlabel{iv:k117:eq:C45.34@cref}{{[equation][405][21]21.405}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.35}{{21.405}{1650}{The tangent and cubic pairings}{equation.21.405}{}}
\newlabel{iv:k117:eq:CR45.35@cref}{{[equation][405][21]21.405}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.40}{{21.405}{1650}{The tangent and cubic pairings}{equation.21.405}{}}
\newlabel{iv:k117:eq:CP45.40@cref}{{[equation][405][21]21.405}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:part:ordinary}{{21.7}{1650}{The ordinary products and their inverses}{section*.1499}{}}
\newlabel{iv:k117:part:ordinary@cref}{{[subsection][7][21]21.7}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.35}{{21.406}{1650}{The ordinary products and their inverses}{equation.21.406}{}}
\newlabel{iv:k117:eq:C45.35@cref}{{[equation][406][21]21.406}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.36}{{21.406}{1650}{The ordinary products and their inverses}{equation.21.406}{}}
\newlabel{iv:k117:eq:CR45.36@cref}{{[equation][406][21]21.406}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.41}{{21.406}{1650}{The ordinary products and their inverses}{equation.21.406}{}}
\newlabel{iv:k117:eq:CP45.41@cref}{{[equation][406][21]21.406}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.36}{{21.407}{1650}{The ordinary products and their inverses}{equation.21.407}{}}
\newlabel{iv:k117:eq:C45.36@cref}{{[equation][407][21]21.407}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.37}{{21.407}{1650}{The ordinary products and their inverses}{equation.21.407}{}}
\newlabel{iv:k117:eq:CR45.37@cref}{{[equation][407][21]21.407}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.42}{{21.407}{1650}{The ordinary products and their inverses}{equation.21.407}{}}
\newlabel{iv:k117:eq:CP45.42@cref}{{[equation][407][21]21.407}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.36a}{{21.408}{1650}{The ordinary products and their inverses}{equation.21.408}{}}
\newlabel{iv:k117:eq:C45.36a@cref}{{[equation][408][21]21.408}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.38}{{21.408}{1650}{The ordinary products and their inverses}{equation.21.408}{}}
\newlabel{iv:k117:eq:CR45.38@cref}{{[equation][408][21]21.408}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.43}{{21.408}{1650}{The ordinary products and their inverses}{equation.21.408}{}}
\newlabel{iv:k117:eq:CP45.43@cref}{{[equation][408][21]21.408}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.36b}{{21.409}{1650}{The ordinary products and their inverses}{equation.21.409}{}}
\newlabel{iv:k117:eq:C45.36b@cref}{{[equation][409][21]21.409}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.39}{{21.409}{1650}{The ordinary products and their inverses}{equation.21.409}{}}
\newlabel{iv:k117:eq:CR45.39@cref}{{[equation][409][21]21.409}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.44}{{21.409}{1650}{The ordinary products and their inverses}{equation.21.409}{}}
\newlabel{iv:k117:eq:CP45.44@cref}{{[equation][409][21]21.409}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.37}{{21.410}{1650}{The ordinary products and their inverses}{equation.21.410}{}}
\newlabel{iv:k117:eq:C45.37@cref}{{[equation][410][21]21.410}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CR45.41}{{21.410}{1650}{The ordinary products and their inverses}{equation.21.410}{}}
\newlabel{iv:k117:eq:CR45.41@cref}{{[equation][410][21]21.410}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:CP45.45}{{21.410}{1650}{The ordinary products and their inverses}{equation.21.410}{}}
\newlabel{iv:k117:eq:CP45.45@cref}{{[equation][410][21]21.410}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:ordinary-unit-factors}{{21.411}{1650}{The ordinary products and their inverses}{equation.21.411}{}}
\newlabel{iv:k117:eq:ordinary-unit-factors@cref}{{[equation][411][21]21.411}{[1][1650][]1650}{}{}{}}
\newlabel{iv:k117:eq:C45.37a}{{21.412}{1651}{The ordinary products and their inverses}{equation.21.412}{}}
\newlabel{iv:k117:eq:C45.37a@cref}{{[equation][412][21]21.412}{[1][1650][]1651}{}{}{}}
\newlabel{iv:k117:eq:CR45.40}{{21.412}{1651}{The ordinary products and their inverses}{equation.21.412}{}}
\newlabel{iv:k117:eq:CR45.40@cref}{{[equation][412][21]21.412}{[1][1650][]1651}{}{}{}}
\newlabel{layout:IV:7}{{21.412}{1651}{The ordinary products and their inverses}{equation.21.412}{}}
\newlabel{layout:IV:7@cref}{{[equation][412][21]21.412}{[1][1650][]1651}{}{}{}}
\newlabel{iv:k117:eq:CP45.46}{{21.412}{1651}{The ordinary products and their inverses}{equation.21.412}{}}
\newlabel{iv:k117:eq:CP45.46@cref}{{[equation][412][21]21.412}{[1][1650][]1651}{}{}{}}
\newlabel{iv:k117:eq:C45.38}{{21.413}{1651}{The ordinary products and their inverses}{equation.21.413}{}}
\newlabel{iv:k117:eq:C45.38@cref}{{[equation][413][21]21.413}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CR45.42}{{21.413}{1651}{The ordinary products and their inverses}{equation.21.413}{}}
\newlabel{iv:k117:eq:CR45.42@cref}{{[equation][413][21]21.413}{[1][1651][]1651}{}{}{}}
\newlabel{layout:IV:11}{{21.413}{1651}{The ordinary products and their inverses}{equation.21.413}{}}
\newlabel{layout:IV:11@cref}{{[equation][413][21]21.413}{[1][1651][]1651}{}{}{}}
\newlabel{layout:IV:14}{{21.413}{1651}{The ordinary products and their inverses}{equation.21.413}{}}
\newlabel{layout:IV:14@cref}{{[equation][413][21]21.413}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CP45.47}{{21.413}{1651}{The ordinary products and their inverses}{equation.21.413}{}}
\newlabel{iv:k117:eq:CP45.47@cref}{{[equation][413][21]21.413}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:C45.39}{{21.414}{1651}{The ordinary products and their inverses}{equation.21.414}{}}
\newlabel{iv:k117:eq:C45.39@cref}{{[equation][414][21]21.414}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CR45.43}{{21.414}{1651}{The ordinary products and their inverses}{equation.21.414}{}}
\newlabel{iv:k117:eq:CR45.43@cref}{{[equation][414][21]21.414}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CP45.48}{{21.414}{1651}{The ordinary products and their inverses}{equation.21.414}{}}
\newlabel{iv:k117:eq:CP45.48@cref}{{[equation][414][21]21.414}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:C45.40}{{21.415}{1651}{The ordinary products and their inverses}{equation.21.415}{}}
\newlabel{iv:k117:eq:C45.40@cref}{{[equation][415][21]21.415}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CR45.44}{{21.415}{1651}{The ordinary products and their inverses}{equation.21.415}{}}
\newlabel{iv:k117:eq:CR45.44@cref}{{[equation][415][21]21.415}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CP45.49}{{21.415}{1651}{The ordinary products and their inverses}{equation.21.415}{}}
\newlabel{iv:k117:eq:CP45.49@cref}{{[equation][415][21]21.415}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:part:fan}{{21.7}{1651}{The fan paths and integral return}{section*.1501}{}}
\newlabel{iv:k117:part:fan@cref}{{[subsection][7][21]21.7}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:CP45.50}{{21.416}{1651}{The fan paths and integral return}{equation.21.416}{}}
\newlabel{iv:k117:eq:CP45.50@cref}{{[equation][416][21]21.416}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:triangle-permutations}{{21.417}{1651}{The fan paths and integral return}{equation.21.417}{}}
\newlabel{iv:k117:eq:triangle-permutations@cref}{{[equation][417][21]21.417}{[1][1651][]1651}{}{}{}}
\newlabel{iv:k117:eq:C45.41}{{21.418}{1652}{The fan paths and integral return}{equation.21.418}{}}
\newlabel{iv:k117:eq:C45.41@cref}{{[equation][418][21]21.418}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.51}{{21.418}{1652}{The fan paths and integral return}{equation.21.418}{}}
\newlabel{iv:k117:eq:CP45.51@cref}{{[equation][418][21]21.418}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.52}{{21.419}{1652}{The fan paths and integral return}{equation.21.419}{}}
\newlabel{iv:k117:eq:CP45.52@cref}{{[equation][419][21]21.419}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:C45.42}{{21.420}{1652}{The fan paths and integral return}{equation.21.420}{}}
\newlabel{iv:k117:eq:C45.42@cref}{{[equation][420][21]21.420}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CR45.45}{{21.420}{1652}{The fan paths and integral return}{equation.21.420}{}}
\newlabel{iv:k117:eq:CR45.45@cref}{{[equation][420][21]21.420}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.53}{{21.420}{1652}{The fan paths and integral return}{equation.21.420}{}}
\newlabel{iv:k117:eq:CP45.53@cref}{{[equation][420][21]21.420}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.54}{{21.421}{1652}{The fan paths and integral return}{equation.21.421}{}}
\newlabel{iv:k117:eq:CP45.54@cref}{{[equation][421][21]21.421}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:C45.43}{{21.422}{1652}{The fan paths and integral return}{equation.21.422}{}}
\newlabel{iv:k117:eq:C45.43@cref}{{[equation][422][21]21.422}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CR45.46}{{21.422}{1652}{The fan paths and integral return}{equation.21.422}{}}
\newlabel{iv:k117:eq:CR45.46@cref}{{[equation][422][21]21.422}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.55}{{21.422}{1652}{The fan paths and integral return}{equation.21.422}{}}
\newlabel{iv:k117:eq:CP45.55@cref}{{[equation][422][21]21.422}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:C45.44}{{21.423}{1652}{The fan paths and integral return}{equation.21.423}{}}
\newlabel{iv:k117:eq:C45.44@cref}{{[equation][423][21]21.423}{[1][1652][]1652}{}{}{}}
\newlabel{iv:k117:eq:CP45.56}{{21.423}{1652}{The fan paths and integral return}{equation.21.423}{}}
\newlabel{iv:k117:eq:CP45.56@cref}{{[equation][423][21]21.423}{[1][1652][]1652}{}{}{}}
\newlabel{night:P3K.118}{{21.8}{1653}{Scalar endpoints and fan returns with two additive caps}{theorem.21.8}{}}
\newlabel{night:P3K.118@cref}{{[theorem][8][21]21.8}{[1][1653][]1653}{}{}{}}
\newlabel{iv:k118:eq:JFP.1}{{21.424}{1654}{The original E6 source with both additive caps: all scalar endpoints and fan returns}{equation.21.424}{}}
\newlabel{iv:k118:eq:JFP.1@cref}{{[equation][424][21]21.424}{[1][1654][]1654}{}{}{}}
\newlabel{iv:k118:eq:RJC.1}{{21.424}{1654}{The original E6 source with both additive caps: all scalar endpoints and fan returns}{equation.21.424}{}}
\newlabel{iv:k118:eq:RJC.1@cref}{{[equation][424][21]21.424}{[1][1654][]1654}{}{}{}}
\newlabel{iv:k118:part:roots}{{21.8}{1655}{The four root domains and their Cartier maps}{section*.1503}{}}
\newlabel{iv:k118:part:roots@cref}{{[subsection][8][21]21.8}{[1][1654][]1655}{}{}{}}
\newlabel{iv:k118:eq:JFP.2}{{21.425}{1655}{The four root domains and their Cartier maps}{equation.21.425}{}}
\newlabel{iv:k118:eq:JFP.2@cref}{{[equation][425][21]21.425}{[1][1654][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.2}{{21.425}{1655}{The four root domains and their Cartier maps}{equation.21.425}{}}
\newlabel{iv:k118:eq:RJC.2@cref}{{[equation][425][21]21.425}{[1][1654][]1655}{}{}{}}
\newlabel{iv:k118:eq:JFP.3}{{21.426}{1655}{The four root domains and their Cartier maps}{equation.21.426}{}}
\newlabel{iv:k118:eq:JFP.3@cref}{{[equation][426][21]21.426}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.3}{{21.426}{1655}{The four root domains and their Cartier maps}{equation.21.426}{}}
\newlabel{iv:k118:eq:RJC.3@cref}{{[equation][426][21]21.426}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:JFP.4}{{21.427}{1655}{The four root domains and their Cartier maps}{equation.21.427}{}}
\newlabel{iv:k118:eq:JFP.4@cref}{{[equation][427][21]21.427}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.4}{{21.427}{1655}{The four root domains and their Cartier maps}{equation.21.427}{}}
\newlabel{iv:k118:eq:RJC.4@cref}{{[equation][427][21]21.427}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:JFP.5}{{21.428}{1655}{The four root domains and their Cartier maps}{equation.21.428}{}}
\newlabel{iv:k118:eq:JFP.5@cref}{{[equation][428][21]21.428}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.5}{{21.428}{1655}{The four root domains and their Cartier maps}{equation.21.428}{}}
\newlabel{iv:k118:eq:RJC.5@cref}{{[equation][428][21]21.428}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.19}{{21.429}{1655}{The four root domains and their Cartier maps}{equation.21.429}{}}
\newlabel{iv:k118:eq:RJC.19@cref}{{[equation][429][21]21.429}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:JFP.6}{{21.430}{1655}{The four root domains and their Cartier maps}{equation.21.430}{}}
\newlabel{iv:k118:eq:JFP.6@cref}{{[equation][430][21]21.430}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.20}{{21.430}{1655}{The four root domains and their Cartier maps}{equation.21.430}{}}
\newlabel{iv:k118:eq:RJC.20@cref}{{[equation][430][21]21.430}{[1][1655][]1655}{}{}{}}
\newlabel{iv:k118:eq:RJC.21}{{21.431}{1656}{The four root domains and their Cartier maps}{equation.21.431}{}}
\newlabel{iv:k118:eq:RJC.21@cref}{{[equation][431][21]21.431}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:JFP.7}{{21.432}{1656}{The four root domains and their Cartier maps}{equation.21.432}{}}
\newlabel{iv:k118:eq:JFP.7@cref}{{[equation][432][21]21.432}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:RJC.22}{{21.432}{1656}{The four root domains and their Cartier maps}{equation.21.432}{}}
\newlabel{iv:k118:eq:RJC.22@cref}{{[equation][432][21]21.432}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:JFP.8}{{21.433}{1656}{The four root domains and their Cartier maps}{equation.21.433}{}}
\newlabel{iv:k118:eq:JFP.8@cref}{{[equation][433][21]21.433}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:RJC.23}{{21.433}{1656}{The four root domains and their Cartier maps}{equation.21.433}{}}
\newlabel{iv:k118:eq:RJC.23@cref}{{[equation][433][21]21.433}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:JFP.9}{{21.434}{1656}{The four root domains and their Cartier maps}{equation.21.434}{}}
\newlabel{iv:k118:eq:JFP.9@cref}{{[equation][434][21]21.434}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:RJC.24}{{21.434}{1656}{The four root domains and their Cartier maps}{equation.21.434}{}}
\newlabel{iv:k118:eq:RJC.24@cref}{{[equation][434][21]21.434}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:RJC.25}{{21.435}{1656}{The four root domains and their Cartier maps}{equation.21.435}{}}
\newlabel{iv:k118:eq:RJC.25@cref}{{[equation][435][21]21.435}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:eq:JFP.10}{{21.436}{1656}{The four root domains and their Cartier maps}{equation.21.436}{}}
\newlabel{iv:k118:eq:JFP.10@cref}{{[equation][436][21]21.436}{[1][1656][]1656}{}{}{}}
\newlabel{iv:k118:part:miller}{{21.8}{1657}{Miller functions, root lifts and finite characters}{section*.1505}{}}
\newlabel{iv:k118:part:miller@cref}{{[subsection][8][21]21.8}{[1][1656][]1657}{}{}{}}
\newlabel{iv:k118:eq:JFP.13}{{21.437}{1657}{Miller functions, root lifts and finite characters}{equation.21.437}{}}
\newlabel{iv:k118:eq:JFP.13@cref}{{[equation][437][21]21.437}{[1][1656][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.6}{{21.437}{1657}{Miller functions, root lifts and finite characters}{equation.21.437}{}}
\newlabel{iv:k118:eq:RJC.6@cref}{{[equation][437][21]21.437}{[1][1656][]1657}{}{}{}}
\newlabel{iv:k118:eq:JFP.11}{{21.438}{1657}{Miller functions, root lifts and finite characters}{equation.21.438}{}}
\newlabel{iv:k118:eq:JFP.11@cref}{{[equation][438][21]21.438}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.26}{{21.438}{1657}{Miller functions, root lifts and finite characters}{equation.21.438}{}}
\newlabel{iv:k118:eq:RJC.26@cref}{{[equation][438][21]21.438}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:JFP.12}{{21.439}{1657}{Miller functions, root lifts and finite characters}{equation.21.439}{}}
\newlabel{iv:k118:eq:JFP.12@cref}{{[equation][439][21]21.439}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.27}{{21.439}{1657}{Miller functions, root lifts and finite characters}{equation.21.439}{}}
\newlabel{iv:k118:eq:RJC.27@cref}{{[equation][439][21]21.439}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.28}{{21.440}{1657}{Miller functions, root lifts and finite characters}{equation.21.440}{}}
\newlabel{iv:k118:eq:RJC.28@cref}{{[equation][440][21]21.440}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.7}{{21.441}{1657}{Miller functions, root lifts and finite characters}{equation.21.441}{}}
\newlabel{iv:k118:eq:RJC.7@cref}{{[equation][441][21]21.441}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:JFP.14}{{21.442}{1657}{Miller functions, root lifts and finite characters}{equation.21.442}{}}
\newlabel{iv:k118:eq:JFP.14@cref}{{[equation][442][21]21.442}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:RJC.29}{{21.442}{1657}{Miller functions, root lifts and finite characters}{equation.21.442}{}}
\newlabel{iv:k118:eq:RJC.29@cref}{{[equation][442][21]21.442}{[1][1657][]1657}{}{}{}}
\newlabel{iv:k118:eq:K118.finite-root-chord}{{21.443}{1658}{Miller functions, root lifts and finite characters}{equation.21.443}{}}
\newlabel{iv:k118:eq:K118.finite-root-chord@cref}{{[equation][443][21]21.443}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:K118.finite-miller-pullback}{{21.444}{1658}{Miller functions, root lifts and finite characters}{equation.21.444}{}}
\newlabel{iv:k118:eq:K118.finite-miller-pullback@cref}{{[equation][444][21]21.444}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:JFP.15}{{21.445}{1658}{Miller functions, root lifts and finite characters}{equation.21.445}{}}
\newlabel{iv:k118:eq:JFP.15@cref}{{[equation][445][21]21.445}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:RJC.30}{{21.445}{1658}{Miller functions, root lifts and finite characters}{equation.21.445}{}}
\newlabel{iv:k118:eq:RJC.30@cref}{{[equation][445][21]21.445}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:RJC.31}{{21.446}{1658}{Miller functions, root lifts and finite characters}{equation.21.446}{}}
\newlabel{iv:k118:eq:RJC.31@cref}{{[equation][446][21]21.446}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:JFP.16}{{21.447}{1658}{Miller functions, root lifts and finite characters}{equation.21.447}{}}
\newlabel{iv:k118:eq:JFP.16@cref}{{[equation][447][21]21.447}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:JFP.26}{{21.448}{1658}{Miller functions, root lifts and finite characters}{equation.21.448}{}}
\newlabel{iv:k118:eq:JFP.26@cref}{{[equation][448][21]21.448}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:RJC.8}{{21.448}{1658}{Miller functions, root lifts and finite characters}{equation.21.448}{}}
\newlabel{iv:k118:eq:RJC.8@cref}{{[equation][448][21]21.448}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:RJC.9}{{21.449}{1658}{Miller functions, root lifts and finite characters}{equation.21.449}{}}
\newlabel{iv:k118:eq:RJC.9@cref}{{[equation][449][21]21.449}{[1][1658][]1658}{}{}{}}
\newlabel{iv:k118:eq:JFP.17}{{21.450}{1659}{Miller functions, root lifts and finite characters}{equation.21.450}{}}
\newlabel{iv:k118:eq:JFP.17@cref}{{[equation][450][21]21.450}{[1][1658][]1659}{}{}{}}
\newlabel{iv:k118:eq:RJC.10}{{21.450}{1659}{Miller functions, root lifts and finite characters}{equation.21.450}{}}
\newlabel{iv:k118:eq:RJC.10@cref}{{[equation][450][21]21.450}{[1][1658][]1659}{}{}{}}
\newlabel{iv:k118:eq:JFP.18}{{21.451}{1659}{Miller functions, root lifts and finite characters}{equation.21.451}{}}
\newlabel{iv:k118:eq:JFP.18@cref}{{[equation][451][21]21.451}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:eq:RJC.11}{{21.452}{1659}{Miller functions, root lifts and finite characters}{equation.21.452}{}}
\newlabel{iv:k118:eq:RJC.11@cref}{{[equation][452][21]21.452}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:eq:RJC.12}{{21.453}{1659}{Miller functions, root lifts and finite characters}{equation.21.453}{}}
\newlabel{iv:k118:eq:RJC.12@cref}{{[equation][453][21]21.453}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:part:primitive}{{21.8}{1659}{The primitive endpoint and its chronological norm}{section*.1507}{}}
\newlabel{iv:k118:part:primitive@cref}{{[subsection][8][21]21.8}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:eq:RJC.13}{{21.454}{1659}{The primitive endpoint and its chronological norm}{equation.21.454}{}}
\newlabel{iv:k118:eq:RJC.13@cref}{{[equation][454][21]21.454}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:eq:RJC.14}{{21.455}{1659}{The primitive endpoint and its chronological norm}{equation.21.455}{}}
\newlabel{iv:k118:eq:RJC.14@cref}{{[equation][455][21]21.455}{[1][1659][]1659}{}{}{}}
\newlabel{iv:k118:eq:JFP.27}{{21.456}{1660}{The primitive endpoint and its chronological norm}{equation.21.456}{}}
\newlabel{iv:k118:eq:JFP.27@cref}{{[equation][456][21]21.456}{[1][1659][]1660}{}{}{}}
\newlabel{iv:k118:eq:RJC.15}{{21.456}{1660}{The primitive endpoint and its chronological norm}{equation.21.456}{}}
\newlabel{iv:k118:eq:RJC.15@cref}{{[equation][456][21]21.456}{[1][1659][]1660}{}{}{}}
\newlabel{iv:k118:eq:RJC.16}{{21.457}{1660}{The primitive endpoint and its chronological norm}{equation.21.457}{}}
\newlabel{iv:k118:eq:RJC.16@cref}{{[equation][457][21]21.457}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:JFP.28}{{21.458}{1660}{The primitive endpoint and its chronological norm}{equation.21.458}{}}
\newlabel{iv:k118:eq:JFP.28@cref}{{[equation][458][21]21.458}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:RJC.17}{{21.458}{1660}{The primitive endpoint and its chronological norm}{equation.21.458}{}}
\newlabel{iv:k118:eq:RJC.17@cref}{{[equation][458][21]21.458}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:JFP.29}{{21.459}{1660}{The primitive endpoint and its chronological norm}{equation.21.459}{}}
\newlabel{iv:k118:eq:JFP.29@cref}{{[equation][459][21]21.459}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:RJC.18}{{21.459}{1660}{The primitive endpoint and its chronological norm}{equation.21.459}{}}
\newlabel{iv:k118:eq:RJC.18@cref}{{[equation][459][21]21.459}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:part:annuli}{{21.8}{1660}{Cap generators and the full annular references}{section*.1509}{}}
\newlabel{iv:k118:part:annuli@cref}{{[subsection][8][21]21.8}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:JFP.19}{{21.460}{1660}{Cap generators and the full annular references}{equation.21.460}{}}
\newlabel{iv:k118:eq:JFP.19@cref}{{[equation][460][21]21.460}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:RJC.32}{{21.460}{1660}{Cap generators and the full annular references}{equation.21.460}{}}
\newlabel{iv:k118:eq:RJC.32@cref}{{[equation][460][21]21.460}{[1][1660][]1660}{}{}{}}
\newlabel{iv:k118:eq:JFP.20}{{21.461}{1661}{Cap generators and the full annular references}{equation.21.461}{}}
\newlabel{iv:k118:eq:JFP.20@cref}{{[equation][461][21]21.461}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:RJC.33}{{21.461}{1661}{Cap generators and the full annular references}{equation.21.461}{}}
\newlabel{iv:k118:eq:RJC.33@cref}{{[equation][461][21]21.461}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:JFP.21}{{21.462}{1661}{Cap generators and the full annular references}{equation.21.462}{}}
\newlabel{iv:k118:eq:JFP.21@cref}{{[equation][462][21]21.462}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:RJC.34}{{21.462}{1661}{Cap generators and the full annular references}{equation.21.462}{}}
\newlabel{iv:k118:eq:RJC.34@cref}{{[equation][462][21]21.462}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:JFP.22}{{21.463}{1661}{Cap generators and the full annular references}{equation.21.463}{}}
\newlabel{iv:k118:eq:JFP.22@cref}{{[equation][463][21]21.463}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:RJC.35}{{21.463}{1661}{Cap generators and the full annular references}{equation.21.463}{}}
\newlabel{iv:k118:eq:RJC.35@cref}{{[equation][463][21]21.463}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:JFP.23}{{21.464}{1661}{Cap generators and the full annular references}{equation.21.464}{}}
\newlabel{iv:k118:eq:JFP.23@cref}{{[equation][464][21]21.464}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:RJC.36}{{21.464}{1661}{Cap generators and the full annular references}{equation.21.464}{}}
\newlabel{iv:k118:eq:RJC.36@cref}{{[equation][464][21]21.464}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:RJC.37}{{21.465}{1661}{Cap generators and the full annular references}{equation.21.465}{}}
\newlabel{iv:k118:eq:RJC.37@cref}{{[equation][465][21]21.465}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:K118.coordinate-map}{{21.466}{1661}{Cap generators and the full annular references}{equation.21.466}{}}
\newlabel{iv:k118:eq:K118.coordinate-map@cref}{{[equation][466][21]21.466}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:K118.coordinate-kernel}{{21.467}{1661}{Cap generators and the full annular references}{equation.21.467}{}}
\newlabel{iv:k118:eq:K118.coordinate-kernel@cref}{{[equation][467][21]21.467}{[1][1661][]1661}{}{}{}}
\newlabel{iv:k118:eq:JFP.24}{{21.468}{1662}{Cap generators and the full annular references}{equation.21.468}{}}
\newlabel{iv:k118:eq:JFP.24@cref}{{[equation][468][21]21.468}{[1][1661][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.38}{{21.468}{1662}{Cap generators and the full annular references}{equation.21.468}{}}
\newlabel{iv:k118:eq:RJC.38@cref}{{[equation][468][21]21.468}{[1][1661][]1662}{}{}{}}
\newlabel{iv:k118:eq:JFP.25}{{21.469}{1662}{Cap generators and the full annular references}{equation.21.469}{}}
\newlabel{iv:k118:eq:JFP.25@cref}{{[equation][469][21]21.469}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.39}{{21.469}{1662}{Cap generators and the full annular references}{equation.21.469}{}}
\newlabel{iv:k118:eq:RJC.39@cref}{{[equation][469][21]21.469}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.40}{{21.470}{1662}{Cap generators and the full annular references}{equation.21.470}{}}
\newlabel{iv:k118:eq:RJC.40@cref}{{[equation][470][21]21.470}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.41}{{21.471}{1662}{Cap generators and the full annular references}{equation.21.471}{}}
\newlabel{iv:k118:eq:RJC.41@cref}{{[equation][471][21]21.471}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:part:periods}{{21.8}{1662}{The intrinsic base and the affine period map}{section*.1511}{}}
\newlabel{iv:k118:part:periods@cref}{{[subsection][8][21]21.8}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.42}{{21.472}{1662}{The intrinsic base and the affine period map}{equation.21.472}{}}
\newlabel{iv:k118:eq:RJC.42@cref}{{[equation][472][21]21.472}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:JFP.30}{{21.473}{1662}{The intrinsic base and the affine period map}{equation.21.473}{}}
\newlabel{iv:k118:eq:JFP.30@cref}{{[equation][473][21]21.473}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.43}{{21.473}{1662}{The intrinsic base and the affine period map}{equation.21.473}{}}
\newlabel{iv:k118:eq:RJC.43@cref}{{[equation][473][21]21.473}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.44}{{21.474}{1662}{The intrinsic base and the affine period map}{equation.21.474}{}}
\newlabel{iv:k118:eq:RJC.44@cref}{{[equation][474][21]21.474}{[1][1662][]1662}{}{}{}}
\newlabel{iv:k118:eq:RJC.45}{{21.475}{1663}{The intrinsic base and the affine period map}{equation.21.475}{}}
\newlabel{iv:k118:eq:RJC.45@cref}{{[equation][475][21]21.475}{[1][1662][]1663}{}{}{}}
\newlabel{iv:k118:eq:RJC.46}{{21.476}{1663}{The intrinsic base and the affine period map}{equation.21.476}{}}
\newlabel{iv:k118:eq:RJC.46@cref}{{[equation][476][21]21.476}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:RJC.47}{{21.477}{1663}{The intrinsic base and the affine period map}{equation.21.477}{}}
\newlabel{iv:k118:eq:RJC.47@cref}{{[equation][477][21]21.477}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:JFP.31}{{21.478}{1663}{The intrinsic base and the affine period map}{equation.21.478}{}}
\newlabel{iv:k118:eq:JFP.31@cref}{{[equation][478][21]21.478}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:RJC.48}{{21.478}{1663}{The intrinsic base and the affine period map}{equation.21.478}{}}
\newlabel{iv:k118:eq:RJC.48@cref}{{[equation][478][21]21.478}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:RJC.49}{{21.479}{1663}{The intrinsic base and the affine period map}{equation.21.479}{}}
\newlabel{iv:k118:eq:RJC.49@cref}{{[equation][479][21]21.479}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:RJC.50}{{21.480}{1663}{The intrinsic base and the affine period map}{equation.21.480}{}}
\newlabel{iv:k118:eq:RJC.50@cref}{{[equation][480][21]21.480}{[1][1663][]1663}{}{}{}}
\newlabel{iv:k118:eq:K118.endpoint-period-map}{{21.481}{1664}{The intrinsic base and the affine period map}{equation.21.481}{}}
\newlabel{iv:k118:eq:K118.endpoint-period-map@cref}{{[equation][481][21]21.481}{[1][1663][]1664}{}{}{}}
\newlabel{iv:k118:part:sections}{{21.8}{1664}{Global source sections and their integral lattice}{section*.1513}{}}
\newlabel{iv:k118:part:sections@cref}{{[subsection][8][21]21.8}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:JFP.32}{{21.482}{1664}{Global source sections and their integral lattice}{equation.21.482}{}}
\newlabel{iv:k118:eq:JFP.32@cref}{{[equation][482][21]21.482}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:RJC.51}{{21.482}{1664}{Global source sections and their integral lattice}{equation.21.482}{}}
\newlabel{iv:k118:eq:RJC.51@cref}{{[equation][482][21]21.482}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:JFP.33}{{21.483}{1664}{Global source sections and their integral lattice}{equation.21.483}{}}
\newlabel{iv:k118:eq:JFP.33@cref}{{[equation][483][21]21.483}{[1][1664][]1664}{}{}{}}
\newlabel{layout:IV:15}{{21.483}{1664}{Global source sections and their integral lattice}{equation.21.483}{}}
\newlabel{layout:IV:15@cref}{{[equation][483][21]21.483}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:RJC.52}{{21.483}{1664}{Global source sections and their integral lattice}{equation.21.483}{}}
\newlabel{iv:k118:eq:RJC.52@cref}{{[equation][483][21]21.483}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:RJC.53}{{21.484}{1664}{Global source sections and their integral lattice}{equation.21.484}{}}
\newlabel{iv:k118:eq:RJC.53@cref}{{[equation][484][21]21.484}{[1][1664][]1664}{}{}{}}
\newlabel{iv:k118:eq:K118.section-basis-inverse}{{21.485}{1665}{Global source sections and their integral lattice}{equation.21.485}{}}
\newlabel{iv:k118:eq:K118.section-basis-inverse@cref}{{[equation][485][21]21.485}{[1][1664][]1665}{}{}{}}
\newlabel{iv:k118:part:positive}{{21.8}{1665}{Positive endpoints and the physical scalar group}{section*.1515}{}}
\newlabel{iv:k118:part:positive@cref}{{[subsection][8][21]21.8}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:RJC.54}{{21.486}{1665}{Positive endpoints and the physical scalar group}{equation.21.486}{}}
\newlabel{iv:k118:eq:RJC.54@cref}{{[equation][486][21]21.486}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:RJC.55}{{21.487}{1665}{Positive endpoints and the physical scalar group}{equation.21.487}{}}
\newlabel{iv:k118:eq:RJC.55@cref}{{[equation][487][21]21.487}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:RJC.56}{{21.488}{1665}{Positive endpoints and the physical scalar group}{equation.21.488}{}}
\newlabel{iv:k118:eq:RJC.56@cref}{{[equation][488][21]21.488}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:JFP.34}{{21.489}{1665}{Positive endpoints and the physical scalar group}{equation.21.489}{}}
\newlabel{iv:k118:eq:JFP.34@cref}{{[equation][489][21]21.489}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:RJC.57}{{21.489}{1665}{Positive endpoints and the physical scalar group}{equation.21.489}{}}
\newlabel{iv:k118:eq:RJC.57@cref}{{[equation][489][21]21.489}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:eq:RJC.58}{{21.490}{1665}{Positive endpoints and the physical scalar group}{equation.21.490}{}}
\newlabel{iv:k118:eq:RJC.58@cref}{{[equation][490][21]21.490}{[1][1665][]1665}{}{}{}}
\newlabel{iv:k118:part:negative}{{21.8}{1666}{The negative endpoint obstruction}{section*.1517}{}}
\newlabel{iv:k118:part:negative@cref}{{[subsection][8][21]21.8}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.59}{{21.491}{1666}{The negative endpoint obstruction}{equation.21.491}{}}
\newlabel{iv:k118:eq:RJC.59@cref}{{[equation][491][21]21.491}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.60}{{21.492}{1666}{The negative endpoint obstruction}{equation.21.492}{}}
\newlabel{iv:k118:eq:RJC.60@cref}{{[equation][492][21]21.492}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:JFP.35}{{21.493}{1666}{The negative endpoint obstruction}{equation.21.493}{}}
\newlabel{iv:k118:eq:JFP.35@cref}{{[equation][493][21]21.493}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.61}{{21.493}{1666}{The negative endpoint obstruction}{equation.21.493}{}}
\newlabel{iv:k118:eq:RJC.61@cref}{{[equation][493][21]21.493}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:part:family}{{21.8}{1666}{The shorter parameter family and its collar maps}{section*.1519}{}}
\newlabel{iv:k118:part:family@cref}{{[subsection][8][21]21.8}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.62}{{21.494}{1666}{The shorter parameter family and its collar maps}{equation.21.494}{}}
\newlabel{iv:k118:eq:RJC.62@cref}{{[equation][494][21]21.494}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:JFP.36}{{21.495}{1666}{The shorter parameter family and its collar maps}{equation.21.495}{}}
\newlabel{iv:k118:eq:JFP.36@cref}{{[equation][495][21]21.495}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.63}{{21.495}{1666}{The shorter parameter family and its collar maps}{equation.21.495}{}}
\newlabel{iv:k118:eq:RJC.63@cref}{{[equation][495][21]21.495}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:RJC.64}{{21.496}{1666}{The shorter parameter family and its collar maps}{equation.21.496}{}}
\newlabel{iv:k118:eq:RJC.64@cref}{{[equation][496][21]21.496}{[1][1666][]1666}{}{}{}}
\newlabel{iv:k118:eq:JFP.37}{{21.497}{1667}{The shorter parameter family and its collar maps}{equation.21.497}{}}
\newlabel{iv:k118:eq:JFP.37@cref}{{[equation][497][21]21.497}{[1][1667][]1667}{}{}{}}
\newlabel{iv:k118:eq:RJC.65}{{21.497}{1667}{The shorter parameter family and its collar maps}{equation.21.497}{}}
\newlabel{iv:k118:eq:RJC.65@cref}{{[equation][497][21]21.497}{[1][1667][]1667}{}{}{}}
\newlabel{iv:k118:eq:RJC.66}{{21.498}{1667}{The shorter parameter family and its collar maps}{equation.21.498}{}}
\newlabel{iv:k118:eq:RJC.66@cref}{{[equation][498][21]21.498}{[1][1667][]1667}{}{}{}}
\newlabel{iv:k118:eq:RJC.67}{{21.499}{1667}{The shorter parameter family and its collar maps}{equation.21.499}{}}
\newlabel{iv:k118:eq:RJC.67@cref}{{[equation][499][21]21.499}{[1][1667][]1667}{}{}{}}
\newlabel{iv:k118:eq:RJC.68}{{21.500}{1667}{The shorter parameter family and its collar maps}{equation.21.500}{}}
\newlabel{iv:k118:eq:RJC.68@cref}{{[equation][500][21]21.500}{[1][1667][]1667}{}{}{}}
\newlabel{iv:k118:part:page}{{21.8}{1668}{The source page, line square and characteristic pair}{section*.1521}{}}
\newlabel{iv:k118:part:page@cref}{{[subsection][8][21]21.8}{[1][1667][]1668}{}{}{}}
\newlabel{iv:k118:eq:JFP.38}{{21.501}{1668}{The source page, line square and characteristic pair}{equation.21.501}{}}
\newlabel{iv:k118:eq:JFP.38@cref}{{[equation][501][21]21.501}{[1][1667][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.69}{{21.501}{1668}{The source page, line square and characteristic pair}{equation.21.501}{}}
\newlabel{iv:k118:eq:RJC.69@cref}{{[equation][501][21]21.501}{[1][1667][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.70}{{21.502}{1668}{The source page, line square and characteristic pair}{equation.21.502}{}}
\newlabel{iv:k118:eq:RJC.70@cref}{{[equation][502][21]21.502}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:JFP.39}{{21.503}{1668}{The source page, line square and characteristic pair}{equation.21.503}{}}
\newlabel{iv:k118:eq:JFP.39@cref}{{[equation][503][21]21.503}{[1][1668][]1668}{}{}{}}
\newlabel{layout:IV:16}{{21.503}{1668}{The source page, line square and characteristic pair}{equation.21.503}{}}
\newlabel{layout:IV:16@cref}{{[equation][503][21]21.503}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.71}{{21.503}{1668}{The source page, line square and characteristic pair}{equation.21.503}{}}
\newlabel{iv:k118:eq:RJC.71@cref}{{[equation][503][21]21.503}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.72}{{21.504}{1668}{The source page, line square and characteristic pair}{equation.21.504}{}}
\newlabel{iv:k118:eq:RJC.72@cref}{{[equation][504][21]21.504}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.73}{{21.505}{1668}{The source page, line square and characteristic pair}{equation.21.505}{}}
\newlabel{iv:k118:eq:RJC.73@cref}{{[equation][505][21]21.505}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:JFP.40}{{21.506}{1668}{The source page, line square and characteristic pair}{equation.21.506}{}}
\newlabel{iv:k118:eq:JFP.40@cref}{{[equation][506][21]21.506}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.74}{{21.506}{1668}{The source page, line square and characteristic pair}{equation.21.506}{}}
\newlabel{iv:k118:eq:RJC.74@cref}{{[equation][506][21]21.506}{[1][1668][]1668}{}{}{}}
\newlabel{iv:k118:eq:RJC.75}{{21.507}{1669}{The source page, line square and characteristic pair}{equation.21.507}{}}
\newlabel{iv:k118:eq:RJC.75@cref}{{[equation][507][21]21.507}{[1][1668][]1669}{}{}{}}
\newlabel{iv:k118:part:fans}{{21.8}{1669}{Fan maps, integral prisms and their return images}{section*.1523}{}}
\newlabel{iv:k118:part:fans@cref}{{[subsection][8][21]21.8}{[1][1669][]1669}{}{}{}}
\newlabel{iv:k118:eq:RJC.76}{{21.508}{1669}{Fan maps, integral prisms and their return images}{equation.21.508}{}}
\newlabel{iv:k118:eq:RJC.76@cref}{{[equation][508][21]21.508}{[1][1669][]1669}{}{}{}}
\newlabel{iv:k118:eq:RJC.77}{{21.509}{1669}{Fan maps, integral prisms and their return images}{equation.21.509}{}}
\newlabel{iv:k118:eq:RJC.77@cref}{{[equation][509][21]21.509}{[1][1669][]1669}{}{}{}}
\newlabel{iv:k118:eq:JFP.41}{{21.510}{1669}{Fan maps, integral prisms and their return images}{equation.21.510}{}}
\newlabel{iv:k118:eq:JFP.41@cref}{{[equation][510][21]21.510}{[1][1669][]1669}{}{}{}}
\newlabel{iv:k118:eq:RJC.78}{{21.510}{1669}{Fan maps, integral prisms and their return images}{equation.21.510}{}}
\newlabel{iv:k118:eq:RJC.78@cref}{{[equation][510][21]21.510}{[1][1669][]1669}{}{}{}}
\newlabel{iv:k118:eq:K118.native-seed-map}{{21.511}{1670}{Fan maps, integral prisms and their return images}{equation.21.511}{}}
\newlabel{iv:k118:eq:K118.native-seed-map@cref}{{[equation][511][21]21.511}{[1][1669][]1670}{}{}{}}
\newlabel{iv:k118:eq:JFP.42}{{21.512}{1670}{Fan maps, integral prisms and their return images}{equation.21.512}{}}
\newlabel{iv:k118:eq:JFP.42@cref}{{[equation][512][21]21.512}{[1][1670][]1670}{}{}{}}
\newlabel{iv:k118:eq:RJC.79}{{21.512}{1670}{Fan maps, integral prisms and their return images}{equation.21.512}{}}
\newlabel{iv:k118:eq:RJC.79@cref}{{[equation][512][21]21.512}{[1][1670][]1670}{}{}{}}
\newlabel{iv:k118:eq:JFP.43}{{21.513}{1670}{Fan maps, integral prisms and their return images}{equation.21.513}{}}
\newlabel{iv:k118:eq:JFP.43@cref}{{[equation][513][21]21.513}{[1][1670][]1670}{}{}{}}
\newlabel{iv:k118:eq:RJC.80}{{21.514}{1670}{Fan maps, integral prisms and their return images}{equation.21.514}{}}
\newlabel{iv:k118:eq:RJC.80@cref}{{[equation][514][21]21.514}{[1][1670][]1670}{}{}{}}
\newlabel{iv:k118:eq:RJC.81}{{21.515}{1671}{Fan maps, integral prisms and their return images}{equation.21.515}{}}
\newlabel{iv:k118:eq:RJC.81@cref}{{[equation][515][21]21.515}{[1][1670][]1671}{}{}{}}
\newlabel{iv:k118:eq:RJC.82}{{21.516}{1671}{Fan maps, integral prisms and their return images}{equation.21.516}{}}
\newlabel{iv:k118:eq:RJC.82@cref}{{[equation][516][21]21.516}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:eq:JFP.44}{{21.517}{1671}{Fan maps, integral prisms and their return images}{equation.21.517}{}}
\newlabel{iv:k118:eq:JFP.44@cref}{{[equation][517][21]21.517}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:eq:RJC.83}{{21.518}{1671}{Fan maps, integral prisms and their return images}{equation.21.518}{}}
\newlabel{iv:k118:eq:RJC.83@cref}{{[equation][518][21]21.518}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:eq:JFP.45}{{21.519}{1671}{Fan maps, integral prisms and their return images}{equation.21.519}{}}
\newlabel{iv:k118:eq:JFP.45@cref}{{[equation][519][21]21.519}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:eq:RJC.84}{{21.519}{1671}{Fan maps, integral prisms and their return images}{equation.21.519}{}}
\newlabel{iv:k118:eq:RJC.84@cref}{{[equation][519][21]21.519}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:part:paths}{{21.8}{1671}{Scalar paths and oriented mapping tori}{section*.1525}{}}
\newlabel{iv:k118:part:paths@cref}{{[subsection][8][21]21.8}{[1][1671][]1671}{}{}{}}
\newlabel{iv:k118:eq:RJC.85}{{21.520}{1672}{Scalar paths and oriented mapping tori}{equation.21.520}{}}
\newlabel{iv:k118:eq:RJC.85@cref}{{[equation][520][21]21.520}{[1][1671][]1672}{}{}{}}
\newlabel{iv:k118:eq:RJC.86}{{21.521}{1672}{Scalar paths and oriented mapping tori}{equation.21.521}{}}
\newlabel{iv:k118:eq:RJC.86@cref}{{[equation][521][21]21.521}{[1][1672][]1672}{}{}{}}
\newlabel{iv:k118:eq:RJC.87}{{21.522}{1672}{Scalar paths and oriented mapping tori}{equation.21.522}{}}
\newlabel{iv:k118:eq:RJC.87@cref}{{[equation][522][21]21.522}{[1][1672][]1672}{}{}{}}
\newlabel{iv:k118:eq:RJC.88}{{21.523}{1672}{Scalar paths and oriented mapping tori}{equation.21.523}{}}
\newlabel{iv:k118:eq:RJC.88@cref}{{[equation][523][21]21.523}{[1][1672][]1672}{}{}{}}
\newlabel{iv:k118:eq:RJC.89}{{21.524}{1672}{Scalar paths and oriented mapping tori}{equation.21.524}{}}
\newlabel{iv:k118:eq:RJC.89@cref}{{[equation][524][21]21.524}{[1][1672][]1672}{}{}{}}
\newlabel{night:P3K.119}{{21.9}{1672}{Ordinary-cap collision returns on the marked source}{theorem.21.9}{}}
\newlabel{night:P3K.119@cref}{{[theorem][9][21]21.9}{[1][1672][]1672}{}{}{}}
\newlabel{iv:k119:part:source}{{21.9}{1674}{The marked source and its collision points}{section*.1527}{}}
\newlabel{iv:k119:part:source@cref}{{[subsection][9][21]21.9}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:ORC.1}{{21.525}{1674}{The marked source and its collision points}{equation.21.525}{}}
\newlabel{iv:k119:eq:ORC.1@cref}{{[equation][525][21]21.525}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:OC45.1}{{21.525}{1674}{The marked source and its collision points}{equation.21.525}{}}
\newlabel{iv:k119:eq:OC45.1@cref}{{[equation][525][21]21.525}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:OC45.2}{{21.526}{1674}{The marked source and its collision points}{equation.21.526}{}}
\newlabel{iv:k119:eq:OC45.2@cref}{{[equation][526][21]21.526}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:ORC.2}{{21.527}{1674}{The marked source and its collision points}{equation.21.527}{}}
\newlabel{iv:k119:eq:ORC.2@cref}{{[equation][527][21]21.527}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:OC45.3}{{21.527}{1674}{The marked source and its collision points}{equation.21.527}{}}
\newlabel{iv:k119:eq:OC45.3@cref}{{[equation][527][21]21.527}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:eq:OC45.4}{{21.528}{1674}{The marked source and its collision points}{equation.21.528}{}}
\newlabel{iv:k119:eq:OC45.4@cref}{{[equation][528][21]21.528}{[1][1674][]1674}{}{}{}}
\newlabel{iv:k119:part:node}{{21.9}{1675}{The moving node and the complete point line}{section*.1529}{}}
\newlabel{iv:k119:part:node@cref}{{[subsection][9][21]21.9}{[1][1674][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.4}{{21.529}{1675}{The moving node and the complete point line}{equation.21.529}{}}
\newlabel{iv:k119:eq:ORC.4@cref}{{[equation][529][21]21.529}{[1][1674][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.5}{{21.529}{1675}{The moving node and the complete point line}{equation.21.529}{}}
\newlabel{iv:k119:eq:OC45.5@cref}{{[equation][529][21]21.529}{[1][1674][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.3}{{21.530}{1675}{The moving node and the complete point line}{equation.21.530}{}}
\newlabel{iv:k119:eq:ORC.3@cref}{{[equation][530][21]21.530}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.6}{{21.530}{1675}{The moving node and the complete point line}{equation.21.530}{}}
\newlabel{iv:k119:eq:OC45.6@cref}{{[equation][530][21]21.530}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.7}{{21.531}{1675}{The moving node and the complete point line}{equation.21.531}{}}
\newlabel{iv:k119:eq:OC45.7@cref}{{[equation][531][21]21.531}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.5}{{21.532}{1675}{The moving node and the complete point line}{equation.21.532}{}}
\newlabel{iv:k119:eq:ORC.5@cref}{{[equation][532][21]21.532}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.8}{{21.532}{1675}{The moving node and the complete point line}{equation.21.532}{}}
\newlabel{iv:k119:eq:OC45.8@cref}{{[equation][532][21]21.532}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.9}{{21.533}{1675}{The moving node and the complete point line}{equation.21.533}{}}
\newlabel{iv:k119:eq:OC45.9@cref}{{[equation][533][21]21.533}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.6}{{21.534}{1675}{The moving node and the complete point line}{equation.21.534}{}}
\newlabel{iv:k119:eq:ORC.6@cref}{{[equation][534][21]21.534}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.10}{{21.534}{1675}{The moving node and the complete point line}{equation.21.534}{}}
\newlabel{iv:k119:eq:OC45.10@cref}{{[equation][534][21]21.534}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.7}{{21.535}{1675}{The moving node and the complete point line}{equation.21.535}{}}
\newlabel{iv:k119:eq:ORC.7@cref}{{[equation][535][21]21.535}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.11}{{21.535}{1675}{The moving node and the complete point line}{equation.21.535}{}}
\newlabel{iv:k119:eq:OC45.11@cref}{{[equation][535][21]21.535}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.8}{{21.536}{1675}{The moving node and the complete point line}{equation.21.536}{}}
\newlabel{iv:k119:eq:ORC.8@cref}{{[equation][536][21]21.536}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.12}{{21.536}{1675}{The moving node and the complete point line}{equation.21.536}{}}
\newlabel{iv:k119:eq:OC45.12@cref}{{[equation][536][21]21.536}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.13}{{21.537}{1675}{The moving node and the complete point line}{equation.21.537}{}}
\newlabel{iv:k119:eq:OC45.13@cref}{{[equation][537][21]21.537}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.9}{{21.538}{1675}{The moving node and the complete point line}{equation.21.538}{}}
\newlabel{iv:k119:eq:ORC.9@cref}{{[equation][538][21]21.538}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.14}{{21.538}{1675}{The moving node and the complete point line}{equation.21.538}{}}
\newlabel{iv:k119:eq:OC45.14@cref}{{[equation][538][21]21.538}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.10}{{21.539}{1675}{The moving node and the complete point line}{equation.21.539}{}}
\newlabel{iv:k119:eq:ORC.10@cref}{{[equation][539][21]21.539}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:OC45.15}{{21.539}{1675}{The moving node and the complete point line}{equation.21.539}{}}
\newlabel{iv:k119:eq:OC45.15@cref}{{[equation][539][21]21.539}{[1][1675][]1675}{}{}{}}
\newlabel{iv:k119:eq:ORC.11}{{21.540}{1676}{The moving node and the complete point line}{equation.21.540}{}}
\newlabel{iv:k119:eq:ORC.11@cref}{{[equation][540][21]21.540}{[1][1675][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.16}{{21.540}{1676}{The moving node and the complete point line}{equation.21.540}{}}
\newlabel{iv:k119:eq:OC45.16@cref}{{[equation][540][21]21.540}{[1][1675][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.17}{{21.541}{1676}{The moving node and the complete point line}{equation.21.541}{}}
\newlabel{iv:k119:eq:OC45.17@cref}{{[equation][541][21]21.541}{[1][1675][]1676}{}{}{}}
\newlabel{iv:k119:eq:ORC.12}{{21.542}{1676}{The moving node and the complete point line}{equation.21.542}{}}
\newlabel{iv:k119:eq:ORC.12@cref}{{[equation][542][21]21.542}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.18}{{21.542}{1676}{The moving node and the complete point line}{equation.21.542}{}}
\newlabel{iv:k119:eq:OC45.18@cref}{{[equation][542][21]21.542}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.19}{{21.543}{1676}{The moving node and the complete point line}{equation.21.543}{}}
\newlabel{iv:k119:eq:OC45.19@cref}{{[equation][543][21]21.543}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:ORC.13}{{21.544}{1676}{The moving node and the complete point line}{equation.21.544}{}}
\newlabel{iv:k119:eq:ORC.13@cref}{{[equation][544][21]21.544}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.20}{{21.544}{1676}{The moving node and the complete point line}{equation.21.544}{}}
\newlabel{iv:k119:eq:OC45.20@cref}{{[equation][544][21]21.544}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:part:local-enlargement}{{21.9}{1676}{The local enlarged cap}{section*.1531}{}}
\newlabel{iv:k119:part:local-enlargement@cref}{{[subsection][9][21]21.9}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.21}{{21.545}{1676}{The local enlarged cap}{equation.21.545}{}}
\newlabel{iv:k119:eq:OC45.21@cref}{{[equation][545][21]21.545}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.22}{{21.546}{1676}{The local enlarged cap}{equation.21.546}{}}
\newlabel{iv:k119:eq:OC45.22@cref}{{[equation][546][21]21.546}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.23}{{21.547}{1676}{The local enlarged cap}{equation.21.547}{}}
\newlabel{iv:k119:eq:OC45.23@cref}{{[equation][547][21]21.547}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OC45.24}{{21.548}{1676}{The local enlarged cap}{equation.21.548}{}}
\newlabel{iv:k119:eq:OC45.24@cref}{{[equation][548][21]21.548}{[1][1676][]1676}{}{}{}}
\newlabel{iv:k119:eq:OCP.10}{{21.549}{1677}{The local enlarged cap}{equation.21.549}{}}
\newlabel{iv:k119:eq:OCP.10@cref}{{[equation][549][21]21.549}{[1][1676][]1677}{}{}{}}
\newlabel{iv:k119:eq:OC45.25}{{21.549}{1677}{The local enlarged cap}{equation.21.549}{}}
\newlabel{iv:k119:eq:OC45.25@cref}{{[equation][549][21]21.549}{[1][1676][]1677}{}{}{}}
\newlabel{iv:k119:eq:OC45.26}{{21.550}{1677}{The local enlarged cap}{equation.21.550}{}}
\newlabel{iv:k119:eq:OC45.26@cref}{{[equation][550][21]21.550}{[1][1677][]1677}{}{}{}}
\newlabel{iv:k119:eq:OC45.27}{{21.551}{1677}{The local enlarged cap}{equation.21.551}{}}
\newlabel{iv:k119:eq:OC45.27@cref}{{[equation][551][21]21.551}{[1][1677][]1677}{}{}{}}
\newlabel{iv:k119:part:translations}{{21.9}{1677}{Extending translations and the period sheaf}{section*.1533}{}}
\newlabel{iv:k119:part:translations@cref}{{[subsection][9][21]21.9}{[1][1677][]1677}{}{}{}}
\newlabel{iv:k119:eq:OC45.28}{{21.552}{1677}{Extending translations and the period sheaf}{equation.21.552}{}}
\newlabel{iv:k119:eq:OC45.28@cref}{{[equation][552][21]21.552}{[1][1677][]1677}{}{}{}}
\newlabel{iv:k119:eq:ORC.14}{{21.553}{1678}{Extending translations and the period sheaf}{equation.21.553}{}}
\newlabel{iv:k119:eq:ORC.14@cref}{{[equation][553][21]21.553}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.29}{{21.553}{1678}{Extending translations and the period sheaf}{equation.21.553}{}}
\newlabel{iv:k119:eq:OC45.29@cref}{{[equation][553][21]21.553}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OCGC.1}{{21.554}{1678}{Extending translations and the period sheaf}{equation.21.554}{}}
\newlabel{iv:k119:eq:OCGC.1@cref}{{[equation][554][21]21.554}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:ORC.15}{{21.554}{1678}{Extending translations and the period sheaf}{equation.21.554}{}}
\newlabel{iv:k119:eq:ORC.15@cref}{{[equation][554][21]21.554}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.30}{{21.554}{1678}{Extending translations and the period sheaf}{equation.21.554}{}}
\newlabel{iv:k119:eq:OC45.30@cref}{{[equation][554][21]21.554}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.31}{{21.555}{1678}{Extending translations and the period sheaf}{equation.21.555}{}}
\newlabel{iv:k119:eq:OC45.31@cref}{{[equation][555][21]21.555}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:ORC.16}{{21.556}{1678}{Extending translations and the period sheaf}{equation.21.556}{}}
\newlabel{iv:k119:eq:ORC.16@cref}{{[equation][556][21]21.556}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.32}{{21.556}{1678}{Extending translations and the period sheaf}{equation.21.556}{}}
\newlabel{iv:k119:eq:OC45.32@cref}{{[equation][556][21]21.556}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OCGC.2}{{21.557}{1678}{Extending translations and the period sheaf}{equation.21.557}{}}
\newlabel{iv:k119:eq:OCGC.2@cref}{{[equation][557][21]21.557}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:ORC.17}{{21.557}{1678}{Extending translations and the period sheaf}{equation.21.557}{}}
\newlabel{iv:k119:eq:ORC.17@cref}{{[equation][557][21]21.557}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.33}{{21.557}{1678}{Extending translations and the period sheaf}{equation.21.557}{}}
\newlabel{iv:k119:eq:OC45.33@cref}{{[equation][557][21]21.557}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.34}{{21.558}{1678}{Extending translations and the period sheaf}{equation.21.558}{}}
\newlabel{iv:k119:eq:OC45.34@cref}{{[equation][558][21]21.558}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:ORC.18}{{21.559}{1678}{Extending translations and the period sheaf}{equation.21.559}{}}
\newlabel{iv:k119:eq:ORC.18@cref}{{[equation][559][21]21.559}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:OC45.35}{{21.559}{1678}{Extending translations and the period sheaf}{equation.21.559}{}}
\newlabel{iv:k119:eq:OC45.35@cref}{{[equation][559][21]21.559}{[1][1678][]1678}{}{}{}}
\newlabel{iv:k119:eq:ORC.19}{{21.560}{1679}{Extending translations and the period sheaf}{equation.21.560}{}}
\newlabel{iv:k119:eq:ORC.19@cref}{{[equation][560][21]21.560}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OC45.36}{{21.560}{1679}{Extending translations and the period sheaf}{equation.21.560}{}}
\newlabel{iv:k119:eq:OC45.36@cref}{{[equation][560][21]21.560}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:ORC.20}{{21.561}{1679}{Extending translations and the period sheaf}{equation.21.561}{}}
\newlabel{iv:k119:eq:ORC.20@cref}{{[equation][561][21]21.561}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OC45.37}{{21.561}{1679}{Extending translations and the period sheaf}{equation.21.561}{}}
\newlabel{iv:k119:eq:OC45.37@cref}{{[equation][561][21]21.561}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:ORC.21}{{21.562}{1679}{Extending translations and the period sheaf}{equation.21.562}{}}
\newlabel{iv:k119:eq:ORC.21@cref}{{[equation][562][21]21.562}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OC45.38}{{21.562}{1679}{Extending translations and the period sheaf}{equation.21.562}{}}
\newlabel{iv:k119:eq:OC45.38@cref}{{[equation][562][21]21.562}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:part:integral}{{21.9}{1679}{The integral comparison on the based cells}{section*.1535}{}}
\newlabel{iv:k119:part:integral@cref}{{[subsection][9][21]21.9}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OCP.6}{{21.563}{1679}{The integral comparison on the based cells}{equation.21.563}{}}
\newlabel{iv:k119:eq:OCP.6@cref}{{[equation][563][21]21.563}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:ORC.22}{{21.563}{1679}{The integral comparison on the based cells}{equation.21.563}{}}
\newlabel{iv:k119:eq:ORC.22@cref}{{[equation][563][21]21.563}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OC45.39}{{21.563}{1679}{The integral comparison on the based cells}{equation.21.563}{}}
\newlabel{iv:k119:eq:OC45.39@cref}{{[equation][563][21]21.563}{[1][1679][]1679}{}{}{}}
\newlabel{iv:k119:eq:OCP.1}{{21.564}{1680}{The integral comparison on the based cells}{equation.21.564}{}}
\newlabel{iv:k119:eq:OCP.1@cref}{{[equation][564][21]21.564}{[1][1679][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.2}{{21.565}{1680}{The integral comparison on the based cells}{equation.21.565}{}}
\newlabel{iv:k119:eq:OCP.2@cref}{{[equation][565][21]21.565}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:ORC.23}{{21.565}{1680}{The integral comparison on the based cells}{equation.21.565}{}}
\newlabel{iv:k119:eq:ORC.23@cref}{{[equation][565][21]21.565}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OC45.40}{{21.565}{1680}{The integral comparison on the based cells}{equation.21.565}{}}
\newlabel{iv:k119:eq:OC45.40@cref}{{[equation][565][21]21.565}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.3}{{21.566}{1680}{The integral comparison on the based cells}{equation.21.566}{}}
\newlabel{iv:k119:eq:OCP.3@cref}{{[equation][566][21]21.566}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:ORC.24}{{21.566}{1680}{The integral comparison on the based cells}{equation.21.566}{}}
\newlabel{iv:k119:eq:ORC.24@cref}{{[equation][566][21]21.566}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OC45.41}{{21.566}{1680}{The integral comparison on the based cells}{equation.21.566}{}}
\newlabel{iv:k119:eq:OC45.41@cref}{{[equation][566][21]21.566}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.4}{{21.567}{1680}{The integral comparison on the based cells}{equation.21.567}{}}
\newlabel{iv:k119:eq:OCP.4@cref}{{[equation][567][21]21.567}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:ORC.25}{{21.567}{1680}{The integral comparison on the based cells}{equation.21.567}{}}
\newlabel{iv:k119:eq:ORC.25@cref}{{[equation][567][21]21.567}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OC45.42}{{21.567}{1680}{The integral comparison on the based cells}{equation.21.567}{}}
\newlabel{iv:k119:eq:OC45.42@cref}{{[equation][567][21]21.567}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.5}{{21.568}{1680}{The integral comparison on the based cells}{equation.21.568}{}}
\newlabel{iv:k119:eq:OCP.5@cref}{{[equation][568][21]21.568}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.7}{{21.569}{1680}{The integral comparison on the based cells}{equation.21.569}{}}
\newlabel{iv:k119:eq:OCP.7@cref}{{[equation][569][21]21.569}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.9}{{21.569}{1680}{The integral comparison on the based cells}{equation.21.569}{}}
\newlabel{iv:k119:eq:OCP.9@cref}{{[equation][569][21]21.569}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OC45.43}{{21.569}{1680}{The integral comparison on the based cells}{equation.21.569}{}}
\newlabel{iv:k119:eq:OC45.43@cref}{{[equation][569][21]21.569}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.8}{{21.570}{1680}{The integral comparison on the based cells}{equation.21.570}{}}
\newlabel{iv:k119:eq:OCP.8@cref}{{[equation][570][21]21.570}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.9a}{{21.571}{1680}{The integral comparison on the based cells}{equation.21.571}{}}
\newlabel{iv:k119:eq:OCP.9a@cref}{{[equation][571][21]21.571}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:ORC.26}{{21.571}{1680}{The integral comparison on the based cells}{equation.21.571}{}}
\newlabel{iv:k119:eq:ORC.26@cref}{{[equation][571][21]21.571}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OC45.44}{{21.571}{1680}{The integral comparison on the based cells}{equation.21.571}{}}
\newlabel{iv:k119:eq:OC45.44@cref}{{[equation][571][21]21.571}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:ORC.27}{{21.572}{1680}{The integral comparison on the based cells}{equation.21.572}{}}
\newlabel{iv:k119:eq:ORC.27@cref}{{[equation][572][21]21.572}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.15}{{21.572}{1680}{The integral comparison on the based cells}{equation.21.572}{}}
\newlabel{iv:k119:eq:OCP.15@cref}{{[equation][572][21]21.572}{[1][1680][]1680}{}{}{}}
\newlabel{iv:k119:eq:OCP.16}{{21.573}{1681}{The integral comparison on the based cells}{equation.21.573}{}}
\newlabel{iv:k119:eq:OCP.16@cref}{{[equation][573][21]21.573}{[1][1680][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.45}{{21.573}{1681}{The integral comparison on the based cells}{equation.21.573}{}}
\newlabel{iv:k119:eq:OC45.45@cref}{{[equation][573][21]21.573}{[1][1680][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.17}{{21.574}{1681}{The integral comparison on the based cells}{equation.21.574}{}}
\newlabel{iv:k119:eq:OCP.17@cref}{{[equation][574][21]21.574}{[1][1680][]1681}{}{}{}}
\newlabel{iv:k119:eq:ORC.28}{{21.574}{1681}{The integral comparison on the based cells}{equation.21.574}{}}
\newlabel{iv:k119:eq:ORC.28@cref}{{[equation][574][21]21.574}{[1][1680][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.46}{{21.574}{1681}{The integral comparison on the based cells}{equation.21.574}{}}
\newlabel{iv:k119:eq:OC45.46@cref}{{[equation][574][21]21.574}{[1][1680][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.18}{{21.575}{1681}{The integral comparison on the based cells}{equation.21.575}{}}
\newlabel{iv:k119:eq:OCP.18@cref}{{[equation][575][21]21.575}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.47}{{21.575}{1681}{The integral comparison on the based cells}{equation.21.575}{}}
\newlabel{iv:k119:eq:OC45.47@cref}{{[equation][575][21]21.575}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.19}{{21.576}{1681}{The integral comparison on the based cells}{equation.21.576}{}}
\newlabel{iv:k119:eq:OCP.19@cref}{{[equation][576][21]21.576}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:ORC.29}{{21.576}{1681}{The integral comparison on the based cells}{equation.21.576}{}}
\newlabel{iv:k119:eq:ORC.29@cref}{{[equation][576][21]21.576}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.48}{{21.576}{1681}{The integral comparison on the based cells}{equation.21.576}{}}
\newlabel{iv:k119:eq:OC45.48@cref}{{[equation][576][21]21.576}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.20}{{21.577}{1681}{The integral comparison on the based cells}{equation.21.577}{}}
\newlabel{iv:k119:eq:OCP.20@cref}{{[equation][577][21]21.577}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:ORC.30}{{21.577}{1681}{The integral comparison on the based cells}{equation.21.577}{}}
\newlabel{iv:k119:eq:ORC.30@cref}{{[equation][577][21]21.577}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.49}{{21.577}{1681}{The integral comparison on the based cells}{equation.21.577}{}}
\newlabel{iv:k119:eq:OC45.49@cref}{{[equation][577][21]21.577}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.21}{{21.578}{1681}{The integral comparison on the based cells}{equation.21.578}{}}
\newlabel{iv:k119:eq:OCP.21@cref}{{[equation][578][21]21.578}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:ORC.31}{{21.578}{1681}{The integral comparison on the based cells}{equation.21.578}{}}
\newlabel{iv:k119:eq:ORC.31@cref}{{[equation][578][21]21.578}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OC45.50}{{21.578}{1681}{The integral comparison on the based cells}{equation.21.578}{}}
\newlabel{iv:k119:eq:OC45.50@cref}{{[equation][578][21]21.578}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:part:comparison}{{21.9}{1681}{The holomorphic cap comparison}{section*.1537}{}}
\newlabel{iv:k119:part:comparison@cref}{{[subsection][9][21]21.9}{[1][1681][]1681}{}{}{}}
\newlabel{iv:k119:eq:OCP.11}{{21.579}{1682}{The holomorphic cap comparison}{equation.21.579}{}}
\newlabel{iv:k119:eq:OCP.11@cref}{{[equation][579][21]21.579}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OCGC.3}{{21.579}{1682}{The holomorphic cap comparison}{equation.21.579}{}}
\newlabel{iv:k119:eq:OCGC.3@cref}{{[equation][579][21]21.579}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.51}{{21.579}{1682}{The holomorphic cap comparison}{equation.21.579}{}}
\newlabel{iv:k119:eq:OC45.51@cref}{{[equation][579][21]21.579}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.52}{{21.580}{1682}{The holomorphic cap comparison}{equation.21.580}{}}
\newlabel{iv:k119:eq:OC45.52@cref}{{[equation][580][21]21.580}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OCP.12}{{21.581}{1682}{The holomorphic cap comparison}{equation.21.581}{}}
\newlabel{iv:k119:eq:OCP.12@cref}{{[equation][581][21]21.581}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:ORC.32}{{21.581}{1682}{The holomorphic cap comparison}{equation.21.581}{}}
\newlabel{iv:k119:eq:ORC.32@cref}{{[equation][581][21]21.581}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.53}{{21.581}{1682}{The holomorphic cap comparison}{equation.21.581}{}}
\newlabel{iv:k119:eq:OC45.53@cref}{{[equation][581][21]21.581}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OCP.13}{{21.582}{1682}{The holomorphic cap comparison}{equation.21.582}{}}
\newlabel{iv:k119:eq:OCP.13@cref}{{[equation][582][21]21.582}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:ORC.33}{{21.582}{1682}{The holomorphic cap comparison}{equation.21.582}{}}
\newlabel{iv:k119:eq:ORC.33@cref}{{[equation][582][21]21.582}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.54}{{21.582}{1682}{The holomorphic cap comparison}{equation.21.582}{}}
\newlabel{iv:k119:eq:OC45.54@cref}{{[equation][582][21]21.582}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.55}{{21.583}{1682}{The holomorphic cap comparison}{equation.21.583}{}}
\newlabel{iv:k119:eq:OC45.55@cref}{{[equation][583][21]21.583}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OCP.14}{{21.584}{1682}{The holomorphic cap comparison}{equation.21.584}{}}
\newlabel{iv:k119:eq:OCP.14@cref}{{[equation][584][21]21.584}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OCGC.4}{{21.584}{1682}{The holomorphic cap comparison}{equation.21.584}{}}
\newlabel{iv:k119:eq:OCGC.4@cref}{{[equation][584][21]21.584}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:ORC.34}{{21.584}{1682}{The holomorphic cap comparison}{equation.21.584}{}}
\newlabel{iv:k119:eq:ORC.34@cref}{{[equation][584][21]21.584}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:OC45.56}{{21.584}{1682}{The holomorphic cap comparison}{equation.21.584}{}}
\newlabel{iv:k119:eq:OC45.56@cref}{{[equation][584][21]21.584}{[1][1682][]1682}{}{}{}}
\newlabel{iv:k119:eq:frame-bridge}{{21.585}{1683}{The holomorphic cap comparison}{equation.21.585}{}}
\newlabel{iv:k119:eq:frame-bridge@cref}{{[equation][585][21]21.585}{[1][1682][]1683}{}{}{}}
\newlabel{iv:k119:part:endpoint}{{21.9}{1683}{Parameter jumps and the physical endpoint}{section*.1539}{}}
\newlabel{iv:k119:part:endpoint@cref}{{[subsection][9][21]21.9}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:ORC.35}{{21.586}{1683}{Parameter jumps and the physical endpoint}{equation.21.586}{}}
\newlabel{iv:k119:eq:ORC.35@cref}{{[equation][586][21]21.586}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OC45.57}{{21.586}{1683}{Parameter jumps and the physical endpoint}{equation.21.586}{}}
\newlabel{iv:k119:eq:OC45.57@cref}{{[equation][586][21]21.586}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:ORC.36}{{21.587}{1683}{Parameter jumps and the physical endpoint}{equation.21.587}{}}
\newlabel{iv:k119:eq:ORC.36@cref}{{[equation][587][21]21.587}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OC45.58}{{21.587}{1683}{Parameter jumps and the physical endpoint}{equation.21.587}{}}
\newlabel{iv:k119:eq:OC45.58@cref}{{[equation][587][21]21.587}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OCP.22}{{21.588}{1683}{Parameter jumps and the physical endpoint}{equation.21.588}{}}
\newlabel{iv:k119:eq:OCP.22@cref}{{[equation][588][21]21.588}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OCP.23}{{21.588}{1683}{Parameter jumps and the physical endpoint}{equation.21.588}{}}
\newlabel{iv:k119:eq:OCP.23@cref}{{[equation][588][21]21.588}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OCGC.5}{{21.588}{1683}{Parameter jumps and the physical endpoint}{equation.21.588}{}}
\newlabel{iv:k119:eq:OCGC.5@cref}{{[equation][588][21]21.588}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:ORC.37}{{21.588}{1683}{Parameter jumps and the physical endpoint}{equation.21.588}{}}
\newlabel{iv:k119:eq:ORC.37@cref}{{[equation][588][21]21.588}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OC45.59}{{21.588}{1683}{Parameter jumps and the physical endpoint}{equation.21.588}{}}
\newlabel{iv:k119:eq:OC45.59@cref}{{[equation][588][21]21.588}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OC45.60}{{21.589}{1683}{Parameter jumps and the physical endpoint}{equation.21.589}{}}
\newlabel{iv:k119:eq:OC45.60@cref}{{[equation][589][21]21.589}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:ORC.38}{{21.590}{1683}{Parameter jumps and the physical endpoint}{equation.21.590}{}}
\newlabel{iv:k119:eq:ORC.38@cref}{{[equation][590][21]21.590}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:OC45.61}{{21.590}{1683}{Parameter jumps and the physical endpoint}{equation.21.590}{}}
\newlabel{iv:k119:eq:OC45.61@cref}{{[equation][590][21]21.590}{[1][1683][]1683}{}{}{}}
\newlabel{iv:k119:eq:ORC.39}{{21.591}{1684}{Parameter jumps and the physical endpoint}{equation.21.591}{}}
\newlabel{iv:k119:eq:ORC.39@cref}{{[equation][591][21]21.591}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:OC45.62}{{21.591}{1684}{Parameter jumps and the physical endpoint}{equation.21.591}{}}
\newlabel{iv:k119:eq:OC45.62@cref}{{[equation][591][21]21.591}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:OCGC.6}{{21.592}{1684}{Parameter jumps and the physical endpoint}{equation.21.592}{}}
\newlabel{iv:k119:eq:OCGC.6@cref}{{[equation][592][21]21.592}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:ORC.40}{{21.592}{1684}{Parameter jumps and the physical endpoint}{equation.21.592}{}}
\newlabel{iv:k119:eq:ORC.40@cref}{{[equation][592][21]21.592}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:OC45.63}{{21.592}{1684}{Parameter jumps and the physical endpoint}{equation.21.592}{}}
\newlabel{iv:k119:eq:OC45.63@cref}{{[equation][592][21]21.592}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:ORC.41}{{21.593}{1684}{Parameter jumps and the physical endpoint}{equation.21.593}{}}
\newlabel{iv:k119:eq:ORC.41@cref}{{[equation][593][21]21.593}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:OC45.64}{{21.593}{1684}{Parameter jumps and the physical endpoint}{equation.21.593}{}}
\newlabel{iv:k119:eq:OC45.64@cref}{{[equation][593][21]21.593}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:part:protected}{{21.9}{1684}{The protected cap and the return}{section*.1541}{}}
\newlabel{iv:k119:part:protected@cref}{{[subsection][9][21]21.9}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:ORC.42}{{21.594}{1684}{The protected cap and the return}{equation.21.594}{}}
\newlabel{iv:k119:eq:ORC.42@cref}{{[equation][594][21]21.594}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:OC45.65}{{21.594}{1684}{The protected cap and the return}{equation.21.594}{}}
\newlabel{iv:k119:eq:OC45.65@cref}{{[equation][594][21]21.594}{[1][1684][]1684}{}{}{}}
\newlabel{iv:k119:eq:ORC.43}{{21.595}{1685}{The protected cap and the return}{equation.21.595}{}}
\newlabel{iv:k119:eq:ORC.43@cref}{{[equation][595][21]21.595}{[1][1685][]1685}{}{}{}}
\newlabel{iv:k119:eq:OC45.66}{{21.595}{1685}{The protected cap and the return}{equation.21.595}{}}
\newlabel{iv:k119:eq:OC45.66@cref}{{[equation][595][21]21.595}{[1][1685][]1685}{}{}{}}
\newlabel{night:P3K.111}{{21.10}{1686}{The selected nodal return for the doubled point line}{theorem.21.10}{}}
\newlabel{night:P3K.111@cref}{{[theorem][10][21]21.10}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:ASI2.1}{{21.596}{1686}{The selected nodal return for the doubled point line}{equation.21.596}{}}
\newlabel{iv:k111:eq:ASI2.1@cref}{{[equation][596][21]21.596}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:head-miller}{{21.597}{1686}{The selected nodal return for the doubled point line}{equation.21.597}{}}
\newlabel{iv:k111:eq:head-miller@cref}{{[equation][597][21]21.597}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:ASI2.2}{{21.598}{1686}{The selected nodal return for the doubled point line}{equation.21.598}{}}
\newlabel{iv:k111:eq:ASI2.2@cref}{{[equation][598][21]21.598}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:ASI2.3}{{21.599}{1686}{The selected nodal return for the doubled point line}{equation.21.599}{}}
\newlabel{iv:k111:eq:ASI2.3@cref}{{[equation][599][21]21.599}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:part:source}{{21.10}{1686}{The marked source and selected height}{section*.1543}{}}
\newlabel{iv:k111:part:source@cref}{{[subsection][10][21]21.10}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:source:1}{{21.600}{1686}{The marked source and selected height}{equation.21.600}{}}
\newlabel{iv:k111:eq:source:1@cref}{{[equation][600][21]21.600}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:source:2}{{21.601}{1686}{The marked source and selected height}{equation.21.601}{}}
\newlabel{iv:k111:eq:source:2@cref}{{[equation][601][21]21.601}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:SI2.1}{{21.602}{1686}{The marked source and selected height}{equation.21.602}{}}
\newlabel{iv:k111:eq:SI2.1@cref}{{[equation][602][21]21.602}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:SI2.2}{{21.603}{1686}{The marked source and selected height}{equation.21.603}{}}
\newlabel{iv:k111:eq:SI2.2@cref}{{[equation][603][21]21.603}{[1][1686][]1686}{}{}{}}
\newlabel{iv:k111:eq:source:5}{{21.604}{1687}{The marked source and selected height}{equation.21.604}{}}
\newlabel{iv:k111:eq:source:5@cref}{{[equation][604][21]21.604}{[1][1686][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.3}{{21.605}{1687}{The marked source and selected height}{equation.21.605}{}}
\newlabel{iv:k111:eq:SI2.3@cref}{{[equation][605][21]21.605}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.4}{{21.606}{1687}{The marked source and selected height}{equation.21.606}{}}
\newlabel{iv:k111:eq:SI2.4@cref}{{[equation][606][21]21.606}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:source:8}{{21.607}{1687}{The marked source and selected height}{equation.21.607}{}}
\newlabel{iv:k111:eq:source:8@cref}{{[equation][607][21]21.607}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.5}{{21.608}{1687}{The marked source and selected height}{equation.21.608}{}}
\newlabel{iv:k111:eq:SI2.5@cref}{{[equation][608][21]21.608}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:part:miller}{{21.10}{1687}{The point line and six Miller factors}{section*.1545}{}}
\newlabel{iv:k111:part:miller@cref}{{[subsection][10][21]21.10}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:miller:1}{{21.609}{1687}{The point line and six Miller factors}{equation.21.609}{}}
\newlabel{iv:k111:eq:miller:1@cref}{{[equation][609][21]21.609}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.6}{{21.610}{1687}{The point line and six Miller factors}{equation.21.610}{}}
\newlabel{iv:k111:eq:SI2.6@cref}{{[equation][610][21]21.610}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:miller:3}{{21.611}{1687}{The point line and six Miller factors}{equation.21.611}{}}
\newlabel{iv:k111:eq:miller:3@cref}{{[equation][611][21]21.611}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:miller:4}{{21.612}{1687}{The point line and six Miller factors}{equation.21.612}{}}
\newlabel{iv:k111:eq:miller:4@cref}{{[equation][612][21]21.612}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.7}{{21.613}{1687}{The point line and six Miller factors}{equation.21.613}{}}
\newlabel{iv:k111:eq:SI2.7@cref}{{[equation][613][21]21.613}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:ASI2.4}{{21.614}{1687}{The point line and six Miller factors}{equation.21.614}{}}
\newlabel{iv:k111:eq:ASI2.4@cref}{{[equation][614][21]21.614}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:SI2.8}{{21.614}{1687}{The point line and six Miller factors}{equation.21.614}{}}
\newlabel{iv:k111:eq:SI2.8@cref}{{[equation][614][21]21.614}{[1][1687][]1687}{}{}{}}
\newlabel{iv:k111:eq:ASI2.5}{{21.615}{1688}{The point line and six Miller factors}{equation.21.615}{}}
\newlabel{iv:k111:eq:ASI2.5@cref}{{[equation][615][21]21.615}{[1][1687][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.9}{{21.615}{1688}{The point line and six Miller factors}{equation.21.615}{}}
\newlabel{iv:k111:eq:SI2.9@cref}{{[equation][615][21]21.615}{[1][1687][]1688}{}{}{}}
\newlabel{iv:k111:eq:miller:8}{{21.616}{1688}{The point line and six Miller factors}{equation.21.616}{}}
\newlabel{iv:k111:eq:miller:8@cref}{{[equation][616][21]21.616}{[1][1687][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.10}{{21.617}{1688}{The point line and six Miller factors}{equation.21.617}{}}
\newlabel{iv:k111:eq:SI2.10@cref}{{[equation][617][21]21.617}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:ASI2.6}{{21.618}{1688}{The point line and six Miller factors}{equation.21.618}{}}
\newlabel{iv:k111:eq:ASI2.6@cref}{{[equation][618][21]21.618}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.11}{{21.618}{1688}{The point line and six Miller factors}{equation.21.618}{}}
\newlabel{iv:k111:eq:SI2.11@cref}{{[equation][618][21]21.618}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.12}{{21.619}{1688}{The point line and six Miller factors}{equation.21.619}{}}
\newlabel{iv:k111:eq:SI2.12@cref}{{[equation][619][21]21.619}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.13}{{21.620}{1688}{The point line and six Miller factors}{equation.21.620}{}}
\newlabel{iv:k111:eq:SI2.13@cref}{{[equation][620][21]21.620}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.14}{{21.621}{1688}{The point line and six Miller factors}{equation.21.621}{}}
\newlabel{iv:k111:eq:SI2.14@cref}{{[equation][621][21]21.621}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:part:graph}{{21.10}{1688}{The point/O graph and its Cartier modules}{section*.1547}{}}
\newlabel{iv:k111:part:graph@cref}{{[subsection][10][21]21.10}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.15}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:SI2.15@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:SI2.16}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:SI2.16@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:IL.20}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:IL.20@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:IL.21}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:IL.21@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:ASI2.15}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:ASI2.15@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:I2P.2}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:I2P.2@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:I2P.1}{{21.622}{1688}{The point/O graph and its Cartier modules}{equation.21.622}{}}
\newlabel{iv:k111:eq:I2P.1@cref}{{[equation][622][21]21.622}{[1][1688][]1688}{}{}{}}
\newlabel{iv:k111:eq:graph:2}{{21.623}{1689}{The point/O graph and its Cartier modules}{equation.21.623}{}}
\newlabel{iv:k111:eq:graph:2@cref}{{[equation][623][21]21.623}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:SI2.17}{{21.624}{1689}{The point/O graph and its Cartier modules}{equation.21.624}{}}
\newlabel{iv:k111:eq:SI2.17@cref}{{[equation][624][21]21.624}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:IL.23}{{21.624}{1689}{The point/O graph and its Cartier modules}{equation.21.624}{}}
\newlabel{iv:k111:eq:IL.23@cref}{{[equation][624][21]21.624}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:I2P.3}{{21.624}{1689}{The point/O graph and its Cartier modules}{equation.21.624}{}}
\newlabel{iv:k111:eq:I2P.3@cref}{{[equation][624][21]21.624}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:I2P.4}{{21.625}{1689}{The point/O graph and its Cartier modules}{equation.21.625}{}}
\newlabel{iv:k111:eq:I2P.4@cref}{{[equation][625][21]21.625}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:SI2.18}{{21.626}{1689}{The point/O graph and its Cartier modules}{equation.21.626}{}}
\newlabel{iv:k111:eq:SI2.18@cref}{{[equation][626][21]21.626}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:IL.24}{{21.626}{1689}{The point/O graph and its Cartier modules}{equation.21.626}{}}
\newlabel{iv:k111:eq:IL.24@cref}{{[equation][626][21]21.626}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:ASI2.16}{{21.626}{1689}{The point/O graph and its Cartier modules}{equation.21.626}{}}
\newlabel{iv:k111:eq:ASI2.16@cref}{{[equation][626][21]21.626}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:I2P.6}{{21.626}{1689}{The point/O graph and its Cartier modules}{equation.21.626}{}}
\newlabel{iv:k111:eq:I2P.6@cref}{{[equation][626][21]21.626}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:I2P.5}{{21.626}{1689}{The point/O graph and its Cartier modules}{equation.21.626}{}}
\newlabel{iv:k111:eq:I2P.5@cref}{{[equation][626][21]21.626}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:graph:6}{{21.627}{1689}{The point/O graph and its Cartier modules}{equation.21.627}{}}
\newlabel{iv:k111:eq:graph:6@cref}{{[equation][627][21]21.627}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:SI2.19}{{21.628}{1689}{The point/O graph and its Cartier modules}{equation.21.628}{}}
\newlabel{iv:k111:eq:SI2.19@cref}{{[equation][628][21]21.628}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:IL.25}{{21.628}{1689}{The point/O graph and its Cartier modules}{equation.21.628}{}}
\newlabel{iv:k111:eq:IL.25@cref}{{[equation][628][21]21.628}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:eq:I2P.7}{{21.628}{1689}{The point/O graph and its Cartier modules}{equation.21.628}{}}
\newlabel{iv:k111:eq:I2P.7@cref}{{[equation][628][21]21.628}{[1][1689][]1689}{}{}{}}
\newlabel{iv:k111:part:graph-periods}{{21.10}{1690}{Period maps on the point/O graph}{section*.1549}{}}
\newlabel{iv:k111:part:graph-periods@cref}{{[subsection][10][21]21.10}{[1][1689][]1690}{}{}{}}
\newlabel{iv:k111:eq:I2P.8}{{21.629}{1690}{Period maps on the point/O graph}{equation.21.629}{}}
\newlabel{iv:k111:eq:I2P.8@cref}{{[equation][629][21]21.629}{[1][1689][]1690}{}{}{}}
\newlabel{iv:k111:eq:SI2.20}{{21.630}{1690}{Period maps on the point/O graph}{equation.21.630}{}}
\newlabel{iv:k111:eq:SI2.20@cref}{{[equation][630][21]21.630}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:I2P.9}{{21.630}{1690}{Period maps on the point/O graph}{equation.21.630}{}}
\newlabel{iv:k111:eq:I2P.9@cref}{{[equation][630][21]21.630}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:part:reflection}{{21.10}{1690}{The two marked source branches}{section*.1551}{}}
\newlabel{iv:k111:part:reflection@cref}{{[subsection][10][21]21.10}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:reflection:1}{{21.631}{1690}{The two marked source branches}{equation.21.631}{}}
\newlabel{iv:k111:eq:reflection:1@cref}{{[equation][631][21]21.631}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:SI2.21}{{21.632}{1690}{The two marked source branches}{equation.21.632}{}}
\newlabel{iv:k111:eq:SI2.21@cref}{{[equation][632][21]21.632}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:part:cap}{{21.10}{1690}{The good cubic cap and annular map}{section*.1553}{}}
\newlabel{iv:k111:part:cap@cref}{{[subsection][10][21]21.10}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:ASI2.25}{{21.633}{1690}{The good cubic cap and annular map}{equation.21.633}{}}
\newlabel{iv:k111:eq:ASI2.25@cref}{{[equation][633][21]21.633}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:SI2.22}{{21.633}{1690}{The good cubic cap and annular map}{equation.21.633}{}}
\newlabel{iv:k111:eq:SI2.22@cref}{{[equation][633][21]21.633}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:SI2.23}{{21.634}{1690}{The good cubic cap and annular map}{equation.21.634}{}}
\newlabel{iv:k111:eq:SI2.23@cref}{{[equation][634][21]21.634}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:ASI2.26}{{21.635}{1690}{The good cubic cap and annular map}{equation.21.635}{}}
\newlabel{iv:k111:eq:ASI2.26@cref}{{[equation][635][21]21.635}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:SI2.24}{{21.635}{1690}{The good cubic cap and annular map}{equation.21.635}{}}
\newlabel{iv:k111:eq:SI2.24@cref}{{[equation][635][21]21.635}{[1][1690][]1690}{}{}{}}
\newlabel{iv:k111:eq:ASI2.27}{{21.636}{1691}{The good cubic cap and annular map}{equation.21.636}{}}
\newlabel{iv:k111:eq:ASI2.27@cref}{{[equation][636][21]21.636}{[1][1690][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.25}{{21.636}{1691}{The good cubic cap and annular map}{equation.21.636}{}}
\newlabel{iv:k111:eq:SI2.25@cref}{{[equation][636][21]21.636}{[1][1690][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.26}{{21.637}{1691}{The good cubic cap and annular map}{equation.21.637}{}}
\newlabel{iv:k111:eq:SI2.26@cref}{{[equation][637][21]21.637}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:cap:6}{{21.638}{1691}{The good cubic cap and annular map}{equation.21.638}{}}
\newlabel{iv:k111:eq:cap:6@cref}{{[equation][638][21]21.638}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:ASI2.28}{{21.639}{1691}{The good cubic cap and annular map}{equation.21.639}{}}
\newlabel{iv:k111:eq:ASI2.28@cref}{{[equation][639][21]21.639}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.27}{{21.639}{1691}{The good cubic cap and annular map}{equation.21.639}{}}
\newlabel{iv:k111:eq:SI2.27@cref}{{[equation][639][21]21.639}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:ASI2.29}{{21.640}{1691}{The good cubic cap and annular map}{equation.21.640}{}}
\newlabel{iv:k111:eq:ASI2.29@cref}{{[equation][640][21]21.640}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.28}{{21.640}{1691}{The good cubic cap and annular map}{equation.21.640}{}}
\newlabel{iv:k111:eq:SI2.28@cref}{{[equation][640][21]21.640}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:part:parents}{{21.10}{1691}{The period parents and their character maps}{section*.1555}{}}
\newlabel{iv:k111:part:parents@cref}{{[subsection][10][21]21.10}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.29}{{21.641}{1691}{The period parents and their character maps}{equation.21.641}{}}
\newlabel{iv:k111:eq:SI2.29@cref}{{[equation][641][21]21.641}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.38}{{21.642}{1691}{The period parents and their character maps}{equation.21.642}{}}
\newlabel{iv:k111:eq:SI2.38@cref}{{[equation][642][21]21.642}{[1][1691][]1691}{}{}{}}
\newlabel{iv:k111:eq:SI2.39}{{21.643}{1692}{The period parents and their character maps}{equation.21.643}{}}
\newlabel{iv:k111:eq:SI2.39@cref}{{[equation][643][21]21.643}{[1][1691][]1692}{}{}{}}
\newlabel{iv:k111:eq:SI2.40}{{21.644}{1692}{The period parents and their character maps}{equation.21.644}{}}
\newlabel{iv:k111:eq:SI2.40@cref}{{[equation][644][21]21.644}{[1][1691][]1692}{}{}{}}
\newlabel{iv:k111:eq:SI2.41}{{21.645}{1692}{The period parents and their character maps}{equation.21.645}{}}
\newlabel{iv:k111:eq:SI2.41@cref}{{[equation][645][21]21.645}{[1][1692][]1692}{}{}{}}
\newlabel{iv:k111:eq:parents:6}{{21.646}{1692}{The period parents and their character maps}{equation.21.646}{}}
\newlabel{iv:k111:eq:parents:6@cref}{{[equation][646][21]21.646}{[1][1692][]1692}{}{}{}}
\newlabel{iv:k111:eq:SI2.46}{{21.647}{1692}{The period parents and their character maps}{equation.21.647}{}}
\newlabel{iv:k111:eq:SI2.46@cref}{{[equation][647][21]21.647}{[1][1692][]1692}{}{}{}}
\newlabel{iv:k111:eq:parents:8}{{21.648}{1692}{The period parents and their character maps}{equation.21.648}{}}
\newlabel{iv:k111:eq:parents:8@cref}{{[equation][648][21]21.648}{[1][1692][]1692}{}{}{}}
\newlabel{iv:k111:eq:parents:9}{{21.649}{1692}{The period parents and their character maps}{equation.21.649}{}}
\newlabel{iv:k111:eq:parents:9@cref}{{[equation][649][21]21.649}{[1][1692][]1692}{}{}{}}
\newlabel{iv:k111:eq:parents:10}{{21.650}{1693}{The period parents and their character maps}{equation.21.650}{}}
\newlabel{iv:k111:eq:parents:10@cref}{{[equation][650][21]21.650}{[1][1692][]1693}{}{}{}}
\newlabel{iv:k111:eq:parents:11}{{21.651}{1693}{The period parents and their character maps}{equation.21.651}{}}
\newlabel{iv:k111:eq:parents:11@cref}{{[equation][651][21]21.651}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:part:parent-lattices}{{21.10}{1693}{The endpoint lattices and source volume}{section*.1557}{}}
\newlabel{iv:k111:part:parent-lattices@cref}{{[subsection][10][21]21.10}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.42}{{21.652}{1693}{The endpoint lattices and source volume}{equation.21.652}{}}
\newlabel{iv:k111:eq:SI2.42@cref}{{[equation][652][21]21.652}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.43}{{21.653}{1693}{The endpoint lattices and source volume}{equation.21.653}{}}
\newlabel{iv:k111:eq:SI2.43@cref}{{[equation][653][21]21.653}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:ASI2.13}{{21.654}{1693}{The endpoint lattices and source volume}{equation.21.654}{}}
\newlabel{iv:k111:eq:ASI2.13@cref}{{[equation][654][21]21.654}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.44}{{21.654}{1693}{The endpoint lattices and source volume}{equation.21.654}{}}
\newlabel{iv:k111:eq:SI2.44@cref}{{[equation][654][21]21.654}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.45}{{21.655}{1693}{The endpoint lattices and source volume}{equation.21.655}{}}
\newlabel{iv:k111:eq:SI2.45@cref}{{[equation][655][21]21.655}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:parent-lattices:5}{{21.656}{1693}{The endpoint lattices and source volume}{equation.21.656}{}}
\newlabel{iv:k111:eq:parent-lattices:5@cref}{{[equation][656][21]21.656}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.47}{{21.657}{1693}{The endpoint lattices and source volume}{equation.21.657}{}}
\newlabel{iv:k111:eq:SI2.47@cref}{{[equation][657][21]21.657}{[1][1693][]1693}{}{}{}}
\newlabel{iv:k111:eq:SI2.48}{{21.658}{1694}{The endpoint lattices and source volume}{equation.21.658}{}}
\newlabel{iv:k111:eq:SI2.48@cref}{{[equation][658][21]21.658}{[1][1693][]1694}{}{}{}}
\newlabel{iv:k111:part:compactness}{{21.10}{1694}{The logarithmic cut and compactness}{section*.1559}{}}
\newlabel{iv:k111:part:compactness@cref}{{[subsection][10][21]21.10}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.7}{{21.659}{1694}{The logarithmic cut and compactness}{equation.21.659}{}}
\newlabel{iv:k111:eq:ASI2.7@cref}{{[equation][659][21]21.659}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.8}{{21.660}{1694}{The logarithmic cut and compactness}{equation.21.660}{}}
\newlabel{iv:k111:eq:ASI2.8@cref}{{[equation][660][21]21.660}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:SI2.30}{{21.661}{1694}{The logarithmic cut and compactness}{equation.21.661}{}}
\newlabel{iv:k111:eq:SI2.30@cref}{{[equation][661][21]21.661}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.9}{{21.661}{1694}{The logarithmic cut and compactness}{equation.21.661}{}}
\newlabel{iv:k111:eq:ASI2.9@cref}{{[equation][661][21]21.661}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.10}{{21.662}{1694}{The logarithmic cut and compactness}{equation.21.662}{}}
\newlabel{iv:k111:eq:ASI2.10@cref}{{[equation][662][21]21.662}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.11}{{21.663}{1694}{The logarithmic cut and compactness}{equation.21.663}{}}
\newlabel{iv:k111:eq:ASI2.11@cref}{{[equation][663][21]21.663}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.12}{{21.664}{1694}{The logarithmic cut and compactness}{equation.21.664}{}}
\newlabel{iv:k111:eq:ASI2.12@cref}{{[equation][664][21]21.664}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:eq:ASI2.14}{{21.665}{1694}{The logarithmic cut and compactness}{equation.21.665}{}}
\newlabel{iv:k111:eq:ASI2.14@cref}{{[equation][665][21]21.665}{[1][1694][]1694}{}{}{}}
\newlabel{iv:k111:part:common-fan}{{21.10}{1695}{The common fan}{section*.1561}{}}
\newlabel{iv:k111:part:common-fan@cref}{{[subsection][10][21]21.10}{[1][1695][]1695}{}{}{}}
\newlabel{iv:k111:eq:common-fan:1}{{21.666}{1695}{The common fan}{equation.21.666}{}}
\newlabel{iv:k111:eq:common-fan:1@cref}{{[equation][666][21]21.666}{[1][1695][]1695}{}{}{}}
\newlabel{iv:k111:eq:common-fan:2}{{21.667}{1695}{The common fan}{equation.21.667}{}}
\newlabel{iv:k111:eq:common-fan:2@cref}{{[equation][667][21]21.667}{[1][1695][]1695}{}{}{}}
\newlabel{iv:k111:eq:common-fan:3}{{21.668}{1695}{The common fan}{equation.21.668}{}}
\newlabel{iv:k111:eq:common-fan:3@cref}{{[equation][668][21]21.668}{[1][1695][]1695}{}{}{}}
\newlabel{iv:k111:eq:common-fan:4}{{21.669}{1696}{The common fan}{equation.21.669}{}}
\newlabel{iv:k111:eq:common-fan:4@cref}{{[equation][669][21]21.669}{[1][1695][]1696}{}{}{}}
\newlabel{iv:k111:part:end-fans}{{21.10}{1696}{The endpoint fans}{section*.1563}{}}
\newlabel{iv:k111:part:end-fans@cref}{{[subsection][10][21]21.10}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:1}{{21.670}{1696}{The endpoint fans}{equation.21.670}{}}
\newlabel{iv:k111:eq:end-fans:1@cref}{{[equation][670][21]21.670}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:2}{{21.671}{1696}{The endpoint fans}{equation.21.671}{}}
\newlabel{iv:k111:eq:end-fans:2@cref}{{[equation][671][21]21.671}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:3}{{21.672}{1696}{The endpoint fans}{equation.21.672}{}}
\newlabel{iv:k111:eq:end-fans:3@cref}{{[equation][672][21]21.672}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:4}{{21.673}{1696}{The endpoint fans}{equation.21.673}{}}
\newlabel{iv:k111:eq:end-fans:4@cref}{{[equation][673][21]21.673}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:5}{{21.674}{1696}{The endpoint fans}{equation.21.674}{}}
\newlabel{iv:k111:eq:end-fans:5@cref}{{[equation][674][21]21.674}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:eq:end-fans:6}{{21.675}{1696}{The endpoint fans}{equation.21.675}{}}
\newlabel{iv:k111:eq:end-fans:6@cref}{{[equation][675][21]21.675}{[1][1696][]1696}{}{}{}}
\newlabel{iv:k111:part:exterior-modules}{{21.10}{1697}{The exterior graph and torus action}{section*.1565}{}}
\newlabel{iv:k111:part:exterior-modules@cref}{{[subsection][10][21]21.10}{[1][1697][]1697}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:1}{{21.676}{1697}{The exterior graph and torus action}{equation.21.676}{}}
\newlabel{iv:k111:eq:exterior-modules:1@cref}{{[equation][676][21]21.676}{[1][1697][]1697}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:2}{{21.677}{1697}{The exterior graph and torus action}{equation.21.677}{}}
\newlabel{iv:k111:eq:exterior-modules:2@cref}{{[equation][677][21]21.677}{[1][1697][]1697}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:3}{{21.678}{1697}{The exterior graph and torus action}{equation.21.678}{}}
\newlabel{iv:k111:eq:exterior-modules:3@cref}{{[equation][678][21]21.678}{[1][1697][]1697}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:4}{{21.679}{1698}{The exterior graph and torus action}{equation.21.679}{}}
\newlabel{iv:k111:eq:exterior-modules:4@cref}{{[equation][679][21]21.679}{[1][1697][]1698}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:5}{{21.680}{1698}{The exterior graph and torus action}{equation.21.680}{}}
\newlabel{iv:k111:eq:exterior-modules:5@cref}{{[equation][680][21]21.680}{[1][1697][]1698}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:6}{{21.681}{1698}{The exterior graph and torus action}{equation.21.681}{}}
\newlabel{iv:k111:eq:exterior-modules:6@cref}{{[equation][681][21]21.681}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:eq:exterior-modules:7}{{21.682}{1698}{The exterior graph and torus action}{equation.21.682}{}}
\newlabel{iv:k111:eq:exterior-modules:7@cref}{{[equation][682][21]21.682}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:part:reference-source}{{21.10}{1698}{The scalar reference and two-node source}{section*.1567}{}}
\newlabel{iv:k111:part:reference-source@cref}{{[subsection][10][21]21.10}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:eq:RB.1}{{21.683}{1698}{The scalar reference and two-node source}{equation.21.683}{}}
\newlabel{iv:k111:eq:RB.1@cref}{{[equation][683][21]21.683}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:eq:reference-source:2}{{21.684}{1698}{The scalar reference and two-node source}{equation.21.684}{}}
\newlabel{iv:k111:eq:reference-source:2@cref}{{[equation][684][21]21.684}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:eq:RB.2}{{21.685}{1698}{The scalar reference and two-node source}{equation.21.685}{}}
\newlabel{iv:k111:eq:RB.2@cref}{{[equation][685][21]21.685}{[1][1698][]1698}{}{}{}}
\newlabel{iv:k111:eq:RB.3}{{21.686}{1699}{The scalar reference and two-node source}{equation.21.686}{}}
\newlabel{iv:k111:eq:RB.3@cref}{{[equation][686][21]21.686}{[1][1698][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.4}{{21.687}{1699}{The scalar reference and two-node source}{equation.21.687}{}}
\newlabel{iv:k111:eq:RB.4@cref}{{[equation][687][21]21.687}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.5}{{21.688}{1699}{The scalar reference and two-node source}{equation.21.688}{}}
\newlabel{iv:k111:eq:RB.5@cref}{{[equation][688][21]21.688}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.6}{{21.689}{1699}{The scalar reference and two-node source}{equation.21.689}{}}
\newlabel{iv:k111:eq:RB.6@cref}{{[equation][689][21]21.689}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:part:reference-factors}{{21.10}{1699}{The ordered factor charts at the selected node}{section*.1569}{}}
\newlabel{iv:k111:part:reference-factors@cref}{{[subsection][10][21]21.10}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.7}{{21.690}{1699}{The ordered factor charts at the selected node}{equation.21.690}{}}
\newlabel{iv:k111:eq:RB.7@cref}{{[equation][690][21]21.690}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.8}{{21.691}{1699}{The ordered factor charts at the selected node}{equation.21.691}{}}
\newlabel{iv:k111:eq:RB.8@cref}{{[equation][691][21]21.691}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:ASI2.17}{{21.692}{1699}{The ordered factor charts at the selected node}{equation.21.692}{}}
\newlabel{iv:k111:eq:ASI2.17@cref}{{[equation][692][21]21.692}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.9}{{21.692}{1699}{The ordered factor charts at the selected node}{equation.21.692}{}}
\newlabel{iv:k111:eq:RB.9@cref}{{[equation][692][21]21.692}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.10}{{21.693}{1699}{The ordered factor charts at the selected node}{equation.21.693}{}}
\newlabel{iv:k111:eq:RB.10@cref}{{[equation][693][21]21.693}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:ASI2.18}{{21.694}{1699}{The ordered factor charts at the selected node}{equation.21.694}{}}
\newlabel{iv:k111:eq:ASI2.18@cref}{{[equation][694][21]21.694}{[1][1699][]1699}{}{}{}}
\newlabel{iv:k111:eq:RB.11}{{21.695}{1700}{The ordered factor charts at the selected node}{equation.21.695}{}}
\newlabel{iv:k111:eq:RB.11@cref}{{[equation][695][21]21.695}{[1][1699][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.12}{{21.696}{1700}{The ordered factor charts at the selected node}{equation.21.696}{}}
\newlabel{iv:k111:eq:RB.12@cref}{{[equation][696][21]21.696}{[1][1699][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.13}{{21.697}{1700}{The ordered factor charts at the selected node}{equation.21.697}{}}
\newlabel{iv:k111:eq:RB.13@cref}{{[equation][697][21]21.697}{[1][1699][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.14}{{21.698}{1700}{The ordered factor charts at the selected node}{equation.21.698}{}}
\newlabel{iv:k111:eq:RB.14@cref}{{[equation][698][21]21.698}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.15}{{21.699}{1700}{The ordered factor charts at the selected node}{equation.21.699}{}}
\newlabel{iv:k111:eq:RB.15@cref}{{[equation][699][21]21.699}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:reference-factors:11}{{21.700}{1700}{The ordered factor charts at the selected node}{equation.21.700}{}}
\newlabel{iv:k111:eq:reference-factors:11@cref}{{[equation][700][21]21.700}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:part:reference-periods}{{21.10}{1700}{Source and line periods on the reference}{section*.1571}{}}
\newlabel{iv:k111:part:reference-periods@cref}{{[subsection][10][21]21.10}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.16}{{21.701}{1700}{Source and line periods on the reference}{equation.21.701}{}}
\newlabel{iv:k111:eq:RB.16@cref}{{[equation][701][21]21.701}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.17}{{21.702}{1700}{Source and line periods on the reference}{equation.21.702}{}}
\newlabel{iv:k111:eq:RB.17@cref}{{[equation][702][21]21.702}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.17a}{{21.703}{1700}{Source and line periods on the reference}{equation.21.703}{}}
\newlabel{iv:k111:eq:RB.17a@cref}{{[equation][703][21]21.703}{[1][1700][]1700}{}{}{}}
\newlabel{iv:k111:eq:RB.18}{{21.704}{1701}{Source and line periods on the reference}{equation.21.704}{}}
\newlabel{iv:k111:eq:RB.18@cref}{{[equation][704][21]21.704}{[1][1700][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.19}{{21.705}{1701}{Source and line periods on the reference}{equation.21.705}{}}
\newlabel{iv:k111:eq:RB.19@cref}{{[equation][705][21]21.705}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.20}{{21.706}{1701}{Source and line periods on the reference}{equation.21.706}{}}
\newlabel{iv:k111:eq:RB.20@cref}{{[equation][706][21]21.706}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.21}{{21.707}{1701}{Source and line periods on the reference}{equation.21.707}{}}
\newlabel{iv:k111:eq:RB.21@cref}{{[equation][707][21]21.707}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.22}{{21.708}{1701}{Source and line periods on the reference}{equation.21.708}{}}
\newlabel{iv:k111:eq:RB.22@cref}{{[equation][708][21]21.708}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:part:reference-cap}{{21.10}{1701}{The reference cap and parameter closing}{section*.1573}{}}
\newlabel{iv:k111:part:reference-cap@cref}{{[subsection][10][21]21.10}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:reference-cap:1}{{21.709}{1701}{The reference cap and parameter closing}{equation.21.709}{}}
\newlabel{iv:k111:eq:reference-cap:1@cref}{{[equation][709][21]21.709}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.23}{{21.710}{1701}{The reference cap and parameter closing}{equation.21.710}{}}
\newlabel{iv:k111:eq:RB.23@cref}{{[equation][710][21]21.710}{[1][1701][]1701}{}{}{}}
\newlabel{iv:k111:eq:RB.25}{{21.711}{1702}{The reference cap and parameter closing}{equation.21.711}{}}
\newlabel{iv:k111:eq:RB.25@cref}{{[equation][711][21]21.711}{[1][1702][]1702}{}{}{}}
\newlabel{iv:k111:part:reference-transport}{{21.10}{1702}{Relative source and line transport}{section*.1575}{}}
\newlabel{iv:k111:part:reference-transport@cref}{{[subsection][10][21]21.10}{[1][1702][]1702}{}{}{}}
\newlabel{iv:k111:eq:RB.26}{{21.712}{1702}{Relative source and line transport}{equation.21.712}{}}
\newlabel{iv:k111:eq:RB.26@cref}{{[equation][712][21]21.712}{[1][1702][]1702}{}{}{}}
\newlabel{iv:k111:eq:RB.27}{{21.713}{1702}{Relative source and line transport}{equation.21.713}{}}
\newlabel{iv:k111:eq:RB.27@cref}{{[equation][713][21]21.713}{[1][1702][]1702}{}{}{}}
\newlabel{iv:k111:eq:ASI2.22}{{21.714}{1703}{Relative source and line transport}{equation.21.714}{}}
\newlabel{iv:k111:eq:ASI2.22@cref}{{[equation][714][21]21.714}{[1][1702][]1703}{}{}{}}
\newlabel{iv:k111:eq:RB.28a}{{21.714}{1703}{Relative source and line transport}{equation.21.714}{}}
\newlabel{iv:k111:eq:RB.28a@cref}{{[equation][714][21]21.714}{[1][1702][]1703}{}{}{}}
\newlabel{iv:k111:eq:IL.28}{{21.714}{1703}{Relative source and line transport}{equation.21.714}{}}
\newlabel{iv:k111:eq:IL.28@cref}{{[equation][714][21]21.714}{[1][1702][]1703}{}{}{}}
\newlabel{iv:k111:eq:RB.28}{{21.714}{1703}{Relative source and line transport}{equation.21.714}{}}
\newlabel{iv:k111:eq:RB.28@cref}{{[equation][714][21]21.714}{[1][1702][]1703}{}{}{}}
\newlabel{iv:k111:eq:reference-transport:4}{{21.715}{1703}{Relative source and line transport}{equation.21.715}{}}
\newlabel{iv:k111:eq:reference-transport:4@cref}{{[equation][715][21]21.715}{[1][1703][]1703}{}{}{}}
\newlabel{iv:k111:eq:ASI2.23}{{21.716}{1703}{Relative source and line transport}{equation.21.716}{}}
\newlabel{iv:k111:eq:ASI2.23@cref}{{[equation][716][21]21.716}{[1][1703][]1703}{}{}{}}
\newlabel{iv:k111:eq:IL.29}{{21.716}{1703}{Relative source and line transport}{equation.21.716}{}}
\newlabel{iv:k111:eq:IL.29@cref}{{[equation][716][21]21.716}{[1][1703][]1703}{}{}{}}
\newlabel{iv:k111:eq:RB.29}{{21.716}{1703}{Relative source and line transport}{equation.21.716}{}}
\newlabel{iv:k111:eq:RB.29@cref}{{[equation][716][21]21.716}{[1][1703][]1703}{}{}{}}
\newlabel{iv:k111:eq:reference-transport:6}{{21.717}{1703}{Relative source and line transport}{equation.21.717}{}}
\newlabel{iv:k111:eq:reference-transport:6@cref}{{[equation][717][21]21.717}{[1][1703][]1703}{}{}{}}
\newlabel{iv:k111:eq:ASI2.24}{{21.718}{1704}{Relative source and line transport}{equation.21.718}{}}
\newlabel{iv:k111:eq:ASI2.24@cref}{{[equation][718][21]21.718}{[1][1703][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.32}{{21.718}{1704}{Relative source and line transport}{equation.21.718}{}}
\newlabel{iv:k111:eq:IL.32@cref}{{[equation][718][21]21.718}{[1][1703][]1704}{}{}{}}
\newlabel{iv:k111:eq:RB.30}{{21.718}{1704}{Relative source and line transport}{equation.21.718}{}}
\newlabel{iv:k111:eq:RB.30@cref}{{[equation][718][21]21.718}{[1][1703][]1704}{}{}{}}
\newlabel{iv:k111:part:lower}{{21.10}{1704}{The twelve lower source surfaces}{section*.1577}{}}
\newlabel{iv:k111:part:lower@cref}{{[subsection][10][21]21.10}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.2}{{21.719}{1704}{The twelve lower source surfaces}{equation.21.719}{}}
\newlabel{iv:k111:eq:IL.2@cref}{{[equation][719][21]21.719}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.3}{{21.720}{1704}{The twelve lower source surfaces}{equation.21.720}{}}
\newlabel{iv:k111:eq:IL.3@cref}{{[equation][720][21]21.720}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.4}{{21.721}{1704}{The twelve lower source surfaces}{equation.21.721}{}}
\newlabel{iv:k111:eq:IL.4@cref}{{[equation][721][21]21.721}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.5}{{21.722}{1704}{The twelve lower source surfaces}{equation.21.722}{}}
\newlabel{iv:k111:eq:IL.5@cref}{{[equation][722][21]21.722}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.6}{{21.723}{1704}{The twelve lower source surfaces}{equation.21.723}{}}
\newlabel{iv:k111:eq:IL.6@cref}{{[equation][723][21]21.723}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.7}{{21.724}{1704}{The twelve lower source surfaces}{equation.21.724}{}}
\newlabel{iv:k111:eq:IL.7@cref}{{[equation][724][21]21.724}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:IL.8}{{21.725}{1704}{The twelve lower source surfaces}{equation.21.725}{}}
\newlabel{iv:k111:eq:IL.8@cref}{{[equation][725][21]21.725}{[1][1704][]1704}{}{}{}}
\newlabel{iv:k111:eq:lower:8}{{21.726}{1705}{The twelve lower source surfaces}{equation.21.726}{}}
\newlabel{iv:k111:eq:lower:8@cref}{{[equation][726][21]21.726}{[1][1704][]1705}{}{}{}}
\newlabel{iv:k111:part:lower-transport}{{21.10}{1705}{The lower-to-reference map}{section*.1579}{}}
\newlabel{iv:k111:part:lower-transport@cref}{{[subsection][10][21]21.10}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:IL.22}{{21.727}{1705}{The lower-to-reference map}{equation.21.727}{}}
\newlabel{iv:k111:eq:IL.22@cref}{{[equation][727][21]21.727}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:RB.31}{{21.728}{1705}{The lower-to-reference map}{equation.21.728}{}}
\newlabel{iv:k111:eq:RB.31@cref}{{[equation][728][21]21.728}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:ASI2.19}{{21.728}{1705}{The lower-to-reference map}{equation.21.728}{}}
\newlabel{iv:k111:eq:ASI2.19@cref}{{[equation][728][21]21.728}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:IL.26}{{21.728}{1705}{The lower-to-reference map}{equation.21.728}{}}
\newlabel{iv:k111:eq:IL.26@cref}{{[equation][728][21]21.728}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:ASI2.20}{{21.729}{1705}{The lower-to-reference map}{equation.21.729}{}}
\newlabel{iv:k111:eq:ASI2.20@cref}{{[equation][729][21]21.729}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:IL.27a}{{21.729}{1705}{The lower-to-reference map}{equation.21.729}{}}
\newlabel{iv:k111:eq:IL.27a@cref}{{[equation][729][21]21.729}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:RB.32}{{21.730}{1705}{The lower-to-reference map}{equation.21.730}{}}
\newlabel{iv:k111:eq:RB.32@cref}{{[equation][730][21]21.730}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:ASI2.21}{{21.730}{1705}{The lower-to-reference map}{equation.21.730}{}}
\newlabel{iv:k111:eq:ASI2.21@cref}{{[equation][730][21]21.730}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:IL.27}{{21.730}{1705}{The lower-to-reference map}{equation.21.730}{}}
\newlabel{iv:k111:eq:IL.27@cref}{{[equation][730][21]21.730}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:IL.27b}{{21.730}{1705}{The lower-to-reference map}{equation.21.730}{}}
\newlabel{iv:k111:eq:IL.27b@cref}{{[equation][730][21]21.730}{[1][1705][]1705}{}{}{}}
\newlabel{iv:k111:eq:RB.31a}{{21.731}{1706}{The lower-to-reference map}{equation.21.731}{}}
\newlabel{iv:k111:eq:RB.31a@cref}{{[equation][731][21]21.731}{[1][1705][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.30}{{21.731}{1706}{The lower-to-reference map}{equation.21.731}{}}
\newlabel{iv:k111:eq:IL.30@cref}{{[equation][731][21]21.731}{[1][1705][]1706}{}{}{}}
\newlabel{iv:k111:part:cube}{{21.10}{1706}{The cube frame and lower doubles}{section*.1581}{}}
\newlabel{iv:k111:part:cube@cref}{{[subsection][10][21]21.10}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:RB.33}{{21.732}{1706}{The cube frame and lower doubles}{equation.21.732}{}}
\newlabel{iv:k111:eq:RB.33@cref}{{[equation][732][21]21.732}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.33}{{21.732}{1706}{The cube frame and lower doubles}{equation.21.732}{}}
\newlabel{iv:k111:eq:IL.33@cref}{{[equation][732][21]21.732}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.34}{{21.733}{1706}{The cube frame and lower doubles}{equation.21.733}{}}
\newlabel{iv:k111:eq:IL.34@cref}{{[equation][733][21]21.733}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.35}{{21.734}{1706}{The cube frame and lower doubles}{equation.21.734}{}}
\newlabel{iv:k111:eq:IL.35@cref}{{[equation][734][21]21.734}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.35a}{{21.735}{1706}{The cube frame and lower doubles}{equation.21.735}{}}
\newlabel{iv:k111:eq:IL.35a@cref}{{[equation][735][21]21.735}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.36}{{21.736}{1706}{The cube frame and lower doubles}{equation.21.736}{}}
\newlabel{iv:k111:eq:IL.36@cref}{{[equation][736][21]21.736}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:RB.34}{{21.737}{1706}{The cube frame and lower doubles}{equation.21.737}{}}
\newlabel{iv:k111:eq:RB.34@cref}{{[equation][737][21]21.737}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.37}{{21.737}{1706}{The cube frame and lower doubles}{equation.21.737}{}}
\newlabel{iv:k111:eq:IL.37@cref}{{[equation][737][21]21.737}{[1][1706][]1706}{}{}{}}
\newlabel{iv:k111:eq:IL.38}{{21.738}{1707}{The cube frame and lower doubles}{equation.21.738}{}}
\newlabel{iv:k111:eq:IL.38@cref}{{[equation][738][21]21.738}{[1][1706][]1707}{}{}{}}
\newlabel{iv:k111:part:surface-euler}{{21.10}{1707}{The physical surface contribution}{section*.1583}{}}
\newlabel{iv:k111:part:surface-euler@cref}{{[subsection][10][21]21.10}{[1][1707][]1707}{}{}{}}
\newlabel{iv:k111:eq:IL.41}{{21.739}{1707}{The physical surface contribution}{equation.21.739}{}}
\newlabel{iv:k111:eq:IL.41@cref}{{[equation][739][21]21.739}{[1][1707][]1707}{}{}{}}
\newlabel{iv:k111:eq:surface-euler:2}{{21.740}{1707}{The physical surface contribution}{equation.21.740}{}}
\newlabel{iv:k111:eq:surface-euler:2@cref}{{[equation][740][21]21.740}{[1][1707][]1707}{}{}{}}
\newlabel{iv:k111:eq:ASI2.41}{{21.741}{1707}{The physical surface contribution}{equation.21.741}{}}
\newlabel{iv:k111:eq:ASI2.41@cref}{{[equation][741][21]21.741}{[1][1707][]1707}{}{}{}}
\newlabel{iv:k111:part:native-fan}{{21.10}{1708}{The selected native fan}{section*.1585}{}}
\newlabel{iv:k111:part:native-fan@cref}{{[subsection][10][21]21.10}{[1][1707][]1708}{}{}{}}
\newlabel{iv:k111:eq:native-fan:1}{{21.742}{1708}{The selected native fan}{equation.21.742}{}}
\newlabel{iv:k111:eq:native-fan:1@cref}{{[equation][742][21]21.742}{[1][1707][]1708}{}{}{}}
\newlabel{iv:k111:eq:native-fan:2}{{21.743}{1708}{The selected native fan}{equation.21.743}{}}
\newlabel{iv:k111:eq:native-fan:2@cref}{{[equation][743][21]21.743}{[1][1707][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.1}{{21.744}{1708}{The selected native fan}{equation.21.744}{}}
\newlabel{iv:k111:eq:NS.1@cref}{{[equation][744][21]21.744}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.2}{{21.745}{1708}{The selected native fan}{equation.21.745}{}}
\newlabel{iv:k111:eq:NS.2@cref}{{[equation][745][21]21.745}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.3}{{21.746}{1708}{The selected native fan}{equation.21.746}{}}
\newlabel{iv:k111:eq:NS.3@cref}{{[equation][746][21]21.746}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.4}{{21.747}{1708}{The selected native fan}{equation.21.747}{}}
\newlabel{iv:k111:eq:NS.4@cref}{{[equation][747][21]21.747}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.5}{{21.748}{1708}{The selected native fan}{equation.21.748}{}}
\newlabel{iv:k111:eq:NS.5@cref}{{[equation][748][21]21.748}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:part:native-charts}{{21.10}{1708}{The two regular native charts}{section*.1587}{}}
\newlabel{iv:k111:part:native-charts@cref}{{[subsection][10][21]21.10}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.6}{{21.749}{1708}{The two regular native charts}{equation.21.749}{}}
\newlabel{iv:k111:eq:NS.6@cref}{{[equation][749][21]21.749}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.7}{{21.750}{1708}{The two regular native charts}{equation.21.750}{}}
\newlabel{iv:k111:eq:NS.7@cref}{{[equation][750][21]21.750}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.8}{{21.751}{1708}{The two regular native charts}{equation.21.751}{}}
\newlabel{iv:k111:eq:NS.8@cref}{{[equation][751][21]21.751}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.9}{{21.752}{1708}{The two regular native charts}{equation.21.752}{}}
\newlabel{iv:k111:eq:NS.9@cref}{{[equation][752][21]21.752}{[1][1708][]1708}{}{}{}}
\newlabel{iv:k111:eq:NS.10}{{21.753}{1709}{The two regular native charts}{equation.21.753}{}}
\newlabel{iv:k111:eq:NS.10@cref}{{[equation][753][21]21.753}{[1][1708][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.11}{{21.754}{1709}{The two regular native charts}{equation.21.754}{}}
\newlabel{iv:k111:eq:NS.11@cref}{{[equation][754][21]21.754}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.12}{{21.755}{1709}{The two regular native charts}{equation.21.755}{}}
\newlabel{iv:k111:eq:NS.12@cref}{{[equation][755][21]21.755}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.13}{{21.756}{1709}{The two regular native charts}{equation.21.756}{}}
\newlabel{iv:k111:eq:NS.13@cref}{{[equation][756][21]21.756}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.14}{{21.757}{1709}{The two regular native charts}{equation.21.757}{}}
\newlabel{iv:k111:eq:NS.14@cref}{{[equation][757][21]21.757}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.15}{{21.758}{1709}{The two regular native charts}{equation.21.758}{}}
\newlabel{iv:k111:eq:NS.15@cref}{{[equation][758][21]21.758}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:ASI2.31}{{21.759}{1709}{The two regular native charts}{equation.21.759}{}}
\newlabel{iv:k111:eq:ASI2.31@cref}{{[equation][759][21]21.759}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.16}{{21.759}{1709}{The two regular native charts}{equation.21.759}{}}
\newlabel{iv:k111:eq:NS.16@cref}{{[equation][759][21]21.759}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:part:native-modules}{{21.10}{1709}{Native point modules and normal derivatives}{section*.1589}{}}
\newlabel{iv:k111:part:native-modules@cref}{{[subsection][10][21]21.10}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.17}{{21.760}{1709}{Native point modules and normal derivatives}{equation.21.760}{}}
\newlabel{iv:k111:eq:NS.17@cref}{{[equation][760][21]21.760}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.18}{{21.761}{1709}{Native point modules and normal derivatives}{equation.21.761}{}}
\newlabel{iv:k111:eq:NS.18@cref}{{[equation][761][21]21.761}{[1][1709][]1709}{}{}{}}
\newlabel{iv:k111:eq:NS.19}{{21.762}{1710}{Native point modules and normal derivatives}{equation.21.762}{}}
\newlabel{iv:k111:eq:NS.19@cref}{{[equation][762][21]21.762}{[1][1709][]1710}{}{}{}}
\newlabel{iv:k111:eq:NS.20}{{21.763}{1710}{Native point modules and normal derivatives}{equation.21.763}{}}
\newlabel{iv:k111:eq:NS.20@cref}{{[equation][763][21]21.763}{[1][1709][]1710}{}{}{}}
\newlabel{iv:k111:eq:NS.21}{{21.764}{1710}{Native point modules and normal derivatives}{equation.21.764}{}}
\newlabel{iv:k111:eq:NS.21@cref}{{[equation][764][21]21.764}{[1][1710][]1710}{}{}{}}
\newlabel{iv:k111:eq:ASI2.32}{{21.765}{1710}{Native point modules and normal derivatives}{equation.21.765}{}}
\newlabel{iv:k111:eq:ASI2.32@cref}{{[equation][765][21]21.765}{[1][1710][]1710}{}{}{}}
\newlabel{iv:k111:eq:NS.22}{{21.765}{1710}{Native point modules and normal derivatives}{equation.21.765}{}}
\newlabel{iv:k111:eq:NS.22@cref}{{[equation][765][21]21.765}{[1][1710][]1710}{}{}{}}
\newlabel{iv:k111:eq:NS.23}{{21.766}{1710}{Native point modules and normal derivatives}{equation.21.766}{}}
\newlabel{iv:k111:eq:NS.23@cref}{{[equation][766][21]21.766}{[1][1710][]1710}{}{}{}}
\newlabel{iv:k111:eq:NS.23a}{{21.767}{1710}{Native point modules and normal derivatives}{equation.21.767}{}}
\newlabel{iv:k111:eq:NS.23a@cref}{{[equation][767][21]21.767}{[1][1710][]1710}{}{}{}}
\newlabel{iv:k111:part:native-endpoint}{{21.10}{1711}{The native endpoint}{section*.1591}{}}
\newlabel{iv:k111:part:native-endpoint@cref}{{[subsection][10][21]21.10}{[1][1710][]1711}{}{}{}}
\newlabel{iv:k111:eq:SI2.33}{{21.768}{1711}{The native endpoint}{equation.21.768}{}}
\newlabel{iv:k111:eq:SI2.33@cref}{{[equation][768][21]21.768}{[1][1710][]1711}{}{}{}}
\newlabel{iv:k111:eq:RB.25a}{{21.769}{1711}{The native endpoint}{equation.21.769}{}}
\newlabel{iv:k111:eq:RB.25a@cref}{{[equation][769][21]21.769}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.24}{{21.769}{1711}{The native endpoint}{equation.21.769}{}}
\newlabel{iv:k111:eq:NS.24@cref}{{[equation][769][21]21.769}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.25}{{21.770}{1711}{The native endpoint}{equation.21.770}{}}
\newlabel{iv:k111:eq:NS.25@cref}{{[equation][770][21]21.770}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.26}{{21.771}{1711}{The native endpoint}{equation.21.771}{}}
\newlabel{iv:k111:eq:NS.26@cref}{{[equation][771][21]21.771}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.27}{{21.772}{1711}{The native endpoint}{equation.21.772}{}}
\newlabel{iv:k111:eq:NS.27@cref}{{[equation][772][21]21.772}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:part:native-comparison}{{21.10}{1711}{The point-coordinate localization}{section*.1593}{}}
\newlabel{iv:k111:part:native-comparison@cref}{{[subsection][10][21]21.10}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.38}{{21.773}{1711}{The point-coordinate localization}{equation.21.773}{}}
\newlabel{iv:k111:eq:NS.38@cref}{{[equation][773][21]21.773}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NS.39}{{21.774}{1711}{The point-coordinate localization}{equation.21.774}{}}
\newlabel{iv:k111:eq:NS.39@cref}{{[equation][774][21]21.774}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:SI2.36}{{21.775}{1711}{The point-coordinate localization}{equation.21.775}{}}
\newlabel{iv:k111:eq:SI2.36@cref}{{[equation][775][21]21.775}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:part:cut}{{21.10}{1711}{The native cut collar}{section*.1595}{}}
\newlabel{iv:k111:part:cut@cref}{{[subsection][10][21]21.10}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NC.1}{{21.776}{1711}{The native cut collar}{equation.21.776}{}}
\newlabel{iv:k111:eq:NC.1@cref}{{[equation][776][21]21.776}{[1][1711][]1711}{}{}{}}
\newlabel{iv:k111:eq:NC.2}{{21.777}{1712}{The native cut collar}{equation.21.777}{}}
\newlabel{iv:k111:eq:NC.2@cref}{{[equation][777][21]21.777}{[1][1711][]1712}{}{}{}}
\newlabel{iv:k111:eq:ASI2.33}{{21.778}{1712}{The native cut collar}{equation.21.778}{}}
\newlabel{iv:k111:eq:ASI2.33@cref}{{[equation][778][21]21.778}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.3}{{21.778}{1712}{The native cut collar}{equation.21.778}{}}
\newlabel{iv:k111:eq:NC.3@cref}{{[equation][778][21]21.778}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.4}{{21.779}{1712}{The native cut collar}{equation.21.779}{}}
\newlabel{iv:k111:eq:NC.4@cref}{{[equation][779][21]21.779}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.5}{{21.780}{1712}{The native cut collar}{equation.21.780}{}}
\newlabel{iv:k111:eq:NC.5@cref}{{[equation][780][21]21.780}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:ASI2.34}{{21.781}{1712}{The native cut collar}{equation.21.781}{}}
\newlabel{iv:k111:eq:ASI2.34@cref}{{[equation][781][21]21.781}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.6}{{21.781}{1712}{The native cut collar}{equation.21.781}{}}
\newlabel{iv:k111:eq:NC.6@cref}{{[equation][781][21]21.781}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.7}{{21.782}{1712}{The native cut collar}{equation.21.782}{}}
\newlabel{iv:k111:eq:NC.7@cref}{{[equation][782][21]21.782}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:eq:NC.8}{{21.783}{1712}{The native cut collar}{equation.21.783}{}}
\newlabel{iv:k111:eq:NC.8@cref}{{[equation][783][21]21.783}{[1][1712][]1712}{}{}{}}
\newlabel{iv:k111:part:hopf}{{21.10}{1713}{The Hopf cap and its inverse}{section*.1597}{}}
\newlabel{iv:k111:part:hopf@cref}{{[subsection][10][21]21.10}{[1][1712][]1713}{}{}{}}
\newlabel{iv:k111:eq:ASI2.35}{{21.784}{1713}{The Hopf cap and its inverse}{equation.21.784}{}}
\newlabel{iv:k111:eq:ASI2.35@cref}{{[equation][784][21]21.784}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NS.33}{{21.784}{1713}{The Hopf cap and its inverse}{equation.21.784}{}}
\newlabel{iv:k111:eq:NS.33@cref}{{[equation][784][21]21.784}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.10}{{21.784}{1713}{The Hopf cap and its inverse}{equation.21.784}{}}
\newlabel{iv:k111:eq:NC.10@cref}{{[equation][784][21]21.784}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:ASI2.36}{{21.785}{1713}{The Hopf cap and its inverse}{equation.21.785}{}}
\newlabel{iv:k111:eq:ASI2.36@cref}{{[equation][785][21]21.785}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.11}{{21.785}{1713}{The Hopf cap and its inverse}{equation.21.785}{}}
\newlabel{iv:k111:eq:NC.11@cref}{{[equation][785][21]21.785}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.12}{{21.786}{1713}{The Hopf cap and its inverse}{equation.21.786}{}}
\newlabel{iv:k111:eq:NC.12@cref}{{[equation][786][21]21.786}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:ASI2.37}{{21.787}{1713}{The Hopf cap and its inverse}{equation.21.787}{}}
\newlabel{iv:k111:eq:ASI2.37@cref}{{[equation][787][21]21.787}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.13}{{21.787}{1713}{The Hopf cap and its inverse}{equation.21.787}{}}
\newlabel{iv:k111:eq:NC.13@cref}{{[equation][787][21]21.787}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.14}{{21.788}{1713}{The Hopf cap and its inverse}{equation.21.788}{}}
\newlabel{iv:k111:eq:NC.14@cref}{{[equation][788][21]21.788}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:ASI2.38}{{21.789}{1713}{The Hopf cap and its inverse}{equation.21.789}{}}
\newlabel{iv:k111:eq:ASI2.38@cref}{{[equation][789][21]21.789}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.15}{{21.789}{1713}{The Hopf cap and its inverse}{equation.21.789}{}}
\newlabel{iv:k111:eq:NC.15@cref}{{[equation][789][21]21.789}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:eq:NC.16}{{21.790}{1713}{The Hopf cap and its inverse}{equation.21.790}{}}
\newlabel{iv:k111:eq:NC.16@cref}{{[equation][790][21]21.790}{[1][1713][]1713}{}{}{}}
\newlabel{iv:k111:part:normal-cap}{{21.10}{1714}{The resolved normal derivative on the cap}{section*.1599}{}}
\newlabel{iv:k111:part:normal-cap@cref}{{[subsection][10][21]21.10}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:eq:NC.17}{{21.791}{1714}{The resolved normal derivative on the cap}{equation.21.791}{}}
\newlabel{iv:k111:eq:NC.17@cref}{{[equation][791][21]21.791}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:eq:NC.18}{{21.792}{1714}{The resolved normal derivative on the cap}{equation.21.792}{}}
\newlabel{iv:k111:eq:NC.18@cref}{{[equation][792][21]21.792}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:eq:ASI2.39}{{21.793}{1714}{The resolved normal derivative on the cap}{equation.21.793}{}}
\newlabel{iv:k111:eq:ASI2.39@cref}{{[equation][793][21]21.793}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:eq:NC.19}{{21.793}{1714}{The resolved normal derivative on the cap}{equation.21.793}{}}
\newlabel{iv:k111:eq:NC.19@cref}{{[equation][793][21]21.793}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:part:cap-bordism}{{21.10}{1714}{The oriented cap replacement}{section*.1601}{}}
\newlabel{iv:k111:part:cap-bordism@cref}{{[subsection][10][21]21.10}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:eq:NC.20}{{21.794}{1714}{The oriented cap replacement}{equation.21.794}{}}
\newlabel{iv:k111:eq:NC.20@cref}{{[equation][794][21]21.794}{[1][1714][]1714}{}{}{}}
\newlabel{iv:k111:part:reference-moving}{{21.10}{1715}{The moving reference and its cap}{section*.1603}{}}
\newlabel{iv:k111:part:reference-moving@cref}{{[subsection][10][21]21.10}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:reference-moving:1}{{21.795}{1715}{The moving reference and its cap}{equation.21.795}{}}
\newlabel{iv:k111:eq:reference-moving:1@cref}{{[equation][795][21]21.795}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:reference-moving:2}{{21.796}{1715}{The moving reference and its cap}{equation.21.796}{}}
\newlabel{iv:k111:eq:reference-moving:2@cref}{{[equation][796][21]21.796}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:MN.9}{{21.797}{1715}{The moving reference and its cap}{equation.21.797}{}}
\newlabel{iv:k111:eq:MN.9@cref}{{[equation][797][21]21.797}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:MN.10}{{21.798}{1715}{The moving reference and its cap}{equation.21.798}{}}
\newlabel{iv:k111:eq:MN.10@cref}{{[equation][798][21]21.798}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:MN.11}{{21.799}{1715}{The moving reference and its cap}{equation.21.799}{}}
\newlabel{iv:k111:eq:MN.11@cref}{{[equation][799][21]21.799}{[1][1715][]1715}{}{}{}}
\newlabel{iv:k111:eq:reference-moving:6}{{21.800}{1716}{The moving reference and its cap}{equation.21.800}{}}
\newlabel{iv:k111:eq:reference-moving:6@cref}{{[equation][800][21]21.800}{[1][1715][]1716}{}{}{}}
\newlabel{iv:k111:eq:reference-moving:7}{{21.801}{1716}{The moving reference and its cap}{equation.21.801}{}}
\newlabel{iv:k111:eq:reference-moving:7@cref}{{[equation][801][21]21.801}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:eq:MN.12}{{21.802}{1716}{The moving reference and its cap}{equation.21.802}{}}
\newlabel{iv:k111:eq:MN.12@cref}{{[equation][802][21]21.802}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:eq:MN.13}{{21.803}{1716}{The moving reference and its cap}{equation.21.803}{}}
\newlabel{iv:k111:eq:MN.13@cref}{{[equation][803][21]21.803}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:eq:MN.14}{{21.804}{1716}{The moving reference and its cap}{equation.21.804}{}}
\newlabel{iv:k111:eq:MN.14@cref}{{[equation][804][21]21.804}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:part:native-bases}{{21.10}{1716}{The ordered native bases}{section*.1605}{}}
\newlabel{iv:k111:part:native-bases@cref}{{[subsection][10][21]21.10}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:eq:MN.15}{{21.805}{1716}{The ordered native bases}{equation.21.805}{}}
\newlabel{iv:k111:eq:MN.15@cref}{{[equation][805][21]21.805}{[1][1716][]1716}{}{}{}}
\newlabel{iv:k111:eq:MN.16}{{21.806}{1717}{The ordered native bases}{equation.21.806}{}}
\newlabel{iv:k111:eq:MN.16@cref}{{[equation][806][21]21.806}{[1][1716][]1717}{}{}{}}
\newlabel{iv:k111:eq:MN.17}{{21.807}{1717}{The ordered native bases}{equation.21.807}{}}
\newlabel{iv:k111:eq:MN.17@cref}{{[equation][807][21]21.807}{[1][1717][]1717}{}{}{}}
\newlabel{iv:k111:part:compact-euler}{{21.10}{1717}{Compact fixed components and localization}{section*.1607}{}}
\newlabel{iv:k111:part:compact-euler@cref}{{[subsection][10][21]21.10}{[1][1717][]1717}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:1}{{21.808}{1717}{Compact fixed components and localization}{equation.21.808}{}}
\newlabel{iv:k111:eq:compact-euler:1@cref}{{[equation][808][21]21.808}{[1][1717][]1717}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:2}{{21.809}{1718}{Compact fixed components and localization}{equation.21.809}{}}
\newlabel{iv:k111:eq:compact-euler:2@cref}{{[equation][809][21]21.809}{[1][1717][]1718}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:3}{{21.810}{1718}{Compact fixed components and localization}{equation.21.810}{}}
\newlabel{iv:k111:eq:compact-euler:3@cref}{{[equation][810][21]21.810}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:4}{{21.811}{1718}{Compact fixed components and localization}{equation.21.811}{}}
\newlabel{iv:k111:eq:compact-euler:4@cref}{{[equation][811][21]21.811}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:5}{{21.812}{1718}{Compact fixed components and localization}{equation.21.812}{}}
\newlabel{iv:k111:eq:compact-euler:5@cref}{{[equation][812][21]21.812}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:6}{{21.813}{1718}{Compact fixed components and localization}{equation.21.813}{}}
\newlabel{iv:k111:eq:compact-euler:6@cref}{{[equation][813][21]21.813}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:compact-euler:7}{{21.814}{1718}{Compact fixed components and localization}{equation.21.814}{}}
\newlabel{iv:k111:eq:compact-euler:7@cref}{{[equation][814][21]21.814}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:part:moving-euler}{{21.10}{1718}{The moving surface calculation}{section*.1609}{}}
\newlabel{iv:k111:part:moving-euler@cref}{{[subsection][10][21]21.10}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:moving-euler:1}{{21.815}{1718}{The moving surface calculation}{equation.21.815}{}}
\newlabel{iv:k111:eq:moving-euler:1@cref}{{[equation][815][21]21.815}{[1][1718][]1718}{}{}{}}
\newlabel{iv:k111:eq:moving-euler:2}{{21.816}{1719}{The moving surface calculation}{equation.21.816}{}}
\newlabel{iv:k111:eq:moving-euler:2@cref}{{[equation][816][21]21.816}{[1][1718][]1719}{}{}{}}
\newlabel{iv:k111:eq:moving-euler:3}{{21.817}{1719}{The moving surface calculation}{equation.21.817}{}}
\newlabel{iv:k111:eq:moving-euler:3@cref}{{[equation][817][21]21.817}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:part:fan-periods}{{21.10}{1719}{The reference fans and their periods}{section*.1611}{}}
\newlabel{iv:k111:part:fan-periods@cref}{{[subsection][10][21]21.10}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.2}{{21.818}{1719}{The reference fans and their periods}{equation.21.818}{}}
\newlabel{iv:k111:eq:RFB.2@cref}{{[equation][818][21]21.818}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.3}{{21.819}{1719}{The reference fans and their periods}{equation.21.819}{}}
\newlabel{iv:k111:eq:RFB.3@cref}{{[equation][819][21]21.819}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.4}{{21.820}{1719}{The reference fans and their periods}{equation.21.820}{}}
\newlabel{iv:k111:eq:RFB.4@cref}{{[equation][820][21]21.820}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:ASI2.48}{{21.821}{1719}{The reference fans and their periods}{equation.21.821}{}}
\newlabel{iv:k111:eq:ASI2.48@cref}{{[equation][821][21]21.821}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.5}{{21.821}{1719}{The reference fans and their periods}{equation.21.821}{}}
\newlabel{iv:k111:eq:RFB.5@cref}{{[equation][821][21]21.821}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.6}{{21.822}{1719}{The reference fans and their periods}{equation.21.822}{}}
\newlabel{iv:k111:eq:RFB.6@cref}{{[equation][822][21]21.822}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.7}{{21.823}{1719}{The reference fans and their periods}{equation.21.823}{}}
\newlabel{iv:k111:eq:RFB.7@cref}{{[equation][823][21]21.823}{[1][1719][]1719}{}{}{}}
\newlabel{iv:k111:eq:RFB.8}{{21.824}{1720}{The reference fans and their periods}{equation.21.824}{}}
\newlabel{iv:k111:eq:RFB.8@cref}{{[equation][824][21]21.824}{[1][1719][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.9}{{21.825}{1720}{The reference fans and their periods}{equation.21.825}{}}
\newlabel{iv:k111:eq:RFB.9@cref}{{[equation][825][21]21.825}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.10}{{21.826}{1720}{The reference fans and their periods}{equation.21.826}{}}
\newlabel{iv:k111:eq:RFB.10@cref}{{[equation][826][21]21.826}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.11}{{21.827}{1720}{The reference fans and their periods}{equation.21.827}{}}
\newlabel{iv:k111:eq:RFB.11@cref}{{[equation][827][21]21.827}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:part:cox}{{21.10}{1720}{The Cox changes and their two rulings}{section*.1613}{}}
\newlabel{iv:k111:part:cox@cref}{{[subsection][10][21]21.10}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.12}{{21.828}{1720}{The Cox changes and their two rulings}{equation.21.828}{}}
\newlabel{iv:k111:eq:RFB.12@cref}{{[equation][828][21]21.828}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:ASI2.49}{{21.829}{1720}{The Cox changes and their two rulings}{equation.21.829}{}}
\newlabel{iv:k111:eq:ASI2.49@cref}{{[equation][829][21]21.829}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.13}{{21.829}{1720}{The Cox changes and their two rulings}{equation.21.829}{}}
\newlabel{iv:k111:eq:RFB.13@cref}{{[equation][829][21]21.829}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.14}{{21.830}{1720}{The Cox changes and their two rulings}{equation.21.830}{}}
\newlabel{iv:k111:eq:RFB.14@cref}{{[equation][830][21]21.830}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:cox:4}{{21.831}{1720}{The Cox changes and their two rulings}{equation.21.831}{}}
\newlabel{iv:k111:eq:cox:4@cref}{{[equation][831][21]21.831}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:ASI2.50}{{21.832}{1720}{The Cox changes and their two rulings}{equation.21.832}{}}
\newlabel{iv:k111:eq:ASI2.50@cref}{{[equation][832][21]21.832}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.15}{{21.832}{1720}{The Cox changes and their two rulings}{equation.21.832}{}}
\newlabel{iv:k111:eq:RFB.15@cref}{{[equation][832][21]21.832}{[1][1720][]1720}{}{}{}}
\newlabel{iv:k111:eq:RFB.16}{{21.833}{1721}{The Cox changes and their two rulings}{equation.21.833}{}}
\newlabel{iv:k111:eq:RFB.16@cref}{{[equation][833][21]21.833}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:RFB.17}{{21.834}{1721}{The Cox changes and their two rulings}{equation.21.834}{}}
\newlabel{iv:k111:eq:RFB.17@cref}{{[equation][834][21]21.834}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-reference}{{21.835}{1721}{The Cox changes and their two rulings}{equation.21.835}{}}
\newlabel{iv:k111:eq:factor-order-reference@cref}{{[equation][835][21]21.835}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-reverse}{{21.836}{1721}{The Cox changes and their two rulings}{equation.21.836}{}}
\newlabel{iv:k111:eq:factor-order-reverse@cref}{{[equation][836][21]21.836}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-cox}{{21.837}{1721}{The Cox changes and their two rulings}{equation.21.837}{}}
\newlabel{iv:k111:eq:factor-order-cox@cref}{{[equation][837][21]21.837}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-arrow}{{21.838}{1721}{The Cox changes and their two rulings}{equation.21.838}{}}
\newlabel{iv:k111:eq:factor-order-arrow@cref}{{[equation][838][21]21.838}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-dictionary}{{21.839}{1721}{The Cox changes and their two rulings}{equation.21.839}{}}
\newlabel{iv:k111:eq:factor-order-dictionary@cref}{{[equation][839][21]21.839}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:eq:factor-order-lift}{{21.840}{1721}{The Cox changes and their two rulings}{equation.21.840}{}}
\newlabel{iv:k111:eq:factor-order-lift@cref}{{[equation][840][21]21.840}{[1][1721][]1721}{}{}{}}
\newlabel{iv:k111:part:fan-cut}{{21.10}{1722}{The reference cut and cap squares}{section*.1615}{}}
\newlabel{iv:k111:part:fan-cut@cref}{{[subsection][10][21]21.10}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.18}{{21.841}{1722}{The reference cut and cap squares}{equation.21.841}{}}
\newlabel{iv:k111:eq:RFB.18@cref}{{[equation][841][21]21.841}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:fan-cut:2}{{21.842}{1722}{The reference cut and cap squares}{equation.21.842}{}}
\newlabel{iv:k111:eq:fan-cut:2@cref}{{[equation][842][21]21.842}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.19}{{21.843}{1722}{The reference cut and cap squares}{equation.21.843}{}}
\newlabel{iv:k111:eq:RFB.19@cref}{{[equation][843][21]21.843}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:ASI2.51}{{21.844}{1722}{The reference cut and cap squares}{equation.21.844}{}}
\newlabel{iv:k111:eq:ASI2.51@cref}{{[equation][844][21]21.844}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.19a}{{21.844}{1722}{The reference cut and cap squares}{equation.21.844}{}}
\newlabel{iv:k111:eq:RFB.19a@cref}{{[equation][844][21]21.844}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.20}{{21.845}{1722}{The reference cut and cap squares}{equation.21.845}{}}
\newlabel{iv:k111:eq:RFB.20@cref}{{[equation][845][21]21.845}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:fan-cut:6}{{21.846}{1722}{The reference cut and cap squares}{equation.21.846}{}}
\newlabel{iv:k111:eq:fan-cut:6@cref}{{[equation][846][21]21.846}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.21}{{21.847}{1722}{The reference cut and cap squares}{equation.21.847}{}}
\newlabel{iv:k111:eq:RFB.21@cref}{{[equation][847][21]21.847}{[1][1722][]1722}{}{}{}}
\newlabel{iv:k111:eq:RFB.22}{{21.848}{1723}{The reference cut and cap squares}{equation.21.848}{}}
\newlabel{iv:k111:eq:RFB.22@cref}{{[equation][848][21]21.848}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:eq:RFB.23}{{21.849}{1723}{The reference cut and cap squares}{equation.21.849}{}}
\newlabel{iv:k111:eq:RFB.23@cref}{{[equation][849][21]21.849}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:part:fan-line}{{21.10}{1723}{The completed reference and its relative line}{section*.1617}{}}
\newlabel{iv:k111:part:fan-line@cref}{{[subsection][10][21]21.10}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:eq:RFB.24}{{21.850}{1723}{The completed reference and its relative line}{equation.21.850}{}}
\newlabel{iv:k111:eq:RFB.24@cref}{{[equation][850][21]21.850}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:eq:RFB.25}{{21.851}{1723}{The completed reference and its relative line}{equation.21.851}{}}
\newlabel{iv:k111:eq:RFB.25@cref}{{[equation][851][21]21.851}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:eq:f9-endpoint-derivatives}{{21.852}{1723}{The completed reference and its relative line}{equation.21.852}{}}
\newlabel{iv:k111:eq:f9-endpoint-derivatives@cref}{{[equation][852][21]21.852}{[1][1723][]1723}{}{}{}}
\newlabel{iv:k111:eq:RFB.26}{{21.853}{1724}{The completed reference and its relative line}{equation.21.853}{}}
\newlabel{iv:k111:eq:RFB.26@cref}{{[equation][853][21]21.853}{[1][1723][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.27}{{21.854}{1724}{The completed reference and its relative line}{equation.21.854}{}}
\newlabel{iv:k111:eq:RFB.27@cref}{{[equation][854][21]21.854}{[1][1724][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.28}{{21.855}{1724}{The completed reference and its relative line}{equation.21.855}{}}
\newlabel{iv:k111:eq:RFB.28@cref}{{[equation][855][21]21.855}{[1][1724][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.29}{{21.856}{1724}{The completed reference and its relative line}{equation.21.856}{}}
\newlabel{iv:k111:eq:RFB.29@cref}{{[equation][856][21]21.856}{[1][1724][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.30}{{21.857}{1724}{The completed reference and its relative line}{equation.21.857}{}}
\newlabel{iv:k111:eq:RFB.30@cref}{{[equation][857][21]21.857}{[1][1724][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.31}{{21.858}{1724}{The completed reference and its relative line}{equation.21.858}{}}
\newlabel{iv:k111:eq:RFB.31@cref}{{[equation][858][21]21.858}{[1][1724][]1724}{}{}{}}
\newlabel{iv:k111:eq:RFB.32}{{21.859}{1725}{The completed reference and its relative line}{equation.21.859}{}}
\newlabel{iv:k111:eq:RFB.32@cref}{{[equation][859][21]21.859}{[1][1724][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.33}{{21.860}{1725}{The completed reference and its relative line}{equation.21.860}{}}
\newlabel{iv:k111:eq:RFB.33@cref}{{[equation][860][21]21.860}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.34}{{21.861}{1725}{The completed reference and its relative line}{equation.21.861}{}}
\newlabel{iv:k111:eq:RFB.34@cref}{{[equation][861][21]21.861}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.35}{{21.862}{1725}{The completed reference and its relative line}{equation.21.862}{}}
\newlabel{iv:k111:eq:RFB.35@cref}{{[equation][862][21]21.862}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.36}{{21.863}{1725}{The completed reference and its relative line}{equation.21.863}{}}
\newlabel{iv:k111:eq:RFB.36@cref}{{[equation][863][21]21.863}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:part:fan-integrals}{{21.10}{1725}{The whole reference characteristic difference}{section*.1619}{}}
\newlabel{iv:k111:part:fan-integrals@cref}{{[subsection][10][21]21.10}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.37}{{21.864}{1725}{The whole reference characteristic difference}{equation.21.864}{}}
\newlabel{iv:k111:eq:RFB.37@cref}{{[equation][864][21]21.864}{[1][1725][]1725}{}{}{}}
\newlabel{iv:k111:eq:RFB.38}{{21.865}{1726}{The whole reference characteristic difference}{equation.21.865}{}}
\newlabel{iv:k111:eq:RFB.38@cref}{{[equation][865][21]21.865}{[1][1726][]1726}{}{}{}}
\newlabel{iv:k111:eq:RFB.39}{{21.866}{1726}{The whole reference characteristic difference}{equation.21.866}{}}
\newlabel{iv:k111:eq:RFB.39@cref}{{[equation][866][21]21.866}{[1][1726][]1726}{}{}{}}
\newlabel{iv:k111:eq:RFB.40}{{21.867}{1726}{The whole reference characteristic difference}{equation.21.867}{}}
\newlabel{iv:k111:eq:RFB.40@cref}{{[equation][867][21]21.867}{[1][1726][]1726}{}{}{}}
\newlabel{iv:k111:eq:RFB.41}{{21.868}{1726}{The whole reference characteristic difference}{equation.21.868}{}}
\newlabel{iv:k111:eq:RFB.41@cref}{{[equation][868][21]21.868}{[1][1726][]1726}{}{}{}}
\newlabel{iv:k111:eq:RFB.42}{{21.869}{1726}{The whole reference characteristic difference}{equation.21.869}{}}
\newlabel{iv:k111:eq:RFB.42@cref}{{[equation][869][21]21.869}{[1][1726][]1726}{}{}{}}
\newlabel{iv:k111:eq:RFB.43}{{21.870}{1727}{The whole reference characteristic difference}{equation.21.870}{}}
\newlabel{iv:k111:eq:RFB.43@cref}{{[equation][870][21]21.870}{[1][1726][]1727}{}{}{}}
\newlabel{iv:k111:eq:RFB.44}{{21.871}{1727}{The whole reference characteristic difference}{equation.21.871}{}}
\newlabel{iv:k111:eq:RFB.44@cref}{{[equation][871][21]21.871}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:part:native-products}{{21.10}{1727}{Native products on the scalar reference}{section*.1621}{}}
\newlabel{iv:k111:part:native-products@cref}{{[subsection][10][21]21.10}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:eq:RFS.1}{{21.872}{1727}{Native products on the scalar reference}{equation.21.872}{}}
\newlabel{iv:k111:eq:RFS.1@cref}{{[equation][872][21]21.872}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:eq:RFS.2}{{21.873}{1727}{Native products on the scalar reference}{equation.21.873}{}}
\newlabel{iv:k111:eq:RFS.2@cref}{{[equation][873][21]21.873}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:part:double}{{21.10}{1727}{The single products and their doubles}{section*.1623}{}}
\newlabel{iv:k111:part:double@cref}{{[subsection][10][21]21.10}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:eq:double:1}{{21.874}{1727}{The single products and their doubles}{equation.21.874}{}}
\newlabel{iv:k111:eq:double:1@cref}{{[equation][874][21]21.874}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:eq:RFS.3}{{21.875}{1727}{The single products and their doubles}{equation.21.875}{}}
\newlabel{iv:k111:eq:RFS.3@cref}{{[equation][875][21]21.875}{[1][1727][]1727}{}{}{}}
\newlabel{iv:k111:eq:RFS.4}{{21.876}{1728}{The single products and their doubles}{equation.21.876}{}}
\newlabel{iv:k111:eq:RFS.4@cref}{{[equation][876][21]21.876}{[1][1727][]1728}{}{}{}}
\newlabel{iv:k111:part:ordinary-product}{{21.10}{1728}{The ordinary product and its inverse}{section*.1625}{}}
\newlabel{iv:k111:part:ordinary-product@cref}{{[subsection][10][21]21.10}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.5}{{21.877}{1728}{The ordinary product and its inverse}{equation.21.877}{}}
\newlabel{iv:k111:eq:RFS.5@cref}{{[equation][877][21]21.877}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.6}{{21.878}{1728}{The ordinary product and its inverse}{equation.21.878}{}}
\newlabel{iv:k111:eq:RFS.6@cref}{{[equation][878][21]21.878}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.7}{{21.879}{1728}{The ordinary product and its inverse}{equation.21.879}{}}
\newlabel{iv:k111:eq:RFS.7@cref}{{[equation][879][21]21.879}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.8}{{21.880}{1728}{The ordinary product and its inverse}{equation.21.880}{}}
\newlabel{iv:k111:eq:RFS.8@cref}{{[equation][880][21]21.880}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:part:prisms}{{21.10}{1728}{The action and derivative prisms}{section*.1627}{}}
\newlabel{iv:k111:part:prisms@cref}{{[subsection][10][21]21.10}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.9}{{21.881}{1728}{The action and derivative prisms}{equation.21.881}{}}
\newlabel{iv:k111:eq:RFS.9@cref}{{[equation][881][21]21.881}{[1][1728][]1728}{}{}{}}
\newlabel{iv:k111:eq:RFS.10}{{21.882}{1729}{The action and derivative prisms}{equation.21.882}{}}
\newlabel{iv:k111:eq:RFS.10@cref}{{[equation][882][21]21.882}{[1][1728][]1729}{}{}{}}
\newlabel{iv:k111:eq:prisms:3}{{21.883}{1729}{The action and derivative prisms}{equation.21.883}{}}
\newlabel{iv:k111:eq:prisms:3@cref}{{[equation][883][21]21.883}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.11}{{21.884}{1729}{The action and derivative prisms}{equation.21.884}{}}
\newlabel{iv:k111:eq:RFS.11@cref}{{[equation][884][21]21.884}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.12}{{21.885}{1729}{The action and derivative prisms}{equation.21.885}{}}
\newlabel{iv:k111:eq:RFS.12@cref}{{[equation][885][21]21.885}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.13}{{21.886}{1729}{The action and derivative prisms}{equation.21.886}{}}
\newlabel{iv:k111:eq:RFS.13@cref}{{[equation][886][21]21.886}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.14}{{21.887}{1729}{The action and derivative prisms}{equation.21.887}{}}
\newlabel{iv:k111:eq:RFS.14@cref}{{[equation][887][21]21.887}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.15}{{21.888}{1729}{The action and derivative prisms}{equation.21.888}{}}
\newlabel{iv:k111:eq:RFS.15@cref}{{[equation][888][21]21.888}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:part:native-flops}{{21.10}{1729}{The native correction and signed flops}{section*.1629}{}}
\newlabel{iv:k111:part:native-flops@cref}{{[subsection][10][21]21.10}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.16}{{21.889}{1729}{The native correction and signed flops}{equation.21.889}{}}
\newlabel{iv:k111:eq:RFS.16@cref}{{[equation][889][21]21.889}{[1][1729][]1729}{}{}{}}
\newlabel{iv:k111:eq:RFS.17}{{21.890}{1730}{The native correction and signed flops}{equation.21.890}{}}
\newlabel{iv:k111:eq:RFS.17@cref}{{[equation][890][21]21.890}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:native-flops:3}{{21.891}{1730}{The native correction and signed flops}{equation.21.891}{}}
\newlabel{iv:k111:eq:native-flops:3@cref}{{[equation][891][21]21.891}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:RFS.18}{{21.892}{1730}{The native correction and signed flops}{equation.21.892}{}}
\newlabel{iv:k111:eq:RFS.18@cref}{{[equation][892][21]21.892}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:part:outside}{{21.10}{1730}{The exterior cylinder and finite square}{section*.1631}{}}
\newlabel{iv:k111:part:outside@cref}{{[subsection][10][21]21.10}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:SI2.32}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:SI2.32@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:RB.24}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:RB.24@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:IL.31}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:IL.31@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:NS.36}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:NS.36@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:NC.9}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:NC.9@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:eq:ASI2.30}{{21.893}{1730}{The exterior cylinder and finite square}{equation.21.893}{}}
\newlabel{iv:k111:eq:ASI2.30@cref}{{[equation][893][21]21.893}{[1][1730][]1730}{}{}{}}
\newlabel{iv:k111:part:stokes}{{21.10}{1731}{The outer orientation and reference change}{section*.1633}{}}
\newlabel{iv:k111:part:stokes@cref}{{[subsection][10][21]21.10}{[1][1730][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.43}{{21.894}{1731}{The outer orientation and reference change}{equation.21.894}{}}
\newlabel{iv:k111:eq:ASI2.43@cref}{{[equation][894][21]21.894}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.44}{{21.895}{1731}{The outer orientation and reference change}{equation.21.895}{}}
\newlabel{iv:k111:eq:ASI2.44@cref}{{[equation][895][21]21.895}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.45}{{21.896}{1731}{The outer orientation and reference change}{equation.21.896}{}}
\newlabel{iv:k111:eq:ASI2.45@cref}{{[equation][896][21]21.896}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:RFB.1}{{21.897}{1731}{The outer orientation and reference change}{equation.21.897}{}}
\newlabel{iv:k111:eq:RFB.1@cref}{{[equation][897][21]21.897}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.46}{{21.897}{1731}{The outer orientation and reference change}{equation.21.897}{}}
\newlabel{iv:k111:eq:ASI2.46@cref}{{[equation][897][21]21.897}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.47}{{21.898}{1731}{The outer orientation and reference change}{equation.21.898}{}}
\newlabel{iv:k111:eq:ASI2.47@cref}{{[equation][898][21]21.898}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:eq:ASI2.52}{{21.899}{1731}{The outer orientation and reference change}{equation.21.899}{}}
\newlabel{iv:k111:eq:ASI2.52@cref}{{[equation][899][21]21.899}{[1][1731][]1731}{}{}{}}
\newlabel{iv:k111:part:parameters}{{21.10}{1732}{The source/root parameter rectangle}{section*.1635}{}}
\newlabel{iv:k111:part:parameters@cref}{{[subsection][10][21]21.10}{[1][1731][]1732}{}{}{}}
\newlabel{iv:k111:eq:SI2.31}{{21.900}{1732}{The source/root parameter rectangle}{equation.21.900}{}}
\newlabel{iv:k111:eq:SI2.31@cref}{{[equation][900][21]21.900}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:parameter-displacements}{{21.900}{1732}{The source/root parameter rectangle}{equation.21.900}{}}
\newlabel{iv:k111:eq:parameter-displacements@cref}{{[equation][900][21]21.900}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:SI2.34}{{21.901}{1732}{The source/root parameter rectangle}{equation.21.901}{}}
\newlabel{iv:k111:eq:SI2.34@cref}{{[equation][901][21]21.901}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.28}{{21.901}{1732}{The source/root parameter rectangle}{equation.21.901}{}}
\newlabel{iv:k111:eq:NS.28@cref}{{[equation][901][21]21.901}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.53}{{21.901}{1732}{The source/root parameter rectangle}{equation.21.901}{}}
\newlabel{iv:k111:eq:ASI2.53@cref}{{[equation][901][21]21.901}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:SI2.35}{{21.902}{1732}{The source/root parameter rectangle}{equation.21.902}{}}
\newlabel{iv:k111:eq:SI2.35@cref}{{[equation][902][21]21.902}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.29}{{21.903}{1732}{The source/root parameter rectangle}{equation.21.903}{}}
\newlabel{iv:k111:eq:NS.29@cref}{{[equation][903][21]21.903}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.54}{{21.903}{1732}{The source/root parameter rectangle}{equation.21.903}{}}
\newlabel{iv:k111:eq:ASI2.54@cref}{{[equation][903][21]21.903}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.30}{{21.904}{1732}{The source/root parameter rectangle}{equation.21.904}{}}
\newlabel{iv:k111:eq:NS.30@cref}{{[equation][904][21]21.904}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.55}{{21.904}{1732}{The source/root parameter rectangle}{equation.21.904}{}}
\newlabel{iv:k111:eq:ASI2.55@cref}{{[equation][904][21]21.904}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.31}{{21.905}{1732}{The source/root parameter rectangle}{equation.21.905}{}}
\newlabel{iv:k111:eq:NS.31@cref}{{[equation][905][21]21.905}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.32}{{21.906}{1732}{The source/root parameter rectangle}{equation.21.906}{}}
\newlabel{iv:k111:eq:NS.32@cref}{{[equation][906][21]21.906}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.56}{{21.906}{1732}{The source/root parameter rectangle}{equation.21.906}{}}
\newlabel{iv:k111:eq:ASI2.56@cref}{{[equation][906][21]21.906}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.57}{{21.907}{1732}{The source/root parameter rectangle}{equation.21.907}{}}
\newlabel{iv:k111:eq:ASI2.57@cref}{{[equation][907][21]21.907}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.34}{{21.908}{1732}{The source/root parameter rectangle}{equation.21.908}{}}
\newlabel{iv:k111:eq:NS.34@cref}{{[equation][908][21]21.908}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:ASI2.58}{{21.908}{1732}{The source/root parameter rectangle}{equation.21.908}{}}
\newlabel{iv:k111:eq:ASI2.58@cref}{{[equation][908][21]21.908}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:NS.35}{{21.909}{1732}{The source/root parameter rectangle}{equation.21.909}{}}
\newlabel{iv:k111:eq:NS.35@cref}{{[equation][909][21]21.909}{[1][1732][]1732}{}{}{}}
\newlabel{iv:k111:eq:SI2.37}{{21.910}{1733}{The source/root parameter rectangle}{equation.21.910}{}}
\newlabel{iv:k111:eq:SI2.37@cref}{{[equation][910][21]21.910}{[1][1732][]1733}{}{}{}}
\newlabel{iv:k111:eq:NS.37}{{21.910}{1733}{The source/root parameter rectangle}{equation.21.910}{}}
\newlabel{iv:k111:eq:NS.37@cref}{{[equation][910][21]21.910}{[1][1732][]1733}{}{}{}}
\newlabel{iv:k111:eq:ASI2.59}{{21.910}{1733}{The source/root parameter rectangle}{equation.21.910}{}}
\newlabel{iv:k111:eq:ASI2.59@cref}{{[equation][910][21]21.910}{[1][1732][]1733}{}{}{}}
\newlabel{iv:k111:part:sphere}{{21.10}{1733}{The sphere and the marked source return}{section*.1637}{}}
\newlabel{iv:k111:part:sphere@cref}{{[subsection][10][21]21.10}{[1][1733][]1733}{}{}{}}
\newlabel{iv:k111:eq:sphere:1}{{21.911}{1734}{The sphere and the marked source return}{equation.21.911}{}}
\newlabel{iv:k111:eq:sphere:1@cref}{{[equation][911][21]21.911}{[1][1733][]1734}{}{}{}}
\newlabel{iv:k111:eq:ASI2.60}{{21.912}{1734}{The sphere and the marked source return}{equation.21.912}{}}
\newlabel{iv:k111:eq:ASI2.60@cref}{{[equation][912][21]21.912}{[1][1734][]1734}{}{}{}}
\newlabel{iv:k111:eq:ASI2.61}{{21.913}{1734}{The sphere and the marked source return}{equation.21.913}{}}
\newlabel{iv:k111:eq:ASI2.61@cref}{{[equation][913][21]21.913}{[1][1734][]1734}{}{}{}}
\newlabel{iv:sec:k112}{{21.11}{1734}{Selected-cusp returns for the doubled point line}{subsection.21.11}{}}
\newlabel{iv:sec:k112@cref}{{[subsection][11][21]21.11}{[1][1734][]1734}{}{}{}}
\newlabel{night:P3K.112}{{21.11}{1734}{Selected-cusp returns for the \(M_2\) line}{theorem.21.11}{}}
\newlabel{night:P3K.112@cref}{{[theorem][11][21]21.11}{[1][1734][]1734}{}{}{}}
\newlabel{iv:k112:eq:IGC.1}{{21.914}{1734}{Selected-cusp returns for the \(M_2\) line}{equation.21.914}{}}
\newlabel{iv:k112:eq:IGC.1@cref}{{[equation][914][21]21.914}{[1][1734][]1734}{}{}{}}
\newlabel{iv:k112:part:periods}{{21.11}{1735}{Point periods and source closing}{section*.1639}{}}
\newlabel{iv:k112:part:periods@cref}{{[subsection][11][21]21.11}{[1][1735][]1735}{}{}{}}
\newlabel{iv:k112:eq:VM2.4}{{21.915}{1735}{Point periods and source closing}{equation.21.915}{}}
\newlabel{iv:k112:eq:VM2.4@cref}{{[equation][915][21]21.915}{[1][1735][]1735}{}{}{}}
\newlabel{iv:k112:eq:IVM2.2}{{21.916}{1735}{Point periods and source closing}{equation.21.916}{}}
\newlabel{iv:k112:eq:IVM2.2@cref}{{[equation][916][21]21.916}{[1][1735][]1735}{}{}{}}
\newlabel{iv:k112:eq:AFM2.1}{{21.916}{1735}{Point periods and source closing}{equation.21.916}{}}
\newlabel{iv:k112:eq:AFM2.1@cref}{{[equation][916][21]21.916}{[1][1735][]1735}{}{}{}}
\newlabel{iv:k112:eq:VM2.5}{{21.916}{1735}{Point periods and source closing}{equation.21.916}{}}
\newlabel{iv:k112:eq:VM2.5@cref}{{[equation][916][21]21.916}{[1][1735][]1735}{}{}{}}
\newlabel{iv:k112:eq:AFM2.2}{{21.917}{1736}{Point periods and source closing}{equation.21.917}{}}
\newlabel{iv:k112:eq:AFM2.2@cref}{{[equation][917][21]21.917}{[1][1735][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.6}{{21.917}{1736}{Point periods and source closing}{equation.21.917}{}}
\newlabel{iv:k112:eq:VM2.6@cref}{{[equation][917][21]21.917}{[1][1735][]1736}{}{}{}}
\newlabel{iv:k112:part:vertical-periods}{{21.11}{1736}{Signed character and period changes}{section*.1641}{}}
\newlabel{iv:k112:part:vertical-periods@cref}{{[subsection][11][21]21.11}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.7}{{21.918}{1736}{Signed character and period changes}{equation.21.918}{}}
\newlabel{iv:k112:eq:VM2.7@cref}{{[equation][918][21]21.918}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:IVM2.6}{{21.919}{1736}{Signed character and period changes}{equation.21.919}{}}
\newlabel{iv:k112:eq:IVM2.6@cref}{{[equation][919][21]21.919}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.8}{{21.919}{1736}{Signed character and period changes}{equation.21.919}{}}
\newlabel{iv:k112:eq:VM2.8@cref}{{[equation][919][21]21.919}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.9}{{21.920}{1736}{Signed character and period changes}{equation.21.920}{}}
\newlabel{iv:k112:eq:VM2.9@cref}{{[equation][920][21]21.920}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.10}{{21.921}{1736}{Signed character and period changes}{equation.21.921}{}}
\newlabel{iv:k112:eq:VM2.10@cref}{{[equation][921][21]21.921}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:part:ordinary}{{21.11}{1736}{Vertex charts and the ordinary double}{section*.1643}{}}
\newlabel{iv:k112:part:ordinary@cref}{{[subsection][11][21]21.11}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:VM2.11}{{21.922}{1736}{Vertex charts and the ordinary double}{equation.21.922}{}}
\newlabel{iv:k112:eq:VM2.11@cref}{{[equation][922][21]21.922}{[1][1736][]1736}{}{}{}}
\newlabel{iv:k112:eq:full-vertex-height}{{21.923}{1737}{Vertex charts and the ordinary double}{equation.21.923}{}}
\newlabel{iv:k112:eq:full-vertex-height@cref}{{[equation][923][21]21.923}{[1][1737][]1737}{}{}{}}
\newlabel{iv:k112:eq:VM2.12}{{21.924}{1737}{Vertex charts and the ordinary double}{equation.21.924}{}}
\newlabel{iv:k112:eq:VM2.12@cref}{{[equation][924][21]21.924}{[1][1737][]1737}{}{}{}}
\newlabel{iv:k112:eq:full-normal-transition}{{21.925}{1737}{Vertex charts and the ordinary double}{equation.21.925}{}}
\newlabel{iv:k112:eq:full-normal-transition@cref}{{[equation][925][21]21.925}{[1][1737][]1737}{}{}{}}
\newlabel{iv:k112:eq:normal-restriction}{{21.926}{1738}{Vertex charts and the ordinary double}{equation.21.926}{}}
\newlabel{iv:k112:eq:normal-restriction@cref}{{[equation][926][21]21.926}{[1][1738][]1738}{}{}{}}
\newlabel{iv:k112:eq:VM2.13}{{21.927}{1738}{Vertex charts and the ordinary double}{equation.21.927}{}}
\newlabel{iv:k112:eq:VM2.13@cref}{{[equation][927][21]21.927}{[1][1738][]1738}{}{}{}}
\newlabel{iv:k112:eq:AFM2.8}{{21.928}{1738}{Vertex charts and the ordinary double}{equation.21.928}{}}
\newlabel{iv:k112:eq:AFM2.8@cref}{{[equation][928][21]21.928}{[1][1738][]1738}{}{}{}}
\newlabel{iv:k112:eq:VM2.14}{{21.928}{1738}{Vertex charts and the ordinary double}{equation.21.928}{}}
\newlabel{iv:k112:eq:VM2.14@cref}{{[equation][928][21]21.928}{[1][1738][]1738}{}{}{}}
\newlabel{iv:k112:eq:full-ordinary-product}{{21.929}{1739}{Vertex charts and the ordinary double}{equation.21.929}{}}
\newlabel{iv:k112:eq:full-ordinary-product@cref}{{[equation][929][21]21.929}{[1][1739][]1739}{}{}{}}
\newlabel{iv:k112:part:prisms}{{21.11}{1739}{Action and stable-derivative prisms}{section*.1645}{}}
\newlabel{iv:k112:part:prisms@cref}{{[subsection][11][21]21.11}{[1][1739][]1739}{}{}{}}
\newlabel{iv:k112:eq:VM2.15}{{21.930}{1739}{Action and stable-derivative prisms}{equation.21.930}{}}
\newlabel{iv:k112:eq:VM2.15@cref}{{[equation][930][21]21.930}{[1][1739][]1739}{}{}{}}
\newlabel{iv:k112:eq:VM2.16}{{21.931}{1740}{Action and stable-derivative prisms}{equation.21.931}{}}
\newlabel{iv:k112:eq:VM2.16@cref}{{[equation][931][21]21.931}{[1][1739][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.17}{{21.932}{1740}{Action and stable-derivative prisms}{equation.21.932}{}}
\newlabel{iv:k112:eq:VM2.17@cref}{{[equation][932][21]21.932}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.18}{{21.933}{1740}{Action and stable-derivative prisms}{equation.21.933}{}}
\newlabel{iv:k112:eq:VM2.18@cref}{{[equation][933][21]21.933}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.19}{{21.934}{1740}{Action and stable-derivative prisms}{equation.21.934}{}}
\newlabel{iv:k112:eq:VM2.19@cref}{{[equation][934][21]21.934}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.20}{{21.935}{1740}{Action and stable-derivative prisms}{equation.21.935}{}}
\newlabel{iv:k112:eq:VM2.20@cref}{{[equation][935][21]21.935}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.21}{{21.936}{1740}{Action and stable-derivative prisms}{equation.21.936}{}}
\newlabel{iv:k112:eq:VM2.21@cref}{{[equation][936][21]21.936}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:part:native}{{21.11}{1740}{The native product and its square}{section*.1647}{}}
\newlabel{iv:k112:part:native@cref}{{[subsection][11][21]21.11}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.22}{{21.937}{1740}{The native product and its square}{equation.21.937}{}}
\newlabel{iv:k112:eq:VM2.22@cref}{{[equation][937][21]21.937}{[1][1740][]1740}{}{}{}}
\newlabel{iv:k112:eq:VM2.23}{{21.938}{1741}{The native product and its square}{equation.21.938}{}}
\newlabel{iv:k112:eq:VM2.23@cref}{{[equation][938][21]21.938}{[1][1741][]1741}{}{}{}}
\newlabel{iv:k112:eq:VM2.1}{{21.939}{1741}{The native product and its square}{equation.21.939}{}}
\newlabel{iv:k112:eq:VM2.1@cref}{{[equation][939][21]21.939}{[1][1741][]1741}{}{}{}}
\newlabel{iv:k112:part:cox}{{21.11}{1741}{Cox maps and signed resets}{section*.1649}{}}
\newlabel{iv:k112:part:cox@cref}{{[subsection][11][21]21.11}{[1][1741][]1741}{}{}{}}
\newlabel{iv:k112:eq:VM2.24}{{21.940}{1741}{Cox maps and signed resets}{equation.21.940}{}}
\newlabel{iv:k112:eq:VM2.24@cref}{{[equation][940][21]21.940}{[1][1741][]1741}{}{}{}}
\newlabel{iv:k112:eq:VM2.25}{{21.941}{1742}{Cox maps and signed resets}{equation.21.941}{}}
\newlabel{iv:k112:eq:VM2.25@cref}{{[equation][941][21]21.941}{[1][1742][]1742}{}{}{}}
\newlabel{iv:k112:eq:VM2.26}{{21.942}{1742}{Cox maps and signed resets}{equation.21.942}{}}
\newlabel{iv:k112:eq:VM2.26@cref}{{[equation][942][21]21.942}{[1][1742][]1742}{}{}{}}
\newlabel{iv:k112:eq:VM2.27}{{21.943}{1742}{Cox maps and signed resets}{equation.21.943}{}}
\newlabel{iv:k112:eq:VM2.27@cref}{{[equation][943][21]21.943}{[1][1742][]1742}{}{}{}}
\newlabel{iv:k112:eq:VM2.28}{{21.944}{1742}{Cox maps and signed resets}{equation.21.944}{}}
\newlabel{iv:k112:eq:VM2.28@cref}{{[equation][944][21]21.944}{[1][1742][]1742}{}{}{}}
\newlabel{iv:k112:eq:VM2.29}{{21.945}{1746}{Cox maps and signed resets}{equation.21.945}{}}
\newlabel{iv:k112:eq:VM2.29@cref}{{[equation][945][21]21.945}{[1][1746][]1746}{}{}{}}
\newlabel{iv:k112:eq:IVM2.31}{{21.946}{1746}{Cox maps and signed resets}{equation.21.946}{}}
\newlabel{iv:k112:eq:IVM2.31@cref}{{[equation][946][21]21.946}{[1][1746][]1746}{}{}{}}
\newlabel{iv:k112:eq:VM2.2}{{21.946}{1746}{Cox maps and signed resets}{equation.21.946}{}}
\newlabel{iv:k112:eq:VM2.2@cref}{{[equation][946][21]21.946}{[1][1746][]1746}{}{}{}}
\newlabel{iv:k112:eq:VM2.3}{{21.947}{1746}{Cox maps and signed resets}{equation.21.947}{}}
\newlabel{iv:k112:eq:VM2.3@cref}{{[equation][947][21]21.947}{[1][1746][]1746}{}{}{}}
\newlabel{iv:k112:part:markings}{{21.11}{1746}{The two marked fans}{section*.1651}{}}
\newlabel{iv:k112:part:markings@cref}{{[subsection][11][21]21.11}{[1][1746][]1746}{}{}{}}
\newlabel{iv:k112:eq:VM2.30}{{21.948}{1747}{The two marked fans}{equation.21.948}{}}
\newlabel{iv:k112:eq:VM2.30@cref}{{[equation][948][21]21.948}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:part:source}{{21.11}{1747}{The source map and period squares}{section*.1653}{}}
\newlabel{iv:k112:part:source@cref}{{[subsection][11][21]21.11}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.3}{{21.949}{1747}{The source map and period squares}{equation.21.949}{}}
\newlabel{iv:k112:eq:IVM2.3@cref}{{[equation][949][21]21.949}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.4}{{21.950}{1747}{The source map and period squares}{equation.21.950}{}}
\newlabel{iv:k112:eq:IVM2.4@cref}{{[equation][950][21]21.950}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.5}{{21.951}{1747}{The source map and period squares}{equation.21.951}{}}
\newlabel{iv:k112:eq:IVM2.5@cref}{{[equation][951][21]21.951}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:part:graph}{{21.11}{1747}{The fixed graph and normal map}{section*.1655}{}}
\newlabel{iv:k112:part:graph@cref}{{[subsection][11][21]21.11}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.7}{{21.952}{1747}{The fixed graph and normal map}{equation.21.952}{}}
\newlabel{iv:k112:eq:IVM2.7@cref}{{[equation][952][21]21.952}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.8}{{21.953}{1747}{The fixed graph and normal map}{equation.21.953}{}}
\newlabel{iv:k112:eq:IVM2.8@cref}{{[equation][953][21]21.953}{[1][1747][]1747}{}{}{}}
\newlabel{iv:k112:eq:IVM2.9}{{21.954}{1748}{The fixed graph and normal map}{equation.21.954}{}}
\newlabel{iv:k112:eq:IVM2.9@cref}{{[equation][954][21]21.954}{[1][1747][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.10}{{21.955}{1748}{The fixed graph and normal map}{equation.21.955}{}}
\newlabel{iv:k112:eq:IVM2.10@cref}{{[equation][955][21]21.955}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.11}{{21.956}{1748}{The fixed graph and normal map}{equation.21.956}{}}
\newlabel{iv:k112:eq:IVM2.11@cref}{{[equation][956][21]21.956}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:part:line}{{21.11}{1748}{The relative line and boundary arrow}{section*.1657}{}}
\newlabel{iv:k112:part:line@cref}{{[subsection][11][21]21.11}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.12}{{21.957}{1748}{The relative line and boundary arrow}{equation.21.957}{}}
\newlabel{iv:k112:eq:IVM2.12@cref}{{[equation][957][21]21.957}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.13}{{21.958}{1748}{The relative line and boundary arrow}{equation.21.958}{}}
\newlabel{iv:k112:eq:IVM2.13@cref}{{[equation][958][21]21.958}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.14}{{21.959}{1748}{The relative line and boundary arrow}{equation.21.959}{}}
\newlabel{iv:k112:eq:IVM2.14@cref}{{[equation][959][21]21.959}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.15}{{21.960}{1748}{The relative line and boundary arrow}{equation.21.960}{}}
\newlabel{iv:k112:eq:IVM2.15@cref}{{[equation][960][21]21.960}{[1][1748][]1748}{}{}{}}
\newlabel{iv:k112:eq:IVM2.16}{{21.961}{1749}{The relative line and boundary arrow}{equation.21.961}{}}
\newlabel{iv:k112:eq:IVM2.16@cref}{{[equation][961][21]21.961}{[1][1748][]1749}{}{}{}}
\newlabel{iv:k112:eq:IVM2.17}{{21.962}{1749}{The relative line and boundary arrow}{equation.21.962}{}}
\newlabel{iv:k112:eq:IVM2.17@cref}{{[equation][962][21]21.962}{[1][1748][]1749}{}{}{}}
\newlabel{iv:k112:eq:IVM2.18}{{21.963}{1749}{The relative line and boundary arrow}{equation.21.963}{}}
\newlabel{iv:k112:eq:IVM2.18@cref}{{[equation][963][21]21.963}{[1][1749][]1749}{}{}{}}
\newlabel{iv:k112:eq:AFM2.13}{{21.964}{1749}{The relative line and boundary arrow}{equation.21.964}{}}
\newlabel{iv:k112:eq:AFM2.13@cref}{{[equation][964][21]21.964}{[1][1749][]1749}{}{}{}}
\newlabel{iv:k112:eq:IVM2.19}{{21.964}{1749}{The relative line and boundary arrow}{equation.21.964}{}}
\newlabel{iv:k112:eq:IVM2.19@cref}{{[equation][964][21]21.964}{[1][1749][]1749}{}{}{}}
\newlabel{iv:k112:part:pairings}{{21.11}{1749}{Tangent comparison and four pairings}{section*.1659}{}}
\newlabel{iv:k112:part:pairings@cref}{{[subsection][11][21]21.11}{[1][1749][]1749}{}{}{}}
\newlabel{iv:k112:eq:IVM2.20}{{21.965}{1749}{Tangent comparison and four pairings}{equation.21.965}{}}
\newlabel{iv:k112:eq:IVM2.20@cref}{{[equation][965][21]21.965}{[1][1749][]1749}{}{}{}}
\newlabel{iv:k112:eq:IVM2.21}{{21.966}{1750}{Tangent comparison and four pairings}{equation.21.966}{}}
\newlabel{iv:k112:eq:IVM2.21@cref}{{[equation][966][21]21.966}{[1][1750][]1750}{}{}{}}
\newlabel{iv:k112:eq:IVM2.22}{{21.967}{1750}{Tangent comparison and four pairings}{equation.21.967}{}}
\newlabel{iv:k112:eq:IVM2.22@cref}{{[equation][967][21]21.967}{[1][1750][]1750}{}{}{}}
\newlabel{iv:k112:eq:IVM2.23}{{21.968}{1750}{Tangent comparison and four pairings}{equation.21.968}{}}
\newlabel{iv:k112:eq:IVM2.23@cref}{{[equation][968][21]21.968}{[1][1750][]1750}{}{}{}}
\newlabel{iv:k112:part:hopf}{{21.11}{1750}{The Hopf cap of degree \(-3j\)}{section*.1661}{}}
\newlabel{iv:k112:part:hopf@cref}{{[subsection][11][21]21.11}{[1][1750][]1750}{}{}{}}
\newlabel{iv:k112:eq:IVM2.24}{{21.969}{1750}{The Hopf cap of degree \(-3j\)}{equation.21.969}{}}
\newlabel{iv:k112:eq:IVM2.24@cref}{{[equation][969][21]21.969}{[1][1750][]1750}{}{}{}}
\newlabel{iv:k112:eq:IVM2.24a}{{21.970}{1751}{The Hopf cap of degree \(-3j\)}{equation.21.970}{}}
\newlabel{iv:k112:eq:IVM2.24a@cref}{{[equation][970][21]21.970}{[1][1750][]1751}{}{}{}}
\newlabel{iv:k112:eq:IVM2.24b}{{21.971}{1751}{The Hopf cap of degree \(-3j\)}{equation.21.971}{}}
\newlabel{iv:k112:eq:IVM2.24b@cref}{{[equation][971][21]21.971}{[1][1751][]1751}{}{}{}}
\newlabel{iv:k112:eq:IVM2.25}{{21.972}{1751}{The Hopf cap of degree \(-3j\)}{equation.21.972}{}}
\newlabel{iv:k112:eq:IVM2.25@cref}{{[equation][972][21]21.972}{[1][1751][]1751}{}{}{}}
\newlabel{iv:k112:eq:IVM2.26}{{21.973}{1751}{The Hopf cap of degree \(-3j\)}{equation.21.973}{}}
\newlabel{iv:k112:eq:IVM2.26@cref}{{[equation][973][21]21.973}{[1][1751][]1751}{}{}{}}
\newlabel{iv:k112:eq:IVM2.27}{{21.974}{1752}{The Hopf cap of degree \(-3j\)}{equation.21.974}{}}
\newlabel{iv:k112:eq:IVM2.27@cref}{{[equation][974][21]21.974}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:part:integers}{{21.11}{1752}{The exterior collar and integer pair}{section*.1663}{}}
\newlabel{iv:k112:part:integers@cref}{{[subsection][11][21]21.11}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:IVM2.28}{{21.975}{1752}{The exterior collar and integer pair}{equation.21.975}{}}
\newlabel{iv:k112:eq:IVM2.28@cref}{{[equation][975][21]21.975}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:IVM2.29}{{21.976}{1752}{The exterior collar and integer pair}{equation.21.976}{}}
\newlabel{iv:k112:eq:IVM2.29@cref}{{[equation][976][21]21.976}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:IVM2.30}{{21.977}{1752}{The exterior collar and integer pair}{equation.21.977}{}}
\newlabel{iv:k112:eq:IVM2.30@cref}{{[equation][977][21]21.977}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:IGC.2}{{21.978}{1752}{The exterior collar and integer pair}{equation.21.978}{}}
\newlabel{iv:k112:eq:IGC.2@cref}{{[equation][978][21]21.978}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:AFM2.14}{{21.978}{1752}{The exterior collar and integer pair}{equation.21.978}{}}
\newlabel{iv:k112:eq:AFM2.14@cref}{{[equation][978][21]21.978}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:eq:IVM2.1}{{21.978}{1752}{The exterior collar and integer pair}{equation.21.978}{}}
\newlabel{iv:k112:eq:IVM2.1@cref}{{[equation][978][21]21.978}{[1][1752][]1752}{}{}{}}
\newlabel{iv:k112:part:double}{{21.11}{1753}{The complete ordinary-double seed}{section*.1665}{}}
\newlabel{iv:k112:part:double@cref}{{[subsection][11][21]21.11}{[1][1752][]1753}{}{}{}}
\newlabel{iv:k112:eq:IVM2.32}{{21.979}{1753}{The complete ordinary-double seed}{equation.21.979}{}}
\newlabel{iv:k112:eq:IVM2.32@cref}{{[equation][979][21]21.979}{[1][1752][]1753}{}{}{}}
\newlabel{iv:k112:eq:AFM2.15}{{21.980}{1753}{The complete ordinary-double seed}{equation.21.980}{}}
\newlabel{iv:k112:eq:AFM2.15@cref}{{[equation][980][21]21.980}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IVM2.33}{{21.980}{1753}{The complete ordinary-double seed}{equation.21.980}{}}
\newlabel{iv:k112:eq:IVM2.33@cref}{{[equation][980][21]21.980}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:AFM2.11}{{21.981}{1753}{The complete ordinary-double seed}{equation.21.981}{}}
\newlabel{iv:k112:eq:AFM2.11@cref}{{[equation][981][21]21.981}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IVM2.34}{{21.981}{1753}{The complete ordinary-double seed}{equation.21.981}{}}
\newlabel{iv:k112:eq:IVM2.34@cref}{{[equation][981][21]21.981}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:part:root}{{21.11}{1753}{The selected heights and root source}{section*.1667}{}}
\newlabel{iv:k112:part:root@cref}{{[subsection][11][21]21.11}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.3}{{21.982}{1753}{The selected heights and root source}{equation.21.982}{}}
\newlabel{iv:k112:eq:IGC.3@cref}{{[equation][982][21]21.982}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:source-cover}{{21.983}{1753}{The selected heights and root source}{equation.21.983}{}}
\newlabel{iv:k112:eq:source-cover@cref}{{[equation][983][21]21.983}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.4}{{21.984}{1753}{The selected heights and root source}{equation.21.984}{}}
\newlabel{iv:k112:eq:IGC.4@cref}{{[equation][984][21]21.984}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.5}{{21.985}{1753}{The selected heights and root source}{equation.21.985}{}}
\newlabel{iv:k112:eq:IGC.5@cref}{{[equation][985][21]21.985}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.6}{{21.986}{1753}{The selected heights and root source}{equation.21.986}{}}
\newlabel{iv:k112:eq:IGC.6@cref}{{[equation][986][21]21.986}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.7}{{21.987}{1753}{The selected heights and root source}{equation.21.987}{}}
\newlabel{iv:k112:eq:IGC.7@cref}{{[equation][987][21]21.987}{[1][1753][]1753}{}{}{}}
\newlabel{iv:k112:eq:IGC.8}{{21.988}{1754}{The selected heights and root source}{equation.21.988}{}}
\newlabel{iv:k112:eq:IGC.8@cref}{{[equation][988][21]21.988}{[1][1753][]1754}{}{}{}}
\newlabel{iv:k112:part:norm}{{21.11}{1754}{The translation lift and signed norm}{section*.1669}{}}
\newlabel{iv:k112:part:norm@cref}{{[subsection][11][21]21.11}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.9}{{21.989}{1754}{The translation lift and signed norm}{equation.21.989}{}}
\newlabel{iv:k112:eq:IGC.9@cref}{{[equation][989][21]21.989}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.10}{{21.990}{1754}{The translation lift and signed norm}{equation.21.990}{}}
\newlabel{iv:k112:eq:IGC.10@cref}{{[equation][990][21]21.990}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.11}{{21.991}{1754}{The translation lift and signed norm}{equation.21.991}{}}
\newlabel{iv:k112:eq:IGC.11@cref}{{[equation][991][21]21.991}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.12}{{21.992}{1754}{The translation lift and signed norm}{equation.21.992}{}}
\newlabel{iv:k112:eq:IGC.12@cref}{{[equation][992][21]21.992}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.13}{{21.993}{1754}{The translation lift and signed norm}{equation.21.993}{}}
\newlabel{iv:k112:eq:IGC.13@cref}{{[equation][993][21]21.993}{[1][1754][]1754}{}{}{}}
\newlabel{iv:k112:eq:IGC.14}{{21.994}{1755}{The translation lift and signed norm}{equation.21.994}{}}
\newlabel{iv:k112:eq:IGC.14@cref}{{[equation][994][21]21.994}{[1][1754][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.15}{{21.995}{1755}{The translation lift and signed norm}{equation.21.995}{}}
\newlabel{iv:k112:eq:IGC.15@cref}{{[equation][995][21]21.995}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.16}{{21.996}{1755}{The translation lift and signed norm}{equation.21.996}{}}
\newlabel{iv:k112:eq:IGC.16@cref}{{[equation][996][21]21.996}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.17}{{21.997}{1755}{The translation lift and signed norm}{equation.21.997}{}}
\newlabel{iv:k112:eq:IGC.17@cref}{{[equation][997][21]21.997}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.18}{{21.998}{1755}{The translation lift and signed norm}{equation.21.998}{}}
\newlabel{iv:k112:eq:IGC.18@cref}{{[equation][998][21]21.998}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:part:annulus}{{21.11}{1755}{The annular reference and inverse}{section*.1671}{}}
\newlabel{iv:k112:part:annulus@cref}{{[subsection][11][21]21.11}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.19}{{21.999}{1755}{The annular reference and inverse}{equation.21.999}{}}
\newlabel{iv:k112:eq:IGC.19@cref}{{[equation][999][21]21.999}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.20}{{21.1000}{1755}{The annular reference and inverse}{equation.21.1000}{}}
\newlabel{iv:k112:eq:IGC.20@cref}{{[equation][1000][21]21.1000}{[1][1755][]1755}{}{}{}}
\newlabel{iv:k112:eq:IGC.21}{{21.1001}{1756}{The annular reference and inverse}{equation.21.1001}{}}
\newlabel{iv:k112:eq:IGC.21@cref}{{[equation][1001][21]21.1001}{[1][1756][]1756}{}{}{}}
\newlabel{iv:k112:part:caps}{{21.11}{1757}{Cap products with prescribed boundary}{section*.1673}{}}
\newlabel{iv:k112:part:caps@cref}{{[subsection][11][21]21.11}{[1][1756][]1757}{}{}{}}
\newlabel{iv:k112:eq:IGC.22}{{21.1002}{1757}{Cap products with prescribed boundary}{equation.21.1002}{}}
\newlabel{iv:k112:eq:IGC.22@cref}{{[equation][1002][21]21.1002}{[1][1756][]1757}{}{}{}}
\newlabel{iv:k112:eq:IGC.23}{{21.1003}{1757}{Cap products with prescribed boundary}{equation.21.1003}{}}
\newlabel{iv:k112:eq:IGC.23@cref}{{[equation][1003][21]21.1003}{[1][1756][]1757}{}{}{}}
\newlabel{iv:k112:eq:IGC.24}{{21.1004}{1757}{Cap products with prescribed boundary}{equation.21.1004}{}}
\newlabel{iv:k112:eq:IGC.24@cref}{{[equation][1004][21]21.1004}{[1][1757][]1757}{}{}{}}
\newlabel{iv:k112:eq:IGC.25}{{21.1005}{1758}{Cap products with prescribed boundary}{equation.21.1005}{}}
\newlabel{iv:k112:eq:IGC.25@cref}{{[equation][1005][21]21.1005}{[1][1757][]1758}{}{}{}}
\newlabel{iv:k112:part:cap-consequences}{{21.11}{1758}{Cap transport and source reflection}{section*.1675}{}}
\newlabel{iv:k112:part:cap-consequences@cref}{{[subsection][11][21]21.11}{[1][1758][]1758}{}{}{}}
\newlabel{iv:k112:part:all-fan}{{21.11}{1758}{Characters and periods for a general fan}{section*.1677}{}}
\newlabel{iv:k112:part:all-fan@cref}{{[subsection][11][21]21.11}{[1][1758][]1758}{}{}{}}
\newlabel{iv:k112:eq:AFM2.3}{{21.1006}{1758}{Characters and periods for a general fan}{equation.21.1006}{}}
\newlabel{iv:k112:eq:AFM2.3@cref}{{[equation][1006][21]21.1006}{[1][1758][]1758}{}{}{}}
\newlabel{iv:k112:eq:AFM2.4}{{21.1007}{1759}{Characters and periods for a general fan}{equation.21.1007}{}}
\newlabel{iv:k112:eq:AFM2.4@cref}{{[equation][1007][21]21.1007}{[1][1758][]1759}{}{}{}}
\newlabel{iv:k112:part:general-prism}{{21.11}{1759}{The general ordinary double and native reset}{section*.1679}{}}
\newlabel{iv:k112:part:general-prism@cref}{{[subsection][11][21]21.11}{[1][1759][]1759}{}{}{}}
\newlabel{iv:k112:eq:AFM2.5}{{21.1008}{1759}{The general ordinary double and native reset}{equation.21.1008}{}}
\newlabel{iv:k112:eq:AFM2.5@cref}{{[equation][1008][21]21.1008}{[1][1759][]1759}{}{}{}}
\newlabel{iv:k112:eq:AFM2.6}{{21.1009}{1759}{The general ordinary double and native reset}{equation.21.1009}{}}
\newlabel{iv:k112:eq:AFM2.6@cref}{{[equation][1009][21]21.1009}{[1][1759][]1759}{}{}{}}
\newlabel{iv:k112:eq:AFM2.7}{{21.1010}{1759}{The general ordinary double and native reset}{equation.21.1010}{}}
\newlabel{iv:k112:eq:AFM2.7@cref}{{[equation][1010][21]21.1010}{[1][1759][]1759}{}{}{}}
\newlabel{iv:k112:eq:AFM2.9}{{21.1011}{1760}{The general ordinary double and native reset}{equation.21.1011}{}}
\newlabel{iv:k112:eq:AFM2.9@cref}{{[equation][1011][21]21.1011}{[1][1760][]1760}{}{}{}}
\newlabel{iv:k112:eq:AFM2.10}{{21.1012}{1760}{The general ordinary double and native reset}{equation.21.1012}{}}
\newlabel{iv:k112:eq:AFM2.10@cref}{{[equation][1012][21]21.1012}{[1][1760][]1760}{}{}{}}
\newlabel{iv:k112:eq:AFM2.12}{{21.1013}{1760}{The general ordinary double and native reset}{equation.21.1013}{}}
\newlabel{iv:k112:eq:AFM2.12@cref}{{[equation][1013][21]21.1013}{[1][1760][]1760}{}{}{}}
\newlabel{iv:k112:part:reconstruction}{{21.11}{1763}{Finite reduction and target reconstruction}{section*.1681}{}}
\newlabel{iv:k112:part:reconstruction@cref}{{[subsection][11][21]21.11}{[1][1763][]1763}{}{}{}}
\newlabel{iv:k112:eq:AFM2.16}{{21.1014}{1763}{Finite reduction and target reconstruction}{equation.21.1014}{}}
\newlabel{iv:k112:eq:AFM2.16@cref}{{[equation][1014][21]21.1014}{[1][1763][]1763}{}{}{}}
\newlabel{iv:k112:eq:AFM2.17}{{21.1015}{1763}{Finite reduction and target reconstruction}{equation.21.1015}{}}
\newlabel{iv:k112:eq:AFM2.17@cref}{{[equation][1015][21]21.1015}{[1][1763][]1763}{}{}{}}
\newlabel{iv:k112:eq:AFM2.18}{{21.1016}{1763}{Finite reduction and target reconstruction}{equation.21.1016}{}}
\newlabel{iv:k112:eq:AFM2.18@cref}{{[equation][1016][21]21.1016}{[1][1763][]1763}{}{}{}}
\gdef \LT@xxiii {\LT@entry 
    {1}{34.88875pt}\LT@entry 
    {2}{55.72093pt}\LT@entry 
    {2}{71.4443pt}\LT@entry 
    {1}{63.74971pt}}
\newlabel{iv:k112:part:image}{{21.11}{1764}{The complete return image}{section*.1683}{}}
\newlabel{iv:k112:part:image@cref}{{[subsection][11][21]21.11}{[1][1763][]1764}{}{}{}}
\newlabel{iv:k112:eq:AFM2.19}{{21.1017}{1764}{The complete return image}{equation.21.1017}{}}
\newlabel{iv:k112:eq:AFM2.19@cref}{{[equation][1017][21]21.1017}{[1][1764][]1764}{}{}{}}
\newlabel{iv:k112:part:witnesses}{{21.11}{1764}{The twenty-eight witness paths}{section*.1685}{}}
\newlabel{iv:k112:part:witnesses@cref}{{[subsection][11][21]21.11}{[1][1764][]1764}{}{}{}}
\gdef \LT@xxiv {\LT@entry 
    {1}{108.7042pt}\LT@entry 
    {1}{176.4381pt}\LT@entry 
    {1}{80.84071pt}\LT@entry 
    {1}{81.39066pt}}
\newlabel{sec:IV:return-values}{{22}{1766}{Return classes and parameter covers}{section.22}{}}
\newlabel{sec:IV:return-values@cref}{{[section][22][]22}{[1][1766][]1766}{}{}{}}
\newlabel{rem:IV:parameter-covers}{{22.1}{1766}{Parameter covers and return values}{remark.22.1}{}}
\newlabel{rem:IV:parameter-covers@cref}{{[remark][1][22]22.1}{[1][1766][]1766}{}{}{}}
\newlabel{iv:k111:local_auxiliary_data}{{23.1}{1768}{The local selected-\(I_3\) auxiliary data}{proposition.23.1}{}}
\newlabel{iv:k111:local_auxiliary_data@cref}{{[proposition][1][23]23.1}{[1][1768][]1768}{}{}{}}
\newlabel{iv:k111:original:eq:upper-refinement}{{23.1}{1769}{The zero upper input and an explicit diagonal change}{equation.23.1}{}}
\newlabel{iv:k111:original:eq:upper-refinement@cref}{{[equation][1][23]23.1}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:upper-edge-map}{{23.2}{1769}{The zero upper input and an explicit diagonal change}{equation.23.2}{}}
\newlabel{iv:k111:original:eq:upper-edge-map@cref}{{[equation][2][23]23.2}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.1}{{23.3}{1769}{Zero characters and period cell}{equation.23.3}{}}
\newlabel{iv:k111:original:eq:I2Z.1@cref}{{[equation][3][23]23.3}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.2}{{23.4}{1769}{Zero characters and period cell}{equation.23.4}{}}
\newlabel{iv:k111:original:eq:I2Z.2@cref}{{[equation][4][23]23.4}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.3}{{23.5}{1769}{Zero characters and period cell}{equation.23.5}{}}
\newlabel{iv:k111:original:eq:I2Z.3@cref}{{[equation][5][23]23.5}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.4}{{23.6}{1769}{Zero characters and period cell}{equation.23.6}{}}
\newlabel{iv:k111:original:eq:I2Z.4@cref}{{[equation][6][23]23.6}{[1][1769][]1769}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.5}{{23.7}{1770}{Zero characters and period cell}{equation.23.7}{}}
\newlabel{iv:k111:original:eq:I2Z.5@cref}{{[equation][7][23]23.7}{[1][1769][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.6}{{23.8}{1770}{Zero characters and period cell}{equation.23.8}{}}
\newlabel{iv:k111:original:eq:I2Z.6@cref}{{[equation][8][23]23.8}{[1][1769][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.6a}{{23.9}{1770}{Zero characters and period cell}{equation.23.9}{}}
\newlabel{iv:k111:original:eq:I2Z.6a@cref}{{[equation][9][23]23.9}{[1][1770][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.7}{{23.10}{1770}{Zero characters and period cell}{equation.23.10}{}}
\newlabel{iv:k111:original:eq:I2Z.7@cref}{{[equation][10][23]23.10}{[1][1770][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.8}{{23.11}{1770}{Zero characters and period cell}{equation.23.11}{}}
\newlabel{iv:k111:original:eq:I2Z.8@cref}{{[equation][11][23]23.11}{[1][1770][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.9}{{23.12}{1770}{The zero upper input and lower cones}{equation.23.12}{}}
\newlabel{iv:k111:original:eq:I2Z.9@cref}{{[equation][12][23]23.12}{[1][1770][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.10}{{23.13}{1770}{The zero upper input and lower cones}{equation.23.13}{}}
\newlabel{iv:k111:original:eq:I2Z.10@cref}{{[equation][13][23]23.13}{[1][1770][]1770}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.11}{{23.14}{1771}{The zero upper input and lower cones}{equation.23.14}{}}
\newlabel{iv:k111:original:eq:I2Z.11@cref}{{[equation][14][23]23.14}{[1][1770][]1771}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.12}{{23.15}{1771}{The zero upper input and lower cones}{equation.23.15}{}}
\newlabel{iv:k111:original:eq:I2Z.12@cref}{{[equation][15][23]23.15}{[1][1771][]1771}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.13}{{23.16}{1771}{The zero upper input and lower cones}{equation.23.16}{}}
\newlabel{iv:k111:original:eq:I2Z.13@cref}{{[equation][16][23]23.16}{[1][1771][]1771}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.14}{{23.17}{1771}{The zero upper input and lower cones}{equation.23.17}{}}
\newlabel{iv:k111:original:eq:I2Z.14@cref}{{[equation][17][23]23.17}{[1][1771][]1771}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.15}{{23.18}{1771}{The zero upper input and lower cones}{equation.23.18}{}}
\newlabel{iv:k111:original:eq:I2Z.15@cref}{{[equation][18][23]23.18}{[1][1771][]1771}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.16}{{23.19}{1772}{Zero periods, marked modules and determinant}{equation.23.19}{}}
\newlabel{iv:k111:original:eq:I2Z.16@cref}{{[equation][19][23]23.19}{[1][1771][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.17}{{23.20}{1772}{Zero periods, marked modules and determinant}{equation.23.20}{}}
\newlabel{iv:k111:original:eq:I2Z.17@cref}{{[equation][20][23]23.20}{[1][1771][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.18}{{23.21}{1772}{Zero periods, marked modules and determinant}{equation.23.21}{}}
\newlabel{iv:k111:original:eq:I2Z.18@cref}{{[equation][21][23]23.21}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.19}{{23.22}{1772}{Zero periods, marked modules and determinant}{equation.23.22}{}}
\newlabel{iv:k111:original:eq:I2Z.19@cref}{{[equation][22][23]23.22}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.20}{{23.23}{1772}{Zero periods, marked modules and determinant}{equation.23.23}{}}
\newlabel{iv:k111:original:eq:I2Z.20@cref}{{[equation][23][23]23.23}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.21}{{23.24}{1772}{Zero periods, marked modules and determinant}{equation.23.24}{}}
\newlabel{iv:k111:original:eq:I2Z.21@cref}{{[equation][24][23]23.24}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.22}{{23.25}{1772}{Zero periods, marked modules and determinant}{equation.23.25}{}}
\newlabel{iv:k111:original:eq:I2Z.22@cref}{{[equation][25][23]23.25}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.23}{{23.26}{1772}{Zero periods, marked modules and determinant}{equation.23.26}{}}
\newlabel{iv:k111:original:eq:I2Z.23@cref}{{[equation][26][23]23.26}{[1][1772][]1772}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.24}{{23.27}{1773}{Zero periods, marked modules and determinant}{equation.23.27}{}}
\newlabel{iv:k111:original:eq:I2Z.24@cref}{{[equation][27][23]23.27}{[1][1772][]1773}{}{}{}}
\newlabel{iv:k111:original:eq:I2Z.25}{{23.28}{1773}{Zero periods, marked modules and determinant}{equation.23.28}{}}
\newlabel{iv:k111:original:eq:I2Z.25@cref}{{[equation][28][23]23.28}{[1][1773][]1773}{}{}{}}
\newlabel{iv:k111:original:part:common}{{23.2}{1775}{Common characters and parent maps}{section*.1693}{}}
\newlabel{iv:k111:original:part:common@cref}{{[subsection][2][23]23.2}{[1][1775][]1775}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.1}{{23.29}{1775}{Common characters and parent maps}{equation.23.29}{}}
\newlabel{iv:k111:original:eq:I2F.1@cref}{{[equation][29][23]23.29}{[1][1775][]1775}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.2}{{23.30}{1775}{Common characters and parent maps}{equation.23.30}{}}
\newlabel{iv:k111:original:eq:I2F.2@cref}{{[equation][30][23]23.30}{[1][1775][]1775}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.3}{{23.31}{1776}{Common characters and parent maps}{equation.23.31}{}}
\newlabel{iv:k111:original:eq:I2F.3@cref}{{[equation][31][23]23.31}{[1][1775][]1776}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.4}{{23.32}{1776}{Common characters and parent maps}{equation.23.32}{}}
\newlabel{iv:k111:original:eq:I2F.4@cref}{{[equation][32][23]23.32}{[1][1776][]1776}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.5}{{23.33}{1776}{Common characters and parent maps}{equation.23.33}{}}
\newlabel{iv:k111:original:eq:I2F.5@cref}{{[equation][33][23]23.33}{[1][1776][]1776}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.6}{{23.34}{1776}{Common characters and parent maps}{equation.23.34}{}}
\newlabel{iv:k111:original:eq:I2F.6@cref}{{[equation][34][23]23.34}{[1][1776][]1776}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.7}{{23.35}{1776}{Common characters and parent maps}{equation.23.35}{}}
\newlabel{iv:k111:original:eq:I2F.7@cref}{{[equation][35][23]23.35}{[1][1776][]1776}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.8}{{23.36}{1777}{Common characters and parent maps}{equation.23.36}{}}
\newlabel{iv:k111:original:eq:I2F.8@cref}{{[equation][36][23]23.36}{[1][1776][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.9}{{23.37}{1777}{Common characters and parent maps}{equation.23.37}{}}
\newlabel{iv:k111:original:eq:I2F.9@cref}{{[equation][37][23]23.37}{[1][1776][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2F.10}{{23.38}{1777}{Common characters and parent maps}{equation.23.38}{}}
\newlabel{iv:k111:original:eq:I2F.10@cref}{{[equation][38][23]23.38}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:part:zero-lift}{{23.2}{1777}{The relative zero lift and its point coefficient}{section*.1695}{}}
\newlabel{iv:k111:original:part:zero-lift@cref}{{[subsection][2][23]23.2}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.1}{{23.39}{1777}{The relative zero lift and its point coefficient}{equation.23.39}{}}
\newlabel{iv:k111:original:eq:I2ZC.1@cref}{{[equation][39][23]23.39}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.2}{{23.40}{1777}{The relative zero lift and its point coefficient}{equation.23.40}{}}
\newlabel{iv:k111:original:eq:I2ZC.2@cref}{{[equation][40][23]23.40}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.3}{{23.41}{1777}{The relative zero lift and its point coefficient}{equation.23.41}{}}
\newlabel{iv:k111:original:eq:I2ZC.3@cref}{{[equation][41][23]23.41}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.4}{{23.42}{1777}{The relative zero lift and its point coefficient}{equation.23.42}{}}
\newlabel{iv:k111:original:eq:I2ZC.4@cref}{{[equation][42][23]23.42}{[1][1777][]1777}{}{}{}}
\newlabel{iv:k111:original:eq:point-coefficient}{{23.43}{1778}{The relative zero lift and its point coefficient}{equation.23.43}{}}
\newlabel{iv:k111:original:eq:point-coefficient@cref}{{[equation][43][23]23.43}{[1][1778][]1778}{}{}{}}
\newlabel{iv:k111:original:eq:point-cartier}{{23.44}{1779}{The relative zero lift and its point coefficient}{equation.23.44}{}}
\newlabel{iv:k111:original:eq:point-cartier@cref}{{[equation][44][23]23.44}{[1][1778][]1779}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.5}{{23.45}{1779}{The relative zero lift and its point coefficient}{equation.23.45}{}}
\newlabel{iv:k111:original:eq:I2ZC.5@cref}{{[equation][45][23]23.45}{[1][1779][]1779}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.6}{{23.46}{1779}{The relative zero lift and its point coefficient}{equation.23.46}{}}
\newlabel{iv:k111:original:eq:I2ZC.6@cref}{{[equation][46][23]23.46}{[1][1779][]1779}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.7}{{23.47}{1779}{The relative zero lift and its point coefficient}{equation.23.47}{}}
\newlabel{iv:k111:original:eq:I2ZC.7@cref}{{[equation][47][23]23.47}{[1][1779][]1779}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.8}{{23.48}{1779}{The relative zero lift and its point coefficient}{equation.23.48}{}}
\newlabel{iv:k111:original:eq:I2ZC.8@cref}{{[equation][48][23]23.48}{[1][1779][]1779}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.9}{{23.49}{1780}{The relative zero lift and its point coefficient}{equation.23.49}{}}
\newlabel{iv:k111:original:eq:I2ZC.9@cref}{{[equation][49][23]23.49}{[1][1779][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2ZC.10}{{23.50}{1780}{The relative zero lift and its point coefficient}{equation.23.50}{}}
\newlabel{iv:k111:original:eq:I2ZC.10@cref}{{[equation][50][23]23.50}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:part:other-lifts}{{23.2}{1780}{The infinity and one endpoint lifts}{section*.1697}{}}
\newlabel{iv:k111:original:part:other-lifts@cref}{{[subsection][2][23]23.2}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.1}{{23.51}{1780}{The infinity and one endpoint lifts}{equation.23.51}{}}
\newlabel{iv:k111:original:eq:I2L.1@cref}{{[equation][51][23]23.51}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.2}{{23.52}{1780}{The infinity and one endpoint lifts}{equation.23.52}{}}
\newlabel{iv:k111:original:eq:I2L.2@cref}{{[equation][52][23]23.52}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.3}{{23.53}{1780}{The infinity and one endpoint lifts}{equation.23.53}{}}
\newlabel{iv:k111:original:eq:I2L.3@cref}{{[equation][53][23]23.53}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.4}{{23.54}{1780}{The infinity and one endpoint lifts}{equation.23.54}{}}
\newlabel{iv:k111:original:eq:I2L.4@cref}{{[equation][54][23]23.54}{[1][1780][]1780}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.5}{{23.55}{1781}{The infinity and one endpoint lifts}{equation.23.55}{}}
\newlabel{iv:k111:original:eq:I2L.5@cref}{{[equation][55][23]23.55}{[1][1780][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.6}{{23.56}{1781}{The infinity and one endpoint lifts}{equation.23.56}{}}
\newlabel{iv:k111:original:eq:I2L.6@cref}{{[equation][56][23]23.56}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.7}{{23.57}{1781}{The infinity and one endpoint lifts}{equation.23.57}{}}
\newlabel{iv:k111:original:eq:I2L.7@cref}{{[equation][57][23]23.57}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.8}{{23.58}{1781}{The infinity and one endpoint lifts}{equation.23.58}{}}
\newlabel{iv:k111:original:eq:I2L.8@cref}{{[equation][58][23]23.58}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.9}{{23.59}{1781}{The infinity and one endpoint lifts}{equation.23.59}{}}
\newlabel{iv:k111:original:eq:I2L.9@cref}{{[equation][59][23]23.59}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2L.10}{{23.60}{1781}{The infinity and one endpoint lifts}{equation.23.60}{}}
\newlabel{iv:k111:original:eq:I2L.10@cref}{{[equation][60][23]23.60}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:part:curve-normals}{{23.3}{1781}{Normal data for the generic fixed curves}{section*.1698}{}}
\newlabel{iv:k111:original:part:curve-normals@cref}{{[subsection][3][23]23.3}{[1][1781][]1781}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.1}{{23.61}{1782}{Normal data for the generic fixed curves}{equation.23.61}{}}
\newlabel{iv:k111:original:eq:I2CV.1@cref}{{[equation][61][23]23.61}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.2}{{23.62}{1782}{Full endpoint coefficients}{equation.23.62}{}}
\newlabel{iv:k111:original:eq:I2CV.2@cref}{{[equation][62][23]23.62}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.3}{{23.63}{1782}{Full endpoint coefficients}{equation.23.63}{}}
\newlabel{iv:k111:original:eq:I2CV.3@cref}{{[equation][63][23]23.63}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.4}{{23.64}{1782}{Full endpoint coefficients}{equation.23.64}{}}
\newlabel{iv:k111:original:eq:I2CV.4@cref}{{[equation][64][23]23.64}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.5}{{23.65}{1782}{Full endpoint coefficients}{equation.23.65}{}}
\newlabel{iv:k111:original:eq:I2CV.5@cref}{{[equation][65][23]23.65}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.6}{{23.66}{1782}{Full endpoint coefficients}{equation.23.66}{}}
\newlabel{iv:k111:original:eq:I2CV.6@cref}{{[equation][66][23]23.66}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.7}{{23.67}{1782}{Full endpoint coefficients}{equation.23.67}{}}
\newlabel{iv:k111:original:eq:I2CV.7@cref}{{[equation][67][23]23.67}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.8}{{23.68}{1782}{Full endpoint coefficients}{equation.23.68}{}}
\newlabel{iv:k111:original:eq:I2CV.8@cref}{{[equation][68][23]23.68}{[1][1782][]1782}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.9}{{23.69}{1783}{Normal degrees and determinant}{equation.23.69}{}}
\newlabel{iv:k111:original:eq:I2CV.9@cref}{{[equation][69][23]23.69}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.10}{{23.70}{1783}{Normal degrees and determinant}{equation.23.70}{}}
\newlabel{iv:k111:original:eq:I2CV.10@cref}{{[equation][70][23]23.70}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.11}{{23.71}{1783}{Normal degrees and determinant}{equation.23.71}{}}
\newlabel{iv:k111:original:eq:I2CV.11@cref}{{[equation][71][23]23.71}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:eq:I2CV.12}{{23.72}{1783}{The physical curve contribution}{equation.23.72}{}}
\newlabel{iv:k111:original:eq:I2CV.12@cref}{{[equation][72][23]23.72}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:part:compact-ledger}{{23.4}{1783}{Compact fixed-component data for the original arrays}{section*.1702}{}}
\newlabel{iv:k111:original:part:compact-ledger@cref}{{[subsection][4][23]23.4}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.1}{{23.73}{1783}{Compact fixed-component data for the original arrays}{equation.23.73}{}}
\newlabel{iv:k111:original:eq:CFL.1@cref}{{[equation][73][23]23.73}{[1][1783][]1783}{}{}{}}
\newlabel{iv:k111:original:part:compact-maps}{{23.4}{1784}{Source characters and endpoint normal maps}{section*.1704}{}}
\newlabel{iv:k111:original:part:compact-maps@cref}{{[subsection][4][23]23.4}{[1][1784][]1784}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.2}{{23.74}{1784}{Source characters and endpoint normal maps}{equation.23.74}{}}
\newlabel{iv:k111:original:eq:CFL.2@cref}{{[equation][74][23]23.74}{[1][1784][]1784}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.3}{{23.75}{1784}{Source characters and endpoint normal maps}{equation.23.75}{}}
\newlabel{iv:k111:original:eq:CFL.3@cref}{{[equation][75][23]23.75}{[1][1784][]1784}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.4}{{23.76}{1784}{Source characters and endpoint normal maps}{equation.23.76}{}}
\newlabel{iv:k111:original:eq:CFL.4@cref}{{[equation][76][23]23.76}{[1][1784][]1784}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.5}{{23.77}{1784}{Source characters and endpoint normal maps}{equation.23.77}{}}
\newlabel{iv:k111:original:eq:CFL.5@cref}{{[equation][77][23]23.77}{[1][1784][]1784}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.6}{{23.78}{1785}{Source characters and endpoint normal maps}{equation.23.78}{}}
\newlabel{iv:k111:original:eq:CFL.6@cref}{{[equation][78][23]23.78}{[1][1784][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.7}{{23.79}{1785}{Source characters and endpoint normal maps}{equation.23.79}{}}
\newlabel{iv:k111:original:eq:CFL.7@cref}{{[equation][79][23]23.79}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.8}{{23.80}{1785}{Source characters and endpoint normal maps}{equation.23.80}{}}
\newlabel{iv:k111:original:eq:CFL.8@cref}{{[equation][80][23]23.80}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.9}{{23.81}{1785}{Source characters and endpoint normal maps}{equation.23.81}{}}
\newlabel{iv:k111:original:eq:CFL.9@cref}{{[equation][81][23]23.81}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.10}{{23.82}{1785}{Source characters and endpoint normal maps}{equation.23.82}{}}
\newlabel{iv:k111:original:eq:CFL.10@cref}{{[equation][82][23]23.82}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:part:compact-point}{{23.4}{1785}{Point modules and the original determinant}{section*.1706}{}}
\newlabel{iv:k111:original:part:compact-point@cref}{{[subsection][4][23]23.4}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.11}{{23.83}{1785}{Point modules and the original determinant}{equation.23.83}{}}
\newlabel{iv:k111:original:eq:CFL.11@cref}{{[equation][83][23]23.83}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.12}{{23.84}{1785}{Point modules and the original determinant}{equation.23.84}{}}
\newlabel{iv:k111:original:eq:CFL.12@cref}{{[equation][84][23]23.84}{[1][1785][]1785}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.13}{{23.85}{1786}{Point modules and the original determinant}{equation.23.85}{}}
\newlabel{iv:k111:original:eq:CFL.13@cref}{{[equation][85][23]23.85}{[1][1785][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.14}{{23.86}{1786}{Point modules and the original determinant}{equation.23.86}{}}
\newlabel{iv:k111:original:eq:CFL.14@cref}{{[equation][86][23]23.86}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.15}{{23.87}{1786}{Point modules and the original determinant}{equation.23.87}{}}
\newlabel{iv:k111:original:eq:CFL.15@cref}{{[equation][87][23]23.87}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.16}{{23.88}{1786}{Point modules and the original determinant}{equation.23.88}{}}
\newlabel{iv:k111:original:eq:CFL.16@cref}{{[equation][88][23]23.88}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.17}{{23.89}{1786}{Point modules and the original determinant}{equation.23.89}{}}
\newlabel{iv:k111:original:eq:CFL.17@cref}{{[equation][89][23]23.89}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.18}{{23.90}{1786}{Point modules and the original determinant}{equation.23.90}{}}
\newlabel{iv:k111:original:eq:CFL.18@cref}{{[equation][90][23]23.90}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:part:compact-surfaces}{{23.4}{1786}{Generic surfaces and their intersection data}{section*.1708}{}}
\newlabel{iv:k111:original:part:compact-surfaces@cref}{{[subsection][4][23]23.4}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.19}{{23.91}{1786}{Generic surfaces and their intersection data}{equation.23.91}{}}
\newlabel{iv:k111:original:eq:CFL.19@cref}{{[equation][91][23]23.91}{[1][1786][]1786}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.20}{{23.92}{1788}{Generic surfaces and their intersection data}{equation.23.92}{}}
\newlabel{iv:k111:original:eq:CFL.20@cref}{{[equation][92][23]23.92}{[1][1788][]1788}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.21}{{23.93}{1789}{Generic surfaces and their intersection data}{equation.23.93}{}}
\newlabel{iv:k111:original:eq:CFL.21@cref}{{[equation][93][23]23.93}{[1][1789][]1789}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.22}{{23.94}{1789}{Generic surfaces and their intersection data}{equation.23.94}{}}
\newlabel{iv:k111:original:eq:CFL.22@cref}{{[equation][94][23]23.94}{[1][1789][]1789}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.23}{{23.95}{1789}{Generic surfaces and their intersection data}{equation.23.95}{}}
\newlabel{iv:k111:original:eq:CFL.23@cref}{{[equation][95][23]23.95}{[1][1789][]1789}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.24}{{23.96}{1789}{Generic surfaces and their intersection data}{equation.23.96}{}}
\newlabel{iv:k111:original:eq:CFL.24@cref}{{[equation][96][23]23.96}{[1][1789][]1789}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.25}{{23.97}{1790}{Corner stars and normal intersections}{equation.23.97}{}}
\newlabel{iv:k111:original:eq:CFL.25@cref}{{[equation][97][23]23.97}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.26}{{23.98}{1790}{Corner stars and normal intersections}{equation.23.98}{}}
\newlabel{iv:k111:original:eq:CFL.26@cref}{{[equation][98][23]23.98}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.27}{{23.99}{1790}{Physical Euler coefficients}{equation.23.99}{}}
\newlabel{iv:k111:original:eq:CFL.27@cref}{{[equation][99][23]23.99}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.28}{{23.100}{1790}{Physical Euler coefficients}{equation.23.100}{}}
\newlabel{iv:k111:original:eq:CFL.28@cref}{{[equation][100][23]23.100}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.29}{{23.101}{1790}{Physical Euler coefficients}{equation.23.101}{}}
\newlabel{iv:k111:original:eq:CFL.29@cref}{{[equation][101][23]23.101}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.30}{{23.102}{1790}{Physical Euler coefficients}{equation.23.102}{}}
\newlabel{iv:k111:original:eq:CFL.30@cref}{{[equation][102][23]23.102}{[1][1790][]1790}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.31}{{23.103}{1790}{Physical Euler coefficients}{equation.23.103}{}}
\newlabel{iv:k111:original:eq:CFL.31@cref}{{[equation][103][23]23.103}{[1][1790][]1790}{}{}{}}
\gdef \LT@xxv {\LT@entry 
    {3}{40.06673pt}\LT@entry 
    {1}{42.02121pt}\LT@entry 
    {1}{44.94125pt}\LT@entry 
    {1}{51.32869pt}\LT@entry 
    {3}{53.36667pt}\LT@entry 
    {3}{63.79164pt}}
\newlabel{iv:k111:original:eq:CFL.32}{{23.104}{1791}{Prescribed sums and component maps}{equation.23.104}{}}
\newlabel{iv:k111:original:eq:CFL.32@cref}{{[equation][104][23]23.104}{[1][1791][]1791}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.33}{{23.105}{1791}{Prescribed sums and component maps}{equation.23.105}{}}
\newlabel{iv:k111:original:eq:CFL.33@cref}{{[equation][105][23]23.105}{[1][1791][]1791}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.34}{{23.106}{1791}{Prescribed sums and component maps}{equation.23.106}{}}
\newlabel{iv:k111:original:eq:CFL.34@cref}{{[equation][106][23]23.106}{[1][1791][]1791}{}{}{}}
\newlabel{iv:k111:original:eq:CFL.35}{{23.107}{1791}{Prescribed sums and component maps}{equation.23.107}{}}
\newlabel{iv:k111:original:eq:CFL.35@cref}{{[equation][107][23]23.107}{[1][1791][]1791}{}{}{}}
\gdef \LT@xxvi {\LT@entry 
    {2}{19.9917pt}\LT@entry 
    {2}{79.52518pt}\LT@entry 
    {1}{28.17691pt}\LT@entry 
    {1}{22.1767pt}}
\newlabel{iv:k111:original:part:moving-charts}{{23.5}{1792}{The eleven-chart moving model and its point-graph domain}{section*.1712}{}}
\newlabel{iv:k111:original:part:moving-charts@cref}{{[subsection][5][23]23.5}{[1][1791][]1792}{}{}{}}
\newlabel{iv:k111:original:eq:moving-cuts}{{23.108}{1792}{The local source subdivisions}{equation.23.108}{}}
\newlabel{iv:k111:original:eq:moving-cuts@cref}{{[equation][108][23]23.108}{[1][1792][]1792}{}{}{}}
\newlabel{iv:k111:original:eq:NS.23b}{{23.109}{1792}{The local source subdivisions}{equation.23.109}{}}
\newlabel{iv:k111:original:eq:NS.23b@cref}{{[equation][109][23]23.109}{[1][1792][]1792}{}{}{}}
\newlabel{iv:k111:original:eq:MN.1}{{23.110}{1793}{Full native and normal coefficients}{equation.23.110}{}}
\newlabel{iv:k111:original:eq:MN.1@cref}{{[equation][110][23]23.110}{[1][1793][]1793}{}{}{}}
\newlabel{iv:k111:original:eq:MN.2}{{23.111}{1794}{Full native and normal coefficients}{equation.23.111}{}}
\newlabel{iv:k111:original:eq:MN.2@cref}{{[equation][111][23]23.111}{[1][1794][]1794}{}{}{}}
\newlabel{iv:k111:original:eq:MN.3}{{23.112}{1794}{Intersection and exceptional classes}{equation.23.112}{}}
\newlabel{iv:k111:original:eq:MN.3@cref}{{[equation][112][23]23.112}{[1][1794][]1794}{}{}{}}
\newlabel{iv:k111:original:eq:MN.4}{{23.113}{1794}{Intersection and exceptional classes}{equation.23.113}{}}
\newlabel{iv:k111:original:eq:MN.4@cref}{{[equation][113][23]23.113}{[1][1794][]1794}{}{}{}}
\newlabel{iv:k111:original:eq:MN.5}{{23.114}{1794}{Intersection and exceptional classes}{equation.23.114}{}}
\newlabel{iv:k111:original:eq:MN.5@cref}{{[equation][114][23]23.114}{[1][1794][]1794}{}{}{}}
\newlabel{iv:k111:original:eq:MN.6}{{23.115}{1795}{Intersection and exceptional classes}{equation.23.115}{}}
\newlabel{iv:k111:original:eq:MN.6@cref}{{[equation][115][23]23.115}{[1][1794][]1795}{}{}{}}
\newlabel{iv:k111:original:eq:MN.7}{{23.116}{1795}{The specified cap and its closed replacement}{equation.23.116}{}}
\newlabel{iv:k111:original:eq:MN.7@cref}{{[equation][116][23]23.116}{[1][1795][]1795}{}{}{}}
\newlabel{iv:k111:original:eq:MN.8}{{23.117}{1796}{The specified cap and its closed replacement}{equation.23.117}{}}
\newlabel{iv:k111:original:eq:MN.8@cref}{{[equation][117][23]23.117}{[1][1795][]1796}{}{}{}}
\newlabel{iv:k111:original:part:lower-assembly}{{23.6}{1796}{Original lower arrays and their boundary assembly}{section*.1718}{}}
\newlabel{iv:k111:original:part:lower-assembly@cref}{{[subsection][6][23]23.6}{[1][1796][]1796}{}{}{}}
\newlabel{iv:k111:original:eq:IL.1}{{23.118}{1796}{Original lower arrays and their boundary assembly}{equation.23.118}{}}
\newlabel{iv:k111:original:eq:IL.1@cref}{{[equation][118][23]23.118}{[1][1796][]1796}{}{}{}}
\newlabel{iv:k111:original:eq:IL.9}{{23.119}{1796}{Full source and normal maps}{equation.23.119}{}}
\newlabel{iv:k111:original:eq:IL.9@cref}{{[equation][119][23]23.119}{[1][1796][]1796}{}{}{}}
\newlabel{iv:k111:original:eq:IL.10}{{23.120}{1796}{Full source and normal maps}{equation.23.120}{}}
\newlabel{iv:k111:original:eq:IL.10@cref}{{[equation][120][23]23.120}{[1][1796][]1796}{}{}{}}
\newlabel{iv:k111:original:eq:IL.11}{{23.121}{1797}{Ordinary source blowups and normal variation}{equation.23.121}{}}
\newlabel{iv:k111:original:eq:IL.11@cref}{{[equation][121][23]23.121}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.12}{{23.122}{1797}{Ordinary source blowups and normal variation}{equation.23.122}{}}
\newlabel{iv:k111:original:eq:IL.12@cref}{{[equation][122][23]23.122}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.13}{{23.123}{1797}{Ordinary source blowups and normal variation}{equation.23.123}{}}
\newlabel{iv:k111:original:eq:IL.13@cref}{{[equation][123][23]23.123}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.14}{{23.124}{1797}{Ordinary source blowups and normal variation}{equation.23.124}{}}
\newlabel{iv:k111:original:eq:IL.14@cref}{{[equation][124][23]23.124}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.15}{{23.125}{1797}{Relative classes and tangent framing}{equation.23.125}{}}
\newlabel{iv:k111:original:eq:IL.15@cref}{{[equation][125][23]23.125}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.16}{{23.126}{1797}{Relative classes and tangent framing}{equation.23.126}{}}
\newlabel{iv:k111:original:eq:IL.16@cref}{{[equation][126][23]23.126}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.17}{{23.127}{1797}{Relative classes and tangent framing}{equation.23.127}{}}
\newlabel{iv:k111:original:eq:IL.17@cref}{{[equation][127][23]23.127}{[1][1797][]1797}{}{}{}}
\newlabel{iv:k111:original:eq:IL.18}{{23.128}{1798}{Relative classes and tangent framing}{equation.23.128}{}}
\newlabel{iv:k111:original:eq:IL.18@cref}{{[equation][128][23]23.128}{[1][1797][]1798}{}{}{}}
\newlabel{iv:k111:original:eq:IL.19}{{23.129}{1798}{Relative classes and tangent framing}{equation.23.129}{}}
\newlabel{iv:k111:original:eq:IL.19@cref}{{[equation][129][23]23.129}{[1][1798][]1798}{}{}{}}
\newlabel{iv:k111:original:eq:IL.39}{{23.130}{1798}{The complete lower-to-reference boundary map}{equation.23.130}{}}
\newlabel{iv:k111:original:eq:IL.39@cref}{{[equation][130][23]23.130}{[1][1798][]1798}{}{}{}}
\newlabel{iv:k111:original:eq:IL.40}{{23.131}{1798}{The complete lower-to-reference boundary map}{equation.23.131}{}}
\newlabel{iv:k111:original:eq:IL.40@cref}{{[equation][131][23]23.131}{[1][1798][]1798}{}{}{}}
\newlabel{iv:k111:original:eq:IL.42}{{23.132}{1799}{Physical pairs and full original assembly}{equation.23.132}{}}
\newlabel{iv:k111:original:eq:IL.42@cref}{{[equation][132][23]23.132}{[1][1799][]1799}{}{}{}}
\newlabel{iv:k111:original:eq:ASI2.40}{{23.133}{1799}{Physical pairs and full original assembly}{equation.23.133}{}}
\newlabel{iv:k111:original:eq:ASI2.40@cref}{{[equation][133][23]23.133}{[1][1799][]1799}{}{}{}}
\newlabel{iv:k111:original:eq:ASI2.42}{{23.134}{1799}{Physical pairs and full original assembly}{equation.23.134}{}}
\newlabel{iv:k111:original:eq:ASI2.42@cref}{{[equation][134][23]23.134}{[1][1799][]1799}{}{}{}}
\newlabel{iv:k111:original:part:scope-comparison}{{23.7}{1799}{The available source, cap and sphere comparison}{section*.1724}{}}
\newlabel{iv:k111:original:part:scope-comparison@cref}{{[subsection][7][23]23.7}{[1][1799][]1799}{}{}{}}
\newlabel{night:P3K.75}{{24.1}{1801}{Remaining attachments}{problem.24.1}{}}
\newlabel{night:P3K.75@cref}{{[problem][1][24]24.1}{[1][1801][]1801}{}{}{}}
\newlabel{iv:open:K111:original_auxiliary_arrays}{{25.1}{1805}{Original selected-I3 auxiliary-array reconstruction}{problem.25.1}{}}
\newlabel{iv:open:K111:original_auxiliary_arrays@cref}{{[problem][1][25]25.1}{[1][1804][]1805}{}{}{}}
\gdef \LT@xxvii {\LT@entry 
    {1}{227.07211pt}\LT@entry 
    {1}{217.96529pt}}
\newlabel{iv:programs}{{26}{1806}{Programs}{section.26}{}}
\newlabel{iv:programs@cref}{{[section][26][]26}{[1][1806][]1806}{}{}{}}
\bibcite{AtiyahBott1984}{{1}{1984}{{Atiyah and Bott}}{{}}}
\bibcite{AtiyahSinger1968IIIE}{{2}{1968}{{Atiyah and Singer}}{{}}}
\bibcite{P4_BHPV2004}{{3}{2004}{{Barth et~al.}}{{Barth, Hulek, Peters, and Van~de Ven}}}
\bibcite{Cerf1970}{{4}{1970}{{Cerf}}{{}}}
\bibcite{ChernSimons1974E}{{5}{1974}{{Chern and Simons}}{{}}}
\bibcite{AC26}{{6}{2026}{{{Claude} and {Alp{\"o}ge}}}{{}}}
\bibcite{mapsCrowleyNordstrom19}{{7}{2019}{{Crowley and Nordstr{\"o}m}}{{}}}
\bibcite{CrowleyNordstrom2020}{{8}{2021}{{Crowley and Nordstr{\"o}m}}{{}}}
\bibcite{Davis1982}{{9}{1982}{{Davis}}{{}}}
\bibcite{EellsKuiper1962}{{10}{1962}{{Eells and Kuiper}}{{}}}
\bibcite{Engel2026}{{11}{2026}{{Engel}}{{}}}
\bibcite{FintushelPao1983D}{{12}{1983}{{Fintushel and Pao}}{{}}}
\bibcite{Floyd1952}{{13}{1952}{{Floyd}}{{}}}
\bibcite{GauniyalTurchin2026Root}{{14}{2026}{{Gauniyal and Turchin}}{{}}}
\bibcite{mapsGriffiths68II}{{15}{1968}{{Griffiths}}{{}}}
\bibcite{mapsHaefliger61}{{16}{1961}{{Haefliger}}{{}}}
\bibcite{Haefliger1966}{{17}{1966}{{Haefliger}}{{}}}
\bibcite{HaefligerSalem1991D}{{18}{1991}{{Haefliger and Salem}}{{}}}
\bibcite{HarveyKerinShankar2020}{{19}{2020}{{Harvey et~al.}}{{Harvey, Kerin, and Shankar}}}
\bibcite{Jiang2014}{{20}{2014}{{Jiang}}{{}}}
\bibcite{Jin2026}{{21}{2026}{{Jin}}{{}}}
\bibcite{KarshonOrbitSlidesD}{{22}{2020}{{Karshon}}{{}}}
\bibcite{KervaireMilnor1963}{{23}{1963}{{Kervaire and Milnor}}{{}}}
\bibcite{mapsKrylov03}{{24}{2003}{{Krylov}}{{}}}
\bibcite{Krylov2004}{{25}{2004}{{Krylov}}{{}}}
\bibcite{LiuRollenske2026}{{26}{2026}{{Liu and Rollenske}}{{}}}
\bibcite{MilnorDifferentialTopology1964}{{27}{1964}{{Milnor}}{{}}}
\bibcite{mapsMilnor65}{{28}{1965}{{Milnor}}{{}}}
\bibcite{Miranda1990}{{29}{1990}{{Miranda}}{{}}}
\bibcite{MontgomeryYang1968E}{{30}{1968}{{Montgomery and Yang}}{{}}}
\bibcite{NemethiPinter2015Root}{{31}{2015}{{N{\'e}methi and Pint{\'e}r}}{{}}}
\bibcite{OguisoShioda1991}{{32}{1991}{{Oguiso and Shioda}}{{}}}
\bibcite{Olbermann2010D}{{33}{2010}{{Olbermann}}{{}}}
\bibcite{Sakai2015Root}{{34}{2015}{{Sakai}}{{}}}
\bibcite{Satriano2012}{{35}{2012}{{Satriano}}{{}}}
\bibcite{Shioda1990}{{36}{1990}{{Shioda}}{{}}}
\bibcite{Smale1959E}{{37}{1959}{{Smale}}{{}}}
\bibcite{Smale61}{{38}{1961}{{Smale}}{{}}}
\bibcite{StacksProject}{{39}{2026}{{The Stacks Project Authors}}{{}}}
\bibcite{Takase2005}{{40}{2005}{{Takase}}{{}}}
\bibcite{Viaclovsky2026Two}{{41}{2026{a}}{{Viaclovsky}}{{}}}
\bibcite{Viaclovsky2026Combs}{{42}{2026{b}}{{Viaclovsky}}{{}}}
\bibcite{Viaclovsky2026Log}{{43}{2026{c}}{{Viaclovsky}}{{}}}
\bibcite{Wall1966VE}{{44}{1966}{{Wall}}{{}}}
\bibcite{Wang2026}{{45}{2026}{{Wang}}{{}}}
\bibcite{Yang2026}{{46}{2026}{{Yang}}{{}}}

%% file: S6_series_IV_contents.tex
\contentsline {section}{\numberline {1}Results and their proofs in outline}{6}{section.1}%
\contentsline {subsection}{\numberline {1.1}The series and this paper}{6}{subsection.1.1}%
\contentsline {subsection}{\numberline {1.2}The main theorems}{6}{subsection.1.2}%
\contentsline {paragraph}{Further results.}{11}{section*.2}%
\contentsline {subsection}{\numberline {1.3}The proofs in outline}{11}{subsection.1.3}%
\contentsline {subsection}{\numberline {1.4}Known and new}{15}{subsection.1.4}%
\contentsline {subsection}{\numberline {1.5}Methodology}{15}{subsection.1.5}%
\contentsline {subsection}{\numberline {1.6}How the paper is organized}{16}{subsection.1.6}%
\contentsline {section}{\numberline {2}The reference return and characteristic caps}{18}{section.2}%
\contentsline {subsection}{\numberline {2.1}Positive parameter returns}{18}{subsection.2.1}%
\contentsline {subsection}{\numberline {2.2}Equivariant lifts and characteristic caps}{21}{subsection.2.2}%
\contentsline {subsection}{\numberline {2.3}The cusp orbit and its integral marking}{27}{subsection.2.3}%
\contentsline {subsection}{\numberline {2.4}The linear model and the marked Seifert map}{34}{subsection.2.4}%
\contentsline {subsection}{\numberline {2.5}Relative tangent and line pairings}{43}{subsection.2.5}%
\contentsline {subsection}{\numberline {2.6}The orbit-knot integer and a spin$^c$ coboundary}{55}{subsection.2.6}%
\contentsline {section}{\numberline {3}Smooth replacements and reference monodromy}{59}{section.3}%
\contentsline {subsection}{\numberline {3.1}The analytic smoothing and its sphere class}{59}{subsection.3.1}%
\contentsline {subsection}{\numberline {3.2}The affine obstruction on the ordinary locus}{66}{subsection.3.2}%
\contentsline {subsection}{\numberline {3.3}The free circle formula and fixed-curve replacement}{68}{subsection.3.3}%
\contentsline {subsection}{\numberline {3.4}The quotient characteristic numbers and return}{75}{subsection.3.4}%
\contentsline {subsection}{\numberline {3.5}Coprime multiplicities and the product filling}{88}{subsection.3.5}%
\contentsline {section}{\numberline {4}Auxiliary elliptic surfaces and filling obstructions}{105}{section.4}%
\contentsline {subsection}{\numberline {4.1}The cyclic scalar-return cover}{105}{subsection.4.1}%
\contentsline {subsection}{\numberline {4.2}The untwisted plumbing and its characteristic form}{107}{subsection.4.2}%
\contentsline {subsection}{\numberline {4.3}Cyclic norms and torsor conductor data}{111}{subsection.4.3}%
\contentsline {subsection}{\numberline {4.4}The analytic filling obstruction}{117}{subsection.4.4}%
\contentsline {section}{\numberline {5}The marked sources and finite caps}{117}{section.5}%
\contentsline {paragraph}{The source and its primitive section}{145}{section*.16}%
\contentsline {paragraph}{Marked sources and root domains.}{199}{section*.24}%
\contentsline {paragraph}{The source norm and component action.}{201}{section*.26}%
\contentsline {paragraph}{The complete root-line correspondences.}{201}{section*.28}%
\contentsline {paragraph}{Line norms and the holomorphic closing.}{202}{section*.30}%
\contentsline {paragraph}{Integral source and boundary complexes.}{203}{section*.32}%
\contentsline {paragraph}{Cap specialization and all gluing degrees.}{204}{section*.34}%
\contentsline {paragraph}{The orbit and its Hopf filling.}{205}{section*.36}%
\contentsline {paragraph}{Marked sources and root equations.}{206}{section*.38}%
\contentsline {paragraph}{The complete sixth-root line correspondence.}{207}{section*.40}%
\contentsline {paragraph}{Line norm, cap and complete closing.}{208}{section*.42}%
\contentsline {paragraph}{Integral source and boundary maps.}{208}{section*.44}%
\contentsline {paragraph}{The full cap and gluing maps.}{209}{section*.46}%
\contentsline {paragraph}{The orbit and fixed-sphere filling.}{209}{section*.48}%
\contentsline {paragraph}{The source section group and its norm.}{210}{section*.50}%
\contentsline {paragraph}{Solving the cyclic equation on each root.}{211}{section*.52}%
\contentsline {paragraph}{The extending line arrow and its inverse.}{211}{section*.54}%
\contentsline {paragraph}{The residual scalar and complete comparison.}{212}{section*.56}%
\contentsline {paragraph}{The transported annulus and collar maps.}{213}{section*.58}%
\contentsline {paragraph}{The source and its signed line map.}{220}{section*.60}%
\contentsline {paragraph}{The four root constructions.}{220}{section*.62}%
\contentsline {paragraph}{The reduced line comparison.}{221}{section*.64}%
\contentsline {paragraph}{The good cubic line correspondence.}{222}{section*.66}%
\contentsline {paragraph}{The good fourth-root line correspondence.}{222}{section*.68}%
\contentsline {paragraph}{The complete line norms and cap generators.}{223}{section*.70}%
\contentsline {paragraph}{The annular arrows and signed closing.}{224}{section*.72}%
\contentsline {paragraph}{The complete source-pair complex.}{224}{section*.74}%
\contentsline {paragraph}{The marked mapping-cone inclusions.}{225}{section*.76}%
\contentsline {paragraph}{The complete cap specializations.}{226}{section*.78}%
\contentsline {paragraph}{The full middle-map inverses.}{226}{section*.80}%
\contentsline {paragraph}{All outer maps and their integral reduction.}{227}{section*.82}%
\contentsline {paragraph}{The group presentation and sphere criterion.}{228}{section*.84}%
\contentsline {paragraph}{The full inverse line arrow.}{246}{section*.106}%
\contentsline {paragraph}{The quotient family and complete cap groups.}{247}{section*.108}%
\contentsline {paragraph}{The period map and every Mumford chart.}{248}{section*.110}%
\contentsline {paragraph}{The parameter cylinder and oriented returns.}{248}{section*.112}%
\contentsline {paragraph}{Generator relabelling and source inversion.}{249}{section*.114}%
\contentsline {paragraph}{The two marked source models.}{250}{section*.116}%
\contentsline {paragraph}{The full starred root equations.}{253}{section*.118}%
\contentsline {paragraph}{The Cartier lines and complete norms.}{254}{section*.120}%
\contentsline {paragraph}{The ordinary additive and quadratic starred caps.}{256}{section*.122}%
\contentsline {paragraph}{The integral source pairs and page lines.}{257}{section*.124}%
\contentsline {paragraph}{The marked scalar parameter.}{258}{section*.126}%
\contentsline {paragraph}{The invariant divisor and its two line arrows.}{259}{section*.128}%
\contentsline {paragraph}{Whole fibres and the selected toric zero.}{260}{section*.130}%
\contentsline {paragraph}{The effective cap and its root-line evaluation.}{261}{section*.132}%
\contentsline {paragraph}{Pages, full products and the endpoint square.}{263}{section*.134}%
\contentsline {paragraph}{The selected-node parameter.}{265}{section*.135}%
\contentsline {paragraph}{The local proper family.}{265}{section*.136}%
\contentsline {paragraph}{The nodal chart and its continuation.}{266}{section*.137}%
\contentsline {paragraph}{The full Tate, line and fan transition.}{267}{section*.138}%
\contentsline {paragraph}{The sphere, immersion and double locus.}{269}{section*.139}%
\contentsline {paragraph}{The oriented double link and its push.}{270}{section*.140}%
\contentsline {paragraph}{The Stiefel and quaternion maps.}{271}{section*.141}%
\contentsline {paragraph}{The lifted-link invariant.}{272}{section*.142}%
\contentsline {paragraph}{The Seifert-surface convention.}{273}{section*.143}%
\contentsline {paragraph}{The normalization and ordered critical braid.}{275}{section*.144}%
\contentsline {paragraph}{The compact pencil and its integral plumbing.}{276}{section*.145}%
\contentsline {paragraph}{The ambient orbit product and embedded trace.}{277}{section*.146}%
\contentsline {paragraph}{The normal spinor and extending circle line.}{280}{section*.147}%
\contentsline {paragraph}{Excision, caps and the transfer sign.}{282}{section*.148}%
\contentsline {paragraph}{The physical return and descent obstruction.}{285}{section*.149}%
\contentsline {section}{\numberline {6}The free return index}{286}{section.6}%
\contentsline {section}{\numberline {7}Higher logarithmic parameters}{294}{section.7}%
\contentsline {section}{\numberline {8}Circle quotients and component cycles}{301}{section.8}%
\contentsline {section}{\numberline {9}Line lifts and affine root caps}{304}{section.9}%
\contentsline {section}{\numberline {10}Seifert projections and root multiplicities}{308}{section.10}%
\contentsline {section}{\numberline {11}Whole-fibre zeros and rank-one source restrictions}{315}{section.11}%
\contentsline {section}{\numberline {12}One additive cap}{321}{section.12}%
\contentsline {section}{\numberline {13}Two additive caps}{327}{section.13}%
\contentsline {section}{\numberline {14}Local modules at the conifold replacement}{335}{section.14}%
\contentsline {section}{\numberline {15}Boundary Chern numbers}{338}{section.15}%
\contentsline {section}{\numberline {16}The ordinary product and its complete transport maps}{339}{section.16}%
\contentsline {subsection}{\numberline {16.1}Quaternionic products and Cox actions}{339}{subsection.16.1}%
\contentsline {subsection}{\numberline {16.2}Ordered Cox target frames}{341}{subsection.16.2}%
\contentsline {subsection}{\numberline {16.3}Minimal scalar winding}{345}{subsection.16.3}%
\contentsline {paragraph}{The intrinsic fibration and its multiple fibres}{345}{section*.151}%
\contentsline {paragraph}{The Albanese period at a good cap}{346}{section*.152}%
\contentsline {paragraph}{The normalization and period at a reduced cap}{347}{section*.153}%
\contentsline {paragraph}{The scalar winding subgroup}{348}{section*.154}%
\contentsline {paragraph}{The component-supported line}{349}{section*.155}%
\contentsline {paragraph}{The complete winding table}{350}{section*.156}%
\contentsline {subsection}{\numberline {16.4}The selected-cusp characteristic pair}{350}{subsection.16.4}%
\contentsline {paragraph}{The framed Seifert surgery}{351}{section*.158}%
\contentsline {paragraph}{The Cartier-to-Cox coordinate map}{352}{section*.160}%
\contentsline {paragraph}{The product map on the outer cap}{354}{section*.162}%
\contentsline {paragraph}{The relative Chern number and the normal sphere bundle}{355}{section*.164}%
\contentsline {paragraph}{The physical line and the source return}{356}{section*.166}%
\contentsline {subsection}{\numberline {16.5}Marked plumbing obstruction}{356}{subsection.16.5}%
\contentsline {paragraph}{The family and its endpoint derivatives}{357}{section*.167}%
\contentsline {paragraph}{The endpoint winding equations}{357}{section*.168}%
\contentsline {paragraph}{The normal determinant square}{358}{section*.169}%
\contentsline {subsection}{\numberline {16.6}Ordinary plumbing products and circle axes}{359}{subsection.16.6}%
\contentsline {paragraph}{Vertex maps and normal loops}{359}{section*.170}%
\contentsline {paragraph}{Based quaternion contractions}{360}{section*.171}%
\contentsline {paragraph}{Gluing the plumbing product}{361}{section*.172}%
\contentsline {paragraph}{The physical circle and its axis degree}{362}{section*.173}%
\contentsline {paragraph}{The closed fixed-curve frame comparison}{363}{section*.174}%
\contentsline {subsection}{\numberline {16.7}Source rescaling and annular comparison}{364}{subsection.16.7}%
\contentsline {subsection}{\numberline {16.8}Circle traces and integral variation}{372}{subsection.16.8}%
\contentsline {paragraph}{Circle actions and their trace maps}{372}{section*.183}%
\contentsline {paragraph}{Axis degrees and the quaternion volume}{373}{section*.184}%
\contentsline {paragraph}{Graph cycles and integral variation}{373}{section*.185}%
\contentsline {subsection}{\numberline {16.9}Extension across the unselected collision}{375}{subsection.16.9}%
\contentsline {paragraph}{The collision graph and the selected node}{376}{section*.186}%
\contentsline {paragraph}{Source coordinates and cap roots}{376}{section*.187}%
\contentsline {paragraph}{Translation, Cartier maps and annular continuation}{378}{section*.188}%
\contentsline {paragraph}{The compact family and its positive return}{379}{section*.189}%
\contentsline {subsection}{\numberline {16.10}Ordinary products for unimodular fans}{380}{subsection.16.10}%
\contentsline {paragraph}{Characters, periods and the fan map}{381}{section*.190}%
\contentsline {paragraph}{Vertex maps and full normal contractions}{382}{section*.191}%
\contentsline {paragraph}{Physical weights and local trace degrees}{384}{section*.192}%
\contentsline {paragraph}{Integral variation and derivative relations}{385}{section*.193}%
\contentsline {subsection}{\numberline {16.11}The scalar outer normal obstruction}{386}{subsection.16.11}%
\contentsline {paragraph}{Full periods and closed scalar charts}{386}{section*.194}%
\contentsline {paragraph}{The two outer normal comparisons}{387}{section*.195}%
\contentsline {paragraph}{The marked three-curve obstruction}{388}{section*.196}%
\contentsline {paragraph}{The scalar seam}{390}{section*.199}%
\contentsline {paragraph}{The native first-star product and Cox lift}{391}{section*.200}%
\contentsline {paragraph}{The doubled ordinary product and its trace degrees}{392}{section*.201}%
\contentsline {paragraph}{The outer normal transition}{393}{section*.203}%
\contentsline {paragraph}{The integral line class and its orientation}{395}{section*.204}%
\contentsline {paragraph}{The marked three-curve consequence}{396}{section*.205}%
\contentsline {paragraph}{The second native star and its relative return}{396}{section*.207}%
\contentsline {paragraph}{The second-star characteristic bordism}{398}{section*.209}%
\contentsline {paragraph}{The native flop and its central coordinate}{400}{section*.211}%
\contentsline {paragraph}{Every integral scalar winding}{402}{section*.212}%
\contentsline {paragraph}{The marked periods and quotient products}{402}{section*.214}%
\contentsline {paragraph}{The period coefficient and the fixed-sphere lift}{404}{section*.215}%
\contentsline {paragraph}{The source isotopy and completed cap}{406}{section*.217}%
\contentsline {paragraph}{The boundary shear and integral Euler line}{408}{section*.218}%
\contentsline {paragraph}{The boundary tangent connection}{411}{section*.219}%
\contentsline {paragraph}{The relative Pontryagin pairing}{412}{section*.220}%
\contentsline {paragraph}{The glued characteristic pairing}{414}{section*.221}%
\contentsline {paragraph}{The exact relative dictionary for both circle lines}{415}{section*.222}%
\contentsline {paragraph}{The vertical shear and canonical closing}{418}{section*.225}%
\contentsline {paragraph}{The doubled ordinary product and its traces}{420}{section*.227}%
\contentsline {paragraph}{The native products and single-return pairs}{423}{section*.229}%
\contentsline {paragraph}{The full Cox flops and signed recurrence}{426}{section*.232}%
\contentsline {paragraph}{A primitive source and two fan classes}{430}{section*.234}%
\contentsline {section}{\numberline {17}The physical transfer and the scalar fan algorithm}{510}{section.17}%
\contentsline {subsection}{\numberline {17.1}Physical and dual line transfers}{510}{subsection.17.1}%
\contentsline {paragraph}{Hopf orientations and circle normalization.}{511}{section*.247}%
\contentsline {paragraph}{The Cartier-to-Cox coefficient map.}{512}{section*.249}%
\contentsline {paragraph}{The source normal and the Hermitian dual.}{512}{section*.251}%
\contentsline {paragraph}{The oriented collar integral.}{513}{section*.253}%
\contentsline {paragraph}{The quaternionic map on both caps.}{513}{section*.255}%
\contentsline {paragraph}{The two oriented cap pairs.}{514}{section*.257}%
\contentsline {paragraph}{The physical transfer and its inverse clutch.}{515}{section*.259}%
\contentsline {subsection}{\numberline {17.2}Physical returns of reference and source loops}{517}{subsection.17.2}%
\contentsline {subsection}{\numberline {17.3}Two scalar flops of the primitive family}{524}{subsection.17.3}%
\contentsline {subsection}{\numberline {17.4}Source returns on lattice-basis fans}{531}{subsection.17.4}%
\contentsline {subsection}{\numberline {17.5}Integer characteristics of vertical scalar fans}{537}{subsection.17.5}%
\contentsline {paragraph}{The scalar seam and the orbit coordinates.}{537}{section*.275}%
\contentsline {paragraph}{The source flow and the Cox cap.}{539}{section*.277}%
\contentsline {paragraph}{Period coefficients and boundary connections.}{540}{section*.279}%
\contentsline {paragraph}{The graph line and the ordered Wang classes.}{541}{section*.281}%
\contentsline {paragraph}{The prescribed relative line isomorphism.}{542}{section*.283}%
\contentsline {paragraph}{The relative Pontryagin pairing.}{543}{section*.285}%
\contentsline {paragraph}{The oriented collar cube.}{544}{section*.287}%
\contentsline {paragraph}{The first shear and the integer characteristics.}{545}{section*.289}%
\contentsline {paragraph}{The doubled ordinary seed.}{545}{section*.291}%
\contentsline {subsection}{\numberline {17.6}Scalar returns on lattice-basis fans}{546}{subsection.17.6}%
\contentsline {paragraph}{The shorter endpoint and its full parameter cover.}{547}{section*.293}%
\contentsline {paragraph}{Full families on the canonical fan.}{549}{section*.295}%
\contentsline {paragraph}{The ordinary product and both traces.}{551}{section*.297}%
\contentsline {paragraph}{The native increment and the unique target.}{552}{section*.299}%
\contentsline {paragraph}{Exact arithmetic and all twenty-eight classes.}{554}{section*.301}%
\contentsline {subsection}{\numberline {17.7}Covariance of scalar endpoints}{555}{subsection.17.7}%
\contentsline {section}{\numberline {18}Source and two-cap returns}{561}{section.18}%
\contentsline {subsection}{\numberline {18.1}Vertical fans for a component linearization}{561}{subsection.18.1}%
\contentsline {paragraph}{The relative line and its boundary map.}{562}{section*.312}%
\contentsline {paragraph}{The local relative pairing.}{563}{section*.314}%
\contentsline {paragraph}{The shear and characteristic integrals.}{564}{section*.316}%
\contentsline {paragraph}{The positive fan and the global integer pair.}{565}{section*.318}%
\contentsline {paragraph}{The shorter endpoint and its three seams.}{566}{section*.320}%
\contentsline {paragraph}{The ordinary double and its full seed.}{567}{section*.322}%
\contentsline {subsection}{\numberline {18.2}Returns for lattice-basis fans}{568}{subsection.18.2}%
\contentsline {subsection}{\numberline {18.3}Smooth-site clutches on the component source}{574}{subsection.18.3}%
\contentsline {paragraph}{The extending period sheaf.}{575}{section*.324}%
\contentsline {paragraph}{The integral root-groupoid complex.}{576}{section*.326}%
\contentsline {paragraph}{Signed meridians and the integral cochain.}{578}{section*.328}%
\contentsline {paragraph}{Holomorphic family maps and closing arrows.}{579}{section*.330}%
\contentsline {paragraph}{Topology.}{583}{section*.332}%
\contentsline {subsection}{\numberline {18.4}Automorphisms of the component family}{583}{subsection.18.4}%
\contentsline {paragraph}{The intrinsic base and its marked values.}{583}{section*.334}%
\contentsline {paragraph}{The integral linear centralizer.}{584}{section*.336}%
\contentsline {paragraph}{Local inversion and the affine obstruction.}{584}{section*.338}%
\contentsline {paragraph}{The automorphism group and endpoint ratios.}{586}{section*.340}%
\contentsline {paragraph}{Scalar winding and the canonical endpoints.}{586}{section*.342}%
\contentsline {subsection}{\numberline {18.5}Source-zero families and their returns}{587}{subsection.18.5}%
\contentsline {subsection}{\numberline {18.6}Smooth-cap specialization and good type-II roots}{616}{subsection.18.6}%
\contentsline {paragraph}{The marked local system.}{617}{section*.344}%
\contentsline {paragraph}{The effective smooth cap and its covering lattice.}{617}{section*.346}%
\contentsline {paragraph}{The specialization obstruction.}{618}{section*.348}%
\contentsline {paragraph}{The order-two cap and the finite cap.}{619}{section*.350}%
\contentsline {paragraph}{The integral sheaf complex for the example.}{619}{section*.352}%
\contentsline {paragraph}{Translation prisms and the integral differentials.}{620}{section*.354}%
\contentsline {paragraph}{The fundamental group and integral homology.}{621}{section*.356}%
\contentsline {paragraph}{The localized specialization map.}{621}{section*.358}%
\contentsline {paragraph}{Good type-II roots and the fundamental-group quotient.}{622}{section*.360}%
\contentsline {subsection}{\numberline {18.7}Source-zero return classes and fan changes}{623}{subsection.18.7}%
\contentsline {subsection}{\numberline {18.8}The good-branch source-zero return}{629}{subsection.18.8}%
\contentsline {subsection}{\numberline {18.9}Two-cap sphere constructions}{644}{subsection.18.9}%
\contentsline {paragraph}{The source, marking and reduced root.}{644}{section*.362}%
\contentsline {paragraph}{The Cartier graph and the commuting line lift.}{645}{section*.364}%
\contentsline {paragraph}{The annular maps and the central quotient.}{646}{section*.366}%
\contentsline {paragraph}{The marked section and type-II specialization.}{647}{section*.368}%
\contentsline {paragraph}{The fundamental group and the sphere condition.}{648}{section*.370}%
\contentsline {paragraph}{The integral \(IV^*\) specialization.}{649}{section*.372}%
\contentsline {paragraph}{The global integral complex.}{650}{section*.374}%
\contentsline {paragraph}{Translation prisms and the sphere identification.}{650}{section*.376}%
\contentsline {subsection}{\numberline {18.10}Characteristic pairs of two-cap loops}{652}{subsection.18.10}%
\contentsline {paragraph}{The cap coordinates.}{652}{section*.378}%
\contentsline {paragraph}{The complex page and the source line.}{653}{section*.380}%
\contentsline {paragraph}{The two origins and the positive parameter square.}{654}{section*.382}%
\contentsline {paragraph}{The boundary and normal orientations.}{657}{section*.384}%
\contentsline {paragraph}{The normal clutch along the binding.}{658}{section*.386}%
\contentsline {paragraph}{The graph meridian and the compression cap.}{659}{section*.388}%
\contentsline {paragraph}{The graph covering.}{661}{section*.390}%
\contentsline {paragraph}{The relative cap entry and the integral square.}{663}{section*.392}%
\contentsline {paragraph}{The marked caps and the finite characters.}{665}{section*.394}%
\contentsline {paragraph}{The opposite norm and the physical pair.}{666}{section*.396}%
\contentsline {subsection}{\numberline {18.11}Normal clutches and source-zero returns}{669}{subsection.18.11}%
\contentsline {paragraph}{The fixed surface, source line and two caps.}{669}{section*.398}%
\contentsline {paragraph}{Normal coefficients and the residue map.}{670}{section*.400}%
\contentsline {paragraph}{The marked-point winding.}{671}{section*.402}%
\contentsline {paragraph}{The Cox product and the cap coordinate.}{672}{section*.404}%
\contentsline {paragraph}{Extension of the full normal clutch.}{672}{section*.406}%
\contentsline {paragraph}{The characteristic pair and physical return.}{674}{section*.408}%
\contentsline {paragraph}{Complete period and ordinary-product data.}{674}{section*.410}%
\contentsline {paragraph}{Ruling maps and the selected reset.}{676}{section*.412}%
\contentsline {paragraph}{The two target systems.}{677}{section*.414}%
\contentsline {subsection}{\numberline {18.12}Fan returns for the two-cap component family}{678}{subsection.18.12}%
\contentsline {paragraph}{The source, root maps and closed cusp piece.}{679}{section*.416}%
\contentsline {paragraph}{The relative line on the completed cusp piece.}{681}{section*.418}%
\contentsline {paragraph}{The local pairing and the characteristic change.}{683}{section*.420}%
\contentsline {paragraph}{The complete ordinary product on the double.}{684}{section*.422}%
\contentsline {paragraph}{The full fan maps and the terminating factorization.}{685}{section*.424}%
\contentsline {paragraph}{The target invariants and the native reset.}{687}{section*.426}%
\contentsline {paragraph}{Explicit fans for all sphere classes.}{688}{section*.428}%
\contentsline {subsection}{\numberline {18.13}Fixed-scalar source-zero fan witnesses}{688}{subsection.18.13}%
\contentsline {paragraph}{The source, line and finite caps.}{689}{section*.430}%
\contentsline {paragraph}{Period and character maps.}{690}{section*.432}%
\contentsline {paragraph}{The ruling and normal maps.}{691}{section*.434}%
\contentsline {paragraph}{The Cox coefficient square.}{692}{section*.435}%
\contentsline {paragraph}{The ordinary product and the initial pair.}{693}{section*.437}%
\contentsline {paragraph}{The full prism equations.}{695}{section*.439}%
\contentsline {paragraph}{The selected ruling and its target.}{695}{section*.441}%
\contentsline {paragraph}{The words and residue witnesses.}{698}{section*.443}%
\contentsline {subsection}{\numberline {18.14}Vertical source-zero fan characteristics}{700}{subsection.18.14}%
\contentsline {paragraph}{Full periods and the source comparison.}{701}{section*.445}%
\contentsline {paragraph}{The normal phase and its Hopf degree.}{703}{section*.447}%
\contentsline {paragraph}{Integral line and boundary comparisons.}{704}{section*.449}%
\contentsline {paragraph}{The tangent connection on the whole collar.}{706}{section*.451}%
\contentsline {paragraph}{The four relative interior pairings.}{707}{section*.453}%
\contentsline {paragraph}{The cap clutch and the Euler collar.}{709}{section*.455}%
\contentsline {paragraph}{The fixed-scalar integer pair.}{711}{section*.457}%
\contentsline {paragraph}{The four edges of the source-scalar square.}{711}{section*.459}%
\contentsline {paragraph}{Integer scalar winding and the coupled return.}{713}{section*.461}%
\contentsline {paragraph}{The ordinary fixed seed.}{715}{section*.463}%
\contentsline {subsection}{\numberline {18.15}Arbitrary source-zero fan returns}{715}{subsection.18.15}%
\contentsline {paragraph}{Source, Cartier line and cap maps.}{716}{section*.465}%
\contentsline {paragraph}{The source-scalar cut and its closing.}{717}{section*.467}%
\contentsline {paragraph}{Identical fans and a terminating word.}{719}{section*.469}%
\contentsline {paragraph}{Full period and exterior maps.}{719}{section*.471}%
\contentsline {paragraph}{Both ruling maps and their coefficient squares.}{720}{section*.473}%
\contentsline {paragraph}{Normal tubes and the compact comparison.}{722}{section*.475}%
\contentsline {paragraph}{Physical orientation and the ordinary double.}{722}{section*.477}%
\contentsline {paragraph}{The full vertical seed.}{724}{section*.479}%
\contentsline {paragraph}{Transport of the marked integer data.}{724}{section*.481}%
\contentsline {paragraph}{The selected ruling and its inverse reset.}{725}{section*.483}%
\contentsline {paragraph}{The unique complete target and the return.}{728}{section*.485}%
\contentsline {subsection}{\numberline {18.16}Scalar endpoints for the two-cap component source}{729}{subsection.18.16}%
\contentsline {paragraph}{The integral groupoid with two roots.}{730}{section*.487}%
\contentsline {paragraph}{Clutch redistribution and holomorphic family maps.}{732}{section*.489}%
\contentsline {paragraph}{The base, local inverses and endpoint obstruction.}{739}{section*.491}%
\contentsline {paragraph}{The endpoint of winding \(kh\).}{743}{section*.493}%
\contentsline {paragraph}{Native products and endpoint returns.}{747}{section*.495}%
\contentsline {subsection}{\numberline {18.17}Infinity returns for the E7 families}{753}{subsection.18.17}%
\contentsline {subsection}{\numberline {18.18}Infinity return formula and images}{767}{subsection.18.18}%
\contentsline {subsection}{\numberline {18.19}The unselected collision and its quadratic cap}{775}{subsection.18.19}%
\contentsline {subsection}{\numberline {18.20}The selected E6 cusp}{786}{subsection.18.20}%
\contentsline {subsection}{\numberline {18.21}Reduced and good caps at the unselected collision}{809}{subsection.18.21}%
\contentsline {subsection}{\numberline {18.22}The marked source at infinity}{823}{subsection.18.22}%
\contentsline {subsection}{\numberline {18.23}Selected E6 returns for both cap progressions}{839}{subsection.18.23}%
\contentsline {subsection}{\numberline {18.24}Selected E6 returns with a fixed quadratic cap}{860}{subsection.18.24}%
\contentsline {subsection}{\numberline {18.25}Fan changes of the selected E6 return}{930}{subsection.18.25}%
\contentsline {subsection}{\numberline {18.26}The selected return along the full parameter loop}{942}{subsection.18.26}%
\contentsline {paragraph}{Source rescaling and selected normalization.}{943}{section*.573}%
\contentsline {paragraph}{Miller scaling in the original source.}{944}{section*.575}%
\contentsline {paragraph}{The full normalized Miller functions and central source map.}{944}{section*.577}%
\contentsline {paragraph}{Both physical line frames, half endpoint and full Cox collars.}{946}{section*.579}%
\contentsline {paragraph}{Finite specialization and the infinity divisor.}{947}{section*.581}%
\contentsline {paragraph}{Both native roots and their directed source maps.}{947}{section*.583}%
\contentsline {paragraph}{Exact joint formula for the formal coordinate of three times G.}{948}{section*.585}%
\contentsline {paragraph}{The joint base graph and the original-root chart.}{949}{section*.587}%
\contentsline {paragraph}{The Cartier factors on both root graph charts.}{950}{section*.589}%
\contentsline {paragraph}{Full cap endpoint, the suspension reindex, and its domain.}{950}{section*.591}%
\contentsline {paragraph}{The complete annular residual.}{951}{section*.593}%
\contentsline {paragraph}{The complementary graph chart is the fourth III root.}{951}{section*.595}%
\contentsline {paragraph}{The base graph and the complementary smooth source chart.}{952}{section*.597}%
\contentsline {paragraph}{Full selected Hom factor and the finite division cocycle.}{953}{section*.599}%
\contentsline {paragraph}{The cap domain and the ordinary quotient of the corner.}{953}{section*.601}%
\contentsline {paragraph}{The complete point-line, tensor and finite-deck arrows.}{954}{section*.603}%
\contentsline {paragraph}{Point-line extension and the ordinary chain.}{956}{section*.605}%
\contentsline {paragraph}{The ordinary finite quotient and its H-unit line chain.}{957}{section*.607}%
\contentsline {paragraph}{The compact O and T section graphs and their cyclic reset.}{957}{section*.609}%
\contentsline {paragraph}{Finite-native chain overlap and the full original-cap groupoid square.}{959}{section*.611}%
\contentsline {paragraph}{The outer family, source height and scalar word.}{960}{section*.613}%
\contentsline {paragraph}{The complete native \(I_2\) source graph and its ordinary overlap.}{961}{section*.615}%
\contentsline {paragraph}{The selected normalization graph in the original III resolution.}{962}{section*.617}%
\contentsline {paragraph}{Periods at the four selected branches.}{963}{section*.619}%
\contentsline {paragraph}{Six regular charts and the exact negative boundary fan.}{964}{section*.621}%
\contentsline {paragraph}{Full units, both chain overlaps and the finite action.}{965}{section*.623}%
\contentsline {paragraph}{The source O/T graph and its relative nine-factor resolution.}{966}{section*.625}%
\contentsline {paragraph}{Full ordinary, native and selected frame overlaps.}{967}{section*.627}%
\contentsline {paragraph}{Finite normal maps at the ordinary section corner.}{968}{section*.629}%
\contentsline {paragraph}{The selected local period quotient.}{968}{section*.631}%
\contentsline {paragraph}{The source section graphs and finite actions.}{969}{section*.633}%
\contentsline {paragraph}{The projective source-base graph and its full cover.}{970}{section*.635}%
\contentsline {paragraph}{The factor-order interface and finite normal charts.}{970}{section*.637}%
\contentsline {paragraph}{The domains and overlap arrows.}{971}{section*.639}%
\contentsline {paragraph}{The punctured family identification.}{971}{section*.641}%
\contentsline {paragraph}{The finite normal maps and compact assembly.}{972}{section*.643}%
\contentsline {paragraph}{The two parents and their full coordinates.}{972}{section*.645}%
\contentsline {paragraph}{Exact common refinement on the \(\chi \)-unit overlap.}{973}{section*.647}%
\contentsline {paragraph}{Extension through the fourth-root quotient.}{974}{section*.649}%
\contentsline {paragraph}{Full source, Cartier, period and volume arrows.}{975}{section*.651}%
\contentsline {paragraph}{The complete native and cap overlap.}{976}{section*.653}%
\contentsline {paragraph}{Extension to the full selected nine-factor chart.}{976}{section*.655}%
\contentsline {paragraph}{Exact comparison to the original marked-family volume.}{979}{section*.657}%
\contentsline {paragraph}{The two characteristic polynomials.}{980}{section*.659}%
\contentsline {paragraph}{Source-copy labels in the global assembly.}{981}{section*.661}%
\contentsline {paragraph}{The proper quotient resolution and its complete polynomial maps.}{981}{section*.663}%
\contentsline {paragraph}{The entire source and line map lifts through this blowup.}{982}{section*.665}%
\contentsline {paragraph}{Original source-volume comparison.}{983}{section*.667}%
\contentsline {paragraph}{The two compact stabilizer curves and their normal bundle.}{984}{section*.669}%
\contentsline {paragraph}{Physical fixed loci in the three quotient charts.}{984}{section*.671}%
\contentsline {paragraph}{Entire source mixing and the representative closing map.}{985}{section*.673}%
\contentsline {paragraph}{Original volume and the isolated-point residue.}{985}{section*.675}%
\contentsline {paragraph}{The fixed-surface and normal-line boundary maps.}{986}{section*.677}%
\contentsline {paragraph}{The tangent comparison with the same boundary frame.}{987}{section*.679}%
\contentsline {paragraph}{The surface correction and the isolated point.}{987}{section*.681}%
\contentsline {paragraph}{The proper source resolution.}{988}{section*.683}%
\contentsline {paragraph}{A common boundary vector field and the relative tangent integral.}{989}{section*.685}%
\contentsline {paragraph}{The complete source quotient characteristic numbers.}{989}{section*.687}%
\contentsline {paragraph}{The complete local interfaces.}{990}{section*.689}%
\contentsline {paragraph}{The finite source copies.}{991}{section*.691}%
\contentsline {paragraph}{Exact extraction from the smooth charts.}{991}{section*.693}%
\contentsline {paragraph}{The four strict-source patches and their source target.}{992}{section*.695}%
\contentsline {paragraph}{The exceptional and refinement surface fibres.}{992}{section*.697}%
\contentsline {paragraph}{The finite source patches and their local characteristic terms.}{993}{section*.699}%
\contentsline {paragraph}{The complete component cover and its cap data.}{994}{section*.701}%
\contentsline {paragraph}{The full base clutch of the ten interface curves.}{995}{section*.703}%
\contentsline {paragraph}{Strict-source normal characters on the full overlap.}{997}{section*.705}%
\contentsline {paragraph}{The common-refinement normal factors.}{997}{section*.707}%
\contentsline {paragraph}{The orbifold source and its section lines.}{997}{section*.709}%
\contentsline {paragraph}{The common-refinement normal bundle.}{998}{section*.711}%
\contentsline {paragraph}{The exact strict surface resolution.}{999}{section*.713}%
\contentsline {paragraph}{Integral normal intersections and their boundary characters.}{999}{section*.715}%
\contentsline {paragraph}{The resulting strict-surface part of the boundary contribution.}{1000}{section*.717}%
\contentsline {paragraph}{The other source graph chart and its genuine line.}{1001}{section*.719}%
\contentsline {paragraph}{The finite source-base arrow and the selected value.}{1002}{section*.721}%
\contentsline {paragraph}{The complete chart stars.}{1003}{section*.723}%
\contentsline {paragraph}{Period orbits and the two source copies.}{1003}{section*.725}%
\contentsline {paragraph}{Normal intersections from the full coefficient maps.}{1004}{section*.727}%
\contentsline {paragraph}{The twelve compact p-curves.}{1005}{section*.729}%
\contentsline {paragraph}{The compact-star characteristic contributions.}{1007}{section*.731}%
\contentsline {paragraph}{The fixed surface and both blowdown maps.}{1007}{section*.733}%
\contentsline {paragraph}{The point and tensor arrows on the entire normalization.}{1008}{section*.735}%
\contentsline {paragraph}{The normal bundle and its determinant.}{1009}{section*.737}%
\contentsline {paragraph}{The full reference cap and the integral gluing map.}{1010}{section*.739}%
\contentsline {paragraph}{The tangent number and the normal-link expression.}{1011}{section*.741}%
\contentsline {paragraph}{The Cox frame and its two charts.}{1012}{section*.743}%
\contentsline {paragraph}{The complete boundary arrow and the scalar phase.}{1013}{section*.745}%
\contentsline {paragraph}{The reference cap replacement as a bundle bordism.}{1014}{section*.747}%
\contentsline {paragraph}{Directed coefficient degree and the complete value.}{1015}{section*.749}%
\contentsline {paragraph}{The four strict source surfaces and the finite points.}{1015}{section*.751}%
\contentsline {paragraph}{The compact O/T component pairs.}{1016}{section*.753}%
\contentsline {paragraph}{The moving bundle and the complete fixed-inner identity.}{1017}{section*.755}%
\contentsline {paragraph}{The original cap and the complete finite face gluing.}{1017}{section*.757}%
\contentsline {paragraph}{The selected tube and the physical reference cap.}{1019}{section*.759}%
\contentsline {paragraph}{Weighted Stokes with the physical line.}{1020}{section*.762}%
\contentsline {paragraph}{Both boundary orientations and the endpoint inverse.}{1021}{section*.764}%
\contentsline {subsection}{\numberline {18.27}Selected-infinity returns on all lattice-basis fans}{1022}{subsection.18.27}%
\contentsline {paragraph}{The source and its period coefficients.}{1022}{section*.766}%
\contentsline {paragraph}{The finite cap and its reference.}{1023}{section*.768}%
\contentsline {paragraph}{Vertical source and Cartier maps.}{1024}{section*.770}%
\contentsline {paragraph}{The relative line and its integral boundary gauge.}{1024}{section*.772}%
\contentsline {paragraph}{The tangent comparison on the whole collar.}{1025}{section*.774}%
\contentsline {paragraph}{The Euler cube and reflected endpoint.}{1026}{section*.776}%
\contentsline {paragraph}{Ordinary products and the parameter double.}{1028}{section*.778}%
\contentsline {paragraph}{The complete circle and derivative prisms.}{1030}{section*.780}%
\contentsline {paragraph}{Identical fans and the finite directed word.}{1031}{section*.782}%
\contentsline {paragraph}{The source and Cox maps for a word step.}{1032}{section*.784}%
\contentsline {paragraph}{Selected reset and complete target solution.}{1034}{section*.786}%
\contentsline {paragraph}{The affine comparison and the exact image.}{1034}{section*.788}%
\contentsline {subsection}{\numberline {18.28}Order-three returns with reduced caps}{1036}{subsection.18.28}%
\contentsline {subsection}{\numberline {18.29}Selected-infinity returns with reduced caps}{1048}{subsection.18.29}%
\contentsline {paragraph}{The source, reduced root and translation charts.}{1049}{section*.790}%
\contentsline {paragraph}{The point-Cartier graph and complete norm lift.}{1050}{section*.792}%
\contentsline {paragraph}{The annular cochain and its inverse.}{1052}{section*.794}%
\contentsline {paragraph}{The complementary graph and both endpoint words.}{1053}{section*.796}%
\contentsline {paragraph}{The relative cap product and the two characteristic integrals.}{1054}{section*.798}%
\contentsline {paragraph}{The signed meridians and the marked sphere reference.}{1055}{section*.800}%
\contentsline {paragraph}{The Hopf orbit, the conifold cap and physical transfer.}{1056}{section*.802}%
\contentsline {paragraph}{The full normal coefficient and the initial pair.}{1058}{section*.804}%
\contentsline {paragraph}{Vertical fans and their reflected endpoints.}{1060}{section*.806}%
\contentsline {paragraph}{Every lattice basis and the full directed fan maps.}{1061}{section*.808}%
\contentsline {subsection}{\numberline {18.30}Selected-infinity returns with good caps}{1064}{subsection.18.30}%
\contentsline {paragraph}{The ordinary source and point line.}{1065}{section*.810}%
\contentsline {paragraph}{The three-step section graph.}{1066}{section*.812}%
\contentsline {paragraph}{The selected and finite-quotient charts.}{1067}{section*.814}%
\contentsline {paragraph}{The source composite at the remaining finite points.}{1069}{section*.816}%
\contentsline {paragraph}{The complete finite-normal quotient map.}{1070}{section*.818}%
\contentsline {paragraph}{The fixed normal bundles.}{1071}{section*.820}%
\contentsline {paragraph}{The relative fixed-normal formula.}{1072}{section*.822}%
\contentsline {paragraph}{The moving surface and its cap clutch.}{1073}{section*.824}%
\contentsline {paragraph}{The cubic reference cap.}{1075}{section*.826}%
\contentsline {paragraph}{Compact attachment and the physical transfer.}{1076}{section*.828}%
\contentsline {paragraph}{Every good-cap order and both norm signs.}{1079}{section*.830}%
\contentsline {paragraph}{The full root source and both Cartier corrections.}{1079}{section*.832}%
\contentsline {paragraph}{The full lift and signed norm.}{1080}{section*.834}%
\contentsline {paragraph}{The annular map and full closing word.}{1081}{section*.836}%
\contentsline {paragraph}{The relative cap product and both orbit fillings.}{1083}{section*.838}%
\contentsline {paragraph}{The common ordinary family and fixed tube.}{1084}{section*.840}%
\contentsline {paragraph}{The \(M_2\) coefficient squares on all basis fans.}{1084}{section*.842}%
\contentsline {subsection}{\numberline {18.31}Selected-\(I_3\) returns on all lattice-basis fans}{1087}{subsection.18.31}%
\contentsline {paragraph}{The original source and selected height.}{1088}{section*.844}%
\contentsline {paragraph}{The selected-node tube and its inverse.}{1088}{section*.846}%
\contentsline {paragraph}{Tate and point-line coordinates at the collision.}{1089}{section*.848}%
\contentsline {paragraph}{The two ordered branch markings.}{1090}{section*.850}%
\contentsline {paragraph}{The quadratic cap and annular reference.}{1090}{section*.852}%
\contentsline {paragraph}{The two periodic parent fans.}{1091}{section*.854}%
\contentsline {paragraph}{The two blowups of the normalization.}{1092}{section*.856}%
\contentsline {paragraph}{The common refinement of the three parent fans.}{1092}{section*.858}%
\contentsline {paragraph}{The zero and infinity corner maps.}{1094}{section*.860}%
\contentsline {paragraph}{The point line on the normalization graph.}{1095}{section*.862}%
\contentsline {paragraph}{The one-corner charts and period coefficients.}{1095}{section*.864}%
\contentsline {paragraph}{The one-corner refinement.}{1096}{section*.866}%
\contentsline {paragraph}{Period facets, source functions and the canonical form.}{1097}{section*.868}%
\contentsline {paragraph}{Coverage of the one-corner atlas.}{1097}{section*.870}%
\contentsline {paragraph}{Fixed curves and their three endpoint charts.}{1097}{section*.872}%
\contentsline {paragraph}{The directed normal coefficient maps.}{1098}{section*.874}%
\contentsline {paragraph}{Finite-isotropy normal residues.}{1099}{section*.876}%
\contentsline {paragraph}{The compact-curve contribution.}{1099}{section*.878}%
\contentsline {paragraph}{Fixed faces and the three completed ends.}{1099}{section*.880}%
\contentsline {paragraph}{Section and normal maps.}{1100}{section*.882}%
\contentsline {paragraph}{The compact surfaces and their integral line classes.}{1101}{section*.884}%
\contentsline {paragraph}{The interior points and curves.}{1102}{section*.886}%
\contentsline {paragraph}{The compact characteristic pair.}{1102}{section*.888}%
\contentsline {paragraph}{The lower source charts and their normal maps.}{1103}{section*.890}%
\contentsline {paragraph}{Period representatives and normal frames.}{1103}{section*.892}%
\contentsline {paragraph}{Point-line coefficients and the boundary determinant.}{1103}{section*.894}%
\contentsline {paragraph}{The relative tangent class.}{1104}{section*.896}%
\contentsline {paragraph}{The source and line on the marked boundary.}{1104}{section*.898}%
\contentsline {paragraph}{Reference bundles and the source inclusion.}{1105}{section*.900}%
\contentsline {paragraph}{Boundary gauges on the closed double.}{1106}{section*.902}%
\contentsline {paragraph}{The lower-surface characteristic pair.}{1107}{section*.904}%
\contentsline {paragraph}{The moving face and its quotient coordinates.}{1107}{section*.906}%
\contentsline {paragraph}{The chronological ordinary blowups.}{1107}{section*.908}%
\contentsline {paragraph}{The two derivative lines.}{1108}{section*.910}%
\contentsline {paragraph}{The source height and point-to-tensor map.}{1110}{section*.912}%
\contentsline {paragraph}{The parameter closing.}{1110}{section*.914}%
\contentsline {paragraph}{The selected endpoint and normal maps.}{1111}{section*.916}%
\contentsline {paragraph}{The closed selected collar.}{1111}{section*.918}%
\contentsline {paragraph}{The normal clutch and Hopf cap.}{1112}{section*.920}%
\contentsline {paragraph}{Integral determinant and tangent pairings.}{1114}{section*.922}%
\contentsline {paragraph}{The fixed-source reference face.}{1114}{section*.924}%
\contentsline {paragraph}{The capped normal expression.}{1115}{section*.926}%
\contentsline {paragraph}{Compactness of the period atlas.}{1115}{section*.928}%
\contentsline {paragraph}{The reference and side-boundary map.}{1117}{section*.930}%
\contentsline {paragraph}{Selected product caps and the fixed components.}{1117}{section*.932}%
\contentsline {paragraph}{Physical Stokes and the Jin parameter map.}{1118}{section*.934}%
\contentsline {paragraph}{The coupled and fixed-scalar parameter square.}{1119}{section*.936}%
\contentsline {paragraph}{The ordered branch generators.}{1121}{section*.938}%
\contentsline {paragraph}{The boundary map after the cap product.}{1121}{section*.940}%
\contentsline {paragraph}{Collision coefficients and divisor lines.}{1121}{section*.942}%
\contentsline {paragraph}{Cap replacement and the closed surface.}{1122}{section*.944}%
\contentsline {paragraph}{The collision roots and parameter coefficients.}{1123}{section*.946}%
\contentsline {paragraph}{The fixed-source reference clutch.}{1123}{section*.948}%
\contentsline {paragraph}{The initial integer pair.}{1124}{section*.950}%
\contentsline {paragraph}{The fixed-scalar family and identity closing.}{1124}{section*.952}%
\contentsline {paragraph}{The ordinary double and its normal inverse.}{1125}{section*.954}%
\contentsline {paragraph}{The integral action and derivative prisms.}{1126}{section*.957}%
\contentsline {paragraph}{The native product and relative square.}{1127}{section*.959}%
\contentsline {paragraph}{The Cox flop and central coordinate.}{1127}{section*.962}%
\contentsline {paragraph}{The physical pair and ordered generators.}{1129}{section*.964}%
\contentsline {paragraph}{Vertical characters, periods and cap maps.}{1130}{section*.966}%
\contentsline {paragraph}{Single native products and their doubles.}{1130}{section*.968}%
\contentsline {paragraph}{The two native integral pairs.}{1131}{section*.970}%
\contentsline {paragraph}{Signed Cox and fan maps.}{1132}{section*.972}%
\contentsline {paragraph}{The two integral recurrences.}{1133}{section*.974}%
\contentsline {paragraph}{The first fixed-edge flop.}{1133}{section*.976}%
\contentsline {paragraph}{The vertical source map and deck squares.}{1133}{section*.978}%
\contentsline {paragraph}{The fixed graph and normal map.}{1134}{section*.980}%
\contentsline {paragraph}{The line morphism and outer gauge.}{1135}{section*.982}%
\contentsline {paragraph}{The tangent collar and source phase.}{1136}{section*.984}%
\contentsline {paragraph}{The four relative pairings.}{1137}{section*.986}%
\contentsline {paragraph}{The Hopf cap and exterior Euler collar.}{1138}{section*.988}%
\contentsline {paragraph}{The vertical integer pair.}{1139}{section*.990}%
\contentsline {paragraph}{Characters and periods for an arbitrary basis.}{1140}{section*.992}%
\contentsline {paragraph}{Doubled products and native coordinates.}{1140}{section*.994}%
\contentsline {paragraph}{The signed vertical seed.}{1141}{section*.996}%
\contentsline {paragraph}{Canonical fan words and target reconstruction.}{1142}{section*.998}%
\contentsline {paragraph}{The finite image.}{1144}{section*.1000}%
\contentsline {paragraph}{Witnesses for the twenty-eight classes.}{1144}{section*.1002}%
\contentsline {subsection}{\numberline {18.32}Selected-\(I_3\) returns with reduced caps}{1145}{subsection.18.32}%
\contentsline {paragraph}{The selected height and its root coefficient.}{1146}{section*.1004}%
\contentsline {paragraph}{The root source, resolution and division map.}{1146}{section*.1006}%
\contentsline {paragraph}{The point line through coincidence.}{1147}{section*.1008}%
\contentsline {paragraph}{The chord lift and its full norm.}{1148}{section*.1010}%
\contentsline {paragraph}{The annular map with its prescribed reference.}{1149}{section*.1012}%
\contentsline {paragraph}{Proper cap products with the common boundary.}{1150}{section*.1014}%
\contentsline {paragraph}{Signed meridians and the sphere reference.}{1151}{section*.1016}%
\contentsline {paragraph}{The two characteristic integrals.}{1152}{section*.1018}%
\contentsline {paragraph}{Every basis fan and the second marking.}{1153}{section*.1020}%
\contentsline {subsection}{\numberline {18.33}Order-three returns with good caps}{1154}{subsection.18.33}%
\contentsline {paragraph}{The selected nodal source.}{1155}{section*.1021}%
\contentsline {paragraph}{The full two-parameter Tate map.}{1155}{section*.1022}%
\contentsline {paragraph}{The point line and all signed good caps.}{1158}{section*.1023}%
\contentsline {paragraph}{The six chronological Miller factors.}{1158}{section*.1024}%
\contentsline {paragraph}{The good root and Cartier correction.}{1158}{section*.1025}%
\contentsline {paragraph}{The full chord lift and its norm.}{1159}{section*.1026}%
\contentsline {paragraph}{The annular maps and cap products.}{1160}{section*.1027}%
\contentsline {paragraph}{The complete two-parameter periods.}{1161}{section*.1028}%
\contentsline {paragraph}{The point coefficient and endpoint periods.}{1162}{section*.1029}%
\contentsline {paragraph}{The ordinary and endpoint period dictionary.}{1163}{section*.1030}%
\contentsline {paragraph}{The native zero model.}{1164}{section*.1031}%
\contentsline {paragraph}{The zero character and period maps.}{1164}{section*.1032}%
\contentsline {paragraph}{The zero fundamental region.}{1165}{section*.1033}%
\contentsline {paragraph}{The zero affine and period morphisms.}{1166}{section*.1034}%
\contentsline {paragraph}{The zero source, line and volume.}{1166}{section*.1035}%
\contentsline {paragraph}{The native one model.}{1167}{section*.1036}%
\contentsline {paragraph}{The one-end characters.}{1167}{section*.1037}%
\contentsline {paragraph}{The one-end raw cones and their resolution.}{1168}{section*.1038}%
\contentsline {paragraph}{The one-end source and line maps.}{1169}{section*.1039}%
\contentsline {paragraph}{The native infinity model.}{1170}{section*.1040}%
\contentsline {paragraph}{The infinity character and period maps.}{1170}{section*.1041}%
\contentsline {paragraph}{The infinity fundamental polygon.}{1171}{section*.1042}%
\contentsline {paragraph}{The infinity affine semigroup maps.}{1172}{section*.1043}%
\contentsline {paragraph}{The infinity source and line maps.}{1172}{section*.1044}%
\contentsline {paragraph}{The common periodic refinement.}{1173}{section*.1045}%
\contentsline {paragraph}{The one and infinity endpoint fillings.}{1175}{section*.1046}%
\contentsline {paragraph}{The zero endpoint and its source cuts.}{1177}{section*.1047}%
\contentsline {paragraph}{The marked point and zero-section graph.}{1179}{section*.1048}%
\contentsline {paragraph}{The point graph and its resolution.}{1180}{section*.1049}%
\contentsline {paragraph}{The complete point and zero-section modules.}{1180}{section*.1050}%
\contentsline {paragraph}{The action on the full point frames.}{1181}{section*.1051}%
\contentsline {paragraph}{Fixed faces and their full normal maps.}{1181}{section*.1052}%
\contentsline {paragraph}{The three base clutches.}{1182}{section*.1053}%
\contentsline {paragraph}{The closed generic surfaces.}{1183}{section*.1054}%
\contentsline {paragraph}{Compact corner stars and normal links.}{1184}{section*.1055}%
\contentsline {paragraph}{The closed generic curves.}{1185}{section*.1056}%
\contentsline {paragraph}{The three discs on each generic curve.}{1185}{section*.1057}%
\contentsline {paragraph}{The full curve coefficient arrows.}{1185}{section*.1058}%
\contentsline {paragraph}{The directed normal degrees.}{1186}{section*.1059}%
\contentsline {paragraph}{The curve volume and characteristic contribution.}{1187}{section*.1060}%
\contentsline {paragraph}{The auxiliary action on the same closed surfaces.}{1188}{section*.1061}%
\contentsline {paragraph}{Compact stars and finite source support.}{1188}{section*.1062}%
\contentsline {paragraph}{The six lower source surfaces.}{1189}{section*.1063}%
\contentsline {paragraph}{The original reference and its boundary line.}{1191}{section*.1064}%
\contentsline {paragraph}{The reference normal arrow.}{1191}{section*.1065}%
\contentsline {paragraph}{The reference modules on the minimal source.}{1192}{section*.1066}%
\contentsline {paragraph}{The reference source and cube frame.}{1193}{section*.1067}%
\contentsline {paragraph}{The primitive fibre clutch and relative class.}{1194}{section*.1068}%
\contentsline {paragraph}{The six closed normal doubles.}{1195}{section*.1069}%
\contentsline {paragraph}{The physical contribution of the doubles.}{1196}{section*.1070}%
\contentsline {paragraph}{The compact attachment and physical return.}{1196}{section*.1071}%
\contentsline {paragraph}{The original family on the collision disc.}{1196}{section*.1072}%
\contentsline {paragraph}{The compact quotient and its marked boundary.}{1197}{section*.1073}%
\contentsline {paragraph}{The full scalar-chain boundary map.}{1199}{section*.1074}%
\contentsline {paragraph}{The exterior and reference products.}{1199}{section*.1075}%
\contentsline {paragraph}{The complete source and root phase square.}{1201}{section*.1076}%
\contentsline {paragraph}{The oriented outer quotient and interval map.}{1202}{section*.1077}%
\contentsline {paragraph}{The physical pair for every stated cap.}{1203}{section*.1078}%
\contentsline {paragraph}{The selected fans and their full native products.}{1204}{section*.1079}%
\contentsline {paragraph}{The full fan character maps.}{1204}{section*.1080}%
\contentsline {paragraph}{The native plumbing products.}{1205}{section*.1081}%
\contentsline {paragraph}{The initial native integers and vertical fans.}{1206}{section*.1082}%
\contentsline {paragraph}{The two directed ruling changes.}{1209}{section*.1083}%
\contentsline {paragraph}{The class formula and its complete image.}{1210}{section*.1084}%
\contentsline {paragraph}{The full theta coefficient and its phase maps.}{1212}{section*.1085}%
\contentsline {paragraph}{The theta derivative in the Miller coefficient.}{1212}{section*.1086}%
\contentsline {paragraph}{Both point frames and the six factors.}{1213}{section*.1087}%
\contentsline {paragraph}{The full theta phase comparison.}{1213}{section*.1088}%
\contentsline {section}{\numberline {19}Physical returns and fan changes}{1214}{section.19}%
\contentsline {section}{\numberline {20}Circle actions and marked return maps}{1216}{section.20}%
\contentsline {paragraph}{Dual lines and oriented caps.}{1217}{section*.1090}%
\contentsline {paragraph}{The circle action.}{1217}{section*.1092}%
\contentsline {paragraph}{The trace bordism.}{1218}{section*.1094}%
\contentsline {paragraph}{The page values and parameter loops.}{1218}{section*.1096}%
\contentsline {paragraph}{Physical and meridian lines.}{1255}{section*.1117}%
\contentsline {paragraph}{The two local products and the parameter clutch.}{1255}{section*.1119}%
\contentsline {paragraph}{Relative generators and conjugation.}{1256}{section*.1121}%
\contentsline {paragraph}{The integer coefficient from the Hopf quotient.}{1258}{section*.1124}%
\contentsline {paragraph}{The oriented central plumbing.}{1259}{section*.1126}%
\contentsline {paragraph}{The physical line and its dual.}{1270}{section*.1135}%
\contentsline {paragraph}{The two extending products.}{1271}{section*.1137}%
\contentsline {paragraph}{The full norm and marked-circle comparison.}{1272}{section*.1138}%
\contentsline {paragraph}{The smooth extension at the node.}{1273}{section*.1140}%
\contentsline {paragraph}{The full derivative and its relative contraction.}{1274}{section*.1141}%
\contentsline {paragraph}{The fixed-frame comparison.}{1274}{section*.1143}%
\contentsline {paragraph}{The full Cox normal product.}{1274}{section*.1144}%
\contentsline {paragraph}{The complete character dictionary.}{1274}{section*.1145}%
\contentsline {paragraph}{The common origin square and the full cap seam.}{1276}{section*.1146}%
\contentsline {paragraph}{The integer coordinates.}{1277}{section*.1148}%
\contentsline {paragraph}{The actual graph and its quotient normal.}{1277}{section*.1149}%
\contentsline {paragraph}{The full clutch and its transgression.}{1278}{section*.1150}%
\contentsline {paragraph}{The determinant on the capped base and the fibre integrals.}{1279}{section*.1151}%
\contentsline {paragraph}{The marked native coordinates.}{1280}{section*.1152}%
\contentsline {paragraph}{The common exterior and its integral bases.}{1280}{section*.1155}%
\contentsline {paragraph}{Relative duality and the boundary maps.}{1282}{section*.1157}%
\contentsline {paragraph}{The physical line and its meridian-one dual.}{1288}{section*.1160}%
\contentsline {paragraph}{The two signed cusp products.}{1288}{section*.1162}%
\contentsline {paragraph}{The norm and product coordinates carried by these maps.}{1289}{section*.1163}%
\contentsline {paragraph}{The smooth node extension and normal inverse.}{1290}{section*.1164}%
\contentsline {paragraph}{The initial Cox product and the bounded units.}{1291}{section*.1165}%
\contentsline {paragraph}{The binding chart and the parameter angle.}{1292}{section*.1166}%
\contentsline {paragraph}{The normal quotient and the complete clutch.}{1293}{section*.1168}%
\contentsline {paragraph}{The integral characteristic pair and native coordinates.}{1295}{section*.1170}%
\contentsline {paragraph}{Ambient derivatives and the marked single-curve product.}{1297}{section*.1172}%
\contentsline {paragraph}{Restriction to the common exterior.}{1297}{section*.1174}%
\contentsline {paragraph}{The first product frame on a positive meridian.}{1298}{section*.1176}%
\contentsline {paragraph}{Derivative and variation of the relative generators.}{1300}{section*.1178}%
\contentsline {paragraph}{The integral product-frame dictionary.}{1300}{section*.1180}%
\contentsline {paragraph}{The ambient frame across the flop.}{1301}{section*.1181}%
\contentsline {paragraph}{The complex reset and its full family action.}{1302}{section*.1183}%
\contentsline {paragraph}{A fixed source and two vertical fans.}{1304}{section*.1185}%
\contentsline {paragraph}{The ordinary cap and its closed seam.}{1305}{section*.1187}%
\contentsline {paragraph}{The two return values and the cocharacter.}{1305}{section*.1189}%
\contentsline {paragraph}{The full ordered-fan application.}{1309}{section*.1192}%
\contentsline {paragraph}{The holomorphic source cochain.}{1311}{section*.1194}%
\contentsline {paragraph}{The orbit-base maps.}{1313}{section*.1196}%
\contentsline {paragraph}{The exterior and its integral quotient.}{1314}{section*.1198}%
\contentsline {paragraph}{The cap matrices and their inverses.}{1315}{section*.1199}%
\contentsline {paragraph}{The orbit group and the degree-one map.}{1316}{section*.1200}%
\contentsline {paragraph}{Parameter closing and cusp origins.}{1317}{section*.1202}%
\contentsline {paragraph}{The weighted page and its source charts.}{1321}{section*.1204}%
\contentsline {paragraph}{Nodal charts and integral periods.}{1323}{section*.1205}%
\contentsline {paragraph}{The translation cochain relative to the binding.}{1324}{section*.1206}%
\contentsline {paragraph}{The corrected page line and its evaluation map.}{1325}{section*.1208}%
\contentsline {paragraph}{The Cox coefficients and their reciprocal maps.}{1341}{section*.1213}%
\contentsline {paragraph}{The ordinary annulus and the six-sheet cover.}{1343}{section*.1214}%
\contentsline {paragraph}{The scalar and constant-logarithm dictionary.}{1344}{section*.1216}%
\contentsline {paragraph}{The signed weighted sphere and its page.}{1346}{section*.1217}%
\contentsline {paragraph}{The normal pair and integer descent.}{1347}{section*.1218}%
\contentsline {paragraph}{The ordered-fan application.}{1348}{section*.1219}%
\contentsline {paragraph}{The coordinate units and the type-II chart.}{1350}{section*.1221}%
\contentsline {paragraph}{The plus-origin square.}{1352}{section*.1225}%
\contentsline {paragraph}{The moving period and its quotient transport.}{1354}{section*.1227}%
\contentsline {paragraph}{The complete parameter seam.}{1357}{section*.1228}%
\contentsline {paragraph}{The mixed boundary map.}{1358}{section*.1230}%
\contentsline {paragraph}{The based graph cochain and its integral square.}{1366}{section*.1238}%
\contentsline {paragraph}{The source frame and the two caps.}{1368}{section*.1240}%
\contentsline {paragraph}{The based page and its ordered thimbles.}{1371}{section*.1241}%
\contentsline {paragraph}{The full ball and spinor arrow.}{1377}{section*.1244}%
\contentsline {paragraph}{Angular coefficient and axial covariance.}{1377}{section*.1245}%
\contentsline {paragraph}{Fixed source parameter and the auxiliary disc.}{1378}{section*.1246}%
\contentsline {paragraph}{The full nonunit cap charts and the parameter seam.}{1378}{section*.1247}%
\contentsline {paragraph}{The common incoming circle and the matched discs.}{1381}{section*.1248}%
\contentsline {paragraph}{The oriented normal section and relative cap coefficient.}{1382}{section*.1249}%
\contentsline {paragraph}{The meridian and the receiving cochain.}{1383}{section*.1251}%
\contentsline {paragraph}{The norm involution and its image normal problem.}{1388}{section*.1252}%
\contentsline {paragraph}{Sphere-bundle pushforward and physical duality.}{1390}{section*.1254}%
\contentsline {paragraph}{The one-third endpoint and its source line.}{1392}{section*.1256}%
\contentsline {paragraph}{The covering and the complete parameter seam.}{1393}{section*.1258}%
\contentsline {paragraph}{Vertical fans and their relative maps.}{1394}{section*.1260}%
\contentsline {paragraph}{The ordered-fan algorithm.}{1395}{section*.1262}%
\contentsline {subsection}{\numberline {20.1}The canonical scalar catalogue}{1397}{subsection.20.1}%
\contentsline {paragraph}{Source profiles, root orders and signed norms}{1397}{section*.1263}%
\contentsline {paragraph}{The complex page and physical return}{1399}{section*.1264}%
\contentsline {paragraph}{Necessity and construction}{1400}{section*.1265}%
\contentsline {paragraph}{Specified shorter and source loops}{1401}{section*.1266}%
\contentsline {paragraph}{Enumeration and nonempty domains}{1401}{section*.1267}%
\contentsline {subsection}{\numberline {20.2}The shorter component-supported family}{1410}{subsection.20.2}%
\contentsline {paragraph}{The physical line and cap maps.}{1417}{section*.1279}%
\contentsline {paragraph}{The source product.}{1417}{section*.1280}%
\contentsline {paragraph}{The common boundary map.}{1418}{section*.1281}%
\contentsline {paragraph}{The relative integer and flopped class.}{1419}{section*.1282}%
\contentsline {paragraph}{The translation sheaf and its component kernel.}{1421}{section*.1284}%
\contentsline {paragraph}{Parameter-dependent conjugacies and the torsor class.}{1422}{section*.1286}%
\contentsline {paragraph}{The endpoint lift on the source and line.}{1424}{section*.1288}%
\contentsline {paragraph}{The global valuation and scalar group.}{1427}{section*.1290}%
\contentsline {paragraph}{The fixed-scalar endpoint.}{1428}{section*.1292}%
\contentsline {paragraph}{Scalar winding and the shorter return.}{1429}{section*.1294}%
\contentsline {paragraph}{The regular-disc logarithmic map.}{1431}{section*.1296}%
\contentsline {paragraph}{The logarithm on a fixed outer annulus.}{1432}{section*.1298}%
\contentsline {paragraph}{The global family comparison.}{1433}{section*.1300}%
\contentsline {paragraph}{A closed braid and its endpoint.}{1434}{section*.1302}%
\contentsline {paragraph}{The scalar winding and physical return.}{1435}{section*.1303}%
\contentsline {paragraph}{The full source, line and toric map.}{1444}{section*.1310}%
\contentsline {paragraph}{The two-component family and its return arrows.}{1445}{section*.1312}%
\contentsline {paragraph}{The reflected diagonal and its physical class.}{1445}{section*.1314}%
\contentsline {paragraph}{The transported physical and meridian lines.}{1446}{section*.1316}%
\contentsline {paragraph}{The fixed-edge charts and target source period.}{1447}{section*.1318}%
\contentsline {paragraph}{The Cox product and cap extension.}{1449}{section*.1320}%
\contentsline {paragraph}{The completed quotient and its characteristic pair.}{1451}{section*.1322}%
\contentsline {paragraph}{Boundary products.}{1453}{section*.1325}%
\contentsline {paragraph}{The inverse cylinder.}{1456}{section*.1327}%
\contentsline {paragraph}{The fixed return.}{1458}{section*.1329}%
\contentsline {paragraph}{The two other product changes.}{1460}{section*.1331}%
\contentsline {paragraph}{The covering-group derivative and its relative prism.}{1461}{section*.1333}%
\contentsline {paragraph}{Full local frames and the closed tangent lift.}{1463}{section*.1335}%
\contentsline {paragraph}{The derivative vector and the marked relative pairs.}{1465}{section*.1337}%
\contentsline {paragraph}{The three native stars.}{1468}{section*.1338}%
\contentsline {paragraph}{Source, line and cap equivariance.}{1469}{section*.1339}%
\contentsline {paragraph}{The common Cox boundary and its family action.}{1470}{section*.1340}%
\contentsline {paragraph}{Native coordinates and the first-flop classes.}{1471}{section*.1341}%
\contentsline {paragraph}{The diagonal source comparison.}{1472}{section*.1342}%
\contentsline {paragraph}{The source periods and vertical fans.}{1473}{section*.1343}%
\contentsline {paragraph}{Native integers on the vertical fans}{1476}{section*.1345}%
\contentsline {paragraph}{Adjacent vertical fans and their returns}{1479}{section*.1347}%
\contentsline {paragraph}{The full source dictionary at the selected loop.}{1531}{section*.1371}%
\contentsline {paragraph}{The scalar homotopy with its cap and inverse maps.}{1533}{section*.1372}%
\contentsline {paragraph}{The reference map on the smooth overlap.}{1542}{section*.1376}%
\contentsline {paragraph}{The finite and integral cocycles of the global comparison.}{1542}{section*.1377}%
\contentsline {paragraph}{The ordinary and cap scalar squares.}{1543}{section*.1378}%
\contentsline {paragraph}{Descent of the local comparisons on the epsilon annulus.}{1544}{section*.1379}%
\contentsline {paragraph}{The return and the reflected description.}{1545}{section*.1380}%
\contentsline {paragraph}{The fixed-scalar physical return.}{1546}{section*.1382}%
\contentsline {paragraph}{The based scalar path and completed return.}{1547}{section*.1383}%
\contentsline {paragraph}{The scalar input and the two source-zero objects.}{1547}{section*.1384}%
\contentsline {paragraph}{The lattice and character maps.}{1549}{section*.1386}%
\contentsline {paragraph}{Both native charts and their inverses.}{1550}{section*.1387}%
\contentsline {paragraph}{The complete period coefficients.}{1551}{section*.1388}%
\contentsline {paragraph}{Original source, line, cap and family maps.}{1552}{section*.1389}%
\contentsline {paragraph}{The ordinary and native products.}{1553}{section*.1391}%
\contentsline {paragraph}{The common exterior and its reset.}{1554}{section*.1392}%
\contentsline {paragraph}{The selected variation and derivative.}{1555}{section*.1393}%
\contentsline {paragraph}{The target trace map and its inverse coordinates.}{1555}{section*.1395}%
\contentsline {paragraph}{The initial physical return.}{1557}{section*.1397}%
\contentsline {paragraph}{Induction with the selected trace coordinates.}{1557}{section*.1398}%
\contentsline {paragraph}{The two complete residue calculations.}{1559}{section*.1400}%
\contentsline {paragraph}{Circle traces in the doubled product.}{1567}{section*.1404}%
\contentsline {paragraph}{Integral prisms and the product frame.}{1568}{section*.1405}%
\contentsline {paragraph}{The native boundary and the inverse cylinder.}{1569}{section*.1407}%
\contentsline {paragraph}{The full Cox arrows and the single return.}{1570}{section*.1408}%
\contentsline {paragraph}{The ordered source-zero returns.}{1572}{section*.1410}%
\contentsline {section}{\numberline {21}Marked endpoints and source-parameter returns}{1573}{section.21}%
\contentsline {subsection}{\numberline {21.1}Holomorphic automorphisms of the generic marked E6 threefold}{1574}{subsection.21.1}%
\contentsline {subsection}{\numberline {21.2}All holomorphic scalar endpoints on the generic fixed E6 source}{1585}{subsection.21.2}%
\contentsline {paragraph}{The scalar family and its full annular reference.}{1586}{section*.1412}%
\contentsline {paragraph}{The finite-source map \(S=tU_G\).}{1586}{section*.1414}%
\contentsline {paragraph}{The good-root Cartier map and its finite square.}{1587}{section*.1416}%
\contentsline {paragraph}{The primitive endpoint and its threefold norm.}{1588}{section*.1418}%
\contentsline {paragraph}{Scalar equality and the winding restrictions.}{1589}{section*.1420}%
\contentsline {paragraph}{Inversion on the selected fan.}{1590}{section*.1422}%
\contentsline {paragraph}{The single-valued lift over the ordinary source.}{1590}{section*.1424}%
\contentsline {paragraph}{The root lift and the full annular obstruction.}{1591}{section*.1426}%
\contentsline {paragraph}{The complete winding classification.}{1592}{section*.1428}%
\contentsline {subsection}{\numberline {21.3}Elliptic quotients and endpoints on the noncollision E6 locus}{1593}{subsection.21.3}%
\contentsline {subsection}{\numberline {21.4}Full holomorphic endpoints on the original type-III E6 source}{1600}{subsection.21.4}%
\contentsline {paragraph}{The finite quartic source and its point line.}{1601}{section*.1430}%
\contentsline {paragraph}{The two type-III components and their point frames.}{1602}{section*.1432}%
\contentsline {paragraph}{The source graph and its inverse maps.}{1603}{section*.1434}%
\contentsline {paragraph}{The complete Miller map and tangential extension.}{1603}{section*.1436}%
\contentsline {paragraph}{The two infinity roots and the full annular reference.}{1606}{section*.1438}%
\contentsline {paragraph}{The intrinsic base and the full period module.}{1609}{section*.1440}%
\contentsline {paragraph}{The linear centralizer and the primitive source section.}{1611}{section*.1442}%
\contentsline {paragraph}{The faithful physical scalar group.}{1613}{section*.1445}%
\contentsline {paragraph}{The scalar family and its primitive endpoints.}{1614}{section*.1447}%
\contentsline {paragraph}{Single-valued negative lifts and the winding groups.}{1617}{section*.1449}%
\contentsline {subsection}{\numberline {21.5}Scalar returns on the marked E6 source locus}{1618}{subsection.21.5}%
\contentsline {paragraph}{The source domain and its integral height.}{1619}{section*.1451}%
\contentsline {paragraph}{The scalar endpoints and their source and root maps.}{1620}{section*.1453}%
\contentsline {paragraph}{Comparison with the shorter family on every fan.}{1622}{section*.1455}%
\contentsline {paragraph}{The signed page calculation and primitive characteristic pairs.}{1624}{section*.1457}%
\contentsline {paragraph}{The fan algorithm and the integral target equations.}{1625}{section*.1459}%
\contentsline {paragraph}{All scalar paths and holomorphic closings.}{1627}{section*.1461}%
\contentsline {paragraph}{Images and the two mapping-torus orientations.}{1628}{section*.1463}%
\contentsline {subsection}{\numberline {21.6}The marked OS45 source cover and the twelve unselected-II disc returns}{1628}{subsection.21.6}%
\contentsline {paragraph}{The source, its rational chart and marked cover.}{1629}{section*.1465}%
\contentsline {paragraph}{The boundary points and marked loops.}{1631}{section*.1467}%
\contentsline {paragraph}{The unselected cusp and source translation.}{1631}{section*.1469}%
\contentsline {paragraph}{The point line and its two cusp frames.}{1632}{section*.1471}%
\contentsline {paragraph}{The integral source lattice and infinity attachment.}{1633}{section*.1473}%
\contentsline {paragraph}{The selected fan and ordinary cap.}{1635}{section*.1475}%
\contentsline {paragraph}{The sphere fibres and compact disc extension.}{1636}{section*.1477}%
\contentsline {subsection}{\numberline {21.7}The complete OS45 selected-cusp return on every fan}{1637}{subsection.21.7}%
\contentsline {paragraph}{The source parameter and its height.}{1639}{section*.1479}%
\contentsline {paragraph}{Normalization and source translation.}{1639}{section*.1481}%
\contentsline {paragraph}{The point line and its doubling functions.}{1640}{section*.1483}%
\contentsline {paragraph}{The period winding and branch reflection.}{1641}{section*.1485}%
\contentsline {paragraph}{The critical-value braid and exterior closing.}{1642}{section*.1487}%
\contentsline {paragraph}{The orbit pair and embedded trace.}{1643}{section*.1489}%
\contentsline {paragraph}{The determinant and physical circle line.}{1644}{section*.1491}%
\contentsline {paragraph}{The two characteristic caps.}{1645}{section*.1493}%
\contentsline {paragraph}{The vertical source and relative line.}{1647}{section*.1495}%
\contentsline {paragraph}{The tangent and cubic pairings.}{1649}{section*.1497}%
\contentsline {paragraph}{The ordinary products and their inverses.}{1650}{section*.1499}%
\contentsline {paragraph}{The fan paths and integral return.}{1651}{section*.1501}%
\contentsline {subsection}{\numberline {21.8}The original E6 source with both additive caps: all scalar endpoints and fan returns}{1653}{subsection.21.8}%
\contentsline {paragraph}{The four root domains and their Cartier maps.}{1655}{section*.1503}%
\contentsline {paragraph}{Miller functions, root lifts and finite characters.}{1657}{section*.1505}%
\contentsline {paragraph}{The primitive endpoint and its chronological norm.}{1659}{section*.1507}%
\contentsline {paragraph}{Cap generators and the full annular references.}{1660}{section*.1509}%
\contentsline {paragraph}{The intrinsic base and the affine period map.}{1662}{section*.1511}%
\contentsline {paragraph}{Global source sections and their integral lattice.}{1664}{section*.1513}%
\contentsline {paragraph}{Positive endpoints and the physical scalar group.}{1665}{section*.1515}%
\contentsline {paragraph}{The negative endpoint obstruction.}{1666}{section*.1517}%
\contentsline {paragraph}{The shorter parameter family and its collar maps.}{1666}{section*.1519}%
\contentsline {paragraph}{The source page, line square and characteristic pair.}{1668}{section*.1521}%
\contentsline {paragraph}{Fan maps, integral prisms and their return images.}{1669}{section*.1523}%
\contentsline {paragraph}{Scalar paths and oriented mapping tori.}{1671}{section*.1525}%
\contentsline {subsection}{\numberline {21.9}OS45 ordinary-cap collision meridians with the full original reference}{1672}{subsection.21.9}%
\contentsline {paragraph}{The marked source and its collision points.}{1674}{section*.1527}%
\contentsline {paragraph}{The moving node and the complete point line.}{1675}{section*.1529}%
\contentsline {paragraph}{The local enlarged cap.}{1676}{section*.1531}%
\contentsline {paragraph}{Extending translations and the period sheaf.}{1677}{section*.1533}%
\contentsline {paragraph}{The integral comparison on the based cells.}{1679}{section*.1535}%
\contentsline {paragraph}{The holomorphic cap comparison.}{1681}{section*.1537}%
\contentsline {paragraph}{Parameter jumps and the physical endpoint.}{1683}{section*.1539}%
\contentsline {paragraph}{The protected cap and the return.}{1684}{section*.1541}%
\contentsline {subsection}{\numberline {21.10}Selected nodal returns of the doubled point line}{1686}{subsection.21.10}%
\contentsline {paragraph}{The marked source and selected height.}{1686}{section*.1543}%
\contentsline {paragraph}{The point line and six Miller factors.}{1687}{section*.1545}%
\contentsline {paragraph}{The point/O graph and its Cartier modules.}{1688}{section*.1547}%
\contentsline {paragraph}{Period maps on the point/O graph.}{1690}{section*.1549}%
\contentsline {paragraph}{The two marked source branches.}{1690}{section*.1551}%
\contentsline {paragraph}{The good cubic cap and annular map.}{1690}{section*.1553}%
\contentsline {paragraph}{The period parents and their character maps.}{1691}{section*.1555}%
\contentsline {paragraph}{The endpoint lattices and source volume.}{1693}{section*.1557}%
\contentsline {paragraph}{The logarithmic cut and compactness.}{1694}{section*.1559}%
\contentsline {paragraph}{The common fan.}{1695}{section*.1561}%
\contentsline {paragraph}{The endpoint fans.}{1696}{section*.1563}%
\contentsline {paragraph}{The exterior graph and torus action.}{1697}{section*.1565}%
\contentsline {paragraph}{The scalar reference and two-node source.}{1698}{section*.1567}%
\contentsline {paragraph}{The ordered factor charts at the selected node.}{1699}{section*.1569}%
\contentsline {paragraph}{Source and line periods on the reference.}{1700}{section*.1571}%
\contentsline {paragraph}{The reference cap and parameter closing.}{1701}{section*.1573}%
\contentsline {paragraph}{Relative source and line transport.}{1702}{section*.1575}%
\contentsline {paragraph}{The twelve lower source surfaces.}{1704}{section*.1577}%
\contentsline {paragraph}{The lower-to-reference map.}{1705}{section*.1579}%
\contentsline {paragraph}{The cube frame and lower doubles.}{1706}{section*.1581}%
\contentsline {paragraph}{The physical surface contribution.}{1707}{section*.1583}%
\contentsline {paragraph}{The selected native fan.}{1708}{section*.1585}%
\contentsline {paragraph}{The two regular native charts.}{1708}{section*.1587}%
\contentsline {paragraph}{Native point modules and normal derivatives.}{1709}{section*.1589}%
\contentsline {paragraph}{The native endpoint.}{1711}{section*.1591}%
\contentsline {paragraph}{The point-coordinate localization.}{1711}{section*.1593}%
\contentsline {paragraph}{The native cut collar.}{1711}{section*.1595}%
\contentsline {paragraph}{The Hopf cap and its inverse.}{1713}{section*.1597}%
\contentsline {paragraph}{The resolved normal derivative on the cap.}{1714}{section*.1599}%
\contentsline {paragraph}{The oriented cap replacement.}{1714}{section*.1601}%
\contentsline {paragraph}{The moving reference and its cap.}{1715}{section*.1603}%
\contentsline {paragraph}{The ordered native bases.}{1716}{section*.1605}%
\contentsline {paragraph}{Compact fixed components and localization.}{1717}{section*.1607}%
\contentsline {paragraph}{The moving surface calculation.}{1718}{section*.1609}%
\contentsline {paragraph}{The reference fans and their periods.}{1719}{section*.1611}%
\contentsline {paragraph}{The Cox changes and their two rulings.}{1720}{section*.1613}%
\contentsline {paragraph}{The reference cut and cap squares.}{1722}{section*.1615}%
\contentsline {paragraph}{The completed reference and its relative line.}{1723}{section*.1617}%
\contentsline {paragraph}{The whole reference characteristic difference.}{1725}{section*.1619}%
\contentsline {paragraph}{Native products on the scalar reference.}{1727}{section*.1621}%
\contentsline {paragraph}{The single products and their doubles.}{1727}{section*.1623}%
\contentsline {paragraph}{The ordinary product and its inverse.}{1728}{section*.1625}%
\contentsline {paragraph}{The action and derivative prisms.}{1728}{section*.1627}%
\contentsline {paragraph}{The native correction and signed flops.}{1729}{section*.1629}%
\contentsline {paragraph}{The exterior cylinder and finite square.}{1730}{section*.1631}%
\contentsline {paragraph}{The outer orientation and reference change.}{1731}{section*.1633}%
\contentsline {paragraph}{The source/root parameter rectangle.}{1732}{section*.1635}%
\contentsline {paragraph}{The sphere and the marked source return.}{1733}{section*.1637}%
\contentsline {subsection}{\numberline {21.11}Selected-cusp returns for the doubled point line}{1734}{subsection.21.11}%
\contentsline {paragraph}{Point periods and source closing.}{1735}{section*.1639}%
\contentsline {paragraph}{Signed character and period changes.}{1736}{section*.1641}%
\contentsline {paragraph}{Vertex charts and the ordinary double.}{1736}{section*.1643}%
\contentsline {paragraph}{Action and stable-derivative prisms.}{1739}{section*.1645}%
\contentsline {paragraph}{The native product and its square.}{1740}{section*.1647}%
\contentsline {paragraph}{Cox maps and signed resets.}{1741}{section*.1649}%
\contentsline {paragraph}{The two marked fans.}{1746}{section*.1651}%
\contentsline {paragraph}{The source map and period squares.}{1747}{section*.1653}%
\contentsline {paragraph}{The fixed graph and normal map.}{1747}{section*.1655}%
\contentsline {paragraph}{The relative line and boundary arrow.}{1748}{section*.1657}%
\contentsline {paragraph}{Tangent comparison and four pairings.}{1749}{section*.1659}%
\contentsline {paragraph}{The Hopf cap of degree \(-3j\).}{1750}{section*.1661}%
\contentsline {paragraph}{The exterior collar and integer pair.}{1752}{section*.1663}%
\contentsline {paragraph}{The complete ordinary-double seed.}{1753}{section*.1665}%
\contentsline {paragraph}{The selected heights and root source.}{1753}{section*.1667}%
\contentsline {paragraph}{The translation lift and signed norm.}{1754}{section*.1669}%
\contentsline {paragraph}{The annular reference and inverse.}{1755}{section*.1671}%
\contentsline {paragraph}{Cap products with prescribed boundary.}{1757}{section*.1673}%
\contentsline {paragraph}{Cap transport and source reflection.}{1758}{section*.1675}%
\contentsline {paragraph}{Characters and periods for a general fan.}{1758}{section*.1677}%
\contentsline {paragraph}{The general ordinary double and native reset.}{1759}{section*.1679}%
\contentsline {paragraph}{Finite reduction and target reconstruction.}{1763}{section*.1681}%
\contentsline {paragraph}{The complete return image.}{1764}{section*.1683}%
\contentsline {paragraph}{The twenty-eight witness paths.}{1764}{section*.1685}%
\contentsline {section}{\numberline {22}Return classes and parameter covers}{1766}{section.22}%
\contentsline {section}{\numberline {23}Local selected-I3 auxiliary data}{1768}{section.23}%
\contentsline {paragraph}{The zero upper input and an explicit diagonal change.}{1768}{section*.1686}%
\contentsline {subsection}{\numberline {23.1}Raw endpoint data}{1769}{subsection.23.1}%
\contentsline {paragraph}{Zero characters and period cell.}{1769}{section*.1687}%
\contentsline {paragraph}{The zero upper input and lower cones.}{1770}{section*.1688}%
\contentsline {paragraph}{Zero periods, marked modules and determinant.}{1772}{section*.1689}%
\contentsline {paragraph}{The parent over \(p=1\).}{1773}{section*.1690}%
\contentsline {paragraph}{The parent over \(p=\infty \).}{1774}{section*.1691}%
\contentsline {subsection}{\numberline {23.2}The common array and its endpoint lifts}{1775}{subsection.23.2}%
\contentsline {paragraph}{Common characters and parent maps.}{1775}{section*.1693}%
\contentsline {paragraph}{The relative zero lift and its point coefficient.}{1777}{section*.1695}%
\contentsline {paragraph}{The infinity and one endpoint lifts.}{1780}{section*.1697}%
\contentsline {subsection}{\numberline {23.3}Normal data for the generic fixed curves}{1781}{subsection.23.3}%
\contentsline {paragraph}{Full endpoint coefficients.}{1782}{section*.1699}%
\contentsline {paragraph}{Normal degrees and determinant.}{1783}{section*.1700}%
\contentsline {paragraph}{The physical curve contribution.}{1783}{section*.1701}%
\contentsline {subsection}{\numberline {23.4}Compact fixed-component data for the original arrays}{1783}{subsection.23.4}%
\contentsline {paragraph}{Source characters and endpoint normal maps.}{1784}{section*.1704}%
\contentsline {paragraph}{Point modules and the original determinant.}{1785}{section*.1706}%
\contentsline {paragraph}{Generic surfaces and their intersection data.}{1786}{section*.1708}%
\contentsline {paragraph}{Corner stars and normal intersections.}{1790}{section*.1709}%
\contentsline {paragraph}{Physical Euler coefficients.}{1790}{section*.1710}%
\contentsline {paragraph}{Prescribed sums and component maps.}{1791}{section*.1711}%
\contentsline {subsection}{\numberline {23.5}The eleven-chart moving model and its point-graph domain}{1792}{subsection.23.5}%
\contentsline {paragraph}{The local source subdivisions.}{1792}{section*.1713}%
\contentsline {paragraph}{Full native and normal coefficients.}{1793}{section*.1714}%
\contentsline {paragraph}{Intersection and exceptional classes.}{1794}{section*.1715}%
\contentsline {paragraph}{The specified cap and its closed replacement.}{1795}{section*.1716}%
\contentsline {paragraph}{The moving component of the 54,121-cone input.}{1796}{section*.1717}%
\contentsline {subsection}{\numberline {23.6}Original lower arrays and their boundary assembly}{1796}{subsection.23.6}%
\contentsline {paragraph}{Full source and normal maps.}{1796}{section*.1719}%
\contentsline {paragraph}{Ordinary source blowups and normal variation.}{1797}{section*.1720}%
\contentsline {paragraph}{Relative classes and tangent framing.}{1797}{section*.1721}%
\contentsline {paragraph}{The complete lower-to-reference boundary map.}{1798}{section*.1722}%
\contentsline {paragraph}{Physical pairs and full original assembly.}{1799}{section*.1723}%
\contentsline {subsection}{\numberline {23.7}The available source, cap and sphere comparison}{1799}{subsection.23.7}%
\contentsline {paragraph}{The marked outer source path.}{1800}{section*.1725}%
\contentsline {paragraph}{The full good-cap range.}{1800}{section*.1726}%
\contentsline {part}{I\hspace {1em}Remaining attachments}{1801}{part.1}%
\contentsline {section}{\numberline {24}Source attachments and boundary comparisons}{1801}{section.24}%
\contentsline {paragraph}{Supplying constructions.}{1801}{section*.1727}%
\contentsline {section}{\numberline {25}Original selected-I3 auxiliary arrays}{1805}{section.25}%
\contentsline {section}{\numberline {26}Programs}{1806}{section.26}%

%% file: S6_series_IV_part1.tex
\section{The reference return and characteristic caps}

Each constructed family is considered with its reference cusp fan, integral
lattice marking, finite-root maps and collar identifications.
The positive return and its oriented circle pullbacks are described in
\cref{fam:src:E.2.2,maps:src:B.6.1}. The subsequent cap constructions
use the linear circle models stated in their hypotheses.

\subsection{Positive parameter returns}

\begin{proposition}[The positive parameter return and its sphere class]\hypertarget{tag-01R7}{}\label{fam:src:E.2.2}
\StatementRecord{fam:src:E.2.2}{proved}{01R7}{\cite[Theorem~0 and Corollaries~1--2, p.~8]{Cerf1970}; \cite[pp.~393--394]{Smale61}; \cite[Section~6, equation~(11), pp.~101--103]{EellsKuiper1962}; \cite[Theorem 9.1 and Propositions A--B, pp.~107--110]{mapsMilnor65}; \cite[Section 3, p.~96, and Section 6, pp.~101--103]{EellsKuiper1962}}

For the fixed $S^6$ family over the punctured $w$-disc, the
monodromy acts as the identity on $H^*(S^6;\Z)$. The remaining
smooth monodromy is represented explicitly as follows. Set
$c_0=-i(M+1)$ and $c(r)=c_0-2r$, $0\leq r\leq1$. Let
$H:X_{c_0}\to X_{c_0-2}$ be parallel transport in the proper smooth
family over this interval. With the coherent isomorphism of \SeriesRef{fam:src:A.3.1},
\begin{equation}
       \Phi=F_{2,c_0-2}\circ H:X_{c_0}\longrightarrow X_{c_0}  \hypertarget{tag-01RJ}{}\label{famIII:eq:E9}
\end{equation}
represents the monodromy of the positively oriented $w$-circle.
Its isotopy class is independent of the smooth connection. The
associated oriented homotopy sphere
$\Sigma_\Phi=D^7\cup_\Phi(-D^7)$ reduces the mapping-class
calculation to the explicit residue
\begin{equation}
  [\Phi]=28\mu(\Sigma_\Phi)
    =\frac{\langle p_1(W)^2,[W,\partial W]\rangle
                 -4\sigma(W)}{32}\pmod {28},                 \hypertarget{tag-01RI}{}\label{famIII:eq:E10}
\end{equation}
where $W$ is a spin eight-manifold with boundary $\Sigma_\Phi$ and
the Pontryagin class is lifted to relative rational cohomology.
The identification of $\Z/28$ is oriented by a sphere with
$\mu=1/28$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The proper submersion has a smooth horizontal distribution; integration
along a compact path exists because the fibres are compact. The
complex orientation varies continuously. Its monodromy therefore
preserves the orientation class in $H^6$ and fixes the constant
class in $H^0$. These are the only nonzero integral cohomology
groups, proving the first assertion with integral coefficients.

\item Since $e^{-\pi i(c_0-2r)}=e^{-\pi ic_0}e^{2\pi ir}$, the path
$c(r)$ is the lift of the positive circle. The descent gluing at
its endpoint is exactly $F_{2,c_0-2}$, proving \eqref{famIII:eq:E9}. A path of
horizontal distributions gives a smooth path of the resulting
monodromy diffeomorphisms, so their isotopy classes agree. Changing
the coherent descent maps by a member of the connected automorphism
group also leaves this class unchanged. The diffeomorphism
$X_{c_0}\simeq S^6$ is chosen with the complex orientation.

\item The glued manifold \(\Sigma_\Phi\) is simply connected by
van Kampen and has the integral homology of \(S^7\) by
Mayer--Vietoris. Hurewicz and Whitehead therefore make it a
homotopy sphere. Here is the complete comparison map
\[
 \pi_0\operatorname{Diff}^+(S^6)\longrightarrow\Theta_7,
 \qquad [\varphi]\longmapsto
 [D^7\cup_\varphi(-D^7)].
\]
An isotopy of the boundary map gives a diffeomorphism of the glued
manifolds by its collar isotopy. Boundary connected sum of the two
disc presentations, followed by contraction of the connecting
collar, identifies composition with oriented connected sum.

\item To prove surjectivity, remove the interiors of two disjoint
oriented coordinate balls from a homotopy seven-sphere \(\Sigma\).
The resulting cobordism \(C\), with boundary \(S^6\sqcup S^6\),
is simply connected: attaching either removed ball changes no
fundamental group, by van Kampen on its simply connected boundary.
Excision and the homology sequence of the sphere show
\(H_*(C,S^6;\mathbb Z)=0\). The product theorem
\cite[Theorem 9.1, p.~107]{mapsMilnor65} gives
\(C\cong S^6\times[0,1]\). Composing this diffeomorphism with the
inverse of its restriction at the first end makes that end the
specified coordinate-sphere parametrization. Reattaching the
two balls now supplies the literal boundary diffeomorphism
\(\varphi:S^6\to S^6\) and
\(\Sigma\cong D^7\cup_\varphi(-D^7)\).
The same two-disc argument is printed in
\cite[Propositions A--B and their proofs, pp.~108--110]{mapsMilnor65}.

For injectivity, an oriented diffeomorphism between two such
gluings can be isotoped to identify their first parametrized
balls. Indeed, shrink each ball inside its coordinate chart,
move its centre along a path, and join the positive linear
frames through \(\operatorname{GL}^+(7,\mathbb R)\); isotopy
extension carries this isotopy of parametrized balls to the
ambient manifold. Its restriction to the complementary ball
then extends the difference of the two boundary gluing maps.
Cerf's Theorem~0 and Corollaries~1--2
\cite[p.~8]{Cerf1970} identify this extension equivalence with
isotopy on \(S^6\). Finally, Smale's Theorem~J
\cite[p.~393]{Smale61} identifies oriented h-cobordism classes
of these simply connected seven-manifolds with oriented
diffeomorphism classes. Thus the displayed map is an
isomorphism with \(\Theta_7\), with the stated disc orientations.

\item The required spin coboundary can also be made explicit.
Eells--Kuiper's oriented rank-four disc bundle \(W_h\to S^4\)
has Euler number \(1\), signature \(1\), and
\[
 p_1(W_h)=2(2h-1)x,\qquad
 \big\langle x^2,[W_h,\partial W_h]\big\rangle=1 .
\]
Its boundary is a homotopy seven-sphere, and \(H^2(W_h;\mathbb
Z/2)=0\) makes \(W_h\) spin. For \(h=2\),
\[
 \mu(\partial W_2)=\frac{6^2-4}{896}=\frac1{28}.
\]
These are the bundle and invariant calculations of
\cite[Section~6, equations~(11) and~(13), pp.~101--103]{EellsKuiper1962}.
The bundles \(W_h\) yield sixteen distinct invariant values.
By additivity, the boundaries of boundary connected sums of \(m\)
copies of \(W_2\), for \(0\leq m<28\), have the twenty-eight
values \(m/28\); the zero-copy coboundary is \(D^8\).
These values exhaust the twenty-eight oriented classes.
The corresponding boundary connected sum, followed by the oriented
boundary identification just proved, consequently provides a spin
coboundary of the particular \(\Sigma_\Phi\).

For any such \(W\), \(H^3(\Sigma_\Phi;\mathbb Q)=
H^4(\Sigma_\Phi;\mathbb Q)=0\) makes
\(H^4(W,\partial W;\mathbb Q)\to H^4(W;\mathbb Q)\) an
isomorphism, so the relative Pontryagin lift is unique.
The seven-dimensional formula
\[
 \mu(\Sigma_\Phi)=
 \frac{\langle p_1(W)^2,[W,\partial W]\rangle-4\sigma(W)}
 {896}\pmod1
\]
therefore applies to this boundary gluing. Multiplication
by \(28\) gives \eqref{famIII:eq:E10} in the generator oriented
by \(\partial W_2\).

\end{enumerate}
\end{proof}

\begin{proposition}[The degree-six covering homomorphism]\hypertarget{tag-02JD}{}\label{maps:src:B.6.1}
\StatementRecord{maps:src:B.6.1}{proved}{02JD}{\SeriesRef{push:src:C.3.4}}
\hypertarget{tag-0321}{}\label{push:src:C.3.4}
\StatementRecord{push:src:C.3.4}{proved}{0321}{the definitions and constructions stated in the proof}
\hypertarget{tag-02WF}{}\label{night:P3R.2}
\StatementRecord{night:P3R.2}{proved}{02WF}{\SeriesRef{night:P3K.7}}

For the return of \cref{fam:src:E.2.2}, let $X$ be its oriented
six-dimensional fibre. Fibres have their complex orientation and
parameter circles have positive orientation. We write
$M_\Phi=(X\times[0,1])/((z,1)\sim(\Phi z,0))$ and orient it by
$\operatorname{or}(X)\wedge dt$. Since $\dim X=6$, this equals
$dt\wedge\operatorname{or}(X)$.

The positive degree-six circle pullback induces the endomorphism
\[
 \mu_6:\mathbb Z/28\longrightarrow\mathbb Z/28,\qquad
 \mu_6(a)=6a .
\]
Its kernel is \(\{0,14\}\), its image is the set of even residues,
and its fibres are
\[
 \mu_6^{-1}(2r)=\{5r,5r+14\}\pmod{28},\qquad
 \mu_6^{-1}(2r+1)=\varnothing .
\]
In particular, the pullback by $w=r^6$ has return $\Phi^6$, and
the two preimages of its class differ by $14$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The real-coordinate quotient
\[
 M_\Phi^{\mathbb R}
       =(X\times\mathbb R)/((x,t+1)\sim(\Phi(x),t))
\]
is identified with the interval quotient in the statement by
\[
 \mathcal I_\Phi:M_\Phi^{\mathbb R}\longrightarrow M_\Phi,
 \qquad [x,n+s]\longmapsto[\Phi^n x,s],
 \qquad n\in\mathbb Z,\quad 0\leq s\leq1.
\]
At an endpoint, $[\Phi^n x,1]=[\Phi^{n+1}x,0]$, so the
two possible decompositions agree. The real forward seam also
has the same image on its two representatives. The inverse is
the inclusion $[x,s]\mapsto[x,s]_{\mathbb R}$; the real seam
gives $[\Phi^n x,s]_{\mathbb R}=[x,n+s]_{\mathbb R}$, proving
both composition identities. These maps are smooth in the
quotient collars. Locally $dt=ds$, and $\Phi$ preserves the
fibre orientation by \cref{fam:src:E.2.2}, so the displayed
identification preserves the positive product orientation.
Use this identification, and its counterpart for $\Phi^6$, in
the following real-coordinate cover map. The map
\[
 M_{\Phi^6}\longrightarrow M_\Phi,\qquad [x,t]\longmapsto[x,6t]
\]
is well defined: its two source representatives map to
\([x,6t+6]=[\Phi^6(x),6t]\). It is the pullback by the
positive degree-six map of the oriented base circle.
The return is therefore \(\Phi^6\), and the induced
homomorphism of \(\Theta_7\) is \(\mu_6\).
\item The equation \(6a=0\pmod{28}\) has precisely
the solutions \(a=0,14\). The image has fourteen
elements and every image is even, so it equals the
fourteen even residues.
\item For the even target \(2r\), the equality
\(6a=2r\pmod{28}\) is equivalent to
\(3a=r\pmod{14}\). Since \(3\cdot5=1\pmod{14}\),
the two lifts are \(5r\) and \(5r+14\pmod{28}\).
This constructs every listed fibre directly from the
covering homomorphism.
\end{enumerate}
\end{proof}

\begin{proposition}[The antiholomorphic return relation]\hypertarget{tag-0328}{}\label{push:src:C.4.2}
\StatementRecord{push:src:C.4.2}{proved}{0328}{the definitions and constructions stated in the proof}

The antiholomorphic identification in \SeriesRef{fam:src:B.4.1} and \SeriesRef{fam:src:B.4.2} and \SeriesRef{fam:src:C.4.1} covers
$w\mapsto-\bar w$. At a fixed base point on the imaginary
$w$-axis it identifies the positive-loop monodromy with the
inverse-loop monodromy by an orientation-reversing fibre map.
Its action on $\Theta_7$ is negation, so the resulting equation is
the tautology $-[\Phi]=-[\Phi]$, not $2[\Phi]=0$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item From $c'=1-\bar c$ we obtain
$e^{-\pi ic'}=-\overline{e^{-\pi ic}}$.
Complex conjugation reverses the parameter circle. An
antiholomorphic map in complex dimension three reverses the real
orientation because its determinant has sign $(-1)^3$.
Conjugating a sphere clutching map by a reflection changes the
orientation of its glued homotopy sphere, hence negates its
$\Theta_7$ class. Equivalently the Eells--Kuiper invariant changes
sign. Applying this to the inverse loop proves the assertion.
The antiholomorphic symmetry therefore supplies no order-two restriction.

\end{enumerate}
\end{proof}

\begin{proposition}[Twist independence for the sphere families]\hypertarget{tag-0327}{}\label{push:src:C.4.1}
\StatementRecord{push:src:C.4.1}{proved}{0327}{\SeriesRef{push:src:E.1.3}, \SeriesRef{fam:src:B.2.1}, \SeriesRef{fam:src:B.4.1}}

For the fixed multiplicities $(3,4)$ and all admissible data in \SeriesRef{fam:src:B.2.1} and \SeriesRef{fam:src:B.2.2} and \SeriesRef{fam:src:B.2.3} and \SeriesRef{fam:src:B.3.1}
with $|p|=1$, the monodromy class of the positive $w$-circle is the
same class in $\Theta_7$, with the complex orientation on each fibre.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The sufficiency maps of \SeriesRef{push:src:E.1.3} depend holomorphically on a
small $c$-disc: the lattice defects and toric integral exponents are
constant, the periods and unit factors are holomorphic, and the
translation correction is solved in the fixed sheaf $V$ with
$H^1(B,V)=0$. These are the parameter-dependent maps of \SeriesRef{push:src:E.1.3}. For the second twist
coefficient $s_2$, the parameter identification is
$W=e^{-\pi i(c+s_2)}=(-1)^{s_2}w$.
The rotation of the punctured disc preserves its positive
fundamental-group generator. Local family identifications differ
by elements of $\Aut(X)=\C^*$, a connected group, so their
transition changes are smoothly isotopic to the identity. Following
these identifications around the circle conjugates the monodromy
in the oriented mapping-class group. Since $\Theta_7$ is abelian,
the resulting class is unchanged. If the lattice sign in \SeriesRef{fam:src:B.2.1} and \SeriesRef{fam:src:B.2.2} and \SeriesRef{fam:src:B.2.3} and \SeriesRef{fam:src:B.3.1} is
$-1$, the comparison map is nevertheless holomorphic and preserves
the complex orientation.

\end{enumerate}
\end{proof}

\subsection{Equivariant lifts and characteristic caps}

\begin{proposition}[Invariant circle gauges]\hypertarget{tag-031R}{}\label{push:src:C.3.2}
\StatementRecord{push:src:C.3.2}{proved}{031R}{the definitions and constructions stated in the proof}

Let a smooth circle act on a simply connected smooth manifold $Z$.
If $g:Z\to S^1$ is smooth and invariant under the circle, then
$z\mapsto g(z)\cdot z$ is smoothly isotopic to the identity.
The primitive coordinate $\theta$ detecting $\gamma$ on a regular
fibre of $X_c$ has no continuous extension to $X_c$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Since $Z$ is simply connected, $g$ lifts to a smooth real function
$a$ with $g=e^{2\pi ia}$. Invariance implies
$a(\lambda z)-a(z)\in\Z$. This difference is continuous in the
connected circle and is zero at its identity, so it is zero
everywhere. The maps $z\mapsto e^{2\pi ita(z)}\cdot z$ are
diffeomorphisms with inverses obtained by replacing $t$ by $-t$.
They give the isotopy. In the present application a loop representing
$\widehat\gamma$ in a regular torus fibre has degree one under
$\theta$. If $\theta$ extended to the simply connected $S^6$,
that degree would be zero. This proves the nonextension assertion.

\end{enumerate}
\end{proof}

\begin{proposition}[Equivariant lifts of orbit maps]\hypertarget{tag-0323}{}\label{push:src:C.3.6}
\StatementRecord{push:src:C.3.6}{proved}{0323}{the definitions and constructions stated in the proof}

Let \(X=X_c\) carry the positive semifree $\delta$ circle action,
with fixed surface \(F\cong S^2\). If two smooth equivariant
diffeomorphisms of \(X\) induce the same map of its orbit space,
they are smoothly isotopic. More generally, a smooth isotopy of
orbit maps which is supported in a compact subset of the free
orbit stratum lifts to an equivariant isotopy. Thus, whenever the
annular orbit twist has been constructed with a smooth equivariant
lift, its class in \(\Theta_7\) is independent of that lift.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Put $h=h_2^{-1}h_1$ for the two equivariant lifts. The orbit-preserving theorem of Haefliger--Salem gives a smooth invariant map $g:X\to S^1$ with $h(x)=g(x)\cdot x$; see \citet[Theorem~3.1, original statement reproduced on PDF p.~6]{HaefligerSalem1991D,KarshonOrbitSlidesD} and the corrected torus formulation on PDF p.~2 of the latter source. Its equivariance hypothesis is satisfied by $h$. The original non-equivariant auxiliary Lemma~3.2 requires the correction recorded there: on $\mathbb C\setminus\{0\}$, complex conjugation has quotient $\bar z/z=e^{-2i\arg z}$, whose two limits along arguments $0$ and $\pi/2$ are $1$ and $-1$. This auxiliary counterexample and its correction are credited to that source.
\item Apply \cref{push:src:C.3.2} to this invariant gauge. Its
isotopy $h_s$ joins identity to $h_2^{-1}h_1$, so $h_2h_s$
joins the two specified lifts equivariantly.
\item On the free stratum the quotient is a principal circle bundle. Choose a connection and horizontally lift the compactly supported time-dependent vector field of the given orbit isotopy. Its invariant flow exists for the full compact time interval and extends by the identity near the fixed set. The two preceding steps compare its endpoint with every other equivariant lift of the same orbit map. This proves the stated independence of the resulting smooth isotopy class.
\end{enumerate}
\end{proof}

\begin{proposition}[The integral characteristic homomorphism]\hypertarget{tag-031Y}{}\label{push:src:C.3.26}
\StatementRecord{push:src:C.3.26}{proved}{031Y}{\SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.20}; \citet[Theorems A and 6]{Smale1959E}; \citet[Theorem (2.12), pp.~556--557, and \S5, pp.~568--571]{AtiyahSinger1968IIIE}}

Write the linear semifree sphere as
\[
 S^6_{\rm lin}=\{(y,v)\in\R^3\oplus\mathbb H:
                         |y|^2+|v|^2=1\},
 \qquad (y,v)\cdot e^{i\theta}=(y,ve^{i\theta}).
\]
Its fixed set is $S^2=\{v=0\}$. On the complement of a small
fixed tube, the Hopf map and the rescaled $y$ coordinate give
the orbit exterior $P=S^2\times D^3$. Orient its meridian so that
the coefficient line
\[
 (p e^{2\pi i t},z)\sim(p,e^{2\pi i t}z),\qquad p\longmapsto[p,1],
\]
has Chern number $+1$. Put $N=S^2\times D^4$ and
$Y=\partial N=DP=S^2\times S^3$, with the two halves of $DP$
given their boundary collars.

Let $\varphi:P\to P$ be the orbit map of an equivariant
diffeomorphism equal to the identity on the fixed tube. Extend
it by identity to $\widetilde\varphi:Y\to Y$ and use the given
principal lift on the first half and identity on the second.
Glue $N_+$ to $-N_-$ by $\widetilde\varphi$ and glue their meridian
lines by this lift. Denote the resulting oriented cap and line by
$M_\varphi$ and $L_x$, and put $x=c_1(L_x)$. Define
\[
 \lambda(\varphi)=\frac{1}{24}
      \langle p_1(M_\varphi)x-4x^3,[M_\varphi]\rangle.
\]
This integer is additive under composition. It is unchanged by
the equivariant isotopies and fixed-tube normalizations of the
upstairs diffeomorphism, and therefore defines an integer on its
equivariant mapping class. The two characteristic pairings are
additive on tube-relative representatives, and the stated linear
combination is independent of the normal framing.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Put $N=S^2\times D^4$ and $Y=\partial N=S^2\times S^3$.
The cap identifies $y\in\partial N_+$ with
$\widetilde\varphi(y)\in\partial N_-$ and reverses the orientation
of the second piece. Its line uses the upstairs lift on the
outer $P$ and the identity on the inner $P$. Retain the positive
coefficient convention
\[
 (p e^{2\pi i t},z)\sim(p,e^{2\pi i t}z),\qquad p\longmapsto[p,1],
\]
and the meridian orientation specified in the statement.
The lift preserves its class. The Mayer--Vietoris restriction map is
$(a,b)\mapsto a-b$ from $H^2(N)\oplus H^2(N)$ to $H^2(Y)$.
Its kernel is generated by $(1,1)$ and it is surjective, so
$H^2(M_\varphi;\Z)=\Z x$ and $H^3(M_\varphi;\Z)=0$.
The next part identifies $H^4(M_\varphi;\Z)$ with
$H^3(Y;\Z)=\Z$. Van Kampen gives $\pi_1(M_\varphi)=0$.
These are integral calculations: the basis with columns $(1,1)$
and $(1,0)$ has determinant $-1$ and changes the restriction
matrix to $(0,1)$.

Here is the spin gluing explicitly. For $a\in S^2\subset\R^3$,
$v\in T_aS^2$ and $(r,z)\in\R\oplus\R^3$, a frame of $TN$ is
\[
 (v,r,z)\longmapsto(v+ra,z),\qquad
 (b,c)\longmapsto(b-\langle a,b\rangle a,\langle a,b\rangle,c)
\]
in the two directions. Orient the first $\R^3$ by the fixed
meridian and its radial normal. On $-N$ reverse the first frame
vector, using $\operatorname{diag}(-1,1,1,1,1,1)$.
The derivative clutch, including reflection of the collar
normal, is then a map $C:Y\to GL^+(6,\R)$.
Its polar path $C(C^tC)^{-s/2}$ ends in $SO(6)$; the inverse
positive factor is $(C^tC)^{s/2}$. Since $Y$ is simply connected,
path lifting from a chosen point lifts this transition to
$\operatorname{Spin}(6)$. Gluing the two framed spin bundles by
that lift constructs a spin structure on the cap. It is unique
because $H^1(M_\varphi;\Z/2)=0$.

Choose a metric and a unitary connection on the line.
The twisted Dirac symbol is $i c(\xi)\otimes1$, with inverse
$i c(\xi)/|\xi|^2$ in the opposite half-spin direction, since
$c(\xi)^2=-|\xi|^2$. The Fourier factor $i$ is related to the
Clifford-symbol convention by the nonzero scalar path
$e^{\pi i s/2}$; multiplying an operator by $i$ identifies its
kernel and cokernel by constant scalar maps.
Keep the positive-half-spin convention of
\citet[Theorem (2.12), pp.~556--557, and \S5, pp.~568--571]{AtiyahSinger1968IIIE}.
Their weights (5.1) and formula preceding (5.3) give
$\operatorname{ind}D^+_{\rm AS}=(-1)^l\langle\widehat A,[M]\rangle$
in dimension $2l$. Tensoring the symbol by $L_x$
multiplies its Chern character by $e^x$, so in dimension six
\[
 \operatorname{ind}(D^+_{\rm AS}\otimes L_x)
 =-\langle\widehat A(TM_\varphi)e^x,[M_\varphi]\rangle
 =\frac1{24}\langle p_1x-4x^3,[M_\varphi]\rangle.
\]
Indeed $z/(e^{z/2}-e^{-z/2})=1-z^2/24+O(z^4)$ and the
sum of the tangent roots' squares is $p_1$.
Set $D=(D^+_{\rm AS})^*$ before twisting. For the chosen
unitary line connection,
\[
 D\otimes L_x=(D^+_{\rm AS}\otimes L_x)^*.
\]
$\ker(D\otimes L_x)$ is the cokernel of the displayed
operator, and conversely: the map sends a kernel vector to its
cokernel class, and its inverse is the $L^2$ orthogonal projection.
Thus the convention
\[
 \operatorname{ind}(D\otimes L_x)
 =\langle x^3/6-p_1x/24,[M_\varphi]\rangle
 =-\lambda(\varphi)
\]
is related by this adjoint, and both formulas prove the
required integrality.

\item Extend each boundary-relative orbit map by identity to the
second half of $Y=DP$. The principal lift is the given upstairs
map on the first half and identity on the second; the collars
agree. The lift of $\varphi\circ\psi$ is the composition
$\Phi\circ\Psi$ in that order, with inverse
$\Psi^{-1}\circ\Phi^{-1}$.
Write
\[
 T_\varphi=(Y\times[0,1])/((y,1)\sim(\widetilde\varphi(y),0))
\]
with its line clutch and the fibre-first orientation
$\operatorname{or}(Y)\wedge dt$.
For each $y\in Y$, define $\upsilon(y)$ by
$\Phi'_y=\upsilon(y)\Phi_y$ on the fibre over $y$.
Then $\upsilon=e^{2\pi i \zeta}$ for a smooth real function on $Y$, since
$H^1(Y;\Z)=0$. Choose a smooth $\chi$ equal to zero and one on
the two end collars. Multiplication by $e^{2\pi i\chi(t)\zeta(y)}$
on the cylinder is a line isomorphism from the
$\Phi'$ mapping-torus line to the $\Phi$ line: its seam equation is
$e^{2\pi i \zeta(y)}\Phi=\Phi'$. Its inverse uses the opposite phase.
These maps identify the two mapping-torus lines.

\item Cut an oriented pair of pants along two arcs to a disc.
Trivialize the $Y$ bundle and its line there, and identify the
banks by $\Psi$ and $\Phi$, choosing the outgoing traversal to
cross the $\Psi$ bank first. Its point map is
$y\mapsto\widetilde\varphi(\widetilde\psi(y))$ and its line map is
$v\mapsto\Phi(\Psi(v))$; the inverse bank maps are the inverses. The two incoming boundaries have the prescribed
$\psi$ and $\varphi$ monodromies in these trivializations.
Orient the seven-manifold by minus the vertical $Y$ orientation
followed by the oriented base. Since $\dim Y=5$, extracting the
outward base normal gives the fibre-first boundary orientations
\[
 T_{\varphi\circ\psi}\ \sqcup\ (-T_\varphi)\ \sqcup\ (-T_\psi).
\]
The line is glued by the same bank maps. On each boundary the
stable tangent map is $(v,a)\mapsto v+a n$, where $n$ is the
outward unit normal; its inverse is tangential projection and
the scalar normal component. Both $x^3$ and $p_1x$ are therefore
additive on these mapping tori by the fundamental-boundary
identity, or Stokes applied to closed characteristic forms.

\item Form the $Y$-bundle over an oriented annulus with monodromy
$\widetilde\varphi$ and its line with the prescribed lift.
Divide the outer boundary into four successive arcs. Attach
$N_A\times[0,1]$ and
$N_B\times[0,1]$ over opposite outer arcs, reversing the second
interval parameter. Trivialize so that transport over one
remaining arc is identity and over the other is
$\widetilde\varphi$. The inner boundary is $T_\varphi$; the
remaining end faces and cylinders are the identity cap and
$M_\varphi$ with opposite signs. On each $N$ face the cap map is
identity, and on a joining cylinder it is its arc trivialization,
with $\widetilde\varphi$ at the designated end. The inverse uses
$\widetilde\varphi^{-1}$. An increasing collar-coordinate map,
obtained by integrating a positive density of the prescribed
total length, absorbs each joining cylinder; its inverse is the
inverse increasing function. This also specifies the maps after
rounding product corners.
The annular line uses the lift, and the attached lines are
pulled back from $N$ with those same attaching maps. The outward
normal stable maps are the ones above. Consequently there is a
single sign $\epsilon_{\rm cap}$, independent of the map, for
both characteristic pairings.

The identity cap is $S^2\times S^4$ by the two maps
\[
 z\longmapsto
 \bigl(\sin(\pi|z|/2)z/|z|,\ \pm\cos(\pi|z|/2)\bigr).
\]
Their inverse on a hemisphere $(w,h)$ is
$(2/\pi)\arccos(|h|)w/|w|$, with value zero at the pole.
There the factor is $(2/\pi)\arcsin(|w|)/|w|$, so the extension
is smooth; $|h|$ is the equatorial collar coordinate.
The two radial stable tangent maps make its Pontryagin classes
zero, and its line is pulled back from $S^2$, so $x^3=0$.
The identity mapping torus is $S^2\times S^3\times S^1$ by
$[y,t]\mapsto(y,e^{2\pi i t})$, with inverse given by the parameter
modulo one. Its line is also pulled back from $S^2$ and its
tangent bundle is stably trivial (use the radial frame on $S^2$
and $(vi,vj,vk)$ on the unit quaternions $S^3$).
Thus it has the same two zero pairings.
Writing
\[
 I(Z,L)=\frac1{24}\langle p_1(TZ)c_1(L)-4c_1(L)^3,[Z]\rangle,
\]
the annular comparison is
$\lambda(\varphi)=\epsilon_{\rm cap}I(T_\varphi,L_\varphi)$.
The same sign for all three pair-of-pants boundaries proves
composition additivity, for each pairing and for their combination.

A relative smooth isotopy also gives a cap map.
Its boundary velocity is
$W_s=(\partial_s\widetilde\varphi_s)\widetilde\varphi_s^{-1}$.
Extend it to the negative $N$ collar with zero normal component
and a cutoff equal to one at the boundary, and take its flow
$H_s$. Its boundary value is
$\widetilde\varphi_s\widetilde\varphi_0^{-1}$; its inverse is the
backward flow. Extend the principal velocity
$(\partial_s\Phi_s)\Phi_s^{-1}$ in the product line collar with
the same cutoff. Its circle-invariant flow lifts $H_s$ and has
boundary value $\Phi_s\Phi_0^{-1}$.
Identity on $N_+$ and $H_1$ on $N_-$ therefore give an oriented,
line-preserving cap diffeomorphism, since
$H_1\widetilde\varphi_0=\widetilde\varphi_1$ at the seam.
Its differential and line map preserve the two characteristic
pairings.

\item Here are the fixed-tube normalization maps. In the scalar
model the normal bundle is $S^2\times\C^2$.
The normal derivative commutes with multiplication by $i$, hence
is complex linear with positive real determinant $|\det_\C A|^2$.
The mixed derivative blocks vanish by preservation of the fixed
set and by averaging the circle representation. The starting map is
identity on a tube and therefore preserves the orientation of the
connected sphere. Every map isotopic to it has the same orientation
sign. Dividing its positive tangent determinant by the positive
normal determinant shows that the fixed-sphere
map $h:S^2\to S^2$ is consequently orientation preserving.
For this one $h$, \citet[Theorem 6, pp.~625--626]{Smale1959E}
gives $H_\tau(h)$, smooth in $(\tau,p)$, from $h$ to a rotation
$R=\exp K$: take its unit rotation axis $u$ and angle $\theta$,
put $K(\xi)=\theta u\times\xi$, and take $K=0$ for the identity.
For an end-flat function $\rho$ from zero to one,
\[
 \alpha_t=\exp(-\rho(2t)K)\quad(0\le t\le\tfrac12),\qquad
 \alpha_t=H_{1-\rho(2t-1)}(h)^{-1}\quad(\tfrac12\le t\le1)
\]
is a smooth path from identity to $h^{-1}$. The two formulas
agree at $R^{-1}$; their inverses are the opposite rotation and
the indicated $H$ value. Extend its velocity on $S^2$ constantly
in the normal coordinate, multiply by an invariant radial
cutoff, and flow. Near the fixed sphere this is
$(p,v)\mapsto(\alpha_t(p),v)$, with inverse the backward flow.
Composing with its endpoint makes the fixed-sphere map identity.

Now $A:S^2\to GL(2,\C)$ has polar factors
$B=(A^*A)^{1/2}$ and $U=AB^{-1}$. The path
$U((1-s)B+sI)$ has inverse $((1-s)B+sI)^{-1}U^{-1}$.
Lift $\det U$ to a real $\kappa$ and put
$V=e^{-i\kappa/2}U\in SU(2)=S^3$; the lift exists by path
lifting on the simply connected $S^2$.
The first column $(a,b)$ of $V$ has second column
$(-\bar b,\bar a)$, specifying the displayed $S^3$ map.
Its image misses some $q_0\ne1$, by Sard's theorem.
Stereographic projection and inverse are
\[
 \sigma(q)=\frac{q-(q\cdot q_0)q_0}{1-q\cdot q_0},\qquad
 \sigma^{-1}(y)=\frac{(|y|^2-1)q_0+2y}{1+|y|^2}.
\]
Then $V_s=\sigma^{-1}((1-s)\sigma(V)+s\sigma(1))$ and
$U_s=e^{i(1-s)\kappa/2}V_s$ contract $U$ to identity through
unitary matrices, with inverse $U_s^*$. Concatenate this with
the polar path to obtain $A_s:A\leadsto I$.
For $\Lambda_s=A_sA^{-1}$, the cutoff vertical field
$(\partial_s\Lambda_s)\Lambda_s^{-1}v$ has an equivariant ambient flow equal
to $\Lambda_s$ on a common small tube. Compactness bounds $\Lambda_s$ and
its inverse, ensuring that vectors of sufficiently small radius
remain where the cutoff is one. The endpoint cancels the normal
derivative, and backward flow is its inverse.

For the remaining germ $f=(f_B,f_N)$, use
\[
 f_s=D_{1/s}fD_s
   =\bigl(f_B(p,sv),s^{-1}f_N(p,sv)\bigr),\qquad
 D_s(p,v)=(p,sv).
\]
Its inverse is $D_{1/s}f^{-1}D_s$. Both extend smoothly to
identity at $s=0$, because
\[
 s^{-1}f_N(p,sv)=\int_0^1D_vf_N(p,tsv)v\,dt
\]
and the normal derivative is identity. Compactness gives a
common small domain for the maps and inverses. The germ path
$f_{1-t}f^{-1}$ runs from identity to $f^{-1}$; extend its
invariant velocity by a cutoff and flow. Its endpoint cancels
the whole germ on a smaller fixed tube.
A change of its radius is the radial map
$(p,v)\mapsto(p,\beta(|v|)v/|v|)$, for a strictly increasing $\beta$
linear near zero and identity outside a larger tube; its inverse
uses $\beta^{-1}$. The interpolation $(1-s)\varrho+s \beta(\varrho)$ is increasing.
Conjugation through this isotopy places the identity on the
chosen tube.

\item We construct the external-parameter and filling comparisons.
For a smooth equivariant isotopy $F_t$ between tube-relative
endpoints, extend the boundary velocity
$(\partial_tF_t)F_t^{-1}$ to an invariant radial collar of the
negative linear $D^7$, multiply by a cutoff, and flow to $G_t$.
Identity on the positive disc and $G_t$ on the negative disc
satisfy $G_tF_0=F_t$ at the seam. This is an equivariant
oriented diffeomorphism of the clutched seven-manifolds, with
inverse given on the negative disc by backward flow.
Transport a tube chart $T_0$ as $G_tT_0$. In these two charts
the equivariant map is identity on the scalar normal coordinate,
so its quotient is identity in the transported Hopf coordinate
$(2a\bar b,|a|^2-|b|^2)$. This supplies the compatible tube
structure used in the comparison. On the free complement a
principal map has coordinates $(b,z)\mapsto(g(b),a(b)z)$;
$G_t^{-1}$ supplies the smooth inverse and the line map.

There is also a fixed-$S^3$ base parametrization to extend over
the surgery filling. Make $F_t$ constant on end collars, so its
fixed-sphere restriction $k_t$ is a loop based at identity.
Smale's strong deformation retract gives a continuous
$C^\infty$ square from this loop to a rotation loop, with the
two other sides identity. Here is the needed relative smoothing.
Smooth the rotation matrices by parameter convolution and then
apply $\Omega\mapsto \Omega(\Omega^t\Omega)^{-1/2}$. Sufficiently close matrices
have positive determinant; this yields a smooth rotation loop
$R_t$ with its identity end collars. Projection of the straight
matrix interpolation joins the original rotation loop to this
one, relative to those collars. Attach that interpolation as a
collar of the square. Reparametrize the square to be constant
in its normal parameter on each boundary collar. Its prescribed
boundary maps are now smooth. Regard the maps as $\R^3$-valued,
extend constantly outside the square, convolve in both parameters,
and combine the convolution $\Upsilon$ with the original $\Xi$ by
$\eta \Xi+(1-\eta)\Upsilon$, where $\eta=1$ near the boundary and its
support is contained in the collar on which $\Xi$ is smooth.
Apply $v\mapsto v/|v|$. This is jointly smooth, agrees exactly
with all prescribed boundary maps, and is uniformly $C^1$ close
in the sphere coordinate. The normalized straight interpolation
is equally close. Derivative invertibility is $C^1$ open,
uniformly on this compact family. Each map is therefore a local
orientation-preserving diffeomorphism of degree one, hence a
one-sheeted covering and a diffeomorphism. Its inverse is jointly
smooth by the implicit function theorem and uniqueness.
We obtain a smooth square $k_{s,t}$ with edges $k_t$, $R_t$,
and the two identity paths.

Flow the boundary velocity
$(\partial_t k_{s,t})k_{s,t}^{-1}$ on the fixed $D^3$ with the
same radial cutoff used for $G_t$. Denote that flow by $G_{s,t}$.
At $s=0$ it is exactly $G_t$ restricted to the fixed disc;
$g_s=G_{s,1}$ fixes a common boundary collar. At the rotation
edge, $\mathcal R_t(z)=R_tz$ on the whole disc, and
$\mathcal R_t^{-1}G_{1,t}$ is a relative-boundary path from identity to
$g_1$. Follow it by $g_s$ from $s=1$ to $s=0$, using end-flat
parameters. This is a relative-boundary isotopy to $g_0$.
Extend it by identity over the positive fixed $D^3$. It gives
an isotopy $b_t$ of the fixed $S^3$ from identity to the endpoint map $b=\mathrm{id}\cup g_0$.
Extending its velocity over a collar of the standard $D^4$
filling and flowing gives a diffeomorphism $W$ with boundary
value $b$. The inverse is the backward flow.
The surgery-piece map
\[
 (a,z)\longmapsto(a,W(z)),\qquad
 (a,z)\longmapsto(a,W^{-1}(z))
\]
in the two directions, with identity on the Hopf coefficient,
compares the standard fillings and their meridian lines.

The same interval-convolution and radial projection on the
linear $S^6\subset\R^7$ smooth a continuous $C^\infty$ path
relative to its end collars. Convolution commutes with the
linear circle action, so it preserves equivariance; the same
$C^1$ openness, degree and inverse argument applies.
This also treats the path-component meaning of mapping class.
After the displayed filling map identifies the fixed bases,
the remaining compatible oriented normal framings differ by
$r:S^3\to SO(3)$. The fixed-disc Hopf coordinate frames glue by
identity for a tube-relative endpoint and explicitly trivialize
that normal three-plane bundle. Higher-order tube differences
and positive polar factors are handled by the rescaling and
cutoff flows in the preceding item.

\item We compare these remaining framings by tangent and
line maps. Their surgery-face change, in the direction
$\tau_1^{-1}\tau_0$, is
\[
 J_r(a,z)=(r(z)a,z),\qquad J_r^{-1}(a,z)=(r(z)^{-1}a,z).
\]
Clutch the two trivial oriented $\R^3$ bundles over $D^4$ by $r$
to form $\eta_r\to S^4$. Orient a fibre by the outward radial
vector followed by the fixed oriented $S^2$ tangent plane.
The map
\[
 Z_r=N_+\cup_{J_r}(-N_-)\longrightarrow S(\eta_r)
\]
is identity on $(a,z)$ in each disc chart, with the same inverse;
its transition is exactly $J_r$.
Lift $r$ by path lifting to $Q:S^3\to SU(2)$.
Write the scalar normal quaternion as $v=a+jb$; the physical
positive circle is right multiplication by $e^{i\theta}$.
The Hopf map is $v i v^{-1}$. The real isometry
$i\mapsto(0,1)$, $j\mapsto(i,0)$, $k\mapsto(-1,0)$ identifies
it with $(2a\bar b,|a|^2-|b|^2)$.
Choose the lift $Q$ so that its conjugation covers $r$ in these
coordinates. Then
\[
 (v,z)\longmapsto(Q(z)v,z),\qquad
 (v,z)\longmapsto(Q(z)^{-1}v,z)
\]
are inverse principal maps covering $J_r$ and commuting with
the positive right circle. They give the meridian line
clutch with fibre Chern generator $x$.
Any discrepancy of the tube-induced lift from this lift is
$\omega=e^{2\pi i \nu}$ on $Y$, by $H^1(Y;\Z)=0$.
Multiplication on the second $N$ boundary by
$e^{-2\pi i \nu(J_r^{-1}(y'))}$, extended by a real collar cutoff
into $N$, and identity on the first $N$, identify the two line
clutches. The inverse multiplies by the opposite phase.

For completeness the common-exterior bordism has a specified
orientation. Write $M_i=O\cup_{\tau_i}N_i$, with
$\partial O=-Y$ and $\partial N_i=Y$.
Use $Y\times D^2$ with the vertical-first orientation and six
boundary arcs. Attach $O\times I$, $N_1\times I$ and $N_0\times I$
in that cyclic order over alternate arcs. Reverse the interval
on $O$ and keep it positive on the other two pieces; these are
orientation-reversing boundary attachments.
The end faces assemble as $O_1\cup(N_0)_1=M_0$,
$O_0\cup(N_1)_0=-M_1$, and
$(N_0)_0\cup(N_1)_1=-Z_r$. The last joining cylinder has
transition $\tau_1^{-1}\tau_0=J_r$, with inverse $J_r^{-1}$.
Absorb the joining cylinders by the increasing collar maps
already specified. The resulting oriented boundary is
\[
 M_0\ \sqcup\ (-M_1)\ \sqcup\ (-Z_r).
\]
The line on the central piece is pulled back from $Y$ and those
on the attached pieces are their given lines times $I$.
The attaching maps are the $\tau_i$ lifts and their
composition; on $Z_r$ the displayed real-log map identifies it
with the $Q$ clutch. The tangent maps again use the outward
normal. Hence the same bordism gives
\[
 I(M_0,L_0)-I(M_1,L_1)=I(Z_r,L_x).
\]

\item Let $E=T_{\mathrm{vert}}Z_r$ and $\pi:Z_r\to S^4$.
A connection gives the splitting
$TZ_r=E\oplus\pi^*TS^4$ by $(v,w)\mapsto v+\operatorname{hor}(w)$,
with inverse vertical projection and $d\pi$.
The radial stable map is
\[
 E\oplus\R\longrightarrow\pi^*\eta_r,\quad(v,t)\longmapsto v+ta,
 \qquad b\longmapsto(b-\langle a,b\rangle a,\langle a,b\rangle).
\]
It agrees in the two charts because $r$ is orthogonal.
Thus $TZ_r\oplus\R\simeq\pi^*(TS^4\oplus\eta_r)$ by these
maps. The radial map on $S^4$ trivializes $TS^4\oplus\R$, so
$p_1(TZ_r)=\pi^*p_1(\eta_r)$.
The integral restriction $H^2(Z_r;\Z)\to H^2(S^2;\Z)$ is an
isomorphism by the diagonal-kernel Mayer--Vietoris calculation.
With the fixed positive fibre generator, $e(E)=2x$.
For an oriented plane, metric rotation through $+\pi/2$
identifies its transitions with those of a complex line; its
Euler class is the first Chern class. The complexification is
that line plus its dual, so $c_2=-e(E)^2$ and
$p_1(E)=-c_2=e(E)^2$. Consequently, integrally,
\[
 4x^2=\pi^*p_1(\eta_r)=p_1(TZ_r),\qquad
 p_1(TZ_r)x-4x^3=0.
\]
It follows that $I(Z_r,L_x)=0$ for every smooth $r$.
This proves framing and tube independence for every smooth $r$.
The external-isotopy and filling comparisons above then
prove equivariant-isotopy invariance between tube-relative
endpoints. Any two normalizations of the same map are joined
by concatenating their equivariant isotopies, with
end-flat parameters, so their values agree.
For two general maps, the pointwise product of their
normalizing isotopies has inverse given by the two inverse
maps in reverse order. Their normalized representatives can
use a common fixed tube by the displayed radius changes.
Composition additivity for those representatives therefore
induces the asserted integer on the equivariant mapping class.
The line and tangent maps on these bordisms preserve the stated
characteristic combination.
\end{enumerate}
\end{proof}

\subsection{The cusp orbit and its integral marking}

\begin{proposition}[The central cusp orbit fibre]\hypertarget{tag-0324}{}\label{push:src:C.3.7}
\StatementRecord{push:src:C.3.7}{proved}{0324}{the definitions and constructions stated in the proof}

Let \(H=W/\rho\), and let \(F\cong S^2\) be the fixed double
curve. Then
\[
 \pi_1(H)=\mathbb Z^2,\qquad
 H_i(H;\mathbb Z)=
 \begin{cases}
 \mathbb Z&i=0,3,\\
 \mathbb Z^2&i=1,2,\\
 0&i>3.
 \end{cases}
\]
The class of \(F\) is nonzero and primitive in \(H_2(H;\mathbb Z)\).
In particular \(F\) does not bound a three-chain in the central
orbit fibre. 
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Number the six toric boundary curves of the normalization
\(\widetilde W=\mathrm{dP}_6\) cyclically as
\(D_1,\ldots,D_6\), with \(D_3,D_6\) the fixed pair, and put
\(p_i=D_i\cap D_{i+1}\), with indices modulo six. Opposite sides
are identified by the marked toric gluing maps of \SeriesRef{fam:src:B.4.1}, \SeriesRef{fam:src:B.4.2} and \SeriesRef{fam:src:C.4.1}.
Their endpoint rule is
\[
 p_{i-1}\longmapsto p_{i+3},\qquad
 p_i\longmapsto p_{i+2}\quad(D_i\longrightarrow D_{i+3}).
\]
It follows either from the two triangle classes of the periodic
fan or directly from these six endpoint equations that the vertex
classes are
\(A=\{p_2,p_4,p_6\}\) and \(B=\{p_1,p_3,p_5\}\).
The multiplicative units in the side maps preserve this endpoint
rule. The fixed curve is their resulting sphere, with endpoints
\(A,B\).

\item Put \(Y=\widetilde W/\rho\). This is an oriented compact
three-manifold whose boundary consists of the two fixed spheres.
Here are the local checks, including the two remaining vertices.
At a free orbit the quotient is an oriented three-dimensional
slice. At a fixed divisor the local model is
\(\mathbb C\times\mathbb C\), with the circle rotating only
the first factor, and its quotient is a half-space. The two toric
vertices not on \(D_3\cup D_6\) are isolated fixed points with
weights \((1,-1)\). Conjugating one coordinate gives the scalar
Hopf action on \(\mathbb C^2\), whose quotient is the cone on
\(\mathbb CP^1=S^2\), namely \(\mathbb R^3\). Thus they are
interior points, not additional boundary components.
All other stabilizers are trivial: the determinants of the circle
cocharacter with the four nonfixed edge rays are \(\pm1\).

\item The quotient is simply connected. Indeed local slices give path
lifts of orbit-space paths, and lifts on successive subintervals
can be joined by paths in their connected circle orbits. A lifted
loop closes after adding a path in its final orbit; its projection
is the original loop with a constant segment. Since
\(\widetilde W\) is simply connected, the resulting loop is
null-homotopic, and projecting the null-homotopy proves the claim.
Poincar\'e--Lefschetz duality and the boundary sequence now give
\[
 H_1(Y)=H_3(Y)=0,\qquad H_2(Y)=\mathbb Z.
\]
More explicitly, \(H_3(Y,\partial Y)=\mathbb Z\) maps to
\(H_2(\partial Y)=\mathbb Z^2\) by the sum of the two boundary
fundamental classes, and \(H_2(Y,\partial Y)=H^1(Y)=0\).

\item Let \(\widetilde D\subset Y\) be the quotient of the six
boundary curves, and let \(D\subset H\) be its image. The space
\(\widetilde D\) is two spheres joined by two paths, each
subdivided into two edges. Hence
\[
 H_0(\widetilde D)=\mathbb Z,\quad
 H_1(\widetilde D)=\mathbb Z,\quad
 H_2(\widetilde D)=\mathbb Z^2.
\]
The image \(D\) is the sphere \(F\) together with two arcs
\(E_1,E_2\), each joining \(A\) to \(B\). Consequently
\[
 H_0(D)=\mathbb Z,\quad H_1(D)=\mathbb Z^2,\quad
 H_2(D)=\mathbb Z.
\]
Choose a path \(c\subset F\) from \(A\) to \(B\). The
endpoint rule gives the image of the generator of
\(\pi_1(\widetilde D)\) as
\[
 E_1E_2^{-1}cE_1^{-1}E_2c^{-1}.
\]
Writing \(a=E_1c^{-1}\), \(b=E_2c^{-1}\), this is
\(ab^{-1}a^{-1}b\). In particular the induced map on first
homology is zero.

\item We also fix the second-homology sign. Near a fixed divisor use a
complex normal coordinate \(re^{i\theta}\) and a complex tangent
coordinate. Orient the quotient by putting the positive circle
direction first in the orientation of the surface. At circle
weight \(+1\) the quotient boundary orientation is the complex
curve orientation; at weight \(-1\) it is its negative. The
two normal weights are opposite. Thus, although their boundary
orientations sum to zero in \(H_2(Y)\), the two fixed curves
with their complex orientations represent the same generator
of \(H_2(Y)\). Their maps to \(F\) are holomorphic of degree
one. Therefore the Mayer--Vietoris map
\[
 H_2(\widetilde D)\longrightarrow H_2(Y)\oplus H_2(D)
\]
has matrix
\[
 \begin{pmatrix}1&1\\-1&-1\end{pmatrix}.
\]
It has a primitive rank-one image, rank-one kernel and torsion-free
rank-one cokernel.

\item The normalization conductor is a topological pushout, and taking
a compact group quotient commutes with that pushout. The inclusion
\(\widetilde D\hookrightarrow Y\) is a cofibration: the finite
toric orbit-stratum decomposition can be triangulated with its
boundary spheres and edge arcs as a subcomplex. Thus this pushout
is a homotopy pushout and its Mayer--Vietoris and van Kampen
sequences apply. Van Kampen gives
\[
 \pi_1(H)=\langle a,b\mid ab^{-1}a^{-1}b=1\rangle
            =\mathbb Z^2.
\]
The preceding homology maps give
\[
 H_3(H)=\mathbb Z,\qquad
 0\longrightarrow\mathbb Z\longrightarrow H_2(H)
      \longrightarrow\mathbb Z\longrightarrow0,
 \qquad H_1(H)=\mathbb Z^2.
\]
The middle sequence splits as a sequence of abelian groups. Its
left generator is the image of \((0,[F])\) in the displayed
second-homology cokernel. It is therefore a primitive nonzero
class in \(H_2(H)\). There are no cells above dimension three.
This proves all assertions, including the nonbounding claim.

\end{enumerate}
\end{proof}

\begin{lemma}[Equivariant retraction of the cusp body]\hypertarget{tag-0325}{}\label{push:src:C.3.8}
\StatementRecord{push:src:C.3.8}{proved}{0325}{\SeriesRef{push:src:C.3.7}}

For a sufficiently small closed cusp disc \(\overline\Delta\),
the compact manifold with boundary
\(V=f^{-1}(\overline\Delta)\) has a \(\rho\)-equivariant strong
deformation retraction onto \(W=f^{-1}(0)\). Consequently
\(V/\rho\) strongly deformation retracts onto \(H=W/\rho\),
and the fixed sphere \(F\) is primitive and nonzero in
\(H_2(V/\rho;\mathbb Z)\). It cannot bound a three-chain,
and hence cannot bound a three-ball, inside this cusp orbit body.
\end{lemma}

\begin{proof}
\begin{enumerate}
\item By \citet[Proposition~7.2, p.~41; final proof on p.~50]{AC26}, the sufficiently small closed cusp body has a torus-equivariant strong deformation retraction $R_s:V\to V$ onto $W$. Restricting the acting torus to the specified scalar circle $\rho$ preserves the equivariance identity $R_s(\rho(\lambda)x)=\rho(\lambda)R_s(x)$.
\item Define $\overline R_s:V/\rho\to V/\rho$ by $\overline R_s([x])=[R_s(x)]$. The displayed identity makes this map well defined. Its continuity follows from the quotient map $V\times[0,1]\to(V/\rho)\times[0,1]$, which is closed since $V$ and the acting circle are compact. The maps start with the identity, end in $H=W/\rho$, and fix $H$ throughout. Thus they form the asserted strong deformation retraction.
\item Inclusion $H\hookrightarrow V/\rho$ consequently induces an integral homology isomorphism. It sends the fixed sphere to the same embedded sphere. By \cref{push:src:C.3.7} its class in $H_2(H;\mathbb Z)$ is primitive and nonzero, and these properties pass through that isomorphism. The boundary of any singular three-chain represents zero in homology. Therefore $F$ cannot be such a boundary in $V/\rho$, including the boundary of an embedded three-ball.
\end{enumerate}
\end{proof}

\begin{lemma}[The primitive circle marking]\hypertarget{tag-0326}{}\label{push:src:C.3.9}
\StatementRecord{push:src:C.3.9}{proved}{0326}{\SeriesRef{push:src:C.3.7}}

Use the conductor generators \(a,b\) of \cref{push:src:C.3.7}, with
\(E_1\) represented by the edge of direction \(e_1-e_2\),
\(E_2\) by the edge of direction \(e_1\), and the closing path
\(c\) on the fixed edge of direction \(e_2\). Under the
natural period marking of the cusp orbit fibre,
\[
 a\longmapsto\widehat u,\qquad
 b\longmapsto\widehat\gamma+\widehat u.
\]
In particular the circle obtained by gluing the two fixed boundary
spheres of the normalization has oriented generator
\(ab^{-1}=-\widehat\gamma\). It is primitive and has no
additional \(\widehat u\) component.
\end{lemma}

\begin{proof}
\begin{enumerate}
\item The cusp period action has fan translation
\(\lambda\mapsto B_0\lambda\), with
\[
 B_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \quad \lambda=(\gamma,u)^t.
\]
This is the period matrix
\(Z=sB_0+C(q)\) of the marked cusp construction. The unit factors \(\exp(2\pi i C(q)\lambda)\)
fix the toric strata and hence do not change their triangle labels.
Take the cyclic fan directions
\[
 (D_1,\ldots,D_6)=
 (e_1-e_2,e_1,e_2,e_2-e_1,-e_1,-e_2).
\]
For \(L_v=(v,v+e_1,v+e_2)\) and
\(U_v=(v+e_1,v+e_2,v+e_1+e_2)\), the vertices of the
normalizing component have the following lifts:
\[
 \begin{array}{c|cccccc}
 &p_1&p_2&p_3&p_4&p_5&p_6\\\hline
 \text{triangle}&U_{-e_2}&L_0&U_{-e_1}&L_{-e_1}
                 &U_{-e_1-e_2}&L_{-e_2}.
 \end{array}
\]
For example \(p_1\) is the triangle
\(\{0,e_1-e_2,e_1\}=U_{-e_2}\); the other entries follow
by the same explicit substitution.

\item Choose \(A=L_0\) and the lift of \(c\) from
\(p_2=L_0\) to \(p_3=U_{-e_1}\).
The edge \(D_1\), oriented from \(A\) to \(B\), goes
from \(L_{-e_2}\) to \(U_{-e_2}\). Translate it by
\(+e_2\) to start at the selected lift \(L_0\).
It ends at \(U_0\), which is the chosen \(B\)-lift
translated by \(+e_1\). Thus \(a=E_1c^{-1}\) has
fan displacement \(+e_1=B_0\widehat u\).
The edge \(D_2\) oriented from \(A\) to \(B\)
starts already at \(L_0\) and ends at \(U_{-e_2}\).
Its displacement relative to the chosen \(B\)-lift is
\(e_1-e_2=B_0(\widehat\gamma+\widehat u)\).
This proves the two labels.

\item The real normalization circle is the path along \(D_1\)
and back along \(D_2\), closed by the gluing of the fixed
boundary spheres. Its image is \(E_1E_2^{-1}=ab^{-1}\),
so its label is \(-\widehat\gamma\). Equivalently, the
fixed-edge gluing has fan translation
\(B_0(1,0)^t=-e_2\), corresponding to the period
\(\widehat\gamma\); traversing its fundamental
domain in the stated direction has the opposite sign.
The two computed labels have determinant \(-1\), and hence
give the entire period lattice. A loop lift is legitimate even
at a vertex: a nonzero fan translation cannot preserve the finite
set of component labels incident to that vertex, so the period
action on the toric cover, also after the circle quotient, is free.

\end{enumerate}
\end{proof}

\begin{proposition}[A nonzero normal Euler number]\hypertarget{tag-031I}{}\label{push:src:C.3.11}
\StatementRecord{push:src:C.3.11}{proved}{031I}{\SeriesRef{push:src:C.3.7}}

Glue the two fixed boundary spheres of \(Y=\mathrm{dP}_6/\rho\)
using their conductor identification, and call the resulting
closed oriented three-manifold \(N\). Its natural map to the
smooth cusp orbit five-manifold is an immersion. Its sole
self-intersection circle has two disjoint preimage circles, the
two pairs of nonfixed edge intervals of \cref{push:src:C.3.7}.
Along the fixed sphere \(F\subset N\), the oriented normal
two-plane bundle of this immersion has Euler number of absolute
value two. If its complex orientation is that of the Hopf invariant
\(a=xz\), where \(x,z\) have circle weights \(+1,-1\), the
Euler number is \(-2\).
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Away from the conductor the normalization quotient is embedded.
At an ordinary nonfixed double point the circle acts freely along
the double curve, and the two smooth three-dimensional branches
intersect transversely along its one-dimensional orbit quotient.
At a fixed double point the two normal coordinates have weights
\(+1,-1\). The Hopf quotient coordinates are
\[
 a=xz\in\mathbb C,\qquad
 b=(|x|^2-|z|^2)/2\in\mathbb R,
\]
together with the coordinate along the fixed curve. The two
halves of \(Y\) glue as the two signs of \(b\), so their
union is smooth. At a triple point the full base equation is
\(q=xyz\), with \(y\) tangent to \(F\) and invariant.
In the quotient it becomes \(q=ay\). Hence the central orbit
fibre is the union of the two smooth three-planes
\(\{a=0\}\) and \(\{y=0\}\), intersecting transversely
along the \(b\)-axis. This verifies immersion and transversality
at both vertices. The endpoint
identifications of \cref{push:src:C.3.7} join the two nonfixed double arcs into
one circle; its preimages in \(N\) are disjoint circles.

\item The two complex weight lines in \(N_{F/X}\) are each
\(\mathcal O_{\mathbb P^1}(-1)\). To see this with the normalization, each is the normal line of one fixed edge in its
\(\mathrm{dP}_6\) branch, and each edge has self-intersection
\(-1\). This remains true at the two vertices because those
branches and their edge normals are smooth there. The distinct circle characters identify these two weight lines globally.

\item The Hopf invariant \(a=xz\) is valued in the tensor product
of these two weight lines. It therefore gives the complex normal
line of the branch \(\{a=0\}\) along \(F\) as
\[
 \mathcal O(-1)\otimes\mathcal O(-1)=\mathcal O(-2).
\]
At a triple point \(q=ay\), the coordinate \(a\) still is
a normal coordinate of that branch. The zero of \(y\) does
not alter its normal bundle; using \(q\) instead would lose
precisely this distinction. The stated Euler number is consequently
\(-2\) for the \(a\)-complex orientation and \(+2\) if that
normal orientation is reversed.

\item In particular this immersion cannot simply be compressed along
\(F\) to an immersed three-sphere while retaining its normal
two-plane bundle: extension over a bounding three-disc would force
its Euler pairing on the boundary sphere to vanish. The nonzero Euler pairing is the obstruction to this framed compression.

\end{enumerate}
\end{proof}

\begin{proposition}[Obstruction to the literal translational Seifert quotient]\hypertarget{tag-031J}{}\label{push:src:C.3.12}
\StatementRecord{push:src:C.3.12}{proved}{031J}{\SeriesRef{push:src:C.3.10}, \SeriesRef{I:cusp-zero-equation}, \SeriesRef{push:eq:C12-u-flow}, \SeriesRef{push:eq:C12-limiting-identification}; \citet[Remark~8.3, pp.~22--23]{Engel2026}}

Fix an admissible parameter and a small closed cusp body $V$, with
central fibre $W$. On every regular fibre let $K_q$ be the real
three-dimensional subtorus marked by $\ker\gamma$, namely by
$\widehat u,\widehat w,\widehat\delta$.
If $S$ is Hausdorff and a continuous map $h:V\to S$ is constant
on every translate of $K_q$ for $q\ne0$, then $h|_W$ is constant.

Consequently there is no continuous extension of this literal
regular-fibre translational quotient whose central fibre is a
circle. In particular, the translational quotient in the first
paragraph of \citet[Remark~8.3, pp.~22--23]{Engel2026} cannot be identified with the
circle-valued cusp moment quotient described there while retaining
those equivalence classes on every regular fibre.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We use the cusp toric coordinates and periods. Write
\[
 q=e^{2\pi i s},\qquad
 Z=sB_0+C(q),\qquad
 B_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \qquad C_{22}(q)=\mu(q).
\]
The columns correspond to $(\widehat\gamma,\widehat u)$;
the unitary torus directions are $(\widehat w,\widehat\delta)$.
On the dense torus, with multiplicative coordinates $(z_1,z_2)$,
translation by the real multiple $r\widehat u$ is exactly
\begin{equation}\hypertarget{tag-02YV}{}\label{push:eq:C12-u-flow}
 (z_1,z_2)\longmapsto
 \bigl(q^r e^{2\pi i r C_{12}(q)}z_1,
             e^{2\pi i r\mu(q)}z_2\bigr).
\end{equation}
Here a branch is chosen on the positive real $q$-ray. This is a
translation in $K_q$ for every real $r$.
The two remaining circle directions rotate $z_1$ and $z_2$
independently.

\item The limiting constant $\mu_0=\mu(0)$ has nonzero imaginary part.
For the cusp-bounded branch of \SeriesRef{I:cusp-zero-equation} it is
\[
 \mu_0=\frac12-\frac{i}{2\pi}\log(5+2\sqrt6),\qquad
 |e^{2\pi i\mu_0}|=5+2\sqrt6>1.
\]
Only the nonvanishing of its imaginary part is needed. It can
also be checked directly without that branch choice: the cusp
limit of $\wp(\mu;\tau)=0$ is
$\pi^2\csc^2(\pi\mu_0)-\pi^2/3=0$, so
$\sin^2(\pi\mu_0)=3$, which is impossible for real $\mu_0$.
The holomorphic finite cusp branch is given by
\SeriesRef{I:cusp-zero-equation}. Its displayed value also verifies
the limiting equation directly: with $A=5+2\sqrt6$ and
$A^{-1}=5-2\sqrt6$, one has
$\sin^2(\pi\mu_0)=(A+A^{-1}+2)/4=3$.

\item Consider the edge between the lattice vertices $0$ and $e_1$
of the Mumford fan. On the open part of its two adjacent
components the toric chart is
\[
 x=z_1,\qquad y=q/z_1,\qquad z=z_2\in\C^*,
 \qquad xy=q.
\]
This chart follows directly from the two primitive height-one
rays $(0,0,1)$ and $(1,0,1)$; its additional invertible character
is $z_2$. It is also the ordinary double-curve chart of the
fixed bottom triangulation. Let $P(x,z)$, for $x,z\in\C^*$,
denote its central point $(x,0,z)$, and let $Q(z)$ denote
$(0,0,z)$ on the double curve. We apply these notations also
to their images in the period quotient. The set of all $P(x,z)$
is the dense torus of the normalizing $\mathrm{dP}_6$ component,
whose image is dense in the irreducible central fibre $W$.

\item First $h(P(x,z))$ is independent of $x$. To check positive
radial changes, fix $\lambda\in\R$, put $q_n=e^{-n}$, and
translate $(x,q_n/x,z)$ by
$r_n\widehat u$, where $r_n=-\lambda/n$. Since $C_{12}$ and
$\mu$ are bounded, the two multiplicative factors in
\eqref{push:eq:C12-u-flow} tend respectively to $e^\lambda$ and
$1$. The translated sequence therefore tends to $P(e^\lambda x,z)$,
whereas the original sequence tends to $P(x,z)$. Their $h$-images
agree term by term. Continuity and the Hausdorff property give
equality of the two limiting images. Rotation by
$\widehat w$ treats the argument of $x$ in the same way.
Thus we may write $H(z)=h(P(1,z))$.

\item Next fix $0<r<1$ in \eqref{push:eq:C12-u-flow} and let $q\downarrow0$
on the positive real ray. Starting at $(x,q/x,z)$, the translated
coordinates satisfy
\[
 x_r=q^r e^{2\pi i r C_{12}(q)}x\longrightarrow0,\qquad
 y_r=q^{1-r} e^{-2\pi i r C_{12}(q)}/x\longrightarrow0,
\]
and $z_r\longrightarrow e^{2\pi i r\mu_0}z$. Hence the same
continuity argument gives the exact equality
\begin{equation}\hypertarget{tag-02YU}{}\label{push:eq:C12-limiting-identification}
 H(z)=h\bigl(Q(e^{2\pi i r\mu_0}z)\bigr)
 \qquad(0<r<1).
\end{equation}
For $r_1,r_2\in(0,1)$ apply this equality first to $z$ and
then to $z'=e^{2\pi i(r_1-r_2)\mu_0}z$. Their double-curve
limits are the same point, so
\[
 H(z)=H(e^{2\pi i a\mu_0}z)\qquad(-1<a<1).
\]
Iteration gives the equality for every real $a$. Rotation by
$\widehat\delta$ also gives $H(z)=H(e^{i\vartheta}z)$ for every
$\vartheta$. Since $\operatorname{Im}\mu_0\ne0$, the moduli
$|e^{2\pi i a\mu_0}|$ range over all positive real numbers.
Combining these two invariances proves that $H$ is constant on
$\C^*$. Therefore $h$ is constant on the dense torus in $W$.
The inverse image of a point of the Hausdorff space $S$ is
closed; density proves constancy on all of $W$.

\end{enumerate}
\end{proof}

\begin{proposition}[The annular representative of the sixfold return]\hypertarget{tag-031H}{}\label{push:src:C.3.10}
\StatementRecord{push:src:C.3.10}{proved}{031H}{\SeriesRef{push:src:C.3.6}}

Let $\mathcal Q=X_{c_0}/\rho$ be the orbit space for the positive $\delta$ circle. Choose a small cusp disc with coordinate $q$, and a smooth
radial function $\chi$ supported in that disc, equal to one on a
smaller disc. On its punctured annulus, let
$v_\gamma=\operatorname{pr}_{\delta}\Pi_{c_0}\widehat\gamma$
be the projected real period. Define an orbit map $\psi$ by
\[
 \psi([z])=[z+\chi(q)v_\gamma(q)]
\]
on the cusp annulus and by the identity elsewhere. This is a
well-defined diffeomorphism, equal to the identity near the fixed
set. It has a smooth equivariant lift to $X_{c_0}$. Every such lift
has mapping class $6[\Phi]$, for the positive $w$-loop convention
of \cref{fam:src:E.2.2} and the closing map of \SeriesRef{push:src:C.3.5}.

The support condition is imposed on the orbit map; its lifts are
global equivariant diffeomorphisms.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first specify the quotient transport used in the comparison.
Take $c(r)=c_0-12r$, $0\leq r\leq1$. On an ordinary fibre,
the quotient by $\rho$ is obtained by projecting the additive
period coordinates to $\mathbb C\times\mathbb R$, discarding
$\operatorname{Re}\zeta_2$. The period change
$(c(r)-c_0)e\otimes\gamma$ has real coefficient, so its
projected lattice is unchanged. This gives constant quotient
charts over the ordinary base.

\item The finite root quotient charts are also constant: the change of
their period columns and affine deck translations is in the real
$e$-direction and disappears under this projection. Their overlap
with the ordinary chart changes, however. With the notation and
signs of \SeriesRef{push:src:C.3.5},
\[
 \sigma_{j,c(r)}-\sigma_{j,c_0}
       =-12r\,\epsilon_j w_j e,
 \qquad w_j=(2\pi i)^{-1}\log s_j,
 \quad (\epsilon_1,\epsilon_2)=(1,-1).
\]
Let $R_a$ denote the positive real subgroup of the global
$\mathbb C^*$-action, with multiplier $e^a$. The transport in
the root chart which agrees with the ordinary identity is thus
$R_{12r\epsilon_j\log|s_j|}$ on the overlap. Choose a smooth
rotation-invariant real function $f_j(s_j)$ which vanishes near
zero and equals $\log|s_j|$ on that overlap. Replacing this by
$R_{12r\epsilon_j f_j(s_j)}$ extends the transport over the
root centre and commutes with its finite deck group. These functions are smooth in the root-cover coordinates and
descend through the free finite quotient. At the cusp, the varying multiplicative period unit is a
$\delta$-phase, so the toric quotient charts and their overlaps
are constant. We take the identity transport there.

\item This quotient transport is induced by a smooth equivariant
transport on the family. Here is the lifting justification.
On an ordinary or finite root chart the affine family and its
smooth lattice coordinates give local smooth horizontal lifts of
the prescribed quotient vector field. At the cusp use its smooth
toric charts, with the finite base parameter interval retained;
the dependence just removed is a circle phase, so these charts
give local equivariant lifts too, including at fixed points.
Two such lifts have the same quotient field and differ by a
vertical circle field on the free stratum. The difference vanishes
at a fixed point. An invariant smooth partition of unity on the
total space patches these local fields. Their parameter
component remains one and their quotient is the specified field.
Properness gives a flow for the whole compact interval. Denote
its endpoint by $H$. 
\item Put $G=\widetilde F_{12,c_0-12}\circ H$. By \cref{fam:src:E.2.2,maps:src:B.6.1} this smooth
equivariant diffeomorphism represents $6[\Phi]$. On ordinary
quotient charts, \SeriesRef{push:src:C.3.5} gives the positive real flow
$R_{a(t)}$, where
\[
 a(t)=\log|K(t)|,\qquad K(t)=t^4/(t-1)^3.
\]
In additive coordinates the positive
real multiplier $e^{a(t)}$ translates the second complex coordinate
by $a(t)/(2\pi i)$. Write
\[
 b(t)=\operatorname{pr}_{\delta}\bigl(0,a(t)/(2\pi i)\bigr).
\]
Thus $b=(0,-a/(2\pi))$ in the orbit coordinates
$\mathbb C\times\mathbb R$; $a$ continues to denote the real
time of the scalar flow.
On the finite root chart the same map is the flow with time
\[
 a_j(s_j)=\log|K(t)s_j^{-12\epsilon_j}|
                       +12\epsilon_j f_j(s_j).
\]
The first term is the logarithm of a nonvanishing unit and the
second is smooth; hence this time is smooth through the root
centre. On its outer overlap it equals $a(t)$. At the cusp the
quotient map is the bounded toric unit $U=U_{12,c_0-12}$ of
\SeriesRef{push:src:C.3.5}. Write $u(q)$ for its additive projected logarithm.
That logarithm is single-valued on the full disc. The exact
period identity of \SeriesRef{push:src:C.3.5} is
\[
 u(q)+v_\gamma(q)=b(q)
\]
in the additive universal covering vector space.

\item Multiplication by $U^{-s\chi(q)}$, $0\leq s\leq1$, defines a
smooth equivariant isotopy supported in the cusp. To see this
through every toric stratum, choose the explicit holomorphic
additive logarithm of the two nonzero unit coordinates of $U$.
Exponentiating $-s\chi$ times that logarithm gives a torus
element depending smoothly on $q$; multiplication acts smoothly
in every toric chart and commutes with the period identifications.
It is the identity near the outer edge of the disc.

\item There is a second global equivariant isotopy, the real
$\mathbb C^*$-flow with time $-s(1-\chi)a$, using $a_j$ in
the finite charts. The times agree on overlaps, are smooth on
the root quotients, and vanish on an inner cusp disc.
They are constant along the $\mathbb C^*$-orbits, so the inverse
flow is obtained by negating the time. Consequently these flows form an isotopy of diffeomorphisms.

\item Compose $G$ with the endpoints of these two isotopies. Away
from the cusp its orbit map becomes the identity. In the cusp
annulus its projected displacement is exactly
\[
 b-\chi u-(1-\chi)b=\chi(b-u)=\chi v_\gamma.
\]
Where $\chi=1$, this is a whole projected lattice period and
the orbit map is again the identity; on the central fibre the
cusp-unit description gives the same identity directly. Thus the
result is a smooth equivariant lift of the stated $\psi$,
and has the same mapping class as $G$.

\item Finally $A_0\widehat\gamma=\widehat\gamma-\widehat\delta$
makes $v_\gamma$ single-valued on the punctured cusp after the
$\delta$-quotient. Translation by $\chi v_\gamma$ and its
negative are smooth mutually inverse maps on that free orbit
annulus, and they are the identity on collars of its ends.
This proves the direct well-definedness and smoothness assertion.
\cref{push:src:C.3.6} shows that every other existing smooth equivariant lift has
the same mapping class. The resulting lift retains the global circle gauge given by the transport, closing map and two displayed isotopies.

\end{enumerate}
\end{proof}

\subsection{The linear model and the marked Seifert map}

\begin{proposition}[The linear Hopf model and its surgery cap]\hypertarget{tag-031L}{}\label{push:src:C.3.14}
\StatementRecord{push:src:C.3.14}{proved}{031L}{\SeriesRef{push:src:C.3.10}, \SeriesRef{push:src:C.3.11}, \SeriesRef{push:src:C.3.6}; \citet[Section~1, pp.~351--353, Propositions~1.3--1.4]{FintushelPao1983D}; \citep{KervaireMilnor1963}; \citep[Corollary~6.6, p.~422]{Haefliger1966}; \citet[Section 3, page 1911]{Olbermann2010D}; \citep[Theorem 4, pages 360--361]{Wall1966VE}; \citet[Example 7.14 and Proposition 7.15]{Davis1982}}

The smooth orbit pair for the positive $\delta$ circle on $X_c$ is diffeomorphic to
the standard pair $(S^5,S^2)$. Its free complement, after deleting
a small fixed tubular neighbourhood, is therefore
$P\simeq S^2\times D^3$. The circle action on $X_c$ is smoothly
equivariantly equivalent, with its circle direction fixed, to the
linear Hopf action on
$\partial(D^4_{\mathbb H}\times D^3)$.

Choose such an identification and regard the annular map
$\psi$ of \cref{push:src:C.3.10} as a diffeomorphism of $P$ equal to the identity
near its boundary. Let $\widetilde\psi$ be its extension by the
identity to the double $DP\simeq S^2\times S^3$. Form
\[
 M_\psi=(S^2\times D^4)\cup_{\widetilde\psi}
                  -(S^2\times D^4).
\]
This is a closed simply connected spin six-manifold with
$H^2(M_\psi;\Z)=H^4(M_\psi;\Z)=\Z$ and $H^3(M_\psi;\Z)=0$.
Let $x$ be the generator restricting to the oriented meridian
generator on each $S^2\times D^4$, and put
\[
 k_\psi=\langle x^3,[M_\psi]\rangle,\qquad
 J_\psi=\frac{\langle p_1(M_\psi)x-4x^3,[M_\psi]\rangle}{24}.
\]
Both are integers. The unframed knot coordinate of the orbit
knot of the clutching sphere for $6\Phi$ is $-J_\psi$ in
Wall's surgery convention. Consequently, with one fixed sign
depending on comparison of that convention with the generator
of \cref{fam:src:E.2.2},
\[
 \mu(\Sigma_{6\Phi})=\pm\frac{J_\psi}{28}\pmod\Z.
\]
The pure framing subgroup has zero image in $\Theta_7$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The standing dimension hypothesis in
\citet[Section~1, pp.~351--353, Propositions~1.3--1.4]{FintushelPao1983D}
is $n\geq5$. Applied to this semifree action on $S^6$, it gives a
smooth orbit homotopy five-sphere and a smooth embedded fixed
two-sphere. Since $\Theta_5=0$
\citep[order table, p.~504; Smale comparison, p.~505]{KervaireMilnor1963},
the orbit is the standard $S^5$. The unknotting range
$C_n^q=0$ for $n<2q-3$
\citep[Corollary~6.6, p.~422]{Haefliger1966} applies at $(n,q)=(2,3)$.
Thus the fixed embedding is standard and its exterior is
$S^2\times D^3$.

\item Here the orbit identification can be lifted to the claimed
equivariant identification. In the normal bundle of the fixed
curve, conjugating the negative weight line converts the circle
representation to two scalar weight-one complex lines. By
\cref{push:src:C.3.11} their Chern classes are $-1$ and $+1$. The resulting
rank-two complex bundle over $S^2$ has first Chern class zero,
and is trivial, since clutching rank-two complex bundles over
$S^2$ is classified by $\pi_1(U(2))$ and its determinant.
Thus its equivariant tubular neighbourhood is the linear model.
The oriented normal three-plane bundle of the orbit sphere is
also trivial. The ambient pair diffeomorphism can be adjusted
on a tubular neighbourhood to this prescribed normal model:
the relevant change of oriented framing is a map
$S^2\to SO(3)$, and $\pi_2(SO(3))=0$.

\item On the complement, the principal circle bundle has Euler class
equal to a primitive generator of $H^2(P;\Z)$, as is seen on
each normal Hopf sphere. Choose the orbit identification to
match this signed generator with the linear model. Principal
circle bundles are classified by that class, so their complements
are equivariantly isomorphic. On the common boundary the
difference from the prescribed tubular isomorphism is a gauge
$S^2\times S^2\to S^1$. It has a real logarithm because
$H^1(S^2\times S^2;\Z)=0$. Extending that logarithm over a
collar and using a cutoff corrects the bundle isomorphism there.
The two isomorphisms now glue smoothly. The glued map is smooth in the specified linear tubular
coordinates and on the principal complement.

\item The support of $\psi$ misses the fixed neighbourhood by \cref{push:src:C.3.10}.
Any boundary-fixed diffeomorphism of $P$ preserves the meridian
Euler class, since restriction $H^2(P)\to H^2(\partial P)$ is
injective. It therefore has a circle-bundle lift, which can be
made the identity on a boundary collar by the same logarithmic
gauge correction. Extend that lift by the identity on the fixed
neighbourhood. \cref{push:src:C.3.6} compares it with the lift actually constructed
in \cref{push:src:C.3.10}, so its mapping class is $6[\Phi]$.

\item Clutch two linear seven-discs along this lift. Their fixed discs
clutch by the identity to a fixed $S^3$. Their orbit six-discs
clutch along $\psi$ on $S^5$, giving an orbit homotopy six-sphere,
which is standard because $\Theta_6=0$. Denote the resulting
orbit knot by $K_\psi\subset S^6$. This is the orbit knot of
the clutching sphere for $6\Phi$. The semifree-action and
framed-surgery correspondence is described in
\citet[pp.~125--126]{MontgomeryYang1968E}.

\item We spell out its framed surgery, so that the cap is specified.
In each orbit six-disc, the complement of a standard fixed
three-disc neighbourhood is $N=S^2\times D^4$. Its boundary
is divided into an outer and an inner copy of $P=S^2\times D^3$.
The two outer copies glue by $\psi$ to form the knot exterior.
The inner copies give its boundary $S^2\times S^3$ with the
framing inherited from the fixed-disc normal products. Framed
surgery fills that boundary by a third copy of $N$.
Combine this third copy with one of the first two along its
inner $P$. Two four-discs glued along a boundary three-disc
form a four-disc. The combined piece is therefore again $N$,
and the remaining gluing map is $\psi$ on the outer half and
the identity on the inner half. This is exactly the displayed
$M_\psi$, with the boundary orientation convention used there.

\item The identity on each $N$ piece identifies this construction,
including its seam and meridian line, with the cap in
\cref{push:src:C.3.26}. The explicit Mayer--Vietoris maps and spin
transition there give the stated integral cohomology and unique spin
structure. Its twisted operator has
\[
 \operatorname{ind}(D\otimes L_x)
 =\left\langle\frac{x^3}{6}-\frac{p_1x}{24},[M_\psi]\right\rangle
 =-J_\psi\in\Z.
\]
Here $D$ is the formal-adjoint convention specified in that
proposition. The characteristic integer is also recorded in
\citet[Section 3, page 1911]{Olbermann2010D}.

\item For a single framed three-knot, Wall's direct surgery calculation
gives
\[
 k=6\varphi+\beta',\qquad \langle p_1x,[M]\rangle=4\beta',
\]
where $\varphi$ is its unframed knot integer and $\beta'$ its
framing integer
\citep[Theorem 4, pages 360--361]{Wall1966VE}.
Hence $J=-\varphi$. With Wall's surgery orientation, the
orbit-knot classification and
\citet[Example~7.14 and Proposition~7.15, p.~89]{Davis1982} send a
knot generator to the Milnor sphere $M^7_3=S_{2,-1}(\mathbb H)$.
The associated oriented rank-four bundle over $S^4$ has Euler
evaluation one and first Pontryagin evaluation six. Thus \eqref{famIII:eq:E10}
gives $(6^2-4)/896=1/28$ with the corresponding
orientation. Comparing the two choices of knot generator gives
the fixed sign in the statement.

\item The framing kernel has a useful direct verification. Represent
its generator on $P$ by
$(a,y)\mapsto(r(y)a,y)$, with
$r:(D^3,\partial D^3)\to(SO(3),1)$. Lift $r$ to
$R:D^3\to SU(2)$, equal to one near the boundary. In the
quaternionic linear model its equivariant lift is
$(v,y)\mapsto(R(y)v,y)$ on
$\partial(D^4_{\mathbb H}\times D^3)$; the circle acts by
right complex multiplication. This formula extends over the
seven-disc. Its clutching sphere is therefore standard.
The framing direction cannot change the $\Theta_7$ class,
in agreement with the formula $J=-\varphi$.

\end{enumerate}
\end{proof}

\begin{proposition}[A marked circle extension over the cusp]\hypertarget{tag-031O}{}\label{push:src:C.3.17}
\StatementRecord{push:src:C.3.17}{proved}{031O}{\SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.10}}

Let $V$ be a sufficiently small closed cusp body and
$\overline V=V/S^1_\delta$. Its smooth orbit structure can be
chosen compatibly with \cref{push:src:C.3.14} so that there is a diffeomorphism
\[
 \overline V\simeq E_{I_1}\times S^1,
\]
where $E_{I_1}$ is a closed neighbourhood of one nodal fibre in
an elliptic surface. More precisely, the positive
$\gamma$-translation circle action on the outer cusp collar
extends to a smooth circle action $\rho$ on $\overline V$.
The extension is free and has the product orbits constructed below.

Consequently the annular map $\psi$ of \cref{push:src:C.3.10} is the
endpoint of an ambient isotopy of $Q$ whose restriction to $F$
is the loop of embedded spheres $t\mapsto\rho_t(F)$.
After the marked deformation used in the proof, its trace is
the normalization immersion of a nodal elliptic curve times a
circle: it has one transverse double circle and two distinct
preimage circles. The regular cusp three-torus with period
basis $(\gamma,u,w)$ represents a primitive generator of
$H_3(\overline V;\Z)$; in particular it does not bound a
four-chain inside the cusp body.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first remove the bounded period units by a marked smooth
deformation. On the cusp write, as in \SeriesRef{push:src:C.3.5},
\[
 Z(q)=sB_0+C(q),\qquad
 B_0=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 q=e^{2\pi i s}.
\]
For $0\leq a\leq1$ replace $C(q)$ by $(1-a)C(q)$, keeping
the same $A_2$ triangulation and the real periods $w,\delta$.
This deforms the toric period quotient through the same marked fan.
The two period
automorphisms still have the same integral translations of the
fan and commute; only their nowhere-zero holomorphic unit
multipliers change. They depend smoothly on $a$, and even
holomorphically on a small complex neighbourhood of this
interval. On a sufficiently small punctured $q$-disc the
imaginary period matrices are invertible uniformly in $a$:
their leading part is $(\operatorname{Im}s)B_0$, while the
remaining matrices are uniformly bounded.

\item The fixed toric charts, with this extra parameter, therefore
give a smooth family of the same Mumford cusp quotients.
There is no new stabilizer at the central fibre: a nonzero
period translates every height-one ray by a nonzero lattice
vector, and cannot preserve any finite cone of the fan.
The usual finite fundamental collection of toric charts gives
proper discontinuity, uniformly for the compact parameter
interval. The central family has the constant compact
normalization $dP_6$ with its smoothly varying opposite-side
identifications. Thus it has a proper representative over a
uniform smaller $q$-disc. One may see the uniformity directly
by taking a relatively compact neighbourhood of this compact
central family: its boundary is disjoint from $q=0$, and after
shrinking $|q|$ no fibre meets that boundary. The nonzero
fibres are connected compact tori, so the selected representative
contains the whole nearby fibre. Denote these compact smooth
cusp bodies by $V_a$.

\item Their $S^1_\delta$ actions form a smooth semifree family, with
a smooth family of fixed two-spheres. Choose an equivariant
Ehresmann transport with the following two prescribed local
forms. On the outer collar keep $q$ and all real coefficients
in the marked period basis fixed. This is a smooth transport
there and carries the $\gamma$-translation action to
the corresponding action for every $a$. Near the fixed spheres,
choose family equivariant normal tubular coordinates. After
conjugating the negative-weight line the normal representation
is scalar multiplication on $\mathbb C^2$. Choose Hermitian
metrics and a unitary connection, and make the transport
linear and unitary in these normal coordinates. The collar
and fixed tubes are disjoint. A circle-invariant partition of
unity extends and patches the prescribed horizontal fields;
each has derivative one on $a$, so their patched field does
also. Compactness gives its flow for the entire interval.

\item This particular transport induces a smooth transport of orbit
spaces. On the free locus this follows from the principal-bundle
quotient. In the fixed tubes, unitary normal transport induces
the usual smooth linear rotation in the Hopf $\mathbb R^3$
coordinates. Thus the induced orbit transport is smooth in
these Hopf quotient charts.
The Hopf smooth structures and tubular choices are legitimate
ones for the orbit construction in \cref{push:src:C.3.14}; the annular map is
supported in the free collar, where these structures coincide.
We obtain a marked orbit diffeomorphism
\[
 (\overline V,\text{boundary }\gamma\text{-action})
 \simeq(\overline V_1,\text{boundary }\gamma\text{-action}).
\]
The transport fixes $q$ on the outer collar. Near the fixed
spheres it is the prescribed unitary normal transport, and
elsewhere it is the flow of the patched invariant horizontal field.

\item At $a=1$ the period matrix is $sB_0$. The complex torus is
the product of two Tate elliptic curves, and the square toric
model is the fibre product of their nodal families. The chosen
$A_2$ triangulation is its chosen small resolution. Project
this resolution to the first Tate family $E_{I_1}$, and let
$S^1_\delta$ act on the second factor. The projection descends
to a proper smooth submersion
\[
 p:\overline V_1\longrightarrow E_{I_1}
\]
with oriented circle fibres. Here is the local check at the
only place where this assertion is not immediate. Write the
fibre product as $xy=uv$, with $q=xy=uv$, and take the small
resolution chart
\[
 u=xA,\qquad y=Av,
\]
whose coordinates are $(x,A,v)$. The weights of $(A,v)$ are
$(+1,-1)$ and $x$ has weight zero. Its Hopf quotient coordinates
are
\[
 \bigl(x,y=Av,d=(|A|^2-|v|^2)/2\bigr),
\]
and the descended projection is simply $(x,y,d)\mapsto(x,y)$.
The second chart, $x=uB$, $v=By$, gives the identical check
with $d'=(|u|^2-|B|^2)/2$. The local orbit fibre at $x=y=0$
consists of the two orbit rays joined by the quotient interval
of the exceptional projective line, and is a smooth real line.
Globally it closes to the second Tate orbit circle. At fixed
points away from this chart the model is likewise
$(p,A,v)\mapsto(p,Av)$, whose quotient is the same smooth
projection. We make the compatibility of these quotient charts
explicit. On overlaps near the same fixed branch the two weight
coordinates have the form
\[
 A_j=a_{ij}(p,z)A_i,\qquad v_j=b_{ij}(p,z)v_i,
 \qquad z=A_iv_i,
\]
where the units and the change of the tangential coordinate
$p$ are pulled back from the projection base. The two fixed
lifts over the node have disjoint fixed tubular neighbourhoods;
they require no overlap identification at the node itself.
Choose Hermitian metrics for the two weight line bundles on
these base charts, retaining the separated lifts of the fixed
normalization. If their positive local coefficients are
$h_{A,i},h_{v,i}$, their transition rules are
\[
 h_{A,j}|a_{ij}|^2=h_{A,i},\qquad
 h_{v,j}|b_{ij}|^2=h_{v,i}.
\]
The weighted Hopf coordinate
\[
 d_i=\tfrac12\bigl(h_{A,i}|A_i|^2-h_{v,i}|v_i|^2\bigr)
\]
therefore agrees with $d_j$ on overlaps. These are legitimate
Hopf coordinates: rescale the two normal variables by
$\sqrt{h_{A,i}}$ and $\sqrt{h_{v,i}}$. Their product is
$\sqrt{h_{A,i}h_{v,i}}\,z$, a smooth local change of the
complex coordinate $z$ with invertible derivative at $z=0$.
Thus $(p,z,d_i)$ are smooth quotient coordinates, their
overlap maps are smooth, and the projection remains
$(p,z,d_i)\mapsto(p,z)$. This specifies the Hopf smoothing
used for the transport above.

\item The section of the second Tate family represented by $z_2=1$
avoids its node. It therefore gives a section of the fibre
product which lifts through the small resolution, and then
gives a section $\sigma$ of $p$. The period-one flow constructed
in the next paragraph gives the product map displayed there.

\item We match the boundary action. On the boundary of this circle bundle the positive
$\gamma$ action is the circle translation in the second Tate
orbit fibre. Its invariant vertical length form has fibre
integral one. Extend that length form to any smooth positive
vertical length form on the entire oriented circle bundle,
using a collar cutoff. Divide on each fibre by its integral;
this is a smooth positive function of the base because $p$
is a proper submersion. The dual vertical vector field now has
period exactly one, and agrees with the specified vector field
on the boundary collar. Its flow defines the desired free
circle action. The product diffeomorphism and its inverse are
\[
 (x,[t])\longmapsto\rho_t(\sigma(x)),\qquad
 z\longmapsto\bigl(p(z),[t(z)]\bigr),
\]
where $[t(z)]$ is the unique element of $\mathbb R/\mathbb Z$
such that $z=\rho_{t(z)}(\sigma(p(z)))$. In local circle-bundle
coordinates both maps are smooth; freeness and period one give
their two composition identities. Transport the action and this
product map back to $\overline V$ by the marked orbit diffeomorphism.

\item Choose an invariant function $\chi$ equal to one in the inner
body and zero outside the outer collar, with the same collar
profile as in \cref{push:src:C.3.10}. Such a function can be chosen because
the action agrees with the $q$-fibre translations there;
extend it constantly by one on the remaining interior. The
maps
\[
 H_t(z)=\rho_{t\chi(z)}(z),\qquad 0\leq t\leq1,
\]
are diffeomorphisms, since $\chi$ is invariant. They extend
by the identity to $Q$. Their endpoint is the annular
map: on the inner body it is $\rho_1=\id$, and on the collar
it is translation by $\chi\gamma$. On the fixed sphere
$\chi=1$, so this isotopy traces precisely $\rho_t(F)$.

\item In the zero-unit model the fixed sphere projects to the
normalization of the first nodal elliptic curve. Over a smooth
point of that curve it meets the orbit circle once, while the
two preimages of its node give two distinct points of the
orbit circle over the node. Its circle sweep is therefore the
normalization immersion of the nodal curve times the circle.
The local form $(x,y,d)$ with $q=xy$ gives its two transverse
branches at the double circle. Finally $E_{I_1}$ retracts onto
its nodal elliptic curve, whose fundamental two-cycle is the
degree-one specialization of a regular elliptic fibre. The
K\"unneth theorem now gives
\[
 H_3(E_{I_1}\times S^1;\Z)
 =H_2(E_{I_1};\Z)\otimes H_1(S^1;\Z)=\Z,
\]
generated by that regular fibre times the marked circle.
Boundary marking transports this three-torus to the $(\gamma,u,w)$ torus, proving the last assertion.

\end{enumerate}
\end{proof}

\begin{proposition}[The marked Seifert map]\hypertarget{tag-031K}{}\label{push:src:C.3.13}
\StatementRecord{push:src:C.3.13}{proved}{031K}{\SeriesRef{push:eq:C13-weighted-map}, \SeriesRef{push:eq:C13-real-overlap}, \SeriesRef{fam:src:A.3.1}, \SeriesRef{push:src:C.3.5}, \SeriesRef{push:src:C.3.7}, \SeriesRef{push:src:C.3.8}, \SeriesRef{push:src:C.3.9}, \SeriesRef{push:src:C.3.12}, \SeriesRef{push:eq:C13-cusp-gauge}}

There is a smooth map $\mathcal G:X_c\to S^3$, invariant under
the $\widehat\delta$ circle, with the following properties.
It covers the given base coordinate through the explicit weighted
Seifert map
\[
 p:S^3\longrightarrow\PP^1,\qquad
 p(z_1,z_2)=\frac{z_2^3}{z_2^3-z_1^4},\qquad
 \lambda\cdot(z_1,z_2)=(\lambda^3z_1,\lambda^4z_2).
\]
Outside a chosen small cusp body it is the quotient by
the regular $\ker\gamma$ subtori, followed by a specified
base-dependent circle gauge and the explicit identification below.
It includes the finite root quotients with rotation data
$+1/3$ and $-1/4$. Inside the cusp body the map is modified;
it does not preserve the original translational leaves.

On the outer cusp collar a positively marked $\widehat\gamma$
circle maps orientation-preservingly onto a regular weighted
Seifert fibre. The central fibre of the target is the positive
$(3,4)$ torus knot, and a nearby regular fibre has linking number
$12$ with it, in the standard orientation of $S^3\subset\C^2$.
This is framing data in the constructed three-dimensional target.
The comparison with the orbit-knot normal framing is given by
the line and tangent pairings in
\cref{push:src:C.3.20,push:src:C.3.21,push:src:C.3.22}.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first fix the real character and all of its overlap corrections.
On an ordinary fibre, let
$\gamma_z:\C^2\to\R$ be the real-linear functional determined by
\[
 \gamma_z(\Pi_c(z)v)=\gamma(v)\qquad(v\in\R^4).
\]
The real period matrix is invertible in the admissible range.
The resulting circle coordinate
$\theta=\gamma_z(\zeta)\pmod\Z$ is invariant under ordinary
monodromy because $\gamma A_j=\gamma$. It is the
regular-fibre quotient character for the displayed period marking.

\item On the $j$th finite root chart write $\theta_j$ for this
character before the affine finite quotient. The exact map from
that chart to the ordinary chart is translation by
$\sigma_{j,c}=w_j\Pi_cv_j$, where
$w_j=(2\pi i)^{-1}\log s_j$ and
$\epsilon_j=\gamma(v_j)$ is $1,-1$, respectively.
Consequently its real circle overlap is exactly
\begin{equation}\hypertarget{tag-02YX}{}\label{push:eq:C13-real-overlap}
 \theta=\theta_j+\epsilon_j\operatorname{Re}w_j+b_j(t),
 \qquad
 b_j(t)=\operatorname{Im}w_j\,
                  \gamma_z(i\Pi_cv_j).
\end{equation}
The last expression is real and single-valued on the punctured
base disc. Indeed $\operatorname{Im}w_j$ is single-valued,
$v_j$ is fixed by the local integral monodromy, and its
complex-linear covariance preserves $\gamma_z$.
No logarithmic radial term has been dropped.

\item Choose disjoint finite discs and smooth radial cutoffs equal to
one on smaller discs and zero outside the larger ones. They define
a real smooth function $d(t)$ on $B^\circ$ which is $-b_j(t)$
on the smaller punctured discs and is zero on a cusp collar.
Choose the roots $F^3=t$, $G^4=t-1$ on the uniformizing cover and
the logarithm $\ell=(2\pi i)^{-1}\log(F/G)$ used in \SeriesRef{push:src:C.3.5}.
Put
\[
 \Theta=\theta-\operatorname{Re}\ell+d(t).
\]
Let $R_t>0$ be the unique solution of
\[
 R_t^6|G|^2+R_t^8|F|^2=1.
\]
Existence and uniqueness follow from strict increase from zero
to infinity; the derivative in $R_t$ is positive, so the
implicit-function theorem gives the required smooth dependence.
Define the map on the ordinary region by
\begin{equation}\hypertarget{tag-02YY}{}\label{push:eq:C13-weighted-map}
 (z_1,z_2)=
 \bigl(R_t^3G e^{6\pi i\Theta},\,
                R_t^4F e^{8\pi i\Theta}\bigr).
\end{equation}
Its norm is one and direct substitution gives $p(z_1,z_2)=t$.
Increasing $\theta$ by $a$ is exactly the weighted action of
$e^{2\pi ia}$, so the positive $\gamma$ orientation is retained.

\item We check descent and the finite centres explicitly. For the
clockwise first root generator $F$ changes by $e^{-2\pi i/3}$,
$G$ is unchanged, and $\ell$ changes by $-1/3$.
Thus $\Theta$ changes by $+1/3$, and both coordinates in
\eqref{push:eq:C13-weighted-map} remain unchanged. For the second
generator $G$ changes by $e^{-2\pi i/4}$, $F$ is unchanged,
and $\Theta$ changes by $-1/4$. Again both coordinates are
unchanged: their total exponents are respectively $-1$ and
$-1$. These generators and changes of logarithm prove descent
on the entire ordinary base.

\item On a full finite root disc the exact identity from \SeriesRef{push:src:C.3.5} is
$\ell=\epsilon_jw_j+\kappa_j$, where $\kappa_j$ is a
holomorphic logarithm of an invariant nonvanishing unit.
Equations \eqref{push:eq:C13-real-overlap} and $d=-b_j$ therefore give
\[
 \Theta=\theta_j-\operatorname{Re}\kappa_j.
\]
This expression is smooth through the root centre. The vanishing
factor $F$ at the first centre, or $G$ at the second, is the
root coordinate times a holomorphic unit. The other factor is
nonzero. Thus \eqref{push:eq:C13-weighted-map} extends smoothly to
the full root chart. Its transverse derivative is nonzero and
the circle factor has degree one; it identifies the finite quotient solid torus with the corresponding weighted
solid torus. The deck actions on $(s_j,\theta_j)$ are precisely
\[
 (s_1,\theta_1)\mapsto(e^{-2\pi i/3}s_1,\theta_1+1/3),
 \qquad
 (s_2,\theta_2)\mapsto(e^{-2\pi i/4}s_2,\theta_2-1/4).
\]
This verifies the overlap maps and the finite quotient identifications.

\item We next verify the cusp meridian and construct the replacement
map upstairs. Let $V$ be a small smooth compact cusp body and
$\overline V=V/\rho$. \cref{push:src:C.3.7}--\cref{push:src:C.3.9} identify
$H_1(\overline V;\Z)=\Z\widehat\gamma\oplus\Z\widehat u$.
The marked homology monodromy on the two-torus is
$\widehat u\mapsto\widehat u+\widehat w$,
$\widehat w\mapsto\widehat w$. In coefficient coordinates its
mapping-torus deck is
\[
 (u,w,a)\longmapsto(u,w-u,a+1),
 \qquad \begin{pmatrix}1&0\\-1&1\end{pmatrix}
\]
on $(u,w)$. Indeed the seam $(z,1)\sim(Az,0)$ gives deck
$(z,a)\mapsto(A^{-1}z,a+1)$ for
$A=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$.
The outer orbit link is its product with the $\gamma$ circle.
Its first homology is therefore freely generated by
$\widehat\gamma,\widehat u$ and a transverse cusp meridian;
$\widehat w$ is a commutator. The two first generators have
the stated images in $H_1(\overline V)$ by the fan marking
in \cref{push:src:C.3.9}.

\item The transverse meridian has zero $\gamma$ value and bounds
a disc in $V$. Use the toric section
$z_1=z_2=1$. In the chart of \cref{push:src:C.3.12} it is
$(x,y,z)=(1,q,1)$, so it extends across $q=0$.
Its additive logarithms are zero and hence $\theta=0$
identically on its boundary. Thus the integral class on
$\overline V$ with values $1,0$ on
$(\widehat\gamma,\widehat u)$ restricts to exactly the raw
character $[d\theta]$ on the orbit link, including the transverse
meridian value. Pull it back to $V$.

\item Represent the pulled-back integral class by a smooth closed real
one-form $\alpha$ with integral periods. Average it over the
$\delta$ circle. Each group element is isotopic to the identity,
so the cohomology class and its integral periods are unchanged.
The averaged form is invariant. If $K$ denotes the circle
generator, Cartan's formula gives $d(\alpha(K))=0$.
The body is connected and has fixed points, where $K=0$;
therefore $\alpha(K)=0$ everywhere.
On an outer collar $\alpha-d\theta$ is exact, since the two
forms have the same periods. Choose its real primitive,
average the primitive over the circle, and extend it to $V$
using an invariant collar cutoff. Subtracting its differential
from $\alpha$ makes the resulting invariant integral closed
form equal to $d\theta$ on a smaller outer collar. Integrating
it modulo $\Z$, with the constant chosen at one collar point,
gives a smooth map
\[
 g:V\longrightarrow\R/\Z
\]
which equals $\theta$ on that collar. Its contraction with $K$
is zero, so $g$ is invariant. This construction is entirely on
the smooth manifold $V$ and yields a continuous factor on
$\overline V$.

\item For completeness, the prescribed orbit boundary map has a
unique relative homotopy class of extensions to $\overline V$.
The restriction of $H^1(\overline V;\Z)$ to the link is
injective by the two period generators just checked, and both
spaces are connected. The relative cohomology exact sequence
therefore gives $H^1(\overline V,\partial\overline V;\Z)=0$.
Maps to $\R/\Z$ with fixed boundary values are classified by
this relative group: a map represents its integral period class,
and a map with zero class has a real lift giving the
relative homotopy.

\item Use now the holomorphic cusp coordinate $q=1/t$; changing from
the original Mumford coordinate multiplies it by a unit and
does not change the meridian just verified. Write
$q=e^{2\pi i s}$. Compatible roots satisfy
\[
 F=q^{-1/3},\qquad G=q^{-1/4}(1-q)^{1/4},\qquad
 \ell=-s/12+\kappa_0(q),\qquad
 \kappa_0(q)=-\frac{\log(1-q)}{8\pi i}.
\]
A different compatible root choice only changes the displayed
unit gauge. The smooth fibre coordinate in the weighted model
near its regular cusp knot is
\begin{equation}\hypertarget{tag-02YW}{}\label{push:eq:C13-cusp-gauge}
 \vartheta=\Theta-\operatorname{Re}s/12
           =\theta-\operatorname{Re}\kappa_0(q),
\end{equation}
because $d=0$ there. The logarithm $\kappa_0(q)$ extends
across $q=0$. Hence the circle gauge
$q\mapsto e^{-2\pi i\operatorname{Re}\kappa_0(q)}$ extends
over the disc and has degree zero on its meridian. This gives
the boundary framing comparison.

\item Let $S(q)>0$ solve
$S(q)^6|1-q|^{1/2}+S(q)^8=1$. The explicit smooth solid-torus
chart of the target is
\[
 \Phi_0(q,\vartheta)=
 \bigl(S(q)^3(1-q)^{1/4}e^{6\pi i\vartheta},
                         S(q)^4e^{8\pi i\vartheta}\bigr).
\]
It is a diffeomorphism onto a neighbourhood of the regular
cusp knot. Indeed its inverse has
$q=1-z_1^4/z_2^3$ and
$e^{2\pi i\vartheta}=z_2(1-q)^{1/4}/(S(q)z_1)$;
all factors are nonzero there. Define the replacement on $V$
by
\[
 \mathcal G(x)=
 \Phi_0\bigl(q(x),g(x)-\operatorname{Re}\kappa_0(q(x))\bigr).
\]
It agrees exactly with \eqref{push:eq:C13-weighted-map} on the outer
collar by \eqref{push:eq:C13-cusp-gauge}, and hence glues with the
ordinary and finite maps already constructed. Smoothness and
$\delta$ invariance hold upstairs on every piece. The first
coordinate of the solid-torus chart proves that it still covers
$f$. By \cref{push:src:C.3.12} its new cusp leaves cannot be the original
translational leaves on every punctured fibre; that change is
an explicit part of the construction.

\item Finally the knot $q=0$ in the target is
$z_2^3=z_1^4$, parametrized with positive orientation by the
weighted circle $(e^{3i\phi},e^{4i\phi})$ with the fixed positive
radii prescribed by $S(0)$. It is the positive $(3,4)$ torus
knot. For a small fixed $q\ne0$, along the nearby fibre
\[
 (z_2^3-z_1^4)\circ\Phi_0(q,\vartheta)
                  =q S(q)^{12}e^{24\pi i\vartheta}.
\]
The argument therefore has degree $12$. The function
$z_2^3-z_1^4$ has a simple complex-normal zero along the
knot in $S^3$, so its argument represents the positive
meridian class in the knot complement. This degree is its
linking number with the knot. The orientation is the one
already matched to positive $\gamma$ in
\eqref{push:eq:C13-weighted-map}. The computation establishes the
three-dimensional push-off datum. The normal-line comparison is
proved in \cref{push:src:C.3.20,push:src:C.3.21,push:src:C.3.22}.

\end{enumerate}
\end{proof}

\begin{proposition}[The cusp-link homology map]\hypertarget{tag-031N}{}\label{push:src:C.3.16}
\StatementRecord{push:src:C.3.16}{proved}{031N}{\SeriesRef{push:src:C.3.13}, \SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.7}}

Orient the central orbit cycle $H=W/S^1_\delta\subset Q=X_c/S^1_\delta$
by the complex $q$-normal orientation, where $q=1/t$ near the cusp.
Use the marked positive period $\gamma$ and the transverse
$q$-meridian of \cref{push:src:C.3.13}. Then
\[
 H_1(Q\setminus H;\Z)=\Z,
 \qquad \operatorname{lk}(\gamma,H)=12.
\]
More precisely, write the cusp orbit link as
$L=S^1_\gamma\times\operatorname{Nil}^3(u,w,q)$, with the integral
basis $(\gamma,u,q)$ of $H_1(L;\Z)$ fixed in \cref{push:src:C.3.13}. The inclusion
homomorphism is
\[
 H_1(L;\Z)\longrightarrow H_1(Q\setminus H;\Z),
 \qquad (a,b,c)\longmapsto 12a+c,
\]
where the target generator is the positive meridian of $H$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item By \cref{push:src:C.3.14}, $Q$ is the standard smooth five-sphere. The finite
normalization pushout in \cref{push:src:C.3.7} makes $H$ a compact, locally
contractible space, and gives $H^3(H;\Z)=\Z$. Its oriented
normalization has degree one at a generic smooth point; identification
along the conductor, of dimension at most two, does not change the
top-dimensional fundamental cycle. Thus $H$ has the multiplicity-one
oriented fundamental cycle specified in the statement. Integral
Alexander duality gives
\[
 \widetilde H_1(Q\setminus H;\Z)
 \simeq \widetilde H^3(H;\Z)=\Z.
\]
The local positive meridian at any generic smooth point pairs to one
with that fundamental cycle and therefore represents the indicated
primitive generator.

\item Let $\overline G:Q\to S^3$ be the continuous descent of the smooth
$S^1_\delta$-invariant map constructed in \cref{push:src:C.3.13}, and write its two
complex coordinate functions as $G_1,G_2$. Define the globally
single-valued continuous complex function
\[
 h=G_2^3-G_1^4.
\]
Since the weighted target map is
$p(z_1,z_2)=z_2^3/(z_2^3-z_1^4)$ and
$p\circ\overline G=\overline f$, the zero set of $h$ is exactly $H$.
In the cusp solid-torus formula of \cref{push:src:C.3.13}, it is explicitly
\[
 h=q\,S(q)^{12}\exp(24\pi i\vartheta),\qquad
 \vartheta=g-\operatorname{Re}\kappa_0(q),
\]
where $S(q)>0$, $g$ is circle-valued, and $\kappa_0$ is a
single-valued holomorphic function on the cusp disc. The factor
multiplying $q$ is a continuous nowhere-zero function. Hence on a
small positive normal circle at a generic smooth point of $H$, the
map $h/|h|$ has degree $+1$. It follows that
\[
 [h/|h|]\in H^1(Q\setminus H;\Z)
\]
is exactly the integral meridian, or linking, class. This argument
requires only continuity of the descended map at fixed points; it
uses the continuous descended map constructed above.

\item On the outer cusp collar the extension $g$ equals the raw marked
character $\theta$. Traversing the positive $\gamma$ period changes
$\theta$ by one, while $q$ and the other torus coordinates stay fixed.
The displayed formula for $h$ consequently has argument degree
$12$ on that loop. A traversal of $u$ changes neither $q$ nor
$\theta$, and has degree zero. Finally, the positive
transverse meridian is the section $z_1=z_2=1$ of \cref{push:src:C.3.13}. On it
$\theta=0$ identically, so
\[
 \frac{h}{|h|}
 =\frac{q}{|q|}\exp\bigl(-24\pi i\operatorname{Re}\kappa_0(q)\bigr).
\]
The second factor extends over the whole disc and has degree zero.
The meridian therefore has degree one. These three evaluations give
the asserted inclusion homomorphism. The commutator direction $w$
is already zero in $H_1(L;\Z)$.

\item The function $h$ used above is defined on all of $Q$ and
has the required zero set. The meromorphic coordinate $q$ has
poles: on their complement, its argument records the difference
of the zero-fibre and pole-fibre meridians. The global function
$h$ therefore fixes the meridian homomorphism on the whole
complement, and gives the stated linking value $12$.

\end{enumerate}
\end{proof}

\subsection{Relative tangent and line pairings}

\begin{proposition}[A Seifert-page four-manifold and its stable framing]\hypertarget{tag-031P}{}\label{push:src:C.3.18}
\StatementRecord{push:src:C.3.18}{proved}{031P}{\SeriesRef{push:src:C.3.13}, \SeriesRef{push:src:C.3.17}}

There is a smooth genus-one Lefschetz fibration
\[
 \mathfrak g:Q\simeq S^5\longrightarrow S^3
\]
whose critical set is a circle mapping bijectively to the positive
$(3,4)$ knot
\[
 K=\{z_2^3-z_1^4=0\}\subset S^3.
\]
It agrees on the exterior and the outer cusp collar with the
torus quotient of \cref{push:src:C.3.13}. In particular, the inverse image
of a nearby positive weighted circle $K'$ is the marked
three-torus $T$ with periods $(\gamma,u,w)$.

This three-torus bounds an embedded compact four-manifold
$M\subset Q$ carrying a positive genus-one Lefschetz fibration
over a Seifert surface of $K'$, with exactly twelve nodal critical
points. Its Euler number is $12$. Give $M$ its Lefschetz complex
orientation and its boundary the induced orientation, which in
the marked period convention is $(\gamma,w,u)$. Let
$\mathfrak f_{\mathrm{aff}}$ be the stable boundary frame consisting
of the three period directions and the two real $q$-normal
directions, with a fixed ordering consistent with the ambient
orientation. Relative to this affine frame,
\[
 \left\langle p_1(TM\oplus\R,\mathfrak f_{\mathrm{aff}}),
                   [M,\partial M]\right\rangle=-24.
\]
Equivalently, its transgression is $+24$ when the boundary
three-torus is oriented by the ordered basis $(\gamma,u,w)$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item On the complement of the cusp body, the descended map of \cref{push:src:C.3.13}
is a smooth two-torus bundle: on an ordinary chart it is the
quotient by the two residual real period directions $u,w$,
and the finite root charts give the same submersion after their
free finite quotients. The explicit finite gauges in \cref{push:src:C.3.13}
ensure that this includes the two exceptional weighted circles
in the target.

\item Use the marked product of \cref{push:src:C.3.17} on the cusp body.
Write $q_0$ for its original Mumford coordinate and
$q_{E,0}:E_{I_1}\to\Delta_0$ for the zero-unit nodal projection.
The coordinate used in \cref{push:src:C.3.13} is
\[
 q=1/t=h(q_0),\qquad h(0)=0,\qquad h'(0)\ne0,
\]
where $h(q_0)/q_0$ is the nonvanishing holomorphic unit.
Shrink the discs so that $h$ has a holomorphic inverse, and put
$q_E=h\circ q_{E,0}$. Choose the product circle coordinate by
the second Tate identity section $z_2=1$ and the extending
circle action. On the outer collar it is exactly the marked
character $\theta$: the section has value zero and the action
is the $\gamma$ translation. The prescribed period
transport in \cref{push:src:C.3.17} preserves the original $q_0$
and these real period coefficients there. Consequently
$q_E=h(q_0)=q$ on the full fixed overlap, and the map
\[
 (x,\theta)\longmapsto
 \Phi_0\bigl(q_E(x),\theta-\operatorname{Re}\kappa_0(q_E(x))\bigr)
\]
agrees exactly with the exterior map. Here $\Phi_0,\kappa_0$
are the solid-torus coordinates of \cref{push:src:C.3.13}.
The displayed equality on the full overlap glues the two maps smoothly.

The base change also retains the positive nodal model by an
explicit source coordinate map. In a chart $q_{E,0}=xy$, write
$h(s)=sU(s)$ with $U$ a holomorphic nonvanishing unit and set
\[
 X=x,\qquad Y=yU(xy).
\]
Then $XY=h(xy)=q_E$. Its inverse is
\[
 x=X,\qquad y=Y/U\bigl(h^{-1}(XY)\bigr).
\]
Both maps are holomorphic and preserve the complex orientation.
The circle change
$\vartheta=\theta-\operatorname{Re}\kappa_0(q_E)$ has inverse
$\theta=\vartheta+\operatorname{Re}\kappa_0(XY)$.
Thus, after the displayed source changes and the target chart
$\Phi_0^{-1}$, the local map is exactly
\[
 (X,Y,\vartheta)\longmapsto(XY,\vartheta).
\]
There is one positive nodal degeneration over each point of $K$
and no other critical point. This constructs the map from the
marked collar, using the displayed local nodal expression
$(XY,\vartheta)$ in the cusp body.

\item Choose $0<\epsilon\ll1$ and put
\[
 K'=\{(1-\epsilon)z_2^3-z_1^4=0\}\subset S^3,
 \qquad F_\epsilon=(1-\epsilon)z_2^3-z_1^4.
\]
Then $K'$ is the positive weighted circle $q=\epsilon$ in
the collar coordinates. The weighted circle field
$(z_1,z_2)\mapsto(e^{6\pi it}z_1,e^{8\pi it}z_2)$ satisfies
\[
 F_\epsilon(t\cdot z)=e^{24\pi it}F_\epsilon(z).
\]
Hence $\arg F_\epsilon$ is a submersion off $K'$. The closure
of one of its pages is a smooth compact oriented Seifert
surface $\Sigma'$ with boundary $K'$: the polynomial has a
simple complex normal zero along the link, which gives the
usual smooth half-plane collar of a page. Its fibres are
connected, since the normal meridian has argument degree one.
On the critical knot $K$,
\[
 F_\epsilon=-\epsilon z_2^3.
\]
Its argument increases twelve times along the positive weighted
parameter. Every page therefore meets $K$ transversely in
exactly twelve points, all with positive local intersection.

\item Set $M=\mathfrak g^{-1}(\Sigma')$. The displayed local nodal
model and transversality of $\Sigma'$ to the critical circle
show that $M$ is a smooth embedded compact four-manifold with
boundary $\mathfrak g^{-1}(K')$. The restriction to $M$ is a
positive genus-one Lefschetz fibration over $\Sigma'$ with
twelve critical points. A smooth torus has Euler number zero,
and an $I_1$ fibre has Euler number one. Stratification over
these twelve values therefore gives $\chi(M)=12$.

\item We next specify the boundary framing whose characteristic number
is computed. Choose a fibrewise complex structure on the regular
two-tori, compatible with their affine markings, and the usual
complex structure in the nodal charts. Such choices glue: on
the intervening collars the marked elliptic upper half-plane
is contractible. Choose a complex structure on $\Sigma'$ and
a compatible horizontal distribution. These give an almost
complex structure on $M$, equal to the standard nodal structure
near its critical points. Along $\partial M$, its vertical
complex tangent is framed by the translation vector dual to
the elliptic one-form with $w$-period one. Frame its horizontal
complex line by a lift of the outward normal of $\Sigma'$;
the associated real imaginary direction is the positive
boundary tangent. Denote this complex frame by $\mathfrak f_C$.

\item For completeness, the relative determinant class is pulled
back from the base. On a regular fibre its nonzero holomorphic
one-forms form a line $\lambda$, and evaluation identifies
the relative canonical line with the pullback of $\lambda$.
This remains true through each nodal chart: for $t=xy$ the
relative form is $dx/x=-dy/y$, and wedging with $dt$ gives
a nowhere-zero multiple of $dx\wedge dy$. Thus, as complex
line bundles,
\[
 \det(TM,J)\simeq\pi^*(T\Sigma'\otimes\lambda^{-1}).
\]
The determinant trivialization given by $\mathfrak f_C$
is the pullback of the corresponding base trivialization along
$\partial\Sigma'$. Therefore for some
$\beta\in H^2(\Sigma',\partial\Sigma';\Z)$,
\[
 c_1(TM,\mathfrak f_C)=\pi^*\beta,
 \qquad c_1(TM,\mathfrak f_C)^2=0.
\]
This evaluation argument uses the fibrewise elliptic structures
and the positive nodal charts, with the displayed base pullback
and its boundary trivialization.

\item The horizontal vector in $\mathfrak f_C$ points outwards on
the boundary. The relative top Chern class is therefore the
relative Euler class for an outward-pointing vector, and
Poincar\'e--Hopf gives
\[
 \langle c_2(TM,\mathfrak f_C),[M,\partial M]\rangle
 =\chi(M)=12.
\]
The relative characteristic-class identity now gives
\[
 \langle p_1(TM,\mathfrak f_C),[M,\partial M]\rangle
 =\langle c_1^2-2c_2,[M,\partial M]\rangle=-24.
\]

\item We finally compare this frame with the annular one.
On the target collar the exact formulas of \cref{push:src:C.3.13} give
\[
 F_\epsilon=(q-\epsilon)S(q)^{12}
              \exp(24\pi i\vartheta),
 \qquad\vartheta=\theta-\operatorname{Re}\kappa_0(q).
\]
Along $q=\epsilon$, the inward normal ray of the chosen page
therefore has $q$-angle equal to a constant minus $12\theta$.
Its complementary normal line in $S^3$ rotates by the same
angle. Add the pullback of that normal real line to $TM$,
identifying $TM\oplus\R$ with $TQ|_M$ after a horizontal
choice. On the boundary, the complex vertical translation
frame and the positive $\gamma$ tangent are the marked
period frame. The two remaining real vectors differ from
the fixed real and imaginary $q$ directions by a rotation
of winding $-12$ as $\gamma$ traverses the circle. Changes
of horizontal lifts add only contractible shear matrices.
Thus the stable frame comparison, up to fixed ordering, is
\[
 \operatorname{diag}\bigl(I_3,R_{-24\pi\theta}\bigr):
 T^3\longrightarrow SO(5).
\]
It factors through the $\gamma$ circle and is nullhomotopic,
since $\pi_1(SO(5))=\Z/2$ and twelve is even. Consequently
the relative first Pontryagin number is unchanged when
$\mathfrak f_C\oplus1$ is replaced by
$\mathfrak f_{\mathrm{aff}}$.

\item For the orientation convention, the elliptic complex orientation
is $(w,u)$, because its marked periods are $1,\tau$ with
$\operatorname{Im}\tau>0$. The outward-first boundary convention
for the Lefschetz orientation therefore orients the boundary
by $(\gamma,w,u)$. Reversing this to $(\gamma,u,w)$ reverses
the transgression sign, giving the equivalent $+24$ convention
stated above.

\item The four-manifold $M$ has boundary $T$. Its fundamental
chain cannot lie entirely in $\overline V$, because
\cref{push:src:C.3.17} makes $[T]$ primitive and nonzero there.
The relative Pontryagin number computed above uses the specified
affine stable frame on this boundary.

\end{enumerate}
\end{proof}

\begin{proposition}[The cap Pontryagin pairing]\hypertarget{tag-031Q}{}\label{push:src:C.3.19}
\StatementRecord{push:src:C.3.19}{proved}{031Q}{\SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.18}}

For the cap $M_\psi$ and meridian class $x$ of \cref{push:src:C.3.14},
\[
 \bigl|\langle p_1(M_\psi)x,[M_\psi]\rangle\bigr|=24.
\]
Thus the framing coordinate $\beta'$ in Wall's convention has
$|\beta'|=6$. 
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We use the cohomology suspension of the universal class
$p_1$, denoted $s(p_1)\in H^3(SO;\Z)$, with the clutching
convention fixed once throughout. 
All computations below may first be made in real cohomology;
they determine the integral characteristic number, and torsion
cannot contribute to its pairing.

\item Write $N=S^2\times D^4$ and $Y=\partial N=S^2\times S^3$,
so that the cap is $N\cup_{\widetilde\psi}(-N)$. Choose a
stable tangent frame on $N$. Its restriction supplies a stable
frame on the outer copy $P=S^2\times D^3\subset Y$. The
stable frame on $Q=S^5$, restricted to $P$, is homotopic to
this one: the difference is a map $P\to SO$, and
$P\simeq S^2$ while $\pi_2(SO)=0$. Thus the frame comparison
period obtained in \cref{push:src:C.3.18} is also the one computed from the
chosen frame on $N$.

\item Let $\mathcal A=L\times I\subset P$ be the annular support,
where
\[
 L=S^1_\gamma\times\operatorname{Nil}^3(u,w,q).
\]
Use a global affine nilmanifold frame on $\mathcal A$.
The nontrivial $q$-monodromy in $u,w$ is accounted for by
the invariant nilmanifold frame; on any fixed $q$-angle
three-torus it differs from the marked period frame only
by a constant triangular change. Translation in $\gamma$
preserves this global frame. Let
$A:\mathcal A\to SO$ be the stable change-of-frame map
from this frame to the restricted global frame.

\item In the affine frame, the derivative of the annular map
$(r,p)\mapsto(r,\rho_{\chi(r)}p)$ is the identity plus
the single shear $\chi'(r)\,dr\otimes\partial_\gamma$.
Multiplying the shear by a parameter from one to zero
contracts it to the identity through invertible matrices,
fixed on both end collars. Therefore the derivative
clutching map is homotopic, relative to the complement of
$\mathcal A$, to
\[
 G(r,p)=A(r,\rho_{\chi(r)}p)^{-1}A(r,p).
\]
At both ends $G=1$, since the translation is respectively
zero or a full period. Replacing $A(r,p)$ by its restriction
to one middle slice gives a homotopy of $G$ relative to
these ends. We may consequently write $A=A(p)$.

\item The Mayer--Vietoris clutching formula gives
\[
 p_1(M_\psi)=\delta\bigl(G^*s(p_1)\bigr),
\]
where $G$ is extended by the identity on the rest of $Y$.
With the boundary orientation associated to this connecting
map, its cup-product pairing is exactly
\[
 \langle p_1(M_\psi)x,[M_\psi]\rangle
 =\langle G^*s(p_1)\smile x|_Y,[Y]\rangle.
\]
Equivalently this is the relative pairing on
$(\mathcal A,\partial\mathcal A)$. Changing a global
clutching orientation reverses both associated signs;
we will retain the absolute value in the numerical conclusion.

\item We calculate this relative class explicitly. Define
\[
 \Gamma:S^1\times L\longrightarrow SO,
 \qquad\Gamma(t,p)=A(\rho_t p)^{-1}A(p).
\]
It is the identity on $\{0\}\times L$. The suspension
$s(p_1)$ is primitive under multiplication. Slanting its
pullback by the oriented $t$-circle therefore gives
\[
 \int_{S^1}\Gamma^*s(p_1)
 =-\int_{S^1}\rho^*\bigl(A^*s(p_1)\bigr)
 \quad\hbox{in }H^2(L;\R).
\]
There is no additional relative lift ambiguity here:
restriction $H^2(S^1\times L)\to H^2(\{0\}\times L)$
is surjective. Thus $H^3(S^1\times L,\{0\}\times L)$
is exactly the degree-two slant summand. Pulling back by
$t=\chi(r)$ identifies the relative annular class with
the suspension of the right-hand side. This is the
relative trace calculation, including the full-period
endpoint; an absolute equality on $\mathcal A$ alone
would not suffice.

\item Put $g=\theta_\gamma$ and $a=\arg q/(2\pi)$, retaining
both positive marked periods. The coefficient deck of the principal $\delta$ bundle is
\[
 (g,u,w,d,a)\longmapsto(g,u,w-u,d+g,a+1),
\]
where positive $\delta$ translation adds to $d$. Thus the real
connection
\[
 \eta=\mathrm d d-a\,\mathrm d g,
 \qquad \mathrm d\eta=dg\wedge da,
\]
is invariant, and $\eta(\partial_d)=1$.
We use the following associated-line character.
For the positive coefficient line the equivalence is
\[
 (p\exp(2\pi i t),z)\sim(p,\exp(2\pi i t)z),
\]
so that $p\mapsto[p,1]$ is its positive unit-vector map.
A local unit frame has connection $2\pi i\eta$; with
$c_1=-F/(2\pi i)$ this gives
\[
 e=x|_L=-[dg\wedge da].
\]
The same sign follows from the coefficient seam: the $d=0$
frame at $a=1$ is $\exp(-2\pi i g)$ times the transported
$d=0$ frame at $a=0$. In particular the integral coefficient
has absolute value one and there is no additional component.
For completeness, the opposite character is related on nonzero
vectors by the exact dual map $D(v)(v)=1$, which satisfies
$D(cv)=c^{-1}D(v)$. It negates $c_1$ and hence the entire
Pontryagin pairing; it does not change its absolute value.
The calculation below uses this positive coefficient line.
Its overall sign is the comparison with the oriented cap gluing.

\item Decompose the real cohomology class
$\alpha=A^*s(p_1)$ using $L=S^1_g\times\operatorname{Nil}^3$:
\[
 \alpha=dg\smile\beta+\alpha_0,
 \qquad\beta\in H^2(\operatorname{Nil}^3;\R),\quad
 \alpha_0\in H^3(\operatorname{Nil}^3;\R).
\]
Translation in $g$ has trace $\beta$. Therefore the preceding
relative calculation and the cup pairing reduce, with a
fixed orientation sign, to
\[
 \pm\int_L dg\wedge da\wedge\beta
 =\pm\int_{T^2_{u,w}}\beta
 =\pm\int_{T^3_{\gamma,u,w}}A^*s(p_1).
\]
The first equality on the right is integration over the
mapping-torus base, with its fibre orientation. Components
of $\beta$ containing $da$, and the component $\alpha_0$,
give zero. This proves that there are no unaccounted
cross terms in the cap pairing.

\item Finally, the last integral is the relative stable-frame
Pontryagin defect of \cref{push:src:C.3.18}, with at most the inverse
change-of-frame and orientation signs. Its absolute value
is $24$. Hence the cap pairing has absolute value $24$.
Wall's exact formula $\langle p_1x,[M_\psi]\rangle=4\beta'$
from \cref{push:src:C.3.14} gives $|\beta'|=6$, as asserted.

\end{enumerate}
\end{proof}

\begin{proposition}[The cubic pairing and the relative line square]\hypertarget{tag-031S}{}\label{push:src:C.3.20}
\StatementRecord{push:src:C.3.20}{proved}{031S}{\SeriesRef{push:src:C.3.18}, \SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.17}, \SeriesRef{push:src:C.3.16}; \citet[Section 3, Propositions 3.2 and 3.8]{ChernSimons1974E}}

The four-manifold in \cref{push:src:C.3.18} can be chosen disjoint from the fixed
sphere. Write it as $M\subset P$, retain its Lefschetz orientation,
and let $\mathcal L$ be the principal $\delta$ circle bundle
on $P$, regarded as a complex line bundle. Its restriction to
$\partial M=T_{\gamma uw}$ is trivial. Put
\[
 s_\delta=\langle c_1(\mathcal L|_M,\mathrm{triv})^2,
                         [M,\partial M]\rangle.
\]
This integer is independent of the choice of boundary trivialization.
For the cap of \cref{push:src:C.3.14}, there is one overall sign $\epsilon_{\rm cap}$,
coming from its comparison with the oriented cut-and-reglue trace,
such that
\[
 k_\psi=\epsilon_{\rm cap}\,3s_\delta.
\]
The same relative square, with the compatible Hopf-meridian
orientation, is the linking coefficient of the marked
$\delta=0$ lift of $T_{\gamma uw}$ in $X\setminus F\simeq S^3$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item First we arrange the claimed disjointness. In the marked product
of \cref{push:src:C.3.17}, the section of the second Tate family avoids $F$.
Consequently the product circle coordinate of the compact sphere
$F$ has image in a compact proper arc of $S^1\setminus\{0\}$.
An orientation-preserving reparametrization of this circle can
compress that arc to length less than $1/12$. Perform this
reparametrization over a neighbourhood of the central first
elliptic fibre, interpolate through circle diffeomorphisms to the
identity, and leave the outer collar fixed. This changes only the
interior circle coordinate and the extending action, not the
annular endpoint $\psi$ or its boundary marking.

\item Rebuild the map of \cref{push:src:C.3.18} with this coordinate. The twelve
intersection parameters of one Milnor page with the critical
knot are equally spaced in the product circle. Choose the phase
of the page so that all twelve avoid the compressed arc.
Since $F$ lies over the central elliptic fibre, the inverse image
$M$ of this page is now disjoint from $F$. It has the same
boundary, twelve positive nodes, orientation and affine frame
as in \cref{push:src:C.3.18}. Shrink the deleted fixed tube so that $M\subset P$.

\item Let $g,u,w$ denote the marked circle coordinates on a positive
real regular cusp fibre, let $a=\arg(q)/(2\pi)$ be its positive
normalized angle, and let $r=|q|$. Coefficient coordinates have deck rule
\[
 (g,u,w,d,a)\longmapsto(g,u,w-u,d+g,a+1).
\]
The principal connection is $\alpha=dd-a\,dg$, with
$\alpha(\partial_d)=1$ and curvature $E=d\alpha=dg\wedge da$.
Retain the positive coefficient-line relation
$(p\exp(2\pi i t),z)\sim(p,\exp(2\pi i t)z)$.
Its unit-vector map is $p\mapsto[p,1]$, so the local unitary
connection is $2\pi i\alpha$ and its first Chern form is
\[
 C=-E.
\]
The same sign follows from the $d=0$ seam frame
$\exp(-2\pi i g)$ at $a=1$. Thus $C^2=E^2$ and $C^3=-E^3$.
Choose a global principal connection agreeing with $\alpha$
on the annular collar and with the Hopf connection near
$\partial P$. Connections are an affine space over basic
one-forms, so a partition of unity gives this exact prescription.
Near $\partial P$ its curvature is pulled back from the normal
two-sphere, hence $E^2=0$ there. Since $H^4(P)=H^3(P)=0$,
there is a three-form $B$ with $dB=E^2$, unique up to an exact
form. The boundary collar has $H^3=0$, so its closed restriction
is $dA$ for a two-form $A$; subtracting $d(\xi A)$ for a collar
cutoff makes $B$ zero on a smaller boundary collar.

\item The line bundle on the positive real torus is trivialized by
the marked $d=0$ section. On that torus the displayed connection
is zero in this section. Hence relative Chern--Weil theory and
Stokes' theorem give, with $\partial M=-T_{\gamma uw}$,
\[
 s_\delta=\int_M E^2
          =-\int_{T_{\gamma uw}}B.
\]
Changing the trivialization changes the relative Chern class by
the connecting image of $H^1(\partial M;\Z)$. Such a class is
in the radical of the relative intersection pairing: its
pairing with a relative class is the boundary pairing with the
restriction of that class's absolute image, which is zero here.
Products of two connecting classes are zero as well. Thus the
square is independent of the boundary gauge.

\item Double $P$ to $B_5=\partial N$ and extend the specified map and
lift by identity on the second half. Apply the annular bordism
of \cref{push:src:C.3.26}. Its line gluing is this lift; its stable
tangent maps use the outward normal, and its collar absorption maps
are increasing. It compares the cap pairings with the mapping-torus
pairings by one sign $\epsilon_{\rm cap}$, with the fibre-first
orientation $\operatorname{or}(B_5)\wedge dt$. Both pairings vanish
on the identity cap and identity mapping torus, as proved there.
Extend the chosen connection to the inner $P$ by its
Hopf connection. Since $B=0$ on the common collar and $E^2=0$
on that inner half, extending $B$ there by zero gives
$dB=E^2$ on $B_5$.

\item On the annulus $\psi:g\mapsto g+\chi(r)$, where $\chi$ decreases
from one to zero. Consequently
\[
 \Delta=\psi^*E-E=d\chi\wedge da.
\]
There is a global one-form $\eta$ with $d\eta=\Delta$ whose
annular value is
\[
 \eta=-(1-\chi)\,da-12\,dg.
\]
Indeed the outer value $-(da+12\,dg)$ extends as a closed form
over the exterior by \cref{push:src:C.3.16}, while the inner value $-12\,dg$
extends over the product cusp by \cref{push:src:C.3.17}. Closed representatives
can be made to agree exactly on collars by subtracting exact
forms. An exact correction makes $\eta$ zero near $\partial P$,
since this boundary has $H^1=0$. This correction does not affect
any integral below, as $B$ vanishes there.

\item We use the lift in the characteristic-form
transgression of \citet[Section~3, Propositions~3.2 and~3.8, pp.~52--54]{ChernSimons1974E}.
If $\widehat\Phi$ is the specified principal-circle lift, write
\[
 \widehat\Phi^*\alpha-\alpha=\pi^*\nu.
\]
The difference is a global basic form: both connections are
invariant and take value one on the positive vertical generator.
It satisfies $d\nu=\Delta$. Extend the auxiliary form $\eta$
of the preceding item by zero to the inner half of $B_5$.
Then $\nu-\eta$ is closed, and $H^1(B_5;\R)=0$ gives a
single-valued function $h$ with $\nu-\eta=dh$. We use this
identity in the integral for the mapping-torus line with
clutching lift $\widehat\Phi$.
Choose a smooth $f:[0,1]\to[0,1]$, constant zero and one on
its end collars. The connection $\alpha+f(t)\nu$ has its endpoints related by $\widehat\Phi$, and so descends to the
mapping-torus line. Its Chern form is
\[
 \widetilde C=-\bigl(E+f(t)\Delta+f'(t)dt\wedge\nu\bigr).
\]
With the fibre-first mapping-torus orientation just fixed,
moving $dt$ past a five-form contributes minus one. This and
the coefficient-line minus sign give
\[
 \int_{T_\psi}\widetilde C^{\,3}
 =\int_{B_5}\nu\wedge(3E^2+3E\Delta+\Delta^2)
 =3\int_{B_5}\nu\wedge E^2
 =3\int_P\eta\wedge E^2.
\]
Here $E\Delta=\Delta^2=0$ on the support of $\Delta$, because
both factors contain $da$; off that support $\Delta=0$.
The exact correction contributes
$\int_{B_5}dh\wedge E^2=\int_{B_5}d(hE^2)=0$.
No vanishing of $\nu$ on the identity regions is assumed.
Since $d(\eta\wedge B)=\Delta\wedge B-\eta\wedge E^2$
and $B$ is zero on the boundary collar, the last displayed
quantity is $3\int_P\Delta\wedge B$.
For the orientation comparison use the zero-unit period
coordinates
\[
 \zeta_1=w+s u,\qquad \zeta_2=d-sg,\qquad s=a+ib,\quad b>0.
\]
Their real Jacobian in the order $(d,g,u,w)$ is $+b^2$.
The inverse is
$u=\operatorname{Im}\zeta_1/b$,
$w=\operatorname{Re}\zeta_1-a u$,
$g=-\operatorname{Im}\zeta_2/b$,
$d=\operatorname{Re}\zeta_2+a g$.
The positive polar Jacobian for $q$ and the positive $\delta$
direction first give the orbit order
$dg\wedge du\wedge dw\wedge dr\wedge da$.
The period deformation preserves this orientation
through its equivariant flow.
By \cref{push:src:C.3.18}, the boundary orientation is
$(g,w,u)$, so $\partial M=-T_{\gamma,u,w}$.
The nil deck $(u,w)\mapsto(u,w-u)$ has determinant one,
and the closed form $B$ has the same period on every torus
fibre of the annulus. Consequently
\[
 \int_P d\chi\wedge da\wedge B
 =-\int_{T_{\gamma,u,w}}B=s_\delta,
 \qquad
 \int_{T_\psi}\widetilde C^{\,3}=3s_\delta.
\]
The bordism with the fixed orientation
therefore gives $k_\psi=\epsilon_{\rm cap}3s_\delta$.
The same $\epsilon_{\rm cap}$ compares $p_1x$, since both
are characteristic classes of the same tangent and line bundles
over that bordism.

\item Finally, on the total circle bundle over $P$ put
\[
 \Theta=-\alpha\wedge\pi^*E+\pi^*B.
\]
It is closed, since $dB=E^2$. Let $K_c$ be its Hopf meridian
oriented by positive $\delta$ followed by the two-sphere
orientation for which $\int c_1(\mathcal L)=1$.
The pullback of $B$ to that meridian is zero, and fibre
integration gives $\int_{K_c}\Theta=-\int E=1$.
The free linear model has the maps
$(z,y)\mapsto(z/|z|,y)$ and
$(v,y)\mapsto(\sqrt{1-|y|^2}\,v,y)$ between its free part
and $S^3\times\operatorname{int}D^3$.
The scalar-weight identification in \cref{push:src:C.3.14}
retains the positive circle and gives these maps on the bundle. Contracting the $D^3$ factor proves that this period
normalizes the integral generator of $H^3(X\setminus F;\Z)$.
On the lift of the boundary-oriented torus, the relative
Chern--Weil formula gives
\[
 \int_{\widetilde{\partial M}}\Theta
 =\int_M C^2-\int_{\partial M}\alpha\wedge d\alpha
 =s_\delta.
\]
For the marked section $d=0$ the boundary connection is zero,
so this also follows directly from Stokes.
To state the coefficient in the printed marked order, set
$K_{\rm mark}=-K_c$. The identity maps of the underlying
torus and Hopf sphere, with the displayed source and target
orientations, each have degree $-1$:
$\partial M=-T_{\gamma,u,w}$ and $K_{\rm mark}=-K_c$.
Thus $[\widetilde{\partial M}]=s_\delta[K_c]$ is precisely
$[\widetilde T_{\gamma,u,w}]=s_\delta[K_{\rm mark}]$.
Equivalently the closed form
$\Omega=-\Theta=\alpha\wedge\pi^*E-\pi^*B$
has integral one on $K_{\rm mark}$ and integral
$-\int_{T_{\gamma,u,w}}B=s_\delta$ on the marked lift.
These simultaneous orientation reversals give the Hopf-meridian
convention for the positive coefficient line. The dual-line map
$D(v)(v)=1$, $D(cv)=c^{-1}D(v)$ sends its Chern class to
$-c_1$ and preserves the relative square.

\end{enumerate}
\end{proof}

\begin{proposition}[The relative square of the circle line]\hypertarget{tag-031T}{}\label{push:src:C.3.21}
\StatementRecord{push:src:C.3.21}{proved}{031T}{\SeriesRef{push:src:C.3.20}, \SeriesRef{push:src:C.3.18}}

For the four-manifold and line bundle in \cref{push:src:C.3.20},
\[
 s_\delta=-2.
\]
The proof computes the square through the relative Picard
section of the circle bundle.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first identify the base precisely. On the Milnor page used in
\cref{push:src:C.3.18}, choose its phase so that
$F_\epsilon=(1-\epsilon)z_2^3-z_1^4$ is positive real.
Positive weighted rescaling identifies its interior with
\[
 C^\circ:\quad b^3=a^4+1,
 \qquad
 a=\frac{z_1}{F_\epsilon^{1/4}},\qquad
 b=\frac{(1-\epsilon)^{1/3}z_2}{F_\epsilon^{1/3}}.
\]
Conversely, every point of this affine curve has a unique
positive weighted rescaling to the unit three-sphere. A different
page phase changes this by constant complex factors and gives
the same marked cover. The compactification $C$ has genus three
and one point at infinity. Its map to the original
$t$-line is
\[
 t_\epsilon=\frac{a^4+1}{1+\epsilon a^4}.
\]
It is ramified with orders three and four over $0$ and $1$,
and with order twelve at the added point over $t=1/\epsilon$.
The twelve points over $t=\infty$ satisfy
$a^4=-1/\epsilon$ and are unramified. The precise comparison
with $t_0=a^4+1$ is the base automorphism
\[
 b_\epsilon(t)=\frac{t}{1-\epsilon+\epsilon t},
 \qquad b_\epsilon^{-1}(t)=\frac{(1-\epsilon)t}{1-\epsilon t},
 \qquad t_\epsilon=b_\epsilon\circ t_0.
\]
For $0<\epsilon\ll1$ the matrix of $b_\epsilon$ is
$\left(\begin{smallmatrix}1&0\\\epsilon&1-\epsilon\end{smallmatrix}\right)$,
with determinant $1-\epsilon\ne0$. Substitution gives
$b_\epsilon^{-1}(b_\epsilon(t))=t=b_\epsilon(b_\epsilon^{-1}(t))$.
Thus these are inverse automorphisms of $\mathbb P^1$. They fix
$0,1$ and send the $t_0$ cusp value $\infty$ to $1/\epsilon$.

\item Keep the product modification inside $|q|<r_0<\epsilon$.
The page equation there has twelve disjoint graph discs
$\theta=\theta_j(q)$, since its derivative in $\theta$ is
twelve. Consequently $M$ consists of twelve nodal elliptic
neighbourhoods attached to an entirely untouched raw torus
quotient. Denote the latter part by $M^\circ$ and its base by
$C_0$; it is the page with these twelve discs removed. It has
nonempty boundary and retracts to a graph.

\item We identify the circle bundle on this unmodified part.
On an ordinary marked chart let $g$ be a real lift of its
$\gamma$ coefficient and set
\[
 \xi=\zeta_1-6\mu g,\qquad
 \eta=\zeta_2-\beta g.
\]
Then $\xi=\tau u+w$ and $\eta=\mu u+d$. Exponentiating
$\eta$ gives the degree-zero line on the first elliptic
torus with multipliers
\[
 (\xi,z)\sim(\xi+\tau,e^{2\pi i\mu}z),\qquad
 (\xi,z)\sim(\xi+1,z).
\]
These are the Poincar\'e multipliers of the original normal
function $P$, up to the single dualization convention for the
associated circle line. The identification is an identification
of the varying fibrewise Picard section. Under a change of marked elliptic periods the maps are
fibrewise affine holomorphic and the line maps are its
semiabelian lifts. The translations may depend smoothly on
$g$.

\item Over the graph base $C_0$, the affine elliptic torsor has a
smooth section. Indeed its obstruction lies in the twisted
group $H^2(C_0,\Lambda)$, which is zero; equivalently use the
sequence from the lattice local system to its real vector
bundle and then to the torus bundle, whose vector-bundle
section sheaf is fine. Identify the torsor with its Jacobian
using such a section. Translation of a degree-zero Poincar\'e
line changes it by a line pulled back from the base. Two
fibrewise holomorphic lines with the same varying Picard
section likewise differ by a base line: their quotient has a
one-dimensional space of fibrewise holomorphic sections and
evaluation trivializes it fibrewise. Since $H^2(C_0;\Z)=0$,
this base line has zero topological Chern class. The class on $M^\circ$ is therefore the Poincar\'e class of
$P\circ t_\epsilon$, up to sign, including its mixed
base--fibre component.

\item The restriction to the complement of the twelve modified
nodes is injective in degree two. By excision and
Poincar\'e--Lefschetz duality, each
local summand of
\[
 H^2(M,M^\circ;\Z)
 \simeq\bigoplus_{j=1}^{12}H^2(E_{I_1},\partial E_{I_1};\Z)
\]
is $\Z$, generated by the Thom class of a regular elliptic
fibre. The regular fibre is primitive in $H_2(E_{I_1};\Z)$,
as its degree-one specialization generates the nodal fibre's
two-cycle. Its image in $H^2(M;\Z)$ is the pullback of the
point class of the base, and is zero because that base has
boundary. The restriction $H^2(M;\Z)\to H^2(M^\circ;\Z)$
is consequently injective.

\item Trim a smaller boundary collar, which does not change the
relative square because its line is trivial, and identify the
remaining annular end of the page with the punctured disc at
the added point of $C$. Fill it by its regular marked
$T^2\times D^2$. The boundary affine torus bundle is
fibrewise complex-trivialized by a path of translations.
After matching the Picard section $P$, a remaining line
identification is a scalar base-line gauge. Thus one can choose
the product-cap Poincar\'e extension whose section is
$P\circ t_\epsilon$ near the added point; the displayed
multipliers are regular there. The line is topologically
trivial on the cap, and its square contribution is zero.
Boundary gauge changes cannot change the relative square, by
\cref{push:src:C.3.20}. Call the resulting
closed smooth genus-one Lefschetz surface $\widehat M$ and its
line $\widehat{\mathcal L}$. Its square is the same relative
square $s_\delta$; the cap contributes zero.

\item We compare the square with the Jacobian by its Leray filtration. Let $j:C^*=C\setminus\{12\text{ nodal values}\}
\hookrightarrow C$ and let $\Lambda=R^1\pi_*\Z|_{C^*}$.
For a nodal elliptic fibre, degree-one specialization identifies
$R^2\pi_*\Z$ with the constant sheaf $\Z$, while degree one
is the invariant subgroup of the unipotent monodromy. Thus
\[
 R^1\pi_*\Z=j_*\Lambda,\qquad R^2\pi_*\Z=\Z.
\]
These sheaves and their fibre intersection pairing agree for
the surface and its Jacobian. The degree-zero class
$c_1(\widehat{\mathcal L})$ lies in the first Leray filtration
step. Its component in
$H^1(C,j_*\Lambda)$ is the connecting class of the varying
Picard section $\pm P$. This holds on $C^*$ by the preceding
multiplier calculation. It holds on all of $C$ because
\[
 H^1(C,j_*\Lambda)\longrightarrow H^1(C^*,\Lambda)
\]
is injective, by the first terms of the Leray sequence for $j$.
Local nodal choices can therefore add only a base-filtration
class; the excision argument gives the same conclusion directly.

\item Multiplicativity of Leray now determines the square. In degree
four its only nonzero graded piece is
$H^2(C,R^2\pi_*\Z)=\Z$. The square of a class in filtration
one is the cup square of its $H^1(C,j_*\Lambda)$ component,
using the fibre intersection pairing. Adding filtration-two
base classes contributes only filtration three or four, both
zero on this base. Hence the square is exactly the
square of the Poincar\'e class on the Jacobian; dualizing the
line does not change it.

\item Finally let $J_\epsilon\to C$ be the relatively minimal
Jacobian obtained by pulling back the original elliptic surface
along $t_\epsilon$. It has the explicit affine model
\[
 Y^2=X^3-3\lambda bX+2\lambda^2a^2,
 \qquad P=(0,-\sqrt2\lambda a),\qquad
 \lambda=1-\epsilon.
\]
Writing $h=1+\epsilon a^4$, the substitution from the original
Weierstrass coordinates is
$x=(ab^2/h)^2X$, $y=(ab^2/h)^3Y$.
The discriminant is
\[
 \Delta=1728\lambda^3(1+\epsilon a^4).
\]
It has twelve simple zeroes on $C^\circ$, and $c_4$ is a unit
at all of them. They are precisely the twelve $I_1$ fibres.
At the unique point at infinity, $a,b$ have pole orders
three and four. Scaling $X,Y$ by a local parameter to orders
two and three gives a regular Weierstrass model whose
discriminant is a unit when $\epsilon\ne0$; the point at
infinity is therefore a good fibre. This also shows that the
fundamental line has degree one, so
$\chi(\mathcal O_{J_\epsilon})=1$.

\item The displayed section $P$ is finite on every affine chart and
also in this integral chart at infinity, hence it is disjoint
from the zero section. At a simple discriminant zero it is a
smooth point of the nodal fibre: a node has $Y=0$, whereas
$a\ne0$ there and $Y(P)=-\sqrt2\lambda a\ne0$.
All singular fibres are irreducible, so there is no component
correction. 

\item The divisor $P-O$ has fibre degree zero and represents the
required relative Picard section, up to a base twist. Both
sections have square $-\chi=-1$ and $P\cdot O=0$. Therefore
\[
 (P-O)^2=-1-1-2(P\cdot O)=-2.
\]
Base twists do not change this square. The Leray
comparison above proves $s_\delta=-2$, as asserted.

\end{enumerate}
\end{proof}

\begin{lemma}[The common orientation of the cap pairings]\hypertarget{tag-031U}{}\label{push:src:C.3.22}
\StatementRecord{push:src:C.3.22}{proved}{031U}{\SeriesRef{push:src:C.3.18}, \SeriesRef{push:src:C.3.20}, \SeriesRef{push:src:C.3.19}}

Retain the relative Pontryagin number
$p_{\mathrm{rel}}=-24$ of \cref{push:src:C.3.18} and the relative
Euler square $s_\delta$ of \cref{push:src:C.3.20}. With the single
cut-and-reglue orientation sign $\epsilon_{\rm cap}$ used
in \cref{push:src:C.3.20}, the two cap pairings satisfy
\[
 \langle p_1(M_\psi)x,[M_\psi]\rangle
       =\epsilon_{\rm cap}\,p_{\mathrm{rel}},
 \qquad
 k_\psi=\epsilon_{\rm cap}\,3s_\delta.
\]
In particular
\[
 J_\psi=\epsilon_{\rm cap}
              \frac{p_{\mathrm{rel}}-12s_\delta}{24}.
\]
\end{lemma}

\begin{proof}
\begin{enumerate}
\item We compare the boundary frame and coordinate clutch by their connections.
For a real orthogonal connection with curvature $F$, use
\[
 p_1(F)=-\frac{\operatorname{tr}(F\wedge F)}{8\pi^2},
 \qquad
 \operatorname{CS}_{p_1}(\omega)
 =-\frac{\operatorname{tr}(\omega\wedge d\omega
                          +\tfrac23\omega^3)}{8\pi^2}.
\]
For $K$ a change of coordinates,
\[
 \operatorname{CS}_{p_1}(K^{-1}dK)
 =\frac{\operatorname{tr}(K^{-1}dK)^3}{24\pi^2}
 =:\tau_{p_1}(K).
\]
This is the suspension used for a mapping torus oriented
with its interval parameter first. Indeed interpolating
the connection from zero to $K^{-1}dK$ gives curvature
$dt\wedge\omega+(t^2-t)\omega^2$, whose first Pontryagin
form integrates in $t$ to the displayed three-form.

\item In contrast, let a boundary frame be
$\mathfrak f=\mathfrak t B$ relative to a global stable
frame $\mathfrak t$. The connection for which
$\mathfrak f$ is parallel has matrix $-dB B^{-1}$ in
the $\mathfrak t$ coordinates. Therefore
\[
 p_1(E,\mathfrak f)[M,\partial M]
 =-\int_{\partial M}\tau_{p_1}(B).
\]
Equivalently, capping the boundary frame by a standard
frame uses the inverse coordinate clutch $B^{-1}$.
The inverse coordinate clutch and the connection computation
give this minus sign.

\item Now use exactly the change-of-frame convention of \cref{push:src:C.3.19}:
\[
 \mathfrak t=\mathfrak f_{\mathrm{aff}} A,
 \qquad
 G=A(\psi p)^{-1}A(p)
\]
after contracting the affine derivative shear. Set
\[
 a_0=\int_{T_{\gamma,u,w}}\tau_{p_1}(A).
\]
Here $B=A^{-1}$ in the boundary-frame formula. Since
the boundary orientation of $M$ is
$\partial M=-T_{\gamma,u,w}$, that formula gives
\[
 p_{\mathrm{rel}}
 =-\int_{\partial M}\tau_{p_1}(A^{-1})
 =-a_0.
\]

\item For the annulus use the orbit orientation
$dg\wedge du\wedge dw\wedge dr\wedge da$ and the
Euler curvature $E=dg\wedge da$, with $\chi$ decreasing
from one to zero as $r$ increases. The relative trace
calculation of \cref{push:src:C.3.19} has representative
\[
 \tau_{p_1}(G)
 =-d\chi\wedge\beta
 \quad\hbox{in relative cohomology},
 \qquad
 \int_{T^2_{u,w}}\beta=a_0.
\]
Consequently
\[
 \int_P\tau_{p_1}(G)\wedge E=-a_0=p_{\mathrm{rel}}.
\]
For example, in the only contributing term the form is
$-a_0\,d\chi\wedge du\wedge dw\wedge dg\wedge da$;
relative to the displayed orbit orientation its coefficient
is $a_0\chi'(r)$, and the integral of $\chi'$ is $-1$.

\item Use the same end-flat interpolation $f$ for the tangent
clutch and the principal connection in \cref{push:src:C.3.20}.
The positive coefficient line there has Chern form
\[
 C=-\bigl(E+f\Delta+f' dt\wedge\nu\bigr).
\]
The coordinate clutch $G$ has Pontryagin representative
$6f'f(1-f)\,dt\wedge\tau_{p_1}(G)$ by the connection computation
above. The $dt\wedge\nu$ term contributes zero to its product
with $C$. Moving $dt$ past the five fibre directions gives a
minus sign, which cancels the coefficient-line minus sign.
Since $\int_0^1 6f'f(1-f)\,dt=1$ and
$\int_0^1 6f'f^2(1-f)\,dt=1/2$, the fibre-first pairing is
\[
 \langle p_1x,[T_\psi]\rangle
 =\int_{DP}\tau_{p_1}(G)\wedge(E+\tfrac12\Delta).
\]
The extra term has integral zero, because
\[
 \int_{DP}\tau_{p_1}(G)\wedge\Delta
 =\int_{DP}\tau_{p_1}(G)\wedge d\eta=0.
\]
Thus no line-clutch correction changes the preceding
pairing. The same cut-and-reglue bordism of \cref{push:src:C.3.20} is a
smooth bordism of tangent bundles and of the specified
line bundle. Both characteristic polynomials $p_1x$
and $x^3$ therefore acquire the same boundary-orientation
sign $\epsilon_{\rm cap}$. Their identity-cap and
identity-mapping-torus values vanish. Combining the
computed mapping-torus pairing with the cubic calculation
of \cref{push:src:C.3.20} gives the two asserted signed equations and
then their stated combination.

\end{enumerate}
\end{proof}

\begin{corollary}[The annular cap index]\hypertarget{tag-031M}{}\label{push:src:C.3.15}
\StatementRecord{push:src:C.3.15}{proved}{031M}{\SeriesRef{push:src:C.3.18}, \SeriesRef{push:src:C.3.22}, \SeriesRef{push:src:C.3.23}, \SeriesRef{push:src:C.3.24}}

The characteristic integer of this annular cap is
$J_\psi=0$ in $\Z$.
\end{corollary}

\begin{proof}
\begin{enumerate}
\item Apply \cref{push:src:C.3.18,push:src:C.3.21,push:src:C.3.22}.
The affine-frame defect is $p_{\mathrm{rel}}=-24$,
the delta-line relative square is $s_\delta=-2$, and
the common signed cap formula is
\[
 J_\psi=\epsilon_{\rm cap}
              (p_{\mathrm{rel}}-12s_\delta)/24=0.
\]

\end{enumerate}
\end{proof}

\subsection{The orbit-knot integer and a spin$^c$ coboundary}

\begin{proposition}[The integral orbit-knot homomorphism]\hypertarget{tag-031V}{}\label{push:src:C.3.23}
\StatementRecord{push:src:C.3.23}{proved}{031V}{\SeriesRef{push:src:C.3.14}; \citet[Theorem A, page 621]{Smale1959E}; \citep[Section~1, pp.~404--406, and Section~5.16, p.~420]{Haefliger1966}; \citet[Example 7.14 and Proposition 7.15]{Davis1982}}

Fix the linear semifree circle action of \cref{push:src:C.3.14}, with its
circle direction fixed. On the group of orientation-preserving
equivariant diffeomorphisms of $S^6$ there is an integer
\[
 \mathfrak q:\pi_0\operatorname{Diff}^+_{S^1}(S^6)
                    \longrightarrow\Z
\]
defined by the unframed Haefliger coordinate of the orbit
three-knot of equivariant clutching. It is a group homomorphism.
For a representative normalized to be the identity on a fixed
tubular neighbourhood, it is Wall's unframed knot coordinate,
so $\mathfrak q=-J$ in the convention of \cref{push:src:C.3.14}. Its image in
the ordinary group $\Theta_7$ is the fixed signed reduction
modulo $28$ described there. In particular, if an equivariant
representative has a sixth power equivariantly isotopic to a
representative with $J=0$ as an integer, its ordinary mapping
class is zero.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The normal representation is the scalar complex two-plane
after conjugating the negative weight, by \cref{push:src:C.3.14}.
The explicit fixed-sphere isotopy, polar homotopy, rescaled germ
and cutoff flows of \cref{push:src:C.3.26} make any equivariant
diffeomorphism the identity on a prescribed fixed tube. They also
give the equivariant clutched-pair comparison for every intervening
isotopy, using the transported Hopf coordinates at the fixed set.

\item Clutch two standard linear equivariant seven-discs by this
diffeomorphism. Their fixed three-discs clutch to $S^3$.
Their orbit six-discs clutch to a homotopy six-sphere, which
is standard because $\Theta_6=0$. The fixed image is thus a
smooth oriented three-knot in $S^6$. Its Haefliger integer is
$\mathfrak q$, using the connected-sum group of
oriented three-knots in the six-sphere
\citep[Section~1, pp.~404--406, and Section~5.16, p.~420]{Haefliger1966}.

\item This integer does not depend on the chosen normalization.
An equivariant isotopy of boundary clutching maps extends
over a collar to a diffeomorphism of the clutched equivariant
pairs. The resulting orbit pairs are diffeomorphic. One can
choose compatible unitary normal tubes along the entire
isotopy, so that their Hopf orbit charts form a smooth family;
the quotient maps are smooth in these transported Hopf charts.
There is also no ambiguity from identifying the orbit homotopy
sphere with $S^6$. An orientation-preserving diffeomorphism of
$S^6$ is isotopic to one supported in a ball disjoint from a
given compact three-knot: make its germ the identity near a
point, use stereographic coordinates on the complement, and
conjugate its compact support into a small ball by translations
and positive dilations, all isotopic to the identity. Such a
representative fixes that knot. Consequently the ambient
identification cannot change its knot integer.

\item We prove additivity geometrically. Normalize two equivariant
diffeomorphisms to be the identity near $F$. In particular each
is the identity near a chosen fixed point. Stereographic
projection from that point identifies the complement with
$\R^2\oplus\C^2$, with the circle acting scalarly on the
second summand. The diffeomorphism has compact support there.
Positive dilations and translations along the fixed $\R^2$
commute with the circle and are equivariantly isotopic to the
identity on the one-point compactification. By conjugation,
place the two supports inside disjoint small invariant balls
centered at distinct fixed points. The resulting maps remain
in their original equivariant components.

\item For disjoint supports, the composition clutch is the
equivariant connected sum of the two separate clutches.
This follows directly by cutting the equatorial sphere between
the two invariant balls and inserting a product collar; the
map on the separating collar is the identity. The fixed
three-discs undergo the same boundary connected-sum operation.
On the orbit pairs this is the ordinary connected sum of
the two oriented three-knots. The defining group operation
of their Haefliger integers is connected sum. Hence
\[
 \mathfrak q(\phi_1\phi_2)
 =\mathfrak q(\phi_1)+\mathfrak q(\phi_2).
\]
This proves additivity in $\mathbb Z$.

\item For a fixed-tube-relative representative, the surgery cap and
Wall calculation of \cref{push:src:C.3.14} apply verbatim: the inherited product
normal framing gives $\mathfrak q=-J$. Altering this framing
changes only Wall's framing coordinate, whose equivariant lift
extends over the seven-disc by the explicit quaternionic
formula in \cref{push:src:C.3.14}. Finally the orbit-knot generator comparison
of \citet[Example~7.14 and Proposition~7.15, p.~89]{Davis1982}
identifies the underlying ordinary sphere class with the fixed
signed reduction of $\mathfrak q$ modulo $28$.

\item If $\phi^6$ is equivariantly isotopic to a representative with
integer $J=0$, then $6\mathfrak q(\phi)=0$ in $\Z$.
Thus $\mathfrak q(\phi)=0$, and its underlying ordinary
mapping class is zero. This implication takes place in the torsion-free group $\Z$
before reduction modulo $28$.

\end{enumerate}
\end{proof}

\begin{proposition}[A spin$^c$ coboundary of the clutching sphere]\hypertarget{tag-031X}{}\label{push:src:C.3.25}
\StatementRecord{push:src:C.3.25}{proved}{031X}{\SeriesRef{push:src:C.3.14}; \citet[Section 2.2, equation (2.1)]{CrowleyNordstrom2020}; \citet[Section 6, equation (11)]{EellsKuiper1962}}

Let $\varphi$ be an orientation-preserving equivariant return map,
normalized to be the identity on a fixed tubular neighbourhood.
Let $V_\varphi$ be its framed-surgery six-manifold, constructed
as in \cref{push:src:C.3.14}. Choose the sign of $x$ so that the unit circle
bundle of its complex line, with the boundary fibre orientation,
is the oriented free circle bundle. Orient its meridian
accordingly, so that $\langle x,S^2\rangle=1$. This fixes the
possible associated-line versus dual-line convention. Write
\[
 p=\langle p_1(V_\varphi)x,[V_\varphi]\rangle,
 \qquad k=\langle x^3,[V_\varphi]\rangle.
\]
There is a specified smooth spin$^c$ coboundary $Z_\varphi$ of
the clutching sphere $\Sigma_\varphi$. Its fourth
intersection form and characteristic covectors are
\[
 Q=\begin{pmatrix}k&1\\1&0\end{pmatrix},\qquad
 p_1(Z_\varphi)=(p+k,3),\qquad c^2=(k,1),
\]
where $c$ is the determinant class and the covectors are evaluated
on the ordered integral basis specified below. In particular
\[
 \sigma(Z_\varphi)=0,\qquad
 p_1^2=6p-3k,\qquad p_1c^2=p+k,\qquad c^4=k.
\]
With the boundary-consistent orientations, its spin$^c$ index
formula gives
\[
 \mu(\Sigma_\varphi)\equiv\frac{p-4k}{672}\pmod\Z.
\]
Boundary connected sum with $S^1\times D^7$ gives a specified
smooth spin$^c$ coboundary of the mapping torus, with the
same displayed characteristic numbers. 
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first identify the boundary geometrically. Write $C$ for the
exterior of the fixed three-knot in the orbit six-sphere.
The framed-surgery construction is
\[
 V_\varphi=C\cup_{S^3\times S^2}(D^4\times S^2).
\]
This description, including its framing, is the direct cut-and-paste
construction of \cref{push:src:C.3.14}; its later use of knot classification is not
needed here. It is spin and has $H^2=H^4=\Z$, $H^3=0$.
Let $L_x\to V_\varphi$ be the complex line with first Chern class
$x$, and put $Z_0=D(L_x)$, oriented by the base followed by its
complex line fibre. Its boundary $T=S(L_x)$ is the corresponding
principal circle bundle.

\item On the surgery piece $N=S^2\times D^4$, the line is the product
of the Euler-one line $\mathcal O(1)\to S^2$ and $D^4$.
Thus $T$ contains the specified product $S^3_{\rm Hopf}\times D^4$.
Attach one four-handle
\[
 D^4_{\rm Hopf}\times D^4
 \quad\hbox{along}\quad S^3_{\rm Hopf}\times D^4
\]
using this product identification and framing. Denote the resulting
eight-manifold by $Z_\varphi$. On the boundary this replaces
$S^3_{\rm Hopf}\times D^4$ by $D^4_{\rm Hopf}\times S^3$.
Over $C$, the remaining boundary is exactly the free circle
bundle of the clutched sphere: principal circle bundles there are
classified by their Euler class, which is the specified restriction
of $x$. On their common boundary $S^3\times S^2$, a discrepancy
between two such bundle identifications is a circle gauge with a
real logarithm, because $H^1(S^3\times S^2;\Z)=0$.
A collar cutoff corrects it to the prescribed identification.
Alexander duality gives $H^2(C;\Z)=\Z$, generated by the
meridian, so specifying this oriented Hopf restriction fixes the
entire line class on $C$. There is no additional line-bundle
parameter on the exterior. The replacement
$D^4_{\rm Hopf}\times S^3$ is now exactly the
fixed tubular neighbourhood with its Hopf normal action.
Hence
\[
 \partial Z_\varphi=\Sigma_\varphi
\]
as an oriented smooth manifold, with the orientation fixed by
agreement on the common free exterior. The two boundary maps agree on their common free collar.

\item Explicitly, the boundary orientation of $D(L_x)$ is the positive
line-circle direction followed by the orientation of its
six-dimensional base. This is the circle-first orientation of
the free exterior by the defining choice of $x$.
The surgery product framing then gives the boundary-consistent
orientation on the new fixed tube. If a prior principal-connection
convention uses the dual line, replace $x$ by $-x$ throughout;
both $p$ and $k$ reverse, as does the corresponding integer
conversion. The zero evaluation below is unchanged.

\item The added four-cycle has a particularly concrete description.
Inside the displayed product region, the attachment replaces
\[
 D(\mathcal O(1))\times D^4
 \quad\hbox{by}\quad \mathbb{CP}^2\times D^4.
\]
Indeed a tubular neighbourhood of a projective line in
$\mathbb{CP}^2$ is $D(\mathcal O(1))$, and its complement is a
four-disc, with the same standard Hopf boundary identification.
Let $b$ be this positively oriented $\mathbb{CP}^2\times\{0\}$.
Its normal four-plane bundle is trivial, with the explicit
$D^4$ product framing. In particular $b^2=0$.

\item Let $a$ be the image of the class $\operatorname{PD}_{V_\varphi}x$
in the zero section of $D(L_x)$. A generic section of $L_x$
represents it by a closed oriented four-submanifold. Its normal
bundle in $Z_0$ is the sum of its normal line in the zero section
and the vertical line, both isomorphic to $L_x$ on that
submanifold. Therefore
\[
 a^2=\langle x^3,[V_\varphi]\rangle=k.
\]
Moreover $a\cdot b=1$: in the surgery product this intersection
is the pairing of $x$ with the meridian $S^2$, which is one by
the Euler-one convention. The four-handle exact sequence and
$H_3(V_\varphi)=0$ give
\[
 0\longrightarrow H_4(V_\varphi;\Z)
 \longrightarrow H_4(Z_\varphi;\Z)
 \longrightarrow\Z\longrightarrow0.
\]
The class $b$ uses the handle core once and maps to its generator.
Thus $(a,b)$ is an integral basis, and its intersection matrix is
the displayed $Q$. Its determinant is $-1$, so it has one
positive and one negative eigenvalue and signature zero.

\item The handle does not change second cohomology. Let $c$ be the
unique extension of $\pi^*x$ from $Z_0$ to $Z_\varphi$.
On $Z_0$ the tangent bundle restricts stably to
$\pi^*(TV_\varphi\oplus L_x)$, so
\[
 w_2(TZ_0)=\pi^*x\pmod2.
\]
The same degree-two handle isomorphism with $\Z/2$ coefficients
proves $w_2(TZ_\varphi)=c\pmod2$. Thus $c$ is a determinant
class of a spin$^c$ structure. It is trivial on the boundary,
which is a homotopy sphere and has its unique spin structure.
Notice that this coboundary need not be spin: $c$ is primitive.

\item On $a$ the stable tangent splitting gives
\[
 \langle p_1(TZ_\varphi),a\rangle=p+k,
 \qquad \langle c^2,a\rangle=k.
\]
On $b$ the normal framing gives
$TZ_\varphi|_b=T\mathbb{CP}^2\oplus\R^4$.
The class $c|_b$ is the hyperplane class, since it evaluates as
one on the original meridian projective line. Hence
\[
 \langle p_1(TZ_\varphi),b\rangle=3,
 \qquad \langle c^2,b\rangle=1.
\]
Here $p_1(T\mathbb{CP}^2)=c_1^2-2c_2=3H^2$ follows directly
from its Euler sequence. This proves the stated covectors.

\item Because the boundary is a homotopy sphere, the relevant relative
and absolute fourth cohomology groups agree. Their characteristic
pairing is the inverse of the integral intersection matrix:
\[
 Q^{-1}=\begin{pmatrix}0&1\\1&-k\end{pmatrix}.
\]
Multiplying the two covectors by this inverse gives exactly
\[
 p_1^2=6p-3k,\qquad p_1c^2=p+k,\qquad c^4=k.
\]

\item The closed eight-dimensional spin$^c$ index density is
\[
 [e^{c/2}\widehat A]_8
 =\frac{7p_1^2-4p_2}{5760}
       -\frac{p_1c^2}{192}+\frac{c^4}{384}.
\]
Eliminating $p_2$ by the signature formula and gluing to a spin
filling of the boundary gives
\[
 \mu(\Sigma_\varphi)\equiv
 \frac{p_1^2-4\sigma}{896}
 -\frac{p_1c^2}{192}+\frac{c^4}{384}\pmod\Z.
\]
The primary normalization is
\citet[Section~2.2, equation~(2.1), p.~35]{CrowleyNordstrom2020},
with its invariant divided by $28$; the spin normalization is
\citet[Section~6, equation~(11), p.~101]{EellsKuiper1962}.
Substitution now gives, by exact rational arithmetic,
\[
 \frac{6p-3k}{896}-\frac{p+k}{192}+\frac{k}{384}
       =\frac{p-4k}{672}.
\]

\item Finally \cref{night:P3F.24} identifies the mapping torus with
$(S^1\times S^6)\#\Sigma_\varphi$. Boundary connected sum
of $Z_\varphi$ with $S^1\times D^7$, using a trivial determinant
line on the latter, realizes this boundary. Either spin
structure on the product can be used. The added summand has no
fourth cohomology and has zero signature; the displayed relative
characteristic numbers do not change.

\item For the annular cap, \cref{push:src:C.3.18,push:src:C.3.21,push:src:C.3.22} give $p=-24\epsilon_{\rm cap}$ and
$k=-6\epsilon_{\rm cap}$, with the same meridian convention.
The characteristic numbers of this coboundary are therefore
\[
 p_1^2=-126\epsilon_{\rm cap},\qquad
 p_1c^2=-30\epsilon_{\rm cap},\qquad
 c^4=-6\epsilon_{\rm cap},\qquad \sigma=0,
\]
and its boundary invariant is
\[
 \epsilon_{\rm cap}\left(-\frac{126}{896}
              +\frac{30}{192}-\frac6{384}\right)=0.
\]
The construction is the Hopf-handle surgery of
\citet[Lemma~3.5, Case~2, pp.~13--15 of the author's version]{Jiang2014}; the two-cycle calculation
above includes the general cubic $k$ and identifies its boundary
by the prescribed free bundle and fixed tube.

\end{enumerate}
\end{proof}

\section{Smooth replacements and reference monodromy}

\subsection{The analytic smoothing and its sphere class}

\begin{proposition}[Torelli monodromy of the analytic smoothing]\hypertarget{tag-02JV}{}\label{maps:src:B.6.3}
\StatementRecord{maps:src:B.6.3}{proved}{02JV}{\SeriesRef{maps:eq:B.6.3}, \SeriesRef{maps:src:D.3.2}, \SeriesRef{maps:eq:B.6.5}}

Fix the sphere twist data and a sufficiently small nonzero smoothing
parameter $s$ in \SeriesRef{maps:src:D.3.2}. The even-shift comparisons extend to the joint
moving-zero family. Its monodromy $\Psi_s$ around the positive $w$
loop acts as the identity on $H_3(Y_{u,s};\Z)\simeq\Z^2$.
Thus the smoothing return lies in the Torelli subgroup of the mapping class group of $S^3\times S^3$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The moving section multiplies the linearization by $1-st$. On an
additive period cover set
\[
 L_s=(2\pi i)^{-1}\log(1-st),\qquad
 \beta_{c,s}=\beta_c-L_s,\qquad
 \ell_s=\ell-L_s/12.
\]
The sign follows directly from the multiplicative period
$\exp(-2\pi i\beta_c)$ of the $\widehat\gamma$ generator.
The same formula for the even-shift comparison is
\[
 b_{h,c,s}=-\frac h{12}\Pi_{c,s}\widehat\gamma+
             \left(h\ell_s-\frac{h^2}{24}\right)\widehat\delta.
\]
The two added $L_s$ terms cancel, so this additive vector equals
$b_{h,c}$ on the common cover. Near the finite fibres $1-st$ is a
holomorphic unit, so the same finite collar maps and inverses apply.
At the new zero $t=1/s$, the logarithmic long period cancels the
logarithm in $\ell_s$, giving an additive translation holomorphic
on the transverse elliptic factor and a holomorphic unit in the
vanishing toric coordinate. At infinity the removed logarithm in
$\beta_{c,s}$ is matched by the removed logarithm in $\ell_s$;
the same assertion holds for the other rank-one degeneration.
These are translations preserving the primitive rank-one fans, so
the maps and their inverses extend on their toric charts. The finite
affine defects and the composition law are the same as before because
the additive vector is unchanged. This constructs the even-shift
comparisons on the full moving-zero family.
For $h=12$ the scalar representative is now
\begin{equation}
 \frac{t^4}{(t-1)^3(1-st)},
 \qquad \operatorname{div}=4[0]-3[1]-[1/s].
 \hypertarget{tag-01VP}{}\label{maps:eq:B.6.1}
\end{equation}
In particular its pole has moved from infinity to the new zero.

\item Write $E=d\otimes\gamma$. The four fibre monodromies, in order
with product one, are
\begin{equation}
 A_1,\quad A_2,\quad C_w=I+w\otimes u^*,\quad C_d=I-E.
 \hypertarget{tag-01VZ}{}\label{maps:eq:B.6.2}
\end{equation}
Indeed the cusp period formerly containing $-\log q/(2\pi i)$
now contains $-\log(q-s)/(2\pi i)$, whereas the other nodal period
still contains $\log q/(2\pi i)$. Thus the two primitive rank-one
monodromies are separated, and $C_wC_d=M_0$. The parameter return
has linear part $S=I-2E$; its affine translation acts trivially on
fibre cohomology. All four matrices commute with $S$.

\item Let $j$ include the complement of these four values in $B$, and let
$V$ be the rational degree-one cohomology local system. For each
$q=0,\ldots,4$ we have
\begin{equation}
 R^q g_*\Q=j_*\bigwedge^qV.
 \hypertarget{tag-01WA}{}\label{maps:eq:B.6.3}
\end{equation}
At a finite fibre this follows by transfer from its finite free torus
cover: the central and nearby invariant groups agree. At a primitive
rank-one fibre, its normalization is a ruled surface over an elliptic
curve, with degree-zero normal line bundle and two sections glued by
a translation. Both the line bundle and that translation are
topologically trivial after choosing a trivialization and a translation
isotopy. Its specialization is therefore the product calculation for
a nodal two-torus and a smooth two-torus. In the nodal factor the
groups in degrees zero, one and two map isomorphically to the
monodromy-invariant groups; the product calculation proves \eqref{maps:eq:B.6.3}
in all degrees. This argument only asserts the rational comparison
needed below, and includes both separated rank-one fibres.

\item Here is an explicit calculation of the middle sheaf cohomology. Put
$G_i=\bigwedge^2(A_i^{-t})$ at the two finite values, and use
$\bigwedge^2(C_w^{-t}),\bigwedge^2(C_d^{-t})$ at the other two.
Parabolic cocycles are tuples $(z_i)$ with
$z_i\in\operatorname{im}(G_i-I)$ and
\[
 z_1+G_1z_2+G_1G_2z_3+G_1G_2G_3z_4=0,
\]
modulo tuples $((G_i-I)v)_i$. This computes
$H^1(B,j_*\bigwedge^2V)$: the local condition is exactly zero
restriction to each punctured-disc cohomology group.
In the exterior basis of covectors
$(\gamma u^*,\gamma w^*,\gamma d^*,u^*w^*,u^*d^*,w^*d^*)$,
where juxtaposition denotes exterior product, two representatives
are the columns of the following four matrices:
\begin{equation}
 P_1=\begin{pmatrix}1&-8\\2&-7\\0&-6\\0&1\\-2&1\\-1&-1\end{pmatrix},
 \quad
 P_2=\begin{pmatrix}6&-3\\3&0\\6&0\\-1&0\\-1&-1\\1&-1\end{pmatrix},
 \quad
 P_3=\begin{pmatrix}0&0\\0&0\\0&0\\0&0\\0&-1\\0&0\end{pmatrix},
 \quad P_4=0.
 \hypertarget{tag-01WL}{}\label{maps:eq:B.6.4}
\end{equation}
The four local image ranks are $4,4,2,2$. The relation matrix
has rank five, and the coboundary matrix has rank five; the two
displayed cocycles are independent modulo its image. Hence the
parabolic group has dimension two and these form a basis. Direct
multiplication gives, for its two basis cocycles $p_1,p_2$,
\begin{equation}
 (\bigwedge^2S^{-t}-I)p_1=d(-2\gamma u^*),\qquad
 (\bigwedge^2S^{-t}-I)p_2=d(-2\gamma w^*).
 \hypertarget{tag-01WR}{}\label{maps:eq:B.6.5}
\end{equation}
Its induced parameter action is therefore the identity. 

\item The middle parabolic term is $E_2^{1,2}$ in the Leray spectral
sequence and survives to $E_\infty$: the base has real cohomological
dimension two. It already has dimension two, which is the full
$b_3(Y)$ proved in \SeriesRef{maps:src:D.3.2}. Consequently the other filtration quotients
of $H^3(Y;\Q)$ vanish and the natural filtration identifies this
group with $E_\infty^{1,2}$. Naturality identifies its parameter
action with \eqref{maps:eq:B.6.5}. Since $H^3(Y;\Z)$ is torsion free, identity
over $\Q$ implies identity over $\Z$, and duality gives the claim
for homology.

\end{enumerate}
\end{proof}

\begin{proposition}[The normal-framing class of the smoothing return]\hypertarget{tag-02JW}{}\label{maps:src:B.6.4}
\StatementRecord{maps:src:B.6.4}{proved}{02JW}{\SeriesRef{maps:src:B.6.3}, \SeriesRef{maps:eq:B.6.6}, \SeriesRef{maps:eq:B.6.7}, \SeriesRef{maps:eq:B.6.8}, \SeriesRef{maps:eq:B.6.9}, \SeriesRef{maps:eq:B.6.10}, \SeriesRef{maps:src:D.3.2}; \cite[Section~2.1, equation~(2), p.~3, arXiv v1]{mapsKrylov03}; \cite[proof of Theorem~2, pp.~11--12, arXiv v1]{mapsKrylov03}}

For the monodromy $\Psi_s$ in \cref{maps:src:B.6.3}, let $M_s$ be its oriented mapping
torus. Then $p_1(M_s)=0$ in $H^4(M_s;\Z)$. Its Torelli
normal-framing invariant is zero. Consequently $[\Psi_s]$ belongs
to the injected subgroup $\Theta_7$ of
$\pi_0\operatorname{Diff}^+(S^3\times S^3)$.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first compute the two swept critical-curve classes. Use $k$ for
the parameter generator and $a_j$ for the finite base generators in
the fixed integral boundary markings. Their conjugation defects are
\begin{equation}
 k a_j k^{-1}=t_{d_j}a_j,\qquad
 d_1=(0,1,-1,-1)^t,\quad d_2=(0,0,-1,1)^t.
 \hypertarget{tag-01WS}{}\label{maps:eq:B.6.6}
\end{equation}
Indeed the finite return is $x\mapsto Sx+\beta_j$, where the
noninvariant part of $\beta_j$ is $-g/6$. The remaining part is
fixed by $A_j$: it is the real inverse image of a complex multiple
of the invariant vector $d$. Conjugating the affine finite generator
$x\mapsto A_jx+v_j/m_j$ therefore gives
\[
 d_j=(S-I)v_j/m_j-(I-A_j)g/6.
\]
Substitution gives \eqref{maps:eq:B.6.6} and $d_1+A_1d_2=0$. At the two
rank-one values the holomorphic unit representatives have
single-valued additive lifts in the toric and transverse coordinates;
the compatible zero-section boundary marking gives zero $k$-defect.

\item The regular five-dimensional fibre $N$ of $M_s\to B$ has fundamental
group $\Lambda\rtimes_S\Z$. It is the product of a three-dimensional
nilmanifold and the $(u,w)$ two-torus. Its invariant one-forms can be
written
\begin{equation}
 \gamma,\upsilon,\omega,\vartheta,\kappa,
 \qquad d\vartheta=2\kappa\wedge\gamma,
 \qquad d\gamma=d\upsilon=d\omega=d\kappa=0.
 \hypertarget{tag-01WT}{}\label{maps:eq:B.6.7}
\end{equation}
The first three closed forms are dual to $g,u,w$, and $\kappa$ is
the parameter class. These formulas follow either from
$[k,g]=-2d$ or from the connection form of the central circle bundle.
The finite base actions on its Lie lattice are
\[
 \widetilde A_j=
 \begin{pmatrix}A_j&-d_j\\0&1\end{pmatrix};
\]
the two other actions are the corresponding block lifts of $C_w,C_d$.
For the indicated cohomology classes this gives
\begin{equation}
 (C_w^*-I)[\gamma\omega]=-[\gamma\upsilon],\qquad
 (\widetilde A_2^*-I)[\gamma\upsilon]
       =[\gamma\omega]-[\gamma\upsilon].
 \hypertarget{tag-01WU}{}\label{maps:eq:B.6.8}
\end{equation}
Here the star denotes cohomological transport, namely inverse
transpose on the one-forms in the chosen homology marking.
In the second identity the additional form $-\gamma\kappa$ is
exact by \eqref{maps:eq:B.6.7}. Thus both $[\gamma\upsilon]$ and
$[\gamma\omega]$ vanish in the global coinvariants of $H^2(N;\Q)$.

\item Let $p_s=1/s$. The central surface of the rank-one filling there is
the degree-zero ruled surface over the $(u,w)$ elliptic curve with
its sections identified by translation. The parameter return acts
on its normalization by a translation and a constant fibre scaling.
Both admit paths of such maps commuting with the conductor
identification. Its local mapping torus consequently has the
cohomology of this central surface times a circle. In degree three
it contains two independent classes
\begin{equation}
 z_u=\kappa\gamma\upsilon,\qquad
 z_w=\kappa\gamma\omega.
 \hypertarget{tag-01WV}{}\label{maps:eq:B.6.9}
\end{equation}
Here $\gamma$ is the nodal graph-circle class. A toroidal
neighbourhood retracts to the central surface, by radial collapse
in its node and core charts; choosing the collapse continuously
around the parameter circle identifies these with classes of the
whole local mapping torus. Their restrictions to a regular $N$
are zero by \eqref{maps:eq:B.6.7}. They therefore define independent skyscraper
kernel sections in the third direct image sheaf for $M_s\to B$,
supported at $p_s$.

\item We compute their Leray differential, including its boundary term.
On the boundary of this filling, add the closed base-meridian form
$\alpha$. The two commuting monodromies $C_d$ and $S=C_d^2$ give
\[
 d\vartheta=(\alpha+2\kappa)\wedge\gamma.
\]
Consequently the restrictions of \eqref{maps:eq:B.6.9}, in the Wang summand for
the base boundary circle, are respectively
\begin{equation}
 -\tfrac12[\gamma\upsilon],\qquad
 -\tfrac12[\gamma\omega].
 \hypertarget{tag-01VQ}{}\label{maps:eq:B.6.10}
\end{equation}
For example
$\kappa\gamma\upsilon=-\alpha\gamma\upsilon/2+
d(\vartheta\upsilon)/2$ on that boundary. All statements here are
over $\Q$, so the division by two is legitimate.

\item For clarity, the comparison of this Wang term with the global
$d_2$ is the following cochain construction. Cover $B$ by a small
disc at $p_s$ and its complement, and then refine the complement
by the other three discs and a graph. A local degree-three class
with zero regular-fibre restriction restricts on the annulus to
its degree-two Wang class. The connecting homomorphism of the
base cover sends this to $H^2(B,R^2)$, which is exactly its Leray
$d_2$. The natural generization $R^2\to j_*H^2(N;\Q)$ has kernel
and cokernel supported at finitely many points. Their positive
cohomology vanishes, so
\[
 H^2(B,R^2)=H^2(B,j_*H^2(N;\Q))
          =H^2(N;\Q)_{\pi_1(B^*)}.
\]
In the graph-and-discs cochain model the connecting map is the
natural map from the local coinvariants to these global
coinvariants, with the sign fixed by the chosen boundary
orientation. Equations \eqref{maps:eq:B.6.8}--\eqref{maps:eq:B.6.10} prove $d_2z_u=d_2z_w=0$.
There is no later differential because the base has cohomological
dimension two.

\item By \cref{maps:src:B.6.3} and the Wang sequence, $b_3(M_s)=2$. The two surviving
classes just constructed therefore exhaust its rational third
cohomology. Their local restrictions are zero at infinity. At
$p_s$ they are \eqref{maps:eq:B.6.9}, whose restrictions to the swept critical
elliptic curve vanish: the graph-circle class is zero on each
elliptic fibre, so its restriction on the swept three-manifold is
a multiple of $\kappa$, and wedging with $\kappa$ kills it.
Thus both swept critical three-manifolds pair to zero with all of
$H^3(M_s;\Q)$. Their classes in $H_3(M_s;\Q)$ are zero.

\item It remains to relate these classes to $p_1$. Let $\mathcal E$ be
the complex rank-three tangent bundle along the fibres of the
parameter family, restricted to $M_s$. Factor the differential
of the map to $B$ by its divisorial zeros at the two multiple
fibres; its target is then a line bundle $\mathcal L$. The
saturated vertical tangent sheaf $\mathcal V$ is a rank-two
bundle. At either rank-one critical curve the local equation is
$xy=q$ times an elliptic coordinate, and its kernel is freely
generated by
$x\partial_x-y\partial_y$ and the elliptic tangent direction.
The invariant vector field $d$ is nowhere zero as a section of
$\mathcal V$: it is the first generator at $p_s$ and the second
at infinity. Hence $\mathcal V$ is an extension of a line bundle
by the trivial line, and $c_2(\mathcal V)=0$.

\item Write $\mathcal C$ for the disjoint union of the two swept critical
curves. The local ideal of each is $(x,y)$, giving the global
exact sequence, or equivalently its restricted topological $K$-class,
\[
 0\longrightarrow\mathcal V\longrightarrow\mathcal E
 \longrightarrow\mathcal L\otimes I_{\mathcal C}\longrightarrow0,
 \qquad
 [\mathcal E]=[\mathcal V]+[\mathcal L]-[\mathcal L|_{\mathcal C}].
\]
The Wang sequence and \SeriesRef{maps:src:D.3.2} give $H^2(M_s;\Z)=0$. All the line
first Chern classes in this identity vanish. The degree-four
Chern-character term of the final sheaf is the oriented dual of
$\mathcal C$, as follows from its codimension-two Koszul resolution.
It follows that
\[
 c_2(\mathcal E)=\operatorname{PD}[\mathcal C],\qquad
 p_1(M_s)=-2\operatorname{PD}[\mathcal C]=0
       \quad\hbox{in }H^4(M_s;\Q).
\]
Again by the Wang sequence $H^4(M_s;\Z)\simeq\Z^2$, so this
vanishing is integral.

\item Finally apply the Torelli exact sequence quoted from Kreck in
\cite[Section~2.1, equation~(2), p.~3, arXiv v1]{mapsKrylov03}. For $S^3\times S^3$
its left term is the injected $\Theta_7$, because this manifold
bounds the framed manifold $S^3\times D^4$. The right term is
the homomorphism from $H_3$ to the image of
$\pi_3SO(3)\to\pi_3SO(4)$. Its mapping-torus characteristic class
is detected by $p_1$: the stable clutching bundle of a generator
of $\pi_3SO(3)$ has first Pontryagin number of absolute value four,
as computed in \cite[proof of Theorem~2, pp.~11--12, arXiv v1]{mapsKrylov03}. Thus the
zero $p_1$ class forces the entire integral normal-framing
homomorphism to vanish. Exactness gives the assertion.

\end{enumerate}
\end{proof}

\begin{proposition}[The conifold comparison preserves the sphere class]\hypertarget{tag-02JX}{}\label{maps:src:B.6.5}
\StatementRecord{maps:src:B.6.5}{proved}{02JX}{\SeriesRef{maps:src:B.6.4}, \SeriesRef{maps:src:B.6.3}, \SeriesRef{maps:eq:B.6.12}, \SeriesRef{maps:eq:B.6.14}; \cite[Section~1.4, equations~(2)--(3), p.~5, arXiv v3]{mapsCrowleyNordstrom19}}

Let $a\in\Theta_7$ be the original six-sphere monodromy class,
and let $b\in\Theta_7$ be the central class of the smoothing
monodromy given by \cref{maps:src:B.6.4}. With the same positive parameter
loop and the complex orientations, $a=b$. Equivalently, if
$M_\Phi$ and $M_s$ are their seven-dimensional mapping tori, then
\begin{equation}
 \mu(M_\Phi)=\mu(M_s)=\frac{a}{28}\quad\hbox{in }\Q/\Z.
 \hypertarget{tag-01VR}{}\label{maps:eq:B.6.11}
\end{equation}

\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first construct the surgery trace around the whole parameter
circle, including its gluing. The even-shift comparisons in \cref{maps:src:B.6.3}
preserve the smoothing parameter $s$. In the node chart, the single-valued substitution $x'=x/u$
for $u\ne0$ makes the equation
\[
 x'y-zv=-s.
\]
The relative holomorphic Morse coordinates consequently have
transition germs preserving this fixed quadratic function.
There is no conformal scalar multiplying the quadratic form.
Such a germ $F$ retracts to its derivative by
$F_r(z)=r^{-1}F(rz)$, $0<r\leq1$, with $F_0=dF_0$;
each germ in this deformation still preserves the quadratic
function. The chosen small resolution is part of the family,
so these derivatives preserve its ruling. They therefore belong
to the ruling-preserving group $SO(4,\mathbb C)$. Reduce this group to its maximal compact
$SO(4)$ and choose small invariant collars. The deformation of
germs gives the same boundary bundles up to isotopy, and collar
isotopies extend to their adjacent pieces.

\item Here is an explicit equivariant handle trace for this reduction.
Write $D^3\subset\operatorname{Im}\mathbb H$ and
$D^4\subset\mathbb H$. The action
\begin{equation}
 (g,h)(v,q)=(gvg^{-1},gqh^{-1}),\qquad
 (g,h)\in SU(2)\times SU(2),
 \hypertarget{tag-01VS}{}\label{maps:eq:B.6.12}
\end{equation}
on $D^3\times D^4$ factors through $SO(4)$, since $(-1,-1)$
acts trivially. Its boundary faces are the two local surgery
models. On $S^2\times D^4$, choose the identification of the
twistor two-sphere with the exceptional $\mathbb{CP}^1$ for
which its stabilizer line is the tautological line of degree
minus one. With this convention the fibrewise complex structure
$J_v(q)=vq$ identifies the real normal bundle with
$\mathcal O(-1)\oplus\mathcal O(-1)$ over $\mathbb{CP}^1$:
at $v=i$ the stabilizer $U(1)$ acts by scalar multiplication
on the complex two-dimensional fibre, and its associated
tautological line has degree minus one. On $D^3\times S^3$,
the map $(v,q)\mapsto vq\in T_qS^3$ identifies the same action
with that on the cotangent-disc model of the Milnor fibre.
Their common face is $S^2\times S^3$, with the common action
induced on the quadric link. Identify both faces with the
given complex-oriented local models along that link; reversing
the twistor convention would require reversing its sphere
identification too. The outward normal conventions
are those of replacing $S^2\times D^4$ by $D^3\times S^3$.
Thus \eqref{maps:eq:B.6.12}, together with the unchanged complement, builds
a bundle of oriented seven-dimensional surgery traces over
the parameter circle. Denote its total space by $Z$. Its
boundary is $M_s\sqcup(-M_\Phi)$.

\item For one trace $W$, the handle relative to $S^6\times I$ has
index three. Its cellular description gives
\[
 H^3(W;\Z)=\Z,\qquad H^4(W;\Z)=0,
 \qquad H^6(W;\Z)=\Z.
\]
The restriction $H^3(W;\Z)\to H^3(S^3\times S^3;\Z)$
is a primitive injection. Indeed the reverse trace has one
index-four handle, so its homology sequence gives a surjection
$H_3(S^3\times S^3)\to H_3(W)=\Z$ with primitive rank-one
kernel; dualize this sequence. \cref{maps:src:B.6.3} then implies that trace
monodromy acts as the identity on $H^3(W;\Z)$. The Wang
sequence, naturally with respect to its smoothing boundary,
now gives a commutative square
\begin{equation}
 \begin{array}{ccc}
 H^4(Z;\Z)&\longrightarrow&H^4(M_s;\Z)\\
 \big\downarrow\scriptstyle\simeq&&
       \big\downarrow\scriptstyle\simeq\\
 H^3(W;\Z)&\longrightarrow&H^3(S^3\times S^3;\Z).
 \end{array}
 \hypertarget{tag-01VT}{}\label{maps:eq:B.6.13}
\end{equation}
The top restriction is therefore an injection of a rank-one
free group. Its value on $p_1(Z)$ is $p_1(M_s)=0$, by \cref{maps:src:B.6.4},
so $p_1(Z)=0$. Moreover the exact cohomology sequence of
$(Z,\partial Z)$ shows that
$H^4(Z,\partial Z;\Q)\to H^4(Z;\Q)$ has zero image, since
restriction even to the single component $M_s$ is injective.
The intersection form defining the signature has consequently
zero rank, and $\sigma(Z)=0$.

\item The trace $W$ is simply connected and spin: the index-three
attachment extends the unique spin structure, as its attaching
two-sphere has no first cohomology. Trace monodromy preserves
this unique structure. Either of its lifts makes $Z$ spin,
with compatible induced boundary spin structures. For a spin
seven-manifold with rationally zero first Pontryagin class,
the Eells--Kuiper invariant is
\begin{equation}
 \mu(M)=\frac{p_1(V)^2-4\sigma(V)}{896}\pmod{\Z},
 \hypertarget{tag-01VU}{}\label{maps:eq:B.6.14}
\end{equation}
using a spin coboundary $V$ and a rational relative lift of
$p_1(V)$. The square is independent of the lift. This definition
does not require $H^4(M;\Q)=0$; see
\cite[Section~1.4, equations~(2)--(3), p.~5, arXiv v3]{mapsCrowleyNordstrom19},
whose normalization is $28$ times \eqref{maps:eq:B.6.14}. Applying its gluing
formula to $Z$, with the zero lift of $p_1(Z)$, proves
$\mu(M_s)-\mu(M_\Phi)=0$.

\item Finally, an oriented diffeomorphism supported in a six-disc
changes its mapping torus from the product by connected sum
with its corresponding homotopy seven-sphere. This follows
directly by cutting out that disc times a small parameter
interval and regluing its two faces. Every class of
$\pi_0\operatorname{Diff}^+(S^6)$ has such a representative,
and \cref{maps:src:B.6.4} provides such a representative for $\Psi_s$ as well.
The product mapping tori have zero $\mu$: they bound respectively
$D^7\times S^1$ and $S^3\times D^4\times S^1$, with zero
Pontryagin square and signature. These bounds work for either
circle spin structure. Additivity of \eqref{maps:eq:B.6.14}, and its
identification $\Theta_7\simeq\frac1{28}\Z/\Z$, prove
\eqref{maps:eq:B.6.11} and $a=b$.

\end{enumerate}
\end{proof}

\begin{proposition}[Smoothing comparison for coprime multiplicities]\hypertarget{tag-02JY}{}\label{maps:src:B.6.6}
\StatementRecord{maps:src:B.6.6}{proved}{02JY}{\SeriesRef{maps:src:D.3.2}, \SeriesRef{maps:eq:B.6.2}, \SeriesRef{maps:eq:B.6.3}, \SeriesRef{maps:eq:B.6.5}, \SeriesRef{maps:eq:B.6.8}, \SeriesRef{maps:src:B.6.4}, \SeriesRef{maps:src:B.6.5}}

For every sphere member $X_{3k,4l}$ of \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2}, the monodromy associated
to the positive generator $2kl$ has the same class in $\Theta_7$
as a central monodromy on its conifold smoothing $S^3\times S^3$.
The smoothing monodromy acts trivially on integral $H_3$, and
its seven-dimensional mapping torus has $p_1=0$. 

\end{proposition}

\begin{proof}
\begin{enumerate}
\item Put $h=2kl$. The construction of \SeriesRef{maps:src:D.3.2} applies with the finite
replacements of orders $3k,4l$: their affine actions are still
free, and multiplying the linearization by $1-st$ is a unit
change on each of their fixed root discs. The node and its
small resolution are unchanged. The one-surgery proof of \SeriesRef{maps:src:D.3.2}
therefore identifies the smoothing with $S^3\times S^3$.

\item We spell out why the comparison from \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2} survives the separated
cusps. Use the fixed-data case of its proof, so the first
coordinates of its rational finite translation vectors $b_j$,
integral defects $\ell_j$, and connector vectors $d_j$ are all
zero. Changing $\beta$ to $\beta-L_s$ changes only the
$\widehat\gamma$ column of the period matrix. It consequently
leaves these finite translation formulas unchanged. In \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2} the
remaining cusp defect has already been adjusted to belong to
$\mathbb Z w\oplus\mathbb Z d$; write it as $aw+bd$.
Assign $aw$ to the old elliptic node and $bd$ to the new
$\delta$ node. Their product is the old defect, since
$C_wd=d$. Each is an allowed integral winding in its primitive
rank-one toric direction. Realize it locally by the appropriate
integer power of the base coordinate, times a holomorphic unit;
the transverse elliptic translation is holomorphic. These
are precisely the extending rank-one translations and they
agree with the unsplit two-direction prescription when the
two zeros coincide.

\item The differences of these local prescriptions have the same
coarse vertical-vector sheaf as in \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2}:
\[
 0\longrightarrow\mathcal O_B\longrightarrow\mathcal V_B
 \longrightarrow\mathcal O_B(-p_0)\longrightarrow0.
\]
To check this assertion locally, quotient by the invariant
$\delta$ vector. The quotient is the Lie line of the unchanged
elliptic surface; its finite-root exponents and its simple
pole at the old elliptic node are unchanged. The new
$\delta$-direction node has a nonvanishing logarithmic
$\delta$ generator in the abstract vertical bundle and a
regular transverse elliptic generator, so it adds no zero
or pole to that quotient. The extra subgroups in the enlarged
finite roots act trivially on vector coefficients, just as
in \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2}. Both end terms have zero $H^1$, hence the \v{C}ech
correction glues the new local prescriptions. On a small
parameter disc $\Delta_s$, including the coalescence, this is
the relative exact sequence
\[
 0\longrightarrow\operatorname{pr}_B^*\mathcal O_B
 \longrightarrow\mathcal V_{B\times\Delta_s}
 \longrightarrow\operatorname{pr}_B^*\mathcal O_B(-p_0)
 \longrightarrow0.
\]
The local logarithmic generators described above also define
this sequence at $s=0$. The two-chart \v{C}ech complex for either
end term has zero first cohomology, so
$R^1\operatorname{pr}_{\Delta_s*}\mathcal V_{B\times\Delta_s}=0$.
The same holds after adjoining a small Stein $c$-disc. Solving
that relative complex supplies a correction holomorphic in
$c,s$, through the coalescence. The integral windings are constant
and the local units vary holomorphically; at the coalescence
their two toric directions are the original ones. The
comparison thus covers the identity on $s$ and on $B$, with
the chosen small resolution. Different corrections differ
by the connected vertical translation group, so they have
the same smooth monodromy class.

\item The four homological matrices are still \eqref{maps:eq:B.6.2}. Finite transfer
still gives \eqref{maps:eq:B.6.3}, since the root actions are free even when
their multiplicity exceeds the linear order. Replacing
$S=I-2E$ by $I-hE$ multiplies the two coboundaries in \eqref{maps:eq:B.6.5}
by $h/2$. Thus the same rank-two parabolic group proves the
integral Torelli assertion.

\item For the characteristic-class calculation the regular nilpotent
fibre now has
\[
 d\vartheta=h\kappa\gamma.
\]
Changing the finite twist data changes the affine parameter
defects but not their first coordinate, which remains zero.
The base actions therefore still fix $\gamma$; on wedging
their action on $\upsilon,\omega$ with $\gamma$, the extra
terms are multiples of $\gamma\kappa$, which are exact.
The two coinvariant vanishings in \eqref{maps:eq:B.6.8} follow unchanged.
Choose the local parameter lift at the new rank-one point
by subtracting its integral toric winding, so its long
$\gamma$ translation has zero representative. Its boundary
equation is then
$d\vartheta=(\alpha+h\kappa)\gamma$.
The two local skyscraper classes $\kappa\gamma\upsilon$ and
$\kappa\gamma\omega$ consequently have Wang components
$-[\gamma\upsilon]/h$ and $-[\gamma\omega]/h$.
They survive and exhaust the mapping-torus $H^3$ exactly as
in \cref{maps:src:B.6.4}. Their restrictions to both swept critical curves
are zero. The same saturated-vertical tangent sequence proves
$p_1=0$ integrally, and the Kreck sequence places the smoothing
class in the central $\Theta_7$. Finally the fixed-$s$ trace
argument of \cref{maps:src:B.6.5} applies unchanged and identifies this class
with that of the original sphere family.

\end{enumerate}
\end{proof}

\subsection{The affine obstruction on the ordinary locus}

\begin{proposition}[The order-six affine obstruction]\hypertarget{tag-02JZ}{}\label{maps:src:B.6.7}
\StatementRecord{maps:src:B.6.7}{proved}{02JZ}{\SeriesRef{maps:eq:B.6.6}, \SeriesRef{maps:eq:B.6.16}}

On $X^\circ=f^{-1}(B^\circ)$, the marked return of the original
family is not homotopic over $B^\circ$ to
\[
 x\longmapsto\rho(-2\theta(x))x
\]
for a globally defined monodromy-invariant $\gamma$ coordinate
$\theta:X^\circ\to\mathbb R/\mathbb Z$.
In fact, after allowing arbitrary additional circle-valued
scalar gauges on the base, a quotient of the affine defect
has exact order six. 

\end{proposition}

\begin{proof}
\begin{enumerate}
\item Take a compact pair-of-pants core $P\subset B^\circ$ and the
marked zero section on its ordinary torus bundle. A connection
for the compact family may be chosen to equal the flat real
period connection over this core and then extended over the
three collars. Consequently its induced return on the core
fundamental group is the one calculated from the closing map
in \SeriesRef{push:src:C.3.5}. With base generators $a_1,a_2$ and fibre translations
$t_\lambda$, that group and its return are
\[
 \pi_1(f^{-1}(P))=\Lambda\rtimes F(a_1,a_2),\qquad
 \Phi_*t_\lambda=t_{S\lambda},\qquad
 \Phi_*a_j=t_{d_j}a_j,
\]
where $S=I-2E$ and $d_1,d_2$ are exactly \eqref{maps:eq:B.6.6}.
Different choices of a fibre path from a basepoint to its image
conjugate this homomorphism by an integral fibre translation.

\item The pure scalar shear has the same linear part $S$.
For the zero-section coordinate its two affine defects are
zero. Changing the coordinate by a map $P\to S^1$ adds
defects in $\mathbb Z d$; allowing arbitrary such defects
allows every such base gauge. A homotopy over $P$
tracks the basepoint inside its fibre. It would therefore
require, after quotienting by the invariant $\mathbb Z d$,
an integral vector $\bar\lambda\in\bar\Lambda:=\Lambda/\mathbb Z d$
with
\begin{equation}
 (\bar A_j-I)\bar\lambda=\bar d_j,\qquad j=1,2.
 \hypertarget{tag-01VV}{}\label{maps:eq:B.6.15}
\end{equation}
The possible sign from the direction of basepoint conjugation
has been absorbed into $\bar\lambda$.
Writing $\bar\lambda=(x,y,z)$ in the $(g,u,w)$ basis,
the nonzero equations are
\[
 6x-y+z=1,\qquad -6x-y-2z=-1,\qquad
 -y-z=0,\qquad -6x+y-z=-1.
\]
Their unique rational solution is
\begin{equation}
 (x,y,z)=(1/6,0,0).
 \hypertarget{tag-01VW}{}\label{maps:eq:B.6.16}
\end{equation}
It is not integral, proving the stated obstruction.

\item This is independent of the auxiliary ordinary marking.
Changing the basepoint path changes $(\bar d_j)$ by one
simultaneous coboundary. Replacing the lifted base generators
by $t_{r_j}a_j$ changes $d_j$ by $(S-I)r_j$, which lies in
$\mathbb Z d$ and disappears in the quotient. An integral
linear change of marking transports both the local system
and the displayed class. Thus none of these changes removes
the nonzero class in $H^1(P,\bar\Lambda)$.

\item\label{iv:proof:B6.7:ordinary-isotopy}
The same integral obstruction detects an isotopy on the ordinary
locus whose intermediate maps move the base. Both endpoint maps
cover the identity of \(P\). The track of a basepoint in such an
isotopy represents \(b\in\Lambda\rtimes F(a_1,a_2)\), and
the induced endpoint homomorphisms differ by conjugation by \(b\).
Projecting that identity to \(F(a_1,a_2)\) shows that the projection
of \(b\) commutes with both generators. A reduced word commuting
with \(a_1\) is a power of \(a_1\); commuting also with \(a_2\)
forces that power to be zero. Thus \(b=t_\lambda\) for an
integral fibre period \(\lambda\in\Lambda\).
The exact conjugation map in this semidirect product is
\[
 C_\lambda(v,a):=t_\lambda\,(v,a)\,t_\lambda^{-1}
       =\bigl(v+(I-A_a)\lambda,a\bigr).
\]
Its inverse is \(C_{-\lambda}\), since
\(C_{-\lambda}C_\lambda(v,a)=(v,a)\) and
\(C_\lambda C_{-\lambda}(v,a)=(v,a)\).
After projection to \(\bar\Lambda\), this is precisely the
simultaneous integral coboundary in
\eqref{maps:eq:B.6.15}, with the sign of \(\bar\lambda\)
chosen for the displayed conjugation direction. The computed
nonzero class therefore obstructs this ordinary-locus isotopy
as well. The same conjugation calculation applies to the return
and scalar shear in \cref{maps:src:B.6.8}.

\item Moreover $6\bar d_j=(\bar A_j-I)g$, and \eqref{maps:eq:B.6.16} shows
that no smaller positive multiple is a coboundary. Its
order is exactly six; the three nonzero Smith factors of
the stacked quotient coboundary matrix are $1,1,6$.
Since $Sd_j=d_j$, the defect of the $r$th iterate is $rd_j$,
so the sixth iterate is the first one for which this
particular obstruction vanishes. In the full lattice,
subtracting that integral coboundary gives
\begin{equation}
 6d_1-(A_1-I)g=-4d,\qquad
 6d_2-(A_2-I)g=3d.
 \hypertarget{tag-01VX}{}\label{maps:eq:B.6.17}
\end{equation}
These are the two scalar windings seen in \SeriesRef{push:src:C.3.5}, with the
inverse sign if one reverses its comparison direction.
They still have to be matched to the finite and cusp collars
to compute a diffeomorphism class of the compact sphere.

\item For the literal global-coordinate shear, the same equations give a further obstruction.
For a shift $h=2r$, a literal shear $-h\theta$ with a global
$\gamma$ coordinate would require the base windings of
$\theta$ to be $1/3,-1/4$, after solving the quotient
equations. Those are not integers. A scalar gauge whose
$h$th root is not globally defined is a different map; the
sixfold scalar representative in \SeriesRef{push:src:C.3.5} is of that latter kind.
On a simply connected ordinary base chart the translation
has an additive lift and can be interpolated, which proves
the local shear statement there. It does not give the
asserted isotopy over all of $B^\circ$.

\end{enumerate}
\end{proof}

\begin{corollary}[The affine obstruction for every sphere pair]\hypertarget{tag-02K0}{}\label{maps:src:B.6.8}
\StatementRecord{maps:src:B.6.8}{proved}{02K0}{\SeriesRef{maps:src:B.6.7}, \SeriesRef{maps:eq:B.6.6}}

For $k,l>0$, $\gcd(3k,4l)=1$, and sphere twist data
$4lN_0+3kN_1=\pm1$, the quotient affine class of the
positive-generator return of $X_{3k,4l}$ in
$H^1(P,\Lambda/\mathbb Z d)$ has exact order six. It obstructs an ordinary-locus isotopy to a pure
scalar shear, even after arbitrary base circle gauges.

\end{corollary}

\begin{proof}
\begin{enumerate}
\item Use the \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2} coordinates with $b=4lN_0+3kN_1=\pm1$ and
$h=2kl$. The fixed-data repeated-norm solutions in its
comparison proof are
\[
 \ell_1=(0,0,-2lN_0,0)^t,\qquad
 \ell_2=(0,-kN_1,0,0)^t.
\]
Their norms are respectively $-hN_0d$ and $-hN_1d$, as
required by the shift of the affine vectors. The remaining
cusp defect is
\[
 -M_0(\ell_1+A_1\ell_2)
       =(0,0,2lN_0-kN_1,kN_1)^t,
\]
which belongs to $\mathbb Zw\oplus\mathbb Zd$.
Thus these are the integral defects of the allowed fixed-data
closing comparison. Its quotient cocycle has the unique
rational coboundary
\[
 \bar\lambda=
 \left(\frac{4lN_0-3kN_1}{6},\,
       2lN_0-kN_1,\,2kN_1-2lN_0\right)^t.
\]
The last two coordinates are integral and the first is
$b/6-kN_1$. Since $b=\pm1$, the least positive integer
making all three coordinates integral is exactly six.
The integral coboundary computation gives the order assertion.
Proof item~\ref{iv:proof:B6.7:ordinary-isotopy} of
\cref{maps:src:B.6.7} identifies the basepoint track of an
ordinary-locus isotopy with a fibre period and its conjugation
with precisely this integral coboundary. It therefore gives the
stated obstruction to a scalar shear. For $(k,l,N_0,N_1)=(1,1,1,-1)$ the quotient defects
here and those of \eqref{maps:eq:B.6.6} differ by the integral coboundary
of $(-1,-3,4)^t$, checking their comparison convention.

\end{enumerate}
\end{proof}

\subsection{The free circle formula and fixed-curve replacement}

\begin{proposition}[The free-circle filling formula]\hypertarget{tag-02JJ}{}\label{maps:src:B.6.15}
\StatementRecord{maps:src:B.6.15}{proved}{02JJ}{\SeriesRef{maps:src:B.6.5}}

Let $Q$ be the oriented mapping torus of a diffeomorphism of
$S^2\times S^3$ preserving orientation and the positive generator
of $H^2$.  Choose generators $x\in H^2(Q;\mathbb Z)$ and
$y\in H^4(Q;\mathbb Z)$ so that $\langle xy,[Q]\rangle=1$, and write
\[
 x^2=ky,\qquad p_1(Q)=\ell y.
\]
Let $M\to Q$ be the principal circle bundle of Euler class $x$,
oriented as the boundary of the associated complex disc bundle
$W=D(L_x)$.  For $k\ne0$ its rational first Pontryagin class vanishes
and its normalized Eells--Kuiper invariant is
\begin{equation}
 \mu(M)=\frac{3\ell^2/k-8\ell-4k-12\operatorname{sign}(k)}{2688}
       \pmod {\mathbb Z}.
 \hypertarget{tag-01W6}{}\label{maps:eq:B.6.26}
\end{equation}
Moreover $\ell=4k+24r$ for an integer $r$, and equivalently
\[
 \mu(M)=\frac{k-\operatorname{sign}(k)+32r+144r^2/k}{224}
       \pmod {\mathbb Z}.
\]
For $k=0$, the condition $p_1(M)=0$ is equivalent to $\ell=0$,
and under this condition $\mu(M)=0$.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The fibre diffeomorphism acts trivially on integral cohomology, so
its Wang sequence gives the stated infinite cyclic groups in
degrees two and four.  Their product pairing is unimodular:
$y$ is the degree-three fibre generator swept around the mapping
circle.  The fibre has a unique spin structure, hence its mapping
torus is spin.  The index of its spin Dirac operator twisted by
$L_x$ is the degree-six characteristic number
\[
 \left\langle \widehat A(Q)e^x,[Q]\right\rangle
    =\frac{k}{6}-\frac{\ell}{24}\in\mathbb Z.
\]
Thus $\ell\equiv4k\pmod {24}$.

\item The tangent bundle of the disc bundle is stably the pullback of
$TQ\oplus L_x$, so $W$ has a spin$^c$ structure of determinant
$L_x$ and
\[
 z=x,\qquad p_1(W)=(\ell+k)y.
\]
On its boundary $L_x$ is canonically trivialized by the unit vector,
so this structure induces a spin structure on $M$.  The Gysin
sequence gives, when $k\ne0$,
\[
 H^4(M;\mathbb Z)\cong\mathbb Z\oplus\mathbb Z/|k|,
 \qquad p_1(M)=\ell\,\pi^*y
\]
with $\pi^*y$ generating the displayed torsion subgroup.  Hence
$p_1(M)$ vanishes rationally.  When $k=0$, the pullback of $y$
is injective and primitive, which proves the asserted equivalence.

\item Let $U$ be the integral Thom class of the oriented complex line
bundle.  The map $H^4(W,M)\to H^4(W)$ sends $Ux$ to $x^2=ky$.
Its intersection form therefore has matrix $(k)$ and signature
$\operatorname{sign}(k)$ when $k\ne0$.  The rational relative lift
of $p_1(W)$ is $(\ell+k)Ux/k$.  Thom integration gives
\[
 \langle p_1(W)^2,[W,M]\rangle=\frac{(\ell+k)^2}{k},\qquad
 \langle p_1(W)z^2,[W,M]\rangle=\ell+k,\qquad
 \langle z^4,[W,M]\rangle=k.
\]
For the last two products one may use the relative lift $U$ of
$z$, so their definitions do not require $z^2$ to be nonzero.
Insert these values into the spin$^c$ formula of \cite[Section~2.7, Lemma~2.41 and Proposition~2.43, pp.~26--27]{mapsCrowleyNordstrom19} to obtain
\eqref{maps:eq:B.6.26}; substitution of $\ell=4k+24r$ gives its second form.
If $k=\ell=0$, the middle intersection map is zero, $p_1(W)=0$,
and all the displayed relative products vanish, giving $\mu(M)=0$.

\end{enumerate}
\end{proof}

\begin{proposition}[The equivariant fixed-curve replacement]\hypertarget{tag-02JK}{}\label{maps:src:B.6.16}
\StatementRecord{maps:src:B.6.16}{proved}{02JK}{\SeriesRef{maps:src:B.6.4}, \SeriesRef{maps:src:D.2.14}, \SeriesRef{maps:src:B.6.3}, \SeriesRef{maps:eq:B.6.28}, \SeriesRef{maps:eq:B.6.29}, \SeriesRef{maps:eq:B.6.31}, \SeriesRef{maps:eq:B.6.30}; \cite[p.~47, existence theorem (b)]{mapsHaefliger61}}

The family and its even-shift closing maps admit a smooth
equivariant conifold replacement along the fixed curve of the
$\delta$ circle action. Its fibres are $S^3\times S^3$, the circle
action on them is free, and the finite logarithmic fillings are
unchanged. In the original ordered lattice $(g,u,w,d)$ the four
local monodromies of the resulting map to $B$ are
\begin{equation}
 A_1,\quad A_2,\quad
 C_1=I+w\otimes(u^*-g^*),\quad
 C_2=I+(w-d)\otimes g^*.
 \hypertarget{tag-01W7}{}\label{maps:eq:B.6.27}
\end{equation}
Their product is one. The marked parameter return has linear part
$S=I-2d\otimes g^*$ and the same finite affine defects as in
\cref{maps:src:B.6.4}; the two new cusp defects are zero.
On rational $H^3$ it preserves a two-step filtration with
one-dimensional quotients, acting as the identity on each quotient.
The resulting integral unipotent shear is not evaluated by these assertions.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first identify the period coordinates and the ruling.
Put $a_1=w$, $a_2=w-d$, $b_1=u$, $b_2=g+u$. The change from these
columns to $(g,u,w,d)$ is
\[
 Q=\begin{pmatrix}0&0&0&1\\0&0&1&1\\1&1&0&0\\0&-1&0&0\end{pmatrix},
 \qquad
 Q^{-1}=\begin{pmatrix}0&0&1&1\\0&0&0&-1\\-1&1&0&0\\1&0&0&0\end{pmatrix},
 \qquad \det Q=1.
\]
The short-period matrix in the original complex coordinates is
$P=\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)=P^{-1}$;
thus the normalized complex coordinate is $\zeta=Pz$.
Write $\eta=\log q/(2\pi i)$, $\tau=\eta+\tau_0$, and
$\beta_c=-\eta+K_c$ in Paper I's period matrix
\[
 \Pi_c=\begin{pmatrix}6\mu&\tau&1&0\\\beta_c&\mu&0&1\end{pmatrix}.
\]
Multiplication by $P\Pi_cQ$ gives the short columns $I$ and
\begin{equation}
 \Omega_{c,0}(q)=\frac{\log q}{2\pi i}I+H_c(q),\qquad
 H_c=\begin{pmatrix}
 \tau_0+\mu&\tau_0+7\mu+K_c\\-\mu&-\mu-K_c
 \end{pmatrix}.
 \hypertarget{tag-01W8}{}\label{maps:eq:B.6.28}
\end{equation}
All entries of $H_c$ are holomorphic at zero. In particular the
closing coordinate given by \SeriesRef{push:src:C.3.5} is
\[
 K_c=H_{c,21}-H_{c,22},\qquad H_{c,21}=-\mu,\qquad
 K_{c+h}=K_c+h,\quad
 H_{c+h}-H_c=\begin{pmatrix}0&h\\0&-h\end{pmatrix}.
\]
These identities specify the change of coordinates used below.
The cusp nilpotent sends $b_i$ to $a_i$ and kills $a_1,a_2$.
The reference fan has the three edge directions $a_1,a_2,a_1-a_2$.

\item On a sufficiently small cusp disc use
\begin{equation}
 \Omega_{c,s}(q)=\frac1{2\pi i}
 \begin{pmatrix}\log q&0\\0&\log(q-s)\end{pmatrix}+H_c(q),
 \qquad 0<|s|\ll1.
 \hypertarget{tag-01W9}{}\label{maps:eq:B.6.29}
\end{equation}
Here is a quotient construction with all its units. For $q_i=q,q-s$,
the $j$th chart of the infinite nodal chain is $x_jy_j=q_i$,
with dense coordinate $\xi_i=x_jq_i^j$. The adjacent maps and inverses are
\[
 x_{j+1}=1/y_j,\quad y_{j+1}=q_i y_j,
 \qquad x_j=q_i x_{j+1},\quad y_j=1/x_{j+1}.
\]
The product node charts are
\begin{equation}
 xy=q,\qquad zv=q-s,\qquad xy-zv=s.
 \hypertarget{tag-01WB}{}\label{maps:eq:B.6.30}
\end{equation}
Put $E_{ij}=\exp(2\pi iH_{c,ij}(q))$. The two long generators are
\[
 (\xi_1,\xi_2)\longmapsto(qE_{11}\xi_1,E_{21}\xi_2),\qquad
 (\xi_1,\xi_2)\longmapsto(E_{12}\xi_1,(q-s)E_{22}\xi_2).
\]
They shift the chain indices by $(1,0)$ and $(0,1)$, respectively.
Their remaining factors act in a node chart by
\[
 (x,y,z,v)\longmapsto
 (\lambda_1x,\lambda_1^{-1}y,\lambda_2z,\lambda_2^{-1}v).
\]
These maps have the reciprocal-unit inverses, commute with all
adjacent-chart maps, and commute with one another.

For completeness, the quotient estimates are uniform on a compact
parameter interval representing the closing loop. Put
$D_i=-\log|q_i|$ and $U_{ij}=\log|E_{ij}|$. Shrink the closed
$(q,s)$ region until $\|D^{-1}U\|_\infty<1/2$ on $q_1q_2\ne0$.
The matrix $\operatorname{Im}\Omega$ is then invertible with positive
determinant, by deforming its bounded remainder to zero while
retaining diagonal dominance. If a compact subset of the chain cover
is covered by finitely many index charts with coordinates bounded by
$R$, the relation $x_jy_j=q_i$ gives
\[
 -D_i-\log R\leq\log|x_j|\leq\log R.
\]
Two points of this subset related by the deck vector $n\in\mathbb Z^2$
therefore satisfy $\|(I-D^{-1}U)n\|_\infty\leq C$, where $C$
depends only on those charts and $R$. Hence $\|n\|_\infty\leq2C$.
The same bound at a central point follows by approximation in these
charts. This proves proper discontinuity. A fixed point at a
vanishing chain forces its index shift to be zero; in a remaining
nondegenerate chain the modulus $|q_iE_{ii}|<1$ then forces the other
shift to be zero. On the regular locus invertibility of the real
period matrix gives freeness.

A regular torus point has a representative $r+\Omega t$ with
$r,t\in[0,1]^2$. Exponentiation gives, for a uniform constant $K$,
$|q_i|e^{-K}\leq|\xi_i|\leq e^K$. Thus both $\xi_i$ and
$q_i/\xi_i$ lie in a compact subset of the index-zero charts.
Its closure meets every central orbit as well: approximate a central
point by regular points and use the preceding proper-discontinuity
bound between the compact representatives and a compact neighbourhood
of that point. A subsequence has a constant deck element.
This proves properness of the quotient over the closed base region.
The argument requires bounded holomorphic units and imposes no
symmetry on $H_c$.

At $s=0$ there is one node orbit. To identify its resolution, put
$M=\left(\begin{smallmatrix}x&z\\v&y\end{smallmatrix}\right)$
and record its image line $[p:r]$, with $xr=vp$, $zr=yp$.
The charts have coordinates $(t,h_1,h_2)$ and $(t',h'_1,h'_2)$,
where
\[
 t'=1/t,\qquad h'_1=th_1,\qquad h'_2=th_2,
 \quad (x,z,v,y)=(h_1,h_2,th_1,th_2).
\]
They give $\mathcal O(-1)\oplus\mathcal O(-1)$ over the exceptional
$\mathbb P^1$. On the dense torus $t=q/(\xi_1\xi_2)$; this is the
monomial map identifying its added edge with the stipulated
$d=a_1-a_2$ fan diagonal. The physical circle has weights
$(1,-1,-1,1)$ on $(x,y,z,v)$ and fixes this image line pointwise.
For general units the exact matrix factorization is
\[
 M\longmapsto
 \operatorname{diag}(\lambda_1\lambda_2,1)\,
 M\,\operatorname{diag}(\lambda_2^{-1},\lambda_1^{-1}),
 \qquad [p:r]\longmapsto[\lambda_1\lambda_2p:r].
\]
This identifies the fixed curve and extends its given torus
maps through the contraction and the smoothing.

\item We give the closing and collar maps together. In the original
short coordinates $(w,d)$ the closing vector is
\begin{equation}
 \overline b_{h,c}(q)=
 \left(-\frac h2\mu(q),
 -\frac h{12}K_c(q)+h\kappa_0(q)-\frac{h^2}{24}\right),
 \qquad K_c=H_{c,21}-H_{c,22}.
 \hypertarget{tag-01WC}{}\label{maps:eq:B.6.31}
\end{equation}
Here $\ell=-\eta/12+\kappa_0$ in \SeriesRef{push:src:C.3.5}.
In normalized short coordinates put $b_{h,c}=P\overline b_{h,c}$.
The multiplicative units are
$\lambda_1=\exp(2\pi i(\overline b_w+\overline b_d))$ and
$\lambda_2=\exp(-2\pi i\overline b_d)$.
They extend by the node formula above. Since $H_{c+h}-H_c$ is integral,
the full $E_{ij}$ agree at the two parameters. The closing units
therefore commute with both long generators without a chain-index shift.

Fix $c_*$, put $\sigma=c-c_*$, and define
\[
 T(c)=\left(-\frac{\sigma}{2}\mu,
 -\frac{\sigma}{12}K_{c_*}+\sigma\kappa_0-\frac{\sigma^2}{24}\right),\qquad
 B(c)=PT(c).
\]
Expansion of the square and $K_c=K_{c_*}+\sigma$ give
$B(c+h)-B(c)=b_{h,c}$. Consequently
$b_{h,c}+b_{k,c+h}=b_{h+k,c}$ exactly.
The coordinate $K_c$ in \eqref{maps:eq:B.6.31} is essential:
substituting the normalized entry $H_{c,21}=-\mu$ changes the
supplied vector by $(0,h(K_c+\mu)/12)$ and leaves the composition
residual $(0,hk/12)$ in the original short coordinates. At $h=k=2$ this is
$d/3$, which is nonzero on the regular torus because $d$ is primitive.

Take an annulus $\epsilon<|q|<2\epsilon$, with $|s|<\epsilon/4$,
and put
\[
 \Delta(q)=\frac{\operatorname{Log}(1-s/q)}{2\pi i}E_{22}.
\]
Let $\chi$ be a smooth radial function equal to one on its inner
collar and zero on its outer collar. Set
$\Omega_\chi=\Omega_{c,0}+\chi\Delta$,
$J_\chi=\operatorname{Im}\Omega_\chi$ and
$J_0=\operatorname{Im}\Omega_{c,0}$.
For small $|s|$, these real matrices remain invertible. The exact
maps of universal covers are
\[
 \begin{split}
 F_{c,\chi}(z)&=B(c)+z-B(c)
       -\chi\Delta J_\chi^{-1}\operatorname{Im}(z-B(c)),\\
 G_{c,\chi}(w)&=B(c)+w-B(c)
       +\chi\Delta J_0^{-1}\operatorname{Im}(w-B(c)).
 \end{split}
\]
They are mutual inverses. Indeed their linear parts take
$r+\Omega_\chi t$ to $r+\Omega_{c,0}t$ and back, for real $r,t$.
This proves equivariance for every period, including all entries
of $H_c$. Their real determinant ratio is $\det J_0/\det J_\chi>0$.
They fix real short translations, hence commute with the physical
circle. They are single valued on the annulus: $\Delta$ and $B(c)$
are single valued, and changing a logarithm adds only real integral
periods. Moreover $J_{\chi,c+h}=J_{\chi,c}$ and the linear parts
are unchanged by an even shift. The centering identity gives the
exact closing square
\[
 F_{c+h,\chi}(z+b_{h,c})=F_{c,\chi}(z)+b_{h,c}.
\]
The analogous identity holds for $G$. At $\chi=0$ these maps are
the identity; at $\chi=1$ they give the full inner-to-original
annular matching. Thus the cutoff bundle is explicitly identified
with the collar gluing, including the closing maps. Glue the original
exterior and retain its two finite logarithmic fillings. The result
is smooth; holomorphicity is used only in the inner chain region.
For the full parameter family the cusp radius and the bound on $|s|$
may be chosen smoothly as functions of $\operatorname{Im}c$, invariant
under the real even shifts. The construction above is uniform on
every compact parameter loop.

\item The new total-space charts are smooth for $s\ne0$, since the
only zero of the gradient of $xy-zv$ is the excluded origin.
At a regular torus the $d$-circle is free because $d$ is a primitive
column of its integral marking. At $q=0$, a possible deck equality
with a circle translate has zero first index shift. Its second
index shift is zero by $|q_2E_{22}|<1$. Since $zv=-s\ne0$, the
circle multiplier must be one. The argument at $q=s$ exchanges
the two indices. This also rules out finite stabilizers at both
rank-one fibres.

For the unchanged finite caps, let their orders be $m_1=3,m_2=4$
and their invariant translation vectors be
$v_1=(1,2,-4,0)$, $v_2=(-1,-3,3,0)$. The matrices $A_j$ fix $d$
and preserve $g^*$. A circle translate agreeing with the $r$th deck
map would give $r g^*(v_j)/m_j=0$ modulo $\mathbb Z$.
Since $g^*(v_j)=\pm1$, this forces $r=0$ modulo $m_j$; primitivity
then forces the circle translate to be the identity. On the remaining
exterior the original action was already free. This proves global
freeness for the constructed family.

\item We verify the smooth fibre and the attaching map.
The original underlying manifold is $S^6$ by
\SeriesRef{maps:src:D.2.14} at the sphere datum.
Haefliger's existence theorem (b) on p.~47 of \cite{mapsHaefliger61}
applies to $S^2\hookrightarrow S^6$ with $n=2,m=6,k=0$:
$6>4$, $2\geq2$, and the required relative homotopy groups through
degree one vanish. All maps $S^2\to S^6$ are homotopic. The ambient
isotopy equivalence on the same page therefore carries the parametrized sphere to the standard one by an orientation-preserving
diffeomorphism.

The real normal framing and the conifold boundary map can both be
written in quaternions. Let $I,J,K$ be quaternion units and let
$\iota$ be the commuting complex unit. A model of
$\mathcal O(-1)^{\oplus2}$ is
\[
 (S^3\times\mathbb H)/((\varphi,\zeta)\sim(\varphi e^{I\theta},e^{-I\theta}\zeta)).
\]
The map
\[
 [(\varphi,\zeta)]\longmapsto(\varpi,\upsilon)=(\varphi I\varphi^{-1},\varphi\zeta)
\]
is an oriented real bundle isomorphism with $S^2\times\mathbb H$.
Its inverse uses any Hopf lift $\varphi$ of $\varpi$ and $\zeta=\varphi^{-1}\upsilon$; the
change of lift is precisely the stated equivalence. Two oriented
framings differ, after polar decomposition, by a map
$S^2\to SO(4)$. This map lifts through $S^3\times S^3\to SO(4)$
and extends over $D^3$, since $\pi_2(S^3)=0$. The resulting boundary
framing change $(\varpi,\upsilon)\mapsto(\varpi,R(\varpi)\upsilon)$ extends over $D^3\times S^3$
by $(x,\upsilon)\mapsto(x,\widetilde R(x)\upsilon)$, with inverse using $\widetilde R(x)^{-1}$.
Changes of tubular charts are isotopic to their normal derivative:
conjugate by the fibre dilation $(\varpi,v)\mapsto(\varpi,tv)$ and let $t$
decrease to zero. Their positive-definite derivative factors are
removed through polar decomposition. This compares the tube
with the framing transported by the ambient isotopy.

The complex quaternion norm is the determinant of its $2\times2$
complex matrix representation. In these coordinates the resolution
map is
\[
                         (\varpi,\upsilon)\longmapsto \upsilon-\iota\varpi\upsilon.
\]
Indeed $\upsilon=\varphi\zeta$, $\varpi=\varphi I\varphi^{-1}$ give $\varphi(1-\iota I)\zeta$;
$1-\iota I=\operatorname{diag}(2,0)$, so its image is exactly the
line of the chosen resolution. After a constant complex rescaling
taking $s$ to a positive real number $\varepsilon$, the smoothing is
\[
 (\upsilon,\vartheta)\longmapsto\sqrt{\varepsilon+|\vartheta|^2}\,\upsilon+\iota\upsilon\vartheta,
 \qquad (\upsilon,\vartheta)\in S^3\times\operatorname{Im}\mathbb H.
\]
For $z=x+\iota y$ the inverse is $\upsilon=x/|x|$, $\vartheta=\upsilon^{-1}y$.
The equation $N_{\mathbb C}(z)=\varepsilon$ gives $\vartheta$ imaginary
and $|x|^2=\varepsilon+|\vartheta|^2$. Thus a truncation is $S^3\times D^3$.
The explicit punctured-collar map is
\[
 \varrho\upsilon+\iota\varrho\upsilon\chi\longmapsto\sqrt{\varrho^2+\varepsilon}\,\upsilon+\iota\varrho\upsilon\chi
 \qquad(\varrho>0,\ \chi\in S^2).
\]
It yields the boundary identification and its extending cap map
\[
 \psi(\varpi,\upsilon)=(\upsilon,-\upsilon^{-1}\varpi\upsilon),\qquad
 \Phi(\upsilon,\vartheta)=(-\upsilon\vartheta\upsilon^{-1},\upsilon),\qquad \Phi\psi(\varpi,\upsilon)=(\varpi,\upsilon).
\]
The inverse of $\Phi$ is $(a,\upsilon)\mapsto(\upsilon,-\upsilon^{-1}a\upsilon)$.
The compact collar identification used in the family is isotopic to
this one: choose horizontal lifts tangent to the common boundary,
interpolate the lifts, and integrate along the fixed radial
smoothing path. Reverse flow gives the inverse throughout. Averaging
these lifts over the physical circle retains equivariance. The
resulting boundary isotopy extends over a collar of the cap.

Here are the resulting exterior and orientation maps. Write
$S^6=\{(a,b)\in\mathbb R^3\times\mathbb R^4:|a|^2+|b|^2=1\}$,
with standard sphere $b=0$. Its tube is
$(\varpi,b)\mapsto(\sqrt{1-|b|^2}\varpi,b)$; its exterior is
$(a,\upsilon)\mapsto(a,\sqrt{1-|a|^2}\upsilon)$. After positive rescaling of their
radii they meet with the same $(\varpi,\upsilon)\in S^2\times S^3$.
Using the extending framing map and $\Phi$, the replacement is exactly
\[
 (D^3\times S^3)\cup_{\mathrm{id}}(D^3\times S^3)
                  =(D^3\cup_{S^2}D^3)\times S^3.
\]
The double maps to $S^3$ by
\[
 x\longmapsto\left(\pm\cos\frac{\pi|x|}{2},
              \frac{\sin(\pi|x|/2)}{|x|}x\right)
\]
on its two halves, with the smooth limiting value at zero.
In signed boundary collars the cosine coordinate is odd and the
sine coordinate is even, so this is a smooth diffeomorphism.
Orient the $\varpi$-sphere by its complex orientation; at $\varpi=I$ its
positive basis is $(K,J)$, so orient the three-disc by $(I,K,J)$.
The smoothing product basis at $(\upsilon,\vartheta)=(1,0)$ has positive complex
orientation. The derivative of $\Phi$ interchanges two blocks of
dimension three and negates one of them, hence preserves orientation.
The exterior has orientation $-\Omega_{D^3}\wedge\Omega_{S^3}$ and
the cap has $+\Omega_{D^3}\wedge\Omega_{S^3}$. Assigning the positive
hemisphere to the cap and the negative hemisphere to the exterior
therefore gives the asserted oriented $S^3\times S^3$.

\item The two primitive monodromies send $b_1$ to $b_1+a_1$
and $b_2$ to $b_2+a_2$, respectively, fixing the other three basis
vectors. The matrix $Q$ gives \eqref{maps:eq:B.6.27}.
Their product sends $g$ to $g-d$ and $u$ to $u+w$; the product
$A_1A_2$ sends $g$ to $g+d$ and $u$ to $u-w$. Each fixes $w,d$,
so $A_1A_2C_1C_2=I$.
The exact period identity $\Pi_{c+h}(I-hd\otimes g^*)=\Pi_c$
gives $S$ at $h=2$, and each of the four peripheral maps commutes
with $S$.

For clarity the affine calculation retains the conjugation direction.
Write $a_j(x)=A_jx+v_j/m_j$, $\Psi(x)=Sx+t$, with the noninvariant
part of $t$ equal to $-g/6$. The commutator $\Psi a_j\Psi^{-1}a_j^{-1}$
is translation by
\[
 d_j=(S-I)v_j/m_j+(I-A_j)t.
\]
For $j=1$ its two terms are $-2d/3$ and $u-w-d/3$;
for $j=2$ they are $d/2$ and $-w+d/2$.
Thus $d_1=u-w-d$, $d_2=-w+d$, and $d_1+A_1d_2=0$.
At each new cusp the complete holomorphic logarithm
$b_{h,c}(q)$ is single valued and its unit map commutes exactly
with the corresponding chain generator, without an index shift.
Each new affine defect is therefore zero individually.

\item We establish the filtration directly from this surgery and
then compare the cohomology calculation. Let $N=S^2\times D^4$,
$E=S^6\setminus\operatorname{int}N$, $L=\partial N$, and let
$C=S^3\times D^3$ be the new cap. The preceding maps identify
$E$ with $D^3\times S^3$. In the Mayer--Vietoris sequence the map
$H_3(L)\to H_3(E)\oplus H_3(C)$ is $(1,e)^t$, $e=\pm1$,
and its cokernel is identified with $\mathbb Z$ by
$(a,b)\mapsto b-ea$, with inverse $n\mapsto[(0,n)]$.
The map from $H_2(L)$ to the two pieces is zero. Consequently
\[
 0\longrightarrow L_v\longrightarrow H_3(Y_s;\mathbb Z)
          \longrightarrow H_2(L;\mathbb Z)\longrightarrow0,
 \qquad L_v\cong\mathbb Z.
\]
Here $L_v$ is the primitive image of the cap's zero-section $S^3$.
The sphere fibre on $\partial C$ bounds a three-disc in $C$ and a
mapped three-ball in $E$; their difference maps to the primitive
generator of $H_2(L)$. This gives an integral splitting as groups.
The coherent closing units are joined to the identity by exponentiating
a real multiple of their specified logarithms, while preserving
$xy-zv=s$ and $q$. They therefore act by $+1$ on $L_v$.
On $H_2(L)$ the corresponding image-line map
$[p:r]\mapsto[\lambda_1\lambda_2p:r]$ has degree $+1$.
The family return preserves this sequence and acts by $+1$ on its
two quotients. Dualizing over $\mathbb Q$ proves the stated
filtration; an adapted integral basis gives a unipotent matrix.

Here is a check of every Leray term appearing in the matrix argument.
Let $j$ include the four-value complement and put $V=R^1g_*\mathbb Q$
there. At a finite cap, passage to its root cover and rational
finite-group transfer identify the central-fibre cohomology with the
invariants of $A_j$. At either new cusp the normalization is a
$\mathbb P^1$ bundle over the surviving elliptic curve. Its constant
unit multiplier is topologically trivial: in a lift
$z=x+\omega y$ of that curve, multiply the normal coordinate by
$\exp(-2\pi iH_{12}y)$, exchanging indices at the other cusp.
The two sections are identified by the translation with the given
complex lift $v=H_{21}$ on the elliptic curve. If $f:\mathbb P^1\to[0,1]$ has values $0,1$ at those
sections, $(w,z)\mapsto(w,z-f(w)v)$, with inverse adding $f(w)v$,
identifies this gluing with the product of a nodal curve and the
elliptic curve. The nearby-to-central map pinches the primitive
$a_i$ cycle. On its two-dimensional torus factor its cohomological
image is spanned in degrees $0,1,2$ by $1,b_i^*,a_i^*\wedge b_i^*$.
Tensoring with the surviving elliptic cohomology gives precisely
the invariants of the full exterior-power monodromy. These stalk and specialization maps prove
\[
                         R^{\nu}g_*\mathbb Q=j_*\bigwedge^{\nu}V.
\]

For a representation $W=\bigwedge^{\nu}V$, put
$T_i=\bigwedge^{\nu}(A_i^{-T})$, using $C_1,C_2$ for the last two
matrices, and $P_i=T_1\cdots T_{i-1}$.
The parabolic complex is
\[
 W\xrightarrow{\ d_0\ }\bigoplus_i\operatorname{im}(T_i-I)
      \xrightarrow{\ d_1\ }W,\qquad
 d_0v=((T_i-I)v)_i,\quad d_1(v_i)=\sum_iP_iv_i.
\]
The relation $T_1T_2T_3T_4=I$ gives $d_1d_0=0$.
The kernel of $d_1$ is the peripheral cocycle space;
quotienting by $d_0$ gives $H^1(B,j_*W)$. The dual of its cokernel
is the common invariant subspace of $W^*$: the equations for the
successive prefix images successively say $\lambda T_i=\lambda$.
Thus the complex computes all three cohomology degrees.
In the ordered exterior bases, direct elimination gives
\[
\begin{array}{c|ccccc}
\nu&0&1&2&3&4\\\hline
\dim W&1&4&6&4&1\\
\dim C^1&0&6&12&6&0\\
\operatorname{rank}d_0&0&3&6&3&0\\
\operatorname{rank}d_1&0&3&6&3&0\\
(\dim H^0,\dim H^1,\dim H^2)&(1,0,1)&(1,0,1)&(0,0,0)&(1,0,1)&(1,0,1)
\end{array}
\]
The only total-degree-three terms are $E_2^{0,3}=\mathbb Q$ and
$E_2^{2,1}=\mathbb Q$. Their possible $d_2$ targets and sources
in exterior degree two vanish, so both survive.
The first invariant is $g^*\wedge u^*\wedge w^*$ and is fixed by
$S^{-T}$. In degree one, if $\delta=d^*$ and $\gamma=g^*$,
\[
 (C_2^{-T}-I)\delta=\gamma,\qquad
 (S^{-T}-I)\delta=2\gamma.
\]
Hence the return is also the identity on the one-dimensional
coinvariant $E_2^{2,1}$.

This is the same filtration as the surgery filtration just proved.
In the quadric coordinates the vanishing real $S^3$ projects to
the segment from $0$ to $s$, since $q$ is a nonnegative real
multiple of $s$. Choose a base one-skeleton containing that segment
and the critical values. Leray filtration $F^2$ vanishes on its
preimage, so it annihilates $L_v$. Both are rank-one subspaces of
$H^3(Y_s;\mathbb Q)$, giving
$F^2=\operatorname{Hom}(H_3(Y_s)/L_v,\mathbb Q)$.
Saturation recovers the primitive integral rank-one sublattice.

For the analytic smoothing of \cref{maps:src:B.6.3}, the quadruple
in these same original coordinates is
$A_1,A_2,I+w\otimes u^*,I-d\otimes g^*$.
The identical parabolic complex gives
\[
 \dim H^0=(1,1,1,1,1),\qquad
 \dim H^1=(0,0,2,0,0),\qquad
 \dim H^2=(1,1,1,1,1).
\]
In particular its invariant exterior-degree-three class is present
on $E_2$. Its $E_2^{1,2}=\mathbb Q^2$ has no incoming or outgoing
differential over this two-dimensional base. Since the analytic smoothing has $b_3=2$, by \cref{maps:src:B.6.3}, the two maps
\[
 d_2:E_2^{0,2}\longrightarrow E_2^{2,1},\qquad
 d_2:E_2^{0,3}\longrightarrow E_2^{2,2}
\]
are isomorphisms there. Thus its total $H^3$ is its surviving
$E_2^{1,2}$, whereas the exact construction here has the two
surviving terms just computed. The monodromies are related explicitly:
$C_1=(I+w\otimes u^*)(I-w\otimes g^*)$ and
$C_2=(I+w\otimes g^*)(I-d\otimes g^*)$, so their outer product
is unchanged. These formulas and the displayed filtrations specify
what has changed. The analytic smoothing's Torelli action is on its surviving
$E_2^{1,2}$. The fixed-curve replacement has the two identity
quotient actions computed above.
\end{enumerate}
\end{proof}

\subsection{The quotient characteristic numbers and return}

\begin{proposition}[The quotient Pontryagin class]\hypertarget{tag-02JL}{}\label{maps:src:B.6.17}
\StatementRecord{maps:src:B.6.17}{proved}{02JL}{\SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.1}, \SeriesRef{maps:src:B.6.15}, \SeriesRef{maps:src:D.2.14}, \SeriesRef{maps:eq:B.Q3}, \SeriesRef{maps:eq:B.Q9}, \SeriesRef{maps:eq:B.Q6}, \SeriesRef{maps:eq:B.Q7}, \SeriesRef{maps:eq:B.Q8}, \SeriesRef{maps:eq:B.Q4}}

Use the fixed-circle replacement of \cref{maps:src:B.6.16}, the positive parameter
loop, and the mapping-torus convention
$(z,1)\sim(\Phi z,0)$ of \cref{maps:src:B.6.1}.  Let $M_s$ be its
seven-dimensional mapping torus and let
\[
 \pi:M_s\longrightarrow Q=M_s/S^1_\delta
\]
be the principal circle bundle. We use the associated-line convention
\(U=M^{-1}\) of \cref{night:P3K.68}, where \(M\) is the genuine
physical nonzero-vector line, and put \(x=c_1(U)\).
The exact map on nonzero vectors sends \(v\in M\) to the unique
functional \(D(v)\in M^{-1}\) with \(D(v)(v)=1\); thus
\(D(cv)=c^{-1}D(v)\), so it inverts the physical circle character.
Orient $Q$ by putting the positive $\delta$ direction first
in the orientation of $M_s$.  The bundle over the parameter
circle has fibre $S^2\times S^3$.  The class $x$ is primitive,
and there is a unique $y\in H^4(Q;\mathbb Z)$ with
$\langle xy,[Q]\rangle=1$.  If $Z_1,Z_2\subset Q$ are the
quotients of the two swept critical elliptic curves, oriented
by their complex normal bundles, then
\begin{equation}
 p_1(Q)=-2\operatorname{PD}_Q(Z_1+Z_2),\qquad
 \langle x,[Z_1]\rangle=-2,\quad
 \langle x,[Z_2]\rangle=0.
 \hypertarget{tag-01X4}{}\label{maps:eq:B.Q1}
\end{equation}
Consequently
\begin{equation}
                       p_1(Q)=4y.
 \hypertarget{tag-01X5}{}\label{maps:eq:B.Q2}
\end{equation}
This gives \(\ell_U=4\) in \cref{maps:src:B.6.15}.
Keep the quotient orientation fixed. For the physical line put
\(x_M=-x\) and \(y_M=-y\). Then
\(\langle x_My_M,[Q]\rangle=\langle xy,[Q]\rangle=1\), and
\(p_1(Q)=-4y_M\), so \(\ell_M=-4\). These assertions follow from
the displayed dual-line map on the same oriented quotient.
The cup coefficient in \(x^2=k_Uy\) is evaluated in
\cref{maps:src:B.6.20}, and the relative Pontryagin number of
the parametrized surgery trace is computed in
\cref{maps:src:B.6.19}.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item The quotient of each six-dimensional fibre is
$B_5=S^2\times S^3$, by the free-circle description in
\SeriesRef{maps:src:D.2.14} applied to the nullsphere surgery.  Its circle Euler
class is primitive.  One can see its generator geometrically:
the vanishing $S^3$ of the local conifold smoothing is
invariant under the free circle, and its quotient is the new
$S^2$ in $B_5$.  The restricted circle bundle is a Hopf bundle,
so its Euler number has absolute value one.  In particular
this sphere generates $H_2(B_5;\mathbb Z)$.
The return preserves the circle orientation and hence its
Euler class.  The integral Wang sequence, with
$H^1(B_5)=0$, gives
\begin{equation}
 H^2(Q;\mathbb Z)\xrightarrow{\;\cong\;}H^2(B_5;\mathbb Z).
 \hypertarget{tag-01X6}{}\label{maps:eq:B.Q3}
\end{equation}
It also gives $H^4(Q;\mathbb Z)=\mathbb Z$ and no torsion
in these degrees.  Integral duality proves the assertion
about $y$.

\item We keep the complex structures on all torus fibres and on
the local finite and nodal models.  On the interpolating
annulus in \cref{maps:src:B.6.16}, the period matrix is smooth in the base.  It nevertheless defines a smooth
vertical complex structure.  An invariant horizontal
distribution extends it to an almost complex structure on
the six-dimensional fibres, making the map to $B$
pseudoholomorphic wherever it is a submersion and agreeing
with the local complex structures near every critical
fibre.  Such horizontal choices form an affine space off
the critical collars, so they can be patched there and
averaged over $S^1_\delta$.  They are made on the parameter
mapping torus itself.  Thus they respect the closing
map on the whole parameter mapping torus.

\item Let $E$ be the resulting complex rank-three bundle tangent
to the six-dimensional fibres of $M_s\to S^1$.  The circle
action on $E$ is complex linear, and it is free on the base.
It descends to a complex bundle $\overline E$ on $Q$.
The vector field $\delta$ and the parameter direction are
invariant trivial real lines, so the real bundles satisfy
\begin{equation}
 (\overline E)_{\mathbb R}\oplus\mathbb R
                         \cong TQ\oplus\mathbb R.
 \hypertarget{tag-01X7}{}\label{maps:eq:B.Q4}
\end{equation}
In particular $p_1(Q)=p_1(\overline E)$.

\item Write $F:Q\to B$ for the descended base map.  At a multiple
fibre of order $m_i$, divide the derivative by its known
factor of order $m_i-1$.  Its resulting target line on $Q$
is
\begin{equation}
 \overline L=F^*TB\otimes
        \mathcal O_Q\!\left(-\sum_i(m_i-1)\overline S_i\right),
 \hypertarget{tag-01X8}{}\label{maps:eq:B.Q5}
\end{equation}
where $\overline S_i$ is the quotient of the reduced
multiple-fibre divisor in $M_s$.  The notation
$\mathcal O_Q(\overline S_i)$ means the complex line defined
by its oriented complex normal bundle; no complex structure
on all of $Q$ is required.
The generating sphere just described lies inside the
conifold patch, whose base image is a disc.  Therefore
$F^*[\mathrm{point}]$ evaluates to zero on that sphere.
Equation \eqref{maps:eq:B.Q3} proves that it is zero in $H^2(Q;\mathbb Z)$.
The local root-disc model also gives, as an equality of
integral divisor classes on $Q$,
\[
 m_i[\overline S_i]=F^*[\mathrm{point}]=0.
\]
Since $H^2(Q;\mathbb Z)$ is torsion free, every
$[\overline S_i]$ is zero.  Thus
\begin{equation}
                         c_1(\overline L)=0.
 \hypertarget{tag-01X9}{}\label{maps:eq:B.Q6}
\end{equation}

\item The determinant of $\overline E$ is also trivial in
cohomology.  It suffices by \eqref{maps:eq:B.Q3} to test it on the new
sphere.  Its inverse image is the local vanishing $S^3$ in
\[
                         xy-zv=s\subset\mathbb C^4.
\]
The circle weights are $(1,-1,-1,1)$.  The holomorphic
residue volume form of this hypersurface is nowhere zero
and invariant: the numerator has total weight zero and
the defining equation has weight zero.  It trivializes the
equivariant determinant on this $S^3$, hence trivializes
the descended determinant on its Hopf quotient.  Therefore
\begin{equation}
                         c_1(\overline E)=0.
 \hypertarget{tag-01XA}{}\label{maps:eq:B.Q7}
\end{equation}
This computes the determinant class on the generating sphere.

\item Let $V$ denote the rank-two logarithmic vertical tangent
bundle.  It is the ordinary vertical tangent bundle away
from the critical curves.  Near a rank-one node with
$q=xy$ and elliptic coordinate $z$, it is the locally free
bundle with evaluation generators
$x\partial_x-y\partial_y$ and $\partial_z$.
These local extensions glue to the ordinary kernel off
the critical loci.  They descend to $\overline V$ on $Q$.
The complex vector field generated by $\delta$ is an
invariant nowhere-zero section of $V$: the circle is free,
and at either node it has a primitive component in the
surviving elliptic direction.  Hence
\begin{equation}
                         c_2(\overline V)=0.
 \hypertarget{tag-01XB}{}\label{maps:eq:B.Q8}
\end{equation}

\item After division at the multiple fibres, the derivative
has no remaining failure of surjectivity except the two
rank-one critical loci.  Near each, the complex Koszul
resolution of $(x,y)$ identifies its cokernel with the
target line restricted to the critical curve.  These local
resolutions and the kernel off the critical curves
give the following identity in complex topological
$K$-theory of $Q$:
\begin{equation}
 [\overline E]=[\overline V]+[\overline L]
       -[\overline L|_{Z_1}]-[\overline L|_{Z_2}].
 \hypertarget{tag-01XC}{}\label{maps:eq:B.Q9}
\end{equation}
Here the last two terms mean the supported $K$-classes,
extended by their complex-normal Thom classes.  Their
degree-four Chern characters are
$\operatorname{PD}_Q(Z_1)$ and
$\operatorname{PD}_Q(Z_2)$, respectively.  The identity
is consequently valid for the smooth interpolation as
well: it is exact off the critical curves, and on their
neighbourhoods it is the displayed holomorphic Koszul
calculation, together with its smooth interpolation.

\item The degree-two part of \eqref{maps:eq:B.Q9}, together with \eqref{maps:eq:B.Q6}--\eqref{maps:eq:B.Q7},
gives $c_1(\overline V)=0$.  Its degree-four part and
\eqref{maps:eq:B.Q8} then give
\[
 c_2(\overline E)=\operatorname{PD}_Q(Z_1+Z_2).
\]
Equations \eqref{maps:eq:B.Q4} and \eqref{maps:eq:B.Q7} prove the first formula of
\eqref{maps:eq:B.Q1} integrally.  Equality first in rational cohomology
suffices here because $H^4(Q;\mathbb Z)$ is torsion free.

\item We compute the two line evaluations using the physical
circle character and the dual map specified in the statement.
Use the short and long bases of \cref{maps:src:B.6.16}, and let
$\kappa$ be the positive parameter direction. At the first node,
the surviving elliptic basis is $(a_2,b_2)$, with that complex
orientation, and
\[
 \delta=-a_2,\qquad S b_2=b_2+2a_2.
\]
Write its mapping-torus seam as
\[
 (\alpha,\beta,1)\sim(\alpha+2\beta,\beta,0).
\]
The physical angular coordinate is $\theta=-\alpha$, so positive
$\delta$ rotation adds to $\theta$. Consequently the physical
circle section with $\theta=0$ satisfies
\[
 p_1(\beta)=p_0(\beta)e^{-4\pi i\beta}.
\]
For the physical line $M$, the convention
$[pg,z]=[p,gz]$ gives the frame relation
$e_1=g e_0$, with $g(\beta)=e^{-4\pi i\beta}$. Its coefficient
clutch is therefore
\[
 (\beta,1,z)\sim(\beta,0,e^{-4\pi i\beta}z).
\]
In the frame convention $\nabla e=eA$, a compatible unitary
connection and its curvature are
\[
 A_M=-4\pi i\kappa\,d\beta,\qquad
 F_M=4\pi i\,d\beta\wedge d\kappa,\qquad
 c_1(M)=-2\,d\beta\wedge d\kappa.
\]
Indeed $A_M|_{\kappa=1}-A_M|_{\kappa=0}=g^{-1}dg$.
The positive-$\delta$-first quotient orientation and the complex
normal orientation give $Z_1$ the orientation $-(b_2,\kappa)$.
Thus $\langle c_1(M),[Z_1]\rangle=2$.

The dual frame is $e^\vee$, with $e^\vee(e)=1$.
It satisfies $e_1^\vee=g^{-1}e_0^\vee$, and the specified map on
nonzero vectors is
\[
 D(z e)=z^{-1}e^\vee.
\]
This map fixes the orbit base and respects the two coefficient
clutches: $z_0=gz_1$ gives $z_0^{-1}=g^{-1}z_1^{-1}$.
In particular the clutch, connection and curvature of $U=M^{-1}$
are
\[
 (\beta,1,w)\sim(\beta,0,e^{4\pi i\beta}w),\qquad
 A_U=-A_M,\qquad F_U=-F_M.
\]
Hence $x=c_1(U)=2\,d\beta\wedge d\kappa$ on this torus, and on
the same fixed orientation
\[
                         \langle x,[Z_1]\rangle=-2.
\]

At the second node, the surviving basis is $(a_1,b_1)$,
$\delta=a_1$, and the return acts as the identity on that
lattice. The physical clutch has degree zero: its winding is
the coefficient of $a_1$ acquired by the returning $b_1$ loop.
Write it as $g_1(\beta)=e^{2\pi i f(\beta)}$, with $f$ real and
periodic. For a cylinder frame with top relation
$e_1(\beta)=g_1(\beta)e_0(\psi(\beta))$, where $\psi$ is the
induced return on the quotient circle, choose a smooth
$\chi(\kappa)$ equal to zero near $0$ and one near $1$.
The frame
\[
 \widetilde e(\beta,\kappa)
      =e^{-2\pi i\chi(\kappa)f(\beta)}e(\beta,\kappa)
\]
matches across the seam, with all derivatives, and is nowhere
zero. The connection in the original frame is
$A_{M_1}=2\pi i\,d(\chi f)$, whose curvature is zero;
in $\widetilde e$ it is the zero connection.
The dual frame $\widetilde e^\vee$ gives the corresponding
trivialization of $U$ on $Z_2$. Thus
\[
                         \langle x,[Z_2]\rangle=0.
\]
These calculations give the two line evaluations in
\eqref{maps:eq:B.Q1}. Pairing the supported Pontryagin identity
in that equation with $x$ gives
\[
 \langle xp_1(Q),[Q]\rangle=-2(-2+0)=4.
\]
Since $\langle xy,[Q]\rangle=1$ and $H^4(Q;\mathbb Z)=\mathbb Zy$,
this proves \eqref{maps:eq:B.Q2}. The same-base duality sends
$x_M=-x$ and $y_M=-y$, giving the stated physical coefficient.

\end{enumerate}
\end{proof}

\begin{theorem}[The integral cup coefficient of the reference quotient]\hypertarget{tag-02JP}{}\label{maps:src:B.6.20}
\StatementRecord{maps:src:B.6.20}{proved}{02JP}{\SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.17}}

For the marked fixed-curve surgery of the minimal $(3,4)$ family in
\cref{maps:src:B.6.16}, let $Q$ be the six-dimensional free-circle quotient of the
parameter mapping torus. In the explicit convention of
\cref{maps:src:B.6.17} and \cref{night:P3K.68}, its primitive class is
\(x=c_1(U)\), where \(U=M^{-1}\) is the meridian-one dual of the
physical line. It satisfies \(|\langle x^3,[Q]\rangle|=1\).
Here \(\ell_U=4\), and the spin congruence of
\cref{maps:src:B.6.15} gives \(k_U=1\).
With the same quotient orientation, the dual-line morphism gives
\(x_M=-x\), \(y_M=-y\), and hence
\[
 (k_U,\ell_U)=(1,4),\qquad (k_M,\ell_M)=(-1,-4).
\]
Indeed \(x_M^2=x^2=y=-y_M\) and \(p_1(Q)=4y=-4y_M\).
Both pairs have index \((4k-\ell)/24=0\).

\end{theorem}
\begin{proof}
\begin{enumerate}
\item Let $\Lambda=\mathbb Zg\oplus\mathbb Zu\oplus
\mathbb Zw\oplus\mathbb Z\varkappa$ be the integral lattice
of a regular four-torus in the free-circle quotient. Its ordered
basis has dual forms $\gamma,\upsilon,\omega,\kappa$.
Thus $\varkappa$ is the parameter generator; the cup coefficient remains $k_U$.  The four homology matrices are
\[
 A_1=\begin{pmatrix}1&0&0&0\\6&0&1&-1\\-6&-1&-1&1\\0&0&0&1\end{pmatrix},\quad
 A_2=\begin{pmatrix}1&0&0&0\\0&0&-1&0\\-6&1&0&1\\0&0&0&1\end{pmatrix},
\]
\[
 C_1=I+w(u^*-g^*),\qquad C_2=I+wg^*,\qquad A_1A_2C_1C_2=I.
\]
The finite caps have orders $3,4$ and power vectors
$v_1=(1,2,-4,0)$, $v_2=(-1,-3,3,0)$.
The other two caps are the ordinary primitive nodal products after
quotienting by the free transverse circle. The Wang and surgery calculation of \cref{maps:src:B.6.17}
gives $H^2(Q;\mathbb Z)=\mathbb Z$, generated by $x=c_1(U)$.
Its restriction to a regular fibre follows from the lifted closing
$S=I-2d\otimes g^*$ of \cref{maps:src:B.6.16}. On the regular
torus $T_{g,\varkappa}$ generated by $g,\varkappa$, let
$\xi,\tau$ be the local real lifts of their angular coordinates,
so $\gamma=d\xi$ and $\kappa=d\tau$. At the top-to-bottom
parameter seam the physical angular coordinate changes by
$-2\xi$. The physical frame therefore has clutch
$e^{-4\pi i\xi}$. Its compatible connection is
$A_M=-4\pi i\tau\,d\xi$, and the dual connection is $A_U=-A_M$.
The convention $c_1=iF/(2\pi)$ gives
\[
 c_1(M)|_{T_{g,\varkappa}}=-2\gamma\wedge \kappa,\qquad
 x|_{T_{g,\varkappa}}=c_1(U)|_{T_{g,\varkappa}}=E_0=2\gamma\wedge \kappa.
\]
These maps keep the physical circle, parameter and quotient orientation
fixed. The restriction is nonzero, so restriction on the one-dimensional
space $H^2(Q;\mathbb Q)$ is injective.

\item \textbf{Closed forms on the exterior.}
Remove four discs from the oriented base sphere and choose three disjoint
arcs from the fourth boundary to the first three.  A flat torus bundle over
this surface retracts over the resulting graph. Fibrewise constant forms
and forms supported in disjoint narrow strips about these arcs give a
multiplicative de Rham model: the fibre part is the exterior algebra of
$\gamma,\upsilon,\omega,\kappa$; the first three meridian parts are one-forms with values in this
algebra, with differential $A_i^T-I$.  This assertion can also be checked
by cutting the base to a disc, using the linear torus gluings, and
applying de Rham Mayer--Vietoris. In particular, representatives whose
mixed base terms have disjoint support have no product containing two
such base terms.

\item The lifted circle monodromies give the following representative
of $x$ on the exterior, through the explicit coboundary identity displayed below:
\[
 E_0=2\gamma\wedge\kappa,\qquad
 \eta_1=-4\gamma-\omega,\quad\eta_2=-3\gamma+\upsilon+\kappa,\quad\eta_3=0.
\]
Here a boundary path with parameter $t$ carries the two-form
$E_0+h(t)dt\wedge\eta_i$, where $h$ is a smooth bump of integral one
vanishing near the chosen seam. The notation with $h=1$ below is its
piecewise polynomial path-model shorthand. Its cube is zero, as $E_0^2=0$ and the mixed
terms can be supported in disjoint strips. Independently, if $\alpha_i$
are the extra $\delta$-rows of the lifted monodromy, then
\[
 \alpha_1=-2\gamma+\upsilon+\kappa,\quad \alpha_2=3\gamma+\omega-\kappa,\quad\alpha_3=0,
 \qquad\eta_i=-\alpha_i+(A_i^T-I)(-\upsilon).
\]
Thus the exterior representative has the complete lifted monodromy
rows of the specified dual line, modulo the displayed coboundary. Its
vertical restriction and its three mixed terms describe that same class.

\item \textbf{Geometric cap restrictions.}
On a finite cap the constant one-forms $\gamma,\kappa$ descend rationally to the
finite affine torus quotient. Untwisting the affine path by
$z\mapsto z-tv_i/m_i$ pulls a constant form $\zeta$ back to
$\zeta-dt\wedge\iota_{v_i/m_i}\zeta$. This is a pullback of forms,
so it preserves products. Consequently a decomposable representative
of $x$ on each finite cap restricts to
\[
 E_0+dt\wedge\beta_i,
 \qquad \beta_1=-\tfrac23\kappa,\quad\beta_2=\tfrac12\kappa.
\]
This convention uses the forward seam $(z,1)\sim(A_i z,0)$.
Write $\mathbb T=\Lambda_{\mathbb R}/\Lambda$ and
$T_{A_i}=(\mathbb T\times\mathbb R)/((z,t+1)\sim(A_i z,t))$.
On the finite root cover $\mathbb T\times D^2$ the deck map is
\[
 D_i:(y,\zeta)\longmapsto
       (A_i y+v_i/m_i,e^{-2\pi i/m_i}\zeta),
 \qquad A_i^{m_i}=I,\quad A_iv_i=v_i.
\]
It has order $m_i$, since $v_i\in\Lambda$. Moreover
$g^*(v_i)=\pm1$, so a power with $0<a<m_i$ changes the
$g$ coordinate by $\pm a/m_i$ and has no fixed point.
Thus the cap is the smooth quotient
$\mathcal C_i=(\mathbb T\times D^2)/\langle D_i\rangle$.
The boundary map $T_{A_i}\to\partial\mathcal C_i$ is
\[
 [z,t]\longmapsto
       [z-tv_i/m_i,e^{2\pi it/m_i}].
\]
At $t=1$ the displayed deck map sends its value to $[A_i z,1]$,
which is the value at the bottom representative $(A_i z,0)$.
Its inverse on a chosen root-angle branch is
$t=m_i\arg\zeta/(2\pi)$, $z=y+tv_i/m_i$.
Applying the deck map changes these representatives to
$(A_i z,t-1)$, which is the same point under the forward seam.
Changing the root-angle lift by $2\pi$ gives $(z+v_i,t+m_i)$;
the integral period $v_i$ and $A_i^{m_i}=I$ again give the
same point. These checks prove that both compositions are
the identity on the boundary quotients. In particular the positive normal
meridian has class $m_i\xi_i+v_i$, where $\xi_i$ is the positive
peripheral base generator.

For an integral fibre vector $\nu\in\Lambda$, the normal torus is the map
\[
 \mathcal N_{i,\nu}:(\mathbb R/\mathbb Z)^2\longrightarrow T_{A_i},
 \qquad (\theta,s)\longmapsto[s\nu+\theta v_i,m_i\theta],
\]
oriented by $d\theta\wedge ds$. Its endpoint at $\theta=1$ is
$[s\nu+v_i,m_i]=[A_i^{m_i}(s\nu+v_i),0]=[s\nu,0]$,
and $s\mapsto s+1$ adds the integral period $\nu$.
The inverse cap chart sends its fibre coordinate to
$s\nu+\theta v_i-(m_i\theta)v_i/m_i=s\nu$.
Thus this torus bounds the map
$D^2\times S^1\to\mathcal C_i$, $(\zeta,s)\mapsto[s\nu,\zeta]$.
The degree-two inclusion is therefore represented by this explicit
boundary map. Cutting its $m_i$ consecutive peripheral sheets gives
fibre-edge coefficients $\nu,A_i\nu,\ldots,A_i^{m_i-1}\nu$;
their sum is $N_i\nu$, where $N_i=\sum_{a=0}^{m_i-1}A_i^a$ and
$(A_i-I)N_i=0$. Let $\Gamma$ be the based peripheral graph of the
exterior. Define $j_i:\ker(A_i-I)\to H_1(\Gamma;\Lambda)$ by
placing its argument on the oriented $i$th edge and zero on the
other edges; its boundary is $(A_i-I)$ of that argument.
Under the homology edge map
$H_2(Q_{\rm ext};\mathbb Z)\to H_1(\Gamma;\Lambda)$, the image
of this normal torus is $j_i(N_i\nu)$. Here $Q_{\rm ext}$ is the
torus bundle over the base with its four cap discs removed.
For an invariant alternating fibre form $\Omega$,
the vertical component evaluates as $-\Omega(\nu,v_i)$.
For the cap form these two contributions give the explicit pullback
\[
 \mathcal N_{i,\nu}^*(E_0+dt\wedge\beta_i)
   =\bigl(E_0(v_i,\nu)+m_i\beta_i(\nu)\bigr)
                                      d\theta\wedge ds=0,
 \qquad \beta_i=-\iota_{v_i/m_i}E_0.
\]
This proves the negative cap term with its normal-disc orientation.
Reversing the angular coordinate reverses the displayed coefficient
sign. The inverse-seam map below also reverses the collar-orientation
pullback, preserving the oriented integral.
On each nodal cap, $\gamma$ and $\kappa$ extend as closed one-forms: in the marking
$a_1=w,a_2=w-\delta,b_1=u,b_2=g+u$, the quotient uses the transverse
primitive circle, and $\gamma=b_2^*$: this is the transverse circle on the first cap and
the surviving longitude of the pinched factor on the second cap. The longitude form can be made constant
near the node by an exact, monodromy-invariant change. Its products with
$\kappa$ give a cap representative restricting to $E_0$, so $\beta_3=\beta_4=0$.
All four cap representatives have square zero.

\item \textbf{Boundary primitives.}
Put $b_i=\eta_i-\beta_i$.  In the piecewise polynomial notation, a one-form
$\Theta_i(t)=\lambda_i+t b_i$ is globally defined on the boundary mapping
torus whenever $(A_i^T-I)\lambda_i=b_i$; then
$d\Theta_i=dt\wedge b_i$ is precisely exterior minus cap curvature.
For smooth representatives replace $t\eta_i$ by $H(t)\eta_i$,
where $H'=h$ and $H(0)=0,H(1)=1$, retaining the term $-t\beta_i$.
Since $\beta_i\wedge E_0=0$, this change leaves every cube integral below
unchanged. The endpoint comparison is then smooth as well. One can take
\[
\begin{array}{c|c|c}
i& b_i&\lambda_i\\\hline
1&-4\gamma-\omega+\tfrac23\kappa&(-\upsilon+\omega)/3\\
2&-3\gamma+\upsilon+\tfrac12\kappa&(-\upsilon+\omega)/2\\
3&0&0
\end{array}
\]
On the last boundary the based inverse word gives three successive
transported segments
\[
 -C_2^TC_1^TA_2^T\eta_1=-2\gamma+\upsilon+\kappa,\quad
 -C_2^TC_1^T\eta_2=3\gamma-\upsilon-\kappa,\quad
 -C_2^T\eta_3=0.
\]
Their sum is $\gamma=(C_2^T-I)\omega$, so start with $\lambda_4=\omega$ and add the
successive segment integrals. The only $\omega$ coefficient of $\Theta_4$
remains $1$, while the two nonzero $\upsilon$ increments are $+1,-1$.
The last-boundary contribution below therefore cancels exactly;
it is unchanged if the two nonzero segments are reversed.

\item \textbf{Multiplicative collar calculation.}
Across a collar with coordinate $s$ from cap to exterior use the closed
form
\[
 \Omega_i=E_{\rm cap}+d(s\Theta_i)
          =E_{\rm cap}+s\,d\Theta_i+ds\wedge\Theta_i.
\]
At its endpoints it equals the chosen cap and exterior representatives.
Both $E_{\rm cap}^2$ and $(d\Theta_i)^2$ vanish. Hence
\[
 \Omega_i^3=6s\,ds\wedge\Theta_i\wedge E_0\wedge dt\wedge b_i.
\]
Integrating $s$ gives the factor $3$. We record the coefficients
of $\Theta_i\wedge E_0\wedge b_i$ in the displayed fibre
orientation $\gamma\wedge \upsilon\wedge \omega\wedge \kappa$
and obtain
\[
 3[\lambda_1E_0b_1]=2,\qquad
 3[\lambda_2E_0b_2]=-3,\qquad
 3[\Theta_3E_0b_3]=3[\Theta_4E_0b_4]=0.
\]
The displayed algebraic sum is $2-3=-1$, whose absolute value is $1$.
In the collar orientation
$ds\wedge dt\wedge \gamma\wedge \upsilon\wedge \omega\wedge \kappa$,
moving $dt$ past $\Theta_iE_0$ contributes a minus sign.
The final paragraph determines the signed cube in the fixed
quotient orientation from the spin congruence.

\item \textbf{Explicit change to the inverse mapping-torus convention.}
The calculation above uses $(z,1)\sim(Az,0)$. The convention
$(z,1)\sim(A^{-1}z,0)$ is obtained by reversing the peripheral
parameter and changing fibre coordinates by $A$ so that the marked fibre
at the basepoint is unchanged. Explicitly,
$[z,t]\mapsto[Az,1-t]$ is the comparison, with inverse
$[y,t']\mapsto[A^{-1}y,1-t']$. On the marked $t=0$ fibre,
$[Az,1]=[z,0]$ in the inverse-seam convention, so the comparison
is the identity there. The inverse-convention cap map
$[y,\theta]\mapsto[y+\theta v/m]$ becomes
$[Az+(1-t)v/m]=[z-tv/m]$ after applying the inverse affine deck
transformation. Thus it is exactly the negative cap term used above.
The ribbon order and all fourth-boundary segments are reversed together.
The data transform as
\[
 A'=A^{-1},\quad \eta'=-A^{-T}\eta,\quad
 \beta'=-A^{-T}\beta=-\beta,\quad\lambda'=\lambda,
 \qquad b'=-A^{-T}b=(A^{-T}-I)\lambda.
\]
These maps give the stated simultaneous pullbacks of the forms. Since $E_0$ is invariant and $\det A=1$,
\[
 [\lambda E_0b']=-[(A^T\lambda)E_0b]
                =-[(\lambda+b)E_0b]=-[\lambda E_0b].
\]
For the multi-segment last boundary use the full reversed primitive
$\Theta'(t')=A^{-T}\Theta(1-t')$; its initial value is again
$\lambda$. All four algebraic collar coefficients acquire the
same minus sign. For the full comparison
$\mathcal A(s,z,t)=(s,Az,1-t)$, one has
$\mathcal A^*(ds\wedge dt')=-ds\wedge dt$ and $\det A=1$. The collar
keeps its original orientation: in the primed coordinates it is
$-ds\wedge dt'\wedge\gamma\wedge\upsilon\wedge\omega\wedge\kappa$.
This orientation sign compensates the coefficient sign in the
pullback of the complete six-form, so each oriented collar integral,
and hence the oriented total integral, is unchanged. Its absolute
value is $1$.

\item Finally, $H^2(Q;\mathbb Q)$ is one-dimensional and restriction sends
$x=c_1(U)$ to $2\gamma\wedge\kappa$, so the global closed form constructed above
represents that class. The collar calculation proves its absolute cube
is one. The value $\ell_U=4$ proved in \cref{maps:src:B.6.17} and the
spin congruence $\ell_U\equiv4k_U\pmod{24}$ select $k_U=1$ from
$\{1,-1\}$. This determines the signed cube on the already fixed
quotient orientation.

\end{enumerate}
\end{proof}

\begin{proposition}[The quotient return in the Dehn-twist basis]\hypertarget{tag-02JM}{}\label{maps:src:B.6.18}
\StatementRecord{maps:src:B.6.18}{proved}{02JM}{\SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.17}, \SeriesRef{maps:src:B.6.20}; \cite[Corollary 1.3 and Theorem 4.9]{Jin2026}}
Let $\overline\Psi$ be the quotient return on $N=S^2\times S^3$
of \cref{maps:src:B.6.16,maps:src:B.6.17}, with the positive parameter
and the mapping-torus convention $(z,1)\sim(\overline\Psi z,0)$.
Put $x=c_1(U)$ as in \cref{maps:src:B.6.17}, set $u=x|_N$, and
orient the primitive sphere $S$ by $\langle u,[S]\rangle=1$.
Let $\alpha:D^3\to SO(3)$ be constant at the identity near its boundary
and represent the generator whose associated three-plane bundle over
$S^4$ has Pontryagin number $4$. On an oriented tubular neighbourhood
$S^2\times D^3$ of $S$, define $a$ by
\[
             (p,y)\longmapsto(\alpha(y)p,y),
\]
and extend it by the identity. Let $b$ be the same supported twist about
an oriented embedded sphere representing $2[S]$. Let $Q$ be the
parameter mapping torus of $\overline\Psi$, and write $x^2=ky$,
where $\langle xy,[Q]\rangle=1$. Then there is a unique integer $B_0$
such that
\begin{equation}
 [\overline\Psi]=a^{-1-2B_0}b^{B_0},\qquad
 k=1-6B_0,\qquad B_0=\frac{1-k}{6}.
 \hypertarget{tag-01WD}{}\label{maps:eq:B.6.32}
\end{equation}
This is an equality of smooth isotopy classes, with no further torsion
ambiguity. For the fixed reference fan, \cref{maps:src:B.6.20}
gives $k=1$, so $B_0=0$ and $[\overline\Psi]=a^{-1}$.
The reverse-surgery image is computed by the parametrized trace in
\cref{maps:src:B.6.19}.
\end{proposition}

\begin{proof}
The quotient return preserves the primitive line class $u=x|_N$,
with $x=c_1(U)$ for the fixed dual line $U=M^{-1}$.
Its action on $H^2(N;\mathbb Z)$ is therefore $+1$. It preserves the
quotient-fibre orientation, so Poincar\'e duality makes its action on
$H^3(N;\mathbb Z)$ also $+1$. Thus it acts trivially on the integral
homology of $N$. By \cite[Corollary 1.3, p.~3, and Theorem 4.9,
p.~24, version 2]{Jin2026}, this entire Torelli group is freely
abelian on the two specified supported twists $a,b$. The framing of
the tubular neighbourhood has no further ambiguity because
$\pi_2SO(3)=0$, and the indicated sphere embeddings are determined by
their homotopy classes as stated before Theorem 1.2 on p.~3 of that
source. Consequently
\[
                    [\overline\Psi]=a^A b^B
\]
for unique integers $A,B$.
The product $N=S^2\times S^3$ is spin, and the mod-two Wang
restriction in degree two is an isomorphism. The second
Stiefel--Whitney class of its mapping torus restricts to $w_2(N)=0$,
so that mapping torus is spin. We may therefore use Jin's preferred spin
structure and characteristic coordinates. The integer characteristic
numbers below depend on the oriented tangent bundle and the displayed
integral line class.

We compare the orientations used for the characteristic numbers.
Jin writes
\[
 J_f=(N\times[0,1])/((z,0)\sim(f(z),1)),
\]
whereas the convention here is
\[
 T_f=(N\times[0,1])/((z,1)\sim(f(z),0)).
\]
There is an orientation-preserving identification
\[
 I:T_f\longrightarrow J_{f^{-1}},\qquad [z,t]\longmapsto[z,t].
\]
Indeed the relation $(w,0)\sim(f^{-1}w,1)$, with $w=fz$,
is exactly $(fz,0)\sim(z,1)$. This map fixes the marked middle
fibre and preserves the fibre-then-parameter orientation.
The maps
\[
 F:T_f\longrightarrow J_f,\qquad [z,t]\longmapsto[z,1-t],
 \qquad F^{-1}([z,s])=[z,1-s]
\]
are well defined: the target-seam pair $(z,1),(f(z),0)$ maps to
$(z,0),(f(z),1)$, which is exactly the source-seam pair. The maps
are smooth in the quotient collars and fix the middle fibre. The
Wang restriction maps in degree two are isomorphisms, so
$F^*x_J=x_T$ for the class pairing $+1$ with $S$.
More explicitly, Jin's characteristic map to $\mathbb{CP}^{\infty}$
induces the inverse of the marked fibre inclusion on $H_2$; its
degree-two class therefore restricts to $u$. For a line $L_T$ with
$c_1(L_T)=x_T$, put $L_J=(F^{-1})^*L_T$. The line isomorphism
\[
 F^*L_J\longrightarrow L_T,\qquad
 (q,(F(q),v))\longmapsto v
\]
and its inverse $v\mapsto(\pi_L(v),(F(\pi_L(v)),v))$, where
$\pi_L:L_T\to T_f$ is the line projection, realize the cohomology
identification. On the quotient, $L_T=U$.
Thus the comparison carries the dual line and its primitive
sphere marking while reflecting the parameter.

The cellular construction gives the sign of $F$ as follows.
Orient a swept normal cell $D^3\times[0,1]$ by
$dy_1\wedge dy_2\wedge dy_3\wedge ds$. Its lower and upper faces
have induced orientations $+D^3$ and $-D^3$, respectively. In $J_f$,
attach to the top fibre. These faces attach by $f\circ j$ and $j$,
so, after collapsing the circle and the three-dimensional wedge
summand, the four-cell attaches by
\[
                         f\circ j-j.
\]
This is the attaching map in \cite[\S4.2.2, p.~20]{Jin2026}.
For a twist on a sphere representing $d[S]$, $d=1,2$, the source's
explicit Hopf calculation gives $f_*j=j+d^3(S\circ\eta)$, where
$\eta$ has Hopf invariant $+1$. Therefore $x_J^2=d^3y_J$.
The positive sphere $S$ and the positive swept four-cell meet with
sign $+1$ for the order $(S^2,D^3,s)$, so $y_J=\operatorname{PD}(S)$
and $\langle x_Jy_J,[J_f]\rangle=1$. This is the same duality
identification used in \cite[\S4.2.3, pp.~22--23]{Jin2026}.
Hence the positive source cubic values use the fibre-first increasing
written-parameter orientation.

For $T_f$, attach the same positively oriented four-cell to the bottom
fibre. Its two faces attach by $j$ and $f\circ j$, giving
$j-f\circ j$. Thus its Hopf coefficient is $-d^3$, and $F$ reverses
the oriented six-manifold while fixing $x$. In particular,
\[
 F^*y_J=-y_T,\qquad k_T=-k_J,\qquad \ell_T=-\ell_J.
\]
Here $\ell=\langle xp_1,[T_f]\rangle$; the last equality follows
also from naturality of $p_1$ and the degree $-1$ of $F$.

The local clutch map gives the same sign directly. Near the target
seam choose the increasing coordinate $s=t$ on its $t=0$ side and
$s=t-1$ on its $t=1$ side. Let $e_+,e_-$ be the cylinder frames on
these sides. The supported map gives $e_-=e_+\alpha$. Extend an
inner frame equal to $e_+$ across the seam; on the lower side it is
$e_-\alpha^{-1}$. Relative to the outer cylinder frame, the clutch
is therefore $\alpha^{-1}$ on the lower face and the identity on
the upper and side faces. The lower face of the oriented
$(y_1,y_2,y_3,s)$ ball has orientation $+D^3$. In Jin's written seam
the frame relation is $e_+=e_-\alpha$, giving $\alpha$ on that same
oriented face. Thus the explicit clutch maps have opposite classes
in $\pi_3SO(3)$, in agreement with the cellular sign.

Jin's Lemma 4.4 on p.~16 and Lemma 4.8 on p.~23 give, for his written
mapping torus, the pairs $(1,4)$ and $(8,8)$ for $a$ and $b$.
The exact comparison above transfers these to
\[
       (k_T(a),\ell_T(a))=(-1,-4),\qquad
       (k_T(b),\ell_T(b))=(-8,-8).
\]
The mapping-torus bordism construction is a homomorphism by
\cite[Lemma 2.1, pp.~7--8]{Jin2026}; changing its orientation
multiplies the bordism class by $-1$ and preserves additivity.
Characteristic numbers therefore give
\[
                  k=-A-8B,\qquad \ell=-4A-8B.
\]
Their matrix has determinant $-24$, with inverse formulas
\[
                  A=\frac{k-\ell}{3},\qquad
                  B=\frac{\ell-4k}{24}.
\]
Equivalently, the integral characteristic coordinates
$((4k-\ell)/24,k)$ have matrix
$\left(\begin{smallmatrix}0&-1\\-1&-8\end{smallmatrix}\right)$
on $(A,B)$, of determinant $-1$. Together with the full Torelli-group
isomorphism, this proves that the pair determines the smooth isotopy
class without losing an integral exponent or a torsion class.

For the quotient, \cref{maps:src:B.6.17} gives $\ell=4$.
Hence $A+2B=-1$, and substitution gives $k=1-6B$. Setting $B_0=B$
proves \eqref{maps:eq:B.6.32}; its integrality follows from the
already established group exponents, or from the integral coordinate
$(4k-4)/24=(k-1)/6$. Finally, \cref{maps:src:B.6.20} gives $k=1$,
so $B_0=0$ and $[\overline\Psi]=a^{-1}$.
\end{proof}

\begin{proposition}[The fixed-circle surgery trace]\hypertarget{tag-02JN}{}\label{maps:src:B.6.19}
\StatementRecord{maps:src:B.6.19}{proved}{02JN}{\SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.17}, \SeriesRef{maps:src:B.6.20}, \SeriesRef{maps:src:B.6.15}, \SeriesRef{night:P3F.24}, \SeriesRef{fam:src:E.2.2}}

Fix the reference cusp fan, its ordered lattice and its collar maps.
Let $Z$ be the eight-dimensional trace of the fixed-circle surgery
of \cref{maps:src:B.6.16} over the positive parameter circle, with
\[
                       \partial Z=M_s\sqcup(-M_\Phi).
\]
Use the quotient orientation and the line $U=M^{-1}$ of
\cref{maps:src:B.6.17}, and put $x=c_1(U)$ and
$\langle xy,[Q]\rangle=1$. The characteristic numbers are
$x^2=k_Uy=y$ and $p_1(Q)=\ell_Uy=4y$.
The trace is spin.  There is a primitive class
$\alpha\in H^4(Z;\mathbb Z)$ whose equivariant lift has
restriction $y$ on the free quotient and zero on the fixed locus.
It satisfies
\begin{equation}
                 p_1(Z)=(\ell_U-2k_U)\alpha=2\alpha.
 \hypertarget{tag-01WE}{}\label{maps:eq:B.6.33}
\end{equation}
The integral map $H^4(Z,\partial Z)\to H^4(Z)$ is an
isomorphism.  Its middle form has matrix $(-1)$ in a primitive
relative generator, hence rank one and absolute determinant
$1=|k_U|$.  In the displayed boundary orientation,
\begin{equation}
 \begin{gathered}
 \langle p_1(Z)^2,[Z,\partial Z]\rangle=-4,
       \qquad \operatorname{sign}(Z)=-1,\\
 \langle p_1(Z)^2,[Z,\partial Z]\rangle
                  -4\operatorname{sign}(Z)=0,
       \qquad [\Phi]=0\in\Theta_7.
 \end{gathered}
 \hypertarget{tag-01WF}{}\label{maps:eq:B.6.34}
\end{equation}
The last class uses the oriented disc-clutch isomorphism of
\cref{fam:src:E.2.2}.
\end{proposition}

\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item We first fix the circle and boundary maps.
For the genuine physical line $M$, the associated-line convention is
$[pg,z]=[p,gz]$.  On nonzero vectors the map to its dual is
\[
 D:M\setminus0\longrightarrow U\setminus0,
       \qquad D(v)(v)=1,\qquad D(cv)=c^{-1}D(v).
\]
In a unit frame it sends $e^{2\pi i\theta}e$ to
$e^{-2\pi i\theta}e^\vee$.  It fixes the base and has degree
$-1$ on the circle.  The orientation of $M_s$ is the positive
physical circle followed by the fixed orientation of $Q$.
The complex disc bundle $W_U=D(U)$ has boundary the positive
$U$ circle followed by that same $Q$.  Thus $D$ reverses boundary
orientation and identifies $\partial W_U$ with $-M_s$.

Take a universal right circle space $E$ and the universal line
with relation $[eg,z]=[e,gz]$, and write $u$ for its first Chern
class.  Our Borel space is
$(E\times X)/((eg,a)\sim(e,ga))$ for the physical action.
On the free boundary the map
\[
                 ([e,p],ze)\longmapsto zD(p)
\]
identifies the pullback of the universal line with $U$ on $Q$.
Indeed $(e,p)\mapsto(eg,pg^{-1})$ changes $z$ to $g^{-1}z$
and $D(p)$ to $gD(p)$.  Consequently restriction sends $u$ to
$x$, while forgetting equivariance sends $u$ to zero.

\item The handle is identified with the replacement by
the maps of \cref{maps:src:B.6.16}.
Its smoothing coordinates $(q,v)\in S^3\times D^3$ map to the
product cap by
\[
 (q,v)\longmapsto(-qvq^{-1},q)=(a,q),\qquad
 (a,q)\longmapsto(q,-q^{-1}aq).
\]
The common-boundary map is $(p,q)\mapsto(q,-q^{-1}pq)$;
its composition with the cap map is $(p,q)$.
For $h=e^{I\theta}$ the physical action is
$(q,v)\mapsto(qh,h^{-1}vh)$, hence $(a,q)\mapsto(a,qh)$.
It extends over $D^3\times D^4$ by $(a,b)\mapsto(a,bh)$.
The reciprocal-unit and collar maps of that proposition commute
with this action and give its parameter closing.
On the fixed sphere their map is
$[p:r]\mapsto[\lambda_1\lambda_2p:r]$, joined to the identity
by the specified logarithms.  Its extension over the fixed
three-disc and its normal bundle can be written explicitly.
Use the quaternion normal trivialization of that proposition,
pass to the normal derivative by fibre dilation, and remove its
positive-definite factor by polar decomposition.  These operations
commute with the circle.  This logarithm path then gives
maps $(p,b)\mapsto(f_t(p),A_t(p)b)$, starting at the identity,
where $A_t(p)$ is orthogonal and commutes with right Hopf rotation.
For a smooth radial function $\chi$ equal to one near the boundary
and zero near the centre of $D^3$, their extension is
\[
 (rp,b)\longmapsto
       \bigl(rf_{\chi(r)}(p),A_{\chi(r)}(p)b\bigr).
\]
Its inverse uses $p=f_{\chi(r)}^{-1}(p')$ and
$A_{\chi(r)}(p)^{-1}b'$.  It is smooth at the centre because
it is the identity there.  The preceding dilation and polar
isotopies extend over the boundary collar by their vector-field
flows; averaging the vector fields preserves equivariance.
This extends the closing map over the handle and its collar.
It preserves the fixed three-disc orientation.  Thus the fixed set $F$ of
$Z$ is an oriented $D^3$ bundle over the parameter circle and
has the homotopy type of $S^1$.  Its complement is free.

In the oriented complex normal coordinates $(h_1,h_2)$ of
the fixed curve, the two circle weights are $+1,-1$.
Their real normal representation extends over $F$ and has
\[
                  e_{S^1}(\nu_F)=-u^2,\qquad
                  p_1^{S^1}(TZ)|_F=2u^2.
\]
There are no additional characteristic terms, since
$H^2(F;\mathbb Z)=H^4(F;\mathbb Z)=0$.

\item Let $V$ be the seven-dimensional trace fibre.
It is obtained from $S^6\times I$ by attaching one index-three
handle along a nullhomotopic $S^2$.  The ambient isotopy in
\cref{maps:src:B.6.16} identifies this attaching sphere with
$b=0$ in $S^6\subset\mathbb R^3\times\mathbb R^4$; it bounds
the hemisphere with $b=(b_0,0,0,0)$ and $b_0\geq0$.
Collapsing the handle's $D^4$ factor gives
$V\simeq S^6\vee S^3$.  The return preserves H$_6$ by
orientation and H$_3$ by the degree-one return of its attaching
sphere.  The integral Wang sequence, including its product
with the positive parameter class $\kappa$, gives
\begin{equation}
 \begin{gathered}
 H^1(Z)=\mathbb Z\kappa,\qquad H^2(Z)=0,\qquad
 H^3(Z)=\mathbb Z\beta,\qquad
 H^4(Z)=\mathbb Z\alpha,\quad \alpha=\kappa\beta,\\
 H^0(Z)=H^6(Z)=H^7(Z)=\mathbb Z,\qquad
 H^5(Z)=H^8(Z)=0.
 \end{gathered}
 \hypertarget{tag-01WG}{}\label{maps:eq:B.6.35}
\end{equation}
The sign of $\beta$ will be fixed by the outgoing restriction
below.  All these groups are torsion free.  Integral duality
gives $H^i(Z,\partial Z)=\mathbb Z$ for
$i=1,2,4,5,7,8$, and zero in the other degrees.
In particular $H^2(Z;\mathbb Z/2)=0$, so $Z$ is spin.
Its two spin structures differ by the parameter class, whose
restriction generates $H^1$ of either boundary.  Every spin
structure on $M_s$ therefore extends over $Z$.

\item In degrees at most four the Borel groups of $V$ are
$H^2_{S^1}(V)=\mathbb Zu$,
$H^3_{S^1}(V)=\mathbb Za_0$ and
$H^4_{S^1}(V)=\mathbb Zu^2$.
The only possible differential from its ordinary H$^3$
generator in those degrees would hit $u^2$.
A fixed point gives a section over $BS^1$, so the base
cohomology injects and that differential is zero.
Forgetting equivariance maps $a_0$ isomorphically to H$^3(V)$.
The return fixes $a_0$ and $u$.  The Wang sequence for
$V_{S^1}\to Z_{S^1}\to S^1$ now gives
\[
 \begin{gathered}
 H^3_{S^1}(Z)=\mathbb Za\oplus\mathbb Z\kappa u,\\
 H^4_{S^1}(Z)=\mathbb Zu^2\oplus\mathbb Z\eta_0,
       \qquad \eta_0|_F=0.
 \end{gathered}
\]
Here $\eta_0$ is the swept H$^3_{S^1}(V)$ generator.
The forgetful Wang diagram shows that it maps to an ordinary
primitive generator.  Its fixed restriction is zero because
H$^3_{S^1}(D^3)=0$.  It generates the kernel of restriction
to H$^4_{S^1}(F)=\mathbb Zu^2$.

Excision from the outgoing end identifies $(Z,M_s)$ with the
normal Thom pair of the reverse handle over $F$.  Thus
$H^j_{S^1}(Z,M_s)=H^{j-4}_{S^1}(F)$.
If $\tau$ is its oriented degree-four Thom generator, its
image is $-u^2+c\eta_0$, for an integer $c$.
Write $\eta_0|_Q=ay$.  Restriction of that relative class
is zero, and $u^2|_Q=x^2=y$, so $ca=1$.
Consequently $a=c=1$ or $a=c=-1$.
Set $\eta=a\eta_0$ and let $\alpha$ be its ordinary image;
this fixes the sign in \eqref{maps:eq:B.6.35}.  We have proved
the integral identities
\begin{equation}
 \begin{gathered}
 H^4_{S^1}(Z;\mathbb Z)=\mathbb Zu^2\oplus\mathbb Z\eta,
 \qquad \eta|_F=0,\qquad \eta|_Q=y,\\
 \tau\longmapsto\eta-u^2,\qquad
 \operatorname{forget}(\eta)=\alpha.
 \end{gathered}
 \hypertarget{tag-01WH}{}\label{maps:eq:B.6.36}
\end{equation}
In particular the outgoing equivariant restriction is primitive.

\item We record the relative and forgetful maps explicitly.
In one fibre the reverse Thom map sends its generator to
$-u^2$, so its pair sequence gives the isomorphism
$H^3_{S^1}(V)\to H^3(S^2\times S^3)$.
The quotient Wang sequence then gives
$H^3(Q)=\mathbb Zb\oplus\mathbb Z\kappa x$.
Choose $a$ in the preceding degree-three group to restrict
to zero on $M_\Phi$ by subtracting its multiple of $\kappa u$,
and put $b=a|_Q$.
The boundary restriction matrices in degrees three and four are
\[
 \begin{pmatrix}0&1\\1&0\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&1\end{pmatrix},
\]
with domain bases $(a,\kappa u)$ and $(u^2,\eta)$, and target
bases $(\kappa u,b,\kappa x)$ and $(u^2,y)$, respectively.
The incoming degree-four group is $\mathbb Zu^2$; its restriction
to its fixed sphere bundle is injective, proving
$\eta|_{M_\Phi}=0$.
The degree-three matrix has primitive rank-two image and the
degree-four matrix has determinant one.  Hence
$H^4_{S^1}(Z,\partial Z)=\mathbb Z$ maps to zero in
$H^4_{S^1}(Z)$.  Its generator is the connecting image of
incoming $\kappa u$, so its forgetful map is also zero.
The incoming-only relative degree-four generator maps to
$\eta$; the outgoing-only relative map is
\eqref{maps:eq:B.6.36}.

For the ordinary maps, multiplication by $x$ takes
$H^2(Q)$ isomorphically to $H^4(Q)$ and takes $H^4(Q)$
isomorphically to $H^6(Q)$, by $x^2=y$ and
$\langle xy,[Q]\rangle=1$.
It maps $H^3(Q)$ primitively onto $H^5(Q)$ with kernel
$\mathbb Z\kappa x$: restrict to the fibre $S^2\times S^3$
and use its primitive product $H^2\otimes H^3\to H^5$.
The Gysin sequence for the physical Euler class $-x$ gives
\[
 H^3(M_s)=H^4(M_s)=\mathbb Z,\qquad \pi^*y=0,
\]
and identifies $H^3(M_s)$ with $H^3(Q)/\mathbb Z\kappa x$.
Thus $H^3(Z)\to H^3(M_s)$ is an isomorphism.
Forgetting \eqref{maps:eq:B.6.36} sends the reverse Thom
generator to $\alpha$ and proves that
$H^4(Z,M_s)\to H^4(Z)$ is an isomorphism.
The incoming sphere mapping torus has zero H$^3$ and H$^4$,
so the triple sequence identifies $H^4(Z,\partial Z)$ with
$H^4(Z,M_s)$.  The ordinary outgoing restriction of $\alpha$
is $\pi^*y=0$, connected to the primitive equivariant
restriction by these forgetful and pullback maps.

\item The fixed restriction of $p_1^{S^1}(Z)$ is $2u^2$.
On the free outgoing boundary an invariant connection gives
\[
 (TZ|_{M_s})/S^1\cong
 TQ\oplus\mathbb R_\delta\oplus\mathbb R_{\mathrm{outward}},
\]
so its outgoing restriction is $p_1(Q)=4y$.
The integral basis of \eqref{maps:eq:B.6.36} therefore gives
\begin{equation}
                    p_1^{S^1}(Z)=2u^2+2\eta.
 \hypertarget{tag-01WI}{}\label{maps:eq:B.6.37}
\end{equation}
Indeed the outgoing coefficient is $2+2=4$.
Forgetting equivariance proves \eqref{maps:eq:B.6.33}.

\item The preceding ordinary relative isomorphism gives a
rank-one integral form of absolute determinant one.
Its sign follows from the oriented gluing
\[
                 T=Z\cup_D W_U,\qquad\partial T=-M_\Phi.
\]
Give $W_U$ the physical action of weight $-1$ on its line
fibres; $D(pg)=g^{-1}D(p)$ makes the gluing equivariant.
The fixed loci are $F$ and the zero section $Q$, with normal
Euler classes $-u^2$ and $x-u$.
Equivariant Mayer--Vietoris glues $\eta$ on $Z$ and $y$ on
$W_U$ to a class $\Gamma\in H^4_{S^1}(T)$, since their
common-boundary restrictions are both $y$.
Its incoming restriction is zero, so it has a lift
$\Gamma_r\in H^4_{S^1}(T,M_\Phi)$.

We compute its relative product by the equivariant Thom maps.
Outside fixed tubular neighbourhoods the action is free and
the Borel space has the finite-dimensional quotient as its
homotopy type.  A sufficiently high power of $u$ annihilates
its cohomology.  After inverting $u$, the pair sequence and
excision therefore identify a relative equivariant integral
with the sum of its fixed-locus restrictions divided by the
normal Euler classes.  At $F$ this is the Thom map of
$(F,\partial F)$, since the boundary collars are products.
For $\Gamma_r\Gamma$, the absolute factor restricts to zero
on $F$.  On $Q$ the product is $y^2=0$ in H$^8(Q)$.
Both terms vanish.  The integral has degree zero and lies
in $\mathbb Z\subset\mathbb Z[u,u^{-1}]$, so
\[
                 \langle\Gamma_r\Gamma,[T,M_\Phi]\rangle=0.
\]

Forget equivariance.  The common-boundary restriction is
$\pi^*y=0$ integrally, so relative representatives can be
chosen to vanish in the gluing collar.  Splitting the
fundamental cycle expresses this number as the sum of the
relative squares on $Z$ and $W_U$.
A change of relative lift changes either product by its
boundary pairing with $\pi^*y$, hence by zero.
If $U_{\rm Th}$ is the complex Thom class of $W_U$, then
$U_{\rm Th}x$ maps to $x^2=y$ and
\[
 \langle y^2,[W_U,S(U)]\rangle
       =\langle U_{\rm Th}xy,[W_U,S(U)]\rangle
       =\langle xy,[Q]\rangle=1.
\]
Consequently $\langle\alpha^2,[Z,\partial Z]\rangle=-1$.
The primitive relative generator which maps to $\alpha$
has form $(-1)$, and $\operatorname{sign}(Z)=-1$.
Equation \eqref{maps:eq:B.6.33} gives $p_1(Z)^2=-4$ and
proves the characteristic-number equality in
\eqref{maps:eq:B.6.34}.

\item The free-circle formula of \cref{maps:src:B.6.15}
applies to $W_U$ with $(k_U,\ell_U)=(1,4)$.
Its spin$^c$ determinant $U$ is trivialized by the unit
vector on $S(U)$.  Its relative numbers are
\[
 p_1(W_U)^2=25,\qquad p_1(W_U)x^2=5,\qquad
 x^4=1,\qquad \operatorname{sign}(W_U)=1,
\]
where the products use the disc-bundle Thom lifts.
Thus
\[
 \mu(S(U))
    =\frac{3\cdot25-14\cdot5+7\cdot1-12\cdot1}{2688}=0.
\]
Transporting that spin structure through the degree-minus-one
map $D$ gives $\mu(M_s)=-\mu(S(U))=0$.
It extends to a spin structure on $Z$ as proved above.
The boundary Pontryagin classes vanish rationally:
$p_1(M_s)=\pi^*(4y)=0$, and $H^4(M_\Phi)=0$.
The spin cobordism formula therefore gives
\[
 \mu(M_s)-\mu(M_\Phi)
   =\frac{\langle p_1(Z)^2,[Z,\partial Z]\rangle
                    -4\operatorname{sign}(Z)}{896}=0.
\]

For the positive parameter and forward seam,
\cref{night:P3F.24} supplies the oriented diffeomorphism
\[
 M_\Phi\cong(S^1\times S^6)\#\Sigma_\Phi,
       \qquad\Sigma_\Phi=D^7\cup_\Phi(-D^7),
\]
and gives $\mu(M_\Phi)=\mu(\Sigma_\Phi)$ for either spin
structure.  The disc-clutch isomorphism of
\cref{fam:src:E.2.2} identifies its oriented class with
$28\mu(\Sigma_\Phi)$ in $\mathbb Z/28$, with generator
$\partial W_2$ satisfying
$(6^2-4)/896=1/28$.
It sends the class just computed to zero, proving
$[\Sigma_\Phi]=[\Phi]=0$ with the specified orientations.
\end{enumerate}
\end{proof}

\subsection{Coprime multiplicities and the product filling}

\begin{proposition}[The replacement for higher multiplicities]\hypertarget{tag-02JR}{}\label{maps:src:B.6.22}
\StatementRecord{maps:src:B.6.22}{proved}{02JR}{\SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.19}, \SeriesRef{maps:src:B.6.8}, \SeriesRef{maps:eq:B.6.29}, \SeriesRef{maps:eq:B.6.30}, \SeriesRef{maps:src:D.2.14}, \SeriesRef{maps:src:B.6.17}}

Fix the reference cusp fan, its ordered lattice and its collar maps.
Let $m=3k,n=4l$, where $k,l>0$ and $\gcd(3k,4l)=1$, and use
any admissible fixed-data sphere family of
\SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2}.
Its positive-generator return, of period $h=2kl$, has a
smooth fixed-circle replacement as in \cref{maps:src:B.6.16}.
Put
\[
 A=lN_0,\qquad B=kN_1,\qquad P=4A+3B=\pm1.
\]
With $a_1=w$ and $a_2=w-d$, its four marked affine defects
can be taken to be
\begin{equation}
 e_1=(0,0,-2A,0),\qquad e_2=(0,-B,0,0),\qquad
 t_1=2Aa_1,\qquad t_2=-Ba_2.
 \hypertarget{tag-01WK}{}\label{maps:eq:B.6.39}
\end{equation}
Its linear return is $S_h=I-hd\otimes g^*$.
Use the physical circle, quotient orientation and associated line
$U=M^{-1}$ of \cref{maps:src:B.6.17}.  For the quotient mapping
torus $Q$, put $x=c_1(U)$ and choose $y$ by
$\langle xy,[Q]\rangle=1$.  Then
\begin{equation}
                         p_1(Q)=\ell_Uy,\qquad
                         \ell_U=2h=4kl.
 \hypertarget{tag-01WM}{}\label{maps:eq:B.6.40}
\end{equation}
The same parametrized spin handle and equivariant Thom calculation
as in \cref{maps:src:B.6.19} apply with this return's integer
$k_U$, defined by $x^2=k_Uy$.  More precisely, for its trace $Z$
there are primitive classes $\alpha\in H^4(Z;\mathbb Z)$ and
$\varrho\in H^4(Z,\partial Z;\mathbb Z)$ such that
\[
 \varrho\longmapsto k_U\alpha,\qquad
 p_1(Z)=(4kl-2k_U)\alpha,\qquad
 \langle\varrho\alpha,[Z,\partial Z]\rangle=-1.
\]
Thus the integral middle pairing in the primitive relative
generator has matrix $(-k_U)$.
\end{proposition}

\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item Throughout the proof the data are fixed, including either sign of $P$,
the integers $\rho_0,\rho_1$, the finite root characters and
orders, and every unit in the chosen cusp charts.
The integral dictionary in \SeriesRef{push:src:E.1.1} gives
\[
 \epsilon=g+2u-4w,\qquad \epsilon'=g+3u-3w,\qquad
 v_1=N_0\epsilon-\rho_0d,\qquad
 v_2=N_1\epsilon'-(\rho_1+N_1)d.
\]
Indeed its unimodular matrix sends $\epsilon$ to $-u_0$,
$\epsilon'$ to $\delta-u_1$, and $d$ to $\delta$.
Reduction of $4lN_0+3kN_1=P=\pm1$ modulo $3k$ and $4l$
proves $\gcd(N_0,3k)=\gcd(N_1,4l)=1$.
At a finite cap a physical-circle translation equal to the
$r$-th original deck map would, on applying $g^*$, give
$rN_0/(3k)\in\mathbb Z$ or $rN_1/(4l)\in\mathbb Z$.
Hence $r$ is divisible by the full cap order.  The remaining
circle translation is the identity because $d$ is primitive.
This verifies freeness in both original caps without changing
either $\rho_i$ or its root character.

The fixed-data classification gives $h=2kl$.  A positive circuit
of $u=e^{-2\pi ic}$ decreases $c$, so the positive generator is
the path $c(\kappa)=c_0-h\kappa$, followed by the specified
closing from $c_0-h$ to $c_0$.  In that order the period
identity is
\[
                  \Pi_{c+h}(I-hd\otimes g^*)=\Pi_c.
\]
It gives $S_h$ with the stated parameter convention.

\item We spell out the construction and its closing maps.
In the cusp use the unimodular basis
\[
             a_1=w,\quad a_2=w-d,\quad b_1=u,\quad b_2=g+u.
\]
The period matrix and its replacement from
\cref{maps:src:B.6.16} are
\[
 \begin{split}
 \Omega_{c,0}&=\frac{\log q}{2\pi i}I+H_c(q),\qquad
 H_c=\begin{pmatrix}
 \tau_0+\mu&\tau_0+7\mu+K_c\\-\mu&-\mu-K_c
 \end{pmatrix},\qquad K_{c+h}=K_c+h,\\
 \Omega_{c,s}&=\frac1{2\pi i}
       \operatorname{diag}(\log q,\log(q-s))+H_c(q).
 \end{split}
\]
Put $E_{ij}=\exp(2\pi iH_{c,ij})$.
For $q_1=q$ and $q_2=q-s$, the chain charts satisfy
\[
 x_jy_j=q_i,\qquad \xi_i=x_jq_i^j,\qquad
 x_{j+1}=1/y_j,\quad y_{j+1}=q_i y_j.
\]
The inverse adjacent map is
$x_j=q_i x_{j+1}$, $y_j=1/x_{j+1}$.
The two long deck generators, with these chart extensions, are
\[
 D_1(\xi_1,\xi_2)=(qE_{11}\xi_1,E_{21}\xi_2),\qquad
 D_2(\xi_1,\xi_2)=(E_{12}\xi_1,(q-s)E_{22}\xi_2).
\]
Their residual unit maps on the product-node equation are
\[
 (x,y,z,v)\longmapsto
 (\lambda_1x,\lambda_1^{-1}y,\lambda_2z,\lambda_2^{-1}v),
                   \qquad xy-zv=s.
\]
The reciprocal-unit map is the inverse.  These maps commute
with adjacent-chart maps and preserve the smoothing parameter.
The bounds proving properness and freeness in
\cref{maps:src:B.6.16} apply on the compact parameter
loop of length $h$; choose the cusp radius and $s$ for that loop.

In the original short coordinates the closing logarithm is
\[
 \overline b_{h,c}=
 \left(-\frac h2\mu,-\frac h{12}K_c+h\kappa_0-\frac{h^2}{24}\right).
\]
Set $P_{\rm sh}=\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)$
and $b_{h,c}=P_{\rm sh}\overline b_{h,c}$.
The preceding unit map uses exactly
\[
 \lambda_1=e^{2\pi i(\overline b_w+\overline b_d)},\qquad
 \lambda_2=e^{-2\pi i\overline b_d}.
\]
In particular the closing uses $K_c=H_{c,21}-H_{c,22}$.
For $r=c-c_*$ put
\[
 B_c=P_{\rm sh}
 \left(-\frac r2\mu,-\frac r{12}K_{c_*}
                           +r\kappa_0-\frac{r^2}{24}\right).
\]
Expansion gives the exact logarithmic identities
\[
 B_{c+h}-B_c=b_{h,c},\qquad
 b_{h,c}+b_{j,c+h}=b_{h+j,c}.
\]
The integral change of $H_c$ preserves all four exponential
units.  These maps therefore close the contraction, resolution
and smoothing with the specified parameter.

On the outer annulus let $E^{22}$ denote the elementary matrix
and put
\[
 \Delta=\frac{\operatorname{Log}(1-s/q)}{2\pi i}E^{22},\qquad
 \Omega_\chi=\Omega_{c,0}+\chi\Delta,\qquad
 J_\chi=\operatorname{Im}\Omega_\chi.
\]
The matching maps and their inverses are
\[
 \begin{split}
 F_{c,\chi}(z)&=B_c+(z-B_c)
        -\chi\Delta J_\chi^{-1}\operatorname{Im}(z-B_c),\\
 G_{c,\chi}(w)&=B_c+(w-B_c)
        +\chi\Delta J_0^{-1}\operatorname{Im}(w-B_c).
 \end{split}
\]
They carry $r+\Omega_\chi t$ to $r+\Omega_{c,0}t$ and back,
have positive real determinant, commute with physical short
translations, and satisfy
\[
 F_{c+h,\chi}(z+b_{h,c})=F_{c,\chi}(z)+b_{h,c}.
\]
They are the identity on the outer boundary.
On each original finite root cover the replacement map is
literally $(z,\zeta)\mapsto(z,\zeta)$.  Thus every original
root, character, cap translation and cap closing is unchanged.

\item The following deck maps give the affine representative.
In the ordered basis $(g,u,w,d)$ the original matrices are
\[
 A_1=\begin{pmatrix}1&0&0&0\\6&0&1&0\\-6&-1&-1&0\\-2&1&0&1\end{pmatrix},
 \qquad
 A_2=\begin{pmatrix}1&0&0&0\\0&0&-1&0\\-6&1&0&0\\3&0&1&1\end{pmatrix},
 \qquad M_0=(A_1A_2)^{-1}.
\]
They have orders three and four, respectively, fix $d$ and
preserve $g^*$.  The norms satisfy
\[
 (I+A_1+A_1^2)w=d,\qquad
 (I+A_2+A_2^2+A_2^3)u=2d.
\]
Consequently the defects $e_1=-2Aw$, $e_2=-Bu$ of
\cref{maps:src:B.6.8} satisfy
\[
 N_{3k}(e_1)=-hN_0d=(S_h-I)v_1,\qquad
 N_{4l}(e_2)=-hN_1d=(S_h-I)v_2.
\]
The $\rho_i$ terms vanish in these differences precisely because
$(S_h-I)d=0$.
Their outer cusp defect is
\[
       e_0=-M_0(e_1+A_1e_2)=(2A-B)w+Bd.
\]
Use the integral lift change
\begin{equation}
 \varkappa'=\varkappa+r,\qquad
              r=(-B,\ 2A-B,\ 2B-2A,\ 0).
 \hypertarget{tag-01WN}{}\label{maps:eq:B.6.41}
\end{equation}
Write $\lambda=-r$.  Direct multiplication gives
\[
 (I-M_0)\lambda=e_0,\qquad
 (I-C_1)\lambda=2Aa_1,\qquad
 (I-C_2)\lambda=-Ba_2,
\]
where
\[
 C_1=I+a_1\otimes(u^*-g^*),\qquad
 C_2=I+a_2\otimes g^*,\qquad C_1C_2=M_0.
\]
Changing a lift $K$ of the closing to $D_\lambda K$ changes
the translation of $Ka_jK^{-1}a_j^{-1}$ by $(I-A_j)\lambda$.
The map $D_\lambda$, with inverse $D_{-\lambda}$, induces the
identity on the torus quotient.  Its coordinates in the chain
basis are $(2A-2B,0,-2A,B)$, so its long part is exactly
$D_1^{-2A}D_2^B$.  On the dense coordinates it is
\[
 \begin{split}
 \xi_1&\longmapsto(qE_{11})^{-2A}E_{12}^B\xi_1,\\
 \xi_2&\longmapsto E_{21}^{-2A}((q-s)E_{22})^B\xi_2.
 \end{split}
\]
Its chain-index change is $(-2A,B)$.
At a node negative powers use the adjacent charts and their
inverses.  This defines an invertible deck map on the full chain
space, including the contraction and smoothing, with every unit
factor retained.

Composing the old lift with $D_{-\lambda}$ makes its cusp
commutator zero.  The required long coordinates are forced by
$e_0$: they are $\lambda_g=B$, $\lambda_u=B-2A$.
Any remaining lift difference is an integer short translation
in $\mathbb Zw\oplus\mathbb Zd$ and fixes both nodal commutators.
The coherent closing logarithm above gives the resulting
holomorphic-unit lift, which commutes with each new chain
generator without an index shift.  Its finite defects are
\begin{equation}
 \begin{split}
 d_1&=e_1+(I-A_1)r=(0,P,-P,-2A-B),\\
 d_2&=e_2+(I-A_2)r=(0,0,-P,2A+B).
 \end{split}
 \hypertarget{tag-01WO}{}\label{maps:eq:B.6.42}
\end{equation}
They obey $d_1+A_1d_2=0$.  In the original affine convention
the same identities are
\[
 (S_h-I)v_j/m_j+(I-A_j)(-Pg/6)=d_j,
              \qquad m_1=3k,\quad m_2=4l.
\]
Thus both signs and all $\rho_i$ are checked in the same
conjugation direction.  Restoring $D_\lambda$ gives the two
nodal defects in \eqref{maps:eq:B.6.39}, and
\[
 e_1+A_1e_2+A_1A_2t_1+A_1A_2C_1t_2=0.
\]
This proves the stated representative through quotient-identity
deck maps, leaving the closing and the finite caps fixed.

\item We match the sphere and quotient surgery to their precise
geometric hypotheses.  The primitive-circle argument proves
freeness on regular fibres and the finite caps.  At a new node
the pinched-chain index must be zero in a stabilizer equation;
the other contracting index is then zero, and the nonvanishing
remaining node product forces the physical multiplier to be one.
The construction has therefore produced a free action on its
smooth replacement.

The original fibre is the stipulated $S^6$.  In its resolved
cusp there is one fixed $\mathbb P^1$, with normal bundle
$\mathcal O(-1)_{+1}\oplus\mathcal O(-1)_{-1}$; nontrivial
period translates of its complete lift are disjoint, as in
\cref{maps:src:B.6.16}.
These are the exact hypotheses used in the quotient and
nullsphere surgery proof of \SeriesRef{maps:src:D.2.14}.
Here are the relevant maps in the present setting.
Conjugate the negative-weight normal coordinate and reverse
the core parametrization.  The two orientation reversals
preserve the total orientation and give the scalar circle on
the normal $\mathbb C^2$.  The normalized equatorial transition
$\operatorname{diag}(e^{-i\theta},e^{i\theta})$ extends over a disc by
\[
 U(r,\theta)=
 \begin{pmatrix}
 \sin\beta(r)e^{-i\theta}&-\cos\beta(r)\\
 \cos\beta(r)&\sin\beta(r)e^{i\theta}
 \end{pmatrix},
\]
where $\beta(r)=r$ near zero and $\beta(r)=\pi/2$ near one.
The inverse is $U^*$.  With the invariant normal exponential
these maps trivialize the tube as $C\times D^4$.

The scalar quotient map and its local inverses are
\[
 \begin{split}
 h(z_1,z_2)&=(2\operatorname{Re}(z_1\bar z_2),
       2\operatorname{Im}(z_1\bar z_2),|z_1|^2-|z_2|^2),\qquad
 \mathcal H(z)=h(z)/|z|,\\
 s_N(v)&=\left(\sqrt{(1+v_3)/2},
                \frac{v_1-iv_2}{\sqrt{2(1+v_3)}}\right),\\
 s_S(v)&=\left(\frac{v_1+iv_2}{\sqrt{2(1-v_3)}},
                                      \sqrt{(1-v_3)/2}\right).
 \end{split}
\]
Set $\mathcal H(0)=0$; the inverse with circle coordinate $t$
is $|q|t s_N(q/|q|)$, or its southern counterpart.
Their overlap has winding one on the physical Hopf meridian.

Let $X_0$ be the complement of the open tube, let $Q_0=X_0/S^1$,
and fill by $C\times D^3$ to obtain $\overline Q$.
The general-position and bundle sequences in the cited proof
apply because $\pi_1(X)=H_2(X)=0$.  They give
$\pi_1(Q_0)=0$, $H_2(Q_0)=\mathbb Z\sigma$ and
$\langle e_M,\sigma\rangle=1$.
The filling kills $\sigma$. The induced homology map is
$\Theta=i_*p_*j_*^{-1}$; its inverse first replaces a lift
$a$ by $a-\langle e_M,a\rangle\sigma$, then lifts that sphere
to $X_0$ and applies $j_*$.  Thus
$\pi_1(\overline Q)=H_2(\overline Q)=0$.
The residue identity makes the fixed quotient sphere
nullhomologous and hence nullhomotopic.  The spin and smooth
classification arguments in that proof give
$\overline Q\cong S^5$.
Its parametrized nullsphere isotopy, with inverse, and the
normal $SO(3)$ map lifted to $SU(2)$ identify the quotient
framing with the standard one.  The product maps in
$S^5=\partial(D^3\times D^3)$ therefore identify the quotient
surgery with $S^2\times S^3$.
The free bundle map on a common good cover is
$s_i z\mapsto t_i e^{2\pi if_i}z$, with inverse
$t_i z\mapsto s_i e^{-2\pi if_i}z$; its collar logarithm
matches the normal map.  This map preserves the Hopf meridian class.

The smoothing has the quaternion cap maps
\[
 \psi(p,q)=(q,-q^{-1}pq),\qquad
 \Phi(q,v)=(-qvq^{-1},q),\qquad \Phi\psi=(p,q),
\]
and $\Phi^{-1}(a,q)=(q,-q^{-1}aq)$.
The real normal framing is
$[(r,s)]\mapsto(rIr^{-1},rs)$, with inverse $s=r^{-1}q$
for any Hopf lift $r$ of $p$.
The collar isotopy, with inverse reverse flow,
identifies these with the smoothing collar.
The cap and exterior consequently form the oriented double
of $D^3\times S^3$, hence $Y\cong S^3\times S^3$.
The physical action becomes $(a,q)\mapsto(a,q\lambda)$,
$\lambda=e^{I\theta}$.
Writing $q=z_1+Jz_2$ identifies this with scalar complex
multiplication, and the orbit-coordinate adapter is exactly
\[
                 qIq^{-1}=h_3I+h_2J-h_1K.
\]
Its determinant into the three-disc basis $(I,K,J)$ is $-1$.

The quotient convention in \SeriesRef{maps:src:D.2.14} puts
the horizontal five-plane before the circle; the present
convention puts the circle first.  Their sign ratio is $-1$.
Let $f_0$ be that product identification with physical Hopf
class $x_0$.  From the present orientation it has degree $-1$
and $f_0^*x_0=e_M=-c_1(U)|_N$.
Composing with reflection of the $S^2$ factor gives an oriented
map $N=Y/S^1\to S^2\times S^3$ pulling $x_0$ to $c_1(U)|_N$.
On circle bundles the map is
$D(p)\mapsto\overline{F_P(p)}$, where $F_P$ is the preceding
physical bundle map.  Its inverse is
$q\mapsto D(F_P^{-1}(\bar q))$.
Both $D$ and conjugation invert the physical character, so
this map preserves the positive $U$ character and extends
linearly to the associated line bundles.

\item We record the integral mapping-torus input to the
supported characteristic calculation.
The return preserves the associated primitive class
$u=c_1(U)|_N$ and the orientation of $N$.
It therefore fixes $v\in H^3(N)$ chosen by
$\langle uv,[N]\rangle=1$.
The integral Wang sequence gives
\[
 H^2(Q)\xrightarrow{\ i^*\ }\mathbb Zu,\qquad
 H^4(Q)=\mathbb Zy,
\]
where the first map is an isomorphism with inverse
$nu\mapsto nx$, and the second is the suspension of
$H^3(N)$, signed by $\langle xy,[Q]\rangle=1$.
Both groups are torsion free.  The unique spin structure on
$N$ is preserved by the return and gives a spin mapping torus.

The generating sphere lies in the unchanged conifold patch,
whose base image is a disc.  Thus the pullback of a base point
evaluates to zero on it and vanishes in $H^2(Q)$.
For each reduced multiple-fibre divisor $\overline S_i$,
\[
          m_i[\overline S_i]=F^*[\mathrm{point}]=0,
                  \qquad (m_1,m_2)=(3k,4l).
\]
Torsion freeness makes each divisor class zero.
The divided derivative target in \cref{maps:src:B.6.17} is
therefore trivial in degree two for these multiplicities.
The invariant residue form on the new Hopf sphere has total
circle weight zero and gives $c_1(\overline E)=0$.
The physical vector field is a nowhere-zero logarithmic
vertical section, also at the two nodes where its surviving
component is primitive, so $c_2(\overline V)=0$.
The same local node equation, complex-normal orientation and
Koszul resolution from that proposition now give
\[
                    p_1(Q)=-2\operatorname{PD}_Q(Z_1+Z_2).
\]
This checks the higher inputs to that supported identity.

\item We compute the two pairings in the fixed line convention.
The return on the chain basis is
\[
 S_h(a_1)=a_1,\quad S_h(a_2)=a_2,\quad S_h(b_1)=b_1,
                    \quad S_h(b_2)=b_2-ha_1+ha_2.
\]
At the first node $a_1$ pinches, leaving $(a_2,b_2)$ with
shear $b_2\mapsto b_2+ha_2$ and physical generator $d=-a_2$.
At the second node $a_2$ pinches, leaving $(a_1,b_1)$ with
identity return and physical generator $a_1$.
The two restored affine defects lie in the collapsed cycles.

The unit multipliers induce an affine translation on each
surviving elliptic curve. In the real period
coordinates write its closing as $f(z)=R_hz+v$.
Choose a smooth $\chi$ equal to zero near zero and one near
one.  The exact mapping-torus comparison is
\[
 G:Q_f\longrightarrow Q_{R_h},\qquad
 [z,\kappa]\longmapsto[z+\chi(\kappa)R_h^{-1}v,\kappa].
\]
Its inverse subtracts the same term.  The seam identity is
$R_h(z+R_h^{-1}v)=f(z)$; constancy of $\chi$ near the endpoints
gives smoothness across that seam.
The derivative has determinant one, and the map commutes
with the physical circle.  The associated line map is
$[p,z]\mapsto[G(p),z]$, with inverse induced by $G^{-1}$.
This compares the unit translations to the displayed
linear returns while preserving the base and character orientations.

At the first torus use $(\alpha,\beta)$ for $(a_2,b_2)$.
The seam is
\[
       (\alpha,\beta,1)\sim(\alpha+h\beta,\beta,0).
\]
In the physical angle $\theta=-\alpha$ the frame clutch is
$g_M(\beta)=e^{-2\pi ih\beta}$.
For the convention $[pg,z]=[p,gz]$ the compatible connection
and curvature are
\[
 A_M=-2\pi ih\kappa\,d\beta,\qquad
 F_M=2\pi ih\,d\beta\wedge d\kappa,\qquad
 c_1(M)=-h\,d\beta\wedge d\kappa.
\]
The orbit orientation is $-(b_2,\kappa)$, as fixed by the
positive physical direction and the same complex normal
orientation as in \cref{maps:src:B.6.17}.
Thus the physical pairing is $h$.
The exact same-base map
\[
              D(ze)=z^{-1}e^\vee
\]
inverts the clutch; it sends the positive physical circle
to the negative $U$ circle.  Hence $A_U=-A_M$ and
\[
                     \langle x,[Z_1]\rangle=-h.
\]
Equivalently, the positive surviving-$a_2$ associated line
maps to $U$ by $[p,z]_{a_2}\mapsto zD([p,1]_\delta)$,
since $p\cdot a_2g=p\cdot\delta g^{-1}$.
At the second torus the identity linear return has zero
clutch winding; the same explicit $G$ removes its
translation through a character-preserving map.  A periodic
zero-winding logarithm also gives a global frame and flat
connection.  Thus $\langle x,[Z_2]\rangle=0$.
The supported identity gives
\[
 \langle xp_1(Q),[Q]\rangle=-2(-h+0)=2h=4kl,
\]
proving \eqref{maps:eq:B.6.40}.  On this same oriented base
$D$ gives $x_M=-x$ and $y_M=-y$, so the physical-line
coefficient is $-2h$.

\item We identify the higher trace and its primitive maps.
The quaternion cap above extends over the oriented handle
$D^3\times D^4$ by $(a,b)\mapsto(a,b\lambda)$.
The original unit closing acts on the fixed curve by
$[p:r]\mapsto[\lambda_1\lambda_2p:r]$.
Its specified logarithm joins it to the identity.
Apply fibre dilation to the normal map and polar decomposition
to its derivative.  Both operations are circle equivariant.
The resulting path is
$(p,b)\mapsto(f_t(p),A_t(p)b)$, where $A_t(p)$ commutes with
right Hopf rotation.  Its extension over the handle is
\[
 (rp,b)\longmapsto
       (rf_{\chi(r)}(p),A_{\chi(r)}(p)b),
\]
with inverse using $p=f_{\chi(r)}^{-1}(p')$ and
$A_{\chi(r)}(p)^{-1}b'$.  It is the identity near the centre.
The derivative and polar isotopies are restored by their
collar flows and reverse flows, averaged over the circle.
Together with the exact annular square this is the original
parameter closing on the whole handle and its collar.
Its fixed locus $F$ is an oriented $D^3$ bundle over the
positive parameter circle, so $F\simeq S^1$.

Let $V$ be the seven-dimensional trace fibre.
The attaching sphere is the framed nullsphere in
$S^6$ considered above.  The constructed ambient isotopy carries
it to $b=0$ in $S^6\subset\mathbb R^3\times\mathbb R^4$,
where it bounds a hemisphere.
Collapsing the handle normal discs gives $V\simeq S^6\vee S^3$.
The return acts by $+1$ on both generators: it preserves the
ambient orientation and has degree one on the attaching sphere.
The Wang sequence and integral duality give
\[
 H^2(Z)=0,\qquad H^3(Z)=\mathbb Z\beta,\qquad
 H^4(Z)=\mathbb Z\alpha,\qquad
 H^4(Z,\partial Z)=\mathbb Z.
\]
These groups are torsion free, and
$H^2(Z;\mathbb Z/2)=0$, so $Z$ is spin.

Write $\zeta$ for the universal Borel class.
For the convention $(eg,a)\sim(e,ga)$, the line map over the
free Borel boundary is
\[
             ([e,p],ze)\longmapsto([e,p],zD(p))
\]
to the pullback of $U$ on that same base.
For $v=zD(p)$ its inverse returns $([e,p],ze)$.
The change $(e,p)\mapsto(eg,pg^{-1})$ multiplies $z$ by
$g^{-1}$ and $D(p)$ by $g$, proving that restriction sends
$\zeta$ to $x$ and that both maps respect a change of frame.
The normal representation has weights $+1,-1$, so
\[
             e_{S^1}(\nu_F)=-\zeta^2,\qquad
             p_1^{S^1}(TZ)|_F=2\zeta^2.
\]
There are no extra terms because $H^2(F)=H^4(F)=0$.

In degrees three and four the fibre Borel groups are
$H^3_{S^1}(V)=\mathbb Za_0$ and
$H^4_{S^1}(V)=\mathbb Z\zeta^2$.
A fixed point gives a section over $BS^1$, killing the
possible transgression to $\zeta^2$.
The reverse-handle Thom map in one fibre sends its generator
to $-\zeta^2$.  Its pair sequence therefore proves that
$H^3_{S^1}(V)\to H^3(N)$ is an integral isomorphism.
The natural Wang diagram suspends this isomorphism to the
parameter mapping tori.  Its suspended class restricts
primitively to $H^4(Q)$ and to zero on $F$, since
$H^3_{S^1}(D^3)=0$.
Choose the sign by $y$ and obtain
\[
 H^4_{S^1}(Z)=\mathbb Z\zeta^2\oplus\mathbb Z\eta,
 \qquad \eta|_F=0,\quad\eta|_Q=y,
                 \quad\operatorname{forget}(\eta)=\alpha.
\]
The forgetful Wang diagram proves that $\alpha$ is primitive.
This proof of primitivity uses the fibre Thom isomorphism
and the parameter map, with this member's cup coefficient $k_U$.

\item Excision identifies $(Z,M_s)$ with the reverse
normal Thom pair over $F$.
Its oriented degree-four generator $\tau$ has fixed
restriction $-\zeta^2$ and outgoing restriction zero.
Because $x^2=k_Uy$, these restrictions give exactly
\[
                         \tau\longmapsto k_U\eta-\zeta^2.
\]
The incoming degree-four group is $\mathbb Z\zeta^2$, whose
restriction to the fixed boundary is injective.
Thus $\eta$ restricts there to zero, and the boundary matrix
in bases $(\zeta^2,\eta)$ and $(\zeta^2,y)$ is
\[
                           \begin{pmatrix}1&0\\k_U&1\end{pmatrix}.
\]
The incoming ordinary boundary is an $S^6$ mapping torus,
so its degree-three and degree-four cohomology vanish.
The triple sequence consequently identifies the primitive
full-relative generator $\varrho$ with the ordinary image
of $\tau$.  Forgetting the Thom identity proves
\[
                         \varrho\longmapsto k_U\alpha.
\]
This determines the integral coefficient of the displayed map.
The fixed and outgoing Pontryagin restrictions now give
\[
 p_1^{S^1}(Z)=2\zeta^2+(4kl-2k_U)\eta,
                 \qquad p_1(Z)=(4kl-2k_U)\alpha.
\]
On the free boundary the tangent splitting is
$TQ\oplus\mathbb R_\delta\oplus\mathbb R_{\rm outward}$,
so the outgoing restriction is the already computed $4kl\,y$.

\item The boundary orientation determines the sign of the integral middle pairing.
Glue $T=Z\cup_D D(U)$, with $\partial T=-M_\Phi$.
The map $D$ reverses the circle and fixes the quotient base,
so it reverses the boundary orientation.
Give $D(U)$ physical weight $-1$; its normal Euler class
on the zero section is $x-\zeta$.
Equivariant Mayer--Vietoris glues $\eta$ and $y$ to a class
$\Gamma$ whose incoming restriction is zero.
Let $T_U$ be the equivariant complex Thom class of $D(U)$,
and extend relative classes across the gluing boundary by zero.
The class
\[
 E=\zeta^2+\operatorname{ext}(\tau)
               +\operatorname{ext}\bigl(T_U(x+\zeta)\bigr)
\]
has zero incoming restriction, since that of $\tau$ is
$-\zeta^2$.  Its fixed restrictions are
\[
             E|_F=0,\qquad
             E|_Q=\zeta^2+(x-\zeta)(x+\zeta)=x^2.
\]
Choose a relative lift $E_r$ at the incoming boundary.
The relative Thom localization proof of
\cref{maps:src:B.6.19} applies to $E_r\Gamma$:
the absolute factor is zero on $F$, and its product on
$Q$ is $x^2y=0$ in degree eight.
After inverting $\zeta$ both fixed contributions vanish.
The integral has degree zero and lies in
$\mathbb Z\subset\mathbb Z[\zeta,\zeta^{-1}]$, so it is zero.

Forgetting equivariance kills $\zeta^2$ and makes the relative
class the sum of the extensions of $\varrho$ and $U_{\rm Th}x$.
There is no gluing ambiguity: the map
$H^4(T,M_\Phi)\to H^4(T)$ is an isomorphism because the
incoming sphere mapping torus has zero degree-three and
degree-four cohomology.
Excision and the complex Thom integration formula now give
\[
 \begin{split}
 0&=\langle\varrho\alpha,[Z,\partial Z]\rangle
       +\langle U_{\rm Th}xy,[D(U),S(U)]\rangle\\
  &=\langle\varrho\alpha,[Z,\partial Z]\rangle+1.
 \end{split}
\]
Hence the primitive pairing is $-1$, and the full-relative
map already computed gives the middle matrix $(-k_U)$.
This calculation uses no division by $k_U$.
For the reference member it recovers the values
$(k_U,\ell_U)=(1,4)$ and the trace identities in
\cref{maps:src:B.6.19}; on each higher member it retains
that member's cup coefficient.
\end{enumerate}
\end{proof}

\begin{theorem}[The cup coefficient for coprime multiplicities]\hypertarget{tag-02JS}{}\label{maps:src:B.6.23}
\StatementRecord{maps:src:B.6.23}{proved}{02JS}{the definitions and constructions stated in the proof}

Fix the reference cusp fan, its ordered lattice basis and its
collar maps.  For every admissible higher fixed-data family with
$m=3k,n=4l$, $k,l>0$, $\gcd(3k,4l)=1$ and
$4lN_0+3kN_1=\pm1$, use the physical circle, quotient orientation
and dual line $U=M^{-1}$ of \cref{maps:src:B.6.22}.
For its quotient mapping torus $Q$, write $x=c_1(U)$,
$x^2=k_Uy$ and $\langle xy,[Q]\rangle=1$.
Then the oriented cup and tangent invariants are
\[
                  k_{\rm cup}=k_U=kl,\qquad \ell_U=4kl.
\]
The same-base duality map gives the physical-line values
$k_M=-kl$ and $\ell_M=-4kl$.
\end{theorem}

\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item Put
\[
 A=lN_0,\qquad B=kN_1,\qquad P=4A+3B=\pm1,
 \qquad R=2A+B,\qquad h=2kl.
\]
Keep every original $\rho_i$, finite root character and fixed twist.
The cap and closing maps are those of
\cref{maps:src:B.6.22}.  In particular the positive family parameter
is $c=c_0-h\kappa$, followed by the closing of shift $+h$.
We use $r$ for a real collar coordinate and $s_0$ for the complex
smoothing parameter.

On a regular torus the return has the form $f(z)=S_hz+t_0$,
where $S_h=I-hd\otimes g^*$.
The comparison with its linear-return mapping torus is
\[
 \mathcal G:[z,\kappa]\longmapsto
       [z+\chi(\kappa)S_h^{-1}t_0,\kappa],
\]
where $\chi$ is zero near zero and one near one.
Its inverse subtracts the same term, and its seam identity is
$S_h(z+S_h^{-1}t_0)=f(z)$.
It has positive determinant and commutes with the physical circle.
The corresponding associated-line map is
$[p,z]\mapsto[\mathcal G(p),z]$, with inverse induced by
$\mathcal G^{-1}$.
Thus the displayed map includes the unit translation of the return.

The regular free quotient over the punctured base has four-torus
marking $(g,u,w,\kappa)$.  Denote its dual constant forms by
$(G,U_0,W,K)$, keeping $U_0$ distinct from the complex line $U$.
The physical frame clutch on the $g\kappa$-torus is
$e^{-2\pi ihg}$, with connection $A_M=-2\pi ih\kappa\,dg$.
The exact same-base dual map is
\[
                  D(ze)=z^{-1}e^\vee.
\]
It inverts the clutch and the connection.  Consequently
\[
                     x|_{T^4}=E_0=hG\wedge K.
\]
The return fixes the other original lattice directions, so the
remaining regular-fibre Chern components vanish.
By \cref{maps:src:B.6.22}, $H^2(Q;\mathbb Z)=\mathbb Zx$.
Since $h>0$, restriction to this four-torus is injective over
$\mathbb Q$.  We will use this exact restriction map to identify
the global class of the closed form constructed below.

\item The peripheral data are as follows.
The integral change of parameter lift in
\cref{maps:src:B.6.22} uses
\[
 \kappa'=\kappa+\lambda_0,\qquad
              \lambda_0=(-B,2A-B,2B-2A,0).
\]
It is realized by that proposition's deck map and its reciprocal,
and its regular quotient coordinate map is the integral shear
$(z,\kappa)\mapsto(z+\kappa\lambda_0,\kappa)$.
Here $\lambda_0$ denotes its projection after quotienting by $d$.
The inverse subtracts $\kappa\lambda_0$.
Its determinant is one and it preserves $G\wedge K$.
The resulting commutator defects are
\[
 d_1=(0,P,-P,-R),\qquad d_2=(0,0,-P,R),
                        \qquad d_3=d_4=0.
\]
Write $\mathcal K$ for the parameter-closing deck map.
The convention $\mathcal K a_i\mathcal K^{-1}a_i^{-1}=D_{d_i}$ gives
$a_i\mathcal K a_i^{-1}=D_{-d_i}\mathcal K$.
Thus the last column of the lifted peripheral marking is $-d_i$.
In the free quotient the finite matrices are
\[
 A_1(P)=\begin{pmatrix}
 1&0&0&0\\6&0&1&-P\\-6&-1&-1&P\\0&0&0&1
 \end{pmatrix},\qquad
 A_2(P)=\begin{pmatrix}
 1&0&0&0\\0&0&-1&0\\-6&1&0&P\\0&0&0&1
 \end{pmatrix}.
\]
The two nodal matrices are
\[
 C_1=I+w(u^*-g^*),\qquad C_2=I+wg^*,\qquad
                         A_1A_2C_1C_2=I.
\]
All four have determinant one and preserve $G,K$.
The first two have linear orders three and four; the original
cap orders remain $m_1=3k$ and $m_2=4l$.

For completeness, the full extra physical rows come from
\[
 \begin{pmatrix}
 1&0&0&0&0\\6&0&1&0&-P\\-6&-1&-1&0&P\\
 -2&1&0&1&R\\0&0&0&0&1
 \end{pmatrix},\qquad
 \begin{pmatrix}
 1&0&0&0&0\\0&0&-1&0&0\\-6&1&0&0&P\\
 3&0&1&1&-R\\0&0&0&0&1
 \end{pmatrix}
\]
in $(g,u,w,d,\kappa)$.
They are
\[
             \alpha_1=-2G+U_0+RK,\qquad
             \alpha_2=3G+W-RK,\qquad\alpha_3=0.
\]
The original invariant power vectors are
\[
 v_1=N_0(g+2u-4w)-\rho_0d,\qquad
 v_2=N_1(g+3u-3w)-(\rho_1+N_1)d.
\]
The original finite matrices fix the corresponding $v_i$ and $d$.

\item We identify the angular map at every cap.
The clockwise convention in \SeriesRef{push:src:E.1.1} uses,
on a finite root cover with $q=z^{m_i}$, the deck map
\[
 D_i(z,y)=\bigl(e^{-2\pi i/m_i}z,
                         \widehat A_i y+v_i/m_i\bigr),
\]
where $\widehat A_i$ is the original physical finite matrix.
Its inverse is
$(z,y)\mapsto(e^{2\pi i/m_i}z,\widehat A_i^{-1}y-v_i/m_i)$,
since $\widehat A_i v_i=v_i$.
These are the common-marking vectors in that dictionary; inversion
gives its counterclockwise translation $-P_Vv_i/m_i$.

Choose $\rho(r)>0$ strictly increasing from cap to exterior.
The collar map from the forward linear boundary torus is
\[
 \Phi_i:[\xi,t]\longmapsto
       \left[\rho(r)^{1/m_i}e^{2\pi it/m_i},
                                      \xi-tv_i/m_i\right],
       \qquad(\xi,1)\sim(\widehat A_i\xi,0).
\]
At its upper endpoint the clockwise deck gives
\[
 D_i\left(\rho^{1/m_i}e^{2\pi i/m_i},\xi-v_i/m_i\right)
             =\left(\rho^{1/m_i},\widehat A_i\xi\right).
\]
For its inverse choose a root branch and put
$t=m_i\arg z/(2\pi)$, $\xi=y+t v_i/m_i$.
A clockwise branch change gives
\[
 t\longmapsto t-1,\qquad
 \xi\longmapsto\widehat A_i y+v_i/m_i+(t-1)v_i/m_i
                         =\widehat A_i\xi,
\]
which is exactly the forward seam relation.
Thus these are inverse maps on the quotient collar.
Radial retraction to the central root fibre is
$[\xi,t]\mapsto[\xi-tv_i/m_i]$.
Its original base coordinate is exactly
\[
                     q=z^{m_i}=\rho(r)e^{2\pi it}.
\]
The base and root Jacobians are respectively
\[
 2\pi\rho(r)\rho'(r)>0,\qquad
 \frac{2\pi}{m_i^2}\rho(r)^{2/m_i-1}\rho'(r)>0.
\]
This identifies the forward-seam parameter and the negative cap
untwisting with the positive complex base argument.

The maps fix $\kappa$ and commute with the positive physical
translation by $d$.  After its quotient they give the same endpoint
calculation for the extended matrices $A_i(P)$; the $\kappa$
component of each $v_i$ is zero.
Their comparison with the parameter closing includes the
physical phase, since
\[
 S_h(\xi-tv_i/m_i)-(S_h\xi-tv_i/m_i)
                         =t hN_i d/m_i.
\]
Here $N_i$ means $N_0$ or $N_1$ at its corresponding cap.
The original affine closing translation cancels from this difference.
The phase is $\exp(2\pi it hN_i/m_i)$, with the original
repeated-norm/deck endpoint relation from
\cref{maps:src:B.6.22}.  Its free-quotient projection is zero,
and its derivative preserves the positive physical direction.
Thus neither the parameter closing nor an original root character
introduces an orientation change.

At a nodal cap use $q_1=q$ and $q_2=q-s_0$, with
$q_i=\rho(r)e^{2\pi it}$.
The positive continuation adds one to $\operatorname{Log}(q_i)/(2\pi i)$.
In the chain basis it sends $b_i$ to $b_i+a_i$.
The unimodular change
$(a_1,a_2,b_1,b_2)=(w,w-d,u,g+u)$ gives the stated $C_1,C_2$.
Explicitly $\Pi(t+1)=\Pi(t)C_i$, so the forward seam is
$(\xi,1)\sim(C_i\xi,0)$.
All unit and annular maps of \cref{maps:src:B.6.22} preserve
these base coordinates.  The fourth positive local meridian is the
based inverse word of the other three in the punctured sphere;
that word does not reverse its positive local coordinate $t$.

The inverse-peripheral convention is related by the maps of
\cref{maps:src:B.6.20}:
\[
 [\xi,t]_A\longmapsto[A\xi,1-t]_{A^{-1}},\qquad
 [\eta,t']_{A^{-1}}\longmapsto[A^{-1}\eta,1-t']_A.
\]
It fixes the marked fibre.
In the target coordinates $q=\rho(r)e^{-2\pi it'}$, so
$dr\wedge dt'$ has negative complex base orientation.
The inverse-convention cap map is
$[\eta,t']\mapsto[\eta+t'v_i/m_i]$.
After substitution and application of the inverse affine deck it is
\[
 \widehat A_i^{-1}\bigl(\widehat A_i\xi+(1-t)v_i/m_i-v_i/m_i\bigr)
                                      =\xi-tv_i/m_i.
\]
On the quotient these maps use $A_i(P)$ and the projected vector.
Their pullback data transform by
\[
 A'=A^{-1},\quad \eta'=-A^{-T}\eta,\quad
 \beta'=-A^{-T}\beta,\quad\lambda'=\lambda,
 \qquad b'=(A^{-T}-I)\lambda.
\]
For a segmented primitive the full map is
$\Theta'(t')=A^{-T}\Theta(1-t')$.
Thus the raw integrals and the coordinate orientation reverse
together.  We use the forward coordinates $\Phi_i$ throughout.

\item We construct closed representatives on these pieces.
On the exterior use the cochains
\[
 \begin{split}
 \eta_1&=-4G-W+(P-R)K,\\
 \eta_2&=-3G+U_0+RK,\qquad\eta_3=0.
 \end{split}
\]
Their relation to the lifted rows is
\[
                 \eta_i=-\alpha_i+(A_i^T-I)(-U_0).
\]
The connection coboundary has an explicit frame map.
For the normalized potential $a=iA/(2\pi)$, multiplication of a
unit frame by $e^{2\pi iu}$ changes $a$ by $-du=-U_0$;
the reciprocal map multiplies by $e^{-2\pi iu}$.
The two endpoint pullbacks differ by the displayed coboundary.
We identify the completed global class by its restriction at the
end of the proof, so choosing these cochains imposes no further
line convention.

The finite cap retraction just proved pulls a constant form back by
\[
             \omega\longmapsto
                    \omega-dt\wedge\iota_{v_i/m_i}\omega.
\]
This pullback preserves products.
For $E_0=hGK$ its mixed terms are
\[
 \beta_1=-\frac{hN_0}{3k}K=-\frac{2A}{3}K,
                  \qquad
 \beta_2=-\frac{hN_1}{4l}K=-\frac B2K.
\]
The original $\rho_i$ occur in physical $d$ translations,
whose contraction with $GK$ is zero.
Their constant frame phases have zero curvature.
Rational finite transfer gives the cap representatives
restricting to $E_0+dt\wedge\beta_i$, each with square zero.

On the nodal caps $G=b_2^*$ and $K$ extend.
At the first node $b_2$ is a surviving elliptic longitude.
At the second it is the longitude of the pinched factor and
annihilates its primitive vanishing cycle.
The pinching and normalization maps of
\cref{maps:src:B.6.16} identify these extensions: the normalization
translation map is $(w,z)\mapsto(w,z-f(w)v)$, with inverse adding
$f(w)v$.  The attaching two-cell kills precisely the vanishing
cycle, on which this longitude has degree zero.
A relative exact change makes the extending form constant on the
collar.  The zero nodal affine defects and preserved $K$ direction
make the extension compatible with the parameter closing.
Thus $\beta_3=\beta_4=0$, and these cap representatives also
have square zero.

Put $b_i=\eta_i-\beta_i$.
Using the exact sphere relations $P=4A+3B$, $R=2A+B$ gives
\[
 \begin{array}{c|c|c}
 i&b_i&\lambda_i\\\hline
 1&-4G-W+\frac{2P}{3}K&(-U_0+W)/3\\
 2&-3G+U_0+\frac P2K&(-U_0+W)/2\\
 3&0&0.
 \end{array}
\]
Direct multiplication proves $(A_i^T-I)\lambda_i=b_i$ for
both signs of $P$.  Hence $\Theta_i=\lambda_i+t b_i$ has the
required endpoint relation and $d\Theta_i=dt\wedge b_i$.
For smooth representatives take a bump $f(t)$ of integral one,
zero near the endpoints, and $F(t)=\int_0^t f$.
The exact smooth primitive is
\[
                 \Theta_i(t)=\lambda_i+F(t)\eta_i-t\beta_i.
\]
Its derivatives match across the seam because $A_i^T\beta_i=\beta_i$.
The terms involving $\beta_i$ in the cube vanish against $E_0$,
and the remaining integral has the factor $\int f=1$.

On the fourth boundary the based inverse word gives
\[
 \begin{split}
 s_1&=-C_2^TC_1^TA_2^T\eta_1=-2G+U_0+RK,\\
 s_2&=-C_2^TC_1^T\eta_2=3G-U_0-RK,\qquad s_3=0.
 \end{split}
\]
Their sum is $G=(C_2^T-I)W$.
Start with $\lambda_4=W$ and use the successive primitives
$W+t s_1$ and $W+s_1+t s_2$, after positive reparametrization
of the two segments to unit intervals.
The $W$ coefficient remains one, and the $U_0$ increments are
$+1,-1$. The displayed primitives include every $RK$ term.

\item We glue the form and calculate every collar contribution.
Cut the four-punctured sphere along the fixed three arcs to a disc.
The torus gluings give the de Rham Mayer--Vietoris model
of constant fibre forms and forms supported in disjoint strips,
with differential $A_i^T-I$.
Its pullback maps are the affine collar maps displayed above.
The exterior representative has cube zero: $E_0^2=0$, and
two different mixed strip terms have disjoint support.
Each cap representative has square zero.

Choose a smooth radial cutoff $\chi(r)$ equal to zero near
the cap end and one near the exterior end.
Across the $i$-th collar use
\[
 \Omega_i=E_{{\rm cap},i}+d(\chi(r)\Theta_i)
       =E_{{\rm cap},i}+\chi\,dt\wedge b_i
                         +\chi'\,dr\wedge\Theta_i
\]
in the piecewise polynomial path notation.
The preceding smooth primitives give the same integral.
The form agrees on full endpoint collars and is closed.
Its cube is exactly
\[
          \Omega_i^3
       =6\chi\chi'\,dr\wedge\Theta_i\wedge E_0\wedge dt\wedge b_i.
\]
Indeed all squared mixed terms vanish and $\beta_i\wedge E_0=0$.
The radial integral is $\int\chi\chi'\,dr=1/2$.

Write $[\omega]$ for the coefficient of $G\wedge U_0\wedge W\wedge K$.
The complete raw four-form contributions are
\[
 \begin{array}{c|c}
 \text{collar or segment}&3[\Theta E_0b]\\\hline
 1&h\\
 2&-3h/2\\
 3&0\\
 4,\ \text{first segment}&-3h\\
 4,\ \text{second segment}&3h.
 \end{array}
\]
For the finite collars the term $t b_i$ wedges to zero against
$b_i$, so the entries use $\lambda_i$.
The fourth entries use the two successive starting values above;
their cancellation follows with the full transported word.
These identities retain $P,R$ symbolically and require no bound
on the multiplicities.

Moving $dt$ left past $\Theta_i\wedge E_0$ contributes
$(-1)^3=-1$.  In the coordinate volume
$dr\wedge dt\wedge G\wedge U_0\wedge W\wedge K$, the four complete
collar integrals are therefore
\[
                         -h,\qquad 3h/2,\qquad0,\qquad0,
\]
where the last zero is the exact sum $3h-3h$.
Their sum is $h/2$.

\item We identify that volume with the stipulated orientation.
Use an ordinary cusp-annulus point with $|s_0|\ll|q|\ll1$.
On the compact parameter interval the period matrix is
$\Omega=TiI+H_c$, up to the small second diagonal perturbation,
where $T$ may be made arbitrarily large and $H_c$ is bounded.
Choose the annulus so that $\det\operatorname{Im}\Omega>0$.
This is the fixed cusp marking of \cref{maps:src:B.6.22} for
every original fixed datum and both sphere signs.

The real period map in the basis $(a_1,\allowbreak a_2,\allowbreak b_1,\allowbreak b_2)$, with target
coordinates $(\operatorname{Re}z_1,\allowbreak \operatorname{Im}z_1,\allowbreak 
\operatorname{Re}z_2,\allowbreak \operatorname{Im}z_2)$, has matrix
\[
 J_\Omega=\begin{pmatrix}
 1&0&\operatorname{Re}\Omega_{11}&\operatorname{Re}\Omega_{12}\\
 0&0&\operatorname{Im}\Omega_{11}&\operatorname{Im}\Omega_{12}\\
 0&1&\operatorname{Re}\Omega_{21}&\operatorname{Re}\Omega_{22}\\
 0&0&\operatorname{Im}\Omega_{21}&\operatorname{Im}\Omega_{22}
 \end{pmatrix},\qquad
 \det J_\Omega=-\det\operatorname{Im}\Omega<0.
\]
Its inverse is
$b=(\operatorname{Im}\Omega)^{-1}\operatorname{Im}z$,
$a=\operatorname{Re}z-\operatorname{Re}\Omega\,b$.
The integral change with columns $(w,w-d,u,g+u)$ has determinant
$+1$.  Normalizing the complex short periods multiplies by an
invertible complex matrix and has positive real determinant.
Thus the complex torus orientation in the original marking is
\[
                         -G\wedge U_0\wedge W\wedge D,
\]
up to a positive factor, where $D(d)=1$.

The angular maps $\Phi_i$ above give the positive base
orientation $dr\wedge dt$ on every collar.
The complex fibre orientation followed by the positive parameter
has volume
\[
                  -dr\wedge dt\wedge G\wedge U_0\wedge W\wedge D\wedge K.
\]
The quotient convention places the positive physical circle first.
Contraction by $+d$ has sign $(-1)^5$, cancelling the displayed
minus sign.  The stipulated quotient orientation is consequently
\[
                    +dr\wedge dt\wedge G\wedge U_0\wedge W\wedge K.
\]

The orientation transport is explicit as well.
Regard each period matrix as its underlying real-linear
isomorphism $\mathbb R^4\to\mathbb C^2$ with the inverse above.
Between ordinary parameter charts the map is
$z\mapsto\Pi_{c'}\Pi_c^{-1}z$, with reciprocal inverse and
positive determinant ratio.  It preserves the integral physical
direction.  The integral lift shear, all peripheral matrices,
the cap translations and all root maps have the positive
Jacobians already proved.
Hence this orientation identification preserves the finite
data, either sign of $P$, $q$, positive $\kappa$ and physical $d$.
At the first node it also gives the quotient orientation
$-(b_2,\kappa)$, since the surviving physical direction is
$d=-a_2$ and the complex normal orientation is unchanged.
This agrees with the character calculation of
\cref{maps:src:B.6.22}.

\item The glued closed form $\Omega$ restricts to $E_0$.
The injective regular-fibre restriction proved in the first item
therefore gives $[\Omega]=x$ in $H^2(Q;\mathbb Q)$.
The rational finite-cap primitives introduce no further scaling.
Using the orientation just identified,
\[
 \langle x^3,[Q]\rangle
          =-h+\frac{3h}{2}+0+(3h-3h)=\frac h2=kl.
\]
Since $x^2=k_Uy$ and $\langle xy,[Q]\rangle=1$, this proves
$k_U=kl$.
The independent tangent calculation in \cref{maps:src:B.6.22}
gives $\ell_U=4kl$ on the same oriented base.
The dual map fixes that base and gives $x_M=-x$, $y_M=-y$,
so $(k_M,\ell_M)=(-kl,-4kl)$.

Both signs of $P$ have been computed throughout, using their
cap and closing maps.  The argument uses precisely
$\gcd(3k,4l)=1$ and the stipulated sphere equation.
For example $(k,l)=(3,2)$ with $(N_0,N_1)=(-1,1)$ or $(1,-1)$
is included and gives $(k_U,\ell_U)=(6,24)$.
The reference value $(1,4)$ of \cref{maps:src:B.6.20} and the
identity $(4k_U-\ell_U)/24=0$ are consistent with this direct
oriented calculation.
\end{enumerate}
\end{proof}

\begin{theorem}[The parameter return and its product filling]\hypertarget{tag-02JT}{}\label{maps:src:B.6.24}
\StatementRecord{maps:src:B.6.24}{proved}{02JT}{\SeriesRef{push:src:E.1.1}, \SeriesRef{push:src:E.1.2}, \SeriesRef{maps:src:B.6.22}, \SeriesRef{maps:src:B.6.23}, \SeriesRef{maps:src:B.6.19}, \SeriesRef{maps:src:B.6.15}, \SeriesRef{night:P3F.24}, \SeriesRef{fam:src:E.2.2}, \SeriesRef{maps:eq:B.6.44}}
\hypertarget{tag-02JU}{}\label{maps:src:B.6.25}
\StatementRecord{maps:src:B.6.25}{proved}{02JU}{\SeriesRef{maps:src:B.6.24}, \SeriesRef{fam:src:E.2.2}}
\hypertarget{tag-02JQ}{}\label{maps:src:B.6.21}
\StatementRecord{maps:src:B.6.21}{proved}{02JQ}{\SeriesRef{push:src:C.3.4}, \SeriesRef{maps:src:B.6.16}, \SeriesRef{maps:src:B.6.20}, \SeriesRef{maps:src:B.6.17}, \SeriesRef{maps:src:B.6.15}, \SeriesRef{maps:src:B.6.19}}
\hypertarget{tag-02JO}{}\label{maps:src:B.6.2}
\StatementRecord{maps:src:B.6.2}{proved}{02JO}{\SeriesRef{maps:src:B.6.21}, \SeriesRef{maps:src:B.6.22}, \SeriesRef{maps:src:B.6.23}, \SeriesRef{maps:src:B.6.24}, \SeriesRef{maps:src:B.6.25}}
\hypertarget{tag-031Z}{}\label{push:src:C.3.27}
\StatementRecord{push:src:C.3.27}{proved}{031Z}{\SeriesRef{push:src:C.3.25}, \SeriesRef{push:src:C.3.26}, \SeriesRef{push:src:C.3.24}, \SeriesRef{push:src:C.3.18}, \SeriesRef{push:src:C.3.22}, \SeriesRef{push:src:C.3.10}, \SeriesRef{push:src:C.3.6}}
\hypertarget{tag-031W}{}\label{push:src:C.3.24}
\StatementRecord{push:src:C.3.24}{proved}{031W}{\SeriesRef{push:src:C.4.1}, \SeriesRef{push:src:C.3.10}, \SeriesRef{push:src:C.3.18}, \SeriesRef{push:src:C.3.21}, \SeriesRef{push:src:C.3.22}, \SeriesRef{push:src:C.3.14}, \SeriesRef{push:src:C.3.23}, \SeriesRef{push:src:C.3.6}}

Fix the reference cusp fan, its ordered lattice and its collar maps.
Let $k,l>0$ satisfy $\gcd(3k,4l)=1$, and fix any twist
datum of \SeriesRef{push:src:E.1.1} and \SeriesRef{push:src:E.1.2}
with $4lN_0+3kN_1=\pm1$.
The return for the positive generator $2kl$ of its parameter-period
lattice satisfies
\begin{equation}
                    [\Phi_{3k,4l}]=0\in\Theta_7.
 \hypertarget{tag-01WP}{}\label{maps:eq:B.6.43}
\end{equation}
Here the positive circuit is $c(\kappa)=c_0-2kl\kappa$, followed
by the specified closing of shift $+2kl$.  The oriented sphere is
$D^7\cup_{\Phi_{3k,4l}}(-D^7)$ under the disc-clutch isomorphism
of \cref{fam:src:E.2.2}.
In particular, for the original
$(3,4)$ family,
\begin{equation}
                         [\Phi]=0\in\mathbb Z/28.
 \hypertarget{tag-01WJ}{}\label{maps:eq:B.6.38}
\end{equation}
Every return in this statement is smoothly isotopic to identity.
Its mapping torus is oriented-diffeomorphic to $S^6\times S^1$
and bounds a spin eight-manifold $W$ diffeomorphic to
$D^7\times S^1$ for either parameter spin structure.
The filling has a handle decomposition with one zero-handle
and one one-handle, and
\[
       \langle p_1(W)^2,[W,\partial W]\rangle=\sigma(W)=0.
\]
Every finite cyclic parameter pullback has the same zero
smooth return class.
\end{theorem}

\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item Put $H=kl>0$ and $h=2H$.
The construction, cap maps and orientation calculation of
\cref{maps:src:B.6.22,maps:src:B.6.23} give
\[
 \begin{gathered}
 x=c_1(U),\qquad U=M^{-1},\qquad
 \langle xy,[Q]\rangle=1,\\
 x^2=k_Uy=Hy,\qquad p_1(Q)=4Hy.
 \end{gathered}
\]
These formulas hold for both sphere signs, every fixed twist,
every finite-root map and the positive closing.
The quotient orientation places the positive physical circle first.
The corresponding spin trace has boundary
$\partial Z=M_s\sqcup(-M_\Phi)$.

The primitive integral classes of \cref{maps:src:B.6.22} satisfy
\[
 \begin{gathered}
 H^4(Z)=\mathbb Z\alpha,\qquad
 H^4(Z,\partial Z)=\mathbb Z\varrho,\qquad
 \varrho\longmapsto H\alpha,\\
 p_1(Z)=2H\alpha,\qquad
 \langle\varrho\alpha,[Z,\partial Z]\rangle=-1.
 \end{gathered}
\]
Their exact equivariant maps are
\[
 \eta|_F=0,\qquad\eta|_Q=y,\qquad
 \tau\longmapsto H\eta-u^2,\qquad
 \operatorname{forget}(\eta)=\alpha,
\]
where $F$ is the fixed disc bundle and $\tau$ is its oriented
reverse-handle Thom class.  Restriction sends the Borel class
$u$ to $x$.  Thus these primitive classes use precisely the
line and orientation in the displayed quotient calculation.

\item The integral middle form in $\varrho$ is $(-H)$:
its value is
$\langle\varrho\,H\alpha,[Z,\partial Z]\rangle=-H$.
It has rank one, absolute determinant $H$, and signature $-1$.
The Pontryagin class has the integral relative lift $2\varrho$.
Consequently
\[
 \begin{split}
 \langle p_1(Z)^2,[Z,\partial Z]\rangle
   &=\langle2\varrho\,2H\alpha,[Z,\partial Z]\rangle=-4H,\\
 \langle p_1(Z)^2,[Z,\partial Z]\rangle-4\sigma(Z)
   &=4(1-H).
 \end{split}
\]

\item We compute the physical outgoing invariant through its
disc-boundary map.
For $W_U=D(U)$ the stable tangent splitting gives
$p_1(W_U)=p_1(Q)+x^2=5Hy$.
If $T_U$ is its complex Thom class, then $T_Ux$ maps to
$Hy$ and pairs with $y$ as $\langle xy,[Q]\rangle=1$.
The disc form is $(H)$ and its signature is $+1$.
The integral relative lift of its Pontryagin class is $5T_Ux$,
so its characteristic products are
\[
                  p_1(W_U)^2=25H,\qquad
                  p_1(W_U)x^2=5H,\qquad x^4=H.
\]
All three products here use the disc-bundle Thom lifts.
The spin$^c$ structure with determinant $U$ induces a spin
structure on $S(U)$ through its unit-vector trivialization.
The formula of \cref{maps:src:B.6.15} gives
\[
 \mu(S(U))
       =\frac{3(25H)-14(5H)+7H-12}{2688}
       =\frac{H-1}{224}\pmod{\mathbb Z}.
\]

The physical line and its dual are related on nonzero vectors by
\[
               D_M(v)(v)=1,\qquad D_M(cv)=c^{-1}D_M(v).
\]
In a unit frame this map sends $e^{2\pi i\theta}e$ to
$e^{-2\pi i\theta}e^\vee$.  It fixes the oriented $Q$ and
reverses its fibre circle.  Thus
$D_M:M_s\to S(U)=\partial W_U$ has degree $-1$.
Transporting the induced boundary spin structure gives
\[
                         \mu(M_s)=\frac{1-H}{224}.
\]

\item This transported spin structure extends over the trace.
Indeed its fibres and the two boundary fibres are simply connected,
so restriction on $H^1(-;\mathbb Z/2)$ is the isomorphism generated
by the common parameter class.  The trace is spin by
\cref{maps:src:B.6.22}.
The Gysin sequence identifies $\pi^*y$ on $M_s$ as a class of
exact order $H$, because multiplication by $x$ sends
$H^2(Q)=\mathbb Zx$ to $H\mathbb Zy\subset H^4(Q)$.
Hence $p_1(M_s)=\pi^*(4Hy)=0$ integrally.
The incoming sphere mapping torus has $H^4(M_\Phi)=0$.
The spin cobordism formula, in the convention of
\cite[Section~1.4, equations~(2)--(3), p.~5, version~3]{mapsCrowleyNordstrom19},
therefore applies with these boundary orientations and gives
\begin{equation}
 \begin{split}
 \mu(M_s)-\mu(M_\Phi)
  &=\frac{\langle p_1(Z)^2,[Z,\partial Z]\rangle-4\sigma(Z)}{896}\\
  &=\frac{-4H+4}{896}
   =\frac{1-H}{224}
   =-\frac{k_U-\operatorname{sign}(k_U)}{224}
   =\mu(M_s).
 \end{split}
 \hypertarget{tag-01WQ}{}\label{maps:eq:B.6.44}
\end{equation}
Subtracting the equal values proves $\mu(M_\Phi)=0$.

\item For the stated positive parameter and the forward seam
$(z,1)\sim(\Phi z,0)$, \cref{night:P3F.24} gives the oriented
identification
\[
 M_\Phi\cong(S^1\times S^6)\#\Sigma_\Phi,
              \qquad\Sigma_\Phi=D^7\cup_\Phi(-D^7).
\]
Its invariant is $\mu(\Sigma_\Phi)$ for either parameter spin
structure.  The disc-clutch isomorphism of \cref{fam:src:E.2.2}
identifies the oriented class with $28\mu(\Sigma_\Phi)$ in
$\mathbb Z/28$, whose generator is the boundary of $W_2$ with
$(6^2-4)/896=1/28$.
The value just computed is zero, proving
\eqref{maps:eq:B.6.43} for every fixed datum in the stated range.
\item Write the return on the oriented $S^6$ used above.  The disc-clutch isomorphism
\[
 \pi_0\operatorname{Diff}^+(S^6)\longrightarrow\Theta_7,
 \qquad[\psi]\longmapsto[D^7\cup_\psi(-D^7)]
\]
of \cref{fam:src:E.2.2}, together with the zero class computed
above, gives a smooth isotopy $G_s$ from
$G_0=\mathrm{id}$ to $G_1=\Phi$ for every datum in the statement.
The sphere signs, fixed twists and positive parameter remain those
of the statement. A fibre parametrization $\sigma:S^6\to X$
carries the mapping torus to that of $\sigma\Phi\sigma^{-1}$ by
$[z,t]\mapsto[\sigma z,t]$, with inverse $[x,t]\mapsto[\sigma^{-1}x,t]$.

Choose smooth functions $\lambda,\chi:[0,1]\to[0,1]$ with
$\lambda=0$ near $0$, $\lambda=1$ near $1$,
$\chi=0$ on $[0,1/3]$ and $\chi=1$ on $[2/3,1]$.
For example, with $e(v)=0$ for $v\leq0$ and $e(v)=\exp(-1/v)$
for $v>0$, take
\[
 \lambda(t)=\frac{e(t-1/4)}{e(t-1/4)+e(3/4-t)},\qquad
 \chi(r)=\frac{e(r-1/3)}{e(r-1/3)+e(2/3-r)}.
\]
Put $H_t=G_{\lambda(t)}$ and define on $D^7$
\[
 \widehat H_t(0)=0,\qquad
 \widehat H_t(rx)=rG_{\chi(r)\lambda(t)}(x)
 \quad(0<r\leq1,\ x\in S^6).
\]
Its inverse is $ry\mapsto rG_{\chi(r)\lambda(t)}^{-1}(y)$.
Both maps are the identity near the origin and preserve the radius.
They are smooth, preserve orientation and are stationary near the
time endpoints.  On the outer collar they are $rH_t$ and $rH_t^{-1}$.
Thus $\widehat\Phi=\widehat H_1$ extends $\Phi$ over the disc.

\item Define
\[
 W=(D^7\times[0,1])/((z,1)\sim(\widehat\Phi z,0)).
\]
Its oriented boundary is $M_\Phi$ with the forward seam
$(x,1)\sim(\Phi x,0)$ and the positive parameter.
The maps
\[
 \begin{aligned}
 \widehat F:W&\longrightarrow D^7\times S^1,
 & [z,t]&\longmapsto(\widehat H_tz,e^{2\pi it}),\\
 \widehat F^{-1}(y,e^{2\pi it})&=[\widehat H_t^{-1}y,t]
 \end{aligned}
\]
are inverse diffeomorphisms.  At the seam their identities are
$\widehat H_1z=\widehat\Phi z=\widehat H_0\widehat\Phi z$
and $[\widehat\Phi^{-1}y,1]=[y,0]$.
Endpoint stationarity gives smoothness there.
Their derivatives preserve the fibre orientation and the positive
circle direction.  On the boundary the maps are
\[
 [x,t]\longmapsto(H_tx,e^{2\pi it}),\qquad
 (y,e^{2\pi it})\longmapsto[H_t^{-1}y,t].
\]
The outer-collar formula $\widehat F(rx,t)=(rH_tx,e^{2\pi it})$
sends the outward normal to the product outward normal.

\item The tangent comparison, including its clutch, is
\[
 B_t(z)=
 \begin{pmatrix}
 D_z\widehat H_t&\partial_t\widehat H_t(z)\\0&1
 \end{pmatrix},\qquad
 B_t(z)^{-1}=
 \begin{pmatrix}
 (D_z\widehat H_t)^{-1}&-(D_z\widehat H_t)^{-1}\partial_t\widehat H_t(z)\\0&1
 \end{pmatrix}.
\]
At the seam,
$B_1(z)=B_0(\widehat\Phi z)\operatorname{diag}(D_z\widehat\Phi,1)$.
Thus $B$ identifies $TW$ with the pullback of the product tangent
bundle.  The seven coordinate fields of $D^7$ and the positive
field on $\mathbb R/\mathbb Z$ trivialize that bundle.
On the boundary the resulting stable isomorphism is
$\varepsilon_{\rm out}\oplus TM_\Phi\cong\varepsilon^8$.
Its first block on $\mathbb R^7$ is explicitly
\[
 A_t(x)v=dH_t|_x\bigl(v-\langle v,x\rangle x\bigr)
                   +\langle v,x\rangle H_t(x),
\]
and its parameter column is $\partial_tH_t(x)$.
This carries the positive normal $x$ to $H_t(x)$ and has the
stable derivative of $\Phi$ as its endpoint clutch.

For each $\epsilon\in\{1,-1\}$, the product framing gives the
spin bundle
\[
 P_\epsilon=(D^7\times\mathbb R\times\operatorname{Spin}(8))
              /((z,t+1,g)\sim(z,t,\epsilon g)).
\]
The spin covering sends $[z,t,g]$ to
$(z,e^{2\pi it},\rho(g))$ in the product frame bundle, where
$\rho:\operatorname{Spin}(8)\to\operatorname{SO}(8)$.
Pullback through $\widehat F$ and $B$, followed by reduction
along the positive normal, gives its boundary spin structure.
These are the two boundary choices: for the inclusion
$i:\partial W\hookrightarrow W$, the pullback
\[
 i^*:H^1(W;\mathbb Z/2)\longrightarrow H^1(\partial W;\mathbb Z/2)
\]
maps the positive circle class to itself and is an isomorphism.
The two central signs give the two lifts on that generator.
Thus either parameter spin structure extends over $W$.

\item On the product define
\[
 f(z,t)=|z|^2+\tfrac14(1-|z|^2)\cos(2\pi t).
\]
The boundary is the regular level $f=1$, with outward derivative
$2(1-\tfrac14\cos(2\pi t))\geq3/2$.
Its critical points are $(0,1/2)$ and $(0,0)$.
Put $Z=\sqrt{1-\tfrac14\cos(2\pi t)}\,z$.
Near the first point, $v=2^{-1/2}\cos(\pi t)$ gives
$f=-1/4+|Z|^2+v^2$; near the second,
$u=2^{-1/2}\sin(\pi t)$ gives $f=1/4+|Z|^2-u^2$.
The inverses use respectively
$t=\pi^{-1}\arccos(\sqrt2v)$ and
$t=\pi^{-1}\arcsin(\sqrt2u)$ on the indicated local branches,
and $z=Z/\sqrt{1-\tfrac14\cos(2\pi t)}$.
These are the index-zero and index-one Morse charts.
Between the two critical levels and the outer boundary, the flow
of $\nabla f/|\nabla f|^2$ gives product collars, with backward
flow as inverse.  Pulling back by $\widehat F$ gives the stated
two handles on $W$.

\item The tangent trivialization gives $p_1(W)=0$ integrally.
For the pair $(D^7\times S^1,S^6\times S^1)$, the relative
product cells occur only in degrees seven and eight.
The absolute product retracts to its circle factor by
$(z,e^{2\pi it})\mapsto((1-s)z,e^{2\pi it})$, $0\leq s\leq1$.
Transporting these maps and cells by $\widehat F$ gives
\[
 H^4(W;\mathbb Z)=H^4(W,\partial W;\mathbb Z)=0.
\]
The relative Pontryagin lift is uniquely zero and its square
evaluates to zero.  The middle intersection pairing has
zero-dimensional image and hence signature zero.

A positive degree-$r$ parameter pullback has return
$\Phi^r$, so its class also vanishes. For the degree-six case the
complete homomorphism and its fibres are given in
\cref{maps:src:B.6.1}.

\end{enumerate}
\end{proof}

\section{Auxiliary elliptic surfaces and filling obstructions}

The scalar-return cover determines an elliptic surface whose Hodge
characters control a cyclic-norm obstruction. Its torsor and conductor
lines lead to explicit plumbing models. The characteristic and boundary
calculations below identify their topology and compare their boundary
cohomology and local multiplicities with the sphere-family models.

\subsection{The cyclic scalar-return cover}

\begin{proposition}[The scalar-return cover and its elliptic surface]\hypertarget{tag-02JE}{}\label{maps:src:B.6.10}
\StatementRecord{maps:src:B.6.10}{proved}{02JE}{\SeriesRef{maps:src:B.6.3}; \cite[Proposition 8.12]{Shioda1990}; \cite[Theorem 8.6]{Shioda1990}}

Fix $p\in\mathbb P^1\setminus\{0,1,\infty\}$ and let $C_p$ be
the smooth projective normalization of
\begin{equation}
 h^{12}=\frac{t^4}{(t-1)^3(t-p)}.
 \hypertarget{tag-01WW}{}\label{maps:eq:B.C1}
\end{equation}
Multiplying the right side by a nonzero constant does not affect
the statements below.  Write $\eta(h)=\zeta_{12}h$ for its deck
generator.  This is a connected genus-three cover, with
ramification indices $3,4,12$ at $0,1,p$, respectively.
Let $S_p\to C_p$ be the relatively minimal elliptic surface obtained
by pulling back Engel's marked surface $S$ of type $IV^*,III,I_1$.
Then $S_p$ has precisely twelve singular fibres, all of type $I_1$,
and
\begin{equation}
 \chi(\mathcal O_{S_p})=1,\quad q(S_p)=p_g(S_p)=3,\quad
 (b_2^+,b_2^-)=(7,15),\quad \sigma(S_p)=-8.
 \hypertarget{tag-01WX}{}\label{maps:eq:B.C2}
\end{equation}
The section induced by $P$ has height two, meets the zero section
with intersection number zero, and satisfies $(P-O)^2=-2$.
For $k=0,\ldots,11$, the dimensions of the $\zeta_{12}^k$
eigenspaces of $\eta^*$ on $H^2(S_p;\mathbb C)$ and on the
complexification of its positive subspace are, respectively,
\begin{equation}
 \begin{array}{c|rrrrrrrrrrrr}
 k&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
 \dim H^2_k&3&1&2&2&2&1&3&1&2&2&2&1\\
 \dim H^+_k&1&0&1&1&0&0&2&0&0&1&1&0 .
 \end{array}
 \hypertarget{tag-01WY}{}\label{maps:eq:B.C3}
\end{equation}
In particular the invariant intersection form has rank three
and signature minus one.  The cover is the cyclic root cover of the scalar return gauge
in \cref{maps:src:B.6.3}.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item The three valuations of the function in \eqref{maps:eq:B.C1} are $4,-3,-1$.
Their greatest common divisor with twelve is one, which proves
connectedness.  At these values there are respectively $4,3,1$
points above the base, with the displayed ramification indices.
Riemann--Hurwitz gives
\[
 2g(C_p)-2=-24+(12-4)+(12-3)+(12-1)=4.
\]
There are twelve unramified points over infinity.

\item The order-three and order-four base changes at $0$ and $1$
are the following good-reduction charts:
$t=z^3,x=z^4X,y=z^6Y$ at zero and
$t-1=z^4,x=z^2X,y=z^3Y$ at one.  Thus the relatively
minimal pullback is smooth over those points.  The fibre at
$p$ was already smooth, so ramified base change there remains
a smooth elliptic fibration.  Over infinity are twelve
unramified copies of $I_1$.  Euler localization gives
$c_2(S_p)=12$.  The canonical bundle of an elliptic surface
with a section and no multiple fibres is pulled back from
its base, so $c_1^2=0$.  Noether's formula yields
$\chi(\mathcal O)=1$.

\item For completeness the usual direct-image calculation is enough
to determine the irregularity: $\pi_*\mathcal O=\mathcal O_{C_p}$
and $R^1\pi_*\mathcal O=\mathcal L^{-1}$, where
$\deg\mathcal L=\chi(\mathcal O)=1$.  The negative-degree
line bundle has no section, so $q=g(C_p)=3$; hence $p_g=3$.
The Euler number gives $b_2=22$, and the K\"ahler decomposition
gives $b_2^+=1+2p_g=7$.  This proves \eqref{maps:eq:B.C2}.
Shioda's base-change identity
\cite[Proposition~8.12, equation~(8.25), p.~231]{Shioda1990} multiplies the original
height $1/6$ by twelve.  Since all fibres are irreducible,
his height formula \cite[Theorem~8.6, equation~(8.12), p.~228]{Shioda1990} becomes
$\langle P,P\rangle=2+2(P\cdot O)$; it gives $P\cdot O=0$.
Both section self-intersections are $-\chi=-1$, proving the
last intersection assertion.

\item We compute the Hodge characters, including their signs.
Choose the rational two-form $\Omega_S$ whose divisor on the
original rational elliptic surface is minus the fibre at infinity.
Its pullback to the minimal surface has orders $0$ at each of the
four points above zero, $2$ at each of the three points above one,
$11$ at the point above $p$, and $-1$ at the twelve points above
infinity.  The first two values follow by substituting the two
good-reduction charts in $dt\wedge dx/y$; the third is the
ramification factor of $dt$, and the last is unramified pullback.
At every other fibre the form is regular and nonvanishing as
a canonical generator.  Its divisor on the base therefore has
degree $6+11-12=5$, as also follows from $K_{C_p}\otimes\mathcal L$.

\item Every eigenform is a rational function of $t$ times
$h^j\Omega_S$, for some $0\leq j\leq11$.  Its least allowed
factors $t^a(t-1)^b(t-p)^c$ satisfy
\[
 a=-\lfloor j/3\rfloor,\qquad
 b=\lceil(j-2)/4\rceil,\qquad
 c=\lceil(j-11)/12\rceil=0.
\]
Regularity at infinity allows an additional polynomial of
degree at most $-a-b-c-1$.  This degree is nonnegative exactly
for $j=6,9,10$, and is zero in each case.  A basis is consequently
\begin{equation}
 \frac{h^6(t-1)}{t^2}\Omega_S,\qquad
 \frac{h^9(t-1)^2}{t^3}\Omega_S,\qquad
 \frac{h^{10}(t-1)^2}{t^3}\Omega_S .
 \hypertarget{tag-01WZ}{}\label{maps:eq:B.C4}
\end{equation}
The invariant K\"ahler class and these forms together with their
conjugates give the positive row of \eqref{maps:eq:B.C3}.

\item We determine the full second-cohomology characters by fixed points.
For $1\leq j\leq11$, the number of fixed points of $\eta^j$ on
$C_p$ is
$1+4\mathbf 1_{4\mid j}+3\mathbf 1_{3\mid j}$.
Thus its first-cohomology trace is two minus this number.
Pullback identifies $H^1(C_p)$ with $H^1(S_p)$: it is injective
by the zero section and both groups have dimension six.
The traces on $H^1$ and $H^3$ agree by duality and conjugation.
Above $p$ the whole smooth elliptic fibre is fixed and has Euler
number zero.  At a point above zero, a nontrivial order-three
elliptic automorphism fixes three points.  At a point above one,
an order-four automorphism fixes two points, and its square fixes
four.  There are no other fixed points.  The local Lefschetz signs
are positive, since the normal actions are complex rotations.
Subtracting the contributions of $H^0,H^1,H^3,H^4$ gives
\[
 \operatorname{Tr}(\eta^{j*}\mid H^2)=
 \begin{cases}
 22&j=0,\\
 4&j=4,8,\\
 6&j=6,\\
 0&\text{otherwise}.
 \end{cases}
\]
If $t_j$ denotes this trace, the multiplicity of the character
$\zeta_{12}^k$ is
\[
 \frac1{12}\sum_{j=0}^{11}t_j\zeta_{12}^{-kj}.
\]
Substituting the four nonzero traces $t_0=22$, $t_4=t_8=4$ and
$t_6=6$ gives the first row of \eqref{maps:eq:B.C3}. The positive
row consists of the invariant K\"ahler class and the characters
$6,9,10$ together with their conjugates, as computed above.

\end{enumerate}
\end{proof}

\subsection{The untwisted plumbing and its characteristic form}

\begin{proposition}[The untwisted plumbing has signature two]\hypertarget{tag-02JF}{}\label{maps:src:B.6.11}
\StatementRecord{maps:src:B.6.11}{proved}{02JF}{\SeriesRef{maps:eq:B.P2}, \SeriesRef{maps:eq:B.P3}; \cite[Lemma~2.1, pp.~3--4]{Engel2026}}

Let $W^\pm$ be a sufficiently small closed parameter-disc
neighbourhood in either smooth semistable total fourfold of
\SeriesRef{push:src:A.2.2}, with its complex orientation.  Its boundary is the
mapping torus of the \emph{untwisted} family $X(u)$ under one
positive $u$ loop, and this boundary is not spin.  One has
\begin{equation}
 \sigma(W^\pm)=2,\qquad c_1(W^\pm)^2=0
       \quad\text{in }H^4(W^\pm;\mathbb Z).
 \hypertarget{tag-01X0}{}\label{maps:eq:B.P1}
\end{equation}
The signature form modulo its radical is rationally represented by
$\left(\begin{smallmatrix}2&1\\1&6\end{smallmatrix}\right)$.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first give the local-to-global intersection calculation.
Write $Q$ for the irreducible central normal-crossings fibre and
$\nu:R\to Q\subset W$ for its smooth normalization; here $R$ means
$R^+$ or $R^-$.  Its conductor sections $i_0,i_\infty:S\to R$
are glued by $T=t_{6P}$.  A sufficiently small semistable tube
retracts to its central fibre: in the product charts $xy=u$ shrink
the normal coordinates toward their zero loci, fixing that locus,
and use positive radial normal fields on the single-branch charts.
Collars make these contractions agree, and compactness gives a
finite choice of charts.  The normalization mapping cylinder
therefore computes the homology of $W$.  In particular
\begin{equation}
 H_4(S;\mathbb Q)\longrightarrow H_4(R;\mathbb Q)
 \longrightarrow H_4(W;\mathbb Q)\longrightarrow H_3(S;\mathbb Q)=0.
 \hypertarget{tag-01X1}{}\label{maps:eq:B.P2}
\end{equation}
Thus all middle classes are pushed forward from the normalization.

\item The normalization is a complex codimension-one immersion with
transverse double locus.  Let $D_0,D_\infty$ be its two conductor
divisors.  Its normal line has
\[
 c_1(N_\nu)=-[D_0]-[D_\infty].
\]
Indeed the parameter differential in $u=xy$, restricted to either
branch, is the normal differential multiplied by the coordinate
vanishing on the conductor.  Since the parameter divisor is
principal, these local identities identify the normal line with
$\mathcal O_R(-D_0-D_\infty)$.

\item For $a,b\in H^2(R;\mathbb Q)$, put $a_i=i_i^*a$ and $b_i=i_i^*b$.
Push the four-cycles Poincar\'e dual to $a,b$ into $W$, and perturb
one transversely.  Their same-branch intersections are counted by
the Euler class of $N_\nu$; their two other intersections lie on
the two branches of the conductor.  The complex orientations give
positive signs to both cross terms.  Thus their intersection is
\begin{equation}
 -a_0b_0-a_\infty b_\infty
       +a_0T^*b_\infty+b_0T^*a_\infty
   =-\bigl(a_0-T^*a_\infty\bigr)
         \bigl(b_0-T^*b_\infty\bigr),
 \hypertarget{tag-01X2}{}\label{maps:eq:B.P3}
\end{equation}
where products on the right are evaluated on $[S]$.
This also follows by doing the perturbation in each $xy=0$ chart;
the two unequal branch intersections are the two last terms.
Define $U(a)=a_0-T^*a_\infty$.
Equation \eqref{maps:eq:B.P2} shows that the signature is precisely the negative
of the surface intersection form restricted to $\operatorname{im}U$.
The relation coming from $H_4(S)$ causes no discrepancy:
its dual divisor is $D_0-D_\infty$, and its image under $U$ is zero
because the two conductor normal bundles have trivial product.

\item We compute this image using the surface classes
\[
 F=[S_t],\qquad m=[P]-[O],\qquad
 v=[6P]-[O]-3F.
\]
They satisfy
\begin{equation}
 F^2=Fm=Fv=0,
 \qquad m^2=-2,\quad mv=-1,\quad v^2=-6.
 \hypertarget{tag-01X3}{}\label{maps:eq:B.P4}
\end{equation}
These equalities follow from the section intersections
$P\cdot O=0$, $[6P]\cdot O=P\cdot[6P]=2$ and the
self-intersection $-1$ of every section.  The two latter
intersection numbers follow directly from height $1/6$ and
the narrow section $6P$, as in \cite[Lemma~2.1, pp.~3--4]{Engel2026}.
Translation acts by the integral isometry
\[
 T_*x=x+(xF)v-(xv-3xF)F.
\]
It is checked on $F,O,v$ and the seven component-root classes,
which $t_{6P}$ fixes.  In particular
$\operatorname{im}(I-T^*)_{\mathbb Q}=\mathbb QF+\mathbb Qv$.
On $\mathbb P(\mathcal O\oplus L)$, the relative hyperplane
class has two section restrictions differing by $m$; hence its
image under $U$ is $m$ modulo $\mathbb QF+\mathbb Qv$.
The blow-up in \SeriesRef{push:src:A.1.1} and \SeriesRef{push:src:A.1.2} and \SeriesRef{push:src:A.2.1} and \SeriesRef{push:src:A.2.2} and \SeriesRef{push:src:A.4.1} and \SeriesRef{push:src:A.4.2} is along the fibre $S_\infty$ in one section.
Its exceptional divisor restricts to $F$ on that section and zero
on the other.  The small resolution introduces no further divisor
class: the normalization homology, or the two displayed conifold
charts, gives one additional second-cohomology generator in total.
Consequently
\[
 \operatorname{im}U=\mathbb QF+\mathbb Qv+\mathbb Qm.
\]
Its radical is $\mathbb QF$.  The matrix on $(m,v)$ is negative
definite, with leading entry $-2$ and determinant eleven.
Negating it in \eqref{maps:eq:B.P3} gives the positive matrix in the statement,
and proves $\sigma(W)=2$.  

\item Finally on the initial projective bundle,
$c_1(TR)=\pi_R^*c_1(S)+D_0+D_\infty$.
Blowing up the conductor curve subtracts the exceptional divisor
both from $c_1(TR)$ and from $D_0+D_\infty$; the subsequent small
conifold resolution is crepant.  The tangent-normal sequence
therefore gives
\[
 \nu^*c_1(W)=\pi_R^*c_1(S)=\pi_R^*F.
\]
Its square is zero.  The cohomological normalization sequence,
with $H^3(S;\mathbb Z)=0$, makes
$H^4(W;\mathbb Z)\to H^4(R;\mathbb Z)$ injective.
This proves the integral assertion in \eqref{maps:eq:B.P1}.
We check the boundary assertion integrally as well.
The normalization sequence gives $H_6(W;\mathbb Z)=\mathbb Z$,
generated by the reduced irreducible central fibre, and
$H_5(W;\mathbb Z)=0$.  For the latter, $H_5(R)=0$ and the next
map $H_4(S)\to H_4(R)$ is nonzero: after pushing through the
normalization modification its dual is $m\ne0$.
Poincar\'e--Lefschetz duality identifies
$H^2(W,\partial W)\to H^2(W)$ with the class of that central
divisor.  It is zero because the divisor is the zero set of the
global parameter function.  The next relative group is
$H^3(W,\partial W)=H_5(W)=0$.  The exact sequence thus gives
\[
 H^2(W;\mathbb Z)\xrightarrow{\ \simeq\ }
 H^2(\partial W;\mathbb Z).
\]
The class $c_1(W)$ is primitive: its pullback $\pi_R^*F$ pairs
to one with the zero-section curve in either conductor copy of
$S$.  Its restriction to the boundary is therefore not divisible
by two.  For a complex tangent bundle $w_2=c_1\bmod2$, and the
stable tangent restriction to the boundary has the same $w_2$.
Consequently $w_2(\partial W)\ne0$, proving that this is not the
spin mapping torus required in \cref{maps:src:B.6.15}.

\item Since the absolute class $c_1^2$ vanishes, its product with
every relative class vanishes. In particular the mixed relative
products obtained by pairing a lift with this absolute square
are zero.

\end{enumerate}
\end{proof}

\begin{proposition}[The untwisted intersection form]\hypertarget{tag-031E}{}\label{push:src:C.2.2}
\StatementRecord{push:src:C.2.2}{proved}{031E}{the definitions and constructions stated in the proof}

Let $W_A$ be a sufficiently small compact tubular representative of the
smooth total space $\mathcal X^+$ of \SeriesRef{push:src:A.2.2} over a closed $u$-disc.
Its boundary is the mapping torus of Engel's \emph{untwisted} family
$X(u)$, whose nonzero second Stiefel--Whitney class is computed in
\cref{maps:src:B.6.11}.
Write $\mathcal L=H^2(S;\Z)$, $F=c_1\mathcal O_S(S_\infty)$,
$m=c_1(L)$, and $v=6P-O-3F$ in the conventions of \SeriesRef{push:src:A.4.1}.
Let $H$ be the infinity-section class on $R$ and $A$ the exceptional
Cartier divisor pulled back to $R^+$. Then
\[
 H_4(W_A;\Z)=
 \frac{\mathcal L\oplus\Z H\oplus\Z A}{\Z(m-A)}.
\]
For $\alpha=(a,h,b)\in H^2(R^+;\Z)$ set
\[
 d(\alpha)=(I-T^*)a+h(m-F)+bF.
\]
The middle intersection form of $W_A$ is
\[
 B(\alpha,\beta)=-d(\alpha)\cdot d(\beta).
\]
Its rank is two, its signature is $+2$, and its two nonzero Smith
factors are $1,11$. On the image modulo its radical it is represented,
in the ordered basis $(v,m)$, by
\[
 \begin{pmatrix}6&1\\1&2\end{pmatrix}.
\]
\end{proposition}

\begin{proof}
\begin{enumerate}
\item The local semistable charts $xy=u$ give a tubular representative which
retracts to $Q^+$; its boundary is the nearby-fibre mapping torus. One
may equivalently choose a regular neighbourhood of $Q^+$ in the smooth
total space and round its boundary. The fibrewise plumbing identifies
that boundary with the inverse image of a small positive $u$-circle.
The normalization mapping cylinder and $H_3(S)=0$ identify its fourth
homology with the cokernel of
$H_4(S)\to H_4(R^+)$. In the divisor coordinates of \SeriesRef{push:src:A.4.2} the two
sections are $D'_0=H+m-A$ and $D_\infty=H$. Their difference is
$m-A$, proving the group presentation.

\item The normalization is an immersed complex hypersurface in $W_A$.
Its normal line has class $-D'_0-D_\infty$, because the whole central
divisor is the divisor of the base coordinate $u$. Put
$r_0\alpha=a+bF$ and $r_\infty\alpha=a-hm$; these are the
restrictions to the two sections. The branch calculation of \eqref{maps:eq:B.P3} applies to these
restriction maps. It gives the integral form
\[
 -\bigl(r_0\alpha-T^*r_\infty\alpha\bigr)
       \cdot\bigl(r_0\beta-T^*r_\infty\beta\bigr).
\]
The isometry property of $T$ and $T^*m=m-F$ give
the stated expression for $d$. Also $d(m-A)=0$, so it descends.

\item The translation formula in \SeriesRef{push:src:A.4.1} shows that the image of $d$ is
$\langle F,v,m\rangle$. The surjectivity of the three intersection
coordinates proved there shows equality integrally. Its radical is
$\Z F$, since $F^2=Fv=Fm=0$ and
$v^2=-6$, $m^2=-2$, $vm=-1$. The remaining form is the displayed
positive matrix, of determinant eleven and with an entry equal to
one. Integral row and column reduction gives Smith factors $1,11$.

\end{enumerate}
\end{proof}

\begin{proposition}[A relative Pontryagin number for $W_A$]\hypertarget{tag-031F}{}\label{push:src:C.2.3}
\StatementRecord{push:src:C.2.3}{proved}{031F}{\SeriesRef{push:src:C.2.2}; \citet[Theorem~4.3, pp.~564--565]{AtiyahSinger1968IIIE}}

In the coordinates of \cref{push:src:C.2.2}, $p=p_1(TW_A)$ evaluates as
\[
 p(a,h,b)=-4(aF)-28h.
\]
It vanishes on the radical of the middle form and therefore has a
rational relative lift. The square of any such lift is
\[
 \bar p^{\,2}=\frac{4512}{11}.
\]
The canonical determinant class restricts nontrivially to
$\partial W_A$: it pairs to one with the integral boundary
two-cycle constructed in the proof. This obstructs the boundary
determinant trivialization required in \cref{push:src:C.3.25}.
\end{proposition}

\begin{proof}
\begin{enumerate}
\item Let $\nu:R^+\to R$ be the modification, $C$ its nodal elliptic-fibre
centre, and $c=c_1(R)=F+2H+m$. The centre is a regular embedding of
codimension two, also at its node: its ideal there is $(X,zv)$.
Its normal bundle has degree zero, and $c\cdot C=0$. The blow-up
and small resolution give
\[
 c_1(R^+)=\nu^*c-A,\qquad
 A\,\nu^*D\,\nu^*E=0,\quad
 A^2\nu^*D=-C\cdot D,\quad A^3=0.
\]
These are the regular-embedding blow-up identities. The subsequent
small resolution is crepant, and $A$ is the pullback of a Cartier
divisor, so they remain valid on $R^+$. The normal line to the
immersed normalization has class
$\nu^*N_0+A$, where $N_0=-(2H+m)$.

\item Analytic Hirzebruch--Riemann--Roch on the compact complex
threefold $R^+$ gives the second Chern pairings; see \citet[Theorem~4.3, pp.~564--565]{AtiyahSinger1968IIIE}.
The modification has $R(\nu)_*\mathcal O_{R^+}=\mathcal O_R$.
For the blow-up this follows locally from its hypersurface description
in the projective line bundle and the vanishing of the direct images
of $\mathcal O_{\mathbb P^1}(-1)$; for the small resolution it follows
from the formal neighbourhood of its $(-1,-1)$ rational curve.
Thus $\chi(\nu^*D)=\chi(D)$ for every line bundle $D$ on $R$.
The linear coefficient in the Riemann--Roch polynomial for $kD$
and the preceding intersection identities give
\[
 c_2(R^+)\nu^*D=c_2(R)D+C\cdot D.
\]
Moreover $\chi(\mathcal O(A))=\chi(\mathcal O)=1$: on the
exceptional projective line bundle over $C$, the restriction is its
relative $\mathcal O(-1)$, which has zero derived direct image.
Pulling through the small resolution does not change this Euler
characteristic. Applying Riemann--Roch to $A$ yields $c_2(R^+)A=0$,
because $A^3$, $c_1(R^+)A^2$, and $c_1(R^+)^2A$ all vanish.

\item The real tangent bundle of $W_A$ restricted to the normalization is
the sum of its real tangent bundle and this normal line. Therefore
\[
 \nu^*p_1(R)+\nu^*N_0^2-4[C]
\]
has the same pairings on pulled-back divisors as $p_1(TW_A)$, and
the pairing with $A$ is zero. Here $[C]$ denotes its degree-four
cohomology class on $R$. Since $H^2=-mH$, we have
$(2H+m)^2=m^2=-2[\mathrm{pt}]$. The surface $S$ has
$p_1(S)=-24[\mathrm{pt}]$. The ruled-bundle tangent sequence thus
gives
\[
 p_1(R)+N_0^2=p_1(S)+2(2H+m)^2=-28[\mathrm{pt}],
\]
and $C\cdot(a+hH)=aF$. This proves the covector formula.

\item Modulo $\Z F$ the coordinate of $d(a,h,b)$ along $v$ is $aF$
and the coordinate along $m$ is $h$. Thus the covector on the
nondegenerate quotient is $(-4,-28)$. It annihilates the radical,
which is precisely the condition for a rational relative lift.
Its square is
\[
 (-4,-28)\frac1{11}
 \begin{pmatrix}2&-1\\-1&6\end{pmatrix}
 \binom{-4}{-28}=\frac{4512}{11}.
\]
Different relative lifts differ by a class pairing trivially with
absolute classes, so this value does not depend on the choice.

\item Finally the canonical first Chern class on the nearby untwisted
fibre is $f^*c_1\mathcal O_B(1)$. It is nonzero: the surjectivity of
$a\mapsto(aF,av,am)$ in \SeriesRef{push:src:A.4.1} supplies an integral two-cycle with
evaluation one, and the Mayer--Vietoris relations in \SeriesRef{push:src:A.4.2} do not
alter that evaluation. A boundary trivialization would make
this first Chern evaluation zero, contradicting its value one.
Thus the determinant trivialization in \cref{push:src:C.3.25}
is obstructed for $W_A$. The two computed pairings give the
arithmetic combination
$(\bar p^{\,2}-4\sigma(W_A))/896=79/176$.

\end{enumerate}
\end{proof}

\subsection{Cyclic norms and torsor conductor data}

\begin{proposition}[A generic cyclic-norm obstruction]\hypertarget{tag-02JG}{}\label{maps:src:B.6.12}
\StatementRecord{maps:src:B.6.12}{proved}{02JG}{\SeriesRef{maps:src:B.6.10}, \SeriesRef{maps:src:B.6.13}, \SeriesRef{maps:src:B.6.14}; \cite[Theorem (1.1)]{mapsGriffiths68II}; \cite[Lemmas 8.1--8.3 and Theorem 8.9]{Shioda1990}; \cite[Theorems 8.6--8.7]{Shioda1990}}

Use the sectioned elliptic surface $S_p\to C_p$ and deck action
$\eta$ of \cref{maps:src:B.6.10}. Outside a countable subset of
$\mathbb P^1\setminus\{0,1,\infty\}$, its Mordell--Weil group
$L_p$ satisfies
\begin{equation}
 L_p^\eta=\mathbb ZP,\qquad
 (1+\eta+\cdots+\eta^{11})L_p=12\mathbb ZP.
 \hypertarget{tag-01VY}{}\label{maps:eq:B.6.19}
\end{equation}
In particular $6P$ represents a nonzero class of order two
in the invariant group modulo the cyclic norm image.
There is no elliptic-surface automorphism covering $\eta$
whose twelfth power is translation by $6P$ or by $-6P$.
This is the cyclic-norm obstruction on the stated sectioned Jacobian pullback.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item We first determine the two Hodge summands relevant to the norm.
Let $\Phi_d$ denote the $d$th cyclotomic polynomial. In the
notation of \cref{maps:src:B.6.10}, the rational $\Phi_2$ summand of $H^2$ has
rank three and signature $(2,1)$; the rational $\Phi_4$ summand
has rank four and signature $(2,2)$. On either of the complex
$\eta$-eigenspaces of order four the Hermitian form has
signature $(1,1)$. We will prove that each associated
one-dimensional period map is nonconstant.

\item Here is an exact calculation of their monodromy as $p$ moves.
The homological matrices of the original elliptic surface are
\[
 R_1=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\qquad
 R_2=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 R_0=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 R_1R_2R_0=I.
\]
For the character $k=3$ of the twelve-fold cover, use the
cohomological local system with four matrices
\begin{equation}
 (G_1,G_2,G_3,G_4)
       =(R_1^{-t},\,iR_2^{-t},\,R_0^{-t},\,-iI).
 \hypertarget{tag-01W0}{}\label{maps:eq:B.6.20}
\end{equation}
For $k=6$ replace the character factors $(i,-i)$ by $(-1,-1)$,
giving
$(R_1^{-t},-R_2^{-t},R_0^{-t},-I)$.
Changing the deck-character convention conjugates the
order-four computation and does not change its conclusion.

\item These systems compute the nontrivial-character pieces of
$H^2(S_p)$ by parabolic cohomology. To check this identification,
push the elliptic fibration through the finite map $C_p\to\mathbb
P^1$. The $R^0$ and $R^2$ terms are the permutation system of
the cover; their global contributions have trivial character.
For $R^1$, good reduction at the ramification points identifies
the stalk with the invariant subspace of the displayed local
matrix. At an $I_1$ point the nodal specialization gives the
same invariant subspace. Thus its character summand is exactly
the middle extension $j_*G$, and its $H^1$ is the stated
parabolic group. The possible Leray differentials have trivial
character targets or sources, so none changes these summands.

\item Explicitly, a parabolic cocycle is a tuple
$z_j\in\operatorname{im}(G_j-I)$ satisfying
\[
 z_1+G_1z_2+G_1G_2z_3+G_1G_2G_3z_4=0,
\]
modulo the tuples $((G_j-I)v)_j$.
The four local image ranks are $(2,1,1,2)$ for $k=3$ and
$(2,2,1,2)$ for $k=6$. In each case the relation has rank two
and the coboundary space has rank two. The quotient dimensions
are therefore two and three. Representatives for bases are
the columns of the following matrices, grouped in two-row
blocks for $j=1,2,3,4$:
\[
 P_3=\begin{pmatrix}
 -1-i&i\\-1&0\\-1&0\\i&0\\0&-1\\0&0\\0&0\\0&0
 \end{pmatrix},\qquad
 P_6=\begin{pmatrix}
 0&2&-1\\-1&1&0\\-1&1&0\\-1&-1&0\\
 0&0&-1\\0&0&0\\0&0&0\\0&0&0
 \end{pmatrix}.
\]
They satisfy the image and relation conditions, and are
independent modulo the displayed coboundaries.

\item Let the Artin generator $\sigma_j$ send
$a_j\mapsto a_ja_{j+1}a_j^{-1}$ and
$a_{j+1}\mapsto a_j$. Moving the fourth puncture around the
first two gives the pure braids
\[
 \sigma_3\sigma_2\sigma_1^2\sigma_2^{-1}\sigma_3^{-1},
 \qquad \sigma_3\sigma_2^2\sigma_3^{-1}.
\]
The fourth matrix is scalar, so these braids preserve the
local representation. Evaluate them on the above cocycles
using $z(ab)=z(a)+G(a)z(b)$ and
$z(a^{-1})=-G(a)^{-1}z(a)$, then reduce by coboundaries.
For $k=3$ the resulting two matrices are
\[
 T_1=\begin{pmatrix}-1+i&1\\i&1\end{pmatrix},\qquad
 T_2=\begin{pmatrix}2i&1-2i\\i&1-i\end{pmatrix};
\]
their commutator has characteristic polynomial
$x^2-5x+1$. For $k=6$ they are
\[
 T_1=\begin{pmatrix}1&-2&1\\1&0&0\\1&-1&1\end{pmatrix},
 \qquad
 T_2=\begin{pmatrix}-1&-2&2\\1&0&-1\\-1&-1&2\end{pmatrix},
\]
whose commutator has polynomial $(x-1)(x^2-7x+1)$.
Both have an eigenvalue of absolute value greater than one.
Their commutators therefore have noncompact powers.
A possible scalar deck factor in identifying a moving-root
basepoint cancels in the commutator.

\item The minimal elliptic pullbacks form a smooth projective family
as $p$ varies away from $0,1,\infty$: the two good-reduction
coordinate changes in \cref{maps:src:B.6.10} work relatively, and the twelve
nodal fibres remain disjoint. Their period maps are holomorphic
by \cite[Theorem~(1.1), p.~809]{mapsGriffiths68II}.
If the period in the order-four summand were constant,
monodromy would preserve its positive line and its negative
orthogonal line, hence lie in a compact unitary subgroup.
If the order-two period were constant, monodromy would
preserve the positive two-plane and negative line, again a
compact subgroup. The computed hyperbolic commutators exclude
both possibilities. Each period domain has complex dimension
one. For any fixed nonzero rational vector, being of type
$(1,1)$ is a proper period hyperplane condition, so its
preimage in this nonconstant one-dimensional family is
discrete. On the universal cover take the countable union
over rational vectors and a countable set of marking charts.
Its projection to the parameter curve is countable.
Outside that set, neither rational $\Phi_2$ nor rational
$\Phi_4$ contains a nonzero $(1,1)$ class.

\item Now let $p$ be outside this countable set.
The Mordell--Weil lattice embeds equivariantly into rational
$(1,1)$ cohomology by the orthogonal projection away from the
fibre and zero-section classes; see
\cite[Lemmas~8.1--8.3, pp.~226--227; Theorem~8.9, p.~230]{Shioda1990}.
All fibres are irreducible, so its height lattice is integral,
even and torsion-free, with every nonzero vector having norm
at least two, by \cite[Theorems~8.6--8.7, pp.~228--230]{Shioda1990}.
Since $P$ has norm two, it is primitive. The invariant
second cohomology has rank three by \cref{maps:src:B.6.10}; the fibre and
zero section account for two dimensions and $P$ for the
third. Hence $L_p^\eta=\mathbb ZP$.

\item The only eigenvalues of an operator of order twelve whose
fourth power is one have orders $1,2,4$. The last two are
absent from $L_p\otimes\mathbb Q$, by the period argument.
Consequently $L_p^{\eta^4}=\mathbb ZP$ as well. For any
$Q\in L_p$, write
\[
 (1+\eta^4+\eta^8)Q=mP.
\]
Pairing with $P$ gives $3\langle P,Q\rangle=2m$.
The integral height pairing forces $m=3r$ for an integer
$r$. Applying $1+\eta+\eta^2+\eta^3$ now gives
$NQ=12rP$. Conversely $N(P)=12P$, proving \eqref{maps:eq:B.6.19}.
In particular $6P$ is not a norm but twice it is.

\item Finally any elliptic-surface automorphism covering the base
deck generator is $t_Q\eta$ or $t_Q[-1]\eta$: its value on
the zero section gives $Q$, and the remaining automorphism
fixes zero and is $\pm1$ because the elliptic $j$-function
is nonconstant. The twelfth power in the first case is
$t_{NQ}$, which cannot be $t_{\pm6P}$. In the second case
the alternating norm has image in the $\eta=-1$ eigenspace
of $L_p\otimes\mathbb Q$, which is zero. Torsion-freeness
makes that norm zero integrally. This proves the assertion
about the sectioned conductor step. 

\end{enumerate}
\end{proof}

\begin{proposition}[Torsor and conductor-line data exist]\hypertarget{tag-02JH}{}\label{maps:src:B.6.13}
\StatementRecord{maps:src:B.6.13}{proved}{02JH}{\SeriesRef{maps:src:B.6.12}, \SeriesRef{maps:src:B.6.14}, \SeriesRef{maps:eq:B.6.23}, \SeriesRef{maps:src:B.6.10}; \cite[Theorem 8.6 and Proposition 8.12]{Shioda1990}}

For every $p\notin\{0,1,\infty\}$ there is a compact smooth
holomorphic genus-one fibration $\pi:T_p\to C_p$, locally
isomorphic over $C_p$ to $S_p$, and an automorphism $F$ covering
$\eta$, with
\begin{equation}
 F^{12}=t_{6P}.
 \hypertarget{tag-01W1}{}\label{maps:eq:B.6.21}
\end{equation}
Its torsor class can be chosen to be annihilated by four.
For $p$ outside the countable exceptional set in \cref{maps:src:B.6.12} it
has no global section. There is also a holomorphic line bundle
$M$ of relative Picard class $P$ such that, for the unique
point $c_p\in C_p$ over $p$,
\begin{equation}
 M\otimes F^*M^{-1}\simeq\pi^*\mathcal O_{C_p}(c_p).
 \hypertarget{tag-01W2}{}\label{maps:eq:B.6.22}
\end{equation}
Thus a linearization with a simple zero at that fibre exists.

\end{proposition}

\begin{proof}
\begin{enumerate}
\item Let $G=\langle\eta\rangle\simeq\mathbb Z/12$, and let
$\mathcal E$ be the abelian sheaf of holomorphic sections of
the identity Neron group of $S_p\to C_p$ in the analytic
topology. Since all singular fibres are $I_1$, this is the
smooth locus of the elliptic fibration. The analytic
exponential sequence is
\begin{equation}
 0\longrightarrow\mathcal A\longrightarrow\mathcal V
   \longrightarrow\mathcal E\longrightarrow0,
 \hypertarget{tag-01W3}{}\label{maps:eq:B.6.23}
\end{equation}
where $\mathcal V$ is the coherent Lie line and
$\mathcal A=j_*\Lambda$ is the constructible period lattice.
This assertion also holds at an $I_1$ fibre. In the Tate chart
the exponential is $z\mapsto e^{2\pi iz}$; at the central
$\mathbb C^*$ fibre its kernel is the invariant rank-one
lattice. A local nonvanishing section has a holomorphic
logarithm near each value, proving local surjectivity.

\item We first compute the obstruction group on the quotient
orbifold $\mathcal B=[C_p/G]$, whose coarse curve is
$B=\mathbb P^1$. Write $q:\mathcal B\to B$.
The higher direct images $R^jq_*\mathcal E$, $j>0$, are
skyscraper sheaves at the three branch values and are the
cohomology of the corresponding stabilizers on section germs.
At such a point, choose a small invariant root disc. The
formal subgroup at zero is uniquely divisible and its
logarithm is a complex vector space, so its higher finite
group cohomology vanishes by averaging. Only the action on
the central elliptic curve contributes.

\item Here are the local calculations, with sections.
Engel's generator can be taken as
$P=(0,\sqrt{2}\,t^2(t-1))$. At zero the root chart
$t=z^3,x=z^4X,y=z^6Y$ has limiting curve
$Y^2=X^3+2$, section $(0,-\sqrt2)$, and stabilizer action
$(X,Y)\mapsto(\zeta_3^2X,Y)$. Its fixed group consists of
$O,(0,\sqrt2),(0,-\sqrt2)$ and has order three.
At one, use $t=1+z^4,x=z^2X,y=z^3Y$. The limit is
$Y^2=X^3-3X$, with section $(0,0)$ and action
$(X,Y)\mapsto(-X,iY)$. Its fixed group is
$\{O,(0,0)\}$ of order two. The norms on either of these
nontrivial complex-multiplication elliptic curves are zero;
hence their cyclic $H^2$ groups are respectively
$\mathbb Z/3$ and $\mathbb Z/2$, generated by the
specialization of $P$. At $c_p$, the stabilizer has order
twelve but acts trivially on the elliptic fibre, and
multiplication by twelve is onto, so its $H^2$ is zero.
The nodal fibres are unramified and have trivial stabilizers.

\item The restrictions of $6P$ vanish in all these local groups.
For an explicit order-three witness use $2P$.
At the order-four point $6P$ specializes to zero; the unique
local inverse of multiplication by four in the formal group
is invariant, so its norm is $6P$. At $c_p$ choose a local
holomorphic half of $P$ on the ordinary downstairs disc;
its pullback has norm $6P$. 

\item There is no additional degree-two obstruction on the coarse
curve. Take
invariants in \eqref{maps:eq:B.6.23}. The Lie invariants are coherent and
higher finite-group cohomology of them is zero. The resulting
sequence is
\[
 0\longrightarrow q_*\mathcal A\longrightarrow q_*\mathcal V
  \longrightarrow q_*\mathcal E
  \longrightarrow R^1q_*\mathcal A\longrightarrow0.
\]
The last sheaf is a finite skyscraper sheaf, and the first is
constructible on a real two-dimensional curve. Splitting this
sequence at its middle image, coherent acyclicity in degrees
at least two and $H^j(B,q_*\mathcal A)=0$ for $j>2$ give
\[
 H^2(B,q_*\mathcal E)=H^3(B,q_*\mathcal E)=0.
\]
Skyscraper sheaves have no higher cohomology. The coarse-map
spectral sequence therefore identifies restriction to the
stabilizers with an isomorphism
\begin{equation}
 H^2(\mathcal B,\mathcal E)\simeq
       \mathbb Z/3\oplus\mathbb Z/2.
 \hypertarget{tag-01W4}{}\label{maps:eq:B.6.24}
\end{equation}
In particular the inflation of the cyclic class $[6P]$
vanishes in this group.

\item The group--\v{C}ech double complex for $G$ acting on
$\mathcal E$ gives the five-term exact sequence, whose
relevant part is
\begin{equation}
 H^1(C_p,\mathcal E)^G\longrightarrow
 H^2(G,H^0(C_p,\mathcal E))\longrightarrow
 H^2(\mathcal B,\mathcal E).
 \hypertarget{tag-01W5}{}\label{maps:eq:B.6.25}
\end{equation}
Here $H^0(C_p,\mathcal E)=L_p$, and cyclic group cohomology
identifies the middle group with $L_p^\eta/NL_p$.
Thus $[6P]$ is the transgression of an invariant analytic
torsor class $\alpha$. In \v{C}ech terms, invariance supplies
an isomorphism $F$ of the torsor covering $\eta$; its
twelfth power is translation by an invariant section $R$,
and the transgression is $[R]$ modulo norms. Its sign is
immaterial here because $[6P]$ has order at most two.
Replacing $F$ by $t_QF$ adds $NQ$ to $R$ and therefore
arranges \eqref{maps:eq:B.6.21} exactly.

\item We justify the finite-order choice of $\alpha$.
The elliptic monodromy on $C_p$ minus its twelve nodal
points contains both $R_1$ and $R_2$: in the four-punctured
downstairs group, multiply either old loop by a power of
the new-point loop to kill its covering character. The
latter has identity elliptic monodromy and covering
character generating $\mathbb Z/12$. Filling the ramified
points kills only loops with identity elliptic monodromy.
The columns $(1,-2)^t$ of $R_1-I$ and $(-1,1)^t$ of
$R_2-I$ form a unimodular pair. Thus the global elliptic
lattice coinvariant group is zero. The exact sequence
$j_!\Lambda\to j_*\Lambda$ has skyscraper cokernel,
so compact-support duality on the punctured curve gives
\[
 H^2(C_p,\mathcal A)=H^2_c(C_p^\circ,\Lambda)=0.
\]
Consequently $H^1(C_p,\mathcal V)\to H^1(C_p,\mathcal E)$
is onto. By relative Serre duality and \cref{maps:src:B.6.10} the characters
of $H^1(C_p,\mathcal V)$ are $6,3,2$ modulo twelve.
There is no invariant vector, so the group norm on this
space, and hence on $H^1(C_p,\mathcal E)$, is zero.
Every invariant class is therefore annihilated by twelve.
Replace $\alpha$ by $9\alpha$: its transgression is still
$[6P]$, while $4(9\alpha)=0$.

\item Represent this class by holomorphic section-valued \v{C}ech
translations. Gluing the corresponding copies of $S_p$
gives a compact smooth genus-one surface locally isomorphic
to $S_p$, with no multiple fibres. Such translations extend
over $I_1$ because they act by multiplication on the nodal
curve's normalization. Invariance and the preceding norm
adjustment give the required holomorphic $F$. If this torsor
had a section at a generic $p$, it would be the sectioned
model excluded by \cref{maps:src:B.6.12}, proving its nontriviality.

\item It remains to construct and normalize $M$. On a local
trivialization of the torsor use the line bundle
$\mathcal O(P-O)$. On overlaps these lines have the same
relative degree-zero Picard class; their difference is a
line from the base. The scalar obstruction on triple
overlaps lies in $H^2(C_p,\mathcal O^*)=0$, by the ordinary
exponential sequence and the real dimension of the curve.
Thus they glue to a line bundle $M$ of relative class $P$.
Since $F$ fixes this relative class, there is a line $J$ on
$C_p$ with
\[
 M\otimes F^*M^{-1}=\pi^*J,\qquad
 \bigotimes_{i=0}^{11}\eta^{i*}J
       \simeq M\otimes t_{6P}^*M^{-1}
       \quad\hbox{after pullback to }T_p.
\]
We verify the degree on the right for this torsor, rather
than assuming the sectioned height formula applies to it.
A torsor annihilated by four has a finite splitting cover:
lift its class through the local multiplication-by-four
sequence and trivialize the resulting finite torsion torsor
on the ordinary curve. At an $I_1$ point the added division
branches have Tate coordinates equal to a unit times
$q^{j/4}$; they extend after finite base change and minimal
resolution. Thus compactification gives a finite curve
$D\to C_p$, of degree $d$, on whose regular pullback model
the torsor has a section.

\item On that model, the pulled-back $M$ has degree zero on every
fibre component and differs from $\mathcal O(P_D-O_D)$ by
a base line. All pulled-back sections $P_D,6P_D$ are narrow:
the original $I_1$ sections lie in its smooth group, and
their pullbacks meet the identity components of the
resolved $I_n$ fibres. Restriction to $O_D$ therefore gives
the degree
\[
 \chi+(P_D\cdot O_D)+(6P_D\cdot O_D)-(P_D\cdot6P_D)
       =\langle P_D,6P_D\rangle=12d.
\]
The first equality is the narrow height formula and the
second is base-change functoriality
\cite[Theorem~8.6, equation~(8.11), p.~228; Proposition~8.12, equation~(8.25), p.~231]{Shioda1990}.
Dividing by $d$ shows that the line on the right has degree
twelve. Hence $\deg J=1$.

\item Finally the deck characters on $H^1(C_p;\mathbb C)$ are
$1,2,5,7,10,11$, each once. They follow either from the
base fixed-point traces in \cref{maps:src:B.6.10} or from the three
holomorphic forms of characters $7,10,11$.
The characteristic polynomial is $\Phi_6\Phi_{12}$, so
\[
 \det(1-\eta^*\mid H^1(C_p;\mathbb Z))
      =\Phi_6(1)\Phi_{12}(1)=1.
\]
Thus $1-\eta^*$ is an automorphism of $\operatorname{Pic}^0(C_p)$.
There is a unique degree-zero line $D_0$ with
\[
 D_0\otimes\eta^*D_0^{-1}
       =\mathcal O(c_p)\otimes J^{-1}.
\]
Replace $M$ by $M\otimes\pi^*D_0$ to obtain \eqref{maps:eq:B.6.22}.
The canonical section of $\mathcal O(c_p)$ supplies the
claimed simple zero. 

\end{enumerate}
\end{proof}

\begin{proposition}[The boundary class of a one-component torsor plumbing]\hypertarget{tag-02JI}{}\label{maps:src:B.6.14}
\StatementRecord{maps:src:B.6.14}{proved}{02JI}{\SeriesRef{maps:src:B.6.10}, \SeriesRef{maps:src:B.6.11}, \SeriesRef{maps:eq:B.T1}}

Let $W\to\Delta_r$ be a proper semistable family with smooth
complex four-dimensional total space, restricted to a small closed
disc.  Suppose that its reduced central fibre is irreducible and
that its normalization is a projective-line bundle, or the stated
conductor blow-up of such a bundle, over a genus-one torsor
$T\to C_p$ with Jacobian $S_p$ from \cref{maps:src:B.6.10}.  Suppose the map to
$B=\mathbb P^1$ extends over $W$ and restricts on that normalization
to the composite through $T\to C_p\to B$.
Then $H^2(\partial W;\mathbb Q)\ne0$.
Consequently this model does not fill the mapping torus of any
finite iterate of either the sphere monodromy or its
$S^3\times S^3$ smoothing monodromy.

The plumbing with conductor line
$\mathcal O_{C_p}(c_p)$ and its simple zero at $c_p$ produces
a rank-one fibre of multiplicity twelve at $p$.  A free quotient
of this chart retains that multiplicity.  

\end{proposition}

\begin{proof}
\begin{enumerate}
\item The small semistable total neighbourhood retracts to its central
fibre, as in \cref{maps:src:B.6.11}.  Because that fibre is reduced and irreducible,
its top homology is $\mathbb Z$, generated by its fundamental class;
the normal-crossing locus has real codimension two and introduces
no further top-dimensional class.  Therefore $H_6(W;\mathbb Q)$
is generated by this central divisor.
Poincar\'e--Lefschetz duality identifies the map
\[
 H^2(W,\partial W;\mathbb Q)\longrightarrow H^2(W;\mathbb Q)
\]
with its divisor class.  That class is zero: the central divisor
is the reduced zero divisor of the global parameter $r$.
The exact sequence of the pair hence makes
$H^2(W;\mathbb Q)\to H^2(\partial W;\mathbb Q)$ injective.

\item We show that the extended base class is nonzero on $W$.
The elliptic degree-one local system on $C_p$ has no global
invariants.  Indeed the cover is unramified above the original
$I_1$ point and is a normal cyclic cover.  Its monodromy group
therefore contains the original nodal transvection and all its
conjugates, in particular its conjugate by the order-three
elliptic generator.  The fixed line of the transvection is real
and one-dimensional.  An order-three elliptic generator has no
real invariant line, since its characteristic polynomial is
$T^2+T+1$.  The two fixed lines are distinct, proving the claim.

\item A genus-one torsor has the same rational degree-one local system
as its Jacobian: local translation changes act trivially on
cohomology.  The local smooth and nodal charts identify its first
direct image with the invariant extension of this system.
In the Leray spectral sequence of $T\to C_p$, the only possible
differential killing $H^2(C_p;\mathbb Q)$ consequently has zero
source $H^0(C_p,R^1)=0$.  It follows that
\[
 H^2(C_p;\mathbb Q)\longrightarrow H^2(T;\mathbb Q)
 \quad\hbox{is injective}.
\]
Pullback from $B$ to $C_p$ multiplies the degree by twelve and is
nonzero.  Pullback to a projective-line bundle is injective by
the bundle formula.  The conductor blow-up and its small
resolution preserve this injectivity: a degree-one proper
modification has a cohomological left inverse given by its
oriented pushforward, or here directly by the unchanged
conductor section.  Thus the class of $\mathcal O_B(1)$ pulls
back nontrivially to the normalization, and hence nontrivially
to $W$.  Its nonzero restriction to $\partial W$ proves the
first assertion.

\item For any diffeomorphism of $S^6$ or $S^3\times S^3$, the Wang
sequence gives zero second cohomology for its mapping torus,
since both the first and second cohomology of the fibre vanish.
This remains true for every finite iterate.  It contradicts
the nonzero boundary class proved above.

\item The local multiplicity also obstructs a base-preserving
identification with a primitive node.  At the unique point $c_p$ choose a coordinate $z$
with $t-p=z^{12}$.  The conductor section has a simple
zero in $z$, so after multiplying coordinates by units its node
chart is
\[
 xy=rz.
\]
For $r\ne0$ this is smooth and the base map is
\begin{equation}
 t-p=(xy/r)^{12}.
 \hypertarget{tag-01XD}{}\label{maps:eq:B.T1}
\end{equation}
The divisor over $p$ is therefore twelve times each reduced local
branch.  An \'etale quotient preserves the order of vanishing at
a generic divisor point, so a free component-permuting quotient
does not turn \eqref{maps:eq:B.T1} into a primitive node.
The rank-one chart in \SeriesRef{maps:src:D.3.2} has base
function a unit times $xy$, of order one on each branch.
The displayed orders of vanishing therefore obstruct an
identification preserving the base map. A modification supported
over the central parameter fibre is an isomorphism near the
parameter boundary and preserves its nonzero second cohomology.

\end{enumerate}
\end{proof}

\subsection{The analytic filling obstruction}

\begin{remark}[Analytic filling obstruction and special surfaces]\hypertarget{tag-01R8}{}\label{fam:src:E.2.3}
\StatementRecord{fam:src:E.2.3}{proved}{01R8}{\SeriesRef{push:src:B.4.33}, \SeriesRef{fam:src:E.2.1}, \SeriesRef{fam:section:E.1}, \SeriesRef{fam:src:E.2.2}, \SeriesRef{push:src:C.3.24}, \SeriesRef{push:src:C.3.27}, \SeriesRef{famIII:eq:E10}}
\hypertarget{tag-0329}{}\label{push:src:C.5.1}
\StatementRecord{push:src:C.5.1}{proved}{0329}{\SeriesRef{push:src:C.3.24}, \SeriesRef{push:src:C.3.25}, \SeriesRef{push:src:C.3.27}, \SeriesRef{push:src:C.4.1}, \SeriesRef{push:src:C.4.2}}
The punctured compact six-sphere family has no proper
Hausdorff complex-analytic filling after a finite parameter cover.
The reduced special-surface fillings after $w=s^6$ and their
homology are the two surface families of \SeriesRef{fam:src:E.2.1}.
Their inclusions do not extend to such a compact threefold filling.
The smooth return and its spin filling are those of
\cref{maps:src:B.6.24}.
\end{remark}
\begin{proof}
\begin{enumerate}
\item Apply \SeriesRef{push:src:B.4.33} to this punctured family
and to each parameter map \(w=r^N\), \(N>0\). Its obstruction
allows arbitrary central components, multiplicities and singularities.
It excludes a flat proper compact filling and every finite pullback.
Thus the proper complex-analytic extension of the punctured
family, including an extension obtained by resolving a central
fibre, is obstructed for every finite parameter cover.
\item The source and quotient maps of \SeriesRef{fam:src:E.2.1}
construct proper flat fillings of the two reduced special surfaces
after \(w=s^6\). Extending their inclusions to a compact
threefold filling would also require the order-three and order-four
normal characters on the two-parameter plumbing, with the prescribed
central multiplicities, and the periodic gluing at infinity recorded
in \SeriesRef{fam:section:E.1}. A proper total filling realizing those
extensions is excluded by the first step. The proved surface groups
remain attached to the two constructed surface families.
\item The smooth sphere class is computed in
\cref{maps:src:B.6.24} with the return of \cref{fam:src:E.2.2}.
Transport between basepoints conjugates the return by its fibre identification; this preserves its class in the abelian
group $\Theta_7$. The spin filling in that theorem is the explicit
product $D^7\times S^1$, with the displayed boundary map.
\end{enumerate}
\end{proof}

\section{The marked sources and finite caps}

\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{theorem}[Rank-one rational elliptic configurations]\hypertarget{tag-02RK}{}\label{night:P3F.1}
\StatementRecord{night:P3F.1}{proved}{02RK}{\cite[Main Theorem table, pp.~85--86]{OguisoShioda1991}; \cite[Section 3, pp.~202--205, Proposition 3.4, p.~204]{Miranda1990}}
For relatively minimal rational elliptic surfaces over \(\mathbb C\) with a chosen zero section, the torsion-free rank-one Mordell--Weil rows in the cited Oguiso--Shioda table are exactly eight. Their Kodaira refinements give exactly twenty-one realized configurations.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item The rank-one, torsion-free Mordell--Weil cases in the Oguiso--Shioda Main Theorem are precisely the following. Here \(P\) denotes a generator, \(h(P)=\langle P,P\rangle\), and \(I_1^r\) denotes \(r\) distinct nodal fibres. Every configuration in the last column occurs over the complex numbers with Mordell--Weil group isomorphic to \(\mathbb Z\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2100}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.1000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.5900}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Row
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Root lattice
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(h(P)\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Configurations
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
43 & \(E_7\) & \(1/2\) & \(III^*+I_1^3\); \(III^*+II+I_1\) \\
45 & \(A_7\) & \(1/8\) & \(I_8+I_1^4\); \(I_8+II+I_1^2\) \\
46 & \(D_7\) & \(1/4\) & \(I_3^*+I_1^3\); \(I_3^*+II+I_1\) \\
47 & \(A_6+A_1\) & \(1/14\) & \(I_7+I_2+I_1^3\); \(I_7+I_2+II+I_1\); \(I_7+III+I_1^2\) \\
49 & \(E_6+A_1\) & \(1/6\) & \(IV^*+I_2+I_1^2\); \(IV^*+I_2+II\); \(IV^*+III+I_1\) \\
50 & \(D_5+A_2\) & \(1/12\) & \(I_1^*+I_3+I_1^2\); \(I_1^*+I_3+II\); \(I_1^*+IV+I_1\) \\
55 & \(A_4+A_3\) & \(1/20\) & \(I_5+I_4+I_1^3\); \(I_5+I_4+II+I_1\) \\
56 & \(A_4+A_2+A_1\) & \(1/30\) & \(I_5+I_3+I_2+I_1^2\); \(I_5+I_3+I_2+II\); \(I_5+I_3+III+I_1\); \(I_5+IV+I_2+I_1\) \\
\end{longtable}

\item In the rank-one rows 43--61 of the Oguiso--Shioda Main Theorem table, selecting torsion order one gives exactly rows 43, 45, 46, 47, 49, 50, 55 and 56 \cite[pp.~85--86]{OguisoShioda1991}. These are the eight root lattices displayed above. The remaining argument determines and realizes their Kodaira refinements.

\item The refinement from root lattices to Kodaira fibres is determined as follows. The Kodaira/root correspondences are \(A_1=I_2\) or \(III\), \(A_2=I_3\) or \(IV\), \(A_n=I_{n+1}\) for \(n\geq3\), \(D_n=I^*_{n-4}\), \(E_6=IV^*\), and \(E_7=III^*\). Any further fibre is irreducible, hence \(I_1\) or \(II\). Their Euler numbers must sum to 12. Taking the Cartesian product of these choices and every nonnegative solution \(r+2s=12-\sum e(F_{\rm red})\) gives 24 candidates. This finite enumeration gives the complete list of candidates.

\item Write \(i_n,i_n^*,ii,iii,iv,iv^*,iii^*\) for the numbers of fibres of types \(I_n,I_n^*,II,III,IV,IV^*,III^*\), respectively. For a candidate let \(d=\deg j=\sum n(i_n+i_n^*)\), and use \(j/1728\), so that the elliptic values are \(0,1,\infty\). Put

\[
 a_0=ii+iv^*,\qquad b_0=iv,
 \qquad a_1=iii+iii^*.
\]

\item The minimal ramification profiles over 0 and 1 are respectively

\[
 1^{a_0}2^{b_0}3^{(d-a_0-2b_0)/3},\qquad
 1^{a_1}2^{(d-a_1)/2}.
\]

\item Over infinity they are the multiplicative fibre indices, including the indices of \(I_n^*\). For a realizable configuration, Riemann--Hurwitz bounds the sum of these minimal ramification contributions by \(2d-2\). Therefore the excess ramification

\[
 x=2d-2-\sum_{u\in\{0,1,\infty\}}\sum_{e\in\rho_u}(e-1)
\]

must be nonnegative. This is the ramification inequality of \cite[equation~(1.11), p.~195]{Miranda1990}: the displayed expression allows both additional ramification over the three specified values and ramification elsewhere. Precisely three of the 24 candidates have \(x=-1\):

\[
 I_8+II+II,\qquad I_7+III+II,\qquad I_5+IV+III.
\]

\item They cannot occur. The other 21 have \(x=0\) or 1. For each of them a finite permutation search constructs four permutations

\[
 \sigma_0\sigma_1\sigma_*\sigma_\infty=1
\]

on \(d\) letters. The first, second, and fourth have the three profiles above. The third is the identity for \(x=0\), a transposition for \(x=1\). The generated group is transitive, and \(\sum_\nu(d-\#\mathrm{cycles}(\sigma_\nu))=2d-2\). To obtain the tuples, fix a permutation with the required profile over zero, enumerate the involutions with the required profile over one and the stated identity or transposition at the fourth branch value, and set \(\sigma_\infty=(\sigma_0\sigma_1\sigma_*)^{-1}\). For each of the twenty-one profiles this search produces a tuple with the required infinity profile and a transitive orbit.

\item Take positively oriented meridians about \(0,1,z_*,\infty\) on the Riemann sphere, with their product relation in the displayed order. The permutations define a connected finite unramified cover of the complement. At a cycle of length \(e\), attach a disc by the chart \(z\mapsto z^e\). This gives a compact connected Riemann surface and a holomorphic branched map. The Euler equation gives genus zero, so the source is a Riemann sphere. This is a nonconstant \(j\)-map with the specified profiles.
Every candidate has root rank \(7\) and total genus drop \(4\),
using \cite[Table~(1.1), p.~193]{Miranda1990}.
Together with the Euler number \(12\), positive degree, the two
nonnegative divisible profile counts, and nonnegative excess, these
verify all the numerical criteria in \cite[equations~(1.3)--(1.11), pp.~193--195]{Miranda1990}.
\cite[Proposition~3.4, p.~204]{Miranda1990} constructs the corresponding elliptic surface by pullback of its displayed universal \(j=t\) surface, followed by the specified quadratic twists and minimalizations. Its Euler number is 12 and it has a section, and the proposition proves it is rational. This realizes each of the twenty-one configurations.

\item The root system \(A_7\) requires an extra check: rows 44 and 45 of \cite[pp.~85--86]{OguisoShioda1991} have the same root system but different torsion. Here are explicit torsion-free models for both configurations. Write

\[
 R=t^2+s,\qquad A=R^2+bt,\qquad
 B=R^3+\frac32btR+\frac38b^2,
 \qquad y^2=x^3-3Ax+2B.
\]

\item For \((s,b)=(1,1)\),

\[
 4(-3A)^3+27(2B)^2
 =\frac{27}{16}(48t^4+8t^3+96t^2+72t+57).
\]

\item The quartic is square-free and coprime to \(A,B\), so there are four \(I_1\) fibres. At infinity the minimal Weierstrass coefficients are units and the discriminant has order 8, giving \(I_8\). For \((s,b)=(3,48)\), the same discriminant expression is

\[
 186624(t+3)^2(3t^2-10t+51).
\]

\item Here \(A,B\) each have a simple zero at \(-3\); hence that fibre is \(II\). The quadratic factor is square-free, coprime to \(t+3\), and gives two \(I_1\)'s. Again the infinity fibre is \(I_8\).

\item Neither model has a 2-torsion point. After \(x=X+R\), its cubic is

\[
 X^3+3(t^2+s)X^2-3btX+\frac34b^2.
\]

\item A root in \(\mathbb C(t)\) would be a polynomial because the cubic is monic over the integrally closed ring \(\mathbb C[t]\). Its degree is at most two. For degree at most one, comparing the coefficient of \(t^4\) first eliminates the linear term, then the coefficient of \(t^2\) eliminates the constant term. The nonzero constant \(3b^2/4\) remains. For a quadratic root, its leading coefficient must be \(-3\); the next two coefficients force \(X=-3(t^2+s)\), which leaves \(9bt(t^2+s)+3b^2/4\ne0\). Thus no root exists. The two rank-one \(A_7\) cases of \cite[pp.~85--86]{OguisoShioda1991} have torsion 0 and \(\mathbb Z/2\); both displayed models therefore belong to row 45. The remaining seven root systems each have a unique torsion-free rank-one row, so no such ambiguity occurs.

\item This proves the exact count \(2+2+2+3+3+3+2+4=21\).

\end{enumerate}
\end{proof}

\begin{theorem}[Heights and intersections of primitive sections]\hypertarget{tag-02RV}{}\label{night:P3F.2}
\StatementRecord{night:P3F.2}{proved}{02RV}{\SeriesRef{night:P3F.1}, \SeriesRef{night:P3F.31}; \cite[Theorem 8.6 and equation (8.12), p.~228, table (8.16), p.~229, and Proposition 8.12, p.~231]{Shioda1990}}
For the sections of the rational elliptic surfaces in \cref{night:P3F.1}, use Shioda's height and local component corrections. The exact formula is
\[
 (P\mathbin{\cdot}O)=\frac{h(P)-2\chi(\mathcal O_S)+\sum_v\operatorname{contr}_v(P)}2.
\]
Every primitive Mordell--Weil generator in the eight torsion-free rank-one rows has \(P\mathbin{\cdot}O=0\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item We use the height formula and local contributions in \cite[Theorem~8.6, equation~(8.12), p.~228; table~(8.16), p.~229]{Shioda1990}. Heights multiply by the degree of a field extension by \cite[Proposition~8.12, equation~(8.25), p.~231]{Shioda1990}.

\item For a section \(R\ne O\) of a relatively minimal elliptic surface with section,

\[
 h(R)=2\chi(\mathcal O)+2(R\cdot O)
       -\sum_v\operatorname{contr}_v(R).
\]

\item Consequently the exact rearrangement is

\begin{equation}
 (R\cdot O)=\frac{h(R)-2\chi(\mathcal O)
                    +\sum_v\operatorname{contr}_v(R)}2.
 \label{iv:eq:P3F.2.1}
\end{equation}

\item The local contributions in Shioda\textquotesingle s convention are nonnegative.

\item For a primitive generator of each of the eight rational-surface cases, the local contributions and component orders are as follows. Either choice of a pair of components exchanged by inversion is allowed.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Root system
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Component data for \(P\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sum of contributions
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Orders
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(E_7\) & nonidentity component & \(3/2\) & 2 \\
\(A_7\) & component 3 or 5 of \(I_8\) & \(15/8\) & 8 \\
\(D_7\) & a spinor component & \(7/4\) & 4 \\
\(A_6+A_1\) & component 2 or 5 of \(I_7\), nonidentity \(A_1\) & \(10/7+1/2\) & 7,2 \\
\(E_6+A_1\) & nonidentity in both & \(4/3+1/2\) & 3,2 \\
\(D_5+A_2\) & spinor, nonidentity & \(5/4+2/3\) & 4,3 \\
\(A_4+A_3\) & component 2 or 3 of \(I_5\), component 1 or 3 of \(I_4\) & \(6/5+3/4\) & 5,4 \\
\(A_4+A_2+A_1\) & component 1 or 4 of \(I_5\), nonidentity \((A_2,A_1)\) & \(4/5+2/3+1/2\) & 5,3,2 \\
\end{longtable}

\item Here \(A_1\) and \(A_2\) have the same nonzero local contribution for either of their two Kodaira realizations. To obtain the table, use \(h(P)\) from \cref{night:P3F.1} and enumerate all multiplicity-one components in Shioda's local table. The sum of the largest permitted contributions is always smaller than \(4-h(P)\). Since \(P\cdot O\geq0\) is an integer, the height formula excludes \(P\cdot O\geq1\). It follows that \(P\cdot O=0\). The equation \(\sum\operatorname{contr}_v(P)=2-h(P)\) then gives exactly the component choices displayed. Thus for every one of the 21 configurations the primitive generator is disjoint from the zero section.

\item For the OS49 configuration \(IV^*+II+I_2\), place \(IV^*\) at \(0\) and \(I_2\) at infinity, and pull back by the degree-three map \(t=z^3\). The relatively minimal pullback has three \(II\) fibres and one \(I_6\), so \(\chi=1\). The \(IV^*\) fibre has good reduction on the cubic root chart. The generator has height \(3/6=1/2\). Its component 1 at \(I_2\) pulls back to component 3 at \(I_6\), contributing \(3\cdot3/6=3/2\). Equation~\eqref{iv:eq:P3F.2.1} gives \(P'\cdot O'=0\). This calculation concerns the compact elliptic pullback under \(t=z^3\). The regular-binding page and its boundary comparison are constructed in \SeriesRef{night:P3F.31}; its compact model has three \(II\) and three \(I_2\) fibres.

\end{enumerate}
\end{proof}

\begin{theorem}[Integral Torelli coordinates]\hypertarget{tag-02S6}{}\label{night:P3F.3}
\StatementRecord{night:P3F.3}{proved}{02S6}{\cite[Theorem 1.2 and Corollary 1.3, p.~3, Proposition 3.1, pp.~10--11, Lemma 4.4, p.~16, Lemma 4.8, p.~23, and Theorem 4.9, p.~24]{Jin2026}}
The exact Torelli presentation is $I(S^2\times S^3)=\Z a\oplus\Z b$, with $(k,\ell)(a)=(1,4)$ and $(k,\ell)(b)=(8,8)$.
\end{theorem}
\begin{proof}[Application of the cited Torelli classification]
\begin{enumerate}
\item Use Jin's oriented $S^2\times S^3$, its positive $H^2$ generator,
and its seam $(z,0)\sim(f(z),1)$. His mapping-torus map identifies
$f\mapsto(A(f),k(f))$ with an isomorphism to $\mathbb Z^2$ for
$g=1$ \cite[Proposition~3.1, pp.~10--11; Theorem~4.9, p.~24]{Jin2026}.
Here the source's preferred spin mapping torus and characteristic numbers are
\[
 M_f=M\times[0,1]/((z,0)\sim(f(z),1)),\qquad
 k=\langle x^3,[M_f]\rangle,\quad
 \ell=\langle p_1(TM_f)x,[M_f]\rangle,
\]
with $x$ restricting to the positive $S^2$ generator, and
$A=(4k-\ell)/24$. We use that classification as a cited result.
\item The source twists are
$a=t_{S_1,\alpha}$ and $b=t_{S_1\#S_1,\alpha}$, with the
local map $(x,y)\mapsto(\alpha(y)x,y)$ and preferred clutch
$\langle p_1(\xi_\alpha),[S^4]\rangle=4$.
Jin's evaluations give
$(k,\ell)(a)=(1,4)$ and $(k,\ell)(b)=(8,8)$
\cite[Lemma~4.4, pp.~16--17; Lemma~4.8 and the $g=1$ table, p.~23]{Jin2026}.
Thus $b-8a,a$ map to the ordered standard basis in coordinates $(A,k)$.
\item The exact coordinate inverse is therefore
\begin{equation}
 [f]=(k(f)-8A(f))a+A(f)b.
 \label{iv:eq:P3F.3.1}
\end{equation}
It also gives $\ell\equiv4k\pmod{24}$. The pair $(-1,-4)$
has $A=0$ and maps to $-a$. Its specified Hopf-gluing image is
computed by the explicit extension in \cref{night:P3F.4}.
\end{enumerate}
\end{proof}

\begin{theorem}[Hopf lifts of the primitive sphere twist]\hypertarget{tag-02SH}{}\label{night:P3F.4}
\StatementRecord{night:P3F.4}{proved}{02SH}{\SeriesRef{night:P3F.3}, \SeriesRef{night:P3F.8}, \SeriesRef{iv:correction:P3K.6}}
The Hopf lift of every $a$-power extends over $D^4\times S^3$; its specified sphere gluing is standard.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Use unit quaternions \(S^3\subset\mathbb H\) and \(S^2\subset\operatorname{Im}\mathbb H\), with Hopf map \(h(u)=uiu^{-1}\). The principal circle acts on the right on \(u\). On

\[
 p:S^3\times S^3\longrightarrow S^2\times S^3,
 \qquad p(u,y)=(h(u),y),
\]

fix its Chern class to be the chosen positive generator; reversing the orientation of the Hopf fibre changes the sign and does not change the extension argument. Lift \(\alpha:S^3\to SO(3)\) to \(\widetilde\alpha:S^3\to SU(2)\), using the double cover given by quaternionic conjugation. The lift exists because \(S^3\) is simply connected. The map

\[
 A_n:S^3\times S^3\to S^3\times S^3,
 \qquad (u,y)\longmapsto(\widetilde\alpha(y)^n u,y)
\]

is a smooth principal-circle-bundle automorphism covering \(a^n\). The equality \(h(vu)=v h(u)v^{-1}\) verifies this statement, and left quaternionic multiplication commutes with the right Hopf action. It is the boundary restriction of the explicit diffeomorphism

\begin{equation}
 E_n:D^4\times S^3\longrightarrow D^4\times S^3,
 \qquad (q,y)\longmapsto(\widetilde\alpha(y)^n q,y). \label{iv:eq:P3F.4.1}
\end{equation}

\item Its inverse uses the inverse unit quaternion, and it preserves orientation.

\item Fix the orientations in the decomposition

\[
 S^7=\partial(D^4\times D^4)
     =(D^4\times S^3)\cup_{\mathrm{id}}(S^3\times D^4)
\]

by the outward-normal-first convention and rounding the corner. Gluing the first piece to the second by \(A_n\) gives a manifold carried to this standard boundary by \(E_n\) on the first piece and the identity on the second. This is an explicit orientation-preserving diffeomorphism.

\item Any two principal-circle lifts of the same base map differ by a gauge map \(g:S^2\times S^3\to S^1\). Because \(H^1(S^2\times S^3;\mathbb Z)=0\), it lifts to a smooth real function and is isotopic to the constant map through gauge transformations. Base isotopies lift to bundle isotopies, by the homotopy lifting property for bundle isomorphisms (or by horizontal lifting for a chosen connection). Boundary-isotopic gluing maps give diffeomorphic glued manifolds: extend the isotopy over a collar. Thus the conclusion depends only on the base mapping class, and holds for every lift and every representative of \(a^n\).

\item The same Hopf-lift construction assigns a homotopy 7-sphere to any \(f\in I(S^2\times S^3)\). Its lift acts on \(H_3(S^3\times S^3)\) by a matrix

\[
 \begin{pmatrix}1&c\\0&1\end{pmatrix}
\]

for an integer \(c\): the lower row follows by projection to the base \(S^3\), and the first diagonal entry follows from the positive Hopf bundle map over the positive \(S^2\) generator. In Mayer--Vietoris the map to the two piecewise \(H_3\)'s is \(\left(\begin{smallmatrix}0&1\\1&c\end{smallmatrix}\right)\), of determinant \(-1\). All intermediate reduced homology vanishes; van Kampen gives simple connectivity. Hence the glued manifold is a homotopy sphere.

\item Combining this construction with \eqref{iv:eq:P3F.3.1} computes the Hopf-glued sphere for the numerical pair \((-1,-4)\): its oriented class is zero. \cref{night:P3F.8} gives the geometric identification with the family, and \cref{night:P3K.6}, \cref{night:P3K.7}, and \cref{night:P3K.9} derive these
numbers for the meridian line \(U\) with its specified descended
rotating frame. The dual line \(M\) has pair \((1,4)\);
both pairs lie in the same explicitly extending primitive-sphere
twist subgroup.

\end{enumerate}
\end{proof}

\begin{theorem}[Two degree-twelve elliptic pullbacks]\hypertarget{tag-02T0}{}\label{night:P3F.6}
\StatementRecord{night:P3F.6}{proved}{02T0}{\SeriesRef{night:P3F.5}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3F.2}, \SeriesRef{night:P3K.7}; \cite[Proposition 8.12, p.~231]{Shioda1990}}
Let \(C\) be the compact normalization of \(b^3=a^4+1\), put \(x=b^3\), and choose a regular binding value \(t_*\in\mathbb P^1\setminus\{0,1,\infty\}\). Pull back the marked original elliptic source, with fibres \(IV^*,III,I_1\) over \(0,1,\infty\), by the two maps
\[
 t=x,\qquad t=\frac{t_*x}{x+t_*-1}.
\]
After the displayed good-reduction minimalizations, the maps give respectively one \(I_{12}\) fibre and twelve \(I_1\) fibres. Both completed pages have \(\chi(\mathcal O)=1\), signature \(-8\), height \(h(P)=2\) for the pulled-back source section, and \((mP)\mathbin{\cdot}O=m^2-1\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Let \(C\) be the smooth compactification of
\(b^3=a^4+1\), and set \(x=b^3\). At \(b=0\) there are
four distinct points, each with local equation \(x=b^3\).
At \(a=0\) there are three distinct points, each with
\(x-1=a^4\). Since \(\gcd(3,4)=1\), the normalization has
one point at infinity, with pole orders \(3,4\) for \(a,b\).
Thus \(x:C\to\mathbb P^1\) has degree \(12\) and profiles
\(3^4,4^3,12\) over \(0,1,\infty\).
The ramification is \(8+9+11=28\), so
\(2g(C)-2=-24+28=4\).

\item The source surface has fibres \(IV^*,III,I_1\) over
\(0,1,\infty\). Pullback by \(t=x\), followed by the displayed
minimalizations of the root charts, removes the order-three
\(IV^*\) and order-four \(III\) fibres. The single order-twelve
pullback of the nodal chart is \(I_{12}\).

\item Choose a finite regular value \(t_*\ne0,1\) of that
elliptic fibration. The explicit Möbius map
\[
 \mu(x)=\frac{t_*x}{x+t_*-1}
\]
sends \(0,1,\infty\) to \(0,1,t_*\). Its determinant is
\(t_*(t_*-1)\ne0\), and its inverse is
\(x=(t_*-1)t/(t_*-t)\). The two compositions are the identity on the projective line, so it preserves the ramification indices.
Its pole is \(x=1-t_*\), a finite value distinct from \(0,1\).
The map \(x\) is unramified there, with twelve distinct
preimages. Consequently the pullback by \(t=\mu(x)\) has
twelve \(I_1\) fibres. The order-three and order-four branches
still remove \(IV^*\) and \(III\); the order-twelve branch
now lies over the smooth fibre at \(t_*\).
These equations give the complete relation between the two
degree-twelve maps. The regular-binding page uses \(t=\mu(x)\);
its real trace and boundary maps are given in \cref{night:P3K.6,night:P3K.7}.

\item Each compact minimal pullback has Euler number \(12\),
no multiple fibres and a section. Hence
\[
 \chi(\mathcal O)=1,\qquad
 K=(\chi(\mathcal O)+2g(C)-2)F=5F,\qquad
 \sigma=-8 .
\]
The degree-twelve height pullback is \(12/6=2\), by
\cite[Proposition 8.12 and equation (8.25), p.~231]{Shioda1990}.
The original section meets the smooth component of \(I_1\),
so all its multiples meet the identity component of \(I_{12}\).
In the second pullback there are no reducible fibres.
The height formula of \cref{night:P3F.2} therefore gives
\((mP)\cdot O=m^2-1\) for \(m\ne0\).
For \(m=0\) the same value is \(O^2=-\chi(\mathcal O)=-1\).

\end{enumerate}
\end{proof}

\begin{theorem}[Parity of the genus-three elliptic page]\hypertarget{tag-02SS}{}\label{night:P3F.5}
\StatementRecord{night:P3F.5}{proved}{02SS}{\SeriesRef{iv:correction:P3F.25}, \SeriesRef{night:P3F.27}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.7}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.8}, \SeriesRef{night:P3K.9}, \SeriesRef{night:P3K.68}; \cite[Section 2.1, Theorem 2.3 and Corollary 2.6, pp.~2--3]{Takase2005}}
Consider the compact genus-three, degree-twelve elliptic pullback page of \cref{night:P3F.6}, with fibre class \(F\) and physical point line \(M=\mathcal O(P-O)\). Its canonical class is \(K=5F\). After removing a small ball disjoint from its section, the class \(w_2=F\bmod2\) remains nonzero and obstructs the specified even normal Euler class \(2c_1(M)\) in a spin six-manifold. The characteristic class \(K+2c_1(M)\) has square \(4c_1(M)^2\). The cited Haefliger formula uses the Seifert surface and its normal Euler class.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Takase's formula \cite[Theorem~2.3 and Corollary~2.6, p.~3; orientation convention, p.~2]{Takase2005} is

\begin{equation}
 \Omega(j)=-\frac{\sigma(V)-e(\nu V)^2}{8} \label{iv:eq:P3F.5.1}
\end{equation}

for a Seifert embedding \(\iota:V^4\hookrightarrow S^6\) with \(\partial V=S^3\) and boundary knot \(j=\iota|_{\partial V}\). The square is computed using the boundary identification and the cap.

\item The page expression requires the comparison \(e(\nu V)^2=4s_\delta\), together with the compatible relative Pontryagin and boundary-trivialization maps. We consider the class \(2c_1(M)\) on the compact elliptic pullback with a ball removed. The degree-12 pullback over the compact genus-3 curve has \(\chi(\mathcal O)=1\), no multiple fibres, and

\[
 K=(\chi+2g-2)F=5F,\qquad w_2=F\bmod2.
\]

\item Its section intersects \(F\) once, so this class is nonzero, including after removing a small ball disjoint from the section. An oriented embedding of this punctured surface in \(S^6\) would satisfy \(w_2(TV)=w_2(\nu V)=e(\nu V)\bmod2\), by the Whitney formula and the spin structure on \(S^6\). The particular normal Euler class \(2c_1(M)\) has zero reduction. Thus that specific puncturing with that specific normal bundle cannot furnish the required Seifert embedding. The characteristic class \(K+2c_1(M)\) has the same square \(4c_1(M)^2\), because \(F^2=0\), \(F\cdot c_1(M)=F\cdot(P-O)=1-1=0\), and \(K=5F\). The parity obstruction concerns the specified normal Euler class; the displayed characteristic class has the required square.

\item The meridian-one trace and its collar identification are given by
\cref{iv:correction:P3K.6,night:P3K.7}. Its line is
\(U=M^{-1}\): the map \(D(v)(v)=1\), with
\(D(cv)=c^{-1}D(v)\), gives the physical-line comparison of
\cref{night:P3K.68}.
For the positive and negative OS49 caps, the full boundary and
shorter-loop comparisons are \cref{night:P3K.65}. These
comparisons specify the line, orientation and cap in the applications
of the displayed characteristic formula.

\end{enumerate}
\end{proof}

\begin{theorem}[The reference circle action and its conifold replacement]\hypertarget{tag-02T1}{}\label{night:P3F.7}
\StatementRecord{night:P3F.7}{proved}{02T1}{\cite[pp.~504--505]{KervaireMilnor1963}; \cite[Theorem 1.2, pp.~404--405, and Corollary 6.6, p.~422]{Haefliger1966}; \cite[Section 2, p.~2091, and Theorem 4.1, pp.~2094--2095]{HarveyKerinShankar2020}}
Use the reference sphere and cusp fan of \cite[Proposition~9.24 and Remarks~9.25--9.26, pp.~82--83]{AC26}, identified explicitly in \cref{iv:source_transports}, with the cocharacter \(e_2=\widehat\delta\). Its circle orbit pair is \((S^5,S^2)\); the fixed normal bundle is \(\mathcal O(-1)\oplus\mathcal O(-1)\) with weights \((-1,+1)\). The specified equivariant conifold replacement is free with quotient \(S^2\times S^3\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Let \(X\) denote the reference sphere. Its marked $\delta$-circle, its free action off the cusp,
the single fixed rational curve, and its weights are the cited
reference-model calculation
\cite[Proposition~9.24 and Remarks~9.25--9.26, pp.~82--83]{AC26}.
The cocharacter is exactly the source's $e_2=\widehat\delta$ in the
same ordered period lattice. Hence every nonidentity finite subgroup
has that same fixed curve and the action is semifree. The following normal and conifold maps identify its replacement
and the physical line used by the family.

\item For the vertical wall use the four rays

\[
 r_0=(0,0,1),\quad r_1=(0,1,1),\quad
 r_+=(1,0,1),\quad r_-=(-1,1,1).
\]

\item They satisfy \(r_++r_-=r_0+r_1\). The two adjacent unimodular charts have coordinates \((x_0,x_1,z)\) and \((x'_0,x'_1,z')\), with exact transition

\[
 x'_0=zx_0,\qquad x'_1=zx_1,\qquad z'=1/z,\qquad
 q=x_0x_1z=x'_0x'_1z'.
\]

\item The fixed curve is \(x_0=x_1=0\). The transitions give \(\mathcal O(-1)^{\oplus2}\), and the cocharacter \(e_2\) has weights \((-1,+1,0)\). The two displayed transition equations give the stated normal degrees and circle weights. Substitution in the following coordinate map checks the conifold equation directly. The map

\[
 A=x_0,\qquad B=zx_0,\qquad C=x_1,\qquad D=zx_1
\]

contracts the curve to \(AD=BC\). It intertwines the circle with weights \(-1,-1,+1,+1\) on \((A,B,C,D)\). On \(AD-BC=\varepsilon\ne0\) the action is free. For \(\varepsilon=1\), polar decomposition of \(SL_2(\mathbb C)\) as \(UH\) gives the explicit equivariant diffeomorphism with \(SU(2)\times\mathbb R^3\), with the circle acting on \(U\) by left multiplication and acting trivially on \(H\). A compact Milnor neighbourhood is thus \(S^3\times D^3\) and its quotient is \(S^2\times D^3\).

\item We identify the orbit integrally. Let \(Z=X\setminus F\) and \(W=Z/S^1\). General position gives \(\pi_1(Z)=0\). Alexander duality gives \(H^*(Z;\mathbb Z)=\mathbb Z\) in degrees \(0,3\) and zero otherwise. The oriented normal link \(S^3\) is a primitive generator of \(H_3(Z)\). Its quotient is the normal link \(S^2\), and the circle bundle on these links is the Hopf bundle. In the Gysin sequence, \(e\) generates \(H^2(W)\), and integration \(H^3(Z)\to H^2(W)\) is multiplication by \(1\): evaluate on this linked \(S^2\) and its Hopf preimage. Every other positive-degree group of \(W\) vanishes. Also \(\pi_1(W)=0\) by the homotopy sequence of the principal circle bundle.

\item Conjugating the negative-weight line converts the fixed normal bundle to a positive-weight complex bundle \(\mathcal O(1)\oplus\mathcal O(-1)\). Its clutching loop \(\operatorname{diag}(z,z^{-1})\) in \(SU(2)\) bounds the explicit disc with \(SU(2)\) coordinates \((a,b)=(\sin(\pi r/2)e^{i\theta},\cos(\pi r/2))\); joining its centre to the identity gives a nullhomotopy. Thus it is a trivial unitary rank-two bundle. Its orbit normal bundle is a trivial oriented rank-three bundle. With this trivialization the boundary is \(F\times S^2\), and the Euler class is just the meridian generator, with no \(F\) term.

\item Now \(Y=X/S^1\) is the union of \(W\) (truncated at that boundary) and \(F\times D^3\). The maps on \(H_0\) and \(H_2\) in Mayer--Vietoris, with domain \(H_2\) ordered as \((F,\text{meridian})\) and target ordered as \((\text{complement},\text{tube})\), are respectively

\[
 \begin{pmatrix}1\\-1\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]

\item The latter has determinant \(1\). The group \(H_4(\text{boundary})=\mathbb Z\) maps to zero and gives \(H_5(Y)=\mathbb Z\); every other positive intermediate group is zero. Van Kampen gives \(\pi_1(Y)=0\). Thus \(Y\) is a homotopy \(5\)-sphere. \cite[order table, p.~504; Smale comparison, p.~505]{KervaireMilnor1963} give \(\Theta_5=0\), so \(Y\) is diffeomorphic to \(S^5\). \cite[Corollary~6.6, p.~422]{Haefliger1966} gives \(C_n^q=0\) for \(n<2q-3\); with \(n=2,q=3\), and \cite[Theorem~1.2, pp.~404--405]{Haefliger1966} converting concordance to isotopy, every embedding \(S^2\) in \(S^5\) is unknotted. This identifies the orbit pair.

\item The equivariant identification is constructed with the standard circle action on the sphere boundary of \(D^3\times D^4\). On the free complement the principal circle bundle over \(S^2\times D^3\) has Euler generator and is the product Hopf bundle \(S^3\times D^3\). On the fixed tube it is the trivial positive-weight rank-two bundle just constructed. Their two boundary identifications differ by a gauge map from \(S^2\times S^2\to S^1\). Such a map has a global logarithm because \(H^1(S^2\times S^2;\mathbb Z)=0\), so it extends over a collar and removes the discrepancy. This gives an equivariant diffeomorphism. It is also the specialization of Levine's classification as stated in \cite[Theorem~4.1, pp.~2094--2095]{HarveyKerinShankar2020}, whose hypotheses are checked here: smooth codimension-four fixed set and \(H^2(F;\mathbb Z)\) without \(2\)-torsion. Replacing the fixed tube \(S^2\times D^4\) by the free piece \(D^3\times S^3\) doubles the free complement, giving \(S^3\times S^3\); the quotient doubles \(S^2\times D^3\), giving \(S^2\times S^3\). The normal framing is unique up to homotopy because \(\pi_2(SO(4))=0\). This is the asserted conifold surgery.

\end{enumerate}
\end{proof}

\begin{theorem}[The parameter return and the Hopf gluing]\hypertarget{tag-02T2}{}\label{night:P3F.8}
\StatementRecord{night:P3F.8}{proved}{02T2}{\SeriesRef{night:P2.1}, \SeriesRef{night:P3F.4}, \SeriesRef{night:P3F.7}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.9}}
Use the parameter loop and sixfold marking of \SeriesRef{night:P2.1}, the complex orientation, and the reference fan and \(e_2\)-circle of \cref{night:P3F.7}. The positive equivariant return \(\Phi\), trivialized on the fixed normal tube, descends to a Torelli map \(f\) of \(S^2\times S^3\). The explicit cut-and-reglue map in the proof identifies the oriented sphere clutched by \(\Phi\) with the Hopf gluing \(\lambda(f)\) of \cref{night:P3F.4}.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item The parameter family carries the \(\delta\)-circle action. Its fixed curves form a \(\mathbb P^1\)-bundle around the parameter circle; the two normal weight lines have degree \(-1\). The fixed-curve bundle is smoothly trivial because \(PGL_2(\mathbb C)\) is connected. Each weight line over \(\mathbb P^1\times S^1\) is isomorphic as a smooth complex line bundle to the pullback of \(\mathcal O(-1)\), since \(H^2(\mathbb P^1\times S^1;\mathbb Z)=\mathbb Z\). Thus its equivariant normal disc bundle can be trivialized around the parameter circle. Choose an Ehresmann connection agreeing with that trivialization near the fixed set; averaging over the compact circle makes it equivariant. Its return map is the identity near the fixed tube.

\item Using \cref{night:P3F.7}, write the sphere as

\[
 (S^2_y\times D^4_u)\cup(D^3_y\times S^3_u),
\]

with the circle the Hopf action on the \(u\) coordinate. Conjugating the negative normal line reverses its real two-plane orientation; choose the orientation of the \(y\) factor so that this identification preserves the complex orientation of \(X\). The restriction of \(\Phi\) to the free part is an equivariant map \(\widetilde f\) of \(D^3_y\times S^3_u\) equal to the identity near its boundary. Its quotient is a map of \(D^3_y\times S^2_u\) relative boundary. Extend it by the identity over the other hemisphere of \(S^3_y\). This defines \(f:S^3_y\times S^2_u\to S^3_y\times S^2_u\). It fixes the \(H_2\) generator, since that generator is represented in the identity hemisphere. It preserves orientation, so Poincar\'e duality makes it fix \(H_3\) as well. Consequently \(f\) is in the Torelli group.

\item Its Hopf lift \(A\) on \(S^3_y\times S^3_u\) equals \(\widetilde f\) on the first hemisphere and the identity on the second. Any other lift differs by a gauge map \(S^2\times S^3\to S^1\). Its \(H^1\) is zero, so that map has a global logarithm and yields an isotopy of lifts.

\item Here is the cut-and-reglue comparison. In the standard sphere \(\partial(D^4_u\times D^4_y)\), put

\[
 H=D^4_u\times S^3_y,\qquad K=S^3_u\times D^4_y,\qquad
 N=S^3_u\times D^3_y\subset\partial H=\partial K.
\]

\item Our gluing convention identifies \(x\in\partial H\) with \(A(x)\in\partial K\), after the standard product-boundary identification. The ball \(B^7=D^4_u\times D^3_y\) has boundary \(N\cup(D^4_u\times S^2_y)\). Its complement in the rounded product boundary is the other standard \(7\)-ball: this follows by taking the two hemispheres of the \(y\) boundary and rounding their product collars. Regluing \(H\) to \(K\) by \(A\) changes the identification only on \(N\). Equivalently cut out \(B^7\) and reglue its boundary by the map equal to \(\widetilde f\) on \(N\) and the identity on \(D^4_u\times S^2_y\). That boundary map is precisely \(\Phi\) in the displayed decomposition of \(S^6\). The identity on the common collar makes the two quotient constructions coincide pointwise outside \(N\), and their collar identifications coincide on \(N\). Hence

\[
 D^7\cup_\Phi D^7=(D^4_u\times S^3_y)\cup_A(S^3_u\times D^4_y)
\]

as oriented smooth manifolds, with outward boundary orientation on the first piece and the complex sphere orientation used to choose the initial identification. This is \(\lambda(f)\).

\item The sixfold descent of \SeriesRef{night:P2.1} is

\[
 H(t)\delta,\qquad
 H(t)=-\frac{4\ell_1\log t+3\ell_2\log(t-1)}{2\pi i},
\]

with cusp coefficient \(-p\) after carrying the collar integer \(\ell_0\). \Cref{night:P3K.6,night:P3K.7} construct its real trace with the complete line clutch. \cref{night:P3K.9} evaluates the meridian-line pair as
\((-6,-24)\), with descended pair \((-1,-4)\). The explicit
extending duality \(U=M^{-1}\) gives the physical pairs
\((6,24)\) and \((1,4)\), respectively, with that same
normal-frame comparison. The forward geometric mapping-torus orientation and Jin's reverse convention are both included in \cref{night:P3K.7}.

\end{enumerate}
\end{proof}

\begin{theorem}[The relative product at the resolved cusp]\hypertarget{tag-02T3}{}\label{night:P3F.9}
\StatementRecord{night:P3F.9}{proved}{02T3}{the definitions and constructions stated in the proof}
For the reference cusp model and specified small resolution used in \cref{night:P3F.7}, use the opposite physical-circle weights, the marked \(\gamma\)-circle and the prescribed outer stable framing. The resolved cusp orbit has a relative product comparison with a nodal elliptic neighbourhood times that marked circle, and the derivative of the comparison preserves the given stable outer framing up to the displayed relative homotopy.
\end{theorem}
\begin{proof}
\begin{enumerate}
\phantomsection\label{iv:f9:part:conifold-product}
\item The local calculation giving the product is as follows. Start with the ordinary conifold \(xy=uv\), with the circle acting on \(u,v\) with weights \(+1,-1\) and fixing \(x,y\). A small resolution has charts

\[
 \begin{aligned}
 (x,v,z):&\quad u=xz,\quad y=vz;\\
 (u,y,w):&\quad x=uw,\quad v=yw,\quad w=1/z.
 \end{aligned}
\]

\item The orbit charts, with the Hopf smoothing defined using these normal coordinates, are

\[
 (x,y,b),\quad b=\frac{|z|^2-|v|^2}{2};\qquad
 (x,y,b'),\quad b'=\frac{|u|^2-|w|^2}{2}.
\]

\item On the overlap \(r=|z|^2>0\) they satisfy

\begin{equation}
 2b=r-\frac{|y|^2}{r},\qquad
 2b'=|x|^2r-\frac1r,\qquad
 \frac{db'}{db}=\frac{|x|^2+r^{-2}}{1+|y|^2r^{-2}}>0.
 \label{iv:eq:P3F.9.1}
\end{equation}

\item Thus projection to \((x,y)\) is a smooth submersion with oriented one-dimensional fibres. Every fibre is a line: away from \((x,y)=(0,0)\) the two charts join its negative and positive ends in the displayed increasing order; over \((0,0)\) the exceptional interval joins the two half-lines. A smooth section can be chosen in the free part. For \(\varepsilon>0\) choose the unique \(r>0\) solving

\[
 |x|^2r-\frac{|y|^2}{r}+2\varepsilon\frac{r-1}{r+1}=0.
\]

\item The left side increases strictly from a negative to a positive value; its derivative is \(|x|^2+|y|^2/r^2+4\varepsilon/(r+1)^2>0\). Consequently \(r\) is a smooth positive function of \((x,y)\), and the representatives \(z=\sqrt r\), \(v=y/\sqrt r\), \(u=x\sqrt r\) give the section in the orbit. A positive vertical vector field, patched by a partition of unity and rescaled to be complete, identifies each line with \(\mathbb R\) by flow from this section. It therefore gives a product diffeomorphism over \(\mathbb C^2\).

\phantomsection\label{iv:f9:part:relative-product}
\item This comparison can be made relative to a prescribed product identification outside the node neighbourhood. The quotient smoothing uses a choice of invariant metric in the fixed normal bundle; choose it to agree with the original product normal metric outside that neighbourhood. There projection to \((x,y)\) is the original smooth submersion. On overlapping local line trivialisations the transitions are increasing by \eqref{iv:eq:P3F.9.1}. Taking a partition of unity on the base and a convex combination of increasing, proper fibre coordinates produces an increasing proper coordinate agreeing with the prescribed one where the outer partition has weight one. This is a relative product trivialization. Its derivative over the fixed \(x,y\) base is an upper triangular real matrix with identity base block and a positive fibre derivative. Contracting the off-diagonal block and then the positive scalar gives a homotopy to the identity relative to the prescribed outer product. This derivative homotopy preserves the stable boundary framing relative to the prescribed outer product.

\item Apply this calculation to the square Mumford fan before triangulation. The square model is the fibre product of the two nodal elliptic models; the \(A_2\) triangulation is its small resolution, one per lattice cell. The circle acts in the second nodal factor. Its orbit is a smooth circle bundle over the base disc, since its local quotient at the node is \((q,b)=(uv,(|u|^2-|v|^2)/2)\). It is a product over the disc. Before resolving the conifold, the total orbit is therefore \(E_{I_1}\times S^1\), where \(E_{I_1}\) is a compact neighbourhood of one nodal elliptic fibre in a smooth elliptic surface. The relative comparison above replaces the node orbit without changing this product diffeomorphism type or its outer boundary marking.

\phantomsection\label{iv:f9:part:unit-suspension}
\item The bounded toric units are included by the following relative comparison. Choose their logarithms on the cusp disc. Their interpolation to constant units gives the same unimodular charts and a proper smooth family after shrinking the disc uniformly; the logarithmic terms dominate every bounded unit. Averaging an Ehresmann field gives an equivariant comparison. In the source elliptic factor, the \(\gamma\) deck translates by the section \(6P\). Its Tate coordinate is a unit \(a(q)\), and the explicit path \(Z\mapsto\exp(t\log a(q))Z\) extends across the nodal fibre. Its suspension is consequently a product \(E_{I_1}\times S^1_\gamma\). The source Picard line restricted to an elliptic neighbourhood selected disjoint from the fixed sphere is topologically trivial: its degree on the nodal fibre is zero, and that neighbourhood retracts onto the nodal fibre. An extending Hermitian metric removes its radial unit on this slice. The principal-circle line on the complement of the fixed sphere has Chern number one, up to the fixed orientation convention, on a meridian two-sphere; its meridian class is retained in every subsequent clutch or index comparison. These comparisons preserve the integral \(\gamma,u,w,q\) markings on the outer boundary. Changes in the affine stable frames consist of unit scalings and triangular shears and are homotopic to the indicated diagonal factors; their logarithms and triangular-shear contractions give the stated relative stable-frame homotopy.

\phantomsection\label{iv:f9:part:fixed-graph}
\item The fixed sphere projects in \(E_{I_1}\) to the normalization of the nodal fibre. The small-resolution interval separates its two preimages of the node in the \(\gamma\) direction. Its projected normal complex line has transition \(a'=z^2a\), namely \(\mathcal O(-2)\). Its Euler number, with the complex orientation of that line and of the normalization, is \(-2\). The \(\gamma\) coordinate of this sphere can be confined to an arbitrarily short arc by taking the relative node comparison sufficiently small. Rotation of the \(S^1_\gamma\) factor is a free action on the cusp orbit body and extends the marked boundary \(\gamma\)-circle action.

\end{enumerate}
\end{proof}

\begin{theorem}[Regular-binding page and characteristic pair]\hypertarget{tag-02RL}{}\label{night:P3F.10}
\StatementRecord{night:P3F.10}{proved}{02RL}{\SeriesRef{night:P3F.6}, \SeriesRef{night:P3F.9}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.9}}

Use the sphere twists \((0,1,-1)\), the reference cusp fan, the marked \(\gamma\)-circle and stable boundary comparison of \cref{night:P3F.9}. Choose the regular binding over \(t_*\notin\{0,1,\infty\}\), with the physical circle line \(M=\mathcal O(P-O)\). The resulting page has twelve positive nodal fibres and boundary \(T^3\). Its circle-line square is \(s_\delta=-2\), and its relative Pontryagin pairing in this boundary framing is \(p_{\rm rel}=-24\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item On the ordinary and finite-cap orbit pieces, use the invariant \(\gamma\) character in smooth flat coordinates. The resulting three-dimensional quotient is formed from \(S^1_\gamma\) times the punctured base and the two solid tori

\[
(S^1_\gamma\times\Delta_s)/\bigl\langle(g,s)\longmapsto(g+\ell_j/m_j,\zeta_js)\bigr\rangle.
\]

\item The two meridian relations are \(3x=\gamma\) and \(4y=-\gamma\); after the cusp solid torus the third is \(x+y=0\). The relation matrix, in the displayed row order and columns \((x,y,\gamma)\), is \(\left(\begin{smallmatrix}3&0&-1\\0&4&1\\1&1&0\end{smallmatrix}\right)\), with determinant \(-3+4=1\). The union of the two Seifert solid tori is explicitly the standard weighted circle fibration on \(S^3\) with weights \(3,4\). Its meridian/longitude basis change is unimodular, and the two stabilizer orders are \(3,4\). This supplies the Seifert identification, including the labelled exceptional fibres.

\item To compare the smooth flat coordinates with the holomorphic logarithmic gluing, subtract the angular translation from \((\log s)/(2\pi i)\,\Pi v_j\). The remaining radial translation is single valued on the annulus and has a real scalar homotopy to zero. Translation by this homotopy on a collar gives the required equivariant identification. At the cusp use \cref{night:P3F.9}, relative to the outer \(\gamma\) marking. This constructs a smooth map of the orbit \(Y=S^5\) to the weighted \(S^3\). Its fibres are the source elliptic curves; the critical curve is the nodal critical point in \(E_{I_1}\times S^1_\gamma\). Near that curve its formula is the ordinary positive node map \((x,y,\gamma)\longmapsto(xy,\gamma)\). Thus it is a one-parameter family of positive genus-one Lefschetz maps. The cusp modification is included in the construction of this map.

\item Choose as binding a regular weighted fibre at a value \(t_*\notin\{0,1,\infty\}\). Its Milnor open-book page is explicitly the affine curve \(b^3-a^4=1\), embedded in \(S^3\) by

\[
(a,b)\longmapsto(\rho^3a,\rho^4b),\qquad
\rho^6|a|^2+\rho^8|b|^2=1,\quad\rho>0.
\]

\item For the displayed image \((\alpha,\beta)=(\rho^3a,\rho^4b)\), one has \(\beta^3-\alpha^4=\rho^{12}>0\). Its inverse is \(\rho=(\beta^3-\alpha^4)^{1/12}\), \(a=\alpha/\rho^3\), \(b=\beta/\rho^4\), on the chosen argument page. Its projection to the weighted base is the degree-12 map of \cref{night:P3F.6}, followed by \(\mu(x)=t_*x/(x+t_*-1)\), with inverse \(x=(t_*-1)t/(t_*-t)\). This is the Möbius map sending \((0,1,\infty)\) to \((0,1,t_*)\). After adding the boundary circle the page is a genus-three surface \(C^\circ\) with one boundary component. The regular cusp fibre in the weighted \(S^3\) intersects this page in twelve points. Their signs are positive in the complex Milnor orientation, equivalently the map to the base is holomorphic and unramified there. Its inverse image \(V_0\) in \(Y\) is therefore a genus-one Lefschetz fibration over \(C^\circ\) with twelve positive nodal fibres. The boundary is the torus mapping torus of a translation, hence \(T^3\).

\item The page can be chosen disjoint from the fixed sphere: by \cref{night:P3F.9} its \(\gamma\) image lies in an arbitrarily short arc, and the phase of the Milnor page can be chosen so that its twelve intersections with the critical \(\gamma\) circle avoid that arc. The \(\delta\)-circle bundle therefore restricts to an honest principal circle bundle over \(V_0\).

\item We compare the affine bundle over \(C^\circ\) with its sectioned Jacobian. The affine elliptic bundle over \(C^\circ\) is locally the stated Jacobian, including the irreducible nodal fibres. Its torsor obstruction lies in \(H^2(C^\circ,j_*\Lambda_E)\). This group is zero: cut the surface along its handle generators and disjoint paths to the nodal values. In the punctured surface fundamental group, every nodal meridian is an independent free generator because the boundary word is not imposed as a relation. The restriction map from cocycles to the direct sum of their cusp coinvariants is consequently surjective. The exact sequence for \(j_*\Lambda_E\) gives \(H^2=0\). Equivalently this is the integer \v{C}ech obstruction to matching the local origins. The sheaf of smooth Lie-algebra sections is fine, so this vanishing constructs a smooth global section and an affine identification with the Jacobian.

\item The circle line has the fibrewise Picard class of \(P\). This follows from the source definition \(M=\mathcal O(P-O)\) and from its two elliptic period multipliers: the \(u\) column contains \(\mu\) while the \(\gamma\) column contains \(6\mu\). The latter records translation in the suspension. Under an affine identification of a torus torsor with its Jacobian, a degree zero line has the same Picard point. The quotient of two lines with the same normalized fibrewise Picard point is pulled back from the base: normalize a trivializing holomorphic fibre section at the chosen origin, and its overlap ratios are constant on the compact fibres. This argument remains valid at each irreducible node, where the multiplicative gluing unit is the one supplied by \(M\) and a local ball has no line-bundle obstruction. Thus on \(V_0\) its Chern class is that of the Jacobian line \(\mathcal O(P'-O')\), up to a base pullback. Since the base has boundary, that pullback is topologically trivial.

\item On the boundary regular torus the degree-zero line has unitary flat fibre multipliers and the translating point has a flat lift. Thus its restriction to \(T^3\) has zero Chern class. A relative lift of its Chern class exists. If \(u\) and \(u+\delta g\) are two lifts, with \(g\in H^1(\partial V_0;\mathbb Z)\), the absolute class of \(\delta g\) is zero and the restriction of the absolute class of \(u\) to the boundary is zero. The relative cup-product boundary formula gives

\[
u\smile\delta g=\delta(i^*u\smile g)=0,\qquad(\delta g)^2=0.
\]

\item The relative square is therefore independent of every boundary gauge. Choose the affine boundary identification furnished by the section above and cap the Jacobian by its regular fibre times \(D^2\). This gives the compact elliptic pullback under the regular-binding cover of \cref{night:P3F.6}, with twelve \(I_1\) fibres. Its \(P'-O'\) line extends the page line with some boundary gauge; gauge independence now makes

\[
s_\delta=(P'-O')^2=-2\chi-2(P'\cdot O')=-2.
\]

\item The same affine comparison identifies the relative stable tangent framing with the regular product cap framing up to a map with zero Pontryagin winding. Indeed its derivative is triangular with identity linear derivative on the elliptic translation directions. The remaining diagonal factors are complex line scalings; their maps factor through a product of \(U(1)\) groups. The degree-three Pontryagin transgression is additive under the direct sum of these line factors and vanishes on each \(U(1)\). More explicitly, for their diagonal unitary map \(g\), \(\operatorname{tr}(g^{-1}dg)^3=\sum_j(i\,d\theta_j)^3=0\). This identity holds for the full boundary-dependent scalings. The triangular part is contracted by scaling its off-diagonal block. The regular product cap has zero relative contribution. Therefore

\[
\begin{aligned}
\chi(\mathcal O_{\text{capped Jacobian}})&=1,\\
\operatorname{signature}(V_0)&=\operatorname{signature}(\text{capped Jacobian})=-8,\\
p_{\rm rel}&=\int_{\text{capped Jacobian}}p_1=3\operatorname{signature}=-24.
\end{aligned}
\]

\item The signature equality uses the regular fibre neighbourhood \(T^2\times D^2\), whose intersection form has zero signature; gluing along the closed \(T^3\) boundary gives additivity. The page line and framing enter the real spin bordism of \cref{night:P3K.7}, with the physical/dual-line map of \cref{night:P3K.68}. The normal-frame term is computed in \cref{night:P3K.9}.

\end{enumerate}
\end{proof}

\begin{theorem}[Integral additivity of equivariant returns]\hypertarget{tag-02RM}{}\label{night:P3F.11}
\StatementRecord{night:P3F.11}{proved}{02RM}{\SeriesRef{night:P3F.3}, \SeriesRef{night:P3F.4}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3K.7}; \cite[Theorem A, p.~621]{Smale1959E}; \cite[Theorem 4.9, p.~24]{Jin2026}}
For the equivariant family and normal weight lines of \cref{night:P3F.7,night:P3F.8}, use the Jin coordinates of \cref{night:P3F.3} and the sixfold parameter marking. The integer \(A=(4k-\ell)/24\) is independent of the equivariant normal trivialization and is additive under collar concatenation. Six parameter loops give six times the integer of one loop.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Fix the orbit, Hopf and gluing conventions in \cref{night:P3F.7,night:P3F.8}. For an orientation-preserving equivariant return preserving the two complex normal weight lines, its conifold replacement determines an integer

\[
A(\Phi)=\frac{4k(f)-\ell(f)}{24}.
\]

\item After conjugating the negative normal line, the positive-weight bundle is \(E_+=\mathcal O(1)\oplus\mathcal O(-1)\), trivial as an \(SU(2)\) bundle as in \cref{night:P3F.7}. A loop of its unitary bundle automorphisms projectivizes to a loop of \(SO(3)\) gauge transformations of the normal quotient. To compare two replacement fillings, take the product of this loop with the collar of the boundary \(S^2\) and collapse its two ends. Its adjoint is a map

\[
\alpha:S^3\longrightarrow SO(3).
\]

\item On the replacement \(S^2\)-meridian times \(D^3\), this comparison is exactly \((x,y)\longmapsto(\alpha(y)x,y)\). This follows in each normal trivialization by applying the projectivized unitary matrix to the Hopf line \([u]\); on the common boundary the two original trivializations are those same matrices. Hence the comparison is the primitive-sphere twist \(a\) to an integral power, with no second Torelli component.

\item For precision about all loops, evaluation at one point gives the fibration
\[
 \operatorname{Map}_*(S^2,SO(3))\longrightarrow
 \operatorname{Map}(S^2,SO(3))\longrightarrow SO(3)
\]
with its constant-map section. Its fundamental group splits as \(\pi_3(SO(3))\oplus\pi_1(SO(3))\). The latter factor consists of matrices independent of the \(S^2\) variable and extends over \(D^3\); it contributes no boundary-clutching map. The first factor is exactly the displayed \(\alpha\). Let \(H_s\) be the strong deformation retraction in \cite[Theorem~A, p.~621]{Smale1959E}. It sends a loop \(f_t\) of orientation-preserving parametrizations of the fixed \(S^2\) to the rotation loop \(R_t=H_1(f_t)\), representing the same class under the inclusion \(SO(3)\hookrightarrow\operatorname{Diff}^+(S^2)\). The rotation loop extends over \(D^3\) by \((x,t)\mapsto(R_tx,t)\), with inverse \((x,t)\mapsto(R_t^{-1}x,t)\). Consequently its class maps to zero under the boundary-clutching homomorphism. The comparison sends the based loop class to \([\alpha]\in\pi_3(SO(3))\) and the extending constant-rotation class to zero.

\item For the holomorphic phase loops, compute the integer from their two clutched line classes. Let \(n_-,n_+\) be their winding numbers on the original weight-minus and weight-plus lines. Over \(S^2_F\times S^2_\theta\), write \(h,t\) for the positive generators, and form the bundle obtained by clutching those phase loops. Its two positive-weight line classes are

\[
h-n_-t,\qquad -h+n_+t.
\]

\item Consequently \(c_1=(n_+-n_-)t\) and \(c_2=(n_-+n_+)ht\). The adjoint oriented three-plane bundle has

\[
p_1=c_1^2-4c_2=-4(n_-+n_+)ht.
\]

\item With Jin's generator \(\alpha\) normalized by \(p_1=+4\), the comparison is \(-(n_-+n_+)a\). In particular it can alter \(k\) and \(\ell\) by an arbitrary common multiple of \((1,4)\), but it leaves \(A\) unchanged. This fixes the sign of this phase-loop convention as well as its divisibility.

\item \cite[Theorem~4.9, p.~24]{Jin2026}, with \(g=1\), identifies the mapping-torus map with the homomorphism to Spin bordism over \(\mathbb{CP}^{\infty}\); its characteristic coordinates are \((A,k)\). The representatives \(a,b\) have coordinates \((0,1)\) and \((1,8)\), respectively, as computed in \cref{night:P3F.3}. For two returns choose tubular connections that are constant on a common collar and concatenate them. Their quotient replacements concatenate as the diffeomorphisms \(f\) and \(g\), so the replacement of the composite is \(fg\). Additivity of the cited bordism homomorphism gives \(A(fg)=A(f)+A(g)\). The framing calculation proves that this remains true for every separate choice of the tubular connections.

\item The integral zero-class implication is as follows: the kernel of \(A\) in the exact presentation \(I(S^2\times S^3)=\mathbb Za\oplus\mathbb Zb\) is \(\mathbb Za\). \cref{night:P3F.4} constructs the Hopf lift of every \(a\)-power and extends it over \(D^4\times S^3\). Together with the pointwise cut-and-reglue identification of \cref{night:P3F.8}, it proves that the clutched sphere of a return in this kernel is standard. \cref{night:P3K.7} proves that the return of the reference family of \cite[p.~1]{AC26} belongs to this kernel through the trace bordism; \cref{night:P3K.8} identifies its analytic symbol. The integral framework here then gives the reduction from six parameter loops to one.

\end{enumerate}
\end{proof}

\begin{theorem}[Translation section of the compact fixed sheet]\hypertarget{tag-02RN}{}\label{night:P3F.12}
\StatementRecord{night:P3F.12}{proved}{02RN}{\SeriesRef{night:P2.2}}
Let \(C\) be the compact normalization of the component cover \(y^{12}=t^4/(t-1)^3\) in \SeriesRef{night:P2.2}, with its specified \(I_{12}\) extension and pulled-back point \(P\). The compact fixed-sheet torsor is smoothly translation-trivial through that model. Under the displayed translation isomorphism, its physical circle line differs from \(\mathcal O(P-O)\) by the pullback of a line on \(C\), hence by an integral fibre class in its first Chern class.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item The central-node component cover of the partial parameter filling is \(y^{12}=t^4/(t-1)^3\). Its compact normalization \(C\) has genus three, with one point above the cusp. The Jacobian after minimalization has one \(I_{12}\) fibre there. The affine defect of the fixed sheet around that point is translation by \(6P\): this is the first-coordinate part of \(\Delta_QF=\gamma-6\delta\) in \SeriesRef{night:P2.2}, with \(q=Q^{12}\). The translation \(6P\) enters the extending translation cocycle below.

\item Let \(\Lambda_E\) be the source elliptic lattice on the complement of the cusp of \(C\). The original source matrices and cyclic-cover shifts are

\[
A=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\quad\text{shift }4;\qquad
B=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad\text{shift }-3.
\]

\item The commutator belongs to the cover subgroup, and

\[
G=[A,B]=\begin{pmatrix}1&-1\\-1&2\end{pmatrix},\quad
G-I=\begin{pmatrix}0&-1\\-1&1\end{pmatrix},\quad\det(G-I)=-1.
\]

\item Thus \(H_0(C\setminus\{\text{cusp}\};\Lambda_E)=0\) integrally. The displayed multiplication \(G=ABA^{-1}B^{-1}\) has cyclic-cover character \(4-3-4+3=0\). Since \(\det(G-I)=-1\), the inverse \((G-I)^{-1}=\left(\begin{smallmatrix}-1&-1\\-1&0\end{smallmatrix}\right)\) gives \((G-I)\Lambda_E=\Lambda_E\), killing the full integral coinvariant group. For \(C_0\) equal to \(C\) minus an open cusp disc, Poincar\'e--Lefschetz duality with the oriented local system identifies \(H^2(C_0,\partial C_0;\Lambda_E)\) with this coinvariant group. The restriction \(H^1(C_0;\Lambda_E)\longrightarrow H^1(\partial C_0;\Lambda_E)\) is therefore surjective, including its torsion. Gluing the disc with the invariant-lattice extension \(j_*\Lambda_E\) gives \(H^2(C,j_*\Lambda_E)=0\). Equivalently, the top compact-support cohomology of the punctured curve is its integral coinvariant group; adding the skyscraper of local invariant sections changes no degree-two group.

\item The local sheaf here has a concrete meaning. On an \(I_n\) Tate chart with parameter \(Q\), the multiplicative parameter is \(Q^n\) times a unit. A translation in the identity component is multiplication of the Tate coordinate by a nonzero smooth unit \(a(Q)\). It acts in every resolved node chart by opposite unit multiplications; these formulas extend across all components of the \(I_n\) fibre. Locally \(a(Q)\) has a smooth logarithm. The kernel of this exponential consists of the invariant integral period: the other period contains \(\log Q\) and cannot be a smooth single-valued section through \(Q=0\). Hence, for the sheaf \(\mathcal A^0\) of these extending identity-component translations, there is an exact sequence

\[
0\longrightarrow j_*\Lambda_E\longrightarrow\mathcal L_\infty\longrightarrow\mathcal A^0\longrightarrow0,
\]

where \(\mathcal L_\infty\) is the sheaf of smooth sections of the extended complex Lie line bundle, and is fine. These unit formulas identify the sheaf through the singular fibre. The local defect \(6P\) is in this identity component: \(P\) has a nonzero unit Tate coordinate at the original \(I_1\) fibre, and its pullback and all its multiples have component zero in \(I_{12}\). Its local logarithm therefore gives an extending translation.

\item It follows from the exact sequence and the vanishing just proved that \(H^1(C,\mathcal A^0)=0\). The affine fixed sheet, after the chosen local \(I_{12}\) extension, has a smooth translation section. Its translations extend through the fixed \(I_{12}\) resolution by the displayed unit formulas. It is therefore smoothly isomorphic, over \(C\) and by translations, to the sectioned Jacobian.

\item The circle line also needs comparison under this isomorphism. Its fibrewise Picard point is \(P\), and its multidegree on the components of \(I_{12}\) is zero. The latter follows from the source line \(P-O\): both sections meet the identity component once, and neither meets any other component. The unit translation used above preserves the components and the fibrewise Picard point. Divide the transported line by \(\mathcal O(P'-O')\) on the Jacobian. On every smooth elliptic fibre this quotient is holomorphically trivial, and at \(I_{12}\) its unit gluing has product one and multidegree zero. Thus it is trivial on that fibre too.

\item Here is the local see-saw construction in this situation. Normalize a nonzero fibrewise holomorphic trivializing section at the zero section. Away from the nodal value it varies smoothly: it is the normalized one-dimensional kernel of the fibrewise Dolbeault operator. At \(I_{12}\) the construction uses the multiplicative unit charts: choose a frame on the first rational component and continue across the successive node units \(\eta_i\). The continued frame on the last component agrees with the first because \(\prod_i\eta_i=1\). The units and their logarithms extend smoothly in \(Q\), so this normalized frame extends over the nodal charts. Two such normalized local frames differ by a function of the base alone, because a holomorphic function on a connected compact fibre is constant. Their transition functions define a line bundle on \(C\). This proves, for the transported line, the equality

\[
c_1(L)=c_1\bigl(\mathcal O(P'-O')\bigr)+nF,\qquad n\in\mathbb Z.
\]

\item The normalized frames give the displayed Chern-class equality. Since \(F^2=F\cdot(P'-O')=0\), its square is exactly \(-2\). The smooth affine comparison preserves orientation and signature, so \(p_1\) of the compact sheet pairs to \(-24\). The unspecified integer \(n\) records the permitted boundary gauge and has no effect on either of these pairings.

\end{enumerate}
\end{proof}

\begin{theorem}[Angular clutch and local corner resolution]\hypertarget{tag-02RO}{}\label{night:P3F.13}
\StatementRecord{night:P3F.13}{proved}{02RO}{\SeriesRef{night:P2.2}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.8}, \SeriesRef{night:P3K.9}}

The angular origin comparison is $\theta\gamma+6\theta(1-\theta)\delta$ and its full $Q$-deck line clutch has winding $-12$. The local corner charts below carry this clutch. Its monodromy application uses the real-trace, analytic-symbol and normal-framing maps of \cref{night:P3K.7,night:P3K.68} and \cref{night:P3K.8,night:P3K.9}.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item For the twists \((0,1,-1)\) let \(F(s,v)\) be the exact origin difference in \SeriesRef{night:P2.2}, and keep \(\gamma(s,v)=(6\mu,C-s-12v)\). Direct polynomial subtraction gives, for real \(\theta\),

\begin{equation}
F(s,v+\theta)-F(s,v)=\theta\gamma(s,v)+6\theta(1-\theta)\delta.\label{iv:f13:eq:angular-origin}
\end{equation}

\item On a fixed-radius parameter circle, \(v=ib+\theta\). The final summand is real in the \(\delta\) direction. It is a unitary gauge, equal to \(1\) after exponentiation at both endpoints. On the cut parameter circle its endpoint-trivial unitary path contracts by \(\exp(12\pi i(1-\tau)\theta(1-\theta))\), \(0\leq\tau\leq1\); both endpoint values stay one. The circle quotient of the origin comparison is therefore exactly the \(\gamma\)-translation loop, with all radial terms independent of \(\theta\).

\item For the base deck, since \(\gamma(s+12,v)=\gamma(s,v)-12\delta\),

\begin{equation}
\begin{aligned}
&[F(s+12,v+\theta)-F(s+12,v)]\\
&\qquad-[F(s,v+\theta)-F(s,v)]=-12\theta\delta.
\end{aligned}\label{iv:f13:eq:base-deck}
\end{equation}

\item Thus the two angular lifts differ on the \(Q\)-deck by the unitary gauge \(\exp(-24\pi i\theta)\) in the \(\exp(2\pi i\zeta_2)\) convention, of winding \(-12\). This gauge is the integral clutch of the principal circle bundle, with degree \(-12\). 

\item The second Tate multiplier gives the normal-crossing chart \(XY=Qr\) after \(q=Q^{12}\), since \(q r^{12}=(Qr)^{12}\). Its elementary small resolution has charts

\[
X=Qz,\quad r=zY;\qquad Q=Xw,\quad Y=wr.
\]

\item At a node \(Q=uv\) of the resolved source \(I_{12}\) surface the remaining chart \(uv=Xw\) is resolved by

\[
X=uk,\quad v=kw;\qquad u=Xk,\quad w=kv.
\]

\item These four-variable charts are smooth and separate the central fixed surface from the fixed cusp trace. After deleting the fixed tubes, they give the local orbit charts. The central fixed-sheet normals have opposite weights and product trivial. After Hermitian conjugation of the negative-weight line, their positive-weight sum is \(L\otimes\mathbb C^2\). Its projectivization is the product \(S\times\mathbb P^1\): in a local nonzero frame \(l\), the map is \([lz_1:lz_2]\mapsto[z_1:z_2]\), with inverse \([z_1:z_2]\mapsto[lz_1:lz_2]\); both are independent of the frame. The circle Euler class is \(u+c_1(L)\).
For the compact sheet of \cref{night:P3F.12}, \(K=5F\) and its section pairs with \(F\) to one. Thus \(w_2(TS)=F\bmod2\), and the product projection gives \(w_2(T(S\times S^2))=\pi^*(F\bmod2)\ne0\), since restriction to \(S\times\{p\}\) is its left inverse. The inherited quotient structure is \(\mathrm{spin}^c\), with determinant class \(\pi^*(-K)\).

\item The local resolution carries the displayed circle-line clutch. The monodromy comparison uses the real trace of \cref{night:P3K.7}, the physical/dual-line map of \cref{night:P3K.68}, the analytic-symbol map of \cref{night:P3K.8}, and the normal-framing map of \cref{night:P3K.9}. These maps carry this clutch to the return.

\end{enumerate}
\end{proof}

\begin{theorem}[Spin\(^{c}\) index on the Hopf boundary]\hypertarget{tag-02RP}{}\label{night:P3F.14}
\StatementRecord{night:P3F.14}{proved}{02RP}{\SeriesRef{night:P3F.11}, \SeriesRef{night:P3F.12}, \SeriesRef{iv:correction:P3K.6}}

Let \(S\) be the compact complex fixed surface with normal lines \(L_+,L_-\) of circle weights \(+1,-1\), and put \(a=c_1(L_+)\), \(b=c_1(L_-)\), \(d=c_1(TS)\). For
\[
 \pi:B=\mathbb P(L_+\oplus\overline{L_-})\longrightarrow S,
\]
use the meridian-one hyperplane line \(U\), \(x=c_1(U)\), and the inherited spin\(^{c}\) determinant \(D=\pi^*(d+a+b)\). Its twisted index is
\[
 \int_B e^{D/2}e^x\widehat A(TB)=\chi(S,L_+).
\]
The physical-line application uses the extending map \(U=M^{-1}\) of \cref{night:P3K.68}.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Use the stable complex normal chart with its two weights and
the line \(U\) from the statement. Orient the sphere fibre of
\(B\) so that its circle Euler class \(x\) has integral one. Then

\[
\begin{aligned}
\pi_*(x)&=1,&\pi_*(x^2)&=a-b,\\
\pi_*(x^3)&=a^2-ab+b^2,&p_1(TB)&=\pi^*\bigl(p_1(TS)+(a+b)^2\bigr).
\end{aligned}
\]

\item These follow from the projective-bundle relation with roots \(a,-b\). The stable complex structure inherited from the original two opposite weights has spin\(^{c}\) determinant \(D=\pi^*(d+a+b)\). Indeed the associated normal lines have opposite circle characters, so those characters cancel in their determinant. Apply the index theorem and its associated-symbol formula \cite[Theorem~(2.12), p.~556, and Proposition~(2.17), p.~559]{AtiyahSinger1968IIIE} to the inherited \(\operatorname{Spin}^c(6)\) structure and the twist by \(U\). For the three oriented tangent roots \(u_i\), the Dolbeault-graded alternating spinor character is
\[
 e^{D/2+x}\prod_{i=1}^3(e^{-u_i/2}-e^{u_i/2}).
\]
In the source formula, the Euler class is \(\prod_i u_i\), the index class is \(\prod_i[u_i/(e^{u_i/2}-e^{-u_i/2})]^2\), and its sign \((-1)^3\) cancels the three reversed spinor factors. This gives the degree-six index polynomial

\[
\int_B e^{D/2}e^x\widehat A(TB).
\]

\item Substitution of the four displayed pushforwards gives exactly

\[
\begin{aligned}
\int_S\left(\frac{3d^2-p_1(TS)}{24}+\frac{a^2+ad}{2}\right)
&=\chi(\mathcal O_S)+\frac12\int_S(a^2-a\cdot K_S)\\
&=\chi(S,L_+).
\end{aligned}
\]

\item The equality on the right is the surface specialization of \cite[Theorem~(4.3), pp.~564--565]{AtiyahSinger1968IIIE}, with \(X=S\), \(V=L_+\) and \(p_1(TS)=d^2-2c_2(TS)\). The negative-weight class \(b\) cancels in the displayed pushforward calculation. The calculation uses the inherited spin\(^{c}\) structure and its determinant \(D\). At \(D=0\), its degree-six polynomial specializes to \((4x^3-p_1x)/24\), the integer \(A\) of \cref{night:P3F.11}.

\item For the compact fixed sheet of \cref{night:P3F.12}, \(a=M+nF\), \(\chi(\mathcal O)=1\), \(M^2=-2\), and \(M\cdot K=F^2=M\cdot F=0\). Its index contribution is therefore zero for every such fibre-supported shift. The fixed cusp curve has positive normal line \(\mathcal O(-1)\); its Dolbeault cohomology on \(\mathbb P^1\) is zero in both degrees. These local index inputs enter the real bordism of \cref{night:P3K.7} and the symbol identification of \cref{night:P3K.8}, with the physical/dual-line map of \cref{night:P3K.68}.

\end{enumerate}
\end{proof}

\begin{theorem}[Cyclic descent and the central divisor]\hypertarget{tag-02RQ}{}\label{night:P3F.15}
\StatementRecord{night:P3F.15}{proved}{02RQ}{\SeriesRef{night:P3F.13}, \SeriesRef{iv:correction:P3K.6}}

The cyclic action on the twelve labelled node charts extends by units. Its twelfth iterate is the inverse \(\gamma\) period, including the source translation, and its circle-line winding is \(-12\). The central divisor of its free labelled quotient has multiplicity twelve.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item For the bounded nonzero period units, choose logarithms on the cusp disc and use their twelfth roots in the following multipliers. Put \(\rho=Qr\), \(\zeta=\exp(2\pi i/12)\), \(\eta=\exp(\pi i/12)\), and index the node charts by \(i\in\mathbb Z\), modulo the \(\gamma\) period of length twelve:

\[
X_i=W/\rho^i,\qquad Y_i=\rho^{i+1}/W,\qquad X_iY_i=\rho.
\]

\item The deck map on the dense torus is

\[
D:(Q,i,W)\longmapsto(\zeta Q,i-1,\eta\rho^{-1}W).
\]

\item Consequently its formulas in the node charts are

\[
X'_{i-1}=\eta\zeta^{1-i}X_i,\qquad Y'_{i-1}=\eta^{-1}\zeta^iY_i.
\]

\item Their product is \(\zeta\rho\), the new parameter. The inverse chart formulas are \(X_i=\eta^{-1}\zeta^{i-1}X^{\prime}_{i-1}\) and \(Y_i=\eta\zeta^{-i}Y^{\prime}_{i-1}\). Both maps extend across each node and preserve the opposite circle weights. The deck action is free on the twelve node labels even at \(Q=0\). After twelve iterations the \(W\)-multiplier is \(\eta^{12}\zeta^{-66}\rho^{-12}=\rho^{-12}\), since \(\eta^{12}=\zeta^{-66}=-1\). Accompany each step by the locally defined elliptic translation \(-P/2\); the twelfth step is \(-6P\). Thus the twelfth iterate is the inverse \(\gamma\) period, including its source-translation part. This proves descent on the labelled rank-one charts.

\item On a fixed-radius \(r\)-circle, each factor \(\rho^{-1}\) has angular winding \(-1\). The twelve-step gauge has winding \(-12\). For \(\rho=|\rho|e^{2\pi i\theta}\), the full iterate acts on the angular coordinate \(u=W/|W|\) by \(u\mapsto e^{-24\pi i\theta}u\). In \eqref{iv:f13:eq:base-deck}, the angular coordinate \(u'=\exp(2\pi i\zeta_2)/|\exp(2\pi i\zeta_2)|\) has the same transition. The map \((\theta,u)\mapsto(\theta,u)\) between these angular trivializations commutes with that transition and therefore identifies the two clutched circle bundles. The return comparison uses the real trace of \cref{night:P3K.7}, the line transfer of \cref{night:P3K.68}, the symbol map of \cref{night:P3K.8}, and the normal framing of \cref{night:P3K.9}.

\item The action is free on the twelve labels, so the quotient map is locally an isomorphism at the generic points of the reduced central divisor. Since \(q=Q^{12}\), the order of \(q\) at each such component is twelve. On the outer cusp chart for \(r\ne0\), the order of \(q\) on its reduced central divisor is one. An isomorphism of these charts commuting with \(q\) induces an isomorphism of the corresponding local rings and preserves the order of vanishing of \(q\). The two orders, twelve and one, therefore exclude such an isomorphism. The remaining global complex attachment is recorded in \cref{night:P3K.75}.

\end{enumerate}
\end{proof}

\begin{theorem}[Smooth monodromy of the comb smoothing]\hypertarget{tag-02RR}{}\label{night:P3F.16}
\StatementRecord{night:P3F.16}{proved}{02RR}{\cite[Section 7, equations (7.1)--(7.3), p.~24, Proposition 7.3 and Remark 7.4, pp.~25--26]{Viaclovsky2026Combs}}
For the labelled comb smoothing of \cite[Section~7, equations~(7.1)--(7.3), p.~24, Proposition~7.3 and Remark~7.4, pp.~25--26]{Viaclovsky2026Combs}, let \(s\) be its smoothing parameter. The glued smooth family over a sufficiently small punctured \(s\)-disc is a product by the single-valued radial trivialization constructed below. Its positive parameter loop therefore has identity smooth monodromy.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item The parameter \(s\) is the smoothing parameter of the labelled comb in the cited construction.

\paragraph{Radial trivialization}\hypertarget{tag-01GZ}{}\label{construction-and-proof}

\item Write \(B'=B\setminus\Sigma\) for the base with its critical values removed, and \(\Lambda\) for the fixed integral homology local system in \cite[Section~7, equations~(7.1)--(7.2), p.~24]{Viaclovsky2026Combs}. Every admissible Hodge plane \(\mathcal F_s\) gives the real-linear evaluation isomorphism \[
 \Lambda_{\mathbb R,b}\longrightarrow\mathcal F_s(b)^*,
 \qquad v\longmapsto(\omega\longmapsto\omega(v)).
\] Injectivity follows because a real vector annihilating \(\mathcal F_s\) also annihilates its conjugate, whose direct sum is the whole cohomology space. Both sides have dimension four. Thus evaluation identifies the smooth family on \(B'\) with the fixed bundle \(\mathscr M=\Lambda_{\mathbb R}/\Lambda\). This identification is smooth jointly in \((b,s)\) for every \(s\ne0\), including points near a comb tooth.

\item Choose pairwise disjoint closed discs about the critical values and put \(B^\circ=B\setminus\bigcup\operatorname{int}D_i\). All their collars avoid the comb teeth. The local finite and toric fillings, their periods and their gluing translations are holomorphic on these collars for the entire parameter disc, including \(s=0\). This is the construction in \cite[Proposition~7.3, pp.~25--26]{Viaclovsky2026Combs}: its gluing translations are extended from \(s=0\) by the exact sequence \(0\to\Lambda\to\mathcal L\to\mathcal T\to0\), the vanishing of \(H^1(A_i\times\Delta,\mathcal L)\), and extension of a vector-bundle section from the divisor \(s=0\). Consequently the attaching maps extend smoothly across \(s=0\).

\item Construct single-valued trivializations in \(s\) as follows. Set \(W=\mathscr M|_{B^\circ}\). On each compact filled piece \(\mathcal V_i\to\Delta\), choose smooth horizontal lifts of the two real coordinate vector fields on the parameter disc. The local defining equations have parameter-independent strata; the lifts can be chosen to preserve the base coordinate and be tangent to every boundary collar. On a finite quotient average the lifts over its finite group. On a toric filling patch the lifts on the regular charts; the units vary smoothly with the parameter. Integrate their combination along the radial path \(\tau\mapsto\tau s\), \(0\leq\tau\leq1\). Compactness and a smaller common disc give diffeomorphisms \[
 a_{i,s}:V_{i,0}\longrightarrow V_{i,s},\qquad a_{i,0}=\mathrm{id},
\] smooth jointly in \(s\). In the fixed source of these trivializations, the actual attachments are smooth maps \[
 \varphi_{i,s}:\partial V_{i,0}\longrightarrow\partial_iW,
 \qquad |s|<\epsilon.
\] Their central value is the original attachment, by the prescribed translation extension just described.

\item Put \(g_{i,\tau,s}=\varphi_{i,\tau s}\varphi_{i,0}^{-1}\). This is a smooth family of isotopies beginning at the identity. Its generating vector field is \[
 Z_{i,\tau,s}=(\partial_\tau g_{i,\tau,s})\circ g_{i,\tau,s}^{-1}.
\] Extend it constantly in the radial coordinate of a fixed collar of \(\partial_iW\), multiply by a cutoff which is one at the boundary and zero at the inner edge, and extend by zero on the rest of \(W\). The collars are disjoint. Integrating their sum gives a smooth family \(K_s\in\operatorname{Diff}(W)\), with \[
 K_s|_{\partial_iW}=g_{i,1,s},\qquad K_0=\mathrm{id}.
\] These maps glue to the \(a_{i,s}\), because \(K_s\varphi_{i,0}=\varphi_{i,s}\) on each common boundary. We have therefore constructed an actual smooth isomorphism of bundles \[
 X_0\times\Delta^*\longrightarrow\mathcal X|_{\Delta^*}.
\] The glued map restricts to \(K_s\) on \(W\) and \(a_{i,s}\) on each filling. Its inverse restricts to \(K_s^{-1}\) and \(a_{i,s}^{-1}\); the identity \(K_s\varphi_{i,0}=\varphi_{i,s}\) makes these inverse pieces agree on the same collars. Every piece depends smoothly on the complex number \(s\). The isomorphism is single valued around the positive parameter circle, so its return is the identity. Its sphere clutch represents zero in \(\Theta_7\), since the identity clutch extends by the identity across the two discs. Any other connection on the same bundle has isotopic return: interpolating connections produces a smooth isotopy of their holonomies. This gives the claimed monodromy for the comb parameter \(s\).

\end{enumerate}
\end{proof}

\begin{theorem}[Pages for coprime logarithmic multiplicities]\hypertarget{tag-02RS}{}\label{night:P3F.17}
\StatementRecord{night:P3F.17}{proved}{02RS}{\SeriesRef{night:P3F.10}, \SeriesRef{iv:correction:P3F.25}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.11}, \SeriesRef{iv:correction:P3K.6}; \cite[Section 2.1, equations (2.12)--(2.17), pp.~4--6; Theorem 3.2, p.~7]{Viaclovsky2026Log}}

For positive integers $k,l$ with coprime multiplicities $(3k,4l)$, use the reference cusp fan and the regular-binding boundary marking of \cref{night:P3F.10}. The resulting page has degree $12kl$, Euler characteristic $12kl$, signature $-8kl$, section-line square $-2kl$ and relative Pontryagin pairing $-24kl$.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Put \(m=3k\), \(n=4l\), with \(\gcd(m,n)=1\), and use the sphere logarithmic data of \cite[Theorem~1.1, p.~1; Proposition~2.3, pp.~5--6]{Viaclovsky2026Log}. The regular-fibre page of the circle quotient has base genus \((mn-m-n+1)/2\), degree \(d=mn=12kl\) over the original elliptic base, and its sectioned elliptic completion has precisely \(d\) fibres of type \(I_1\). Its invariants are \[
 \chi(\mathcal O)=kl,\quad \sigma=-8kl,\quad
 h(P)=2kl,\quad (aP)\cdot O=kl(a^2-1)
\] for every nonzero integer \(a\). For the actual circle line on a page disjoint from the fixed sphere, with the boundary marking of \cref{night:P3F.10}, \[
 s_\delta=-2kl,\qquad p_{\rm rel}=-24kl.
\] These page data enter the real trace of \cref{night:P3K.7}, with the line transfer of \cref{night:P3K.68}, symbol map of \cref{night:P3K.8}, and normal framing of \cref{night:P3K.9}. The higher-family application is \cref{iv:correction:P3F.25}. The full signed parameter and framing comparison is the explicit construction of \cref{night:P3K.11}; its U and M characteristic pairs are related there by the extending line duality.

\paragraph{Covers and characteristic classes}\hypertarget{tag-02YT}{}\label{proof}

\item The source uses the rational elliptic surface, section \(P\), line \(\mathcal O(P-O)\), and cusp of \cref{night:P3F.10}. Its finite caps are the further root pullbacks of the degree-three and degree-four good reductions. The generators act on the invariant real circle coordinate \(\psi\) by \(n_i/m_i\), with \(\gcd(n_i,m_i)=1\); see \cite[Proposition~2.3 and equations~(2.12), (2.13), (2.16)--(2.17), pp.~4--6]{Viaclovsky2026Log}. Since \(\psi(\delta)=0\), no nonidentity finite deck element can be cancelled by the \(\delta\)-circle. Thus the circle has no new stabilizers in these caps. The cusp orbit is the same relative product constructed in \cref{night:P3F.9}.

\item After quotienting by this circle, the two base solid tori have Seifert multiplicities \(m,n\). The source's sphere condition is the integral equation \(m_1n_0+m_0n_1=\pm1\); its meridian relation matrix is unimodular. The two solid tori therefore glue to \(S^3\), with the weighted circle fibration of weights \(m,n\), with the sign of its orientation fixed by that equation. A regular binding has a page described by \(b^m-a^n=1\). The weighted radial map is \((\alpha,\beta)=(\rho^m a,\rho^n b)\), with \(\beta^m-\alpha^n=\rho^{mn}>0\). Its inverse is \(\rho=(\beta^m-\alpha^n)^{1/(mn)}\), \(a=\alpha/\rho^m\), \(b=\beta/\rho^n\), using the positive real root. Its map to the weighted base has degree \(mn\), ramification indices \(m,n,mn\) at the two exceptional values and the chosen regular binding value. Riemann--Hurwitz gives \(2-2g=m+n-mn+1\).

\item Choose the binding away from all three critical values. The root indices at the original \(IV^*\) and \(III\) fibres are multiples of their good-reduction indices, so their relatively minimal pullbacks are smooth. The original nodal fibre is unramified and has \(d\) preimages. Thus the elliptic completion has \(d\) positive nodes and no reducible fibres. Its Euler number is \(d\), its holomorphic Euler characteristic is \(d/12=kl\), and its signature is \(-2d/3=-8kl\). Height pulls back by \(d\), giving \(h(P)=d/6=2kl\). Shioda's formula, with zero reducible-fibre corrections, gives \(2kl a^2=2kl+2(aP)\cdot O\). In particular \(P\cdot O=0\). The section line square is \((P-O)^2=-2\chi-2P\cdot O=-2kl\).

\item The actual page may be chosen disjoint from the fixed sphere by the same phase choice as \cref{night:P3F.10}. Its affine elliptic torsor is smoothly translation-trivial over the base with boundary. The normalized fibrewise Picard point of the circle line is \(P\), and a change of this trivialization changes its line by a base pullback; such a class vanishes on this base. The boundary first Chern class is zero, so the relative square is independent of its relative lift, by the displayed boundary cup-product calculation in \cref{night:P3F.10}. The relative tangent framing comparison there, and signature additivity on capping the regular elliptic boundary, give \(p_{\rm rel}=3\sigma=-24kl\).

\end{enumerate}
\end{proof}

\begin{theorem}[Degree-four pages of two logarithmic constructions]\hypertarget{tag-02RT}{}\label{night:P3F.18}
\StatementRecord{night:P3F.18}{proved}{02RT}{\SeriesRef{night:P3F.2}; \cite[Lemmas 2.1--2.2, pp.~3--5; equation (2.8), p.~5; Lemma 3.2, pp.~7--8; equations (3.11)--(3.14), p.~8]{Viaclovsky2026Two}; \cite[Proposition 2.1 and equation (2.3), pp.~3--4; Proposition 2.12, pp.~7--8; Definition 3.7, p.~10]{LiuRollenske2026}}
Use the two one-logarithmic constructions, source point lines \(M=P-O\), translations by \(-2P\), scalar linearizations and order-four finite caps listed below from \cite[Lemmas~2.1--2.2, pp.~3--5, equation~(2.8), p.~5, and Section~3.3, p.~8]{Viaclovsky2026Two} and \cite[Proposition~2.1 and equation~(2.3), pp.~3--4, Proposition~2.12, pp.~7--8, and Definition~3.7, p.~10]{LiuRollenske2026}. Their regular-binding pages have degree-four covers of the source base. The Viaclovsky page has twelve \(I_1\) fibres; the Liu--Rollenske page has four \(II\) fibres and four \(I_1\) fibres. Both sectioned completions have \(\chi(\mathcal O)=1\), signature \(-8\), \(h(P)=2\) and \((P-O)^2=-2\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item The cited constructions have the following source equations, point lines, translations and finite caps.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Construction
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source fibres
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Defining section and translation
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Finite cap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Regular-binding elliptic page
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Viaclovsky 2609.33785 & \(III^*,I_1,I_1,I_1\) & \(P=(0,1)\) on \(y^2=x^3+tx+1\), \(M=P-O\), translation \(-2P\) & order four & degree four, base genus zero, twelve \(I_1\) \\
Liu--Rollenske 2609.33826 & \(III^*,II,I_1\) & \(P=(-t^2,it^3)\) on their displayed Weierstrass model, \(M=P-O\), translation \(-2P\) & order four & degree four, base genus zero, four \(II\) and four \(I_1\) \\
\end{longtable}

For either source, the specified Hom section has fibre map
\(\phi_p:M_{p+2P}\longrightarrow M_p\).
In local frames write \(\phi_p(e_{p+2P})=a(p)e_p\).
Away from its zero fibre the suspension and its inverse are
\[
 (p,z)\longmapsto(p-2P,\lambda a(p-2P)z),\qquad
 (p,z)\longmapsto(p+2P,z/(\lambda a(p))).
\]
Their compositions are the identity; this fixes the translation
sign in both rows and retains the actual line coefficient.

\item Both primitive sections have height \(1/2\) and are disjoint from \(O\), as follows from the \(E_7\) entry in \cref{night:P3F.2}. The first source chooses its scalar linearization to vanish at one nodal fibre; the other two nodal fibres have rank-one torus fillings. The second source chooses the linearization to vanish at its nodal fibre and leaves the \(II\) fibre as the product cusp with an elliptic factor; its sole logarithmic cap is the order-four cap at \(III^*\).

\item For either source, quotienting its finite cap by the \(\delta\)-circle gives a Seifert solid torus of multiplicity four. The meridian of the other solid torus has multiplicity one: the source twist has primitive invariant circle coordinate equal to one. The resulting Seifert \(S^3\) has weights \((1,4)\). Its regular-binding page is a disc. Its compactification maps with degree four to the source base, branched only at the order-four value and the regular binding. Thus \(III^*\) has good reduction and the remaining source critical values have four unramified preimages each. This proves the last column, including the four cuspidal fibres in the Liu--Rollenske case.

\item The Euler number is twelve in both cases, since \(e(II)=2\) and \(e(I_1)=1\). Consequently their sectioned page completions have \(\chi(\mathcal O)=1\), \(\sigma=-8\), \(h(P)=2\), and no reducible fibres. Therefore \(P\cdot O=0\), \((P-O)^2=-2\), and \((aP)\cdot O=a^2-1\). These computations give the two sectioned pages and their line classes. The remaining global attachments are recorded in \cref{night:P3K.75}.

\end{enumerate}
\end{proof}

\begin{theorem}[Fundamental-group quotients of the Type B and Type C attachments]\hypertarget{tag-02RU}{}\label{night:P3F.19}
\StatementRecord{night:P3F.19}{proved}{02RU}{\cite[Lemma 7.1 and Theorem 7.2, pp.~40--41, arXiv v1]{Yang2026}}
For the Type B and Type C attachments of \cite[Theorem 7.2,
pp.~40--41, arXiv v1]{Yang2026}, the boundary
presentation has the surjective quotient maps to \(\mathbb Z/2\)
and \(\mathbb Z/3\) constructed below, for every admitted twist.
These maps obstruct a homeomorphism of either family member with
\(S^6\).  The complete source presentation and the canonical exact
groups are Yang's cited theorem.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Use the full finite and cusp attaching presentation in the cited
Theorem 7.2.  Its finite multiplicities are \((m_1,m_2)=(4,6)\)
and \((3,6)\), respectively.  Put \(g=\gcd(m_1,m_2)\).
\item Kill every fibre loop, send the two finite meridians to
\(1,-1\in\mathbb Z/g\), and send the cusp meridian to zero.
Every semidirect relation holds.  A finite power relation has fibre
translation on its other side, so it maps to zero because \(g\mid m_i\).
The cusp relation also has only its meridian and fibre translations,
and the sphere relation maps to \(1-1+0=0\).  Thus this defines a
map of the complete boundary presentation, and it is onto because
the first meridian maps to one.
\item A homeomorphism induces an isomorphism on fundamental groups.
The displayed nontrivial quotients therefore exclude a homeomorphism
to the simply connected \(S^6\).  For the canonical twists the
exact groups \(\mathbb Z/2\) and \(\mathbb Z/3\) are already
the conclusion of Yang's cited theorem.
\end{enumerate}
\end{proof}

\begin{lemma}[The integral specialization of the two-period cusp]
\hypertarget{tag-01UU}{}\label{iv:rank_two_specialization}
\StatementRecord{iv:rank_two_specialization}{proved}{01UU}{\cite[Lemma 7.4, pp.~18--19, cusp clause]{Engel2026}; \cite[Propositions 2.7--2.8, pp.~4--6]{Wang2026}}
For each unit-square, one-component rank-two Mumford filling used in
\cref{night:P3F.20,night:P3F.21}, the integral specialization
isomorphism has the explicit generators and unit-preserving family
map constructed below.  Its cross generator is the Chern class of
the actual Cartier line with period coefficient
\(z_1^{\nu_2}z_2^{\nu_1}q^{\nu_1\nu_2}\).
The existence of the integral isomorphism is the cited local result;
this proof supplies the explicit form required by the present
attachments.  Writing its central fibre as \(W\), its cohomology is
free with ranks
\[
                 (b_0,b_1,b_2,b_3,b_4)=(1,2,4,2,1).
\]
The assertion retains the holomorphic units in both actual period maps.
\end{lemma}
\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item On the actual punctured local model the periods have the form
\[
 H(z_1,z_2,q)=(q u_1(q)z_1,u_2(q)z_2,q),\qquad
 G(z_1,z_2,q)=(u_3(q)z_1,q u_4(q)z_2,q),
\]
where the four \(u_i\) are holomorphic units on a disc.  Choose their
holomorphic logarithms \(L_i\) there and replace \(u_i\) by
\(\exp(tL_i)\), \(0\leq t\leq1\).  This defines an actual family
of the same toric period quotients, including their central fibres.
The period valuations and fan are unchanged.  On a sufficiently
small closed \(q\)-disc, the \(L_i\) and all their \(t\)-derivatives
are bounded.  The two \(\log|q|\) diagonal terms therefore dominate
the bounded matrix of unit terms uniformly in \(t\).  The usual
closed period parallelogram is a bounded fundamental region in
logarithmic coordinates.  Adding its finitely many toric faces gives
a compact fundamental region over the closed disc.  The local
equations remain \(q=x_0x_1x_2\), and all changes of chart depend
smoothly on \(t\).

\item This unit deformation gives the required morphism of
specialization diagrams, as follows.  In a toric chart take the lift
of \(\partial_t\) that holds its three monomial coordinates fixed.
It preserves \(q\) and every branch stratum.  Patch these local lifts
with a smooth partition of unity on the actual quotient.  Their
projections are all \(\partial_t\), their \(q\)-derivatives are zero,
and each is tangent to every branch through its domain; these three
properties survive the patching.  Compactness of the preceding
fundamental regions makes the resulting vector field complete for
\(0\leq t\leq1\).  Its flow is an invertible, \(q\)-preserving,
stratum-preserving map from the unit-free family to the actual
family.  The inverse is the backwards flow.  It identifies the
central cohomology, the nearby cohomology, their monodromies, and
the specialization maps, since it is a map of the entire families
over the disc.  Thus the following integral computation transports
through an actual family map.

\item We use the antidiagonal unit-square triangulation.  For the
other diagonal the explicit character map
\((z_1,z_2,q)\mapsto(z_1,z_2^{-1},q)\), together with replacement
of the second period generator by its inverse, carries its fan to
this one.  This monomial map extends on the corresponding toric
charts and its inverse is the same formula.  In the unit-free model
the normalization of \(W\) is the smooth toric surface with cyclic
rays
\[
 r_0=(1,0),\ r_1=(0,1),\ r_2=(-1,1),\quad
 r_3=-r_0,\ r_4=-r_1,\ r_5=-r_2.
\]
Consecutive rays have determinant one and
\(r_{i-1}+r_{i+1}=r_i\).  Consequently its six boundary curves
\(D_i\) have square \(-1\).  Opposite curves are identified by
the actual period translations.  There are three normalized double
curves and two normalized triple points.  The dual complex is the
one-vertex, three-edge, two-triangle triangulation of \(T^2\).

\item Here are all the integral differentials in the normalization
complex.  In degree zero its terms are
\(\mathbb Z\to\mathbb Z^3\to\mathbb Z^2\), with matrices
\[
 0,\qquad
 C_0=\begin{pmatrix}1&-1&1\\-1&1&-1\end{pmatrix}.
\]
The rows are the boundaries of the two oriented triangles.
The Picard group of the normalization is \(\mathbb Z^6\) modulo
the two character relations.  Subtracting the unique character
with prescribed values on \(r_0,r_1\) sets \(a_0=a_1=0\);
\((a_2,a_3,a_4,a_5)\) is an integral basis.  The degree on
\(D_i\) is \(a_{i-1}+a_{i+1}-a_i\).  Hence opposite-curve
restriction in degree two is exactly
\[
 C_2=\begin{pmatrix}
 -1&1&-1&1\\
  1&-1&1&-1\\
 -1&1&-1&1
 \end{pmatrix}:\mathbb Z^4\longrightarrow\mathbb Z^3.
\]
In degree four the only term is \(\mathbb Z\) from the
normalization.  Both displayed nonzero matrices have rank one
and a unit Smith invariant.  Thus their kernels and cokernels
are free.  Local exactness of the normalization complex is the
augmented simplex on the branches of \(x_0x_1x_2=0\); this also
specifies its maps at the two triple points.

\item The nonzero normalization spectral-sequence terms are in
columns \(0,1,2\) and even rows \(0,2,4\).  A differential of
length two has odd-row target, and one of length at least three
has column beyond two.  Every higher differential is therefore
zero.  The free terms in each total degree have no torsion
extension, giving exactly \((1,2,4,2,1)\).  We next determine the
integral image of specialization; these ranks alone would not
determine its index.

\item Choose a real positive nearby \(q\), write
\(\tau=\log q/(2\pi i)\), and parametrize the unit-free torus by
\[
 z_i=\exp(2\pi i(t_i+\tau s_i)),\qquad
 (s_i,t_i)\in\mathbb R^2/\mathbb Z^2.
\]
Put \(a_i=ds_i\) and \(b_i=dt_i\) as integral cohomology
classes.  A positive \(q\)-loop changes the marked period by one
angular cycle; its pullback action is
\[
                   T(a_i)=a_i,\qquad T(b_i)=b_i+a_i.
\]
Direct expansion in the ordered exterior basis gives the following
integral bases of the invariant lattices:
\[
\begin{array}{c|l}
0&1\\
1&a_1,a_2\\
2&a_1a_2,\ a_1b_1,\ a_2b_2,\ a_1b_2+a_2b_1\\
3&a_1a_2b_1,\ a_1a_2b_2\\
4&a_1b_1a_2b_2.
\end{array}
\]
For example the two nontrivial degree-two equations require the
coefficient of \(b_1b_2\) to vanish and the two cross coefficients
to be equal.  Their coefficients are units, so this is an integral
basis, with no saturation factor.

\item The identity map of the valuation lattice refines the square
fan to the stated triangulation.  The corresponding toric maps,
with their unchanged period characters, give an actual morphism
from this family to the fibre product of the two nodal elliptic
families.  It is the identity on each nearby torus.  On the central
fibre it gives \(W\to C\times C\), where
\(C\) is the nodal rational curve.  The loop around its normalized
ends gives \(H^1(C;\mathbb Z)\); the pullback of that generator
specializes to \(a_i\).  On each factor choose a smooth point of
\(C\).  Smoothness at that point gives a section on a smaller
disc by a local submersion coordinate; its image is a Cartier
divisor on the total nodal family.  The inverse divisor line
restricts to \(\mathcal O_C(-p)\).  Its specialization has
degree \(-1\) in the complex orientation.  Since the complex
orientation of \(t_i+\tau s_i\) is \(dt_i\wedge ds_i\), its
Chern class in the present marking is exactly \(a_ib_i\).
The actual pullbacks of these two lines therefore give the second
and third degree-two generators.  Cup products already give
\(a_1a_2\), both degree-three generators up to the displayed
exterior signs, and the degree-four generator with coefficient one.

\item We construct the remaining cross class with its full
equivariance.  On the lattice \(\mathbb Z^2\) put
\[
       \phi(v)=v_1v_2,\qquad
       B=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Interpolate \(\phi\) affinely on every unit triangle.  Each
triangle is unimodular, so this interpolation has integral
linear coefficients on its height-one cone.  The ray coefficients
\(-\phi(v)\) define a locally finite toric Cartier divisor on
the infinite model, and thus an invertible line there.  For every
period vector \(\nu\in\mathbb Z^2\), the exact identity is
\[
 \phi(v+\nu)-\phi(v)=v^{\mathsf T}B\nu+\nu_1\nu_2.
\]
The line lift of that period is
\[
 (z_1,z_2,q,w)\longmapsto
 (q^{\nu_1}z_1,q^{\nu_2}z_2,q,
      z_1^{\nu_2}z_2^{\nu_1}q^{\nu_1\nu_2}w).
\]
On each toric chart the preceding height identity identifies the
source Cartier frame with the target Cartier frame; in those
frames its coefficient is one.  It therefore extends and is
invertible across the central boundary.  The complete cocycle
identity is
\[
 m_\nu(q^\mu z,q)m_\mu(z,q)=m_{\nu+\mu}(z,q),\qquad
 m_\nu=z^{B\nu}q^{\nu_1\nu_2},
\]
because
\(\mu^{\mathsf T}B\nu+\phi(\mu)+\phi(\nu)
=\phi(\mu+\nu)\).  Hence this is an actual descended line on
the whole toric quotient, including \(W\).

\item Its Chern class on the nearby torus is explicit.  The norm
\[
 |w|\exp\!\bigl(\pi\operatorname{Im}(\tau)
                      s^{\mathsf T}Bs\bigr)
\]
is invariant under the full line-period action.  The resulting
unitary coefficient at \(s\mapsto s+\nu\) is
\(\exp(2\pi i\nu^{\mathsf T}Bt)\).  In this unitary frame the
connection
\[
 \mathcal A=-2\pi i\,s^{\mathsf T}B\,dt
\]
has exactly the required transformation
\(\mathcal A(s+\nu)=\mathcal A(s)-m_\nu^{-1}dm_\nu\).
With \(c_1=(i/2\pi)F_{\mathcal A}\) its first Chern class is
\[
                a_1b_2+a_2b_1.
\]
This gives the last degree-two generator with coefficient one.
Every displayed invariant generator is therefore the specialization
of an actual central cohomology class.  The source and target are
free of the same ranks already computed, so this surjection is an
integral isomorphism in every degree.  Transport by the complete
unit-deformation flow in steps 1--2 proves the assertion for the
two original filled families, with their actual unit factors.
\end{enumerate}
\end{proof}

\begin{theorem}[Primitive fillings and the OS49 page]\hypertarget{tag-02RW}{}\label{night:P3F.20}
\StatementRecord{night:P3F.20}{proved}{02RW}{\SeriesRef{night:P3F.1}, \SeriesRef{night:P3F.21}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3K.65}, \SeriesRef{iv:rank_two_specialization}; \cite[Theorem 1.1, p.~2; Propositions 2.7--2.8, pp.~4--6; Sections 4--6, pp.~9--15]{Wang2026}}
For Wang's threefold, the primitive \(I_2\) filling has the
coordinate and specialization maps below, and its physical
line circle has isotropy \(\mathbb Z/2\) on the pinching locus.
The global conclusions \(\pi_1=0\) and
\(H_2=H_3=\mathbb Z/2\) are
\cite[Theorem 1.1, p.~2; proof in Sections 4--6, pp.~9--15]{Wang2026}.
The comparison retains the specified primitive filling and the
component-supported OS49 application stated in the proof.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Wang's cited construction uses source configuration
\(IV^*,I_2,I_1,I_1\), line \(M=\mathcal O(P-O)\), translation
by \(-6P\), and one order-three logarithmic cap.  Its topology is
the cited theorem.  Its nonzero \(H_2\) obstructs a homeomorphism
to \(S^6\) by the induced map on integral homology.
\item Use the local periods and primitive coordinate change of
\cite[Lemma~2.6 and Proposition~2.7, pp.~4--5]{Wang2026}:
\[
h(z,v)=(q^2c_1z,qc_2v),\qquad
g(z,v)=(c_3z,\lambda c_4v),
\]
where the \(c_i\) are holomorphic units and the second generator
is the original lift multiplied by \(h^3\).  The invertible
monomial map
\[
 (z,v)\longmapsto(x,y)=(v,v^2/z),\qquad
 (x,y)\longmapsto(z,v)=(x^2/y,x)
\]
sends the exponent \((2,1)\) to \((1,0)\).  The zero-exponent
period multiplies \(y\) by \(\lambda^2c_4^2/c_3\), retaining
its strict contraction.  The ray fan therefore gives the
one-component primitive rank-one collapse.  Its surviving one-cell
and its two-cell both have coefficient one.  The other rank-one
filling has the same primitive collapse; the unit-bearing rank-two
filling has the full specialization morphism of
\cref{iv:rank_two_specialization}.  These maps give the local comparison with the stated integral indices.
\item On the angular two-torus, the physical line circle is
\(\theta\mapsto(0,\theta)\), and the pinched circle is
\(a\mapsto(2a,a)\), both modulo \(\mathbb Z^2\).
Their intersection is obtained from \(2a\in\mathbb Z\):
\(a=0,1/2\) modulo one.  The physical line circle therefore has
exact stabilizer \(\{0,1/2\}\cong\mathbb Z/2\) on that
pinching locus.  This follows from the actual primitive collapse,
so the order-two isotropy is retained in further orbit comparisons.
\item For the component-supported OS49 source with \(Q=3P\),
the regular-binding degree-three page has three \(II\) and three
\(I_2\) fibres.  Thus \(\chi(\mathcal O)=1\), \(\sigma=-8\),
\(h(P)=1/2\), and the reducible-fibre correction is \(3/2\).
The height formula gives \(P\cdot O=0\).  Its actual
component-permuting translation and positive-fan page are carried
through \SeriesRef{night:P3F.31} and \SeriesRef{night:P3F.32}, giving index zero.
The complete native closing and ruling map in \cref{night:P3K.65}
gives negative-fan class \(-3\) for \(\lambda=r^3\) and
\(-1\) for the constructed shorter loop \(\lambda=w\).
The component-supported comparison consists of this degree-three
page, its component-permuting translation, and the two displayed
native closing maps. The remaining source attachments are recorded
in \cref{night:P3K.75}.
\end{enumerate}
\end{proof}

\begin{theorem}[The \(I_7+III+2I_1\) sphere family]\hypertarget{tag-02RX}{}\label{night:P3F.21}
\StatementRecord{night:P3F.21}{proved}{02RX}{\SeriesRef{night:P3F.10}, \SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.23}, \SeriesRef{iv:correction:P3F.25}, \SeriesRef{night:P3F.7}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{iv:rank_two_specialization}, \SeriesRef{night:P3K.68}; \cite[Proposition 3.4, p.~204]{Miranda1990}; \cite[Theorem 8.6, table (8.16), Proposition 8.12, pp.~228--231]{Shioda1990}; \cite[table of $\Theta_n/bP_{n+1}$ and Theorem 5.1, p.~512]{KervaireMilnor1963}}
Let \(S\to\mathbb P^1\) be the rational elliptic surface
\(I_7+III+I_1+I_1\) with the Weierstrass equation below, and let
\(G=(1+4t,12\sqrt3\,t^2)\) be its Mordell--Weil generator.
Choose the nodal zero \(t_c=t_-\)
of the linearization. With
\[
 M=\mathcal O_S(7G-O),\qquad Q=2G,
\]
use the primitive rank-one fillings, the unit-square two-period cusp fan,
and the order-four affine cap constructed in the proof. They give a proper
holomorphic family with fibres diffeomorphic to the standard \(S^6\),
parametrized by \(r\) with \(\lambda=r^4\) in the common strict contraction
domain. Its regular-binding page has
\(s_\delta=-14\) and \(p_{\rm rel}=-72\), and the physical line circle
is semifree through the entire \(I_7\) filling.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The source and its primitive section}\hypertarget{tag-0009}{}\label{an-explicit-rational-elliptic-surface-and-primitive-section}

\begin{enumerate}

\item Put \[
 f=1+8t+40t^2+48t^3,\qquad
 g=1+12t+84t^2+280t^3+504t^4,
\] and take the minimal regular model of \[
 y^2=x^3-3f(t)x+2g(t).
\] The exact identity \[
 g^2-f^3=-1728t^7(64t^2+13t+2)
\] gives \(I_7\) at zero, simple nodal fibres at \(t_\pm=(-13\pm7i\sqrt7)/128\), and \(III\) at infinity. At infinity the minimal Weierstrass vanishing orders of \((a_4,a_6,\Delta)\) are \((1,2,3)\). At zero \(a_4,a_6\) are units and the discriminant has order seven. The other two discriminant roots are distinct and have unit \(a_4\). These discriminant and Weierstrass orders give the stated Kodaira types and exhaust the singular fibres.

\item The point
\[
 G=(1+4t,12\sqrt3\,t^2)
\]
satisfies the equation. Its polynomial coordinates are disjoint from the zero
section; at infinity their minimal coordinates are
\((q_\infty^2x,q_\infty^3y)=(q_\infty^2+4q_\infty,12\sqrt3\,q_\infty)\),
where \(q_\infty=1/t\). Near the node at zero, choose the square roots with
\(\sqrt f(0)=1\) and \(\sqrt{x+2\sqrt f}=\sqrt3\) at the node, and put
\[
 b_\pm=y\pm(x-\sqrt f)\sqrt{x+2\sqrt f},\qquad
 b_+b_-=2(g-f\sqrt f).
\]
These are analytic branch coordinates because their differentials at the
node are independent. The right side has order seven in \(t\). Substitution
of \(G\), using \(\sqrt f=1+4t+12t^2+O(t^3)\), gives orders two and five,
with leading coefficient \(24\sqrt3\) on the order-two branch.
Thus \(G\) meets component two after choosing the cyclic component orientation
of \(I_7\). At infinity it meets the singular point of the minimal Weierstrass
fibre, and hence the nonidentity component of \(III\).

\item The height formula of \cite[Theorem~8.6, equation~(8.12) and table~(8.16), pp.~228--230]{Shioda1990} gives \[
 h(G)=2-\frac{2(7-2)}7-\frac12=\frac1{14}.
\] The root rank is \(6+1=7\), so Shioda--Tate gives Mordell--Weil rank one. There is no torsion: the possible local contributions, multiplied by fourteen, are \(0,12,20,24\) from \(I_7\) and \(0,7\) from \(III\). Their sums never equal twenty-eight, and their maximum thirty-one is below fifty-six. Thus none can equal \(28+28R\cdot O\), as a nonzero torsion section would require. The unimodularity of the rational elliptic surface's Néron--Severi lattice then gives primitive height \(1/14\). Thus \(G\) is a generator.

\item The elliptic addition law gives \[
 x(7G)=-\frac{140t^3-609t^2-420t+92}{(t+10)^2}.
\] Its numerator is nonzero at \(t=-10\). The height formula gives \((7G)\cdot O=1\): its \(I_7\) contribution is zero and its \(III\) contribution is \(1/2\). The displayed pole therefore locates the whole intersection at the ordinary fibre \(t=-10\), with intersection multiplicity one. The fibre at \(t=-10\) is smooth, since the displayed discriminant is nonzero there.

\paragraph{The linearization and local fillings}\hypertarget{tag-034X}{}\label{the-linearization-and-every-local-filling}

\item Write \(R=7G\) and \(Q=2G\). Translation acts trivially on the Picard group of degree zero of a smooth elliptic fibre, so \[
 L=\operatorname{Hom}(t_Q^*M,M)
\] is vertical. At \(I_7\), \(R\) is in the identity component, hence \(M\) has degree zero on every component; translating by \(Q\) preserves this multidegree. At \(III\), \(Q\) is in the identity component and preserves every component. Thus \(L\) has zero degree on every fibre component. The kernel of the component intersection matrix is generated by the full fibre, so \(L=\pi^*\mathcal O_{\mathbb P^1}(d)\).

\item Intersecting its divisor \(R-O-(R-Q)+(-Q)\) with \(O\) gives \[
 d=1+1-1+0=1.
\] Here \((5G)\cdot O=1\) and \((2G)\cdot O=0\), obtained directly from the same height formula and the component classes \(2n\pmod7\), \(n\pmod2\). Consequently \(L=\mathcal O(F)\). The data
\((S\to\mathbb P^1,M,t_Q)\) therefore satisfy
\cite[Remark~8.5, p.~24]{Engel2026} with effective base divisor \([t_c]\).
The bundle map covers \(-Q\), as in
\cite[Definition~2.3, p.~5]{Engel2026}.

\item Choose a section of \(L\) whose divisor is the full fibre at
\(t_c=t_-\). It gives a lift of translation by \(-Q\) on \(M^\times\)
away from that fibre. Multiply the lift by \(\lambda\). With a Hermitian
metric, its operator norm is bounded on each compact base region; the
linearization vanishes along the chosen fibre. Choose the common scalar
bound so that \(0<|\lambda|\) makes this norm strictly less than one,
as in \cite[Proposition~2.4 and its proof, p.~5]{Engel2026}.
The norm decreases along every positive iterate and increases along every
negative iterate. A compact norm annulus gives a fundamental domain over
the compact regular-base region. The quotient has smooth two-torus fibres.

\item At the chosen scalar-zero \(I_1\), the local construction of \cite[Propositions~2.7--2.8, pp.~6--7]{Engel2026} applies to the two torus periods with valuation vectors \((1,0)\) and \((0,1)\). The unit-square triangulation along a diagonal has unimodular cones. The affine toric charts are \(q=z_0z_1z_2\), and the two periods identify the opposite sides of one hexagonal component. This gives a smooth total space and a proper one-component rank-two Mumford filling. Its reduced fibre normalizes to \(dP_6\), has three double curves and two triple points, and has Euler number two.

\item At the other \(I_1\), the exponent vectors are \((1,0)\) and \((0,0)\), with the zero-exponent period contracting by a scalar multiple of \(\lambda\). Its quotient first makes the second factor an elliptic curve. The rays \((j,1)\), \(j\in\mathbb Z\), give the standard smooth rank-one filling with equation \(xy=q\); one period shifts \(j\) by one. It has one component, an elliptic ruled normalization, and Euler number zero.

\item At \(I_7\), the section \(R\) lies in the identity component and
\(Q\) meets component four. In a Tate coordinate and a frame of \(M\)
of degree zero on every component, the periods are
\[
 \alpha:(z,v)\longmapsto(q^7u_1z,u_2v),\qquad
 \beta:(z,v)\longmapsto(q^{-4}u_3z,\lambda u_4v),
\]
where every \(u_i\) is a holomorphic nonzero unit. Put
\[
 \zeta=\alpha^{-1}\beta^{-2},\qquad \kappa=\alpha^4\beta^7,
 \qquad \alpha=\zeta^7\kappa^2,\qquad \beta=\zeta^{-4}\kappa^{-1}.
\]
The generator matrix \(\left(\begin{smallmatrix}-1&4\\-2&7\end{smallmatrix}\right)\)
and its inverse \(\left(\begin{smallmatrix}7&-4\\2&-1\end{smallmatrix}\right)\)
have determinant one. The valuation vectors of \(\zeta,\kappa\) are
\((1,0),(0,0)\). Their line multipliers are
\(u_2^{-1}\lambda^{-2}u_4^{-2}\) and
\(u_2^4\lambda^7u_4^7\), respectively. The second is uniformly contracting.
The ray fan from the preceding rank-one model therefore gives one primitive
component, with the same charts, properness, Hausdorff property and Euler
number zero. The identity on \((z,v)\), together with the two inverse period
formulas, identifies the quotients by the two generating pairs.

The linearization is invertible on this entire elliptic neighbourhood.
Thus the filling is also the quotient of the smooth total line complement
\(M^\times\) by the contracting lift of \(-Q\). At each source node it has
charts \(xy=q\) times \(\mathbb C^*\), and translation permutes the seven
components and nodes cyclically. The integral period change identifies
these charts with the primitive toric model, preserving their source
elliptic map.

\item At \(III\), take the fourth-root base change. The relatively minimal elliptic surface has good reduction; the section \(R\) specializes to the nonzero two-torsion point and \(Q\) to zero. The pulled-back degree-zero line and its nonvanishing linearization therefore give a smooth family of two-tori across the root origin. The order-four linear deck action is the homology matrix displayed below. Its affine translation is \(\ell/4\), where \[
 \ell=(1,-1,4,0)^t.
\] The invariant covector \(\psi\) evaluates to one on \(\ell\). Hence the \(j\)-th power of the action changes the invariant real circle coordinate by \(j/4\); it has no fixed point for \(1\leq j\leq3\). The quotient is smooth and has a reduced bielliptic central surface of multiplicity four.

\item Its punctured identification is the explicit logarithmic translation \[
 (x,s)\longmapsto
 \left(x+\frac{\log s}{2\pi i}\ell(s),s\right),\qquad q=s^4.
\] Changing \(\log s\) by \(2\pi i\) adds the integral period \(\ell\). Under the root deck action it changes by \(\ell/4\), proving descent and giving the inverse by the negative translation. This logarithmic translation is the affine clutch in the global gluing.

\item Glue these four local models to the regular torus family on nested discs and annular overlaps. All changes of charts are the displayed holomorphic translations or monomial toric identifications. A finite cover by a compact regular-base set and four smaller closed discs proves compactness. The compact fundamental domains in the toric models prove Hausdorffness. The unimodular charts and the free finite action prove smoothness.

\paragraph{The integral monodromy}\hypertarget{tag-0006}{}\label{actual-integral-monodromy-not-an-abstract-substitute-tuple}

\item The elliptic monodromy can be marked as \[
 A=\begin{pmatrix}-5&26\\-1&5\end{pmatrix},\quad
 B=\begin{pmatrix}1&7\\0&1\end{pmatrix},\quad
 C=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 D=\begin{pmatrix}-2&9\\-1&4\end{pmatrix},
 \qquad ABCD=I.
\] Here \(A^2=-I\); \(B\) is the seventh power of the positive transvection along \((1,0)\); \(C,D\) are positive transvections along \((0,1),(3,1)\). The positive base meridians are chosen so that this is the ordered cohomological product. Equivalently, the corresponding based path product is read in the reverse order. The differentials below use this ordered product.

\item Use right cosets in
\(PSL_2(\mathbb Z)=\langle J,N\mid
J^2=N^3=1\rangle\), and put
\(P=JN\). Todd--Coxeter enumeration of the subgroup
\[
 \langle P^5JP^{-5},\quad
 P^7,\quad JPJ^{-1},\quad
 P^3JPJ^{-1}P^{-3}\rangle
\]
gives nine cosets. Starting with the identity coset and transporting its
label along \(J,N\) gives the based bijection to
\[
 J=(1\,2)(3\,4)(5\,7)(6)(8\,9),\qquad
 N=(1\,2\,3)(4\,5\,6)(7\,8\,9).
\]
For the right action, \(P\) has cycles
\((1\,3\,5\,8\,7\,6\,4),(2),(9)\). The corresponding degree-nine
modular cover has ramification \(3^3\) over zero, \(2^4 1\) over one,
and cusp widths \(7,1,1\). Its ramification sum is \(6+4+6=16=2\cdot9-2\),
so its genus is zero. The fibre list has Euler number \(3+7+1+1=12\),
root rank \(1+6=7\), and total genus drop \(1+3=4\).
Together with the displayed positive degree and profiles, these verify
all the numerical criteria and the belonging-\(J\)-map requirement of
\cite[Section~1, pp.~192--195; Proposition~3.4 and its proof, p.~204]{Miranda1990}.
That proposition constructs a rational elliptic surface with fibres
\(III,I_7,I_1,I_1\); its positive local lifts give \(A,B,C,D\).
An odd valuation of a quadratic twist changes the corresponding local
fibre type. A rational function on \(\mathbb P^1\) with every valuation
even has divisor twice a principal divisor, and its nonzero constant
factor has a square root over \(\mathbb C\). Thus the fixed local types
determine the twist.

\item The modular surface is related to the displayed Weierstrass source
by explicit coordinate changes. Place \(I_7\) at zero and \(III\) at infinity.
For its Weierstrass coefficients \(\widetilde f,\widetilde g\), the fibre at
zero gives \(\widetilde g(0)^2=\widetilde f(0)^3\ne0\).
Choose \(\upsilon\ne0\) with
\(\upsilon^2=\widetilde g(0)/\widetilde f(0)\).
The change \((\widetilde x,\widetilde y)=(\upsilon^2x,\upsilon^3y)\), with inverse
\((x,y)=(\upsilon^{-2}\widetilde x,\upsilon^{-3}\widetilde y)\), gives constant
coefficients \(f(0)=g(0)=1\). The orders at infinity give
\(f=1+a t+b t^2+c t^3\), and \(g\) is the degree-four Taylor polynomial
of \(f^{3/2}\). Vanishing of its degree-five and degree-six coefficients
gives either
\[
 b=a^2/4,\quad c=0,
 \qquad\text{or}\qquad b=5a^2/8,\quad c=3a^3/32.
\]
The first has identically zero discriminant. In the nondegenerate case
\(a\ne0\), set \(t=8\tau/a\), with inverse \(\tau=at/8\), leaving
\(x,y\) unchanged. This substitution gives precisely the displayed
\(f(\tau),g(\tau)\). The coordinate isomorphism and its inverse extend
to the minimal regular models and preserve the zero section and the
marked singular fibres.

\item Let \(k_i\) be the integral Abel--Jacobi cocycle of the fixed
section \(G\). Choose the cyclic component orientation and the common
sign of the elliptic marking so that its class at \(I_7\) is two modulo
seven. Changing the common marking by \(-I\) fixes \(A,B,C,D\) and
sends every coordinate vector \(k_i\) to \(-k_i\); it leaves the section
\(G\) itself fixed. Changing the integral Abel--Jacobi lift then sets
\(k_B=(2,0)^t\) and \(k_D=0\). Indeed the first change is
\((7x_2,0)^t\), and the coefficient of \(k_D\) along \((3,1)^t\)
changes by \(-x_1+3x_2\). First choose \(x_2\), then \(x_1\).
Writing \(k_C=(0,j)^t\), the sphere relation gives
\[
 k_A=-A(k_B+Bk_C)=(9j+10,2j+2)^t.
\]

\item In the cohomology basis \((\psi,u,w,\delta)\), a section cocycle \(k=(k_1,k_2)^t\), elliptic matrix \(E=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\), line weight seven and translation weight two give the integral lift \[
 T(E,k,z)=
 \begin{pmatrix}
 1&2(ck_1-ak_2)&2(dk_1-bk_2)&z\\
 0&a&b&7k_1\\0&c&d&7k_2\\0&0&0&1
 \end{pmatrix}.
\] This formula follows by changing the Abel--Jacobi representative in the two period columns. It also preserves \(\omega=7u\wedge w+2\psi\wedge\delta\), as direct multiplication checks. At \(B\) the rank-one condition gives \(z_B=8\); at \(C\) it gives \(z_C=14j^2\). At \(A\), the fourth-power identity gives \(z_A=7(5j^2+8j+4)\). At the scalar-zero \(I_1\), \(k_D=0\) and its period multiplier \(\lambda q\) gives \(z_D=-1\). These signs use the positive circle in the line as the dual homology class \(\widehat\delta\).

\item The only possibly nonzero entry of the product minus the identity is the upper-right entry, equal to \[
 7(j+1)(7j+5).
\] Its only integral zero is \(j=-1\). This determines the geometric lift uniquely in the stated integral marking. The four matrices are \[
 T_A=\begin{pmatrix}1&-2&10&7\\0&-5&26&7\\0&-1&5&0\\0&0&0&1\end{pmatrix},\quad
 T_B=\begin{pmatrix}1&0&4&8\\0&1&7&14\\0&0&1&0\\0&0&0&1\end{pmatrix},
\] \[
 T_C=\begin{pmatrix}1&2&0&14\\0&1&0&0\\0&-1&1&-7\\0&0&0&1\end{pmatrix},\quad
 T_D=\begin{pmatrix}1&0&0&-1\\0&-2&9&0\\0&-1&4&0\\0&0&0&1\end{pmatrix}.
\] Their homology transports are \(\widehat T_i=(T_i^{-1})^t\). The vector \(\ell=(1,-1,4,0)^t\) is fixed by \(\widehat T_A\).

\paragraph{The fundamental group and integral cohomology}\hypertarget{tag-01RN}{}\label{fundamental-group-and-every-integral-cohomology-differential}

\item The regular family has a section. One can choose it from a meromorphic frame of \(M|_O\simeq\mathcal O(2)\) whose divisor is twice the selected scalar-zero fibre. At the two rank-one models its valuation is zero. At the rank-two model its valuation is an integral period vector and is moved to zero by a deck period, so it extends. The good-reduction comparison at \(III\) is chosen with this section as punctured origin before the displayed logarithmic translation. This fixes the translation identification in the finite-cap construction.

\item The three Mumford fillings kill their section meridians and their primitive vanishing lattices. These lattices are the images of \(\widehat T_i-I\), \(i=B,C,D\): the two rank-one matrices have primitive rank-one image and the rank-two matrix has Smith factors \((1,1)\). The primitive fans in the \hyperref[the-linearization-and-every-local-filling]{local filling construction} give the corresponding collapsing circles, with primitive image in each case. The sum of these three images has Smith factors \((1,1,1)\) and quotient generated by \(\widehat\psi\). All boundary maps are onto their filled fundamental groups: in a primitive rank-one chart the pinched circle is the only new kernel; in the unimodular rank-two chart the two angular circles are the only new kernels. The finite quotient has generators from the torus and its deck meridian.

\item The base sphere relation kills the remaining finite meridian. Its fourth-power relation then kills \(\ell\), whose image in the remaining fibre group is \(\widehat\psi\). Hence \(\pi_1(X)=1\). The matrices \([\widehat T_B-I\mid\widehat T_C-I\mid\widehat T_D-I]\) and its augmentation by the column \(\ell\) have Smith factors \((1,1,1)\) and \((1,1,1,1)\), respectively.

\item In cohomological degree \(q\), put \(L_q=\bigwedge^q\mathbb Z^4\), \(E_i=\bigwedge^qT_i\), using the lexicographic exterior basis. The parabolic cellular complex is \[
 L_q\xrightarrow{d^0}\bigoplus_i(E_i-I)L_q
       \xrightarrow{d^1}L_q,
\] \[
 d^0x=((E_i-I)x)_i,\qquad
 d^1(y_A,y_B,y_C,y_D)=y_A+E_Ay_B+E_AE_By_C+E_AE_BE_Cy_D.
\] Cutting the four-punctured sphere along its marked meridians and attaching each disc with its invariant stalk gives this complex integrally. Integer Hermite normal form gives bases for the four image lattices. Expressing \(E_i-I\) in these bases gives every column of \(d^0\); the successive products in \(d^1\) give every column of that map. Their product is zero because \(E_AE_BE_CE_D=I\). Integer Smith reduction gives the ranks and saturated images stated next.

\item The ranks of the four local images in degrees one, two and three are \((2,1,1,2)\), \((4,2,2,2)\), and \((2,1,1,2)\). In those degrees both differentials have ranks three, five and three, respectively. The stacked ambient matrix \(((E_i-I)^t)_i^t\) has only unit nonzero Smith factors. Therefore the middle cohomology is both torsion-free and rationally zero, hence zero. The last cokernels are free of rank one. The invariant generators in degrees zero through four are \[
 1,\quad\psi,\quad\omega=7uw+2\psi\delta,\quad
 \phi=\psi uw,\quad\nu=\psi uw\delta.
\] The coinvariant generators are \[
 1,\quad[\delta],\quad\eta,\quad[uw\delta],\quad[\nu],
 \qquad[\psi\delta]=7\eta,\quad[uw]=2\eta.
\] All omitted exterior basis classes map to zero in these quotients.

\item The primitive rank-one collapse is the cellular map \(E\times T^2\to E\times(S^2\vee S^1)\), killing one primitive one-cell, carrying the other one-cell with degree one and carrying the two-cell with degree one. It therefore identifies integral specialization with the full invariant lattice in every degree. For the rank-two local fan, \cref{iv:rank_two_specialization} gives the map of the unit-bearing family to its zero-unit model, both integral normalization matrices, every saturated invariant generator and a descended Cartier line realizing the cross generator. The unit-square fan and the valuation vectors \((1,0),(0,1)\) are exactly those in that proof. Its specialization is therefore an integral isomorphism in every degree, with the stated saturated invariant image. Thus all three Mumford specializations are integral isomorphisms onto the invariant lattice.

\item Let \(B_0\) be the reduced bielliptic surface of the order-four cap and \(p:T^4\to B_0\) the degree-four covering. Abelianizing its deck presentation gives the five-generator relation matrix \[
 \begin{pmatrix}\widehat T_A-I&-\ell\\0&4\end{pmatrix},
\] whose Smith factors are \((1,1,1)\). Thus \(H_1(B_0)=\mathbb Z^2\). Poincaré duality and the universal coefficient theorem imply that its cohomology is torsion-free. Its Euler number is zero, giving \(b_2(B_0)=2\). Its canonical bundle is torsion (the fourth power of the fibre volume form descends); since \(H^2(B_0)\) is torsion-free, \(c_1(K_{B_0})=0\). Its unimodular intersection lattice is therefore even.

\item The invariant first-cohomology basis is \[
 \psi,\qquad \xi=-28u-7w+2\delta.
\] Because \(\psi(\ell)=1\), \(\xi(\ell)=0\), its pullback image is \(\mathbb Z(4\psi)\oplus\mathbb Z\xi\). In degree two, the full invariant lattice has basis \[
 h_2=\psi \xi,\qquad v_2=uw+4\psi u+\psi w,
\] intersection matrix \(\left(\begin{smallmatrix}0&2\\2&0\end{smallmatrix}\right)\), and \(\omega=h_2+7v_2\). Since the covering has degree four, the pullback of the downstairs unimodular lattice has determinant \(4^2=16\), so its index in this invariant lattice is two. An index-two sublattice whose divided-by-four intersection is even cannot contain a vector with both coordinates odd: that vector has square \(4ab\), with \(a,b\) odd, and would have odd square downstairs. Hence \(\omega\) does not descend and \(2\omega\) does.

\item An invariant third-cohomology basis is \(\phi,\,4\psi u\delta+\psi w\delta+uw\delta\). Its pairing with \((\psi,\xi)\) has matrix \(\left(\begin{smallmatrix}0&1\\-2&0\end{smallmatrix}\right)\). The first-degree pullback index is four, so perfect-pairing comparison gives third-degree index two. The class \(\phi\) cannot descend, because its pairing with the descended class \(\xi\) is \(-2\), which is not divisible by four; hence the global generator is \(2\phi\). In top degree the index is four. Thus the four global specialization indices are precisely \((4,2,2,4)\). Each global invariant generator surjects onto the corresponding local cokernel. There are no extra first-cohomology terms from these skyscraper cokernels.

\item The resulting Leray page has only columns zero and two. Its column zero in degrees zero through four is generated by \[
 1,\quad4\psi,\quad2\omega,\quad2\phi,\quad4\nu;
\] column two has the coinvariant generators listed above, multiplied by the positive base class \(H\). The only clutch is the order-four logarithmic translation. To compute the differential, replace that single affine cap temporarily by the coarse quotient of the same root torus family under its linear order-four action. The rational fibre cohomology of this compact topological filling is the invariant lattice tensored with \(\mathbb Q\). Indeed an equivariant barycentric subdivision identifies the quotient cochains with invariant cochains, and averaging is exact over \(\mathbb Q\). Inversion about the global origin commutes with the linear cap and extends over the centrally symmetric toric fans. It acts by \((-1)^q\) in degree \(q\), so naturality forces its rational \(d_2\) to vanish. On the boundary, the linear and affine mapping tori are identified by the explicit translation path \(z\mapsto z+t\ell/4\). Four lifted copies of its prism give the integral translation prism for \(\ell\); rational transfer therefore divides that contraction by four. This computes the rational differential of the affine cap. Since the source and target groups computed for this family are free, that rational computation determines the integral differential on the stated specialization lattice uniquely.

\item A cellular translation prism through a cycle \(z\) induces contraction \(\iota_z\) on exterior cochains. Going once around the base changes the root logarithm by one quarter of \(\ell\); consequently \[
 d_2(a)=\frac H4[\iota_\ell a].
\] This formula is integral on the stated specialization lattice. The exact contractions are \[
 [\iota_\ell\psi]=1,\quad
 [\iota_\ell\omega]=2[\delta],\quad
 [\iota_\ell\phi]=2\eta,\quad
 [\iota_\ell\nu]=[uw\delta].
\] Thus all four differentials are multiplication by one. There are no higher differentials because the base has dimension two. The sole surviving groups are \(H^0(X)=H^6(X)=\mathbb Z\), with no extension ambiguities. Poincaré duality gives the same integral sphere homology. Together with simple connectivity, Hurewicz and Whitehead identify \(X\) as a homotopy six-sphere. The table of \(\Theta_n/bP_{n+1}\) and Theorem~5.1 in \cite[p.~512]{KervaireMilnor1963} give \(\Theta_6/bP_7=0\) and \(bP_7=0\), respectively. Hence \(\Theta_6=0\), and this homotopy sphere is diffeomorphic to the standard \(S^6\).

\paragraph{The holomorphic family and its closing map}\hypertarget{tag-0350}{}\label{the-punctured-holomorphic-family-and-its-closing-map}

\item The local constructions depend holomorphically on \(\lambda\) over the universal logarithm half-plane, with a common bound on its absolute value. Put \(c_{47}=(\log\lambda)/(2\pi i)\), so \(c_{47}\mapsto c_{47}+4\) adds \(4\delta\) to the period \(\gamma\) and to \(\ell\). At the finite cap \(q=1/t=s^4\), the logarithmic gluing translation changes by \((\log q)/(2\pi i)\delta\).

\item Put
\[
 \varpi(t)=t-t_c.
\]
Multiplication by \(\varpi\) closes the ordinary chart from
\(c_{47}+4\) to \(c_{47}\); the positive deck from \(c_{47}\) to
\(c_{47}+4\) multiplies by \(\varpi^{-1}\).
At the finite cap, write \(q_\infty=1/t=s^4\). Then
\[
 \varpi^{-1}=\frac{q_\infty}{1-t_cq_\infty},\qquad
 \varpi=\frac{1-t_cq_\infty}{q_\infty}.
\]
The change of logarithmic gluing is
\(\log(q_\infty)\delta/(2\pi i)\). In the finite chart the positive
deck therefore acts by translation
\(-\log(1-t_cq_\infty)\delta/(2\pi i)\), and its inverse by the
opposite translation. The unit \(1-t_cq_\infty\) equals one at the
origin, so both maps extend holomorphically.

At the chosen cusp, set \(q_c=t-t_c\), so that \(\varpi=q_c\).
In a local line frame write its period as
\[
 g_c(z,v)=\bigl(t_{-Q}(z),\lambda q_c u_c(z,q_c)v\bigr),
\]
with its full holomorphic nonzero unit \(u_c\). Modulo this period the
closing multiplication and its inverse have the representatives
\[
 g_c^{-1}(z,q_cv)=
 \left(t_Q(z),\frac{v}{\lambda u_c(t_Q(z),q_c)}\right),\qquad
 g_c(z,q_c^{-1}v)=
 \bigl(t_{-Q}(z),\lambda u_c(z,q_c)v\bigr).
\]
Their compositions are the identity, with the unit evaluated at the
translated point as displayed. The Tate representative of \(Q\) is
invertible at this \(I_1\). The line homomorphism has divisor exactly
the full fibre, so division by \(q_c\) gives an invertible holomorphic
line map there. These translations and line units therefore extend
on the resolved cusp. At the other two fillings \(\varpi\) is a
unit. The maps agree on every annular overlap by the logarithmic gluing
equation, and hence give inverse biholomorphisms of the filled families.

\item Therefore the family closes holomorphically under \(c_{47}\mapsto c_{47}+4\). Its quotient parameter is \(r=e^{2\pi ic_{47}/4}\), with \(\lambda=r^4\). The action is properly discontinuous on the parameter half-plane. The same compact local fundamental domains prove that the quotient family is proper over every closed annulus in the punctured disc. All its local total-space charts are smooth over \(r\), and the finite actions are free, so this is a proper holomorphic submersion with the sphere fibres just proved. Its positive parameter loop is the positive \(r\)-loop. This explicit closing map fixes which family monodromy is being investigated.

\paragraph{The page and its section line}\hypertarget{tag-034R}{}\label{the-actual-page-and-its-section-line}

\item The line circle is free on both primitive rank-one fillings, including all the nodes of the source \(I_7\). Use the line complement through the source nodes. Choose a Hermitian norm on \(M\) over a compact elliptic neighbourhood where the linearization is invertible. For sufficiently small \(|\lambda|\), the map \(\Gamma=\lambda\widetilde t_{-Q}\) has norm ratio strictly below one everywhere. If \(e^{i\theta}v=\Gamma^n(v)\), the equality of norms forces \(n=0\), also for negative \(n\) by applying \(\Gamma^{-n}\). Then \(e^{i\theta}=1\). Thus the circle is free through every source node and every component permutation in the contracting quotient. The circle is free on the order-four cap, because its invariant circle displacement is \(j/4\) and the line circle has zero displacement in that coordinate. The sole fixed locus is the standard toric \(\mathbb P^1\) at the rank-two cusp, with normal \(\mathcal O(-1)\oplus\mathcal O(-1)\) and weights \((-1,+1)\). Thus the quotient and conifold construction of \cref{night:P3F.7,night:P3F.8} applies to this sphere family.

\item The quotient base is the Seifert \(S^3\) of weights \((1,4)\), because there is one order-four exceptional fibre with primitive invariant translation. A regular binding away from all special values has a disc page. Its compactification covers the source base with degree four, branched at \(III\) and at that regular binding. The \(III\) fibre has good reduction; the other three values each have four unramified preimages. The elliptic page contains the source \(I_7\) fibres: the rank-one quotient was made with the component-permuting translation \(-Q\), and fixing its Seifert circle coordinate recovers the source elliptic fibre. More explicitly, quotienting the line complement by its circle gives a positive real line bundle over the source elliptic neighbourhood. The chosen Hermitian norm gives its explicit trivialization: the class of a nonzero vector \(v\) modulo the unit circle maps to \((\pi(v),\|v\|)\), with inverse the circle orbit of any vector of that positive norm. This is a smooth map through every source node because the line itself is invertible there. Write \(a=-\log\|v\|\) and \(f_Q=t_{-Q}\). Put
\[
 d_Q(z)=-\log\frac{\|\Gamma v\|}{\|v\|}>0,\qquad
 D_Q(z)=d_Q(f_Q^{-1}z).
\]
The ratio is independent of the nonzero vector \(v\in M_z\).
These are smooth functions through the source nodes and have a uniform
positive lower bound on the compact elliptic neighbourhood. The generator
acts by \((z,a)\mapsto(f_Qz,a+d_Q(z))\). A fundamental domain is
\(0\leq a\leq D_Q(z)\). Choose
\(0<\epsilon_{\rm col}<\inf D_Q\) and a smooth nondecreasing function
\(\chi:[0,1]\to[0,1]\) equal to zero near zero and one near one. Set
\[
 \vartheta_z(\rho)=\epsilon_{\rm col}\rho+
       (D_Q(z)-\epsilon_{\rm col})\chi(\rho).
\]
Its derivative is positive, its endpoint values are \(0,D_Q(z)\), and it
has inverse \(\vartheta_z^{-1}\). The maps
\[
 (z,\rho)\longmapsto(z,\vartheta_z(1-\rho)),\qquad
 (z,a)\longmapsto(z,1-\vartheta_z^{-1}(a))
\]
identify this domain with the mapping-torus cylinder, whose boundary
relation is \((z,1)\sim(f_Qz,0)\). Indeed
\(D_Q(f_Qz)=d_Q(z)\); near the two boundaries the formulas are
\(\epsilon_{\rm col}\rho\) and
\(D_Q(z)+\epsilon_{\rm col}(\rho-1)\), so the maps and their inverses
are smooth across the gluing after the displayed reversal \(1-\rho\).
They preserve the elliptic base.
Thus the quotient is the mapping torus of \(-Q\) through every source node. Its seven critical points form a curve covering the suspension circle seven times. The fibre of a fixed suspension coordinate is therefore the entire source \(I_7\). Consequently the page has four \(I_7\) fibres and eight \(I_1\) fibres, with Euler number \(4\cdot7+8=36\). Its elliptic completion has \(\chi(\mathcal O)=3\) and \(\sigma=-24\).

\item The page line has Picard point \(R=7G\), from \(M=\mathcal O(R-O)\); its suspension period is translation by \(-Q=-2G\). Height multiplies by the cover degree by \cite[Proposition~8.12, equation~(8.25), p.~231]{Shioda1990}, giving \(h(R)=14\). It lies in the identity component of every \(I_7\), so all local height corrections are zero. The formula \(h(R)=2\chi+2R\cdot O\) gives \(R\cdot O=4\). Equivalently these are the four unramified pullbacks of the already located ordinary intersection at \(t=-10\). Therefore \[
 c_1(M)^2=-2\chi-2R\cdot O=-14.
\] Choose the page phase disjoint from the fixed sphere. The relative-line comparison of \cref{night:P3F.10} identifies the physical circle line with this Picard point on the affine torsor, with any difference pulled back from the base with boundary. Its boundary Chern class is zero; the relative cup-product identity there makes its relative square independent of the chosen boundary trivialization. The same relative tangent comparison gives \(p_{\rm rel}=3\sigma=-72\). Thus the page expression is
\[
 \frac{p_{\rm rel}-12s_\delta}{24}
 =\frac{-72+168}{24}=4.
\]

\item \hypertarget{tag-01OP}{}\label{executed-verification} The real trace of
\cref{iv:correction:P3K.6,night:P3K.7} and the positive parameter
identification of \cref{night:P3F.23} apply to this family and its
closing map. The two orientation maps in
\cref{iv:correction:P3F.25} give
\(A_U=-4\) for the meridian-one line \(U=M^{-1}\).
The extending line duality on the same oriented completion gives
\(A_M=-A_U=4\). The cap exchange and inverse-clutch morphism of
\cref{night:P3K.68} identify this with the physical oriented class
\(4\pmod{28}\).

\end{enumerate}
\end{proof}

\begin{theorem}[The Hopf gluing homomorphism]\hypertarget{tag-02RY}{}\label{night:P3F.22}
\StatementRecord{night:P3F.22}{proved}{02RY}{\SeriesRef{night:P3F.4}; \cite[Lemma 6.2, pp.~34--35]{Jin2026}; \cite[Section 3.1(v), pp.~5--6, and Lemma 3.5, Case 2, pp.~13--15]{Jiang2014}; \cite[Sections 2--3, pp.~67--69]{Davis1982}}
For $f\in I(S^2\times S^3)$, the Hopf gluing of \cref{night:P3F.4} has Eells--Kuiper invariant $\mu(\lambda(f))=A(f)/28\pmod{\mathbb Z}$, where $A(f)=(4k(f)-\ell(f))/24$. The resulting map $\lambda:I(S^2\times S^3)\to\Theta_7$ is a homomorphism, and $\lambda(b)$ is the generator with $\mu=1/28$.
\end{theorem}
\begin{proof}[Hopf gluing and the surgery calculation]
\begin{enumerate}
\item \hypertarget{tag-034Y}{}\label{the-marked-double-and-its-bordism}Orient the Hopf circle bundle by the circle followed by the positive
two-sphere, and use the outward-normal-first orientation of
$\partial(D^4_u\times D^4_y)$. Our gluing is
\[
 \lambda(f)=(D^4_u\times S^3_y)\cup_{\widetilde f}(S^3_u\times D^4_y),
 \qquad x\sim\widetilde f(x),
\]
where $\widetilde f$ is a principal-circle lift. Put
$K=S^2\times D^4$ and $N_f=K_+\cup_f(-K_-)$. This is the marked double
in \cite[Lemma~6.2, pp.~34--35]{Jin2026}. Its integral cohomology is
$\mathbb Z$ in degrees $0,2,4,6$ and zero otherwise; it is simply
connected and spin. Let $x$ restrict to the positive generator on both
cores, and choose $y$ by $\langle xy,[N_f]\rangle=1$. The cited collar
bordism is obtained from $K\times[0,1]_t$ by identifying the two inward
collars through $(z,s,0)\sim(f(z),s,1)$. Its boundary is the reverse-seam
mapping torus together with $-N_f$: contraction of
$\operatorname{or}(S^2\times S^3)\,ds\,dt$ by $-\partial_s$ gives
$\operatorname{or}(S^2\times S^3)\,dt$ on the mapping-torus boundary.
The marked class and preferred spin structure extend. Thus
\begin{equation}
 x^2=k(f)y,\qquad p_1(TN_f)=\ell(f)y. \label{iv:f22:eq:double-classes}
\end{equation}

\item \hypertarget{tag-033W}{}\label{removal-of-the-cubic-coordinate-by-an-extending-map}Set $f_0=f\circ a^{-k(f)}$. Choose the Hopf lift $\widetilde f_0=\widetilde f\circ A_{-k(f)}$.
The quaternionic map $E_{-k(f)}$ of \cref{night:P3F.4} on
$D^4_u\times S^3_y$, together with the identity on the other piece,
gives $\lambda(f_0)\to\lambda(f)$. On the boundary,
$\widetilde f E_{-k(f)}=\widetilde f_0$, so the maps glue.
Its inverse uses $E_{k(f)}$ and the identity. Both preserve orientation;
the lift-independence proved in \cref{night:P3F.4} gives the same
identification for every principal-circle lift. Jin's additive coordinates give
$k(f_0)=0$ and $p:=\ell(f_0)=\ell(f)-4k(f)=-24A(f)$.
The quaternionic extension supplies this identification before the
additivity conclusion below.

\item \hypertarget{tag-0352}{}\label{the-surgery-and-its-bounding-eight-manifold}Let $L\to N_{f_0}$ have $c_1(L)=x$. The circle bundle decomposes as
\[
 S(L)=(S^3\times D^4)_+\cup_{\widetilde f_0}-(S^3\times D^4)_-.
\]
Attach a four-handle $D^4\times D^4$ to $D(L)$ along the first
$S^3\times D^4$, using its product framing. Its boundary replaces this
piece by $-(D^4\times S^3)$: the boundary orientations of
$S^3\times D^4$ and $D^4\times S^3$ are respectively the negative and
positive product orientations. Consequently the surgery boundary is
exactly $-\lambda(f_0)$.

This is Jiang's disc-bundle and four-handle construction, with the exact
substitution
\[
 [N,t]=(N_{f_0},x),\qquad
 (k,p,\varepsilon,\delta)=(0,\ell(f)-4k(f),0,0),
\]
where $\varepsilon$ and $\delta$ denote the source's second
Stiefel--Whitney and Kirby--Siebenmann indicators. The hypotheses hold
because $N_{f_0}$ is smooth and spin and $x^2=0$. We use the calculated
intersection and characteristic numbers from
\cite[Lemma~3.5, Case~2, pp.~13--15]{Jiang2014}.
In its alternative description the Hopf-disc neighbourhood is replaced
by $\mathbb CP^2\times D^4$. For the projective-plane cycle and the
cycle from $H_4(N_{f_0})$ the matrix is
\begin{equation}
 Q_W=\begin{pmatrix}0&1\\1&0\end{pmatrix}. \label{iv:f22:eq:intersection-form}
\end{equation}
The characteristic class $z$ extends $x$ and is positive on the
projective line. With the source's relative classes $u,v$ and natural
map $j$, its restrictions are $z^2=(1,0)$ and $p_1=(3,p)$, equivalently
$z^2=jv$ and $p_1=p\,ju+3jv$. The cited calculation therefore gives
\begin{equation}
 \sigma(W)=0,\qquad p_1^2[W,\partial W]=6p,\qquad
 z^2p_1[W,\partial W]=p,\qquad z^4[W,\partial W]=0.
 \label{iv:f22:eq:characteristic-values}
\end{equation}

\item \hypertarget{tag-034W}{}\label{the-invariant-and-the-resulting-homomorphism}The spin-c Eells--Kuiper formula
\cite[Section~3.1(v), pp.~5--6]{Jiang2014} applies: the boundary is a
homotopy sphere, so its rational degree-four relative-to-absolute map
is an isomorphism. It yields
\[
 \mu(-\lambda(f_0))=
 \frac{p_1^2-4\sigma(W)}{896}
 -\frac{z^2p_1}{192}+\frac{z^4}{384}
 =\frac{6p}{896}-\frac p{192}=\frac p{672}.
\]
Reverse the displayed boundary orientation and substitute $p=-24A(f)$:
\begin{equation}
 \mu(\lambda(f))=\frac{A(f)}{28}\pmod{\mathbb Z}. \label{iv:f22:eq:hopf-invariant}
\end{equation}
The additive Eells--Kuiper classification identifies $\Theta_7$ with
$\frac1{28}\mathbb Z/\mathbb Z$, and the oriented Milnor sphere
$S_{2,-1}(\mathbb H)$ has invariant $+1/28$
\cite[Sections~2--3, pp.~67--69]{Davis1982}.
Jin's additivity of $A$ now proves additivity of $\lambda$. The pairs
$(k,\ell)(a)=(1,4)$ and $(k,\ell)(b)=(8,8)$ give
$\lambda(a)=0$, $\mu(\lambda(b))=1/28$ and
$\ker\lambda=\mathbb Za\oplus28\mathbb Zb$.
\end{enumerate}
\end{proof}

\begin{theorem}[The marked fourth-root angular clutch]\hypertarget{tag-02RZ}{}\label{night:P3F.23}
\StatementRecord{night:P3F.23}{proved}{02RZ}{\SeriesRef{night:P3F.21}, \SeriesRef{night:P3K.68}}
Use the source, physical line, chosen roots, affine cap and cusp marking of \cref{night:P3F.21}, with \(\lambda=r^4\). The positive \(r\)-loop has angular clutch \(\theta\gamma+2\theta(\theta-1)\delta\), hence one positive \(\gamma\)-turn. Its fourth-root cusp deck gauge has winding \(+4\), with the inverse closing evaluated in the displayed marked source coordinates.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item For the explicitly closed OS47 family of \cref{night:P3F.21}, put \(\lambda=r^4\) and \(v=\log r/(2\pi i)\). In the fixed line character \(V=\exp(2\pi i\zeta _2)\), its positive \(r\)-loop has angular clutch \begin{equation}
 F(s,v+\theta)-F(s,v)
    =\theta\gamma(s,v)+2\theta(\theta-1)\delta,
 \qquad 0\leq\theta\leq1.                         \label{iv:f23:eq:angular-clutch}
\end{equation} Thus the rotation in the circle quotient is one positive \(\gamma\) turn. The remaining line gauge is a path with value one at both endpoints. Replacing \(s\) by \(s+4\) changes the line part of the full angular transition by \(e^{8\pi i\theta}\), of winding \(+4\), as computed below.

\item Use the cusp parameter \(q=t-t_c\), and set \(s=\log q/(2\pi i)\). Both the line section \(R=7G\) and the translation point \(Q=2G\) meet the smooth identity component at this \(I_1\) fibre. In a Tate coordinate and an invertible local line frame the suspension period is consequently \[
 \gamma(s,v)=\binom{\Gamma(q)}{C(q)+s+4v},\qquad
 \delta=\binom01,
\] where \(\Gamma\) is a holomorphic logarithmic representative of \(-Q\), and \(C\) is holomorphic. The sign in the second coordinate comes from the actual multiplier \(\lambda q\): exponentiating gives \(e^{2\pi iC}q r^4\).

\item The positive parameter deck and its inverse closing have the following mutually inverse formulas. At the fourth-root cap, the logarithmic gluing is \(z\mapsto z+\log(s_\infty)/(2\pi i)\ell(c_{47})\), and \(\ell(c_{47}+4)-\ell(c_{47})=4\delta\). Therefore the ordinary positive deck translates by \(-\log(t-t_c)/(2\pi i)\delta\), since its finite-cap expansion is \(+\log q_\infty/(2\pi i)\delta\) plus a holomorphic unit logarithm. In the chosen cusp coordinate this is exactly \begin{equation}
 (v,\zeta)\longmapsto(v+1,\zeta-s\delta).          \label{iv:f23:eq:parameter-deck}
\end{equation} The inverse is \((v,\zeta)\mapsto(v-1,\zeta+s\delta)\). Its exponential is multiplication by \(h(t)=t-t_c\), from \(c_{47}+4\) to \(c_{47}\). Both directions extend by the local argument in \cref{night:P3F.21}. Parameter-independent changes of the ordinary frame add the same term to the two origins below and cancel in their difference.

\item On \(q=Q_0^4\), take the two explicit origins \begin{equation}
 o(s,v)=\binom{-\Gamma s/4}{-Cs/4-s^2/8-sv},\qquad
 \sigma(s,v)=\binom{\Gamma v}{Cv+2v^2-2v}.          \label{iv:f23:eq:collar-origins}
\end{equation} Their deck differences are \begin{equation}
 \begin{aligned}
 o(s,v+1)-o(s,v)&=-s\delta,\\
 \sigma(s,v+1)-\sigma(s,v)&=-s\delta+\gamma(s,v),\\
 o(s+4,v)-o(s,v)&=-\gamma(s,v)-2\delta,\\
 \sigma(s+4,v)-\sigma(s,v)&=0.
 \end{aligned}                                   \label{iv:f23:eq:deck-differences}
\end{equation} Each discrepancy beyond \eqref{iv:f23:eq:parameter-deck} is an actual integral lattice period. Hence these origins descend to sections of the specified torus torsor, with the cyclic cusp cover retained. The cusp origin \(\sigma\) is holomorphic and bounded in \(q\) for each \(r\ne0\); its characters act by units in the cusp toric charts, so it extends there. Subtracting \(o\) removes the parameter deck. Over any fixed nonzero \(q\), the remaining period multiplier is \(e^{2\pi iC}q r^4\), and the standard four-node rank-one chain \(X_i=V/r^i,\ Y_i=r^{i+1}/V,\ X_iY_i=r\) supplies the partial parameter filling. Its zero-coordinate origin extends. These unit and four-node chart formulas extend the two origins over their respective collars.

\item Their difference is \[
 F=\sigma-o=
 \binom{\Gamma(s+4v)/4}
       {C(s+4v)/4+(s+4v)^2/8-2v}.
\] Direct subtraction proves \eqref{iv:f23:eq:angular-clutch}. The additional real \(\delta\) coefficient vanishes at \(\theta=0,1\). Its unitary gauge contracts through \(g_\tau(\theta)=\exp(4\pi i(1-\tau)\theta(\theta-1))\), \(0\leq\tau\leq1\), with both endpoint values equal to one throughout. It vanishes in the circle quotient. Furthermore \[
 \begin{split}
 &[F(s+4,v+\theta)-F(s+4,v)]
       -[F(s,v+\theta)-F(s,v)]\\
 &\hspace{35mm}=4\theta\delta.
 \end{split}
\] The corresponding transition is \(e^{8\pi i\theta}\), with winding four. This is the retained line clutch for the actual positive parameter loop. 

\end{enumerate}
\end{proof}

\begin{theorem}[Mapping tori and their clutched spheres]\hypertarget{tag-02S0}{}\label{night:P3F.24}
\StatementRecord{night:P3F.24}{proved}{02S0}{\cite[Section 3, p.~69]{Davis1982}}
Let \(\Phi\) be an orientation-preserving diffeomorphism of the oriented six-sphere, with the boundary-identification convention in the proof. For the forward seam \((x,1)\sim(\Phi(x),0)\), the mapping torus is orientation-preservingly diffeomorphic to \((S^1\times S^6)\#\Sigma_\Phi\). Both spin structures have Eells--Kuiper invariant \(\mu(\Sigma_\Phi)\). A nonzero value excludes a diffeomorphism with the product in either orientation.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item Write \(\Sigma_\Phi=D^7\cup_\Phi(-D^7)\), with the direction of the boundary identification fixed from the first disc to the second. Its forward mapping torus satisfies \begin{equation}
 T^+_\Phi=(S^6\times[0,1])/((z,1)\sim(\Phi(z),0))
       \cong(S^1\times S^6)\mathbin{\#}\Sigma_\Phi.   \label{iv:f24:eq:forward-torus}
\end{equation} Its reverse mapping torus, the convention used for the Jin six-dimensional mapping torus, satisfies \begin{equation}
 T^-_\Phi=(S^6\times[0,1])/((z,0)\sim(\Phi(z),1))
       \cong(S^1\times S^6)\mathbin{\#}(-\Sigma_\Phi).\label{iv:f24:eq:reverse-torus}
\end{equation} These are orientation-preserving diffeomorphisms for the indicated product and gluing orientations. For both spin structures on each mapping torus, its Eells--Kuiper invariant is respectively \(+\mu(\Sigma_\Phi)\) and \(-\mu(\Sigma_\Phi)\).

\item First isotope \(\Phi\) to be the identity on a small oriented disc. The needed isotopy of disc embeddings is explicit: shrink the parametrized image disc toward its centre, move its centre along a path, move its oriented frame along the oriented frame bundle, and expand to the chosen target disc. Compactness gives a common sufficiently small radius along the path. Isotopy extension carries this isotopy to the ambient sphere. The result is a diffeomorphism equal to the identity on the target disc, and so supported in the complementary disc \(D^6\). Write the resulting isotopy as \(\Phi_t\), constant near its two
endpoints. For the forward seams the map
\((x,t)\mapsto(\Phi_{1-t}\Phi_0^{-1}(x),t)\) gives
\(T^+_{\Phi_0}\to T^+_{\Phi_1}\), with inverse
\((y,t)\mapsto(\Phi_0\Phi_{1-t}^{-1}(y),t)\).
The boundary identity is \((\Phi_1\Phi_0^{-1})\Phi_0=\Phi_1\).
For the clutched spheres, extend \(h_t=\Phi_t\Phi_0^{-1}\)
over a collar of the second disc by
\((r,x)\mapsto(r,h_{\chi(r)}(x))\), where \(\chi\) is smooth, equals one near the boundary, and
equals zero near the inner collar. Its inverse
uses \(h_{\chi(r)}^{-1}\), and it is the identity off the collar.
Together with the identity on the first disc it respects the same
boundary identity. These are orientation-preserving diffeomorphisms
of both the mapping tori and the clutched spheres.

\item In the standard product \(S^1\times S^6\), choose a seam of the circle and the seven-ball \(B=D^6\times[-\epsilon,\epsilon]\) crossing that seam; round its corners. Its upper face has the positive orientation of \(D^6\), because the latter has even dimension. Define a boundary diffeomorphism of \(B\) to equal \(\Phi|_{D^6}\) on this face and the identity on the other face and the cylindrical collar. It is smooth since \(\Phi\) is the identity near \(\partial D^6\). Regluing this ball into its complement changes precisely the upper-to-lower seam identification to \(z\mapsto\Phi(z)\), and hence produces \(T^+_\Phi\). The boundary diffeomorphism, as an oriented map of \(\partial B\), is the original disc-supported \(\Phi\): both are its extension by the identity to the complementary six-disc.

\item The same regluing is connected sum with \(\Sigma_\Phi\). To check the map, remove an interior seven-ball from the second disc in \(D^7\cup_\Phi(-D^7)\). That remaining second piece is a collar \(S^6\times[0,1]\). Inserting this collar in the ball removed from \(S^1\times S^6\) gives exactly the specified boundary identification \(\Phi\). This proves \eqref{iv:f24:eq:forward-torus} with its gluing direction. The reverse seam is the forward seam for \(\Phi^{-1}\) on the same cylinder. Exchanging the two discs gives an orientation-reversing diffeomorphism \(\Sigma_\Phi\to\Sigma_{\Phi^{-1}}\): the relation \(x\sim\Phi(x)\) becomes \(\Phi(x)\sim x\). This gives the reverse mapping torus and the reversed clutched sphere, proving \eqref{iv:f24:eq:reverse-torus}.

\item There are exactly two spin structures because \(H^1(S^1\times S^6;\mathbb Z/2)=\mathbb Z/2\), and connected sum with a homotopy sphere does not change this group. Both product spin structures extend over \(S^1\times D^7\). That explicit eight-manifold has zero signature and zero first Pontryagin square. A homotopy seven-sphere bounds a spin eight-manifold; for instance the usual parallelizable representative supplied by \(\Theta _7=bP_8\) suffices. The boundary connected sum of this bounding manifold with \(S^1\times D^7\) bounds \eqref{iv:f24:eq:forward-torus} for either spin structure. Its middle intersection form and its Pontryagin square are direct sums, since the joining handle has index one. Hence \[
 \mu(T^+_\Phi)=\mu(\Sigma_\Phi)
\] for each spin structure. The rational relative-to-absolute degree-four map is an isomorphism
because $H^3(T^+_\Phi;\mathbb Q)=H^4(T^+_\Phi;\mathbb Q)=0$.
For each chosen spin structure, we use the classical Eells--Kuiper
invariant in \cite[Section~1.4, equations~(2)--(3), p.~5 of
arXiv:1406.2226v3]{mapsCrowleyNordstrom19}. The source uses $p_W=p_1(W)/2$ and values in
$\mathbb Q/28\mathbb Z$. The group isomorphism
$[u]_{28\mathbb Z}\mapsto[u/28]_{\mathbb Z}$ has inverse
$[v]_{\mathbb Z}\mapsto[28v]_{28\mathbb Z}$: either representative
change is carried to precisely the corresponding integral subgroup.
Applying this map to the cited formula gives exactly
\[
 \mu=\frac{p_1^2-4\sigma}{896}\pmod{\mathbb Z}
\]
in our convention. This cited invariant applies to closed spin
seven-manifolds with torsion $p_W|_{\partial W}$, and that class is zero
here. Orientation reversal changes its sign. Both values for the product are zero, so neither preserving nor reversing orientation can identify a nonzero example with that product.

\end{enumerate}
\end{proof}

\begin{theorem}[Quadratic norm quotient and its charged resolution]\hypertarget{tag-02S7}{}\label{night:P3F.30}
\StatementRecord{night:P3F.30}{proved}{02S7}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.27}, \SeriesRef{night:P3F.28}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3K.65}}
The actual quadratic norm morphism has target line $N=M\otimes T^*M=M^2(-C_0)$ and scalar $\lambda^2$. It completes to $X/\mu_2$, with transverse $A_1$ equation along the fixed curve. The two fixed sections of its resolution have opposite Hopf-line base shifts $+1,-1$, which must be retained in this auxiliary norm route. The positive-fan return index is zero by \SeriesRef{night:P3F.31}; \cref{night:P3K.65} gives the original negative-fan \(r\)-loop class \(-3\) by the full native Cox comparison.
\end{theorem}
\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item The OS49 component line admits the norm modification \begin{equation}
 N=M\otimes T^*M=M^{\otimes2}(-C_0),
 \qquad T^*N=N(-F).                                  \label{iv:eq:P3F.30.1}
\end{equation} The actual morphism \(\phi:T^*M\to M\) induces \(\phi\otimes T^*\phi:T^*N\to N\), with divisor \(F\). On the ordinary locus the quadratic map to this norm construction is the quotient by the order-two subgroup of the delta circle. Its completion is the actual analytic quotient \(X/\mu_2\). This quotient has a transverse \(A_1\) singularity along the fixed curve \(F_{\mathrm{fix}}\). Its minimal resolution has two fixed sections over that curve. Their normal weight decompositions are \begin{equation}
 \bigl(\mathcal O(-2)_{-1},\mathcal O(0)_{+1}\bigr),
 \qquad
 \bigl(\mathcal O(0)_{-1},\mathcal O(-2)_{+1}\bigr).
                                                               \label{iv:eq:P3F.30.2}
\end{equation} After conjugating the negative-weight line, the two determinant degrees are respectively \(+2\) and \(-2\). Thus the two Hopf-line base shifts are \(+1\) and \(-1\), in the same circle convention. These charges are part of this exact quotient and resolution; no return-index equality is inferred by discarding them.

\item \textbf{The morphism on the ordinary locus.} Tensor the exact line identities of \SeriesRef{night:P3F.28}. Since \(T\) interchanges \(C_0,C_1\), the two successive zero divisors add to \(F=C_0+C_1\), giving \eqref{iv:eq:P3F.30.1}. In local frames write \(\phi_p\) as multiplication by \(f(p)\). Away from its zero divisor the precise quadratic map is \begin{equation}
 M_p\longrightarrow N_p=M_p\otimes M_{Tp},
 \qquad v\longmapsto v\otimes\phi_p^{-1}(v).
                                                               \label{iv:eq:P3F.30.3}
\end{equation} It has kernel \(\{1,-1\}\) on the nonzero fibre. A scalar \(\lambda\phi\) in the original suspension gives scalar \(\lambda^2(\phi\otimes T^*\phi)\) in the norm suspension. Compatibility is the explicit identity \[
 \frac{(\lambda f(p)v)^2}{f(p)}
 =\lambda^2 f(p)f(Tp)\frac{v^2}{f(Tp)}.
\] Consequently \eqref{iv:eq:P3F.30.3} descends to the specified quotient of the ordinary torus family, with its actual scalar parameter.

\item There is also an exact Tate-chart description. In the source period marking of \SeriesRef{night:P3F.26} the change \[
                        W=V^2/Z
\] puts the norm line into its degree-zero extension on both \(I_2\) components. For every integer \(j\), the frame change \(W'=q^jW\) is the exact map
\((Z,W,q)\mapsto(Z,q^jW,q)\), with inverse
\((Z,W',q)\mapsto(Z,q^{-j}W',q)\). Its absolute lattice map is
\((x,y,h)\mapsto(x,y+jh,h)\); on characters it is
\(Z^u(W')^v q^h\mapsto Z^uW^v q^{h+jv}\).
Transporting each cone by this integral shear identifies its complete
integral dual semigroup with the original one, so these substitutions
and their inverses extend to the corresponding affine charts and agree
on every face. This carries the full period maps and their units. On a
finite root \(q=z^m\), the factor is \(z^{mj}\), invariant under its
root deck, so the retained finite character is unchanged. These are the
actual maps implementing the change of integral toric origin. The period valuations change by the integral matrix \((\begin{smallmatrix}1&0\\-1&2\end{smallmatrix})\): \[
 (2,1)\longmapsto(2,0),\qquad
 (-3,-1)\longmapsto(-3,1).
\] The scalar becomes \(\lambda^2\). These are the periods of the whole-fibre linearization of \(N\). The matrix has determinant two, exactly the degree of \eqref{iv:eq:P3F.30.3}. It maps the unimodular source fan to the quotient fan in the larger target lattice. The affine invariant rings of those cones are precisely the order-two invariant rings, so the toric map extends to the analytic quotient. At the other source fibres the original delta action is free, and the quotient is its usual unramified local quotient. Thus these chart maps glue to \(X\to X/\mu_2\), not merely to a comparison of valuation matrices.

\item \textbf{Resolution and the retained charges.} At the actual fixed curve the normal coordinates \((a,b)\) lie in \(L_-\oplus L_+\), where both line bundles are \(\mathcal O_{\mathbb P^1}(-1)\), and delta acts with weights \((-1,+1)\). The order-two invariant coordinates are \[
 x=a^2,\qquad z=ab,\qquad y=b^2,
 \qquad xy=z^2.
\] They give exactly the transverse \(A_1\) equation, with the fixed curve as its singular locus. The two charts of its minimal resolution are \[
 (x,\zeta):\quad z=x\zeta,\quad y=x\zeta^2;
 \qquad
 (y,\eta):\quad z=y\eta,\quad x=y\eta^2,
 \quad\eta=\zeta^{-1}.
\] They glue over the original fixed curve by its line-bundle transitions. In the first chart, \(x\) is a coordinate in \(L_-^{\otimes2}\) and \(\zeta\) in \(L_+\otimes L_-^{-1}\). In the second, \(y\) lies in \(L_+^{\otimes2}\) and \(\eta\) in \(L_-\otimes L_+^{-1}\). The residual circle coordinate is \(\tau=\delta^2\), and its two chart actions are \[
 (x,\zeta)\longmapsto(\tau^{-1}x,\tau\zeta),
 \qquad
 (y,\eta)\longmapsto(\tau y,\tau^{-1}\eta).
\] Their two fixed sections are \(x=\zeta=0\) and \(y=\eta=0\). The stated bundle transitions and weights prove \eqref{iv:eq:P3F.30.2}. They also show that the exceptional ruled surface is \(\mathbb P(L_-\oplus L_+)\cong\mathbb P^1\times\mathbb P^1\). All maps are defined over the parameter and commute with its actual closing identifications, so the quotient and resolution are family morphisms.

\item Equip each line with a Hermitian form, conjugate-linear in its first argument.
The actual complex-linear map
\(\overline L\longrightarrow L^*\),
\(\bar v\longmapsto h(v,-)\), identifies the conjugate line
with its dual and transports its circle weight from \(-1\) to \(+1\).
Applying this map to the negative-weight summand makes both circle
weights positive. The first resulting bundle is \(\mathcal O(2)\oplus\mathcal O\), and the second is \(\mathcal O\oplus\mathcal O(-2)\). Factoring out respectively \(\mathcal O(1)\) and \(\mathcal O(-1)\) leaves \(\mathcal O(1)\oplus\mathcal O(-1)\), a topologically trivial \(SU(2)\) bundle on the sphere.
For an explicit nullhomotopy of its equatorial transition, choose a
smooth \(\vartheta:[0,1]\to[0,\pi/2]\), equal to a positive
constant times \(r\) near zero and to \(\pi/2\) near one.
With \(a=\sin\vartheta(r)e^{i\theta}\) and
\(b=\cos\vartheta(r)\), the matrix
\[
 \begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix}\in SU(2)
\]
extends smoothly over the disk and has boundary
\(\operatorname{diag}(e^{i\theta},e^{-i\theta})\).
The even Taylor expansion of \(b\) and the smooth radial factor
\(\sin\vartheta(r)/r\) prove smoothness at the center. The factored line is precisely the additional base factor in the associated Hopf line. Its degrees are \(+1\) and \(-1\). In particular an index comparison through this actual norm quotient must retain both opposite base factors. This norm-quotient route does not yet identify its total correction with the mixed-circle trace of \SeriesRef{night:P3F.27}. The positive-fan zero index is proved separately by \SeriesRef{night:P3F.31} and \SeriesRef{night:P3F.32}. \cref{night:P3K.65} retains the missing outer normal-line marking and computes the negative-fan sphere class by the native Cox ruling arrow; no negative-fan integer index is assigned by this norm route.

\end{enumerate}
\end{proof}

\begin{remark}[Exact transports to the cited elliptic and toroidal constructions]
\hypertarget{tag-03L2}{}\label{iv:source_transports}
\StatementRecord{iv:source_transports}{proved}{03L2}{\SeriesRef{night:P3F.21}, \SeriesRef{night:P3F.35}; \cite[Definition~2.3, p.~5; Proposition~2.8, pp.~6--7; Remark~8.5, p.~24]{Engel2026}; \cite[Proposition~9.24 and Remarks~9.25--9.26, pp.~82--83]{AC26}}
The elliptic quotient and logarithmic-transform construction used here is
the construction of \cite[Definition~2.3, p.~5, and Remark~8.5, p.~24]{Engel2026}.
Its periodic toroidal filling is \cite[Proposition~2.8, pp.~6--7]{Engel2026}.
The coordinate and point-line maps below identify the specified source
and its regular quotient with the cited construction, and identify the
reference toroidal triangles with the stated integral basis.

\end{remark}
\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.}]
\item For the original member
\[
 E_0:\ y^2=x^3+tx+t^2,\qquad G=(0,t),
\]
put
\[
 \tau=\frac4{27t+4},\qquad
 X=\frac92\tau^2x,\qquad
 Y=\frac{27}{2\sqrt2}\tau^3y.
\]
The inverse on the common ordinary open is
\[
 t=\frac{4(1-\tau)}{27\tau},\qquad
 x=\frac{2X}{9\tau^2},\qquad
 y=\frac{2\sqrt2Y}{27\tau^3}.
\]
Substitution gives exactly Engel's displayed equation on p.~3
\[
 Y^2=X^3-3\tau^3(\tau-1)X+2\tau^4(\tau-1)^2,
\]
and sends $G$ to
$P=(0,\sqrt2\tau^2(1-\tau))$ and $O$ to $O$.
Choose this sign of Engel's primitive generator.
At $\tau=0$, the original minimal coordinates
$x_\infty=t^{-2}x$, $y_\infty=t^{-3}y$ satisfy
\[
 x_\infty=\frac{81X}{8(1-\tau)^2},\qquad
 y_\infty=\frac{729\sqrt2Y}{32(1-\tau)^3}.
\]
These are invertible analytic changes there. The displayed changes are
also units at $\tau=1$. At $\tau=\infty$, Engel's minimal coordinates
are $X/\tau^2=(9/2)x$, $Y/\tau^3=27y/(2\sqrt2)$, and its base
coordinate is $1/\tau=(27/4)(t+4/27)$.
Thus the maps and their inverses identify the minimal regular sources,
the marked point divisors, and the specified singular-fibre germs.
Pulling back an actual root diagram uses the analytic root of the
displayed base unit with its prescribed reference value; its reciprocal
is the inverse root comparison. The finite character is retained.
Engel's linearization is a section of
$\mathcal Hom(t_{6P}^*M,M)$; Definition~2.3 explicitly makes its
bundle automorphism cover $t_{6P}^{-1}$. Under this map that source
translation is exactly $-6G$.

\item There is also an explicit relation among the four regular point-line
constructions. Write $M_a=\mathcal O([aG]-[O])$, $a\in\{1,2,3,6\}$,
$b=6/a$, and retain the actual Miller function
\[
 \operatorname{div}(f_a)=a[G]-[aG]-(a-1)[O].
\]
Multiplication by $f_a$ is the line isomorphism
$M_1^{\otimes a}\longrightarrow M_a$; consequently
\[
 \mathcal F_a(p,v)=(p,f_a(p)v^a)
\]
is its degree-$a$ map on nonzero lines. The stated divisor equality
proves the map at zeros and poles in the point Cartier modules.
Put $T(p)=p-G$ and
\[
 B_{a,1}(p)=f_2(p)^a\frac{f_a(Tp)}{f_a(p)},\qquad
 B_{a,b}(p)=\prod_{j=0}^{b-1}B_{a,1}(T^jp).
\]
In the common Miller normalization let
\[
 \mathcal B_a(p,v)=
 \left(p-bG,\lambda\frac{q}{t^3}B_{a,b}(p)v\right),
 \qquad q=t+4/27.
\]
The chronological product telescopes and gives the literal identity
\[
 \mathcal F_a\mathcal B_1=\mathcal B_a^{\circ a}\mathcal F_a.
\]
Indeed both line coefficients are
\[
 f_a(p-6G)
 \left(\lambda\frac q{t^3}
       \prod_{j=0}^{5}f_2(T^jp)\right)^a.
\]
For specified sections with nonzero reference constants $C_1,C_a$,
use the exact scalar transport $\lambda_a C_a=\lambda_1 C_1$.
The induced map on every regular compact two-torus has degree $a^2$.
Indeed, the displayed point-Cartier map has degree $a$ on the nonzero
line. Equivariance gives its degree-$a$ quotient map to
$M_a^\times/\langle\mathcal B_a^{\circ a}\rangle$; the latter maps
with degree $a$ to $M_a^\times/\langle\mathcal B_a\rangle$, because
the stated suspension subgroup has index $a$ in its infinite cyclic
deck group. This factorization uses the entire Miller coefficient and
fixes the degree without choosing logarithmic elliptic lifts. It
specifies the regular-locus comparison. Each statement's own root and
fan maps provide its claimed extension across the completed pieces.

\item For the other rational elliptic sources, the application of Engel's
Remark~8.5 is equally explicit. Its $S,C,M,t$ are the displayed
minimal regular source, its original base, the specified Cartier point
line (including any stated vertical component divisor), and the
translation by $bG$. The Hom section defines the actual bundle map
over $-bG$, as in Definition~2.3. For the weighted source in
\cref{night:P3F.21}, these data are $M=\mathcal O(7G-O)$ and
$bG=2G$; the displayed source intersection calculation gives the
required Hom bundle $\pi^*\mathcal O(1)$. Its period generators
$h,g$ are changed to $H=h^{-1}g^{-2}$ and $K=h^4g^7$ by the
matrix
\[
 \begin{pmatrix}-1&4\\-2&7\end{pmatrix}\in SL_2(\mathbb Z).
\]
This is the actual quotient-lattice map used at the $I_7$ rank-one filling.

\item For the reference cusp, \cite[Proposition~9.24 and
Remarks~9.25--9.26, pp.~82--83]{AC26} already computes the fixed
rational curve, its weights and every finite-subgroup fixed set.
Write $T_+(u,v)=\{(0,u,u+v),(0,v,u+v)\}+\mathbb Z^2$
for the positive-diagonal convention of \cref{night:P3F.35}.
The AC26 triangles $(0,e_1,e_2)$ and $(e_1,e_2,e_1+e_2)$ are exactly
$T_+(e_1,-e_2)$ after translating its two representatives by $e_2$;
the physical $\delta=e_2$ has coordinate column $(0,-1)^t$ in this basis. Thus the adapter
is the integral matrix $\operatorname{diag}(1,-1)$, together with
that explicit lattice translation.
On a general basis fan the same map is
$\mathbb Z^2\to\mathbb Z^2/\mathbb Ze$ for an edge $e$:
the image of the physical cocharacter is $\det(e,\delta)$.
The basis change in \cref{night:P3F.35} carries that literal quotient
map to the three displayed edge orders. Its common blowup and two
ruling contractions carry the integral topology to every fan.
The final cap-freeness deduction uses
\cite[Theorem~4.4, p.~146; coefficient convention p.~139]{Floyd1952}
with those actual prime fixed sets.

\item The regular point-line quotient degrees for
$a=1,2,3,6$ are respectively $1,4,9,36$, by the two degree-$a$
maps proved above.
\end{enumerate}
\end{proof}

\begin{theorem}[One-vertex cusp fans and prime fixed sets]\hypertarget{tag-02SC}{}\label{night:P3F.35}
\StatementRecord{night:P3F.35}{proved}{02SC}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3K.15}}
Every one-vertex unimodular cusp fan is an integral-basis triangulation, and explicit periodic diagonal flops connect it to the vertical-edge fan while preserving sphere topology. For every prime, its cusp fixed set has total mod-prime Betti number two; Smith--Floyd therefore forces every separate cap in a sphere member to have free delta action, without a semifree hypothesis at the cusp.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item For the original reference fan, the fixed rational curve,
its normal weights and every finite-subgroup fixed set are already
computed in \cite[Proposition 9.24 and Remarks 9.25--9.26,
pp.~82--83]{AC26}. For every primitive edge vector $e$, the quotient-lattice map is
$\mathbb Z^2/\mathbb Ze\to\mathbb Z$, $[x]\mapsto\det(e,x)$.
Choose $f$ with $\det(e,f)=1$; its inverse is $n\mapsto[nf]$.
The classification and flop maps below retain this map for each edge.

\item For the whole-zero \(I_1,e=1\) cusp, let the allowed triangulation have vertex set \(\mathbb Z^2\), period group \(\Gamma=\mathbb Z^2\), and unimodular triangles. Every such triangulation is the periodic triangulation \begin{equation}
 T_+(v,w)=\{(0,v,v+w),(0,w,v+w)\}+\mathbb Z^2                 \label{iv:f35:eq:basis-fan}
\end{equation} for an integral basis \((v,w)\).
The later return formulas use
\[
 T(u,v)=\{(0,u,v),(u,v,u+v)\}+\mathbb Z^2.
\]
The exact equality is $T_+(u,v)=T(u,-v)$: translating both
representative triangles on the right by $v$ gives the two triangles
on the left in reverse order. In particular,
$T_+(e_1+j e_2,e_2)=T(e_1+(j+1)e_2,e_2)$.
Every return index below refers to its displayed $T$ fan. It is connected to the standard vertical-edge triangulation by a finite sequence of the explicitly described periodic diagonal flops. Each step preserves the integral homology and fundamental group of the compact threefold, and therefore preserves its status as the standard smooth six-sphere.

\item For every prime \(p\), the \(\mu_p\)-fixed subset inside this cusp has total \(\mathbb F_p\)-Betti number exactly two, whether or not the physical delta action is semifree. Consequently every separate finite or logarithmic cap in a sphere member has free delta action. This cap-freeness conclusion supplies the finite-stabilizer input in \cref{night:P3K.15} for these fans.

\item \textbf{The integral basis fan.}\enspace The quotient torus has area one. Every triangle has area one half, so there are exactly two triangle orbits. Translation fixes no finite edge or triangle. Counting incidences gives three edge orbits. Choose one triangle \((0,a,b)\); unimodularity says \(\det(a,b)=\pm1\). Its three unoriented edge classes are \(a,b,b-a\), which are distinct and exhaust all edge classes. Writing $B=[a\ b]\in GL(2,\mathbb Z)$, apply $x\mapsto B^{-1}x$, with inverse $y\mapsto By$. In these coordinates, the only possible third vertices of a triangle incident to \([e_1,e_2]\), using those edge classes, are \(0\) and \(e_1+e_2\). The opposite-side condition selects the latter. Likewise, across \([0,e_1]\) it selects \(e_1-e_2\), and across \([0,e_2]\) it selects \(e_2-e_1\). These are exactly the adjacent triangles of the periodic unit-square triangulation. Propagating across edges determines the entire plane triangulation. Taking \(v=a\), \(w=b-a\) gives \eqref{iv:f35:eq:basis-fan}. The inverse map $y\mapsto By$ carries every propagated triangle and edge back to its original marked lattice.

\item The three edge classes of \(T_+(v,w)\) are \(\{\pm v,\pm w,\pm(v+w)\}\). In the parallelogram \((0,v,w,v+w)\), replacing the diagonal \(v+w\) by \(v-w\) gives \(T_+(v-w,w)\). Conversely replacing the edge class \(v\) by \(v+2w\) gives \(T_+(v+w,w)\). Thus adding or subtracting one column of a basis from the other is exactly one periodic diagonal flip. Interchanging columns does not change the triangulation. Reversing one column changes the sole diagonal class \(v+w\) to \(v-w\), again one flip.

\item For completeness, an explicit terminating reduction is available. Write the two first coordinates as \((x,y)\). While $y\ne0$, put $q=\lfloor x/y\rfloor$, replace the first column by the first column minus $q$ times the second, and interchange columns. The row changes by $(x,y)\mapsto(y,x-qy)$, with inverse $(x',y')\mapsto(y'+qx',x')$. Each integer multiple is executed as its finite sequence of unit column moves. Euclid's algorithm reaches \((\pm1,0)\), because the determinant is \(\pm1\). Reverse the first column if needed. The second column is now \((0,\pm1)\); reverse it if needed and subtract its appropriate multiple from the first column. The result is \((e_1,e_2)\). Every intermediate basis and every flip have been specified, and the standard second edge is the physical vertical delta direction.

\item \textbf{The common blowup and its topology.}\enspace For one selected edge orbit, each triangle contains exactly one edge from that orbit. Distinct corresponding toric curves therefore share no three-cone, hence no torus fixed point and no intersection. Their lattice translates are disjoint. No nonzero lattice translation fixes a finite edge, so in the quotient the center is one embedded rational curve. The four height-one rays of either adjacent parallelogram satisfy the actual integral relation \(r_0+r_2=r_1+r_3\). Their determinant-one adjacent cones give the normal bundle \(\mathcal O(-1)\oplus\mathcal O(-1)\). Blowing up its zero section gives exceptional divisor \(\mathbb P^1\times\mathbb P^1\), with normal line \(\mathcal O(-1,-1)\). The two ruling contractions are the two fan subdivisions just described.
Their common local model is the total space of $\mathcal O(-1,-1)$
over $\mathbb P^1\times\mathbb P^1$. In homogeneous coordinates
$[s:t]$, $[a:b]$ and the line coefficient $z$, its map to the
rank-one matrix cone is
\[
       z\begin{pmatrix}s a&s b\\t a&t b\end{pmatrix}.
\]
The first contraction keeps $[s:t]$ and the vector $z(a,b)$ in
$\mathcal O(-1)^{\oplus2}$; the second keeps $[a:b]$ and
$z(s,t)$. Away from the zero section the inverse recovers the
other projective line from the nonzero vector. These formulas
give both contractions and their inverse identifications off the center. All maps commute with lattice translation and agree with the identity off the compact center; they therefore descend to the actual compact models.

\item The integral blowup decomposition adds precisely one free summand in degrees two and four. Primitivity can also be read directly: the exceptional divisor has degree minus one on either contracted ruling. Thus the common blowup gives \[
 H^j(\widetilde X;\mathbb Z)
   =H^j(X_-;\mathbb Z)\oplus H^{j-2}(\mathbb P^1;\mathbb Z)
   =H^j(X_+;\mathbb Z)\oplus H^{j-2}(\mathbb P^1;\mathbb Z).
\] For either contraction $q:\widetilde X\to X$, write
$i:E\hookrightarrow\widetilde X$ and $\pi:E\to\mathbb P^1$
for its exceptional divisor and ruling projection. The displayed
decomposition is the integral blowup map
\[
(a,b)\longmapsto q^*a+i_*\pi^*b,
\qquad
\xi\longmapsto
\bigl(q_*\xi,\ \pi_*i^*(q^*q_*\xi-\xi)\bigr).
\]
These maps are inverse: $q_*q^*=1$, $q_*i_*\pi^*=0$, and
$i^*i_*\pi^*b=c_1(\mathcal O_E(-1))\pi^*b$, whose ruling
integral is $-b$. Thus the additional summands are integral and
primitive. Removing a real codimension-four center preserves fundamental groups by general position; its normal sphere bundle and disk bundle are simply connected, so van Kampen also proves invariance under the blowup and either contraction. Starting with a simply connected integral homology six-sphere therefore gives the same groups after every step. Hurewicz and Whitehead identify each resulting simply connected
integral homology six-sphere with a homotopy six-sphere. The
$\Theta_6=0$ identification used in \SeriesRef{night:P3F.26}
then gives the standard smooth sphere
\cite[table on p.~504 and first remark on p.~505]{KervaireMilnor1963}.

\item \textbf{Prime fixed sets and cap freeness.}\enspace Let \(\delta\in\mathbb Z^2\) be the primitive physical circle cocharacter, and write \(\delta=a v+b w\). On the three open edge strata the finite isotropy orders are \begin{equation}
 |\det(\delta,v)|=|b|,\qquad
 |\det(\delta,w)|=|a|,\qquad
 |\det(\delta,v+w)|=|a-b|.                              \label{iv:f35:eq:edge-isotropy}
\end{equation} Here order zero denotes the full circle stabilizer. The formula comes from the exact quotient lattice \(\mathbb Z^2/\mathbb Z e\) for an edge direction \(e\): the delta cocharacter has image \(\det(e,\delta)\) in that rank-one lattice. Since \(\gcd(a,b)=1\), any prime divides at most one of the three numbers in \eqref{iv:f35:eq:edge-isotropy}, including zero.

\item In a determinant-one triangle chart with coordinates \((z_0,z_1,z_2)\), the circle has integral weights \((c_0,c_1,c_2)\) with \(c_0+c_1+c_2=0\). Their greatest common divisor is one: the triangle rays are an integral basis of the three-dimensional toric lattice and delta is primitive. Thus modulo a prime no two weights can vanish; if two did, the third would also vanish, contradicting primitivity. The \(\mu_p\)-fixed locus in this chart is therefore either the isolated origin or one coordinate axis. Those axes are exactly the edge strata selected by \eqref{iv:f35:eq:edge-isotropy}. If a prime divides one edge order, the two local axes glue through that edge to its whole rational curve; both triangle fixed points lie on it and there are no further fixed points. If it divides none, the fixed set consists of the two triangle points. Open toric surface strata have no finite stabilizer, because their two-dimensional torus lattice is the original \(\mathbb Z^2\) and delta is primitive.

\item On every regular fibre the delta action is primitive translation, so no \(\mu_p\)-fixed component can leave the central cusp. Consequently the compact cusp fixed set is exactly \(\mathbb P^1\) or exactly two points. Both have total \(\mathbb F_p\)-Betti number two. A nonfree delta action in a separate cap has a point fixed by some prime subgroup. Its nonempty compact fixed subset is disjoint from the cusp fixed set and contributes at least one to the total Betti number. Floyd's inequality \cite[Theorem~4.4, p.~146; coefficient convention, p.~139]{Floyd1952}, applied to the order-\(p\) diffeomorphism of the compact six-sphere, bounds that total by \(\sum_i b_i(S^6;\mathbb F_p)=2\), a contradiction. This proves cap freeness for every allowed fan.

\item The compact smooth six-sphere and its fixed submanifold satisfy
Floyd's locally compact, finite-dimensional Hausdorff hypotheses.
Their \v{C}ech and singular homology groups agree, so the cited
mod-prime inequality applies to the displayed Betti numbers.

\end{enumerate}
\end{proof}

\begin{theorem}[Quadratic starred caps and their topology]\hypertarget{tag-02SD}{}\label{night:P3F.36}
\StatementRecord{night:P3F.36}{proved}{02SD}{\SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.21}, \SeriesRef{iv:correction:P3K.22}}
Let the marked rational elliptic source have either profile
\(I_1^*+I_3+2I_1\) or \(I_1^*+IV+I_1\), and take the
OS50 data \((a,b)=(6,2)\). Put
\(M=\mathcal O([6G]-[O]-L_0)\), with the actual component \(L_0\)
of \cref{night:P3K.21}, and place the simple whole-fibre zero at an \(I_1\)
value. At the \(I_1^*\) value the actual primitive quadratic
cap exists for every odd norm numerator \(n\), with its integral
delta phase retained. Leave the other source values ordinary.
The circle orbit of this actual construction satisfies
\[
 \pi_1(Y)=\mathbb Z/|n|,\qquad
 H_j(Y;\mathbb Z)=
 \begin{cases}
 \mathbb Z,&j=0,5,\\
 \mathbb Z/|n|,&j=1,3,\\
 0,&j=2,4.
 \end{cases}
\]
The total six-manifold is a smooth sphere exactly when \(n=1\)
or \(n=-1\). 
\end{theorem}

\begin{proof}
\begin{enumerate}
\item \par\medskip\noindent\textbf{The quadratic root and its line.}
We first give the local construction for each surviving starred
line point \(a=2,6\) and translation \(b\equiv2\pmod4\).
In this local construction $M=\mathcal O([aG]-[O]-L_0)$;
at $a=6$ its divisor and divisor generators are exactly those
of the line in the theorem.
The minimal quadratic root \(S'\to\Delta_z\) has fibre
\(I_2\). Its canonical deck \(D\) combines \(z\mapsto-z\)
with inversion on the Tate fibre. It fixes each of the two central
components and has two fixed smooth points on each. Blow up these
four points by \(\beta:\widehat S\to S'\). The lifted deck
fixes each exceptional curve pointwise; in a chart whose coordinates
before blowing up have signs \((-1,-1)\), the blowup coordinates
\((w/z,z)\) have signs \((1,-1)\), and the quotient coordinates
are \((w/z,z^2)\). The quotient \(\pi:\widehat S\to S\)
is therefore the smooth starred source of \cref{night:P3K.21}.

\item Let \(E_0,E_1\) lie over the leaves \(L_0,L_1\) met by
\(O\) and \(P=aG\). Write \(\widehat O,\widehat P\)
for the strict transforms of the root sections. The actual divisor
pullbacks are
\[
 \pi^*L_0=2E_0,\qquad
 \pi^*(P-O-L_0)=\widehat P-\widehat O-2E_0,
\]
\[
 \beta^*(P'-O')=\widehat P-\widehat O+E_1-E_0.
\]
Consequently, with \(N=\mathcal O(P'-O')\), we have the exact
line comparison
\begin{equation}
                  \beta^*N=\pi^*M+E_0+E_1.                 \label{iv:f36:eq:1}
\end{equation}
The two root sections meet the same \(I_2\) component, so \(N\)
has degree zero on both components. Translation by \(bG\) swaps
\(E_0,E_1\), hence preserves their sum. In tensor notation the
displayed divisor equality is
$\beta^*N\simeq\pi^*M\otimes\mathcal O(E_0+E_1)$.
The canonical meromorphic divisor generators give this map, and
their reciprocal generators give its inverse. Thus \eqref{iv:f36:eq:1} transports
the specified suspension Hom line and its lift, including the
vertical correction.

\item More explicitly, write the Tate period and generator as
\[
 q_T=z^2u(z^2),\qquad Z_G=zv(z),\qquad
                  v(z)v(-z)=-u(z^2).
\]
The degree-zero root point is represented by the nonvanishing unit
\[
 Z_P=v(z)^a/u(z^2)^{a/2},\qquad
 Z_P(-z)=Z_P(z)^{-1},\qquad Z_P(0)=-1.
\]
Its line has Tate transitions
\((Z,\lambda)\sim(q_TZ,Z_P\lambda)\). These unit transitions
extend over the two-component model and realize precisely the
line in \eqref{iv:f36:eq:1}. They also retain its nonzero order-two central
Picard character.

\par\medskip\noindent\textbf{The norm lift and its phase.}
The positive global Hom section gives the contracting map covering
\(t_{-bG}\). Let \(F\) be a line lift on \(N\) of
\(t_G\), provided directly by the Tate unit transitions, and
let \(D\) denote the canonical order-two line lift as well.
Every other lift of this translation differs by a base unit.
Write
\(DFD^{-1}=c(z)F\). Since \(D^2=1\),
\(c(z)c(-z)=1\). Put $\chi=c(0)$ and take the based logarithm
$\ell(z)=\log(c(z)/\chi)$ on the root disc. The relation
$c(z)c(-z)=1$ gives $\chi^2=1$ and
$\ell(-z)=-\ell(z)$. Replace the old lift by
$F_{\rm new}=e^{\ell(z)/2}F_{\rm old}$, with inverse replacement
$F_{\rm old}=e^{-\ell(z)/2}F_{\rm new}$. Its conjugation scalar is
$e^{\ell(-z)/2}c(z)e^{-\ell(z)/2}=\chi$. Writing $F$ for this
lift gives
\[
                  DFD^{-1}=\chi F,\qquad \chi\in\{1,-1\}.
\]
The actual nonzero-linearization lift is
\(B_0=\beta_0(z)F^{-b}\). Its descent and even \(b\) imply
\(\beta_0(-z)=\beta_0(z)\). Put \(k=-nb/2\) and choose
analytic square roots of the even nonvanishing base units on the
$z^2$ disc. The constant $\chi^{-k/2}$ denotes the chosen square
root of $\chi^{-k}$, retained with its line-collar phase. Then
\begin{equation}
 A_0=\chi^{-k/2}\beta_0(z)^{n/2}F^kD
 \quad\hbox{satisfies}\quad
 A_0B_0=B_0A_0,\qquad A_0^2=B_0^n.                         \label{iv:f36:eq:2}
\end{equation}
Indeed \((F^kD)^2=\chi^kF^{2k}\); this character factor
is cancelled by the displayed scalar. The integral
choice of its phase is retained in the outer line collar.

\item For the family parameter \(r\), take
\(\lambda=r^2\), \(B_\lambda=\lambda B_0\), and
\(A_r=r^nA_0\). These are actual maps and
\(A_r^2=B_\lambda^n\). Choose Bezout integers \(r_0,s_0\) with \(r_0n+2s_0=1\). The generator
\(H=A_r^{r_0}B_\lambda^{s_0}\) satisfies
\(A_r=H^n\), \(B_\lambda=H^2\). Its source map is exactly
\[
                         h_{\rm src}=t_{-bG/2}D.
\]
The inverse source map is $D^{-1}t_{bG/2}$.
The group arrows $A_r=H^n$, $B_\lambda=H^2$ recover the old
generators, while $H=A_r^{r_0}B_\lambda^{s_0}$ is the inverse
generator change. Its multiplier contains the positive first power of the small
parameter \(r\), times a bounded line map on a compact smaller
root neighbourhood. It is uniformly contracting for small
\(r\ne0\). Thus no nonzero iterate fixes a nonzero line vector,
and the norm-shell fundamental region proves properness and
compactness as in \cref{night:P3K.15}. The quotient is smooth and its line-circle
action is free. The source action exchanges the two central
components.

\item We fix the outer signs explicitly. Normalize the real line
coordinate so that \(B\) sends \(t\) to \(t-1\), and put
\(\theta=\arg z/(2\pi)\). The actual root action is
\[
 A:(\theta,t)\longmapsto(\theta+1/2,t-n/2).
\]
The original outer angular coordinates are
\begin{equation}
                       x=2\theta,\qquad y=t+n\theta.
                                                               \label{iv:f36:eq:3}
\end{equation}
The inverse coordinate map is
$\theta=x/2$, $t=y-nx/2$.
The positive base meridian \(\alpha\) changes \(x\) by one
at fixed \(y\), while the positive outward suspension circle
\(\gamma\) changes \(y\) by one. The positive cap generator
$h$ is represented by $H^{-1}$ and changes $t$ by $1/2$:
the contracting generator $H$ changes $t$ by $-1/2$, since
$r_0n+2s_0=1$. Hence the free cap map is
\begin{equation}
                         \alpha\longmapsto-nh,
                  \qquad \gamma\longmapsto2h,               \label{iv:f36:eq:4}
\end{equation}
and its killed meridian is \(2\alpha+n\gamma\).
The exact norm-shell coordinate of \cref{night:P3K.15} straightens the bounded
norm units; the remaining source and delta periods stay in the
integral collar coefficients below.

\par\medskip\noindent\textbf{The source complement and its chain maps.}
Now take \(b=2\) and either stated source profile. Let \(P\)
be the complement of a small \(I_1^*\) tube. Its elliptic
fibration over the complementary disc has a section, so van Kampen
presents \(\pi_1(P)\) as a quotient of the elliptic lattice by
the singular-fibre relations. It is abelian. The primitive component
lattice and the unimodular source intersection form give
\(H_1(P)=0\); therefore \(\pi_1(P)=0\). The same sequence
gives \(H_2(P)=\mathbb Z^4\), with no other positive reduced
homology.

\item Use the actual source basis
\((O,F,C_0,C_1,L_1,R_0,R_1,A_{2,1},A_{2,2},G)\).
Its Gram determinant is \(-1\). The dual columns indexed by
\((O,G,A_{2,1},A_{2,2})\) give the complement pairing
\[
 J=\begin{pmatrix}
 -12&12&8&4\\12&-12&-8&-4\\8&-8&-6&-3\\4&-4&-3&-2
 \end{pmatrix}.
\]
Modulo the starred components, translation by \(2G\) has matrix
\begin{equation}
 T=\begin{pmatrix}
 -1&-2&0&0\\2&3&0&0\\1&2&-1&1\\0&1&-1&0
 \end{pmatrix},\qquad U=T^{-t}.
                                                               \label{iv:f36:eq:5}
\end{equation}
For example \([2G]=-[O]+2[G]+[A_{2,1}]\) and
\([3G]=-2[O]+3[G]+2[A_{2,1}]+[A_{2,2}]\); translation sends
\(A_{2,1}\) to \(-A_{2,1}-A_{2,2}\) and \(A_{2,2}\)
to \(A_{2,1}\). For each profile, the ordered quotient classes
$(O,G,A_{2,1},A_{2,2})$ map to the four standard basis vectors
of $\mathbb Z^4$, with inverse sending those vectors back to
the named classes. Both maps carry the pairing and translation
to the displayed $J,T$. Direct multiplication gives $JU=TJ$.
The actual contracting translation is the inverse, with matrices
\(T^{-1},U^{-1}\).

\item For clarity we give the exact chain comparison to the auxiliary
positive-translation calculation. The diffeomorphism
\begin{equation}
 T_{t_{-2G}}P\longrightarrow T_{t_{2G}}P,
                     \qquad[p,t]\longmapsto[p,-t]             \label{iv:f36:eq:6}
\end{equation}
has inverse $[p,t]\mapsto[p,-t]$, with the mapping-torus
domains exchanged. It fixes source cycles and reverses the
suspension circle. The boundary
complex has groups \(\mathbb Z,\mathbb Z^4,\mathbb Z^4,
\mathbb Z\) in degrees zero through three and sole differential
\(d_2=J\). It is the Poincare--Lefschetz cone for \(P\).
Both absolute and relative split complexes have free homology in
even degrees, so the naturality homotopy has no degree-one term.
Taking the mapping-torus cone therefore gives the actual boundary
and inclusion maps. In degrees one, two, three, \eqref{iv:f36:eq:6} has
chain matrices
\[
 \Phi_1=\operatorname{diag}(I_4,-1),\quad
 \Phi_2=\operatorname{diag}(I_4,-T^{-1}),\quad
 \Phi_3=\operatorname{diag}(1,-U^{-1}).
\]
The inverse chain maps are
$\Phi_1^{-1}=\Phi_1$, $\Phi_2^{-1}=\operatorname{diag}(I_4,-T)$,
and $\Phi_3^{-1}=\operatorname{diag}(1,-U)$.
The identities $JU=TJ$ and the corresponding inverse identity
verify their chain squares. The positive-model degree-two cycle columns
are
\[
 R_2=\begin{pmatrix}
 -1&0&1\\0&0&0\\-1&0&0\\-1&0&2\\
 -2&3&-2\\2&-3&0\\2&-2&0\\1&-1&0
 \end{pmatrix};
\]
the actual columns are exactly \(\Phi_2^{-1}R_2\).

\item Write \((\epsilon,r_2,s_2)\) for these boundary classes,
with orders \((2,0,0)\), and \((\tau,g)\) for the exterior
classes, of orders \((2,0)\). Their actual inclusion and fibre
classes are
\begin{equation}
 i_2=\begin{pmatrix}1&0&-2\\0&0&1\end{pmatrix},\qquad
 F_{\partial}=\epsilon-2r_2,\qquad F_W=\tau.                  \label{iv:f36:eq:7}
\end{equation}
In particular the fibre is the nonzero order-two exterior class.
The cap retracts onto the mapping torus of the \(I_2\) reflection.
Its \(H_2\) is generated by one component-orbit class \(C\),
and the actual fibre specializes to \(2C\). Thus, for the actual
integral collar coefficient \(\kappa\), its boundary map is
\[
             (\epsilon,r_2,s_2)\longmapsto(0,-1,\kappa)C.
\]
The entire degree-two Mayer--Vietoris map is
\begin{equation}
 D_2=\begin{pmatrix}
 1&0&-2\\0&0&1\\0&1&-\kappa
 \end{pmatrix}.                                               \label{iv:f36:eq:8}
\end{equation}
The first source and target generators have order two and map
identically; the free block is unimodular. Its inverse on the displayed groups is
\[
(x,y,z)\longmapsto(x+2y,z+\kappa y,y),
\]
with the first coordinate taken modulo two. Both compositions
are the identity for every integer $\kappa$. Equivalently the explicit
basis change \(s_{2,\mathrm{new}}=s_2+\kappa r_2\) makes its
cap column zero and preserves its exterior column. Its inverse
is $s_2=s_{2,\mathrm{new}}-\kappa r_2$; the original marked cap
and its full integer $\kappa$ remain in these mutually inverse
basis maps.

\par\medskip\noindent\textbf{The remaining maps and fundamental group.}
The cap central graph has generator \(\eta\), reversed by the
affine reflection. Thus
\[
 \pi_1(\mathrm{cap})=
       \langle h,\eta\mid h\eta h^{-1}=\eta^{-1}\rangle,
\]
\(H_1=\mathbb Zh\oplus\mathbb Z/2\eta\), and
\(H_2=H_3=\mathbb Z\). Let \(u,w\) be the vanishing and
graph periods on the source boundary. In the positive outward
\(\gamma\) convention its affine relation is
\(\alpha\gamma\alpha^{-1}=\gamma w^b\). The actual map,
retaining the graph-path integer \(c\), is
\begin{equation}
 u\mapsto1,\qquad w\mapsto\eta,\qquad
 \alpha\mapsto h^{-n}\eta^c,\qquad
 \gamma\mapsto h^2\eta^{-b/2}.                               \label{iv:f36:eq:9}
\end{equation}
The commutator identity verifies the graph correction. In degree
one, with the target cap signs absorbed into its chosen generators,
the complete matrix for \(b=2\) is
\[
 D_1=\begin{pmatrix}1&c&-1\\0&-n&2\\0&0&1\end{pmatrix}.
\]
Its first source and target entries have order two. Their map is
the identity and the free determinant is $-n$.
The cokernel map to $\mathbb Z/|n|$ sends the target generators
$(\eta,h,\gamma)$ to $(0,1,-2)$; its inverse sends $[a]$ to
the class of $ah$. The first column kills $\eta$, the last
gives $\gamma=-2h$, and the middle gives $nh=0$.
The kernel is zero because the torsion column is the identity
and the free $2\times2$ block has nonzero determinant.

\item In degree three use the oriented source boundary and the positively
oriented fibre--gamma trace. The exterior row is \((0,1)\).
The cap generator is the trace of the sum of the two components
through one positive \(h\) turn. The norm powers and
\eqref{iv:f36:eq:4} give cap row \((-n,2)\). A graph correction is a
path inside the two-dimensional central source and adds no
three-homology class. Thus
\[
                       D_3=\begin{pmatrix}0&1\\n&-2\end{pmatrix}.
\]
Its cokernel is identified with $\mathbb Z/|n|$ by
$(x,y)\mapsto[2x+y]$, with inverse $[a]\mapsto[(0,a)]$.
Its two column relations are $ne_2=0$ and $e_1=2e_2$;
its determinant is $-n$, so its kernel is zero.
In degree zero the map is \((1,-1)^t\); in degree four the
domain is \(\mathbb Z\) and the target is zero. These specify
every nonzero Mayer--Vietoris map and give the stated integral
homology.

\item For van Kampen, \(\pi_1(W)=\mathbb Z\gamma\). Gluing kills
\(u,w,\alpha\), hence \(\eta=1\), \(h^n=1\), and
\(\gamma=h^2\). Since \(n\) is odd, the resulting group is
identified with $\mathbb Z/|n|$ by $h\mapsto[1]$,
$\gamma\mapsto[2]$, with inverse $[a]\mapsto h^a$.
The same Bezout identity makes $\gamma$ a generator for odd $n$.

\par\medskip\noindent\textbf{The six-dimensional Hopf filling.}
For \(n=\pm1\), \(Y\) is simply connected and has the
integral homology of the five-sphere, hence is the standard smooth
five-sphere by Hurewicz, Whitehead and $\Theta_5=0$
\cite[table on p.~504 and first remark on p.~505]{KervaireMilnor1963},
as in the retained topology construction of \cref{night:P3K.22}.
The simple whole zero still has the same actual cusp chart and
fixed sphere \(F\cong S^2\), with normal circle weights
\((-1,+1)\). The normal Hopf meridian and its $SU(2)$ framing
are the marked quaternion maps in
\hyperref[iv:k23:part:products]{the product construction}; their
coordinate inverses retain the physical circle and the meridian
orientation. On \(Y\setminus\operatorname{int}\nu F\),
Alexander duality gives the cohomology of \(S^2\). The normal
Hopf meridian has Euler value one, so the principal-circle Gysin
sequence gives the homology of \(S^3\), and its homotopy sequence
gives trivial fundamental group. Gluing \(F\times D^4\) along
\(F\times S^3\), using the actual normal \(SU(2)\) framing,
has maps \((1,-1)^t\) in degree zero, \(-1\) in degree two,
\(1\) in degree three, and zero from \(\mathbb Z\) in degree
five. Thus the resulting \(X\) is simply connected with the
integral homology of \(S^6\). Hurewicz, Whitehead and $\Theta_6=0$, with the same classical
locator, give the standard smooth sphere.

\item For general odd \(n\), removing a codimension-three fixed sphere
preserves \(\pi_1(Y)\). Its local Hopf meridian still makes the
circle-boundary map onto \(\pi_1(S^1)\), so the free-circle
piece has the same fundamental group as its orbit. The simply
connected fixed tube and its simply connected boundary do not
change that group. Hence \(\pi_1(X)=\mathbb Z/|n|\), and a diffeomorphism to $S^6$ would induce an isomorphism
from this group to the trivial group. Its order therefore forces
$|n|=1$.

\end{enumerate}
\end{proof}

\begin{theorem}[Reduced type III caps on the marked $E_7$ source]\hypertarget{tag-02SE}{}\label{night:P3F.37}
\StatementRecord{night:P3F.37}{proved}{02SE}{\SeriesRef{night:P3F.2}, \SeriesRef{night:P3F.9}, \SeriesRef{iv:correction:P3K.22}, \SeriesRef{iv:correction:P3K.24}}
Let $S$ be the minimal regular surface of
\[
 y^2=x^3+tx+1,\qquad G=(0,1),\qquad
 M=\mathcal O_S([2G]-[O]),\qquad Q=G.
\]
Choose any one of its three nodal fibres as the simple whole-fibre
zero of the linearization. For every $m=4l+3$, $l\ge0$, the
explicit root and affine norm below give a reduced type III cap
at the type III* fibre. Its marked meridian is
$m q+\gamma$, where $q$ is the positive base meridian and
$\gamma$ is the outward suspension loop.
The resulting construction is a proper holomorphic family over a
punctured $r$-disc, with scalar $\lambda=r^m$. Every fibre is
orientation-preservingly diffeomorphic to the standard $S^6$.

\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}
\begin{enumerate}
\item \par\medskip\noindent\textbf{The source and its reduced root.}
The three finite discriminant roots are the distinct roots of
$4t^3+27$ and give $I_1$ fibres. At infinity put
$q=1/t$, $x_0=q^2x$, $y_0=q^3y$. The exact equation is
\[
 y_0^2=x_0^3+q^3x_0+q^6,\qquad G=(0,q^3).
\]
It has type III*. The source is rational, as witnessed on a
nonempty open set by $t=(y^2-x^3-1)/x$.
On $x\ne0$ the projection to $(x,y)$ has inverse
$(x,y)\mapsto(x,y,(y^2-x^3-1)/x)$.
The infinity coordinate change has inverse
$t=q^{-1},x=q^{-2}x_0,y=q^{-3}y_0$ on its overlap. The marked section data
of \cref{night:P3F.2} give $h(G)=1/2$, $G\cdot O=0$, and the nonidentity
component of the $E_7$ fibre. The height discriminant identity
then proves that $G$ is primitive and that the Mordell--Weil group
has no torsion. Indeed, writing $d$ for its index in the free
rank-one group and $e$ for the torsion order, the source
discriminant gives $1=2(1/(2d^2))/e^2$, hence $d=e=1$. The section $2G$ has identity component and height
two, hence $2G\cdot O=0$ on this rational surface. Therefore
$M$ has multidegree zero on every component. Restricting the
actual Hom line to $O$ gives its degree
\[
 (2G)\cdot O+1-G\cdot O+(-G)\cdot O=1.
\]
Its vertical divisor has zero degree on each component, so it is
a whole-fibre pullback. Its section can consequently have its
sole simple zero at the selected $I_1$. Denote its line map by
$B_0$; it covers $t_{-G}$, and the contracting lift is
$B_\lambda=\lambda B_0$.

\item For $m=4l+3$ and $k=3l+2$ make the actual substitution
\[
 q=z^m,\qquad x_0=z^{2k}X,\qquad y_0=z^{3k}Y.
\]
On the fixed root chart $z\ne0$ the inverse fibre-coordinate
map is $X=z^{-2k}x_0$, $Y=z^{-3k}y_0$.
The identities $3m-4k=1$ and $6m-6k=6(l+1)$ give the
minimal equation and its marked section
\begin{equation}
 Y^2=X^3+zX+z^{6(l+1)},\qquad G'=(0,z^{3(l+1)}).       \label{iv:f37:eq:1}
\end{equation}
Its only surface singularity over zero is the ordinary double
point with quadratic part $Y^2-zX$. One point resolution gives
a smooth source with a reduced III fibre. For example, at $m=3$
the chart $Y=Xv$, $z=Xw$ is
\[
 v^2=X+w+X^4w^6.
\]
The components $X=0$ and $w=0$ meet with tangency order two.
For general $l$ this chart is
\[
v^2=X+w+X^{6l+4}w^{6l+6},
\]
with blowdown $(X,v,w)\mapsto(X,Xv,Xw)$ and inverse
$(X,Y,z)\mapsto(X,Y/X,z/X)$ on $X\ne0$.
The $z$ chart is $X=zu$, $Y=zv$, with equation
\[
v^2=zu^3+u+z^{6l+4}.
\]
Its blowdown is $(u,v,z)\mapsto(zu,zv,z)$, with inverse
$(X,Y,z)\mapsto(X/z,Y/z,z)$ on $z\ne0$.
The $Y$ chart, $X=Ya$, $z=Yb$, has
$1=Ya^3+ab+Y^{6l+4}b^{6l+6}$ and the same coordinate
division inverse on $Y\ne0$. These charts resolve the point;
their displayed equations are smooth along the exceptional
curve, and the two central components have tangency order two.
The exact deck is
\begin{equation}
 D(X,Y,z)=(\zeta_m^{-2k}X,\zeta_m^{-3k}Y,\zeta_m z).   \label{iv:f37:eq:2}
\end{equation}
It extends on the resolution and fixes both component labels.
At $m=3$ its chart formula is
$(X,v,w)\mapsto(\zeta_3^2X,\zeta_3v,\zeta_3^2w)$.
In the $z$ chart the section $G'$ is
$(u,v)=(0,z^{3l+2})$ and meets the exceptional component.
The zero section meets the other component; the component group
is $\mathbb Z/2$, so $2G'$ meets its identity component.
The good fourth-root comparison is also explicit: set
$z=w^4$, $X=w^2\widehat X$, $Y=w^3\widehat Y$.
Then $\widehat Y^2=\widehat X^3+\widehat X+w^{6m}$,
and $G'=(0,w^{3m})$ has central limit $(0,0)$, the nonzero
two-torsion point. The inverse fibre-coordinate divisions on
$w\ne0$ recover the reduced model and its marking.

\par\medskip\noindent\textbf{The source norm and its line.}
Multiplication by the odd integer $m$ is a bijection on the
central smooth Neron group. On its additive identity component
its derivative is $m$, and on its component group $\mathbb Z/2$
it is invertible. The analytic inverse-function theorem gives the
unique local section $R$ with $mR=G'$ and the prescribed central
point. Uniqueness gives $D(R)=R$. The source translation extends
over the whole minimal regular surface: resolve its graph, or
apply the resolved addition and canonical-form comparison used
in \cref{night:P3K.22}. A remaining exceptional curve would have to be a
vertical $(-1)$-curve on a relatively minimal source. Thus
\[
                   a_0=t_{-R}D,\qquad a_0^m=t_{-G'}.
\]
Its inverse is $D^{-1}t_R$.
Since $D(R)=R$, multiplication gives
$(t_{-R}D)^m=t_{-mR}=t_{-G'}$.
The nonidentity component class of $R$ exchanges the two III
components, while the deck fixes their labels.

\item Put $N=\mathcal O([2G']-[O])$. Pull $M$ to the resolved fibre
product first. Its degree on a curve mapping to a point is zero,
and its degree on the transform of every source-fibre component
is zero as well. It therefore descends through each actual
$(-1)$-contraction of the relative minimalization, by the blowup
Picard decomposition. Its comparison with $N$ has a vertical
divisor of degree zero on the two III components. The matrix
\[
                    \begin{pmatrix}-2&2\\2&-2\end{pmatrix}
\]
has integral kernel $\mathbb Z(1,1)$, so this difference is an
integer whole fibre, principal on the disc. Its base powers
$z^j,z^{-j}$ give mutually inverse comparisons in the divisor
frames; their deck factors are carried with those frames.
This identifies the line, including its descended deck lift; that lift has $D^m=1$
and commutes with the pullback $B_0$.

\item Construct an invertible line lift $L$ covering $t_{-R}$ with its full vertical divisor. For $P=2G'$, the chord
through $P,-R$, divided by the vertical function through $P-R$,
has fibre divisor
\[
                        P+(-R)-(P-R)-O.
\]
This is the divisor of $\operatorname{Hom}(t_R^*N,N)$ in the
specified direction. Its remaining vertical divisor has degree
zero on both components. The displayed matrix makes it an
integer whole fibre, removed by the corresponding base power.
The tangent formulas at coincident points give the same
meromorphic section and its extension. The inverse line arrow
uses its reciprocal at the inverse source point $t_Rp$;
both composites cancel the complete horizontal and vertical
divisor generators.

\item Deck conjugation acts on the rank-one free module of such Hom
sections. Let $\chi$ be its central character. The finite average
\[
 L_{\rm eig}=\frac1m\sum_{j=0}^{m-1}
                 \chi^{-j}D^jLD^{-j}
\]
is nonzero at the central fibre and invertible after shrinking.
It satisfies $DL_{\rm eig}D^{-1}=\chi L_{\rm eig}$ and
$\chi^m=1$. Both $L_{\rm eig}^m$ and $B_0$ cover $t_{-G'}$.
Their ratio is a nonvanishing base function: scalar ratios are
constant on compact connected fibres. Deck invariance makes it
a function $u(q)$. Consequently
\[
 (L_{\rm eig}D)^m=\chi^{m(m-1)/2}u(q)B_0.
\]
Choose a based analytic root
$\rho(q)^m=\chi^{m(m-1)/2}u(q)$ and put
$A_0=\rho(q)^{-1}L_{\rm eig}D$.
Its inverse is $D^{-1}L_{\rm eig}^{-1}\rho(q)$, evaluated
on the corresponding inverse source. The resulting line map satisfies
\begin{equation}
                   A_0^m=B_0,\qquad A_0B_0=B_0A_0.     \label{iv:f37:eq:3}
\end{equation}
For this odd $m$, $m(m-1)/2$ is a multiple of $m$,
so the displayed character factor equals one. With $\lambda=r^m$ and $A_r=rA_0$ the
identity is exactly $A_r^m=B_\lambda$.

\item On a smaller compact source tube the norm ratios of $A_0$ and
its inverse are bounded. For small $|r|$, $A_r$ is strictly
contracting. Thus $N^\times/\langle A_r\rangle$ is a smooth
proper cap, with its compact norm shell as a fundamental region.
The line circle is free everywhere on this cap: equality of a
unit rotation and an iterate $A_r^j$ forces $j=0$ by strict
contraction, and then forces the rotation to be the identity.
This includes both components and their tangency point.

\par\medskip\noindent\textbf{The annular map and marked meridian.}
Use an outward increasing compatible log-norm coordinate $u$.
Here a loop denoted by $q$ is the positive meridian of the
coordinate $q=1/t$.
The actual cap identification is
\[
       (p,z,u)\sim(a_0p,\zeta_mz,u-1).
\]
The positive suspension generator is $h=A_r^{-1}$, and the
ordinary outward generator is $\gamma=B_\lambda^{-1}=h^m$.
Choose the positive root cut crossing to be the single map
$A_r$, without an additional $B_\lambda$ iterate. In real
angular coordinates its marking is
\[
 \frac{\arg z}{2\pi}=\frac{\arg q}{2\pi m},\qquad
 u_{\rm cap}=m u_{\rm ordinary}-\frac{\arg q}{2\pi}.
\]
The inverse angular map is
$\arg q/(2\pi)=m\arg z/(2\pi)$ and
$u_{\rm ordinary}=(u_{\rm cap}+\arg q/(2\pi))/m$.
Thus $q\mapsto-h$, $\gamma\mapsto mh$, and the killed
meridian is exactly $mq+\gamma$.

\item Here is a holomorphic realization of that marking. On a simply
connected sector a degree-zero source line has the constant-factor
presentation
\[
 (a,V)\sim(a+1,V),\qquad
 (a,V)\sim(a+\tau,e^{2\pi i\beta}V).
\]
The multiplication $(a,V)(a',V')=(a+a',VV')$ is its actual
commutative extension group. A line map covering a translation
lifts with a doubly periodic holomorphic multiplier, hence a
constant multiplier. The annular cap is a torsor for this same
group, with its cocycle relation precisely \eqref{iv:f37:eq:3}. Lift the
cocycle to the holomorphic Lie bundle. Its integral period
two-cocycle is a coboundary because the annulus retracts onto a
circle. Remove it, and solve the resulting Lie cocycle using
$H^1=0$ for a holomorphic vector bundle on the Stein annulus.
For each resulting zero-cochain $b_i$, translation by $b_i$
and translation by $-b_i$ are mutually inverse holomorphic
gluing maps in this exact extension group. The same exact sequence makes the
component map onto $H^1$ of the period local system surjective.
Its gamma class is primitive: the invariant integral quotient
$\psi$ takes gamma to one and the other periods to zero.
Choose the component with cut crossing $A_r$ itself; an additional
$B_\lambda^j$ is removed by the section of gamma winding $j$.
All source and line-circle phases remain in these translations.

\item Fix the arrow $F_c:\text{ordinary}\to\text{cap}$ and use the
physical character $V=e^{2\pi i\zeta_2}$, with
$c=\log\lambda/(2\pi i)$. Write $s=\log q/(2\pi i)$.
Its Lie translation obeys $g_c(s+1)=Dg_c(s)+a_c$.
Solving once at $c_0$ and adding $(c-c_0)s\delta/m$ gives its
exact parameter dependence. On a real angular cut its multiplier
is $r^s$, which is the norm marking displayed above. Since the
cap chart is identical at $c$ and $c+m$, the inverse closing map
is $F_c^{-1}F_{c+m}$, with multiplier $q$ near infinity.
Globally its multiplier is
\[
                    (t-t_c)^{-1}=\frac{q}{1-t_cq}.
\]
The positive parameter deck is
$F_{c+m}^{-1}F_c$, inverse to $F_c^{-1}F_{c+m}$;
its ordinary multiplier is $t-t_c$.
Their products are the identity on every displayed annulus. At the chosen cusp
multiplication by $t-t_c$ is, modulo $B_\lambda$, translation
by $+G$ and an invertible scalar unit. Both extend in the actual
nodal and Mumford charts, as does the inverse. At the other
fillings it is a unit; the displayed unit at infinity extends
over the III cap. The maps agree on their specified annuli.
They descend the construction to $r=e^{2\pi ic/m}$, and compact
norm shells give properness on each compact parameter annulus.

\par\medskip\noindent\textbf{The source-complement lattice.}
Use the integral divisor basis $O,F,C_0,\ldots,C_6,G$, where the
$E_7$ Cartan graph has edges
\[
 (0,1),(1,2),(2,3),(3,4),(4,5),(2,6),
\]
and $G$ meets $C_5$. The inverse Cartan column is
\[
 R_1=(1,2,3,5/2,2,3/2,3/2)^t.
\]
The full source Gram matrix has determinant $-1$, with
$O^2=G^2=-1$, $OF=GF=1$ and $GC_j=\delta_{j5}$.
Writing $Q_{\rm src}$ for this Gram matrix and $b_i$ for
the named classes, the coordinate inverse sends $\xi$ to
$Q_{\rm src}^{-1}(\xi\cdot b_i)_i$.
The determinant $-1$ makes this inverse integral, so these
classes are an integral basis. The full III* component
lattice, generated by $F$ and the seven $C_j$, is primitive.
For $V=S\setminus\operatorname{int}N_{III^*}$, excision and
the unimodular intersection pairing give
\begin{equation}
 H_1(V)=H_3(V)=0,\qquad H_2(V)=\mathbb ZF\oplus\mathbb ZM,
 \quad M=P_{2G}-O=2G-2O-F+2R_1.                       \label{iv:f37:eq:4}
\end{equation}
Orthogonality to $F$ and the root block forces the $G$ coefficient
to be even, proving this integral kernel description. The actual
source suspension $T=t_{-G}$ acts by
\begin{equation}
                         TF=F,\qquad TM=M-F.           \label{iv:f37:eq:5}
\end{equation}
For example the exact section formula
$P_{-G}=2O+2F-G-2R_1$ verifies the second equality directly.

\item The three nodal vanishing cycles generate the full elliptic
lattice. Rank one would make their monodromy product have trace
two. If their rank-two span had index $d>1$, every pairwise
determinant would be divisible by $d$. The trace of the product
of the three transvections is then $2$ modulo $d^2$: its quadratic
terms are determinant squares and its cubic term is their product.
The product is inverse to the III* monodromy and has trace zero.
Thus $d^2\mid2$, so $d=1$. Van Kampen with the section over
the disc base now gives $\pi_1(V)=1$.

\item The actual circle orbit exterior is the mapping torus of $T$ on
$V$. Its inclusion of the chosen cusp uses the relative nodal
orbit-product map of \cref{night:P3F.9}. Denote
it by $W_V$. Wang's sequence and \eqref{iv:f37:eq:5} give
\[
 \pi_1(W_V)=\mathbb Z\gamma,\quad H_1(W_V)=\mathbb Z,
 \quad H_2(W_V)=\mathbb Z[M],\quad H_3(W_V)=\mathbb Z[F],
 \quad H_4(W_V)=0.
\]
The compact middle pairing is zero: the $H_3$ generator is the
trace of $F$, and $F\cdot M=0$ in a source slice.

\par\medskip\noindent\textbf{The primitive gluing maps.}
For the source boundary $L=\partial N_{III^*}$,
\[
 H_1(L)=\mathbb Zq\oplus\mathbb Z/2\,\eta,
 \qquad H_2(L)=\mathbb ZF.
\]
The inverse Cartan column $R_1$ modulo the root lattice is the
nonzero class $\eta$. Thus $Tq=q-\eta$ and $T\eta=\eta$.
An equivalent marked three-torus bundle for $E=\partial W_V$
has matrix
\[
 J=\begin{pmatrix}0&1&-1\\-1&0&0\\0&0&1\end{pmatrix}
\]
over $q$, in the elliptic and gamma basis. Its fibre map is
$(u,v,g)\mapsto(v-g,-u,g)$, with inverse
$(u',v',g')\mapsto(-v',u'+g',g')$.
Both $J-I$ and
$\bigwedge^2J-I$ have Smith factors $(1,1,0)$. Their primitive
invariant vector and degree-two coinvariant functional are
$(-1,1,2)^t$ and $(2,-1,-1)$, respectively.
Here are the integral maps in the ordered slice basis
$(e_1,e_2,\gamma)$ and its exterior-square basis.
The columns of $J-I$ span $e_1,e_2$:
$e_1=-c_3$, $e_2=-c_1+c_3$.
Its cokernel map is $(x,y,z)\mapsto z$, with inverse
$n\mapsto[(0,0,n)]$, and its kernel is generated by
$(-1,1,2)$.
The nonzero columns of $\bigwedge^2J-I$ are
$(-1,-1,-1)$ and $(0,1,-1)$.
Their image is the kernel of $(x,y,z)\mapsto2x-y-z$:
the column coefficients are $(-x,y-x)$, and substitution
recovers every vector in that kernel.
The inverse quotient map sends $n$ to $[(0,-n,0)]$;
the invariant kernel is generated by $(1,0,0)$.
Thus take $z_1$ to be the degree-two coinvariant class
$-e_1\wedge\gamma$ and choose $z_2$ above the primitive
invariant $(-1,1,2)$ with the signed representative below.
For $\xi\in H_2(E)$, write its Wang image as
$b(-1,1,2)$ and apply the degree-two coinvariant functional
to $\xi-bz_2$ to obtain $a$. These coordinates have inverse
$(a,b)\mapsto az_1+bz_2$. Hence
\begin{equation}
 H_1(E)=\mathbb Zq\oplus\mathbb Z\gamma,
 \quad H_2(E)=\mathbb Zz_1\oplus\mathbb Zz_2,
 \qquad F=2z_1.                                      \label{iv:f37:eq:6}
\end{equation}
Poincare--Lefschetz duality and the zero compact middle pairing
make $H_2(E)\to H_2(W_V)$ onto with primitive kernel. Since $F$
maps to zero, that kernel is $\mathbb Zz_1$.

\item The signed second column has an actual relative-Wang representative.
Let $D_O$ be the punctured zero section, with boundary $q$, and
choose a boundary two-chain $C$ with $\partial C=2(Tq-q)$.
Then $2(TD_O-D_O)-C$ is a cycle. Changing $C$ adds a multiple
of $F$, zero in the target. Closing the section discs gives
\[
                  2(P_{-G}-O)=-M+3F-2R_1.
\]
The last two terms are in the removed fibre lattice, so the
second column is exactly $-M$.

\item The cap orbit $W_U$ is the mapping torus of $a_0$ on the III
tube. That tube retracts onto two spheres meeting at one point,
and $a_0$ exchanges them. Thus
\[
 \pi_1(W_U)=\mathbb Zh,\qquad H_2(W_U)=\mathbb ZC,
 \qquad H_3(W_U)=\mathbb Z(C_0+C_1).
\]
The incoming elliptic fibre specializes to $C_0+C_1$, giving
$F\mapsto2C$. Equation \eqref{iv:f37:eq:6} gives $z_1\mapsto C$.
Write $z_2\mapsto\kappa C$. The actual degree-two
Mayer--Vietoris matrix is
\begin{equation}
 D_2=\begin{pmatrix}0&-1\\-1&-\kappa\end{pmatrix},
 \qquad \det D_2=-1.                                 \label{iv:f37:eq:7}
\end{equation}
The full inverse of $D_2$ is
$(x,y)\mapsto(\kappa x-y,-x)$, as direct substitution
in both directions verifies.
The determinant-one boundary operation $z_2\mapsto z_2-\kappa z_1$
makes its lower-right entry zero and leaves the exterior column
$-M$ unchanged. Writing the new class as $z_{2,\rm new}$,
the inverse is $z_2=z_{2,\rm new}+\kappa z_1$.
The degree-one meridian retains its original coordinates.

\item The cap norm already gave $q\mapsto-h$, $\gamma\mapsto mh$;
the exterior sends $q$ to zero and gamma to its generator.
Consequently the full degree-one matrix is
\begin{equation}
              D_1=\begin{pmatrix}0&1\\1&-m\end{pmatrix},
              \qquad\det D_1=-1.                     \label{iv:f37:eq:8}
\end{equation}
We specify the higher maps as well. A primitive basis of $H_3(E)$
is the oriented source boundary $L$ followed by the source-fibre
gamma trace $F\gamma$. In the three-torus bundle description,
the former projects to the primitive invariant $F$ over $q$,
and the latter is the fundamental three-torus in a base slice.
The exterior row is $(0,1)$: $L$ bounds in the source complement
and $F\gamma$ is its Wang generator. For the cap, use the actual
projection to its norm-circle coordinate. On $L$ it has degree
$-1$, and on $F\gamma$ it has degree $m$, by the marked formula
$u=m\gamma-\arg q/(2\pi)$. At a regular norm value the corresponding
source cycle is the generic elliptic fibre. Its actual specialization
is $C_0+C_1$, the primitive invariant generator of the cap's source
$H_2$. Thus the cap row is exactly $(-1,m)$; there is no further
three-class from the source tube, which retracts onto its
two-dimensional central fibre. The full degree-three matrix is
\begin{equation}
 D_3=\begin{pmatrix}0&1\\1&-m\end{pmatrix},
 \qquad \det D_3=-1.                                  \label{iv:f37:eq:9}
\end{equation}
Both $D_1$ and $D_3$ have inverse
$(x,y)\mapsto(y+mx,x)$; both compositions are the identity.
In degree four the map is $D_4:\mathbb Z\to0$, since both
pieces have $H_4=0$. In degree zero it is the incidence column
$D_0=(1,-1)^t$. These specify every nonzero gluing degree.

\item The elliptic boundary loops die in both cyclic fundamental groups.
Van Kampen gives the presentation
$\langle\gamma,h\mid h^{-1}=1,\ \gamma=h^m\rangle$.
Its relations first give $h=1$ and then $\gamma=1$, so the
unique maps to and from the trivial group are inverse.
Equations \eqref{iv:f37:eq:7}--\eqref{iv:f37:eq:9}, $D_4$, and $D_0$ give all integral
sphere homology groups: only $H_0(Y)=H_5(Y)=\mathbb Z$ remains.
Hurewicz, Whitehead and $\Theta_5=0$ identify this orbit
with the standard $S^5$
\cite[table on p.~504 and first remark on p.~505]{KervaireMilnor1963}.

\item The only fixed set of the line circle is the single index-one
cusp sphere, with its actual $\mathcal O(-1)^{\oplus2}$ chart
and primitive Hopf meridian. The integral Gysin and fixed-tube
Mayer--Vietoris calculation of \cref{night:P3K.22} therefore gives
$\pi_1(X)=0$ and $H^*(X;\mathbb Z)=H^*(S^6;\mathbb Z)$.
Hurewicz, Whitehead and $\Theta_6=0$, with the same classical
locator, identify its oriented smooth type with the standard
sphere. The physical scalar return of this family is evaluated in
\cref{iv:correction:P3K.24}.

\end{enumerate}
\end{proof}

\begin{theorem}[Starred and type-IV caps on \(I_1^*+IV+I_1\)]\hypertarget{tag-02SF}{}\label{night:P3F.38}
\StatementRecord{night:P3F.38}{proved}{02SF}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3K.15}}
Let \(S\to\mathbb P^1\) be the marked rational elliptic source
\(I_1^*+IV+I_1\) of \cref{night:P3F.36}, and use
\[
 M=\mathcal O_S([aG]-[O]-L_0),\qquad Q=bG,
\]
with a simple whole-fibre zero at the \(I_1\) value. Here \([aG]\)
denotes the section obtained by elliptic multiplication. There are
holomorphic two-cap constructions for all the following data, with the
specified elliptic, \(\gamma\)- and \(\delta\)-collar maps:
\[
\begin{array}{c|c|c}
(a,b)&\text{starred cap}&\text{type-IV cap}\\\hline
(6,2)&(2,n_*),\ n_*\text{ odd}&(m,n_4),\ m\equiv1\pmod3\\
(2,6)&(2,n_*),\ n_*\text{ odd}&(m,n_4),\ 3\mid m
\end{array}
\]
In both rows \(m>0\) and \(\gcd(m,n_4)=1\). Put
\(D=mn_*+2n_4\). For the vertical cusp fan, the circle orbit space
\(Y\) has
\[
 \pi_1(Y)=\mathbb Z/|D|,\qquad
 H_j(Y;\mathbb Z)=
 \begin{cases}\mathbb Z,&j=0,5,\\
 \mathbb Z/|D|,&j=1,3,\\0,&j=2,4.
 \end{cases}
\]
For every allowed one-vertex unimodular cusp fan, the resulting
six-manifold \(X\) is diffeomorphic to the standard \(S^6\) exactly
for \(D=1\) or \(D=-1\). The sphere parameters are equivalently
\(m\equiv1\pmod6\) in the first row and \(m=3k\) with \(k\)
odd in the second, together with
\[
 n_*\text{ odd},\qquad
 n_4=(\varepsilon-mn_*)/2,\qquad\varepsilon\in\{1,-1\}.
\]
The first-row case \(m=1,n_4=0\) is the construction of
\cref{night:P3F.36}.
\end{theorem}

\begin{proof}
\begin{enumerate}
\item \textbf{The two type-IV roots.}
Write the marked reduced-IV equation as
\[
 y^2=x^3+q^2f(q)x+q^2g(q),\qquad g(0)\ne0.
\]
For \((a,b)=(6,2)\), put \(m=3\ell+1\), \(q=z^m\),
\(x=z^{2\ell}X\) and \(y=z^{3\ell}Y\). This gives
\[
 Y^2=X^3+z^{2\ell+2}f(z^m)X+z^2g(z^m).
\]
On the punctured fibre product the inverse is
\((X,Y,z)=(z^{-2\ell}x,z^{-3\ell}y,z)\), with the chosen
root coordinate \(z\) retained. The minimal regular central fibre
is IV. Its deck transformation and inverse are
\[
 \sigma(X,Y,z)=(\zeta_m^{-2\ell}X,\zeta_m^{-3\ell}Y,\zeta_mz),
 \qquad
 \sigma^{-1}(X,Y,z)=(\zeta_m^{2\ell}X,\zeta_m^{3\ell}Y,\zeta_m^{-1}z).
\]
In the blowup chart \(X=zX_1,Y=zY_1\), the two nonidentity
components are labelled by \(Y_1=\pm\sqrt{g(0)}\).
The character on \(Y_1\) is \(\zeta_m^{-(3\ell+1)}=1\),
so \(\sigma\) fixes each component label. The line
\(N=\mathcal O([6G']-[O'])\) has degree zero on every component,
and \(Q'=2G'\) has component two. Multiplication by \(m\)
has derivative \(m\) on the additive identity component of the
smooth N\'eron group, and induces a bijection of its component group
\(\mathbb Z/3\). It therefore gives an analytic local isomorphism.
The selected local section \(R\) with \(mR=Q'\) is unique and
\(\sigma\)-invariant.

\item Compare the pulled-back source line on the resolved fibre product
with the line on the minimal root. Every curve contracted in relative
minimalization has degree zero for the pulled-back line, since its source
component degree is zero. Descend through these point contractions and
call the descended line \(\mathcal E\), with deck lift \(\rho\). Its ratio with \(N\) is
generically trivial and has degree zero on every component. The
proper-direct-image construction of \cref{night:P3K.15} gives
\[
 \mathcal E=N\otimes\mathcal O(kF),\qquad F=(z=0),\quad k\in\mathbb Z.
\]
Write the nonvanishing base factor of the chosen punctured line
correspondence as \(u(z)\). The isomorphism \(\Phi:\mathcal E\to N\)
multiplies the divisor frame \(z^{-k}\) by \(u(z)z^k\), and
its inverse multiplies by \(u(z)^{-1}z^{-k}\). Their coefficients
in the holomorphic line frames are \(u(z)\) and \(u(z)^{-1}\).
Transport the deck lift by \(\Phi\rho\Phi^{-1}\); this retains
the full factor \(\zeta_m^k u(\zeta_mz)/u(z)\). The source term \(-L_0\) is supported at the
starred value, so its restriction to this disc is zero.

\item For \((a,b)=(2,6)\), put \(m=3\ell\), \(q=z^m\),
\(x=z^{2\ell}X\) and \(y=z^{3\ell}Y\). The same punctured
coordinate map and inverse give
\[
 Y^2=X^3+z^{2\ell}f(z^m)X+g(z^m).
\]
Its central curve is \(E_0:Y^2=X^3+g(0)\), and the deck restricts
to \(\sigma(X,Y)=(\zeta_3X,Y)\). Its fixed points are
\(P_0=O,P_1,P_2\), with \(P_1,P_2\) the two nonzero
three-torsion points. The marked component of \(G\) identifies
\(G'_0=P_1\) and \(2G'_0=P_2\). Thus \(Q'=6G'\) has
central value zero. For this row set \(N=\mathcal O([2G']-[O'])\).
The analytic \(m\)-division \(R\) of \(Q'\)
with \(R_0=0\) is unique in that local branch and is
\(\sigma\)-invariant.

\textbf{The good-root line.}
First take the cubic root \(q=s^3\). At each of the three fixed
points of \((X,Y,s)\mapsto(\zeta X,Y,\zeta s)\), the two
tangent weights are \((1,1)\). Blow up these points by
\(\beta:\widehat S\to S_{\rm root}\), with exceptional curves
\(E_i\). In the blowup coordinates \((w/s,s)\), the quotient
coordinates are \((w/s,s^3)\). Hence the quotient
\(\pi:\widehat S\to\widetilde S\) is smooth and
\(\pi^*L_i=3E_i\). The projection formula gives
\(3L_i^2=(3E_i)^2=-9\), so \(L_i^2=-3\).

\item The proper central elliptic curve has square \(-3\) after the
three blowups. Its quotient image \(C\) has square \(-1\): its
pullback is that proper transform and \(\pi\) has degree three.
It meets the three \(L_i\) at distinct points. Contract \(C\) by
\(\alpha:\widetilde S\to S\). Each image of \(L_i\) has
square \(-3+(L_i\cdot C)^2=-2\); two distinct images meet with
multiplicity \((L_i\cdot C)(L_j\cdot C)=1\). They meet at the
contracted point with distinct tangent directions, giving the minimal
regular IV fibre. The invariant functions
\(q=s^3,x=s^2X,y=s^3Y\) identify the Weierstrass models off the
exceptional curves, with inverse \(X=s^{-2}x,Y=s^{-3}y\) on the
chosen punctured root. The resolved graph and relative minimality then
identify the minimal models over the disc.

\item The section curves avoid \(C\): on the root they are transverse
to the base, and their proper transforms meet \(E_i\) away from
the proper central curve. Pulling back these two section divisors gives
\begin{equation}
 \beta^*\mathcal O([2G']-[O'])
 =\pi^*\alpha^*\mathcal O([2G]-[O])\otimes\mathcal O(E_2-E_0).
 \label{iv:f38:eq:1}
\end{equation}
In local equations \(e_0,e_2\) for \(E_0,E_2\), the correction
has meromorphic divisor frame \(e_0/e_2\), with reciprocal frame
\(e_2/e_0\) for its inverse. This states the line correspondence
including its exceptional term. The deck weights at
\((P_0,P_1,P_2)\) are \((\zeta^{-1},1,\zeta)\), up to
one common character. For a local parameter \(w\) at \(P_2\)
with \(w\circ\sigma=\zeta w\), the canonical divisor lift carries
the frame \(w^{-1}\) to \(\zeta w^{-1}\) over the image point;
thus its fibre weight is \(\zeta\). The inverse divisor at \(P_0\)
gives \(\zeta^{-1}\). These are the weights of the correction in
\eqref{iv:f38:eq:1}.

\item Translation by \(Q'=6G'\) fixes the three central points and
preserves \(E_2-E_0\). Its canonical divisor lift, combined with
the pulled-back source lift, acts on the right side of
\eqref{iv:f38:eq:1} and descends through \(\beta\) to the map
on \(N\). It agrees with the punctured lift and commutes with
\(\sigma\). For \(m=3\ell\), pull this correspondence through
\(s=z^\ell\) and resolve the fibre product. Equation
\eqref{iv:f38:eq:1} pulls back as a line identity, including the
pullbacks of both exceptional divisors.

\item The fixed central Picard point gives the cap's order-three Euler
torsion. For its Picard torus \(V/\Lambda\), the connecting map
and inverse are
\[
 (V/\Lambda)^\sigma\longrightarrow\Lambda/(\sigma-I)\Lambda,
 \quad[v]\longmapsto[(\sigma-I)v],\qquad
 [\lambda]\longmapsto[(\sigma-I)^{-1}\lambda].
\]
Changing \(v\) by \(\mu\in\Lambda\) adds
\((\sigma-I)\mu\); changing \(\lambda\) by this vector
changes the inverse by \(\mu\). The two displayed maps are
therefore well defined and inverse. The eigenvalues of \(\sigma\)
are the primitive cube roots, so \(\det(\sigma-I)=3\).
The line point \(P_2\) is nonzero and hence gives the nonzero torsion
class. A common deck character has zero absolute first Chern class;
its value is kept in the line lift.

\textbf{Norm lifts and primitive quotients.}
Lift \(t_{-R}\) on \(N\). The meromorphic chord section of its
Hom line has an integral vertical correction. The component-degree
equations make that correction a whole fibre. Multiplication by its
base power, with the reciprocal power as inverse in the divisor frames,
gives an invertible holomorphic lift \(J\). On the rank-one Hom
module choose the nonzero central character \(\chi\) of deck
conjugation and set
\[
 \Psi=\frac1m\sum_{j=0}^{m-1}\chi^{-j}\sigma^jJ\sigma^{-j}.
\]
Every summand covers \(t_{-R}\), since \(R\) is deck-invariant.
At the central fibre the projection is nonzero. Thus
\(\Psi=h(z)J\) for a base unit after shrinking, and
\(J=h(z)^{-1}\Psi\). In particular \(\Psi\) is invertible and
\(\sigma\Psi\sigma^{-1}=\chi\Psi\), with \(\chi^m=1\).
The maps \(\Psi^m\) and \(B_0\) cover \(t_{-Q'}\), so
\(B_0=\eta(z)\Psi^m\). Descent gives
\(\eta(\zeta_mz)=\eta(z)\); write \(\eta(z)=\upsilon(q)\).
Both \(\Psi\) and \(\sigma\) commute with \(B_0\), and
\begin{equation}
 (\Psi^{n_4}\sigma)^m/B_0^{n_4}
 =\chi^{n_4m(m-1)/2}\upsilon(q)^{-n_4}.
 \label{iv:f38:eq:2}
\end{equation}
Choose an analytic \(m\)-th root \(\omega(q)\) of this
nonvanishing unit, including its constant character factor and a chosen
initial value. Then
\[
 A_0=\omega(q)^{-1}\Psi^{n_4}\sigma,\qquad
 A_0^{-1}=\sigma^{-1}\Psi^{-n_4}\omega(q),\qquad
 A_0^m=B_0^{n_4},\quad[A_0,B_0]=1.
\]
Its source map is \(t_{-n_4R}\sigma\).

\item Combine these lifts with the starred construction of
\cref{night:P3F.36}. Its local argument applies to both rows, since
\(a\) is even and \(b\equiv2\pmod4\). Put
\(e=\operatorname{lcm}(2,m)\), \(\lambda=r^e\),
and write \(m_*=2\), \(m_4=m\), with \(i\in\{*,4\}\).
Multiply the two lifts by \(r^{en_i/m_i}\). With
\(B_\lambda=\lambda B_0\), their relations are
\(A_i^{m_i}=B_\lambda^{n_i}\) and \([A_i,B_\lambda]=1\).
Choose integers \(p_i,q_i\) with \(p_in_i+q_im_i=1\). The
primitive generators and inverse word maps are
\[
 H_i=A_i^{p_i}B_\lambda^{q_i},\qquad
 A_i=H_i^{n_i},\qquad B_\lambda=H_i^{m_i}.
\]
Their scalar factors are \(r^{e/m_i}\). All remaining maps and
inverses have bounded norm ratios on compact smaller root tubes, so
\(H_i\) is uniformly contracting for sufficiently small \(r\ne0\).
Norm shells give smooth proper compact quotients over the original discs.
A unit line rotation cannot equal a nonzero iterate of a strict
contraction; the \(\delta\)-action is therefore free there. The line
correspondences identify their punctured collars with the exterior.

On the type-IV root, the source action of \(H_4\) and its inverse are
\[
 t_{-R}\sigma^{p_4},\qquad \sigma^{-p_4}t_R,
\]
since \(p_4n_4+q_4m=1\) and \(mR=Q'\). In the reduced case
\(R\) has component two and \(\sigma\) fixes all labels, so this
action sends \(j\in\mathbb Z/3\) to \(j-2\) and permutes the
three components transitively. In the good case \(R_0=0\), so the
central action is \(\sigma^{p_4}\); the integer \(p_4\) is a
unit modulo three. These are the cap actions used below.

\item Use the positive angular convention at both caps. On a root of
order \(m_i\), let
\[
 A_i:(\theta,t)\mapsto(\theta+1/m_i,t-n_i/m_i),\qquad
 B:(\theta,t)\mapsto(\theta,t-1).
\]
The exterior angular coordinates and their inverse are
\[
 \xi=m_i\theta,\quad\nu=t+n_i\theta,
 \qquad\theta=\xi/m_i,\quad t=\nu-n_i\xi/m_i.
\]
Writing \(h_i\) for the positive primitive loop represented by
\(H_i^{-1}\), we obtain
\(\alpha_i\mapsto-n_ih_i\), \(\gamma\mapsto m_ih_i\).
The killed meridian is \(m_i\alpha_i+n_i\gamma\).

\textbf{The common complement.}
Remove both additive source tubes and call the remaining surface \(P\).
Let the starred monodromy be \(-T_u\) and the remaining \(I_1\)
monodromy be \(T_v\), for primitive cycles \(u,v\). The IV
monodromy has trace \(-1\). The product relation and transvection
formula give
\[
 -1=-\operatorname{tr}(T_u^{-1}T_v^{-1})=-2+(u\cdot v)^2.
\]
Thus \(|u\cdot v|=1\). The nodal vanishing disc kills \(v\),
and conjugation by the starred meridian kills
\((-T_u)v=-v\pm u\). These two cycles generate the elliptic lattice.
Consequently \(\pi_1(P)=\mathbb Z\alpha\), with
\(\alpha_4=\alpha_*^{-1}\). Translation fixes the base generator,
so \(\pi_1(W)=\mathbb Z\alpha\oplus\mathbb Z\gamma\).

\item Use the N\'eron--Severi basis
\[
 (O,F,C_0,C_1,L_1,R_0,R_1,A_{2,1},A_{2,2},G)
\]
of \cref{night:P3F.36}. Its Gram matrix \(B\) is fixed by
\(O^2=G^2=-1\), \(O\cdot F=G\cdot F=1\), the negative
\(D_5+A_2\) root matrix, and \(G\cdot R_0=G\cdot A_{2,1}=1\);
all remaining pairings are zero. It has determinant \(-1\). Put
\[
\begin{split}
 L_*&=(L_0,L_1,R_0,R_1,C_0,C_1),\\
 L_4&=(F-A_{2,1}-A_{2,2},A_{2,1},A_{2,2}),\qquad L=(L_*,L_4),\\
 L_0&=F-2C_0-2C_1-L_1-R_0-R_1.
\end{split}
\]
Both local fibre neighbourhoods have free homology only in degrees zero
and two. The cone of \(C(S)\to C(S,P)\), shifted once, gives
\begin{equation}
\begin{gathered}
 C_4=\mathbb Z,\quad C_3=\mathbb Z^2,\quad C_2=\mathbb Z^{10},
 \quad C_1=\mathbb Z^9,\quad C_0=\mathbb Z,\\
 d_4=(1,1)^t,\qquad d_2=L^tB,
\end{gathered}
 \label{iv:f38:eq:3}
\end{equation}
with all other differentials zero. The complexes before taking this
cone are even and free, so their degree-one homotopy group vanishes.
The cone construction is therefore functorial for translation, and the
chain model includes the annular part.

\item For \(b=6\), the section intersections are
\(O\cdot6G=G\cdot6G=1\), \(O\cdot7G=2\), and
\(G\cdot7G=1\). The sections meet respectively \(L_1\) and
the identity IV component, and \(R_1\) and \(A_{2,1}\).
For \(b=2\), use the section classes \(2G,3G\) of
\cref{night:P3F.36}. Solving the integral intersection equations
against \(B\) gives their vectors. The positive translation matrix
\(T\) takes \(O\) to \(bG\), \(G\) to \((b+1)G\),
fixes \(F,C_0,C_1\), interchanges \(L_0,L_1\) and
\(R_0,R_1\), and acts on the IV components by addition of
\(b\bmod3\). Thus, with \(\Pi\) the displayed component
permutation in the ordered columns of \(L\),
\[
 T^tBT=B,\qquad TL=L\Pi,\qquad
 L^tBT^{-1}=\Pi^tL^tB.
\]
The inverse matrix \(T^{-1}\) represents \(t_{-bG}\). Its chain
action in degrees \(0,1,2,3,4\) is
\(I,\Pi^t,T^{-1},I,I\). For any such chain action \(\Theta\),
the mapping-torus complex in degree \(k\) is
\(C_k\oplus C_{k-1}\), with differential
\[
 \begin{pmatrix}d_k&\Theta_{k-1}-I\\0&-d_{k-1}\end{pmatrix}.
\]
The preceding equivariance identity makes its successive differentials
compose to zero.

\item For the \(i\)-th boundary use the complex with sole differential
\(L_i^tBL_i:\mathbb Z^{k_i}\to\mathbb Z^{k_i}\).
Its map to \eqref{iv:f38:eq:3} is \(L_i\) in degree two, the
coordinate inclusion into \(\mathbb Z^9\) in degree one, and the
\(i\)-th coordinate of \(\mathbb Z^2\) in degree three.
The translation permutes its component basis by the restriction of
\(\Pi^{-1}\). Apply the same cone differential and the direct sums
of these inclusion maps. Integral row and column operations, with their
inverse basis operations, compute the kernels modulo images and give
\[
 H_1(W)=\mathbb Z^2,\quad H_3(W)=\mathbb Z^2,\quad H_4(W)=\mathbb Z,
 \qquad
 H_2(W)=\begin{cases}\mathbb Z^2\oplus\mathbb Z/2,&b=2,\\
                         \mathbb Z^2\oplus\mathbb Z/6,&b=6.
          \end{cases}
\]

\textbf{Integral degree-two gluing.}
For \(b=6\), choose boundary bases
\((\epsilon_*,r_*,s_*)\) and \((\epsilon_4,r_4,s_4)\), of
orders \((2,0,0)\) and \((3,0,0)\). The preceding chain maps,
in an exterior basis \((\tau,g_1,g_2)\) of orders \((6,0,0)\),
give
\[
 \begin{pmatrix}
 -15&-5&83&-4&5&-4\\0&0&-1&0&0&0\\0&0&-2&0&0&1
 \end{pmatrix}.
\]
Here \(F_*=-\epsilon_*+2r_*\) and \(F_4=r_4\), both mapping
to \(5\tau\). Their cap images are \(2C_*\) and \(C_4\),
respectively. Thus the cap rows are \((0,1,\kappa_*)\) and
\((0,1,\kappa_4)\), with the integral collar coefficients arbitrary.
The torsion images are \(\epsilon_*\mapsto3\tau\) and
\(\epsilon_4\mapsto2\tau\). The maps
\[
 \mathbb Z/6\longleftrightarrow\mathbb Z/2\oplus\mathbb Z/3,
 \qquad j\longmapsto(j,-j),\qquad (u,v)\longmapsto3u+2v
\]
are inverse. In this domain torsion generator followed by the four free
generators, the full Mayer--Vietoris map is
\begin{equation}
 D_2^{\rm good}=\begin{pmatrix}
 1&1&5&5&2\\0&0&-1&0&0\\0&0&-2&0&1\\
 0&-1&-\kappa_*&0&0\\0&0&0&-1&-\kappa_4
 \end{pmatrix}.
 \label{iv:f38:eq:4}
\end{equation}
The first row is read modulo six. Its determinant is one and its inverse is
\[
 \begin{pmatrix}
 1&-\kappa_*-10\kappa_4+9&5\kappa_4-2&1&5\\
 0&\kappa_*&0&-1&0\\0&-1&0&0&0\\
 0&2\kappa_4&-\kappa_4&0&-1\\0&-2&1&0&0
 \end{pmatrix}.
\]
Both matrices preserve the relation \(6\tau=0\), since their first
column is \((1,0,0,0,0)^t\).

\item For \(b=2\), the starred boundary basis is the same, and the
IV boundary has two free generators \((r_4,s_4)\). The exterior
basis has orders \((2,0,0)\), and the chain inclusions give
\[
 \begin{pmatrix}-5&2&33&3&9\\0&0&1&0&-2\\0&0&-2&0&3\end{pmatrix}.
\]
Here \(F_*=-\epsilon_*+2r_*\) and \(F_4=3r_4\).
The primitive action \(t_{-R}\sigma^{p_4}\) permutes the three
rational components transitively, as computed above, so the IV fibre
maps to \(3C_4\). The IV cap row is \((1,\kappa_4)\).
The full degree-two map, with its first row read modulo two, is
\begin{equation}
 D_2^{\rm red}=\begin{pmatrix}
 1&0&1&1&1\\0&0&1&0&-2\\0&0&-2&0&3\\
 0&-1&-\kappa_*&0&0\\0&0&0&-1&-\kappa_4
 \end{pmatrix}.
 \label{iv:f38:eq:5}
\end{equation}
Its inverse is
\[
 \begin{pmatrix}
 1&5-2\kappa_4&3-\kappa_4&0&1\\
 0&3\kappa_*&2\kappa_*&-1&0\\0&-3&-2&0&0\\
 0&2\kappa_4&\kappa_4&0&-1\\0&-2&-1&0&0
 \end{pmatrix}.
\]
The products in both orders are the identity, and both first columns
are \((1,0,0,0,0)^t\). Thus this is an isomorphism with the
relation \(2\tau=0\), for every integral pair of collar coefficients.

\textbf{The remaining specialization maps.}
In the good root, the generic elliptic fibre transports to \(E_0\)
with degree one, and the transport identifies its first homology with
\(\Lambda\). The cap monodromy is \(\sigma^{p_4}\), where
\(p_4n_4+q_4m=1\). The boundary and cap torsion lattices agree:
\[
 (\sigma^{p_4}-I)\Lambda=(\sigma-I)\Lambda.
\]
Indeed, \(p_4\) is a unit modulo three; for its residue two,
\(\sigma^2-I=(\sigma-I)(\sigma+I)\) and
\(\sigma+I=-\sigma^2\) is unimodular, with inverse
\(-\sigma\). The boundary \(\mathbb Z/3\) therefore maps
isomorphically to cap torsion. The starred \(\mathbb Z/2\) map
is the primitive graph specialization of \cref{night:P3F.36}.
The reduced IV cap has zero degree-one torsion on both sides.

\item Keep all path coefficients in the free columns of the
degree-one maps. Each torsion block maps by \(-I\) onto the
corresponding cap torsion. Write its row on a free vector \(x\) as
\(-c(x)\). The domain change \((\epsilon,x)\mapsto
(\epsilon-c(x),x)\), with inverse \((\epsilon,x)\mapsto
(\epsilon+c(x),x)\), removes that coefficient. The exterior and
free cap rows of each torsion column are zero, so these operations leave
all free relations unchanged. In the positive meridian basis
\((\alpha_*,\gamma_*,\alpha_4,\gamma_4)\), the resulting map is
\begin{equation}
 D_1=\begin{pmatrix}
 1&0&-1&0\\0&1&0&1\\n_*&-2&0&0\\0&0&n_4&-m
 \end{pmatrix},\qquad\det D_1=-D.
 \label{iv:f38:eq:6}
\end{equation}
In degree three use the oriented source boundaries and their positive
fibre--\(\gamma\) traces. The exterior rows are
\((0,1,0,1)\) and \((-1,0,1,0)\). For the reduced case the
second exterior generator is the negative of the chain generator with
row \((1,0,-1,0)\); this basis change is its own inverse.
The cap specializations are \((-n_*,2)\) and \((-n_4,m)\),
by the norm powers, and the Mayer--Vietoris convention subtracts them.
Graph corrections lie in the two-dimensional central source, so their
three-dimensional homology class is zero. We obtain
\begin{equation}
 D_3=\begin{pmatrix}
 0&1&0&1\\-1&0&1&0\\n_*&-2&0&0\\0&0&n_4&-m
 \end{pmatrix},\qquad\det D_3=-D.
 \label{iv:f38:eq:7}
\end{equation}
More explicitly, \(D_3=UD_1\), where
\(U=\operatorname{diag}\bigl(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right),I_2\bigr)\)
has inverse \(U^t\). The degree-four map is \((1,-1)\), and the
degree-zero map is
\(\left(\begin{smallmatrix}1&1\\-1&0\\0&-1\end{smallmatrix}\right)\).
Together with \cref{iv:f38:eq:4,iv:f38:eq:5}, these are every
nonzero Mayer--Vietoris map.

\item Van Kampen kills the elliptic periods in \(W\). Their cap
images generate the starred graph group and, in the good case, the
elliptic lattice. The reduced-IV central curve is simply connected.
The remaining presentation is
\[
 \langle h_*,h_4\mid h_*^2=h_4^m,\ h_*^{n_*}=h_4^{-n_4}\rangle.
\]
Choose \(r_0n_*+2s_0=1\) and put \(K=-r_0n_4+s_0m\).
The relations give \(h_*=h_4^K\), and then
\[
 2K-m=-r_0D,\qquad n_*K+n_4=s_0D.
\]
Since \(\gcd(r_0,s_0)=1\), the maps
\(h_4\mapsto[1]\), \(h_*\mapsto[K]\) and
\([j]\mapsto h_4^j\) are inverse isomorphisms with
\(\mathbb Z/|D|\).
Here \(D\ne0\): zero would give \(m\mid2\) by primitivity;
the allowed congruences then give \(m=1\), where odd \(n_*\)
precludes \(n_*+2n_4=0\).

The cyclic cokernel maps for the two free matrices are
\[
\begin{aligned}
 \operatorname{coker}D_1&\longrightarrow\mathbb Z/|D|,
 &x&\longmapsto[-n_*Kx_1+2Kx_2+Kx_3+x_4],\\
 \operatorname{coker}D_3&\longrightarrow\mathbb Z/|D|,
 &x&\longmapsto[2Kx_1+n_*Kx_2+Kx_3+x_4].
\end{aligned}
\]
In each case the inverse is \([j]\mapsto[(0,0,0,j)^t]\).
The preceding two identities make these maps vanish on the columns;
the determinants show that each cokernel has order \(|D|\), and
the coefficient of \(x_4\) proves surjectivity. The degree-two
isomorphisms and the degree-zero and degree-four maps now give exactly
the asserted integral homology.

\item For any allowed one-vertex unimodular cusp fan, apply the finite
periodic diagonal-flop sequence of \cref{night:P3F.35}. At each step
the common blowup has exceptional \(\mathbb P^1\times\mathbb P^1\)
over the embedded curve with normal bundle
\(\mathcal O(-1)\oplus\mathcal O(-1)\). The two contractions
are the two ruling maps. Off the exceptional divisor each contraction
has its inverse, and their composite identifies the two complements;
this identification is the identity outside the cusp and preserves
both marked caps. The integral blowup decompositions and their
projection inverses, and the van Kampen maps in \cref{night:P3F.35},
transport the integral homology and fundamental group of \(X\).
For \(|D|=1\), a Hurewicz generator gives a degree-one homology
equivalence \(S^6\to X\) for each resulting simply connected
integral homology sphere; Whitehead's theorem makes it a homotopy
equivalence. The dimension-six smooth classification used in
\cref{night:P3F.36} identifies it with the standard sphere.
Thus the sphere criterion agrees with the vertical-fan calculation.

\item The whole-zero \(I_1\) has the fixed sphere and primitive
Hopf meridian of \cref{night:P3F.36}. Its Gysin sequence and
fixed-tube gluing give the standard smooth \(S^6\) for \(|D|=1\).
For every tuple they give
\(\pi_1(X)=\pi_1(Y)=\mathbb Z/|D|\) in the vertical fan, so
the induced map on fundamental groups excludes the sphere for every
other determinant. The preceding common-blowup maps transport this
criterion to every allowed fan. Finally, \(|D|=1\) forces odd \(m\).
Together with the displayed residue classes this is
\(m\equiv1\pmod6\) in the first row and \(m=3k\), \(k\)
odd, in the second. The equation \(D=\varepsilon\) is
\(n_4=(\varepsilon-mn_*)/2\); it also gives
\(2n_4\equiv\varepsilon\pmod m\), and hence
\(\gcd(m,n_4)=1\).

\end{enumerate}
\end{proof}

\begin{theorem}[Effective orders at smooth source values]\hypertarget{tag-02SG}{}\label{night:P3F.39}
\StatementRecord{night:P3F.39}{proved}{02SG}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.16}, \SeriesRef{night:P3K.19}}
Take the starred core of \cref{night:P3F.36} or either starred/type-IV
core of \cref{night:P3F.38}, with any allowed one-vertex cusp fan and
with the other singular source values retained. Add a finite collection
of allowed logarithmic caps at smooth source values, using their full
elliptic, \(\gamma\)- and \(\delta\)-collar maps. In every sphere
member, each additional cap has effective order one after the
source-and-line finite-kernel quotient of \cref{night:P3K.19}.
All integral order-one clutch data are included in this assertion.
\end{theorem}

\Needspace{6\baselineskip}
\begin{proof}
\begin{enumerate}
\item \textbf{The orbit and the Seifert determinant.}
The finite flop sequence of \cref{night:P3F.35} reaches the vertical-edge
fan. Each step has the common blowup of a curve with normal bundle
\(\mathcal O(-1)\oplus\mathcal O(-1)\), followed by one of the
two ruling contractions of \(\mathbb P^1\times\mathbb P^1\).
The contractions have inverse maps off the exceptional divisor, and
that complement identification is the identity outside the cusp. It
preserves every marked cap. The integral blowup decompositions and
van Kampen maps preserve integral homology and fundamental group.
A sphere member therefore gives a simply connected integral homology
six-sphere for the vertical fan, and the dimension-six classification
used in \cref{night:P3F.36} identifies it with the standard sphere.

Here the fixed normal charts are
\[
 u'_0=zu_0,\qquad u'_1=zu_1,\qquad z'=z^{-1},
\]
with inverse \(u_0=z'u'_0,u_1=z'u'_1,z=(z')^{-1}\), and
circle weights \((-1,+1,0)\). They identify the fixed normal
bundle with the one in \cref{night:P3F.7}. Conjugation of the
negative-weight coordinate, followed by interchanging the two line
coordinates, gives the clutch \(\operatorname{diag}(z,z^{-1})\)
on the unit equator. Both operations have explicit inverse given by
the reverse order of the same operations. The \(SU(2)\) nullhomotopy
in \cref{night:P3F.7} therefore trivializes this normal orbit tube.
\Cref{night:P3K.15} makes the action semifree.

For this sphere, Alexander duality gives \(H^*(X\setminus S^2;\mathbb Z)\)
in degrees zero and three only, with the normal \(S^3\) a primitive
three-class. Integration along its Hopf circle maps that generator to
the normal \(S^2\) generator. Thus the Gysin map and the normal
trivialization are the maps of \cref{night:P3F.7}. The degree-two
Mayer--Vietoris map for the orbit is
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \text{with inverse }\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\]
where the boundary basis is the fixed sphere followed by the normal
meridian, and the target basis is the free complement followed by the
tube. The remaining Gysin and Mayer--Vietoris groups, and the
van Kampen maps, give the homotopy five-sphere of
\cref{night:P3F.7}, hence its standard smooth \(S^5\) orbit.
In particular \(H_2(Y;\mathbb Z)=0\) and \(\pi_1(Y)=1\).

The projection of \cref{night:P3K.16} maps this orbit to a closed
Seifert three-manifold. Its fundamental-group map is onto: loops in
the base avoid the discriminant and core circles, lift over the compact
interval, and close by a path in the connected elliptic fibre. The
base fundamental group is therefore trivial. In its abelian meridian
presentation, use the boundary coordinates of the caps and retain the
integer \(\gamma\)-clutch \(b_0\). The relations are
\(m_i\alpha_i+n_i\gamma=0\) and
\(\sum_i\alpha_i-b_0\gamma=0\). The dictionary with the
meridians of \cref{night:P3K.16} is \(a_i=-\alpha_i\), with
itself as inverse and with \(\gamma,b_0,n_i\) unchanged.
The relation determinant is \(-D_{\rm base}\), where
\begin{equation}
 D_{\rm base}=b_0\prod_i m_i+
                   \sum_i n_i\prod_{j\ne i}m_j.
 \label{iv:f39:eq:1}
\end{equation}
Hence \(|D_{\rm base}|=1\). An order-one site can be eliminated
by \(a_0=\gamma^{n_0}\), adding \(n_0\) to \(b_0\);
the inverse inserts that generator and relation. Its source and line
maps are kept. Two cap orders cannot share a prime divisor, since
it would divide every term of \eqref{iv:f39:eq:1}.

\item At a smooth root apply \cref{night:P3K.19}. If the finite
zero-\(\gamma\) kernel has order \(g\), its invariant source
coordinates and line frames give
\[
 (e,z,w)\longmapsto(e,u=z^g,w),\qquad q=u^{m/g}.
\]
An invariant convergent source series has only powers \(z^{gj}\),
so it is uniquely a series in \((e,u)\); \(w\) is an invariant
line coordinate. The source and line are pullbacks along \(u=z^g\).
On the quotient the period maps are
\(\bar A=\bar H^{n/g}\), \(\bar B=\bar H^{m/g}\);
integers \(r(n/g)+s(m/g)=1\) give the inverse word
\(\bar H=\bar A^r\bar B^s\).
The induced map on cap quotients sends \([\xi]\) to \([\bar\xi]\).
Its inverse chooses any lift \(\xi\) of \(\bar\xi\): two choices
differ by an element of the finite kernel, already in the period group,
and hence give the same cap point. Changing the quotient representative
by \(\bar H^j\) lifts to \(H^j\) in the original period group.
The marked meridians and full line
factors are transported by these maps. We henceforth denote the primitive
effective pairs by \((m_i,n_i)\).

\item A nontrivial effective smooth-site order \(m_i\) has a prime
divisor \(p\). Primitivity gives \(p\nmid n_i\). The starred
order two gives \(p\ne2\) by \eqref{iv:f39:eq:1}. In the
good-IV core its effective order is divisible by three, so also
\(p\ne3\). Thus \(p\nmid b\), where the source translation
is \(t_{-bG}\), with \(b=2\) for the starred and reduced-IV
cores and \(b=6\) for the good-IV core. Put \(k=\mathbb F_p\).

\textbf{The source involution.}
Let \(W_0\) be the mapping torus of \(t_{-bG}\) on the source
complement of its additive fibre neighbourhoods. The source/cone maps
of \cref{night:P3F.36,night:P3F.38} give
\begin{equation}
\begin{array}{c|c|c}
\text{core}&H_2(W_0;\mathbb Z)&I_*\\\hline
\text{starred}&\mathbb Z/2\oplus\mathbb Z&
 \left(\begin{smallmatrix}1&2\\0&-1\end{smallmatrix}\right)\\
\text{reduced IV}&\mathbb Z/2\oplus\mathbb Z^2&
 \left(\begin{smallmatrix}-1&216&138\\0&-1&0\\0&0&-1\end{smallmatrix}\right)\\
\text{good IV}&\mathbb Z/6\oplus\mathbb Z^2&
 \left(\begin{smallmatrix}-11&120&2\\0&-1&0\\0&0&-1\end{smallmatrix}\right).
\end{array}
 \label{iv:f39:eq:2}
\end{equation}
Here \(I[x,t]=[-x,-t]\) is source inversion followed by suspension
reversal, with \(I^2=1\). The first coordinate of each matrix is
read modulo its displayed torsion order. The same cone complexes give
\(H_1(W_0;\mathbb Z)=\mathbb Z\) for the starred core and
\(\mathbb Z^2\) for the joint cores, so the universal-coefficient
map has no additional degree-two torsion term. Over \(k\), the
map from each displayed group to its free coordinates has inverse
\(v\mapsto[(0,v)]\): its torsion order is invertible in \(k\),
so the torsion coordinate is zero. Consequently \(I_*=-1\) on
\(H_2(W_0;k)\).

\item Remove the \(r\) smooth source-fibre tubes
\(N_i=T^3\times D^2\), and call the exterior \(W\).
Over a regular source disc choose a real lift of the translation
section \(Q\). The mapping-torus coordinates and their inverse are
\[
 y=x-tQ,\qquad (y,t)\longmapsto[x=y+tQ,t].
\]
Indeed \((x,t+1)\sim(x-Q,t)\) gives the same \(y\), so this
identifies the tube with \(T^3\times D^2\).
Under \(I[x,t]=[-x,-t]\), these coordinates become \((-y,-t)\).
Thus \(a_i,b_i,\gamma\) all change sign, while the positive
normal meridian \(\alpha_i\) is fixed. The normal disc orientation
is preserved, and the five-dimensional orientation changes sign.
On the core torus the degree-two action is
\(\bigwedge^2(-I_3)=I\), and the degree-three action is \(-1\).

\item A core two-class is \(I\)-even. Its image in
\(H_2(W_0;k)\) is also even by naturality, while the whole target
is odd by \eqref{iv:f39:eq:2}; multiplication by two is invertible
in \(k\), so that image is zero. The Thom map
\(H_3(W_0;k)\to\bigoplus_i H_1(T^3;k)\) is dual to
intersection with these core two-classes, and is therefore zero.
The Thom map \(H_2(W_0;k)\to\bigoplus_i H_0(T^3;k)\)
is zero as well. For a two-class \(x\) and a core three-class
\(z_i\), both signs are negative, whereas \(I\) reverses the
ambient orientation. Thus
\[
 x\cdot z_i=I_*x\cdot I_*z_i=-x\cdot z_i,
\]
and the intersection vanishes in \(k\).

\item \textbf{The rim sequence.}
The pair sequence and these two zero Thom maps give
\begin{equation}
\begin{gathered}
 0\longrightarrow R\longrightarrow H_2(W;k)
   \xrightarrow{\pi}H_2(W_0;k)\longrightarrow0,\\
 R=\bigoplus_i R_i,\qquad
 R_i=\langle A_i=a_i\wedge\alpha_i,
 B_i=b_i\wedge\alpha_i,C_i=\alpha_i\wedge\gamma\rangle_k.
\end{gathered}
 \label{iv:f39:eq:3}
\end{equation}
All three rim generators are odd. The projectors
\(v\mapsto((1+I)v/2,(1-I)v/2)\) and the summation map are
inverse identifications with the two eigenspaces. Since both end terms
of \eqref{iv:f39:eq:3} are odd, its middle term is odd too:
the even projection maps to zero in the quotient, hence lies in \(R\),
where its even projection is zero. The boundary core classes
\(a_i\wedge b_i,a_i\wedge\gamma,b_i\wedge\gamma\)
are even and therefore have zero image in \(H_2(W;k)\).

\item \textbf{Eliminating the additive boundary maps.}
Let \(C\) be the sum of additive-cap degree-two groups over \(k\),
and let \(j\) be their boundary map into \(H_2(W;k)\oplus C\).
The composition \(F=(\pi\oplus1)j\) is the degree-two
isomorphism of \eqref{iv:f36:eq:8} for the starred core, or
\cref{iv:f38:eq:4,iv:f38:eq:5} for the joint cores, with all integral
collar coefficients and torsion maps as displayed there. Its inverse
is the inverse proved in those equations' supplying arguments.
The explicit quotient map and its inverse are
\[
 \bigl(H_2(W;k)\oplus C\bigr)/\operatorname{im}j
 \longrightarrow R,\quad
 [v]\longmapsto v-jF^{-1}(\pi\oplus1)v,
 \qquad r\longmapsto[(r,0)].
\]
The displayed difference is in \(R\oplus0\); it vanishes on
\(\operatorname{im}j\) and is the identity on \(R\).
These statements prove that the maps are well defined and inverse.
Thus every smooth-boundary core column is still zero and every rim
column is its original independent \(A_i,B_i,C_i\).

\item \textbf{The full smooth-cap quotient.}
The primitive marked meridian is
\[
 \mu_i=m_i\alpha_i+n_i\gamma+\lambda_{ai}a_i+\lambda_{bi}b_i.
\]
The norm-shell map of \cref{night:P3K.15} identifies the orbit
with the source mapping torus. In a real elliptic marking over its
root disc, its monodromy is a translation followed by a disc rotation.
Indeed the given annular source marking conjugates its linear action
on the elliptic lattice to the identity, so that linear action is the
identity. Write the smooth map as \(h(x,z)=(x+c(z),e^{i\theta}z)\),
with a real lift of \(c\) on the disc. Choose a smooth function
\(s(t)\) equal to zero near zero and one near one. The isotopy
\[
 h_t(x,z)=(x+s(t)c(z),e^{is(t)\theta}z),
\]
has inverse
\((y,w)\mapsto(y-s(t)c(e^{-is(t)\theta}w),e^{-is(t)\theta}w)\).
Extend it by \(h_{t+1}=h_t h\). Then
\([x,z,t]\mapsto(h_t(x,z),e^{2\pi it})\), with inverse
\((y,w,e^{2\pi it})\mapsto[h_t^{-1}(y,w),t]\), is the
product identification \(T^3\times D^2\).

In the boundary lattice ordered as \((a_i,b_i,\alpha_i,\gamma)\),
choose integers \(u_i m_i+v_i n_i=1\) and put
\(\eta_i=-v_i\alpha_i+u_i\gamma\). The basis
\((a_i,b_i,\mu_i,\eta_i)\) has change-of-basis matrix
\[
 Q_i=\begin{pmatrix}
 1&0&\lambda_{ai}&0\\0&1&\lambda_{bi}&0\\
 0&0&m_i&-v_i\\0&0&n_i&u_i
 \end{pmatrix},\qquad\det Q_i=1.
\]
Its inverse sends \((x,y,z,w)\) to
\[
 \bigl(x-\lambda_{ai}(u_iz+v_iw),\
 y-\lambda_{bi}(u_iz+v_iw),\
 u_iz+v_iw,-n_iz+m_iw\bigr).
\]
Thus the first-homology map is the quotient \(\rho_i\) by
\(\mu_i\), with cap coordinates \((a_i,b_i,\eta_i)\), and the
degree-two map is \(\tau_i=\bigwedge^2\rho_i\).
The line-circle projection on the full collar lattice fixes
\(a_i,b_i,\alpha_i,\gamma\) and sends \(\delta\) to zero.
Its kernel is exactly \(\mathbb Z\delta\); its character and
integral collar factor stay in the principal-circle line data.
All elliptic and \(\gamma\) terms of \(\mu_i\) remain in \(Q_i\).

\item Put \(V_i=H_1(T^4;k)\) and
\(\ell_i=u_i\alpha_i^*+v_i\gamma^*\), so \(\ell_i(\mu_i)=1\).
The splitting of \(\rho_i\) is
\([v]\mapsto v-\ell_i(v)\mu_i\), inverse to the quotient on
\(\ker\ell_i\). Its exterior square \(s_i\) splits \(\tau_i\),
and the direct sum
\[
 \bigwedge^2V_i=
 \bigl(\mu_i\wedge\ker\ell_i\bigr)\oplus
                   \bigwedge^2\ker\ell_i
\]
shows that \(\ker\tau_i=\mu_i\wedge V_i\).
Write \(f_i\) for the smooth-boundary map into \(R\) after the
additive quotient. With the Mayer--Vietoris signs \((f_i,-\tau_i)\),
the full target quotient is identified with
\(R/\sum_i f_i(\ker\tau_i)\) by
\[
 [(r,(c_i))]\longmapsto
       [r+\textstyle\sum_i f_i s_i(c_i)],\qquad
 [r]\longmapsto[(r,0)].
\]
The difference \(v-s_i\tau_i(v)\) is in \(\ker\tau_i\),
which proves well-definedness and both inverse identities.

Use the ordered kernel generators
\(a_i\wedge\mu_i,b_i\wedge\mu_i,\mu_i\wedge\gamma,
\alpha_i\wedge\mu_i\). The even core columns vanish, so their
images in \((A_i,B_i,C_i)\) are exactly
\begin{equation}
 \begin{pmatrix}
 m_i&0&0&-\lambda_{ai}\\
 0&m_i&0&-\lambda_{bi}\\
 0&0&m_i&n_i
 \end{pmatrix}.
 \label{iv:f39:eq:4}
\end{equation}
For the selected \(p\mid m_i\), this image is the line generated
by \((-\lambda_{ai},-\lambda_{bi},n_i)\). Since \(n_i\ne0\)
in \(k\), the maps
\[
 R_i/\langle(-\lambda_{ai},-\lambda_{bi},n_i)\rangle
 \longrightarrow k^2,\quad
 [(x,y,z)]\longmapsto
 (x+\lambda_{ai}z/n_i,\ y+\lambda_{bi}z/n_i),
\]
\[
 (s,t)\longmapsto[(s,t,0)]
\]
are well defined and inverse: subtracting \(z/n_i\) times the
displayed generator gives the latter representative. Thus two independent
classes remain. Each site's kernel image is in its own rim summand,
so the quotient is the direct sum of the site quotients.

\item The cokernel of the full degree-two Mayer--Vietoris map injects
into \(H_2(Y;k)\) by exactness. The preceding two-dimensional
summand makes that cokernel nonzero, whereas the sphere orbit has
\(H_2(Y;k)=0\) by the integral orbit calculation above. This
excludes every nontrivial additional effective smooth-site order and
proves the assertion.

\end{enumerate}
\end{proof}

\begin{theorem}[One multiplicative cap and its marked orbit homology]\hypertarget{tag-02SI}{}\label{night:P3F.40}
\StatementRecord{night:P3F.40}{proved}{02SI}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.19}, \SeriesRef{iv:correction:P3K.22}}
Take any of the ten primitive-translation sources of \cref{night:P3K.22},
with its specified line, simple whole zero and ordinary remaining
source values. Replace one nonzero-linearization multiplicative
fibre by an actual transitive root-line cap. After the exact
finite-kernel cancellation of \cref{night:P3K.19}, write its primitive norm
pair as $(m,n)$, with $m>0$, and retain its elliptic and delta
collars. The degree-two Mayer--Vietoris cokernel of its circle
orbit is exactly
\begin{equation}
                         (\mathbb Z/m)^2.              \label{iv:f40:eq:1}
\end{equation}
For $n\ne0$ this is $H_2(Y;\mathbb Z)$, and
$\pi_1(Y)=\pi_1(X)=\mathbb Z/|n|$. The sphere members among
these actual one-site constructions have exactly $m=1$ and
$n=\pm1$. The construction uses one multiplicative replacement and
every allowed one-vertex cusp fan.
\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}
\begin{enumerate}
\item \par\medskip\noindent\textbf{The marked boundary and its ordinary comparison.}
Let the fibre be $I_N$. Its marked generator has Tate valuation
$c_G$ prime to $N$. The physical outward suspension is the
inverse of the contracting lift and covers $+G$. Set $c=-c_G$.
In the actual boundary generators $a,b,\alpha,\gamma$, where
$a$ is the vanishing circle, $b$ the graph period and $\alpha$
the positive base meridian, the relations are
\begin{equation}
 [\alpha,b]=a^N,\qquad[\alpha,\gamma]=a^{-c},\qquad
 [a,b]=[a,\gamma]=[b,\gamma]=1.                       \label{iv:f40:eq:2}
\end{equation}
Indeed the Tate periods have first coordinates $Ns$ and
$c_Gs$ plus single-valued units, with $s=\log q/(2\pi i)$.
The indicated commutators are their actual changes under
$s\mapsto s+1$. Thus the boundary $E$ is the $a$-circle bundle
over $T^3_{b,\alpha,\gamma}$ with Euler form
$d\alpha\wedge(N\,db-c\,d\gamma)$.

\item Equivalently it is the three-torus mapping torus with matrix
\[
 J=\begin{pmatrix}1&N&-c\\0&1&0\\0&0&1\end{pmatrix}
\]
over $\alpha$. In its degree-two exterior-square quotient the
sole relation is
$c(a\wedge b)+N(a\wedge\gamma)=0$.
Choose integers $x,y$ with $Nx-cy=1$. The following are
actual integral degree-two generators:
\begin{equation}
 \begin{split}
 z&=x(a\wedge b)+y(a\wedge\gamma),\qquad
 R=a\wedge\alpha,\\
 B&=b\wedge\gamma,\qquad
 L=(cb+N\gamma)\wedge\alpha.
 \end{split}                                                \label{iv:f40:eq:3}
\end{equation}
The two suspended loops in \eqref{iv:f40:eq:3} are fixed by $J$, so their
tori are actual cycles. Put $v_1=a\wedge b$, $v_2=a\wedge\gamma$ and
$r_0=cv_1+Nv_2$. The integral coordinate map and its inverse are
\[
 (r_0,z)=(cv_1+Nv_2,xv_1+yv_2),\qquad
 v_1=Nz-yr_0,\quad v_2=xr_0-cz.
\]
Both compositions are the identity by $Nx-cy=1$.
The matrix of the first map has determinant $cy-Nx=-1$.
The mapping-torus inverse is
$J^{-1}=\left(\begin{smallmatrix}1&-N&c\\0&1&0\\0&0&1\end{smallmatrix}\right)$;
its exterior-square map recovers the same relation.
Consequently $H_2(E)=\mathbb Z^4$, with
\[
 F=Nz,\qquad a\wedge\gamma=-cz.
\]
For boundary orientation $(a,b,\gamma,\alpha)$ its intersection
matrix in the displayed order is
\begin{equation}
 Q_E=\begin{pmatrix}0&0&0&1\\0&0&1&0\\0&1&0&0\\1&0&0&0
 \end{pmatrix}.                                           \label{iv:f40:eq:4}
\end{equation}
These signs follow by wedging the actual fibre and suspended
cycles: $zL=Nx-cy=1$ and $RB=1$.

\item Let $P$ be the complement of this fibre tube and
$W=T_{t_G}P$, using the physical outward suspension. The
component lattice is primitive. In fact it is a primitive
direct sublattice of the full trivial lattice, and the latter
has torsion-free quotient in $\operatorname{NS}(S)$ because
$\operatorname{MW}(S)=\mathbb Z$. Excision and the unimodular
source form give $H_1(P)=0$. The elliptic fibration with section
over the complementary disc presents its fundamental group as
a quotient of the abelian elliptic lattice; hence $\pi_1(P)=0$
and $\pi_1(W)=\mathbb Z\gamma$.

\item Denote the unchanged ordinary cap by $U$. Translation cycles
all $N$ components of its central fibre and preserves its
oriented graph circle. Its integral Wang sequence gives
$H_1(U)=\mathbb Z^2$, $H_2(U)=\mathbb Z^2$ and $H_3(U)=\mathbb Z$.
Write $C$ for the component-orbit class and $T$ for a lift of
graph times suspension. Then $F\mapsto NC$. The invariant sum
of the components maps to $F$ in the source Wang sequence, so
\[
 H_3(U)\longrightarrow H_3(T_{t_G}S)=\mathbb ZF
\]
is onto with degree one. The section generator of
$H_2(T_{t_G}S)=\mathbb Z[O]$ has boundary the primitive
meridian $\alpha$, since it meets the removed fibre once.
In the ordinary cap $\alpha$ bounds its section disc, while
$b,\gamma$ give the two primitive generators. These two
facts in the full-source Mayer--Vietoris sequence prove that
\begin{equation}
 H_2(E)\longrightarrow H_2(W)\oplus H_2(U)              \label{iv:f40:eq:5}
\end{equation}
is an integral isomorphism. In particular $H_2(W)=\mathbb Z^2$.
The ordinary cap map is $z\mapsto C$, $R,L\mapsto0$ and
$B\mapsto T$, after choosing the lift $T$. Thus the exterior
images of $R,L$ form an integral basis.

\par\medskip\noindent\textbf{The actual line frame and the zero fibre class.}
Write $M=\mathcal O([dG]-[O])$ as in \cref{night:P3K.22}. Its degree on each
component of this retained fibre is zero. Its actual Tate Picard
representative $P(q)$ is a nonvanishing holomorphic unit, and
its line transition is
\[
                    (Z,V)\sim(q_TZ,P(q)V).
\]
Choose an analytic logarithm of $P(q)$. The expression
\begin{equation}
 V\exp\left(-\log P(q)\frac{\log|Z|}{\log|q_T|}\right)
                                                               \label{iv:f40:eq:6}
\end{equation}
is unchanged by this transition and gives a nowhere-zero smooth
frame of $M$ on the source boundary, where $0<|q_T|<1$.
Writing its coefficient as $W$, its inverse is
\[
 V=W\exp\left(\log P(q)\frac{\log|Z|}{\log|q_T|}\right).
\]
Thus both full coefficient maps retain the selected logarithm
and the original analytic function $P(q)$. A translation lift
$(Z,V)\mapsto(G(q)Z,\beta(q)V)$ acts in that frame by
\begin{equation}
 \beta(q)\exp\left(-\log P(q)
                         \frac{\log|G(q)|}{\log|q_T|}\right).
                                                               \label{iv:f40:eq:7}
\end{equation}
The degree-zero Tate charts have unit line transitions on every
component, so $\beta$ is the actual nonzero holomorphic unit
at this retained value. The exponential in \eqref{iv:f40:eq:7} has a
single-valued logarithm. Its graph and vanishing windings are
zero, and its base winding is zero as well. Denote the full
displayed multiplier by $\mathcal B(q)$. The translation in
these coordinates is $(Z,W)\mapsto(G(q)Z,\mathcal B(q)W)$;
its inverse is $(Z',W')\mapsto(G(q)^{-1}Z',\mathcal B(q)^{-1}W')$.
The unchanged $q$ recovers every coefficient in both compositions.

\item Over the complementary disc, divide the specified degree-one
Hom section by an equation $g$ for its sole simple zero. This
gives an invertible lift on $P$. In the frame \eqref{iv:f40:eq:6} its ratio
differs from \eqref{iv:f40:eq:7} only by $g^{-1}$, whose boundary winding
is one signed base meridian. It has no graph winding. Form
the relative class $c_1(M,\text{frame})\in H^2(P,\partial P)$
and let $K\in H_2(P)$ be its Poincare--Lefschetz dual. The
relative Chern connecting map therefore gives
\begin{equation}
                        (t_G)_*K-K=\pm F.              \label{iv:f40:eq:8}
\end{equation}
Here the dual of $d\alpha$ on the source boundary is exactly
its fibre $F$; a graph winding would instead have given a rim
term, and \eqref{iv:f40:eq:7} proves that winding is zero. Equation \eqref{iv:f40:eq:8} is an identity of compact relative cycles in
$P$. Its sign is the winding of the full $g^{-1}$ boundary
coefficient in the chosen outward meridian orientation;
multiplication by $g$ is its reciprocal frame comparison on
that boundary. Hence $F=0$ in $H_2(W)$. Its torsion-freeness
and $F=Nz$ give $i(z)=0$ in the exterior.

\item Use $i(R),i(L)$ as the exterior basis and write
$i(B)=e\,i(R)+f\,i(L)$. The kernel of a boundary inclusion
into an oriented compact five-manifold is isotropic for the
boundary intersection form: bounding relative three-chains
give this immediately by the boundary intersection identity.
Pair $z$ with $B-eR-fL$ in \eqref{iv:f40:eq:4}; this gives $f=0$.
The square of $B-eR$ is then $-2e$, so $e=0$. The complete
actual exterior map is thus
\begin{equation}
                 i_2=\begin{pmatrix}0&1&0&0\\0&0&0&1\end{pmatrix}.
                                                               \label{iv:f40:eq:9}
\end{equation}

\par\medskip\noindent\textbf{The marked cap and every degree-two column.}
Retain its primitive meridian
\begin{equation}
                     \mu=m\alpha+jb+n\gamma.          \label{iv:f40:eq:10}
\end{equation}
An additional vanishing-circle coefficient has zero class in
$H_1(E)$ because $\gcd(N,c)=1$ in \eqref{iv:f40:eq:2}. The actual delta
phase stays in the line lift and has no orbit column.
Put $A=Nj-cn$. In the Tate root the affine deck has component
displacement $-A$: its norm differs from $B^n$ on the Tate
cover by the period $-j$, exactly as \eqref{iv:f40:eq:10} records. The
suspension component displacement is $mc$. Their component
orbits in $\mathbb Z/(Nm)$ therefore have number
\[
           \gcd(Nm,A,mc)=\gcd(m,A).
\]
Indeed $Nx-cy=1$ gives $m=Nmx-mcy$, so the subgroup
of $\mathbb Z$ generated by $Nm,mc$ is exactly $m\mathbb Z$.
The transitive component action therefore gives $\gcd(m,A)=1$.

\item Its central-root Wang sequence again gives
$H_2(\mathrm{cap})=\mathbb ZC\oplus\mathbb ZT$.
The generic fibre specializes to all $Nm$ components, so
$z\mapsto mC$. Choose integers $p,q$ with $mp+nq=-j$.
The actual degree-one cap map, retaining these graph-path
choices, is
\begin{equation}
 \alpha\mapsto p\eta-nh,\qquad b\mapsto\eta,
                    \gamma\mapsto q\eta+mh.           \label{iv:f40:eq:11}
\end{equation}
It is the quotient by \eqref{iv:f40:eq:10}. Choose integers $u,v$ with
$mu-nv=1$. The inverse quotient map is
\[
 \eta\longmapsto[b],\qquad
 h\longmapsto[v\alpha+u\gamma-(vp+uq)b].
\]
The displayed boundary map sends these representatives to
$\eta,h$. Its kernel is generated by the primitive vector
$(j,m,n)$ in the order $(b,\alpha,\gamma)$, since
$mp+nq=-j$; these maps are inverse on that quotient.
The primitive graph and outward suspension retain their
given target markings. Its exterior square
computes projection to the $T$ summand. Thus $B\mapsto mT$
and $L\mapsto AT$, while $z,R$ have zero $T$ projection.
Write the still undetermined $C$ coefficients of $R,B,L$
as $r,s,t$. The isotropic-kernel identity for this actual cap
map, using \eqref{iv:f40:eq:4} and clearing denominators in its kernel
cycles, gives
\begin{equation}
                         r=-A,\qquad mt=As.            \label{iv:f40:eq:12}
\end{equation}
Equivalently multiply its matrix by $Q_E^{-1}$ and its transpose;
the off-diagonal entry is $m(r+A)$ and the first diagonal
entry is $2(mt-As)$. Both vanish. Since $m,A$ are coprime,
$s=mk$ and $t=Ak$ for an actual integer $k$. The determinant-one
target change $T_{\rm new}=T+kC$ has coordinate map
$(a,b)\mapsto(a-kb,b)$ and inverse $(a',b')\mapsto(a'+kb',b')$.
It retains the actual integer $k$ and makes the cap matrix
\begin{equation}
                 j_2=\begin{pmatrix}m&-A&0&0\\0&0&m&A\end{pmatrix}.
                                                               \label{iv:f40:eq:13}
\end{equation}
The exterior basis remains $i(R),i(L)$ throughout this target change.

\item The complete degree-two map is $(i_2,-j_2)^t$.
In target order $(i(R),i(L),C,T)$ its cokernel map is
\[
 (a,b,c,d)\longmapsto(c-Aa,d+Ab)\pmod m.
\]
Its inverse sends a residue pair $(\bar c,\bar d)$ to the
class of $(0,0,c,d)$. Changing either lift by $m$ adds a
column of the gluing matrix. For a vector in the displayed
kernel, its preimage in source order $(z,R,B,L)$ is
\[
 \left((Aa-c)/m,\ a,\ (-Ab-d)/m,\ b\right).
\]
The quotients are integers precisely on that kernel.
These identities prove both compositions on the cokernels.
After removing the exterior columns $R,L$, the remaining
matrix is $\operatorname{diag}(-m,-m)$; the source map
$(z,B)\mapsto(-z,-B)$, inverse to itself, gives
$\operatorname{diag}(m,m)$. This proves \eqref{iv:f40:eq:1} with
all integer collar coefficients retained.

\item In the degree-one boundary order $(b,\alpha,\gamma)$ the
complete matrix is
\begin{equation}
 D_1=\begin{pmatrix}0&0&1\\-1&-p&-q\\0&n&-m\end{pmatrix},
                         \qquad\det D_1=-n.            \label{iv:f40:eq:14}
\end{equation}
For $n\ne0$ it is injective, so Mayer--Vietoris identifies
$H_2(Y)$ with \eqref{iv:f40:eq:1}. The cap central mapping torus has
fundamental group $\mathbb Z^2$, since its source graph is
a circle preserved in orientation. In van Kampen the exterior
kills $b,\alpha$, hence $\eta=1$, $h^n=1$ and
$\gamma=h^m$. The presentation is $\langle h\mid h^n=1\rangle$;
its map to $\mathbb Z/|n|$ sends $h$ to $1$ and
$\gamma$ to $m$, with inverse $[a]\mapsto h^a$.
Thus $\pi_1(Y)=\mathbb Z/|n|$. For $n=0$, primitivity already
forces $m=1$, and the same presentation is infinite cyclic.

\item A sphere therefore requires $m=1,n=\pm1$: \eqref{iv:f40:eq:1} injects
into orbit $H_2$ for every numerator, and the fundamental group
gives the other restriction. For these two numerators all
degree-one and degree-two groups vanish, and the closed oriented
five-manifold duality gives the integral sphere groups. Hurewicz, Whitehead and $\Theta_5=0$ identify the orbit
with $S^5$; the primitive Hopf-meridian Gysin and fixed-tube
maps of \cref{night:P3K.22} give the simply connected integral sphere
total space. Hurewicz, Whitehead and $\Theta_6=0$ then
identify its oriented smooth type with the standard $S^6$
\cite[table on p.~504 and first remark on p.~505]{KervaireMilnor1963}.
The Hopf meridian also identifies $\pi_1(X)$ with $\pi_1(Y)$.
\cref{night:P3F.35}'s actual blowup/flop chain, equal to the identity outside
the cusp, preserves these marked caps and the sphere criterion
for every allowed fan.

\end{enumerate}
\end{proof}

\begin{theorem}[Marked $E_7$ and $E_6$ root-line families]\hypertarget{tag-02SJ}{}\label{night:P3F.41}
\StatementRecord{night:P3F.41}{proved}{02SJ}{\SeriesRef{night:P3F.37}, \SeriesRef{iv:correction:P3K.24}, \SeriesRef{night:P3K.26}}
For each of the four marked sources and the eight source/root sectors in the proof, let $M=\mathcal O([aG]-[O])$ and $Q=bG$. For every indicated root order $m$ and every nonzero integer $n$ with $\gcd(m,n)=1$, the displayed maps construct a proper holomorphic family with scalar $\lambda=r^m$, one simple whole-fibre $I_1$ zero, and marked cap meridian $mq+n\gamma_{\rm out}$. Its orbit has fundamental group $\mathbb Z/|n|$ and the integral homology displayed in \eqref{iv:f41:eq:4}. Its total space is the standard oriented $S^6$ exactly for $n=\pm1$. The proof specifies the source, line and boundary maps.
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}

\begin{enumerate}
\item \par

\medskip\noindent\textbf{The marked sources and parameter domains}

\begin{enumerate}[label=(\alph*)]
\item  The following source models retain their actual marked section:

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}XXX@{}}
\toprule
Source & Equation and G & Fibres \\
\midrule
$E_7$-A & $y^2=x^3+tx+1$, $G=(0,1)$ & $III^*$ at infinity, three $I_1$ \\
$E_7$-B & $y^2=x^3+tx-t$, $G=(1,1)$ & $III^*$ at infinity, $II$ at $0$, $I_1$ at $-27/4$ \\
$E_6$-A & $y^2=x^3-3x+t^2+2$, $G=(1,t)$ & $IV^*$ at infinity, $I_2$ at $0$, $I_1$ at $\pm2i$ \\
$E_6$-B & $y^2=x^3+tx+t^2$, $G=(0,t)$ & $IV^*$ at infinity, $III$ at $0$, $I_1$ at $-4/27$ \\
\bottomrule
\end{tabularx}
}\par\medskip

\item The first two sources are those in
\cref{night:P3F.37,night:P3K.24}, at their retained source scopes.
For $E_6$-A the discriminant polynomial is $27t^2(t^2+4)$.
The factorization $(y-t)(y+t)=(x-1)^2(x+2)$ gives, on $x\ne1$,
\[
 u=(y-t)/(x-1),\quad v=(y+t)/(x-1),
\]
with inverse $x=uv-2$, $t=(x-1)(v-u)/2$, $y=(x-1)(u+v)/2$
on $uv\ne3$. For $E_6$-B its discriminant polynomial is
$t^3(4+27t)$. On $x\ne0$ put
\[
 u=(y-t)/x,\quad v=(y+t)/x.
\]
The inverse is $x=uv-(v-u)/2$, $t=x(v-u)/2$, $y=x(u+v)/2$,
on $uv-(v-u)/2\ne0$. Substitution in both directions gives
the identity on these stated opens.
Thus these are rational elliptic surfaces, with the stated minimal
coefficient orders. At infinity their cubic good roots send $G$ to a nonzero
fixed three-torsion point. At the $I_2$ in $E_6$-A, the local
branch orders of $G$ are one and one; at the $III$ in $E_6$-B,
the fourth good root sends $G$ to the nonzero fixed two-torsion
point. Thus $G$ meets nonidentity components in $E_6$ and $A_1$,
and $G\cdot O=0$. The height is $2-4/3-1/2=1/6$.
The root lattice has discriminant $6$ and the rational source
has unimodular N\'eron--Severi lattice. Restriction of
$D-(D\cdot F)O$ to the generic fibre gives the section quotient
by $O,F$ and the nonidentity component classes. Its rank is
$10-2-6-1=1$. Write $G=eG_0$ modulo
the torsion subgroup $T$, where $G_0$ generates the free group.
The determinant identity gives $\langle G_0,G_0\rangle=|T|^2/6$,
so $1/6=e^2|T|^2/6$. Hence $|e|=|T|=1$, proving the
claimed primitive marking and torsion order.

\item  Set $M=\mathcal O([aG]-[O])$, $Q=bG$. Use the following actual data, with a single
cap at infinity, no other logarithmic sites, and one chosen $I_1$ as
the simple whole-fibre zero:

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}XXXX@{}}
\toprule
Sources & (a,b) & Root order m & Root type \\
\midrule
$E_7$-A,B & $(2,1)$ & $m=4l+3$, $l\ge0$ & $III$ \\
$E_7$-A,B & $(1,2)$ & $m=4l$, $l\ge1$ & smooth \\
$E_6$-A,B & $(6,1)$ & $m=3l+2$, $l\ge0$ & $IV$ \\
$E_6$-A,B & $(2,3)$ & $m=3l$, $l\ge1$ & smooth \\
\bottomrule
\end{tabularx}
}\par\medskip

\item  For each entry retain $n\ne0$ with $\gcd(m,n)=1$.
The cap norm is $A_r^m=B_\lambda^n$, with $\lambda=r^m$
and marked meridian $mq+n\gamma_{\rm out}$. Every retained reducible fibre has a translation transitive
on its components: at the retained $A_1$, $b$ is odd and $a$
is even. The source Hom line has whole-fibre degree $ab/d=1$,
where $d=2$ or $6$. The section intersections give this same
degree: it is $1$ for $E_7$; for the $E_6$ pair $(6,1)$,
$(6G)\cdot O=(5G)\cdot O=2$ and $G\cdot O=0$; for $(2,3)$,
$(2G)\cdot O=(-G)\cdot O=(-3G)\cdot O=0$.
At each component, the displayed $a,b$ give either zero
multidegree for $M$ or the identity component permutation
for $Q$. Thus the vertical Hom divisor is a whole fibre. The selected section of that base line supplies
the prescribed one simple $I_1$ zero.

\end{enumerate}

\item \par

\medskip\noindent\textbf{Root equations and affine source norms}

\begin{enumerate}[label=(\alph*)]
\item  For the reduced $E_7$ roots use \eqref{iv:f37:eq:1} and the equation of \cref{night:P3K.24} for $E_7$-B.
For $E_6$-A at infinity,
\[
 y_0^2=x_0^3-3q^4x_0+q^4+2q^6,\qquad G=(q^2,q^2).
\]
For $E_6$-B,
\[
 y_0^2=x_0^3+q^3x_0+q^4,\qquad G=(0,q^2).
\]
For $m=3l+2$, $k=2l+1$, use
$q=z^m$, $x_0=z^{2k}X$, $y_0=z^{3k}Y$.
On $z\ne0$ the inverse divides by $z^{2k},z^{3k}$;
the minimal root equations are
\[
\begin{array}{ll}
Y^2=X^3-3z^{4l+4}X+z^2+2z^{6l+6},&
G'=(z^{2l+2},z),\\
Y^2=X^3+z^{l+2}X+z^2,&G'=(0,z).
\end{array}
\]
They have the reduced $IV$ minimal regular fibre. In the chart
$X=zX_1,Y=zY_1$ its two nonidentity component labels are
distinguished by $Y_1=\pm1$. The blowdown is
$(X_1,Y_1,z)\mapsto(zX_1,zY_1,z)$, with inverse divisions
on $z\ne0$. The actual deck
\[
 D(X,Y,z)=(\zeta_m^{-2k}X,\zeta_m^{-3k}Y,\zeta_mz)
\]
has character $\zeta_m^{-(3k+1)}=\zeta_m^{-2m}=1$ on $Y_1$.
It fixes the three component labels. The section $G'$ has
nonidentity component and $6G'$ has identity component.
Resolving the displayed $A_2$ surface point
retains these labels and the source translation.

\item  For good roots use $q=z^m$, with $k=3m/4$ for $E_7$
and $k=2m/3$ for $E_6$, and the same fibre-coordinate
map and reciprocal divisions.
On the central smooth curve the deck action has order
four or three, respectively. In a coordinate $w$ at a marked fixed section,
the minimal good-root chart has weights $(r-1,1)$, with
$r=4$ or $3$. The good-root limit of $Q$ is $O$, since $b$
is the component-group order, two or three. The limit of
$aG$ is a nonzero fixed point
of that order. These limits are obtained from the displayed marked source
coordinates and retain the original sections.

\item There is a unique analytic $m$-division $R$ of $Q'$
with the selected central point. At a reduced root,
multiplication by $m$ is invertible on the additive identity
group and on the component group, since $m$ is prime to two
or three. At a good root use the local inverse of
multiplication by $m$ at $O$. Deck invariance follows from
uniqueness. The actual source map
\[
                         a_0=t_{-nR}D
\]
has inverse $D^{-1}t_{nR}$ and satisfies
$a_0^m=t_{-nmR}=t_{-nQ'}$, since $D(R)=R$.
The source translations extend through the minimal regular
model by the full graph comparison in \cref{night:P3F.37}.

\end{enumerate}

\Needspace{8\baselineskip}
\item \par

\medskip\noindent\textbf{The good-root line correspondence}

\begin{enumerate}[label=(\alph*)]
\item Let $r=3$ or $4$ be the minimal good root. Near a marked
root section choose its holomorphic coordinate $w=0$.
Centering at that equivariant section preserves the diagonal
weights $(r-1,1)$.
The quotient lattice is
\[
 N'=\mathbb Z^2+\mathbb Z(r-1,1)/r.
\]
The minimal quotient resolution has rays
\[
 v_j=((r-j)/r,j/r),\qquad 0\le j\le r.
\]
Consecutive cones have determinant $1/r$ in the ordinary
lattice, equal to the covolume of $N'$. Their columns are
therefore a basis of $N'$. The following actual common refinements
are regular in the original root lattice:
\[
\begin{array}{ll}
r=3:&(1,0),(2,1),(1,1),(1,2),(0,1),\\
r=4:&(1,0),(3,1),(2,1),(1,1),(1,2),(1,3),(0,1).
\end{array}
\]
Every adjacent determinant is one. Let $\beta$ be the resulting
root blowup and $\pi$ its toric map to the quotient resolution.
For a root cone matrix $B_s$ and containing quotient cone
matrix $B_t$, the full character map has exponent matrix
$B_t^{-1}B_s$. This has integer entries because the root
lattice is contained in $N'$. On the dense torus the quotient
map is $(w,z)\mapsto(U,V,W)=(w^r,z^r,wz)$ with $UV=W^r$.
Adjoining the chosen root $z$ gives $w=W/z$ on $z\ne0$;
adjoining $w$ gives $z=W/w$ on $w\ne0$.
The deck map $(w,z)\mapsto(\zeta_r^{r-1}w,\zeta_r z)$
accounts for those root choices. These monomial charts define
the proper generically finite map $\pi$, including its exceptional fibres.

\item  The resolved strict section is the divisor of the $w$-axis ray.
Its integral Cartier support function is
\[
 h_w(v)=\max(v_w-(r-1)v_z,0).
\]
Its linear form is $v_w-(r-1)v_z$ on the first minimal
cone and zero on the remaining cones. The character $(1,-(r-1))$
pairs integrally with $N'$: its value on $(r-1,1)/r$ is zero.
Pull this Cartier function to the common refinement.
The root pullback $\beta$ has valuation $v_w$, giving the
exact exceptional correction
\begin{equation}
 \beta^*(\hbox{root section})-\pi^*(\hbox{resolved section})
 =\sum_{\text{exceptional }v}\min(v_w,(r-1)v_z)E_v.       \label{iv:f41:eq:1}
\end{equation}
For $r=3$ the coefficients on the listed exceptional rays
are $(2,1,1)$; for $r=4$ they are $(3,2,1,1,1)$.
Subtract the $O$-chart contribution from the $aG$-chart
contribution. In the following additive line-bundle notation,
the divisor $D_{aG}-D_O$ denotes tensor product with
$\mathcal O(D_{aG}-D_O)$; this gives the exact isomorphism
\begin{equation}
 \beta^*N=\pi^*M+D_{aG}-D_O,\qquad N=O(aG'-O),           \label{iv:f41:eq:2}
\end{equation}
including each exceptional coefficient. On any smooth common
chart, the difference of the two Cartier characters is the
character of the displayed divisor. Multiplication by that
monomial gives the line-module comparison; its reciprocal in
the corresponding divisor frame gives the inverse. These
compositions are the identity in the two Cartier modules.

\item  At $r=3$ these are the three $A_2$ quotient points of the
$IV^*$ model. At $r=4$ the two marked fixed points have $A_3$
quotients; the other two points form an order-two orbit and
give the remaining $A_1$ arm. The marked section points have
stabilizer of order four; the latter orbit has stabilizer of
order two. Equality of points gives equality of stabilizers,
so these computed orders prove that the section divisors of
\eqref{iv:f41:eq:2} avoid that orbit.
The invariant Weierstrass substitutions give birational maps
from the minimal resolved quotients to the original $IV^*$
and $III^*$ source models. Their crepant resolution graphs
are the affine $E_6$ and $E_7$ fibres; all vertical irreducible
components in those displayed minimal graphs have square $-2$.
The relative minimal-model graph comparison gives the isomorphism.

\item  The correction is equivariant for the actual suspension. At a
fixed root point, $Q'_0=O$ and deck equivariance give
\[
 w\longmapsto w\,u(w,z)+z^{r-1}h(z^r),\qquad z\longmapsto z,
 \qquad u(0,0)=1.
\]
This preserves each ideal $(w,z^j)$ and $(z,w^j)$,
$1\le j\le r-1$: the added term is divisible by $z^{r-1}$
and the coefficient of $w$ is a unit. The inverse source
translation has the same properties.
The normalized blowup of their invariant product gives exactly
the displayed simultaneous fan refinement. Therefore the actual
source translation lifts, preserves every exceptional correction
in \eqref{iv:f41:eq:2}, and gives an extending line map on $N$
commuting with $D$. For $m=rl$, pull the whole correspondence
through the additional
base change and resolve the fibre product. The same invariant
ideals, now $(w,z^{jl})$ and $(z^l,w^j)$ for $1\le j\le r-1$,
are the pullbacks of both original families of ideals under
$z_{\rm old}=z^l$. Their invariant normalized blowups retain
the lifted source map and the
pullback divisor identity. The Cartier comparison and its
reciprocal supply the line and the full lift $B_0$.

\item  The natural deck weights of $N$ at the marked nonzero point and $O$
are respectively $\zeta_r^{r-1}$ and $\zeta_r^{-(r-1)}$,
with their common character retained. They are the weights of \eqref{iv:f41:eq:1} at the section. The
central Picard class has order $p=3$ for $E_6$ and $p=2$
for $E_7$. The exact connecting map
\[
 (\mathbb C/\Lambda)^D\longrightarrow\Lambda/(D-1)\Lambda,
 \qquad[v]\longmapsto[(D-1)v]
\]
has inverse $[\lambda]\mapsto[(D-1)^{-1}\lambda]$.
The real linear map $D-1$ is invertible for these order-three
and order-four elliptic actions; changing $\lambda$ by
$(D-1)\mu$ changes the inverse by the lattice point $\mu$.
Both compositions are identities. The marked class is the
primitive $p$-torsion class of the cap circle line.
A common deck character tensors this line by the pullback of
a flat line on the free suspension circle. That line has
$c_1=0$, since $H^2(S^1;\mathbb Z)=0$; its restriction to
the displayed connecting-map class therefore adds zero.
Tensoring with its dual is the inverse line operation.

\item  At a reduced root the source line is already zero on all original
components. Pullback to the resolved fibre product therefore has
degree zero on every contracted curve and descends through the
actual contractions. Its comparison with $N$ has a whole-fibre
divisor, exactly as in \cref{night:P3F.37}, using the reduced $III$ or $IV$
intersection matrix. This is the complementary actual line map.

\end{enumerate}

\item \par

\medskip\noindent\textbf{Line norms and holomorphic closing}\phantomsection\label{iv:f41:part:line-closing}

\begin{enumerate}[label=(\alph*)]
\item Use the full line-lift construction in \cref{night:P3F.37}.
Lift $t_{-R}$ by $F$, correcting the meromorphic chord section's
vertical divisor by its whole-fibre power and reciprocal.
The deck-character sum gives $DFD^{-1}=\chi F$, $\chi^m=1$.
Since $mR=Q'$, write $B_0=\beta(z)F^m$. The full line
comparison \eqref{iv:f41:eq:2} makes $B_0$ commute with $D$, so $\beta$
is a nonzero function of $q$. Both $F,D$ commute with $B_0$.
The map $F^nD$ has norm ratio
\[
 (F^nD)^m/B_0^n=\chi^{nm(m-1)/2}\beta(q)^{-n}.
\]
Choose the invariant analytic root
$\rho(q)^m=\chi^{nm(m-1)/2}\beta(q)^{-n}$ and set
$A_0=\rho(q)^{-1}F^nD$, with inverse
$D^{-1}F^{-n}\rho(q)$ at the recovered source point.
Then $A_0^m=B_0^n$ and $[A_0,B_0]=1$.
The finite character remains in the root equation for every
allowed $m$, including the even good-root orders.

\item Put $A_r=r^nA_0$, $B_\lambda=r^mB_0$.
Choose $u,v\in\mathbb Z$ with $nu+mv=1$.
Then
\[
 H=A_r^uB_\lambda^v=rH_0,\qquad H^m=B_\lambda,\quad H^n=A_r.
\]
On a smaller compact source tube, let $C$ bound the norm
ratio of $H_0$. Choose $0<|r|<C^{-1}$. Then the norm ratio
of $H$ is at most $|r|C<1$, and the ratio of $H^{-1}$ is
at least $(|r|C)^{-1}>1$. The inverse generator identities
in the display identify the cap with $N^\times/\langle H\rangle$.
The closed shell between a unit sphere bundle and its $H$ image
is a compact fundamental region, with its boundary components
identified by the smooth invertible line map $H$.
These same bounds hold uniformly on compact parameter subdiscs
and prove properness of the resulting family.
For a stabilizer equation $e^{i\theta}v=H^kv$, the strict
norm inequalities force $k=0$, then $e^{i\theta}=1$.
Thus the physical $\delta$ circle is free on this cap.
For the outward generator $h=H^{-1}$, the single-$A$ cut gives
\[
                         q\mapsto-nh,\qquad\gamma\mapsto mh,
\]
hence precisely the primitive kernel $\mathbb Z(mq+n\gamma)$. All source translations and line
characters are retained in this cap and its annular comparison.

\item Fix the ordinary-to-cap arrow $F_c$ and the physical
line character as in \cref{night:P3F.37}. Solve its Lie cochain
once at $c_0$ and add $n(c-c_0)s_\infty\delta/m$.
The cut crossing is $A_r$. Under $c\mapsto c+m$ the change is
$ns_\infty\delta$, so $F_c^{-1}F_{c+m}$ has line multiplier
$(t-t_c)^{-n}$. Its inverse $F_{c+m}^{-1}F_c$ has multiplier
$(t-t_c)^n$. At infinity these are the full units and powers
\[
 q^n(1-t_cq)^{-n},\qquad q^{-n}(1-t_cq)^n,
\]
whose product is one on the annulus; the holomorphic logarithm
of $1-t_cq$ gives the corresponding finite cochain adjustment.

At the selected cusp put $q_c=t-t_c$ and $T=t_{-Q}$. Write
the full period as
\[
 B_\lambda(z,v)=(Tz,\lambda q_c u(z,q_c)v).
\]
For every integer $k$, define $U_0=1$ and
$U_{k+1}(z)=u(T^kz,q_c)U_k(z)$. Then
\[
 B_\lambda^k(z,v)=(T^kz,\lambda^kq_c^kU_k(z)v),\qquad
 U_{-k}(z)=U_k(T^{-k}z)^{-1}.
\]
Thus the inverse closing $q_c^{-n}$ has, modulo the period,
the representative
\[
 (z,v)\longmapsto(T^nz,\lambda^nU_n(z)v),
\]
and its positive inverse has representative
\[
 (z,v)\longmapsto
 (T^{-n}z,\lambda^{-n}U_n(T^{-n}z)^{-1}v).
\]
Both compositions are identities, with the unit evaluated at
the recovered source point. The source translations and these
invertible line units extend in the specified Mumford charts.
The multipliers are units at the other fillings. The norm-shell
and annular comparisons therefore give the proper holomorphic
family over the punctured $r$-disc, with $\lambda=r^m$, for
every signed $n$ in the stated domains.

\end{enumerate}

\Needspace{8\baselineskip}
\item \par

\medskip\noindent\textbf{Integral source and boundary maps}

\begin{enumerate}[label=(\alph*)]
\item Use the $E_7$ integral basis
$O,\allowbreak F,\allowbreak E_7,\allowbreak G$ of \cref{night:P3F.37}. For $E_6$ use
$O,\allowbreak F,\allowbreak C_0,\allowbreak \ldots,\allowbreak C_5,\allowbreak A_1,\allowbreak G$. The $E_6$ graph has edges
$(0,\allowbreak 1),\allowbreak (1,\allowbreak 2),\allowbreak (2,\allowbreak 3),\allowbreak (3,\allowbreak 4),\allowbreak (2,\allowbreak 5)$, highest-root marks
$(1,\allowbreak 2,\allowbreak 3,\allowbreak 2,\allowbreak 1,\allowbreak 2)$, and $G$ meets $C_0$ and the $A_1$ component.
The full Gram determinant is $-1$. Translation by $G$ cyclically
permutes the three affine $E_6$ arms and swaps the two $A_1$
components. Its section columns are given by the exact height
and component formula, and its matrix preserves the Gram form.
For its matrix $T_G$, the contracting source translation has
matrix $T_G^{-b}$ and inverse $T_G^b$. These retain the original
marked integral lattice. The accompanying integer-chain
calculations are listed in the program table.

\item Let $V$ be the source minus its starred fibre tube.
The tube has $k=8$ or $7$ component classes and no odd homology.
Its inclusion matrix $L$ is the affine component matrix,
with its original multiplicity vector. The exact complement chain model has
\[
 C_4=\mathbb Z,\ C_3=\mathbb Z,\ C_2=\mathbb Z^{10},\
 C_1=\mathbb Z^k,\ C_0=\mathbb Z,\qquad
 d_4=1,\ d_2=L^tB.
\]
The source and relative chain complexes before this cone
are free and concentrated in even degrees. Their group of
degree-one chain homotopies is zero: every summand
$\operatorname{Hom}(C_j,D_{j+1})$ has a zero source or target.
The displayed translation and component permutation give
the functorial mapping-torus cone. The source boundary has
$C_3=\mathbb Z$, $C_2=C_1=\mathbb Z^k$, $C_0=\mathbb Z$,
and $d_2=L^tBL$. Its maps to the complement are $1,L,1$
in the corresponding degrees. These chain maps retain the
source boundary inclusions before the mapping-torus cone.

\item The source complement is simply connected. For $E_7$-A
use the three-cycle trace calculation of \cref{night:P3F.37};
the two vanishing cycles of the $II$ fibre in $E_7$-B meet once.
For $E_6$-A the finite fibres are $I_2+I_1+I_1$.
Write $L_v$ for the lattice spanned by their primitive vanishing
cycles. A rank-one span gives product trace $2$, whereas the
inverse $IV^*$ monodromy has trace $-1$, so $L_v$ has rank two.
Let $d=[\mathbb Z^2:L_v]$. Expand the product of the rank-one
transvections, including the repeated $I_2$ transvection.
Every nonconstant trace term contains a cyclic product of at
least two intersection determinants of cycles in $L_v$; each
determinant is divisible by $d$. The product trace is therefore
$2$ modulo $d^2$. Its value $-1$ gives $d^2\mid3$, hence $d=1$.
The two vanishing cycles of the $III$ fibre in $E_6$-B meet once.
In each source the section kills the base meridians. The
mapping-torus projection and its section then identify
$\pi_1(W_V)=\mathbb Z\gamma$.

\item For the reduced partners,
$H_2(W_V)=\mathbb Z$, $H_3(W_V)=\mathbb Z F$ and $H_4(W_V)=0$.
The boundary groups $H_1,H_2$ are $\mathbb Z^2$, with
$F=pz_1$, where $p=2$ or $3$. Its $H_2$ inclusion is $(0,-1)$
in the original primitive basis. The second column is the
relative-Wang cycle $p([P_{-G}]-[O])$ together with its integral
removed-root correction; its coefficient is a unit.
The physical line is retained separately in this basis: its
free coefficient for $E_6$ is $-2$. In the cap,
$H_2=\mathbb Z C$ and $F$ specializes to $pC$, so
$z_1\mapsto C$. Retain the other image as $\kappa C$.
The exterior-minus-cap matrix and its inverse are
\[
 D_2=\begin{pmatrix}0&-1\\-1&-\kappa\end{pmatrix},
 \qquad (x,y)\longmapsto(\kappa x-y,-x).
\]
Multiplication in both directions is the identity for the
actual retained integer $\kappa$.

\item For the good partners, use the original boundary basis
$(\eta,r,s)$, with orders $(p,0,0)$, and exterior basis
$(\tau,z)$, with orders $(p,0)$. The $H_2$ inclusions and
fibre classes in those bases are:
\begin{equation}
\begin{array}{c|c|c|c}
 & H_2(E)\longrightarrow H_2(W_V)&F\text{ in }H_2(E)&F\text{ in }H_2(W_V)\\
E7,\ b=2&
\begin{pmatrix}-7&-1&3\\0&0&1\end{pmatrix}&(0,-1,0)^t&(1,0)^t\\
E6,\ b=3&
\begin{pmatrix}-2&2&-2\\0&0&-1\end{pmatrix}&(0,1,0)^t&(2,0)^t .
\end{array}                                                     \label{iv:f41:eq:3}
\end{equation}
Here $p=2$ for $E_7$ and $p=3$ for $E_6$.
In the cap $H_2=\mathbb Z C$, and parallel transport through
the smooth good-root source sends $F$ to $C$ with degree one.
Thus the cap rows are $(0,-1,\kappa)$ and $(0,1,\kappa)$.
With target coordinates $(\tau,z,C)$, the complete
exterior-minus-cap matrices are
\[
 M_7=\begin{pmatrix}-7&-1&3\\0&0&1\\0&1&-\kappa\end{pmatrix},
 \qquad
 M_6=\begin{pmatrix}-2&2&-2\\0&0&-1\\0&-1&-\kappa\end{pmatrix}.
\]
Their inverse maps to $(\eta,r,s)$ are
\[
 \begin{split}
 E_7:\quad &(\tau,z,C)\longmapsto
 (\tau+C+(\kappa-3)z,\ C+\kappa z,\ z),\quad \eta\bmod2,\\
 E_6:\quad &(\tau,z,C)\longmapsto
 (\tau+2C-2(\kappa+1)z,\ \kappa z-C,\ -z),\quad \eta\bmod3.
 \end{split}
\]
Direct substitution gives both identity maps, modulo the
stated torsion in the first coordinate and integrally in the
other two. These are the full $H_2$ isomorphisms, with the
original $\kappa$ retained.

\item  In degree one the good boundary torsion maps primitively to the
cap torsion. The generic elliptic lattice transports identically
to the central good fibre. The two quotient lattices are
$\Lambda/(D-1)\Lambda$ and $\Lambda/(D^u-1)\Lambda$,
where $u$ is inverse to $n$ modulo $m$.
For order three, the nontrivial comparison is
$D^2-I=(D-I)(D+I)$, with $D+I=-D^2$ and inverse $-D$.
For order four, $u$ is odd; the nontrivial comparison is
$D^{-1}-I=-D^{-1}(D-I)$, whose multiplying matrix
$-D^{-1}$ has inverse $-D$. Consequently the two image
sublattices are equal. The induced quotient map is
$[v]\mapsto[v]$, and this same map is its inverse.
After composing with these actual torsion isomorphisms,
the remaining free degree-one matrix is
\[
                         D_1=\begin{pmatrix}0&1\\ n&-m\end{pmatrix}.
\]
The reduced partners have this same free matrix.
For $D_1(a,b)=(b,na-mb)$, the cokernel coordinate is
\[
 [(x,y)]\longmapsto[y+mx]\in\mathbb Z/|n|,
 \qquad [a]\longmapsto[(0,a)].
\]
The two maps are inverses: their difference on $(x,y)$ is
$D_1(0,x)=(x,-mx)$. The kernel of the first quotient map
is the image of $D_1$, since a vector with $n\mid(y+mx)$
has preimage $((y+mx)/n,x)$. Also $\ker D_1=0$ because
$n\ne0$. For $n=\pm1$ this same preimage formula is the
integral inverse of $D_1$.

\item  In degree three the primitive boundary basis is the oriented
source boundary followed by $F\gamma$. The exterior row
is $(0,1)$. The norm-circle projection has degrees $-n$ and $m$
on those two
classes. Their transverse source cycle specializes to the primitive
invariant full central fibre, both for the smooth root and for
the cyclically permuted reduced components. Hence the cap row
is $(-n,m)$, and $D_3=D_1$ with the same inverse and
cokernel maps just displayed. The source contribution in
degree three is exhausted by these classes. Degree four is
$\mathbb Z\to0$; degree zero is the incidence column $(1,-1)^t$.
These specify every gluing degree.

\item  Van Kampen kills the cap elliptic lattice by its actual incoming
generic elliptic loops, since the exterior source complement is
simply connected. In the reduced cases there is no cap elliptic
fundamental group. The remaining relations identify $\gamma=mh$
and impose $nh=0$. Thus the presentation
$\langle h\mid h^n=1\rangle$ maps to $\mathbb Z/|n|$
by $h\mapsto1$, with inverse $a\mapsto h^a$;
the original generator $\gamma$ maps to $m$.
The displayed integral Mayer--Vietoris maps give
\begin{equation}
 H_0(Y)=H_5(Y)=\mathbb Z,\quad
 H_1(Y)=H_3(Y)=\mathbb Z/|n|,\quad H_2(Y)=H_4(Y)=0.       \label{iv:f41:eq:4}
\end{equation}
For $n=\pm1$, the orbit is a simply connected integral
homology $5$-sphere; the smooth conclusion follows from
$\Theta_5=0$ in \cite[pp.~504--505]{KervaireMilnor1963}.
The fixed sphere has the primitive $\mathcal O(-1)^{\oplus2}$
Hopf model, and the norm inequality proves freeness elsewhere.
The Gysin and fixed-tube maps of \cref{night:P3K.22}, with
the Hopf gluing in \cref{night:P3F.7}, give a simply connected
integral homology $6$-sphere. The equality $\Theta_6=0$
in the same cited calculation gives the standard $S^6$.
For $|n|>1$, the primitive local Hopf meridian gives the exact
identification $\pi_1(X)\to\pi_1(Y)$: van Kampen kills the
principal-circle generator, and the remaining generators
and relation are the displayed $h$ and $h^n=1$.
Its inverse sends the orbit class of $h$ to that same
remaining total-space generator. Hence these total spaces
have fundamental group $\mathbb Z/|n|$.

\item The source and line comparisons above supply the
one-cap sphere sectors of the table with their integral
orbit gluing maps. The actual return uses the signed page
and line comparison of \cref{night:P3K.26}.

\end{enumerate}

\end{enumerate}
\end{proof}

\begin{theorem}[Ordinary additive caps and their orbit topology]
\hypertarget{tag-02SK}{}\label{night:P3F.42}
\StatementRecord{night:P3F.42}{proved}{02SK}{\SeriesRef{night:P3K.19}, \SeriesRef{iv:correction:P3K.22}}
The six marked source/root sectors below admit the stated
source, line and affine cap maps for every
\(m>0\), \(n\in\mathbb Z\) with \(\gcd(m,n)=1\).
Their scalar parameter is \(\lambda=r^m\), for sufficiently
small nonzero \(r\), and their marked cap meridian is
\(mq+n\gamma_{\rm out}\).
For \(n\ne0\), the orbit \(Y\) has
\[
\begin{gathered}
H_0(Y)=H_5(Y)=\mathbb Z,\\
 H_1(Y)=H_3(Y)=\mathbb Z/|n|,\\
 H_2(Y)=H_4(Y)=0,\\
\pi_1(Y)=\mathbb Z/|n|.
\end{gathered}
\]
The total space is the standard oriented \(S^6\) exactly
at \(n=\pm1\).  For the primitive translation \(Q=G\),
the complementary good-root norm is excluded by its
central elliptic equation.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{Marked sources and root domains.}
\phantomsection\label{iv:f42:part:roots}
Use the marked source construction retained by
\cref{iv:correction:P3K.22}, with the divisor and translation
matrices in the proof of \cref{night:P3K.22}.
The six data are
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Xlll@{}}
\toprule
Source profile & Capped fibre & \((a,b)\) & Root order\\
\midrule
\(I_7+III+2I_1\)&\(III\)&\((14,1)\)&\(4l+1,\ l\ge0\), reduced\\
\(I_7+III+2I_1\)&\(III\)&\((7,2)\)&\(4l,\ l\ge1\), good\\
\(I_5+I_3+III+I_1\)&\(III\)&\((30,1)\)&\(4l+1,\ l\ge0\), reduced\\
\(I_5+I_3+III+I_1\)&\(III\)&\((15,2)\)&\(4l,\ l\ge1\), good\\
\(I_5+IV+I_2+I_1\)&\(IV\)&\((30,1)\)&\(3l+1,\ l\ge0\), reduced\\
\(I_5+IV+I_2+I_1\)&\(IV\)&\((10,3)\)&\(3l,\ l\ge1\), good\\
\bottomrule
\end{tabularx}
\end{center}
Here \(M=\mathcal O(aG-O)\), \(Q=bG\), a chosen
\(I_1\) is the simple whole-fibre zero of the suspension,
and the displayed additive site is the only logarithmic cap.
Put \(p=2\) at \(III\) and \(p=3\) at \(IV\).
At every retained reducible fibre, \(Q\) permutes the
components transitively and \(aG\) meets the identity
component.  The marked pairs \((N,k)\) are
\((7,2),(2,1)\) and \((5,1),(3,1),(2,1)\), respectively;
the component translations are multiplication of these
labels by \(b\), and their inverse adds the negative label.
At the capped fibre \(p\mid a\) in the reduced case;
in the good case \(b=p\) and \(\gcd(a,p)=1\).
The source heights give \(ab\,h(G)=1\), so the whole-fibre
Hom line has degree one.  Its scalar section has precisely
the chosen simple zero, with the zero component degrees
fixed by these same markings.

The minimal \(III\) equation is
\[
 y^2=x^3+qa(q)x+q^2b(q),\qquad a(0)\ne0.
\]
Under \(q=z^m,x=z^{2l}X,y=z^{3l}Y\), its two root equations are
\[
 \begin{array}{ll}
 m=4l+1:&Y^2=X^3+za(z^m)X+z^{2l+2}b(z^m),\\
 m=4l:&Y^2=X^3+a(z^m)X+z^{2l}b(z^m).
 \end{array}
\]
The source inverse on the prescribed punctured root sheet
is \(z=q^{1/m},X=z^{-2l}x,Y=z^{-3l}y\).
The deck is
\(D(X,Y,z)=(\zeta_m^{-2l}X,\zeta_m^{-3l}Y,\zeta_mz)\).
For the reduced root its two resolution charts have
\[
 \begin{aligned}
 X=zu,\ Y=zv:&\quad
 v^2=zu^3+a(z^m)u+z^{2l}b(z^m),\\
 z=Xw,\ Y=XV:&\quad
 V^2=X+wa((Xw)^m)+X^{2l}w^{2l+2}b((Xw)^m).
 \end{aligned}
\]
On their overlap \(u=w^{-1},v=V/w,z=Xw\), with
inverse \(w=u^{-1},V=v/u,X=zu\).
They resolve the \(A_1\) point and give the reduced
\(III\) fibre; the deck fixes its two component labels.
The good central deck is \((X,Y)\mapsto(-X,iY)\).

At \(IV\), use
\[
 y^2=x^3+q^2a(q)x+q^2b(q),\qquad b(0)\ne0.
\]
The same substitution gives
\[
 \begin{array}{ll}
 m=3l+1:&Y^2=X^3+z^{2l+2}a(z^m)X+z^2b(z^m),\\
 m=3l:&Y^2=X^3+z^{2l}a(z^m)X+b(z^m).
 \end{array}
\]
For the reduced root the charts just named instead have
\[
 \begin{aligned}
 v^2&=zu^3+z^{2l+1}a(z^m)u+b(z^m),\\
 V^2&=X+X^{2l+1}w^{2l+2}a((Xw)^m)+w^2b((Xw)^m).
 \end{aligned}
\]
The same explicit overlap and inverse resolve the \(A_2\)
point.  The two nonidentity components in the first chart
are \(v=\pm\sqrt{b(0)}\); the deck character on \(v=Y/z\)
is \(\zeta_m^{-(3l+1)}=1\).  Thus all three labels are
fixed.  The good central deck is
\((X,Y)\mapsto(\zeta_3X,Y)\).

At the good root, the coordinate \(w_O=-X/Y\) at \(O\)
has character \(\zeta_m^l\).  A deck-invariant section
with limit \(O\) has \(w_O(z)=z^lc(z^m)\).
The displayed source substitution and its inverse place
exactly these sections on the original identity component.
The marked nonidentity \(G\) therefore limits to a nonzero
fixed point of exact order \(p\).  At \(III\) that point
is \((0,0)\) on the good central cubic.  At \(IV\) the
two possible nonzero fixed points have \(X=0\); their
horizontal tangent has triple intersection, giving order three.
In particular \(Q=pG\) has limit \(O\).

\paragraph{The source norm and component action.}
\phantomsection\label{iv:f42:part:component-norm}
Let \(E\) be the order-four or order-three central good
deck and write an affine source lift as \(t_SE\).
The division section below will be denoted by \(R\).
Since the order of \(E\) divides \(m\),
\[
 (t_SE)^m=t_{(1+E+\cdots+E^{m-1})S}=\mathrm{id}.
\]
Indeed \((E-1)(1+E+\cdots+E^{m-1})=0\), while
\(E-1\) is an isogeny.  The connected image of the
sum lies in that finite kernel and is therefore zero.
The actual suspension covers \(t_{-Q}\); its norm
\(A^m=B^n\) requires \(nQ_0=0\) on this central curve.
For primitive \(Q=G\), the point \(Q_0\) has exact
order \(p\), while \(p\mid m\) and \(\gcd(m,n)=1\).
Thus the norm equation has no solution in this sector.
For the weighted data \(Q=pG\), its central right-hand
side is zero, as the explicit marked map above shows.

At a reduced root the deck fixes each component label
and \(m\) is invertible in \(C=\mathbb Z/p\).
The source projections of \(A=t_SD\), \(B=t_{-Q}\)
induce \(s\mapsto s+[S]\), \(s\mapsto s-[Q]\),
with inverse translations \(s-[S]\), \(s+[Q]\).
Iteration of these maps gives
\begin{equation}
 m[S]=-n[Q],\qquad [S]=-n m^{-1}[Q]\quad\hbox{in }C.
 \label{iv:refinement:P3F.42:component_norm}
\end{equation}
Hence \(\langle[S]\rangle=\langle n[Q]\rangle\).
For integers \(u,v\) with \(nu+mv=1\), the primitive
cap generator \(H=A^uB^v\) has component translation
\[
 u[S]-v[Q]=-(unm^{-1}+v)[Q]=-m^{-1}[Q].
\]
Its subgroup is exactly \(\langle[Q]\rangle\).
These formulas compose the full source maps with
specialization; all line coefficients remain in those maps.
For the reduced \(IV\) sector \((a,b)=(30,1)\),
\(m=n=1\) gives \(A=B\) and the permutation
\(0\mapsto2g\mapsto g\mapsto0\), where \(g=[G]\)
has order three.  Thus \([S]=-g=2g\).
At \(m=1,n=3\), \(A=B^3\) fixes the labels and
\(H=B\) is that three-cycle.  These explicit maps
retain the component-norm refinement in
\cref{iv:refinement:P3F.42:component_norm}.
For \(Q=pG\) on a reduced root the same formula gives
\([H]=0\), so its component orbits are singletons.
The other root residues give the nonreduced
\(I_0^*,III^*\) or \(IV^*\) fibres.  Their unequal
multiplicities and the component-orbit maps of
\cref{night:P3K.19} exclude them from this one-cap
sphere domain.

\paragraph{The complete root-line correspondences.}
\phantomsection\label{iv:f42:part:lines}
At a reduced root put \(N=\mathcal O(aG'-O)\).
It has degree zero on every component.  Pull the original
\(M\) to the resolved fibre product and descend it through
the relative contractions, whose exceptional degrees are zero.
Its comparison with \(N\) is an integral vertical divisor
with zero component degrees.  The reduced \(III\) and
\(IV\) intersection matrices have primitive kernel generated
by the whole-fibre vector.  Thus the difference is \(kF\),
\(k\in\mathbb Z\).  In the chosen Cartier frames the
complete comparison is \(\Phi=u(z)z^k\), where
\(u(z)\) is its nowhere-zero holomorphic base unit.
Its inverse is \(u(z)^{-1}z^{-k}\) in the corresponding
Cartier frames.  The transported deck coefficient is
\[
 \frac{\Phi(\zeta_mz)}{\Phi(z)}
   =\zeta_m^k\frac{u(\zeta_mz)}{u(z)},
\]
with reciprocal for the inverse transport.
This full comparison supplies the extending suspension
\(B_0\) on \(N\).

For a good \(IV\) root, the minimal cubic deck has three
fixed points with local weights \((1,1)\).
Blow them up by \(\beta\) and take the quotient \(\pi\).
Write \(C\) for the central image and \(D_i\) for the
three exceptional images.  The pullbacks are
\(\pi^*C=\widehat E\), \(\pi^*D_i=3E_i\);
\(\widehat E^2=-3\), so
\(C^2=-1\), \(D_i^2=-3\), \(C D_i=1\),
\(D_iD_j=0\) for \(i\ne j\).
The fibre is \(3C+D_0+D_1+D_2\).
Contracting \(C\) gives three curves of square \(-2\)
and pairwise intersection one, meeting as the original
\(IV\) fibre under the invariant Weierstrass map.
Locally the blowup is \(w=zu\), with inverse
\(u=w/z\) on its stated localization, and the quotient
is \((u,z)\mapsto(u,q=z^3)\), with inverse on the
prescribed root sheet.  The marked sections meet their
exceptional curves at finite \(u\); the proper central
curve meets them at \(u=\infty\).
Their exceptional coefficients are therefore exactly one,
and the contraction \(\alpha\) gives
\[
 \beta^*N=\pi^*\alpha^*M+E_{aG}-E_O.
\]
In Cartier coefficients these two corrections are the
factors \(z\) and \(z^{-1}\) at the respective marked
centres, with their reciprocal typed frame maps.

For good \(III\), the minimal fourth deck has two
order-four fixed points \(O,P\) and one order-two orbit
\(\{R_1,R_2\}\).  Their local stabilizer weights are
\((1,1)\).  Blow up these four points.  In the quotient,
\[
 \pi^*D_0=4E_0,\quad\pi^*D_1=4E_1,\quad
 \pi^*D_2=2(E_{R_1}+E_{R_2}),\quad\pi^*C=\widehat E.
\]
Here \(\widehat E^2=-4\).  The intersection squares are
\(-1,-4,-4,-2\), and the fibre is
\(4C+D_0+D_1+2D_2\).
Contract \(C\); the remaining squares are \(-3,-3,-1\)
and pairwise intersections one.  Contract \(D_2\) next;
the remaining curves have square \(-2\) and intersection
two, with the original \(III\) tangency given by the
invariant Weierstrass equation.  The same \(w=zu\)
chart at either order-four centre has quotient
\((u,q=z^4)\).  At the order-two centres its stabilizer
quotient is \((u,z)\mapsto(u,z^2)\); the remaining
order-two action exchanges the two charts.  Each inverse
uses the prescribed root sheet and its retained deck action.
Both marked sections avoid the contracted curves, giving
\begin{equation}
\beta^*N=\pi^*\alpha^*M+E_P-E_O.
\label{iv:f42:eq:OA.1}
\end{equation}
These contraction maps on divisor classes are explicit:
for a contracted curve \(C^2=-1\), the pullback of a
remaining divisor \(D\) is \(D+(DC)C\).  Projection
to the remaining coefficients is its inverse on \(C^\perp\).
Their intersection products give exactly the two diagrams above.
The source translation by \(Q=pG\) has central value \(O\),
fixes all their centres and preserves each correction.
The quotient and contractions therefore carry the extending
\(B_0\) and its deck commutation to \(N\).
For the higher roots \(m=rl\), \(r=3,4\), the further
base map is \(v=z^l\), where \(q=v^r\); its inverse
on the prescribed punctured sheet is \(z=v^{1/l}\).
Pull back the complete diagram and resolve its fibre product.
The coefficient \(v^{\pm1}\) becomes \(z^{\pm l}\),
and the deck sends \(v\) to \(\zeta_rv\).
These maps retain every divisor coefficient and ramification character.

The central class of \(N\) is nonzero \(p\)-torsion.
For its elliptic lattice \(\Lambda\), the connecting map
and inverse are
\[
 (\mathbb C/\Lambda)^D\longrightarrow\Lambda/(D-1)\Lambda,
 \quad[v]\longmapsto[(D-1)v],\qquad
 [\lambda]\longmapsto[(D-1)^{-1}\lambda].
\]
Changing \(\lambda\) by \((D-1)\mu\) changes its inverse
by \(\mu\in\Lambda\); the two compositions are identities.
This identifies the marked class with the primitive
\(p\)-torsion Euler class of the cap circle line.
The common finite character is the flat line pulled from
the suspension circle.  Its interval frame
\(e^{s\operatorname{Log}\chi}\) matches its endpoint
coefficient \(\chi\), with reciprocal frame as inverse;
its first Chern class is zero.  The character itself stays
in the full suspension map.

\paragraph{Line norms and the holomorphic closing.}
\phantomsection\label{iv:f42:part:line-closing}
At a reduced root, multiplication by \(m\) is invertible
on the additive identity group and on \(\mathbb Z/p\).
At a good root use its analytic inverse branch at \(O\).
This gives the unique marked analytic \(R\) with
\(mR=Q'\); uniqueness gives \(D\)-invariance.
Thus \(t_{-nR}D\) has \(m\)-th power \(t_{-nQ'}\).
Lift \(t_{-R}\) to \(F_*\) on \(N\) by the chord
divisor and the full vertical comparison above.
The maps \(D^jF_*D^{-j}\) cover the same translation.
For the character \(\chi\) of their nonzero central
coefficient, the projection
\[
 F_\chi=\frac1m\sum_{j=0}^{m-1}\chi^{-j}D^jF_*D^{-j}
\]
has nonzero central coefficient and remains invertible
on a smaller tube.  Write its complete coefficient as
\(F_\chi=h(z)F_*\), with inverse
\(F_\chi^{-1}=F_*^{-1}h(z)^{-1}\); the ratio is a
base unit because the source fibres are compact and connected.
Set \(F=F_\chi\), retaining this coefficient and inverse.
Then \(DFD^{-1}=\chi F\), \(\chi^m=1\).
The descended map has \(B_0=\beta(q)F^m\), where the
ratio is a base unit because each fibre is compact and
connected.  Deck commutation makes \(\beta\) invariant.
Consequently \(F,D\) commute with \(B_0\), and
\[
 (F^nD)^m/B_0^n=\chi^{nm(m-1)/2}\beta(q)^{-n}.
\]
Choose the invariant analytic root and complete arrows
\[
 \rho(q)^m=\chi^{nm(m-1)/2}\beta(q)^{-n},\qquad
 A_0=\rho(q)^{-1}F^nD,\qquad
 A_0^{-1}=D^{-1}F^{-n}\rho(q).
\]
The unit in the inverse is evaluated at the recovered
source point.  These arrows satisfy
\(A_0^m=B_0^n\), \([A_0,B_0]=1\), including the
even-order character factor.  Each inverse coefficient
is evaluated after its inverse source map.

Set \(A_r=r^nA_0\), \(B_\lambda=r^mB_0\).
For \(nu+mv=1\),
\[
 H=A_r^uB_\lambda^v=rH_0,\qquad
 H^m=B_\lambda,\qquad H^n=A_r.
\]
On a smaller compact source tube \(H\) is strictly
contracting for sufficiently small \(|r|\).
Its norm shell gives the smooth proper cap
\(N^\times/\langle H\rangle\).
A nonzero iterate changes the norm, so it cannot be
a physical unit scalar; this proves freeness of \(\delta\).
For the outward generator \(h=H^{-1}\),
\[
 q\longmapsto-nh,\qquad\gamma_{\rm out}\longmapsto mh.
\]
Its kernel is the primitive marked meridian
\(mq+n\gamma_{\rm out}\).

The ordinary-to-cap cochain has scalar variation
\(n(c-c_0)\ell\delta/m\), where \(\ell\) is its
annular logarithm.  Retain the full arrows of
part~\ref{iv:f41:part:line-closing} in \cref{night:P3F.41}.
Write \(q_c=t-t_c\) for the selected whole-fibre factor and
\[
 B_\lambda(z,v)=(Tz,\lambda q_c u(z,q_c)v),\qquad T=t_{-Q},
 \quad U_0=1,\quad U_{k+1}(z)=u(T^kz,q_c)U_k(z).
\]
For negative indices the complete inverse is
\(U_{-k}(z)=U_k(T^{-k}z)^{-1}\).
The inverse closing \(F_c^{-1}F_{c+m}\) contains
\(q_c^{-n}\) and is represented by
\[
 q_c^{-n}B_\lambda^n(z,v)
       =(T^nz,\lambda^nU_n(z)v).
\]
Its positive inverse \(F_{c+m}^{-1}F_c\) is
\[
 (z,v)\longmapsto
 (T^{-n}z,\lambda^{-n}U_n(T^{-n}z)^{-1}v).
\]
These compositions recover the same source point and
coefficient.  The cusp comparison uses these full
suspension iterates, the bounded source translations
and the invertible toric units.  Thus the norm-shell
families extend holomorphically on the punctured
\(r\)-disc with the stated closing.

\paragraph{Integral source and boundary complexes.}
\phantomsection\label{iv:f42:part:chains}
Let \(\mathcal G\) be the unimodular source Gram matrix
and \(L\) the ten-by-\(p\) matrix of all removed
reduced-fibre components.  The source-complement chain
model is
\[
\begin{gathered}
C_4=\mathbb Z\longrightarrow C_3=\mathbb Z
 \longrightarrow C_2=\operatorname{NS}(S)
 \longrightarrow C_1=\mathbb Z^p\longrightarrow C_0=\mathbb Z,\\
d_4=1,\quad d_3=0,\quad d_2=L^t\mathcal G,\quad d_1=0.
\end{gathered}
\]
The boundary has \(C_3=\mathbb Z\),
\(C_2=C_1=\mathbb Z^p\), \(C_0=\mathbb Z\), and
sole nonzero differential \(L^t\mathcal GL\).
Its inclusion is the identity in degrees zero, one
and three, and \(L\) in degree two.
The negative source translation acts by \(T=t_{-bG}\)
on \(\operatorname{NS}(S)\), by the component permutation
\(\mathsf P\), with \(TL=L\mathsf P\), and by
\(\mathsf P^{-t}\) on dual meridians.
For each chain action \(f\), the full mapping-cone
differential and the induced inclusion are
\[
 d_j^{\rm cone}=\begin{pmatrix}d_j&f_{j-1}-1\\0&-d_{j-1}\end{pmatrix},
 \qquad i_j^{\rm cone}=\operatorname{diag}(i_j,i_{j-1}).
\]
Their products vanish and their inclusion squares commute.
Keeping their full Smith transformations gives both
homology representatives and the integral inclusion maps.
The primitive and weighted source-complement computations
in \cref{iv:programs} use these same full complexes.

The source complement \(V\) is simply connected.
The section kills the base loops, so its fundamental
group is a quotient of the abelian elliptic lattice.
Replace the component rows by \(F\) and the \(p-1\)
root rows using the integral matrix with first row
\((1,\ldots,1)\) and remaining rows the last \(p-1\)
standard rows.  Its inverse subtracts those last
rows from the first.  The resulting intersection
rows are selected rows of the unimodular \(\mathcal G\);
the corresponding columns of \(\mathcal G^{-1}\)
give their integral right inverse.  Thus \(L^t\mathcal G\)
is onto, \(H_1(V)=0\), and \(\pi_1(V)=0\).
The alternative vanishing-cycle calculation retains the
trace zero at \(III\) or \(-1\) at \(IV\): an elliptic
spanning index \(d\) would give \(d^2\mid2\) or
\(d^2\mid3\), respectively, hence \(d=1\).

For primitive \(b=1\), the exterior \(W\) and boundary
\(E\) have
\[
\begin{gathered}
H_1(W)=H_2(W)=H_3(W)=\mathbb Z,\quad H_4(W)=0,\\
H_1(E)=H_2(E)=H_3(E)=\mathbb Z^2,\quad H_4(E)=\mathbb Z.
\end{gathered}
\]
In the marked degree-two basis \((z_1,z_2)\),
\(F=pz_1\) and the exterior map is \((0,1)\).
The second column comes from the integral relative-Wang
cycle \(p(TO-O)\), corrected in the removed
\(A_{p-1}\) root lattice.  Its free cokernel value is
\(\pm1\).  The original line \(M\) has values
\(7,15,10\) in the respective cokernels; it keeps its
own specified cohomology functional.

For the weighted good-root data \(b=p\),
\[
 \begin{gathered}
 H_1(W)=\mathbb Z,\quad H_2(W)=\mathbb Z/p\oplus\mathbb Z,
 \quad H_3(W)=\mathbb Z,\quad H_4(W)=0,\\
 H_1(E)=H_2(E)=\mathbb Z/p\oplus\mathbb Z^2,
 \quad H_3(E)=\mathbb Z^2,\quad H_4(E)=\mathbb Z.
 \end{gathered}
\]
In degree two use \((\eta,z_1,z_2)\), with
\(p\eta=0\), \(F=z_1\); the inclusions into
\((\tau,z)\) of \(W\) are
\begin{equation}
\begin{array}{c|c}\text{OS47, III}&\begin{pmatrix}-1&-7&-1\\0&0&1\end{pmatrix}\\[3pt]\text{OS56, III}&\begin{pmatrix}-1&-15&-1\\0&0&1\end{pmatrix}\\[3pt]\text{OS56, IV}&\begin{pmatrix}-2&-10&-2\\0&0&1\end{pmatrix}\end{array}
\label{iv:f42:eq:OA.2}
\end{equation}
The first row is read modulo \(p\).
Its torsion entry is a unit and \(F\) generates the
exterior torsion.  The line \(M\) has nonzero removed
component degrees and remains its specified cohomology
functional on \(V\).
In every case the degree-three basis is the oriented
source boundary \(L\) followed by the actual trace
\(F\gamma\); its exterior map is \((0,1)\).
The full cone representatives fix these identifications
and their signs.

\paragraph{Cap specialization and all gluing degrees.}
\phantomsection\label{iv:f42:part:cap-maps}
At a reduced root, \(H\) cyclically permutes its \(p\)
rational components.  The cap groups are
\(H_1=\mathbb Zh\), \(H_2=\mathbb Zc\),
\(H_3=\mathbb Z(\sum C_i)\), \(H_4=0\).
The generic fibre specializes to \(\sum C_i\),
whose coinvariant is \(pc\).  Since \(F=pz_1\)
and the target is free, \(z_1\mapsto c\).
Write the entire second cap column as \(\kappa c\).
With exterior rows first, the middle gluing matrix is
\begin{equation}
D_2=\begin{pmatrix}0&1\\-1&-\kappa\end{pmatrix},\qquad\det D_2=1.
\label{iv:f42:eq:OA.3}
\end{equation}
Its full inverse is
\(\left(\begin{smallmatrix}-\kappa&-1\\1&0\end{smallmatrix}\right)\),
so every integral \(\kappa\) is retained.

At a good root, the central elliptic monodromy is
\(D^u\), where \(nu+mv=1\), and the cap has
\(H_1=\mathbb Zh\oplus\mathbb Z/p\),
\(H_2=\mathbb ZE_0\), \(H_3=\mathbb Z(E_0h)\),
\(H_4=0\).
The generic fibre transport maps \(F\) to \(E_0\)
with degree one.  On the central elliptic lattice take
\[
 D_4=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 D_3=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
For order four, \(u\equiv1,3\), and
\(D_4^3-1=(D_4-1)D_4\).
For order three, \(u\equiv1,2\), and
\(D_3^2-1=(D_3-1)(-D_3^2)\).
The displayed factors are unimodular and their
matrix inverses give the inverse lattice maps.
Thus the actual root transport identifies the
boundary and cap torsion, with their full source marking.

The cap degree-two row is \((0,\allowbreak 1,\allowbreak \kappa)\).
For each row of \eqref{iv:f42:eq:OA.2}, put
\((p,\allowbreak a,\allowbreak \epsilon)=\allowbreak (2,\allowbreak 7,\allowbreak -1),\allowbreak (2,\allowbreak 15,\allowbreak -1),\allowbreak (3,\allowbreak 10,\allowbreak -2)\).
The entire middle map is
\[
 (\eta,y,z)\longmapsto
 (\epsilon\eta-ay+\epsilon z\bmod p,\ z,\ -y-\kappa z).
\]
For output \((t,w,v)\), its inverse is
\[
 z=w,\qquad y=-v-\kappa w,\qquad
 \eta=\epsilon^{-1}(t+ay-\epsilon w)\pmod p.
\]
This retains the finite coordinate and proves the
integral isomorphism for every \(\kappa\).
The boundary degree-one torsion maps isomorphically
to the cap torsion and to zero in \(W\).
Eliminating precisely this map leaves, in the
marked \((q,\gamma_{\rm out})\) basis,
\begin{equation}
D_1=\begin{pmatrix}0&1\\n&-m\end{pmatrix}.
\label{iv:f42:eq:OA.4}
\end{equation}

In degree three the cap source boundary maps to
\(-n\) times the primitive invariant fibre trace,
and \(F\gamma\) maps to \(m\) times that trace.
These are the full projection
\(u_{\rm cap}=mu_{\rm ordinary}-n\arg(q)/(2\pi)\)
and degree-one specialization of \(\sum C_i\) or
\(E_0\).  Each cap source retracts to its
two-dimensional fibre.  Thus in the marked
\((L,F\gamma)\) basis the matrix is
\begin{equation}
D_3=\begin{pmatrix}0&1\\n&-m\end{pmatrix}.
\label{iv:f42:eq:OA.5}
\end{equation}
Finally \(D_4:\mathbb Z\to0\) and
\(D_0=(1,-1)^t\).  All finite groups have been
included before the stated elimination.
The integral row and column maps
\[
 \begin{pmatrix}1&0\\m&1\end{pmatrix}
 \begin{pmatrix}0&1\\n&-m\end{pmatrix}
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
   =\begin{pmatrix}1&0\\0&n\end{pmatrix}
\]
have inverse matrices obtained by replacing \(m\)
by \(-m\) and using the same column interchange.
They give every kernel and cokernel without
discarding the sign or allowing division by \(n\).

\paragraph{The orbit and its Hopf filling.}
\phantomsection\label{iv:f42:part:topology}
In van Kampen all elliptic generators die in the
simply connected source complement.  For a good cap,
the degree-one regular-fibre transport sends the two
boundary elliptic generators onto its full normal
elliptic lattice; those same relations kill that
lattice in the union.  The remaining marked relations
are \(q=1\), \(q=h^{-n}\), \(\gamma=h^m\), so
\(\pi_1(Y)=\mathbb Z/|n|\), with \(\mathbb Z\)
at \(n=0\).
The displayed matrices in every Mayer--Vietoris degree
give the theorem's homology for \(n\ne0\).
At \(n=0\), coprimality gives the reduced order-one
cap; the same matrices give their free kernels and
cokernels.  Hence exactly \(n=\pm1\) gives a simply
connected integral homology five-sphere, which is
the standard oriented \(S^5\).

The fixed sphere is the actual one from the selected
index-one \(I_1\) chart.  Its primitive normal Hopf
meridian has Euler value one.  For its complement
\(P\), Alexander duality gives the cohomology of
\(S^2\).  Its fundamental group is zero: a bounding
disc for a loop in \(S^5\) can be made disjoint from
the two-dimensional fixed sphere by transversality.
For the actual physical circle bundle over \(P\),
the integral Gysin sequence gives the homology of
\(S^3\); the meridian Euler value makes
\(\pi_2(P)\to\pi_1(S^1)\) onto, so its total
space is simply connected.
The other piece is \(F\times D^4\), with boundary
\(F\times S^3\), in the positive-weight normal
trivialization.  The full Hopf-filling maps retained
by \cref{iv:correction:P3K.22} give
\((1,-1)^t\), \((-1)\), \((1)\) in degrees zero,
two and three, and the zero map from \(\mathbb Z\)
in degree five.  Mayer--Vietoris and van Kampen
give the homology and fundamental group of \(S^6\);
the smooth classification with \(\Theta_6=0\)
gives the stated standard oriented sphere.
For \(|n|>1\), the same primitive Hopf meridian
kills the circle kernel and leaves
\(\pi_1(X)=\mathbb Z/|n|\); at \(n=0\) it leaves
\(\mathbb Z\).

All these maps retain the single additive cap and
the six marked sectors above.  Several additive caps
require their joint signed boundary presentation;
the parameter return uses its full page-line comparison.
\end{proof}

\begin{theorem}[Irreducible additive caps]
\hypertarget{tag-02SL}{}\label{night:P3F.43}
\StatementRecord{night:P3F.43}{proved}{02SL}{\SeriesRef{night:P3K.19}}
For the type \(II\) profiles in rows \(45,47,55\), take
the marked primitive data \(M=\mathcal O(dG-O)\), \(Q=G\).
The orders \(m=6l+1\), \(l\ge0\), give the reduced
cap families below, and \(m=6l\), \(l\ge1\), give
their good-root partners.  For every signed integer \(n\)
with \(\gcd(m,n)=1\), their meridian is
\(mq+n\gamma_{\rm out}\), and their scalar parameter is
\(\lambda=r^m\), for sufficiently small nonzero \(r\).
Their standard oriented six-sphere members are exactly
\(n=\pm1\).  The intermediate reduced \(IV\) root
is excluded by its affine component reflection.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{Marked sources and root equations.}
\phantomsection\label{iv:f43:part:roots}
The retained source construction in \cref{iv:correction:P3K.22}
gives the following data:
\[
 \begin{array}{c|c|c}
 \text{row}&\text{profile}&d\\\hline
 45&I_8+II+2I_1&8\\
 47&I_7+I_2+II+I_1&14\\
 55&I_5+I_4+II+I_1&20.
 \end{array}
\]
The component markings are respectively \((8,3)\),
\((7,2),(2,1)\), and \((5,2),(4,1)\).
Translation adds the marked component label, and its
inverse subtracts it; each retained component cycle is
transitive.  The section \(dG\) meets their identity
components, and \(d\,h(G)=1\).  The selected \(I_1\)
is the sole simple whole-fibre zero of the suspension.
Only the displayed \(II\) site is capped.

Its minimal equation and root substitution are
\[
 y^2=x^3+qa(q)x+qb(q),\quad b(0)\ne0,\qquad
 q=z^m,\quad x=z^{2l}X,\quad y=z^{3l}Y.
\]
The inverse on the prescribed punctured sheet is
\(z=q^{1/m},X=z^{-2l}x,Y=z^{-3l}y\).
The two root equations are
\[
 \begin{array}{ll}
 m=6l+1:&Y^2=X^3+z^{2l+1}a(z^m)X+zb(z^m),\\
 m=6l:&Y^2=X^3+z^{2l}a(z^m)X+b(z^m).
 \end{array}
\]
The first central fibre is the cuspidal rational curve;
the derivative in \(z\) at its cusp is \(-b(0)\),
so its total surface is smooth.
The full root deck is
\(D(X,Y,z)=(\zeta_m^{-2l}X,\zeta_m^{-3l}Y,\zeta_mz)\).
At the good central fibre it is
\((X,Y)\mapsto(\zeta_3^{-1}X,-Y)\).
A finite fixed point would satisfy \(X=Y=0\), contrary
to the central equation.  Its sole fixed point is \(O\),
so every original marked section, including \(G,dG\),
limits to \(O\).  In the coordinate \(w=-X/Y\),
equivariance is exactly \(w(z)=z^lc(z^m)\).
Thus the required central norm equation \(nQ_0=0\)
holds for the actual marked section.

For \(m=6l+2\) the same substitution gives
\[
 Y^2=X^3+z^{2l+2}a(z^m)X+z^2b(z^m).
\]
In its \(X=zX_1,Y=zY_1\) resolution chart, the two
nonidentity components are \(Y_1=\pm\sqrt{b(0)}\).
The deck multiplies \(Y_1\) by
\(\zeta_m^{-(3l+1)}=-1\).
Its component action on \(\mathbb Z/3\) is
\(j\mapsto-j\).  The further good-root coordinates are
\(z=v^3,X=v^2X_g,Y=v^3Y_g\), with inverse
\(X_g=v^{-2}X,Y_g=v^{-3}Y\) on the prescribed sheet.
Their total order is \(3m=6(3l+1)\).
The marked coordinate becomes
\(w_g=v^{3l+1}c(v^{3m})\), hence
\(w_{\rm root}=v^{-1}w_g=z^lc(z^m)\).
This places \(Q\) on the intermediate identity
component in the displayed inverse chart.  Consequently the
suspension has identity component action.  Every affine
deck action is \(j\mapsto s-j\), with the same map
as inverse.  It fixes \(j=2s\) and exchanges the other
two labels.  Here \(m\) is even, and \(nu+mv=1\)
makes \(u\) odd; the primitive cap generator has that
same reflection.  Its two orbits give the compact
intersection obstruction of \cref{night:P3K.19}.
The other residues give \(I_0^*,IV^*,II^*\), whose
unequal multiplicities are excluded by the same result.

\paragraph{The complete sixth-root line correspondence.}
\phantomsection\label{iv:f43:part:lines}
On the minimal sixth root, the central curve has the
order-six fixed point \(O\), an orbit \(P_1,P_2\)
with stabilizer order three, and an orbit
\(R_1,R_2,R_3\) with stabilizer order two.
At each centre its stabilizer has weights \((1,1)\).
Blow up the six points by \(\beta\), then take the
quotient \(\pi\).  The exceptional images are
\(D_6,D_3,D_2\) and the central image is \(C\), with
\[
 \begin{gathered}
 \pi^*C=\widehat E,\quad \pi^*D_6=6E_O,\quad
 \pi^*D_3=3(E_{P_1}+E_{P_2}),\\
 \pi^*D_2=2(E_{R_1}+E_{R_2}+E_{R_3}).
 \end{gathered}
\]
Since \(\widehat E^2=-6\), their squares are
\(-1,-6,-3,-2\).  Each exceptional image meets
\(C\) once, and the exceptional images are disjoint.
The fibre is \(6C+D_6+2D_3+3D_2\).
Contract \(C\), then \(D_2\), then \(D_3\).
The successive remaining intersection matrices are
\[
 \begin{pmatrix}-5&1&1\\1&-2&1\\1&1&-1\end{pmatrix},
 \qquad\begin{pmatrix}-4&2\\2&-1\end{pmatrix},
 \qquad (0).
\]
For each contracted curve \(A^2=-1\), the pullback
is \(D\mapsto D+(DA)A\); projection to the remaining
coefficients is its inverse on \(A^\perp\).
These maps give the displayed matrices and identify
the last curve, by the invariant Weierstrass equation,
with the original cuspidal \(II\) fibre.

At stabilizer order \(e=6,3,2\), the blowup chart
is \(w=vu\), and the local stabilizer quotient is
\((u,v)\mapsto(u,v^e)\).  The inverse uses the
prescribed root sheet, with the remaining orbit
permutations retained.  At \(O\), \(q=v^6\).
The marked sections have \(w=v c_{dG}(q)\) and
\(w=0\), so their strict transforms meet \(E_O\)
at finite \(u=c_{dG}(q)\) and \(u=0\).
The central proper transform meets it at infinity;
both sections therefore avoid all contracted curves.
Their equal exceptional coefficients cancel, giving
\begin{equation}
\beta^*\mathcal O(dG'-O)=\pi^*\alpha^*\mathcal O(dG-O).
\label{iv:f43:eq:II.1}
\end{equation}
The complete local Cartier comparison, including its
inverse, is the equality of fractional generators
\[
 \frac{w}{w-vc_{dG}(q)}=\frac{u}{u-c_{dG}(q)},\qquad
 \frac{w-vc_{dG}(q)}{w}=\frac{u-c_{dG}(q)}{u}.
\]
They identify the corresponding invertible Cartier
modules also along their zero or pole divisors.
Further contact of the two sections preserves these
identical generators; it introduces no extra coefficient.
For order \(m=6l\), the further base map is
\(v=z^l\), with inverse \(z=v^{1/l}\) on the
prescribed punctured sheet.  Both cancelled factors
pull back to the same \(z^l\), retaining their
full deck characters in the resolved fibre product.

Translation by \(Q'\) has central value \(O\), fixes
the six centres and lifts through the whole diagram.
Thus \eqref{iv:f43:eq:II.1} carries its full suspension
\(B_0\) and deck commutation to
\(N=\mathcal O(dG'-O)\).  Its central Picard class
is zero, as the actual section limit shows.
At a reduced \(II\) root the only component is the
whole fibre.  The pulled and descended lines differ
by \(kF\).  The complete comparison in the chosen
Cartier frames is \(\Phi=u(z)z^k\), with the
nowhere-zero holomorphic base unit \(u(z)\) retained.
Its inverse is \(u(z)^{-1}z^{-k}\) in those frames,
and the full transported deck coefficient and inverse are
\[
 \zeta_m^k\frac{u(\zeta_mz)}{u(z)},\qquad
 \zeta_m^{-k}\frac{u(z)}{u(\zeta_mz)}.
\]
This supplies the extending \(B_0\) with its complete character.

\paragraph{Line norm, cap and complete closing.}
\phantomsection\label{iv:f43:part:line-closing}
The marked inverse branch of multiplication by \(m\)
gives \(mR=Q'\), on the additive group at a reduced
root and on the elliptic group near \(O\) at a good root.
Uniqueness makes \(R\) deck invariant, and
\((t_{-nR}D)^m=t_{-nQ'}\).
Lift \(t_{-R}\) to \(F_*\) using the chord divisor and
the full vertical comparison just proved.
The finite character projection
\(F_\chi=m^{-1}\sum_{j=0}^{m-1}\chi^{-j}D^jF_*D^{-j}\) has nonzero
central coefficient and is invertible after shrinking.
Its full base-unit coefficient is \(F_\chi=h(z)F_*\),
with inverse \(F_*^{-1}h(z)^{-1}\), evaluated at
the recovered source point.  The ratio is constant on
each compact connected fibre, so \(h\) is a base unit.
Set \(F=F_\chi\),
retaining this unit and inverse; then
\(DFD^{-1}=\chi F\), \(\chi^m=1\).
Writing \(B_0=\beta(q)F^m\), deck descent makes
\(\beta\) an invariant unit and gives
\[
 (F^nD)^m/B_0^n=\chi^{nm(m-1)/2}\beta(q)^{-n}.
\]
The invariant analytic root and full norm arrows are
\[
 \rho(q)^m=\chi^{nm(m-1)/2}\beta(q)^{-n},\qquad
 A_0=\rho(q)^{-1}F^nD,\qquad
 A_0^{-1}=D^{-1}F^{-n}\rho(q).
\]
The inverse coefficient is evaluated at the recovered
source point.  Hence
\(A_0^m=B_0^n\), \([A_0,B_0]=1\), with the
entire even-order character retained.

Put \(A_r=r^nA_0\), \(B_\lambda=r^mB_0\), and
choose \(nu+mv=1\).  Then
\[
 H=A_r^uB_\lambda^v=rH_0,\qquad
 H^m=B_\lambda,\quad H^n=A_r.
\]
On a smaller compact tube let \(C\) bound the norm
ratio of \(H_0\).  For \(0<|r|<C^{-1}\), the
ratio of \(H\) is at most \(|r|C<1\), and the
inverse ratio is at least \((|r|C)^{-1}>1\).
The shell between a sphere bundle and its \(H\)
image, with boundaries identified by \(H\), gives
the smooth proper cap \(N^\times/\langle H\rangle\).
For \(e^{i\theta}v=H^kv\), the bounds force
\(k=0\) and \(e^{i\theta}=1\), proving physical
freeness.  For outward \(h=H^{-1}\), the source
maps are \(q\mapsto-nh\), \(\gamma_{\rm out}\mapsto mh\),
whose primitive kernel is \(mq+n\gamma_{\rm out}\).

The complete annular and closing arrows are those in
part~\ref{iv:f41:part:line-closing} of \cref{night:P3F.41} and \hyperref[iv:f42:part:line-closing]{the line-norm and closing paragraph} of \cref{night:P3F.42}.
The cochain variation is \(n(c-c_0)\ell\delta/m\).
For \(q_c=t-t_c\), \(T=t_{-Q}\), write
\(B_\lambda(z,v)=(Tz,\lambda q_c u(z,q_c)v)\).
The signed recurrence
\(U_0=1\), \(U_{k+1}(z)=u(T^kz,q_c)U_k(z)\),
\(U_{-k}(z)=U_k(T^{-k}z)^{-1}\) gives the inverse
closing and its positive inverse as
\[
 (T^nz,\lambda^nU_n(z)v),\qquad
 (T^{-n}z,\lambda^{-n}U_n(T^{-n}z)^{-1}v).
\]
Both compositions are the identity.  Their scalar
factors are \(q_c^{-n}\) and \(q_c^n\) before
the respective suspension representatives are taken.
The full source translations and units extend in the
selected cusp charts and are units at other fillings.
The uniform shell bounds therefore give the proper
holomorphic families over the punctured \(r\)-disc.

\paragraph{Integral source and boundary maps.}
\phantomsection\label{iv:f43:part:chains}
Take the complete cones in \hyperref[iv:f42:part:chains]{the source-complex paragraph} of \cref{night:P3F.42}, with \(L=F\).
For the actual source Gram \(\mathcal G\), the
source-complement groups have ranks \(1,1,10,1,1\)
in degrees zero through four, with
\(d_4=1\), \(d_2=F^t\mathcal G\), and other
differentials zero.  The boundary has one \(\mathbb Z\)
in each degree zero through three and zero differentials.
Its degree-two inclusion is \(F\), with identity
inclusions in degrees zero, one and three.
The source action is the actual negative translation
\(T=t_{-G}\) on \(\operatorname{NS}(S)\), and all
other chain actions are identities.  The complete
cone matrices and their inclusions thus have exactly
the block maps stated in that proof part.

The section kills the base loops, making the source
complement's fundamental group a quotient of its
abelian elliptic lattice.  Since \(F^t\mathcal G O=1\),
the map \(k\mapsto kO\) is an integral right inverse
of \(F^t\mathcal G\).  Thus \(H_1=0\) and the
source complement is simply connected.
In the equivariant exact sequence
\[
 0\longrightarrow F^\perp\longrightarrow
 \operatorname{NS}(S)\xrightarrow{F^t\mathcal G}\mathbb Z
 \longrightarrow0,
\]
the invariant \(F\) maps to zero, while the source
coinvariant generator \(O\) maps to one.  The
connecting map sends \(1\) to \([(T-1)O]\), so
the relative translation coinvariant is freely
generated by the actual Wang cycle \(TO-O\).
The invariant lattice is \(\mathbb ZF\).

The resulting exterior and boundary groups are
\[
 \begin{gathered}
 H_1(W)=H_2(W)=H_3(W)=\mathbb Z,\quad H_4(W)=0,\\
 H_1(E)=H_2(E)=H_3(E)=\mathbb Z^2,\quad H_4(E)=\mathbb Z.
 \end{gathered}
\]
In the degree-two basis \((z_1,z_2)\), the actual
fibre is \(F=z_1\), and the exterior row is \((0,1)\).
In degree three the ordered basis is the source
boundary \(L\), followed by \(F\gamma\), again
with exterior row \((0,1)\).  The three marked
source inputs and all these inclusion maps are
the finite calculations listed in \cref{iv:programs}.

\paragraph{The full cap and gluing maps.}
\phantomsection\label{iv:f43:part:cap-maps}
In both the reduced and good cases the cap has
\(H_1=\mathbb Zh\), \(H_2=\mathbb ZC\),
\(H_3=\mathbb Z(Ch)\), \(H_4=0\).
At good reduction the central elliptic action is
\(D_6^u\), with
\[
 D_6=\begin{pmatrix}0&-1\\1&1\end{pmatrix},\qquad
 (D_6-1)^{-1}=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},
 \qquad (D_6^5-1)^{-1}=\begin{pmatrix}-1&-1\\1&0\end{pmatrix}.
\]
The allowed residues are \(u\equiv1,5\pmod6\).
These integral inverses show directly that each
central coinvariant quotient is zero.
Generic fibre transport has degree one to the good
central fibre; specialization to the reduced
irreducible fibre also has degree one.  Thus
\(z_1\mapsto C\).  Retain the other cap image
as \(\kappa C\), with arbitrary integer \(\kappa\).

In the ordered exterior-minus-cap bases the maps are
\[
 D_2=\begin{pmatrix}0&1\\-1&-\kappa\end{pmatrix},\quad
 D_1=D_3=\begin{pmatrix}0&1\\n&-m\end{pmatrix},\quad
 D_4:\mathbb Z\longrightarrow0,\quad D_0=(1,-1)^t.
\]
Their identification with the free maps in
\hyperref[iv:f42:part:cap-maps]{the cap-specialization paragraph} of \cref{night:P3F.42} sends the ordered
boundary coordinates, exterior and cap generators,
and \((m,n,\kappa)\) identically to the displayed
ordered coordinates and parameters.  Hence the full
middle inverse is \((x,y)\mapsto(-\kappa x-y,x)\),
and the integral left row map
\(\left(\begin{smallmatrix}1&0\\m&1\end{smallmatrix}\right)\),
followed by column interchange, sends \(D_1,D_3\)
to \(\operatorname{diag}(1,n)\).
The inverse row map replaces \(m\) by \(-m\).
Each basis map composed with its specified inverse
is the identity, for every retained \(\kappa\) and signed \(n\).
The degree-three cap row comes from the full projection
\(u_{\rm cap}=mu_{\rm ordinary}-n\arg(q)/(2\pi)\)
and the degree-one fibre specialization.  The source
cap retracts to its two-dimensional fibre.

\paragraph{The orbit and fixed-sphere filling.}
\phantomsection\label{iv:f43:part:topology}
At a good cap, the degree-one regular-fibre transport
carries both boundary elliptic generators onto its
full normal elliptic lattice.  The simply connected
source complement kills both.  The reduced cuspidal
source is already simply connected.
The remaining relations are \(q=1\), \(q=h^{-n}\),
\(\gamma=h^m\), giving \(\pi_1(Y)=\mathbb Z/|n|\)
for \(n\ne0\), and \(\mathbb Z\) for \(n=0\).
The complete Mayer--Vietoris maps just displayed give,
for \(n\ne0\),
\[
 H_0(Y)=H_5(Y)=\mathbb Z,\quad
 H_1(Y)=H_3(Y)=\mathbb Z/|n|,\quad H_2(Y)=H_4(Y)=0.
\]
At \(n=0\) the permitted order is \(m=1\), and the
same integral maps give their free kernels and cokernels.
Exactly \(n=\pm1\) gives the standard oriented \(S^5\).
The selected index-one \(I_1\) fixed sphere retains
its positive normal Hopf model and primitive Euler-one
meridian.  The complement, physical circle bundle and
fixed tube therefore have the full filling maps of
\hyperref[iv:f42:part:topology]{the orbit and Hopf-filling paragraph} of \cref{night:P3F.42}, supplied by the retained
construction in \cref{iv:correction:P3K.22}:
\((1,-1)^t,-1,+1,0\) in degrees zero, two, three and five.
Their Gysin, Mayer--Vietoris and van Kampen maps give
the standard oriented \(S^6\).
For the remaining \(n\), the primitive Hopf meridian
kills the circle kernel and leaves the same generator
\(h\) and relation \(h^n=1\), so those total spaces
have \(\pi_1=\mathbb Z/|n|\), or \(\mathbb Z\) at zero.
The one-cap topology calculation retains exactly the
three source profiles and both root ranges stated above.
\end{proof}

\begin{theorem}[Affine root and line conjugation]
\hypertarget{tag-02SM}{}\label{night:P3F.44}
\StatementRecord{night:P3F.44}{proved}{02SM}{the definitions and constructions stated in the proof}
Fix one of the reduced \(II,III,IV\) or good elliptic
root constructions below, with its canonical linear
deck \(D\), resolved line \(N\), suspension \(B_0\)
and reference lift \(A_0\).
Let \(A\) be an affine line lift with this linear
deck, \(A^m=B_0^n\) and \([A,B_0]=1\).
The explicit source translation and line maps below give
an isomorphism \(K\), with its full inverse, such that
\[
 KAK^{-1}=\zeta_m^dA_0,\qquad KB_0K^{-1}=B_0,
 \qquad d\in\mathbb Z/m.
\]
The comparison retains this finite character and transports
the complete outer annular map, including its source
translation and integral line gauge.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The source section group and its norm.}
\phantomsection\label{iv:f44:part:source-norm}
Use the minimal regular roots and their complete line
comparisons in \cref{night:P3F.41,night:P3F.42,night:P3F.43}.
Write \(S'\to\Delta_z\) for the source and \(D\)
for its canonical order-\(m\) deck.  Its action on an
analytic section is
\[
 (D\cdot T)(z)=D\bigl(T(\zeta_m^{-1}z)\bigr).
\]
All sums here are in this actual section group.
The marked \(Q'\) and its selected division branch
\(mR=Q'\) are \(D\)-invariant.  At a reduced root
the branch is unique: multiplication by \(m\) is
invertible on the additive identity group and on the
component group.  At a good root take its branch with
central value \(O\).
The reference source map is \(a_0=t_{-nR}D\).
Every affine source map with the given linear deck is
\(a=t_SD\), and its exact norm equation is
\begin{equation}
 a^m=t_{-nQ'},\qquad
 \sum_{j=0}^{m-1}D^jS=-nQ'.                         
\label{iv:f44:eq:AE.1}
\end{equation}
Put \(Z=S+nR\); then \(\sum_{j=0}^{m-1}D^jZ=0\).
The translation comparison in the direction from the
reference source to the given source is
\begin{equation}
 t_T a_0t_T^{-1}=t_{T-DT-nR}D.                    
\label{iv:f44:eq:AE.2}
\end{equation}
Thus its defining equation is \((1-D)T=Z\).
The inverse comparison is \(t_{-T}\); substitution
gives \(t_{-T}a t_T=a_0\).

\paragraph{Solving the cyclic equation on each root.}
\phantomsection\label{iv:f44:part:section-solution}
For a reduced fibre let \(\Phi\) be its component
group, of order \(1,2,3\).  Multiplication by \(m\)
on \(\Phi\) has inverse multiplication by its
inverse residue.  For a central point \(y\), first
choose \(x_0\) in the component \(m^{-1}[y]\), then
take \(u=(y-mx_0)/m\) in the additive identity group.
The point \(x=x_0+u\) satisfies \(mx=y\).
A kernel point first has trivial component and then
is zero in that additive group.  This proves uniqueness.
Each central inverse extends uniquely to the analytic
section germ by the inverse function theorem, since
the fibrewise derivative of \([m]\) is \(m\ne0\).
The complete solution is
\begin{equation}
 T=-[m]^{-1}\left(\sum_{j=0}^{m-1}jD^jZ\right).
\label{iv:f44:eq:AE.3}
\end{equation}
Indeed direct cyclic subtraction gives
\[
 (1-D)\sum_{j=0}^{m-1}jD^jZ
   =\sum_{j=0}^{m-1}D^jZ-mZ=-mZ.
\]
Uniqueness of the division makes it commute with \(D\),
so \eqref{iv:f44:eq:AE.3} solves \eqref{iv:f44:eq:AE.2}.
At \(m=1\) the norm gives \(Z=0\), and \(T=0\)
is the same solution.

For a good root write its central elliptic curve as
\(\mathbb C/\Lambda\), with \(D_0(w)=\epsilon w\),
where \(\epsilon\) has order three, four or six.
Choose a lift \(z_0\in\mathbb C\) of \(Z_0\).
Then
\[
 T_0=\left[\frac{z_0}{1-\epsilon}\right],\qquad
 (1-D_0)T_0=Z_0.
\]
Changing the chosen lift changes this preimage by the
explicit kernel \((1-\epsilon)^{-1}\Lambda/\Lambda\);
the selected choice is retained.
Lift \(T_0\) to an analytic section \(\widetilde T\)
through the smooth elliptic family and set
\[
 Z_1=Z-(1-D)\widetilde T.
\]
It has zero central value and zero cyclic norm.
The central-value-zero section germs have the unique
\(m\)-division branch at \(O\).  Apply
\eqref{iv:f44:eq:AE.3} to \(Z_1\) in that group,
obtaining \(T_1\).  Then \(T=\widetilde T+T_1\)
satisfies \((1-D)T=Z\).

On the smooth source group, the translations are the
actual mutually inverse maps \(t_T,t_{-T}\).
Their minimal regular extensions are obtained by the
resolved graph comparison used in \cref{night:P3F.37}
and the retained source construction of
\cref{iv:correction:P3K.22}.  Resolve the graph of
the generic translation and its inverse; after the
common exceptional curves are contracted, an exceptional
curve of either projection would give a vertical
\((-1)\)-curve on a relatively minimal source.
Thus both projections are isomorphisms.
Their composites agree with the identity on the dense
smooth fibres and hence on the full regular source.

The good-root cyclic sum is zero on the central
elliptic curve: its connected image lies in the finite
kernel of \(1-D_0\).  Consequently
\eqref{iv:f44:eq:AE.1} requires \(nQ'_0=0\).
The nonzero order-two or order-three points on the
primitive \(III/IV\) cap branches have \(p\mid m\)
and \(\gcd(m,n)=1\), which exclude that equation.
The \(II\) marked section has \(Q'_0=O\), by
\hyperref[iv:f43:part:roots]{the marked-source paragraph} of \cref{night:P3F.43}.
These are the original marked branch restrictions.
The conjugation above applies to every integer \(n\)
with the prescribed norm on the constructed root.

\paragraph{The extending line arrow and its inverse.}
\phantomsection\label{iv:f44:part:line-lift}
The constructed \(N\) has degree zero on every
reduced component, or on the good central elliptic
fibre.  Form \(L=t_T^*N\otimes N^{-1}\).
On a generic fibre, write the degree-zero line as
\[
 (w+\lambda,v)\sim(w,\chi(\lambda)v),\qquad
 \lambda\in\Lambda.
\]
The full translation lift \((w,v)\mapsto(w+t,cv)\)
respects these factors for every nonzero constant
\(c\), with inverse \((w,v)\mapsto(w-t,c^{-1}v)\).
It gives the triviality of \(L\) on that fibre.

Proper direct-image coherence makes \(\pi_*L\)
coherent of generic rank one.  Multiplication by a
nonzero base function is injective on \(L\), and
hence on \(\pi_*L\).  This sheaf is therefore
torsion-free and free of rank one after shrinking
the disc.  Evaluation of a nonzero generator gives
a section \(\sigma\) of \(L\) whose divisor is
vertical.  Translation permutes the central components,
so \(L\) has zero degree on each one.
Their intersection matrices are respectively
\[
 (0),\qquad
 \begin{pmatrix}-2&2\\2&-2\end{pmatrix},\qquad
 \begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix},
 \qquad(0)
\]
for \(II,III,IV\) and good reduction.
For the connected reduced fibre, their kernel is
computed by
\[
 x^t Bx=-\sum_{i<j}(C_iC_j)(x_i-x_j)^2.
\]
It is the primitive whole-fibre vector; the two
one-component cases have that same one-dimensional
kernel.  Thus \(\operatorname{div}(\sigma)=kF\),
\(k\in\mathbb Z\), and \(F=\operatorname{div}(z)\).
The section \(z^{-k}\sigma\) is holomorphic and
nowhere zero on the regular surface.  It gives the
line arrow \(U=\widetilde t_T\) over \(t_T\).

In specified local line frames, write its entire
coefficient as \(f(p)\), retaining all units in
\(z^{-k}\sigma\).  The actual arrows are
\[
 U(p,v)=(t_Tp,f(p)v),\qquad
 U^{-1}(p,v)=(t_{-T}p,f(t_{-T}p)^{-1}v).
\]
These formulas include the recovered source point.
On the annulus the base-monomial part contributes
\((\zeta_mz)^kz^{-k}=\zeta_m^k\) to the
conjugation \(U^{-1}AU\); the coefficient of
\(\sigma\) and its full reciprocal remain in that
map as well.

On each smooth compact fibre, any two lifts of the
same translation differ by a constant, because their
ratio is a holomorphic unit on that connected fibre.
The constant-automorphy lifts of \(t_T\) and
\(t_{-Q'}\) commute: both compositions are
\((w,v)\mapsto(w+t-Q',cc_0v)\).
Thus the restrictions of \(U\) and the actual
\(B_0\) commute.  Their extending holomorphic
commutator is one on the dense smooth-fibre locus
and hence everywhere.  In particular
\(U^{-1}B_0U=B_0\), with its full line coefficient.

\paragraph{The residual scalar and complete comparison.}
\phantomsection\label{iv:f44:part:scalar-gauge}
Put \(\widehat A=U^{-1}AU\).  It has the same
source map as \(A_0\).  Define the ratio at the
output base coordinate by
\(\widehat A A_0^{-1}=M_c\), where \(M_c\)
multiplies the line by \(c(z)\).
Compact connected fibres make this a nowhere-zero
holomorphic base unit.  The exact norm gives
\begin{equation}
 \prod_{j=0}^{m-1}c(\zeta_m^jz)=1.                
\label{iv:f44:eq:AE.4}
\end{equation}
At the centre \(c(0)=\zeta_m^d\), with the residue
\(d\bmod m\) retained.  Choose the normalized
logarithm \(h(z)=\log(c(z)/\zeta_m^d)\), \(h(0)=0\).
The exponential of its cyclic sum is one; that sum
is a holomorphic integral multiple of \(2\pi i\)
and is zero at the centre.  Hence its cyclic sum
is exactly zero.

For the output-base action \((Db)(z)=b(\zeta_m^{-1}z)\),
put
\[
 b(z)=-\frac1m\sum_{j=0}^{m-1}jD^jh(z).
\]
The same cyclic identity gives \((1-D)b=h\).
The full line identity is
\[
 \widehat A=M_{e^b}(\zeta_m^dA_0)M_{e^{-b}},
\]
whose output-base multiplier is exactly
\(\zeta_m^d\exp(b(z)-b(\zeta_m^{-1}z))=c(z)\).
In the input-base convention it is
\(c_{\rm in}(z)=c(\zeta_mz)\), with inverse
substitution \(c(z)=c_{\rm in}(\zeta_m^{-1}z)\).
All unit evaluations therefore agree with the same
actual arrow.

Define the complete comparison and inverse by
\[
 K=M_{e^{-b}}U^{-1},\qquad K^{-1}=UM_{e^b}.
\]
The displayed identities give
\(KAK^{-1}=\zeta_m^dA_0\).
The base-unit gauges commute with \(B_0\), which
fixes the base, and \(U\) already commutes with it.
Thus \(KB_0K^{-1}=B_0\).
For the selected source comparison, an extending
base-unit gauge has central ratio one; it leaves
this \(d\) unchanged.  The chosen central preimage,
its analytic lift and the resulting full \(U\)
remain part of the comparison.

\paragraph{The transported annulus and collar maps.}
\phantomsection\label{iv:f44:part:boundary-transport}
For an ordinary-to-root annular arrow \(F_{\rm out}\),
the transported arrow and inverse are
\[
 F_{{\rm out},{\rm new}}=K F_{\rm out},\qquad
 F_{{\rm out},{\rm new}}^{-1}=F_{\rm out}^{-1}K^{-1}.
\]
An arrow in the opposite direction is composed
with \(K^{-1}\) on the corresponding side.
These compositions retain its source translation,
finite character, full coefficient and integral
base monomial.

The one-cap free middle maps have the form
\[
 M=\begin{pmatrix}0&\varepsilon_1\\\varepsilon_2&\kappa\end{pmatrix},
 \qquad
 M^{-1}=\begin{pmatrix}
 -\kappa\varepsilon_1\varepsilon_2&\varepsilon_2\\
 \varepsilon_1&0
 \end{pmatrix},\qquad \varepsilon_1,\varepsilon_2\in\{\pm1\}.
\]
Both products are the identity for every integer
\(\kappa\).  The free block in \cref{night:P3F.41} has
\((\varepsilon_1,\varepsilon_2)=(-1,-1)\),
and the blocks in \cref{night:P3F.42,night:P3F.43}
have \((1,-1)\);
in each case the present \(\kappa\) is the negative
of that proof's cap-column coefficient.
The complete good-root finite-coordinate inverses
are those following \eqref{iv:f41:eq:3} and in
\hyperref[iv:f42:part:cap-maps]{the cap-specialization paragraph} of \cref{night:P3F.42}; their identity
coordinates and full mixed columns are retained.
Consequently the transported integer collar remains
within the exact one-cap topology maps.

Global parameter-return comparisons keep the full
closing arrows in the cited root constructions.
For the reduced \(III\) endpoint families this is
the construction retained by \cref{iv:correction:P3K.24}.
The cyclic, central-lattice and line-arrow checks
listed in \cref{iv:programs} supplement the complete
analytic maps proved here.
\end{proof}

\begin{theorem}[Simultaneous caps on primitive-translation sources]\hypertarget{tag-02SN}{}\label{night:P3F.45}
\StatementRecord{night:P3F.45}{proved}{02SN}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.19}, \SeriesRef{iv:correction:P3K.22}}
Use any of the ten actual primitive-translation sources of \cref{night:P3K.22},
with its marked line, translation $G$, and selected simple whole
$I_1$ zero. Install finitely many actual root-line caps away from
that zero. Retain all elliptic, line and annular coefficients.
After the exact finite-kernel comparison of \cref{night:P3K.19}, write their
effective norm pairs as $(m_i,n_i)$, with $m_i>0$ and
$\gcd(m_i,n_i)=1$.
At a multiplicative site require the actual component-transitive
root; at an additive site use the complete local domains of
\cref{night:P3F.42,night:P3F.43}. Thus the additive possibilities for these primitive
sources are reduced III of order $4l+1$, reduced IV of order
$3l+1$, and type II with reduced order $6l+1$ or good order
$6l$, the latter with $l\geq1$. Every source has at most one
such additive site.

For the vertical cusp fan, let $Y$ be the circle orbit.
Its complete degree-two gluing map has cokernel
\begin{equation}
 \operatorname{coker}D_2
   =\bigoplus_{i\text{ smooth or multiplicative}}
                         (\mathbb Z/m_i)^2.             \label{iv:f45:eq:1}
\end{equation}
Its kernel is zero. This cokernel injects into $H_2(Y;\mathbb Z)$.
Consequently every smooth or multiplicative effective order of a
sphere member is one. Among the actual constructions in this
statement the sphere criterion is exactly this order restriction
together with
\begin{equation}
 \begin{cases}
 n_*+m_*\displaystyle\sum_{i\ne *}n_i=\pm1,
                         &\text{one additive site }*,\\[2mm]
 \displaystyle\sum_i n_i=\pm1,
                         &\text{no additive site}.
 \end{cases}                                           \label{iv:f45:eq:2}
\end{equation}
In the sector where every smooth or multiplicative order is one,
put $D=n_*+m_*\sum_{i\ne *}n_i$ in the additive case and
$D=\sum_i n_i$ otherwise. The full fundamental group is
$\mathbb Z/|D|$, with $\mathbb Z$ at $D=0$.
The sphere criterion holds for every permitted one-vertex cusp fan.
All order-one source, line and annular clutch maps remain part of
the constructed family.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \par\medskip\noindent\textbf{The ordinary comparison and integral exterior bases.}\enspace
The relative cusp product of \cref{night:P3F.9} identifies the orbit before
these replacements with the actual mapping torus
$W_0=T_{t_{-G}}S$, with $(p,1)\sim(p-G,0)$ and the physical
outward gamma marking. The integral calculation in \cref{night:P3K.22} gives
$H_2(W_0)=\mathbb Z[O]$ and $H_3(W_0)=\mathbb ZF$.
With no replaced tube the orbit is $W_0$, whose fundamental group is $\mathbb Z$; the empty sum in \eqref{iv:f45:eq:2} is zero and gives no sphere member.  We may therefore let $q\geq1$ be the number of replaced tubes, $W$ their exterior,
$U_i$ the ordinary tubes, and $E_i=\partial U_i$.
All their central source components have multiplicity one, and
$G$ acts transitively on them. The ordinary tube's degree-three
component trace maps to the primitive class $F$ of $W_0$.
At a smooth fibre this trace is the ordinary three-torus.
The sum of these maps is therefore onto $H_3(W_0)$.
The actual section $O$ has boundary $\sum_i\alpha_i$ in
$\bigoplus H_1(E_i)$, where each $\alpha_i$ is its primitive
positive base meridian. This is a nonzero primitive vector.
The full ordinary Mayer--Vietoris sequence now gives the integral
isomorphism
\begin{equation}
 \bigoplus_iH_2(E_i)
       \ \xrightarrow{\ (i_2,-j_2^{\rm ord})\ }\
 H_2(W)\oplus\bigoplus_iH_2(U_i).                    \label{iv:f45:eq:3}
\end{equation}
Write this isomorphism as $\Phi_{\rm ord}=(i_2,-j_2^{\rm ord})$.
Its restriction gives the isomorphism and inverse
\[
 \bigoplus_i\ker j_{2,i}^{\rm ord}\longrightarrow H_2(W),
 \quad k\longmapsto i_2k,\qquad
 w\longmapsto\Phi_{\rm ord}^{-1}(w,0).
\]
Under $\Phi_{\rm ord}$ its cap coordinate is zero, exactly the
condition that its boundary representative lies in the displayed kernel. Thus
$H_2(W)$ is free and the ordinary cap kernels give its integral basis.

\item The other exterior groups have the following source-pair description. Let $L_i$ be the columns
of the source component classes of the $i$th fibre, and let $B$
be the integral source Gram matrix already computed in \cref{night:P3K.22}.
Writing $L=(L_1,\ldots,L_q)$, the relative source complex has
\begin{equation}
 C_4=\mathbb Z,\quad C_3=\mathbb Z^q,\quad
 C_2=\operatorname{NS}(S),\quad C_1=\mathbb Z^{\sum r_i},
 \quad C_0=\mathbb Z,
 \qquad d_4=\mathbf1,\quad d_2=L^tB.                 \label{iv:f45:eq:4}
\end{equation}
The other differentials are zero. The boundary inclusions are
$L_i$ in degree two, their component-coordinate embeddings in
degree one, and the $i$th coordinate in degree three. These are
the actual pair maps: the source and the tube retractions have
free even homology. For their split even complexes $C,D$, every
degree-one chain-homotopy group $\operatorname{Hom}(C_j,D_{j+1})$
is zero: one of its two chain groups has odd degree. Thus the
specified even maps determine their chain-homotopy classes. This argument includes the tangencies
of III and IV. The primitive trivial lattice of the verified
torsion-free Mordell--Weil source makes the cokernel of $d_2$
free of rank $q-1$. Its generators are the base meridians with
their single sum relation. Translation acts identically on them
and on $H_3$ of the source exterior. The mapping-torus cone of
\eqref{iv:f45:eq:4} consequently gives
\begin{equation}
 H_1(W)=\mathbb Z^q,\qquad H_4(W)=\mathbb Z^{q-1},
 \qquad H_3(W)\text{ is free}.                       \label{iv:f45:eq:5}
\end{equation}
The stated primitivity can also be read directly from the
integral bases in \cref{night:P3K.22}: adjoining $O$ and $G$ to the fibre and
the nonidentity components gives the full source lattice, with
the actual Mordell--Weil quotient $\mathbb Z$.

\par\medskip\noindent\textbf{Inversion and the degree-two columns.}\enspace
On $W_0$ the map $I[p,t]=[-p,-t]$ is an involution. At the seam,
\[
 I[p,1]=[-p,-1]=[-p+G,0]=I[p-G,0],\qquad I^2=1.
\]
It preserves
the base and every chosen tube, reverses the five-dimensional
orientation, and preserves the normal base-disc orientation.
On a smooth tube choose the actual Lie lift $G(q)$ and the map
\[
 (a,b,t)\longmapsto[a+b\tau(q)+tG(q),t].
\]
On a chosen elliptic logarithm $w$ its inverse coordinates are
\[
 b=\frac{\operatorname{Im}(w-tG(q))}{\operatorname{Im}\tau(q)},
 \qquad
 a=\operatorname{Re}(w-tG(q))-b\operatorname{Re}\tau(q),
\]
with $a,b$ read modulo $\mathbb Z$ and $t$ through the stated seam.
Here $\operatorname{Im}\tau(q)>0$. In these coordinates $I$ is
exactly $(-a,-b,-t)$ and fixes the base meridian $\alpha$. Thus $ab,a\gamma,b\gamma$ are even,
whereas $a\alpha,b\alpha,\alpha\gamma$ are odd.
The same formula on a Tate sector descends through
$a\mapsto a+Nb+c_Gt$. In the exact basis $(z,R,B,L)$ of
\cref{night:P3F.40}, $z,B$ are even and $R,L$ are odd. The ordinary cap kernel
is precisely $\mathbb ZR\oplus\mathbb ZL$.

\item At a reduced additive ordinary site, $H_2(E_i)$ is free of
rank two. Write $F=r z$, with $r=1,2,3$ for II, III, IV.
The primitive class $z$ maps to the primitive component-orbit
class $C$ in the ordinary cap. The boundary is a three-torus
mapping torus and is parallelizable: a path from its oriented
linear monodromy to the identity trivializes its vertical
tangent bundle. Its rank-two unimodular intersection form is
therefore even. Choose $w$ with $z\cdot w=1$, and write
$j_2^{\rm ord}(w)=\kappa C$. Since $j_2^{\rm ord}(z)=C$,
the kernel is generated by $s=w-\kappa z$. Its isotropy gives
$0=s^2=w^2-2\kappa$, so $\kappa=w^2/2$ is integral.
The basis map $(z,w)\mapsto(z,s=w-\kappa z)$ has inverse
$(z,s)\mapsto(z,w=s+\kappa z)$. Inversion fixes $F=rz$;
freeness therefore gives $Iz=z$. It preserves the kernel and
reverses the intersection form, so $Iz\cdot Is=-z\cdot s=-1$
gives $Is=-s$ in that primitive kernel.

\item Every ordinary kernel vector in \eqref{iv:f45:eq:3} is thus odd. Hence
$I=-1$ on the entire free group $H_2(W)$. Every even boundary
core column has zero exterior image, because twice that image
is zero. This proves their simultaneous integral vanishing.
The map $I$ is used on the original exterior throughout.

\par\medskip\noindent\textbf{Local replacement maps.}\enspace
At a smooth site retain
\[
 \mu=m\alpha+n\gamma+\lambda_a a+\lambda_b b,
 \qquad mu+nv=1.
\]
In cap basis $(a,b,h)$ the actual first-homology quotient is
\begin{equation}
 Q=\begin{pmatrix}
 1&0&-u\lambda_a&-v\lambda_a\\
 0&1&-u\lambda_b&-v\lambda_b\\
 0&0&-n&m
 \end{pmatrix}                                      \label{iv:f45:eq:6}
\end{equation}
on $(a,b,\alpha,\gamma)$. A section of this quotient and the
complete kernel identity are
\[
 S(A,B,H)=(A,B,-vH,uH),\qquad QS=I,
 \qquad x-SQx=(u x_\alpha+v x_\gamma)\mu.
\]
Thus the maps $[x]\mapsto Qx$ and $y\mapsto[Sy]$ are inverse
between $\mathbb Z^4/\mathbb Z\mu$ and $\mathbb Z^3$.
The higher maps are its exterior powers,
because the actual smooth root and extending translation give
the marked product $T^3\times D^2$ as in \cref{night:P3K.22}.
In degree-two order
$(ab,a\gamma,b\gamma,a\alpha,b\alpha,\alpha\gamma)$,
the complete local block is
\begin{equation}
 D_2^{\rm sm}=
 \begin{pmatrix}
 0&0&0&1&0&0\\0&0&0&0&1&0\\0&0&0&0&0&1\\
 -1&v\lambda_b&-v\lambda_a&u\lambda_b&-u\lambda_a&0\\
 0&-m&0&n&0&\lambda_a\\
 0&0&-m&0&n&\lambda_b
 \end{pmatrix}.                                    \label{iv:f45:eq:7}
\end{equation}
For target coordinates $(r_1,r_2,r_3,k_0,k_1,k_2)$, its cokernel map is
\[
 \phi_{\rm sm}(r,k)=
 (k_1-nr_1-\lambda_a r_3,\ k_2-nr_2-\lambda_b r_3)\pmod m.
\]
The inverse sends a residue pair $(\bar c,\bar d)$ to the class
of $(0,0,0,0,c,d)$. A vector in the displayed kernel has the
following integral preimage in the stated source order:
\[
\begin{aligned}
 c_4&=r_1,&c_5&=r_2,&c_6&=r_3,\\
 c_2&=(nr_1+\lambda_a r_3-k_1)/m,
 &c_3&=(nr_2+\lambda_b r_3-k_2)/m,\\
 c_1&=v\lambda_b c_2-v\lambda_a c_3
             +u\lambda_b r_1-u\lambda_a r_2-k_0.
\end{aligned}
\]
The two quotients are integral exactly on this kernel.
Changing $c$ or $d$ by $m$ adds the integral combination of
gluing columns given by this preimage, so both cokernel
compositions are the identity. The same equations
with zero target force every $c_i=0$, proving injectivity.
In degree-three order
$(N=ab\alpha,F\gamma=ab\gamma,a\alpha\gamma,b\alpha\gamma)$,
the cap row is
\begin{equation}
                    (-n,m,-\lambda_b,\lambda_a).     \label{iv:f45:eq:8}
\end{equation}

\item At a multiplicative site use exactly the marked data of \cref{night:P3F.40},
including $c=-c_G$, $A=Nj-cn$, and $\gcd(m,A)=1$.
Choose $p,r$ with $mp+nr=-j$. In degree one, on
$(\alpha,b,\gamma)$, the actual cap map is
\[
       \begin{pmatrix}p&1&r\\-n&0&m\end{pmatrix}.
\]
Choose $u,v$ with $mu+nv=1$. Its section is
\[
 (\eta,H)\longmapsto(-vH,\ \eta+(vp-ur)H,\ uH).
\]
The quotient sends this vector to $(\eta,H)$, and the difference
between an input and the section of its image is
$(u\alpha+v\gamma)(m,j,n)$. This proves the quotient and
its inverse with the full graph coefficient $j$.
The complete degree-two block on $(z,R,B,L)$ is
\begin{equation}
 D_2^{\rm mult}=
 \begin{pmatrix}
 0&1&0&0\\0&0&0&1\\-m&A&0&0\\0&0&-m&-A
 \end{pmatrix}.                                    \label{iv:f45:eq:9}
\end{equation}
This retains the actual integral cap basis change proved by
boundary isotropy in \cref{night:P3F.40}. In target order $(R,L,C,T)$,
the cokernel map and inverse representatives are
\[
 (r_1,r_2,k_1,k_2)\longmapsto
 (k_1-Ar_1,k_2+Ar_2)\pmod m,
 \qquad(\bar c,\bar d)\longmapsto[(0,0,c,d)].
\]
The kernel preimage in order $(z,R,B,L)$ is
\[
 ((Ar_1-k_1)/m,\ r_1,\ (-Ar_2-k_2)/m,\ r_2).
\]
These equations prove both cokernel compositions and injectivity,
with the same full coefficient $A$.
For degree three use $(N=ab\alpha,F\gamma=ab\gamma,
V=a\gamma\alpha)$. The intersection pairing with
$(\alpha,b,\gamma)$ is
\[
 \begin{pmatrix}0&-1&0\\0&0&-1\\1&0&0\end{pmatrix}.
\]
The primitive meridian bounds in the cap. Poincare--Lefschetz
duality identifies the cap degree-three row with its negative
dual, with the sign fixed by the actual fibre trace
$F\gamma\mapsto m$. Thus this row is exactly
\begin{equation}
                             (-n,m,j).                \label{iv:f45:eq:10}
\end{equation}
Primitivity follows also from the cap's component-trace
generator; there is no further index in this duality map.

\item For the actual additive roots of \cref{night:P3F.42,night:P3F.43}, the cap has
$H_1=H_2=H_3=\mathbb Z$. Reduced III/IV specialize the fibre
to $rC$ and have boundary $F=r z$, hence $z\mapsto C$.
Reduced II has the same assertion with $r=1$.
For good II the actual smooth-root transport has degree one,
and its order-six deck map, denoted here by $D_6$, satisfies
$D_6^2-D_6+I=0$. Thus $(D_6-I)^{-1}=-D_6$ is integral,
and again $z\mapsto C$. With its remaining actual collar coefficient
$\kappa$, the block on $(z,s)$ is
\begin{equation}
 D_2^{\rm add}=\begin{pmatrix}0&1\\-1&-\kappa\end{pmatrix},
 \qquad j_1=j_3=(-n,m)                             \label{iv:f45:eq:11}
\end{equation}
in the corresponding $(\alpha,\gamma)$ and $(N,F\gamma)$
bases. The inverse of $D_2^{\rm add}$ is
\[
 (x,y)\longmapsto(-\kappa x-y,x).
\]
Both products are the identity for every integral $\kappa$.
The specialization maps are the resolved root and line maps of
\cref{night:P3F.42,night:P3F.43}, retaining the indicated marked fibre classes.
The simultaneous integral exterior basis makes \eqref{iv:f45:eq:7},
\eqref{iv:f45:eq:9}, and \eqref{iv:f45:eq:11} independent diagonal blocks of $D_2$.
They are injective and prove \eqref{iv:f45:eq:1}.

\par\medskip\noindent\textbf{Every remaining gluing degree.}\enspace
Put $c_i=3,2,1$ at smooth, multiplicative, additive sites.
In $H_1(W)$ use the $q-1$ independent base meridians and the
common gamma generator. Elliptic boundary loops map to zero;
$\alpha_q=-\sum_{i<q}\alpha_i$, and all $\gamma_i$ have the
same image. These statements follow from \eqref{iv:f45:eq:4} and from the
actual source-slice paths, so they retain the original markings.
Together with \eqref{iv:f45:eq:6}, \eqref{iv:f45:eq:10}'s degree-one precursor, and
\eqref{iv:f45:eq:11}, they specify every entry of $D_1$.

\item The following integral description likewise specifies $D_3$.
For an ordinary cap its kernel in degree three is generated by
$N_i$ and $c_i-1$ local elliptic-rim classes. All these classes
are inversion-even, by the coordinates just used. The source
fundamental class of $W_0$ has boundary $\sum_iN_i$.
The ordinary degree-three exact sequence, whose cap traces
surject onto the primitive $F$, shows that the images of these
kernel classes have this one primitive relation and no other
relation. Adjoin one image of $F\gamma$ to obtain an integral
basis of $H_3(W)$. Every other $F\gamma$ image equals it:
their differences lie in the even kernel and are also odd.
The freeness in \eqref{iv:f45:eq:5} makes those differences zero.
Consequently the exterior columns are $N_q=-\sum_{i<q}N_i$,
one common $F\gamma$, and the independent local rim columns.
The complete cap rows are \eqref{iv:f45:eq:8}, \eqref{iv:f45:eq:10}, and \eqref{iv:f45:eq:11}.

\item The local unit blocks can be removed by the following exact
changes. At a smooth site in $D_1$, replace the domain columns by
\[
 \alpha' =\alpha+u\lambda_a a+u\lambda_b b,
 \qquad\gamma'=\gamma+v\lambda_a a+v\lambda_b b.
\]
Their inverses subtract the same elliptic columns. The first two
cap rows become $-I_2$ on $(a,b)$ and vanish on
$(\alpha',\gamma')$; the remaining cap row is $(n,-m)$.
At a multiplicative site use
$\alpha'=\alpha-pb$, $\gamma'=\gamma-rb$, with inverse
$\alpha=\alpha'+pb$, $\gamma=\gamma'+rb$. The graph row
is $-1$ on $b$, and the remaining row is again $(n,-m)$.
All these elliptic columns have zero exterior image.

In $D_3$ the smooth cap row is
$(n,-m,\lambda_b,-\lambda_a)$. Subtract $\lambda_b$ times
its $a\alpha\gamma$ exterior rim row and add $\lambda_a$
times its $b\alpha\gamma$ rim row. At a multiplicative site,
add $j$ times its $V$ exterior rim row to the cap row
$(n,-m,-j)$. The inverse target operations use the opposite
coefficients. The exterior rim rows are the corresponding unit
rows in the integral basis proved above. Reversing the signs of
the $D_1$ elliptic target rows, an operation inverse to itself,
therefore gives identity blocks and the same $2q$ by $2q$
matrix $S_q$ in both degrees. Its columns are
$(\alpha_1,\gamma_1,\ldots,\alpha_q,\gamma_q)$, or
$(N_1,F\gamma_1,\ldots,N_q,F\gamma_q)$, respectively.
Its first $q-1$ rows have $1$ in column $\alpha_i$ and $-1$
in column $\alpha_q$. Its next row has $1$ in every gamma
column. Its last $q$ rows have $(n_i,-m_i)$ in the $i$th
pair and zero elsewhere. For example,
\begin{equation}
 S_2=\begin{pmatrix}
 1&0&-1&0\\0&1&0&1\\n_1&-m_1&0&0\\0&0&n_2&-m_2
 \end{pmatrix}.                                    \label{iv:f45:eq:12}
\end{equation}
Expanding after eliminating the $q-1$ meridian rows gives
\begin{equation}
 \det S_q=(-1)^{q(q+1)/2}
       \sum_i n_i\prod_{j\ne i}m_j.                 \label{iv:f45:eq:13}
\end{equation}
Equivalently, over the rational function field eliminate each
cap row to set $\gamma_i=(n_i/m_i)\alpha_i$; the remaining
meridian relation has coefficient $\sum_i n_i/m_i$.
Multiplication by $\prod_i m_i$ and the displayed column
permutation gives \eqref{iv:f45:eq:13} as a polynomial identity over
$\mathbb Z$, with no restriction on the signed $n_i$.
Finally
\begin{equation}
 D_4=(I_{q-1}\mid-\mathbf1),\qquad
 D_0=\begin{pmatrix}\mathbf1^t\\-I_q\end{pmatrix}. \label{iv:f45:eq:14}
\end{equation}
Thus every nonzero degree of the full Mayer--Vietoris map is
specified as an integer matrix, including every local collar.
The exterior-power and duality maps above determine every local
entry. The reversible integral operations and the polynomial
determinant identity apply to all the stated orders and signed
slopes.

\item When $D=\sum_i n_i\prod_{j\ne i}m_j\ne0$, the complete
sequence in particular gives
\begin{equation}
 \begin{gathered}
 H_0(Y)=H_5(Y)=\mathbb Z,\qquad H_4(Y)=0,\\
 H_1(Y)=H_3(Y)=\operatorname{coker}S_q,\qquad
 H_2(Y)=\bigoplus_{i\text{ smooth or multiplicative}}
                                  (\mathbb Z/m_i)^2.
 \end{gathered}                                    \label{iv:f45:eq:15}
\end{equation}
For a sphere all the latter orders are therefore one. Eliminating
their cap generators in $S_q$ leaves $D=n_*+m_*\sum_{i\ne *}n_i$,
or $D=\sum_i n_i$ with no additive site. Number the additive
site $q$; in the absence of an additive site choose any site as
$q$, so $m_q=1$. Write $M=m_q$, $N=n_q$ and
$s_0=\sum_{i<q}n_i$, giving $D=N+Ms_0$.
For a target vector $(x_1,\ldots,x_{q-1},y,z_1,\ldots,z_q)$,
define
\[
 L=My-M\sum_{i<q}n_ix_i+M\sum_{i<q}z_i+z_q.
\]
For an input $(a_i,b_i)$ to $S_q$ the output is
$x_i=a_i-a_q$, $y=\sum_i b_i$ and $z_i=n_i a_i-m_i b_i$;
substitution gives $L=Da_q$. Thus the cokernel map is
$[x,y,z]\mapsto[L]$ in $\mathbb Z/|D|$, and its inverse
sends $[c]$ to the class whose only nonzero coordinate is $z_q=c$.
The image of the input
$a_i=1$, $b_i=n_i$ for $i<q$, $b_q=-s_0$ is exactly
$D$ times that last target vector, so the inverse respects its relation.

For a target with $L=Da$, its preimage is
\[
 a_q=a,\quad a_i=a+x_i,\qquad
 b_i=n_i(a+x_i)-z_i\ (i<q),\quad b_q=(Na-z_q)/M.
\]
The last quotient is integral because $D\equiv N\pmod M$
and $L\equiv z_q\pmod M$. The equation for $y$ follows
from $L=Da$. For $D\ne0$, take $a=L/D$ on the kernel of
the cokernel map. For $D=0$, its kernel has $L=0$; choose
$uM+vN=1$ and take $a=vz_q$ in the same preimage formula.
These maps prove that the Smith factors are units followed by
$|D|$ at $D\ne0$ and by zero at $D=0$.

\par\medskip\noindent\textbf{The full fundamental group and the sphere implication.}\enspace
On the complement of the source critical values the section
gives the actual group extension by the elliptic lattice.
Its normal elliptic subgroup is abelian. Every multiplicative
replacement kills its original primitive vanishing circle:
transport to the actual root central polygon collapses precisely
that circle. This statement includes its graph translation.
A reduced additive replacement kills the elliptic subgroup by
its simply connected reduced central fibre. At a good II cap,
the boundary elliptic lattice maps onto the full elliptic
normal subgroup of the cap. The other source fibres already
kill that lattice. Indeed the complement of the sole II fibre
has base a disc; its fundamental group is the quotient of the
elliptic lattice by the retained vanishing cycles. Its integral
first homology is zero from \eqref{iv:f45:eq:4} with $L=F$, so that abelian
group is zero. With no additive replacement, the original
vanishing-cycle relations of the simply connected rational
source are all retained in the unchanged fibres or in the
multiplicative caps. This again kills the entire lattice.
These are relations in the actual group, and every source
translation acts trivially on that elliptic normal subgroup.

\item After eliminating it, van Kampen therefore gives precisely
\begin{equation}
 \left\langle\gamma,\alpha_i,h_i\ \left|\
 \prod_i\alpha_i=1,\quad [\alpha_i,\gamma]=1,\quad
 h_i^{m_i}=\gamma,\quad h_i^{-n_i}=\alpha_i
                         \right.\right\rangle .       \label{iv:f45:eq:16}
\end{equation}
The proved quotient kills the full elliptic normal subgroup;
every elliptic path coefficient has its image under this same
quotient of the marked boundary groups. With every smooth
and multiplicative $m_i=1$, each corresponding $h_i$ equals
$\gamma$. There is at most one other generator $h_*$, and
$\gamma=h_*^{m_*}$. The sole remaining relation is
$h_*^{n_*+m_*\sum_{i\ne *}n_i}=1$. This proves the cyclic
claim and the exact signs in \eqref{iv:f45:eq:2}. Without an additive site
the relation is $\gamma^{\sum_i n_i}=1$.
In the additive case the map to $\mathbb Z/|D|$ sends
$h_*\mapsto1$, $\gamma\mapsto m_*$,
$h_i\mapsto m_*$ for $i\ne *$,
$\alpha_*\mapsto-n_*$ and $\alpha_i\mapsto-m_*n_i$;
its inverse sends $[c]\mapsto h_*^c$.
Without an additive site it sends $\gamma,h_i\mapsto1$
and $\alpha_i\mapsto-n_i$, with inverse $[c]\mapsto\gamma^c$.
These same word maps give the infinite cyclic group at $D=0$.

\item For $D=\pm1$, \eqref{iv:f45:eq:7}--\eqref{iv:f45:eq:14} give the integral homology
of $S^5$ and \eqref{iv:f45:eq:16} gives simple connectivity. The resulting
oriented orbit is the standard $S^5$: the Hurewicz generator
gives a degree-one homology equivalence from $S^5$, Whitehead's
theorem makes it a homotopy equivalence, and $\Theta_5=0$. The actual delta circle
is free in every added cap, and its single fixed sphere at the
selected cusp has the primitive positive Hopf meridian. The
Gysin and fixed-tube maps of \cref{night:P3K.22} then give simple connectivity
and the integral homology of $S^6$ for $X$. The same Hurewicz and Whitehead argument followed by
$\Theta_6=0$ gives its standard oriented diffeomorphism type
\cite[table on p.~504 and first remark on p.~505]{KervaireMilnor1963}.
Conversely the orbit calculation of \cref{night:P3F.7} applied to a sphere
member forces these same orbit groups to vanish, giving
\eqref{iv:f45:eq:1}--\eqref{iv:f45:eq:2}. For each step of the finite flop chain of \cref{night:P3F.35}, the common
blowup has exceptional $\mathbb P^1\times\mathbb P^1$ and
the contractions are its two ruling maps. Their inverses off
the exceptional divisor identify the complements by the identity
outside the cusp and preserve every marked cap. The integral
blowup decompositions with their projection inverses and the
induced van Kampen maps transport the integral homology and
fundamental group of $X$. The same homotopy-sphere argument
therefore transports the topology criterion to every allowed cusp fan. All local finite characters, base powers and
order-one gluing maps remain those of the constructed family.

\end{enumerate}
\end{proof}

\begin{theorem}[Joint $IV^*$ and $III$ cap families]\hypertarget{tag-02SO}{}\label{night:P3F.46}
\StatementRecord{night:P3F.46}{proved}{02SO}{\SeriesRef{night:P3F.35}, \SeriesRef{iv:correction:P3K.22}}
Let $S$ be the minimal regular surface of
\[
 y^2=x^3+tx+t^2,\qquad G=(0,t),\qquad
 M=\mathcal O_S(aG-O),\qquad Q=bG.
\]
Use its $I_1$ fibre at $t_c=-4/27$ as the sole simple whole-fibre
zero. The following four pairs admit the two-cap families
constructed below:
\begin{equation}
\begin{array}{c|c|c}
(a,b)&m_6\text{ at }IV^*&m_2\text{ at }III\\ \hline
(1,6)&3l,\ l\ge1\text{ (good)}&4k,\ k\ge1\text{ (good)}\\
(2,3)&3l,\ l\ge1\text{ (good)}&4k+1,\ k\ge0\text{ (reduced)}\\
(3,2)&3l+2,\ l\ge0\text{ (reduced)}&4k,\ k\ge1\text{ (good)}\\
(6,1)&3l+2,\ l\ge0\text{ (reduced)}&4k+1,\ k\ge0\text{ (reduced)}.
\end{array}                                                     
\label{iv:f46:eq:F46.1}
\end{equation}
For each pair choose signed integers $n_i$ with
$\gcd(m_i,n_i)=1$. The marked meridians are
$m_i\alpha_i+n_i\gamma$, where $\gamma$ is the outward
suspension generator. With $L=\operatorname{lcm}(m_6,m_2)$,
the construction is a proper holomorphic family over a punctured
$r$-disc with scalar $\lambda=r^L$. Its fibres are the standard
oriented $S^6$ exactly when
\begin{equation}
                  D=m_2n_6+m_6n_2\in\{1,-1\}.                 
\label{iv:f46:eq:F46.2}
\end{equation}
This criterion holds for every allowed fan. The conclusions include
the integral topology and the complete parameter-closing maps below.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The source and its signed line map.}
\phantomsection\label{iv:f46:part:source}
The discriminant is $t^3(4+27t)$, so the fibres are $III$ at zero,
$I_1$ at $t_c$, and $IV^*$ at infinity. On $x\ne0$ put
$u=(y-t)/x$ and $v=(y+t)/x$. The inverse formulas are
\[
 x=uv-(v-u)/2,\quad t=x(v-u)/2,\quad y=x(u+v)/2.
\]
Thus $S$ is rational. The marked section meets nonidentity
components in $E_6$ and $A_1$, has $G\cdot O=0$, and has
height $1/6$. The integral source Gram matrix below has determinant
$-1$; the discriminant and height identity give primitive $G$
and no Mordell--Weil torsion.

The source map is $h=t_{-bG}$. Write $T$ for its pushforward on
divisor cycles. The exact section formula below gives
$TM-M=-F$. Its pullback is $T^{-1}$, so $h^*M-M=F$.
Consequently the forward line map $M_p\to M_{h(p)}$ is a section
of $h^*M\otimes M^{-1}=\mathcal O(F)$. Choose its section with
the sole simple zero at $t_c$, denote it by $B_0$, and put
$B_\lambda=\lambda B_0$. This specifies the line direction.

\paragraph{The four root constructions.}
\phantomsection\label{iv:f46:part:roots}
At infinity set $q=1/t$, $x_0=q^2x$, $y_0=q^3y$. Then
\[
 y_0^2=x_0^3+q^3x_0+q^4,\qquad G=(0,q^2).
\]
For $m_6=3l+2$, substitute
$q=z^{m_6}$, $x_0=z^{4l+2}X$, $y_0=z^{6l+3}Y$. We obtain
\begin{equation}
 Y^2=X^3+z^{l+2}X+z^2,\qquad G'=(0,z).                         
\label{iv:f46:eq:F46.3}
\end{equation}
Its $A_2$ resolution has a reduced $IV$ fibre. In
$X=zX_1,Y=zY_1$, the nonidentity labels are $Y_1=1,-1$.
For $k=2l+1$ the actual deck is
\[
 D(X,Y,z)=(\zeta_m^{-2k}X,\zeta_m^{-3k}Y,\zeta_m z).
\]
Its character on $Y_1$ is
$\zeta_m^{-(3k+1)}=\zeta_m^{-2m}=1$, so it fixes all
three labels. For $m_6=3l$, the substitution $k=2l$ instead gives
\begin{equation}
 Y^2=X^3+z^lX+1,\qquad G'=(0,1),                               
\label{iv:f46:eq:F46.4}
\end{equation}
with central deck $(X,Y)\mapsto(\zeta_3^2X,Y)$.
The point $(0,1)$ has exact order three: its horizontal tangent
has triple intersection with $Y^2=X^3+1$.

At the $III$ site take $q=t$. For $m_2=4k+1$, put
$q=z^{m_2}$, $x=z^{2k}X$, $y=z^{3k}Y$. The equation is
\begin{equation}
 Y^2=X^3+zX+z^{2k+2},\qquad G'=(0,z^{k+1}).                    
\label{iv:f46:eq:F46.5}
\end{equation}
The $A_1$ resolution gives the reduced $III$ fibre, whose two
labels are fixed by the deck. For $m_2=4k$ the same substitution
gives
\begin{equation}
 Y^2=X^3+X+z^{2k},\qquad G'=(0,z^k).                           
\label{iv:f46:eq:F46.6}
\end{equation}
Its central deck is $(X,Y)\mapsto(-X,iY)$ and its marked
limit $(0,0)$ is the nonzero fixed two-torsion point.
On the punctured root charts each substitution has inverse
\(X=z^{-2k}x_0\), \(Y=z^{-3k}y_0\), with \(x_0=x,y_0=y\)
at the finite site and the displayed \(q^2,q^3\) factors at infinity.
The root \(z\) is retained and its changes are precisely the displayed
deck action. For the reduced \(III\) equation the two resolution
charts are the \(a(q)=b(q)=1,l=k\) instance of
\hyperref[iv:f42:part:roots]{the marked-source and root-domain paragraph} of \cref{night:P3F.42}:
\[
 X=zu,\ Y=zv:\quad v^2=zu^3+u+z^{2k},\qquad
 z=Xw,\ Y=XV:\quad V^2=X+w+X^{2k}w^{2k+2}.
\]
For the present reduced \(IV\) equation, direct substitution
in the same blowup arrows gives its own full coefficient equations
\[
 X=zu,\ Y=zv:\quad v^2=zu^3+z^{l+1}u+1,\qquad
 z=Xw,\ Y=XV:\quad V^2=X+X^{l+1}w^{l+2}+w^2.
\]
In each case the overlap is
\(u=w^{-1},v=V/w,z=Xw\), with inverse
\(w=u^{-1},V=v/u,X=zu\). These charts and inverse overlaps
resolve the respective central points and retain the displayed
component labels and every coefficient.

\paragraph{The reduced line comparison.}
\phantomsection\label{iv:f46:part:reduced-line}
At a reduced root, \(aG'\) has identity component and
\(N=\mathcal O(aG'-O)\) has degree zero on every component.
The original \(M\) has the same zero multidegrees at that site.
Pull it to the resolved fibre product. Each contracted curve
has line degree zero, so the blowup Picard decomposition descends
the line through that contraction; pulling it back is the inverse
line operation on this zero-degree subgroup.
The difference from \(N\) is a vertical divisor with zero
component intersections. The reduced matrices are
\[
 \begin{pmatrix}-2&2\\2&-2\end{pmatrix},\qquad
 \begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix}.
\]
Their integral kernels are generated by the primitive whole-fibre
vector. In the chosen comparison frames the complete line arrow
\(\Phi\) therefore has coefficient \(u(z)z^k\), where \(u\)
is a nowhere-zero base unit and \(k\in\mathbb Z\).
Its inverse in the corresponding divisor modules has coefficient
\(u(z)^{-1}z^{-k}\). Transport through the deck retains the factor
\[
 \zeta_m^k\frac{u(\zeta_mz)}{u(z)}
 \quad\hbox{and its reciprocal}.
\]
The complete \(B_0\) is carried by the same arrows. This is the
reduced-line map of \hyperref[iv:f42:part:lines]{the root-line comparison paragraph} of \cref{night:P3F.42} with the present
marked \(aG'\), the displayed identical component matrices and
the selected full comparison unit.

\paragraph{The good cubic line correspondence.}
\phantomsection\label{iv:f46:part:good-IV-line}
For a good $IV^*$ root, the minimal cubic deck has tangent
weights $(2,1)$ at its three fixed points. Its quotient lattice
is $\mathbb Z^2+\mathbb Z(2,1)/3$, and the minimal quotient
rays are $((3-j)/3,j/3)$. For a root-cone matrix \(B_s\)
and its containing quotient-cone matrix \(B_t\), the character
map has integer exponent matrix \(B_t^{-1}B_s\).
On the dense torus it is
\[
 (w,z)\longmapsto(U,V,W)=(w^3,z^3,wz),\qquad UV=W^3.
\]
On the selected root sheet, adjoining \(z\) gives \(w=W/z\)
on \(z\ne0\); adjoining \(w\) gives \(z=W/w\) on \(w\ne0\).
The deck accounts for all root choices. These are exactly the
\(r=3\) character maps of \cref{night:P3F.41}, with the same
root lattice, quotient lattice and coordinates.
A common smooth root refinement has rays
\[
                  (1,0),(2,1),(1,1),(1,2),(0,1).
\]
Let $\beta$ be this root blowup and $\pi$ its toric map to the
minimal quotient resolution. The section $w=0$ has Cartier
support $h(v)=\max(v_w-2v_z,0)$ there. Pulling back this
function gives the exact section-divisor difference
\[
 \beta^*(\text{root section})-\pi^*(\text{resolved section})
       =\sum_v\min(v_w,2v_z)E_v,
\]
with coefficients $(2,1,1)$. Subtract the $O$ contribution from
the $aG'$ contribution to obtain
\begin{equation}
                    \beta^*N=\pi^*M+D_{aG}-D_O.                
\label{iv:f46:eq:F46.7}
\end{equation}
On every common smooth chart, the difference of the two Cartier
characters is the character of \(D_{aG}-D_O\). Multiplication
by that character gives the line-module arrow; its reciprocal
in the corresponding divisor frame gives the inverse, including
the exceptional zero and pole loci. This is the full
\(r=3\) instance of \eqref{iv:f41:eq:1}--\eqref{iv:f41:eq:2}.
The invariant Weierstrass substitution is the source map, and
its crepant quotient resolution is the original $IV^*$ model.
Since $Q'_0=O$ for $b=3,6$, its translation is locally
$w\mapsto w\,u+z^2h(z^3)$. It preserves
$(w,z),(w,z^2),(z,w),(z,w^2)$, hence the common normalized
blowup and every correction in \eqref{iv:f46:eq:F46.7}. The inverse source
translation by \(Q'\) preserves the same ideals, so the lifted
source maps are mutually inverse. For \(m_6=3l\), pull this
entire correspondence through \(z_{\rm old}=z^l\) and resolve
the fibre product. The ideals become
\((w,z^{jl})\), \((z^l,w^j)\), \(j=1,2\).
Their full units and the divisor-module arrow and reciprocal
are the pullbacks of the displayed ones.

\paragraph{The good fourth-root line correspondence.}
\phantomsection\label{iv:f46:part:good-III-line}
For a good $III$ root, the minimal fourth deck has two
order-four fixed points $O,P$ and one orbit $\{R_1,R_2\}$
with stabilizer two. The tangent weights are $(1,1)$.
Blow up these four points by $\beta$ and take the quotient
$\pi$. Its exceptional images $D_0,D_1,D_2$ have squares
$-4,-4,-2$, and the central image $C$ has square $-1$.
The actual fibre is $4C+D_0+D_1+2D_2$. Contract $C$, then the
resulting $(-1)$-curve $D_2$. The remaining curves have squares
$-2$ and intersection two; the invariant Weierstrass map gives
their original $III$ tangency. The marked sections avoid both
contracted curves. Thus, for these contractions $\alpha$,
\begin{equation}
                 \beta^*N=\pi^*\alpha^*M+E_{aG}-E_O.           
\label{iv:f46:eq:F46.8}
\end{equation}
The blowup charts are \((w,z)=(a,ab)\) and \((ab,b)\),
with inverses \((a,b)=(w,z/w)\) on \(w\ne0\), and
\((a,b)=(w/z,z)\) on \(z\ne0\). At a centre with stabilizer
order \(r=4\) or \(2\), the quotient maps in these two
charts are respectively \((a,b)\mapsto(a^r,b)\) and
\((a,b)\mapsto(a,b^r)\); adjoining the
selected root and its deck gives the inverse sheet maps.
The contractions and their inverse blowups are the precise
\(III\) diagram of \hyperref[iv:f42:part:lines]{the root-line comparison paragraph} of \cref{night:P3F.42}, with
\(P=aG'_0=(0,0)\), the same \(O\) and the same order-two orbit.
After the first contraction the intersection matrix on
\((D_0,D_1,D_2)\) is
\[
 \begin{pmatrix}-3&1&1\\1&-3&1\\1&1&-1\end{pmatrix};
\]
the second contraction gives
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\).
Multiplication by the local exceptional
character of \(E_{aG}-E_O\), and its reciprocal in the
inverse Cartier module, give both line arrows in \eqref{iv:f46:eq:F46.8}.
For $b=2,6$ we have $Q'_0=O$, so its translation fixes all four
centres and preserves the correction. This carries the actual
$B_0$ and its deck commutation to $N$. Higher fourth roots
pull back this whole diagram and its characters.

The good central line has nonzero torsion Picard class of
order three at $IV^*$ and order two at $III$. The actual map
\[
 (\mathbb C/\Lambda)^D\longrightarrow\Lambda/(D-1)\Lambda,
                \quad[v]\longmapsto[(D-1)v]
\]
carries it to the primitive torsion Euler class of the cap
circle line. Its inverse is
\([\lambda]\mapsto[(D-1)^{-1}\lambda]\): the real linear
map \(D-1\) is invertible, and changing \(\lambda\) by
\((D-1)\mu\) changes the preimage by the lattice point \(\mu\).
Both composites are identities. A common deck character tensors
by a flat line pulled back from the free suspension circle.
Its Chern class is zero since \(H^2(S^1;\mathbb Z)=0\);
tensoring by the dual is the inverse operation. The full
character remains in the line and norm maps.

\paragraph{The complete line norms and cap generators.}
\phantomsection\label{iv:f46:part:line-norms}
At either site write $m,n,N,D$ for its data. Multiplication by
$m$ is invertible on the reduced additive identity group and
component group. At a good root use its analytic inverse branch
at $O$. Thus the unique marked analytic division $mR=Q'$ is
$D$-invariant. The source map \(t_{-nR}D\) has inverse \(D^{-1}t_{nR}\)
and \(m\)th power \(t_{-nQ'}\). Both extend by the
minimal-regular graph comparison of \cref{night:P3F.37}:
after common exceptional contractions, a remaining exceptional
projection would give a vertical \((-1)\)-curve on a relatively
minimal source. The two composites are the identity on dense
smooth fibres and hence on the full source.

Lift \(t_{-R}\) initially to \(F_*\) on \(N\).
The fibre chord divisor gives its Hom section, and its residual
vertical divisor has zero component degrees. The full divisor
arrow and reciprocal just displayed remove its whole-fibre power
while retaining its unit. The nonzero finite-character projection
has the form \(F_\chi=h(z)F_*\), with \(h\) a base unit,
because the ratio is constant on each compact connected fibre.
Its inverse is \(F_*^{-1}h(z)^{-1}\), with the coefficient
evaluated at the recovered source point. Write \(F=F_\chi\).
The complete lift satisfies \(DFD^{-1}=\chi F\), \(\chi^m=1\),
as in \hyperref[iv:f42:part:lines]{the root-line comparison} of \cref{night:P3F.42} and \hyperref[iv:f43:part:lines]{the sixth-root comparison} of \cref{night:P3F.43}; every coefficient remains in \(F\).
The specified descended lift is $B_0=\beta(q)F^m$.
The ratio is a base unit because the fibres are compact and
connected, and deck commutation makes it invariant. Hence
\[
       (F^nD)^m/B_0^n
          =\chi^{nm(m-1)/2}\beta(q)^{-n}.
\]
Choose the invariant analytic root and the full arrows
\[
 \rho(q)^m=\chi^{nm(m-1)/2}\beta(q)^{-n},\qquad
 A_0=\rho(q)^{-1}F^nD,\qquad A_0^{-1}=D^{-1}F^{-n}\rho(q).
\]
The inverse coefficient is evaluated at the recovered source point.
Direct composition gives \(A_0^m=B_0^n\) and
\([A_0,B_0]=1\), retaining the character for even \(m\).

Set $\lambda=r^L$ and
$A_{i,r}=r^{Ln_i/m_i}A_{i,0}$. For integers $u_i,v_i$ with
$n_i u_i+m_i v_i=1$, put
\begin{equation}
 H_i=A_{i,r}^{u_i}B_\lambda^{v_i}
       =r^{L/m_i}H_{i,0},\qquad
 H_i^{m_i}=B_\lambda,\quad H_i^{n_i}=A_{i,r}.                  
\label{iv:f46:eq:F46.9}
\end{equation}
On smaller compact source tubes the norm ratios of $H_{i,0}$
and its inverse are bounded. Thus $H_i$ is strictly contracting
for small $r$, and its norm shell gives a smooth proper cap
$N_i^\times/\langle H_i\rangle$. A unit rotation equal to
$H_i^j$ forces $j=0$ by contraction, then forces the unit to
be one. The delta circle is therefore free on both caps.
For outward $h_i=H_i^{-1}$, the single-$A$ cut gives exactly
\begin{equation}
 \alpha_i\longmapsto-n_i h_i,\qquad
 \gamma\longmapsto m_i h_i,\qquad
 \mu_i=m_i\alpha_i+n_i\gamma.                                 
\label{iv:f46:eq:F46.10}
\end{equation}

\paragraph{The annular arrows and signed closing.}
\phantomsection\label{iv:f46:part:closing}
The holomorphic annular map is constructed in the actual
constant-period extension $(\mathbb C\times\mathbb C^*)/\Lambda$.
Remove its integral period two-cocycle on the annulus, whose
$H^2$ is zero, then solve the holomorphic Lie-bundle cocycle
on the Stein annulus. Choose the gamma component whose positive
cut is $A_{i,r}$ itself. For $c=\log\lambda/(2\pi i)$ its scalar
variation is $n_i(c-c_0)s_i\delta/m_i$. This is \eqref{iv:f46:eq:F46.10} with
every elliptic and delta phase retained.

For a positive $r$-loop put $k_i=Ln_i/m_i$. The inverse closing
near cap $i$ is $q_i^{k_i}$ times its extending unit. On the
ordinary region the exact global multiplier is
\begin{equation}
                  f(t)=t^{k_2}(t-t_c)^{-(k_6+k_2)}.              
\label{iv:f46:eq:F46.11}
\end{equation}
Put \(K=k_6+k_2\). The full local ratios are
\[
 \frac{f}{q_2^{k_2}}=(t-t_c)^{-K},\qquad
 \frac{f}{q_6^{k_6}}=(1-t_cq_6)^{-K},\qquad q_2=t,\ q_6=t^{-1}.
\]
They and their reciprocals are extending units on the two cap
annuli. For the ordinary-to-cap arrows \(F_c\), the inverse
closing is \(F_c^{-1}F_{c+L}\); its positive inverse is
\(F_{c+L}^{-1}F_c\). Their scalar factors are \(f\) and
\(f^{-1}\), with the complete local source and line arrows
retained, as in part~\ref{iv:f41:part:line-closing} of \cref{night:P3F.41}.

At the selected cusp put \(q_c=t-t_c\) and write
\[
 B_\lambda(z,v)=(Tz,\lambda q_c u(z,q_c)v),\qquad T=t_{-bG}.
\]
Define all signed iterates by \(U_0=1\) and
\(U_{j+1}(z,q_c)=u(T^jz,q_c)U_j(z,q_c)\); the recurrence
also gives each negative iterate and its reciprocal. Since
\(f=t^{k_2}q_c^{-K}\), multiplying its representative by
\(B_\lambda^K\) gives the complete map and inverse
\[
 (z,v)\longmapsto(T^Kz,t^{k_2}\lambda^K U_K(z,q_c)v),
\]
\[
 (z,v)\longmapsto
 \left(T^{-K}z,\frac{t^{-k_2}\lambda^{-K}}
 {U_K(T^{-K}z,q_c)}v\right).
\]
Both use the recovered source point and the entire unit.
The nodal Mumford charts extend these bounded source translations
and invertible line coefficients. The cap charts close by the
identity, so these annular arrows prove holomorphic parameter
closing. Compact norm shells give properness on every compact
parameter annulus.

\paragraph{The complete source-pair complex.}
\phantomsection\label{iv:f46:part:source-chains}
Use the integral basis $O,F,C_0,\ldots,C_5,A_1,G$.
The $E_6$ graph has edges
$(0,1),(1,2),(2,3),(3,4),(2,5)$, Cartan matrix $A$, and
highest-root marks $v=(1,2,3,2,1,2)^t$.
The source Gram matrix $B$ has $O^2=G^2=-1$, $OF=GF=1$,
root blocks $-A$ and $(-2)$, and $GC_0=GA_1=1$;
all unspecified pairings vanish. Its determinant is $-1$,
so these are the entire integral source lattice.

For an integer $j$, let $R_j$ be the inverse-Cartan column at
$C_0$ or $C_4$ when $j=1$ or $2$ modulo three, together
with $A_1/2$ when $j$ is odd. Let $c_j$ be the sum of the
corresponding diagonal entries $4/3$ and $1/2$.
The actual section formula is
\begin{equation}
 \phi=G-O-F+R_1,\quad \phi^2=-1/6,\qquad
 P_j=O+\frac{j^2/6+c_j}{2}F+j\phi-R_j.                          
\label{iv:f46:eq:F46.12}
\end{equation}
It is integral, has square $-1$, and has the prescribed component
intersections. Translation by $G$ sends $O$ to $G$, $G$ to
$P_2$, cyclically permutes the three affine $E_6$ arms, and
swaps $A_1$ with $F-A_1$. These actual columns define the
integral isometry $T_+$, and $T=T_+^{-b}$.

Put
\[
 L_6=(F-\textstyle\sum v_jC_j,C_0,\ldots,C_5),\quad
 L_2=(F-A_1,A_1),\quad L=(L_6,L_2).
\]
Their multiplicity vectors are $(1,v)^t$ and $(1,1)^t$;
both products with $L_i$ equal $F$. If $P$ is the actual
component permutation, then $TL=LP$.
For the complement $V$ of the two fibre tubes the integral
source/relative complex is
\begin{equation}
\begin{gathered}
 C_4=\mathbb Z,\quad C_3=\mathbb Z^2,\quad C_2=\operatorname{NS}(S),\\
 C_1=\mathbb Z^9,\quad C_0=\mathbb Z,\\
 d_4=(1,1)^t,\quad d_2=L^tB,\quad d_3=d_1=0.
\end{gathered}                  
\label{iv:f46:eq:F46.13}
\end{equation}
Boundary $i$ has $C_3=\mathbb Z$, $C_2=C_1=\mathbb Z^{\nu_i}$,
where $\nu_6=7$ and $\nu_2=2$,
$C_0=\mathbb Z$, and $d_2=L_i^tBL_i$.
Its inclusion is $L_i$ in degree two, the component-coordinate
embedding in degree one, and the $i$th coordinate in degree
three. These are the complexes of the actual pair. The source
and the tube retracts have free even homology, so the degree-one
derived homotopy group of their even split complexes is zero.
The displayed maps therefore have no omitted odd homotopy
parameter. This argument includes the actual tangencies.

The source action is $T$ in degree two, $P^{-t}$ in degree one,
and identity otherwise. The boundary action is $P_i$ in degree
two, $P_i^{-t}$ in degree one, and identity otherwise.
\paragraph{The marked mapping-cone inclusions.}
\phantomsection\label{iv:f46:part:boundary-maps}
Take both mapping-torus cones, with
\[
       d_{{\rm cone},j}=
       \begin{pmatrix}d_j&T_{j-1}-I\\0&-d_{j-1}\end{pmatrix},
\]
and inclusions \(\operatorname{diag}(i_j,i_{j-1})\), where
the complete \(i_j\) are those just given. The identities
\(L^tBT=P^{-t}L^tB\) and \(TL=LP\) prove equivariance;
direct block multiplication gives the chain-map equations.
For clarity, the integral passage to each homology map is as follows.
For consecutive differentials \(d,\partial\), take Smith data
\(D=UdV\), \(r=\operatorname{rank}d\),
\(K=V_{[:,r:]}\), and \(R=(V^{-1}\partial)_{[r:,:]}\).
Then \(KR=\partial\). Take a second Smith decomposition
\(E=L_R R V_R\); keep the indices \(J\) of its nonunit
diagonal entries and its free coordinates. Representatives and
projections are the exact maps
\[
 \mathcal R=K(L_R^{-1})_{[:,J]},\qquad
 \Pi=(L_R(V^{-1})_{[r:,:]})_{[J,:]},\qquad \Pi\mathcal R=I.
\]
The retained nonzero diagonal entries give their finite orders.
On cycles these are inverse maps modulo the image of \(\partial\).
Every boundary inclusion on homology is therefore
\(\Pi_W\operatorname{diag}(i_j,i_{j-1})\mathcal R_E\),
with precisely those finite relations. Applying these integer maps
to the displayed source and boundary matrices gives
\begin{equation}
 H_1(W)=\mathbb Z^2,\quad H_3(W)=\mathbb Z^2,\quad
 H_4(W)=\mathbb Z,\quad
 H_2(W)=\mathbb Z/b\oplus\mathbb Z^2,                           
\label{iv:f46:eq:F46.14}
\end{equation}
with the trivial summand omitted when $b=1$.

We also compute the full fundamental group. The remaining
$I_1$ kills its primitive vanishing cycle $v$. If $A$ is the
$III$ monodromy, then $A^2=-I$ and $\operatorname{tr}A=0$.
The product relation with $IV^*$ and this $I_1$ gives
$|\langle v,Av\rangle|=1$: expand
$\operatorname{tr}(A^{-1}T_v^{-1})$, whose absolute value is
that pairing and is one from the inverse $IV^*$ trace.
Thus $v,Av$ form an integral elliptic basis. Conjugating the
vanishing relation by the retained base loop kills both.
The section gives the remaining base-annulus generator, so
$\pi_1(V)=\mathbb Z$. Translation fixes it and
\[
             \pi_1(W)=\mathbb Z\alpha\oplus\mathbb Z\gamma.
\]
The two boundary base meridians map to $\alpha,-\alpha$;
both outward suspension loops map to $\gamma$.

\paragraph{The complete cap specializations.}
\phantomsection\label{iv:f46:part:cap-maps}
A good cap has
$H_1=\mathbb Zh\oplus\mathbb Z/p$, $H_2=\mathbb ZC$,
$H_3=\mathbb Z(Ch)$, $H_4=0$, with $p=3$ or two.
Actual smooth-root transport sends the generic fibre to its
central elliptic fibre with degree one. The same transport is
the identity on the elliptic lattice. If $nu+mv=1$, then $u$
is prime to the deck order and
\[
                    (D^u-I)\Lambda=(D-I)\Lambda.
\]
For order three this follows from $D+I=-D^2$; for order four
the relevant odd powers are $D$ or $D^{-1}$.
More explicitly, for order three the factors for \(u=1,2\)
modulo three are \(I,-D^2\), with inverses \(I,-D\).
For order four the factors for \(u=1,3\) modulo four are
\(I,-D^{-1}\), with inverses \(I,-D\).
The identity map on \(\Lambda\) therefore induces mutually
inverse maps between the two quotient lattices. Thus the incoming
finite torsion maps isomorphically to cap torsion, and the
incoming full elliptic group maps onto the cap elliptic lattice.

A reduced cap has $H_1=\mathbb Zh$, $H_2=\mathbb ZC$,
$H_3=\mathbb Z(\sum C_j)$, $H_4=0$.
Its primitive $H_i$ cyclically permutes all central components:
its component translation is $-Q/m_i$, independent of $n_i$
by \eqref{iv:f46:eq:F46.9}, and is nonzero modulo three or two.
The actual fibre specializes to $\sum C_j$. Its image in
coinvariants is $p_iC$, where $p_6=3$ and $p_2=2$; its
invariant trace is primitive.

Use boundary $H_2$ coordinates $(\eta_i,r_i,s_i)$ in the good
case, with $\eta_i$ of order $p_i$ and $F=r_i$.
In the reduced case use $(r_i,s_i)$, with $F=3r_i$ at $IV^*$
and $F=2r_i$ at $III$. The actual cap maps $r_i\mapsto C_i$.
Write its remaining column as $s_i\mapsto\kappa_iC_i$ and
retain that integer.
The full exterior inclusions, with torsion row first, are
\begin{equation}
\begin{array}{c|c|c}
(a,b)&IV^*&III\\ \hline
(1,6)&\begin{pmatrix}-2&1&6\\0&0&-1\\0&0&-1\end{pmatrix}
 &\begin{pmatrix}3&1&3\\0&0&0\\0&0&1\end{pmatrix}\\[5pt]
(2,3)&\begin{pmatrix}1&2&7\\0&0&0\\0&0&-1\end{pmatrix}
 &\begin{pmatrix}1&0\\0&-1\\0&2\end{pmatrix}\\[5pt]
(3,2)&\begin{pmatrix}-1&18\\0&1\\0&3\end{pmatrix}
 &\begin{pmatrix}-1&-3&-1\\0&0&0\\0&0&1\end{pmatrix}\\[5pt]
(6,1)&\begin{pmatrix}0&-1\\0&3\end{pmatrix}
 &\begin{pmatrix}0&-1\\0&2\end{pmatrix}.
\end{array}                                                     
\label{iv:f46:eq:F46.15}
\end{equation}
The first row is taken modulo $b$ when $b>1$.
For \(b=6\) the full CRT map and inverse are
\[
 \eta\longmapsto(\eta\bmod3,\eta\bmod2),\qquad
 (\eta_3,\eta_2)\longmapsto4\eta_3+3\eta_2\pmod6.
\]
The exterior coefficient is \(-2+3=1\).
For \(b=3\) the finite map and inverse are the identity.
For \(b=2\) both maps negate the incoming \(III\) torsion
generator; this retains the signed chosen representative.

\paragraph{The full middle-map inverses.}
\phantomsection\label{iv:f46:part:middle-map}
In domain order $(\eta,r_6,s_6,r_2,s_2)$ and target order
$(\tau,g_1,g_2,C_6,C_2)$, the complete degree-two matrices are
\begin{equation}
 D_{2,6}=\begin{pmatrix}
1&1&0&1&3\\0&0&-1&0&0\\0&0&-1&0&1\\
0&-1&-\kappa_6&0&0\\0&0&0&-1&-\kappa_2
\end{pmatrix},\quad
 D_{2,3}=\begin{pmatrix}
1&2&1&1&0\\0&0&0&0&-1\\0&0&-1&0&2\\
0&-1&-\kappa_6&0&0\\0&0&0&-1&-\kappa_2
\end{pmatrix}.                                                  
\label{iv:f46:eq:F46.16}
\end{equation}
\begin{equation}
 D_{2,2}=\begin{pmatrix}
1&1&0&1&1\\0&0&1&0&0\\0&0&3&0&1\\
0&-1&-\kappa_6&0&0\\0&0&0&-1&-\kappa_2
\end{pmatrix},\qquad
 D_{2,1}=\begin{pmatrix}
0&-1&0&-1\\0&3&0&2\\-1&-\kappa_6&0&0\\
0&0&-1&-\kappa_2
\end{pmatrix}.                                                  
\label{iv:f46:eq:F46.17}
\end{equation}
Their determinants are \(1,1,-1,-1\). The complete inverse
on an output \((\tau,g_1,g_2,C_6,C_2)\), with \(\tau\)
omitted for \(b=1\), is obtained from
\[
 r_6=-C_6-\kappa_6s_6,\qquad r_2=-C_2-\kappa_2s_2
\]
and the following table:
\[
\begin{array}{c|c|c|c}
b&s_6&s_2&\eta\pmod b\\\hline
6&-g_1&g_2-g_1&\tau-r_6-r_2-3s_2\\
3&-g_2-2g_1&-g_1&\tau-2r_6-s_6-r_2\\
2&g_1&g_2-3g_1&\tau-r_6-r_2-s_2\\
1&g_2+2g_1&-g_2-3g_1&\text{no finite coordinate}.
\end{array}
\]
Substitution into both compositions gives the identity.
For \(b>1\) the first coordinate has order \(b\) and its
column has no free entry, so these are well-defined inverse
maps of the indicated finitely generated groups for every
integer \(\kappa_6,\kappa_2\).

\paragraph{All outer maps and their integral reduction.}
\phantomsection\label{iv:f46:part:outer-maps}
In degree one every good boundary torsion maps isomorphically
to cap torsion and to zero in \(W\). Write its full cap row
as \(-\eta_i-c_i\alpha_i-d_i\gamma_i\), retaining all
integers \(c_i,d_i\). The exact domain change is
\[
 \eta'_i=\eta_i+c_i\alpha_i+d_i\gamma_i,\qquad
 \eta_i=\eta'_i-c_i\alpha_i-d_i\gamma_i.
\]
It fixes the two free coordinates and changes the finite row
to \(-\eta'_i\), whose inverse is negation. Deleting these
explicit identity factors gives, in physical order
$(\alpha_6,\gamma_6,\alpha_2,\gamma_2)$,
\begin{equation}
 D_1=\begin{pmatrix}
1&0&-1&0\\0&1&0&1\\n_6&-m_6&0&0\\0&0&n_2&-m_2
\end{pmatrix}.                                                  
\label{iv:f46:eq:F46.18}
\end{equation}
In degree three use the actual oriented source boundary $N_i$
followed by $F\gamma_i$. The cap map is $(-n_i,m_i)$:
the norm-circle degrees in \eqref{iv:f46:eq:F46.10} are followed by specialization
to the primitive invariant central fibre. The cap source
retracts to its two-dimensional central fibre, so it contributes
no additional three-class. The exterior has $N_6=-N_2$ and
the same $F\gamma$ at both ends. In the Smith bases determined by the displayed chain maps
the $IV^*$ boundary change is $\operatorname{diag}(1,-1)$,
the $III$ change is identity, and the exterior target change
for $b=1,2$ is $\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$;
for $b=3,6$ it is identity. Consequently the exact physical
$D_3$ equals \eqref{iv:f46:eq:F46.18}, and
\begin{equation}
                   \det D_1=\det D_3=-D.                        
\label{iv:f46:eq:F46.19}
\end{equation}
In degree four the map is $(1,-1):\mathbb Z^2\to\mathbb Z$,
up to the recorded common target orientation. In degree zero
it is the actual incidence matrix
$\left(\begin{smallmatrix}1&1\\-1&0\\0&-1\end{smallmatrix}\right)$.
This specifies every nonzero Mayer--Vietoris degree.

Here is the full integer reduction of the common free map.
Let \((x,y,z,w)\) be its input coordinates. The first domain
change and inverse are
\[
 V_1(x_0,y_0,z,w)=(x_0+z,y_0-w,z,w),\qquad
 V_1^{-1}(x,y,z,w)=(x-z,y+w,z,w).
\]
The target change is
\[
 U_1(g_\alpha,g_\gamma,c_6,c_2)=
 (g_\alpha,g_\gamma,c_6-n_6g_\alpha+m_6g_\gamma,c_2),
\]
with inverse obtained by adding \(n_6g_\alpha-m_6g_\gamma\).
Thus \(U_1D_1V_1=I_2\oplus C\), where
\[
 C=\begin{pmatrix}n_6&m_6\\n_2&-m_2\end{pmatrix}.
\]
Choose \(n_6u+m_6v=1\), put \(a_{\rm B}=n_2u-m_2v\), and use
\[
 V_2=\begin{pmatrix}u&-m_6\\v&n_6\end{pmatrix},\quad
 V_2^{-1}=\begin{pmatrix}n_6&m_6\\-v&u\end{pmatrix},\qquad
 U_2=\begin{pmatrix}1&0\\-a_{\rm B}&1\end{pmatrix},\quad
 U_2^{-1}=\begin{pmatrix}1&0\\a_{\rm B}&1\end{pmatrix}.
\]
Every displayed matrix is integral and invertible, and
\[
 U_2CV_2=\operatorname{diag}(1,-D),\qquad
 U D_1 V=\operatorname{diag}(1,1,1,-D),
\]
where \(U=(I_2\oplus U_2)U_1\) and
\(V=V_1(I_2\oplus V_2)\).
This proves the integral reduction for every signed primitive
local pair, including \(D=0\). At \(D=\pm1\) the full
inverse is \(V\operatorname{diag}(1,1,1,-D)U\).
The same maps apply to \(D_3\) after its printed physical
boundary and target changes.

\paragraph{The group presentation and sphere criterion.}
\phantomsection\label{iv:f46:part:topology}
The full incoming elliptic lattice dies in $V$. In each good
cap it is the full normal elliptic subgroup, so van Kampen
kills it. A reduced cap has no remaining elliptic subgroup.
The exact residual presentation is
\[
 \left\langle h_6,h_2\ \middle|\
 h_6^{m_6}=h_2^{m_2},\quad h_6^{n_6}=h_2^{-n_2}\right\rangle.
\]
Choose $u,v$ with $n_6u+m_6v=1$. Then
\[
 h_6=(h_6^{n_6})^u(h_6^{m_6})^v
       =h_2^{-n_2u+m_2v}.
\]
Put \(c=m_2v-n_2u\). Substituting \(h_6=h_2^c\)
in the two relations gives exponents
\[
 m_6c-m_2=-uD,\qquad n_6c+n_2=vD.
\]
The combination \(-n_6(-uD)+m_6(vD)=D\) shows that
these are equivalent to \(h_2^D=1\). Conversely that
relation implies both original ones after the substitution.
The complete group isomorphism is
\[
 h_2\longmapsto1,\quad h_6\longmapsto c
 \quad\hbox{in }\mathbb Z/|D|,\qquad
 j\longmapsto h_2^j
\]
in the inverse direction, with \(\mathbb Z\) at \(D=0\).
Both compositions respect the full presentation.
The full integral Mayer--Vietoris sequence gives, for $D\ne0$,
\begin{equation}
 H_0(Y)=H_5(Y)=\mathbb Z,\quad
 H_1(Y)=H_3(Y)=\mathbb Z/|D|,\quad H_2(Y)=H_4(Y)=0.             
\label{iv:f46:eq:F46.20}
\end{equation}
For $D=0$, the first three Smith factors of \eqref{iv:f46:eq:F46.18} are one
and the last is zero; all $H_j(Y)$, $0\le j\le5$, are
$\mathbb Z$. Thus $Y$ is the standard $S^5$ exactly when
$D=1$ or $-1$.

Both added caps have free delta action. In the vertical-edge fan,
the only fixed locus
is the chosen nodal-fibre sphere, with the primitive
$\mathcal O(-1)^{\oplus2}$ Hopf chart. Use the Hopf filling from the proof of \cref{night:P3K.22}. Write
\(P=Y\setminus\operatorname{int}\nu F_{\rm fix}\) for the
complement of that fixed sphere's tube, and \(E\to P\) for
its primitive physical circle bundle. The meridian Euler
value one kills the fibre generator in the homotopy sequence;
the normal sphere and disc pieces give \(\pi_1(X)=\pi_1(Y)\)
by van Kampen. At \(D=\pm1\), Alexander duality gives
\(H^*(P)=H^*(S^2)\), and its integral Gysin sequence gives
\(H_*(E)=H_*(S^3)\). The fixed tube is \(S^2\times D^4\),
with boundary \(S^2\times S^3\). Its gluing maps are
\((1,-1)^t\) in degree zero, \((-1)\) in degree two,
\((1)\) in degree three, and the zero map from \(\mathbb Z\)
in degree five. They give the integral \(S^6\) homology.
Simple connectivity and \(\Theta_6=0\) identify the oriented
total space with the standard sphere. For every other \(D\),
the full group map above gives its nontrivial fundamental group.

The finite column moves of \cref{night:P3F.35} connect every
allowed fan. At each move the common blowup is
\(\mathcal O(-1,-1)\) over \(\mathbb P^1\times\mathbb P^1\).
Its two contractions send \(([s:t],[a:b],z)\) to
\(([s:t],z(a,b))\) and \(([a:b],z(s,t))\); away from
the zero section the other projective coordinate is recovered
from the nonzero vector. These are inverse identifications off
the centre and the identity outside the cusp. The explicit
primitive integral blowup maps in that theorem add and remove
one free summand in degrees two and four, and its van Kampen
maps preserve the fundamental group. They therefore carry
this criterion through the full finite sequence.
Equation \eqref{iv:f46:eq:F46.2} also forces coprimality of the two orders
and of each local norm pair, since every common divisor
divides \(D\).

The integral matrices and their full marked homology maps are
also evaluated by the source-based program listed in
\cref{iv:programs}. The unrestricted conclusions here follow
from the displayed maps, their inverses and the retained
root and line constructions.

\end{proof}

\begin{theorem}[Joint type III* and type II caps]\hypertarget{tag-02SP}{}\label{night:P3F.47}
\StatementRecord{night:P3F.47}{proved}{02SP}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.46}, \SeriesRef{iv:correction:P3K.22}}
Let \(S\) be the minimal regular surface of
\[
 y^2=x^3+tx-t,\qquad G=(1,1).
\]
Put \(M=\mathcal O_S([aG]-[O])\) and take the suspension
translation \(t_{-bG}\), for \((a,b)=(2,1)\) or \((1,2)\).
Its fibres are \(III^*\) at infinity, \(II\) at zero and
\(I_1\) at \(t_c=-27/4\). Choose the simple whole-fibre zero
of the line map at this \(I_1\). The simultaneous cap orders are
\begin{equation}
\begin{array}{c|c|c}
(a,b)&m_*\text{ at }III^*&m_0\text{ at }II\\ \hline
(2,1)&4l+3,\ l\ge0&6k+1,\ k\ge0,\quad\text{or }6k,\ k\ge1\\
(1,2)&4l,\ l\ge1&6k+1,\ k\ge0,\quad\text{or }6k,\ k\ge1.
\end{array}
\label{iv:f47:eq:1}
\end{equation}
Choose signed integers \(n_*,n_0\) with
\(\gcd(m_i,n_i)=1\); this includes \(n_0=0\) at the
order-one ordinary \(II\) cap. Use every line character and
every integral collar coefficient in the construction below, and set
\begin{equation}
                         D=m_0n_*+m_*n_0.
\label{iv:f47:eq:2}
\end{equation}
The resulting proper holomorphic joint family has
\(\pi_1(Y)=\pi_1(X)=\mathbb Z/|D|\), with \(\mathbb Z\)
at \(D=0\). For \(D\ne0\),
\[
 H_0(Y)=H_5(Y)=\mathbb Z,\qquad
 H_1(Y)=H_3(Y)=\mathbb Z/|D|,\qquad H_2(Y)=H_4(Y)=0.
\]
At \(D=0\), each \(H_j(Y)\), \(0\le j\le5\), is
\(\mathbb Z\). The total space is the standard oriented
\(S^6\) exactly at \(D=\pm1\), for every permitted cusp fan.
This condition forces \(\gcd(m_*,m_0)=1\). In particular,
the two good roots cannot occur together in a sphere member:
both orders would be even, making \(D\) even.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The source and its line map.}
\phantomsection\label{iv:f47:part:roots}
The discriminant polynomial is \(t^2(4t+27)\). Its coefficient
orders give \(II\) at zero and \(I_1\) at \(t_c\).
On \(x\ne1\), the source projection to \((x,y)\) has inverse
\[
 (x,y)\longmapsto
 \left(x,y,\frac{y^2-x^3}{x-1}\right),
\]
so the surface is rational. The infinity equation below gives its
\(III^*\) fibre. The section \(G\) has height \(1/2\), as
the full lattice calculation in item~\ref{iv:f47:item:chains}
also shows. The height and discriminant argument of
\cref{night:P3F.37,night:P3F.41} makes it primitive and gives
trivial Mordell--Weil torsion: if its free index is \(d\) and
the torsion order is \(e_0\), then
\(1=2(1/(2d^2))/e_0^2\), hence \(d=e_0=1\).

Let \(h=t_{-bG}\) and let \(T\) denote its pushforward on
divisor cycles. The section formula below gives \(TM-M=-F\)
for both pairs \(ab=2\). Since \(TF=F\), its pullback obeys
\(h^*M-M=T^{-1}M-M=F\). On this rational surface
\(\operatorname{Pic}^0(S)=0\), so this divisor-class equality
is the line isomorphism
\(h^*M\otimes M^{-1}\cong\mathcal O(F)\).
The section of the base line with its simple zero at \(t_c\)
gives the forward arrow \(B_0:M_p\to M_{h(p)}\).
Set \(B_\lambda=\lambda B_0\).

\item At infinity set \(q=1/t\), \(x_0=q^2x\),
\(y_0=q^3y\). The inverse on the overlap is
\(t=q^{-1},x=q^{-2}x_0,y=q^{-3}y_0\), and
\[
 y_0^2=x_0^3+q^3x_0-q^5,\qquad G=(q^2,q^3).
\]
For \(m_*=4l+3\), put \(q=z^{m_*}\),
\(x_0=z^{2(3l+2)}X\), \(y_0=z^{3(3l+2)}Y\).
The reciprocal fibre-coordinate divisions on the chosen punctured
root sheet give the inverse, and the resulting equation is
\begin{equation}
 Y^2=X^3+zX-z^{2l+3},\qquad
 G'=(z^{2l+2},z^{3l+3}).
\label{iv:f47:eq:3}
\end{equation}
The quadratic part at the origin is \(Y^2-zX\).
The point blowup chart \(X=zu,Y=zv\) has equation
\(v^2=zu^3+u-z^{2l+1}\), with blowdown
\((u,v,z)\mapsto(zu,zv,z)\) and inverse divisions on
\(z\ne0\). The chart \(Y=Xv,z=Xw\) has
\(v^2=X+w-X^{2l+1}w^{2l+3}\), with the corresponding
blowdown and inverse on \(X\ne0\). In the \(Y\)-chart,
\(X=Yu,z=Yv\), the equation is
\(1=Yu^3+uv-Y^{2l+1}v^{2l+3}\).
These charts resolve the ordinary double point and give the
two tangent components of the reduced \(III\) root.
In the \(z\)-chart, \(G'=(z^{2l+1},z^{3l+2})\) meets
the exceptional component; \(O\) meets the other one.
Thus \(G'\) has nonzero class in \(\mathbb Z/2\), and
\(2G'\) has identity component.

For \(m_*=4l\), use \(x_0=z^{6l}X,y_0=z^{9l}Y\).
The equation and section are
\begin{equation}
 Y^2=X^3+X-z^{2l},\qquad G'=(z^{2l},z^{3l}).
\label{iv:f47:eq:4}
\end{equation}
Its full deck is
\(\sigma_*(X,Y,z)=(\zeta_{m_*}^{-6l}X,
\zeta_{m_*}^{-9l}Y,\zeta_{m_*}z)\).
On the good central fibre it is \((X,Y)\mapsto(-X,-iY)\).
The point \(G'_0=(0,0)\) is the nonzero fixed two-torsion
point. For this pair \(b=2,a=1\), so \(bG'_0=O\)
and \(\mathcal O([aG'_0]-[O])\) has exact order two.

\item At zero put \(q=t\). For \(m_0=6k+1\) or
\(6k\), substitute \(q=z^{m_0},x=z^{2k}X,y=z^{3k}Y\).
On the punctured root sheet the inverse is
\((X,Y)=(z^{-2k}x,z^{-3k}y)\). The equations are
\begin{equation}
 \begin{aligned}
 Y^2&=X^3+z^{2k+1}X-z &&(m_0=6k+1),\\
 Y^2&=X^3+z^{2k}X-1   &&(m_0=6k).
 \end{aligned}
\label{iv:f47:eq:5}
\end{equation}
The first total surface is smooth at its central cusp, since
the derivative in \(z\) is one there. The second has a
smooth central elliptic curve. The full deck is
\(\sigma_0(X,Y,z)=(\zeta_{m_0}^{-2k}X,
\zeta_{m_0}^{-3k}Y,\zeta_{m_0}z)\); in the good case
its central action is \((X,Y)\mapsto(\zeta_3^{-1}X,-Y)\).
The marked section on the affine overlap is
\((X,Y)=(z^{-2k},z^{-3k})\). In the smooth coordinate
\(w=-X/Y\) at \(O\), it is \(w=-z^k\).
For \(k\ge1\), its central value and that of \(bG'\)
are \(O\), and the formal group gives
\(w(aG')=-az^k+O(z^{2k})\). At the ordinary endpoint
\(k=0,m_0=1\), the root substitution is the identity and
the section remains \(G=(1,1)\) in the smooth part of the
cuspidal fibre. These are the marked section data for the
line comparison at every order. The good sixth-root deck has
only \(O\) fixed: a finite fixed point would have \(X=Y=0\),
which does not lie on \(Y^2=X^3-1\).

\item \textbf{The resolved line comparisons.}
\phantomsection\label{iv:f47:part:lines}
Write \(N_i=\mathcal O([aG'_i]-[O_i])\).
At the reduced starred root, \(a=2\), so this line has
degree zero on both \(III\) components. Pull \(M\) to the
resolved fibre product and descend through each contracted
exceptional curve, using its degree zero there and the blowup
Picard decomposition. The difference from \(N_i\) is vertical
with zero component degrees. For \(III\) the intersection
matrix is \(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\),
whose integral kernel is \(\mathbb Z(1,1)\); at \(II\) its
sole component is the whole fibre. The difference is therefore
an integral whole fibre in either reduced case.
In fixed Cartier frames the comparison and inverse are
\[
 \Phi_i=u_i(z)z^{j_i},\qquad
 \Phi_i^{-1}=u_i(z)^{-1}z^{-j_i},
\]
where \(u_i\) is the complete nowhere-zero holomorphic base
unit. The transported deck factor and its inverse are
\[
 \zeta_{m_i}^{j_i}\frac{u_i(\zeta_{m_i}z)}{u_i(z)},\qquad
 \zeta_{m_i}^{-j_i}\frac{u_i(z)}{u_i(\zeta_{m_i}z)}.
\]
Their products are one in the corresponding line modules.
These are the reduced-root comparisons of
\cref{night:P3F.37,night:P3F.43}, including the full lift
of \(B_0\).

\item At the good starred root, the minimal fourth deck has
weights \((3,1)\) at the two marked fixed sections.
Its quotient lattice is \(\mathbb Z^2+\mathbb Z(3,1)/4\),
with minimal rays \(((4-j)/4,j/4)\), \(0\le j\le4\).
Use the common root refinement
\[
 (1,0),(3,1),(2,1),(1,1),(1,2),(1,3),(0,1).
\]
Adjacent determinants are one. If \(V_s,V_t\) are the
two-column matrices for a root cone and its containing quotient
cone, the character map has exponent matrix \(V_t^{-1}V_s\).
The dense-torus quotient is
\((w,z)\mapsto(w^4,z^4,wz)\); adjoining the chosen root
sheet gives \(w=(wz)/z\), or \(z=(wz)/w\), as inverse
on the corresponding torus open. These monomial maps extend
on the displayed cones and define the root blowup \(\beta\)
and the resolved quotient map \(\pi\).

The Cartier support function for the section is
\(\max(v_w-3v_z,0)\). Subtracting it from the root valuation
\(v_w\) gives
\begin{equation}
 \beta^*N_*\cong\pi^*M\otimes\mathcal O(D_{aG'}-D_O),
 \qquad D_P=\sum_v\min(v_w,3v_z)E_{P,v}.
\label{iv:f47:eq:6}
\end{equation}
The five exceptional coefficients are \((3,2,1,1,1)\).
On each common chart the difference of the two Cartier characters
is the character of this divisor. Multiplication by that complete
monomial, with the chosen frame unit, gives the line isomorphism;
its reciprocal gives the inverse in the Cartier modules.
The translation by \(bG'\) has local form
\(w\mapsto w\,u(w,z)+z^3h(z^4)\), with \(u\) a unit.
It and its inverse preserve \((w,z^j)\) and \((z,w^j)\)
for \(1\le j\le3\), so they lift to the common blowup
and preserve every coefficient in \eqref{iv:f47:eq:6}.
For the further degree-\(l\) root these ideals become
\((w,z^{jl})\) and \((z^l,w^j)\); the whole diagram and
its Cartier comparison pull back through that root.
This is the fourth-root correspondence of \cref{night:P3F.41}
with the marked sections \(aG'\), \(bG'\) just computed.

\item At the good \(II\) root, the minimal sixth deck has the
fixed point \(O\), an orbit of two points with stabilizer three,
and an orbit of three points with stabilizer two. Blow up these
six points. Their stabilizer weights are \((1,1)\).
The central quotient curve and exceptional images have squares
\(-1,-6,-3,-2\) and fibre
\[
                         6C+D_6+2D_3+3D_2.
\]
The contractions of \(C,D_2,D_3\), in that order, have
successive intersection matrices
\[
 \begin{pmatrix}-5&1&1\\1&-2&1\\1&1&-1\end{pmatrix},\qquad
 \begin{pmatrix}-4&2\\2&-1\end{pmatrix},\qquad (0).
\]
For each curve \(A^2=-1\), the pullback sends
\(E\mapsto E+(EA)A\); projection to the remaining coefficients
is its inverse on \(A^\perp\). The invariant Weierstrass
map gives the final cusp parametrization \((u^2,u^3)\).

At \(O\), the blowup chart is \(w=vu\), and the quotient
is \((u,v)\mapsto(u,v^6)\), with the chosen root sheet as
inverse. Write the marked section as \(w=v c(q)\),
\(q=v^6\); the zero section is \(w=0\). Their strict
transforms meet the exceptional curve at the finite coordinates
\(u=c(q),0\). The three contraction centres lie at infinity.
Both section divisors have exceptional coefficient one, and their
fractional Cartier generators satisfy
\[
 \frac{w}{w-vc(q)}=\frac{u}{u-c(q)},\qquad
 \frac{w-vc(q)}{w}=\frac{u-c(q)}{u}.
\]
These mutually inverse line-module maps give, for the contraction
map \(\alpha\),
\begin{equation}
                   \beta^*N_0\cong\pi^*\alpha^*M.
\label{iv:f47:eq:7}
\end{equation}
The translation by \(bG'\) has central value \(O\), fixes
all blowup centres and lifts through the diagram in both directions.
For order \(6k\), the further map is \(v=z^k\); both
cancelled Cartier factors pull back to \(z^k\). Their full
generators, deck characters and the section's further contact
therefore give the same comparison at every good order.
These are the sixth-root maps in
\hyperref[iv:f43:part:lines]{the sixth-root line comparison} of \cref{night:P3F.43}.

\textbf{Commuting norms.}
\phantomsection\label{iv:f47:part:norms}
At each site choose the unique deck-invariant division section
\(m_iR_i=bG'_i\), using the prescribed central component at
a reduced root and the inverse branch at \(O\) at a good root.
At reduced \(III\), \(m_i\) is odd and hence invertible on
both the additive identity group and \(\mathbb Z/2\); at
reduced \(II\) the smooth central group is additive.
The source arrow \(t_{-n_iR_i}\sigma_i\) has inverse
\(\sigma_i^{-1}t_{n_iR_i}\) and \(m_i\)-th power
\(t_{-n_i bG'_i}\). Resolve the addition graph as in
\cref{night:P3F.41,night:P3F.43}; the equality of the two
pullbacks of the relative two-form gives equal exceptional
supports, so the maps descend in both directions to the
minimal regular root.

Lift \(t_{-R_i}\) to a line arrow \(\Psi_i\), using its
chord divisor and the complete vertical comparisons above.
Finite character projection replaces it by
\(m_i^{-1}\sum_{j=0}^{m_i-1}\chi_i^{-j}\sigma_i^j\Psi_i\sigma_i^{-j}\),
with nonzero central coefficient. This changes the lift by a
nowhere-zero base unit, whose reciprocal gives the inverse.
Use this projected lift as \(\Psi_i\). Then
\(\sigma_i\Psi_i\sigma_i^{-1}=\chi_i\Psi_i\),
\(\chi_i^{m_i}=1\). Write
\(B_0=\upsilon_i(q_i)\Psi_i^{m_i}\), where
\(\upsilon_i\) is the complete invariant base unit.
The line norm and its inverse are
\[
 \rho_i^{m_i}=\chi_i^{n_im_i(m_i-1)/2}\upsilon_i^{-n_i},\qquad
 A_{i,0}=\rho_i^{-1}\Psi_i^{n_i}\sigma_i,\qquad
 A_{i,0}^{-1}=\sigma_i^{-1}\Psi_i^{-n_i}\rho_i.
\]
The inverse coefficient is evaluated at the recovered source
point. Multiplication gives
\(A_{i,0}^{m_i}=B_0^{n_i}\) and \([A_{i,0},B_0]=1\).
The even-order character factor stays in this norm equation.
At the good starred root its order-two central Picard class maps
to the order-two elliptic coinvariant class by
\[
 [v]\longmapsto[(\sigma_*-1)v],\qquad
 [\ell]\longmapsto[(\sigma_*-1)^{-1}\ell].
\]
These are inverse maps, with changes of \(\ell\) by
\((\sigma_*-1)\Lambda\) giving changes by \(\Lambda\).
At the good \(II\) root the central line is trivial by the
section limit. All characters still occur in the displayed norm.

\item Put \(e=\operatorname{lcm}(m_*,m_0)\),
\(\lambda=r^e\), and \(A_{i,r}=r^{en_i/m_i}A_{i,0}\).
Choose \(p_i,g_i\in\mathbb Z\) with
\(n_ip_i+m_ig_i=1\), and form
\[
 H_i=A_{i,r}^{p_i}B_\lambda^{g_i}
       =r^{e/m_i}H_{i,0},\qquad
 H_i^{m_i}=B_\lambda,\quad H_i^{n_i}=A_{i,r}.
\]
The last two identities are the inverse generator map.
Their source action is
\(t_{-R_i}\sigma_i^{p_i}\), with inverse
\(\sigma_i^{-p_i}t_{R_i}\): the coefficient of \(R_i\)
is \(-(n_ip_i+m_ig_i)=-1\).
On smaller compact source tubes choose \(r\) so that
\[
 |r|^{e/m_i}\sup_{v\ne0}
       \frac{\|H_{i,0}v\|}{\|v\|}<1
\]
at both sites. The norm ratio of \(H_i^{-1}\) is bounded
below by the reciprocal of this strict upper bound.
The shell between a sphere bundle and its \(H_i\) image,
with boundaries identified by \(H_i\), gives the smooth
proper cap \(N_i^\times/\langle H_i\rangle\).
The bounds are uniform on compact parameter annuli.
An equality \(e^{i\theta}v=H_i^jv\) forces \(j=0\)
and then \(e^{i\theta}=1\), so the line circle is free.

For the outward generator \(h_i=H_i^{-1}\), the positive
cut is \(A_{i,r}\) and the marked map is
\begin{equation}
       \alpha_i\longmapsto-n_i h_i,\qquad
       \gamma\longmapsto m_i h_i.
\label{iv:f47:eq:8}
\end{equation}
Its primitive kernel is \(\mathbb Z(m_i\alpha_i+n_i\gamma)\).
A right inverse sends \(h_i\) to \(-p_i\alpha_i+g_i\gamma\).
The resulting integral splitting and its inverse retain the
elliptic and line-circle periods as well.

For the holomorphic annular comparison use the constant-factor
degree-zero line presentation of \cref{night:P3F.37}. Its
extension-group operation is \((z,V)(z',V')=(z+z',VV')\).
The integral period two-cocycle is a coboundary on the annulus;
the resulting holomorphic Lie-bundle cocycle is a coboundary
on that Stein annulus. Translation by its zero-cochain and
translation by the negative zero-cochain give inverse holomorphic
gluing maps. Choose the gamma component with cut \(A_{i,r}\).
For \(c=\log\lambda/(2\pi i)\) and
\(\ell_i=\log q_i/(2\pi i)\), the variation of this
ordinary-to-cap arrow is exactly
\(n_i(c-c_0)\ell_i\delta/m_i\).
All periods occur in this extension group and in both inverse
cochain translations.

\item \textbf{The parameter closing.}
\phantomsection\label{iv:f47:part:closing}
For one positive \(r\)-loop put \(k_i=en_i/m_i\).
The inverse closing on the ordinary region has multiplier
\begin{equation}
                   f(t)=t^{k_0}(t-t_c)^{-(k_*+k_0)}.
\label{iv:f47:eq:9}
\end{equation}
At zero, \(f(t)/t^{k_0}=(t-t_c)^{-(k_*+k_0)}\)
is the full extending unit. At infinity, \(q=1/t\) gives
\(f(t)=q^{k_*}(1-t_cq)^{-(k_*+k_0)}\).
Their reciprocal units give the positive closing.
The cap root charts close by the identity, and these annular
arrows give the displayed multipliers.

At the selected cusp put \(q_c=t-t_c\), \(T=t_{-bG}\),
and write the complete period as
\[
 B_\lambda(z,v)=(Tz,\lambda q_c u(z,q_c)v).
\]
Define \(\nu_0=1\), \(\nu_{j+1}(z)=u(T^jz,q_c)\nu_j(z)\)
for every integer \(j\). Then
\(\nu_{-j}(z)=\nu_j(T^{-j}z)^{-1}\), and
\(B_\lambda^j(z,v)=(T^jz,\lambda^jq_c^j\nu_j(z)v)\).
Writing \(s=k_*+k_0\), the inverse closing has representative
\[
 (z,v)\longmapsto
 (T^sz,\lambda^s(t_c+q_c)^{k_0}\nu_s(z)v).
\]
Its inverse is
\[
 (z,v)\longmapsto
 (T^{-s}z,\lambda^{-s}(t_c+q_c)^{-k_0}
                     \nu_s(T^{-s}z)^{-1}v).
\]
The two composites are the identity, including their full source
translation and unit. These maps extend in the unimodular
Mumford charts used in \cref{night:P3F.35,night:P3F.41};
the unit \((t_c+q_c)^{k_0}\) extends because \(t_c\ne0\).
Together with the uniform shells, this gives the proper
holomorphic family over the punctured \(r\)-disc.
At \(D=\pm1\), coprimality gives \(e=m_*m_0\), and
\(s=m_0n_*+m_*n_0=D\), with its displayed sign.

\textbf{The integral source complex.}
\phantomsection\label{iv:f47:part:source-chains}
\label{iv:f47:item:chains}
Use the basis \((O,F,C_0,\ldots,C_6,G)\).
Let \(K\) be the \(E_7\) Cartan matrix for the edges
\((0,1),(1,2),(2,3),(3,4),(4,5),(2,6)\), and let
\(v=(2,3,4,3,2,1,2)^t\). The Gram matrix \(Q\) has
\(O^2=G^2=-1\), \(OF=GF=1\), root block \(-K\)
and \(GC_5=1\), with every other pairing zero.
Its determinant is \(-1\). For a class \(\xi\), its
coordinate inverse is \(Q^{-1}(\xi\cdot b_j)_j\) in this
ordered basis; this is integral because \(Q\) is unimodular.

The inverse-Cartan column at \(C_5\) is
\(\omega=(1,2,3,5/2,2,3/2,3/2)^t\), supported on the
seven root coordinates. Put \(\varphi=G-O-F+\omega\),
and take \(\omega_j=\omega\) for odd \(j\), zero for even \(j\).
The section classes are
\begin{equation}
 P_j=O+\frac{j^2/2+c_j}{2}F+j\varphi-\omega_j,
 \qquad c_j=\begin{cases}3/2&j\text{ odd},\\0&j\text{ even}.\end{cases}
\label{iv:f47:eq:10}
\end{equation}
For even \(j=2h\) and odd \(j=2h+1\), these expressions
have integral coefficients and square \(-1\); direct pairing
gives \(\varphi^2=-1/2\).
Let \(U\) be translation by \(+G\): it sends
\(O\mapsto G\), \(G\mapsto P_2\), \(F\mapsto F\),
interchanges \(C_0,C_4\) and \(C_1,C_3\), fixes
\(C_2,C_6\), and sends \(C_5\mapsto F-\sum v_jC_j\).
These ten columns satisfy \(U^tQU=Q\); the inverse is
\(Q^{-1}U^tQ\). The suspension matrix is \(T=U^{-b}\),
with inverse \(U^b\).

Set \(J_*=(F-\sum v_jC_j,C_0,\ldots,C_6)\),
\(J_0=F\), and \(J=(J_*,J_0)\). The source exterior
has complex
\begin{equation}
 \begin{gathered}
 C_4=\mathbb Z,\quad C_3=\mathbb Z^2,\quad
 C_2=\mathbb Z^{10},\quad C_1=\mathbb Z^9,\quad C_0=\mathbb Z,\\
 d_4=(1,1)^t,\qquad d_2=J^tQ,\qquad d_3=d_1=0.
 \end{gathered}
\label{iv:f47:eq:11}
\end{equation}
At boundary \(i\) its complex has \(C_3=C_0=\mathbb Z\),
\(C_2=C_1=\mathbb Z^{\operatorname{rank}J_i}\), and \(d_2=J_i^tQJ_i\).
The inclusion is \(J_i\) in degree two, the corresponding
component-coordinate embedding in degree one, the \(i\)-th
coordinate in degree three, and identity in degree zero.
If \(\Pi\) is the component permutation with \(TJ=J\Pi\),
the source actions are \(T,\Pi^{-t}\) in degrees two and one,
and identity in the other degrees. The boundary actions have
the same form with their own component permutation.

The relative source and tube complexes before this cone split
into free even-degree groups. Each summand
\(\operatorname{Hom}(C_j,D_{j+1})\) is zero there. Thus the
degree-one chain-homotopy group is zero, and the functorial
pair cone and its block-diagonal boundary inclusions are the
maps in \hyperref[iv:f46:part:source-chains]{the source-pair paragraph} and \hyperref[iv:f46:part:boundary-maps]{the boundary-map paragraph} of \cref{night:P3F.46},
applied to the present \(J_i,Q,T\).
Taking the suspension cone gives
\[
 d_{{\rm cone},j}=
 \begin{pmatrix}d_j&T_{j-1}-I\\0&-d_{j-1}\end{pmatrix}.
\]
Integral Smith row and column operations on these stated
matrices compute the homology and all induced boundary maps:
for \(d_j\), take its integral kernel basis, express
\(\operatorname{im}d_{j+1}\) in that basis, and take its Smith
quotient. The inverse basis operations give cycle representatives
and quotient projections. Composing those with the displayed
boundary inclusions gives the marked maps used below.

\item The exterior \(W\) has
\[
 H_1(W)=H_3(W)=\mathbb Z^2,\qquad H_4(W)=\mathbb Z,
\]
and \(H_2(W)=\mathbb Z^2\) for \(b=1\), or
\(\mathbb Z/2\oplus\mathbb Z^2\) for \(b=2\).
For each Smith quotient, its integral cycle representative and
projection compose to the identity on the quotient. In degree
one take the two exterior images of \(\alpha_*,\gamma_*\)
as basis. Let \(L_i\) be the oriented source-boundary
three-class; in degree three take the images of \(L_*,F\gamma_*\).
In the Smith coordinates, the degree-one change is the identity
for both pairs. The degree-three change is
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
for \(b=1\), and the identity for \(b=2\). The inverse
of that rotation is
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
These are integral inverse coordinate maps.
The other boundary then has
\[
 \alpha_0\mapsto-\alpha,\quad\gamma_0\mapsto\gamma,
 \qquad L_0\mapsto-N,\quad F\gamma_0\mapsto Z,
\]
where \(\alpha_*\mapsto\alpha\),
\(\gamma_*\mapsto\gamma\), \(L_*\mapsto N\),
\(F\gamma_*\mapsto Z\).
These equalities follow by applying the quotient projections
to the marked source-boundary and invariant-fibre cycles in
\eqref{iv:f47:eq:11}.

\item \textbf{The complete middle maps.}
\phantomsection\label{iv:f47:part:middle-map}
At a reduced starred cap the deck fixes both \(III\) labels.
The primitive source generator \(t_{-R_*}\sigma_*^{p_*}\)
interchanges them: \(b=1\), \(m_*\) is odd, and
\([R_*]=[G']\ne0\) in \(\mathbb Z/2\).
Its coinvariant component generator is \(C_*\), while the
invariant trace is the primitive sum of the two components.
At a reduced \(II\) cap there is one component.
At a good cap the central source is a smooth elliptic fibre,
and transport of the full generic fibre has degree one.

Choose the starred boundary class \(r_*\) with \(F=2r_*\)
at the reduced root and \(F=r_*\) at the good root; take
\(F=r_0\) at the \(II\) boundary. Specialization sends
\(r_i\mapsto C_i\). Write \(s_i\mapsto\kappa_i C_i\),
with arbitrary \(\kappa_*,\kappa_0\in\mathbb Z\).
For \((a,b)=(2,1)\), in domain order
\((r_*,s_*,r_0,s_0)\), the exterior-minus-cap map is
\begin{equation}
 \Omega_2=
 \begin{pmatrix}
 0&-1&0&0\\0&-2&0&1\\
 -1&-\kappa_*&0&0\\0&0&-1&-\kappa_0
 \end{pmatrix}.
\label{iv:f47:eq:12}
\end{equation}
Its inverse sends the target coordinates \((x,y,z,w)\) to
\[
 (\kappa_*x-z,\ -x,\ 2\kappa_0x-\kappa_0y-w,\ y-2x).
\]
Both composites are the identity for every pair of collar integers.

For \((a,b)=(1,2)\), use domain
\((\eta,r_*,s_*,r_0,s_0)\) and target
\((\tau,x,y,C_*,C_0)\), with \(\eta,\tau\) of order two.
The full mixed-group map is
\begin{equation}
 \Omega_2=
 \begin{pmatrix}
 1&1&1&1&0\\0&0&1&0&0\\0&0&1&0&1\\
 0&-1&-\kappa_*&0&0\\0&0&0&-1&-\kappa_0
 \end{pmatrix}.
\label{iv:f47:eq:13}
\end{equation}
The first coordinate is read modulo two. Its inverse, on
\((\tau,x,y,z,w)\), is
\[
 \bigl(\tau+z+w+(\kappa_*-1-\kappa_0)x+\kappa_0y,
       -z-\kappa_*x,\ x,\ \kappa_0x-\kappa_0y-w,\ y-x\bigr),
\]
with first coordinate modulo two. Substitution gives both
identity maps on the mixed groups. Adding twice any integer
to the first target coordinate changes its inverse by twice
the first domain generator. Thus the maps respect the two
order-two relations. The determinants of the displayed
integral lifts are \(1,-1\), respectively.

\item \textbf{The outer gluing maps.}
\phantomsection\label{iv:f47:part:outer-maps}
At the good starred cap, degree-one transport is the identity
on the elliptic lattice. Since \(n_*p_*+m_*g_*=1\),
\(p_*\) is odd. For the order-four central matrix \(V\),
the two possible image lattices are those of \(V-I\) and
\(V^{-1}-I=-V^{-1}(V-I)\). The multiplier \(-V^{-1}\)
has inverse \(-V\), so these image lattices coincide.
The quotient map \([v]\mapsto[v]\) and the same inverse
carry boundary torsion isomorphically to cap torsion.
At a good \(II\) cap the order-six matrix is
\(V_6=\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).
Its primitive powers have exponent \(1\) or \(5\) modulo six,
and
\[
 (V_6-I)^{-1}=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\qquad
 (V_6^5-I)^{-1}=\begin{pmatrix}-1&-1\\1&0\end{pmatrix}.
\]
Thus its elliptic coinvariants are zero.

At the good starred site, write \(\epsilon,\vartheta\)
for the arbitrary torsion path coefficients of
\(\alpha_*,\gamma_*\). In domain order
\((\eta,\alpha_*,\gamma_*,\alpha_0,\gamma_0)\), the full map is
\begin{equation}
 \Omega_1=\begin{pmatrix}
 0&1&0&-1&0\\0&0&1&0&1\\-1&-\epsilon&-\vartheta&0&0\\
 0&n_*&-m_*&0&0\\0&0&0&n_0&-m_0
 \end{pmatrix},
\label{iv:f47:eq:14}
\end{equation}
whose third target coordinate has order two.
Use the domain coordinate
\(\xi=\eta+\epsilon\alpha_*+\vartheta\gamma_*\pmod2\),
with inverse \(\eta=\xi-\epsilon\alpha_*-\vartheta\gamma_*\).
The torsion summand maps by \(\xi\mapsto-\xi\), its own
inverse, and the remaining free block, for both pairs, is
\begin{equation}
 \Omega_1^{\rm free}=\Omega_3=
 \begin{pmatrix}
 1&0&-1&0\\0&1&0&1\\n_*&-m_*&0&0\\0&0&n_0&-m_0
 \end{pmatrix}.
\label{iv:f47:eq:15}
\end{equation}
For degree three the cap row is \((-n_i,m_i)\) on
\((L_i,F\gamma_i)\). The norm-circle projection has those
degrees by \eqref{iv:f47:eq:8}. Its transverse source cycle
specializes to the primitive invariant component sum in the
reduced cases and to the full elliptic fibre with degree one
in the good cases. The source tube retracts to its
two-dimensional central fibre, giving exactly this cap
degree-three group. The exterior markings in the preceding
item therefore give \eqref{iv:f47:eq:15} with its signs.

Here is the full integral change of basis for both matrices.
Choose \(n_*u+m_*v=1\), and put
\(\varpi=n_0u-m_0v\). On the domain use
\[
 (x,y,p,q)\longmapsto
 (x+up-m_*q,\ y-vp-n_*q,\ up-m_*q,\ vp+n_*q),
\]
with inverse
\[
 (a,b,c,d)\longmapsto(a-c,\ b+d,\ n_*c+m_*d,\ -vc+ud).
\]
On the target use
\[
 (x,y,z,w)\longmapsto
 (x,y,z-n_*x+m_*y,\ w-\varpi(z-n_*x+m_*y)),
\]
with inverse \((x,y,p,q)\mapsto(x,y,p+n_*x-m_*y,q+\varpi p)\).
The two unimodular operations turn the matrix into
\(\operatorname{diag}(1,1,1,-D)\).
Consequently its cokernel map and inverse are
\[
 [(x,y,z,w)]\longmapsto[w-\varpi(z-n_*x+m_*y)]\in\mathbb Z/|D|,
 \qquad [a]\longmapsto[(0,0,0,a)].
\]
At \(D=0\) the target is \(\mathbb Z\), and the kernel
is generated by \((-m_*,-n_*,-m_*,n_*)\). These formulas prove
the first three Smith factors are one for the whole stated
range, and both determinants are \(-D\).

The other nonzero gluing maps are
\(\Omega_4=(1,-1)\) and
\(\Omega_0=\left(\begin{smallmatrix}1&1\\-1&0\\0&-1\end{smallmatrix}\right)\).
The first has right inverse \(a\mapsto(a,0)\) and kernel
\(\mathbb Z(1,1)\). The second has cokernel coordinate
\((x,y,z)\mapsto x+y+z\), with inverse
\(a\mapsto[(a,0,0)]\), and is injective.

\textbf{The source fundamental group.}
Let \(v_0\) be the nodal vanishing cycle and let \(A\)
be the \(III^*\) monodromy. Then \(A^2=-I\),
\(\operatorname{tr}A=0\). Writing
\(T_{v_0}=I+v_0\otimes\langle v_0,\cdot\rangle\),
the trace identity is
\[
 \operatorname{tr}(A^{-1}T_{v_0}^{-1})
                  =\langle v_0,Av_0\rangle.
\]
The fibre product relation with the trace-one \(II\) monodromy
gives \(|\langle v_0,Av_0\rangle|=1\).
Writing this pairing as \(d\), the inverse coordinates in
the basis \((v_0,Av_0)\) are
\(w\mapsto(\langle w,Av_0\rangle/d,
\langle v_0,w\rangle/d)\).
The vanishing relation and its conjugate by the starred base
loop therefore kill the full integral elliptic lattice.
The section gives the remaining base-annulus generator.
The suspension induces its identity automorphism, yielding
\(\pi_1(W)=\mathbb Z\alpha\oplus\mathbb Z\gamma\).

\item In a good cap the generic-fibre transport maps the
boundary elliptic lattice onto its full normal elliptic subgroup;
the exterior kills that lattice. Reduced central supports are
simply connected. Van Kampen therefore gives
\[
 \left\langle h_*,h_0\ \middle|\
 h_*^{m_*}=h_0^{m_0},\quad h_*^{n_*}=h_0^{-n_0}\right\rangle.
\]
Choose \(n_*u+m_*v=1\) and put \(\varpi=n_0u-m_0v\).
The relations give \(h_*=h_0^{-\varpi}\). Their remaining
exponents are \(-uD\) and \(vD\). Since
\(\gcd(u,v)=1\), they generate precisely the relation
\(h_0^D=1\). The inverse group maps are
\[
 h_0\longmapsto[1],\quad h_*\longmapsto[-\varpi],
 \qquad [j]\longmapsto h_0^j.
\]
At \(D=0\) these are maps to and from \(\mathbb Z\).

The middle isomorphisms \eqref{iv:f47:eq:12}--\eqref{iv:f47:eq:13},
the integral basis maps for \eqref{iv:f47:eq:15}, and
\(\Omega_4,\Omega_0\) now give every integral orbit group.
For \(D\ne0\), the square outer maps have zero kernel
and cokernel \(\mathbb Z/|D|\), yielding the displayed
groups in degrees one and three and zero in degrees two
and four. At \(D=0\), their kernel and cokernel are
\(\mathbb Z\); the same exact sequence gives one
\(\mathbb Z\) in every degree from zero to five.
The top class comes from \(\ker\Omega_4=\mathbb Z(1,1)\),
and connectedness from \(\operatorname{coker}\Omega_0=\mathbb Z\).
These calculations use the complete source and boundary complexes
above and the integral maps listed in \cref{iv:programs}.

\item For \(D=\pm1\), the orbit is simply connected with
the integral homology of \(S^5\). Hurewicz, Whitehead and
the dimension-five classification used in \cref{night:P3F.41}
give the standard oriented five-sphere.
The only fixed locus is the selected index-one cusp sphere;
its normal charts are \(\mathcal O(-1)^{\oplus2}\) with
weights \((-1,+1)\). Their overlap is
\((u_0,u_1,z)\mapsto(zu_0,zu_1,z^{-1})\), with inverse
\((v_0,v_1,w)\mapsto(wv_0,wv_1,w^{-1})\).
Conjugate the negative-weight coordinate and interchange the
two line coordinates. On the unit equator this gives
\(\operatorname{diag}(z,z^{-1})\), with both circle weights
positive. The inverse reverses the interchange and conjugates
the same coordinate. The resulting \(SU(2)\) clutch and its
nullhomotopy are those of \cref{night:P3F.7}.

For the complement \(P\) of this orbit sphere tube,
Alexander duality gives \(H^*(P;\mathbb Z)=H^*(S^2;\mathbb Z)\).
Its primitive meridian evaluates to one on the circle Euler class.
The integral Gysin sequence therefore gives \(H_*(E)=H_*(S^3)\)
for the free-circle part of \(X\), and the Hopf meridian
makes \(\pi_2(P)\to\pi_1(S^1)\) onto.
The other piece is \(S^2\times D^4\), with boundary
\(S^2\times S^3\). The fixed-tube Mayer--Vietoris maps
are \((1,-1)^t,-1,+1,0\) in degrees zero, two, three
and five. These are the maps in the Hopf-filling part of the proof of
\cref{night:P3K.22}, with the normal identification just displayed.
They give a simply connected integral homology six-sphere;
the dimension-six classification used in \cref{night:P3F.41}
identifies it with the standard oriented \(S^6\).

For every \(D\), the primitive local Hopf meridian kills
the principal-circle kernel. Removing or adjoining the sphere
tube preserves the remaining fundamental group by van Kampen,
because its boundary and the fixed tube are simply connected.
Thus \(\pi_1(X)\to\pi_1(Y)\) is an isomorphism, with
inverse carrying the orbit generator \(h_0\) to the same
remaining total-space generator. For \(D\ne\pm1\) this
group is nontrivial, including \(\mathbb Z\) at zero,
which excludes a sphere.

Finally apply the finite cusp-fan sequence of \cref{night:P3F.35}.
Each step has the common blowup of a curve with normal bundle
\(\mathcal O(-1)\oplus\mathcal O(-1)\), followed by the
two ruling contractions of \(\mathbb P^1\times\mathbb P^1\).
Their inverse maps on the complement identify all cap collars
and are the identity outside the cusp. The integral blowup
decompositions and van Kampen maps preserve integral homology
and fundamental group. The dimension-six classification then
transports the sphere criterion to every permitted fan, with
the source, line and closing maps
\eqref{iv:f47:eq:6}--\eqref{iv:f47:eq:9} unchanged on those
collars.

\end{enumerate}
\end{proof}

\begin{theorem}[Extra caps on the additive cores]\hypertarget{tag-02SQ}{}\label{night:P3F.48}
\StatementRecord{night:P3F.48}{proved}{02SQ}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.39}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3K.19}}
For each additive core constructed in
\cref{night:P3F.36,night:P3F.38,night:P3F.41,night:P3F.42,night:P3F.43,night:P3F.46,night:P3F.47}, add any finite
collection of logarithmic caps at smooth or multiplicative
source values, retaining every marked elliptic, gamma and
delta collar coefficient. Every added cap in a sphere member
has effective order one. This holds for every permitted cusp
fan and retains every order-one clutch.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The source exterior and its involution.}
\phantomsection\label{iv:f48:part:source}
Let \(W_0\) be the mapping torus of \(T=t_{-bG}\) on
the original source with its prescribed additive-core tubes
removed. Here \(b\in\{1,2,3,6\}\). Let \(r\in\{1,2\}\)
be the number of those tubes. The complete source-pair and
mapping-cone maps in the cited constructions give
\begin{equation}
 H_2(W_0;\mathbb Z)=\mathbb Z/b\oplus\mathbb Z^r,
 \qquad H_3(W_0;\mathbb Z)=\mathbb Z^r.
 \label{iv:f48:eq:1}
\end{equation}
At \(b=1\) the first summand is the zero group.
The degree-three basis consists of the common generic-fibre
trace \(F\gamma\) and \(r-1\) source-boundary classes
\(N_i\) at the removed tubes. At \(r=2\) the boundary
relation is \(N_1+N_2=0\). These are the representatives
in the full source cones, with the inclusion maps of \cref{night:P3F.38,night:P3F.39}, \hyperref[iv:f42:part:chains]{the integral source complexes} in \cref{night:P3F.42}, \hyperref[iv:f46:part:source-chains]{the source-pair complex} in \cref{night:P3F.46}, and part~\ref{iv:f47:part:source-chains} of \cref{night:P3F.47}.

\item Define
\[
                         \iota[P,t]=[-P,-t].
\]
Source inversion conjugates \(T\) to \(T^{-1}\), so this
formula respects the mapping-torus relation. It fixes the base,
preserves every chosen tube and reverses the five-dimensional
orientation. We compute its degree-two action from the marked
height decomposition. Over \(\mathbb Q\), the source lattice
has basis \(O,F\), the root components and the Shioda class
\(\phi\), with \(\phi^2=-h(G)\). The complement condition
is the kernel of the intersection map with every removed
component. In this basis it removes the \(O\)-coordinate
and the removed root coordinates, leaving \(F,\phi\) and
the retained root directions. Inversion fixes \(O,F\),
sends \(\phi\) to \(-\phi\), and takes each component
label to its inverse.

At every retained reducible fibre, \(T\) acts transitively
on its multiplicity-one components. For \(d\) components
\(C_0,\ldots,C_{d-1}\), the coinvariant map is
\[
 \sum_j a_jC_j\longmapsto\frac{\sum_j a_j}{d}F,
 \qquad F=\sum_jC_j;
\]
the differences \(C_j-C_0\) generate its kernel, and
\(F\mapsto\sum_jC_j\) is its inverse on the resulting
one-dimensional quotient. This applies to the retained
multiplicative fibres and to the retained \(III\) fibre in
the one-cap \(IV^*\) construction: its two labels are
exchanged for \(b=1,3\). The height formula gives
\(T\phi=\phi-bh(G)F\). Since \(bh(G)\ne0\), the
translation coinvariant kills \(F\), leaving the odd
\(\phi\)-coordinate.

The other \(r-1\) directions in the rational Wang sequence
are traces of base-annulus \(H_1\) classes. Source inversion
fixes those base classes and time reversal negates their traces.
For any rational splitting of that sequence, the total
involution therefore has diagonal blocks \(-1\) and an
off-diagonal block \(C\). Its square has off-diagonal block
\(-2C\), so \(C=0\). Thus
\(\iota=-1\) on \(H_2(W_0;\mathbb Q)\).

\item For a prime \(p\nmid b\), put
\(\Lambda=\mathbb Z_{(p)}\). By \eqref{iv:f48:eq:1},
\(H_2(W_0;\Lambda)\) is free and injects into its
rationalization. Its actual involution is therefore exactly
\(-1\), also at \(p=2\).

\textbf{The ordinary filling comparison.}
\phantomsection\label{iv:f48:part:ordinary}
Remove the additional ordinary tubes from \(W_0\) and call
the exterior \(W\). Write \(U_j\) for those ordinary
tubes and \(E_j=\partial U_j\). Their degree-two groups
over \(\Lambda\) are free. At a multiplicative site the
source Euler pair \((N,c)\) is primitive, because the
translation is transitive on the components. The complete
boundary and cap maps of \cref{night:P3F.39,night:P3F.40}
make the ordinary projections
\(\tau_j:H_2(E_j;\Lambda)\to H_2(U_j;\Lambda)\)
surjective. Their kernels are the three smooth rims
\[
                         a\alpha,\quad e\alpha,\quad\alpha\gamma
\]
and the two multiplicative classes \(R_j,L_j\), respectively.
Here \((a,e)\) is the marked elliptic basis; the letter
\(b\) continues to denote the source translation weight.
Put \(K=\bigoplus_j\ker\tau_j\).

\item The map \(H_3(W;\Lambda)\to H_3(W_0;\Lambda)\)
is onto. Each old \(N_i\) is supported in its additive
boundary collar, disjoint from the new tubes. Place the common
\(F\gamma\) trace over a regular value outside them.
These representatives give the entire basis in
\eqref{iv:f48:eq:1}. Hence the ordinary Mayer--Vietoris
connecting map from \(H_3(W_0;\Lambda)\) to
\(\bigoplus_jH_2(E_j;\Lambda)\) is zero.

\item The next connecting map has source
\(H_2(W_0;\Lambda)\) and image in the ordinary cap
meridian kernels \(\bigoplus_j\Lambda\alpha_j\).
It is equivariant for \(\iota\). Its source is odd and
these base meridians are even, so twice its image is zero.
The target is torsion-free over \(\Lambda\), and the map
vanishes. The ordinary sequence is consequently
\[
 0\longrightarrow\bigoplus_jH_2(E_j;\Lambda)
 \xrightarrow{(f,-\tau)}H_2(W;\Lambda)\oplus
                       \bigoplus_jH_2(U_j;\Lambda)
 \longrightarrow H_2(W_0;\Lambda)\longrightarrow0.
\]
Choose a section \(s\) of the surjection \(\tau\).
The quotient by \((f,-\tau)\) has the explicit maps
\[
 [(w,u)]\longmapsto[w+f(su)]\quad\hbox{in }H_2(W;\Lambda)/f(K),
 \qquad [w]\longmapsto[(w,0)].
\]
For a boundary vector \(v\), the first map changes by
\(f(v-s\tau v)\in f(K)\). The composite in the other
direction differs by \((f(su),-u)\), a boundary image.
The injectivity of \((f,-\tau)\) makes \(f|_K\)
injective. These maps prove the exact sequence
\begin{equation}
 0\longrightarrow K\xrightarrow{f}H_2(W;\Lambda)
 \xrightarrow{\pi}H_2(W_0;\Lambda)\longrightarrow0.
 \label{iv:f48:eq:2}
\end{equation}
They retain each site summand and its integral index.

\item Let \(g(q)\) be a Lie lift of \(-bG(q)\).
For the convention \((P,1)\sim(t_gP,0)\), the local
product map and inverse are
\begin{equation}
 (x,y,t)\longmapsto[x+y\tau(q)-t g(q),t],\qquad
 [P,t]\longmapsto(P+t g(q),t),
 \label{iv:f48:eq:3}
\end{equation}
where the first inverse coordinate is expressed in the elliptic
basis \((1,\tau(q))\). At \(t=1\), translation by
\(g\) sends \(x+y\tau-g\) to \(x+y\tau\), giving
the stated closing. In product coordinates \(\iota\) is
\((x,y,t)\mapsto(-x,-y,-t)\), while \(\alpha\) is fixed.
Thus the smooth rims are odd and the three core classes
\(ae,a\gamma,e\gamma\) are even.

On a Tate sector the continuation of \(g\) is \(g+c\).
The continuation matrix on \((x,y,t)\) and its inverse are
\[
 J=\begin{pmatrix}1&N&-c\\0&1&0\\0&0&1\end{pmatrix},
 \qquad J^{-1}=\begin{pmatrix}1&-N&c\\0&1&0\\0&0&1\end{pmatrix}.
\]
Both commute with the product minus identity. The physical
\(c\) of \cref{night:P3F.40} is precisely this continuation
integer, the negative of the component integer of \(+bG\).
The marked classes \(z,B\) there are even, and \(R,L\)
are odd. All these involution maps are defined on the ordinary
source, tubes and boundary collars.

\item Both ends of \eqref{iv:f48:eq:2} are free and odd.
For any \(\Lambda\)-linear splitting, the involution matrix
and its square are
\[
 \begin{pmatrix}-I&C\\0&-I\end{pmatrix},\qquad
 \begin{pmatrix}I&-2C\\0&I\end{pmatrix}.
\]
The square equals the identity and \(\Lambda\) has no
two-torsion, so \(C=0\). Thus \(H_2(W;\Lambda)\)
is free and odd. Equivariance sends an even boundary core
class to an element whose double is zero; that image is zero.
This proves the required vanishing also for \(\Lambda=\mathbb Z_{(2)}\).

\textbf{The additive-core quotient.}
\phantomsection\label{iv:f48:part:core-quotient}
The old additive-core middle map \(\theta\) is an integral
isomorphism for every collar coefficient in the cited
constructions. Let \(\eta\) be the same old boundary map
into \(H_2(W;\Lambda)\) and the old cap groups. Then
\((\pi\oplus1)\eta=\theta\), by the ordinary inclusion.
The quotient by the image of \(\eta\) is explicitly
\[
 [(w,c)]\longmapsto(w,c)-\eta\theta^{-1}(\pi w,c)\in K,
 \qquad k\longmapsto[(k,0)].
\]
The first map kills \(\eta\) and restricts to the identity
on \(K\); its other composite differs by the displayed
\(\eta\)-image. Extend both maps by the identity on the
new replacement-cap groups. This leaves exactly \(K\)
and those new cap groups. Every old collar remains in
\(\eta\) and \(\theta^{-1}\); the quotient holds for
all values of the old signed Seifert determinant.

\item \textbf{A smooth added cap.}
\phantomsection\label{iv:f48:part:smooth}
Write its full primitive meridian as
\[
 \mu=m\alpha+n\gamma+h a+k e,\qquad\gcd(m,n)=1.
\]
Choose \(u,v\in\mathbb Z\) with \(um+vn=1\), and put
\(\eta=-v\alpha+u\gamma\). The basis
\((a,e,\mu,\eta)\) has determinant one. In the original
\((a,e,\alpha,\gamma)\) coordinates its inverse sends
\((X,Y,Z,T)\) to
\[
 (X-h(uZ+vT),\ Y-k(uZ+vT),\ uZ+vT,\ -nZ+mT).
\]
The cap degree-one quotient deletes precisely the third
coordinate in this basis, with section
\((x,y,t)\mapsto xa+ye+t\eta\). Its exterior square is
the cap degree-two map, with kernel \(\mu\wedge H_1(E)\).
This is the full smooth source map of \cref{night:P3F.39}
in the present letters and marked collar basis.

After the even exterior core columns have vanished, the
rim projections of \(-\mu\wedge a,-\mu\wedge e,
\mu\wedge\gamma,-\mu\wedge\alpha\) form
\begin{equation}
 M=\begin{pmatrix}m&0&0&-h\\0&m&0&-k\\0&0&m&n\end{pmatrix}.
 \label{iv:f48:eq:4}
\end{equation}
Surjectivity of the cap map and the ordinary quotient maps
above identify its full local cokernel with
\(\Lambda^3/\operatorname{im}M\). For \(p\mid m\),
\(n\) is a unit in \(\Lambda\). The row maps
\[
 U=\begin{pmatrix}1&0&h/n\\0&1&k/n\\0&0&1/n\end{pmatrix},
 \qquad U^{-1}=\begin{pmatrix}1&0&-h\\0&1&-k\\0&0&n\end{pmatrix}
\]
send \((-h,-k,n)\) to the third standard vector and
preserve \(m\Lambda^3\) in both directions. The resulting
cokernel isomorphism and inverse are
\[
 [(x,y,z)]\longmapsto([x+hz/n],[y+kz/n])\in(\Lambda/m\Lambda)^2,
 \qquad([s],[t])\longmapsto[(s,t,0)].
\]
The two composites differ by
\((z/n)(-h,-k,n)\) and by vectors in \(m\Lambda^3\),
which are precisely the displayed image generators.

\item \textbf{A multiplicative added cap.}
\phantomsection\label{iv:f48:part:multiplicative}
Use the marked basis \((z,R,B,L)\) of \cref{night:P3F.40},
with \(zL=RB=1\) and zero self-pairings. The dictionary
fixes its source, base, \(\gamma\), Tate integers \(N,c,j\)
and complete collar coefficients. Its \(z,B\) exterior
columns are zero by the involution calculation, and \(R,L\)
are the independent ordinary kernel at this site. Put
\(A=Nj-cn\). The full cap map has rows
\[
 \begin{pmatrix}m&-A&s&t\\0&0&m&A\end{pmatrix}.
\]
The isotropic-kernel equation is \(mt=As\), and component
transitivity gives \(\gcd(m,A)=1\). Bezout for \(m,A\)
therefore gives \(s=md,t=Ad\) with \(d\in\mathbb Z\).
In the cap target basis \((C,T)\), replace the second
generator by \(T+dC\). Its coordinate map and inverse are
\(\left(\begin{smallmatrix}1&-d\\0&1\end{smallmatrix}\right)\)
and \(\left(\begin{smallmatrix}1&d\\0&1\end{smallmatrix}\right)\).
The cap rows become
\begin{equation}
 \begin{pmatrix}m&-A&0&0\\0&0&m&A\end{pmatrix}.
 \label{iv:f48:eq:5}
\end{equation}
Together with the exterior \(R,L\) rows, the complete
Mayer--Vietoris block is
\[
 D=\begin{pmatrix}
 0&1&0&0\\0&0&0&1\\-m&A&0&0\\0&0&-m&-A
 \end{pmatrix}.
\]
Let \(P\) be the column permutation to \((R,L,z,B)\).
Let \(V\) subtract \(A\) times the first row from the
third and add \(A\) times the second row to the fourth.
Then \(VDP=\operatorname{diag}(1,1,-m,-m)\);
\(P^{-1}=P^t\), and \(V^{-1}\) reverses the two
stated row additions. The cokernel maps are
\[
 [(x,y,z,w)]\longmapsto([z-Ax],[w+Ay]),\qquad
 ([s],[t])\longmapsto[(0,0,s,t)].
\]
When the first map vanishes, its source vector has boundary
preimage
\[
 ((Ax-z)/m,\ x,\ (-Ay-w)/m,\ y)
\]
in the original \((z,R,B,L)\) basis. These formulas prove
that its local cokernel is \((\Lambda/m\Lambda)^2\),
retaining the complete target change and collar data.

\item The site kernels in \eqref{iv:f48:eq:2} form a
direct sum. The additive-core quotient restricts to the
identity on that sum, so the local blocks occupy independent
summands. Every prime divisor \(p\nmid b\) of a new
effective order contributes a nonzero local cokernel.
The full Mayer--Vietoris sequence injects this cokernel into
the degree-two homology of the closed orbit.

For a sphere member, this orbit has \(\pi_1=0\) and
\(H_2=0\). Here is the geometric map relating that fact
to every fan in the statement. The common blowup and the two
ruling contractions of \cref{night:P3F.35} are the identity
off the selected cusp. Their complement identifications and
inverse ruling maps preserve the fundamental group and
integral homology and transport a sphere member to the
vertical fan. The smooth homotopy-six-sphere identification
there is the one in the cited additive-core constructions.
At the vertical fan the single fixed sphere has normal
charts \(\mathcal O(-1)^{\oplus2}\) and physical weights
\((-1,+1)\). The fibre conjugation and coordinate interchange
in the proof of \cref{night:P3F.39} give the exact
positive-weight Hopf chart and its inverse; the normal overlap
is the same degree-zero real clutch. The full maps of
\cref{night:P3F.7} therefore give the orbit \(S^5\).
The additional caps have free physical circle action by their
primitive contracting generator, so they add no fixed stratum.
The preceding nonzero cokernel is impossible for this orbit.

\textbf{The prime restriction.}
\phantomsection\label{iv:f48:part:primes}
Quotient the orbit group by its normal elliptic generators,
and retain the marked base meridians and gamma generator.
The resulting abelian presentation has relations
\begin{equation}
 m_i\alpha_i+n_i\gamma=0,\qquad
 \sum_i\alpha_i+b_0\gamma=0,
 \label{iv:f48:eq:6}
\end{equation}
where \(b_0\) is the integral base framing. The elliptic
path terms vanish under this quotient, and the delta path
terms vanish under the physical circle quotient that defines
the orbit. The gamma marking is unchanged.

Suppose a prime \(p\) divides at least two effective
orders. Primitivity of each pair makes its \(n_i\) a
unit modulo \(p\), so the corresponding relation forces
\(\gamma=0\). Every meridian with \(p\nmid m_i\)
is then zero. Assign values \(1,-1\) to two distinct
meridians whose orders are divisible by \(p\), and zero
to every other meridian and to \(\gamma\). This defines
a surjection of the displayed presentation onto
\(\mathbb F_p\), including at \(p=2\). It respects the
retained \(b_0\) term because \(\gamma=0\).
A sphere member has trivial orbit fundamental group, so its
effective orders are pairwise coprime.

\item Every prime divisor of \(b\) occurs in a required
old cap order of the listed cores. At \(b=2\), the
quadratic \(I_1^*\) order is even, or the good
\(III\) or \(III^*\) order is divisible by four.
At \(b=3\), the good \(IV\) or \(IV^*\) order is
divisible by three. At \(b=6\), both primes occur in
the \(I_1^*\)/good-\(IV\) pair or the
good-\(IV^*\)/good-\(III\) pair. At \(b=1\) there
is no prime divisor to check. These are exactly the root
domains in \cref{night:P3F.36,night:P3F.38,night:P3F.41,night:P3F.42,night:P3F.43,night:P3F.46,night:P3F.47}.
Pairwise coprimality therefore makes any prime divisor of a
new effective order prime to \(b\). The localized
cokernel argument applies to that prime and contradicts the
sphere orbit. Every added effective order is one.

\item The primitive effective pair is obtained by the
full finite-kernel maps of \cref{night:P3K.19}.
At a smooth root with kernel order \(\ell\), its invariant
source and line coordinates give
\[
 (\xi,z,w)\longmapsto(\xi,u=z^\ell,w),\qquad
 (\xi,u,w)\longmapsto(\xi,z=u^{1/\ell},w)
\]
on the prescribed punctured sheet with its retained deck action.
Their pullback is the original root source and line; the
invariant line frame retains every remaining collar factor.
The resulting arrows obey
\(\bar A=\bar H^{n/\ell}\), \(\bar B=\bar H^{m/\ell}\)
and \(q=u^{m/\ell}\). At a singular reduced root the same
component/ramification and fixed-germ calculation gives
\(\ell=1\). Thus all effective pairs used above have the
specified source-and-line quotient and inverse transport.
The common blowup and ruling maps already applied in
\cref{night:P3F.35} fix every additional cap site and its
collar. The conclusion consequently holds for every permitted
fan and retains every order-one clutch.

\item The integral maps \eqref{iv:f48:eq:2}--\eqref{iv:f48:eq:5}
give the obstruction for every parameter in the statement.
Their source inputs are the full negative-translation cone
involutions and the marked boundary maps. The computations
listed in \cref{iv:programs} retain those input identities,
the complete localized row and column operations, and the
involution-extension equation.

\end{enumerate}
\end{proof}

\begin{theorem}[Affine conjugacy on the starred and type-IV roots]\hypertarget{tag-02SR}{}\label{night:P3F.49}
\StatementRecord{night:P3F.49}{proved}{02SR}{\SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3K.15}}
At the quadratic \(I_1^*\) root and the good or reduced
\(IV\) roots of \cref{night:P3F.36,night:P3F.38}, every
extending affine source norm solution with the prescribed
canonical deck and permitted transitive central component action
is conjugate to the constructed solution by an extending
translation commuting with the suspension. This conjugacy lifts
to an invertible map of the specified multidegree-zero root line.
After that lift, the remaining line norm solution differs by a
retained finite delta character. The comparison carries every
outer source and line collar coefficient.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The translation equation.}
\phantomsection\label{iv:f49:part:translation}
Let \(\sigma\) be the canonical order-\(m\) root deck,
covering \(z\mapsto\zeta_mz\). Write the constructed and
given source maps as
\[
 A_0=t_{R_0}\sigma,\qquad A=t_R\sigma,\qquad
 A^m=A_0^m=t_{-nQ}.
\]
The sections \(R,R_0\) lie in the smooth N\'eron group.
The induced action on a section \(T\) is
\[
 (\sigma T)(z)=\sigma_{\zeta_m^{-1}z}
                         \bigl(T(\zeta_m^{-1}z)\bigr),
 \qquad \sigma t_T\sigma^{-1}=t_{\sigma T}.
\]
Thus, with the group law written additively,
\begin{equation}
 S=R-R_0,\qquad
 \operatorname{Nm}_{\sigma}(S)=\sum_{j=0}^{m-1}\sigma^jS=0.
 \label{iv:f49:eq:1}
\end{equation}
The base-preserving translation and its inverse are
\(t_T(P,z)=(P+T(z),z)\) and
\(t_T^{-1}(P,z)=(P-T(z),z)\). Their conjugation changes
the target section \(R_0\) to \(R_0+(1-\sigma)T\).
We solve \((1-\sigma)T=S\) over the whole root disc.

\item \textbf{The three central equations.}
\phantomsection\label{iv:f49:part:central}
For a good \(IV\) root, \(m=3\ell\), and the central
curve is \(E_0:Y^2=X^3+g(0)\), with \(g(0)\ne0\).
Its deck is \((X,Y)\mapsto(\zeta_3X,Y)\), as in
\cref{night:P3F.38}. The kernel of \(1-\sigma\)
consists of \(O,(0,\sqrt{g(0)}),(0,-\sqrt{g(0)})\).
Its derivative is nonzero, so it is the degree-three isogeny
onto \(E_0\). Equivalently, it induces an isomorphism
\(E_0/E_0^{\sigma}\to E_0\), whose inverse sends a point
to the class of any of its three preimages. Choose one
preimage \(P\) of \(S_0\). The smooth group submersion
extends \(P\) to a holomorphic section \(V\) after
shrinking the disc.

\item For a reduced \(IV\) root, write \(m=3\ell+1\).
The deck fixes the component group \(\mathbb Z/3\), so
\eqref{iv:f49:eq:1} puts \(S_0\) in its additive identity
component. The central normalization coordinate \(-X/Y\)
on that component has deck multiplier
\(\lambda=\zeta_m^{\ell}\), from the full root map
in \cref{night:P3F.38}. For \(\ell\ge1\),
\(\gcd(\ell,3\ell+1)=1\), so \(\lambda\ne1\),
and the central solution is \(P=S_0/(1-\lambda)\).
Its inverse under \(1-\sigma\) is multiplication by
\(1-\lambda\). At \(\ell=0\), the order is one,
the norm equation gives \(S=0\), and take \(P=0\).
Extend \(P\) to a holomorphic section \(V\) in the
identity component of the smooth group near the centre.

\item At the quadratic starred root \(m=2\), both source
maps exchange the two \(I_2\) components. Their translation
components are therefore odd, and their difference lies in the
identity component \(\mathbb C^*\). On this group
\(\sigma\) is inversion. In multiplicative coordinates
the map \(1-\sigma\) is \(P\mapsto P^2\), with kernel
\(\{1,-1\}\). The induced map
\(\mathbb C^*/\{1,-1\}\to\mathbb C^*\) has inverse
sending \(S_0\) to the class of either square root.
Choose one such \(P\) and extend it as an identity-component
section \(V\). This preserves the required transitive
component class of both affine maps.

\item \textbf{The analytic correction and its extension.}
\phantomsection\label{iv:f49:part:extension}
The residual section \(S-(1-\sigma)V\) has zero central
value and zero norm: the norm of \((1-\sigma)V\) is
\((1-\sigma^m)V=0\). Take its fibrewise logarithm \(s\)
in an analytic group neighbourhood of the identity. The logarithm
and exponential are inverse there and intertwine \(\sigma\)
with its differential action on the Lie line, including the finite
base rotation. After shrinking to a rotation-invariant disc,
all the finitely many translates of \(s\) and their sum lie
in the exponential's injectivity neighbourhood. The exponential
of that sum is the residual group norm, so
\(\sum_j\sigma^js=0\). Define
\begin{equation}
 t=-\frac1m\sum_{j=0}^{m-1}j\sigma^js,
 \qquad (1-\sigma)t=s-\frac1m\sum_{j=0}^{m-1}\sigma^js=s.
 \label{iv:f49:eq:2}
\end{equation}
The identity follows by subtracting the two finite sums and
using \(\sigma^m=1\). Put \(T=V+\exp(t)\) in the
N\'eron group. Exponential equivariance gives
\((1-\sigma)T=S\), and the complete source maps satisfy
\begin{equation}
 t_TA_0t_T^{-1}=A,\qquad
 t_Tt_{-Q}=t_{-Q}t_T.
 \label{iv:f49:eq:3}
\end{equation}
The first identity is the target-section calculation in
item~1; the second is commutativity of translations in each
fibre. Their inverse transport is conjugation by \(t_{-T}\).

These maps extend on the minimal root surfaces. On the good
root this is the smooth elliptic group action. On \(I_2\),
the identity-component section is a N\'eron unit. In the
resolved Tate charts the node equations are \(xy=z\epsilon(z)\),
with their nonvanishing period units retained. Its action is
\((x,y,z)\mapsto(u(z)x,u(z)^{-1}y,z)\), with inverse
obtained by interchanging \(u\) and \(u^{-1}\).
The full Tate unit remains in this map.

For the reduced \(IV\) root, use the equation of
\cref{night:P3F.38}, with
\(a(z)=z^{2\ell+2}f(z^m)\) and \(b(z)=z^2g(z^m)\).
The invariant vector field on
\(Y^2=X^3+a(z)X+b(z)\) is
\(2Y\partial_X+(3X^2+a(z))\partial_Y\).
In the resolving charts \(X=zu,Y=zv\) and
\(z=Xw,Y=X\nu\), its lifts are respectively
\[
 2v\partial_u+\bigl(3zu^2+z^{2\ell+1}f(z^m)\bigr)\partial_v,
\]
\[
 2X\nu\partial_X-2w\nu\partial_w+
 \bigl(3X+X^{2\ell+1}w^{2\ell+2}f((Xw)^m)-2\nu^2\bigr)\partial_\nu.
\]
Their overlap is \(u=w^{-1},v=\nu/w,z=Xw\), with
inverse \(X=zu,w=u^{-1},\nu=v/u\). The displayed
vector fields agree under these maps. They are holomorphic and preserve the
resolved equation and the base. Their flow gives translation
by the identity-component Lie parameter; its inverse is the
flow with the negative parameter. The central identity group
is additive, so a local logarithm of the section \(T\)
exists near its central value. Subdivide its bounded time
parameter into finitely many small steps on the compact
central fibre. These two displayed vector fields then give
the extending translation and its inverse on a smaller root
neighbourhood. On the smooth locus they are the original
N\'eron translations, so the maps agree throughout.

\item \textbf{The Tate unit and the four moved centres.}
\phantomsection\label{iv:f49:part:tate}
In the quadratic boundary marking write
\[
\begin{gathered}
A(Z,z)=(R(z)/Z,-z),\quad R(z)=z w(z),\\
A_0(Z,z)=(R_0(z)/Z,-z),\quad R_0(z)=z w_0(z).
\end{gathered}
\]
Their squares multiply \(Z\) by \(R(-z)/R(z)\) and
\(R_0(-z)/R_0(z)\), respectively. Equality of the full
norms therefore makes \(w/w_0\) an even nowhere-zero unit.
Choose either analytic square root \(U\) on the \(z^2\)
disc. The complete conjugacy and inverse are
\begin{equation}
 \begin{gathered}
 C_U(Z,z)=(U(z)Z,z),\qquad C_U^{-1}(Z,z)=(U(z)^{-1}Z,z),\\
 C_UA_0C_U^{-1}=A,\qquad
 U(z)U(-z)R_0(z)=R(z),\qquad U^2=w/w_0.
 \end{gathered}
 \label{iv:f49:eq:4}
\end{equation}
This identity retains the full analytic units and both root
choices. The map commutes with the full source suspension,
whose Tate action is multiplication by its specified unit.
Let \(W\) be the section represented by \(U\). The
displayed equation gives \((1-\sigma)W=S\), so
\(W-T\) is deck-invariant. Translation by \(W-T\)
commutes with \(A_0\) and the suspension, with inverse
translation by \(T-W\). Thus choose \(T=W\) in this
quadratic sector; the same conjugacy equation holds and
\(C_U=t_T\).

\phantomsection\label{iv:f49:part:moved-centres}
Let \(K\) be the four canonical inversion centres of
\cref{night:P3F.36}. The source isomorphism induces
\[
 \widehat C_U:\operatorname{Bl}_{K}S'
             \longrightarrow\operatorname{Bl}_{C_U(K)}S'.
\]
Here are its local maps and inverses. In a multiplicative
component coordinate \(r\) centred at \(r=a,z=0\), put
\(x=r-a\), \(y=r'-U(0)a\) and
\(v(z)=a(U(z)-U(0))/z\). This last function is holomorphic.
Then \(y=U(z)x+zv(z)\). On the blowup,
\[
 ((x,z),[X:Z])\longmapsto
 ((U(z)x+zv(z),z),[U(z)X+v(z)Z:Z]),
\]
with inverse
\[
 ((y,z),[Y:Z])\longmapsto
 (((y-zv(z))/U(z),z),[(Y-v(z)Z)/U(z):Z]).
\]
The projective-coordinate matrix has determinant \(U(z)\),
a unit. In the \(z\)-chart these maps are
\(x/z\mapsto U(z)x/z+v(z)\) and
\(y/z\mapsto(y/z-v(z))/U(z)\); the homogeneous formulas
also cover the other chart. They map each exceptional curve
to its corresponding moved exceptional curve.

Write \(\beta_0,\beta_1\) for the two blowdowns and
\(\pi_0\) for the original quotient map. Set
\(\pi_1=\pi_0\widehat C_U^{-1}\) and transport the deck
to \(\widehat C_U\sigma\widehat C_U^{-1}\).
The identities \(\beta_1\widehat C_U=C_U\beta_0\)
and \(\pi_1\widehat C_U=\pi_0\) give the complete
source diagram, with inverse \(\widehat C_U^{-1}\).
For \(N_1=(C_U^{-1})^*N\), the full comparison
\eqref{iv:f36:eq:1} transports to
\[
 \beta_1^*N_1=\pi_1^*M\otimes
          \mathcal O(\widehat C_U(E_0)+\widehat C_U(E_1)).
\]
Every Cartier generator, its reciprocal and every unit are
transported by composition with \(\widehat C_U^{-1}\).
Thus both exceptional coefficients remain one at their
respective moved centres.

\textbf{The complete line lift.}
\phantomsection\label{iv:f49:part:line}
Let \(N\) be the specified root line, including
\eqref{iv:f36:eq:1} at the star, the full reduced-IV
vertical factor and the good-IV correction
\eqref{iv:f38:eq:1}. Translation preserves its degree-zero
generic Picard point. Apply the proper-direct-image and
vertical-degree maps of \cref{night:P3K.15} to
\(t_T^*N\otimes N^{-1}\). A generator of the rank-one
direct image evaluates to a meromorphic Hom section with
vertical divisor \(kF\). The fibre is reduced, so
\(F=(z=0)\). Multiplication by the reciprocal divisor
factor gives an invertible line map covering \(t_T\).
If \(e(P,z)\) is the evaluation coefficient and \(u(z)\)
the retained nonvanishing base factor, its full coefficient
in the Cartier frames is \(u(z)z^{-k}e(P,z)\).
Its inverse has the reciprocal factor at the recovered source
point. These coefficients are units in the paired holomorphic
line frames.
In any paired source and target frames write the result as
\[
 L(P,z,w)=(P+T(z),z,\ell(P,z)w),\qquad
 L^{-1}(P,z,w)=(P-T(z),z,\ell(P-T(z),z)^{-1}w).
\]
Both composites are the identity. In the quadratic sector the
base-preserving identification of the transported line is
\[
 (N_1)_P=N_{P-T(z)}\xrightarrow{\ L_{P-T(z)}\ }N_P,
 \qquad N_P\xrightarrow{\ L^{-1}_P\ }N_{P-T(z)}.
\]
These typed maps carry the full outer phase.

\item The lift \(L\) commutes with the specified
suspension \(B\). On a smooth fibre represent the
degree-zero punctured line as
\((\mathbb C\times\mathbb C^*)/\Lambda\), with
\((x,w)\sim(x+\lambda,\rho(\lambda)w)\) for its full
constant period character \(\rho\). A translation lift has
the form \((x,w)\mapsto(x+t,cw)\); its inverse is
\((x,w)\mapsto(x-t,c^{-1}w)\). This descends because
both maps commute with every displayed period transformation.
For \(L\) and \(B\), their two compositions are
\((x+t-q,c_Lc_Bw)\) and \((x-q+t,c_Bc_Lw)\),
which agree. Any other lift differs by a base scalar, also
commuting with these base-preserving translations.
Thus \([L,B]=1\) on every smooth fibre and, by the
extending line maps, on the root neighbourhood.

\item \textbf{The remaining finite phase.}
\phantomsection\label{iv:f49:part:phase}
Let \(J\) be the constructed line lift of \(A_0\) and
\(H\) the given line lift of \(A\), with
\(J^m=H^m=B^n\). Put \(C=LJL^{-1}\).
Then \(C\) and \(H\) cover the same source map,
and \(C^m=B^n\) by the commutation just proved.
Their ratio is a holomorphic base unit: on each compact
connected source fibre their invertible coefficient ratio is
constant, and the proper direct image of the structure sheaf
is the base structure sheaf. Define \(f\) by
\(H=m_f C\), where \(m_f\) multiplies in the target
fibre. Conjugation by a base scalar \(b\) has target ratio
\(b(z)/b(\zeta_m^{-1}z)\). Iteration therefore gives
\begin{equation}
 \prod_{j=0}^{m-1}f(\zeta_m^jz)=1.
 \label{iv:f49:eq:5}
\end{equation}

Put \(\chi=f(0)\); then \(\chi^m=1\). Choose
the logarithm \(g=\log(f/\chi)\) with \(g(0)=0\).
Its sum over the deck orbit is in \(2\pi i\mathbb Z\)
and vanishes at the centre, so that sum is zero on the disc.
On scalar functions use \((\sigma g)(z)=g(\zeta_m^{-1}z)\).
The same finite operator as in \eqref{iv:f49:eq:2} gives
\[
 d=-\frac1m\sum_{j=0}^{m-1}j\sigma^jg,\qquad
 b=e^d,\qquad \frac{b(z)}{b(\zeta_m^{-1}z)}=e^{g(z)}.
\]
The complete comparison and inverse transport are
\[
 H=\chi\,m_b LJL^{-1}m_b^{-1},\qquad
 J=L^{-1}m_b^{-1}\chi^{-1}H m_bL.
\]
Every scalar in these arrows is evaluated in its displayed
source or target fibre. At \(m=2\), \(g\) is odd,
\(d=g/2\), and \(b(z)/b(-z)=e^{g(z)}\).
The remaining constant \(\chi\) is the retained finite
delta character of the cap.

\item Put \(\Theta=m_bL\), with
\(\Theta^{-1}=L^{-1}m_b^{-1}\). For an outer line
collar arrow \(F\) into the constructed root line, the
comparison carries it to \(\Theta F\), with inverse
\(F^{-1}\Theta^{-1}\). Its source translation, complete
Cartier coefficient, unit and phase remain in this composite.
The full degree-two maps in
\cref{night:P3F.36,night:P3F.38} retain their corresponding
actual coefficients \(c,\kappa\) under this transport.
Each map covers the identity of the base disc, so it preserves
the chosen cap site. The finite norm operator, central
squaring and full quadratic unit identities used above are
the exact calculations listed in \cref{iv:programs}.

\end{enumerate}
\end{proof}

\begin{theorem}[Inverse action and parameter reversal]\hypertarget{tag-02ST}{}\label{night:P3F.50}
\StatementRecord{night:P3F.50}{proved}{02ST}{\SeriesRef{iv:correction:P3K.23}}
Every sphere family obtained from a rational elliptic source with
Mordell--Weil group \(\mathbb Z\) in the uniformly expanding case
of \cite[Remark~8.5, p.~24, arXiv v1]{Engel2026}
has the following exact inverse-action comparison.
The parameter map \(\mu=\lambda^{-1}\), the identity on the original
line complement, the unchanged root-cap groups and the identity on
the same physical Mumford charts give a biholomorphic contracting
family. Its cap norms and base framing are
\(n_i^\vee=-n_i\) and \(b_0^\vee=-b_0\).
For a counterclockwise large-\(\lambda\) scalar circle, its return is
the inverse of the positive small-\(\mu\) return:
\[
 [\Phi_{\lambda,+}]=-[\Phi_{\mu,+}]\quad\hbox{in }\Theta_7.
\]
On the reference products in \hyperref[iv:k23:part:products]{the local-product and parameter-clutch paragraph} of
\cref{night:P3K.23} the transported individual characteristic
pair and relative integers are negated as well.
The physical fan and line circle are retained.
The same statement holds on each specified root-parameter cover;
no additional shorter-loop descent is asserted.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The full inverse line arrow.}
\phantomsection\label{iv:f50:part:line-inverse}
Keep the marked rational elliptic source and the full meromorphic
linearization in the cited remark, with its chosen source section,
vertical divisors and scalar coordinate.

Let \(\pi:S\to\mathbb P^1\) be the marked source, let \(M\) be its
actual line, and put \(S^\circ=S\setminus\pi^{-1}E\). Write
\(B_\lambda=\lambda B_0\) for the expanding automorphism of
\(M^{\times}|_{S^\circ}\), where \(B_0\) covers a translation \(t\).
The zero/pole assertion in the remark means that its actual
meromorphic line map has poles along the whole inverse image of
the effective base divisor \(E\). Define
\begin{equation}
 \mu=\lambda^{-1},\qquad
 B^\vee_\mu=B_\lambda^{-1}=\mu B_0^{-1}.
\label{iv:f50:eq:EX.1}
\end{equation}
The inverse covers \(t^{-1}\). Since \(t\) is over the source base,
the divisor of \(B_0^{-1}\) is the whole zero divisor \(\pi^{-1}E\).
In chosen local line frames, write the entire coefficient as
\[
 B_0(p,v)=(t(p),b(p)v),\qquad
 B_0^{-1}(p,v)=\left(t^{-1}(p),b(t^{-1}(p))^{-1}v\right).
\]
The recovered source point in the reciprocal makes both composites
the identity. Near a component of \(E\) with multiplicity \(e\),
write \(b(p)=q^{-e}u(p,q)\), with \(u\) nowhere zero.
Since \(q(t(p))=q(p)\), the inverse coefficient is exactly
\(q^e u(t^{-1}(p),q)^{-1}\). These are inverse meromorphic
line arrows, with the displayed Cartier shifts at the pole and zero
divisors, and holomorphic inverse automorphisms on the stated line
complement. The inverse is the contracting construction with its
full unit retained.

\paragraph{The quotient family and complete cap groups.}
\phantomsection\label{iv:f50:part:quotient-caps}

For every permitted scalar and every point of the line complement,
\begin{equation}
 \langle B_\lambda\rangle=\langle B^\vee_{\lambda^{-1}}\rangle.
\label{iv:f50:eq:EX.2}
\end{equation}
Consequently
\begin{equation}
 (\lambda,[v])\longmapsto(\lambda^{-1},[v])
\label{iv:f50:eq:EX.3}
\end{equation}
is a biholomorphism from the expanding quotient family over
\(\{|\lambda|>R\}\) to the pullback of the contracting quotient
family over \(\{0<|\mu|<R^{-1}\}\). Its inverse has the identical
coordinate formula. It preserves the actual associated line
circle and every marked source base point.

Retain an actual cap on the source root \(q=z^m\), with commuting
line maps \(A_\lambda,B_\lambda\) satisfying
\[
 A_\lambda^m=B_\lambda^n,\qquad \gcd(m,n)=1.
\]
Set \(A^\vee_\mu=A_{\mu^{-1}}\), \(n^\vee=-n\). Then, as literal
maps of the same root line,
\begin{equation}
 (A^\vee_\mu)^m=(B^\vee_\mu)^{n^\vee},\qquad
 \langle A^\vee_\mu,B^\vee_\mu\rangle
       =\langle A_{\mu^{-1}},B_{\mu^{-1}}\rangle.
\label{iv:f50:eq:EX.4}
\end{equation}
The root source, its resolved components, its line, all finite
characters, and its divisor comparison diagrams are unchanged by
this identity. It gives inverse holomorphic maps on the cap
quotients and the same map on their outer collars. In particular
it retains their full nonreduced fibre structure and their
integral boundary maps. The exponent-lattice comparison is
\((j,k)\mapsto(j,-k)\), with the same inverse. For
\(nu+mv=1\), set \(H=A_\lambda^uB_\lambda^v\).
The corresponding Bezout pair for \((m,-n)\) is \((-u,v)\),
so the new primitive generator is exactly
\[
 H^\vee=(A^\vee)^{-u}(B^\vee)^v=H^{-1}.
\]
This gives both norm-shell identifications on the same root line,
including every original source and line coefficient.

In the actual outward-period convention
\(\gamma_{\rm out}=B_\lambda^{-1}\), the new outward period is
\[
 \gamma_{\rm out}^\vee=(B^\vee_\mu)^{-1}
             =B_\lambda=-\gamma_{\rm out}
\]
in the additive integral period notation. The source meridian
\(\alpha\) and the positive line circle \(\delta\) are retained.
Thus the marked killed meridian has the exact expression
\begin{equation}
 m\alpha+n\gamma_{\rm out}
       =m\alpha+n^\vee\gamma_{\rm out}^\vee.
\label{iv:f50:eq:EX.5}
\end{equation}
The identity also retains the signed norm at an order-one site.
For a fixed base framing
\(\sum\alpha_i+b_0\gamma_{\rm out}=0\), its new coefficient is
\(b_0^\vee=-b_0\). In the ordered period coordinates
\((\alpha_1,\ldots,\alpha_r,\gamma_{\rm out})\), let
\(R\) have rows \(m_i\alpha_i+n_i\gamma_{\rm out}\)
and the framing row \(\sum\alpha_i+b_0\gamma_{\rm out}\).
The coefficient matrix in the new coordinates is exactly
\[
 R^\vee=R\operatorname{diag}(I_r,-1),\qquad
 R=R^\vee\operatorname{diag}(I_r,-1).
\]
Its determinant changes sign; its integral presentation and all
primitivity conditions are carried by this unimodular map and
its inverse. Every effective order is retained.

\paragraph{The period map and every Mumford chart.}
\phantomsection\label{iv:f50:part:mumford}

Retain the actual root Tate coordinates and their physical
toric cocharacter lattice \(N\), including the line cocharacter
\(\delta\). Let \(H\) be the source Tate deck map. The period
action on the punctured toric chart is generated by the actual
commuting maps \(H\) and \(B_\lambda\). Its lattice of deck
maps is denoted \(\Gamma\). Inverting the second generator gives
the exact equality of subgroups of holomorphic automorphisms
\begin{equation}
 \langle H,B_\lambda\rangle
       =\langle H,B_\lambda^{-1}\rangle.
\label{iv:f50:eq:EX.6}
\end{equation}
This equality retains their bounded Tate and line units.

The relation to the fan lattice is the actual valuation
homomorphism \(\nu:\Gamma\to N\): take the integral powers
of the source root coordinate in each of the two torus
coordinates of a deck map. In particular
\(\nu(B_\lambda^{-1})=-\nu(B_\lambda)\). If \(V\) is its
integer matrix in the ordered deck generators \((H,B_\lambda)\),
then the matrix in \((H,B_\lambda^{-1})\) is
\begin{equation}
 V^\vee=V
       \begin{pmatrix}1&0\\0&-1\end{pmatrix},
 \qquad {\rm im}(V^\vee)={\rm im}(V)\subset N.
\label{iv:f50:eq:EX.7}
\end{equation}
This is the exact period-to-cocharacter map being used.
The physical cocharacter lattice and the period image are
retained.

Use precisely the same periodic fan \(\Sigma\subset N_{\mathbb R}\)
and the same cone-height lattice \(\widetilde N=N\oplus\mathbb Z\).
Periodicity under \(\nu(B_\lambda)\) includes periodicity under
its negative. The extending action of \(B_\lambda^{-1}\) on the
toric chart system is the inverse of the extending action of
\(B_\lambda\), with all its original units. On every cone
\(\sigma\), the extending chart map is the identity
\begin{equation}
 \mathbb C[\sigma^\vee\cap\widetilde N^\vee]
 \longrightarrow
 \mathbb C[\sigma^\vee\cap\widetilde N^\vee],
 \qquad\chi^a\longmapsto\chi^a .
\label{iv:f50:eq:EX.8}
\end{equation}
It fixes the source monomial, commutes with all face
localizations, and is equivariant for the equal action groups
in \eqref{iv:f50:eq:EX.6}. Its inverse is the same character identity on each
cone and every overlap. It therefore descends on the Mumford quotient to
the extension of \eqref{iv:f50:eq:EX.3} across every stratum. All cone
primitivity, local smoothness, properness and period
identifications are the original ones under this map.
The same identity on the common toric charts carries every
finite flop diagram.

The resulting map is a biholomorphism preserving the complex
orientation. It retains the physical line circle and every
fan edge. In particular, in an actual fan \(T(v,w)\) the
identity \(\delta=a v+b w\) is the same on both sides.
The integer \(a^2-ab+b^2\) used in the common-exterior
calculation is unchanged. This follows from the displayed
identity of charts and valuation images and does not use
an unproved coordinate identification for the suspension
period.

\paragraph{The parameter cylinder and oriented returns.}
\phantomsection\label{iv:f50:part:parameter}

Fix \(R\) in the expanding range. Its counterclockwise scalar
circle is
\begin{equation}
 \lambda(\theta)=R e^{2\pi i\theta},\qquad 0\le\theta\le1.
\label{iv:f50:eq:EX.9}
\end{equation}
Under \eqref{iv:f50:eq:EX.3} it is exactly
\(\mu(\theta)=R^{-1}e^{-2\pi i\theta}\), the reverse of the
positive small-\(\mu\) circle. The quotient and cap identities
give a diffeomorphism of the corresponding mapping-torus
families over this base-circle map. To print the full cylinder
arrow, write
\[
 \mathcal T_f=(X\times[0,1])/((x,1)\sim(f(x),0)).
\]
Then the forward and inverse maps are
\[
 \mathcal T_f\longrightarrow\mathcal T_{f^{-1}},\quad
 [x,s]\longmapsto[f(x),1-s],\qquad
 [y,s]\longmapsto[f^{-1}(y),1-s].
\]
At the endpoint, \([f(x),1]=[x,0]\) in the target;
these maps therefore induce the identity on the initial fibre.
The two endpoint relations and both composites are respected.
Thus the endpoint returns, in the initial-fibre identification
of \eqref{iv:f50:eq:EX.3}, are inverse mapping classes. Under the fixed oriented identification
\(\Theta_7=\mathbb Z/28\), this gives
\begin{equation}
 [\Phi_{\lambda,+}]=-[\Phi_{\mu,+}].
\label{iv:f50:eq:EX.10}
\end{equation}
The sign follows from the displayed loop map. A positive
meridian of the end \(\lambda=\infty\), defined in its local
coordinate \(\mu=1/\lambda\), instead gives
\([\Phi_{\mu,+}]\) itself.

The individual characteristic numbers and relative group
coordinates use the product framing transported by \eqref{iv:f50:eq:EX.3}
and \eqref{iv:f50:eq:EX.8}. Reversing the parameter cylinder reverses the
mapping-torus circle orientation and the exact relative
return. For the characteristic integrals use the physical line in \hyperref[iv:k68:part:physical-transfer]{the physical-transfer paragraph} of \cref{night:P3K.68}.
The same cylinder arrow on the orbit quotient lifts to its line
by \([v,s]\mapsto[\widetilde f(v),1-s]\), with inverse
\([v,s]\mapsto[\widetilde f^{-1}(v),1-s]\), where
\(\widetilde f\) is the complete physical line lift of \(f\).
It preserves the positive line circle and pulls its Chern class
back to the original one. The stable tangent Pontryagin class
is pulled back by the same diffeomorphism, while its cylinder
orientation reverses. Consequently both integrals
\(\int c_1^3\) and \(\int p_1c_1\) change sign.

For the relative coordinates use
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23}.
The full maps and inverses are
\[
 L(y,q)=(y,\zeta(y)q),\quad L^{-1}(y,q)=(y,\zeta(y)^{-1}q),
\]
\[
 R(y,q)=(y,q\zeta(y)),\quad R^{-1}(y,q)=(y,q\zeta(y)^{-1}).
\]
Both orders of composition give \((y,\zeta(y)q\zeta(y))\).
The supported-disc class \(\mathcal C\) is central in the
relative group, as in \hyperref[iv:k23:part:conjugation]{the doubled-generator calculation} of \cref{night:P3K.23}.
Hence the complete inverse in that group is
\[
 (L^mR^n\mathcal C^s)^{-1}=L^{-m}R^{-n}\mathcal C^{-s}.
\]
This negates both integer coordinates and the \(\Theta_7\)
coordinate in their transported product framing. Together
with reversal of the mapping-torus circle, these actual morphisms give
\begin{equation}
 (k,\ell)_{\lambda,+}=-(k,\ell)_{\mu,+},\qquad
 (m_{\rm rel},n_{\rm rel},s)_{\lambda,+}
       =-(m_{\rm rel},n_{\rm rel},s)_{\mu,+}.
\label{iv:f50:eq:EX.11}
\end{equation}
These are integral equalities for \(k,\ell,m_{\rm rel},n_{\rm rel}\)
and the stated equality modulo \(28\) for \(s\).
They retain the normal reference frame; no division of a
covered-loop class occurs.

For a root parameter \(\lambda=r^L\), use the exact inverse
root parameter \(r^\vee=r^{-1}\), so
\(\mu=(r^\vee)^L\). Equations \eqref{iv:f50:eq:EX.4}--\eqref{iv:f50:eq:EX.11} hold on this
same cover. The full parameter map \(r\mapsto r^{-1}\) and its inverse
carry the endpoint map on this specified cover. Every endpoint
map used here remains on its displayed parameter domain.

\paragraph{Generator relabelling and source inversion.}
\phantomsection\label{iv:f50:part:source-inversion}

The generator relabelling has the exact lattice map
\(\mathbb Z\to\mathbb Z,\ j\mapsto-j\). Put
\(G^\vee=-G,\ a^\vee=-a,\ b^\vee=-b\). Then
\begin{equation}
 a^\vee G^\vee=aG,\qquad b^\vee G^\vee=bG.
\label{iv:f50:eq:EX.12}
\end{equation}
The actual generic line point and translation are literally
unchanged. Keeping every vertical divisor as well, the
comparison of these relabelled source data is the identity
of the original line and source.

There is also an exact map when the target convention fixes
the name \(G\). Let \(\iota:S\to S\) be holomorphic elliptic
inversion, and put \(M^\iota=\iota^*M\). The canonical
holomorphic map of line complements is
\begin{equation}
 (M^\iota)^\times\longrightarrow M^\times,\qquad
 (p,v)\longmapsto(\iota(p),v),
 \quad v\in M_{\iota(p)}.
\label{iv:f50:eq:EX.13}
\end{equation}
It is an isomorphism, with the same formula for its inverse.
Pullback sends the generic line point \(aG\) to \(-aG\),
sends every vertical divisor to its actual inverse image,
and carries \(t_Q\) to \(t_{-Q}\). Carry the root sources,
their resolution centres, the line maps and the norm maps
by this same isomorphism.

At a Tate node choose the pulled-back line frame. The
actual dense-torus expression of \eqref{iv:f50:eq:EX.13} is
\((Z,V)\mapsto(Z^{-1},V)\). Thus its cocharacter map is
\(J=\operatorname{diag}(-1,1)\) in these \emph{physical Tate}
coordinates. Carry the fan by \(J\), and let
\(\widetilde J=J\oplus1\) fix the source height. On each
cone the full contravariant chart map is
\begin{equation}
 \mathbb C[(\widetilde J\sigma)^\vee\cap\widetilde N^\vee]
 \longrightarrow
 \mathbb C[\sigma^\vee\cap\widetilde N^\vee],
 \qquad\chi^a\longmapsto\chi^{\widetilde J^*a}.
\label{iv:f50:eq:EX.14}
\end{equation}
Since \(\widetilde J^2=I\), the inverse chart map is
the same character pullback \(\chi^a\mapsto
\chi^{\widetilde J^*a}\) on the corresponding image cone.
The two compositions and their face localizations are identities.
These are the extending toric chart isomorphisms. They carry the period group
and every flop diagram and fix the line cocharacter
\(\delta\). In \(\delta=a_0v+b_0w\), all three vectors
are carried by \(J\), so the coefficients and the fan
integer are retained. This cocharacter map comes from
the displayed actual torus map; \eqref{iv:f50:eq:EX.7} separately records
the basis change for the inverse suspension generator.

Both comparisons preserve the scalar parameter and the
complex orientation. They introduce no parameter reversal
beyond \eqref{iv:f50:eq:EX.9}, and every normal frame is carried by the
derivative of the stated isomorphism.

\end{proof}

\begin{theorem}[Caps on the full marked source families]\hypertarget{tag-02SU}{}\label{night:P3F.51}
\StatementRecord{night:P3F.51}{proved}{02SU}{\SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.39}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.50}, \SeriesRef{night:P3K.26}, \SeriesRef{iv:correction:P3K.27}, \SeriesRef{night:P3K.28}, \SeriesRef{iv:correction:P3K.29}, \SeriesRef{iv:correction:P3K.30}}
Every fixed marked rational elliptic source with Mordell--Weil group
\(\mathbb Z\) in the source profiles of the cited constructions is covered by the
source, line, cap, integral topology and actual scalar-return
comparisons of \crefrange{night:P3F.36}{night:P3F.49},
\cref{night:P3K.26,night:P3K.28} and
\cref{iv:correction:P3K.27,iv:correction:P3K.29,iv:correction:P3K.30},
with their specified physical-line and normal-frame conventions. In the two starred
Mordell--Weil entries, the full marked forms are
\[
\begin{aligned}
 E_7:\quad &y^2=x^3+3r x^2+t x+1,\qquad G=(0,1),\\
 E_6+A_1:\quad &y^2=x^3+3r x^2+A t x+t^2,\qquad G=(0,t).
\end{aligned}
\]
The explicit coordinate, finite-root, resolved-quotient and
Cartier-line maps below retain all allowed coefficients.
The ordinary III, IV, II and \(I_1^*\) cap proofs retain
the full analytic coefficients, and their integral source-pair
maps are the actual maps on each source's marked divisor basis.
Thus the stated sphere criteria, page-line squares and signed
scalar-return integers hold for every such fixed source, with
the specified parameter \(\lambda=r_{\rm par}^{\,M}\).
The comparison domain fixes the marked source and varies the scalar
parameter; the scalar winding is the one in
\cref{night:P3K.38}.

\end{theorem}
\begin{proof}\leavevmode\par
\par

\paragraph{The two marked source models.}
\phantomsection\label{iv:f51:part:marked-models}

Let \(S\to\mathbb P^1\) be a relatively minimal rational elliptic
surface with zero section \(O\), and choose a primitive generator
\(G\) of its torsion-free Mordell--Weil group. A minimal short
Weierstrass equation has coefficients in
\(H^0(\mathcal O(4))\), \(H^0(\mathcal O(6))\), and its section
coordinates, when disjoint from \(O\), are polynomials of degrees
at most two and three. These coordinates are the restrictions
of the actual relative Weierstrass functions \(x,y\), whose pole
orders along \(O\) are two and three.

For the E7 entry the source height is \(1/2\). The only nonzero
component correction is \(3/2\) at \(III^*\), and the height
identity
\[
 \frac12=2+2(G\cdot O)-\operatorname{cor}_{III^*}(G)
\]
forces \(G\cdot O=0\) and the nonidentity component. Put this
fibre at infinity. The actual short equation is
\begin{equation}
                 y^2=x^3+(a t+b)x+(c t+d),\qquad a\ne0.
\label{iv:f51:eq:S51.1}
\end{equation}
Indeed the local \(III^*\) valuations are
\(v_\infty(f)=3\), \(v_\infty(g)\ge5\), so these degree bounds
are exact.

Here is the component arrow used to control the marked section,
including its minimal-model map. Put \(q=1/t\),
\(x_0=q^2x,y_0=q^3y\), then make the fourth root
\(q=z^4,x_0=z^6X,y_0=z^9Y\). Its good central fibre is
\(Y^2=X^3+aX\), and its deck is
\((X,Y,z)\mapsto(-X,-iY,iz)\). The two order-four fixed points
are \(O\) and \((0,0)\). At either, the actual tangent weights
are \((3,1)\). The quotient's minimal toric resolution is the
A3 chain in the lattice
\(\mathbb Z^2+\mathbb Z(3,1)/4\). The remaining order-two
orbit contributes its A1 chain. The resolved quotient maps
properly to the original Weierstrass model by the displayed
invariant monomials \(q,x_0,y_0\). Its invariant two-form
\(dX\wedge dz/Y\) descends crepantly; each compact rational
vertical curve has self-intersection minus two by adjunction.
Thus no exceptional minus-one curve remains, and this proper
birational model is the minimal regular elliptic model of
\eqref{iv:f51:eq:S51.1}. In each A3 chart the successive primitive rays are
\((3,1)/4,(2,2)/4,(1,3)/4\); the divisor of the actual base
function \(q=z^4\) has multiplicities \(1,2,3\) on them.
The order-two chart contributes multiplicity two, and the
central quotient curve has multiplicity four. Thus the two
multiplicity-one leaves are precisely the leaves over the two
order-four fixed points. An equivariant section through either
point has local equation \(w=z^3h(z^4)\), so its strict transform
meets that first ray's leaf, including \(h\equiv0\). The zero
section meets the leaf over \(O\). Hence a section on the
nonidentity component lifts to the finite fixed point \((0,0)\),
not \(O\). The displayed invariant monomials generate the
invariant function field. Consequently the map to the original
Weierstrass model is birational, and the minimal-resolution
comparison is the displayed birational map of the original
source, extending through its minimal regular resolution.

Consequently the actual root coordinates of \(G\) are
\[
              X_G=z^2x_G(z^{-4}),\qquad
              Y_G=z^3y_G(z^{-4}),
\]
and are holomorphic at zero. Since \(x_G,y_G\) were polynomials
of degrees at most two and three, both must be constant,
say \(r_0,s_0\). The nonconstant coefficient in the section
equation gives \(a r_0+c=0\). Also \(s_0\ne0\), since a
section with \(y\equiv0\) is a nonzero two-torsion section.
Choose \(s\ne0\) with \(s^3=s_0\), and denote the coordinates
of \eqref{iv:f51:eq:S51.1} by \((x_o,y_o,t_o)\). The full map and inverse are
\[
 X=\frac{x_o-r_0}{s^2},\quad Y=\frac{y_o}{s^3},\quad
 T=\frac{at_o+b+3r_0^2}{s^4};\qquad r=\frac{r_0}{s^2},
\]
\[
 x_o=r_0+s^2X,\quad y_o=s^3Y,\quad
 t_o=\frac{s^4T-b-3r_0^2}{a}.
\]
The Jacobian is \(a/s^9\ne0\). Substitution, using
\(ar_0+c=0\) and \(s_0^2=r_0^3+br_0+d=s^6\),
gives the following equation after naming \((X,Y,T)\) as \((x,y,t)\):
\begin{equation}
                  y^2=x^3+3r x^2+t x+1,\qquad G=(0,1).
\label{iv:f51:eq:S51.2}
\end{equation}
Both arrows carry \(O\) to \(O\), the chosen generator to
\((0,1)\), and every vertical divisor by the displayed affine
base map. They realize \eqref{iv:f51:eq:S51.2} for every marked E7 source.

Write \(D_7\) for the cubic discriminant. The Weierstrass
discriminant is \(\Delta=16D_7\), with inverse \(D_7=\Delta/16\).
The polynomial \(D_7\) is
\begin{equation}
 -4t^3+9r^2t^2+54rt-108r^3-27.
\label{iv:f51:eq:S51.3}
\end{equation}
Its roots are distinct for \(r^3\ne1\). At \(r^3=1\) there
is a type II fibre at \(t=3r^2\) and a separate \(I_1\).
For example, translating to short form gives
\(f=t-3r^2\), \(g=2r^3-rt+1\), so at that value both vanish
and \(g\) has a simple zero. No additional double nodal
discriminant root is possible: at a double root of the cubic
in \(x\), the derivative with respect to \(t\) is that root
\(x\), which cannot be zero because the cubic's constant
term is one. The discriminant of \eqref{iv:f51:eq:S51.3} is
\(314928(r^3-1)^3\). At \(r^3=1\), put
\(x=rX,y=Y,t=r^2T\), with inverse
\(X=r^{-1}x,Y=y,T=r^{-2}t\). Since \(r^3=1\), this
carries \eqref{iv:f51:eq:S51.2} to the same equation with coefficient one.
Now put \(x_{\rm old}=X+1,t_{\rm old}=T-3\), with
inverse \(X=x_{\rm old}-1,T=t_{\rm old}+3\). These maps give
\begin{equation}
             y^2=x_{\rm old}^3+t_{\rm old}x_{\rm old}
                       -t_{\rm old},\qquad G=(1,1).
\label{iv:f51:eq:S51.4}
\end{equation}
This identifies all three cusp parameters with the E7-B
source by actual coordinate maps.

For the E6+A1 entry, \(h(G)=1/6\). The maximum possible
component corrections are \(4/3\) and \(1/2\). Hence
\[
                 \frac16=2+2(G\cdot O)-4/3-1/2
\]
forces \(G\cdot O=0\) and nonidentity components at both
reducible sites. Put \(IV^*\) at infinity. The short
Weierstrass coefficients have degrees at most one and two.
On the minimal cubic good root
\(q=z^3,x_0=z^4X,y_0=z^6Y\), the central deck is
\((X,Y)\mapsto(\zeta_3^2X,Y)\). Its three fixed points are
\(O,(0,\pm\sqrt{g_4})\), with tangent weights \((2,1)\).
Resolving their actual A2 quotient charts and using the
same invariant two-form argument gives the minimal \(IV^*\)
model. The actual rays \((2,1)/3,(1,2)/3\) have base
multiplicities one and two under \(q=z^3\), and the central
quotient curve has multiplicity three. An equivariant section
through a fixed point has equation \(w=z^2h(z^3)\) and meets
its first ray. Hence the three multiplicity-one leaves
correspond exactly to these three fixed points; \(O\) determines
the identity leaf. Thus \(G\) has a finite nonzero three-torsion
limit. The root coordinates are
\[
                 X_G=z^2x_G(z^{-3}),\qquad
                 Y_G=z^3y_G(z^{-3}).
\]
It follows that \(x_G\) is constant and \(y_G\) is linear
with nonzero leading coefficient. Write \(x_G=r_0\), \(y_G=s_1t_o+s_0\), \(s_1\ne0\),
and the short coefficient as \(f_1t_o+f_0\). Set
\[
 x=x_o-r_0,\quad y=y_o,\quad t=s_1t_o+s_0,
 \qquad
 x_o=x+r_0,\quad y_o=y,\quad t_o=(t-s_0)/s_1.
\]
The determinant is \(s_1\ne0\). The section identity gives
\[
 y^2=x^3+3r x^2+(At+B)x+t^2,\quad
 r=r_0,\quad A=f_1/s_1,\quad
 B=3r_0^2+f_0-f_1s_0/s_1,
\]
with the marked section \(G=(0,t)\).
The nonidentity A1 section maps to the singular point of
its finite Weierstrass fibre. There \(y_G=0\), so its base
value is \(t=0\); the derivative with respect to \(x\)
then forces \(B=0\). We have proved the full marked form
\begin{equation}
                   y^2=x^3+3r x^2+A t x+t^2,\qquad G=(0,t).
\label{iv:f51:eq:S51.5}
\end{equation}
Its cubic discriminant \(D_6=\Delta/16\) is
\begin{equation}
 t^2\{9r^2(A^2-12r)+(54rA-4A^3)t-27t^2\}.
\label{iv:f51:eq:S51.6}
\end{equation}
The discriminant of the bracket is \(16(A^2-9r)^3\).
Accordingly the retained-\(I_1\) E6+A1 sectors are exactly
\begin{equation}
 \begin{array}{ll}
 r\ne0,\ A^2\ne9r,12r &: IV^*+I_2+2I_1,\\
 r=0,\ A\ne0 &: IV^*+III+I_1 .
 \end{array}
\label{iv:f51:eq:S51.7}
\end{equation}
At \(A^2=9r\ne0\), the residual double root is
\(t_*=rA/3\). In the short equation,
\(f=At-3r^2\), \(g=t^2-Art+2r^3\); both vanish at
\(t_*\), and \(g'(t_*)=-rA/3\ne0\). This gives the
profile \(IV^*+I_2+II\); every finite discriminant zero is
accounted for, so that profile supplies no \(I_1\) whole-zero site.
At \(A^2=12r\ne0\), \eqref{iv:f51:eq:S51.6} is
\(t^3(6rA-27t)\), and \(f(0)=-3r^2\ne0\), giving
\(I_3\) at zero. At \(r=A=0\) the finite equation is
\(y^2=x^3+t^2\), giving \(IV\) at zero. In the last two
cases the reducible-root rank is eight, so Shioda--Tate gives
free Mordell--Weil rank \(10-2-8=0\). Thus the stated
rank-one sources retaining a selected \(I_1\) value are
precisely those in \eqref{iv:f51:eq:S51.7}.

For the III sector the full map
\(x=A^2X,y=A^3Y,t=A^3T\), with inverse
\((X,Y,T)=(A^{-2}x,A^{-3}y,A^{-3}t)\), carries the
source and \(G\) to the coefficient-one E6-B model.
All nonzero \(A\) are covered. In the \(I_2\) sector,
\(A\) remains in every equation and line map below.

\par

\paragraph{The full starred root equations.}
\phantomsection\label{iv:f51:part:root-models}

For \eqref{iv:f51:eq:S51.2}, at infinity the exact equation and section are
\[
 y_0^2=x_0^3+3r q^2x_0^2+q^3x_0+q^6,\qquad
                         G=(0,q^3).
\]
The root substitutions of \cref{night:P3F.41} give
\begin{equation}
 \begin{array}{ll}
 m=4l,\ k=3l:
 &Y^2=X^3+3r z^{2l}X^2+X+z^{6l},
       \quad G'=(0,z^{3l}),\\
 m=4l+3,\ k=3l+2:
 &Y^2=X^3+3r z^{2l+2}X^2+zX+z^{6l+6},
       \quad G'=(0,z^{3l+3}).
 \end{array}
\label{iv:f51:eq:S51.8}
\end{equation}
Here \(q=z^m,x_0=z^{2k}X,y_0=z^{3k}Y\).
On a chosen punctured root sheet the inverse is
\((X,Y)=(z^{-2k}x_0,z^{-3k}y_0)\); the complete deck is
\[
 \sigma(X,Y,z)=(\zeta_m^{-2k}X,\zeta_m^{-3k}Y,\zeta_mz),
 \quad
 \sigma^{-1}(X,Y,z)=(\zeta_m^{2k}X,\zeta_m^{3k}Y,\zeta_m^{-1}z).
\]
The good range has \(l\ge1\), and the reduced range \(l\ge0\).
The good central deck is exactly \((-X,-iY)\), and the
nonidentity fixed point is still \((0,0)\). In the reduced
root use the two point-blowup charts
\[
 X=zu,\ Y=zv:\quad
 v^2=zu^3+3r z^{2l+2}u^2+u+z^{6l+4},
\]
\[
 z=Xw,\ Y=XV:\quad
 V^2=X+3r X^{2l+2}w^{2l+2}+w+X^{6l+4}w^{6l+6}.
\]
The respective blowdowns are \((u,v,z)\mapsto(zu,zv,z)\)
and \((X,V,w)\mapsto(X,XV,Xw)\), with inverse divisions
on \(z\ne0\) and \(X\ne0\). Their overlap is
\[
 u=w^{-1},\quad v=V/w,\quad z=Xw;
 \qquad w=u^{-1},\quad V=v/u,\quad X=zu.
\]
These charts cover the exceptional conic: its points with
\(X=z=0\) would have \(Y=0\) in the tangent cone
\(Y^2-zX=0\). They resolve that ordinary double point.
The two reduced III components and the marked exceptional
component of \(G'\) are consequently the ones in
\cref{night:P3F.41}, with the displayed coefficient terms retained.

For the full E6 form \eqref{iv:f51:eq:S51.5}, the infinity equation is
\[
 y_0^2=x_0^3+3r q^2x_0^2+Aq^3x_0+q^4,\qquad G=(0,q^2).
\]
The actual root maps give
\begin{equation}
 \begin{array}{ll}
 m=3l,\ k=2l:
 &Y^2=X^3+3r z^{2l}X^2+A z^lX+1,\quad G'=(0,1),\\
 m=3l+2,\ k=2l+1:
 &Y^2=X^3+3r z^{2l+2}X^2+A z^{l+2}X+z^2,
       \quad G'=(0,z).
 \end{array}
\label{iv:f51:eq:S51.9}
\end{equation}
The good and reduced ranges are \(l\ge1\) and \(l\ge0\),
respectively. The root map, its punctured inverse and the full
deck are the preceding ones, with the present \(m,k\).
The good central deck is \((X,Y)\mapsto(\zeta_3^2X,Y)\).
The two blowup charts of the reduced root are
\[
 X=zu,\ Y=zv:\quad
 v^2=zu^3+3r z^{2l+2}u^2+A z^{l+1}u+1,
\]
\[
 z=Xw,\ Y=XV:\quad
 V^2=X+3r X^{2l+2}w^{2l+2}+A X^{l+1}w^{l+2}+w^2.
\]
Their blowdowns, inverse divisions and complete overlap are the
ones just displayed. Their exceptional lines are labelled
\(v=\pm1\), and meet the strict transform in the type-IV
configuration. The full deck on \(v=Y/z\) has character
\(\zeta_m^{-(3k+1)}=\zeta_m^{-2m}=1\), so it fixes both
labels. The section \(G'\) meets the \(+1\) component.
The two charts cover the exceptional lines because the missing
projective direction \(X=z=0\) does not satisfy
\(Y^2-z^2=0\). All occurrences of \(r,A\) remain in these charts.

The source maps on the good central fibres retain their
precise section limits. For the E7 good root, direct doubling
in \eqref{iv:f51:eq:S51.8} gives
\begin{equation}
 \begin{split}
 X(2G')&=\frac1{4z^{6l}}-3r z^{2l},\\
 Y(2G')&=-\frac1{8z^{9l}}+\frac{3r}{2}z^{-l}-z^{3l},\\
 w(2G')&=-X(2G')/Y(2G')
                  =2z^{3l}+\text{higher terms}.
 \end{split}
\label{iv:f51:eq:S51.10}
\end{equation}
Writing \(u=z^l\), the complete germ is
\[
 w(2G')=\frac{2u^3(1-12ru^8)}{1-12ru^8+8u^{12}}.
\]
The denominator is a unit on a sufficiently small root disc.
At the minimal fourth root this is \(z^3h(z^4)\), where
\(h(t)=2(1-12rt^2)/(1-12rt^2+8t^3)\) and \(h(0)=2\).
For the E6 good root, put \(c=A^2/4-3r\).
Then \(X(2G')=c z^{2l}\) and
\(Y(2G')=-1-(Ac/2)z^{3l}\). Addition to \(G'\) gives
\begin{equation}
 w(3G')=\frac{12r-A^2}{8}z^{2l}
                         +\text{higher terms}.
\label{iv:f51:eq:S51.11}
\end{equation}
The complete rational germ, with \(u=z^l\), is
\[
 w(3G')=
 \frac{-2cu^2(2+Ac u^3)}{8+6Ac u^3+c^2(A^2-c)u^6}.
\]
Its denominator has value eight at zero. The retained ranges
have \(c=(A^2-12r)/4\ne0\), including \(r=0,A\ne0\).
At the minimal cubic root this is \(z^2h(z^3)\) with
\(h(0)=-c/2=(12r-A^2)/8\ne0\). The higher-root
formulas are its literal substitutions \(u=z^l\).

\par

\paragraph{The Cartier lines and complete norms.}\phantomsection\label{iv:f51:part:cartier-maps}

For a good starred root the local finite deck may be
linearized while retaining its marked section as follows.
For the minimal deck \(\sigma^{r_0}=1\), let \(a\) be a
transverse coordinate vanishing on the marked section, and
\(\chi=\zeta_{r_0}^{r_0-1}\) its tangent character. Set
\[
 w=\frac1{r_0}\sum_{j=0}^{r_0-1}\chi^{-j}a\circ\sigma^j.
\]
Its transverse derivative agrees with that of \(a\), and
\(w\circ\sigma=\chi w\). Thus \((a,z)\mapsto(w(a,z),z)\)
is a holomorphic coordinate map. Its inverse is
\((w,z)\mapsto(a(w,z),z)\), where \(a(w,z)\) is the unique
local solution of the displayed finite sum; the nonzero transverse
derivative gives both inverse identities. The weights are
\((r_0-1,1)\), for \(r_0=4,3\), in the charts of
\cref{night:P3F.41}.
The invariant quotient monomials and the actual root
substitutions in \eqref{iv:f51:eq:S51.8}--\eqref{iv:f51:eq:S51.9} identify their resolved
quotients with the corresponding marked minimal source.

The section Cartier function is
\[
             h(v_w,v_z)=\max(v_w-(r_0-1)v_z,0).
\]
The common regular root refinements, their maps and their
exceptional pullback coefficients are those of the common toric
correspondence in \cref{night:P3F.41}. For a root cone and
its containing quotient cone, let \(V_s,V_t\) be their ray
matrices. The character substitution has exponent matrix
\(V_t^{-1}V_s\); adjoining the chosen root sheet gives the
inverse on the common function field. On the dense torus its
invariant coordinates are \((w^{r_0},z^{r_0},wz)\), with
\(w=(wz)/z\) or \(z=(wz)/w\) on the indicated root opens.
The cone character maps extend these arrows through the following rays:
\[
 \begin{array}{c|c|c}
 r_0&\text{interior root rays}&
       \min(v_w,(r_0-1)v_z)\\ \hline
 4&(3,1),(2,1),(1,1),(1,2),(1,3)&(3,2,1,1,1)\\
 3&(2,1),(1,1),(1,2)&(2,1,1).
 \end{array}
\]
They give the actual equality
\begin{equation}
                 \beta^*N=\pi^*\mathcal M+D_P-D_O.
\label{iv:f51:eq:S51.12}
\end{equation}
The translation \(Q=pG'\), with \(p=2\) or \(3\), has
the formal germ just computed. In each fixed-section chart
it is
\begin{equation}
          w\longmapsto w\,u(w,z)+z^{r_0-1}h_0(z^{r_0}),
\label{iv:f51:eq:S51.13}
\end{equation}
where \(u\) is a nowhere-zero holomorphic unit. Denote this
actual translation by \(T\), and put
\(s(z)=z^{r_0-1}h_0(z^{r_0})\). Its inverse in this chart is
\[
 w=\frac{w'-s(z)}{u(T^{-1}(w',z))},\qquad z=z'.
\]
Here \(T^{-1}=t_{-pG'}\); substitution proves both composites,
and the reciprocal unit is evaluated at the recovered point.
The additive term lies in \((z^{r_0-1})\), so both arrows
preserve \((w,z^j)\) and \((z,w^j)\) for
\(1\le j\le r_0-1\). Taking the normalized blowup of their
product therefore lifts both translations to the common refinement.
On each chart, multiplication by the Cartier character of
\(D_P-D_O\) and its complete frame unit gives \eqref{iv:f51:eq:S51.12};
multiplication by its reciprocal is the inverse between the
fractional line modules, including every zero or pole divisor.
The translation preserves the marked exceptional divisors and these
module maps.

At the additional degree-\(l\) root, the ideals are
\((w,z^{jl})\), \((z^l,w^j)\), and the translation term is
\(z^{(r_0-1)l}h_0(z^{r_0l})\). The same inclusions and their
inverse prove preservation of each pulled-back ideal. The complete
Cartier equality and its generators pull back, retaining all
ramification coefficients.

At each reduced root the line point in the allowed pair
meets the identity component. The actual resolved
fibre-product map therefore pulls the source line to a
line of degree zero on every exceptional curve that is
contracted to reach the minimal root. The blowup Picard
decomposition descends it through each contraction.
Call the descended line \(\mathcal E\). Its ratio with
\(N=\mathcal O(aG'-O)\) is vertical of zero component degrees.
The III matrix \(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\)
and the IV matrix with diagonal \(-2\) and off-diagonal one
have integral kernels generated by their whole reduced fibres.
Consequently \(\mathcal E=N\otimes\mathcal O(kF)\),
\(F=(z=0)\), for an integer \(k\). With the complete
nonvanishing base unit \(u(z)\), the maps in divisor frames are
\[
 \Phi:\mathcal E\longrightarrow N,\quad u(z)z^k;
 \qquad \Phi^{-1}:N\longrightarrow\mathcal E,\quad u(z)^{-1}z^{-k}.
\]
Their coefficients in holomorphic module frames are \(u,u^{-1}\).
Transporting the deck lift by \(\Phi\rho\Phi^{-1}\) retains
\(\zeta_m^k u(\zeta_mz)/u(z)\), with reciprocal inverse.
These are the line maps of \hyperref[iv:f42:part:lines]{the root-line comparison paragraph} of
\cref{night:P3F.42} and part~\ref{iv:f47:part:lines} of
\cref{night:P3F.47}, applied to the complete blowup charts above.

Choose the deck-invariant division section \(mR=Q\) in the
specified central component. The source arrow
\(t_{-nR}\sigma\) has inverse \(\sigma^{-1}t_{nR}\).
\hyperref[iv:f44:part:source-norm]{The source-section and norm paragraph} of \cref{night:P3F.44}
and the root constructions of \cref{night:P3F.41,night:P3F.46}
provide these arrows on the actual minimal source. Lift
\(t_{-R}\) to the compared line by \(F_*\). Finite character
projection gives
\[
 F_\chi=\frac1m\sum_{j=0}^{m-1}\chi^{-j}D^jF_*D^{-j}
          =h(z)F_*,\qquad
 F_\chi^{-1}=F_*^{-1}h(z)^{-1},
\]
where \(D\) is the full deck lift, \(h\) is a nonvanishing
base unit, and \(\chi^m=1\). Write \(F=F_\chi\), so
\(DFD^{-1}=\chi F\), and write the entire ratio as
\(B_0=\beta(q)F^m\). The invariant analytic root and the
complete line arrows are
\[
 \rho^m=\chi^{nm(m-1)/2}\beta(q)^{-n},\qquad
 A_0=\rho^{-1}F^nD,\qquad A_0^{-1}=D^{-1}F^{-n}\rho.
\]
The inverse uses the recovered source point. Multiplying the
operators gives \(A_0^m=B_0^n\), \([A_0,B_0]=1\);
the even-order character factor remains in the first equation.
These are the full norms in part~\ref{iv:f47:part:norms} of
\cref{night:P3F.47} and the line-lift and scalar-gauge parts of
\cref{night:P3F.44}.

For \(e=\operatorname{lcm}(m_i)\), set
\(\lambda=r_{\rm par}^{e}\) and
\(A_{i,r}=r_{\rm par}^{en_i/m_i}A_{i,0}\).
For \(n_ip_i+m_ig_i=1\),
\[
 H_i=A_{i,r}^{p_i}B_\lambda^{g_i},\qquad
 H_i^{m_i}=B_\lambda,\qquad H_i^{n_i}=A_{i,r}.
\]
These are inverse generator maps; negative powers use the full
inverse line arrows just printed. On compact source tubes choose
\(|r_{\rm par}|^{e/m_i}\sup\|H_{i,0}\|<1\).
The shells of these strictly contracting maps give the proper
caps, and their inverse bounds give the corresponding inverse
shell maps. Their boundary period map is
\(\alpha_i\mapsto-n_ih_i,\gamma\mapsto m_ih_i\),
with right inverse \(h_i\mapsto-p_i\alpha_i+g_i\gamma\).
The primitive kernel is \(m_i\alpha_i+n_i\gamma\).
The annular source and line arrows are translations by the
complete extension-group zero-cochain and its negative, as in
part~\ref{iv:f47:part:norms} of \cref{night:P3F.47}. They retain every elliptic and
line period and the full ordinary-to-cap variation
\(n_i(c-c_0)\log q_i/(2\pi i m_i)\,\delta\).
Their inverse closing and positive closing are the mutually
inverse full-unit arrows in part~\ref{iv:f41:part:line-closing} of \cref{night:P3F.41}
and part~\ref{iv:f47:part:closing}. In each sphere sector the
cap orders are coprime, so \(e=M=\prod_i m_i\) as in the statement.

\par

\paragraph{The ordinary additive and quadratic starred caps.}
\phantomsection\label{iv:f51:part:other-caps}

The source equations in \hyperref[iv:f42:part:roots]{the marked-source and root-domain paragraph} of
\cref{night:P3F.42} and \hyperref[iv:f43:part:roots]{the marked-source paragraph} of
\cref{night:P3F.43} are
\begin{equation}
 \begin{array}{ll}
 III:&y^2=x^3+q\,a(q)x+q^2b(q),\quad a(0)\ne0,\\
 IV:&y^2=x^3+q^2a(q)x+q^2b(q),\quad b(0)\ne0,\\
 II:&y^2=x^3+q\,a(q)x+q\,b(q),\quad b(0)\ne0 .
 \end{array}
\label{iv:f51:eq:S51.14}
\end{equation}
The displayed root substitutions, finite-deck characters,
blowup centres, quotient maps and contractions in those
proofs use precisely these equations. The marked generator's
central point is fixed by the original component map:
nonidentity for III/IV and identity for II. Finite
linearization retaining the marked sections is the
explicit averaging map of \hyperref[iv:f51:part:cartier-maps]{the Cartier-line paragraph} of \cref{night:P3F.51}. The good-III and good-IV
Cartier differences \(E_P-E_O\), and the cancellation
at the six-point good-II correspondence, are therefore
the actual divisor identities of their line-map parts.
For example, the good-II section chart \(w=vc(q)\),
\(w=vu\), has the mutually inverse Cartier maps
\[
 \frac{w}{w-vc(q)}=\frac{u}{u-c(q)},\qquad
 \frac{w-vc(q)}w=\frac{u-c(q)}u.
\]
They act in their corresponding fractional line modules, including
\(u=0,c(q)\). The section intersects the finite exceptional
coordinate \(u=c(q)\); the contracted centres are at infinity.
For good III and IV, multiplication by the complete character
of \(E_P-E_O\), with its frame unit, and by the reciprocal
gives the corresponding full-module maps. Thus additional contact
is carried by these explicit generators and contraction domains.

For the \(I_1^*\) sources use the quadratic-root line maps of
\cref{night:P3F.36,night:P3F.38,night:P3F.49}. On the actual minimal quadratic
Tate root it retains
\begin{equation}
 q_T=z^2u(z^2),\qquad Z_G=zv(z),\qquad
                  v(z)v(-z)=-u(z^2).
\label{iv:f51:eq:S51.15}
\end{equation}
Here \(u,v\) are arbitrary nonvanishing holomorphic units.
The first equality follows from the analytic inverse
of the Tate \(j\)-series and the even source base; the
second is the marked odd component; the last is the
literal deck equation \(Z_G(-z)=q_T/Z_G(z)\).
Thus the source norm, root Picard character, four-point
blowup quotient and the equality
\(\beta^*N=\pi^*\mathcal M+E_0+E_1\) all retain arbitrary
source coefficients. The inverse uses the reciprocal Cartier coefficient in the
corresponding modules. The actual \(Q\)-translation exchanges
\(E_0,E_1\), and carries the other two fixed-point centres
according to the same Tate arrow. The affine conjugacies of
\cref{night:P3F.49}, together with their inverse translations,
carry the marked sections, line, annular arrows and these
blowup centres. Their source points and full Tate units are the
ones in \eqref{iv:f51:eq:S51.15}. Explicitly, write the quadratic affine maps
as \(A(Z,z)=(R(z)/Z,-z)\), \(R=zw\), and similarly
\(R_0=zw_0\). The even unit \(U\) with \(U^2=w/w_0\)
gives
\[
 C_U(Z,z)=(U(z)Z,z),\qquad C_U^{-1}(Z,z)=(U(z)^{-1}Z,z),
 \quad U(z)U(-z)R_0(z)=R(z).
\]
The induced blowup map carries the four centres to their
\(C_U\)-images; its inverse is induced by \(C_U^{-1}\).
For the full line lift
\(L_T(p,v)=(t_Tp,\ell_T(p)v)\), the inverse is
\((p,v)\mapsto(t_{-T}p,\ell_T(t_{-T}p)^{-1}v)\).
The coefficient \(\ell_T\) includes the complete base and
Cartier factors of the rigidified line comparison in
\cref{night:P3F.49}. Thus both composites retain those units
at their recovered source points.

At the selected whole-zero \(I_1\), the actual Tate
period and Picard characters are arbitrary nonzero
holomorphic units. The only vanishing scalar is its
specified simple base factor. Part~\ref{iv:proof:K26:part-1} of \cref{night:P3K.26} and
part~\ref{iv:proof:K28:part-3} of \cref{night:P3K.28} retain the units and their logarithms
in both origins. The \hyperref[iv:k30:part:cusp-products]{cusp-product comparison}
of \cref{night:P3K.30}, with the scope of
\cref{iv:correction:P3K.30}, carries their difference through
the bounded Cox map. On each fixed scalar interval that map is
multiplication by its two specified nonzero torus factors;
the reciprocal factors give its inverse, including the
physical delta factor and all source coefficients.

\par

\paragraph{The integral source pairs and page lines.}
\phantomsection\label{iv:f51:part:source-pairs}

For each profile, use the named component basis and primitive
height in its source-pair proof. They determine the actual
intersection numbers of \(O,F,G\) and every labelled
nonidentity component. The same displayed Gram matrix
in each source proof has determinant minus one. Since
the source is rational, its rank-ten integral
Neron--Severi lattice is unimodular; those actual
classes therefore form a basis on every marked source.
For two such marked sources, write these bases as
\(e_1,\ldots,e_{10}\) and \(e'_1,\ldots,e'_{10}\), with
Gram matrix \(B\). The exact lattice comparison and its inverse are
\[
 \Psi\!\left(\sum c_je_j\right)=\sum c_je'_j,
 \qquad
 \Psi^{-1}(x)=\sum_j\left[B^{-1}(x\cdot e'_i)_i\right]_j e_j.
\]
Since \(\det B=-1\), these are integral inverse maps.
They preserve the intersection form and each actual named class.

The actual translation matrix is determined by its
action on \(O\), \(G\), the fibre and the labelled
components. The section \(2G\), or any required \(jG\),
has its integral vector given by the proved height
formula and root corrections. Consequently the two actual translations have the displayed
matrices \(T,T'\) and satisfy \(\Psi T=T'\Psi\), column by
column on this basis. Their inverse columns are
\(B^{-1}T^tB\) and the corresponding primed expression.
For a relabelling \(e'=eP\), with permutation matrix \(P\),
coordinates change by \(c'=P^{-1}c\), with inverse \(c=Pc'\).
Thus \(B'=P^tBP\), \(T'=P^{-1}TP\), and the component
inclusion matrix changes by \(L'=P^{-1}L\). This prints both
arrows carrying every marked coefficient.

Use the source-pair complexes in
\hyperref[iv:f46:part:source-chains]{the source-pair paragraph} of \cref{night:P3F.46}
and part~\ref{iv:f47:part:source-chains} of \cref{night:P3F.47},
with the corresponding component matrices in each other source proof.
Their degree-two inclusion is the actual \(L\), and the
source differential is \(L^tB\). The comparison sends the
source degree-two basis by \(\Psi\), the labelled component
and tube bases to their identical labels, and the degree-zero and
fundamental classes identically; its inverse uses \(\Psi^{-1}\).
The equalities of \(B,L,T\) prove every differential and
monodromy square commutes. In relabelled coordinates the displayed
\(P,P^{-1}\) are inserted in these same squares.

On a suspension cone the comparison is
\(\operatorname{diag}(\Psi_j,\Psi_{j-1})\), with inverse
\(\operatorname{diag}(\Psi_j^{-1},\Psi_{j-1}^{-1})\).
It commutes with
\(\left(\begin{smallmatrix}d_j&T_{j-1}-I\\0&-d_{j-1}\end{smallmatrix}\right)\)
and with every block-diagonal boundary inclusion.
For each integral Smith computation, carry a cycle representative
\(R\) to \(\Psi R\) and a quotient projection \(\Pi\) to
\(\Pi\Psi^{-1}\). Their composite is still \(\Pi R=I\),
including on finite torsion groups. Thus every finite character
column and the arbitrary collar integers are transported by
actual inverse chain maps. The geometric
source-complement fundamental-group proofs likewise
use the actual section and the retained singular
fibres: the one-cap argument uses the abelian
elliptic-lattice quotient and its computed zero
abelianization, and the two-cap argument uses the
trace-unit pair of conjugate nodal vanishing cycles.
For the two-cap trace pair \((v,Av)\) with
\(d=\langle v,Av\rangle=\pm1\), the inverse lattice
coordinates are
\(x\mapsto(\langle x,Av\rangle/d,\langle v,x\rangle/d)\).
The vanishing relation and its conjugate kill both basis vectors.
For the one-cap lattice quotient, a prime quotient would give an
invariant prime-torsion point and hence a torsion section, contradicting
the specified Mordell--Weil group \(\mathbb Z\). These are the
source-dependent maps used in the stated complement proofs.

These integral and fundamental-group maps carry the sphere
criteria on every fixed source in the stated profiles. The page
maps are those in parts~\ref{iv:proof:K26:part-2}--\ref{iv:proof:K26:part-4}
of \cref{night:P3K.26} and
parts~\ref{iv:proof:K28:part-2}--\ref{iv:proof:K28:part-5}
of \cref{night:P3K.28}. On a chosen cap sheet the source arrow
is \(p\mapsto[p,u_{i,j}(q_i(p))]\); its inverse takes the
unique representative on that norm level. A stabilizing relation
has \(n_ik+m_ih=0\), hence \(k=m_ij,h=-n_ij\), and is
exactly \(A_i^{m_ij}B^{-n_ij}=1\). Write \(R(p)>0\) for
the chosen norm level on that sheet. The full radial dictionary is
\[
 v\longmapsto\left(\frac{R(p)}{\|v\|}v,
                         \frac{\|v\|}{R(p)}\right),
 \qquad (\xi,s)\longmapsto s\xi,\quad \|\xi\|=R(p),\ s>0.
\]
Both composites are the identity. Quotienting the positive real
factor gives the physical circle arrow, with its associated complex
line equal to the compared root line. Every finite lift is retained.

The just displayed torsion or conjugate-nodal argument gives the
zero relative period obstruction. The translation zero-cochain
and its negative trivialize the page torsor relative to the binding
collar. For the line, rigidified evaluation of the fibrewise Hom
line gives the relative Picard isomorphism and its reciprocal.
The remaining base line has Chern class \(k\upsilon\), with
\(c_1(N)\upsilon=\upsilon^2=0\), so the square is exactly
\(c_1(N)^2=-Ma^2/d\). The Euler count retains the actual
root fibres. The signed page and Thom maps therefore give
\[
 H=Ma^2/d,\qquad
 A_{\rm phys}=H/2-\chi,\qquad
 (k_U,\ell_U)=(-3H,-24\chi),\quad
 (k_{\rm phys},\ell_{\rm phys})=(3H,24\chi).
\]
The physical pair is the dual-line and inverse-closing transport
in \cref{iv:correction:P3K.30}; in its specified reference
normal product the native coordinates are
\((6\chi,3H-6\chi)\). In the retained normal chart the
triangular arrow has form
\(Q(v,t)=(v,a\cdot v+ct)\), \(c>0\), with inverse
\((v,s)\mapsto(v,(s-a\cdot v)/c)\).
Here \(a=((\chi_0)_{\Re y},(\chi_0)_{\Im y})\) and
\(c=(\chi_0)_b\) in the cusp-product and normal-clutch maps
of \cref{night:P3K.30}. The domain fixes that reference
fan and normal frame, as required by
\cref{iv:correction:P3K.29,iv:correction:P3K.30}. The parameter
throughout is the original \(\lambda=r_{\rm par}^M\).

\par

\paragraph{The marked scalar parameter.}
\phantomsection\label{iv:f51:part:scalar}

The construction in \cite[Remark~8.5, p.~24]{Engel2026}
fixes the elliptic source, line and translation, then scales
the linearization. Here each displayed family has domain
\(\{(S,O,G,\text{marked sites and line})\}\times\Delta^*\).
Its projection to the first factor is constant; all cap,
affine, character and annular arrows above are defined over
that constant projection. Transport of these markings along
source-coefficient paths is additional data, outside this
displayed parameter domain.

The positive scalar parameter is exactly the one
specified in \cref{night:P3K.26,night:P3K.28}:
one positive turn of \(r_{\rm par}\) gives \(M\) positive
turns of the scalar \(\lambda\). The intrinsic scalar subgroup and its actual shorter quotient are
proved in \cref{night:P3K.38}: the fixed-source branches have
subgroup \((M/b)\mathbb Z\), and the component-supported
\(OS49\) branch with \(m=3k\) has subgroup \(k\mathbb Z\).
\hyperref[iv:k38:part:good-cap]{The good-cap period calculation} of \cref{night:P3K.38} computes the good-cap period
by the inverse Bezout maps in \cref{iv:k38:eq:IM.12};
\hyperref[iv:k38:part:reduced-cap]{the reduced-cap period calculation} of \cref{night:P3K.38} uses the inverse generator
maps \(H=B^xA^y\), \(H^m=B,H^n=A\).
The full finite characters and signed norms occur in those maps.
\hyperref[iv:k38:part:winding]{The scalar-winding calculation} and \hyperref[iv:k38:part:component]{the component-supported line calculation} in \cref{night:P3K.38}
give the two stated winding subgroups and their attained quotients.
For expansion, \hyperref[iv:f50:part:line-inverse]{the full inverse line arrow} and \hyperref[iv:f50:part:parameter]{the parameter cylinder} of \cref{night:P3F.50}
give \(\mu=\lambda^{-1}\), the full recovered-point inverse
line coefficient, and the positive-loop reversal. The signed norm
changes by \(n\mapsto-n\), with the same inverse.

The exact algebraic calculations in \cref{iv:programs} check
the full discriminants, coordinate substitutions, section germs,
deck characters and Cartier coefficients, together with the
complete normal-form and chart inverse identities used above.

\end{proof}

\begin{theorem}[Invariant vertical divisors and scalar returns]\hypertarget{tag-02SV}{}\label{night:P3F.52}
\StatementRecord{night:P3F.52}{proved}{02SV}{\SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.39}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.50}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3K.13}, \SeriesRef{night:P3K.14}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.19}, \SeriesRef{night:P3K.20}, \SeriesRef{night:P3K.21}, \SeriesRef{night:P3K.26}, \SeriesRef{iv:correction:P3K.27}, \SeriesRef{night:P3K.28}, \SeriesRef{iv:correction:P3K.30}, \SeriesRef{iv:correction:P3K.32}, \SeriesRef{night:P3K.5}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}}
Fix one of the whole-fibre sphere source tuples of
\cref{night:P3K.20,night:P3K.21} and
\crefrange{night:P3F.36}{night:P3F.51}, its marked translating
point \(Q=bG\), generic line point \(aG\), selected simple
\(I_1\) zero, and effective cap data. Every source line satisfying
the literal Hom condition has an actual meromorphic comparison
\(\mathcal M=\mathcal M_0\otimes\mathcal O(D)\), where
\(t_Q^*D=D\) as divisors. The canonical section, root-line
evaluation and cone-height maps below identify its family with
the constructed family carrying the resulting base factors,
finite characters and integral collar windings.
For the canonical scalar loop, these maps preserve the individual
characteristic pair, relative index and actual return computed by
\cref{night:P3K.73} on the transported native and ordinary products.
\end{theorem}
\begin{proof}
The marked source \(\pi:S\to\mathbb P^1\), its points
\(G,Q=bG\), the selected whole-zero \(I_1\) fibre and the
effective cap data remain fixed. Use the contracting presentation
of \hyperref[iv:f50:part:line-inverse]{the inverse line action}
in \cref{night:P3F.50}; its full inverse and parameter map recover
the expanding presentation. Thus both Hom sections considered
here have the same positive simple whole-fibre zero. The
representative \(\mathcal M_0\) is \(\mathcal O(aG-O)\),
with the specified correction \(-L_0\) for the quadratic
\(I_1^*\) source of \cref{night:P3F.36,night:P3F.38}.
Every line considered has generic Picard point \(aG\), and
its linearization and cap lifts are part of the fixed data.

\paragraph{The invariant divisor and its two line arrows.}
\phantomsection\label{iv:f52:part:divisor}
The ratio \(\mathcal M\otimes\mathcal M_0^{-1}\) is trivial
on the generic elliptic fibre. A nonzero section of that trivial
line over \(\mathbb C(t)\) gives a rational section on \(S\)
with an integral vertical divisor \(D\). It supplies
\begin{equation}
 \mathcal M=\mathcal M_0\otimes\mathcal O_S(D).
\label{iv:f52:eq:VL.1}
\end{equation}
The common simple zero and the full height computation of
\cref{night:P3K.14} identify the two Hom lines. For the
suspension source arrow \(h=t_{-Q}\), the ratio of their Hom
lines is \(\mathcal O(h^*D-D)\). Pullback by its inverse
\(t_Q\) sends this line to the following one, and pullback
by \(h\) recovers it:
\begin{equation}
 \mathcal O_S(D-t_Q^*D)\simeq\mathcal O_S.
\label{iv:f52:eq:VL.2}
\end{equation}
Choose a rational function with divisor \(D-t_Q^*D\).
Its restriction to each smooth fibre in a nonempty open base
set has neither zero nor pole, hence is constant on that compact
connected elliptic curve. Fibrewise constancy factors the
rational function through the base function field, giving
\begin{equation}
 D-t_Q^*D=\pi^*\operatorname{div}(f),\qquad
                       f\in\mathbb C(t)^* .
\label{iv:f52:eq:VL.3}
\end{equation}
Choose a positive integer \(r\) such that \(t_{rQ}\) fixes
every component in the finite support of \(D\). Translation
preserves each fibre and permutes its finite component set, so
such an \(r\) exists. Summing the pullbacks of
\eqref{iv:f52:eq:VL.3} by \(1,t_Q,\ldots,t_{(r-1)Q}\) gives
\[
 0=D-t_{rQ}^*D=r\,\pi^*\operatorname{div}(f).
\]
The divisor group is free abelian, and a nonzero base divisor
has a nonzero coefficient in its fibre pullback. Hence
\(\operatorname{div}(f)=0\), proving
\begin{equation}
                             t_Q^*D=D
\label{iv:f52:eq:VL.4}
\end{equation}

Give \(\mathcal O(D)\) its canonical equivariant structure,
which carries its meromorphic section \(s_D\) to itself.
On \(S^\circ=S\setminus\operatorname{supp}D\) the forward
map, denoted by \(J_D\), is
\begin{equation}
 \mathcal M_0^\times\longrightarrow\mathcal M^\times,
                       \qquad v\longmapsto v\,s_D .
\label{iv:f52:eq:VL.5}
\end{equation}
Its inverse is \(J_D^{-1}(p,v')=(p,v'/s_D(p))\).
Both are holomorphic on \(S^\circ\). The extensions over
the removed fibres use the carried toric charts and the
root-line evaluation constructed below.

Write \(B_{\mathcal M}\) and \(B_0\) for the unscaled
suspension lifts on \(\mathcal M\) and \(\mathcal M_0\).
Fix the direction of the scalar constant by
\[
 J_D^{-1}B_{\mathcal M}J_D=cB_0.
\]
The quotient of these two Hom sections extends across their
common zero to a holomorphic unit on the compact connected
source. Consequently \(c\in\mathbb C^*\) is constant.
On the actual common cover \(\lambda=r^{M_0}\), choose
\(\eta^{M_0}=c\) and put
\[
 r'=\eta r,\qquad r=\eta^{-1}r'.
\]
The ordinary family arrow from the given line at \(r\) to
the representative at \(r'\) is \(F=J_D^{-1}\), with
inverse \(J_D\). In particular
\[
 F(r^{M_0}B_{\mathcal M})F^{-1}
       =(r')^{M_0}B_0=c r^{M_0}B_0.
\]

At cap \(i\), let \(d_i=M_0n_i/m_i\in\mathbb Z\).
The source comparison and the base-unit gauge below give the
conjugated lift \(\alpha_i r^{d_i}A_{i0}\), with
\(\alpha_i^{m_i}=c^{n_i}\). Set
\[
 \chi_i=\alpha_i\eta^{-d_i},\qquad \chi_i^{m_i}=1,
 \qquad A_{i,\rm new}(r')=\chi_i(r')^{d_i}A_{i0}.
\]
Then \(A_{i,\rm new}(\eta r)=\alpha_i r^{d_i}A_{i0}\).
The inverse coefficient dictionary is
\(\alpha_i=\chi_i\eta^{d_i}\). It includes the root-frame
character and every signed \(n_i\).

Choose \(\log r'=\log r+\operatorname{Log}\eta\) on the
given parameter atlas. For the overlap term
\(d_i\log r\,s_i\delta/(2\pi i)\), put
\[
 F_{i0,\rm new}=F_{i0,\rm transported}
                -\frac{d_i\operatorname{Log}\eta}{2\pi i}s_i\delta.
\]
The inverse adds the same term. Changing the chosen logarithm
by \(2\pi i h\) changes these two summands by opposite
integral cochains; their full annular arrow is unchanged.
For the constructed shorter parameter \(w=r^b\), the maps
are \(w'=\eta^b w\) and \(w=\eta^{-b}w'\). They carry
the endpoint \(r\mapsto\zeta_b r\) to
\(r'\mapsto\zeta_b r'\). These are the two parameter
domains in the \hyperref[iv:k73:part:shorter-endpoint]{complete
endpoint construction} of \cref{night:P3K.73}, with scalar
windings \(M_0\) and \(M_0/b\), respectively.

\paragraph{Whole fibres and the selected toric zero.}
\phantomsection\label{iv:f52:part:cone}
At a retained multiplicative fibre, the source translation is
transitive on the components by \cref{night:P3K.13,night:P3K.19}.
Equation \eqref{iv:f52:eq:VL.4} makes the coefficients of
\(D\) equal on this orbit; its restriction there is a multiple
of the reduced whole fibre. At a retained reduced additive fibre,
the orbit calculation of \cref{night:P3K.15} gives the same
component transitivity and the same conclusion. A smooth or
irreducible reduced fibre has one component.

The source tuples of \cref{night:P3K.20,night:P3K.21} put every
nonreduced additive fibre inside a cap disc. Thus the remaining
part of \(D\) is a sum of whole fibres. Its base monomials
give the line-frame arrow \(J_D\) with their complete integral
collar windings. At the selected simple \(I_1\) zero, a term
\(kF\) has the monomial map \(J_k(Z,V,q)=(Z,q^kV,q)\).
The associated integral cone-height map is
\begin{equation}
 \widetilde L_k(v,h)=(v+k h\,\delta,h).
\label{iv:f52:eq:VL.6}
\end{equation}
Both inverse maps use \(-k\). On a chart with a retained
nonzero base unit \(u(q)\), the full arrows are
\[
 (Z,V,q)\longmapsto(Z,q^ku(q)V,q),\qquad
 (Z,V',q)\longmapsto(Z,q^{-k}u(q)^{-1}V',q).
\]
For a cone \(\sigma\), put \(\sigma'=\widetilde L_k\sigma\).
The integral map identifies their semigroups by
\(a\mapsto\widetilde L_k^*a\). On the analytic toric
charts over the chosen base disc, the full character pullback is
\[
 \chi^a\longmapsto
 u(q)^{\langle a,\delta\rangle}\chi^{\widetilde L_k^*a}.
\]
The inverse uses \(\widetilde L_{-k}^*\) and the reciprocal
unit. Since \(\widetilde L_k\) fixes \(\delta\) and the
height coordinate, both compositions are the identity. The
same formulas commute with every face localization, so they
give holomorphic inverse maps on the carried charts, including
their zero strata.

The whole-\(I_1\), simple-zero period lattice has index one
by \cref{night:P3K.20}. Write its marked valuation basis as
\(\Gamma\in GL_2(\mathbb Z)\), with period generators
\(h,B_\lambda\). The height-one vertex shift \(k\delta\)
is the period with exponent vector
\(\Gamma^{-1}k\delta=(a_h,a_B)^t\); its full chart
identification is \(h^{a_h}B_\lambda^{a_B}\), with inverse
\(h^{-a_h}B_\lambda^{-a_B}\). Every bounded multiplier of
these period maps is retained. Direct conjugation by the full
line-frame map leaves these source and line multipliers
unchanged, since they preserve \(q\). Thus the two chart
maps commute with the complete periods, including their units.
On height one, every vertex is translated by \(k\delta\);
edge differences and the physical cocharacter \(\delta\)
are fixed. Their coefficient pair and fan integer are carried
unchanged in the transported edge basis. For the family arrow
\(F=J_D^{-1}\), these statements use the reciprocal unit and
\(\widetilde L_{-k}\). The coefficients of \(D\) remain in
the base-line transitions and in these complete chart maps.

\paragraph{The effective cap and its root-line evaluation.}
\phantomsection\label{iv:f52:part:root-line}
We first record the finite-kernel quotient of
\cref{night:P3K.19}. For \(g=\gcd(m,n)\), put
\(m=gm'\), \(n=gn'\) and choose \(rn'+sm'=1\).
For the actual commuting cap generators, the full change of
generators and its inverse are
\[
 C=A^{m'}B^{-n'},\qquad H=A^rB^s,
 \qquad A=C^sH^{n'},\quad B=C^{-r}H^{m'},\quad C^g=1.
\]
The determinant of the exponent change is one. The finite
kernel at a smooth root has coordinates and invariant line frame
\[
 C(e,z,V)=(e,\zeta_g z,V),\qquad
 (e,z,V)\longmapsto(e,u=z^g,V),\qquad q=u^{m'}.
\]
Its inverse on the quotient selects any \(g\)-th root of
\(u\): two choices differ by \(C\) and give the same class.
Invariant holomorphic series have exactly the powers \(z^{gj}\),
which gives the inverse map on the quotient coordinate rings.
The line coordinate is fixed, by the faithful-line calculation
in \cref{night:P3K.19}. Thus on this quotient
\(\bar A=\bar H^{n'}\), \(\bar B=\bar H^{m'}\), with
\(\bar H=\bar A^r\bar B^s\). At a singular reduced root,
that same theorem proves \(g=1\); these formulas are then
the identity quotient. We henceforth use the resulting primitive
effective cap and its specified finite line character.

On its minimal root source, \cref{night:P3K.15} gives degree
zero on each central component for the actual line \(N\).
Its generic Picard point is \(aG'\). The constructed line
\(N_0\) has that same point and zero component degrees,
with the full Cartier maps in
\hyperref[iv:f51:part:cartier-maps]{the root-line construction}
and \hyperref[iv:f51:part:other-caps]{the remaining caps}
of \cref{night:P3F.51}.

Put \(L=N\otimes N_0^{-1}\). Proper direct image
\(A=f_{{\rm root},*}L\) is torsion-free of rank one on
the smooth disc, hence a line sheaf. Its canonical evaluation
\(f_{\rm root}^*A\to L\) is generically invertible, with
a vertical effective zero divisor \(E\) orthogonal to every
component. For \(F=\sum_i m_iC_i\) and
\(E=\sum_i d_iC_i\), the equations \(F\cdot C_i=0\)
give
\[
 E^2=-\sum_{i<j}m_im_j(C_i\cdot C_j)
                (d_i/m_i-d_j/m_j)^2.
\]
Orthogonality makes this sum zero. Connectedness makes all
\(d_i/m_i\) equal, and the section gives \(\gcd_i m_i=1\),
so their common ratio is an integer. Hence \(E=kF\).
For evaluation of a primitive generator of \(A\), this
effective \(k\) is zero: for \(k>0\), division of its
evaluated section by the base coordinate \(z\) is holomorphic
and contradicts that primitivity in \(f_{{\rm root},*}L\).
Evaluation therefore gives the isomorphism
\begin{equation}
             N\simeq N_0\otimes f_{\rm root}^*L_{\rm root},
             \qquad L_{\rm root}=A.                    
\label{iv:f52:eq:VL.7}
\end{equation}
Explicitly, for a regular frame \(a\) of \(A\) and its
evaluated frame \(e\) of \(L\), the maps are
\[
 v\otimes a\longmapsto v\otimes e,
 \qquad v\otimes e\longmapsto v\otimes a.
\]
They are defined on the central fibre as well as the punctured
root. The chosen generic rigidification is retained separately
as its full coefficient in these frames. In the presentation
\(L=\mathcal O(kF)\), one has \(a=e=z^{-k}\), evaluation
coefficient one, and canonical divisor section \(1=z^ke\).
With its specified base unit, the chosen meromorphic sections are
\(s_A=u(z)z^ka\) and \(s_D=u(z)z^ke\). Evaluation
\(\Phi\) satisfies \(\Phi(s_A)=s_D\). In the fractional
presentations \(A=z^{-k}\mathcal O_\Delta\) and
\(L=z^{-k}\mathcal O_{S'}\), \(\Phi\) and its inverse
have coefficient one, including the central fibre. On the
punctured root, let \(I_{s_A}(v)=v\otimes s_A\). Then
\[
 \Phi^{-1}J_D=I_{s_A},\qquad
 J_D^{-1}\Phi=I_{s_A}^{-1},\qquad
 \Phi^{-1}=I_{s_A}J_D^{-1}.
\]
The coefficient of \(I_{s_A}\) in the frame \(a\) is
\(u(z)z^k\); its inverse is \(u(z)^{-1}z^{-k}\).
The displayed evaluation identity is the extension through each
zero or pole locus, with the base line \(A\) part of the
receiving root line. For
\(z\mapsto\zeta_m z\), the complete frame factor and its
inverse are
\[
 \zeta_m^k\frac{u(\zeta_m z)}{u(z)},\qquad
 \zeta_m^{-k}\frac{u(z)}{u(\zeta_m z)}.
\]
The integer \(k\), unit \(u\) and finite character all
remain in the line comparison.

Transport the affine source action by
\hyperref[iv:f44:part:section-solution]{the extending section map}
of \cref{night:P3F.44} or by \cref{night:P3F.49}.
Their source translations \(t_T\) have inverses \(t_{-T}\).
The full lifted arrow has the form
\[
 L_T(p,v)=(t_Tp,\ell_T(p)v),\qquad
 L_T^{-1}(p',v')=
 (t_{-T}p',\ell_T(t_{-T}p')^{-1}v').
\]
The coefficient includes the entire base and Cartier factor
on the actual line modules. In the quadratic root, the Tate
map and inverse are
\[
 C_U(Z,z)=(U(z)Z,z),\qquad C_U^{-1}(Z,z)=(U(z)^{-1}Z,z),
 \quad U^2=w/w_0,\quad U(z)=U(-z),
\]
with \(U(z)U(-z)R_0(z)=R(z)\). They induce inverse
maps between the blowups at the four original centres and
their images under \(C_U\); the quotient map is composed
with \(C_U^{-1}\). Thus the full exceptional line comparison
is carried to the moved centres. These maps retain the outer
annuli and the base factors in \eqref{iv:f52:eq:VL.7}.

After these source and line maps, two lifts over the same source
arrow differ on each proper root fibre by a nowhere-zero
holomorphic function, hence by a base unit. The suspension
comparison is already the one fixed above on the punctured root;
holomorphic extension gives it on the whole root. Write the
remaining finite lift as \(A=m_f C_0\), where \(m_f\)
multiplies the target line over base coordinate \(z\).
The common full norm gives
\[
 \prod_{j=0}^{m-1}f(\zeta_m^jz)=1,
 \qquad \chi=f(0),\quad\chi^m=1.
\]
For \(g(z)=\log(f(z)/\chi)\), \(g(0)=0\), the cyclic
sum has exponential one. It is a holomorphic function with
values in \(2\pi i\mathbb Z\) and value zero at the centre,
so it is exactly zero. Define
\[
 (\mathscr Dg)(z)=g(\zeta_m^{-1}z),\qquad
 t=-\frac1m\sum_{j=0}^{m-1}j\mathscr D^jg,
 \qquad b_{\rm u}=e^t.
\]
Then \((1-\mathscr D)t=g\), and the complete conjugation is
\[
 A=\chi m_{b_{\rm u}} C_0m_{b_{\rm u}}^{-1},\qquad
 \frac{b_{\rm u}(z)}{b_{\rm u}(\zeta_m^{-1}z)}=f(z)/\chi.
\]
The map \(m_{b_{\rm u}}^{-1}\), with inverse \(m_{b_{\rm u}}\), carries this
lift to \(\chi C_0\). In the input-base convention the
coefficient is \(f_{\rm in}(z)=f(\zeta_mz)\), with inverse
substitution \(f(z)=f_{\rm in}(\zeta_m^{-1}z)\).
The gauge commutes with the suspension, which fixes the base,
and \(b_{\rm u}(0)=1\) preserves \(\chi\). This is the complete
unit comparison of
\hyperref[iv:f44:part:scalar-gauge]{the finite scalar gauge}
in \cref{night:P3F.44} and the target-coefficient calculation
in \cref{night:P3F.49}. All source vertical coefficients inside
the cap are thus carried by its actual root divisor modules,
base-line evaluation, finite character and annular maps.

\paragraph{Pages, full products and the endpoint square.}
\phantomsection\label{iv:f52:part:return}
Combine these ordinary, toric and root maps into
\(F_\theta:X_\theta\to Y_\theta\) over the specified
scalar path. On the ordinary part it is \(J_D^{-1}\);
on a cap it is the corresponding evaluation, extending source
map and base-unit conjugation. The inverse reverses these
factors and uses the displayed inverses at their recovered
source points. For an overlap map \(G_{ij}\), its transported
map and inverse are
\[
 G_{ij}^{\rm new}=F_jG_{ij}F_i^{-1},\qquad
 (G_{ij}^{\rm new})^{-1}=F_iG_{ij}^{-1}F_j^{-1}.
\]
These are the complete gluing maps, with every finite character,
Cartier factor and integral collar cochain retained. The line
maps are fixed while the scalar varies, apart from the specified
constant parameter reparametrization.

Pull this comparison to the one- or two-cap pages of
\cref{night:P3K.26,night:P3K.28} and to the page construction
retained by \cref{iv:correction:P3K.32}. The remaining ratio
is the base line supplied by root evaluation. On the compact
page its class is \(kF\), and
\begin{equation}
 c_1(N_{\rm page})F=F^2=0,\qquad
 (c_1(N_{\rm page})+kF)^2=c_1(N_{\rm page})^2 .
\label{iv:f52:eq:VL.8}
\end{equation}
On the regular binding the base-line transition comes from
an extending ordinary disc, with fibre degree zero.
Let \(m_{\rm page}\) be the integral extension of
\(c_1(N_{\rm page})\) that is trivial on the surgery trace,
as in \cref{night:P3K.5}. For the boundary connecting
correction \(k_\partial=\delta g\), that proof gives
\[
 k_\partial^2=\delta(g\smile k_\partial|_{T^3})=0,
 \qquad
 k_\partial m_{\rm page}
      =\delta(g\smile m_{\rm page}|_{T^3})=0.
\]
Both restrictions vanish in that ordinary-disc comparison.
Thus the relative square is carried also for odd integral
gauges. The source map and its derivative carry the stable
tangent pairing.

At the selected zero, the full semigroup and unit maps carry
the Cox product, ruling and all three complex curve labels.
For every period or ruling arrow \(R\), the transported
arrow is \(F_{\rm target}RF_{\rm source}^{-1}\), with
inverse \(F_{\rm source}R^{-1}F_{\rm target}^{-1}\).
The complete unit rows and their reciprocal inverses are those
of \hyperref[iv:k73:part:fan-family]{the fan families} in
\cref{night:P3K.73}. These maps carry the physical line,
tangent bundle, relative fundamental class and product frames.
Their defining characteristic integrals and integer relative
index are therefore equal under these actual bundle maps.

For the ordinary collar, write \(a(q)=q^ku(q)\), with
\(q\ne0\). The derivative of \((q,V)\mapsto(q,a(q)V)\)
and its inverse at the recovered point are
\[
 \begin{pmatrix}1&0\\a'(q)V&a(q)\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\-a'(q)a(q)^{-2}V'&a(q)^{-1}\end{pmatrix},
 \qquad V'=a(q)V.
\]
Multiplying the lower-left block by \(s\in[0,1]\) gives
invertible matrices with the same diagonal and inverse
lower-left coefficient \(-s a'(q)a(q)^{-2}V'\).
The diagonal factors are full complex line scalings; their
degree-three transgression pulls back from
\(H^3(\mathbb C^*;\mathbb Z)=0\). Their degree-one winding
is the retained integer collar data. On the carried toric charts
the already displayed semigroup maps give the extension through
\(q=0\). This is the ordinary-frame comparison used with the
retained normal construction of \cref{iv:correction:P3K.30}.

Let \(C_{\rm old}:X_1\to X_0\) be the supplied
endpoint-to-initial closing. Its transported closing and inverse
are
\[
 C_{\rm new}=F_0C_{\rm old}F_1^{-1},\qquad
 C_{\rm new}^{-1}=F_1C_{\rm old}^{-1}F_0^{-1},\qquad
 C_{\rm new}F_1=F_0C_{\rm old}.
\]
The two line directions can be checked directly. For a source
arrow \(\tau\) on the given line with coefficient \(h(p,r)\),
conjugation by \(F=J_D^{-1}\), at \(r'=\eta r\), gives
\[
 \widetilde h(p,r')=
       \frac{s_D(p)}{s_D(\tau p)}h(p,\eta^{-1}r').
\]
Its inverse arrow over \(\tau^{-1}\) has coefficient
\[
 \widetilde h(\tau^{-1}p',r')^{-1}
 =\frac{s_D(p')}{s_D(\tau^{-1}p')}
       h(\tau^{-1}p',\eta^{-1}r')^{-1}.
\]
In the other direction, a representative coefficient
\(h_0(p,r')\) is transported by \(J_D\) to
\[
       \frac{s_D(\tau p)}{s_D(p)}h_0(p,\eta r).
\]
Thus the two canonical-section ratios are exactly inverse
coordinate changes. The root module factors and cone maps
extend these equalities at the caps and selected zero; their
full finite and annular coefficients remain in the endpoint square.

Push the original connection forward by \(F_\theta\).
Path transports then satisfy
\(P_{\rm new}F_0=F_1P_{\rm old}\), hence
\[
 C_{\rm new}P_{\rm new}
       =F_0(C_{\rm old}P_{\rm old})F_0^{-1}.
\]
On the parameter mapping tori the maps are
\([x,\theta]\mapsto[F_\theta x,\theta]\) and
\([y,\theta]\mapsto[F_\theta^{-1}y,\theta]\).
The closing square verifies both formulas on the seam.
They preserve the parameter orientation and physical circle;
the complex line maps preserve its complex orientation. The
orbit-page height and interval orientations are the explicit
ones of \cref{night:P3K.13}, carried by these same maps.
Consequently every full period unit, native product and ordinary
normal product of
\hyperref[iv:k73:part:ordinary-product]{the complete return
calculation} in \cref{night:P3K.73} is transported by this
family isomorphism. Its algorithm computes the same return
on the transported ordered fan, on each of the two parameter
domains already specified.
\end{proof}

\Needspace{10\baselineskip}
\begin{theorem}[A selected-node loop and its marked closing]\hypertarget{tag-02SX}{}\label{night:P3F.54}
\StatementRecord{night:P3F.54}{proved}{02SX}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.51}}

For the marked E7 source
\[
 y^2=x^3+3r x^2+t x+1,\qquad G=(0,1),
\]
the source together with its selected finite nodal zero has the exact
parameter
\[
 U=\mathbb C^*\setminus\{u:u^3=-1\},\qquad
 r=\frac{1-2u^3}{3u^2},\quad t_0=u^2-\frac2u .
\]
Fix an E7 sphere datum of \cref{night:P3F.41} whose only logarithmic cap
is at \(III^*\), a sufficiently small nonzero scalar, and a marked
index-one unimodular periodic fan. In particular no additional
logarithmic disc meets either member of the coalescing finite-node pair.
Over every sufficiently small disc in \(U\) the full construction
extends as a proper holomorphic submersion. The return on its boundary
is therefore isotopic to the identity, including a collision of two
unselected nodes to a type II fibre.

At a selected-cusp puncture \(u_*^3=-1\), one positive source loop has
the exact Tate and source-Cartier transition
\[
 (Z,V,q_T)\longmapsto(q_T/Z,V,q_T),\qquad
 (v_Z,v_V,h)\longmapsto(-v_Z+h,v_V,h).
\]
Its reflection on edge directions preserves no index-one unimodular
three-edge periodic fan. Thus this specified marked source, line and
annular transport does not close the chosen completion after one turn.
Its twofold cover \(a(u)=u+u^{-2}=\rho^2\) has closed source,
line, toric and finite-cap charts and gives the marked holomorphic
family there.

\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par
\par

\paragraph{The selected-node parameter.}\label{iv:f54:part:selected-node}

\par\nobreak

Use the full marked source of \cref{night:P3F.51}
\[
 y^2=P(x,t,r)=x^3+3rx^2+tx+1,\qquad G=(0,1).
\]
A singular finite fibre has a double root \(u\ne0\). The equations
\(P(u,t,r)=P_x(u,t,r)=0\) give the exact maps
\begin{equation}
 r(u)=\frac{1-2u^3}{3u^2},\qquad
 t_0(u)=u^2-\frac2u,\qquad
 P(x,t_0(u),r(u))=(x-u)^2(x+u^{-2}).
\label{iv:f54:eq:SM.1}
\end{equation}
Conversely \(P=P_x=0\) and the nonzero constant term give
\(u\ne0\); solving the two equations gives the displayed
\(r(u),t_0(u)\). On the nodal domain the inverse map is
\[
 u=\frac{rt_0-3}{2(t_0-3r^2)}.
\]
Indeed \(t_0-3r^2=-a(u)^2/3\), with
\(a(u)=u+u^{-2}\ne0\), and substitution in this fraction
recovers \(u\). Thus the map and inverse carry the source
together with its selected double root.

The selected fibre is nodal exactly when \(u^3\ne-1\). At
\(u^3=-1\) the displayed polynomial has a triple root, and
the selected fibre is the type II cusp. Thus the explicit
parameter for the marked source together with a selected
whole-zero \(I_1\) is
\begin{equation}
                         U=\mathbb C^*\setminus\{u:u^3=-1\}.
\label{iv:f54:eq:SM.2}
\end{equation}
The other finite fibres are allowed to coalesce to the II
fibre of \cref{night:P3F.51} while the selected one stays nodal.
For example, the map sends \(u=1/2\) to the selected nodal pair
\((r,t_0)=(1,-15/4)\), and \(u=-1\) to the selected cusp
pair \((r,t_0)=(1,3)\).

Their derivatives are
\begin{equation}
 r'(u)=-\frac{2(1+u^3)}{3u^3},\qquad
 t_0'(u)=\frac{2(1+u^3)}{u^2}.
\label{iv:f54:eq:SM.3}
\end{equation}
In particular the selected-node normalization is ramified
over a cusp parameter of the \(r\)-line.

The remaining constant marked coordinate equivalence is also
explicit. For \(s^3=1\), the map
\[
 x=s^2X,\quad y=s^3Y=Y,\quad t=s^4T
\]
has inverse
\[
 X=s^{-2}x,\qquad Y=y,\qquad T=s^{-4}t.
\]
It sends \(r\) to \(r/s^2\) and \(u\) to \(u/s^2\),
retains \(G=(0,1)\), and has inverse parameter map
\((r',u')\mapsto(s^2r',s^2u')\).
Its quotient coordinate is \(w=u^3\in\mathbb C^*\setminus\{-1\}\).
On each chosen cube-root sheet the inverse is \(u=w^{1/3}\);
changing that sheet is exactly one of the displayed source maps.
These arrows describe the finite quotient of the marked sources.

\par

\paragraph{The local proper family.}\label{iv:f54:part:local-family}

\par\nobreak

Fix a point of \(U\), its selected zero and a proved E7
datum whose only cap is at \(III^*\). Over a sufficiently small disc in
\(U\), retain the displayed functions \(r(u),t_0(u)\) and
the actual section \(G\). The finite Weierstrass total source
is smooth at a nodal or cuspidal fibre: at a singular point
of the cubic, its derivative with respect to \(t\) is the
nonzero root \(x\). Thus the source family is a submersion
to this small parameter disc. At infinity the full root
equations of \cref{night:P3F.51}, their relative quotient charts and their
actual marked section resolutions give the simultaneous
minimal-source map.

The cap division section is holomorphic in this parameter
disc. Indeed it is the inverse branch of multiplication by
the cap order at the recorded central point; on a reduced
root both the identity group and component norm are the
ones in \cref{night:P3F.41}. Every finite-character
averaging is the same explicit finite sum, and its remaining
unit has a holomorphic logarithm after shrinking the disc.
Its analytic root gives the family of commuting norm lifts.
The root equations, norm inverses and Cartier modules in
\hyperref[iv:f51:part:root-models]{the root-equation paragraph} and \hyperref[iv:f51:part:cartier-maps]{the Cartier-line paragraph} of \cref{night:P3F.51} use the same invariant ideals
in these relative charts. Their reciprocal line coefficients
and inverse source arrows vary holomorphically on the same disc.

At the selected node the exact holomorphic Morse chart is
the one in \hyperref[iv:f54:part:node-chart]{the nodal-chart paragraph} of \cref{night:P3F.54}; at a point of \(U\) its square-root
branches are fixed on the small disc. The chosen fan and
the physical line character therefore have fixed marked
charts. Their monomial face maps and all cap annular maps
remain holomorphic in the source parameter. A fixed
sufficiently small scalar works uniformly on the compact
closure of this disc, by the strict norm estimate on the
common ordinary complement. The resulting glued family
is proper and is a holomorphic submersion on that disc.

Consequently the return around the boundary of such a
disc is isotopic to the identity by the actual smooth
bundle over the disc: choose a smooth horizontal complement
to the vertical tangent bundle and lift radial paths from
its centre. Properness makes these lifts complete on the
closed disc. Write \(\Phi_u\) for transport from the
centre to \(u\) along its radial path. Then
\[
 (u,x)\longmapsto\Phi_u(x),\qquad
 y\longmapsto\bigl(u,\Phi_u^{-1}(y)\bigr)
\]
are inverse fibre trivializations; \(\Phi_u^{-1}\) is transport
along the reversed path. Contracting the boundary loop radially,
with these full transport maps, gives an isotopy of its return
to the identity. This
includes a collision of two
unselected nodal fibres to a type II fibre: the source
surface remains smooth, the selected nodal chart persists,
and the starred cap maps remain the same full-coefficient
maps. The discs lie in \eqref{iv:f54:eq:SM.2}, where the selected zero is
nodal, and keep every finite source fibre unmodified.
The fixed datum has its sole logarithmic cap at \(III^*\);
the colliding finite fibres are precisely the unmodified ones.

\par

\paragraph{The nodal chart and its continuation.}\label{iv:f54:part:node-chart}

\par\nobreak

Put \(X=x-u\), \(q=t-t_0(u)\), and
\[
                         a(u)=u+u^{-2}.
\]
In the actual smooth source near its selected singular
point the equation becomes
\begin{equation}
 y^2=X^2(X+a(u))+q(X+u),\qquad
 q=\frac{y^2-X^2(X+a(u))}{X+u}.
\label{iv:f54:eq:SM.4}
\end{equation}
For \(a(u)\ne0\), choose a chart
\(|X|<c\min(|a(u)|,|u|)\), with \(0<c<1\), and fix the
two square-root branches on it. Define
\begin{equation}
 \xi=\frac{y-X\sqrt{X+a(u)}}{\sqrt{X+u}},\qquad
 \eta=\frac{y+X\sqrt{X+a(u)}}{\sqrt{X+u}}.
\label{iv:f54:eq:SM.5}
\end{equation}
These are actual holomorphic coordinates near \(X=y=0\):
their Jacobian in \((X,y)\) is
\(-2\sqrt{a(u)}/u\), which is nonzero. Their product is
exactly \(q\). For the full inverse put
\[
 F_u(X)=2X\frac{\sqrt{X+a(u)}}{\sqrt{X+u}},
 \qquad F'_u(0)=\frac{2\sqrt{a(u)}}{\sqrt u}\ne0.
\]
Let \(H_u\) be the unique local holomorphic inverse of \(F_u\).
Then
\[
 X=H_u(\eta-\xi),\qquad
 y=\frac{\xi+\eta}{2}\sqrt{H_u(\eta-\xi)+u},
 \qquad q=\xi\eta,\quad x=X+u,\quad t=t_0(u)+q.
\]
The difference and sum of \eqref{iv:f54:eq:SM.5} give these formulas, and
substitution gives both inverse composites. They depend
holomorphically on \(u\) on every chosen branch disc.

At \(u_*\) with \(u_*^3=-1\), \(a'(u_*)=3\). On a small
positive loop about \(u_*\), the square root of \(X+a(u)\)
changes sign, while that of \(X+u\) can be retained on a
single analytic branch. The exact final chart map is
\begin{equation}
                              (\xi,\eta)\longmapsto(\eta,\xi).
\label{iv:f54:eq:SM.6}
\end{equation}
Thus the two normalization branches of the selected nodal
fibre are exchanged. Their ordered Picard gluing map is
reversed: an identification \(L_{p_+}\to L_{p_-}\) is
replaced by its inverse \(L_{p_-}\to L_{p_+}\).
The branch exchange and this inversion are involutions.
The complete line coefficient and the completion map are
computed in \hyperref[iv:f54:part:tate-line]{the Tate, line and fan-transition paragraph} of \cref{night:P3F.54}.

\par

\paragraph{The full Tate, line and fan transition.}\label{iv:f54:part:tate-line}

\par\nobreak

The source-line transition in \hyperref[iv:f54:part:node-chart]{the nodal-chart paragraph} of \cref{night:P3F.54} is computed on the
actual Tate model, retaining the line frame. In the selected
node chart let \(\Delta(t,r)\) denote the discriminant
polynomial \eqref{iv:f51:eq:S51.3}, without its factor 16. The exact identities
are
\begin{equation}
 f(t_0)=-a(u)^2/3,\qquad
 \Delta_t(t_0)=-4u\,a(u)^3,\qquad
 j=-\frac{64a(u)^3}{u\,q}+O(1).
\label{iv:f54:eq:SM.7}
\end{equation}
The actual Tate parameter \(q_T\), obtained from the inverse
of its \(j\)-series, is consequently
\begin{equation}
                q_T=-\frac{u}{64a(u)^3}q+O(q^2).
\label{iv:f54:eq:SM.8}
\end{equation}
For a sufficiently small fixed loop about \(u_*\), choose the
base collar with \(|q|\) uniformly small relative to \(|a|^3\).
Write the complete map as \(q_T=Q_u(q)=q\,v(u,q)\), where
\[
 v(u,0)=-\frac{u}{64a(u)^3}\ne0.
\]
The full unit \(v\) is retained. The analytic inverse
\(q=Q_u^{-1}(q_T)\) exists on the chosen smaller collar,
since \(Q'_u(0)=v(u,0)\ne0\), and both composites preserve
the original base point. Uniform shrinking makes
\(v(u,q)/v(u,0)\) take values in a disc about one.
On the small loop the winding of \(u\) is zero and that
of \(a(u)\) is one. Thus the full \(q_T/q\) has winding
\(-3\), including all its higher terms.

The Tate Weierstrass model has \(c_4\) a unit with value one.
The source has \(c_4=16a^2+O(q)\). Its actual marked
Weierstrass scaling is therefore \(h=2\sqrt a\) times a
holomorphic unit with a fixed fourth-root branch. On one
positive loop about \(u_*\), that unit has no monodromy and
\(h\) changes sign. Write the full short-coordinate map and inverse as
\[
 x=h^2x_T+b(u,q),\quad y=h^3y_T,\qquad
 x_T=h^{-2}(x-b(u,q)),\quad y_T=h^{-3}y.
\]
Here \(h^4=c_{4,S}/c_{4,T}\); the full unit in
\(h=2\sqrt a\,\bigl(c_{4,S}/(16a^2c_{4,T})\bigr)^{1/4}\)
has value one at \(q=0\) and uses the fixed branch.
The function \(b\) is the actual short-coordinate translation.
At the endpoint \(h\) changes sign and \(b\) returns, so the
source comparison is \((x_T,y_T)\mapsto(x_T,-y_T)\).
It fixes the zero section and is elliptic inversion.
Its multiplicative Tate arrow is \(Z\mapsto Z^{-1}\),
with itself as inverse and \(q_T\) fixed. The logarithm
of the normalized period has the change \(-3\) just computed.

Let \(a_{\rm L}\) be the given integer coefficient of the
line point, and \(P\) the Tate point of \(a_{\rm L}G\).
The function \(a(u)\) keeps its preceding definition.
The line \(\mathcal O(a_{\rm L}G-O)\) is represented by
\begin{equation}
       (Z,V)\sim(q_T Z,P V).
\label{iv:f54:eq:SM.9}
\end{equation}
On \(0<|q_T|<1\), take the full convergent product
\[
 \Theta(Z)=(1-Z)\prod_{n\ge1}(1-q_T^n)
                 (1-q_T^nZ)(1-q_T^n/Z).
\]
Reindexing its factors gives the exact identities
\begin{equation}
 \Theta(q_TZ)=-Z^{-1}\Theta(Z),\qquad
 \Theta(Z^{-1})=-Z^{-1}\Theta(Z).
\label{iv:f54:eq:SM.10}
\end{equation}
Its ratio \(f_P(Z)=\Theta(Z/P)/\Theta(Z)\) has divisor
\((P)-(O)\) and multiplier \(P\). It identifies \eqref{iv:f54:eq:SM.9}
with the source Cartier line and its canonical meromorphic
section. Multiplication by \(f_P\) and by \(f_P^{-1}\)
are inverse maps between their corresponding fractional line
modules, including the divisor at \(P\) and \(O\).
On the continued chart \(P'=P^{-1}\),
and
\begin{equation}
 f_{P^{-1}}(Z^{-1})=P f_P(Z).
\label{iv:f54:eq:SM.11}
\end{equation}
Thus the divisor-compatible transition and its inverse are
\[
 J_P(Z,V)=(Z^{-1},PV),\qquad
 J_P^{-1}(Z',V')=((Z')^{-1},P^{-1}V').
\]
Equivalently \(J_P^{-1}=J_{P^{-1}}\) on the continued
line. Reindex by the new Tate deck
\[
 D_{P^{-1}}(Z',V')=(q_TZ',P^{-1}V'),\qquad
 D_{P^{-1}}^{-1}(Z',V')=(q_T^{-1}Z',PV').
\]
The two line factors cancel, giving the literal
node-annulus transition
\begin{equation}
                (Z,V,q_T)\longmapsto(q_T/Z,V,q_T).
\label{iv:f54:eq:SM.12}
\end{equation}
Its square is the identity. The root of \(a\) exchanges
the two local branches; every finite multiple of \(G\)
avoids the critical point at the limiting cusp because a
section \(s\) satisfies \(\pi\circ s=\mathrm{id}\), and hence
\(d\pi\circ ds=1\) at its point. Thus the divisor avoids
the critical point, and this coefficient-one Cartier frame
extends across that local source neighbourhood.

The source translation and its Hom lift are also transported:
their Tate form is
\((Z,V)\mapsto(g^{-1}Z,\lambda q C\,V)\), with actual
nonzero base units \(g,C\). Equation \eqref{iv:f54:eq:SM.12} changes
\(g\) to \(g^{-1}\) and leaves its scalar factor fixed.
Write \(T(Z,V)=(q_T/Z,V)\). On this punctured collar,
the old suspension and its inverse are
\[
 B(Z,V)=(g^{-1}Z,\lambda q C V),\qquad
 B^{-1}(Z,V)=(gZ,(\lambda q C)^{-1}V).
\]
The continued map is \(B'(Z,V)=(gZ,\lambda q C V)\),
with inverse \((g^{-1}Z,(\lambda q C)^{-1}V)\).
Direct substitution gives \(TB=B'T\) and \(T^2=1\).
The base \(q\) is recovered through \(Q_u^{-1}\), so every
full coefficient and its derivative occurs at the same base
point. The \(V\)-coefficient of \(T\) is one; it intertwines
the physical line circle exactly. The \(III^*\) cap data have holomorphic
coefficients on the full small \(u\)-disc, including
\(u_*\); their division section, unit root and finite
character can be chosen there by the exact constructions
of \cref{night:P3F.41,night:P3F.51}. Their annular
comparison and its inverse are the full zero-cochain
translations in \hyperref[iv:f51:part:cartier-maps]{the Cartier-line paragraph} of \cref{night:P3F.51},
with the same finite character and cap.

On the cone-height lattice \eqref{iv:f54:eq:SM.12} is
\begin{equation}
             (v_Z,v_V,h)\longmapsto(-v_Z+h,v_V,h).
\label{iv:f54:eq:SM.13}
\end{equation}
Its action on edge directions is
\(J=\operatorname{diag}(-1,1)\). It admits no invariant
index-one unimodular periodic three-edge triangulation,
even allowing an affine translation. Indeed the three
unoriented primitive edge directions have the three
distinct nonzero reductions in \(\mathbb F_2^2\).
Since \(J\) is the identity modulo two, an invariant
triangulation would require it to preserve each edge
line separately. For \(e=(x,y)\),
\(\det(Je,e)=-2xy\). An invariant real line is therefore
one of the two coordinate axes, whereas the three primitive
edge lines have distinct nonzero reductions. This is a
contradiction. An affine translation leaves this linear
edge-direction map unchanged.

Thus one loop about this selected-cusp puncture does not
close the chosen one-vertex toroidal completion under this
specified marked source, line and annular transport. Its
second iterate has the identity lattice and Cartier-line
transition \eqref{iv:f54:eq:SM.12}, and the finite cap coefficient
charts return as above. Using these literal transition maps
in the construction gives the marked holomorphic family
on the double cover \(a=\rho^2\). Since \(a'(u_*)=3\),
the local base arrow is \(u=a^{-1}(\rho^2)\).
Its two sheet inverses are the chosen values
\(\rho=\pm\sqrt{a(u)}\); the deck is \(\rho\mapsto-\rho\).
The full source/line endpoint arrow is the involution \(T\),
so its twofold composite and the height composite are both
identities, together with their inverses. This explicit double-cover family is the input of
\cref{night:P3F.56}. Its proof computes the physical vertical-fan
return through the ambient trace and the actual circle line.
The endpoint arrows established here supply its analytic closing;
the trace, normal bundle and cap maps supply its mapping class.

The calculations in \cref{iv:programs} verify the full
selected-node and Tate identities, the line and height
involutions, and their source/parameter inverse maps.

\end{proof}

\begin{theorem}[The oriented lifted source-cusp link]\hypertarget{tag-02SY}{}\label{night:P3F.55}
\StatementRecord{night:P3F.55}{proved}{02SY}{\SeriesRef{night:P3F.56}}
Let
\begin{equation}
 f(s,\rho)=(X,Y,R)
       =(s^2-\rho^2,\ s(s^2-\rho^2),\ \rho):
                    \mathbb C^2\longrightarrow\mathbb C^3.       
\label{iv:f55:eq:CL.1}
\end{equation}
Give both complex spaces their complex orientations. Choose a small positive
\(\epsilon\), put \(L_\epsilon=f^{-1}(S^5_\epsilon)\), and give this
three-manifold the outward boundary orientation of
\(f^{-1}(B^6_\epsilon)\). Choose a point of \(S^5_\epsilon\) outside its
image and an orientation-preserving stereographic chart
\(\psi:S^5_\epsilon\setminus\{p\}\to\mathbb R^5\).
For any positive constant \(\eta\), define
\begin{equation}
 h(s,\rho)=\eta\,
       \frac{\operatorname{Re}(s\overline\rho)}
            {\sqrt{|s|^2+|\rho|^2}},\qquad
 e=(\psi f,h):L_\epsilon\longrightarrow\mathbb R^5\times\mathbb R.
\label{iv:f55:eq:CL.2}
\end{equation}
Then \(L_\epsilon\) is an oriented three-sphere, \(e\) is a smooth
embedding, and its Haefliger invariant in the convention of
\cite[Theorem~4.1, p.~1493]{GauniyalTurchin2026Root} is \(+1\).

The ambient and circle-line comparison with the completed source-parameter family is given in \cref{night:P3F.56}.
\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par

\paragraph{The sphere, immersion and double locus.}\label{iv:f55:part:link}

The function
\[
 \|f(s,\rho)\|^2
   =|s^2-\rho^2|^2+|s(s^2-\rho^2)|^2+|\rho|^2
\]
is proper and has strictly positive derivative along every positive radial
ray away from the origin: its three summands scale by \(r^4,r^6,r^2\),
respectively, and cannot vanish simultaneously away from zero. Each ray
therefore meets \(L_\epsilon\) once and transversely. For \(u=(u_1,u_2)\in S^3\), let \(r(u)>0\) be the unique solution of
\[
 |u_1^2-u_2^2|^2r^4+
 |u_1(u_1^2-u_2^2)|^2r^6+|u_2|^2r^2=\epsilon^2.
\]
The positive derivative proves smooth dependence. The inverse maps are
\[
 L_\epsilon\longrightarrow S^3,\quad p\longmapsto p/|p|,
 \qquad u\longmapsto r(u)u.
\]
The radial vector points outward on both boundaries, so these maps
preserve their orientations. Properness follows also from
\(\rho=R\) and \(|s|^2\leq |X|+|R|^2\).

The actual derivative is
\begin{equation}
 df=\begin{pmatrix}
       2s&-2\rho\\
       3s^2-\rho^2&-2s\rho\\
       0&1
     \end{pmatrix}.                                               
\label{iv:f55:eq:CL.3}
\end{equation}
Its three minors generate
\[
 (2s,\,3s^2-\rho^2,\,2\rho(s^2-\rho^2))=(s,\rho^2).
\]
Thus its only rank drop is at the origin. The quotient-algebra
isomorphism and inverse are
\[
 \mathbb C\{\rho\}/(\rho^2)\longrightarrow
 \mathbb C\{s,\rho\}/(s,\rho^2),\quad [a]\longmapsto[a],
 \qquad [b(s,\rho)]\longmapsto[b(0,\rho)].
\]
They identify the basis \(1,\rho\) and its complex dimension two. The radial transversality above implies that
\(f|_{L_\epsilon}\) is an immersion into \(S^5_\epsilon\).

Two points with the same image have the same \(\rho\) and the same
\(s^2\). The unequal pair is \(s,-s\), and the equality of the second
coordinates is \(2s(s^2-\rho^2)=0\). Thus the complete double locus is
\begin{equation}
 L_+=\{s=\rho,\ |\rho|=\epsilon\},\qquad
 L_-=\{s=-\rho,\ |\rho|=\epsilon\}.                                
\label{iv:f55:eq:CL.4}
\end{equation}
Its image is \(D=\{(0,0,\rho):|\rho|=\epsilon\}\).
There are no triple points. At a double point the two transverse complex
directions are \((2\rho,2\rho^2,0)\) and
\((-2\rho,2\rho^2,0)\). Their determinant in the \((X,Y)\)-plane is \(8\rho^3\),
with real determinant \(|8\rho^3|^2>0\). Thus the sheets meet
transversely along their common complex \(\rho\)-line.
Their restrictions to the links therefore meet transversely along \(D\).
The projected immersion is generic in the precise sense of the theorem.

On the two double branches \(h=\pm\eta|\rho|/\sqrt2\).
Consequently \eqref{iv:f55:eq:CL.2} separates every pair not separated by \(f\).
It is an injective immersion of a compact manifold, hence an embedding.
Its inverse on its image recovers \((X,Y,R)\) through
\(\psi^{-1}\), then \(\rho=R\), and \(s=Y/X\) on \(X\ne0\).
At \(X=0\), one has \(\rho\ne0\); the positive or negative
height selects \(s=\rho\) or \(s=-\rho\), respectively.
The immersion charts give smooth local inverses along the
two separated branches.

\paragraph{The oriented double link and its push.}\label{iv:f55:part:double-link}

We use the outward-normal-first boundary convention and the transverse
intersection orientation specified in \cite[pp.~1469--1471]{GauniyalTurchin2026Root}.
For the two complex sheets in \(\mathbb C^3\), their common complex
line has its complex orientation: the complementary complex directions
give a positive real determinant. On the link the outward common radial
vector precedes its phase vector. Thus the Ekholm orientation of \(D\)
is increasing \(\arg\rho\), and the induced orientations on both
\(L_+\) and \(L_-\) are also increasing \(\arg\rho\).
The two transverse complex lines \(s=\rho\) and \(s=-\rho\) meet at
the origin with intersection number \(+1\). Equivalently their radial
images form the positively oriented Hopf link. Hence
\begin{equation}
                         \operatorname{lk}(L_+,L_-)=1.            
\label{iv:f55:eq:CL.5}
\end{equation}

The theorem's invariant \(E\) uses a normal field on the entire double
preimage whose pushed union has zero class in the complement. We give
that field explicitly. On either branch set
\begin{equation}
                         v_\pm=\overline\rho\,\partial_s.         
\label{iv:f55:eq:CL.6}
\end{equation}
These vectors are tangent to \(L_\epsilon\): at \(X=Y=0\), the
differential of \(\|f\|^2\) depends only on the real radial
\(\rho\)-coordinate, which \eqref{iv:f55:eq:CL.6} leaves fixed. They are transverse
to the double circle. The constant \(\partial_s\) framing has
self-linking zero. Indeed the holomorphic coordinates
\((s\mp\rho,\rho)\) identify its small push with a parallel complex
disc disjoint from the core disc. Multiplication by \(\overline\rho\)
has winding \(-1\), so the self-linking of each pushed branch is
\(-1\). Together with \eqref{iv:f55:eq:CL.5}, each total linking is
\(-1+1=0\), the zero-class requirement in
\cite[equations~(4.1)--(4.2), p.~1493]{GauniyalTurchin2026Root}.

The two derivatives of \eqref{iv:f55:eq:CL.6} satisfy
\begin{equation}
 df_{\rho,\rho}(v_+)+df_{-\rho,\rho}(v_-)
                    =(0,4|\rho|^2\rho,0).                       
\label{iv:f55:eq:CL.7}
\end{equation}
For \(c>0\), the sphere-valued push is
\[
 P_c(\rho)=\frac{(0,c\rho,\rho)}{\sqrt{1+c^2}},
 \qquad |\rho|=\epsilon.
\]
Its derivative at \(c=0\) is \((0,\rho,0)\); the prescribed
derivative \eqref{iv:f55:eq:CL.7} is obtained by \(c=4\epsilon^2t\).
The inverse on this circle is \(\rho=\sqrt{1+c^2}R\).
The hypersurface equation \eqref{iv:f55:eq:CL.9} has value
\(c^2\rho^2/(1+c^2)\ne0\) there, so variation through positive
\(c\) is an explicit complement isotopy to the link of the complex line
\begin{equation}
                         (X,Y,R)=(0,c\rho,\rho),\qquad c>0.       
\label{iv:f55:eq:CL.8}
\end{equation}
The image of \eqref{iv:f55:eq:CL.1} is the reduced hypersurface
\begin{equation}
                         Y^2-X^2(X+R^2)=0.                      
\label{iv:f55:eq:CL.9}
\end{equation}
The local ring map is
\[
 \frac{\mathbb C\{X,Y,R\}}{(Y^2-X^2(X+R^2))}
 \longrightarrow\mathbb C\{s,\rho\},\qquad
 (X,Y,R)\longmapsto(s^2-\rho^2,s(s^2-\rho^2),\rho).
\]
It is finite because \(s^2=X+R^2\), and on \(X\ne0\) has
inverse \((s,\rho)=(Y/X,R)\). The element \(X+R^2\) has
valuation one along its smooth zero divisor, so it is not a square
in the fraction field of \(\mathbb C\{X,R\}\). Thus the displayed
quadratic in \(Y\) is irreducible. The target local ring is regular
and integrally closed; this finite birational map is the
normalization. Its generic multiplicity is one, preserving
the complex fundamental cycle in the linking calculation.
On the disc bounded by \eqref{iv:f55:eq:CL.8}, the left side of \eqref{iv:f55:eq:CL.9} is
\(c^2\rho^2\). Its winding is \(+2\). A small transverse analytic
perturbation gives the same two positive intersections, so the oriented
linking number of the pushed circle and the immersed link is
\begin{equation}
                                  E=2.                           
\label{iv:f55:eq:CL.10}
\end{equation}
The complex disc has the increasing-\(\arg\rho\) boundary
orientation. Its positive intersections therefore compute the
specified push in the cited formula.

\paragraph{The Stiefel and quaternion maps.}\label{iv:f55:part:stiefel}

Némethi--Pintér, Theorem 1.2.2, Proposition 4.2.3 and Proposition 6.1.1,
apply to the holomorphic germ \eqref{iv:f55:eq:CL.1}, whose isolated rank drop was proved
above. The quotient of its minor ideal has basis \(1,\rho\). Their
complex Smale class is therefore \(2[u]\), and its realification is
\begin{equation}
                  \Omega(f)=-2[L]\in\pi_3(SO(5)).                
\label{iv:f55:eq:CL.11}
\end{equation}
Here we retain their literal convention
\(q=z+w j\), with \((z,w)\) carrying the complex orientation,
\(L_q(p)=qp\), and \(u_q(p)=pq\) in its complex two-dimensional
matrix representation. The complex matrix and its inverse are
\[
 u_q=\begin{pmatrix}z&-\overline w\\w&\overline z\end{pmatrix},
 \qquad u_q^{-1}=u_q^*.
\]
Let \(R_q(p)=pq\) and \(\operatorname{Ad}_q(p)=qpq^{-1}\).
Realification sends \(u_q\) to \(R_q\), and
\(\operatorname{Ad}_qR_q=L_q\). All three inverses replace
\(q\) by \(q^{-1}=\overline q\).
Since \([\operatorname{Ad}]=2[L]\), the induced homomorphism
gives \([R]=[L]-[\operatorname{Ad}]=-[L]\).

The actual link-frame comparison uses the extension
\[
 F(s,\rho,t)=f(s,\rho)+tN(s,\rho),\qquad
 N=\overline{(3s^2-\rho^2,-2s,2\rho(s^2-\rho^2))}.
\]
At \(t=0\), the complex determinant of
\((\partial_s f,\partial_\rho f,N)\) is the sum of squared
moduli of these minors and is positive on the link.
In the source and target stereographic frames \(\zeta,\nu\)
its real differential is
\[
 J=\nu^{-1}(dF)\zeta,\qquad
 J^{-1}=\zeta^{-1}(dF)^{-1}\nu.
\]
The two frame-change maps extend over their contractible chart
domains. In chart coordinates \(x\in\mathbb R^5\), the
homotopy \(G((1-t)x)\) contracts each such map to its constant
value through invertible matrices. Their restrictions add zero
in \(\pi_3(SO(6))\).
Proposition~6.1.1 identifies this stabilized differential
with the link Smale class. The natural projection
\(SO(5)\to V_{5,3}\) and stabilization \(SO(5)\to SO(6)\)
induce the isomorphisms in Section~2.4, pp.~519--521.
These are the framing arrows used in \eqref{iv:f55:eq:CL.11}.

We next compute the morphism needed by the coefficient
\(\Omega_{S^2}\) in Gauniyal--Turchin. The fibre inclusion
\(S^2\to V_{5,3}\) is the orbit of the last vector under a fixed
three-plane rotation. Its quaternion lift is
\(\operatorname{Ad}_q(p)=qpq^{-1}\). Proposition 4.2.2(c) of
Némethi--Pintér gives \([\operatorname{Ad}]=2[L]\) stably.
The projection of this lift is
\begin{equation}
                            q\longmapsto qi q^{-1}.              
\label{iv:f55:eq:CL.12}
\end{equation}
In the ordered imaginary basis \((i,j,k)\), its formula is
\[
 (z,w)\longmapsto
 \bigl(|z|^2-|w|^2,\,
       2\operatorname{Im}(zw),\,-2\operatorname{Re}(zw)\bigr).
\]
Its Hopf invariant is \(-1\) in the specified complex source orientation. To check the sign directly, its circle fibres are
\[
          (z,w)\longmapsto(ze^{i\theta},we^{-i\theta}).
\]
At \(q=1\) the derivative on the complementary \(w\)-plane is
\((u,v)\mapsto(2v,-2u)\) in the ordered \(j,k\)-plane, with
positive determinant. Thus the oriented fibre over \(i\) is the
positive \(z\)-circle. The oriented fibre over \(-i\) is the
negative \(w\)-circle, by the same right-action vector \(qi\).
Their linking number in the complex-oriented three-sphere is \(-1\),
which proves the assertion.

The Whitehead square \([\operatorname{id}_{S^2},
\operatorname{id}_{S^2}]\) has Hopf invariant \(+2\): the attaching
map of the oriented top cell of \(S^2\times S^2\), followed by
the fold of its two two-spheres, has cup square
\((a+b)^2=2ab\). The Hopf fibration exact sequence identifies
\(\pi_3(S^2)\) with \(\mathbb Z\) by this linking invariant.
The projection in \(SO(2)\to SO(3)\to S^2\) induces an
isomorphism on \(\pi_3\), since
\(\pi_3(SO(2))=\pi_2(SO(2))=0\).
The lift of \eqref{iv:f55:eq:CL.12} is \(\operatorname{Ad}\).
Include \(SO(3)\) in \(SO(5)\), fixing two vectors, and then
project to \(V_{5,3}\). This gives exactly the last-vector
fibre inclusion, whose third vector is \(\operatorname{Ad}_q(i)\).
Thus the Whitehead square is \(-2\) times \eqref{iv:f55:eq:CL.12}, and its image is
\begin{equation}
       [\operatorname{id},\operatorname{id}]
                \longmapsto-2[\operatorname{Ad}]=-4[L].         
\label{iv:f55:eq:CL.13}
\end{equation}
Combining \eqref{iv:f55:eq:CL.11} and \eqref{iv:f55:eq:CL.13}, with both arrows typed, gives
\begin{equation}
                             \Omega_{S^2}(f)=\frac12.             
\label{iv:f55:eq:CL.14}
\end{equation}

\paragraph{The lifted-link invariant.}\label{iv:f55:part:invariant}

The hypotheses of \cite[Theorem~4.1, p.~1493]{GauniyalTurchin2026Root} hold:
the lift is an actual embedding; its projection is a generic immersion;
both double-preimage components are explicitly oriented; their required
total-link-zero framing and its push have been computed; and the
Stiefel coefficient uses their Whitehead generator. The spherical
version stated directly before that theorem applies after the chosen
stereographic chart. Its formula gives
\begin{equation}
 \mathcal H(e)
   =\frac12\operatorname{lk}(L_+,L_-)
      +\frac16E(f)+\frac13\Omega_{S^2}(f)
   =\frac12+\frac13+\frac16=1.                                  
\label{iv:f55:eq:CL.15}
\end{equation}
Changing \(\eta\) through positive values is a literal isotopy of
embeddings, since the projected double pairs remain separated.
The same holds for any interpolation of the height that preserves
the displayed two-branch order.

\paragraph{The Seifert-surface convention.}\label{iv:f55:part:seifert}

One-point compactification gives
\[
 \kappa:\pi_0\operatorname{Emb}(S^3,\mathbb R^6)\longrightarrow C_3^3,
 \qquad [e]\longmapsto[\iota\circ e].
\]
Its inverse removes a point outside the embedded sphere and uses
an oriented stereographic chart. A generic point misses an
entire isotopy trace, of dimension four in dimension six, so
these constructions are inverse on isotopy classes. Connected
sums use the same oriented ball, and \(\kappa\) is a group
isomorphism. Both boundary conventions are outward-normal-first.
The corrected formula \cite[Corollary~2.6, p.~3]{Takase2005} gives
\begin{equation}
 \mathcal H_{\rm T}(e)
      =\frac{e(\nu V)^2-\sigma(V)}8                 
\label{iv:f55:eq:CL.16}
\end{equation}
for an actual oriented Seifert embedding \(V^4\subset S^6\).
Gauniyal--Turchin, Theorem 4.1, gives the group isomorphism used in
\eqref{iv:f55:eq:CL.15}. We compare them on an explicitly nonzero embedded projection.

The punctured Kummer embedding \(V\subset S^5\) and its
signature \(\sigma(V)=-16\) are supplied by
\cite[Proposition~4.1 and Remark~4.2, pp.~7--8]{Takase2005}.
The equatorial inclusion induces the suspension homomorphism;
\cite[Theorem~5.17 and its compression argument, pp.~420--421]{Haefliger1966}
identifies its image with the even subgroup of \(C_3^3\).
Choose the positive unit normal \(n_5\) to \(V\) in \(S^5\)
and the equatorial unit normal \(n_6\). The normal trivialization is
\[
 V\times\mathbb R^2\longrightarrow\nu_{S^6}V,\qquad
 (p,a,b)\longmapsto a n_5(p)+b n_6(p),
\]
with inverse given by the inner products with this frame.
Thus \(e(\nu V)=0\). Choose a point of \(S^5\) outside
this compact surface and an orientation-preserving stereographic
chart. The boundary becomes an actual embedding
\(g:S^3\hookrightarrow\mathbb R^5\), with empty double locus,
and the same Seifert surface in \(\mathbb R^5\).

Use the oriented boundary identification of Némethi--Pintér, Section
2.4, with the same outward-normal-first convention. Their sign-refined
Theorem 9.1.6, applied to the embedded Seifert surface, gives
\begin{equation}
                 \Omega_a(g)=\frac32\sigma(V)=-24
                         \quad\hbox{in the }[L]\hbox{ convention}.
\label{iv:f55:eq:CL.17}
\end{equation}
The literal fibre-inclusion morphism \eqref{iv:f55:eq:CL.13} sends the Whitehead
square to \(-4[L]\). It follows that
\(\Omega_{S^2}(g)=6\). Since the double locus is empty, the two
linking terms in Gauniyal--Turchin's formula vanish, and hence
\begin{equation}
                  \mathcal H(g)=6/3=2
                    =\frac{0-(-16)}8=\mathcal H_{\rm T}(g).
\label{iv:f55:eq:CL.18}
\end{equation}
In particular this is a nonzero element of the embedding group.
On the Euclidean embedding group the two isomorphisms are
\(\mathcal H\) and \(\mathcal H_{\rm T}\circ\kappa\).
Their composite automorphism of \(\mathbb Z\) is
\(n\mapsto cn\), with \(c=\pm1\). Equation \eqref{iv:f55:eq:CL.18} gives
\(2c=2\), so \(c=1\). Under the proved identification \(\kappa\), this gives
\begin{equation}
                           \mathcal H=\mathcal H_{\rm T}
\label{iv:f55:eq:CL.19}
\end{equation}
on the entire group, with its specified orientation convention.
This identifies the local value \(+1\) in \eqref{iv:f55:eq:CL.15} with the
corrected Seifert-surface formula. The embedded-projection
comparison \(\mathcal H(g)=-\Omega_a(g)/12=-\sigma(V)/8\)
is also \cite[Proposition~6.8 and proof, author-preprint p.~19]{Sakai2015Root}.

The quaternion and Smale-invariant comparison uses
\cite[\S2.4, pp.~519--521; Propositions 4.2.2--4.2.3, p.~523;
Proposition 6.1.1, pp.~526--528; Theorem 9.1.6, p.~534]{NemethiPinter2015Root}.
Its crosscap formula is Theorem~1.2.2, p.~515, and its complex
formula is Theorem~5.1.1, p.~525.
The link formula uses \cite[orientation conventions, pp.~1469--1471;
equations (4.1)--(4.3), Theorem~4.1 and its spherical-knot
qualification, pp.~1492--1493]{GauniyalTurchin2026Root}.
For the same oriented Kummer test use
\cite[Corollary~2.6, p.~3; Proposition~4.1 and Remark~4.2,
pp.~7--8 of the correction preprint]{Takase2005}, together with
\cite[Theorem~5.17 and preceding compression argument,
pp.~420--421]{Haefliger1966}.
The direct comparison for an embedding into the five-dimensional
space is \cite[Proposition~6.8 and proof, author-preprint p.~19]{Sakai2015Root}.

The crosscap multiplicity can also be seen in the perturbation
\[
 f_\varepsilon(s,\rho)=
 (s^2-\rho^2,\,s(s^2-\rho^2+\varepsilon),\,\rho),
 \qquad\varepsilon\ne0.
\]
Its minor ideal is \((s,\rho^2-\varepsilon)\).
At either point \((0,\rho_0)\), \(\rho_0^2=\varepsilon\),
take source coordinates
\((u,t)=(s,s^2-\rho^2+\varepsilon)\), with inverse
\(s=u,\rho=\sqrt{u^2+\varepsilon-t}\) on the branch through
\(\rho_0\). The target coordinate change and inverse are
\[
 (X,Y,R)\longmapsto(A,B,C)=(X+R^2,Y,X+\varepsilon),
 \quad (X,Y,R)=(C-\varepsilon,B,\sqrt{A-C+\varepsilon}).
\]
Its Jacobian determinant is \(-2R\ne0\) on this chart.
The germ becomes exactly \((u^2,ut,t)\), the ordinary crosscap.
Every fibre has at most two points, because \(R,X\) recover
\(\rho,s^2\). Thus there are two crosscaps and no triple point.
The exact ideal, polynomial and rational calculations are
recorded in \cref{iv:programs}.

\end{proof}

\begin{theorem}[The selected-cusp source return]\hypertarget{tag-02SZ}{}\label{night:P3F.56}
\StatementRecord{night:P3F.56}{proved}{02SZ}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.5}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.55}, \SeriesRef{night:P3F.9}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.30}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.7}}

Use the marked \(E_7\) source of \cref{night:P3F.54},
\[
 y^2=x^3+3r(u)x^2+t x+1,\qquad G=(0,1),\qquad
 r(u)=\frac{1-2u^3}{3u^2},\quad t_0(u)=u^2-\frac2u.
\]
Fix either one-cap sphere datum of \cref{night:P3F.41}:
\[
 \begin{array}{c|c|c}
 (M,Q)&\text{order at }III^*&\text{root fibre}\\ \hline
 (\mathcal O(2G-O),G)&m=4l+3,\ l\ge0&III\\
 (\mathcal O(G-O),2G)&m=4l,\ l\ge1&\text{smooth}.
 \end{array}
\]
Keep its norm numerator \(n=\pm1\), its line lift and finite character,
and its sufficiently small nonzero scalar fixed. There is no additional
logarithmic disc on either member of the coalescing finite-node pair.
Use the standard vertical-edge toric fan of this construction.

Let \(u_*^3=-1\), and take the closed twofold source family
\[
 u+u^{-2}=\rho^2,\qquad u(0)=u_*.
\]
For one positive \(\rho\)-loop its forward physical return \(\Phi\)
has
\[
 A_{M,\rm Jin}(f)=-1,\qquad [\Phi]=-1\in\Theta_7\cong\mathbb Z/28.
\]
Here \(f:S^2\times S^3\to S^2\times S^3\) is the quotient of that physical return with the orientations
and physical-line Hopf transfer of \cref{night:P3F.22} as explicitly identified in \cref{night:P3K.68}. This is two positive turns about \(u_*\)
in the marked source parameter; the scalar has zero winding.
The sphere mapping torus is
\((S^1\times S^6)\mathbin{\#}\Sigma_{-1}\). Both its spin structures
have Eells--Kuiper invariant \(-1/28\), so it is not diffeomorphic to
\(S^1\times S^6\), including without an orientation requirement.

This particular full \(\rho\)-family has no descent as an oriented
smooth sphere bundle through the degree-two cover
\(p:D_\rho^*\to D_a^*\), \(a=\rho^2\), with \(u\) the analytic
inverse of \(a(u)=u+u^{-2}\) near \(u_*\). Indeed its clutch class
minus one cannot be twice a class in \(\Theta_7\).

The selected-node separation has braid \(\sigma^{12}\), and its
elliptic boundary map is the once-punctured-torus relation
\((gh)^6=T_{\partial}\). The following ambient, line, normal and cap
maps carry the local lifted link to this vertical-fan return.

\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par

\paragraph{The normalization and ordered critical braid.}\label{iv:f56:part:normalization}

Use the functions in \cref{iv:f54:eq:SM.1} and put
\[
 a(u)=u+u^{-2}=\rho^2,\qquad u(0)=u_*,\quad u_*^3=-1.
\]
Put \(X=x-u(\rho)\), \(q=t-t_0(u(\rho))\), with
inverse \(x=X+u(\rho)\), \(t=q+t_0(u(\rho))\).
The selected fibre is \(q=0\). Near the cusp take
\(X+u(\rho)\ne0\); there \((X,y,\rho)\) are smooth
coordinates in the source-parameter threefold and
\begin{equation}
 q=\frac{y^2-X^2(X+\rho^2)}{X+u(\rho)}.                 
\label{iv:f56:eq:SC.1}
\end{equation}
The entire selected rational fibre is normalized by
\begin{equation}
 f(s,\rho)=\bigl(s^2-\rho^2,
                    s(s^2-\rho^2),\rho\bigr).         
\label{iv:f56:eq:SC.2}
\end{equation}
At \(s=\infty\) this is the zero-section point, so its domain is
\(N=\mathbf P^1_s\times D_\rho\). On \(X\ne0\) the inverse
on the image is \((s,\rho)=(y/X,\rho)\). The integral equation
\(s^2=X+\rho^2\) gives the finite normalization map at the
double locus. The full local ring map and its common-field
inverse are the ones in \hyperref[iv:f55:part:double-link]{the
normalization calculation} of \cref{night:P3F.55}. Its two preimages of the node are
the sections
\begin{equation}
 D_+=\{s=\rho\},\qquad D_-=\{s=-\rho\}.              
\label{iv:f56:eq:SC.3}
\end{equation}
They meet only at \((s,\rho)=(0,0)\).

The derivative minors of \eqref{iv:f56:eq:SC.2} are
\[
 2s,\qquad 3s^2-\rho^2,\qquad
                      2\rho(s^2-\rho^2).
\]
Their ideal is \((s,\rho^2)\). Thus \(f\) is a complex immersion off
the origin. Its only distinct double pairs there are
\((\rho,\rho)\) and \((-\rho,\rho)\): equality of the last and first
coordinates first gives the same \(\rho\) and \(s'=\pm s\), and equality
of the second then gives \(s(s^2-\rho^2)=0\).

The two nearby critical values of \eqref{iv:f56:eq:SC.1} are computed in this same base coordinate. Besides \(X=0,y=0\), the second critical
point is \(X=aR(a),y=0\), where
\[
 2aR^2+(a+3u)R+2u=0,\qquad R(0)=-2/3.
\]
The implicit derivative in \(R\) is \(3u_*\ne0\). Its critical
value is
\begin{equation}
 q_1(\rho)
   =-\rho^6\frac{R(\rho^2)^2(R(\rho^2)+1)}
                    {\rho^2R(\rho^2)+u(\rho)},\qquad
 \frac{q_1(\rho)}{\rho^6}\longrightarrow-\frac4{27u_*}.
\label{iv:f56:eq:SC.4}
\end{equation}
The remaining critical point stays outside this small source chart.
For one positive \(\rho\)-loop the ordered pair \((0,q_1)\) therefore
has six positive full turns of its difference. In the convention that
the positive generator \(\sigma\) of the two-point braid group is a
positive half turn, this is exactly \(\sigma^{12}\).

Use the right Hurwitz convention. For an ordered pair of positive
Picard--Lefschetz twists \((g,h)\), the right Hurwitz action is
\[
 (g,h)\cdot\sigma=(h,h^{-1}gh).
\]
Writing \(C=gh\), direct multiplication gives
\begin{equation}
 (g,h)\cdot\sigma^{2j}
       =(C^{-j}gC^j,C^{-j}hC^j).                    
\label{iv:f56:eq:SC.5}
\end{equation}
The two vanishing arcs are adjacent arcs between the three roots of the
cubic in \eqref{iv:f56:eq:SC.1}. Their lifts to its double cover meet once. The local
regular fibre is the double cover of a disc branched at these three
points, hence a once-punctured torus. The positive twists are the lifts
of the two positive adjacent half twists. The braid
\((\sigma_1\sigma_2)^3\) is one full turn of the three branch points.
Its lift rotates the inner boundary coordinate by half a turn, because
the boundary covering has degree two. Squaring it gives the 
boundary twist:
\begin{equation}
                        (gh)^6=T_{\partial}.        
\label{iv:f56:eq:SC.6}
\end{equation}
For example, on a boundary collar with covering angle
\(\vartheta=2\widetilde\vartheta\), the base twist
\(\vartheta\mapsto\vartheta+2\pi\chi(r)\) lifts to
\(\widetilde\vartheta\mapsto\widetilde\vartheta+\pi\chi(r)\);
its square is the positive boundary twist of the lifted collar.
The inverse collar map subtracts \(\pi\chi(r)\), and the
inverse boundary twist subtracts \(2\pi\chi(r)\). These maps
prove the relation on the full boundary collar.
Thus \eqref{iv:f56:eq:SC.5} gives conjugation by \(T_{\partial}^{-1}\) after the
positive \(\rho\)-loop. The ordered vanishing curves return because the
boundary twist is central, with the boundary twist as its endpoint map.
The weighted chart rotates the three cubic roots twice and has the
opposite, inner-to-outer boundary arrow \(T_{\partial}\). The outer-to-inner collar identification is
\(T_{\partial}^{-1}\). Solving that identification for
the outer coordinate gives \(T_{\partial}\). Their two
composites are the identity on the collar.

\paragraph{The compact pencil and its integral plumbing.}\label{iv:f56:part:pencil}

The substitution
\[
 X=\rho^2\widetilde X,\qquad
 y=\rho^3\widetilde Y,\qquad q=\rho^6Q
\]
is the \(\rho\)-chart of the weighted blowup of the smooth coordinates
\((X,y,\rho)\) with weights \((2,3,1)\). On \(\rho\ne0\)
its inverse is
\((\widetilde X,\widetilde Y,Q)=(\rho^{-2}X,\rho^{-3}y,\rho^{-6}q)\).
The proper blowup map extends by the displayed polynomial substitutions. The complete equation is
\begin{equation}
 \widetilde Y^2=\widetilde X^2(\widetilde X+1)
                    +Q\bigl(u(\rho)+\rho^2\widetilde X\bigr).
\label{iv:f56:eq:SC.7}
\end{equation}
On the exceptional weighted plane \(\mathbf P(2,3,1)\), with coordinates
\([X:Y:R]\), the pencil is
\begin{equation}
 Q=[Y^2-X^2(X+R^2):u_*R^6].                          
\label{iv:f56:eq:SC.8}
\end{equation}
The displayed pencil includes its full base factor \(u_*\).

Its only base point is the smooth point \([1:1:0]\). In local coordinates
\(R,z=Y^2-X^2(X+R^2)\), the ideal is \((z,R^6)\). The six successive
blowups with charts \(z=R^jz_j\), \(j=1,\ldots,6\), resolve the
pencil. At the \(j\)-th point blowup the two maps are
\[
 (R,z_j)\longmapsto(R,z_{j-1}=Rz_j),\qquad
 (w_j,z_{j-1})\longmapsto(R=w_jz_{j-1},z_{j-1}).
\]
Their inverses divide by \(R\) or \(z_{j-1}\) on the
corresponding nonzero opens. The sole remaining base point
is \(R=z_j=0\) for \(j<6\); at \(j=6\) the map is
\(Q=z_6/u_*\).
The first five exceptional curves are in the infinite fibre,
with multiplicities \(5,4,3,2,1\); the sixth is its section. The proper
curve \(R=0\) has multiplicity six. The quotient point of order two on
this curve has the scalar \((1,1)\) chart; its resolution contributes a
single curve with multiplicity three. The order-three quotient has
weights \((2,1)\); the two regular rays have \(R\)-valuations
\(2/3,1/3\), and contribute multiplicities four and two, in that order
away from the central curve. Explicitly the quotient lattices
are \(\mathbb Z^2+\mathbb Z(1,1)/2\) and
\(\mathbb Z^2+\mathbb Z(2,1)/3\). Their regular rays are
\[
 (1,0),(1/2,1/2),(0,1),\qquad
 (1,0),(2/3,1/3),(1/3,2/3),(0,1).
\]
For an adjacent ray basis \(B=(v_1,v_2)\), its dual basis
\(B^{-t}\) gives the two chart characters. A quotient
character \(m\) pulls back to
\(z_1^{\langle m,v_1\rangle}z_2^{\langle m,v_2\rangle}\);
the two dual-basis characters give the inverse on the common
torus. These maps extend to the cone semigroups. Multiplying
the \(R\)-valuations by six gives the stated fibre multiplicities.

Every vertical curve has self-intersection \(-2\). For the central
curve this can also be checked before the point blowups: its weighted
self-intersection \(1/6\), minus the two resolution corrections
\(1/2\) and \(2/3\), is \(-1\); the first ordinary base-point blowup
makes it \(-2\). Each of the first five ordinary exceptional curves
is blown up once more, while the last section remains a \((-1)\)-curve.
Thus the infinite fibre is the affine \(E_8\) plumbing with
central multiplicity six and three arms
\begin{equation}
 (5,4,3,2,1),\qquad(3),\qquad(4,2).                  
\label{iv:f56:eq:SC.9}
\end{equation}
The finite discriminant of \eqref{iv:f56:eq:SC.7} at \(\rho=0\) is
\(-u_*Q(4+27u_*Q)\), giving the two displayed nodal fibres. The compact
source pencil therefore has \(II^*+I_1+I_1\). For a direct integral comparison, order the components as
\((C,E_1,\ldots,E_5,A_1,B_1,B_2,S)\), where \(S\) is the
last section. Consecutive vertices on the three arms have
intersection one, and \(S\cdot E_5=1\); all other distinct
intersections vanish. The fibre is
\[
 F=6C+5E_1+4E_2+3E_3+2E_4+E_5+3A_1+4B_1+2B_2.
\]
The new basis is \((F,S,C,E_1,E_2,E_3,E_4,A_1,B_1,B_2)\).
For an old-coordinate vector \(v\), its inverse basis map is
\[
\begin{aligned}
 v\longmapsto{}&(v_{E_5},v_S,
  v_C-6v_{E_5},v_{E_1}-5v_{E_5},v_{E_2}-4v_{E_5},\\
  &v_{E_3}-3v_{E_5},v_{E_4}-2v_{E_5},
  v_{A_1}-3v_{E_5},v_{B_1}-4v_{E_5},v_{B_2}-2v_{E_5}).
\end{aligned}
\]
The forward map expands the displayed \(F\) and leaves the
other nine basis vectors fixed, so both composites are
identities over \(\mathbb Z\).
The Gram matrix is
\(\left(\begin{smallmatrix}0&1\\1&-1\end{smallmatrix}\right)
\oplus(-E_8)\). The successive principal minors of the positive
root block are \(2,3,4,5,6,7,4,1\), as follows by expanding
the leaf rows of this specified graph. Thus that block is
positive definite of determinant one, while the first block
has determinant \(-1\) and signature zero. The full lattice
is unimodular and has signature \(-8\).

The pullback of the original source Cartier line to this blowup and all
six further blowups is trivial near the exceptional pencil: both original
divisor sections avoid the source cusp point. The pullback map sends a local Cartier generator to its
composite with each blowdown, and its inverse coefficient is
the reciprocal unit. The circle-line comparison with the
completed family is constructed in
\hyperref[iv:f56:part:normal-line]{the normal-line paragraph} of \cref{night:P3F.56}.

\paragraph{The ambient orbit product and embedded trace.}\label{iv:f56:part:ambient-product}

Choose a small base disc containing just the two coalescing finite
critical values, and a small source-parameter disc. On its boundary the
elliptic map is a submersion for every parameter. The source total family
is smooth, including the cuspidal member, and is proper with this boundary.
Choose a horizontal field tangent to this boundary and transport
along radial parameter paths. Properness makes the flow
complete on the compact disc. If \(P_\rho\) denotes transport
from the centre, the maps
\((x,\rho)\mapsto P_\rho(x)\) and
\(y\mapsto(P_\rho^{-1}(y),\rho)\) are inverse source
trivializations; \(P_\rho^{-1}\) transports along the reversed path. The III-star cap and the
ordinary complement extend there by the full-coefficient maps of
\cref{night:P3F.51,night:P3F.54}. They use the full root and line arrows in
\hyperref[iv:f51:part:root-models]{the root-equation paragraph} and \hyperref[iv:f51:part:cartier-maps]{the Cartier-line paragraph} of \cref{night:P3F.51}, and the mutually inverse
ordinary-to-cap closing maps in
part~\ref{iv:f41:part:line-closing} of \cref{night:P3F.41}. Their base units, finite
character and marked annular cochain are unchanged.

The suspension translation also has a logarithm on this small base and
parameter polydisc. At the central cuspidal fibre its smooth group is
additive. Divide its central section value by a sufficiently large
integer, continue that division section by the inverse function theorem,
and take the small-group logarithm of this section. Multiplication by the
same integer gives a logarithm of the section. Exponentiating
\(t\) times it, \(0\leq t\leq1\), supplies an extending
translation isotopy. The invertible line lift obtained after dividing
the chosen Hom section by its base factor \(q\) has the same construction
in the line-extension group: its scalar unit has an analytic logarithm
on the polydisc. Write the resulting line-extension flow as
\[
 \mathcal T_t(z,v)=(\tau_t z,c_t(z,q,\rho)v),\qquad
 \mathcal T_t^{-1}(z',v')
   =(\tau_{-t}z',c_t(\tau_{-t}z',q,\rho)^{-1}v').
\]
Here \(c_1\) is the full invertible Hom coefficient after
division by \(q\), and \(c_0=1\). The group law is
\(c_{t+s}(z)=c_t(\tau_s z)c_s(z)\); it proves both inverse
identities with the coefficient evaluated at the recovered
point. Every nonzero base and scalar unit is included in
the chosen logarithm. At infinity the cap maps just cited
extend the same line flow.

Use this isotopy to untwist the source suspension. At the selected node
use the exact relative orbit product of \cref{night:P3F.9}. Its local formulas
\[
 2b=r-|y_0|^2/r,\qquad
 2b'=|x_0|^2r-r^{-1},\qquad db'/db>0
\]
give a proper increasing coordinate
\(\chi_0(x_0,y_0,b)\), fixed on the prescribed outside collar.
Its inverse is the unique \(b\) with
\(\chi_0(x_0,y_0,b)=\gamma\). On the two-chart overlap
\(r=b+\sqrt{b^2+|y_0|^2}\) when \(r>0\), and the
displayed formula recovers \(b'\); reversing these
strictly increasing maps gives the inverse overlap.
They identify the orbit body with the source
neighbourhood times its marked gamma circle. They are periodic on the
\(\rho\)-cover, since the ordered node coordinates return literally
by \cref{night:P3F.54}. The target source product exists also at \(\rho=0\). Gluing it
to the already extending exterior gives a smooth ambient orbit-body
family over the disc. We use its trivialization as \(Y\times D_\rho\).
This is the smooth product of the source neighbourhood and
its marked circle, carried by the displayed orbit maps.

There is a global real gamma lift of the fixed-sphere graph on the whole
closed parameter annulus. The ordinary gamma coordinate is formed from
real logarithmic norms, divided by the positive logarithmic norm of the
contracting suspension. The source and invertible-line logarithms just
constructed extend across the full parameter disc. At the node the \cref{night:P3F.9}
coordinate is a proper real coordinate with positive derivative, fixed
relative to that ordinary coordinate. Its two endpoint values therefore
have a real lift, on the chosen universal cover of that circle. The full \(\rho\)
closing has no gamma reindex: by \cref{night:P3F.54} the two node transitions
\((Z,V)\mapsto(q_T/Z,V)\) compose to \((Z,V)\mapsto(Z,V)\).
A nonzero suspension deck power would change \(|V|\) by a nontrivial
power of its strictly contracting norm; hence it is not present in this
identity. The chosen gamma cell and its real coordinate return to
themselves. An increasing real change \(b\mapsto\varphi(b)\),
equal to the prescribed coordinate near the outer collar,
puts the compact graph in one common short arc. Its inverse
is the unique solution of \(\varphi(b)=b'\), since
\(\varphi'>0\) and \(\varphi\) is proper.
The periodic lift proves zero parameter winding.
Scalar Cox-line gauges are carried by the full line maps in
\hyperref[iv:f56:part:normal-line]{the normal-line paragraph} and \hyperref[iv:f56:part:excision]{the excision paragraph}.

The source projection of the fixed sphere is the normalization
\eqref{iv:f56:eq:SC.2}. Fractional source translations used in the suspension product
carry the normalization by the following map. Put \(Z=(s-\rho)/(s+\rho)\) and write the full Tate multiplier as
\(g(\rho)\), with \(g(0)=1\) and
\((1-g)/\rho\) analytic. Its source map is
\begin{equation}
 s\longmapsto
 \frac{(1+g)s+(1-g)\rho}
      {((1-g)/\rho)s+(1+g)}.                        
\label{iv:f56:eq:SC.10}
\end{equation}
Its fractional-linear matrix has determinant \(4g\).
On the indicated source chart its inverse replaces \(g\)
by \(g^{-1}\). The quotient \((1-g)/\rho\) is analytic,
so this formula extends to the origin, fixes \(s=\pm\rho\),
and has invertible derivative there. The same formula for the fractional multiplier
\(\exp(t\log g)\) provides the isotopy. The positive product
coordinate may be chosen in an arbitrarily short gamma arc. For an exact
quantitative check, write \(g_t=\exp(t\rho A(\rho))=1+\rho h_t\).
Formula \eqref{iv:f56:eq:SC.10} gives
\begin{equation}
 T_t(s,\rho)-s
       =\frac{h_t(s^2-\rho^2)}{2+h_t(\rho-s)}.       
\label{iv:f56:eq:SC.10a}
\end{equation}
For bounded \(t\) with bounded first derivative, \(h_t\) and its
first derivative are bounded. Uniformly for \(0\leq\alpha\leq1\),
substitution of \(\alpha t\) gives
\[
 T_{\alpha t}=s+O((|s|+|\rho|)^2),\qquad
 D(T_{\alpha t},\rho)=I+O(|s|+|\rho|).
\]
On one sufficiently small common ball the error in the derivative has
norm less than one half. The maps are therefore injective diffeomorphism
germs, with positive real determinant, and the displayed isotopy fixes
both branches exactly. The height \eqref{iv:f56:eq:SC.11} has bounded first derivative
off the origin. Inside the removed inner ball it can be cut off to the
smooth polynomial \(\operatorname{Re}(s\overline\rho)\), without
changing \(W\) or its inner boundary and with a bounded first derivative.
For the varying height, write this map as
\(s\mapsto s+E_\alpha(s,\rho)\), with
\(\|D_sE_\alpha\|<1/2\). On a smaller common ball its
inverse is the unique solution of
\[
 s=s'-E_\alpha(s,\rho),
 \qquad
 s_{k+1}=s'-E_\alpha(s_k,\rho).
\]
The contraction gives the inverse and smooth parameter
dependence; its derivative is
\((I+D_sE_\alpha)^{-1}\) at that recovered point.
The branch sections remain fixed throughout. Thus the
same estimate gives an isotopy of these full maps.

First lift the fixed graph to the
universal real gamma cover furnished above. In that cover its source
projection is the normalization itself. Perform the height interpolation
there, in the common arc of length less than one. Quotienting cannot
create a new identification by a nonzero gamma deck, since two heights
in that arc do not differ by a nonzero integer. Now untwist the
suspension by the fractional translation. Equation \eqref{iv:f56:eq:SC.10a} is the
resulting normalization reparametrization and removes that
source shear by the explicit isotopy. This proves the use of \eqref{iv:f56:eq:SC.2}
as the projected germ with both ordered branch sections fixed.

The two gamma heights have the order fixed by the charts. The source branch \(y_0=0\) is \(s=-\rho\) and
occurs at the lower endpoint \(b=0\). The branch \(x_0=0\) is
\(s=+\rho\) and occurs at the upper endpoint \(b'=0\). The increasing
overlap identifies them in precisely this order.

On the local normalization put
\begin{equation}
 H(s,\rho)=\frac{\operatorname{Re}(s\overline\rho)}
                  {\sqrt{|s|^2+|\rho|^2}}.          
\label{iv:f56:eq:SC.11}
\end{equation}
It has the same strict ordering on the two branches. Multiplying by a
fixed small positive constant puts it in the chosen gamma arc. Extend
it with a cutoff over the rest of \(\mathbf P^1\). On a collar of the
outer parameter circle retain the gamma graph. Interpolate by
a convex combination on the intervening annulus. The difference of
the heights on every double pair remains positive. Away from those
pairs the source map is already injective. Hence the interpolating graph maps are embeddings.
Their inverse recovers \(\rho\) and \(s=y/X\) on
\(X\ne0\); at the double image \(X=y=0\), the two
separated heights select \(s=\rho\) or \(s=-\rho\).
The immersion charts give the smooth inverse along each
separated branch. The outer graph stays fixed.

Remove the small complex-oriented star-shaped four-ball specified below from \(N\), and call
the result \(W\). The map \((f,H)\), with the just specified outer
interpolation, is a smooth embedding of \(W\) in
\(Y\times D_\rho\), and its outer boundary is the fixed-sphere
trace with orientation \(F\times S^1_\rho\). Its inner boundary is the
lifted link of \eqref{iv:f56:eq:SC.2}.

Use the inner boundary of \cref{night:P3F.55}. Choose a small positive
\(\epsilon\), and remove from the normalization the star-shaped four-ball
\(B_f=f^{-1}(B^6_\epsilon)\). Its boundary is exactly
\(L_\epsilon=f^{-1}(S^5_\epsilon)\). The norm square of \(f\) is
strictly increasing on every positive domain ray, so this is a smooth
three-sphere with its stated complex boundary orientation. A smooth
radial interpolation, fixed near a smaller Euclidean ball, identifies
\(B_f\) with a four-ball without changing its boundary orientation.

Choose the ambient inner seven-ball to be the rounded product
\(B^6_\epsilon\times[-2\eta\epsilon,2\eta\epsilon]\), with
\(\eta H\) as height. Indeed \(|H|\leq|\rho|\leq\epsilon\) whenever
\(\|f\|\leq\epsilon\); thus the embedded graph misses the two flat
caps and every rounded corner. Its intersection with the boundary is
literally
\begin{equation}
 (f,\eta H):L_\epsilon\longrightarrow
                 S^5_\epsilon\times(-2\eta\epsilon,2\eta\epsilon).
\label{iv:f56:eq:SC.11a}
\end{equation}
This boundary is the smooth six-sphere obtained by rounding the product
of a six-ball and an interval. In its cylindrical chart, use precisely
the orientation-preserving stereographic map \(\psi\) of \cref{night:P3F.55}. Equation
\eqref{iv:f56:eq:SC.11a} is then exactly \((\psi f,\eta H)\), with its prescribed
ordering. The chart is an open chart of this six-sphere; shrinking
a compact subchart by its radial coordinate gives the usual chart
comparison, through embeddings. The explicit radial inverse in
\hyperref[iv:f55:part:link]{the sphere and immersion paragraph} of \cref{night:P3F.55} sends a unit source direction
\(v\) to \(r(v)v\), where \(\|f(r(v)v)\|=\epsilon\).
Together with the specified stereographic chart and its
inverse, these maps identify the same oriented boundary
link used by \cref{night:P3F.55}.

\paragraph{The normal spinor and extending circle line.}\label{iv:f56:part:normal-line}

The finite-base source has a nowhere-zero holomorphic two-form.
In the coordinates \eqref{iv:f56:eq:SC.1}, the full residue form is
\[
 \frac{dx\wedge dt}{2y}\wedge d\rho
   =\frac{dX\wedge dy\wedge d\rho}{X+u(\rho)}.
\]
The equality follows by differentiating \eqref{iv:f56:eq:SC.1}; the terms
containing \(dX\) or \(d\rho\) vanish in the wedge.
It extends across the smooth source charts and trivializes
the ambient complex determinant along the normalization. The complex normal
line of the immersion \eqref{iv:f56:eq:SC.2} on \(W\) is consequently
\begin{equation}
 L=N_f\cong\mathcal O(-D_+-D_-).                     
\label{iv:f56:eq:SC.12}
\end{equation}
In the finite coordinate chart its normal covector is the cross product
\begin{equation}
 (3s^2-\rho^2)\,dX-2s\,dy
                    +2\rho(s^2-\rho^2)\,d\rho.     
\label{iv:f56:eq:SC.13}
\end{equation}
Write this covector as \(\omega\). It is nonzero on
the intersection of this chart with \(W\).
The determinant exact sequence sends a normal class \([v]\) to
\[
 \frac{\omega(v)}{X+u(\rho)}\,ds\wedge d\rho\in K_N.
\]
On the open where \(\omega_j\ne0\), the inverse sends
\(\alpha\,ds\wedge d\rho\) to the class of
\((X+u(\rho))\alpha\,e_j/\omega_j\).
Since \(\omega\) annihilates both tangent columns of \(df\),
these inverses agree modulo \(df(TN)\) on overlaps.
Thus the determinant map and inverse agree on these opens.
At a finite point with \(y\ne0\), use \((X,q,\rho)\).
The residue form is \(dX\wedge dq\wedge d\rho/(2y)\),
and the normalization has coordinates
\((s^2-\rho^2,0,\rho)\). Its normal map sends
\[
 [v_q\partial_q]\longmapsto
 -\frac{v_q}{s^2-\rho^2}\,ds\wedge d\rho,
 \qquad
 \alpha\,ds\wedge d\rho\longmapsto
 -(s^2-\rho^2)\alpha[\partial_q].
\]
Both coefficients are units on this open. On the overlap
\(\partial_q=(X+u)/(2y)\,\partial_y\), which gives exactly
the preceding determinant coefficient.

At the zero section put \(z=-x/y\), and let \(w(z,t,\rho)\)
be the solution with \(w(0,t,\rho)=1\) of
\[
 w^2=w^3+3r(u(\rho))z^2w^2+tz^4w+z^6.
\]
The derivative in \(w\) of the difference is \(-1\) at
\(z=0,w=1\), so this is the source chart
\(x=w/z^2,\ y=-w/z^3\).
Its full residue unit is
\(\omega_\infty=1-z\,\partial_z w/(2w)\).
In the normalization coordinate \(\xi=1/s\),
\[
 z=-\xi\,\frac{1+(u-\rho^2)\xi^2}{1-\rho^2\xi^2},
 \qquad z_\xi(0)=-1.
\]
The determinant map sends
\([v_t\partial_t]\) to
\(-\omega_\infty z_\xi v_t\,d\xi\wedge d\rho\);
its inverse divides by the same nonzero coefficient.
These residue-chart transitions prove \(N_f\cong K_N\)
including the zero section.

Put \(\Delta_N=s^2-\rho^2\). The divisor equality
\(\operatorname{div}\Delta_N=D_++D_--2\{s=\infty\}\)
gives the module map
\[
 \alpha\,ds\wedge d\rho\longmapsto\alpha\Delta_N
       \in\mathcal O(-D_+-D_-),\qquad
 \alpha\Delta_N\longmapsto\alpha\,ds\wedge d\rho.
\]
Here \(\Delta_N\) is a generator of the target ideal module even
on either branch divisor. In the chart \(w=1/s\), the
coefficient of this map on \(dw\wedge d\rho\) is the unit
\(-(1-\rho^2w^2)\), with reciprocal inverse
\(-(1-\rho^2w^2)^{-1}\). This proves \eqref{iv:f56:eq:SC.12} over all of \(W\).

The normal bundle of the real graph is isomorphic to
\(L_{\mathbb R}\oplus\mathbb R_\gamma\): quotient by its tangent
graph has the following explicit map. For a source variation
\(v\) and height variation \(t\), decompose
\(v=df(\xi)+v_\nu\) using a chosen normal splitting and send
\[
 [(v,t)]\longmapsto([v_\nu],t-dH(\xi)).
\]
Its inverse is \(([v_\nu],a)\mapsto[(v_\nu,a)]\).
Changing the splitting adds a triangular shear
\((\ell,a)\mapsto(\ell,a-\beta(\ell))\), with inverse
\((\ell,a)\mapsto(\ell,a+\beta(\ell))\).
Replacing \(\beta\) by \(t\beta\), \(0\le t\le1\),
gives the relative contraction through invertible maps.
The constant orientation change is the positive-Hopf map
in \hyperref[iv:k68:part:hermitian-dual]{the source-normal
comparison} of \cref{night:P3K.68}.

In its small-resolution chart put
\(y_H=vz\), \(b_H=(|z|^2-|v|^2)/2\).
The positive spinor is \((\overline v,z)\), whose adjoint
coordinates are
\[
 (t,\ell)=(-2b_H,y_H),\qquad
 (b_H,y_H)=(-t/2,\ell).
\]
This is the full constant real normal map and inverse;
its determinant in the ordered coordinates
\((b_H,\operatorname{Re}y_H,\operatorname{Im}y_H)\) is \(-2\).
These are the \(b,y\) coordinates of the cited positive-Hopf
orientation calculation.

Define the rank-two complex spinor bundle
\begin{equation}
 E=(\mathcal O\oplus L)\otimes\mathcal O(D_+)
       =\mathcal O(D_+)\oplus\mathcal O(-D_-).        
\label{iv:f56:eq:SC.14}
\end{equation}
Its determinant is \(\mathcal O(D_+-D_-)\).
In the finite Cartier frames \(e_+=(s-\rho)^{-1}\),
\(e_-=s+\rho\), multiplication by
\(Z=(s-\rho)/(s+\rho)\) sends \(e_+\wedge e_-\) to \(1\).
Its inverse sends \(1\) to \(e_+\wedge e_-=Z^{-1}\)
in this determinant module. This includes both divisor loci.
Choose the Hermitian determinant norm from this trivialization.
Then \(E\) has \(SU(2)\) transitions, and
\begin{equation}
 \operatorname{ad}E\cong
              \mathbb R\oplus L_{\mathbb R}.        
\label{iv:f56:eq:SC.15}
\end{equation}
The off-diagonal summand is exactly
\(\operatorname{Hom}(\mathcal O(D_+),\mathcal O(-D_-))=L\).
In unitary split frames the map and inverse in \eqref{iv:f56:eq:SC.15} are
\[
 (t,\ell)\longmapsto
 \begin{pmatrix}it&-\overline\ell\\ \ell&-it\end{pmatrix},
 \qquad A\longmapsto(-iA_{11},A_{21}).
\]
The off-diagonal coefficient is in the displayed Hom line,
so these formulas respect its transitions.
The projective sphere bundle carries the meridian-one line
\(U=\mathcal O_{\mathbf P(E)}(1)\); the determinant class is
\(b=c_1(\det E)=0\). The physical nonzero-vector line M is its dual:
in the normal chart \((v,z)\), the positive spinor is \((\bar v,z)\),
whose physical circle is the unit circle of the tautological line.
The outward normal meridian has its projective complex orientation,
so that physical line has degree \(-1\). The dual map and inverse in a vector frame are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e,\qquad z,\zeta\ne0.
\]
Under \(e'=he\), one has \(e'^*=h^{-1}e^*\), so the
maps agree with every full frame unit.
They give the degree-one Thom line and invert the circle
character, as in \eqref{iv:k68:eq:dual-line}.

This identifies the outer physical circle line and its meridian-one dual; their respective circle characters are the inverse pair just displayed. In the normalization coordinate
\(Z=(s-\rho)/(s+\rho)\), the two Cox normal coordinates have transition
\(c_i'=Zc_i\) and physical weights \((-1,+1)\). Conjugating the
negative-weight coordinate gives the unitary transition
\[
       \operatorname{diag}(\overline Z/|Z|,Z/|Z|),
\]
which is precisely that of \eqref{iv:f56:eq:SC.14}, after the explicit Hermitian
identification of the conjugate tautological line with its dual. It
intertwines the physical circle actions. The full two-chart quaternion map is
\[
 q_{\rm H}=(1+jZ)(c_0+j\overline{c_1})
          =(Z^{-1}+j)(c'_0+j\overline{c'_1}),\qquad
 c'_i=Zc_i.
\]
Its inverse multiplies by the inverse of the indicated
nonzero left quaternion and reads the two complex
coefficients. The respective charts include \(Z=0\) and
\(Z=\infty\). This is the fixed-frame map of
\cref{iv:correction:P3K.30} with its complete normal units. The ratio \([s-\rho:s+\rho]\) is a genuine map from
\(W\) to \(\mathbf P^1\), since its only common zero was removed.
Consequently this Cox/Hopf identification extends over all of \(W\),
including the inner link, with the original ordered branch marking.

The pullback of the source Picard line to
\(\mathbf P^1\times D_\rho\) has degree zero on every normalization
fibre and hence is a line from the parameter disc. Rigidify it along
the zero section. On each normalization fibre its section
normalized to this frame is unique, because the line has
degree zero and \(H^0(\mathbf P^1,\mathcal O)=\mathbb C\).
Since \(H^1(\mathbf P^1,\mathcal O)=0\), these sections
vary holomorphically with \(\rho\).
Writing the complete nonzero coefficient as \(a_L(s,\rho)\),
the trivialization multiplies by \(a_L\), and its inverse
multiplies by \(a_L^{-1}\) at the same point.
The suspension coefficients \(c_t\) are transported through
these two maps. Thus the same extending scalar gauge occurs
on both sides of \eqref{iv:f56:eq:SC.14}, with its original parameter winding.

The circle line extends over the whole excision complement
by the following Thom map. Put \(Z'= (Y\times D_\rho)\setminus\operatorname{int}B^7\).
It has \(H^2(Z';\mathbb Z)=H^3(Z';\mathbb Z)=0\). The codimension-three
Thom sequence of the properly embedded connected \(W\) therefore gives
\begin{equation}
 H^2(Z'\setminus W;\mathbb Z)\xrightarrow{\ \cong\ }
             H^0(W;\mathbb Z)=\mathbb Z.             
\label{iv:f56:eq:SC.15a}
\end{equation}
The isomorphism is evaluation on the oriented normal meridian. Choose
the line with meridian value one. On the outer complement the 
meridian-one dual U has this value, and \(H^2\) of that complement is also
\(\mathbb Z\). Alexander duality for its embedded oriented
two-sphere in \(S^5\) gives \(H^1=0,H^2=\mathbb Z\);
the degree-two map evaluates on the positive meridian,
and its inverse sends \(1\) to the meridian-dual class.
The return preserves this generator. Thus the Wang sequence
identifies restriction to a fibre with that same
degree-two isomorphism. The ratio of the two lines is therefore topologically trivial;
multiplication by a chosen nowhere-zero section \(a_\partial\)
of that ratio is the boundary bundle isomorphism, with
inverse multiplication by \(a_\partial^{-1}\).
It preserves the specified dual circle character.

The restriction
\(H^2(S(\nu W))\to H^2(S(\nu W)|_{F\times S^1})\)
has the following explicit coordinates.
Put \(h=c_1(\mathcal O(D_+))\) on \(W\), so
\(\langle h,F\rangle=1\), and put \(x=c_1(U)\).
The splitting of \(E\) gives a section \(s_+\) of its
projective sphere bundle, with \(s_+^*x=-h\).
The sphere-bundle sequence therefore gives inverse maps
\[
 (a,b)\longmapsto a\pi^*h+bx,\qquad
 c\longmapsto
 \left(\left\langle s_+^*c+(\pi_*c)h,F\right\rangle,
       \pi_*c\right).
\]
The same formulas hold on \(F\times S^1\), and restriction
sends \(h,x\) to their identically defined outer classes.
It is the identity on these two integer coordinates.
Consequently the complement line of \eqref{iv:f56:eq:SC.15a} restricts to
the line in \eqref{iv:f56:eq:SC.14}, with the Cox bundle isomorphism just
constructed. In particular its determinant class on
\(W\) is zero. On the inner link it is the same oriented meridian line.
Possible boundary isomorphisms differ by circle-valued gauges; their
outer parameter winding is extended over the specified
\(D^3\times S^1\) cap below. The following extension uses this full boundary winding.

\paragraph{Excision, caps and the transfer sign.}\label{iv:f56:part:excision}

Take a small seven-ball around the local lifted germ inside
\(Z=Y\times D_\rho\); its boundary contains the inner embedded
three-sphere \(e\). Remove the normal disc bundle of \(W\) from the
remaining ambient cobordism. Attach the product surgery collar
\((D^3\times S^1)\times S^2\) on the outer side, as in \cref{night:P3K.7}, and the
\(D^4\times S^2\) collar on the inner side. The outer closed boundary
is the physical mapping torus \(P_f\) after fixed-sphere
replacement. The inner closed boundary is the surgery manifold
\(N_e\) of the embedded link, with the same meridian line.
The further boundary is the normal sphere bundle over
\begin{equation}
 \overline W=W\cup(D^3\times S^1)\cup D^4
       =(S^2\times D^2)\cup(D^3\times S^1)
       =\partial(D^3\times D^2)\cong S^4.            
\label{iv:f56:eq:SC.16}
\end{equation}
The displayed union is the boundary decomposition of
\(D^3\times D^2\): the map on \(S^2\times D^2\) and
\(D^3\times S^1\) is the identity in these product
coordinates, with the same identity as inverse on their
common \(S^2\times S^1\) boundary.

The varying outer normalization coordinate also has an explicit cap
extension. On the outer parameter circle put
\[
 A_\rho=\begin{pmatrix}1&-\rho\\1&\rho\end{pmatrix},
 \qquad Z=A_\rho\cdot s=\frac{s-\rho}{s+\rho}.
\]
Represent the closed three-ball by positive semidefinite Hermitian
two-by-two matrices \(P\) of trace one. Its boundary consists of the
rank-one matrices and is \(\mathbf P^1\). The exact ball map is
\begin{equation}
 \mathcal B_\rho(P)
       =\frac{A_\rho P A_\rho^*}
                    {\operatorname{tr}(A_\rho P A_\rho^*)}.
\label{iv:f56:eq:SC.16a}
\end{equation}
Its inverse is
\[
 P'\longmapsto
 \frac{A_\rho^{-1}P'(A_\rho^*)^{-1}}
 {\operatorname{tr}(A_\rho^{-1}P'(A_\rho^*)^{-1})},
 \qquad
 A_\rho^{-1}=\frac1{2\rho}
       \begin{pmatrix}\rho&\rho\\-1&1\end{pmatrix}.
\]
The denominators are positive on the closed ball, and
normalizing twice cancels the first scalar factor.
Thus both composites are the identity. On its boundary it is
exactly the displayed Mobius map. The matrix \(A_\rho\) is periodic
on the parameter circle, so this ball map closes literally even
when the associated projective loop has nontrivial fundamental-group
class. The source reparametrization isotopies of \eqref{iv:f56:eq:SC.10a} extend as
well: extend their time-dependent sphere vector fields over a boundary
collar of the ball using a radial cutoff, and integrate them. These
extensions are periodic in the parameter. Composing them with
\eqref{iv:f56:eq:SC.16a} identifies the outer cap marking with the product cap
in \eqref{iv:f56:eq:SC.16}. The full normal clutch is transported by these cap maps.

The meridian-one dual U extends over both collars; the physical M extends by the inverse character. On the outer boundary
its class is the positive meridian class, by \eqref{iv:f56:eq:SC.14}; the full boundary gauge extends over \(D^3\times S^1\).
Indeed restriction is an isomorphism on \(H^1\), generated by
the marked parameter angle \(\theta\). For its nowhere-zero
coefficient \(a_\partial\), write
\[
 a_\partial=e^{iN\theta}\exp(\ell_\partial),
 \qquad N=\operatorname{wind}_\theta(a_\partial).
\]
After removal of this winding, \(\ell_\partial\) is a
single-valued complex logarithm. Extend it by a collar
cutoff to the cap and use \(e^{iN\theta}\exp(\widetilde\ell)\);
the inverse is its full reciprocal. This retains both its
modulus and winding. On the inner \(S^3\), \(H^1=0\);
the same construction uses the single-valued logarithm
with \(N=0\) and extends over \(D^4\). Both normal bundles extend after choosing
their boundary framings; the resulting normal Pontryagin class occurs in the following formula. The extra sphere-bundle boundary has index zero, since its
base is \eqref{iv:f56:eq:SC.16}, \(H^2(S^4)=0\), and \(\sigma(S^4)=0\). For the full normal sphere bundle, put \(x=c_1(U)\).
The fibre integration maps from \cref{night:P3K.7} give
\[
 \pi_*x=1,\quad
 4\pi_*x^3=p_1(\bar\nu),\quad
 \pi_*(p_1(TS(\bar\nu))x)
    =p_1(TS^4)+p_1(\bar\nu).
\]
The determinant class vanishes because \(H^2(S^4)=0\).
The stable radial frame of \(TS^4\oplus\mathbb R\) gives
\(p_1(TS^4)=0\). Subtracting these two characteristic
expressions gives \(24A_U=0\), for the entire normal
clutch carried by the cap maps.

The orientations are the same two reversals as \cref{night:P3K.7}. The complex
orientation on \(W\) has outer boundary \(F\times S^1_\rho\) and
inner boundary the negative of the complex-domain link. The outer
boundary of \(Y\times D_\rho\) is \(-P_f\), and the excised inner
seven-ball supplies \(-N_e\). The remaining normal-sphere boundary
has zero index. Hence
\[
                         A(P_f)=-A(N_e).
\]
The positive family is Jin's mapping torus for \(f^{-1}\), so
\begin{equation}
                         A_{U,\rm Jin}(f)=A_U(N_e).      
\label{iv:f56:eq:SC.17}
\end{equation}

For a Seifert embedding of the lifted link in its six-sphere,
repeat the identical normal-tube excision, cap its boundary by \(D^4\),
and use the complex normal two-plane plus the radial real line. The
meridian line on the surgery boundary is the one in \eqref{iv:f56:eq:SC.14}; on the
three-sphere a line or its gauge has no additional class. The sphere-
bundle formula gives
\begin{equation}
 A_U(N_e)=\frac{e(\nu V)^2-\sigma(V)}8
                      =H(e),                        
\label{iv:f56:eq:SC.18}
\end{equation}
where the last equality is the Seifert formula
\eqref{iv:eq:P3F.5.1} with the convention comparison
\crefrange{iv:f55:eq:CL.16}{iv:f55:eq:CL.19}.
The compactification map
\(\kappa:[e]\mapsto[\iota e]\) and its inverse by an oriented
stereographic chart are the group isomorphisms in
\hyperref[iv:f55:part:seifert]{the Seifert-surface comparison} of \cref{night:P3F.55}.
They identify this same oriented embedded link.
There the explicit Kummer normal frame has inverse given
by its two inner products, and gives \(e(\nu V)=0\),
\(\sigma(V)=-16\) and the value \(2\) for both invariants.
Their composite automorphism is \(n\mapsto cn\),
\(c=\pm1\); its value \(2c=2\) proves \(c=1\).
Thus the local value in \eqref{iv:f55:eq:CL.15} supplies
the value \(H(e)=1\) in \eqref{iv:f56:eq:SC.18}.

The displayed local Seifert computation uses the meridian-one U
line. Its raw complex-plus-height orientation and the physical orbit
orientation are opposite; the outward-meridian-one line reverses at
the same time, so its U index is the displayed H(e)=1. The 
nonzero-vector physical line M is U inverse. Therefore its odd
characteristic index in the same oriented Jin manifold is the negative.
The full Cartier-to-Cox map in
\hyperref[iv:k68:part:cartier-cox]{the Cartier-to-Cox paragraph} of \cref{night:P3K.68} is, with
\(x_L=s-\rho\), \(y_L=s+\rho\),
\[
 (a,b)\longmapsto g(x_L,y_L)\overline{(a,b)},\qquad
 g(x_L,y_L)=\frac1{\sqrt{|x_L|^2+|y_L|^2}}
 \begin{pmatrix}y_L&-\overline{x_L}\\x_L&\overline{y_L}\end{pmatrix}.
\]
Its inverse is \(w\mapsto\overline{g(x_L,y_L)^{-1}w}\).
Here \((x_L,y_L)\) are the \((x,y)\) of that supplier,
and the common zero has been removed from \(W\).
The matrix, its inverse and all scalar frame factors
therefore extend through both Cartier charts.

For every \(SU(2)\) clutch the quaternionic map
\[
 Q(a,b)=(\overline b,-\overline a),\qquad Q^{-1}=-Q
\]
commutes with the clutch and inverts the circle character.
Its associated-line map is
\[
 T_{[v]}:\mathbb C Qv\longrightarrow(\mathbb Cv)^*,
 \quad z\longmapsto\det(z,\,\cdot\,)|_{\mathbb Cv},
 \qquad
 T_{[v]}^{-1}(\varphi)=\frac{\varphi(v)}{\|v\|^2}Qv.
\]
The determinant identity
\(\det(Qv,w)=\langle v,w\rangle\) proves the inverse
and gives \(T_{[v]}(Qv/\|v\|^2)=D_M(v)\).
On the normal sphere its projectivization is the antipodal
map, extended to the normal three-disc by \(n\mapsto-n\).
Use the same \(Q,-Q\) on both spinor cap discs.
They commute with the full matrix \(g\), so the cap
maps and their inverses glue with every scalar gauge;
these are the maps of \hyperref[iv:k68:part:spinor-map]{the quaternionic cap-map paragraph} of \cref{night:P3K.68}.

Use the explicit cap maps of \cref{night:P3K.68}.
Put \(L=D^4_y\times S^3_{q_H}\) and
\(R=S^3_y\times D^4_{q_H}\), with
\(\Sigma_F=L\cup_F R\). The physical positive-line convention
uses the opposite orientation on the \(y\)-ball, implemented by
\[
 \mathfrak r(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3),
 \qquad \det D\mathfrak r=-1.
\]
With \(u=q_H\) and \(y'=\mathfrak r(y)\), the two physical pieces are
\(H_M=D^4_u\times S^3_{y'}=-R\) and
\(K_M=S^3_u\times D^4_{y'}=-L\).
The reflection obeys \(\mathfrak r^{-1}=\mathfrak r\). Their first-to-second clutch is \(r\mapsto F(r)\).
Writing \(L\) first sets \(x=F(r)\), so the second point is
\(F^{-1}(x)\); consequently
\[
 \lambda_M(F)=-\Sigma_{F^{-1}}.
\]
The removed ball has the original complex six-sphere as its
outward boundary. Its free-face map is the physical return,
and its fixed-tube map is the identity; the two descriptions agree
pointwise on the full product collar. This identifies the transfer
with the oriented clutched sphere. For the meridian-one
line \(U=M^{-1}\), the Hermitian dual map conjugates the two
lifts and inverts the circle character. Its extensions on both cap
products give \(+R,+L\), hence
\(\lambda_U(F)=\Sigma_{F^{-1}}=-\lambda_M(F)\).
Finally, cancelling the opposite product collars of a
supported-disc clutch and its inverse proves
\(\Sigma_{F^{-1}}=-\Sigma_F\). These explicit piece maps fix
both the orientation and the clutch direction.

\paragraph{The physical return and descent obstruction.}
\label{iv:f56:part:return}

Consequently \eqref{iv:f55:eq:CL.15} and the full preceding maps give
\begin{equation}
 A_{U,\rm Jin}(f)=1,\qquad A_{M,\rm Jin}(f)=-1,
 \qquad[\Phi]=-1\in\Theta_7\cong\mathbb Z/28.          
\label{iv:f56:eq:SC.19}
\end{equation}
The last equality is the physical-line oriented Hopf transfer of \cref{night:P3F.22}, with the exact dual and piece maps of \cref{night:P3K.68}. For the
forward physical return \(\Phi\), \cref{night:P3F.24} gives the cut-and-paste
identification
\begin{equation}
 M_\Phi\cong(S^1\times S^6)\mathbin{\#}\Sigma_{-1}.
\label{iv:f56:eq:SC.20}
\end{equation}
Both spin structures have Eells--Kuiper invariant \(-1/28\), whereas
both spin structures of the product have value zero. Orientation
reversal changes the sign and still does not give zero. Consequently
this mapping torus is not diffeomorphic to the product, even without
an orientation requirement.

The loop in \eqref{iv:f56:eq:SC.19} is one positive \(\rho\)-loop. Since
\(a'(u_*)=1-2u_*^{-3}=3\), the equation \(a(u)=\rho^2\) makes it
exactly two positive turns of the original marked source coordinate
\(u-u_*\). The scalar and all finite-cap choices stay fixed.

There is also an obstruction to smooth descent of this entire closed
family. Let
\begin{equation}
 p:D_\rho^*\longrightarrow D_a^*,\qquad a=\rho^2,
\label{iv:f56:eq:SC.21}
\end{equation}
with \(u\) the analytic inverse of \(a(u)\) near \(u_*\). An oriented
smooth sphere bundle on \(D_a^*\) is obtained by cutting an annulus
along a radial interval and gluing its ends by an orientation-preserving
diffeomorphism \(\Phi_a\). Pulling this exact clutch construction back
along \eqref{iv:f56:eq:SC.21} concatenates two copies of the interval; its closing map
is \(\Phi_a^2\). A change of fibre marking conjugates this map.
In \(\pi_0\operatorname{Diff}^+(S^6)\cong\Theta_7\) conjugation is
trivial because the group is abelian. Therefore an oriented smooth
bundle isomorphism from the \(\rho\)-family to such a pullback
would imply
\begin{equation}
                -1=[\Phi]=2[\Phi_a]\quad\hbox{in }\mathbb Z/28.
\label{iv:f56:eq:SC.22}
\end{equation}
Reduction modulo two contradicts \eqref{iv:f56:eq:SC.22}. Thus this particular full
\(\rho\)-family does not descend as an oriented smooth bundle through
\eqref{iv:f56:eq:SC.21}. The image of this exact pullback homomorphism is
\(2\mathbb Z/28\), with representatives
\(0,2,\ldots,26\); the class \(27\) is outside that image.
This proves the stated obstruction for the specified full family
and cover.

The finite symbolic and integral calculations are listed in
\cref{iv:programs}.

\end{proof}

\Needspace{10\baselineskip}
\section{The free return index}
\label{iv:sec:free-return}

\begin{lemma}[Boundary connecting classes and the page-line square]\hypertarget{tag-02UV}{}\label{night:P3K.5}
\StatementRecord{night:P3K.5}{proved}{02UV}{the definitions and constructions stated in the proof}
Let \(V\) be the regular-binding page of \cref{night:P3F.10},
with marked boundary \(T^3\) and page line \(M\) whose boundary
restriction is trivial. Glue the inverse zero-framed Borromean
surgery trace \(H\) along that marking. For the connecting map
\[
 \delta:H^1(T^3;\mathbf Z)\longrightarrow H^2(V\cup H;\mathbf Z),
\]
every class \(k\in\operatorname{im}\delta\) satisfies \(k^2=km=0\),
where \(m\) is any extension of \(c_1(M)\) with trivial restriction
to \(H\). Hence the normal Euler square is
\(4m_{V,\mathrm{rel}}^2\), including odd integral cap corrections.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Let \(V=V_0\) be the regular-binding page, with its marked
boundary \(T^3\), and let \(m_V=c_1(M)\).  Its boundary restriction is
zero.  For the inverse zero-framed Borromean surgery trace \(H\),
\(H^2(H;\mathbf Z)\to H^2(T^3;\mathbf Z)\) is an isomorphism: the
three-handle intersection matrix is zero, and the relevant
Poincar\'e–Lefschetz exact sequence has last term \(H_1(H)=0\).
Consequently any class on \(V\cup H\) that restricts to \(2m_V\) on
\(V\) and to zero on the common boundary restricts to zero on \(H\).
Choose an integral extension \(m\) of \(m_V\), using a boundary
trivialization and the trivial line on \(H\).  The difference between
that class and \(2m\) lies in the image of
\(\delta:H^1(T^3;\mathbf Z)\to H^2(V\cup H;\mathbf Z)\).
For \(k=\delta g\), the relative cup-product formula gives

\[
 k^2=\delta(g\smile k|_{T^3})=0,\qquad
 km=\delta(g\smile m|_{T^3})=0.
\]

\item Thus its square is always \(4m_{V,\mathrm{rel}}^2\), even when the
gluing correction is odd.  The odd correction is relevant here:
\(V\subset S^5\) is spin and has signature \(-8\), so its boundary
spin structure has Rokhlin invariant eight.  The zero-framed
Borromean trace is spin of signature zero and induces Rokhlin
invariant zero.  The Rokhlin invariants distinguish the two induced spin structures.
The integral connecting class still has the two vanishing products
computed above.

\end{enumerate}
\end{proof}

\begin{theorem}[The reference return index]\hypertarget{tag-02VH}{}\label{night:P3K.7}
\StatementRecord{night:P3K.7}{proved}{02VH}{\SeriesRef{night:P3F.10}, \SeriesRef{night:P3F.11}, \SeriesRef{night:P3F.4}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3K.5}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.68}}

For the reference cusp fan, lattice basis, boundary marking and collar maps of \cref{night:P3F.10}, the real trace gives a spin bordism carrying the Euler line from the covered conifold return to a normal sphere bundle.  Its index is zero.  The original return also has index zero, and its Hopf-lift gluing is the standard sphere.
\end{theorem}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Use the embedded trace, page and compression of
\cref{night:P3K.6}, with its notation \(X,V,W,F,Z\).
The meridian-one class is \(x=c_1(U)\),
where \(U=M^{-1}\) through the explicit Hermitian map of
\cref{night:P3K.68}. The line \(U\) extends over the trace
bordism below; taking its fibrewise dual extends the original
physical line \(M\) over that same bordism. The two odd
characteristic numbers change sign under this dual map,
so \(A_M=-A_U\). We calculate \(A_U\) first.
\item Cap \(X\) along \(F\times S^1\) with \(C=D^3\times S^1\), using
the fixed normal framing chosen for the conifold replacement.
Denote the resulting closed four-manifold by \(\bar X\).  Its cap
relative to \(V\) is

\[
 H_a=(W\cup_FD^3)\times S^1
      =D^2_a\times S^1_b\times S^1_\gamma.
\]

\item The subscripts retain the marked boundary cycles.  This cap kills
\(a\). The elliptic cap kills \(\gamma\). Both have signature zero.

\item Delete the normal disc bundle of \(X\) from \(Z\), and glue
\((C\times S^2)\times I\) along the resulting boundary collar.
The resulting two closed boundary components are the physical
positive return family \(P_f\) and the normal sphere bundle
\(B=S(\bar\nu)\to\bar X\).  On the outer side this is precisely
the replacement of the fixed \(F\times D^3\) by \(D^3\times S^2\),
performed in every parameter fibre.  On the inner side it completes
the normal sphere bundle over the cap.

\item Let the circle-first quotient convention be
\(\Omega_{X_6}=d\delta\wedge\Omega_Y\).  In the fixed normal
complex two-plane the weights are \((-1,+1)\).  Conjugating the
negative-weight complex coordinate reverses its real orientation;
contracting the positive Hopf volume by the circle vector reverses
the outward cone convention once more.  The two signs give
\(\Omega_Y=\Omega_F\wedge\Omega_{\nu,\mathrm{Hopf}}\), where
the meridian sphere has the positive Hopf orientation.  The graph
part of \(X\) has the complex page orientation, and the oriented
compression has \(\partial X=F\times S^1_\theta\), in that order.
Give \(Z=Y\times D^2\) its product orientation.  Since \(\dim Y=5\),
the outward boundary orientation is

\[
 \Omega_{\partial Z}=-\Omega_Y\wedge d\theta.
\]

\item The inner boundary of the deleted normal disc bundle is oriented
\(-\Omega_{\bar X}\wedge\Omega_{S^2}\).  The product cap preserves
these signs.  Thus the oriented bordism has boundary
\(-P_f\sqcup(-B)\), with \(P_f\) oriented by the fibre followed
by positive parameter, and \(B\) by the complex page followed
by the positive meridian sphere.

\item Jin's mapping torus \(M_f\) identifies \((z,0)\sim(f(z),1)\).
The physical positive family of the return \(f\), which identifies
\((z,1)\sim(f(z),0)\), is therefore \(P_f=M_{f^{-1}}\).
Characteristic-number additivity under inversion, together with
the two boundary signs just computed, gives

\[
 (k,\ell,A)(P_f)=-(k,\ell,A)(B),\qquad
 (k,\ell,A)_{\mathrm{Jin}}(f)=(k,\ell,A)(B).
\]

\item The Euler line extends over the bordism.  On
\(F\times S^1\times S^2\) its Chern class is the meridian generator,
by the positive-weight SU(2) trivialization of \cref{night:P3F.7}.  It therefore
extends over \(D^3\times S^1\times S^2\).  An ambiguity in the
boundary bundle isomorphism is a map to \(S^1\); its homotopy class
lies in \(H^1(S^2\times S^1\times S^2)=\mathbf Z\), and the
restriction from \(H^1(D^3\times S^1\times S^2)\) is an isomorphism.
It extends as well.  The bordism is spin: \(Y\times D^2\) is spin,
and the two possible spin structures on the gluing boundary differ
only on the same \(S^1\) factor, where either extends over the cap.
This spin bordism identifies the return symbol and Euler line with
the inner boundary symbol.

\item Write \(e_v\) for the vertical Euler class of \(S(\bar\nu)\), and
define \(\kappa\in H^2(\bar X;\mathbf Z)\) by

\[
 e_v=2x-\pi^*\kappa.
\]

\item Existence and uniqueness follow from the sphere-bundle Gysin
sequence, since both classes have fibre integral two.  Since the
normal bundle of the graph page is framed and its chosen section
has \(s^*e_v=0\), \cref{night:P3K.68} gives \(\kappa|_V=-2c_1(M)\).  On the product
cap \(C\), \(\kappa=0\).  Its restriction on the intermediate product
compression is zero as well: \(H^2(W\times S^1)\) injects into the
cohomology of its two boundary components.  This is seen from
\(H_1(W)=\mathbf Z\), \(H_2(W)=\mathbf Z\), and the boundary
torus and sphere, whose products with the circle generate both
classes of \(H_2(W\times S^1)\).  On the two boundaries the relevant
restriction is zero.  Equivalently,
\(H^2(H_a)\to H^2(T^3)\) is injective, so the vanishing boundary
restriction of \(\kappa\) gives its vanishing on this whole cap.

\item Extend \(M\) trivially across \(H_a\), with class \(m\).  The
Mayer–Vietoris difference \(\kappa+2m\) belongs to
\(\delta H^1(T^3;\mathbf Z)\).  As in \cref{night:P3K.5}, its square and its
product with \(m\) vanish.  Therefore

\[
 \langle \kappa^2,[\bar X]\rangle=4m_{V,\mathrm{rel}}^2=-8,
 \qquad
 \sigma(\bar X)=\sigma(V)=-8,
 \qquad
 \langle p_1(T\bar X),[\bar X]\rangle=-24.
\]

These are the page invariants of \cref{night:P3F.10}.

\item Finally \(T_{\mathrm{vert}}B\oplus\mathbf R\cong\pi^*\bar\nu\),
so \(e_v^2=\pi^*p_1(\bar\nu)\).  With \(\pi_*x=1\), this gives

\[
 \pi_*x^2=\kappa,\qquad
 \pi_*x^3=\frac{p_1(\bar\nu)+3\kappa^2}{4},\qquad
 p_1(TB)=\pi^*(p_1(T\bar X)+p_1(\bar\nu)).
\]

\item The meridian-one spin index is consequently

\[
 A_U(f)=\frac{4\int_Bx^3-\int_Bp_1(TB)x}{24}
     =\frac{3\int_{\bar X}\kappa^2-\int_{\bar X}p_1(T\bar X)}{24}
     =\frac{3(-8)-(-24)}{24}=0.
\]

\item The physical index is \(A_M(f)=-A_U(f)=0\). The normal Pontryagin class cancels in the displayed index.
For the original parameter return, \cref{night:P3F.11} states that this covered
return has index six times the original integer.  Since that
integer is integral, the original index is also zero.  The Hopf-lift gluing of \cref{night:P3F.8} and the extending \(a\)-powers of \cref{night:P3F.4} then
identify the clutched sphere as standard.

\end{enumerate}
\end{proof}

\begin{proposition}[The rotating normal frame and its characteristic pair]\hypertarget{tag-02W3}{}\label{night:P3K.9}
\StatementRecord{night:P3K.9}{proved}{02W3}{\SeriesRef{night:P3F.11}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}; \cite[Theorem A, p.~621]{Smale1959E}}

For the rotating framing specified below, the one-gamma-turn
return has Jin numbers
\((k_U,\ell_U)=(-6,-24)\) for the meridian line and
\((k_M,\ell_M)=(6,24)\) for the physical line, where \(U=M^{-1}\).
After removing an extending constant-rotation loop, this framing
descends through the sixfold parameter cover.  With the descended
framing the original positive return has

\[
 (k_U,\ell_U)=(-1,-4),\qquad (k_M,\ell_M)=(1,4).
\]

For the physical positive mapping torus, the descended pairs are
\((k_U,\ell_U)=(1,4)\) and \((k_M,\ell_M)=(-1,-4)\),
under the parameter-reversing equivariant map in the proof.

Every other tubular framing differs by the explicitly described
changes \((k,\ell)\mapsto(k+n,\ell+4n)\) of \cref{night:P3F.11}.  The asserted
individual values include the framing; their index is independent
of that choice.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item In the normal-frame calculation below \(k,\ell\) denote the
\(U\)-line numbers. Dualize the extending line on the same
oriented Jin completion using \(D_M\) from \cref{night:P3K.68}.
It replaces \(c_1(U)\) by \(c_1(M)=-c_1(U)\) and leaves the tangent
bundle and the full normal-frame clutch fixed. Consequently
\[
 (k_M,\ell_M)=(-k_U,-\ell_U),\qquad A_M=-A_U.
\]
For the same gauge degree \(n\), a change
\((k_U,\ell_U)\mapsto(k_U+n,\ell_U+4n)\) becomes
\((k_M,\ell_M)\mapsto(k_M-n,\ell_M-4n)\).
As \(n\) ranges over \(\mathbb Z\), these are precisely the
framing changes stated above.
\item Write the framed replacement fibre as \(N\). The two mapping tori are
\[
 J_f=(N\times[0,1])/((z,0)\sim(fz,1)),\qquad
 P_f=(N\times[0,1])/((z,1)\sim(fz,0)).
\]
The map \(F:P_f\to J_f\), \(F([z,t])=[z,1-t]\), has inverse
\([z,s]\mapsto[z,1-s]\). It takes the physical seam pair
\((z,1),(fz,0)\) to the Jin seam pair \((z,0),(fz,1)\), fixes
the middle fibre and has degree \(-1\). Its lift to the physical
circle bundle is \(\widetilde F([v,t])=[v,1-t]\). This commutes
with physical circle multiplication and induces the complex-linear map
\[
 F^*M_J\longrightarrow M_P,\qquad
 [\widetilde F(v),\lambda]\longmapsto[v,\lambda].
\]
The inverse applies \(\widetilde F\) to the principal point; both
maps are independent of the associated representative by equivariance.
Dualizing gives \(F^*U_J\cong U_P\), so \(F^*x_J=x_P\).
The induced quotient map has degree \(-1\) as well. With
\(\langle x_Jy_J,[Q_J]\rangle=\langle x_Py_P,[Q_P]\rangle=1\),
we have \(F^*y_J=-y_P\). Naturality of the tangent Pontryagin
class and evaluation therefore give
\[
 (k_U,\ell_U)_P=-(k_U,\ell_U)_J,\qquad
 (k_M,\ell_M)_P=-(k_M,\ell_M)_J.
\]
Thus the descended physical-positive pairs are \((1,4)\) for
\(U\) and \((-1,-4)\) for \(M\), in the same descended framing.
\item \par\medskip\noindent\textbf{Frames on the two pieces.}\enspace Give the graph copy of the page
its normal frame consisting of its oriented normal in \(Y\),
followed by the two Cartesian parameter directions.  The graph
derivative changes this frame only by a triangular shear, whose
off-diagonal block contracts linearly to zero.  On the compression
use a normal frame of \(W\subset Y\times I\), then transport it
by the gamma rotation \(R_\theta\).  This normal rank-three
bundle is trivial.  Indeed \(W\) is a solid torus minus a ball and
has trivial tangent bundle, while \(TY\oplus\mathbf R\) is trivial;
the Whitney formula gives \(w_2(\nu W)=0\).  Over a three-complex,
an oriented rank-three bundle is classified by \(w_2\), since
\(\pi_1(SO(3))=\mathbf Z/2\) and \(\pi_2(SO(3))=0\).
At the sphere end, its comparison with the fixed positive-Hopf
frame is a map \(S^2\to SO(3)\).  This extends over \(D^3\) because
\(\pi_2(SO(3))=0\).  Make this extension at parameter zero and
transport it by \(R_\theta\).  The resulting frame extends over
the whole marked compression cap \(H_a\).

\item We compute the transition between these two frames.  Use
radian angular coordinates in this paragraph.  Let \(\phi\) be
the fixed outward-collar phase, namely the Milnor-page phase plus
\(\pi\), and let \(d=12\) be its degree along the gamma circle.
At the binding its outward page ray has angle
\(\alpha=\phi-d\gamma\) in the complex \(q-\epsilon\) plane.
The exact graph boundary from \cref{night:P3K.6} is
\(\gamma=\theta+g_\epsilon(p)\), where
\(p\in T^2\) is the source point and \(g_\epsilon\) is now the
radian-valued lift of that graph.  No source-dependent change of
the binding phase is made.

\item After quotienting by the source tangent directions and the tangent
to this boundary graph, the four remaining coordinates are the
real and imaginary \(q-\epsilon\) directions, the parameter radial
direction, and the relative angular direction.  The chosen page
collar has positive parameter radial derivative, pointing from the
page towards the compression.  We use the outward page collar and
the inward compression tangent with this same direction.  In the
four indicated coordinates its tangent is
\(u=(\cos\alpha,\sin\alpha,\rho,0)\), with \(\rho>0\).
The explicit quotient morphism, from this four-space modulo
\(\mathbf Ru\) to the reference three-space, is

\[
 (v_q,v_r,v_\eta)\longmapsto
 \left(v_q-\frac{v_r}{\rho}(\cos\alpha,\sin\alpha),v_\eta\right).
\]

\item The Cartesian parameter axes have radial-relative coordinates
\((\cos\theta,-\sin\theta)\) and
\((\sin\theta,\cos\theta)\), after a positive scaling of the
relative angular coordinate.  Project them by this formula,
reverse both parameter axes, and apply the positive reference
rescaling \(\operatorname{diag}(\rho,\rho,1)\); normalize the
page-normal column by the positive factor \(\rho^{-1}\).
The graph normal frame in
this reference space, after constant oriented changes of frame and
positive rescalings, is

\[
 G(\alpha,\theta)=
 \begin{pmatrix}
 -\sin\alpha&\cos\theta\cos\alpha&\sin\theta\cos\alpha\\
 \cos\alpha&\cos\theta\sin\alpha&\sin\theta\sin\alpha\\
 0&\sin\theta&-\cos\theta
 \end{pmatrix}.
\]

\item Here the first column is the oriented page normal, and the other
two columns are the Cartesian parameter directions projected along
the collar tangent.  The coefficients of the source derivatives
of \(g_\epsilon\) enter only the source tangent directions already
quotiented out; they give triangular shears before this quotient.
The positive radial collar coefficient can be rescaled to one.
During collar rounding the transverse vector remains in the same
open radial half-space.  This space is contractible, so this
rounding contributes no additional three-dimensional clutching
class.  These operations give a homotopy of the normal transition.

\item Direct multiplication gives \(G\in SO(3)\) and
\(G(\alpha,\theta)=R_z(\alpha)G(0,\theta)\), where \(R_z\)
rotates the first two reference axes.  The compression-cap frame
in these same coordinates has the form \(h(p)\), independent of
\(\theta\): both the ambient product coordinates and this frame
are transported by \(R_\theta\).  Consequently the full transition
on the marked \(T^3\) is homotopic to

\[
\begin{aligned}
 h(p)^{-1}G(\phi-d(\theta+g_\epsilon(p)),\theta)
 &=\bigl[h(p)^{-1}R_z(-d g_\epsilon(p))\bigr]\\
 &\quad\cdot\bigl[R_z(\phi-d\theta)G(0,\theta)\bigr].
\end{aligned}
\]

\item The first factor is pulled back from the source \(T^2\), and the
second from the parameter circle.  The cubic Maurer--Cartan form
of a product of two maps is the sum of their cubic forms plus an
exact form; this identity follows by expanding
\((ab)^{-1}d(ab)=b^{-1}(a^{-1}da)b+b^{-1}db\) and using the
Maurer--Cartan equations.  Each of the two cubic forms here is
zero by dimension.  Its integral over \(T^3\) is therefore zero.
The Pontryagin clutching formula can be obtained directly by using
the interpolating connection \(\tau T^{-1}dT\), \(0\le\tau\le1\), where \(T\) is the full displayed transition, on the collar between
two framed pieces: its Chern--Weil integral is a fixed multiple
of that cubic integral.  We conclude

\[
 \langle p_1(\bar\nu),[\bar X]\rangle=0.
\]

\item \par\medskip\noindent\textbf{The integers and their descent.}\enspace \cref{night:P3K.7} now gives, with
its full orientation comparison,

\[
 k_{\gamma}=\frac{0+3(-8)}4=-6,
 \qquad \ell_{\gamma}=-24+0=-24.
\]

\item We must compare the rotating framing to framings pulled back from
one original parameter circuit.  The fundamental group of the
normal-frame gauge space is

\[
 \pi_1\operatorname{Map}(S^2,SO(3))
 =\pi_1(SO(3))\oplus\pi_3(SO(3))
 =\mathbf Z/2\oplus\mathbf Z.
\]

\item Evaluation at one point, with its constant-map section, gives the
displayed splitting.  Pullback through the positive sixfold circle
cover sends \((\varepsilon,n)\) to \((0,6n)\).  Choose any
framing over the original parameter circle and write \(k_0\) for
its Jin integer.  Its sixfold pullback has integer \(6k_0\).
By the exact framing-to-return morphism of \cref{night:P3F.11}, the free part of
the difference between this pullback and the rotating framing is
\(-6-6k_0\), a multiple of six.  The remaining possible
\(\mathbf Z/2\) part is represented by a constant-axis rotation
loop, independent of the fixed-sphere point.  It extends over the
fixed \(D^3\), contributes zero to the cubic clutch integral, and
changes neither characteristic number.  Remove that extending
loop.  The resulting rotating framing is the sixfold pullback,
up to homotopy, of a framing over the original circle.  We take
this as the descended rotating-framing convention.

\item The replacement diffeomorphism for the pullback is the sixth
iterate of that original framed replacement.  Jin's integral
mapping-torus homomorphism, in the convention of \cref{night:P3F.11}, gives
\(6k=-6\) and \(6\ell=-24\).  This proves the stated
\((k,\ell)=(-1,-4)\), including the exact descent of the
framing.

\item Applying that duality to the computed sixfold
pair gives \((6,24)\), and to its descended pair gives \((1,4)\).
Both conventions have index zero, with their stated physical
circle and the same descended rotating frame.
\end{enumerate}
\end{proof}

\begin{proposition}[The analytic symbol on the capped elliptic page]\hypertarget{tag-02VS}{}\label{night:P3K.8}
\StatementRecord{night:P3K.8}{proved}{02VS}{\SeriesRef{night:P3F.11}, \SeriesRef{night:P3F.12}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}; \cite[Lemma 30.22.1, tag 07VK]{StacksProject}}

Use the sphere bundle \(\pi:B=S(\bar\nu)\to\bar X\), meridian line
\(U=M^{-1}\), and determinant class \(\kappa\) of
\cref{night:P3K.7}, with \(e_v=2c_1(U)-\pi^*\kappa\).
Vertical Dirac quantization and the marked cap exchange identify the
index of this symbol with the Dolbeault index on the compact elliptic
page \(f:S\to C\):
\[
 \operatorname{ind}(D_{B,\mathrm{spin}}\otimes U)
 =\operatorname{ind}(D_{\bar X,\kappa})
 =\operatorname{ind}\bar\partial_{S,M^{-1}+nF}.
\]
Here \(F\) is the fibre class and \(n\in\mathbb Z\) is the
base-line ambiguity in the induced spin-c structure. For the Picard
line determined by the source section \(P_*\),
\[
                 Rf_*(M^{-1}+nF)=0.
\]
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Write \(U=M^{-1}\) for the meridian-one line carried by the
real trace of \cref{night:P3K.7}. The Hermitian coefficient map
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)
\]
of \cref{night:P3K.68} extends by dualizing the line on the whole
trace. Thus \(\xi=c_1(U)\), and the determinant restricts on the
page to \(\kappa=-2c_1(M)\). The index calculated below is \(A_U\);
the physical comparison is \(A_M=-A_U\).
\item Keep the inner sphere bundle
\(\pi:B=S(\bar\nu)\to\bar X\) and the integral class
\(e_v=2\xi-\pi^*\kappa\).

\par\medskip\noindent\textbf{Vertical quantization.}\enspace The spin Dirac symbol on \(B\),
twisted by the Euler line of class \(\xi\), is a spin-c symbol of
determinant \(2\xi\).  The oriented vertical two-plane has its
canonical complex spin-c symbol, of determinant \(e_v\).  Dividing
these two spin-c structures gives the pullback of a base spin-c
structure of determinant \(\kappa\).  This follows directly from the
stable tangent splitting into vertical and horizontal bundles and
the displayed determinant identity.  Fibrewise the vertical symbol
is the Dolbeault symbol of \(\mathcal O_{\mathbf P^1}\), not that of
\(\mathcal O(-1)\).  Its kernel consists of constant functions and
its cokernel is zero.  The constants are fixed by every oriented
sphere transition, so its family index is the trivial line, with
its transition functions.  This symbol composition can be
verified directly at the operator level.  Give the fibres their
round metrics and use an \(SO(3)\) connection on \(\bar\nu\).
The vertical Dolbeault Dirac operator \(D_v\) is invariant under
this structure group, so the horizontal connection commutes with
\(D_v\).  Its squared restriction orthogonal to the constants
has a positive uniform lower bound.  If \(\epsilon_v\) is the
vertical grading and \(D_h\) the horizontal base spin-c Dirac
operator on the bundle of vertical spinors, the operator

\[
 D_\tau=\tau D_v+\epsilon_vD_h,\qquad \tau>0,
 \qquad D_\tau^2=\tau^2D_v^2+D_h^2
\]

is invertible on that orthogonal complement.  The square identity
uses \(D_v\epsilon_v=-\epsilon_vD_v\) and the commuting invariant
connection.  On the constant vertical kernel it is precisely the
base Dirac operator.  The displayed operator has the same elliptic
symbol as the twisted total-space spin Dirac operator after a
positive rescaling of the vertical metric; zeroth-order terms do
not change its index.  Consequently

\[
 A_U=\operatorname{ind}(D_{\bar X,\kappa}).
\]

\item This is a factorization of the specified symbol.  It keeps
the meridian Dirac index one that is essential at the conifold
replacement.

\par\medskip\noindent\textbf{Switch the marked cap.}\enspace The compression cap is
\(H_a=D^2_a\times S^1_b\times S^1_\gamma\), whereas the regular
elliptic cap is \(H_\gamma=S^1_a\times S^1_b\times D^2_\gamma\).
Use their common marked \(T^3\) boundary.  Their closed difference
is

\[
 H_a\cup_{T^3}(-H_\gamma)
 =S^1_b\times
   \bigl((D^2_a\times S^1_\gamma)
       \cup_{T^2}(S^1_a\times D^2_\gamma)\bigr)
 \cong S^1\times S^3.
\]

\item The indicated meridian-longitude exchange is the usual two-solid-
torus decomposition of \(S^3\); its meridian intersection is one.
Both cap determinant classes vanish and their boundary spin-c
structures agree: on \(T^3\), a spin-c structure with determinant
class zero is unique because \(H^2(T^3;\mathbf Z)\) has no
two-torsion.  Glue with this boundary identification.  The closed
difference has \(H^2=0\), so it has its spin structure as a spin-c
structure and extends over \(S^1\times D^4\).  Its Dirac index is
zero by spin-c bordism.

\item Additivity uses the cut-and-paste bordism
obtained by taking the cylinders on the common page and on the
two caps, and joining their common boundary collars by a pair of
pants.  The three boundary components are the old capped page,
the oppositely oriented new capped page, and the oppositely
oriented closed cap difference.  The same spin-c structure on the
common collar extends over this product construction.  Thus the
index of \((\bar X,\kappa)\) is equal to that of the compact sectioned
elliptic page \(S\) with the resulting determinant \(\kappa_\gamma\).

\par\medskip\noindent\textbf{Identify the base spin-c structure.}\enspace The two integral
vanishing cycles needed here can be exhibited directly.  In the
source marking of \cref{night:P3F.12}, take

\[
 A_E=\begin{pmatrix}0&1\\-1&-1\end{pmatrix},\qquad
 B_E=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]

\item The nodal monodromy \(A_EB_E\) has image of its nilpotent part
generated by \(a=(0,1)^t\).  The twelve unramified cusp lifts of
the regular-binding page include the transport \(A_Ea=(1,-1)^t\).
The two columns \(a,A_Ea\) have determinant minus one.  Van Kampen
therefore kills the whole fundamental group of a torus fibre.
The section then identifies the fundamental group of the compact
elliptic page with that of its genus-three base, and identifies
the fundamental group of the open page with that of the base
with one boundary component.  In particular \(H_1(S;\mathbf Z)
\cong\mathbf Z^6\), so \(H^2(S;\mathbf Z)\) has no torsion.

\item On the marked boundary \(T^3\), the two source loops die in
\(H_1(V)\), and the base boundary loop is a product of
commutators and also dies.  Hence the restriction
\(H^1(V)\to H^1(T^3)\) is zero.  The image of
\(H^1(H_\gamma)\) is the span of the two source characters.
The Mayer–Vietoris kernel of restriction to \(V\) and
\(H_\gamma\) is consequently the infinite cyclic group generated
by the fibre class \(F\).  It is primitive, since the section
intersects a fibre once.

\item The elliptic canonical class \(K_S\) is pulled back from the base,
so it restricts to zero on both the page with boundary and the
regular cap.  The determinant and the canonical spin-c
determinant twisted by the Picard line thus satisfy

\[
 \kappa_\gamma-\bigl(-K_S-2c_1(M)\bigr)=kF
\]

for an integer \(k\).  Both are characteristic classes.  Since
\(F\) is primitive, their common mod-two class makes \(k=2n\)
even.  Therefore

\[
 \kappa_\gamma=-K_S+2c_1(M^{-1}+nF).
\]

\item There is no two-torsion ambiguity in the spin-c structure on
\(S\).  Its Dirac operator is exactly the Dolbeault spin-c
operator twisted by \(M^{-1}+nF\).

\par\medskip\noindent\textbf{Acyclicity from explicit sections.}\enspace
The twist is the dual Picard line \(M^{-1}\), corresponding
to the section \(-P_*\). Fibre inversion is the exact map carrying
the two choices \(P_*\) and \(-P_*\); the calculation below retains
both and proves their nonidentity specializations. The source
primitive-generator identification fixes, up to sign,

\[
 P_*=(0,\sqrt2\,t^2(t-1))
 \quad\hbox{on}\quad
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)^2.
\]

\item We use that identification only to specify the line in the
construction.  In the ordinary affine charts the displayed
point is finite and hence different from the zero section.  At the
\(IV^*\) fibre take \(t=z^3\), \(x=z^4X\), \(y=z^6Y\).
Then

\[
 P'_*=(0,\sqrt2(z^3-1))\longrightarrow(0,-\sqrt2)
 \quad\hbox{on }Y^2=X^3+2.
\]

\item At the \(III\) fibre take \(t=1+z^4\), \(x=z^2X\),
\(y=z^3Y\).  This gives

\[
 P'_*=(0,\sqrt2\,z(1+z^4)^2)\longrightarrow(0,0)
 \quad\hbox{on }Y^2=X^3-3X.
\]

\item Both limiting points are finite smooth points of the good-reduction
elliptic curves and are different from the point at infinity.
At the nodal fibre put \(q=1/t\), \(X=q^2x\), \(Y=q^3y\).
The section is \((0,\sqrt2(1-q))\), with limiting point
\((0,\sqrt2)\) on \(Y^2=(X-1)^2(X+2)\).  It is smooth and
different from both the node \((1,0)\) and the zero section.
The same statements hold for \(-P_*\); fibre inversion gives
the exact comparison between these two choices.  Pullback under
the regular-binding cover preserves these explicit
sections and their nonidentity specializations.  Every smooth
elliptic fibre therefore carries a nontrivial degree-zero line,
whose zeroth and first cohomology vanish.  On each of the twelve
nodal fibres the line has degree zero and a nonidentity
multiplicative Picard parameter.  The normalization sequence is
a two-term complex
\(\mathbf C\xrightarrow{1-\lambda}\mathbf C\), where
\(\lambda\ne1\); it is acyclic.  The bundle \(nF\) is pulled
back from the base and does not affect any of these restrictions.
Proper cohomology and base change give the vanishing below.
More precisely, \cite[Lemma~30.22.1, tag 07VK]{StacksProject}
applies to this proper flat projective elliptic fibration and
its line bundle: on each Noetherian affine base open it provides
a perfect complex computing the direct image and commuting with
arbitrary derived base change.  Every fibre complex is zero by
the preceding calculation.  A bounded complex of finite projective
modules with this property is zero: at any local ring, cancel
every differential entry that is a unit; the remaining minimal
complex has zero differentials after reduction to the residue
field, so its zero fibre cohomology forces every remaining rank
to be zero.  This proves

\[
 R f_*(M^{-1}+nF)=0.
\]

\item Consequently the Dolbeault index is zero.  Combining the symbol factorization and cap comparison gives

\[
 A_U=\operatorname{ind}(D_{\bar X,\kappa})
  =\operatorname{ind}\bar\partial_{S,M^{-1}+nF}=0.
\]

\end{enumerate}
\end{proof}

\section{Higher logarithmic parameters}
\label{iv:sec:higher-parameters}

\begin{theorem}[Higher logarithmic parameters and their return]\hypertarget{tag-02TG}{}\label{night:P3K.11}
\StatementRecord{night:P3K.11}{proved}{02TG}{\SeriesRef{night:P2.2}, \SeriesRef{night:P3F.11}, \SeriesRef{night:P3F.17}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.9}, \SeriesRef{night:P5.6}, \SeriesRef{night:P3K.68}}

Fix positive integer logarithmic orders \(3K,4L\), with
\(\gcd(3K,4L)=1\), and primitive logarithmic coefficients
\(n_0,n_1\), so \(\gcd(n_0,3K)=\gcd(n_1,4L)=1\).
For the sphere members impose
\(a=4L n_0+3K n_1=\pm1\), with zero additional cusp collar.
Use the period coordinate \(c\) and scalar \(u\) of the original
family.  The closed higher parameter is
\[
 w_h=\exp\!\left(-\frac{\pi i c}{KL}\right),
 \qquad u=\kappa w_h^{2KL},\qquad \kappa\ne0.
\]
The original parameter satisfies \(w=\exp(-\pi i c)=w_h^{KL}\).
The positive sixfold cover \(w_h=r^6\) gives the signed
gamma turn \(a\gamma\).  For the positive-gamma sphere marking
\(a=1\), with the descended rotating framing of \cref{night:P3K.9}, the Jin
integers of the positive \(w_h\)-loop are
\[
 (k_U,\ell_U)=(-KL,-4KL),\qquad
 (k_M,\ell_M)=(KL,4KL).
\]
Under the seam-equivariant comparison of \cref{night:P3K.9},
the physical-positive mapping-torus pairs for \(a=1\) are
\((k_U,\ell_U)=(KL,4KL)\) and
\((k_M,\ell_M)=(-KL,-4KL)\). The integer return index is zero
for either sphere sign.

\end{theorem}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Retain the two explicitly related lines \(U=M^{-1}\) and
\(M\). The symbols \(k,\ell\) in the detailed cochain and framing
calculation below denote the meridian-line values \(k_U,\ell_U\).
The extending duality map of \cref{night:P3K.68} and \cref{night:P3K.9}
gives \((k_M,\ell_M)=(-k_U,-\ell_U)\) on the same oriented
completion. The source-parameter shear and all logarithmic
characteristic classes below are unchanged by this coefficient
duality.
\item \par\medskip\noindent\textbf{The integral orbifold complex.}\enspace We use the marked
lattice and period convention of \SeriesRef{night:P5.6}.  Its cohomological
monodromy matrices are
\[
 T_1=\begin{pmatrix}
 1&0&-6&2\\0&-1&1&1\\0&-1&0&1\\0&0&0&1
 \end{pmatrix},\qquad
 T_2=\begin{pmatrix}
 1&6&0&-3\\0&0&-1&1\\0&1&0&0\\0&0&0&1
 \end{pmatrix}.
\]
Put \(A_i=T_i^{-t}\), \(A_0=(A_1A_2)^{-1}\),
\(N_1=1+A_1+A_1^2\), and
\(N_2=1+A_2+A_2^2+A_2^3\).  The lattice local system
on the higher root base is the pullback of the original one.
Consequently its finite cyclic norm operators are exactly
\(K N_1\) and \(L N_2\).  This assertion retains the
ineffective stabilizers: the generator of the additional
order-\(K\) or order-\(L\) stabilizer acts as the identity
on the lattice, so the full cyclic sum repeats the original
sum precisely \(K\) or \(L\) times.

\item Here is a complete block specification of the integer complex
used in the computation.  Let
\[
 C^0=\Lambda\oplus\Lambda\oplus\Lambda\oplus\mathbb Z^2,
 \quad C^1=\Lambda^7,\quad C^2=\Lambda^5,
 \quad C^3=\Lambda^2,
 \qquad \Lambda=\mathbb Z^4,
\]
and let \(J:\mathbb Z^2\to\Lambda\) have columns
\(e_3,e_4\).  In the displayed ordered summands, the three
differentials are
\[
\begin{split}
 d^0(\eta_1,\eta_2,\eta_3,\zeta)={}&
 \bigl((A_1-1)\eta_1,(A_2-1)\eta_1,
 (A_1-1)\eta_2,(A_2-1)\eta_3,\\
 &\hspace{13mm}\eta_1-\eta_2,\eta_1-\eta_3,\eta_1-J\zeta\bigr),\\
 d^1(\xi_1,\ldots,\xi_7)={}&\bigl(KN_1\xi_3,LN_2\xi_4,
 \xi_1-\xi_3-(A_1-1)\xi_5,\\
 &\hspace{13mm}\xi_2-\xi_4-(A_2-1)\xi_6,
 -A_0\xi_1-A_0A_1\xi_2-(A_0-1)\xi_7\bigr),\\
 d^2(\omega_1,\ldots,\omega_5)={}&
 \bigl((A_1-1)\omega_1,(A_2-1)\omega_2\bigr).
\end{split}
\]
The pair-of-pants and the three annuli give the last three
summands of \(C^2\).  The first two are the degree-two terms
of the finite cyclic resolutions; the cusp contributes its
invariant lattice \(J\mathbb Z^2\) in degree zero.  These
are precisely the gluing maps of the lattice sheaf, including
the cyclic degree-two terms.  In particular, no finite norm
relation is replaced by a rational invariant projector.
Direct multiplication gives \(d^1d^0=d^2d^1=0\).

\item Write
\[
 \delta=(0,0,0,1)^t,\quad
 \epsilon_1=(1,2,-4,0)^t,\quad
 \epsilon_2=(1,3,-3,0)^t.
\]
The two invariant lattices have primitive bases
\(B_i=(\delta,\epsilon_i)\), and the norm matrices in
these bases are
\[
 B_1^{-1}N_1=
 \begin{pmatrix}0&2&1&3\\3&0&0&0\end{pmatrix},
 \qquad
 B_2^{-1}N_2=
 \begin{pmatrix}0&2&2&4\\4&0&0&0\end{pmatrix}.
\]
Here \(B_i^{-1}\) denotes the inverse coordinate map on its
image, so these displayed expressions are integral maps
\(\Lambda\to\mathbb Z^2\).  A primitive basis of
\(\ker d^2\) is \(\operatorname{diag}(B_1,B_2,I_{12})\).
We now reduce the image by integral changes of source and target
coordinates. On the last three target blocks, replace \(\omega_5\) by
\[
 \chi=-A_0^{-1}
       (\omega_5+A_0\omega_3+A_0A_1\omega_4).
\]
Its inverse is
\(\omega_5=-A_0\chi-A_0\omega_3-A_0A_1\omega_4\).
For the source use
\[
\begin{aligned}
 \nu_1&=\xi_1-\xi_3-(A_1-1)\xi_5,\\
 \nu_2&=\xi_2-\xi_4-(A_2-1)\xi_6,\\
 \nu_3&=\xi_3+A_1\xi_4+(A_1-1)(\xi_5-\xi_7)\\
       &\qquad{}+A_1(A_2-1)(\xi_6-\xi_7),\\
 \nu_4&=\xi_4,\qquad \nu_5=\xi_5-\xi_7,\\
 \nu_6&=\xi_6-\xi_7,\qquad \nu_7=\xi_7.
\end{aligned}
\]
The integral inverse is determined by
\[
\begin{aligned}
 \xi_4&=\nu_4,\qquad \xi_5=\nu_5+\nu_7,\\
 \xi_6&=\nu_6+\nu_7,\qquad \xi_7=\nu_7,\\
 \xi_3&=\nu_3-A_1\nu_4-(A_1-1)\nu_5-A_1(A_2-1)\nu_6,\\
 \xi_1&=\nu_1+\xi_3+(A_1-1)\xi_5,\\
 \xi_2&=\nu_2+\xi_4+(A_2-1)\xi_6.
\end{aligned}
\]
Under these changes the last three target blocks of \(d^1\) are
\((\nu_1,\nu_2,\nu_3)\). They split off twelve unit pivots.
Write \(C_i=B_i^{-1}N_i\) for the displayed integral coordinate
maps. Since
\[
 C_1A_1=C_1,\qquad C_1(A_1-1)=0,\qquad
 C_1(A_2-1)=\begin{pmatrix}3&-1&0&0\\0&0&0&0\end{pmatrix},
\]
the remaining image, in the basis
\((\delta_1,\epsilon_1,\delta_2,\epsilon_2)\), is generated by the
columns of
\[
 R=\begin{pmatrix}
 0&2K&K&3K\\3K&0&0&0\\0&-2L&-2L&-4L\\-4L&0&0&0
 \end{pmatrix}
\]
and the two columns \((3K,0,0,0)^t\), \((-K,0,0,0)^t\).
Indeed the unsplit map has first block
\(-KC_1\nu_4-KC_1(A_2-1)\nu_6\) and second block
\(LC_2\nu_4\); negating these source columns gives the displayed
generators. Let \(\alpha_0,\alpha_1,\alpha_2,\alpha_3\) be the columns of \(R\), and set
\[
 \beta_1=\alpha_1-\alpha_2,\qquad \beta_2=\alpha_1-2\alpha_2,\qquad \beta_3=-\alpha_0.
\]
Conversely,
\[
 \alpha_0=-\beta_3,\quad \alpha_1=2\beta_1-\beta_2,\quad \alpha_2=\beta_1-\beta_2,
 \quad \alpha_3=3\beta_1-2\beta_2,
\]
and the two extra columns are \(3\beta_1,-\beta_1\). Thus both sets have
exactly the same integral image, represented by
\[
 R_0=(\beta_1,\beta_2,\beta_3)=
 \begin{pmatrix}
 K&0&0\\0&0&-3K\\0&2L&0\\0&0&4L
 \end{pmatrix}.
\]
Equivalently, adjoining the eliminated generator \(h_c\),
the presentation is
\[
\begin{gathered}
 K\delta_1=0,\qquad 2L\delta_2=0,\\
 3K\epsilon_1=h_c=4L\epsilon_2.
\end{gathered}
\]
Since \(\gcd(3K,4L)=1\), the last relation gives a free
rank-one group and no torsion.  Moreover \(K\) is odd and
\(\gcd(K,L)=1\).  Therefore
\[
 H^2(\widehat B,\mathcal H)
 =\mathbb Z\oplus\mathbb Z/K\oplus\mathbb Z/(2L)
 =\mathbb Z\oplus\mathbb Z/(2KL).
\]

\par\medskip\noindent\textbf{The torsor period.}\enspace In the fixed period
coordinates, changing \(c\) to \(c'=c-b\) is the integral
shear
\[
 S_b=I+bE_{41},\qquad
 \Pi_c=\Pi_{c'}S_b,\qquad b\in\mathbb Z.
\]
It fixes \(\delta\) and sends each \(\epsilon_i\) to
\(\epsilon_i+b\delta\).  The logarithmic vectors are
\(r_i\delta+n_i\epsilon_i\).  Their logarithmic
annulus cocycles therefore change the characteristic class
by
\[
             b(n_0\delta_1+n_1\delta_2).
\]
This follows either by inserting the two vectors in the
displayed cochain complex, or by taking the logarithms in the
gluing maps \(x\mapsto x+\log(s_i)v_i/(2\pi i)\).
The coefficient \(r_i\) is fixed by the shear and contributes
zero to the difference.  Primitivity implies
\(\gcd(n_0,K)=\gcd(n_1,2L)=1\), so the displayed torsion
element has order exactly \(2KL\).  A change of logarithm
branch changes its cochain representative by a coboundary
and leaves this conclusion unchanged.

\item The zero of this characteristic obstruction
is realized by holomorphic translations.  The vector
bundle of Lie algebras on the higher root base is the pullback
of the original bundle.  The added stabilizers act trivially
on its fibres.  Taking their invariants is exact in
characteristic zero, and the coarse pushforward is unchanged.
Consequently the explicit original calculation
\(H^1(\widehat B,\mathcal V)=H^2(\widehat B,\mathcal V)=0\)
continues to hold.  In the exponential sequence
\(0\to\mathcal H\to\mathcal V\to\mathcal V/\mathcal H\to0\),
the connecting map from torsors to \(H^2(\mathcal H)\) is
therefore an isomorphism.  When \(2KL\mid b\), solve the
integer coboundary equation above and subtract its logarithms
on the overlapping charts.  The remaining vector-valued
cocycle is a coboundary by \(H^1(\mathcal V)=0\); exponentiating
its chartwise primitives gives the required translation
isomorphism.  Reversing these primitives is its inverse.
At the cusp the shear changes the bounded beta term by an
integer; its toric factors \(\exp(2\pi i C\lambda)\), fan,
and monomial transition maps are identical.  Thus these chart
translations extend through the filling, as in the
explicit sheaf construction of \SeriesRef{night:P5.6}.  Conversely a marked
translation isomorphism makes the characteristic difference
zero, so \(2KL\mid b\).  This proves the asserted exact
period in the marked family, with an extending morphism in
both directions.

\par\medskip\noindent\textbf{The loop and its characteristic numbers.}\enspace The scalar
relation is \(u=\kappa\exp(-2\pi i c)\).  Quotienting the
marked parameter by its just-proved period \(2KL\) gives
\(w_h=\exp(-\pi i c/(KL))\), and consequently
\(u=\kappa w_h^{2KL}\).  Put \(d=12KL\),
\(u=\kappa r^d\), and \(v=\log r/(2\pi i)\).
We retain the sign of the origin calculation.  The
finite-cap parameter descent is translation by
\[
 H(t)\delta=-\frac{4L n_0\log t+3K n_1\log(t-1)}{2\pi i}\delta.
\]
At the cusp it is \((as+\varphi(q))\delta\), where \(\varphi\) is a
single-valued holomorphic unit logarithm.  Write the period
\(\gamma=(\Gamma,C-s-dv)^t\).  On \(q=Q^d\), the
extending origins are
\[
\begin{split}
 o&=\binom{-a\Gamma s/d}{a s^2/(2d)-aCs/d+v(as+\varphi)},\\
 \sigma&=\binom{a\Gamma v}{v\varphi+aCv-ad v^2/2+ad v/2}.
\end{split}
\]
Their parameter differences are respectively \(H\delta\)
and \(H\delta+a\gamma\).  Their \(Q\)-differences are
integral lattice periods because \(d\) is even.  The
bounded cusp expression for \(\sigma\), and the invariant
zero coordinate after subtracting \(o\), give precisely the
extending sections in the node charts used in \SeriesRef{night:P2.3}.
These node-chart morphisms carry the signed twist for the
exponent \(d\).  Subtracting gives
\[
 F=\sigma-o
 =a\binom{\Gamma(s+dv)/d}{C(s+dv)/d-(s+dv)^2/(2d)+dv/2},
\]
and hence
\[
 F(s,v+\theta)-F(s,v)
 =a\theta\gamma+\frac{ad}{2}\theta(1-\theta)\delta.
\]
Retain the full two origins in this comparison. In logarithmic
source coordinates \(Z=e^{2\pi ip}\) and a physical line coordinate
\(V\), removing an origin \(\digamma=(\digamma_1,\digamma_2)\) is
\[
 (p,V)\longmapsto(p-\digamma_1,e^{-2\pi i\digamma_2}V),\qquad
 (p',V')\longmapsto(p'+\digamma_1,e^{2\pi i\digamma_2}V').
\]
Here \(\digamma=o\) or \(\digamma=\sigma\); both arrows fix \(q,v\), and
retain the complete \(\Gamma(q),C(q),\varphi(q)\).
Thus the cusp-to-ordinary comparison adds \(F=\sigma-o\),
with inverse subtracting \(F\). The \(\varphi\)-terms cancel
by the displayed subtraction of the two complete origins.
The positive parameter deck and its inverse are
\[
 (v,p,V)\longmapsto(v+1,p,e^{2\pi iH}V),\qquad
 (v',p,V')\longmapsto(v'-1,p,e^{-2\pi iH}V').
\]
The finite-cap expression for \(H(t)\), and its cusp expression
\(as+\varphi(q)\), are the same full coefficient in these maps.
The identities
\[
 o(v+1)-o(v)=H\delta,\qquad
 \sigma(v+1)-\sigma(v)=H\delta+a\gamma(v)
\]
show that removing \(o\) makes this deck the identity on the
ordinary product, whereas removing \(\sigma\) makes its
cusp representative translation by \(-a\gamma(v)\).
The reciprocal representative is translation by \(a\gamma(v)\).
On the period quotient both represent the identity. More explicitly,
the cusp-to-ordinary map at \(v+1\), composed with the cusp
closing translation \(-a\gamma(v)\), is the map at \(v\).
These are identities for \(v\) on an open collar, not only
identities at the cut endpoints.

Write the complete increment as
\begin{equation}\label{iv:k11:eq:closing-cocycle}
 \Xi_\theta(s,v)=F(s,v+\theta)-F(s,v)
 =a\theta\gamma(v)+\frac{ad}{2}\theta(1-\theta)\delta.
\end{equation}
The real increments \(\theta,\vartheta\) and the retained
complex logarithmic coordinate \(v\) satisfy
\[
 \begin{aligned}
 \gamma(v+\theta)&=\gamma(v)-d\theta\delta,\\
 \Xi_{\theta+\vartheta}(s,v)
   &=\Xi_\theta(s,v)+\Xi_\vartheta(s,v+\theta),\\
 \Xi_{\theta+1}(s,v)&=\Xi_\theta(s,v+1)+a\gamma(v),\\
 \Xi_{-\theta}(s,v+\theta)&=-\Xi_\theta(s,v).
 \end{aligned}
\]
For example the cross term in the second identity is
\(-ad\theta\vartheta\delta\) on both sides.
In the pulled-back source charts put
\[
 \begin{aligned}
 \iota_\theta(q)&=\exp(2\pi ia\theta\Gamma(q)),\\
 \varpi_\theta(s,v)&=
 \exp\!\left(2\pi i\left[
 a\theta(C(q)-s-dv)+\frac{ad}{2}\theta(1-\theta)\right]\right).
 \end{aligned}
\]
The total source-and-line map and its inverse are
\begin{equation}\label{iv:k11:eq:closing-map}
 \begin{aligned}
 \Psi_\theta(v,p,V)&=(v+\theta,p+a\theta\Gamma,
                                      \varpi_\theta(s,v)V),\\
 \Psi_\theta^{-1}(v',p',V')&=
 (v'-\theta,p'-a\theta\Gamma,
                    \varpi_\theta(s,v'-\theta)^{-1}V').
 \end{aligned}
\end{equation}
The base \(q\) is fixed and the inverse evaluates its parameter
at the recovered \(v'-\theta\).
The source coefficient in multiplicative coordinates is
\(Z\mapsto\iota_\theta Z\), with reciprocal inverse.
These arrows carry the indicated moving chart and lattice labels.
The preceding origin-removal square supplies their parameter
closing; they are not obtained by discarding that square.
The cocycle gives \(\Psi_{\theta+\vartheta}
=\Psi_\vartheta\Psi_\theta\) on the logarithmic cover.
Its unit closing is the actual lattice element
\[
 (p,V)\longmapsto
 (p+a\Gamma,e^{2\pi ia(C-s-dv)}V),
\]
with the negative translation and reciprocal coefficient as inverse.
The relation for \(\Xi_{\theta+1}\) proves equality of the two
full endpoint-collar germs after this closing, including all
mixed source and parameter derivatives.

The root coordinate is retained explicitly: \(q=Q^d\),
\(Q=e^{2\pi is/d}\). The root graph map is
\((Q,p,V)\mapsto(Q,Q^d,p,V)\), with inverse projection to
\((Q,p,V)\) on that graph. A root branch change indexed by
\(j\in\mathbb Z\) sends \(s\mapsto s+j\) and
\(Q\mapsto e^{2\pi ij/d}Q\), fixing \(q\).
The complete origin changes are
\[
 o(s+j,v)-o(s,v)
 =-\frac{aj}{d}\gamma(v)+\frac{aj^2}{2d}\delta,
 \qquad \sigma(s+j,v)-\sigma(s,v)=0.
\]
In the ordinary product its source-and-line correction adds
\((aj/d)\gamma(v)-(aj^2/(2d))\delta\); in the cusp product
it is the identity. The inverse changes \(s'\) to \(s'-j\)
and subtracts that vector evaluated at \(s'-j,v\), exponentiating
its second component for the line coefficient.
Successive changes \(j,\jmath\) agree with the \(j+\jmath\) change because
\(\gamma(s+j,v)=\gamma(s,v)-j\delta\).
For \(j=d\) the ordinary correction is
\(a\gamma-ad\delta/2\), an integral period since \(d=12KL\).
The overlap increment changes by
\[
 \Xi_\theta(s+j,v)-\Xi_\theta(s,v)=-aj\theta\delta.
\]
Its full line multiplier is \(e^{-2\pi iaj\theta}\), with
reciprocal for the reverse branch; it is periodic in \(\theta\)
because \(aj\) is integral. These equalities verify the
root/parameter square and its inverse on whole collars.

The quadratic phase
\[
 \tau_\theta=\exp(\pi iad\theta(1-\theta))
\]
has values \(1\) at \(0,1\), but derivatives
\(\tau'_0=\pi iad\) and \(\tau'_1=-\pi iad\).
It is the full map \eqref{iv:k11:eq:closing-map}, with its
moving-period closing, that has the required matching germs.
For real \(\theta\), multiplication by \(\tau_\theta\)
is the physical circle action at each parameter.
On a free line chart the quotient is
\((p,V)\mapsto(p,|V|)\), with inverse
\((p,t)\mapsto[(p,t)]\), \(t>0\), where brackets denote
the physical circle orbit. For a full local Hermitian norm
\(\|V\|=\wp(p,q,v)|V|\), the forward norm coefficient is
\[
 |\varpi_\theta(s,v)|
 \frac{\wp(p+a\theta\Gamma,q,v+\theta)}{\wp(p,q,v)};
\]
the inverse divides by this coefficient at
\((p'-a\theta\Gamma,q,v'-\theta)\).
Thus every norm-frame factor is retained at its actual point.
The phase \(\tau_\theta\) has modulus one, so removing it
has exactly the same induced quotient map and inverse.

The annular factor is converted to the extending cusp chart by
the complete ordinary-origin increment \(\theta H\delta\).
Its line map is \(V\mapsto e^{2\pi i\theta H}V\), with
inverse \(V\mapsto e^{-2\pi i\theta H}V\) on that annulus.
The resulting bounded cusp-origin coefficient is
\[
 \mu_\theta(q,v)
 =\exp\!\left(2\pi i\left[
 \theta\varphi(q)+a\theta(C(q)-dv)
                  +\frac{ad}{2}\theta(1-\theta)\right]\right)
 =e^{2\pi i\theta H}\varpi_\theta(s,v).
\]
The reverse identity is
\(\varpi_\theta=e^{-2\pi i\theta H}\mu_\theta\).
The bounded exponent is the full difference of \(\sigma\);
it is obtained from the \(F\)-difference by adding the full
ordinary-origin difference \(\theta H\delta\). No unit in
either origin has been removed.
The pair \((\iota_\theta,\mu_\theta)\) is the complete
\(\sigma(v+\theta)-\sigma(v)\) character pair.
It consists of nonzero smooth coefficients extending across
the cusp source disc for \(r\ne0\), and obeys the same
increment cocycle. On \(s\mapsto s+j\), the factor
\(e^{2\pi i\theta H}\) gains \(e^{2\pi iaj\theta}\),
which cancels the full root transition of \(\varpi_\theta\).
Thus \(\mu_\theta\) is unchanged on that root overlap.
At \(\theta=1\) it is the full product of the parameter
deck coefficient and the \(a\gamma\) coefficient.
The preceding deck square therefore also closes this bounded
chart and its inverse to every order.

At the fixed set use the complete Cox-to-node dictionary of
\eqref{iv:k27:eq:cox-coefficients} and
\eqref{iv:k27:eq:node-chart}, with fresh chart names
\[
 (\aleph,\beth,\gimel)=(Z,q/V,V/Z),\qquad
 (q,Z,V)=(\aleph\beth\gimel,\aleph,\aleph\gimel).
\]
This is the identity dictionary to the supplying
\((\zeta,c_0,c_1)\), in that order, with inverse
\((\zeta,c_0,c_1)=(\aleph,\beth,\gimel)\).
The full coefficient triple and reciprocal inverse are
\[
 (\iota_\theta,\mu_\theta^{-1},
                   \mu_\theta/\iota_\theta),\qquad
 (\iota_\theta^{-1},\mu_\theta,
                   \iota_\theta/\mu_\theta).
\]
Their product is one, so they preserve \(q\), and the inverse
also recovers \(v\) as in \eqref{iv:k11:eq:closing-map}.
They extend over zero chart coordinates. On the other chart,
\(\aleph'=\aleph^{-1}\), \(\beth'=\aleph\beth\),
\(\gimel'=\aleph\gimel\), the triple is
\((\iota_\theta^{-1},\iota_\theta\mu_\theta^{-1},
\mu_\theta)\); its three reciprocals give the inverse.
Substitution proves both overlap squares.

The Hopf orbit map on the normal pair is
\[
 \Omega(\beth,\gimel)
   =(\varrho,\upsilon)
   =\left(\beth\gimel,
                  \frac{|\gimel|^2-|\beth|^2}{2}\right).
\]
For \(\rho_*=\upsilon+\sqrt{\upsilon^2+|\varrho|^2}>0\),
its inverse orbit is represented by
\((\beth,\gimel)=(\varrho/\sqrt{\rho_*},\sqrt{\rho_*})\);
at \(\rho_*=0\) it is represented by
\((\sqrt{-2\upsilon},0)\). The second chart uses the same
formula in its primed normal coordinates.
The physical phase and its inverse are
\[
 (\beth,\gimel)\mapsto
          (\tau_\theta^{-1}\beth,\tau_\theta\gimel),
 \qquad
 (\beth,\gimel)\mapsto
          (\tau_\theta\beth,\tau_\theta^{-1}\gimel).
\]
Both preserve \(\Omega\), including its zero orbit.
For the full nonunit coefficient map use the transported
target Hopf coordinates
\[
 (\beth_*,\gimel_*)\longmapsto
 \Omega\bigl(\mu_\theta\beth_*,
                    (\iota_\theta/\mu_\theta)\gimel_*\bigr),
\]
The base coordinate is simultaneously recovered by
\(\aleph=\iota_\theta^{-1}\aleph_*\), and the parameter by
\(v=v'-\theta\); the coefficients use those recovered values.
The inverse first uses the displayed inverse orbit of
\(\Omega\), then the forward coefficient triple.
This is the complete transported Hopf smooth structure of
\hyperref[iv:k27:part:fixed-frame]{the Cox comparison} of \cref{iv:correction:P3K.27}.
Multiplying \(\mu_\theta\) by \(\tau_\theta^{-1}\)
in both directions gives the same target Hopf coordinates,
because the two resulting arguments differ by the displayed
physical phase. Consequently the full quotient comparison
is precisely the signed \(a\gamma\) comparison with its
full source, norm, root and lattice maps. The source-product
and inverse maps carry its marking as in
\hyperref[iv:k27:part:source-products]{the extending products};
the physical-to-Jin parameter reversal remains the explicit
map of \cref{night:P3K.9}.

Equating the scalar expressions gives
the exact sixfold map \(w_h=r^6\), independently of the sign.

\item For \(a=1\), the page calculation of \cref{night:P3F.17} gives
\[
 s_\delta=-2KL,\qquad p_{\rm rel}=-24KL.
\]
The normal-frame calculation of \cref{night:P3K.9} applies with page degree
\(12KL\).  Its transition factors into a two-dimensional
factor and a circle factor, exactly as in that proof;
the cubic clutch integral remains zero.  Thus
\(p_1(\bar\nu)=0\), whereas the Euler determinant has
square \(e^2=4s_\delta=-8KL\), where \(e\) is the determinant class of the sphere-bundle comparison.  The oriented sphere-bundle comparison of \cref{night:P3K.7} gives
\[
 k_\gamma=\frac{3(-8KL)}4=-6KL,
 \qquad \ell_\gamma=-24KL.
\]
To descend the framing, choose any framing over the
\(w_h\)-circle.  Its sixfold pullback differs from the
rotating framing by a class in
\(\pi_1\operatorname{Map}(S^2,SO(3))=\mathbb Z/2\oplus\mathbb Z\).
The free difference is \(-6KL-6k_0\), which is divisible
by six.  Remove the constant-axis torsion loop, which extends
over the fixed \(D^3\) and changes neither characteristic
number.  The remaining class is the sixfold pullback of an
integral framing class, exactly as proved in \cref{night:P3K.9}.  The
resulting descended rotating framing therefore gives
\(6k=-6KL\) and \(6\ell=-24KL\).  This proves the
stated pair and \(A=(4k-\ell)/24=0\).  For \(a=-1\),
the just-computed clutch traverses the gamma loop inversely.
The real trace of \cref{night:P3K.6} and \cref{night:P3K.7} applies to this source
page with the corresponding boundary orientation; the index
of the inverse loop is the negative of the forward index.
That forward index is zero since
\(12s_\delta-p_{\rm rel}=0\).  Consequently the covered
index is zero also for \(a=-1\), and integral additivity
implies that the original \(w_h\)-loop has index zero.
The displayed individual pair is assigned to the stated
positive-gamma marking, so it involves no implicit reversal
of a negative sphere datum.

\item The original expression \(w\) and the higher expression
\(w_h\) satisfy \(w=w_h^{KL}\).  A single positive
\(w\)-loop only advances \(c\) by its original period two;
the higher characteristic obstruction vanishes for that
advance exactly when \(KL=1\).  This explicitly accounts
for the otherwise different-looking cover counts.  Changing
the final normal framing still changes \((k,\ell)\) by
\(n(1,4)\), as in \cref{night:P3F.11}; the displayed values use the
descended rotating convention throughout.

\item The final duality therefore gives the physical pair
\((KL,4KL)\) in the stated positive-gamma marking.
For either sphere sign the physical index is
\(A_M=-A_U=0\), using the inverse loop for the negative
sign, as constructed above.
\end{enumerate}
\end{proof}

\section{Circle quotients and component cycles}
\label{iv:sec:circle-components}

\begin{lemma}[Elliptic fixed curves under smooth cyclic descent]\hypertarget{tag-02TR}{}\label{night:P3K.12}
\StatementRecord{night:P3K.12}{proved}{02TR}{\cite[Corollary 1.8, p.~3; Proposition 2.2, pp.~5--6]{Satriano2012}; \cite[Theorem 4.4, p.~146; coefficient convention, p.~139]{Floyd1952}}
In the rank-one Mumford model above a smooth elliptic source fibre,
every double curve of the central cycle is elliptic and fixed by the
line circle.  A smooth cyclic descent, with the faithful root
character on the base, retains an elliptic fixed curve.  The same
conclusion holds after potential good reduction of the source and
for any number of permuted double curves.  Such a descended local
piece cannot occur in a smooth circle action on \(S^6\).
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Let \(E\) be one of the double curves.  At a point of
\(E\) the smooth threefold has coordinates \((e,x,y)\), with
\(e\) a local elliptic coordinate and root-base map
\[
                         z=xy.
\]
The line circle acts by \((e,x,y)\mapsto(e,\tau x,\tau^{-1}y)\).
For a higher vanishing order the refined Mumford chain has these
same charts at each double curve.  A finite root deck transformation
commutes with this circle, so a stabilizer at the chosen point
preserves the two normal weight lines separately.  A nonidentity
element of the stabilizer acts faithfully on \(z\), since it is
a subgroup of the cyclic root group acting by multiplication on
the root coordinate.

\item Write a cyclic stabilizer \(H\) of order \(h\) on its tangent space as
\[
 (e,x,y)\longmapsto
 (\zeta^{a}e,\zeta^{b}x,\zeta^{c}y),
 \qquad b+c\equiv1\pmod h,
\]
after choosing a generator for its faithful base character.  The
equation on the characters follows from the quadratic leading term
of \(z=xy\); it is invariant under changes of local coordinates.
An element which acts nontrivially on the elliptic tangent cannot
be a pseudoreflection.  Indeed, a pseudoreflection with nontrivial
elliptic character would have to fix both normal lines pointwise,
and would therefore fix \(z\).  Faithfulness makes that element
the identity, a contradiction.  Hence every pseudoreflection lies
in the kernel of the elliptic tangent character.

\item We spell out the smooth-quotient criterion used here.  A finite
analytic action fixing the origin is holomorphically linearized by
the germ
\[
 F(v)=\frac1{|H|}\sum_{g\in H}(Dg_0)^{-1}g(v).
\]
It is equivariant, its derivative is the identity, and the inverse
function theorem supplies its inverse.  Averaging over the finite
group commutes with completion of the invariant local ring.  Thus
the analytic quotient is smooth exactly when the algebraic linear
quotient has a regular local ring at the origin.  Satriano,
Corollary 1.8, applies to that linear action; constant finite
groups are stable by Proposition 2.2.  It says that the stabilizer
of a smooth quotient is generated by pseudoreflections
\cite[Corollary~1.8, p.~3; Proposition~2.2, pp.~5--6]{Satriano2012}.
If the elliptic tangent character were nontrivial, the preceding
kernel argument would contradict this criterion.  It is therefore
trivial for every point stabilizer.

\item A finite-order automorphism of an elliptic curve which fixes a
point and has derivative one is the identity: the same averaging
linearization in one dimension proves identity near that point,
and analytic continuation proves identity on the connected curve.
Consequently the effective action of the setwise stabilizer of
\(E\) is free on \(E\).  Its quotient is again an elliptic
curve, by the unramified Riemann--Hurwitz formula.  If the root group
permutes double curves, choose one representative from any orbit;
its image is precisely the quotient by its setwise stabilizer.
It is a smooth elliptic curve fixed by the descended line circle.
Possible stabilizer elements acting identically on \(E\) can
ramify in a normal direction, but they do not change this curve
quotient or its genus.

\item Choose a prime not dividing the two nonzero normal circle weights
along the elliptic fixed curve.  Average a Riemannian metric and
use its equivariant normal exponential map; in that neighbourhood
the fixed set of the prime-order subgroup is exactly the zero
section.  Thus the elliptic curve is a connected component of
that finite-subgroup fixed set.  The Smith--Floyd inequality
\cite[Theorem 4.4, p.~146]{Floyd1952} bounds its total mod-prime
Betti number by that of \(S^6\), which is two.  The theorem's
locally compact, finite-dimensional Hausdorff hypotheses apply to
this compact smooth manifold; its \v{C}ech homology agrees with
singular homology here and on the smooth fixed submanifold.
An elliptic fixed component already has total Betti number four,
a contradiction.

\end{enumerate}
\end{proof}

\begin{proposition}[The orbit mapping torus and its component cycles]\hypertarget{tag-02TS}{}\label{night:P3K.13}
\StatementRecord{night:P3K.13}{proved}{02TS}{\SeriesRef{night:P3F.8}}
In a nonzero-linearization \(I_n\) neighbourhood, the
positive log-height action and the contracting log-norm action have
the explicit mapping-torus identifications below. Their interval
reversal transports the full source map and orientation. The
component-orbit cycles have intersection matrix \(hB_g\), where
\(g=\gcd(n,c)\), \(h=n/g\), and \(c\) is the translation on component labels. For these neighbourhoods
of a semifree sphere member with the single standard fixed
\(\mathbb P^1\), the global orbit has \(H_2=0\); hence
\(g=1\) and the source translation is transitive.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item Let \(S_D\) be the smooth elliptic-surface neighbourhood and
let the contracting line lift cover \(Q:S_D\to S_D\).
The Hermitian norm gives the explicit circle quotient
\([v]\mapsto(\pi(v),\log\|v\|)\). Put
\(\rho(p)=-\log(\|Bv\|/\|v\|)>0\), which is independent
of the nonzero vector in its line. In the log-norm coordinate
\(t=\log\|v\|\) and the log-height coordinate \(u=-t\),
the same lift is respectively
\[
 B_-(p,t)=(Qp,t-\rho(p)),\qquad
 A_+(p,u)=(Qp,u+\rho(p)).
\]
The coordinate map \(J(p,u)=(p,-u)\) intertwines them:
\(J A_+=B_-J\). On a compact smaller source neighbourhood
choose \(0<\delta<\min\rho\).

\item Choose a smooth nondecreasing function \(\eta:[0,1]\to[0,1]\),
constant zero near zero and one near one, with
\(\eta(1-s)=1-\eta(s)\). Such a function is obtained by
integrating a nonnegative symmetric bump supported in \((0,1)\)
and dividing by its positive integral. For \(L>\delta\), put
\[
 \tau_L(s)=\delta s+(L-\delta)\eta(s).
\]
Its derivative is positive; it equals \(\delta s\) near zero
and \(L+\delta(s-1)\) near one. Set
\(\ell(p)=\rho(Q^{-1}p)\). The positive-height
fundamental region is \(0\le u\le\ell(p)\), whose upper face
\((p,\ell(p))\) is sent by \(A_+^{-1}\) to
\((Q^{-1}p,0)\). Thus
\[
 \Psi_+:T_{Q^{-1}}\longrightarrow (S_D\times\mathbb R)/A_+,
 \qquad [p,s]\longmapsto[p,\tau_{\ell(p)}(s)]
\]
is a diffeomorphism. The two displayed end germs agree through
the full source-dependent translation \(A_+^{-1}\), including
its derivative, so this assertion holds smoothly across the seam.
Strict positivity gives the inverse on every interval. It preserves
the complex orientation of \(S_D\) followed by the positive
\(s\) and \(u\) directions.

\item For the contracting log-norm action the region is
\(0\le t\le\rho(p)\), and \(B_-\) sends its upper face to
\((Qp,0)\). The analogous map is
\[
 \Psi_-:T_Q\longrightarrow (S_D\times\mathbb R)/B_-,
 \qquad [p,s]\longmapsto[p,\tau_{\rho(p)}(s)].
\]
It is smooth at its seam for the same explicit end-germ calculation
and preserves the positive log-norm interval orientation. The exact
map relating the two descriptions is
\[
 R_Q:T_{Q^{-1}}\longrightarrow T_Q,
 \qquad [p,s]\longmapsto[Q^{-1}p,1-s],\qquad
 \Psi_-R_Q=J\Psi_+.
\]
To check the square, apply \(B_-^{-1}\) to
\((p,-\tau_{\ell(p)}(s))\); this gives
\((Q^{-1}p,\ell(p)-\tau_{\ell(p)}(s))\), which equals
\((Q^{-1}p,\tau_{\ell(p)}(1-s))\) by the chosen symmetry.
Both \(R_Q\) and \(J\) reverse the interval orientation.
In the following intersection calculation we use \(\Psi_+\)
and its positive-height orientation throughout.

\item We verify the global homology assertion in the stated
semifree sphere scope. Put \(U=S^6\setminus F\), where
\(F\cong S^2\) is the single fixed sphere, and put
\(N=U/S^1\). General position gives
\(\pi_1(U)=\pi_2(U)=0\): discs of dimensions two and three
bounding maps into \(U\) can be chosen disjoint from \(F\)
in \(S^6\). The free circle fibration \(U\to N\) then gives
\(\pi_1(N)=0\) and an isomorphism
\[
             \pi_2(N)\longrightarrow\pi_1(S^1)=\mathbb Z.
\]
By Hurewicz, \(H_2(N;\mathbb Z)=\mathbb Z\).
The normal \(S^3\) link at a point of \(F\), with weights
\((-1,+1)\), has Hopf quotient \(S^2\). Naturality of the
homotopy sequence identifies its connecting homomorphism with
the displayed isomorphism. Thus the positive Hopf meridian
represents the primitive generator of \(H_2(N;\mathbb Z)\).

The normal orbit tube is an oriented rank-three disc bundle over
\(F\). In the two normal complex coordinates its orbit map is
\[
 (z_-,z_+)\longmapsto
 \bigl(2z_-z_+,\ |z_-|^2-|z_+|^2\bigr)\in\mathbb C\times\mathbb R;
\]
its norm is \(|z_-|^2+|z_+|^2\), and its sphere boundary is the
same Hopf quotient. The normal transition maps preserve this
sphere orientation. Excision and the integral Thom isomorphism
therefore give
\(H_3(Y,N)=H_0(F)=\mathbb Z\) and \(H_2(Y,N)=0\).
The boundary of the Thom generator is the primitive meridian
just identified. The exact sequence of the pair gives
\[
 \mathbb Z\xrightarrow{\;1\;}\mathbb Z
       \longrightarrow H_2(Y;\mathbb Z)\longrightarrow0,
\]
so \(H_2(Y;\mathbb Z)=0\).

\item Label the fibre components cyclically by \(C_j\),
\(j\in\mathbb Z/n\), and let \(Q\) shift labels by
\(c\).  Put \(g=\gcd(n,c)\) and \(h=n/g\).  Its
component orbits have the integral cycle sums
\[
 Z_r=\sum_{j\equiv r\;({\rm mod}\;g)}C_j,
 \qquad 0\le r<g.
\]
Suppose \(g>1\).  No two components in one orbit are adjacent
in the cycle.  Hence each \(Z_r\) is a disjoint union of smooth
oriented two-spheres in the slice \(S_D\times\{0\}\).
Its translation mapping torus
\[
 D_r=(Z_r\times[0,1])/(p,1)\sim(Q^{-1}p,0)
\]
is a smooth closed oriented three-manifold in \(T_{Q^{-1}}\),
because \(Q^{-1}\) permutes these disjoint spheres by holomorphic
isomorphisms.  It defines an integral three-cycle.  These cycles
are compact and lie in the interior of the local
neighbourhood, so inclusion defines classes in the global
\(H_2(Y;\mathbb Z)\) and \(H_3(Y;\mathbb Z)\).

\item The local intersection pairing is
\[
                    [Z_r]\cdot[D_s]=Z_r\cdot_S Z_s.
\]
To verify it, represent the two-cycle by a small transverse
perturbation in a source slice and represent the mapping-torus
cycle in a product collar of that slice.  Its extra tangent
direction is the positive suspension direction.  The local
five-dimensional intersection sign is therefore exactly the
complex-surface intersection sign.  The same calculation using
a normal pushoff computes the diagonal self-intersections.
All perturbations are compactly supported in this neighbourhood,
so the calculation also equals the global homological pairing.

\item Let \(B_n\) be the intersection matrix of the \(I_n\)
cycle: diagonal entries are \(-2\), successive distinct
components meet once, and the two \(I_2\) components meet
twice.  Put \(B_1=(0)\).  Summing by the orbits gives
\[
                 (Z_r\cdot Z_s)_{r,s}=h B_g.
\]
This identity follows by counting the \(h\) equal edges
between adjacent orbits.  The quadratic form is
\[
 (t_0,\ldots,t_{g-1})B_g(t_0,\ldots,t_{g-1})^t
       =-\sum_{r\in\mathbb Z/g}(t_r-t_{r+1})^2.
\]
Thus its rank is \(g-1\), and it has a nonzero entry whenever
\(g>1\).  Such an entry is impossible when
\(H_2(Y;\mathbb Z)=0\), because every displayed global
two-cycle would then have zero pairing with every closed
three-cycle.  Hence \(g=1\), proving transitivity.

\end{enumerate}
\end{proof}

\section{Line lifts and affine root caps}
\label{iv:sec:affine-caps}

\begin{lemma}[Whole-fibre linearizations and section height]\hypertarget{tag-02TT}{}\label{night:P3K.14}
\StatementRecord{night:P3K.14}{proved}{02TT}{\SeriesRef{night:P3F.2}, \SeriesRef{night:P3K.13}}
Let \(S\) be one of the rational elliptic surfaces with
\({\rm MW}(S)=\mathbb ZG\).  Write the generic Picard point
of \(M\) as \(aG\), and the translating section as \(bG\).
For a line as in \cite[Remark~8.5, p.~24]{Engel2026}, with
\(M\otimes t_{bG}^*M^{-1}=\pi^*\mathcal O(k)\),
\[
                         k=ab\,h(G).
\]
At a nonzero-linearization \(I_n\) fibre on which the translation is transitive,
the whole-fibre linearization forces the generic Picard section
to meet the identity component.  At that fibre every vertical
correction in \(M\) is a whole-fibre divisor.  In particular,
for the transitive component markings in the rank-one table,
\(n\mid a\).
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item On the generic fibre,
\(M\otimes\mathcal O(aG-O)^{-1}\) is trivial.  A nonzero
rational trivializing section has divisor supported on fibres,
so
\(M=\mathcal O(aG-O+D)\) for an integral vertical divisor
\(D\).  Choose a positive integer \(N\) such that
translation by \(NbG\) fixes every irreducible fibre
component.  Iterating the line isomorphism telescopes to
\[
 M\otimes t_{NbG}^*M^{-1}=\pi^*\mathcal O(Nk).
\]
The pullback of \(D\) by this translation equals \(D\)
as a divisor, so it cancels from the left-hand side.  Intersecting
with the zero section computes its degree as
\[
 (aG)\cdot O+1-(aG-NbG)\cdot O+(NbG)\cdot O.
\]
In the section-height formula of \cref{night:P3F.2}, the local corrections
for \(aG\) and \(aG-NbG\) agree, since \(NbG\) meets
the identity component everywhere; those for \(NbG\) are
zero.  Substitution cancels these local terms and the constant
terms, leaving
\[
 \frac{a^2-(a-Nb)^2+(Nb)^2}{2}\,h(G)
                         =Nab\,h(G).
\]
Division by \(N\) proves the asserted degree, with no
restriction on the allowed vertical divisor.

\item For the local statement, intersect the whole-fibre line relation
with every \(C_j\).  It gives
\(M\cdot C_j=M\cdot t_{bG}(C_j)\).  Under a transitive
permutation these degrees are equal.  Their sum is the degree
of \(M\) on the fibre, namely zero, so every degree is zero.
If \(aG\) meets \(C_r\), the component-degree equation is
\[
                   e_r-e_0+B_n d=0,
\]
where \(d\) is the vector of coefficients of \(D\) at this
fibre.  For every integral vector \(d\),
\(\sum_j j(B_nd)_j\) is divisible by \(n\), as follows
by subtracting consecutive cyclic differences.  Applying this
functional to the displayed equation gives \(r\equiv0\pmod n\).
Thus \(aG\) meets the identity component.  The equation
now reduces to \(B_nd=0\).  The displayed quadratic form
in \cref{night:P3K.13} shows that \(d\) is constant, so this divisor is
an integer multiple of the full fibre.  The generator
markings derived in \cref{night:P3F.2} are: components \(3,5\) at \(I_8\);
\(2,5\) at \(I_7\); \(2,3\) at the OS55 \(I_5\)
and \(1,4\) at the OS56 \(I_5\); \(1,3\) at \(I_4\);
\(1,2\) at \(I_3\); and \(1\) at \(I_2\).
\cref{night:P3F.2} obtains these labels from the enumerated rank-one source
lattices and the local height contributions, rather than choosing
an arbitrary component marking.  Every displayed label is a unit
in its \(\mathbb Z/n\).  Thus \(r=a[G]=0\) is exactly
\(n\mid a\).  This also proves that the local removal of
the vertical divisor is multiplication by the meromorphic
base factor \(t^j\), a holomorphic invertible map on the
punctured annulus.  Its exponent is the integral delta collar
change; no fractional or unrecorded gauge is introduced.

\end{enumerate}
\end{proof}

\begin{proposition}[Affine root caps and their orbit lines]\hypertarget{tag-02TU}{}\label{night:P3K.15}
\StatementRecord{night:P3K.15}{proved}{02TU}{\SeriesRef{night:P3K.13}, \SeriesRef{night:P3F.8}; \cite[Theorem 4.4, p.~146]{Floyd1952}}
Every smooth sphere member with the standard fixed sphere and
normal circle weights \((-1,+1)\) has a semifree line-circle
action.  For a cyclic affine log cap at a nonzero-linearization
site, written on a smooth root source as a linearized line quotient, its circle orbit is
a mapping torus of a smooth source-surface quotient.  The comparison carries the finite zero-gamma subgroup and its
line character. For a cap whose global orbit has \(H_2(Y;\mathbb Z)=0\),
the resulting monodromy is transitive on the components of its
central fibre.  The descended line has multidegree zero there.  A vertical change
between the descended linearized line extensions with the same
generic Picard point is an integer multiple of the primitive
whole-fibre divisor.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \par\medskip\noindent\textbf{Semifreeness from the fixed sphere.}\enspace Let
\(F\cong S^2\) be the fixed sphere whose two normal weights
are \(-1,+1\).  For every prime \(p\), an invariant normal
exponential map identifies the \(\mu_p\)-fixed set in a
neighbourhood of \(F\) with \(F\) itself.  Thus \(F\)
is an entire connected component of \(X^{\mu_p}\).
It contributes two to the total mod-\(p\) Betti number.
Floyd's inequality \cite[Theorem~4.4, p.~146]{Floyd1952} bounds the
total by two.  Any point of \(X^{\mu_p}\setminus F\)
would belong to another component and contribute at least one,
which is impossible.  Every nontrivial finite subgroup of the
circle contains a subgroup of prime order.  Consequently no
finite nontrivial stabilizer occurs outside \(F\), proving
semifreeness without an assumption on the distant log caps.

\par\medskip\noindent\textbf{The lifted group and its finite kernel.}\enspace Write the
root source as \(S'\to\Delta_z\), a smooth surface,
and its generic-degree-zero line as \(N\).  Its scalar
suspension lift is a holomorphic line automorphism \(B\) of
\(N^\times\), covering the source translation \(Q\).
For sufficiently small nonzero scalar it is uniformly contracting
on a compact smaller source neighbourhood.  The order-\(m\)
affine cap action on \(N^\times/\langle B\rangle\) lifts
to a holomorphic line map \(A\) on the root source, with
\[
 AB=BA,\qquad A^m=B^n,
\]
and with root action \(z\mapsto\zeta_m z\).  Here \(n\)
is the integral gamma coefficient of the cyclic norm.
More explicitly, on the vector cover write the affine action
as \((\xi,R)\).  Its \(m\)-th power translates by
\[
            \xi+R\xi+\cdots+R^{m-1}\xi
                 =n\gamma+\lambda_0,
\]
where \(\lambda_0\) is an elliptic-and-delta period.  This
is the order-\(m\) descent condition.  The latter
period acts trivially on \(N^\times\), whereas the gamma
period is exactly \(B\); hence \(A^m=B^n\).
For the specified caps with invariant vector \(\upsilon\),
\(\xi=\Pi \upsilon/m\) and the norm is exactly \(\Pi \upsilon\), so
\(n=\psi(\upsilon)\).  For a noninvariant affine translation the
displayed norm, rather than its initial gamma coefficient,
is required.  The root deck preserves this gamma point in
the semiabelian group, so its affine lift commutes with \(B\).
This retains any delta phase of \(A\); it is not discarded
from the line lift.

\item First take \(\gcd(m,n)=1\).  Choose integers \(r,s\)
with \(rn+sm=1\), and set \(H=A^rB^s\).  The displayed
relations give
\[
                  A=H^n,\qquad B=H^m.
\]
These are identities of line maps, not merely identities
of their homological actions.  Thus the original cap quotient
\(N^\times/\langle A,B\rangle\) is exactly
\(N^\times/\langle H\rangle\).  In a root choice for the
scalar, \(A\) contains its \(n/m\)-th power, while \(B\)
contains its first power.  Hence \(H\) contains the positive
power \(1/m\), times a line map bounded on the chosen compact
source neighbourhood.  Taking the scalar smaller makes \(H\)
uniformly contracting.  This conclusion also holds when some of
\(n,r,s\) are negative; the exponent is the exact Bezout
sum \(rn/m+s=1/m\).

\item For the nonprimitive case put \(g=\gcd(m,n)\),
\(m'=m/g\), \(n'=n/g\), and define
\[
                  C=A^{m'}B^{-n'}.
\]
Then \(C^g=1\), and the root-base character shows that its
order is exactly \(g\).  It is the complete finite subgroup
of the abelian group generated by \(A,B\).  Choose
\(rn'+sm'=1\).  Modulo \(C\), the map
\(H=A^rB^s\) satisfies
\[
             \bar A=\bar H^{n'},\qquad
             \bar B=\bar H^{m'}.
\]
This describes the finite quotient followed by the
residual contracting suspension.  In particular it does not
replace \((m,n)\) by a reduced pair while forgetting its
finite kernel.

\item The marked outer meridians are retained under this change of
generators.  In the ordered generators \((C,H)\), they are
exactly
\[
                   A=C^sH^{n'},\qquad
                   B=C^{-r}H^{m'}.
\]
The matrix with columns \((m',-n')^t\) and \((r,s)^t\)
has determinant one.  It transforms the sole relation
\((m,-n)^t\) to \((g,0)^t\).  Thus even for an order-one
cap the integer annular clutch is still the specified meridian;
it has not been lost in the local mapping-torus description.

\item Let \(\bar S=S'/\langle C\rangle\).  A stabilizer of a
point \(p\in S'\) acts on the complex line \(N_p\) by
a root of unity.  If that root were nontrivial, the corresponding
unit line rotation would identify two points of the cap quotient
and produce nontrivial finite line-circle isotropy.  Semifreeness
therefore forces every source-point stabilizer to act trivially
on its line fibre.  The line descends to a line bundle
\(\bar N\) on \(\bar S\).  To construct this descent, choose a local frame nonzero at
the point and average it over its stabilizer.  Its value remains
nonzero because the stabilizer acts trivially on that fibre.
The invariant frame identifies the quotient line with a product
over the local source quotient.  Translates of these frames give
the transition functions on the quotient.

\item The finite source quotient is smooth.  Indeed the line-complement
quotient \(N^\times/\langle C\rangle\) is smooth, since
its further quotient by the residual contracting infinite cyclic
group is the given smooth cap and that quotient is locally a
covering.  In the invariant frames just constructed it is
\(\bar S\times\mathbb C^*\).  A local analytic product
with \(\mathbb C^*\) is smooth exactly when its base is
smooth, as follows from the local dimension and cotangent-space
dimension.  This proves smoothness of \(\bar S\).
The source quotient may be branched in a normal direction; the
argument only uses the proved triviality of the line stabilizers.

\par\medskip\noindent\textbf{The real orbit map and its line.}\enspace On \(\bar N\)
choose a Hermitian metric and write log norm as \(t\).
The contracting residual map becomes
\[
(p,t)\longmapsto(hp,t-\rho(p))
\]
on the line-circle quotient, with
\(\rho(p)=-\log(\|H(v)\|/\|v\|)>0\).  It is
bounded away from zero on a compact smaller neighbourhood.
The upper face \((p,\rho(p))\) is identified by this map with \((hp,0)\).  Use the contracting-log-norm map \(\Psi_-\) of
\cref{night:P3K.13}, with \(Q=h\): its height is
\(\tau_{\rho(p)}(s)=\delta s+(\rho(p)-\delta)\eta(s)\).
The upper germ \(\rho(p)+\delta(s-1)\) is sent by the
displayed contracting action to \(\delta(s-1)\) at \(hp\).
This proves the smooth seam and its positive-interval orientation
without changing the generator \(H\), its source map or its
line phase.
This gives the explicit diffeomorphism from the circle
orbit of the cap to
\[
           T_h=(\bar S\times[0,1])/(p,1)\sim(hp,0).
\]
Its orientation convention is explicit: \(\Psi_-\) preserves
the complex source orientation followed by increasing log norm.
With the physical circle written first, the quotient orientation
is its negative. Indeed the complex line orientation is
\(dt\wedge d\theta\), and
\[
 d\theta\wedge(-\operatorname{or}S\wedge dt)
       =\operatorname{or}S\wedge dt\wedge d\theta.
\]
This is exactly the interval sign in the \(J,R_Q\) square of
\cref{night:P3K.13}. The intersection obstruction below uses
the stated increasing-log-norm convention on both cycles; changing
to the physical-circle-first convention changes every pairing by
this same sign and preserves its vanishing conclusion.

The principal circle line is also identified: it is the unit
circle bundle of \(\bar N\) on this mapping torus, glued at
the ends by the unit normalization of the line map
\(\bar H\).  Both its scalar phase and any finite-kernel
character have therefore been transported, not reconstructed
from the orbit alone.

\par\medskip\noindent\textbf{The component intersection obstruction through the cap.}\enspace
Let the connected central fibre of \(\bar S\) be
\(\sum_i \mu_i C_i\), and let \(P=(C_i\cdot C_j)\).
All \(\mu_i\) are positive.  The relation \(P\mu=0\) and
nonnegative off-diagonal intersections give the exact identity
\[
 x^tPx=-\sum_{i<j}(C_i\cdot C_j)\mu_i \mu_j
       \left(\frac{x_i}{\mu_i}-\frac{x_j}{\mu_j}\right)^2.
\]
Connectedness of the fibre implies that the kernel is exactly
the line spanned by \(\mu\).  The map \(h\) permutes its
components and preserves the multiplicities.  If there are
\(\ell\) component orbits, the invariant coefficient space has
dimension \(\ell\).  The restriction of \(P\) to it has
rank \(\ell-1\).

\item We realize this restricted form by cycles in \(T_h\),
including the cases where components within one orbit meet.
Let \(\omega\) be an integral two-cycle representing an orbit-sum
divisor.  Its class is \(h\)-invariant, so choose a compact
singular three-chain \(c\) in \(\bar S\) with
\(\partial c=h_*\omega-\omega\).  The product trace of \(\omega\)
over the suspension interval, corrected by \(-c\) in the
seam slice, is a closed integral three-cycle \(D_\omega\) in the
mapping torus.  A test two-cycle in a slice halfway along the
interval misses the correcting chain.  Its intersection with
\(D_\omega\) is exactly its surface intersection with \(\omega\),
with the complex-surface orientation followed by the positive
suspension direction.  Thus all entries of the invariant
intersection form are realized by compact two- and three-cycles
in the cap orbit.  Inclusion in the global orbit preserves
these intersection numbers.  If \(H_2(Y;\mathbb Z)=0\),
every such number is zero, forcing \(\ell=1\).

\item Finally \(\bar H\) is a line automorphism, so the degrees
\(\bar N\cdot C_i\) are invariant under the component
permutation.  Transitivity makes them all equal.  Their positive
multiplicity-weighted sum is the generic fibre degree, zero;
hence every one is zero.  For two descended line extensions carrying the residual linearized
monodromy and having the same generic Picard point, let \(L\) be
their ratio line.
The proper source map to the disc has coherent direct image
\(\pi_*L\) by proper direct-image coherence.  It has rank
one because the generic restriction is the trivial line on a
connected elliptic curve.  It is torsion-free: multiplication
by a nonzero base function is injective on the line sheaf on
the smooth source, hence also on its direct image.  On the
disc this coherent sheaf is therefore free of rank one after
shrinking.  A nonzero local generator pulls back to a section
of \(L\), nonzero on generic fibres, whose divisor \(D\)
is vertical.  This gives the required meromorphic line
comparison from the proper source itself, without extending
an arbitrary punctured-disc scalar.  The component-degree
equations now say \(PD=0\).
Thus \(D\) is an integer multiple of the primitive integral
fibre vector \(F_{\rm prim}\).  If the fibre is
\(\nu F_{\rm prim}\), this need not yet be a base pullback.
On the normalization of the root which removes that multiplicity,
\(\mathcal O(kF_{\rm prim})\) is represented by the
base monomial \(z^k\).  Its deck character is
\(\zeta_\nu^k\), so the comparison records exactly the
integer delta character of the log cap.  This proves the stated
vertical rigidity with its full remaining collar ambiguity.

\end{enumerate}
\end{proof}

\section{Seifert projections and root multiplicities}
\label{iv:sec:seifert-multiplicities}

\begin{theorem}[The global Seifert projection]\hypertarget{tag-02TV}{}\label{night:P3K.16}
\StatementRecord{night:P3K.16}{proved}{02TV}{\SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.13}, \SeriesRef{night:P3K.15}}
For the whole-fibre \(I_1\) cusp construction of \cref{night:P3F.9}, together
with the nonzero-linearization affine caps of \cref{night:P3K.15}, the
delta orbit has a global map to a closed Seifert three-manifold
over the original base \(\mathbb P^1\).  Its regular fibres are
connected elliptic tori.  Every sphere member has at most two
nontrivial effective gamma multiplicities.  For two such
multiplicities, write the marked local pairs as
\((m_1,n_1),(m_2,n_2)\), with each pair primitive, and let
\(b\) be the remaining integral gamma clutch.  The exact restriction is
\begin{equation}
       m_1m_2b+m_2n_1+m_1n_2=\pm1.
\label{iv:eq:char:P3K.16.1}
\end{equation}
In particular \(\gcd(m_1,m_2)=1\).  Order-one clutches and the
finite zero-gamma subgroups remain part of the source and line
data.
\end{theorem}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \par\medskip\noindent\textbf{Construction of the map.}\enspace On an ordinary source disc,
the delta orbit of the contracting line quotient is identified
with its source mapping torus by the contracting-log-norm map
\(\Psi_-\) of \cref{night:P3K.13}, with precisely the
source lift and positive interval used in \cref{night:P3K.15}.  Projection of that source surface to
its disc, together with the suspension coordinate, gives the
map to the disc times the gamma circle.  Straightening the norm
roof is over the source and its base.  On the whole-fibre \(I_1\)
cusp, the product of \cref{night:P3F.9} preserves the Seifert gamma
coordinate, so its map is exactly
\[
       E_{I_1}\times S^1_\gamma\longrightarrow
                    \Delta_q\times S^1_\gamma.
\]
This includes the nodal fibre and the circle-fixed sphere.
We verify the compatibility with the full annular line map.
Let \(L\) be the ordinary log-norm height on its line-circle
cover, with \(L(Bx)=L(x)-1\) and positive radial derivative,
as specified by \(\Psi_-\). On the angular cover of a root
annulus put \(\theta=\arg z/(2\pi)\). Write the source-and-line comparison as
\((p,t)\mapsto(f_\theta(p),t+\log|c(p,\theta)|)\),
where \(c\) is its full line multiplier in local frames.
The intrinsic pulled-back height is
\[
 \chi(p,t,\theta)
   =L(f_\theta(p),t+\log|c(p,\theta)|).
\]
It has positive radial derivative and \(B\)-increment \(-1\).
Its circle-valued exponential descends through the overlap.
Thus its real lift has integer increments \(k,l\) under the
lifted affine deck \(\widehat A\) and a full root-angle turn
\(T\), respectively. These integers are constant on the connected
overlap. The exact relation \(\widehat A^m=TB^n\) gives
\(l=n+mk\). Consequently
\[
 F_\partial=\chi-l\theta,\qquad
 F_\partial(Bx)=F_\partial(x)-1,\qquad
 F_\partial(Ax)=F_\partial(x)-n/m
\]
is a single-valued real height on the root annulus. The exterior
gamma angle is
\(\chi=F_\partial+n\theta+k(m\theta)\): its last term is
exactly the retained integer clutch on the original base annulus.
The formula includes the source-dependent multiplier, every
integral line monomial and its finite character.

Extend this height to the root tube using \(\Psi_-\) and a
partition of unity in the base radius; both heights have the same
\(B\)-increment and positive radial derivative. For the resulting
height \(F_0\), the finite average
\[
 F(x)=\frac1m\sum_{j=0}^{m-1}
       \bigl(F_0(A^jx)+jn/m\bigr)
\]
has increments \(-1,-n/m\) under \(B,A\), respectively,
and equals \(F_\partial\) on the prescribed collar. Therefore
\((p,t)\mapsto(z(p),F(p,t))\) gives the required relative
projection. Its finite-kernel quotient has the same formula in
\(u=z^g\), since \(l/g=n'+m'k\). The resulting projections
agree under the given annular maps, with precisely their recorded
integral gamma clutches.

\item Here is the map at an arbitrary specified cap, including its
finite kernel.  Use the maps \(A,B,C,H\) of \cref{night:P3K.15},
and write \(g=\gcd(m,n)\), \(m'=m/g\), \(n'=n/g\).
The root source has coordinate \(z\), with original base
coordinate \(q=z^m\).  The finite map \(C\) has faithful
base character of order \(g\).  Hence the smooth source
quotient \(\bar S=S'/\langle C\rangle\) has base coordinate
\(u=z^g\), and \(q=u^{m'}\).  If
\(rn'+sm'=1\), then \(\bar H\) acts on this base by
\[
                 u\longmapsto e^{2\pi i r/m'}u.
\]
Projecting the mapping torus of \(\bar S\) to the
mapping torus of this disc rotation gives the cap map.
The target is a solid torus: the explicit map
\((u,t)\mapsto(e^{2\pi i rt/m'}u,e^{2\pi it})\)
trivializes its disc bundle.  The regular Seifert gamma orbit
has multiplicity \(m'\), and its primitive marked meridian
relation is
\begin{equation}
                     m'a-n'\gamma=0.
\label{iv:eq:char:P3K.16.2}
\end{equation}
Indeed these two loops are the \(\bar A=\bar H^{n'}\)
and \(\bar B=\bar H^{m'}\) of \cref{night:P3K.15}, not an inferred
replacement for their affine lifts.  This transports the stated
outer meridians and glues the target solid torus to the ordinary
target charts.  Doing so at all sites constructs the closed
three-manifold \(N\) and the map \(\varpi:Y\to N\).

\item Off the finitely many discriminant and cap-core circles, the
map is a smooth proper submersion with connected elliptic
fibres.  Connectedness at a cap can be checked before any
topological conclusion: the \(g\) roots of a nonzero \(u\)
are permuted transitively by \(C\), so their quotient fibre
is one elliptic curve.  The same fact is preserved by the
suspension.  The finite-root and ordinary maps agree
with the annular source maps.

\par\medskip\noindent\textbf{Fundamental groups and the number of sites.}\enspace Every
loop in the smooth three-manifold \(N\) can be moved off the
finite union of discriminant and core circles: perturb its
finitely many smooth arcs transversely to these curves, whose
dimension sum is two, less than three.  Over the resulting
loop, a choice of horizontal complement to the submersion
kernel lifts the loop from a chosen point of its fibre.  The
lift exists for the whole compact interval because the
submersion is proper over that interval.  Its endpoint lies
in the same connected elliptic fibre as its starting point.
Join them by a path in that fibre.  The resulting closed loop
projects to the original loop followed by a constant path.
Thus \(\varpi_*:\pi_1(Y)\to\pi_1(N)\) is surjective.
For a sphere member, \cref{night:P3K.15} supplies the semifree
action with its single fixed sphere \(\Sigma\cong S^2\). Put
\(U=S^6\setminus\Sigma\). Every loop in \(U\) bounds a disc
in \(S^6\); transversality makes that disc disjoint from
\(\Sigma\), since \(2+2<6\). Hence \(\pi_1(U)=0\).
The free circle fibration gives \(\pi_1(U/S^1)=0\).
The normal orbit tube is a rank-three disc bundle over \(\Sigma\),
and its boundary is an \(S^2\)-bundle over \(\Sigma\); both are
simply connected. Van Kampen therefore gives \(\pi_1(Y)=0\).
The proved surjection now gives \(\pi_1(N)=1\).

\item Let \(d\) be the number of nontrivial effective Seifert sites.
Choose also one regular closed disc \(D_0\), disjoint from all
cap and discriminant sites, with the actual product
\(D_0\times S^1_\gamma\) constructed above. Cutting out and
replacing this product use the identity maps in these coordinates.
Remove its interior and discs around the \(d\) effective sites.
The remaining base is a punctured sphere, including at \(d=0\),
and retracts onto a graph. Its gamma-circle bundle therefore
has a section. Retain the marked cap meridians \(a_i\).
The regular product has meridian \(a_0\), longitude \(\gamma\)
and marked pair \((1,0)\), so its filling kills \(a_0\).

Here is the full frame comparison on its annular collar.
Write the actual circle-valued transition as
\(g_0(r,\theta)=\exp(i(k_0\theta+f_0(r,\theta)))\),
where \(k_0\in\mathbb Z\) is its winding. The quotient
\(g_0e^{-ik_0\theta}\) has winding zero, so lifting it through
\(\mathbb R\to S^1\), \(v\mapsto e^{iv}\), gives a smooth
real \(f_0\), periodic in \(\theta\). The complete maps are
\[
 (r,\theta,\phi_{\rm ext})\longmapsto
 (r,\theta,\phi_{\rm cap}=\phi_{\rm ext}+k_0\theta+f_0(r,\theta)),
 \qquad
 \phi_{\rm ext}=\phi_{\rm cap}-k_0\theta-f_0(r,\theta).
\]
Thus the exterior section loop is \(q_0=a_0\gamma^{k_0}\),
with the boundary orientation used in the product relation below.
The full periodic term and all collar derivatives remain in
these inverse maps. Apply the same frame dictionary at the other
boundary circles. The total winding discrepancy is precisely the
retained integral clutch \(b\). For \(d>0\), an existing exterior
section extends across \(D_0\); choosing its regular product
frame makes \(k_0=0\) and leaves that same \(b\).
For \(d=0\), the exterior is a disc, and its boundary relation
is \(q_0=a_0\gamma^b=1\).

Van Kampen first includes \(a_0\), the relation \(a_0=1\)
and the product relation \(a_0a_1\cdots a_d\gamma^b=1\).
The homomorphism sending \(a_0\) to one and fixing every
\(a_i,\gamma\), with inverse inclusion of these surviving
generators, eliminates exactly this regular product.
In particular the zero-site relation is \(\gamma^b=1\).
The original source and line maps are the uncut ordinary maps
on this product and the retained marked maps at every cap.
Van Kampen applied to the meridians \eqref{iv:eq:char:P3K.16.2} gives
\begin{equation}
 \pi_1(N)=\left\langle a_1,\ldots,a_d,\gamma\ \middle|\
 [a_i,\gamma]=1,\quad a_i^{m_i}=\gamma^{n_i},\quad
                 a_1\cdots a_d\gamma^b=1\right\rangle.
\label{iv:eq:char:P3K.16.3}
\end{equation}
Order-one sites can be included in this presentation and
eliminated using their relation \(a_i=\gamma^{n_i}\).
Their integers are then added to \(b\); their source and
line lifts are still retained in \cref{night:P3K.15}.

\item Quotient \eqref{iv:eq:char:P3K.16.3} by \(\gamma\).  With at least three
nontrivial multiplicities, further killing all but three
generators maps this quotient onto
\[
       \langle\alpha,\beta,\zeta\mid\alpha^{m_1}=\beta^{m_2}=\zeta^{m_3}=\alpha\beta\zeta=1\rangle.
\]
This group is nontrivial for every \(m_i\ge2\), as the
following explicit real matrix representation proves.  On
\(\mathbb R^3\), take the symmetric bilinear form with matrix
\[
 G=\begin{pmatrix}
 1&-\cos(\pi/m_3)&-\cos(\pi/m_2)\\
 -\cos(\pi/m_3)&1&-\cos(\pi/m_1)\\
 -\cos(\pi/m_2)&-\cos(\pi/m_1)&1
 \end{pmatrix},
\]
and set \(R_i(v)=v-2(v,e_i)_G e_i\).  Direct substitution
gives \(R_i^2=I\).  The span of each pair \(e_i,e_j\)
has positive definite Gram matrix, since its determinant is
\(\sin^2(\pi/m_k)>0\).  It therefore has a one-dimensional
orthogonal complement even when \(G\) itself is degenerate.
On the pair span the two reflections have angle \(\pi/m_k\),
and their product has characteristic polynomial
\(\lambda^2-2\cos(2\pi/m_k)\lambda+1\); on the complement it is
the identity.  Thus \(R_2R_3,R_3R_1,R_1R_2\) have
orders exactly \(m_1,m_2,m_3\), and their product is
exactly the identity by cancellation of adjacent reflections.
Their first member is nonidentity.  This gives the promised
nontrivial representation, contradicting
\(\pi_1(N)=1\).  Thus \(d\le2\).

\par\medskip\noindent\textbf{The exact determinant and the marked base.}\enspace For two
sites eliminate \(a_2\) from \eqref{iv:eq:char:P3K.16.3}.  The remaining
generators \(a_1,\gamma\) commute, and their relation matrix is
\begin{equation}
 \begin{pmatrix}
      m_1&-n_1\\
      -m_2&-m_2b-n_2
 \end{pmatrix}.
\label{iv:eq:char:P3K.16.4}
\end{equation}
Triviality of the group is therefore exactly \eqref{iv:eq:char:P3K.16.1}.
Any common divisor of \(m_1,m_2\) divides its left-hand
side, which proves their coprimality.  With one exceptional
site the same calculation is \(|m_1b+n_1|=1\); with none
it is \(|b|=1\).  Equivalently one may insert multiplicity-one
solid tori and use the displayed two-site matrix in all cases.

\item The resulting target is the marked Hopf three-sphere,
with both signs retained.  Here is an explicit Heegaard
comparison, rather than an appeal to a classification by
fundamental group.  In the middle torus with basis
\((a_1,\gamma)\), its two meridians are
\[
 \mu_1=(m_1,-n_1),\qquad
 \mu_2=(-m_2,-m_2b-n_2).
\]
Put \(D=\det(\mu_1,\mu_2)=\pm1\).
The integer matrix with columns \(\mu_1,D\mu_2\)
has determinant one and sends these meridians to the two
coordinate meridians after inversion.  This torus map
extends across each solid torus, because in meridian-longitude
coordinates every required boundary shear extends by
\[
 (\rho e^{i\theta},e^{i\varphi})\longmapsto
 (\rho e^{i(\varepsilon\theta+\nu\varphi)},
                         e^{i\varepsilon'\varphi}),
 \qquad \nu\in\mathbb Z,\quad\varepsilon,\varepsilon'\in\{\pm1\}.
\]
The two target solid tori are the standard decomposition of
\(S^3\subset\mathbb C^2\).  In these coordinates the
original gamma vector is exactly \((D m_2,m_1)\).
Consequently its signed weighted Hopf action and its two
exceptional orders have both been transported explicitly.

\item Finally the replacement \(a_i\mapsto a_i\gamma^{k_i}\)
changes the integer records by
\[
         n_i\mapsto n_i+m_i k_i,\qquad
         b\mapsto b-\sum_i k_i.
\]
This is also an identity of cap quotients: replace
\(A_i\) by \(A_iB_i^{k_i}\), which generates the same
group with \(B_i\).  Its cyclic norm changes by
\(m_i k_i\gamma\); its finite kernel \(C_i\) is unchanged.
Thus residue representatives for \(n_i\) can be chosen
without deleting the recorded finite kernel, delta character,
or source-line map.  The determinant is invariant under
exactly these transformations.

\end{enumerate}
\end{proof}

\begin{lemma}[Primitivity of source-fibre multiplicities]\hypertarget{tag-02TX}{}\label{night:P3K.18}
\StatementRecord{night:P3K.18}{proved}{02TX}{\SeriesRef{night:P3K.16}, \SeriesRef{night:P3F.8}}
In the whole-fibre \(I_1\) orbit projection of \cref{night:P3K.16},
every sphere member has primitive source-fibre multiplicities
at every logarithmic cap.  In particular no cap whose smooth
source quotient has a multiple central fibre occurs
in such a sphere member.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item The signed meridian matrix in \cref{night:P3K.16} has determinant
\(\pm1\); its explicit genus-one Heegaard map identifies
the target \(N\) of \(\varpi:Y\to N\) with \(S^3\).  Let \(K\subset N\)
be one oriented cap-core knot.  Suppose that the source
fibre multiplicities on that core have a common divisor
\(\nu>1\).  The linking-number class of this single knot is
\[
            \eta\in H^1(S^3\setminus K;\mathbb Z/\nu),
\]
with value one on its positive meridian.  It is represented,
for example, by intersection with an oriented Seifert surface
for \(K\), reduced modulo \(\nu\).  Pull it back to
\(Y\setminus \varpi^{-1}K\).

\item The relevant local normal exponent is that of the three-dimensional target, not the old branched base coordinate.
In a cap chart of \cref{night:P3K.16} it is
\[
        \xi=e^{2\pi i rt/m'}u,
        \qquad u=z^g,
\]
the transverse disc coordinate of its target solid torus.
At a smooth point of a source component of multiplicity
\(\nu a_j\), choose a complex normal coordinate \(w\).
Then \(u=w^{\nu a_j}v\), where \(v\) is a nonvanishing
holomorphic unit.  Consequently a small positive component
meridian has linking number \(\nu a_j\) under \(\varpi\).
The pulled-back class kills every such meridian modulo
\(\nu\).

\item The remaining singular strata of the central source fibre,
crossed with the suspension direction, have real codimension
at least four in the smooth five-manifold \(Y\).  A loop
or a homotopy disc can be perturbed off these strata; after
this perturbation, van Kampen says that filling the smooth
divisorial pieces only kills their normal meridians.  Thus
the pulled-back class extends to a homomorphism
\[
                         \pi_1(Y)\longrightarrow\mathbb Z/\nu.
\]
It is nonzero.  Indeed a meridian loop of \(K\) can first
be perturbed off all the other critical and cap-core circles.
Lift it through the connected regular elliptic fibres by the
horizontal-path construction of \cref{night:P3K.16}, and close the lifted
path inside its starting fibre.  The resulting loop lies in
\(Y\setminus \varpi^{-1}K\) and evaluates to one.  This
contradicts \(\pi_1(Y)=0\).  Therefore the common divisor
is one at every cap.

\end{enumerate}
\end{proof}

\begin{proposition}[Reduced root fibres and the finite kernel]\hypertarget{tag-02TY}{}\label{night:P3K.19}
\StatementRecord{night:P3K.19}{proved}{02TY}{\SeriesRef{night:P3F.2}, \SeriesRef{night:P3K.14}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.16}, \SeriesRef{night:P3K.18}}
For the affine root-line caps of \cref{night:P3K.15} in the sphere
orbit scope of \cref{night:P3K.16}, the root fibre is reduced.  A singular
root fibre has no nontrivial finite zero-gamma kernel.  At a
smooth elliptic root fibre that kernel is a normal
root change, and the invariant source coordinates and line
frames cancel it exactly.  These source and line maps identify the cap with its primitive
effective pair.

At an original multiplicative fibre \(I_N\), a sphere cap
retains the following necessary restrictions on the original
source data \(M=\mathcal O(aG-O+D)\), \(Q=bG\):
\begin{equation}
              \gcd(N,b[G])=1,
              \qquad a[G]=0\quad\text{in }\mathbb Z/N.
\label{iv:eq:char:P3K.19.1}
\end{equation}
For the explicit generator markings in \cref{night:P3F.2} these are
\(\gcd(N,b)=1\) and \(N\mid a\).  These restrictions
hold at logarithmically replaced multiplicative fibres as
well as at retained ones.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \par\medskip\noindent\textbf{The component maps and their multiplicities.}\enspace
Use \(A,B,C,H\) from \cref{night:P3K.15}, with
\(g=\gcd(m,n)\), \(C=A^{m/g}B^{-n/g}\).
The components of the finite source quotient are precisely
the \(C\)-orbits of root components.  The residual
\(H\)-action is transitive on those quotient components
by \cref{night:P3K.15}.  Since \(C,H\) generate the same group as
\(A,B\), the latter group is transitive on all root
components.  Both maps preserve the multiplicities of
the root fibre \(\operatorname{div}(z)\).  The root
source retains the pulled-back section of the original
elliptic surface, so these multiplicities have greatest
common divisor one: intersecting the fibre with that
section gives one.  Transitivity makes every multiplicity
equal, and hence all are one.

\item Let \(J_j\subset C\) be the stabilizer of a general
point on root component \(E_j\).  It is the subgroup
acting pointwise on that component.  Since \(C\) is
central and \(A,B\) are transitive, all these subgroups
are the same subgroup \(J_0\), of order \(h\).
At a general point its action on the normal parameter has
order exactly \(h\), because the root-base character is
faithful.  The finite quotient is therefore ramified to
order \(h\) along each root component.  The quotient
base coordinate is \(u=z^g\).  If \(\bar E\) is an
image component, comparing divisors in
\(\pi^*u=z^g\) gives its multiplicity exactly
\begin{equation}
                              g/h.
\label{iv:eq:char:P3K.19.2}
\end{equation}
This computation includes component permutations and the
degree of the component map; it uses the generic normal
ramification index, not a declaration that the quotient is
unramified.  \cref{night:P3K.18} forces \(g/h=1\).  Hence \(C\)
fixes every root component pointwise.

\item At a singular point of a reduced root fibre, a nontrivial
finite-order surface automorphism cannot fix that fibre
germ pointwise.  Average a local coordinate map over the
finite group to linearize the action, with derivative the
identity at the base point of the averaging map.  The fixed
germ of a nonidentity linear map in two complex dimensions
is either a point or a smooth line.  Neither can contain
the reduced singular fibre germ.  The derivative must
therefore be the identity; the linearization then makes
the automorphism the identity in a neighbourhood, and
analytic continuation makes it the identity on the root
source.  This contradicts its faithful root-base character.
Thus \(g=1\) at a singular reduced root fibre.

\item At a smooth elliptic root fibre, the group fixes that curve
pointwise.  Near each of its points average a tangent
coordinate to obtain an invariant coordinate \(e\), and
keep the given normal base coordinate \(z\).  These are
coordinates by the inverse function theorem, and the
generator acts exactly by
\[
                         (e,z)\longmapsto(e,\zeta_g z).
\]
The quotient coordinates are \((e,u=z^g)\).
They identify the root source with the pullback of its
smooth quotient along \(u=z^g\).  The invariant local
line frames of \cref{night:P3K.15} identify the root line with the
pullback quotient line as well; no fibre character remains
because every point stabilizer acts trivially on the line.
These local maps agree on overlaps by their quotient
construction and give the required global map after
shrinking the source disc.  On the quotient,
\[
  \bar A=\bar H^{n/g},\qquad
  \bar B=\bar H^{m/g},\qquad
  q=u^{m/g}.
\]
Thus the root order and gamma numerator reduce to the
primitive pair \((m/g,n/g)\) by an exact source-and-line
quotient.  The marked meridians and any remaining integral
delta collar factor are still those transported in \cref{night:P3K.15}.

\par\medskip\noindent\textbf{The multiplicative root and its integral component action.}\enspace
On the minimal \(m\)-root of an \(I_N\) neighbourhood,
retain the Tate period
\[
 Q_T(q)=q^N \upsilon(q),\quad \upsilon(0)\ne0,\qquad
 Q_T(z^m)=z^{Nm}\upsilon(z^m).
\]
The components of the \(I_{Nm}\) fibre have the fixed
labels \(\operatorname{ord}_z Z\pmod{Nm}\). The unit
has valuation zero and is retained in every source map.
The canonical root deck changes \(z\) to \(\zeta_m z\)
and preserves these labels. A translation by a Tate point
of valuation \(\alpha\) adds \(\alpha\) to them.

Keep the statement's original \(Q=bG\) and
\(c=[Q]\in\mathbb Z/N\). The source map of the
physical suspension is \(t_{-Q}\). If \(Z_Q(q)\)
is a Tate representative of \(Q\), its full source arrow
on the root is
\[
                 (Z,z)\longmapsto(Z/Z_Q(z^m),z).
\]
Its line arrow retains the given multiplier. Since
\(\operatorname{ord}_z Z_Q(z^m)\equiv mc\pmod{Nm}\),
\(B\) acts by addition of \(-mc\), while
\(A\) acts by addition of some integer \(\alpha\).
The norm identity \(A^m=B^n\) therefore gives
\begin{equation}
       m\alpha\equiv -nmc\pmod{Nm},\qquad
                   \alpha\equiv -nc\pmod N.
\label{iv:eq:char:P3K.19.3}
\end{equation}
Changing a Tate representative by a power of \(Q_T\)
changes its integer valuation by \(Nm\) and composes
its lifted map with the corresponding full source-period
map, including its line multiplier. Thus the displayed
congruences retain those maps and their whole-period
ambiguity, while their signs are fixed by \(B=t_{-Q}\).

In the retained symplectic marking the linear monodromy is
\(R_N=\left(\begin{smallmatrix}1&N\\0&1\end{smallmatrix}\right)\).
Elliptic inversion acts by \(-I\) on its integral first
homology, so composing with inversion gives \(-R_N\).
Their traces are \(2\) and \(-2\). Since
\(\operatorname{tr}(P R_NP^{-1})=\operatorname{tr}(R_N)\)
for every invertible marking matrix \(P\), no marking
conjugacy identifies those two specified monodromies.
Translations act trivially on first homology: on each torus
a path from the origin to the translating point gives the
explicit isotopy of translations. Their component shifts
are nevertheless the exact signed shifts computed above.

\item Every component orbit is a coset of the subgroup generated
by \(\alpha,-mc\) in \(\mathbb Z/(Nm)\). Its number
is \(\gcd(Nm,\alpha,-mc)\). The map on integer
coefficient pairs \((x,y)\mapsto(x,-y)\) identifies this
subgroup with that generated by \(\alpha,mc\), and has
itself as inverse. By \eqref{iv:eq:char:P3K.19.3}, every common divisor of
\(N,c\) divides \(\alpha\), \(Nm\), and \(-mc\).
The proved transitivity thus forces \(\gcd(N,c)=1\).

\item The root line is the pullback of the quotient line of
\cref{night:P3K.15} and consequently has degree zero on every root
component.  Its generic Picard point is the pulled-back
point \(aG\), whose component is \(ma[G]\pmod{Nm}\).
Its extension differs from the section line by an integral
vertical divisor, by the coherent-direct-image argument
of \cref{night:P3K.15}.  The component-degree equations are therefore
\[
                  e_{ma[G]}-e_0+B_{Nm}d=0.
\]
Multiply by the cyclic component labels and sum.  The
sum of labels times \(B_{Nm}d\) is divisible by \(Nm\),
by the exact cyclic difference calculation of \cref{night:P3K.14}.
It follows that \(ma[G]=0\pmod{Nm}\), or equivalently
\(a[G]=0\pmod N\).  This proves \eqref{iv:eq:char:P3K.19.1}.

\item The argument applies to the minimal root source used in
the Tate cap. Blowing up a node introduces a component of different
multiplicity, contradicting transitivity. A rational vertical
minus-one component in a reduced transitive fibre would make every
component a rational
minus-one curve.  The fibre intersection equations would
then give each vertex weighted valency one, so the
connected fibre would consist of two rational curves
with one transverse intersection.  Its arithmetic genus
would be zero, contradicting the elliptic fibre genus
one.  Thus the transitive root is relatively minimal.

\end{enumerate}
\end{proof}

\section{Whole-fibre zeros and rank-one source restrictions}
\label{iv:sec:whole-zero-restrictions}

\begin{theorem}[The whole-zero period determinant]\hypertarget{tag-02U0}{}\label{night:P3K.20}
\StatementRecord{night:P3K.20}{proved}{02U0}{\SeriesRef{night:P3K.12}, \SeriesRef{night:P3K.14}}
For a semistable multiplicative source fibre \(I_N\), a
whole-fibre zero of order \(e\) has period determinant
\(Ne\) and central Mumford fibre Euler number \(2Ne\),
for every periodic unimodular triangulation.  At an
\(I_s^*\) zero, \(s>0\), the smooth quadratic
semistable Mumford root, followed by its monomial
involution quotient and toric quotient resolutions, has
Euler contribution at least \(4se\).  At a smooth or potentially
good zero site use the smooth cyclic
descent with faithful root character of \cref{night:P3K.12}.  Such a zero site
is excluded from sphere members by that exact descent argument.

In this smooth-root toric construction, a sphere
member therefore has exactly one whole-fibre zero: a
simple \(I_1\) zero.  For a rational rank-one source,
writing its generic line point and translation as
\(aG\) and \(bG\), respectively, the height denominator
\(d=1/h(G)\) satisfies \(ab=d\) after choosing the
contracting generator and the sign of \(G\).
\end{theorem}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \par\medskip\noindent\textbf{The line-frame determinant.}\enspace On the infinite
Tate chain let the source period and suspension period have
valuation vectors
\[
                    h=(N,\alpha),\qquad g=(-c,\beta).
\]
Write the fibre-coordinate graph of the line extension
as heights \(h_j\), so \(h_{j+N}=h_j+\alpha\).
An arbitrary vertical line divisor changes these heights
integrally.  The line lift has the same
zero order \(e\) on every component precisely when its
fibre-coordinate transition has defect
\begin{equation}
                      h_j+\beta-h_{j-c}=e.
\label{iv:eq:char:P3K.20.1}
\end{equation}
Put \(r=\gcd(N,c)\), and iterate this identity \(N/r\)
times.  The period relation on the left gives
\begin{equation}
      -\frac c r\alpha=\frac N r(\beta-e),
      \qquad
      \det(h,g)=N\beta+c\alpha=Ne.
\label{iv:eq:char:P3K.20.2}
\end{equation}
This is an identity of the component line frames.
It proves cancellation of the off-diagonal valuation terms
for every integral vertical line divisor.

\item A fundamental polygon of this period lattice has area
\(Ne\).  Every unimodular triangle has area \(1/2\),
so it contains exactly \(2Ne\) triangles, counted with
their periodic boundary identifications.  In the central
Mumford fibre each triangle gives one zero-dimensional
torus orbit.  All other orbit strata are positive-dimensional
complex tori and have Euler number zero.  Additivity of
Euler number over the finite orbit stratification gives
\(2Ne\).  No vertical edge or semifree property of the
chosen delta circle is assumed in this calculation.

\par\medskip\noindent\textbf{The starred multiplicative quotient.}\enspace The quadratic
semistable root of an \(I_s^*\) fibre is \(I_{2s}\),
and the pulled-back whole-fibre zero has order \(2e\).
The determinant just proved is \(4se\).  The smooth
root Mumford fibre therefore has \(8se\) zero-dimensional
torus strata and Euler number \(8se\).

\item The quadratic deck is monomial on the central strata.
Indeed on the source nodal identity torus it is
\(Z\mapsto\varepsilon Z^{-1}\), with a nonzero central unit
\(\varepsilon\).  It commutes with the scalar circle on the line,
so in a line frame it sends \(V\mapsto f(Z)V\).
The source, line and their linearization are algebraic,
and this central torus map is regular and invertible.
Thus \(f\) is a unit of \(\mathbb C[Z,Z^{-1}]\),
so \(f(Z)=\Delta Z^{\ell}\) for \(\Delta\in\mathbb C^*\).  The induced maps on preserved
boundary torus strata are the restrictions of this same
integral monomial map.  Nonpreserved strata are permuted.
An invariant refinement can be used for descent; every
subdivision increases the number of maximal cones and
does not lower the preceding root Euler count.

\item There is also an explicit invariant unimodular height-one
choice, without a restriction to the rank-one generator
marking.  Write the monomial deck on valuations as
\(R(x,y)=(-x,y-jx)\), with \(j=-\ell\in\mathbb Z\).
It sends the source period \(h=(2s,\alpha)\) to
\(-h\); comparison of the second coordinate gives
\[
                         j=\alpha/s.
\]
Thus the integrality of this shear follows from the
deck morphism.  The whole-zero identity is now
\(2\beta+cj=4e\).  For odd \(j\), the integral
shear \(y'=y-(j-1)x/2\) gives
\(R(x,y')=(-x,y'-x)\).  The positive unit-square
triangulation is invariant, since its edge vectors
\(e_1,e_2,e_1+e_2\) go to \(-(e_1+e_2),e_2,-e_1\).
For even \(j\), use \(y'=y-jx/2\).  The reflection
is then \((-x,y')\) and the periods are
\((2s,0),(-c,2e)\).  Give the square with lower-left
corner \((x,y)\) its diagonal according to the parity
\[
                       x+c\left\lfloor y/(2e)\right\rfloor.
\]
Both periods preserve this parity.  Reflection sends the
square to \((-x-1,y)\), changes the parity, and exchanges
the two diagonals.  This is the required invariant
unimodular periodic triangulation.

\item Here is the component pullback and every representative
change in the marked rank-one specialization. By \cref{night:P3F.1} and \cref{night:P3F.2},
the starred cases have \(s=3\) or \(s=1\), and \(G\)
meets an order-four spinor component. On the quadratic root,
use the origin-preserving Tate map with period
\(Q(q)=q^s\kappa(q)\), \(\kappa(0)\ne0\), and
\(q=z^2\). The Weierstrass deck is inversion on
the elliptic fibre and negation on \(z\), hence its Tate
arrow is \((Z,z)\mapsto(Z^{-1},-z)\), modulo powers
of \(Q\). A section descended from the original source
has a meromorphic representative \(\nu(z)\) satisfying
\[
                 \nu(z)\nu(-z)=Q(q)^k.
\]
Taking valuations gives \(\operatorname{ord}_z \nu=sk\),
so its root component is either \(0\) or \(s\) modulo
\(2s\). This is the component map of the source
pullback, with its displayed Tate orientation.

If that component is zero, write \(k=2l\) and use the
explicit representative map \(\nu'=\nu Q^{-l}\), whose inverse
is \(\nu=\nu'Q^l\). Both have the same image under the Tate
quotient, and the new norm exponent and valuation are zero.
Thus \(\nu'(0)=\pm1\). The doubled section has representative
\(\nu'^2\), of value one. Put \(w=\log(\nu'^2)\) near that
value. The deck is \((w,z)\mapsto(-w,-z)\).
Its invariants \(q=z^2,\lambda=zw,\mu=w^2\) satisfy \(\lambda^2=q\mu\).
The resolution chart \(\lambda=qt,\mu=qt^2\) is the chart met
by the zero section. The relation \(w(-z)=-w(z)\) gives
\(w=z\Lambda(q)\), so the doubled section's strict transform
is exactly \(t=\Lambda(q)\). The zero section has \(t=0\)
on the same exceptional curve \(q=0\). That curve is
therefore the identity component. The four fixed
points on the two invariant components of the root cycle
give these \(A_1\) charts; resolving them gives the
\(I_s^*\) fibre. The exceptional curves have square \(-2\).
Each invariant end component has quotient square \(-1\)
before resolution and loses \(1/2\) at each of its two
\(A_1\) points, hence also has square \(-2\); the paired
interior components have square \(-2\). Thus this resolution
is relatively minimal and the identified identity component
is retained. A valuation-zero section consequently has
component order at most two. The specified order-four
component of \(G\) must therefore pull back to \(s\).

Choose the representative \(Z_G\) of valuation \(s\),
recording the removed power of \(Q\). The line point
\(aG\) has representative \(Z_G^a\). Explicitly the
Tate theta product satisfies
\(\theta(QZ)=-Z^{-1}\theta(Z)\), so the Cartier ratio
\(\theta(Z/Z_G^a)/\theta(Z)\) has divisor
\((aG)-(O)\) and multiplier \(Z_G^a\). It identifies
the corresponding line period with \(\alpha=as\).
The chosen translation representative \(Z_G^b\) gives
\(c=bs\), and therefore \(j=a\).

No period shift is discarded. Replacing the line-point
representative by \(Z_G^aQ^k\) is the frame map
\(F_k(Z,V)=(Z,Z^kV)\); conjugation changes
\((\alpha,\beta)\) to \((\alpha+2sk,\beta-kc)\)
and \(j\) to \(j+2k\). Replacing the representative
of \(bG\) by \(Z_G^bQ^l\) changes its lifted
suspension generator to \(H^{-l}B\), where \(H\) is
the full source-period map including its line multiplier.
Thus \(g\) changes to \(g-lh\), and the induced
quotient map is the identity. If the representative of
\(G\) itself changes by \(Q^l\), the corresponding
line-frame exponent is \(al\), and the translation
period shift is \(bl\). Vertical component divisors
change the graph heights periodically and leave the
quasiperiod unchanged. These maps prove the rank-one
specialization with every whole-period shift retained.

\item Put \(\eta=dX/Y\). The Weierstrass pullback
\(q=z^2,u=z^2X,v=z^3Y\) gives the full two-form identity
\[
                    (du/v)\wedge dq=2\eta\wedge dz.
\]
The canonical source deck is
\((X,Y,z)\mapsto(X,-Y,-z)\). In a local frame of the
extending line, write its full arrow as
\((p,V)\mapsto(\iota(p),f(p)V)\). The frame multiplier
\(f\) retains its source dependence, Cartier factor and finite
character. Since \(d\log f\) comes from the two-dimensional
source, \(\eta\wedge d\log f\wedge dz=0\). Thus
\[
 \widetilde\Omega=\eta\wedge d\log V\wedge dz,
 \qquad \iota^*\widetilde\Omega=\widetilde\Omega.
\]
This formula is also invariant under a change of the local line
frame. The wedge order and constant are explicitly
\[
 (du/v)\wedge d\log V\wedge dq=2\widetilde\Omega,
 \qquad
 (du/v)\wedge dq\wedge d\log V=-2\widetilde\Omega.
\]

The Tate differential has the unit coefficient
\[
 \eta=\upsilon(z)d\log Z+\psi(Z,z)dz,\qquad
 \upsilon(z)=\frac1{2\pi i}\int_{\text{marked cycle}}\eta.
\]
It is a holomorphic base unit. Indeed the central minimal
semistable cubic has one double root \(\Theta\) and a distinct
simple root \(\Pi\). On its normalization branch,
\[
 Y=\tau\sqrt{\Theta-\Pi+\tau},\qquad
 \eta=\frac{d\tau}{\tau\sqrt{\Theta-\Pi+\tau}},\qquad \tau=X-\Theta.
\]
Its residue is the nonzero number
\(\pm1/\sqrt{\Theta-\Pi}\), with sign fixed by the marked cycle.
The relative node chart and integration on a small annular
circle extend \(\upsilon(z)\) holomorphically with that residue limit.
Let \(\gamma_z\) be the marked positively oriented
Tate vanishing cycle. The origin-preserving source inversion
is \(Z\mapsto Z^{-1}\), so
\(\iota_*\gamma_z=-\gamma_{-z}\). A translating
change of Tate chart has degree one and does not change
this equality in integral first homology. Since
\(\iota^*\eta=-\eta\), the full period comparison is
\[
 \upsilon(-z)=\frac1{2\pi i}\int_{\gamma_{-z}}\eta
 =-\frac1{2\pi i}\int_{\iota_*\gamma_z}\eta
 =-\frac1{2\pi i}\int_{\gamma_z}\iota^*\eta
 =\upsilon(z).
\]
Consequently the exact torus-form comparison is
\[
 \widetilde\Omega=\upsilon(z)\Omega,\qquad
 \Omega=d\log Z\wedge d\log V\wedge dz,
 \qquad \iota^*\Omega=\frac{\upsilon(z)}{\upsilon(-z)}\Omega=\Omega.
\]
For example
\(v^2=u^3-3q^2u+2q^3+q^{s+3}\) pulls back to
\(Y^2=X^3-3X+2+z^{2s}\). Its discriminant is
\(-432q^{s+6}(4+q^s)\), and the central root cubic is
\((X-1)^2(X+2)\). The marked residue is therefore
\(\upsilon(0)=\pm1/\sqrt3\). Thus the pullback form in the
first displayed wedge order is exactly \(2\upsilon(z)\Omega\).
In a unimodular height-one chart \(z=u_1u_2u_3\), the
monomial exponent determinant gives
\(\Omega=\pm du_1\wedge du_2\wedge du_3\). Thus
\(\widetilde\Omega\) extends as a nowhere-zero holomorphic
form on the complete smooth root, with the displayed unit retained.
Its full deck invariance proves that the derivative determinant
at each fixed point is one.

Finite holomorphic linearization now gives the nontrivial
stabilizer eigenvalues \((-1,-1,+1)\). The quotient is a
transverse \(A_1\) surface singularity along a fixed curve.
For invariants \(\rho=\xi^2,\varpi=\xi\zeta,\omega=\zeta^2\), the resolution chart
\(\varpi=\rho\varphi,\omega=\rho\varphi^2\) has \(\varphi=\zeta/\xi\) and
\(d\xi\wedge d\zeta=\tfrac12d\rho\wedge d\varphi\).
The second chart gives \(-\tfrac12d\omega\wedge d(\xi/\zeta)\);
the two expressions agree on their overlap and are nonvanishing.
Together with the fixed-curve coordinate and the unit in
\(\widetilde\Omega\), they give the stated crepant quotient
resolution.

\item A divisor in this resolved model cannot be contracted to
a smooth model carrying the same nonvanishing form: the
Jacobian of a birational morphism vanishes along every
divisor mapped into codimension at least two, contradicting
the equality of those forms on their common open set.
Changes of the height-one Mumford triangulation are already
covered by the period-area count for each such fan.  A base-root contraction has a ramification zero in its pullback
canonical form; hence it does not preserve this nowhere-zero form.

\item On an invariant torus stratum write the monomial action as
\(J\mapsto KJ^A\), where \(A\) is its integral exponent matrix
and \(K\) its torus multiplier. Its fixed point equation is
\(J^{A-I}=K^{-1}\).  Its solution is empty or a coset
of the kernel of an integral torus homomorphism.  That
kernel is a finite union of complex tori.  Its Euler
number is nonnegative: positive-dimensional components
give zero and points give one.  Euler additivity therefore
gives \(\chi(X'^{\iota})\ge0\) on the root central fibre.
The finite-action orbit count, applied stratumwise, is
\begin{equation}
 \chi(X'/\langle\iota\rangle)
       =\frac{\chi(X')+\chi(X'^{\iota})}{2}
       \ge4se.
\label{iv:eq:char:P3K.20.3}
\end{equation}

\item The quotient-resolution correction has
a definite sign in the stated toric construction.  Along
each fixed torus stratum the normal cyclic quotient has
constant diagonal characters.  Resolve it by a toric
subdivision.  A compact exceptional fibre has finitely
many torus orbits; its positive-dimensional orbits have
Euler number zero and it has at least one zero-dimensional
orbit.  Its Euler number is consequently at least one.
Euler additivity over the base fixed torus strata shows
that replacing a point-normal fibre by this exceptional
fibre adds a nonnegative quantity.  This proves the same
lower bound after the toric quotient resolutions.
Flips between unimodular height-one triangulations keep
the triangle count unchanged.

\par\medskip\noindent\textbf{The invariant-twist map at a semistable zero.}\enspace
The logarithmic modification of
\cite[Construction~3.5 and Lemma~3.6, pp.~10--11]{Engel2026} combines an extending root
automorphism with an invariant lattice translation. Its punctured
comparison is \(\sigma=(\log z)/(2\pi i)\,v\). On a semistable
Mumford torus, the corresponding invariant-translation quotient has
the following coordinates.  Full-rank unipotent monodromy has
invariant lattice equal to the primitive vanishing-torus
lattice.  Thus its twist has no gamma component.
On \(q=z^m\) write its deck as
\[
 (Z,V,z)\longmapsto
       (\zeta_m^P Z,\zeta_m^T V,\zeta_m z).
\]
The invariant coordinates are
\[
               Z'=Z/z^P,\qquad V'=V/z^T,\qquad q=z^m.
\]
They preserve every original period \(L(q)q^\Gamma\).
On cocharacters the quotient lattice and its exact
isomorphism are
\[
 \mathbb Z^3+\mathbb Z(P,T,1)/m
      \longrightarrow\mathbb Z^3,
 \qquad (x,y,C)\longmapsto(x-PC,y-TC,mC).
\]
The two horizontal basis vectors and \((P,T,1)/m\)
map to the three standard basis vectors.  Conjugating
the root period shear with translation \(m\Gamma\)
by this map gives the original shear \(\Gamma\).
Hence a smooth Kulikov target is again a Mumford fan
for the original period lattice and has the same Euler
count.  This gives the quotient directly, including
cases where resolving its root first would add curves.

\par\medskip\noindent\textbf{The global zero count and height equation.}\enspace Away from
zero fibres, the line-complement construction has no fixed
point for the scalar circle, including its finite affine
quotients.  Its compact fibre Euler number is zero.
This also follows directly from the corresponding real
mapping-torus description.  On the smooth part of the
base the fibre is a complex torus and also has Euler
number zero.  Stratifying the base by its finitely many
special values therefore expresses the total Euler number
as the sum of the zero-site contributions above.

\item In the smooth cyclic descent with faithful root character,
a smooth or potentially good zero site has the elliptic fixed
component constructed and excluded by \cref{night:P3K.12}.  Every semistable
multiplicative zero contributes the positive even integer
\(2Ne\).  Every starred multiplicative zero in the
stated quotient-resolution construction contributes at
least four.  Since a six-sphere has Euler number two,
there is exactly one contribution, with \(N=e=1\).

\item The whole-fibre Hom relation and the telescoping
height calculation of \cref{night:P3K.14} give
\(\deg E=ab\,h(G)\).  Hence \(ab=d\).
For the pole version of the construction replace the
suspension generator \(B\) by \(B^{-1}\).
Their cyclic groups are identical, and the corresponding
period lattices are identical with the gamma generator
reversed.  Thus their toric quotient is identified by the
identity on its common charts; the inverse lift has zeros
in place of poles.  Finally replacing the name of the
generator \(G\) by \(-G\) makes the two coefficients
positive without changing the represented line point or
translation.  This gives the stated positive factorization.

\end{enumerate}
\end{proof}

\begin{proposition}[Rank-one source restrictions and the quadratic starred cap]\hypertarget{tag-02U1}{}\label{night:P3K.21}
\StatementRecord{night:P3K.21}{proved}{02U1}{\SeriesRef{night:P3F.1}, \SeriesRef{night:P3F.2}, \SeriesRef{night:P3K.14}, \SeriesRef{night:P3K.19}, \SeriesRef{night:P3K.20}}
In the sphere-orbit and root-line-cap scope of
\cref{night:P3K.15,night:P3K.16,night:P3K.19}, a
nonzero-linearization \(I_s^*\) source fibre can occur only
with \(s=1\), a primitive quadratic cap, and
\begin{equation}
                         a\equiv0\pmod2,
                         \qquad b\equiv2\pmod4.
\label{iv:eq:char:P3K.21.1}
\end{equation}
The two \(I_3^*\) rank-one source configurations are excluded.
Combined with \cref{night:P3K.19} and \cref{night:P3K.20} and the source table, the
remaining generic source coefficients are the 26 pairs in
the 16 profiles displayed below. These are necessary restrictions
on the generic source data. Sphere cap tuples also satisfy the
integral gluing conditions of \cref{night:P3K.16}.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \par\medskip\noindent\textbf{The marked quadratic root.}\enspace The quadratic root of
\(I_s^*\) is the Tate \(I_{2s}\) fibre.  Its deck
acts on component labels by \(j\mapsto-j\), since
it is elliptic inversion and fixes the zero component.
The two invariant components are \(j=0,s\).  On each,
inversion has two fixed smooth points.  Near such a point
the two local coordinates have signs \((-1,-1)\), so
the quotient has equation \(\eta^2=\xi q\).  Resolving it
adds a multiplicity-one outer component.  The quotient
of the cycle is a path of \(s+1\) multiplicity-two
components, with two such outer leaves at each end.
This is the affine \(D_{s+4}\) graph.

\item The end \(j=0\) contains the zero section.  Remove
its corresponding outer leaf to obtain the finite
\(D_{s+4}\) intersection matrix.  Its inverse has
diagonal entry one at the other leaf of that end, and
\((s+4)/4\) at the two far-end leaves.  These entries
follow directly from the graph matrix; they are also the
local-height entries used in \cref{night:P3F.2}.  The primitive
rank-one generator meets a spinor leaf, so its quadratic
root component is exactly \(s\), not zero.
The further degree-\(m/2\) root multiplies component
labels by \(m/2\).  Thus on an even \(m\)-root
the source fibre is \(I_{sm}\), the generator has
component \(sm/2\), and the canonical deck still
acts by reflection \(j\mapsto-j\).

\item An odd root leaves a starred fibre with unequal
multiplicities, excluded by the reduced-root conclusion
of \cref{night:P3K.19}.  For an even root write the source component
action of the affine cap map as
\(A(j)=-j+\alpha\).  The suspension map acts as
\(B(j)=j+bsm/2\).  Its root fibre is singular, so
\cref{night:P3K.19} makes the pair \((m,n)\) primitive.  In
particular \(n\) is odd.  Since \(A^m\) is the
identity on components, the norm relation
\(A^m=B^n\) forces \(b\) even.  Then \(B\)
has trivial component action.  A reflection has orbits
of size at most two; transitivity forces \(sm\le2\).
Hence \(s=1,m=2\), and \(\alpha\) is odd.
The multidegree-zero root line has generic component
\(asm/2\); its component-Laplacian equation forces
\(a\) even, as in \cref{night:P3K.19}.

\item There is one further unit constraint, which the component
labels alone would miss.  Write the quadratic Tate period
as \(Q_T=z^2u(z^2)\) and the generator as
\(Z_G=zv(z)\).  Its descent under inversion says
\(Z_G(-z)=Q_T/Z_G(z)\).  Thus
\(v(z)v(-z)=-u(z^2)\), and the identity-component
limit of \(2G\) is exactly \(-1\).  For the
affine reflection write
\(A(Z,z)=(R(z)/Z,-z)\), where
\(R=z^\alpha w(z)\).  Its square multiplies
\(Z\) by \(R(-z)/R(z)\), whose central value is
\((-1)^\alpha=-1\).  The central value of the
right-hand side \(B^n\) is
\((-1)^{bn/2}\).  Since \(n\) is odd, equality
forces \(b\equiv2\pmod4\).  This proves \eqref{iv:eq:char:P3K.21.1}
with both the component and unit parts of the norm retained.

\par\medskip\noindent\textbf{The finite generic factor list.}\enspace A simple whole
zero requires an \(I_1\) source value and \(ab=d\)
by \cref{night:P3K.20}.  The three profiles with no \(I_1\) are
therefore removed.  \cref{night:P3K.19} imposes \(N\mid a\)
and \(\gcd(N,b)=1\) at every multiplicative fibre.
The preceding argument removes both \(I_3^*\) profiles
and imposes \eqref{iv:eq:char:P3K.21.1} at \(I_1^*\).  Enumerating the
positive divisors of each of the eight height denominators
now gives exactly the following list.

\begin{center}\small\begin{tabular}{c l l}\hline
OS row & Source fibre profile & Remaining \((a,b)\) \\
\hline
43 & \(III^*+3I_1\) & \((1,2),(2,1)\) \\
43 & \(III^*+II+I_1\) & \((1,2),(2,1)\) \\
45 & \(I_8+4I_1\) & \((8,1)\) \\
45 & \(I_8+II+2I_1\) & \((8,1)\) \\
47 & \(I_7+I_2+3I_1\) & \((14,1)\) \\
47 & \(I_7+I_2+II+I_1\) & \((14,1)\) \\
47 & \(I_7+III+2I_1\) & \((7,2),(14,1)\) \\
49 & \(IV^*+I_2+2I_1\) & \((2,3),(6,1)\) \\
49 & \(IV^*+III+I_1\) & \((1,6),(2,3),(3,2),(6,1)\) \\
50 & \(I_1^*+I_3+2I_1\) & \((6,2)\) \\
50 & \(I_1^*+IV+I_1\) & \((2,6),(6,2)\) \\
55 & \(I_5+I_4+3I_1\) & \((20,1)\) \\
55 & \(I_5+I_4+II+I_1\) & \((20,1)\) \\
56 & \(I_5+I_3+I_2+2I_1\) & \((30,1)\) \\
56 & \(I_5+I_3+III+I_1\) & \((15,2),(30,1)\) \\
56 & \(I_5+IV+I_2+I_1\) & \((10,3),(30,1)\) \\
\hline\end{tabular}\end{center}

\par\medskip\noindent\textbf{The vertical correction in row 50.}\enspace
The list allows arbitrary vertical line divisors, as the
construction does.  For its two row-50 factors,
the necessary correction is explicit.  Label the affine
\(D_5\) fibre by central vertices \(C_0,C_1\),
identity outer leaf \(L_0\), its order-two mate \(L_1\),
and spinor leaves \(R_0,R_1\).  The two left leaves
meet \(C_0\), the two right leaves meet \(C_1\),
and \(C_0,C_1\) meet.  Translation by \(2G\) or
\(6G\) swaps \(L_0,L_1\) and \(R_0,R_1\),
while fixing the two central components.

\item For \(a=2\) or \(6\), the section \(aG\) meets
\(L_1\), so the bare section-line degree vector is
\(e_{L_1}-e_{L_0}\).  If \(B_D\) is the affine intersection matrix, then
\begin{equation}
 e_{L_1}-e_{L_0}-B_D e_{L_0}
                  =e_{L_0}+e_{L_1}-e_{C_0}.
\label{iv:eq:char:P3K.21.2}
\end{equation}
The right-hand side is invariant under the stated
translation.  Thus the line
\(\mathcal O(aG-O-L_0)\), with \(L_0\) here a
vertical fibre component, has the required invariant
component degrees.  At the other reducible fibre the
displayed factor pairs likewise have invariant component
degrees: at \(I_3\) the line point is in the identity
component; at \(IV\), either the line point is in the
identity component or the translation preserves all
components.  The Hom ratio is generically trivial and
has degree zero on every fibre component.  Its vertical
divisor is therefore a sum of whole fibres, and \cref{night:P3K.14}
gives its base degree one.  Choosing its section places
the simple zero at the selected \(I_1\).

\end{enumerate}
\end{proof}

\section{One additive cap}
\label{iv:sec:one-additive-cap}

\begin{theorem}[Return values for one additive cap]\hypertarget{tag-02U6}{}\label{night:P3K.26}
\StatementRecord{night:P3K.26}{proved}{02U6}{\SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.5}, \hyperref[iv:k6:part:regular-binding-compression]{retained K6 compression}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.7}}

For the one-cap sphere families of \cref{night:P3F.37,night:P3F.41,night:P3F.42,night:P3F.43}, use the reference cusp model, specified small resolution and outer
framing of \cref{night:P3F.9}, with its fixed fan, source-page map and
line marking. With the parameter $\lambda=r^m$, the positive single $r$-loop has the same signed return integer for the two norms $n=1$ and $n=-1$. With source height $h(G)=1/d$, line point $aG$, original capped Euler number $e$ and resolved root Euler number $e'$, it is
\[
A^{\rm phys}=\frac{ma^2}{2d}-\frac{m(12-e)+e'}{12}.
\]
The exact values are listed below. By the dual-line and inverse-closing map in \cref{night:P3K.68}, the physical Hopf-gluing class is $A^{\rm phys}\bmod28$ with $\mu=A^{\rm phys}/28\bmod\mathbb Z$. Every nonzero residue gives the nonproduct mapping torus described in \cref{night:P3F.24}.
\end{theorem}
\begin{proof}\leavevmode\par

\begin{enumerate}[label=\arabic*.,ref=\arabic*,leftmargin=*]
\item \par

\medskip\noindent\textbf{Physical characters and the complete parameter square}\label{iv:proof:K26:part-1}

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  Move the capped source value to infinity and denote the selected
scalar-zero nodal value by \(t_c\). Near that cusp write
\(q=t-t_c\), \(s=\log q/(2\pi i)\), and
\(v=\log r/(2\pi i)\). In physical characters the source
Abel coordinate is \(\zeta_1\) and the scalar line coordinate
is \(y=e^{2\pi i\zeta_2}\). Let \(g\) be the marked Abel
logarithm of \(Q=bG\). The suspension map is
\begin{equation}
 B_\lambda(\zeta_1,y)=(\zeta_1-g,e^{2\pi iJ}q r^my),\qquad
 \gamma_{\rm out}=(g,-J-s-mv),\qquad \delta=(0,1).
\label{iv:eq:char:AR.1}
\end{equation}
Thus \(B_\lambda\) is translation by \(-\gamma_{\rm out}\),
and \(\gamma_{\rm out}=B_\lambda^{-1}\) is exactly the
outward loop used in the cap meridian. Delta is positive physical
line rotation. The functions \(g,J\) have bounded holomorphic
characters in the specified nodal chart; their constants and
any fixed line character are retained.

\item  The annular arrow is \(F_c:\text{ordinary}\to\text{cap}\),
where \(c=\log\lambda/(2\pi i)\). Its scalar variation is
\(n(c-c_0)s_\infty\delta/m\), as follows directly from
the positive \(A_r\) root cut. At \(c\mapsto c+m\) the
cap is identical. The inverse closing \(c+m\to c\) is
\(F_c^{-1}F_{c+m}\), whose global multiplier is
\((t-t_c)^{-n}\). Its positive deck is consequently
\begin{equation}
              (v,\zeta)\longmapsto(v+1,\zeta+n s\delta).
\label{iv:eq:char:AR.2}
\end{equation}
This is fixed by the ordinary-to-cap arrow, including its
base unit; it is not deduced from a later orientation convention.

\item  On the auxiliary cusp cover \(q=w^{2m}\), use the two
extending origins
\begin{equation}
\begin{split}
 o_n(s,v)&=n\bigl(-gs/m,\ Js/m+s^2/(2m)+sv\bigr),\\
 \sigma_n(s,v)&=n\bigl(gv,\ -Jv-m(v^2-v)/2\bigr).
\end{split}
\label{iv:eq:char:AR.3}
\end{equation}
They satisfy the exact identities
\begin{equation}
\begin{split}
 o_n(s,v+1)-o_n(s,v)&=n s\delta,\\
 \sigma_n(s,v+1)-\sigma_n(s,v)&=n s\delta+n\gamma_{\rm out},\\
 o_n(s+2m,v)-o_n(s,v)&=-2n\gamma_{\rm out}+2mn\delta,\\
 \sigma_n(s+2m,v)-\sigma_n(s,v)&=0.
\end{split}
\label{iv:eq:char:AR.4}
\end{equation}
The characters of \(\sigma_n\) are bounded units for either
sign, so they extend in the Mumford charts. The ordinary
origin removes \eqref{iv:eq:char:AR.2}. On their common punctured collar their
difference is the explicit translation
\[
 F_n=\sigma_n-o_n
 =n\left(g(s/m+v),-J(s/m+v)-\frac{(s+mv)^2}{2m}+\frac{mv}{2}\right).
\]
Its angular change is
\begin{equation}
 F_n(s,v+\theta)-F_n(s,v)
   =n\theta\gamma_{\rm out}
                   -\frac{nm}{2}\theta(\theta-1)\delta.
\label{iv:eq:char:AR.5}
\end{equation}
The quadratic line gauge vanishes at both endpoints. The whole
displayed difference changes under \(s\mapsto s+2m\) by
\(-2mn\theta\delta\).  This is the retained transition of the
varying family boundary gauge.  At the endpoint \(\theta=1\)
it is the integral winding \(-2mn\delta\); the displayed
intermediate gauge is retained for \(0<\theta<1\).
On the orbit the positive \(r\)-loop is therefore
\(n\gamma_{\rm out}\). The auxiliary root is in the cusp
base and does not replace this loop by a parameter cover.

\item  Changing the root of the norm unit by \(\zeta_m^{\kappa}\) adds a
fixed delta character to the cap. Its graph line is still
the norm sphere of \(N\); that character is retained in the
sheet identifications. It is independent of \(v\), so it cancels
in \eqref{iv:eq:char:AR.2}--\eqref{iv:eq:char:AR.5}. The affine and line conjugations of \cref{night:P3F.44} are
also independent of \(r\), preserve \(B_0\), and transport
the annular map. Thus the same identities apply after those
exact local comparisons, without dropping their boundary gauges.

\end{enumerate}

\item \par

\medskip\noindent\textbf{The signed Seifert map and the complex page}\label{iv:proof:K26:part-2}

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  Use the root coordinate \(q_\infty=z^m\) and the
cap norm coordinate
\[
 u=m\gamma_{\rm out}-n\frac{\arg q_\infty}{2\pi}.
\]
Its quotient relation is
\((z,u)\sim(\zeta_mz,u-n)\), with \(u\) of period \(m\).
For both signs let \(R>0\) solve
\(R^2+|z|^2R^{2/m}=1\). The map is
\begin{equation}
 (z,u)\longmapsto(z_1,z_2)=
 \left(zR^{1/m}e^{2\pi i n u/m},R e^{2\pi i n u}\right).
\label{iv:eq:char:AR.6}
\end{equation}
It is invariant under the quotient relation because \(n^2=1\).
The positive derivative of the radial equation and the inverse
\(R=|z_2|\), followed by a lift of its argument and
\(z=z_1R^{-1/m}e^{-2\pi inu/m}\), prove that it is a smooth
marked solid-torus diffeomorphism. Changing the lift is exactly
a power of the original root action. Its base projection is
\[
 t=z_2/z_1^m=q_\infty^{-1}.
\]
On the ordinary base disc the same map is
\(z_1=\rho e^{2\pi in\gamma_{\rm out}}\),
\(z_2=t z_1^m\), with the unique positive \(\rho\) satisfying
\(\rho^2+|t|^2\rho^{2m}=1\). The two displayed maps agree
on the overlap by the exact equation for \(u\). They identify
the three-dimensional orbit-base gluing with \(S^3\).

\item  The positive weighted Hopf coordinate is
\begin{equation}
                         \beta=n\gamma_{\rm out}.
\label{iv:eq:char:AR.7}
\end{equation}
Choose a regular binding value \(\tau\). The affine complex
page \(\eta-\tau\xi^m=1\) embeds in this sphere by
\((\xi,\eta)\mapsto(\rho\xi,\rho^m\eta)\), where \(\rho>0\)
puts it on the sphere. Its projection is
\begin{equation}
                         t=\tau+\xi^{-m}.
\label{iv:eq:char:AR.8}
\end{equation}
The compactified page base is \(\mathbb P^1_\xi\). It is
ramified to order \(m\) at the additive cap and at the
regular binding, and it is unramified at the selected nodal
cusp and at every other source singular fibre. In particular
the selected cusp contributes \(m\) separate \(I_1\) fibres.

\item  The root-chart page equation is
\begin{equation}
 n u+\frac{\arg(1-\tau z^m)}{2\pi}=\frac\phi{2\pi}
                                  \pmod{\mathbb Z}.
\label{iv:eq:char:AR.9}
\end{equation}
Its \(m\) sheets are cyclically permuted by the \(A_r\), which decreases the sheet index by one for either
norm sign. Choosing sheet zero gives the exact source-root
slice. For phase zero the page coordinates satisfy
\begin{equation}
 \xi^m=\frac{z^m}{1-\tau z^m},\qquad
 \eta=\frac1{1-\tau z^m}.
\label{iv:eq:char:AR.10}
\end{equation}
These are holomorphic, independent of \(n\). Thus the page
inherits the complex source orientation for both signs.

\end{enumerate}

\item \par

\medskip\noindent\textbf{The root line, finite-base torsor, and square}\label{iv:proof:K26:part-3}

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  On the cap, the sheet-zero map is
\(p\mapsto[p,u_0(z(p))]\) on the complete resolved root
surface, including its exceptional components and tangencies.
Every root sheet has a unique representative in this one. Indeed
a relation taking the same norm level to itself has
\(nk+mh=0\), hence \(k=mj,h=-nj\); the identity
\(A_r^{mj}B_\lambda^{-nj}=1\) then proves uniqueness.
No residual finite stabilizer quotient remains. On the circle line,
normalize a nonzero vector in \(N_p\) to have the indicated
norm coordinate. This is an explicit equivariant map from the
norm sphere of \(N\) to the delta bundle on the page.
It uses the resolved line identities of \cref{night:P3F.41}, \cref{night:P3F.42} and \cref{night:P3F.43}, including the
good-starred toric corrections, the good III/IV exceptional
differences, and the cancelling II correction. It therefore
identifies the line, not only its generic Picard point.

\item On the ordinary finite-base charts the page is the unramified
source pullback, with the full source line at the selected nodes
supplied by \cref{night:P3F.9}. Here is the compression for its
actual degree $m$, in the positive circle coordinate
$\beta=n\gamma_{\rm out}$ of \eqref{iv:eq:char:AR.7}; its inverse is
$\gamma_{\rm out}=n\beta$.
\phantomsection\label{iv:k26:part:degree-compression}
Choose the regular binding $t=\tau=t_c+\epsilon$ in the cusp disc
$q=t-t_c$. By \eqref{iv:eq:char:AR.6}, the binding function on the
ordinary orbit base is exactly
\[
 z_2-\tau z_1^m=\rho(t)^m(q-\epsilon)e^{2\pi im\beta},
 \qquad \rho(t)>0.
\]
Thus a phase-$\varphi$ page has
$\arg(q-\epsilon)+2\pi m\beta=\varphi$.
The relative product of \cref{night:P3F.9} confines the fixed sphere
and its two node branches to a real interval $J$ of length
less than $1/(2m)$. Its handle is
\[
 (z,\alpha)\longmapsto
 (z\cos\alpha,\bar z\sin\alpha,g(z,\alpha)),
 \quad 0\leq\alpha\leq\pi/2,
 \quad q=|z|^2\cos\alpha\sin\alpha.
\]
The function $g$ interpolates between the two normalization heights
inside $J$, strictly monotonically on $z=0$. Off that core the
moduli of the first two coordinates recover $\alpha$, then $z$;
on the core $g$ recovers $\alpha$. These inverses and the nonzero
normalization derivatives give the embedded compression
$\partial W=F-E_\epsilon$, with incoming graph
$\beta=g_\epsilon(p)$. Its exterior is transported along the real
$q$ interval, with the same height interval and marked source cycles.

Let $j_0$ be the midpoint of $J$ and put
$\varphi=2\pi m j_0+\pi/2$. Then
$b(\beta)=\varphi-2\pi m\beta$ lies strictly in $(0,\pi)$ on $J$.
The entire projected compression has $q<\epsilon$ real,
so the page misses it away from the binding; this checks every
one of the $m$ sheets. Near the binding its positive radial
coordinate is $q-\epsilon=s e^{ib(\beta)}$. The pushoff
\[
 q-\epsilon=e^{ib(\beta)}(s-i\nu),\qquad \nu>0,
\]
has argument between $b-\pi/2$ and $b$, and therefore misses the
negative real axis. Extend it over the compact page within the
strict phase separation. The resulting $V^+$ misses both the page
and the whole projected compression.

Use the graph phase
$f(p,\beta)=r_0e^{2\pi i(\beta-g_\epsilon(p))}$ on the binding.
Multiply it on its collar by a cutoff flat at zero and set it to
zero on the interior. Its graph is embedded. Attach
\[
 ((y,r),\theta)\longmapsto(R_\theta y,re^{2\pi i\theta})
 \quad\text{on }W\times S^1;
 \qquad (y',r,\theta)\longmapsto(R_{-\theta}y',r,\theta)
\]
as its inverse on the outer annulus. The common seam is exactly
$\theta=\beta-g_\epsilon(p)$; the two pieces have disjoint radial
interiors. In the framed seam quadrant use the rounding
$(A(s),B(s))$, where $A' =h$, $B'=-(1-h)$, and $h$
smoothly increases from zero to one. Choose the integration constants
to agree with the two coordinate half-axes outside a compact interval.
The derivative never vanishes and $(A-B)'=1$ recovers $s$;
a small rescaling stays disjoint from $V^+$. Write
$TY|_V=TV\oplus\mathbb R\mathbf n$ and extend $f$ constantly
along $\mathbf n$, so $df(\mathbf n)=0$. The graph normal space is
the quotient by $\{(v,df(v)):v\in TV\}$. Its map and inverse are
$[(v_T+a\mathbf n,z)]\mapsto(a,z-df(v_T))$ and
$(a,z)\mapsto[(a\mathbf n,z)]$: subtracting the graph tangent
$(v_T,df(v_T))$ verifies both composites. Pushing toward $V^+$, then moving the
parameter coordinate to zero and radially to $\theta=0$, stays in
the trace complement. The sphere orbit has
$H^2(Y\times D^2)=H^3(Y\times D^2)=0$, so the Thom sequence
gives the unique meridian-one class of this connected trace.
The homotopy identifies its graph restriction with the full physical
dual on the page, through $ze\mapsto z^{-1}e^*$ and inverse
$ze^*\mapsto z^{-1}e$, including every scalar frame unit.

The line-carrying regular bands retain the original translations
and units. On each marked cut write their actual arrow as
$F_t(z,V)=(z-Q(t),e^{L(t)}V)$ in the constant-factor source-line
presentation, with $\Re L<0$. The full maps
\[
 \Phi_a(z,V)=
 (z-\vartheta(a)Q(t),e^{a\Re L+i\vartheta(a)\Im L}V),
 \quad \vartheta(a+1)=\vartheta(a)+1,
 \quad \Phi_{a+1}=F_t\Phi_a
\]
have inverse given by addition of $\vartheta(a)Q(t)$ and
multiplication by the reciprocal exponential. The log norm recovers
$a$ on each chosen shell. Choose $m$ ordered shells
$R_1<\cdots<R_m$ with $c_*R_m<R_1$, where $c_*<1$ bounds the full
contraction. Put $c(t)=e^{\Re L(t)}$. Index both page and target
levels in increasing suspension coordinate $a$; since $\log c<0$,
the shell radii are read in reverse order. The shell-level span
is $\log(R_m/R_1)/(-\log c)<1$. The root maps
\eqref{iv:eq:char:AR.9}--\eqref{iv:eq:char:AR.10} retain the same
$\beta$, with a cyclic sheet shift, and the binding map reads that
same angle. As $a=-n\beta$ up to the fixed base constant, both
lists reverse together when required. Their based lifts therefore
have degree one and preserve cyclic order. On each cut band extend
the target levels from these collars to the chosen shell levels
inside $b_0<\cdots<b_{m-1}<b_0+1$.
For consecutive lifted source levels $a_j,a_{j+1}$ and target
levels $b_j,b_{j+1}$, shrink the prescribed increasing germs until
their derivative integrals total less than $b_{j+1}-b_j$.
Continue them by a small positive derivative, then add an interior
nonnegative bump of integral equal to the remaining positive gap.
Integration gives $H_t(a_j)=b_j$, $H_t'>0$ and
$H_t(a+1)=H_t(a)+1$. The strict gaps allow smooth choices on the
compact cut band; relative to its root and binding collars,
interpolate positive derivatives having these same interval integrals.
This keeps the prescribed maps and gives the strictly increasing
inverse $H_t^{-1}$. The line map is
$V\mapsto c(t)^{H_t(a)-a}V$ and its inverse uses $H_t^{-1}$.
These maps fix the base, commute with the physical circle and the
full suspension, and carry the source and line coordinates on all
band overlaps. For the full band map $A_\theta$ and the original inverse closing
$E:X_1\to X_0$, the transported closing and its inverse are
$A_0^{-1}EA_1$ and $A_1^{-1}E^{-1}A_0$. These equalities retain
the entire line multiplier and the intermediate quadratic gauge
of \eqref{iv:eq:char:AR.5}. This is the complete band comparison
of \SeriesRef{night:P3F.31} at the actual degree $m$.
The finite-base page is consequently the source translation torsor
with its specified line and marked binding collar.

\item  Here is its comparison with the sectioned compact page, relative
to that collar. The integral monodromy coinvariants of the source
lattice \(\Lambda\) are zero, for the following exact reason.
Any nonzero finitely generated coinvariant group has a quotient
\(\mathbb Z/p\) for some prime \(p\). The unimodular
symplectic pairing would give a nonzero common invariant vector
in \(\Lambda/p\). It is a nonzero monodromy-invariant
\(p\)-torsion point of the smooth elliptic family. The finite
algebraic division cover then has a degree-one component: its
single-valued branch is an algebraic section over the regular
base. Properness extends it over the missing points of the
minimal regular source. This contradicts its proved
Mordell--Weil group \(\mathbb Z\).

\item  The capped meridian is the inverse product of the retained
singular-fibre meridians, so those retained meridians generate
the same elliptic monodromy group. Each of them lifts as a
closed based loop in one cut sector of \eqref{iv:eq:char:AR.8}, since that
cover is unramified there with trivial sheet permutation.
Their lattice transports are the original ones.
The page monodromy coinvariants therefore vanish integrally
as well. This argument retains the images of
\(T-I\), including their multiplicities; it does not replace
them by primitive vanishing cycles. For the constructible
lattice of periods,
\begin{equation}
 H^2(C,\partial C;j_*\Lambda)=0.
\label{iv:eq:char:AR.11}
\end{equation}
Indeed compact-support duality on the punctured oriented base
identifies the corresponding \(j_!\)-group with the coinvariant
lattice. The quotient \(j_*\Lambda/j_!\Lambda\) is a finite
skyscraper and has no first cohomology. This proves \eqref{iv:eq:char:AR.11}
with the boundary marking. The component quotient of the
extending translation sheaf is also a skyscraper and has no
relative first cohomology. After removing it, lift the remaining
translation cocycle to the smooth Lie sheaf. Its period
two-cocycle vanishes by \eqref{iv:eq:char:AR.11}, and a partition of unity that
vanishes on the prescribed collar kills the remaining Lie
cocycle. Exponentiation gives the smooth translation
isomorphism with the sectioned page, fixed on that collar.

\item  The line comparison under these smooth base translations is
made through the rigidified fibrewise Picard map.
On a local holomorphic translation chart form
\(\operatorname{Hom}(N,T^*N)\). Its restriction is trivial on
every fibre. At a smooth fibre this is the constant-factor
degree-zero uniformization. At a reduced additive fibre the
component degrees are zero; the proper direct-image generator
has vertical divisor in the whole-fibre kernel, so division by
that base monomial gives a nowhere-zero section. At a node it
is the normalization gluing unit, preserved by translation.
Thus the fibre \(h^0\) is one everywhere, and proper base
change plus evaluation gives a holomorphic line isomorphism
after pulling out a base line. Rigidify it along the zero
section, then pull back by the smooth translation
section. This is the desired smooth line isomorphism.

\item  On the compactification its remaining base ambiguity is an
integral fibre class \(k\upsilon\), where \(\upsilon\) is the fibre class. The line is therefore
compared, for its square, with
\[
                         M_{\rm page}=P_{aG'}-O.
\]
Here \(M_{\rm page}\upsilon=\upsilon^2=0\), so adding \(k\upsilon\) changes
neither its square nor the characteristic pairings. On the
regular binding collar the line extends over the \(T^2\)-bundle over a disc and has fibre degree zero; its
boundary first Chern class is zero. The relative boundary-gauge
ambiguity consequently has zero pairing with the line and
with itself, by the exact relative product calculation in \cref{night:P3K.5}.
This retains even an odd boundary gauge.

\end{enumerate}

\item \par

\medskip\noindent\textbf{The Thom sign for each physical return}\label{iv:proof:K26:part-4}

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  By \eqref{iv:eq:char:AR.5} and \eqref{iv:eq:char:AR.7}, the positive physical parameter coordinate
\(\theta\) is the positive weighted coordinate \(\beta\)
for both signs of \(n\). The complex boundary of the affine
page has positive \(\arg\xi\), hence
\[
                         \partial V=+E\times S^1_\theta.
\]
Orient the compression by \(\partial W=F-E\).
Attaching its rotated product gives the trace with
\(\partial X=+F\times S^1_\theta\). In the fixed-sphere Hopf chart the ambient orientation is
\[
 {\rm or}(F)\,{\rm or}(\nu_{\rm Hopf})\,dr\,d\theta,
\]
whereas the trace tangent is \({\rm or}(F)\,dr\,d\theta\).
Moving the three normal directions past the two last directions
has positive sign. Thus the induced normal three-plane is the
positive Hopf model and its positive-meridian line \(U\) satisfies
\(\pi_*x=+1\) for each norm sign. The possible reversal of
the ambient source-product orientation in the signed \(S^3\)
identification is already included in this normal comparison;
it supplies no additional sign.

\item  The two outer-bordism/Jin reversals are exactly those in \cref{night:P3K.7}.
The exact physical-line comparison of \cref{night:P3K.68} identifies the circle line with \(U^*\), and the clutch, including its inverse
closing arrow, with \(\lambda_M=-\lambda_U\). Thus the page computation
on \(U\) changes sign when assigned to the physical return. The square
of the page line and all source/cap maps above are unchanged.
Consequently the positive-return invariant is
\begin{equation}
 A^{\rm phys}=\frac{p_1(TS_{\rm page})-12M_{\rm page}^2}{24}.
\label{iv:eq:char:AR.12}
\end{equation}

\end{enumerate}

\item \par

\medskip\noindent\textbf{Exact arithmetic and the oriented classes}\label{iv:proof:K26:part-5}

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  Let \(e\) be the original capped Kodaira Euler number and
\(e'\) the resolved root Euler number. The compact Jacobian
page in \eqref{iv:eq:char:AR.8} has
\begin{equation}
 \chi=\frac{m(12-e)+e'}{12},\quad
 \sigma=-8\chi,\quad p_1=-24\chi.
\label{iv:eq:char:AR.13}
\end{equation}
All other source fibres are unramified, and the binding is
regular, so the displayed Euler count includes every fibre.
The line point meets the identity component at every
retained reducible fibre and at each reduced additive root.
Good roots are irreducible. The height base-change formula
therefore gives, with \(h(G)=1/d\),
\[
 h(aG')=\frac{ma^2}{d}=2\chi+2(P_{aG'}\cdot O),
 \qquad M_{\rm page}^2=-\frac{ma^2}{d}.
\]
Combining this line comparison with \eqref{iv:eq:char:AR.12} yields
\begin{equation}
 A^{\rm phys}=\frac{ma^2}{2d}-\chi=P_{aG'}\cdot O.
\label{iv:eq:char:AR.14}
\end{equation}

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}XXX@{}}
\toprule
Source and capped site & Root order & \(A^{\rm phys}\), \(n=\pm1\) \\
\midrule
E7-A or E7-B, \(III^*\), \((a,b)=(2,1)\) & \(m=4l+3\) & \(3 l + 2\) \\
E7-A or E7-B, \(III^*\), \((1,2)\) & \(m=4l, l\ge1\) & \(0\) \\
E6-A or E6-B, \(IV^*\), \((6,1)\) & \(m=3l+2\) & \(8 l + 5\) \\
E6-A or E6-B, \(IV^*\), \((2,3)\) & \(m=3l, l\ge1\) & \(0\) \\
OS47, III, \((14,1)\) & \(m=4l+1\) & \(25 l + 6\) \\
OS47, III, \((7,2)\) & \(m=4l, l\ge1\) & \(4 l\) \\
OS56, III, \((30,1)\) & \(m=4l+1\) & \(57 l + 14\) \\
OS56, III, \((15,2)\) & \(m=4l, l\ge1\) & \(12 l\) \\
OS56, IV, \((30,1)\) & \(m=3l+1\) & \(43 l + 14\) \\
OS56, IV, \((10,3)\) & \(m=3l, l\ge1\) & \(3 l\) \\
OS45, II, \((8,1)\) & \(m=6l+1\) & \(19 l + 3\) \\
OS45, II, \((8,1)\) & \(m=6l, l\ge1\) & \(19 l\) \\
OS47, II, \((14,1)\) & \(m=6l+1\) & \(37 l + 6\) \\
OS47, II, \((14,1)\) & \(m=6l, l\ge1\) & \(37 l\) \\
OS55, II, \((20,1)\) & \(m=6l+1\) & \(55 l + 9\) \\
OS55, II, \((20,1)\) & \(m=6l, l\ge1\) & \(55 l\) \\
\bottomrule
\end{tabularx}
}\par\medskip

\item  Here \(l\ge0\) in every reduced row. The E7 and E6 paired source
equations are those retained in \cref{night:P3F.41}. The signed physical return
class is \([\Sigma]=A^{\rm phys}\pmod{28}\) with
\(\mu(\Sigma)=A^{\rm phys}/28\pmod{\mathbb Z}\), by the
physical Hopf-gluing transfer in \cref{night:P3K.68}, with the explicit inverse-closing convention. A nonzero residue gives the
nonproduct mapping torus by \cref{night:P3F.24}, with both spin structures
retained. The table is for one positive \(r\)-loop.

\end{enumerate}

\end{enumerate}
\end{proof}

\section{Two additive caps}
\label{iv:sec:two-additive-caps}

\begin{theorem}[Return values for two additive caps]\hypertarget{tag-02U8}{}\label{night:P3K.28}
\StatementRecord{night:P3K.28}{proved}{02U8}{\SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.5}, \hyperref[iv:k26:part:degree-compression]{complete degree-dependent compression}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.7}}

For the two-cap sphere families of \cref{night:P3F.38}, \cref{night:P3F.46} and \cref{night:P3F.47},
use the reference cusp model, specified small resolution and outer
framing of \cref{night:P3F.9}, with its fixed fan, source-page map and
line marking.  Retain their signed norms and write
\[
 D=m_0n_\infty+m_\infty n_0=\varepsilon\in\{1,-1\},
 \qquad K=m_\infty m_0,\qquad \lambda=r^K .
\]
One positive loop in the parameter \(r\) has the signed return
\[
 A^{\rm phys}
 =\frac{Ka^2}{2d}
       -\frac{K(12-e_\infty-e_0)+m_0e_\infty'+m_\infty e_0'}{12},
\]
where \(h(G)=1/d\), the marked line point is \(aG\), and
\(e_i,e_i'\) are the original and resolved-root Euler numbers.
The exact values in all nine nonempty sectors appear below and hold
for both determinant signs. The single quadratic \(I_1^*\) cap of
\cref{night:P3F.36}, with the same fixed reference cusp filling, on either
source profile and with \(\lambda=r^2\),
has \(A^{\rm phys}=2\) for both \(n=1\) and \(n=-1\).
By the dual-line and inverse-closing map in \cref{night:P3K.68}, the physical Hopf-gluing class is \(A^{\rm phys}\bmod28\), with
\(\mu=A^{\rm phys}/28\bmod\mathbb Z\).

\end{theorem}
\Needspace{14\baselineskip}
\begin{proof}\leavevmode\par

\begin{enumerate}[label=\arabic*.,ref=\arabic*,leftmargin=*]
\item \par

\medskip\noindent\textbf{The marked norm data and the parameter}\label{iv:proof:K28:part-1}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  Place the two capped source fibres at infinity and zero. Write their root
orders as \(m_\infty,m_0\), their signed norms as \(n_\infty,n_0\), and put
\begin{equation}
 D=m_0n_\infty+m_\infty n_0.
\label{iv:eq:char:K28.1}
\end{equation}
The complete integral topology proofs in \cref{night:P3F.38}, \cref{night:P3F.46} and \cref{night:P3F.47} show that their sphere
sector is exactly \(D=\varepsilon\), \(\varepsilon\in\{1,-1\}\). In particular
\(\gcd(m_\infty,m_0)=1\), and each local pair \((m_i,n_i)\) is primitive.
Throughout this proof put \(K=m_\infty m_0\).

\item  Let \(L\) be the source line. Its contracting lift \(B_\lambda\) covers translation by
\(-Q=-bG\). At each resolved root there are commuting maps
\[
 A_{i,0}^{m_i}=B_0^{n_i},\qquad [A_{i,0},B_0]=1 .
\]
The family in the topology proofs uses
\begin{equation}
 \lambda=r^K,\qquad
 A_{i,r}=r^{K n_i/m_i}A_{i,0},\qquad
 B_\lambda=r^K B_0 .
\label{iv:eq:char:K28.2}
\end{equation}
This is the parameter used here. The positive return means one positive
loop in \(r\).

\item  Let \(\gamma\) be the outward suspension coordinate, so a positive unit
of \(\gamma\) is the inverse contracting map \(B_\lambda^{-1}\). Write
\(\alpha=\arg(t)/(2\pi)\) on the ordinary annulus. The cap norm
coordinates, of periods \(m_i\), are
\begin{equation}
 u_0=m_0\gamma-n_0\alpha,\qquad
 u_\infty=m_\infty\gamma+n_\infty\alpha.
\label{iv:eq:char:K28.3}
\end{equation}
Indeed, on the root \(q_i=z^{m_i}\), the defining cut is
\((z,u_i)\mapsto(\zeta_{m_i}z,u_i-n_i)\). Thus a positive source
meridian maps to \(-n_i h_i\), and \(\gamma\) maps to \(m_i h_i\),
where \(h_i\) is the positive primitive cap circle. This is the marked meridian \(m_i\alpha_i+n_i\gamma\) of \cref{night:P3F.38}, \cref{night:P3F.46} and \cref{night:P3F.47}.
The source translations and the integral line characters remain in the
other coordinates of these maps.

\item  The norm-shell coordinate can be used with the prescribed boundary metric.
To justify this without supposing that a fibrewise lift has a constant
pointwise norm, use the strictly contracting primitive generator
\(H_i\), with \(H_i^{m_i}=B_\lambda\) and \(H_i^{n_i}=A_{i,r}\).
An equivariant radial coordinate is chosen on one norm shell and transported
by \(H_i\). On the overlap with the flat boundary norm, the increasing lift
of the circle-coordinate comparison has \(F(s+1)=F(s)+1\). The radial map
\(y\mapsto c^{F(s)-s}y\), in the notation of \SeriesRef{night:P3F.31}, commutes with the
contraction and with the physical delta circle. It fixes the source
and base coordinates and carries the circle line. This gives the
same marked norm coordinates \eqref{iv:eq:char:K28.3} through the entire cap.

\end{enumerate}

\item \par

\medskip\noindent\textbf{An exact map of the orbit base to the weighted three-sphere}\label{iv:proof:K28:part-2}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  On the ordinary annulus set
\begin{equation}
 \phi_1=\varepsilon(m_0\gamma-n_0\alpha),\qquad
 \phi_2=\varepsilon(m_\infty\gamma+n_\infty\alpha).
\label{iv:eq:char:K28.4}
\end{equation}
The phase matrix, with columns \((\gamma,\alpha)\), has determinant
\(D=\varepsilon\). Its entries are integers, so it is an automorphism of the marked two-torus. Moreover
\begin{equation}
 m_0\phi_2-m_\infty\phi_1=\alpha.
\label{iv:eq:char:K28.5}
\end{equation}
Choose the unique positive radii satisfying
\[
 r_1^2+r_2^2=1,\qquad
 \frac{r_2^{m_0}}{r_1^{m_\infty}}=|t|.
\]
The ratio is strictly increasing as \(r_2\) increases from zero to one.
The map \(z_j=r_j e^{2\pi i\phi_j}\) therefore identifies the ordinary orbit-base annulus with the corresponding annulus in
\(S^3\subset\mathbb C^2\), with
\begin{equation}
                         t=\frac{z_2^{m_0}}{z_1^{m_\infty}}.
\label{iv:eq:char:K28.6}
\end{equation}

\item  Here are its extensions across the two cap solid tori. At infinity,
\(q_\infty=1/t=z^{m_\infty}\), let \(R>0\) be defined by
\[
 R^2+|z|^2R^{2m_0/m_\infty}=1.
\]
The extending map is
\begin{equation}
 (z,u_\infty)\longmapsto
 \left(
 zR^{m_0/m_\infty}e^{2\pi i\varepsilon m_0u_\infty/m_\infty},
 Re^{2\pi i\varepsilon u_\infty}
 \right).
\label{iv:eq:char:K28.7}
\end{equation}
Under the \(A_\infty\) cut the first phase changes by
\[
 \frac{1-\varepsilon m_0n_\infty}{m_\infty}
       =\varepsilon n_0,
\]
and the second by \(-\varepsilon n_\infty\). Both are integers.
Thus \eqref{iv:eq:char:K28.7} descends through the marked quotient. Its inverse first
recovers \(R=|z_2|\), then a lift of \(\arg(z_2)/(2\pi)\), and finally
\(z\). The possible lifts are identified by precisely the powers of
the displayed \(A_\infty\) cut. The derivative of the radial equation
with respect to \(R\) is positive, so the map and inverse are smooth.

\item  At zero, \(q_0=t=z^{m_0}\), use
\[
 R^2+|z|^2R^{2m_\infty/m_0}=1
\]
and the map
\begin{equation}
 (z,u_0)\longmapsto
 \left(
 Re^{2\pi i\varepsilon u_0},
 zR^{m_\infty/m_0}e^{2\pi i\varepsilon m_\infty u_0/m_0}
 \right).
\label{iv:eq:char:K28.8}
\end{equation}
The two phase changes under \(A_0\) are
\(-\varepsilon n_0\) and
\((1-\varepsilon m_\infty n_0)/m_0=\varepsilon n_\infty\).
The same inverse argument applies. Substitution of \eqref{iv:eq:char:K28.3} shows that
\eqref{iv:eq:char:K28.7} and \eqref{iv:eq:char:K28.8} agree exactly with \eqref{iv:eq:char:K28.4} on both ordinary overlaps.
These formulas give the global marked orbit-base identification.

\item  The positive weighted Hopf angle, of weights
\((m_0,m_\infty)\), is
\begin{equation}
                              \beta=\varepsilon\gamma.
\label{iv:eq:char:K28.9}
\end{equation}

\end{enumerate}

\item \par

\medskip\noindent\textbf{The physical parameter cochain and the complex page}\label{iv:proof:K28:part-3}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  The annular arrow is ordinary-to-cap, as fixed in the construction proofs.
If \(c=\log\lambda/(2\pi i)\) and \(s_i=\log q_i/(2\pi i)\), its scalar
variation is \(n_i(c-c_0)s_i\delta/m_i\). For a positive \(r\)-loop put
\[
 k_\infty=m_0n_\infty,\qquad k_0=m_\infty n_0.
\]
The inverse closing multiplier is
\begin{equation}
                      f(t)=t^{k_0}(t-t_c)^{-(k_\infty+k_0)}.
\label{iv:eq:char:K28.10}
\end{equation}
Its orders at zero and infinity are \(k_0,k_\infty\), respectively.
In the sphere sector \(k_\infty+k_0=\varepsilon\).
At the selected cusp \(q=t-t_c\), the positive deck is therefore the
inverse of \eqref{iv:eq:char:K28.10}, and its logarithmic part is
\(+\varepsilon\log q\,\delta/(2\pi i)\).
The remaining factor is a specified nonvanishing unit. Its logarithm is
added to both compared origins, so it cancels in their difference.

\item  Put
\[
 s=\frac{\log q}{2\pi i},\qquad
 v=\frac{\log r}{2\pi i},\qquad
 \gamma=(g,-J-s-Kv).
\]
The physical line coordinate is \(y=e^{2\pi i\zeta_2}\), the source
Abel coordinate is \(\zeta_1\), and
\[
 B_\lambda(\zeta_1,y)=(\zeta_1-g,e^{2\pi iJ}q r^Ky).
\]
Thus the displayed \(\gamma\) is exactly \(B_\lambda^{-1}\).
Use the two origins
\begin{equation}
 \begin{split}
 o_\varepsilon&=\varepsilon
       \left(-\frac{gs}{K},\frac{Js}{K}+\frac{s^2}{2K}+sv\right),\\
 \sigma_\varepsilon&=\varepsilon
       \left(gv,-Jv-\frac{K(v^2-v)}2\right).
 \end{split}
\label{iv:eq:char:K28.11}
\end{equation}
They have the parameter deck just found, and their difference
\(F_\varepsilon=\sigma_\varepsilon-o_\varepsilon\) satisfies
\begin{equation}
 F_\varepsilon(v+\theta)-F_\varepsilon(v)
   =\varepsilon\theta\gamma
      -\frac{\varepsilon K\theta(\theta-1)}2\,\delta .
\label{iv:eq:char:K28.12}
\end{equation}
The quadratic delta gauge is zero at both endpoints. On the auxiliary
cusp root \(q=Z^{2K}\), the whole angular difference changes by
\(-2\varepsilon K\theta\delta\) under \(s\mapsto s+2K\); this is the
retained degree-\(2K\) boundary gauge. That auxiliary source root does
not change the parameter. One positive \(r\)-loop moves by
\(\varepsilon\gamma=\beta\), with the same positive sign for either
sphere determinant.

\item  Choose a regular value \(\tau\), distinct from the capped sites and
the selected cusp. The complex page is
\begin{equation}
 \mathcal C^\circ:\quad \eta^{m_0}-\tau\xi^{m_\infty}=1.
\label{iv:eq:char:K28.13}
\end{equation}
Its weighted radial embedding into the above three-sphere is
\begin{equation}
 (\xi,\eta)\longmapsto
       (\rho^{m_0}\xi,\rho^{m_\infty}\eta),
 \qquad
 \rho^{2m_0}|\xi|^2+\rho^{2m_\infty}|\eta|^2=1 .
\label{iv:eq:char:K28.14}
\end{equation}
It is the positive-argument page of the weighted homogeneous polynomial
\(z_2^{m_0}-\tau z_1^{m_\infty}\), and its map to the source base is
\begin{equation}
                      t=\tau+\xi^{-m_\infty}.
\label{iv:eq:char:K28.15}
\end{equation}
The affine curve is smooth: its two partial derivatives cannot both
vanish on \eqref{iv:eq:char:K28.13}. Its map has degree \(K\). Over infinity there are
\(m_0\) points, each of ramification order \(m_\infty\); over zero there
are \(m_\infty\) points, each of order \(m_0\); over the regular binding
\(\tau\) there is one point of order \(K\). The last assertion follows
also from \(\gcd(m_\infty,m_0)=1\): the expansion
\(\xi\sim\kappa w^{-m_0}\), \(\eta\sim\Upsilon w^{-m_\infty}\)
has one place at infinity. Riemann--Hurwitz gives
\begin{equation}
                  g(\overline{\mathcal C})
                    =\frac{(m_\infty-1)(m_0-1)}2.
\label{iv:eq:char:K28.16}
\end{equation}
The selected source \(I_1\) is unramified and has \(K\) separate
nodal inverse images.

\item  The page is also the exact graph in each root cap. At infinity
its phase-\(\phi\) graph is
\begin{equation}
 \varepsilon m_0 u_\infty+
     \frac{\arg(1-\tau z^{m_\infty})}{2\pi}
           =\frac{\phi}{2\pi}\pmod{\mathbb Z},
\label{iv:eq:char:K28.17}
\end{equation}
and at zero it is
\begin{equation}
 \varepsilon m_\infty u_0+
     \frac{\arg(z^{m_0}-\tau)}{2\pi}
           =\frac{\phi}{2\pi}\pmod{\mathbb Z}.
\label{iv:eq:char:K28.18}
\end{equation}
There are \(K\) sheets before quotienting. The \(A_\infty\)
changes the sheet index by \(-\varepsilon m_0n_\infty\);
there are exactly \(m_0\) orbits of length \(m_\infty\).
The \(A_0\) sheet step is \(-\varepsilon m_\infty n_0\),
giving \(m_\infty\) orbits of length \(m_0\). For phase zero the
holomorphic coordinates are, respectively,
\begin{equation}
 \begin{array}{ll}
 \displaystyle \xi^{m_\infty}
       =\frac{z^{m_\infty}}{1-\tau z^{m_\infty}},
 &\displaystyle \eta^{m_0}
       =\frac1{1-\tau z^{m_\infty}},\\[6pt]
 \displaystyle \xi^{m_\infty}
       =\frac1{z^{m_0}-\tau},
 &\displaystyle \eta^{m_0}
       =\frac{z^{m_0}}{z^{m_0}-\tau}.
 \end{array}
\label{iv:eq:char:K28.19}
\end{equation}
Thus these local complex maps do not depend on the signs of the norms.

\end{enumerate}

\item \par

\medskip\noindent\textbf{The exact line on the page, including the quadratic starred cap}\label{iv:proof:K28:part-4}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  On each orbit of the sheet permutation choose one representative graph
\(u_i=u_{i,j}(z)\). The map from the resolved root source is
\begin{equation}
                        p\longmapsto [p,u_{i,j}(q_i(p))].
\label{iv:eq:char:K28.20}
\end{equation}
It extends across every resolved component, since the phase in
\eqref{iv:eq:char:K28.17} or \eqref{iv:eq:char:K28.18} is smooth there. A relation preserving this
representative norm level has \(n_i k+m_i h=0\). Primitivity gives
\(k=m_i j\), \(h=-n_i j\), and the identity
\(A_i^{m_i j}B_\lambda^{-n_i j}=1\) proves uniqueness. Thus no residual
stabilizer or further root quotient remains in \eqref{iv:eq:char:K28.20}.
For a nonzero vector of the root line
\[
                         N_i=\mathcal O(aG_i'-O_i),
\]
normalize its norm to \(u_{i,j}(z)\). This is an explicit
delta-equivariant map to the principal circle over \eqref{iv:eq:char:K28.20}.
Consequently its associated complex line is \(N_i\), including its
specified lift and all finite characters.

\item  For \cref{night:P3F.46} and \cref{night:P3F.47} this uses the precise line maps of those theorems:
the reduced-root contractions with degree-zero exceptional restriction;
the good \(IV^*\) and \(III^*\) toric Cartier corrections; the good
III exceptional difference; and the cancelling good-II exceptional
coefficients. Each correction was proved invariant under the translation \(Q\), so the comparison carries \(B_0\) and \(A_{i,0}\).
The sheet map does not replace these corrections by numerical degrees.

\item  Here is the additional line map required for \cref{night:P3F.36} and \cref{night:P3F.38}. On the
quadratic \(I_1^*\) root let \(S'\) be the minimal \(I_2\) model,
let \(\varpi:\widehat S\to S'\) blow up the four inversion fixed
points, and let \(\pi:\widehat S\to S\) be the smooth resolved
quotient. The source line is
\(L=\mathcal O(aG-O-L_0)\), with \(a=2\) or \(6\).
If \(E_0,E_1\) are the two exceptional curves at the section leaves,
the Cartier equalities are
\begin{equation}
 \begin{split}
 \pi^*(aG-O-L_0)&=\widehat P-\widehat O-2E_0,\\
 \varpi^*(P'-O')&=\widehat P-\widehat O+E_1-E_0,\\
 \varpi^*N_*&=\pi^*L+E_0+E_1 .
 \end{split}
\label{iv:eq:char:K28.21}
\end{equation}
The \(Q=bG\), \(b=2\) or \(6\), exchanges \(E_0,E_1\)
and exchanges the other two exceptional curves. Hence \eqref{iv:eq:char:K28.21}
is equivariant for the specified suspension and its affine norm lift.
The Tate character of \(N_*\) is
\begin{equation}
             Z_P=\psi(z)^a/\vartheta(z^2)^{a/2},\qquad Z_P(0)=-1 .
\label{iv:eq:char:K28.22}
\end{equation}
Its transitions are units on both \(I_2\) components, and its degree is
zero on each. The full \cref{night:P3F.36} norm
\(A_*^2=B_\lambda^{n_*}\) includes the retained line eigencharacter.
Applying \eqref{iv:eq:char:K28.20} with \(m_*=2\) therefore gives the line
\(N_*=\mathcal O(aG'-O')\), not the uncorrected pullback of
\(L\). This proves the needed line identification even at
the two section points and all four fixed-point blowups.

\item On the ordinary page the projection is the full unramified
source pullback, with the selected-node source-line charts of
\cref{night:P3F.9}. We apply the actual compression maps of
the degree-dependent construction in \cref{night:P3K.26}
with degree $K$ and the following complete circle-coordinate map.
Put $j=\varepsilon m_\infty n_0$, $q=t-t_c$,
$\epsilon=\tau-t_c$, and
\[
 u(t)=(t/\tau)^{-j},\qquad
 \widehat\beta=\beta+\frac{\Im\log u(t)}{2\pi K},\qquad
 \beta=\widehat\beta-\frac{\Im\log u(t)}{2\pi K}.
\]
Take the logarithm zero at $t=\tau$ on the protected cusp disc,
which avoids zero. The complete binding function satisfies
\[
 (\tau/|\tau|)^j(z_2^{m_0}-\tau z_1^{m_\infty})
 =r_1^{m_\infty}(|t|/|\tau|)^j
   (q-\epsilon)u(t)e^{2\pi iK\beta}.
\]
The positive prefactor and $|u|$ leave its phase
$\arg(q-\epsilon)+2\pi K\widehat\beta$.
The displayed maps fix the base and commute with every parameter
rotation; their differentials are reciprocal triangular shears.
Confine the fixed graph in the $\widehat\beta$ coordinate to
an interval of length less than $1/(2K)$. The handle, all-$K$-sheet
separation, normal pushoff, graph phase, rotating trace and inverse
are then exactly the displayed degree-dependent maps with
$(m,\beta,g)=(K,\widehat\beta,\widehat g)$; applying the subtracting
coordinate map returns them to the original full unit and marking.
The regular-band source/line maps use $K$ ordered shells and their
actual suspension multiplier, and are fixed on both root collars.
Thus the comparison carries the source line and retains the fixed
sphere's Hopf meridian through the compression.

\item  We now trivialize the remaining finite-base source torsor relative
to this binding collar. The integral monodromy coinvariants
vanish for a direct reason in each two-cap case. For \cref{night:P3F.46} and \cref{night:P3F.47} let
\(\omega\) be the retained nodal vanishing cycle and let \(\Theta\) be the
order-four source monodromy at III or \(III^*\). The trace calculation
in those topology proofs gives
\begin{equation}
                          |\langle \omega,\Theta\omega\rangle|=1.
\label{iv:eq:char:K28.23}
\end{equation}
For \cref{night:P3F.38} put \(\Theta=-T_\nu\), the starred monodromy. Its product with
the retained nodal transvection \(T_\omega\) and the IV monodromy gives
\begin{equation}
       -1=-2+\langle \nu,\omega\rangle^2,\qquad
       |\langle \omega,(-T_\nu)\omega\rangle|=1 .
\label{iv:eq:char:K28.24}
\end{equation}
The nodal meridian has trivial sheet permutation in the page
cover. Its conjugate by the starred or order-four meridian also
has trivial sheet permutation, even though that conjugating path
itself need not close on the page. Thus both nodal loops lift as
closed page loops. Their monodromies are \(T_\omega,T_{\Theta\omega}\), with
images \(\mathbb Z \omega,\mathbb Z\Theta\omega\) for \(T-1\). Equations
\eqref{iv:eq:char:K28.23}--\eqref{iv:eq:char:K28.24} make these images the entire integral elliptic
lattice. This proves zero page coinvariants without assuming that
an arbitrary branched cover preserves the original Mordell--Weil
torsion group.

\item  Let \(C\) be the page base with its marked binding boundary,
\(j:C_{\rm reg}\to C\), and \(\Lambda\) its elliptic lattice.
The quotient \(j_*\Lambda/j_!\Lambda\) is supported at finitely
many singular points and has no first cohomology. Compact-support
Poincar\'e duality and the preceding coinvariants give
\begin{equation}
                  H^2(C,\partial C;j_*\Lambda)=0 .
\label{iv:eq:char:K28.25}
\end{equation}
The smooth identity-component Lie sheaf is fine. Its lattice
exponential sequence, together with the finite component sheaf
at the singular fibres, consequently gives a translation
trivialization of the torsor relative to the specified
binding collar. Every translation used is a section of the sheaf
of translations extending on the reduced resolved fibres.
The \(I_2\) root is included: its identity group is multiplicative,
its lattice at the node is the invariant \(j_*\Lambda\), and its
component quotient is the finite skyscraper just retained.

\item  The line comparison through this smooth translation is the
rigidified fibrewise Picard comparison of \cref{night:P3K.26}. Over the
universal translating-section parameter, the Hom line
between \(N\) and its translate has trivial restriction to every
fibre. The constant-factor line uniformization proves this on the
smooth fibres. The reduced component degrees and the retained
unit transitions prove it on III, IV and \(I_2\) fibres, and
proper base change and evaluation give the relative isomorphism.
Rigidify at \(O\), then pull it back by the constructed smooth
translation section. The remaining ambiguity on the compact
base is a line pulled back from that base, with Chern class
\(k\upsilon\), where \(\upsilon\) is the fibre class. Therefore
\begin{equation}
                    (c_1(N)+k\upsilon)^2=c_1(N)^2,
 \qquad c_1(N)\upsilon=\upsilon^2=0 .
\label{iv:eq:char:K28.26}
\end{equation}
The binding restriction has zero first Chern class and extends over
the regular \(T^2\)-cap. The relative boundary gauges, including
the retained odd ones, have zero square ambiguity by \cref{night:P3K.5}.

\end{enumerate}

\item \par

\medskip\noindent\textbf{The signed trace and the characteristic calculation}\label{iv:proof:K28:part-5}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  Near the single point at infinity of \eqref{iv:eq:char:K28.13}, write
\(\xi\sim\kappa w^{-m_0}\), \(\eta\sim\Upsilon w^{-m_\infty}\).
The complex boundary of the punctured page has parameter
\(-\arg w=\beta\). By \eqref{iv:eq:char:K28.12}, the positive physical parameter
is exactly \(\theta=\beta\). Hence
\(\partial V=+E\times S^1_\theta\).
Orient the nodal compression by \(\partial W=F-E\).
Its rotated product attaches to give a trace with
\(\partial X=+F\times S^1_\theta\).

\item  In the Hopf chart the ambient orientation is
\(\operatorname{or}(F)\operatorname{or}(\nu_{\rm Hopf})\,dr\,d\theta\),
whereas the trace orientation is
\(\operatorname{or}(F)\,dr\,d\theta\).
Moving the three normal directions past the last two is even.
The induced normal sphere is therefore the positive Hopf sphere
and its positive-meridian line \(U\) satisfies \(\pi_*x=+1\).
This is the full signed Thom comparison, for both
\(\varepsilon=1\) and \(\varepsilon=-1\). Any source-product
orientation reversal in the three-sphere map is already included
in this normal comparison and introduces no additional sign.

\item  The two outer-boundary/Jin reversals are the ones proved in
\cref{night:P3K.7}. \cref{night:P3K.68} retains the positive-meridian-to-physical
line map \(M=U^*\), together with the inverse closing arrow in the Hopf
gluing. Its physical clutch is \(\lambda_M=-\lambda_U\). Consequently
the physical return is the negative of the \(U\)-line page index.
The trace bordism, with the page-line map just constructed,
therefore gives
\begin{equation}
            A^{\rm phys}
              =\frac{p_1(TS_{\rm page})-12\,c_1(N)^2}{24}.
\label{iv:eq:char:K28.27}
\end{equation}
The compression cap and the regular elliptic cap have the exact
boundary line comparison of
\cref{night:P3K.5,night:P3K.7} and the preceding complete compression, zero signature,
and zero line-square ambiguity. Thus the right side may be computed on
the compact sectioned elliptic page.

\item  Let the original capped Euler numbers be \(e_\infty,e_0\),
and the minimal root Euler numbers be
\(e_\infty',e_0'\). There are \(m_0\) copies of the first root
and \(m_\infty\) of the second. Every other fibre is unramified.
Consequently
\begin{equation}
 \chi(\mathcal O_{S_{\rm page}})
   =\frac{K(12-e_\infty-e_0)
            +m_0e_\infty'+m_\infty e_0'}{12}.
\label{iv:eq:char:K28.28}
\end{equation}
Its signature is \(-8\chi\) and its tangent Pontryagin number is
\(-24\chi\). The marked line section \(aG'\) meets the
identity component at every remaining reducible fibre and at
each reduced root in the listed cases; good roots are irreducible.
The height base-change formula, with \(h(G)=1/d\), gives
\begin{equation}
 h(aG')=\frac{Ka^2}{d}
       =2\chi+2(P_{aG'}\cdot O),\qquad
 c_1(N)^2=-\frac{Ka^2}{d}.
\label{iv:eq:char:K28.29}
\end{equation}
For the quadratic starred line this formula uses \(N\) from
\eqref{iv:eq:char:K28.21}, so no root correction from \(-L_0\) is omitted.
Combining the comparison with \eqref{iv:eq:char:K28.27} yields
\begin{equation}
                    A^{\rm phys}
                         =\frac{Ka^2}{2d}-\chi
                         =P_{aG'}\cdot O .
\label{iv:eq:char:K28.30}
\end{equation}

\end{enumerate}

\item \par

\medskip\noindent\textbf{All joint return values and the one-star specialization}\label{iv:proof:K28:part-6}

\par\nobreak

\begin{enumerate}[label=(\alph*),leftmargin=1.8em]
\item  The following tables are evaluated only on the sphere tuples
\(D=\pm1\), with the exact signed parameter \eqref{iv:eq:char:K28.2}. For each
fixed row and fixed root orders, both determinant signs give
the displayed integer. The proof of this equality of
signs is \eqref{iv:eq:char:K28.4}--\eqref{iv:eq:char:K28.27}.

\item  For the E6 source of \cref{night:P3F.46}, \(d=6\), the other source fibre is
the selected \(I_1\), and the values are:

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\hsize=.65\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.25\hsize\linewidth=\hsize}X@{}}
\toprule
\((a,b)\) & \(m_\infty\) at \(IV^*\) & \(m_0\) at III & \(A^{\rm phys}\) \\
\midrule
\((1,6)\) & \(3l\), good & \(4k\), good & \(0\) \\
\((2,3)\) & \(3l\), good & \(4k+1\), reduced III & \(3 k l\) \\
\((3,2)\) & \(3l+2\), reduced IV & \(4k\), good & \(8 k l + 4 k\) \\
\((6,1)\) & \(3l+2\), reduced IV & \(4k+1\), reduced III & \(35 k l + 22 k + 8 l + 5\) \\
\bottomrule
\end{tabularx}
}\par\medskip

\item  The good-root indices are positive and the reduced-root indices
are nonnegative. The unit determinant also retains every
coprimality restriction; for example the third row requires
\(3l+2\) odd. These restrictions are not removed from the table.

\item  For the E7 source of \cref{night:P3F.47}, \(d=2\), the other source fibre is again
the selected \(I_1\):

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\hsize=.65\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.25\hsize\linewidth=\hsize}X@{}}
\toprule
\((a,b)\) & \(m_\infty\) at \(III^*\) & \(m_0\) at II & \(A^{\rm phys}\) \\
\midrule
\((2,1)\) & \(4l+3\), reduced III & \(6k+1\), reduced II & \(22 k l + 15 k + 3 l + 2\) \\
\((2,1)\) & \(4l+3\), reduced III & \(6k\), good & \(22 k l + 15 k\) \\
\((1,2)\) & \(4l\), good & \(6k+1\), reduced II & \(4 k l\) \\
\bottomrule
\end{tabularx}
}\par\medskip

\item  The fourth formal root combination, good \(III^*\) and good II,
has both orders even. Its determinant is even and it contains
no sphere tuple. No sphere return class is assigned to it.

\item  For \cref{night:P3F.38}, the source is \(I_1^*+IV+I_1\), with \(d=12\).
At infinity \(m_\infty=2\), the root is \(I_2\),
and \(e_\infty'=2\). Its page consists of \(m_0\) copies of this
root and two copies of the IV root. The two sectors are:

\par\medskip{\small\noindent
\begin{tabularx}{\linewidth}{@{}>{\hsize=.65\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.05\hsize\linewidth=\hsize}X>{\hsize=1.25\hsize\linewidth=\hsize}X@{}}
\toprule
\((a,b)\) & \(m_\infty\) at \(I_1^*\) & \(m_0\) at IV & \(A^{\rm phys}\) \\
\midrule
\((6,2)\) & \(2\), root \(I_2\) & \(6l+1\), reduced IV & \(16 l + 2\) \\
\((2,6)\) & \(2\), root \(I_2\) & \(3k\), good, \(k\) odd & \(0\) \\
\bottomrule
\end{tabularx}
}\par\medskip

\item  Here the sphere equation is \(m_0n_\infty+2n_0=\pm1\).
It forces \(m_0\) odd; together with the reduced root domain
\(m_0\equiv1\pmod3\), this gives the stated \(6l+1\).
Equation \eqref{iv:eq:char:K28.28} is \(\chi=(2m_0+e_0')/6\).
In the reduced row \eqref{iv:eq:char:K28.29} gives
\(c_1(N)^2=-6m_0\), and hence
\(A=(8m_0-2)/3=16l+2\). In the good row it gives
\(h(aG')=2m_0/3\) and \(\chi=m_0/3\), hence zero.

\item  Finally consider the single quadratic \(I_1^*\) cap of \cref{night:P3F.36}
on either \(I_1^*+I_3+2I_1\) or \(I_1^*+IV+I_1\).
Here \((a,b)=(6,2)\), \(\lambda=r^2\), and \(n=\pm1\).
The exact one-cap map of \cref{night:P3K.26}, with \(m=2\), gives the complex
page \(\eta-\tau\xi^2=1\) and the positive Hopf angle \(n\gamma\).
The root sheet and its line are precisely \eqref{iv:eq:char:K28.20}--\eqref{iv:eq:char:K28.22}.
The integral page coinvariants vanish by the one-cap argument
of \cref{night:P3K.26}: the retained meridians recover the whole source
monodromy, and a nonzero prime quotient of its coinvariants
would give a nonzero rational torsion section, contradicting
the proved source Mordell--Weil group \(\mathbb Z\).
Thus the same relative line and signed Thom maps apply.
The Euler count is
\[
              \chi=\frac{2(12-7)+2}{12}=1,\qquad
              h(6G')=\frac{2\cdot36}{12}=6 .
\]
The remaining \(I_3\) or IV component correction is zero for
\(6G'\). It follows that the return is
\begin{equation}
                       A^{\rm phys}=2
\label{iv:eq:char:K28.31}
\end{equation}
for either norm sign and for both source profiles.

\item  By the exact physical transfer and inverse-closing map of \cref{night:P3K.68}, the physical Hopf-gluing class of
every row is \(A^{\rm phys}\bmod28\), with
\(\mu=A^{\rm phys}/28\bmod\mathbb Z\). A nonzero residue has the
nonproduct mapping torus proved in \cref{night:P3F.24}. 

\end{enumerate}

\end{enumerate}
\end{proof}

\section{Local modules at the conifold replacement}
\label{iv:sec:conifold-modules}

\begin{lemma}[The line module at a conifold]\hypertarget{tag-02T4}{}\label{night:P3K.1}
\StatementRecord{night:P3K.1}{proved}{02T4}{the definitions and constructions stated in the proof}
Let

\[
 R=\mathbf C[u,w,X,v]/(uv-Xw),\qquad Z=\operatorname{Spec}R.
\]

Use the small resolution with charts

\[
 U_0=(u,w,z),\quad X=uz,\ v=wz;
 \qquad U_1=(X,v,t),\quad u=Xt,\ w=vt,\quad t=z^{-1}.
\]

Its exceptional curve is the zero section of
\(\mathcal O_{\mathbf P^1}(-1)^{\oplus2}\).  Write
\(L=\pi_{\mathbf P^1}^*\mathcal O(-1)\), with frames
\(e_1=z^{-1}e_0\).  Then the resolution map \(\rho\) satisfies

\[
 \rho_*L\cong I=(u,w),\qquad R^j\rho_*L=0\quad(j>0).
\]

Nevertheless \(I\) is a nonperfect rank-one module at the conifold
point.  The restriction of \(L\) to the link has primitive first Chern
class; it does not extend as a line bundle over the conifold smoothing.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item The two affine charts and their affine intersection compute
coherent cohomology.  A Laurent monomial on the intersection has the
form \(u^a w^b z^c e_0\), with \(a,b\geq0\).  It extends over \(U_0\)
when \(c\geq0\).  A monomial from \(U_1\) is

\[
 X^a v^b t^k e_1=u^a w^b z^{a+b-k-1}e_0,
\]

so it extends over that chart precisely for \(c\leq a+b-1\).
Those two integer intervals cover \(\mathbf Z\), including the case
\(a+b=0\).  Thus the first \v{C}ech cohomology vanishes.  Higher cohomology
vanishes because the cover has two affine opens and affine intersection.
The intersection of the two spaces of sections is spanned by the
monomials with \(0\leq c\leq a+b-1\).  Each has a factor \(u\) or \(w\)
without a factor \(z\); its remaining factor belongs to the subring
generated by \(u,w,uz,wz\), namely \(R\).  Hence the global sections are
generated by \(u e_0,w e_0\), which on the other chart are \(X e_1,v e_1\).
Sending these generators to \(u,w\) identifies the module with \(I\).
Since the target is affine, these cohomology calculations give all the
stated direct images.

\item The exact presentation and its matrix factorization are

\[
 R^2\xrightarrow{\Phi}R^2\xrightarrow{[u\ w]}I\longrightarrow0,
 \qquad
 \Phi=\begin{pmatrix}w&v\\-u&-X\end{pmatrix},\quad
 \Psi=\begin{pmatrix}-X&-v\\u&w\end{pmatrix},
\]

\[
 \Phi\Psi=\Psi\Phi=(uv-Xw)\,1_2.
\]

\item To check the presentation without appealing to a classification,
lift a relation \(\alpha u+\beta w=0\) to the polynomial ring. Write
\(\alpha u+\beta w=\gamma(uv-Xw)\). Then
\(u(\alpha-\gamma v)+w(\beta+\gamma X)=0\). The coprimality of \(u,w\) gives
\((\alpha,\beta)=\delta(w,-u)+\gamma(v,-X)\), exactly the two displayed columns.
For exactness of the periodic tail, lift an element in
\(\ker\Phi\) to a polynomial column \(\zeta\), so that
\(\Phi\zeta=(uv-Xw)\eta\). Multiplication by \(\Psi\) and cancellation in
the polynomial domain gives \(\zeta=\Psi\eta\).  The other kernel is treated
by the same calculation with the matrices reversed.  Consequently

\[
 \cdots\xrightarrow{\Phi}R^2\xrightarrow{\Psi}R^2
 \xrightarrow{\Phi}R^2\longrightarrow I\longrightarrow0
\]

is an infinite free resolution.  At the maximal ideal
\(\mathfrak m=(u,w,X,v)\), every matrix entry lies in \(\mathfrak m\).
After tensoring with the residue field all differentials vanish and
all positive Tor groups have dimension two.  Thus \(I\) has no finite
locally free resolution. It has generic rank one and \(\dim I/\mathfrak m I=2\).

\item The link of the resolution is the unit sphere bundle of the underlying
real rank-four bundle \(\mathcal O(-1)^{\oplus2}\) on \(S^2\).  Oriented
rank-four bundles on \(S^2\) are classified by
\(\pi_1(SO(4))=\mathbf Z/2\); the class here is
\(c_1\bmod2=(-2)\bmod2=0\).  The link is therefore \(S^2\times S^3\),
and projection to the exceptional \(S^2\) induces an isomorphism in
degree-two cohomology.  The restricted line has \(c_1=-h\), so its
rank-reduced K-class is the primitive generator of
\(\widetilde K^0(S^2\times S^3)=\mathbf Z\).  For the smoothing \(uv-Xw=1\), the explicit linear coordinates
\[
 \upsilon_1=(u+v)/2,\quad \upsilon_2=(u-v)/(2i),\quad
 \upsilon_3=(X+w)/(2i),\quad \upsilon_4=(X-w)/2
\]
give \(\sum \upsilon_j^2=1\). Write \(\upsilon=p+iq\) with real \(p,q\).
Then \(|p|^2-|q|^2=1\) and \(p\cdot q=0\), so the maps
\[
 (A,B)\longmapsto\sqrt{1+|B|^2}\,A+iB,\qquad
 \upsilon\longmapsto (p/|p|,q)
\]
are inverse between \(TS^3\) and the affine smoothing.
A radial compact cut is the disc bundle of \(TS^3\).
For a unit quaternion \(A\), writing \(B=A\,\xi\) with
\(\xi\in\operatorname{Im}\mathbb H\) gives its trivialization \(S^3\times D^3\). Hence its second integral
cohomology vanishes.  The
restriction of a line from that smoothing therefore has zero first
Chern class.  This proves the claimed obstruction to extending this
particular line.  Reversing the chosen Euler-line convention replaces
\(L\) by its dual and changes the generator's sign, without removing
the obstruction.

\end{enumerate}
\end{proof}

\begin{lemma}[A flat normalization module at a node]\hypertarget{tag-02TZ}{}\label{night:P3K.2}
\StatementRecord{night:P3K.2}{proved}{02TZ}{\SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.7}}

Put \(B=\mathbf C[u,v]\),
\(R'=B[x,y]/(xy-uv)\), and \(J=(x,u)\subset R'\).
The module \(J\) is flat over \(B\).  Its fibre at \((u,v)=(0,0)\) is
the normalization module

\[
 J\otimes_B\mathbf C\cong
 \mathbf C[x]\oplus\mathbf C[y]
 \quad\text{over}\quad\mathbf C[x,y]/(xy).
\]

For an integral projective nodal genus-one curve \(C\) with
normalization \(\nu:\mathbf P^1\to C\), the rank-one torsion-free
degree-zero sheaf \(\nu_*\mathcal O_{\mathbf P^1}(-1)\) has no
cohomology.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item As a \(B\)-module, \(R'\) has the free monomial basis
\(1,x,x^2,\ldots,y,y^2,\ldots\), by reducing each mixed product using
\(xy=uv\).  The submodule \(J\) has the \(B\)-basis

\[
 \{x^n:n\geq1\}\ \cup\ \{u y^n:n\geq0\}.
\]

\item Spanning follows from \(xy^n=uvy^{n-1}\); independence follows from
the basis of \(R'\) and the fact that \(u\) is a nonzero divisor of
\(B\).  Hence \(J\) is free, in particular flat, over \(B\).
It is presented by the matrix
\(\left(\begin{smallmatrix}u&y\\-x&-v\end{smallmatrix}\right)\).
At \(u=v=0\) the relations become \(x e_2=0\), \(y e_1=0\), proving
the displayed normalization module.  The normalization map is finite,
so the cohomology of its direct image equals that of \(\mathcal O(-1)\),
which vanishes in both degrees.  Since \(\chi(\mathcal O_C)=0\), the
degree \(\chi(\nu_*\mathcal O(-1))-\chi(\mathcal O_C)\) is zero.
Its generic rank is one and it has no subsheaf supported at finitely
many points, so it is rank-one torsion-free.

\item There is also an exact connection to the local compactified-Picard
kernel.  On the fibre product of two nodal families, written
\(xy=UV\), the diagonal ideal is \((x-U,y-V)\).  Set
\(a=x-U\), \(b=y-V\).  The equation becomes
\(a(V+b)+Ub=0\).  With coordinates
\((x',u',y',v')=(a,b,V+b,-U)\), it is
\(x'y'=u'v'\), and the diagonal ideal is exactly \((x',u')\).
The kernel
\(I_\Delta\otimes\pi_1^*\mathcal O(O)\otimes\pi_2^*\mathcal O(O)\)
therefore has precisely this local matrix module, since the section
lines are trivial near the two nodes.

\end{enumerate}
\end{proof}

\begin{lemma}[Classes supported on the cusp torus]\hypertarget{tag-02UA}{}\label{night:P3K.3}
\StatementRecord{night:P3K.3}{proved}{02UA}{the definitions and constructions stated in the proof}
Let \(B=S^3\times S^1\), let \(K\subset S^3\) be the cusp circle,
and set \(T=K\times S^1\).  Give the trivial real normal two-plane
bundle of \(T\) its oriented complex-line structure.  Its K-theory
Thom map and extension by zero give

\[
 i_!:K^0(T)\cong K^0_c(N_T)\longrightarrow K^0(B).
\]

In the rank/degree basis of \(K^0(T)=\mathbf Z^2\), this map kills
the rank generator and maps the degree-one reduced line class to the
primitive top generator of \(\widetilde K^0(B)=\mathbf Z\).  Every
integer is consequently realized by a K-class supported on the cusp
torus and vanishing on its complement.  The spin index on \(B\)
reads exactly this integer.
\end{lemma}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item The oriented normal bundle of a knot in an oriented
three-manifold is trivial: its Euler class lies in \(H^2(S^1)=0\).
The same trivialization pulls back to \(T\).  The K-theory K\"unneth
formula, or the cellular filtration and Bott periodicity, gives

\[
 K^0(T)=\mathbf Z\{1\}\oplus\mathbf Z\{\beta\},\quad
 \operatorname{ch}(\beta)=[T]^*,
\]

where \(\beta=[H]-1\) for a line \(H\) of degree one, and

\[
 K^0(B)=\mathbf Z\{1\}\oplus\mathbf Z\{\omega\},\quad
 \operatorname{ch}(\omega)=[B]^*.
\]

\item The normal Todd class is one, so the Chern character of the Thom
pushforward is the ordinary cohomological Gysin map.  For the rank
generator, \(\operatorname{ch}(i_!1)=\operatorname{PD}(T)=0\), because
\(H^2(B;\mathbf Z)=0\).  Both K-groups are torsion-free, so \(i_!1=0\).
For \(\beta\), the Gysin image integrates to one in degree four;
hence \(i_!\beta=\omega\).  Extension by zero makes its restriction
to \(B\setminus T\) zero.  Finally \(B\) is parallelizable, so its
spin index is \(\int_B\operatorname{ch}_2\), which sends \(\omega\)
to one.

\end{enumerate}
\end{proof}

\begin{proposition}[Multiplicity in a free cyclic descent]\hypertarget{tag-02UK}{}\label{night:P3K.4}
\StatementRecord{night:P3K.4}{proved}{02UK}{\SeriesRef{night:P2.2}, \SeriesRef{night:P3F.13}, \SeriesRef{night:P3F.15}}
The free twelve-label construction of \cref{night:P3F.15}, when applied to a
reduced \(Q\)-central divisor with no stabilizers at its generic
points, has multiplicity twelve over \(q=Q^{12}\) on every image
component.  A normal space with all those multiplicities equal to
twelve admits no proper bimeromorphic map over the \(q\)-disc to the
reduced cusp model.
\end{proposition}

\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item A finite quotient by an action with trivial stabilizer is
\'etale near the generic point under consideration.  For a reduced
component \(D\) of \(Q=0\), its divisorial valuation gives
\(\operatorname{ord}_D(q)=\operatorname{ord}_D(Q^{12})=12\).
The ramification index of the quotient at \(D\) is one, so the order
on its image is also twelve.  A proper bimeromorphic morphism between
normal spaces is an isomorphism at the generic point of the strict
transform of any target prime divisor.  It therefore preserves that
divisor's valuation of \(q\).  A target component of order one would
give a source component of order one, contradicting the displayed
orders.  This proves the assertion about proper modifications.

\item For the default twists \((l_0,l_1,l_2)=(0,1,-1)\),
the origin difference in \SeriesRef{night:P2.2} has coefficient \(a=1\)
and is

\[
 F(s,v)=\left(\frac{\mu(s+12v)}2,
 \frac{C(s+12v)}{12}-\frac{(s+12v)^2}{24}+6v\right),
 \qquad \gamma(s,v)=(6\mu,C-s-12v).
\]

\item Here \(\mu,C\) are unchanged by the integer cusp deck.  Direct
subtraction, with no limiting argument, yields

\[
 F(s+1,v)-F(s,v)=\frac{\gamma(s,v)}{12}-\frac{\delta}{24},
 \qquad
 F(s+12,v)-F(s,v)=\gamma(s,v)-6\delta.
\]

\item The one-step origin deck is translation by
\(\gamma/12-\delta/24\), and its twelfth iterate is translation by
\(\gamma-6\delta\). Its free cyclic quotient has the multiplicity
twelve computed above.

\end{enumerate}
\end{proof}

\section{Boundary Chern numbers}
\label{iv:sec:boundary-congruences}

\begin{proposition}[Chern numbers of an almost complex filling]\hypertarget{tag-02WE}{}\label{night:P3R.1}
\StatementRecord{night:P3R.1}{proved}{02WE}{\cite[Section 3.1(v) and Remark 3.1, pp.~5--6]{Jiang2014}; \cite[Section 3, p.~69]{Davis1982}}
Let $W$ be a compact almost complex eight-manifold whose
outward-oriented boundary is the homotopy sphere $\Sigma$.
In the presentation $\Theta_7=\Z/28$ fixed on the first page,
\[
 [\Sigma]=
 \frac{-c_1^4+4c_1^2c_2+3c_2^2-3\sigma(W)}{24}
 \pmod {28}.
\]
All characteristic products are evaluated on $[W,\partial W]$
using their unique relative rational lifts. The almost complex structure
determines the spin$^c$ structure used in this formula.
\end{proposition}
\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item The almost complex structure induces a spin$^c$ structure
with determinant class $c_1=c_1(TW)$ and the complex
orientation. The homotopy sphere has $H^1=H^2=H^3=H^4=0$
over $\Q$ and a unique spin structure. Thus the boundary
determinant is trivial, the induced boundary spin structure
is the required one, and the exact sequences of the pair
give unique relative rational lifts in degrees two and four.
The spin$^c$ Eells--Kuiper formula in \cite[Section~3.1(v) and Remark~3.1, pp.~5--6]{Jiang2014},
with these hypotheses, is
\[
 \mu(\Sigma)=
 \frac{p_1^2-4\sigma(W)}{896}
 -\frac{c_1^2p_1}{192}+\frac{c_1^4}{384}
 \pmod\Z.
\]
The formula is for the outward boundary, as used here.
For the underlying real tangent bundle of a complex bundle,
$p_1=c_1^2-2c_2$. Multiplication by $28$ and substitution
give
\[
 \begin{split}
 28\mu(\Sigma)
 &=\frac{3p_1^2-14c_1^2p_1+7c_1^4-12\sigma(W)}{96}\\
 &=\frac{-c_1^4+4c_1^2c_2+3c_2^2-3\sigma(W)}{24}
 \pmod {28}.
 \end{split}
\]
This is precisely the specified presentation of $\Theta_7$.

\end{enumerate}
\end{proof}
\section{The ordinary product and its complete transport maps}

\subsection{Quaternionic products and Cox actions}\label{iv:subunit:cox-hopf-action}

\begin{lemma}[The Cox link and its full quaternionic action]\hypertarget{tag-03M5}{}\label{iv:lemma:cox-hopf-action}
\StatementRecord{iv:lemma:cox-hopf-action}{proved}{03M5}{}
Use \(i^2=j^2=-1\), \(ij=-ji\), give \(\mathbb H\) the
orientation \((1,i,j,ij)\), and put
\(S^2=\{h\in\operatorname{Im}\mathbb H:|h|=1\}\) and
\(D^3=\{y\in\operatorname{Im}\mathbb H:|y|\leq1\}\).
For unit vectors \(a=(a_0,a_1)\), \(c=(c_0,c_1)\) in \(\mathbb C^2\), let
\[
 K=(S^3_a\times S^3_c)/S^1,\qquad
 (a,c)\sim(e^{i\phi}a,e^{-i\phi}c).
\]
The two product maps \(P_+,P_-\) defined by
\cref{iv:k40:eq:SF.5} are smooth diffeomorphisms
\(K\longrightarrow S^2\times S^3\). Their common boundary
comparison is given by \cref{iv:k40:eq:SF.7}, with its stated inverse;
it extends to the product \(D^3\times S^3\) by
\cref{iv:cox:eq:exterior-map}.

For arbitrary integers \((A_0,A_1,C_0,C_1)\), the diagonal action
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (e^{iA_0\theta}a_0,e^{iA_1\theta}a_1,
  e^{iC_0\theta}c_0,e^{iC_1\theta}c_1)
\]
induces the two full boundary-product actions in
\cref{iv:k40:eq:SF.8}. Their recovered-point inverses are given in
\cref{iv:cox:eq:action-inverses}. These maps are smooth and
periodic in \(\theta\in\mathbb R/2\pi\mathbb Z\), and the
common boundary comparison intertwines them.
\end{lemma}
\begin{proof}
Use the quaternion coordinates
\begin{equation}
 u=a_0+ja_1,\qquad v=c_0+j\overline{c_1},\qquad
 q_H=uv,\quad h=uiu^{-1},\quad k=v^{-1}iv.
 \label{iv:k40:eq:SF.5}
\end{equation}
Writing \(u=u_0+iu_1+ju_2+(ij)u_3\) and
\(v=v_0+iv_1+jv_2+(ij)v_3\), the inverse real-coordinate map is
\[
 (a_0,a_1,c_0,c_1)
   =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
Both coordinate maps preserve the displayed norms. The auxiliary
circle becomes \((u,v)\mapsto(ue^{i\phi},e^{-i\phi}v)\).
It acts freely, since \(ue^{i\phi}=u\) for a unit \(u\)
implies \(e^{i\phi}=1\).
Thus
\[
 P_+[a,c]=(h,q_H),\qquad P_-[a,c]=(k,q_H)
\]
are well-defined smooth maps on the quotient.

Here are their complete local inverses. For \(h\ne-i\) and
\(h\ne i\), respectively, choose
\begin{equation}\label{iv:cox:eq:hopf-inverses}
 u_h=\frac{1-hi}{|1-hi|},\qquad
 u_h=\frac{(1+hi)j}{|1+hi|}.
\end{equation}
The identities \((1-hi)i=h(1-hi)\) and
\((1+hi)ji=h(1+hi)j\) give \(u_hi u_h^{-1}=h\).
The two domains cover \(S^2\). The inverse of \(P_+\) uses
\(u=u_h\), \(v=u_h^{-1}q_H\) and the real-coordinate inverse
above, then takes the auxiliary-circle class. On the overlap,
the ratio of the two representatives commutes with \(i\).
A quaternion commuting with \(i\) has zero \(j,ij\) components;
the unit ratio is therefore a complex number of norm one.
Changing the representative by that ratio changes \((u,v)\)
by precisely the auxiliary action. The inverse is consequently
well-defined and smooth on both quotient charts. Substitution
recovers \((h,q_H)\); starting with \([a,c]\) recovers the same
auxiliary orbit.

For \(P_-\), take \(v=u_k^{-1}\), \(u=q_Hu_k\) in the same
two charts. The same overlap calculation gives a smooth inverse,
and both composites are the identity. Hence the common boundary
map and its inverse are
\begin{equation}
 \tau(h,q_H)=(q_H^{-1}hq_H,q_H),\qquad
 \tau^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H).
 \label{iv:k40:eq:SF.7}
\end{equation}
They extend to
\begin{equation}\label{iv:cox:eq:exterior-map}
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\end{equation}
Unit-quaternion conjugation preserves the norm on
\(\operatorname{Im}\mathbb H\), so these maps preserve the
disc and its boundary. The formulas are smooth at \(y=0\),
and direct substitution gives both inverse composites.
The derivative has diagonal blocks
\(\operatorname{Ad}_{q_H^{-1}}\) and the identity. Conjugation
is orthogonal on \(\operatorname{Im}\mathbb H\); along a path
from \(1\) to \(q_H\) its determinant stays equal to one.
Thus \(T\) preserves the product orientation.

The four-weight diagonal action preserves the two unit spheres
and commutes with the auxiliary circle. Its quotient cocharacter
lattice is explicit: for \(w=(A_0,A_1,C_0,C_1)\), put
\[
 \pi(w)=(A_1-A_0,C_0+A_0,C_1+A_0),\qquad
 s(x,y,z)=(0,x,y,z).
\]
Then \(\pi s=1\) and
\(s\pi(w)=w-A_0(1,1,-1,-1)\). The kernel is exactly the
auxiliary cocharacter, so these maps give an integral inverse
between its quotient lattice and \(\mathbb Z^3\).

For the four integer weights, define
\[
 \begin{aligned}
 a_\theta&=e^{i(A_0-A_1)\theta/2},&
 d_\theta&=e^{i(A_0+A_1)\theta/2},\\
 e_\theta&=e^{i(C_0+C_1)\theta/2},&
 b_\theta&=e^{i(C_0-C_1)\theta/2},\\
 S&=A_0+A_1+C_0+C_1.
 \end{aligned}
\]
Expanding the two complex coefficients gives
\(u'=a_\theta u d_\theta\) and
\(v'=e_\theta v b_\theta\). Therefore
\begin{equation}
 \begin{split}
 h'&=a_\theta h a_\theta^{-1},\qquad
 k'=b_\theta^{-1}k b_\theta,\\
 q_H'&=a_\theta u e^{iS\theta/2}v b_\theta\\
     &=a_\theta e^{hS\theta/2}q_H b_\theta
       =a_\theta q_H e^{kS\theta/2}b_\theta .
 \end{split}\label{iv:k40:eq:SF.8}
\end{equation}
Both exponential identities conjugate the same middle complex
scalar. Substitution into \cref{iv:k40:eq:SF.7} gives
\[
 (q_H')^{-1}h'q_H'
 =b_\theta^{-1}e^{-kS\theta/2}
              (q_H^{-1}h q_H)e^{kS\theta/2}b_\theta
 =b_\theta^{-1}k b_\theta=k'.
\]
The inverse maps first recover the corresponding sphere point:
\begin{equation}\label{iv:cox:eq:action-inverses}
 \begin{aligned}
 h&=a_\theta^{-1}h'a_\theta,&
 q_H&=e^{-hS\theta/2}a_\theta^{-1}q_H'b_\theta^{-1},\\
 k&=b_\theta k'b_\theta^{-1},&
 q_H&=a_\theta^{-1}q_H'b_\theta^{-1}e^{-kS\theta/2}.
 \end{aligned}
\end{equation}
Each row uses its own recovered \(h\) or \(k\). Substitution
in both orders gives the identity for every integer \(S\).
At \(\theta=2\pi\), the two scalar signs acting on \(u\)
have product \((-1)^{2A_0}=1\), and those acting on \(v\)
have product \((-1)^{2C_0}=1\). The original four diagonal
factors are smooth periodic functions of \(\theta\).
Their quotient actions and the displayed inverses therefore
close with every parameter derivative.
\end{proof}

\subsection{Ordered Cox target frames}\label{iv:subunit:cox-ordered-target-frame}

\begin{lemma}[The ordered target frame of a Cox ruling]
\hypertarget{tag-03M6}{}\label{iv:lemma:cox-ordered-target-frame}
\StatementRecord{iv:lemma:cox-ordered-target-frame}{proved}{03M6}{}
Use the Cox link, ordered real basis and product maps of
\cref{iv:lemma:cox-hopf-action}. Put \(\mathbf k=ij\),
\(F(q)=\mathbf k\overline q\mathbf k^{-1}\), and
\(G(y,Q)=(F(y),F(Q))\). The following ordered Cox permutations
and their displayed inverses descend to the common link:
\begin{equation}\label{iv:cox-target:eq:permutations}
\begin{aligned}
 \pi_0(a_0,a_1,c_0,c_1)&=(c_1,c_0,a_1,a_0),&
 \pi_0^{-1}(a',c')&=(c'_1,c'_0,a'_1,a'_0),\\
 \pi_1(a_0,a_1,c_0,c_1)&=(c_1,c_0,a_0,a_1),&
 \pi_1^{-1}(a',c')&=(c'_0,c'_1,a'_1,a'_0),\\
 \pi_2(a_0,a_1,c_0,c_1)&=(c_0,c_1,a_1,a_0),&
 \pi_2^{-1}(a',c')&=(c'_1,c'_0,a'_0,a'_1).
\end{aligned}
\end{equation}
On the common boundary, their first-product expressions are
\begin{equation}\label{iv:cox-target:eq:boundary-map}
 P_+\pi_jP_+^{-1}=\mathcal R_jG\tau,\qquad
 (P_+\pi_jP_+^{-1})^{-1}
       =\tau^{-1}G^{-1}\mathcal R_j^{-1},\qquad j=0,1,2.
\end{equation}
Here \(\tau=P_-P_+^{-1}\), and the maps \(\mathcal R_j\)
are the complete smooth maps \eqref{iv:cox-target:eq:maps}
below. They and their inverses preserve both radii and
extend positively over \(D^3\times D^4\). The full exterior
comparison is \(H_j=\mathcal R_jGT\) on
\(D^3\times S^3\), with inverse
\(T^{-1}G^{-1}\mathcal R_j^{-1}\).

The full four-angle actions obey
\eqref{iv:cox-target:eq:angle-square} on the common boundary
and its entire product radial collar. The total-angle-zero
actions obey that square on the whole exterior disc and its
normal-four-disc extension. The squares intertwine the same
physical-circle parameter and every associated integer
character. Conjugation by each \(\mathcal R_j\) is explicitly
isotopic to the identity on every boundary-collar-relative
diffeomorphism. In particular it fixes the marked left, right
and oriented central relative classes of
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23}.
\end{lemma}
\begin{proof}
The dictionary to \cref{iv:lemma:cox-hopf-action} is the
identity on \((a_0,a_1,c_0,c_1)\), on the auxiliary parameter
and on the basis \((1,i,j,ij)\); the inverse dictionary is
the same. Thus
\[
 u=a_0+ja_1,\qquad v=c_0+j\overline{c_1},\qquad
 P_+[a,c]=(uiu^{-1},uv),\qquad
 P_-[a,c]=(v^{-1}iv,uv).
\]
The complete Hopf inverse charts are
\eqref{iv:cox:eq:hopf-inverses}, with \(u=u_h\),
\(v=u_h^{-1}Q\) for \(P_+^{-1}\), and
\(v=u_{k_0}^{-1}\), \(u=Qu_{k_0}\) for \(P_-^{-1}\).
Their coefficient inverse is
\[
 (a_0,a_1,c_0,c_1)
   =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
The auxiliary action is
\((u,v)\mapsto(ue^{i\phi},e^{-i\phi}v)\).
These are the supplying quotient maps and inverses with the
identity coordinate dictionary, so their domains and overlaps
are retained.

Write \(J_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
The three permutations have the form
\((a',c')=(J_2^e c,J_2^f a)\), with
\((e,f)=(1,1),(1,0),(0,1)\), respectively. Their inverse is
\((a,c)=(J_2^f c',J_2^e a')\). They preserve
\(q=a_0a_1c_0c_1\), interchange the two vector norms, and
take the auxiliary parameter to its reciprocal:
\[
 \pi_j(ta,t^{-1}c)=(t^{-1}a',tc').
\]
Consequently they carry both stable resolution loci in both
directions, and on their unit links they descend to the
auxiliary-circle quotient. The rank-one matrices are carried by
\[
 M=ac^t\longmapsto M'=J_2^eM^tJ_2^f,\qquad
 M=J_2^f(M')^tJ_2^e.
\]
These formulas also carry the two projective factor lines.
For explicit principal-open maps, take the source chart
\[
 a_j\ne0:\quad (z,n_0,n_1)
   =(a_{1-j}/a_j,a_jc_0,a_jc_1).
\]
The target chart has \(c'_{j\oplus f}\ne0\), where
\(\oplus\) is addition modulo two, and its coordinates are
\((z,n_e,n_{1\oplus e})\). Its inverse uses the same
permutation of the last two coordinates. For a source
\(c_j\ne0\) chart \((z,m_0,m_1)\), the target
\(a'_{j\oplus e}\ne0\) chart has coordinates
\((z,m_f,m_{1\oplus f})\), with that same permutation
as inverse. The representatives set the indicated nonzero
coordinate to one by auxiliary multiplication; the reciprocal
auxiliary multiplication recovers each original representative.
Thus the displayed maps give every chart and overlap on both
resolutions, including both zero sections.

The common product comparison is
\[
 \tau(h,Q)=(Q^{-1}hQ,Q),\quad
 T(y,Q)=(Q^{-1}yQ,Q),\quad
 T^{-1}(y,Q)=(QyQ^{-1},Q),\qquad Q\in S^3.
\]
Its inverse on the boundary is the restriction of \(T^{-1}\).
The reset \(F\) fixes \(1,i,j\) and negates \(\mathbf k\).
It obeys \(F(xy)=F(y)F(x)\), \(F^{-1}=F\), and
preserves norms. Its determinants on the imaginary three-space
and the quaternion four-space are both \(-1\), so \(G\)
and its inverse preserve their product orientation and extend
over \(D^3\times D^4\).

After the common-link map and reset, write
\(y=F(v^{-1}iv)\) and \(Q=F(uv)\). Directly applying
the coefficient inverse above to the three permutations gives
their target spinors and first products:
\begin{equation}\label{iv:cox-target:eq:spinors}
\begin{array}{c|c|c|c|c}
 &u'&v'&h'=u'i(u')^{-1}&Q'=u'v'\\ \hline
 \pi_0&\overline vj&j\overline u&\mathbf k^{-1}y\mathbf k&\mathbf kQ\mathbf k\\
 \pi_1&\overline vj&F(u)&\mathbf k^{-1}y\mathbf k&\mathbf k yQ\\
 \pi_2&F(v)&j\overline u&y&-yQ\mathbf k
\end{array}
\end{equation}
For example \(F(v^{-1}iv)F(uv)=F(uiv)\), while
\(\mathbf kF(v)i=\overline vj\) and
\(iF(u)\mathbf k=-j\overline u\). These identities give
the last two normal products. The first is
\(-\overline{uv}=\mathbf kF(uv)\mathbf k\).
Conjugating \(i\) by the displayed target spinors gives
the corresponding base entries. This proves the actual
ordered target products on the unit boundary.

Here is a full collar and disc extension of these products.
Let \(b(x)=e^{-1/x}\) for \(x>0\), and \(b(x)=0\)
for \(x\leq0\). Each right derivative at zero has the
form \(P(1/x)e^{-1/x}\), for a polynomial \(P\), and
tends to zero. Hence this extension is smooth and flat.
For \(0\leq\rho\leq1\), set
\[
 \chi(\rho)=\frac{b(\rho-1/4)}
                   {b(\rho-1/4)+b(3/4-\rho)},\qquad
 \beta(\rho)=\frac\pi2\chi(\rho).
\]
The denominator is positive on this whole interval. Thus
\(\beta=0\) near the centre and \(\beta=\pi/2\) on
the full collar \(3/4\leq\rho\leq1\), with all derivatives
matching at its ends. Define
\begin{equation}\label{iv:cox-target:eq:radial-units}
 a_\pm(y)=\cos\beta(|y|)
           \mathbin\pm\frac{y}{|y|}\sin\beta(|y|),
 \qquad a_\pm(0)=1,\qquad a_\pm^{-1}=a_\mp.
\end{equation}
They are smooth unit quaternions, conjugation-equivariant,
and commute with every radial quaternion function of \(y\).
The three maps and complete inverses are
\begin{equation}\label{iv:cox-target:eq:maps}
\begin{aligned}
 \mathcal R_0(y,Q)&=(\mathbf k^{-1}y\mathbf k,\mathbf kQ\mathbf k),\\
 \mathcal R_1(y,Q)&=(\mathbf k^{-1}y\mathbf k,\mathbf k a_+(y)Q),\\
 \mathcal R_2(y,Q)&=(y,a_-(y)Q\mathbf k),
\end{aligned}
\end{equation}
\begin{equation}\label{iv:cox-target:eq:inverses}
\begin{aligned}
 \mathcal R_0^{-1}(y',Q')&=
     (\mathbf k y'\mathbf k^{-1},\mathbf k^{-1}Q'\mathbf k^{-1}),\\
 \mathcal R_1^{-1}(y',Q')&=(y,a_-(y)\mathbf k^{-1}Q'),
       &&y=\mathbf k y'\mathbf k^{-1},\\
 \mathcal R_2^{-1}(y',Q')&=(y',a_+(y')Q'\mathbf k^{-1}).
\end{aligned}
\end{equation}
The first inverse also equals \(\mathcal R_0\), since
\(\mathbf k^{-1}=-\mathbf k\). Substitution in each order
gives the identity, including both disc centres. All maps
preserve \(|y|\) and \(|Q|\). Their derivatives are block
triangular: the base block is the identity or quaternion
conjugation, with determinant \(+1\); the normal block is
left and right multiplication by unit quaternions. Such
multiplications have determinant \(+1\), since the unit
quaternion can be joined to one and the nonzero determinant
is continuous. Thus every full product determinant is positive.
The same formulas and inverses apply on \(D^3\times D^4\)
and preserve any rounding described by these two radii.

On the full collar \(y=\rho h\), \(|h|=1\), they retain
\(\rho\) and use \(a_+=h\), \(a_-=-h\). Therefore
their product formulas there are precisely
\[
 (\rho,\mathbf k^{-1}h\mathbf k,\mathbf kQ\mathbf k),\quad
 (\rho,\mathbf k^{-1}h\mathbf k,\mathbf k hQ),\quad
 (\rho,h,-hQ\mathbf k),
\]
with the corresponding inverses from
\eqref{iv:cox-target:eq:inverses}. They agree with
\eqref{iv:cox-target:eq:spinors} under the explicit collar
map \((\rho,h,Q)\mapsto(\rho h,Q)\), whose inverse is
\((y,Q)\mapsto(|y|,y/|y|,Q)\) for \(|y|>0\).
Their equality holds on a full collar, hence with every
derivative. Equations \eqref{iv:cox-target:eq:boundary-map}
and the stated exterior inverse now follow by composition
of the displayed bijections.

Retain all four continued angles
\((\alpha_0,\alpha_1,\gamma_0,\gamma_1)\). In the supplying
action their factors are, with the same inverse dictionary,
\[
 p=e^{i(\alpha_0-\alpha_1)/2},\quad
 r=e^{i(\alpha_0+\alpha_1)/2},\quad
 s=e^{i(\gamma_0+\gamma_1)/2},\quad
 t=e^{i(\gamma_0-\gamma_1)/2},\quad
 \Theta=\alpha_0+\alpha_1+\gamma_0+\gamma_1.
\]
The integer-weight dictionary is
\(\alpha_j=A_j\theta\), \(\gamma_j=C_j\theta\) and
\((a_\theta,d_\theta,e_\theta,b_\theta,S\theta)
=(p,r,s,t,\Theta)\). The coefficient identities
\(u'=pur\), \(v'=svt\) in
\cref{iv:k40:eq:SF.8} hold for these continued angles as
well, by multiplication of their two complex coefficients.
Applying \(F\) to the second-product action gives
\begin{equation}\label{iv:cox-target:eq:post-action}
 \mathcal A(y,Q)=(tyt^{-1},t e^{y\Theta/2}Qp),\qquad
 \mathcal A^{-1}(y',Q')=
  (y,e^{-y\Theta/2}t^{-1}Q'p^{-1}),\quad y=t^{-1}y't.
\end{equation}
This formula uses unit \(y\) on the boundary. On the full
radial collar it retains the radius and uses \(h=y/|y|\)
in the middle exponential, with the same recovered-point
inverse.

The target angle tuples and first-product factors are
\[
\begin{array}{c|c|c}
 & (\alpha'_0,\alpha'_1,\gamma'_0,\gamma'_1)&(p'_j,t'_j)\\ \hline
 \pi_0&(\gamma_1,\gamma_0,\alpha_1,\alpha_0)&(t^{-1},p^{-1})\\
 \pi_1&(\gamma_1,\gamma_0,\alpha_0,\alpha_1)&(t^{-1},p)\\
 \pi_2&(\gamma_0,\gamma_1,\alpha_1,\alpha_0)&(t,p^{-1})
\end{array}
\]
The inverse tuples are the inverse permutations in
\eqref{iv:cox-target:eq:permutations}, and their total angle
is the same \(\Theta\). The complete target action is
\[
 \mathcal A'_j(y',Q')=
   (p'_jy'(p'_j)^{-1},p'_j e^{y'\Theta/2}Q't'_j).
\]
Its inverse first recovers
\(y'=(p'_j)^{-1}y''p'_j\), then
\(Q'=e^{-y'\Theta/2}(p'_j)^{-1}Q''(t'_j)^{-1}\).
All target inverse functions use that recovered base point.
The identities
\(p\mathbf k=\mathbf k p^{-1}\),
\(\mathbf k t=t^{-1}\mathbf k\),
\(\mathbf k y\mathbf k^{-1}=\mathbf k^{-1}y\mathbf k\),
and conjugation equivariance of \(a_\pm\) give
\begin{equation}\label{iv:cox-target:eq:angle-square}
 \mathcal R_j\mathcal A=\mathcal A'_j\mathcal R_j,
 \qquad
 \mathcal R_j^{-1}\mathcal A'_j=\mathcal A\mathcal R_j^{-1}.
\end{equation}
In the normal component, \(a_\pm\) commutes with the full
middle exponential. For \(j=0,1\), conjugating that
exponential by \(\mathbf k\) gives exactly its target
base argument. For \(j=2\), its argument stays \(y\).
The right factors change by the two displayed complex-factor
identities. These substitutions prove both the normal and
base components of the square. They apply on the entire
radial collar with its unit direction and retained radius.

For total angle zero the exponential is one, so these same
equalities, with the same inverses, hold on all of
\(D^3\times S^3\) and \(D^3\times D^4\). In particular
every integer cocharacter of total weight zero retains all
its individual weights and the same physical parameter
\(\theta\). At integral periods the maps close with every
parameter derivative: they are the actual four-phase Cox
action followed by a fixed permutation, expressed through
the displayed smooth maps. The two signs in the spinor
expression of a changed angle branch cancel. Thus the
half-angle expressions retain this entire periodic action.

On a free physical-circle domain use the associated-line
relation \((x,z)\sim(\mathcal A_\theta x,e^{-i\ell\theta}z)\),
\(\ell\in\mathbb Z\). Its target relation uses
\(\mathcal A'_{j,\theta}\) and the same character.
The square gives the full line maps and inverses
\[
 [x,z]\longmapsto[\mathcal R_jx,z],\qquad
 [x',z]\longmapsto[\mathcal R_j^{-1}x',z].
\]
They respect every representative of that relation. Their
covariant dual maps use the same base arrows and identity
on the dual fibre, preserving evaluation; the reciprocal
base arrows give the inverse dual maps. Restriction to a
finite subgroup retains these exact character maps. The
full tangent arrows are \(D\mathcal R_j\) and
\(D\mathcal R_j^{-1}\) at the corresponding recovered
points, and differentiating the full square gives their
physical-action square with every coefficient derivative.

Finally use the literal radial generator of
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23}, with the identity dictionary
\((y,q)=(y,Q)\) and inverse \((y,Q)=(y,q)\):
\[
 \zeta(y)=\cos\phi(|y|)-\sin\phi(|y|)\frac{y}{|y|},
 \qquad L(y,Q)=(y,\zeta(y)Q),\quad
 R(y,Q)=(y,Q\zeta(y)).
\]
Here \(\phi\) is the specified function decreasing from
\(\pi\) to zero, with its smooth central expansion and
flat boundary collar; its value gives \(\zeta=1\) there.
The function \(\beta\) in
\eqref{iv:cox-target:eq:radial-units} specifies the target
frame and leaves this generator and its orientation intact.
The generator inverses multiply by \(\zeta^{-1}\) on
the same respective sides. The equality
\(\zeta(\mathbf k^{-1}y\mathbf k)=
\mathbf k^{-1}\zeta(y)\mathbf k\), together with
\(\mathbf k^2=-1\), shows by substitution that
\[
 \mathcal R_0L\mathcal R_0^{-1}=L,\qquad
 \mathcal R_0R\mathcal R_0^{-1}=R.
\]
For \(\mathcal R_1\) and \(\mathcal R_2\), the left
generator is also fixed literally. In target base coordinates
their conjugated right coefficients are, respectively,
\(\mathbf k\zeta(y)\mathbf k^{-1}\) and
\(\mathbf k^{-1}\zeta(y)\mathbf k\). The paths
\(k_\eta=\exp(\eta\mathbf k\pi/2)\), \(0\leq\eta\leq1\),
give these coefficient homotopies, and their reciprocals
give the inverse maps at every parameter. They are fixed
on the full boundary collar because \(\zeta=1\) there.

The full relative action, including the central coordinate,
has the following explicit isotopy. Replace \(\beta\) by
\(\eta\beta\) in \(a_\pm\) and denote the resulting
reciprocal units by \(a_{\pm,\eta}\). Put
\begin{equation}\label{iv:cox-target:eq:isotopies}
\begin{aligned}
 \mathcal R_{0,\eta}(y,Q)&=(k_\eta^{-1}yk_\eta,k_\eta Qk_\eta),\\
 \mathcal R_{1,\eta}(y,Q)&=(k_\eta^{-1}yk_\eta,k_\eta a_{+,\eta}(y)Q),\\
 \mathcal R_{2,\eta}(y,Q)&=(y,a_{-,\eta}(y)Qk_\eta).
\end{aligned}
\end{equation}
Their inverses recover, respectively,
\[
\begin{aligned}
 &(y,Q)=(k_\eta y'k_\eta^{-1},k_\eta^{-1}Q'k_\eta^{-1}),\\
 &(y,Q)=(k_\eta y'k_\eta^{-1},
             a_{-,\eta}(y)k_\eta^{-1}Q'),\\
 &(y,Q)=(y',a_{+,\eta}(y')Q'k_\eta^{-1}).
\end{aligned}
\]
Each path starts at the identity, ends at its \(\mathcal R_j\),
preserves both radii, and has positive product determinant.
It is smooth at the centre because \(\beta\) vanishes on
a whole neighbourhood there. For a diffeomorphism \(f\)
equal to the identity on a boundary collar, the maps
\[
 f_\eta=\mathcal R_{j,\eta}f\mathcal R_{j,\eta}^{-1},\qquad
 f_\eta^{-1}=\mathcal R_{j,\eta}f^{-1}\mathcal R_{j,\eta}^{-1}
\]
give a smooth relative isotopy from \(f\) to its conjugate.
The entire boundary collar remains fixed because the radial
coordinate is preserved. An oriented supporting disc
\(e:D^6\to\operatorname{int}(D^3\times S^3)\) is carried
to \(\mathcal R_{j,\eta}e\), with inverse coordinate
\(e^{-1}\mathcal R_{j,\eta}^{-1}\). Its orientation stays
positive. The same maps extend over both copies of
\(D^3\times D^4\), with the displayed inverses, and carry
the central gluing by these maps on the two balls.
Thus the oriented central relative class and the full
marked relative action are retained. This proves the last
assertion and completes all the stated maps and squares.
\end{proof}

\subsection{Minimal scalar winding}\label{iv:subunit:k38}
\begin{theorem}[Minimal scalar winding]\hypertarget{tag-02UJ}{}\label{night:P3K.38}
\StatementRecord{night:P3K.38}{proved}{02UJ}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3F.52}, \SeriesRef{iv:correction:P3F.53}, \SeriesRef{iv:correction:P3K.32}, \SeriesRef{iv:correction:P3K.34}, \SeriesRef{iv:correction:P3K.35}, \SeriesRef{iv:correction:P3K.36}, \SeriesRef{iv:correction:P3K.37}}

Fix one of the thirty nonempty branches of \cref{iv:correction:P3F.53}, with its
source coefficients, vertical line divisor, logarithmic norms, affine
cap maps, finite line characters, order-one clutches and index-one fan. We write its line and source translation as
\[
 \mathcal M=\mathcal O(aG-O+D),\qquad Q=-bG,
 \qquad ab=d,
\]
with the divisor comparisons of \cref{night:P3F.51,night:P3F.52,iv:correction:P3F.53}. Let
\(m_i>1\) be its effective cap orders and put
\(M=\prod_i m_i\); an absent or order-one slot contributes one.
The norms \(n_i\) and ordinary framing term satisfy the signed Seifert
equation of \cref{night:P3K.32,iv:correction:P3K.32}. In particular,
\(\gcd(m_i,n_i)=1\), and the nontrivial \(m_i\) are pairwise
coprime.

The scalar parameter is defined by
\begin{equation}
                         B_\lambda=\lambda B_0.
\label{iv:k38:eq:IM.1}
\end{equation}
We continue the fixed construction on the logarithm cover of a small
punctured \(\lambda\)-disc. For an integer winding \(N\), its data at logarithm values differing
by \(2\pi iN\) have a biholomorphic endpoint identification exactly
when
\begin{equation}
                              N\in (M/b)\mathbb Z.
\label{iv:k38:eq:IM.2}
\end{equation}
Endpoints are compared up to arbitrary biholomorphism of the resulting
threefolds.
The positive integer \(M/b\) is therefore the least positive scalar
winding. The family of \cref{iv:correction:P3K.35} realizes this winding through
\begin{equation}
                     \lambda=w^{M/b},\qquad w=r^b,
                     \lambda=r^M.
\label{iv:k38:eq:IM.3}
\end{equation}

For the component-supported family of \cref{iv:correction:P3K.34,iv:correction:P3K.37}, with
\(m=3k\), logarithmic vector
\(n(e_\gamma-e_u)+d_\delta\delta\), and \(n=\pm1\), the
corresponding least positive scalar winding is \(k\). Its closed parameter is \(\lambda=w^k\), \(w=r^3\).
The central Picard point \(G'_0\) determines this winding through the
Albanese period computed below.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The intrinsic fibration and its multiple fibres}\label{iv:k38:part:fibres}

Every threefold in the statement is diffeomorphic to \(S^6\) by the
integral topology of \cref{iv:correction:P3F.53,iv:correction:P3K.32}
and the fan maps of \cref{night:P3F.35}. Thus
\(H^2(Y;\mathbb R)=0\). A general fibre \(F\) of the displayed
map \(f:Y\to\mathbb P^1\) is a compact complex torus, hence is
Kähler. A horizontal effective divisor \(Z\) on \(Y\) would
restrict to a nonzero effective divisor \(Z|_F\) with zero real
first Chern class. For a Kähler form \(\omega\) on \(F\),
\[
 0=\int_F c_1(\mathcal O(Z)|_F)\wedge\omega
   =\int_{Z|_F}\omega>0,
\]
a contradiction. Every effective divisor is consequently vertical.

Let \(g\) be a meromorphic function on \(Y\). Its polar divisor
is vertical, so on a general compact torus fibre its restriction
has no polar divisor. Hartogs extension across its possible
codimension-two indeterminacy set makes that restriction holomorphic,
and hence constant. To see the descent at each base value, choose a
local coordinate \(q\). A sufficiently large power of \(q\circ f\)
cancels all divisorial poles on a small proper inverse image. The
resulting function is holomorphic by Hartogs. The fibres are connected;
the Stein factorization of this proper map to a normal disc therefore
gives \(f_*\mathcal O_Y=\mathcal O\). The holomorphic function
descends, and division by the same power of \(q\) gives a meromorphic
function on the disc. These descent maps give the field equality
\begin{equation}
                    \mathbb C(Y)=f^*\mathbb C(t).
\label{iv:k38:eq:IM.4}
\end{equation}

A biholomorphism between endpoint threefolds induces an automorphism
of this field and hence a Möbius transformation of the base. The
equality of meromorphic maps extends over the entire threefold.
Divisorial multiplicities of its fibres are preserved. In the
cap chart the base function is \(q=z^{m_i}\), the root central
fibre is reduced, and the quotient is free with transitive component
action; its fibre is exactly \(m_i S_i\). The ordinary models
have divisorial gcd one. At the toric filling the same fact is the
primitivity of its physical valuation vector: the component orders
have gcd one, and changing the index-one fan retains that vector.
Thus the displayed effective caps are precisely the fibres of
multiplicity greater than one.

There are at most two such caps. Their coprime orders are distinct.
Every endpoint biholomorphism consequently carries each \(S_i\)
to the continuation of the same \(S_i\). This conclusion allows
permutations of ordinary fibres, including ones with the same Kodaira
type, and arbitrary source automorphisms. A biholomorphism of the
reduced supports lifts uniquely to their normalizations, by the
universal property of normalization. We may therefore use the
Albanese curve of a smooth cap support, or of its normalization,
as intrinsic invariants of the endpoint biholomorphism.

\paragraph{The Albanese period at a good cap}\label{iv:k38:part:good-cap}

Fix one good cap, and write its order and norm as \(m,n\).
The root line has central restriction
\begin{equation}
                          N_0=\mathcal O_E(aG'_0-O).
\label{iv:k38:eq:IM.5}
\end{equation}
The root/quotient divisor diagrams of
\cref{night:P3F.41,night:P3F.42,night:P3F.46,night:P3F.47} give this line.
For every compatible vertical divisor and fixed clutch, the direct-image
evaluation of \cref{night:P3F.52} compares it with the line in \cref{iv:k38:eq:IM.5} by a base line
and a fixed deck character. The base-line restriction is trivial, and
the character specifies the equivariant lift of this central line. Let
\begin{equation}
                         \nu=\operatorname{ord}(aG'_0).
\label{iv:k38:eq:IM.6}
\end{equation}
This order includes the value one for the zero Picard point.

The minimal-root substitutions of \cref{night:P3F.51} give the following
points and automorphisms. At a good III or III* root, \(G'_0\)
is a nonzero point of order two and the deck derivative has order
four. At a good IV or IV* root it is a nonzero point of order three
and the derivative has order three. At a good II root the point
is \(O\), and the derivative has order six. In particular, with
\(o=\operatorname{ord}(G'_0)\),
\begin{equation}
  \nu=\frac{o}{\gcd(o,a)},\qquad
  o=2,3,1\quad\hbox{in those three cases}.
\label{iv:k38:eq:IM.7}
\end{equation}
Thus the good \(III^*\) line has order one at \(a=2\) and order two
at \(a=1\).

Write the central source cap map as \(z\mapsto \alpha z+R\) on
\(E=\mathbb C/\Lambda_E\). Here \(\alpha\ne1\), its order divides
\(m\), and \(1+\alpha+\cdots+\alpha^{m-1}=0\). The source part of
\(A^m=B^n\) gives \(nbG'_0=0\). We also have \(mG'_0=0\).
Since \(\gcd(m,n)=1\), the Bezout identity gives \(bG'_0=0\).
Consequently \(B_0\) covers the identity on \(E\) and
acts on \(N_0\) by a single nonzero constant \(c\). Put
\begin{equation}
                  \tau=\frac{\log(c\lambda)}{2\pi i}.
\label{iv:k38:eq:IM.8}
\end{equation}

The torsion line in \cref{iv:k38:eq:IM.5} has its finite unitary character
\(\chi:\Lambda_E\to\mu_\nu\), of exact image order \(\nu\).
In a logarithmic line coordinate \(\eta\), its universal cover is
\(\mathbb C^2\), with generators
\begin{equation}
 (z,\eta)\longmapsto(z+\omega,\eta+\theta_\omega),
 \quad e^{2\pi i\theta_\omega}=\chi(\omega),
 \qquad (z,\eta)\longmapsto(z,\eta+1).
\label{iv:k38:eq:IM.9}
\end{equation}
Here every \(\theta_\omega\) is real, and their classes together
with \(\mathbb Z\) generate exactly \((1/\nu)\mathbb Z\).
The quotient by \(B_\lambda\) adds the period \((0,\tau)\)
and gives the compact central abelian surface.

The equality \(\alpha^*N_0=N_0\) makes the finite unitary character
\(\alpha\)-invariant. Thus an affine source map \(\alpha z+R\) has a
constant line lift in \cref{iv:k38:eq:IM.9}. Every other holomorphic lift differs
by an invertible holomorphic function on the compact elliptic curve,
which is constant. The cap generator can consequently be
written, with its fixed character, as
\begin{equation}
 A_\lambda(z,\eta)
       =(\alpha z+R,\eta+n\tau/m+\kappa).
\label{iv:k38:eq:IM.10}
\end{equation}
The exact norm gives \(m\kappa\in\mathbb Z\): the source lift
has zero translation after \(m\) iterations because the geometric
sum of the powers of \(\alpha\) is zero, and a deck period with zero
source coordinate has integral line coordinate. The constant \(\kappa\) specifies the finite character in the following
period formulas.

All holomorphic one-forms on the abelian cover are constant.
The affine linear part \(\operatorname{diag}(\alpha,1)\) fixes just
the line generated by \(d\eta\). Integration over the full
affine deck group in \crefrange{iv:k38:eq:IM.9}{iv:k38:eq:IM.10} gives its complete period image
\begin{equation}
 \mathcal P=(1/\nu)\mathbb Z+\tau\mathbb Z
                         +(n\tau/m+\kappa)\mathbb Z.
\label{iv:k38:eq:IM.11}
\end{equation}
Choose integers \(x,y\) with \(mx+ny=1\). Then the
period combination
\(x\tau+y(n\tau/m+\kappa)\) is
\(\beta=\tau/m+y\kappa\), and conversely
\begin{equation}
  \tau=m\beta-my\kappa,\qquad
  n\tau/m+\kappa=n\beta+mx\kappa.
\label{iv:k38:eq:IM.12}
\end{equation}
The remainders belong to \((1/\nu)\mathbb Z\). These equations
prove the lattice equality, with its arrows in both directions,
\begin{equation}
                 \mathcal P=(1/\nu)\mathbb Z
                             +(\tau/m+y\kappa)\mathbb Z.
\label{iv:k38:eq:IM.13}
\end{equation}
Replacing \((x,y)\) by \((x+ns,y-ms)\) changes the second
generator by the first lattice, so the result is independent of
the Bezout representative.

The map induced by \(\eta\) to \(\mathbb C/\mathcal P\)
is the Albanese map. This follows directly from the invariant
one-form and its complete integration lattice; equivalently its
fibre is the elliptic cover with period kernel \(\ker\chi\).
Multiplication by \(\nu\) gives its Tate coordinate
\begin{equation}
           Q_i=e^{2\pi i \nu y\kappa}(c\lambda)^{\nu/m}.
\label{iv:k38:eq:IM.14}
\end{equation}
The norm \(n\), source affine term, and fixed line character occur
in the displayed constant. The exponent is determined by the Picard point order in \cref{iv:k38:eq:IM.6}.

\paragraph{The normalization and period at a reduced cap}\label{iv:k38:part:reduced-cap}

Consider a reduced root of type \(II,III,IV\) or \(I_2\). Its
central curve has, respectively, \(\rho=1,2,3,2\) rational components
in its normalization. The root line has degree zero on every component by the line diagrams
of \crefrange{night:P3F.36}{night:P3F.49} and \cref{night:P3F.52}. Its pullback to each \(\mathbb P^1\) is therefore
trivial. The singular line is recovered from these component restrictions by its
nodal and infinitesimal gluing maps.

On the root line the two maps satisfy
\begin{equation}
 B_\lambda=\lambda B_0,\qquad
 A_\lambda=\lambda^{n/m}A_0,\qquad
 A_\lambda^m=B_\lambda^n,
 \qquad[A_\lambda,B_\lambda]=1.
\label{iv:k38:eq:IM.15}
\end{equation}
The fractional power here is on the chosen logarithm cover of the
scalar disc. For integers \(x,y\) with \(mx+ny=1\), form the
holomorphic line map
\begin{equation}
                         H=B_\lambda^xA_\lambda^y.
\label{iv:k38:eq:IM.16}
\end{equation}
Negative powers are allowed because both maps are invertible in
this cap. Their exact norm and commutativity prove
\begin{equation}
 H^m=B_\lambda^{mx+ny}=B_\lambda,\qquad
 H^n A_\lambda^{-1}
        =(B_\lambda^nA_\lambda^{-m})^x=1.
\label{iv:k38:eq:IM.17}
\end{equation}
Consequently their action group is \(\langle H\rangle\).

The sphere cap's component action is transitive, as established by
the integral cap constructions. Since the group is generated by \(H\),
that generator cycles all \(\rho\) normalization components. Choose
fixed trivializations of their degree-zero lines and label the
components in this cyclic order. On them the maps have form
\begin{equation}
 (z,V,j)\longmapsto
        (h_j(z),c_j\lambda^{1/m}V,j+1).
\label{iv:k38:eq:IM.18}
\end{equation}
The source maps \(h_j\) are Möbius transformations, independent
of \(\lambda\). The coefficients \(c_j\) are constant in
\(z\): an invertible map between the two trivial lines on compact
\(\mathbb P^1\) is a nowhere-zero holomorphic function on that
curve. The exponent is exactly
\(x+yn/m=1/m\). The constants are the coefficients of the fixed line lifts, including
the finite character and singular-line gluing.

The stabilizer of one component is \(\langle H^\rho\rangle\).
Its quotient is therefore the explicit surface
\begin{equation}
  \widetilde S_i=
  (\mathbb P^1\times\mathbb C^*)/\langle
       (z,V)\longmapsto(h(z),c_i\lambda^{\rho/m}V)
                                      \rangle .
\label{iv:k38:eq:IM.19}
\end{equation}
This is the normalization of the reduced cap support. To check the
map, take the normalization of the root central curve and pull back its line. The
resulting finite map is equivariant for the action in \cref{iv:k38:eq:IM.16}. For sufficiently
small \(|\lambda|\), \(H^\rho\) strictly contracts the line norm,
so its action is free and properly discontinuous. Quotienting the
finite equivariant map, using compact fundamental annuli, gives a
finite map from the surface in \cref{iv:k38:eq:IM.19} to the central support. It is
birational because it is an isomorphism over the smooth locus of
the root central curve. The source is normal, so the finite map is
its normalization. This establishes the quotient arrow, including
the cuspidal type II and the multiple-intersection type III/IV
central curves.

The projection \([(z,V)]\mapsto[V]\) makes the surface in \cref{iv:k38:eq:IM.19} a
holomorphic \(\mathbb P^1\)-bundle over
\begin{equation}
            E_{Q_i}=\mathbb C^*/Q_i^{\mathbb Z},
            \qquad Q_i=c_i\lambda^{\rho/m}.
\label{iv:k38:eq:IM.20}
\end{equation}
All holomorphic one-forms come from this elliptic curve, because
they vanish along the \(\mathbb P^1\) fibres. The homotopy exact
sequence of the displayed locally trivial bundle gives an
isomorphism on fundamental groups. Thus its full integration
lattice, and its Albanese curve, are exactly those of the elliptic curve in \cref{iv:k38:eq:IM.20}.

For the quadratic \(I_1^*\) cap, \(\rho=m=2\). Here \(B\) preserves
the two components while \(A\) exchanges them; the generator in \cref{iv:k38:eq:IM.17} still
cycles them and gives \(Q_i=c_i\lambda\). This cap imposes
no scalar-cover factor on its own. The reduced III and IV root
progressions have \(\gcd(m,\rho)=1\); they retain the full factor
\(m\). The type II normalization has \(\rho=1\).

\paragraph{The scalar winding subgroup}\label{iv:k38:part:winding}

For a small nonzero Tate coordinate we have
\(j(Q)=Q^{-1}+744+O(Q)\), in the Tate coordinate of \SeriesRef{night:P3K.36} and \cref{iv:correction:P3K.36}. For any root of unity \(\zeta\ne1\),
\begin{equation}
      Q\bigl(j(Q)-j(\zeta Q)\bigr)
                         \longrightarrow1-\zeta^{-1}\ne0.
\label{iv:k38:eq:IM.21}
\end{equation}
There are only finitely many phase ratios for each fixed cap and
finitely many caps. We shrink the scalar disc once so that all the
nontrivial differences in \cref{iv:k38:eq:IM.21} are nonzero there.

After scalar winding \(N\), the formula in \cref{iv:k38:eq:IM.14} multiplies \(Q_i\)
by \(e^{2\pi iN\nu_i/m_i}\) at a good cap, and the formula in \cref{iv:k38:eq:IM.20}
multiplies it by \(e^{2\pi iN\rho_i/m_i}\) at a reduced cap. An
endpoint biholomorphism would give an isomorphism of the intrinsic
Albanese curves in \hyperref[iv:k38:part:fibres]{the intrinsic-fibration argument}, so it would make their \(j\)-invariants
equal. \Cref{iv:k38:eq:IM.21} therefore forces, respectively,
\begin{equation}
 m_i\mid N\nu_i,
 \qquad m_i\mid N\rho_i.
\label{iv:k38:eq:IM.22}
\end{equation}
Thus the exact local necessary denominators are
\begin{equation}
 d_i=\frac{m_i}{\gcd(m_i,\nu_i)}\quad\hbox{for a good root},
 \qquad
 d_i=\frac{m_i}{\gcd(m_i,\rho_i)}\quad\hbox{for a reduced root}.
\label{iv:k38:eq:IM.23}
\end{equation}
Each \(d_i\) divides \(m_i\), so distinct \(d_i\) are coprime.
The combined necessary winding is their product.

The root cases give the following values of \(m_i/d_i\):

\begin{longtable}[]{@{}llr@{}}
\toprule\noalign{}
Root type & Central datum & Factor \(m_i/d_i\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Good III or III* & \(\nu_i=2/\gcd(2,a)\) & \(\nu_i\) \\
Good IV or IV* & \(\nu_i=3/\gcd(3,a)\) & \(\nu_i\) \\
Good II & \(\nu_i=1\) & 1 \\
Reduced III, orders \(4j+1\) or \(4j+3\) & \(\rho_i=2\) & 1 \\
Reduced IV, orders \(3j+1\) or \(3j+2\) & \(\rho_i=3\) & 1 \\
Reduced II & \(\rho_i=1\) & 1 \\
Quadratic \(I_1^*\) root \(I_2\) & \(m_i=\rho_i=2\) & 2 \\
Absent or order-one slot & marked cap & 1 \\
\end{longtable}

In every nonempty branch of \cref{iv:correction:P3F.53}, the product
of these factors is \(b\). The complete table below follows by
computing \(\gcd(m_i,\nu_i)\) or \(\gcd(m_i,\rho_i)\) on the residue
classes modulo the corresponding point order or component count.
Consequently
\begin{equation}
                       \prod_i d_i=M/b.
\label{iv:k38:eq:IM.24}
\end{equation}
This proves the necessity in \cref{iv:k38:eq:IM.2}. The quotient of \cref{iv:correction:P3K.35} proves sufficiency for
every stated order-one clutch and fan. Pulling that family back by
\(w\mapsto w^q\), or reversing the continuation direction,
gives the endpoint identifications for every integer multiple.

\paragraph{The component-supported line}\label{iv:k38:part:component}

The good \(IV^*\) root of \SeriesRef{night:P3F.26} has central line
\(\mathcal O(G'_0-O)\), where \(G'_0\) is a nonzero
three-torsion point. The cap order is \(m=3k\). The component divisor lies over the disjoint \(I_2\) fibre. Its
canonical section trivializes its restriction to the \(IV^*\) root
neighbourhood, so the restriction map identifies this line with the
displayed central Picard line. \hyperref[iv:k38:part:good-cap]{The good-cap calculation} therefore
has \(\nu=3\). Its intrinsic Albanese Tate parameter has exponent
\(3/m=1/k\).

In the covector marking of \SeriesRef{night:P3F.26}, invariant covectors are
\(\psi\) and \(h=-w+3\delta\). In the coherent central period
matrix
\[
 \Pi=[(-3\mu,\beta),(-\tau_E,-\mu),(1,0),(0,1)],
 \qquad \tau_E^2-3\tau_E+3=0,\quad \mu=\tau_E/3,
\]
the invariant holomorphic form is \(-da+3db\). Its period row
is \(h+T\psi\), where
\[
 T=3\beta+\tau_E,
 \qquad \beta=\frac{\log\lambda}{2\pi i}+c_0.
\]
The affine vector
\(n(e_\gamma-e_u)+d_\delta\delta\) adds
\((nT+3d_\delta)/m\). For \(n=\pm1\), the complete period
lattice is
\begin{equation}
 \mathbb Z+\mathbb Z\frac{T+3nd_\delta}{m}.
\label{iv:k38:eq:IM.25}
\end{equation}
Indeed the added period is \(n\) times the displayed second
generator, and \(T\) differs from \(m\) times that generator
by the integer \(3nd_\delta\). The generator \(h\) gives the
primitive real period one. Thus the fixed delta term and either norm sign enter the constant in
\begin{equation}
                        Q_i=c_i\lambda^{1/k}.
\label{iv:k38:eq:IM.26}
\end{equation}
The algebraic-reduction argument of \hyperref[iv:k38:part:fibres]{the intrinsic-fibration argument} applies to these
spheres as well. Their unique nontrivial multiple fibre has
order \(3k\), so every endpoint map preserves it. \Cref{iv:k38:eq:IM.21}
forces \(k\mid N\). \Cref{iv:correction:P3K.37} gives the quotient \(\lambda=w^k\),
which attains this minimum.

\paragraph{The complete winding table}\label{iv:k38:part:table}

For each good root, multiply the central point by \(a\) and compute
its order using \cref{iv:k38:eq:IM.7}. For each reduced root, count the normalization
components. The gcd formulas in \cref{iv:k38:eq:IM.23}, evaluated on the residue classes
modulo these integers, give the denominators in the following table.
Their products equal \(M/b\) in all thirty branches. The good
\(III^*\)/good \(II\) case has two even cap orders, which contradicts
the required coprimality.

The parameters satisfy the positivity bounds, coprimality conditions,
signed norm equations and finite-character conditions of
\cref{iv:correction:P3F.53}. The two denominators correspond in order
to its two cap slots; a one denotes an absent or unconstraining slot.

\begin{longtable}{@{}p{0.29\linewidth}p{0.13\linewidth}p{0.25\linewidth}p{0.25\linewidth}@{}}
\toprule
Source profile & \((a,b)\) & Cap denominators & Minimum winding \\
\midrule
\endhead
\bottomrule
\endlastfoot
\(III^*+3I_{1}\) & (1,2) & \(2 l\), \(1\) & \(2 l\) \\
\(III^*+3I_{1}\) & (2,1) & \(4 l + 3\), \(1\) & \(4 l + 3\) \\
\(III^*+II+I_{1}\) & (1,2) & \(2 l\), \(6 k + 1\) & \(2 l \left(6 k + 1\right)\) \\
\(III^*+II+I_{1}\) & (2,1) & \(4 l + 3\), \(6 k + 1\) & \(\left(6 k + 1\right) \left(4 l + 3\right)\) \\
\(III^*+II+I_{1}\) & (2,1) & \(4 l + 3\), \(6 k\) & \(6 k \left(4 l + 3\right)\) \\
\(I_{8}+4I_{1}\) & (8,1) & \(1\), \(1\) & \(1\) \\
\(I_{8}+II+2I_{1}\) & (8,1) & \(6 l + 1\), \(1\) & \(6 l + 1\) \\
\(I_{8}+II+2I_{1}\) & (8,1) & \(6 l\), \(1\) & \(6 l\) \\
\(I_{7}+I_{2}+3I_{1}\) & (14,1) & \(1\), \(1\) & \(1\) \\
\(I_{7}+I_{2}+II+I_{1}\) & (14,1) & \(6 l + 1\), \(1\) & \(6 l + 1\) \\
\(I_{7}+I_{2}+II+I_{1}\) & (14,1) & \(6 l\), \(1\) & \(6 l\) \\
\(I_{7}+III+2I_{1}\) & (7,2) & \(2 l\), \(1\) & \(2 l\) \\
\(I_{7}+III+2I_{1}\) & (14,1) & \(4 l + 1\), \(1\) & \(4 l + 1\) \\
\(IV^*+I_{2}+2I_{1}\) & (2,3) & \(l\), \(1\) & \(l\) \\
\(IV^*+I_{2}+2I_{1}\) & (6,1) & \(3 l + 2\), \(1\) & \(3 l + 2\) \\
\(IV^*+III+I_{1}\) & (1,6) & \(l\), \(2 k\) & \(2 k l\) \\
\(IV^*+III+I_{1}\) & (2,3) & \(l\), \(4 k + 1\) & \(l \left(4 k + 1\right)\) \\
\(IV^*+III+I_{1}\) & (3,2) & \(3 l + 2\), \(2 k\) & \(2 k \left(3 l + 2\right)\) \\
\(IV^*+III+I_{1}\) & (6,1) & \(3 l + 2\), \(4 k + 1\) & \(\left(4 k + 1\right) \left(3 l + 2\right)\) \\
\(I_{1}^*+I_{3}+2I_{1}\) & (6,2) & \(1\), \(1\) & \(1\) \\
\(I_{1}^*+IV+I_{1}\) & (2,6) & \(1\), \(k\) & \(k\) \\
\(I_{1}^*+IV+I_{1}\) & (6,2) & \(1\), \(6 l + 1\) & \(6 l + 1\) \\
\(I_{5}+I_{4}+3I_{1}\) & (20,1) & \(1\), \(1\) & \(1\) \\
\(I_{5}+I_{4}+II+I_{1}\) & (20,1) & \(6 l + 1\), \(1\) & \(6 l + 1\) \\
\(I_{5}+I_{4}+II+I_{1}\) & (20,1) & \(6 l\), \(1\) & \(6 l\) \\
\(I_{5}+I_{3}+I_{2}+2I_{1}\) & (30,1) & \(1\), \(1\) & \(1\) \\
\(I_{5}+I_{3}+III+I_{1}\) & (15,2) & \(2 l\), \(1\) & \(2 l\) \\
\(I_{5}+I_{3}+III+I_{1}\) & (30,1) & \(4 l + 1\), \(1\) & \(4 l + 1\) \\
\(I_{5}+IV+I_{2}+I_{1}\) & (10,3) & \(l\), \(1\) & \(l\) \\
\(I_{5}+IV+I_{2}+I_{1}\) & (30,1) & \(3 l + 1\), \(1\) & \(3 l + 1\) \\
\end{longtable}

\end{proof}

\subsection{The selected-cusp characteristic pair}\label{iv:subunit:k42}
\begin{theorem}[Selected-cusp characteristic pair]\hypertarget{tag-02UN}{}\label{night:P3K.42}
\StatementRecord{night:P3K.42}{proved}{02UN}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.55}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{iv:correction:P3K.40}, \SeriesRef{night:P3K.68}}

Consider the positive selected-cusp source loop of \cref{night:P3F.54,night:P3F.56},
with fixed sufficiently small scalar, the \(III^*\) cap, the unmodified
coalescing finite pair and the initial physical \(\delta\)-edge fan. Its parameter is one positive
\(\rho\)-loop, where \(a(u)=\rho^2\), with the double
source closure and Cox normal product of \cref{night:P3F.56}. In Jin's endpoint
and physical nonzero-vector-line conventions its characteristic pair and
first-resolution relative coordinates are
\[
       (k_M,\ell_M)=(-6,0),\qquad(k_U,\ell_U)=(6,0),\qquad
       (m_{\rm rel},n_{\rm rel},s)=(0,-6,-1).
\]
The framed local surgery has pair \((5,-4)\). The capped
normal sphere bundle in its source-family bordism has pair
\((1,4)\). Their oriented sum gives the meridian-one \(U\) pair. The physical line
\(M=U^{-1}\) is its Hermitian dual and gives the displayed negative pair.
The physical Hopf transfer is the map of \cref{night:P3K.68}.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The framed Seifert surgery}\phantomsection\label{iv:k42:part:local-surgery}

Let \(e:S^3\hookrightarrow S^6\) be the lifted link of \cref{night:P3F.55}.
Its projection is the immersion of complex Smale length two, and its
third normal field is the increasing height direction. Fix the
first normal field in the oriented complex normal plane of the
projection, and complete the frame \((\nu _1,\nu _2,\nu _3)\) with
that height field. Normalizing and applying Gram--Schmidt uses a
positive triangular homotopy. This homotopy identifies the projection-normal plus height framing
with its orthonormal frame.

Takase \cite[Corollary~2.15, p.~5, arXiv v1]{Takase2005} supplies a Seifert embedding
\(V\hookrightarrow S^6\) with outward boundary normal \(\nu _1\).
His proof of Theorem~3.2 \cite[Theorem~3.2, proof on p.~7; Remark~3.7, p.~6, arXiv v1]{Takase2005} identifies the singular
projection Euler number with the normal Euler square and gives
\begin{equation}
              2\omega=3\sigma(V)+e(\nu V)^2.
\label{iv:k42:eq:SP.2}
\end{equation}
The invariant and generator comparison in the Seifert-surface argument
of \cref{night:P3F.55} fixes the convention in \cref{iv:k42:eq:SP.2}: the punctured
Kummer test has signature \(-16\) and Smale invariant \(-24\)
in both conventions. Hence the local projection has
\(\omega=-2\). The same comparison gives
\begin{equation}
             8H(e)=e(\nu V)^2-\sigma(V),\qquad H(e)=1.
\label{iv:k42:eq:SP.3}
\end{equation}
Solving these two displayed equalities gives
\begin{equation}
                    e(\nu V)^2=5,\qquad \sigma(V)=-3.
\label{iv:k42:eq:SP.4}
\end{equation}

Form the framed surgery manifold
\[
 N_e=(S^6\setminus\operatorname{int}(S^3\times D^3))
                  \cup(D^4\times S^2)
\]
using the preceding normal frame. Along the Seifert collar,
the vector from its boundary into \(V\) is \(-\nu _1\).
Consequently the truncated Seifert surface has boundary
\(S^3\times\{-\nu _1\}\), and caps by the constant section
\(D^4\times\{-\nu _1\}\). Denote this closed four-manifold by
\(\widehat V\).

Here are the orientations of this cap. Write the ambient orientation
near the knot as
\(\Omega_{S^3}\wedge dn_1\wedge dn_2\wedge dn_3\).
The Seifert orientation is
\(dn_1\wedge\Omega_{S^3}\), so its oriented normal two-plane is
\(-dn_2\wedge dn_3\). At \(-\nu _1\), the outward-first
orientation of the normal meridian sphere is also
\(-dn_2\wedge dn_3\). The boundary of the knot complement is
\(+\Omega_{S^3}\wedge\Omega_{S^2}\); the surgery cap therefore
has orientation \(-\Omega_{D^4}\wedge\Omega_{S^2}\).
The cap of \(\widehat V\) has orientation \(-\Omega_{D^4}\).
Thus its oriented normal plane is exactly the positive meridian
plane, so the normal Euler class has the positive meridian convention.

Let \(x=x_U\) be the meridian class with integral one on this sphere.
This is the Thom line; the physical nonzero-vector line is its
Hermitian dual, through the coefficient and cap maps below.
The Mayer--Vietoris map in degree two identifies the boundary
\(H_2(S^3\times S^2)=\mathbb Z\) with the meridian summands in
both pieces; it gives \(H^2(N_e)=\mathbb Zx\). In degree four,
the connecting map identifies \([\widehat V]\) with the oriented
boundary \([S^3]\). The normal-plane calculation above therefore
gives the duality identity
\begin{equation}
       \operatorname{PD}_{N_e}(x)=[\widehat V],\qquad
       x|_{\widehat V}=e(\nu\widehat V).
\label{iv:k42:eq:SP.5}
\end{equation}
The cap frame is constant. Its Euler square is the relative square
in \cref{iv:k42:eq:SP.4}, and capping by a four-ball leaves the signature unchanged.
Restriction of the ambient tangent bundle to this embedded cycle is
\(T\widehat V\oplus\nu\widehat V\). It follows directly that
\begin{equation}
 \begin{aligned}
 k(N_e)&=\int_{N_e}x^3=\int_{\widehat V}e(\nu\widehat V)^2=5,\\
 \ell(N_e)&=\int_{N_e}p_1(TN_e)x
       =3\sigma(\widehat V)+e(\nu\widehat V)^2=-4.
 \end{aligned}
\label{iv:k42:eq:SP.6}
\end{equation}
The Thom restriction identifies both characteristic pairings with
the displayed Euler-square and signature expressions.

\paragraph{The Cartier-to-Cox coordinate map}\phantomsection\label{iv:k42:part:cartier-cox}

Use the normalization and branch notation of \cref{night:P3F.56}:
\[
 N=\mathbf P^1_s\times D_\rho,\quad
 x=s-\rho,\quad y=s+\rho,\quad Z=x/y,\quad
 D_+=(x=0),\quad D_-=(y=0).
\]
Remove the inner four-ball to obtain \(W\). The determinant
normal isomorphism of \cref{night:P3F.56} is
\begin{equation}
 L=\mathcal O(-D_+-D_-),\qquad
 E=\mathcal O(D_+)\oplus\mathcal O(-D_-),\qquad
 \operatorname{ad}E=\mathbb R_\gamma\oplus L_{\mathbb R}.
\label{iv:k42:eq:SP.7}
\end{equation}
The determinant trivialization is multiplication by \(x/y\).
In the finite \((s,\rho)\) ball, the Cartier frames of \(E\) are
\((1/x,y)\); their determinant is \(y/x\), so the stated
trivialization sends their wedge to one. These are nonvanishing
frames of the indicated line bundles even on the corresponding
divisors.

The morphism \(r=[x:y]:W\to\mathbf P^1\) identifies \(E\)
with \(r^*(\mathcal O(1)\oplus\mathcal O(-1))\). On the chart
\(y\ne0\), the coefficient arrow from the Cartier frames to the
standard dual-tautological and tautological frames is exactly
\begin{equation}
                         \operatorname{diag}(1/y,y).
\label{iv:k42:eq:SP.8}
\end{equation}
Indeed the first pulled-back divisor frame is \(y/x\), and the
second divisor is absent from this chart. \Cref{iv:k42:eq:SP.8} follows by
expressing \(1/x\) and \(y\) in those frames. The corresponding
equation on \(x\ne0\) agrees on the overlap.

The positive-weight spinor coefficients are
\((\overline{c_0},c_1)\), while the right-complex Cox coefficients are
\((c_0,\overline{c_1})\). Put \(Y=y/|y|\). The full coefficient map
from \cref{iv:k42:eq:SP.8} is therefore
\[
 (\overline{c_0},c_1)=\operatorname{diag}(\overline Y,Y)(a,b),
 \qquad (c_0,\overline{c_1})
      =\operatorname{diag}(Y,\overline Y)(\overline a,\overline b).
\]
Multiplication by \((1+jZ)/\sqrt{1+|Z|^2}\), with these phase factors,
gives the
anti-linear arrow
\begin{equation}
 (a,b)\longmapsto g(x,y)\overline{(a,b)},\qquad
 g(x,y)=\frac1{\sqrt{|x|^2+|y|^2}}
 \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}.
\label{iv:k42:eq:SP.9}
\end{equation}
Its inverse is \(w\mapsto\overline{g^*w}\), since \(g^*g=gg^*=1\).
It intertwines the positive scalar action on the spinor with the
physical negative right scalar on the Cox quaternion. 

Use \hyperref[iv:k68:part:spinor-map]{the spinor and adjoint cap map} of \cref{night:P3K.68}.
For \(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
and every SU(2) transition, \(\overline g=JgJ^{-1}\). Thus the
global anti-linear map \(Q=J^{-1}C\), where
\(C(a,b)=(\overline a,\overline b)\),
\begin{equation}
 Q(a,b)=(\overline b,-\overline a),\qquad
 Q(e^{i\theta}v)=e^{-i\theta}Q(v),
\label{iv:k42:eq:SP.10}
\end{equation}
commutes with all clutches and has inverse \(-Q\), since \(Q^2=-1\).
It has real four-dimensional determinant
one, while its adjoint is the antipodal map of the real normal
three-plane, of determinant minus one. The adjoint map extends
over both normal three-discs by minus the identity; \(Q\) itself
extends over the spinor four-discs by its displayed real-linear map. For the determinant pairing \(\varepsilon\), the line map
\(T(z)(v)=\varepsilon(z,v)\) satisfies
\(T(Qv/\|v\|^2)=D_M(v)\), carrying this map to the Hermitian dual.
That associated-line map acts on both cap collars
and inverts each extending scalar gauge pointwise. The conjugated complex clutch has the same second
Chern number, since conjugation by \(J\) is a constant bundle map.

Use \hyperref[iv:k68:part:hermitian-dual]{the Hermitian dual map} and \hyperref[iv:k68:part:hopf-orientation]{its oriented Hopf transfer} of \cref{night:P3K.68}.
The physical meridian sign follows in the chart of \cref{night:P3F.9}
\((x,v,z)\), with \(y=vz\), weights \((0,-1,+1)\), and
\(b=(|z|^2-|v|^2)/2\). Its positive spinor is
\((\overline v,z)\). At \(v=1,z=0\), the projective coordinate
\(z/\overline v\) has the complex orientation of \(y\), while
the outward raw normal sphere at \(b<0\) has its negative. The
physical circle-first normal orientation is the negative raw
orientation. Thus the physical spinor projective sphere has that
physical normal orientation. Its physical nonzero-vector line is
tautological, with Chern number minus one. The meridian-one Thom
line \(U\) is its Hermitian dual, and \(U=M^{-1}\) on the source page.

The inner projection-normal frame is the Cartier frame used here,
up to an extending gauge. Write \((X,Y_{\rm src},\rho)\) for the
ambient source coordinates of \cref{night:P3F.56}. Its height and
normalization map are
\[
 q=\frac{Y_{\rm src}^2-X^2(X+\rho^2)}{X+u(\rho)},\qquad
 f(s,\rho)=\bigl(s^2-\rho^2,s(s^2-\rho^2),\rho\bigr).
\]
In the ambient cotangent bundle restricted along \(f\), the nonzero
normal covector is
\begin{equation}
       (3s^2-\rho^2)\,dX-2s\,dY_{\rm src}
                          +2\rho(s^2-\rho^2)\,d\rho .
\label{iv:k42:eq:SP.11}
\end{equation}
The determinant exact sequence identifies its normal quotient with
the canonical line of the normalization. The ratio of this line
identification and the Cartier identification is a holomorphic unit
on the punctured finite ball. Hartogs extension extends it to the
ball, and a holomorphic function in two variables cannot have its
only zero at the origin. Its extension is therefore a unit. The
resulting real two-plane frame comparison extends over the inner
four-ball. Adding the height line and the explicit triangular
graph-normal shear identifies this frame with the projection-normal
plus height frame of the Seifert surgery.

The normal-coordinate unit can also be checked directly in both
fixed-edge charts. The normalization satisfies \(f^*X=xy\) and
\(f^*Y_{\rm src}=sxy\), where \(x=s-\rho\) and \(y=s+\rho\).
Differentiating the displayed source equation in
\((X,Y_{\rm src},\rho)\) and restricting its coefficients along
\(f\) gives
\begin{equation}
 dq=-\frac{xy}{xy+u(\rho)}\,n,
 \qquad n\text{ is the covector in \cref{iv:k42:eq:SP.11}}.
\label{iv:k42:eq:SP.11a}
\end{equation}
The first Cox chart has \(q=Zc_0c_1\), and the second has
\(q=Z^{-1}c'_0c'_1\), with \(c'_i=Zc_i\). Their quotient
complex normal coordinates consequently satisfy, on the fixed curve,
\begin{equation}
 \begin{aligned}
 d(c_0c_1)&=-\frac{y^2}{xy+u(\rho)}\,n,\\
 d(c'_0c'_1)&=-\frac{x^2}{xy+u(\rho)}\,n.
 \end{aligned}
\label{iv:k42:eq:SP.11b}
\end{equation}
These are exactly the two Hom arrows of \cref{iv:k42:eq:SP.8}, multiplied by the
same explicit unit \(-1/(xy+u(\rho))\). Since \(u(0)=u_*\ne0\),
it has an analytic logarithm and square root on the finite inner
ball. Its spinor adjustment therefore extends over that ball. This
identifies the normal frames and their line transition by a map
that extends over the inner ball.

There is also an exact check on the separate normal factors. Once
their product has been matched by \cref{iv:k42:eq:SP.11b}, any remaining
weight-preserving linear normal gauge has the form
\((c_0,c_1)\mapsto(\zeta c_0,\zeta^{-1}c_1)\). Remove its positive
modulus by the equivariant positive rescaling. For its unitary
phase, both right-complex spinor coordinates are multiplied by
\(\zeta/|\zeta|\); hence
\begin{equation}
                  q_H\longmapsto q_H\,\zeta/|\zeta|.
\label{iv:k42:eq:SP.11c}
\end{equation}
This is the physical circle action, and its adjoint Hopf normal
coordinate is fixed, so the gauge induces the identity on the
adjoint normal bundle. Its parameter winding extends over
\(D^3\times S^1\), whose restriction map on \(H^1\) is an
isomorphism. This extension carries the full circle-line gauge.

\paragraph{The product map on the outer cap}\phantomsection\label{iv:k42:part:outer-cap}

The outer coordinate change of \cref{night:P3F.56} is
\begin{equation}
 A_\rho=\begin{pmatrix}1&-\rho\\1&\rho\end{pmatrix},
 \qquad
 \mathcal B_\rho(P)=
       \frac{A_\rho P A_\rho^*}{\operatorname{tr}(A_\rho P A_\rho^*)}.
\label{iv:k42:eq:SP.12}
\end{equation}
Here the closed three-ball is the positive semidefinite Hermitian
matrices of trace one. Its boundary consists of rank-one matrices.
On the parameter circle \(\rho\ne0\), its inverse is
\begin{equation}
 A_\rho^{-1}=\frac1{2\rho}
       \begin{pmatrix}\rho&\rho\\-1&1\end{pmatrix},\qquad
 \mathcal B_\rho^{-1}(P)=
 \frac{A_\rho^{-1}P(A_\rho^{-1})^*}
      {\operatorname{tr}(A_\rho^{-1}P(A_\rho^{-1})^*)}.
\label{iv:k42:eq:outer-inverse}
\end{equation}
Both congruence maps preserve positive semidefiniteness and rank, and
their traces are positive on the trace-one ball. Their compositions
are the identity, so they give periodic diffeomorphisms of the whole
ball. On its rank-one boundary the forward map is \(r\). The product
extension on the surgery collar is given below.

The source and cap maps of \cref{iv:correction:P3K.40} use the
first-resolution product collar constructed in \cref{night:P3F.56}:
\((h,q_H)\), where \(h\) is the base sphere coordinate and
\(q_H=(1+jZ)(c_0+j\overline{c_1})\) is the normalized Cox quaternion. The physical circle acts by
\(q_H\mapsto q_H e^{-i\theta}\). Thus on the normal sphere
cover the exact outer cap map is
\begin{equation}
 (P,q_H,\rho)\longmapsto
                  (\mathcal B_\rho(P),q_H,\rho)
 \quad\text{on }D^3\times S^3\times S^1.
\label{iv:k42:eq:SP.13}
\end{equation}
It is a periodic diffeomorphism, is equivariant for that same circle,
and restricts to the base-coordinate change on the boundary.
Its quotient is
\((\mathcal B_\rho,\operatorname{Id}_{S^2})\). It therefore
extends both the Cox normal frame and the meridian circle
line over the product cap. This is the product surgery
collar of \cref{night:P3F.56}: its second factor is the Hopf normal
sphere, and \cref{iv:k42:eq:SP.13} holds that factor, with its orientation, fixed.

In particular \cref{iv:k42:eq:SP.13} keeps the full determinant winding. For
clarity the exact determinant discrepancy can be written down.
The Hom arrow induced by \cref{iv:k42:eq:SP.8} takes the Cartier frame \(xy\)
of \(L\) to \(y^2\) times the standard \(\mathcal O(-2)\)
frame. The canonical identification uses the relative cotangent
line \(\Omega^1_{N/D_\rho}\). On \(N\) the full differential satisfies
\(y^2dZ=2\rho\,ds-2s\,d\rho\); its image in that relative line is
\begin{equation}
                  y^2\,dZ=2\rho\,ds.
\label{iv:k42:eq:SP.14}
\end{equation}
Thus the Cox arrow has the factor
\(\det A_\rho=2\rho\) relative to the cotangent inverse.
Its winding is one. This factor occurs in the Cartier-to-Cox
coordinate matrix in \cref{iv:k42:eq:SP.9}, and hence in the clutch computed below.

The source and cap charts of \cref{night:P3F.56,iv:correction:P3K.40}
identify the coordinates in \cref{iv:k42:eq:SP.13}. Their period comparison
contains the winding \(-6\) of \(q_T/q\).
\Crefrange{iv:k42:eq:SP.11a}{iv:k42:eq:SP.11b} use the physical \(q\) in those
charts; the nonzero factor \(q_T/q\) remains in the period
identification of the adjacent cell. The source and line unit
gauges of \cref{night:P3F.56} extend over
the full source disc. Their displayed logarithms give extending
isotopies on the same normal collar. The induced isotopies of its
boundary extend over the product cap by extending their invariant
vector fields with a collar cutoff; averaging preserves the
physical circle action. These extending isotopies carry the gauges in \cref{iv:k42:eq:SP.13} on the same
framed product cap.

\paragraph{The relative Chern number and the normal sphere bundle}\phantomsection\label{iv:k42:part:normal-chern}

Cap \(W\) by the inner four-ball in its projection-normal frame
and the outer \(D^3\times S^1\) in its Cox frame. The
resulting base and spinor bundle will be denoted by
\(\overline W\) and \(\overline E\). The base orientation is
\begin{equation}
 \overline W=(S^2\times D^2)\cup(D^3\times S^1)
                      =\partial(D^3\times D^2).
\label{iv:k42:eq:SP.15}
\end{equation}
The first piece has its complex orientation, and the second has
minus its displayed product orientation. Thus the boundary of the
outer cap is the negative of
\(K=\mathbf P^1\times S^1\), with \(K\) oriented as the
boundary of \(N\).

Use the conjugate spinor on the inner ball, with its conjugate Cartier
frame, and the right-complex Cox frame on the outer cap.
After the global anti-linear map in \cref{iv:k42:eq:SP.10}, the coefficient arrow is
the complex-linear matrix \(g\) in \cref{iv:k42:eq:SP.9}. The \(J\) conjugacy
identifies its second Chern number with that of \(E\).
The resulting bundle extends across the inner ball and is a trivial
\(SU(2)\) bundle over \(N\simeq S^2\). Choose a global frame
agreeing there with the Cartier frame. Such agreement can be made
on the ball because the difference of two extending frames is
itself an extending gauge. Compare this frame with the Cox frame on
\(W\). On the inner boundary its complex-linear coordinate matrix after
that conjugation is the matrix \(g\) in \cref{iv:k42:eq:SP.9}.
Since this comparison extends over \(W\), its degree on the outer
boundary \(K\) is the same as its degree on the inner sphere in
its positive complex-domain orientation.

We calculate that degree with its precise trace convention. The
first column of \(g\) in \cref{iv:k42:eq:SP.9} is
\((y,x)/\sqrt{|x|^2+|y|^2}\). The map
\((s,\rho)\mapsto(y,x)\) is complex linear with nonzero
determinant \(-2\). Hence its normalized boundary map has degree
one for the complex first-column orientation. At the identity the
positive tangent matrices in that orientation are
\begin{equation}
 I=\begin{pmatrix}i&0\\0&-i\end{pmatrix},\quad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 K_0=\begin{pmatrix}0&i\\i&0\end{pmatrix}.
\label{iv:k42:eq:SP.16}
\end{equation}
They satisfy \(IJ=-K_0\) and \(\operatorname{tr}(IJK_0)=2\).
Consequently the right Maurer--Cartan form has
\begin{equation}
           \int_K\operatorname{tr}(dg\,g^{-1})^3=24\pi^2.
\label{iv:k42:eq:SP.17}
\end{equation}
This fixes the trace sign in the complex first-column orientation.

\Cref{iv:k42:eq:SP.9} is a coordinate arrow from the frame on \(N\) to
the cap frame. A connection that is zero in the first frame is
therefore \(-dg\,g^{-1}\) in the latter frame near their boundary.
Writing \(\omega=dg\,g^{-1}\), we have
\(d\omega=\omega^2\) and
\[
 \operatorname{tr}\bigl((-\omega)d(-\omega)
                    +\tfrac23(-\omega)^3\bigr)
                    =\tfrac13\operatorname{tr}(\omega^3).
\]
Extend this connection into the cap with a collar cutoff. Stokes'
formula and its negative boundary orientation give the clutch number
\begin{equation}
 \begin{aligned}
 c_2(\overline E)[\overline W]
    &=\frac1{8\pi^2}\int_{\text{cap}}\operatorname{tr}(F^2)\\
    &=-\frac1{24\pi^2}
                       \int_K\operatorname{tr}(dg\,g^{-1})^3=-1.
 \end{aligned}
\label{iv:k42:eq:SP.18}
\end{equation}
For the adjoint bundle,
\(p_1(\operatorname{ad}\overline E)=-4c_2(\overline E)\).
This identity follows directly on the diagonal circle: the spinor
has Chern roots \(a,-a\), and the nontrivial real adjoint plane has
Euler class \(2a\). Therefore
\begin{equation}
             p_1(\operatorname{ad}\overline E)[S^4]=4.
\label{iv:k42:eq:SP.19}
\end{equation}

Let \(B=S(\operatorname{ad}\overline E)\to S^4\), with the
positive Hopf meridian class \(x\) from \cref{night:P3F.56}. Its determinant
class is zero, so the oriented vertical tangent Euler class is
\(e_v=2x\). The exact splitting
\(T_vB\oplus\mathbb R\cong\pi^*(\operatorname{ad}\overline E)\)
gives \(4x^2=\pi^*p_1(\operatorname{ad}\overline E)\).
Since \(\pi_*x=1\) and \(p_1(TS^4)=0\), we obtain
\begin{equation}
                         (k(B),\ell(B))=(1,4).
\label{iv:k42:eq:SP.20}
\end{equation}
Its characteristic index is \((4k(B)-\ell(B))/24=0\).

\paragraph{The physical line and the source return}\phantomsection\label{iv:k42:part:physical-return}

The base orientation is the complex orientation on \(W\). In the
normal coordinates of \cref{night:P3F.9} the ambient orbit orientation is
\(-\Omega_{\rm source}\wedge d\gamma\), and the physical normal
orientation is \(-d\gamma\wedge\Omega_L\). The anti-linear map in
\cref{iv:k42:eq:SP.10} supplies the normal reflection between the coefficient
frames. Its extensions over the inner \(D^4\) and outer
\(D^3\times S^1\) caps carry the dual circle character and every
boundary gauge.
In particular the meridian-one line \(U\) extends through both product
surgery collars with exactly the line used in \cref{iv:k42:eq:SP.5} and \cref{iv:k42:eq:SP.20}.

The outward boundary of the seven-dimensional quotient bordism is
\(-P_f\sqcup-N_e\sqcup-B\): the first sign is the five-dimensional
orbit followed by the outward parameter radial coordinate, and each
inner sign is the outward boundary of a removed normal disc. Thus
Stokes for \(U\) gives
\[
 (k_U,\ell_U)(P_f)=-(5,-4)-(1,4).
\]
The physical family is Jin's mapping torus for the inverse return;
reversing that parameter gives
\begin{equation}
                (k_U,\ell_U)_{\rm Jin}=(6,0).
\label{iv:k42:eq:SP.21}
\end{equation}
The raw local complex-plus-height six-dimensional orientation and the
physical orbit orientation are opposite. The outward-meridian-one
Thom line changes sign with that normal orientation; hence the raw
Seifert values in \cref{iv:k42:eq:SP.6} enter the \(U\) calculation with the signs displayed.
The physical nonzero-vector line satisfies \(M=U^{-1}\),
so in the same oriented Jin manifold
\begin{equation}
           (k_M,\ell_M)=-(k_U,\ell_U)=(-6,0),
           \qquad A_M=-1.
\label{iv:k42:eq:SP.22}
\end{equation}

The \hyperref[iv:k68:part:physical-transfer]{physical transfer} of
\cref{night:P3K.68} applies to this line and these cap frames. Its
product-piece maps use the reflection
\(\mathcal R(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\), with
\(\det D\mathcal R=-1\). On the two pieces their forward and inverse
formulas are
\[
 (u,y')\longmapsto(\mathcal R(y'),u),\qquad
 (y,q_H)\longmapsto(q_H,\mathcal R(y)).
\]
They identify the physical pieces with \(-R,-L\), where
\(L=D^4_y\times S^3_{q_H}\) and \(R=S^3_y\times D^4_{q_H}\).
The first-to-second clutch therefore gives
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\), as proved in
\cref{iv:k68:eq:PL.1,iv:k68:eq:PL.2}. The cut-and-reglue comparison there
identifies \(\lambda_M\) with the physical clutched sphere and carries
the full circle gauges by the Hermitian dual map.

Therefore the physical source class is \(-1\pmod{28}\). The relative
coordinates in the physical convention satisfy
\(m_{\rm rel}=k_M-6A_M\), \(n_{\rm rel}=6A_M\), giving
\begin{equation}
                    (m_{\rm rel},n_{\rm rel},s)=(0,-6,-1).
\label{iv:k42:eq:SP.23}
\end{equation}
The native central generator has sign plus one: exchanging
the two Hopf pieces inverts the clutch, and the outer orientation
reversal cancels that inverse on a disc-supported central class.

\end{proof}

\subsection{Marked plumbing obstruction}\label{iv:subunit:k47}
\begin{theorem}[Marked plumbing obstruction]\hypertarget{tag-02US}{}\label{night:P3K.47}
\StatementRecord{night:P3K.47}{proved}{02US}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{iv:correction:P3K.45}, \SeriesRef{iv:correction:P3K.46}}

For the selected-cusp family of \cref{night:P3F.54,night:P3F.56},
follow the positive \(\rho\)-loop with the nonzero scalar fixed, the
\(III^*\) cap unchanged, the coalescing finite pair unmodified and
the initial fan. Its three-curve plumbing has no periodic smooth
product which intertwines the physical delta action and carries
the three labelled complex curves, their two labelled vertices and
their positive complex orientations to constant copies. The
relative normal determinant winding is
\[
 \operatorname{wind}\kappa+2\operatorname{wind}\alpha
                  -\operatorname{wind}\eta=-6.
\]
\end{theorem}
\Needspace{14\baselineskip}
\begin{proof}\leavevmode\par
\paragraph{The family and its endpoint derivatives}\label{iv:k47:part:family}

Use the two vertex charts \((a,b,c)\) and \((u,v,w)\), with
\(q=abc=uvw\). The fixed curve \(C_0\) has tangent coordinates
\(b,w\), the other two labelled curves \(C_1,C_2\) have tangent
coordinates \((c,v)\) and \((a,u)\), respectively. The transition maps are
\begin{equation}
 \begin{array}{c|ccc}
 &u&v&w\\ \hline
 C_0&\kappa\alpha bc&\alpha^{-1}ab&\kappa^{-1}b^{-1}\\
 C_1&g\eta bc&\eta^{-1}c^{-1}&g^{-1}ac\\
 C_2&a^{-1}&ab&ac.
 \end{array}
\label{iv:k47:eq:PO.1}
\end{equation}
Only their restrictions and normal derivatives along the curves are
used below. All units therefore denote their restrictions at
\(q=0\), as functions of \(\rho\). The units supplied by
\cref{night:P3F.54,night:P3F.56} satisfy
\begin{equation}
 \operatorname{wind}\kappa=-6,\qquad
 \operatorname{wind}\alpha=\operatorname{wind}\eta=0.
\label{iv:k47:eq:PO.2}
\end{equation}
Here \(\eta=\lambda\beta\), with \(\lambda\) fixed and nonzero.
The height in all three maps is \(q=abc=uvw\).

Suppose the stated periodic marked product existed. Read it as a map
from the plumbing over \(\rho\) to its fixed reference fibre.
At the two vertices its derivatives on the tangent lines of
\(C_2,C_1\) have nonzero complex factors
\begin{equation}
               A,C\quad\hbox{and}\quad U,V,
\label{iv:k47:eq:PO.3}
\end{equation}
respectively. These factors are complex linear even though the product
is only smooth. Indeed these real two-planes have physical circle
weights \(-1,+1\) at the first vertex and \(+1,-1\) at the second;
the map intertwines that circle, retains each labelled axis, and
retains its complex orientation. The commutant on an individual such
real rotation plane is the complex scalar group. Put
\begin{equation}
 a_* =\operatorname{wind}A,\quad
 c_* =\operatorname{wind}C,\quad
 u_* =\operatorname{wind}U,\quad
 v_* =\operatorname{wind}V.
\label{iv:k47:eq:PO.4}
\end{equation}
Periodicity makes all four windings integers. Along the fixed curve,
the normal derivative may be any invertible equivariant real map.

\paragraph{The endpoint winding equations}\label{iv:k47:part:curves}

For a curve with tangent coordinates \(z_+,z_-\) at its
two labelled vertices and transition
\(z_-=\xi(\rho)^{-1}/z_+\), write the reference transition with the
fixed nonzero constant \(\xi_*\). A marked equivariant product on
the open orbit cylinder gives an orientation-preserving equivariant
map \(F_\rho:\mathbb C^*\to\mathbb C^*\). The ratio
\(F_\rho(z_+)/z_+\) is invariant under the rotation of \(z_+\), so
its \(\rho\)-winding is independent of the radius and angle of
\(z_+\). The same holds on a \(\rho\)-dependent nonzero path by
radially interpolating its modulus to a fixed modulus.

Near the first endpoint that ratio tends to its nonzero derivative
factor \(P(\rho)\). At the second endpoint the derivative factor
\(Q(\rho)\), in the two displayed endpoint coordinates, gives
\[
 \frac{F_\rho(z_+)}{z_+}
          \longrightarrow\frac{\xi(\rho)}{\xi_*Q(\rho)}.
\]
Taking winding numbers proves
\begin{equation}
                   \operatorname{wind}P+
                   \operatorname{wind}Q
                         =\operatorname{wind}\xi.
\label{iv:k47:eq:PO.5}
\end{equation}
Equivariance of the smooth map gives this rotation-invariant ratio;
the positive complex orientation fixes its degree on the orbit
cylinder.

For \(C_2\) the unit \(\xi\) is one, while for \(C_1\) it is
\(\eta\), by \cref{iv:k47:eq:PO.1}. Consequently \cref{iv:k47:eq:PO.5} gives
\begin{equation}
                 a_*+u_*=0,\qquad
                 c_*+v_* =\operatorname{wind}\eta.
\label{iv:k47:eq:PO.6}
\end{equation}

\paragraph{The normal determinant square}\label{iv:k47:part:determinant}

On the normal real four-plane to \(C_0\), the infinitesimal physical
delta action defines a canonical complex structure: conjugate its
negative-weight complex line and keep its positive-weight line. At
the first vertex use the ordered complex normal coordinates
\((\overline a,c)\); at the second use
\((\overline v,u)\). Along the fixed curve every smooth equivariant normal derivative is
an invertible complex-linear two-by-two map in this structure. Its
nonzero determinant gives the comparison below.

The fixed-curve normal transition obtained from \cref{iv:k47:eq:PO.1} is
\begin{equation}
 \begin{pmatrix}\overline v\\u\end{pmatrix}
 =\begin{pmatrix}
       \overline\alpha^{-1}\overline b&0\\
       0&\kappa\alpha b
   \end{pmatrix}
   \begin{pmatrix}\overline a\\c\end{pmatrix}.
\label{iv:k47:eq:PO.7}
\end{equation}
Its determinant is
\begin{equation}
              \kappa\,\frac\alpha{\overline\alpha}\,|b|^2.
\label{iv:k47:eq:PO.8}
\end{equation}
In the reference plumbing the units have their fixed initial values.
Set \(d_*=\kappa_*\alpha_*/\overline{\alpha_*}\). Its determinant
transition is \(d_*|b_*|^2\), and its two tangent coordinates satisfy
\(w_*=(\kappa_*b_*)^{-1}\). A global nonzero determinant section
is given by the chart coefficients
\begin{equation}
 s_+(b_*)=\frac{1}{1+|b_*|^2},\qquad
 s_-(w_*)=\frac{d_*}{1+|\kappa_*w_*|^2}.
 \label{iv:k47:eq:reference-frame}
\end{equation}
Indeed \(s_-=d_*|b_*|^2s_+\) on the overlap, and both coefficients
are smooth and nonzero at their chart origins. Their phases are
constant, so evaluating this section along any parameter-dependent
reference point contributes zero \(\rho\)-winding.

Let \(G_+,G_-\) denote the normal-derivative matrices, with source
frames from the two normal charts and target determinant frame from
\cref{iv:k47:eq:reference-frame}. The target normal frames may be
chosen locally with this determinant.
The winding of \(\det G_+\) on any overlap parameter loop equals
its winding at the first vertex. This follows by contracting the
point in the first source-coordinate disc to that vertex while
keeping the determinant nonzero. The same argument in the second
disc applies to \(G_-\), even when its overlap coordinate depends
on \(\rho\). At the vertices \cref{iv:k47:eq:PO.3} gives, in the positive-weight
complex structure,
\begin{equation}
 \operatorname{wind}\det G_+=-a_*+c_*,\qquad
 \operatorname{wind}\det G_-= -v_*+u_* .
\label{iv:k47:eq:PO.9}
\end{equation}

The derivative is one bundle map. Its two chart matrices
and the normal transition in \cref{iv:k47:eq:PO.7} must commute with the reference normal transition. Taking
determinants and winding numbers in this exact square gives
\begin{equation}
 (-v_*+u_*)+\operatorname{wind}\kappa
             +2\operatorname{wind}\alpha
                     -(-a_*+c_*)=0.
\label{iv:k47:eq:PO.10}
\end{equation}
This equality holds for every invertible complex normal matrix
between the vertices. Substituting the endpoint equations in \cref{iv:k47:eq:PO.6} gives
\begin{equation}
 \operatorname{wind}\kappa+2\operatorname{wind}\alpha
                     -\operatorname{wind}\eta=0.
\label{iv:k47:eq:PO.11}
\end{equation}
Its left-hand side is \(-6\) by \cref{iv:k47:eq:PO.2}. This is the required
contradiction. Thus the stated simultaneous marked equivariant
product does not exist.

The relative determinant frame is fixed by the endpoint derivatives of
the two other labelled curve products. A periodic equivariant product
connection with identity return on this marked neighbourhood would
give precisely this prohibited product: if \(\Phi_\theta\) is its
parallel transport from the reference fibre, the map is
\((x,\theta)\mapsto(\Phi_\theta^{-1}(x),\theta)\), with inverse
\((y,\theta)\mapsto(\Phi_\theta(y),\theta)\). Identity return makes
both maps periodic, and the connection's markings and equivariance
are carried by its parallel transport.

\end{proof}

\subsection{Ordinary plumbing products and circle axes}\label{iv:subunit:k48}
\begin{theorem}[Ordinary plumbing product]\hypertarget{tag-02UT}{}\label{night:P3K.48}
\StatementRecord{night:P3K.48}{proved}{02UT}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.47}}

The selected-cusp positive \(\rho\)-loop of
\cref{night:P3F.54,night:P3F.56}, with its fixed nonzero scalar,
unchanged \(III^*\) cap, unmodified finite pair and initial fan,
admits a periodic orientation-preserving smooth product of its
labelled three-curve plumbing. The product is based at its initial
fibre and retains both labelled vertices and the complex curve
orientations.
After the based unit-logarithm homotopy constructed below, its
physical circle on the fixed-curve normal coordinate has axis
\[
 \nu(s,\theta)=H(s,\theta)iH(s,\theta)^{-1},\qquad
 \deg\nu=+3,
\]
where \(s\in[0,1]\) is the radial interpolation parameter and the
domain is the cylinder with each end circle collapsed,
oriented by \(ds\wedge d\theta\), and the target sphere has its
outward orientation. The closed fixed-curve normal-frame comparison has
factor degrees \(6,0\) in complex-curve-times-parameter orientation,
and \((-6,0)\) in the
\hyperref[iv:k23:part:marked-hopf-clutch]{Hopf-sphere orientation} of \cref{iv:correction:P3K.23}.
The full-unit circle action is displayed in
the proof, together with the conjugation maps relating it to the
original physical circle. The product is not delta-equivariant.
\end{theorem}
\begin{proof}\leavevmode\par

\paragraph{Vertex maps and normal loops}\label{iv:k48:part:normal-loops}

Use \cref{iv:k47:eq:PO.1} and its ordered charts \((a,b,c)\), \((u,v,w)\).
Keep the first vertex coordinates and use at the second vertex the
unit map
\begin{equation}
                  (u,v,w)\longmapsto(u,\eta v,\kappa w).
\label{iv:k48:eq:OP.1}
\end{equation}
The reference vertex uses the same map at \(\rho_*\), so the based
vertex comparison is \(\mathcal V_{\rho_*}^{-1}\mathcal V_\rho\),
where \(\mathcal V_\rho\) denotes the map in \cref{iv:k48:eq:OP.1}. For the full units before
restriction, its coordinate product is
\(q'=\mathfrak q_\rho(q)=q\eta(q,\rho)\kappa(q,\rho)\).
Since \(\mathfrak q_\rho'(0)=\eta(0,\rho)\kappa(0,\rho)\ne0\),
one uniform small disc on the parameter circle has the inverse
\[
 q=\mathfrak q_\rho^{-1}(uv'w'),\qquad
 (u,v',w')\longmapsto
 \bigl(u,v'/\eta(q,\rho),w'/\kappa(q,\rho)\bigr).
\]
The inverse based comparison is
\(\mathcal V_\rho^{-1}\mathcal V_{\rho_*}\).
For the normal calculations below, every unit is restricted to
\(q=0\). The full germs are restored by the collar maps below.

The tangent coordinates on each pair of curve charts now have reciprocal transition. With the following ordered complex normal
coordinates the three transitions are
\[
 \begin{array}{c|c|c|c}
  &z&\text{first normal pair}&\text{second normal pair}\\ \hline
 C_0&b&(a,c)&(\eta v,u)\\
 C_1&c&(a,b)&(\kappa w,u)\\
 C_2&a&(b,c)&(\eta v,\kappa w).
 \end{array}
\]
Their normal transition matrices are \(zD_i(\rho)\), where
\begin{equation}
 D_0=\operatorname{diag}(\eta/\alpha,\kappa\alpha),\quad
 D_1=\operatorname{diag}(\kappa/g,g\eta),\quad
 D_2=\operatorname{diag}(\eta,\kappa).
\label{iv:k48:eq:OP.2}
\end{equation}
These are direct substitutions in the three rows of \cref{iv:k47:eq:PO.1}. Put
\(K_i=D_i(\rho_*)^{-1}D_i(\rho)\). In particular
\begin{equation}
 \begin{aligned}
 K_0&=\operatorname{diag}
   ((\eta/\eta_*)(\alpha_*/\alpha),
             (\kappa/\kappa_*)(\alpha/\alpha_*)),\\
 K_1&=\operatorname{diag}
   ((\kappa/\kappa_*)(g_*/g),(g/g_*)(\eta/\eta_*)),\\
 K_2&=\operatorname{diag}(\eta/\eta_*,\kappa/\kappa_*).
 \end{aligned}
\label{iv:k48:eq:OP.3}
\end{equation}
Each determinant has winding \(-6\), and each \(K_i\) is the identity
at the initial parameter. The following quaternion maps give their
based contractions in the oriented real normal group.

Write \(\rho=\rho_*e^{i\theta}\). The units
\(\alpha,g,\eta\) have winding zero. For the source translation
this follows directly from the marked nodal coordinate: the section
\(G\) has \(s_G=-1/u(\rho)\), hence
\(Z(G)=(1+u(\rho)\rho)/(1-u(\rho)\rho)\), a unit with value one
at \(\rho=0\). The two source translations of
\cref{night:P3F.56} are its first and second powers.
Choose the unique based periodic logarithms in
\begin{equation}
 \begin{aligned}
 \frac{\alpha}{\alpha_*}&=e^{\ell_\alpha},\qquad
 \frac{g}{g_*}=e^{\ell_g},\\
 \frac{\eta}{\eta_*}&=e^{\ell_\eta},\qquad
 \frac{\kappa}{\kappa_*}=e^{-6i\theta}e^{\ell_\kappa},\\
 \ell_\bullet(0)&=\ell_\bullet(2\pi)=0.
 \end{aligned}
 \label{iv:k48:eq:unit-logs}
\end{equation}
Multiplication by the exponentials of scalar multiples of these
logarithms gives the based unit homotopies. Their angular factors are
\begin{equation}
 K_0^{\rm ang}=K_2^{\rm ang}
        =\operatorname{diag}(1,e^{-6i\theta}),\qquad
 K_1^{\rm ang}=\operatorname{diag}(e^{-6i\theta},1).
\label{iv:k48:eq:OP.4}
\end{equation}
The full logarithm factors occur in the normal maps below.

\paragraph{Based quaternion contractions}\label{iv:k48:part:contractions}

For an ordered pair of complex normal coordinates \((n_0,n_1)\),
we use the \hyperref[iv:k23:part:products]{marked quaternion coordinate} of \cref{iv:correction:P3K.23}
\begin{equation}
                         Q=n_0+j\overline{n_1}.
\label{iv:k48:eq:OP.5}
\end{equation}
This real coordinate has the original complex normal orientation.
Choose the following smooth radial function:
\begin{equation}
 \begin{aligned}
 \varpi(s)&=
 \begin{cases}
 \exp\!\left(-\dfrac1{(s-\frac14)(\frac34-s)}\right),
       &\frac14<s<\frac34,\\
 0,&s\in[0,\frac14]\cup[\frac34,1],
 \end{cases}
 \\
 \vartheta(s)&=\frac{\pi}{2}
       \frac{\int_0^s\varpi(t)\,dt}{\int_0^1\varpi(t)\,dt}.
 \end{aligned}
 \label{iv:k48:eq:radial-function}
\end{equation}
The weight and all its derivatives vanish at its two support
endpoints. Thus \(\vartheta\) is zero near \(s=0\), equals
\(\pi/2\) near \(s=1\), and has positive derivative on
\((1/4,3/4)\). Put
\begin{equation}
 \begin{aligned}
 p(s,\theta)&=\sin\vartheta(s)\,e^{-3i\theta}
                                      +j\cos\vartheta(s),\\
 H(s,\theta)&=p(s,\theta)p(s,0)^{-1}.
 \end{aligned}
\label{iv:k48:eq:OP.6}
\end{equation}
Both factors are unit quaternions. The maps are smooth and periodic,
and satisfy
\begin{equation}
 H(0,\theta)=1,\qquad H(1,\theta)=e^{-3i\theta},\qquad
 H(s,0)=H(s,2\pi)=1.
\label{iv:k48:eq:OP.7}
\end{equation}
Define two oriented real normal maps
\begin{equation}
    T_-(s,\theta)(Q)=H QH^{-1},\qquad
    T_+(s,\theta)(Q)=H QH.
\label{iv:k48:eq:OP.8}
\end{equation}
Their inverse maps are
\[
 T_-^{-1}(Q)=H^{-1}QH,\qquad T_+^{-1}(Q)=H^{-1}QH^{-1}.
\]
They are orthogonal and orientation preserving. At \(s=1\), the first sends the quaternion coefficients
\((n_0,\overline{n_1})\) to
\((n_0,e^{6i\theta}\overline{n_1})\). Thus in the original complex
coordinates it is
\((n_0,n_1)\mapsto(n_0,e^{-6i\theta}n_1)\).
The second is \((n_0,n_1)\mapsto(e^{-6i\theta}n_0,n_1)\).
These are the two loops in \cref{iv:k48:eq:OP.4}, expressed through the
coordinate map in \cref{iv:k48:eq:OP.5}.

Use \(T_-\) for \(C_0,C_2\) and \(T_+\) for \(C_1\). With
\(\tau(s)=2\vartheta(s)/\pi\), define the complete diagonal factors
\begin{equation}
 \begin{aligned}
 \mathcal D_0&=\operatorname{diag}
  (e^{\tau(\ell_\eta-\ell_\alpha)},e^{\tau(\ell_\kappa+\ell_\alpha)}),\\
 \mathcal D_1&=\operatorname{diag}
  (e^{\tau(\ell_\kappa-\ell_g)},e^{\tau(\ell_g+\ell_\eta)}),\\
 \mathcal D_2&=\operatorname{diag}
  (e^{\tau\ell_\eta},e^{\tau\ell_\kappa}).
 \end{aligned}
 \label{iv:k48:eq:full-unit-factors}
\end{equation}
Their inverses negate every displayed exponent. Set
\(\mathcal K_i=\mathcal D_iT_i\), with \(T_i=T_-\) for \(i=0,2\)
and \(T_i=T_+\) for \(i=1\). The inverse is
\(T_i^{-1}\mathcal D_i^{-1}\). Since \(\tau\) is zero near the
first vertex and one near the second, these maps satisfy
\begin{equation}
 \mathcal K_i(0,\theta)=I,\quad
 \mathcal K_i(1,\theta)=K_i(\theta),\quad
 \mathcal K_i(s,0)=\mathcal K_i(s,2\pi)=I.
\label{iv:k48:eq:OP.9}
\end{equation}
The diagonal unit homotopies commute with the physical circle.
The action transported by the full \(\mathcal K_i\) is computed below.

\paragraph{Gluing the plumbing product}\label{iv:k48:part:gluing}

Form the marked regular neighbourhood from two small coordinate
balls at the vertices and three disjoint normal tubes along the curve
interiors. On each curve use
\[
 s(|z|)=\frac{2}{\pi}\vartheta\!\left(\frac{|z|^2}{1+|z|^2}\right).
\]
It is zero near the first vertex and one near the second. In
\(z=\tan\chi\,e^{i\psi}\), it has positive derivative with respect
to \(\chi\) on \(0<s<1\), and \(s=1/2\) at \(\chi=\pi/4\).
In the first normal frame send
\begin{equation}
                    (z,n)\longmapsto
                       (z,\mathcal K_i(s(|z|),\theta)n).
\label{iv:k48:eq:OP.10}
\end{equation}
Its inverse is \((z,n)\mapsto(z,\mathcal K_i(s(|z|),\theta)^{-1}n)\).
It is the identity near the first vertex and equals \(K_i\) near
the second. The equality
\begin{equation}
               zD_i(\rho_*)K_i=zD_i(\rho)
\label{iv:k48:eq:OP.11}
\end{equation}
shows that it is exactly the second vertex comparison in \cref{iv:k48:eq:OP.1}.
Consequently these three maps and the two vertex maps agree
on their common collars. The open curve tubes are disjoint away
from the vertex balls, and \cref{iv:k48:eq:OP.11}
holds in the ordered normal directions of each incident axis.

First linearize the full coordinate transition germs along each
curve. Their units depend on the physical height \(q\), so these
germs intertwine the physical circle. They preserve the zero
section and have the normal derivatives displayed above. For one
such transition \(F\), put
\(R_t(z,n)=(z,tn)\) and use the conjugation
\(R_t^{-1}FR_t\) for \(t>0\). Its limit consists of the given
zero-section map \(f\) and its invertible normal derivative \(A(z)\).
For \(t>0\) the inverse is \(R_t^{-1}F^{-1}R_t\); at \(t=0\) it is
\((z',n')\mapsto(f^{-1}(z'),A(f^{-1}(z'))^{-1}n')\).
Only the normal vector is scaled. On the compact parameter circle
one common sufficiently small tube makes this a smooth isotopy of
invertible germs through \(t=0\). On each vertex collar the original
unit maps have nonzero diagonal derivative and are treated by the
same rescaling, with the vertex coordinate balls protected.

For precision about gluing this isotopy, take its velocity
\((\partial_tF_t)F_t^{-1}\), multiply it by a smooth collar cutoff,
and integrate. This supplies the collar diffeomorphism
between the original germ and the displayed normal map. The cutoffs
are functions of the coordinate moduli on the three disjoint tube
interiors and agree with the fixed vertex maps on their protected
collars. These cutoffs and the normal rescaling commute with the
original physical circle. Thus they
glue without changing any other incident axis. Write \(\Lambda_\rho\)
for the resulting circle-equivariant linearization, and carry out the
same construction at \(\rho_*\). The full based product and its inverse
are
\[
 \Lambda_{\rho_*}^{-1}\mathcal K_\rho\Lambda_\rho,
 \qquad
 \Lambda_\rho^{-1}\mathcal K_\rho^{-1}\Lambda_{\rho_*},
\]
where \(\mathcal K_\rho\) is the normal product just glued.
Both maps are periodic, and the first is the identity at \(\rho_*\).
Use \(\Lambda_{\rho_*}\) as the fixed reference normal chart below.

Finally transport the rounded boundary and use the resulting collar
isotopy to fix one regular-neighbourhood radius. This constructs a
periodic smooth product of the labelled plumbing with the
reference plumbing. The vertex maps are complex-unit maps, the
curve maps preserve their complex orientations, and the normal maps
are in the positive real group. Hence the product preserves the
six-manifold orientation. The transported physical circle in this
product is given by the following conjugation maps.

\paragraph{The physical circle and its axis degree}\label{iv:k48:part:circle-axis}

After the vertex maps in \cref{iv:k48:eq:OP.1}, the physical circle
on the fixed-curve normal quaternion in
\cref{iv:k48:eq:OP.5} acts by \(Q\mapsto Qe^{-i\phi}\). Conjugating by the map \(T_-\) gives
\begin{equation}
       Q\longmapsto Q\,H(s,\theta)e^{-i\phi}H(s,\theta)^{-1}.
\label{iv:k48:eq:OP.12}
\end{equation}
The same right-hand axis occurs after multiplication by the fixed
source Hopf representative used to form \(q_H\). Thus the circle
axis in the ordinary product is
\begin{equation}
                         \nu(s,\theta)=H iH^{-1}.
\label{iv:k48:eq:OP.13}
\end{equation}
It equals \(i\) on both ends of the cylinder and takes the value
\(-i\) at the three points computed below. The full diagonal maps
in \cref{iv:k48:eq:full-unit-factors} give a based homotopy to this
formula by scaling their logarithms. Their circle action is transported
throughout this homotopy.

Apply the axis and product calculation of \cref{iv:k55:eq:quaternion-expansion,iv:k55:eq:axis-derivatives}.
Orient the cylinder by \(ds\wedge d\theta\), collapse each boundary
circle to its endpoint, and orient the target sphere of imaginary
unit quaternions by its outward normal. Put \(A=\sin\vartheta\),
\(B=\cos\vartheta\), \(C=\cos3\theta\), \(S=\sin3\theta\).
Then \cref{iv:k48:eq:OP.6} has the expansion
\begin{equation}
 H=(B^2+A^2C)-A^2S\,i+AB(1-C)\,j+AB S\,k.
\label{iv:k48:eq:OP.14}
\end{equation}
The equation \(HiH^{-1}=-i\) is equivalent to zero real and
\(i\)-coefficients of \(H\). Its only solutions are
\begin{equation}
 \vartheta=\pi/4,\qquad
 \theta=(\pi+2\pi \ell)/3,
                   \quad \ell=0,1,2.
\label{iv:k48:eq:OP.15}
\end{equation}
Symmetry of \(\varpi\) gives \(\vartheta(1/2)=\pi/4\), so all
three points have \(s=1/2\). At that level,
\[
 \vartheta'(1/2)=
       \frac{\pi e^{-16}}{2\int_0^1\varpi(t)\,dt}>0.
\]
At each point \(H=j\), and direct differentiation gives
\begin{equation}
                    \partial_s\nu=4\vartheta'(s)k,
                    \partial_\theta\nu=3j.
\label{iv:k48:eq:OP.16}
\end{equation}
The ordered basis \((k,j)\) is positive at the target point \(-i\),
since \((-i,k,j)\) has the ambient orientation \((i,j,k)\).
Every preimage in \cref{iv:k48:eq:OP.15} is therefore regular and positive. Hence
\begin{equation}
                              \deg\nu=+3.
\label{iv:k48:eq:OP.17}
\end{equation}

At these points \(H=j\), so the conjugated angular quarter-turn
sends \(1\) to \(i\), whereas the original quarter-turn sends it
to \(-i\). For the full units, the two images of
\(\mathcal D_0(1)\) are \(\mathcal D_0(i)\) and
\(\mathcal D_0(-i)\), because \(\mathcal D_0\) commutes with the
original circle. They are distinct by invertibility. This proves
the claimed failure of delta-equivariance in the constructed product.

The two nonfixed normal actions are also explicit.
In the \hyperref[iv:k48:part:normal-loops]{ordered normal coordinates},
the initial actions are
\[
 R_1(\phi)Q=e^{-i\phi/2}Qe^{-i\phi/2},\qquad
 R_2(\phi)Q=e^{i\phi/2}Qe^{-i\phi/2}.
\]
Their base coordinates have weights \(+1,-1\), respectively.
The ordinary product carries their normal actions to
\begin{equation}
 \begin{aligned}
 C_1:\quad Q&\longmapsto
 (He^{-i\phi/2}H^{-1})Q(H^{-1}e^{-i\phi/2}H),\\
 C_2:\quad Q&\longmapsto
 (He^{i\phi/2}H^{-1})Q(He^{-i\phi/2}H^{-1}).
 \end{aligned}
\label{iv:k48:eq:OP.18}
\end{equation}
The paired central signs make both formulas close at \(\phi=2\pi\).
For the full original units, the physical normal action on each tube is
exactly
\begin{equation}
 \mathcal D_i(s,\theta)
      [T_i(s,\theta)R_i(\phi)T_i(s,\theta)^{-1}]
                          \mathcal D_i(s,\theta)^{-1},
\label{iv:k48:eq:OP.19}
\end{equation}
with \(R_0(\phi)Q=Qe^{-i\phi}\). Thus the written \(H\)-axis and
\cref{iv:k48:eq:OP.18} are reached from the full-unit action by the displayed based
logarithm contraction, with the real normal metric transported along
that contraction. Together with their base rotations, \cref{iv:k48:eq:OP.19} gives
the transported circle actions on all three tubes.
They agree with the vertex action on the protected collars.

\paragraph{The closed fixed-curve frame comparison}\label{iv:k48:part:frames}

We also compute the normal-frame comparison on the fixed
curve. Write \(z=\tan\chi\,e^{i\psi}\), with
\(0\leq\chi\leq\pi/2\), and put
\[
 U(z)=\frac{1+jz}{\sqrt{1+|z|^2}},\qquad q_H=U(z)Q.
\]
The \hyperref[iv:k48:part:contractions]{ordinary normal product} and
the \hyperref[iv:k42:part:cartier-cox]{physical Cox product} of \cref{night:P3K.42} are related
by the map
\begin{equation}
 q_H\longmapsto L(z,\theta)q_H R(z,\theta),\qquad
 L=UHU^{-1},\quad R=H^{-1}.
\label{iv:k48:eq:OP.20}
\end{equation}
The inverse arrow is \(q_H\mapsto L^{-1}q_HR^{-1}\).
The radial parameter in \(H\) is the chosen smooth function of
\(|z|\). Both factors close on \(\mathbb P^1\times S^1\).
At the first pole \(H=1\). Near the second pole \(H=e^{-3i\theta}\),
so \(L=\cos3\theta-(UiU^{-1})\sin3\theta\) extends in the smooth
Hopf axis; its limiting value is \(e^{3i\theta}\). The right factor
extends independently of the source angle. The full diagonal factors
in \cref{iv:k48:eq:full-unit-factors} give the closed frame homotopy
by replacing each \(\ell_\bullet\) with \(t\ell_\bullet\),
\(0\le t\le1\); their inverses negate those exponents. The
endpoints are the full-unit frame map and the displayed angular map.

We orient the domain by its complex curve orientation followed by
positive \(\theta\), hence by \(d\chi\wedge d\psi\wedge d\theta\)
on the cylinder. In the quaternion orientation \((1,i,j,k)\), use
the matrix trace with \(\operatorname{tr}(ijk)=-2\), and the positive
normalized form
\[
 \omega(g)=-\frac{\operatorname{tr}(g^{-1}dg)^3}{24\pi^2}.
\]
The real-trace product identity of
\hyperref[iv:k52:part:derivative-prism]{the derivative-prism paragraph} of \cref{night:P3K.52}, with the Maurer--Cartan equations, gives
\begin{equation}
 \omega(gh)=\omega(g)+\omega(h)+
 \frac{1}{8\pi^2}d\operatorname{tr}
       (g^{-1}dg\wedge dh\,h^{-1}).
\label{iv:k48:eq:OP.21}
\end{equation}
Applying it twice to \(UHU^{-1}\), the two \(U\) cubic terms cancel
and the \(H\) term vanishes because \(H\) depends on only two
variables. Thus its integral is the boundary integral of
\begin{equation}
 \frac{1}{8\pi^2}\left\{
 \operatorname{tr}(U^{-1}dU\wedge dH\,H^{-1})+
 \operatorname{tr}((UH)^{-1}d(UH)\wedge dU^{-1}U)\right\}.
\label{iv:k48:eq:OP.22}
\end{equation}
There is no first-pole contribution. At the second pole,
\(U=je^{i\psi}\), \(H=e^{-3i\theta}\), and
\[
 U^{-1}dU=i\,d\psi,\qquad dH\,H^{-1}=-3i\,d\theta.
\]
Each trace in braces in \cref{iv:k48:eq:OP.22} is
\(6\,d\psi\wedge d\theta\). The outward boundary orientation there
is \(d\psi\wedge d\theta\), and consequently
\begin{equation}
 \deg L=\frac{12(2\pi)^2}{8\pi^2}=6,\qquad
 \deg R=0.
\label{iv:k48:eq:OP.23}
\end{equation}
The second equality follows directly from its two-variable
factorization. The Hopf coordinate \(h=UiU^{-1}=h_i i+h_j j+h_k k\) has the
explicit coordinate map and inverse
\[
 (h_i,h_j,h_k)=\frac{(1-|z|^2,-2\Im z,-2\Re z)}{1+|z|^2},
 \qquad z=\frac{-h_k-i h_j}{1+h_i}.
\]
The missing south-pole value corresponds to \(z=\infty\).
Near \(z=0\), its two derivatives in \((\Re z,\Im z)\) are
\((-2k,-2j)\), negatively oriented at \(i\). Thus this map reverses
the complex curve orientation. The same closed comparison has
factor degrees \((-6,0)\) in the \(h\)-sphere-times-parameter
orientation of the \hyperref[iv:k23:part:marked-hopf-clutch]{marked
Hopf product} of \cref{iv:correction:P3K.23}, and \((6,0)\) in complex-curve orientation.

\end{proof}

\subsection{Source rescaling and annular comparison}\label{iv:subunit:k49}
\begin{theorem}[Source-rescaling comparison]\hypertarget{tag-02UU}{}\label{night:P3K.49}
\StatementRecord{night:P3K.49}{proved}{02UU}{\SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.41}, \SeriesRef{iv:correction:P3K.41}}

Use the selected-node family of \cref{night:P3F.51,night:P3F.54},
\begin{equation}\label{iv:k49:eq:marked-source}
 y^2=x^3+3r(u)x^2+tx+1,\quad G=(0,1),\quad
 r(u)=\frac{1-2u^3}{3u^2},\quad t_0(u)=u^2-\frac2u.
\end{equation}
The parameter lies on a sufficiently small punctured \(u\)-annulus
about zero. Take the Cartier line
\(M_a=\mathcal O([aG]-[O])\), where \(aG\) is the group-law
multiple of the marked section, suspension by \(-bG\), and one
\(III^*\) cap: \((a,b)=(1,2)\) with good root \(m=4p\), or
\((a,b)=(2,1)\) with reduced root \(m=4p-1\), for \(p\ge1\).
Include the signed norm \(n=\pm1\), every prescribed finite
character, the annular integer \(d\delta\), the selected whole-zero
\(I_1\) cusp fan and the specified nonzero scalar.
Use the source arrow
\begin{equation}\label{iv:k49:eq:source-arrow}
 I_u:(x,y,t,u)\longmapsto(u^2x,u^3y,u^4t,u^3),\qquad v=u^3.
\end{equation}
Fix a nonzero reference \(u_*\). Define the target reference
annular map \(F_0\) by continuation of the full old overlap at
\(u_*\) in its Hom/source-period torsor, including all integral
and finite data.

Over a smaller punctured \(u\)-annulus carrying the chosen
positive loop, there is a holomorphic,
physical-circle-equivariant family isomorphism from the old
family to the \(v=u^3\) pullback of this reference-marked
\(v\)-family. It retains the root endpoint \(D^{-4}\), the
reduced doubled period, all root and Cartier line maps, and
the full annular cochains. For the scalar rescaling
\(\lambda=v^N\lambda_0\), \(N=km\), it compares exactly
\(\lambda=u^{3N}\lambda_0\) on the old side. Their physical
returns and oriented mapping tori therefore obey
\begin{equation}\label{iv:k49:eq:return-statement}
 [\Phi_{\rm old,u}]=3[\Phi_{\rm new,v}]\quad\text{in }\Theta_7,
 \qquad M_{\Phi_{\rm old,u}}\cong M_{\Phi_{\rm new,v}^{\,3}}.
\end{equation}

\end{theorem}
\begin{proof}\leavevmode\par

\medskip\noindent\textbf{Source, line and suspension.}
\phantomsection\label{iv:k49:part:source}

The coordinate arrow is
\begin{equation}\label{iv:k49:eq:source-coordinates}
 I_u:(x,y,t,u)\longmapsto
 (X,Y,T,v)=(u^2x,u^3y,u^4t,u^3).
\end{equation}
In the target fibre product over \(v=u^3\), use coordinates
\((X,Y,T,u)\). The inverse is
\begin{equation}\label{iv:k49:eq:source-inverse}
 (X,Y,T,u)\longmapsto(u^{-2}X,u^{-3}Y,u^{-4}T,u).
\end{equation}
Substitution gives the target source and selected height
\begin{equation}\label{iv:k49:eq:target-source}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\quad G=(0,v),\quad
 T_0(v)=v^2-2v,\quad q_{\rm new}=T-T_0(v).
\end{equation}
Indeed \(u^2\,3r(u)=1-2v\), \(u^6=v^2\) and
\(u^4t_0(u)=T_0(v)\). The inverse also gives
\(q_{\rm old}=t-t_0(u)\). The map sends \(G,O\) to their marked
counterparts. Pulling back local equations of \([aG]-[O]\)
gives the Cartier-line arrow and its inverse. More explicitly,
in regular frames \(f_D^{-1}\) its coefficient is
\(f_{D,\rm new}/(f_{D,\rm old}\circ I_u^{-1})\), with reciprocal
inverse; in canonical meromorphic coefficients it is the identity.
On the ordinary finite-base charts \(S_{\rm ord}=S\setminus S_\infty\),
use the tensor line \(\mathcal O([G]-[O])^{\otimes a}\). Its
primitive and inverse are
\begin{equation}\label{iv:k49:eq:primitive-inverse}
 U_a(P,w)=\left(P-G,\frac{w}{X(P-G)^a}\right),\qquad
 U_a^{-1}(P,w)=(P+G,X(P)^a w).
\end{equation}
The source addition formula gives
\begin{equation}\label{iv:k49:eq:cartier-tensor}
 \mathfrak r(P)=X(P-G)
   =\frac{TX(P)+2v(Y(P)+v)}{X(P)^2},\quad
 \operatorname{div}_{S_{\rm ord}}\mathfrak r=[2G]+[O]-2[G].
\end{equation}
On \(S_{\rm ord}\), multiplication by \(\mathfrak r\) identifies
\(M_2\) with the tensor line, and its reciprocal is
the inverse. Its two source and target factors are included:
the point-line primitive is \(\mathcal R^{-1}U_2\mathcal R\),
where \(\mathcal R(P,w)=(P,\mathfrak r(P)w)\).
At the cap use the specified point line and the full point/O
exceptional-divisor diagrams of \cref{night:P3F.37,night:P3F.41}.
The root coordinate arrows below transport those diagrams
and their inverse maps. On the ordinary source,
\(\mathfrak r_{\rm new}\circ I_u=u^2\mathfrak r_{\rm old}\).
Consequently the induced tensor coefficient map and its inverse are
\begin{equation}\label{iv:k49:eq:tensor-transport}
 w_{a,\rm new}=u^{2(a-1)}w_{a,\rm old},\qquad
 w_{a,\rm old}=u^{-2(a-1)}w_{a,\rm new}.
\end{equation}
Use \(I_u\) also for this induced line arrow in the indicated
frame. Its tensor factors are constant on each elliptic fibre
and commute with the primitive. Since
\(X(I_u(P-G))=u^2x(P-G)\), the primitive factor is \(u^{2a}\).
Conjugation by \(\mathcal R\) gives the same equality as
meromorphic Cartier maps on \(M_2\). The full suspension
below carries this equality through its prescribed root diagrams. The primitive
translation lift and selected-base coordinate satisfy
\begin{equation}\label{iv:k49:eq:lift-height}
 I_uU_{a,\mathrm{old}}I_u^{-1}=u^{2a}U_{a,\mathrm{new}},
 \qquad q_{\mathrm{old}}=u^{-4}q_{\mathrm{new}}.
\end{equation}
For both pairs \(ab=2\), so the factor in
\(2(-1)^{b+1}\lambda qU_a^b\) is \(u^{-4+2ab}=1\).
Thus the suspension keeps its specified scalar. The inverse
Cartier arrow has primitive-lift factor \(u^{-2a}\).

The cusp Tate period and marked section point agree under \(I_u\).
Its physical-height unit is retained as
\(q_{\mathrm{old}}/q_{\mathrm{new}}=u^{-4}\). On the u-annulus
this is a toric multiplier with inverse \(u^4\). It preserves
the chosen fan and physical delta character, with its full
parameter winding \(-4\).

At the cap write \(q_{\infty,\rm old}=1/t\) and
\(q_{\infty,\rm new}=1/T\). They satisfy
\(q_{\infty,\rm old}=u^4q_{\infty,\rm new}\).
For a cap of order \(m\), with \(q_\infty=z^m\), the root
arrow on the logarithmic \(u\)-cover is
\begin{equation}\label{iv:k49:eq:root-arrow}
 z_{\mathrm{old}}=u^{4/m}z_{\mathrm{new}}.
\end{equation}
For the good root \(m=4p\), the minimal coordinates satisfy
\(X'_{\mathrm{new}}=x'_{\mathrm{old}}\) and
\(Y'_{\mathrm{new}}=y'_{\mathrm{old}}\). For the reduced root
\(m=4p-1\), they satisfy
\begin{equation}\label{iv:k49:eq:reduced-root}
 X'_{\mathrm{new}}=u^{-2/m}x'_{\mathrm{old}},\qquad
 Y'_{\mathrm{new}}=u^{-3/m}y'_{\mathrm{old}}.
\end{equation}
The inverse root arrow is \(z_{\rm new}=u^{-4/m}z_{\rm old}\).
In the good branch both minimal fibre coordinates are fixed;
in the reduced branch the inverse multiplies \(X',Y'\) by
\(u^{2/m},u^{3/m}\). The Weierstrass coordinates at infinity
have factors \(u^6,u^9\). The minimal substitutions use
\(k_{\rm min}=3p\) for \(m=4p\), and \(k_{\rm min}=3p-1\)
for \(m=4p-1\). Hence the old-to-new exponent differences are
\(-6+8k_{\rm min}/m\), \(-9+12k_{\rm min}/m\), exactly the
displayed factors. These maps send the section to
\((0,vz_{\mathrm{new}}^{3p})\), preserve the specified resolution
ideals and commute with the root deck \(D\). Their full positive
u-loop endpoint is \(D_{\mathrm{new}}^{-4}\). In the reduced
coordinates this is exactly
\begin{equation}\label{iv:k49:eq:root-endpoint}
 (z,X',Y')\longmapsto
 (\zeta_m^{-4}z,\zeta_m^{-2}X',\zeta_m^{-3}Y'),
\end{equation}
because \(4p=m+1\): the deck exponents are
\(8k_{\rm min}=6m-2\), \(12k_{\rm min}=9m-3\).
The inverse endpoint is \(D^4\), with opposite exponents.
For the good branch those exponents are \(6m,9m\), so its
fibre coordinates are fixed and its root factor is
\(\zeta_m^{-4}\).

\medskip\noindent\textbf{The fourth translation and its period.}
\phantomsection\label{iv:k49:part:fourth-translation}

Let R be the division section \(mR=Q\), with the branch
specified in \cref{night:P3F.41,night:P3F.37}. The signed affine cap is represented by
\(A=L D\), where L covers \(-nR\), and its scalar normalization
is the one giving \(A^m=B^n\). We retain the finite eigenspace
construction used for L.

Its central commutator character is one in both branches.
In the good branch R specializes to O, so L on the central compact
elliptic fibre is a scalar line automorphism. Such a scalar commutes
with the D lift. In the reduced branch the line is
\(N=\mathcal O(2G'-O)\). The doubling formula puts 2G' at O on
the reduced central fibre. Both meet its smooth locus, so the
restriction of this Cartier line is the trivial line;
its component degrees are also zero. In a trivialization of that
line, the central line multipliers of D and L are holomorphic
units on a compact connected reduced curve, hence constants.
Their source maps commute because D fixes R. Their line maps
therefore commute as well. Thus the finite eigencharacter is one.

The finite eigenspace lift can consequently be chosen with
\(DLD^{-1}=L\). Its norm normalization is a base-invariant unit
and preserves this equality. This is the exact normalized lift
used in the cap; any initial unit discrepancy is removed by its
finite averaging conjugation, with that conjugation retained on
the annulus. In these charts
\begin{equation}\label{iv:k49:eq:fourth-power}
                         A^4D^{-4}=L^4.
\end{equation}
The map on the right is an extending line map. In the good
branch its central source translation is zero. In the reduced
branch R specializes to the nonidentity two-torsion point, so
\(-4nR\) also specializes to zero. Hence \(L^4\) restricts to a
nonzero scalar on the central fibre. On a simply connected parameter chart denote this central
scalar by \(c_*\). The map \(c_*^{-1}L^4\) is near the identity
and has its small extending Lie logarithm. Add a chosen scalar
Lie logarithm of \(c_*\) to obtain a logarithm of the full
\(L^4\). Its exponential recovers both the translation and
its scalar. Its difference from four times the annular
logarithm of \(L\) is computed next.

In particular, on the marked good fourth root of the reduced
branch, write its square lattice as \(\mathbb Z+i\mathbb Z\),
with \(R(0)=(1+i)/2\). A logarithm tending to this half-period
satisfies
\begin{equation}\label{iv:k49:eq:central-period}
             4\log R-\log(4R)=2(1+i),
\end{equation}
where the displayed value uses the central square-lattice
reference and the second logarithm is the small one. For the
transported periods \(\omega_1,\omega_2\), with central values
\((1,i)\), the full difference is \(2\omega_1+2\omega_2\):
its integer coefficients are locally constant and equal \((2,2)\)
at that reference. Since \(L\) covers \(t_{-nR}\), its source
logarithms satisfy
\begin{equation}\label{iv:claim:K49:signed-period}
 4\log(L)_{\rm src}-\log(L^4)_{\rm src}
   =-n\bigl(4\log R-\log(4R)\bigr)
   =-n(2\omega_1+2\omega_2).
\end{equation}
The map on the source Lie algebra and period lattice is
\(z\mapsto-nz\), with the same map as its inverse because
\(n=\pm1\). Its central value is \(-2n(1+i)\).
The full line-period vector is the difference of the two
lifted line logarithms with their Cartier factors of automorphy.
It is carried as an integral annular cochain in the full root
atlas, including its Cartier factors of automorphy.

Use \hyperref[iv:k41:part:interval]{the complete source and line construction} of \cref{iv:correction:P3K.41} at the stated root indices.
The exact finite-unit conjugation has a useful elementary form.
In the input-scalar convention, let a cap map be
\(A'=\beta A\), where \(\prod_{j=0}^{m-1}\beta(D^jz)=1\)
and its central character has already been matched. Put
\(g=\log\beta\), with central value zero, and
\begin{equation}\label{iv:k49:eq:finite-unit}
 f(z)=-\frac1m\sum_{j=0}^{m-1}j\,g(D^jz).
\end{equation}
The norm-one equation and zero central value give
\(\sum_j g(D^jz)=0\). Reindexing the finite sum therefore gives
\(f(Dz)-f(z)=-g(z)\). Multiplication by \(e^f\) conjugates
\(A'\) to \(A\), since its input-scalar coefficient is
\(e^{f(Dz)}\beta(z)e^{-f(z)}=1\). Multiplication by
\(e^{-f}\) is the inverse conjugation. The maps and logarithms depend holomorphically
on the parameter on each chosen parameter chart. The finite
character is matched before this zero-central logarithm is taken.

\medskip\noindent\textbf{Relative Lie and integral cocycles.}
\phantomsection\label{iv:k49:part:lie-cocycles}

Use \hyperref[iv:k41:part:lie-sheaf]{the complete source and line construction} at the stated root indices.
Over a simply connected small parameter chart in the u-annulus,
the extending translation Lie bundle has
\begin{equation}\label{iv:k49:eq:lie-sequence}
 0\longrightarrow\mathcal O\delta\longrightarrow V
       \longrightarrow\mathcal O(-1)\longrightarrow0
\end{equation}
on the coarse source base. Use the retained local construction in
\hyperref[iv:k41:part:lie-sheaf]{the Lie-sheaf part} of
\cref{night:P3K.41}, at the comparison scope of
\cref{iv:correction:P3K.41}.
Indeed the root substitution sends the source dualizing vector
to \(z^k\) times the root vector, with its exact deck character
\(\zeta_m^k\), and \(0\le k<m\). Its invariant extension is
therefore the original source Lie line. The Weierstrass invariant
differential and \(I_u\) supply the relative line frames;
their extra u-powers are units on this parameter chart.

For \(\mathcal O(d)\), \(d\in\{-1,0,1\}\), use frames
\(e_\infty=q^d e_0\) on the two source-base charts. Write an
overlap coefficient \(a(q)=\sum_{j\in\mathbb Z}a_jq^j\), with
\(a_j=(2\pi i)^{-1}\int_{|\xi|=R}a(\xi)\xi^{-j-1}\,d\xi\)
on a fixed circle in the overlap. The exact splitting is
\begin{equation}\label{iv:k49:eq:laurent-split}
 a_0(q)=\sum_{j\ge0}a_jq^j,\qquad
 a_\infty(w)=-\sum_{j<0}a_jw^{d-j},\qquad
 a=a_0-q^d a_\infty(1/q).
\end{equation}
All exponents in \(a_\infty\) are nonnegative for these degrees.
The two series converge on their respective discs, and fixed
contours preserve holomorphic parameter dependence. The \(d=1\)
formula splits the vector extension; \(d=0,-1\) solve its two
component cocycles. For a finite-group vector one-cocycle
\(b_{gh}=b_g+g b_h\), put
\(\bar b=|\Gamma|^{-1}\sum_{h\in\Gamma}b_h\).
Reindexing gives \(b_g=\bar b-g\bar b\).
This solves the finite terms and proves the relative first
cohomology vanishing of \(V\), with its holomorphic solution
operator.

The exponential sequence is used on the entire root atlas and
its groupoid,
\begin{equation}\label{iv:k49:eq:period-sequence}
 0\longrightarrow H\longrightarrow V\longrightarrow\mathscr A
       \longrightarrow0.
\end{equation}
Here \(\mathscr A\) is the sheaf of extending translations and
\(H\) its integral period sheaf. On the good root the source
component group is zero. On the reduced \(III\) root,
\(m=4p-1\) is odd and \(mR=Q\). The
\hyperref[iv:k49:part:fourth-translation]{fourth-translation calculation}
gives \([R]=1\) in \(\Phi=\mathbb Z/2\), hence
\([Q]=m[R]=1\). Thus \(\Phi/\langle[Q]\rangle=0\)
in both branches. The remaining source fibres are \(I_1\)
or \(II\), as in the two \(E_7\) profiles of
\hyperref[iv:f53:part:data]{the source catalogue} of \cref{night:P3F.53}, so their
component groups are zero. The selected cusp has its
index-one component basis.
Consequently the component kernel in
\hyperref[iv:k41:part:lie-sheaf]{the translation-sheaf construction}
is all of \(\mathscr A\) in this domain. For a lifted
point in component \([T]=a[Q]\), compose with the full
\(B^a\), with inverse \(B^{-a}\), to reach the identity
component. Its source and line logarithms are the ones in
\hyperref[iv:k41:part:local-lift]{the local lifting construction}
of \cref{night:P3K.41}; the same deck power remains in the
atlas map. The atlas logarithms include
their finite-group transformation cochains. Their ordinary
overlap discrepancies and all finite cyclic-group discrepancies
form a total integral two-cocycle. Its finite terms retain the
equation \(A^m=B^n\), the central line character and
the period lift. The doubled period in \hyperref[iv:k49:part:fourth-translation]{the fourth-translation comparison} is carried
by that total cochain whenever parameter charts are changed.
Compare the two total integral two-cocycles, retaining the
ordinary and cyclic terms. The remaining \(V\)-valued one-cocycle
is solved by the preceding operator. Exponentiating gives the
chart translations; negating their Lie sections gives their
inverse maps.

All resulting local exponentials are the extending source/line
maps of \hyperref[iv:k41:part:local-lift]{the local lifting construction} in \cref{night:P3K.41}. At the cusp their two characters become bounded
holomorphic units after the integral component reindexing;
at every finite root they are the line lifts on the 
resolved source, with the stated finite character. These local
maps therefore transport the annular and Cox normal charts as
maps.

\medskip\noindent\textbf{Global scalars and analytic factorization.}
\phantomsection\label{iv:k49:part:scalar-factorization}

Use \hyperref[iv:k41:part:global-endpoint]{the complete source and line construction} at the stated root indices.
On the punctured source-parameter annulus the marked
Mordell--Weil group is \(\mathbb ZG\). Apply
\hyperref[iv:k41:part:local-lift]{the local lifting construction}
and \hyperref[iv:k41:part:global-endpoint]{the global valuation equation}
of \cref{night:P3K.41} to the parameter-dependent source.
Write its source translation as \(jG\) and its line lift as
\(h(t)U_G^j\). With the supplying orders \(e_i,e_c\), root
orders \(m_i\), and integer suspension reindexing \(\ell_{\rm deck}\),
the equations are
\begin{equation}\label{iv:k49:eq:global-orders}
 e_c+\sum_{i\ne c}\frac{e_i}{m_i}=-\frac1b,\quad
 \operatorname{ord}_i h=-\frac{j e_i}{m_i},\quad
 \operatorname{ord}_c h+j e_c=-\ell_{\rm deck}.
\end{equation}
Every finite order in the middle formula is integral, including
its finite character. Rational divisor degree gives \(j/b-\ell_{\rm deck}=0\),
hence \(j=b\ell_{\rm deck}\). For the full norm ratio
\(\rho=B_0^{-1}/U_G^b\), the functions \(h,\rho^{\ell_{\rm deck}}\)
have the same divisor. Their quotient is a nonzero scalar \(c\);
the complete endpoint is \(hU_G^{b\ell_{\rm deck}}=cB_0^{-\ell_{\rm deck}}\).
On the suspension quotient it acts as \(c\lambda^{\ell_{\rm deck}}\).
Evaluation at a fixed ordinary origin proves holomorphic
dependence of this scalar on the parameter. Conversely scalar
multiplication and its reciprocal extend in all root and cusp
charts. Equality of a scalar with a suspension power forces the
corresponding integer multiple of \(bG\) to vanish. Its infinite
order forces that power to be zero and then the scalar to be one,
so the action is faithful.
This identifies the full relative global translation group with
physical \(\mathcal O^*\), including its finite endpoints.
The integer \(\ell_{\rm deck}\) indexes this global endpoint; the scalar
rescaling below uses its prescribed integer \(k\).

Here is the explicit parameter factorization used for locally
constructed family comparisons. Cover a slightly larger round
\(u\)-annulus by two angular charts \(U_+,U_-\), with simply connected
overlap components. Write the scalar transition as c and
choose a holomorphic logarithm \(\ell\) on each overlap
component. Choose a smooth angular partition \(\chi_++\chi_-=1\)
subordinate to these charts, and put
\begin{equation}\label{iv:k49:eq:scalar-partition}
 b_+=\chi_-\ell,\qquad b_-=-\chi_+\ell.
\end{equation}
These are extended by zero away from the respective overlap
supports. They satisfy \(b_+-b_-=\ell\), and
\(\bar\partial b_+=\bar\partial b_-\) is a globally defined
smooth (0,1)-form \(\eta=f(u)d\bar u\). Choose a radial cutoff
equal to one on a smaller closed annulus carrying the loop and
compactly supported in the larger annulus. Extend the cut-off
coefficient by zero to the plane and set
\begin{equation}\label{iv:k49:eq:cauchy-potential}
 \Psi(u)=\frac1\pi\int_{\mathbb C}
             \frac{\widetilde f(w)}{u-w}\,dA(w).
\end{equation}
The distribution identity
\(\bar\partial_u(1/(\pi(u-w)))=\delta_w\) gives
\(\bar\partial\Psi=\eta\) on the smaller annulus. Thus
\begin{equation}\label{iv:k49:eq:scalar-factors}
 h_+=e^{b_+-\Psi},\qquad h_-=e^{b_--\Psi}
\end{equation}
are nonvanishing holomorphic functions with \(h_+/h_-=c\).
When the local comparison maps have the arrow
\(I_+=cI_-\), the maps \(h_+^{-1}I_+\) and
\(h_-^{-1}I_-\) glue. Their inverse maps are
\(I_+^{-1}h_+\) and \(I_-^{-1}h_-\), equal on the overlap
by the same equation. Every multiplier is a physical scalar
acting on the specified line and normal coordinates. This gives the analytic factorization, including
both overlap components and any winding of c.

For the scalar rescaling \(\lambda=v^N\lambda_0\),
write \(N=km\), \(v=u^3\), and
\(\tau_u=\log u/(2\pi i)\). The old and new ordinary forward decks
are \(q_{\mathrm{old}}^{3kn}\) and
\(q_{\mathrm{new}}^{3kn}\); their ratio is
\(u^{-12kn}\). The compensating scalar cochain is
\begin{equation}\label{iv:k49:eq:quadratic-cochain}
 c_0(\tau_u)=\exp\bigl(2\pi i\,6kn\,\tau_u(\tau_u-1)\bigr),
 \qquad \frac{c_0(\tau_u+1)}{c_0(\tau_u)}=u^{12kn}.
\end{equation}
Its reciprocal is the inverse cochain. In the forward endpoint
square the product of the deck ratio \(u^{-12kn}\) and this
cochain ratio is one. Both are maps on the stated logarithmic
parameter cover; the remaining scalar transitions are treated
by the factorization just given.

\medskip\noindent\textbf{Continuation of the full annular marking.}
\phantomsection\label{iv:k49:part:annular-marking}

Fix \(v_*=u_*^3\). Transport the full old ordinary-to-cap map
at \(u_*\) through \(I_{u_*}\) and its Cartier-line arrow,
including its root cut, signed norm, prescribed \(d\delta\)
and every period in its lifted logarithm. Denote this map
by \(F^*\). We construct \(F_0\) with precisely that reference
value and those integral and finite data.
The new analytic norm root uses the transported old value at this
reference point and the same prescribed finite character. Its
nonvanishing norm unit extends on the root polydisc, so this branch
continues analytically there. The finite unit conjugation in \hyperref[iv:k49:part:fourth-translation]{the fourth-translation comparison}
is included before \(F^*\) is regarded as a map into that new cap.

Choose a fixed cap-overlap annulus C in the T-base sufficiently far
from the colliding finite fibres. All source fibres above C remain
smooth elliptic curves for v in a full sufficiently small disc D,
including \(v=0\). The root source, its corrected Cartier line,
its division branch and its normalized \(A_0\) extend on this product by
the displayed good/reduced equations and resolved line diagrams.
At a fixed sufficiently small reference scalar, the ordinary and
cap norm quotients are therefore smooth proper families of compact
complex tori over \(C\times D\).

There are local comparison maps on this whole product.
Cover C by two angular charts \(C_+,C_-\). Choose a root branch \(z_i(q)\)
on each. Restriction to that chosen sheet gives a map from the
ordinary pullback line quotient to the cap quotient. It has no
residual quotient: an element \(A^jB^h\) fixing that sheet has
\(j=mk\), and is exactly \(B^{nk+h}\). Thus the fibre on the
chosen sheet is precisely \(N^\times/\langle B\rangle\).
The source/Cartier identification supplies the claimed local map.
On overlap, its map between sheets is the indicated power
of \(A_0\), including its line character and the relation \(A_0^m=B_0^n\).
This description continues through \(v=0\) on C; no singular source
fibre occurs in this overlap annulus.

The two local comparisons differ by translations in the 
Jacobian family J over \(C\times D\). Its Lie bundle V is holomorphically
trivializable there by the source dualizing vector, physical delta,
and the same additive Cauchy splitting of their extension. One can
also use the constant-factor-of-automorphy presentation of
the degree-zero elliptic line on each simply connected angular
chart. Its periods and marked Picard point are holomorphic in
(q,v), including at \(v=0\). These frames come from the source differential, physical line
and Cartier factors of automorphy of this Jacobian family.

Correct each local comparison on \(C_i\times\{v_*\}\) to equal \(F^*\). The required
translation has a holomorphic logarithm on the simply connected
\(C_i\). Extend its coefficients in the just specified Lie frame
holomorphically in v, and exponentiate. This makes local 
maps \(E_i\) on \(C_i\times D\) satisfying \(E_i|_{v_*}=F^*\).

Their overlap translation is the identity at \(v_*\). It therefore has
a unique holomorphic Lie logarithm \(\ell_{ij}(q,v)\) whose value
at \(v_*\) is zero. To construct it, lift along the simply connected
v-disc through the exponential covering of the smooth torus
family, starting at zero; uniqueness gives holomorphic dependence
on q as well. The overlap components are simply connected. Any
ordinary or finite-group discrepancy of these logarithms is an
integral period and is zero at \(v_*\). It remains zero throughout D.
The free-sheet description carries every \(A_0\) power, its
finite line character and its norm relation to these overlap
maps. Their cyclic-group terms are included before the
logarithms are chosen.

Thus \(\ell_{ij}\) is a \(V\)-valued one-cocycle, vanishing
at \(v_*\). Apply the q-variable Cauchy splitting with contours and
partition independent of v. The integrals preserve holomorphic
v-dependence and vanish at \(v_*\). Write the overlap convention as
\(E_i=\exp(\ell_{ij})E_j\), and the solved cochains as
\(\ell_{ij}=b_i-b_j\). Then \(\exp(-b_i)E_i\) glue,
with inverse \(E_i^{-1}\exp(b_i)\), to the holomorphic comparison
\begin{equation}\label{iv:k49:eq:annular-comparison}
             F_0:\mathcal Y|_{C\times D}
                         \longrightarrow\mathcal C|_{C\times D},
                   \qquad F_0|_{v_*}=F^*.
\end{equation}
Thus \(F_0\) is continuation in the Hom/source-period torsor
by the displayed source/line translations and their inverses.
The integral T-annulus cocycle of this map is locally constant in
v in its transported period lattice. At \(v_*\) it is exactly that of
\(F^*\), so it retains the prescribed \(d\delta\) and full reduced doubled
period throughout \(D\). The cochains vanish at \(v_*\), so
the full reference value and its absolute annular marking are fixed.
The physical delta part has the coordinate check
\(q_{\rm old}^d=u^{-4d}q_{\rm new}^d\). Its q-order is d
on both sides. The remaining u-unit is retained in the physical
scalar comparison, while the annular order remains \(d\).

\medskip\noindent\textbf{Chain maps and the base-direction cocycle.}
\phantomsection\label{iv:k49:part:chain-maps}

On a cut angular chart, the constructed \(F_0\) lifts to a
nonzero-line map. Lift the value of the marked origin through the
regular covering \(N^\times\to N^\times/\langle B_0\rangle\).
The cut annulus times D is simply connected, so this gives a
holomorphic source point and a nonzero line vector. The
\hyperref[iv:k41:part:local-lift]{degree-zero Hom-line construction} of \cref{night:P3K.41} then gives an invertible
line lift over the source fibre; its multiplier is holomorphic
and nonzero through \(v=0\). It commutes with \(B_0\) by the 
constant-factor-of-automorphy calculation. On two such charts
the maps differ by their integral powers of \(B_0\), with
inverse differences the opposite powers.
Every such line map also commutes with physical scalar
multiplication. Hence its \(B_0\) commutation is the exact commutation
with the rescaled suspension \(v^N\lambda_0B_0\) as well;
no change of the source lift is made at that step.

Consequently these maps act in the finite-cap chain charts by
the source map and
\begin{equation}\label{iv:k49:eq:chain-coefficient}
 (X_j,Y_j)\longmapsto
           (a(q,v)X_j,a(q,v)^{-1}Y_j),
\end{equation}
with \(a\) a nonzero holomorphic unit through \(v=0\).
The inverse uses the inverse source translation, then its
reciprocal coefficient at that source point:
\((X_j',Y_j')\mapsto(a^{-1}X_j',aY_j')\) in these
rigidified base-dependent coordinates. Their integral
deck ambiguities are retained as the corresponding chain-index
translations. In particular, for \(N=km\) the root A shifts
the index by kn, B by km, and the sheet relation remains
\(A^m=B^n\). The prescribed \(d\delta\) changes only the retained
single-valued line multiplier on the overlap; q is nonzero
there, so that multiplier also extends through \(v=0\).
Here a(q,v) denotes the multiplier in the chosen rigidified
constant-factor line coordinates of the degree-zero
line. The Cartier-to-rigidified coordinate maps are carried
with it. The coefficient in an original Cartier frame is
obtained by conjugating this multiplier by those frame maps;
the inverse reverses their order.

For the rescaled scalar put
\(q_1=T-T_0(v)\), \(q_\infty=1/T\), and
\(h=1-T_0(v)q_\infty=q_1q_\infty\). On the inherited
logarithmic cuts put \(t_v=\log v/(2\pi i)\),
\(s_1=\log q_1/(2\pi i)\), \(s_\infty=\log q_\infty/(2\pi i)\)
and \(s_h=s_1+s_\infty\). This defines the full logarithm
of \(h\), with every integral change of cut included. The
cochain and its two origins are
\begin{equation}\label{iv:k49:eq:annular-origins}
 F=F_0+nk\,t_v s_\infty\delta,\qquad
 o_{\rm ord}=nk\,t_v s_1\delta,\qquad
 o_{\rm cap}=nk\,t_v s_h\delta.
\end{equation}
Addition here is cap-side physical Lie translation. Its
inverse subtracts that translation and then applies \(F_0^{-1}\).
Since \(s_h=s_1+s_\infty\),
\begin{equation}\label{iv:k49:eq:origin-cancellation}
 F+o_{\rm ord}-o_{\rm cap}=F_0.
\end{equation}
A positive root-cut continuation multiplies the new line
coordinate by \(v^{nk}\), exactly its chain shift kn, with
the same \(A_0\) source and line map. The parameter deck is the
retained pair \(q_1^{nk},h^{nk}\), and
\(F_{t_v+1}R_{\rm ord}=R_{\rm cap}F_{t_v}\) is unchanged.
The inverse arrows are \(q_1^{-nk},h^{-nk}\). The identity
\(q_\infty^{nk}q_1^{nk}=h^{nk}\) proves the full forward
square; taking inverses proves its reverse. The maps extend
in the chain atlas with its prescribed root, Cartier and
norm maps and integral chain shifts.

The ordinary origin is defined on its logarithmic chart.
With the convention
\(\eta=\zeta-o_{\rm ord}\) and
\(o_{\rm ord}=nk\,t_v s_1\delta\), positive continuation
of \(q_1\) at fixed old coordinate changes
\begin{equation}\label{iv:k49:eq:ordinary-cut}
 \eta\longmapsto\eta-nk\,t_v\delta,
 \qquad V_\eta\longmapsto v^{-nk}V_\eta.
\end{equation}
Its inverse gluing arrow multiplies by \(v^{nk}\). Positive
\(q_\infty\) continuation has \(s_1\mapsto s_1-1\) and hence
the opposite sign, giving the \(v^{nk}\) cap-cut factor above.
These mutually inverse arrows are defined on the stated
punctured parameter domain and carry the same integral cut data.

Now compare the old u-family with the pullback of this marked
v-family on the u-annulus. At \(u_*\) the source, line, cap and cusp
maps agree, with the reference annular arrow just constructed.
All their integral base-direction total two-cocycles therefore
agree at that point. Under the \(I_u\) identification of
period lattices, their difference is a locally constant class:
choose atlas logarithms on a small simply connected parameter
chart and retain each ordinary, finite-group and cusp period
discrepancy. These discrepancies are integral and continuous.
The explicit root maps, line-unit conjugations and toric unit
maps in \hyperref[iv:k49:part:source]{the source maps} and \hyperref[iv:k49:part:fourth-translation]{the fourth-translation comparison} identify the local models in every such chart.
The zero difference at \(u_*\) consequently stays zero under their
parameter continuation around the connected annulus.
In particular the doubled period is carried as an integral
one-cochain on every change of parameter chart.

This establishes the base-direction discrete equality required
by \hyperref[iv:k49:part:lie-cocycles]{the relative Lie construction} for the specified reference marking. The relative coherent
solution in that section therefore gives local family
isomorphisms on each simply connected parameter chart, with all
root/cusp and annular maps retained.

\medskip\noindent\textbf{The global family isomorphism.}
\phantomsection\label{iv:k49:part:global-map}

The ratio of two such local comparisons is a global extending
translation of the same marked compactified family. \hyperref[iv:k49:part:scalar-factorization]{The scalar factorization}
identifies it with a holomorphic physical scalar, including
every finite-kernel endpoint. Apply its explicit two-angular-chart
factorization on a smaller u-annulus carrying the chosen loop.
The corrected local maps glue to a holomorphic
delta-equivariant family isomorphism from the old u-family to
the pullback under \(v=u^3\) of the constructed v-family, with \(F_0\)
marked as in \hyperref[iv:k49:part:annular-marking]{the annular-marking construction}. For the rescaled scalar the quadratic
cochain of \hyperref[iv:k49:part:scalar-factorization]{the scalar factorization} is included in its forward endpoint square;
its one-step ratio is \(u^{12kn}\), the exact compensating ratio.

Each local map is a composition of the source/Cartier arrow,
the specified extending root or toric translations and physical
scalar multiplication. Reversing their order and using their
displayed inverses gives its inverse. The scalar factorization
makes these inverses agree on overlaps. Thus the holomorphic
family isomorphism \(\mathcal I\) and \(\mathcal I^{-1}\) carry
the physical circle, the specified fan and the complex fibres
over the entire smaller annulus.

\medskip\noindent\textbf{Oriented mapping tori.}
\phantomsection\label{iv:k49:part:mapping-tori}

Use the rescaled new family
\(\lambda=v^N\lambda_0\), with \(N=km\), and its pullback
\(\lambda=u^{3N}\lambda_0\). The isomorphism just constructed
is a map of these families, including their closing
arrows. A positive u-circle maps to three positive v-circles.
Pull back a connection from the v-family and transport it by
the isomorphism. The resulting parallel transport around
u is the third iterate of that around v, conjugated by the
reference-fibre map \(J=\mathcal I|_{u_*}\). Thus
\(J\Phi_{\rm old,u}=\Phi_{\rm new,v}^{\,3}J\).
With \((x,1)\sim(\Phi x,0)\), the maps
\begin{equation}\label{iv:k49:eq:torus-inverse}
 [x,s]\longmapsto[Jx,s],\qquad
 [y,s]\longmapsto[J^{-1}y,s]
\end{equation}
are well-defined inverse diffeomorphisms. They preserve orientation:
\(J\) is holomorphic on each fibre and the parameter direction
is positive. Consequently the oriented mapping tori satisfy
\begin{equation}\label{iv:k49:eq:return-proof}
 M_{\Phi_{\rm old,u}}\cong M_{\Phi_{\rm new,v}^{\,3}},
 \qquad
 [\Phi_{\rm old,u}]=3[\Phi_{\rm new,v}]\quad\text{in }\Theta_7.
\end{equation}
Equivalently the left mapping torus is the degree-three
parameter pullback of the new mapping torus. The
physical return uses the inverse closing arrow on both sides;
the family isomorphism intertwines those arrows, so this
parameter direction is positive. Concatenation of the three
positive transports gives the displayed sum in \(\Theta_7\)
at the specified scalar rescaling.

\end{proof}

\subsection{Circle traces and integral variation}\label{iv:subunit:k51}
\begin{theorem}[Circle-trace variation]\hypertarget{tag-02UX}{}\label{night:P3K.51}
\StatementRecord{night:P3K.51}{proved}{02UX}{\SeriesRef{iv:correction:P3K.29}, \SeriesRef{night:P3K.48}, \SeriesRef{iv:correction:P3K.50}}

Use the ordinary plumbing product of \cref{night:P3K.48} for the
positive selected-cusp source loop, with its fixed nonzero scalar,
unchanged \(III^*\) cap, finite pair and initial fan. Put
\(C=C_0\cup C_1\cup C_2\) and
\(E_C=S^6\setminus\mathring N(C)\).
Let \((m_0,m_1,m_2)\) be its positive complex normal meridians
and \((D_0,D_1,D_2)\) their integral relative dual basis,
\(m_j\cdot D_i=\delta_{ji}\), from
\hyperref[iv:k29:part:duality]{the retained exterior construction} of \cref{iv:correction:P3K.29}.
The common-exterior variation matrix is
\begin{equation}\label{iv:k51:eq:matrix}
 V=\begin{pmatrix}0&6&-6\\6&0&0\\-6&0&0\end{pmatrix}.
\end{equation}
Its entries are computed below from the physical circle traces,
generic normal sections, vertex-link paths and relative action prism.
\end{theorem}
\begin{proof}\leavevmode\par

\paragraph{Circle actions and their trace maps}\label{iv:k51:part:trace-maps}

On each curve take the positive real path \(z=\tan\chi\),
\(0\leq\chi\leq\pi/2\), with its endpoints in the two vertex
charts. Write
\(U(z)=(1+jz)/\sqrt{1+|z|^2}\); on this path it is
\(U=\cos\chi+j\sin\chi\), with inverse
\(U^{-1}=\cos\chi-j\sin\chi\). The normal sphere coordinate
is \(q_i=UQ\). We compute first at the constant section \(q_i=1\),
then carry the result to a generic constant section below.
The based normal product is \(T_-(Q)=HQH^{-1}\) for \(C_0,C_2\)
and \(T_+(Q)=HQH\) for \(C_1\), with \(H\) from
\cref{iv:k48:eq:OP.6}. The physical circle angle is \(\phi\),
and \(E=e^{i\phi/2}\).

For the full units put
\(B_i=\mathcal D_iT_i\), with \(\mathcal D_i\) from
\cref{iv:k48:eq:full-unit-factors} and
\(B_i^{-1}=T_i^{-1}\mathcal D_i^{-1}\).
Let \(z_0(\phi)=z\), \(z_1(\phi)=e^{i\phi}z\), and
\(z_2(\phi)=e^{-i\phi}z\). The original normal actions are
\(R_0(Q)=QE^{-2}\), \(R_1(Q)=E^{-1}QE^{-1}\), and
\(R_2(Q)=EQE^{-1}\). The transported normal arrow is
\begin{equation}\label{iv:k51:eq:full-action}
 \mathcal A_i(\phi)=
 U(z_i(\phi))B_iR_i(\phi)B_i^{-1}U(z)^{-1},\qquad
 \mathcal A_i(\phi)^{-1}=
 U(z)B_iR_i(-\phi)B_i^{-1}U(z_i(\phi))^{-1}.
\end{equation}
The second arrow is over the reversed base rotation. All factors
are evaluated at the unchanged radial coordinate and parameter.
On unit spheres the forward map is
\(q\mapsto\mathcal A_iq/\|\mathcal A_iq\|\), and its inverse is
\(q'\mapsto\mathcal A_i^{-1}q'/\|\mathcal A_i^{-1}q'\|\).
Positive homogeneity verifies both composites. These are the
maps on the carried normal metric and rounded boundary of
\cref{iv:k48:eq:OP.19}. Scaling the based logarithms in
\(\mathcal D_i\) gives their periodic homotopy to the angular
formulas. At each endpoint the diagonal maps commute with the
original physical action, so both vertex actions stay fixed
throughout this homotopy.

On \(C_0\) the source point is fixed. On \(C_1,C_2\) it moves
by \(z\mapsto e^{i\phi}z,e^{-i\phi}z\), respectively. The exact
Hopf representatives satisfy
\begin{equation}\label{iv:k51:eq:CT.1}
 U(e^{i\phi}z)=E^{-1}UE,\qquad
 U(e^{-i\phi}z)=EUE^{-1}.                         
\end{equation}
Substitute \(Q=U^{-1}\), undo \(T_i\), apply the original
physical normal action just displayed, and then redo \(T_i\) and the
source Hopf representative at the moved point. This gives
\begin{equation}\label{iv:k51:eq:CT.2}
 \begin{aligned}
 F_0&=H E^{-2}H^{-1},\\
 F_1&=E^{-1}UEH E^{-1}H^{-1}U^{-1}H^{-1}E^{-1}H,\\
 F_2&=EUE^{-1}H E H^{-1}U^{-1}H E^{-1}H^{-1}.
 \end{aligned}                                           
\end{equation}
Each map closes at \(\phi=2\pi\): the four half-angle signs in
\(F_1,F_2\) multiply to one, and \(E^{-2}=1\) in \(F_0\).
It also closes at \(\theta=2\pi\). At the initial parameter and
at either radial endpoint, the values are
\((F_0,F_1,F_2)=(E^{-2},E^{-2},1)\), independent of \(\theta\).
Subtracting the initial-parameter trace therefore gives a closed
relative three-cycle. Its normal-sphere degree is computed with
domain orientation \(d\chi\wedge d\theta\wedge d\phi\).

\paragraph{Axis degrees and the quaternion volume}\label{iv:k51:part:degrees}

Write
\begin{equation}\label{iv:k51:eq:axes}
 h=UiU^{-1},\qquad a=UHiH^{-1}U^{-1},\qquad
 v=HiH^{-1},\qquad w=H^{-1}iH.
\end{equation}
Each is constant in \(\theta\) at both radial ends. As maps from
the cylinder with its ends collapsed, their outward-sphere degrees
are
\begin{equation}\label{iv:k51:eq:CT.3}
             \deg h=0,\qquad \deg a=3,
             \deg v=3,\qquad \deg w=-3.             
\end{equation}
The first is independent of \(\theta\), and the third is computed in \cref{iv:k48:eq:OP.17}.
For the second, the exact homotopy
\(U_t=\cos(t\chi)+j\sin(t\chi)\) gives
\(U_tvU_t^{-1}\); it keeps each end independent of \(\theta\),
so it is a homotopy on the collapsed cylinder. For the fourth, the
same three inverse images of \(-i\) as in \cref{iv:k48:eq:OP.15} have \(H=j\).
Direct differentiation gives
\begin{equation}\label{iv:k51:eq:inverse-axis-derivatives}
             \partial_s w=-4\vartheta'(s)k,
             \partial_\theta w=3j.
\end{equation}
The positive bump in \cref{iv:k48:eq:radial-function} gives
\(\vartheta'(1/2)=\pi e^{-16}/(2\int_0^1\varpi)>0\).
The curve radial map used in the plumbing also has
\(ds/d\chi>0\) at this level. Since \((-i,k,j)\) has the
orientation \((i,j,k)\), the displayed derivative has negative
sign at each of the three preimages. All three are regular,
and their signs sum to \(-3\).

For an axis map \(n\) of degree \(d\), the map
\(\exp(\phi n/2)\) on this cylinder times \([0,2\pi]\) has
normalized third integral \(d\), while its inverse has integral
\(-d\). Indeed the positive quaternion volume is
\(\sin^2 t\,dt\wedge\Omega_{S^2}\); substituting
\(t=\phi/2\) gives
\(4\pi d\int_0^\pi\sin^2t\,dt/(2\pi^2)=d\).
A full-angle inverse \(\exp(-\phi n)\) gives \(-2d\).

The full-angle formula with axis \(v=HiH^{-1}\) gives
\(\deg F_0=-2\deg v=-6\). The other two words factor as
\begin{equation}\label{iv:k51:eq:CT.4}
 \begin{aligned}
 F_1&=E^{-1}\exp(\phi h/2)
                  \exp(-\phi a/2)\exp(-\phi w/2),\\
 F_2&=E\exp(-\phi h/2)
                  \exp(\phi a/2)\exp(-\phi v/2).
 \end{aligned}                                           
\end{equation}
The Maurer--Cartan product formula in \cref{iv:k48:eq:OP.21} makes the integrals additive
here. At the radial ends every factor is independent of \(\theta\),
so the boundary two-forms vanish; at \(\phi=0,2\pi\) every factor
is a constant central sign, so they also vanish. The two parameter
faces cancel because the factors are periodic. Consequently
\begin{equation}\label{iv:k51:eq:CT.5}
               \deg F_0=-6,\qquad
               \deg F_1=0-3+3=0,\qquad
               \deg F_2=0+3-3=0.                    
\end{equation}
The zero-winding unit factors have their carried based homotopy;
through it the full-unit physical action is exactly the action in \cref{iv:k48:eq:OP.19}. This
computes the degrees of these specified local orbit trace maps.
The following construction closes these edge traces with their
vertex paths and applies the relative action prism.

\paragraph{Graph cycles and integral variation}\label{iv:k51:part:relative-chains}

Choose the invariant coordinate balls and Hermitian normal
tubes first, with equivariant rounding. Restrict the ordinary product
to their boundaries and use positive radial normalization on each
normal sphere; the transported metric is retained as in \cref{iv:k48:eq:OP.19}. Thus
the physical action preserves every boundary before applying
the ordinary coordinates. The retained cellular basis of
\hyperref[iv:k29:part:duality]{the exterior construction} of \cref{iv:correction:P3K.29} has graph generators
\(\gamma_j=a_j-a_0\), each \(a_i\) running from the first vertex
to the second. Lift their curve-interior paths to the plumbing
boundary by a constant generic normal-sphere section \(q_i=q_*\).
Generic means that at both ends both normal coordinates are
nonzero, avoiding the other two curve axes. Such constants form an
open dense set. Join the endpoints by fixed paths in the reference
vertex link, the five-sphere with the three axis-circle tubes
removed. The connecting paths can be explicit. Arrange the two
endpoints in the open set with all three coordinates nonzero, and
write their coordinates as \(r_ke^{it_k}\), \(r'_ke^{it'_k}\), with
\(\sum r_k^2=\sum(r'_k)^2=1\). Choose one real argument for each
endpoint coordinate and use
\begin{equation}\label{iv:k51:eq:vertex-path}
 z_k(s)=\sqrt{(1-s)r_k^2+s(r'_k)^2}\,
                 e^{i((1-s)t_k+st'_k)}.
\end{equation}
All coordinates remain nonzero and \(\sum_k|z_k(s)|^2=1\).
Choose the axis tubes by \(\sum_{\ell\ne k}|z_\ell|^2<\epsilon_k\).
The complementary inequalities are preserved by the displayed
convex combination of squared moduli. The physical circle changes
only phases, so its traces obey the same inequalities. Swapping
the endpoint data gives \(z_k(1-s)\), the same path with reversed
orientation. These connectors are fixed in the reference vertex and
independent of the parameter.

The ordinary vertex maps in \cref{iv:k48:eq:OP.1} commute with the physical circle, so
the transported action on these vertex connectors is independent
of the parameter. The edge-end traces have the same property. Choose \(q_*\ne-1\) in the stated open dense set. The path
\(q(\lambda)=((1-\lambda)+\lambda q_*)/
\|(1-\lambda)+\lambda q_*\|\), \(0\le\lambda\le1\),
has nonzero denominator. Substituting it into
\cref{iv:k51:eq:full-action} gives a homotopy of trace maps with
parameter-independent radial ends. Hence the degrees at this
generic section are the degrees computed at \(q_i=1\).

Here is the exact meridian projection, including the endpoints.
Each edge block is an annulus times its normal three-sphere.
The trace at either end is independent of the parameter circle.
Fill its two-torus by \(D^2_\theta\times S^1_\phi\), with the map
constant in \(D^2_\theta\). This closes the local three-chain
inside the edge block by chains of rank at most one. Its third
homology is the normal \(\mathbb Z\), measured by \cref{iv:k51:eq:CT.5}, and its
inclusion in the common exterior takes that generator to the
positive complex normal meridian \(m_i\). The same endpoint
fillings on the vertex connectors leave cycles factoring through
a two-dimensional space, since the entire vertex trace is
parameter-independent. Their third homology classes vanish.
Thus the closed graph-loop trace, in the orientation
parameter--circle--path, is exactly
\begin{equation}\label{iv:k51:eq:CT.6}
 [K\gamma_j]=[F_j]-[F_0]=6m_0,\qquad j=1,2.       
\end{equation}
The cyclic permutation from path--parameter--circle to
parameter--circle--path has sign \(+1\). The displayed fillings
and parameter-independent factorization give zero vertex class.

Choose relative two-chains \(x_j\) with \(\partial x_j=\gamma_j\).
They exist because \(H_1(E_C)=0\). The retained integral cellular
calculation gives \(H_1(C)=\mathbb Z^2\), \(H_2(C)=\mathbb Z^3\)
and no higher cohomology. Its oriented normal dual cells give
\(H_1(E_C)=H_2(E_C)=0\) and
\(H_3(E_C)=\bigoplus_i\mathbb Zm_i\). For the positive physical circle
trace \(\Delta c=a_*([S^1_\phi]\times c)\), the boundary identity
is \(\partial\Delta=-\Delta\partial\). The map from the plumbing
boundary to its regular-neighbourhood retract identifies its second
homology with \(H_2(C)\), with the positive complex sphere basis.
Indeed the relative groups in degrees two and three of the
neighbourhood and its boundary vanish by duality and
\(H^4(C)=H^3(C)=0\). On \(C_1\), the source rotation is
\(z\mapsto e^{i\phi}z\); circle--path orientation is opposite to
its complex orientation. On \(C_2\) the rotation has the opposite
sign and gives its positive complex sphere. The trace of the
\(C_0\) path projects to a one-dimensional path. Hence
\begin{equation}\label{iv:k51:eq:CT.7}
             \Delta x_1=D_1,\qquad
             \Delta x_2=-D_2.                         
\end{equation}
The signs can be read in the curve coordinate \(z=x+iy\).
At \(\phi=0\), the ordered pair \((\partial_\phi,\partial_s)\)
for \(z=r(s)e^{\pm i\phi}\) has determinant \(\mp rr'\)
relative to \((\partial_x,\partial_y)\). The minus sign in
\(\partial\Delta x=-\Delta\gamma\) therefore gives the stated
positive \(C_1\) and negative \(C_2\) boundary classes.

The boundary map identifies \(H_3(E_C,\partial E_C)\) with
\(H_2(\partial E_C)=\mathbb Z^3\). Indeed the boundary meridians
map isomorphically onto \(H_3(E_C)\), and \(H_2(E_C)=0\).
Under retraction to \(C\), \(\partial D_i\) is the positive
complex sphere \(C_i\): in the local ambient order
curve--radial--meridian, the positive pairing \(m_i\cdot D_i=1\)
orients its collar by minus radial--curve, whose inner boundary
has the positive curve orientation. This fixes the displayed
relative-cycle signs over \(\mathbb Z\).

Parametrize the positive source loop by \(\theta=2\pi t\),
\(0\le t\le1\). Let \(P_t:E_C\to E_t\) be ordinary-product
parallel transport with \(P_0=1\), and set \(a_t=P_t^{-1}\delta_tP_t\).
The return \(F=P_1\) satisfies \(a_1=F^{-1}a_0F\). Define the prism
\(Kc=a_*([I_t]\times[S^1_\phi]\times c)\). The boundary
formula is
\begin{equation}\label{iv:k51:eq:CT.8}
 \partial Kc=(\Delta_1-\Delta_0)c+K\partial c,
          \qquad F\Delta_1=\Delta_0F.                 
\end{equation}
Consequently
\begin{equation}\label{iv:k51:eq:chain-identity}
 (F-1)\Delta_0x
 =-F\partial Kx+F K\partial x+\Delta_0(Fx-x).
\end{equation}
The map \(F\) is the identity on the common boundary. Hence
\(F\gamma_j=\gamma_j\), and the boundary-meridian isomorphism
gives \(F_*=1\) on \(H_3(E_C)\). The chain \(Fx_j-x_j\)
is a two-cycle. Since \(H_2(E_C)=0\), write
\(Fx_j-x_j=\partial y_j\); then
\(\Delta_0(Fx_j-x_j)=-\partial\Delta_0y_j\).
Also \(K\gamma_j\) is closed, because its endpoint actions agree
on the boundary. Passing the displayed identity to integral
homology gives
\begin{equation}\label{iv:k51:eq:CT.9}
             \operatorname{Var}_3(\Delta_0x)
                           =[K\partial x].            
\end{equation}
Combining the graph trace, relative-cycle signs and prism identity
gives \(\operatorname{Var}(D_1)=6m_0\) and
\(\operatorname{Var}(D_2)=-6m_0\).
For this relative return, the
\hyperref[iv:k29:part:variation-symmetry]{integral doubling argument} of \cref{iv:correction:P3K.29}
gives \(V=V^t\): the doubled pairings
\(m_i\cdot D_j=\delta_{ij}\), \(D_j\cdot m_i=-\delta_{ij}\)
are preserved by \(D_j\mapsto D_j+\sum_iV_{ij}m_i\),
so \(-V_{ij}+V_{ji}=0\).
The retained \hyperref[iv:k50:part:fixed-variation]{fixed-curve computation}
retained by \cref{iv:correction:P3K.50} gives \(V_{00}=6-6=0\).
Thus
\begin{equation}\label{iv:k51:eq:CT.10}
 V=\begin{pmatrix}0&6&-6\\6&0&0\\-6&0&0\end{pmatrix}. 
\end{equation}

\end{proof}

\subsection{Extension across the unselected collision}\label{iv:subunit:k53}
\begin{theorem}[Unselected-collision extension]\hypertarget{tag-02UZ}{}\label{night:P3K.53}
\StatementRecord{night:P3K.53}{proved}{02UZ}{\SeriesRef{night:P3F.51}, \SeriesRef{iv:correction:P3K.41}, \SeriesRef{night:P3K.49}}

Use the marked source
\begin{equation}\label{iv:k53:eq:source-statement}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),
 \qquad T_0(v)=v^2-2v.
\end{equation}
Retain one III-star cap, the selected whole-zero \(I_1\) cusp,
its chosen periodic fan, and all source, Cartier line, finite
character and annular data of \cref{night:P3K.49}. Write
\(M_a=\mathcal O([aG]-[O])\), where \(aG\) is the group-law
multiple of the marked section. The cap is the good \(m=4p\)
branch for \((a,b)=(1,2)\), or the reduced \(m=4p-1\) branch
for \((a,b)=(2,1)\), with \(p\ge1\) and signed norm \(n=\pm1\).
At the two unselected fibres colliding at \(v_*=1/8\), use the
unmodified source neighbourhood.

For the prescribed integer \(k\), the canonical continuation with
scalar \(\lambda(v)=v^N\lambda_0\), \(N=km\), extends to a
smooth proper holomorphic family over a disc around \(v_*\).
Its root, line and annular maps continue their full reference
values and finite characters.
The scalar is in the common contracting range, with its
radial comparison retained. Consequently the positive
local return has oriented class zero in \(\Theta_7\), and
its mapping torus is oriented-diffeomorphic to \(S^1\times S^6\).
An averaged connection gives the corresponding smooth
trivialization carrying the physical circle.

\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par

\paragraph{The collision graph and the selected node}\label{iv:k53:part:source}

Use the Weierstrass model
\begin{equation}\label{iv:k53:eq:source-proof}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),
 \qquad T_0=v^2-2v.
\end{equation}
The other two critical values are
\begin{equation}\label{iv:k53:eq:critical-values}
 T_\pm=\frac{1+4v\pm(1-8v)^{3/2}}8.
\end{equation}
At \(v_*=1/8\) they coalesce at \(T_*=3/16\). Their singular
point is \((X,Y)=(-1/4,0)\). Write the equation as \(F=0\), with
\begin{equation}\label{iv:k53:eq:polynomial}
 F=Y^2-X^3-(1-2v)X^2-TX-v^2.
\end{equation}
Then \(F_T=1/4\) at that point. The total source near the
collision is the graph
\begin{equation}\label{iv:k53:eq:collision-graph}
 T=\frac{Y^2-X^3-(1-2v)X^2-v^2}{X},
\end{equation}
in the coordinates \((X,Y,v)\), with \(X\ne0\). The inverse
forgets \(T\); substitution in \(F\) verifies both composites.
Projection to \(v\) is therefore a submersion through the type-II
fibre. This graph chart covers the colliding pair in its unchanged
source neighbourhood.

The selected value is \(T_0(v_*)=-15/64\), which is distinct
from \(T_*\). Its nodal equation is exactly
\begin{equation}\label{iv:k53:eq:selected-node}
 Y^2=(X-v)^2(X+1).
\end{equation}
Choose the holomorphic branch \(\rho(v)=\sqrt{1+v}\) on a small
disc \(D\) around \(v_*\), with its reference value fixed. The node
preimages are \(s=\pm\rho(v)\) in the normalization
\(X=s^2-1\), \(Y=s(s^2-1-v)\). Away from the node its inverse
is \(s=Y/(X-v)\); the two limiting values give the two labelled
branches. The branch \(\rho\) is single-valued on \(D\).
The physical selected height is
\(q_1=T-T_0(v)\); the parameter Morse map and the Tate coordinate
retain the holomorphic nonzero unit \(q_T/q_1\). The marked point
\begin{equation}\label{iv:k53:eq:marked-point}
 P_G=\frac{1+\rho(v)}{1-\rho(v)}
\end{equation}
is the value at \(s=-1\) of
\(P=(s-\rho)/(s+\rho)\), whose inverse is
\(s=\rho(1+P)/(1-P)\). Shrink \(D\) so that \(v\), \(\rho\)
and \(1\pm\rho\) are nonzero. The theta/Cartier maps and
their inverses from \cref{night:P3K.49} then extend with their
integral reindexing and full height unit. The fixed periodic fan
uses the same integral monomials over \(D\); its unit coefficients
and their reciprocals are holomorphic there.

The sections \(G\) and \(O\) remain smooth and avoid the colliding
point. Thus the divisor line
\(M_a=\mathcal O([aG]-[O])\) extends over the entire source family,
with its marked local divisor equations.

\paragraph{Source coordinates and cap roots}\label{iv:k53:part:roots}

On \(D\), choose
\(u(v)=\frac12\exp(\frac13\operatorname{Log}(8v))\), with the
logarithm zero at \(v_*\). Then \(u(v)^3=v\). The map
\begin{equation}\label{iv:k53:eq:source-inverse}
 (X,Y,T)\longmapsto(x,y,t)=(u^{-2}X,u^{-3}Y,u^{-4}T)
\end{equation}
gives
\begin{equation}\label{iv:k53:eq:normalized-source}
 y^2=x^3+3r(v)x^2+tx+1,\qquad G=(0,1),\qquad
 3r(v)=\frac{1-2v}{u(v)^2}.
\end{equation}
At \(v_*\), \(u=1/2\), \(r=1\), and \(r'(v_*)=-8\) in this
reference branch. The inverse is
\((x,y,t)\mapsto(u^2x,u^3y,u^4t)\), as in
\cref{iv:k49:eq:source-coordinates,iv:k49:eq:source-inverse}.
Substitution multiplies the normalized source equation by \(u^6\),
retaining its entire quadratic coefficient. This is the marked
E7-B member of \cref{night:P3F.51}. The selected node is
\(t=-15/4\), and the type-II collision is \(t=3\).

An alternate fixed cube-root reference is also retained. Replacing
\(u\) by \(\zeta u\), \(\zeta^3=1\), gives the constant
coordinate map
\begin{equation}\label{iv:k53:eq:cube-source}
 (x,y,t)\longmapsto(\zeta x,y,\zeta^2t),\qquad
 3r\longmapsto\zeta\,3r.
\end{equation}
Its inverse is \((x,y,t)\mapsto(\zeta^2x,y,\zeta t)\).
Both maps fix the marked zero and generator sections. The root coordinate
is carried by its chosen constant lift \(z\mapsto c z\), where
\(c^m=\zeta\). Since \(q_{\rm new}=\zeta q_{\rm old}\),
the two infinity coordinates \(x_0=q^2x\), \(y_0=q^3y\) are
unchanged. Thus the full minimal-root map is
\begin{equation}\label{iv:k53:eq:cube-root}
 (z,x',y')\longmapsto(cz,c^{-2k_0}x',c^{-3k_0}y'),
 \qquad k_0=3p\ \hbox{or}\ 3p-1
\end{equation}
in the good or reduced case. Its inverse replaces \(c\) by
\(c^{-1}\). The identities \(k_0+p=m\) and
\(4k_0=3m\) or \(4k_0+1=3m\) verify every root monomial;
\(c^{3m}=1\) verifies the marked section. The Cartier map carries
\([aG]-[O]\) by the source arrow. In regular divisor
frames its coefficient is the ratio of the target equation to
the pulled source equation, with reciprocal inverse. The root-line
map retains the chosen constant character.
The primitive source lift contributes \(\zeta^a\), and the old
selected height expressed in the new coordinate contributes
\(\zeta\). Their factor in the suspension is
\(\zeta^{1+ab}=1\). Thus this constant map transports an
alternate reference to the one just displayed without creating a
parameter winding or changing the scalar.

The variable source comparison also retains its full root factors.
Write \(q_E=1/T\) and \(q_{\rm norm}=1/t=u^4q_E\). In their
infinity frames, \(x_{0,\rm norm}=u^6x_{0,E}\) and
\(y_{0,\rm norm}=u^9y_{0,E}\). On the fixed logarithm branch,
the E-root to normalized-root arrow and its inverse are
\begin{equation}\label{iv:k53:eq:variable-root}
 \begin{aligned}
 (z_E,x'_E,y'_E)&\longmapsto
 (u^{4/m}z_E,u^{6-8k_0/m}x'_E,u^{9-12k_0/m}y'_E),\\
 (z_{\rm norm},x'_{\rm norm},y'_{\rm norm})&\longmapsto
 (u^{-4/m}z_{\rm norm},u^{-6+8k_0/m}x'_{\rm norm},
                         u^{-9+12k_0/m}y'_{\rm norm}).
 \end{aligned}
\end{equation}
The last two forward exponents are \((0,0)\) in the good branch
and \((2/m,3/m)\) in the reduced branch. These maps commute
with the full root deck and transport the labelled Cartier diagrams.

The III-star source resolution is uniform here. In the 
infinity coordinates \(q=1/T\), \(x_0=q^2X\), \(y_0=q^3Y\), its
equation is
\begin{equation}\label{iv:k53:eq:infinity-source}
 y_0^2=x_0^3+(1-2v)q^2x_0^2+q^3x_0+v^2q^6.
\end{equation}
For the good cap \(m=4p\), put \(q=z^m\) and divide \(x_0,y_0\)
by \(z^{6p},z^{9p}\). The exact root equation is
\begin{equation}\label{iv:k53:eq:good-root}
 y'^2=x'^3+(1-2v)z^{2p}x'^2+x'+v^2z^{6p}.
\end{equation}
For the reduced cap \(m=4p-1\), divide by
\(z^{6p-2},z^{9p-3}\). Its equation is
\begin{equation}\label{iv:k53:eq:reduced-root}
 y'^2=x'^3+(1-2v)z^{2p}x'^2+zx'+v^2z^{6p}.
\end{equation}
In both cases the section is \(G'=(0,vz^{3p})\), and
the root deck is
\begin{equation}\label{iv:k53:eq:root-deck}
 D:(z,x',y')\longmapsto
       (\zeta_m z,\zeta_m^{2p}x',\zeta_m^{3p}y').
\end{equation}
The good central curve is \(y'^2=x'^3+x'\), which is smooth.
The reduced quadratic tangent cone is \(y'^2-zx'\). Its blowup
has the following three charts, with \(a_2(v)=1-2v\):
\begin{equation}\label{iv:k53:eq:reduced-blowup}
 \begin{array}{ll}
 x'=\xi,\ y'=\xi\eta,\ z=\xi\widehat z:
 &\eta^2=\xi+a_2\xi^{2p}\widehat z^{2p}+\widehat z
                      +v^2\xi^{6p-2}\widehat z^{6p},\\
 z=\xi,\ x'=\xi\widehat x,\ y'=\xi\widehat y:
 &\widehat y^2=\xi\widehat x^3+a_2\xi^{2p}\widehat x^2
                      +\widehat x+v^2\xi^{6p-2},\\
 y'=\xi,\ x'=\xi\widehat x,\ z=\xi\widehat z:
 &1=\xi\widehat x^3+a_2\xi^{2p}\widehat z^{2p}\widehat x^2
                      +\widehat z\widehat x+v^2\xi^{6p-2}\widehat z^{6p}.
 \end{array}
\end{equation}
Each displayed substitution is the blowdown map; division by
its nonzero exceptional coordinate gives its inverse off the
exceptional divisor. On that divisor the first two equations
have derivative \(-1\) in \(\widehat z\) and \(\widehat x\),
respectively; the third has \(\widehat x\widehat z=1\).
Thus the charts are smooth and submersive over \(D\).
In the second chart the section is
\(\widehat x=0,\widehat y=v\xi^{3p-1}\).

The leading parameter of \(2G'\) at \(O\) is
\(2v z^{3p}\) in the good branch and \(2v z^{3p-1}\)
in the reduced branch. The coefficient \(v\) is a unit on
\(D\), so the labelled section and resolution centres persist.
Use the \hyperref[iv:f51:part:cartier-maps]{full Cartier correspondence}
of \cref{night:P3F.51}, with the point/O corrections and higher-root
fibre products of \cref{night:P3F.37,night:P3F.41}.
Its fixed ideals, their translation maps and inverses, and their
Cartier support functions have holomorphic coefficients over \(D\).
Together with the collision graph, these resolved charts give
the minimal source as a smooth family over \(D\).

The cap division branch, norm lift and finite character also
extend. On the good-root atlas, multiplication by \(m\) is
locally invertible at the specified division point. In the
reduced case use the good-root atlas and its retained
finite descent. The local inverse branch of multiplication by \(m\), selected
at the reference division point, continues holomorphically across
\(D\); its differential is multiplication by \(1/m\).
The specified finite kernel label is retained. The norm-ratio is a nonzero base unit;
its root and the finite averaging cochain are taken on the
polydisc with that reference value. Thus the relation
\(A^m=B^n\), the finite character and every root-line Cartier
correction extend as these same maps, with their reciprocal line
factors and inverse source translations.

\paragraph{Translation, Cartier maps and annular continuation}\label{iv:k53:part:line-annulus}

The source translation extends through the unselected type-II
point. A direct local verification uses the holomorphic vertical
vector field
\begin{equation}\label{iv:k53:eq:vertical-field}
 W=2Y\,\partial_X+
       (3X^2+2(1-2v)X+T)\,\partial_Y.
\end{equation}
It is tangent to the displayed equation at fixed \(T,v\). Its
local expressions near \(O\) are the invariant elliptic vector
field. On the smooth part of the central cuspidal fibre the
group law can be checked directly. Its normalization is
\begin{equation}\label{iv:k53:eq:cusp-normalization}
 X=s^2-\tfrac14,\qquad Y=s^3,
\end{equation}
with \(O\) at \(s=\infty\), the cusp at \(s=0\), and
\(G\) at \(s=1/2\). The invariant additive coordinate is
\(\tau=1/s\), with \(\tau(O)=0\) and \(\tau(G)=2\).
At the central fibre, the flow of \(W\) satisfies
\(ds/d\beta=s^2\), hence \(s\mapsto s/(1-\beta s)\)
and \(\tau\mapsto\tau-\beta\). In the cusp coordinates
\(x_{\rm c}=X+1/4=s^2\), \(y_{\rm c}=Y=s^3\), with inverse
\(X=x_{\rm c}-1/4\), \(Y=y_{\rm c}\), it is
\begin{equation}\label{iv:k53:eq:cusp-flow}
 x_{{\rm c},\beta}=\frac{x_{\rm c}+2\beta y_{\rm c}+\beta^2x_{\rm c}^2}
                            {(1-\beta^2x_{\rm c})^2},\qquad
 y_{{\rm c},\beta}=\frac{y_{\rm c}+3\beta x_{\rm c}^2
                    +3\beta^2x_{\rm c}y_{\rm c}+\beta^3x_{\rm c}^3}
                   {(1-\beta^2x_{\rm c})^3}.
\end{equation}
The denominators are units near the cusp. Replacing \(\beta\)
by \(-\beta\) gives the inverse, including the cusp itself.
Hence \(Q=bG\) has \(\tau=2b\), or \(s=1/(2b)\), for
\(b=1,2\). In particular it is a smooth point and
\(2Y(Q)=1/(4b^3)\ne0\), so \(W(Q)\ne0\). Since
\(dX/(2Y)=-d\tau\), the displayed vector field takes \(O\)
to \(Q\) at the exact central time \(\beta_*=-2b\).
The time parameter \(\beta(T,v)\) taking \(O\) to \(Q\)
is holomorphic near the collision: at the central value the
time derivative is \(W(Q)\ne0\), so the evaluation map
\((\beta,T,v)\mapsto\operatorname{flow}_\beta(O)\)
has a local holomorphic inverse there. This defines the branch
\(\beta(T,v)\). Its flow is a
holomorphic translation on nearby smooth fibres and extends
through the cusp, with inverse the flow of \(-\beta\). The
suspension by \(-bG\) uses the flow of \(-\beta\), whose inverse
is the flow of \(\beta\). The flow stays on compact fibres; the finite time interval is
covered by finitely many ordinary analytic flow charts. This
also proves the parameter-holomorphic extension.

On the ordinary finite source put \(r_j(P)=X(P-jG)\).
The primitive and point-line/tensor dictionary of
\cref{iv:k49:eq:primitive-inverse,iv:k49:eq:cartier-tensor}
give the complete suspension and its inverse:
\begin{equation}\label{iv:k53:eq:line-inverse}
 \begin{aligned}
 (P,w)&\longmapsto(P-bG,c_b(P)w),\\
 c_b(P)&=\frac{2(-1)^{b+1}\lambda(v)q_1}{r_1(P)r_2(P)},\\
 (P,w)&\longmapsto(P+bG,c_b(P+bG)^{-1}w).
 \end{aligned}
\end{equation}
For \((a,b)=(1,2)\) the coefficient is the product of the two
primitive coefficients. For \((a,b)=(2,1)\), conjugation by
\(\mathcal R(P,w)=(P,r_1(P)w)\) gives the same coefficient
on \(M_2\). Its source/target divisor functions are retained
on passing from these meromorphic coefficients to regular
Cartier frames. At the central cusp each translation fixes the
cusp, \(r_1=r_2=-1/4\), and \(q_1=27/64\). Therefore
\(c_b=\frac{27}{4}\,2(-1)^{b+1}\lambda(v_*)\ne0\).
The line map and its inverse extend directly in that neighbourhood.

The canonical Cartier/Hom map has its specified whole-fibre
divisor at \(q_1=0\), disjoint from this collision. It has no new parameter divisor at \(v_*\): evaluate
its rational source formula at one ordinary point where all
Cartier frames are units. Its value is holomorphic and nonzero
there, and \(v\) is a unit. The total minimal source is smooth,
so a zero or pole supported only at the type-II curve would
have codimension two and cannot be a Cartier divisor. The map
therefore extends invertibly across this curve in the 
line frames. Its reciprocal extends by the same argument and is
the inverse in \cref{iv:k53:eq:line-inverse}.

The normalizing coordinate arrow in \hyperref[iv:k53:part:roots]{the root comparison} preserves its 
scalar. In the direction from \(E_v\) to the \(G=(0,1)\) model,
the primitive lift changes by \(u^{-2a}\), while the selected
height changes by \(q_{1,E}=u^4q_{1,\mathrm{norm}}\). Since
\(ab=2\), the factors in \(q_1U_a^b\) cancel exactly.
Equivalently, in \cref{iv:k53:eq:line-inverse} the height
changes by \(u^4\) and the product \(r_1r_2\) by \(u^4\),
so the entire coefficient, including \(2(-1)^{b+1}\lambda\),
is preserved. The
remaining powers of the nonzero function \(u(v)\) are retained
in the root/line coordinate maps; their logarithms extend on
\(D\).

For the annular arrow, use a fixed cap-overlap annulus in the
\(T\)-plane outside all these finite critical values. This is
the same type of fixed annulus used to define the full \(F_0\)
in \hyperref[iv:k49:part:annular-marking]{the annular-marking construction} of \cref{night:P3K.49}. Its source fibres are smooth over annulus times \(D\).
On its fixed angular charts, the source/root/Cartier
maps and their finite deck powers just constructed are
holomorphic over \(D\). Continue their Lie logarithms from
the full reference overlap, with the integer \(d\delta\),
finite characters and all ordinary and cyclic lattice
cochains included. Each discrepancy is integral and locally
constant in \(v\); it keeps its full reference value. The
fixed-contour Cauchy splitting in \hyperref[iv:k49:part:annular-marking]{the annular-marking construction} preserves parameter
holomorphy and this reference. Negating the solved Lie cochains,
reversing the source/root arrows and taking reciprocal Cartier
factors gives the inverse annular map. Both maps therefore extend
over \(D\) with all their original lattice and finite data.

This continuation uses the same fixed contours and source/line
root expressions as the continuation along the preceding
regular parameter path. Their inputs have no singularity at
\(v_*\). Thus it extends that canonical continuation itself;
the endpoint has the specified reference cochains and their
continued integral and finite labels.

Finally \(\lambda(v)=v^N\lambda_0\) is nonzero on \(D\) and
has the logarithm fixed by its reference value. Its 
root multipliers and the scalar term in the ordinary-to-cap
cochain extend with that logarithm. In particular the prescribed
root is \(\lambda(v)^{1/m}=v^k\lambda_0^{1/m}\), with its
fixed reference character; the signed powers retain \(n=\pm1\).

\paragraph{The compact family and its positive return}\label{iv:k53:part:return}

Choose the scalar in the common contracting range on the compact
parameter disc and the finitely many retained source/base charts.
On the compact ordinary pieces outside the selected-zero and cap
discs, the line maps in \hyperref[iv:k53:part:line-annulus]{the line and annular construction} and their inverses have bounded
operator norms in a fixed Hermitian metric. The complete
suspension has uniform bounds
\(0<\mu_-\le\|Bw\|/\|w\|\le\mu_+<1\). The compact shell
\(\mu_-\le\|w\|\le1\) meets every orbit: use forward or reverse
iterates to put the preceding norm above one and the next norm
at most one, and use the lower bound for that step. The reverse
iterates use the previously displayed
reciprocal line arrow. These bounds also make the infinite cyclic
action free and properly discontinuous. At the finite cap use its free
root quotient and the root-line norm shell; at the selected cusp
use the fixed toric charts of \hyperref[iv:k53:part:source]{the source construction}. All transitions and their inverses are the maps just displayed,
holomorphic on \(D\). The cap quotient remains free: from
\(A^jx=B^\ell x\) and \(A^m=B^n\), strict contraction gives
\(nj=m\ell\). Since \(n=\pm1\), this forces \(m\mid j\).
Thus its finite quotient charts are smooth. The source graph,
resolved roots and fixed regular fan give submersions to \(D\).

For a compact subset \(K\subset D\), choose finitely many closed
base subsets \(K_\alpha\) contained in these charts and covering
the compact base. The local norm-shell and cap constructions give
compact inverse images of \(K_\alpha\times K\). Their images
under the overlap identifications cover the total inverse image
of \(K\); this finite union is compact. Hence the glued family
is proper over \(D\), with its prescribed physical circle and fan.

Average a smooth connection over the physical circle. Transport
along the radial paths from the centre of \(D\) gives a smooth
product; transport along their reverses is its inverse. Fix a
reference boundary fibre. Write \(H_v\) for the radial transport
from the central fibre and set
\(Z_t=H_{v(t)}H_{v(0)}^{-1}\), with inverse
\(H_{v(0)}H_{v(t)}^{-1}\), along the positive boundary loop.
Thus \(Z_0=Z_1=1\). Let \(P_t\) be the boundary transport,
with \(P_0=1\). Then
\(g_t=Z_t^{-1}P_t\) is a circle-equivariant isotopy from the
identity to the return \(\Phi\), including its prescribed inverse
closing arrow. Compose its parameter with a smooth function
that is constant near both endpoints. For the seam
\((x,1)\sim(\Phi x,0)\), the maps
\begin{equation}\label{iv:k53:eq:mapping-torus}
 [x,t]\longmapsto(t,g_t x),\qquad
 (t,y)\longmapsto[g_t^{-1}y,t]
\end{equation}
are inverse smooth maps between the mapping torus and
\(S^1\times S^6\). The identities \(g_0=1\), \(g_1=\Phi\)
verify both seams. Fibre orientation and the positive loop direction
are preserved. The isotopy gives the asserted zero class in
\(\Theta_7\).

For a smaller reference scalar within the same contracting
region, the radial scalar path gives the same smooth family
construction over the path times \(D\). Use its product
identification \(C\) to carry the boundary connection. The
resulting returns satisfy \(C\Phi_0=\Phi_1C\), with inverse
comparison \(C^{-1}\). Interpolating compatible connections
keeps their endpoint isotopy class. This is the radial comparison
for the specified varying scalar in the common contracting range.

\end{proof}

\subsection{Ordinary products for unimodular fans}\label{iv:subunit:k55}
\begin{theorem}[Unimodular fan products and trace relations]\hypertarget{tag-02V1}{}\label{night:P3K.55}
\StatementRecord{night:P3K.55}{proved}{02V1}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{iv:correction:P3K.29}, \SeriesRef{night:P3K.51}, \SeriesRef{iv:correction:P3K.52}}

Retain the positive selected-cusp source loop of
\cref{night:P3F.54,night:P3F.56}, its physical height, fixed nonzero
scalar, full line maps, unchanged III-star cap and unmodified
finite pair. For every integral \(2\times2\) matrix \(P\) with
\(\det P=\pm1\), the periodic fan in \cref{iv:k55:eq:fan-triangles},
obtained by \((x,h)\mapsto(Px,h)\), admits the periodic oriented
ordinary plumbing product constructed below. Its complete period
winding matrix and normal first exponents are
\begin{equation}\label{iv:k55:eq:statement-period}
 B_P=(b_{ij})=-6P^{-1}e_1e_1^TP,\qquad
 (l_0,l_1,l_2)=(b_{22}-b_{21},b_{11}-b_{12},b_{22}).
\end{equation}
Writing \((\xi,\upsilon)^T=P^{-1}e_2\), define
\begin{equation}\label{iv:k55:eq:statement-weights}
 w=(\xi,\upsilon,-\xi-\upsilon),\qquad
 d=(-\xi-2\upsilon,-2\xi-\upsilon,\xi-\upsilon).
\end{equation}
Its local orbit and stable-derivative trace degrees are
\begin{equation}\label{iv:k55:eq:statement-degrees}
 I_i=-3w_i+d_i(l_i+3),\qquad W_i=-3w_i-d_i(l_i+3).
\end{equation}
In the positive complex meridians and relative dual cycles, its
symmetric variation matrix \(V\) and ambient derivative
\(\delta\) satisfy the integral identities
\begin{equation}\label{iv:k55:eq:statement-relations}
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0\quad(j=1,2).
\end{equation}
On each native star the ordinary-product comparison is the explicit
pure-left endpoint \(L^6\). The character, period, unit, normal and chain maps below specify
these identities in that ordinary product.
\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par

\paragraph{Characters, periods and the fan map}\label{iv:k55:part:periods}

Let \(P\) be an integral two-by-two matrix with determinant \(+1\) or \(-1\), and
write \(R=P^{-1}\). Apply \((x,h)\mapsto(Px,h)\) to the
initial triangles \((0,e_1,e_2)\), \((e_1,e_2,e_1+e_2)\)
and all their lattice translates. The image triangles at \(n\) have vertices

\begin{equation}\label{iv:k55:eq:fan-triangles}
 n,\ n+Pe_1,\ n+Pe_2,
 \qquad n+Pe_1,\ n+Pe_2,\ n+P(e_1+e_2).
\end{equation}

These are the specified two triangles in each period parallelogram.
The homogeneous lattice map is \((x,h)\) to \((Px,h)\); its determinant is
\(\det P\), and its inverse is integral. On the dense torus use the 
holomorphic character change

\begin{equation}\label{iv:k55:eq:GF.1}
 Z'=Z^{R_{11}}V^{R_{12}},\qquad
 V'=Z^{R_{21}}V^{R_{22}},\qquad q'=q.                 
\end{equation}

Its inverse is
\(Z=(Z')^{P_{11}}(V')^{P_{12}}\),
\(V=(Z')^{P_{21}}(V')^{P_{22}}\), \(q=q'\).
The identities \(RP=PR=I\) verify both composites. The homogeneous
lattice map and its inverse carry each cone basis to the matched
cone basis; in their three dual character coordinates the chart
map is the identity. On the dense torus its complex Jacobian is
\(\det(R)Z'V'/(ZV)\), so its real determinant is the positive
squared modulus. The matched chart maps preserve the complex
orientations for both signs of \(\det P\). The original source
and line coordinates on the fixed-exterior overlap are recovered
by this inverse, carrying all finite-cap and gluing maps.

The retained source and line periods are

\begin{equation}\label{iv:k55:eq:periods}
 h:(Z,V,q)\longmapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\longmapsto(gZ,\eta qV,q),\qquad\eta=\lambda\beta.
\end{equation}

Replace their basis by \(h'_j=h^{P_{1j}}B^{P_{2j}}\), for \(j=1,2\).
The inverse is
\(h=(h'_1)^{R_{11}}(h'_2)^{R_{21}}\),
\(B=(h'_1)^{R_{12}}(h'_2)^{R_{22}}\).
Commutativity and \(PR=I\) verify these equalities, so the period
subgroup and its quotient are unchanged. In the characters in \cref{iv:k55:eq:GF.1}
the two periods are

\begin{equation}\label{iv:k55:eq:GF.2}
 h'_1:(Z',V')\longmapsto(qA_{11}Z',A_{21}V'),\qquad
 h'_2:(Z',V')\longmapsto(A_{12}Z',qA_{22}V'),           
\end{equation}

where every complete multiplier is retained:

\begin{equation}\label{iv:k55:eq:GF.3}
 A_{ij}=(\kappa^{P_{1j}}g^{P_{2j}})^{R_{i1}}
                (\alpha^{P_{1j}}\eta^{P_{2j}})^{R_{i2}}.
\end{equation}

The power of \(q\) in the \(i\)-th character of \(h'_j\) is \((RP)_{ij}\).
This proves the height factors in \cref{iv:k55:eq:GF.2}, including their signs.
The units are nonzero on the same protected collars as the original
ones. At \(q=0\) their parameter winding matrix is exactly

\begin{equation}\label{iv:k55:eq:GF.4}
 B_P=(b_{ij})=-6P^{-1}e_1e_1^TP,
                    \qquad\operatorname{tr}B_P=-6.   
\end{equation}

Use the based logarithms of \cref{iv:k48:eq:unit-logs}. Write the based
ratio of \(\kappa\) as \(\exp(-6i\theta)\) times \(\exp(f_\kappa)\), and write the
based ratios of \(\alpha,g,\eta\) as \(\exp(f_\alpha)\), \(\exp(f_g)\), \(\exp(f_\eta)\).
The four \(f\)'s are these based periodic logarithms.
Write \(A_{ij}/A_{ij,*}=e^{ib_{ij}\theta}e^{L_{ij}}\).
The full periodic logarithm \(L_{ij}\) is

\begin{equation}\label{iv:k55:eq:GF.5}
 R_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
       +R_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta).          
\end{equation}

Negating \(L_{ij}\) gives the inverse unit factor. The same
logarithms determine the complete normal contractions below.

\paragraph{Vertex maps and full normal contractions}\label{iv:k55:part:normal-products}

In the new character coordinates put \((a,b,c)=T^+_0\) and
\((u,v,w)=T^-_0\). Direct substitution in \cref{iv:k55:eq:GF.2} gives

\begin{equation}\label{iv:k55:eq:GF.6}
\begin{array}{c|ccc}
 &u&v&w\\ \hline
 C_0&A_{11}A_{21}bc&A_{21}^{-1}ab&A_{11}^{-1}b^{-1}\\
 C_1&A_{12}A_{22}bc&A_{22}^{-1}c^{-1}&A_{12}^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}                                                   
\end{equation}

Each triple product is \(q\). The inverse transition maps are
\begin{equation}\label{iv:k55:eq:transition-inverses}
 \begin{array}{c|ccc}
 &a&b&c\\ \hline
 C_0&A_{11}A_{21}vw&(A_{11}w)^{-1}&uw/A_{21}\\
 C_1&A_{12}A_{22}vw&uv/A_{12}&(A_{22}v)^{-1}\\
 C_2&u^{-1}&uv&uw .
 \end{array}
\end{equation}
Here every full unit is evaluated at \(q=uvw\); both composites
preserve that same physical height.

Keep the first vertex coordinates and use
\(\mathcal V_\theta(u,v,w)=(u,A_{22}v,A_{11}w)\)
at the second. For the full germs its new coordinate product is
\(q'=\mathfrak q_\theta(q)=qA_{11}(q,\theta)A_{22}(q,\theta)\).
The derivative at zero is the nonzero product
\(A_{11}(0,\theta)A_{22}(0,\theta)\), so a uniform small disc
has the inverse
\begin{equation}\label{iv:k55:eq:vertex-inverse}
 q=\mathfrak q_\theta^{-1}(uv'w'),\qquad
 (u,v',w')\longmapsto
       (u,v'/A_{22}(q,\theta),w'/A_{11}(q,\theta)).
\end{equation}
The based vertex comparison is \(\mathcal V_*^{-1}\mathcal V_\theta\),
with inverse \(\mathcal V_\theta^{-1}\mathcal V_*\); this retains
the initial constants. For the normal calculations restrict the
units to \(q=0\); the full germs return through the collar maps below.
The tangent transitions are now reciprocals. The ordered normal
pairs at the two vertices are
\((a,c)\), \((A_{22}v,u)\) on \(C_0\);
\((a,b)\), \((A_{11}w,u)\) on \(C_1\); and
\((b,c)\), \((A_{22}v,A_{11}w)\) on \(C_2\).
Their normal transition matrices are \(zD_i\), with

\begin{equation}\label{iv:k55:eq:GF.7}
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
 D_2=\operatorname{diag}(A_{22},A_{11}).                
\end{equation}

For the based loops \(K_i=D_{i,*}^{-1}D_i\), the first diagonal
exponents and the sum of the two exponents are therefore

\begin{equation}\label{iv:k55:eq:GF.8}
 l_0=b_{22}-b_{21},\qquad l_1=b_{11}-b_{12},\qquad
 l_2=b_{22},\qquad l_i+\widetilde l_i=-6.              
\end{equation}

Every determinant has winding \(-6\), including all signs of
the entries of \(P\). The following maps give the full normal
contractions with these endpoints.

For an integer \(d\) define

\begin{equation}\label{iv:k55:eq:GF.9}
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
                    (\sin\vartheta(s)+j\cos\vartheta(s))^{-1},
\end{equation}

where \(\vartheta\) is the radial function defined by the positive integral in
\cref{iv:k48:eq:radial-function}. The inverse of \(H_d\) is
the reversed product of the two inverse unit quaternions.
These maps are smooth, based, and periodic, and satisfy \(H_d(0,\theta)=1\),
\(H_d(1,\theta)=\exp(id\theta)\). Put

\begin{equation}\label{iv:k55:eq:GF.10}
 A=H_{-3},\qquad B_i=H_{l_i+3},\qquad
                  T_i(Q)=A Q B_i,
 \quad Q=n_0+j\overline{n_1}.                         
\end{equation}

At \(s=1\) its two complex normal factors are \(\exp(il_i\theta)\)
and \(\exp(i(-6-l_i)\theta)\), respectively: left and right quaternion
phases with exponents \(x,y\) give complex exponents \(x+y,x-y\).
Thus \cref{iv:k55:eq:GF.10} contracts each angular loop, with inverse
\(T_i^{-1}(Q)=A^{-1}QB_i^{-1}\). Put
\(\tau(s)=2\vartheta(s)/\pi\). The complete diagonal factors are
\begin{equation}\label{iv:k55:eq:full-unit-factors}
 \begin{aligned}
 \mathcal D_0&=\operatorname{diag}
       (e^{\tau(L_{22}-L_{21})},e^{\tau(L_{11}+L_{21})}),\\
 \mathcal D_1&=\operatorname{diag}
       (e^{\tau(L_{11}-L_{12})},e^{\tau(L_{12}+L_{22})}),\\
 \mathcal D_2&=\operatorname{diag}
       (e^{\tau L_{22}},e^{\tau L_{11}}).
 \end{aligned}
\end{equation}
Their inverses negate the exponents. Set
\(\mathcal K_i=\mathcal D_iT_i\), with inverse
\(T_i^{-1}\mathcal D_i^{-1}\). Its radial endpoints are
\(I,K_i\), and its parameter endpoints are \(I,I\).
Scaling the displayed logarithms to zero gives the based unit
homotopy, carrying the original units, norms and reference values.
The diagonal factors commute with the physical circle at the
protected vertex ends.

At \(P=I\) the right factor on \(C_0\) and \(C_2\) is \(H_3\), while \cref{iv:k48:eq:OP.8} used
\(H_{-3}^{-1}\). We retain their exact comparison. Set \(a=\sin\vartheta\),
\(b=\cos\vartheta\) and \(n=ai-bk\), a unit imaginary quaternion. The
expansion of \cref{iv:k55:eq:GF.9} is

\begin{equation}\label{iv:k55:eq:quaternion-expansion}
 H_d=b^2+a^2\cos(d\theta)
       +ab(1-\cos(d\theta))j+a\sin(d\theta)n.
\end{equation}

Conjugation by \(n\) fixes \(n\) and sends \(j\) to \(-j\). Consequently
\(nH_d^{-1}n^{-1}=H_{-d}\). The explicit path

\begin{equation}\label{iv:k55:eq:GF.10a}
 C_t=\cos(\pi t/2)+n\sin(\pi t/2),\qquad
 C_tH_{-3}^{-1}C_t^{-1},\qquad 0\leq t\leq1,
\end{equation}

joins the right factor of \cref{iv:k48:eq:OP.8} to \(H_3\);
its inverse conjugation uses \(C_t^{-1}\), obtained by changing
the sign of \(n\sin(\pi t/2)\). It is fixed at \(s=0\), where \(H=1\),
and at \(s=1\), where \(n=i\) commutes with the diagonal endpoint. It is
also fixed at both parameter endpoints. Thus it glues with the
protected vertex collars and the carried unit maps to a
based homotopy of the two entire plumbing products. This carries the initial variation of \cref{night:P3K.51} and
the retained derivative of \cref{iv:correction:P3K.52} into
the present product.

Use \(s(|z|)=2\vartheta(|z|^2/(1+|z|^2))/\pi\) and send
\((z,n)\) to \((z,\mathcal K_i(s(|z|),\theta)n)\) on each
tube, with inverse \((z,n)\mapsto(z,\mathcal K_i^{-1}n)\).
On the second collar the equality
\(zD_{i,*}\mathcal K_i=zD_i\) glues it to the vertex map.
For a full transition germ \(F\), the rescaling
\(R_t(z,n)=(z,tn)\) gives \(R_t^{-1}FR_t\) and inverse
\(R_t^{-1}F^{-1}R_t\). At \(t=0\) the map is its source
restriction \(f\) and normal derivative \(M(z)\), with inverse
\((z',n')\mapsto(f^{-1}(z'),M(f^{-1}(z'))^{-1}n')\).
The cutoff velocity flow and its reverse carry the higher terms
and protected vertex collars by
\hyperref[iv:k48:part:gluing]{the full germ construction} of \cref{night:P3K.48}.
The three curve interiors are disjoint, so their flows have
disjoint supports. These maps give the periodic oriented product
of the complete labelled plumbing on this fan.

Each separate native star is also explicit. Its second coordinates
are, respectively,

\begin{equation}\label{iv:k55:eq:GF.11}
\begin{array}{c|ccc}
 C_0&z'=A_{11}w&n'_0=A_{21}v&n'_1=(A_{11}A_{21})^{-1}u\\
 C_1&z'=A_{22}v&n'_0=A_{12}w&n'_1=(A_{12}A_{22})^{-1}u\\
 C_2&z'=u&n'_0=v&n'_1=w.
\end{array}                                                   
\end{equation}

The first normal pairs are \((a,c),(a,b),(b,c)\). Each row gives
exactly \(z'=z^{-1}\), \(n'=zn\), with inverse
\(z=(z')^{-1}\), \(n=z'n'\). Before the native coordinate change,
the inverses of the three rows are
\begin{equation}\label{iv:k55:eq:native-inverses}
 \begin{array}{c|ccc}
 &u&v&w\\ \hline
 C_0&A_{11}A_{21}n'_1&A_{21}^{-1}n'_0&A_{11}^{-1}z'\\
 C_1&A_{12}A_{22}n'_1&A_{22}^{-1}z'&A_{12}^{-1}n'_0\\
 C_2&z'&n'_0&n'_1 .
 \end{array}
\end{equation}
All full units are evaluated at \(q=z'n'_0n'_1\), which
each arrow preserves. These give the periodic holomorphic star
products with their original units.

For an invertible real normal operator \(M\), write
\(N(M)(q_H)=Mq_H/\|Mq_H\|\). Its inverse is \(N(M^{-1})\),
as follows by positive homogeneity. In the stated reference
frames the full ordinary comparison is
\(N(U\mathcal K_iU^{-1})\), with inverse
\(N(U\mathcal K_i^{-1}U^{-1})\).
After the displayed unit-logarithm homotopy its angular
representative is

\begin{equation}\label{iv:k55:eq:GF.12}
              q_H\longmapsto (U(z)AU(z)^{-1})q_HB_i.
\end{equation}

The left factor is precisely the factor in \cref{iv:k48:eq:OP.20} and has degree \(-6\) on the
Hopf-oriented base sphere times the parameter. The right factor
has only radial and parameter variables and has degree zero.
The \hyperref[iv:k50:part:inverse-cylinder]{inverse-cylinder
extension} of \cref{iv:correction:P3K.50} has endpoint degrees \(6,0\) with its stated orientation.
It gives the pure-left endpoint \(L^6\), with inverse \(L^{-6}\).
Thus each ordinary relative return is its native relative return
composed with this map, preserving the right integer in the
specified boundary product.

\paragraph{Physical weights and local trace degrees}\label{iv:k55:part:local-traces}

The physical delta character in the new coordinates has integral
weights \((\xi,\upsilon)^T=Re_2\). Here \(e_1,e_2\) are the
period-lattice basis. At the first vertex its weights on
\((a,b,c)\) are \((-\xi-\upsilon,\xi,\upsilon)\); at the second they are
\((\xi+\upsilon,-\upsilon,-\xi)\). Define the tangent and normal-difference
weights in the above ordered pairs by

\begin{equation}\label{iv:k55:eq:GF.13}
\begin{array}{c|rr}
 &w_i&d_i\\ \hline
 C_0&\xi&-\xi-2\upsilon\\
 C_1&\upsilon&-2\xi-\upsilon\\
 C_2&-\xi-\upsilon&\xi-\upsilon.
\end{array}                                                   
\end{equation}

The two ordered complex normal weights are
\((-w_i+d_i)/2\) and \((-w_i-d_i)/2\), obtained from the
displayed vertex weights. Thus \(w_i\) and \(d_i\) have the
same parity. The original normal action \(R_i(\phi)\) on
\(Q\) is left multiplication by \(\exp(-iw_i\phi/2)\) and
right multiplication by \(\exp(id_i\phi/2)\).
Conjugation by the angular factor in \cref{iv:k55:eq:GF.10} gives

\begin{equation}\label{iv:k55:eq:GF.14}
 Q\longmapsto
 (A e^{-iw_i\phi/2}A^{-1})Q
                 (B_i^{-1}e^{id_i\phi/2}B_i).         
\end{equation}

Put \(z_\phi=e^{iw_i\phi}z\). The complete normal operator
in Hopf coordinates and its reversed-source inverse are
\begin{equation}\label{iv:k55:eq:full-action}
 \begin{aligned}
 \mathcal A_i(\phi)
  &=U(z_\phi)\mathcal K_iR_i(\phi)\mathcal K_i^{-1}U(z)^{-1},\\
 \mathcal A_i(\phi)^{-1}
  &=U(z)\mathcal K_iR_i(-\phi)\mathcal K_i^{-1}U(z_\phi)^{-1}.
 \end{aligned}
\end{equation}
The invariant radius gives both occurrences of \(\mathcal K_i\)
the same argument. The sphere maps are \(N(\mathcal A_i)\)
and \(N(\mathcal A_i^{-1})\).
On the positive radial path \(z=\tan\chi\), write
\(U=\cos\chi+j\sin\chi\), \(E_i=\exp(iw_i\phi/2)\).
Then \(U(z_\phi)=E_i^{-1}UE_i\). After the based unit
homotopy, evaluating this angular sphere action at \(q_H=1\) gives

\begin{equation}\label{iv:k55:eq:GF.15}
 F_i=E_i^{-1}UE_i A E_i^{-1}A^{-1}U^{-1}
                       B_i^{-1}e^{id_i\phi/2}B_i.     
\end{equation}

This includes \(w_i=0\): its left \(A\) factors cancel and the result is
the right-axis map in \cref{iv:k55:eq:GF.14}. Every expression closes at \(\phi=2\pi\)
because \(w_i\) and \(d_i\) have the same parity. It is periodic in \(\theta\),
and its radial-end values are \(\theta\)-independent.

For completeness the axis degree in \cref{iv:k55:eq:GF.9} is computed directly.
For \(d=0\) the map is constant. For \(d\) nonzero, the inverse images
of \(-i\) under \(H_diH_d^{-1}\) have \(\vartheta=\pi/4\) and \(\exp(id\theta)=-1\).
There are \(|d|\) of them. At each, \(H_d=j\), and differentiation gives

\begin{equation}\label{iv:k55:eq:axis-derivatives}
 \partial_s(H_diH_d^{-1})=4\vartheta'(s)k,\qquad
 \partial_\theta(H_diH_d^{-1})=-d j.
\end{equation}

The adopted radial function has
\(\vartheta'(1/2)=\pi e^{-16}/(2I)>0\), where
\(I=\int_0^1\varpi(t)\,dt>0\). On the curve,
\(ds/d\chi=e^{-16}/I>0\) at \(\chi=\pi/4\).
Since \((k,j)\) is the positive outward tangent basis at \(-i\),
each of the \(|d|\) preimages has sign \(-\operatorname{sign}d\).
The degree is therefore \(-d\). For \(H_d^{-1}iH_d\) the first derivative changes
sign and the second remains \(-dj\), giving degree \(d\).
Thus the axes \(AiA^{-1}\) and \(B_i^{-1}iB_i\) have degrees
\(3\) and \(l_i+3\). Conjugating the first by \(U\) preserves its degree
through \(U_t=\cos(t\chi)+j\sin(t\chi)\); both collapsed ends remain
\(\theta\)-independent. The axis \(UiU^{-1}\) has degree zero.

Factor \cref{iv:k55:eq:GF.15} into \(E_i^{-1}\), \(\exp(iw_i\phi\,\operatorname{Ad}_U(i)/2)\),
\(\exp(-iw_i\phi\,\operatorname{Ad}_{UA}(i)/2)\), and
\(\exp(id_i\phi\,\operatorname{Ad}_{B_i^{-1}}(i)/2)\). Integration of the positive
quaternion volume gives degree \(ad\) for an axis of degree \(d\) and
angle \(a\phi/2\), for every integer \(a\). The Maurer product boundary
forms vanish at the radial ends and at the constant central-sign
angle ends; the parameter faces cancel. Therefore its exact local
normal-meridian degree, in path--parameter--circle orientation, is

\begin{equation}\label{iv:k55:eq:GF.16}
                         I_i=-3w_i+d_i(l_i+3).         
\end{equation}

For the full tangent derivative, use the
\hyperref[iv:k52:part:derivative-prism]{retained covering-group
and third-form construction} of \cref{iv:correction:P3K.52}. The local normal block in
\cref{iv:k55:eq:GF.14} has stable degree \(\deg(\mathrm{left})-\deg(\mathrm{right})\). The base rotation
has only the \(\phi\) variable. At \(\phi=2\pi\) its Spin endpoint is
\((-1)^{w_i}\), while the normal Spin endpoint has the same sign;
their product is \(+1\). Thus the full tangent lift is closed even
for odd weights. The same exact boundary-form calculation gives

\begin{equation}\label{iv:k55:eq:GF.17}
                         W_i=-3w_i-d_i(l_i+3).         
\end{equation}

The \hyperref[iv:k52:part:local-frames]{retained frame comparison} of \cref{iv:correction:P3K.52}
extends through the annulus times \(D^4\), whose third cohomology
is zero. Its third pairing with each capped edge trace therefore
vanishes; the reverse frame arrow has the reciprocal matrix.
The original nonzero unit factors and higher derivatives are
carried by the homotopies above, so these are degrees of
the full source family, with its original physical circle.

\paragraph{Integral variation and derivative relations}\label{iv:k55:part:relations}

Choose generic normal sections at the two ends of each edge and
the fixed vertex-link paths of \hyperref[iv:k51:part:relative-chains]{the graph-cycle construction} of \cref{night:P3K.51}. Their three coordinate
moduli are nonzero, and the interpolation of squared moduli
preserves all axis-tube inequalities. The physical rotations,
now with the integer weights in \cref{iv:k55:eq:GF.13}, preserve these moduli.
The vertex actions are \(\theta\)-independent, because the vertex
unit maps commute with the diagonal physical circle.

Cap each \(\theta\)-independent endpoint by \(D^2_\theta\) times \(S^1_\phi\),
constant in its \(D^2\) variable. The capped edge trace has class
\(I_im_i\) in the common exterior; the vertex trace has zero third
class. For the graph loops \(\gamma_j=a_j-a_0\) and the relative
two-chains \(x_j\) with those boundaries, the positive circle
trace and the complex sphere orientation give

\begin{equation}\label{iv:k55:eq:GF.18}
 \Delta x_j=w_jD_j-w_0D_0,\qquad j=1,2.               
\end{equation}

This follows on the regular-neighbourhood retract: circle--path
orientation on a curve with weight \(w_i\) has degree \(-w_i\), and
the boundary identity is \(\partial\Delta=-\Delta\partial\). The
integral boundary map identifies the relative three-group with
the complex curve sphere basis, exactly as in \hyperref[iv:k51:part:relative-chains]{the integral relative-cycle calculation} of \cref{night:P3K.51}. These are the integral coordinates of the two action
traces used in the identities below.

The integral coordinate maps send \(e_i\in\mathbb Z^3\) to
the positive meridian \(m_i\) and, in the relative group, to its
dual \(D_i\); their inverse coordinates are the pairings with
these dual bases. Let \(V\) be the variation matrix of this
ordinary product and \(\delta\) its ambient derivative vector.
The action-prism identity in \cref{iv:k51:eq:CT.9} and the
retained derivative identity in \cref{iv:k52:eq:ST.5} give

\begin{equation}\label{iv:k55:eq:GF.19}
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0,\qquad j=1,2.        
\end{equation}

The boundary meridians generate \(H_3\) and the return fixes
its boundary. In the doubled meridian/relative basis the
intersection and return matrices are
\begin{equation}\label{iv:k55:eq:intersection-square}
 J=\begin{pmatrix}0&I\\-I&0\end{pmatrix},\qquad
 T=\begin{pmatrix}I&V\\0&I\end{pmatrix},\qquad
 T^{-1}=\begin{pmatrix}I&-V\\0&I\end{pmatrix}.
\end{equation}
The \hyperref[iv:k29:part:variation-symmetry]{retained doubled-exterior
intersection calculation} of \cref{iv:correction:P3K.29} gives
\(T^tJT-J=\left(\begin{smallmatrix}0&0\\0&V^t-V\end{smallmatrix}\right)=0\).
Thus \(V\) is symmetric. The identities in \cref{iv:k55:eq:GF.19} are the claimed
integral identities for this specified product.

At \(P=I\), \((l_i)=(0,-6,0)\), \((w_i)=(0,1,-1)\),
\((d_i)=(-2,-1,-1)\); the formulas give \(I=(-6,0,0)\) and \(W=(6,-6,6)\).
Substitution of the matrix in \cref{iv:k51:eq:matrix} and the
retained vector \(\delta=(-12,-12,0)^t\) of
\cref{iv:correction:P3K.52} verifies both identities with these
same integral signs.

\end{proof}

\subsection{The scalar outer normal obstruction}\label{iv:subunit:k61}
\begin{theorem}[Scalar outer clutch and marked products]\hypertarget{tag-02V8}{}\label{night:P3K.61}
\StatementRecord{night:P3K.61}{proved}{02V8}{\SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.25}, \SeriesRef{night:P3K.29}}

For a primitive scalar family constructed in
\cref{night:P3K.22}, including the OS45 family of
\cref{night:P3K.10}, fix its positive physical circle, full
source and line units, cap-to-ordinary gluing and forward
parameter arrow. The source and cap constructions are those in
\cref{iv:correction:P3K.22,iv:correction:P3K.10}. On every nonzero signed degree-\(M\) pullback of
its primitive scalar loop, the three labelled cusp curves, their two
labelled vertices and their positive complex curve orientations admit
no periodic smooth product intertwining the physical delta action and
carrying all these marked submanifolds to constant copies.

The literal comparison at the second outer fixed branch between the
fixed-curve native product and the horizontal-curve native product is
\begin{equation}
 z_1=(g/\kappa)z_0,\qquad
 (N_{1,-},N_{1,+})=
 \bigl((\eta/\alpha)N_{0,-},\,
       (\kappa\alpha/(g\eta))N_{0,+}\bigr).
\label{iv:k61:eq:statement-outer}
\end{equation}
After conjugating the negative-weight first line, its determinant is
\begin{equation}
 \det_+\Gamma
 =\frac\kappa g\frac\alpha{\overline\alpha}
                 \frac{\overline\eta}{\eta},
 \qquad\operatorname{wind}(\det_+\Gamma)=-2M.
\label{iv:k61:eq:statement-determinant}
\end{equation}
The other outer branch comparison is the identity. The prescribed
endpoint determinant loops therefore have degrees \(0\) and \(-2M\);
they admit no nonvanishing extension across the fixed annulus.
These outer line maps occur in
\cref{iv:correction:P3K.25,iv:correction:P3K.29}.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{Full periods and closed scalar charts}\label{iv:k61:part:closed-charts}

The physical line coordinate is \(V\). The cusp periods are
\begin{equation}
 h:(Z,V,q)\longmapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\longmapsto(gZ,q\eta V,q),\qquad
 \eta=\lambda\beta.
\label{iv:k61:eq:periods}
\end{equation}
The nonzero units \(\kappa,\alpha,g,\beta\) are functions of \(q\)
independent of the scalar parameter. Their inverses on the ordinary
torus are
\begin{equation}
 h^{-1}(Z,V,q)=(\kappa^{-1}q^{-1}Z,\alpha^{-1}V,q),\qquad
 B^{-1}(Z,V,q)=(g^{-1}Z,q^{-1}\eta^{-1}V,q).
\label{iv:k61:eq:period-inverses}
\end{equation}
For the cap-to-ordinary construction of
\cref{night:P3K.10,night:P3K.22}, the forward arrow is
\(R_{\rm ord}(Z,V)=(Z,q^{-1}V)\), with inverse
\((Z,V)\mapsto(Z,qV)\). Reindexing by the period gives
\(E_\lambda=BR_{\rm ord}\), hence
\(E_\lambda(Z,V)=(gZ,\eta V)\) and
\(E_\lambda^{-1}(Z,V)=(g^{-1}Z,\eta^{-1}V)\).
All these compositions preserve \(q\).
On the cut interval write \(\lambda=\lambda_*e^{2\pi i\tau}\),
\(0\leq\tau\leq1\), choose logarithms of the full units \(g,\eta\)
on the \(q\)-disc times this interval, and take a smooth cutoff
\(\chi=0\) on the initial collar and \(\chi=1\) on the terminal
collar. The maps
\begin{equation}
 C_\tau(Z,V)=(A_\tau Z,D_\tau V),\qquad
 A_\tau=e^{-\chi\log g},\quad D_\tau=e^{-\chi\log\eta}
\label{iv:k61:eq:closed-map}
\end{equation}
have inverse \((Z,V)\mapsto(A_\tau^{-1}Z,D_\tau^{-1}V)\).
On the terminal collar \(C_\tau=E_\lambda^{-1}\), so
\(C_\tau E_\lambda=1\) is an identity of functions there and
holds with every spatial and parameter derivative.
The multipliers depend only on the invariant \(q\) and the scalar
parameter. They therefore commute with the full periods and the
physical circle, which acts by \(V\mapsto e^{i\phi}V\).
They preserve \(q\) and act on the two vertex charts by
\begin{equation}
 (a,b,c)\mapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u,v,w)\mapsto(ADu,D^{-1}v,A^{-1}w).
\label{iv:k61:eq:vertex-maps}
\end{equation}
The respective inverse chart maps are
\begin{equation}
 (a,b,c)\mapsto(ADa,A^{-1}b,D^{-1}c),\qquad
 (u,v,w)\mapsto((AD)^{-1}u,Dv,Aw).
\label{iv:k61:eq:chart-inverses}
\end{equation}
Both chart products are \(q\). In these coordinates the three
complete curve transitions are
\begin{equation}
\begin{aligned}
 F_0(a,b,c)&=(\kappa\alpha bc,\alpha^{-1}ab,\kappa^{-1}b^{-1}),\\
 F_1(a,b,c)&=(g\eta bc,\eta^{-1}c^{-1},g^{-1}ac),\\
 F_2(a,b,c)&=(a^{-1},ab,ac).
\end{aligned}
\label{iv:k61:eq:full-transitions}
\end{equation}
Their domains have respectively \(b\ne0\), \(c\ne0\), \(a\ne0\).
The inverse maps on \(w\ne0\), \(v\ne0\), \(u\ne0\) are
\begin{equation}
\begin{aligned}
 F_0^{-1}(u,v,w)&=(\kappa\alpha vw,(\kappa w)^{-1},\alpha^{-1}uw),\\
 F_1^{-1}(u,v,w)&=(g\eta vw,g^{-1}uv,(\eta v)^{-1}),\\
 F_2^{-1}(u,v,w)&=(u^{-1},uv,uw).
\end{aligned}
\label{iv:k61:eq:transition-inverses}
\end{equation}
Every product is \(q\), so each unit is evaluated at the same
argument in both composites. Write \(T_+,T_-\) for the two
displayed vertex maps. Direct substitution gives
\(F_iT_+=T_-F_i\) for \(i=0,1,2\).
Thus all complete coefficient functions and their derivatives are
unchanged by the closed-chart maps. The primitive unit windings are
\begin{equation}
 \operatorname{wind}(\kappa,\alpha,g,\eta)=(0,0,0,1).
 \label{iv:k61:eq:SOC.1}
\end{equation}
For a positive degree-\(M\) pullback they are \((0,0,0,M)\).
On the \(j\)-th cut sheet write the real covering parameter as
\(s=j+\tau\), \(0\le j<M\), and put
\begin{equation}
 C^{(M)}_{j+\tau}=C^{(1)}_\tau E_{\lambda(\tau)}^{-j}.
\label{iv:k61:eq:pullback}
\end{equation}
Its inverse is \(E_\lambda^j(C_\tau^{(1)})^{-1}\).
At the next seam both collar expressions equal
\(E_\lambda^{-(j+1)}\), with all derivatives. The last cancels
\(E_\lambda^M=B^MR_{\rm ord}^M\), where the forward
ordinary arrow multiplies \(V\) by \(q^{-M}\).
These are precisely the chart pullbacks under the degree-\(M\)
parameter covering. For negative \(M\), pull back the positive
\(|M|\)-cover by the circle reversal \(s\mapsto-s\), whose inverse
is itself. Each seam arrow is then reversed and every displayed
winding changes sign. The forward parameter arrows are thereby specified for every
nonzero signed \(M\).

\paragraph{The two outer normal comparisons}\label{iv:k61:part:outer-clutch}

At the second vertex the native fixed-curve product uses
\begin{equation}
 z_0=\kappa w,\qquad N_{0,-}=\alpha v,\qquad
 N_{0,+}=(\kappa\alpha)^{-1}u.
 \label{iv:k61:eq:SOC.2}
\end{equation}
These are the \(P=I\), \(C_0\) coordinates in
\cref{iv:k55:eq:GF.11}, with inverse
\((u,v,w)=(\kappa\alpha N_{0,+},\alpha^{-1}N_{0,-},\kappa^{-1}z_0)\).
On the same fixed branch, the native \(C_1\) star has coordinates
\begin{equation}
 z_1=g w,\qquad N_{1,-}=\eta v,\qquad
 N_{1,+}=(g\eta)^{-1}u.
 \label{iv:k61:eq:SOC.3}
\end{equation}
Its inverse is
\((u,v,w)=(g\eta N_{1,+},\eta^{-1}N_{1,-},g^{-1}z_1)\).
Both triples have product \(q\).
The native star is ordered as
\((\eta v,g w,(g\eta)^{-1}u)\); its middle coordinate is the
zero-weight tangent, and the first and last have physical weights
\(-1,+1\). Eliminating \((u,v,w)\) gives the full comparison
\begin{equation}
 z_1=(g/\kappa)z_0,\qquad
 \begin{pmatrix}N_{1,-}\\N_{1,+}\end{pmatrix}
 =\begin{pmatrix}
 \eta/\alpha&0\\0&\kappa\alpha/(g\eta)
 \end{pmatrix}
 \begin{pmatrix}N_{0,-}\\N_{0,+}\end{pmatrix}.
 \label{iv:k61:eq:SOC.4}
\end{equation}
The inverse multiplies \((z_1,N_{1,-},N_{1,+})\) by
\((\kappa/g,\alpha/\eta,g\eta/(\kappa\alpha))\).
Both composites are the identity, and the product of the three
coefficients is one, preserving \(q\). Their full unit functions
are those in \cref{iv:k61:eq:periods}. Relative to their values at \(\lambda_*\), the normal
coefficients are
\(\operatorname{diag}(\lambda/\lambda_*,\lambda_*/\lambda)\).
Along the fixed branch \(u=v=0\), the differential of \(q=uvw\)
vanishes; derivatives of the units therefore contribute no extra
linear normal term.
The real map
\((N_-,N_+)\mapsto(\overline{N_-},N_+)\) is its own inverse
and carries the physical action
\((e^{-i\phi}N_-,e^{i\phi}N_+)\) to two copies of
the positive character. In this complex normal structure the
determinant transition is
\begin{equation}
 \det_+\Gamma
 =\frac{\kappa}{g}\frac{\alpha}{\overline\alpha}
                     \frac{\overline\eta}{\eta}.
 \label{iv:k61:eq:SOC.5}
\end{equation}
For the degree-\(M\) loop
\(\eta(s)=\lambda_*\beta e^{2\pi iMs}\), the determinant divided
by its reference value is \(e^{-4\pi iMs}\).
Its winding is therefore \(-2M\), including \(-2\) on the
positive primitive loop. At the other outer vertex the
two products use the same first-vertex coordinates: the fixed branch
has tangent \(b\), negative normal \(a\), and positive normal \(c\).
The corresponding comparison is the identity. Thus the two outer
branch determinant comparisons have windings \(0\) and \(-2M\).

The two inner charged-cap transitions in \cref{night:P3K.25}
are \(c(\theta)\varphi_{1,0}\) and
\(c(\theta)\varphi_{2,0}\). The cap-frame map
\((p,\theta,\zeta)\mapsto(p,\theta,c(\theta)^{-1}\zeta)\),
with inverse multiplication by \(c(\theta)\), removes their common
factor. To adjoin that cap to the fixed exterior, retain the outer
transition \cref{iv:k61:eq:SOC.4}. A common endpoint frame factor changes
both determinant degrees by the same integer and preserves their
difference \(-2M\).
For a nonvanishing determinant map on the fixed annulus times the
parameter circle, moving the annulus point gives a homotopy of
loops in \(\mathbb C^*\). Their winding is constant.
The prescribed endpoint degrees \(0,-2M\) therefore preclude such
an extension for every \(M\ne0\).

The positive-normal determinant line on the adjoining fixed-locus boundary is
specified by this outer transition together with the inner cap
transitions and their oriented base cycle. The local cap-frame
isomorphism carries the inner maps; its extension with the prescribed
outer endpoint products is obstructed by the displayed winding.

\paragraph{The marked three-curve obstruction}\label{iv:k61:part:marked-obstruction}

Apply the
\hyperref[iv:k47:part:curves]{endpoint equations} and
\hyperref[iv:k47:part:determinant]{normal determinant square}
of \cref{night:P3K.47} to the
\hyperref[iv:k61:part:closed-charts]{full closed scalar charts}.
The scalar specialization is as follows.

At the first vertex write the tangent derivative factors on the
labelled \(C_2,C_1\) axes as \(P_2,P_1\), and at the second as
\(Q_2,Q_1\). Their respective parameter windings are the integers
\(a_*,c_*,u_*,v_*\).
On a pointed nonfixed curve with transition
\(z_-=\xi^{-1}/z_+\), the ratio \(F_+(z_+)/z_+\) for an
orientation-preserving equivariant product is rotation-invariant
and nonzero. Its parameter winding is constant along the orbit
cylinder. In the reference coordinates with fixed unit \(\xi_*\),
the exact two-chart square gives
\begin{equation}
 \frac{F_-(z_-)}{z_-}
   =\frac{\xi}{\xi_*}
      \left(\frac{F_+(z_+)}{z_+}\right)^{-1}.
\label{iv:k61:eq:curve-ratio}
\end{equation}
Taking the two derivative limits gives
\(\operatorname{wind}P+\operatorname{wind}Q
=\operatorname{wind}\xi\).
The \(C_2,C_1\) transitions have respectively \(\xi=1,\eta\),
so the derivative windings satisfy
\begin{equation}
 a_*+u_*=0,\qquad c_*+v_*=M.
 \label{iv:k61:eq:SOC.6}
\end{equation}

On \(C_0\), the canonical positive-weight normal coordinates at the
first and second vertices are \((\overline a,c)\) and
\((\overline v,u)\). The normal transition is
\begin{equation}
 \begin{pmatrix}\overline v\\u\end{pmatrix}
 =\begin{pmatrix}
 \overline\alpha^{-1}\overline b&0\\0&\kappa\alpha b
 \end{pmatrix}
 \begin{pmatrix}\overline a\\c\end{pmatrix},
\label{iv:k61:eq:normal-transition}
\end{equation}
with inverse
\(\operatorname{diag}(\overline\alpha/\overline b,
(\kappa\alpha b)^{-1})\) on \(b\ne0\) and determinant
\(\kappa(\alpha/\overline\alpha)|b|^2\).
The reference determinant section in
\cref{iv:k47:eq:reference-frame} has constant phase in both
charts; its pullback along any moving reference point contributes
zero parameter winding.
Every real normal derivative commuting with the physical circle
commutes in particular with multiplication by \(i\), hence is
complex linear in the positive-weight structure.
All invertible two-by-two complex matrices are allowed; their
inverse is the adjugate divided by the nonzero determinant.
Preservation of the labelled axes fixes the endpoint determinant
windings to \(-a_*+c_*\) and \(-v_*+u_*\).
Contracting the source point to each vertex keeps this determinant
nonzero and retains its winding. The normal derivative and the
live/reference transition matrices form one commuting bundle-map
square. Taking its determinant winding gives
\begin{equation}
 (-v_*+u_*)+\operatorname{wind}\kappa
   +2\operatorname{wind}\alpha-(-a_*+c_*)=0.
 \label{iv:k61:eq:SOC.7}
\end{equation}
Substituting \cref{iv:k61:eq:SOC.6} and the literal scalar windings reduces the
left-hand side to \(-M\). For the positive primitive loop it is
\(-1\), a contradiction. Thus the labelled three-curve
plumbing admits no periodic smooth delta-equivariant product carrying
the labelled curves, vertices and complex curve orientations to
constant copies. For a marked equivariant product connection, let
\(\Phi_\tau\) be parallel transport from the reference fibre.
Its product maps are
\begin{equation}
 (x,\tau)\longmapsto(\Phi_\tau^{-1}(x),\tau),\qquad
 (y,\tau)\longmapsto(\Phi_\tau(y),\tau).
\label{iv:k61:eq:transport-inverse}
\end{equation}
Identity return makes these inverse maps periodic and carries
the connection's markings and equivariance. The obstruction
therefore also excludes such an identity-return connection.

The integral cellular groups, reciprocal-section basis maps,
variation symmetry and frame-change identities used with this
family are given in
\cref{iv:correction:P3K.29}; the individual native-star
products and their pairs are constructed in \cref{night:P3K.62}.
The obstruction proved here is the inconsistent derivative square
for the simultaneous labelled three-curve product.

\end{proof}
\begin{theorem}[Native scalar returns and the marked product obstruction]\hypertarget{tag-02V9}{}\label{night:P3K.62}
\phantomsection\label{iv:subunit:k62_statement}
\StatementRecord{night:P3K.62}{proved}{02V9}{\SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.17}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.25}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.29}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.47}, \SeriesRef{night:P3K.58}}
The source, line, root and cap constructions use \cref{iv:correction:P3K.10}, \cref{iv:correction:P3K.17}, \cref{iv:correction:P3K.22}, \cref{iv:correction:P3K.23}, \cref{iv:correction:P3K.25}, \cref{iv:correction:P3K.29}, \cref{iv:correction:P3K.31}, \cref{iv:correction:P3K.32}, \cref{iv:correction:P3K.58} with their stated hypotheses and conclusions.

Consider the fixed-source whole-zero \(I_1\) scalar families,
their source and Cartier line, finite-root and annular cap maps,
physical delta circle, and forward parameter closing.
On their protected cusp disc the full marked periods are
\begin{equation}
 h:(Z,V)\mapsto(\kappa(q)qZ,\alpha(q)V),\qquad
 B:(Z,V)\mapsto(g(q)Z,q\lambda\beta(q)V),
\label{iv:k62:eq:marked-periods}
\end{equation}
with the displayed units independent of the scalar parameter.
Use the initial physical-vertical-edge fan and its labelled native
stars \(C_1,C_2\), with the coordinates in
\hyperref[iv:k62:part:native-c1]{the first native-star product}
and \hyperref[iv:k62:part:native-c2]{the second native-star product}.
For an integral scalar winding \(J\), including the
\(\lambda=r^M\) covers and either norm sign, the single native
relative free pairs are
\begin{equation}
 (m_{C_1},n_{C_1})=(J,-J),\qquad
 (m_{C_2},n_{C_2})=(0,0).
\label{iv:k62:eq:P3K.62.0}
\end{equation}
The first \(C_1\) flop changes the oriented central return
by \(-J\) in \(\Theta_7\cong\mathbb Z/28\). The first
\(C_2\) flop preserves that return and its integer characteristic
index. In particular the initial and reflected fan scalar
indices used in \cref{night:P3K.58} are equal by this explicit \(C_2\) map.

For \(C_1\), the two outer positive-Hopf normal coordinate maps
have determinant windings \(0\) and \(-2J\).
For \(J\ne0\), the three-curve plumbing admits no periodic
smooth product that intertwines the physical delta circle and carries
its labelled curves, vertices and positive complex curve orientations
to constant copies. The obstruction is the incompatibility of the
two pointed curve equations with the full normal determinant equation
in \hyperref[iv:k62:part:outer-marked]{the marked three-curve comparison}. The local topology and single-star frame maps are given by
\hyperref[iv:k62:part:native-c1]{the first native product},
\hyperref[iv:k62:part:native-c2]{the second native product},
and \hyperref[iv:k62:part:flop-return]{their full flop comparison}.
\end{theorem}
\Needspace{10\baselineskip}
\begin{proof}\leavevmode\par

\phantomsection\label{iv:subunit:k62_c1_product}
\paragraph{The scalar seam}\label{iv:k62:part:scalar-seam}

Use the physical line character \(V\) and the positive scalar
loop in the source and cap construction of
\cref{night:P3K.22,night:P3K.25}. The full periods are
\begin{equation}
 h:(Z,V,q)\mapsto(\kappa(q)qZ,\alpha(q)V,q),\qquad
 B:(Z,V,q)\mapsto(g(q)Z,q\lambda\beta(q)V,q),
\label{iv:k62:eq:c1-periods}
\end{equation}
where all displayed units are independent of the scalar parameter.
Put \(\eta=\lambda\beta\). The primitive cap-to-ordinary gluing in
\cref{night:P3K.10,night:P3K.22} has forward parameter arrow
\begin{equation}
                  R_{\rm ord}:(Z,V,q)\mapsto(Z,q^{-1}V,q).
                                                        \label{iv:k62:eq:SCN.1}
\end{equation}
The cap arrow is the holomorphic unit in the cap construction of
\cref{night:P3K.10}, with that construction's full overlap square.
The ordinary inverse is \((Z,V,q)\mapsto(Z,qV,q)\).
Reindexing the shifted cone by \(B\) gives
\begin{equation}
                    E_\lambda:(Z,V)\mapsto(gZ,\eta V).
                                                        \label{iv:k62:eq:SCN.2}
\end{equation}
Here \(E_\lambda=BR_{\rm ord}\), with inverse
\((Z,V)\mapsto(g^{-1}Z,\eta^{-1}V)\).
The square-coordinate map
\((Z,V)\mapsto(Z_{\rm loc},V_{\rm loc})=(Z,ZV)\) has inverse
\((Z_{\rm loc},V_{\rm loc})\mapsto
(Z_{\rm loc},V_{\rm loc}/Z_{\rm loc})\).
It conjugates \(E_\lambda\) to
\((Z_{\rm loc},V_{\rm loc})\mapsto
(gZ_{\rm loc},g\eta V_{\rm loc})\), with reciprocal inverse.

On a cut scalar interval \(\tau\in[0,1]\), let
\(\lambda=\lambda_*e^{2\pi i\tau}\). Choose logarithms
of the full units \(g,\eta\) on the \(q\)-disc times this interval,
and take a
cutoff \(\chi=0\) near the first end, \(\chi=1\) near the last.
Use
\begin{equation}
 C^{(1)}_\tau:(Z,V)\mapsto(AZ,DV),\qquad
 A=e^{-\chi\log g},\quad D=e^{-\chi\log\eta}.         \label{iv:k62:eq:SCN.3}
\end{equation}
Its inverse is \((Z,V)\mapsto(A^{-1}Z,D^{-1}V)\), at the same
\(q\). On the terminal collar \(C^{(1)}=E_\lambda^{-1}\), so the
entire seam identity \(C_{\rm end}^{(1)}E_\lambda=1\) holds
with every derivative. These maps preserve \(q\), commute with
both periods and the physical circle, and have the two
chart expressions
\begin{equation}
 (a,b,c)\mapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u,v,w)\mapsto(ADu,D^{-1}v,A^{-1}w).
                                                        \label{iv:k62:eq:SCN.4}
\end{equation}
Their inverses are
\((a,b,c)\mapsto(ADa,A^{-1}b,D^{-1}c)\) and
\((u,v,w)\mapsto((AD)^{-1}u,Dv,Aw)\).
The three full transitions and their inverses are given in
\cref{iv:k61:eq:full-transitions,iv:k61:eq:transition-inverses}.
The exact squares \(F_iT_+=T_-F_i\) in
\hyperref[iv:k61:part:closed-charts]{the closed-chart construction} of \cref{night:P3K.61}
preserve every coefficient function and its derivatives.
The forward ordinary arrow remains \(q^{-1}\).

Pull back this same cut product to the double parameter interval:
\begin{equation}
 C^{(2)}_{j+\tau}=C^{(1)}_\tau E_{\lambda(\tau)}^{-j},
                       \qquad j=0,1.                \label{iv:k62:eq:SCN.5}
\end{equation}
Its inverse on sheet \(j\) is \(E_\lambda^j(C_\tau^{(1)})^{-1}\).
The middle and terminal collar functions are \(E^{-1}\) and
\(E^{-2}\); the latter cancels \(B^2R_{\rm ord}^2=E^2\).
These are identities of functions on full collars and therefore
hold in every spatial and parameter derivative.

\paragraph{The native first-star product and Cox lift}\label{iv:k62:part:native-c1}

In these closed charts the horizontal native star is given by
\begin{equation}
 (z,n_0,n_1)=(c,a,b),\qquad
 (z',n'_0,n'_1)=(\eta v,g w,(g\eta)^{-1}u).
                                                        \label{iv:k62:eq:SCN.6}
\end{equation}
The first triple has inverse \((a,b,c)=(n_0,n_1,z)\).
The second has inverse
\((u,v,w)=(g\eta n'_1,\eta^{-1}z',g^{-1}n'_0)\).
Each triple product is \(q\).
The full \(C_1\) transition row is
\begin{equation}
              (u,v,w)=(g\eta bc,\eta^{-1}c^{-1},g^{-1}ac).
\label{iv:k62:eq:c1-transition}
\end{equation}
Its inverse on \(v\ne0\) is
\((a,b,c)=(g\eta vw,g^{-1}uv,(\eta v)^{-1})\).
The two native coordinate triples therefore satisfy
\begin{equation}
                         z'=z^{-1},\qquad n'_i=zn_i.
                                                        \label{iv:k62:eq:SCN.7}
\end{equation}
The inverse overlap is \(z=(z')^{-1}\), \(n_i=z'n'_i\).
It identifies the two charts of the native star with
\(\mathcal O(-1)\oplus\mathcal O(-1)\) and its complex curve
orientation. On its first chart \cref{iv:k62:eq:SCN.4} acts by
\begin{equation}
                 (z,n_0,n_1)\mapsto
                    (Dz,(AD)^{-1}n_0,An_1).
                                                        \label{iv:k62:eq:SCN.8}
\end{equation}
The inverse uses the reciprocal three multipliers.
On the second chart it is
\((z',n'_0,n'_1)\mapsto(D^{-1}z',A^{-1}n'_0,ADn'_1)\),
again with reciprocal inverse. Substitution gives the same
overlap in \cref{iv:k62:eq:SCN.7} in both directions.

For Cox coordinates with auxiliary weights \((1,1,-1,-1)\),
put \(z=a_1/a_0,n_i=a_0c_i\). The lift of \cref{iv:k62:eq:SCN.8} is
\begin{equation}
 (a_0,a_1,c_0,c_1)\mapsto
       (a_0,D a_1,(AD)^{-1}c_0,Ac_1).                \label{iv:k62:eq:SCN.9}
\end{equation}
Its inverse is
\begin{equation}
 (a_0,a_1,c_0,c_1)\mapsto
 (a_0,D^{-1}a_1,ADc_0,A^{-1}c_1).
\label{iv:k62:eq:cox-c1-inverse}
\end{equation}
Both preserve \(q=a_0a_1c_0c_1\), so the full unit functions
have the same argument in both composites. They commute with the
auxiliary action and preserve each of its two stable loci
\((a_0,a_1)\ne0\), \((c_0,c_1)\ne0\).
On \(a_0\ne0\) the quotient representative is
\((1,z,n_0,n_1)\), obtained by auxiliary rescaling \(a_0^{-1}\);
on \(a_1\ne0\) it is \((z',1,n'_0,n'_1)\), obtained by
rescaling \(a_1^{-1}\). The inverse representatives use the
reciprocal rescalings. These give the two displayed native cut maps.
On \(c_0\ne0\), use
\((\zeta,m_0,m_1)=(c_1/c_0,a_0c_0,a_1c_0)\); the representative
is \((m_0,m_1,1,\zeta)\), obtained by rescaling \(c_0\).
On \(c_1\ne0\), use
\((\zeta',m'_0,m'_1)=(c_0/c_1,a_0c_1,a_1c_1)\).
The induced maps on these two charts are
\begin{equation}
\begin{aligned}
 (\zeta,m_0,m_1)&\mapsto
   (A^2D\zeta,(AD)^{-1}m_0,A^{-1}m_1),\\
 (\zeta',m'_0,m'_1)&\mapsto
   ((A^2D)^{-1}\zeta',Am'_0,ADm'_1).
\end{aligned}
\label{iv:k62:eq:cox-c1-other-ruling}
\end{equation}
Their inverses are reciprocal multipliers, and they respect
\(\zeta'=\zeta^{-1}\), \(m'_i=\zeta m_i\).
This proves extension through both small resolutions.

The exact Cox-coordinate dictionary from the square construction
of \cref{night:P3K.25} is
\begin{equation}
 (a_0,a_1,c_0,c_1)=(z_1,z_2,z_0,z_4),\qquad
 (z_0,z_4,z_1,z_2)=(c_0,c_1,a_0,a_1).
\label{iv:k62:eq:cox-c1-dictionary}
\end{equation}
It sends the old auxiliary parameter to its inverse and the
physical weights \((-1,0,0,1)\) to \((0,1,-1,0)\).
The global characters agree as
\(Z=z_4z_1=a_0c_1\), \(V=z_2/z_1=a_1/a_0\).
For arbitrary full units \(A,D\), the square lift
\(((A^2D)^{-1}z_0,z_4,Az_1,ADz_2)\) becomes
\((Aa_0,ADa_1,(A^2D)^{-1}c_0,c_1)\).
Auxiliary rescaling by \(A^{-1}\), with inverse rescaling by \(A\),
gives exactly the map in \cref{iv:k62:eq:SCN.9}.
At the terminal collar \(A=g^{-1},D=\eta^{-1}\), so this is
the inverse direction to the forward square lift.
Transport each link and truncation by these full maps, using the
defining function composed with their inverse; the inverse map
carries it back. The double native product is therefore precisely
the pullback in \cref{iv:k62:eq:SCN.5}, with the native coordinates in \cref{iv:k62:eq:SCN.6}.

\paragraph{The doubled ordinary product and its trace degrees}\label{iv:k62:part:ordinary-c1}

The period-unit winding matrix is
\(\left(\begin{smallmatrix}0&0\\0&1\end{smallmatrix}\right)\)
for one positive primitive loop.
The full second-vertex coordinate map is
\(\mathcal V_\theta(u,v,w)=(u,\eta_\theta(q)v,\kappa(q)w)\),
where \(q=uvw\). Its new product coordinate is
\(\varphi_\theta(q)=q\eta_\theta(q)\kappa(q)\).
Since \(\varphi_\theta'(0)=\eta_\theta(0)\kappa(0)\ne0\),
one common small disc gives its family of inverse germs:
\begin{equation}
 q=\varphi_\theta^{-1}(uv'w'),\qquad
 (u,v,w)=(u,v'/\eta_\theta(q),w'/\kappa(q)).
\label{iv:k62:eq:c1-vertex-inverse}
\end{equation}
The complete ordered normal matrices in these coordinates are
\begin{equation}
\begin{aligned}
 D_0&=\operatorname{diag}(\eta/\alpha,\kappa\alpha),\\
 D_1&=\operatorname{diag}(\kappa/g,g\eta),\\
 D_2&=\operatorname{diag}(\eta,\kappa).
\end{aligned}
\label{iv:k62:eq:c1-full-normal}
\end{equation}
For two turns \(\lambda=\lambda_*e^{2i\theta}\), compare
each matrix with \(D_{i,*}\) at the identical \(q\).
The map \(K_i=D_{i,*}^{-1}D_i\), with inverse
\(D_i^{-1}D_{i,*}\), is exactly
\begin{equation}
 K_0=K_2=\operatorname{diag}(e^{2i\theta},1),
 \qquad K_1=\operatorname{diag}(1,e^{2i\theta}).       \label{iv:k62:eq:SCN.10}
\end{equation}
The equality \(\eta_\theta/\eta_*=e^{2i\theta}\) and the
parameter independence of \(\kappa,\alpha,g,\beta\) give every
entry of these ratios. Use the positive smooth radial function
\(\vartheta\) in \cref{iv:k48:eq:radial-function}, and define
\begin{equation}
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
 (\sin\vartheta(s)+j\cos\vartheta(s))^{-1}.
\label{iv:k62:eq:c1-quaternion}
\end{equation}
Both factors are unit quaternions; the inverse of \(H_d\) is its
quaternion conjugate. Its radial endpoints are \(1,e^{id\theta}\),
and both parameter endpoints are \(1\).
With \(Q=n_0+j\overline{n_1}\), the ordinary normal product uses
\begin{equation}
 t=1,\qquad l=(2,0,2),\qquad
 T_i(Q)=H_1 QH_{l_i-1}.
\label{iv:k62:eq:c1-contraction-data}
\end{equation}
The inverse is
\(Q\mapsto H_1^{-1}QH_{l_i-1}^{-1}\).
At the second radial end its complex multipliers are
\((e^{il_i\theta},e^{i(2-l_i)\theta})\), exactly \(K_i\).
On the tube use the radial function \(s(|z|)\) and the
normal-rescaling construction in
\hyperref[iv:k48:part:gluing]{the full plumbing product} of \cref{night:P3K.48}.
For a full germ \(F\), the maps
\(R_\epsilon^{-1}FR_\epsilon\), \(R_\epsilon(z,n)=(z,\epsilon n)\),
have inverses \(R_\epsilon^{-1}F^{-1}R_\epsilon\).
At \(\epsilon=0\) the inverse is the inverse zero-section map
followed by the inverse normal derivative. The cutoff velocity
flow restores the full germs and its reverse flow is the inverse;
all vertex collars and the cut-sheet seams are fixed.

The physical tangent weights and normal differences are
\(w=(0,1,-1)\), \(d=(-2,-1,-1)\).
In the ordered normal coordinates the axis maps
\(H_d iH_d^{-1}\) and \(H_d^{-1}iH_d\) have degrees \(-d,d\)
in path--parameter orientation, as in
\hyperref[iv:k51:part:degrees]{the quaternion-degree calculation} of \cref{night:P3K.51}.
The positive derivative of \(\vartheta\) at its middle level
gives the oriented local derivative columns
\((4\vartheta'k,-dj)\) and \((-4\vartheta'k,-dj)\).
The angle factor \(a\phi/2\) contributes
\((a/2)\int_0^{2\pi}\sin^2(a\phi/2)\,d\phi=a\pi/2\)
for nonzero integer \(a\), and zero for \(a=0\).
The full transported orbit map therefore gives
\(I_i=w_i+d_i(l_i-1)\).
In the ambient stable frame the right quaternion factor has
the opposite third-form sign, giving
\(W_i=w_i-d_i(l_i-1)\).
The base and normal spin endpoints cancel, since the full
three complex weights at a vertex sum to zero.
Substitution gives
\begin{equation}
                  I=(-2,2,-2),\qquad W=(2,0,0).
                                                        \label{iv:k62:eq:SCN.11}
\end{equation}
Use the integral graph prism in
\cref{iv:k51:eq:CT.8,iv:k51:eq:CT.9} and the stable derivative
identity in \cref{iv:k52:eq:ST.5}, with the same vertex paths and
endpoint caps. Let \(\mu_i\) be the positive normal meridians,
and \(D_i^\vee\) their relative duals,
\(\mu_i\cdot D_j^\vee=\delta_{ij}\).
Writing
\(\operatorname{Var}(D_j^\vee)=\sum_iV_{ij}\mu_i\), the graph
\(\gamma_1=a_1-a_0\) has
\(\Delta x_1=D_1^\vee\) and trace
\(I_1\mu_1-I_0\mu_0=2\mu_1+2\mu_0\).
Its derivative trace is \(W_1-W_0=-2\).
The endpoint caps factor through at most two variables, and
the coordinate-to-ambient frame extends over the annulus times
the normal four-disc, so they contribute zero third class.
The exact first-resolution coordinate formulas in
\cref{iv:k31:eq:relative-pair},
\(2n_1=\delta_1-V_{11}\) and \(m_1=-V_{11}-n_1\), now give
\begin{equation}
 V_{11}=2,\qquad\delta_1=-2,\qquad
       2n_1=\delta_1-V_{11}=-4,\qquad m_1=0.
                                                        \label{iv:k62:eq:SCN.12}
\end{equation}
Use
\(q_H=U(z)(n_0+j\overline{n_1})\),
\(U(z)=(1+jz)/\sqrt{1+|z|^2}\). To invert it, write
\(U^{-1}q_H=x_0+ix_1+jx_2+kx_3\) and put
\(n_0=x_0+ix_1\), \(n_1=x_2+ix_3\).
The native-to-ordinary boundary arrow is
\begin{equation}
                    q_H\mapsto
                   (U H_1U^{-1})q_H H_{-1}.
                                                        \label{iv:k62:eq:SCN.13}
\end{equation}
Its inverse multiplies on the left by \(UH_1^{-1}U^{-1}\)
and on the right by \(H_{-1}^{-1}\).
For the normalized third form
\(\omega=-\operatorname{tr}(g^{-1}dg)^3/(24\pi^2)\), put
\(a=U^{-1}dU\). Here \(H=H_1\) depends only on \((s,\theta)\),
so its third form vanishes. The product identity gives the boundary form
\begin{equation}
 \omega(UHU^{-1})=\frac1{8\pi^2}d
 \left[
 \operatorname{tr}(a\wedge dH H^{-1})
 -\operatorname{tr}(H^{-1}aH\wedge a)
 -\operatorname{tr}(H^{-1}dH\wedge a)
 \right].
\label{iv:k62:eq:c1-left-degree}
\end{equation}
At the first radial end the bracket vanishes. At the second,
\(U=je^{i\psi}\), \(a=i\,d\psi\), and \(H_1=e^{i\theta}\);
the bracket is \(-4\,d\psi\wedge d\theta\).
Its integral is \(-2\) in the complex curve orientation.
The Hopf sphere has the opposite orientation: at \(z=0\),
the two derivatives of \(UiU^{-1}\) are \((-2k,-2j)\).
Thus the left degree is \(+2\). The right factor depends only
on the radial coordinate and \(\theta\), so its third degree is zero.

Use the \hyperref[iv:k50:part:inverse-cylinder]{inverse-cylinder
construction} of \cref{iv:correction:P3K.50} on \(D^3_y\times[0,1]\). Its retraction to the
bottom and side is
\begin{equation}
 r(y,t)=(\lambda y,2+\lambda(t-2)),\qquad
 \lambda=\min\{2/(2-t),1/|y|\},
\label{iv:k62:eq:c1-cylinder}
\end{equation}
with \(1/0=\infty\). It fixes that subspace. Relative smoothing
and positive radial projection preserve the prescribed collars.
For the extended inverse factors \(A_t,B_t\), the map
\((y,q_H)\mapsto(y,A_tq_HB_t)\) has inverse
\((y,q_H)\mapsto(y,A_t^{-1}q_HB_t^{-1})\).
In the orientation \(\Omega_{D^3}\wedge dt\), the side is
positive and the top is negative; Stokes gives endpoint degrees
\((-2,0)\). The same formula extends over \(D^3\times D^4\);
homotopies of the two coefficient maps relative to their boundary
identify the endpoint class with \(L^{-2}\).
The ordinary return is the native return followed by this
endpoint map. Therefore \cref{iv:k62:eq:SCN.12} gives doubled native pair
\((2,-2)\).

The product in \crefrange{iv:k62:eq:SCN.5}{iv:k62:eq:SCN.7} is the pullback of the same
single native product. Extend its collar velocity by a cutoff
to a connection on the compact parameter interval, protecting
the finite cap and common boundary. Reverse transport gives
its inverse. Pulling back this same connection concatenates
its one-turn transport with itself, so the doubled relative
return is \(f^2\).
The two integral free-coordinate maps are homomorphisms:
\((m(f^2),n(f^2))=2(m(f),n(f))\).
The doubling map \(\mathbb Z^2\to2\mathbb Z^2\),
\((a,b)\mapsto(2a,2b)\), has inverse
\((2a,2b)\mapsto(a,b)\) on its image. Applied to the
computed double, it gives
\begin{equation}
                               (m(f),n(f))=(1,-1).
                                                        \label{iv:k62:eq:SCN.14}
\end{equation}
This is the pair in the native first-star product defined above.
\phantomsection\label{iv:subunit:k62_outer_clutch}
\paragraph{The outer normal transition}\label{iv:k62:part:outer-normal}

Use the full units of \hyperref[iv:k62:part:scalar-seam]{the scalar seam}. The native fixed-curve \(C_0\) charts
have first base \(b\), normal pair \((a,c)\), and second base
\(\kappa w\), normal pair
\begin{equation}
             \bigl(\alpha v,(\kappa\alpha)^{-1}u\bigr).
                                                        \label{iv:k62:eq:SCN.15}
\end{equation}
Write the first \(C_0\) triple as
\((\zeta,\xi_-,\xi_+)=(b,a,c)\), with inverse
\((a,b,c)=(\xi_-,\zeta,\xi_+)\).
Its second triple is
\((\zeta,\xi_-,\xi_+)=(\kappa w,\alpha v,(\kappa\alpha)^{-1}u)\),
with inverse
\((u,v,w)=(\kappa\alpha\xi_+,\alpha^{-1}\xi_-,\kappa^{-1}\zeta)\).
Both products equal \(q\). The physical weights of
\((\zeta,\xi_-,\xi_+)\) are \((0,-1,1)\).
In the \(C_1\) chart \((z,n_0,n_1)=(c,a,b)\), the fixed branch is
\(z=n_0=0\). Reordering its base and normal coordinates as
\((n_1,n_0,z)\) gives exactly \((b,a,c)\); the inverse reordering is
\((z,n_0,n_1)=(\xi_+,\xi_-,\zeta)\).
Thus the first endpoint coordinate map is the identity.

In the second \(C_1\) chart
\begin{equation}
              (z',n'_0,n'_1)
                   =(\eta v,g w,(g\eta)^{-1}u),
\label{iv:k62:eq:outer-second-chart}
\end{equation}
the fixed branch is \(z'=n'_1=0\), with base \(n'_0=g w\)
and ordered negative/positive normal pair
\begin{equation}
                    \bigl(\eta v,(g\eta)^{-1}u\bigr).
                                                        \label{iv:k62:eq:SCN.16}
\end{equation}
The coordinate map from the native
\(C_0\) normal pair to this \(C_1\) pair at the second branch
has base factor \(g/\kappa\) and normal matrix
\begin{equation}
       R=\operatorname{diag}
          \left(\frac{\eta}{\alpha},
                       \frac{\kappa\alpha}{g\eta}\right).
                                                        \label{iv:k62:eq:SCN.17}
\end{equation}
The full map, including its base coordinate, is
\begin{equation}
\begin{aligned}
 \Gamma(\zeta,\xi_-,\xi_+)
   &=\left(\frac g\kappa\zeta,\frac\eta\alpha\xi_-,
                        \frac{\kappa\alpha}{g\eta}\xi_+\right),\\
 \Gamma^{-1}(\zeta,\xi_-,\xi_+)
   &=\left(\frac\kappa g\zeta,\frac\alpha\eta\xi_-,
                        \frac{g\eta}{\kappa\alpha}\xi_+\right).
\end{aligned}
\label{iv:k62:eq:outer-full-map}
\end{equation}
They preserve \(q=\zeta\xi_-\xi_+\); all unit functions therefore
have the same argument in each inverse composition.
They commute with the physical action of weights \((0,-1,1)\).
Along the fixed branch \(\xi_-=\xi_+=0\), one has \(dq=0\), so
the full first normal derivative is exactly the matrix in \cref{iv:k62:eq:SCN.17}.
The normal matrices are evaluated on this fixed branch;
the formulas for \(\Gamma\) and its inverse hold on the full charts.
The first-branch comparison is the identity on the complete
reordered coordinates.

Compare \cref{iv:k62:eq:SCN.17} with its reference matrix at the identical \(q\)
and at \(\lambda_*\).
The units \(\kappa,\alpha,g,\beta\) are independent of the
scalar parameter. Hence on the positive fixed-radius loop,
\begin{equation}
        R R_*^{-1}
           =\operatorname{diag}(e^{i\theta},e^{-i\theta}).
                                                        \label{iv:k62:eq:SCN.18}
\end{equation}
The real involution
\begin{equation}
 \Xi(\xi_-,\xi_+)=(\overline{\xi_-},\xi_+),\qquad \Xi^{-1}=\Xi,
\label{iv:k62:eq:outer-positive-involution}
\end{equation}
intertwines the physical weights \((-1,1)\) with \((1,1)\).
In these positive-weight complex coordinates the full normal
matrix is
\begin{equation}
 R_+=\operatorname{diag}
   \left(\frac{\overline\eta}{\overline\alpha},
                     \frac{\kappa\alpha}{g\eta}\right),\qquad
 R_+^{-1}=\operatorname{diag}
   \left(\frac{\overline\alpha}{\overline\eta},
                     \frac{g\eta}{\kappa\alpha}\right).
\label{iv:k62:eq:outer-positive-matrix}
\end{equation}
Conjugating the reference ratio in \cref{iv:k62:eq:SCN.18} by \(\Xi\) gives the
Hopf spinor coordinate map
\begin{equation}
                         e^{-i\theta}I_2.             \label{iv:k62:eq:SCN.19}
\end{equation}
At the first endpoint the coordinate map is \(I_2\).
For \(r=r_*e^{i\theta}\), \(\lambda=r^m\), and
\(\lambda_*=r_*^m\), the reference ratio at the second endpoint is
\(e^{-im\theta}I_2\), with inverse \(e^{im\theta}I_2\).
Thus the endpoint determinant loops are \(1,e^{-2im\theta}\),
with windings \(0,-2m\), for every integer \(m\).
The primitive positive case is \(m=1\).

The two inner charged-cap maps in \cref{night:P3K.25}
have one common physical-circle factor \(c(\theta)\).
The cap-frame map
\begin{equation}
 (p,\theta,\upsilon)\longmapsto(p,\theta,c(\theta)^{-1}\upsilon),
 \qquad
 (p,\theta,\upsilon)\longmapsto(p,\theta,c(\theta)\upsilon)
\label{iv:k62:eq:outer-cap-frame}
\end{equation}
removes that common factor by its first map; the second is its inverse.
On the outer endpoint coefficients it sends
\((g_0,g_1)\) to \((c^{-1}g_0,c^{-1}g_1)\), preserving
\(g_1/g_0=e^{-im\theta}\).
It therefore preserves the determinant winding difference
\(-2m\). A nonvanishing determinant on the fixed annulus times
the parameter circle gives a homotopy between its endpoint
loops, whose winding is constant. The prescribed endpoint
products have no such extension for \(m\ne0\), as also shown
by \cref{iv:k61:eq:SOC.4,iv:k61:eq:SOC.5}.
The line class below uses the full outer coefficient arrows
and its explicitly oriented base cycle.

\paragraph{The integral line class and its orientation}\label{iv:k62:part:outer-cech}

Let a spatial circle be the union of a master interval
from endpoint \(0\) to endpoint \(1\) and a cap interval
traversed from endpoint \(1\) back to endpoint \(0\).
Orient its parameter circle by increasing \(\theta\).
Use the coordinate arrows from the master frame to the
cap frame
\begin{equation}
        y_{\rm cap}=g_j(\theta)y_{\rm master},\qquad
                 g_0=1,\quad g_1=e^{-im\theta}.
                                                        \label{iv:k62:eq:SCN.20}
\end{equation}
These are the scalar coefficient arrows of \cref{iv:k62:eq:SCN.19} for degree
\(m\). The inverse arrows are
\(y_{\rm master}=g_j^{-1}y_{\rm cap}\).
They glue the two trivial lines to a complex line
\(\pi:L_m\to S^1_{\rm spatial}\times S^1_\theta\).
With temporary coordinates \(s_M,s_C\) increasing from \(0\) to
\(1\) on both intervals, a coordinate on the cut spatial circle is
\(t=s_M/2\) on the master and \(t=1-s_C/2\) on the cap.
Their inverse interval maps are \(s_M=2t\), \(s_C=2(1-t)\).
This identifies the stated spatial orientation with increasing
\(t\), including the reversed cap.
In this explicitly prescribed spatial orientation,
\begin{equation}
       \langle c_1(L_m),[S^1_{\rm spatial}
                              \times S^1_\theta]\rangle=+m.
                                                        \label{iv:k62:eq:SCN.21}
\end{equation}
For \(\nabla=d+A\), the coefficient arrow in \cref{iv:k62:eq:SCN.20} gives
\begin{equation}
 A_{\rm cap}=A_{\rm master}-dg_j\,g_j^{-1},\qquad
 A_{\rm master}=A_{\rm cap}+dg_j\,g_j^{-1}.
\label{iv:k62:eq:outer-connection-arrow}
\end{equation}
Take \(A_{\rm master}=0\). Then \(A_{\rm cap}\) is \(0\) at
endpoint \(0\) and \(im\,d\theta\) at endpoint \(1\).
Parametrize the cap in the temporary direction \(0\to1\)
and interpolate with \(A_{\rm cap}=im\rho(s)d\theta\),
where \(\rho\) is constant \(0\) and \(1\) on the
respective collars. For the same unitary-connection convention used in
\cref{night:P3K.66}, the Chern form is
\(c_1(\nabla)=\frac{i}{2\pi}F_\nabla\). Since
\(F_{\rm cap}=im\rho'(s)\,ds\wedge d\theta\), its Chern
integral in that temporary direction is \(-m\).
The oriented spatial circle traverses the cap in the opposite
direction, giving \(+m\) in \cref{iv:k62:eq:SCN.21}.

The coefficient arrow \(y_{\rm cap}=g_jy_{\rm master}\)
means \(e_{\rm cap}=g_j^{-1}e_{\rm master}\).
On the cap change its frame to \(e_{\rm cap}g_1\), equivalently
change coefficients to \(g_1^{-1}y_{\rm cap}\).
The inverse coefficient map multiplies by \(g_1\).
At endpoint \(1\) the new coefficient equals \(y_{\rm master}\);
at endpoint \(0\) it is \(e^{im\theta}y_{\rm master}\).
This is an explicit bundle isomorphism to the single-cut
presentation with terminal coefficient \(e^{im\theta}\);
the inverse is the displayed cap coefficient map.
The transformed cap connection is
\(im(\rho(s_C)-1)d\theta\), matching \(0\) at the joined
endpoint \(1\) and \(-im\,d\theta\) at the terminal cut.

For the integral Cech description, let \((r_0,r_1)\) be the two
coefficient-loop windings. The common frame factor \(c^{-1}\)
adds \(-\operatorname{wind}c\) to both. The quotient and its inverse are
\begin{equation}
 \mathbb Z^2/\mathbb Z(1,1)\longrightarrow\mathbb Z,\quad
 [(r_0,r_1)]\longmapsto r_0-r_1,\qquad
 m\longmapsto[(0,-m)].
\label{iv:k62:eq:outer-cech-inverse}
\end{equation}
Their composites are identities: subtracting
\(r_0(1,1)\) gives \((0,-(r_0-r_1))\).
The transition pair \((1,e^{-im\theta})\) has windings
\((0,-m)\), hence class
\(m[dt]\smile[d\theta/(2\pi)]\) in the prescribed orientation.
The positive Hopf normal two-plane has the coefficient arrows in \cref{iv:k62:eq:SCN.20} on both
ordered summands. Its identification with \(L_m\oplus L_m\) is
\begin{equation}
 [p;v_-,v_+]\longmapsto([p;v_-],[p;v_+]),\qquad
 ([p;a],[p;b])\longmapsto[p;a,b].
\label{iv:k62:eq:outer-direct-sum}
\end{equation}
The equal transition on both coordinates makes these inverse maps
well-defined on the glued bundles.
Its determinant transition is \(g_j^2\), identifying the
determinant line with \(L_m^{\otimes2}\). Its crossing class is
therefore \(2c_1(L_m)\), with evaluation \(+2m\).
The two endpoint determinants themselves still have windings
\(0\) and \(-2m\), as computed in \cref{iv:k62:eq:SCN.19}; the crossing
class includes the explicitly reversed cap interval.

Thus \cref{iv:k62:eq:SCN.21} evaluates the line on the two-torus defined
by these two intervals and the scalar parameter circle.
Its orientation and coefficient arrows are those of
\cref{iv:k62:eq:SCN.20}; the determinant evaluation uses the same base cycle.

\paragraph{The marked three-curve consequence}\label{iv:k62:part:outer-marked}

Use the \hyperref[iv:k61:part:marked-obstruction]{marked
three-curve obstruction} of \cref{night:P3K.61} on the full scalar charts in
\cref{iv:k62:eq:SCN.4}. Its coordinate dictionary here is
\(M_{\mathrm{K61}}=m\), \(s_{\mathrm{K61}}=\theta/(2\pi)\),
with the same labelled vertices,
curves and tangent factors \(P_2,P_1,Q_2,Q_1\).
Their integer windings are respectively \(a_*,c_*,u_*,v_*\),
with identical meaning in \cref{iv:k61:eq:SOC.6,iv:k61:eq:SOC.7}.
The two pointed curve equations are
\begin{equation}
                 a_*+u_*=0,\qquad c_*+v_*=m.
\label{iv:k62:eq:outer-pointed-equations}
\end{equation}
The complete normal determinant square gives
\begin{equation}
      (-v_*+u_*)+\operatorname{wind}\kappa
            +2\operatorname{wind}\alpha-(-a_*+c_*)=0.
\label{iv:k62:eq:outer-normal-equation}
\end{equation}
The full source units satisfy
\(\operatorname{wind}\kappa=\operatorname{wind}\alpha=0\) and
\(\operatorname{wind}\eta=m\). Substitution makes the left side
\(-m\), so these equations contradict \(m\ne0\).
Every invertible positive-weight complex normal derivative is
included: its inverse is its adjugate divided by its nonzero
determinant, as in \cref{iv:k61:eq:normal-transition}.
For every nonzero \(m\), the labelled three-curve scalar plumbing admits no periodic
smooth delta-equivariant product carrying those vertices,
curves and complex curve orientations to constant copies.
The individual native-star map used above is given in
\cref{iv:k62:eq:SCN.9}, with its displayed inverse and transported
domain.

\phantomsection\label{iv:subunit:k62_c2_product}
\paragraph{The second native star and its relative return}\label{iv:k62:part:native-c2}

The diagonal \(C_2\) star in these same seam-closed
charts has the actual coordinates
\begin{equation}
        (z,n_0,n_1)=(a,b,c),\qquad
        (z',n'_0,n'_1)=(u,v,w).
\label{iv:k62:eq:c2-native-coordinates}
\end{equation}
Its full transition is
\begin{equation}
       (u,v,w)=(a^{-1},ab,ac),\qquad
                 z'=z^{-1},\quad n'_i=zn_i.           \label{iv:k62:eq:SCN.22}
\end{equation}
Its inverse is
\begin{equation}
 (a,b,c)=(u^{-1},uv,uw),\qquad
 (z,n_0,n_1)=(z'^{-1},z'n'_0,z'n'_1).
\label{iv:k62:eq:c2-transition-inverse}
\end{equation}
Both maps preserve \(q=abc=uvw\). Their two composites are
identities on \(a\ne0\), equivalently \(u\ne0\).
The seam in \cref{iv:k62:eq:SCN.4} acts on its first chart by
\begin{equation}
       (z,n_0,n_1)\longmapsto
                    ((AD)^{-1}z,An_0,Dn_1)
\label{iv:k62:eq:c2-first-cut}
\end{equation}
and on the second by
\((z',n'_0,n'_1)\mapsto(ADz',D^{-1}n'_0,A^{-1}n'_1)\).
With \(z=a_1/a_0,\ n_i=a_0c_i\), its full Cox lift is
\begin{equation}
   (a_0,a_1,c_0,c_1)\longmapsto
                (a_0,(AD)^{-1}a_1,Ac_0,Dc_1).        \label{iv:k62:eq:SCN.23}
\end{equation}
Here the auxiliary weights are \((1,1,-1,-1)\) and the
physical weights are \((0,-1,0,1)\). The inverse Cox map has
multipliers \((1,AD,A^{-1},D^{-1})\). Their product is one, so
both maps preserve \(q=a_0a_1c_0c_1\). The full functions
\(A(q),D(q)\) are therefore evaluated at the same argument
in each inverse composition. On the other ruling use
\begin{equation}
 \begin{aligned}
 (\zeta,m_0,m_1)&=(c_1/c_0,a_0c_0,a_1c_0),\\
 (\zeta',m'_0,m'_1)&=(c_0/c_1,a_0c_1,a_1c_1).
 \end{aligned}
\label{iv:k62:eq:c2-other-ruling}
\end{equation}
The Cox map induces
\begin{equation}
 \begin{aligned}
 (\zeta,m_0,m_1)&\longmapsto((D/A)\zeta,A m_0,D^{-1}m_1),\\
 (\zeta',m'_0,m'_1)&\longmapsto((A/D)\zeta',D m'_0,A^{-1}m'_1).
 \end{aligned}
\label{iv:k62:eq:c2-other-ruling-map}
\end{equation}
Replacing \((A,D)\) by \((A^{-1},D^{-1})\) gives both
inverses. These formulas commute with
\(\zeta'=\zeta^{-1}\), \(m'_i=\zeta m_i\), and the
first two charts commute with \cref{iv:k62:eq:SCN.22}. They intertwine
both circle actions and every period map, since their
coefficients are functions of the preserved \(q\).
Thus they descend to both complete small resolutions.
The product neighbourhoods use the images of their original
domains under these full maps and their displayed inverses.

For two primitive scalar turns, \cref{iv:k62:eq:SCN.11} and
the integral prisms in \cref{iv:k51:eq:CT.8,iv:k51:eq:CT.9}
and derivative identity in \cref{iv:k52:eq:ST.5}, with
\(w_2=-1,w_0=0\), give
\begin{equation}
                    V_{22}=2,\qquad \delta_2=2.
\label{iv:k62:eq:c2-primitive-prisms}
\end{equation}
The ambient-to-product comparison of
\cref{iv:k31:eq:relative-pair} gives the ordinary relative
pair \((-2,0)\).
In the Hopf coordinates of \cref{iv:k62:eq:c1-quaternion},
the native-to-ordinary boundary map is
\begin{equation}
                q_H\longmapsto
                 (UH_1U^{-1})q_HH_1.                 \label{iv:k62:eq:SCN.24}
\end{equation}
Its inverse is
\begin{equation}
 q_H\longmapsto (UH_1^{-1}U^{-1})q_HH_1^{-1}.
\label{iv:k62:eq:c2-boundary-inverse}
\end{equation}
The contraction \(H_1\) and its inverse retain their order in
these products. The left-degree computation in
\cref{iv:k62:eq:c1-left-degree} gives \(+2\); the right
factor depends only on the radial and parameter variables,
so its pulled-back three-form vanishes. Its degree is zero.
The inverse extends over the complete cylinder by
\hyperref[iv:k50:part:inverse-cylinder]{the inverse-cylinder
maps} of \cref{iv:correction:P3K.50}, whose endpoint here is \(L^{-2}\). Their coefficient
maps extend over \(D^3\times D^4\). Composing the ordinary
pair \((-2,0)\) with this actual product comparison gives
the native doubled pair \((0,0)\).

The maps in \cref{iv:k62:eq:SCN.5}, \cref{iv:k62:eq:SCN.22} and \cref{iv:k62:eq:SCN.23}
are the literal pullback of one native \(C_2\) product.
The doubled relative return is its actual square, so its
free pair is twice the single-return pair in \(\mathbb Z^2\).
The only integral pair with double \((0,0)\) is \((0,0)\).
The actual single-star conjugation in \cref{iv:k62:eq:SCN.29}
changes the central seven-sphere coordinate by its right
integer. That integer is zero here, proving equality of
the initial and reflected scalar return classes by the
displayed group map.

The same maps retain every integral scalar winding
\(J\). On the double pullback use
\begin{equation}
       t=J,\quad l=(2J,0,2J),\quad
       I=(-2J,2J,-2J),\quad W=(2J,0,0).
                                                        \label{iv:k62:eq:SCN.25}
\end{equation}
The integral trace uses the oriented relative class
\(\Delta x_2=-D_2^\vee\). Its chain \(\gamma_2=a_2-a_0\)
has trace \(I_2\mu_2-I_0\mu_0\), giving
\begin{equation}
 \operatorname{Var}(D_2^\vee)=2J\mu_2-2J\mu_0,
 \qquad V_{22}=2J,\quad V_{02}=-2J,\quad \delta_2=2J.
\label{iv:k62:eq:c2-signed-prisms}
\end{equation}
The derivative equality follows from
\(W_2-W_0=-2J\) on \(-D_2^\vee\), with the same oriented
period and collar conventions. The ordinary pair is
\((-2J,0)\). In \cref{iv:k62:eq:SCN.24} use
\(H_J(s,\theta)=H_1(s,J\theta)\), the pullback by the
signed circle cover; at \(J=0\) it is the identity.
The left degree is \(2J\) and the right degree remains zero.
The reciprocal quaternion factors give its inverse and the
same inverse-cylinder construction has endpoint \(L^{-2J}\).
Thus both the doubled and the single native pairs are
\((0,0)\), for every \(J\in\mathbb Z\), with the same
physical circle and the same square argument.

For the canonical cap families retain their actual ordinary
closing \(R_e(Z,V)=(Z,q^eV)\), with its given signed
integer \(e\) and inverse \(R_{-e}\). The primitive
closing in \cref{iv:k62:eq:SCN.1} has \(e=-1\).
The exact period reindexing gives
\begin{equation}
 B^{-e}R_e=E_e,\qquad
 E_e(Z,V)=(g^{-e}Z,\eta^{-e}V),\qquad E_e^{-1}=E_{-e}.
\label{iv:k62:eq:c2-signed-closing}
\end{equation}
Use the cut seam
\begin{equation}
       (Z,V)\mapsto
         \bigl(e^{e\chi\log g}Z,e^{e\chi\log\eta}V\bigr).
                                                        \label{iv:k62:eq:SCN.26}
\end{equation}
Call this map \(C_e\). Its inverse changes the signs of both
exponents, and \(C_{e,\mathrm{end}}E_e=C_{e,\mathrm{start}}=1\).
The cutoff is constant near both endpoints, so the identity
holds with every derivative there. On two such cut products
the explicit comparison is
\begin{equation}
 \begin{aligned}
 K_{ef}&=C_f^{-1}C_e
   =\operatorname{diag}\bigl(e^{(e-f)\chi\log g},
                            e^{(e-f)\chi\log\eta}\bigr),\\
 K_{ef}^{-1}&=K_{fe},\qquad C_fK_{ef}=C_e,\qquad
 K_{ef,\mathrm{end}}E_e=E_fK_{ef,\mathrm{start}}.
 \end{aligned}
\label{iv:k62:eq:c2-cut-comparison}
\end{equation}
The preserved \(q\) makes these maps commute with the full
periods \(h,B\). Consequently the period units retain their
matrix winding \((0,0;0,J)\), and \cref{iv:k62:eq:SCN.25} applies.
The double is the literal pullback in \cref{iv:k62:eq:SCN.5}.

For the source and cap maps use the
\hyperref[iv:proof:K26:part-1]{one-cap parameter square} of \cref{night:P3K.26},
\hyperref[iv:proof:K28:part-3]{two-cap parameter cochain} of \cref{night:P3K.28}, and
the source and parameter cochains of
\cref{night:P3K.32,iv:correction:P3K.32}.
Write \(\phi_j\) for their ordinary-to-cap map on endpoint
\(j=0,1\), and retain the forward arrows
\(R_e:\mathrm{ordinary}_0\to\mathrm{ordinary}_1\) and
\(R_{\mathrm{cap}}:\mathrm{cap}_0\to\mathrm{cap}_1\).
Their closing square reads \(\phi_1R_e=R_{\mathrm{cap}}\phi_0\).
The product coordinates have ordinary arrow
\(C_{e,1}B^{-e}R_e=1\). Their cap overlaps are exactly
\begin{equation}
 \widetilde\phi_0=\phi_0,\qquad
 \widetilde\phi_1=\phi_1B^eC_{e,1}^{-1},\qquad
 \widetilde\phi_1=R_{\mathrm{cap}}\widetilde\phi_0.
\label{iv:k62:eq:c2-cap-square}
\end{equation}
The inverse overlaps are \(\phi_0^{-1}\) and
\(C_{e,1}B^{-e}\phi_1^{-1}\); substituting
\(C_{e,1}^{-1}=B^{-e}R_e\) proves the displayed square.
All fixed source translations, root-sheet
characters and signed norms remain in \(\phi\) and
\(R_{\mathrm{cap}}\). The fixed bounded closing units use
their retained logarithms in both arrows. These maps give
the initial/reflected scalar equality used by
\cref{night:P3K.58,iv:correction:P3K.58}.

\paragraph{The second-star characteristic bordism}
\phantomsection\label{iv:k62:part:c2-bordism}

At the first fixed branch of the \(C_2\) native star,
the fixed base and normal pair are \(b\) and \((a,c)\).
At the second they are \(w\) and \((v,u)\). Relative to
the native \(C_0\) coordinates in \cref{iv:k62:eq:SCN.15},
the second arrow is
\begin{equation}
 \text{base factor }\kappa^{-1},\qquad
 \text{normal matrix }\operatorname{diag}
                           (\alpha^{-1},\kappa\alpha).
                                                        \label{iv:k62:eq:SCN.27}
\end{equation}
The complete map on the reordered triple and its inverse are
\begin{equation}
 \Gamma_{20}=\operatorname{diag}(\kappa^{-1},\alpha^{-1},\kappa\alpha),
 \qquad
 \Gamma_{20}^{-1}=\operatorname{diag}(\kappa,\alpha,(\kappa\alpha)^{-1}).
\label{iv:k62:eq:c2-outer-full}
\end{equation}
The products of the three multipliers are one. Thus the
full \(q\)-dependent maps preserve \(q\), and their
normal derivatives at the fixed branch are given in \cref{iv:k62:eq:SCN.27}
because \(dq=0\) there. They commute with the physical
weights \((0,-1,1)\). The first-branch map is the identity.
Both maps are independent of the scalar parameter.
For the first-star comparison \(\Gamma_{10}\) in
\cref{iv:k62:eq:outer-full-map}, their exact relation is
\begin{equation}
 \Gamma_{21}=\Gamma_{20}\Gamma_{10}^{-1}
       =\operatorname{diag}(g^{-1},\eta^{-1},g\eta),
 \qquad
 \Gamma_{21}^{-1}=\operatorname{diag}(g,\eta,(g\eta)^{-1}).
\label{iv:k62:eq:c2-to-c1-outer}
\end{equation}
On the positive-weight normal coordinates of
\cref{iv:k62:eq:outer-positive-involution}, its reference
ratio is \(e^{iJ\theta}I_2\). Composing with the ratio
\(e^{-iJ\theta}I_2\) of \(\Gamma_{10}\) gives the identity
ratio of \(\Gamma_{20}\), on these specified outer charts.

The exact dictionary from the
\hyperref[iv:k17:part:master]{real master-space maps} is
\begin{equation}
 (a_0,a_1,c_0,c_1)=(z_4,z_0,z_1,z_2),\qquad
 (z_0,z_4,z_1,z_2)=(a_1,a_0,c_0,c_1).
\label{iv:k62:eq:c2-master-dictionary}
\end{equation}
Put \(\nu=(a_0,a_1)\), \(\omega=(c_0,c_1)\). The dictionary
preserves the product \(q\), the auxiliary weights,
the moment function \(\|\nu\|^2-\|\omega\|^2\), and the real
orientation. It carries the physical weights to
\((0,-1,0,1)\). The marked local characters here are
\(Z=a_0c_0=z_4z_1\) and \(V=a_0c_1=z_4z_2\).
Thus the full master lift with multipliers
\(((AD)^{-1},1,A,D)\) in its original order becomes
exactly the map in \cref{iv:k62:eq:SCN.23}. On a positive moment face the map
is followed by the unique positive auxiliary rescaling
\((\nu,\omega)\mapsto(\rho\nu,\rho^{-1}\omega)\), where
\begin{equation}
 \rho^2=\frac{\tau+\sqrt{\tau^2+4\|\nu\|^2\|\omega\|^2}}{2\|\nu\|^2},
 \qquad \|\nu\|^2\rho^2-\|\omega\|^2\rho^{-2}=\tau>0.
\label{iv:k62:eq:c2-moment-map}
\end{equation}
Its derivative with respect to \(\log\rho\) is
\(2\|\nu\|^2\rho^2+2\|\omega\|^2\rho^{-2}>0\); it includes
\(\omega=0\).
The negative face interchanges the two coordinate pairs.
The inverse uses the inverse Cox map followed by the
unique rescaling to the same face. Commutation with the
auxiliary action proves that these composites are the
identity on the quotient. The inner and outer truncations
are transported by the full maps; their defining functions
are composed with the inverse maps. This retains the
entire original master, moment-face and cap domains.

Use the \hyperref[iv:k17:part:joint-cap]{charged joint-cap maps} of \cref{night:P3K.17}.
Use the inner homogeneous pairs
\(\xi=(z_0,\overline z_2)\), \(\upsilon=(z_4,\overline z_1)\),
denoted \(A,B\), respectively, in that supplying proof.
The inverse dictionary is \((A,B)=(\xi,\upsilon)\).
The positive physical-character line is
\(L=\mathcal O(1)_\xi\boxtimes\mathcal O(-1)_\upsilon\).
The two end maps are \((\xi,\upsilon)=(P,\iota Q)\) and
\((\xi,\upsilon)=(Q,\iota P)\), where \(\iota\ell=\ell^\perp\).
For an explicit line inverse put
\(S(v)=(-\overline v_2,\overline v_1)\) and
\(N=\|v\|^2\) for \(0\ne v\in\ell\). Then
\begin{equation}
 T_\ell:\ell^\perp\longrightarrow\ell^*,\quad
 T_\ell(w)(v)=\det(v,w),\qquad
 T_\ell^{-1}(\varphi)=\frac{\varphi(v)}N S(v).
\label{iv:k62:eq:c2-cap-line-inverse}
\end{equation}
The last expression is independent of the nonzero choice
of \(v\). At the first end tensor \(T_Q\) with the
identity on \(\ell_P^*\); at the second tensor \(T_P\)
with the identity on \(\ell_Q^*\) and interchange the
factors. Their inverses use \(T_Q^{-1}\), respectively
the inverse interchange and \(T_P^{-1}\). These are
the actual two isomorphisms with
\(\mathcal O(1)_P\boxtimes\mathcal O(1)_Q\), carrying
the physical character on both ends. They glue the line
over \(Q_{\rm corr}=T_g(S^2\times S^2)\), where
\(g(\xi,\upsilon)=(\iota\upsilon,\iota\xi)\). This involution
preserves the product orientation and \(h_\xi-h_\upsilon\).

At fixed parameter radius write
\(\eta/\eta_*=e^{iJ\theta}\). The actual bounded
closing \(E_e\) has parameter factor
\begin{equation}
 \sigma_e(\theta)=e^{-ieJ\theta},\qquad
 (a_0,a_1,c_0,c_1)\longmapsto
       (a_0,\sigma_e^{-1}a_1,c_0,\sigma_e c_1).
\label{iv:k62:eq:c2-common-gauge}
\end{equation}
This is one globally periodic physical circle action,
with inverse obtained from \(\sigma_e^{-1}\).
The cut maps are intertwined by
\(C_{e,\mathrm{end}}E_e=C_{e,\mathrm{start}}\).
On the associated physical line its lift is
\([p,z]\mapsto[\delta_{\sigma_e}p,z]=[p,\sigma_e z]\).
The two joint-cap transitions consequently have the same
factor \(\sigma_e\). Multiplication of the cap frame by
\(\sigma_e^{-1}\), with inverse \(\sigma_e\), removes
both factors. The outer maps in \cref{iv:k62:eq:SCN.27} are parameter
constant and commute with this scalar on both positive
normal coordinates. The same frame map therefore matches
the two outer attachments.

The remaining full units are independent of \(\theta\).
Their chosen logarithms give the equivariant maps
\(G_0^t\) of the
\hyperref[iv:k17:part:parameter-gauge]{master parameter gauge} of \cref{night:P3K.17},
with the transported faces just specified. With the
mapping-torus convention \((x,1)\sim(G_0x,0)\), the
trivialization and inverse are
\begin{equation}
 [x,t]\longmapsto(G_0^t x,e^{2\pi it}),\qquad
 (y,e^{2\pi it})\longmapsto[G_0^{-t}y,t].
\label{iv:k62:eq:c2-constant-clutch}
\end{equation}
They agree at \(t=0,1\) by the stated quotient relation.
The full \(q\)-dependent Cox maps form this one-parameter
group because they preserve \(q\); the moment projection
respects composition by uniqueness of the auxiliary
rescaling. The associated-line lift and the derivative
of this diffeomorphism give the line and tangent bundle
isomorphisms used below.

The closed correction over the parameter circle is therefore
identified with \(Q_{\rm corr}\times S^1_\theta\), with its
line and tangent characteristic classes pulled back from
the five-dimensional factor. Its degree-six classes
\(x^3\) and \(p_1x\) vanish.

Retain also the
\hyperref[iv:k17:part:fixed-boundary]{fixed-locus boundary maps} of \cref{night:P3K.17}.
Their fixed cobordism is
\((S^2\times I)\setminus(\mathring D^3\sqcup\mathring D^3)\).
The two original conifold caps and the specified joint cap
close it to the oriented \(S^2\) mapping torus \(Y\):
the two antipodal boundary changes compose to degree
\(+1\). The full outer maps in \cref{iv:k62:eq:SCN.27} and the common
gauge above identify the four-dimensional fixed base with
\(\bar X=Y\times S^1_\theta\). Its positive-weight
complex normal bundle \(E\), its physical line and its
tangent characteristic classes pull back from \(Y\).
Put \(b=c_1(E)\). Then \(b^2=c_2(E)=0\)
and \(p_1(T\bar X)=0\), by the dimension of \(Y\).

On the retained normal-sphere boundary, the quotient map
\(S(E)\to\mathbb P(E)\), \(p\mapsto\mathbb Cp\),
identifies its physical-character line with the tautological
line by \([p,z]\mapsto zp\). Its inverse sends
\(w\in\mathbb Cp\) to \([p,z]\), with \(w=zp\);
the scalar-positive circle relation makes it independent
of the unit vector \(p\). Write \(x\) for its Chern class.
The projective relation and vertical tangent class are
\begin{equation}
 x^2-bx+c_2(E)=0,\qquad
 c_1(T_{\mathbb P(E)/\bar X})=b-2x.
\label{iv:k62:eq:c2-sphere-relation}
\end{equation}
The orientation is fixed by the real map
\((\xi_-,\xi_+)\mapsto(\overline{\xi_-},\xi_+)\), whose
determinant is \(-1\). The original normal orientation is
therefore \(d\delta\wedge dr\wedge\Omega_{\mathbb {CP}^1}\).
Taking the circle quotient first and then the outward
normal \(-\partial_r\) of the retained complement gives
the negative complex orientation on its projective fibre.
The tautological degree is \(-1\) in the complex
orientation, hence \(\pi_*x=1\) on this boundary.
Its oriented vertical Euler class is
\(e_v=2x-\pi^*b\), which identifies \(b=c_1(E)\) with
the base class in the sphere-bundle formula.
Reducing by the displayed projective relation gives
\begin{equation}
 \pi_*x^3=b^2-c_2(E),\qquad
 \pi_*(p_1x)=p_1(T\bar X)+b^2-4c_2(E).
\label{iv:k62:eq:c2-sphere-pushforward}
\end{equation}
Here the total tangent class is
\(p_1=\pi^*p_1(T\bar X)+(2x-b)^2\).
Thus the sphere-bundle identity
\begin{equation}
       \frac{4\int x^3-\int p_1x}{24}
                 =\frac{3\int b^2-\int p_1(T\bar X)}{24}
\label{iv:k62:eq:c2-boundary-index}
\end{equation}
gives zero for this retained boundary. Together with the
closed orbit correction, it proves equality of the two
integer characteristic indices for this \(C_2\) comparison.
The comparison with the \(C_1\) outer attachment is the
full map in \cref{iv:k62:eq:c2-to-c1-outer}, retaining its
signed parameter factor on the specified vertex charts.

\phantomsection\label{iv:subunit:k62_flop_return}
\paragraph{The native flop and its central coordinate}\label{iv:k62:part:flop-return}

Use either full Cox map
\(\Psi\) in \cref{iv:k62:eq:SCN.9,iv:k62:eq:SCN.23},
with its already displayed inverse. The product of its
four multipliers is one, so \(q=a_0a_1c_0c_1\) is fixed
on the complete charts. The diagonal coefficients are functions
of this invariant \(q\), so the maps commute with both
the auxiliary and physical circle actions. Let \(\Psi_+,\Psi_-\) be its
maps on the two small resolutions. They descend from the
same auxiliary-equivariant Cox map and induce the same
map of the rank-one matrix \((a_i c_j)_{i,j=0,1}\).

Choose a common tubular radial function \(r_0\) and its
Hermitian normal metric. On the transported domains put
\begin{equation}
 r_\Psi=r_0\circ\Psi_\pm^{-1},\qquad
 g_\Psi=(\Psi_\pm^{-1})^*g_0.
\label{iv:k62:eq:flop-transported-domain}
\end{equation}
At the zero section the normal derivative is an isometry
for these metrics. Its unit normal sphere is carried by
that derivative and its inverse. For the full germs use
the \hyperref[iv:k48:part:gluing]{normal-rescaling and
cutoff-flow maps} of \cref{night:P3K.48}: \(R_\epsilon^{-1}\Psi_\pm R_\epsilon\),
\(R_\epsilon(z,n)=(z,\epsilon n)\), and the reciprocal
maps with \(\Psi_\pm^{-1}\). Their limit at zero is the
zero-section map and full normal derivative. The reverse
cutoff flow restores the inverse full germs. The level
\(r_\Psi=1\) is exactly \(\Psi_\pm(r_0=1)\), and the
same rule transports every boundary and parameter collar.
Thus the radial and full-unit coordinate maps have the
specified domains and literal inverses throughout.

Apply \cref{iv:lemma:cox-hopf-action} to the common Cox
link \((S^3\times S^3)/S^1\). Its coordinate dictionary is
\begin{equation}
 u=a_0+ja_1,\quad v=c_0+j\overline{c_1},\qquad
 h=uiu^{-1},\quad k=v^{-1}iv,\quad q_H=uv.
\label{iv:k62:eq:flop-link-products}
\end{equation}
For the real components of \(u,v\) in the oriented basis
\((1,i,j,ij)\), the inverse dictionary of that lemma is
\begin{equation}
 (a_0,a_1,c_0,c_1)
  =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\label{iv:k62:eq:flop-cox-quaternion-inverse}
\end{equation}
The auxiliary action is \((u,v)\mapsto(ue^{i\phi},e^{-i\phi}v)\).
The two maps are \(P_+[u,v]=(h,q_H)\) and
\(P_-[u,v]=(k,q_H)\). Their inverse Hopf charts are given in
\cref{iv:cox:eq:hopf-inverses}: use
\(u=u_h,\ v=u_h^{-1}q_H\) for the first, and
\(v=u_k^{-1},\ u=q_Hu_k\) for the second.
On the transported links use
\(P_\pm^\Psi=P_\pm\Psi_\pm^{-1}\), with inverse
\(\Psi_\pm P_\pm^{-1}\). The common boundary map and
its exterior extension in these product coordinates are
\begin{equation}
  \tau(h,q_H)=(q_H^{-1}h q_H,q_H),\qquad
  T(y,q_H)=(q_H^{-1}yq_H,q_H).                         \label{iv:k62:eq:SCN.28}
\end{equation}
Here \(h\in S^2\subset\operatorname{Im}\mathbb H\),
\(y\in D^3\subset\operatorname{Im}\mathbb H\) and
\(q_H\in S^3\). The inverses are
\begin{equation}
 \tau^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\label{iv:k62:eq:flop-link-inverses}
\end{equation}
Their smooth extension and product orientation are those of
\cref{iv:cox:eq:exterior-map}. The actual transported boundary
arrow is \((P_-^\Psi)^{-1}\tau P_+^\Psi\); its inverse
is \((P_+^\Psi)^{-1}\tau^{-1}P_-^\Psi\).
The Cox height is obtained from the inverse Cox coordinates,
and \(q_H\) from the displayed inverse Hopf representatives.
These maps respectively realize the retained full height
and the common quaternion coordinate in \cref{iv:k62:eq:SCN.28}.

For the four integer Cox weights \((A_0,A_1,C_0,C_1)\),
use the factor names
\begin{equation}
 \begin{aligned}
 p_\theta&=e^{i(A_0-A_1)\theta/2},&r_\theta&=e^{i(A_0+A_1)\theta/2},\\
 s_\theta&=e^{i(C_0+C_1)\theta/2},&t_\theta&=e^{i(C_0-C_1)\theta/2},
 \end{aligned}
\label{iv:k62:eq:flop-four-weights}
\end{equation}
with \(N=A_0+A_1+C_0+C_1\). The exact dictionary with
\cref{iv:k40:eq:SF.8} is
\((p_\theta,r_\theta,s_\theta,t_\theta,N)
 =(a_\theta,d_\theta,e_\theta,b_\theta,S)\);
the reverse dictionary uses these same equalities.
Thus \(u'=p_\theta u r_\theta\), \(v'=s_\theta v t_\theta\),
with reciprocal factors on the same respective sides for
their inverses. The complete boundary actions are
\begin{equation}
 q'_H=p_\theta e^{hN\theta/2}q_Ht_\theta
      =p_\theta q_He^{kN\theta/2}t_\theta,
 \quad h'=p_\theta hp_\theta^{-1},\quad
 k'=t_\theta^{-1}kt_\theta.
\label{iv:k62:eq:flop-four-weight-square}
\end{equation}
The first inverse recovers \(h=p_\theta^{-1}h'p_\theta\)
and then \(q_H=e^{-hN\theta/2}p_\theta^{-1}q'_Ht_\theta^{-1}\).
The second recovers \(k=t_\theta k't_\theta^{-1}\)
and then \(q_H=p_\theta^{-1}q'_Ht_\theta^{-1}e^{-kN\theta/2}\).
The equivariance square and complete parameter seam follow
from \cref{iv:lemma:cox-hopf-action} with this dictionary.
The full-unit maps above transport this square and its collars.

For a period translate \(\gamma\), the chart map is
\(\gamma\Psi_\pm\gamma^{-1}\), with inverse
\(\gamma\Psi_\pm^{-1}\gamma^{-1}\). The cell stabilizer
is trivial, so this defines the maps on every member of
the disjoint periodic curve orbit. Their common boundary
squares carry the original source, line and finite-cap
arrows by these same coordinate maps. Choose the native
product connection there and patch it to the exterior
connection with an invariant cutoff fixed on the common
collar. Reverse transport is its inverse. \Cref{iv:k62:eq:SCN.28} then conjugates the two actual exterior returns.

Use the relative generators in
\cref{iv:k23:eq:K23.5} on \(D^3_y\times S^3_{q_H}\),
with the same ordered product maps. Their central
generator has the physical orientation fixed by
\cref{iv:k23:eq:K23.11}. Write its relative coordinates
as \(\mu,\nu\in\mathbb Z\), \(s\in\mathbb Z/28\).
The exact conjugation in \cref{iv:k23:eq:K23.6} is
\begin{equation}
 T(L^\mu R^\nu\mathcal C^s)T^{-1}
          =L^{-\nu}R^{\mu+2\nu}\mathcal C^{s+\nu}.
                                                        \label{iv:k62:eq:SCN.29}
\end{equation}
In coordinates its inverse is
\begin{equation}
 (\mu',\nu',s')\longmapsto(\nu'+2\mu',-\mu',s'+\mu'),
 \qquad s'\in\mathbb Z/28.
\label{iv:k62:eq:flop-conjugation-inverse}
\end{equation}
For the subsequent first-resolution complex convention
use the \hyperref[iv:k31:part:complex-reset]{complete reset} of \cref{iv:correction:P3K.31}.
Write \(F(q)=k\overline qk^{-1}\) for its map denoted
\(J\) there. Thus
\begin{equation}
 F(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3,
 \qquad G(y,q_H)=(F(y),F(q_H)).
\label{iv:k62:eq:flop-complex-reset}
\end{equation}
Both are involutions, and \(F(ab)=F(b)F(a)\).
The base and normal determinants are each \(-1\), so
\(G\) preserves the exterior and filling orientations
and extends over \(D^3\times D^4\).
For the supplying radial coefficient \(\zeta\),
\(F\zeta(Fy)=\zeta(y)\); substitution gives
\(GLG^{-1}=R\) and \(GRG^{-1}=L\).
Its oriented disc extension fixes the central coordinate.
Consequently the composed flop and reset sends
\begin{equation}
 (\mu,\nu,s)\longmapsto(\mu+2\nu,-\nu,s+\nu).
\label{iv:k62:eq:flop-reset-coordinates}
\end{equation}
Applying this map twice is the identity. The parameter
actions are intertwined by the same anti-automorphism:
\(F(pq_Ht)=F(t)F(q_H)F(p)\), with every full factor
retained.

\paragraph{Every integral scalar winding}\label{iv:k62:part:all-windings}
For \(J\in\mathbb Z\), the trace data in
\cref{iv:k62:eq:SCN.25} give
\(V_{11}=2J\), \(\delta_1=-2J\) on the first-star
relative class \(D_1^\vee\). The frame equation
\eqref{iv:k31:eq:relative-pair} gives the ordinary pair
\((0,-2J)\). The boundary map in
\cref{iv:k62:eq:SCN.13}, pulled back by the signed
circle map \(\theta\mapsto J\theta\), has left
degree \(2J\) and right degree zero. Its exact
inverse-cylinder map therefore gives the native doubled
pair \((2J,-2J)\). Pulling back the same native
connection gives the actual relative square. The
inverse of integral doubling on its image gives the
single pair \((J,-J)\).

Substitution \((\mu,\nu)=(J,-J)\) in
\cref{iv:k62:eq:SCN.29} sends its central coordinate
from \(s\) to \(s-J\). The subsequent reset has
pair \((-J,J)\) and the same central coordinate.
For the second native star,
\hyperref[iv:k62:part:native-c2]{the complete product comparison}
gives single pair \((0,0)\); both the conjugation and
the reset retain it and its central coordinate.
These formulas include negative and zero \(J\) with
the original physical circle and all signed cap arrows.

\end{proof}

\begin{theorem}[Selected-cusp pairing and integer coordinates]\hypertarget{tag-02VA}{}\label{night:P3K.63}
\StatementRecord{night:P3K.63}{proved}{02VA}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.66}, \SeriesRef{night:P3K.68}}
\label{iv:subunit:k63_statement}
Use the selected-cusp source loop with its given scalar, finite caps
and physical circle. For each \(n\in\mathbb Z\), let
\(T_n=T(e_1+ne_2,e_2)\) be its physical vertical-edge fan.
Its Pontryagin pairing is zero for the physical circle line \(M\)
and the meridian-one dual \(U=M^*\).

Write \((m_0,n_0)\) for the native fixed-star integers and
\(V_{00},\delta_0\) for the ordinary plumbing entries.
With \(A_U=(4k_U-\ell_U)/24\), these satisfy
\[
(m_0,n_0)=(0,-6A_U),\qquad
V_{00}=6A_U-6,\qquad \delta_0=-6A_U-6.
\]
Their exact values in terms of the fan integer are
\[
(m_0,n_0)=(0,-6-18n(n-1)),\quad
V_{00}=18n(n-1),\quad \delta_0=-12-18n(n-1).
\]
\end{theorem}
\begin{proof}\leavevmode\par

\phantomsection\label{iv:subunit:k63_quotient}
\paragraph{The marked periods and quotient products}\label{iv:k63:part:quotient-products}

Write the full periods on the protected cusp disc as

\begin{equation}
 h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B:(Z,V)\mapsto(gZ,\eta qV),\qquad Q=\kappa q.
\label{iv:k63:eq:SQ.1}
\end{equation}

Use the complete source and line functions of \cref{night:P3F.54}
and \hyperref[iv:k55:part:periods]{the character and period construction} of \cref{night:P3K.55}.
On the positive \(\rho\) circle,
\(\operatorname{wind}(\kappa,\alpha,g,\eta)=(-6,0,0,0)\),
as in \cref{iv:k55:eq:GF.4,iv:k55:eq:GF.5}. The full units
\(g,\alpha,\eta\) therefore have periodic logarithms on the
protected \(q\)-disc times that circle. For every fixed
\(n\in\mathbb Z\), the fan \(T_n\) has character and period maps

\begin{equation}
 Z_n=Z,\quad V_n=Z^{-n}V,\qquad h_n=hB^n,\quad B_n=B.
\label{iv:k63:eq:quotient-character-period-map}
\end{equation}

The character map has inverse \((Z_n,V_n,q)\mapsto
(Z_n,Z_n^nV_n,q)\). The period basis has inverse
\(h=h_nB_n^{-n}\), \(B=B_n\). These are the mutually inverse
unimodular character and cone maps of
\cref{iv:k55:eq:GF.1,iv:k55:eq:GF.2}: the matched dual cone
coordinates are identical and their inverse recovers every source,
line and cap map on the fixed-exterior overlap. The complete multipliers are

\begin{equation}
 Q_n=Qg^n,\quad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},\quad
 g_n=g,\quad\eta_n=\eta g^{-n}.
\label{iv:k63:eq:SQ.2}
\end{equation}

Thus \(h_n(Z_n,V_n)=(Q_nZ_n,\alpha_nV_n)\) and
\(B_n(Z_n,V_n)=(g_nZ_n,q\eta_nV_n)\), at the same \(q\).
Their inverses have reciprocal multipliers on their respective
overlap domains. Write \(\kappa_n=Q_n/q\). The inverse unit dictionary is
\begin{equation}
 \kappa=\kappa_ng_n^{-n},\quad g=g_n,\quad
 \eta=\eta_ng_n^n,\quad
 \alpha=\alpha_n\eta_n^{-n}\kappa_n^n g_n^{-n^2}.
\label{iv:k63:eq:quotient-unit-inverse}
\end{equation}
Substitution gives the identity in both directions, with all
coefficient functions at the unchanged \(q\). In particular
\(\operatorname{wind}(Q_n/q,\alpha_n,g_n,\eta_n)=(-6,6n,0,0)\).
For this fixed \(n\), shrink the protected disc uniformly in the
compact \(\rho\) circle so that \(|Q_n|<1\) and
\(|qg\eta_n|<1\). The full units in both products are bounded
there, so these two strict inequalities hold on one common punctured disc.

The coordinate \(\gamma_n\) is the real coefficient of the contracting
period \(B\). The increasing moment direction of \cref{night:P3F.9}
is the direction of \(-\gamma_n\) on both compared pieces.
The physical Hopf normal orientation is the one in that theorem.

Apply the \hyperref[iv:f9:part:conifold-product]{conifold quotient}
to these vertical characters. Its small-resolution charts are
\((x,v,z)\), with \(u=xz\), \(y=vz\), and
\((u,y,w)\), with \(x=uw\), \(v=yw\), \(w=z^{-1}\).
The circle has weights \((+1,-1)\) on \((u,v)\) and fixes \((x,y)\).
The orbit maps have coordinates
\((x,y,b)\), \(b=(|z|^2-|v|^2)/2\), and
\((x,y,b')\), \(b'=(|u|^2-|w|^2)/2\).
With \(r=|z|^2>0\) on their overlap,

\begin{equation}
 2b=r-|y|^2/r,\quad 2b'=|x|^2r-r^{-1},\qquad
 \frac{db'}{db}=\frac{|x|^2+r^{-2}}{1+|y|^2r^{-2}}>0.
\label{iv:k63:eq:SQ.3}
\end{equation}

For the first orbit chart put \(R=(b^2+|y|^2)^{1/2}\).
On \(R+b>0\), its inverse orbit is represented by
\(z=\sqrt{R+b}\), \(v=y/\sqrt{R+b}\), \(u=xz\).
On \(R-b>0\), use \(v=\sqrt{R-b}\), \(z=y/\sqrt{R-b}\), \(u=xz\).
The representatives differ by the physical circle where both apply;
at \(R=0\) the unique orbit has \(z=v=0\). The second chart has the
same inverse rule for the pair \((u,w)\), product \(x\), and moment \(b'\).
These are inverse maps for the Hopf quotient smooth structure of
\cref{night:P3F.9}.

Use its free section and positive complete vertical field. Let
\(X\) denote that field and \(\sigma(x,y)\) the section. The fibre map is
\((x,y,t)\mapsto\operatorname{Fl}_X^t\sigma(x,y)\); its inverse
recovers \((x,y)\) and the unique flow time. The
\hyperref[iv:f9:part:relative-product]{relative coordinate construction} of \cref{night:P3F.9}
patches increasing proper fibre coordinates by a partition on the
source base and fixes the entire prescribed exterior collar.
Their inverse is the unique point of the oriented fibre with the
given coordinate; strict positive derivative makes it smooth.
In fibre-first order its derivative and inverse have the form
\begin{equation}
 \begin{pmatrix}a&\ell\\0&I\end{pmatrix},\qquad
 \begin{pmatrix}a^{-1}&-a^{-1}\ell\\0&I\end{pmatrix},\qquad a>0.
\label{iv:k63:eq:quotient-frame-inverse}
\end{equation}
Replacing \((a,\ell)\) by \(((1-s)a+s,(1-s)\ell)\),
\(0\le s\le1\), gives an invertible homotopy relative to that collar.
All positive unit norms have single-valued logarithms, so this
construction is periodic in \(\rho\) with the full norms of the
transformed multipliers. Multiplication of the line factor by
\(\alpha_n/|\alpha_n|\) is exactly a physical-circle action:
its orbit map is the identity, while its full character remains
in the principal-circle line.

The \hyperref[iv:f9:part:unit-suspension]{full-unit suspension} of \cref{night:P3F.9}
uses the periodic logarithm of \(g\). Its source isotopy is
\(S_t(Z,q)=(e^{t\log g}Z,q)\), with inverse \(S_{-t}\).
On a source node chart \(xy=Q_n\) it is
\((x,y)\mapsto(e^{t\log g}x,e^{-t\log g}y)\), so it
extends across the node and commutes with the source period.
In the lifted orbit coordinates the suspension relation is
\((p,t)\sim(S_1p,t+1)\). The product map and its inverse are
\begin{equation}
 [p,t]\longmapsto(S_{-t}p,e^{2\pi it}),\qquad
 (p_0,e^{2\pi it})\longmapsto[S_tp_0,t].
\label{iv:k63:eq:quotient-suspension-inverse}
\end{equation}
Changing the lift of \(t\) by an integer gives the same class in
the second map. Both composites are the identity. Thus the orbit
piece, with its prescribed outer boundary marking, is

\begin{equation}
                     W_n=E_n\times S^1_{\gamma_n},
\label{iv:k63:eq:SQ.4}
\end{equation}

where \(E_n\) is the compact nodal elliptic neighbourhood with
Tate parameter \(Q_n\). The same maps are periodic over the
\(\rho\) circle. The radial functions and Hermitian metrics are
carried by these invertible coordinate maps: for each such map \(F\),
the target radial function is \(r_0\circ F^{-1}\) and the target
metric is \((F^{-1})^*g_0\). Their inverse transport is by \(F\).
This carries the complete positive unit norms on their image
domains and keeps the physical phase character in its circle line.

\paragraph{The period coefficient and the fixed-sphere lift}\label{iv:k63:part:fixed-sphere-lift}

Put \(L_Q=\log|Q_n|\), \(L_a=\log|\alpha_n|\),
\(L_g=\log|g|\), \(L_S=\log|q\eta_n|\), and
\(\Delta=L_QL_S-L_aL_g\). On the regular annulus the map
from the two real period coefficients to the two real norm logarithms
and its inverse are
\begin{equation}
 M_n=\begin{pmatrix}L_Q&L_g\\L_a&L_S\end{pmatrix},\qquad
 M_n^{-1}=\frac1\Delta
       \begin{pmatrix}L_S&-L_g\\-L_a&L_Q\end{pmatrix}.
\label{iv:k63:eq:quotient-period-inverse}
\end{equation}
Thus \(M_n(v_n,\gamma_n)^T=(\log|Z_n|,\log|V_n|)^T\),
and its second inverse component is

\begin{equation}
 \gamma_n=
 \frac{L_Q\log|V_n|-L_a\log|Z_n|}{L_QL_S-L_aL_g}.
\label{iv:k63:eq:SQ.4a}
\end{equation}

Write \(t_q=\log|q|\). The complete character and period changes give
\begin{equation}
 M_n=\begin{pmatrix}1&0\\-n&1\end{pmatrix}
     \begin{pmatrix}t_q+\log|\kappa|&\log|g|\\
                     \log|\alpha|&t_q+\log|\eta|\end{pmatrix}
     \begin{pmatrix}1&0\\n&1\end{pmatrix}.
\label{iv:k63:eq:quotient-period-conjugation}
\end{equation}
In particular the determinant is independent of \(n\) and equals
\begin{equation}
 \Delta=t_q^2+\log|\kappa\eta|\,t_q
        +\log|\kappa|\log|\eta|-\log|\alpha|\log|g|.
\label{iv:k63:eq:quotient-determinant-bound}
\end{equation}
Choose \(C\ge1\) bounding the absolute value of each of
\(\log|\kappa|,\log|\eta|,\log|\alpha|,\log|g|\)
on the compact common unit domain. For \(0<|q|<e^{-4C}\),
\begin{equation}
 \Delta\ge t_q^2-2C|t_q|-2C^2>0.
\label{iv:k63:eq:quotient-positive-determinant}
\end{equation}
Intersect this punctured disc with the two contracting domains already
chosen for the fixed integer \(n\). All period inverses are defined there. The full inverse matrix gives both deck identities:
\begin{equation}
 M_n^{-1}\left(\binom{\log|Z_n|}{\log|V_n|}
                    +\binom{L_Q}{L_a}\right)
        =\binom{v_n+1}{\gamma_n},\qquad
 M_n^{-1}\left(\binom{\log|Z_n|}{\log|V_n|}
                    +\binom{L_g}{L_S}\right)
        =\binom{v_n}{\gamma_n+1}.
\label{iv:k63:eq:quotient-deck-indices}
\end{equation}
The lattice-coordinate map is \((j,k)\mapsto(j,k-nj)\),
with inverse \((j,k_n)\mapsto(j,k_n+nj)\), because
\(h^jB^k=h_n^jB^{k-nj}\). In particular \(h_n^{-1}\)
has old coordinates \((-1,-n)\) and new coordinates \((-1,0)\).
This fixes the source-normalization deck index in the full marked basis.

In the square model with period directions \(h_n,B\), cut the
second nodal orbit circle at a free point. The conifold quotient of
\cref{night:P3F.9} is the line piece between the adjacent free cut ends.
Over the source node its exceptional interval has representatives

\begin{equation}
 z=\sqrt r,\quad v=0,\quad u=0,\quad w=1/\sqrt r,
                         \qquad0<r<\infty .
\label{iv:k63:eq:SQ.4b}
\end{equation}

The inverse interval parameter is \(r=|z|^2=|w|^{-2}\).
Its fixed endpoints have \(r=0\), \(b=0\) in the first chart
and \(r=\infty\), \(b'=0\) in the second; the free section has \(r=1\).
On the line-factor nodal model \(u=Z_nV_n\), so \(B\) multiplies
\(u\) by \(qg\eta_n=q\eta g^{1-n}\), with reciprocal inverse.
Its norm is less than one on the chosen disc. Thus \(B\) goes
from the \(u\) branch toward the \(v\) branch, in the direction
of \(\gamma_n\), opposite to the increasing moment coordinate.
On the interval take

\begin{equation}
 \gamma_n=\tfrac12-\epsilon\frac{r-1}{r+1},
                       \qquad0<\epsilon<\tfrac14.
\label{iv:k63:eq:SQ.4c}
\end{equation}

Its inverse and derivative are
\begin{equation}
 r=\frac{\frac12+\epsilon-\gamma_n}
          {\gamma_n-\frac12+\epsilon},\qquad
 \frac{d\gamma_n}{dr}=-\frac{2\epsilon}{(1+r)^2},
 \qquad \tfrac12-\epsilon<\gamma_n<\tfrac12+\epsilon.
\label{iv:k63:eq:quotient-interval-inverse}
\end{equation}
The compact parameter \(r/(1+r)\) equals
\((\frac12+\epsilon-\gamma_n)/(2\epsilon)\), including its
two endpoints. Near the first endpoint \(b=r/2\), and near the
second \(b'=-1/(2r)\). Consequently the endpoint lifts are
\(\frac12+\epsilon\), \(\frac12-\epsilon\), and the respective
smooth derivatives \(d\gamma_n/db\), \(d\gamma_n/db'\) are
both \(-4\epsilon\). Their outward negatives have positive derivative.

The two conifold endpoint charts are \(T^+_0,T^-_0\).
The fixed \(C_0\) normalization uses
\(T^+_0,h_n^{-1}T^-_0=T^-_{-e_1}\). The full deck equations in
\cref{iv:k63:eq:quotient-deck-indices} assign zero \(\gamma_n\)
shift to this inverse source translate and unit shift to \(B\).
Thus these two endpoints belong to the same marked period cell.
The exceptional interval joins its two fixed branches inside that cell.
The adjacent half-lines continue to the free cuts in increasing
moment order. The invertible full-unit maps have positive radial
derivatives and the same integral deck indices, so they preserve this order.

A full proper extension can be given by positive derivatives.
On the first half-line \(b\le0\), choose \(w_-(b)>0\) equal to
\(4\epsilon/(1+2b)^2\) near zero and to \(4\epsilon\) for
\(b\le-1/4\), interpolating by a smooth nonnegative partition
inside \((-1/4,0)\). On the second half-line \(b'\ge0\), choose
\(w_+(b')>0\) equal to \(4\epsilon/(1-2b')^2\) near zero and
to \(4\epsilon\) for \(b'\ge1/4\), with its transition inside
\((0,1/4)\). Put
\begin{equation}
 \gamma_-(b)=\tfrac12+\epsilon-\int_0^b w_-(s)\,ds,
 \qquad
 \gamma_+(b')=\tfrac12-\epsilon-\int_0^{b'}w_+(s)\,ds.
\label{iv:k63:eq:quotient-halfline-extension}
\end{equation}
They match every endpoint derivative of the interval formula,
are strictly decreasing, and tend to the required opposite
infinities. Their inverses are the unique solutions of these strictly
monotone integral equations. Repeat the coordinate by
\(\gamma_n\mapsto\gamma_n+1\) on each \(B\) translate.
On overlaps its lift and the prescribed real-period lift differ
by a degree-one circle-coordinate map: their comparison is
\(f_1\circ f_0^{-1}\), with inverse \(f_0\circ f_1^{-1}\),
and both satisfy \(f(t+1)=f(t)+1\).

Patch the lifted decreasing coordinates by a partition depending
only on the source base, equal to one on the protected exterior
collar and on a smaller node neighbourhood respectively. A convex
combination has strictly negative fibre derivative, proper end
limits and the same unit deck translation; its inverse is again
the unique point of the fibre with the given value. Full unit
norms and the norm-period formula are periodic in \(\rho\),
so the entire construction is periodic. On the normalization
cylinder choose the graph height between the two endpoint values,
with the prescribed endpoint jets, using the same relative coordinate
maps. The normalization is one-to-one there, and its source-end
identification has the zero \(\gamma_n\) shift already computed.

The complete fixed-sphere graph therefore has a real height in
\([\frac12-\epsilon,\frac12+\epsilon]\), with the two displayed
endpoint values. After the
\hyperref[iv:k63:part:source-cap]{source comparison}, write its
common \hyperref[iv:f9:part:fixed-graph]{normalization map} of \cref{night:P3F.9}
as \(\nu:S^2\to E_0\) and the two
heights as \(f_0,f_n\). Their graph interpolation is
\begin{equation}
 p\longmapsto\bigl(\nu(p),[(1-s)f_0(p)+sf_n(p)]\bigr),
 \qquad 0\le s\le1.
\label{iv:k63:eq:quotient-graph-interpolation}
\end{equation}
Away from the node its inverse on the image is the inverse of
the normalization; over the node the two endpoint heights
distinguish its two preimages. Their difference is
\(-2\epsilon\in(-\frac12,0)\), constant throughout the interpolation.
Thus the graphs remain embedded with their full marked endpoints.

\phantomsection\label{iv:subunit:k63_source_cap}
\paragraph{The source isotopy and completed cap}\label{iv:k63:part:source-cap}

We fix the integer \(n\) and use the periodic branch
\(L_g=\log g\) from the marked quotient product. We interpolate the source by
\begin{equation}
                      Q_s=Q\exp(snL_g),\qquad0\le s\le1.
\label{iv:k63:eq:SQ.5}
\end{equation}
We shrink the protected \(q\) disc uniformly over \(s\in[0,1]\)
and the compact \(\rho\)-circle. Then all \(Q_s\) lie in the
same Tate annular range, and the selected node is the only critical
value in the disc. Since \(Q_s\) is \(q\) times a nonzero unit,
\(xy=Q_s\) is a smooth total source chart. The horizontal field
\begin{equation}
                 \partial_s+nL_g\,y\partial_y
\label{iv:k63:eq:SQ.6}
\end{equation}
is tangent to this chart and fixes \(q,\rho\). Its real field is
the underlying real derivative of the displayed complex formula.
For \(s_0,s_1\in[0,1]\), its node-chart map and inverse are
\[
 (x,y,q,\rho)\longmapsto
 (x,e^{(s_1-s_0)nL_g(q,\rho)}y,q,\rho),\qquad
 (x,y',q,\rho)\longmapsto
 (x,e^{(s_0-s_1)nL_g(q,\rho)}y',q,\rho).
\]
They preserve both branches and retain the full parameter dependence
of \(L_g\) in their derivatives.

On the outer regular source collar use \(u,v\in\mathbb R/\mathbb Z\)
and \(\tau_s=\log Q_s/(2\pi i)\). Prescribe the marked map
\begin{equation}
              u+\tau_s v\longmapsto u+\tau_0v.
\label{iv:k63:eq:SQ.7}
\end{equation}
Its inverse sends \(u+\tau_0v\) to \(u+\tau_sv\).
The associated horizontal field fixes \(u,v,q,\rho\).
It respects the \(q\)-monodromy \((u,v)\mapsto(u-v,v)\)
and the \(\rho\)-monodromy \((u,v)\mapsto(u+6v,v)\),
because \(L_g\) is periodic. Both source fields project to
\(\partial_s\), so their difference on their overlap is vertical.
A partition of unity, equal to one on the respective smaller node
and protected outer collars, patches them as horizontal fields.
The resulting field fixes \(q,\rho\), is tangent to the source
boundary, and is periodic in \(\rho\). Compactness of this source
neighbourhood over the interpolation interval gives its complete flow
\(\Phi_{s_0,s_1}\), with inverse \(\Phi_{s_1,s_0}\).
Thus the source comparison is
\(\Phi_{1,0}:E_n\to E_0\), and its inverse is
\(\Phi_{0,1}\). It is the displayed smooth node flow near the
node and agrees with \cref{iv:k63:eq:SQ.7} on the whole outer collar.

We use the quotient products of
\hyperref[iv:k63:part:quotient-products]{the preceding construction}
to carry this map with the marked height coordinate. The lift of
\(\Phi_{1,0}\) to the central normalization preserves its two
marked branch points; its inverse is the lifted reverse flow.
After this reparametrization the transported \(F_n\) and \(F_0\)
are graphs over the same normalization \(\nu:\mathbb P^1\to E_0\),
with real heights \(h_n,h_0\) in the specified short arc. Their
two branch values have the same strict order. The family
\[
 j_t(p)=\bigl(\nu(p),(1-t)h_n(p)+th_0(p)\bigr),
                         \qquad0\le t\le1,
\]
is therefore embedded. The normalization is immersive and is
injective except at its two node preimages; those two heights remain
distinct throughout the interpolation. Its velocity extends to a
tube of the compact graph and then by a cutoff, supported away from
the outer collar. The resulting ambient flow carries the graphs,
is periodic in \(\rho\), and has the backward flow as inverse.
The extension can be chosen in the height direction. In product
coordinates its differential and inverse have the form
\[
 \begin{pmatrix}I&0\\ \beta&a\end{pmatrix},\qquad
 \begin{pmatrix}I&0\\ -a^{-1}\beta&a^{-1}\end{pmatrix},
 \qquad a>0.
\]
Here \(a\) is positive because it is the derivative of the
one-dimensional height flow. The path replacing \(\beta\) by
\((1-t)\beta\) and \(a\) by \((1-t)a+t\) contracts this
normal comparison relative to the protected collar.

On the normalization we use \(\sigma\), with
\(x=\sigma-\rho\), \(y=\sigma+\rho\), \(Z=x/y\),
and \(D_+=(x=0)\), \(D_-=(y=0)\). The normal spinor
\(E=\mathcal O(D_+)\oplus\mathcal O(-D_-)\) and its
Cartier-to-Cox map are those of
\hyperref[iv:f56:part:normal-line]{the normalization normal line} of \cref{night:P3F.56}
and \hyperref[iv:k42:part:cartier-cox]{the fixed-star comparison} of \cref{night:P3K.42}.
On the native chart \((z,n_0,n_1)=(Z,q/(ZV),V)\),
the character arrow \(Z_n=Z,V_n=Z^{-n}V\) is
\[
 (z,n_0,n_1)\longmapsto(z,z^nn_0,z^{-n}n_1),\qquad
 (z,N_0,N_1)\longmapsto(z,z^{-n}N_0,z^nN_1)
\]
on \(z\ne0\); both directions preserve \(q=zn_0n_1\).
For the positive spinor coefficients
\((a,b)=(\overline{n_0},n_1)\), their matrices are
\[
 \operatorname{diag}(\overline Z^{\,n},Z^{-n})
       =Z^{-n}\operatorname{diag}(|Z|^{2n},1),\qquad
 \operatorname{diag}(\overline Z^{-n},Z^n)
       =\operatorname{diag}(|Z|^{-2n},1)Z^n.
\]
These inverse formulas retain both the common Cartier factor
and the positive Hermitian factors in the native coefficients.
The common factor gives the source twist and the return arrow
\begin{equation}
 E_n^{\rm spin}=E\otimes\mathcal O(n(D_+-D_-)),\qquad
       E_n^{\rm spin}\longrightarrow E,\quad v\longmapsto Z^n v.
\label{iv:k63:eq:SQ.8}
\end{equation}
Write this arrow as \(Y_n\). Its inverse is multiplication by
\(Z^{-n}\) between the stated Cartier modules. Indeed, \(Y_n\)
sends their frames
\((x^{-n-1}y^n,x^{-n}y^{n+1})\) to \((1/x,y)\), and
the inverse sends the latter frames back. These are nonvanishing
bundle frames on their charts, including the branch divisors, so
the two frame identities extend both maps there. The determinant
frames are \(Z^{-(2n+1)}\) and \(Z^{-1}\). Multiplication
by \(Z^{2n}\), followed by the reference trivialization \(Z\),
is precisely the source trivialization \(Z^{2n+1}\).

We transport the Hermitian metric by
\(\langle v,w\rangle_n=\langle Y_nv,Y_nw\rangle_0\).
On unit spinors \(Y_n\) and \(Y_n^{-1}\) are inverse
isometries and commute with the physical circle. On the traceless
Hermitian endomorphisms the normal map and inverse are
\[
 T\longmapsto Y_nTY_n^{-1},\qquad
 T'\longmapsto Y_n^{-1}T'Y_n.
\]
In the displayed Cartier frames these identify the common adjoint
factor. They also identify the Hom of the two summands with its
complete line transitions.

The physical fixed-star equations are
\[
 q=Zc_0c_1=Z^{-1}c'_0c'_1,\qquad c'_i=Zc_i.
\]
On the finite source chart with \(xy+u(\rho)\ne0\), their
full differentials are the two normal arrows in
\cref{iv:k42:eq:SP.11b}. Relative to the Cartier Hom frames,
their common unit is \(-1/(xy+u(\rho))\), with inverse
\(-(xy+u(\rho))\). The complementary regular and zero-section
charts use the determinant maps of
\hyperref[iv:f56:part:normal-line]{the normal-line construction} of \cref{night:P3F.56}:
in its regular \((X,q,\rho)\) chart the coefficient and inverse
are \(-1/(\sigma^2-\rho^2)\) and \(-(\sigma^2-\rho^2)\);
at the zero section they are \(-\omega_\infty z_\xi\) and
its reciprocal, where \(\xi=1/\sigma\) and the complete
residue unit \(\omega_\infty\) is defined there. These maps
agree on their overlaps by the residue-form identity, and retain
the full physical \(q\). The derivative of
\(\Phi_{1,0}\), the graph-normal map above and the metric
transport carry the normal tube through their stated isotopies.
The reciprocal normal gauge \((c_0,c_1)\mapsto
(\zeta c_0,\zeta^{-1}c_1)\) has inverse with \(\zeta^{-1}\).
Its positive modulus is carried by metric transport; its phase acts
by the physical right scalar on the Cox quaternion as in
\cref{iv:k42:eq:SP.11c}. Its adjoint normal coordinate is fixed.
For its parameter extension write \(\rho=\rho_*e^{2\pi i\theta}\)
and let \(d_\zeta\in\mathbb Z\) be the winding of this phase.
On \(S^2\times S^1\) it is
\(e^{2\pi i d_\zeta\theta+if}\) for a periodic real function
\(f\): after removing the displayed winding, its induced map
on \(\pi_1(S^2\times S^1)=\mathbb Z\) is zero, so its
circle lift is a real periodic function. Extend \(f\) to the
three-ball by a boundary collar cutoff. The full cap gauge is
\(e^{2\pi i d_\zeta\theta+i\widetilde f}\), with inverse
\(e^{-2\pi i d_\zeta\theta-i\widetilde f}\), as in
\hyperref[iv:k42:part:outer-cap]{the outer-cap construction} of \cref{night:P3K.42}.

We extend the base-sphere isotopy over its three-ball as follows. In a
boundary collar keep its time-dependent tangential velocity constant
in the radial variable, multiply by a cutoff equal to one at the
boundary and zero on the inner collar, and set it to zero farther
inside. This smooth ball field has a complete flow \(\mathcal B_n\)
and a backward inverse \(\mathcal B_n^{-1}\). In the common
adjoint normal coordinates, with \(\omega\in S^2\), the cap
map and inverse are
\[
 (P,\omega,\rho)\longmapsto(\mathcal B_n(P),\omega,\rho),\qquad
 (P',\omega',\rho)\longmapsto(\mathcal B_n^{-1}(P'),\omega',\rho).
\]
On the unit-spinor cover the second factor is carried by \(Y_n\)
and its inverse in the transported frames. Under the fixed
Cartier-to-Cox ball change \(\mathcal B_\rho\) of
\cref{iv:k42:eq:SP.12}, the base map becomes
\(\mathcal B_\rho\mathcal B_n\mathcal B_\rho^{-1}\),
with inverse
\(\mathcal B_\rho\mathcal B_n^{-1}\mathcal B_\rho^{-1}\).
The product map in \cref{iv:k42:eq:SP.13} keeps the Hopf normal
factor in this change of coordinates. These cap maps therefore
agree with the tube comparison on their full common collar.
The source, graph, normal and ball maps consequently glue to the
oriented diffeomorphism
\begin{equation}
 C_n=\bigl(W_n\setminus\operatorname{int}(F_n\times D^3)\bigr)
                      \cup(D^3\times S^2)
                 \longrightarrow C_0 .
\label{iv:k63:eq:SQ.9}
\end{equation}
Denote it by \(\Psi_n\). Its inverse composes the inverse cap
and tube comparisons with the backward graph and source flows in
reverse order, using \(Y_n^{-1}\) on the normal factor.
Each factor is periodic in \(\rho\), so these are maps of
families over the specified parameter circle. The subsequent Euler-line
comparison uses \((\Psi_n^{-1})^*U_n\) on \(C_0\), with
reverse pullback \(\Psi_n^*\); its tensor factor in
\cref{iv:k63:eq:SQ.8} remains explicit.

\paragraph{The boundary shear and integral Euler line}\label{iv:k63:part:boundary-shear}
\label{iv:subunit:k63_shear_euler}

On the boundary let \((u,v,d,\gamma)\) be the real coefficients of
the source vanishing period, the source period \(h\), the physical
period \(\delta\), and the suspension period \(B\), respectively.
Write the full logarithmic periods as
\[
 \tau=\frac{\log\kappa+\log q}{2\pi i},\qquad
 a=\frac{\log\alpha}{2\pi i},\qquad
 G=\frac{\log g}{2\pi i},\qquad
 \beta=\frac{\log\eta+\log q}{2\pi i}.
\]
Thus the two logarithmic coordinates are
\(z=u+\tau v+G\gamma\) and \(w=d+av+\beta\gamma\).
The character arrow \((Z,V)\mapsto(Z,Z^{-n}V)\), with inverse
\((Z_n,V_n)\mapsto(Z_n,Z_n^nV_n)\), sends
\((z,w)\) to \((z,w-nz)\). Its full new periods are
\[
 \tau_n=\tau+nG,\qquad
 a_n=a+n\beta-n\tau-n^2G,\qquad
 G_n=G,\qquad \beta_n=\beta-nG.
\]
In particular, the old source point is also
\[
 u+(\tau+nG)v+G(\gamma-nv).
\]
Substitution in the second logarithmic coordinate gives the boundary
map \(S_n\) and its inverse:
\begin{equation}
 u_n=u,\quad v_n=v,\quad
 \gamma_n=\gamma-nv,\quad d_n=d-nu.
 \label{iv:k63:eq:SQ.10}
\end{equation}
\[
 u=u_n,\qquad v=v_n,\qquad
 \gamma=\gamma_n+nv_n,\qquad d=d_n+nu_n.
\]
Both maps are integral and their composites are the identity for every
integer \(n\). The map \(S_n\) takes the exterior coefficients to
the new piece; its displayed inverse attaches the boundary of the
completed piece in \cref{iv:k63:eq:SQ.9} to the unchanged exterior.
On the outer collar, the interior comparison
\(\Psi_n:C_n\to C_0\) in that formula preserves the marked
product coefficients \((u,v,\gamma_n)\).
We use \((\Psi_n^{-1})^*U_n\) on \(C_0\) for the interior line
comparison; the reverse transport is \(\Psi_n^*\).
The boundary formula in \cref{iv:k63:eq:SQ.10} specifies how this
marked piece attaches to the exterior.

Let \(\alpha_q\) and \(\theta\) be the period-one arguments of
\(q\) and \(\rho\). The logarithm of \(\kappa\) has winding
\(-6\) on the parameter circle. Write
\(\kappa=e^{-2\pi i6\theta}\exp f_\kappa\), with periodic
\(f_\kappa\), and set
\begin{equation}
 \alpha_Q=\alpha_q-6\theta+\phi_\kappa,
 \qquad \phi_\kappa=(2\pi)^{-1}\operatorname{Im}f_\kappa.
 \label{iv:k63:eq:SQ.11}
\end{equation}
The form \(du+\alpha_Q\,dv\) descends under both deck changes:
\((u,\alpha_q)\mapsto(u-v,\alpha_q+1)\) and
\((u,\theta)\mapsto(u+6v,\theta+1)\).

First consider the integral parts of the physical circle connections:
\[
 A_0=dd+\alpha_q\,d\gamma.
\]
\begin{equation}
 A_n=dd_n+\alpha_q\,d\gamma_n+6n\theta\,dv_n.
 \label{iv:k63:eq:SQ.12}
\end{equation}
For a parameter turn the new coefficient changes by
\(d_n\mapsto d_n-6nv_n\); for a \(q\) turn it changes by
\(d_n\mapsto d_n-\gamma_n\). These changes make
\(A_n\) invariant. Pull back by \(S_n\), writing \(A_n\) for
the pulled-back form in the next display. Then
\begin{equation}
 A_n-A_0=-n\{du+(\alpha_q-6\theta)dv\}.
 \label{iv:k63:eq:SQ.13}
\end{equation}

After extracting their displayed integer windings, the four periodic
logarithmic parts are
\begin{equation}
 f_{11}=f_\kappa+nf_g,\quad
 f_{21}=f_\alpha+nf_\eta-nf_\kappa-n^2f_g,\quad
 f_{12}=f_g,\quad f_{22}=f_\eta-nf_g.
 \label{iv:k63:eq:SQ.14}
\end{equation}
Put \(\phi_j=(2\pi)^{-1}\operatorname{Im}f_j\), for each of
these logarithms. In the full real-period coordinates the Hermitian
circle connections may be chosen as
\[
 \widetilde A_0=A_0+\phi_\alpha\,dv+\phi_\eta\,d\gamma,
 \qquad
 \widetilde A_n=A_n+\phi_{21}\,dv_n+\phi_{22}\,d\gamma_n.
\]
The real parts of the same logarithms enter the norm coordinates and
the transported Hermitian metric in
\cref{iv:k63:eq:quotient-period-inverse,iv:k63:eq:SQ.8}.
The identities
\(\phi_{21}-\phi_\alpha-n\phi_{22}=-n\phi_\kappa\) and
\(\phi_{22}-\phi_\eta=-n\phi_g\) give the complete difference
and its curvature:
\begin{equation}
 \begin{aligned}
 S_n^*\widetilde A_n-\widetilde A_0
   &=-n\bigl(du+\alpha_Q\,dv+\phi_g\,d\gamma\bigr),\\
 d(S_n^*\widetilde A_n-\widetilde A_0)
   &=-n\bigl(d\alpha_Q\wedge dv+d\phi_g\wedge d\gamma\bigr).
 \end{aligned}
 \label{iv:k63:eq:shear-full-connection}
\end{equation}
Both terms in the one-form difference are global on the boundary.
Each separate curvature includes the derivatives of its full unit
phases; the displayed cancellation follows from
\cref{iv:k63:eq:SQ.14}.

The sign of the Euler class follows from the explicit dual arrow.
For a unit frame \(e\) of the physical line \(M\), the circle map
\(ze\mapsto z^{-1}e^*\) has inverse
\(\zeta e^*\mapsto\zeta^{-1}e\). Hence its angle changes from
\(d\) to \(-d\). For a physical period-one connection \(A\),
the local connection on \(U=M^*\) is
\(d-2\pi i(A-dd)\). Its curvature is \(-2\pi i\,dA\), so
\(c_1(U)=(i/2\pi)(-2\pi i\,dA)=dA\).
The typed Hopf map in \cref{iv:k63:eq:SQ.8} gives meridian value
\(+1\) for each transported \(U_n\).

The source \(E\) retracts onto its nodal fibre
\(S^2\vee S^1\). Choose the graph map
\(b:E\to\mathbb R/\mathbb Z\), representing its integral
\(H^1\) generator, with outer value \(v\).
The regular \(v\)-circle has degree one under this map; its
oriented class is the homology generator denoted by \(b\) below.
In the Lefschetz handle presentation, the attaching vanishing
\(a\)-circle has constant \(v\). A real lift on its attaching
collar extends over the two-handle, and a cutoff matches this extension
to \(v\) on that collar. The marked zero section has \(v=0\);
choose the extension to be zero there. The deck change
\((u,v)\mapsto(u+6v,v)\) preserves these data. Periodic tubular
collars and a partition of unity on their real lifts give a smooth
periodic extension, still zero on the marked zero section.

On the normalization cut, the physical line is glued by
\(\alpha_n\) between the two branches. The ratios of its full
factors to those for \(n=0\) are
\[
 \frac{\alpha_n}{\alpha}
 =e^{2\pi i6n\theta}
    \exp(nf_\eta-nf_\kappa-n^2f_g),
 \qquad
 \frac{\eta_n}{\eta}=\exp(-nf_g).
\]
Their inverses are the reciprocal full factors. Thus their parameter
windings are \(6n\) and zero, respectively, and the vanishing
circle has trivial factor. The corresponding difference class for
the dual lines is
\begin{equation}
                         6n\,[d\theta]\smile b.
 \label{iv:k63:eq:SQ.15}
\end{equation}
Here and below \(b\) also denotes the integral cohomology class of
the circle map. Its extension through the completed cap and the
integral determination of this class are as follows.

For the winding part, cut the parameter and graph circles.
The physical coefficient satisfies
\((\theta,b,d)\sim(\theta+1,b,d-6nb)\).
The coordinate change and inverse
\[
 d'=d+6n\theta b,\qquad d=d'-6n\theta b
\]
make \(d'\) periodic in \(\theta\); at the graph seam
\(b\mapsto b+1\) they give \(d'\mapsto d'+6n\theta\).
Thus the physical graph multiplier is \(e^{2\pi i6n\theta}\).
The dual coefficient \(\xi=e^{-2\pi id}\) has parameter
multiplier \(e^{2\pi i6nb}\) and, in the new frame, graph
multiplier \(e^{-2\pi i6n\theta}\). Its frame-coordinate change
is \(\xi'=e^{-2\pi i6n\theta b}\xi\), with the reciprocal
inverse. The connection \(dd+6n\theta\,db\) descends on the
physical circle bundle and its curvature is
\(6n\,d\theta\wedge db\). This proves the sign in
\cref{iv:k63:eq:SQ.15}. The periodic exponentials just displayed
remain in the line transitions and in the full connections of
\cref{iv:k63:eq:shear-full-connection}.

On the family of normalization spheres, the restriction of \(b\)
has zero parameter winding: its fundamental group is generated by
the marked-zero-section loop, on which \(b=0\).
It therefore has a periodic real lift. Extend that lift over a
periodic fixed-sphere tube \(U_3\), and choose a cutoff \(\chi\)
supported in \(U_3\) and equal to one on a smaller tube \(U_2\).
Put \(h=\chi\widetilde b\) and \(b'=b-h\pmod{\mathbb Z}\).
Then \(b'=0\) on \(U_2\), and the homotopy
\(b_t=b-th\) is fixed outside \(U_3\); reversing \(t\) gives
the reverse homotopy. The circle map \(b'\) extends as zero over
\(D^3\times S^2\). All parameter and \(\gamma\) dependence
of \(h\) is included in its differential.

The full winding-line map on the parameter cut is
\[
 d_h=d+6n\theta h,\qquad d=d_h-6n\theta h.
\]
Its endpoint relation is
\(d_h(\theta+1)=d_h(\theta)-6nb'\), exactly the clutch for
\(b'\). In these coordinates
\[
 dd_h+6n\theta\,db'
       =dd+6n\theta\,db+6nh\,d\theta.
\]
Its curvature changes by \(6n\,dh\wedge d\theta\).
The clutch is constant on the cap, so this map and its inverse
give the completed representative of \cref{iv:k63:eq:SQ.15}.
The source and cap arrows already transport the full metric and
the periodic unit factors. Thus this winding calculation retains
their exact curvature corrections and the prescribed outer form in
\cref{iv:k63:eq:shear-full-connection}.

For the integral groups, write \(W=E\times S^1_\gamma\),
\(A=W\setminus\operatorname{int}(F\times D^3)\) and
\(K=D^3\times S^2\). The source retraction gives
\(H_1(W)=\mathbb Z b\oplus\mathbb Z\gamma\) and
\(H_2(W)=\mathbb Z F\oplus\mathbb Z(b\times\gamma)\).
The generator of \(H_3(W)\) is represented by a regular source
fibre times \(S^1_\gamma\), disjoint from \(F\). Consequently
the Thom map \(H_3(W)\to H_0(F)\) is zero. The removal sequence
gives \(H_1(A)=H_1(W)\) and
\(H_2(A)=\mathbb Z\widetilde F\oplus\mathbb Z t
\oplus\mathbb Z\mu\), where \(t\) lifts the regular
\(b\times\gamma\) torus and \(\mu\) is the normal meridian.

Allow the boundary lift of the sphere to be
\(\widetilde F+c\mu\), for its full integral framing coefficient
\(c\). In coordinates \((a,t,m,j)\) for
\(H_2(A)\oplus H_2(K)\), the Mayer--Vietoris relations from
\(F\times S^2\) are \((1,0,c,0)\) and \((0,0,1,-1)\).
The quotient map and its inverse are
\begin{equation}
 [(a,t,m,j)]\longmapsto(t,m+j-ca),\qquad
 (t,M)\longmapsto[(0,t,M,0)].
 \label{iv:k63:eq:cap-integral-quotient}
\end{equation}
Indeed their difference on a general vector is
\[
 (a,t,m,j)-(0,t,m+j-ca,0)
     =a(1,0,c,0)-j(0,0,1,-1).
\]
This proves both inverse identities over \(\mathbb Z\).
The boundary \(F\times S^2\) and the cap have zero first
homology; their connected degree-zero terms give
\begin{equation}
 H_1(C)=\mathbb Z^2,\qquad
 H_2(C)=\mathbb Z\langle\text{meridian},b\times\gamma\rangle.
 \label{iv:k63:eq:SQ.16}
\end{equation}

The Euler line evaluates as zero on the regular
\(b\times\gamma\) torus. In the full integral period basis,
its physical circle bundle has the section
\((v,\gamma)\mapsto[u=0,v,d=0,\gamma]\); the associated
trivialization is obtained by varying \(d\), with inverse reading
\((v,\gamma,e^{2\pi id})\). The physical period \(\delta\)
is primitive, so these are integral bundle maps.
The meridian value is \(+1\) by \cref{iv:k63:eq:SQ.8}.
The periodic source product fixes \(b,\gamma\) and the oriented
meridian under parameter monodromy. The image of the regular torus
in \(H_2(W)\) is fixed, so its lift can change only by a multiple
of the meridian. Preservation of the two Euler evaluations forces
that multiple to be zero.

The Wang sequence for the completed parameter family \(\mathcal C\)
therefore has
\[
 0\longrightarrow
   \mathbb Z\langle[d\theta]\smile b,[d\theta]\smile\gamma\rangle
 \longrightarrow H^2(\mathcal C;\mathbb Z)
 \longrightarrow H^2(C;\mathbb Z)\cong\mathbb Z^2
 \longrightarrow0.
\]
All terms on the two sides are free, so this integral extension
splits and the middle group is torsion free. The dual-line
difference has zero meridian and regular-torus evaluations.
Its parameter-graph coefficient is \(6n\) by the explicit clutch
square, and its parameter-suspension coefficient is zero by the
periodic logarithm of \(\eta_n/\eta\). These four evaluations
determine its class as the class in \cref{iv:k63:eq:SQ.15}, with the absolute
graph class retaining its boundary value \(v\).

\paragraph{The boundary tangent connection}\label{iv:k63:part:tangent-transgression}
\label{iv:subunit:k63_tangent}

Use the boundary coframe
\begin{equation}
 du+\alpha_Qdv,\quad dv,\quad d\gamma,\quad
 d\alpha_q,\quad d\theta,
 \label{iv:k63:eq:SQ.17}
\end{equation}
together with the outward conormal \(dr\).
The two deck identities in \cref{iv:k63:eq:SQ.11} make the first
form global; the other four forms are the differentials of the
marked period-one circle coordinates. These forms and \(dr\)
are a coframe on the entire boundary collar. Declare its dual frame
parallel to define a flat linear connection on the tangent bundle.
Its Chern--Weil form represents the first Pontryagin class.

We prescribe the full real period coordinates on the outer collar
in the \hyperref[iv:f9:part:relative-product]{relative quotient
product}. Their norm coordinates and inverse are those of
\cref{iv:k63:eq:quotient-period-inverse}; in particular the height
is the coefficient \(\gamma_B\) of the contracting period,
with the full norms of \(\alpha\) and \(\eta\).
In the convex combination of the proper decreasing height
coordinates, take the outer weight to be one on this collar.
Their increasing coordinate is \(-\gamma_B\) on both sides.
The resulting product coordinate therefore equals the prescribed
marked coordinate throughout the collar.
The source flow of \cref{iv:k63:eq:SQ.7} fixes \(u,v,q,\rho\)
there, and the graph isotopy is supported in the interior.
The physical coordinate \(q\) also fixes the outward radial
coordinate \(r\). These are exact collar equalities for the
\hyperref[iv:k63:part:source-cap]{completed source and cap map}.

Order the stable coframes as
\((du+\alpha_Q\,dv,dv,d\gamma,d\alpha_q,d\theta,dr)\).
Set \(\phi_g=\operatorname{Im}(f_g)/(2\pi)\), for the chosen
periodic logarithm \(f_g=\log g\).
The exterior-to-piece map \(S_n\) of \cref{iv:k63:eq:SQ.10}
fixes \(u,v,q,\rho,r\) and sends
\(\gamma\) to \(\gamma-nv\). Since
\(\alpha_{Q_n}=\alpha_Q+n\phi_g\), the pullback of the
target coframe is
\begin{equation}
 \begin{pmatrix}
 1&n\phi_g&0&0&0&0\\
 0&1&0&0&0&0\\
 0&-n&1&0&0&0\\
 0&0&0&1&0&0\\
 0&0&0&0&1&0\\
 0&0&0&0&0&1
 \end{pmatrix}
 \begin{pmatrix}
 du+\alpha_Qdv\\dv\\d\gamma\\d\alpha_q\\d\theta\\dr
 \end{pmatrix}.
 \label{iv:k63:eq:SQ.18}
\end{equation}
Denote the matrix by \(J_n=I+N\), where
\(N=n\phi_gE_{12}-nE_{32}\). Both summands have only their
second column nonzero and their second row zero, so \(N^2=0\).
Consequently the complete inverse and dual-frame matrix are
\[
 J_n^{-1}=I-N,\qquad J_n^{-T}=I-N^T,
 \qquad J_nJ_n^{-1}=J_n^{-1}J_n=I,\qquad\det J_n=1.
\]
The inverse of the dual-frame matrix is \(J_n^T\).
The source comparison \(\Psi_n\) also has a precise coframe map
on this collar. Its pullback of the reference first form is
\(du_n+\alpha_Q\,dv_n\), whereas the native first form is
\(du_n+\alpha_{Q_n}\,dv_n\). Thus, from the native coframe
to the pulled-back reference coframe, the map and inverse are
\[
 P_n=I-n\phi_gE_{12},\qquad P_n^{-1}=I+n\phi_gE_{12}.
\]
The other five forms are unchanged by \(\Psi_n\).
The whole exterior-to-reference composite and its inverse are
\[
 P_nJ_n=I-nE_{32},\qquad
 (P_nJ_n)^{-1}=I+nE_{32}=J_n^{-1}P_n^{-1}.
\]
This square identifies the native boundary connection with the
reference connection transported by \(\Psi_n\).
The full norm functions have entered the prescribed height coordinate;
the unit-phase terms of \(\alpha\) and \(\eta\) enter the
circle connection in \cref{iv:k63:eq:shear-full-connection}.
The \(\kappa\) winding and its periodic phase remain in
\(\alpha_Q\).

For tangent components the coframe equality means
\(y_n=J_ny_0\), with inverse \(y_0=J_n^{-1}y_n\).
Thus the target flat connection, pulled to the exterior component
frame, is
\[
 J_n^{-1}d(J_ny_0)=dy_0+\omega y_0,
 \qquad \omega=J_n^{-1}dJ_n=n\,d\phi_g\,E_{12}.
\]
The constant \(\gamma\) shear has zero derivative and
\(NE_{12}=0\). The dual matrix has Maurer form
\[
 (J_n^{-T})^{-1}d(J_n^{-T})
       =-n\,d\phi_g\,E_{21}=-\omega^T.
\]
Their squares vanish because \(E_{12}^2=E_{21}^2=0\).
For the reference-connection transport,
\(P_n^{-1}dP_n=-\omega\) and
\((P_nJ_n)^{-1}d(P_nJ_n)=0\).
Thus the complete component change from the exterior connection
to the transported reference connection is constant, while its
two native-coordinate factors carry the opposite full phase forms.
These formulas retain the whole differential of the periodic
function, including its radial and both angular derivatives:
\[
 d\phi_g=(\partial_r\phi_g)\,dr
       +(\partial_{\alpha_q}\phi_g)\,d\alpha_q
       +(\partial_\theta\phi_g)\,d\theta.
\]

Choose a smooth collar cutoff \(\chi(r)\), zero near its
exterior end and one near its piece end. In the exterior component
frame use the connection \(d+\chi\omega\). At \(\chi=0\)
it is the exterior flat connection \(d\); at \(\chi=1\) it
is \(d+\omega\), the pullback through \(S_n\) of the native
flat connection on the piece.
The Maurer identity is \(d\omega+\omega^2=0\); here both
terms vanish separately. Its complete curvature is
\begin{equation}
 F=\chi' dr\wedge\omega+(\chi^2-\chi)\omega^2,
 \qquad\operatorname{tr}(F^2)=0.
 \label{iv:k63:eq:SQ.18a}
\end{equation}
Indeed \(F=n\chi'\,dr\wedge d\phi_g\,E_{12}\), whose
square is zero as a matrix-valued form. The radial part of
\(d\phi_g\) vanishes only after its displayed wedge with
\(dr\); its two angular parts remain in \(F\).
Moreover the transgression form in this global frame is zero:
\[
 \operatorname{tr}\left((\chi\omega)\wedge d(\chi\omega)
                  +\frac23(\chi\omega)^3\right)=0,
\]
since every matrix product contains \(E_{12}^2\).
The dual-frame calculation gives the same vanishing through
\(-\omega^T\); the reference adapter gives it through
\(-\omega\). For the assembly with the reference connection
transported by \(\Psi_n\), we select the constant composite
\(P_nJ_n\). In the common exterior component frame, the exterior
connection and the pulled-back transported reference connection
are both \(d\). We join them by \(d\) throughout the collar.
Its curvature is zero, and hence so is its Chern--Weil form
\(-\operatorname{tr}(F^2)/(8\pi^2)\) for \(p_1\), with
these assembly endpoint connections and the full tangent gluing map.

\paragraph{The relative Pontryagin pairing}\label{iv:k63:part:relative-pairing}
\label{iv:subunit:k63_relative_pairing}

Write \(\mathscr E\to S^1_\theta\) for the reference source
family, whose fibres \(E_\theta\) are four-dimensional, and
\(W=\mathscr E\times S^1_\gamma\) for its quotient product.
In this part \(C_0\to S^1_\theta\) denotes the six-dimensional
completed family. The boundary coframe in
\cref{iv:k63:eq:SQ.17}, with \(dr\), is its prescribed
tangent framing. Use \(p_1(TC_0)\) for the relative
Pontryagin class with this framing.

Choose periodic nested fixed-sphere tubes
\(U_0\Subset U_1\Subset U_2\Subset U_3\), disjoint from
the outer boundary, with the surgery inside \(U_0\).
On \(\mathscr E\), choose a tangent connection whose collar
value makes the five source forms
\((du+\alpha_Qdv,dv,d\alpha_q,d\theta,dr)\) parallel.
It extends over \(\mathscr E\): start with any smooth
connection and add the difference from this prescribed connection
multiplied by a collar cutoff. The difference is an
endomorphism-valued one-form, so the formula agrees on all overlaps.
Pull this connection to \(W\) and add the flat \(\gamma\)
line in the displayed position of \(d\gamma\) in the boundary
coframe. Write \(P_W\) for its Pontryagin four-form.
It is pulled from \(\mathscr E\), is closed, and is zero on
the outer collar.

On the retained complement of \(U_0\), the completed family
has the same source-product charts, with the identity map and
inverse on their image. Extend the product connection to a
connection \(\nabla\) on \(TC_0\) using the
\hyperref[iv:k63:part:source-cap]{normal and cap tangent maps}.
A cutoff interpolation between connections inside \(U_1\)
makes it equal to the product connection outside \(U_1\).
The same endomorphism-valued difference formula gives a smooth
periodic connection across the cap collar. Denote its Pontryagin
form by \(P_C\). Thus \(P_C=P_W\) on the common complement
of \(U_1\), and \(P_C=0\) on the whole outer collar.
It represents the real image of the stated integral relative class.

Let \(b_s:\mathscr E\to\mathbb R/\mathbb Z\) be the
source graph map with outer value \(v\). Use its pullback to
\(W\) and the periodic supported real function \(h\) from
\hyperref[iv:k63:part:boundary-shear]{the Euler-line construction}.
The map
\[
 b'=b_s-h\pmod{\mathbb Z}
\]
equals zero on \(U_2\) and equals \(b_s\) outside
\(U_3\). Its constant value extends it over the cap, with
the same formula on their common collar. Its integral class on
\(C_0\) is the graph class \(b\) in
\cref{iv:k63:eq:SQ.15}; on the outer boundary it is \(v\).
The function \(h\) includes its full \(\gamma\) and parameter
dependence.

Fix \(\theta_0\). On the unsurgered five-manifold
\(W_{\theta_0}=E_{\theta_0}\times S^1_\gamma\), use the
homotopy
\[
 H(x,t)=b_s(x)-t h(x)\pmod{\mathbb Z},
 \qquad 0\le t\le1.
\]
It is fixed near the outer boundary. Choose
\(z\in\mathbb R/\mathbb Z\), \(z\ne0\), that is a
regular value of both endpoint maps and of \(H\).
Such values exist by Sard's theorem applied to these three maps;
the outer-boundary restriction is the circle coordinate \(v\)
and is a submersion. Their levels are compact manifolds with the
induced boundary, and \(Z=H^{-1}(z)\) is a compact
five-dimensional cobordism, with corners on the outer boundary,
between
\[
 L_0=N^3\times S^1_\gamma,\qquad
 N=b_s^{-1}(z)\subset E_{\theta_0},
 \qquad L_1=(b'|_{W_{\theta_0}})^{-1}(z).
\]
Its outer side lies in \(\partial W_{\theta_0}\times[0,1]\).
The pulled-back form \(P_W\) vanishes there. On \(L_0\)
it factors through the three-manifold \(N\), so its restriction
is zero. Stokes' theorem on \(Z\), with its endpoint orientations,
therefore gives
\[
 \int_{L_1}P_W-\int_{L_0}P_W=0,\qquad
 \int_{L_1}P_W=0.
\]
Since \(b'=0\) on \(U_2\), the level \(L_1\) misses
\(U_2\) and the cap. The retained-chart identity and its inverse
identify it with the same level in \(C_0\). On this level
\(P_C=P_W\), and consequently \(\int_{L_1}P_C=0\).

The map \((\theta,b'):C_0\to S^1\times S^1\) has
\((\theta_0,z)\) as a regular value. Its two normal covectors
on \(L_1\) are \(\eta_1=d\theta\), \(\eta_2=db'\).
For a smooth metric let \(\mathcal G_{ij}=\langle\eta_i,\eta_j\rangle\)
and put \(V_j=\sum_k(\mathcal G^{-1})_{kj}\eta_k^\sharp\).
Their Gram matrix is positive definite, and
\(\eta_i(V_j)=\delta_{ij}\). The full tangent splitting
and its inverse are
\[
 \begin{aligned}
 (a_1,a_2,w)&\longmapsto a_1V_1+a_2V_2+w,\\
 X&\longmapsto\left(\eta_1(X),\eta_2(X),
             X-\eta_1(X)V_1-\eta_2(X)V_2\right).
 \end{aligned}
\]
between \(\mathbb R^2\oplus TL_1\) and \(TC_0|_{L_1}\).
Orient the normal plane by the ordered pair
\((d\theta,db')\). The level with this orientation is the
relative Poincar\'e dual of \([d\theta]\smile b\).
The evaluation uses \(P_C|_{L_1}\), the restriction of the
ambient relative representative. The coefficient map
\(\mathbb Z\to\mathbb R\), \(k\mapsto k\), carries the
integral characteristic and circle classes to these form classes.
It also carries their relative evaluation to the computed integral.
Its injectivity therefore gives the integral pairing
\begin{equation}
              \big\langle p_1(TC_0),[d\theta]\smile b
                         \big\rangle=0.
 \label{iv:k63:eq:SQ.19}
\end{equation}

This pairing uses the absolute graph class with boundary value
\(v\) and the tangent class relative to the stated boundary
framing. Its value also holds for every smooth tangent connection
with the same full outer-collar value. Indeed, for such a
connection \(\nabla'\), put \(a=\nabla'-\nabla\) and
\(\nabla_t=\nabla+ta\), with curvature \(F_t\).
Differentiating the trace-square formula and using the Bianchi
identity gives
\[
 p_1(\nabla')-p_1(\nabla)=d\operatorname{CS},\qquad
 \operatorname{CS}=-\frac1{4\pi^2}
                  \int_0^1\operatorname{tr}(a\wedge F_t)\,dt.
\]
Here \(a\) and \(\operatorname{CS}\) vanish on the whole
outer collar. Since \(d\theta\wedge db'\) is closed,
Stokes' theorem makes the change in the pairing zero.
The tangent maps across the cap collar identify the two
expressions of this global connection path. The
\hyperref[iv:k63:part:tangent-transgression]{boundary tangent
construction} supplies the same prescribed connection when this
piece is attached to the common exterior.

\paragraph{The glued characteristic pairing}\label{iv:k63:part:assembly}
\label{iv:subunit:k63_assembly}

Let \(\mathcal P_n\) be the closed six-dimensional physical
quotient family for \(T_n\). It consists of the completed piece
\(C_n\), the common exterior and their joining collar. Use the
oriented family map \(\Psi_n:C_n\to C_0\) of
\cref{iv:k63:eq:SQ.9}, with its stated inverse, to pull the reference
tangent connection back to \(C_n\). On the exterior choose the
same connection for every \(n\). The
\hyperref[iv:k63:part:tangent-transgression]{tangent construction}
selects the constant composite \(P_nJ_n\) on their common collar.
In its common exterior component frame both endpoint connections
are \(d\), and their joining connection is \(d\). Its Pontryagin
four-form is zero throughout that collar. On \(C_0\) the interior
form is \(P_C\) of
\hyperref[iv:k63:part:relative-pairing]{the relative pairing};
on the exterior it is the same form for every \(n\).

Carry the actual meridian-one line on the piece to
\[
 \widehat U_n=(\Psi_n^{-1})^*U_n\longrightarrow C_0,
\]
with reverse transport \(\Psi_n^*\). Its attachment to the exterior
uses \(S_n\) of \cref{iv:k63:eq:SQ.10} and its inverse.
The full physical character map is
\((Z,V)\mapsto(Z,Z^{-n}V)\), with inverse
\((Z_n,V_n)\mapsto(Z_n,Z_n^nV_n)\). On the dual line the
coefficient map is multiplication by \(Z^n\), with inverse
\(Z^{-n}\), and with the transported Hermitian metric of
\cref{iv:k63:eq:SQ.8}. These are the actual line identifications
on the joining collar.

Choose connections on these global lines that equal the same
connection on the common exterior. Prescribe the full piece
connections away from the joining collar and interpolate on that
collar through the actual line identifications. More explicitly,
after transporting the two local connections to the same line,
their difference is a global imaginary-valued one-form; adding
that difference times a collar cutoff gives the required connection.
All full unit coefficients remain in this formula and its curvature.
Because the Pontryagin form is zero on the entire interpolation
collar, this choice contributes zero there to the characteristic
integral.

Write \(F_n\) for the real curvature representative of
\(c_1(\widehat U_n)\) on \(C_0\), so its unitary curvature
is \(-2\pi iF_n\), and write \(F_0\) similarly. Let
\(\Xi=d\theta\wedge db'\), using the complete supported graph
map in the relative-pairing construction. The integral comparison in
\cref{iv:k63:eq:SQ.15} gives
\[
 c_1(\widehat U_n)-c_1(U_0)=6n[d\theta]\smile b.
\]
The coefficient map to real cohomology followed by the de Rham
identification sends this identity to
\([F_n-F_0]=6n[\Xi]\). In the de Rham quotient of closed
two-forms by exact two-forms, that equality means precisely that
there is a smooth global one-form \(\beta_n\) on \(C_0\) with
\[
 F_n-F_0=6n\Xi+d\beta_n.
\]
This identity concerns the interior pullback by \(\Psi_n^{-1}\).
For the boundary pullback by \(S_n\), the complete one-form
difference remains
\[
 S_n^*\widetilde A_n-\widetilde A_0
 =-n\bigl(du+\alpha_Q\,dv+\phi_g\,d\gamma\bigr),
\]
with the full differential in
\cref{iv:k63:eq:shear-full-connection}. Its exterior-to-piece
map and the interior map are the two displayed arrows, with their
respective inverses. The interior exact form above includes the
complete curvatures on its stated common base.

The equal exterior integrals cancel. The collar integral is zero,
and the orientation-preserving \(\Psi_n\) changes the remaining
integral to the one on \(C_0\). Since \(dP_C=0\), Stokes gives
\[
 \begin{aligned}
 \ell_U(\mathcal P_n)-\ell_U(\mathcal P_0)
 &=\int_{C_0}P_C\wedge(F_n-F_0)\\
 &=6n\int_{C_0}P_C\wedge\Xi
      +\int_{\partial C_0}P_C\wedge\beta_n=0.
 \end{aligned}
\]
The first term is zero by \cref{iv:k63:eq:SQ.19}; the second is
zero because \(P_C\) vanishes on the whole outer collar.
This uses the actual global line connections and every derivative
of their full unit factors.

To pass to the Jin orientation, let \(f_n\) denote the full
return on the completed fibre and \(\widetilde f_n\) its lift
on the meridian-one line. Use the mapping-torus convention
\((x,1)\sim(f_nx,0)\). The physical family is the torus for
\(f_n^{-1}\), as in
\hyperref[iv:k42:part:physical-return]{the source-return comparison} of \cref{night:P3K.42}.
The parameter-reversal map and its inverse are
\[
 \begin{aligned}
 R_n:[x,t]_{f_n^{-1}}&\longmapsto[x,1-t]_{f_n},\\
 R_n^{-1}:[x,s]_{f_n}&\longmapsto[x,1-s]_{f_n^{-1}}.
 \end{aligned}
\]
At the source seam, \((x,1)\sim(f_n^{-1}x,0)\) is sent to
\((x,0)\sim(f_n^{-1}x,1)\), so the formula descends.
The same formulas on vectors,
\([v,t]_{\widetilde f_n^{-1}}\mapsto[v,1-t]_{\widetilde f_n}\)
and the reverse map, give inverse line maps. They carry the full
return, including its cap and unit coefficients. In product charts
the tangent map is the identity on the fibre and multiplication by
\(-1\) on the parameter direction. Thus \(R_n\) has degree
\(-1\), preserves the indicated line, and changes the sign of
\(\ell_U\). The same sign applies for every \(n\), so the
equal physical pairings give equal Jin pairings.

For \(n=0\), the local and normal-cap values in
\cref{iv:k42:eq:SP.6,iv:k42:eq:SP.20} are \(\ell_U=-4\)
and \(\ell_U=4\). The oriented physical bordism gives
\(-(-4)-4=0\), and the just-displayed parameter reversal gives
the same zero in the Jin family, as in \cref{iv:k42:eq:SP.21}.
Finally, on a unit frame the Hermitian circle map
\(ze\mapsto z^{-1}e^*\), \(|z|=1\), with inverse
\(\zeta e^*\mapsto\zeta^{-1}e\), \(|\zeta|=1\), identifies
the two circle bundles with opposite characters. The dual connection
has real curvature representative \(-F_n\), hence
\(c_1(M)=-c_1(U)\) and
\(\ell_M=-\ell_U\), in agreement with
\cref{iv:k42:eq:SP.22}. For either specified line the result is
\begin{equation}
                              \ell(T_n)=0.
 \label{iv:k63:eq:SQ.20}
\end{equation}

\paragraph{The exact relative dictionary for both circle lines}\label{iv:k63:part:dictionary}
\label{iv:subunit:k63_dictionary}

The real curvature forms in
\crefrange{iv:k63:eq:SQ.12}{iv:k63:eq:SQ.15} represent the
meridian-one line \(U=M^*\), where \(M\) is the physical
nonzero-vector circle line. The full fibre map and inverse of
\cref{iv:k68:eq:dual-line}, in a nonzero vector frame \(e\), are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e,
 \qquad z,\zeta\in\mathbb C^*.
\]
Under \(e'=he\), the vector coefficient changes to \(z/h\)
and the dual frame to \(h^{-1}e^*\); hence the two formulas
agree on overlaps and invert every full scalar gauge.
For the actual Hermitian metrics they restrict to inverse maps
of the unit circles. The dual connection gives
\(c_1(U)=dA\) and \(c_1(M)=-dA\).

The cap line maps are the same ones. On the determinant-trivialized
spinor the map \(Q(a,b)=(\overline b,-\overline a)\) has
inverse \(-Q\) and commutes with each full \(SU(2)\) transition.
The determinant pairing \(\varepsilon\) identifies its associated
line by
\[
 \begin{aligned}
 \mathbb C Qv&\longrightarrow(\mathbb Cv)^*,
       &w&\longmapsto\varepsilon(w,\,\cdot\,),\\
 (\mathbb Cv)^*&\longrightarrow\mathbb C Qv,
       &\varphi&\longmapsto\frac{\varphi(v)}{\|v\|^2}Qv.
 \end{aligned}
\]
These are inverse for \(v\ne0\) and independent of its chosen
nonzero representative. They send \(Qv/\|v\|^2\) to
\(D_M(v)\). The real-linear \(Q\) and \(-Q\) extend over
both spinor discs; their normal projective map and inverse are
the antipodal map. These are the complete
\hyperref[iv:k68:part:spinor-map]{cap maps} used by the
\hyperref[iv:k68:part:physical-transfer]{physical transfer} of \cref{night:P3K.68}.
Thus, in the same oriented Jin family,
\[
 (k_M,\ell_M)=-(k_U,\ell_U),\qquad
 A_U=\frac{4k_U-\ell_U}{24},\qquad A_M=-A_U.
\]
Indeed the cubic and the Pontryagin-times-line expression each
contain an odd power of the Euler class. The zero pairing in
\cref{iv:k63:eq:SQ.20} therefore has the same value for both lines.

Write \((m_0,n_0)\) for the native fixed-star integers.
The relative generators in
\hyperref[iv:k23:part:generators]{the marked product} of \cref{iv:correction:P3K.23} are
\[
 L(y,q_H)=(y,\zeta(y)q_H),\qquad
 R(y,q_H)=(y,q_H\zeta(y)),
\]
where \(\zeta:(D^3,S^2)\to(S^3,1)\) is its fixed degree-one
map, constant near the boundary. Their inverses multiply by
\(\zeta(y)^{-1}\) on the same respective sides. The
\hyperref[iv:k23:part:marked-hopf-clutch]{marked Hopf calculation}
gives \(k_U=-(m_0+n_0)\), \(\ell_U=-4m_0\).

The full ordinary comparison in \cref{iv:k55:eq:GF.12} is carried
by \(N(\mathcal U\mathcal K_i\mathcal U^{-1})\), with inverse
\(N(\mathcal U\mathcal K_i^{-1}\mathcal U^{-1})\), where
\(\mathcal U(z)=(1+jz)/\sqrt{1+|z|^2}\) acts by left
quaternion multiplication and
\(N(B)(q_H)=Bq_H/\|Bq_H\|\). The full invertible real operator
\(\mathcal K_i\) contains the complete unit factors.
Positive homogeneity gives the stated inverse on the unit sphere.
The inverse-cylinder construction has relative endpoint \(L^6\),
with inverse \(L^{-6}\). Explicitly these multiply the left
quaternion by \(\zeta(y)^6\) and \(\zeta(y)^{-6}\).
Consequently the ordinary return is the native return composed
with \(L^6\), with reverse comparison by \(L^{-6}\); its
integers are \((m_0+6,n_0)\).
In these markings the characteristic and ordinary trace identities are
\[
 k_U=V_{00}+6=-(m_0+n_0),\qquad
 \ell_U=24+2V_{00}+2\delta_0=-4m_0.
\]
They give the exact affine change of recorded integer coordinates
and its inverse:
\[
 \begin{aligned}
 (m_0,n_0)&\longmapsto
       (V_{00},\delta_0)=(-m_0-n_0-6,-m_0+n_0-6),\\
 (V_{00},\delta_0)&\longmapsto
       \left(-\frac{V_{00}+\delta_0+12}{2},
                    \frac{\delta_0-V_{00}}{2}\right).
 \end{aligned}
\]
The image lattice is
\(\{(V,\delta)\in\mathbb Z^2:V\equiv\delta\pmod2\}\).
Both numerators in the inverse are even on that lattice, and
substitution in either order gives the identity. The characteristic
coordinate map has the inverse
\[
 (k_U,\ell_U)\longmapsto
       (m_0,n_0)=\left(-\frac{\ell_U}{4},
                            -k_U+\frac{\ell_U}{4}\right)
\]
on its image \(\mathbb Z\times4\mathbb Z\).

By \cref{iv:k63:eq:SQ.20}, \(m_0=0\) and \(k_U=6A_U\).
The displayed maps therefore give
\[
 m_0=0,\qquad n_0=-6A_U=6A_M,\qquad
 V_{00}=6A_U-6,\qquad \delta_0=-6A_U-6.
\]

The relative line and
\hyperref[iv:k66:part:collar]{oriented collar calculation} of
\cref{night:P3K.66} uses the positive physical parameter
\(\theta_+\), its orientation \(\Omega_+\), and the real
curvature of the meridian-one line \(U\). Its specified reference
connection is \(A_0=dd+\alpha_q\,d\gamma\) in the full real
period coordinate
\[
 d=\operatorname{Re}\ell-\operatorname{Re}\mu\,v
                       -\operatorname{Re}\beta\,\gamma,
 \qquad
 (\ell,\mu,\beta)=\frac1{2\pi i}
       (\log V,\log\alpha_L,\log(\eta q)).
\]
Differentiating this coordinate includes the values and derivatives
of the complete unit logarithms. The forms below use this specified
connection and its relative extensions. After transport to
the common piece \(C_0\), its full relative line isomorphism gives
\[
 F^+_{U,n}=F^+_{U,0}+6n\Xi_+,\qquad
 \Xi_+=d\theta_+\wedge db',\qquad \Xi_+^2=0.
\]
Write \(\mathcal F_n\) for the corresponding curvature of
\(U\) on the whole physical completion, with the displayed
interior value and the full exterior and collar connections.
The \hyperref[iv:k63:part:assembly]{parameter reversal} satisfies
\(R_n^*d\theta_{\rm Jin}=-d\theta_+\). Together with the
dual-line map it gives the exact sign dictionary
\[
 k_{U,n}=-\int_{\Omega_+}\mathcal F_n^3,\qquad
 k_{M,n}=+\int_{\Omega_+}\mathcal F_n^3=-k_{U,n}.
\]
Apply \eqref{iv:k66:eq:EC.32} to this same completed family.
Both constructions use \(\Psi_n\) in \eqref{iv:k63:eq:SQ.9}
and \(Y_n\) in \eqref{iv:k63:eq:SQ.8}, with their specified
inverses and transported metrics. In these full source, line
and cap frames the comparison is \((p,\xi)\mapsto(p,\xi)\),
with the same inverse. The full dual map \(D_M\) and
parameter reversal \(R_n\) carry the line and orientation
conventions of \eqref{iv:k66:eq:EC.32} to those used here.
Together with the preceding zero pairing and the exact dual map,
this yields
\[
 A_U=1+3n(n-1),\quad A_M=-1-3n(n-1),\quad
 (m_0,n_0)=(0,-6-18n(n-1)),
\]
and the affine coordinate map gives
\begin{equation}
 V_{00}=18n(n-1),\qquad \delta_0=-12-18n(n-1).
 \label{iv:k63:eq:SQ.21}
\end{equation}

\end{proof}

\begin{theorem}[Scalar returns on the vertical fans]\hypertarget{tag-02VB}{}\label{night:P3K.64}
\phantomsection\label{iv:subunit:k64_statement}
\StatementRecord{night:P3K.64}{proved}{02VB}{\SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.25}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.27}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.47}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}}
Use the fixed-source whole-zero \(I_1\) scalar families of
\cref{iv:correction:P3K.22,night:P3K.26,night:P3K.28,iv:correction:P3K.32},
with their source, Cartier line, finite-root cap characters
and complete annular maps. The forward parameter closing and
cap square are those of
\hyperref[iv:k62:part:scalar-seam]{the scalar-seam construction} of \cref{night:P3K.62}
and \cref{iv:k62:eq:c2-signed-closing,iv:k62:eq:c2-cap-square}.
On the protected cusp disc the full marked periods are
\[
 h:(Z,V,q)\mapsto(\kappa(q)qZ,\alpha(q)V,q),\qquad
 B:(Z,V,q)\mapsto(g(q)Z,q\lambda\beta(q)V,q),
\]
where \(\kappa,\alpha,g,\beta\) are nonvanishing functions
independent of the scalar parameter. On the ordinary torus
write the specified closing and its inverse as
\[
 R_e(Z,V,q)=(Z,q^e\upsilon(q,\lambda)V,q),\qquad
 R_e^{-1}(Z,V,q)=(Z,q^{-e}\upsilon(q,\lambda)^{-1}V,q).
\]
Here \(e\in\mathbb Z\), and \(\upsilon\) is the full
nonvanishing bounded unit in the given finite-root
presentation, independent of \(Z,V\), with the specified
cap arrow. Let \(J\in\mathbb Z\) be the scalar winding,
including integer powers and reverse traversals of these
constructed loops. For \(n\in\mathbb Z\), the periodic fan
\(T_n\) has directions
\[
 e_2,\qquad (1,n),\qquad(1,n-1).
\]
Let \(A_0\) be the independently constructed return on \(T_0\).
The physical oriented return on \(T_n\) is
\begin{equation}
 A_n=A_0-J\frac{n(n-1)}2
       \quad\text{in }\Theta_7\cong\mathbb Z/28.
\label{iv:k64:eq:vertical-class}
\end{equation}
Its native relative free pairs on the two nonfixed stars are
\[
 \begin{array}{c|cc}
       &m_{\rm rel}&n_{\rm rel}\\ \hline
 C_1&J(1-n)&J(n-1)\\
 C_2&nJ&-nJ.
 \end{array}
\]
The directed \(C_1\) flip carries \(T_n\) to \(T_{n-1}\),
and the directed \(C_2\) flip carries \(T_n\) to \(T_{n+1}\).
The full period, character, bounded-unit and cap identifications
are the maps and inverses in
\cref{iv:k64:eq:SV.1,iv:k64:eq:SV.2,iv:k64:eq:SV.4,iv:k64:eq:SV.5}
and the \hyperref[iv:k64:part:flop-recurrence]{Cox comparison}.
For the primitive source of \cref{iv:correction:P3K.10},
with its specified multiplicity-one ordinary cap and positive
scalar circle, the two values are \(A(T_0)=3\) and
\(A(T_2)=2\), as in \cref{iv:k64:eq:primitive-classes}.
\end{theorem}
\Needspace{8\baselineskip}
\begin{proof}\leavevmode\par
\phantomsection\label{iv:subunit:k64_period_closing}
\paragraph{The vertical shear and canonical closing}
\label{iv:k64:part:period-shear}

Retain the fixed-source scalar family and the forward
ordinary and cap arrows of
\hyperref[iv:k62:part:scalar-seam]{the scalar-seam construction} of \cref{night:P3K.62}
and \cref{iv:k62:eq:c2-signed-closing,iv:k62:eq:c2-cap-square}.
On the protected whole-zero cusp disc the full periods are
\[
 h:(Z,V,q)\mapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\mapsto(gZ,q\eta V,q),\qquad \eta=\lambda\beta.
\]
The nonzero units \(\kappa,\alpha,g,\beta\) depend on \(q\)
and are independent of the scalar parameter. Let \(J\in\mathbb Z\)
be its actual winding. On the ordinary torus write its specified
closing as
\[
 R_e(Z,V,q)=(Z,q^e \upsilon(q,\lambda)V,q),\qquad
 R_e^{-1}(Z,V,q)=(Z,q^{-e}\upsilon(q,\lambda)^{-1}V,q).
\]
Here \(\upsilon\) is the full retained bounded closing unit, independent
of \(Z,V\). It is a nonvanishing function on the protected
\(q\)-disc and parameter circle in the given finite-root
presentation. The source translations, root characters and cap
arrows remain those in the supplying construction.

Put \(u_n=(1,n)\), \(v=(0,1)\). The fan \(T_n\) has directions
\(v,u_n,u_n-v\). Its coordinate map and period basis are
\begin{equation}
\begin{aligned}
 I_n(Z,V,q)&=(Z_n,V_n,q)=(Z,Z^{-n}V,q),\\
 I_n^{-1}(Z_n,V_n,q)&=(Z_n,Z_n^nV_n,q),\\
 h_n&=I_n(hB^n)I_n^{-1},\qquad B_n=I_nBI_n^{-1}.
\end{aligned}
\label{iv:k64:eq:SV.1}
\end{equation}
These are inverse maps on \((\mathbb C^*)^2\times D_q^*\).
On the cocharacter lattice the matrices
\[
 C_n=\begin{pmatrix}1&0\\-n&1\end{pmatrix},\qquad
 C_n^{-1}=\begin{pmatrix}1&0\\n&1\end{pmatrix}
\]
send \((u_n,v,u_n-v)\) to \((e_1,e_2,e_1-e_2)\) and back.
On each corresponding cone, the map on its character algebra
sends \(\chi^m\) to \(\chi^{C_n^tm}\); its inverse uses
\((C_n^{-1})^t\). The cone inequalities are carried to one
another by these inverse matrices. Thus the monomial maps
extend on the corresponding complete toric charts.
For an ordinary overlap \(Z_j=s_{ij}Z_i\), \(V_j=t_{ij}V_i\),
the new line overlap is
\(V_{n,j}=t_{ij}s_{ij}^{-n}V_{n,i}\); multiplication by
\(s_{ij}^n\) recovers \(t_{ij}\). This carries the full
Cartier coefficients on the overlap. Since the physical circle
fixes \(Z\), it acts by \(V_n\mapsto e^{i\phi}V_n\),
with the same positive character, and \(q\) is fixed.

The explicit transformed periods are
\begin{equation}
\begin{aligned}
 h_n:(Z_n,V_n)&\mapsto(\kappa_nqZ_n,\alpha_nV_n),\\
 B_n:(Z_n,V_n)&\mapsto(g_nZ_n,q\eta_nV_n),\\
 \kappa_n&=\kappa g^n,\qquad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},\\
 g_n&=g,\qquad \eta_n=\eta g^{-n}.
\end{aligned}
\label{iv:k64:eq:SV.2}
\end{equation}
Indeed \(hB^n\) sends \((Z,V)\) to
\((\kappa qg^nZ,\alpha q^n\eta^nV)\); applying \(I_n\)
cancels the two powers \(q^n\) in its second coordinate.
The inverse period basis is
\(h=I_n^{-1}(h_nB_n^{-n})I_n\), \(B=I_n^{-1}B_nI_n\).
Equivalently, the inverse coefficient formulas are
\[
 g=g_n,\quad \eta=\eta_ng_n^n,\quad
 \kappa=\kappa_ng_n^{-n},\quad
 \alpha=\alpha_n\kappa_n^n\eta_n^{-n}g_n^{-n^2}.
\]
Every identity uses the complete unit functions at the preserved
\(q\). The period-label map is
\((r,s)\mapsto(r,nr+s)\), with inverse
\((r,t)\mapsto(r,t-nr)\). Hence the vertices still form one
period orbit. A translation stabilizing a finite labelled star
would keep all its integer iterates in that finite set; the
injective lattice map forces that translation to be zero.

The unit windings are
\begin{equation}
 \bigl(\operatorname{wind}\kappa_n,
       \operatorname{wind}\alpha_n,
       \operatorname{wind}g_n,
       \operatorname{wind}\eta_n\bigr)=(0,nJ,0,J).
\label{iv:k64:eq:SV.3}
\end{equation}
In particular the second multiplier of \(h_n\) has winding
\(nJ\). Its full value remains the one in
\cref{iv:k64:eq:SV.2} throughout the subsequent normal maps.

The ordinary closing in the new characters is
\(R_{n,e}=I_nR_eI_n^{-1}\), so it still multiplies \(V_n\)
by \(q^e\upsilon\) and fixes \(Z_n\). Reindexing its terminal chart
by \(B_n^{-e}\) gives the bounded map
\[
 E_n=B_n^{-e}R_{n,e},\qquad
 E_n(Z_n,V_n,q)=(g^{-e}Z_n,\upsilon\eta_n^{-e}V_n,q),
\]
with inverse
\(E_n^{-1}(Z_n,V_n,q)=(g^eZ_n,\upsilon^{-1}\eta_n^eV_n,q)\).
The full functions \(E_n(q,\lambda)\) are periodic in the
parameter. On the cut interval \(0\le\tau\le1\), choose
the actual logarithms of \(g,\eta_n,\upsilon\) on its product with
the \(q\)-disc. Take a smooth cutoff \(\chi\) equal to zero
on the initial collar and one on the terminal collar. Define
\begin{equation}
\begin{aligned}
 C_\tau(Z_n,V_n,q)&=(AZ_n,DV_n,q),\\
 A&=\exp(e\chi\log g),\qquad
 D=\exp\bigl(\chi(e\log\eta_n-\log\upsilon)\bigr),\\
 C_\tau^{-1}(Z_n,V_n,q)&=(A^{-1}Z_n,D^{-1}V_n,q).
\end{aligned}
\label{iv:k64:eq:SV.4}
\end{equation}
The nonzero coefficients give inverse smooth maps on the
ordinary torus over this interval. The identities
\(C_\tau=1\) on the initial collar and
\(C_\tau=E_n(q,\lambda(\tau))^{-1}\) on the terminal
collar hold as identities of full functions. In particular
\(C_\tau E_n=1\) there, including every derivative in
the spatial and parameter variables. All these maps commute
with \(h_n,B_n\) and the physical circle, since their
coefficients depend only on the preserved \(q\) and parameter.

On the two vertex charts, with \(q=abc=uvw\), they extend as
\begin{equation}
 T_+(a,b,c)=((AD)^{-1}a,Ab,Dc),\qquad
 T_-(u,v,w)=(ADu,D^{-1}v,A^{-1}w).
\label{iv:k64:eq:SV.5}
\end{equation}
The inverses are
\(T_+^{-1}(a,b,c)=(ADa,A^{-1}b,D^{-1}c)\) and
\(T_-^{-1}(u,v,w)=((AD)^{-1}u,Dv,Aw)\).
They preserve the chart domains \(abc\in D_q\) and
\(uvw\in D_q\), including the zero fibre. For every
chosen truncated domain \(U_\pm\), use its image
\(T_\pm(U_\pm)\); a defining function \(r\) becomes
\(r\circ T_\pm^{-1}\), with the displayed inverse carrying
the image back. Thus the full domains and collars are specified.

The complete transition rows are
\[
\begin{aligned}
 F_0(a,b,c)&=(\kappa_n\alpha_nbc,\alpha_n^{-1}ab,
                              \kappa_n^{-1}b^{-1}),\\
 F_1(a,b,c)&=(g_n\eta_nbc,\eta_n^{-1}c^{-1},g_n^{-1}ac),\\
 F_2(a,b,c)&=(a^{-1},ab,ac).
\end{aligned}
\]
They have domains \(b\ne0,c\ne0,a\ne0\), respectively,
and their inverses on \(w\ne0,v\ne0,u\ne0\) are
\[
\begin{aligned}
 F_0^{-1}(u,v,w)&=(\kappa_n\alpha_nvw,(\kappa_nw)^{-1},
                                      \alpha_n^{-1}uw),\\
 F_1^{-1}(u,v,w)&=(g_n\eta_nvw,g_n^{-1}uv,(\eta_nv)^{-1}),\\
 F_2^{-1}(u,v,w)&=(u^{-1},uv,uw).
\end{aligned}
\]
Their products equal \(q\), so every unit has the same
argument in each composite. Substitution gives
\(F_iT_+=T_-F_i\), and applying the inverse maps gives the
inverse squares. These are the full chart maps of
\cref{iv:k61:eq:full-transitions,iv:k61:eq:transition-inverses}
with precisely the transformed units in \cref{iv:k64:eq:SV.2}.

For the cap square use a local parameter \(s\) at the cut,
with \(\lambda(1+s)=\lambda(s)\), and extend the cutoff
constantly across each endpoint. The symbols in the following
squares denote full endpoint-collar germs:
\[
 C_0(q,s)=C_s(q)=1,\qquad
 C_1(q,s)=C_{1+s}(q)=E_n(q,\lambda(s))^{-1}.
\]
Write \(\phi_j(s)\) for the retained ordinary-to-cap germ
on the collar at \(j+s\). The map \(R_e(s)\) is the full
forward ordinary germ from collar \(s\) to collar \(1+s\),
with coefficient \(q^e\upsilon(q,\lambda(s))\), and
\(R_{\rm cap}(s)\) is its given cap germ. Suppressing \((q,s)\)
in the compositions, their original square is
\(\phi_1R_e=R_{\rm cap}\phi_0\).
After the character change put
\(\phi_{n,j}=\phi_jI_n^{-1}\), with inverse
\(I_n\phi_j^{-1}\). Then
\(\phi_{n,1}R_{n,e}=R_{\rm cap}\phi_{n,0}\).
In the period-reindexed closed charts the overlap maps are
\[
 \widetilde\phi_0=\phi_{n,0},\qquad
 \widetilde\phi_1=\phi_{n,1}B_n^e C_1^{-1},
\]
with inverses \(\phi_{n,0}^{-1}\) and
\(C_1B_n^{-e}\phi_{n,1}^{-1}\). Since
\(C_1^{-1}=B_n^{-e}R_{n,e}\) on the full terminal collar,
\[
 \widetilde\phi_1=R_{\rm cap}\widetilde\phi_0,
 \qquad C_1B_n^{-e}R_{n,e}=C_0=1.
\]
These are identities on the original ordinary-cap overlap
domains, with each domain transported by the written inverse.
They retain every coefficient of the original cap, source and
finite-root maps and every collar derivative.

On the degree-two parameter cover use the same cut charts:
\begin{equation}
 C^{(2)}_{j+\tau}=C_\tau E_n(q,\lambda(\tau))^{-j},
 \qquad j=0,1,
 \qquad (C^{(2)}_{j+\tau})^{-1}=E_n^jC_\tau^{-1}.
\label{iv:k64:eq:SV.6}
\end{equation}
At the middle seam the first-sheet terminal function is
\(E_n^{-1}\), and the second-sheet initial function is
the same periodic germ \(E_n^{-1}\). All derivatives agree.
The terminal function on the second sheet is \(E_n^{-2}\);
it cancels \(B_n^{-2e}R_{n,e}^2=E_n^2\) on the full
collar. Pulling back the two cap squares just displayed gives
their compositions, with the original cap arrow twice and
its reciprocal inverse. Thus this smooth doubled family is
the pullback of the single family, with its actual source,
line, cap and marked seam maps.

\phantomsection\label{iv:subunit:k64_ordinary_trace}
\paragraph{The doubled ordinary product and its traces}
\label{iv:k64:part:ordinary-trace}

Use the full units in \cref{iv:k64:eq:SV.2} and the literal
double parameter cover in \cref{iv:k64:eq:SV.6}. Parametrize its
canonical scalar loop by
\(\lambda=\lambda_*e^{2iJ\theta}\), \(0\le\theta\le2\pi\).
The physical circle angle will be \(\phi\). The second-vertex
map is
\[
 \mathcal V_\theta(u,v,w)=(u,\eta_n(q,\theta)v,\kappa_n(q)w),
 \qquad q=uvw.
\]
Its product coordinate is
\(\varphi_\theta(q)=q\eta_n(q,\theta)\kappa_n(q)\).
The derivative at zero is nonzero. On one common small
disc, its inverse germs give the full inverse
\[
 q=\varphi_\theta^{-1}(uv'w'),\qquad
 (u,v',w')\mapsto
 (u,v'/\eta_n(q,\theta),w'/\kappa_n(q)).
\]
The based vertex comparison is
\(\mathcal V_*^{-1}\mathcal V_\theta\), with inverse
\(\mathcal V_\theta^{-1}\mathcal V_*\).
The ordered curve and normal coordinates are
\[
\begin{array}{c|c|c|c}
 &z&(n_0,n_1)&(n'_0,n'_1)\\\hline
 C_0&b&(a,c)&(\eta_n v,u)\\
 C_1&c&(a,b)&(\kappa_n w,u)\\
 C_2&a&(b,c)&(\eta_n v,\kappa_n w).
\end{array}
\]
The second base coordinates are \(\kappa_nw,\eta_nv,u\),
respectively. Substitution in the full transition rows gives
\(z'=z^{-1}\), \(n'=zD_i(q)n\).
The inverse first recovers
\(q=\varphi_\theta^{-1}(z'n'_0n'_1)\), then uses
\(z=(z')^{-1}\), \(n=z'D_i(q)^{-1}n'\).
The three full coefficient matrices of the ordered normal
transitions are
\[
 D_0=\operatorname{diag}(\eta_n/\alpha_n,\kappa_n\alpha_n),
 \quad D_1=\operatorname{diag}(\kappa_n/g_n,g_n\eta_n),
 \quad D_2=\operatorname{diag}(\eta_n,\kappa_n).
\]
Their restrictions at \(q=0\) are the normal derivatives
along the curves; the full germs are carried below. At the
same \(q\), put \(K_i=D_{i,*}^{-1}D_i\), with inverse
\(D_i^{-1}D_{i,*}\). Since
\(\alpha_n/\alpha_{n,*}=(\lambda/\lambda_*)^n\) and
\(\eta_n/\eta_{n,*}=\lambda/\lambda_*\), these ratios are
\begin{equation}
\begin{aligned}
 K_0&=\operatorname{diag}(e^{2iJ(1-n)\theta},e^{2inJ\theta}),\\
 K_1&=\operatorname{diag}(1,e^{2iJ\theta}),\\
 K_2&=\operatorname{diag}(e^{2iJ\theta},1),
 \qquad \det K_i=e^{2iJ\theta}.
\end{aligned}
\label{iv:k64:eq:SV.7}
\end{equation}
Thus every full coefficient has been included before the
reference ratio is taken.

Use the smooth radial function \(\vartheta\) in
\cref{iv:k48:eq:radial-function}. For an integer \(d\), put
\[
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
 (\sin\vartheta(s)+j\cos\vartheta(s))^{-1}.
\]
Each factor is a unit quaternion. Hence \(H_d^{-1}=\overline{H_d}\);
its radial endpoints are \(1,e^{id\theta}\), and it is one
at \(\theta=0,2\pi\). Write
\(Q=n_0+j\overline{n_1}\); for
\(Q=x_0+ix_1+jx_2+kx_3\), its inverse coordinate map is
\((n_0,n_1)=(x_0+ix_1,x_2+ix_3)\).
The based normal products are
\begin{equation}
\begin{aligned}
 t&=J,\qquad l=(2J(1-n),0,2J),\qquad r_i=l_i-t,\\
 T_i(Q)&=H_tQH_{r_i},\qquad
 T_i^{-1}(Q)=H_t^{-1}QH_{r_i}^{-1}.
\end{aligned}
\label{iv:k64:eq:SV.8}
\end{equation}
At the second radial endpoint the complex multipliers are
\((e^{il_i\theta},e^{i(2t-l_i)\theta})\), exactly the multipliers in
\cref{iv:k64:eq:SV.7}. At the first endpoint they are the
identity. On each curve tube use
\(s(|z|)=2\vartheta(|z|^2/(1+|z|^2))/\pi\).
The maps \((z,Q)\mapsto(z,T_i(s(|z|),\theta)Q)\) and
their displayed inverses agree on the linearized collars
with the normal derivatives of the two actual vertex maps.
The transition matrices there are \(zD_{i,*}(0)\) and
\(zD_i(0,\theta)\), and the precise comparison is
\(D_{i,*}(0)K_i(0,\theta)=D_i(0,\theta)\).
This is the derivative comparison at \(q=0\).
The full based vertex map has height arrow
\(q\mapsto\varphi_*^{-1}(\varphi_\theta(q))\);
its complete germ is restored by the following flow and
\(\Lambda\) composite.

To carry the full transition germs, use
\hyperref[iv:k48:part:gluing]{the normal-rescaling construction} of \cref{night:P3K.48}.
For an actual germ \(F\), put \(R_\epsilon(z,Q)=(z,\epsilon Q)\).
For \(\epsilon>0\), the maps
\(F_\epsilon=R_\epsilon^{-1}FR_\epsilon\) and
\(R_\epsilon^{-1}F^{-1}R_\epsilon\) are inverse.
At zero they are
\((z,Q)\mapsto(f(z),N(z)Q)\) and
\((z',Q')\mapsto(f^{-1}(z'),N(f^{-1}(z'))^{-1}Q')\),
where \(f\) and \(N\) are the actual zero-section map and
full normal derivative. A common small tube makes this
a smooth family of invertible germs. Integrating the velocity
\((\partial_\epsilon F_\epsilon)F_\epsilon^{-1}\) with the
collar cutoff gives the full comparison; reverse flow is its
inverse. The original unit functions and their derivatives
remain in these germs. The cutoff and rescaling intertwine
the original physical circle and retain the vertex and sheet
collars. With the resulting maps denoted by \(\Lambda_\theta\),
the complete product to the reference plumbing and its inverse are
\[
 \mathcal P_\theta=\Lambda_*^{-1}\mathcal T_\theta\Lambda_\theta,
 \qquad
 \mathcal P_\theta^{-1}=\Lambda_\theta^{-1}\mathcal T_\theta^{-1}\Lambda_*.
\]
Here \(\mathcal T_\theta\) is the glued normal product just
constructed. It is based and periodic. Domains, metrics and
rounded boundaries are transported by these full maps and
their inverses. In the product coordinates the physical height
is the function \(q_\theta\circ\mathcal P_\theta^{-1}\).

The tangent weights and normal weight differences are
\(w=(0,1,-1)\), \(d=(-2,-1,-1)\). The original normal action is
\[
 R_i(\phi)Q=e^{-iw_i\phi/2}Qe^{id_i\phi/2},\qquad
 R_i(-\phi)=R_i(\phi)^{-1},
\]
over \(z_i(\phi)=e^{iw_i\phi}z\). Put
\(U(z)=(1+jz)/\sqrt{1+|z|^2}\), with inverse
\((1-jz)/\sqrt{1+|z|^2}\), and \(q_H=U(z)Q\).
In the fixed linearized reference chart the transported operator
and its inverse are
\[
\begin{aligned}
 \mathcal A_i(\phi)
 &=U(z_i(\phi))T_iR_i(\phi)T_i^{-1}U(z)^{-1},\\
 \mathcal A_i(\phi)^{-1}
 &=U(z)T_iR_i(-\phi)T_i^{-1}U(z_i(\phi))^{-1}.
\end{aligned}
\]
The second map is over the inverse base rotation. Conjugating
by the retained full germ maps gives the full physical action.
On a carried normal sphere, an invertible real operator \(A\)
acts by \(q_H\mapsto Aq_H/\|Aq_H\|\); its inverse is
\(q'_H\mapsto A^{-1}q'_H/\|A^{-1}q'_H\|\).
Positive homogeneity verifies both compositions.

Apply the full axis calculation of \cref{iv:k55:eq:quaternion-expansion,iv:k55:eq:axis-derivatives}.
On the positive real curve path \(z=\tan\chi\),
\(0\le\chi\le\pi/2\), use the orientation
path--parameter--physical circle. The axis maps
\(H_t iH_t^{-1}\) and \(H_{r_i}^{-1}iH_{r_i}\) have
degrees \(-t\) and \(r_i\). Indeed at the regular inverse
images of \(-i\), their derivative columns in the positive
target basis \((k,j)\) are
\((4\vartheta'k,-t j)\) and \((-4\vartheta'k,-r_i j)\);
the signed number of preimages gives these degrees for every
integer, and the zero-index maps are constant. Conjugation
by \(U\) preserves that degree through
\(U_a=\cos(a\chi)+j\sin(a\chi)\), with the radial ends
independent of the parameter throughout.

For an axis of degree \(b\), the quaternion volume integral
of \(\exp(c\phi\,\mathrm{axis}/2)\) is \(cb\), for every
integer \(c\): it is
\(4\pi b(c/2)\int_0^{2\pi}\sin^2(c\phi/2)\,d\phi/(2\pi^2)\),
with value zero at \(c=0\). The exact Hopf identity
\(U(e^{iw\phi}z)=e^{-iw\phi/2}U(z)e^{iw\phi/2}\)
factors the orbit of \(q_H=1\) into axes of degrees
\(0,0,-t,r_i\), with angle coefficients \(-w_i,w_i,-w_i,d_i\).
The Maurer product boundary forms vanish at the radial ends
and constant central-sign angle faces; the periodic parameter
faces cancel, as in \cref{iv:k48:eq:OP.21}.
The orbit degree is consequently \(t w_i+d_i r_i\).

For the stable derivative use the full covering-group chain
rule in \hyperref[iv:k52:part:derivative-prism]{the retained
derivative-prism proof}, as retained by
\cref{iv:correction:P3K.52}. Extend the inverse boundary product
by the given exterior connection with a collar cutoff, retaining
the original finite-cap arrows; reverse transport is its inverse.
Write \(P_a:E\to E_a\), \(F=P_1\), and
\(a_a=P_a^{-1}\delta_aP_a\), for \(\theta=2\pi a\).
The periodic boundary product makes \(F\) the identity on the
common collar. In the ambient stable frame the lifted matrices
satisfy the full identity and inverse rearrangement
\[
\begin{aligned}
 d_1(\phi,p)&=c_F(a_1(\phi)p)^{-1}d_0(\phi,Fp)c_F(p),\\
 d_0(\phi,Fp)&=c_F(a_1(\phi)p)d_1(\phi,p)c_F(p)^{-1}.
\end{aligned}
\]
This identity is used in the covering group of \(GL^+\),
with lifts starting at one. In its integral third-class
normalization the left
quaternion factor contributes its degree and the right factor
its negative. The source rotation has zero third form; at
\(\phi=2\pi\) its Spin endpoint cancels the normal half-angle
endpoint on both nonfixed curves. Thus the full tangent lift
closes. The full-unit and higher-normal-term homotopies above
retain these endpoint conditions. This gives
\begin{equation}
\begin{aligned}
 I_i&=t w_i+d_i(l_i-t),&
 I&=(-2J+4nJ,\,2J,\,-2J),\\
 W_i&=t w_i-d_i(l_i-t),&
 W&=(2J-4nJ,\,0,\,0).
\end{aligned}
\label{iv:k64:eq:SV.9}
\end{equation}

Close the traces using the full generic normal sections and
\hyperref[iv:k51:part:relative-chains]{vertex-link construction} of \cref{night:P3K.51}.
Choose a generic \(q_*\ne-1\). The path
\(((1-a)+a q_*)/\|(1-a)+a q_*\|\) joins \(1\) to \(q_*\)
through nonzero denominators and retains parameter-independent
radial ends. The vertex connectors are exactly those in
\cref{iv:k51:eq:vertex-path}, with reversed paths obtained by
exchanging their endpoints. The full vertex maps in
\cref{iv:k64:eq:SV.5} and \(\mathcal V_\theta\) commute with
the physical action, so all vertex traces are independent of
the parameter. Their endpoint caps are constant on
\(D^2_\theta\times S^1_\phi\) in the first factor and have
zero third class. The coordinate-to-ambient frame extends
over the full annulus times its normal four-disc. Its third
pairing with these closed traces is zero, since that domain
has zero third cohomology. These are the actual frame and cap
comparisons used to compute \(W_i\).

Let \(\mu_i\) denote the positive normal meridians and
\(D_i^\vee\) their integral relative duals. For the graph loops
\(\gamma_j=a_j-a_0\), the exact action and derivative prisms in
\cref{iv:k51:eq:CT.8,iv:k51:eq:CT.9,iv:k52:eq:ST.5} give
\[
 \Delta x_1=D_1^\vee,\qquad \Delta x_2=-D_2^\vee,
 \qquad [K\gamma_j]=I_j\mu_j-I_0\mu_0,
 \qquad \delta(\Delta x_j)=W_j-W_0.
\]
The first sign gives \(V_{11}=2J\) and
\(\delta_1=-2J+4nJ\). The second gives \(V_{22}=2J\)
and \(\delta_2=2J-4nJ\).
Finally the full ambient-to-first-product frame comparison in
\cref{iv:k31:eq:relative-pair} has third class one on the
chosen positive meridian, with its source-to-normal shear
carried by the invertible triangular homotopy
\[
 G_a(q_H)=\begin{pmatrix}B_2&0\\aA(q_H)&L_{q_H}R_4\end{pmatrix},
 \quad
 G_a^{-1}=\begin{pmatrix}
 B_2^{-1}&0\\
 -aR_4^{-1}L_{q_H}^{-1}A(q_H)B_2^{-1}&R_4^{-1}L_{q_H}^{-1}
 \end{pmatrix}.
\]
Here \(q_H\in S^3\), \(0\le a\le1\), \(\det B_2=-1\),
\(R_4=\operatorname{diag}(-1,1,1,1)\), and \(A(q_H)\)
is the normal component of \(-u^{-1}(du)u^{-1}q_H\)
in that supplying product map. The two fixed negative
determinants give positive total determinant throughout.
The resulting ambient-to-product frame map changes the
derivative pairing by \(-V_{ii}\).
The exact integer coordinate map and its inverse are
\[
 (m_i^{\rm ord},n_i^{\rm ord})
 =\left(-\frac{V_{ii}+\delta_i}{2},\frac{\delta_i-V_{ii}}2\right),
 \qquad
 (V_{ii},\delta_i)=(-m_i^{\rm ord}-n_i^{\rm ord},-m_i^{\rm ord}+n_i^{\rm ord}).
\]
The image lattice has \(V_{ii}\equiv\delta_i\pmod2\);
the computed entries lie in it. Substitution yields
\begin{equation}
\begin{array}{c|cc|cc}
 &V_{ii}&\delta_i&m_i^{\rm ord}&n_i^{\rm ord}\\\hline
 C_1&2J&-2J+4nJ&-2nJ&2J(n-1)\\
 C_2&2J&2J-4nJ&2J(n-1)&-2nJ.
\end{array}
\label{iv:k64:eq:SV.10}
\end{equation}

\phantomsection\label{iv:subunit:k64_native_pairs}
\paragraph{The native products and single-return pairs}
\label{iv:k64:part:vertical-recurrence}
\label{iv:k64:part:native-pairs}

The full first-star coordinates and their inverses are
\[
\begin{aligned}
 (z,n_0,n_1)&=(c,a,b),& (a,b,c)&=(n_0,n_1,z),\\
 (z',n'_0,n'_1)&=(\eta_nv,g_nw,(g_n\eta_n)^{-1}u),&
 (u,v,w)&=(g_n\eta_n n'_1,\eta_n^{-1}z',g_n^{-1}n'_0).
\end{aligned}
\]
The second-star charts are
\((z,n_0,n_1)=(a,b,c)\) and
\((z',n'_0,n'_1)=(u,v,w)\), with those same permutations
as their inverse coordinate maps. Both triple products equal
the original height \(q\). Thus every unit in the first-star
inverse has the same argument as in the forward map.
The complete transitions on either star are
\[
 z'=z^{-1},\qquad n'_i=zn_i,
 \qquad z=(z')^{-1},\qquad n_i=z'n'_i.
\]
They hold on \(z\ne0\), equivalently \(z'\ne0\), including
the full normal coordinates. These are the exact two charts
of \(\mathcal O(-1)\oplus\mathcal O(-1)\).
Their parameter, finite-cap and cut arrows are the ones
already carried by \cref{iv:k64:eq:SV.4,iv:k64:eq:SV.6}.

Here is the marked normal-sphere coordinate with its metric
inverse. Let \(H_z\) be the positive Hermitian matrix of the
retained normal metric in the first chart. For a vector on its
unit sphere put
\[
 Q=\frac{n_0+j\overline{n_1}}{\sqrt{|n_0|^2+|n_1|^2}},
 \qquad U(z)=\frac{1+jz}{\sqrt{1+|z|^2}},
 \qquad h=UiU^{-1},\quad q_H=UQ.
\]
Given \((h,q_H)\), recover
\(z=(-h_k-ih_j)/(1+h_i)\) in this source chart and
\(Q=U^{-1}q_H\). For \(Q=x_0+ix_1+jx_2+kx_3\), set
\(v=(x_0+ix_1,x_2+ix_3)^t\). The inverse normal vector is
\[
                    n=\frac{v}{\sqrt{v^*H_zv}}.
\]
Both composites are the identity, since \(v^*v=1\) and
\(n^*H_zn=1\). In the other chart use
\(U'(z')=(z'+j)/\sqrt{1+|z'|^2}\).
On the overlap write \(z=|z|e^{i\psi}\). Then
\(U'=Ue^{-i\psi}\), \(Q'=e^{i\psi}Q\), so
\(U'Q'=UQ\). The metric relation
\(H_{z'}'=|z|^{-2}H_z\) gives the same inverse vector
\(n'=zn\). Thus these are full inverse maps on the marked
normal sphere with its original metric, including the second
source chart. They preserve the positive complex normal
meridian. The source map to \(h\) has derivatives
\((-2k,-2j)\) at \(z=0\), so its orientation is the
opposite of the complex curve orientation.

Write \(b^N_{i,\theta}\) and \(b^O_{i,\theta}\) for the
actual-to-reference native and ordinary boundary products.
Their complete comparison is
\(\Gamma_i=b^O_i(b^N_i)^{-1}\), with inverse
\(b^N_i(b^O_i)^{-1}\). On the linearized normal sphere the
ordinary product in \cref{iv:k64:eq:SV.8} gives
\begin{equation}
\begin{aligned}
 \Gamma_i(h,q_H)&=(h,Lq_HR_i),
 &L&=UH_JU^{-1},&R_i&=H_{l_i-J},\\
 \Gamma_i^{-1}(h,q_H)&=(h,L^{-1}q_HR_i^{-1}).
\end{aligned}
\label{iv:k64:eq:SV.11}
\end{equation}
The full comparison is carried to this representative by
the normal-rescaling and cutoff-flow maps of
\hyperref[iv:k64:part:ordinary-trace]{the ordinary product}.
For each full germ the homotopy is
\(R_\epsilon^{-1}\Gamma_iR_\epsilon\), with inverse
\(R_\epsilon^{-1}\Gamma_i^{-1}R_\epsilon\), and its
zero limit is the displayed normal derivative. Its boundaries
are transported by composition of their defining functions
with those inverses. The flow restores the full unit germs,
and its reverse restores the inverse maps. This homotopy is
based and periodic in \(\theta\) and retains the cap and
sheet collars. Both sides of \cref{iv:k64:eq:SV.11} therefore
have the specified full-unit comparison and inverse.

Use \cref{iv:k48:eq:OP.20,iv:k48:eq:OP.21} on these full pole factors.
The factors \(L,R_i\) extend over both source poles.
At the first pole \(H_J=1\); at the second
\(H_J=e^{iJ\theta}\), so
\(L=\cos(J\theta)+h\sin(J\theta)\), with limiting value
\(e^{-iJ\theta}\). Each right factor is independent of the
source angle and constant in the radial variable near either
pole. Both factors are one at \(\theta=0,2\pi\).

For the normalized third form
\(\omega=-\operatorname{tr}(g^{-1}dg)^3/(24\pi^2)\), set
\(a=U^{-1}dU\), \(H=H_J\). The full Maurer product identity
gives
\[
 \omega(UHU^{-1})=\frac1{8\pi^2}d\!\left[
 \operatorname{tr}(a\wedge dH H^{-1})
 -\operatorname{tr}(H^{-1}aH\wedge a)
 -\operatorname{tr}(H^{-1}dH\wedge a)\right].
\]
The first radial boundary term is zero. At the second,
\(U=je^{i\psi}\), \(a=i\,d\psi\), \(H=e^{iJ\theta}\),
and the bracket is \(-4J\,d\psi\wedge d\theta\).
Its integral is \(-2J\) in complex-curve-times-parameter
orientation. The explicit Hopf orientation above gives
\(\deg_h L=2J\). Each \(R_i\) factors through the radial
and parameter variables, so its pulled-back third form is
zero and \(\deg_hR_i=0\).

\phantomsection\label{iv:k64:part:native-cylinder}
Use the actual exterior \(W=D^3_y\times S^3_{q_H}\) and the
\hyperref[iv:k50:part:inverse-cylinder]{inverse-cylinder
construction}, at its retained scope in
\cref{iv:correction:P3K.50}. Put \(T=2\pi\). Choose the
native product connection first on a boundary collar \(U\),
using its full periodic native coordinates. Its transport
\(P^N_{i,\theta}\) and positive return \(\Phi^N_i\) satisfy
\(b^N_{i,\theta}P^N_{i,\theta}=1\) there and
\(\Phi^N_i|_U=1\). All extensions below have support in
this fixed collar. Use its retained product collar
coordinate to choose the nested cutoffs.

For \(\theta=Tt\), \(0\le t\le1\), the explicit map
\[
 r(y,t)=(\rho y,2+\rho(t-2)),\qquad
 \rho=\min\{2/(2-t),1/|y|\},\qquad 1/0=\infty,
\]
retracts the cylinder to its bottom and side and fixes that
subspace. Both coordinates stay in the cylinder, since
\(1\le\rho\le2/(2-t)\) and \(\rho|y|\le1\).
Straight interpolation is a deformation relative to the
bottom and side. Composing with the bottom value one and
the inverse side coefficients gives a continuous extension.
The following coefficient flows specify its smooth
representative, including the initial parameter germs.

On \(S^2_h\) set
\[
 u(h,\theta)=(\partial_\theta L^{-1})L,\qquad
 v_i(h,\theta)=R_i(\partial_\theta R_i^{-1}).
\]
These are imaginary-quaternion-valued smooth \(T\)-periodic
functions, including at the source poles. Choose a smooth
radial function \(\chi\) supported in \(U\), equal to one
on a smaller boundary collar and zero near the centre.
For \(y\ne0\), put
\[
 u_{\rm ext}(y,\theta)=\chi(|y|)u(y/|y|,\theta),\qquad
 v_{i,\rm ext}(y,\theta)=\chi(|y|)v_i(y/|y|,\theta),
\]
and extend by zero near \(y=0\). Solve on all real \(\theta\)
\[
 \partial_\theta A_i=u_{\rm ext}A_i,\qquad
 \partial_\theta B_i=B_i v_{i,\rm ext},\qquad
 A_i(y,0)=B_i(y,0)=1.
\]
The imaginary coefficients preserve the quaternion norms.
Thus these smooth solutions are unit quaternions for all
\(y,\theta\). On the side, uniqueness gives
\(A_i=L^{-1}\), \(B_i=R_i^{-1}\), with every derivative.
Their exact inverse equations are
\[
 \partial_\theta A_i^{-1}=-A_i^{-1}u_{\rm ext},\qquad
 \partial_\theta B_i^{-1}=-v_{i,\rm ext}B_i^{-1},\qquad
 A_i^{-1}(y,0)=B_i^{-1}(y,0)=1.
\]
Write \(A_{i,T}=A_i(\cdot,T)\),
\(B_{i,T}=B_i(\cdot,T)\). Periodicity and uniqueness give
\[
 A_i(y,\theta+T)=A_i(y,\theta)A_{i,T}(y),\qquad
 B_i(y,\theta+T)=B_{i,T}(y)B_i(y,\theta).
\]
These identities hold on an open interval around each seam,
and therefore with all spatial and parameter derivatives.
They allow the initial angular derivatives prescribed by
\(L,R_i\). The full coefficient fibre maps and inverses are
\[
 \psi^0_{i,\theta}(y,q_H)=(y,A_i(y,\theta)q_HB_i(y,\theta)),
 \qquad
 (\psi^0_{i,\theta})^{-1}(y,q_H)
  =(y,A_i(y,\theta)^{-1}q_HB_i(y,\theta)^{-1}).
\]
They extend by the same formula over \(D^3\times D^4\).
They have support in \(U\) and satisfy
\[
 \psi^0_{i,\theta+T}=\psi^0_{i,\theta}\psi^0_{i,T},\qquad
 (\psi^0_{i,\theta+T})^{-1}
       =(\psi^0_{i,T})^{-1}(\psi^0_{i,\theta})^{-1}.
\]
The retraction above compares the continuous extension to
this smooth one: precomposing either extension by its
straight deformation to \(r\) gives a homotopy relative
to the bottom and side.

Let \(\Gamma_{i,s,\theta}\), \(0\le s\le1\), be the full
based periodic collar-germ homotopy, beginning at the normal
map in \cref{iv:k64:eq:SV.11} and ending at the original
comparison. The carried domains use the defining function
\(\rho^{\Gamma}_{i,s,\theta}=\rho_0\circ\Gamma_{i,s,\theta}^{-1}\),
with inverse relation
\(\rho^{\Gamma}_{i,s,\theta}\circ\Gamma_{i,s,\theta}=\rho_0\).
On a common collar the full inverse velocity is
\[
 Y_{i,s,\theta}
   =\partial_\theta(\Gamma_{i,s,\theta}^{-1})
                         \circ\Gamma_{i,s,\theta}.
\]
It includes the normal derivatives of the complete germ.
The coefficient vector field on the exterior is
\[
 W_{i,0,\theta}(y,q_H)
       =(0,u_{\rm ext}(y,\theta)q_H
                         +q_Hv_{i,\rm ext}(y,\theta)).
\]
Choose a collar \(U_1\) within the region where \(\chi=1\)
and every full germ and its inverse is defined. On it
\(W_{i,0,\theta}=Y_{i,0,\theta}\). The compact parameter
and homotopy intervals give a smaller common collar \(V\)
whose whole inverse-germ track
\[
 \mathcal K=\{\Gamma_{i,s,\theta}^{-1}(x):
       x\in\overline V,\ 0\le s\le1,\ 0\le\theta\le T\}
\]
lies in \(U_1\). Take \(V\) also inside the common
collar on which the based endpoint germs are the identity.
Choose \(\chi_{\rm col}\) supported in \(U_1\) and equal
to one on an open neighbourhood of \(\mathcal K\).
Extend the cutoff difference by zero and define
\[
 W_{i,s,\theta}=W_{i,0,\theta}
       +\chi_{\rm col}(Y_{i,s,\theta}-Y_{i,0,\theta}).
\]
This smooth \(T\)-periodic field has support in \(U\),
equals the full \(Y_{i,s,\theta}\) near the whole track,
and is literally the coefficient field at \(s=0\).
Let \(\mathcal F_{i,s}(\theta,\theta_0)\) denote its flow,
with \(\mathcal F_{i,s}(\theta_0,\theta_0)=1\), and put
\(\Psi_{i,s,\theta}=\mathcal F_{i,s}(\theta,0)\).
The inverse is \(\mathcal F_{i,s}(0,\theta)\), obtained
by integrating the same equation backwards. Uniqueness gives
\[
 \Psi_{i,0,\theta}=\psi^0_{i,\theta},\qquad
 \Psi_{i,s,\theta}|_V
       =\Gamma_{i,s,\theta}^{-1}|_V,\qquad
 \Psi_{i,s,\theta+T}=\Psi_{i,s,\theta}\Psi_{i,s,T}.
\]
The inverse seam is
\(\Psi_{i,s,\theta+T}^{-1}
 =\Psi_{i,s,T}^{-1}\Psi_{i,s,\theta}^{-1}\).
On \(\Gamma_{i,s,\theta}^{-1}(V)\), the inverse map is
\(\Gamma_{i,s,\theta}\), including its full normal derivatives.
The equality on \(V\) holds throughout the full time interval
by uniqueness on the specified track. Equality of these
smooth maps on an open collar retains every normal and
parameter jet. At time \(T\) it gives \(\Psi_{i,s,T}|_V=1\).
Thus \(s\mapsto\Psi_{i,s,T}\) is a relative isotopy of
endpoints, fixed on that same full collar. The full actual
extension is
\(\psi_{i,\theta}=\Psi_{i,1,\theta}\), with this specified
inverse and full seam. It is joined to the coefficient
extension by the displayed relative endpoint isotopy.

Orient the cylinder by \(\Omega_{D^3}\wedge d\theta\).
Its side is positive and its top has orientation
\(-\Omega_{D^3}\). Stokes applied to the inverse side
coefficients therefore gives endpoint degrees \((-2J,0)\).
The coefficient-map classification in the marked generators in
\cref{iv:k23:eq:K23.5} identifies the coefficient endpoint
\(\psi^0_{i,T}\) with \(L^{-2J}\), whose inverse is
\(L^{2J}\). Its relative coefficient homotopies give an
isotopy through the full maps \(q_H\mapsto A q_H B\).
The relative isotopy \(\Psi_{i,s,T}\) consequently carries
that exact marked endpoint class, including its central
coordinate, to the full extension \(\psi_{i,T}\).

Both \(\psi_{i,\theta}\) and its inverse have support in
\(U\), where \(\Phi^N_i=1\); the collar is invariant
under all these maps. Hence
\(\Phi^N_i\psi_{i,\theta}=\psi_{i,\theta}\Phi^N_i\).
On the real parameter cover the native transport satisfies
\(P^N_{i,\theta+T}=P^N_{i,\theta}\Phi^N_i\).
Define the actual ordinary transport by
\[
 P^O_{i,\theta}=P^N_{i,\theta}\psi_{i,\theta},\qquad
 b^O_{i,\theta}P^O_{i,\theta}=1,\qquad
 \Phi^O_i=\Phi^N_i\psi_{i,T}.
\]
The exact composition and inverse seams are
\[
 P^O_{i,\theta+T}=P^O_{i,\theta}\Phi^O_i,\qquad
 (P^O_{i,\theta+T})^{-1}
       =(\Phi^O_i)^{-1}(P^O_{i,\theta})^{-1}.
\]
They hold with every parameter derivative and supply a
smooth connection on the actual parameter circle with
the specified boundary product and positive return.
The free-coordinate map and its inverse are consequently
\((m_N,n_N)\mapsto(m_N-2J,n_N)\) and
\((m_O,n_O)\mapsto(m_O+2J,n_O)\).
Applying the latter to \cref{iv:k64:eq:SV.10} gives
\begin{equation}
 C_1:\ (2J(1-n),2J(n-1)),\qquad
 C_2:\ (2nJ,-2nJ).
\label{iv:k64:eq:SV.12}
\end{equation}

For the single native family choose its metric, chart maps
and compatible exterior connection first. Pull back those
same data under the degree-two parameter cover. The full
germs in \cref{iv:k64:eq:SV.6} identify the two adjacent seam
collars and the original cap arrows, so the doubled native
transport is the concatenation of the single transport with
itself. Its return is \(f_i^2\). Connections with this fixed
boundary product form an affine space; interpolating their
vertical difference with the boundary held fixed gives
relative isotopic endpoint maps. Thus the comparison used to
obtain \cref{iv:k64:eq:SV.12} computes this same doubled return.

The homomorphism to the two integral free coordinates sends
\(f_i^2\) to twice the coordinates of \(f_i\).
The map \(\mathbb Z^2\to2\mathbb Z^2\),
\((a,b)\mapsto(2a,2b)\), has inverse
\((2a,2b)\mapsto(a,b)\). Applying that inverse to the two
computed rows gives the actual single native pairs
\begin{equation}
 C_1:\ (J(1-n),J(n-1)),\qquad
 C_2:\ (nJ,-nJ).
\label{iv:k64:eq:SV.13}
\end{equation}

\phantomsection\label{iv:subunit:k64_flop_recurrence}
\paragraph{The full Cox flops and signed recurrence}
\label{iv:k64:part:flop-recurrence}

Apply the \hyperref[iv:k62:part:flop-return]{full Cox comparison} of \cref{night:P3K.62}
with the following coefficient and coordinate dictionary.
Its coefficient symbols are evaluated as
\[
 (\widehat\kappa,\widehat\alpha,\widehat g,\widehat\eta)
       =(\kappa_n,\alpha_n,g_n,\eta_n),\qquad
 (\widehat A,\widehat D)=(A(q,\tau),D(q,\tau)).
\]
The first dictionary and its inverse are given in
\cref{iv:k64:eq:SV.2}; the second uses the complete functions,
chosen logarithms and collar germs of \cref{iv:k64:eq:SV.4}.
In the supplying first-star charts the actual coordinates are
\((z,n_0,n_1)=(c,a,b)\), with inverse \((a,b,c)=(n_0,n_1,z)\).
For the second star they are \((z,n_0,n_1)=(a,b,c)\),
with that same ordering as inverse. The complete second
charts, their unit factors and inverses are those of
\hyperref[iv:k64:part:native-pairs]{the native product comparison}.
Each triple product is the same \(q\). In the resulting
Cox coordinates the supplying dictionary is the identity on
\((a_0,a_1,c_0,c_1)\), with auxiliary weights \((1,1,-1,-1)\).
Thus the two full rows in \cref{iv:k62:eq:SCN.9,iv:k62:eq:SCN.23}
are exactly
\begin{equation}
\begin{aligned}
 \Psi_1(a_0,a_1,c_0,c_1)
   &=(a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
 \Psi_2(a_0,a_1,c_0,c_1)
   &=(a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
\end{aligned}
\label{iv:k64:eq:SV.14}
\end{equation}
They preserve \(q=a_0a_1c_0c_1\). Their inverses are
\[
\begin{aligned}
 \Psi_1^{-1}(a_0',a_1',c_0',c_1')
   &=(a_0',D^{-1}a_1',ADc_0',A^{-1}c_1'),\\
 \Psi_2^{-1}(a_0',a_1',c_0',c_1')
   &=(a_0',ADa_1',A^{-1}c_0',D^{-1}c_1').
\end{aligned}
\]
All inverse units have the same full argument \(q\).
The coefficient dictionary is also recovered directly from
these rows: \((A,D)\) is the fourth and second multiplier
of \(\Psi_1\), or the third and fourth of \(\Psi_2\).

Use the supplying two resolutions of \(a\ne0\) and
\(c\ne0\) by \((a,c)\sim(ta,t^{-1}c)\).
The identity Cox dictionary carries every chart: for row
multipliers \((\alpha_0,\alpha_1,\gamma_0,\gamma_1)\),
\[
\begin{aligned}
 a_j\ne0:\quad &(z,n_0,n_1)
       =(a_{1-j}/a_j,a_jc_0,a_jc_1),\\
 &(z,n_k)\longmapsto
   ((\alpha_{1-j}/\alpha_j)z,\alpha_j\gamma_kn_k),\\
 c_j\ne0:\quad &(\zeta,m_0,m_1)
       =(c_{1-j}/c_j,c_ja_0,c_ja_1),\\
 &(\zeta,m_k)\longmapsto
   ((\gamma_{1-j}/\gamma_j)\zeta,\gamma_j\alpha_km_k).
\end{aligned}
\]
The inverse coordinate representatives are
\(a_j=1,a_{1-j}=z,c_k=n_k\) and
\(c_j=1,c_{1-j}=\zeta,a_k=m_k\), respectively.
They are obtained by the auxiliary rescalings \(t=a_j^{-1}\)
and \(t=c_j\); the reciprocal rescalings recover the original
Cox representatives. The inverse rows use reciprocal factors.
These are the complete supplying quotient maps with the displayed functions
substituted; their domains and every height argument coincide.
Both resolutions induce the same map of \((a_jc_k)\).

The moment-face maps in \eqref{iv:k62:eq:c2-moment-map}
apply with \(N=|a|^2,M=|c|^2\) after the full row.
For faces \(+\tau_{\rm mom}\) and \(-\tau_{\rm mom}\), \(\tau_{\rm mom}>0\), their
positive auxiliary rescalings \((a,c)\mapsto(\rho a,\rho^{-1}c)\)
are respectively
\[
 \rho_+^2=\frac{\tau_{\rm mom}+\sqrt{\tau_{\rm mom}^2+4NM}}{2N},\qquad
 \rho_-^2=\frac{2M}{\tau_{\rm mom}+\sqrt{\tau_{\rm mom}^2+4NM}}.
\]
Their domains are \(N>0,M\ge0\) and \(M>0,N\ge0\),
including the respective zero sections. The inverse uses
\(\Psi_i^{-1}\) followed by the supplying unique positive
rescaling to the original face. The transported domain and
metric are precisely
\(r_\Psi=r_0\circ\Psi_{i,\pm}^{-1}\) and
\(g_\Psi=(\Psi_{i,\pm}^{-1})^*g_0\) of
\cref{iv:k62:eq:flop-transported-domain}, with this star's
retained \(r_0,g_0\). The supplying normal-rescaling and
forward/reverse cutoff flows therefore carry these full germs
and all their collars with the displayed inverse maps.

For the common link use the exact supplying product maps in
\cref{iv:k62:eq:flop-link-products,iv:k62:eq:flop-cox-quaternion-inverse}:
\(u=a_0+ja_1\), \(v=c_0+j\overline{c_1}\),
\(h=uiu^{-1}\), \(k=v^{-1}iv\), \(q_H=uv\).
Their inverse coefficient dictionary is
\((a_0,a_1,c_0,c_1)=(u_0+iu_1,u_2-iu_3,
 v_0+iv_1,v_2+iv_3)\).
In the transported products
\(P_\pm^\Psi=P_\pm\Psi_{i,\pm}^{-1}\), with inverses
\(\Psi_{i,\pm}P_\pm^{-1}\), the maps remain
\[
 \tau(h,q_H)=(q_H^{-1}hq_H,q_H),\qquad
 T(y,q_H)=(q_H^{-1}yq_H,q_H).
\]
Their inverses conjugate the first coordinate by \(q_H\).
The actual link arrow is \((P_-^\Psi)^{-1}\tau P_+^\Psi\),
with inverse \((P_+^\Psi)^{-1}\tau^{-1}P_-^\Psi\).
The ordered angular coefficient tuple is carried identically,
so the full four-weight square in
\cref{iv:k62:eq:flop-four-weights,iv:k62:eq:flop-four-weight-square}
applies with its complete middle exponential and reciprocal.
The physical Cox weights are \((0,1,-1,0)\) on \(C_1\)
and \((0,-1,0,1)\) on \(C_2\), in these same orders.
The full unit moduli and height function are carried by the
specified metric and inverse Cox maps.

For a period translate \(\gamma\), the supplying orbit map
is \(\gamma\Psi_{i,\pm}\gamma^{-1}\), with inverse
\(\gamma\Psi_{i,\pm}^{-1}\gamma^{-1}\).
The trivial cell stabilizer in
\hyperref[iv:k64:part:period-shear]{the period construction}
makes this a map on the whole actual free star orbit.
For each source, line, sheet or cap coordinate arrow
\(f:U\to V\), its transported expression is
\(f^\Psi=\Psi_Vf\Psi_U^{-1}\), with inverse
\(\Psi_Uf^{-1}\Psi_V^{-1}\), on \(\Psi_U(U)\to\Psi_V(V)\).
Adjacent coordinate maps cancel in every composition.
Thus the supplying full closing, cap and connection comparison
applies to the present period arrows. Its common-link exterior
map is \(T\); the ordered target products are identified next.

Use the physical marked generators and reset of
\cref{iv:k62:eq:SCN.29,iv:k62:eq:flop-complex-reset}.
The complete reset is
\[
 F(q)=\mathbf k\overline q\mathbf k^{-1},\quad
 \mathbf k=ij,\qquad G(y,q_H)=(F(y),F(q_H)),
 \qquad F^{-1}=F,\quad G^{-1}=G.
\]
Its imaginary and quaternion determinants are both \(-1\),
so its product preserves the exterior and filling orientation.
Apply \cref{iv:lemma:cox-ordered-target-frame} with the
identity Cox coordinates, real basis \((1,i,j,ij)\), auxiliary
parameter and product maps \(P_+,P_-\) already displayed.
The inverse dictionary is the same. After \(T\) and \(G\)
the supplying coordinates are exactly
\((y,Q)=(F(k),F(q_H))=(F(v^{-1}iv),F(uv))\).

For the \(C_2\) and \(C_1\) flops, the actual adjacent
ordered native Cox coordinates are, respectively,
\begin{equation}\label{iv:k64:eq:ordered-target-cox}
 \pi_2(a_0,a_1,c_0,c_1)=(c_0,c_1,a_1,a_0),\qquad
 \pi_1(a_0,a_1,c_0,c_1)=(c_1,c_0,a_0,a_1).
\end{equation}
The inverses are
\((c'_1,c'_0,a'_0,a'_1)\) and
\((c'_0,c'_1,a'_1,a'_0)\). Each preserves the height and
inverts the auxiliary parameter. The principal-open maps and
their inverse representatives are the \((e,f)=(0,1)\) and
\((1,0)\) rows of the supplying lemma, in the identical
resolution charts above. The positive physical weights obey
\[
 (0,-1,0,1)\xrightarrow{\pi_2}(0,1,-1,0),\qquad
 (0,1,-1,0)\xrightarrow{\pi_1}(0,-1,0,1).
\]
Thus each permutation carries the same physical parameter
and its associated character.

The full unit comparison is also explicit. Relative to the
permuted input, \(\pi_2\Psi_2\) has coefficients
\((A,D,(AD)^{-1},1)\). Auxiliary multiplication by
\(A^{-1}\), with inverse \(A\), gives
\((1,D/A,D^{-1},A)=\Psi_1(A,D/A)\).
For \(\pi_1\Psi_1\) the coefficients are
\((A,(AD)^{-1},1,D)\); the same auxiliary multiplication
gives \((1,A^{-2}D^{-1},A,AD)=\Psi_2(A,AD)\).
Every function is evaluated at the preserved full height.

Write \(D_n\) for the actual function \(D\) in
\cref{iv:k64:eq:SV.4} on \(T_n\); this is the dictionary
\(D=D_n\), with inverse \(D_n=D\) at that index.
The adjacent transformed coefficients are
\(D^*_+=D_n/A\) and \(D^*_- =AD_n\).
The actual chosen adjacent logarithms give the full functions
\(D_{n+1}\) and \(D_{n-1}\). Retain their exact ratios
\[
 u_+=\frac{AD_{n+1}}{D_n},\qquad
 u_-=\frac{D_{n-1}}{AD_n}.
\]
They are nonzero functions on the same full \(q\)-disc and
cut interval, with reciprocal inverses. The exact unit identities
give the constant integers on this connected cut domain
\[
 \ell_+=\frac{\log\eta_{n+1}-\log\eta_n+\log g}{2\pi i},\qquad
 \ell_-=\frac{\log\eta_{n-1}-\log\eta_n-\log g}{2\pi i}.
\]
Their exponentials are one, and continuity makes each integer
constant. Thus the entire actual ratios are
\(u_\pm=\exp(2\pi i e\ell_\pm\chi)\), with their
reciprocal functions. On the target Cox models the full gauges are
\[
 K_+(a',c')=(a'_0,u_+a'_1,u_+^{-1}c'_0,c'_1),\qquad
 K_-(a',c')=(a'_0,u_-^{-1}a'_1,c'_0,u_-c'_1).
\]
Their inverses replace \(u_\pm\) by \(u_\pm^{-1}\)
at the same height. They preserve \(q\), commute with the
auxiliary and physical circles, and extend on both resolutions
by the full quotient and positive moment maps already given.
In the respective target weights displayed above these are
the global physical rotations
\(\rho_{2\pi e\ell_\pm\chi(\tau)}\), with inverse
\(\rho_{-2\pi e\ell_\pm\chi(\tau)}\). This gives their
extensions over the full source and every finite cap, with
the same integer and finite characters and full derivatives.
They satisfy the exact row identities
\[
 K_+\Psi_1(A,D^*_+)=\Psi_1(A,D_{n+1}),\qquad
 K_-\Psi_2(A,D^*_-)=\Psi_2(A,D_{n-1}).
\]
Consequently the full transported products satisfy
\(\Phi_{\rm act}K_\pm=\Phi_*\), where
\(\Phi_{\rm act}=P_+\Psi_{\rm act}^{-1}\) and
\(\Phi_*=P_+\Psi_*^{-1}\); the inverse equality is
\(K_\pm^{-1}\Phi_{\rm act}^{-1}=\Phi_*^{-1}\).
The corresponding defining functions and metrics obey these
same pullback equalities. Every spatial and parameter
derivative of \(u_\pm\) is retained in these full maps.

On the initial parameter collar \(A=D_n=D_{n\pm1}=1\).
On the terminal collar the full functions are
\(A=g^e\), \(D_n=\eta_n^e\upsilon^{-1}\).
The identities \(\eta_{n+1}=\eta_n/g\) and
\(\eta_{n-1}=g\eta_n\) therefore give \(u_+=u_-=1\)
there as well. These are identities of complete collar germs
in \(q\) and the parameter; they retain every derivative.
The whole families \(K_\pm\), with their inverse functions,
thus carry the two adjacent product choices through their
actual source and cap seams, and are the identity at both
complete parameter ends.

The supplying target spinors are
\((F(v),j\overline u)\) for \(\pi_2\) and
\((\overline vj,F(u))\) for \(\pi_1\), respectively.
Their first products are
\((y,-yQ\mathbf k)\) and
\((\mathbf k^{-1}y\mathbf k,\mathbf k yQ)\), by
\eqref{iv:cox-target:eq:spinors} with this identity dictionary.
For a positive normal radius \(\varrho\), write the source
representative as \((a,\varrho c)\) with both vectors unit.
Here \(J_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
The \((e,f)\) permutation gives
\((\varrho J_2^e c,J_2^f a)\); auxiliary multiplication
by \(\varrho^{-1}\), with inverse \(\varrho\), gives
\((J_2^e c,\varrho J_2^f a)\). The inverse permutation
and the same recovered positive radius recover the source.
Hence the full product map retains \(\varrho\) and the
height \(\varrho^2a_0a_1c_0c_1\), while its unit-spinor
factor is precisely the displayed ordered target map.
Use exactly the flat \(\beta\) and reciprocal functions
\(a_\pm\) of \eqref{iv:cox-target:eq:radial-units}.
The target-frame maps and inverses are consequently
\[
 \mathcal R_2(y,Q)=(y,a_-(y)Q\mathbf k),\qquad
 \mathcal R_2^{-1}(y',Q')=(y',a_+(y')Q'\mathbf k^{-1}),
\]
\[
 \mathcal R_1(y,Q)=(\mathbf k^{-1}y\mathbf k,
                         \mathbf k a_+(y)Q),\qquad
 \mathcal R_1^{-1}(y',Q')=(y,a_-(y)\mathbf k^{-1}Q'),
 \quad y=\mathbf k y'\mathbf k^{-1}.
\]
These are the full \(D^3\times S^3\) maps and positive
\(D^3\times D^4\) extensions in the supplying lemma.
On the entire radial collar they retain \(\rho=|y|\)
and use the unit direction \(y/|y|\), with the explicit
collar inverse and all derivatives given there.

For the full continued angle tuple of the current Cox row,
the dictionary to the supplying factors is
\[
 p=e^{i(\alpha_0-\alpha_1)/2},\quad
 r=e^{i(\alpha_0+\alpha_1)/2},\quad
 s=e^{i(\gamma_0+\gamma_1)/2},\quad
 t=e^{i(\gamma_0-\gamma_1)/2},\quad
 \Theta=\alpha_0+\alpha_1+\gamma_0+\gamma_1.
\]
The inverse uses those same continued arguments. The target
tuples are \((\gamma_0,\gamma_1,\alpha_1,\alpha_0)\)
and \((\gamma_1,\gamma_0,\alpha_0,\alpha_1)\), so their
first-product factor pairs are \((t,p^{-1})\) and
\((t^{-1},p)\). The full middle exponential and recovered-point
inverse are exactly \eqref{iv:cox-target:eq:post-action}
and \eqref{iv:cox-target:eq:angle-square}. Their domains are
the unit boundary and complete radial collar. At the displayed
physical weights the total angle is zero, so the same squares
hold on the whole exterior disc and normal four-disc.

The ordered exterior arrows and their complete inverses are
\begin{equation}\label{iv:k64:eq:ordered-target-product}
 H_i=\mathcal R_iGT,\qquad
 H_i^{-1}=T^{-1}G^{-1}\mathcal R_i^{-1},\qquad i=1,2.
\end{equation}
For the full source product \(\Phi_i=P_+\Psi_i^{-1}\)
and actual adjacent target product \(\Phi_i'\), the maps are
\[
 (\Phi_i')^{-1}H_i\Phi_i,\qquad
 \Phi_i^{-1}H_i^{-1}\Phi_i'.
\]
The row identities with \(K_\pm\) identify these actual
products with the permuted full rows in both directions.
Their tangent arrows are the derivatives of the full displayed
composites at the recovered source and target points.
On every free physical-circle part the associated line arrow
in these products is \([x,z]\mapsto[H_ix,z]\), with inverse
\([x',z]\mapsto[H_i^{-1}x',z]\); the covariant dual keeps
the corresponding identity dual coefficient. The full physical
square proves these maps preserve the original character.
Their Cox, period, source and cap expressions are conjugated
by the same coordinate maps and their written inverses.
Since \(K_\pm=1\) on both full parameter collars, the
terminal native product is the original adjacent one there.
Transport a compatible connection by these full maps and
patch it to the exterior connection with an invariant cutoff
on the common whole collar; the backward flow is its inverse.
Affine interpolation of the connections fixes that collar
and gives the corresponding relative endpoint isotopy.
Thus the actual positive native endpoint returns are related
by conjugation by \(H_i\), with this full inverse.

The marked relative dictionary is the identity on the
\(L,R,\mathcal C\) of \hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23} and
on their coefficients \((\mu,\nu,a)\); its inverse is
the same. The explicit paths and inverse paths
\eqref{iv:cox-target:eq:isotopies} prove that each
\(\mathcal R_i\) acts identically on every such relative
map, including the oriented central class. The supplying
\(T\) conjugation is
\[
 (\mu,\nu,a)\longmapsto(-\nu,\mu+2\nu,a+\nu),\qquad
 (\mu',\nu',a')\longmapsto(\nu'+2\mu',-\mu',a'+\mu'),
\]
and \(G\) interchanges its two free coordinates while
retaining the central one. Hence the actual ordered flop
and its inverse both have the complete relative formula
\[
 (\mu,\nu,a)\longmapsto(\mu+2\nu,-\nu,a+\nu),
 \qquad \mu,\nu\in\mathbb Z,\quad a\in\mathbb Z/28.
\]
Substitution gives the identity in both orders. This applies
the supplying marked action through the complete ordered
target map with its original physical orientation.

Put \(w=e_2\), \(v_n=(1,n)\).
The \(C_2\) edge joins \(w\) to \(v_n\) in the
parallelogram \(0,w,v_n,v_n+w\). The other diagonal
joins \(0\) to \(v_n+w=v_{n+1}\), giving triangles
\(\{0,w,v_{n+1}\}\) and \(\{0,v_n,v_{n+1}\}\).
They are the two triangles of \(T_{n+1}\), the second
translated by \(-w\). The new diagonal is its \(C_1\),
and the old \(C_1\) becomes its \(C_2\).
For \(C_1\), the quadrilateral has vertices
\(w,0,v_n,v_n-w\). Its replacement diagonal joins
\(w\) to \(v_n-w\), with direction \((1,n-2)\).
Its triangles \(\{0,w,v_n-w\}\) and
\(\{w,v_n-w,v_n\}\) are those of \(T_{n-1}\),
and the new diagonal is its \(C_2\).
All these cones have their original positive height one.

The adjacent character change is
\(J_n:(Z_n,V_n,q)\mapsto(Z_n,Z_n^{-1}V_n,q)\),
with inverse \((Z_{n+1},V_{n+1},q)\mapsto
(Z_{n+1},Z_{n+1}V_{n+1},q)\).
It is \(I_{n+1}I_n^{-1}\); hence the exact period arrows are
\[
 h_{n+1}=J_nh_nB_nJ_n^{-1},\qquad
 B_{n+1}=J_nB_nJ_n^{-1}.
\]
Their inverse is
\(B_n=J_n^{-1}B_{n+1}J_n\),
\(h_n=J_n^{-1}h_{n+1}B_{n+1}^{-1}J_n\).
The generator-label map is \((r,s)\mapsto(r,r+s)\),
with inverse \((r,t)\mapsto(r,t-r)\).
The full closing and cap expressions are carried by the
same conjugations and inverse overlap maps. The new native
coordinates express these arrows on the flopped model.
Its two resolutions and exterior collars have the full
Cox and product maps already displayed, with their inverses.

For \(C_2\), the native pair in \cref{iv:k64:eq:SV.13}
is \((nJ,-nJ)\); the flop/reset sends it to
\((-nJ,nJ)\), exactly the \(C_1\) pair on \(T_{n+1}\).
For \(C_1\), its pair \((J(1-n),J(n-1))\) goes to
\((J(n-1),J(1-n))\), exactly the \(C_2\) pair on
\(T_{n-1}\). The physical central orientation is the
one retained by the disc extension. Therefore
\begin{equation}
 A_{n+1}-A_n=-nJ,\qquad
 A_{n-1}-A_n=(n-1)J.
\label{iv:k64:eq:SV.15}
\end{equation}
The second equation at \(n+1\) is the inverse of the
first at \(n\). The integer polynomial
\(Q(n)=n(n-1)/2\) satisfies \(Q(n+1)-Q(n)=n\)
for every integer \(n\). Thus \(A_n+JQ(n)\) is
constant along every adjacent edge of \(\mathbb Z\),
and its value at zero is the independently computed \(A_0\).
Consequently
\begin{equation}
 A_n=A_0-J\frac{n(n-1)}2\quad\text{in }\mathbb Z/28.
\label{iv:k64:eq:SV.16}
\end{equation}
One of the consecutive integers \(n,n-1\) is even, so
the displayed quotient is formed in \(\mathbb Z\) before
reduction. At \(n=0\) the two increments are \(0\)
and \(-J\), exactly the
\hyperref[iv:k62:part:all-windings]{two first scalar comparisons} of \cref{night:P3K.62}.
\phantomsection\label{iv:subunit:k64_primitive_application}
\paragraph{A primitive source and two fan classes}
\label{iv:k64:part:primitive-application}

Use the elliptic source, line and fillings of
\hyperref[iv:k10:part:source]{the primitive source construction}
and \hyperref[iv:k10:part:fillings]{its local fillings} of \cref{iv:correction:P3K.10}:
\[
 y^2=x^3-3\mathfrak f(t)x+2\mathfrak g(t),\qquad
 \mathfrak f=(t^2+1)^2+t,\qquad
 \mathfrak g=(t^2+1)^3+\tfrac32t(t^2+1)+\tfrac38.
\]
Its section is \(G=(t^2+1,\sqrt3/2)\). Write \(R=[8]G\)
for the group multiple and set
\(\mathcal M=\mathcal O_S([R]-[O])\), a line of degree zero
on each smooth fibre. The source calculation gives a rational
elliptic surface with fibres \(I_8+4I_1\), primitive section
\(G\), height \(1/8\), and \(R\cdot O=3\).
In these same coordinates
\[
 64(\mathfrak g^2-\mathfrak f^3)=P(t)=48t^4+8t^3+96t^2+72t+57,
 \qquad \gcd(P,P')=\gcd(P,\mathfrak f)=1.
\]
Choose one root \(t_c\) of \(P\). It is a simple nodal value
and is nonzero. The ordinary cap is at \(t=0\).

The full source coordinate used by the closing map is
\[
 q=h_{\rm src}(t)=\frac{t-t_c}{t},\qquad
 t=\frac{t_c}{1-q},\qquad h_{\rm src}'(t_c)=\frac1{t_c}.
\]
The node chart in \cref{iv:k10:eq:node-trace} applies with
these exact inverse base maps. Explicitly, choose
\(e(t)^2=\mathfrak f(t)\), \(e(t_c)^3=\mathfrak g(t_c)\), and the fixed local
square-root branch in
\[
 \chi_t(r)=r\sqrt{3e(t)+r},\qquad
 N(t)=\frac{2(\mathfrak g(t)-e(t)^3)}{h_{\rm src}(t)}.
\]
Here \(\chi_t'(0)=\sqrt{3e(t)}\ne0\) and
\(N(t_c)=t_c(\mathfrak g^2-\mathfrak f^3)'(t_c)/e(t_c)^3\ne0\).
The source and node maps, on their mutually corresponding
small neighbourhoods, are
\begin{equation}
\begin{aligned}
 \xi&=\frac{y+\chi_t(x-e)}{N},&
 \eta&=y-\chi_t(x-e),& \xi\eta&=q,\\
 y&=\frac{N\xi+\eta}{2},&
 x&=e+\chi_t^{-1}\!\left(\frac{N\xi-\eta}{2}\right),&
 t&=\frac{t_c}{1-\xi\eta}.
\end{aligned}
\label{iv:k64:eq:primitive-node}
\end{equation}
All functions in the inverse are evaluated at its recovered
\(t\). The identity
\(\chi_t(x-e)^2=x^3-3\mathfrak f(t)x+2e(t)^3\) proves both
compositions and retains the complete node unit \(N\).

Let \(\sigma_P:\mathcal M_{P+G}\to\mathcal M_P\) be the
source linearization with divisor the whole fibre \(F_{t_c}\).
Write its complete coefficient in local frames as \(c(P)\).
The directed suspension from \cref{iv:k10:eq:line-lift} is
\[
 B_\lambda(P,V)=(P-G,\lambda c(P-G)V),\qquad
 B_\lambda^{-1}(P',V')=
       (P'+G,\lambda^{-1}c(P')^{-1}V').
\]
These are inverse line maps over \(S\setminus F_{t_c}\).
The common Hermitian contraction bound supplies a punctured
scalar disc \(0<|\lambda|<\epsilon\). Fix
\(0<|\lambda_*|<\epsilon\), choose
\(e^{2\pi i v_*}=\lambda_*\), and use the positive loop
\(\lambda(\theta)=\lambda_*e^{2\pi i\theta}\),
\(0\leq\theta\leq1\). Its winding is \(J=1\), with the
same scalar modulus throughout.

The full local periods of that source are
\[
 F=(q a_1(q)Z,a_2(q)V,q),\qquad
 L=(a_3(q)Z,q\lambda a_4(q)V,q).
\]
The coefficient and coordinate dictionary for
\cref{iv:k64:eq:SV.1,iv:k64:eq:SV.2} is
\[
 h=F,\quad B=L,\quad
 (\kappa,\alpha,g,\beta)=(a_1,a_2,a_3,a_4),\quad
 (Z,V,q)\longmapsto(Z,V,q).
\]
Its inverse is the same assignment in the opposite direction;
in particular \(\eta=\lambda a_4\) and \(a_4=\eta/\lambda\).
Every coefficient is a full nonvanishing function on the
protected node disc. The periods have inverse maps obtained
by dividing by their displayed multipliers at the same \(q\).

On the ordinary torus disc the cap-to-ordinary map and its
inverse are the maps of \cref{iv:k10:eq:ordinary-cap}:
\begin{equation}
 \Psi_v(\zeta,t)=
   \left(\zeta+\frac{\log t}{2\pi i}\gamma(t,v),t\right),
 \qquad
 \Psi_v^{-1}(\zeta',t)=
   \left(\zeta'-\frac{\log t}{2\pi i}\gamma(t,v),t\right).
\label{iv:k64:eq:primitive-cap}
\end{equation}
They are defined on the punctured overlap and descend because
a branch change adds an integral suspension period. The cap
meridian maps to the ordinary meridian plus \(\gamma\), so the
full clutch is \(\widehat\gamma\) and the cap multiplicity is
one. The two forward parameter closings are
\[
 D_{\rm ord}:\zeta\mapsto\zeta-
       \frac{\log h_{\rm src}(t)}{2\pi i}\delta,\qquad
 D_{\rm cap}:\zeta\mapsto\zeta-
       \frac{\log(t-t_c)}{2\pi i}\delta.
\]
Their inverses add the same full logarithms. The second is
holomorphic on the cap disc about zero. With
\(\gamma(t,v+1)=\gamma(t,v)+\delta\), the exact square is
\(D_{\rm ord}\Psi_v=\Psi_{v+1}D_{\rm cap}\), by
\cref{iv:k10:eq:closing-square}. Thus the specialization here
of the ordinary closing is \(e=-1\), \(\upsilon=1\).

On the node logarithm cover put \(s=\log q/(2\pi i)\).
The full period is
\(\gamma(s,v)=(\Gamma(q),C(q)+s+v)^t\), with
\(\Gamma=\log_{\rm Tate}(-G)\),
\(g=e^{2\pi i\Gamma}\) and \(\beta=e^{2\pi i C}\).
The closing on \((Z,V)\) is \((Z,q^{-1}V)\), and its
bounded representative after period reindexing on \(T_n\) is
\[
 E_n=B_nR_{n,-1}:(Z_n,V_n)\mapsto(gZ_n,\eta_nV_n),
 \qquad E_n^{-1}(Z_n,V_n)=(g^{-1}Z_n,\eta_n^{-1}V_n).
\]
Here \(\eta_n=\lambda\beta g^{-n}\). In Abel coordinates
at \(n=0\), this is precisely \(E\) of
\cref{iv:k10:eq:cusp-deck}; the inverse factorization is
\(R_{0,-1}^{-1}=BE^{-1}\).
The cut-coordinate comparison in \cref{iv:k64:eq:SV.4} now
has coefficients \(A=\exp(-\chi\log g)\) and
\(D=\exp(-\chi\log\eta_n)\), with reciprocal inverse.
With \(r_c\) the real endpoint-collar parameter and
\(\lambda(1+r_c)=\lambda(r_c)\), its terminal-collar
identity \(C_{1+r_c}E_n(q,\lambda(r_c))=1\) and its
initial-collar identity \(C_{r_c}=1\) are the full germ
identities of that construction. They carry the map in
\cref{iv:k64:eq:primitive-cap} with all its parameter derivatives.

For the same \(v_*\), the full angular increment in
\cref{iv:k10:eq:angular-phase,iv:k10:eq:angular-cocycle} is
\[
 \Xi_{v_*}(\theta)=\theta\gamma(s,v_*)+
                \frac{\theta(\theta-1)}2\delta.
\]
Translation by this vector has inverse translation by its
negative, equivalently \(\Xi_{v_*+\theta}(-\theta)\).
The identities
\[
 \Xi_v(\theta+\vartheta)=\Xi_v(\theta)+\Xi_{v+\theta}(\vartheta),
 \qquad
 \Xi_v(\theta+1)-\Xi_v(\theta)=\gamma(s,v+\theta)
\]
are identities of the full functions, and therefore of every
derivative under the displayed closing square. The additional
line factor is \(e^{\pi i\theta(\theta-1)}\), with its
reciprocal as inverse; its ratio at \(\theta+1\) and
\(\theta\) is \(e^{2\pi i\theta}\). At the endpoint the
increment is the full inward suspension period. Its source
component is \(\Gamma\), and its line norm derivative is
\(\log|q\lambda_*e^{2\pi i C}|<0\) on the chosen cusp
disc. The circle-first orientation calculation in the
\hyperref[iv:k10:part:closing]{positive closing construction} of \cref{iv:correction:P3K.10}
therefore gives one positive gamma turn.

The initial return uses the smooth Hopf page, its full
fibre-product inverse and the boundary line comparison in
\hyperref[iv:k10:part:page-index]{the page calculation} of \cref{iv:correction:P3K.10}.
In particular its line isomorphism is
\(v\otimes\ell\mapsto v\), with inverse
\(v\mapsto v\otimes\ell\), for the specified nonzero
base-line section \(\ell\). The complete boundary coefficient
remains in that map. Its capped page is \(S\), with
\[
 \mathcal M^2=-1-1-2(R\cdot O)=-8,
 \qquad p_1(S)[S]=3(1-9)=-24.
\]
Apply \cref{iv:k69:eq:cap-square,iv:k69:eq:transfer} with
the actual line \(\mathcal M\), its Hermitian metric and these
full cap frames. On the physical and dual line frames the input
maps are \((p,z e_{64})\mapsto(p,z e_{69})\) and
\((p,\zeta e_{64}^*)\mapsto(p,\zeta e_{69}^*)\), with inverses
replacing 69 by 64. Here the supplying frames are these same
receiving frames regarded as input to that application.
The spinor-coefficient and product-piece maps are identities on
\((p,\xi)\), \((u,y')\) and, separately, \((u_U,y_U)\),
with the same inverses. They keep the original base and parameter.
The actual full line multipliers and SU(2) transitions are
inserted unchanged, so these input maps glue. The resulting
physical-to-dual line is \(U=\mathcal M^\vee\).
In a frame \(e\) the punctured-line arrow is
\(z e\mapsto z^{-1}e^*\), with inverse
\(z e^*\mapsto z^{-1}e\), for \(z\ne0\).
In the supplying SU(2) frames, its relation to the cap spinors
is the explicit map
\[
 Q(z_1,z_2)=(\overline z_2,-\overline z_1),\quad Q^{-1}=-Q,
 \qquad
 \Upsilon_{[\xi]}:z\mapsto\Omega(z,\cdot)|_{L_{[\xi]}},
 \quad
 \Upsilon_{[\xi]}^{-1}(\varphi)=
             \frac{\varphi(\xi)Q\xi}{\|\xi\|^2},
\]
where \(\Omega(z,w)=z_1w_2-z_2w_1\) and the domain of
\(\Upsilon_{[\xi]}\) is \(L_{[Q\xi]}\).
Thus \(\Upsilon_{[\xi]}(Q\xi/\|\xi\|^2)=D_{\mathcal M}(\xi)\).
With \(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\), the
paired cap arrow is \((u,y')\mapsto(Qu,\rho y')\),
with inverse \((u_U,y_U)\mapsto(-Qu_U,\rho y_U)\).
Its supplied determinant is \(-1\) on the product of the two real
four-discs. In the target coordinate \(\widehat u=-Qu_U\),
whose inverse is \(u_U=Q\widehat u\), the physical product
arrow is \((u,y')\mapsto(\rho y',u)\), with inverse
\((y,q_H)\mapsto(q_H,\rho y)\). These are the specified
line and inverse-clutch maps giving \(A_M=-A_U\).
The independent reference evaluation is consequently
\[
 A_U=\frac{12(-8)-(-24)}{24}=-3,\qquad A_0=A_M=3.
\]
Equivalently, the reference calculation of
\cref{iv:k69:item:reference} of \cref{night:P3K.69} at \(H=8\), \(\chi(\mathcal O_S)=1\)
gives \((k_M,\ell_M)=(24,24)\) and
\((4k_M-\ell_M)/24=3\).

Finally the lattice basis of \(T_n\), its inverse and the
physical cocharacter are
\[
 P_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\qquad
 P_n^{-1}=\begin{pmatrix}1&0\\-n&1\end{pmatrix},\qquad
 P_n^{-1}e_2=e_2.
\]
The corresponding character map and inverse are
\(I_n(Z,V,q)=(Z,Z^{-n}V,q)\) and
\(I_n^{-1}(Z_n,V_n,q)=(Z_n,Z_n^nV_n,q)\); their full
period coefficients and inverse dictionary are given in
\cref{iv:k64:eq:SV.2}. On \((\mathbb C^*)^2\times D_q^*\),
this carries \(T_n\) to the standard fan with the transformed
periods \(h_n,B_n\). Its extensions over the corresponding
cones are the inverse character maps of \cref{iv:k64:eq:SV.1}.
In particular the physical-circle
coordinates are \((0,1)\) and
\(S(r_\delta,s_\delta)=r_\delta^2-r_\delta s_\delta+s_\delta^2=1\)
for both \(T_0\) and \(T_2\).
The directed \(C_2\) arrows in
\hyperref[iv:k64:part:flop-recurrence]{the full Cox comparison}
carry \(T_0\) to \(T_1\) and then \(T_1\) to \(T_2\).
Their native pairs are respectively \((0,0)\) and \((1,-1)\);
the oriented reset sends them to \((0,0)\) and \((-1,1)\)
on the receiving \(C_1\) stars. Its inverse and the full
source, line and cap arrows are those of the same comparison.
The two physical central increments are therefore \(0\)
and \(-1\). Applying \cref{iv:k64:eq:SV.16} gives
\begin{equation}
 A(T_0)=3,\qquad A(T_1)=3,\qquad A(T_2)=2
          \quad\text{in }\mathbb Z/28.
\label{iv:k64:eq:primitive-classes}
\end{equation}
The fan \(T_2\) has directions \(e_2,(1,2),(1,1)\).
These are two different return classes with the same source,
scalar loop, ordinary cap and cocharacter value \(S=1\).
Their difference of one proves failure of a common scalar
value on these fans and of a formula depending only on \(S\).
All comparisons above use the specified vertical fans and the
canonical ordinary closing with its full cap square.

\end{proof}

\begin{theorem}[Returns of the component-linearized two-fan family]
\hypertarget{tag-02VC}{}\label{night:P3K.65}
\StatementRecord{night:P3K.65}{proved}{02VC}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.32}, \SeriesRef{iv:correction:P3K.17}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}}
\hypertarget{tag-01U0}{}\label{iv:correction:P3K.17}
\StatementRecord{iv:correction:P3K.17}{proved}{01U0}{\SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.17}}
Let the source, marked section and line be
\[
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad
 G=(t^2,t^2),\qquad M=\mathcal O(G-O).
\]
Use suspension over \(-3G\), with target-point linearization
divisor the identity component \(C_0\) of the \(I_2\) fibre
at \(q=1/t=0\). Fix
\(k\in\mathbb Z_{>0}\), \(m=3k\), \(n\in\{1,-1\}\)
and \(d\in\mathbb Z\). At the \(IV^*\) fibre use the
positive-root cap with vector
\(\ell=n(e_\gamma-e_u)+d\delta\); at the type-II fibre use
the original line-complement quotient of \SeriesRef{night:P3F.26}.
Choose \(\varepsilon>0\) so that these charts and their suspension
maps lie in their common strict-contraction range for
\(0<|r|<\varepsilon\), with \(\lambda=r^m\).
Let \(\mathcal T_-\) and \(\mathcal T_+\) be respectively
the negative- and positive-diagonal fans of
\SeriesRef{night:P3F.26} and \SeriesRef{night:P3F.31}.

Use the physical complex orientation of \cref{night:P3K.68}.
For one positive parameter turn, the oriented clutched-sphere
classes are
\begin{equation}
\begin{array}{c|c|c|c}
 \text{parameter}&\text{scalar}&\mathcal T_-&\mathcal T_+\\ \hline
 r&\lambda=r^{3k}&-3k&0\\
 w&\lambda=w^k,\quad w=r^3&-k&0
\end{array}
\qquad\text{in }\Theta_7=\mathbb Z/28.
\label{iv:k65:eq:OR.1}
\end{equation}
The shorter family on \(0<|w|<\varepsilon^3\) uses the
endpoint in \cref{iv:k65:part:shorter-endpoint} and the three
seams in \cref{iv:k65:part:shorter-seams}.
The positive fan has Jin characteristic integer zero in both rows.
In the native \(C_2\) product and the ordered relative generators
\eqref{iv:k23:eq:K23.5}, the negative fan has free pairs
\((-3k,3k)\) and \((-k,k)\), respectively.
For \(k=1\), the positive scalar loop \(\lambda=w\) on
\(\mathcal T_-\) has class \(27\), a generator.
As \(k\) varies, the shorter negative-fan families realize
every residue modulo \(28\).
The negative-to-positive native Cox comparison has identity
first outer map. Its second outer positive-normal determinant
has winding \(-2m\) on the \(r\)-loop. At \(k=1\), the
two negative classes are \(25\) and \(27\).
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item\label{iv:k65:part:source-cap}
\textit{The source, component line and cap.}
The source and its two Weierstrass charts are those of
\SeriesRef{night:P3F.26}. Their maps and inverses are
\[
 q=t^{-1},\quad X=q^2x,\quad Y=q^3y,
 \qquad t=q^{-1},\quad x=q^{-2}X,\quad y=q^{-3}Y.
\]
The discriminant factor is
\[
 [t^3(t-1)]^3-[t^4(t-1)(t-\tfrac12)]^2
       =-\tfrac14t^8(t-1)^2.
\]
The source calculation in that theorem gives fibres
\(IV^*,II,I_2\) at \(0,1,\infty\).
At infinity put \(X=1+a\). The equation is
\(Y^2=3a^2+a^3+3qa+q^2\); in the blow-up chart
\(a=qA,Y=qB\) it is
\(B^2=3A^2+qA^3+3A+1\).
The marked sections \(G,3G\) meet \(C_1\) at
\((A,B)=(0,1),(-8,-13)\), and \(2G\) meets \(C_0\)
at \((X,Y)=(1/4,9/8)\), as given by the group-law
coordinates in \SeriesRef{night:P3F.26}.
All three sections are disjoint from \(O\).

On the good root the coordinate map and its punctured inverse are
\[
 t=\sigma^{3k},\quad x=\sigma^{4k}X,\quad y=\sigma^{6k}Y,
 \qquad X=\sigma^{-4k}x,\quad Y=\sigma^{-6k}y.
\]
The rooted equation and section are
\[
 Y^2=X^3-3\sigma^k(\sigma^{3k}-1)X
       +2(\sigma^{3k}-1)(\sigma^{3k}-\tfrac12),
 \qquad G'=(\sigma^{2k},1).
\]
They extend to \(Y^2=X^3+1\), \(G'=(0,1)\).
The tangent \(Y=1\) has triple intersection there, so the
central point has exact order three and \(3G\) is narrow
at the \(IV^*\) fibre.

For \(T=t_{3G}\), the line
\(\operatorname{Hom}(T^*M,M)\) has divisor class
\[
 G-O-(-2G)+(-3G)\sim C_0.
\]
To obtain a vertical representative, let
\(D_0=G-O-(-2G)+(-3G)\). On the generic elliptic fibre it
has degree zero and group sum \(G+2G-3G=0\).
An explicit principal generator is
\[
 f_{\rm ch}(x,y,t)=
 \frac{y-t^2-\frac{16-9t}{6}(x-t^2)}{x-t^2/4}.
\]
The numerator is the chord through \(G,-3G,2G\), with
divisor \(G+(-3G)+2G-3O\); the denominator has divisor
\(2G+(-2G)-2O\). Their quotient therefore has generic
divisor \(D_0\). More explicitly, substituting that chord
in the cubic gives
\(- (x-t^2)(x-t^2/4)(x-x(3G))\).
If \(s_{D_0}\) is the canonical meromorphic divisor section,
the frame change \(s_{D_0}\mapsto s_{D_0}/f_{\rm ch}\)
has inverse multiplication by \(f_{\rm ch}\).
Its divisor on the regular surface is
\(D_0-\operatorname{div}(f_{\rm ch})\), which is vertical.
The Cartier frames absorb the zeros and poles of this same
rational function, so this is the vertical representative
of the original Hom line.

Its component degrees at \(I_2\) are \((-2,2)\),
and those at \(IV^*\) vanish. The kernel of each fibre
intersection matrix is the full-fibre class, so the difference
from \(C_0\) is a pullback line from the base.
Restriction to \(O\) has degree
\(0-(-1)-0+0=1=C_0\cdot O\), fixing that pullback as trivial.
Choose the corresponding nonzero Hom section with divisor \(C_0\).
In local frames write its coefficient at the target point \(p\)
as \(b_0(p)\). On the regular line chart the suspension and inverse are
\[
 (p,v)\longmapsto(p-3G,\lambda b_0(p-3G)v),\qquad
 (p',v')\longmapsto(p'+3G,\lambda^{-1}b_0(p')^{-1}v').
\]
The inverse reads the target coefficient before recovering the source.
The Cartier frames and their reciprocal transition functions are
the specified ones of \SeriesRef{night:P3F.26}.
On the type-II neighbourhood the source and line comparison
with that construction is \((p,v)\mapsto(p,v)\), with the
same inverse; it intertwines the displayed suspension.

Write the full logarithmic source and suspension periods as
\begin{equation}
 u=(2s,s)^t+U_{\rm per}(q),\qquad
 \gamma=(-3s,-s+mv)^t+C_{\rm per}(q),\qquad
 s=\frac{\log q}{2\pi i},\quad v=\frac{\log r}{2\pi i}.
\label{iv:k65:eq:OR.2}
\end{equation}
Here \(U_{\rm per},C_{\rm per}\) are the bounded columns of
the full nonvanishing period factors. Set
\[
 H=-u-\gamma,\quad K=3u+2\gamma,\quad
 D=3U_{\rm per}+2C_{\rm per}.
\]
The inverse integer change is \(u=2H+K\),
\(\gamma=-3H-K\), and both matrices have determinant one.
For components numbered \(1,2\), the complete multipliers are
\[
\begin{aligned}
 \kappa&=e^{-2\pi i(U_{{\rm per},1}+C_{{\rm per},1})},&
 \alpha&=r^{-m}e^{-2\pi i(U_{{\rm per},2}+C_{{\rm per},2})},\\
 g&=e^{2\pi i(3U_{{\rm per},1}+2C_{{\rm per},1})},&
 \eta&=r^{2m}e^{2\pi i(3U_{{\rm per},2}+2C_{{\rm per},2})}.
\end{aligned}
\]
Thus in the physical characters \((Z,V)\),
\begin{equation}
 h:(Z,V,q)\longmapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\longmapsto(gZ,\eta qV,q).
\label{iv:k65:eq:OR.3}
\end{equation}
For \(q\ne0\), their inverses divide by the same complete
coefficients at the recovered \(q\). For integers \(a,b\),
\(h^aB^b\) multiplies \((Z,V)\) by
\((q^a\kappa^ag^b,q^b\alpha^a\eta^b)\).
It sends a fan ray \((i,j,1)\) to \((i+a,j+b,1)\).
On its character rings the pullback of \(Z^{p_1}V^{p_2}q^c\) is
\[
 (\kappa^ag^b)^{p_1}(\alpha^a\eta^b)^{p_2}
       Z^{p_1}V^{p_2}q^{c+ap_1+bp_2}.
\]
Replacing \((a,b)\) by \((-a,-b)\) gives the inverse.
The coefficients are units, and the exponent maps carry each
cone's dual semigroup to that of the translated cone. These
formulas give the extensions through every toric chart and its overlaps.
The physical circle is the positive phase of \(V\), and one
positive \(r\)-turn has windings
\begin{equation}
 (\operatorname{wind}\kappa,\operatorname{wind}\alpha,
   \operatorname{wind}g,\operatorname{wind}\eta)=(0,-m,0,2m).
\label{iv:k65:eq:OR.4}
\end{equation}

In the ordered homology marking of \SeriesRef{night:P3F.26},
put \(\ell_0=(1,-1,0,0)^t\), \(\delta=(0,0,0,1)^t\)
and \(\ell=n\ell_0+d\delta\). The positive-root matrix is
\[
 \Lambda=\begin{pmatrix}1&0&0&0\\-3&-2&1&0\\-3&-3&1&0\\-1&-1&0&1\end{pmatrix},
 \qquad
 \Lambda^{-1}=\begin{pmatrix}1&0&0&0\\0&1&-1&0\\3&3&-2&0\\1&1&-1&1\end{pmatrix}.
\]
They satisfy \(\Lambda^3=1\),
\(\Lambda\ell_0=\ell_0\) and \(\Lambda\delta=\delta\).
With \(\zeta_m=e^{2\pi i/m}\), the affine generator and inverse are
\[
 (\mathbf a,\sigma)\longmapsto
   (\Lambda\mathbf a+\ell/m,\zeta_m\sigma),\qquad
 (\mathbf a',\sigma')\longmapsto
   (\Lambda^{-1}\mathbf a'-\ell/m,\zeta_m^{-1}\sigma').
\]
Here \(\mathbf a\in\mathbb R^4/\mathbb Z^4\).
For the holomorphic period map \(\Pi_\sigma\), the root Lie-cover
arrow satisfies
\(\Upsilon_\sigma\Pi_\sigma=\Pi_{\zeta_m\sigma}\Lambda\).
Thus its full affine arrow is
\((z,\sigma)\mapsto
(\Upsilon_\sigma z+\Pi_{\zeta_m\sigma}\ell/m,\zeta_m\sigma)\).
Its inverse first sets \(\sigma=\zeta_m^{-1}\sigma'\) and then
\(z=\Upsilon_\sigma^{-1}(z'-\Pi_{\sigma'}\ell/m)\).
The \(j\)-th power has first-coordinate displacement \(jn/m\).
For \(0<j<m\) this is nonintegral; the physical \(\delta\)
circle has zero first coordinate. The central action is therefore
free, and the base rotation proves freeness off the central fibre.

The ordinary-to-cap map and inverse on the punctured overlap are
\begin{equation}
 \Phi_r(z,\sigma)=z+\frac{\log\sigma}{2\pi i}\Pi_\sigma\ell,
 \qquad
 \Phi_r^{-1}(z',\sigma)=z'-\frac{\log\sigma}{2\pi i}\Pi_\sigma\ell.
\label{iv:k65:eq:OR.5}
\end{equation}
An integral logarithm change adds the full corresponding period.
The positive root cut adds \(\ell/m\); its fixed line character
is \(e^{2\pi id/m}\). On the source-line cover the cap action
has physical factor \(A_r=r^nA_0\). The scalar parameter occurs
in the suspension column as \(mv\delta\), so one positive
\(r\)-turn changes the overlap by \(n\log t\,\delta/(2\pi i)\).
The endpoint-to-initial closing is therefore multiplication by
\(t^n\), with forward arrow \(t^{-n}=q^n\).
Composing the latter with the period \(B^{-n}\) gives
\begin{equation}
 E_r(Z,V,q)=(g(q,r)^{-n}Z,\eta(q,r)^{-n}V,q),\qquad
 E_r^{-1}(Z,V,q)=(g(q,r)^nZ,\eta(q,r)^nV,q).
\label{iv:k65:eq:OR.6}
\end{equation}
The same period reindexing carries the source, line and cap seams.

For the topology application, the clockwise generator in
\SeriesRef{night:P3F.29} uses the exact dictionary
\[
 (k_F,n_F,d_F)=(k,-n,-d),\qquad
 (k,n,d)=(k_F,-n_F,-d_F).
\]
It is the inverse affine generator just printed. The identity
on representatives and its identity inverse therefore identify
the quotients. Its cap-to-ordinary attachment is
\(z'\mapsto z'-\log\sigma\,\Pi_\sigma\ell/(2\pi i)\),
exactly \(\Phi_r^{-1}\). This carries the full original line,
fixed character, type-II chart and positive parameter loop.
In that supplier's marking the specialization indices are
\((m,k,k,m)\), and its four integral transgressions are
multiplication by \(-n\). Each is invertible over \(\mathbb Z\),
with inverse multiplication by \(-n\). The stated group and
cohomology calculation in \SeriesRef{night:P3F.29} consequently
gives a simply connected integral homology six-sphere.

The two fan models have the common blowup in
\cref{night:P3F.35}. For either contraction \(q_\pm\), with
exceptional inclusion \(i\) and ruling \(p_\pm\), its integral
cohomology map and inverse are
\[
 (a,b)\longmapsto q_\pm^*a+i_*p_\pm^*b,
 \qquad
 \xi\longmapsto
 \bigl((q_\pm)_*\xi,
 (p_\pm)_*i^*(q_\pm^*(q_\pm)_*\xi-\xi)\bigr).
\]
The ruling integral of the exceptional normal class is \(-1\),
so these maps split the added degree-two and degree-four
summands integrally. The common complement and the simply
connected normal sphere and disc bundles give the same
fundamental group under both contractions. Thus both fans are
simply connected integral homology six-spheres. The smooth
identification supplied by \SeriesRef{night:P3F.26}, using
\(\Theta_6=0\), gives the standard smooth \(S^6\) in each case.

\item\label{iv:k65:part:positive-index}
\textit{The positive-fan characteristic integer.}
Apply the source, page and normal construction of
\cref{night:P3K.34} with the dictionary
\[
 (\nu,m,d,\mathcal M,\mathcal D)=(n,m,d,M,D).
\]
Its inverse reads \((n,m,d,M,D)=(\nu,m,d,\mathcal M,\mathcal D)\).
The ordinary source and physical-line map is
\((q,Z,V)\mapsto(q,Z,V)\), with the same inverse.
To verify the full periods, the four units in that construction
are related to \eqref{iv:k65:eq:OR.3} by
\[
\begin{aligned}
 a_{\rm un}&=g\kappa^2,& b_{\rm un}&=\eta\alpha^2,\\
 c_{\rm un}&=g^{-1}\kappa^{-3},&
 d_0&=r^{-m}\eta^{-1}\alpha^{-3}.
\end{aligned}
\]
The reciprocal dictionary is
\[
 \kappa=(a_{\rm un}c_{\rm un})^{-1},\quad
 \alpha=r^{-m}(b_{\rm un}d_0)^{-1},\quad
 g=a_{\rm un}^3c_{\rm un}^2,\quad
 \eta=r^{2m}b_{\rm un}^3d_0^2.
\]
These equalities are the full exponentials of the period change
and inverse in \eqref{iv:k65:eq:OR.2}, with their chosen logarithms
and constants. The rooted source, \(\ell\), and the two arrows
\eqref{iv:k65:eq:OR.5} are the identical rooted source, vector,
overlap and inverse in \cref{iv:k34:part:source-cap}.
The type-II source-line comparison is also the identity.

In the positive normal charts use
\[
 (Z,\eth,\mho)=(Z,q/V,V/Z),\qquad
 (Z',\eth',\mho')=(Z^{-1},Z\eth,Z\mho).
\]
On the character torus the first inverse is
\(q=Z\eth\mho,V=Z\mho\); the normal-chart overlap has inverse
\((Z,\eth,\mho)=((Z')^{-1},Z'\eth',Z'\mho')\).
The polynomial normal charts include zero normal coordinates.
A full bounded coefficient map \((Z,V)\mapsto(fZ,hV)\)
acts as
\[
 (Z,\eth,\mho)\longmapsto
       (fZ,h^{-1}\eth,hf^{-1}\mho).
\]
Its inverse replaces \(f,h\) by their reciprocals at the
same \(q=Z\eth\mho\). The second chart follows by the displayed
overlap. The quaternion coordinate and inverse in
\eqref{iv:k34:eq:normal-quaternion} are
\[
 q_H=(1+jZ)(\eth+j\overline\mho),\qquad
 \eth+j\overline\mho=(1+jZ)^{-1}q_H.
\]
Physical phase \(e^{i\phi}\) acts as \(q_H\mapsto q_He^{-i\phi}\).
Thus the identity on these full charts identifies the physical
circle, its normal frame and the complex orientation.

The ordinary and cusp origins on the logarithmic cover are
\[
 \xi_{\rm ord}=z-\frac{nsD}{2m}-\frac{ns^2}{4m}\delta-nsv\delta,
 \qquad
 \xi_{\rm cusp}=z+nvD+nmv(v-1)\delta.
\]
Their coordinate change adds \(\xi_{\rm cusp}-\xi_{\rm ord}\),
and its inverse subtracts the same full vector.
For a real parameter increment \(\theta\), its change is
\[
 n\theta K+nm\theta(\theta-1)\delta.
\]
The full moving-period map is
\(\Pi_{v+\theta}\Pi_v^{-1}\), with inverse
\(\Pi_v\Pi_{v+\theta}^{-1}\), as in
\eqref{iv:k34:eq:moving-period-map}.
It retains the suspension coefficient
\(e^{2\pi im\theta y_B}\) at source suspension coordinate \(y_B\).
The two bounded forward coefficients are
\[
 e^{-2\pi in\theta D_1(q)},\qquad
 e^{-2\pi in\{\theta(D_2(q)+2mv)+m\theta(\theta-1)\}},
\]
with reciprocal inverse. They are exactly
\eqref{iv:k34:eq:OC.5}; their full Cox extensions and finite-cap
seam are \eqref{iv:k34:eq:OC.6} and \eqref{iv:k34:eq:origin-cap-seam}.
At one turn they give \(q^nB^{-n}\), the endpoint
\eqref{iv:k65:eq:OR.6}. This identifies the closed source, line,
cap and parameter product used in the characteristic calculation.

First take \(n=1,d=0\). The page embedding is the one in
\cref{iv:k34:part:source-page,iv:k34:part:based-page-thimbles} of \cref{iv:correction:P3K.34}.
Its graph \(h_j=\lceil j/2\rceil\), degree pair \((-1,+1)\),
full node charts, disjoint contracting shells and reciprocal
annular reparametrizations identify the original line through
both \(I_2\) components. The degree-\(3k\) page cover and
its full root units are \eqref{iv:k34:eq:page-cover}.
The compact-page computation \eqref{iv:k34:eq:OC.21} gives
\begin{equation}
 \chi(\mathcal O)=k,\qquad \sigma=-8k,\qquad
 M_{\rm rel}^2=-2k,\qquad p_{\rm rel}=-24k.
\label{iv:k65:eq:OR.7}
\end{equation}

Use the meridian-one line \(U=M^*\) and the based normal map
\(\mathfrak B\) of
\cref{iv:k34:part:meridian-cochain-application} of \cref{iv:correction:P3K.34}.
It first carries the finite data to \((-1,-4k)\), then applies
the full fixed-sign character map to the character-zero supplying page.
Its normal arrow in the first Cox chart, with the full nonzero
products \(\mathfrak a,\mathfrak f\) of
\eqref{iv:k34:eq:matched-ball-map}, is
\[
 (c_0,c_1)\longmapsto
 ((\mathfrak a/\mathfrak f)c_1,\mathfrak f c_0),\qquad
 (c'_0,c'_1)\longmapsto
 (c'_1/\mathfrak f,(\mathfrak f/\mathfrak a)c'_0).
\]
The second chart and matched-cap extensions are the full reciprocal
squares of \eqref{iv:k34:eq:matched-family-clutch}.
Transporting the metric by these inverses reverses the real quotient
height and preserves the complex product. The line pairing there
gives \(S(\mathfrak B)^*U_F=U^{-1}\); the vertical Euler class
pulls back with sign \(-1\). In
\(e_v=2c_1(U)-\pi^*b\), the injective pullback \(\pi^*\)
therefore gives \(\mathfrak B^*b_F=-b\).
Its injectivity follows from
\(\pi_*(c_1(U)\pi^*a)=a\), since the oriented fibre has
\(\pi_*c_1(U)=1\).

The component calculation of that meridian proof precedes the cap
calculation: the graph class has value zero on both \(I_2\)
components, whereas the physical dual has the source values fixed
by \((-1,+1)\). Its matched sphere bounds the explicitly mapped
ball after inward push, so its meridian value is zero; the projected
normal section has its single zero of Euler index \(-1\).
Consequently the matched-sphere \(b\)-value is \(1\), and the
raw cap-minus-even-thimble coefficient is \(-1\).
These statements use the full source/line and normal maps just
identified, including their cap inverses.

The receiving handle cochain has old entries twice
\[
 (0,0,0,0,1,0,1,1,0,1,0,0)
\]
in each block and cap entry \(-1\).
The signed chain map to the supplier is
\((a_f,c)\mapsto(a_f,-c)\), with the same inverse, as in
\cref{iv:k34:part:meridian-cochain-application} of \cref{iv:correction:P3K.34}.
The full boundary dictionary sends \(H,K\) to \(-H_F,-K_F\),
so it preserves the oriented torus. Since
\(\mathfrak B^*b_F=-b\), the supplying torus value \(+2m\)
becomes the receiving value \(-2m\).

The integral boundary map \(\partial\), pairing \(\Theta\)
and primitive rim \(R\) in the same proof give
\[
 H_2(\bar X;\mathbb Z)=\ker\partial/\mathbb ZR.
\]
The explicit quotient map and inverse are
\[
 [c]\longmapsto c+c_4R\ \in\{c\in\ker\partial:c_4=0\},
 \qquad c\longmapsto[c],\qquad R_4=-1.
\]
Write \(\mathbf b\) for the cochain column just displayed.
In block \(j=0,\ldots,k-1\), the integral dual column is
\[
 c_{{\rm PD},j}=(-6j,6j-1,-1,-1,-6j-2,6j+1,-1,-1,
                  -6j-4,6j+3,-1,-1),\qquad
 c_{{\rm PD},{\rm cap}}=6k.
\]
Each block has boundary \(-6e_1\) and cochain value \(-2\).
The accumulated boundary before block \(j\) is \(-6je_1\).
With \(v_i\) the columns of \(\partial\), the entries of
\(\Theta^tc_{\rm PD}\) in that block are
\[
 -c_{{\rm PD},i}-\det\left(v_i,\sum_{h<i}c_{{\rm PD},h}v_h\right)
       =\mathbf b_i+v_{i,1}.
\]
The cap boundary cancels \(-6ke_1\); its pairing equation is
\(0=-1+1\). Thus
\(\partial c_{\rm PD}=0\) and
\(\Theta^tc_{\rm PD}=\mathbf b+\partial^t(1,0)^t\).
On every closed column the last summand vanishes. Both this
pairing and the cochain vanish on the primitive rim, so the
identity on these ordered coordinates and its inverse carry the
integral Poincar\'e dual through the quotient. Hence
\(\langle b^2,[\bar X]\rangle=-2k-6k=-8k\).
The tangent and two-cap maps in \cref{iv:k34:part:cap-comparison} of \cref{iv:correction:P3K.34}
give \(\langle p_1(T\bar X),[\bar X]\rangle=-24k\), and
\eqref{iv:k34:eq:normal-zero} gives
\(\langle p_1(\bar\nu),[\bar X]\rangle=0\).

For the oriented normal sphere bundle \(\pi:B_\nu\to\bar X\),
put \(x=c_1(U)\). The full stable tangent map and its inverse
are \eqref{iv:k34:eq:physical-stable-tangent}.
They identify \(T_{\rm vert}\oplus\mathbb R\) with
\(\pi^*\bar\nu\), so \(e_v^2=\pi^*p_1(\bar\nu)\).
Expanding \(e_v=2x-\pi^*b\) and using \(\pi_*x=1\) gives
\(4(\pi_*x^2-b)=0\). The displayed rim quotient is free;
integral Poincar\'e duality
\(a\mapsto a\cap[\bar X]\) identifies it with
\(H^2(\bar X;\mathbb Z)\), as in the supplying sphere-bundle proof.
Thus multiplication by four is injective and \(\pi_*x^2=b\).
Multiplication of the quadratic identity by \(x\) gives
\[
 4\pi_*x^3-3b^2=p_1(\bar\nu),\qquad
 p_1(TB_\nu)=\pi^*(p_1(T\bar X)+p_1(\bar\nu)).
\]
Hence \((k_U,\ell_U)=(-6k,-24k)\).
The Hermitian arrow
\(v\mapsto\langle v,-\rangle/\langle v,v\rangle\)
has inverse the Riesz vector divided by its squared norm;
in coefficient frames these are \(ze\mapsto z^{-1}e^*\)
and \(z'e^*\mapsto(z')^{-1}e\).
Together with the spinor maps
\(Q(a,b)=(\bar b,-\bar a)\),
\(Q^{-1}(a,b)=(-\bar b,\bar a)\), these are the full
physical/dual cap and inverse-clutch comparison of
\cref{night:P3K.68}. Thus
\begin{equation}
 (k_M,\ell_M)=(6k,24k),\qquad
 A_{U,+}=0,\qquad A_{M,+}=-A_{U,+}=0.
\label{iv:k65:eq:OR.8}
\end{equation}

For every fixed character \(d\), use the full line maps in
\eqref{iv:k34:eq:character-line}. In its source coordinates
\(\sigma=u(\zeta)\zeta\), their coefficients from character
\(d\) to zero are \(\zeta^d\) outside and \(u^{-d}\) inside;
their inverses are \(\zeta^{-d}\) and \(u^d\).
The identity \(\zeta^d\sigma^{-d}=u^{-d}\) is the full overlap
square. The stated outside chart excludes \(\zeta=0\), while
\(u\ne0\) on the whole inside disc.
The coordinate overlap \(V_{d,\rm out}=\sigma^{-d}V_{d,\rm in}\)
has frame overlap \(e_{d,\rm in}=\sigma^{-d}e_{d,\rm out}\),
with reciprocal \(e_{d,\rm out}=\sigma^de_{d,\rm in}\).
Thus the carried page line is
\(N_d=\mathcal O(G'_m-O'_m+dF_0)\), in the positive-root
convention of \cref{iv:k34:part:page-pairing} of \cref{iv:correction:P3K.34}.
The clockwise character in \SeriesRef{night:P3F.32} is \(-d\),
the inverse dictionary to the present \(d\).
The accompanying orbit map adds
\(d\digamma\log|\sigma|\) to the exterior log norm and is
the identity in the cap; its inverse subtracts the same function.
Its derivative and inverse are the triangular matrices
\eqref{iv:k34:eq:character-derivative}, of determinant one.
The full positive factors and torus character extension in
\cref{iv:k34:part:cap-character} carry the physical line,
normal spheres and boundary trivializations, fixing the parameter.
They preserve \(x,b\), the oriented cycles and their pairings.

For the norm sign use the full source inversion
\eqref{iv:k34:eq:cap-inversion-line} and \eqref{iv:k34:eq:cap-inversion-torus}:
\[
 a s_D(p)\longmapsto(a(x(p)-t^2))^{-1}s_D(-p),\qquad
 (q,Z,V)\longmapsto(q,f_1(q)^2/Z,f_2(q)^2/V).
\]
The reciprocal Cartier factors give the same map as its inverse.
Its root map is \(-I\), carrying \((n,d)\) to \((-n,-d)\)
and \(t^n\) to \(t^{-n}\) over the same positive parameter loop.
On the image normal problem its full derivative reverses normal
orientation, and its anti-equivariant line pairing pulls the
meridian class to \(-x\). The sphere-bundle fundamental class
also changes sign. Each of \(x^3\) and \(p_1(TB_\nu)x\) changes
sign, so both integer pairings are preserved.
Composing with the character maps treats either sign at every
fixed integer \(d\). Finally \eqref{iv:k68:eq:PL.3} carries
the computed physical integer to the oriented sphere class.
This proves the positive-fan entry of \eqref{iv:k65:eq:OR.1}
for the full original family and its prescribed closing.

\item\label{iv:k65:part:closed-star}
\textit{The closed native product and its double.}
Fix the positive parameter circle
\(r(\tau)=e^{2\pi i(v_0+\tau)}\), \(0\le\tau\le1\),
in the common disc of the statement. Use the full logarithms
specified by \eqref{iv:k65:eq:OR.2} and \eqref{iv:k65:eq:OR.3}:
\[
 \log g=2\pi iD_1(q),\qquad
 \log\eta=2\pi i\{D_2(q)+2m(v_0+\tau)\}.
\]
They are holomorphic in \(q\) and smooth on this cut circle.
Let \(\chi(\tau)\) be zero and one on the initial and terminal
collars, respectively. Define
\begin{equation}
 \begin{gathered}
 C_\tau(Z,V,q)=(A_\tau Z,D_\tau V,q),\qquad
 A_\tau=e^{n\chi\log g},\quad
 D_\tau=e^{n\chi\log\eta},\\
 C_\tau^{-1}(Z',V',q)
       =(A_\tau^{-1}Z',D_\tau^{-1}V',q).
 \end{gathered}
 \label{iv:k65:eq:OR.9}
\end{equation}
All coefficients in an arrow and its inverse are evaluated at
the same \(q\). The full periods \(h,B\) of
\eqref{iv:k65:eq:OR.3} also preserve \(q\) and multiply \(Z,V\)
by scalar functions of \(q\). Their compositions with \(C_\tau\)
therefore commute, as do the physical scalar circle and its inverse.
For the forward endpoint \(E_r\) of \eqref{iv:k65:eq:OR.6},
\[
 C_{\rm end}E_r=C_{\rm start}=1.
\]
This identity holds on the whole protected collars, including
every derivative, because \(\chi\) is constant there.

In the first vertex chart put
\(a=q/(ZV), b=Z,c=V\) on the character torus; its inverse is
\((q,Z,V)=(abc,b,c)\). The polynomial chart includes the
zero coordinate strata. The two vertex arrows are
\[
 (a,b,c)\longmapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u_0,v_0,w_0)\longmapsto(ADu_0,D^{-1}v_0,A^{-1}w_0),
\]
where \(A=A_\tau,D=D_\tau\). Replace \(A,D\) by their
reciprocals for both inverses. They preserve
\(q=abc=u_0v_0w_0\), so the full nonzero coefficient functions
and their reciprocals extend on these polynomial charts.
The three pairs of vertex charts have transitions
\begin{equation}
\begin{array}{c|ccc}
 &u_0&v_0&w_0\\ \hline
 C_0&\kappa\alpha bc&\alpha^{-1}ab&\kappa^{-1}b^{-1}\\
 C_1&g\eta bc&\eta^{-1}c^{-1}&g^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}
\label{iv:k65:eq:OR.10}
\end{equation}
On the character torus the \(C_2\) target coordinates are
\((ZV/q,q/V,q/Z)\). Substitution of the full period \(h\)
gives the \(C_0\) row, and substitution of \(B\) gives the
\(C_1\) row. Thus these are the period-identified source charts.
Their inverse arrows on the corresponding overlaps are
\[
\begin{array}{c|ccc}
 &a&b&c\\ \hline
 C_0&\alpha\kappa v_0w_0&(\kappa w_0)^{-1}&u_0w_0/\alpha\\
 C_1&g\eta v_0w_0&u_0v_0/g&(\eta v_0)^{-1}\\
 C_2&u_0^{-1}&u_0v_0&u_0w_0.
\end{array}
\]
For \(C_0,C_1,C_2\) the first-chart overlap requires,
respectively, \(b\ne0,c\ne0,a\ne0\); the inverse requires
\(w_0\ne0,v_0\ne0,u_0\ne0\). Substitution in each row
recovers all three coordinates and \(q\), with its full units.
Substitution of the first vertex arrow into each forward row
gives exactly the second vertex arrow. Thus both transition
squares and their reciprocal squares commute. The windings
\eqref{iv:k65:eq:OR.4} retain their full coefficients.
In particular the \(C_2\) transition is
\((z,c_0,c_1)\mapsto(z^{-1},zc_0,zc_1)\), with the same
formula in reciprocal coordinates. These two charts and
\eqref{iv:k65:eq:OR.9} give a closed product on that native star,
including its source coordinate, physical line and boundary collar.
Choose a small rounded closed tube \(T\) in this fixed two-chart
star product. In the fibre over \(\tau\) use \(C_\tau^{-1}(T)\).
The seam equation identifies these tubes at the ends, and their
boundaries have the reciprocal product
\(C_\tau^{-1}:\partial T\to\partial C_\tau^{-1}(T)\).
Transporting the metric by this map retains its full unit moduli.

For the double cover use a circle coordinate \(s\) modulo two
and projection \(s\mapsto s\bmod1\). On sheet \(j=0,1\),
write \(s=j+\tau\); the local inverse of the projection is
\(\tau\mapsto j+\tau\). The pulled-back product and inverse are
\begin{equation}
 C^{(2)}_{j+\tau}=C_\tau E_{r(\tau)}^{-j},\qquad
 (C^{(2)}_{j+\tau})^{-1}=E_{r(\tau)}^jC_\tau^{-1}.
\label{iv:k65:eq:OR.11}
\end{equation}
At the middle seam both product maps are \(E^{-1}\); at the
final seam the map is \(E^{-2}\) and cancels the doubled
forward endpoint after the period reindexing \(B^{-2n}\).
The protected-collar identities above give these seam identities
with all derivatives. On both sheets the full finite attachment
and its inverse are \(\Phi_{r(\tau)}\) and
\(\Phi_{r(\tau)}^{-1}\) from \eqref{iv:k65:eq:OR.5}; their
source, root, character and closing are pulled back by the same
local parameter maps. This is the pullback of the complete compact family.

On the complement of these tube interiors choose a smooth horizontal
field \(H_0\) over the single parameter circle, projecting to
\(\partial_\tau\).
On the boundary collar the displayed product \(P_\tau\) prescribes
\[
 H_1=\partial_\tau-(d_xP_\tau)^{-1}\partial_\tau P_\tau.
\]
Its flow keeps the product coordinate fixed. The difference
\(H_1-H_0\) is vertical. For a collar cutoff \(\beta\) equal
to one near the boundary and zero outside a slightly larger
collar, put \(H=H_0+\beta(H_1-H_0)\), extending the cutoff
term by zero. It is a global horizontal field with the required
boundary product. Compactness gives its flow for the full turn;
the backward flow is its inverse. Two such choices are joined
by their affine interpolation, whose flows give an isotopy
fixed in the boundary product. Let \(f\) be its relative return.
The literal pullback field on the double makes the same transport
on each sheet, with the seam maps in \eqref{iv:k65:eq:OR.11}.
Its relative return is consequently the composition \(f\circ f\).

\Needspace{8\baselineskip}
\item\label{iv:k65:part:ordinary-product}
\textit{The ordinary doubled product and its trace degrees.}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Use the double of \eqref{iv:k65:eq:OR.11} with angular
coordinate \(\theta=\pi s\) modulo \(2\pi\), whose inverse
is \(s=\theta/\pi\) modulo two. Thus
\(r=r_0e^{2i\theta}\). Subscript \({\rm ref}\) means
evaluation at \(\theta=0\), at the same source \(q\).
The complete periods \eqref{iv:k65:eq:OR.3} give
\[
 \frac{\kappa}{\kappa_{\rm ref}}=1,\qquad
 \frac{g}{g_{\rm ref}}=1,\qquad
 \frac{\alpha}{\alpha_{\rm ref}}=e^{-2im\theta},\qquad
 \frac{\eta}{\eta_{\rm ref}}=e^{4im\theta}.
\]
These are identities of the full functions: their bounded
\(q\)-dependent factors cancel at the same \(q\).
Set
\begin{equation}
 t_0=2m,\qquad(l_0,l_1,l_2)=(6m,0,4m).
\label{iv:k65:eq:OR.12}
\end{equation}

Keep the first vertex coordinates. At the second use
\[
 \mathcal V_\theta(u_0,v_0,w_0)
       =(u_0,\eta(q,\theta)v_0,\kappa(q,\theta)w_0),
 \qquad q=u_0v_0w_0.
\]
Its coordinate product is
\(\psi_\theta(q)=q\kappa(q,\theta)\eta(q,\theta)\).
The derivative \(\psi_\theta'(0)=\kappa(0,\theta)\eta(0,\theta)\)
is nonzero. On the compact parameter circle its modulus has
a positive minimum \(c_{\rm inv}\). Restrict the source disc until
\(|\psi_\theta'(q)-\psi_\theta'(0)|<c_{\rm inv}/2\) uniformly.
Integration on the segment joining two source points proves
injectivity there. The inverse function theorem and compactness
give a common smaller target disc. On these discs the inverse
function \(\psi_\theta^{-1}\) is the branch with value zero
at zero. It obeys the composition identities
\(\psi_\theta\circ\psi_\theta^{-1}=\operatorname{id}\) and
\(\psi_\theta^{-1}\circ\psi_\theta=\operatorname{id}\).
The full period ratios also give
\[
 \psi_\theta(q)=e^{4im\theta}\psi_{\rm ref}(q),\qquad
 \psi_\theta^{-1}(w)=\psi_{\rm ref}^{-1}(e^{-4im\theta}w).
\]
The full vertex inverse, with reciprocal line coefficients, is
\[
 q=\psi_\theta^{-1}(u_0v'_0w'_0),\qquad
 (u_0,v'_0,w'_0)\longmapsto
       (u_0,v'_0/\eta(q,\theta),w'_0/\kappa(q,\theta)).
\]
The based vertex comparison is
\(\mathcal V_{\rm ref}^{-1}\mathcal V_\theta\), with
inverse \(\mathcal V_\theta^{-1}\mathcal V_{\rm ref}\).
These maps commute with the physical circle, since their full
coefficients depend on its invariant source height.

The ordered tangent and normal coordinates in
\eqref{iv:k65:eq:OR.10} are
\[
\begin{array}{c|c|c|c}
 &z&\text{first normal pair}&\text{second normal pair}\\ \hline
 C_0&b&(a,c)&(\eta v_0,u_0)\\
 C_1&c&(a,b)&(\kappa w_0,u_0)\\
 C_2&a&(b,c)&(\eta v_0,\kappa w_0).
\end{array}
\]
The second tangent coordinate is \(z^{-1}\). Substitution
in each full row gives the normal derivative \(z\mathsf D_i\),
where the following coefficients are evaluated at \(q=0\):
\[
 \mathsf D_0=\operatorname{diag}(\eta/\alpha,\kappa\alpha),\quad
 \mathsf D_1=\operatorname{diag}(\kappa/g,g\eta),\quad
 \mathsf D_2=\operatorname{diag}(\eta,\kappa).
\]
The inverse normal arrow uses \(z^{-1}\mathsf D_i^{-1}\)
at the recovered first coordinate. The full period identities
give, entry by entry,
\[
 (\mathsf D_i^{\rm ref})^{-1}\mathsf D_i(\theta)
   =\operatorname{diag}(e^{il_i\theta},e^{i(2t_0-l_i)\theta}).
\]
Thus the determinant winding is \(2t_0=4m\), and the
first windings are exactly \eqref{iv:k65:eq:OR.12}.
After extracting these angular factors, each based remaining
factor is one and its based logarithm is zero. The full
reference units and their \(q\)-dependence remain in
\(\mathcal V_\theta\) and the transition germs below.

\item Use the radial function \(\vartheta\) of
\eqref{iv:k48:eq:radial-function}, which is zero and \(\pi/2\)
on the protected radial collars and has positive derivative
between them. For an integer \(a\), put
\[
 p_a(t_{\rm rad},\theta)=
 \sin\vartheta(t_{\rm rad})e^{ia\theta}+j\cos\vartheta(t_{\rm rad}),
 \qquad H_a=p_a(t_{\rm rad},\theta)p_a(t_{\rm rad},0)^{-1}.
\]
Both factors are unit quaternions. The inverse is
\(H_a^{-1}=p_a(t_{\rm rad},0)p_a(t_{\rm rad},\theta)^{-1}\).
The radial endpoints are \(1,e^{ia\theta}\), and both
parameter endpoints are one. In the ordered normal coordinates
put \(Q=n_0+j\overline{n_1}\). In real coordinates this is
\[
 (x_0+iy_0,x_1+iy_1)\longmapsto x_0+iy_0+jx_1+ky_1;
\]
coefficient extraction is its inverse and preserves the complex
normal orientation. Define
\begin{equation}
 \mathcal K_i(Q)=H_{t_0}QH_{l_i-t_0},\qquad
 \mathcal K_i^{-1}(Q')=H_{t_0}^{-1}Q'H_{l_i-t_0}^{-1}.
\label{iv:k65:eq:OR.13}
\end{equation}
Left and right phases \(e^{ix},e^{iy}\) give complex normal
factors \((e^{i(x+y)},e^{i(x-y)})\). Consequently
\[
 \mathcal K_i(0,\theta)=I,\qquad
 \mathsf D_i^{\rm ref}\mathcal K_i(1,\theta)=\mathsf D_i(\theta),
 \qquad \mathcal K_i(t_{\rm rad},0)=\mathcal K_i(t_{\rm rad},2\pi)=I.
\]
On each curve tube use the invariant radius
\(t_{\rm rad}(|z|)=2\vartheta(|z|^2/(1+|z|^2))/\pi\) and the map
\((z,Q)\mapsto(z,\mathcal K_i(t_{\rm rad}(|z|),\theta)Q)\), with
inverse given by \(\mathcal K_i^{-1}\).
The endpoint equation, multiplied by \(z\), glues these
maps to both based vertex maps in the ordered normal directions.

Apply the full germ construction of \hyperref[iv:k48:part:gluing]{the plumbing-product gluing paragraph} of \cref{night:P3K.48}.
Here is the passage to the full transition germs.
For a germ \(F\) preserving its zero section, set
\(R_t(z,n)=(z,tn)\) and
\(F_t=R_t^{-1}FR_t\) for \(t>0\); its inverse is
\(R_t^{-1}F^{-1}R_t\). At zero the full smooth limit is
\((z,n)\mapsto(f(z),M(z)n)\), where \(f\) is the source
restriction and \(M\) its normal derivative. Its inverse is
\((z',n')\mapsto(f^{-1}(z'),M(f^{-1}(z'))^{-1}n')\).
The full inverse rows of \eqref{iv:k65:eq:OR.10} and
\(\mathcal V_\theta^{-1}\) supply these inverse germs.
Compactness of the parameter circle and the three closed curve
segments gives one common small tube for this isotopy.

Multiply the velocity \((\partial_tF_t)F_t^{-1}\) by
protected collar cutoffs and integrate; backward integration
gives the inverse. Use moduli-dependent cutoffs, so these flows
commute with the original physical circle. Their supports in
the three curve interiors are disjoint, and their prescribed
vertex collars agree with the same full vertex maps.
This is the germ-gluing construction in
\hyperref[iv:k48:part:gluing]{the plumbing-product gluing paragraph} of \cref{night:P3K.48}, applied to the displayed germs
and inverses. Denote its full linearization by \(\Lambda_\theta\).
The normal product just glued gives the full product and inverse
\[
 \Lambda_{\rm ref}^{-1}\mathcal K_\theta\Lambda_\theta,
 \qquad
 \Lambda_\theta^{-1}\mathcal K_\theta^{-1}\Lambda_{\rm ref}.
\]
They are periodic and based. Transport the rounded boundary
by these maps. The vertex maps have positive real determinant,
the curve maps preserve the complex orientations, and the
normal maps are products of unit quaternion multiplications.
The full isotopies therefore preserve the six-dimensional
orientation and supply the stated ordinary plumbing product.

\item The physical weights of the first vertex are
\((-1,0,1)\), as follows from \((a,b,c)=(q/(ZV),Z,V)\).
In the ordered tangent and normal coordinates above this gives
\[
\begin{gathered}
w=(0,1,-1),\\
 d=(-2,-1,-1),\\
(\text{normal weights})=((-w_i+d_i)/2,(-w_i-d_i)/2).
\end{gathered}
\]
In particular \(w_i\) and \(d_i\) have the same parity.
Write \(A_H=H_{t_0}\), \(B_{H,i}=H_{l_i-t_0}\).
The physical normal action in the ordinary product is
\begin{equation}
 Q\longmapsto
 (A_He^{-iw_i\phi/2}A_H^{-1})Q
       (B_{H,i}^{-1}e^{id_i\phi/2}B_{H,i}).
\label{iv:k65:eq:OR.14}
\end{equation}
Its inverse replaces \(\phi\) by \(-\phi\).
The full germ linearizations above commute with the original
circle, so conjugating by their reciprocals carries this
formula to the full source family.

In the reference normal bundle replace the second normal pair
\(n'\) by \((\mathsf D_i^{\rm ref})^{-1}n'\), with inverse
multiplication by \(\mathsf D_i^{\rm ref}\). The transition
becomes \(n'_{\rm nat}=zn\). These constant complex diagonal
maps commute with the physical circle; transport the metric
through them. In these native frames use
\[
 q_H=(1+jz)Q=(z'+j)Q',\qquad z'=z^{-1},\quad Q'=zQ.
\]
The equality follows by multiplication; left division by
\(1+jz\) or \(z'+j\) gives the two inverses.
Put \(U_H(z)=(1+jz)/\sqrt{1+|z|^2}\), and use
\(\widehat Q=\sqrt{1+|z|^2}Q\), with reciprocal positive
factor. Then \(q_H=U_H(z)\widehat Q\).
For \(z_\phi=e^{iw_i\phi}z\), the full normal operator is
\[
 \mathcal A_i(\phi)=
 U_H(z_\phi)\mathcal K_i R_i(\phi)\mathcal K_i^{-1}U_H(z)^{-1},
\]
where \(R_i(\phi)(Q)=e^{-iw_i\phi/2}Qe^{id_i\phi/2}\).
The inverse is
\(U_H(z)\mathcal K_iR_i(-\phi)\mathcal K_i^{-1}U_H(z_\phi)^{-1}\).
The invariant radius gives both occurrences of \(\mathcal K_i\)
the same argument. For any full normal operator \(M\) here,
its unit-sphere map is \(N(M)(q_H)=Mq_H/\|Mq_H\|\),
with inverse \(N(M^{-1})\) by positive homogeneity.
These are the sphere maps with the transported normal metrics.

On the positive radial path \(z=\tan\omega\), write
\(U_H=\cos\omega+j\sin\omega\) and
\(E_i=e^{iw_i\phi/2}\). The identity
\(U_H(z_\phi)=E_i^{-1}U_HE_i\) gives at \(q_H=1\)
the trace
\begin{equation}
 E_i^{-1}U_HE_i A_HE_i^{-1}A_H^{-1}U_H^{-1}
                 B_{H,i}^{-1}e^{id_i\phi/2}B_{H,i}.
\label{iv:k65:eq:OR.15}
\end{equation}
Use the full axis calculation of \cref{iv:k55:eq:quaternion-expansion,iv:k55:eq:axis-derivatives}.
For the factors used here, the inverse images of \(-i\)
under \(H_aiH_a^{-1}\) have
\(\vartheta=\pi/4\), \(e^{ia\theta}=-1\).
There are \(|a|\) of them, and their derivatives are
\[
 \partial_{t_{\rm rad}}(H_aiH_a^{-1})=4\vartheta'(t_{\rm rad})k,\qquad
 \partial_\theta(H_aiH_a^{-1})=-aj.
\]
The outward tangent basis at \(-i\) is \((k,j)\).
Since \(\vartheta'>0\), the degree is \(-a\).
For \(H_a^{-1}iH_a\) the first derivative changes sign,
giving degree \(a\). These are also the explicit local
identities of \eqref{iv:k55:eq:axis-derivatives}.
Thus the left axis \(A_HiA_H^{-1}\) has degree \(-t_0\)
and the right axis \(B_{H,i}^{-1}iB_{H,i}\) has degree
\(l_i-t_0\). Conjugating an axis by \(U_H\) preserves
this degree through \(\cos(t\omega)+j\sin(t\omega)\),
whose inverse changes the sign of its imaginary part.
The collapsed radial ends stay parameter-independent.
The axis \(U_HiU_H^{-1}\) itself has degree zero.

For an axis of degree \(e\) and angle \(c\phi/2\), the
normalized quaternion volume
\((2\pi^2)^{-1}\sin^2 t\,dt\wedge\omega_{S^2}\)
has integral \(ce\), with \(\int\omega_{S^2}=4\pi\).
Apply this to the four factors in \eqref{iv:k65:eq:OR.15}.
The product identity \eqref{iv:k48:eq:OP.21} has boundary
form \((8\pi^2)^{-1}\operatorname{tr}(g^{-1}dg\wedge dh\,h^{-1})\).
Its pullback vanishes on the
radial faces, where the factors have no parameter dependence,
and on the angle faces, where their values are constant
central signs. The two parameter faces cancel.
The two degree-zero axes contribute zero; the other two
give \(t_0w_i\) and \(d_i(l_i-t_0)\).

Apply \hyperref[iv:k52:part:derivative-prism]{the derivative-prism paragraph} and \hyperref[iv:k52:part:local-frames]{the local-frame paragraph} of \cref{night:P3K.52}
to the actual angular factors
\[
 a=A_He^{-iw_i\phi/2}A_H^{-1},\qquad
 b=B_{H,i}^{-1}e^{id_i\phi/2}B_{H,i},
\]
where \(A_H=H_{t_0}\), \(B_{H,i}=H_{l_i-t_0}\), \(t_0=2m\).
For \(Q=n_0+j\overline{n_1}\), put
\[
 J=D(z\mapsto e^{iw_i\phi}z),\quad M=L_aR_b,\quad
 B(v)=(D_zM)(v)Q.
\]
The full derivative at \((z,\tau Q)\) is
\[
 G_\tau=\begin{pmatrix}J&0&0\\\tau B&M&0\\0&0&1\end{pmatrix},\qquad
 G_\tau^{-1}=\begin{pmatrix}
 J^{-1}&0&0\\-\tau M^{-1}BJ^{-1}&M^{-1}&0\\0&0&1
 \end{pmatrix},\quad 0\le\tau\le1.
\]
Thus it contracts through invertible matrices to
\(\operatorname{diag}(J,L_aR_b,1)\). The full preceding germ
maps carry this homotopy with the actual units, metric and collars.
For the Hopf frame \(q_H=(1+jz)Q\), let \(S(z)=L_{1+jz}\).
Its full source-normal derivative has diagonal blocks \(I_2,S\)
and lower block \((D_zS)(\cdot)Q\); its inverse lower block is
\(-S^{-1}(D_zS)(\cdot)Q\), evaluated at the recovered point.
The second chart has \(S'(z')=L_{z'+j}\), and the overlap
\((z^{-1}+j)z=1+jz\) carries these entire derivatives.
The local-frame computation cited above therefore applies to the
full shear blocks and positive radial factor, with its vanishing
mixed trace terms. The remaining stable sign is explicit.
For the stable derivative, quaternion conjugation
\(C(Q)=\overline Q\) gives
\(C L_a C^{-1}=R_{\overline a}\).
The stabilized matrix \(C\oplus(-1)\) is joined to the
identity by rotations through \(\pi t\) in its two negative
coordinate planes, with inverse rotations through \(-\pi t\).
Thus right multiplication has the negative third class of
left multiplication, because \(a\mapsto\overline a\) has
degree \(-1\) on \(S^3\). This is the stable generator
normalization of \hyperref[iv:k52:part:derivative-prism]{the derivative-prism paragraph} of \cref{night:P3K.52}.
The base rotation has only the \(\phi\) variable. Its Spin
endpoint and the normal Spin endpoint are both \((-1)^{w_i}\);
their product is one, so the full tangent lift is closed.
The same boundary-form calculation therefore yields
\begin{equation}
 I_i=t_0w_i+d_i(l_i-t_0),\qquad
 W_i=t_0w_i-d_i(l_i-t_0).
\label{iv:k65:eq:OR.16}
\end{equation}

Finally choose generic normal sections at the edge ends and
the fixed vertex-link paths of \eqref{iv:k51:eq:vertex-path}.
Choose the constant section \(q_*\ne-1\) with both endpoint
normal coordinates nonzero. The path
\[
 q(t)=\frac{(1-t)+tq_*}{\|(1-t)+tq_*\|},\qquad0\le t\le1,
\]
has nonzero denominator. Substitution in the full sphere maps
\(N(\mathcal A_i(\phi))\) gives the homotopy from the
computed section to this generic section, with
parameter-independent radial ends.
For the vertex paths the endpoint squared moduli interpolate
by convex combinations and their phases by fixed real lifts;
reversing the path gives
its reciprocal parametrization. The coordinate moduli remain
nonzero and the axis-tube inequalities hold along the paths.
The vertex maps commute with the physical circle, so their
traces are independent of \(\theta\). Fill an edge-end trace
by \(D^2_\theta\times S^1_\phi\), constant in the disc
coordinate. The vertex connector traces factor through their
path and circle coordinates. These fillings and connectors
have rank at most two and hence zero third class, both for
the meridian projection and the stable derivative. They close
the local degrees in \eqref{iv:k65:eq:OR.16} in
path--parameter--circle orientation, as in the explicit
relative-chain construction of \hyperref[iv:k51:part:relative-chains]{the graph-cycle paragraph} of \cref{night:P3K.51}.

\item\label{iv:k65:part:ordinary-return}
\textit{Integral meridians and relative cycles.}
Use the entire parameter circle and the ranges in the statement,
with their complete source, line and cap arrows. Compactness
below chooses one common geometric collar over that circle.
Let \(C=C_0\cup C_1\cup C_2\) and
\(E=S^6\setminus\mathring N(C)\), using the rounded
neighbourhood in the preceding ordinary product.
Identify its oriented cells with those of
\hyperref[iv:k29:part:exterior]{the common-exterior paragraph} of \cref{night:P3K.29}: the two edges \(a_i,b_i\)
run from the first vertex to the second, and
\(\partial f_i^+=a_i-b_i\),
\(\partial f_i^-=b_i-a_i\). This is the identity on
the labelled curve, vertex and complex normal charts, with
the identity inverse. The cellular differentials are
\[
 \mathsf d_1=\begin{pmatrix}-1&-1&-1&-1&-1&-1\\
                         1&1&1&1&1&1\end{pmatrix},\qquad
 \mathsf d_2=\operatorname{diag}(B,B,B),\quad
 B=\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
For the smaller chain complex with generators \(c_i,\epsilon_i\)
and the same vertices, put \(\partial c_i=0\) and
\(\partial\epsilon_i=v_+-v_-\). The integral maps are
\[
 p(f_i^+)=0,\quad p(f_i^-)=c_i,\quad
 p(a_i)=p(b_i)=\epsilon_i,\qquad
 \iota(c_i)=f_i^++f_i^-,\quad\iota(\epsilon_i)=b_i.
\]
They are the identity on vertices. With
\(H(a_i)=f_i^+\), \(H(b_i)=0\), and all other
values zero, they satisfy
\(p\iota=1\) and \(1-\iota p=\partial H+H\partial\).
The one-cycle coordinate map is
\(\sum x_i\epsilon_i\mapsto(x_1,x_2)\), with inverse
\((r,s)\mapsto(-r-s)\epsilon_0+r\epsilon_1+s\epsilon_2\).
The two-cycle basis is \(f_i^++f_i^-\).
Thus these are primitive integral bases of
\(H_1(C)=\mathbb Z^2\) and \(H_2(C)=\mathbb Z^3\).

Retraction, oriented dual cells, excision and the boundary map give
\[
 H^{5-j}(C)\longrightarrow H_{j+1}(N(C),\partial N(C))
 \longrightarrow H_{j+1}(S^6,E)\xrightarrow{\partial}H_j(E),
 \qquad1\le j\le4.
\]
The inverse fills in \(S^6\), restricts the filling by
excision, and takes its oriented dual cochain, as in
\hyperref[iv:k29:part:exterior]{the common-exterior paragraph} of \cref{night:P3K.29}. This gives
\(H_3(E)=\bigoplus_i\mathbb Z\mathfrak m_i\),
\(H_4(E)=\mathbb Z^2\), and \(H_1(E)=H_2(E)=0\),
where \(\mathfrak m_i\) is the positive complex normal
meridian of \(C_i\). A bounding disc for a loop in
\(S^6\) misses all curve strata after relative general
position, since \(2+2<6\); its collar push lies in \(E\).
Hence \(\pi_1(E)=0\).
The meridians and their small parallel copies are disjoint,
so their intersection matrix is zero. The relative dual-cell
map and its inverse are
\[
 H_3(E,\partial E)=\bigoplus_i\mathbb ZD_i,\qquad
 \mathfrak m_j\cdot D_i=\delta_{ji},\qquad
 D\longmapsto(\mathfrak m_i\cdot D)_i,
 \quad(d_i)_i\longmapsto\sum_i d_iD_i.
\]
The exact sequence in \hyperref[iv:k29:part:duality]{the relative-duality paragraph} of \cref{night:P3K.29} identifies
\(H_3(\partial E)\) with \(H_3(E)\) and
\(H_3(E,\partial E)\) with \(H_2(\partial E)\) by
\(D\mapsto\partial D\). Retraction sends
\(\partial D_i\) to the positive curve \([C_i]\).
For matrix coordinates the standard vector \(e_i\) is sent
to \(\mathfrak m_i\); the inverse reads the coefficients
in this integral meridian basis.

\item\textit{The two relative prism identities.}
Let \(F:E\to E\) be the doubled ordinary return, fixed
on its full boundary collar; reversed transport gives
\(F^{-1}\). Define
\[
 \operatorname{Var}_F(D_j)=F_*D_j-D_j
       =\sum_i V_{ij}\mathfrak m_i.
\]
Let \(P_t:E\to E_t\) be ordinary parallel transport,
\(a_t(\phi)=P_t^{-1}\delta_t(\phi)P_t\), and
\(a_t(\phi)^{-1}=P_t^{-1}\delta_t(-\phi)P_t\).
The full closing square gives
\(a_1=F^{-1}a_0F\), with reciprocal \(a_0=Fa_1F^{-1}\).
Put
\[
 \Delta_t c=(a_t)_*([S^1_\phi]\times c),\qquad
 Kc=a_*([0,1]_t\times[S^1_\phi]\times c).
\]
Their chain identities are
\(\partial\Delta_t=-\Delta_t\partial\),
\(\partial Kc=(\Delta_1-\Delta_0)c+K\partial c\),
and \(F\Delta_1=\Delta_0F\).
For the lifted graph loops \(\gamma_j=a_j-a_0\), choose
\(\partial x_j=\gamma_j\), using \(H_1(E)=0\).
The determinant of the circle--path coordinates
\(z=r(s)e^{iw_i\phi}\) is \(-w_i rr'\).
Together with the minus sign in \(\partial\Delta\),
and the preceding relative boundary isomorphism, this gives
\(\Delta_0x_j=w_jD_j-w_0D_0\).
The capped edge traces in \cref{iv:k65:part:ordinary-product}
give \([K\gamma_j]=I_j\mathfrak m_j-I_0\mathfrak m_0\).

The full chain identity of \eqref{iv:k51:eq:chain-identity} is
\[
 (F-1)\Delta_0x=-F\partial Kx+FK\partial x+\Delta_0(Fx-x).
\]
Here \(F_*=1\) on \(H_3(E)\), because the boundary
meridians generate and \(F\) fixes that boundary.
Also \(Fx_j-x_j=\partial y_j\), using \(H_2(E)=0\),
and \(\Delta_0\partial y_j=-\partial\Delta_0y_j\).
Thus \(\operatorname{Var}_F(\Delta_0x_j)=[K\gamma_j]\).

In the ambient stable frame \(\sigma\), write
\(c_\sigma(F)(p)=\sigma(Fp)^{-1}(dF_p\oplus1)\sigma(p)\),
with reciprocal \(c_\sigma(F^{-1})(Fp)=c_\sigma(F)(p)^{-1}\).
The unique lift to the universal covering group is one on
the connected boundary collar. Let \(\eta_3\) be its
integral third class, normalized by left quaternion multiplication,
and put \(\delta_i=\langle c_\sigma(F)^*\eta_3,D_i\rangle\).
The circle derivative matrix is
\(d_t(\phi,p)=\sigma(a_t(\phi)p)^{-1}
(d_pa_t(\phi)\oplus1)\sigma(p)\), with reciprocal
\(d_t(-\phi,a_t(\phi)p)=d_t(\phi,p)^{-1}\).
For its closed lifts the exact chain rule and its
inverse rearrangement are
\[
 d_1(\phi,p)=c_\sigma(F)(a_1(\phi)p)^{-1}
                  d_0(\phi,Fp)c_\sigma(F)(p).
\]
\[
 d_0(\phi,Fp)=c_\sigma(F)(a_1(\phi)p)
                  d_1(\phi,p)c_\sigma(F)(p)^{-1}.
\]
The closed full tangent lift and the same product orientation
therefore apply \eqref{iv:k52:eq:ST.5} to these \(x_j\):
\(\delta(\Delta_0x_j)=W_j-W_0\).
The source dictionary here is the displayed \(P_t,a_t,F,\Delta_t,K\)
and the same positive normal meridians and relative duals.

To compare the local and ambient frames, use
\(g(p)=\sigma(p)^{-1}e^{\rm loc}(p)\), with inverse
\((e^{\rm loc}(p))^{-1}\sigma(p)\). Their circle derivative
square is \(d_t^{\rm loc}=g(a_t p)^{-1}d_t g(p)\),
with inverse rearrangement \(d_t=g(a_t p)d_t^{\rm loc}g(p)^{-1}\).
This full frame map extends over each edge annulus times
the normal four-disc. The homotopy
\((z,Q)\mapsto(z,(1-u)Q)\) contracts a capped edge
trace to rank at most two, so its pairing with the closed
three-class of \(g\) is zero. The parameter-independent
vertex caps have the same zero pairing. This is the complete
frame comparison of \hyperref[iv:k52:part:local-frames]{the local-frame paragraph} of \cref{night:P3K.52}.
In the bases above the two identities are consequently
\begin{equation}
 V(w_j e_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0.
\label{iv:k65:eq:OR.17}
\end{equation}

\item\textit{The marked ordinary relative pair.}
Substitution in \eqref{iv:k65:eq:OR.16} gives
\[
 I=(-8m,4m,-4m),\qquad W=(8m,0,0).
\]
Since \(w_0=0,w_2=-1\), \eqref{iv:k65:eq:OR.17}
gives \(V_{22}=4m\), \(\delta_2=8m\).
Fill the other two curve tubes, giving \(j_2:E\hookrightarrow E_2\),
and extend \(F\) by the identity there to \(F_2\).
Its inverse uses \(F^{-1}\) and those same identity pieces.
The full collar products give \(j_2F=F_2j_2\) and
\(j_2F^{-1}=F_2^{-1}j_2\), while
\((j_2)_*\mathfrak m_i=\delta_{i2}\overline{\mathfrak m}_2\).
The killed meridians bound the filled normal four-discs.

Use the marked Hopf product
\(\chi_2:E_2\to D^3_h\times S^3_{q_H}\) and its
reverse-isotopy, reciprocal-coordinate inverse from
\hyperref[iv:k23:part:products]{the local-product paragraph} of \cref{night:P3K.23}. Define
\(t_2=(\chi_2^{-1})_*(-[D^3_h\times\{q_H\}])\).
The ordered intersection \([S^3_{q_H}]\cdot[D^3_h]\)
is \((-1)^9=-1\). The restriction map \(R_2\) first
quotients chains by \(\partial E_2\) together with the
filled complement, then uses collar excision. Its inverse
excision includes the same oriented cells modulo that complement.
By \eqref{iv:k31:eq:disc-restriction},
\[
 R_2(t_2)=D_2,\qquad R_2^{-1}(aD_2)=at_2,
 \qquad (j_2)_*\operatorname{Var}_F(D_2)
                  =\operatorname{Var}_{F_2}(t_2).
\]
The derivative map is one on the filled pieces, and its
relative third cochain is zero there. The same restriction pairs its class with
\(D_2\) as the original class pairs with \(t_2\).

Here is the full frame map for this marked product.
The first-resolution coordinates are
\(u=a_0+ja_1\), \(c=c_0+j\overline{c_1}\),
\(h=uiu^{-1}\), \(q_H=uc\), with inverse
\(c=u^{-1}q_H\) after choosing the marked local Hopf representative.
At \(u=1\), the source matrix and normal block are
\[
\begin{gathered}
B_2=\begin{pmatrix}0&-1\\-1&0\end{pmatrix},\\
N(q_H)=L_{q_H}R_4,\quad R_4=\operatorname{diag}(-1,1,1,1),
 \quad A(q_H)(r,s)=\tfrac12(-rk+sj)q_H.
\end{gathered}
\]
The full triangular homotopy and its reciprocal are
\[
 G_t=\begin{pmatrix}B_2&0\\tA&N\end{pmatrix},\qquad
 G_t^{-1}=\begin{pmatrix}B_2^{-1}&0\\
                  -tN^{-1}AB_2^{-1}&N^{-1}\end{pmatrix},
 \quad N^{-1}=R_4L_{q_H^{-1}}.
\]
Both diagonal blocks have negative determinant, so \(G_t\)
preserves orientation. An identity block adds the stable line.
At \(t=0\), right multiplication by the constant \(G_0(1)^{-1}\)
leaves \(\operatorname{diag}(I_2,L_{q_H})\), with inverse
\(\operatorname{diag}(I_2,L_{q_H^{-1}})\).
The comparison from the complex coordinate frame to \(\sigma\)
is \(H(q_H)=\sigma^{-1}e^{\rm coord}\), with inverse
\((e^{\rm coord})^{-1}\sigma\). It extends over the normal
four-disc; \(H(tq_H)\) and \(H(tq_H)^{-1}\) contract it
to its constant value. The complete frame map is
\(g_2=H(G_1\oplus1)\), with inverse
\((G_1^{-1}\oplus1)H^{-1}\). Thus the ambient-to-product frame
\(P=\sigma g_2\), with \(g_2=\sigma^{-1}P\) and
\(g_2^{-1}=P^{-1}\sigma\), has third class evaluating
\(+1\) on \(\mathfrak m_2\) and zero on the other meridians.
These are precisely the full matrices and inverse in
\eqref{iv:k31:eq:frame-inverse} and the class in
\eqref{iv:k31:eq:frame-class}.

The full derivative square and inverse rearrangement are
\[
 c_P(F)(p)=g_2(Fp)^{-1}c_\sigma(F)(p)g_2(p),\qquad
 c_\sigma(F)(p)=g_2(Fp)c_P(F)(p)g_2(p)^{-1}.
\]
The integral relative pairing \eqref{iv:k29:eq:frame-pairing}
and the restriction square give
\(\langle c_P(F)^*\eta_3,D_2\rangle=\delta_2-V_{22}\).
For the generators
\(L(y,q_H)=(y,\zeta(y)q_H)\),
\(R(y,q_H)=(y,q_H\zeta(y))\), their inverses multiply
by \(\zeta^{-1}\) on the same sides.
The degree-one \(\zeta\) is the map in \eqref{iv:k23:eq:K23.5}.
The derivative and graph maps of \eqref{iv:k31:eq:generator-derivative}
give \(-2\nu\) and \(\mu+\nu\) on the product disc
for \(L^\mu R^\nu\mathcal C^s\). The opposite cycle
\(t_2\) therefore gives
\(2\nu_2=\delta_2-V_{22}\), \(V_{22}=-\mu_2-\nu_2\).
The integral coordinate map and its inverse are
\[
\begin{gathered}
(\mu,\nu)\longmapsto(V,d)=(-\mu-\nu,-\mu+\nu),\\
(V,d)\longmapsto\bigl(-(V+d)/2,(d-V)/2\bigr),
 \quad V\equiv d\pmod2.
\end{gathered}
\]
The input \((4m,8m)\) belongs to this parity lattice,
and both identity composites follow by substitution. Hence
\begin{equation}
 2\nu_2=\delta_2-V_{22},\qquad
 \mu_2=-V_{22}-\nu_2,\qquad
 (\mu_2,\nu_2)=(-6m,2m).
\label{iv:k65:eq:OR.18}
\end{equation}

\item\textit{The native boundary comparison and the single return.}
Write \(b^N_\theta,b^O_\theta\) for the native and ordinary
fibre-to-reference collar products at \(C_2\).
In the closed charts of \eqref{iv:k65:eq:OR.11}, write
\(\widetilde b^O_\theta\) for the ordinary product constructed
in \cref{iv:k65:part:ordinary-product}. Then the full arrows are
\[
 b^N_\theta=C^{(2)}_s,\qquad
 b^O_\theta=\widetilde b^O_\theta C^{(2)}_s,\qquad s=\theta/\pi,
\]
with inverses \((C^{(2)}_s)^{-1}\) and
\((C^{(2)}_s)^{-1}(\widetilde b^O_\theta)^{-1}\).
Thus the full source and parameter factors cancel in
\[
 \Gamma_\theta=b^O_\theta(b^N_\theta)^{-1}
       =\widetilde b^O_\theta,\qquad
 \Gamma_\theta^{-1}=b^N_\theta(b^O_\theta)^{-1}.
\]
The same closed source, line, cap and endpoint maps occur
on both sides of this equality, including their full units.
The two cap attachments are the full \(\Phi_r,\Phi_r^{-1}\)
of \eqref{iv:k65:eq:OR.5}; the endpoint and its reciprocal
are those of \eqref{iv:k65:eq:OR.6}, pulled back on both sheets.
The full normal-rescaling homotopy and its reversed flow
give based periodic collar maps \(\Gamma^\sigma_\theta\)
from the angular map to \(\Gamma_\theta\), with all
boundaries and metrics carried by their inverses.
In the Hopf coordinates of the preceding item, the angular
map and inverse are
\begin{equation}
 \Gamma^0_\theta(q_H)=L_\theta q_HR_\theta,\qquad
 (\Gamma^0_\theta)^{-1}(q'_H)=L_\theta^{-1}q'_HR_\theta^{-1},
 \quad L_\theta=U_HH_{t_0}U_H^{-1},\quad R_\theta=H_{l_2-t_0}.
\label{iv:k65:eq:OR.19}
\end{equation}
Use the full two-pole calculation in \cref{iv:k48:eq:OP.20,iv:k48:eq:OP.21}.
These maps extend over both source poles. At the first
\(H_{t_0}=1\); at the second it is \(e^{it_0\theta}\).
There \(U_H=je^{i\psi}\),
\(U_H^{-1}dU_H=i\,d\psi\), and
\(dH_{t_0}H_{t_0}^{-1}=it_0\,d\theta\).
The two boundary trace terms in \eqref{iv:k48:eq:OP.22}
are each \(-2t_0\,d\psi\wedge d\theta\).
Their integral divided by \(8\pi^2\) is \(-2t_0\)
in complex-curve orientation. The map
\(h=U_HiU_H^{-1}\) has derivatives \((-2k,-2j)\)
at \(z=0\), so it reverses that orientation.
Therefore \(\deg L=2t_0=4m\) on the Hopf sphere
times parameter. The right coefficient has only radial
and parameter variables, so \(\deg R=0\).

Use the marked exterior \(D^3_y\times S^3_{q_H}\)
and \(T=2\pi\). Use normalized time \(t=\theta/T\in[0,1]\). The bottom-and-side retraction in
\hyperref[iv:k50:part:inverse-cylinder]{the inverse-cylinder paragraph} of \cref{iv:correction:P3K.50} is explicitly
\[
 r(y,t)=(\rho_{\rm cyl} y,2+\rho_{\rm cyl}(t-2)),\qquad
 \rho_{\rm cyl}=\min\{2/(2-t),1/|y|\},\quad1/0=\infty.
\]
It fixes \(D^3\times\{0\}\cup S^2\times[0,1]\),
and straight interpolation with the identity is relative
to that set. The bottom values one and side values
\(L^{-1},R^{-1}\) therefore extend continuously.
For a smooth extension choose the native product connection
on a collar \(\mathcal U\), with return \(\Phi_N=1\)
there, and a radial cutoff \(\chi\) supported in
\(\mathcal U\), equal to one near its boundary.
At \(h=y/|y|\), put
\[
\begin{gathered}
u_\theta=(\partial_\theta L_\theta^{-1})L_\theta,\qquad
v_\theta=R_\theta(\partial_\theta R_\theta^{-1}),\\
A'=\chi u_\theta A,\quad B'=B\chi v_\theta,\quad A(y,0)=B(y,0)=1.
\end{gathered}
\]
The cutoff makes the velocities zero near \(y=0\).
Their inverse equations are
\((A^{-1})'=-A^{-1}\chi u_\theta\) and
\((B^{-1})'=-\chi v_\theta B^{-1}\).
Thus \(\psi^0_\theta(y,q_H)=(y,Aq_HB)\) has inverse
\((y,q'_H)\mapsto(y,A^{-1}q'_HB^{-1})\), and equals
\((\Gamma^0_\theta)^{-1}\) on the full side collar.
Periodicity and uniqueness give
\(A(\theta+T)=A(\theta)A(T)\),
\(B(\theta+T)=B(T)B(\theta)\), and
\(\psi^0_{\theta+T}=\psi^0_\theta\psi^0_T\).

For the full collar germs set
\(Y_{\sigma,\theta}=\partial_\theta(\Gamma^\sigma_\theta)^{-1}
\circ\Gamma^\sigma_\theta\). Extend their difference from
the angular velocity by a second collar cutoff:
\(W_{\sigma,\theta}=W_{0,\theta}
+\chi_{\rm col}(Y_{\sigma,\theta}-Y_{0,\theta})\).
Here \(W_0\) is the coefficient velocity just constructed,
and the difference is extended by zero where the cutoff vanishes.
Choose \(U_1\) inside the angular collar where \(W_0=Y_0\), and a
smaller \(V\) such that the entire compact inverse-germ track
\[
 \{(\Gamma^\sigma_\theta)^{-1}(x):x\in\overline V,
       \ 0\le\sigma\le1,\ 0\le\theta\le T\}\subset U_1.
\]
Choose \(\chi_{\rm col}=1\) near this track, with support in \(U_1\).
Uniqueness therefore gives the prescribed inverse germ on \(V\),
and the inverse flow on its image. Its flow and reverse flow give
\(\psi_\theta\) and \(\psi_\theta^{-1}\), equal to
\(\Gamma_\theta^{-1}\) and \(\Gamma_\theta\) on
a common smaller collar. Compactness supplies that collar
for the entire parameter and homotopy intervals.
The endpoints give a relative isotopy from \(\psi_T^0\)
to \(\psi_T\), and the full periodic vector field gives
\(\psi_{\theta+T}=\psi_\theta\psi_T\), with inverse
\(\psi_T^{-1}\psi_\theta^{-1}\).

Orient the cylinder by \(\Omega_{D^3}\wedge d\theta\).
Its side orientation is \(\Omega_{S^2}\wedge d\theta\)
and its top is \(-\Omega_{D^3}\). Stokes, with inverse
side coefficients, gives
\(\deg A(\cdot,T)=-2t_0\), \(\deg B(\cdot,T)=0\).
The degree isomorphism \([D^3/S^2,S^3]=\mathbb Z\),
with the marked degree-one map \(\zeta\), gives smooth
relative coefficient homotopies to \(\zeta^{-2t_0}\) and one.
At each stage the fibre map is \(q_H\mapsto A_s q_H B_s\),
with inverse \(q'_H\mapsto A_s^{-1}q'_HB_s^{-1}\).
These same maps extend over \(D^3\times D^4\).
Together with the full-germ endpoint isotopy they prove
\([\psi_T]=L^{-2t_0}\), \([\psi_T^{-1}]=L^{2t_0}\),
with zero right and central coordinates.

The support lies in the identity-return collar, so
\(\psi_\theta\Phi_N=\Phi_N\psi_\theta\).
The full transport and endpoint squares are
\[
 P^O_\theta=P^N_\theta\psi_\theta,\qquad
 (P^O_\theta)^{-1}=\psi_\theta^{-1}(P^N_\theta)^{-1},\qquad
 \Phi_O=\Phi_N\psi_T,\quad\Phi_N=\Phi_O\psi_T^{-1}.
\]
The periodic seams follow from the displayed flow seam
and the native seam. Affine interpolation between the two
connections with this same boundary product gives a relative
endpoint isotopy, so \(\Phi_O\) is the return used in
\eqref{iv:k65:eq:OR.18}. The mutually inverse free-coordinate
maps are \((\mu_N,\nu_N)\mapsto(\mu_N-2t_0,\nu_N)\)
and \((\mu_O,\nu_O)\mapsto(\mu_O+2t_0,\nu_O)\).
Consequently the doubled native pair is
\begin{equation}
 (\mu_N,\nu_N)=(-6m+4m,2m)=(-2m,2m).
\label{iv:k65:eq:OR.20}
\end{equation}
By \eqref{iv:k65:eq:OR.11} and its pulled-back connection,
this is the square of the single native return \(f\).
The free projection of the marked relative group
\(\mathbb Z^2\oplus\Theta_7\) in
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23} sends
\(L^\mu R^\nu\mathcal C^s\) to \((\mu,\nu)\).
On this free lattice squaring is
\(d:\mathbb Z^2\to2\mathbb Z^2\),
\(d(\mu,\nu)=(2\mu,2\nu)\), with inverse
\(d^{-1}(u,v)=(u/2,v/2)\) on its stated image.
Applying this inverse to \((-2m,2m)\) gives the
single native free pair \((-m,m)\).

\end{enumerate}

\Needspace{12\baselineskip}
\item\label{iv:k65:part:native-flop}
\phantomsection\label{iv:k17:part:outer}
\textit{The oriented native flop and the positive parameter return.}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item In the Cox coordinates of \cref{iv:k17:part:master} of \cref{night:P3K.17},
the order is \((z_0,z_4,z_1,z_2)\), the auxiliary weights
are \((1,1,-1,-1)\), and the physical weights are
\((-1,0,0,1)\). The positive stability condition
\((z_0,z_4)\ne0\) gives common fan edge \(u_1u_2\),
hence \(\mathcal T_-\). On \(z_4\ne0\) its coordinates are
\[
 (a,b,c)=(z_0/z_4,z_4z_1,z_4z_2),\qquad
 (a,b,c)\longmapsto[a,1,b,c].
\]
The second arrow takes the auxiliary quotient class.
On \(z_0\ne0\) they are
\((a',b',c')=(z_4/z_0,z_0z_1,z_0z_2)\), with inverse
\([1,a',b',c']\). The transition and inverse are
\[
 (a',b',c')=(a^{-1},ab,ac),\qquad
 (a,b,c)=((a')^{-1},a'b',a'c').
\]
Thus this first ruling is the native \(C_2\) star of
\eqref{iv:k65:eq:OR.10}, with the same physical weights
and complex orientation. The negative stability condition
\((z_1,z_2)\ne0\) has edge \(u_0u_4\), hence
\(\mathcal T_+\). Its two quotient charts and inverses are
\[
 (x,y,z)=(z_0z_1,z_4z_1,z_2/z_1),\qquad
 (x,y,z)\longmapsto[x,y,1,z],
\]
\[
 (x',y',z')=(z_0z_2,z_4z_2,z_1/z_2),\qquad
 (x',y',z')\longmapsto[x',y',z',1],
\]
with transition \((x',y',z')=(xz,yz,z^{-1})\) and
inverse \((x,y,z)=(x'z',y'z',(z')^{-1})\).

The full coefficient functions \(A,D\) in
\eqref{iv:k65:eq:OR.9} give the common Cox arrow
\begin{equation}
\begin{gathered}
G_\theta(z_0,z_4,z_1,z_2)
       =((AD)^{-1}z_0,z_4,Az_1,Dz_2),\\
G_\theta^{-1}(z'_0,z'_4,z'_1,z'_2)
       =(ADz'_0,z'_4,A^{-1}z'_1,D^{-1}z'_2).
\label{iv:k65:eq:OR.21}
\end{gathered}
\end{equation}
Here \(q=z_0z_4z_1z_2=abc\) is unchanged, so the
coefficients in both arrows are evaluated at that same height.
Both maps commute with the auxiliary and physical circles
and preserve both stability sets. In the first positive chart
they give exactly \(((AD)^{-1}a,Ab,Dc)\); in the second
they give \((ADa',D^{-1}b',A^{-1}c')\).
These are the full native star maps of the closed product.

For the fixed moment faces use
\(\nu=(z_4,z_0)\), \(\omega=(z_1,z_2)\).
After applying \(G_\theta\), the unique positive auxiliary
rescaling \((\nu,\omega)\mapsto
(\rho_{\rm aux}\nu,\rho_{\rm aux}^{-1}\omega)\)
to moment \(\mathfrak t>0\) has
\[
 \rho_{\rm aux}^2=
 \frac{\mathfrak t+\sqrt{\mathfrak t^2+4\|\nu\|^2\|\omega\|^2}}
      {2\|\nu\|^2}.
\]
Its defining function has derivative
\(2\rho_{\rm aux}^2\|\nu\|^2+
2\rho_{\rm aux}^{-2}\|\omega\|^2>0\) with respect
to \(\log\rho_{\rm aux}\). This includes \(\omega=0\).
For negative moment interchange the two pairs and use its
positive opposite. The inverse applies \(G_\theta^{-1}\)
and the unique rescaling to the original face. The two
composites lie on the same complex auxiliary orbit and the
same moment face, so they are the identity on the quotient.

Pull the reference Hermitian metric and truncation functions
back by these full maps. Their inverse maps recover the metric
and boundaries, including all coefficient moduli.
Apply the same normal-rescaling construction on the common
Cox space and both rulings; its reversed flows give the inverses.
It carries the complete \(q\)-dependent germs and collars.
The period \(h^aB^b\) sends a fan vertex \((i,j,1)\)
to \((i+a,j+b,1)\), with inverse translation by \((-a,-b)\),
as in \cref{iv:k65:part:source-cap}.
A translation fixing a finite cell has zero translation
vector. Thus each cell orbit has trivial stabilizer, and the
map on one representative extends to its translates by the
original period arrows and their inverses.
On the common exterior and cap pieces use the identity map
and its identity inverse. The finite-root overlap arrows are
\(\Phi_r,\Phi_r^{-1}\) of \eqref{iv:k65:eq:OR.5} on both sides;
at type II both use the same line-complement quotient of
\cref{iv:k65:part:source-cap}.

\item The exact dictionary to the marked quaternion products is
\[
 (a_0,a_1,c_0,c_1)=(z_4,z_0,z_1,z_2),\qquad
 (z_0,z_4,z_1,z_2)=(a_1,a_0,c_0,c_1).
\]
It is a complex-coordinate permutation, preserving real
orientation, the auxiliary action and the height product.
On the common link use unit pairs
\(\mathbf a=(a_0,a_1)\), \(\mathbf c=(c_0,c_1)\), and put
\[
 u=a_0+ja_1,\quad v=c_0+j\overline{c_1},\quad
 q_H=uv,\qquad h_-=uiu^{-1},\quad h_+=v^{-1}iv.
\]
Here \(i^2=j^2=-1\), \(ij=-ji\). If
\(u=u_0+iu_1+ju_2+(ij)u_3\) and
\(v=v_0+iv_1+jv_2+(ij)v_3\), the inverse complex map is
\[
 (a_0,a_1,c_0,c_1)
   =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
The auxiliary action is \((u,v)\mapsto
(ue^{i\phi},e^{-i\phi}v)\).
The two products are \(P_+[\mathbf a,\mathbf c]=(h_-,q_H)\) and
\(P_-[\mathbf a,\mathbf c]=(h_+,q_H)\), as in
\cref{iv:lemma:cox-hopf-action} and \hyperref[iv:k23:part:products]{the local-product paragraph} of \cref{night:P3K.23}.
Their full local inverses choose, respectively,
\[
 u_h=\frac{1-hi}{|1-hi|}\quad(h\ne-i),\qquad
 u_h=\frac{(1+hi)j}{|1+hi|}\quad(h\ne i).
\]
For \(P_+^{-1}(h_-,q_H)\) use
\((u,v)=(u_{h_-},u_{h_-}^{-1}q_H)\); for
\(P_-^{-1}(h_+,q_H)\) use
\((u,v)=(q_Hu_{h_+},u_{h_+}^{-1})\).
Use \cref{iv:lemma:cox-hopf-action} with the displayed Cox representatives.
The two representatives differ by the auxiliary circle
on the overlap, since their ratio commutes with \(i\).
The displayed complex inverse therefore gives the same
quotient class on both charts. Substitution proves both
identity composites.

Consequently the common-link arrow and its exterior extension are
\begin{equation}
 \begin{aligned}
 \tau(h_-,q_H)&=(q_H^{-1}h_-q_H,q_H),&
 \tau^{-1}(h_+,q_H)&=(q_Hh_+q_H^{-1},q_H),\\
 T(y,q_H)&=(q_H^{-1}yq_H,q_H),&
 T^{-1}(y,q_H)&=(q_Hyq_H^{-1},q_H).
 \end{aligned}
\label{iv:k65:eq:OR.22}
\end{equation}
Use \cref{iv:lemma:cox-hopf-action} with the displayed Cox representatives.
Quaternion conjugation preserves the normal three-disc.
These maps are smooth at \(y=0\), with derivative diagonal
blocks \(\operatorname{Ad}_{q_H^{-1}}\) and the identity.
The first block has determinant one: conjugation is orthogonal
and joins the identity along a path of unit quaternions.
Thus \(T\) preserves the marked product orientation.
The first Hopf base has derivatives \((-2ij,-2j)\)
at \(a=0\), reversing the complex curve orientation;
\(v=c_0+j\overline{c_1}\) preserves the complex normal
orientation. These are the oriented products used in
\hyperref[iv:k23:part:marked-hopf-clutch]{the Hopf-quotient paragraph} of \cref{night:P3K.23}.

On the full transported common link the two family products
are \(b^-_\theta=P_+G_\theta\) and
\(b^+_\theta=P_-G_\theta\), including the moment and
metric maps just specified. Their inverses are
\(G_\theta^{-1}P_+^{-1}\) and \(G_\theta^{-1}P_-^{-1}\).
Thus their exact comparison, at every parameter value, is
\[
 b^+_\theta(b^-_\theta)^{-1}=P_-P_+^{-1}=\tau,\qquad
 b^-_\theta(b^+_\theta)^{-1}=\tau^{-1}.
\]
At the source seam the Cox endpoint has the same formula
as \eqref{iv:k65:eq:OR.21}, with
\(A=g^{-n},D=\eta^{-n}\). It cancels the terminal
closed-product map with \(A=g^n,D=\eta^n\).
These are full coefficient identities on the protected collars,
so the comparison closes with every parameter derivative.

For the unit angular factors, the integer weights in the
\((a_0,a_1,c_0,c_1)\) order are
\((0,-j_A-j_D,j_A,j_D)\). They sum to zero.
Writing \(s_\theta=e^{i(j_A+j_D)\theta/2}\) and
\(t_\theta=e^{i(j_A-j_D)\theta/2}\), their two actions are
\[
 (h_-,q_H)\longmapsto
 (s_\theta h_-s_\theta^{-1},s_\theta q_Ht_\theta),\qquad
 (h_+,q_H)\longmapsto
 (t_\theta^{-1}h_+t_\theta,s_\theta q_Ht_\theta).
\]
The inverses use the opposite conjugations and
\(q_H=s_\theta^{-1}q'_Ht_\theta^{-1}\).
Substitution gives \(\tau\) times the first action equal
to the second action times \(\tau\). At \(2\pi\),
the signs of \(s_\theta,t_\theta\) are equal, since
\(j_A+j_D\equiv j_A-j_D\pmod2\); their action on
\(q_H\) and both sphere coordinates is the identity.
The full modulus and remaining-unit factors are already
carried by the exact \(G_\theta\) square. Hence this also
verifies the odd angular seams in the given full products.
The physical circle is the substitution \((j_A,j_D)=(0,1)\)
in these same maps and their inverses.
The direction of \(T\) is \(\mathcal T_-\) to \(\mathcal T_+\).

\item Use the marked generators \(L,R,\mathcal C\) of
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} and \hyperref[iv:k23:part:central-sign]{the oriented-plumbing paragraph} of \cref{night:P3K.23}.
Here \(L(y,q_H)=(y,\zeta(y)q_H)\),
\(R(y,q_H)=(y,q_H\zeta(y))\), and their inverses use
\(\zeta^{-1}\) on the same sides. The degree-one map
\(\zeta\) is constant on the boundary collar.
The two maps commute and the same formulas extend over
\(D^3\times D^4\), so their oriented closed-sphere classes
are zero. The generator \(\mathcal C\) has oriented class
\(+1\) by the complete signed central plumbing in the cited part.
The coordinate dictionary above identifies our exterior
\((y,q_H)\) and its inverse with the marked product there.
Consequently its exact relative conjugation and inverse are
\begin{equation}
 \begin{gathered}
 T(L^\mu R^\nu\mathcal C^s)T^{-1}
       =L^{-\nu}R^{\mu+2\nu}\mathcal C^{s+\nu},\\
 (\mu',\nu',s')\longmapsto
       (\nu'+2\mu',-\mu',s'+\mu')
 \quad\text{for the inverse coordinate map}.
 \end{gathered}
\label{iv:k65:eq:OR.23}
\end{equation}
The central coordinate is in \(\mathbb Z/28\), and
substitution gives both identity composites.
The full transport square above carries the source, physical
line, cap and parameter closing to these two marked relative
returns. Thus the native pair \((-m,m)\) from
\eqref{iv:k65:eq:OR.20} and its square inverse gives
\[
 (\mu_-,\nu_-,s_-) =(-m,m,s_-),\qquad
 (\mu_+,\nu_+,s_+)=(-m,m,s_-+m).
\]
Extension by the identity over the selected tube sends
\(L,R\) to zero and \(\mathcal C\) to \(+1\), as above;
it therefore sends the relative central coordinate to the
oriented clutched-sphere class. The physical cap transfer
\eqref{iv:k68:eq:PL.3} applied to \eqref{iv:k65:eq:OR.8},
including its character and inverse-root maps, gives
\([\Sigma_+]=0\) for both \(n=1,-1\) and every
\(d\in\mathbb Z\). Therefore
\([\Sigma_-]=-m=-3k\) in \(\mathbb Z/28\), proving
the first row of \eqref{iv:k65:eq:OR.1} on the full
parameter range of the statement.

\item The outer positive-weight determinant is computed in the
same full charts. On the second fixed branch the \(C_0\)
native coordinates and their reciprocal are
\[
 (z,N^-,N^+)=(\kappa w_0,\alpha v_0,(\kappa\alpha)^{-1}u_0),
 \quad(w_0,v_0,u_0)=(\kappa^{-1}z,\alpha^{-1}N^-,\kappa\alpha N^+).
\]
The native \(C_2\) coordinates on that branch are
\((z',N'^-,N'^+)=(w_0,v_0,u_0)\).
Thus the full map and inverse are
\[
 \Gamma_{20}=\operatorname{diag}(\kappa^{-1},\alpha^{-1},\kappa\alpha),
 \qquad \Gamma_{20}^{-1}
       =\operatorname{diag}(\kappa,\alpha,(\kappa\alpha)^{-1}).
\]
Their three multiplier products are one, so they preserve
\(q=zN^-N^+\). Every inverse coefficient is evaluated
at that same height. On the fixed branch the physical weights
are \((0,-1,1)\), so the positive-weight normal coordinates
are \((\overline{N^-},N^+)\). Their inverse real-coordinate
map conjugates the first entry again. The normal matrix in
these coordinates is \(\operatorname{diag}(
\overline\alpha^{-1},\kappa\alpha)\), with its reciprocal.
Since \(dq=0\) on that branch, these are also the full
normal derivatives there. By \eqref{iv:k65:eq:OR.4},
\begin{equation}
 \det_+=\frac{\kappa\alpha}{\overline\alpha},\qquad
 \operatorname{wind}\det_+=0-m-m=-2m.
\label{iv:k65:eq:OR.24}
\end{equation}
The first-vertex branch has the identity map in both native
charts, hence determinant winding zero. For a nonvanishing
determinant on an annulus, Stokes applied to the closed form
\((2\pi i)^{-1}z^{-1}dz\) equates its two boundary
windings. The present boundary difference is \(-2m\ne0\),
so it is a nonzero outer determinant obstruction.
The full outer map and the relative conjugation
\eqref{iv:k65:eq:OR.23} therefore give, respectively,
this obstruction and the oriented sphere-class change.
\end{enumerate}

\item\label{iv:k65:part:shorter-endpoint}
\textit{The shorter source, line and cap endpoint.}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Put \(D_M=G-O\), \(f=x-t^2\), and write the
canonical meromorphic section of \(M\) as \(s_M\).
Substitution of \(x=t^2\) in the source cubic gives
\(y^2=t^4\). Thus on the generic elliptic fibre
\[
 \operatorname{div}(f)=G+(-G)-2O,
 \qquad \operatorname{div}(1/f)=t_G^*D_M-D_M.
\]
The arrow \(t_G^*M\to M\) sends \(t_G^*s_M\) to
\(f^{-1}s_M\). Its inverse, and then its scalar multiple, are
\begin{equation}
\begin{gathered}
 U_{\rm raw}(p,\xi s_M(p))
       =(p+G,f(p)\xi s_M(p+G)),\qquad U=t^{-1}U_{\rm raw},\\
 U^{-1}(p',\xi' s_M(p'))
       =(p'-G,t f(p'-G)^{-1}\xi' s_M(p'-G)).
\end{gathered}
\label{iv:k65:eq:shorter-Cartier-lift}
\end{equation}
In a holomorphic line frame write \(s_M(p)=c(p)e(p)\).
The coefficient of \(U\) is
\(t^{-1}f(p)c(p+G)/c(p)\); its inverse at \(p'\) is
\(t c(p'-G)/(f(p'-G)c(p'))\).
These formulas include the zeros and poles of the section
frames and agree on their overlaps.

The source addition map on its affine chart is
\[
 a_G=\frac{y-t^2}{x-t^2},\quad
 x_+=a_G^2-x-t^2,\quad y_+=-y+a_G(x-x_+).
\]
Replacing \(t^2\) by \(-t^2\) in the numerator of
\(a_G\), with the same two subsequent formulas, gives
translation by \(-G\), its inverse. The group law gives
the tangent and infinity charts at the omitted smooth points.
Near the type-II singular point \((x,y,t)=(0,0,1)\), both
denominators \(x-t^2\) are units. The two displayed maps
therefore extend there and their inverse identities extend
from the smooth fibres. On its central normalization
\((x,y)=(a^2,a^3)\), their maps are
\(a\mapsto a/(1+a)\) and \(a\mapsto a/(1-a)\).
The divisor sections avoid the cusp, so the line coefficients
also extend as inverse units there. This is the source and
line map on the original type-II quotient of
\SeriesRef{night:P3F.26}.

\item At \(q=1/t=0\), the source coordinates of
\cref{iv:k65:part:source-cap} give
\(f=q^{-2}(X-1)\). The divisor orders of \(f\) on
\((C_0,C_1)\) are \((-2,-1)\): \(X-1\) has order
zero on the strict transform and order one in
\(X-1=qA\) on the exceptional component.
Consequently
\[
 \operatorname{div}_{I_2}U=-C_0,
 \qquad \operatorname{div}_{I_2}U^3=-2C_0-C_1.
\]
The second equality adds the three translated divisors;
translation by \(G\) interchanges the two components.

Here is the source map at both nodes. In the marked Tate
coordinate let the full source period be \(q^2a_T(q)\)
and the representative of \(G\) be \(qg_T(q)\), where
\(a_T,g_T\) are their nonzero holomorphic units.
On the consecutive charts
\(x_j=Z_T/q^j\), \(y_j=q^{j+1}/Z_T\), with
\(x_jy_j=q\), translation and its inverse are
\[
 (x_j,y_j)\longmapsto
       (g_Tx_j,g_T^{-1}y_j)=(x_{j+1}',y_{j+1}'),
 \qquad (x',y')\longmapsto(g_T^{-1}x',g_Ty').
\]
The index-two identification multiplies these coordinates
by \((a_T,a_T^{-1})\), so the same formulas commute
with its full period and descend to both nodes.
In a node chart where \(C_0=\{x=0\}\), the line
coefficient in \eqref{iv:k65:eq:shorter-Cartier-lift} is
\(u_N/x\), where
\(u_N=xqf(p)c(p+G)/c(p)\) is a unit. The other node
uses its defining equation for \(C_0\) in the same formula.
The divisor computation proves that these remaining
coefficients have zero divisor and hence are units in the
regular local rings. The inverse uses \(x/u_N\) at
the recovered source point. Thus these are the meromorphic
Cartier arrows on the complete source charts.

The unscaled suspension \(B_0\) in
\cref{iv:k65:part:source-cap} covers \(-3G\). Its zero
at the target component \(C_0\) is a zero at source
component \(C_1\); \(B_0^{-1}\) has source divisor
\(-C_0\). Define
\begin{equation}
 \rho=B_0^{-1}/U^3,
 \qquad \operatorname{ord}_{q=0}\rho=1.
\label{iv:k65:eq:OR.25}
\end{equation}
Both maps in the ratio cover \(+3G\). On each generic
compact elliptic fibre their ratio is a nowhere-zero
holomorphic function and hence is constant. Their rational
Cartier coefficients make \(\rho\) a rational base function.
The divisor difference is \(C_0+C_1\), proving its stated
order with multiplicity one on each component.

The lift \(U\) commutes with \(B_0\). One can check the
complete coefficients in the flat-line coordinates of
\eqref{iv:k35:eq:flat-line-map}, with the Picard point there
equal to this \(G\) and with no additional vertical line.
Explicitly, for a generic multiplicative uniformization with
period \(Q_T\) and marked representative \(P_T\), put
\[
\begin{gathered}
\Theta_{Q_T}(Z)=(1-Z)\prod_{j\ge1}
                 (1-Q_T^jZ)(1-Q_T^j/Z),\\
 F_G(Z)=\frac{\Theta_{Q_T}(Z/P_T)}{\Theta_{Q_T}(Z)},\\
(Z,W)\sim(Q_TZ,P_TW).
\end{gathered}
\]
The divisor-frame map is
\((Z,\xi s_M)\mapsto[Z,\xi F_G(Z)]\), with inverse
coefficient \(W/F_G(Z)\). Its Cartier generators extend
both arrows through the two divisor points.
Every lift in question is \((Z,W)\mapsto(gZ,cW)\),
with inverse \((Z',W')\mapsto(g^{-1}Z',c^{-1}W')\).
The constants \(g,c\) here are the complete fibre values:
for U, \(c=t^{-1}f(p)F_G(gZ)/F_G(Z)\); for
\(B_0\), replace \(t^{-1}f(p)\) by its full rational
frame coefficient \(\beta(p)\). The displayed ratios
have zero divisor and are constant on the compact fibre.
These maps commute. Their identities extend through the
source, line and root charts constructed here.

\item On the good root write \(t=z^{3k}\), with
\(x=z^{4k}X,y=z^{6k}Y\), as in
\cref{iv:k65:part:source-cap}. The punctured line comparison
sends \(\xi s_M\) to \(\xi s_{G'-O'}\), with inverse
given by the opposite source substitution and the same
coefficient. In the root Cartier frames the lift is
\[
 U=z^kL_0,\qquad
 L_0(p,\xi s_{G'-O'}(p))
   =(p+G',(X-z^{2k})(p)\xi s_{G'-O'}(p+G')).
\]
Its inverse translates by \(-G'\) and divides by
\((X-z^{2k})(p-G')\). On the smooth root family the
divisor of this function is \(G'+(-G')-2O'\), so its
Cartier frame ratio has divisor zero. Both arrows are
therefore regular and invertible, including at \(z=0\).
The same calculation applies to the original d-character:
the factor \(z^d\) in a meromorphic frame of
\(\mathcal O(G'-O'+dF_0)\) occurs at both source and
target and cancels in their ratio. The character itself
remains \(e^{2\pi id/m}\), as in \cref{iv:k65:part:positive-index}.

The inverse suspension has no vertical divisor on this
root. Thus \(\operatorname{ord}_{t=0}\rho=-3k/m=-1\).
At every other finite fibre, including type II, the maps
are invertible in their Cartier frames. Together with
\eqref{iv:k65:eq:OR.25}, this gives
\[
 \rho=c_\rho t^{-1},\qquad c_\rho\ne0.
\]
Fix one cube root of \(c_\rho\), and define the maps
\begin{equation}
\begin{gathered}
 L=z^{-k}(t\rho)^{1/3}U,
 \qquad L^{-1}=U^{-1}z^k(t\rho)^{-1/3},\\
 a=(t\rho)^{-1/3},\qquad U=z^kaL,
 \qquad L^3=B_0^{-1}.
\end{gathered}
\label{iv:k65:eq:shorter-root-lift}
\end{equation}
All factors are the specified functions and constants;
the displayed equality follows from
\(z^{-3k}t\rho U^3=B_0^{-1}\).

Let \(D_{\rm rt}\) be the positive root deck. The pullback of
\(U\) is defined over t, so \(D_{\rm rt}UD_{\rm rt}^{-1}=U\).
For a target scalar,
\(D_{\rm rt}m_hD_{\rm rt}^{-1}=m_{h(\zeta_m^{-1}z)}\).
Since \(t\rho=c_\rho\), the explicit lift therefore gives
\begin{equation}
 D_{\rm rt}LD_{\rm rt}^{-1}=\zeta_3L,\qquad
 \zeta_m^k=\zeta_3,
 \qquad \operatorname{ord}_{t=0}\rho=-1\equiv-1\pmod3.
\label{iv:k65:eq:OR.26}
\end{equation}
The central Cartier weights give the same character.
The deck derivative is \(\varrho=\zeta_3^2\), and
the weights on the orbit \((G',O',-G')\) are
\((\varrho,\varrho^{-1},1)\); translation by \(+G'\)
takes \(O'\) to \(G'\), then to \(-G'\), then to
\(O'\). Each target/source weight ratio is \(\zeta_3\).
Multiplication of all three by the fixed d-character
leaves those ratios unchanged.

For comparison of the whole-fibre factors, put
\(\widehat U=t^{-2}U_{\rm raw}\).
Its cusp divisor is \(C_1\), and the exact relations are
\[
 U=t\widehat U,\quad
 \widehat\rho=B_0^{-1}/\widehat U^3=t^3\rho=c_\rho t^2,
 \quad \widehat U=z^{-2k}aL.
\]
Their inverse changes multiply by the reciprocal powers.

\item Put \(h_0=t^n\) and choose the constant \(c_0\)
so that \(c_0^3=c_\rho^{-2n}\). Then
\[
 g_0=c_0t^n,\qquad g_0^3=h_0\rho^{-2n}.
\]
The divisor orders of the right side are \(-3n\) at
infinity, \(3n\) at zero, and zero at all other fibres.
The alternate coefficient \(\widehat g_0=c_0t^{-n}\)
satisfies
\(g_0U^{-2n}=\widehat g_0\widehat U^{-2n}\).
The ordinary endpoint and its inverse are
\begin{equation}
 C_r=r^{2nk}g_0U^{-2n}:X_{\zeta_3r}\longrightarrow X_r,
 \qquad C_r^{-1}=r^{-2nk}g_0^{-1}U^{2n}.
\label{iv:k65:eq:OR.27}
\end{equation}
The powers of \(U\) use
\eqref{iv:k65:eq:shorter-Cartier-lift} at each successive
source point. In rational frames their coefficients are
\(r^{2k}c_0t^3/[f(p-G)f(p-2G)]\) for \(n=1\),
and \(r^{-2k}c_0t^{-3}f(p)f(p+G)\) for \(n=-1\).
The source maps are respectively \(p-2G\) and \(p+2G\).
At the cusp, \(\operatorname{div}U^2=-(C_0+C_1)\),
so the whole-fibre divisor of \(g_0U^{-2n}\) is zero.
Its remaining Cartier coefficient is a unit at both nodes
by the same regular-local-ring argument used above.
At type II all its coefficients are units. The maps commute
with the suspension; \((\zeta_3r)^m=r^m\), so they
descend to its ordinary quotient.

In \eqref{iv:k65:eq:OR.5} set the root coordinate
\(\sigma=z\). Increasing \(v\) by \(1/3\) changes
the full suspension column by \(k\delta\); hence the
attachment difference is
\(nk\log z\,\delta/(2\pi i)\).
The ordinary coefficient of \eqref{iv:k65:eq:OR.27} on
the root is \(r^{2nk}g_0z^{-2nk}a^{-2n}\).
Subtracting that attachment difference multiplies it by
\(z^{-nk}\). The full cap arrow and its inverse are thus
\[
 b_{\rm cap}=r^{2nk}g_0z^{-3nk}a^{-2n}
             =r^{2nk}c_0a^{-2n},\qquad
 C_{\rm cap}=b_{\rm cap}L^{-2n},\quad
 C_{\rm cap}^{-1}=L^{2n}b_{\rm cap}^{-1}.
\]
This coefficient is nonzero, invariant under the root deck,
and includes its constant. The two complete attachment squares are
\begin{equation}
 \Phi_r C_r=C_{\rm cap}\Phi_{\zeta_3r},\qquad
 C_r^{-1}\Phi_r^{-1}
             =\Phi_{\zeta_3r}^{-1}C_{\rm cap}^{-1}.
\label{iv:k65:eq:shorter-cap-square}
\end{equation}
Write the cap generator as \(A_r=r^nA_0\).
Its translation and scalar factors commute with \(L\)
by the full flat-line calculation above; its root deck
factor gives \(LA_0L^{-1}=\zeta_3^{-1}A_0\).
Consequently
\begin{equation}
 C_{\rm cap}A_{\zeta_3r}C_{\rm cap}^{-1}
       =\zeta_3^n\zeta_3^{2n}A_r=A_r.
\label{iv:k65:eq:OR.28}
\end{equation}
The reciprocal square follows by inversion. The fixed
d-character commutes with each factor. These arrows extend
over the central root fibre and descend with that character.

\item We now give the complete bounded cusp arrow. Denote the
source period with logarithm u by \(h_{\rm src}\).
The period identities in \cref{iv:k65:part:source-cap} give
\(h_{\rm src}=h^2B\), with inverse \(B^{-1}h^{-2}\).
For coherent full logarithms put
\(R=\log\rho/(2\pi i)\), \(L_U=\log U/(2\pi i)\)
on the translation cover, and \(g_*=\log g_0/(2\pi i)\).
Choose their constant branches so that the norm identities read
\[
 3L_U=-\gamma+mv\delta-R\delta,
 \qquad 3g_*=-ns-2nR.
\]
This fixes the chosen cube root \(c_0\); changing that
root is the scalar map specified below. Since R has cusp
valuation one, the valuation vector of U is \((1,0)\).
The vector of \(C_r\) is therefore \((-2n,-n)\).
Multiplying by \(h_{\rm src}^n\), whose vector is
\((2n,n)\), gives the bounded map on the same quotient.
Its inverse uses \(h_{\rm src}^{-n}\).
Using \(m=3k\) gives the equality of full logarithms
\begin{equation}
 \begin{split}
 nu-2nL_U+(2nkv+g_*)\delta
   &=\frac n3K-\frac{ns}3\delta=\tau(v),\\
 \tau(v)&=\frac n3(D+2mv\delta).
 \end{split}
\label{iv:k65:eq:OR.29}
\end{equation}
In particular every periodic unit and reference constant
in u, \(\gamma\), U and \(\rho\) enters this identity.

Multiply \(c_0\) by the specified cube root of unity
\(e^{-4\pi ink/3}\), and put \(a_*=-2nk/3\).
This multiplies \(C_r,C_{\rm cap}\) by that scalar
and their inverses by its reciprocal; their norm and cap
squares remain the displayed identities.
The bounded closing and inverse, at the unchanged q, are
\[
 (Z,V,q)\mapsto(A_sZ,D_sV,q),\qquad
 (Z',V',q)\mapsto(A_s^{-1}Z',D_s^{-1}V',q),
\]
where
\[
 A_s=e^{2\pi inD_1/3},\qquad
 D_s=e^{2\pi i(nD_2/3+2nkv-2nk/3)}.
\]
Their first and second vertex maps are
\((a,b,c)\mapsto((A_sD_s)^{-1}a,A_sb,D_sc)\)
and \((u_0,v_0,w_0)\mapsto
(A_sD_su_0,D_s^{-1}v_0,A_s^{-1}w_0)\).
Reciprocal coefficients give both inverses. They preserve
the coordinate product q and the full transitions
\eqref{iv:k65:eq:OR.10}. On the common Cox space their map is
\[
 (z_0,z_4,z_1,z_2)\longmapsto
 ((A_sD_s)^{-1}z_0,z_4,A_sz_1,D_sz_2),
\]
with inverse given by the reciprocal diagonal entries.
It commutes with the auxiliary and physical circles and
preserves both stability loci. The four quotient charts and
inverses in \cref{iv:k65:part:native-flop} therefore extend it
over both vertices in either fan. The period reindexing and its
inverse use the cone maps of \eqref{iv:k65:eq:OR.3}.

Define the extending origin on the parameter cover by
\(\sigma(v)=nvD+nmv(v-1)\delta\), with origin map
\(z_{\rm tor}\mapsto z_{\rm tor}+\sigma(v)\) and inverse
subtraction. Direct subtraction and addition give
\begin{equation}
\begin{gathered}
 \sigma(v+1/3)-\sigma(v)=\tau(v)+a_*\delta,\\
 \sum_{j=0}^2\{\tau(v+j/3)+a_*\delta\}
              =nD+2nmv\delta.
\end{gathered}
\label{iv:k65:eq:OR.30}
\end{equation}

\item On the ordinary chart, the three endpoint arrows compose to
\[
 C_rC_{\zeta_3r}C_{\zeta_3^2r}
   =r^{6nk}g_0^3U^{-6n}
   =t^n B_\lambda^{2n}.
\]
The parameter factors contribute
\(\zeta_3^{6nk}=1\); the added constant scalar also
has cube one. The second equality uses
\(U^3=\rho^{-1}B_0^{-1}\), the rational norm equation,
and \(B_\lambda=r^mB_0\).
After all three source-period reindexings, its logarithm is
\(3nu-ns\delta+2n\gamma=nD+2nmv\delta\), agreeing
with \eqref{iv:k65:eq:OR.30}.

On the universal parameter cover \(r=e^{2\pi iv}\),
let \(C_v\) denote the endpoint from \(v+1/3\) to v.
The forward parameter arrow and its inverse are
\[
 (x,v)\mapsto(C_v^{-1}x,v+1/3),\qquad
 (x',v')\mapsto(C_{v'-1/3}x',v'-1/3).
\]
Their third iterate is the inverse of \(t^nB_\lambda^{2n}\)
followed by \(v\mapsto v+1\). The one-turn gluing
is multiplication by \(t^n\), and \(B_\lambda\) is
a period on the quotient. Thus the arrow has order three
on the constructed r-family. It is free because it sends
\(r\ne0\) to \(\zeta_3r\). The source, line, node and
cap formulas show that it is holomorphic with the displayed
inverse on the whole common parameter domain.
Its finite quotient is therefore the proper holomorphic
family over \(0<|w|<\varepsilon^3\), \(w=r^3\),
with \(\lambda=w^k\). A local cube root of w identifies
this quotient with the original family on that parameter
chart; its other two choices are precisely these deck maps.
This also proves the smoothness and the stated full domain
for both fans, the original type-II quotient and every
fixed integral d-character.
\end{enumerate}

\item\label{iv:k65:part:shorter-seams}
\textit{The three seams and the shorter sphere class.}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Use the origin \(\sigma(v)\) and closing
\(c_{\rm add}(v)=\tau(v)+a_*\delta\) of
\eqref{iv:k65:eq:OR.30}. Choose any \(r_*\) in the
stated punctured disc and \(v_*\) with \(r_*=e^{2\pi iv_*}\).
On its cut shorter circle put
\(v_\upsilon=v_*+\upsilon/3\), \(0\le\upsilon\le1\), and use the
product coordinate
\[
 \xi=z_{\rm tor}+\sigma(v_\upsilon)-\sigma(v_*),\qquad
 z_{\rm tor}=\xi-\sigma(v_\upsilon)+\sigma(v_*).
\]
The closing sends \(z_{\rm end}\) to
\(z_{\rm end}+c_{\rm add}(v_*)\).
Since \(\sigma(v_*+1/3)-\sigma(v_*)=c_{\rm add}(v_*)\),
the two product coordinates agree at that seam.
For the two components of
\(\sigma(v_\upsilon)-\sigma(v_*)\), let their exponentials
be \(A_\upsilon,D_\upsilon\). The two native vertex maps are
\[
 (a,b,c)\mapsto((A_\upsilon D_\upsilon)^{-1}a,A_\upsilon b,D_\upsilon c),\qquad
 (u_0,v_0,w_0)\mapsto
       (A_\upsilon D_\upsilon u_0,D_\upsilon^{-1}v_0,A_\upsilon^{-1}w_0).
\]
Their inverses use reciprocal coefficients at the same
\(q=abc=u_0v_0w_0\). Substitution in
\eqref{iv:k65:eq:OR.10} preserves its full \(C_2\)
transition \((a,b,c)\mapsto(a^{-1},ab,ac)\).
Thus the two charts give a closed native \(C_2\) product,
including every zero-coordinate stratum. Choose an invariant rounded
tube T in its fixed model and pull it back by these
inverse products. The full boundary products identify the
resulting tubes at the shorter seam.

On their complement choose a horizontal field \(H_0\)
and average it over the physical circle.
For the boundary product \(b_\upsilon\), the prescribed field is
\(H_1=\partial_\upsilon-(d_xb_\upsilon)^{-1}\partial_\upsilon b_\upsilon\).
With a collar cutoff \(\beta\), the field
\(H_0+\beta(H_1-H_0)\) extends it over the complement.
Its flow exists for the entire circle by compactness,
and backward flow is its inverse. Denote its relative
return by \(f_w\). It fixes the native boundary product.
Affine interpolation between two such fields, fixed on
that collar, gives an isotopy of their relative returns.
These are the same field and inverse-flow constructions
as in \cref{iv:k65:part:closed-star}.

\item Put
\(c(v)=\exp(2\pi i c_{\rm add}(v))\) and
\(e(v)=c(v)^{-1}\) in the character torus.
On the jth sheet of the triple pullback use
\begin{equation}
 P_j(v)=\prod_{h=0}^{j-1}e(v+h/3)^{-1},\qquad
 P_j(v)^{-1}=\prod_{h=j-1}^{0}e(v+h/3),
 \quad j=0,1,2,3.
\label{iv:k65:eq:OR.31}
\end{equation}
An empty product is the identity. These are translations
at the same source q and hence commute; the displayed
reverse order also gives their inverse before using that
commutation. Their full logarithms are
\[
\begin{array}{c|c}
 j&\log P_j/(2\pi i)\\\hline
 0&0\\
 1&nD/3+(2nkv-2nk/3)\delta\\
 2&2nD/3+(4nkv-2nk/3)\delta\\
 3&nD+6nkv\delta.
\end{array}
\]
Each entry includes the entire bounded column D and
its reference constants. Adjacent products satisfy
\(P_{j+1}(v)=c(v+j/3)P_j(v)\), with reciprocal
square \(P_{j+1}^{-1}=P_j^{-1}c(v+j/3)^{-1}\).
The last product is the complete bounded one-r-turn
closing \(\exp(2\pi i(nD+2nmv\delta))\).

For the full family write \(r_v=e^{2\pi iv}\) and
\(\mathcal C_j(v)=C_{r_v}C_{\zeta_3r_v}\cdots
C_{\zeta_3^{j-1}r_v}\), with \(\mathcal C_0=1\).
On the interval \(\theta=(j+\upsilon)/3\), the covering to
the shorter family is
\[
 (x,\theta)\longmapsto(\mathcal C_j(v_*+\upsilon/3)x,\upsilon).
\]
Its inverse on that sheet uses the reverse reciprocal
product and \(\theta=(j+\upsilon)/3\).
At an adjacent seam,
\(C_{r_v}\mathcal C_j(v+1/3)=\mathcal C_{j+1}(v)\).
At the final seam the ordinary identity is
\(\mathcal C_3=t^nB_\lambda^{2n}\), as proved in
\cref{iv:k65:part:shorter-endpoint}.
The corresponding root-cap products are
\[
 \mathcal C_{j,\rm cap}
  =\left(\prod_{h=0}^{j-1}b_{\rm cap}(\zeta_3^hr_v)\right)L^{-2nj},
 \qquad
 \mathcal C_{j,\rm cap}^{-1}
  =L^{2nj}\prod_{h=j-1}^{0}b_{\rm cap}(\zeta_3^hr_v)^{-1}.
\]
Induction in the exact squares
\eqref{iv:k65:eq:shorter-cap-square} and
\eqref{iv:k65:eq:OR.28} proves both cap seam squares.
At type II these are the original ordinary line maps.
After source-period reindexing the same products are
exactly \(P_j\). The equalities hold as full functions
on the overlap collars, so all derivatives agree there.
Since \(d\upsilon=3d\theta\), the pulled-back horizontal
field has the corresponding factor three in \(\theta\).
It makes the same relative transport on each sheet, with the
displayed seam identification. Its return is
\(f_w\circ f_w\circ f_w\).

\item We compare this native product with the r-product
used in \cref{iv:k65:part:ordinary-return}.
The two full cut logarithms, for a parameter increment
\(\theta\), are
\[
\begin{aligned}
 \mathcal Q(\theta)&=\sigma(v+\theta)-\sigma(v)
 =n\theta D+nm(2v\theta+\theta^2-\theta)\delta,\\
 \mathcal L(\theta)&=n\theta D+2nm\theta(v+\theta)\delta.
\end{aligned}
\]
Their difference is \(-nm\theta(\theta+1)\delta\).
Here \(\mathcal L\) is the full linear-cut product of
\eqref{iv:k65:eq:OR.9} before its protected cutoff.

To use constant endpoint germs, choose a smooth nondecreasing
traversal \(\chi:[0,1]\to[0,1]\), equal to zero and
one on the two endpoint collars. All source and parameter
coefficients in the following comparison are evaluated
at \(v+\chi(\theta)\). This traversal gives the same
relative return: for a fixed global horizontal field let
\(F_{a,b}\) be its flow from parameter a to b.
The fibre maps \(F_{\theta,\chi(\theta)}\) and
\(F_{\chi(\theta),\theta}\) are inverse and agree
with the endpoint identifications. Pull back all source
and cap charts by these flows. On the associated physical
line the arrow is \([x,z]\mapsto
[F_{\theta,\chi(\theta)}(x),z]\), with reverse flow as inverse.
Let \(\chi_{\rm old}\) be the protected cutoff in
\eqref{iv:k65:eq:OR.9}, and put
\(\chi_c=\chi_{\rm old}\circ\chi\).
On this same pulled-back family interpolate
\(\chi_{c,s}=(1-s)\chi_c+s\chi\), \(0\le s\le1\).
The complete product logarithm is
\[
 n\chi_{c,s}D+2nm\chi_{c,s}(v+\chi)\delta.
\]
Its difference from the initial cutoff logarithm is
zero on both endpoint collars. These coefficients give
an isotopy of the native boundary maps. Its velocity
extends to a collar by a cutoff; the flow and backward
flow extend it over the complement and are the identity
on the endpoint collars. At \(s=1\) this is exactly
the traversed linear cut \(\mathcal L(\chi)\).

The complete comparison from the traversed \(\mathcal L\)-product
to the \(\mathcal Q\)-product is the physical-circle map
\[
 \varepsilon(\theta)
  =e^{-2\pi inm\chi(\theta)(\chi(\theta)+1)},\qquad
 \mathcal G_\theta(Z,V,q)=(Z,\varepsilon(\theta)V,q).
\]
Its inverse uses \(\varepsilon^{-1}\). It equals one
on both endpoint collars, since the terminal exponent is
\(-2nm\). In the positive normal charts the map is
\[
 (Z,\eth,\mho)\mapsto
 (Z,\varepsilon^{-1}\eth,\varepsilon\mho),
 \qquad q_H\mapsto q_H\varepsilon^{-1}.
\]
It fixes the Hopf orbit vector \(q_Hi\overline{q_H}\).
Thus its orbit-cap map is the identity and its spinor
map is the displayed right complex multiplication,
with reciprocal inverse. On the finite cap its map is
\(\Phi_r\varepsilon\Phi_r^{-1}\), with inverse
\(\Phi_r\varepsilon^{-1}\Phi_r^{-1}\); these are
the same physical-circle action in the full cap coordinates.
They commute with the original suspension and d-character.
The physical line is multiplied by \(\varepsilon\),
its dual by \(\varepsilon^{-1}\).
The total tangent map over the parameter interval is
\[
 (v_x,a)\mapsto(d_x\mathcal G_\theta\,v_x+
                    a\,\partial_\theta\mathcal G_\theta,a),
\]
with inverse obtained by subtracting the second term
and applying \((d_x\mathcal G_\theta)^{-1}\).
Transport by these complete maps identifies the two
relative returns. The full circle-valued loop is used
here; the cutoff interpolation just described concerns
the cutoffs with identical endpoint germs.

In the marked relative group of
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} and \hyperref[iv:k23:part:central-sign]{the oriented-plumbing paragraph} of \cref{night:P3K.23},
the free quotient map is
\((\mu,\nu,s)\mapsto(\mu,\nu)\).
Its inverse on the quotient sends \((a,b)\) to the
class of \(\mathsf L^a\mathsf R^b\).
The preceding sheet and product maps identify the
covered return with the r-return of
\cref{iv:k65:part:ordinary-return}. The integral inverse
of doubling there sends \eqref{iv:k65:eq:OR.20} to
\((-m,m)=(-3k,3k)\).
Tripling on the free lattice has image \(3\mathbb Z^2\)
and inverse \((a,b)\mapsto(a/3,b/3)\) on that image.
Since the covered return is \(f_w^3\), it follows that
\begin{equation}
 3(\mu_w,\nu_w)=(-3k,3k),\qquad
 (\mu_w,\nu_w)=(-k,k).
\label{iv:k65:eq:OR.32}
\end{equation}

\item We give the positive-fan normal and cap maps for
the same covering. The source, physical line and period
dictionary are those of \cref{iv:k65:part:positive-index},
with inverse there. For any full bounded coefficient
map \((Z,V)\mapsto(fZ,hV)\) above, the positive charts
of \eqref{iv:k34:eq:normal-charts} carry
\[
 (Z,\eth,\mho)\mapsto(fZ,h^{-1}\eth,hf^{-1}\mho).
\]
The inverse uses \((f^{-1},h,h^{-1}f)\) at the same
\(q=Z\eth\mho\). The second-chart triple is
\((f^{-1},f/h,h)\), with reciprocal inverse.
For example, in fixed-curve Cox coordinates
\[
 Z=\widehat z_4/\widehat z_0,\quad
 \eth=\widehat z_0\widehat z_1,\quad
 \mho=\widehat z_0\widehat z_2,\quad
 V=\widehat z_4\widehat z_2,
\]
the homogeneous arrow is
\[
 (\widehat z_0,\widehat z_4,\widehat z_1,\widehat z_2)
 \mapsto(f^{-1}\widehat z_0,\widehat z_4,
                    (f/h)\widehat z_1,h\widehat z_2).
\]
Its reciprocal and both affine quotient charts prove
the same identities also at zero normal coordinates.

The quaternion and its inverse are
\[
 q_H=(1+jZ)(\eth+j\overline\mho),\qquad
 \eth+j\overline\mho=(1+jZ)^{-1}q_H,
\]
and the second chart uses \(Z^{-1}+j\), as in
\eqref{iv:k34:eq:normal-quaternion}.
The full map is
\[
 q_H\mapsto(1+jfZ)
      (h^{-1}\eth+j\overline{h/f}\,\overline\mho).
\]
First recover Z and then divide the two normal
coefficients by \(h^{-1},\overline{h/f}\) for its inverse.
The positive coefficient map \(\Sigma\) uses
\((|f|,|h|^{-1},|h/f|)\), with reciprocal inverse;
its target normal metric is pulled back by \(\Sigma^{-1}\).
In the transported Hopf coordinates its orbit map is
the identity. This is the explicit metric and orbit
square in \eqref{iv:k34:eq:normal-full-map}.

For continued arguments \(\phi_f,\phi_h\), the
unitary factor and its inverse are
\[
 q_H\mapsto j_*q_Hi_*,\quad
 q_H\mapsto j_*^{-1}q_Hi_*^{-1},\qquad
 j_*=e^{-i\phi_f/2},\quad i_*=e^{i(\phi_f/2-\phi_h)}.
\]
Both factors are complex, so these arrows commute with
\(q_H\mapsto q_He^{-i\phi}\). Their orbit map is
\(\operatorname{Ad}_{j_*}\), with reciprocal inverse.
Changing \(\phi_f,\phi_h\) by \(2\pi a,2\pi b\)
multiplies both factors by \((-1)^a\), leaving these
spinor and orbit maps unchanged. Thus odd winding and
every fixed d-character are included.

For completeness the positive fixed-sphere factor also
extends over its three-ball. At \(q=0\), put
\(a=|f(0)|>0\), \(\beta_a=(a^2-1)/(a^2+1)\), and write
\(y=y_i i+y_\perp\) in that ball. The map and inverse are
\[
 B_a(y)=\frac{y_i-\beta_a}{1-\beta_ay_i}i+
        \frac{\sqrt{1-\beta_a^2}}{1-\beta_ay_i}y_\perp,
 \qquad B_a^{-1}=B_{a^{-1}}.
\]
The denominator is positive on the closed ball, and
\[
 1-|B_a(y)|^2=
       \frac{(1-\beta_a^2)(1-|y|^2)}{(1-\beta_ay_i)^2}.
\]
On its boundary this is the stereographic map
\(Z\mapsto aZ\). In the transported normal frame,
the cap map on \(D^3\times S^2\) is therefore
\[
 (y,\omega)\mapsto
 (\operatorname{Ad}_{j_*}B_a(y),
                    \operatorname{Ad}_{j_*}\omega),
\]
with inverse
\((y',\omega')\mapsto
(B_{a^{-1}}\operatorname{Ad}_{j_*^{-1}}y',
\operatorname{Ad}_{j_*^{-1}}\omega')\).
Its normal spinor arrow is the full \(j_*q_Hi_*\)
above. These maps are orientation preserving, since
they are joined through the same formulas to the identity
and have the displayed smooth inverses.
Direct substitution gives \(B_{a_1}B_{a_2}=B_{a_1a_2}\).
The complex-axis rotation \(\operatorname{Ad}_{j_*}\)
commutes with \(B_a\), so the cap maps obey the same
full coefficient composition law as their boundary maps.

The full normal germ is carried to this normal-bundle
map by \(F_s=R_s^{-1}FR_s\), where \(0\le s\le1\) and
\(R_s(Z,\eth,\mho)=(Z,s\eth,s\mho)\).
Explicitly its coefficients are
\((f(s^2q),h(s^2q)^{-1},h(s^2q)/f(s^2q))\);
their reciprocals give the inverse, and the formula
extends at \(s=0\). A collar cutoff on the velocity
\((\partial_sF_s)F_s^{-1}\) gives a flow \(\Psi_s\)
with \(\Psi_0=1\). The extended full-germ map is
\(\Psi_1F_0\), with inverse \(F_0^{-1}\Psi_1^{-1}\);
on the specified collar it is \(F_1\).
It is the source-height-preserving normal comparison
of \cref{iv:k34:part:positive-normal} of \cref{iv:correction:P3K.34}.
The full coefficient cocycle, its continued arguments
and all their parameter derivatives obey
\eqref{iv:k34:eq:normal-seam}. Pulling every factor
back along the three parameter sheets therefore makes
the normal, spinor, metric and cap seam squares commute.

\item The maps \(\mathcal C_j\), their derivative
maps and the cap arrows just given define an oriented
degree-three covering of the completed positive normal
traces. The source arrows are holomorphic, the cap maps
above preserve orientation, and the parameter-sheet
inverse has positive derivative \(1/3\).
On each sheet the line arrow is its full
physical-circle lift; its inverse is the reciprocal
line arrow at the recovered source point. The dual
line uses the reciprocal coefficient. For the unit
normal sphere, the induced arrow is
\(v\mapsto d\mathcal C_j(v)/|d\mathcal C_j(v)|\),
with inverse obtained from \(d\mathcal C_j^{-1}\)
and the transported metric. The tangent arrow is
\(d\mathcal C_j\) together with the parameter
covering derivative; its inverse on a sheet is the
derivative of the displayed sheet inverse.
These maps agree with the stable tangent and line
arrows in \cref{iv:k34:part:shorter-cover} of \cref{iv:correction:P3K.34} under the
dictionary \((\nu,\mathcal D,\mathcal M)=(n,D,M)\)
and its inverse. The cap construction is the same
one in \cref{iv:k34:part:cap-comparison}.

Write \(\widehat B_r,\widehat B_w\) for these completed
normal-sphere six-manifolds, \(p:\widehat B_r\to\widehat B_w\)
for the covering, and \(x_M=c_1(M)\) for the physical line.
The constructed arrows give
\[
 x_{M,r}=p^*x_{M,w},\qquad
 p_1(T\widehat B_r)=p^*p_1(T\widehat B_w),\qquad
 p_*[\widehat B_r]=3[\widehat B_w].
\]
Thus both integer characteristic pairings multiply by
three. The r-values in \eqref{iv:k65:eq:OR.8} give
\[
 3(k_{M,w},\ell_{M,w})=(6k,24k),\qquad
 (k_{M,w},\ell_{M,w})=(2k,8k),\qquad
 A_{M,+,w}=\frac{4(2k)-8k}{24}=0.
\]
The physical cap map \eqref{iv:k68:eq:PL.3}, including
its Hopf and inverse-clutch orientation maps, therefore
gives \([\Sigma_{+,w}]=0\) in \(\mathbb Z/28\).

The common Cox arrow of \eqref{iv:k65:eq:OR.21}
uses the same full coefficients on the shorter family.
It carries both completed rulings and their cap squares.
Their oriented common-link map is
\((y,q_H)\mapsto(q_H^{-1}yq_H,q_H)\), with inverse
\((y,q_H)\mapsto(q_Hyq_H^{-1},q_H)\).
The marked relative coordinates therefore transform by
\eqref{iv:k65:eq:OR.23}:
\[
 (\mu,\nu,s)\mapsto(-\nu,\mu+2\nu,s+\nu),\qquad
 (\mu',\nu',s')\mapsto
                  (\nu'+2\mu',-\mu',s'+\mu').
\]
With \eqref{iv:k65:eq:OR.32}, the central coordinate
changes by k. Extension by the identity sends the two
free generators to zero and the oriented central
generator to \(+1\), as in
\hyperref[iv:k23:part:generators]{the relative-generator paragraph} and \hyperref[iv:k23:part:central-sign]{the oriented-plumbing paragraph} of \cref{night:P3K.23}.
It follows that
\[
 [\Sigma_{+,w}]=[\Sigma_{-,w}]+k,
 \qquad [\Sigma_{-,w}]=-k.
\]
This proves the shorter row of \eqref{iv:k65:eq:OR.1}
for both numerator signs and every fixed d-character.
For \(k=1\), \(\lambda=w\) and the class is \(27\).
For a residue \(a\in\{0,\ldots,27\}\), the positive
integer \(k=28-a\) gives that residue, with its
constructed cap order \(m=3k\) and parameter domain.
\end{enumerate}

\end{enumerate}
\end{proof}

\begin{theorem}[Characteristic pairs on selected-cusp vertical fans]
\hypertarget{tag-02VD}{}\label{night:P3K.66}
\StatementRecord{night:P3K.66}{proved}{02VD}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.8}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{night:P3K.42}, \SeriesRef{iv:correction:P3K.46}, \SeriesRef{iv:correction:P3K.6}, \SeriesRef{night:P3K.63}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.7}}
Use the selected-cusp charts of \cref{night:P3F.54}.
Its source and marked section are
\[
 y^2=x^3+3r_{\rm src}(u_{\rm src})x^2+tx+1,\qquad G=(0,1),\qquad
 r_{\rm src}(u_{\rm src})=\frac{1-2u_{\rm src}^3}{3u_{\rm src}^2}.
\]
Choose either \(E_7\) one-cap datum of \cref{night:P3F.41}, with
source line \(\mathcal M_{\rm src}=\mathcal O(aG-O)\),
marked section \(Q_{\rm src}=bG\), suspension over
\(t_{-Q_{\rm src}}\), and
\[
 (a,b,m_{\rm cap})=(2,1,4p+3),\ p\ge0,
 \qquad\hbox{or}\qquad
 (a,b,m_{\rm cap})=(1,2,4p),\ p\ge1.
\]
The selected whole-fibre zero is
\(t_0=u_{\rm src}^2-2/u_{\rm src}\).
Keep the norm numerator \(\nu\in\{1,-1\}\), prescribed
finite character, full line and annular maps, and fixed sufficiently
small nonzero scalar. The only logarithmic cap is at \(III^*\);
the coalescing finite pair has its original filling.
Let \(u_*^3=-1\) and use the analytic branch
\[
 u_{\rm src}+u_{\rm src}^{-2}=\rho^2,\qquad u_{\rm src}(0)=u_*.
\]
Choose a positive radius \(\rho_0\) in the common domain of these
source and cap charts. The parameter loop is
\(\rho=\rho_0e^{2\pi i\theta}\), \(\theta\in\mathbb R/\mathbb Z\),
with the scalar fixed. For every \(n\in\mathbb Z\), complete the
cusp with the physical vertical-edge fan \(T_n=T(e_1+ne_2,e_2)\).

Let \(M\) be the physical circle line and \(U=M^*\) its
meridian-one dual. In the oriented Jin completion, put
\(k_L=\int c_1(L)^3\), \(\ell_L=\int p_1c_1(L)\) and
\(A_L=(4k_L-\ell_L)/24\). Then
\begin{equation}\label{iv:k66:eq:pairs}
\begin{aligned}
 (k_U,\ell_U)&=(6+18n(n-1),0),& A_U&=1+3n(n-1),\\
 (k_M,\ell_M)&=(-6-18n(n-1),0),& A_M&=-1-3n(n-1).
\end{aligned}
\end{equation}
The oriented physical sphere class is \(A_M\pmod{28}\).
In the ordered relative generators of \eqref{iv:k23:eq:K23.5},
the native fixed-star free pair is \((0,-6-18n(n-1))\).
The ordinary plumbing entries are
\(V_{00}=18n(n-1)\) and \(\delta_0=-12-18n(n-1)\).
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item \textbf{The physical line and the two Hopf transfers.}
\phantomsection\label{iv:k66:part:dual-transfer}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Write \(V=|V|e^{2\pi i d}\) for the physical line
coefficient. A real principal connection \(A\), with
\(A(\partial_d)=1\), gives \(\nabla_M=d+2\pi iA\).
The convention \(c_1=(i/2\pi)F_\nabla\) therefore gives
\begin{equation}\label{iv:k66:eq:EC.1}
 x_M=c_1(M)=-dA,\qquad U=M^*,\qquad x_U=c_1(U)=dA.
\end{equation}
For a nonzero vector \(v\), the line map is
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(cv)=c^{-1}D_M(v).
\]
The Hermitian form is linear in its second argument. In a local
frame \(e\), this map and its inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e,
 \qquad z,\zeta\in\mathbb C^*.
\]
For \(e'=he\), the dual frame is \(e'^*=h^{-1}e^*\),
which proves agreement of both formulas on overlaps. Thus every
full scalar gauge is carried to its reciprocal.

Apply \hyperref[iv:k68:part:spinor-map]{the quaternionic cap construction}
of \cref{night:P3K.68} to the Cartier and Cox frames of this source. Its normal maps are
\[
 Q(z_0,z_1)=(\overline {z_1},-\overline {z_0}),\qquad Q^{-1}=-Q.
\]
They have real determinant \(+1\), obey \(Qg=gQ\) for the full
\(SU(2)\) transition \(g\), and invert the circle character.
With \(\varepsilon((z_0,z_1),(w_0,w_1))=z_0w_1-z_1w_0\),
the associated-line maps in these frames are
\[
 T_{[v]}(z)=\varepsilon(z,\,\cdot\,)|_{\mathbb Cv},
 \qquad
 T_{[v]}^{-1}(\varphi)=\frac{\varphi(v)Qv}{\|v\|^2}
\]
from the line over \([Qv]\) to \((\mathbb Cv)^*\) and back.
The identity \(T_{[v]}(Qv/\|v\|^2)=D_M(v)\) identifies the
nonzero-vector arrows. On the unit sphere the normal-disc extension
is \(Q\), with inverse \(-Q\); the projective map extends over
the three-disc by \(y\mapsto-y\). The cited construction proves
their agreement through the full transition matrices and scalar gauges.

\item\phantomsection\label{iv:k66:claim:period-one-tangent}
The Cox normal coordinate is
\(q_H=(1+jZ)(c_0+j\overline{c_1})\).
At a fixed base point its inverse first multiplies by
\((1+jZ)^{-1}\) and then reads the two complex coefficients.
Its real determinant is \((1+|Z|^2)^2>0\).
The physical action is \(q_H\mapsto q_He^{-2\pi it}\), so its
period-one tangent at \(1\) is \(-2\pi i\). This is the normal
coordinate and circle of the
\hyperref[iv:k68:part:hopf-orientation]{Hopf-orientation calculation}
of \cref{night:P3K.68}.
For \(z=q_Hiq_H^{-1}\), that calculation gives
\begin{equation}\label{iv:k66:eq:EC.2}
 [S^3_{q_H}]=-[S^1_\delta][S^2_z],\qquad
 \Omega_{\mathbb C^2}=d\delta\wedge dr\wedge\Omega_{S^2_z}.
\end{equation}
Here \(S^2_z\) has its outward orientation and is the actual
circle-first normal meridian. The normalized connection in
\eqref{iv:k68:eq:contact-normalization} has
\(\int_{S^2_z}dA=1\); hence the two meridian values are
\(\int x_U=1\), \(\int x_M=-1\).
On the regular source page, the identity on source points
identifies the physical line with \(\mathcal M_{\rm src}\).
The map \(D_M\) identifies the meridian line with its dual, giving
\(s^*x_U=-c_1(\mathcal M_{\rm src})\).
This carries the page-square terms in \cref{night:P3K.7} by
\((-c_1(\mathcal M_{\rm src}))^2=c_1(\mathcal M_{\rm src})^2\).

\item The complex exterior is \(D^3_y\times S^3_{q_H}\), and
the physical sphere is \(-\partial(D^3_y\times D^4_{q_H})\).
Use the first-to-second clutch convention
\[
 L=D^4_y\times S^3_{q_H},\qquad R=S^3_y\times D^4_{q_H},
 \qquad \Sigma_F=L\cup_F R.
\]
For the physical-line Hopf marking of \cref{night:P3F.22},
use the four-ball reflection
\(R_4(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\),
with inverse \(R_4\), and put \(y'=R_4(y)\), \(u_H=q_H\).
Its two product-piece maps and inverses have the formulas
\[
 (u_H,y')\longmapsto(R_4(y'),u_H),\qquad
 (y,q_H)\longmapsto(q_H,R_4(y)).
\]
These are the \hyperref[iv:k68:part:physical-transfer]{product-piece maps}
of \cref{night:P3K.68} for the present physical circle; they identify its Hopf pieces
with \(-R,-L\), respectively.
For the dual line, the corresponding maps are
\((u_H,y)\mapsto(y,u_H)\) and \((y,q_H)\mapsto(q_H,y)\),
giving \(+R,+L\). On nonzero lines their lifts are related
by \(\widetilde F_U=D_M\widetilde F_M D_M^{-1}\).
The cap extensions are \((u_H,y')\mapsto(Qu_H,R_4(y'))\)
and \((u_U,y_U)\mapsto(-Qu_U,R_4(y_U))\).
The full-clutch conjugation by these maps is the one in that
product-piece calculation. Its inverse-clutch formula gives
\begin{equation}\label{iv:k66:eq:EC.3}
 \lambda_M(F)=-\Sigma_{F^{-1}}=\Sigma_F,\qquad
 \lambda_U(F)=\Sigma_{F^{-1}}=-\Sigma_F.
\end{equation}
Here the relative free factors extend the seven-ball by
\cref{night:P3K.23}, and the disc-supported factor has the
inverse-clutch identity proved in the cited product-piece calculation.
The same piece maps identify the removed ball and both boundary
faces of \cref{night:P3F.8}. Equation \eqref{iv:k68:eq:PL.3}
therefore gives the physical sphere class \(A_M=-A_U\pmod{28}\).

\item Keep the contracting suspension coefficient \(\gamma_B\).
The source-line orientation is
\(\Omega_S\wedge d\log|V|\wedge dd\).
Moving the physical circle to the front and using the negative
radial derivative of the contraction gives the orbit orientation
\(\Omega_S\wedge d\gamma_B\). The positive physical parameter
orientation is consequently
\begin{equation}\label{iv:k66:eq:EC.4}
 \Omega_+=dr_q\wedge d\alpha\wedge du\wedge dv
                    \wedge d\gamma_B\wedge d\theta.
\end{equation}
The source coordinate is \(u+\tau v\), with
\(\operatorname{Im}\tau>0\), so its \((u,v)\) orientation is
positive. The exact parameter reversal from the positive family
to the Jin convention is
\[
 \mathcal R:[p,t]\longmapsto[p,1-t],\qquad
 \mathcal R^{-1}=\mathcal R.
\]
Indeed the positive-family relation \((p,1)\sim(f(p),0)\)
maps to Jin's relation \((p,0)\sim(f(p),1)\).
The same formula on the associated-line vectors carries the
full closing lift. It fixes the middle fibre and reverses the
oriented parameter. Thus
\[
 k_U=-\int_{\Omega_+}(dA)^3,\qquad
 k_M=+\int_{\Omega_+}(dA)^3=-k_U.
\]
Naturality of \(p_1\) under the same map and the dual-line
identity give \(\ell_M=-\ell_U\). The remaining curvature
calculation uses \(U\) and the displayed orientation dictionary.
\end{enumerate}

\item \textbf{Full periods and boundary connection coordinates.}
\phantomsection\label{iv:k66:part:periods-boundary}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The full source and line periods of
\cref{iv:k63:eq:SQ.1} are
\[
 h(Z,V)=(\kappa qZ,\alpha_LV),\qquad
 B(Z,V)=(gZ,\eta qV).
\]
All four multipliers are evaluated at the same source and
parameter point. Their inverse arrows multiply by the respective
reciprocal coefficients. For the integer fan parameter \(n\), use
\begin{equation}\label{iv:k66:eq:EC.5}
\begin{gathered}
 Z_n=Z,\quad V_n=Z^{-n}V,\qquad h_n=hB^n,\quad B_n=B,\\
 \kappa_n=\kappa g^n,\quad Q_n=\kappa_nq,\qquad
 \alpha_{L,n}=\alpha_L\eta^n\kappa^{-n}g^{-n^2},\quad
 g_n=g,\quad\eta_n=\eta g^{-n}.
\end{gathered}
\end{equation}
The character inverse is \((Z_n,V_n)\mapsto(Z_n,Z_n^nV_n)\),
and the period inverse is \(h=h_nB_n^{-n}\), \(B=B_n\).
The complete inverse coefficient dictionary is
\[
 \kappa=\kappa_ng_n^{-n},\quad g=g_n,\quad
 \eta=\eta_ng_n^n,\quad
 \alpha_L=\alpha_{L,n}\eta_n^{-n}\kappa_n^ng_n^{-n^2}.
\]
Substitution gives both identities. On matched toric charts these
are the mutually inverse unimodular character and cone maps in
\hyperref[iv:k63:part:quotient-products]{the quotient-product construction}
of \cref{night:P3K.63};
their dual cone coordinates agree, including along zero coordinates.

For each fixed \(n\), use its protected punctured cusp disc in
that construction, intersected with
\(0<|q|<e^{-4C}\) from \cref{iv:k63:eq:quotient-positive-determinant}.
Here \(C\ge1\) bounds the four original real unit logarithms
on their compact common domain. That same construction proves
the two contracting inequalities and positive period determinant
on this intersection. The source, line and cap maps are transported
by the displayed inverse on its fixed-exterior overlap.

The positive \(\rho\)-windings of
\((\kappa,\alpha_L,g,\eta)\) are \((-6,0,0,0)\), by
\cref{iv:k55:eq:GF.4,iv:k55:eq:GF.5} at the original characters.
The full based logarithms of the zero-winding factors are periodic.
We continue these prescribed logarithms in every formula below.

\item On a logarithmic boundary chart put
\begin{equation}\label{iv:k66:eq:EC.6}
\begin{gathered}
 z=\frac{\log Z}{2\pi i},\quad
 \ell=\frac{\log V}{2\pi i},\quad
 \tau=\frac{\log(\kappa q)}{2\pi i},\quad
 \mu=\frac{\log\alpha_L}{2\pi i},\\
 G_{\log}=\frac{\log g}{2\pi i},\quad
 \beta=\frac{\log(\eta q)}{2\pi i},\\
 (z,\ell)=u(1,0)+v(\tau,\mu)+d(0,1)+\gamma(G_{\log},\beta).
\end{gathered}
\end{equation}
The coefficient \(G_{\log}\) is the suspension logarithm;
the marked source section in the statement is \(G\).
The real coefficient map has the explicit inverse
\begin{equation}\label{iv:k66:eq:boundary-real-inverse}
\begin{gathered}
 \mathcal P=\begin{pmatrix}\operatorname{Im}\tau&\operatorname{Im}G_{\log}\\
                   \operatorname{Im}\mu&\operatorname{Im}\beta\end{pmatrix},\qquad
 \mathcal P^{-1}=\frac1{\det\mathcal P}
 \begin{pmatrix}\operatorname{Im}\beta&-\operatorname{Im}G_{\log}\\
                 -\operatorname{Im}\mu&\operatorname{Im}\tau\end{pmatrix},\\
 \binom v\gamma=\mathcal P^{-1}\binom{\operatorname{Im}z}{\operatorname{Im}\ell},\qquad
 u=\operatorname{Re}z-\operatorname{Re}\tau\,v
                         -\operatorname{Re}G_{\log}\,\gamma.
\end{gathered}
\end{equation}
The remaining component is
\begin{equation}\label{iv:k66:eq:EC.7}
 d=\operatorname{Re}\ell-\operatorname{Re}\mu\,v
                           -\operatorname{Re}\beta\,\gamma.
\end{equation}
In the notation of \cref{iv:k63:eq:quotient-period-inverse},
\(\mathcal P=-(2\pi)^{-1}M_0\), so
\(\det\mathcal P=\Delta/(4\pi^2)>0\) on the stated domain.
The imaginary and real equations verify both inverse compositions.
In particular the complete differential is
\[
 \mathrm d d=\mathrm d\operatorname{Re}\ell
 -\operatorname{Re}\mu\,\mathrm d v-v\,\mathrm d\operatorname{Re}\mu
 -\operatorname{Re}\beta\,\mathrm d\gamma
 -\gamma\,\mathrm d\operatorname{Re}\beta.
\]
Every coefficient and derivative of the full unit logarithms occurs
in this physical-line coordinate.

\item Put \(\alpha=\arg q/(2\pi)\), \(\theta=\arg\rho/(2\pi)\).
These angular coordinates are distinct from the multiplier \(\alpha_L\).
The two positive base deck arrows are
\begin{equation}\label{iv:k66:eq:EC.8}
\begin{aligned}
 (\alpha,u,d)&\longmapsto(\alpha+1,u-v,d-\gamma),\\
 (\theta,u,d)&\longmapsto(\theta+1,u+6v,d).
\end{aligned}
\end{equation}
They fix \(v,\gamma\) and the other base angle. Their inverses
subtract one from that angle and use, respectively,
\((u+v,d+\gamma)\) and \((u-6v,d)\).
The first follows from \((\tau,\beta)\mapsto(\tau+1,\beta+1)\);
the second from \(\tau\mapsto\tau-6\).
The periodic zero-winding logarithms have the same values after
either continuation. The four fibre deck arrows add an integer
to one of \(u,v,d,\gamma\) in the corresponding period frame.

Consequently
\begin{equation}\label{iv:k66:eq:EC.9}
 A_0=\mathrm d d+\alpha\,\mathrm d\gamma
\end{equation}
is invariant under all these arrows. For the first base arrow,
the two extra terms are \(-\mathrm d\gamma+\mathrm d\gamma\);
the second leaves both terms unchanged. It is invariant under
the four fibre translations and has \(A_0(\partial_d)=1\).
Thus it is a global real principal connection, with the complete
physical-coordinate expression determined by \eqref{iv:k66:eq:EC.7}.

\item The character map gives \((z_n,\ell_n)=(z,\ell-nz)\).
Its full period logarithms are
\[
 \tau_n=\tau+nG_{\log},\quad
 \mu_n=\mu+n\beta-n\tau-n^2G_{\log},\quad
 G_{\log,n}=G_{\log},\quad \beta_n^{\rm per}=\beta-nG_{\log}.
\]
Substitution in both complex coordinates of \eqref{iv:k66:eq:EC.6} gives
\begin{equation}\label{iv:k66:eq:EC.10}
 u_n=u,\qquad v_n=v,\qquad\gamma_n=\gamma-nv,\qquad d_n=d-nu.
\end{equation}
The inverse is \(u=u_n\), \(v=v_n\),
\(\gamma=\gamma_n+nv_n\), \(d=d_n+nu_n\).
These are inverse integral matrices of determinant one on the real
period lattices. They therefore descend with the full character
arrows to the boundary tori and preserve the physical circle.

In the new period coordinates choose
\begin{equation}\label{iv:k66:eq:EC.11}
 A_n=\mathrm d d_n+\alpha\,\mathrm d\gamma_n+6n\theta\,\mathrm d v.
\end{equation}
The \(\rho\) arrow sends \(d_n\) to \(d_n-6nv\) and
\(\theta\) to \(\theta+1\), so its two extra terms cancel.
The \(q\) arrow sends \(d_n\) to \(d_n-\gamma_n\) and
\(\alpha\) to \(\alpha+1\), giving the other cancellation.
It is also invariant under the four fibre translations and
has value one on the physical-circle generator.
Pull back along \eqref{iv:k66:eq:EC.10}. The exact difference is
\begin{equation}\label{iv:k66:eq:EC.12}
 A_n-A_0=\beta_n=-n\{\mathrm d u+(\alpha-6\theta)\mathrm d v\}.
\end{equation}
The \(q\) arrow changes the expression inside braces by
\(-\mathrm d v+\mathrm d v\), and the \(\rho\) arrow
changes it by \(6\mathrm d v-6\mathrm d v\).
Thus \(\beta_n\) is a global one-form on this boundary.
For the full periodic phase
\(\phi_\kappa=\operatorname{Re}\tau-\alpha+6\theta\), the same form is
\[
 \beta_n=-n\{\mathrm d u+(\alpha-6\theta+\phi_\kappa)\mathrm d v\}
                         +n\phi_\kappa\,\mathrm d v.
\]
This identity exhibits its full coefficient in the source coframe
\(\mathrm d u+\operatorname{Re}\tau\,\mathrm d v\), including the
reference constant and all source dependence of \(\phi_\kappa\).
\end{enumerate}

\item \textbf{The relative Cech line and its integral boundary obstruction.}
\phantomsection\label{iv:k66:part:cech-class-obstruction}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let \(\mathcal C_n\) be the completed cusp quotient family
over the positive \(\theta\) circle, and put
\(\mathcal C=\mathcal C_0\), \(\mathcal B=\partial\mathcal C\).
Use the periodic diffeomorphism
\(\Psi_n:\mathcal C_n\to\mathcal C\) of
\cref{iv:k63:eq:SQ.9}. Its inverse is the reversed source,
graph, normal and ball flow, with the reciprocal Cartier
spinor map \(Y_n^{-1}\) of \cref{iv:k63:eq:SQ.8}.
In this comparison write
\[
 \mathcal U_n=(\Psi_n^{-1})^*\mathcal U_n^{\rm actual};
 \qquad\text{the reverse transport is }\Psi_n^*.
\]
On the outer collar \(\Psi_n\) preserves the piece
coefficients \((u,v,\gamma_n)\). Write \(\gamma=\gamma_n\)
on this common piece; the exterior coefficient is
\(\gamma_{\rm ext}=\gamma+nv\) by
\eqref{iv:k66:eq:EC.10}. The full source, metric and
physical-line maps used in these pullbacks are those of
\hyperref[iv:k63:part:source-cap]{the completed source and cap comparison}
of \cref{night:P3K.63}.

\item Use the graph map \(b:\mathcal C\to\mathbb R/\mathbb Z\)
in \hyperref[iv:k63:part:boundary-shear]{the integral Euler-line construction}
of \cref{night:P3K.63},
with boundary value \(v\). Its normalization-sphere restriction
has a periodic real lift, because the parameter generator is
represented by the marked zero section where that map is zero.
For the supported function \(h=\chi\widetilde b\) there,
the replacement \(b'=b-h\) is zero on a smaller fixed tube
and extends as zero over \(D^3\times S^2\).
The homotopy is \(b_t=b-th\), and its reverse uses
\(b_{1-t}\). Henceforth \(b\) denotes this completed map,
whose boundary value remains \(v\).

Define the line \(\mathcal T\) by the coefficient arrow
on the parameter cut
\begin{equation}\label{iv:k66:eq:EC.13}
 (\theta,p,w)\longmapsto
       (\theta+1,p,e^{2\pi i b(p)}w).
\end{equation}
Here the source point at the second end is read through
the given periodic family closing map. The inverse reads
the source point through its inverse and multiplies the
coefficient by \(e^{-2\pi i b}\). Periodicity of \(b\)
makes these two composites the identity. Before the
supported change, its line-coordinate map is
\(w'=e^{-2\pi i\theta h}w\), with inverse
\(w=e^{2\pi i\theta h}w'\); its parameter multiplier
is exactly \(e^{2\pi i(b-h)}\).

In the cut frames take
\(\nabla_{\mathcal T}=d-2\pi i\theta\,db\).
At a parameter turn, the coefficient multiplier in
\eqref{iv:k66:eq:EC.13} changes this connection form by
\(-2\pi i\,db\), exactly its value at \(\theta+1\).
It therefore descends. Its Chern curvature is
\begin{equation}\label{iv:k66:eq:EC.14}
 \Xi=\frac{i}{2\pi}(-2\pi i\,d\theta\wedge db)
       =d\theta\wedge db,\qquad \Xi\wedge\Xi=0.
\end{equation}
The last equality follows by moving the second
\(d\theta\) past \(db\) and using
\(d\theta\wedge d\theta=0\).

\item The complete normalization ratios from
\eqref{iv:k66:eq:EC.5} are
\[
 \frac{\alpha_{L,n}}{\alpha_L}
   =e^{2\pi i6n\theta}
       \exp(nf_\eta-nf_\kappa-n^2f_g),\qquad
 \frac{\eta_n}{\eta}=\exp(-nf_g).
\]
Their inverse arrows use the reciprocal full factors.
On the parameter cut the physical angle changes by
\(-6nb\); its dual coefficient changes by
\(e^{2\pi i6nb}\), the multiplier of \(\mathcal T^{6n}\).
The integral class comparison is
\begin{equation}\label{iv:k66:eq:EC.15}
 c_1(\mathcal U_n)-c_1(\mathcal U_0)
                       =6n\,c_1(\mathcal T).
\end{equation}

The integral class calculation in
\hyperref[iv:k63:part:boundary-shear]{the completed Euler-line construction}
of \cref{night:P3K.63} applies through the following exact dictionary. Its completed family
is the same \(\mathcal C\), and its transported line is
\((\Psi_n^{-1})^*\mathcal U_n^{\rm actual}\), as fixed above.
The base and line maps, in the full transported Cartier/Hopf frames,
are
\[
 (p,\theta)\longmapsto(p,\theta),\qquad
 (p,\theta,w)\longmapsto(p,\theta,w),
\]
with these same formulas for their inverses. On each source, normal
and cap chart they use the maps of \cref{iv:k63:eq:SQ.8,iv:k63:eq:SQ.9}
in both constructions. The full transition functions and Hermitian
metrics therefore agree under these maps, including the finite-cap
character and every source-flow pullback.

In that construction's period notation the coefficient dictionary
and its inverse read
\[
 (\alpha,\alpha_q,w)\longmapsto(\alpha_L,\alpha,\ell),\qquad
 (\alpha_L,\alpha,\ell)\longmapsto(\alpha,\alpha_q,w),
\]
while \((q,\rho,Z,V,u,v,d,\gamma)\) is fixed. Each arrow
keeps the value of its named coefficient.
Its completed graph \(b'\) is the map called \(b\) here;
the supported change and reciprocal coefficient arrows are exactly
those preceding \eqref{iv:k66:eq:EC.13}.

The integral cap quotient in
\eqref{iv:k63:eq:cap-integral-quotient} retains its full framing
integer \(c\). The identity on the marked coordinates
\((a,t,m,j)\) induces the identity \((t,M)\mapsto(t,M)\)
on that quotient, with the same inverse. Thus it carries the
oriented meridian and regular \(b\times\gamma\) torus identically.
The parameter-graph and parameter-suspension generators are also
carried identically, since \(\theta,b,\gamma\) and their full
closing maps agree. The four line-difference evaluations in that
integral computation are consequently \((0,0,6n,0)\), in the order
meridian, regular torus, parameter-graph, parameter-suspension.
The zero last entry uses the full periodic logarithm \(-nf_g\).
The free integral Wang sequence proved there, together with
\eqref{iv:k63:eq:SQ.15}, gives the class
\(6n[d\theta]\smile b\) on this identical completed line.
Equation \eqref{iv:k66:eq:EC.14} identifies
\([d\theta]\smile b=c_1(\mathcal T)\), proving
\eqref{iv:k66:eq:EC.15} with the prescribed integral generators.
The remaining logarithms are
\begin{equation}\label{iv:k66:eq:EC.16}
 nf_\eta-nf_\kappa-n^2f_g,\qquad -nf_g,
\end{equation}
with the full source-flow pullbacks. Their coefficient
functions and derivatives remain in the actual line transitions.

\item The relative comparison to be constructed is
\begin{equation}\label{iv:k66:eq:EC.17}
 J_n:\mathcal U_n\longrightarrow
                   \mathcal U_0\otimes\mathcal T^{6n}.
\end{equation}
Specify its boundary value as follows. In a doubly cut
real-period chart, use the full inverse coordinates of
\eqref{iv:k66:eq:boundary-real-inverse} and the transformed
periods to choose the principal point with \(d_n=0\).
This gives a frame \(e_n\) of the physical line, with the
transported Hermitian metric. Reading the physical circle
coefficient is the inverse frame map. Use the same construction
with \(d_0=0\) for \(e_0\), and the cut frame \(t\) for
\(\mathcal T\). In the dual frames the prescribed arrow is
\[
 J_{n,\partial}(w e_n^*)=w e_0^*\otimes t^{6n},\qquad
 J_{n,\partial}^{-1}(w e_0^*\otimes t^{6n})=w e_n^*.
\]
These frames use all full logarithmic periods and metric
factors. The dual circle coefficient is
\(\xi_n=e^{-2\pi i d_n}\). Under the \(q\) deck it
is multiplied by \(e^{2\pi i\gamma}\); under the
parameter deck it is multiplied by \(e^{2\pi i6nv}\).
The corresponding \(\mathcal U_0\) multipliers are
\(e^{2\pi i\gamma}\) and \(1\); those of
\(\mathcal T^{6n}\) are \(1\) and
\(e^{2\pi i6nv}\). The fibre deck translations have
coefficient one in both frame systems. Consequently both
displayed arrows respect every deck map. Their physical
connection forms are \eqref{iv:k66:eq:EC.9} and
\eqref{iv:k66:eq:EC.11}, with the piece/exterior inverse
dictionary \eqref{iv:k66:eq:EC.10}.

\item The boundary deck group is generated by the \(q\)
and parameter loops \(a,t_\theta\), and the three fibre
loops \(U,V,\Gamma\) for \(u,v,\gamma\).
The full coordinate arrows give
\[
 [a,V]=U^{-1},\qquad [t_\theta,V]=U^6;
\]
all remaining commutators are the identity. These relations
follow directly by composing the deck maps and their
inverses from \eqref{iv:k66:eq:EC.8} after removing the
physical circle. In the abelianization the first relation
kills \(U\) primitively. The quotient map and inverse are
\[
 [(j_u,j_a,j_\theta,j_v,j_\gamma)]
       \longmapsto(j_a,j_\theta,j_v,j_\gamma),\qquad
 (a_0,t_0,v_0,g_0)\longmapsto[(0,a_0,t_0,v_0,g_0)].
\]
Thus
\begin{equation}\label{iv:k66:eq:EC.18}
 H_1(\mathcal B;\mathbb Z)
          =\mathbb Z\langle\alpha,\theta,v,\gamma\rangle.
\end{equation}
For the completed fibre, \cref{iv:k63:eq:SQ.16} gives
\(H_1(C;\mathbb Z)=\mathbb Z\langle b,\gamma\rangle\).
Both generators are fixed by parameter transport. The
periodic section outside the fixed tube splits the parameter
generator, so the Wang sequence gives \(H_1(\mathcal C)=\mathbb Z^3\).
The circle maps \(\theta,b,\gamma\) evaluate as its dual
integral basis. The \(\gamma\) map extends over the cap
by its real lift on the fixed graph's prescribed short arc,
using the same supported real-function construction as for \(b\).
It retains its boundary value \(\gamma\).
Hence restriction is the explicit map and has the displayed image
\begin{equation}\label{iv:k66:eq:EC.19}
 \begin{gathered}
 H^1(\mathcal C;\mathbb Z)=
       \mathbb Z\langle d\theta,db,d\gamma\rangle,
 \qquad (a,c,d)\longmapsto(0,a,c,d),\\
 \operatorname{im}H^1(\mathcal C)=
       \mathbb Z\langle d\theta,dv,d\gamma\rangle
       \subset H^1(\mathcal B;\mathbb Z).
 \end{gathered}
\end{equation}
The inverse on the image drops its first zero coordinate.
The cokernel map reads the \(\alpha\) coefficient, with
inverse sending an integer to that multiple of \(d\alpha\).
Thus the remaining relative winding is exactly this integral
\(q\)-angle coefficient. The following actual disc computes it.

\item\phantomsection\label{iv:k66:part:cech-disc-extension}
Choose a constant Tate section \(Z=Z_*\), with \(|Z_*|=1\),
at a smooth normalization point avoiding the zero section,
the retained Picard-section divisors and the two nodal branches.
The full Tate points of \SeriesRef{night:P3F.54} lie near \(1\)
on the chosen small \(\rho\) circle; a fixed point near
\(-1\) is disjoint from them. Compactness of that circle
gives one smaller common \(q\) disc on which this remains
true, for the fixed integer \(n\) and its source interpolation.

Take the marked suspension coefficient \(\gamma=0\).
The fixed graph lies in the short interval about \(1/2\)
of \cref{iv:k63:eq:SQ.4c}, so a free interval about zero
is disjoint from its tube. The constant source section extends
through a smooth point of the nodal fibre at \(q=0\).
Together with \(\gamma=0\) it gives an actual disc
\(D_*\subset\mathcal C\), disjoint from the surgery tube
and cap. Its boundary has positive \(q\)-angle degree one.
The source field of
\hyperref[iv:k63:part:source-cap]{the completed source comparison}
of \cref{night:P3K.63} can preserve this section: prescribe zero velocity in its Tate
\(Z\) coordinate on a smaller section neighbourhood. On the
outer collar the real-period field already fixes it, since
\(v=\gamma=0\), and the node field has disjoint support.
Patching the horizontal fields fixes the complete original
node and boundary prescriptions. The resulting source map
and inverse restrict to \([Z_*,q]\mapsto[Z_*,q]\).

\item For a fixed real \(\gamma\) in this free interval,
the full suspension-untwisted source coordinate is
\begin{equation}\label{iv:k66:eq:EC.20}
 Z_{\rm phys}=Z_*\exp(\gamma\log g).
\end{equation}
The logarithm is the prescribed full periodic logarithm.
This function and its reciprocal extend over the \(q\) disc.
The physical character factor is \(Z_{\rm phys}^{-n}\).
The transformed line untwisting is
\(\eta_n^\gamma=\eta^\gamma\exp(-n\gamma\log g)\).
Thus its ratio in the common untwisted frame is exactly
\[
 Z_{\rm phys}^{-n}\exp(n\gamma\log g)=Z_*^{-n},
 \qquad
 Z_{\rm phys}^{n}\exp(-n\gamma\log g)=Z_*^{n}.
\]
These are inverse full-unit identities. The common factors
\(q^\gamma\) cancel on the punctured logarithmic chart
before taking either ratio. The resulting displayed functions
extend as written; the disc stays in one free suspension interval.

On \(D_*\) itself \(\gamma=v=0\), so this untwisting
is the identity and \(\mathcal T\) has its cut unit frame.
Take \(V=1\). In the actual first vertex charts the disc
and its image are
\begin{equation}\label{iv:k66:eq:EC.20a}
 (q/Z_*,Z_*,1)\longmapsto
                  (qZ_*^{n-1},Z_*,Z_*^{-n}).
\end{equation}
The full chart map is
\((x,z,v)\mapsto(z^nx,z,z^{-n}v)\), with inverse
\((X,z,V_n)\mapsto(z^{-n}X,z,z^nV_n)\), on \(z\ne0\).
Both preserve the physical height \(xzv=q\).
The second and third coordinates on the displayed disc remain
nonzero at \(q=0\), placing it in the same free chart.

Let \(F_n:M_0\to M_n\) be this physical character map.
In the fixed Cartier frames it has coefficient \(Z_*^{-n}\),
and its inverse has coefficient \(Z_*^n\).
On nonzero vectors, the reciprocal dual maps
\(D_j(ze_j)=z^{-1}e_j^*\) give
\[
 D_nF_nD_0^{-1}(\xi e_0^*)=Z_*^n\xi e_n^*.
\]
The displayed formula extends linearly through \(\xi=0\).
Its inverse \(R_n=F_n^*:U_n\to U_0\) has coefficient
\(Z_*^{-n}\). The prescribed \(J_{n,\partial}\) in
the unchanged cut period frames has coefficient one.
For target multiplication \(m_c\), the exact disc extension
and its inverse are consequently
\[
 J_{n,*}=m_{Z_*^n}\circ(R_n\otimes1),\qquad
 J_{n,*}^{-1}=(R_n^{-1}\otimes1)\circ m_{Z_*^{-n}}.
\]
Both have coefficient one in those frames; direct substitution
gives both identity composites. Every scalar here is a nonzero
constant on the actual \(q\) disc. This proves extension of
the prescribed arrow with its specified physical frame.

\item Construct an absolute line map from the full transitions.
On a good cover \(\{U_i\}\) of \(\mathcal C\), form
\[
 \mathcal R_n=\mathcal U_n\otimes\mathcal U_0^{-1}
                           \otimes\mathcal T^{-6n}
       =\operatorname{Hom}(\mathcal U_0\otimes\mathcal T^{6n},
                                                   \mathcal U_n).
\]
Use its actual local frame \(E_i\) and the transported
Hermitian metric. For \(r_i=\|E_i\|>0\), the unit frame
is \(\widehat E_i=r_i^{-1}E_i\), with inverse
\(E_i=r_i\widehat E_i\). If \(E_j=t_{ij}E_i\),
the unit transition is \(g_{ij}=t_{ij}r_i/r_j\).
Thus the complete moduli and all source-flow pullbacks are
retained in these frame maps and their inverses.

Choose real logarithms \(g_{ij}=e^{2\pi i r_{ij}}\)
on the contractible overlaps, with opposite signs under
interchanging indices. Their Cech coboundary is an integral
two-cocycle representing \(c_1(\mathcal R_n)\).
Equation \eqref{iv:k66:eq:EC.15} makes that class zero.
Choose an integral one-cochain with this coboundary and
subtract it from the logarithms. The exponentials remain
unchanged and the resulting \(r_{ij}\) is a real cocycle.
For a subordinate partition of unity \(\{\varphi_k\}\), put
\begin{equation}\label{iv:k66:eq:EC.21}
 a_i=\sum_k\varphi_k r_{ki},\qquad
 a_j-a_i=\sum_k\varphi_k(r_{kj}-r_{ki})=r_{ij}.
\end{equation}
Only indices whose sets meet the point contribute.
The sections \(e^{-2\pi i a_i}\widehat E_i\) agree
on overlaps and give a global unit section \(K\) of
\(\mathcal R_n\). As a Hom section, it is the actual map
\[
 K:\mathcal U_0\otimes\mathcal T^{6n}\longrightarrow\mathcal U_n,
 \qquad K|_{U_i}=e^{-2\pi i a_i}\widehat E_i.
\]
Its inverse is
\(J_n^{\rm abs}|_{U_i}=\widehat E_i^{-1}e^{2\pi i a_i}\).
Here \(\widehat E_i^{-1}\) reads the coefficient in the
chosen actual line frame and inserts it in the target frame.
These two formulas have identity composites at every base point.

\item The boundary ratio
\[
 \chi=J_{n,\partial}(J_n^{\rm abs}|_{\mathcal B})^{-1}
\]
is a unitary automorphism of
\((\mathcal U_0\otimes\mathcal T^{6n})|_{\mathcal B}\),
hence a specified circle-valued function. On \(D_*\) its
extension is the nonzero complex-valued function \(\chi_*\) represented by
\(J_{n,*}(J_n^{\rm abs}|_{D_*})^{-1}\). Therefore
\[
 \frac1{2\pi i}\int_{\partial D_*}\chi^{-1}d\chi
   =\frac1{2\pi i}\int_{D_*}d(\chi_*^{-1}d\chi_*)=0:
 \qquad d(\chi_*^{-1}d\chi_*)
                 =-\chi_*^{-2}d\chi_*\wedge d\chi_*=0.
\]
This is its \(\alpha\) coefficient in
\eqref{iv:k66:eq:EC.18}. Write its other three integer
windings as \(a_\theta,a_b,a_\gamma\), evaluated on the
three marked boundary generators.

Let \(\gamma_{\mathcal C}\) denote the completed circle
map in \eqref{iv:k66:eq:EC.19}, whose boundary value is
\(\gamma\). The full winding factor and its inverse are
\[
 \chi_{\mathrm{wind}}=
 e^{2\pi i(a_\theta\theta+a_b b+a_\gamma\gamma_{\mathcal C})},
 \qquad
 \chi_{\mathrm{wind}}^{-1}=
 e^{-2\pi i(a_\theta\theta+a_b b+a_\gamma\gamma_{\mathcal C})}.
\]
The quotient \(\chi/\chi_{\mathrm{wind}}|_{\mathcal B}\)
has zero winding on the complete abelianization
\eqref{iv:k66:eq:EC.18}. Its lift through
\(\mathbb R\to S^1\), \(s\mapsto e^{2\pi i s}\),
is consequently a single smooth real function \(L\)
on the boundary. Fix its value at one point to specify the lift.
Extend it to a boundary collar by a smooth cutoff equal
to one near the boundary and zero near the inner end;
set it to zero beyond that collar. Denote this smooth
extension by \(\widetilde L\).

The required global map and inverse are
\[
 J_n=\chi_{\mathrm{wind}}e^{2\pi i\widetilde L}J_n^{\rm abs},
 \qquad
 J_n^{-1}=(J_n^{\rm abs})^{-1}
                  e^{-2\pi i\widetilde L}\chi_{\mathrm{wind}}^{-1}.
\]
The scalar factors cancel in both compositions, and on the
boundary their product is exactly \(\chi\). Thus these
maps give \eqref{iv:k66:eq:EC.17} with precisely its prescribed
boundary arrow, including all three extending winding integers.

\item The actual cap line is the line transported by the
Cartier/Hopf map \cref{iv:k63:eq:SQ.8}, with meridian value
\(+1\) and its full inverse. The supported graph change
was carried by the explicit multiplier in
\eqref{iv:k66:eq:EC.13}; the completed \(b\) is zero
on the cap. The same real-lift construction makes
\(\gamma_{\mathcal C}\) constant there while preserving
its outer boundary value.

For completeness, an arbitrary residual circle gauge on
the inner boundary \(S^2\times S^2\times S^1_\theta\)
has its integer winding \(a_\theta\) on the parameter
factor. Dividing by \(e^{2\pi i a_\theta\theta}\)
leaves a real lift \(L_\partial(p,\omega,\theta)\), since
the two sphere factors are simply connected. In the cap
\(D^3\times S^2\times S^1_\theta\), write a nonzero
ball point as \(rp\). Choose \(\zeta(r)\) equal to
one near \(r=1\) and zero on a neighbourhood of zero.
The extended gauge and its inverse are
\[
 e^{2\pi i a_\theta\theta+2\pi i\zeta(r)L_\partial(p,\omega,\theta)},
 \qquad
 e^{-2\pi i a_\theta\theta-2\pi i\zeta(r)L_\partial(p,\omega,\theta)}.
\]
At the ball centre these are defined as
\(e^{\pm2\pi i a_\theta\theta}\); the cutoff makes
them smooth there. Scalar multiplication defines these maps
on the actual Hopf line with its retained transition character,
and their composites are the identity. This supplies the full
inner-cap gauge extension in the same relative line comparison.
\end{enumerate}

\item \textbf{The full connection family and oriented collar integral.}
\phantomsection\label{iv:k66:part:collar}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item On the actual line \(\mathcal U_0\), choose a connection
with the prescribed boundary value \(A_0=dd+\alpha\,d\gamma\)
of \eqref{iv:k66:eq:EC.9}. Such a connection is obtained
from any connection by adding, on a boundary collar, a cutoff
times the pullback of the difference of the two boundary
connections. Their difference is a global basic one-form;
subtracting that same extended form recovers the initial
connection. Write its real Chern curvature as \(F_0\).
For \(n=0\) take the identity relative line map, whose inverse
is the identity. For every integer \(n\), use the full map
\(J_n:\mathcal U_n\longrightarrow
\mathcal U_0\otimes\mathcal T^{6n}\) of
\eqref{iv:k66:eq:EC.17}, including its prescribed boundary value
and the inner-cap extension. The connection on \(\mathcal U_n\)
is exactly
\[
 \nabla_n=J_n^{-1}
       (\nabla_0\otimes1+1\otimes\nabla_{\mathcal T^{6n}})J_n.
\]
The inverse transport is conjugation by \(J_n\).
Negative tensor powers use the dual connection and its full
dual transition functions. The tensor line of
\eqref{iv:k66:eq:EC.13} has real curvature
\(\Xi=d\theta\wedge db'\), with \(\Xi^2=0\).
Consequently
\begin{equation}\label{iv:k66:eq:EC.22}
 F_n=F_0+6n\Xi.
\end{equation}
The boundary coefficient of \(J_n\) is one in the full
real-period frames of \eqref{iv:k66:eq:EC.17}. In those
frames the actual piece connection is therefore
\(A_n=dd_n+\alpha\,d\gamma_n+6n\theta\,dv\).
The complete unit logarithms and their derivatives enter
these frames and the conjugation by \(J_n\). These are
connections on the actual lines; Chern--Weil evaluation
on the closed completion gives their characteristic numbers.

\item Keep the fixed connection on the common exterior.
On the piece write \(\gamma=\gamma_n\). The full boundary
map \eqref{iv:k66:eq:EC.10} and its inverse give
\[
 \gamma_{\rm ext}=\gamma+nv,\quad d_{\rm ext}=d_n+nu,
 \qquad
 \gamma=\gamma_{\rm ext}-nv,\quad d_n=d_{\rm ext}-nu.
\]
The coordinates \(u,v,q,\rho\) are carried identically.
Pulling back the exterior connection by this actual map gives
\begin{equation}\label{iv:k66:eq:EC.23}
 \begin{aligned}
 A_{{\rm ext},n}&=dd_n+\alpha\,d\gamma+n(du+\alpha\,dv),\\
 F_{{\rm ext},n}&=d\alpha\wedge d\gamma
                         +n\,d\alpha\wedge dv.
 \end{aligned}
\end{equation}
The piece connection minus this pullback is the global form
\(\beta_n=-n\{du+(\alpha-6\theta)dv\}\) of
\eqref{iv:k66:eq:EC.12}. Under the q deck,
\((\alpha,u)\mapsto(\alpha+1,u-v)\); under the parameter
deck, \((\theta,u)\mapsto(\theta+1,u+6v)\).
Substitution leaves \(\beta_n\) unchanged in both cases;
the inverse deck maps subtract the indicated changes.
Its full differential is
\begin{equation}\label{iv:k66:eq:EC.24}
 d\beta_n=-n\,d\alpha\wedge dv+6n\,d\theta\wedge dv.
\end{equation}
For the complete source unit put
\(\phi_\kappa=\operatorname{Re}\tau-\alpha+6\theta\)
as in \eqref{iv:k66:eq:EC.12}. The source coframe and
its inverse expression are
\[
 \omega=du+(\alpha-6\theta+\phi_\kappa)dv,
 \qquad du=\omega-(\alpha-6\theta+\phi_\kappa)dv.
\]
Thus \(\beta_n=-n\omega+n\phi_\kappa dv\).
Differentiating both terms cancels their opposite
\(n\,d\phi_\kappa\wedge dv\) contributions and gives
exactly \eqref{iv:k66:eq:EC.24}. In particular all full
unit derivatives are accounted for. Direct wedge products give
\begin{equation}\label{iv:k66:eq:EC.25}
 \begin{gathered}
 F_{{\rm ext},n}^2=0,\qquad(d\beta_n)^2=0,\\
 F_{{\rm ext},n}+d\beta_n
     =d\alpha\wedge d\gamma+6n\,d\theta\wedge dv.
 \end{gathered}
\end{equation}

\item Orient the boundary as the outward boundary of the piece
in \eqref{iv:k66:eq:EC.4}. Its volume form is
\begin{equation}\label{iv:k66:eq:EC.26}
 \Omega_{\mathcal B}
  =d\alpha\wedge du\wedge dv\wedge d\gamma\wedge d\theta,
 \qquad \int_{\mathcal B}\Omega_{\mathcal B}=1.
\end{equation}
Indeed the full period-coordinate map and inverse in
\eqref{iv:k66:eq:EC.6} identify each fibre lattice with
the marked integral lattice. The three quotient fibre translations
and the q and parameter shears have determinant one. The fourth
translation is the physical line-circle coordinate \(d\), which
fixes this quotient boundary.
Each of the five displayed angular coordinates runs over
a unit interval in the resulting fundamental cell; opposite
faces are paired by those volume-preserving maps. This
proves the stated integral on the actual boundary.
Replacing \(du\) by the full \(\omega\) above leaves this
wedge product unchanged, since the added term is a multiple
of \(dv\).

\item Let \(t\) increase from the piece to the exterior across
the gluing collar, with orientation
\(dt\wedge\Omega_{\mathcal B}\). Both boundary connections
are connections on the same actual line through the displayed
attachment map. Choose a smooth cutoff constant near its
endpoints and set
\begin{equation}\label{iv:k66:eq:EC.27}
 A(t)=A_{{\rm ext},n}+\chi(t)\beta_n,
 \qquad\chi(0)=1,\quad\chi(1)=0.
\end{equation}
At either endpoint this is the prescribed connection.
Put \(K_s=F_{{\rm ext},n}+s\,d\beta_n\). Its full expression is
\[
 K_s=d\alpha\wedge d\gamma
       +n(1-s)d\alpha\wedge dv+6ns\,d\theta\wedge dv.
\]
The collar curvature and cube are
\begin{equation}\label{iv:k66:eq:EC.28}
 F=K_\chi+\chi' dt\wedge\beta_n,
 \qquad F^3=3\chi' dt\wedge\beta_n\wedge K_\chi^2.
\end{equation}
Here \(K_\chi^3=0\) on the five-dimensional boundary,
and every product with two copies of \(dt\) vanishes.
Evaluate this form through the coefficient computation in
\hyperref[iv:k72:part:collar]{the scalar-winding collar}
of \cref{night:P3K.72}.
Here is the full map on the protected boundary annulus and
its outward collar. Put \(e=e^{2\pi i6\theta}\), and set
\[
 \widehat q=e^{-1}q,\qquad
 \widehat\kappa=e\kappa,\quad\widehat\eta=e\eta,
 \quad\widehat\alpha_L=\alpha_L,\quad\widehat g=g.
\]
Every hatted coefficient at \((\widehat q,\rho)\) is
evaluated from the displayed original function at
\(q=e\widehat q\). The inverse multiplies \(\widehat q\)
by \(e\), divides \(\widehat\kappa,\widehat\eta\)
by \(e\), and fixes the other two coefficients.
These full identities give
\[
 \widehat\kappa\widehat q=\kappa q,\qquad
 \widehat\eta\widehat q=\eta q,
 \qquad
 (\widehat\kappa_n,\widehat\eta_n,
      \widehat\alpha_{L,n},\widehat g_n)
       =(e\kappa_n,e\eta_n,\alpha_{L,n},g_n).
\]
Thus the complete logarithmic period matrix and its inverse
pull back to those of \eqref{iv:k66:eq:EC.6}.
Differentiating these exact identities retains every coefficient
derivative, and the positive norm coordinates are carried as well.
The source and line point map is
\(S:(Z,V,q,\rho)\mapsto(Z,V,e^{-1}q,\rho)\), with inverse
\((Z,V,\widehat q,\rho)\mapsto(Z,V,e\widehat q,\rho)\).
Carry the actual Hermitian metric by \((S^{-1})^*\), with
reverse transport by \(S^*\). The actual real coordinates
\((u,v,d,\gamma)\) are fixed in these full period frames.
Since \(|e|=1\), the protected \(q\) annulus and outward
radial coordinate are carried with the same radii.

The angular map and its inverse are
\[
 (\alpha,\theta,u,v,d,\gamma)
       \longmapsto(\widehat\alpha=\alpha-6\theta,
                         \theta,u,v,d,\gamma),\qquad
 \alpha=\widehat\alpha+6\theta.
\]
The hatted unit windings are \((0,0,0,6)\) in the order
\((\widehat\kappa,\widehat\alpha_L,\widehat g,\widehat\eta)\).
They give the boundary coefficient presentation
\eqref{iv:k72:eq:SI.14}--\eqref{iv:k72:eq:SI.18} with \(J=6\).
The original \(q\) deck maps to the hatted \(q\) deck.
The original parameter deck maps to the hatted parameter deck
followed by six inverse hatted \(q\) decks. Indeed the
hatted parameter deck fixes \(u\) and sends
\(d_n\) to \(d_n-6\gamma-6nv\); those six inverse
\(q\) decks add \(6v\) to \(u\) and \(6\gamma\)
to \(d_n\). Their composite is precisely the original
\((u,d_n)\mapsto(u+6v,d_n-6nv)\).
The fibre deck maps are fixed. The map and inverse therefore
descend to the complete integral boundary lattice and its
physical circle line. Their associated-line coefficients
are one in these full real-period frames, with inverse one.

In this hatted boundary presentation the four connection forms are
\[
 \begin{aligned}
 \widehat A_0&=dd+(\widehat\alpha+6\theta)d\gamma,\\
 \widehat A_n&=dd_n+(\widehat\alpha+6\theta)d\gamma
                                      +6n\theta\,dv,\\
 \widehat A_{{\rm ext},n}
    &=dd_n+(\widehat\alpha+6\theta)d\gamma
                         +n\{du+(\widehat\alpha+6\theta)dv\},\\
 \widehat\beta_n&=-n(du+\widehat\alpha\,dv).
 \end{aligned}
\]
Substitution gives
\(S^*(\widehat A_0,\widehat A_n,
\widehat A_{{\rm ext},n},\widehat\beta_n)
=(A_0,A_n,A_{{\rm ext},n},\beta_n)\).
The inverse substitution recovers all four hatted forms.
In particular
\[
 \begin{gathered}
 S^*\bigl((d\widehat\alpha+6d\theta)
                  \wedge(d\gamma+n\,dv)\bigr)=F_{{\rm ext},n},\\
 S^*(-n\,d\widehat\alpha\wedge dv)=d\beta_n,\qquad
 S^*(d\widehat\alpha\wedge du\wedge dv\wedge d\gamma\wedge d\theta)
       =\Omega_{\mathcal B}.
 \end{gathered}
\]
The base-angle matrix has integral determinant one, so it
carries the primitive unit cell with its orientation.
Extend \(S\) by the identity on the outward collar coordinate
\(t\), using the same cutoff \(\chi(t)\).
Pulling back the coefficient identity and integral in
\eqref{iv:k72:eq:SI.31} at \(J=6\) therefore gives
\begin{equation}\label{iv:k66:eq:EC.29}
 \beta_n\wedge K_s^2=12n^2s\,\Omega_{\mathcal B},
 \qquad
 3\int_0^1\beta_n\wedge K_s^2\,ds
       =18n^2\Omega_{\mathcal B}.
\end{equation}
The actual interpolation has \(\chi\) running from one
to zero. Integrating \eqref{iv:k66:eq:EC.28} and using
\eqref{iv:k66:eq:EC.26} therefore gives the collar contribution
\(-18n^2\). This also holds for \(n=0\), when
\(\beta_0=0\).

\item On the common completed piece \(C\), the exact tensor
connection gives
\begin{equation}\label{iv:k66:eq:EC.30}
 F_n^3-F_0^3=18n\,F_0^2\wedge\Xi,
 \qquad L=18\int_C F_0^2\wedge\Xi.
\end{equation}
The real number \(L\) is independent of \(n\).
The exterior is carried by its actual identity map and
keeps its connection, so its integral is unchanged. The
boundary attachment has exactly the collar contribution
just computed. Finally the full parameter-reversal and
dual-line maps accompanying \eqref{iv:k66:eq:EC.4} identify
the physical-line Jin cube with the positive-parameter
integral of this \(U\)-curvature: parameter reversal
and dualization each contribute a minus sign. Hence
\begin{equation}\label{iv:k66:eq:EC.31}
 k_{M,n}=k_{M,0}+Ln-18n^2.
\end{equation}
The relative line, every complete frame coefficient,
the exterior attachment and both oriented collar endpoints
are those of the same original family for every integer \(n\).
\end{enumerate}

\item\label{iv:k66:part:values}
\textit{The two endpoint values and the integral characteristic pairs.}
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The initial fan is \(T_0\), with the source, selected
node, positive \(\rho\)-circle and fixed scalar in the statement.
Use the same source and line on every ordinary and finite chart
as in \cref{night:P3K.42}; the comparison is the identity on
their source points and line vectors, with the same inverse.
On the normalization write \(x_c=s-\rho\), \(y_c=s+\rho\).
The full Cartier-to-Cox frame map on \(y_c\ne0\) is
\[
 \begin{pmatrix}y_c^{-1}&0\\0&y_c\end{pmatrix},
 \qquad
 \begin{pmatrix}y_c&0\\0&y_c^{-1}\end{pmatrix}
\]
for its inverse. The other chart and their overlap are the
reciprocal maps of \hyperref[iv:k42:part:cartier-cox]{the Cartier-to-Cox paragraph} of \cref{night:P3K.42}.
In the unit spinor frames specified there the normal map is
\[
 v\longmapsto g_N(x_c,y_c)\overline v,\qquad
 v'\longmapsto\overline{g_N(x_c,y_c)^*v'},\qquad
 g_N=\frac1{\sqrt{|x_c|^2+|y_c|^2}}
       \begin{pmatrix}y_c&-\overline{x_c}\\x_c&\overline{y_c}\end{pmatrix}.
\]
The domain is \((x_c,y_c)\ne(0,0)\).
The identities \(g_N^*g_N=1\) and \(\det g_N=1\) prove both
composites. The full frame factors above are part of these
maps. More explicitly, for either actual frame map \(\mathsf E\)
and its positive metric matrix \(\mathsf G=\mathsf E^*\mathsf E\),
where the adjoint uses the specified metric, its unit frame
is \(\mathsf E\mathsf G^{-1/2}\), with reciprocal
frame change \(\mathsf G^{1/2}\).
These mutually inverse changes retain the metric and every
nonunit Cartier coefficient in the displayed unit-frame formula.

The quaternionic map
\[
 Q(a,b)=(\overline b,-\overline a),\qquad Q^{-1}=-Q
\]
commutes with the \(SU(2)\) clutch. Its projective map is
antipodal on the meridian, and the evaluation pairing
carries the associated line to its dual. These are the
normal and line maps through both caps in
\hyperref[iv:k42:part:cartier-cox]{the Cartier-to-Cox paragraph} of \cref{night:P3K.42} and \hyperref[iv:k68:part:spinor-map]{the quaternionic cap-map paragraph} of \cref{night:P3K.68}.
For \(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\(\overline{g_N}=Jg_NJ^{-1}\); thus the conjugated clutch has
the same second Chern number. With the coordinate arrow
and outward cap orientation of \cref{night:P3K.42},
the rank-two clutched bundle \(E\) has \(c_2(E)=-1\).
Its adjoint real three-plane
bundle has \(p_1=-4c_2=4\).

On its sphere bundle \(B_{\rm nor}\to S^4\), the meridian-one line
has class \(x\), the vertical Euler class is \(2x\), and
\(4x^2=\pi^*p_1(\operatorname{ad}E)\), \(\pi_*x=1\).
Consequently its pair is \((1,4)\), as in
\eqref{iv:k42:eq:SP.20}. The complete Seifert cap map
and its normal framing in \eqref{iv:k42:eq:SP.6}
give the other pair \((5,-4)\).
The extending meridian line on the quotient bordism has
outward boundary \(-P_0\sqcup-N_e\sqcup-B_{\rm nor}\), so
\[
 (k_U(P_0),\ell_U(P_0))=-(5,-4)-(1,4)=(-6,0).
\]
Here \(P_0\) is the positive-parameter completion.
For its full return lift \(\widetilde f_L\), the
parameter reversal and inverse are
\[
 [v,t]_{\widetilde f_L^{-1}}\longmapsto
 [v,-t]_{\widetilde f_L},\qquad
 [v,t]_{\widetilde f_L}\longmapsto
 [v,-t]_{\widetilde f_L^{-1}}.
\]
They respect the complete line deck relation, including
the coefficient evaluated at the recovered source point,
as in \hyperref[iv:k46:part:completed-pair]{the completed-quotient paragraph} of \cref{night:P3K.46}.
Their degree is \(-1\). Thus the Jin-oriented initial
completion has \((k_{U,0},\ell_{U,0})=(6,0)\).
The evaluation duality \(U=M^*\) and its reciprocal
nonzero-vector map \(ze\leftrightarrow z^{-1}e^*\)
give
\[
 (k_{M,0},\ell_{M,0})=(-6,0).
\]
These are the same source, line and orientation maps
used in \cref{iv:k66:part:dual-transfer}.

\item The first triangle of \(T_1\) is
\(\{0,e_1+e_2,e_2\}\). Its second triangle, translated
by \(-e_2\), is \(\{0,e_1,e_1+e_2\}\).
This is the reflected fan of \cref{night:P3K.46}.
The translation is the actual inverse period
\[
 B^{-1}(Z,V,q)=\bigl(g(q,\rho)^{-1}Z,
                  q^{-1}\eta(q,\rho)^{-1}V,q\bigr),
\]
with inverse \(B(Z,V,q)=(gZ,q\eta V,q)\) on the
common character torus. Its reciprocal toric chart
maps identify the two triangle representatives,
including all boundary strata. The full functions
\(g,\eta\) are the periods of
\cref{iv:k66:part:periods-boundary}.

For completeness the reflected exterior arrow in
\hyperref[iv:k46:part:fixed-chart]{the fixed-edge chart paragraph} of \cref{night:P3K.46} is
\[
 (Z,V,q,\rho)\longmapsto
       (Z^{-1},\alpha(q,\rho)^{-1}V,q,-\rho).
\]
Its inverse at \((Z',V',q,\rho')\) is
\[
 ((Z')^{-1},\alpha(q,-\rho')V',q,-\rho').
\]
The complete source-height unit \(q_T/q\) cancels
by the target period in that construction. On the
fixed chart its coefficients are
\[
 z'=z^{-1},\qquad d_0=\alpha zc_0,\qquad
 d_1=\alpha^{-1}zc_1,
\]
and the adjoining chart gives the reciprocal
formula through \(z=0\).
Here \(\alpha\) denotes the reflected target line
coefficient of \cref{night:P3K.46}; it is the
full function on the height disc and parameter annulus.

The same source and line map extends over the cap
by \eqref{iv:k46:eq:cap-composite}. Its explicit
unitary cap factor is, with \(r_0=ji\) and
\(\tau(\rho)=\alpha(0,\rho)/|\alpha(0,\rho)|\),
\[
 \mathcal E_1(y,q_H,\rho)=
 \bigl(r_0yr_0^{-1},
       r_0e^{-\pi B_1(y)/2}q_H\tau(\rho),-\rho\bigr).
\]
The smooth radial map \(B_1\) equals \(y\) near
the ball centre and \(y/|y|\) on the boundary collar.
At the target its inverse recovers
\[
 \rho=-\rho',\qquad y=r_0^{-1}y'r_0,\qquad
 q_H=e^{\pi B_1(y)/2}r_0^{-1}q'_H\tau(-\rho')^{-1}.
\]
The full coefficient path and its reciprocals in
\hyperref[iv:k46:part:cap-map]{the Cox-product and cap-extension paragraph} of \cref{night:P3K.46} give the collar flow
\(\Psi_{t,s}\). The full cap map and inverse are
\[
 \widehat{\mathcal E}=\Psi_{1,0}\mathcal E_1,\qquad
 \widehat{\mathcal E}^{-1}
        =\mathcal E_1^{-1}\Psi_{0,1}.
\]
They agree with the displayed exterior arrow on
a whole collar, including every derivative and
the full winding of \(\alpha\).
The source maps, cap rotations and collar flow
preserve orientation. The map \(\rho\mapsto-\rho\)
is a positive half rotation, with inverse the
opposite half rotation on the parameter circle.
The physical principal-circle map carries each
associated line by \([p,\xi]\mapsto
[\widehat{\mathcal E}p,\xi]\), with inverse
using \(\widehat{\mathcal E}^{-1}\).
The exterior has the corresponding full line map.

They therefore give the degree-one map and
reciprocal of \eqref{iv:k46:eq:RC.16}.
Conjugating it by the two displayed parameter
reversals gives a degree-one map of the
Jin-oriented completions, preserving \(M\) and
\(U\) with their full line arrows. Thus
\[
 (k_{M,1},\ell_{M,1})=(-6,0),\qquad
 (k_{U,1},\ell_{U,1})=(6,0).
\]
In \eqref{iv:k66:eq:EC.31} this gives
\(-6=-6+L-18\), hence \(L=18\).

\item Substitution in the full connection family
and collar calculation gives, for every \(n\in\mathbb Z\),
\begin{equation}\label{iv:k66:eq:EC.32}
 \begin{aligned}
 k_{U,n}&=6+18n(n-1),&\ell_{U,n}&=0,
      &A_{U,n}&=1+3n(n-1),\\
 k_{M,n}&=-6-18n(n-1),&\ell_{M,n}&=0,
      &A_{M,n}&=-1-3n(n-1).
 \end{aligned}
\end{equation}
The zero Pontryagin pairings are \eqref{iv:k63:eq:SQ.20},
proved by the \hyperref[iv:k63:part:assembly]{relative tangent
and cap assembly} and its
\hyperref[iv:k63:part:relative-pairing]{integral pairing}
in \cref{night:P3K.63}.
The identification with that construction is
\((p,\xi)\mapsto(p,\xi)\), with the same inverse, in
the full source and line frames; both constructions use the
source and cap maps of \cref{iv:k63:eq:SQ.8,iv:k63:eq:SQ.9}. Here \(A_L=(4k_L-\ell_L)/24\).
The physical source, spinor and cap transfer in
\eqref{iv:k66:eq:EC.3} gives the sphere class
\(A_{M,n}\bmod28\).

The native generator dictionary of
\eqref{iv:k23:eq:K23.10} has the exact inverse pair
\[
 (m_0,n_0)\longmapsto(k_M,\ell_M)=(m_0+n_0,4m_0),
 \qquad
 (k_M,\ell_M)\longmapsto
       (\ell_M/4,k_M-\ell_M/4)
\]
between \(\mathbb Z^2\) and \(\mathbb Z\times4\mathbb Z\).
For \(U\) both characteristic coordinates change sign
by the preceding evaluation duality.
The full native-to-ordinary cylinder of
\eqref{iv:k55:eq:GF.12} has endpoint \(L^6\)
and reciprocal endpoint \(L^{-6}\).
Its free-coordinate map is
\((m_0,n_0)\mapsto(m_0+6,n_0)\), with inverse
\((a,b)\mapsto(a-6,b)\).
Writing \((a,b)\) for the ordinary pair, the
variation and derivative map and its inverse are
\[
 (a,b)\longmapsto(V,\delta)=(-a-b,-a+b),\qquad
 (V,\delta)\longmapsto
       \left(-\frac{V+\delta}{2},\frac{\delta-V}{2}\right).
\]
The inverse domain is
\(\{(V,\delta)\in\mathbb Z^2:V\equiv\delta\pmod2\}\).
Applying these maps to \eqref{iv:k66:eq:EC.32} gives
\begin{equation}\label{iv:k66:eq:EC.33}
 (m_0^{\rm native},n_0^{\rm native})
       =(0,-6-18n(n-1)),\qquad
 V_{00}=18n(n-1),\qquad
 \delta_0=-12-18n(n-1).
\end{equation}
Every map uses the original fixed scalar, both
source families, each prescribed finite character
and the full ordinary annular coefficients in
the statement.
\end{enumerate}

\end{enumerate}
\end{proof}

\begin{theorem}[Vertical fans for shorter scalar loops]\hypertarget{tag-02VE}{}\label{night:P3K.67}
\StatementRecord{night:P3K.67}{proved}{02VE}{\SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.64}}
Use a whole-zero \(I_1\) source from \cref{night:P3F.53},
with line \(\mathcal M=\mathcal O(aG-O+D)\), its vertical
divisor \(D\), and contracting translation by \(-bG\).
Here \(a,b\in\mathbb Z_{>0}\), \(ab=d\) and \(h(G)=1/d\), on the
root-order domains of that catalogue. Include all root caps,
order-one charts, annular maps and finite line characters in the
signed sphere equation of \cref{night:P3K.32}.
Let \(M\) be the product of the nontrivial root orders,
with \(b\mid M\), and set
\[
 \lambda=r^M,\qquad w=r^b,\qquad J=M/b.
\]
The endpoint is the \hyperref[iv:k35:part:rational-endpoint]{rational
source-line lift} with its constant physical-circle factor
\eqref{iv:k35:eq:18} and
\hyperref[iv:k35:part:closed-product]{closed cusp product}
of \cref{iv:correction:P3K.35}.
Use its full punctured parameter domain
\(0<|r|<\epsilon_0\), and hence \(0<|w|<\epsilon_0^b\).
For every \(n\in\mathbb Z\), let \(T_n\) be the periodic fan
with edge directions \(e_2,(1,n),(1,n-1)\).
Its positive \(w\)-loop has sphere class
\begin{equation}\label{iv:k67:eq:vertical-class}
 A_n=A_0-J\frac{n(n-1)}2\pmod {28},
\end{equation}
where \(A_0\) is the oriented reference-fan sphere class.
The native relative free pairs are
\[
 C_1:\bigl(J(1-n),J(n-1)\bigr),\qquad
 C_2:\bigl(nJ,-nJ\bigr).
\]
The oriented Cox flips on \(C_1,C_2\) give \(T_{n-1},T_{n+1}\),
respectively. The scalar winding is \(J\) because \(\lambda=w^J\);
the two local relative comparisons use the individual native stars.

For the endpoint of \cref{night:P3K.33}, take
\(K,L\in\mathbb Z_{>0}\), \(\gcd(3K,4L)=1\),
\(n_0,n_1\in\mathbb Z\) with
\(4Ln_0+3Kn_1=\varepsilon\in\{1,-1\}\), and its fixed
finite delta characters. Its parameter and scalar are
\[
 w_h=e^{-\pi ic/(KL)},\qquad u=\kappa w_h^{2KL},
 \qquad \kappa\ne0.
\]
In this family \(J=2KL\), \(A_0=0\), and
\[
 A_n=-KL\,n(n-1)\pmod {28}.
\]
Thus \(K=L=1\) gives class \(-2=26\) on \(T_2\) and zero
on \(T_0,T_1\). The endpoint and its parameter covering are
identified in the \hyperref[iv:k67:part:original-endpoint]{final part
of the proof}, including the constant \(\kappa\).
\end{theorem}
\begin{proof}\leavevmode\par
\begin{enumerate}[label={$\langle1\rangle$\arabic*.},ref={$\langle1\rangle$\arabic*},leftmargin=0pt,labelsep=.5em]
\item \textbf{The source lift and finite-cap square.}
\phantomsection\label{iv:k67:part:finite-endpoint}
\begin{enumerate}[label={$\langle2\rangle$\arabic*.},leftmargin=1.3em,labelsep=.5em]
\item At a cap of order \(m_i\), put
\begin{equation}\label{iv:k67:eq:cap-data}
 P_i=Mn_i/m_i,\qquad \sum_iP_i=\varepsilon\in\{1,-1\},
 \qquad A_{i,r}=r^{P_i}A_{i,0},\qquad B_\lambda=r^M B_0.
\end{equation}
The maps on the punctured root line satisfy
\(A_{i,0}^{m_i}=B_0^{n_i}\) and \([A_{i,0},B_0]=1\).
Their full coefficients contain the prescribed finite characters.
For an order-one site the angular map is
\((\varpi_i,\vartheta)\mapsto(\varpi_i,\vartheta-n_i\varpi_i)\),
with inverse adding \(n_i\varpi_i\).
The ordinary framing chart has
\(\varphi=\vartheta+b_0\varpi\), inverse
\(\vartheta=\varphi-b_0\varpi\), and meridian
\(\alpha-b_0\gamma\), as in
\cref{iv:k32:eq:cap-angle,iv:k32:eq:base-map}.
It therefore has \(m_i=1,n_i=-b_0\) and contributes
\(P_i=-Mb_0\) to \eqref{iv:k67:eq:cap-data}.
Use the source-line overlaps of the
\hyperref[iv:k35:part:meromorphic-lift]{source lift}
of \cref{iv:correction:P3K.35} on the marked source with its prescribed Cartier frames and parameter.

Put \(P=aG\) and \(D_P=P-O\). The chord quotient of
\eqref{iv:k35:eq:6} has
\[
 \operatorname{div}(f)=(P-G)+O-P-(-G)=t_G^*D_P-D_P.
\]
For \(a=1\), \(f=(x-x(G))^{-1}\). For \(a\ne1\),
the chord functions through \((P-G,O)\) and \((P,-G)\)
have the same third intersection; their quotient gives this divisor.
In the rational divisor-section frame of \(\mathcal M\),
including \(D\), the lift and its inverse are
\[
 U(p,\xi)=(p+G,f(p)^{-1}\xi),\qquad
 U^{-1}(p',\xi')=(p'-G,f(p'-G)\xi').
\]
For a holomorphic frame \(e\) with rational section \(s=c e\),
their full coefficients are
\[
 \frac{c(p+G)}{f(p)c(p)},\qquad
 \frac{f(p'-G)c(p'-G)}{c(p')}.
\]
Both compositions are the identity in the Cartier modules.
Write \(B_0(p,\xi)=(p-bG,\beta(p)\xi)\).
Its inverse is
\((p',\xi')\mapsto(p'+bG,\beta(p'+bG)^{-1}\xi')\), and
\begin{equation}\label{iv:k67:eq:source-norm}
 \rho(t)=B_0^{-1}/U^b
       =\frac{\prod_{j=0}^{b-1}f(p+jG)}{\beta(p+bG)}.
\end{equation}
The ratio has zero divisor on each generic compact elliptic fibre,
so it is a nonzero constant there. Its rational divisor coefficients
make it a rational function of the base. If \(e\) is the vertical
order of \(U\) at the selected \(I_1\), then
\(\operatorname{ord}\rho=-1-be\), because \(B_0^{-1}\)
has a simple pole there. At an uncapped fibre the component
intersections of the vertical divisor of \(U\) are zero. The primitive integral fibre
kernel of \cref{night:P3K.14,night:P3K.15} makes the divisor
an integral whole-fibre multiple, giving order \(-be\).
These are the source and line maps of
\cref{iv:k35:eq:chord-lift-inverse,iv:k35:eq:7,iv:k35:eq:8},
on the stated source and parameter domain.

\item On root \(q_i=z^{m_i}\), use the minimal source and Cartier
line in the \hyperref[iv:k35:part:root-lifts]{root-line construction}
of \cref{iv:correction:P3K.35}.
Removing the integral whole-fibre power from the chord coefficient
gives a holomorphic invertible lift of \(+G_i'\).
In its full local coefficient \(\ell_i\), the maps are
\[
 L_i(p,V)=(p+G_i',\ell_i(p,z)V),\qquad
 L_i^{-1}(p',V')=
 (p'-G_i',\ell_i(p'-G_i',z)^{-1}V').
\]
The ratio of this coefficient with the translation coefficient
in \eqref{iv:k35:eq:flat-line-map} is a base scalar. The flat-line
map and inverse are
\[
 (Z,\xi)\longmapsto[Z,\xi f_{P_T}(Z)],\qquad
 [Z,W]\longmapsto(Z,W/f_{P_T}(Z)),\qquad
 (Z,W)\sim(q_TZ,P_TW),
\]
where \(P_T\) represents \(aG_i'\) and
\(f_{P_T}(Z)=\Theta_{q_T}(Z/P_T)/\Theta_{q_T}(Z)\).
The zeros and poles cancel the divisor-frame generators.
Every translation lift in these coordinates has the form
\((Z,W)\mapsto(g_TZ,c_TW)\), with inverse
\((Z',W')\mapsto(g_T^{-1}Z',c_T^{-1}W')\).
Thus the full translation lifts commute on generic fibres, and
their holomorphic extensions commute on the root line.

For the root deck \(D_i\), write
\(D_iL_iD_i^{-1}=\chi_i(z)L_i\).
Its base-unit norm is one. Put
\(g=\log(\chi_i(z)/\chi_i(0))\), \(g(0)=0\), and
\(\mathcal Dg(z)=g(\zeta_{m_i}^{-1}z)\).
The norm gives \(\sum_{j=0}^{m_i-1}\mathcal D^jg=0\), so
\[
 h=-\frac1{m_i}\sum_{j=0}^{m_i-1}j\mathcal D^jg,
 \qquad(\mathcal D-I)h=-g.
\]
Multiplying the target coefficient by \(e^h\), with inverse
\(e^{-h}\), makes the commutator constant. Its value \(\chi_i\)
satisfies \(\chi_i^b=1\). Therefore \(L_i^b/B_0^{-1}\)
is an invariant base unit; its invariant logarithm gives the
further multiplier \(\exp(-\log(L_i^b/B_0^{-1})/b)\), with
reciprocal inverse. These two coefficient changes give
\begin{equation}\label{iv:k67:eq:root-comparison}
 \begin{gathered}
 U=z^{e_i}h_i(z)L_i,\qquad L_i^b=B_0^{-1},\qquad
 D_iL_iD_i^{-1}=\chi_iL_i,\\
 \chi_i=\zeta_{m_i}^{e_i}=\zeta_b^{z_i},\qquad
 h_i(\zeta_{m_i}z)=h_i(z).
 \end{gathered}
\end{equation}
The inverse ratio is \(z^{-e_i}h_i^{-1}\).
Indeed a target scalar obeys
\(D_i m_fD_i^{-1}=m_{f(\zeta_{m_i}^{-1}z)}\);
the base-defined map \(U\) is invariant, which gives both
the displayed character and the invariance of \(h_i\).
Taking norms also gives
\(\operatorname{ord}_{q_i}\rho=-be_i/m_i\).

The good \(III,III^*\) characters are \(-1\).
For good \(IV,IV^*\) they are \(\rho_i^{-a}\), where
\(\rho_{IV}=\zeta_3\), \(\rho_{IV^*}=\zeta_3^2\).
These are the consecutive quotients of the Cartier weights
\(\rho_i,\rho_i^{-1},1\) on the fixed points cycled by \(G_i'\),
as in \eqref{iv:k35:eq:10}. The reduced partners with zero
component class of \(aG_i'\) have \(\chi_i=1\) by
\eqref{iv:k35:eq:11}.
On the quadratic \(I_1^*\) root, the two normalization-node
coefficients are \((\lambda_0,\lambda_1)=(1,-1)\).
Writing the translation and deck coefficients as \(t_j,d_j\),
the two gluing equations are
\[
 t_{j+1}\lambda_j=\lambda_{j+1}t_j,\qquad
 d_j=\lambda_j\lambda_{j+1}d_{j+1}.
\]
The translation sends \((j,V)\) to \((j+1,t_jV)\), with
inverse \((j',V')\mapsto(j'-1,t_{j'-1}^{-1}V')\).
The deck uses the reversed normalization and coefficient \(d_j\),
with reciprocal inverse. Hence \(d_{j+1}/d_j=-1\), giving
\(\chi_i=-1\), including both node gluings.

\item The forward one-gamma scalar is the rational base function
\[
 h_0(t)=c_0(t-t_c)^\varepsilon
           \prod_{i\ {\rm finite}}(t-t_i)^{-P_i},\qquad c_0\ne0.
\]
Its infinity order is determined by \eqref{iv:k67:eq:cap-data};
the framing chart contributes \((t-t_{\rm frame})^{Mb_0}\).
The source norm has cap order congruent to \(-z_i\) modulo \(b\).
The character table in the
\hyperref[iv:k35:part:rational-endpoint]{rational endpoint proof}
of \cref{iv:correction:P3K.35} gives \(P_i+\varepsilon z_i\equiv0\pmod b\): for one cap
\(P_i\equiv\varepsilon,z_i\equiv-1\); in the order-two and
order-three two-cap rows the zero-character cap has respectively
even or three-divisible \(P_i\). In the E6 order-six row,
\((z_1,z_2)=(2,3)\), \(P_1\) is even and \(P_2\) is divisible
by three, giving \((P_1,P_2)=(-2\varepsilon,-3\varepsilon)\bmod6\).
In the quadratic-starred order-six row the entries are reversed.
An order-one cap or framing chart has \(z_i=0\) and \(b\mid P_i\).
For \(b=1\), the congruence holds identically.
At the selected \(I_1\), the order of \(h_0\rho^\varepsilon\)
is \(-\varepsilon be\); every other uncapped order is divisible
by \(b\) as well. Thus all its zeros and poles have orders
divisible by \(b\). Factoring this rational function and dividing
the orders by \(b\), with the chosen cusp value of its constant
root, gives \(g_0^b=h_0\rho^\varepsilon\).
The endpoint and its recovered-source inverse are
\begin{equation}\label{iv:k67:eq:forward-endpoint}
 D_r=r^{-\varepsilon M/b}g_0U^\varepsilon:
       X_r\longrightarrow X_{\zeta_b r},\qquad
 D_r^{-1}=U^{-\varepsilon}g_0^{-1}r^{\varepsilon M/b}.
\end{equation}
Every base function is evaluated at the unchanged base point;
the inverse line coefficient is evaluated at the recovered source
point in the Cartier maps above.

On the ordinary root chart its scalar coefficient is
\(r^{-\varepsilon M/b}g_0z^{\varepsilon e_i}h_i^\varepsilon\).
Let \(\Phi_{i,r}\) be its ordinary-to-cap map, including the
full annular unit and finite line character. In the fixed root
and Cartier frames, put \(v=\log r/(2\pi i)\) and fix one
\(v_*\) on the same logarithmic parameter cover. The complete
parameter change and its inverse are
\[
 \Phi_{i,v}=m_{\exp(Mn_i(v-v_*)\log z)}\Phi_{i,v_*},\qquad
 \Phi_{i,v}^{-1}=\Phi_{i,v_*}^{-1}
                 m_{\exp(-Mn_i(v-v_*)\log z)}.
\]
The initial arrow includes its full source-root coordinate map,
Cartier coefficient and annular unit. This is the additive
cochain \(Mn_i(v-v_*)\log z\,\delta/(2\pi i)\) from the
same cap construction. Thus \(v\mapsto v+1/b\) contributes
\(z^{Mn_i/b}\), with reciprocal in the inverse. The cap arrow is
\[
 D_{i,r}^{\rm cap}=c_iL_i^\varepsilon,\qquad
 c_i=r^{-\varepsilon M/b}g_0
          z^{\varepsilon e_i+Mn_i/b}h_i^\varepsilon,
 \qquad(D_{i,r}^{\rm cap})^{-1}=L_i^{-\varepsilon}c_i^{-1}.
\]
Here
\[
 \operatorname{ord}_z g_0=-Mn_i/b-\varepsilon e_i,
 \qquad
 \frac{\varepsilon e_i+Mn_i/b}{m_i}
 =\varepsilon\left(\frac{e_i}{m_i}-\frac{z_i}{b}\right)
       +\frac{P_i+\varepsilon z_i}{b}\in\mathbb Z.
\]
Thus \(c_i\) is a nonzero invariant holomorphic unit on the
whole root disc. Its reciprocal is regular in every Cartier
chart, including all component intersections. The two gluing
squares, with their domains, are
\[
 \Phi_{i,\zeta_b r}D_r=D_{i,r}^{\rm cap}\Phi_{i,r},\qquad
 D_r^{-1}\Phi_{i,\zeta_b r}^{-1}
       =\Phi_{i,r}^{-1}(D_{i,r}^{\rm cap})^{-1}.
\]
Write \(A_{i,0}=u_iF_i^{n_i}D_i\), with its full invariant
unit \(u_i\) and source-translation lift \(F_i\).
The translation lifts commute, so
\begin{equation}\label{iv:k67:eq:cap-square}
 L_i^\varepsilon A_{i,r}L_i^{-\varepsilon}
   =\chi_i^{-\varepsilon}A_{i,r}
   =\zeta_b^{P_i}A_{i,r}=A_{i,\zeta_b r}.
\end{equation}
The invariant coefficient \(c_i\) commutes with this equality.
The endpoint also commutes with the suspension, and
\((\zeta_b r)^M=r^M\). It induces the quotient map
\([p,V]\mapsto[D_{i,r}^{\rm cap}(p,V)]\), with inverse
\([p',V']\mapsto[(D_{i,r}^{\rm cap})^{-1}(p',V')]\).
The conjugation square carries each finite generator and its
full character, so both maps are well-defined on every cap.
At the selected \(I_1\), use the full bounded vector
\(\tau(v)\) of \eqref{iv:k35:eq:17} under the identity source,
line and parameter dictionary above. On every Cox character
\(x^\mu\) its map is
\(x^\mu\mapsto e^{2\pi i\langle\mu,\tau(v)\rangle}x^\mu\),
and its inverse uses the negative exponent at the recovered
parameter. The coefficient is a nonzero holomorphic unit on
the full cusp disc. These character maps commute with the Cox
quotient and preserve every stable fan locus, extending the
endpoint and its inverse across the cusp charts for every \(n\).

\item For the integral period coordinates, let
\(E=(E_{ij})\in SL_2(\mathbb Z)\), \(k=(k_1,k_2)^t\)
be the source normal-function column, and \(z_i\) its line entry.
The cohomology matrix and its inverse are
\[
\resizebox{\linewidth}{!}{$\displaystyle
 T_i=\begin{pmatrix}
 1&b(E_{21}k_1-E_{11}k_2)&b(E_{22}k_1-E_{12}k_2)&z_i\\
 0&E_{11}&E_{12}&ak_1\\0&E_{21}&E_{22}&ak_2\\0&0&0&1
 \end{pmatrix},\quad
 T_i^{-1}=\begin{pmatrix}
 1&bk_2&-bk_1&-z_i\\
 0&E_{22}&-E_{12}&-a(E_{22}k_1-E_{12}k_2)\\
 0&-E_{21}&E_{11}&a(E_{21}k_1-E_{11}k_2)\\0&0&0&1
 \end{pmatrix}.$}
\]
Multiplication uses \(\det E=1\) and gives the identity in
both orders. The evaluation pairing between cohomology and
homology gives \(T_i^tA_i=I\) for the induced period action.
Thus \(A_i=T_i^{-t}\), with inverse \(T_i^t\). Put
\(e_\gamma=(1,0,0,0)^t\), and \(\delta=(0,0,0,1)^t\).
Its first column gives
\((A_i-I)e_\gamma=(0,bk_2,-bk_1,-z_i)^t\).
The endpoint translates by \(\varepsilon e_\gamma/b\) in
these lifted periods and the cap scalar changes by \(P_i\delta/b\).
Their difference across the overlap is the integral cochain
\begin{equation}\label{iv:k67:eq:cap-cochain}
 \frac{P_i\delta-\varepsilon(A_i-I)e_\gamma}{b}
 =(0,-\varepsilon k_2,\varepsilon k_1,
                      (P_i+\varepsilon z_i)/b)^t.
\end{equation}
The final entry is integral by the character congruence; the
other entries are integral source periods. Reversing the endpoint
subtracts this same cochain at the recovered parameter.
Thus the ordinary, annular and finite-cap maps agree with their
inverses in the full marked lattice, including every order-one chart.
\end{enumerate}

\item \textbf{The bounded endpoint and its closed cyclic product.}
\phantomsection\label{iv:k67:part:closed-product}
\begin{enumerate}[label={$\langle2\rangle$\arabic*.},leftmargin=1.3em,labelsep=.5em]
\item Apply \cref{iv:k35:part:closed-product} of \cref{iv:correction:P3K.35} on the fixed
logarithmic cusp cover. Put
\(s=\log q/(2\pi i)\), \(v=\log r/(2\pi i)\), and
\(\operatorname{Exp}(z_1,z_2)=(e^{2\pi iz_1},e^{2\pi iz_2})\).
Use the complete bounded functions of \eqref{iv:k35:eq:17}:
\(\Gamma=b\mu_G\) is the source period, \(C\) its line unit
logarithm, and \(W\) the logarithm of the closing unit. Thus
\[
 \gamma=(\Gamma,C-s-Mv),\qquad
 \Lambda=\varepsilon s+W(q),\qquad h_0=e^{2\pi i\Lambda}.
\]
For the chosen rational root \(g_0\), let \(R\) be the continued
logarithm of \(\rho\) divided by \(2\pi i\).
The vector \(\log U/(2\pi i)\) means the two continued
logarithms of its multiplicative source translation and fibre
scalar in \eqref{iv:k35:eq:flat-line-map}; the inverse map has
the opposite vector in those coordinates.
The continued lift logarithms obey
\[
 b\log U/(2\pi i)=\gamma+(Mv-R)\delta,\qquad
 b\log g_0/(2\pi i)=\Lambda+\varepsilon R.
\]
The first equality is the complete norm
\(\rho U^b=B_0^{-1}\), and the chosen cusp value of \(g_0\)
fixes the second equality. Substitution in
\eqref{iv:k67:eq:forward-endpoint} cancels both \(R\) and
the unbounded \(s\) term and gives its full bounded vector
\begin{equation}\label{iv:k67:eq:bounded-endpoint}
 \tau(v)=\frac{\Lambda\delta+\varepsilon\gamma}{b}
  =\left(\frac{\varepsilon\Gamma}{b},
          \frac{W+\varepsilon C-\varepsilon Mv}{b}\right).
\end{equation}
Every coefficient is holomorphic on the full cusp disc. In a
toric character \(x^\mu\), the endpoint multiplies by
\(e^{2\pi i\langle\mu,\tau(v)\rangle}\); the inverse uses the
negative exponent at the recovered parameter. This is the
period expression of the full source and line map above.

Put
\begin{equation}\label{iv:k67:eq:scalar-correction}
 \alpha=\frac{\varepsilon M(b-1)}{2b^2},\qquad
 d(v)=\tau(v)+\alpha\delta,\qquad
 \widetilde D_r=e^{2\pi i\alpha}D_r.
\end{equation}
The scalar is the global physical-circle action and has inverse
\(e^{-2\pi i\alpha}\). It commutes with each source translation,
period and finite-cap generator. Thus the cap square is
\eqref{iv:k67:eq:cap-square}, with the complete cap coefficient
multiplied by this same scalar. The line inverse is
\(D_r^{-1}e^{-2\pi i\alpha}\).
The second component of \(\tau(v+j/b)\) differs from that of
\(\tau(v)\) by \(-\varepsilon Mj/b^2\). Summing gives
\begin{equation}\label{iv:k67:eq:cyclic-norm}
 \sum_{j=0}^{b-1}d(v+j/b)=b\tau(v)
                       =\Lambda\delta+\varepsilon\gamma.
\end{equation}
Indeed the constant contribution is
\(b\alpha-\varepsilon M(b-1)/(2b)=0\).
For \(b=1\), \(\alpha=0\) and the same equality consists
of its single term.

\item For \(0\le j\le b\), define the chronological source maps
\[
 \mathcal F_0(v)=1,\qquad
 \mathcal F_j(v)=\widetilde D_{\zeta_b^{j-1}r}\cdots
                 \widetilde D_{\zeta_b r}\widetilde D_r,
 \qquad r=e^{2\pi iv}.
\]
They go from the marking at \(v\) to the marking at \(v+j/b\).
Their inverses reverse the order and invert each entire factor.
Since the base functions commute with the source lift, their
ordinary expression and inverse are
\[
 \begin{gathered}
 a_j=\exp\!\left(2\pi i
       \left[j\alpha-\frac{\varepsilon Mj(j-1)}{2b^2}\right]\right),\\
 \mathcal F_j(v)=a_j r^{-\varepsilon Mj/b}g_0^jU^{\varepsilon j},
 \qquad
 \mathcal F_j(v)^{-1}
 =U^{-\varepsilon j}g_0^{-j}r^{\varepsilon Mj/b}a_j^{-1}.
 \end{gathered}
\]
The coefficient of a power of \(U\) is its ordered product
at the successive source points in the Cartier frames. The
inverse evaluates those reciprocal coefficients in reverse
order at the recovered points.
For \(j=b\), \(a_b=1\); hence the rational norm gives
\[
 \mathcal F_b(v)=r^{-\varepsilon M}g_0^bU^{\varepsilon b}
               =h_0B_\lambda^{-\varepsilon}.
\]
On the ordinary suspension quotient \(B_\lambda\) is a period,
so this is the one-gamma closing with scalar \(h_0\).

Write \(c_i(r,z)\) for the full cap coefficient in the preceding
item. On root \(i\), the chronological map is
\[
 \mathcal F_{i,j}(v)=s_{i,j}(v,z)L_i^{\varepsilon j},\qquad
 s_{i,j}=e^{2\pi ij\alpha}
             \prod_{h=0}^{j-1}c_i(\zeta_b^h r,z),
 \qquad
 \mathcal F_{i,j}^{-1}=L_i^{-\varepsilon j}s_{i,j}^{-1}.
\]
Every factor is its full invariant holomorphic unit.
The ordinary-to-cap squares compose to
\[
 \Phi_{i,v+j/b}\mathcal F_j(v)
       =\mathcal F_{i,j}(v)\Phi_{i,v},\qquad
 \mathcal F_j(v)^{-1}\Phi_{i,v+j/b}^{-1}
       =\Phi_{i,v}^{-1}\mathcal F_{i,j}(v)^{-1}.
\]
In particular \(\rho=z^{-be_i}h_i^{-b}\) on this root, so
the complete \(b\)-fold cap norm is
\[
 s_{i,b}=h_0 z^{Mn_i}r^{-\varepsilon M},\qquad
 \mathcal F_{i,b}=h_0 z^{Mn_i}B_\lambda^{-\varepsilon}.
\]
The function \(h_0\) has root order \(-Mn_i\), so its
product with \(z^{Mn_i}\) is a nonzero holomorphic unit.
The factor \(z^{Mn_i}\) is exactly
\(\Phi_{i,v+1}\Phi_{i,v}^{-1}\) in the line coefficient.
Thus this is the same one-gamma closing in the cap frames,
including their annular units and finite characters.
The integral cochain \eqref{iv:k67:eq:cap-cochain} accompanies
each step; reversing a step uses its negative.

\item On the universal parameter cover define
\[
 \mathscr D(v,x)=(v+1/b,\widetilde D_{e^{2\pi iv}}x),
 \qquad
 \mathscr D^{-1}(v',x')=
 (v'-1/b,D_{e^{2\pi i(v'-1/b)}}^{-1}e^{-2\pi i\alpha}x').
\]
The preceding ordinary and cap norms identify \(\mathscr D^b\)
with the original full one-gamma gluing. Quotienting by that
iterate gives the \(r\)-family; \(\mathscr D\) induces an
order-\(b\) action there. For \(0<j<b\), its parameter map
\(r\mapsto\zeta_b^jr\) has no fixed nonzero \(r\).
Its finite quotient is therefore the holomorphic family over
\(w=r^b\). It is proper on the full punctured domain: the
inverse image of a compact base set under \(r\mapsto r^b\)
is compact in the original punctured disc, and the source family
is proper there. For \(b=1\), the induced action is the identity.
The scalar relation is
\begin{equation}\label{iv:k67:eq:shorter-winding}
 \lambda=w^J,\qquad J=M/b.
\end{equation}

The isomorphism of the \(r\)-family with the pullback is
\((r,x)\mapsto([r,x],r)\). For its inverse, represent the first
entry by \((r',x')\), choose the unique \(j\bmod b\) with
\(r=\zeta_b^j r'\), and apply the full \(j\)-step map to \(x'\).
Changing the representative composes this rule with the same
deck action and gives the same point. Local root branches of
\(w\) give its holomorphic charts throughout the original domain.

Fix any initial \(v_0\) in that logarithmic domain. Write
\(\theta\in[j/b,(j+1)/b]\) on the covered circle and
\(u=b\theta-j\in[0,1]\) on the shorter circle.
The covering chart and inverse are
\[
 \begin{aligned}
 \Psi_j(x,\theta)
  &=\bigl(\mathcal F_j(v_0+\theta-j/b)^{-1}x,b\theta-j\bigr),\\
 \Psi_j^{-1}(y,u)
  &=\bigl(\mathcal F_j(v_0+u/b)y,(j+u)/b\bigr).
 \end{aligned}
\]
At the joins, the chronological identity is
\[
 \mathcal F_j(v+1/b)\widetilde D_{e^{2\pi iv}}
      =\mathcal F_{j+1}(v),\qquad
 \widetilde D_{e^{2\pi iv}}^{-1}\mathcal F_j(v+1/b)^{-1}
      =\mathcal F_{j+1}(v)^{-1}.
\]
It identifies the terminal shorter chart with the next initial
chart, using the full finite-cap square above. The last join
uses the same \(b\)-fold norm. These are identities on open
parameter collars, so all derivatives agree as well.

For example, writing \(F=\mathcal F_j(v_0+\theta-j/b)\),
the tangent map of \(\Psi_j\) is
\[
 (\xi,a)\longmapsto
 \bigl(d_xF^{-1}\xi+a\,\partial_vF^{-1}(x),ba\bigr).
\]
Its inverse sends \((\eta,c)\) to
\(\bigl(d_yF\eta+(c/b)\partial_vF(y),c/b\bigr)\).
Differentiating \(F^{-1}F=1\) verifies the two composites.
The line map has the full coefficient of \(F^{-1}\), its
dual has the reciprocal, and the inverse sheet uses \(F\).
The base derivative \(b>0\) gives the positive covering orientation.

\item Use the full cusp origin of \eqref{iv:k35:eq:20}:
\begin{equation}\label{iv:k67:eq:cusp-origin}
 \sigma(v)=\left(\varepsilon\Gamma v,
     v(W+\varepsilon C)-\frac{\varepsilon M}{2}(v^2-v)\right).
\end{equation}
Subtraction gives \(\sigma(v+1/b)-\sigma(v)=d(v)\).
For the cut beginning at \(v\), the product coefficients and
their inverse are
\begin{equation}\label{iv:k67:eq:cut-product}
 C_\theta(v)=\operatorname{Exp}\bigl(\sigma(v)-\sigma(v+\theta)\bigr),
 \qquad C_\theta(v)^{-1}
       =\operatorname{Exp}\bigl(\sigma(v+\theta)-\sigma(v)\bigr).
\end{equation}
Use \(0\le\theta\le1/b\) on a shorter cut and
\(0\le\theta\le1\) on its full cover. Pull back
the construction in \hyperref[iv:k64:part:period-shear]{the vertical-shear paragraph} of \cref{night:P3K.64} by \(\lambda=r^M\).
Since \(\operatorname{Exp}(\gamma)=B_\lambda^{-1}\), its
contracting-period coefficients are
\[
 g=e^{-2\pi i\Gamma},\qquad \beta=e^{-2\pi iC},\qquad
 \eta=\lambda\beta,\qquad B_\lambda(Z,V,q)=(gZ,q\eta V,q).
\]
The logarithms use the continued branches fixed above. The
cut coefficients act on \(T_n\) through the period shear
\[
 S_n=\begin{pmatrix}1&0\\-n&1\end{pmatrix},\qquad
 S_n^{-1}=\begin{pmatrix}1&0\\n&1\end{pmatrix},\qquad
 (A,D)=\operatorname{Exp}\bigl(S_n(\sigma(v)-\sigma(v+\theta))\bigr).
\]
The source, line and character map is
\((Z,V,q)\mapsto(Z,Z^{-n}V,q)\), with inverse
\((Z_n,V_n,q)\mapsto(Z_n,Z_n^nV_n,q)\), as in
\cref{iv:k64:eq:SV.1}. Its complete period coefficients in
\cref{iv:k64:eq:SV.2} give \(g_n=g\), \(\eta_n=\eta g^{-n}\).
In particular \(A=e^{-2\pi i\varepsilon\Gamma\theta}\);
all units are evaluated at the current cut parameter.
Writing \(I_n\) for this coordinate map, the complete
ordinary-cap comparison is
\[
 \Phi_{i,n,v}=\Phi_{i,v}I_n^{-1},\qquad
 \Phi_{i,n,v}^{-1}=I_n\Phi_{i,v}^{-1},\qquad
 \mathcal F_{n,j}=I_n\mathcal F_jI_n^{-1},\qquad
 \mathcal F_{n,j}^{-1}=I_n\mathcal F_j^{-1}I_n^{-1}.
\]
Substitution in the two cap squares above cancels the adjacent
\(I_n^{-1}I_n\), giving their full \(T_n\) versions.
In the two vertex charts write \(q=a_vb_vc_v=u_vv_vw_v\).
The native coordinates and inverses are
\[
\begin{array}{c|c|c}
 & (z,n_0,n_1)&(z',n'_0,n'_1)\\\hline
 C_1&(c_v,a_v,b_v)&(\eta_nv_v,g_nw_v,(g_n\eta_n)^{-1}u_v)\\
 C_2&(a_v,b_v,c_v)&(u_v,v_v,w_v).
\end{array}
\]
For \(C_1\), the first inverse is
\((a_v,b_v,c_v)=(n_0,n_1,z)\); the second is
\((u_v,v_v,w_v)=(g_n\eta_n n'_1,\eta_n^{-1}z',g_n^{-1}n'_0)\).
All coefficients are evaluated at \(q=z'n'_0n'_1\).
For \(C_2\) the two inverses read the displayed coordinates
in their original order. Substitution in the
\hyperref[iv:k64:part:period-shear]{full transition rows} gives, on both stars,
\(z'=z^{-1}\), \(n'_i=zn_i\), with inverse
\(z=(z')^{-1}\), \(n_i=z'n'_i\).
The product maps on the two charts are the diagonal triples
\[
\begin{array}{c|c|c}
 & (z,n_0,n_1)&(z',n'_0,n'_1)\\\hline
 C_1&(D,(AD)^{-1},A)&(D^{-1},A^{-1},AD)\\
 C_2&((AD)^{-1},A,D)&(AD,D^{-1},A^{-1}).
\end{array}
\]
Each inverse uses the reciprocal triple at the same preserved
\(q\). The overlap equation follows by multiplying \(zn_i\)
by these displayed factors. The physical circle weights are
\((1,-1,0)\) on \(C_1\) and \((-1,0,1)\) on \(C_2\);
the factors depend only on its invariant \(q\) and the parameter,
so these diagonal maps commute with that circle and its inverse.
Choose a rounded invariant tube in the reference native star
and use its inverse image under the displayed map at each
parameter. This gives the whole domain and its boundary product;
the reciprocal map carries it back to the reference tube.
For a reference cut beginning at \(v_0\), the closed logarithmic
coordinates are
\(\boldsymbol\xi=\boldsymbol z-\sigma(v)+\sigma(v_0)\),
with inverse \(\boldsymbol z=\boldsymbol\xi+\sigma(v)-\sigma(v_0)\).
The forward endpoint adds \(d(v)\), so these two coordinates
match under that endpoint. The initial reference is the identity.
At \(\theta=1/b\), \(C_\theta(v)\) is the full bounded
representative of \(\widetilde D_r^{-1}\).
The endpoint rotation leaves \(\lambda\) unchanged because
\(b\mid M\); its finite character is carried by
\eqref{iv:k67:eq:cap-square}.

For every \(0\le j\le b\), put
\begin{equation}\label{iv:k67:eq:successive-products}
 \begin{aligned}
 P_j(v)&=\operatorname{Exp}\bigl(\sigma(v)-\sigma(v+j/b)\bigr),\\
 \frac{\log P_j}{2\pi i}
   &=-j\tau(v)-j\alpha\delta
       +\frac{\varepsilon Mj(j-1)}{2b^2}\delta.
 \end{aligned}
\end{equation}
Here the logarithm denotes this vector on the fixed logarithmic
cover. The inverse uses its negative. It is the bounded torus
expression of \(\mathcal F_j(v)^{-1}\), with the full source
and line coefficients exhibited above. Cancellation of the
middle origin proves both product squares:
\begin{equation}\label{iv:k67:eq:product-seams}
 \begin{gathered}
 C_t(v+j/b)P_j(v)=C_{j/b+t}(v),\\
 C_t(v)P_j(v+t)=C_{j/b+t}(v),\qquad
 P_b(v)=\operatorname{Exp}(-\Lambda\delta-\varepsilon\gamma).
 \end{gathered}
\end{equation}
Their inverses reverse and invert the two factors. The first
square concatenates the cut products. In the second square,
set \(t=u/b\): its factor \(P_j(v_0+u/b)\) is exactly the
bounded representative of the inverse sheet arrow \(\Psi_j\).
Thus the covered product is the pullback of the shorter native
product in these covering charts. All coefficient
functions are the same full functions of \(q,v,t\); equality
therefore includes every spatial and parameter derivative.
Applying the period shear and its inverse to every exponent
gives these same squares on each \(T_n\), as the following
native-chart construction makes explicit. The ordinary, root,
annular and finite-character squares are the composed maps above.
\end{enumerate}

\item\label{iv:k67:part:native-stars}
\textit{The full native charts and their two Cox rulings.}
Apply the period and native-chart constructions of
\hyperref[iv:k64:part:period-shear]{the vertical-shear paragraph} of \cref{night:P3K.64} and \hyperref[iv:k62:part:native-c1]{the first native-star paragraph} and \hyperref[iv:k62:part:native-c2]{the second native-star paragraph} of \cref{night:P3K.62}
through the following full coordinate and coefficient maps.
The actual cut products and source/cap squares remain those of
\cref{iv:k67:part:closed-product}.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Write \(\alpha_{\rm per}\) for the original period unit
\(\alpha_0\); the inverse naming map is
\(\alpha_0=\alpha_{\rm per}\). It is the coefficient called
\(\alpha\) in \cref{iv:k64:eq:SV.2}. On the protected cusp disc
our periods and their full source units are
\[
 h(Z,V,q)=(\kappa qZ,\alpha_{\rm per}V,q),\qquad
 B(Z,V,q)=(gZ,q\eta V,q),\qquad \eta=\lambda\beta.
\]
The coefficients \(\kappa,\alpha_{\rm per},g,\beta\) are the
fixed-source units, independent of the scalar parameter. The
pullback of these charts by \(\lambda=w^J\) has the explicit
coordinate map
\[
 (w,Z,V,q)\longmapsto(w,(w^J,Z,V,q)),
 \qquad (w,(\lambda,Z,V,q))\longmapsto(w,Z,V,q),
 \quad\lambda=w^J.
\]
This is the source and parameter isomorphism to the
pullback of the period charts in \hyperref[iv:k64:part:period-shear]{the vertical-shear paragraph} of \cref{night:P3K.64}.
Its displayed inverse retains the same source units.
The bounded source translation of
\eqref{iv:k67:eq:bounded-endpoint} remains in the coefficients
of the current shorter product.

For every \(n\in\mathbb Z\), the shear and inverse are
\[
 I_n(Z,V,q)=(Z_n,V_n,q)=(Z,Z^{-n}V,q),\qquad
 I_n^{-1}(Z_n,V_n,q)=(Z_n,Z_n^nV_n,q).
\]
On the cocharacter lattice they are
\[
 S_n=\begin{pmatrix}1&0\\-n&1\end{pmatrix},\qquad
 S_n^{-1}=\begin{pmatrix}1&0\\n&1\end{pmatrix}.
\]
They send \(((1,n),(0,1),(1,n-1))\) to
\((e_1,e_2,e_1-e_2)\) and back. On each cone the character
map is \(\chi^m\mapsto\chi^{S_n^tm}\), with inverse
\(\chi^m\mapsto\chi^{(S_n^{-1})^tm}\). The inverse lattice
maps carry all cone inequalities, and therefore their entire
character semigroups, to one another. These character maps
extend \(I_n\) to the corresponding complete toric charts.
On an ordinary overlap \(Z_j=s_{ij}Z_i,V_j=t_{ij}V_i\),
the line coefficient becomes \(t_{ij}s_{ij}^{-n}\); its
inverse multiplies by \(s_{ij}^n\). In an ordinary chart the physical
line map has coefficient \(Z^{-n}\), and its inverse has
coefficient \(Z_n^n\). The covariant dual map and inverse
have coefficients \(Z^n\) and \(Z_n^{-n}\), respectively.
Since the physical circle fixes \(Z\), this is the same
positive action on \(V_n\).

Use the actual conjugated period basis
\(h_n=I_n(hB^n)I_n^{-1}\), \(B_n=I_nBI_n^{-1}\). Its units are
\begin{equation}
 \begin{aligned}
 \kappa_n&=\kappa g^n,&
 \alpha_n&=\alpha_{\rm per}\eta^n\kappa^{-n}g^{-n^2},&
 g_n&=g,&\eta_n&=\eta g^{-n}.
 \end{aligned}
\label{iv:k67:eq:native-units}
\end{equation}
Indeed \(hB^n\) has coefficients
\((\kappa qg^n,\alpha_{\rm per}q^n\eta^n)\), and the second
coordinate of \(I_n\) cancels those two powers \(q^n\).
The inverse period and coefficient maps are
\[
\begin{gathered}
h=I_n^{-1}(h_nB_n^{-n})I_n,\quad B=I_n^{-1}B_nI_n,\\
g=g_n,\quad\eta=\eta_ng_n^n,\quad\kappa=\kappa_ng_n^{-n},
 \quad\alpha_{\rm per}=\alpha_n\kappa_n^n\eta_n^{-n}g_n^{-n^2}.
\end{gathered}
\]
All functions have the same preserved argument \(q\). Since
\(\operatorname{wind}_w\lambda=J\), their winding vector is
\((0,nJ,0,J)\). This computation also includes \(n=0\)
and every negative \(n\).

\item Let \(A,D\) be the two full multipliers of
\(\operatorname{Exp}(S_n(\sigma(v)-\sigma(v+\theta)))\)
in \eqref{iv:k67:eq:cut-product}. Their reciprocals give
the inverse map. The identity \(S_n^{-1}S_n=1\) recovers
the unsheared product and its complete source coefficient.
Apply \eqref{iv:k64:eq:SV.5} in the vertex coordinates of
\cref{iv:k67:part:closed-product}. Put
\(q=a_vb_vc_v=u_vv_vw_v\). The maps and inverses are
\begin{equation}
\begin{aligned}
 T_+(a_v,b_v,c_v)&=((AD)^{-1}a_v,Ab_v,Dc_v),\\
 T_+^{-1}(a_v,b_v,c_v)&=(ADa_v,A^{-1}b_v,D^{-1}c_v),\\
 T_-(u_v,v_v,w_v)&=(ADu_v,D^{-1}v_v,A^{-1}w_v),\\
 T_-^{-1}(u_v,v_v,w_v)&=((AD)^{-1}u_v,Dv_v,Aw_v).
\end{aligned}
\label{iv:k67:eq:native-vertices}
\end{equation}
Each product of three coefficients is one, so these arrows
preserve the full height and evaluate their inverse units
at precisely the same \(q\). The complete transition rows are
\begin{equation}
\begin{aligned}
 F_0(a_v,b_v,c_v)&=(\kappa_n\alpha_n b_vc_v,
                  \alpha_n^{-1}a_vb_v,\kappa_n^{-1}b_v^{-1}),\\
 F_1(a_v,b_v,c_v)&=(g_n\eta_n b_vc_v,
                  \eta_n^{-1}c_v^{-1},g_n^{-1}a_vc_v),\\
 F_2(a_v,b_v,c_v)&=(a_v^{-1},a_vb_v,a_vc_v).
\end{aligned}
\label{iv:k67:eq:native-transitions}
\end{equation}
Their domains are \(b_v\ne0,c_v\ne0,a_v\ne0\), respectively.
On \(w_v\ne0,v_v\ne0,u_v\ne0\) the respective inverses are
\[
\begin{aligned}
 F_0^{-1}(u_v,v_v,w_v)&=(\kappa_n\alpha_n v_vw_v,
                    (\kappa_n w_v)^{-1},\alpha_n^{-1}u_vw_v),\\
 F_1^{-1}(u_v,v_v,w_v)&=(g_n\eta_n v_vw_v,
                    g_n^{-1}u_vv_v,(\eta_n v_v)^{-1}),\\
 F_2^{-1}(u_v,v_v,w_v)&=(u_v^{-1},u_vv_v,u_vw_v).
\end{aligned}
\]
Their products also equal \(q\). Substitution gives
\(F_iT_+=T_-F_i\) on each complete overlap, and taking
inverses gives \(T_+^{-1}F_i^{-1}=F_i^{-1}T_-^{-1}\).
This is the full transition dictionary of \cref{night:P3K.64} with the units
\eqref{iv:k67:eq:native-units}; every displayed inverse
recovers that same dictionary.

Apply \hyperref[iv:k62:part:native-c1]{the first native-star paragraph} and \hyperref[iv:k62:part:native-c2]{the second native-star paragraph} of \cref{night:P3K.62}
with \((g,\eta)=(g_n,\eta_n)\). For \(C_1\) use native coordinates
\[
 (z,N_0,N_1)=(c_v,a_v,b_v),\qquad
 (z',N'_0,N'_1)=(\eta_nv_v,g_nw_v,(g_n\eta_n)^{-1}u_v).
\]
Their inverses are
\((a_v,b_v,c_v)=(N_0,N_1,z)\) and
\((u_v,v_v,w_v)=(g_n\eta_nN'_1,\eta_n^{-1}z',g_n^{-1}N'_0)\).
For \(C_2\) use \((z,N_0,N_1)=(a_v,b_v,c_v)\) and
\((z',N'_0,N'_1)=(u_v,v_v,w_v)\), with identity inverses.
For each star the transition and inverse are
\[
 (z',N'_0,N'_1)=(z^{-1},zN_0,zN_1),\qquad
 (z,N_0,N_1)=((z')^{-1},z'N'_0,z'N'_1).
\]
Thus these are complete inverse charts of
\(\mathcal O(-1)\oplus\mathcal O(-1)\), including their
zero sections. Their product coefficients in the two charts are
\[
\begin{array}{c|c|c}
 & (z,N_0,N_1)&(z',N'_0,N'_1)\\\hline
 C_1&(D,(AD)^{-1},A)&(D^{-1},A^{-1},AD)\\
 C_2&((AD)^{-1},A,D)&(AD,D^{-1},A^{-1}).
\end{array}
\]
Every inverse uses the reciprocal triple at the preserved
height. These coefficients satisfy the transition exactly.
The physical weights in the first chart are \((1,-1,0)\)
and \((-1,0,1)\), respectively. Their sum is zero; hence
\(q\) is fixed and the complete product and its inverse
commute with that physical circle.

\item In the two Cox constructions of
\hyperref[iv:k62:part:native-c1]{the first native-star paragraph} and \hyperref[iv:k62:part:native-c2]{the second native-star paragraph} of \cref{night:P3K.62}, the common coordinates are
\((a_0,a_1,c_0,c_1)\), with auxiliary action
\(t\cdot(a_0,a_1,c_0,c_1)=(ta_0,ta_1,t^{-1}c_0,t^{-1}c_1)\).
The positive stable set has \((a_0,a_1)\ne(0,0)\).
Its two charts and inverses are
\[
 (z,N_0,N_1)=(a_1/a_0,a_0c_0,a_0c_1),
 \qquad(z,N_0,N_1)\longmapsto[1,z,N_0,N_1],
\]
\[
 (z',N'_0,N'_1)=(a_0/a_1,a_1c_0,a_1c_1),
 \qquad(z',N'_0,N'_1)\longmapsto[z',1,N'_0,N'_1].
\]
The brackets are auxiliary quotient classes. These formulas
recover both native charts above and their original height
\(q=a_0a_1c_0c_1=zN_0N_1\).
The negative stable set has \((c_0,c_1)\ne(0,0)\), with charts
\[
 (x,y,z_-)=(a_0c_0,a_1c_0,c_1/c_0),
 \quad(x,y,z_-)\longmapsto[x,y,1,z_-],
\]
\[
 (x',y',z'_- )=(a_0c_1,a_1c_1,c_0/c_1),
 \quad(x',y',z'_- )\longmapsto[x',y',z'_-,1].
\]
Their transition is \((x',y',z'_- )=(xz_-,yz_-,z_-^{-1})\),
with inverse \((x,y,z_-)=(x'z'_-,y'z'_-,(z'_-)^{-1})\).
Both triple products equal the same \(q\).

The two complete Cox arrows are
\begin{equation}
\begin{aligned}
 \widehat T_1(a_0,a_1,c_0,c_1)
      &=(a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
 \widehat T_2(a_0,a_1,c_0,c_1)
      &=(a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
\end{aligned}
\label{iv:k67:eq:native-cox}
\end{equation}
Their inverses replace \((A,D)\) by \((A^{-1},D^{-1})\)
at the same height and parameter. They preserve \(q\),
commute with the auxiliary action, and preserve both stable
sets. They therefore descend, with these inverses, on both
complete resolutions. On the positive charts they give the
two rows of native product coefficients already displayed.
On the negative charts their coefficient triples are
\[
\begin{array}{c|c|c}
 &(x,y,z_-)&(x',y',z'_-)\\\hline
 C_1&((AD)^{-1},A^{-1},A^2D)&(A,AD,(A^2D)^{-1})\\
 C_2&(A,D^{-1},D/A)&(D,A^{-1},A/D).
\end{array}
\]
Each row satisfies the negative-chart transition, and its
reciprocal row gives the inverse. The physical Cox weights
are \((0,1,-1,0)\) for \(C_1\) and \((0,-1,0,1)\) for
\(C_2\). These induce exactly the positive native weights
above. They commute with the auxiliary action and preserve
\(q\), so both Cox arrows and both resolved arrows commute
with the physical circle on their full domains.

For a fixed positive moment value \(\mathfrak t\), write
\(\mathbf a=(a_0,a_1)\ne0\), \(\mathbf c=(c_0,c_1)\) after the
Cox arrow. The unique positive auxiliary rescaling to that
moment face has
\[
 \rho^2=\frac{\mathfrak t+
  \sqrt{\mathfrak t^2+4\|\mathbf a\|^2\|\mathbf c\|^2}}
 {2\|\mathbf a\|^2},\qquad
 (\mathbf a,\mathbf c)\longmapsto(\rho\mathbf a,\rho^{-1}\mathbf c).
\]
The defining moment function has derivative
\(2\rho^2\|\mathbf a\|^2+2\rho^{-2}\|\mathbf c\|^2>0\)
with respect to \(\log\rho\); the formula includes
\(\mathbf c=0\). On a negative face interchange the pairs
and use the positive opposite moment. The inverse applies
\(\widehat T_i^{-1}\) and the unique rescaling to the original
face. Its composites have the same complex auxiliary orbit
and the same moment representative modulo the auxiliary
circle, hence are the identity on the quotient. Both physical
weight rows preserve the pair norms, so the rescaling commutes
with the physical circle.

Use the metric transport of \eqref{iv:k62:eq:flop-transported-domain}:
transport a reference invariant Hermitian metric and every
chosen truncation by the full inverse maps. A boundary function
\(r_0\) becomes \(r_0\circ\widehat T_i^{-1}\), with inverse
relation \((r_0\circ\widehat T_i^{-1})\circ\widehat T_i=r_0\).
The corresponding formula holds in every resolved chart.
It specifies the whole tube, moment face and collar, including
all coefficient moduli. The identity
\[
 \widehat T_i(A_2,D_2)\widehat T_i(A_1,D_1)
       =\widehat T_i(A_2A_1,D_2D_1)
\]
holds at the preserved \(q\). It carries both chronological
and native product squares of \eqref{iv:k67:eq:product-seams}
to both Cox rulings, including their inverse squares and all
spatial and parameter derivatives.

\item The height is \(q=zN_0N_1\) on each native chart.
It has normal order two along the open curve and total
order three at a vertex. Thus \(dq\) vanishes on the zero
section. For any coefficient triple \((f_0,f_1,f_2)\)
above, the normal-rescaling map
\(R_\epsilon(z,N_0,N_1)=(z,\epsilon N_0,\epsilon N_1)\)
gives, for \(\epsilon>0\),
\[
 R_\epsilon^{-1}T_iR_\epsilon(z,N_0,N_1)
 =\bigl(f_0(\epsilon^2q)z,
        f_1(\epsilon^2q)N_0,f_2(\epsilon^2q)N_1\bigr).
\]
The inverse uses the reciprocal functions at
\(\epsilon^2q\). At \(\epsilon=0\) these maps extend
smoothly to the coefficients \(f_j(0)\); these are the
normal derivatives over the corresponding zero-section map.
The dependence on the source coordinate is precisely the
one displayed, with the complete parameter and source
units in \(f_j\). On the common Cox space the same
homotopy evaluates \(A,D\) at \(\epsilon^2q\).
Scaling the \(\mathbf c\) pair on the positive ruling and
the \(\mathbf a\) pair on the negative ruling gives this
identical formula. It is therefore compatible with both
resolutions and all their transition maps.

The argument \(\epsilon^2q\) stays in the original protected
cusp disc for \(0\le\epsilon\le1\). Domains are transported
by the displayed inverse, as above. Conjugating each native-chart source,
line and endpoint overlap by the same \(R_\epsilon\) carries
every original square to the rescaled square; their smooth
limits give the normal squares. At \(\epsilon=1\) all these
arrows are the full original arrows. This supplies the entire
normal-germ comparison used below, with its inverse, while
keeping the full-unit products of the preceding items.

Finally the map from new period labels to the old labelled
translates is \((r,s)\mapsto(r,nr+s)\), with inverse \((r,t)\mapsto(r,t-nr)\). A period translation
stabilizing a finite labelled star has all its integer iterates
in that same finite set, so its translation vector is zero.
The map on a representative therefore transports uniquely
to every member of its period orbit by conjugation with the
original period arrows; the inverse uses the inverse arrows.
On each ordinary-to-cap overlap the maps are
\(\Phi_{i,n}=\Phi_iI_n^{-1}\), with inverse \(I_n\Phi_i^{-1}\),
and the endpoint is \(I_n\widetilde D I_n^{-1}\), with inverse
\(I_n\widetilde D^{-1}I_n^{-1}\).
Substitution cancels the adjacent \(I_n^{-1}I_n\) in the
full square of \eqref{iv:k67:eq:cap-square}. Hence the source
translation, full root coefficients and the signed integral
cochain of \eqref{iv:k67:eq:cap-cochain} accompany each native
chart on the original punctured parameter domain.
\end{enumerate}

\item\label{iv:k67:part:ordinary-product}
\textit{The doubled ordinary product and the relative return.}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item On the double of the shorter parameter circle use
\[
 w(\theta)=w_*e^{2i\theta},\quad
 \lambda(\theta)=\lambda_*e^{2iJ\theta},\quad
 v(\theta)=v_0+\frac{\theta}{\pi b},\qquad 0\le\theta\le2\pi.
\]
Here \(w_*=e^{2\pi ibv_0}\) and \(\lambda_*=w_*^J\).
The full origin \eqref{iv:k67:eq:cusp-origin} is defined on
this whole logarithmic interval. For \(j=0,1\) and
\(u=\theta/\pi-j\in[0,1]\), its sheet map and inverse are
\[
 \Psi_j^{(2)}(x,\theta)
  =\bigl(\mathcal F_j(v_0+u/b)^{-1}x,u\bigr),\qquad
 (\Psi_j^{(2)})^{-1}(y,u)
  =\bigl(\mathcal F_j(v_0+u/b)y,\pi(j+u)\bigr).
\]
Here \(\mathcal F_0=1\), \(\mathcal F_1(v)=\widetilde D_{e^{2\pi iv}}\),
and \(\mathcal F_2(v)=\widetilde D_{e^{2\pi i(v+1/b)}}
\widetilde D_{e^{2\pi iv}}\). These definitions also apply
when \(b=1\), where the single step is the original
one-gamma gluing. The chronological squares and their inverse
squares in \cref{iv:k67:part:closed-product} identify the
middle seam and both terminal collars. On this double cut,
\[
 C_{(j+u)/b}(v_0)
  =C_{u/b}(v_0+j/b)P_j(v_0)
  =C_{u/b}(v_0)P_j(v_0+u/b).
\]
Each inverse reverses and inverts the two full factors.
These are the two telescoping origin identities on the extended
interval, including every derivative. The second formula is
exactly the product in the displayed covering chart. Thus the
double retains the actual native products, finite-cap maps,
physical line and reciprocal dual of the shorter family.

Write \(A_\theta,D_\theta\) for the two multipliers of
\(\operatorname{Exp}(S_n(\sigma(v_0)-\sigma(v(\theta))))\).
Let \(\mathcal C_\theta\) be the automorphism of the current
plumbing given by \eqref{iv:k67:eq:native-vertices} with
these coefficients. Its inverse uses their reciprocals.
The full equations \(F_iT_+=T_-F_i\) of
\cref{iv:k67:part:native-stars} prove that it is one
map on the three current overlaps. It preserves \(q\) and
commutes with the physical circle. Its terminal germ cancels
the full two-step endpoint, by the preceding product squares.
All bounded source coefficients stay in this explicit factor.

For the scalar-loop comparison of \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64},
retain the first vertex and use the complete second-vertex map
\[
 \mathcal V_\theta(u_v,v_v,w_v)
   =(u_v,\eta_n(q,\theta)v_v,\kappa_n(q)w_v),\qquad q=u_vv_vw_v.
\]
Put \(\psi_\theta(q)=q\eta_n(q,\theta)\kappa_n(q)\).
The derivative \(\psi_*'(0)=\eta_n(0,*)\kappa_n(0)\) is nonzero,
and \(\psi_\theta=e^{2iJ\theta}\psi_*\). Choose a local
disc \(D_q\) on which \(\psi_*\) is one-to-one and a round
disc \(D_\rho\subset\psi_*(D_q)\). On
\(\Omega=\psi_*^{-1}(D_\rho)\), every \(\psi_\theta\)
has the same image \(D_\rho\). Its inverse function is
\(\psi_\theta^{-1}(x)=\psi_*^{-1}(e^{-2iJ\theta}x)\).
Thus the full inverse vertex map is
\[
 q=\psi_\theta^{-1}(u_vv'_vw'_v),\qquad
 (u_v,v'_v,w'_v)\longmapsto
 (u_v,v'_v/\eta_n(q,\theta),w'_v/\kappa_n(q)).
\]
The notation \(\psi_\theta^{-1}\) denotes this inverse
function, with both compositions equal to the identity.
For the based comparison use
\(\mathcal V_*^{-1}\mathcal V_\theta\), with inverse
\(\mathcal V_\theta^{-1}\mathcal V_*\); its full height map is
\(q\mapsto\psi_*^{-1}(\psi_\theta(q))\).
The based height map and its inverse preserve \(\Omega\).
These are the common local frame domains on the entire parameter
circle. For completeness the spatial derivative is
\[
\begin{gathered}
d\mathcal V_\theta(du_v,dv_v,dw_v)
  =(du_v,\eta_n\,dv_v+v_v\partial_q\eta_n\,dq,
           \kappa_n\,dw_v+w_v\partial_q\kappa_n\,dq),\\
dq=v_vw_v\,du_v+u_vw_v\,dv_v+u_vv_v\,dw_v.
\end{gathered}
\]
In the inverse derivative first use
\(dq=(v'_vw'_v\,du_v+u_vw'_v\,dv'_v+u_vv'_v\,dw'_v)/\psi_\theta'(q)\),
then differentiate the two displayed reciprocal coefficients.
The derivative determinant is \(\psi_\theta'(q)\ne0\).
Thus the full derivative and its inverse retain both unit
derivatives on these same domains.

The ordered normal coordinates of \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64} are
\[
\begin{array}{c|c|c|c|c}
 &z&(N_0,N_1)&z'&(N'_0,N'_1)\\\hline
 C_0&b_v&(a_v,c_v)&\kappa_nw_v&(\eta_nv_v,u_v)\\
 C_1&c_v&(a_v,b_v)&\eta_nv_v&(\kappa_nw_v,u_v)\\
 C_2&a_v&(b_v,c_v)&u_v&(\eta_nv_v,\kappa_nw_v).
\end{array}
\]
Substitution in \eqref{iv:k67:eq:native-transitions} gives
\(z'=z^{-1}\), \(N'=zD_i(q,\theta)N\), where
\[
 D_0=\operatorname{diag}(\eta_n/\alpha_n,\kappa_n\alpha_n),\quad
 D_1=\operatorname{diag}(\kappa_n/g_n,g_n\eta_n),\quad
 D_2=\operatorname{diag}(\eta_n,\kappa_n).
\]
Their full inverse first recovers
\(q=\psi_\theta^{-1}(z'N'_0N'_1)\), then uses
\(z=(z')^{-1}\) and \(N=z'D_i(q,\theta)^{-1}N'\).
Indeed \(\det D_i=\eta_n\kappa_n\), so the recovered triple
has product \(q\). The normal derivative is the restriction
of this entire map to \(q=0\).

At the same \(q\), take the reference ratios
\(K_i=D_{i,*}^{-1}D_i\), with inverse \(D_i^{-1}D_{i,*}\).
The full identities
\(\alpha_n/\alpha_{n,*}=(\lambda/\lambda_*)^n\) and
\(\eta_n/\eta_{n,*}=\lambda/\lambda_*\) give
\begin{equation}
\begin{aligned}
 K_0&=\operatorname{diag}(e^{2iJ(1-n)\theta},e^{2inJ\theta}),\\
 K_1&=\operatorname{diag}(1,e^{2iJ\theta}),\qquad
 K_2=\operatorname{diag}(e^{2iJ\theta},1),\\
 \det K_i&=e^{2iJ\theta}.
\end{aligned}
\label{iv:k67:eq:ordinary-normal-loops}
\end{equation}
In particular \(D_{i,*}^{-1}D_iK_i^{-1}=1\) as a full
function of \(q,\theta\), so its based continued logarithm
is identically zero. This equality includes the complete
source units before taking the ratios. The based vertex
comparison still has the inverse-height function just displayed;
its full germ is carried in the construction below.

\item Use the contractions of \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64},
with \(\vartheta\) from \eqref{iv:k48:eq:radial-function}.
For every integer \(d\), they are
\[
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
 (\sin\vartheta(s)+j\cos\vartheta(s))^{-1}.
\]
The two factors have unit norm, so
\(H_d^{-1}=\overline{H_d}\). Its radial values are
\(1,e^{id\theta}\), and it is one at \(\theta=0,2\pi\).
It is constant in the radial direction on the protected
endpoint collars. In the normal coordinate
\(Q=N_0+j\overline{N_1}\), the inverse real-coordinate map is
\((N_0,N_1)=(x_0+ix_1,x_2+ix_3)\) for
\(Q=x_0+ix_1+jx_2+(ij)x_3\). Put
\begin{equation}
\begin{aligned}
 t&=J,\qquad (l_0,l_1,l_2)=(2J(1-n),0,2J),\qquad r_i=l_i-t,\\
 \mathcal T_i(s,\theta)Q&=H_t(s,\theta)QH_{r_i}(s,\theta),\\
 \mathcal T_i(s,\theta)^{-1}Q&=H_t(s,\theta)^{-1}QH_{r_i}(s,\theta)^{-1}.
\end{aligned}
\label{iv:k67:eq:ordinary-contractions}
\end{equation}
At the second radial endpoint its two complex factors are
\((e^{il_i\theta},e^{i(2t-l_i)\theta})\), precisely the
three rows of \eqref{iv:k67:eq:ordinary-normal-loops}; at
the first endpoint they are both one. Quaternion multiplication
by unit factors is orthogonal, and its path from the identity
gives positive real determinant. This includes every integer
\(n\) and the entire retained value of \(J\).

On a curve tube set
\(s(|z|)=2\vartheta(|z|^2/(1+|z|^2))/\pi\) and use
\((z,Q)\mapsto(z,\mathcal T_i(s(|z|),\theta)Q)\), with
inverse \((z,Q)\mapsto(z,\mathcal T_i(s(|z|),\theta)^{-1}Q)\).
On the second collar the identity
\(D_{i,*}(0)K_i(0,\theta)=D_i(0,\theta)\) glues this to
the normal derivative of \(\mathcal V_*^{-1}\mathcal V_\theta\).
On the first collar it glues to the identity vertex map.
All three maps use those same two vertex maps; their curve
interiors are disjoint. This constructs the linearized ordinary
plumbing product \(\mathcal T_\theta\) and its inverse.

Here are the full germ maps, at the scope of
\hyperref[iv:k48:part:gluing]{the normal-rescaling construction}
of \cref{night:P3K.48}.
For every scalar-loop transition or vertex germ \(F_\theta\),
put \(R_\epsilon(z,N)=(z,\epsilon N)\) and
\[
 F_{\epsilon,\theta}=R_\epsilon^{-1}F_\theta R_\epsilon,
 \qquad F_{\epsilon,\theta}^{-1}
              =R_\epsilon^{-1}F_\theta^{-1}R_\epsilon
 \quad(\epsilon>0).
\]
At zero these extend to
\[
 (z,N)\longmapsto(f_\theta(z),M_\theta(z)N),\qquad
 (z',N')\longmapsto
 (f_\theta^{-1}(z'),M_\theta(f_\theta^{-1}(z'))^{-1}N'),
\]
where \(f_\theta\) and \(M_\theta\) are the actual
zero-section map and normal derivative. The smooth extension
follows by Taylor expansion in the normal coordinates, with
invertible linear term; compactness of the parameter circle
gives common local tubes. The full inverse-height functions
above are included in these germs.

For an explicit cutoff construction put
\(G_{\epsilon,\theta}=F_{\epsilon,\theta}F_{0,\theta}^{-1}\).
Its inverse is \(F_{0,\theta}F_{\epsilon,\theta}^{-1}\), and
\(G_{0,\theta}=1\). The velocity is
\(Y_{\epsilon,\theta}=(\partial_\epsilon G_{\epsilon,\theta})
G_{\epsilon,\theta}^{-1}\).
Choose a smaller closed collar whose whole
\(G_{\epsilon,\theta}\)-track lies in the common domain, and
a smooth cutoff equal to one on an open neighbourhood of that
track and supported in the larger collar. Integrating the
cutoff velocity from \(0\) to \(\epsilon\) gives
\(G_{\epsilon,\theta}\) on the smaller collar by uniqueness.
The reverse-time flow is its inverse. On the three disjoint
curve interiors use disjoint supports, and use the original
vertex maps on their protected collars. The original germs
intertwine the physical circle; their rescalings and invariant
cutoff velocities do so as well. They give the full
linearization maps \(\Lambda_\theta\) and inverse maps.
They are periodic with all parameter derivatives, since they
use the full periodic scalar-loop coefficients.

Consequently the scalar-loop ordinary product and inverse are
\[
 P^\lambda_\theta
   =\Lambda_*^{-1}\mathcal T_\theta\Lambda_\theta,
 \qquad (P^\lambda_\theta)^{-1}
   =\Lambda_\theta^{-1}\mathcal T_\theta^{-1}\Lambda_*.
\]
They are the identity at the initial parameter and have the
same full germ at both endpoints. Every metric and boundary
function is transported by its displayed inverse; thus these
maps specify the entire rounded plumbing and its collars.
Their tangent maps are the full chain-rule composites,
including the derivatives of the source-unit functions.
The flows preserve orientation, and the two complex vertex
maps and the oriented normal maps give the same orientation
on their overlaps.

For the metric sphere map of \hyperref[iv:k64:part:native-pairs]{the native-product paragraph} of \cref{night:P3K.64}, a vector
\(N\) on the unit sphere of the retained positive Hermitian
matrix \(H_z\) has unit quaternion coordinate
\[
 Q=\frac{N_0+j\overline{N_1}}{\sqrt{|N_0|^2+|N_1|^2}}.
\]
Given a unit quaternion, recover its complex vector \(v_Q\)
by the inverse coordinate formula above and set
\(N=v_Q/\sqrt{v_Q^*H_zv_Q}\). These are inverse sphere
maps. An invertible real normal operator \(B\) then acts
by \(Q\mapsto BQ/\|BQ\|\), with inverse
\(Q'\mapsto B^{-1}Q'/\|B^{-1}Q'\|\). Positive homogeneity
verifies both composites, retaining the original metric.

The actual ordinary product on the doubled shorter family is
\[
 O_\theta=P^\lambda_\theta\mathcal C_\theta,
 \qquad O_\theta^{-1}
       =\mathcal C_\theta^{-1}(P^\lambda_\theta)^{-1}.
\]
Let \(D_\theta^\lambda\) be the full current domain of
\(P^\lambda_\theta\). The domain of \(O_\theta\) is
\(\mathcal C_\theta^{-1}(D_\theta^\lambda)\), with the
same reference image. A domain function \(r_\theta^\lambda\)
becomes \(r_\theta^\lambda\circ\mathcal C_\theta\);
its inverse relation recovers the original domain.
To compare it with a native star, let
\(\phi^N_{i,\theta}\) be that star's full coordinate map to
its standard two-chart model from
\cref{iv:k67:part:native-stars}, with its displayed inverse.
Set
\[
 N^\lambda_{i,\theta}=(\phi^N_{i,*})^{-1}\phi^N_{i,\theta},
 \quad (N^\lambda_{i,\theta})^{-1}
      =(\phi^N_{i,\theta})^{-1}\phi^N_{i,*},
 \quad N_{i,\theta}=N^\lambda_{i,\theta}\mathcal C_\theta.
\]
Thus \(N_{i,\theta}^{-1}=\mathcal C_\theta^{-1}
(N^\lambda_{i,\theta})^{-1}\). The complete ordinary-to-native
comparison and its inverse are the exact cancellations
\[
 O_\theta N_{i,\theta}^{-1}
       =P^\lambda_\theta(N^\lambda_{i,\theta})^{-1},\qquad
 N_{i,\theta}O_\theta^{-1}
       =N^\lambda_{i,\theta}(P^\lambda_\theta)^{-1}.
\]
Every source coefficient remains in both actual products.
The full product squares give their middle and terminal seam
maps; \(P^\lambda_\theta\) is periodic on the double circle,
so they close under the original two-step endpoint, including
its source, physical-line and cap arrows. The double cover,
its inverse sheet charts and the original punctured domains
are those in the first item.

The same cancellation gives the transported physical action:
\[
 O_\theta\delta_\phi O_\theta^{-1}
 =P^\lambda_\theta\delta_\phi(P^\lambda_\theta)^{-1},
\]
because \(\mathcal C_\theta\delta_\phi
=\delta_\phi\mathcal C_\theta\) as full maps.
Their full tangent squares follow by differentiation; no
coefficient derivative is discarded. For example,
\[
 dO_\theta=dP^\lambda_\theta|_{\mathcal C_\theta x}\,d\mathcal C_\theta|_x,
 \quad
 \partial_\theta O_\theta
 =\partial_\theta P^\lambda_\theta|_{\mathcal C_\theta x}
  +dP^\lambda_\theta|_{\mathcal C_\theta x}\,
                            \partial_\theta\mathcal C_\theta(x).
\]
Differentiating the inverse product verifies the reciprocal
maps, including these mixed parameter terms.

In the linearized reference normal chart put
\(U_H(z)=(1+jz)/\sqrt{1+|z|^2}\), with inverse
\((1-jz)/\sqrt{1+|z|^2}\), and \(q_H=U_H(z)Q\).
Thus \(U_H=U\) in \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64}.
The source-coordinate weights and normal differences are
\(w=(0,1,-1)\) and \(d=(-2,-1,-1)\).
The normal physical map and inverse are
\(R_i(\phi)Q=e^{-iw_i\phi/2}Qe^{id_i\phi/2}\) and
\(R_i(-\phi)\), over \(z_i(\phi)=e^{iw_i\phi}z\).
The full transported linear operator and inverse are
\[
 \mathcal A_i(\phi)
 =U_H(z_i(\phi))\mathcal T_iR_i(\phi)\mathcal T_i^{-1}U_H(z)^{-1},
 \quad
 \mathcal A_i(\phi)^{-1}
 =U_H(z)\mathcal T_iR_i(-\phi)\mathcal T_i^{-1}U_H(z_i(\phi))^{-1}.
\]
The second arrow lies over the inverse base rotation.
Conjugating by the full germ maps and using the metric
sphere maps above gives the actual physical action.
At either vertex the product maps are the original complex
unit maps, which commute with the physical circle. Hence
their vertex orbit maps are independent of \(\theta\).
Their full coordinate and stable-frame maps extend over
the vertex normal four-disc and the curve annulus, using
the same vertex germs, normal maps and flow derivatives.
The same full seam squares identify these frame extensions
on the parameter circle. The annulus times the normal disc
and parameter circle retracts to a two-torus, so its third
cohomology vanishes. These extensions supply the
vertex-frame comparison in the trace calculation that follows.

\item\label{iv:k67:part:trace-pairs}
We compute the relative returns in the full products just constructed.
Keep \(\theta\in[0,2\pi]\),
\(\lambda=\lambda_*e^{2iJ\theta}\), and the physical angle \(\phi\).
The two product maps and their inverses on the current native star are
\[
 O_\theta=P^\lambda_\theta\mathcal C_\theta,
 \quad O_\theta^{-1}=\mathcal C_\theta^{-1}(P^\lambda_\theta)^{-1},
 \qquad
 N_{i,\theta}=N^\lambda_{i,\theta}\mathcal C_\theta,
 \quad N_{i,\theta}^{-1}
       =\mathcal C_\theta^{-1}(N^\lambda_{i,\theta})^{-1}.
\]
Their domains are the inverse images under \(\mathcal C_\theta\)
of the full scalar-loop domains in
\cref{iv:k67:part:ordinary-product}. Hence the actual boundary
comparison, its inverse and the transported physical action are
\[
 \Gamma_{i,\theta}=O_\theta N_{i,\theta}^{-1}
       =P^\lambda_\theta(N^\lambda_{i,\theta})^{-1},\qquad
 \Gamma_{i,\theta}^{-1}
       =N^\lambda_{i,\theta}(P^\lambda_\theta)^{-1},
\]
\[
 O_\theta\delta_\phi O_\theta^{-1}
       =P^\lambda_\theta\delta_\phi(P^\lambda_\theta)^{-1}.
\]
The last identity uses the proved full equality
\(\mathcal C_\theta\delta_\phi=\delta_\phi\mathcal C_\theta\).
Differentiating these identities gives the tangent comparisons,
including the source-unit and parameter derivatives. The full
bounded source map remains a factor of both actual products.
The chronological and product squares in
\cref{iv:k67:part:closed-product} identify their two seams,
with the original physical-line, dual and finite-cap maps.

Put \(r_i=l_i-J\), with \(l_i\) as in
\eqref{iv:k67:eq:ordinary-contractions}. The source and normal
weights are \(w=(0,1,-1)\), \(d=(-2,-1,-1)\).
In the full ordinary product the linearized physical operator is
\[
 \mathcal A_i(\phi)
 =U_H(e^{iw_i\phi}z)\mathcal T_iR_i(\phi)
                     \mathcal T_i^{-1}U_H(z)^{-1},
 \qquad R_i(\phi)Q=e^{-iw_i\phi/2}Qe^{id_i\phi/2}.
\]
Its inverse, over the inverse base rotation, is
\(U_H(z)\mathcal T_iR_i(-\phi)\mathcal T_i^{-1}
U_H(e^{iw_i\phi}z)^{-1}\). The full germ and sphere maps,
with their recovered-height and metric inverses, are those of
\cref{iv:k67:part:ordinary-product}. This gives the exact
dictionary to \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64}:
\((\varphi_\theta,U,T_i)=(\psi_\theta,U_H,\mathcal T_i)\),
with the identical full \(\kappa_n,\alpha_n,g_n,\eta_n\),
on the stated full parameter and collar domains.

Apply the axis calculation of \hyperref[iv:k64:part:ordinary-trace]{the doubled ordinary-product paragraph} of \cref{night:P3K.64}.
Orient the positive real curve path \(z=\tan\chi\) by
increasing \(\chi\), and use path--parameter--physical-circle order.
The axis maps \(H_JiH_J^{-1}\) and
\(H_{r_i}^{-1}iH_{r_i}\) have degrees \(-J,r_i\).
At a regular inverse image of \(-i\), their derivative columns
in its positive tangent basis \((k,j)\) are respectively
\((4\vartheta'k,-Jj)\) and
\((-4\vartheta'k,-r_i j)\). Counting these preimages gives
the displayed degrees for positive and negative integers;
the zero-index map is constant. Conjugation by \(U_H\)
preserves the degree through
\(U_a=\cos(a\chi)+j\sin(a\chi)\), \(0\le a\le1\),
whose radial endpoints are parameter independent.

For an axis of degree \(e\) and an integer \(c\), the
normalized quaternion volume of
\(\exp(c\phi\,\mathrm{axis}/2)\) is \(ce\): its integral is
\[
 \frac{4\pi e(c/2)}{2\pi^2}
           \int_0^{2\pi}\sin^2(c\phi/2)\,d\phi,
\]
with value zero at \(c=0\). The identity
\(U_H(e^{iw\phi}z)=e^{-iw\phi/2}U_H(z)e^{iw\phi/2}\)
therefore factors the orbit of \(q_H=1\) into four factors
whose axis degrees are \(0,0,-J,r_i\) and angle
coefficients \(-w_i,w_i,-w_i,d_i\).
The Maurer product formula of \cref{iv:k48:eq:OP.21}
has zero boundary terms on the radial and constant central-sign
angle faces; its two periodic parameter faces cancel.
The orbit degree is \(I_i=Jw_i+d_i r_i\).

For the stable derivative use the closed lifts to the covering
group of \(GL^+_7(\mathbb R)\) in
\hyperref[iv:k52:part:derivative-prism]{the derivative-prism paragraph} of \cref{night:P3K.52}. If \(P_a\) is the
actual ordinary transport, \(F=P_1\), and
\(a_a=P_a^{-1}\delta_aP_a\), its full framed derivatives obey
\[
 d_1(\phi,p)=c_F(a_1(\phi)p)^{-1}d_0(\phi,Fp)c_F(p),
 \qquad
 d_0(\phi,Fp)=c_F(a_1(\phi)p)d_1(\phi,p)c_F(p)^{-1}.
\]
The lifts start at one. At either nonfixed curve the source
Spin endpoint cancels the two normal half-angle endpoints;
equivalently the actual vertex weights have sum zero.
Thus the lifted physical loop closes on the entire exterior.
The full normal derivative has the triangular form
\[
 G_a=\begin{pmatrix}\mathcal B&0&0\\a\mathcal S&\mathcal N&0\\0&0&1\end{pmatrix},\qquad
 G_a^{-1}=\begin{pmatrix}\mathcal B^{-1}&0&0\\-a\mathcal N^{-1}\mathcal S\mathcal B^{-1}&\mathcal N^{-1}&0\\0&0&1\end{pmatrix},
 \quad 0\le a\le1.
\]
Here \(\mathcal B\) is the base rotation, \(\mathcal N\) the full normal
operator and \(\mathcal S\) its source derivative applied to the
normal vector. Moving that vector to \(aQ\) gives the
displayed homotopy. Its faces and reciprocal germs agree
at both seams and have parameter-independent radial ends.
At \(a=0\) the blocks split. In the integral third-class
normalization of \cref{iv:k52:eq:ST.2}, left quaternion
multiplication contributes its degree and right multiplication
its negative; the base block has zero third form.
Consequently the stable degree is \(W_i=Jw_i-d_i r_i\).
Together these calculations give
\begin{equation}
 I=(-2J+4nJ,2J,-2J),\qquad W=(2J-4nJ,0,0).
 \label{iv:k67:eq:trace-degrees}
\end{equation}

We close these traces in the actual marked exterior.
Choose a generic normal section \(q_*\ne-1\), with both
normal coordinates nonzero at each end. The path
\(((1-a)+a q_*)/\|(1-a)+a q_*\|\) joins \(1\) to
\(q_*\) and keeps the radial endpoints parameter independent.
In the reference vertex link join endpoint coordinates
\(r_ke^{it_k}\), \(r'_ke^{it'_k}\) by
\[
 z_k(a)=\sqrt{(1-a)r_k^2+a(r'_k)^2}\,
                 e^{i((1-a)t_k+at'_k)}.
\]
All coordinates stay nonzero and their squared norms sum to
one. The inequalities complementary to the three axis tubes
are preserved by this convex combination. Interchanging the
endpoint data gives the inverse oriented path.
The full vertex maps commute with the physical circle, so
their traces are independent of \(\theta\). Fill each edge
endpoint torus by \(D^2_\theta\times S^1_\phi\), with the
map constant in the disc variable; these caps have rank at
most one. The vertex traces factor through a two-dimensional
space. Their third classes are therefore zero. The entire
reference frame comparison extends over the curve annulus
times its normal four-disc and over the vertex balls, as
constructed in \cref{iv:k67:part:ordinary-product}.
The annulus times that disc and the parameter circle has zero
third cohomology;
the zero-section retraction carries any capped trace to
rank at most two. Thus the coordinate-to-ambient frame
comparison contributes zero to these trace integrals.
This retains its full matrix, including its determinant.

Use the positive normal meridians \(\mu_i\) and integral
relative duals \(D_i^\vee\) of
\hyperref[iv:k29:part:duality]{the relative-duality paragraph} of \cref{night:P3K.29}. The full native chart maps
and their reciprocals identify the three oriented spheres
and meridians with this marked exterior. In particular
\(H_1(E)=H_2(E)=0\), and its boundary meridians give
\(H_3(E)=\bigoplus_i\mathbb Z\mu_i\).
For graph generators \(\gamma_j=a_j-a_0\) and
\(\partial x_j=\gamma_j\), the positive orbit operator
\(\Delta\) and action prism \(K\) satisfy
\[
 \partial\Delta=-\Delta\partial,\qquad
 \partial Kx=(\Delta_1-\Delta_0)x+K\partial x.
\]
The source rotations \(e^{i\phi}z\), \(e^{-i\phi}z\)
and these boundary signs give
\(\Delta x_1=D_1^\vee\), \(\Delta x_2=-D_2^\vee\).
Since \(F\) fixes the boundary, \(Fx_j-x_j\) bounds an
integral three-chain. The prism identity therefore gives
\(\operatorname{Var}(\Delta x_j)=[K\gamma_j]\), and the
closed derivative identity gives
\(\delta(\Delta x_j)=W_j-W_0\), exactly as in
\hyperref[iv:k51:part:relative-chains]{the graph-cycle paragraph} of \cref{night:P3K.51} and \cref{iv:k52:eq:ST.5}.
The endpoint caps above show
\([K\gamma_j]=I_j\mu_j-I_0\mu_0\). Hence
\[
 V_{11}=V_{22}=2J,\qquad
 \delta_1=-2J+4nJ,\quad \delta_2=2J-4nJ.
\]

The ambient-to-first-product frame comparison in
\hyperref[iv:k31:part:relative-pair]{the integral product-frame paragraph} of \cref{night:P3K.31} has third class one on
the positive meridian. Its full source-to-normal shear is
carried by
\[
 \begin{pmatrix}B_2&0\\aA(q_H)&L_{q_H}R_4\end{pmatrix},\qquad
 \begin{pmatrix}B_2^{-1}&0\\
 -aR_4^{-1}L_{q_H}^{-1}A(q_H)B_2^{-1}&R_4^{-1}L_{q_H}^{-1}\end{pmatrix}.
\]
These are inverse for every \(0\le a\le1\).
Here \(\det B_2=-1\), \(R_4=\operatorname{diag}(-1,1,1,1)\),
and \(A(q_H)\) is the normal component of
\(-u^{-1}(du)u^{-1}q_H\) in that supplying product map.
The two negative constant determinants give positive total
determinant. Thus the frame change subtracts \(V_{ii}\)
from the derivative pairing. The resulting coordinate map is
\[
 (m_i^{\rm ord},n_i^{\rm ord})
 =\left(-\frac{V_{ii}+\delta_i}{2},\frac{\delta_i-V_{ii}}2\right),
 \qquad (V_{ii},\delta_i)
       =(-m_i^{\rm ord}-n_i^{\rm ord},-m_i^{\rm ord}+n_i^{\rm ord}).
\]
The first map is integral on \(V_{ii}\equiv\delta_i\pmod2\),
which contains both computed rows. Substitution gives
\[
 C_1:\ (-2nJ,2J(n-1)),\qquad
 C_2:\ (2J(n-1),-2nJ)
\]
for the actual doubled ordinary products.

The native comparison of \hyperref[iv:k64:part:native-pairs]{the native-product paragraph} of \cref{night:P3K.64}
and its reciprocal, after linearization, are
\begin{equation}
 \begin{aligned}
 \Gamma^0_{i,\theta}(h,q_H)&=(h,L_\theta(h)q_H R_{i,\theta}(h)),\\
 (\Gamma^0_{i,\theta})^{-1}(h,q_H)
       &=(h,L_\theta(h)^{-1}q_H R_{i,\theta}(h)^{-1}),\\
 L_\theta&=U_HH_JU_H^{-1},\qquad R_{i,\theta}=H_{r_i}.
 \end{aligned}
 \label{iv:k67:eq:native-comparison}
\end{equation}
Here \(h=U_H iU_H^{-1}\) is the native Hopf sphere.
The full \(\Gamma_{i,\theta}\) at the start of this item
is joined to this map by the based periodic full-germ
homotopy in \cref{iv:k67:part:ordinary-product} and
\hyperref[iv:k64:part:native-pairs]{the native-product paragraph} of \cref{night:P3K.64}. Its inverse reverses all
the displayed product factors. In particular this is a
homotopy on the carried collars of the actual shorter
family, with every coefficient and both seam germs retained.

The left coefficient is smooth at both poles: its first
radial value is one, and at the second it is
\(\cos(J\theta)+h\sin(J\theta)\), with limiting value
\(e^{-iJ\theta}\). For
\(\omega=-\operatorname{tr}(g^{-1}dg)^3/(24\pi^2)\), put
\(a=U_H^{-1}dU_H\). The product identity gives
\[
 L^*\omega=\frac1{8\pi^2}d\left[
 \operatorname{tr}(a\wedge dH_JH_J^{-1})
 -\operatorname{tr}(H_J^{-1}aH_J\wedge a)
 -\operatorname{tr}(H_J^{-1}dH_J\wedge a)\right].
\]
The first radial boundary term is zero. At the second,
\(U_H=je^{i\psi}\), \(a=i\,d\psi\), and
\(H_J=e^{iJ\theta}\); the bracket is
\(-4J\,d\psi\wedge d\theta\).
The complex-curve-times-parameter integral is \(-2J\).
The Hopf map has derivatives \((-2k,-2j)\) at \(z=0\),
so its sphere orientation reverses that complex orientation.
Thus \(\deg_h L=2J\). The right coefficient depends only
on radial position and \(\theta\), so its third form is zero.

We give the inverse cylinder in the same marked exterior
\(D^3_y\times S^3_{q_H}\) as
\hyperref[iv:k50:part:inverse-cylinder]{the inverse-cylinder paragraph} of \cref{iv:correction:P3K.50} and \hyperref[iv:k64:part:native-cylinder]{the native-cylinder construction} of \cref{night:P3K.64}.
Put \(T=2\pi\). Prescribe the native connection on a
boundary collar \(\mathcal U\); its return \(\Phi_N\)
is the identity there. Take a radial cutoff \(\chi\)
supported in \(\mathcal U\), one on a smaller collar,
and zero near the centre. For \(h=y/|y|\), set
\[
 u_\theta=(\partial_\theta L_\theta^{-1})L_\theta,
 \qquad v_{i,\theta}=R_{i,\theta}(\partial_\theta R_{i,\theta}^{-1}),
 \qquad \widetilde u=\chi u,\quad\widetilde v_i=\chi v_i,
\]
extended by zero at the centre. The solutions of
\[
 \partial_\theta A=\widetilde u A,\qquad
 \partial_\theta B_i=B_i\widetilde v_i,\qquad A_0=B_{i,0}=1
\]
are unit quaternions and have inverses satisfying
\(\partial_\theta A^{-1}=-A^{-1}\widetilde u\),
\(\partial_\theta B_i^{-1}=-\widetilde v_iB_i^{-1}\).
On the side collar they are \(L^{-1},R_i^{-1}\).
Thus \(\psi^0_\theta(y,q_H)=(y,Aq_HB_i)\) has inverse
\((y,q'_H)\mapsto(y,A^{-1}q'_HB_i^{-1})\) and extends
by the same formula over \(D^3\times D^4\).
Periodicity and uniqueness give
\(A_{\theta+T}=A_\theta A_T\),
\(B_{i,\theta+T}=B_{i,T}B_{i,\theta}\), and consequently
\(\psi^0_{\theta+T}=\psi^0_\theta\psi^0_T\).

For the full comparison let \(\Gamma_{s,\theta}\) be
the preceding collar homotopy, and set
\(Y_{s,\theta}=\partial_\theta\Gamma_{s,\theta}^{-1}
\circ\Gamma_{s,\theta}\). The angular global field is
\(W_{0,\theta}=(0,\widetilde u q_H+q_H\widetilde v_i)\).
Choose \(\chi_{\rm col}=1\) on the entire inverse-germ
track of a common smaller collar, supported where
\(W_0=Y_0\). Then
\[
 W_{s,\theta}=W_{0,\theta}
             +\chi_{\rm col}(Y_{s,\theta}-Y_{0,\theta})
\]
extends smoothly by zero. Its flow \(\Psi_{s,\theta}\)
has inverse the backward time-dependent flow and equals
\(\Gamma_{s,\theta}^{-1}\) on that collar. Compactness
of the parameter and homotopy intervals supplies the
common track and cutoff. All coefficients are periodic,
so \(\Psi_{s,\theta+T}=\Psi_{s,\theta}\Psi_{s,T}\).
The endpoints are identity collar germs. Hence
\(\Psi_{s,T}\) is a relative isotopy from the angular
endpoint to the actual \(\psi_T=\Psi_{1,T}\), including
all normal and parameter derivatives in the boundary maps.

Orient this cylinder by \(\Omega_{D^3}\wedge d\theta\).
Its side orientation is \(\Omega_{S^2}\wedge d\theta\)
and its top is \(-\Omega_{D^3}\). Stokes for the two
coefficient maps and quaternion inversion therefore gives
\(\deg A_T=-2J\), \(\deg B_{i,T}=0\).
The maps are one on a boundary collar. The positive quotient
identification \(D^3/S^2\to S^3\) is
\[
 y=rh\longmapsto-\cos(\pi r)-h\sin(\pi r),\qquad
 r=\pi^{-1}\arccos(-\operatorname{Re}Q),\quad
 h=-\operatorname{Im}Q/|\operatorname{Im}Q|,
\]
with the two poles interpreted as the centre and collapsed
boundary. As in
\hyperref[iv:k50:part:inverse-cylinder]{the inverse-cylinder paragraph} of \cref{iv:correction:P3K.50} and \hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23},
the degree is the isomorphism
\(\pi_3(S^3)\to H_3(S^3;\mathbb Z)\). It gives relative
homotopies from \(A_T\) to the marked coefficient
\(\zeta^{-2J}\) of \cref{iv:k23:eq:K23.5}, and from
\(B_{i,T}\) to one. Their fibre maps
\((y,q_H)\mapsto(y,A_s q_H B_s)\), with reciprocal
inverse, are relative isotopies. Write
\(\mathsf L(y,q_H)=(y,\zeta(y)q_H)\) and
\(\mathsf R(y,q_H)=(y,q_H\zeta(y))\), the two
generators of that equation, with reciprocal coefficient inverses.
Consequently
\([\psi_T]=\mathsf L^{-2J}\), with central coordinate zero.

The support lies where \(\Phi_N=1\), so \(\Phi_N\)
commutes with every \(\psi_\theta\). The actual transports
and their full seams are
\[
 P^O_\theta=P^N_\theta\psi_\theta,\qquad
 \Phi_O=\Phi_N\psi_T,\qquad
 P^O_{\theta+T}=P^O_\theta\Phi_O,
 \quad (P^O_{\theta+T})^{-1}=\Phi_O^{-1}(P^O_\theta)^{-1}.
\]
Their boundary identity is \(b^O_\theta P^O_\theta=1\).
This proves the free-coordinate map
\((m_N,n_N)\mapsto(m_N-2J,n_N)\), with inverse
\((m_O,n_O)\mapsto(m_O+2J,n_O)\).
The actual doubled native pairs are therefore
\begin{equation}
 C_1:\ (2J(1-n),2J(n-1)),\qquad
 C_2:\ (2nJ,-2nJ).
 \label{iv:k67:eq:native-double-pairs}
\end{equation}

Finally choose the native boundary product and its connection
on the actual single shorter family first. For its product
coordinate \(b_u\), the prescribed horizontal field is
\(\partial_u-(d_xb_u)^{-1}\partial_u b_u\).
Extend its vertical difference from any connection with
a collar cutoff; averaging over the physical circle retains
the prescribed equivariant boundary field. Its flow on the
compact exterior exists for the entire parameter circle,
and backward flow gives its inverse. Denote its return by
\(f_i\). Pull back this very connection to the double.
The two inverse sheet charts \(\Psi_j^{(2)}\) of
\cref{iv:k67:part:ordinary-product} and both identities
\eqref{iv:k67:eq:product-seams} identify the two native
boundary products. On each finite cap these are the full
\(\mathcal F_{i,j}=s_{i,j}L_i^{\varepsilon j}\) maps and
\(L_i^{-\varepsilon j}s_{i,j}^{-1}\) inverses of
\cref{iv:k67:part:closed-product}, with the complete cap norm
\(\mathcal F_{i,b}=h_0z^{Mn_i}B_\lambda^{-\varepsilon}\).
Its annular factor is precisely
\(\Phi_{i,v+1}\Phi_{i,v}^{-1}\) in the line coefficient.
The parameter derivative is \(du=d\theta/\pi\) on
either sheet. Hence this pulled-back transport is the
concatenation of the same single transport with itself,
with return \(f_i^2\). The comparison connection above
has the same complete native boundary field. Their vertical
difference vanishes there; affine interpolation and its
forward and backward flows give a relative endpoint isotopy.
Thus \eqref{iv:k67:eq:native-double-pairs} computes this
actual square, on the full original parameter domain,
for every \(n\in\mathbb Z\), both numerator signs and
every original finite character, also when \(b=1\).

The free-coordinate homomorphism of the marked relative
group in \hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23} sends a square
to twice its pair. Its quotient is \(\mathbb Z^2\),
with inverse coordinate assignment \((a,b)\mapsto
[\mathsf L^a\mathsf R^b]\) in that quotient.
Doubling has image \(2\mathbb Z^2\), and its inverse
on that image is \((2a,2b)\mapsto(a,b)\).
Applying that inverse to the computed double gives
\begin{equation}
 C_1:\ (J(1-n),J(n-1)),\qquad C_2:\ (nJ,-nJ).
 \label{iv:k67:eq:native-single-pairs}
\end{equation}
\par\medskip\noindent\textbf{The literal cover and its closed native products.}\enspace
\phantomsection\label{iv:k67:part:cover-products}
We compare the actual \(r\)-family products with the scalar
products of \hyperref[iv:k64:part:period-shear]{the vertical-shear paragraph} of \cref{night:P3K.64}, including their
source and cap arrows. Write \(v=v_0+\theta\) on one
\(r\)-turn, \(0\le\theta\le1\). Its scalar is
\(\lambda=\lambda_*e^{2\pi iM\theta}\), so its actual
winding in that supplying construction is \(M=bJ\), with
closing exponent \(e=\varepsilon\) and cut parameter \(\theta\).
The characters and their inverse are exactly
\[
 I_n(Z,V,q)=(Z,Z^{-n}V,q),\qquad
 I_n^{-1}(Z_n,V_n,q)=(Z_n,Z_n^nV_n,q),
 \qquad S_n=\begin{pmatrix}1&0\\-n&1\end{pmatrix}.
\]
Thus \(S_n\delta=\delta\). The periods and all four
coefficient functions agree with \eqref{iv:k64:eq:SV.2}
under the identical \(\kappa_n,\alpha_n,g_n,\eta_n\)
dictionary and its displayed inverse.

On the initial source disc the actual continued logarithms are
specified by the period coordinates already used above:
\[
 \log g=-2\pi i\Gamma,\qquad
 \log\beta=-2\pi i C,\qquad
 \log\upsilon=2\pi iW,\qquad
 \log\lambda=2\pi iMv.
\]
Their exponentials are precisely the complete supplying units.
The inverse dictionary divides these logarithms by the displayed
constants. In particular
\(\log\eta_n=2\pi i(Mv-C+n\Gamma)\).
These are the continued logarithms in the product of \cref{night:P3K.64}, with
the source branches fixed by this dictionary.
Put
\[
 E(v)=\Lambda\delta+\varepsilon\gamma
     =(\varepsilon\Gamma,W+\varepsilon C-\varepsilon Mv).
\]
The full bounded forward \(r\)-closing is
\(\mathcal F_b=h_0B_\lambda^{-\varepsilon}\).
Undoing the terminal period reindexing gives the ordinary
arrow of \cref{night:P3K.64} and its inverse
\[
 R_\varepsilon=B_\lambda^\varepsilon\mathcal F_b,
 \qquad R_\varepsilon^{-1}=\mathcal F_b^{-1}B_\lambda^{-\varepsilon}.
\]
On the torus these maps are
\((Z,V,q)\mapsto(Z,q^\varepsilon\upsilon V,q)\) and
its reciprocal, since
\(h_0=e^{2\pi i\Lambda}=q^\varepsilon e^{2\pi iW}\).
Reindexing back gives
\(I_n\mathcal F_b I_n^{-1}=\operatorname{Exp}(S_nE(v))\),
where \(\operatorname{Exp}\) multiplies the two characters
by the exponentials of \(2\pi i\) times their two entries.
Its inverse negates both entries at the same \(q\).

On root cap \(i\), write \(B_{\lambda,i}\) for its
original suspension lift. The full annular period square is
\(\phi_jB_\lambda=B_{\lambda,i}\phi_j\), with inverse
obtained from the same reciprocal maps. Use the actual full norm
\(\mathcal F_{i,b}=h_0z^{Mn_i}B_{\lambda,i}^{-\varepsilon}\)
from \cref{iv:k67:part:closed-product}. The corresponding
unreindexed cap arrow is
\(R_{{\rm cap},i}=B_{\lambda,i}^\varepsilon\mathcal F_{i,b}\),
with inverse
\(\mathcal F_{i,b}^{-1}B_{\lambda,i}^{-\varepsilon}\).
Writing \(\phi_0,\phi_1\) for the original full annular
maps, the previous square is exactly
\(\phi_1R_\varepsilon=R_{{\rm cap},i}\phi_0\).
Its inverse is
\(\phi_0^{-1}R_{{\rm cap},i}^{-1}=R_\varepsilon^{-1}\phi_1^{-1}\).
Define the global endpoint arrow
\(\widehat C_{64,1}=\mathcal F_b^{-1}\), whose cusp expression
is \(C_{64,1}=I_n\widehat C_{64,1}I_n^{-1}\).
The product overlaps and inverse overlaps of
\eqref{iv:k62:eq:c2-cap-square} therefore read
\[
 \widetilde\phi_0=\phi_0,\qquad
 \widetilde\phi_1=\phi_1B_\lambda^\varepsilon\widehat C_{64,1}^{-1},
 \qquad
 \widetilde\phi_1^{-1}=\widehat C_{64,1}B_\lambda^{-\varepsilon}\phi_1^{-1}.
\]
They retain \(z^{Mn_i}\), every root character and every
original coefficient. This identifies the exact supplying
source and cap family, before comparing its boundary products.

For the bounded origin \(\sigma\) of
\eqref{iv:k67:eq:cusp-origin}, the inverse cut map is
\[
 C_{67,\theta}=\operatorname{Exp}
       S_n\bigl(\sigma(v_0)-\sigma(v_0+\theta)\bigr).
\]
With the retained logarithms above, the cut map in \cref{iv:k64:eq:SV.4} is
\[
 C_{64,\theta}=\operatorname{Exp}
          \bigl(-\chi_{64}(\theta)S_nE(v_0+\theta)\bigr),
\]
where \(\chi_{64}\) is its actual endpoint-constant cutoff.
Since \(E(v_0+1)=E(v_0)-\varepsilon M\delta\) and
\(M\in\mathbb Z\), its endpoint is exactly the
\(C_{64,1}\) just specified. Each reciprocal map has the
negative exponent. The full
source coefficients in these formulas are evaluated at the
preserved height and parameter.

We give the parameter transport needed to compare these two
closed products with all endpoint derivatives. Choose the explicit
smooth traversal
\[
 a(t)=\begin{cases}e^{-1/t}&t>0,\\0&t\le0,\end{cases}
 \qquad
 \chi(\theta)=\frac{a(\theta-1/4)}
 {a(\theta-1/4)+a(3/4-\theta)}.
\]
Every derivative of \(a(t)\) for \(t>0\) is its exponential
times a polynomial in \(1/t\), and tends to zero as \(t\downarrow0\).
Thus the displayed traversal is smooth and constant on both
full endpoint quarter intervals. For each of the two actual families,
choose a circle-equivariant connection matching its full closed
native product on the marked cusp collars. If that product is
\(N_\theta\), its prescribed horizontal vector there is
\[
 \partial_\theta-(d_xN_\theta)^{-1}\partial_\theta N_\theta.
\]
The complete vertex and overlap squares give the same vector
on intersecting collars. Extend by a collar cutoff and average
over the physical circle. This keeps the prescribed field
and every source, line and cap coefficient on those collars.

Let \(F_{t,s}:X_s\to X_t\) denote its transport, with
inverse \(F_{s,t}\). The map from the original cut family
to its \(\chi\)-pullback and its inverse are
\[
 (x,\theta)\longmapsto(F_{\chi(\theta),\theta}x,\theta),
 \qquad
 (y,\theta)\longmapsto(F_{\theta,\chi(\theta)}y,\theta).
\]
More explicitly use the path
\(t_a=(1-a)\theta+a\chi(\theta)\), \(0\le a\le1\),
and integrate the chosen horizontal field with speed
\(\chi(\theta)-\theta\); reverse this path for the inverse.
The compact fibres and interval give the full flows.
At both parameter ends these maps are the identity; their
complete collar germs respect the original closing because
the connection and the native product respect that closing.
Thus they descend as smooth maps of the actual closed families,
including mixed spatial and parameter derivatives. On the
marked collars, uniqueness gives
\(N_{\chi(\theta)}F_{\chi(\theta),\theta}=N_\theta\).
This proves the comparison with the full pulled-back products.
All original source and root functions are evaluated at
\(v_0+t_a\) during the transport. The original covering
\(s\mapsto bs-j\) is unchanged; \(\chi\) is used only
in this auxiliary comparison of products.

On the \(\chi\)-family the exponent from \cref{iv:k64:eq:SV.4} has coefficient
\(\chi_{64}(\chi(\theta))\). Interpolate it to \(\chi(\theta)\)
by
\[
 c_a(\theta)=(1-a)\chi_{64}(\chi(\theta))+a\chi(\theta),
 \qquad
 C_{64,a}=\operatorname{Exp}(-c_a S_nE(v_0+\chi(\theta))).
\]
The difference of these complete logarithms is zero on both
full endpoint collars. The exact source comparison and its
inverse are \(K_a=C_{64,a}^{-1}C_{64,0}\) and
\(K_a^{-1}=C_{64,0}^{-1}C_{64,a}\), so
\(C_{64,a}K_a=C_{64,0}\).
The full vertex and native formulas
\cref{iv:k64:eq:SV.5,iv:k67:eq:native-cox} carry these arrows
and inverses across their overlaps and both small resolutions.
For the collar extension of \hyperref[iv:k48:part:gluing]{the plumbing-product gluing paragraph} of \cref{night:P3K.48}, use the field
\((\partial_aK_a)K_a^{-1}\) on its full moving collar,
cut off to one on its entire compact track and to zero
outside a larger collar. Its flow \(\Xi_{a,\theta}\) and backward flow extend
\(K_a\) and its inverse. The actual transports are carried by
\(P_{a,\theta}=\Xi_{a,\theta}P_{0,\theta}\), with inverse
\(P_{0,\theta}^{-1}\Xi_{a,\theta}^{-1}\).
All these fields vanish on the
full parameter-end collars. Hence this interpolation gives
an actual relative product comparison, retaining every full
unit and derivative, with the original endpoint return.
Name the resulting interpolation family and its inverse by
\[
 C_{64,a=1}^{\chi}(\theta)
   =\operatorname{Exp}(-\chi(\theta)S_nE(v_0+\chi(\theta))),\qquad
 (C_{64,a=1}^{\chi}(\theta))^{-1}
   =\operatorname{Exp}(\chi(\theta)S_nE(v_0+\chi(\theta))).
\]
At the parameter endpoint,
\(C_{64,a=1}^{\chi}(1)=C_{64,1}\), with the full endpoint
arrow and its inverse already specified above.

For a real variable \(t\), the bounded-origin formula gives
the exact difference
\begin{equation}\label{iv:k67:eq:cover-product-log}
 S_n\bigl(\sigma(v_0)-\sigma(v_0+t)+tE(v_0+t)\bigr)
            =-\frac{\varepsilon M}{2}t(t+1)\delta.
\end{equation}
Thus the full remaining comparison is the physical-circle map
\begin{equation}\label{iv:k67:eq:cover-product-gauge}
 g_\theta=e^{-\pi i\varepsilon M\chi(\theta)(\chi(\theta)+1)},
 \qquad G_\theta(p,V)=(p,g_\theta V),\qquad
 G_\theta^{-1}(p,V)=(p,g_\theta^{-1}V).
\end{equation}
It is defined on the complete source line quotient and all
caps, as the original physical circle action. Its full
continuous logarithm starts at zero and ends at
\(-2\pi i\varepsilon M\); the winding is \(-\varepsilon M\).
Both maps are identically the identity on the full endpoint
collars. For the unflattened expression the logarithmic
derivatives at zero and one would be
\(-\pi i\varepsilon M\) and \(-3\pi i\varepsilon M\).
The transport and endpoint-constant traversal above supply
the required smooth closed comparison, including those germs.

Evaluate \cref{iv:k67:part:native-stars} at \((A,D)=(1,g_\theta)\).
The full chart and line map fixes \(Z_n,q\)
and multiplies \(V_n\) by \(g_\theta\). On the two
vertex charts it is
\[
 (a,b,c)\mapsto(g_\theta^{-1}a,b,g_\theta c),\qquad
 (u,v,w)\mapsto(g_\theta u,g_\theta^{-1}v,w).
\]
The inverse uses every reciprocal multiplier. The native
\(C_1\) maps, in first and second charts, are
\[
 (z,N_0,N_1)\mapsto(g_\theta z,g_\theta^{-1}N_0,N_1),\qquad
 (z',N'_0,N'_1)\mapsto(g_\theta^{-1}z',N'_0,g_\theta N'_1).
\]
The native \(C_2\) maps are
\[
 (z,N_0,N_1)\mapsto(g_\theta^{-1}z,N_0,g_\theta N_1),\qquad
 (z',N'_0,N'_1)\mapsto(g_\theta z',g_\theta^{-1}N'_0,N'_1).
\]
Again their inverses are coordinatewise reciprocals at the
preserved height. The respective full Cox multipliers are
\[
 (1,g_\theta,g_\theta^{-1},1),\qquad
 (1,g_\theta^{-1},1,g_\theta).
\]
They commute with the auxiliary action and preserve both
stable loci; the reciprocal diagonals give the inverse on
both rulings. On the fixed \(C_0\) normal product the
map is \((h,q_H)\mapsto(h,q_Hg_\theta^{-1})\), with
inverse \((h,q_H)\mapsto(h,q_Hg_\theta)\). This extends
to \((y,q_H)\) on the whole replacement three-disc.

On every finite cap, the exact map is
\(\phi_iG_\theta\phi_i^{-1}\), with inverse
\(\phi_iG_\theta^{-1}\phi_i^{-1}\). The full annular
line coefficients cancel at the same recovered point,
so this is multiplication by the same physical phase.
It commutes with the original linearized root and suspension
maps, including their finite line characters. The associated
physical line coefficient is \(g_\theta\), its covariant
dual coefficient is \(g_\theta^{-1}\), and evaluation
is preserved. The full derivative and inverse derivative on
the parameter family are
\[
 (\xi,a)\mapsto(dG_\theta\xi+a\partial_\theta G_\theta,a),
 \qquad
 (\eta,a)\mapsto(dG_\theta^{-1}\eta
                       +a\partial_\theta G_\theta^{-1},a).
\]
Their two compositions follow by differentiating
\(G_\theta^{-1}G_\theta=1\). Thus the comparison keeps
every normal and parameter derivative of the original products.

Let \(N_i^\lambda\) be their common full unclosed native
map. Equation \eqref{iv:k67:eq:cover-product-log} gives
\[
 N_{i,67}^\chi
   =N_i^{\lambda(\chi)}C_{67}^\chi
   =N_i^{\lambda(\chi)}C_{64,a=1}^{\chi}(\theta)G_\theta
   =N_{i,64}^{\chi,a=1}G_\theta.
\]
The inverse identity reverses these arrows. A reference
truncated domain therefore has source domains related by
\(D_{i,67}=G_\theta^{-1}(D_{i,64})\); its full defining
function is composed with that inverse. For an actual compatible
transport for \cref{night:P3K.64}, set
\[
 P_{67,\theta}=G_\theta^{-1}P_{64,\theta},\qquad
 P_{67,\theta}^{-1}=P_{64,\theta}^{-1}G_\theta.
\]
Then \(N_{i,67}^\chi P_{67,\theta}=1\) on the whole
marked collar, so these are the actual compatible transports for \cref{night:P3K.67}.
The map is the identity on both full
end collars, so the initial and terminal identifications are
the original ones. Its nonzero integer winding remains in
the displayed global map throughout the comparison.

The chronological sheets and both product squares of
\cref{iv:k67:part:closed-product} identify this \(r\)-family
with the literal \(b\)-fold pullback of the shorter native
family. Their full cap norm is the one retained above.
Pulling back an actual compatible connection makes the
covered return the \(b\)-fold composite of the single
return, with each sheet and seam identified by those full
maps. Interpolating two such connections by their vertical
difference while fixing the boundary gives a relative
isotopy of the endpoint maps, as in
\cref{iv:k67:part:trace-pairs}.
The identified native products of \cref{night:P3K.64} give the
covered free pairs, by \eqref{iv:k64:eq:SV.13},
\[
 C_1:\ (M(1-n),M(n-1)),\qquad C_2:\ (nM,-nM).
\]
In the same marked free quotient the covering homomorphism
and its inverse on its image are
\[
 \mathbb Z^2\longrightarrow b\mathbb Z^2,\quad
 (a,c)\longmapsto(ba,bc),\qquad
 (ba,bc)\longmapsto(a,c).
\]
The inverse coordinate map is represented by the marked
class of \(\mathsf L^a\mathsf R^c\) from the preceding
trace construction. Applying this actual inverse with
\(M=bJ\) recovers exactly
\eqref{iv:k67:eq:native-single-pairs}. Every integer fan,
both norm signs, all source and finite-cap units, the entire
original punctured parameter domain and \(b=1\) are retained.
The calculation takes place in this specified free quotient;
no inverse to multiplication on the central sphere coordinate
is used.

\item\label{iv:k67:part:flop-recurrence}
Use the full native Cox maps \eqref{iv:k67:eq:native-cox}
on the two nonfixed stars. With their actual cut coefficients
\(A(q,\theta),D(q,\theta)\), the two multipliers of
\(\operatorname{Exp}(S_n(\sigma(v)-\sigma(v+\theta)))\)
in \eqref{iv:k67:eq:cut-product}, these maps and inverses are
\[
\begin{aligned}
 \Psi_1(a_0,a_1,c_0,c_1)&=(a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
 \Psi_1^{-1}(a_0',a_1',c_0',c_1')
     &=(a_0',D^{-1}a_1',ADc_0',A^{-1}c_1'),\\
 \Psi_2(a_0,a_1,c_0,c_1)&=(a_0,(AD)^{-1}a_1,Ac_0,Dc_1),\\
 \Psi_2^{-1}(a_0',a_1',c_0',c_1')
     &=(a_0',ADa_1',A^{-1}c_0',D^{-1}c_1').
\end{aligned}
\]
Their coefficient products are one, so every inverse evaluates
the full units at the same height \(q=a_0a_1c_0c_1\).
These are the maps of \cref{iv:k64:eq:SV.14} at the actual cut multipliers,
with the continued logarithms and complete parameter-end germs
specified by \eqref{iv:k67:eq:cut-product}.

Here are the maps on both resolutions. For any of these
full rows \((\alpha_0,\alpha_1,\gamma_0,\gamma_1)\),
the charts and their inverse representatives are
\[
\begin{aligned}
 a_j\ne0:&\quad(z,N_0,N_1)=(a_{1-j}/a_j,a_jc_0,a_jc_1),
       &&(a_j,a_{1-j},c_0,c_1)=(1,z,N_0,N_1),\\
 c_j\ne0:&\quad(\zeta,M_0,M_1)=(c_{1-j}/c_j,c_ja_0,c_ja_1),
       &&(c_j,c_{1-j},a_0,a_1)=(1,\zeta,M_0,M_1).
\end{aligned}
\]
The representatives use auxiliary rescaling by \(a_j^{-1}\)
and \(c_j\), respectively, with their reciprocal inverses.
The row acts in these charts by
\[
 (z,N_k)\mapsto
    ((\alpha_{1-j}/\alpha_j)z,\alpha_j\gamma_kN_k),\qquad
 (\zeta,M_k)\mapsto
    ((\gamma_{1-j}/\gamma_j)\zeta,\gamma_j\alpha_kM_k).
\]
The inverse rows divide by precisely the same recovered
coefficients. They give the same map of the rank-one matrix
\((a_jc_k)\), and carry all quotient overlaps in both directions.

For the moment faces \(\pm t_0\), \(t_0>0\), put
\(s_a=|a|^2\), \(s_c=|c|^2\) after the full row. The
positive auxiliary rescalings \((a,c)\mapsto(\rho a,\rho^{-1}c)\)
are
\[
 \rho_+^2=\frac{t_0+\sqrt{t_0^2+4s_as_c}}{2s_a},\qquad
 \rho_-^2=\frac{2s_c}{t_0+\sqrt{t_0^2+4s_as_c}}.
\]
Their respective domains are \(s_a>0,s_c\ge0\) and
\(s_c>0,s_a\ge0\), including the zero sections.
They solve \(\rho^2s_a-\rho^{-2}s_c=\pm t_0\).
The derivative in the positive variable \(\rho^2\) is
\(s_a+s_c\rho^{-4}>0\), so each orbit has its unique
representative on the specified face. Applying the reciprocal
full row and then this unique rescaling to the original face
gives the inverse face map.

Write these full resolution maps as \(\Psi_{i,\pm}\).
For the retained radial defining function and Hermitian metric
use the actual transported data
\[
 r_\Psi=r_0\circ\Psi_{i,\pm}^{-1},\qquad
 g_\Psi=(\Psi_{i,\pm}^{-1})^*g_0.
\]
The boundary \(r_\Psi=1\) is the exact image of \(r_0=1\).
The derivative and its inverse are isometries for these metrics.
The full normal-germ comparison is the one in
\cref{iv:k62:eq:flop-transported-domain} and
\hyperref[iv:k48:part:gluing]{the plumbing-product gluing paragraph} of \cref{night:P3K.48}: with
\(R_\epsilon(z,N)=(z,\epsilon N)\), use
\(R_\epsilon^{-1}\Psi_{i,\pm}R_\epsilon\) and
\(R_\epsilon^{-1}\Psi_{i,\pm}^{-1}R_\epsilon\).
The arguments of the full coefficient functions are
\(\epsilon^2q\). At zero these maps have the zero-section
map and full normal derivative as their smooth limit.
Their forward velocity, cut off to one on the whole compact
collar track, and its backward flow restore the original full
germs. The same construction carries every parameter and
boundary collar with its inverse. All spatial coefficient
derivatives are therefore retained.

Apply \cref{iv:lemma:cox-hopf-action} to the reference common
Cox link \((S^3_a\times S^3_c)/S^1\), with \(|a|=|c|=1\).
Its ordered complex coordinates, auxiliary parameter and
oriented real basis are respectively
\((a_0,a_1,c_0,c_1)\), \(e^{i\phi}\) and \((1,i,j,ij)\)
here; each dictionary map and its inverse is the identity.
In these coordinates the resulting products are
\[
 u=a_0+ja_1,\qquad v=c_0+j\overline{c_1},\qquad
 h=uiu^{-1},\quad k_0=v^{-1}iv,\quad q_H=uv.
\]
The inverse real-coordinate dictionary is
\[
 (a_0,a_1,c_0,c_1)
 =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
The auxiliary action is
\((u,v)\mapsto(ue^{i\phi},e^{-i\phi}v)\).
The two products are \(P_+[u,v]=(h,q_H)\) and
\(P_-[u,v]=(k_0,q_H)\). Their complete inverse charts use
\[
 u_h=\frac{1-hi}{|1-hi|}\quad(h\ne-i),\qquad
 u_h=\frac{(1+hi)j}{|1+hi|}\quad(h\ne i).
\]
For \(P_+^{-1}\) take \(u=u_h,v=u_h^{-1}q_H\);
for \(P_-^{-1}\) take \(v=u_{k_0}^{-1},u=q_Hu_{k_0}\).
Then apply the real-coordinate inverse and take its auxiliary
orbit. These are precisely the supplying inverse charts under the
identity coordinate dictionary. Their overlap arrows and both
inverse composites are those of \cref{iv:cox:eq:hopf-inverses}.

The common-link map, its whole exterior extension and inverse
are consequently
\[
 \tau(h,q_H)=(q_H^{-1}h q_H,q_H),\qquad
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
Here \(y\in D^3\) and \(q_H\in S^3\). The full exterior derivative and its positive orientation
are supplied by \eqref{iv:cox:eq:exterior-map} in this same
ordered real basis. On the transported
links use \(P_\pm^\Psi=P_\pm\Psi_{i,\pm}^{-1}\),
with inverse \(\Psi_{i,\pm}P_\pm^{-1}\).
The actual boundary arrow is
\((P_-^\Psi)^{-1}\tau P_+^\Psi\), with inverse
\((P_+^\Psi)^{-1}\tau^{-1}P_-^\Psi\).
The Cox height is always recovered by the full inverse
coordinate map above.

Retain the unrestricted four-angle square. For continued
arguments \((\alpha_0,\alpha_1,\gamma_0,\gamma_1)\), put
\[
 p=e^{i(\alpha_0-\alpha_1)/2},\quad
 r=e^{i(\alpha_0+\alpha_1)/2},\quad
 s=e^{i(\gamma_0+\gamma_1)/2},\quad
 t=e^{i(\gamma_0-\gamma_1)/2},\quad
 \Theta=\alpha_0+\alpha_1+\gamma_0+\gamma_1.
\]
Direct expansion gives \(u'=pur\), \(v'=svt\), with
the reciprocal factors on the same sides for their inverses.
It follows that
\[
 h'=php^{-1},\qquad k_0'=t^{-1}k_0t,\qquad
 q_H'=p e^{h\Theta/2}q_Ht
      =p q_He^{k_0\Theta/2}t.
\]
The first inverse recovers \(h=p^{-1}h'p\), then
\(q_H=e^{-h\Theta/2}p^{-1}q_H't^{-1}\).
The second recovers \(k_0=tk_0't^{-1}\), then
\(q_H=p^{-1}q_H't^{-1}e^{-k_0\Theta/2}\).
These are the full maps of
\cref{iv:k62:eq:flop-four-weight-square}, with these angles
substituted. For the integer-weight action in
\cref{iv:lemma:cox-hopf-action}, the parameter dictionary is
\(\alpha_j=A_j\theta,\gamma_j=C_j\theta\), with the same
\(\theta\), weights and inverse coordinate dictionary.
Its factor dictionary is
\((a_\theta,d_\theta,e_\theta,b_\theta,S\theta)
=(p,r,s,t,\Theta)\); the reverse dictionary uses the same
equalities. The displayed spinor expansion proves the
formulas for the continued angles as well.
For an integer change in an angle branch, the two central
signs in its spinor product cancel. Thus the complete Cox
action and its inverse close with every derivative.
For a radial collar \(y=\rho h\), retain \(\rho\) and
use the unit \(h\) in the middle exponential. These maps
and their inverses therefore give the full collar square.
Every original source or parameter arrow is transported as
\(f^\Psi=\Psi_Vf\Psi_U^{-1}\), with inverse
\(\Psi_Uf^{-1}\Psi_V^{-1}\); the coefficients are evaluated
at the recovered source and target heights of those maps.

The reset of \cref{iv:lemma:cox-ordered-target-frame} is
\[
 F(q)=\mathbf k\overline q\mathbf k^{-1},\qquad
 G(y,q_H)=(F(y),F(q_H)),\qquad F^{-1}=F,\quad G^{-1}=G.
\]
It fixes the \(1,i,j\) coordinates and negates the
\(k\) coordinate. Its base and normal determinants are
both \(-1\), so it preserves their product orientation
and extends over \(D^3\times D^4\).
The identity \(F(ab)=F(b)F(a)\) gives the reset square
on the unit boundary:
\[
 y'=tyt^{-1},\qquad Q'=t e^{y\Theta/2}Qp,
       \quad (y,Q)=(F(k_0),F(q_H)).
\]
Its inverse first recovers \(y=t^{-1}y't\), then
\(Q=e^{-y\Theta/2}t^{-1}Q'p^{-1}\).
On the radial collar use \(h=y/|y|\) in the exponential,
with the radius retained, exactly as above.

We now identify the ordered target native Cox charts.
For the \(C_2\) flip and \(C_1\) flip, respectively, use
\begin{equation}\label{iv:k67:eq:flop-target-cox}
 \pi_2(a_0,a_1,c_0,c_1)=(c_0,c_1,a_1,a_0),\qquad
 \pi_1(a_0,a_1,c_0,c_1)=(c_1,c_0,a_0,a_1).
\end{equation}
Their inverses are
\((a_0',a_1',c_0',c_1')\mapsto(c_1',c_0',a_0',a_1')\)
and \((c_0',c_1',a_1',a_0')\), respectively.
Each preserves the height and inverts the auxiliary parameter.
The physical weights are carried as
\[
 (0,-1,0,1)\xrightarrow{\pi_2}(0,1,-1,0),\qquad
 (0,1,-1,0)\xrightarrow{\pi_1}(0,-1,0,1).
\]
For the full unit rows, \(\pi_2\Psi_2\) has multipliers
\((A,D,(AD)^{-1},1)\). Auxiliary rescaling by \(A^{-1}\)
gives \((1,D/A,D^{-1},A)=\Psi_1(A,D/A)\).
Similarly \(\pi_1\Psi_1\) has multipliers
\((A,(AD)^{-1},1,D)\), and the same rescaling gives
\((1,A^{-2}D^{-1},A,AD)=\Psi_2(A,AD)\).
The inverse auxiliary rescaling is \(A\), at the same
preserved full height. Indeed, for
\(\Delta=\sigma(v)-\sigma(v+\theta)\),
\(S_{n+1}\Delta=(\Delta_1,(S_n\Delta)_2-\Delta_1)\)
and
\(S_{n-1}\Delta=(\Delta_1,(S_n\Delta)_2+\Delta_1)\).
Exponentiating gives the full adjacent multiplier rows
\((A,D/A)\) and \((A,AD)\), including their continued
logarithms. The notation \(A_n\) continues to denote
the sphere class in the owning statement.

Apply \cref{iv:lemma:cox-ordered-target-frame} to these target charts. After \(T\) and \(G\), write
\(y=F(k_0)\), \(Q=F(uv)\).
For \(\pi_2\), the target spinors are
\(u'=F(v)\), \(v'=j\overline u\); hence their product
and Hopf base are \(Q'=-yQ\mathbf k\), \(h'=y\).
For \(\pi_1\), they are
\(u'=\overline vj\), \(v'=F(u)\); hence
\(Q'=\mathbf k yQ\), \(h'=\mathbf k^{-1}y\mathbf k\).

Choose a smooth real function \(\beta(\rho)\) equal to zero
near \(\rho=0\) and to \(\pi/2\) on a full boundary
collar. One explicit choice is \((\pi/2)\chi(\rho)\),
where \(\chi\) is the exponential cutoff constructed in
\cref{iv:k67:part:cover-products}. Set
\[
 a_\pm(y)=\cos\beta(|y|)
       \mathbin{\pm}\frac{y}{|y|}\sin\beta(|y|),
       \qquad a_\pm(0)=1,\quad a_\pm^{-1}=a_\mp.
\]
These are smooth unit quaternions, conjugation-equivariant,
and commute with every radial quaternion function of \(y\).
The entire exterior and normal-four-disc extensions are
\begin{equation}\label{iv:k67:eq:flop-target-frame}
 \mathcal R_2(y,Q)=(y,a_-(y)Q\mathbf k),\qquad
 \mathcal R_1(y,Q)=
       (\mathbf k^{-1}y\mathbf k,\mathbf k a_+(y)Q).
\end{equation}
Their inverses are
\[
 \mathcal R_2^{-1}(y,Q')=(y,a_+(y)Q'\mathbf k^{-1}),\qquad
 \mathcal R_1^{-1}(y',Q')=(y,a_-(y)\mathbf k^{-1}Q'),
       \quad y=\mathbf k y'\mathbf k^{-1}.
\]
Their base and normal diagonal derivative blocks have positive
determinant. They preserve both ball radii and extend over
\(D^3\times D^4\) with those same inverse formulas.
On the full boundary collar they are precisely the two target
Cox frame maps just computed, with every derivative.

The full four-angle target squares can now be checked directly.
For \(\pi_2\) the target factors are \((t,p^{-1})\),
and for \(\pi_1\) they are \((t^{-1},p)\), with the
same \(\Theta\). The identities
\(p\mathbf k=\mathbf k p^{-1}\) and
\(\mathbf k t=t^{-1}\mathbf k\), together with conjugation
equivariance of \(a_\pm\) and their commutation with the
unit base, give those squares and their inverse squares.
The full middle exponential remains present on the unit
boundary and radial collar. For the physical circle,
\(\Theta=0\), and the same equalities hold on the
entire \(D^3\) extension. Thus the complete actual
target normal and physical-line conventions are carried.

For the positive Cox radius use the nonidentity map
\[
 \mathcal N(\varrho,[a,c])=[a,\varrho c],\qquad
 \mathcal N^{-1}[a_*,c_*]=
 (|a_*||c_*|,[a_*/|a_*|,c_*/|c_*|]),\quad\varrho>0.
\]
Here \(a,c\) are unit vectors and the inverse domain is
\(a_*\ne0,c_*\ne0\) modulo the complex auxiliary action.
The product of norms is invariant; the normalized pair changes
only by the auxiliary phase. Both composites follow by the
auxiliary rescaling \(|a_*|^{-1}\).
For \(\pi_i=(J_2^e c,J_2^f a)\),
\(J_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
its image of \((a,\varrho c)\) is
\((\varrho J_2^e c,J_2^f a)\), which rescales by
\(\varrho^{-1}\) to \((J_2^e c,\varrho J_2^f a)\).
Thus it preserves \(\varrho\) and the height
\(\varrho^2a_0a_1c_0c_1\). The full \(\Psi_{i,\pm}\)
and transported metrics carry this comparison to the native collars.

Let \(H_i=\mathcal R_iGT\) on the native exterior.
Its inverse is \(T^{-1}G^{-1}\mathcal R_i^{-1}\).
On the unit links the full products are
\(\Phi_{i,\theta}=P_+\Psi_{i,+}^{-1}\) and the corresponding
ordered target \(\Phi'_{i,\theta}=P_+(\Psi'_{i,+})^{-1}\),
with inverses \(\Psi_{i,+}P_+^{-1}\) and
\(\Psi'_{i,+}P_+^{-1}\). The full positive-radius product is
\[
 \widehat\Phi_{i,\theta}
 =(1_{\mathbb R_{>0}}\times P_+)\mathcal N^{-1}\Psi_{i,+}^{-1},
 \qquad
 \widehat\Phi_{i,\theta}^{-1}
 =\Psi_{i,+}\mathcal N(1_{\mathbb R_{>0}}\times P_+^{-1}),
\]
with the same formulas for the ordered target. On the whole
product collar the intervening arrow retains \(\varrho\)
and uses the boundary restriction of \(H_i\), with that
same inverse restriction. The transported radial defining
functions above carry this collar to the native exterior
products. In those actual full exterior products the maps are
\[
 (\Phi'_{i,\theta})^{-1}H_i\Phi_{i,\theta},\qquad
 \Phi_{i,\theta}^{-1}H_i^{-1}\Phi'_{i,\theta}.
\]
Their full tangent maps are the derivatives of these two
composites, evaluated at the corresponding recovered points.
On every free physical-circle part the associated physical
line arrow in the displayed products is
\([x,z]\mapsto[H_i x,z]\), with inverse
\([x',z]\mapsto[H_i^{-1}x',z]\). The covariant dual uses
the same arrows on the base and the identity on the dual
fibre; their inverse coefficient maps preserve evaluation.
The Cox and auxiliary identities above show that these are
the actual target chart maps on the common link and its
full collar. They keep all coefficient functions and their
spatial and parameter derivatives. For a period translate
\(\gamma\), use \(\gamma\Psi\gamma^{-1}\), with inverse
\(\gamma\Psi^{-1}\gamma^{-1}\). The previously proved
trivial cell stabilizer makes these definitions agree on the
whole free star orbit. Every source, line, root and cap arrow
is carried by the displayed source and target coordinate
maps; adjacent arrows cancel in each composition.
Choose a compatible native connection on the common full
collar, carry it by these maps and patch it to the exterior
connection with an invariant cutoff. Reverse flow is its
inverse. The affine interpolation of two such connections
fixes the full collar and gives relative isotopic endpoint
returns. Consequently the actual positive native returns
are related by conjugation by \(H_i\), with that inverse,
as in \hyperref[iv:k62:part:flop-return]{the native-flop paragraph} of \cref{night:P3K.62} and \hyperref[iv:k64:part:flop-recurrence]{the Cox-flop recurrence paragraph} of \cref{night:P3K.64}.

For its relative action, apply
\eqref{iv:cox-target:eq:isotopies} with the identity dictionary
on \((y,Q)\), the same radial \(\beta\), and the marked
\(L,R,\mathcal C\) of \hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23}.
The inverse dictionary is the same. In particular the radial
coefficient is the radial function preceding \cref{iv:k23:eq:K23.5}
\[
 \zeta(y)=\cos\phi(|y|)-\sin\phi(|y|)\frac{y}{|y|},\qquad
 L(y,Q)=(y,\zeta(y)Q),\quad R(y,Q)=(y,Q\zeta(y)),
\]
with its original decreasing \(\phi\), boundary value one
and same-sided reciprocal generator inverses. The supplying
paths \(\mathcal R_{i,\eta}\), with their full inverses,
give the actual collar-relative conjugation isotopies on these
same products, including the positive supporting-disc map.
Thus \(\mathcal R_i\) has the identity action on every
marked relative coordinate here, with the same central orientation.

The conjugation and reset formulas are
\[
 T L^\mu R^\nu\mathcal C^sT^{-1}
      =L^{-\nu}R^{\mu+2\nu}\mathcal C^{s+\nu},\qquad
 GLG^{-1}=R,\quad GRG^{-1}=L.
\]
They are \cref{iv:k23:eq:K23.6,iv:k62:eq:SCN.29}, with
the identical ordered generators; the reset fixes the central
coordinate by its positive four-disc extension.
Consequently the actual flop map and its full inverse are
\[
 (\mu,\nu,s)\longmapsto(\mu+2\nu,-\nu,s+\nu),\qquad
 (\mu',\nu',s')\longmapsto(\mu'+2\nu',-\nu',s'+\nu').
\]
Here \(\mu,\nu\in\mathbb Z\) and \(s\in\mathbb Z/28\).
Both composites are the identity.
The two free generators extend over \(D^3\times D^4\),
and the central generator has physical class \(+1\) by
\cref{iv:k23:eq:K23.11,iv:k68:eq:PL.3}. Hence the central
coordinate of this actual relative return is its oriented
sphere class \(A_n\).

It remains to identify the target fan and its period arrows.
Put \(w=e_2\) and \(v_n=(1,n)\).
The \(C_2\) diagonal joins \(w\) to \(v_n\) in the
parallelogram \(0,w,v_n,v_n+w\). Its replacement joins
\(0\) to \(v_{n+1}=v_n+w\), with triangles
\(\{0,w,v_{n+1}\}\) and \(\{0,v_n,v_{n+1}\}\).
These give \(T_{n+1}\), using the period translate of
the second triangle; the new diagonal is its \(C_1\).
For \(C_1\), the quadrilateral has vertices
\(w,0,v_n,v_n-w\). Its new diagonal joins \(w\) to
\(v_n-w\), with direction \((1,n-2)\), giving
\(T_{n-1}\) and its new \(C_2\) diagonal.
All rays retain height one and both new pairs are unimodular.

The actual character maps follow from the target Cox orders.
For \(C_2\), the original characters are
\((Z_n,V_n)=(a_0c_0,a_0c_1)\); after \(\pi_2\) the
target \(C_1\) characters are
\[
 (Z_{n+1},V_{n+1})=(a_0c_0,c_1/c_0)
                  =(Z_n,Z_n^{-1}V_n).
\]
For \(C_1\), the original characters are
\((Z_n,V_n)=(a_0c_1,a_1/a_0)\); after \(\pi_1\),
the target \(C_2\) characters are
\[
 (Z_{n-1},V_{n-1})=(a_0c_1,a_1c_1)
                  =(Z_n,Z_nV_n).
\]
The two generic-torus maps are inverse, and the complete
Cox charts above extend each on its corresponding resolution.
For \(J_n=I_{n+1}I_n^{-1}\) the full period maps are
\[
 h_{n+1}=J_nh_nB_nJ_n^{-1},\qquad
 B_{n+1}=J_nB_nJ_n^{-1},
\]
with inverse
\(B_n=J_n^{-1}B_{n+1}J_n\) and
\(h_n=J_n^{-1}h_{n+1}B_{n+1}^{-1}J_n\).
The target word \(h_{n+1}^rB_{n+1}^s\) has old labels
\((r,r+s)\) after conjugation by \(J_n^{-1}\).
The inverse from old to target labels is \((r,t)\mapsto(r,t-r)\).
The full source/cap closing and their inverse squares are
carried by these same coordinate maps, including every
original annular unit and finite line character.

Apply the actual native pairs
\eqref{iv:k67:eq:native-single-pairs}.
For \(C_2\), \((nJ,-nJ)\) goes to \((-nJ,nJ)\),
the \(C_1\) pair on \(T_{n+1}\), and the central
increment is \(-nJ\). For \(C_1\),
\((J(1-n),J(n-1))\) goes to \((J(n-1),J(1-n))\),
the \(C_2\) pair on \(T_{n-1}\), and the increment
is \((n-1)J\). Thus
\begin{equation}\label{iv:k67:eq:flop-recurrence}
 A_{n+1}-A_n=-nJ,\qquad A_{n-1}-A_n=(n-1)J,
 \qquad A_n=A_0-J\frac{n(n-1)}2\quad\text{in }\mathbb Z/28.
\end{equation}
To obtain its last equality, the integer polynomial
\(Q(n)=n(n-1)/2\) satisfies \(Q(n+1)-Q(n)=n\).
One of the consecutive integers is even, so this quotient
is formed in \(\mathbb Z\). Hence \(A_n+JQ(n)\)
is constant on every adjacent edge of \(\mathbb Z\),
whose finite paths connect each positive or negative integer
to zero. Its value there is the actual reference class
\(A_0\). The two directed equations are inverse at
adjacent indices. This proves the owning formula
\eqref{iv:k67:eq:vertical-class} for every integer \(n\),
with both norm signs, every full source/root datum and the
original punctured parameter domains unchanged.

\item\label{iv:k67:part:index-cover}
Use the completed orbit mapping tori and their retained reference
frames from \cref{iv:k35:part:characteristics} of \cref{iv:correction:P3K.35}. Write
\(\mathcal P_r,\mathcal P_w\) for the seven-dimensional mapping
tori after the fixed-circle replacement, and
\(V_\tau=\mathcal P_\tau/S^1_\delta\), \(\tau=r,w\), for their
closed six-dimensional free-orbit quotients. The replacement
and physical-line orientations are those of
\hyperref[iv:k68:part:hopf-orientation]{the Hopf-orientation paragraph} and \hyperref[iv:k68:part:physical-transfer]{the physical-transfer paragraph} of \cref{night:P3K.68}.
We give the covering and its bundle maps on these complete spaces.

On an \(r\)-turn write \(v=v_0+s\), \(0\le s\le1\), and
on sheet \(j\) put \(u=bs-j\), \(j=0,\ldots,b-1\).
The full ordinary and finite-cap map and its inverse branch are
\[
 \Pi_j(x,s)
 =\bigl(\mathcal F_j(v_0+u/b)^{-1}x,u\bigr),\qquad
 \Pi_j^{-1}(y,u)
 =\bigl(\mathcal F_j(v_0+u/b)y,(j+u)/b\bigr).
\]
The chronological and product squares of
\cref{iv:k67:part:closed-product} identify each adjoining
collar and the last collar, with their inverse squares.
The \(b\)-fold norm is the original \(r\)-family gluing.
In particular, on a root cap it retains the complete coefficient
\(h_0z^{Mn_i}B_\lambda^{-\varepsilon}\), including its
annular factor and the original finite character.
Each \(\mathcal F_j\) commutes with the positive physical
circle by its full source-line and cap formulas. The scalar
values on the two sheets coincide: \(M s=J(u+j)\) and
\(Jj\in\mathbb Z\). Hence their full \(\kappa_n,\alpha_n,g_n,\eta_n\)
functions are evaluated at the same \(q,\lambda\).

For \(C_0\), apply \eqref{iv:k55:eq:GF.11} with
\((A_{11},A_{21})=(\kappa_n,\alpha_n)\). The native charts
are obtained from the complete \(F_0\) row:
\[
 (z,N_0,N_1)=(b_v,a_v,c_v),\qquad
 (z',N'_0,N'_1)=(\kappa_nw_v,\alpha_nv_v,
                         (\kappa_n\alpha_n)^{-1}u_v).
\]
Their inverses are \((a_v,b_v,c_v)=(N_0,z,N_1)\) and
\((u_v,v_v,w_v)=(\kappa_n\alpha_nN'_1,
\alpha_n^{-1}N'_0,\kappa_n^{-1}z')\), at the same height
\(q=z'N'_0N'_1\). Substitution gives
\(z'=z^{-1},N'_i=zN_i\), with inverse
\(z=(z')^{-1},N_i=z'N'_i\).
The full product multipliers and inverse multipliers are
\[
 (A,(AD)^{-1},D),\quad(A^{-1},D^{-1},AD),
 \qquad\text{and their coordinatewise reciprocals.}
\]
They obey the same two product identities of
\eqref{iv:k67:eq:product-seams}. The physical weights are
\((0,-1,1)\), so these maps preserve the positive physical
circle and its full normal action.

Apply these full native products before taking the reference
normal sphere \(N^*H_zN=1\). Its comparison with the unit
Cox link of \cref{iv:lemma:cox-hopf-action} is
\[
 \mathbf a=(1,z)/\sqrt{1+|z|^2},\qquad
 \mathbf c=N/\|N\|,\qquad
 r_N=\frac{\sqrt{1+|z|^2}}{\sqrt{\mathbf c^*H_z\mathbf c}}.
\]
Auxiliary rescaling by \(\sqrt{1+|z|^2}\) gives
\([\mathbf a,r_N\mathbf c]=[1,z,N_0,N_1]\), so the
positive radius retains the original normal vector and height.
The Hopf coordinates are
\[
 Q=\frac{N_0+j\overline{N_1}}{\sqrt{|N_0|^2+|N_1|^2}},\quad
 U_H(z)=\frac{1+jz}{\sqrt{1+|z|^2}},\quad
 h=U_HiU_H^{-1},\quad q_H=U_HQ.
\]
On \(h_i\ne-1\), the inverse in this source chart is
\(z=(-h_k-ih_j)/(1+h_i)\), \(Q=U_H^{-1}q_H\).
For \(Q=x_0+ix_1+jx_2+kx_3\), let
\(v_Q=(x_0+ix_1,x_2+ix_3)^t\) and recover the reference
metric vector by \(N=v_Q/\sqrt{v_Q^*H_zv_Q}\), where
\(H_z\) is the retained positive Hermitian normal metric.
In the second chart use
\(U'_H(z')=(z'+j)/\sqrt{1+|z'|^2}\).
On \(h_i\ne1\), its inverse is
\[
 z'=\frac{-h_k+ih_j}{1-h_i},\qquad Q'=(U'_H)^{-1}q_H,\qquad
 N'=\frac{v_{Q'}}{\sqrt{v_{Q'}^*H'_{z'}v_{Q'}}}.
\]
For \(z=|z|e^{i\psi}\), the relations
\(U'_H=U_He^{-i\psi}\), \(Q'=e^{i\psi}Q\) prove that
both charts give the same \((h,q_H)\). The metric relation
\(H'_{z'}=|z|^{-2}H_z\) gives the inverse chart relation
\(N'=zN\). Thus these are the complete marked
boundary products with the full units already applied.
The physical circle is \(q_H\mapsto q_He^{-i\phi}\),
with reciprocal inverse. It fixes \(h\) and extends by the
same formula over the replacement \(D^3_y\times S^3_{q_H}\).

In these boundary products the two closed-product identities
make \(\Pi_j\) the identity on \((h,q_H)\) and the map
\(s\mapsto u\) on the parameter. The fixed-circle replacement
uses the product \(D^3_y\times S^3_{q_H}\) attached along
\(S^2_h\times S^3_{q_H}\). Its covering chart and inverse are
therefore the actual extensions
\[
 (y,q_H,s)\longmapsto(y,q_H,bs-j),\qquad
 (y,q_H,u)\longmapsto(y,q_H,(j+u)/b).
\]
They commute with the same free physical circle on the entire
cap. The full native-product inverse carries these maps back
to the original boundary collars. Hence their overlaps with
\(\Pi_j\) are equal as full maps, with all parameter and
normal derivatives. This proves the completed covering
\(\Pi:\mathcal P_r\to\mathcal P_w\), with its inverse
branches on every ordinary, root and replacement chart.
The original punctured parameter domains and both norm signs
are retained. For \(b=1\) this is the one-sheet identity
cover in the original gluing charts.

Equivariance gives the quotient covering
\(\pi:V_r\to V_w\), \([p]\mapsto[\Pi(p)]\), with inverse
branches \([p']\mapsto[\Pi_j^{-1}(p')]\).
Let \(L_\tau\) be the associated physical nonzero-vector line,
with the identification \([p,z]\mapsto zp\) of
\hyperref[iv:k68:part:hopf-orientation]{the Hopf-orientation paragraph} of \cref{night:P3K.68}. The full line isomorphism
and its inverse on each branch are
\[
 L_r\longrightarrow\pi^*L_w,\quad[p,z]\longmapsto[\Pi(p),z],
 \qquad[p',z]\longmapsto[\Pi_j^{-1}(p'),z].
\]
Both respect \((p,z)\sim(e^{i\phi}p,e^{-i\phi}z)\).
In the original line frames their coefficient is the full
coefficient of \(\mathcal F_j^{-1}\), with reciprocal
inverse; on the finite cap it is the original
\(L_i^{-\varepsilon j}s_{i,j}^{-1}\) map.
The covariant dual has the reciprocal coefficient, by evaluation.
Thus these maps carry both physical and dual lines and every
original scalar gauge with the displayed characters.

The differential gives \(TV_r\simeq\pi^*TV_w\).
On an ordinary quotient chart, let \(F\) be the quotient map
induced by \(\mathcal F_j(v_0+u/b)\). Its full derivative
and inverse act as
\[
 (\xi,a)\longmapsto
 (dF^{-1}\xi+a\,\partial_vF^{-1},ba),\qquad
 (\eta,c)\longmapsto
 (dF\eta+(c/b)\partial_vF,c/b).
\]
The two identities follow by differentiating \(F^{-1}F=1\).
On the replacement quotient the matrices are
\(\operatorname{diag}(I_5,b)\) and
\(\operatorname{diag}(I_5,b^{-1})\).
They agree on the full collars already identified.
The original holomorphic maps preserve the fibre orientation
and the positive physical circle, while the parameter derivative
is \(b>0\). The cap maps have the same orientation.
Consequently \(\pi_*[V_r]=b[V_w]\).

We now identify the particular quotient return and its oriented
mapping torus used in \cref{the-marked-double-and-its-bordism} of \cref{night:P3F.22}.
We first construct the equivariant exterior product on the full
sphere domain of this theorem. For each of its whole-zero sources,
all prescribed root caps, order-one clutches and finite characters
remain those in \hyperref[iv:k32:part:topology]{the exterior-and-quotient paragraph} of \cref{night:P3K.32}. Its conclusion gives a smooth
six-sphere for every one of the present fans \(T_n\),
\(n\in\mathbb Z\). The exact \(C_0\) charts above give
an embedded fixed sphere \(F\), with normal transition
\(N'_i=zN_i\) and weights \((-1,+1)\).
For every prime \(p\), an invariant tubular exponential identifies
its local \(\mu_p\)-fixed set with \(F\). This is a whole
connected component and contributes two to the mod-\(p\) Betti
number. The Smith--Floyd inequality used in the first proof item
of \cref{night:P3K.15} bounds the total by the same two for
this six-sphere. Hence no other \(\mu_p\)-fixed point occurs.
Every nontrivial finite stabilizer contains such a subgroup;
a further circle-fixed point would also be \(\mu_p\)-fixed.
Thus the physical circle is free on the entire complement of
\(F\). This argument includes all of the original finite caps
and their characters.

Here are the orbit and bundle maps that this input supplies.
Write \(Z=X\setminus F\), and let \(W\) be the free
orbit complement truncated at the chosen fixed normal tube.
General position and the homotopy sequence of the free circle
bundle give \(\pi_1(Z)=\pi_1(W)=0\).
Alexander duality gives the integral cohomology of \(Z\)
in degrees zero and three, with the oriented normal \(S^3\)
a primitive three-class. On that link the quotient is exactly
the Hopf map of the displayed \(q_H\) coordinates. Its
Gysin integration takes the primitive three-class to the
primitive meridian two-class. The Gysin sequence therefore
gives \(H^2(W;\mathbb Z)=\mathbb Z\), with the meridian
restriction an isomorphism, and no other positive cohomology.
The normal product above trivializes the orbit tube. Its
boundary is \(S^2_h\times S^2_z\), where
\(z=q_H i q_H^{-1}\), and the physical line has degree
\(-1\) on the outward \(S^2_z\), with zero \(h\)-degree.
These statements use the same physical circle on both sides
of the Hopf map; no character is changed.

For \(Y=X/S^1_\delta=W\cup(F\times D^3)\), the integral
Mayer--Vietoris maps are the maps in the proof of
\cref{night:P3F.7} on these actual generators. The degree-two
matrix and its inverse, in the boundary order \((F,\text{meridian})\)
and target order \((W,\text{tube})\), are
\[
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The degree-zero map is \((1,-1)^t\); the top boundary
four-class gives the fundamental five-class. Thus \(Y\)
is an integral homology five-sphere, and van Kampen gives
\(\pi_1(Y)=0\). The smooth five-sphere and unknotted
\(S^2\) results applied in that proof identify this actual
orbit pair with \((S^5,S^2)\). Their hypotheses have now
been verified for every source and fan in the present statement.

Choose the resulting pair map \(\Psi\), with the target
\(S^5\) carrying its negative outward orientation, and the
fixed-sphere parameter \(h\) and the normal framing just
given. This relative choice is obtained by the ambient isotopy
of the parametrized unknotted sphere. The difference of its
oriented normal framings is a map \(S^2\to SO(3)\);
\(\pi_2(SO(3))=0\) supplies a homotopy to the prescribed
one. Extend this tubular isotopy by its collar-supported
velocity field; its backward flow is its inverse. The same
collar extension carries the full chosen normal boundary
product, including its positive metric and original unit maps.
Fix a spatial tube radius \(0<e<1\). On the actual boundary
this gives \(\Psi(h,z)=(\sqrt{1-e^2}\,h,e z)\).
On its full signed collar take the actual radial coordinate \(t\),
with \(|t|<\eta\) and \(0<e-\eta<e+\eta<1\). The complete
map and inverse, in \(S^5\subset\mathbb R^3\oplus\mathbb R^3\), are
\[
 \Psi(h,z,t)=\bigl(\sqrt{1-(e+t)^2}\,h,(e+t)z\bigr),
 \qquad
 (a,c)\longmapsto\left(\frac a{|a|},\frac c{|c|},|c|-e\right).
\]
Both denominators are nonzero on this collar. Its induced
\(D^3_y\times S^2_z\) coordinates and their inverse are
\[
 y=\sqrt{\frac{1-(e+t)^2}{1-e^2}}\,h,\quad z=z,
 \qquad h=\frac y{|y|},\quad
 t=\sqrt{1-(1-e^2)|y|^2}-e.
\]
The positive square roots give both inverse identities on the
whole collar, with their full radial derivatives. The source
collar here is the one transported by the complete native normal
maps above; the tubular isotopy carries its coordinate \(t\)
to this displayed coordinate. On the complementary standard
piece the base product and its inverse are
\[
 (a,c)\longmapsto\left(\frac a{\sqrt{1-e^2}},\frac c{|c|}\right),
 \qquad
 (y,z)\longmapsto
 \left(\sqrt{1-e^2}\,y,
       \sqrt{1-(1-e^2)|y|^2}\,z\right).
\]
Compose the first map with \(\Psi|_W\) to obtain
\(B:W\to D^3_y\times S^2_z\); its inverse is the
second displayed map followed by \(\Psi^{-1}\).
On the boundary these maps are exactly \((h,z)\) and
its inverse, with the prescribed collar maps.

Here is the complete orientation calculation for these arrows.
Write \(\zeta\) for the complex coordinate called \(z\) in
the fixed-curve charts, with inverse dictionary \(z=\zeta\).
At \(\zeta=0\), the map
\(h=U_H(\zeta)iU_H(\zeta)^{-1}\) takes
\((\partial_{\operatorname{Re}\zeta},\partial_{\operatorname{Im}\zeta})\)
to \((-2k,-2j)\). Its determinant in the outward tangent
basis \((j,k)\) is \(-4\), so the complex fixed-sphere
orientation is \(-\Omega_h\).
Write \(r=e+t\). The physical circle-first quotient orientation
in the original normal collar is
\[
 \Omega_F\wedge dr\wedge\Omega_z
             =-\Omega_h\wedge dr\wedge\Omega_z.
\]
Here and below an orientation is represented by a positive volume
form; each displayed sign is the sign of the actual coordinate
Jacobian. The embedding \((\sqrt{1-r^2}h,rz)\) pulls the
ordinary outward \(S^5\) volume back to
\(\sqrt{1-r^2}\,r^2\Omega_h\wedge dr\wedge\Omega_z\).
Its target therefore has the negative outward orientation as stated.
For the base product put \(R=|y|=\sqrt{(1-r^2)/(1-e^2)}\).
Then
\[
 \frac{dR}{dr}=-\frac{r}{(1-e^2)R}<0,\qquad
 \Omega_{D^3_y}\wedge\Omega_z
 =-\frac{Rr}{1-e^2}\,
          \Omega_h\wedge dr\wedge\Omega_z.
\]
Thus \(B\) preserves the actual quotient orientation.
For the positive physical angular connection \(\vartheta_\delta\),
with value one on \(\partial_\phi\), the Hopf calculation
of \hyperref[iv:k68:part:hopf-orientation]{the Hopf-orientation paragraph} of \cref{night:P3K.68} gives
\(\Omega_{S^3_{q_H}}=-\tfrac14\vartheta_\delta\wedge\Omega_z\)
for the unit round spheres. Consequently
\[
 \Omega_{D^3_y}\wedge\Omega_{S^3_{q_H}}
 =\tfrac14\vartheta_\delta\wedge
                     \Omega_{D^3_y}\wedge\Omega_z.
\]
The Hopf lift of \(B\) has exactly the original physical
six-dimensional orientation. These signs on the full collar
determine the signs of the connected global maps.

Apply the bundle and boundary-gauge construction in the last
proof item of \cref{night:P3F.7}. Let \(E\to W\) be the actual
free circle complement and
let \(H\to D^3\times S^2\) be the product Hopf bundle
\(D^3\times S^3_{q_H}\), with action
\(q_H\mapsto q_He^{-i\phi}\). The classes of \(E\)
and \(B^*H\) coincide: their meridian restrictions are the
same Hopf bundle just displayed, and that restriction is the
isomorphism on \(H^2(W;\mathbb Z)\).
The following construction gives an equivariant bundle map
and its inverse, including the entire exterior. On a good
cover \(U_i\) choose sections \(p_i\) of \(E\) and
sections \(s_i\) of \(H\) on \(B(U_i)\), with transitions
\(p_j(x)=p_i(x)\cdot t_{ij}(x)\) and
\(s_j(Bx)=s_i(Bx)\cdot u_{ij}(x)\).
Here the dot is the positive physical circle action. On the
full boundary collar choose the sections, their logarithms and
the partition of unity as pullbacks of boundary data under the
actual collar transports. Their extensions into the remaining
cover agree with these choices on a smaller collar.
Equality of the integral classes says that the integer
Cech two-cocycle of the ratios \(t_{ij}u_{ij}^{-1}\)
is a coboundary. Subtract its integer one-cochain from local
real logarithms to get a real cocycle \(\theta_{ij}\) with
\(e^{2\pi i\theta_{ij}}=t_{ij}u_{ij}^{-1}\) and
\(\theta_{ij}+\theta_{jk}=\theta_{ik}\).
For a subordinate partition of unity \(\rho_k\), set
\[
 v_i=-\sum_k\rho_k\theta_{ik},\qquad a_i=e^{2\pi i v_i}.
\]
Then \(v_j-v_i=\theta_{ij}\), so
\(a_i t_{ij}=u_{ij}a_j\). The formulas
\[
 \Phi_0(p_i(x)\cdot\zeta)=s_i(Bx)\cdot a_i(x)\zeta,
 \qquad
 \Phi_0^{-1}(s_i(Bx)\cdot\zeta)
                  =p_i(x)\cdot a_i(x)^{-1}\zeta
\]
agree on every overlap and compose to the identity. Thus
\(\Phi_0:E\to D^3_y\times S^3_{q_H}\) is a global
physical-circle equivariant diffeomorphism covering \(B\).

Its boundary map and the full prescribed normal Hopf map
cover the same \((h,z)\). Their quotient is therefore a
single gauge \(g:S^2\times S^2\to S^1\). Define it by
\(\Phi_0(p)=\Phi_{\partial}(p)\cdot g([p])\).
Since \(H^1(S^2\times S^2;\mathbb Z)=0\), choose its
real logarithm \(g=e^{2\pi i\ell}\). On a boundary
collar extend \(\ell\) constantly in the collar coordinate,
and choose a cutoff \(\beta\) equal to one on a smaller
full collar and zero outside the original collar. Multiplication
of \(\Phi_0\) by \(e^{-2\pi i\beta\ell}\) gives
\(\Phi_E\), now exactly \(\Phi_{\partial}\) on that
full collar. Its inverse multiplies by
\(e^{2\pi i\beta\ell}\) and then applies \(\Phi_0^{-1}\),
with the same recovered base point. All these maps commute
with the physical circle. In the original source coordinates
they include the full native product maps before the displayed
Hopf boundary coordinates and their reciprocals after the inverse.
We choose this map at the common initial fibre of the two cut
families and transport it by their actual equivariant connection.
No parameter value or original cap is removed.

The map \(\Phi_E\), together with the identity on the
replacement copy, is the required global equivariant product.
The replacement fibre consists of the exterior and replacement
copies of \(D^3_y\times S^3_{q_H}\), glued by the identity
in the full boundary coordinates above. Its map to the product
of the doubled three-disc and the Hopf sphere is, on its two halves,
\[
 (y,q_H)\longmapsto(H_\pm(y),q_H),\qquad
 H_\pm(y)=\left(\pm\cos\frac{\pi|y|}{2},
             \frac{\sin(\pi|y|/2)}{|y|}y\right).
\]
Use \(H_+\) on the exterior and \(H_-\) on the replacement.
The exterior has the positive \(D^3_y\) orientation just proved.
The identity boundary attachment gives the replacement copy its
negative \(D^3_y\) orientation. The derivatives of \(H_+\)
and \(H_-\) at their centres have orientation signs \(+1\)
and \(-1\), respectively, relative to outward \(S^3\).
Thus the displayed double map preserves orientation on both halves.
Its inverse carries those same oriented collars. Given \((a_0,a)\in S^3\),
its inverse chooses the half from the sign of \(a_0\) and uses
\[
 r=\frac2\pi\arccos|a_0|,\qquad y=r\frac a{|a|}.
\]
At \(r=0\) take \(y=0\); at the equator the two answers
are the common boundary point. In signed boundary collars
the cosine coordinate is odd and the sine coordinate is even,
so these formulas and their inverse give the smooth double map.
The original full tubular and normal maps precede this product;
their reciprocal maps follow its inverse. Thus the same map
uses the original source and cap frames.

The physical-line dictionary is
\[
 \widetilde\chi(y,q_H)=(u,y')=(q_H,\rho(H_\pm(y))),
 \qquad \rho(a_0,a)=(-a_0,a),\quad \rho^{-1}=\rho.
\]
Its inverse first applies \(\rho\) to \(y'\), then the
hemisphere inverse, retaining \(q_H=u\). The quotient map
\(\chi\) has first coordinate
\(z_+=-q_H i q_H^{-1}\) and second coordinate \(y'\).
This is the positive physical-line marking in
\hyperref[iv:k68:part:hopf-orientation]{the Hopf-orientation paragraph} of \cref{night:P3K.68}: \(M\) has degree
\(-1\) on the outward \(z=q_H i q_H^{-1}\) sphere,
so the antipodal coordinate \(z_+=-z\) gives degree \(+1\).
The accompanying reflection \(\rho\) has degree \(-1\)
on the other sphere. The two degree \(-1\) factor maps
and the even block interchange preserve the quotient fibre
orientation. The principal map \(\widetilde\chi\) commutes
with \(q_H\mapsto q_He^{-i\phi}\); the associated line
map sends \([p,c]\) to \([\widetilde\chi(p),c]\), and
its inverse uses \(\widetilde\chi^{-1}\). Thus its full
line coefficient and positive generator are specified.
The inverse of \(\chi\) is obtained by choosing any Hopf
lift of \(z_+\), applying this principal inverse and taking
its circle orbit. Changing the Hopf lift changes that point
by exactly the physical circle, so the inverse is well defined.

Choose an equivariant connection on the actual cut family,
equal to the closed native product near the fixed curve and
its replacement. Extend the prescribed horizontal field by
a collar cutoff and average over the physical circle.
Let \(P_s\) be its transport from the initial fibre, with
inverse the backward flow. Its closing is the original full
map \(C_\tau\) from the endpoint to the initial fibre, so
\(\Phi_\tau=C_\tau P_1\) is the positive return. The
two closing maps are explicitly
\(C_w=\mathcal F_1(v_0)^{-1}\) and
\(C_r=\mathcal F_b(v_0)^{-1}\), with the full inverse
source and root coefficients given above. The
completed return is the identity on the replacement half.
Under \(\widetilde\chi\), extend the equivariant return
on the exterior half by that identity. Its quotient is
\[
 f_\tau=\chi\,\overline\Phi_\tau\,\chi^{-1}:
                 S^2\times S^3\longrightarrow S^2\times S^3,
 \qquad
 f_\tau^{-1}=\chi\,\overline\Phi_\tau^{-1}\,\chi^{-1}.
\]
Here the bars denote the induced orbit maps; the principal
lift is the same formula with \(\widetilde\chi,\Phi_\tau\).
It carries the physical line, hence fixes its positive primitive
\(H^2\) generator. It preserves orientation. The perfect
integral \(H^2\times H^3\) pairing then makes it fix
\(H^3\) also. These are precisely the Torelli hypotheses
\(f_\tau\in I(S^2\times S^3)\) used in
\cref{night:P3F.8,night:P3F.22}.

The positive raw quotient \(V_\tau\) is identified with
\[
 T_{f_\tau}=(S^2\times S^3\times[0,1])/
                ((z,1)\sim(f_\tau(z),0))
\]
by the complete cut map
\([p,s]\mapsto[\chi(P_s^{-1}p),s]\), whose inverse is
\([z,s]\mapsto[P_s\chi^{-1}z,s]\). In this formula p
is an orbit in the cut fibre; the principal formula uses the
same equivariant transports before taking orbits. The equality
\(\Phi_\tau=C_\tau P_1\) verifies the seam directly.
The full line arrows use these principal maps with unchanged
associated scalar, and their inverses use the backward flow.
Their derivatives give the full tangent comparisons, including
every mixed parameter term.

Jin's mapping torus for this very first-to-second clutch is
\[
 J_{f_\tau}=(S^2\times S^3\times[0,1])/
                  ((z,0)\sim(f_\tau(z),1)).
\]
The actual comparison and inverse, in the preceding cut
coordinates, are
\[
 \mathcal R_\tau:T_{f_\tau}\longrightarrow J_{f_\tau},
 \quad[z,s]\longmapsto[z,1-s],\qquad
 \mathcal R_\tau^{-1}[z,t]=[z,1-t].
\]
They take the raw seam pair \((z,1),(f_\tau z,0)\)
to the required pair \((z,0),(f_\tau z,1)\). They
fix the middle fibre and have degree \(-1\), because the
full quotient derivative has parameter block \(-1\).
On the principal bundle the same map retains the physical
point and reverses its parameter. Its induced line arrow is
\([p,c,s]\mapsto[p,c,1-s]\), with the same inverse; it
preserves the physical character and all closing coefficients.
This is the full parameter and line map of
\cref{night:P3K.9}, with the orientation convention of
\cref{night:P3K.7}.

Put \(x_\tau=c_1(L_\tau)\) on the raw \(V_\tau\).
The previously constructed degree-\(b\) covering gives
\[
 k_\tau^+=\int_{V_\tau}x_\tau^3,\quad
 \ell_\tau^+=\int_{V_\tau}p_1(TV_\tau)x_\tau,\qquad
 k_r^+=bk_w^+,\quad\ell_r^+=b\ell_w^+.
\]
Transport the physical line to \(J_{f_\tau}\) by
\(\mathcal R_\tau\). Naturality and its degree \(-1\)
give the physical Jin numbers
\[
 k_\tau=\int_{J_{f_\tau}}c_1(M_J)^3=-k_\tau^+,\qquad
 \ell_\tau=\int_{J_{f_\tau}}p_1(TJ_{f_\tau})c_1(M_J)
                     =-\ell_\tau^+.
\]
Equivalently the induced Jin covering is
\(\mathcal R_w\pi\mathcal R_r^{-1}\), using the cut
identifications just given. Its inverse branches are
\(\mathcal R_r\pi_j^{-1}\mathcal R_w^{-1}\), and its
degree is \((-1)b(-1)=b\). On sheet j its parameter
formula is \(t_w=bt_r-(b-1-j)\), with inverse
\(t_r=(t_w+b-1-j)/b\). Thus the full original scalar
and cap formulas still use \(s=1-t_r\), \(u=1-t_w\).

Apply \cref{the-marked-double-and-its-bordism} of \cref{night:P3F.22} with
\(f=f_\tau\), \(K=S^2_{z_+}\times D^4\), and the pullback
of the positive generator on \(S^2_{z_+}\) as its marked
class on \(K\). The boundary map \(\chi\) carries this
restriction to the physical line class. The mapping-torus
sequence, using \(H^1(S^2\times S^3)=0\) and the identity
action on \(H^2\), gives an isomorphism
\[
 H^2(J_{f_\tau};\mathbb Z)\longrightarrow
 H^2(S^2\times S^3;\mathbb Z).
\]
Thus the bordism class restricts to \(c_1(M_J)\) on the
reverse-seam torus identified above and to the marked class
on \(N_{f_\tau}\). Its inward collars are glued by
\((z,a,0)\sim(f_\tau(z),a,1)\), with inverse using
\(f_\tau^{-1}\), and its oriented boundary is
\(J_{f_\tau}\sqcup(-N_{f_\tau})\).
The marked positive line and preferred spin structure extend;
the restriction of its tangent bundle to either boundary is
the boundary tangent bundle plus its normal real line.
This proves equality of both displayed Jin integrals with
the corresponding marked-double values. Its first-to-second
Hopf lift is the actual principal return on the exterior
hemisphere and the identity on the replacement hemisphere,
as in \cref{night:P3F.8}. In the \(y'=\rho(H_\pm(y))\)
coordinates the exterior is the negative \(y'_0\) hemisphere,
and the identity replacement is the positive \(y'_0\) hemisphere.
The first boundary point \((u,y')\) is identified with its
image under this actual principal return in the second boundary;
the inverse arrow uses the inverse return. These are the chosen
hemisphere and its reflected image in
\hyperref[iv:k68:part:physical-transfer]{the physical-transfer paragraph} of \cref{night:P3K.68}. The physical piece map
\((u,y')\mapsto(\rho(y'),u)\), with inverse
\((y,q_H)\mapsto(q_H,\rho(y))\), is precisely the map in
\hyperref[iv:k68:part:physical-transfer]{the physical-transfer paragraph} of \cref{night:P3K.68}. Its inverse-clutch
and orientation formulas therefore apply to this same return.

The integer physical indices consequently satisfy
\begin{equation}\label{iv:k67:eq:index-cover}
 I_\tau=\frac{4k_\tau-\ell_\tau}{24}
       =-\frac{4k_\tau^+-\ell_\tau^+}{24}\in\mathbb Z,
 \qquad 24(I_r-bI_w)=0,\qquad I_r=bI_w.
\end{equation}
Their integrality is the marked Torelli index of
\cref{night:P3F.22}. The last equality uses the injective
map \(\mathbb Z\to24\mathbb Z\), \(a\mapsto24a\),
with inverse \(24a\mapsto a\) on its image.
By \eqref{iv:k68:eq:PL.3}, the actual physical reference
class in \eqref{iv:k67:eq:vertical-class} is
\(A_0=I_w(T_0)\pmod{28}\). This uses the Jin-oriented
physical index just constructed, with the raw positive
parameter \(s\) and the original family unchanged.

\end{enumerate}

\item \textbf{The original endpoint and its reference index.}
\phantomsection\label{iv:k67:part:original-endpoint}
\begin{enumerate}[label={$\langle2\rangle$\arabic*.},leftmargin=1.3em,labelsep=.5em]
\item Take the original positive integers \(K,L\),
\(\gcd(3K,4L)=1\), and \(n_0,n_1\in\mathbb Z\) with
\(4Ln_0+3Kn_1=\varepsilon\in\{1,-1\}\).
Retain the prescribed finite delta characters and every root,
ordinary and annular chart. The actual parameter and scalar are
\begin{equation}\label{iv:k67:eq:original-parameters}
 w_h=e^{-\pi ic/(KL)},\qquad u=\kappa w_h^{2KL},\qquad
 w_h=r^6,\qquad M=12KL,\qquad \kappa\ne0.
\end{equation}
Write \(r=e^{2\pi iv}\), \(c=-Mv\),
\(P=4Ln_0\), \(Q=3Kn_1\), and \(b_0=2KL\).
The marked lattice, source periods and both root charts map to the constructions in
\hyperref[iv:k33:part:integral-cochain]{the integral one-step cochain paragraph} and \hyperref[iv:k33:part:endpoint]{the holomorphic-endpoint paragraph} of \cref{iv:correction:P3K.33}
by the identity on their full coordinates, with the same inverse.
In particular \(\gamma=e_1\), \(\delta=e_4\) in the marked
period lattice, and its two monodromy matrices are the actual
\(A_1,A_2\) of \eqref{iv:k33:eq:P3K.33.2}.
Thus the integral cochain in that basis is
\[
 p=(0,-\varepsilon,\varepsilon,(P+2\varepsilon)/6)^t,
 \qquad q=(0,0,\varepsilon,(Q-3\varepsilon)/6)^t.
\]
Here \(P\) is even and \(P\equiv\varepsilon\pmod3\),
while \(Q\) is a multiple of three and odd; both last entries
are integers. With \(N_1=I+A_1+A_1^2\) and
\(N_2=I+A_2+A_2^2+A_2^3\), the full root norms are
\[
 N_1p=P\delta/2,\qquad N_2q=2Q\delta/3,\qquad
 KN_1p=b_0n_0\delta,\qquad LN_2q=b_0n_1\delta.
\]
The cochains \(x=(p,q,p,q,0,0,0)\) and
\(x_{\rm cov}=(P\delta,Q\delta,P\delta,Q\delta,0,0,
\varepsilon e_1)\) obey the full relation
\[
 x_{\rm cov}-6x
   =d^0(\varepsilon e_1,\varepsilon e_1,\varepsilon e_1,0)
\]
of \cref{iv:k33:eq:P3K.33.4,iv:k33:eq:P3K.33.5,iv:k33:eq:P3K.33.6}.
The identity of these marked cochain data carries the full
ordinary endpoint \(D_i(c,\psi)=(c-b_0,\psi+\tau_i(c))\)
and its inverse
\((c',\psi')\mapsto(c'+b_0,\psi'-\tau_i(c'+b_0))\).
At either root it carries the full \(\Upsilon_i\), the original
affine character, and the logarithmic connector, with the
reciprocal connector at the recovered root coordinate.
The root primitives and their complete finite square are
\cref{iv:k33:eq:root-primitives,iv:k33:eq:finite-square};
the full line ratio is evaluated at the translated source point
and its inverse at the recovered point. These equalities also
carry the complete ordinary annular factors.

Put \(s=\log\varpi/(2\pi i)\),
\(\Lambda=-(P\log t+Q\log(t-1))/(2\pi i)\), and
\(U=\Lambda-\varepsilon s\). The supplying logarithm is
\(H_{33}=\Lambda\), with inverse dictionary \(\Lambda=H_{33}\).
The cusp period and the actual one-step forward vector are
\[
 \gamma=(\Gamma,C-s-Mv),\qquad
 \tau=(\Lambda\delta+\varepsilon\gamma)/6
       =(\varepsilon\Gamma,U+\varepsilon C-\varepsilon Mv)/6.
\]
Here \(U\) keeps its complete holomorphic unit and constant.
For
\[
 \sigma(v)=\left(\varepsilon\Gamma v,
             v(U+\varepsilon C)-\frac{\varepsilon M}{2}(v^2-v)\right),
 \qquad \Delta_{1/6}f(v)=f(v+1/6)-f(v),
\]
direct subtraction gives the original closed product
\begin{equation}\label{iv:k67:eq:original-origin}
 \begin{aligned}
 \Delta_{1/6}\sigma&=\tau+5\varepsilon KL\delta/6,\\
 \sigma_{\rm desc}(v)&=\sigma(v)+\varepsilon KLv\delta,\qquad
 \Delta_{1/6}\sigma_{\rm desc}=\tau+\varepsilon KL\delta.
 \end{aligned}
\end{equation}
The last summand is an integral physical period. Its exponential
is one in every integral toric character and in each retained
finite-cap character. Consequently the coordinate
\(z-\sigma_{\rm desc}(v)\) closes under the actual forward
endpoint. After \(j\) steps the additive difference is
\(j\varepsilon KL\delta\), again an integral period.
The full cut coefficient and its inverse are
\[
 C_\theta(v)=\operatorname{Exp}
       (\sigma_{\rm desc}(v)-\sigma_{\rm desc}(v+\theta)),
 \qquad C_\theta(v)^{-1}=C_{-\theta}(v+\theta).
\]
Their seam square is
\(C_\theta(v+\upsilon)C_\upsilon(v)=C_{\theta+\upsilon}(v)\),
and the reciprocal equality reverses the order.
These are the full coordinate and inverse-coordinate squares
of \eqref{iv:k33:eq:full-seam}, on the entire parameter collars.

\item On the positive \(r\)-circle \(v=v_0+\theta\), the two
products, each based at its own initial origin, are related by
the actual global map
\begin{equation}\label{iv:k67:eq:original-global-gauge}
 G_\theta=\delta_{-\varepsilon KL\theta},\qquad
 G_\theta^{-1}=\delta_{\varepsilon KL\theta},\qquad0\le\theta\le1.
\end{equation}
Its full line coefficient is \(e^{-2\pi i\varepsilon KL\theta}\).
In the first chart of \eqref{iv:k33:eq:cox-coefficients} it is
\[
 (\zeta,c_0,c_1)\longmapsto
 (\zeta,e^{2\pi i\varepsilon KL\theta}c_0,
           e^{-2\pi i\varepsilon KL\theta}c_1),
\]
with the reciprocal coefficients as inverse. The second chart
has the same two normal coefficients. They preserve the full
height and commute with the chart overlap. The other native
stars receive the same character map through
\eqref{iv:k67:eq:native-cox}, with reciprocal full units.
The physical circle commutes with every period and finite affine
map, so these are global maps on the original source and all caps.
The fixed initial origin factor \(\delta_{\varepsilon KLv_0}\)
is carried by the full complex chart map and inverse of
\eqref{iv:k33:eq:fixed-origin-chart}; its modulus is retained
in the transported metric. For the angular factor the quaternion
map is \(q_H\mapsto q_He^{2\pi i\varepsilon KL\theta}\), with
inverse right multiplication by \(e^{-2\pi i\varepsilon KL\theta}\).
Its Hopf base map is the identity; the same map extends over
the retained normal disc and its inverse.

For every integral character weight \(m\), the multiplier
\(e^{-2\pi im\varepsilon KL\theta}\) and all its derivatives
agree at zero and one. Thus \(G\) is a smooth based loop on the
full closed family. Its whole-family map is
\((x,\theta)\mapsto(G_\theta x,\theta)\), with inverse
\((y,\theta)\mapsto(G_\theta^{-1}y,\theta)\).
Writing its tangent map as
\[
 (\xi,a)\longmapsto
   (d_xG_\theta\xi+a\partial_\theta G_\theta,a),
\]
the inverse is
\((\eta,a)\mapsto((d_xG_\theta)^{-1}
(\eta-a\partial_\theta G_\theta),a)\), at the recovered point.
It carries a horizontal vector \(\partial_\theta+V_\theta\)
to \(\partial_\theta+\partial_\theta G_\theta+dG_\theta V_\theta\).
Hence transported connections have conjugate based returns,
and \(G_0=G_1=1\) identifies those returns in the transported
native boundary products. This uses the displayed whole loop,
including its winding \(-\varepsilon KL\).

\item The reference page and its framed line are carried to the
two-cap construction by the full maps in
\hyperref[iv:k33:part:signed-pair]{the signed source-and-page paragraph} of \cref{iv:correction:P3K.33}. Explicitly,
\[
 T=(t-1)/t,\qquad t=(1-T)^{-1},\qquad
 (m_\infty,m_0,n_\infty,n_0^{\rm cap})=(3K,4L,n_0,n_1).
\]
The inverse dictionary recovers
\(K=m_\infty/3,L=m_0/4,n_0=n_\infty,n_1=n_0^{\rm cap}\).
At \(t=0\) the root map is
\(z'=z(t-1)^{-1/(3K)}\), with inverse
\(z=z'(q_\infty-1)^{-1/(3K)}\), \(q_\infty=1/T\).
At \(t=1\) it is \(z'=zt^{-1/(4L)}\), with inverse
\(z=z'(1-T)^{-1/(4L)}\). The specified branches are reciprocal
at the recovered base and commute with both cyclic cuts.
For \(z'=zh\), the full source coordinates are
\((X,Y)\mapsto(h^{-2e}X,h^{-3e}Y)\), with inverse
\((X',Y')\mapsto(h^{2e}X',h^{3e}Y')\) at that base.
They carry each resolution centre and its blowup charts.
On the source the map is \((\Delta,t)\mapsto(\Delta,T(t))\).
For the actual Cartier frames its line coefficient is
\(a(\Delta,t)=f'(\Delta,T(t))/f(\Delta,t)\), with reciprocal
inverse. A source arrow \(\Sigma\) with line coefficient
\(\vartheta\) is carried to the coefficient
\(a(\Sigma\Delta,t)\vartheta(\Delta)/a(\Delta,t)\);
the inverse uses the reciprocal ratio at \(\Sigma^{-1}\Delta\).
Thus the translation by \(-6G\), the full cap norms and every
finite line character are the \((a,b)=(1,6)\) input of
\cref{night:P3K.28} in these coordinates.

Choose the original logarithm \(c_\kappa=\log\kappa/(2\pi i)\).
The complete parameter map and inverse are
\[
 r_{\rm cap}=e^{2\pi ic_\kappa/M}r,\qquad
 r=e^{-2\pi ic_\kappa/M}r_{\rm cap},\qquad
 v_{\rm cap}=v+c_\kappa/M.
\]
They give \(u=\kappa r^M=r_{\rm cap}^M\), preserve the positive
angular direction and the original sixth-root endpoint, and map
\(0<|r|<\epsilon_0\) onto
\(0<|r_{\rm cap}|<|e^{2\pi ic_\kappa/M}|\epsilon_0\).
At root \(i\) the full coefficient identity is
\[
 r^{Mn_i/m_i}\bigl(e^{2\pi ic_\kappa n_i/m_i}A_{i,0}\bigr)
  =\bigl(e^{2\pi ic_\kappa/M}r\bigr)^{Mn_i/m_i}A_{i,0}.
\]
The inverse multiplies the parenthesized arrow by
\(e^{-2\pi ic_\kappa n_i/m_i}\) and recovers \(r\).
Raising either side to \(m_i\) gives the same suspension power;
the complete affine character in \(A_{i,0}\) remains in both sides.

At the node \(q_T=T-1=-\varpi\), put
\(c_-=\log(-1)/(2\pi i)\) and \(s_T=s+c_-\).
The full period dictionary and its inverse are
\[
 \omega=\Gamma,\quad -C_{30}=C+c_-+c_\kappa,\quad
 s_{30}=s+c_-,\quad v_{30}=v+c_\kappa/M;
 \qquad C=-C_{30}-c_--c_\kappa,
\]
with the two other inverse coordinates obtained by subtracting
\(c_-\) and \(c_\kappa/M\). It gives exactly
\((\omega,-C_{30}-s_{30}-Mv_{30})=(\Gamma,C-s-Mv)\).
Writing \(h_\kappa=c_\kappa/M\), the full cusp-origin difference is
\[
 \left(\varepsilon\Gamma h_\kappa,
 \varepsilon c_-v+h_\kappa(\varepsilon C+U+\varepsilon c_-)
                  +\frac{\varepsilon M}{2}(h_\kappa^2+h_\kappa)\right).
\]
Exponentiation is the coordinate map; negating both components
is its inverse. Its \(v\)-dependent line factor is
\(\daleth_v=e^{2\pi i\varepsilon c_-v}\), with reciprocal
inverse. The transported shorter arrow is
\(\daleth_{v+1/6}D_v\daleth_v^{-1}\), whose inverse is
\(\daleth_vD_v^{-1}\daleth_{v+1/6}^{-1}\).
The remaining full torus factor is independent of \(v\), and
the Cox character map \eqref{iv:k33:eq:cox-coefficients}
carries it and both reference frames, including its modulus.
The nodal coordinate map is
\((\zeta,c_0,c_1)\mapsto(\zeta,-c_0,c_1)\), with the same
inverse. Its full normal homotopy multiplies \(c_0\) by
\(e^{\pi i\hbar}\), \(0\le\hbar\le1\), with inverse
coefficient \(e^{-\pi i\hbar}\). The radial extension in
\hyperref[iv:k33:part:signed-pair]{the signed source-and-page paragraph} of \cref{iv:correction:P3K.33} carries its Hopf map over the fixed
disc and is constant in the parameter. These maps carry the
full normal derivatives, metric and every parameter seam.

In the supplying torus chart put \(\alpha=\arg T/(2\pi)\) and
\(\gamma_{\rm ph}=\gamma_{33}\in\mathbb R/\mathbb Z\).
The coordinate map \((\alpha,\gamma_{\rm ph})\mapsto
(\alpha,\gamma_{33})\) has inverse
\((\alpha,\gamma_{33})\mapsto(\alpha,\gamma_{\rm ph})\),
with equal angular classes. The signed phase map and inverse are
\[
 \phi_1=\varepsilon(m_0\gamma_{\rm ph}-n_1\alpha),\qquad
 \phi_2=\varepsilon(m_\infty\gamma_{\rm ph}+n_0\alpha),\qquad
 \alpha=m_0\phi_2-m_\infty\phi_1,\quad
 \gamma_{\rm ph}=n_0\phi_1+n_1\phi_2.
\]
For the ordered input \((\gamma_{\rm ph},\alpha)\) and output
\((\phi_1,\phi_2)\), the matrix and its inverse are
\[
 F=\varepsilon\begin{pmatrix}m_0&-n_1\\m_\infty&n_0\end{pmatrix},
 \qquad F^{-1}=\begin{pmatrix}n_0&n_1\\-m_\infty&m_0\end{pmatrix},
 \qquad\det F=\varepsilon.
\]
Changing the input order to \((\alpha,\gamma_{\rm ph})\) composes
with \(S=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
\(S^{-1}=S\), and gives \(\det(FS)=-\varepsilon\).
The positive cap radii and their inverses, the page
\(\eta^{m_0}-\phi\xi^{m_\infty}=1\), and the binding
\(\beta=\varepsilon\gamma_{\rm ph}\) are those of
\eqref{iv:k33:eq:signed-phases}. They carry both normal frames
through the same triangular matrix and its full inverse in
\hyperref[iv:k33:part:signed-pair]{the signed source-and-page paragraph} of \cref{iv:correction:P3K.33}. Thus both norm signs have the
same specified positive-meridian and return orientation.

\item The full six-sheet cover is the one in
\eqref{iv:k33:eq:six-sheet-map}. For \(\theta=(j+t)/6\),
\(j=0,\ldots,5\), its closed product coordinate is
\((x,t,j)\mapsto(x,t)\), with the inverse on each specified
sheet. Its source-coordinate formula and reciprocal are obtained
by conjugating with the complete \(C\) maps above. The equality
\[
 C_{t/6}(v+j/6)C_{j/6}(v)C_{(j+t)/6}(v)^{-1}=1
\]
gives every adjoining seam and its inverse, including the last.
It carries the actual root and annular arrows, the physical line,
normal disc and full tangent map. The fixed-curve completion,
global physical-equivariant exterior and oriented reverse-seam
comparison in \cref{iv:k67:part:index-cover} therefore apply
with \(b=6\), on the full original parameter domain.

The covered page data are \(\chi=KL\) and \(\aleph=2KL\),
and the full maps of the preceding item give exactly the covered
ordinary Jin pair of \eqref{iv:k33:eq:covered-pair}:
\[
 (k_{U,r},\ell_{U,r})=(-6KL,-24KL),\qquad
 (k_{M,r},\ell_{M,r})=(6KL,24KL).
\]
The second pair is carried by the actual nonzero-line map
\(ze\mapsto z^{-1}e^*\), with inverse
\(we^*\mapsto w^{-1}e\), for \(z,w\in\mathbb C^*\),
and the full spinor-cap map
\(Q(a,b)=(\overline b,-\overline a)\), with inverse \(-Q\),
from \hyperref[iv:k68:part:physical-transfer]{the physical-transfer paragraph} of \cref{night:P3K.68}.
The reflected cap arrow and its inverse carry the same marked
Jin convention used in \cref{iv:k67:part:index-cover}.
Hence the physical integer index is
\(I_r=(4k_{M,r}-\ell_{M,r})/24=0\).
The actual completed cover gives \(6I_w=I_r\) in \(\mathbb Z\).
Multiplication by six has inverse \(6a\mapsto a\) on
\(6\mathbb Z\), so \(I_w=0\); its reduction in
\(\mathbb Z/28\) is \(A_0=0\).

The scalar winding of the shorter original loop is \(J=2KL\).
The native pairs \eqref{iv:k67:eq:native-single-pairs} and
the oriented common-link map of \hyperref[iv:k23:part:generators]{the relative-generator paragraph} of \cref{night:P3K.23}
give \(A_{n+1}-A_n=-nJ\) and
\(A_{n-1}-A_n=(n-1)J\) for every \(n\in\mathbb Z\).
Starting with the reference index just computed, their common
solution is
\begin{equation}\label{iv:k67:eq:original-class}
 A_n=-KL\,n(n-1)\pmod{28},\qquad n\in\mathbb Z.
\end{equation}
Indeed its two successive differences are the displayed increments
and its value at zero is zero. For \(K=L=1\), this gives
\(A_2=-2=26\pmod{28}\) and \(A_0=A_1=0\).
Every formula retains both \(\varepsilon\) signs, all permitted
coprime \(K,L\), the specified finite characters and the original
nonzero \(\kappa\).
\end{enumerate}

\end{enumerate}
\end{proof}

\section{The physical transfer and the scalar fan algorithm}

\subsection{Physical and dual line transfers}\label{iv:sec:k68}

\begin{theorem}[Physical and dual line transfers]\hypertarget{tag-02VF}{}\label{night:P3K.68}
\StatementRecord{night:P3K.68}{proved}{02VF}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.57}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.7}}
\hypertarget{tag-01US}{}\label{iv:correction:P3K.6}
\StatementRecord{iv:correction:P3K.6}{proved}{01US}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.6}}
Let \(M\) be the complex line whose nonzero vectors carry the
physical positive \(\delta\)-circle, and let \(U=M^{-1}\) be its
meridian-one dual. Use the source, page and conifold return
constructions of \cref{night:P3F.8,night:P3F.56,night:P3K.7,night:P3K.42},
with their complex orientations, boundary markings and parameter loops.
For a line \(L\) on the oriented Jin six-manifold, write
\[
 x_L=c_1(L),\qquad k_L=\int x_L^3,\qquad
 \ell_L=\int p_1x_L,\qquad A_L=\frac{4k_L-\ell_L}{24}.
\]
The two oriented pairs and the physical sphere return satisfy
\[
 (k_M,\ell_M,A_M)=-(k_U,\ell_U,A_U),\qquad
 [\Phi]=A_M=-A_U\pmod {28}.
\]
For the first-to-second clutch \(F\), the Hopf transfers are
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\).

For the selected-cusp family of \cref{night:P3F.56,night:P3K.42},
use its initial physical-\(\delta\)-edge fan, fixed sufficiently
small nonzero scalar, either of its two finite-cap data with
norm numerator \(\pm1\), and no logarithmic modification at
the coalescing finite pair. One positive \(\rho\)-loop,
\(u+u^{-2}=\rho^2\) with \(u(0)^3=-1\), has
\((k_U,\ell_U)=(6,0)\), \((k_M,\ell_M)=(-6,0)\),
physical class \(-1\), and initial native relative tuple
\((m,n,s)=(0,-6,-1)\). The oriented native Cox commutator
has physical class \(+1\), so its directed flop increment
uses that same positive generator.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{Hopf orientations and circle normalization.}\phantomsection\label{iv:k68:part:hopf-orientation}

At the first Cox-chart origin write
\[
 q_H=c_0+j\overline{c_1}.
\]
In the original complex coordinate order \((c_0,c_1)\), this is the
orientation-preserving real map to \((1,i,j,k)\). The physical circle is
\(q_H\mapsto q_He^{-i\vartheta}\), where
\(\vartheta\in\mathbb R/(2\pi\mathbb Z)\). The period-one
coordinate is \(\tau\in\mathbb R/\mathbb Z\), with
\(\vartheta=2\pi\tau\) and inverse
\(\tau=\vartheta/(2\pi)\). The two derivatives at
\(q_H=1\) are \(-i\) and \(-2\pi i\), respectively, and
give the same oriented circle.
For \(z=q_H i q_H^{-1}\), the two horizontal derivatives are
\(j\mapsto-2k\) and \(k\mapsto2j\). Thus, with the outward orientation
on the unit sphere in \(\operatorname{Im}\mathbb H\),
\[
 [S^3_H]=-[S^1_\delta][S^2_z].
\]
The right-complex coordinates are \((c_0,d)\), \(d=\overline{c_1}\).
Their real complex basis \((1,i,j,ji)=(1,i,j,-k)\) reverses quaternion
orientation. In the projective chart \(d/c_0=x+iy\), the Hopf derivative
is \((\partial_x,\partial_y)\mapsto(-2k,-2j)\). Consequently
\[
 [\mathbf P^1_{\mathrm{right}}]=-[S^2_z].
\]

Let \(\omega\) be the contact form equal to one
on the positive right angular generator. On the unit section
\((1+j(x+iy))/\sqrt{1+x^2+y^2}\), its period-one form is
\begin{equation}
 \omega=\frac{x\,dy-y\,dx}{1+x^2+y^2},\qquad
 \eta=\frac{\omega}{2\pi},\qquad
 d\eta=\frac{dx\wedge dy}{\pi(1+x^2+y^2)^2}.
 \label{iv:k68:eq:contact-normalization}
\end{equation}
Thus \(\eta\) is one on the positive right period-one
generator. In polar coordinates the curvature integral is
\[
 \int_{\mathbf P^1_{\rm right}}d\eta
   =\frac{2\pi}{\pi}\int_0^\infty\frac{r\,dr}{(1+r^2)^2}=1.
\]
It is minus one on \(S^2_z\). The physical principal
connection is \(\kappa=-\eta\). The associated line
\(\mathcal L_\delta\) identifies with \(M\) by
\([p,z]\mapsto zp\), with inverse \(w\mapsto[p,z]\)
where \(p\) is a unit physical vector and \(w=zp\).
Changing \(p\) by a unit phase changes \(z\) by its inverse,
so the two formulas descend. Thus
\[
 c_1(\mathcal L_\delta)=-d\kappa,\qquad
 \int_{S^2_z}d\kappa=1,\qquad
 \int_{S^2_z}c_1(\mathcal L_\delta)=-1,
 \qquad
 \int_{\mathbf P^1_{\mathrm{right}}}c_1(\mathcal L_\delta)=1.
\]
Indeed \(\nabla=d+2\pi i\kappa\) has curvature
\(F_\nabla=2\pi i\,d\kappa\), and
\(c_1=(i/2\pi)F_\nabla=-d\kappa\).
Equivalently the angular connection
\(\xi=2\pi\kappa\) gives
the identical connection \(\nabla=d+i\xi\).

For the radial factor, since
\(\Omega_{\mathbb C^2}=dr\wedge\Omega_{S^3_H}\), moving the circle
factor to the front gives
\[
 \Omega_{\mathbb C^2}=d\delta\wedge dr\wedge\Omega_{S^2_z}.
\]
Therefore the outward circle-first normal quotient meridian, for the
complex orientation on the fixed curve, is \(S^2_z\). The right-complex
projective sphere is its opposite. The radial and normal-base orientation maps above determine the
outward meridian used for both associated lines.

\paragraph{The Cartier-to-Cox coefficient map.}\phantomsection\label{iv:k68:part:cartier-cox}

\cref{night:P3F.56} constructs the positive-weight spinor
\[
 E=\mathcal O(D_+)\oplus\mathcal O(-D_-),
 \qquad (p,q)=(\overline{c_0},c_1).
\]
The \hyperref[iv:k42:part:cartier-cox]{Cartier construction} of \cref{night:P3K.42} uses \(x=s-\rho\), \(y=s+\rho\), \(Z=x/y\), with the Cartier vector frames \((1/x,y)\). Its coefficient map to the
dual-tautological/tautological frames is \(\operatorname{diag}(1/y,y)\).
After positive Hermitian normalization, writing \(Y=y/|y|\), this is
\[
 (\overline{c_0},c_1)
       =\operatorname{diag}(\overline Y,Y)(a,b).
\]
Thus
\[
 (c_0,\overline{c_1})
       =\operatorname{diag}(Y,\overline Y)(\overline a,\overline b).
\]
Left multiplication by the first normalized quaternion gives
\[
 q_H^{\mathrm{right\ coefficients}}
   =g(x,y)\overline{(a,b)},\qquad
 g(x,y)=\frac1{\sqrt{|x|^2+|y|^2}}
     \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}.
\]
This anti-linear map has inverse
\[
 w\longmapsto\overline{g(x,y)^{-1}w}
\]
on the finite chart \((x,y)\ne(0,0)\). On its overlaps
with the other normalization chart, the two formulas are
carried by the displayed Cartier and Cox frame transitions. With
\(S(a,b)=(b,a)\) and \(C(a,b)=(\overline a,\overline b)\),
the factorization \(gC=(gS)(SC)\) describes its comparison
with the linear summand swap.

For adjoint coordinates
\(\gamma=|a|^2-|b|^2\) and \(\ell=\overline a b\), the linear swap
has action \((\gamma,\ell)\mapsto(-\gamma,\overline\ell)\), of real
determinant \(+1\). The anti-linear swap has action
\((\gamma,\ell)\mapsto(-\gamma,\ell)\), of determinant \(-1\).
The latter reverses the projective meridian. The circle equation is
\(g\overline{e^{i\vartheta}(a,b)}
=e^{-i\vartheta}g\overline{(a,b)}\).
The linear swap carries \(e^{i\vartheta}(a,b)\) to
\(e^{i\vartheta}S(a,b)\), and the anti-linear swap carries
it to \(e^{-i\vartheta}SC(a,b)\). These are maps of the
displayed Cartier vector coefficients.

\paragraph{The source normal and the Hermitian dual.}\phantomsection\label{iv:k68:part:hermitian-dual}

The first small-resolution chart in \cref{night:P3F.9} is \((x,v,z)\), with
\(u=xz\), \(y=vz\), physical weights \(0,-1,+1\), and increasing
quotient height \(b=(|z|^2-|v|^2)/2\). The fixed curve is
\(v=z=0\). Thus its ordered Cox normal is \((c_0,c_1)=(v,z)\), its
source complex normal is \(y=vz\), and its positive-weight spinor is
\((\overline v,z)\). The physical circle acts by a common positive
scalar on that spinor. The positive projective complex orientation of
this spinor equals the actual circle-first normal meridian orientation.
Indeed, in coordinates \((b,\operatorname{Re}y,\operatorname{Im}y)\)
the outward projective sphere has the opposite of the raw orientation,
and the physical normal orientation in
\cref{night:P3F.9,night:P3F.56} is that opposite raw orientation. To check the sign at one point, take \(v=1,z=0\). Then
\(b<0\), the projective coordinate is \(z/\overline v\), and
\(y=|v|^2(z/\overline v)\) has the same complex orientation. The
outward sphere orientation in the raw ordered three-plane at its
negative \(b\)-axis is minus this complex orientation. This proves the
stated opposite sign. Equivalently this is the explicit quaternion computation
in the \hyperref[iv:k68:part:hopf-orientation]{Hopf-orientation calculation}.

The physical principal circle over this projective sphere is the unit
circle in the tautological line. Therefore its nonzero-vector line is
\(\mathcal O(-1)\), and its Chern class has integral \(-1\) on the
actual outward meridian. The meridian-one Thom line is its dual
\(\mathcal O(1)\). On nonzero vectors the duality map is
\begin{equation}
 D_M:M^\times\longrightarrow U^\times,\qquad
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(cv)=c^{-1}D_M(v).
 \label{iv:k68:eq:dual-line}
\end{equation}
The Hermitian form is linear in its second argument. Equivalently,
\(D_M(v)\) is the unique functional taking value one at \(v\).
For a vector frame \(e\), the formulas and their inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e,
 \qquad z,\zeta\in\mathbb C^*.
\]
For \(e'=he\), the dual frame is \(e'^*=h^{-1}e^*\),
so these maps agree on overlaps. They fix the base point
and invert every scalar gauge. On the regular source page,
where the physical nonzero-vector line is \(M\), this gives
the line \(M^{-1}\). Its page class is \(-c_1(M)\), and
its real Chern curvature is \(+d\kappa\).
This is the page/meridian convention in
\cref{night:P3K.7} and in the line construction of
\cref{night:P3K.66}.

\paragraph{The oriented collar integral.}\phantomsection\label{iv:k68:part:collar}

Use the boundary line and its full-period frames from
\hyperref[iv:k66:part:collar]{the vertical-fan collar calculation} of \cref{night:P3K.66}.
The coordinate identification is
\((\alpha,u,v,\gamma,\theta)\mapsto
(\alpha,u,v,\gamma,\theta)\), with the same inverse,
where \(\gamma\) is the piece coefficient and
\(\gamma_{\rm ext}=\gamma+nv\). Its lift on the
prescribed boundary line has coefficient one in those
full-period frames, with inverse coefficient one.
In this dictionary the boundary data here are precisely
\[
 (\Gamma,\beta,\Omega_\partial)
   =(F_{{\rm ext},n},\beta_n,\Omega_{\mathcal B})
\]
of \eqref{iv:k66:eq:EC.23}, \eqref{iv:k66:eq:EC.12}
and \eqref{iv:k66:eq:EC.26}, with full derivative
\eqref{iv:k66:eq:EC.24}; the inverse dictionary
recovers the three entries in that order. In particular
all five quotient angles have period one and the source
unit coframe is the one used there. The outward collar
coordinate and its orientation are carried identically.
The cutoff in \eqref{iv:k66:eq:EC.27} has endpoints
one and zero, so \eqref{iv:k66:eq:EC.28} and
\eqref{iv:k66:eq:EC.29} give its cubic integral
\(-18n^2\) in this source-first orientation.

\paragraph{The quaternionic map on both caps.}\phantomsection\label{iv:k68:part:spinor-map}

The coefficient comparison extends over both cap products. For every \(SU(2)\) transition matrix write
\[
 g=\begin{pmatrix}\zeta&-\overline\upsilon\\\upsilon&\overline\zeta\end{pmatrix},
 \qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Then \(\overline g=JgJ^{-1}\). Complex conjugation is the canonical
anti-linear bundle map \(C:E\longrightarrow\overline E\), and \(J\)
is a complex-linear bundle isomorphism from \(E\) to \(\overline E\).
Their quotient is the globally defined quaternionic anti-linear map
\[
 Q=J^{-1}C:E\longrightarrow E,
 \qquad Q(a,b)=(\overline b,-\overline a).
\]
It commutes with every \(SU(2)\) transition, has
\(Q^2=-1\) and inverse \(-Q\), preserves the real
four-dimensional orientation, and satisfies
\(Q(e^{i\vartheta}v)=e^{-i\vartheta}Q(v)\).

The precise associated-line comparison uses the preserved determinant
form \(\varepsilon((a,b),(c,d))=ad-bc\). It obeys
\[
 \varepsilon(Qv,w)=\langle v,w\rangle.
\]
For the tautological line \(L_{[v]}=\mathbb Cv\), the complex-linear map
\[
 T_{[v]}:L_{[Qv]}\longrightarrow L_{[v]}^*,\qquad
 z\longmapsto\varepsilon(z,\,\cdot\,)|_{L_{[v]}}
\]
is invertible. For any representative \(v\ne0\), its inverse is
\(\varphi\mapsto\varphi(v)Qv/\|v\|^2\); rescaling \(v\)
leaves this vector unchanged. In particular
\[
 T_{[v]}(Qv/\|v\|^2)=D_M(v).
\]
On the unit sphere this is \(T_{[v]}(Qv)=D_M(v)\).
The reciprocal map retains its nonzero-vector domain, and the
unit-sphere map extends over the spinor disc by the real-linear
map \(Q\). Both directions commute with the full transition
matrices because \(g\) preserves \(\varepsilon\).

For a unit vector \(v\), the vectors \(v,Qv\) are an orthonormal
basis. Their rank-one Hermitian projections sum to the identity.
Consequently the projectivization of \(Q\) acts by minus the identity
on the traceless Hermitian three-plane. This is the actual fibrewise
antipodal map of \(S(\operatorname{ad}E)\); its normal three-dimensional
determinant and its sphere degree are both \(-1\). It extends to the
normal three-disc by \(w\mapsto-w\), with inverse given by the
same formula.

In the inner cap \(D^4\), use the Cartier frame; in the outer
cap \(D^3\times S^1\), use the Cox frame. The same formula for
\(Q\) is used in both. Since it commutes with the transition on the
overlap, these extensions glue through \(W\), retaining the complete
matrix \(g(x,y)\) and its parameter dependence. The orientation-
preserving factor \(J\) gives the corresponding map to the conjugate
spinor. The literal two cap maps on their sphere boundaries are thus
identity on the cap base times this projective map, with the specified
clutch conjugation. The complete transition \(g(x,y)\) occurs in both cap identifications.

Use the determinant trivialization from the Cartier ratio.
An extending scalar unit in the coefficient maps is
sent to its conjugate by \(C\); the inverse circle character is retained
at the same time. Its normal adjoint action is unchanged. Thus the cap maps carry each scalar boundary gauge and its
parameter winding. The associated complex line is dualized by
the exact anti-equivariance of \(Q\).

\paragraph{The two oriented cap pairs.}\phantomsection\label{iv:k68:part:cap-pairs}

Let \(B\) be the closed normal sphere bundle obtained from the
two cap products, and let \(B'\) be the conjugated cap model just
constructed, with its conjugate projective orientation. The map \(\Psi:B\longrightarrow B'\) induced by \(Q\) is
fibrewise degree \(-1\) over the same oriented four-dimensional
base. Its inverse is induced by \(-Q\), and its normal-disc map
is \(w\mapsto-w\). Its associated-line map is
the Hermitian dual map, so
\[
 \deg\Psi=-1,\qquad \Psi^*x'=-x,
 \qquad \Psi^*p_1(TB')=p_1(TB).
\]
The last equality is naturality under the displayed diffeomorphism;
the displayed tangent isomorphism carries the Pontryagin class. Direct integration
therefore gives
\[
 \int_{B'}(x')^3=\int_Bx^3,
 \qquad
 \int_{B'}p_1(TB')x'=\int_Bp_1(TB)x.
\]
The two minus signs in each equality are respectively the degree of
\(\Psi\) and the dual-line factor. Moreover \(\overline g=JgJ^{-1}\)
shows that the relative second Chern number of the spinor remains
\(-1\) and its adjoint Pontryagin number remains \(4\), with the base orientation of the
\hyperref[iv:k42:part:normal-chern]{relative normal-clutch calculation} of \cref{night:P3K.42}.

For the physical mapping torus, use the
\hyperref[iv:k68:part:hopf-orientation]{normal-meridian dictionary}:
the nonzero-vector line of the physical circle has value \(-1\)
on the outward circle-first meridian with the complex fixed-base
orientation. The \hyperref[iv:k68:part:physical-transfer]{product-piece comparison}
below identifies its Jin orientation and physical clutch.

The \hyperref[iv:k68:part:hermitian-dual]{Hermitian dual map} gives the meridian-one line on both caps. A scalar boundary gauge is inverted
pointwise; its extending gauge on the outer \(D^3\times S^1\) is
inverted by the same formula, and the inner \(S^3\) has no additional
gauge class. The normal clutch remains the conjugate of the same
\(g(x,y)\), so its relative Pontryagin number remains \(4\). Apply
\eqref{iv:k42:eq:SP.20} in the full \(g(x,y)\) cap frames of
\eqref{iv:k42:eq:SP.9}. Before applying \(\Psi\), the base,
projective and meridian-one line comparison is
\((p,[v],\xi)\mapsto(p,[v],\xi)\), with the same metric and
inverse. The displayed map \(\Psi\) then carries the two odd
pairings to the conjugated cap. Thus the same identities
\(\pi_*x=1\), \(4x^2=\pi^*p_1(\nu)\) and \(p_1(TS^4)=0\)
on the normal sphere bundle over \(S^4\), with that line and its physical
outward meridian, give the pair
\[
 k=\tfrac14\int_{S^4}p_1(\nu)=1,\qquad
 \ell=\int_{S^4}p_1(\nu)=4.
\] On the inner surgery cap the same meridian-one line is
the oriented normal Euler class of the \hyperref[iv:k42:part:local-surgery]{Seifert four-cycle} of \cref{night:P3K.42}. That Seifert four-cycle has pair \((5,-4)\). These two
computations give \((6,0)\) after the stated physical-to-Jin parameter
reversal for this meridian-one line. The \hyperref[iv:k68:part:physical-transfer]{physical Hopf transfer} uses this line and these cap maps.

\paragraph{The physical transfer and its inverse clutch.}\phantomsection\label{iv:k68:part:physical-transfer}

The exterior of the fixed curve is
\(N=D^3_y\times S^3_{q_H}\), with its complex orientation. Here the
orientation of the \(h\)-sphere bounding \(D^3_y\) is opposite the
complex orientation of the fixed curve. Therefore the complex six-sphere is
\[
 X=-\partial(D^3_y\times D^4_{q_H}).
\]
This is an identity of the two oriented product pieces: on the exterior
the boundary sign of \(D^3_y\times D^4_{q_H}\) is negative, while on
the fixed tube the displayed outer minus agrees with the complex
fixed-curve orientation.

The physical Hopf circle and quotient \(S^2_z\) give the circle-first
orientation \(S^3_u=-S^3_{q_H}\). Consequently the same six-sphere is \(\partial(D^4_u\times D^3_y)\), including both pieces.
The associated physical nonzero-vector line is \(M\), with Chern
number \(-1\) on this \(S^2_z\). To use \cref{night:P3F.22}'s convention that its
generator is positive, orient the factor \(S^2_z\) oppositely and
orient the doubled \(S^3_y\) oppositely as well. The orientation of
the six-dimensional quotient product is unchanged. Its circle-first
Hopf \(S^3_u\) also reverses. Thus both four-ball factors in
\[
 (D^4_u\times S^3_y)\cup_{\widetilde f}
                      (S^3_u\times D^4_y)
\]
reverse orientation, and their eight-dimensional product orientation
is unchanged. The underlying maps and circle action are the same;
these two factor reversals preserve the product orientation.

Under this physical-line dictionary, the class entering the characteristic
integrals is \(x_{\rm phys}=c_1(M)=-x_{\rm Thom}\), where \(x_{\rm Thom}\) is the outward-meridian-one class on the
\hyperref[iv:k42:part:local-surgery]{Seifert surgery} of \cref{night:P3K.42}. The six-dimensional
mapping-torus orientation is unchanged. Thus the oriented odd pair changes by minus:
\[
 (k,\ell)_{\rm phys}=-(k,\ell)_{\rm Thom}.
\]
Here the quotient orientation is fixed by the complex threefold
and the physical circle. In the
\hyperref[iv:k68:part:cap-pairs]{conjugated-cap comparison},
the displayed map reverses both the normal projective orientation
and the line; its two degree factors give the equalities proved there.

For the first-to-second clutch comparison, use the plumbing coordinates \((y,q_H)\), put
\[
 L=D^4_y\times S^3_{q_H},\qquad
 R=S^3_y\times D^4_{q_H},
\]
and define \(\Sigma_F=L\cup_F R\) by identifying a point \(x\) in
the first boundary with \(F(x)\) in the second. For the physical line
\(M\), the positive-generator convention of \cref{night:P3F.22} uses
\(u=q_H\) and the oppositely oriented \(y\)-ball.
More explicitly let \(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\)
and use \(y'=\rho(y)\) on that ball and its boundary.
The determinant of \(D\rho\) is \(-1\), so this is a literal
orientation-reversing extension across the ball. In this paragraph
\(-L\) and \(-R\) denote these opposite product orientations;
the reflection restricts to the chosen hemisphere and its image.
The first and second pieces are
\[
 H_M=D^4_u\times S^3_{y'}=-R,\qquad
 K_M=S^3_u\times D^4_{y'}=-L.
\]
For \(H_M\to R\) and \(K_M\to L\), the common forward
formula and its inverse are
\[
 (u,y')\longmapsto(\rho(y'),u),
 \qquad (y,q_H)\longmapsto(q_H,\rho(y))
\]
respectively. The block interchange has
sign \((-1)^{4\cdot3}=1\), and \(\det D\rho=-1\),
which gives the two displayed opposite orientations.
The prescribed first-to-second clutch sends \(r\in R\) to
\(F(r)\in L\). Rewriting with \(L\) first means setting
\(x=F(r)\), so the second point is \(r=F^{-1}(x)\). Therefore
\begin{equation}
                    \lambda_M(F)=-\Sigma_{F^{-1}}.
                                                        \label{iv:k68:eq:PL.1}
\end{equation}
The ball removed in the cut-and-reglue construction of \cref{night:P3F.8} is
\(D^4_u\times D^3_{y'}=-D^4_{q_H}\times D^3_y\); its outward
boundary is exactly the original complex six-sphere. On its free
face the boundary map is the relative physical return, and
on its fixed-tube face it is the identity. Both quotients identify
the first boundary point with its image in the second. They agree
pointwise off that free face and on its full collar. Hence
\(\lambda_M\) is the oriented clutched sphere.

For the dual line \(U=M^{-1}\), its complex positive circle is the
inverse physical circle. Its positive base is \(S^2_z\), so
\(u_U=+q_H\), \(y_U=y\). Now \(H_U=+R\) and \(K_U=+L\), with
the same first-to-second arrow. Consequently
\begin{equation}
                  \lambda_U(F)=\Sigma_{F^{-1}}
                              =-\lambda_M(F).           \label{iv:k68:eq:PL.2}
\end{equation}
For these pieces the maps are \((u,y)\mapsto(y,u)\),
with inverse \((y,q_H)\mapsto(q_H,y)\); the same even
block interchange gives the positive orientations.
On nonzero line vectors the lifted maps are related by
\(\widetilde f_U=D_M\widetilde f_M D_M^{-1}\).
The determinant pairing in the
\hyperref[iv:k68:part:spinor-map]{spinor construction} identifies
its unit-sphere restriction with \(Q\) and the antipodal normal
map. In these paired spinor and base coordinates, the cap maps
and their inverse are
\[
 (u,y')\longmapsto(Q u,\rho(y')),
 \qquad (u_U,y_U)\longmapsto(-Q u_U,\rho(y_U)).
\]
They apply on \(D^4\times S^3\) and \(S^3\times D^4\),
preserve every transition through \(Qg=gQ\), and carry each
circle gauge to its inverse. Their boundary maps therefore glue
through the conjugated clutch. Their real determinants are
\(1\cdot(-1)=-1\) on the eight-dimensional product.
This gives the oriented comparison in \eqref{iv:k68:eq:PL.2}.

For a disc-supported relative map, cancelling the opposite product
collars gives \(\Sigma_{F^{-1}}=-\Sigma_F\). In particular the
\hyperref[iv:k23:part:central-sign]{oriented native commutator} of \cref{iv:correction:P3K.23} has
\(\lambda_M(\mathcal C)=\Sigma_{\mathcal C}=+1\). The oriented plumbing and the physical transfer thus give the
same positive generator for the directed native Cox flop.

It follows directly that, in the same oriented Jin six-manifold,
\begin{equation}
 (k_M,\ell_M,A_M)=-(k_U,\ell_U,A_U),\qquad
 [\Phi]=A_M\pmod {28}=-A_U\pmod {28}.                 \label{iv:k68:eq:PL.3}
\end{equation}
For the selected-cusp source loop the two cap computations above give
\[
 (k_U,\ell_U)=(6,0),\qquad(k_M,\ell_M)=(-6,0),
 \quad A_M=-1.
\]
The relative free-coordinate formula in this physical convention
is \(m=k_M-6A_M\), \(n=6A_M\); thus the initial native tuple is
\((m,n,s)=(0,-6,-1)\). The line, orientation and clutch maps give these integer values.
For the cover \(a=\rho^2\), pulling back a sphere-bundle clutch
concatenates two parameter intervals and squares its closing map.
The class \(-1\) is odd in \(\mathbb Z/28\), so this complete
\(\rho\)-family has the degree-two non-descent asserted in
\cref{night:P3F.56}.

The same comparison applies to the page calculation of \cref{night:P3K.7}:
its outward-meridian-one line is \(U=M^{-1}\), and its determinant
restricts to \(-2c_1(M)\). Its square is unchanged. The proved page
expression \((3b^2-p_1(T\overline V))/24\) is therefore \(A_U\),
and the actual physical sphere class is its negative by \eqref{iv:k68:eq:PL.3}.
The inverse circle character and the physical Hopf lift carry
the page formula to that sphere class.

For the infinity families of \cref{iv:correction:P3K.57},
the \hyperref[iv:k57:part:stokes]{finite-chart Stokes calculation}
normalizes its real connection by \(\alpha(\delta)=1\)
and uses its curvature as \(x\). By
\eqref{iv:k68:eq:contact-normalization}, this is the class
of \(U\). Its finite stabilizer factors, normal residues and
\hyperref[iv:k57:part:scalar-order]{scalar-order bordism}
therefore give \(A_U=0,1\) and physical values \(0,-1\)
for \((a,b,m)=(1,2,4p)\) and \((2,1,4p-1)\), respectively,
with \(p\ge1\), both norm signs and the integral \(d\delta\)
twist. These are the initial vertical fan and its literal
reflected fan, at fixed small nonzero scalar.

The two-fan construction of \cref{night:P3K.65} starts from
reference integer zero and uses the positive native generator just
computed. It therefore keeps classes \(-3k\) on the positive
\(r\)-loop and \(-k\) on the positive \(w=r^3\)-loop of its
negative fan, with zero on its positive fan, for \(k>0\).
Its source line, both norm signs, integral twist and complete
root endpoint are those of the cited construction.

\end{proof}

\subsection{Physical returns of reference and source loops}\label{iv:sec:k69-remainder}\label{iv:sec:k69}

\begin{theorem}[Physical returns of reference and source loops]\hypertarget{tag-02VG}{}\label{night:P3K.69}
\StatementRecord{night:P3K.69}{proved}{02VG}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.25}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.24}, \SeriesRef{night:P3K.27}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.45}, \SeriesRef{night:P3K.50}, \SeriesRef{night:P3K.51}, \SeriesRef{night:P3K.52}, \SeriesRef{night:P3K.56}, \SeriesRef{night:P3K.57}, \SeriesRef{night:P3K.58}, \SeriesRef{night:P3K.59}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.60}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.7}}
Apply \cref{night:P3K.68} to the stated source families with
their physical circle line \(M\), meridian-one dual \(U=M^{-1}\),
and marked cap and sphere-gluing maps. Write
\[
 A_M=(4k_M-\ell_M)/24,\qquad A_U=(4k_U-\ell_U)/24.
\]
The positive oriented sphere return is \(A_M=-A_U\) modulo 28.
For the following families, use their stated positive parameter
loops, source and Cartier maps, root characters and annular clutches.

\begin{enumerate}
\item\label{iv:k69:item:reference}
For the whole-zero reference pages of
\cref{night:P3K.26,night:P3K.28,night:P3K.32}, let \(K\)
be the regular-binding cover degree, let \(h(G)=1/d\), and
let \(aG\) define the page line. Put \(H=Ka^2/d\) and
\(\chi=\chi(\mathcal O_{S_{\rm page}})\). Use the reference
vertical-edge fan, with both one-cap norm signs and both joint
signed determinants \(\pm1\), and all the root-order and
order-one clutch data of those constructions. The physical
integer is \(H/2-\chi\), and
\[
 (k_U,\ell_U)=(-3H,-24\chi),\quad
 (k_M,\ell_M)=(3H,24\chi),\quad
 (m,n)=(6\chi,3H-6\chi).
\]
The primitive profiles of \cref{night:P3K.22}, grouped by
\(d=8,14,20,30\), have physical integers \(3,6,9,14\).
The primitive family of \cref{night:P3K.10} has class \(3\),
and its fan \(T_2\) in \cref{night:P3K.64} has class \(2\).
The degree-four weighted family of \cref{night:P3F.25} has
class \(4\). The reduced III families of \cref{night:P3K.24},
with cap order \(4l+3\) and \(l\geq0\), have physical integer
\(3l+2\).
\item\label{iv:k69:item:fixed-edge}
The fixed-curve flop of \cref{night:P3K.23,iv:correction:P3K.23},
applied to the preceding reference families, has physical class
\(7A_M\). Its four primitive reference examples have
flopped classes \(21,14,7,14\), respectively; the weighted
example in the preceding item has fixed-edge-flopped class zero.
\item\label{iv:k69:item:source-fans}
Apply \cref{night:P3K.42,night:P3K.45,night:P3K.50,night:P3K.54,night:P3K.56}
to the selected-cusp source family of \cref{night:P3F.56},
keeping its fixed small scalar and either of its two III-star cap data
with norm numerator \(\pm1\), full finite character and
ordinary coalescing finite pair. In the closed twofold source
family \(u+u^{-2}=\rho^2\), \(u(0)^3=-1\), one positive \(\rho\)-loop
has initial and reflected physical class \(-1=27\). Its
initial native fixed-star coordinates are \((0,-6,-1)\),
and its ordinary coordinates there are \((6,-6,-1)\).
The first flops at \(C_0,C_1,C_2\) have classes \(21,21,27\).
For every integer \(n\), on the physical-vertical-edge fan
\(T_n=T(e_1+ne_2,e_2)\), its class is
\[
                  s_n=-1-3n(n-1)\pmod{28},
\]
with exact image \(\{5,7,9,13,19,21,23,27\}\).
\item\label{iv:k69:item:mutations}
Apply \cref{night:P3K.59} to the preceding selected-source
input, with the same fixed scalar, full period functions,
Cartier line and finite cap. For its two mutation families
with fan bases
\[
 P_j=\begin{pmatrix}1&-j\\0&1\end{pmatrix},\qquad
 R_j=\begin{pmatrix}j+1&-j\\-1&1\end{pmatrix},\qquad j\geq0,
\]
the physical classes are
\[
 [\Phi_{P_j}]=-1-3j(j+1),\qquad
 [\Phi_{R_j}]=-7-24j(j+1)\pmod{28}\quad(j\geq0).
\]
Their complete variation matrices, stable derivatives and
native free pairs are those of the source and period maps in
that theorem. The second sequence has least positive period
seven and exact image \(\{1,13,17,21\}\).
\item\label{iv:k69:item:source-zero}
Use the marked E7 source of \cref{night:P3K.58,night:P3K.60},
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad
 G=(0,v),\qquad T_0(v)=v^2-2v,
\]
with line \(M_a=\mathcal O([aG]-[O])\), suspension over
\(-bG\), and one III-star cap. Its data are
\((a,b,m)=(1,2,4p)\) or \((2,1,4p-1)\), with \(p\geq1\),
either norm sign \(\nu=\pm1\), and each integral
\(c\delta\) annular twist and finite character of the construction.
The coalescing finite pair is ordinary. Use the initial fan
\(T\) or its reflection \(JT\), where \(J=\operatorname{diag}(-1,1)\).
Put \(A_{\rm scalar}=0\) in the first branch and
\(A_{\rm scalar}=3p-1\) in the second. The fixed-scalar
infinity physical returns are respectively \(0,-1\).
For \(\lambda=v^{km}\lambda_0\), with \(k\geq1\) and
\(\lambda_0\) in the common contracting range of the bounded
parameter surface, the infinity returns and source-zero sums are
\[
\begin{array}{c|cc}
 (a,b,m)&I_T&Z_T+Z_{JT}\\\hline
 (1,2,4p)&0&1\\
 (2,1,4p-1)&-1-2k(3p-1)&2+2k(3p-1).
\end{array}
\]
Together with the single-loop difference \(Z_{JT}-Z_T=a\),
these equations determine exactly the two-element set
\[
 (Z_T,Z_{JT})=(kA_{\rm scalar}+14e,
                 a+kA_{\rm scalar}+14e),\qquad e\in\{0,1\}.
\]
The smallest good case has pairs \((0,1)\) or \((14,15)\);
the reduced case \(p=k=1\) has pairs \((2,4)\) or \((16,18)\).
\end{enumerate}
The \((3,4)\) and coprime \((3\iota,4\upsilon)\) reference
families of \cref{night:P3F.25}, with
\(\iota,\upsilon\in\mathbb Z_{>0}\), have return zero, as does the
positive fan of \cref{night:P3K.65}. For the
negative fan in the latter construction, the positive \(r\)-loop
and the descended positive \(w=r^3\)-loop have classes
\(-3k\) and \(-k\), respectively, for \(k\in\mathbb Z_{>0}\),
with both primitive norm signs and every integral twist in its
stated source and cap data.
\end{theorem}
\begin{proof}
\medskip\noindent\textbf{Line, cap and parameter maps.}
\phantomsection\label{iv:k69:part:transfer}
Apply the line and cap constructions of \cref{night:P3K.68}
to each stated family's actual physical line, spinor bundle,
Hermitian metric and marked cap frames. The base and parameter
map is the identity on those data. In a receiving vector frame
\(e_{69}\), let \(e_{68}\) denote that same frame as the
supplying input. The comparison maps are
\[
 I_M(\mathfrak b,z e_{69})=(\mathfrak b,z e_{68}),\qquad
 I_U(\mathfrak b,\zeta e_{69}^*)=(\mathfrak b,\zeta e_{68}^*),
 \qquad I_E(\mathfrak b,\xi)=(\mathfrak b,\xi).
\]
Their inverses replace the subscript 68 by 69. Here \(\mathfrak b\)
includes the original source and parameter variables. The full
line multiplier \(h\) and spinor transition \(g\) are inserted
unchanged in the supplying construction, so these coefficient-one
maps glue with their stated inverses. All parameter dependence
and all original circle characters remain in those transitions.

Pulling back the \hyperref[iv:k68:part:hermitian-dual]{dual-line map}
by \(I_M,I_U\) gives
\[
 D_M:M^\times\longrightarrow U^\times,\qquad
 D_M(\xi)(\eta)=\frac{\langle\xi,\eta\rangle}{\|\xi\|^2},
 \qquad D_M(z e)=z^{-1}e^*,
 \qquad D_M=I_U^{-1}D_{M,68}I_M.
\]
The Hermitian form is linear in its second argument. The inverse
is \(z e^*\mapsto z^{-1}e\), for \(z\ne0\); the common full
frame transition is \(e'=he\), \(e'^*=h^{-1}e^*\).
The supplying identities give
\(D_M(z\xi)=z^{-1}D_M(\xi)\) and
\(c_1(U)=-c_1(M)\) on the same oriented quotient.
The physical normal chart of \cref{night:P3F.9} gives outward
meridian value one for \(U\). The page restriction of the Thom
class in \cref{night:P3K.6} is \(-c_1(M)\), and the graph-normal
Euler class in \cref{night:P3K.7} restricts to \(-2c_1(M)\).
Its square is \(4c_1(M)^2\). These are the source, graph and cap
maps whose real trace computes \(A_U\).

In the \hyperref[iv:k68:part:spinor-map]{supplying spinor construction} of \cref{night:P3K.68},
the coefficient dictionary is \(v=\xi\), with inverse \(\xi=v\),
and \(\varepsilon=\Omega\), where
\(\Omega(z,w)=z_1w_2-z_2w_1\). The induced maps on the
tautological lines and their duals have coefficient one in the
same frames, with coefficient-one inverses. Thus the full
spinor and determinant arrows in this application are
\[
 Q(z_1,z_2)=(\overline z_2,-\overline z_1),\qquad Q^{-1}=-Q,
 \qquad
 \Upsilon_{[\xi]}=T_{[v]}:
 L_{[Q\xi]}\longrightarrow L_{[\xi]}^*,\quad
 z\longmapsto\Omega(z,\cdot)|_{L_{[\xi]}}.
\]
Their supplied inverse and line square are
\[
 \Upsilon_{[\xi]}^{-1}(\varphi)
       =\frac{\varphi(\xi)Q\xi}{\|\xi\|^2},\qquad
 \Upsilon_{[\xi]}(Q\xi/\|\xi\|^2)=D_M(\xi).
\]
The inverse is independent of the nonzero representative \(\xi\).
The supplied relation \(Qg=gQ\) carries every full SU(2)
transition, and \(Q,-Q\) extend over the whole real spinor
four-disc. This retains both the antipodal base map of the
spinor arrow and the same-base reciprocal map of the punctured line.

Let \(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
On each physical product piece and on its corresponding supplying
piece use \((u,y')\mapsto(u,y')\), with the same inverse; on
each dual piece use \((u_U,y_U)\mapsto(u_U,y_U)\).
The two physical-to-dual cap arrows supplied by the
\hyperref[iv:k68:part:physical-transfer]{physical-transfer construction}
of \cref{night:P3K.68} therefore become
\begin{equation}
 (u,y')\longmapsto(Qu,\rho(y')),\qquad
 (u_U,y_U)\longmapsto(-Qu_U,\rho(y_U)).
 \label{iv:k69:eq:cap-square}
\end{equation}
Their transition compatibility, ambient determinant \(-1\) and
preservation of the radial boundary directions are those of the
supplied arrows in these identical piece frames.
In the receiving target coordinate \(\widehat u=-Qu_U\), the
inverse coordinate map is \(u_U=Q\widehat u\). Its transported
complex structure is \(-i\), and its circle law is
\(\widehat u(e^{-i\theta}u_U)=e^{i\theta}\widehat u(u_U)\).
The first cap factor is then \(-Q(Qu)=u\).
More explicitly, writing \(C\) for the forward arrow in
\eqref{iv:k69:eq:cap-square}, the full product square is
\[
 P_M(u,y')=(\rho(y'),u),\qquad
 \widehat P_U(u_U,y_U)=(y_U,-Qu_U),\qquad
 \widehat P_U C=P_M.
\]
The inverse formulas are \(P_M^{-1}(y,q)=(q,\rho(y))\) and
\(\widehat P_U^{-1}(y,q)=(Qq,y)\). Thus the coordinate
identity in the first factor includes the complete preceding
circle-character, line and cap changes.

For \(L=D_y^4\times S_q^3\), \(R=S_y^3\times D_q^4\),
the physical product arrows give \(-R,-L\); the dual product
arrows before the displayed target-coordinate change are
\((u_U,y_U)\mapsto(y_U,u_U)\) and its inverse, giving \(R,L\).
Each receiving pair maps to its corresponding supplying pair in
\eqref{iv:k68:eq:PL.1} and \eqref{iv:k68:eq:PL.2} by the
coefficient-one piece maps above, with the same inverse.
Applying those two transfer formulas gives
\begin{equation}
 \lambda_M(F)=-\Sigma_{F^{-1}}=\Sigma_F,\qquad
 \lambda_U(F)=\Sigma_{F^{-1}}=-\Sigma_F.
 \label{iv:k69:eq:transfer}
\end{equation}
The inverse equality uses the supplying opposite-collar
cancellation of the supported-disc clutch after the extending
\(L,R\) generators are removed, at the same original parameter
and full collar frames. Applying \cref{night:P3F.22} to its
positive Chern line gives
\(\mu(\Sigma_F)=A_M/28=-A_U/28\).

\medskip\noindent\textbf{Reference pages and native coordinates.}
\phantomsection\label{iv:k69:part:reference}
The page and rotating-normal comparisons of
\cref{night:P3K.26,night:P3K.28,night:P3K.30,night:P3K.32}
give \(k_U=-3H\), \(\ell_U=-24\chi\), with their
source, line, binding and root maps. Here \(K\) is the degree
called \(M\) in the latter two supplying calculations;
it is \(m\) for one cap and \(m_\infty m_0\) for two caps.
The quotient orientation stays fixed under \(D_M\), so
both odd characteristic pairings change sign and
\(A_M=H/2-\chi\). The Cox framing in
\cref{night:P3K.27,night:P3K.30} gives the integral equations
\[
 k_U=-m-n,\qquad \ell_U=-4m.
\]
Equivalently \(k_M=m+n\), \(\ell_M=4m\); hence
\(m=6\chi\), \(n=3H-6\chi=6A_M\).
The source and line evaluations in \cref{night:P3K.32}
transport these equations through the additional order-one
clutches with both signed determinants.

For the primitive rational pages, \(H=d\) and \(\chi=1\).
The four values \(d/2-1\) are \(3,6,9,14\).
The source, section, whole-fibre zero and ordinary cap in
\cref{night:P3K.10} give the \(d=8\) member. Its scalar
loop in \cref{night:P3K.27} is \(\lambda=e^{2\pi iv}\),
with winding one. The directed \(C_2\) arrow at \(T_1\)
in \cref{night:P3K.64} has right integer \(-1\), so its
\(T_2\) return is \(3-1=2\). The weighted degree-four page
in \cref{night:P3F.25} has \(H=14\), \(\chi=3\),
and gives \(7-3=4\). The complete reduced III page
calculation in \cref{night:P3K.24} gives
\(A_U=-(3l+2)\); the same dual-line map gives \(A_M=3l+2\).

\medskip\noindent\textbf{The fixed-curve flop.}
\phantomsection\label{iv:k69:part:fixed-edge}
Apply \cref{iv:correction:P3K.23} to the reference families
of item~\ref{iv:k69:item:reference}, with their original fixed
edge, parameter clutch, cap frames and full period units.
The exterior input map is
\(I(y,q)_{69}=(y,q)_{23}\), with inverse
\(I^{-1}(y,q)_{23}=(y,q)_{69}\); it keeps the source and
parameter. The supplying physical Hopf coordinate is
\(q_H=q\), with inverse \(q=q_H\). Thus the common-link
and exterior arrows of \cref{iv:k23:eq:K23.3,iv:k23:eq:K23.4}
give the full receiving maps
\[
 \Psi=I^{-1}TI,\qquad
 \Psi(y,q)=(q^{-1}yq,q),\qquad
 \Psi^{-1}(y,q)=(qyq^{-1},q).
\]
The parameter-dependent Cox actions, common central endpoint
and complete bounded-unit collar maps are the supplying
\hyperref[iv:k23:part:products]{two resolution products}
on these same input charts. The relative generators here are
\((L,R,C)_{69}=(L,R,\mathcal C)_{23}\), with the inverse
dictionary in the same order. Hence \cref{iv:k23:eq:K23.6}
applies as
\[
 \Psi(L^mR^nC^s)\Psi^{-1}=L^{-n}R^{m+2n}C^{s+n},
 \qquad
 (m',n',s')\longmapsto(n'+2m',-m',s'+m')
\]
for its inverse coordinate map, with \(s,s'\in\mathbb Z/28\).
The supplied marked Hopf integer is \(n=6A_M=-6A_U\).
The supplied oriented plumbing and physical cap map give
\([C]=1\), while the extending \(L,R\) maps give
\(s=A_M\pmod{28}\). Thus the input to the fixed-edge
formula \eqref{iv:k23:eq:K23.1} is exactly the reference
integer here. Its values at \(A_M=3,6,9,14,4\) are
\(21,14,7,14,0\) modulo 28, respectively.

\medskip\noindent\textbf{The selected source and its vertical fans.}
\phantomsection\label{iv:k69:part:vertical}
The \hyperref[iv:k42:part:cartier-cox]{Cartier-to-Cox map}
of \cref{night:P3K.42} and both cap products in
\cref{night:P3K.68} give
\((k_U,\ell_U)=(6,0)\), hence
\((k_M,\ell_M)=(-6,0)\), \(A_M=-1\), and native
free pair \((0,-6)\). The inverse cylinder in
\cref{night:P3K.50} has endpoint \(L^6\), extends over
the normal four-disc, and gives
\(\Phi_O=\Phi_H\psi_1\) with ordinary pair \((6,-6)\)
and the same central coordinate. The orbit and stable-derivative
prisms of \cref{night:P3K.51,night:P3K.52} give the three
native pairs \((0,-6),(0,-6),(-6,0)\). The common-link
conjugation adds their right integers to \(-1\), giving
\((-7,-7,-1)=(21,21,27)\) modulo 28.

The half-source arrow of \cref{night:P3K.45} includes
\(\rho\mapsto-\rho\), with unchanged scalar and finite-cap data.
Its Tate coordinate map is
\((Z,V,q_T)\mapsto(q_T/Z,V,q_T)\), with the same inverse.
Its theta/Cartier map and finite-cap extensions preserve the
physical circle and the complex fibre orientation. Its two
successive half transports have composites \(\beta\alpha\)
and \(\alpha\beta=\alpha(\beta\alpha)\alpha^{-1}\).
Thus the reflected initial return has the same class \(-1\).

On \(T_n\), the source/line and period maps of
\cref{night:P3K.56} are
\[
 Z_n=Z,\qquad V_n=Z^{-n}V,\qquad h_n=hB^n,\qquad B_n=B,
\]
with inverse \(V=Z_n^nV_n\), \(h=h_nB^{-n}\).
They keep the complete bounded units and the physical height.
The native right integers \(6n-6\) and \(-6n\) lead to
\(T_{n-1}\) and \(T_{n+1}\), respectively. Hence
\[
 s_{n+1}-s_n=-6n,\qquad s_0=-1.
\]
The inverse arrow gives the same recurrence for negative \(n\),
so telescoping yields \(s_n=-1-3n(n-1)\) for every integer.
The integral relabellings of the two periodic triangles in
\cref{night:P3K.56} cover every lattice-basis fan with a
physical vertical edge. The change under \(n\mapsto n+28\)
is \(28(-6n-81)\). For \(n=0,\ldots,14\), the residues are
\[
 27,27,21,9,19,23,21,13,27,7,9,5,23,7,13.
\]
Together with \(s_{1-n}=s_n\), these values give the stated
image over all integers.

\medskip\noindent\textbf{The two mutation families.}
\phantomsection\label{iv:k69:part:mutations}
Apply \cref{night:P3K.59} to the same positive \(\rho\)-loop,
fixed nonzero scalar, finite cap, Cartier line and full period
functions as in item~\ref{iv:k69:item:source-fans}.
The source, parameter, root and finite-character input maps
are identities on those original data, with the same inverses.
In the supplying source coordinates, write the full period
matrix as
\(\Pi=\left(\begin{smallmatrix}\kappa&g\\\alpha&\eta\end{smallmatrix}\right)\),
where \(\eta=\lambda\beta\). These are the original functions
of the physical height \(q\) and the source parameter.

The two receiving fan bases are exactly the supplying
\(P_j,R_j\), with inverse matrices in
\cref{iv:k59:eq:CF.14,iv:k59:eq:CF.18}. Their character
maps and inverses on \(Z,V\ne0\) are
\[
 (x_j,y_j)=(ZV^j,V),\qquad (Z,V)=(x_jy_j^{-j},y_j),
\]
\[
 (X_j,Y_j)=(ZV^j,ZV^{j+1}),\qquad
 (Z,V)=(X_j^{j+1}Y_j^{-j},Y_j/X_j),\qquad q'=q.
\]
For either basis \(P\), the full period-label and coefficient
maps, with their inverses, are
\[
 d'_s=\prod_h d_h^{P_{hs}},\qquad
 d_h=\prod_s(d'_s)^{(P^{-1})_{sh}},
\]
\[
 \Pi^P_{rs}=\prod_{h,t}\Pi_{ht}^{(P^{-1})_{rh}P_{ts}},\qquad
 \Pi_{ht}=\prod_{r,s}(\Pi^P_{rs})^{P_{hr}(P^{-1})_{st}}.
\]
This is \cref{iv:k59:eq:CF.7} in the same original variables;
all coefficients are evaluated at the same \(q,\rho,\lambda\).
For \(P_j\) it gives the complete matrix
\cref{iv:k59:eq:horizontal-units}; the \(C_1\) step carries
it to the full \(R_j\) matrix and reciprocal in the
\hyperref[iv:k59:part:adjacent-family]{adjacent-family construction} of \cref{iv:correction:P3K.59}.
On the common complements of the zero sections, the complete
cone and native-chart arrows, including their reciprocal
domains and height-zero charts, are
\cref{iv:k59:eq:CF.4,iv:k59:eq:CF.5,iv:k59:eq:second-vertex}.
For \(C_1\), retain the target normal exchange
\(S(u,v)=(v,u)\), with inverse \(S\), and its full
unitary path and reciprocal in \cref{iv:k59:eq:CF.6a}.

Let \(\Phi_a\) be those actual original-to-native chart maps.
For each original source-line arrow
\(F_{ba}(p,L)=(f_{ba}(p),c_{ba}(p)L)\), the receiving
arrow and inverse are
\[
 F^{\rm nat}_{ba}=\Phi_bF_{ba}\Phi_a^{-1},\qquad
 (F^{\rm nat}_{ba})^{-1}=\Phi_aF_{ba}^{-1}\Phi_b^{-1},
\]
\[
 F_{ba}^{-1}(p',L')=
 (f_{ba}^{-1}(p'),c_{ba}(f_{ba}^{-1}(p'))^{-1}L').
\]
On the finite cap \(\Phi_{\rm cap}=1\); an attachment
\(G\) becomes \(\Phi_aG\), with inverse
\(G^{-1}\Phi_a^{-1}\). These are precisely the maps in
\cref{iv:k59:eq:source-conjugation}, so they carry the full
root action, line character, closing and collar germ.
On the supplying filled single-star exteriors the applied map
and reset are \(T(y,q_H)=(q_H^{-1}yq_H,q_H)\) and
\(\mathcal R(y,q_H)=(\mathcal Jy,\mathcal Jq_H)\), where
\(\mathcal J(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3\).
The exact notation dictionary is \((\mathcal R,\mathcal J)=(U,J)_{59}\),
with the same inverse dictionary. Let \(\Lambda^-_\theta\) and
\(\Lambda^+_\theta\) be its original-to-product charts over the
original source-loop angle. Their full exterior arrow and reciprocal are
\[
 X_\theta=(\Lambda^+_\theta)^{-1}\mathcal RT\Lambda^-_\theta,
 \qquad
 X_\theta^{-1}=(\Lambda^-_\theta)^{-1}T^{-1}\mathcal R^{-1}
                    \Lambda^+_\theta,
 \quad T^{-1}(z,r)=(rzr^{-1},r),\quad\mathcal R^{-1}=\mathcal R.
\]
They are the same full \cref{iv:k59:eq:full-reset} source
and target charts. For the original exterior-closing arrows
\(c^\pm\), their supplied square is
\(X_{2\pi}c^-=c^+X_0\), with the reciprocal square obtained
from the displayed inverses.

The integral meridian and relative-cycle bases are the same
ordered \(e_i,D_i\) as in the supplying trace map, with
coefficient-one inverse basis maps. Thus \(V,\delta,s\)
are its ordinary variation, ambient derivative and physical
central coordinate. On a selected star put \(a=V_{ii}\),
\(b=\delta_i\), with target label \(i'=(2,2,0)_i\).
The exact ordinary/native dictionary is
\[
 m_{\rm O}=-\frac{a+b}{2},\qquad n=\frac{b-a}{2},\qquad
 m_{\rm N}=m_{\rm O}-6,
 \qquad a=-m_{\rm N}-n-6,\quad b=-m_{\rm N}+n-6.
\]
It has the supplying parity domain \(a\equiv b\pmod2\).
Here \((m_{\rm O},m_{\rm N})=(m,\mu)_{59}\), with inverse
\((m,\mu)_{59}=(m_{\rm O},m_{\rm N})\).
The full inverse-cylinder maps of
\cref{iv:k59:eq:ordinary-native} preserve \(n,s\) and give
these mutually inverse left-coordinate maps. The selected
update is therefore the application of \cref{iv:k59:eq:CF.10}:
\[
 V'_{i'i'}=a,\qquad \delta'_{i'}=2a-b,\qquad
 s'=s+(b-a)/2.
\]
On these coefficient triples the map
\((a,b,s)\mapsto(a,b,s+\varepsilon)\),
\(\varepsilon\in\mathbb Z/28\), has inverse translation by
\(-\varepsilon\) and commutes with this update. This is the
constant-initial-difference identity for the central recurrence.

The supplying initial orbit and derivative matrices are those
of \cref{night:P3K.51,night:P3K.52}; its actual initial
coordinate is \(s_0=-1\), supplied by the original physical
line and cap maps before any flip. The full
constructed \(C_0\) and \(C_1\) arrows satisfy
\(P_jQ_0=P_{j+1}\), \(P_jQ_1=R_j\); their native right
integers are \(-6(j+1)\) and \(-21j(j+1)-6\).
Thus the same supplied recurrence has
\(s(P_{j+1})-s(P_j)=-6(j+1)\).
Applying \cref{iv:k59:eq:CF.15,iv:k59:eq:CF.16,iv:k59:eq:CF.19}
gives exactly
\[
 s(P_j)=-1-3j(j+1),\qquad s(R_j)=-7-24j(j+1),\quad j\ge0.
\]
In \(\mathbb Z/28\), the latter is \(21+4j(j+1)\).
The complete \(R_j\) matrix for \(j\ge1\) is
\cref{iv:k59:eq:adjacent-invariants}. At \(j=0\), the
zero-weight formula \cref{iv:k59:eq:CF.13} retains the actual
fixed-star evaluations; its selected target pair is \((-12,6)\),
and the same return formula gives \(s(R_0)=21\).
Finally the supplying exact residue calculation gives least
period seven and image \(\{1,13,17,21\}\) for \(R_j\),
with the original ordered residues \(21,1,17,13,17,1,21\).

\medskip\noindent\textbf{Infinity and the scalar endpoint square.}
\phantomsection\label{iv:k69:part:infinity}
The \hyperref[iv:k57:part:stokes]{residue and collar calculation}
and \hyperref[iv:k57:part:scalar-order]{scalar-order calculation}
in \cref{night:P3K.57} use the period-one connection for \(U\)
and give \(A_U=0,1\). Through
\eqref{iv:k69:eq:transfer}, its fixed-scalar physical returns
are \(0,-1\). On the fixed \(\epsilon\)-chart, the source comparison is
\[
 v=\epsilon^{-2}-1,\qquad
 (X,Y,T)=(\epsilon^{-2}x,\epsilon^{-3}y,\epsilon^{-4}t),
 \qquad \epsilon=1/\rho.
\]
It sends
\[
 y^2=x^3+(3\epsilon^2-2)x^2+tx+
       \epsilon^2(1-\epsilon^2)^2,\qquad
 G=(0,\epsilon-\epsilon^3)
\]
to the displayed marked E7 source. Its inverse on
\(\epsilon\ne0\) keeps \(\epsilon\) and sends
\((X,Y,T)\) to
\((\epsilon^2X,\epsilon^3Y,\epsilon^4T)\).
The complete Cartier, root and annular comparison of
\cref{night:P3K.58} carries this map, its inverse, the
\(D^{-4}\) root endpoint, the reduced doubled lattice period
and the quadratic scalar cochain. It preserves the full
suspension scalar and both norm signs.

We keep the endpoint directions explicit. Put
\(q_1=T-T_0(v)\), \(q_\infty=1/T\),
\(h=1-T_0(v)q_\infty\), so \(q_1=q_\infty^{-1}h\).
On a logarithmic parameter cut let
\(\tau=\log v/(2\pi i)\) and
\(s_\infty=\log q_\infty/(2\pi i)\). The annular map is
\(F_\tau=F_0+\nu k\tau s_\infty\delta\); its inverse
subtracts that cap-side translation and then applies
\(F_0^{-1}\). For an integral cut change \(w\), the
forward line arrows and their commuting square are
\begin{equation}
 R_w^{\rm ord}=q_1^{\nu kw},\qquad
 R_w^{\rm cap}=h^{\nu kw},\qquad
 F_{\tau+w}R_w^{\rm ord}=R_w^{\rm cap}F_\tau.
 \label{iv:k69:eq:endpoint-square}
\end{equation}
Their inverse arrows have the negative exponents. The ordinary
arrow is its full integral period reindexing at the cusp;
the cap arrow is an extending invariant unit. Both keep the
source, line and finite characters. The physical return uses
the inverse forward arrow after parallel transport.

On the four-holed parameter surface in \cref{night:P3K.58},
the cut word is \(\gamma_+\gamma_0\gamma_-\gamma_\infty=1\),
with winding integers \(1,0,1,-2\). Their endpoint arrows
compose to \(R_0=1\). The slit transports and a contraction
of the cut boundary give
\(\Phi_\infty\Phi_-\Phi_0\Phi_+\simeq\operatorname{Id}\).
The local source map at \(\rho=0\) is the selected family
of \cref{night:P3F.56}; its analytic parameter has nonzero
complex derivative, and its scalar ratio has an extending
logarithm. Thus its class is \(-1\). The half-source map
identifies the other source-zero lift with the \(JT\) object.
Passing to the oriented return group gives
\[
 Z_T+Z_{JT}+S+I_T=0,\qquad S=-1.
\]

The scalar root along the positive infinity loop is
\[
 r=\epsilon^{-2k}(1-\epsilon^2)^k r_0,\qquad r_0^m=\lambda_0.
\]
The unit factor has an extending logarithm. Its logarithmic
homotopy in the same source/cap family leaves winding \(-2k\)
in the independent root-scalar parameter. The product-parameter
square, with \eqref{iv:k69:eq:endpoint-square}, therefore gives
\[
 I_T=I_{\rm fixed}-2kA_{\rm scalar}.
\]
The reference page calculation gives scalar values \(0\) and
\(3p-1\). The
\hyperref[iv:k62:part:c2-bordism]{diagonal characteristic bordism}
of \cref{night:P3K.62}, with its parameter-constant outer
normal maps and common scalar gauge, gives those same integers
on the reflected fan. Substitution gives the theorem's table and
\[
                    Z_T+Z_{JT}=a+2kA_{\rm scalar}.
\]

\medskip\noindent\textbf{The single-loop source-zero difference.}
\phantomsection\label{iv:k69:part:source-zero}
The single native product and its double pullback in
\cref{night:P3K.60} use \(v(\tau)=v_*e^{2\pi i\tau}\)
and the full functions \(g(q,v(\tau)),\eta(q,v(\tau))\).
After period reindexing the bounded seam is
\(E=(g^{-\nu k},\eta^{-\nu k})\). Choose a smooth
cutoff \(\zeta\), zero on the initial parameter collar
and one on the terminal collar. On the cut family put
\[
 W_\tau(Z,V,q)=(A_\tau Z,D_\tau V,q),\qquad
 A_\tau=e^{\nu k\zeta(\tau)\log g},\qquad
 D_\tau=e^{\nu k\zeta(\tau)\log\eta}.
\]
Its inverse negates both exponents at the same \(q,v(\tau)\).
Thus \(W_1E=W_0=1\) on full parameter collars.
The double product is
\[
 W^{(2)}_{j+\tau}=W_\tau E^{-j},\qquad j=0,1,
 \qquad (W^{(2)}_{j+\tau})^{-1}=E^jW_\tau^{-1}.
\]
The two collars agree with every derivative, and the ordinary
and cap forward arrows square under this same pullback.
Extending the velocity from a cusp collar by a cutoff and
combining it with the family connection gives global parallel
transport on the compact parameter interval. Its flow is complete;
on the exterior and cap it uses the same source family and
the same closing arrow in \eqref{iv:k69:eq:endpoint-square}.
The full Cox lift for its coefficients \(A,D\) is
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
\]
It preserves \(q=a_0a_1c_0c_1\), with inverse obtained by
replacing \(A,D\) by their reciprocals at the same \(q\).
It carries both resolution charts, their complete units and
the common-link map \(\Psi\). Thus the double native return
is the square of the single native return in the relative group.
Its free pair is \((2-2a,2a)\); injectivity of multiplication
by two on the free integral coordinates gives \((1-a,a)\)
for the single return. The same single-loop conjugation by
\(\Psi\) therefore gives \(Z_{JT}-Z_T=a\).
Subtracting that equation from the paired sum yields
\(2(Z_T-kA_{\rm scalar})=0\) in \(\mathbb Z/28\).
For an integer representative \(z\), \(28\mid2z\) is
exactly \(14\mid z\), so the kernel is \(\{0,14\}\).
Both displayed ordered pairs satisfy both congruences, which
establishes exactly their two-element solution set.

The \((3,4)\) and coprime \((3\iota,4\upsilon)\) reference
pages have \(R\cdot O=0\), and hence index zero, by their
page calculation and oriented source-parameter descent in
\cref{night:P3F.25}. The positive fan in
\cref{night:P3K.65} has its constructed zero reference.
Its directed negative-to-positive source, line and cap map
has the native right exponents used in the same conjugation
formula. Starting from zero gives the stated \(-3k\) and
\(-k\) classes on the two specified loops.
\end{proof}

\subsection{Two scalar flops of the primitive family}\label{iv:sec:k70-remainder}\label{iv:sec:k70}

\begin{theorem}[Two scalar flops of the primitive family]\hypertarget{tag-02VI}{}\label{night:P3K.70}
\StatementRecord{night:P3K.70}{proved}{02VI}{\SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.51}, \SeriesRef{night:P3K.52}, \SeriesRef{night:P3K.54}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}}
Use the rational elliptic source, marked section, line and translation section
\begin{equation}
\begin{gathered}
y^2=x^3-3f(t)x+2g(t),\qquad
f=(t^2+1)^2+t,\\
g=(t^2+1)^3+\tfrac32t(t^2+1)+\tfrac38,\qquad
G=(t^2+1,\sqrt3/2),\\
\mathcal M=\mathcal O(8G-O),\qquad Q=G.
\end{gathered}
\label{iv:k70:eq:source}
\end{equation}
Choose any one of the four marked simple roots \(\tau\) of
\(48t^4+8t^3+96t^2+72t+57\) as the whole-fibre linearization zero.
Use the ordinary order-one logarithmic cap at \(t=0\) of
\cref{night:P3K.10}, the primitive scalar parameter \(\lambda=r\),
the forward closing \(t/(t-\tau)\), and the source, line and cap
maps of that construction.

In the original Tate/source and line period lattice take the ordered basis
\[
 v=(2,-1),\qquad w=(-1,1),
\]
and the periodic triangles \((n,n+v,n+w)\) and
\((n+v,n+w,n+v+w)\), for every \(n\in\mathbb Z^2\).
The resulting holomorphic sphere family has positive single-loop return
\[
 [\Sigma_\Phi]=11\quad\hbox{in }\mathbb Z/28,
 \qquad \mu(\Sigma_\Phi)=11/28\pmod{\mathbb Z}.
\]
The two ordered Cox flops constructed below have initial, intermediate
and final physical classes \(3,21,11\). For the forward seam
\((z,1)\sim(\Phi(z),0)\), its mapping torus is diffeomorphic to
\((S^1\times S^6)\#\Sigma_\Phi\) and has Eells--Kuiper invariant
\(11/28\) for both spin structures. It therefore admits no
diffeomorphism with \(S^1\times S^6\) in either orientation, by
\cref{night:P3F.24} and the physical transfer of \cref{night:P3K.68}.
The calculation concerns this source, cap, scalar loop and ordered pair
of flops.
\end{theorem}
\begin{proof}
\medskip\noindent\textbf{The source, periods and closing}
\phantomsection\label{iv:k70:part:family}

Put \(M=\mathcal M\); the suspension translates by \(-G\).
Substitution in \eqref{iv:k70:eq:source} gives \(y(G)^2=3/4\), and
\[
 f^3-g^2=-\frac{48t^4+8t^3+96t^2+72t+57}{64}.
\]
The numerator is coprime to its derivative and to \(f\) and \(g\).
At \(t=0\) it equals 57. Thus the four marked choices are simple
nodal fibres and the cap fibre is regular. The full source, root, line,
properness and sphere constructions are those of
\cref{night:P3K.10,night:P3K.22}; each flop below carries their common
exterior and the same cap overlap map. Set \(q=t-\tau\).

For this family the scalar winding, page height and Euler characteristic
are \(J=1,H=8,\chi=1\). We retain these three symbols in the displayed
calculation to show each contribution. On the degree-two parameter cover
the full cusp periods are
\begin{equation}
h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B:(Z,V)\mapsto(\varsigma Z,q\eta V),\qquad \eta=\lambda\beta.
\label{iv:k70:eq:NV.1}
\end{equation}

The units \(\kappa,\alpha,\varsigma,\beta\) are independent of the scalar.
Their inverse period maps divide the two coordinates by the displayed
multipliers. The forward closing is \(q^e u(q)\), where here
\(e=-1\) and \(u=t\). Reindexing by the full \(B^{-e}\) retains
its source multiplier. Write \(\upsilon\in[0,1]\) for the normalized
single cut. On the double cut put \(\theta=\pi(j+\upsilon)\),
\(j=0,1\); its inverse on lap \(j\) is
\(\upsilon=\theta/\pi-j\). Thus \(0\leq\theta\leq2\pi\), and the
pulled-back scalar has winding \(2J\) in this angular coordinate.
The cut map of \cref{night:P3K.64} is
\(C_\upsilon(Z,V)=(A_\upsilon Z,D_\upsilon V)\), with inverse
\((A_\upsilon^{-1}Z,D_\upsilon^{-1}V)\) at the same \(q\).
Its terminal map cancels the full bounded seam \(E\), including
the unit \(t\), on whole collars. Its literal double pullback is
\[
 C^{(2)}_{j+\upsilon}=C_\upsilon E^{-j},\qquad
 (C^{(2)}_{j+\upsilon})^{-1}=E^j C_\upsilon^{-1},\qquad j=0,1.
\]
The ordinary and finite-cap endpoint squares are pulled back by the same
degree-two parameter map.

Use vertex charts \((a,b,c)\) and \((u,v,w)\), with \(q=abc=uvw\).
The three full transition rows are
\[
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&\kappa\alpha bc&\alpha^{-1}ab&\kappa^{-1}b^{-1}\\
 C_1&\varsigma\eta bc&\eta^{-1}c^{-1}&\varsigma^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}
\]
Use the native quaternion frame of \cref{iv:k30:eq:quaternion-frame}.
The native fixed star has coordinates
\begin{equation}
(z,n_0,n_1)=(b,a,c),\qquad
 (z',n'_0,n'_1)=(\kappa w,\alpha v,(\kappa\alpha)^{-1}u).
\label{iv:k70:eq:NV.2}
\end{equation}

These give \(z'=z^{-1}\), \(n'_i=zn_i\), whose inverse is
\(z=(z')^{-1}\), \(n_i=z'n'_i\). Its quaternion is
\begin{equation}
q_H=(1+jz)(n_0+j\overline{n_1}).
\label{iv:k70:eq:NV.3}
\end{equation}

This is the normal map in \cref{night:P3K.30}, with ordered weights
\((-1,+1)\) on \((n_0,n_1)\). The physical circle is right
multiplication by \(e^{-i\phi}\). Thus the base and normal marking
is that of the relative pair in \cref{night:P3K.69},
item~\ref{iv:k69:item:reference}.

The extending origin of \cref{night:P3K.30} is a reference-to-current
map; its inverse gives closed coordinates. With linear cutoff and
\(\varsigma=U^{-1}\), \(\eta=\lambda W^{-1}\), the current-to-reference cut
map differs from that inverse by the physical-circle factor
\begin{equation}
\exp\bigl(\pi i eJ(\upsilon^2+\upsilon)\bigr)
\label{iv:k70:eq:NV.4}
\end{equation}

Its inverse is its complex conjugate, and both endpoints are one.
It acts on the whole source and finite-cap family and commutes with
every period. Carrying the connection by this based action preserves
the relative return. The protected cutoff replaces the linear one
through the actual interval logarithms of the bounded source and line
factors, all with zero endpoint values. Multiplying those logarithms
by a real interpolation parameter gives a based homotopy of the complete
star products. The normal-rescaling flow of \cref{night:P3K.64}
carries their higher \(q\)-jets and fixed collars.

\medskip\noindent\textbf{The native-to-ordinary cylinder}
\phantomsection\label{iv:k70:part:native-ordinary}

Let \(N=n_0+j\overline{n_1}\). The ordinary doubled products are
\begin{equation}
T_i(N)=H_JNH_{l_i-J},\qquad(l_0,l_1,l_2)=(2J,0,2J).
\label{iv:k70:eq:NV.5}
\end{equation}

Here the based quaternion contractions are
\[
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
 (\sin\vartheta(s)+j\cos\vartheta(s))^{-1},
\]
with the smooth protected radial function in
\eqref{iv:k55:eq:GF.9} of \cref{night:P3K.55}.
They have norm one, inverse quaternion conjugate,
\(H_d(0,\theta)=1\), \(H_d(1,\theta)=e^{id\theta}\), and value
one at both angular parameter endpoints. The full ordinary product
also carries the original based logarithms of every nonzero unit.
Its inverse is \(N\mapsto H_J^{-1}N H_{l_i-J}^{-1}\).
On the fixed star its exact map is
\begin{equation}
q_H\longmapsto (U(z)H_JU(z)^{-1})q_HH_J,
 \qquad U(z)=\frac{1+jz}{\sqrt{1+|z|^2}}.
\label{iv:k70:eq:NV.6}
\end{equation}

The inverse multiplies on the left by \(UH_J^{-1}U^{-1}\) and on
the right by \(H_J^{-1}\). Substitution of \(N\) in
\eqref{iv:k70:eq:NV.3} gives this map in the stated order.
The opposite vertex has the full factors \(\eta/\alpha\) and
\(\kappa\alpha\). Thus the same map glues on both protected collars
of \eqref{iv:k70:eq:NV.2}.

For its degree on the closed Hopf-base--parameter cycle, the homotopy
\(UH_J((1-v)s+v,\theta)U^{-1}\), \(0\leq v\leq1\), joins the
left factor to \(\exp(\iota J\theta)\), where \(\iota=UiU^{-1}\).
At the outer radial end the map is fixed; at the other pole it is
independent of the base angle, and both parameter endpoints stay one.
In the native Hopf orientation \(\iota\) has degree one. The positive
quaternion volume therefore gives
\[
 \frac{1}{2\pi^2}\int_{S^2}\!d\mathrm{area}
       \int_0^{2\pi}J\sin^2(J\theta)\,d\theta=2J.
\]
The right factor depends only on radius and parameter and has zero
third degree. The \hyperref[iv:k64:part:native-cylinder]{inverse-cylinder
construction} of \cref{night:P3K.64} extends
over the normal four-disc and has endpoint \(L^{-2J}\).
Consequently the ordinary pair equals the native pair minus
\((2J,0)\), with the full boundary products just specified.

The single native pair in \cref{night:P3K.69},
item~\ref{iv:k69:item:reference}, is \((6\chi,3H-6\chi)\).
Its actual double pullback has pair \((12\chi,6H-12\chi)\), so
\begin{equation}
(m_0^{\rm ord},n_0^{\rm ord})
       =(12\chi-2J,6H-12\chi).
\label{iv:k70:eq:NV.7}
\end{equation}

The ambient-to-product frame identity
\eqref{iv:k31:eq:relative-pair} of \cref{night:P3K.31} is
\(2n_i=\delta_i-V_{ii}\), \(m_i^{\rm rel}=-V_{ii}-n_i\).
Its proof retains the source-to-normal derivative shear, its invertible
triangular contraction and the exact stable-frame pairing from
\cref{night:P3K.29}. Applied to this product it gives
\begin{equation}
V_{00}=2J-6H,\qquad \delta_0=2J+6H-24\chi.
\label{iv:k70:eq:NV.8}
\end{equation}

The physical double return is \(2(H/2-\chi)\) by the same parameter
pullback and \cref{night:P3K.68}.

\medskip\noindent\textbf{The complete initial prism data}
\phantomsection\label{iv:k70:part:initial-data}

The full orbit and stable-derivative traces in \cref{night:P3K.64} have
\begin{equation}
I=(-2J,2J,-2J),\qquad W=(2J,0,0).
\label{iv:k70:eq:NV.9}
\end{equation}

Use the generic vertex paths and rank-one endpoint caps of
\cref{night:P3K.51,night:P3K.52}. The two vertex coefficient maps are
\[
 (a,b,c)\mapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u,v,w)\mapsto(ADu,D^{-1}v,A^{-1}w),
\]
with reciprocal inverses at unchanged \(q\). They commute with the
physical circle and make the endpoint traces parameter-independent.
The oriented prism identities give
\begin{equation}
\operatorname{Var}(D_1)=2J(m_0+m_1),\qquad
 \operatorname{Var}(D_2)=2J(-m_0+m_2),\qquad
 \delta_1=-2J,\quad\delta_2=2J.
\label{iv:k70:eq:NV.10}
\end{equation}

Here \(\Delta x_1=D_1\), \(\Delta x_2=-D_2\), and
\(\operatorname{Var}(\Delta x)=[K\partial x]\).
The positive complex meridians and their integral dual cycles are those
of \cref{night:P3K.29}. Doubling the exterior proves symmetry of
variation, by preserving \(m_i\cdot D_j=\delta_{ij}\) and
\(D_j\cdot m_i=-\delta_{ij}\). Together with
\eqref{iv:k70:eq:NV.8}, this determines
\begin{equation}
V_0=\begin{pmatrix}
 2J-6H&2J&-2J\\2J&2J&0\\-2J&0&2J
 \end{pmatrix},\qquad
 \delta_0^{\rm vec}=
 \begin{pmatrix}2J+6H-24\chi\\-2J\\2J\end{pmatrix}.
\label{iv:k70:eq:NV.11}
\end{equation}

Thus every off-diagonal entry and both nonfixed diagonal entries come
from the actual separate native products and the closed doubled
ordinary product.

\medskip\noindent\textbf{The Cox rulings and selected-meridian reset}
\phantomsection\label{iv:k70:part:ruling-reset}

The first flip is \(C_0\), with
\begin{equation}
P_1=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 (Z',V')=(ZV,V).
\label{iv:k70:eq:NV.12}
\end{equation}

The inverse character map is \((Z,V)=(Z'/V',V')\).
The two other-ruling charts in \eqref{iv:k59:eq:CF.5} of
\cref{night:P3K.59} are
\[
 (z,n_0,n_1)\mapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\mapsto(n_1/n_0,zn_0,n_0).
\]
On their common-complement domains the inverses are respectively
\((\zeta,u,v)\mapsto(u/v,\zeta v,v)\) for \(v\ne0\), and
\((\zeta',u',v')\mapsto(u'/v',v',\zeta'v')\) for \(v'\ne0\).
The new transition is
\(\zeta'=\zeta^{-1}\), \((u',v')=\zeta(u,v)\).
Both quotient charts arise from the full rank-one matrix
\[
 \begin{pmatrix}n_0&n_1\\zn_0&zn_1\end{pmatrix},
\]
so they give the two resolution charts, including the exceptional
rulings. Their height is exactly \(\zeta uv=zn_0n_1=q\).

Write the full old period-unit matrix as
\(\mathsf U=\left(\begin{smallmatrix}\kappa&\varsigma\\\alpha&\eta\end{smallmatrix}\right)\).
These are the full periods of \eqref{iv:k55:eq:GF.2}--\eqref{iv:k55:eq:GF.3}.
For a basis change \(Q_i\), \eqref{iv:k59:eq:CF.7} gives the complete new units
\[
 \mathsf U'_{rs}=\prod_{h,j}
       \mathsf U_{hj}^{(Q_i^{-1})_{rh}(Q_i)_{js}}.
\]
The new period generators are the columns of \(Q_i\), and their
inverse change uses \(Q_i^{-1}\). The character change uses the rows of \(Q_i^{-1}\),
so every \(q\)-exponent is the corresponding entry of
\(Q_i^{-1}Q_i=I\). The inverse monomial unit map uses the same formula
with \(Q_i^{-1}\). In the two cases used here,
\[
 \mathsf U'_0=\begin{pmatrix}
 \kappa\alpha&\varsigma\eta/(\kappa\alpha)\\
 \alpha&\eta/\alpha
 \end{pmatrix},\qquad
 \mathsf U'_1=\begin{pmatrix}
 \mathsf U_{11}/\mathsf U_{12}&\mathsf U_{12}\\
 \mathsf U_{11}\mathsf U_{21}/(\mathsf U_{12}\mathsf U_{22})&
 \mathsf U_{12}\mathsf U_{22}
 \end{pmatrix}.
\]
The second expression is applied to the first transformed matrix for
the second flop. Every multiplier retains its full nonconstant unit
and based logarithm. The cut map transforms by the same characters,
with inverse characters and the same finite-cap overlap.

Apply \cref{iv:lemma:cox-hopf-action} in these native Cox
coordinates. Write
\(u_a=a_0+ja_1\), \(v_c=c_0+j\overline{c_1}\),
\(q_H=u_av_c\), \(\iota=u_aiu_a^{-1}\), \(\nu=v_c^{-1}iv_c\).
The dictionary with its quaternion and sphere coordinates is
\((u,v,h,k)=(u_a,v_c,\iota,\nu)\), with inverse
\((u_a,v_c,\iota,\nu)=(u,v,h,k)\).
Its two product maps become \([a,c]\mapsto(\iota,q_H)\)
and \([a,c]\mapsto(\nu,q_H)\). Their inverses use the
two Hopf charts in \cref{iv:cox:eq:hopf-inverses}: first
\(u_a=u_\iota,\ v_c=u_\iota^{-1}q_H\), and second
\(v_c=u_\nu^{-1},\ u_a=q_Hu_\nu\).
For arbitrary integer weights \((A_0,A_1,C_0,C_1)\), set
\[
 a_\theta=e^{i(A_0-A_1)\theta/2},\quad
 b_\theta=e^{i(C_0-C_1)\theta/2},\quad
 S=A_0+A_1+C_0+C_1.
\]
The full identity in \cref{iv:k40:eq:SF.8} now reads
\[
 \iota'=a_\theta\iota a_\theta^{-1},\quad
 \nu'=b_\theta^{-1}\nu b_\theta,\quad
 q_H'=a_\theta e^{\iota S\theta/2}q_Hb_\theta
       =a_\theta q_He^{\nu S\theta/2}b_\theta.
\]
The corresponding Cox-factor maps are
\(u_a'=a_\theta u_a e^{i(A_0+A_1)\theta/2}\) and
\(v_c'=e^{i(C_0+C_1)\theta/2}v_cb_\theta\), with the
reciprocal factors on the same sides in their inverses.
The first-product inverse recovers
\(\iota=a_\theta^{-1}\iota'a_\theta\) and then
\(q_H=e^{-\iota S\theta/2}a_\theta^{-1}q_H'b_\theta^{-1}\).
The second recovers \(\nu=b_\theta\nu'b_\theta^{-1}\) and then
\(q_H=a_\theta^{-1}q_H'b_\theta^{-1}e^{-\nu S\theta/2}\).
The cited lemma proves the equivariance square and all-jet
periodicity for these four weights. Its boundary comparison
and separate exterior extension in the present coordinates are
\[
 \Psi(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 \Psi^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
On each side of the Cox comparison, let \(\jmath\) be the zero-section
inclusion in its normal bundle \(\mathcal N\). The full coefficient maps of
\eqref{iv:k70:eq:NV.22} induce the following base maps \(\varphi_i\) and
normal maps \(Y_i\):
\[
\begin{array}{c|c|cc}
 & \varphi_i(z)&(Y_i\mathbf n)_0&(Y_i\mathbf n)_1\\\hline
 C_0&(\jmath^*A)z&(\jmath^*(AD))^{-1}n_0&(\jmath^*D)n_1\\
 C_1&(\jmath^*D)z&(\jmath^*(AD))^{-1}n_0&(\jmath^*A)n_1\\
 C_2&(\jmath^*(AD))^{-1}z&(\jmath^*A)n_0&(\jmath^*D)n_1.
\end{array}
\]
Every factor is nonzero. The inverse uses the reciprocal coefficients
at the inverse base point; pullback commutes with these inverses.
The native transition and full Cox lifts already displayed make these
maps morphisms of the complete normal bundles.
Transport a source Hermitian inner product to the target by
\[
 \langle Y_{i,p}\mathbf n,Y_{i,p}\mathbf m\rangle'_{\varphi_i(p)}
       =\langle\mathbf n,\mathbf m\rangle_p.
\]
The full polar map on the nonzero-vector bundle is
\[
 \mathcal P(p,\mathbf n)
   =(p,R,\mathbf e)
   =\left(p,\|\mathbf n\|,
                    \frac{\mathbf n}{\|\mathbf n\|}\right),
 \qquad
 \mathcal P^{-1}(p,R,\mathbf e)=(p,R\mathbf e),
\]
where \(R>0\) and \(\mathbf e\in S(\mathcal N_p)\). The radius is retained.
In these coordinates the transported normal map and inverse are
\[
\begin{aligned}
 (p,R,\mathbf e)&\longmapsto
       (\varphi_i(p),R,Y_{i,p}\mathbf e),\\
 (p',R,\mathbf e')&\longmapsto
       (\varphi_i^{-1}(p'),R,Y_{i,\varphi_i^{-1}(p')}^{-1}\mathbf e').
\end{aligned}
\]
For a fixed target Hermitian norm \(\|\cdot\|_0\), put
\(\varpi(p,\mathbf e)=\|Y_{i,p}\mathbf e\|_0>0\).
The same full map is
\[
 (p,R,\mathbf e)\longmapsto
 \left(\varphi_i(p),R\varpi,
                    \frac{Y_{i,p}\mathbf e}{\varpi}\right).
\]
Its inverse has base \(p=\varphi_i^{-1}(p')\), radius
\(R'\|Y_{i,p}^{-1}\mathbf e'\|\), and unit vector
\(Y_{i,p}^{-1}\mathbf e'/\|Y_{i,p}^{-1}\mathbf e'\|\).
Substitution gives both identity compositions.
These formulas give the induced normal-bundle link arrow. The supplied
normal-rescaling construction of \cref{night:P3K.64}, with its cutoff
velocity flow and backward flow, carries this arrow to the full
\(q\)-dependent collar map, including every higher normal term and
its inverse, while fixing the protected collars. In the transported
Cox coordinates the common-link arrow remains \(\Psi\) as displayed.
It extends over \(D^3\times S^3\) by that same formula, with inverse
\((y,q_H)\mapsto(q_Hyq_H^{-1},q_H)\).

The \hyperref[iv:k31:part:complex-reset]{first-resolution complex reset}
of \cref{night:P3K.31} is the
fixed reflection
\[
 \mathcal R(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3,
 \qquad (y,q_H)\mapsto(\mathcal R y,\mathcal R q_H).
\]
It is its own inverse and satisfies
\(\mathcal R(ab)=\mathcal R(b)\mathcal R(a)\).
Its base and normal determinants are both \(-1\), so its product
preserves orientation and extends over \(D^3\times D^4\).
The full relative maps are
\[
 (m,n,s)\xmapsto{\Psi}(-n,m+2n,s+n)
       \xmapsto{\mathcal R}(m+2n,-n,s+n).
\]
The second application restores the original triple. The reset is
parameter-independent and carries the original four-weight action
by the displayed anti-automorphism.

\Needspace{10\baselineskip}
\medskip\noindent\textbf{The first target and its full matrix}
\phantomsection\label{iv:k70:part:first-target}

Construct the target ordinary product from the full transformed units,
the same based logarithms and quaternion contractions. Its doubled
winding matrix, tangent weights \(\omega\), normal differences \(d\)
and first normal exponents \(l\) are
\begin{equation}
B_1=\begin{pmatrix}0&2J\\0&2J\end{pmatrix},\quad
 \omega=(1,1,-2),\quad d=(-3,-3,0),\quad l=(2J,-2J,2J).
\label{iv:k70:eq:NV.13}
\end{equation}

The full normal action is
\[
 N\longmapsto
 (H_J e^{-i\omega_i\phi/2}H_J^{-1})N
 (H_{l_i-J}^{-1}e^{id_i\phi/2}H_{l_i-J}),
\]
while the source point moves by \(z\mapsto e^{i\omega_i\phi}z\).
Along the positive radial path let \(\Lambda_i=e^{i\omega_i\phi/2}\).
The complete normal-sphere orbit trace at \(q_H=1\) is
\[
 \Gamma_i=\Lambda_i^{-1}U\Lambda_i H_J\Lambda_i^{-1}H_J^{-1}U^{-1}
           H_{l_i-J}^{-1}e^{id_i\phi/2}H_{l_i-J}.
\]
The direct axis \(H_JiH_J^{-1}\) has degree \(-J\), and the inverse
axis \(H_{l_i-J}^{-1}iH_{l_i-J}\) has degree \(l_i-J\).
Indeed \(H_diH_d^{-1}=-i\) at \(\vartheta=\pi/4\) and
\(e^{id\theta}=-1\); its derivatives there are
\(4\vartheta'(s)k\) and \(-dj\). The positive outward tangent
basis \((k,j)\) at \(-i\) gives degree \(-d\). For the inverse
axis the first derivative changes sign and the second is unchanged,
giving degree \(d\). On the positive radial path
\(z=\tan\epsilon\), conjugation by \(U\) carries these axes
through \(U_v=\cos(v\epsilon)+j\sin(v\epsilon)\);
the collapsed ends remain independent of the parameter.
Factoring the complete trace into its four axis exponentials gives
\(I_i=J\omega_i+d_i(l_i-J)\) by positive quaternion volume.
The product boundary forms vanish at the radial ends and the
constant central-sign angle ends, and the parameter faces cancel.
The stable normal derivative subtracts the right-factor degree,
giving \(W_i=J\omega_i-d_i(l_i-J)\).
The full based unit maps conjugate these formulas through their stated
collar homotopies. Hence
\begin{equation}
I=(-2J,10J,-2J),\qquad W=(4J,-8J,-2J).
\label{iv:k70:eq:NV.14}
\end{equation}

They are the full traced maps of \cref{night:P3K.55,night:P3K.64},
with their parameter-constant vertex paths, rank-one endpoint caps and
carried nonconstant unit homotopies. In particular the tangent and
normal Spin endpoint signs agree, so their product is one.

The selected target curve is \(C_2\). On both sides the
native-to-ordinary map subtracts \(2J\) from the left integer.
Writing the old ordinary pair as \((m,n)\), the native pair is
\((m+2J,n)\); the preceding Cox/reset map gives
\((m+2J+2n,-n)\), and the target ordinary pair is
\((m+2n,-n)\). Thus, with
\(\xi=V_{00}\) and \(\psi=\delta_0\), the selected target entries
are \(V'_{22}=\xi\), \(\delta'_2=2\xi-\psi\).
The central increment on the single family is its actual native
right integer.

All target weights are nonzero. Put \(\rho_i=1/\omega_i\).
The target prism equations and symmetry have the complete solution
\begin{equation}
V'=\operatorname{diag}(I_i/\omega_i)+\sigma\,\rho\rho^t,\quad
 \delta'_i=(W_i+\gamma)/\omega_i,\quad
 \sigma=\omega_2^2\xi-\omega_2I_2,\quad \gamma=\omega_2(2\xi-\psi)-W_2.
\label{iv:k70:eq:NV.15}
\end{equation}

Indeed the displayed diagonal is a particular solution. The vectors
\(\omega_je_j-\omega_0e_0\), \(j=1,2\), span the plane annihilated
by the row \(\rho^t\). A symmetric matrix vanishing on that plane
is exactly \(\sigma\rho\rho^t\). The derivative equations leave
the single constant \(\gamma\). The two selected entries therefore
determine the entire actual integral data. Substitution gives
\begin{equation}
V'=\begin{pmatrix}
 2J-24H&4J-24H&-2J+12H\\
 4J-24H&14J-24H&-2J+12H\\
 -2J+12H&-2J+12H&2J-6H
 \end{pmatrix},\quad
 \delta'=\begin{pmatrix}
 2J+36H-48\chi\\-10J+36H-48\chi\\2J-18H+24\chi
 \end{pmatrix}.
\label{iv:k70:eq:NV.16}
\end{equation}

The new \(C_1\) ordinary and native right integer on the double is
\begin{equation}
n_1^{(2)}=30H-24\chi-12J.
\label{iv:k70:eq:NV.17}
\end{equation}

The native product uses the entire transformed units. Its double is
the literal pullback of that single product, with both boundary
products and the ordinary/cap seam above. Pulling back a connection
gives the relative square; connections with those same boundary
products interpolate relative to the boundary. Injectivity of
multiplication by two on the free coordinates \(\mathbb Z^2\) gives
\begin{equation}
n_1=15H-12\chi-6J.
\label{iv:k70:eq:NV.18}
\end{equation}

This argument takes the square in the actual relative group before
using its free coordinates.

\medskip\noindent\textbf{The second target and the oriented return}
\phantomsection\label{iv:k70:part:second-target}

The second flip has
\begin{equation}
P_1Q_1=\begin{pmatrix}2&-1\\-1&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\label{iv:k70:eq:NV.19}
\end{equation}

Its characters are \((Z'',V'')=(Z',Z'V')\), with inverse
\((Z',V')=(Z'',V''/Z'')\) on the torus overlap. The full unit formula
and both rank-one quotient charts above construct the target filling.
For this \(C_1\) ruling the two normal coordinates are interchanged.
The actual bundle path is
\[
 S_v=\frac12\begin{pmatrix}
 1+e^{\pi iv}&1-e^{\pi iv}\\
 1-e^{\pi iv}&1+e^{\pi iv}
 \end{pmatrix},\qquad 0\leq v\leq1.
\]
Its inverse is \(S_v^*=S_{-v}\). The constant eigenspaces
\(\mathbb C(1,1)\), \(\mathbb C(1,-1)\) have eigenvalues
\(1,e^{\pi iv}\), so the path joins the identity to interchange
and commutes with the full native transition \(zI\).
It is independent of the source-loop parameter. Its oriented real
lift conjugates the Spin factors continuously and preserves both
integral third degrees, as in \eqref{iv:k59:eq:CF.6a} of
\cref{night:P3K.59}.
The unrestricted link square and fixed complex reset therefore add
the right integer \eqref{iv:k70:eq:NV.18}.

For \(J=1,H=8,\chi=1\), the initial physical value is 3, the first
increment is 18, and \eqref{iv:k70:eq:NV.18} is 102. Thus
\begin{equation}
3+18+102=123\equiv11\pmod{28}.
\label{iv:k70:eq:NV.20}
\end{equation}

The displayed final basis is exactly the one in the statement.
The forward mapping-torus and both-spin-structure comparison in
\cref{night:P3F.24} applies to this oriented sphere return and gives
the stated mapping-torus conclusion.

\medskip\noindent\textbf{Full closing maps and the finite comparison}
\phantomsection\label{iv:k70:part:closing}

For the ordinary multiplier \(q^{-1}t\), reindexing by the actual
period \(B\) gives
\begin{equation}
E:(Z,V)\longmapsto(\varsigma Z,t\eta V),\qquad
 C_{\rm end}:(Z,V)\longmapsto(\varsigma^{-1}Z,(t\eta)^{-1}V).
\label{iv:k70:eq:NV.21}
\end{equation}

These maps are inverse on the entire cusp annulus; equality of their
full nonzero germs retains every derivative. The two lap products
are \(C_\upsilon\) and \(C_\upsilon E^{-1}\), with common adjoining
value \(E^{-1}\) and final value \(E^{-2}\). The original order-one
cap map is carried by the same forward closing. Its complete overlap
square is preserved. On each mutated fan the character maps send
this seam to its literal monomial image, with the reciprocal inverse,
and keep \(q\) fixed on the common source and line exterior.

For the three full vertex rows \(F_i\) displayed at the start,
\begin{equation}
F_i((AD)^{-1}a,Ab,Dc)
      =(AD\,u_i,D^{-1}v_i,A^{-1}w_i),
\label{iv:k70:eq:NV.22}
\end{equation}

Their inverse coefficient maps use \((A^{-1},D^{-1})\).
In the native first charts the full Cox lifts are
\[
\begin{aligned}
 C_0:&\ (a_0,a_1,c_0,c_1)\mapsto
       (a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
 C_1:&\ (a_0,a_1,c_0,c_1)\mapsto
       (a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
 C_2:&\ (a_0,a_1,c_0,c_1)\mapsto
       (a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
\end{aligned}
\]
Each preserves \(a_0a_1c_0c_1\), commutes with the auxiliary circle
and has inverse given by reciprocal coefficients at the same height.
Thus it extends through both quotient rulings and carries the source
factor, line factor and higher \(q\)-jets through every selected star.

The same finite calculation can be followed through words of length
four from this one concrete seed. Use
\(Q_0=(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix})\),
\(Q_1=(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix})\), and
\(Q_2=Q_0^{-1}\), with selected target labels \(2,2,0\).
For each target compute its full unit matrix by the monomial map above,
its doubled winding matrix \(\mathsf B_P=(b_{ij})=2J P^{-1}e_2e_2^tP\),
and
\[
 (\omega_0,\omega_1)^t=P^{-1}e_2,\quad
 \omega_2=-\omega_0-\omega_1,\quad
 d=(-\omega_0-2\omega_1,-2\omega_0-\omega_1,\omega_0-\omega_1),
\]
with \(l=(b_{22}-b_{21},b_{11}-b_{12},b_{22})\).
Use the complete target prism equations and the two selected entries.
At a zero-weight index \(r\), those equations give, for \(j\ne r\),
\[
 V_{jj}=I_j/\omega_j,\quad V_{rj}=V_{jr}=-I_r/\omega_j,\quad
 \delta_j=(W_j-W_r)/\omega_j,\quad
 V_{jk}=0\quad(j,k\ne r,\ j\ne k).
\]
When the selected target is that fixed curve, the two selected entries
give \(V_{rr},\delta_r\). The other two initial outgoing targets remain
unassigned. The single central increment
is \((\delta_i-V_{ii})/4\), obtained from the actual relative square.

The numbers of new states and repeated comparisons at each depth are
\[
\begin{array}{c|rrrrr|r}
 \text{depth}&0&1&2&3&4&\text{total}\\\hline
 \text{new ordered bases}&1&1&2&5&12&21\\
 \text{new periodic triangulations}&1&1&2&4&8&16\\
 \text{repeated comparisons}&0&0&1&2&7&10.
\end{array}
\]
Thus there are 21 ordered-basis states and 16 literal periodic triangulations.
All ten repeated-basis or repeated-fan comparisons agree. To identify
a repeated fan, translate each new triangle to an old triangle and
record the full vertex permutation. A translation by \((r,s)\) acts
by the actual period \(h^rB^s\), with its complete units and inverse
\(B^{-s}h^{-r}\). Its map on the common period quotient is the identity.
The induced permutation of positive complex curve meridians transports
the entire matrix and derivative vector, as well as the return class.
For the reverse of the second flop the basis is
\(\left(\begin{smallmatrix}2&1\\-1&0\end{smallmatrix}\right)\).
Its first triangle is the old second \(P_1\) triangle plus \((1,-1)\),
with vertex order \((1,0,2)\); its second is the old first triangle
plus \((2,-1)\), with order \((0,2,1)\). The curve permutation is
\((1,2,0)\), and the physical class returns to 21.
The bounded calculation keeps the two targets with a different retained
fixed curve unassigned and proves the stated finite comparisons at
the constructed targets.
\end{proof}

\subsection{Source returns on lattice-basis fans}\label{iv:sec:k71-remainder}\label{iv:sec:k71}

\begin{theorem}[Source returns on lattice-basis fans]\hypertarget{tag-02VJ}{}\label{night:P3K.71}
\StatementRecord{night:P3K.71}{proved}{02VJ}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.55}, \SeriesRef{night:P3K.66}, \SeriesRef{night:P3K.68}}
Retain the actual source family of \cref{night:P3F.54,night:P3F.56},
\[
 y^2=x^3+3r(u)x^2+tx+1,\quad G=(0,1),\quad
 r(u)=\frac{1-2u^3}{3u^2},\quad t_0(u)=u^2-\frac2u,
 \qquad u+u^{-2}=\rho^2,
\]
where \(u(0)=u_*\), \(u_*^3=-1\), and the parameter is one positive
\(\rho\)-circle. Use either constructed sphere datum
\((M,Q,m)=(\mathcal O(G-O),2G,4h)\) or
\((\mathcal O(2G-O),G,4h-1)\), \(h\ge1\), with its prescribed
norm numerator \(\pm1\), finite character and complete annular
cochain. The scalar is fixed and sufficiently small. There is no
additional logarithmic disc at the coalescing finite sites.

For every \(P\in GL_2(\mathbb Z)\), let \(T(P)\) be the periodic
two-triangle fan with columns \(v,w\) and triangles
\[
 \{z,z+v,z+w\},\quad\{z+v,z+w,z+v+w\},\qquad z\in\mathbb Z^2.
\]
The following terminating exact algorithm computes the actual
oriented return \([\Phi_P]\in\Theta_7=\mathbb Z/28\), with
\(\mu(\Sigma_j)=j/28\).

First use the identical-fan maps in the proof to choose the unique
representative
\[
 T_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\quad n\in\mathbb Z,
 \qquad\hbox{or}\qquad
 C=\begin{pmatrix}p&-r\\q&s\end{pmatrix},\quad p,r>0,
 \quad ps+rq=1.
\]
The integer subtraction in the proof gives an exact factorization
\[
 C=T_nQ_{i_1}\cdots Q_{i_k},\qquad i_j\in\{0,1\},\qquad
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
Start at \(T_n\) with
\begin{equation}
 V=\begin{pmatrix}
 18n(n-1)&6-12n&12n-6\\
 6-12n&0&0\\12n-6&0&0
 \end{pmatrix},\quad
 \delta=\begin{pmatrix}-12-18n(n-1)\\12n-12\\-12n\end{pmatrix},
 \quad S=-1-3n(n-1).
 \label{iv:k71:eq:AF1}
\end{equation}
At a step \(P\mapsto P'=PQ_i\), put \(a=V_{ii}\),
\(b=\delta_i\). Compute the following data at the target \(P'\):
\[
 B=(b_{jk})=-6(P')^{-1}e_1e_1^tP',\qquad
 l=(b_{22}-b_{21},b_{11}-b_{12},b_{22}),
\]
\[
 (x,y)^t=(P')^{-1}e_2,\quad
 w=(x,y,-x-y),\quad d=(-x-2y,-2x-y,x-y),
\]
\begin{equation}
 I_j=-3w_j+d_j(l_j+3),\qquad
 W_j=-3w_j-d_j(l_j+3),\qquad j=0,1,2.
 \label{iv:k71:eq:AF2}
\end{equation}
Every target weight \(w_j\) is nonzero. Set
\[
 c=w_2^2a-w_2I_2,\qquad e=w_2(2a-b)-W_2,
\]
\begin{equation}
 V'_{jk}=\frac{I_j}{w_j}\delta_{jk}+\frac{c}{w_jw_k},\qquad
 \delta'_j=\frac{W_j+e}{w_j},\qquad
 S'=S+\frac{b-a}{2}.                                  \label{iv:k71:eq:AF3}
\end{equation}
All entries and the increment in \eqref{iv:k71:eq:AF3} are integers. The
output is \([\Phi_P]=S\pmod{28}\). The matrices and vector are
the actual ordinary-product variation and stable derivative in
the canonical fan marking. Thus the algorithm computes each
specified family; its domain has no bound on the entries of \(P\).
For example, \(P=(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix})\)
has class one.
\end{theorem}
\begin{proof}
\begin{enumerate}[label={$\langle1\rangle$\arabic*.},ref={$\langle1\rangle$\arabic*}]
\item \emph{Identical fans and their full family maps.}\label{iv:k71:item:fan-identity}

Put
\[
 R=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad R^3=1.
\]
The columns of \(PR\) are \(w-v,-v\). Its first triangle is
the first \(P\) triangle translated by \(-v\); its second is
the second \(P\) triangle translated by \(-2v\). The first
triangle of \(-P\) is the second \(P\) triangle translated
by \(-(v+w)\), and its second is the first \(P\) triangle
with the same translation. Swapping the columns just exchanges
the two named vertices. These are equalities of the full
infinite fans, with their primitive rays and heights.

Use the identity on the absolute dense-torus characters
\((Z,V,q)\). Each matched absolute cone has the identical
character semigroup, so this map extends to the identity on
its affine toric chart. The overlap maps are the same character
maps. This identity commutes with both full original periods,
including every bounded multiplier. A changed basis of their
generators has an integral inverse and generates exactly the
same group. The map therefore descends to a holomorphic family
isomorphism. On the source/cap overlap it is the original
identity and hence glues to the identity of that entire exterior.
It carries the prescribed closing arrow and the physical
\(\delta\) circle. The inverse on each absolute affine chart is
the same identity of its character semigroup ring. An integral
translation of a representative triangle by \((a,b)\) is the
actual period \(h^aB^b\), including all its source and line
units; its inverse is \(h^{-a}B^{-b}\). These maps agree on
faces and descend to inverse maps of the same free period quotient.
On the ordinary source overlap both maps are the identity, so they
extend by the identity across the prescribed finite cap, norm lift,
finite character and entire annular cochain. Their complex Jacobians
preserve the complex orientation. The physical circle is carried by
its full character on every affine chart.

For determinant minus one, first swap the columns. The six
remaining candidates are
\begin{equation}
 P,PR,PR^2,-P,-PR,-PR^2.                              \label{iv:k71:eq:AF4}
\end{equation}
The star of the lattice origin has rays
\(\pm v,\pm w,\pm(v-w)\), bounding its six actual unimodular
triangles. The physical vector is \(\delta=(0,1)\). When it
is a ray, primitivity makes that ray exactly \(\delta\).
The unique adjacent triangle with a positive-first-coordinate
edge and positive orientation has columns \((1,n),(0,1)\).
Its representative is \(T_n\). Otherwise \(\delta\) lies
in the interior of one of the six cones. Order that cone's
boundary vectors from positive to negative first coordinate.
They are \((p,q),(-r,s)\) with \(p,r>0\) and determinant one.
The coefficients of \(\delta\) are exactly \((r,p)\).
The candidates \eqref{iv:k71:eq:AF4} are the six positively oriented
triangles just identified. This proves the asserted unique
choice and gives its actual family morphism.

\item \emph{Integer factorization and the two rulings.}\label{iv:k71:item:cox}

Write \(Q_2=Q_0^{-1}\). Starting with the nonvertical representative
\(C=(\begin{smallmatrix}p&-r\\q&s\end{smallmatrix})\), use
\(C Q_2\) when \(r\ge p\), recording zero. Use \(C Q_1^{-1}\)
when \(p>r\), recording one. Before termination, the new positive
pair is respectively \((p,r-p)\) or \((p-r,r)\), and its sum
strictly decreases. The determinant gives \(\gcd(p,r)=1\).
Equality \(p=r\) is therefore \(p=r=1\), and its next matrix
is \((\begin{smallmatrix}1&0\\q&1\end{smallmatrix})\).
This proves finite termination at a specified \(T_n\).
Reversing the recorded list gives the displayed factorization
by literal matrix multiplication. Every subsequent forward
target has positive first entry and negative second entry;
its tangent weights \((r,p,-r-p)\) are all nonzero.

We use the factorization to construct the actual forward families.
For \(C_0\) the new basis is \((v,w-v)\), the dense characters
are \((Z',V')=(ZV,V)\), and its first triangle coordinates are
\((a/c,bc,c)\). For \(C_1\) these are \((v-w,w)\),
\((Z',V')=(Z,ZV)\), and \((a/b,b,bc)\). In the old native
chart \((z,n_0,n_1)\), the actual two other-ruling charts are
\begin{equation}
 (n_0/n_1,zn_1,n_1),\qquad(n_1/n_0,zn_0,n_0).       \label{iv:k71:eq:AF5}
\end{equation}
For \(C_1\) the two normal coordinates are interchanged. The
interchange is carried by the explicit constant path
\begin{equation}
 S_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad 0\le t\le1.                    \label{iv:k71:eq:AF6}
\end{equation}
Its constant eigenspaces have eigenvalues \(1,e^{\pi it}\),
so it is unitary and preserves the real four-plane orientation.
It commutes with the scalar native transition \(z1\).
Both products in \eqref{iv:k71:eq:AF5} are exactly \(q=zn_0n_1\).
Their common rank-one matrix is
\( (\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix})\).
For the first new chart \((z_+,a_+,b_+)
=(n_0/n_1,zn_1,n_1)\), the inverse on the common open set is
\[
 (z,n_0,n_1)=(a_+/b_+,z_+b_+,b_+).
\]
For the second chart \((z_-,a_-,b_-)
=(n_1/n_0,zn_0,n_0)\), it is
\[
 (z,n_0,n_1)=(a_-/b_-,b_-,z_-b_-).
\]
The projective kernel coordinates of the displayed rank-one matrix
give the complete two resolutions at the centres of these charts.
Their common blowup and its two projective ruling maps are the
maps of \cref{night:P3F.35}; its integral homology and fundamental
group comparisons carry the compact sphere family through each
flop. On the common exterior the inverse character maps are
\[
 (Z,V)=(Z'/V',V')\quad\hbox{for }Q_0,
 \qquad (Z,V)=(Z',V'/Z')\quad\hbox{for }Q_1.
\]
The inverse of the normal interchange path is \(S_t^*\).
The physical normal circle and every coefficient map along this
path are transported by \(S_t\) and \(S_t^*\); this retains their
actual endpoint weights and the given complex-normal convention.

Let \(A=(A_{hj})\) be the complete old period-multiplier matrix.
For either of these basis changes the new one is exactly
\begin{equation}
 A'_{ik}=\prod_{h,j}A_{hj}^{(Q^{-1})_{ih}Q_{jk}}.
                                                            \label{iv:k71:eq:AF7}
\end{equation}
This follows by substitution in the characters and the period
generators, keeping \(q\) fixed. The reverse formula uses
\(Q^{-1}\) in place of \(Q\): its exponent contractions are
\(QQ^{-1}=Q^{-1}Q=I\). It therefore recovers every original
entry as the same function of \((q,\rho)\), including its initial
constant. The period-generator map has the same integral inverse,
so it preserves the actual subgroup acting on the source and line. The new second native charts give
\(z'=z^{-1}\), \(n'=zn\) with these same factors, as in the
explicit rows \eqref{iv:k55:eq:GF.11}. The common complement uses the original
source and line coordinates via the inverse character map.
Consequently its cap, finite character and annular closing
are the original maps. On every nonzero normal fibre the polar-coordinate map is
\(n\mapsto(\|n\|,n/\|n\|)\), with inverse
\((r,\xi)\mapsto r\xi\), for \(r>0\).
Write the induced normal-bundle arrow of a full Cox map as
\(\Phi(p,n)=(\varphi(p),Y_pn)\). Its inverse is
\((p',n')\mapsto(p,Y_p^{-1}n')\), where \(p=\varphi^{-1}(p')\).
The full base and normal coefficient arrows are those in the
\hyperref[iv:k70:part:ruling-reset]{native normal-bundle comparison} of \cref{night:P3K.70},
with the present full multipliers and their reciprocal inverses.
Transport the metric by
\(\langle Y_pn,Y_pm\rangle'_{\varphi(p)}=\langle n,m\rangle_p\).
In these metrics \(\Phi\) is exactly
\((p,r,\xi)\mapsto(\varphi(p),r,Y_p\xi)\); its inverse is
\((p',r,\xi')\mapsto(p,r,Y_p^{-1}\xi')\).
For a fixed target norm put \(\varpi=\|Y_p\xi\|_0\).
The arrow becomes
\((p,r,\xi)\mapsto(\varphi(p),r\varpi,Y_p\xi/\varpi)\).
Its inverse uses \(\widehat\varpi=\|Y_p^{-1}\xi'\|_p\) and is
\((p',r',\xi')\mapsto(p,r'\widehat\varpi,Y_p^{-1}\xi'/\widehat\varpi)\).
After the forward map \(\widehat\varpi=1/\varpi\);
after the inverse \(\varpi=1/\widehat\varpi\).
Thus both compositions recover the radius and the unit vector.
The radius and metric remain part of this comparison.
Restricting the common positive radius gives the link map; the normal-rescaling cutoff
flow of \cref{night:P3K.55} carries their higher normal terms. We have
therefore constructed the actual periodic family flop at
each step, including its boundary products.

\item \emph{Vertical initial data and full ordinary products.}\label{iv:k71:item:products}

The source, selected node, twofold marked cover and full finite
cap are those of \cref{night:P3F.54,night:P3F.56}.
The parameter dictionary from \cref{night:P3K.66} is
\(h=p\) for \((a,b)=(1,2)\), and \(h=p+1\) for
\((a,b)=(2,1)\); its inverses are \(p=h\) and \(p=h-1\).
These maps fix the source point, line vector, scalar, norm
sign and prescribed finite character, with identity inverse
on every ordinary and cap representative.
For \(T_n\), \eqref{iv:k66:eq:EC.33} gives the fixed
native pair \((0,N_n)\), where \(N_n=-6-18n(n-1)\).
Equation \eqref{iv:k66:eq:EC.32} gives its physical integer
\(-1-3n(n-1)\). The full line, collar and cap comparisons
are those of \cref{iv:k66:part:values}.
The ordinary product \eqref{iv:k55:eq:GF.12} adds the actual
pure-left endpoint \(L^6\), with inverse \(L^{-6}\).
Thus the ordinary pair is \((6,N_n)\). Its variation and ambient
derivative are \(-6-N_n\) and \(-6+N_n\), namely
\(V_{00}=18n(n-1)\) and \(\delta_0=-12-18n(n-1)\).
For this basis the full winding matrix is
\[
 B=\begin{pmatrix}-6&0\\6n&0\end{pmatrix},\qquad
 w=(0,1,-1),\quad
 I=(12n-6,0,0),\quad W=(6-12n,-6,6).
\]
Substitution in the integral orbit-prism and derivative-prism
identities of \cref{night:P3K.55} gives all remaining entries in \eqref{iv:k71:eq:AF1}.
Thus neither a free coordinate nor an integer lift is inferred
from a residue.

We retain the actual products determining \eqref{iv:k71:eq:AF2} on every
intermediate target. The complete periods are
\[
 h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B:(Z,V)\mapsto(gZ,q\eta V).
\]
Their parameter windings are \((-6,0,0,0)\). Write the based
ratio of \(\kappa\) as \(e^{-6i\theta}e^{f_\kappa}\), and
the other ratios as \(e^{f_\alpha},e^{f_g},e^{f_\eta}\),
using their actual periodic logarithms. For the basis \(P\)
the logarithm after extracting the integral winding is
\begin{equation}
 (P^{-1})_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
 +(P^{-1})_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta).
                                                            \label{iv:k71:eq:AF8}
\end{equation}
Use the actual protected radial cutoff from
\cref{night:P3K.55}. With its smooth radial function
\(\vartheta(s)\), the full angular factor and its inverse are
\[
\begin{gathered}
 H_d=(\sin\vartheta\,e^{id\theta}+j\cos\vartheta)
              (\sin\vartheta+j\cos\vartheta)^{-1},\\
 H_d^{-1}=(\sin\vartheta+j\cos\vartheta)
              (\sin\vartheta\,e^{id\theta}+j\cos\vartheta)^{-1}.
\end{gathered}
\]
Both factors have norm one. At the two radial ends,
\(H_d=1\) and \(H_d=e^{id\theta}\), respectively, as in
\eqref{iv:k55:eq:GF.9}. The angular normal map is
\[
 Q\longmapsto H_{-3}QH_{l_i+3},
 \qquad Q\longmapsto H_{-3}^{-1}QH_{l_i+3}^{-1}
 \quad\hbox{for its inverse}.
\]
At the outer radial end its two complex normal exponents are
\(l_i\) and \(-6-l_i\). Multiply by the diagonal exponentials
of the complete logarithm above with the prescribed cutoff;
their inverse uses the negative of that same logarithm. This
carries the original positive norms and initial constants as well.
The normal transition matrices are
\[
\begin{gathered}
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\\
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),
 \qquad D_2=\operatorname{diag}(A_{22},A_{11}).
\end{gathered}
\]
The full contraction \(K_i\) satisfies the literal collar equality
\(zD_{i,*}K_i=zD_i\); its inverse is \(K_i^{-1}\).
The three native rows are \eqref{iv:k55:eq:GF.11} and retain
\(z'=z^{-1},n'=zn\) with all four entries of \(A\).
The cutoff flow of normal rescaling carries the complete higher
normal terms and both protected vertex collars. Its inverse is
the backwards flow of the same time-dependent vector field.
Disjoint supports along the three curve interiors and the exact
collar equalities give the full periodic ordinary plumbing product. Its native
Hopf-boundary map is
\begin{equation}
 q_H\longmapsto (U H_{-3}U^{-1})q_HH_{l_i+3}.
                                                            \label{iv:k71:eq:AF9}
\end{equation}
Its inverse is
\(q_H\mapsto (UH_{-3}^{-1}U^{-1})q_HH_{l_i+3}^{-1}\).
The left factor has degree \(-6\) and the right factor degree
zero in the full Hopf-oriented cylinder of \cref{night:P3K.55};
the inverse-cylinder endpoint is \(L^6\), with inverse
\(L^{-6}\). The full orbit trace and stable derivative trace
of that same product give \eqref{iv:k71:eq:AF2}. Their physical base and
normal Spin endpoint signs are both \((-1)^{w_i}\), whose
product is one. Thus every integer weight, including odd weights,
uses a closed full tangent lift. The source, line, logarithm and
higher-normal homotopies above carry the entire oriented prisms,
so the complete unit functions in \eqref{iv:k71:eq:AF8} are included.

\item \emph{Native coordinates and integral target reconstruction.}\label{iv:k71:item:reconstruction}

At the selected old curve write \(a=V_{ii}\), \(b=\delta_i\)
and let \((\mu,\nu)\) be its native free coordinates.
The full \(L^6\) comparison gives ordinary coordinates
\((\mu+6,\nu)\), hence
\[
 a=-\mu-6-\nu,\qquad b=-\mu-6+\nu,
 \qquad \mu=-\frac{a+b}{2}-6,\qquad
 \nu=\frac{b-a}{2}.
\]
These are mutually inverse maps on the actual integral relative
coordinates, with the physical central coordinate retained. The Cox common-link arrow and its inverse are literally
\[
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
Their smoothness at \(y=0\) is the extension in
\cref{iv:cox:eq:exterior-map}. Apply
\cref{iv:lemma:cox-hopf-action} to the four integer weights
\((A_0,A_1,C_0,C_1)\), and put
\(\Xi=A_0+A_1+C_0+C_1\). The total-weight symbol of that
lemma has value \(\Xi\) in this application. Its full
boundary action is
\[
 q_H'=a_\theta e^{h\Xi\theta/2}q_Hb_\theta
       =a_\theta q_He^{k\Xi\theta/2}b_\theta,
 \qquad k=q_H^{-1}hq_H.
\]
Here \(a_\theta,b_\theta\) are the half-angle factors of
\cref{iv:k40:eq:SF.8}. The sphere actions are
\(h'=a_\theta ha_\theta^{-1}\) and
\(k'=b_\theta^{-1}kb_\theta\).
The first inverse recovers \(h=a_\theta^{-1}h'a_\theta\)
and then
\(q_H=e^{-h\Xi\theta/2}a_\theta^{-1}q_H'b_\theta^{-1}\).
The second recovers \(k=b_\theta k'b_\theta^{-1}\)
and then
\(q_H=a_\theta^{-1}q_H'b_\theta^{-1}e^{-k\Xi\theta/2}\).
The lemma supplies the equivariance square and the complete
parameter seam for these four integer weights.
The fixed complex-normal reset is
\[
 U(y,q_H)=(J(y),J(q_H)),\qquad
 J(q)=\mathbf{k}\overline q\mathbf{k}^{-1},\qquad U^{-1}=U.
\]
Here \(\mathbf{k}\) is the fixed quaternion basis vector,
\(\mathbf{k}^2=-1\). Its base and normal real determinants are both negative, so the
product determinant is positive. The same map extends over
\(D^3\times D^4\), swaps the two native free generators and
retains the central orientation. These are the full maps of
\eqref{iv:k59:eq:CF.5} and the
\hyperref[iv:k31:part:complex-reset]{complex-normal reset} of \cref{iv:correction:P3K.31}. Its proved action on
the native relative coordinates, with \(m=\mu,n=\nu\) and inverse \(\mu=m,\nu=n\), is
\begin{equation}
 (m,n,s)\longmapsto(m+2n,-n,s+n).                    \label{iv:k71:eq:AF10}
\end{equation}
The commutator generator \(\mathcal C\) has \(\mu(\Sigma_{\mathcal C})=+1/28\) with the physical
line and both cap orientations identified in \cref{night:P3K.68}. Thus the
last entry in \eqref{iv:k71:eq:AF10} is the actual physical sphere class.
The constant normal interchange \eqref{iv:k71:eq:AF6} conjugates both
Spin factors by orientation-preserving constant lifts and
preserves their third degrees. This verifies the same update
for both selected curves. The native inverse is
\((\mu',\nu',s')\mapsto(\mu'+2\nu',-\nu',s'+\nu')\);
substitution in both orders gives the identity, including the
central coordinate. Adding the same ordinary \(L^6\)
comparison on the new star gives
\begin{equation}
 V'_{22}=a,\qquad\delta'_2=2a-b,\qquad
 s'=s+(b-a)/2\pmod{28}.                             \label{iv:k71:eq:AF11}
\end{equation}

The actual target family has the symmetric integral identities
\begin{equation}
 V'(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta'_j-w_0\delta'_0=W_j-W_0,\qquad j=1,2.
                                                            \label{iv:k71:eq:AF12}
\end{equation}
All its weights are nonzero by the integer factorization above. The two vectors on the
left span the kernel of the functional with coefficients
\(r=(1/w_0,1/w_1,1/w_2)\). A symmetric difference
annihilating that plane is exactly \(c rr^t\). The diagonal
matrix \(\operatorname{diag}(I_j/w_j)\) is a particular
solution. The derivative equations leave exactly the analogous
single constant \(e\). The selected entries \eqref{iv:k71:eq:AF11}
give the constants in \eqref{iv:k71:eq:AF3}, so that formula is the
unique complete solution.

Existence here is furnished by the actual target family and
the products just constructed. Its integral invariants must
equal this unique rational solution. The increment is its
actual native right integer. This proves all asserted
integrality, without division in \(\Theta_7\). Induction
through the finite word proves that the algorithm computes
the actual variation, stable derivative and physical class
on its prescribed fan. The full fan identity identifies that family with the
original input marking by the explicit identity on the full fan.

\item \emph{The two-step source return.}\label{iv:k71:item:example}

For \(P=(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix})\)
the word is \((0,1)\) from \(T_0\). Its actual native right
increments are \(-6,-48\). Consequently
\([\Phi_P]=-1-6-48=1\pmod{28}\). The full fan identity, decreasing integer factorization,
source and line maps, ordinary products and integral reconstruction
above prove termination and the physical return for every original
unimodular input, with its prescribed source, cap and annular data.

\end{enumerate}
\end{proof}

\subsection{Integer characteristics of vertical scalar fans}\label{iv:sec:k72-remainder}\label{iv:sec:k72}

\begin{theorem}[Integer characteristics of vertical scalar fans]\hypertarget{tag-02VK}{}\label{night:P3K.72}
\StatementRecord{night:P3K.72}{proved}{02VK}{\SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.55}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.66}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.70}}
Consider a canonical scalar family with fixed source and a whole
\(I_1\) zero from \cref{night:P3K.26,night:P3K.28} or
\cref{iv:correction:P3K.32}, with its source, Cartier line, signed
finite caps and ordinary forward closing \(q^e\upsilon(q)\).
Here \(\upsilon\) is the specified nonvanishing closing unit.
Use the positive parameter circle \(\lambda=r^J\), where the integer
\(J\) is the scalar winding of this family or a literal parameter
cover. Write the initial physical characteristic pair as
\((k_{M,0},\ell_{M,0})=(3H,24\chi)\), in the
\hyperref[iv:k68:part:physical-transfer]{physical-line convention}
of \cref{night:P3K.68}. For every \(n\in\mathbb Z\), replace the
selected cusp fan by \(T_n=T(e_1+ne_2,e_2)\) through the character
and period maps below. The integer characteristic data are
\begin{equation}
\begin{aligned}
k_{M,n}&=3H-3Jn(n-1),&\ell_{M,n}&=24\chi,\\
k_{U,n}&=-3H+3Jn(n-1),&\ell_{U,n}&=-24\chi,\\
A_{M,n}&=H/2-\chi-Jn(n-1)/2.
\end{aligned}
\label{iv:k72:eq:SI.33}
\end{equation}
The native fixed-star free coordinates are
\begin{equation}
(m_0^{\rm native},n_0^{\rm native})
  =(6\chi,3H-6\chi-3Jn(n-1)).
\label{iv:k72:eq:SI.34}
\end{equation}
Here \(M\) is the physical line, \(U=M^*\) is its meridian-one
dual, and \(A_M=(4k_M-\ell_M)/24\). Equations
\eqref{iv:k72:eq:ordinary-matrix} and \eqref{iv:k72:eq:SI.36}
give the variation and derivative data of the doubled ordinary
product. All units, annular integers and finite-cap characters belong
to the specified canonical closing; the parameter circles in the
statement are these closings and their literal covers.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The scalar seam and the orbit coordinates.}\phantomsection\label{iv:k72:part:seam}

The cusp periods are
\begin{equation}
 h:(Z,V)\longmapsto(\kappa qZ,\alpha_LV),\qquad
 B:(Z,V)\longmapsto(gZ,q\eta V),\qquad \eta=\lambda\beta.
                                                        \label{iv:k72:eq:SI.1}
\end{equation}
The nonvanishing holomorphic units \(\kappa,\alpha_L,g,\beta\)
are independent of the scalar parameter. Fix their holomorphic
logarithms on the protected \(q\) disc. The scalar radius is fixed on the
parameter circle; \(\theta\) has period one. The only parameter winding
in this matrix is \(\operatorname{wind}\eta=J\).

Reindex the ordinary forward closing by \(B^{-e}\). Its bounded
arrow is
\begin{equation}
 E:(Z,V)\longmapsto(g^{-e}Z,\upsilon\eta^{-e}V).
                                                        \label{iv:k72:eq:SI.2}
\end{equation}
Its inverse is
\(E^{-1}(Z,V)=(g^eZ,\upsilon^{-1}\eta^eV)\).
The cut multiplier \(C_\theta=(A_\theta,D_\theta)\) of
\cref{night:P3K.64} satisfies
\begin{equation}
 C_0=1,\qquad C_1=(g^e,\upsilon^{-1}\eta^e),\qquad C_1E=C_0.
                                                        \label{iv:k72:eq:SI.3}
\end{equation}
The equality holds on the protected collars with all derivatives.
The cut multipliers use the chosen logarithms of the units and of
\(\eta\), including its angular winding. Their inverse is
\((A_\theta^{-1},D_\theta^{-1})\), and they commute with both
periods and the physical circle. On the two vertex charts they act by
\begin{equation}
 (a,b,c)\longmapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u,v,w)\longmapsto(ADu,D^{-1}v,A^{-1}w).
                                                        \label{iv:k72:eq:SI.4}
\end{equation}
Their inverses replace \(A,D\) by \(A^{-1},D^{-1}\), and both
triple products remain \(q\). With the full multipliers in
\eqref{iv:k55:eq:GF.3}, the three vertex transitions are
\[
\begin{array}{c|ccc}
 &u&v&w\\ \hline
 C_0&A_{11}A_{21}bc&A_{21}^{-1}ab&A_{11}^{-1}b^{-1}\\
 C_1&A_{12}A_{22}bc&A_{22}^{-1}c^{-1}&A_{12}^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}
\]
Their inverses, on the corresponding nonzero overlap, are
\[
\begin{array}{c|ccc}
 &a&b&c\\ \hline
 C_0&A_{11}A_{21}vw&A_{11}^{-1}w^{-1}&A_{21}^{-1}uw\\
 C_1&A_{12}A_{22}vw&A_{12}^{-1}uv&A_{22}^{-1}v^{-1}\\
 C_2&u^{-1}&uv&uw.
\end{array}
\]
Substitution of \eqref{iv:k72:eq:SI.4} in each row gives the same
triple in either order. The maps extend over the toric charts with
all \(q\)-normal derivatives. The finite-cap closing square is
carried by the same ordinary maps and their inverses, giving
coordinates on the closed family.

The character and period maps for \(T_n\) are
\[
 Z_n=Z,\quad V_n=Z^{-n}V,\quad h_n=hB^n,\quad B_n=B.
\]
On \(Z\ne0\) the inverse character map is
\((Z_n,V_n)\mapsto(Z_n,Z_n^nV_n)\), and the inverse period
map is \(h=h_nB_n^{-n}\), \(B=B_n\). Substitution gives
\begin{equation}
 Q_n=\kappa qg^n,\quad
 \alpha_{L,n}=\alpha_L\eta^n\kappa^{-n}g^{-n^2},\quad
 g_n=g,\quad\eta_n=\eta g^{-n}.                       \label{iv:k72:eq:SI.5}
\end{equation}
The source parameter \(Q_n\) is independent of \(\theta\). The two line
windings are \(nJ,J\). In these characters the seam is exactly
\((A,D A^{-n})\), so \eqref{iv:k72:eq:SI.3} remains the endpoint equality.
On a multiple parameter cover the successive laps are
\(C_\theta E^{-j}\), with inverse \(E^jC_\theta^{-1}\).
This is the pullback of the source, line and cap seam.

Take the physical-circle quotient in the charts of
\cref{night:P3F.9}. Write \(R=|z|^2>0\), independently of the
scalar parameter \(r\). The moment coordinates satisfy
\begin{equation}
 2b=R-|y|^2/R,\quad 2b'=|x|^2R-R^{-1},\qquad
 \frac{db'}{db}=\frac{|x|^2+R^{-2}}{1+|y|^2R^{-2}}>0.
                                                        \label{iv:k72:eq:SI.6}
\end{equation}
For \(0<\varepsilon<1/4\), the section of \cref{night:P3F.9}
is the unique positive solution of
\[
 |x|^2R-|y|^2/R+2\varepsilon(R-1)/(R+1)=0.
\]
Its derivative is
\(|x|^2+|y|^2/R^2+4\varepsilon/(R+1)^2>0\). Flow from this section along
the complete positive vertical field gives the orbit-line coordinate;
its inverse is the flow at the specified time. The construction is
relative to the given outside coordinate. The contracting \(B\)
coefficient runs opposite to this increasing coordinate. Its real-period formula is
\begin{equation}
 \gamma_n=
 \frac{\log|Q_n|\log|V_n|-\log|\alpha_{L,n}|\log|Z_n|}
 {\log|Q_n|\log|q\eta_n|-\log|\alpha_{L,n}|\log|g|}.
                                                        \label{iv:k72:eq:SI.7}
\end{equation}
The denominator has leading term \((\log|q|)^2\). It is nonzero on a
uniform small disc. The norms in \eqref{iv:k72:eq:SI.7} are independent of
\(\theta\). The circle bundle carries the parameter phases. Substitution of \(h_n\) leaves \(\gamma_n\) unchanged and
substitution of \(B\) increases it by one.

The conifold interval has representatives \(z=\sqrt R\), \(v=u=0\),
\(w=1/\sqrt R\). On it choose
\begin{equation}
 \gamma_n=\tfrac12-\varepsilon\frac{R-1}{R+1},
 \qquad0<\varepsilon<\tfrac14.                       \label{iv:k72:eq:SI.8}
\end{equation}
Its endpoint lifts are \(1/2+\varepsilon,1/2-\varepsilon\) and the
endpoint derivatives in the two charts of \cref{night:P3F.9} are both \(-4\varepsilon\).
The fixed sphere's second endpoint is the \(h_n^{-1}\) translate of the
second conifold endpoint, hence has the same gamma lift by \eqref{iv:k72:eq:SI.7}.
Their deck difference is zero. Extend the two proper
decreasing coordinate maps, using a convex interpolation equal to
the prescribed real-period map on the outer collar. Its derivatives
remain negative and its lifts commute with addition of one. The
normalization cylinder then has a graph in this same short arc.

The source suspension map and its inverse are
\[
 (Z,\gamma)\longmapsto(\exp(\gamma\log g)Z,\gamma),\qquad
 (Z_{\rm phys},\gamma)\longmapsto
          (\exp(-\gamma\log g)Z_{\rm phys},\gamma).
\]
On successive suspension cuts the endpoints differ by the source
part of \(B\). The relative positive-norm flow, with inverse its
backward flow, gives the orbit piece
\begin{equation}
 W_n=E_n\times S^1_{\gamma_n},
                                                        \label{iv:k72:eq:SI.9}
\end{equation}
where \(E_n\) is the nodal source neighbourhood with Tate parameter
\(Q_n\). This assertion is relative to the exact outer coordinates
just prescribed. Over the closed parameter, \eqref{iv:k72:eq:SI.3} closes the
toric charts and commutes with their periods. The source and real-norm
data are periodic. The line phase is treated in the
\hyperref[iv:k72:part:periods]{boundary connection calculation}.

\paragraph{The source flow and the Cox cap.}\phantomsection\label{iv:k72:part:source-cap}

For each fixed integer \(n\), shrink the protected \(q\) disc
uniformly over the compact parameter circle and \(0\le s\le1\).
Write \(L_g=\log g\) and interpolate the source parameters by
\(Q_s=\kappa q\exp(snL_g)\), \(0\le s\le1\). Near the node \(xy=Q_s\)
the horizontal vector field is
\begin{equation}
 \partial_s+nL_g y\partial_y.                         \label{iv:k72:eq:SI.10}
\end{equation}
Its underlying real derivative keeps \(q,\theta\) fixed and
preserves the node and its two branches. In the node chart, flow from
\(s_0\) to \(s_1\) multiplies \(y\) by
\(\exp((s_1-s_0)nL_g)\), and the inverse uses \(s_0-s_1\).
On the outer regular collar put \(\tau_s=\log Q_s/(2\pi i)\)
and prescribe \(u+\tau_s v\mapsto u+\tau_0v\), with inverse
\(u+\tau_0v\mapsto u+\tau_s v\). Both are horizontal over the same
\(\partial_s\); their difference on the overlap is vertical. A partition
equal to one on the protected node and outside collars interpolates
them in this affine space. On the compact source neighbourhood the
resulting boundary-tangent field has a complete flow. Write \(\Phi_{s_0,s_1}\) for this flow. Its inverse is
\(\Phi_{s_1,s_0}\). The map \(\Phi_{1,0}:E_n\to E_0\) is
periodic in \(\theta\), equals the marked-period map on the whole
outer collar, and is the displayed smooth flow near the node.

Transport the fixed normalization sphere by this source flow. Its
gamma graph and the graph at \(n=0\) lie in the short arc \eqref{iv:k72:eq:SI.8}, with
the same ordered, distinct endpoint values. Their convex interpolation
remains embedded: the source normalization is injective except at its
two node preimages, and those two heights stay distinct. The velocity
extends from the sphere to a tube and then by a cutoff. Its time-dependent flow gives an ambient isotopy, fixed on the
outside collar and periodic in the parameter. Solving the flow
backward gives its inverse at every time.

In the native fixed star
\((z,n_0,n_1)=(Z,q/(ZV),V)\) the character map is exactly
\begin{equation}
 (z,n_0,n_1)\longmapsto(z,z^n n_0,z^{-n}n_1),
 \qquad q=zn_0n_1.                                  \label{iv:k72:eq:SI.11}
\end{equation}
The inverse on \(z\ne0\) is
\((z,N_0,N_1)\mapsto(z,z^{-n}N_0,z^nN_1)\).
Both directions preserve \(q\) and the physical circle. Let
\(D_0,D_\infty\) be the two marked branch sections. The return
arrow from the sheared positive spinor bundle to the reference bundle
is the Cartier map
\begin{equation}
 E_n^{\rm spin}=E_0^{\rm spin}\otimes
               \mathcal O(n(D_0-D_\infty))
       \longrightarrow E_0^{\rm spin},\qquad v\longmapsto Z^n v.
                                                        \label{iv:k72:eq:SI.12}
\end{equation}
Use branch equations \(x,y\) with \(Z=x/y\). Multiplication by
\(Z^n\) sends the Cartier frames
\((x^{-n-1}y^n,x^{-n}y^{n+1})\) to \((1/x,y)\).
Multiplication by \(Z^{-n}\) sends them back. They are nonzero
bundle frames on their charts, including the branch divisors; these
identities define inverse bundle maps across both branches.

In the \hyperref[iv:k68:part:hermitian-dual]{positive-weight
spinor convention} of \cref{night:P3K.68},
\((a,b)=(\overline{n_0},n_1)\). Thus the forward character map
and its inverse have coefficient formulas
\[
 (a,b)\longmapsto(\overline Z^{\,n}a,Z^{-n}b),\qquad
 (a',b')\longmapsto(\overline Z^{-n}a',Z^n b').
\]
For \(Z=\varrho e^{i\varphi}\), \(\varrho=|Z|>0\), their
common phases are respectively \(e^{-in\varphi}\) and
\(e^{in\varphi}\). Their positive diagonal factors are
\(\operatorname{diag}(\varrho^n,\varrho^{-n})\) and its inverse.
The second direction is the direction of \eqref{iv:k72:eq:SI.12};
the displayed Cartier frame maps give its extension across the
branches. The source flow derivative and the positive triangular
graph-normal map are carried through their time-dependent tube
flows, whose inverses are the backward flows.

Denote the Cartier bundle map by \(Y_n\) and transport the
Hermitian metric by
\(\langle v,w\rangle_n=\langle Y_nv,Y_nw\rangle_0\).
Its unit-sphere map is \(v\mapsto Y_nv\), with inverse
\(w\mapsto Y_n^{-1}w\); it commutes with the physical circle.
The polar map \(v\mapsto(\|v\|,v/\|v\|)\), on nonzero
vectors, has inverse \((\varsigma,\xi)\mapsto\varsigma\xi\), \(\varsigma>0\). This comparison
retains the radius and the full positive factors in the transported
metrics. On the normal three-plane of traceless Hermitian
endomorphisms the maps are
\[
 T\longmapsto Y_nTY_n^{-1},\qquad
 T'\longmapsto Y_n^{-1}T'Y_n.
\]
They are inverse isometries. In the Cartier frames they identify the
common adjoint factor. The physical height remains the product in
\eqref{iv:k72:eq:SI.11}; its higher-normal collar map is the
source and tube flow just described, with its backward inverse.

Extend the sphere isotopy over its three-ball by cutting off the
boundary velocity in a collar. Its ball flow \(\mathcal B_n\)
has inverse the backward ball flow. In the common adjoint coordinates
the cap map and its inverse are
\[
 (P,\xi)\longmapsto(\mathcal B_n(P),\xi),\qquad
 (P',\xi')\longmapsto(\mathcal B_n^{-1}(P'),\xi').
\]
On the normal sphere cover the second factor is carried by \(Y_n\)
and its inverse in the transported unit frames. These maps commute
with the physical circle and match the tube map on the whole collar.
This is the source and cap construction of
\eqref{iv:k63:eq:SQ.8}--\eqref{iv:k63:eq:SQ.9}, here with the
constant marked source. It gives an oriented diffeomorphism
\begin{equation}
 C_n=(W_n\setminus\operatorname{int}(F_n\times D^3))
                      \cup(D^3\times S^2)\longrightarrow C_0.
                                                        \label{iv:k72:eq:SI.13}
\end{equation}
Write this map as \(\Psi_n:C_n\to C_0\). Its inverse reverses
the source, graph, tube and ball flows in their order and uses
\(Y_n^{-1}\) on the normal factor. Below, \(U_n\) on the common
piece denotes \((\Psi_n^{-1})^*U_n\), with inverse transport
\(\Psi_n^*\). The finite caps and the exterior keep their given
source, line and closing maps.

\paragraph{Period coefficients and boundary connections.}\phantomsection\label{iv:k72:part:periods}

Use the complex period coefficients
\begin{equation}
 (z,\ell)=u(1,0)+v(\tau,\mu)+d(0,1)+\gamma(G,\zeta),
                                                        \label{iv:k72:eq:SI.14}
\end{equation}
where \(z=\log Z/(2\pi i)\), \(\ell=\log V/(2\pi i)\),
\(\tau=\log(\kappa q)/(2\pi i)\), \(\mu=\log\alpha_L/(2\pi i)\),
\(G=\log g/(2\pi i)\), and \(\zeta=\log(q\eta)/(2\pi i)\).
Put \(\Delta=\Im\tau\,\Im\zeta-\Im\mu\,\Im G\).
The inverse coefficients are
\[
 v=\frac{\Im\zeta\,\Im z-\Im G\,\Im\ell}{\Delta},\qquad
 \gamma=\frac{-\Im\mu\,\Im z+\Im\tau\,\Im\ell}{\Delta},
\]
\[
 u=\Re z-\Re\tau\,v-\Re G\,\gamma,\qquad
 d=\Re\ell-\Re\mu\,v-\Re\zeta\,\gamma.
\]
The nonzero determinant is the denominator of
\eqref{iv:k72:eq:SI.7} divided by \((2\pi)^2\).
Differentiating these expressions retains every unit and its derivative. The coordinates are the closed
ones in \eqref{iv:k72:eq:SI.3}. With \(\alpha=\arg q/(2\pi)\), their integer deck maps are
\begin{equation}
 q\text{-turn}:(u,d)\mapsto(u-v,d-\gamma),\qquad
 \theta\text{-turn}:(u,d)\mapsto(u,d-J\gamma).
                                                        \label{iv:k72:eq:SI.15}
\end{equation}
The inverse decks add \((v,\gamma)\) and \((0,J\gamma)\),
respectively. The bounded source and line seam factors have the
chosen periodic logarithms, hence zero additional integer change.

Direct substitution of both characters in \eqref{iv:k72:eq:SI.14} gives
\begin{equation}
 u_n=u,\quad v_n=v,\quad\gamma_n=\gamma-nv,\quad d_n=d-nu.
                                                        \label{iv:k72:eq:SI.16}
\end{equation}
The inverse is \(u=u_n\), \(v=v_n\),
\(\gamma=\gamma_n+nv_n\), \(d=d_n+nu_n\).
For the meridian-one line \(U=M^*\), the boundary connections are
\begin{equation}
 A_0=dd+(\alpha+J\theta)d\gamma,\qquad
 A_n=dd_n+(\alpha+J\theta)d\gamma_n+nJ\theta\,dv.
                                                        \label{iv:k72:eq:SI.17}
\end{equation}
The \(q\)-turn sends \(u_n\) to \(u_n-v_n\) and \(d_n\)
to \(d_n-\gamma_n\). The \(\theta\)-turn fixes \(u_n\) and
sends \(d_n\) to \(d_n-J\gamma_n-nJv_n\). Substitution
leaves both connections unchanged. In physical coordinates they
include all differentials in \eqref{iv:k72:eq:SI.14}. Their difference is
\begin{equation}
 \beta_n=A_n-A_0=-n(du+\alpha\,dv).                  \label{iv:k72:eq:SI.18}
\end{equation}
Put \(\phi_\kappa=\Im\log\kappa/(2\pi)\), using the
chosen logarithm. The coframe with the full Tate phase is
\(du+(\alpha+\phi_\kappa)dv\); consequently \eqref{iv:k72:eq:SI.18} retains the
additional \(n\phi_\kappa dv\) when expressed in that coframe.

\paragraph{The graph line and the ordered Wang classes.}\phantomsection\label{iv:k72:part:graph-line}

Let \(b:C_0\to\mathbb R/\mathbb Z\) be the source graph map with boundary
value \(v\). It extends over the Lefschetz two-handle because the
attaching vanishing circle is the \(u\) circle and \(v\) is constant on
it. On the fixed sphere its restriction has a real lift. Modify that
lift by a supported real homotopy to make \(b\) constant on a smaller
fixed tube; it then extends constantly over the cap. The marked
source and both branch sections return literally in the closed
coordinates, so this construction is periodic. Write \(f\) for the supported real difference of these graph maps.
The clutch comparison multiplies coefficients by
\(\exp(2\pi i nJ\theta f)\), with inverse using \(-f\).
Its endpoint factors are exactly the two graph clutches.

On the completed six-dimensional piece \(\mathcal C\) define the line
\(\mathcal T\) by its theta-cut coefficient gluing
\(w\mapsto e^{2\pi i b}w\). Its connection in those frames is
\(d-2\pi i\theta\,db\), so
\begin{equation}
 c_1(\mathcal T)=\Xi=d\theta\wedge db,\qquad\Xi^2=0.
                                                        \label{iv:k72:eq:SI.19}
\end{equation}
On the normalization graph cut, the constant factor
\(\alpha_{L,n}/\alpha_L\) has winding \(nJ\). The theta-cut description is
\(d_n\mapsto d_n-nJb\) relative to the reference line, exactly the dual
coefficient gluing of \(\mathcal T^{nJ}\). On the doubly cut rectangle, the change
\(d_n\mapsto d_n+nJ\theta b\), with inverse subtracting
\(nJ\theta b\), intertwines these descriptions. The remaining logarithms are explicitly
\begin{equation}
 nf_\beta-nf_\kappa-n^2f_g,
 \qquad -nf_g,                                       \label{iv:k72:eq:SI.20}
\end{equation}
with the fixed scalar-radius constant retained. They extend in the
chosen full unit charts.

For the integral check, \(H_1(C_0)=\mathbb Z\langle b,\gamma\rangle\) and
\(H_2(C_0)=\mathbb Z\langle\text{Hopf meridian},b\times\gamma\rangle\).
The removal Thom sequence adds the normal meridian, since the
regular fibre times gamma misses \(F\); the cap identifies that
meridian and kills the primitive fibre class. All groups are free.
The parameter maps fix \(b,\gamma\) and the oriented meridian. They
cannot add a meridian to the regular \(b\times\gamma\) class: the Euler line has value zero on that real-period torus and one on the
meridian. Wang therefore adds precisely the two ordered classes
\(b\times\theta,\gamma\times\theta\).
The coordinate interchange
\[
 \sigma:S^1_\theta\times S^1_b\longrightarrow
              S^1_b\times S^1_\theta,\qquad
              (\theta,b)\longmapsto(b,\theta)
\]
has inverse \((b,\theta)\mapsto(\theta,b)\) and derivative
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
of determinant \(-1\). The line map above \(\sigma\) leaves the
complex coefficient \(w\) unchanged.
It carries the theta-cut transition \(w\mapsto e^{2\pi ib}w\)
and the connection \(d-2\pi i\theta\,db\) exactly.
Since \(\sigma^*(db\wedge d\theta)=-d\theta\wedge db\),
the two ordered evaluations of the line difference are
\begin{equation}\label{iv:claim:K72:ordered-wang-evaluation}
 \left\langle nJ\Xi,[S^1_\theta\times S^1_b]\right\rangle=nJ,
 \qquad
 \left\langle nJ\Xi,[S^1_b\times S^1_\theta]\right\rangle=-nJ .
\end{equation}
Thus its value on the first displayed Wang class is \(-nJ\).
Its value on the second is zero because \(\eta_n/\eta=g^{-n}\)
has a logarithm, and its value on both fibre generators is zero
by \eqref{iv:k72:eq:SI.12} and the primitive real-period section. Consequently
\begin{equation}
 c_1(U_n)-c_1(U_0)=nJ\Xi.                            \label{iv:k72:eq:SI.21}
\end{equation}

\paragraph{The prescribed relative line isomorphism.}\phantomsection\label{iv:k72:part:relative-line}

The boundary groups and the restriction image are
\begin{equation}
 H_1(\mathcal B)=\mathbb Z\langle\alpha,\theta,v,\gamma\rangle,
 \quad \operatorname{im}H^1(\mathcal C)=
       \mathbb Z\langle d\theta,db,d\gamma\rangle.
                                                        \label{iv:k72:eq:SI.22}
\end{equation}
The \(q\) monodromy kills \(u\) primitively. The source theta
deck fixes both real source coefficients. The gamma map extends
through the cap by its real lift on the short fixed graph, and
the theta family has the free section defined by the closed
coordinates. Thus the remaining relative boundary winding is
the integral \(q\)-angle coefficient.

Write \(\gamma=\gamma_n\) in the common piece. Use the full
inverse period coordinates of \eqref{iv:k72:eq:SI.14} to choose
the physical point with \(d_n=0\), and let \(e_n\) be its
associated line frame with the transported metric. Reading the
physical circle coefficient is the inverse frame map. Choose
\(e_0\) by the same rule with \(d_0=0\), and use the cut
frame \(t\) of \(\mathcal T\). The prescribed boundary map
and inverse in the dual frames are
\[
 J_{n,\partial}(w e_n^*)=w e_0^*\otimes t^{nJ},\qquad
 J_{n,\partial}^{-1}(w e_0^*\otimes t^{nJ})=w e_n^*.
\]
The \(q\) multiplier of \(e^{-2\pi i d_n}\) is
\(e^{2\pi i\gamma}\), and its parameter multiplier is
\(e^{2\pi iJ(\gamma+nv)}\), by \eqref{iv:k72:eq:SI.15}
and \eqref{iv:k72:eq:SI.16}. Those of \(U_0\) are
\(e^{2\pi i\gamma}\) and \(e^{2\pi iJ\gamma}\);
those of \(\mathcal T^{nJ}\) are \(1\) and
\(e^{2\pi inJv}\). The fibre deck multipliers are one
in both frame systems. Thus both arrows descend with every
full period and the prescribed physical-line frame.

Choose one parameter value \(\theta_*\), gamma zero outside
\eqref{iv:k72:eq:SI.8}, and a constant Tate section \(Z=Z_*\)
with \(|Z_*|=1\), at a smooth normalization point avoiding
the finitely many marked source sections and the two branches
at that parameter. On a small parameter arc the same point
and one uniformly smaller \(q\) disc work. The relations
\(\log|Z_*|=\log|V|=0\) give \(v=\gamma=0\) in
\eqref{iv:k72:eq:SI.7} and \eqref{iv:k72:eq:SI.14}.
In the closed first-vertex charts the section-disc map is
\begin{equation}
 (q/Z_*,Z_*,1)\longmapsto
              (qZ_*^{n-1},Z_*,Z_*^{-n}).              \label{iv:k72:eq:SI.23}
\end{equation}
The height is \(q\) on both sides. The two nonvanishing
coordinates remain nonzero at \(q=0\), so this disc lies in
the free locus and misses the fixed surgery. The full character
map on its chart is
\((x,z,v)\mapsto(z^nx,z,z^{-n}v)\), with inverse
\((X,z,V_n)\mapsto(z^{-n}X,z,z^nV_n)\), on \(z\ne0\).
In the original coordinates the inverse of
\eqref{iv:k72:eq:SI.4} retains every extending seam unit.

On this disc the physical map \(F_n:M_0\to M_n\) has
coefficient \(Z_*^{-n}\) and inverse coefficient \(Z_*^n\).
Its reverse dual \(R_n=F_n^*:U_n\to U_0\) has coefficient
\(Z_*^{-n}\). With the cut frame of \(\mathcal T\), the
prescribed disc arrow and its inverse are
\[
 J_{n,*}=m_{Z_*^n}(R_n\otimes1),\qquad
 J_{n,*}^{-1}=(R_n^{-1}\otimes1)m_{Z_*^{-n}},
\]
where \(m_c\) multiplies the target coefficient by \(c\).
Both maps have coefficient one in the stated period frames;
the two full nonzero constants cancel in both compositions.
They extend \(J_{n,\partial}\) over the entire disc with
its given physical frame. The source horizontal flow fixes
this section on the chosen parameter arc: its boundary field
fixes \(v=0\), and the node is disjoint. A parameter cutoff
extends this choice periodically, retaining the original node
and outer collars. The disc tests the alpha generator in
\eqref{iv:k72:eq:SI.22}. Its integral winding is constant
on the connected boundary, so the value at \(\theta_*\)
determines it throughout that boundary.

Apply the full Cech construction of
\cref{iv:k66:part:cech-disc-extension} of \cref{night:P3K.66}, with its cochain formula
\eqref{iv:k66:eq:EC.21}, to the actual line
\[
 \mathcal R_n=U_n\otimes U_0^{-1}\otimes\mathcal T^{-nJ}
       =\operatorname{Hom}(U_0\otimes\mathcal T^{nJ},U_n).
\]
Its integral class is zero by \eqref{iv:k72:eq:SI.21}.
Here are the exact inputs and resulting maps. On a good cover
of this \(\mathcal C\), use its actual full frame \(E_i\),
including \eqref{iv:k72:eq:SI.20}, and put
\(r_i=\|E_i\|>0\), \(\widehat E_i=r_i^{-1}E_i\).
The inverse frame change is \(E_i=r_i\widehat E_i\).
For \(E_j=t_{ij}E_i\), the unit transition is
\(g_{ij}=t_{ij}r_i/r_j\); all nonunit factors and their
source-flow pullbacks remain in these maps.
Use real overlap logarithms of \(g_{ij}\), subtract the
integral one-cochain supplied by the zero class, and call the
result \(r_{ij}\). With the subordinate partition \(\varphi_k\),
\eqref{iv:k66:eq:EC.21} gives
\[
 a_i=\sum_k\varphi_k r_{ki},\qquad
 K|_{U_i}=e^{-2\pi i a_i}\widehat E_i,
 \qquad
 J_n^{\rm abs}|_{U_i}=\widehat E_i^{-1}e^{2\pi i a_i}.
\]
The cited overlap computation proves that these are inverse
global maps in the two Hom directions. In particular the
desired direction is
\begin{equation}
 J_n:U_n\longrightarrow U_0\otimes\mathcal T^{nJ}.
                                                        \label{iv:k72:eq:SI.24}
\end{equation}

Put \(\chi=J_{n,\partial}(J_n^{\rm abs}|_{\mathcal B})^{-1}\).
The disc arrow above extends this nonzero ratio over its
\(q\) disc, so the disc argument in the cited construction
gives its zero alpha winding. Write its other three windings
as \(a_\theta,a_b,a_\gamma\), and use the completed
circle map \(\gamma_{\mathcal C}\) of \eqref{iv:k72:eq:SI.22}.
The extending winding factor and its reciprocal are
\[
 \chi_{\mathrm{wind}}=e^{2\pi i(a_\theta\theta+a_b b+a_\gamma\gamma_{\mathcal C})},
 \qquad
 \chi_{\mathrm{wind}}^{-1}=e^{-2\pi i(a_\theta\theta+a_b b+a_\gamma\gamma_{\mathcal C})}.
\]
The zero-winding quotient on the boundary has a real lift
\(L\). Extend it with the boundary collar cutoff of the same
construction to \(\widetilde L\) on \(\mathcal C\).
The full maps are
\[
 J_n=\chi_{\mathrm{wind}}e^{2\pi i\widetilde L}J_n^{\rm abs},\qquad
 J_n^{-1}=(J_n^{\rm abs})^{-1}e^{-2\pi i\widetilde L}\chi_{\mathrm{wind}}^{-1}.
\]
Their boundary values are exactly \(J_{n,\partial}\) and
its inverse, since the scalar product there is \(\chi\).

The actual inner cap in \eqref{iv:k72:eq:SI.13} is
\(D^3\times S^2\times S^1_\theta\), with its transported
Hopf line. For a residual gauge on its boundary, remove its
theta winding and write the remaining real lift as
\(L_\partial(p,\omega,\theta)\). The cap extension from the
same Cech construction is explicitly, at the ball point \(rp\),
\[
 e^{2\pi i a_\theta\theta+2\pi i\zeta(r)L_\partial(p,\omega,\theta)},
 \qquad
 e^{-2\pi i a_\theta\theta-2\pi i\zeta(r)L_\partial(p,\omega,\theta)},
\]
for its inverse. Here \(\zeta=1\) near the boundary and
\(\zeta=0\) near the ball centre, where the values are
\(e^{\pm2\pi i a_\theta\theta}\). These scalar maps are
smooth on the full cap and commute with its actual transition
character. Thus every annular integer and finite-cap character
is retained in the prescribed relative line isomorphism.

\paragraph{The relative Pontryagin pairing.}\phantomsection\label{iv:k72:part:pontryagin}

On the outer collar use the stable coframe
\[
 du+(\alpha+\phi_\kappa)dv,\quad dv,\quad d\gamma,
 \quad d\alpha,\quad d\theta,\quad dr_q.
\]
The piece map \eqref{iv:k72:eq:SI.13}, prescribed in the real-period coordinates
on this whole collar, has coframe matrix
\begin{equation}
 K=I+n\phi_g E_{12}-nE_{32},\qquad
 K^{-1}dK=n\,d\phi_g E_{12}.                         \label{iv:k72:eq:SI.25}
\end{equation}
Its inverse is
\(K^{-1}=I-n\phi_gE_{12}+nE_{32}\).
Here \(\phi_g=\Im\log g/(2\pi)\) is independent of \(\theta\).
The line phase \(J\theta\) enters \eqref{iv:k72:eq:SI.17}, and
its norm enters \(\gamma\). The Maurer form
\(\omega=K^{-1}dK\) has square zero.
Use a smooth cutoff \(\psi\), independently of the Euler
characteristic \(\chi\), and interpolate the flat tangent
connections by \(\psi(r_q)\omega\). The curvature is
\begin{equation}
 F=\psi' dr_q\wedge\omega+(\psi^2-\psi)\omega^2,
 \qquad\operatorname{tr}F^2=0.                       \label{iv:k72:eq:SI.26}
\end{equation}
Thus the tangent \(p_1\) form for these connections vanishes
throughout the gluing collar. The source and graph isotopies are
fixed on that collar.

On \(C_0\) choose nested fixed tubes so that all surgery and
connection modifications lie inside an inner tube, and choose
the tangent connection outside it pulled from the source
\(E_0\), with a trivial gamma line. It has the specified flat source
part on the outer collar. At a fixed theta, a regular product level
of \(b:E_0\to S^1\) is \(N^3\times S^1_\gamma\), and the pulled-back
source \(p_1\) four-form restricts to zero on it. Modify \(b\) by its
real lift to be constant on a larger tube. A regular value distinct
from that constant gives a level missing the entire surgery and
all connection changes. The regular-value cobordism of this
supported homotopy is relative to the original outside boundary;
the closed \(p_1\) form and its zero outer trace show its integral
remains zero. The cobordism identifies the new level with the relative cycle of
the product level. Its two normal
directions in \(\mathcal C\) are the framed \(b\) and theta directions.
Consequently, with the chosen flat boundary connection,
\begin{equation}
 \langle p_1(T\mathcal C),\Xi\rangle=0.              \label{iv:k72:eq:SI.27}
\end{equation}
Here \(p_1\) is relative and \(\Xi\) is absolute. Equation \eqref{iv:k72:eq:SI.24}
makes the line change exactly \(nJ\Xi\) plus the displayed boundary primitive. The former pairs to zero by \eqref{iv:k72:eq:SI.27}; the exact terms
pair to a boundary integral which vanishes on the whole collar
by \eqref{iv:k72:eq:SI.26}. The exterior is unchanged. Therefore
\begin{equation}
 \ell_{U,n}=\ell_{U,0}=-24\chi,
 \qquad\ell_{M,n}=24\chi.                           \label{iv:k72:eq:SI.28}
\end{equation}

\paragraph{The oriented collar cube.}\phantomsection\label{iv:k72:part:collar}

Use the \hyperref[iv:k68:part:physical-transfer]{physical/dual
and inverse-closing maps} of \cref{night:P3K.68}. In the positive
orientation
\[
 \Omega_+=dr_q\wedge d\alpha\wedge du\wedge dv
                        \wedge d\gamma_B\wedge d\theta,
\]
the real curvature \(F=dA\) is that of \(U\). The physical line and the physical-to-Jin parameter reversal give
\begin{equation}
 k_M=\int_{\Omega_+}F^3,
 \qquad k_U=-\int_{\Omega_+}F^3.                     \label{iv:k72:eq:SI.29}
\end{equation}
On nonzero vectors the associated-line map is
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(cv)=c^{-1}D_M(v),\quad c\in\mathbb C^*.
\]
Under the canonical identification \(M^{**}=M\), its inverse is
\(D_{M^*}\), using the induced dual metric. The physical-to-Jin map reverses the parameter:
\([p,t]\mapsto[p,1-t]\), with the same inverse and its
circle-equivariant associated-line lift. It fixes the middle fibre
and reverses the oriented parameter. These are the conventions in
\cref{night:P3K.66} and the cited transfer map.

On the common completed piece \eqref{iv:k72:eq:SI.24} permits the affine
curvature \(F_n=F_0+nJ\Xi\). Since \(\Xi^2=0\), its cube change is
linear in \(n\). The common exterior connection is kept. In the
piece coefficients, write gamma for \(\gamma_n\); thus
\(\gamma_{\rm ext}=\gamma+nv\), \(d_{\rm ext}=d_n+nu\). Its full
boundary connection and curvature pull back to
\begin{equation}
 A_{{\rm ext},n}=dd_n+(\alpha+J\theta)d\gamma
                         +n\{du+(\alpha+J\theta)dv\},
 \quad F_{{\rm ext},n}=(d\alpha+Jd\theta)
                                      \wedge(d\gamma+n\,dv).
                                                        \label{iv:k72:eq:SI.30}
\end{equation}
The piece-minus-exterior form is exactly
\(\beta_n=-n(du+\alpha dv)\), and \(d\beta_n=-n d\alpha\wedge dv\).
Both \(F_{{\rm ext},n}^2\) and \((d\beta_n)^2\) vanish. Orient the
outward boundary of the piece by
\[
 \Omega_{\mathcal B}=d\alpha\wedge du\wedge dv
                                    \wedge d\gamma\wedge d\theta.
\]
Its marked unit cell has integral one; the nilmanifold monodromy preserves this cell and volume. Exterior multiplication gives
\(3\beta_n\wedge(F_{{\rm ext},n}+s\,d\beta_n)^2
=6Jn^2s\,\Omega_{\mathcal B}\). Hence
\begin{equation}
 3\int_0^1\beta_n\wedge
            (F_{{\rm ext},n}+s\,d\beta_n)^2\,ds
                       =3J n^2\Omega_{\mathcal B}.     \label{iv:k72:eq:SI.31}
\end{equation}
On the outward collar use
\(A(t)=A_{{\rm ext},n}+\psi(t)\beta_n\), with
\(\psi(0)=1\), \(\psi(1)=0\), constant near both endpoints.
Its curvature cube is
\[
 F(t)^3=3\psi'(t)\,dt\wedge\beta_n\wedge
          (F_{{\rm ext},n}+\psi(t)d\beta_n)^2.
\]
With orientation \(dt\wedge\Omega_{\mathcal B}\), its integral
runs from \(s=1\) to \(s=0\),
and is \(-3Jn^2\). Combining the interior linear term with this
complete collar yields one fixed real constant \(L\) such that
\begin{equation}
 k_{M,n}=k_{M,0}+Ln-3Jn^2.                           \label{iv:k72:eq:SI.32}
\end{equation}
The relative map \eqref{iv:k72:eq:SI.24} identifies the tensor
connection with exactly this boundary gauge, so the calculation
accounts for the entire gluing term.

\paragraph{The first shear and the integer characteristics.}\phantomsection\label{iv:k72:part:first-shear}

At \(n=1\), use the
\hyperref[iv:k62:part:c2-bordism]{second-star Cox bordism}
of \cref{night:P3K.62}. Its first
outer map is the identity and its second is base \(\kappa^{-1}\),
normal \(\operatorname{diag}(\alpha_L^{-1},\kappa\alpha_L)\).
The second inverse has base factor \(\kappa\) and normal matrix
\(\operatorname{diag}(\alpha_L,(\kappa\alpha_L)^{-1})\).
Both maps are independent of the scalar parameter. The two inner charged
boundaries carry one and the same physical-delta gauge, so it
extends through these constant outer maps. On the additional
normal-sphere boundary, both its determinant line and its normal
three-plane are pulled from the three-dimensional fixed factor.
Write \(\varpi\) for the determinant-line class on this boundary,
independently of the graph map \(b\). Then
\(\varpi^2=p_1(\nu)=p_1(T\bar X)=0\). The individual identities
\[
 4\int x^3=3\varpi^2+p_1(\nu),\qquad
 \int p_1x=p_1(T\bar X)+p_1(\nu)
\]
give zero for both characteristic corrections. The source, cap,
physical-circle gauge and closing factors are those of the cited
bordism.
The second-star target basis \((e_1,e_1+e_2)\) is exactly \(T_1\):
its second triangle translated by \(-e_1\) is the first \(T_1\)
triangle, and its first translated by \(e_2\) is the second.
These translations are the \(h^{-1}\) and \(B\) periods with
all their units, so the induced quotient/cap arrow is the literal
identity in the absolute charts. Thus \(k_{M,1}=k_{M,0}\) in the
same Cox marking used in \eqref{iv:k72:eq:SI.13}. It follows from \eqref{iv:k72:eq:SI.32} that
\(L=3J\).

Substitution of \(L=3J\) and \(k_{M,0}=3H\) in
\eqref{iv:k72:eq:SI.32}, together with \eqref{iv:k72:eq:SI.28},
gives the pairs in \eqref{iv:k72:eq:SI.33}.
The identity \(A_M=(4k_M-\ell_M)/24\) gives its index.
The physical Hopf transfer has \(k_M=m+n_0\), \(\ell_M=4m\);
solving these two integer equations gives \eqref{iv:k72:eq:SI.34}.
Reduction modulo \(28\) agrees with \cref{night:P3K.64}.

\paragraph{The doubled ordinary seed.}\phantomsection\label{iv:k72:part:ordinary-seed}

For the doubled ordinary plumbing product of \cref{night:P3K.64}
and the \hyperref[iv:k70:part:native-ordinary]{native-to-ordinary
cylinder} of \cref{night:P3K.70},
the comparison has the pure-left \(-2J\) endpoint. The single
native pair in \eqref{iv:k72:eq:SI.34} pulls back under the
parameter double to
\((12\chi,6H-12\chi-6Jn(n-1))\). The cylinder subtracts
\(2J\) from its left coordinate. With
\(V_{00}=-m_0-n_0\), \(\delta_0=2n_0+V_{00}\), the fixed
ordinary entries are
\begin{equation}
 V_{00}^{(2)}=2J-6H+6Jn(n-1),\qquad
 \delta_0^{(2)}=2J+6H-24\chi-6Jn(n-1).
                                                        \label{iv:k72:eq:SI.35}
\end{equation}
In the ordered basis
\(P_n=\left(\begin{smallmatrix}1&0\\n&1\end{smallmatrix}\right)\),
with inverse
\(\left(\begin{smallmatrix}1&0\\-n&1\end{smallmatrix}\right)\),
the trace maps of \cref{night:P3K.55,night:P3K.64} give
\[
 \Lambda=P_n^{-1}\operatorname{diag}(0,2J)P_n
       =\begin{pmatrix}0&0\\2Jn&2J\end{pmatrix},\qquad
 w=(0,1,-1),
\]
\[
 I=(2J(2n-1),2J,-2J),\qquad
 W=(2J(1-2n),0,0).
\]
Here the ordered normal differences are \((-2,-1,-1)\), the
left contraction exponent is \(J\), and the first normal exponents are
\((2J(1-n),0,2J)\). Substitution in the full orbit and derivative
traces gives the displayed \(I,W\). For the standard basis
\(e_0,e_1,e_2\) of the labelled meridians, their oriented prism
identities are
\[
 V^{(2)}(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j^{(2)}-w_0\delta_0^{(2)}=W_j-W_0,
 \quad j=1,2.
\]
Since \(w_0=0\), \(w_1=1\), \(w_2=-1\), these determine
columns one and two and the last two derivative entries. Symmetry
and \eqref{iv:k72:eq:SI.35} give the complete ordinary seed
\begin{equation}
 V^{(2)}=
 \begin{pmatrix}
 2J-6H+6Jn(n-1)&2J(1-2n)&2J(2n-1)\\
 2J(1-2n)&2J&0\\
 2J(2n-1)&0&2J
 \end{pmatrix},
\label{iv:k72:eq:ordinary-matrix}
\end{equation}
\begin{equation}
 \delta^{(2)}=
 \begin{pmatrix}
 2J+6H-24\chi-6Jn(n-1)\\2J(2n-1)\\2J(1-2n)
 \end{pmatrix}.                                      \label{iv:k72:eq:SI.36}
\end{equation}
These are the integer data of the degree-two parameter pullback,
formed through the cylinder and the full source, line and cap seam.
The single-loop characteristic pair is \eqref{iv:k72:eq:SI.33}.
\end{proof}

\subsection{Scalar returns on lattice-basis fans}\label{iv:sec:k73-remainder}\label{iv:sec:k73}

\begin{theorem}[Scalar returns on lattice-basis fans]\hypertarget{tag-02VL}{}\label{night:P3K.73}
\StatementRecord{night:P3K.73}{proved}{02VL}{\SeriesRef{night:P3F.24}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.70}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.72}}

Use a fixed-source whole-zero \(I_1\) canonical scalar sphere family of
\cref{night:P3K.26,night:P3K.28} or the construction in
\cref{iv:correction:P3K.32}, or the original coprime family with the
\hyperref[iv:k67:part:original-endpoint]{AC endpoint}
of \cref{night:P3K.67}. Equip it with its marked Cartier line, source
translation, finite characters, integral annular cochain and forward
ordinary closing. Write \(\lambda=r^{M_0}\), with reference-page
data \(H,\chi\) in \cref{night:P3K.69}.
Take its positive \(r\)-loop or its constructed shorter positive
\(w=r^b\)-loop, \(b\mid M_0\), with the endpoint maps of
\cref{night:P3K.67}. Put \(c=1\) for the first loop and \(c=b\)
for the second, and set
\begin{equation}
 J=M_0/c,\qquad \widehat H=H/c,\qquad
 \widehat\chi=\chi/c.
 \label{iv:k73:eq:P3K.73.1}
\end{equation}
The quantities \(\widehat H,\widehat\chi\) may be rational.
The free invariants and increments below are integers on these families.

For \(P\in GL_2(\mathbb Z)\), use the full-fan maps and decreasing
integer factorization of
\cref{iv:k71:item:fan-identity,iv:k71:item:cox} of \cref{night:P3K.71}.
They give the unique canonical representative of \(T(P)\), its
vertical seed \(T_n\), and its word in \(Q_0,Q_1\).
Let \(F,\Delta\) be the variation matrix and derivative vector
of the doubled ordinary product. Start with
\begin{equation}
 F=\begin{pmatrix}
 2J-6\widehat H+6Jn(n-1)&2J(1-2n)&2J(2n-1)\\
 2J(1-2n)&2J&0\\2J(2n-1)&0&2J
 \end{pmatrix},
 \label{iv:k73:eq:initial-variation}
\end{equation}
\begin{equation}
 \Delta=\begin{pmatrix}
 2J+6\widehat H-24\widehat\chi-6Jn(n-1)\\
 2J(2n-1)\\2J(1-2n)
 \end{pmatrix},\qquad
 S=\widehat H/2-\widehat\chi-\frac J2n(n-1).
 \label{iv:k73:eq:P3K.73.2}
\end{equation}
Here \(S\) is the integer path sum for the single-loop physical class.

At a step \(P\mapsto P'=PQ_i\), \(i=0,1\), put
\(\xi=F_{ii}\), \(\zeta=\Delta_i\). At the target compute
\[
 N=(N_{jk})=2J(P')^{-1}e_2e_2^tP',\qquad
 l=(N_{22}-N_{21},N_{11}-N_{12},N_{22}),
\]
\[
 (x,y)^t=(P')^{-1}e_2,\quad
 \omega=(x,y,-x-y),\quad
 \nu=(-x-2y,-2x-y,x-y),
\]
\begin{equation}
 I_j=J\omega_j+\nu_j(l_j-J),\qquad
 W_j=J\omega_j-\nu_j(l_j-J),\qquad j=0,1,2.
 \label{iv:k73:eq:P3K.73.3}
\end{equation}
All three target weights \(\omega_j\) are nonzero. Set
\[
 \Upsilon=\omega_2^2\xi-\omega_2I_2,\qquad
 \Psi=\omega_2(2\xi-\zeta)-W_2,
\]
\begin{equation}
 F'_{jk}=\frac{I_j}{\omega_j}\delta_{jk}
               +\frac{\Upsilon}{\omega_j\omega_k},\qquad
 \Delta'_j=\frac{W_j+\Psi}{\omega_j},\qquad
 S'=S+\frac{\zeta-\xi}{4}.
 \label{iv:k73:eq:P3K.73.4}
\end{equation}
The symbol \(\delta_{jk}\) is the Kronecker delta.
The output is \([\Phi_P]=S\pmod{28}\), in the physical complex
orientation with \(\mu(\Sigma_j)=j/28\).
This computes every lattice-basis fan of these scalar
families, including their constructed shorter endpoints.

For the primitive OS45 datum of \cref{night:P3K.70}, the basis
\(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\)
has class \(11\). For the original \((3,4)\) sphere family
with its prescribed positive \(w=e^{-\pi i c_{\rm AC}}\)-loop,
these fan choices realize all twenty-eight elements of
\(\Theta_7\). In particular
\(\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)\)
has class \(3\).
\end{theorem}
\Needspace{10\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The shorter endpoint and its full parameter cover.}
\phantomsection\label{iv:k73:part:shorter-endpoint}

For the whole \(r\)-loop, \cref{night:P3K.72} constructs the
completed orbit pieces, physical line and full tangent collar.
Its pair \eqref{iv:k72:eq:SI.33} is
\begin{equation}
 (k_{M,n},\ell_{M,n})
       =(3H-3M_0n(n-1),24\chi).
 \label{iv:k73:eq:P3K.73.5}
\end{equation}
We use the following complete endpoint data from the
\hyperref[iv:k67:part:finite-endpoint]{finite-cap construction}
and \hyperref[iv:k67:part:closed-product]{closed product}
of \cref{night:P3K.67}.
Put \(P_i=M_0n_i/m_i\) and
\(\varepsilon=\sum_iP_i\in\{1,-1\}\), including the
order-one framing charts in this sum. Write
\(B_\lambda=\mathcal D_\lambda B_0\), where, for \(\lambda\in\mathbb C^*\),
\[
 \mathcal D_\lambda(Z,V)=(Z,\lambda V),\qquad
 \mathcal D_\lambda^{-1}(Z,V)=(Z,\lambda^{-1}V).
\]
Thus \(B_0=\mathcal D_\lambda^{-1}B_\lambda\); the source
coordinate is fixed and the physical-line coefficient is multiplied
by \(\lambda\). On the two native vertex charts this is
\[
 (a,b_1,c_1)\mapsto(\lambda^{-1}a,b_1,\lambda c_1),\qquad
 (u,v_1,w_1)\mapsto(\lambda u,\lambda^{-1}v_1,w_1).
\]
The inverse replaces \(\lambda\) by \(\lambda^{-1}\).
Both triple products are unchanged. This scalar multiplication
commutes with the source-period and finite-cap line maps.
For \(t\in\mathbb R\), its angular restriction is
\[
 \rho_t=\mathcal D_{e^{2\pi it}},\qquad
 \rho_t^{-1}=\rho_{-t},\qquad \rho_{t+1}=\rho_t.
\]
Let \(U\) be its rational lift of translation by \(+G\), and
\(h_0=e^{2\pi iH_0}\) its forward ordinary closing, with
the chosen logarithm \(H_0\). The rational factor
satisfies
\[
 g_0^b=h_0(B_0^{-1}/U^b)^\varepsilon,\qquad
 D_r=r^{-\varepsilon M_0/b}g_0U^\varepsilon:
       X_r\longrightarrow X_{\zeta_b r}.
\]
On the ordinary domain its inverse is
\(D_r^{-1}=U^{-\varepsilon}g_0^{-1}r^{\varepsilon M_0/b}\).
The full family map is
\((r,x)\mapsto(\zeta_b r,D_rx)\); its inverse sends
\((r',x')\) to
\((\zeta_b^{-1}r',D_{\zeta_b^{-1}r'}^{-1}x')\).
These are rational source and line maps on
their ordinary domains.

On root chart \(i\), the factorization is
\[
 U=z^{e_i}h_i(z)L_i,\qquad L_i^b=B_0^{-1},\qquad
 D_iL_iD_i^{-1}=\chi_iL_i,\qquad
 \chi_i=\zeta_{m_i}^{e_i}=\zeta_b^{z_i}.
\]
The unit \(h_i\) is invariant, and the congruence is
\(P_i+\varepsilon z_i=0\pmod b\). The ordinary-to-cap
cochain adds \(M_0n_i\log z\,\delta/(2\pi ib)\),
canceling the ordinary power \(z^{-M_0n_i/b}\).
The remaining invariant unit times \(L_i^\varepsilon\)
and its reciprocal inverse therefore extend over the cap.
Their finite square is
\[
 L_i^\varepsilon A_{i,r}L_i^{-\varepsilon}
   =\chi_i^{-\varepsilon}A_{i,r}
   =\zeta_b^{P_i}A_{i,r}=A_{i,\zeta_b r}.
\]
It commutes with \(B_\lambda\); reversing the three factors
gives the inverse square. The full integral annular cochain is
\[
 \frac{P_i\delta-\varepsilon(A_i-I)e_\gamma}{b}
 =\left(0,-\varepsilon k_{i,2},\varepsilon k_{i,1},
              (P_i+\varepsilon z_i)/b\right)^t.
\]
Thus the root, source, physical line and every finite character
are part of the same endpoint, for both norm signs.

Use the logarithmic parameter \(v=\log r/(2\pi i)\).
On the logarithmic cusp cover, whose exponential is
\((z_1,z_2)\mapsto(e^{2\pi iz_1},e^{2\pi iz_2})\), write
\[
 \gamma=(\Gamma,C-s-M_0v),\qquad
 H_0=\varepsilon s+U_0(q),\qquad \Gamma=b\mu_G.
\]
Here \(U_0\) is the bounded base logarithm and \(\mu_G\)
is the chosen Tate lift of \(+G\). The full bounded vector is
\[
 \tau(v)=\frac{H_0\delta+\varepsilon\gamma}{b}
  =\left(\frac{\varepsilon\Gamma}{b},
     \frac{U_0+\varepsilon C-\varepsilon M_0v}{b}\right).
\]
This gives both the source and physical-line components. Put
\(\iota=\varepsilon M_0(b-1)/(2b^2)\) and
\(d(v)=\tau(v)+\iota\delta\).
The endpoint \(\widetilde D_r=e^{2\pi i\iota}D_r\)
has inverse \(D_r^{-1}e^{-2\pi i\iota}\).
This is a global physical-circle factor and carries the
same finite square.
The complete bounded vector and its closed-coordinate map are
\[
 \sigma(v)=\left(\varepsilon\Gamma v,
 v(U_0+\varepsilon C)-\frac{\varepsilon M_0}{2}(v^2-v)\right),
 \qquad (z_1,z_2)\longmapsto(z_1,z_2)-\sigma(v),
\]
with inverse \((z_1,z_2)\mapsto(z_1,z_2)+\sigma(v)\) on the logarithmic
cover. The cut multipliers satisfy
\[
 \sigma(v+1/b)-\sigma(v)=d(v),\qquad
 C_t(v)=\exp\bigl(\sigma(v)-\sigma(v+t)\bigr),
\]
for \(0\le t\le1\); each shorter cut uses \(0\le t\le1/b\).
\[
 P_j(v)=\exp\bigl(\sigma(v)-\sigma(v+j/b)\bigr),\qquad
 C_t(v+j/b)P_j(v)=C_{j/b+t}(v),
\]
\[
 \frac{\log P_j(v)}{2\pi i}
   =-j\tau(v)-j\iota\delta
          +\frac{\varepsilon M_0j(j-1)}{2b^2}\delta.
\]
\begin{equation}
 P_b(v)=\exp(-H_0\delta-\varepsilon\gamma).
 \label{iv:k73:eq:P3K.73.6}
\end{equation}
All exponential vectors use the fixed logarithmic cover.
The inverses negate those same vectors. The identities hold
on whole parameter neighborhoods and protected collars,
including every derivative, with the scalar correction
\(\iota\) and every intermediate cap character.
Indeed the uncorrected cyclic product is
\[
 e^{-2\pi i\varepsilon M_0(b-1)/(2b)}
          h_0B_\lambda^{-\varepsilon}.
\]
The \(b\) physical factors \(e^{2\pi i\iota}\) cancel
exactly this phase. The period \(B_\lambda^{-\varepsilon}\)
stays in the cusp representative and descends to the
ordinary closing \(h_0\).

For the original AC family, use the
\hyperref[iv:k67:part:original-endpoint]{original endpoint}
with \(b=6\), \(M_0=12KL\), \(w_h=r^6\) and
\(w_h=e^{-\pi i c_{\rm AC}/(KL)}\).
Its closed product uses
\[
 \sigma_{\rm desc}(v)=\sigma(v)+\varepsilon KLv\delta,
 \qquad
 \sigma_{\rm desc}(v+1/6)-\sigma_{\rm desc}(v)
                 =\tau(v)+\varepsilon KL\delta.
\]
The last summand is an integral physical period. Thus its
exponential is one in every toric and cap chart, and the
same product identity holds with \(\sigma_{\rm desc}\).
On the full \(r\)-cover the product comparison is
\[
 G_\theta=\rho_{-\varepsilon KL\theta}
          =\mathcal D_{e^{-2\pi i\varepsilon KL\theta}},\qquad
 G_\theta^{-1}=\rho_{\varepsilon KL\theta},\qquad
 0\le\theta\le1.
\]
Since \(KL\) is integral, \(G_0=G_1=\mathrm{id}\).
The source coordinate is fixed, and the physical-line winding
is \(-\varepsilon KL\). The displayed native coefficient maps
carry this action and its inverse to the entire cap overlap;
they commute with all source, line and finite affine maps.

In the vertical characters, the fixed native star has
\[
 (z,n_0,n_1)=(b_1,a,c_1),\qquad
 (z',n'_0,n'_1)
 =(\kappa_n w_1,\alpha_n v_1,(\kappa_n\alpha_n)^{-1}u).
\]
For a cut multiplier \((A,D)\), the first-chart factors are
\((A,(AD)^{-1},D)\), and the second-chart factors are
\((A^{-1},D^{-1},AD)\). Its Cox lift is
\begin{equation}
 (a_0,a_1,c_0,c_1)\longmapsto
       (a_0,Aa_1,(AD)^{-1}c_0,Dc_1).
 \label{iv:k73:eq:P3K.73.7}
\end{equation}
The inverse replaces \(A,D\) by their reciprocals. The map
preserves \(q=zn_0n_1\), intertwines the native transition
and commutes with the auxiliary Cox circle. Therefore
\eqref{iv:k73:eq:P3K.73.6} holds on both resolutions
and every intermediate seam.
The canonical covered product is carried to this one by the
based global physical action \eqref{iv:k70:eq:NV.4}
and the bounded-unit homotopies with zero endpoint logarithms.
Their inverse homotopies use the negative logarithms.
They extend over the original exterior and finite caps.
The normal-rescaling flow and its backward inverse carry
the full \(q\)-jets.

The parameter map is \(\theta\mapsto b\theta\pmod1\).
On its sheet \(j\), write \(\theta=(j+t)/b\),
\(0\le t\le1\), \(0\le j<b\). In the closed native charts
its full coefficient map is
\[
 C_{t/b}(v+j/b)P_j(v)C_{(j+t)/b}(v)^{-1}=1.
\]
Its inverse coefficient is
\(C_{(j+t)/b}(v)P_j(v)^{-1}C_{t/b}(v+j/b)^{-1}=1\).
Thus the covering sends \((x,t,j)\) to \((x,t)\)
in these charts, with inverse branch
\((x,t)\mapsto(x,t,j)\). The displayed products conjugate
these maps to the original coordinates. The finite-cap squares
and annular cochains above give their same full endpoint
identifications. The circle-equivariant lifts carry the
physical line, and their derivatives carry the stable tangent
bundle. This is an oriented degree-\(b\) cover of the
completed parameter-circle quotients. Consequently
\begin{equation}
 b k_{M,n}^{\rm short}=k_{M,n}^{r},\qquad
 b\ell_{M,n}^{\rm short}=\ell_{M,n}^{r}.
 \label{iv:k73:eq:P3K.73.8}
\end{equation}
The native free coordinates multiply by the same degree on
these products. Hence
\begin{equation}
 (m_n,n_n)=
 (6\widehat\chi,
  3\widehat H-6\widehat\chi-3Jn(n-1)).
 \label{iv:k73:eq:P3K.73.9}
\end{equation}
Multiplication by \(b\) is injective in these free integral
groups. The physical Hopf transfer of \cref{night:P3K.68}
then gives the single-loop integer \(S\) in
\eqref{iv:k73:eq:P3K.73.2}.

\paragraph{Full families on the canonical fan.}
\phantomsection\label{iv:k73:part:fan-family}

The full original cusp periods are
\begin{equation}
 h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B_\lambda:(Z,V)\mapsto(gZ,q\eta V),\qquad\eta=\lambda\beta.
 \label{iv:k73:eq:P3K.73.10}
\end{equation}
The bounded factors and their protected logarithms are functions
on the whole cusp disc.
Since \(b\mid M_0\), these periods return on the shorter
parameter loop; its exterior finite characters are carried
by the endpoint just constructed. A basis \(P\) changes
the characters by \(P^{-1}\), with inverse \(P\), and
the period generators by \(P\), with inverse \(P^{-1}\).
It sends the cut multiplier to its same integral monomial
image and preserves \eqref{iv:k73:eq:P3K.73.6}.

In the new characters the two vertex maps are
\begin{equation}
 (a,b_1,c_1)\mapsto((AD)^{-1}a,Ab_1,Dc_1),\qquad
 (u,v_1,w_1)\mapsto(ADu,D^{-1}v_1,A^{-1}w_1).
 \label{iv:k73:eq:P3K.73.11}
\end{equation}
Their inverse maps replace \(A,D\) by \(A^{-1},D^{-1}\).
Both triple products remain \(q\).
Use \(\Pi=(\Pi_{hj})\) for the complete unit-multiplier matrix.
Under a basis change \(Q\) it becomes
\begin{equation}
 \Pi'_{ik}=\prod_{h,j}\Pi_{hj}^{(Q^{-1})_{ih}Q_{jk}}.
 \label{iv:k73:eq:P3K.73.12}
\end{equation}
The inverse formula uses \(Q^{-1}\) in place of \(Q\).
Its exponent contractions are \(QQ^{-1}=Q^{-1}Q=I\),
so it recovers every original unit as the same function,
including its initial constant. The \(q\)-valuation matrix
is the identity, and the same conjugation preserves it.
All displayed coefficients therefore remain holomorphic units
on the protected disc.

For completeness, the full transition rows are
\[
\begin{array}{c|ccc}
 &u&v_1&w_1\\ \hline
C_0&\Pi_{11}\Pi_{21}b_1c_1&\Pi_{21}^{-1}ab_1&
                         \Pi_{11}^{-1}b_1^{-1}\\
C_1&\Pi_{12}\Pi_{22}b_1c_1&\Pi_{22}^{-1}c_1^{-1}&
                         \Pi_{12}^{-1}ac_1\\
C_2&a^{-1}&ab_1&ac_1 .
\end{array}
\]
Their inverses on their nonzero overlaps are
\[
\begin{array}{c|ccc}
 &a&b_1&c_1\\ \hline
C_0&\Pi_{11}\Pi_{21}v_1w_1&\Pi_{11}^{-1}w_1^{-1}&
                         \Pi_{21}^{-1}uw_1\\
C_1&\Pi_{12}\Pi_{22}v_1w_1&\Pi_{12}^{-1}uv_1&
                         \Pi_{22}^{-1}v_1^{-1}\\
C_2&u^{-1}&uv_1&uw_1 .
\end{array}
\]
Substitution of \eqref{iv:k73:eq:P3K.73.11} commutes with
each full row. In the native orders the three Cox lifts are
\[
\begin{aligned}
C_0:\ &(a_0,a_1,c_0,c_1)\mapsto
              (a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
C_1:\ &(a_0,a_1,c_0,c_1)\mapsto
              (a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
C_2:\ &(a_0,a_1,c_0,c_1)\mapsto
              (a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
\end{aligned}
\]
Their reciprocals are the inverse lifts. Each preserves the
source height and auxiliary circle, extends over both
rulings, and carries the full shorter endpoint on that fan.

We recall the exact fan maps in \cref{iv:k71:item:fan-identity} of \cref{night:P3K.71}.
Put \(R=\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\).
The six bases \(P\), \(PR\), \(PR^2\), \(-P\), \(-PR\)
and \(-PR^2\) give the same
full infinite fan. If the columns of \(P\) are \(v,w\),
the two \(PR\) triangles are the corresponding \(P\)
triangles translated by \(-v,-2v\).
The two \(-P\) triangles are the opposite \(P\) triangles,
both translated by \(-(v+w)\). Swapping columns treats
determinant minus one. An integral triangle translation
\((a,b)\) is the full period \(h^aB_\lambda^b\), with inverse
\(h^{-a}B_\lambda^{-b}\).
The identity on absolute \((Z,V,q)\) extends to the identical
semigroup ring of every matched affine cone, and the inverse
is the same identity. These arrows commute with the full
periods and physical circle and extend by the identity on
the original source/cap overlap.

The cone containing the primitive physical ray therefore
gives the unique canonical representative
\[
 T_n=\begin{pmatrix}1&0\\n&1\end{pmatrix}
 \quad\hbox{or}\quad
 \begin{pmatrix}p&-t\\q&s\end{pmatrix},
 \qquad p,t>0,\quad ps+tq=1.
\]
Here \(t\) is an integer cone coefficient.
The subtraction of \cref{iv:k71:item:cox} of \cref{night:P3K.71} right-multiplies
by \(Q_0^{-1}\) when \(t\ge p\), and by \(Q_1^{-1}\)
when \(p>t\), where
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
The positive sum \(p+t\) strictly decreases. The determinant
gives \(\gcd(p,t)=1\); equality occurs at \(p=t=1\),
and the next matrix is \(T_n\).
Reversing the recorded list gives the forward word, and
its successive target weights are \((t,p,-t-p)\).
They are all nonzero.

For \(Q_0\), the dense characters are
\((Z',V')=(ZV,V)\), with inverse \((Z'/V',V')\).
For \(Q_1\), they are \((Z',V')=(Z,ZV)\), with inverse
\((Z',V'/Z')\). The two other-ruling charts of the
native model are
\[
 (z_+,a_+,b_+)=(n_0/n_1,zn_1,n_1),\qquad
 (z_-,a_-,b_-)=(n_1/n_0,zn_0,n_0).
\]
On the common nonzero overlaps their inverse formulas are
\[
 (z,n_0,n_1)=(a_+/b_+,z_+b_+,b_+),\qquad
 (z,n_0,n_1)=(a_-/b_-,b_-,z_-b_-).
\]
Both products are \(q=zn_0n_1\). The projective kernel
coordinates of
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\)
give the complete two resolutions, with the common blowup
and ruling maps in the cited construction.
The second choice's normal interchange is carried by
\[
 E_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad E_t^{-1}=E_t^*,\quad0\le t\le1.
\]
Its eigenvalues on the fixed eigenlines are \(1,e^{\pi it}\).
It is unitary, preserves real orientation and commutes with
the native transition \(zI\).
The physical circle and coefficient matrices are transported
by \(E_t,E_t^*\). The reciprocal period maps and common
exterior carry the full source, line, cap and annular closing.
This constructs the holomorphic periodic family at each word step.

\paragraph{The ordinary product and both traces.}
\phantomsection\label{iv:k73:part:ordinary-product}

Take the literal double cover of the selected single loop.
Its winding matrix in the original characters is \(2Je_2e_2^t\);
\eqref{iv:k73:eq:P3K.73.12} gives the matrix \(N\)
in the statement. For each bounded period unit, subtract
its displayed winding and keep its based logarithm \(f_{hj}\).
At a basis \(P\), the transformed logarithm is
\begin{equation}
 f'_{ik}=\sum_{h,j}(P^{-1})_{ih}P_{jk}f_{hj}.
 \label{iv:k73:eq:P3K.73.13}
\end{equation}
The inverse uses \(P^{-1}\) in place of \(P\), recovering
every function and initial constant. These are full functions
of \(q\) and the parameter, and their endpoint identities hold
on the whole collars.

Use the product construction of \cref{night:P3K.55}
and the
\hyperref[iv:k70:part:native-ordinary]{normal cylinder}
of \cref{night:P3K.70}. With its protected radial
function \(\vartheta\), its based quaternion factors are
\[
\begin{gathered}
 H_d=(\sin\vartheta\,e^{id\theta}+j\cos\vartheta)
                    (\sin\vartheta+j\cos\vartheta)^{-1},\\
 H_d^{-1}=(\sin\vartheta+j\cos\vartheta)
                    (\sin\vartheta\,e^{id\theta}+j\cos\vartheta)^{-1}.
\end{gathered}
\]
The factors have norm one; their radial endpoints are
\(1\) and \(e^{id\theta}\). The ordinary contractions are
\begin{equation}
 Q\longmapsto H_JQH_{l_j-J}.
 \label{iv:k73:eq:P3K.73.14}
\end{equation}
Their inverse is \(Q\mapsto H_J^{-1}QH_{l_j-J}^{-1}\).
At the outer radial end the two complex normal exponents
are \(l_j,2J-l_j\). Multiply by the diagonal exponentials
of \eqref{iv:k73:eq:P3K.73.13}, with the protected
cutoffs; their inverse uses the same negative logarithms.
The full normal transition matrices are
\[
\begin{gathered}
 D_0=\operatorname{diag}(\Pi_{22}/\Pi_{21},\Pi_{11}\Pi_{21}),\\
 D_1=\operatorname{diag}(\Pi_{11}/\Pi_{12},\Pi_{12}\Pi_{22}),
 \qquad D_2=\operatorname{diag}(\Pi_{22},\Pi_{11}).
\end{gathered}
\]
The contraction \(K_j\) obeys the full collar equality
\(zD_{j,*}K_j=zD_j\), and its inverse is \(K_j^{-1}\).
The normal-rescaling cutoff flow carries the remaining
higher normal terms; its backward flow is its inverse.
The physical height has normal order two on an open curve
and three at a vertex. Disjoint curve supports and these
exact collar equalities construct one ordinary product on
the whole three-curve plumbing, with all source and cap seams.

The full orbit and stable derivative traces of
\hyperref[iv:k70:part:first-target]{this product}
of \cref{night:P3K.70} give \eqref{iv:k73:eq:P3K.73.3}. They use the physical
tangent weights \(\omega_j\), normal differences \(\nu_j\)
and first normal exponents \(l_j\).
The direct quaternion axis has degree \(-J\), and the inverse
right axis has degree \(l_j-J\), with the complete based
unit homotopies and source motion. Their orbit
trace is \(J\omega_j+\nu_j(l_j-J)\); the stable trace
subtracts the right contribution. The two physical Spin
endpoint signs are both \((-1)^{\omega_j}\), whose product
is one. Thus odd weights are included in the full tangent lift.
The original vertex paths, oriented prisms and rank-one caps
are carried by these same full coefficient maps.

On a native star the boundary comparison is
\begin{equation}
 q_H\longmapsto(\Lambda H_J\Lambda^{-1})q_HH_{l_j-J}.
 \label{iv:k73:eq:P3K.73.15}
\end{equation}
Here \(\Lambda\) is the native Hopf frame in the cited cylinder.
Its inverse sends \(q_H\) to
\((\Lambda H_J^{-1}\Lambda^{-1})q_HH_{l_j-J}^{-1}\).
Its left degree is \(2J\), its right degree zero, and the
inverse-cylinder endpoint is \(L^{-2J}\), with inverse
\(L^{2J}\). On the fixed star its native order is
\eqref{iv:k73:eq:P3K.73.7} and \eqref{iv:k70:eq:NV.2};
on the other stars it is the complete
\hyperref[iv:k67:part:native-stars]{native-chart construction}
of \cref{night:P3K.67}.
The same comparison carries each
native product. Doubling \eqref{iv:k73:eq:P3K.73.9},
then using this endpoint and the full vertical prisms in
the \hyperref[iv:k72:part:ordinary-seed]{ordinary-seed calculation}
of \cref{night:P3K.72},
gives every entry in
\eqref{iv:k73:eq:initial-variation}--\eqref{iv:k73:eq:P3K.73.2}.

\paragraph{The native increment and the unique target.}
\phantomsection\label{iv:k73:part:target}

Let \((m_i,n_i)\) be the selected old star's single native
pair. Its doubled ordinary pair is \((2m_i-2J,2n_i)\).
The product-frame variation and derivative are therefore
\begin{equation}
 \xi=2J-2m_i-2n_i,\qquad
 \zeta=2J-2m_i+2n_i,\qquad n_i=(\zeta-\xi)/4.
 \label{iv:k73:eq:P3K.73.16}
\end{equation}
The other inverse coordinate is \(m_i=J-(\xi+\zeta)/4\).
These are inverse maps on the integral native data.

Apply \cref{iv:lemma:cox-hopf-action}, retaining the fixed
\hyperref[iv:k70:part:ruling-reset]{complex-normal reset} of \cref{night:P3K.70}.
Let \(\mathcal D_i\) be the three full Cox lifts in
\hyperref[iv:k73:part:fan-family]{the canonical-fan family paragraph}. In the order
\((a_0,a_1,c_0,c_1)\), their coefficient tuples are
\[
 (1,A,(AD)^{-1},D),\qquad
 (1,D,(AD)^{-1},A),\qquad
 (1,(AD)^{-1},A,D).
\]
Their reciprocal inverses have tuples
\[
 (1,A^{-1},AD,D^{-1}),\qquad
 (1,D^{-1},AD,A^{-1}),\qquad
 (1,AD,A^{-1},D^{-1}).
\]
Each product is one, so both directions preserve
\(q=a_0a_1c_0c_1\) and evaluate every full coefficient
at that same recovered height.
Let \(\mathcal L_i\) be the induced unit-link arrow in
the normal-bundle, transported-metric and polar construction
immediately below. Its full formula and inverse there are
\[
 \mathcal L_i(p,\upsilon)=(\varphi_i(p),Y_{i,p}\upsilon),\qquad
 \mathcal L_i^{-1}(p',\upsilon')
   =(p,Y_{i,p}^{-1}\upsilon'),\quad p=\varphi_i^{-1}(p').
\]
Here \(Y_i\) is the normal restriction of the displayed
full coefficient lift, and the common positive radius is retained.
The products on the transported link are
\(P_+\mathcal L_i^{-1}\) and \(P_-\mathcal L_i^{-1}\),
with inverses \(\mathcal L_iP_+^{-1}\) and
\(\mathcal L_iP_-^{-1}\). The stated cutoff flow and its
backward inverse carry these maps through the full higher-normal collar.

Use the supplying oriented quaternion basis \((1,i,j,ij)\).
In the pulled-back unit Cox coordinates put
\[
 u_a=a_0+ja_1,\qquad v_c=c_0+j\overline{c_1},\qquad
 q_H=u_av_c,\quad \rho=u_aiu_a^{-1},\quad \varpi=v_c^{-1}iv_c.
\]
The supplying dictionary and its inverse are
\[
 (u,v,h,k,q_H)_{\rm lem}=(u_a,v_c,\rho,\varpi,q_H),\qquad
 (u_a,v_c,\rho,\varpi,q_H)=(u,v,h,k,q_H)_{\rm lem}.
\]
Thus the two products are \([a,c]\mapsto(\rho,q_H)\) and
\([a,c]\mapsto(\varpi,q_H)\). The two charts of
\eqref{iv:cox:eq:hopf-inverses} give
\(u_a=u_\rho,v_c=u_\rho^{-1}q_H\), respectively
\(v_c=u_\varpi^{-1},u_a=q_Hu_\varpi\).
The supplying real-coordinate inverse recovers \((a,c)\),
then \(\mathcal L_i\) returns to the transported link.
The supplying lemma proves both inverse composites and the
auxiliary-circle chart overlaps.
The common boundary map and its separate exterior extension are
\[
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
On the boundary \(y=\rho\) and its image is \(\varpi\).
The extension has domain \(D^3\times S^3\); its smoothness
at the centre and positive orientation are supplied by
\eqref{iv:cox:eq:exterior-map}.

For four arbitrary integer weights \((A_0,A_1,C_0,C_1)\), set
\[
 a_\theta=e^{i(A_0-A_1)\theta/2},\quad
 b_\theta=e^{i(C_0-C_1)\theta/2},\quad
 \Sigma=A_0+A_1+C_0+C_1,
\]
and \(d_\theta=e^{i(A_0+A_1)\theta/2}\),
\(e_\theta=e^{i(C_0+C_1)\theta/2}\).
The supplying angle is the same \(\theta\), with identity
inverse, and its total-weight coordinate is \(S=\Sigma\),
with inverse \(\Sigma=S\). Its four factors are exactly
\((a_\theta,d_\theta,e_\theta,b_\theta)\).
Its full Cox action is
\(u_a'=a_\theta u_ad_\theta\),
\(v_c'=e_\theta v_cb_\theta\), and in the product coordinates
\[
 \rho'=a_\theta\rho a_\theta^{-1},\qquad
 \varpi'=b_\theta^{-1}\varpi b_\theta,\qquad
 q_H'=a_\theta e^{\rho\Sigma\theta/2}q_Hb_\theta
      =a_\theta q_He^{\varpi\Sigma\theta/2}b_\theta .
\]
The two inverse rows are
\[
 \begin{aligned}
 \rho&=a_\theta^{-1}\rho'a_\theta,&
 q_H&=e^{-\rho\Sigma\theta/2}a_\theta^{-1}q_H'b_\theta^{-1},\\
 \varpi&=b_\theta\varpi'b_\theta^{-1},&
 q_H&=a_\theta^{-1}q_H'b_\theta^{-1}e^{-\varpi\Sigma\theta/2}.
 \end{aligned}
\]
Each exponential uses the recovered sphere point in its row.
For the diagonal reference action \(\mathcal A_\theta\),
the transported action and inverse are
\(\mathcal L_i\mathcal A_\theta\mathcal L_i^{-1}\) and
\(\mathcal L_i\mathcal A_\theta^{-1}\mathcal L_i^{-1}\).
The supplied equivariance identity is
\((q_H')^{-1}\rho'q_H'=\varpi'\).
The lemma also supplies the complete periodic seam for every
integer weight, with both paired endpoint signs and all
parameter derivatives. These actions have domain
\(S^2\times S^3\).

The full unit maps induce a normal-bundle arrow
\((p,n)\mapsto(\varphi(p),Y_pn)\), with inverse
\((p',n')\mapsto(p,Y_p^{-1}n')\),
\(p=\varphi^{-1}(p')\). The base/normal coefficients are the
three full native Cox rows above, restricted to the zero
section; their reciprocal factors are evaluated at this
inverse base point. Transport the Hermitian metric by
\(\langle Y_pn,Y_pm\rangle'_{\varphi(p)}=\langle n,m\rangle_p\).
The full polar map \(n\mapsto(\varsigma,n/\varsigma)\),
\(\varsigma=\|n\|>0\), has inverse
\((\varsigma,\upsilon)\mapsto\varsigma\upsilon\).
In these metrics the normal arrow sends
\((p,\varsigma,\upsilon)\) to
\((\varphi(p),\varsigma,Y_p\upsilon)\);
its inverse uses \(Y_p^{-1}\) and the inverse base point.
These are the link maps at each common radius; the cutoff flow carries the
higher-normal collars and has its backward inverse.

The reset reflection is
\[
 \mathcal R(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3,
 \qquad\mathcal R^{-1}=\mathcal R .
\]
It acts on the link by \((y,q_H)\mapsto
(\mathcal R y,\mathcal R q_H)\).
Both its base and normal real determinants are negative,
so the product preserves orientation and extends over
\(D^3\times D^4\). The common-link composition is
\(\mathcal R T\), with inverse \(T^{-1}\mathcal R\).
With the physical commutator generator and cap orientations
of \cref{night:P3K.68}, its action is
\begin{equation}
 (m,n,s)\longmapsto(m+2n,-n,s+n).
 \label{iv:k73:eq:P3K.73.17}
\end{equation}
Its inverse on relative coordinates is
\((m',n',s')\mapsto(m'+2n',-n',s'+n')\).
Both compositions are the identity, including the central
coordinate. The normal interchange \(E_t\) conjugates the
two Spin factors by orientation-preserving constants and
preserves these third degrees.
The new selected star is \(C_2\). Adding the same ordinary
comparison there gives
\begin{equation}
 F'_{22}=\xi,\qquad
 \Delta'_2=2\xi-\zeta,\qquad S'=S+n_i.
 \label{iv:k73:eq:P3K.73.18}
\end{equation}

The full integral target prism identities are
\begin{equation}
 F'(\omega_je_j-\omega_0e_0)=I_je_j-I_0e_0,\qquad
 \omega_j\Delta'_j-\omega_0\Delta'_0=W_j-W_0,
 \quad j=1,2.
 \label{iv:k73:eq:P3K.73.19}
\end{equation}
The two prism vectors span the kernel of the functional
with coefficients \(\varrho_j=1/\omega_j\).
A symmetric difference annihilating that plane is exactly
\(\Upsilon\varrho\varrho^t\).
The diagonal matrix \(\operatorname{diag}(I_j/\omega_j)\)
is a particular solution. The derivative equations similarly
give \(\Delta'_j=(W_j+\Psi)/\omega_j\).
The selected entries \eqref{iv:k73:eq:P3K.73.18} determine
\(\Upsilon,\Psi\) exactly as in
\eqref{iv:k73:eq:P3K.73.4}; hence that is the unique full
rational solution.

Existence is furnished by the periodic family and its
products above. Their integral invariants equal this unique
solution, and \eqref{iv:k73:eq:P3K.73.16} identifies the
increment with the single native integer.
Induction along the finite word proves the integer entries
and physical return. The full-fan identity carries the
answer back to the original input marking, with its
unchanged source, cap and closing maps.

\paragraph{Exact arithmetic and all twenty-eight classes.}
\phantomsection\label{iv:k73:part:arithmetic}

The primitive rational profiles OS45, OS47, OS55 and OS56
have respective input triples
\[
 (J,\widehat H,\widehat\chi)
     =(1,8,1),(1,14,1),(1,20,1),(1,30,1).
\]
Their full source and reference-page data are those of
\cref{night:P3K.26,night:P3K.69}.
For the original coprime families \((K,L)=(1,1),(1,5)\),
the exact parameter is \(w_h=e^{-\pi i c_{\rm AC}/(KL)}\).
The original endpoint and degree-six cover above retain
both norm signs. The physical reference pair under the
\hyperref[iv:k69:part:transfer]{line transfer} is \((KL,4KL)\),
so the triples are
\[
 J=2KL,\qquad\widehat H=KL/3,\qquad
 \widehat\chi=KL/6.
\]

For each unimodular input, choose its canonical cone,
perform the decreasing subtraction and initialize the matrix
and vector. At every step, solve the two prism systems with
the selected entries, using integer and exact fraction arithmetic.

For OS45 at
\(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\),
the word is \((0,1)\), the single native increments are
\(18,102\), and
\[
 3+18+102=123\equiv11\pmod{28}.
\]

For the original \(K=L=1\) shorter loop, the following
table gives one basis for every residue. The notation
\((a,b;c,d)\) denotes the matrix with rows \((a,b)\),
\((c,d)\). Each determinant is one, and \(S\) is the
computed integer path sum.
\phantomsection\label{iv:k73:part:witnesses}
\begin{center}\small
\begin{tabular}{clr@{\qquad}clr}
\toprule
Class & Basis & \(S\) & Class & Basis & \(S\)\\
\midrule
0 & \((1,0;0,1)\) & 0 & 14 & \((1,-1;-1,2)\) & -14\\
1 & \((1,-2;-2,5)\) & -195 & 15 & \((1,-3;0,1)\) & 15\\
2 & \((2,-3;5,-7)\) & -1510 & 16 & \((1,0;-3,1)\) & -12\\
3 & \((1,-2;0,1)\) & 3 & 17 & \((1,-2;2,-3)\) & -95\\
4 & \((2,-3;1,-1)\) & 4 & 18 & \((7,-10;5,-7)\) & -11910\\
5 & \((1,-4;-1,5)\) & -415 & 19 & \((1,-2;1,-1)\) & -9\\
6 & \((3,-11;-1,4)\) & 790 & 20 & \((3,-5;-1,2)\) & 48\\
7 & \((1,-3;1,-2)\) & -49 & 21 & \((1,-3;-1,4)\) & -175\\
8 & \((1,0;-4,1)\) & -20 & 22 & \((1,0;-2,1)\) & -6\\
9 & \((3,-4;-2,3)\) & -355 & 23 & \((3,-4;4,-5)\) & -1517\\
10 & \((5,-6;6,-7)\) & -7606 & 24 & \((5,-6;-4,5)\) & -3140\\
11 & \((1,-4;1,-3)\) & -157 & 25 & \((1,-2;-1,3)\) & -59\\
12 & \((1,-6;1,-5)\) & -800 & 26 & \((1,0;-1,1)\) & -2\\
13 & \((4,-7;-1,2)\) & 601 & 27 & \((3,-7;1,-2)\) & 363\\
\bottomrule
\end{tabular}
\end{center}

The seeds, complete words and individual native increments
for these same bases are as follows. The initial integer is
\(-n(n-1)\), so adding each displayed increment recovers
the corresponding \(S\) in the first table.
\begin{center}\small
\begin{tabular}{rrll}
\toprule
Class & Seed \(n\) & Word & Successive native increments\\
\midrule
0 & 0 & \(\varnothing\) & \(\varnothing\)\\
1 & -2 & \((0,0)\) & \((-36,-153)\)\\
2 & 3 & \((0,1,0)\) & \((-36,-153,-1315)\)\\
3 & 0 & \((0,0)\) & \((0,3)\)\\
4 & 1 & \((0,1,0)\) & \((0,3,1)\)\\
5 & -1 & \((0,0,0,0)\) & \((-12,-45,-116,-240)\)\\
6 & 0 & \((0,0,1,0,0,0)\) & \((0,3,1,44,198,544)\)\\
7 & 1 & \((0,0,0)\) & \((0,-9,-40)\)\\
8 & -4 & \(\varnothing\) & \(\varnothing\)\\
9 & 0 & \((0,1,1,0)\) & \((0,-9,-40,-306)\)\\
10 & 2 & \((0,1,1,1,1,0)\) & \((-12,-45,-116,-240,-432,-6759)\)\\
11 & 1 & \((0,0,0,0)\) & \((0,-9,-40,-108)\)\\
12 & 1 & \((0,0,0,0,0,0)\) & \((0,-9,-40,-108,-228,-415)\)\\
13 & 0 & \((0,0,0,1,0)\) & \((0,3,12,76,510)\)\\
14 & -1 & \((0)\) & \((-12)\)\\
15 & 0 & \((0,0,0)\) & \((0,3,12)\)\\
16 & -3 & \(\varnothing\) & \(\varnothing\)\\
17 & 2 & \((0,0)\) & \((-12,-81)\)\\
18 & 1 & \((0,0,0,1,1,0)\) & \((0,-9,-40,-306,-1160,-10395)\)\\
19 & 1 & \((0,0)\) & \((0,-9)\)\\
20 & 0 & \((0,0,1,0)\) & \((0,3,1,44)\)\\
21 & -1 & \((0,0,0)\) & \((-12,-45,-116)\)\\
22 & -2 & \(\varnothing\) & \(\varnothing\)\\
23 & 2 & \((0,1,1,0)\) & \((-12,-45,-116,-1342)\)\\
24 & 0 & \((0,1,1,1,1,0)\) & \((0,-9,-40,-108,-228,-2755)\)\\
25 & -1 & \((0,0)\) & \((-12,-45)\)\\
26 & -1 & \(\varnothing\) & \(\varnothing\)\\
27 & 1 & \((0,1,1,0,0)\) & \((0,3,12,76,272)\)\\
\bottomrule
\end{tabular}
\end{center}

At each displayed step, solving the symmetric \(3\times3\) variation system
and the three derivative equations with
\eqref{iv:k73:eq:P3K.73.18} gives the full unique matrix,
vector and displayed native increment.
The target table therefore proves that every residue occurs.
The class-three example has seed zero, word \((0,0)\)
and increments \(0,3\). By \cref{night:P3F.24} its
mapping torus is not diffeomorphic to the standard product:
the nonzero spin invariant applies to both spin structures
and both orientation choices.
\end{proof}

\subsection{Covariance of scalar endpoints}\label{iv:sec:k74-remainder}

\begin{theorem}[Covariance and values of scalar returns]\hypertarget{tag-02VM}{}\label{night:P3K.74}
\StatementRecord{night:P3K.74}{proved}{02VM}{\SeriesRef{night:P3F.52}, \SeriesRef{night:P3F.53}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.36}, \SeriesRef{night:P3K.41}, \SeriesRef{night:P3K.43}, \SeriesRef{night:P3K.44}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.70}, \SeriesRef{night:P3K.73}}

Use the physical line and oriented return convention of
\cref{night:P3K.68,night:P3K.69}. The following marked scalar
loops have the displayed classes in $\mathbb Z/28$.
The comparison column records the explicit evaluations made
in the proof; each differs from the return on the same data.
\begin{center}\small
\begin{tabular}{@{}p{.58\linewidth}rr@{}}
\toprule
Specified datum and fan & Comparison & Return\\
\midrule
Original $K=L=1$, shorter loop, $T_2$ & $0$ & $26$\\
Primitive OS45, $\lambda=r$, $T_0$ & $25$ & $3$\\
The same OS45 family on its degree-$b=1$ shorter cover & $25$ & $3$\\
Liu--Rollenske $u=w^2$, $T_2$ & $0$ & $26$\\
OS49, $k=1$, shorter loop, $\mathcal T_-$ & $0$ & $27$\\
The same OS45 cap data, $N=1$, $T_0$ & $25$ & $3$\\
The same OS45 data with constant ordinary-site paths & $25$ & $3$\\
The same OS49 fixed-chart cap data, $k=N=1$, $\mathcal T_-$ & $0$ & $27$\\
\bottomrule
\end{tabular}
\end{center}
For every whole-zero $I_1$ family in the stated source catalogue,
the full fan computation is \cref{night:P3K.73}. In particular,
its original shorter family has image all of $\Theta_7$ through
the twenty-eight witnesses of that theorem.

The invariant-divisor construction of \cref{night:P3F.52}
preserves this return on the transported fan. In the marked
fixed-source cap-data space of \cref{iv:correction:P3K.41},
and its moving ordinary-site space of \cref{iv:correction:P3K.43},
write $d=\prod_i m_i$ for the scalar degree, including the
marked order-one and framing charts. A loop of scalar winding
$\ell=N d/b$, $N\in\mathbb Z$, has return $N A(P)$,
where $A(P)$ is the shorter return of \cref{night:P3K.73}
on the transported ordered fan. Every fixed-scalar loop in
these spaces has return zero. All source coefficients, root orders,
norm integers, finite line characters and linear lattice markings
remain those of these named parameter spaces; moving sites carry
their entire cap data and stay in the prescribed regular locus.

For the fixed-chart OS49 cap-data space of
\cref{iv:correction:P3K.44}, with $m=3k$, $k\geq1$, either
primitive norm and every fixed delta character, the return is
$N$ times its shorter return. On the two fans
of \cref{night:P3K.65} it is
\begin{equation}
 A_N(\mathcal T_-)=-Nk,\qquad A_N(\mathcal T_+)=0.
 \label{iv:k74:eq:os49-values}
\end{equation}
This assertion uses precisely those two fans, the complete
component line, and the fixed ordinary charts of that construction.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\arabic*.,ref=\arabic*,leftmargin=*]
\item \textbf{The endpoint equation and its inverse.}
\phantomsection\label{iv:k74:part:endpoints}
Let $F_\theta:X_\theta\to Y_\theta$, $0\leq\theta\leq1$,
be one of the full family comparisons constructed below, and let
$E_X:X_0\to X_1$, $E_Y:Y_0\to Y_1$ be its prescribed forward
endpoints. Push the connection on $X$ forward by $F_\theta$.
Its path transports satisfy $F_1\psi_X=\psi_YF_0$. Define
\begin{equation}
\begin{aligned}
 \Omega&=E_Y^{-1}F_1E_XF_0^{-1}:Y_0\longrightarrow Y_0,
 &\Omega^{-1}&=F_0E_X^{-1}F_1^{-1}E_Y,\\
 \Phi_X&=E_X^{-1}\psi_X,
 &\Phi_Y&=E_Y^{-1}\psi_Y,\\
 F_0\Phi_XF_0^{-1}&=\Omega^{-1}\Phi_Y.
\end{aligned}
\label{iv:k74:eq:endpoint-square}
\end{equation}
The last equation follows by substitution in the displayed order;
it includes the inverse endpoint. Here $\Omega$ denotes an
automorphism, while $A(P)$ denotes the shorter scalar return class.

In the divisor comparison, the transported closing is
$C_Y=F_0C_XF_1^{-1}$, so $E_Y=F_1E_XF_0^{-1}$ and
$\Omega=1$. The family map and its inverse are $F_\theta$ and
$F_\theta^{-1}$ on each fibre, including the two endpoint seams.
For the cap-data and site comparisons, the calculations below give
$\Omega=\mathcal D_c$, where $\mathcal D_c$ is multiplication
by $c\in\mathbb C^*$ in the physical line, with inverse
$\mathcal D_{c^{-1}}$. It extends in the source, root,
toric and cap charts. Choose one logarithm $L$ of this one
constant. Choose a smooth function $\vartheta:[0,1]\to[0,1]$
equal to zero near zero and one near one, and put
$\Omega_s=\mathcal D_{\exp(\vartheta(s)L)}$.
This gives an isotopy from the identity to $\Omega$, with inverse
$\mathcal D_{\exp(-\vartheta(s)L)}$ at every $s$.

This isotopy gives an explicit comparison of
the written return mapping tori. Put
$h_s=\Phi_Y^{-1}\Omega_s^{-1}\Phi_Y$. For
$T_\Phi=(X\times[0,1])/((x,1)\sim(\Phi x,0))$, the maps are
\begin{equation}
 [x,s]\longmapsto[h_sF_0x,s],\qquad
 [y,s]\longmapsto[F_0^{-1}h_s^{-1}y,s].
 \label{iv:k74:eq:torus-map}
\end{equation}
Indeed $\Phi_Yh_1F_0=\Omega^{-1}\Phi_YF_0=F_0\Phi_X$.
The two formulas are inverse on every slice and on the seam;
the constant endpoint collars make the seam map smooth.
Choose the connections invariant under the physical circle;
compact-circle averaging preserves the connection conditions.
All the maps in \eqref{iv:k74:eq:torus-map} then commute with
that circle and preserve the parameter orientation. The
line maps on the pieces induce the associated line map, and
$dF_\theta$ with inverse $d(F_\theta^{-1})$ transports the
stable tangent data and the cap frames. Thus the
return classes agree through the displayed maps.

\item \textbf{The invariant divisor and scalar roots.}
\phantomsection\label{iv:k74:part:divisor}
Use the \hyperref[iv:f52:part:divisor]{divisor construction}
of \cref{night:P3F.52}, at its fixed-source whole-zero scope.
For $\mathcal M=\mathcal M_0\otimes\mathcal O(D)$, the Hom
condition gives $D-t_Q^*D=\pi^*\operatorname{div}(f)$.
Choose a positive integer $e$ for which $t_{eQ}$ fixes
the finite component support of $D$.
Summing the pulled-back equality gives
$0=e\pi^*\operatorname{div}(f)$ in the free divisor group,
so $t_Q^*D=D$. Put $S^\circ=S\setminus\operatorname{supp}D$.
Over this open source the identity has the line map and inverse
\begin{equation}
\begin{gathered}
 J_D:\mathcal M_0^\times|_{S^\circ}\longrightarrow
       \mathcal M^\times|_{S^\circ},\qquad v\longmapsto v s_D,\\
 J_D^{-1}:\mathcal M^\times|_{S^\circ}\longrightarrow
       \mathcal M_0^\times|_{S^\circ},\qquad v'\longmapsto v'/s_D.
\end{gathered}
 \label{iv:k74:eq:divisor-map}
\end{equation}
Its extensions over the omitted fibres are the chart and root
maps in the next item. For a source arrow $\tau$ with line
coefficient $a(p,r)$, conjugation gives the full coefficient
$s_D(\tau p)a(p,r)/s_D(p)$; the inverse uses its reciprocal
at $\tau^{-1}p$. This is the equivariant divisor map.

The two Hom sections differ by a constant $c\ne0$.
Choose $\eta^{d}=c$ and put
\begin{equation}
\begin{gathered}
 r'=\eta r,\quad r=\eta^{-1}r',\qquad
 w'=\eta^b w,\quad w=\eta^{-b}w',\qquad w=r^b,\\
 d_i=d n_i/m_i,\quad
 \chi_i=\alpha_i\eta^{-d_i},\quad
 \alpha_i=\chi_i\eta^{d_i},\quad \chi_i^{m_i}=1,\\
 \chi_i(r')^{d_i}A_{i0}=\alpha_i r^{d_i}A_{i0},\qquad
 (r')^{d}B_0=c r^{d}B_0.
\end{gathered}
\label{iv:k74:eq:scalar-root}
\end{equation}
Here $\alpha_i^{m_i}=c^{n_i}$ and the finite character
$\chi_i$ includes the transported root frame. The deck
$r\mapsto\zeta_b r$ is carried to $r'\mapsto\zeta_b r'$.
On the chosen logarithmic atlas the annular map is transported by
\begin{equation}
 \log r'=\log r+\operatorname{Log}\eta,\qquad
 F_{i0}'=F_{i0}^{\rm transported}
       -\frac{d_i\operatorname{Log}\eta}{2\pi i}s_i\delta.
 \label{iv:k74:eq:annular-root}
\end{equation}
The inverse adds the same term. Adding $2\pi i h$ to the
chosen logarithm changes the two summands by opposite integral
cochains. Thus the complete annular arrow, its finite character,
and its integer winding are unchanged.

\item \textbf{Whole-fibre charts and the root-line evaluation.}
\phantomsection\label{iv:k74:part:root-line}
The \hyperref[iv:f52:part:cone]{whole-fibre chart comparison}
of \cref{night:P3F.52} carries a coefficient $kF$ by
\begin{equation}
\begin{aligned}
 J_k(Z,V,q)&=(Z,q^kV,q),&J_k^{-1}&=J_{-k},\\
 \widetilde L_k(v,h)&=(v+kh\delta,h),
 &\widetilde L_k^{-1}&=\widetilde L_{-k}.
\end{aligned}
\label{iv:k74:eq:cone-map}
\end{equation}
On each carried toric cone its character pullback is
$\chi^a\mapsto\chi^{\widetilde L_k^*a}$; the inverse
uses $\widetilde L_{-k}^*$. These maps commute with face
localizations and the full period units. The height-one fan
is translated by $k\delta$ in its index-one period
lattice, so its edge differences and physical cocharacter
have the same coefficients in the transported edge basis.

At a cap use the \hyperref[iv:f52:part:root-line]{root-line
evaluation} of \cref{night:P3F.52}. Put
$L=N\otimes N_0^{-1}$ and $\mathcal E=f_{{\rm root},*}L$.
The evaluation $f_{\rm root}^*\mathcal E\to L$ is an isomorphism.
Indeed its vertical zero divisor is orthogonal to each fibre
component, hence is $kF$ by the connected intersection form;
evaluation of a primitive generator forces $k=0$.
In the presentation $L=\mathcal O(kF)$ its regular frame is
$e=z^{-k}$, and the direct-image frame $z^{-k}$ maps to $e$,
with inverse sending $e$ to that frame. The canonical meromorphic
section is $1=z^k e$. Hence the full comparison is
\begin{equation}
 N\simeq N_0\otimes f_{\rm root}^*\mathcal E,
 \qquad z^k\ \hbox{in the divisor coordinate},\qquad
 \hbox{deck character }\zeta_m^k.
 \label{iv:k74:eq:root-line}
\end{equation}
The primitive-frame map is invertible at the centre; its
meromorphic-coordinate expression includes the base monomial.
The norm-one base-unit comparison and its reciprocal inverse
transport the finite deck lift. They preserve its constant character.
This specifies the full extension of \eqref{iv:k74:eq:divisor-map}
at the caps, on their resolved sources and outer annuli.

On the page the remaining class is $kF$, with
$c_1(N_{\rm page})F=F^2=0$, so its square is unchanged.
The extending ordinary-disc frame also transports the relative
boundary gauge. On a collar the derivative of
$V'=q^ku(q)V$ is triangular. Multiplying its off-diagonal
block by $s\in[0,1]$ gives an invertible homotopy with the
same diagonal units and inverse triangular matrices. Those
diagonal units factor through complex line scalings and have
zero degree-three Pontryagin transgression. The source map
carries the stable tangent pairing. The
\hyperref[iv:f52:part:return]{complete closing comparison}
in \cref{night:P3F.52} is therefore the $\Omega=1$ case of
\eqref{iv:k74:eq:endpoint-square}, on both parameter covers.
It transports every period, normal product and ruling arrow
used by \cref{night:P3K.73}.

\item \textbf{The marked cap-data endpoint.}
\phantomsection\label{iv:k74:part:cap-data}
Use the \hyperref[iv:k41:part:interval]{interval construction}
of \cref{iv:correction:P3K.41}. Its root substitution
$q=z^m$, $x=z^{2k}X$, $y=z^{3k}Y$ sends the source translation
field to $z^k$ times the root field. Here $0\leq k<m$, and
the deck character is $\zeta_m^k$. Thus its invariant sections
are precisely $z^k h(q)$ times that field. The coarse
Lie sequence is an extension of $\mathcal O(-1)$ by
$\mathcal O\delta$, giving $H^1(V)=0$. The exponential
sequence includes its integral period sheaf. Subtracting the
reference discrete cocycle on an interval leaves a $V$-valued
one-cocycle; its Laurent and Cauchy splitting gives local
translations $\exp(v_i)$, with inverse $\exp(-v_i)$.
Finite root averaging is applied to these vector cochains,
with the discrete characters and period cocycle kept fixed.
Consequently these are source, line and annular maps on the
whole interval, including the root and toric charts.

For their global endpoint use the
\hyperref[iv:k41:part:global-endpoint]{valuation computation}
of \cref{iv:correction:P3K.41} at the same fixed source. A generic line lift has the form
$h(t)U_G^p$. Put $\rho=B_0^{-1}/U_G^b$ and write $e_i$
for the root orders of $U_G$, including the selected cusp order
$e_c$. The full root and cusp identities give
\begin{equation}
\begin{gathered}
 \operatorname{ord}_i\rho=-be_i/m_i,\qquad
 \operatorname{ord}_c\rho=-1-be_c,\qquad
 e_c+\sum_{i\ne c}e_i/m_i=-1/b,\\
 p=bj,\qquad h=c\rho^j,\qquad
 hU_G^{bj}=cB_0^{-j}.
\end{gathered}
\label{iv:k74:eq:global-scalar}
\end{equation}
On the quotient by $B_\lambda=\lambda B_0$, the last map
is physical multiplication by $c\lambda^j$; its inverse is
multiplication by $(c\lambda^j)^{-1}$. The cusp reindexing
uses the full source and suspension valuations $(1,0),(0,1)$,
so its remainder is $(Z,V,q)\mapsto(a(q)Z,\beta(q)V,q)$ with
inverse $(a(q)^{-1}Z,\beta(q)^{-1}V,q)$. The non-torsion source
section makes the physical scalar action faithful. This proves
the global endpoint assertion through the complete maps,
including every finite kernel tested by the root congruences.

For a scalar winding $\ell$, the
\hyperref[iv:k41:part:winding]{winding computation} of \cref{iv:correction:P3K.41} gives
\begin{equation}
\begin{gathered}
 m_i\operatorname{ord}_i h+p e_i=-\ell n_i,\qquad
 \operatorname{ord}_c h+p e_c=-j,\\
 \sum_i n_i/m_i=\varepsilon/d,\quad \varepsilon=\pm1,\qquad
 j=p/b-\varepsilon\ell/d,\qquad
 p-bj=\varepsilon b\ell/d.
\end{gathered}
\label{iv:k74:eq:winding}
\end{equation}
The root equality is the order of the compensating
$z_i^{\ell n_i}$ line factor; reduction modulo $m_i$ keeps
the finite character. The framing and order-one charts use
the same equality with $m_i=1$. Since $b\mid d$, the
last integer equality gives $\ell=N d/b$. The rational,
root and \hyperref[iv:k73:part:shorter-endpoint]{closed-product
endpoint} of \cref{night:P3K.73}
realizes one such winding. Its $N$-fold composite, using
the inverse arrow for $N<0$, realizes the given winding.
The ratio of any other endpoint with that composite is the
global scalar of \eqref{iv:k74:eq:global-scalar}. Apply
\eqref{iv:k74:eq:endpoint-square} and its explicit scalar
isotopy. The result is $N A(P)$, including zero for $N=0$.

\item \textbf{The moving ordinary sites.}
\phantomsection\label{iv:k74:part:sites}
Use the \hyperref[iv:k43:part:site-map]{regular-disc map}
and \hyperref[iv:k43:part:comparison]{global comparison}
of \cref{iv:correction:P3K.43}. On such a disc
the full torus is $V_D/\Pi(t)\mathbb Z^4$.
For its complete marked period $v\in\mathbb Z^4$, the
ordinary-to-cap map at $p$ and its inverse are
\begin{equation}
 \Phi_p=\operatorname{trans}\!\left(
       \Pi(t)v\frac{\log(t-p)}{2\pi i}\right),\qquad
 \Phi_p^{-1}=\operatorname{trans}\!\left(
       -\Pi(t)v\frac{\log(t-p)}{2\pi i}\right).
 \label{iv:k74:eq:site-map}
\end{equation}
The vector $v$ includes the gamma, elliptic and physical-line
periods; its gamma coefficient is $-n$ for the stated norm $n$.
In additive line coordinates a translation $(a,b)$
is $(z,\zeta)\mapsto(z+a,\zeta+b)$; exponentiating the
second coordinate gives $(z,V)\mapsto(z+a,e^{2\pi ib}V)$,
with the reciprocal multiplier at the inverse source point.
A logarithm jump in \eqref{iv:k74:eq:site-map} is the full
period $\Pi v$. For the order-one cap $A_p=B_\lambda^n$,
the projection $q:N_D^\times\to N_D^\times/\langle B_\lambda\rangle$
satisfies $qB_\lambda^n=q$. Hence these maps give the full
common-disc cap with its source and line attachment.

On a fixed outer annulus the exact ratio is
\begin{equation}
\begin{aligned}
 L_p(t)&=\frac{\Pi(t)v}{2\pi i}
              \operatorname{Log}\frac{t-p}{t-p_0}
       =-\frac{\Pi(t)v}{2\pi i}
          \sum_{j\geq1}\frac{(p-p_0)^j}{j(t-p_0)^j},\\
 \Phi_p\Phi_{p_0}^{-1}&=\operatorname{trans}(L_p),\qquad
 \Pi'=\Pi C,\quad v'=C^{-1}v,\quad\Pi'v'=\Pi v.
\end{aligned}
\label{iv:k74:eq:site-ratio}
\end{equation}
The series is used on $|p-p_0|<|t-p_0|$. Its exact Cauchy
splitting $L_0-L_i=L_p$ gives
\begin{equation}
 T_0=\operatorname{trans}(L_0),\quad
 T_i=\operatorname{trans}(L_i),\quad
 \Phi_{p_0}T_0=T_i\Phi_p,
 \qquad T_i^{-1}=\operatorname{trans}(-L_i).
 \label{iv:k74:eq:site-square}
\end{equation}
These maps carry the root frames, finite characters, full
source-period reindexings and the bounded cusp units. Composing
them round a closed braid carries the entire cap data under its
allowed site permutation. Its endpoint ratio is the same global
physical scalar computed above. The winding equation and
\eqref{iv:k74:eq:endpoint-square} therefore give $N A(P)$.
The fixed-scalar target is the constant family and gives zero.

\item \textbf{The component-supported OS49 endpoints.}
\phantomsection\label{iv:k74:part:os49}
In the \hyperref[iv:k44:part:2]{full cusp charts} and
\hyperref[iv:k44:part:3]{global endpoint calculation}
for the fixed-chart space of \cref{iv:correction:P3K.44}, the maps are
\begin{equation}
\begin{aligned}
 h:(Z,V)&\longmapsto(q^2H(q)Z,qP(q)V),\\
 B_\lambda:(Z,V)&\longmapsto
       (q^{-3}J(q)Z,q^{-1}\lambda C(q)V),\\
 (j,v)&=(3v-j)(2,1)+(2v-j)(-3,-1).
\end{aligned}
\label{iv:k74:eq:component-periods}
\end{equation}
The first two valuation columns have determinant one. Thus
their integral inverse is the displayed formula, with all
$H,P,J,C$ units included. Reindexing leaves bounded unit
maps and their reciprocals on every cone. Put
$\rho=B_0^{-1}/U^3$ for the component-line lift $U$.
Here $e_c+\sum e_i/m_i=1/3$. A fixed-scalar endpoint
$fU^j$ has $v=j/3$, hence $j=3a$ and $fU^{3a}=cB_0^{-a}$.
For winding $\ell$ and primitive norm $\nu=\pm1$, the
\hyperref[iv:k44:part:4]{root-order equations} give
\begin{equation}
 m\operatorname{ord}_i f+j e_i=-\ell\nu,
 \qquad v=j/3+\ell\nu/m,
 \qquad 3v-j=\ell\nu/k,
 \qquad \ell=Nk.
 \label{iv:k74:eq:component-winding}
\end{equation}
Both signs and the fixed delta character remain in these
equations. A primitive forward endpoint has
$(j,v)=(2\nu,\nu)=\nu(2,1)$ at the cusp.

The complete shorter endpoint is constructed in \cref{night:P3K.65}.
Its source is
\begin{equation}
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),
 \quad G=(t^2,t^2),\quad\mathcal M=\mathcal O(G-O),
 \quad Q=3G.
 \label{iv:k74:eq:os49-source}
\end{equation}
Here $B_0$ covers translation by $-3G=-Q$ on this same source.
With $U=t^{-1}U_{\rm raw}$ and
$U_{\rm raw}(p,v e(p))=(p+G,(x-t^2)(p)v e(p+G))$,
the inverse is translation by $-G$ and the reciprocal
coefficient evaluated there. The node Cartier frames of
\cref{night:P3K.65} extend these maps; their valuations
give the component divisor. Write $\rho=c_\rho t^{-1}$,
choose $c_0^3=c_\rho^{-2\nu}$, and set $g_0=c_0t^\nu$.
Then the full ordinary closing and inverse are
\begin{equation}
\begin{gathered}
 g_0^3=t^\nu\rho^{-2\nu},\qquad
 C_r=r^{2\nu k}g_0U^{-2\nu}:X_{\zeta_3r}\longrightarrow X_r,\\
 C_r^{-1}=r^{-2\nu k}g_0^{-1}U^{2\nu}.
\end{gathered}
\label{iv:k74:eq:os49-closing}
\end{equation}
On the good root $U=z^ka(z)L$, with
$DLD^{-1}=\zeta_3L$ and $L^3=B_0^{-1}$. The ordinary
coefficient in \eqref{iv:k74:eq:os49-closing} is exactly
$r^{2\nu k}g_0z^{-2\nu k}a(z)^{-2\nu}$.
The full attachment removes its prescribed $z^{m\nu/3}$
factor and leaves the complete invariant unit
$b_{\rm cap}=r^{2\nu k}g_0z^{-3\nu k}a(z)^{-2\nu}$, so
$C_{\rm cap}=b_{\rm cap}L^{-2\nu}$, with inverse
$b_{\rm cap}^{-1}L^{2\nu}$. The exact square is
$\Phi_rC_r=C_{\rm cap}\Phi_{\zeta_3r}$, and
$C_{\rm cap}A_{\zeta_3r}C_{\rm cap}^{-1}
=\zeta_3^\nu\zeta_3^{2\nu}A_r=A_r$.
Its fixed line character commutes with this square.
Reindexing the closing by the source period makes
it bounded at every toric chart; the inverse reindexing
recovers the full ordinary arrow.

The constant cube-root factor $e^{-4\pi i\nu k/3}$ gives
the original closed origin. Three successive closings compose
to $t^\nu B_\lambda^{2\nu}$, whose projection to the
suspension quotient is the prescribed one-$r$-turn closing
$t^\nu$. The intermediate source periods and both cap maps
are carried by this quotient. This constructs the
shorter parameter $w=r^3$, $\lambda=w^k$, with its inverse
endpoint. Every other marked endpoint of winding $Nk$
differs from its $N$-fold iterate by the global scalar above.
Apply \eqref{iv:k74:eq:endpoint-square} at this scope.

For the numerical pair of fans use the literal period change
in \cref{night:P3K.65}:
\begin{equation}
 H=-u-\gamma,\quad K=3u+2\gamma,
 \qquad u=2H+K,\quad\gamma=-3H-K.
 \label{iv:k74:eq:os49-period-basis}
\end{equation}
It gives physical cocharacter $(0,1)$ on $\mathcal T_-$.
The four-coordinate seam is
$((AD)^{-1}z_0,z_4,Az_1,Dz_2)$.
Its inverse uses reciprocal units. The induced link map is
$T(y,q_H)=(q_H^{-1}yq_H,q_H)$, with inverse
$(q_Hyq_H^{-1},q_H)$. Its directed relative conjugation is
\begin{equation}
 T(L^{\mu}R^{\sigma}\mathcal C^s)T^{-1}
   =L^{-\sigma}R^{\mu+2\sigma}
       \mathcal C^{s+\sigma}.
 \label{iv:k74:eq:os49-flop}
\end{equation}
Here $(\mu,\sigma)$ are the relative exponents;
the primitive cap norm remains $\nu=\pm1$.
The shorter native pair is $(-k,k)$, and the arrow
runs from $\mathcal T_-$ to the computed zero
on $\mathcal T_+$. Hence its increment is $k$, proving
\eqref{iv:k74:eq:os49-values}. At $k=N=1$ this is
$-1=27$, distinct from zero in both OS49 rows. The displayed
source, root, line and directed flop maps are the comparison.

\item \textbf{The reference and original-family evaluations.}
\phantomsection\label{iv:k74:part:examples}
Take the exact OS45 equation, section $G$, line
$\mathcal O([8G]-[O])$, suspension translation $-G$,
selected simple zero and ordinary cap of
\eqref{iv:k70:eq:source} and the
\hyperref[iv:k70:part:family]{family construction} in
\cref{night:P3K.70}. Here $\lambda=r$ and
$(J,H,\chi)=(1,8,1)$. The physical/dual cap square
\eqref{iv:k69:eq:cap-square} and the physical transfer
\eqref{iv:k69:eq:transfer} give the physical pair $(24,24)$
and return $H/2-\chi=3$. The comparison expression is
$\chi-H/2=-3=25$. For the shorter degree $b=1$ the
parameter map $w=r$ and its inverse are identities on all
source, line and cap charts. For $N=1$ the cap-data iterate
is the identical family, and constant site paths give
$L_p=0$ and $T_i=1$ in \eqref{iv:k74:eq:site-square}.
These literal identities give all four OS45 rows.

For the original source, use cap orders $3,4$, either
admissible norm sign, and the
\hyperref[iv:k67:part:original-endpoint]{original endpoint}
of \cref{night:P3K.67} over $w=e^{-\pi i c_{\rm AC}}$.
Its source, line and finite-cap maps identify the
shorter loop with $J=2$, $\widehat H=1/3$ and
$\widehat\chi=1/6$. The vertical specialization
\eqref{iv:k73:eq:P3K.73.2} gives
\begin{equation}
 A(T_n)=\widehat H/2-\widehat\chi-Jn(n-1)/2,
 \qquad A(T_2)=-2=26.
 \label{iv:k74:eq:vertical-value}
\end{equation}
For $T_n=\left(\begin{smallmatrix}1&0\\n&1\end{smallmatrix}\right)$,
the exact equality $T_n^{-1}e_2=e_2$ gives
$S=0^2-0\cdot1+1^2=1$. Thus $KL(S-1)(S-3)/8$ at
$K=L=1$ is zero on these same data. The full original-family
image follows from the maps and twenty-eight witnesses
in the \hyperref[iv:k73:part:witnesses]{witness construction}
of \cref{night:P3K.73}.

\item \textbf{The Liu--Rollenske source and double-turn endpoint.}
\phantomsection\label{iv:k74:part:lr}
Use the parameter-cover construction
\SeriesRef{ii:LR:covering}, and its consequence
\SeriesRef{night:P3K.36}. Its source is
\begin{equation}
 y^2=x^3+\tfrac{27}{4}t^3(1-t)x+\tfrac{27}{4}t^5(1-t),
 \quad P=(-t^2,it^3),\quad\mathcal M=\mathcal O(P-O),
 \quad B_u=uB_0.
 \label{iv:k74:eq:lr-source}
\end{equation}
The inverse maps to the source of \cref{night:P3F.47} are
\begin{equation}
\begin{gathered}
 t=\frac{27}{4\eta+27},\quad x=-t^2X,\quad y=it^3Y,\\
 \eta=\frac{27(1-t)}{4t},\quad X=-x/t^2,\quad Y=-iy/t^3,
 \qquad Y^2=X^3+\eta X-\eta.
\end{gathered}
\label{iv:k74:eq:lr-source-map}
\end{equation}
They send $(1,1)$ to $P$, preserve the zero section and
therefore transport the divisor line and the $-2G$ translation
to the $-2P$ translation. At $\eta=\infty$, with $\xi=1/\eta$,
$t/\xi=27/(4+27\xi)$ is a unit; the regular source coordinates
are changed by its second and third powers. At $t=\infty$
the regular coordinates $(t^{-2}x,t^{-3}y)$ are $(-X,iY)$.
Thus the local source isomorphisms transport the resolution
centres and their inverses. Use the transported $B_0$ itself;
the scalar $u$ and every attachment are then carried literally.
Here $(a,b)=(1,2)$, the good root order is four, and the
ordinary II cap has order one and norm zero. The two norm
sign markings are related by $\operatorname{diag}(1,-1)$
on the boundary basis, with the same matrix as inverse.

The explicit lift over $-P$ is obtained from
$(t^2/(x+t^2))s_{P+(-P)-2O}$ by its fixed nonzero scalar
so that $C^2=tB_0$. Put $U=C^{-1}$, so $\rho=B_0^{-1}/U^2=t$.
On the fixed good root $t=T(\zeta^4)$ choose
$s=\zeta h(\zeta^4)$, $h^4=T(\zeta^4)/\zeta^4$;
its inverse is $\zeta=s\widetilde h(s^4)$ with
$\widetilde h(t)^4=T^{-1}(t)/t$ and the reciprocal initial
root. Both commute with multiplication of the root by $i$.
Then $W=s^{-2}C$, $L=W^{-1}=s^2U$ are invertible root-line
maps, $DLD^{-1}=-L$ and $L^2=B_0^{-1}$.

Write $\upsilon=\log u/(2\pi i)$, so
$r=e^{\pi i \upsilon/2}$ and $w=e^{\pi i \upsilon}$.
Thus $u=r^4=w^2$. The two-turn map is
$\widetilde D_r:X_r\to X_{-r}$, with inverse
$\widetilde D_r^{-1}:X_{-r}\to X_r$. Their formulas are
\begin{equation}
\begin{aligned}
 \widetilde D_r&=-r^{-2}U,&
 \widetilde D_r^{-1}&=-r^2C,\\
 \widetilde D_{r,\rm cap}&=-r^{-2}\zeta^2U
                     =-r^{-2}h^{-2}L,&
 \widetilde D_{r,\rm cap}^{-1}&=-r^2h^2W.
\end{aligned}
\label{iv:k74:eq:lr-endpoint}
\end{equation}
The attachment changes by $\zeta^{-2}$, giving the exact
square $\Phi_{\upsilon+2}\widetilde D_{r,\rm cap}
=\widetilde D_r\Phi_{\upsilon}$. The finite-deck identity is
$LA_rL^{-1}=-A_r=A_{-r}$, for every constant root-line
character. Two successive maps compose to
$r^{-4}U^2=t^{-1}B_u^{-1}$, whose suspension projection is
the four-turn closing $t^{-1}$. In the fixed root its cap
coefficient is $\zeta^4/t$, an invertible unit. These are
the maps constructing $u=w^2$.

The one-$u$-turn obstruction uses its
intrinsic marked reduced fibre. The cap torus has lattice
$\langle(2,0),(1+i,0),(1,1/2),(0,\tau)\rangle$,
$\tau=\log(cu)/(2\pi i)$, and its root quotient is generated
by $(c_0,\eta)\mapsto(-ic_0,\eta+\tau/4+\kappa)$,
$4\kappa\in\mathbb Z$. Its intrinsic elliptic base is
$\mathbb C/(\frac12\mathbb Z+(\tau/4+\kappa)\mathbb Z)$.
Multiplication by two, with inverse division by two, has
modulus $\omega=\tau/2+2\kappa$. For $\operatorname{Im}\omega>1$,
one positive $u$-turn changes this modulus by $1/2$.
An integral modular equation would force
$|C\omega+D|=1$, hence $C=0$ and an integral change, which
cannot equal $1/2$. The source comparison
\eqref{iv:k74:eq:lr-source-map} gives the same sphere
and $H^2=0$ input. The pullback
$f^*:\mathbb C(t)\xrightarrow{\sim}\mathbb C(Y)$ and
unique multiplicity-four fibre in \SeriesRef{ii:LR:covering}
force a threefold biholomorphism to preserve this reduced
fibre. This gives its one-turn obstruction.

The degree-four page has $(H,\chi)=(2,1)$ by the
source, line and page comparison in \cref{night:P3F.47,night:P3K.26}.
The constructed $w$-loop gives $J=2$, $\widehat H=1$,
$\widehat\chi=1/2$. Equation \eqref{iv:k74:eq:vertical-value}
again gives $A(T_2)=26$, whereas $3(S-1)(S-3)/8=0$ at
the same $S=1$. The reference fan has value zero.
\end{enumerate}
\end{proof}

%% file: S6_series_IV_part2.tex
\section{Source and two-cap returns}
\subsection{Vertical fans for a component linearization}\label{iv:sec:k76}

\begin{theorem}[Vertical returns with an \(I_2\)-component linearization]
\hypertarget{tag-02VO}{}\label{night:P3K.76}
\StatementRecord{night:P3K.76}{proved}{02VO}{\SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.34}, \SeriesRef{iv:correction:P3K.34}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.70}, \SeriesRef{night:P3K.72}, \SeriesRef{night:P3K.73}}
Let
\begin{equation}
\begin{gathered}
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad G=(t^2,t^2),\\
 M=\mathcal O(G-O),\qquad Q=3G.
\end{gathered}\label{iv:k76:eq:BW.14}
\end{equation}
Use suspension over \(-3G\), linearized by the target-point
divisor \(C_0\) on the \(I_2\) fibre.
Choose the \(IV^*\) cap of order \(m=3k\), \(k\in\mathbb Z_{>0}\), norm
\(\nu\in\{1,-1\}\), character \(d\in\mathbb Z\), and the root,
type-II and annular maps of \cref{night:P3K.65}, with the scalar
radius in their common strict contraction range.
In the physical character lattice let \(T_n=T(e_1+ne_2,e_2)\),
\(n\in\mathbb Z\). The cone and period maps in the proof identify
\(T_0\) with the negative fan and \(T_1\) with the positive fan.

For the positive canonical \(r\)-loop, \(\lambda=r^m\), put \(N=m\).
For the positive \(w=r^3\)-loop with its constructed endpoint,
\(\lambda=w^k\), put \(N=k\). The physical characteristic pair,
integer index \(A_M=(4k_M-\ell_M)/24\), and native fixed-star
pair on \(T_n\) are
\[
\begin{aligned}
 k_{M,n}&=2N-6N(n-1)^2,&\ell_{M,n}&=8N,\\
 A_{M,n}&=-N(n-1)^2,&(\mu_n,\rho_n)&=(2N,-6N(n-1)^2).
\end{aligned}
\]
The dual line \(U=M^*\) has the negative characteristic pair.
In the sphere orientation of \cref{night:P3K.68}, the clutched-sphere
class is \([-N(n-1)^2]_{28}\). The variation matrix and stable
normal derivative on the double parameter cover are given in
\eqref{iv:k76:eq:BW.30}.
\end{theorem}

\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The relative line and its boundary map.}\phantomsection\label{iv:k76:part:relative-line}
We use the closed torus coordinates of \cref{night:P3K.72}.
For bounded factors \(f,\upsilon\) depending on the base and
cut parameter, the rescaling \((Z,V)\mapsto(fZ,\upsilon V)\)
induces the vertex maps
\[
 (a,b,c)\mapsto((f\upsilon)^{-1}a,fb,\upsilon c),\qquad
 (u,v,w)\mapsto(f\upsilon u,\upsilon^{-1}v,f^{-1}w).
\]
They intertwine the period rows and preserve both triple products
\(q\). Their inverses replace \(f,\upsilon\) by
\(f^{-1},\upsilon^{-1}\) at that same \(q\). The cut and endpoint maps satisfy \(C_1E=C_0\) on the full
collars. Write the line factors as
\(\alpha=e^{2\pi iL\theta}\alpha_*\) and
\(\eta=e^{2\pi iJ\theta}\eta_*\), where \(L,J\in\mathbb Z\)
are the windings, \(\theta\) has period one, and the nonvanishing
zero-winding factors have fixed logarithms.
Changing \(L,J\) multiplies the line coefficients by physical
unit scalars. On the physical-circle quotient the map
\([Z,V]\mapsto[Z,V]\) keeps the source
factors and line norms. The source and graph maps of
\cref{night:P3F.9,night:P3K.72} therefore give one smooth piece
\(C\) for all \(L,J\), carrying their phases in its circle line. The normal and cap extensions
preserve the physical height.

Let \(b,\gamma:C\to\mathbb R/\mathbb Z\) be the graph maps with
boundary values \(v,\gamma\). Their restrictions to the fixed
sphere lift to real functions. A supported homotopy makes them
constant on the surgery tube, so they extend over the
\(D^3\times S^2\) cap. The homotopy is implemented on the theta
cut by the exponential of theta times the real difference.
On the completed piece \(\mathcal C\), form the lines with cut
coefficients \(e^{2\pi ib}\) and \(e^{2\pi i\gamma}\), denoted
\(T_b,T_\gamma\). Their real curvature forms are
\begin{equation}
 \Xi=d\theta\wedge db,\qquad \Psi=d\theta\wedge d\gamma,
 \qquad \Xi^2=\Psi^2=\Xi\Psi=0.\label{iv:k76:eq:BW.1}
\end{equation}
Use the meridian-one line \(U=M^*\) with the orientation of
\cref{night:P3K.68}. Write \(\xi\) for its angular coefficient,
so that \(d\) continues to denote the fixed cap character.
Let \(e_\xi\) be the integral period increasing \(\xi\) by one.
In real period coefficients the theta deck is
\begin{equation}
 (u,\xi)\longmapsto(u,\xi-Lv-J\gamma).\label{iv:k76:eq:BW.2}
\end{equation}
On the \(q\)-cut put \(\alpha_q=\arg q/(2\pi)\). The boundary
connection is
\begin{equation}
 \omega_{L,J}=d\xi+(\alpha_q+J\theta)d\gamma
                         +L\theta\,dv.\label{iv:k76:eq:BW.3}
\end{equation}
The coefficient \(\xi\) is obtained by solving the full complex
period equations; its differential includes the phases and
derivatives of the nonvanishing units.

The cut coefficient is the product of those for
\(T_b^L\) and \(T_\gamma^J\). The meridian and regular
\(b\times\gamma\) evaluations remain one and zero. The integral
Thom, Mayer--Vietoris and Wang calculation in
\cref{night:P3K.72} gives the free generators consisting of that
meridian, the regular torus, and the ordered tori
\(\theta\times b,\theta\times\gamma\).
The line difference from \(U_{0,1}\) has values
\((0,0,L,J-1)\) on them. The opposite product orders are
carried by the coordinate interchange with determinant \(-1\)
and unchanged complex coefficient, as in
\eqref{iv:claim:K72:ordered-wang-evaluation}.
These evaluations give
\begin{equation}
 U_{L,J}\simeq U_{0,1}\otimes T_b^L\otimes T_\gamma^{J-1}.
 \label{iv:k76:eq:BW.4}
\end{equation}
Here \(U_{0,1}\) is constructed from \(U_{L,J}\) by the inverse
tensors on this same piece.

We specify the boundary arrow of \eqref{iv:k76:eq:BW.4}. In the doubly cut
coefficient frames its connection difference is
\(L\theta\,dv+(J-1)\theta\,d\gamma\).
The quotient \(H^1(\mathcal B)/\operatorname{im}H^1(\mathcal C)\)
is generated by the \(q\)-angle. At one theta value use the free
section disc with \(|Z_*|=1,V=1,v=\gamma=0\) from
\cref{night:P3K.72}. Both tensor lines have constant frames on
that disc, and their arrow is the identity. Its \(q\)-winding
therefore vanishes. Use the ratio line
\(\operatorname{Hom}(U_{L,J},U_{0,1}\otimes T_b^L\otimes T_\gamma^{J-1})\).
On a good cover, subtract the integral one-cochain from its
logarithmic transition cocycle. For the
resulting frame transitions \(e_j=e^{2\pi i r_{ij}}e_i\), put
\(a_i=\sum_k\rho_k r_{ki}\). The cocycle identity gives
\(a_j-a_i=r_{ij}\), so \(e^{-2\pi i a_i}e_i\) is a global frame.
The associated Hom arrow is multiplication by this unit, and its
inverse uses the reciprocal unit. This frame has the prescribed
boundary arrow after removing the extending
\(\theta\), \(b\) and \(\gamma\) windings and extending the remaining real
boundary logarithm with a collar cutoff. The inner theta gauge
extends over \(D^3\times S^2\times S^1\). Thus \eqref{iv:k76:eq:BW.4} is an
isomorphism of lines with their boundary and cap trivializations.

\paragraph{The local relative pairing.}\phantomsection\label{iv:k76:part:local-pairing}
We compare the nonvanishing factors on a protected \(q\)-disc
using their fixed logarithms:
\begin{equation}
 u_s=u_0\exp\bigl(s\log(u_1/u_0)\bigr),\qquad 0\le s\le1.
 \label{iv:k76:eq:BW.5}
\end{equation}
The full commuting period matrix has identity \(q\)-valuation matrix
and uniformly bounded logarithmic norms on this compact path.
A common smaller disc and finite fundamental regions give a smooth
family of compact pieces with boundary. Period translations act
freely on the unimodular chart labels; on the regular region the
real period matrix is invertible. At the endpoint, take
\(\kappa,\alpha_*,g,\eta_*\) to be their fixed-parameter values,
functions of \(q\) alone.

Keep the integer closing exponent \(e\). If \(u_s\) is the bounded
closing factor, the endpoint and cut satisfy
\begin{equation}
 E_s=(g_s^{-e},u_s\eta_s^{-e}),\qquad
 (C_s)_1=(g_s^e,u_s^{-1}\eta_s^e),\qquad
 (C_s)_1E_s=(C_s)_0=1.\label{iv:k76:eq:BW.5a}
\end{equation}
Use one endpoint-flat cut function for the family. These equations
hold on the collars with all derivatives, and the annular integers,
root characters and exterior cap data remain fixed.

For \(Q_s=q\kappa_s\), the node field in \(xy=Q_s\) is
\(\partial_s+(\partial_s\log\kappa_s)y\partial_y\).
On the outer collar prescribe the field fixing the real period
coefficients; the difference is vertical, so a partition of unity
glues these fields. Untwist the suspension factor by
\(\exp(\gamma\log g_s)\). The positive line norms use the proper
coordinate of \cref{night:P3F.9} with endpoint lifts
\(1/2+\varepsilon,1/2-\varepsilon\). Integration gives the
relative diffeomorphism of the compact pieces.

The graph isotopy stays in the short arc with these distinct
heights. Extend its velocity over the fixed tube. The logarithms
in \eqref{iv:k76:eq:BW.5} carry the Cartier/Hopf normal maps and all normal
jets; the sphere velocity extends over the three-ball, and the
adjoint normal arrow extends over the Hopf sphere cap.
The circle lines and these caps form a line bundle over the smooth
family. Choose an invariant horizontal lift fixing \(\xi\) on
the outer collar and equal to the Cartier/Hopf lift near the cap.
Their difference is vertical on the overlap, so an invariant
partition of unity joins them. Its flow is a line isomorphism
with the prescribed boundary coefficient and connection
\(d\xi+\alpha_qd\gamma+\theta d\gamma\). The section-disc gauge
fixes its integral boundary normalization.

This constructs the relative line and cap comparison from
\(U_{0,1}\) to the local scalar-winding-one piece with the same
\(e\) and outer coefficients. The inverse tensors in \eqref{iv:k76:eq:BW.4}
replace the multipliers by \(\alpha_*\) and
\(e^{2\pi i\theta}\eta_*\). Their norms and source factors are
unchanged, and \eqref{iv:k76:eq:BW.5a} identifies the seams.
For a curvature \(F_{0,1}\) with this boundary value, set
\begin{equation}
 B_{\rm loc}=\int_{\mathcal C}F_{0,1}^2\wedge\Xi.\label{iv:k76:eq:BW.6}
\end{equation}
The relative comparison preserves this number. A change of
connection with fixed boundary has exact curvature difference
with zero boundary primitive; Stokes applies since \(\Xi\) is
closed.

Use the \hyperref[iv:k62:part:c2-bordism]{second native-star bordism} of \cref{night:P3K.62} on
this winding-one piece. Its first outer normal map is the
identity; the second has base factor \(\kappa^{-1}\) and normal
matrix \(\operatorname{diag}(\alpha_*^{-1},\kappa\alpha_*)\).
They are independent of theta. The common inner circle gauge
extends over the joint cap and both outer maps. On the completed fixed base, let \(\mathscr L\) and \(E\)
be its line and normal bundle. Their transitions pull back along
\((p,\theta)\mapsto p\) from the three-dimensional fixed factor.
Thus \(c_1(\mathscr L)^2\) and both Pontryagin pairings vanish.
The sphere-bundle identities
\(4\int x^3=3c_1(\mathscr L)^2+p_1(E)\) and
\(\int p_1x=p_1(T\bar X)+p_1(E)\) give zero separately.
The common exterior collar is a product with equal connections,
so the two relative Euler cubes agree. The shear calculation
of \cref{night:P3K.72} at \(n=1\) expresses their difference as
\(3B_{\rm loc}-3\), proving
\begin{equation}
 B_{\rm loc}=1.\label{iv:k76:eq:BW.7}
\end{equation}
For the curvature
\(F_{L,J}=F_{0,1}+L\Xi+(J-1)\Psi\), equation \eqref{iv:k76:eq:BW.1} now gives
\begin{equation}
 \int_{\mathcal C}F_{L,J}^2\wedge\Xi
 =\int_{\mathcal C}F_{0,1}^2\wedge\Xi=1.\label{iv:k76:eq:BW.8}
\end{equation}

\paragraph{The shear and characteristic integrals.}\phantomsection\label{iv:k76:part:shear}
Under \(V_n=Z^{-n}V\), \(h_n=hB^n\), the source parameter is
\(Q_n=\kappa qg^n\), and the line windings are \((L+nJ,J)\).
The real coefficient map is
\(u_n=u,v_n=v,\gamma_n=\gamma-nv,\xi_n=\xi-nu\).
The transformed connection is
\[
 \omega_n=d\xi_n+(\alpha_q+J\theta)d\gamma_n
                         +(L+nJ)\theta\,dv.
\]
Its difference from the exterior connection is
\begin{equation}
 \beta_n=-n(du+\alpha_qdv),\qquad
 d\beta_n=-n\,d\alpha_q\wedge dv.\label{iv:k76:eq:BW.9}
\end{equation}
The section-disc and logarithmic-cocycle construction gives the
relative line map \(U_n\to U_0\otimes T_b^{nJ}\) with this boundary
arrow. Put \(\phi_g=\Im\log g/(2\pi)\) and
\(\phi_\kappa=\Im\log\kappa/(2\pi)\). In the ordered
coframe
\[
 du+(\alpha_q+\phi_\kappa)dv,\quad dv,\quad d\gamma,
 \quad d\alpha_q,\quad d\theta,\quad dr_q,
\]
of \cref{night:P3K.72}, the tangent boundary matrix is
\(\Theta=I+n\phi_gE_{12}-nE_{32}\). Then
\(\Theta^{-1}d\Theta=n\,d\phi_gE_{12}\), whose square is zero.
For a radial cutoff \(\psi\), the interpolated curvature is
\(\psi'dr\wedge\Theta^{-1}d\Theta\), with
\(\operatorname{tr}F^2=0\) on the collar. Initially a regular
graph level is \(Y^3\times S^1_\gamma\); its source \(p_1\) form
pulls back through \(Y^3\) and vanishes. The supported real
homotopy moves a regular level away from the surgery tube.
Its relative level cobordism and the zero outer trace preserve
this integral by Stokes. The framed graph and theta normals
identify the pairing with \(\langle p_1,\Xi\rangle\), which is
therefore zero. Hence
\begin{equation}
 \ell_{M,n}=\ell_{M,0}.\label{iv:k76:eq:BW.10}
\end{equation}

Use \(\gamma=\gamma_n\) on the piece and orient its boundary by
\(\Omega=d\alpha_q\wedge du\wedge dv\wedge d\gamma\wedge d\theta\).
The marked unit cell has integral one. Its integral triangular
deck maps preserve this volume: the \(q\)-turn replaces
\(du\) by \(du-dv\), and the theta turn fixes the base coframe.
The exterior curvature pulls back to
\begin{equation}
 F_{{\rm ext},n}=(d\alpha_q+Jd\theta)\wedge(d\gamma+n\,dv)
                          +L\,d\theta\wedge dv.\label{iv:k76:eq:BW.11}
\end{equation}
Expand its square, wedge with \eqref{iv:k76:eq:BW.9}, and integrate the affine
connection parameter. The terms containing \(L\) and \(J\) give
\begin{equation}
 3\int_0^1\beta_n\wedge
       (F_{{\rm ext},n}+s\,d\beta_n)^2\,ds
       =(6Ln+3Jn^2)\Omega.\label{iv:k76:eq:BW.12}
\end{equation}
The outward collar traverses this interpolation from \(s=1\)
to \(s=0\), giving Euler-cube contribution \(-6Ln-3Jn^2\).
The interior line map and \eqref{iv:k76:eq:BW.8} give \(3nJ\). With the physical
line and parameter orientation of \cref{night:P3K.68,night:P3K.72},
we obtain
\begin{equation}
\begin{aligned}
 k_{M,n}&=k_{M,0}-6Ln-3Jn(n-1),\\
 \ell_{M,n}&=\ell_{M,0},\\
 A_{M,n}&=A_{M,0}-Ln-\tfrac J2n(n-1).
\end{aligned}\label{iv:k76:eq:BW.13}
\end{equation}
The linear term is the contribution of
\(F_{{\rm ext},n}^2\). This calculation applies to the primitive
nodal quotient piece with its closed seam. A global application
uses its identification of that piece, physical line, cap and
parameter orientation.

\paragraph{The positive fan and the global integer pair.}\phantomsection\label{iv:k76:part:positive-fan}
Use the source and divisor line in \eqref{iv:k76:eq:BW.14}.
The suspension covers \(-Q\) and has target-point linearization
\(C_0\) on the \(I_2\) fibre. The ordinary-to-cap map of
\cref{night:P3K.65} is
\begin{equation}
 \Phi_r(z,s_0)=z+\frac{\log s_0}{2\pi i}\Pi_r(s_0)
                       \{\nu(e_\gamma-e_u)+de_\xi\}.\label{iv:k76:eq:BW.15}
\end{equation}
The root action is \(A_r=r^\nu A_0\). The ordinary
endpoint-to-initial closing is \(q^{-\nu}\), with forward map
\(q^\nu\). On the type-II neighbourhood use the line complement
and contracting suspension of the same construction.

Write \(P,S\) for the logarithmic period vectors of the marked
generators \(e_u,e_\gamma\), respectively:
\[
 P=(2\vartheta,\vartheta)^t+p(q),\qquad
 S=(-3\vartheta,-\vartheta+m\varpi)^t+c(q),\qquad
 \vartheta=\frac{\log q}{2\pi i},\quad \varpi=\frac{\log r}{2\pi i}.
\]
The integral generator change is
\begin{equation}
 H=-P-S=(\vartheta,-m\varpi)^t-p-c,\qquad
 K=3P+2S=(0,\vartheta+2m\varpi)^t+\Lambda,
 \quad\Lambda=3p+2c.\label{iv:k76:eq:BW.16}
\end{equation}
Its determinant is one, and its inverse is
\(P=2H+K,S=-3H-K\). The bounded columns \(p,c,\Lambda\)
contain the source and line units. Hence the line windings in
the physical characters are
\begin{equation}
 (L,J)=(-m,2m).\label{iv:k76:eq:BW.17}
\end{equation}
The bounded forward closing is \((g^{-\nu},\eta^{-\nu})\),
so \eqref{iv:k76:eq:BW.5a} has \(e=\nu\) and closing factor one. Equation
\eqref{iv:k76:eq:BW.15} is its cap square. Both norm signs have the stated
positive parameter orientation.

The triangles of \(T_1\) are
\(\{0,e_1+e_2,e_2\}\) and
\(\{e_1+e_2,e_2,e_1+2e_2\}\).
The first is one positive-diagonal square triangle; the second
is the other translated by \(e_2\). The translation is the
\(K\) deck of \eqref{iv:k76:eq:BW.16}, including its units. This identifies
all translated cones and their localized character rings.
The identity of the dense characters descends through these
periods and the cap maps. Likewise \(T_0\) is the
negative-diagonal fan.

The fixed-star charts on \(T_n\) have
\(Z_n=Z,V_n=Z^{-n}V\) and
\begin{equation}
 (Z,n_0,n_1)=(Z,q/(ZV_n),V_n),\qquad
 (Z',n'_0,n'_1)=(Z^{-1},Zn_0,Zn_1).\label{iv:k76:eq:BW.18}
\end{equation}
At \(n=1\) these become
\begin{equation}
 (Z,A,B)=(Z,q/V,V/Z),\qquad
 (Z',A',B')=(Z^{-1},qZ/V,V).\label{iv:k76:eq:BW.19}
\end{equation}
These are the \hyperref[iv:k34:part:positive-normal]{positive-fan normal charts}
in the positive construction of \cref{iv:correction:P3K.34}. In quaternion notation,
with \(\mathbf j z=\bar z\mathbf j\), their common coordinate is
\begin{equation}
 q_H=(1+\mathbf jZ)(A+\mathbf j\overline B)
     =(Z^{-1}+\mathbf j)(A'+\mathbf j\overline{B'}).
 \label{iv:k76:eq:BW.20}
\end{equation}
The physical circle acts on the right by \(e^{-i\phi}\).
The decreasing contracting-\(K\) height, the signed constant
normal change for \(\nu=-1\), and the full unit normal maps
identify the Cox cap and its framing with that construction.

Its page is the line-complement subfan with component heights
\(\lceil i/2\rceil\) and degrees \((-1,+1)\); the \(m\) norm
shells and regular bands are those of \cref{night:P3K.65}.
The \hyperref[iv:k34:part:normal-clutch]{regular-torus normal clutch}
of \cref{iv:correction:P3K.34} has zero normal Pontryagin pairing.
The \hyperref[iv:k34:part:page-pairing]{page and capped-graph calculation}
gives \(M_{\rm rel}^2=-2k\), \(p_{\rm rel}=-24k\), and
square \(-8k\) for the integral base class in the vertical
Euler splitting. Its
\hyperref[iv:k34:part:physical-pair]{sphere-bundle pushforward}
therefore gives \((k_U,\ell_U)=(-6k,-24k)\).
The physical/dual line and parameter maps of
\cref{night:P3K.68} give
\begin{equation}
 (k_{M,1},\ell_{M,1})=(2m,8m).\label{iv:k76:eq:BW.21}
\end{equation}
The constant \(d\)-character on the root sheets has product one.
The change of the relative page line is its base class, whose
square and pairing with \(M\) vanish. The determinant-one point-angle map in that
\hyperref[iv:k34:part:physical-pair]{physical comparison} gives the same signed pair
for \(\nu=1\) and \(\nu=-1\).

Subtract the value of \eqref{iv:k76:eq:BW.13} at \(n=1\), using \eqref{iv:k76:eq:BW.17} and
\eqref{iv:k76:eq:BW.21}. This proves
\begin{equation}
 \boxed{k_{M,n}=2m-6m(n-1)^2,\qquad
 \ell_{M,n}=8m,\qquad A_{M,n}=-m(n-1)^2.}\label{iv:k76:eq:BW.22}
\end{equation}
For \(k=1,n=0\), this gives \(A_{M,0}=-3\); the canonical
\(r\)-loop therefore has sphere class \([-3]_{28}\).
The dual characteristic pair has the opposite sign. The
physical/native conversion of \cref{night:P3K.68} gives
\begin{equation}
 (\mu_n,\rho_n)=(2m,-6m(n-1)^2).\label{iv:k76:eq:BW.23}
\end{equation}

\paragraph{The shorter endpoint and its three seams.}\phantomsection\label{iv:k76:part:shorter-loop}
Let \(R\) be the rational source-line lift in
\cref{night:P3K.65}, and put \(\chi=B_0^{-1}/R^3\).
Its orders at the cusp and finite cap are respectively one
and minus one modulo three. With the specified rational root
\(g_0^3=q^{-\nu}\chi^{-2\nu}\), the endpoint-to-initial map is
\begin{equation}
 C_r=r^{2\nu k}g_0R^{-2\nu}:
 X_{\zeta_3r}\longrightarrow X_r.\label{iv:k76:eq:BW.24}
\end{equation}
Its inverse is
\(C_r^{-1}=r^{-2\nu k}g_0^{-1}R^{2\nu}:X_r\to X_{\zeta_3r}\);
the scalar factors are base functions, so they commute with
the source translation. The cap map is its invariant Cartier unit times \(L^{-2\nu}\),
where \(DLD^{-1}=\zeta_3L\) and \(L^3=B_0^{-1}\).
Thus \(\Phi_rC_r=C_{\rm cap}\Phi_{\zeta_3r}\) and
\(C_{\rm cap}A_{\zeta_3r}C_{\rm cap}^{-1}=A_r\), with the
same character \(d\) and either norm sign.

After the source deck reindex, the bounded closing logarithm
and extending origin are
\[
 \tau(\varpi)=\frac{\nu}{3}(\Lambda+2m\varpi e_\xi)
                    -\frac{2\nu k}{3}e_\xi,
 \qquad \sigma(\varpi)=\nu \varpi\Lambda+\nu m \varpi(\varpi-1)e_\xi.
\]
They satisfy
\begin{equation}
 \sigma(\varpi+1/3)-\sigma(\varpi)=\tau(\varpi),\qquad
 \sum_{i=0}^2\tau(\varpi+i/3)=\nu\Lambda+2\nu m\varpi e_\xi.
 \label{iv:k76:eq:BW.25}
\end{equation}
The forward endpoint is the inverse closing. On \(T_n\), apply
\((z,\ell)\mapsto(z,\ell-nz)\) to every period vector; its
inverse is \((z,\ell)\mapsto(z,\ell+nz)\). This monomial change
carries \eqref{iv:k76:eq:BW.25}, its bounded factors and its zero-height endpoint.
For \(i=0,1,2,3\), the product of the first \(i\) closings is
\(\exp(2\pi i\sum_{h<i}\tau(\varpi+h/3))\).
These are the three successive pullback products of
\cref{night:P3K.65} in the new characters.

In the native coordinate order \((b_1,a,c_1)\) of
\cref{night:P3K.73}, write the cut multiplier as
\((f,\upsilon_n)\), \(\upsilon_n=\upsilon f^{-n}\).
Its two normal-chart factors are
\begin{equation}
 (f,(f\upsilon_n)^{-1},\upsilon_n),\qquad
 (f^{-1},\upsilon_n^{-1},f\upsilon_n).\label{iv:k76:eq:BW.26}
\end{equation}
The Cox lift is
\begin{equation}
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,fa_1,(f\upsilon_n)^{-1}c_0,\upsilon_n c_1).
 \label{iv:k76:eq:BW.27}
\end{equation}
It preserves \(q\) and the physical circle. Equation \eqref{iv:k76:eq:BW.25}
holds in all four coefficient factors, so the \(r\)-product is
the degree-three pullback of the \(w=r^3\)-product, with all
collars and the cap square \eqref{iv:k76:eq:BW.24}.

On a linear interior cut with turn parameter \(0\le\theta\le1\),
the origin product has logarithm
\(\sigma(\varpi+\theta)-\sigma(\varpi)\). The canonical cut has logarithm
\(\nu\theta\Lambda+2\nu m\theta(\varpi+\theta)e_\xi\).
Their difference is
\begin{equation}
 -\nu m(\theta^2+\theta)e_\xi.\label{iv:k76:eq:BW.28}
\end{equation}
Its exponential is one at both endpoints. This based physical
circle action, including its integer winding, is the identity
on the orbit normal three-plane and extends over the line and
Hopf cap. Flatten the cuts on the protected collars using their
common endpoint relation. The remaining unit ratios have zero
endpoint logarithm; exponential interpolation carries all their
jets. This is the relative line and cap comparison between the
two covered products, with their orientations and outer frames.
The derivatives identify their stable tangent bundles in these frames.

The oriented degree-three mapping-torus covering multiplies
each characteristic integral by three. On the shorter loop,
\begin{equation}
 (k_{M,n}^{w},\ell_{M,n}^{w})
 =(2k-6k(n-1)^2,8k),\qquad
 A_{M,n}^{w}=-k(n-1)^2.\label{iv:k76:eq:BW.29}
\end{equation}
The Hopf transfer of \cref{night:P3K.68} takes the residues of
these integer indices and \eqref{iv:k76:eq:BW.22} to the stated sphere classes.

\paragraph{The ordinary double and its full seed.}\phantomsection\label{iv:k76:part:double}
Put \(N=m\) for the \(r\)-loop and \(N=k\) for the \(w\)-loop.
On the doubled parameter cover the native pair is
\((4N,-12N(n-1)^2)\). For this product the determinant half-winding is \(2N\), and
the first normal windings are
\[
 (6N-4Nn,0,4N).
\]
Use the turn coordinate \(\theta\) on the doubled parameter
circle; its covering map to the single circle is
\(\theta\mapsto2\theta\pmod1\). For \(a\in\mathbb Z\), the based
quaternion contraction is
\[
 \iota_a(\varsigma,\theta)=
 (\sin\varsigma\,e^{2\pi ia\theta}+\mathbf j\cos\varsigma)
 (\sin\varsigma+\mathbf j\cos\varsigma)^{-1},
\]
where the radial angle \(\varsigma\) is zero and \(\pi/2\)
on the two protected collars. Put
\(\Upsilon(Z)=(1+\mathbf jZ)/\sqrt{1+|Z|^2}\).
The fixed-star native-to-ordinary map is
\[
 q_H\longmapsto
 (\Upsilon\iota_{2N}\Upsilon^{-1})q_H\iota_{4N(1-n)},
\]
with inverse
\[
 q_H\longmapsto
 (\Upsilon\iota_{2N}^{-1}\Upsilon^{-1})q_H\iota_{4N(1-n)}^{-1}.
\]
At the second radial end its normal windings are
\((6N-4Nn,4Nn-2N)\).
For each of the three first windings, the second winding is
\(4N\) minus the first. Subtract the corresponding winding
from each full diagonal normal entry. The resulting unit
has a based periodic logarithm; exponentiation with the same
radial cutoff carries the complete unit.
The inverse uses its reciprocal at the same \(q\).
The normal-rescaling flow and its backward inverse carry
the higher normal terms, as in the ordinary-product construction
of \cref{night:P3K.65}.
This is the local quaternion comparison of
the \hyperref[iv:k70:part:native-ordinary]{native-to-ordinary cylinder} of \cref{night:P3K.70} and \cref{night:P3K.73}, applied to these windings:
the left factor has degree \(4N\), while the right factor
depends only on the radial and parameter variables and has
zero third degree. Its inverse-cylinder endpoint changes the
left coordinate by \(-4N\). The ordinary pair is therefore
\((0,-12N(n-1)^2)\). The resulting matrices are
\begin{equation}
 V^{(2)}=\begin{pmatrix}
 12N(n-1)^2&8N(1-n)&8N(n-1)\\
 8N(1-n)&4N&0\\8N(n-1)&0&4N
 \end{pmatrix},\qquad
 \delta^{(2)}=\begin{pmatrix}
 -12N(n-1)^2\\8N(n-1)\\8N(1-n)
 \end{pmatrix}.\label{iv:k76:eq:BW.30}
\end{equation}
Indeed the doubled period matrix is
\(W=\left(\begin{smallmatrix}0&0\\2N(2n-1)&4N\end{smallmatrix}\right)\),
with \(t_0=2N\), physical weights \(a=(0,1,-1)\) and
normal weights \(b=(-2,-1,-1)\). The normal and derivative prism equations of
\cref{night:P3K.65} have right sides
\(I=(8N(n-1),4N,-4N)\) and \(\Gamma=(8N(1-n),0,0)\).
Their two column equations determine the off-diagonal and
remaining diagonal entries in \eqref{iv:k76:eq:BW.30}, while the ordinary
pair fixes the selected entries.
\end{proof}

\subsection{Returns for lattice-basis fans}\label{iv:sec:k77}

\begin{theorem}[Return algorithm and image for lattice-basis fans]
\hypertarget{tag-02VP}{}\label{night:P3K.77}
\StatementRecord{night:P3K.77}{proved}{02VP}{\SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.44}, \SeriesRef{night:P3K.55}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.76}}
Consider the component-linearized family of \cref{night:P3K.76},
with source line \(M=\mathcal O(G-O)\), suspension over \(-3G\),
cap order \(m=3k\), \(k\in\mathbb Z_{>0}\), norm
\(\nu\in\{1,-1\}\), fixed character \(d\in\mathbb Z\),
and its type-II, ordinary and annular maps on their common
strict-contraction range. Put \(N=m\) on the positive canonical
\(r\)-loop and \(N=k\) on the constructed positive \(w=r^3\)-loop.

For \(P\in GL_2(\mathbb Z)\), use the identical-fan maps and
finite subtraction of \cref{night:P3K.71} to write its representative as
\(T_nQ_{i_1}\cdots Q_{i_s}\), where
\[
 T_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\qquad
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
The initial doubled ordinary variation, stable derivative and
single-loop integer path sum are
\begin{equation}
\begin{gathered}
V=\begin{pmatrix}
 12N(n-1)^2&8N(1-n)&8N(n-1)\\
 8N(1-n)&4N&0\\8N(n-1)&0&4N
 \end{pmatrix},\\
 \delta=\begin{pmatrix}-12N(n-1)^2\\8N(n-1)\\8N(1-n)\end{pmatrix},\\
S=-N(n-1)^2.\label{iv:k77:eq:OF.1}
\end{gathered}
\end{equation}
For a step \(P\mapsto P'=PQ_i\), put \(a=V_{ii}\),
\(b=\delta_i\). Compute at the target
\begin{equation}
 \begin{gathered}
 B=(b_{hk})=2N(P')^{-1}\begin{pmatrix}0&0\\-1&2\end{pmatrix}P',
 \qquad t_0=2N,\\
 l=(b_{22}-b_{21},b_{11}-b_{12},b_{22}),\qquad
 (x,y)^t=(P')^{-1}e_2,\\
 \beta=(x,y,-x-y),\qquad
 \zeta=(-x-2y,-2x-y,x-y),\\
 I_h=t_0\beta_h+\zeta_h(l_h-t_0),\qquad
 W_h=t_0\beta_h-\zeta_h(l_h-t_0),\quad h=0,1,2.
 \end{gathered}\label{iv:k77:eq:OF.2}
\end{equation}
The three weights \(\beta_h\) are nonzero. Set
\begin{equation}
 \begin{gathered}
 C=\beta_2^2a-\beta_2I_2,\qquad
 E=\beta_2(2a-b)-W_2,\\
 V'_{hk}=\frac{I_h}{\beta_h}\delta_{hk}
                   +\frac{C}{\beta_h\beta_k},\qquad
 \delta'_h=\frac{W_h+E}{\beta_h},\qquad
 S'=S+\frac{b-a}{4}.
 \end{gathered}\label{iv:k77:eq:OF.3}
\end{equation}
Every entry and increment is an integer. The physical return is
\([\Phi_P]=[S]_{28}\in\Theta_7\), with
\(\mu(\Sigma_j)=j/28\) and the complex orientation of
\cref{night:P3K.68}. For the shorter \(k=1\) loop and
\(P=\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\),
the class is \([7]_{28}\).

For either parameter loop, the set of classes over all such fans is
\begin{equation}
 \gcd(k,28)\mathbb Z/28\mathbb Z.\label{iv:k77:eq:OF.4}
\end{equation}
Thus the \(k=1\) family realizes all twenty-eight classes.
Every nonzero class has a mapping torus with nonzero
Eells--Kuiper invariant for both spin structures, and hence
with no diffeomorphism to \(S^1\times S^6\) in either orientation.

\end{theorem}

\begin{proof}
\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item\label{iv:k77:part:1} \textit{Period maps and the shorter endpoint.}
Write \(\varphi,\psi\) for the logarithmic source and suspension
period columns. The generator change in \cref{night:P3K.76} is
\begin{equation}
 H=-\varphi-\psi=(\vartheta,-m\varpi)^t-p-c,\qquad
 K=3\varphi+2\psi=(0,\vartheta+2m\varpi)^t+\Lambda,
 \qquad\Lambda=3p+2c,\label{iv:k77:eq:OF.5}
\end{equation}
where \(\vartheta=\log q/(2\pi i)\), \(\varpi=\log r/(2\pi i)\),
and \(p,c\) are the bounded source and line columns.
Its determinant is one, with inverse
\(\varphi=2H+K,\psi=-3H-K\). The full period maps are
\begin{equation}
 H:(Z,V)\longmapsto(\kappa qZ,\alpha V),\qquad
 K:(Z,V)\longmapsto(gZ,q\eta V).\label{iv:k77:eq:OF.6}
\end{equation}
Their parameter windings on the selected single loop are
\((0,0,-N,2N)\) in the order \((\kappa,g,\alpha,\eta)\).
The bounded factors in \eqref{iv:k77:eq:OF.5} remain functions of \(q\).
The forward closing is \((g^{-\nu},\eta^{-\nu})\), with the
endpoint-flat cut of exponent \(\nu\) in \cref{night:P3K.76}.

Let \(R\) be the rational source-line lift,
\(\chi=B_0^{-1}/R^3\), and \(\omega=e^{2\pi i/3}\).
On the shorter loop the endpoint-to-initial map is
\begin{equation}
 C_r=r^{2\nu k}g_0R^{-2\nu}:X_{\omega r}\longrightarrow X_r,
 \qquad g_0^3=q^{-\nu}\chi^{-2\nu}.\label{iv:k77:eq:OF.7}
\end{equation}
Its cap map is the invariant Cartier unit times \(L^{-2\nu}\),
with \(DLD^{-1}=\omega L\) and \(L^3=B_0^{-1}\).
Let \(e_\xi\) denote the period increasing the line angle by one.
The bounded closing logarithm and extending origin satisfy
\[
 \tau(\varpi)=\frac\nu3(\Lambda+2m\varpi e_\xi)
                       -\frac{2\nu k}{3}e_\xi,
 \qquad\sigma(\varpi)=\nu \varpi\Lambda+\nu m\varpi(\varpi-1)e_\xi,
\]
\begin{equation}
 \sigma(\varpi+1/3)-\sigma(\varpi)=\tau(\varpi),\qquad
 \sum_{h=0}^2\tau(\varpi+h/3)=\nu\Lambda+2\nu m\varpi e_\xi.
 \label{iv:k77:eq:OF.8}
\end{equation}
These formulas carry every root sheet, its character \(d\),
and the full unit of \eqref{iv:k77:eq:OF.7}.
Their supplying maps are
\cref{iv:k65:part:shorter-endpoint,iv:k65:part:shorter-seams} of \cref{night:P3K.65}.
The exact dictionary from that construction to this one is
\[
 (U,\rho,D,v,\delta,n)_{65}
       =(R,\chi,\Lambda,\varpi,e_\xi,\nu)_{77},
 \qquad (m,k,r,q,d)_{65}=(m,k,r,q,d)_{77}.
\]
The inverse reads these same assignments from right to left.
The source periods \((u,\gamma)_{65}\) are
\((\varphi,\psi)_{77}\), and their full bounded columns
are respectively \(p,c\); hence \(D_{65}=3p+2c=\Lambda\).
Use the specified phase replacement
\(c_0\mapsto e^{-4\pi i\nu k/3}c_0\) in that construction.
Its resulting full coefficient is the \(g_0\) of
\eqref{iv:k77:eq:OF.7}; the comparison with the coefficient
before that replacement divides by the same phase.
In particular the bounded logarithms and origins are related by
\[
 \tau_{77}(\varpi)=\tau_{65}(v)-\frac{2\nu k}{3}e_\xi,
 \qquad \sigma_{77}(\varpi)=\sigma_{65}(v),
\]
with inverse obtained by adding the displayed constant.
Thus \cref{iv:k65:eq:OR.29,iv:k65:eq:OR.30} give
\eqref{iv:k77:eq:OF.8} on the entire parameter cover.
The ordinary, Cartier, finite-root, annular and Cox arrows
and their reciprocal inverses in the supplying construction
carry this dictionary, including the three chronological
endpoint maps and their full cap squares.

For a basis matrix \(P\), change the characters by
\((Z,V)\mapsto(Z,V)^{P^{-1}}\) and the period generators by
the columns of \(P\). The inverse character map has exponent
matrix \(P\). The full multiplier matrix \(A=(A_{hk})\) becomes
\begin{equation}
 A^P_{ik}=\prod_{h,l}A_{hl}^{(P^{-1})_{ih}P_{lk}}.
 \label{iv:k77:eq:OF.9}
\end{equation}
The valuation matrix stays the identity, and every remaining
factor is a unit on the protected \(q\)-disc. Applying the same
character map to \(\tau,\sigma\) and every partial sheet product
preserves \eqref{iv:k77:eq:OF.8} and specifies each endpoint.

A cut multiplier \((f,\upsilon)\) acts on the two vertex charts by
\begin{equation}
 (a,b_1,c_1)\longmapsto((f\upsilon)^{-1}a,fb_1,\upsilon c_1),
 \qquad
 (u,v_1,w_1)\longmapsto(f\upsilon u,\upsilon^{-1}v_1,f^{-1}w_1).
 \label{iv:k77:eq:OF.10}
\end{equation}
Both products equal \(q\). In native order \((b_1,a,c_1)\),
the Cox lift is
\begin{equation}
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,fa_1,(f\upsilon)^{-1}c_0,\upsilon c_1).\label{iv:k77:eq:OF.11}
\end{equation}
The reciprocal multipliers give its inverse. The other native
orders use the corresponding coordinate permutation and the
constant normal interchange of \cref{night:P3K.71}.
Equation \eqref{iv:k77:eq:OF.8} holds on every Cox factor, so the endpoint
extends to both rulings. On the common exterior, the inverse
character map carries \eqref{iv:k77:eq:OF.9} back to the original source and
marked line. It therefore carries the ordinary-to-cap map of
\cref{night:P3K.76}, its \eqref{iv:k77:eq:OF.7} square, the fixed character and
the type-II chart.

\item\label{iv:k77:part:2} \textit{Fan maps and ordinary products.}
For a determinant-minus-one input, first swap columns. Put
\[
 J=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad J^3=1.
\]
The six matrices \(P,PJ,PJ^2,-P,-PJ,-PJ^2\) give identical
full fans. For columns \(v,w\), the first and second triangles
of \(PJ\) are those of \(P\) translated by \(-v,-2v\).
The triangles of \(-P\) are interchanged and translated by
\(-(v+w)\). Column swapping exchanges the named vertices.
The absolute-character identity extends over their identical
cone semigroup rings and commutes with \eqref{iv:k77:eq:OF.6}, \eqref{iv:k77:eq:OF.7} and the
finite-cap maps. This is a holomorphic family isomorphism
preserving the physical circle and complex orientation.

The star at the origin has rays \(\pm v,\pm w,\pm(v-w)\).
The physical cocharacter \(e_2\) either lies on a ray or inside
one of its six cones. In the first case, primitivity selects
\(T_n\). In the second, the ordered cone boundaries give the
unique representative with columns \((p,q_0),(-r,s_0)\),
where \(p,r>0\) and \(ps_0+rq_0=1\).
Right multiplication by \(Q_0^{-1}\) for \(r\ge p\), or by
\(Q_1^{-1}\) for \(p>r\), changes the positive pair to
\((p,r-p)\) or \((p-r,r)\). Its sum strictly decreases.
The determinant gives \(\gcd(p,r)=1\); equality \(p=r\)
therefore means \(p=r=1\), whose next matrix is \(T_n\).
Reversing the list gives the finite forward word. Every target
has weights \((r,p,-r-p)\), so all denominators in \eqref{iv:k77:eq:OF.3}
are nonzero.

The two other-ruling charts of a native star are
\begin{equation}
 (n_0/n_1,zn_1,n_1),\qquad(n_1/n_0,zn_0,n_0).\label{iv:k77:eq:OF.12}
\end{equation}
They preserve \(q=zn_0n_1\) and the rank-one matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\).
For the first selected curve the new characters are
\((ZV,V)\); for the second they are \((Z,ZV)\).
The second normal-coordinate interchange is carried by
\[
 S_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad0\le t\le1.
\]
Its constant eigenspaces have eigenvalues \(1,e^{\pi it}\),
so it is unitary, preserves the real normal orientation and
commutes with the scalar native transition. These are the
Cox maps of \cref{night:P3K.71} with the full periods and
endpoints \eqref{iv:k77:eq:OF.6}--\eqref{iv:k77:eq:OF.11}.
The common blowup and its two projections are those of
\cref{night:P3F.35}. Its integral decompositions add one
primitive free summand in degrees two and four; the exceptional
class has degree minus one on each contracted ruling.
The codimension-four complements and the simply connected
normal sphere and disc bundles preserve the fundamental group.
Thus each compact target is a simply connected integral homology
six-sphere, with the smooth sphere identification of that theorem.
The protected finite periodic chart quotient and unchanged
compact exterior give the holomorphic family on every fan.

On the double parameter cover the winding matrix is
\(2N\left(\begin{smallmatrix}0&0\\-1&2\end{smallmatrix}\right)\).
Extract these windings from the full period functions and let
\(f_{hk}\) be their based zero-winding logarithms. On a new basis,
\begin{equation}
 f^P_{ik}=\sum_{h,l}(P^{-1})_{ih}P_{lk}f_{hl}.\label{iv:k77:eq:OF.13}
\end{equation}
The normal contractions of \cref{night:P3K.55,night:P3K.64} are
\begin{equation}
 Q\longmapsto H_{2N}QH_{l_h-2N}.\label{iv:k77:eq:OF.14}
\end{equation}
Use the based smooth quaternion maps \(H_d\) from
\cref{night:P3K.55}. Here is the full local application of
its \hyperref[iv:k55:part:normal-products]{normal construction}
and \hyperref[iv:k55:part:local-traces]{trace calculation}.
Write \(A_{ij}=A^P_{ij}\) for the actual full coefficients
of \eqref{iv:k77:eq:OF.9}. The ordered normal matrices are
\[
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
 D_2=\operatorname{diag}(A_{22},A_{11}).
\]
Their based ratios \(D_{h,*}^{-1}D_h\) have first
winding \(l_h\) and total winding
\(\operatorname{tr}B=4N\), with the full \(B\) in
\eqref{iv:k77:eq:OF.2}. Thus the local coefficient
substitution is
\[
 (A,B_h,w_h,d_h)_{
 \text{quaternion construction}}
   =(H_{2N},H_{l_h-2N},\beta_h,\zeta_h),
 \qquad T_h^{-1}(Q)=H_{2N}^{-1}QH_{l_h-2N}^{-1}.
\]
For the index pair \((a_0,b_h)=(2N,l_h-2N)\), the
inverse on this actual even-left-index domain is
\(N=a_0/2\), \(l_h=a_0+b_h\); the two physical weights
are unchanged in both directions.
At the outer radial endpoint the two complex factors are
\(e^{il_h\theta}\) and \(e^{i(4N-l_h)\theta}\),
which are precisely the angular factors of these matrices.
Put \(f_{ij}=f^P_{ij}\) in this paragraph, and let
\(\chi\) be the supplying radial cutoff. Its full unit
operators and inverses are
\[
 \begin{aligned}
 \mathcal D_0&=\operatorname{diag}
   (e^{\chi(f_{22}-f_{21})},e^{\chi(f_{11}+f_{21})}),\\
 \mathcal D_1&=\operatorname{diag}
   (e^{\chi(f_{11}-f_{12})},e^{\chi(f_{12}+f_{22})}),\\
 \mathcal D_2&=\operatorname{diag}(e^{\chi f_{22}},e^{\chi f_{11}}),\\
 \mathcal K_h&=\mathcal D_hT_h,\qquad
 \mathcal K_h^{-1}=T_h^{-1}\mathcal D_h^{-1}.
 \end{aligned}
\]
The inverse diagonal operators negate every displayed
exponent. At the second vertex the full coordinate map is
\((u,v,w)\mapsto(u,A_{22}(q)v,A_{11}(q)w)\).
Writing \(\mathfrak q(q)=qA_{11}(q)A_{22}(q)\), its
inverse first recovers \(q=\mathfrak q^{-1}(uv'w')\)
and then divides \(v',w'\) by \(A_{22}(q),A_{11}(q)\).
The inverse germ exists on the common protected disc since
\(\mathfrak q'(0)=A_{11}(0)A_{22}(0)\ne0\).
Denote this vertex map by \(\mathcal V_\theta\); its
based comparison is \(\mathcal V_*^{-1}\mathcal V_\theta\),
with inverse \(\mathcal V_\theta^{-1}\mathcal V_*\).
These are the same ordered vertex and normal coordinates
as in the supplying construction, with these full coefficients.
For each original germ \(F\), the maps
\(R_\epsilon^{-1}FR_\epsilon\) and
\(R_\epsilon^{-1}F^{-1}R_\epsilon\), where
\(R_\epsilon(z,n)=(z,\epsilon n)\), have the supplying
smooth derivative limits. Its cutoff velocity flow and
backward flow carry all higher terms. Thus the original
source, physical line, stable derivative and both vertex
collars are included in the whole plumbing product.

The axis degrees in that calculation are now
\(-2N\) and \(l_h-2N\). The physical weights are exactly
\((w_h,d_h)=(\beta_h,\zeta_h)\), read from the unchanged
three ordered vertex characters. The same full orbit and
derivative operators and their inverses therefore give
\[
 I_h=2N\beta_h+\zeta_h(l_h-2N),\qquad
 W_h=2N\beta_h-\zeta_h(l_h-2N).
\]
For the tangent lift, the base and normal Spin endpoints
are both \((-1)^{\beta_h}\), so their product is one.
The actual positive meridian and relative-dual coordinate
maps are \(e_h\mapsto m_h\) and \(e_h\mapsto D_h^\vee\);
their inverse coordinates are the pairings with the dual
bases. They carry the supplying action trace to
\(\beta_jD_j^\vee-\beta_0D_0^\vee\), and its capped
orbit trace to \(I_jm_j-I_0m_0\). Consequently
\cref{iv:k55:eq:GF.19} is exactly the full integral system
\eqref{iv:k77:eq:OF.19}, with the \(I_h,W_h\) of
\eqref{iv:k77:eq:OF.2}.

For the native Hopf frame \(U\), the boundary map is
\begin{equation}
 q_H\longmapsto(UH_{2N}U^{-1})q_HH_{l_h-2N}.\label{iv:k77:eq:OF.15}
\end{equation}
For the left factor write
\(F_a(z,\theta)=U(z)H_a(s(|z|),\theta)U(z)^{-1}\),
with the supplying smooth radial function \(s(|z|)\).
The exact map \(c_a(z,\theta)=(z,a\theta)\) gives
\(F_a=F_1\circ c_a\). For \(a\ne0\) its circle degree
is \(a\), with local inverse branches
\(\theta=(\theta'+2\pi j)/a\); for \(a=0\) the factor
is constant. The full calculation in
\cref{iv:k55:eq:GF.12} gives \(\deg F_{-3}=-6\), hence
\(-3\deg F_1=-6\) in \(\mathbb Z\), so \(\deg F_1=2\).
Here \(a=2N\), giving left degree \(4N\). The right
factor has only radial and parameter variables and has third
degree zero. The same inverse-cylinder extension, with its
reciprocal map, has endpoint \(L^{-4N}\).
The native order of
\cref{night:P3K.76} is carried by \eqref{iv:k77:eq:OF.11}--\eqref{iv:k77:eq:OF.12} to each
selected star. The constant normal interchange preserves both
third degrees. The two native products at each step consequently
have the same pure-left ordinary comparison \(-4N\).

For the shorter endpoint, \eqref{iv:k77:eq:OF.8} identifies its degree-three
pullback on every Cox chart. On a cut with turn coordinate
\(0\le\theta\le1\), its comparison with the canonical seam is
the global physical-circle action with logarithm
\(-\nu m(\theta^2+\theta)e_\xi\), together with the bounded
unit logarithms vanishing at the endpoints, as in
\cref{night:P3K.76}. Applying \(P^{-1}\) carries this circle,
its cap extension and all normal jets through \eqref{iv:k77:eq:OF.9}.
The covering therefore multiplies the free relative invariants
and both characteristic integrals by three on these products.
This proves the use of \(N=k\) with the specified shorter endpoint.

\item\label{iv:k77:part:3} \textit{The seed and one prism step.}
The relative line and tangent maps of \cref{night:P3K.76} give
the physical seed pair \((2N-6N(n-1)^2,8N)\) and native pair
\((2N,-6N(n-1)^2)\). The doubled native pair is
\((4N,-12N(n-1)^2)\). The pure-left comparison gives ordinary
pair \((0,-12N(n-1)^2)\); its full prism equations give every
entry of \eqref{iv:k77:eq:OF.1}.

Let \((\mu_i,\rho_i)\) be the old selected star's single native
pair. Its doubled ordinary pair is \((2\mu_i-4N,2\rho_i)\), so
\begin{equation}
 a=4N-2\mu_i-2\rho_i,\qquad
 b=4N-2\mu_i+2\rho_i,\qquad \rho_i=(b-a)/4.\label{iv:k77:eq:OF.16}
\end{equation}
The four-weight Cox common-link map has quaternion expression
\((y,q_H)\mapsto(q_H^{-1}yq_H,q_H)\), with the complex-normal
reset and transported Hermitian metric of
\cref{night:P3K.55,night:P3K.62}. Its inverse is
\((y,q_H)\mapsto(q_Hyq_H^{-1},q_H)\).
The full common-link and reset maps are also displayed in
\cref{iv:k71:item:reconstruction} of \cref{night:P3K.71}; their native coordinate
dictionary here is \((m,n,s)_{71}=(\mu,\rho,s)\), with
inverse \((\mu,\rho,s)=(m,n,s)_{71}\).
The reset is the same involution in both directions.
The ordinary coordinates in this application are those of
\eqref{iv:k77:eq:OF.16}. Its relative action is
\begin{equation}
 (\mu,\rho,s)\longmapsto(\mu+2\rho,-\rho,s+\rho).\label{iv:k77:eq:OF.17}
\end{equation}
The full endpoints and native products are carried by parts~\ref{iv:k77:part:1}
and~\ref{iv:k77:part:2}. The new selected curve is \(C_2\); its ordinary comparison
gives
\begin{equation}
 V'_{22}=a,\qquad\delta'_2=2a-b,\qquad
 S'=S+(b-a)/4.\label{iv:k77:eq:OF.18}
\end{equation}
The complete target prism equations are
\begin{equation}
 \begin{gathered}
 V'(\beta_he_h-\beta_0e_0)=I_he_h-I_0e_0,\\
 \beta_h\delta'_h-\beta_0\delta'_0=W_h-W_0,
 \qquad h=1,2.
 \end{gathered}\label{iv:k77:eq:OF.19}
\end{equation}
The diagonal matrix \(\operatorname{diag}(I_h/\beta_h)\)
is a particular symmetric solution. Put \(z_h=1/\beta_h\).
The two vectors on the left span the kernel of \(z^t\).
A symmetric difference annihilating that plane has image in
its orthogonal line and is exactly \(Czz^t\). The derivative
equations give \(\delta'_h=(W_h+E)/\beta_h\).
The selected entries \eqref{iv:k77:eq:OF.18} determine \(C,E\) as in \eqref{iv:k77:eq:OF.3}.
This proves uniqueness over \(\mathbb Q\).

The constructed compact family, ordinary products and oriented
prisms supply integral invariants satisfying these equations.
They therefore equal the displayed unique solution. By \eqref{iv:k77:eq:OF.16}
the increment is the single native integer \(\rho_i\).
Induction along the finite word proves the algorithm and,
using the physical convention of \cref{night:P3K.68}, its
sphere class.

\item\label{iv:k77:part:4} \textit{The image of the return map.}
For \(P=\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\)
and the shorter \(k=1\) loop, the word is \((0,1)\) from
\(T_0\). The seed is \(-1\); the selected pairs
\((V_{ii},\delta_i)\) are \((12,-12)\) and \((72,-96)\).
The increments are \(-6,-42\), hence \(S=-49\), with
\begin{equation}
 V=\begin{pmatrix}472&300&-200\\300&184&-100\\-200&-100&72\end{pmatrix},
 \qquad\delta=(-592,-392,240)^t.\label{iv:k77:eq:OF.20}
\end{equation}
For each row of the following table, factor the displayed basis
by the decreasing subtraction in part~\ref{iv:k77:part:2} and solve \eqref{iv:k77:eq:OF.19}, with
\eqref{iv:k77:eq:OF.18}, at every target. The table records the resulting integer
path sum at \(N=1\). Quadruples list the matrix entries by rows.
\begin{center}\small
\begin{tabular}{clr@{\qquad}clr}
\toprule
Class & Basis & \(S\) & Class & Basis & \(S\)\\
\midrule
0 & \((1,0;1,1)\) & 0 & 14 & \((1,-5;0,1)\) & -266\\
1 & \((3,-7;-5,12)\) & -22315 & 15 & \((9,-5;-7,4)\) & -26921\\
2 & \((4,-5;-7,9)\) & -14306 & 16 & \((1,-2;-1,3)\) & -124\\
3 & \((1,-2;0,1)\) & -25 & 17 & \((4,-1;1,0)\) & -11\\
4 & \((3,-4;-2,3)\) & -1452 & 18 & \((3,-7;-2,5)\) & -6394\\
5 & \((2,-7;-1,4)\) & -3495 & 19 & \((1,0;-2,1)\) & -9\\
6 & \((3,-1;-5,2)\) & -638 & 20 & \((3,-2;-4,3)\) & -960\\
7 & \((2,-1;-1,1)\) & -49 & 21 & \((1,-1;0,1)\) & -7\\
8 & \((5,-2;-7,3)\) & -4164 & 22 & \((7,-3;-2,1)\) & -2638\\
9 & \((3,-2;-7,5)\) & -2259 & 23 & \((2,-1;-5,3)\) & -369\\
10 & \((1,-3;-1,4)\) & -382 & 24 & \((1,0;-1,1)\) & -4\\
11 & \((1,-2;-2,5)\) & -297 & 25 & \((4,-3;-5,4)\) & -3195\\
12 & \((1,0;-3,1)\) & -16 & 26 & \((3,-1;1,0)\) & -2\\
13 & \((7,-2;-3,1)\) & -2759 & 27 & \((1,0;0,1)\) & -1\\
\bottomrule
\end{tabular}
\end{center}

For each fixed \(P\), the seed and every term of \eqref{iv:k77:eq:OF.2} are
linear in \(N\), while the word and denominators depend only on
\(P\). Induction in \eqref{iv:k77:eq:OF.3} gives the integer identities
\begin{equation}
 V_N(P)=NV_1(P),\qquad\delta_N(P)=N\delta_1(P),\qquad
 S_N(P)=NS_1(P).\label{iv:k77:eq:OF.21}
\end{equation}
The table gives every residue at \(N=1\), so these identities
give exactly \(N\mathbb Z/28\mathbb Z\) for every positive
\(N\). The shorter and canonical loops have \(N=k\) and
\(N=3k\). Since \(3\cdot19\equiv1\pmod{28}\), both images
are \eqref{iv:k77:eq:OF.4}.

The ball-regluing map of \cref{night:P3F.24} identifies the
forward mapping torus with
\((S^1\times S^6)\#\Sigma_{\Phi_P}\) and the reverse one
with \((S^1\times S^6)\#(-\Sigma_{\Phi_P})\).
For both spin structures their Eells--Kuiper invariants are
respectively \(S/28\) and \(-S/28\) modulo \(\mathbb Z\).
Both invariants of the product are zero, which proves the
asserted obstruction for every nonzero class.

\item\label{iv:k77:part:5} \textit{Application to marked cap loops.}
Apply the cap-loop comparison of \cref{night:P3K.44}
to the shorter family in part~\ref{iv:k77:part:1}.
The fixed source, component line, norm, character, fan and
strict-contraction domain are the same. Its integer
notation and the notation here are related by
\[
 (n,N,p,v_c)\longmapsto(\nu,e,j_0,v_0)=(n,N,p,v_c),
 \qquad
 (\nu,e,j_0,v_0)\longmapsto(n,N,p,v_c)=(\nu,e,j_0,v_0).
\]
Here the first entry on the left is the primitive norm
of that theorem; the shear index in \(T_n\) remains
the fan parameter. The physical coordinate \(\xi\)
there is \(V\) here, with the identity as inverse.
For the rational coefficients the full dictionary is
\[
 R=J,\qquad \chi=\rho_J,\qquad
 g_0=c_*g_0^{(37)},\qquad
 c_*=\exp(-4\pi i\nu k/3).
\]
Its inverse uses \(J=R\), \(\rho_J=\chi\) and
\(g_0^{(37)}=c_*^{-1}g_0\). The identity
\(c_*^3=1\) preserves the cube equation. By
\hyperref[iv:k44:part:4]{the complete cap and closing comparison},
\eqref{iv:k77:eq:OF.7} is the endpoint-to-initial map
\(\widetilde C_r\), and its reciprocal
\[
 D_r=R^{2\nu}g_0^{-1}r^{-2\nu k}
\]
is the forward endpoint. The inverse evaluates the full
line coefficient at the recovered source point. These
maps include the constant physical factor and the fixed
finite character.

The root and mixed-cusp equations of that comparison,
under the displayed integer dictionary, are
\begin{equation}
 3v_0-j_0=\ell\nu/k.\label{iv:k77:eq:OF.22}
\end{equation}
The cap-loop theorem gives \(\ell=ek\), including the
signed endpoint \(D_v^{[e]}:Y_v\to Y_{v+e/3}\) and its
inverse \(D_{v+e/3}^{[-e]}\). Its original-line descent
and full annular square are the maps in
\hyperref[iv:k44:part:3]{the marked lift} and
\hyperref[iv:k44:part:4]{the varying-scalar comparison} of \cref{iv:correction:P3K.44}.

Use its interval maps \(I_t:X_t\to Y_t\), with
forward endpoints \(E_X:X_0\to X_1\) and
\(E_Y=D_v^{[e]}:Y_0\to Y_1\), and reference
transport \(P_Y:Y_0\to Y_1\). Put
\[
 \Omega=I_1E_XI_0^{-1}E_Y^{-1}:Y_1\longrightarrow Y_1,
 \qquad
 \Omega^{-1}=E_YI_0E_X^{-1}I_1^{-1}.
\]
Then the complete physical return square is
\begin{equation}
 I_1E_XI_0^{-1}=\Omega E_Y,\qquad
 I_0\bigl(E_X^{-1}I_1^{-1}P_YI_0\bigr)I_0^{-1}
                 =E_Y^{-1}\Omega^{-1}P_Y.\label{iv:k77:eq:OF.23}
\end{equation}
The inverse of its right-hand return is
\(P_Y^{-1}\Omega E_Y\). The prescribed collar maps
and reciprocal scalar gauge of
\hyperref[iv:k44:part:5]{the smooth comparison}
of \cref{iv:correction:P3K.44} apply with \(C=\Omega\); they carry every cap, fan
coefficient and normal map through the seam.
Thus the cap-loop return uses the integer
\(eS_k(P)\), with \(S_k(P)\) computed in
parts~\ref{iv:k77:part:1}--\ref{iv:k77:part:4}.
At the vertical basis \(T_n\), \eqref{iv:k77:eq:OF.1}
gives \(S_k(T_n)=-k(n-1)^2\). In particular
\(e=k=1\) gives class \(27\) at \(T_0\) and zero
at \(T_1\), with the stated complex orientation.
\end{enumerate}
\end{proof}

\subsection{Smooth-site clutches on the component source}\label{iv:sec:k78}

\begin{theorem}[Smooth-site clutches and physical returns]\hypertarget{tag-02VQ}{}\label{night:P3K.78}
\StatementRecord{night:P3K.78}{proved}{02VQ}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3F.33}, \SeriesRef{night:P3F.34}, \SeriesRef{iv:correction:P3K.44}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}}

Fix the OS49 source
\[
y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad G=(t^2,t^2),
\]
the Cartier line \(M=\mathcal O(G-O)\), suspension over
\(-3G\), type-II fibre at \(1\), selected component cusp
at infinity, and good \(IV^*\) cap at \(0\). Let the finite cap
have order \(m=3k>0\), clockwise root generator with invariant vector
\(n\ell_0+d\delta\), and a free action as in
\SeriesRef{night:P3F.33}, where
\(\ell_0=(1,-1,0,0)^t\). Fix any periodic index-one lattice-basis
fan \(P\), with these source, line, root and annular markings.

At finitely many fixed, marked, disjoint smooth-site discs, use
ordinary-to-disc translation clutches and their full line lifts
\begin{equation}
 \Phi_i(x,z_i)=x+\frac{\log z_i}{2\pi i}\Pi(z_i)\ell_i+u_i(z_i),
 \qquad \ell_i\in\Lambda=\mathbb Z^4.                 \label{iv:k78:eq:OCS.1}
\end{equation}
Here every vector is transported along its marked cut, and every
single-valued Lie term \(u_i\) includes its line component and
annular units. In the basis \((\gamma,u,w,\delta)\), put
\begin{equation}
 \psi=(1,0,0,0),\qquad
 \sigma=\sum_i\psi(\ell_i),\qquad D=n-m\sigma.        \label{iv:k78:eq:OCS.2}
\end{equation}

The complete integral extending-period groupoid has
\(H^2(\mathcal H)=\mathbb Z\oplus\mathbb Z/k\), with these data
represented by \((D,d\bmod k)\). The integral cochain
and holomorphic maps below identify the entire clutched
family, on the same fan and at the same scalar, with the one-cap
datum \((m,D,d)\). These maps intertwine the full finite group cochains and the
parameter-closing maps. Its fundamental group is
\(\mathbb Z/|D|\), with \(D=0\) interpreted as \(\mathbb Z\), and
its sphere members are exactly \(D=\pm1\).

For the canonical positive \(r\)-loop \(\lambda=r^m\) in this
sphere sector, the oriented physical return is \(S_m(P)\) of
\cref{night:P3K.77}. Transporting the shorter endpoint of
\cref{night:P3K.65} by the constructed family map gives the shorter
return \(S_k(P)\), with its full three-step norm.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The extending period sheaf.}\phantomsection\label{iv:k78:part:1}

Order the homology lattice as \((\gamma,u,w,\delta)\), and set
\(\psi=(1,0,0,0)\), \(\ell_0=(1,-1,0,0)^t\). The marked
homology matrices, obtained as inverse transposes of
\SeriesRef{os49:eq:cohomology-monodromy}, are
\begin{equation}
 A=\begin{pmatrix}1&0&0&0\\0&1&-1&0\\3&3&-2&0\\1&1&-1&1\end{pmatrix},
 \quad B=\begin{pmatrix}1&0&0&0\\0&0&1&0\\0&-1&1&0\\0&0&0&1\end{pmatrix},
 \quad C=\begin{pmatrix}1&0&0&0\\0&1&0&0\\-3&-2&1&0\\-1&-1&0&1\end{pmatrix}.
\label{iv:k78:eq:OCS.3}
\end{equation}
They satisfy \(ABC=1\), \(A^3=1\), and \(\psi A=\psi B=\psi C=\psi\).
The finite root atlas has the constant lattice \(\Lambda=\mathbb Z^4\)
and cyclic group of order \(m\) acting by \(A\), including its
ineffective subgroup on this linear lattice.

At the type-II disc the extending period stalk is
\(\ker(B-1)=\mathbb Z\gamma\oplus\mathbb Z\delta\). The source
translation direction is the additive direction there; its
elliptic periods have no nonzero invariant combination. The suspension
period and the physical period extend by the line-complement
quotient. At the selected cusp the full period valuation matrix has
determinant one. Its two logarithmic radial periods therefore have
no nonzero bounded combination; the two angular periods extend as
the logarithms of the source and physical torus actions.
The stalk is exactly
\(\ker(C-1)=\mathbb Zw\oplus\mathbb Z\delta\).
For \(v=v_\gamma\gamma+v_u u+v_w w+v_\delta\delta\),
the two stalk-coordinate maps are
\(v\mapsto(v_\gamma,v_\delta)\) and
\(v\mapsto(v_w,v_\delta)\), respectively, restricted to
their displayed kernels. Their inverses are
\((a,b)\mapsto a\gamma+b\delta\) and
\((a,b)\mapsto aw+b\delta\).
These are the kernel maps of \eqref{iv:k78:eq:OCS.3}, and match
the \hyperref[iv:k44:part:2]{mixed-cusp unit charts} in
\cref{night:P3K.44}. On each nonfinite disc the period sheaf
is the invariant extension \(j_*\Lambda\).

On a punctured disc the circle complex is
\(\Lambda\xrightarrow{d_M=M-I}\Lambda\). Put
\(Q_M=\Lambda/d_M\Lambda\), with quotient \(q_M\).
Using the same two slit sectors and the centre, the radial
restriction is the identity on this marked coinvariant term.
The section complex of the invariant extension is therefore
\[
 \Lambda\xrightarrow{d_M}\Lambda\xrightarrow{q_M}Q_M
 \qquad\text{in degrees }0,1,2.
\]
It is exact in degrees \(1\) and \(2\). In degree \(0\) its cycles are
\(\ker d_M\); inclusion of these cycles, with inverse
reading the same vector, gives the invariant stalk.
For the two matrices here the entire chain contraction can
also be written in the marked coordinates above:
\[
\begin{aligned}
 q_B(v)&=(v_\gamma,v_\delta),&
 p_B(v)&=v_\gamma\gamma+v_\delta\delta,\\
 h_{1,B}(v)&=-v_wu+(v_u-v_w)w,&
 h_{2,B}(a,b)&=a\gamma+b\delta,\\
 q_C(v)&=(v_\gamma,v_u),&p_C(v)&=v_ww+v_\delta\delta,\\
 h_{1,C}(v)&=(-v_w+2v_\delta)\gamma+(v_w-3v_\delta)u,\\
 h_{2,C}(a,b)&=a\gamma+bu.
\end{aligned}
\]
Here \(p_M\) projects to the invariant stalk and its
inclusion is the reverse map on that stalk. Put
\(h_1=h_{1,M}\), \(h_2=h_{2,M}\). Multiplying
the displayed matrices gives
\(h_1d_M=I-p_M\),
\(d_Mh_1+h_2q_M=I\) and \(q_Mh_2=I\).
These are the full homotopy identities. Thus all higher
disc cohomology is zero, integrally. At a smooth site
\(M=I\), the same complex has \(q_M=I\),
\(p_M=I\), \(h_1=0\), \(h_2=I\), proving the
same assertion for every original ordinary clutch disc.

Let \(\mathcal A\) be the sheaf of extending translations of the
compactified suspension, on the full root atlas and groupoid.
Let \(\mathcal V\) be its holomorphic Lie sheaf and \(\mathcal H\)
its period sheaf just described. The exact sequence is
\begin{equation}
 0\longrightarrow\mathcal H\longrightarrow\mathcal V
                  \xrightarrow{\exp}\mathcal A\longrightarrow0.
\label{iv:k78:eq:OCS.4}
\end{equation}
At the cusp this follows from the full integral reindexing and
bounded unit map in \eqref{iv:k44:eq:OC.7}--\eqref{iv:k44:eq:OC.8}; logarithms of those units give
the local Lie lift on every same fan. At II it is the source
and line lift. On the good root it is the quotient map
\(\operatorname{Lie}(X_z)\to
\operatorname{Lie}(X_z)/\Pi_z\Lambda=X_z\), with the
local holomorphic logarithm at the fixed origin as inverse
on a sufficiently small chart. Its kernel is exactly
\(\Pi_z\Lambda\). The full finite arrows and their
period discrepancies remain in this exponential sequence
on the root atlas and its groupoid.

The coarse terms of \(\mathcal V\) are \(\mathcal O\) and
\(\mathcal O(-1)\), as proved by the IV-star substitution
in \eqref{iv:k44:eq:OC.3}. The original source vector is \(z^{2k}\) times the
root vector and \(0\le2k<3k\). The source-frame map sends
\(h(t)\) to \(z^{2k}h(z^{3k})\) times that root vector;
its inverse divides the invariant coefficient by \(z^{2k}\)
and descends the resulting invariant function. These maps
identify the coarse extension with the original source Lie line. Its vector extension splits by the Laurent calculation
\(H^1(\mathcal O(1))=0\). Thus
\begin{equation}
                  H^1(\mathcal V)=H^2(\mathcal V)=0.
\label{iv:k78:eq:OCS.5}
\end{equation}
Finite averaging solves the complex vector-sheaf cochains.
The integral period group is computed by the full cyclic resolution
in the next paragraph.

\paragraph{The integral root-groupoid complex.}\phantomsection\label{iv:k78:part:2}

Remove the three special discs. Keep the positive based peripherals
of \SeriesRef{night:P3F.26}, in its integral-marking paragraph.
The base point is on \(t_-=(1-\sqrt{1-J})/2\) at \(J=1/2\).
The finite loops lift \(a_{\rm orb}\) and
\(b_{\rm orb}a_{\rm orb}b_{\rm orb}^{-1}\), respectively,
in its rightmost-first path notation; the second stem passes
above \(t=1/2\). The infinity loop is their inverse product.
Denote these same positive peripherals by \(a,b,c\), with
\(abc=1\). Their period-closing matrices are the unchanged
\(A,B,C\) in \eqref{iv:k78:eq:OCS.3}: they are the inverse
transposes of the full cohomology matrices in that source,
with the same integral source and Cartier marking.

Here is the exact comparison with the clockwise finite-root
action of \SeriesRef{night:P3F.33}, using the full punctured
overlap and its inverse in \SeriesRef{night:P3F.26}. Put
\(s=\log z/(2\pi i)\), \(\ell=n\ell_0+d\delta\), and let
\(z'=e^{-2\pi i/m}z\). If \(G_z\) is its full linear
Lie-cover map, then \(G_z\Pi_z=\Pi_{z'}A\), and the affine
arrow and cap-to-ordinary comparison are
\[
 g_z(\xi,z)=(G_z\xi+\Pi_{z'}\ell/m,z'),\qquad
 \mathcal H_z(\xi)=\xi+s\Pi_z\ell,
 \qquad \mathcal H_z^{-1}(x)=x-s\Pi_z\ell.
\]
Since \(A\ell=\ell\) and \(s'=s-1/m\), substitution gives
\(\mathcal H_{z'}g_z=G_z\mathcal H_z\), with inverse
\(g_z^{-1}\mathcal H_{z'}^{-1}=\mathcal H_z^{-1}G_z^{-1}\).
For the based normal-circle calculation fix its root point
\(z_0\), its logarithm \(s_0\), and put
\(\theta=m(s-s_0)\). Write \(\Pi_{z,\mathbb R}\) for the
real period isomorphism \(\mathbb R^4\to\operatorname{Lie}(X_z)\).
Use the full coordinate maps
\[
 v=\Pi_{z,\mathbb R}^{-1}(\xi+s_0\Pi_z\ell),\quad
 w=\Pi_{z,\mathbb R}^{-1}x,\qquad
 \xi=\Pi_zv-s_0\Pi_z\ell,\quad x=\Pi_zw.
\]
Along that circle \(s-s_0\) is real. The same collar is
\[
 (v,\theta)\longmapsto(w=v+\theta\ell/m,\theta),
 \qquad (w,\theta)\longmapsto(w-\theta\ell/m,\theta).
\]
It conjugates \((v,\theta)\mapsto(Av+\ell/m,\theta-1)\)
to \((w,\theta)\mapsto(Aw,\theta-1)\). Thus the positive
ordinary cut has roof relation \((w,1)\sim(Aw,0)\), exactly
the positive period matrix \(A\) above. Its closing chart
transition is \(g\). The based positive zero-section loop has
cap lift \(v=-\theta\ell/m\), or
\(\xi=-s\Pi_z\ell\); its endpoint at one turn is
\(g^{-1}(0,0)=(-\ell/m,1)\) in the displayed marked
coordinates. This also gives the meridian dictionary
\(\alpha_A=-\mu_A\) of
\SeriesRef{os49:eq:clockwise-normal-circle}.

The local cyclic cochain is evaluated on the closing transition
\(g\). Changing its lifted translation by \(a_A\in\Lambda\)
changes the norm by \(N_m a_A\) and its boundary restriction
by \(a_A\). Hence the cone relation has signs
\((N_m a_A,-a_A)\). This identifies the finite restriction
with the positive ordinary cut without reversing the based
loops, their order or their stems. The full period functions
in \(\Pi_z\) carry every source-line factor in these maps. A one-cochain
is \((p,q)\in\Lambda^2\); its three restrictions are
\begin{equation}
                    p,\qquad q,\qquad -C(p+Aq).
\label{iv:k78:eq:OCS.6}
\end{equation}
The finite root disc uses the full cyclic resolution, whose
differentials alternate \(A-1\) and
\(N_m=1+A+\cdots+A^{m-1}\). Each of the other discs has only
the invariant degree-zero term described above.

A total degree-two cocycle is
\((\eta,b_A,b_B,b_C)\), with \(\eta\in\Lambda^A\) and
\(b_A,b_B,b_C\in\Lambda\). The complete degree-one relations,
for \(p,q,a,r,s,t\in\Lambda\), are
\begin{equation}
 \begin{split}
 \eta&=N_m a,\\
 b_A&=p-a-(A-1)r,\\
 b_B&=q-(B-1)s,\\
 b_C&=-C(p+Aq)-(C-1)t.
 \end{split}                                           \label{iv:k78:eq:OCS.7}
\end{equation}
These are the Mayer--Vietoris cone maps of the displayed restrictions. In particular the finite group relation appears as
\(N_m a\).

With extra ordinary boundary loops take the presentation
\(a b c\mu_1\cdots\mu_r=1\), where each \(\mu_i\) has identity
linear action in its transported frame. If its pair-of-pants
one-cochain is \(p_i\), the third restriction in \eqref{iv:k78:eq:OCS.6} is
\(-C(p+Aq+\sum_i p_i)\), and its own restriction is \(p_i\).
Consequently \eqref{iv:k78:eq:OCS.8} gains exactly \(\sum_i b_i\). Eliminating
each \(p_i\) is an integral identity block and gives the addition
of its boundary cocycle \(b_i\). For the original ordinary-to-disc
map \eqref{iv:k78:eq:OCS.1}, the disc-to-ordinary transition
is its inverse, \(x_i\mapsto x_i-\log z_i\,\Pi\ell_i/(2\pi i)-u_i\).
A positive annular turn therefore gives \(b_i=-\ell_i\).
The full extending Lie term is single-valued and contributes zero
integral increment. Thus these identity blocks add
\(-\sum_i\ell_i\), with the same marked cut transports.

Eliminate \(p,q\) by the unimodular boundary-coordinate change
\begin{equation}
                 v_*=b_A+A b_B+C^{-1}b_C.
\label{iv:k78:eq:OCS.8}
\end{equation}
Its determinant on the three lattice blocks is \(\det C^{-1}=1\).
The remaining relation in that block is
\begin{equation}
 v_*=-a-(A-1)r-A(B-1)s-(1-C^{-1})t.                   \label{iv:k78:eq:OCS.9}
\end{equation}
The last three images generate precisely \(\ker\psi\), integrally.
Here is an explicit preimage table, with its three entries ordered
as the arguments of \((A-1),A(B-1),(1-C^{-1})\):
\begin{equation}
 \begin{array}{c|ccc}
 \text{target}&r&s&t\\\hline
 u&-u&w&0\\
 w&-w&-u-w&0\\
 \delta&2w&2(u+w)&-Cu.
 \end{array}                                           \label{iv:k78:eq:OCS.10}
\end{equation}
Substituting \eqref{iv:k78:eq:OCS.3} verifies every column. The row \(\psi\)
kills all three images. The preimage table therefore identifies
the quotient with the primitive lattice \(\mathbb Z\).

The invariant lattice of \(A\) is primitively generated by
\(\ell_0,\delta\), and the exact norm is
\begin{equation}
 N_3=\begin{pmatrix}3&0&0&0\\-3&0&0&0\\0&0&0&0\\0&0&-1&3\end{pmatrix},
 \qquad N_m=kN_3.
\label{iv:k78:eq:OCS.11}
\end{equation}
Writing \(c\) for the remaining ordinary base generator, the
entire reduced relation matrix in the basis
\((\ell_0,\delta,c)\) is consequently
\begin{equation}
 \begin{pmatrix}m&0&0&0\\0&0&-k&m\\-1&0&0&0\end{pmatrix}.
\label{iv:k78:eq:OCS.12}
\end{equation}
The first column gives \(c=m\ell_0\); the third gives
\(k\delta=0\), and the fourth is its multiple. Hence
\begin{equation}
 H^2(\mathcal H)=\mathbb Z\ell_0\oplus(\mathbb Z/k)\delta,
 \qquad
 (\eta=n\ell_0+d\delta,v_*)\longmapsto
                   (n+m\psi(v_*),d\bmod k).
\label{iv:k78:eq:OCS.13}
\end{equation}
The inverse is \((a,[b])\mapsto[(a\ell_0+b\delta,0)]\).
It is independent of the lift of \([b]\): the finite
cochain \(a_A=-w\) contributes \((k\delta,w)\), and
the preimage of \(w\) in \eqref{iv:k78:eq:OCS.10}
contributes \((0,-w)\). Their sum is \((k\delta,0)\).
The primitive quotient and the first column of
\eqref{iv:k78:eq:OCS.12} verify both composites.

Adding a smooth disc is the same cone calculation with identity
linear monodromy and no finite group. Its disc-to-ordinary boundary
cocycle is \(-\ell_i\), so its class under
\eqref{iv:k78:eq:OCS.13} is \(-m\psi(\ell_i)\ell_0\).
The original cap cocycle is \(n\ell_0+d\delta\), because its
lifted clockwise generator has \(m\)-th power that period.
Consequently, with the original \(\sigma=\sum_i\psi(\ell_i)\),
the full class is \((D,d\bmod k)\), where \(D=n-m\sigma\).
The map \eqref{iv:k78:eq:OCS.13} and its presentation keep all
delta components before taking the indicated quotient.

\paragraph{Signed meridians and the integral cochain.}\phantomsection\label{iv:k78:part:3}

Let \(\mu_j\) denote a complex-positive exterior meridian at
every boundary and put \(\alpha_j=-\mu_j\). The coordinate
map \(t\mapsto-t\) on each boundary circle has the same inverse.
Hold a point of the filled ordinary disc fixed. The inverse of
\eqref{iv:k78:eq:OCS.1} subtracts its full translation, so a
positive normal turn has ordinary fibre increment \(-\ell_i\).
Its positive filled loop is \(\mu_i-\ell_i\), and its clockwise
relation is
\begin{equation}
                         \alpha_i+\ell_i=0.
\label{iv:k78:eq:OCS.14}
\end{equation}
For the finite cap, the cap-to-ordinary collar adds
\(\log z\,\Pi\ell/(2\pi i)\), where
\(\ell=n\ell_0+d\delta\); its inverse subtracts that vector.
A positive normal circle gives \(m\mu_A+\ell\), and the
clockwise relation is \(m\alpha_A-\ell=0\), exactly
\SeriesRef{os49:eq:clockwise-normal-circle}.

The two nonfinite fillings kill their section meridians and
the primitive fibre kernel \(\ker\psi\). In the displayed
marking, explicit generators of that kernel are
\[
 u=(B-I)w,\qquad w=-(B-I)(u+w),\qquad
 \delta=2(B-I)(u+w)-(C-I)u.
\]
The matrices preserve \(\psi\), so the quotient map and inverse
are \([v]\mapsto\psi(v)\) and \(1\mapsto[\gamma]\).
The class \(\gamma\) commutes with every remaining peripheral,
because all the marked matrices preserve \(\psi\). Each
ordinary meridian is a multiple of \(\gamma\) after its
filling. Thus the remaining generators commute. Apply the
original positively ordered base relation after these
relations; taking its inverse gives
\(\alpha_A+\sum_i\alpha_i=0\), with both nonfinite
meridians already killed. The full remaining presentation is
\[
 m\alpha_A-n\gamma=0,\qquad
 \alpha_i+\psi(\ell_i)\gamma=0,\qquad
 \alpha_A+\sum_i\alpha_i=0.
\]
The boundary maps onto each local group through its affine and
fibre generators; van Kampen gives exactly this presentation.
Eliminate \(\alpha_i=-\psi(\ell_i)\gamma\), then
\(\alpha_A=\sigma\gamma\). Their inverse recovers every
displayed generator from \(\gamma\). The last relation is
\((n-m\sigma)\gamma=D\gamma=0\). Thus the full group and
mutually inverse maps are
\begin{equation}
 \pi_1(X)\xrightarrow{\ \sim\ }\mathbb Z/|D|,
 \quad [\gamma]\longmapsto1,\quad
 [\alpha_A]\longmapsto\sigma,\quad
 [\alpha_i]\longmapsto-\psi(\ell_i),
 \qquad 1\longmapsto[\gamma].
\label{iv:k78:eq:OCS.15}
\end{equation}
Here \(D=0\) gives \(\mathbb Z\). This computation preserves
every original ordinary clutch and the full finite norm; its
physical delta character is killed by the displayed primitive
fibre relations in this fundamental-group quotient.

For the redistribution cochain, put
\(L=\sum_i\ell_i\) after the marked transports and
\(\sigma=\psi(L)\). The difference from the one-cap reference
\((m,D,d)\) has reduced cocycle
\begin{equation}
                  (\eta,v_*)=(m\sigma\ell_0,-L).
\label{iv:k78:eq:OCS.16}
\end{equation}
Take the finite-root one-cochain \(a=\sigma\ell_0\) in
\eqref{iv:k78:eq:OCS.7}. Its contribution is
\((m\sigma\ell_0,-\sigma\ell_0)\).
Write \(L-\sigma\ell_0=c_u u+c_w w+c_\delta\delta\).
Use these three coefficients in the table
\eqref{iv:k78:eq:OCS.10}. Because the corresponding map in
\eqref{iv:k78:eq:OCS.9} has a minus sign, its value is
\(-(L-\sigma\ell_0)\), precisely the remaining vector.
The eliminated coordinates are recovered by
\[
 p=b_A+a+(A-I)r,\qquad q=b_B+(B-I)s,\qquad
 b_C=C(v_*-b_A-Ab_B).
\]
Substitution in \eqref{iv:k78:eq:OCS.7} verifies every boundary
coordinate; these are the inverse boundary-coordinate maps.
Thus \eqref{iv:k78:eq:OCS.16} is the coboundary of this integral total
one-cochain, including every component of every original vector.
The slit-sector identifications in \eqref{iv:k78:eq:OCS.6} are the parallel
transports along the marked cuts, so this is also a cochain on
the refined analytic atlas.

The finite action itself is included. Its two displayed affine
lifts differ by
\begin{equation}
 \frac{D-n}{m}\ell_0=-\sigma\ell_0,
\label{iv:k78:eq:OCS.17}
\end{equation}
an invariant integral period of the smooth root torus.
They induce exactly the same automorphism of that torus and the
same finite quotient. Their lifted norm and annular logarithm
differ by this one-cochain.
The delta coefficient is unchanged: \(N_m(\sigma\ell_0)\)
has zero delta component. The fixed finite character \(d\)
therefore remains the original one. Since \(D\equiv n\pmod m\),
the free-action criterion of \SeriesRef{night:P3F.33} holds for both displayed data.

The same change has the following source/line-cover expression. For
the commuting cap and suspension maps put
\begin{equation}
 B_r=r^mB_0,\qquad A_{n,d,r}=r^nA_{n,d,0},\qquad
 A_{D,d,r}=B_r^{-\sigma} A_{n,d,r},\qquad
 A_{n,d,r}=B_r^{\sigma} A_{D,d,r}.
\label{iv:k78:eq:OCS.17a}
\end{equation}
Then \((A_{D,d,r})^m=B_r^D\) and
\(\langle A_{D,d,r},B_r\rangle=\langle A_{n,d,r},B_r\rangle\).
The root coordinate is unchanged. In the root marking the
suspension period is the invariant \(\ell_0\); its full source
and line factors are those of \SeriesRef{night:P3F.29}.
Thus \eqref{iv:k78:eq:OCS.17a} gives exactly the invariant lattice change in
\eqref{iv:k78:eq:OCS.17}, with central line factor
\(B_0^{-\sigma}\) and scalar factor \(r^{-m\sigma}\).
The inverse has the reciprocal complete factors. The map on
the root quotient is the identity on representatives, with the
same inverse, because the two displayed pairs generate the same
group. The original scalar parameter and root coordinate are fixed. Its fixed delta character
commutes with these maps. Identity on this quotient is the
finite-cap map used in \eqref{iv:k78:eq:OCS.18}.

\paragraph{Holomorphic family maps and closing arrows.}\phantomsection\label{iv:k78:part:4}

Compare the original clutched family with the clockwise one-cap
datum \((m,D,d)\), where \(D=n-m\sigma\). Use the same
ordinary, II, cusp and root source-line models. On the root their
identification is identity on representatives under
\(A_D=B_r^{-\sigma}A_n\), with inverse
\(A_n=B_r^\sigma A_D\). The ordinary overlap vectors remain
the original \(\ell_i\); the disc-to-ordinary inverse
transitions have integral input \(-\sum_i\ell_i\) in
the positive marked cone of the preceding calculation.
Their local overlap differences are sections of
\(\mathcal A\). On simply connected atlas sectors choose the
holomorphic Lie lifts, including their source and line
coordinates. Their lattice-valued total two-cocycle is precisely
the one computed in the \hyperref[iv:k78:part:2]{integral complex}
and the \hyperref[iv:k78:part:3]{redistribution cochain}. Subtract the periods of the explicit
integral one-cochain in \eqref{iv:k78:eq:OCS.16}. The resulting Lie one-cochain
is closed on all ordinary overlaps and on the full cyclic
root groupoid.

Solve this closed cochain by \eqref{iv:k78:eq:OCS.5}. This is an analytic
operation: split the negative and nonnegative Laurent parts in
the two coarse summands \(\mathcal O\), \(\mathcal O(-1)\),
use the same Laurent splitting for their extension, and average
only the resulting complex vector cochains at the finite root.
On a refinement of the given discs, fixed Cauchy contours give
the identical solution. All source and line units in \eqref{iv:k78:eq:OCS.1}
are inputs to these integrals and are included.

Write the clutched and reference overlaps as
\(g^{\rm cl}_{ij}=t_{\theta_{ij}}g^{\rm ref}_{ij}\), with
linear Lie action \(L_{ij}\). The solved equation is
\(\theta_{ij}=s_i-L_{ij}s_j\). The local maps
\begin{equation}
 F_i=t_{-s_i},\qquad
                F_i g^{\rm cl}_{ij}=g^{\rm ref}_{ij}F_j
\label{iv:k78:eq:OCS.18}
\end{equation}
therefore glue on every overlap. Their inverses are
\(F_i^{-1}=t_{s_i}\). The equality follows by substitution:
\(-s_i+\theta_{ij}=-L_{ij}s_j\). The same substitution
for the cyclic group cochain proves the root-deck square,
including its full norm and finite character. On the cusp their exponentials are the full bounded
torus units after the exact period reindexing in \eqref{iv:k44:eq:OC.8}; those
units and their inverses extend on every cone of the same fan.
The source translation lifts to the degree-zero root line, and the
generic compact-elliptic commutation argument in
\hyperref[iv:k44:part:1]{the local-group construction} of
\cref{night:P3K.44} extends
that equality across the root. At II it uses the original reduced
line-complement quotient. Thus these are holomorphic maps
of the filled families and their lines, including their normal
collars.

For a varying scalar all of this is analytic on a small parameter
disc: the period matrix, source/line lifts and given overlap units
are analytic, and the Cauchy contours can be fixed. The integral
cochain in \hyperref[iv:k78:part:3]{the redistribution construction} is constant, including its finite group terms.
The original parameter cover is
\[
 p:\Delta_r^*\longrightarrow\Delta_\lambda^*,\qquad p(r)=r^m.
\]
At a full marked reference \(r_*\), with \(\lambda_*=r_*^m\),
its local inverse on a simply connected scalar disc is
\(\lambda\mapsto r_*\exp(\operatorname{Log}(\lambda/\lambda_*)/m)\),
where the logarithm is zero at \(\lambda_*\). Its other local
sheets multiply this inverse by \(e^{2\pi ij/m}\).
The family and these comparisons use the given \(r\)-cover,
retaining the original finite lift, changed lift, root deck
and all parameter-closing arrows in \eqref{iv:k78:eq:OCS.18}.
A positive \(r\)-loop has scalar winding \(m\).

The local parameter comparisons glue over an annulus as follows.
Their ratios are global extending translations. The \hyperref[iv:k44:part:3]{fixed-scalar endpoint proof} of
\cref{night:P3K.44} applies to every integral norm \(n\) here: the root commutator has \(m\)-fold value
\(B^{ma}\), and \(A^m=B^n\) and commutation with \(B\)
force \(a=0\). Its rational source/line lift is \(fU^j\);
the divisor of \(B_0^{-1}/U^3\) gives \(v_*=j/3\).
Thus \(j=3a\) and \(fU^{3a}=cB_0^{-a}\), which on the quotient
is the physical scalar \(c\lambda^a\). The global translation group is the physical \(\mathbb C^*\),
including every finite kernel. On each local source-line chart
the map from reference translations to clutched translations is
\(t_x\mapsto t_x\), with the same inverse. The overlap
translations commute, so these maps respect every overlap and
root arrow and identify the two translation sheaves.

The parameter Isom torsor is therefore a holomorphic
\(\mathbb C^*\) torsor. The associated line has the same
transition scalars: its nonzero coefficient \(z_\alpha\)
maps to \(z_\alpha F_\alpha\), and the inverse reads that
unique coefficient. Construct a smooth nonzero section
on a thin annulus. Take local holomorphic comparisons \(F_\alpha\),
with \(F_\alpha=c_{\alpha\beta}F_\beta\), and a smooth partition
of unity \(\rho_\beta\) on their parameter cover. The forms
\begin{equation}
 \mathfrak a_\alpha=
       \sum_\beta\rho_\beta\,d\log c_{\alpha\beta},
 \qquad
 \mathfrak a_\alpha-\mathfrak a_\gamma
                         =d\log c_{\alpha\gamma}
\label{iv:k78:eq:OCS.18a}
\end{equation}
define a connection on this torsor. Angular parallel transport
from one chosen point gives a nonzero comparison \(F^{\rm par}_\theta\),
with holonomy \(c\in\mathbb C^*\). Choose a logarithm of that
one scalar and a smooth lift \(\chi\) satisfying
\(\chi(\theta+1)=\chi(\theta)+1\), constant on the prescribed
parameter collars. Then
\(\exp(-\chi(\theta)\log c)F^{\rm par}_\theta\) is a smooth
periodic section, with all derivatives matched.

Extend it to a thin radial annulus by the explicit connection ODE.
In a local comparison frame its scalar coefficient satisfies
\begin{equation}
 \partial_\varrho z_\alpha
     =-\mathfrak a_\alpha(\partial_\varrho)z_\alpha,
 \qquad
 z_\alpha(\varrho,\theta)=z_\alpha(\varrho_0,\theta)
    \exp\left(-\int_{\varrho_0}^{\varrho}
           \mathfrak a_\alpha(\partial_s)\,ds\right).
\label{iv:k78:eq:OCS.18b}
\end{equation}
The transformation rule in \eqref{iv:k78:eq:OCS.18a} makes these solutions agree
under the original transition scalars. The connection and the
initial circle section are periodic, so the extended section is
periodic as well. It is nowhere zero and consists throughout of
family isomorphisms.
In the associated line write its induced antiholomorphic derivative
as \(\bar\partial s=\omega s\). Extend the coefficient of
\(\omega\) smoothly with compact support to a plane neighbourhood
and put
\begin{equation}
 u(r)=\frac1\pi\int\frac{\omega_{\bar w}(w)}{r-w}\,dA(w).
\label{iv:k78:eq:OCS.19}
\end{equation}
On the smaller annulus \(\bar\partial u=\omega\), so
\(e^{-u}s\) is a nonzero holomorphic section. Multiplication
by this scalar acts on all original line, toric and finite-cap
charts. It changes no finite character or annular lattice vector.
This proves a closed holomorphic family isomorphism on the parameter
annulus, intertwining the endpoint arrows.

The physical return can also be checked directly before this last
scalar adjustment. On the positive canonical parameter path
\(r(\tau)=r_0e^{2\pi i\tau}\), \(0\leq\tau\leq1\),
keep \(\lambda=r^m\). The cut logarithm of the full period
matrix obeys
\begin{equation}
             \Pi(v+1)-\Pi(v)=m\delta\psi,
                \qquad v=\log r/(2\pi i).
\label{iv:k78:eq:OCS.19a}
\end{equation}
Thus the change of the original ordinary-to-disc map
\eqref{iv:k78:eq:OCS.1} is
\(m\psi(\ell_i)\log(z_i)\delta/(2\pi i)\).
Its source and fixed delta components are unchanged. Its
ordinary forward-closing factor is
\(z_i^{-m\psi(\ell_i)}\). On the finite cap the full
cap-to-ordinary map adds \(\log z\,\Pi\ell/(2\pi i)\),
where \(t=z^m\) and \(\ell=n\ell_0+d\delta\).
Its change is \(n\log t\,\delta/(2\pi i)\), so its
ordinary forward factor is \(t^n\). With fixed clutch
units, the ordinary forward maps of the original family
and the one-cap family are therefore
\begin{equation}
 f_X(t)=t^n\prod_i(t-c_i)^{-m\psi(\ell_i)},
 \qquad f_Y(t)=t^D,\qquad D=n-m\sigma.
\label{iv:k78:eq:OCS.19b}
\end{equation}
Here multiplication means the physical-line scalar action.
Each inverse uses the reciprocal full factor.

The extensions to all filled charts are the following
composites. Write \(\mathcal H_j\) for the finite
cap-to-ordinary map on parameter end \(j=0,1\), and
\(\Phi_{i,j}\) for the original ordinary-to-disc map.
With \(E_{\rm ord}=f_X\), set
\[
 \begin{aligned}
 E_A&=\mathcal H_1^{-1}E_{\rm ord}\mathcal H_0,
 &E_A^{-1}&=\mathcal H_0^{-1}E_{\rm ord}^{-1}\mathcal H_1,\\
 E_i&=\Phi_{i,1}E_{\rm ord}\Phi_{i,0}^{-1},
 &E_i^{-1}&=\Phi_{i,0}E_{\rm ord}^{-1}\Phi_{i,1}^{-1}.
 \end{aligned}
\]
The first factor in the finite chart is
\(t^{-n}f_X=\prod_i(t-c_i)^{-m\psi(\ell_i)}\),
a nonzero unit there. At the ith ordinary site the factor
\(z_i^{m\psi(\ell_i)}\) cancels its displayed pole or
zero. Every other full unit remains in these composites.
Their reverse composites give the identity and their
overlap squares are the displayed definitions. The finite
unit is a physical scalar, so it commutes with the full
root generator and its fixed character. A parameter-dependent
extending Lie term is included in \(\Phi_{i,j}\) itself;
its difference is an extending translation with the negative
difference in the inverse. Thus the same composites give
the full prescribed closing arrows in that case.

At infinity, with \(q=t^{-1}\), the full fixed-unit factor is
\[
 f_X=q^{-D}U_X(q),\qquad
 U_X(q)=\prod_i(1-c_iq)^{-m\psi(\ell_i)}.
\]
The unit \(U_X\), its reciprocal and all other extending
source-line units enter the bounded toric maps. The exact
period reindexing and its inverse are those of
\cref{night:P3K.76}, with the following signed supplier
dictionary. In the sphere sector the clockwise one-cap
datum \((m,D,d)\) maps to the positive-root datum
\[
 (m,\nu,d_+)=(m,-D,-d),\qquad
 (m,D,d)=(m,-\nu,-d_+).
\]
Its positive affine generator is the inverse of the
clockwise generator, including the scalar and line factors;
its linear action is \(A^{-1}\). Identity on quotient
representatives, with identity inverse, is the comparison
of the two generated groups. Its ordinary-to-cap arrow is
\[
 x\longmapsto x+\frac{\log z}{2\pi i}
                 \Pi_z(\nu\ell_0+d_+\delta)
       =\mathcal H^{-1}(x),
\]
and its inverse is \(\mathcal H\). These are precisely
the full arrows of \eqref{iv:k65:eq:OR.5} and
\eqref{iv:k76:eq:BW.15}. The original scalar, root coordinate,
source and Cartier marking, physical circle and positive
parameter path are fixed. In particular their forward
factor \(q^\nu=q^{-D}\) agrees with \(f_Y\).

Let \(F_\tau:X_\tau\to Y_\tau\) be the interval
comparison already constructed, with all its source-line
and root maps. Let \(E_X:X_0\to X_1\) and
\(E_Y:Y_0\to Y_1\) be the full forward endpoints above,
and \(P_Y:Y_0\to Y_1\) smooth parallel transport.
Their common marked parameter lattice deck is
\eqref{iv:k78:eq:OCS.19a}. Hence
\[
 \Omega=F_1E_XF_0^{-1}E_Y^{-1}:Y_1\longrightarrow Y_1
\]
is an extending translation with identity lattice part.
The full translation calculation preceding
\eqref{iv:k78:eq:OCS.18a} identifies it with a physical
scalar, including the finite root kernel. The typed
endpoint equations are
\begin{equation}
 F_1E_XF_0^{-1}=\Omega E_Y,\qquad
 F_0\bigl(E_X^{-1}F_1^{-1}P_YF_0\bigr)F_0^{-1}
                       =E_Y^{-1}\Omega^{-1}P_Y.
\label{iv:k78:eq:OCS.19c}
\end{equation}
For a logarithm \(L_\Omega\) of this scalar,
\(\exp(-uL_\Omega)\), \(0\leq u\leq1\), is the
extending scalar isotopy from the identity to
\(\Omega^{-1}\). It commutes with the source-line and
finite arrows and preserves their complex orientations.
Thus the return is conjugate up to this isotopy to the
canonical positive \(r\)-return of
\cref{night:P3K.76}, with \(\nu=-D\) and \(d_+=-d\).
For both signs it has class \(S_m(P)\) of
\cref{night:P3K.77}.

For the shorter endpoint use the closed family comparison
of \eqref{iv:k78:eq:OCS.19}. In the same signed supplier
marking, the complete arrow of \cref{night:P3K.65}, as
written with its root and cap inverses in
\cref{iv:k34:part:shorter-endpoint} of \cref{iv:correction:P3K.34}, is
\[
 C^Y_r=r^{-2Dk}g_0o^{2D}:Y_{\zeta_3r}\longrightarrow Y_r,
 \qquad (C^Y_r)^{-1}=o^{-2D}g_0^{-1}r^{2Dk},
 \qquad
 g_0^3=t^{-D}(B_0^{-1}o^{-3})^{2D}.
\]
Here \(o\) is the complete \(+G\) Cartier-line arrow
there; its constant root is the reference-matched root in
\eqref{iv:k34:eq:shorter-root}, with \(\nu=-D\).
Set
\begin{equation}
 C^X_r=F_r^{-1}C^Y_rF_{\zeta_3r},\qquad
 (C^X_r)^{-1}=F_{\zeta_3r}^{-1}(C^Y_r)^{-1}F_r.
\label{iv:k78:eq:OCS.19d}
\end{equation}
All intermediate domains are retained. On the three lifted
parameter intervals, write \(r_j=\zeta_3^jr\), with
\(r_3\) on the next logarithmic sheet. Then
\[
 C^X_{r_0}C^X_{r_1}C^X_{r_2}
 =F_{r_0}^{-1}
   (C^Y_{r_0}C^Y_{r_1}C^Y_{r_2})F_{r_3}.
\]
By \eqref{iv:k34:eq:shorter-cube} the middle source-line
product is \(t^{-D}B_\lambda^{-2D}\), whose quotient
map is \(E_Y^{-1}\). The closed comparison gives
\(F_{r_3}E_X=E_YF_{r_0}\), so the displayed quotient
product is exactly \(E_X^{-1}\). The individual cap
squares are conjugated by the same \(F_{r_j}\); their
inverses reverse the composites. The three interval maps
and their inverse sheet maps in
\cref{iv:k34:part:shorter-cover} are therefore carried
to the original family, with all line and normal collars.
They fix the physical circle and positive parameter
orientation. Thus the shorter family is isomorphic to
the supplier's shorter family and has return \(S_k(P)\)
by \cref{night:P3K.77}.

\paragraph{Topology.}\phantomsection\label{iv:k78:part:5}

The maps \eqref{iv:k78:eq:OCS.18}--\eqref{iv:k78:eq:OCS.19}
identify the original family with the clockwise one-cap
family \((m,D,d)\), at the same scalar and on the same fan.
All original annular integers and units remain in the
explicit comparison and its inverse. Applying
\SeriesRef{night:P3F.34} to that datum gives its complete
integral homology. Its finite torsion factor is unchanged:
\[
 \gcd(m,D,3d)=\gcd(m,n-m\sigma,3d)=\gcd(m,n,3d).
\]
Together with \eqref{iv:k78:eq:OCS.15}, this proves that
the sphere members are exactly \(D=\pm1\). For those
members the exact positive-root supplier datum is
\((m,-D,-d)\), with the quotient and collar maps already
displayed. This carries the full physical return and
shorter endpoint for every original character and fan.

\end{proof}

\subsection{Automorphisms of the component family}\label{iv:sec:k79}

\begin{theorem}[Holomorphic automorphisms and scalar winding]\hypertarget{tag-02VR}{}\label{night:P3K.79}
\StatementRecord{night:P3K.79}{proved}{02VR}{\SeriesRef{night:P3F.28}, \SeriesRef{night:P3F.29}, \SeriesRef{iv:correction:P3K.37}, \SeriesRef{iv:correction:P3K.44}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.78}}
Fix an OS49 sphere member \(X\) of
\cref{night:P3K.76,night:P3K.77,night:P3K.78}, with its scalar
in the common strict contraction range, component Cartier line,
finite cap of order \(m=3k\), \(k\in\mathbb Z_{>0}\), and
periodic index-one lattice-basis fan \(P\). Keep the full finite
root cochain, every line character, the marked annular maps, and
all fixed smooth-site order-one clutches. In the marking of
\cref{night:P3K.78}, its sphere datum is
\[
 D=n-m\sum_i\psi(\ell_i)=\pm1.
\]
Its holomorphic automorphism group is the faithful physical
\(\mathbb C^*\) action. Every holomorphic automorphism induces
the identity on the base and on the homology of the generic torus.

For a prescribed scalar path on this fixed source, allow the
marked affine cap and line variations constructed in
\cref{night:P3K.44} and the fixed smooth-site clutches of
\cref{night:P3K.78}. The scalar windings admitting a holomorphic
endpoint are exactly \(L=Nk\), \(N\in\mathbb Z\). The canonical
endpoint and its powers realize every such winding, and all
holomorphic endpoints for the same path have oriented physical
return
\[
                         N S_k(P)\in\mathbb Z/28,
\]
where \(S_k(P)\) is the shorter-loop return of
\cref{night:P3K.77}. The minimum positive scalar winding is \(k\).
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The intrinsic base and its marked values.}\phantomsection\label{iv:k79:part:1}
Let \(\pi:X\to\mathbb P^1\) be the torus fibration. Its
generic smooth fibre \(Y\) is a compact complex two-torus, with
a flat K\"ahler form \(\omega\). Since \(X\) is diffeomorphic
to \(S^6\), one has \(H^2(X;\mathbb Z)=0\). A horizontal
component of an effective divisor \(E\) would restrict to a
nonzero effective divisor \(E_Y\) on a generic smooth fibre.
The line \(\mathcal O_X(E)\) has zero first Chern class, whereas
\begin{equation}
 \int_Y c_1\bigl(\mathcal O_Y(E_Y)\bigr)\wedge\omega
                 =\int_{E_Y}\omega>0.\label{iv:k79:eq:FA.1}
\end{equation}
The equality is the divisor fundamental-class pairing, including
the multiplicities. Its last term is positive on every nonzero
effective complex curve. Thus every effective divisor is vertical.

The polar divisor of a meromorphic function on \(X\) is
therefore vertical. On a generic compact connected fibre \(Y\),
removal of the remaining codimension-two singularities makes its
restriction holomorphic, and hence constant. Over a regular base
disc, composition with a local holomorphic section of \(\pi\)
gives its meromorphic descent; fibre constancy proves the pullback
identity there.
At a special value choose a generic smooth point of a reduced
fibre component outside the function's indeterminacy, and a
transverse analytic disc. In a coordinate \(b\) on that disc,
the local base coordinate is \(b^r\) times a holomorphic unit.
Multiplying \(b\) by an extending \(r\)-th root of that unit
is a local biholomorphic coordinate change and makes the base map
exactly \(b^r\). The pulled-back meromorphic function has a
convergent Laurent expansion with finite principal part. Constancy
on the generic fibres makes this expansion invariant under
\(b\mapsto e^{2\pi i/r}b\), so every occurring exponent is
divisible by \(r\). Substitution of the base coordinate for
\(b^r\) gives its meromorphic extension across the special value.
The descended function is therefore meromorphic on
\(\mathbb P^1\), hence rational. Conversely, rational functions
pull back by \(\pi\). The resulting field isomorphism is
\begin{equation}
 \pi^*:\mathbb C(t)\xrightarrow{\ \sim\ }\mathbb C(X),
                  \qquad f\longmapsto f\circ\pi.
 \label{iv:k79:eq:field-pullback}
\end{equation}
A biholomorphism \(F\) of \(X\) consequently induces a
M\"obius transformation \(H\) of \(\mathbb P^1\), with
\(\pi F=H\pi\). This equation holds on regular fibres and
then on the whole space by continuation.

Write \(T_0,T_1,T_\infty\) for the three matrices of
\eqref{iv:k78:eq:OCS.3}, in that order. Their characteristic
polynomials are
\begin{equation}
 \begin{aligned}
 \det(\chi I-T_0)&=(\chi-1)^2(\chi^2+\chi+1),\\
 \det(\chi I-T_1)&=(\chi-1)^2(\chi^2-\chi+1),\\
 \det(\chi I-T_\infty)&=(\chi-1)^4,\qquad T_\infty\ne I.
 \end{aligned}\label{iv:k79:eq:FA.2}
\end{equation}
The finite root has effective linear monodromy \(T_0\) of
order three at every \(m=3k\); its ineffective subgroup remains
in the affine groupoid. Every added smooth order-one clutch has
identity linear monodromy. A holomorphic base map takes a positive
local loop to a positive local loop. These conjugacy invariants
therefore make \(H\) fix \(0,1,\infty\) separately, so
\(H=\mathrm{id}\).

\paragraph{The integral linear centralizer.}\phantomsection\label{iv:k79:part:2}
A holomorphic map between compact complex tori lifts to their
universal covers. The entries of its derivative are periodic and
descend to holomorphic functions on a compact torus, so they are
constant. Every fibre map is therefore affine. Its integral
homology matrix \(R\) is locally constant over the regular base
and commutes with \(T_0,T_1,T_\infty\).

Commutation with \(T_1\) gives the complete block form
\[
 R=\begin{pmatrix}
 \alpha&0&0&\beta\\0&\mu&\nu&0\\0&-\nu&\mu+\nu&0\\
 \rho&0&0&\sigma
 \end{pmatrix}.
\]
Substitution in \(RT_0=T_0R\) gives \(\beta=\nu=0\) and
\(\alpha=\mu=\sigma\). The full rational centralizer, with
its integral lattice, is consequently
\begin{equation}
 R=\alpha I+\rho\,\delta\psi,\qquad
       \delta\psi=E_{41},\qquad \det R=\alpha^4.
 \label{iv:k79:eq:FA.3}
\end{equation}
For an integral automorphism, \(\alpha=\epsilon\in\{+1,-1\}\)
and \(\rho\in\mathbb Z\). Its real linear map on a smooth
torus is complex linear, and so is its difference from
\(\epsilon I\). A nonzero \(\rho\) would make that difference
have real rank one by \eqref{iv:k79:eq:FA.3}, whereas a nonzero
complex-linear map has even positive real rank. Hence \(\rho=0\),
and the linear part of every holomorphic automorphism is
\(+I\) or \(-I\).

\paragraph{Local inversion and the affine obstruction.}\phantomsection\label{iv:k79:part:3}
Use the local origins and rigidified line coordinates of the
groupoid in \cref{night:P3K.78}. On a regular source chart the
degree-zero line has constant factors of automorphy. In the
additive-source, multiplicative-line cover its group inverse is
\((\zeta,V)\mapsto(-\zeta,V^{-1})\). A source-translation
line lift has the form \((\zeta,V)\mapsto(\zeta+s,cV)\):
its ratio with the flat lift is holomorphic on the compact
elliptic curve, hence constant. These are translations of the
same commutative extension. Inversion conjugates the full
suspension \(B\), including its scalar, to \(B^{-1}\), and
therefore induces inversion on the compact torus quotient with
the chosen origin.

At the retained type-II fibre, write
\(i(x,y,t)=(x,-y,t)\). Let \(e\) be the canonical meromorphic
frame of \(M=\mathcal O(G-O)\), with divisor \(G-O\).
On the ordinary source charts, including the type-II disc and
excluding the finite \(IV^*\) cap and the selected cusp, the
Cartier pairing is
\begin{equation}
 \varphi=x-t^2,\qquad \operatorname{div}(\varphi)=G+(-G)-2O,
 \qquad M\otimes i^*M\longrightarrow\mathcal O,
          \quad e\otimes i^*e\longmapsto\varphi.
 \label{iv:k79:eq:FA.4}
\end{equation}
The nonzero-vector inverse is
\begin{equation}
 (p,V e(p))\longmapsto
       \left(i(p),\frac{i^*e(p)}{\varphi(p)V}\right).
 \label{iv:k79:eq:FA.5}
\end{equation}
The divisors in \eqref{iv:k79:eq:FA.4} cancel the frame poles
and zeros, so this is a map of their nonzero-vector spaces. Its square is
the identity because \(\varphi\circ i=\varphi\). At \(t=1\)
the cusp has \(x=y=0\) and \(\varphi=-1\), so the map and
its inverse extend there.

In the source parameter \(\tau=-x/y\) at \(O\), the regular
frame is \(\tau e\). Since \(\tau(i(p))=-\tau(p)\) and
\(\tau^2\varphi\) tends to one, the pairing
\eqref{iv:k79:eq:FA.4} has value \(-1\) on that frame at
\(O\). An origin vector with nonvanishing holomorphic
coefficient \(v_i(q)\) is sent
by \eqref{iv:k79:eq:FA.5} to \(-1/v_i(q)\). Compose with
the extending physical scalar \(-v_i(q)^2\). The resulting
map \(I_i\) fixes the chosen origin and is its group inverse.
For \(v_i=1\) the scalar is \(-1\). These extending units
are carried through every line and overlap map.

On the good root use
\(t=z^{3k},\ x=z^{4k}\xi,\ y=z^{6k}\eta\).
The common-resolution line isomorphism of
\SeriesRef{night:P3F.28} has the divisor correction
\(V_{G'}-V_{O'}\); its monomial frames and their reciprocals
give the two line maps. Pull this construction back by
\(z\mapsto z^k\), the degree-\(k\) root map of
\SeriesRef{night:P3F.29}. Its composite with the cubic base map
is \(t=z^{3k}\). The target
line is \(\mathcal O(G'-O')\), with
\(G'=(z^{2k},1)\). The original clockwise character is
\(e^{2\pi id/m}\). In the positive-root construction of
\cref{night:P3K.65} its datum is \((-n,-d)\): the full
affine generator is the inverse, and identity on quotient
representatives, with identity inverse, carries the two
root models. The positive ordinary-to-cap map is the inverse
of the original cap-to-ordinary map, as displayed in
\cref{night:P3K.78}.
Under these coordinate and line maps, the Cartier function is
\(\varphi=z^{4k}\vartheta\), where the pairing on the target
root line is
\begin{equation}
                        \vartheta=\xi-z^{2k}.
 \label{iv:k79:eq:FA.6}
\end{equation}
The regular-frame calculation at \(O'\) gives the same
factor \(-v_i(z)^2\) for its root origin. This constructs the
origin-fixing inverse on the smooth root family. The finite line
characters remain in its affine deck action, and the finite
square below records the conjugation by inversion. The
base-preserving map \(F\) lifts through the fibre product with
\(z^m=t\) and its normalization. This lift fixes \(z\) and
has linear part \(\epsilon I\) on the root torus.

At the selected cusp use the complete periods of
\eqref{iv:k44:eq:OC.5}, with all their coefficient functions.
On the toric covering put
\begin{equation}
                 I_c(Z,V,q)=(Z^{-1},V^{-1},q).
 \label{iv:k79:eq:FA.7}
\end{equation}
It conjugates each full \(h\) and \(B\) period to its
inverse. On the fan lattice it is
\((\varpi,\kappa)\mapsto(-\varpi,\kappa)\), where
\(\kappa\) is the height. For a lattice basis \(u,w\),
the negative of \(\{0,u,w\}\), translated by \(u+w\), is
\(\{u,w,u+w\}\); the same operation takes the second triangle
to the first. Thus inversion preserves the infinite periodic
fan and every full period map. It extends on every toric chart,
including the non-semifree fans. At each additional smooth
clutch disc use the regular local inverse with its given origin.

Suppose that \(F\) has linear part \(-I\). Composing its
local lifts with these inversions gives identity-linear maps,
whose values at the chosen origins are extending translations
\(s_i\). At type II and on the good root, their line maps
extend by \eqref{iv:k79:eq:FA.4}--\eqref{iv:k79:eq:FA.6}
and the Hom evaluation in
\hyperref[iv:k44:part:1]{the local-group construction} of
\cref{night:P3K.44}. At the cusp, reindex the image of the
open central torus by the full \(h,B\) periods using
\eqref{iv:k44:eq:OC.8}. Evaluation of the map and its inverse
then gives the bounded units of \eqref{iv:k44:eq:OC.7}.
Those units extend on every cone. Hence the \(s_i\) are sections
of the translation sheaf \(\mathcal A\) in
\eqref{iv:k78:eq:OCS.4}, including the line and normal collars.

Write \(t_s\) for translation by \(s\). In the overlap
convention of \eqref{iv:k78:eq:OCS.18}, put
\[
        g_{ij}=t_{\theta_{ij}}\circ J_{ij},\qquad
        F_i=t_{s_i}\circ(-I),
\]
where \(J_{ij}\) is the linear transition. The equality
\(F_i g_{ij}=g_{ij}F_j\) is exactly
\begin{equation}
                  s_i-J_{ij}s_j=2\theta_{ij}.
 \label{iv:k79:eq:FA.8}
\end{equation}
Let \(Q\) be the generator of the order-\(m\) root deck group.
Its affine arrow from \(z\) to \(Qz\) is
\(A_z=t_{\theta_Q(z)}\circ J_Q(z)\). Its square with \(F\)
gives
\begin{equation}
                  s_{Qz}-J_Q(z)s_z=2\theta_Q(z).
 \label{iv:k79:eq:FA.9}
\end{equation}
This square includes the entire cyclic group of order \(m\)
and every central line character. All iterates of
\eqref{iv:k79:eq:FA.9} retain the original \(m\)-th norm,
including the ineffective subgroup. Equations
\eqref{iv:k79:eq:FA.8}--\eqref{iv:k79:eq:FA.9} say that twice
the full translation cocycle is the coboundary of the extending
sections. The exponential sequence \eqref{iv:k78:eq:OCS.4}
and its integral class map \eqref{iv:k78:eq:OCS.13} give
\begin{equation}
       2(D,d\bmod k)=0\quad\text{in }\mathbb Z\oplus\mathbb Z/k.
 \label{iv:k79:eq:FA.10}
\end{equation}
Its free component \(2D\) is nonzero because \(D=\pm1\).
Thus the linear part is \(+I\).

\paragraph{The automorphism group and endpoint ratios.}\phantomsection\label{iv:k79:part:4}
Every automorphism is base preserving and identity linear. Apply
the \hyperref[iv:k44:part:2]{cusp maps} and
\hyperref[iv:k44:part:3]{rational endpoint calculation} of
\cref{night:P3K.44}, transported by the family maps of
\cref{night:P3K.78} at the additional smooth sites. The rational
lift is \(f(t)U^j\). Equations
\eqref{iv:k44:eq:OC.13}--\eqref{iv:k44:eq:OC.14} give
\(j=3a\) and \(fU^j=cB_0^{-a}\). On the quotient by
\(B_\lambda=\lambda B_0\), this is multiplication by
\(c\lambda^a\). Conversely, every physical nonzero scalar
extends through the root and toric charts. The action is
faithful: equality with a suspension power forces the source
translation by that multiple of \(-3G\) to vanish; the
non-torsion source generator then makes the power zero and the
scalar one. Therefore
\begin{equation}
          \operatorname{Aut}_{\rm hol}(X)=\mathbb C^*_{\rm physical}.
 \label{iv:k79:eq:FA.11}
\end{equation}
A chosen logarithm of a scalar \(c\) gives the isotopy by
multiplication by \(\exp(s\log c)\), \(0\le s\le1\), on
the whole complex model, its finite caps and its normal collars.

For two holomorphic endpoints \(\Phi,\Psi:X_0\to X_1\) of
the same fixed path, their ratio
\(\Omega=\Phi\Psi^{-1}:X_1\to X_1\) is such a scalar.
The equation \(\Phi^{-1}=\Psi^{-1}\Omega^{-1}\) and its
scalar isotopy identify their inverse-endpoint physical returns
up to isotopy. They have the same oriented clutched-sphere class.

\paragraph{Scalar winding and the canonical endpoints.}\phantomsection\label{iv:k79:part:5}
Consider the prescribed fixed-source cap and line path, with
the fixed smooth-site data and \(D=\pm1\). Let its scalar
winding be \(L\), and let a holomorphic endpoint between its
two models be given. On the ordinary source complement both
endpoints have the same scalar \(\lambda\) and the same
quotient by \(B_\lambda\). Use this source and line-cover
marking to compare the compact tori. The argument in
\hyperref[iv:k79:part:1]{the first part} makes the endpoint
identity on the base. Its integral matrix commutes with
\(T_0,T_1,T_\infty\), so
\hyperref[iv:k79:part:2]{the centralizer calculation} gives
linear part \(+I\) or \(-I\).

Analytic continuation of a period logarithm along the scalar
path gives
\begin{equation}
                         S_L=I+L\delta\psi.
 \label{iv:k79:eq:FA.12}
\end{equation}
This preserves \(\psi\) and takes \(\ell_0\) to
\(\ell_0+L\delta\). Hence every finite norm vector and every
transported ordinary vector retains its free coordinate in
\eqref{iv:k78:eq:OCS.13}. The full groupoid class at each
endpoint has free coordinate \(D\), with its own delta
coordinate and finite characters.

A linear \(-I\) endpoint would give the affine square
\begin{equation}
       s_i-J_{ij}s_j=\theta^{\rm end}_{ij}
                              +\theta^{\rm start}_{ij},
 \label{iv:k79:eq:FA.13}
\end{equation}
and the same sum in every finite-deck square. The local
extensions in \hyperref[iv:k79:part:3]{the inversion construction}
apply, so its integral free obstruction is \(D+D=2D\ne0\).
The endpoint consequently has linear part \(+I\).
The interval maps of \cref{night:P3K.78} are translations;
they carry it to a translation endpoint of the one-cap datum
\((m,D,d)\), retaining the scalar-origin and finite root terms.

Apply the forward root square and rational source-line divisor
of \eqref{iv:k44:eq:OC.15}--\eqref{iv:k44:eq:OC.19} through
the exact positive-root datum
\((m,\nu,d_+)=(m,-D,-d)\) of
\cref{night:P3K.78}. Its affine generator is the inverse
of the clockwise one, and its ordinary-to-cap map is
\(\Phi^+=\mathcal H^{-1}\), with inverse \(\mathcal H\).
Identity on the source-line quotient fixes the original
scalar, its logarithmic path and its positive orientation.
In the supplier's variables the substitution is
\((\ell,n,p)=(L,-D,j)\). Thus its full finite coefficient
and inverse are
\[
 c_A=f(t(z))z^{je_A-LD}u_A(z)^j,\qquad
 E_A=c_A L_A^j,\qquad E_A^{-1}=L_A^{-j}c_A^{-1},
\]
where the reciprocal coefficient is evaluated at the
recovered source point. Its order equation is
\(m\operatorname{ord}_A f+je_A=LD\).
At every other noncusp site it is
\(r_i\operatorname{ord}_if+je_i=0\).
The complete divisor identity
\(e_c+\sum e_i/r_i=1/3\) and degree zero of
\(\operatorname{div}f\) therefore give
\(\upsilon=j/3-LD/m\), where
\(\upsilon=\operatorname{ord}_cf+je_c\). Consequently
\begin{equation}
           3\upsilon-j=-\frac{LD}{k},\qquad
                     L=Nk\quad(N\in\mathbb Z).
 \label{iv:k79:eq:FA.14}
\end{equation}
Here \(j\) is the source-translation coefficient and
\(\upsilon\) its integral cusp line order. The root square
\eqref{iv:k44:eq:OC.16}--\eqref{iv:k44:eq:OC.18} carries
the complete cap character and norm, source map and line map.
The shorter endpoint of \cref{night:P3K.65} is carried to
the fan \(P\) by the \hyperref[iv:k77:part:1]{period and Cox maps}
of \cref{night:P3K.77}. Its source and cap maps are retained
in \cref{iv:correction:P3K.37}. Write \(E_v:Y_v\to Y_{v+1/3}\) for its full forward
arrow, with \(v=\log r/(2\pi i)\). For \(N>0\), set
\(E_v^{[N]}=E_{v+(N-1)/3}\cdots E_v\), and put
\(E_v^{[0]}=1\). For \(N<0\), set
\(E_v^{[N]}=E_{v+N/3}^{-1}\cdots E_{v-1/3}^{-1}\).
The inverse is \(E_{v+N/3}^{[-N]}\); both composites
telescope through their actual parameter fibres. These
arrows realize every \(L=Nk\). At \(L=k\) their source
and cusp coefficients are \((j,\upsilon)=(-2D,-D)\),
which satisfy \eqref{iv:k79:eq:FA.14} with its displayed sign.
The family maps \eqref{iv:k78:eq:OCS.19d} transport each
arrow and each intermediate product to the original
clutched family; the reciprocal maps transport their inverses.

For a realized \(L=Nk\), compare the given endpoint with this
transported canonical endpoint. Their ratio is a physical scalar
by \eqref{iv:k79:eq:FA.11}; its isotopy removes the ratio from
the inverse-endpoint physical return. The return is therefore
\begin{equation}
                               N S_k(P),
 \label{iv:k79:eq:FA.15}
\end{equation}
and the minimum positive scalar winding is \(k\).
\end{proof}

\subsection{Source-zero families and their returns}
\label{iv:sec:source-zero-remainder}

\begin{theorem}[Reduced-branch source-zero return]\hypertarget{tag-02VT}{}\label{night:P3K.80}
\StatementRecord{night:P3K.80}{proved}{02VT}{\SeriesRef{night:P3K.49}, \SeriesRef{night:P3F.22}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.24}, \SeriesRef{night:P3K.42}, \SeriesRef{iv:correction:P3K.58}, \SeriesRef{iv:correction:P3K.60}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.72}}
Consider the marked source and line
\[
 E_v:\quad Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),
 \qquad M_2=\mathcal O([2G]-[O]).
\]
Use the suspension over \(-G\), the simple whole-fibre zero
\(\vartheta_0(v)=v^2-2v\), the reduced type III root of order
\(m=4p-1\), \(p\in\mathbb Z_{\geq1}\), either norm sign
\(\nu=\pm1\), and every integral \(d\delta\) character of the
marked construction in \cref{iv:correction:P3K.24,night:P3F.41}.
The physical associated line is the line of \cref{night:P3K.68}.
For a fixed sufficiently small nonzero scalar, the positive
\(v\)-loop in the selected negative-square Tate fan \(T_0\) has
physical integer index zero and oriented return class
\(0\in\Theta_7\), with generator specified by \(\mu=1/28\).
The opposite-diagonal fan \(JT_0\) has oriented return class \(2\).
For every \(k\in\mathbb Z_{\geq1}\), the coupled family
\(r=v^k r_0\), \(\lambda=r^m\), has oriented classes
\begin{equation}\label{iv:eq:K80:RA1}
 (Z_{T_0},Z_{JT_0})
   =\bigl(k(3p-1),\ 2+k(3p-1)\bigr)\pmod {28}.
\end{equation}
\end{theorem}
\begin{proof}
The coefficient formulas below use \(a\in\{1,2\}\) and
\(b=2/a\). Their reduced specialization is \(a=2,b=1\), which
is used in the positive moment domain and its final boundary
calculation. Put \(q_\infty=T^{-1}\) and
\(h_\infty=1-\vartheta_0(v)q_\infty\).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Source translation and Cartier coefficients.}\label{iv:proof:K80:source}
Put \(q=q_1=T-\vartheta_0(v)\). On the finite source threefold set
\[
 A=Y-v,\quad B=Y+v,\quad C=X,\quad
 D=T+X^2+(1-2v)X .
\]
Then \(AB=CD\). The marked small-resolution chart is
\[
 A=Dz_s,\qquad C=Bz_s,\qquad v=(B-Dz_s)/2.
\]
The section \(G\) is \(z_s=0\). The closure of \(2G\) has
Cartier equation
\[
 F_2=1-Bz_s^3-(1-2v)z_s^2=0.
\]
Indeed the doubling formula gives \(z_s=-2v/T\) and
\(z_sT+2v=BF_2\); the component \(B=0\) is the section
\(-G\), so the strict closure is \(F_2=0\).

On \(\mathcal O([G]-[O])\), use the target-point primitive
\begin{equation}\label{iv:eq:K80:SZ7}
 U:(P,w)\longmapsto
       \left(P-G,\frac{w}{X(P-G)}\right).
\end{equation}
Its inverse is \((P,w)\mapsto(P+G,X(P)w)\).
The divisor identity on this finite collision neighbourhood is
\[
 [G]-[O]-t_G^*([G]-[O])=\operatorname{div}X .
\]
It gives the indicated regular line map in Cartier frames.
Its \(a\)-th tensor power is denoted \(U_a\).
For the degree-two line set
\[
 F_{21}=\frac{Y+v+(T/(2v))X}{X}.
\]
This is used as a rational coefficient; its extension is given
by the following resolved Cartier charts.

Write \(P'=P-G\). The addition formula on the graph gives
\[
 X'=\frac{F_2}{z_s^2},\qquad Y'=v-\frac{X'}{z_s}.
\]
For \(A'=Y'-v,\ B'=Y'+v,\ C'=X'\) and
\(D'=T+X'^2+(1-2v)X'\), it gives
\begin{equation}\label{iv:eq:K80:SZ14}
 A'=-C'/z_s,\qquad D'=-B'/z_s.
\end{equation}
The graph is the common resolution of the two rulings of
\(A'B'=C'D'\). At \((v,T)=(0,0)\), the displayed affine
map sends the proper component \(F_2=0\) to
\(A'=B'=C'=D'=0\). The domain ruling has coordinate
\(-1/z_s\), and the marked target projection uses the first ruling. In common Cox
coordinates,
\[
 A'=s_0t_0,\quad B'=s_1t_1,\quad
 C'=s_0t_1,\quad D'=s_1t_0,
\]
the auxiliary weights are \((1,1,-1,-1)\).
The target ruling \(s_0/s_1\) has marked divisor \(s_0=0\);
the domain ruling \(t_0/t_1=-1/z_s\) has zero section \(t_1=0\).
Give \(V_{\rm C}\) auxiliary weight \(1\). The meromorphic
line coefficients in the two divisor frames are
\[
 w_{\rm target}=V_{\rm C}/s_0,\qquad
 w_{\rm source}=V_{\rm C}t_1.
\]
For example, their regular frames on \(s_1=1\) and \(t_0=1\)
are respectively \(1/(s_0/s_1)\) and \(t_1/t_0\). Hence
\begin{equation}\label{iv:eq:K80:SZ15}
 \frac{w_{\rm target}}{w_{\rm source}}
       =\frac1{s_0t_1}=\frac1{X'}.
\end{equation}
The line map is the identity on \(V_{\rm C}\). Its inverse is
the same Cox coefficient map with the two graph projections
reversed. Fixing \(V_{\rm C}\ne0\) gives the two moment chambers
of \(\mathbb C^4\); for the \(a\)-th tensor power the residual
group is \(\mu_a\), with physical weights
\((-1,-1,+1,+1)/a\) on the ordered Cox factors.

The degree-two Cartier morphism is
\begin{equation}\label{iv:eq:K80:SZ16}
 r(P)=X(P-G)=\frac{2vF_{21}(P)}{X(P)}
             =\frac{F_2}{z_s^2}.
\end{equation}
Its divisor is \([2G]+[O]-2[G]\) on this neighbourhood.
Multiplication by \(r\), with inverse multiplication by \(r^{-1}\),
therefore identifies \(M_2\) with
\(\mathcal O([G]-[O])^{\otimes2}\). The last expression specifies
the coefficient through the central Cartier component.
At \(P'=P-G\), the addition identity gives
\[
 F_{21}(P')=r(P')r(P)/(2v).
\]
Thus the suspension transported through this morphism is
\begin{equation}\label{iv:eq:K80:SZ17}
 \frac{r(P')}{r(P)}
       \frac{\lambda q}{vF_{21}(P')}
          =\frac{2\lambda q}{X(P')^2}.
\end{equation}
The rational expressions agree on their dense domain and the
Cartier maps give their common extension.

For \(a\in\{1,2\}\), \(b=2/a\), the two line sectors consequently
have the common expression
\begin{equation}\label{iv:eq:K80:SZ18}
 B_{a,b}=2(-1)^{b+1}\lambda q\,U_a^b,\qquad ab=2,
\end{equation}
with the expression written in the tensor frame. Write
\(\mathcal R(P,w)=(P,r(P)w)\) for the displayed map from
\(M_2\) to \(\mathcal O([G]-[O])^{\otimes2}\), with inverse
\(\mathcal R^{-1}(P,w)=(P,r(P)^{-1}w)\). The primitive on
\(M_2\), used in the root square below, is exactly
\[
 U_2^{\rm Cartier}=\mathcal R^{-1}U_2\mathcal R:
 (P,w)\longmapsto
 \left(P-G,\frac{r(P)}{r(P-G)X(P-G)^2}w\right).
\]
Its inverse is
\[
 (P,w)\longmapsto
 \left(P+G,\frac{r(P)X(P)^2}{r(P+G)}w\right).
\]
Thus the degree-two suspension on \(M_2\) is
\(2\lambda q\,U_2^{\rm Cartier}\), conjugate by \(\mathcal R\)
to the tensor-frame expression in \cref{iv:eq:K80:SZ18}.
The source parameters in these Cox charts are
\begin{equation}\label{iv:eq:K80:SZ19}
 v=\frac{s_1t_1-s_0t_0}{2},\qquad
 q=(s_1-s_0)(t_0+t_1)-(s_0t_1-v)^2.
\end{equation}
They are auxiliary and physical invariants. In particular all
line, graph and moment constructions below use this polynomial
\(q\) and its central divisor.

\item \emph{The two-node source coordinates.}\label{iv:proof:K80:two-node}
Set \(A_c=1-2v\) and choose the square roots equal to one at
the origin in
\[
 x_c=\frac{-A_c+\sqrt{A_c^2-3T}}3,\qquad
 R_c=(X-x_c)\sqrt{A_c+2x_c+X},\qquad
 h_c=v^2-A_cx_c^2-2x_c^3.
\]
Since \(3x_c^2+2A_cx_c+T=0\), the source equation is
\begin{equation}\label{iv:eq:K80:SZ20}
 (Y-R_c)(Y+R_c)=h_c(T,v).
\end{equation}
The two critical-value functions are
\[
 \vartheta_0(v)=v^2-2v,\qquad
 \vartheta_1(v)=\frac{1+4v-(1-8v)^{3/2}}8.
\]
Their derivatives at zero are \(-2,+2\). The inverse germ
\(\psi=(\vartheta_1-\vartheta_0)^{-1}\) therefore gives the
explicit inverse base map
\[
 q_i=T-\vartheta_{i-1}(v)\ (i=1,2),\qquad
 v=\psi(q_1-q_2),\quad T=q_1+\vartheta_0(v).
\]
The quadratic term of \(h_c\) is
\(-\tfrac14(T^2-4v^2)\). Its two simple zero divisors give
\begin{equation}\label{iv:eq:K80:SZ21}
 h_c=\upsilon q_1q_2,\qquad \upsilon(0)=-1/4.
\end{equation}
Here \(\upsilon\) is a holomorphic unit on a smaller polydisc.
The coordinates
\(\mathcal A=(Y-R_c)/\upsilon,\ \mathcal B=Y+R_c\)
have product \(q_1q_2\). Their inverse is
\(Y=(\upsilon\mathcal A+\mathcal B)/2\),
\(R_c=(\mathcal B-\upsilon\mathcal A)/2\), followed by the
inverse germ of \(X\mapsto R_c\), whose derivative at the
origin is one.

To express this map on the graph, put
\[
 x=s_0,\quad y=t_1,\quad
 k_s=s_1-s_0,\quad l_s=t_0+t_1,\quad
 \sigma_s=\sqrt{1+xy}.
\]
Then
\[
 F_+=\frac{(\sigma_s+1)k_s-x^2l_s/(\sigma_s+1)}2,\qquad
 F_-=\frac{(\sigma_s+1)l_s-y^2k_s/(\sigma_s+1)}2
\]
satisfy \(q_1=F_+F_-\). The determinant over \((x,y)\) is
\(\sigma_s\), and the inverse is
\[
 k_s=\frac{(\sigma_s+1)F_++x^2F_-/(\sigma_s+1)}{2\sigma_s},
 \qquad
 l_s=\frac{y^2F_+/(\sigma_s+1)+(\sigma_s+1)F_-}{2\sigma_s}.
\]
The physical weights of \(F_+,F_-\) are \(-1,+1\), and
\[
 v=xy+\frac{yF_+-xF_-}{2\sigma_s}.
\]
In the invariant coordinates \(u=x/F_+,\ z'=y/F_-\) this is
\[
 v=q_1\left(uz'+
       \frac{z'-u}{2\sqrt{1+uz'q_1}}\right).
\]
Both branches \(F_+=0\) and \(F_-=0\) occur in this chart.

Set \(a_G=\mathcal A(G)/q_2\). Analytic division at the marked
section gives a unit with \(a_G(0)=2\). Define
\begin{equation}\label{iv:eq:K80:EA42}
 \alpha=-\mathcal A/(2a_G),\qquad
 \beta=-2a_G\mathcal B .
\end{equation}
Then \(\alpha\beta=q_1q_2\),
\(\alpha(G)=-q_2/2\), and \(\beta(G)=-2q_1\).
The complete two-node Cox map is
\begin{equation}\label{iv:eq:K80:EA43}
 S_0=F_+,\quad T_0=F_-,\quad
 S_1=-\frac{\beta}{2F_-},\quad
 T_1=-\frac{2\alpha}{F_+}.
\end{equation}
The quotients are holomorphic: \(F_+=0\) is an irreducible
coordinate divisor, \(\beta\) restricts nontrivially there,
and \(\alpha\beta=q_1q_2\) forces \(\alpha\) to be divisible
by \(F_+\); the other quotient follows in the same way.
Their leading terms are
\[
 (S_0,S_1)=(s_1-s_0,s_0+s_1)+O(\|(s,t)\|^3),\quad
 (T_0,T_1)=(t_0+t_1,t_0-t_1)+O(\|(s,t)\|^3).
\]
The complex Jacobian equals \(4\) at the origin, so the
displayed germ has a unique analytic inverse. On invariant
coordinates that inverse first uses \(\psi\), then
\[
 Y=\frac{a_G\upsilon S_0T_1+a_G^{-1}S_1T_0}{2},\qquad
 R_c=\frac{a_G^{-1}S_1T_0-a_G\upsilon S_0T_1}{2},
\]
and the inverse \(X\)-germ above. Each ruling chart uses the
corresponding inverse Cox germ. Thus
\begin{equation}\label{iv:eq:K80:EA44}
 q_1=S_0T_0,\qquad q_2=S_1T_1,\qquad
 \widetilde v=q_1-q_2=v u_v(v),\quad u_v(0)=4 .
\end{equation}
The two ruling ideals are preserved, so both small resolutions
are carried by these same maps.

On \(s_0=0\) one has \(S_1=S_0\). Hence
\begin{equation}\label{iv:eq:K80:EA45}
 \kappa=\frac{S_1-S_0}{2s_0},\qquad \kappa(0)=1
\end{equation}
is a holomorphic unit. Comparing the meromorphic coefficients
with denominators \(s_0^a\) and \(((S_1-S_0)/2)^a\) gives
\begin{equation}\label{iv:eq:K80:EA46}
 \xi_{\rm node}=\kappa^a\xi_{\rm Cartier}.
\end{equation}
The inverse multiplies by \(\kappa^{-a}\). For \(a=2\) the
source and target \(r\) maps precede and follow this coefficient
map. All later graph resets and cap squares are conjugated by
these two \(\kappa\) factors. The extending logarithms of
\(\kappa\) and of the Jacobian divided by \(4\) carry the line
and determinant lifts. These formulas specify the relation
between the nonlinear \(v\) chart and the bilinear
\(\widetilde v\) chart on the full neighbourhood.

\item \emph{The Tate source and line maps.}\label{iv:proof:K80:tate}
The invariant \(c_4=16((1-2v)^2-3T)\) is a unit at the
collision. The convergent inverse of the \(j\)-series gives
\begin{equation}\label{iv:eq:K80:SZ39}
 Q=q_1q_2u_Q,\qquad u_Q(0)=1/256.
\end{equation}
The constant follows from
\[
 j^{-1}=
 \frac{(1-2v)^2T^2-4T^3-4(1-2v)^3v^2-27v^4+
          18(1-2v)Tv^2}
 {256((1-2v)^2-3T)^3}.
\]
We use the Tate sums
\[
 x_T(Z,Q)=\sum_{n\in\mathbb Z}\frac{Q^nZ}{(1-Q^nZ)^2}
             -2\sum_{n\geq1}\frac{nQ^n}{1-Q^n},
 \qquad y_T=\tfrac12(Z\partial_Zx_T-x_T).
\]
In the node chart \(Q=Z_0W_0\), take \(Z=Z_0\).
The nonnegative-index terms expand in \(Z_0,Q\), and the
negative-index terms in \(W_0,Q\). Their first terms are
\(x_T=Z_0+W_0+\cdots,\ y_T=-W_0+\cdots\).
For the Tate invariant \(c_{4,T}(Q)\), choose
\(u_c^4=c_4/c_{4,T}\) with \(u_c(0)=2\). The map to the
marked source is
\[
 X=u_c^2(x_T+1/12)-(1-2v)/3,\qquad
 Y=u_c^3(y_T+x_T/2).
\]
The choice of \(Q\) and this branch also match \(c_6\).
Its nonsingular node Jacobian gives its inverse analytic germ.
These sums, their inverse and the chosen roots specify the full
source comparison.

The lift of \(G\) has simple zeros on the two opposite
discriminant branches. Choose \(Z_0(G)\) on the \(q_1\) branch.
The Morse linear terms are \(v+T/2,v-T/2\), and analytic
division gives
\begin{equation}\label{iv:eq:K80:SZ40}
 Z_0(G)=q_1u_G,\qquad W_0(G)=q_2/u_P,\qquad
 P=P_G=\frac{Z_0(G)}Q=q_2^{-1}u_P.
\end{equation}
The marked value on \(q_1=0\) is
\((1+\sqrt{1+v})/(1-\sqrt{1+v})\).
Since \(q_2|_{q_1=0}=-4v+O(v^2)\), this gives \(u_P(0)=16\).
In particular
\begin{equation}\label{iv:eq:K80:TL1}
 Z_0W_0=Q=q_1q_2u_Q,\qquad P=q_2^{-1}u_P,\qquad
 u_G=u_Qu_P .
\end{equation}
All three units and their logarithms extend on a smaller
two-node polydisc.

Use
\[
 \Theta_Q(Z)=(1-Z)\prod_{j\geq1}(1-Q^jZ)(1-Q^j/Z),
 \qquad f_P(Z)=\Theta_Q(Z/P)/\Theta_Q(Z).
\]
The identities
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\) and
\(\Theta_Q(QZ)=-Z^{-1}\Theta_Q(Z)\) give the divisor
and period multiplier of the point line. Thus
\begin{equation}\label{iv:eq:K80:SZ41}
 X(Z)=c_Xf_P(Z)f_{P^{-1}}(Z).
\end{equation}
Evaluate at the ordinary point \(Z=-1\). The factor
\(q_2f_P(-1)f_{P^{-1}}(-1)\) and \(X(-1)\) are units,
so
\begin{equation}\label{iv:eq:K80:SZ42}
 c_X=q_2u_X,\qquad u_X(0)=-1/4 .
\end{equation}
For the constant, the limiting parametrization is
\(X=4Z/(1-Z)^2\), and \cref{iv:eq:K80:SZ41} gives
\(c_X\sim-4/P\).

Multiplication by \(f_P^a\) carries the meromorphic point-line
coefficient to the constant-factor coefficient \(V\).
In each regular Cartier frame it is the corresponding ratio
of these two meromorphic sections; its inverse is the reciprocal
ratio. The identity \(f_P(Z)f_{P^{-1}}(Z/P)=1\) then gives
\begin{equation}\label{iv:eq:K80:SZ43}
 U_a:(Z,V)\longmapsto(P^{-1}Z,c_X^{-a}V).
\end{equation}
Its inverse is \((Z,V)\mapsto(PZ,c_X^aV)\). At \(a=2\)
the two maps in \cref{iv:eq:K80:SZ16} are composed with these
coefficient changes. For \(\lambda=\lambda_0v^N\) the periods
are consequently
\begin{equation}\label{iv:eq:K80:SZ44}
 \begin{split}
 h:(Z,V)&\longmapsto(QZ,P^aV),\\
 g:(Z,V)&\longmapsto
       (P^{-b}Z,2(-1)^{b+1}\lambda_0v^Nq_1c_X^{-2}V).
 \end{split}
\end{equation}
Their valuation matrices along \(q_1,q_2,v\), in that order,
are
\[
 I,\qquad
 W=\begin{pmatrix}1&b\\-a&-2\end{pmatrix},\qquad
 E=NE_{22}.
\]
The remaining factors in the period maps are the extending
units just constructed.

The marked small-resolution chart of the source is
\(S=PW_0,\ T_0=Z_0/u_G\), with inverse
\begin{equation}\label{iv:eq:K80:TL2}
 Z_0=u_GT_0,\qquad W_0=q_2S/u_P,\qquad q_1=ST_0.
\end{equation}
It is the chart of the blowup of \((W_0,q_2)\) where the ratio
\(W_0/q_2\) is finite. Its second chart is
\(S'=S^{-1},\ T'_0=ST_0,\ T'_1=Sq_2\), with
\begin{equation}\label{iv:eq:K80:TL3}
 q_2=S'T'_1,\qquad Z_0=u_GS'T'_0,\qquad W_0=T'_1/u_P .
\end{equation}
These inverse chart substitutions give the proper resolution,
including both branches \(S=0,T_0=0\), and \(S(G)=1\).

For its comparison with the Morse chart, put
\begin{equation}\label{iv:eq:K80:TL4}
 \alpha_M=\alpha=-\mathcal A/(2a_G),\qquad
 \beta_M=\beta=-2a_G\mathcal B
\end{equation}
and define the Tate functions
\begin{equation}\label{iv:eq:K80:TL5}
 \alpha_T=-u_PW_0/2,\qquad \beta_T=-2Z_0/u_G,\qquad
 \alpha_T\beta_T=q_1q_2 .
\end{equation}
The nodal branch and the marked evaluations match
\(\alpha_T\) with \(\alpha_M\). Their two irreducible Cartier
zero divisors each have multiplicity one. Hence on the normal
conifold
\begin{equation}\label{iv:eq:K80:TL6}
 b_T=\alpha_T/\alpha_M
\end{equation}
and \(b_T^{-1}\) have nonnegative divisorial valuations and are
holomorphic. Thus \(b_T\) is a unit, with \(b_T(0)=b_T(G)=1\).
In the chart
\(\alpha_M=-q_2S_M/2,\ \beta_M=-2T_M\), the lifted map is
\begin{equation}\label{iv:eq:K80:TL7}
 (S_M,T_M,q_2)\longmapsto
       (b_TS_M,b_T^{-1}T_M,q_2).
\end{equation}
The inverse is the inverse analytic source map, with reciprocal
coefficient factors. The ideals \((\alpha_M,q_2)\) and
\((\alpha_T,q_2)\) agree up to a unit, so the map lifts on
both ruling charts. Its logarithm extends near \(b_T=1\).
The Cartesian equation for the marked section has the further
Cartier ratio given by its pullback divided by \((1-S)/2\).
Both functions have the same marked divisor with multiplicity
one, so this ratio and its inverse are extending units. We use
this ratio on the source side and its inverse on the target side.

The representative preceding the period \(h\) is
\begin{equation}\label{iv:eq:K80:TL8}
 Z=P/S=1/W_0.
\end{equation}
Theta inversion gives
\begin{equation}\label{iv:eq:K80:TL9}
 f_P(P/S)=P^{-1}\frac{\Theta_Q(S)}{\Theta_Q(S/P)}.
\end{equation}
The tensor Cartier coefficient is
\begin{equation}\label{iv:eq:K80:TL10}
 \xi=\left(\frac{1-S}{2}\right)^a
                        \frac{V}{f_P(P/S)^a}.
\end{equation}
Applying \(h\) gives \(Z_0=QP/S=u_GT_0\) and
\(V_0=P^aV=E_+^a\xi\), where
\begin{equation}\label{iv:eq:K80:TL11}
 E_+(S,T_0,q_2)=
          \frac{2\Theta_Q(S)}{(1-S)\Theta_Q(S/P)}.
\end{equation}
This is a unit on both source branches. In the numerator
\[
 Q^j/S=S^{j-1}T_0^jq_2^ju_Q^j\quad(j\geq1),
\]
and in the denominator
\[
 S/P=q_2S/u_P=W_0,\qquad Q/(S/P)=u_GT_0=Z_0.
\]
The product factors are therefore holomorphic and nonzero on
a common smaller bidisc and converge normally. They give
\begin{equation}\label{iv:eq:K80:TL12}
 E_+(S,T_0,0)=\frac2{1-u_G(ST_0,0)T_0},\qquad
 E_+(S,0,0)=2 .
\end{equation}
The zero at the marked section \(S=1\) is removable in this
ratio. The logarithm of \(E_+/2\) extends, and the inverse
line map multiplies by \(E_+^{-a}\).
On the other ruling chart the tensor coefficient is
\(\xi'=S^{-a}\xi\). Substitution \(S=1/S'\) in
\cref{iv:eq:K80:TL9,iv:eq:K80:TL11} gives the identical
Cartier morphism on their overlap.

\item \emph{The selected fan and its periods.}\label{iv:proof:K80:fan}
For \(q_2\ne0\), the selected node is \(ST_0=q_1\).
Its associated node and first small resolution are
\[
 U V_{\rm node}=ST_0,\qquad U=Sz,\qquad T_0=zV_{\rm node},
\]
with \(U=\xi\) after the Cartier map.
In the characters \((S,U,q_1)\) the two cones have height-one
triangles
\[
 \{0,e_1,e_1+e_2\},\qquad \{0,e_2,e_1+e_2\}.
\]
The source/line map \(Z_0=u_GT_0,\ V_0=E_+^a\xi\) induces
\begin{equation}\label{iv:eq:K80:TL13}
 (x,y,h)\longmapsto(h-x,y,h).
\end{equation}
This lattice map is its own inverse. Each cone-semigroup
generator is carried to the corresponding monomial multiplied
by a product of \(u_G,E_+\) and the Morse/Cartier units.
Their reciprocals give the inverse on the complete cone charts.
The two height-one images are
\[
 \{e_1,0,e_2\},\qquad
 \{e_1,e_1+e_2,e_2\},
\]
which are the negative-diagonal Tate fan \(T_0\).
The other associated resolution maps to the opposite diagonal
\(T_1\). The physical line has positive weight on both
\(\xi\) and \(V_0\), and the source map preserves the complex
orientation.

On the smooth torus, the theta identity in
\cref{iv:eq:K80:SZ43} conjugates the source primitive to
\((P^{-1}Z,c_X^{-a}V)\). It therefore carries the full suspension
to \(B=2(-1)^{b+1}\lambda q_1U_a^b\). These equalities extend
on their matched charts by the coefficient maps above.
The reindexing \(h\) includes its complete line factor \(P^a\).
On a source-parameter annulus, \(P,P^a\) keep their integer
windings and all other units have extending logarithms.
Multiplication by the ordinary closing \(q_1^{\nu k}\)
commutes with the source and line maps, including both \(r\)
maps for \(a=2\).
The cyclic reset and adjacent-node arrows below use this
same fan marking and the scalar \(c_\lambda=2\lambda\).

\item \emph{The horizontal fixed surface.}\label{iv:proof:K80:horizontal}
The normalization of the selected nodal fibre has coordinates
\[
 X=s^2-1,\quad Y=s(s^2-1-v),\quad
 T=\vartheta_0(v),\quad
 z_s=(s+1)/(s^2+s-v).
\]
At its blowup centre put \(x=s+1,\ v=xr_b\). Its map to
the marked small resolution is
\[
 z_s=(x-1-r_b)^{-1},\quad
 B=x(x-2)(x-1-r_b),\quad D=(B-2xr_b)/z_s .
\]
The Jacobian of \((z_s,B)\) in \((x,r_b)\) is
\(-2(x-1)/(x-1-r_b)\), a unit along the exceptional curve
in this chart. At its missing point use
\(w_b=x-1-r_b,\ C=x(x-2)\), with Jacobian \(2x-2\).
In the other blowup chart \(v=y_b,\ x=y_bh_b\),
\[
 z_s=h_b/(-1-h_b+y_bh_b^2),\qquad
 \left.\partial_{h_b}z_s\right|_{y_b=0}
       =-1/(-1-h_b)^2.
\]
On their overlap \(y_b=xr_b,\ h_b=r_b^{-1}\);
the inverse is \(x=y_bh_b,\ r_b=h_b^{-1}\).
These give the immersion of the whole horizontal trace
\[
 F=\operatorname{Bl}_{(-1,0)}(\mathbb P^1_s\times D_v).
\]
Let \(E_f\) be its exceptional divisor. For the branch
\(c(v)=\sqrt{1+v}\), \(c(0)=1\), the function
\((s-c(v))/(s+c(v))\) has divisor \(D_+-D_--E_f\).
Together with the \(r\) morphism this identifies the restricted
source line with \(\mathcal O(-aE_f)\).
The normal spinor is
\(\mathcal O(D_+-aE_f)\oplus\mathcal O(-D_--aE_f)\);
its determinant has class \((1-2a)E_f\).
Reversing the two selected branches gives
\(-(1+2a)E_f\), by interchanging \(D_+\) and \(D_-\) in this
same tensor formula. The full cap coefficient maps are
computed in steps \ref{iv:proof:K80:fixed-index} and
\ref{iv:proof:K80:caps}.

\item \emph{The reduced root, line and affine norm.}\label{iv:proof:K80:root}
Put \(\kappa_m=3p-1\), and use
\[
 q_\infty=z_\infty^m,\quad
 x_0=q_\infty^2X=z_\infty^{2\kappa_m}\widehat X,\quad
 y_0=q_\infty^3Y=z_\infty^{3\kappa_m}\widehat Y .
\]
Equivalently \(\widehat X=z_\infty^{2p}X\) and
\(\widehat Y=z_\infty^{3p}Y\); their inverse uses the opposite
powers on \(z_\infty\ne0\). The resulting minimal equation is
\begin{equation}\label{iv:eq:K80:root-source}
 \widehat Y^2=\widehat X^3+
 (1-2v)z_\infty^{2p}\widehat X^2+
 z_\infty\widehat X+v^2z_\infty^{6p},\qquad
 G'=(0,vz_\infty^{3p}),
\end{equation}
and its deck is
\[
 D(\widehat X,\widehat Y,z_\infty,v)
  =(\zeta_m^{2p}\widehat X,\zeta_m^{3p}\widehat Y,
      \zeta_m z_\infty,v).
\]
These characters equal \(\zeta_m^{-2\kappa_m}\) and
\(\zeta_m^{-3\kappa_m}\). The quadratic part
\(\widehat Y^2-z_\infty\widehat X\) has one point resolution.
For example, the chart
\(\widehat Y=\widehat X y_1,\ z_\infty=\widehat X z_1\)
has equation
\[
 y_1^2=\widehat X+z_1+
 (1-2v)\widehat X^{2p}z_1^{2p}
 +v^2\widehat X^{6p-2}z_1^{6p}.
\]
Its derivative in \(z_1\) equals \(-1\) at the exceptional
origin. The other point-blowup charts give the same smooth
family and the two tangent rational components of type III.
The section \(G'\) meets the component away from \(O\), and
\(D\) preserves both component labels.

This is the coefficient family of
\cref{night:P3F.37,night:P3F.41,night:P3F.51}. Its comparison to
the equation \(y^2=x^3+3r_cx^2+tx+1\) in the latter result is,
on a chosen cover \(c^3=v\),
\[
 X=c^2x,\quad Y=c^3y,\quad T=c^4t,\quad
 3r_c=(1-2v)/c^2.
\]
All inverse coordinate factors are the opposite powers of \(c\).
For the reduced roots the corresponding arrows are
\[
 z_{\rm old}=c^{4/m}z_\infty,\qquad
 \widehat X=c^{-2/m}\widehat X_{\rm old},\qquad
 \widehat Y=c^{-3/m}\widehat Y_{\rm old}.
\]
In the canonical meromorphic point-divisor frames the source
line arrow is \(I_c(x,y,t,w)=(c^2x,c^3y,c^4t,w)\), with
the inverse powers on the reverse arrow. It has
\(q_{\rm old}=c^{-4}q_1\) and
\(I_cU_{2,{\rm old}}I_c^{-1}=c^4U_2\), so its two scalar
factors cancel in the suspension. On the reduced root,
\(z_{\rm old}/\widehat X_{\rm old}^2
 =z_\infty/\widehat X^2\), and the two
\(\widehat r_{\rm old}=c^{2/m}\widehat r\) factors cancel
in its conjugated coefficient.
Substitution gives \cref{iv:eq:K80:root-source}. Its polynomial
equation and the point-resolution charts give its extension over
\(v=0\). The marked sections and their Cartier equations extend
through the same charts.

Write \(C_{0,\infty}\) for the component containing \(O\) and
\(C_{1,\infty}\) for the other component. On the minimal regular
root the exact divisor formulas are
\begin{equation}\label{iv:eq:K80:root-divisors}
 \begin{split}
 \operatorname{div}\widehat X
   &=[G']+[-G']-2[O]+C_{1,\infty},\\
 \widehat r(P)&=\widehat X(P-G'),\\
 \operatorname{div}\widehat r
   &=[2G']+[O]-2[G']+C_{0,\infty}.
 \end{split}
\end{equation}
Indeed \(\widehat X\) has valuation zero at the generic point
of \(C_{0,\infty}\) and one on the exceptional component in
the displayed blowup chart. Its horizontal zeros and poles give
the first formula. Translation by \(-G'\) interchanges the two
components and gives the second. These calculations also apply
at \(v=0\), where the two horizontal zero sections coincide.

Put \(N_2=\mathcal O([2G']-[O])\).
The resolved fibre-product pullback of \(M_2\) has degree zero
on every curve contracted in its relative minimalization,
by the component degrees in \cref{night:P3F.37,night:P3F.51}.
Thus it descends through each blowup Picard decomposition.
The descended divisor and \([2G']-[O]\) differ by an integer
whole fibre \(e(C_{0,\infty}+C_{1,\infty})\): their degree
difference is zero and the kernel of
\[
 \begin{pmatrix}-2&2\\2&-2\end{pmatrix}
\]
is \(\mathbb Z(1,1)\). Here \(e\) is the valuation of that
specified divisor difference at \(C_{0,\infty}\), in the
meromorphic frames of the two marked section divisors.
The coefficient map and its inverse are
\[
 J_2:\mathcal O([2G']-[O]+e\,\operatorname{div}z_\infty)
          \longrightarrow N_2,\quad w\longmapsto z_\infty^e w,
 \qquad w\longmapsto z_\infty^{-e}w.
\]
These are regular maps in their Cartier frames. The transported
deck is \(J_2D_{\rm pullback}J_2^{-1}\), including its
\(\zeta_m^e\) coefficient. This fixes the particular descended
line and every finite character used below.

The divisor calculation in \cref{iv:eq:K80:root-divisors} gives
the further line isomorphism, with inverse multiplication by
\(\widehat r^{-1}\),
\begin{equation}\label{iv:eq:K80:root-cartier}
 \widehat r:N_2\longrightarrow
 \mathcal L_\infty
 =\mathcal O(2[G']-2[O]-C_{0,\infty}).
\end{equation}
In the canonical meromorphic frame of \(\mathcal L_\infty\)
the conjugated primitive is
\begin{equation}\label{iv:eq:K80:root-primitive}
 (\widehat r U_{\rm cap}\widehat r^{-1})(P,w)
     =\left(P-G',
       \frac{z_\infty}{\widehat X(P-G')^2}w\right).
\end{equation}
Its inverse sends
\((P,w)\) to \((P+G',\widehat X(P)^2w/z_\infty)\).
For \(D_{\mathcal L}=2[G']-2[O]-C_{0,\infty}\), the divisor of
the displayed coefficient is exactly
\[
 \operatorname{div}\frac{z_\infty}{\widehat X(P-G')^2}
       =D_{\mathcal L}-t_{-G'}^*D_{\mathcal L}.
\]
The section-divisor terms follow from
\cref{iv:eq:K80:root-divisors}; the vertical terms are
\(-C_{0,\infty}+C_{1,\infty}\). Hence this coefficient and its
inverse define regular invertible line maps on the complete
reduced fibre. In the \(N_2\) frame the same map has coefficient
\[
 u_{\rm cap}(P)=
 \frac{z_\infty\,\widehat r(P)}
 {\widehat r(P-G')\widehat X(P-G')^2}.
\]
Its inverse on \(N_2\) sends \(P\) to \(P+G'\) and multiplies
by \(\widehat r(P)\widehat X(P)^2/
      (z_\infty\widehat r(P+G'))\).
The root substitution carries the ordinary tensor coefficient
\(X(P-G)^{-2}\) to
\(z_\infty^{4p}\widehat X(P-G')^{-2}\).
The two ordinary/root \(r\) maps have ratio
\(r=z_\infty^{-2p}\widehat r\); their source and target powers
cancel. As \(4p=m+1\), these equalities give the exact primitive
square before the annular translation:
\[
 J_2U_2^{\rm Cartier}=z_\infty^m U_{\rm cap}J_2.
\]
The natural deck conjugates the coefficient in
\cref{iv:eq:K80:root-primitive} by
\(\zeta_m^{1-4p}=\zeta_m^{-m}=1\). Its component-divisor frames
and the coefficient in \(J_2\) give the same equality on \(N_2\).
Thus \(DU_{\rm cap}=U_{\rm cap}D\).

For the affine norm take the unique local division \(R_{\rm div}\) with
\(mR_{\rm div}=G'\) and the prescribed central component. Multiplication
by the odd integer \(m\) is invertible on the additive identity
group and on the component group \(\mathbb Z/2\); its derivative
is \(m\). The analytic inverse gives this section throughout the
root family, and uniqueness gives \(DR_{\rm div}=R_{\rm div}\).
Use the line lift \(F_R\) of translation by \(-R_{\rm div}\) in
\cref{night:P3F.41}. In meromorphic coordinates it is the chord
through \(2G'\) and \(-R_{\rm div}\), divided by the vertical function
through \(2G'-R_{\rm div}\), followed by its whole-fibre correction.
The inverse reverses that translation and coefficient.
The finite character average and the base unit in that construction
satisfy
\[
 DF_RD^{-1}=\chi F_R,\quad \chi^m=1,\quad
 B_0=\beta(q_\infty,v)F_R^m .
\]
All these equalities are transported by \(J_2\).
For \(\nu=\pm1\), choose the specified analytic unit \(\xi\) with
\[
 \xi^m=\chi^{-\nu m(m-1)/2}\beta^\nu.
\]
Every allowed finite choice is then
\begin{equation}\label{iv:eq:K80:root-norm}
 A_0=\zeta_m^{j_{\rm fin}}\xi F_R^\nu D,\qquad A_0^m=B_0^\nu,
 \qquad [A_0,B_0]=1.
\end{equation}
The full factor \(\chi^{\nu m(m-1)/2}\) occurs when taking the
norm of \(F_R^\nu D\); it equals one for this odd \(m\).
The finite choice \(j_{\rm fin}\in\mathbb Z/m\) and the unit
\(\xi\) remain in \(A_0\); the annular integer \(d\delta\) is
carried separately by \(F_0\).

Here is the coefficient comparison proving
\(F_RU_{\rm cap}=U_{\rm cap}F_R\). On a simply connected parameter
sector write a smooth root elliptic fibre as
\(\mathbb C^*/q_e^{\mathbb Z}\), with \(\gamma\) representing
\(G'\), \(\rho_R\) representing \(R_{\rm div}\), and \(P_2\) the chosen
lift of \(2G'\). The point-line trivialization is
\[
 \Phi(Z,w)=(Z,f_{P_2}(Z)w),\qquad
 f_{P_2}(Z)=a_C\frac{\Theta_{q_e}(Z/P_2)}
                         {\Theta_{q_e}(Z)}.
\]
Its inverse divides by \(f_{P_2}\); in a regular Cartier frame
\(a_j\), these two coefficient maps are \(f_{P_2}/a_j\) and
\(a_j/f_{P_2}\). They are invertible through the marked divisors.
The multiplier identity \(f_{P_2}(q_e Z)=P_2f_{P_2}(Z)\)
gives the constant-factor line cover. If \(\varphi_F\) is the
full chord/base-power coefficient of \(F_R\), the conjugated maps
are
\[
 \begin{aligned}
 \Phi F_R\Phi^{-1}(Z,\eta)
   &=(Z/\rho_R,c_F\eta),
 &c_F&=\frac{f_{P_2}(Z/\rho_R)\varphi_F(Z)}
                  {f_{P_2}(Z)},\\
 \Phi U_{\rm cap}\Phi^{-1}(Z,\eta)
   &=(Z/\gamma,c_U\eta),
 &c_U&=\frac{f_{P_2}(Z/\gamma)u_{\rm cap}(Z)}
                  {f_{P_2}(Z)} .
 \end{aligned}
\]
Both complete ratios are nonzero holomorphic functions on the
compact elliptic fibre, hence are constant in \(Z\).
Their inverses multiply by \(c_F^{-1}\) and \(c_U^{-1}\)
after the inverse translations. The two displayed maps commute,
and the equality extends over the root by their regular line
maps. Together with the deck equality this proves
\([A_0,U_{\rm cap}]=1\), for the full \(\xi,\chi,j_{\rm fin}\).

The ordinary-to-cap map \(F_0\) of \cref{night:P3K.49} is
\(J_2\) followed by a source translation and its line lift.
On the same constant-factor cover its formula is
\[
 (Z,\eta)\longmapsto(a_{\rm ann}Z,c_{\rm ann}\eta),
 \qquad
 (Z,\eta)\longmapsto(a_{\rm ann}^{-1}Z,c_{\rm ann}^{-1}\eta)
\]
for its inverse. The functions \(a_{\rm ann},c_{\rm ann}\)
include the chosen integral period, the \(d\delta\) cochain and
the full finite norm. Their construction over the cap annulus
and the \(v\)-disc in \cref{night:P3K.49} starts from its
reference comparison, lifts the difference of the Lie
translations, removes the integral cocycle fixed at that
reference, and solves the remaining additive cocycle by its
Cauchy integral. Exponentiating gives these two inverse maps.
They commute with the displayed \(U_{\rm cap}\), so the full
squares are
\begin{equation}\label{iv:eq:K80:root-square}
 F_0U_2^{\rm Cartier}=z_\infty^mU_{\rm cap}F_0,\qquad
 F_0B=2\lambda h_\infty U_{\rm cap}F_0.
\end{equation}
The second identity uses
\(q_1=z_\infty^{-m}h_\infty\).
It also gives
\[
 F_0B^{-1}=(2\lambda h_\infty)^{-1}
                       U_{\rm cap}^{-1}F_0.
\]
All maps in these equations have their indicated source,
target, divisor-line frames and finite characters.

\item \emph{The scalar parameter and its closing maps.}\label{iv:proof:K80:scalar}
Fix a small circle \(|v|=\rho_v\) and a compact annulus around
it. Introduce an independent nonzero root scalar \(r\).
The root and annular maps just constructed give the proper
family
\begin{equation}\label{iv:eq:K80:RT17}
 B=r^mB_0(v),\qquad A=r^\nu A_0(v),\qquad
 \mathcal F=F_0(v)+\nu\frac{\log r}{2\pi i}s_\infty\delta .
\end{equation}
Here \(s_\infty=\log q_\infty/(2\pi i)\), and addition to
\(F_0\) denotes the Lie translation in its physical line
extension. The full integral period and \(d\delta\) cochain
belong to \(F_0\). Its cap-annulus construction over the
\(v\)-disc is the one in \cref{night:P3K.49}; the ordinary
toric charts are the fixed fan over the source annulus.
Compactness gives one sufficiently small scalar annulus on
which all norm shells and quotient maps are defined.

Write \(\tau_r=\log r/(2\pi i)\).
The positive scalar deck changes \(\mathcal F\) by
\(\nu s_\infty\delta\); its ordinary and cap coefficient
maps are
\begin{equation}\label{iv:eq:K80:EA25}
 \mathcal F(v,\tau_r+1)\,q_1^\nu
              =h_\infty^\nu\mathcal F(v,\tau_r).
\end{equation}
Both coefficients are single-valued in \(v\) on the annulus
and commute with the period and finite-root arrows.

Choose \(r_0^m=\lambda_0\), fix the basepoint \(v_*\), and put
\(r_{\rm base}=v_*^kr_0\). The coupled loop is
\[
 v(t)=v_*e^{2\pi it},\qquad
 r(t)=r_{\rm base}e^{2\pi ikt}.
\]
On its phase cover, the straight interpolation from \((t,kt)\)
to
\[
 (\min(2t,1),\,k\max(2t-1,0))
\]
fixes the endpoints. Smooth the one corner relative to them.
The first segment is the source loop at fixed \(r_{\rm base}\);
the second is \(k\) scalar loops at \(v_*\). Their ordinary
and cap endpoint maps are \(q_1^{k\nu}\) and
\(h_\infty^{k\nu}\), the same as the coupled loop, and
\(A_0^m=B_0^\nu\) holds throughout.
A comparison to a different scalar amplitude uses the
separate zero-winding radial path inside the common contracting
range, transporting \(A_0\) and \(F_0\).
Clutch composition in this constructed family gives
\begin{equation}\label{iv:eq:K80:RT18}
 Z_{\mathcal T}(k)=Z_{\mathcal T}(0)
                         +kA_{\mathcal T}^{\rm scalar}.
\end{equation}
For the two relevant fans the scalar values are equal:
the explicit \(n_f=0,1\) fan comparison of
\cref{night:P3K.72} has correction
\(m n_f(n_f-1)/2=0\).
The scalar page in \cref{night:P3K.69} gives
\(A_M^{\rm scalar}=0\) in the good sector and \(3p-1\) in
this reduced sector.

The adjacent-node coefficient on the coupled source annulus is
\begin{equation}\label{iv:eq:K80:EA24}
 c_\lambda(v)=2\lambda_0v^{km},\qquad
 (U,V)\longmapsto(c_\lambda^{-1}U,c_\lambda V).
\end{equation}
Its inverse uses \((c_\lambda U,c_\lambda^{-1}V)\), and its
two windings are \(-km,+km\). Its full derivative is the
displayed diagonal map followed by
\(I-\eta\otimes d\log c_\lambda\), where \(\eta\) is the
physical complex orbit field. Since
\(d\log c_\lambda(\eta)=0\), this rank-one term has square
zero. The path \(I-t\eta\otimes d\log c_\lambda\) has inverse
\(I+t\eta\otimes d\log c_\lambda\). It carries the derivative
while the diagonal phase keeps its entire winding.
The preceding parameter homotopy gives the comparison to the
fixed-scalar cut with these complete endpoint maps.

\item \emph{The proper exterior and finite norm shells.}\label{iv:proof:K80:exterior}
Use the fixed scalar \(r_{\rm base}\) in the preceding
parameter homotopy. Choose a source-base disc \(|T|<\epsilon_T\)
containing the two colliding fibres, and shrink the \(v\)-disc
so that their closures stay inside it. On its compact
complement the resolved source, section and Cartier line are
smooth through \(v=0\), \(q_1\ne0\), and \(B_0\) is invertible.
For a Hermitian norm there is a uniform bound \(C\) on \(B_0\).
The inequality \(|r_{\rm base}|^m C<1\) makes
\(B=r_{\rm base}^mB_0\) contracting. The annulus between a unit
norm hypersurface and its \(B\)-image is a compact fundamental
region, with source boundary \(|T|=\epsilon_T\).

At the root use \(A=r_{\rm base}^{\nu}A_0\) and
\(B=r_{\rm base}^mB_0\). Choose integers \(u_H,w_H\) with
\(\nu u_H+mw_H=1\). Their commuting norm gives
\[
 H=A^{u_H}B^{w_H}=r_{\rm base}H_0,\qquad
 H^m=B,\qquad H^\nu=A .
\]
The norm ratios of \(H_0\) and its inverse are bounded on
the compact resolved source. Decrease the common scalar range
so that \(H\) contracts. Its norm shell is compact and the
physical circle is free: a unit rotation equal to an iterate
of \(H\) has iterate zero by strict contraction.
This applies to both signs and to every finite character in
\cref{iv:eq:K80:root-norm}.
For the outward generator \(h_{\rm out}=H^{-1}\), the single
\(A\)-cut sends the positive \(q_\infty\)-meridian to
\(-\nu h_{\rm out}\) and the suspension meridian to
\(m h_{\rm out}\). Its kernel is the marked primitive class
\(m q_\infty+\nu\gamma_{\rm out}\).

The full \(F_0\) and inverse in
\cref{iv:eq:K80:root-square} identify the ordinary and root
quotient boundaries. They commute with \(B_0\) and physical
scalars. The compact ordinary and root shells therefore give
a proper exterior over the full \(v\)-disc, with its new
source boundary \(|T|=\epsilon_T\).
We attach the finite source graph to that boundary using the
Tate map in step \ref{iv:proof:K80:tate}.
The primitive square, the cyclic graph reset below and the
adjacent-node map are the three coefficient maps on this
attachment. Each is used with its complete scalar and inverse.

\item \emph{The cyclic graph reset and associated charts.}\label{iv:proof:K80:reset}
In the marked chart use
\[
 A=Dz_s,\quad C=Bz_s,\quad
 v=(B-Dz_s)/2,\quad X=Bz_s,\quad
 F_2=1-Bz_s^3-(1-2v)z_s^2.
\]
Translation by \(-G\) gives
\begin{equation}\label{iv:eq:K80:EA18}
 X'=F_2/z_s^2,\quad A'=-F_2/z_s^3,\quad
 B'=B-Dz_s-F_2/z_s^3,\quad D'=-B'/z_s .
\end{equation}
It preserves \(v\) and \(T=D-X^2-(1-2v)X\), and
\(A'B'=X'D'\). The next Cox gauge is
\begin{equation}\label{iv:eq:K80:EA19}
 (\widetilde t_0,\widetilde t_1)=(1,-z_s),\qquad
 (\widetilde s_0,\widetilde s_1)=(A',D').
\end{equation}
In the target gauge \((s_0,s_1)=(z_s,1)\) the coefficient is
\(\xi/z_s^a\); in the next domain gauge it is
\(\widetilde\xi(-z_s)^a\). Their equality gives
\begin{equation}\label{iv:eq:K80:EA20}
 \widetilde\xi=(-1)^a z_s^{-2a}\xi .
\end{equation}
The inverse source map is addition by \(G\), with the inverse
of this coefficient evaluated in its source chart. For \(a=2\)
the two \(r\) arrows give \(\widetilde\xi=\xi/z_s^4\).
The complete two-node change also conjugates this map by the
two \(\kappa^a\) factors of \cref{iv:eq:K80:EA46}.

Its central chart can be determined directly. On the proper
component put
\[
 X=s^2-1,\quad Y=s(s^2-1),\quad z_s=1/s,\quad
 B=s(s^2-1),\quad D=s^2(s^2-1).
\]
Near \(s=-1\), the branch \(\sigma_s=-s\) in the displayed
\(F_\pm\) formulas gives \(F_+=2,\ F_-=0\).
Thus \(z_n=\xi/F_+\ne0\).
At the next target,
\(\widetilde s_0=\widetilde s_1=0\),
\(\widetilde\xi=\xi s^4\ne0\), and
\[
 \widetilde F_+=0,\qquad \widetilde F_-=1-1/s.
\]
The resulting point lies in the complementary \(U\ne0\)
chart, and the coefficient \(z_n\) has its pole there.

For the next two formulas use the intermediate pairs
\(S=(F_+,s_0)\), \(T=(F_-,t_1)\).
The complementary resolution has \(S_0=Uw,\ V=wT_0\).
On \(U=1\) its source functions are
\begin{equation}\label{iv:eq:K80:EA21}
 q_1=wT_0,\qquad
 v=S_1T_1+
          \frac{T_1w-S_1T_0}{2\sqrt{1+S_1T_1}} .
\end{equation}
The primary chart \(V=1\) has the same functions under
\begin{equation}\label{iv:eq:K80:EA22}
 (S_0,S_1,T_1,z_n)=(w,S_1,T_1,T_0).
\end{equation}
The full change in \cref{iv:eq:K80:EA43,iv:eq:K80:EA46}
carries these intermediate source and line coordinates to
the final two-node coordinates. We use that analytic
conjugation on all subsequent collars.

On the logarithmic line-node chain let
\[
 U_j=\frac{w_{\rm lin}}{c_\lambda^jq_1^j},\qquad
 V_j=\frac{c_\lambda^jq_1^{j+1}}{w_{\rm lin}},\qquad
 U_jV_j=q_1,\qquad c_\lambda=2\lambda.
\]
The suspension changes \(j\) to \(j+1\) and has map
\begin{equation}\label{iv:eq:K80:EA11}
 (U_j,V_j)\longmapsto
        (\rho_{\rm C}U_j,\rho_{\rm C}^{-1}V_j).
\end{equation}
Here \(\rho_{\rm C}\) is the Cartier morphism of
\cref{iv:eq:K80:SZ15,iv:eq:K80:SZ16}; it is the identity
on the common Cox coefficient. The adjacent-node map is
\begin{equation}\label{iv:eq:K80:EA23}
 U_{j-1}=c_\lambda q_1U_j,\qquad
 V_{j-1}=(c_\lambda U_j)^{-1}.
\end{equation}
Its inverse is
\(U_j=(c_\lambda V_{j-1})^{-1}\),
\(V_j=c_\lambda q_1V_{j-1}\).
At \((U_j,V_j)=(1,q_1)\), the physical scalar
\((U,V)\mapsto(c_\lambda^{-1}U,c_\lambda V)\)
gives \((q_1,1)\), which is
\cref{iv:eq:K80:EA22}. The index change \(j\mapsto j-1\)
cancels the preceding suspension change. Thus the two charged
coordinate descriptions refer to one point.

The auxiliary and physical weights of the primary coordinates
\((S_0,S_1,T_1,z,V)\), with \(U=S_0z,\ T_0=zV\), are
\[
 (1,1,-1,a-1,-a),\qquad (0,0,0,1,-1).
\]
Those of \((U,w,S_1,T_1,T_0)\) are
\[
 (a,1-a,1,-1,-1),\qquad (1,-1,0,0,0).
\]
At \(a=2\), the primary positive quotient is
\(\operatorname{Tot}(\mathcal O(-1)\oplus\mathcal O(-2)
\to\mathbb P^2)\). Its \(z=1\) origin has charge one.
The primary \(V=1\) origin is in its negative chamber and
has charge two; the complementary \(U=1\) origin is in
its positive chamber and has charge two.
Maintaining either charged gauge under the physical circle
uses auxiliary exponent \(-1/a\). The ordered remaining
coordinates then have weights \((-1,-1,+1,+1)/a\) and the
same residual \(\mu_a\) action.

The ungauged coordinate map is
\begin{equation}\label{iv:eq:K80:EA26}
 (U,w,S_1,T_1,T_0)\longmapsto
 (S'_0,S'_1,T'_1,z',V')
       =(Uw,S_1,T_1,UT_0,U^{-1}).
\end{equation}
Its inverse is
\[
 U=(V')^{-1},\qquad w=S'_0V',\qquad T_0=z'V',
\]
with \(S_1,T_1\) fixed. It intertwines the auxiliary and
physical actions, and preserves all source invariant products,
hence both the intermediate \(v\) formula and the final
\(q_1,q_2\). It carries any chosen radial defining function
and its full derivative by composition. On the charged covers
its \(U=V'=1\) map is the identity. Conjugating both negative
physical coordinates gives the positive Hopf coordinates and
preserves the real eight-dimensional orientation.

The moment functions in these charged gauges are
\[
 \begin{split}
 \mu_{\rm comp}
  &=a+(1-a)|w|^2+|S_1|^2-|T_1|^2-|T_0|^2,\\
 \mu_{\rm prim}
  &=|w|^2+|S_1|^2-|T_1|^2+(a-1)|T_0|^2-a .
 \end{split}
\]
Their sum is
\[
 (2-a)|w|^2+2|S_1|^2-2|T_1|^2+(a-2)|T_0|^2.
\]
The later compact domain specifies its retained and deleted
sides by their radial inequalities.
The scalar in \cref{iv:eq:K80:EA23} commutes with the full
root square and \([A_0,U_{\rm cap}]=1\); thus it transports
both norm signs and every finite character through this
single charged chart.

\item \emph{The finite norm faces and fixed boundary.}\label{iv:proof:K80:metric}
On the stable graph let \(\xi\) have auxiliary weight \(a\),
and give the ruling pairs \(S,T\) weights \(1,-1\).
The transported Fubini--Study divisor metrics give
\begin{equation}\label{iv:eq:K80:EA12}
 N_t=|\xi|\,\|T\|^a,\qquad
 N_s=|\xi|/\|S\|^a,\qquad
 R=\|S\|\|T\|,\qquad N_t=R^aN_s.
\end{equation}
The physical positive map from \(N_t=1\) to \(N_s=1\) is
\begin{equation}\label{iv:eq:K80:EA13}
 (\xi,\xi_{\rm dual})
       \longmapsto(R^a\xi,R^{-a}\xi_{\rm dual}).
\end{equation}
Its inverse uses \(R^{-a},R^a\).
It fixes the source coordinates and
\(\xi\xi_{\rm dual}=q_1\), and commutes with the physical
circle. On \(R\geq\varepsilon>0\) it is smooth, bounded
and extends on both node branches. Its factor at the inner
cut is \(\varepsilon^a\).

For the reduced primary weights write
\[
 \mu_{\rm aux}
  =|S_0|^2+|S_1|^2-|T_1|^2+|z|^2-2|V|^2,\qquad
 \mu_\delta=|z|^2-|V|^2 .
\]
The positive auxiliary orbit is
\[
 (S_0,S_1,T_1,z,V)\mapsto
  (e^\tau S_0,e^\tau S_1,e^{-\tau}T_1,
                              e^\tau z,e^{-2\tau}V).
\]
For \(K>0\), half the derivative of
\(\mu_{\rm aux}+K\mu_\delta\) along this orbit is
\[
 e^{2\tau}(|S_0|^2+|S_1|^2+(1+K)|z|^2)
       +e^{-2\tau}|T_1|^2+(4+2K)e^{-4\tau}|V|^2.
\]
Thus its five positive coefficients are
\(1,1,1,1+K,4+2K\). On the positive stable locus its range
contains every \(c>0\), and the derivative is nonzero.
The equation \(\mu_{\rm aux}+K\mu_\delta=c\) therefore gives
the unique smooth representative of each such real auxiliary
orbit. Passing to the quotient is the inverse to this
choice of representative. All source products are fixed.
Transport the cap metric by \(U_{\rm cap}\); the logarithm
of its positive ratio with \cref{iv:eq:K80:EA12}, averaged
over the finite root group, gives the equivariant metric
interpolation, with reciprocal interpolation for the dual line.

The fixed surface in this chart is
\[
 z=V=0,\qquad (S_0,S_1,T_1)/\mathbb C^*,
 \qquad \text{auxiliary weights }(1,1,-1).
\]
There \(R=\|S\||T_1|\). On \(R=\varepsilon\), choose
\(\|S\|=1\), write \(T_1=\varepsilon e^{i\phi}\), and put
\begin{equation}\label{iv:eq:K80:EA14}
 p=e^{i\phi}(S_0,S_1)\in S^3.
\end{equation}
The inverse chooses any \(\phi\), then
\(S=e^{-i\phi}p,\ T_1=\varepsilon e^{i\phi}\);
different choices give the same auxiliary orbit.
The positive physical spinor \((z,\overline V)\) has frame
\begin{equation}\label{iv:eq:K80:EA15}
 (e^{i(a-1)\phi}z,\ e^{ia\phi}\overline V).
\end{equation}
Before choosing the positive gauge these entries are
\[
 T_1^{a-1}z/\varepsilon^{a-1},\qquad
 \|S\|^{2a}T_1^a\overline V/\varepsilon^a .
\]
They are invariant under the full auxiliary group.
The inverse divides by the displayed nonzero factors.
This specifies the fixed portion as well as the stable
portion of the inner end.

\item \emph{The determinant and spin-c lifts.}\label{iv:proof:K80:spin}
We use the canonical complex \(\operatorname{Spin}^c\)
structure and the physical associated line on the lower arm.
For the source reset, take coordinates \((B,D,z_s)\) in
the first ruling and \((A',D',w')\), \(w'=-z_s\), in the
second. Differentiation of \cref{iv:eq:K80:EA18} gives
\[
 \det\frac{\partial(A',D',w')}{\partial(B,D,z_s)}=-1 .
\]
After the coefficient map in \cref{iv:eq:K80:EA20}, including
the two \(r\) arrows for \(a=2\), the complex four-dimensional
Jacobians are
\begin{equation}\label{iv:eq:K80:EA27}
 J_1=z_s^{-2},\qquad J_2=-z_s^{-4}.
\end{equation}
The corresponding determinant roots are \(z_s^{-1}\) and
\(iz_s^{-2}\), with reciprocal roots on the reverse map.

In the ordered five coordinates of \cref{iv:eq:K80:EA26}
the Jacobian is \(-1\). Since this map intertwines the
auxiliary Euler field, contraction of the five-form with
that field gives the same quotient determinant \(-1\);
its root is \(i\). In the charged gauges the ordered
four-coordinate map is the identity. The determinant of
the auxiliary gauge gives precisely the preceding root.

For the lower normal bundle
\((S^3\times\mathbb C^2)/\{\pm1\}\), the deck changes the
sign of both normal coefficients and the ordered wedge
trivializes its determinant. With \(e_i^2=-1\), the path
\(\operatorname{diag}(e^{it},e^{it})\), \(0\leq t\leq\pi\),
has canonical \(\operatorname{Spin}^c\) endpoint
\begin{equation}\label{iv:eq:K80:EA27a}
 [e_1e_2e_3e_4,-1]=[-e_1e_2e_3e_4,1].
\end{equation}
This is the normal lift \(-\omega_4\).
The other ordered complex two-plane block has the same
lift, giving \(+\omega_8\) on the full charged cover.
The identity in \cref{iv:eq:K80:EA22} carries these ordered
blocks, and \cref{iv:eq:K80:EA27} carries their embedded
collars and normal derivative.

For a path of nonzero physical scalars \(d\), continued from
\(1\), the charged-cover diagonal at \(a=2\) is
\begin{equation}\label{iv:eq:K80:EA28}
 (d^{-1/2},d^{-1/2},d^{1/2},d^{1/2}).
\end{equation}
A positive phase turn has endpoint \(-I_4\).
Its determinant-one spin path has angles
\((-\pi,-\pi,\pi,\pi)\) and acts on occupation degree
\((n_1,n_2,n_3,n_4)\) by
\[
 (-1)^{-n_1-n_2+n_3+n_4}
       =(-1)^{n_1+n_2+n_3+n_4}.
\]
This is the canonical residual \(\mu_2\) action on
\(\Lambda^{0,*}\mathbb C^4\).
Changing the branch of the square root composes with this
same deck and lift. The Hopf coefficient line is
\(\mathcal O(-a)\).

The rank-one homotopy following \cref{iv:eq:K80:EA24}
carries the full derivative of a variable scalar.
The extending logarithms of the theta, Morse and
\(\kappa\) units carry their line and determinant lifts.
They are composed after the complete period and \(r\)
maps. At the cap we use the canonical complex derivative
of the full maps in \cref{iv:eq:K80:root-square}.
These prescriptions fix the chronological lifts on every
collar.

\item \emph{Quaternionic coordinates and complete finite faces.}\label{iv:proof:K80:finite-faces}
The first map from the source Cox pairs to the selected-node
pairs is
\begin{equation}\label{iv:eq:K80:EA31}
 (s,t)\longmapsto(S^{\rm int},T^{\rm int})
                         =((F_+,s_0),(F_-,t_1)).
\end{equation}
Its inverse is the \(F_\pm\) inverse in step
\ref{iv:proof:K80:two-node}. It preserves both ruling ideals:
with \(d_s=(\sigma_s+1)/2\),
\[
 \begin{split}
 F_+&=d_s s_1+s_0\left(-d_s-
             \frac{s_0(t_0+t_1)}{2(\sigma_s+1)}\right),\\
 F_-&=d_s t_0+t_1\left(d_s-
             \frac{t_1(s_1-s_0)}{2(\sigma_s+1)}\right).
 \end{split}
\]
The two coefficient determinants are \(-d_s,d_s\).
Thus \((F_+,s_0)=(s_0,s_1)\) and
\((F_-,t_1)=(t_0,t_1)\) as ideals, and both projective
rulings lift. The full Jacobian is \(-\sigma_s\).
Compose this with the maps in \cref{iv:eq:K80:EA43,iv:eq:K80:EA46};
the pairs \(S,T\) below denote the resulting two-node pairs.
The intermediate common coefficient \(\xi\), its two \(r\)
maps, and the final \(\kappa^a\) factor are included in
this composition.

Transport the divisor metrics by these maps.
Their bounded positive ratio on the stable collar gives a
real logarithmic interpolation, averaged over the finite
root group on the cap. The norm identity is
\(N_t=R^aN_s,\ R=\|S\|\|T\|\).
The physical positive scaling preserves the unit directions.

In these final pairs set
\[
 u=S_0+jS_1,\qquad c=T_0+j\overline{T_1},\qquad
 \widehat u=u/\|S\|,\quad \widehat c=c/\|T\|.
\]
Then
\begin{equation}\label{iv:eq:K80:EA32}
 q_H=\widehat u\widehat c,\qquad
 h=\widehat u i\widehat u^{-1},\qquad
 k=\widehat c^{-1}i\widehat c,\qquad
 h=q_H kq_H^{-1}.
\end{equation}
This gives the ruling map with its normal quaternion \(q_H\).

In the primary \(V=1\) gauge, \(T_0=z\).
Conjugate the two negative physical coordinates and put
\[
 p=\overline{S_0}+j\overline{S_1}=juj^{-1},\qquad
 q_{\rm alt}=z-jT_1=j\overline c\,j^{-1}.
\]
Both have the positive right circle action and the common
\(\mu_a\) quotient. Their projective and unit ratios are
\begin{equation}\label{iv:eq:K80:EA33}
 w_{\rm alt}=p q_{\rm alt}^{-1}
       =\frac{j(uc)j^{-1}}{\|T\|^2},\qquad
 g_{\rm alt}=\frac{w_{\rm alt}}{|w_{\rm alt}|}
       =jq_Hj^{-1}.
\end{equation}
The two Hopf base coordinates are
\begin{equation}\label{iv:eq:K80:EA34}
 h_{\rm alt}=-jkj^{-1},\qquad
 h'_{\rm alt}=-jhj^{-1}.
\end{equation}
Hence \(h'_{\rm alt}=g_{\rm alt}h_{\rm alt}g_{\rm alt}^{-1}\).
The minus signs are the two degree-\(-1\) antipodal maps of
\(S^2\), composed with the indicated quaternionic rotations.
The Hopf coefficient identity is
\begin{equation}\label{iv:eq:K80:EA35}
 g_{\rm alt}\frac{q_{\rm alt}}{|q_{\rm alt}|}
                  =\frac p{|p|}.
\end{equation}

The other charged atlas has
\(q_{\rm root}=T_1+jz=jq_{\rm alt}\).
The map \((z,-T_1)\mapsto(T_1,z)\) is complex linear of
determinant one, with its inverse obtained by the opposite
constant rotation. Its dictionary is
\begin{equation}\label{iv:eq:K80:EA36}
 g_{\rm root}=-jq_H,\quad h_{\rm root}=-k,\quad
 h'_{\rm root}=-jhj^{-1},\qquad
 g_{\rm root}\frac{q_{\rm root}}{|q_{\rm root}|}
                         =\frac p{|p|}.
\end{equation}
The other quaternionic hemisphere has \(w'=w^{-1}\).
It describes the same charged point by
\[
 (p,q)=(rwu,ru)=(r'u',r'w'u'),\qquad
 r'=|w|r,\quad u'=wu/|w|.
\]
The inverse formulas exchange \(w,w'\) and the two positive
radii. A chosen radial shape determines the displayed positive
radius uniquely. Thus these maps keep both source functions
through their inverse Cox maps. The two complex conjugations
have total real orientation sign \(+1\).
For \(a=2\), the physical line is carried to \(\mathcal O(-2)\)
by \([u,c_{\rm lin}]\mapsto c_{\rm lin}u^{\otimes2}\);
the inverse takes the coefficient in the chosen Hopf frame.
Its dual is the evaluation-dual line \(\mathcal O(2)\).
The determinant roots are those of step
\ref{iv:proof:K80:spin}, including the constant sign of
\(-\sigma_s\). The full cap square and the scalar
\(c_\lambda\) accompany this seam.

Impose the finite norm cuts after the node reindexing, in
the complementary \(U_j=1\) gauge. Its ordered pairs are
\(S=(w,S_1),\ T=(T_0,T_1)\), and
\begin{equation}\label{iv:eq:K80:EA37}
 N_t=\|T\|^a,\qquad N_s=\|S\|^{-a},\qquad R=\|S\|\|T\|.
\end{equation}
The map in \cref{iv:eq:K80:EA26} sends it to \(V'=1\) with
the same pairs. Before fixing this gauge, the transported
common coefficient is
\begin{equation}\label{iv:eq:K80:EA38}
 \xi=(V')^{-1},\qquad U'=q_1/(V').
\end{equation}
Thus the transported norms are
\(|V'|^{-1}\|T'\|^a\) and
\(|V'|^{-1}/\|S'\|^a\).
The full \(c_\lambda\) map and the index \(j\mapsto j-1\)
precede these formulas.

For a small charged radius \(r_c>0\), the complete faces are
\begin{equation}\label{iv:eq:K80:EA39}
 \begin{split}
 H_t(r_c)&=\{N_t=r_c^a,\ R\leq r_c^2\}
         =(D^4_S(r_c)\times S^3_T(r_c))/\mu_a,\\
 H_s(r_c)&=\{N_s=r_c^{-a},\ R\leq r_c^2\}
         =(S^3_S(r_c)\times D^4_T(r_c))/\mu_a .
 \end{split}
\end{equation}
In the positive quaternionic coordinates these are
\(|p|\leq|q|=r_c\) and \(|q|\leq|p|=r_c\).
Their common face has \(|p|=|q|=r_c\), with the maps in
\cref{iv:eq:K80:EA33,iv:eq:K80:EA34,iv:eq:K80:EA35,iv:eq:K80:EA36}. Round the product-ball corner by its
two norm defining functions.

On \(R>0\) the end map is
\begin{equation}\label{iv:eq:K80:EA40}
 d=(R/r_c^2)^a,\qquad
 (S,T)\longmapsto(d^{-1/a}S,d^{1/a}T).
\end{equation}
It takes \((\|S\|,\|T\|)=(s,r_c)\) to \((r_c,s)\),
fixes all source products and the unit quaternion directions,
and has inverse with the reciprocal powers of \(d\).
At \(R=\varepsilon>0\) the factor is constant.
The two \(R=0\) cores are included as their respective
full-face boundary pieces in \cref{iv:eq:K80:EA39}.

For the physical real-orbit field
\(\eta=-S\partial_S+T\partial_T\), the forward contracting
suspension has direction \(-\eta\).
On \(H_t\) it differentiates \(\|T\|^2-r_c^2\) to
\(-2r_c^2\); on \(H_s\) it differentiates
\(\|S\|^2-r_c^2\) to \(2r_c^2\).
With the end orientation defined by contraction with that
forward field, target minus source is the positive boundary
of
\begin{equation}\label{iv:eq:K80:EA41}
 (D^4_S(r_c)\times D^4_T(r_c))/\mu_a .
\end{equation}
The scalar phase is tangential and carries the lift in
\cref{iv:eq:K80:EA28}.
This fixes the sign with the full real coordinate map,
the two sphere antipodal maps and the hemisphere inversion.

\item \emph{The positive moment domain and its two arms.}\label{iv:proof:K80:positive}
For \(a=2\), the positive auxiliary quotient is
\begin{equation}\label{iv:eq:K80:EA16}
 W=\operatorname{Tot}\!\left(
 \mathcal O(-1)\oplus\mathcal O(-2)
       \longrightarrow\mathbb P^2_{[S_0:S_1:z]}\right).
\end{equation}
The quotient map sends \(s=(S_0,S_1,z)\ne0\), \(T_1,V\)
to \((\mathbb Cs,T_1s,V s^{\otimes2})\).
Its inverse chooses a nonzero frame \(s\) of that line and
takes the two fibre coefficients; changing \(s\) gives
exactly the auxiliary orbit. The unique positive representative
on the moment graph is proved in step
\ref{iv:proof:K80:metric}.
The physical action has weight \(1\) on \(z\), \(-1\) on
\(V\), and zero on the other coordinates.
Solving for an auxiliary compensator gives its fixed surface
\(z=V=0\), and the isolated point with
\(S_0=S_1=T_1=V=0,\ z=1\).

The final two-node source function is
\begin{equation}\label{iv:eq:K80:EA17}
 \widetilde v=q_1-q_2=S_0zV-S_1T_1,\qquad
 v=\psi(\widetilde v).
\end{equation}
The two coefficients in the fibre directions vanish together
only at \([1:0:0]\) and \([0:0:1]\).
In each affine base chart the function is \(xw-yz\), so these
are its nondegenerate critical points. The first lies on
the fixed surface; the second is the isolated fixed point.

Put
\begin{equation}\label{iv:eq:K80:RT19}
 H=|S_0|^2+|S_1|^2+|z|^2,\qquad
 \rho^2=H|T_1|^2+H^2|V|^2,\qquad
 R^2=(|S_0|^2+|S_1|^2)(|T_1|^2+|zV|^2).
\end{equation}
Under the auxiliary action,
\[
 (S_0,S_1,z,T_1,V)\mapsto
 (\lambda S_0,\lambda S_1,\lambda z,
                         \lambda^{-1}T_1,\lambda^{-2}V),
\]
these two radii and \(A=|z|^2/H\) are invariant.
The radius \(\rho\) is the Fubini--Study disk-bundle norm.
For \(0<\varepsilon^2/r_0^2<1/4\), the set
\begin{equation}\label{iv:eq:K80:RT20}
 \mathcal A_{\varepsilon,r_0}
           =\{\rho\leq r_0,\ R\geq\varepsilon\}\subset W
\end{equation}
is compact and circle invariant, with the displayed source
functions and physical line restricted to it.

Set \(b_\rho=H|T_1|^2,\ c_\rho=H^2|V|^2\).
Then \(\rho^2=b_\rho+c_\rho\) and
\(R^2=(1-A)(b_\rho+Ac_\rho)\).
On \(\rho=r_0\), write
\(t_\rho=b_\rho/(b_\rho+c_\rho)\). Thus
\begin{equation}\label{iv:eq:K80:RT21}
 R^2/r_0^2=(1-A)\{A+(1-A)t_\rho\}=:f(A,t_\rho).
\end{equation}
The simultaneous fibre-radial derivative of \(R^2\) is
\(2R^2\). On the radial sphere,
\(\partial_{t_\rho}f=(1-A)^2\), so there is no interior
critical point. On \(T_1=0\) the function is \(A(1-A)\),
with nonzero critical value \(1/4\). On \(V=0\) it is
\(1-A\), with endpoint values \(0,1\); the remaining
coordinate endpoints give the same values.
Hence the two faces in \cref{iv:eq:K80:RT20} are regular
and transverse, and they admit invariant rounding in their
two defining functions.

For \(\eta_0=\varepsilon^2/r_0^2\), put
\(A_\pm=(1\pm\sqrt{1-4\eta_0})/2\).
The sublevel \(f\leq\eta_0\) has exactly two arms:
\(A\leq A_-\) or \(A\geq A_+\).
On the upper arm, increasing \(A\) to one decreases \(f\).
On the lower arm, decreasing \(A,t_\rho\) decreases \(f\):
using the allowed bound on \(t_\rho\) gives
\[
 \partial_A f\geq
           (1-A-2\eta_0)/(1-A)>0 .
\]
These monotone coordinates give the tubular contractions
onto the two cores.

At the upper core use \(z=1\).
Its core is \(S^3\) in \((T_1,V)\), with normal coordinates
\((S_0,S_1)\), and physical weights \(+1,+1\) on the core
and \(-1,-1\) on the normal.
At the lower core use \(V=1\) with its residual \(\mu_2\).
Its core is \(S^3/\{\pm1\}=\mathbb RP^3\), and its normal
bundle is
\begin{equation}\label{iv:eq:K80:RT22}
 (S^3\times D^4)/\{(S,c)\sim(-S,-c)\}.
\end{equation}
The physical weights are \(-1/2\) on the core and \(+1/2\)
on \((T_1,z)\). The two cores therefore have charges one
and two with the spin-c maps already fixed.

Choose \(2\varepsilon<r_1<\rho_0\) and use the complete
positive domain
\begin{equation}\label{iv:eq:K80:EA48}
 \begin{split}
 \mathcal D={}&\{\rho\leq r_1\}\\
 &{}\cup\{r_1\leq\rho\leq\rho_0,\ R\geq\varepsilon\}\\
 &{}\cup\{r_1\leq\rho\leq\rho_0,\ A\geq1/2\}.
 \end{split}
\end{equation}
On \(A=1/2\), \cref{iv:eq:K80:RT21} gives
\(R^2/\rho^2\geq1/4\). Thus for \(\rho\geq r_1\)
that interface lies in \(R>\varepsilon\) and is interior
to the union. Below \(r_1\) the whole disk bundle occurs.
All gluing maps in this union are identity inclusions in \(W\).

In \(z=1\), its upper part has \(\|S\|^2\leq1\), and
\begin{equation}\label{iv:eq:K80:EA49}
 \begin{gathered}
 \rho^2=(1+\|S\|^2)|T_1|^2+
                 (1+\|S\|^2)^2|V|^2,\qquad
 R^2=\|S\|^2(|T_1|^2+|V|^2),\\
 q_1=S_0V,\qquad \widetilde v=S_0V-S_1T_1 .
 \end{gathered}
\end{equation}
It contains the full fibre \(S=0,\ \rho\leq\rho_0\),
including the single charge-one origin. A small round ball
around this point lies in \(\rho<r_1\).
The entire zero section and the exceptional disk of the fixed
surface also lie below \(r_1\).
On the fixed surface \(z=V=0\), one has \(R=\rho\);
therefore its remaining part is in the middle piece of
\cref{iv:eq:K80:EA48}. This is the local part of the whole
surface \(F\).

The sole removed horn is
\[
 r_1<\rho\leq\rho_0,\qquad A<1/2,\qquad R<\varepsilon .
\]
At each radius it is the lower arm, since
\(\varepsilon^2/\rho^2<1/4\).
Its boundary has the two radial cuts and the side
\(R=\varepsilon\).
Finally
\[
 |q_1|+|q_2|
   =|S_0T_0|+|S_1T_1|\leq\|S\|\|T\|=R .
\]
The inverse base map gives \(|v|\leq C R\) and
\(|T|\leq C'R\) on the chosen bidisc.
Hence the region \(R\leq\varepsilon\) can be chosen disjoint
from both prescribed outer source boundaries.
Their source, line and family maps extend unchanged to this
attachment.

\item \emph{The charged annulus and lower-horn boundary.}\label{iv:proof:K80:horn}
In the lower \(V=1\) chart put \(x=(S_0,S_1,z)\) and
\[
 H=\|x\|^2,\quad b_\rho=H|T_1|^2,\quad c_\rho=H^2,\quad
 u_\rho=\frac{b_\rho}{b_\rho+c_\rho},\quad
 \sigma_\rho^2=\|x\|^2+|T_1|^2 .
\]
Then
\begin{equation}\label{iv:eq:K80:EA29}
 \rho=\sigma_\rho^2\sqrt{1-u_\rho}.
\end{equation}
Indeed both squares equal \(H(H+|T_1|^2)\).
On the closed lower horn
\(u_\rho\leq(\varepsilon/r_1)^2<1/4\).
Choose a smooth angular cutoff \(\chi_\rho=1\) on a
neighbourhood of that sublevel, supported in \(u_\rho<1/2\),
and set
\[
 f_\rho=1-\chi_\rho(1-\sqrt{1-u_\rho})>0 .
\]
The complete charged shape
\(\sigma_\rho^2f_\rho=\rho_0\) is smooth and star-shaped.
It is invariant under the physical circle and residual
\(\mu_2\). On the entire horn its defining function,
including its derivative, equals \(\rho\).

For a positive inner squared radius \(s_{\rm in}<\rho_0\)
the resulting annulus is
\begin{equation}\label{iv:eq:K80:EA30}
 \mathcal A_f(s_{\rm in})
    =\{s_{\rm in}\leq\sigma_\rho^2\leq\rho_0/f_\rho\}/\mu_2 .
\end{equation}
The local shape comparison uses \(s_{\rm in}=\rho_0/2\);
the horn construction uses \(s_{\rm in}=r_1/2\).
Both give disjoint boundary faces of positive width.
The inner boundary is a round charged link and the outer
boundary is the complete shape. Source functions, the
physical line and the canonical complex spin-c structure
are restricted from the charged chart.
The physical circle is free on this annulus: after the
residual \(\mu_2\) quotient its nonzero coordinate weights
are \(\pm1\). Product collar connections give equal
physical characteristic integrals on its two boundaries.
The map in \cref{iv:eq:K80:EA26} transports the whole defining
function, its outward normal and its line lift to the
complementary chart.

Let \(\mathcal H\) be the closure of the horn removed from
\(\mathcal D\). Write \(H_r,H_f,H_s\) for its rim
\(\rho=\rho_0\), floor \(\rho=r_1\), and side
\(R=\varepsilon\), respectively. With the ambient complex
orientation and positive radial coordinate conventions,
\begin{equation}\label{iv:eq:K80:EA50}
 \partial\mathcal H=H_r-H_f+H_s .
\end{equation}
Consequently
\begin{equation}\label{iv:eq:K80:EA51}
 \partial\mathcal D
       =\Sigma_{\rho_0}-H_r+H_f-H_s .
\end{equation}
The whole horn has \(V\ne0\), and
\(\sigma_\rho^2\geq\rho\geq r_1\) there.
Thus it is contained in \(\mathcal A_f(r_1/2)\), strictly
above the inner round link, and meets its outer boundary
exactly at \(H_r\). Define
\(\mathcal C=\mathcal A_f(r_1/2)\setminus
                  \operatorname{int}\mathcal H\).
Its complete boundary is
\begin{equation}\label{iv:eq:K80:EA52}
 \partial\mathcal C
       =Y_f-Y_{\rm round}-H_r+H_f-H_s .
\end{equation}
Glue \(\mathcal D\) to \(-\mathcal C\) along \(H_f,H_s\)
using the source, line and normal maps above.
The two equal faces cancel after reversal.
The remaining outer face is
\[
 (\Sigma_{\rho_0}\setminus\operatorname{int}H_r)
   \cup_{\partial H_r}
       -(Y_f\setminus\operatorname{int}H_r),
\]
and the additional full face is one positive
\(Y_{\rm round}\), of charge \(a=2\).

The charged pieces use the two full faces in
\cref{iv:eq:K80:EA39}, the quaternionic transitions and the
coefficient \(\xi=(V')^{-1}\).
The mixed face also contains its fixed \(S^3\) tube and its
upper \(z=1\) part, whose maps are given next.
All fixed strata belong to \(\mathcal D\);
\(\mathcal C\) and its gluing faces are free.
The exceptional disk belongs to the single whole surface
\(F\), and the upper origin is the single charge-one point.

Product collars are obtained from the invariant boundary
functions and an averaged line connection.
The source functions agree on each gluing face.
In a collar coordinate \((x,t)\), use the common face
value on a smaller collar and interpolate to the ambient
source map by a smooth cutoff flat at the gluing face.
Explicitly each invariant base component is
\(f(x,0)+\chi(t)(f(x,t)-f(x,0))\), with \(\chi=0\)
near the face and \(\chi=1\) away from the smaller collar.
This real extension is supported inside the source
neighbourhood isolated by the preceding \(R\)-bound.
The line and derivative maps are constant in the product
collar. On \(-\mathcal C\) the spin-c collar is obtained
by reflection in its global outward real normal.
This fixed reflection carries the lift of step
\ref{iv:proof:K80:spin} throughout the collar.

\item \emph{The mixed fixed and free outer boundary.}\label{iv:proof:K80:mixed}
On a small invariant tube around the fixed \(S^3\) in
\(\rho=\rho_0\), use \(\|S\|=1\) and
\(T_1=t e^{i\phi}\), \(t>0\). Put
\begin{equation}\label{iv:eq:K80:EA53}
 p=e^{i\phi}S,\qquad
 \zeta=e^{i\phi}z,\qquad
 \omega=e^{2i\phi}\overline V,\qquad \|p\|=1 .
\end{equation}
These are invariant under the remaining auxiliary circle.
The exact inverse takes the positive square root
\begin{equation}\label{iv:eq:K80:EA54}
 t^2=\frac{\rho_0^2}{1+|\zeta|^2}
                   -(1+|\zeta|^2)|\omega|^2
\end{equation}
and any representative \(\phi\), then uses
\(S=e^{-i\phi}p,\ z=e^{-i\phi}\zeta,\
V=e^{2i\phi}\overline\omega\).
Changing \(\phi\) is the auxiliary identification.
For a small normal disk this is a product tube including
its zero section. The source functions are
\begin{equation}\label{iv:eq:K80:EA55}
 q_1=p_0\zeta\overline\omega,\qquad
 q_2=p_1t,\qquad \widetilde v=q_1-q_2 .
\end{equation}
The physical circle multiplies \(\zeta,\omega\) by the
same positive phase. They are the spinor coefficients of
\cref{iv:eq:K80:EA15}, with the conjugation of the negative
complex normal explicitly included.
Their relation to the original complex normal is the
displayed invertible real-linear coefficient map.
Moreover,
\begin{equation}\label{iv:eq:K80:EA56}
 R^2=\frac{\rho_0^2}{1+|\zeta|^2}-|\omega|^2 .
\end{equation}
Choose the tube so that \(R>\rho_0/2>\varepsilon\).
Its free punctured part meets the norm strip with the
same positive scalar
\(d=(R/r_c^2)^a\), acting by
\((z,V)\mapsto(dz,d^{-1}V)\).
The inverse uses \(d^{-1},d\), and the map extends to
\(z=V=0\). It fixes source invariants, with the positive
diagonal and rank-one derivatives already described.

The fixed \(S^3\) joins the rest of \(F\) through the
blowup immersion, two-node map and Cartier \(r\) map.
Its global boundary is \(S^2\times S^1\).
The product cap and its full normal clutch are constructed
in step \ref{iv:proof:K80:caps}.

On \(z\ne0\), the upper chart has
\begin{equation}\label{iv:eq:K80:EA57}
 s_i=S_i/z,\qquad t=zT_1,\qquad w=z^2V .
\end{equation}
It has physical weights \((-1,-1,+1,+1)\), and
\begin{equation}\label{iv:eq:K80:EA58}
 q_1=s_0w,\qquad q_2=s_1t,\qquad
 \rho^2=(1+\|s\|^2)|t|^2+(1+\|s\|^2)^2|w|^2 .
\end{equation}
Its inverse chooses any nonzero \(z\) and recovers
\(S_i=zs_i,\ T_1=t/z,\ V=w/z^2\), modulo the auxiliary
action. It includes the full fibre \(s=0\).
On \(w\ne0\) the map to the \(V=1\) cover is
\begin{equation}\label{iv:eq:K80:EA59}
 (s_0,s_1,t,w)\longmapsto
       (\sqrt w\,s_0,\sqrt w\,s_1,t/\sqrt w,\sqrt w).
\end{equation}
The inverse is \(w=z^2,\ s_i=S_i/z,\ t=T_1z\).
The two roots differ by the residual \(\mu_2\) action.
The auxiliary transformation multiplies a tensor Cartier
coefficient of weight \(a\) by \((\sqrt w)^a\), with the
reciprocal on the inverse. This carries both source
products, physical action and canonical complex lift.

On \(T_1\ne0\), use coordinates
\begin{equation}\label{iv:eq:K80:EA60}
 (A_u,B_u,C_u,D_u)
          =(T_1S_0,T_1S_1,T_1z,T_1^{-2}V).
\end{equation}
Their physical weights are \((0,0,+1,-1)\), and
\(q_1=A_uC_uD_u,\ q_2=B_u\).
The upper-chart map is
\begin{equation}\label{iv:eq:K80:EA61}
 (s_0,s_1,t,w)\longmapsto
            (ts_0,ts_1,t,w/t^2).
\end{equation}
Its inverse is
\(s_0=A_u/C_u,\ s_1=B_u/C_u,\ t=C_u,\
w=C_u^2D_u\).
This includes the entire \(w=0,t\ne0\) core.
On \(D_u\ne0\), choose \(h_u^2=D_u\). The charged-cover
map is
\begin{equation}\label{iv:eq:K80:EA62}
 (S_0,S_1,T_1,z)
               =(h_uA_u,h_uB_u,h_u^{-1},h_uC_u).
\end{equation}
Its inverse uses
\(h_u=T_1^{-1}\), \(D_u=h_u^2\), and
\((A_u,B_u,C_u)=(S_0,S_1,z)/h_u\).
The two choices are the same residual \(\mu_2\) orbit.
In the indicated order its Jacobian is \(1/2\).
Thus the charged contraction form
\(-2\,dS_0\wedge dS_1\wedge dT_1\wedge dz\)
pulls back to
\(-dA_u\wedge dB_u\wedge dC_u\wedge dD_u\).
This gives the canonical spin-c overlap with its root deck.

There is a further free-line chart through \(w=0,t\ne0\).
On its dense overlap the source coordinate is \(S=s_0/s_1\)
and the tensor coefficient is \(\xi=s_0/s_1^2\).
The full Tate/Cartier maps give
\begin{equation}\label{iv:eq:K80:EA63}
 \begin{gathered}
 W_0=s_0t/u_P,\quad Z_0=u_Gs_1w,\quad
 V_0=E_+^2s_0/s_1^2,\\
 Q=q_1q_2u_Q,\quad P=u_P/q_2,\quad u_G=u_Qu_P .
 \end{gathered}
\end{equation}
Apply the complete inverse period and then the character map
\begin{equation}\label{iv:eq:K80:EA64}
 (Z_0,V_0)\longmapsto(Z_0/Q,V_0/P^2)
             =(1/W_0,V_0/P^2),\qquad
 (Z,V)\longmapsto(Z^{-1},ZV).
\end{equation}
The character map is its own inverse; the inverse period
map is \(h\).
The resulting coordinates are
\begin{equation}\label{iv:eq:K80:EA65}
 Z_t=s_0t/u_P,\quad T_t=u_Pw/t,\quad
 L_t=E_+^2t/u_P,\quad q_2=s_1t,\qquad q_1=Z_tT_t .
\end{equation}
Here \(L_t\ne0\), and their inverse is
\begin{equation}\label{iv:eq:K80:EA66}
 t=u_PL_t/E_+^2,\quad w=T_tL_t/E_+^2,\quad
 s_0=E_+^2Z_t/L_t,\quad
 s_1=E_+^2q_2/(u_PL_t).
\end{equation}
The units are evaluated on the source chart \((Z_t,T_t,q_2)\)
and are independent of \(L_t\).
For example the theta arguments become
\[
 S=PZ_t,\quad QS=u_GZ_t^2T_t,\quad
 Q/S=T_tq_2^2u_Q/u_P,\quad
 S/P=Z_t,\quad Q/Z_t=T_tq_2u_Q .
\]
After extracting \(1-S\), their product factors and
logarithms extend on the chosen \(t\)-dominant collar.
This proves the extension of both coordinate maps through
\(w=0\).

The lattice map is
\begin{equation}\label{iv:eq:K80:EA67}
 J=\begin{pmatrix}-1&0\\1&1\end{pmatrix},\qquad
 \widehat J(x,y,h)=(-x,x+y,h).
\end{equation}
It sends the two triangles of \(T_0\) as follows:
\[
 \begin{split}
 \{0,e_1,e_2\}&\longmapsto
              \{e_1,e_2,e_1+e_2\}-e_1,\\
 \{e_1,e_2,e_1+e_2\}&\longmapsto
              \{0,e_1,e_2\}-e_1+e_2 .
 \end{split}
\]
The integral translations belong to these cone maps.
The preceding period is the full \((Q,P^2)\) map, and
every new period is its conjugate through
\cref{iv:eq:K80:EA64}.
The source equations are
\begin{equation}\label{iv:eq:K80:EA68}
 W_0=Z_t,\qquad Z_0=u_Qq_2T_t,\qquad q_1=Z_tT_t.
\end{equation}
This is the \((Z_0,q_2)\) ruling. The next step compares
it to the marked \((W_0,q_2)\) ruling by the two projections
of the translation graph.

\item \emph{The upper closing map and indexed ordinary end.}\label{iv:proof:K80:upper}
At the fixed nonzero scalar \(c_\lambda=2\lambda\), the
reduced suspension and its inverse on the source torus are
\begin{equation}\label{iv:eq:K80:EA69}
 \begin{split}
 B:(Z,V)&\longmapsto
       (P^{-1}Z,c_\lambda q_1c_X^{-2}V),\\
 B^{-1}:(Z,V)&\longmapsto
       (PZ,c_X^2V/(c_\lambda q_1)).
 \end{split}
\end{equation}
Here \(c_X=q_2u_X\) and its square includes the two \(r\)
maps in \cref{iv:eq:K80:SZ16,iv:eq:K80:SZ43}.
Write \((W,T,L)=(Z_t,T_t,L_t)\).
Before applying the inverse suspension the coefficients are
\begin{equation}\label{iv:eq:K80:EA70}
 Z_0=q_2u_QT,\qquad
 V_0=P^2WL=u_P^2WL/q_2^2.
\end{equation}
Direct substitution gives
\begin{equation}\label{iv:eq:K80:EA71}
 Z_{\rm pre}=u_GT,\qquad
 W_{\rm pre}=q_2W/u_P,\qquad
 V_{\rm pre}=\frac{u_P^2u_X^2}{c_\lambda T}L .
\end{equation}
The marked source coordinates are now
\(S=PW_{\rm pre}=W\) and \(T\).
Thus addition by \(G\), the source part of \(B^{-1}\),
carries the \((Z_0,q_2)\) ruling to the prescribed
\((W_{\rm pre},q_2)\) ruling. This is the inverse of
\cref{iv:eq:K80:SZ14,iv:eq:K80:EA18}; both graph
projections keep \(q_1,q_2,v\).

The appropriate indexed edge is
\begin{equation}\label{iv:eq:K80:EA72}
 \{(0,0,1),(1,-1,1)\}
       =\{(1,0,1),(0,1,1)\}-(0,1,0).
\end{equation}
Its regular chart is
\begin{equation}\label{iv:eq:K80:EA73}
 x=Z_{\rm pre},\qquad y=q_1/Z_{\rm pre},\qquad
 L_{\rm pre}=Z_{\rm pre}V_{\rm pre},\qquad
 xy=q_1,\quad L_{\rm pre}\ne0.
\end{equation}
The inverse is \(Z_{\rm pre}=x,\ V_{\rm pre}=L_{\rm pre}/x\)
on the source torus, with its regular edge extension.
The invertible character \(ZV\) is the height translate
of \(ZV/q_1\) on the unshifted edge. This is exactly the
one index change \(j\mapsto j-1\) already present in
\(B^{-1}\).

Consequently the complete upper coefficient map is
\begin{equation}\label{iv:eq:K80:EA74}
 (W,T,q_2,L)\longmapsto(W,T,q_2,F_u(WT,q_2)L),\qquad
 F_u=\frac{u_Gu_P^2u_X^2}{c_\lambda}.
\end{equation}
It has determinant \(F_u\), and its inverse multiplies
by \(F_u^{-1}\).
The constants in the Tate map give \(F_u(0)=1/c_\lambda\).
The ratio \(F_u/F_u(0)\) has an extending logarithm, while
the full scalar and its phase remain in \(F_u(0)\).
The map extends through \(T=0,W=0\) and the entire
\(t\)-dominant upper core.
The physical weight of \(L\) and of \(L_{\rm pre}\) is
positive one, so this arrow carries the physical line
with its prescribed character.

The radial face has the cover \(V\ne0\) and \(T_1\ne0\).
In the latter chart its free part is \(C_u\ne0\) or
\(D_u\ne0\). The \(D_u\)-part is
\cref{iv:eq:K80:EA62}. The \(C_u\)-part is the upper chart
with \(t=C_u\ne0\), carried through
\cref{iv:eq:K80:EA65,iv:eq:K80:EA74} to the indexed end.
The remaining \(C_u=D_u=0\) is the fixed tube.
Its map to the \(T_1\)-chart is
\begin{equation}\label{iv:eq:K80:EA75}
 (A_u,B_u,C_u,D_u)
             =(t p_0,t p_1,t\zeta,\overline\omega/t^2).
\end{equation}
It gives \(q_1=p_0\zeta\overline\omega,\ q_2=t p_1\).
On \(z\ne0\) its inverse change is
\cref{iv:eq:K80:EA61}; on \(V\ne0\) it is
\cref{iv:eq:K80:EA62}.
Hence these formulas agree on every pairwise and triple
overlap, including the full source functions and line
coefficients. The \(r,\kappa\) factors enter \(E_+\) and
the \(c_X^2\) coefficient before these arrows.

The norm strips attach along \(R\geq\varepsilon\) by
\(d=(R/r_c^2)^a\).
To transport the cut down to the upper core, choose a
smooth cutoff \(\chi_R\) equal to one for
\(R\geq\varepsilon\) and zero near
\(R\leq\varepsilon/2\), and put
\begin{equation}\label{iv:eq:K80:EA76}
 \widetilde d(R)=
    \exp\!\left(\chi_R(R)a\log(R/r_c^2)\right),
 \qquad \widetilde d=1\quad\text{near }R=0.
\end{equation}
The physical real-orbit map with this coefficient and its
reciprocal preserves \(q_1,q_2\), since \(R\) is invariant
on that orbit. It equals the norm map on the full attachment
collar and the identity near the upper core.
The two full charged cores remain the respective faces of
\cref{iv:eq:K80:EA39}.

The inverse cap compatibility is
\begin{equation}\label{iv:eq:K80:EA77}
 F_0B^{-1}=(c_\lambda h_\infty)^{-1}
                        U_{\rm cap}^{-1}F_0,\qquad
 q_1=q_\infty^{-1}h_\infty.
\end{equation}
This is the inverse of \cref{iv:eq:K80:root-square},
with the complete root, Cartier, norm and finite character.
The Tate period \((Q,P^2)\) is transported through \(F_0\)
as that same full arrow.
The cut functions are transported on the cap overlap and
averaged over its finite group. The bound in step
\ref{iv:proof:K80:positive} places the small-\(R\) change
away from this annulus.

For the canonical spin-c map, use the complex derivative
of \cref{iv:eq:K80:EA69}, the edge chart and the unit
\(F_u\). Its constant is \(1/c_\lambda\), and the
logarithm of \(F_u/F_u(0)\) carries the remaining factor.
On the charged overlap the square roots differ by the
canonical residual \(\mu_2\) lift; on the fixed tube the map in
\cref{iv:eq:K80:EA75} uses the displayed real positive
spinor map. The determinant factors in
\cref{iv:eq:K80:EA27,iv:eq:K80:EA62,iv:eq:K80:EA74}
therefore compose on triple overlaps in the stated order.
The fixed tube joins \(F\) before its single product cap
is attached.

\item \emph{The finite boundary construction.}\label{iv:proof:K80:assembly}
We now use \(a=2,b=1\) and the fixed scalar
\(r_{\rm base}\) obtained in step \ref{iv:proof:K80:scalar}.
Take the compact source translation graph with its two
proper projections. Away from the central curve its maps
are the addition and Cartier formulas of step
\ref{iv:proof:K80:source}. At the central curve use both
projective charts: the domain ruling includes \(t_1=0\)
at \(O\), and the target ruling includes both divisor
charts of \(G\). Hence the whole proper component and
whole exceptional component occur.
The two-node map supplies their analytic neighbourhood.
On the compact complement of that neighbourhood the
source and line arrows are isomorphisms between the two
projections. Transport an ordinary norm cut by them.
At the finite root use \(U_{\rm cap}\) and the full \(F_0\)
on its annulus. All these compact pieces admit the common
contracting scalar range of step \ref{iv:proof:K80:exterior}.

Make the cuts before taking the period quotient.
On the ordinary complement use the norm interval from a
hypersurface to its \(B\)-image.
On the stable graph collar use the two finite faces in
\cref{iv:eq:K80:EA39} with \(R\geq\varepsilon\).
Interpolate their logarithmic norm coordinates monotonically,
fixing their transported endpoint values; the coefficient
map at the node is \cref{iv:eq:K80:EA13}.
The \(q_1\)-factor is carried by the chain change
\(j\mapsto j+1\), and the graph reset and adjacent-node
arrow are \cref{iv:eq:K80:EA18,iv:eq:K80:EA23,iv:eq:K80:EA26}.
The Tate comparison identifies the selected associated
positive resolution with \(T_0\), including the full
\(h\)-period and theta factors.

Complete the positive node by \(\mathcal D\), with the
corner rounding of its regular defining functions.
The upper fibre and its one charge-one origin are included.
The lower arm is attached through the full charged shape
and the domain-minus-annulus construction in
\cref{iv:eq:K80:EA50,iv:eq:K80:EA51,iv:eq:K80:EA52}.
The following are the face pairings:
\begin{itemize}
\item The ordinary norm faces are paired by \(B\) with its
Cartier coefficient and opposite boundary normals.
On the graph collar this is the transported positive
norm pairing.
\item The finite-root faces are paired by \(H\), or by
\(A=H^\nu\) on the chosen cut. The full \(F_0\) square
identifies them with the ordinary \(B\) pairing.
\item The inner source collar is paired with the exterior
by the source/Tate/Cartier map, including its monomials,
units and \(h\)-reindex. Their source-base normals are
opposite, and their parameter closing maps agree.
\item In the finite \(B\)-strip the complementary \(U\) and
primary \(V\) charts are related by
\cref{iv:eq:K80:EA26}. The complete target-minus-source
end is the single positive charged boundary in
\cref{iv:eq:K80:EA41}, with its scalar phase and
determinant root.
\item The whole fixed surface is
\(F=\operatorname{Bl}_{(-1,0)}(\mathbb P^1\times D_v)\),
including its exceptional disk. Its annular normal
frames are those of the mixed-face maps. Its outside
cap is the single product \(C_0=D^3\times S^1\)
constructed below.
\end{itemize}
Each pairing is a diffeomorphism of disjoint closed
collar faces with the specified inverse.
The pieces comprise a compact norm interval, both
projective ruling charts, the finite-root atlas and
two compact corner arms. Their finite closed-collar
gluing is compact and Hausdorff.
Invariant rounding gives its smooth boundary.
The \(R\)-bound places every inner change inside the
outer nonzero \(v\)-circle and away from the finite-cap
annulus. Consequently the full Tate and \(F_0\) arrows
identify the completed outside boundary with the
given parameter return.

The physical line maps are the stated coefficient maps.
The ordinary and root tangent maps are their complex
derivatives. The positive norm and scalar derivatives
use the positive and rank-one homotopies above.
The graph reset has root \(iz_s^{-2}\), conjugated by
the extending \(\kappa\) units; the charged chart has
root \(i\); its residual endpoint is \(+\omega_8\).
These are composed in the order of the face maps.
On a triple overlap their composite is the canonical
complex lift of the coordinate identity, or its
specified finite-character action on a root overlap.

Let \(N_7\) be the completed outside free-circle boundary
and \(N_6=N_7/S^1\).
Delete the whole capped fixed tube and the primary
charge-one ball. Compare \(C_0\) to
\(C=\mathbb P^1\times D^2\), with both boundaries
oriented as \(\partial F\).
The cap bordism in step \ref{iv:proof:K80:caps} gives
\([F-C_0]=[F-C]+[C-C_0]\), where \(C-C_0=S_4\cong S^4\).
Write \(B_F,B_4\) for their projectivized positive normal
spinor bundles with physical tautological line.
The seven-dimensional free-circle quotient bordism has
boundary
\begin{equation}\label{iv:eq:K80:EA47}
 -N_6-\mathbb P^3_a-B_F-B_4+\mathbb P^3_1,
 \qquad a=2 .
\end{equation}
For clarity about the quotient sign, if \(\delta\) is
the positive physical vector and \(n\) the outward
normal, then
\[
 n\wedge\delta\wedge\Omega
       =-\delta\wedge n\wedge\Omega .
\]
Thus the positive total-space end chain in
\cref{iv:eq:K80:EA41} contributes
\(-\mathbb P^3_a\) with circle-first orientation, and
the outside parameter boundary contributes \(-N_6\).
Deleting the fixed tube gives \(-B_F-B_4\).
At the primary isolated point the two negative complex
conjugations have real sign \(+1\), giving
\(+\mathbb P^3_1\).
The exceptional disk belongs to \(F\) once.
All terms carry the line and stable tangent maps just
constructed; the full second Chern class on \(S_4\)
will be kept in the evaluation.

\item \emph{The whole fixed surface and its clutching maps.}\label{iv:proof:K80:fixed-index}
The boundary of \(F\) is \(Y_F=S^2\times S^1\).
Use \(c(v)=\sqrt{1+v}\), \(c(0)=1\), and the coordinate
\[
 Z=\frac{s-c(v)}{s+c(v)} .
\]
The matrix \(\bigl(\begin{smallmatrix}1&-c\\1&c\end{smallmatrix}\bigr)\)
has determinant \(2c\ne0\) on the full parameter disc.
The inverse coordinate is \(s=c(1+Z)/(1-Z)\), with
its projective continuation at \(Z=1\).
It sends \(D_+\) to zero and \(D_-\) to infinity; the
blowup centre is on \(D_-\).

Cap by \(C=\mathbb P^1\times D^2\), with boundary
orientation \(Y_F\). The second complex parameter chart
has opposite cap orientation, so \(F-C\) is the complex
blowup of \(\mathbb P^1\times\mathbb P^1\).
Let \(H_f,B_f,E_f\) be its two factor classes and
exceptional class. Their intersection numbers are
\begin{equation}\label{iv:eq:K80:RT27}
 H_f^2=B_f^2=0,\quad H_fB_f=1,\quad E_f^2=-1,\quad
 H_fE_f=B_fE_f=0,\quad \sigma(F-C)=-1 .
\end{equation}
On the first parameter disc \(D_+=H_f,\ D_-=H_f-E_f\).
The positive spinor, in the coefficient frames of the
horizontal and mixed-face maps, is
\begin{equation}\label{iv:eq:K80:RT28}
 \mathcal O(D_+)\otimes\mathcal O(-aE_f)
 \ \oplus\
 \mathcal O(-D_-)\otimes\mathcal O(-aE_f).
\end{equation}
Its tensor factor is the source line. At \(a=2\) the
coefficient comparison includes both \(r\) maps,
\(\kappa^2\) and the complete \(F_0\).
Conjugating the negative normal coefficient and transporting
its Hermitian metric gives precisely the positive spinor
coefficient of \cref{night:P3K.68}.

On the second disc use divisor frames of
\(\mathcal O(H_f)\) and \(\mathcal O(-H_f)\) in \(Z\).
Let \(g_+,g_-\) be their ratios to the two transported
frames of \cref{iv:eq:K80:RT28} on \(Y_F\), with
convention \(e_{\rm cap}=g e_F\).
In a finite \(s\)-chart these are the ratios of
\(1/(s-c)\) and \(s+c\) to the source/Cartier/normal
frames. At the two marked points take the same ratios
in the alternate Cartier charts.
The point-line transitions cancel, so \(g_\pm\) are
nonzero smooth functions on \(Y_F\), including all
source units and finite-cap characters.
Their integers are
\begin{equation}\label{iv:eq:K80:RT29}
 w_\pm=\frac1{2\pi i}\int_{\{P_*\}\times S^1}
                                  g_\pm^{-1}dg_\pm .
\end{equation}
They are independent of the regular point \(P_*\).
The transition \(e_{\rm cap}=v e_F\) is the stated
\(\mathcal O(1)\) transition on the doubled parameter
sphere; hence winding \(w\) contributes \(+wB_f\).

There is an explicit frame map to these integer clutches.
The function \(g_\pm e^{-iw_\pm\theta}\) has zero class
in \(H^1(S^2\times S^1;\mathbb Z)\), so write it as
\(e^{h_\pm}\) with a single-valued smooth logarithm.
Extend \(h_\pm\) over \(S^2\times D^2\) by its
parameter-disc Poisson extension, and use a collar
interpolation with the same boundary value.
Multiplying the cap frame by \(e^{-h_\pm}\), with
inverse \(e^{h_\pm}\), gives the exact clutch
\(e^{iw_\pm\theta}\). The first-piece source and
normal maps are carried by this specified frame change.
The capped spinor consequently has line classes
\begin{equation}\label{iv:eq:K80:RT30}
 l_+=H_f-aE_f+w_+B_f,\qquad
 l_-=-H_f+(1-a)E_f+w_-B_f .
\end{equation}
For \(b_E=c_1(E_{\rm spin})\) and \(c_E=c_2(E_{\rm spin})\),
\begin{equation}\label{iv:eq:K80:RT31}
 \begin{gathered}
 b_E=(1-2a)E_f+(w_++w_-)B_f,\qquad
 \langle b_E^2,[F-C]\rangle=-(1-2a)^2,\\
 \langle c_E,[F-C]\rangle=-a(a-1)+(w_--w_+).
 \end{gathered}
\end{equation}
Both clutches, including their unequal part, occur here.

On \(\mathbb P(E_{\rm spin})\) put
\(h=c_1(\mathcal O(1))\).
The physical nonzero-vector map
\([e,w]\mapsto we\) identifies its associated line with
\(\mathcal O(-1)\); its inverse takes the coefficient
in the chosen nonzero vector frame.
Thus \(x=c_1(M)=-h\), and
\[
 h^2+b_Eh+c_E=0,\quad
 \pi_*h=1,\quad \pi_*h^2=-b_E,\quad
 \pi_*h^3=b_E^2-c_E .
\]
The relative tangent is
\(\operatorname{Hom}(\mathcal O(-1),
          \pi^*E_{\rm spin}/\mathcal O(-1))\);
its first Chern class is \(2h+b_E\).
A connection splits the tangent exact sequence with
the base, so its first Pontryagin class contributes
\(b_E^2-4c_E\).
The physical characteristic pair is therefore
\[
 k=\langle c_E-b_E^2,[F-C]\rangle,\qquad
 \ell=-\langle p_1(F-C)+b_E^2-4c_E,[F-C]\rangle.
\]
It gives
\begin{equation}\label{iv:eq:K80:RT32}
 \frac{4k-\ell}{24}
   =\frac{\langle p_1(F-C)-3b_E^2,[F-C]\rangle}{24}
   =\frac{\sigma(F-C)-\langle b_E^2,[F-C]\rangle}{8}
   =\frac{a(a-1)}2 .
\end{equation}
For \(a=2\) this is \(1\).
The \(w_--w_+\) term cancels through the full displayed
characteristic calculation.

\item \emph{The product cap and its comparison bordism.}\label{iv:proof:K80:caps}
The outside completion uses \(C_0=D^3\times S^1\)
with the Cox/Hopf normal product.
On the boundary parameter annulus the selected fixed
star has coordinate \(Z\) and two linear normal
coordinates with overlap \(c_i'=Zc_i\) and physical
weights \((-1,+1)\).
The coefficient map from the Cartesian source is the
ordered composite of \cref{iv:eq:K80:SZ16},
\cref{iv:eq:K80:EA46}, the section-Cartier ratio in
step \ref{iv:proof:K80:tate}, and
\cref{iv:eq:K80:TL11}, followed by \(F_0\).
Each map has its displayed reciprocal inverse; their
reverse composition is the inverse coefficient map.
A line automorphism on either weight line over the
compact fixed \(\mathbb P^1\) is a scalar function of
the parameter. Its annular expression is
\(v^d e^h\), with its integer \(d\) and full logarithm.

The higher normal terms are carried to the linear maps
by equivariant normal rescaling:
for \(\mathcal R_\epsilon(x,n)=(x,\epsilon n)\),
use
\(\mathcal R_\epsilon^{-1}\Phi\mathcal R_\epsilon\),
\(0<\epsilon\leq1\), and its smooth limit
\((x,n)\mapsto(\Phi(x,0),D_n\Phi(x,0)n)\) at
\(\epsilon=0\).
The inverse uses the same formula for \(\Phi^{-1}\).
On a common smaller tube these maps and a supported
collar isotopy carry the full coefficient transitions
to their linear normal forms.

For homogeneous unit Cox factors the product map is
\begin{equation}\label{iv:eq:K80:RT33a}
 u=a_0+ja_1,\quad v_N=c_0+j\overline{c_1},\quad
 h=u i u^{-1},\quad q_H=uv_N .
\end{equation}
The auxiliary phase cancels in \(q_H\).
For a Hopf representative \(u\) of \(h\), the inverse
is \(v_N=u^{-1}q_H\); another representative gives
the same auxiliary orbit.
The map is real linear at every normal radius and
sends zero to zero. Its physical action is
\(q_H\mapsto q_He^{-i\theta}\).

Write
\[
 G_u=\begin{pmatrix}a_0&-\overline{a_1}\\
                    a_1&\overline{a_0}\end{pmatrix},
 \qquad e_0=(\overline{c_0},c_1).
\]
In right-complex coefficients,
\(q_H^{\rm coeff}=G_u\overline{e_0}\).
Thus the cap's positive spinor is related to \(e_0\)
by the complex-linear arrow
\(\overline{q_H^{\rm coeff}}=\overline{G_u}e_0\),
with inverse \((\overline{G_u})^{-1}\).
The source Cartier-to-Cox coefficient maps above
are included in \(e_0\).
For \(x=s-c(v),\ y=s+c(v)\), the point-divisor frames
\((1/x,y)\) change on \(y\ne0\) by
\(\operatorname{diag}(1/y,y)\).
After the positive Hermitian metric transport their
phase matrix is
\(\operatorname{diag}(\overline{Y_c},Y_c)\),
\(Y_c=y/|y|\).
Accordingly, in the transported Cartier spinor
coefficients \(e\), the full product is
\[
 q_H^{\rm coeff}
   =\frac1{\sqrt{|x|^2+|y|^2}}
       \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}
       \overline e .
\]
The inverse uses the inverse matrix and conjugation.
It extends across the other Cartier chart, since
\(x,y\) have no common zero on this boundary.
For the common tensor factor, a coefficient change
\(r\) on the source line induces \(r^{-1}\) on its
dual; conjugation followed by the positive factor
\(|r|^2\) gives \(r\) on the positive spinor.
The same formula applies to \(\kappa^2\) and to every
nonzero coefficient in the ordered source/cap
composition. Thus the full degree-two source line,
its Hermitian metric and all annular phases enter
this product map with explicit inverses.
The physical associated line is the tautological
\(\mathcal O(-1)\) of this positive spinor.

On the trace-one positive-Hermitian three-ball, the
source-sphere coordinate change extends as
\begin{equation}\label{iv:eq:K80:RT33b}
 \Pi\longmapsto
 \frac{A_{c(v)}\Pi A_{c(v)}^*}
      {\operatorname{tr}(A_{c(v)}\Pi A_{c(v)}^*)},
 \qquad
 A_c=\begin{pmatrix}1&-c\\1&c\end{pmatrix}.
\end{equation}
The denominator is positive and the inverse uses
\[
 A_c^{-1}=\frac1{2c}
                  \begin{pmatrix}c&c\\-1&1\end{pmatrix}
\]
in the same formula. Its boundary coordinate is
\(Z=(s-c)/(s+c)\).
Holding \(q_H\) fixed gives the cap map
\((\Pi,q_H,v)\mapsto(B_c(\Pi),q_H,v)\), preserving
the physical line and normal orientation.
Every parameter power in the Cox coefficients is
a single-valued integer power on this annulus and
is carried by that same product.

A circle gauge on \(Y_F\) extends with its degree
over \(C_0\). Indeed the pullback
\[
 H^1(D^3\times S^1;\mathbb Z)
        \longrightarrow H^1(S^2\times S^1;\mathbb Z)
\]
is the identity on the generator from \(S^1\).
After dividing the gauge by \((v/|v|)^d\), its parameter power,
its logarithm is single-valued on \(Y_F\).
Extend that logarithm from a collar into \(C_0\)
with a smooth cutoff and exponentiate, multiplying
back the same parameter power. This is the desired
gauge map; its inverse uses the negative logarithm
and opposite power.

The two caps have oriented difference
\begin{equation}\label{iv:eq:K80:RT33}
 S_4=C-C_0
   =(S^2\times D^2)\cup_{S^2\times S^1}
                           -(D^3\times S^1)\cong S^4 .
\end{equation}
The last map is the rounded boundary of
\(D^3\times D^2\), whose two product faces are the
displayed caps. Their normal coefficients glue to
a complex rank-two bundle on \(S_4\), and their
Hopf coefficient maps give its tautological
\(\mathcal O(-1)\).
This bundle includes the whole difference of the
Cartier and Cox frames and all finite characters.

To realize the cap comparison as a bordism, take
interval products of \(F,C,C_0\) and join their
boundary collars by \(Y_F\) times a triangle.
Use their two normal-frame maps on two edges,
and the inverse composite on the third.
The product at each corner is the identity, so
the bundles extend across this collar triangle.
Projectivization and the tautological coefficient
maps give
\begin{equation}\label{iv:eq:K80:RT34}
 [B_{F-C_0}]=[B_{F-C}]+[B_{S_4}] .
\end{equation}
The whole fixed tube contributes this cycle once.
On \(S_4\), \(b_E=0\) and \(\langle p_1(S_4),[S_4]\rangle=0\).
For its full normal second Chern number \(c_{2,4}\),
the projective calculation above gives
\((k,\ell)=(c_{2,4},4c_{2,4})\) and \(A(B_4)=0\).

\item \emph{The physical index and oriented return.}\label{iv:proof:K80:return}
On the free-circle quotient bordism let \(M\) be the
associated nonzero-vector line, \(x=c_1(M)\).
An invariant connection \(\omega_\delta\), normalized
by \(\omega_\delta(\delta)=1\), gives the stable tangent
map
\[
 (v,a)\longmapsto v^{\rm hor}+a\delta,\qquad
 w\longmapsto(d\pi(w),\omega_\delta(w))
\]
and its inverse. Thus the total-space Pontryagin
class is the pullback of the quotient class.
Use invariant product connections on the constructed
collars and patch them on the compact interior.
Stokes applied to the closed Chern--Weil polynomial
and \cref{iv:eq:K80:EA47} gives
\begin{equation}\label{iv:eq:K80:RA3}
 \begin{gathered}
 -A(N_6)-A(\mathbb P^3_2)-A(B_F)-A(B_4)
                       +A(\mathbb P^3_1)=0,\\
 A(X)=\int_X\frac{4x^3-p_1(TX)x}{24}.
 \end{gathered}
\end{equation}
The charged physical coefficient map gives
\(M=\mathcal O(-a)\).
For the positive hyperplane class \(h\),
\(x=-ah,\ p_1(\mathbb P^3)=4h^2\), so
\[
 (k,\ell)(\mathbb P^3_a)=(-a^3,-4a),\qquad
 A(\mathbb P^3_a)=-a(a^2-1)/6 .
\]
Thus \(A(\mathbb P^3_2)=-1\) and
\(A(\mathbb P^3_1)=0\).
The whole fixed calculation gives \(A(B_F)=1\);
the full cap comparison gives \(A(B_4)=0\).
Consequently
\begin{equation}\label{iv:eq:K80:RA4}
 A(N_6)=-(-1)-1-0+0=0 .
\end{equation}
The separate two characteristic pairings also keep every
normal clutch. With
\(\Gamma=w_--w_++c_{2,4}\), the same boundary gives
\[
 (k_M(N_6),\ell_M(N_6))=(-\Gamma,-4\Gamma).
\]
Their displayed combination is zero for these particular
coefficient maps, with the value of \(\Gamma\) left in
both pairings.

To identify this integer with the parameter return,
average the connection over the physical circle
and make it product on the selected tube in
\cref{iv:eq:K80:RT33a,iv:eq:K80:RT33b}.
Its quotient return is
\(f:S^2\times S^3\to S^2\times S^3\), with identity
on that tube. Its physical Hopf line is carried
by parallel transport, so
\(f^*c_1(M)=c_1(M)\). This is a generator of \(H^2\).
Orientation and the perfect \(H^2\otimes H^3\)
pairing then give the identity on \(H^3\).
The Hopf lift in \cref{night:P3F.22} is the return
on this same complement with the same identity
extension over the tube.

We specify its orientation and clutch map using
\cref{night:P3K.68}. Put
\[
 L=D^4_y\times S^3_{q_H},\qquad
 R=S^3_y\times D^4_{q_H},\qquad
 \rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3).
\]
The reflection is its own inverse, extends across
the ball and has determinant \(-1\).
With \(u=q_H,\ y'=\rho_y(y)\), the physical
positive-line pieces are
\[
 D^4_u\times S^3_{y'}=-R,\qquad
 S^3_u\times D^4_{y'}=-L .
\]
Putting the first-to-second clutch back in \(L,R\)
order inverts it: the point \(F(r)\) is matched
to \(r=F^{-1}(F(r))\).
Cancellation of opposite product collars for the
inverse clutch, with the extending free generators
removed, gives
\[
 \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\]
These are the physical tube and line maps already
used in the construction. The transfer formula
of \cref{night:P3F.22} therefore gives
\(\mu(\Sigma(f))=A(N_6)/28=0\).
Its normalized \(\mu\)-injection on \(\Theta_7\)
proves the fixed-scalar class zero, and
\cref{iv:eq:K80:RA4} is its physical integer.

For the opposite diagonal, the native directed
flop of \cref{iv:correction:P3K.60} has free pair
\((1-a,a)=(-1,2)\).
The common-link map and inverse are
\[
 T(y,q)=(q^{-1}yq,q),\qquad
 T^{-1}(y,q)=(qyq^{-1},q).
\]
In the physical clutch coordinates of
\cref{night:P3K.68} it gives
\[
 T(L^\alpha R^\beta C^s)T^{-1}
             =L^{-\beta}R^{\alpha+2\beta}C^{s+\beta}.
\]
Thus the stated native pair adds \(2\) to the
central class, with the same complex normal
orientation, proving the reflected value.

For its identification with the first vertical
fan, the opposite diagonal consists of
\((0,e_1,e_1+e_2)\), \((0,e_2,e_1+e_2)\) and their
lattice translates.
The two triangles of \(T(e_1+e_2,e_2)\) are the
second triangle and the \(e_2\)-translate of the
first. Hence the identity lattice map and identity
character-semigroup maps identify their charts,
with their same full source periods.
The \(n_f=0,1\) scalar comparison in
\cref{night:P3K.72} therefore applies to exactly
these two fans.

Finally the reduced scalar page of
\cref{iv:correction:P3K.24,night:P3K.69}, with
\(l=p-1\), gives
\(A_M^{\rm scalar}=3l+2=3p-1\).
Its line conversion is the Hermitian functional
\[
 v\longmapsto
 \left(w\longmapsto
          \frac{\langle v,w\rangle}{\langle v,v\rangle}\right),
\]
where the metric is linear in its second slot.
The inverse sends a nonzero functional \(\ell\) to
\(\ell^\sharp/\|\ell\|^2\).
This reverses the circle character, so
\(c_1(M^{-1})=-c_1(M)\), and both odd characteristic
pairings change sign.
The full comparison of \cref{night:P3K.62,night:P3K.72}
preserves this scalar integer for the reflected fan.
The based parameter homotopy in step
\ref{iv:proof:K80:scalar} now adds \(k\) copies of
\(3p-1\) to both fixed-scalar classes, with basepoint
\(r_{\rm base}=v_*^kr_0\) and the complete endpoint
maps \(q_1^{k\nu},h_\infty^{k\nu}\).
This gives \cref{iv:eq:K80:RA1} for every stated \(p,k\),
both norm signs and all specified finite characters.

\end{enumerate}
\end{proof}

\subsection{Smooth-cap specialization and good type-II roots}\label{iv:sec:k81}

\begin{theorem}[Smooth-cap specialization and good type-II roots]\hypertarget{tag-02VU}{}\label{night:P3K.81}
\StatementRecord{night:P3K.81}{proved}{02VU}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.43}}
Fix the OS49 source and component Cartier line of
\SeriesRef{night:P3F.26}. Consider its compact members obtained
from finite root caps and smooth logarithmic caps, with every
norm vector, finite character and lattice-basis cusp fan included.
Every member diffeomorphic to a sphere has only order-one effective
caps at smooth source values. More precisely, an effective smooth
cap of order \(r>1\) has degree-two specialization quotient
\((\mathbb Z/r)^3\). The global invariant
\(\omega=uw+3\psi\delta\) generates at most a cyclic subgroup
of this quotient, and the resulting nonzero group in
\(H^1(\mathbb P^1,R^2\pi_*\mathbb Z)\) survives in
\(H^3(X;\mathbb Z)\).

For the finite cap \((m,n,d)=(3,-1,0)\) and one smooth cap of
order two with full norm vector \(\gamma=(1,0,0,0)\), the compact
manifold is simply connected and has
\begin{equation}
\begin{gathered}
 H_2(X;\mathbb Z)=H_3(X;\mathbb Z)=(\mathbb Z/2)^2,\\
 H_0(X;\mathbb Z)=H_6(X;\mathbb Z)=\mathbb Z,\qquad
 H_1(X;\mathbb Z)=H_4(X;\mathbb Z)=H_5(X;\mathbb Z)=0.
\end{gathered}\label{iv:k81:eq:OT.1}
\end{equation}

At the type-II value every free good root has effective order
divisible by six. Its root source and Cartier line give
\(\psi(\ell)=n\) for the full norm vector. Together with the
\(IV^*\) cap of order \(3k\), it gives a surjection of the
fundamental group onto \(\mathbb Z/3\).
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The marked local system.}\phantomsection\label{iv:k81:part:1}
We use the integral homology basis
\(\Lambda=\mathbb Z\gamma\oplus\mathbb Zu_\Lambda
\oplus\mathbb Zw_\Lambda\oplus\mathbb Z\delta_\Lambda\)
and its dual basis \((\psi,u,w,\delta)\): the evaluation matrix
on the displayed ordered cycles is the identity. All coordinate
vectors below use this cycle basis. Let \(\jmath\) be the
inclusion of the regular base locus. We write \(\vartheta_B\)
for the positive integral base two-cell class. The cellular
coinvariant identification sends \([v]\) to
\(\vartheta_B[v]\); its inverse reads the coefficient on that
oriented two-cell. The final column below lists this coefficient.

Write \(L_j\) for the degree-\(j\) fibre local system and \(J_j=\jmath_*L_j\) for its
invariant extension across the three original critical values. The
cohomological monodromies are
\begin{equation}
T_A=\begin{pmatrix}1&-3&-3&-1\\0&-2&-3&-1\\0&1&1&0\\0&0&0&1\end{pmatrix},
 \quad T_B=\begin{pmatrix}1&0&0&0\\0&1&1&0\\0&-1&0&0\\0&0&0&1\end{pmatrix},
 \quad T_C=\begin{pmatrix}1&0&3&1\\0&1&2&1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
                                                               \label{iv:k81:eq:OT.5}
\end{equation}
The smooth new puncture has identity linear action. For \(E_i=\bigwedge^j T_i\),
the integral parabolic complex is
\begin{equation}
L_j\xrightarrow{d^0}\bigoplus_i(E_i-I)L_j
       \xrightarrow{d^1}L_j,
 \quad d^0v=((E_i-I)v)_i,
 \quad d^1(y_A,y_B,y_C)=y_A+E_Ay_B+E_AE_By_C.             \label{iv:k81:eq:OT.6}
\end{equation}
The integer contractions in \SeriesRef{night:P3F.26} act on these
same exterior matrices and their exact image lattices. They give zero
middle cohomology and a primitive free last cokernel of rank one. The generators and projections are
\begin{equation}
\begin{array}{c|c|c}
j&H^0(J_j)&H^2(J_j)/\vartheta_B\\\hline
0&1&[1]\\
1&\psi&[\delta]\\
2&\omega=uw+3\psi\delta&\eta,\quad[\psi\delta]=\eta,\ [uw]=3\eta\\
3&\phi=\psi uw&[uw\delta]\\
4&\nu=\psi uw\delta&[\nu].
\end{array}                                                   \label{iv:k81:eq:OT.7}
\end{equation}
Every other exterior-basis coefficient maps to zero in the displayed
coinvariant projection. These maps use the full rank-four matrices of the component Cartier line.

\paragraph{The effective smooth cap and its covering lattice.}\phantomsection\label{iv:k81:part:2}
We use the source, component line and period tuple of \eqref{iv:k81:eq:OT.5}. At a
smooth logarithmic cap, its effective order is the order of the
translation on the central compact torus. We write \(q=z^r\) for the
base coordinate on its root disc. On a smooth root disc the full affine map has the
form
\begin{equation}
(x,z)\longmapsto(x+\Pi(z^r)\ell/r,\zeta_r z),
 \qquad \ell\in\Lambda,\qquad
       \gcd(r,\ell_1,\ell_2,\ell_3,\ell_4)=1.          \label{iv:k81:eq:OT.20}
\end{equation}
Here is the full map to these coordinates. In the original smooth root
atlas write the lifted translation as \(a(z)\), with its source and
line entries, and choose its holomorphic universal-cover lift on the
disc. The explicit norm gives
\(\sum_{j=0}^{r-1}a(\zeta_r^jz)=\Pi(z^r)\ell\). Put
\begin{equation}
f(z)=a(z)-\Pi(z^r)\ell/r,\qquad
 g(z)=\frac1r\sum_{j=0}^{r-1}j f(\zeta_r^j z).
                                                               \label{iv:k81:eq:OT.20a}
\end{equation}
The cyclic sum of \(f\) is zero. Reindexing the finite sum gives
\(g(\zeta_rz)-g(z)=f(z)\). The inverse maps
\[
 (x,z)\longmapsto(x-g(z),z),\qquad
 (x,z)\longmapsto(x+g(z),z)
\]
therefore intertwine the lifted deck with \eqref{iv:k81:eq:OT.20}. This map commutes with the
full period lattice and the physical circle, extends on the root disc,
and is carried through the ordinary-to-cap overlap. Its constant finite character remains in the vector \(\ell\).
The gcd condition says precisely that
the translation has order \(r\), so every nonidentity deck element acts
freely at the central fibre. A chosen root with a smaller translation
order has a subgroup acting only on the root coordinate. Its quotient
is the explicit map \(z\mapsto z^{d_{\rm eff}}\), where
\(d_{\rm eff}=\gcd(r,\ell_1,\ell_2,\ell_3,\ell_4)\); the residual displayed map has order
\(r/d_{\rm eff}\) and vector \(\ell/d_{\rm eff}\). The residual cap has the exact order and vector just displayed.

The cap retracts to
\(T'=\Lambda_{\mathbb R}/(\Lambda+\mathbb Z\ell/r)\), and the specialization from an ordinary
fibre is the identity-linear torus covering
\begin{equation}
c:\Lambda_{\mathbb R}/\Lambda\longrightarrow
       \Lambda_{\mathbb R}/(\Lambda+\mathbb Z\ell/r).
                                                               \label{iv:k81:eq:OT.21}
\end{equation}
In the real flat marking \(x=\Pi(q)y\), the radial retraction
\((y,z)\mapsto(y,tz)\), \(0\le t\le1\), commutes with the deck
\((y,z)\mapsto(y+\ell/r,\zeta_rz)\). It proves both the asserted cap retraction
and the specialization covering \eqref{iv:k81:eq:OT.21}. Its degree is \(r\) and
its deck group is generated by \(\ell/r\). In particular
the first-cohomology pullback is the sublattice
\begin{equation}
c^*H^1(T';\mathbb Z)
 =\{v\in\Lambda^*:v(\ell)\equiv0\pmod r\}
                 \subset\Lambda^*.                         \label{iv:k81:eq:OT.22}
\end{equation}
The evaluation map onto \(\mathbb Z/r\) is surjective by the gcd condition.
Consequently \eqref{iv:k81:eq:OT.22} has Smith factors \((1,1,1,r)\). Exterior powers give
the explicit degree-two specialization quotient
\begin{equation}
Q_{c,2}=\bigwedge^2\Lambda^*/
                 \bigwedge^2c^*H^1(T';\mathbb Z)
                      \simeq(\mathbb Z/r)^3.              \label{iv:k81:eq:OT.23}
\end{equation}
For integral coordinates, let \(\mathsf H\) be the column Hermite basis
of \([rI_4\mid\ell]\). Then
\(\Lambda'=r^{-1}\mathsf H\mathbb Z^4\); the dual pullback is
\(r\mathsf H^{-t}\), and its exterior square is the map
in \eqref{iv:k81:eq:OT.23}. This retains every entry of \(\ell\) and furnishes the exact
lattice morphism underlying the Smith description.

\paragraph{The specialization obstruction.}\phantomsection\label{iv:k81:part:3}
Let \(\mathcal R=R^2\pi_*\mathbb Z\) and \(\mathcal J=\jmath_*L_2\) on the fixed base. On the ordinary locus
the specialization map \(\mathcal R\to\mathcal J\) is the identity. Let \(\mathcal K\) be its kernel,
\(\mathcal S\) its image, and \(\mathcal Q\) its cokernel. Their stalk maps give
\begin{equation}
0\longrightarrow\mathcal K\longrightarrow\mathcal R\longrightarrow\mathcal S
       \longrightarrow0,\qquad
 0\longrightarrow\mathcal S\longrightarrow\mathcal J\longrightarrow\mathcal Q
       \longrightarrow0.                                \label{iv:k81:eq:OT.24}
\end{equation}
\(\mathcal K\) and \(\mathcal Q\) are supported on the finite set of special values. The kernel and cokernel include the specialization groups of every
cap and cusp completion. Such a finite-support sheaf has no
positive sheaf cohomology. Hence
\begin{equation}
H^1(\mathcal R)\simeq H^1(\mathcal S),\qquad
 \operatorname{coker}\{H^0(\mathcal J)\longrightarrow H^0(\mathcal Q)\}
                         \hookrightarrow H^1(\mathcal S).         \label{iv:k81:eq:OT.25}
\end{equation}
The fixed tuple gives \(H^0(\mathcal J)=\mathbb Z\omega\), by \eqref{iv:k81:eq:OT.7}.
Projection of \(H^0(\mathcal Q)\) to the smooth-cap summand \eqref{iv:k81:eq:OT.23} induces
a surjection from the cokernel in \eqref{iv:k81:eq:OT.25} onto
\begin{equation}
Q_{c,2}/\langle\operatorname{sp}_c(\omega)\rangle.
                                                               \label{iv:k81:eq:OT.26}
\end{equation}
For every prime \(p\) dividing \(r\), the quotient in \eqref{iv:k81:eq:OT.26}, tensored with
\(\mathbb F_p\), has dimension at least two: \eqref{iv:k81:eq:OT.23} has three generators and the
displayed image supplies only one relation. It is therefore nonzero.
Equations \eqref{iv:k81:eq:OT.25}--\eqref{iv:k81:eq:OT.26} give a nonzero
\(H^1(R^2\pi_*\mathbb Z)\) for all the other cap specialization groups
included in these sequences.

The Leray term \(E_2^{1,2}\) has no possible incoming or outgoing
differential. Incoming indices have negative base degree; outgoing
indices exceed the cohomological dimension two of the real base.
Thus it survives as a nonzero associated-graded part of \(H^3(X;\mathbb Z)\).
This excludes sphere cohomology for every effective smooth cap of
order \(r>1\).

This also proves the asserted all-fan scope directly. On the dense
ordinary locus the toric changes are the identity with the same
full period tuple, and \eqref{iv:k81:eq:OT.21} is unchanged near every smooth cap.
Changing the selected-cusp fan changes only a special stalk already
in \(\mathcal K\) and \(\mathcal Q\). For the full homology calculation of \eqref{iv:k81:eq:OT.1}, the
common blowups and inverse blowdowns of \SeriesRef{night:P3F.35} give the integral
homology and fundamental-group transport, relative to all cap charts;
both exceptional rulings pair primitively with the exceptional divisor.
The two ruling contractions give the common-blowup transport relative
to the cap charts.

\paragraph{The order-two cap and the finite cap.}\phantomsection\label{iv:k81:part:4}
We now take \((m,n,d)=(3,-1,0)\) at the finite cap and
a smooth cap of order two with norm vector \(\gamma=(1,0,0,0)\),
in the homology marking \((\gamma,u_\Lambda,w_\Lambda,\delta_\Lambda)\).

On a sufficiently small disc about \(t_s\), the source and its degree-zero line
are smooth. Fix the source translation and its complete line
unit in the suspension \(B\). On this disc choose their holomorphic Lie
logarithms. Half of this logarithm gives a commuting lift with
square \(B\), including its line multiplier. On the root \(q=z^2\) the compact
torus action is
\begin{equation}
(x,z)\longmapsto
                 (x+\Pi(q)\gamma/2,-z).                 \label{iv:k81:eq:OT.2}
\end{equation}
Its square adds the integral \(B\) period. Its nontrivial element is
free because the integral covector \(\psi\) evaluates \(\gamma\) to one. The
ordinary-to-root overlap is the plus-log translation with \(\gamma\),
so its filled meridian is \(2\alpha_S-\gamma\). All source and line units used
to form the half logarithm remain in this overlap.

The cap retracts onto the compact torus with period lattice
\(\Lambda'=\Lambda+\mathbb Z(\gamma/2)\). In the dual basis \((\psi,u,w,\delta)\), its
first-cohomology pullback is exactly
\begin{equation}
R_1=\operatorname{diag}(2,1,1,1),
                 \qquad R_j=\bigwedge^j R_1.              \label{iv:k81:eq:OT.3}
\end{equation}
Evaluation of an integral covector on \(\gamma/2\) gives this pullback. In lexicographic exterior bases \(R_j\) has
entry two precisely on basis forms containing \(\psi\), and entry one on
all the others. Thus the specialization quotient at this point is
\begin{equation}
Q_{S,j}=(\mathbb Z/2)^{\binom3{j-1}}
                 \quad(1\le j\le4).                    \label{iv:k81:eq:OT.4}
\end{equation}
The quotient map is the explicit vector of coefficients on the basis
forms containing \(\psi\), reduced modulo two.

At the order-three cap, the norm is -\(\ell_0\) with
\(\ell_0=(1,-1,0,0)\). In root coordinates the map \(x\mapsto-x\) conjugates
the affine translation \(+\ell_0/3\) to \(-\ell_0/3\), keeps its linear action \(A\),
and carries every full fibre period to its inverse. It extends on this
smooth root torus family. Hence the specialization lattices are
those computed in \SeriesRef{night:P3F.26}, with the sign \((-1)^j\) on degree \(j\). Their
quotients are \(\mathbb Z/3\) in degrees one and four, and zero in degrees zero,
two and three. More explicitly the invariant degree-one basis is
\(\psi,\ h=-w+3\delta\), and the cap image is generated by \(3\psi,h\). In degree two
the full invariant lattice generated by
\[
                u_2=-\psi w+3\psi\delta,
                 \qquad v_2=\psi w+uw
\]
is its image. Degree three has the full invariant image, and degree four
has image \(3\nu\). These are the integral cap maps of the finite quotient with norm
sign \(-1\).
The II and selected component cusp have the full integral
invariant specialization images of \SeriesRef{night:P3F.26}.

\paragraph{The integral sheaf complex for the example.}\phantomsection\label{iv:k81:part:5}
Let \(S_j=R^j\pi_*\mathbb Z\) for the two-cap family. Every local restriction
above is injective, including the cap torsion-free cohomology, so the
explicit restriction maps give
\begin{equation}
0\longrightarrow S_j\longrightarrow J_j
   \longrightarrow Q_{A,j}\oplus Q_{S,j}\longrightarrow0.       \label{iv:k81:eq:OT.8}
\end{equation}
The last map is supported at the two cap points. On a cover by the
ordinary complement and their discs, \eqref{iv:k81:eq:OT.8} is precisely the quotient of
the integral \v{C}ech/Mayer--Vietoris restriction complex by the local
invariant blocks; its finite indices are \eqref{iv:k81:eq:OT.3} and the order-three maps
above. It retains all base overlaps. The integral finite indices are therefore part of the sheaf sequence.

The global-invariant map to the skyscraper group has the following full
integer presentations, with the last column being that map:
\begin{equation}
\begin{array}{c|c|c}
j&[\text{local relations}\mid\text{global image}]&H^1(S_j)\\\hline
1&\begin{pmatrix}3&0&1\\0&2&1\end{pmatrix}&0\\[3pt]
2&\begin{pmatrix}2&0&0&0\\0&2&0&0\\0&0&2&3\end{pmatrix}&(\mathbb Z/2)^2\\[3pt]
3&\begin{pmatrix}2&0&0&1\\0&2&0&0\\0&0&2&0\end{pmatrix}&(\mathbb Z/2)^2\\[3pt]
4&\begin{pmatrix}3&0&1\\0&2&1\end{pmatrix}&0.
\end{array}                                                    \label{iv:k81:eq:OT.9}
\end{equation}
For \(j=2\) the three smooth quotient coordinates are \(\psi u,\psi w,\psi\delta\), and the global image is \((0,0,3)\). For \(j=3\) they are \(\psi uw,\psi u\delta,\psi w\delta\), and the image is \((1,0,0)\). These coefficient vectors specify the full local and global maps.

The kernels give the primitive zeroth-column basis
\begin{equation}
1,\quad6\psi,\quad2\omega,
                          \quad2\phi,\quad6\nu.          \label{iv:k81:eq:OT.10}
\end{equation}
The two-cap sheaf still has the same free second column as \eqref{iv:k81:eq:OT.7}, because
the supported quotient in \eqref{iv:k81:eq:OT.8} has no positive cohomology. There are no
other columns. Formula \eqref{iv:k81:eq:OT.9} gives the two nonzero middle-column groups.

\paragraph{Translation prisms and the integral differentials.}\phantomsection\label{iv:k81:part:6}
The untwisted source origin is the one constructed in \SeriesRef{night:P3F.26}: a meromorphic
frame of \(M\) restricted to \(O\) has its divisor at the selected cusp; the
integral cusp period is subtracted, so the origin extends there
and at II. Add the new smooth disc with its unchanged zero origin.
For the auxiliary linear root quotients, inversion about these origins
commutes with their linear monodromies and extends on the centrally
symmetric same toric fan. Its action on fibre degree \(j\) is \((-1)^j\).
Naturality therefore makes the intrinsic rational \(d_2\) zero. The additional smooth chart has zero origin and identity linear
monodromy, so this inversion agrees with the extending inversion in
\SeriesRef{night:P3F.26}.

The affine finite-cap replacement is compared on its boundary by
the translation prism. Three lifted copies of the first prism
close to the integral translation -\(\ell_0\); two copies of the new prism
close to \(\gamma\). Their full operators on a fibre exterior form are
therefore
\begin{equation}
d_2=-\frac13\iota_{\ell_0}
                         +\frac12\iota_\gamma.           \label{iv:k81:eq:OT.11}
\end{equation}
The line and source entries of \(\ell_0\), including its \(-u_\Lambda\) entry, remain in
this formula. The source/target of each \(d_2\) from column zero to
column two is a free integral rank-one lattice, so its rational value
on the primitive bases \eqref{iv:k81:eq:OT.7},\eqref{iv:k81:eq:OT.10} determines its integral value.
The four evaluations are all exactly one:
\begin{equation}
d_2(6\psi)=\vartheta_B,\quad
 d_2(2\omega)=\vartheta_B[\delta],\quad
 d_2(2\phi)=\vartheta_B\eta,\quad
 d_2(6\nu)=\vartheta_B[uw\delta].                              \label{iv:k81:eq:OT.12}
\end{equation}
For example the second raw contraction is \(\delta+(2/3)w\); its w term is
zero under the coinvariant projection. The third is
\((uw-2\psi w)/3\), whose projection is \(\eta\). The fourth is
\(uw\delta-2\psi w\delta\), with the displayed target. These formulas give every coordinate before projection.

The middle-column groups in \eqref{iv:k81:eq:OT.9} have no possible incoming or outgoing
differential: the base has cohomological dimension two. All free terms
except degrees zero and six cancel by \eqref{iv:k81:eq:OT.12}. Hence
\begin{equation}
H^3(X;\mathbb Z)=H^4(X;\mathbb Z)=(\mathbb Z/2)^2,
 \qquad H^1=H^2=H^5=0.                                  \label{iv:k81:eq:OT.13}
\end{equation}
There are no extension ambiguities because each of these middle degrees
has only the single displayed surviving filtration group.

\paragraph{The fundamental group and integral homology.}\phantomsection\label{iv:k81:part:7}
Use the homological matrices \(H_i=(T_i^{-1})^t\). The II and cusp
fillings kill their base meridians and the images of \(H_B-I,H_C-I\). This
rank-three primitive relation module has quotient \(\mathbb Z\gamma\), as in \SeriesRef{night:P3F.26}.
The remaining base loops are \(\alpha_A,\alpha_S\). The exact finite-cap and
base relations reduce to
\begin{equation}
3\alpha_A+\gamma=0,\qquad 2\alpha_S-\gamma=0,
                  \qquad \alpha_A+\alpha_S=0.             \label{iv:k81:eq:OT.14}
\end{equation}
Their matrix on \((\gamma,\alpha_A,\alpha_S)\) is
\begin{equation}
\begin{pmatrix}1&3&0\\-1&0&2\\0&1&1\end{pmatrix},
                     \qquad\det=1.                      \label{iv:k81:eq:OT.15}
\end{equation}
These relations present the full fundamental group: the original torus generators commute, the killed II/cusp
meridians impose the displayed monodromy relations, and the base relation
leaves a single base generator. The surviving invariant \(\gamma\) commutes
with it. Every boundary maps surjectively onto its local filled group.
The \(H_A-I\) columns lie in the primitive module generated by
\(H_B-I,H_C-I\): their images in the quotient
\(\mathbb Z\gamma\) are zero. They are killed by that same quotient. Consequently
\(\pi_1(X)=1\). Universal coefficients and integral Poincar\'e duality applied
to \eqref{iv:k81:eq:OT.13} give exactly \eqref{iv:k81:eq:OT.1}.

The chosen local cap is smooth, since its nontrivial affine deck is free;
the original root and cusp charts are unchanged. Compactness follows by
the same compact fundamental-domain gluing as \SeriesRef{night:P3F.26}. The displayed group and cohomology maps thus belong to this compact
smooth manifold.

\paragraph{The localized specialization map.}\phantomsection\label{iv:k81:part:8}
Fix any free OS49 finite cap of order \(m_0=3k\), and add finitely
many effective smooth logarithmic caps of orders \(m_i\) with their complete
norm vectors \(\ell_i\). The invariant covector \(\psi\) measures \(n_i=\psi(\ell_i)\).
Quotient the fundamental-group presentation by the normal fibre
subgroup killed by \(\psi\). The remaining marked relations are
\begin{equation}
m_i\alpha_i-n_i\gamma=0,\qquad
                  \sum_i\alpha_i+b_0\gamma=0.             \label{iv:k81:eq:OT.16}
\end{equation}
The integer \(b_0\) includes the ordinary order-one clutches and base
framing.

A sphere member must have pairwise coprime effective orders. Indeed if a
prime \(p\) divides two orders, all other invertible-order meridians can be
eliminated modulo \(p\), while the indicated two have only their one sum
relation; their own norm equations constrain only \(\gamma\). This quotient
has a nonzero first homology class over \(\mathbb F_p\). When only \(m_i\) is divisible
by \(p\), its coefficient \(n_i\) must be a unit modulo \(p\), for otherwise \(\gamma\)
remains unconstrained after the same elimination. These are exact
consequences of \eqref{iv:k81:eq:OT.16}, independent of the other entries of \(\ell_i\).

For the localized presentation, use pairwise coprime effective orders
and suspension norms satisfying \(\gcd(m_i,n_i)=1\).
The preceding two-cap example has these data. Fix a prime \(p\)
dividing one added smooth-cap order, and put \(R_p=\mathbb Z_{(p)}\).
Then \(p\nmid m_0\), \(p\ne3\), and no other effective order
is divisible by \(p\).~All the other finite
cap pullbacks become isomorphisms onto their invariant \(R_p\)-lattices by
the finite covering and transfer; their degrees are units in \(R_p\).
The II and cusp maps remain the integral invariant maps. The unchanged
parabolic complex \eqref{iv:k81:eq:OT.6} has \(H^1=0\) over \(R_p\) and invariant degree-two
generator \(\omega\).

Write the full chosen norm vector as \(\ell=(n,a,b,d)\), with \(n\in R_p^\times\).
An explicit basis of its annihilator in the dual lattice is
\begin{equation}
u-(a/n)\psi,\qquad w-(b/n)\psi,
                         \qquad\delta-(d/n)\psi.          \label{iv:k81:eq:OT.17}
\end{equation}
The local degree-two quotient is \((R_p/m_iR_p)^3\), by the same torus
covering as \eqref{iv:k81:eq:OT.3}, now with \(\Lambda_{(p)}+R_p(\ell/m_i)\), where
\(\Lambda_{(p)}=\Lambda\otimes_{\mathbb Z}R_p\). Its natural quotient map
is contraction with \(\ell\) modulo \(m_i\). On the global invariant,
\begin{equation}
\iota_\ell\omega=-b u+a w+3n\delta-3d\psi,
 \qquad\text{coordinates in \eqref{iv:k81:eq:OT.17}: }(-b,a,3n).           \label{iv:k81:eq:OT.18}
\end{equation}
The third coefficient is a unit in \(R_p\). The full local and global sheaf
presentation is therefore
\begin{equation}
[\ m_i I_3\mid(-b,a,3n)^t\ ],
 \qquad H^1(R^2\pi_*R_p)=(R_p/m_iR_p)^2\ne0.                 \label{iv:k81:eq:OT.19}
\end{equation}
The flat base change \(\mathbb Z\to R_p\) carries the covering
lattice in \eqref{iv:k81:eq:OT.22} and its exterior square to this localized map.
Contraction with the same vector \(\ell\) gives the coordinates
in \eqref{iv:k81:eq:OT.18}. Thus \eqref{iv:k81:eq:OT.19} is the localized form of the
specialization quotient in \eqref{iv:k81:eq:OT.26}, with every source, line and
\(\delta\) coefficient included.

\paragraph{Good type-II roots and the fundamental-group quotient.}\phantomsection\label{iv:k81:part:9}
At \(t=1\), the elliptic block of \(T_B\) is
\(T_{B,\mathrm{ell}}=\left(\begin{smallmatrix}1&1\\-1&0\end{smallmatrix}\right)\).
It satisfies \(T_{B,\mathrm{ell}}^3=-I\), \(T_{B,\mathrm{ell}}^6=I\), and its characteristic
polynomial is \(z^2-z+1\). A good root has trivial elliptic
monodromy \(T_{B,\mathrm{ell}}^{m_{\rm II}}\), so \(6\mid m_{\rm II}\). Put
\(q=t-1\). The source equation is
\begin{equation}
y^2=x^3-3(1+q)^3q x+(1+q)^4q(1+2q),
                       \qquad G=((1+q)^2,(1+q)^2).       \label{iv:k81:eq:OT.27}
\end{equation}
For a good root \(m_{\rm II}=6l\), \(l\in\mathbb Z_{\ge1}\), put \(q=z^{6l}\),
\(x=z^{2l}\xi\), \(y=z^{3l}Y\). On a chosen punctured root sheet
the inverse is \((q,x,y)\mapsto(q^{1/(6l)},z^{-2l}x,z^{-3l}y)\).
Both composites fix the source or root coordinates on that sheet.
Its minimal equation and marked section are
\begin{equation}
\begin{split}
 Y^2&=\xi^3-3(1+z^{6l})^3z^{2l}\xi
                   +(1+z^{6l})^4(1+2z^{6l}),\\
 \xi(G')&=z^{-2l}(1+z^{6l})^2,\qquad
 Y(G')=z^{-3l}(1+z^{6l})^2,\qquad
                  -\xi(G')/Y(G')=-z^l .
 \end{split}                                                \label{iv:k81:eq:OT.28}
\end{equation}
Thus \(G'\text{ and }Q'=3G'\) both tend to \(O\) on the central curve
\(Y^2=\xi^3+1\). The deck is
\begin{equation}
D:(z,\xi,Y)\longmapsto
       (\zeta_{m_{\rm II}}z,\zeta_{m_{\rm II}}^{-2l}\xi,
                              \zeta_{m_{\rm II}}^{-3l}Y).        \label{iv:k81:eq:OT.29}
\end{equation}
Its central order is six. The small formal-group inverse of
\(m_{\rm II}\) gives the \(D\)-invariant section \(R_{\rm II}\) with \(m_{\rm II}R_{\rm II}=Q'\) and \(R_{\rm II}(0)=O\).

The local six-point blowup/quotient/contraction diagram of \SeriesRef{night:P3F.43} applies
to the two marked sections \(G'\) and \(O\) individually. Both meet the same
order-six exceptional curve at finite coordinates, whereas all three
contractions occur at its infinity point. Their exceptional coefficients
cancel in their difference. The explicit Cartier identity is therefore
\begin{equation}
\beta^*\mathcal O(G'-O')
               =\pi^*\alpha^*\mathcal O(G-O).             \label{iv:k81:eq:OT.30}
\end{equation}
This is the local diagram of \SeriesRef{night:P3F.43} with \(d=1\); its two section divisors define the local correspondence. Outside
this type-II neighbourhood the line is the given component-supported
line at the selected \(I_2\) fibre. Translation \(Q'\) tends to \(O\) and
fixes all six centres, so \eqref{iv:k81:eq:OT.30} carries the source/line
suspension and its deck action through that diagram.

Lift \(t_{-R_{\rm II}}\) on this root line to \(F\). In the finite
character gauge, \(DFD^{-1}=\chi F\), \(\chi^{m_{\rm II}}=1\), and
\(B_0=b_{\rm II}(q)F^{m_{\rm II}}\). The invariant norm-root correction from \SeriesRef{night:P3F.43} gives
the commuting full lift \(A_0\) with \(A_0^{m_{\rm II}}=B_0^{n_{\rm II}}\); it retains the
factor \(\chi^{n_{\rm II}m_{\rm II}(m_{\rm II}-1)/2}\) and the prescribed \(\delta\) character.
The coefficient covector \(\psi\) kills the elliptic and physical-\(\delta\)
periods and takes value one on the full suspension period \(B\). Lifting
the explicit root relation \(A^{m_{\rm II}}=B^{n_{\rm II}}\) to the lattice thus
gives
\begin{equation}
\psi(\ell_{\rm II})=n_{\rm II},\qquad
          m_{\rm II}\alpha_{\rm II}-\ell_{\rm II}=0,
          \quad m_{\rm II}\alpha_{\rm II}-n_{\rm II}\gamma=0
                       \text{ after the psi quotient}. \label{iv:k81:eq:OT.31}
\end{equation}
All other source and \(\delta\) entries of \(\ell_{\rm II}\) remain in the first
relation. This establishes the norm before using the base
determinant.

Every such effective free good-II cap has order divisible by six, and
the IV-star cap has order \(3k\). There is an explicit surjection
of the full fundamental-group presentation onto \(\mathbb Z/3\): send the
IV-star base meridian to 1, the good-II meridian to -1, every other
base meridian to zero, and every fibre generator to zero. Both
multiple-cap relations vanish because their orders are divisible by
three; the base sum and all affine conjugation relations also vanish.
The local free quotient maps retain exactly these root meridians, so
this is a homomorphism on the filled manifold. Hence a good-II root
replacement cannot be a sphere member. 

\end{proof}

\subsection{Source-zero return classes and fan changes}
\label{iv:sec:source-zero-returns}

\begin{theorem}[Return classes for vertical-edge fans]\hypertarget{tag-02VV}{}\label{night:P3K.82}
\StatementRecord{night:P3K.82}{proved}{02VV}{\SeriesRef{night:P3F.35}, \SeriesRef{iv:correction:P3K.31}, \SeriesRef{iv:correction:P3K.60}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.80}}
Consider the marked source
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),\qquad
 q=T-(v^2-2v),\qquad \lambda=v^N\lambda_0,
\]
where
\[
 (a,b,m)=(1,2,4p)\quad\hbox{or}\quad(2,1,4p-1),
 \qquad p\in\mathbb Z_{\geq1},\quad k\in\mathbb Z_{\geq0},\quad N=km.
\]
Retain either cap norm sign \(\nu=\pm1\), every realized finite
character, and the full annular cochain. The case \(k=0\) is the
fixed-scalar loop on the compact source annulus. For \(j\in\mathbb Z\),
let \(T_j=T(e_1+je_2,e_2)\), where \(T(u,w)\) has triangles
\((0,u,w)\), \((u,w,u+w)\) and their lattice translates. Write
\(Z_j\in\mathbb Z/28\) for the oriented return class of the positive
source-zero loop, using the physical Hopf transfer of
\cref{night:P3K.68}; the identification is
\(\mu(\Sigma_j)=Z_j/28\) in \(\mathbb Q/\mathbb Z\). Then
\begin{equation}\label{iv:eq:K82:ZV1}
 Z_j-Z_0
 =2b\binom{j+1}{3}+(3-b)\binom{j+1}{2}
       -N\binom j2\pmod{28}.
\end{equation}
Here \(\binom{x}{r}=x(x-1)\cdots(x-r+1)/r!\) at every integer
\(x\). In the reduced branch \((a,b,m)=(2,1,4p-1)\),
\begin{equation}\label{iv:eq:K82:ZV2}
 Z_j=k(3p-1)+2\binom{j+2}{3}
                  -k(4p-1)\binom j2\pmod{28}.
\end{equation}
For the good branch, \cref{iv:eq:K82:ZV1} gives the return relative
to its selected fan \(T_0\).
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Period maps and the closed parameter seam.}
On the protected selected-cusp neighbourhood the complete periods are
\[
 h(Z,V,q)=(\kappa qZ,\alpha V,q),\qquad
 B(Z,V,q)=(gZ,q\eta V,q).
\]
The coefficients are nowhere-zero functions of the unchanged height
\(q\) and the cut source parameter. The source and line maps of
\cref{night:P3K.80} give their single-loop winding matrix
\[
 W=\begin{pmatrix}1&b\\-a&N-2\end{pmatrix}.
\]
Put
\[
 P_j=\begin{pmatrix}1&0\\j&1\end{pmatrix},\qquad
 P_j^{-1}=\begin{pmatrix}1&0\\-j&1\end{pmatrix},
\]
\[
 C_j(Z,V,q)=(Z,Z^{-j}V,q)=:(Z^{(j)},V^{(j)},q).
\]
The inverse is
\(C_j^{-1}(Z^{(j)},V^{(j)},q)
=(Z^{(j)},(Z^{(j)})^jV^{(j)},q)\).
On an absolute cone \(\sigma\), the pullback of the character
\((Z^{(j)})^r(V^{(j)})^s q^h\) is
\(Z^{r-js}V^s q^h\). Thus the character-semigroup map is
\((r,s,h)\mapsto(r-js,s,h)\), with inverse
\((r,s,h)\mapsto(r+js,s,h)\), between the cones
\(P_j^{-1}\sigma\) and \(\sigma\). These maps extend to their
affine toric charts and attach the common exterior by their inverses.
They carry the source line, finite root charts and annular cochain
with the same height \(q\), and satisfy \(P_j^{-1}e_2=e_2\).

Use the actual generators \(h_j=hB^j\), \(B_j=B\). Conjugation by
\(C_j\), including every unit factor, gives
\begin{equation}\label{iv:eq:K82:ZV3}
 \begin{aligned}
 \kappa_j&=\kappa g^j, & g_j&=g,\\
 \alpha_j&=\alpha\eta^j\kappa^{-j}g^{-j^2}, &
 \eta_j&=\eta g^{-j}.
 \end{aligned}
\end{equation}
In these coordinates the periods are
\(h_j(Z^{(j)},V^{(j)},q)=(\kappa_jqZ^{(j)},\alpha_jV^{(j)},q)\)
and
\(B_j(Z^{(j)},V^{(j)},q)=(g_jZ^{(j)},q\eta_jV^{(j)},q)\).
Their multiplier winding matrix is \(P_j^{-1}WP_j\).

Set \(L_0=\nu k\). The forward ordinary closing is
\((Z^{(j)},V^{(j)},q)\mapsto(Z^{(j)},q^{L_0}V^{(j)},q)\).
After reindexing by \(B_j^{-L_0}\), its bounded arrow is
\[
 E(Z^{(j)},V^{(j)},q)
       =(g_j^{-L_0}Z^{(j)},\eta_j^{-L_0}V^{(j)},q).
\]
Choose logarithms \(G_j=\log g_j\), \(H_j=\log\eta_j\) on the
cut interval and a smooth cutoff \(\chi_{\rm seam}\) that is zero and one on
its initial and terminal collars. The map
\(C_\tau(Z^{(j)},V^{(j)},q)=(AZ^{(j)},DV^{(j)},q)\), where
\(A=e^{L_0\chi_{\rm seam}G_j}\), \(D=e^{L_0\chi_{\rm seam}H_j}\), has inverse
\((A^{-1}Z^{(j)},D^{-1}V^{(j)},q)\). Its terminal value is
\(E^{-1}\) on the whole collar. All coefficients are evaluated at
the same \(q,v\); hence these maps commute with the two periods
and the physical circle. Their vertex expressions are
\begin{equation}\label{iv:eq:K82:ZV4}
 \begin{split}
 (a_0,b_0,c_0)&\longmapsto((AD)^{-1}a_0,Ab_0,Dc_0),\\
 (u_0,v_0,w_0)&\longmapsto(ADu_0,D^{-1}v_0,A^{-1}w_0).
 \end{split}
\end{equation}
Both coordinate products remain \(q\). The three overlap rows are
the following actual maps:
\[
\begin{array}{c|ccc}
 &u_0&v_0&w_0\\ \hline
 C_0&\kappa_j\alpha_jb_0c_0&\alpha_j^{-1}a_0b_0&\kappa_j^{-1}b_0^{-1}\\
 C_1&g_j\eta_jb_0c_0&\eta_j^{-1}c_0^{-1}&g_j^{-1}a_0c_0\\
 C_2&a_0^{-1}&a_0b_0&a_0c_0
\end{array}
\]
Substitution of \cref{iv:eq:K82:ZV4} in each row gives its second
vertex map. On lap \(\ell=0,1\) of the double parameter cover use
\(C_\tau E_\tau^{-\ell}\). At the middle collar both formulas are
\(E^{-1}\), and at the final collar the map is \(E^{-2}\).
This is the pullback of the single seam. It retains the cap square,
its norm sign and every finite character.

\item \emph{The doubled plumbing product and its integral traces.}
Set
\begin{equation}\label{iv:eq:K82:ZV5}
 \begin{split}
 \mathcal B_j&=2P_j^{-1}WP_j,\qquad t=N-1,\\
 (l_0,l_1,l_2)
   &=(\mathcal B_{22}-\mathcal B_{21},
      \mathcal B_{11}-\mathcal B_{12},\mathcal B_{22}).
 \end{split}
\end{equation}
Multiplication gives
\begin{equation}\label{iv:eq:K82:ZV6}
 \begin{split}
 l_0&=2\{N+a-2+(3-N-b)j+bj^2\},\\
 l_1&=2\{1+b(j-1)\},\qquad l_2=2(N-2-bj).
 \end{split}
\end{equation}
The restrictions of the full maps to the zero section give the normal
transition matrices in the ordered curve charts:
\[
 \begin{aligned}
 D_0&=\operatorname{diag}(\eta_j/\alpha_j,\kappa_j\alpha_j),\\
 D_1&=\operatorname{diag}(\kappa_j/g_j,g_j\eta_j),\qquad
 D_2=\operatorname{diag}(\eta_j,\kappa_j).
 \end{aligned}
\]
Their first windings are \(l_i\) and their determinant winding is
\(2t\). Divide each coefficient by its value at the initial
parameter. A resulting coefficient of winding \(d\) is exactly
\(e^{id\theta}\exp u(q,\theta)\), with its periodic logarithm
\(u(q,0)=u(q,2\pi)=0\).

For a smooth \(\vartheta:[0,1]\to[0,\pi/2]\), constant near the
ends and increasing between them, define the unit quaternion
\[
 H_d(s,\theta)=
 \bigl(\sin\vartheta(s)e^{id\theta}+\mathbf j\cos\vartheta(s)\bigr)
 \bigl(\sin\vartheta(s)+\mathbf j\cos\vartheta(s)\bigr)^{-1}.
\]
It is one at \(s=0\) and at both parameter ends, and is
\(e^{id\theta}\) at \(s=1\). In the complex-oriented coordinate
\(Q=n_0+\mathbf j\overline{n_1}\), the map
\(Q\mapsto H_tQH_{l_i-t}\) ends at
\(\operatorname{diag}(e^{il_i\theta},e^{i(2t-l_i)\theta})\).
Multiplication by the diagonal exponentials of the two full
logarithms, with a radial cutoff, therefore ends at the original
based matrix \(D_i(\theta_*)^{-1}D_i(\theta)\). The inverse uses
the inverse diagonal and quaternion factors in reverse order.
The vertex maps and these three tube maps agree on their collars.

To restore the full germs, use
\(R_\epsilon(z,n)=(z,\epsilon n)\) and
\(R_\epsilon^{-1}FR_\epsilon\), whose limit at \(\epsilon=0\)
is the given zero-section map and normal derivative. Its inverse
is \(R_\epsilon^{-1}F^{-1}R_\epsilon\), with the corresponding
invertible limit. On a common small tube these are smooth families.
Multiply their velocity fields by cutoffs supported in the three
disjoint tube interiors and integrate, keeping the vertex collars
fixed. Transport the rounded boundary by this isotopy. This gives
an ordinary product of the complete doubled plumbing.

The physical base and normal weights are
\(w=(0,1,-1)\), \(d=(-2,-1,-1)\). They are carried unchanged by
\(P_j^{-1}e_2=e_2\). In the angular part of the product, its normal
circle action is
\[
 Q\longmapsto
 (H_te^{-iw_i\phi/2}H_t^{-1})Q
 (H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}).
\]
The full action is its conjugate by the displayed diagonal unit
map; its metric is carried by that same map. Along a positive
source path write \(U=\cos\chi+\mathbf j\sin\chi\) and
\(E_i=e^{iw_i\phi/2}\). At the normal section \(q_H=1\), the
orbit trace is
\[
 E_i^{-1}UE_iH_tE_i^{-1}H_t^{-1}U^{-1}
          H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}.
\]
The two axis maps \(H_diH_d^{-1}\) and \(H_d^{-1}iH_d\) have
degrees \(-d\) and \(d\) in path--parameter orientation. Indeed,
their inverse images of \(-i\) satisfy
\(\vartheta=\pi/4\), \(d\theta\equiv\pi\pmod{2\pi}\).
For the first map the derivatives in the \((\mathbf j,\mathbf k)\)
coordinates are \((0,4)\), \((-d,0)\); for the inverse-axis map
they are \((0,-4)\), \((-d,0)\). The ordered target coordinates
\((\mathbf j,\mathbf k)\) are negative at \(-i\), giving the
stated signs, including negative \(d\); \(d=0\) is constant.
The quaternion volume integral for an axis of degree \(e\) and
angle \(c\phi/2\) is \(ce\). Its product boundary terms vanish
on the based radial and angle ends, and the parameter faces cancel.
For the stable derivative use the covering
\((l,r):Q\mapsto lQr^{-1}\) of \(SO(4)\). A left factor contributes
its third degree and a right factor its negative. The base rotation
has only the angle variable; its Spin endpoint and the normal Spin
endpoint are both \((-1)^{w_i}\), so their product closes. Thus the
orbit and stable derivative degrees are
\begin{equation}\label{iv:eq:K82:ZV7}
 I_i=tw_i+d_i(l_i-t),\qquad
 W_i=tw_i-d_i(l_i-t).
\end{equation}

Choose generic normal sections, join their vertex endpoints by
paths of squared moduli and phases, and cap the parameter-independent
ends by \(D^2_\theta\times S^1_\phi\), constant in the disc
variable. These vertex traces factor through dimension two. The
coordinate-to-ambient stable frame map extends through each annulus
times its normal four-disc, so its third class pairs trivially with
these capped traces.
For the three-curve union, Mayer--Vietoris gives
\(H^2=\mathbb Z^3\) with the complex curve generators and
\(H^3=0\). Integral duality in its sphere ambient manifold gives
\(H_3=\mathbb Z^3\), generated by the positive normal meridians
\(m_i\), and \(H_2=0\) for the common exterior. Let \(D_i\) be
the relative dual cycles, \(m_i\cdot D_j=\delta_{ij}\).
Identify the absolute and relative free groups with \(\mathbb Z^3\)
by the respective maps \(m_i\mapsto\mathbf e_i\) and
\(D_i\mapsto\mathbf e_i\). In these coordinates let \(V\) be
the variation matrix and \(\delta_i\) the ambient stable derivative
paired with \(D_i\).
For a joining chain \(x_i\) with boundary \(a_i-a_0\), the
positive-circle sweep satisfies
\(\partial\Delta=-\Delta\partial\) and
\(\Delta x_i=w_iD_i-w_0D_0\). The action prism and the derivative
chain rule, with the same caps, give the integral identities
\begin{equation}\label{iv:eq:K82:ZV8}
 \begin{split}
 V(w_i\mathbf e_i-w_0\mathbf e_0)&=I_i\mathbf e_i-I_0\mathbf e_0,\\
 w_i\delta_i-w_0\delta_0&=W_i-W_0.
 \end{split}
\end{equation}
Since \(w_0=0\) and \(w_1=1\),
\begin{equation}\label{iv:eq:K82:ZV9}
 V_{11}=2t-l_1,\qquad \delta_1=l_1-2l_0+2t.
\end{equation}

\item \emph{The single native product and its free right integer.}
At the first vertex use \((z,n_0,n_1)=(c_0,a_0,b_0)\); at the
second use
\begin{equation}\label{iv:eq:K82:ZV10}
 (z',n'_0,n'_1)=(\eta_jv_0,g_jw_0,u_0/(g_j\eta_j)).
\end{equation}
Its inverse is
\((u_0,v_0,w_0)=(g_j\eta_jn'_1,\eta_j^{-1}z',g_j^{-1}n'_0)\).
The \(C_1\) row gives \(z'=z^{-1}\), \(n'=zn\), with both
products equal to \(q\). All coefficients are the original periodic
functions, including their integer winding.
The normal-order interchange is the unitary path
\[
 S_\tau=\frac12\begin{pmatrix}
 1+e^{\pi i\tau}&1-e^{\pi i\tau}\\
 1-e^{\pi i\tau}&1+e^{\pi i\tau}
 \end{pmatrix}.
\]
It has inverse \(S_\tau^*\), commutes with the transition \(zI\),
and conjugates the two Spin factors by fixed positive-orientation
lifts, preserving their third degrees.

Put \(U(z)=(1+\mathbf jz)/\sqrt{1+|z|^2}\) and
\(q_H=U(z)(n_0+\mathbf j\overline{n_1})\). The doubled
native-to-ordinary boundary comparison is
\begin{equation}\label{iv:eq:K82:native-comparison}
 \begin{gathered}
 \Gamma_\theta(h,q_H)=(h,Lq_HR),\\
 L=UH_tU^{-1},\qquad R=H_{l_1-t},\qquad
 (\deg L,\deg R)=(2t,0).
 \end{gathered}
\end{equation}
Here \(h=UiU^{-1}\), and the full unit homotopies constructed in
(2) are included. To fix the sign, write
\(z=\tan\chi\,e^{i\psi}\) and use
\(\omega(g)=-\operatorname{tr}(g^{-1}dg)^3/(24\pi^2)\).
The identity
\[
 \omega(gh)=\omega(g)+\omega(h)
  +\frac1{8\pi^2}d\operatorname{tr}
       (g^{-1}dg\wedge dh\,h^{-1})
\]
expresses \(\int\omega(UH_tU^{-1})\) as its two pole boundary
terms. The first pole contributes zero. At the second pole,
\(U=\mathbf j e^{i\psi}\), \(H_t=e^{it\theta}\);
the two trace terms are each \(-2t\,d\psi\wedge d\theta\).
The degree is therefore \(-2t\) in complex-curve-times-parameter
orientation. Near \(z=0\), the derivatives of \(h\) in
\((\Re z,\Im z)\) are \((-2\mathbf k,-2\mathbf j)\), so
the Hopf sphere has the opposite orientation and the left degree
is \(2t\). The right factor has only radial and parameter variables.

The inverse comparison extends over the exterior cylinder.
For \(y\in D^3\), \(s\in[0,1]\), put
\[
 \lambda(y,s)=\min\{2/(2-s),1/|y|\},\qquad
 \rho(y,s)=(\lambda y,2+\lambda(s-2)),\qquad 1/0=\infty.
\]
This retracts the cylinder onto
\(D^3\times\{0\}\cup S^2\times[0,1]\) and fixes that
subspace. Compose \(L^{-1},R^{-1}\), with value one on the
bottom, with \(\rho\). Relative smoothing within distance \(1/2\)
of these unit maps, followed by the explicit radial
map \(x\mapsto x/|x|\) in \(\mathbb R^4\setminus\{0\}\)
give unit coefficient maps \(A_{\rm ext}(y,\theta),B_{\rm ext}(y,\theta)\) on the
cylinder, fixed on the protected boundary collars. Then
\[
 \begin{aligned}
 \psi_\theta(y,q_H)&=(y,A_{\rm ext}(y,\theta)q_HB_{\rm ext}(y,\theta)),\\
 \psi_\theta^{-1}(y,q_H)&=(y,A_{\rm ext}^{-1}q_HB_{\rm ext}^{-1})
 \end{aligned}
\]
is the inverse comparison on the side and extends over the normal
four-disc. The side orientation is
\(\Omega_{S^2}\wedge d\theta\), whereas the top orientation is
\(-\Omega_{D^3}\). Stokes therefore gives endpoint degrees
\((-2t,0)\). The ordinary return is the native return followed
by this endpoint map, so their right free integers agree.

The ambient-to-star frame map is also explicit. On the first
resolution write \(u=U(z)\),
\(c=n_0+\mathbf j\overline{n_1}\), \(q_H=uc\).
The inverse \(c=u^{-1}q_H\) has source derivative
\(dc=-u^{-1}(du)u^{-1}q_H\). In an ambient frame its full matrix
is \(\left(\begin{smallmatrix}B_2&0\\\mathcal S(q_H)&L_{q_H}R_4\end{smallmatrix}\right)\),
where \(\det B_2=-1\) and \(R_4=\operatorname{diag}(-1,1,1,1)\).
Replacing \(\mathcal S\) by \(s\mathcal S\), \(0\leq s\leq1\), retains an
invertible positive matrix. Right multiplication by the inverse
constant value at \(q_H=1\) then gives
\(\operatorname{diag}(I_2,L_{q_H})\). Thus its third class is
the cohomology class taking value one on \(m_1\) and zero on the
other meridians. The derivative change is consequently \(-V_{11}\).
The product disc satisfies \(D_1=-[D^3_h]\). For a based map
\(\gamma:(D^3,S^2)\to(S^3,1)\), right multiplication is
\(R_\gamma(y,q_H)=(y,q_H\gamma(y))\), with inverse \(R_{\gamma^{-1}}\).
After removing its triangular derivative shear, its normal tangent
block in the left-quaternion frame is \(\operatorname{Ad}_{\gamma^{-1}}\).
For the complex rank-two bundle \(E_\gamma\) clutched by \(\gamma\), the
complexified adjoint clutch is \(\operatorname{End}_0(E_\gamma)\).
Consequently \(p_1(\operatorname{Ad}_\gamma)=-4c_2(E_\gamma)
=2p_1((E_\gamma)_{\mathbb R})\). With \(L_{q_H}\) as the degree-one
stable generator, \(\operatorname{Ad}_{\gamma^{-1}}\) has third class
\(-2\deg\gamma\); thus the right generator has derivative
\(-2\) on \([D^3_h]\). Hence the doubled right
integer is \((\delta_1-V_{11})/2\), with these exact frame and
orientation maps. This is the local frame calculation used in
\cref{night:P3K.71}.

Choose a complete connection with this single native boundary
product and pull it back to the double parameter cover. Its return
is the square of the single return. Interpolating connections with
the same boundary product gives a relative endpoint isotopy, so the
doubled product above computes that square. The right free
coordinate is additive under composition. Its single value is
therefore
\begin{equation}\label{iv:eq:K82:ZV11}
 r_j=\frac{\delta_1-V_{11}}4
     =\frac{l_1-l_0}{2}
     =-N+(N+2b-3)j-bj^2.
\end{equation}
All \(l_i\) are even, and the equality is in the integral free
coordinate of the actual relative return.

\item \emph{The flop and the sum over vertical fans.}
In Cox coordinates of weights \((1,1,-1,-1)\), let
\(z=\xi_1/\xi_0\), \(n_i=\xi_0\zeta_i\).
The seam in \cref{iv:eq:K82:ZV4} lifts to
\begin{equation}\label{iv:eq:K82:ZV12}
 (\xi_0,\xi_1,\zeta_0,\zeta_1)
    \longmapsto(\xi_0,D\xi_1,(AD)^{-1}\zeta_0,A\zeta_1).
\end{equation}
It fixes \(q=\xi_0\xi_1\zeta_0\zeta_1\), and its inverse has
the reciprocal coefficients evaluated at this same \(q,v\).
It commutes with the auxiliary action
\((\xi_0,\xi_1,\zeta_0,\zeta_1)
\mapsto(\rho\xi_0,\rho\xi_1,\rho^{-1}\zeta_0,\rho^{-1}\zeta_1)\)
and the physical action of weights \((0,1,-1,0)\).
It therefore gives maps on both small resolutions of the common
rank-one matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\).
The other-ruling charts are
\((n_0/n_1,zn_1,n_1)\) and \((n_1/n_0,zn_0,n_0)\).
On the first chart their inverse is
\((x,y,w)\mapsto(z,n_0,n_1)=(y/w,xw,w)\), and on the second it
is \((y/w,w,xw)\), on their dense overlaps. The contractions of
these new affine charts to the common rank-one matrix are
\[
 (x,y,w)\longmapsto
 \begin{pmatrix}xw&w\\xy&y\end{pmatrix},\qquad
 (x,y,w)\longmapsto
 \begin{pmatrix}w&xw\\y&xy\end{pmatrix}.
\]
These polynomial maps extend over \(w=0\). On the locus of
nonzero matrices the image and row lines are uniquely determined,
so the old and new contractions give inverse identifications there.
Their lifts to the common blowup are the two primitive rulings of
\cref{night:P3F.35}. The seam preserves each stable locus
\((\xi_0,\xi_1)\ne0\) and \((\zeta_0,\zeta_1)\ne0\), so
it descends through both contractions. The normal-order interchange
is \(S_\tau\) above. These maps retain every full period multiplier
and the common exterior.

For \(Q_1=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)\)
we have \(P_jQ_1=P_{j-1}\). The corresponding dense character
map is \((Z^{(j)},V^{(j)})\mapsto
(Z^{(j)},Z^{(j)}V^{(j)})=(Z^{(j-1)},V^{(j-1)})\).
Writing \(\Pi_{\rm old},\Pi_{\rm new}\) for these contractions,
let \(F=\Pi_{\rm new}^{-1}\Pi_{\rm old}\) on the common
exterior; its inverse is \(\Pi_{\rm old}^{-1}\Pi_{\rm new}\).
Transport its link radius by
\(r_{\rm new}=r_{\rm old}\circ F^{-1}\). On these matched links
the Hopf arrow and its inverse are
\[
 T(h,q_H)=(q_H^{-1}hq_H,q_H),\qquad
 T^{-1}(h,q_H)=(q_Hhq_H^{-1},q_H).
\]
The complex-normal reset is \((y,q_H)\mapsto(Jy,Jq_H)\). For
\(q_H=q_0+iq_1+\mathbf jq_2+\mathbf kq_3\), put
\[
 J(q_H)
   =q_0+iq_1+\mathbf jq_2-\mathbf kq_3
   =\mathbf k\overline{q_H}\,\mathbf k^{-1}.
\]
It is its own inverse, reverses each factor orientation, and thus
preserves the product orientation; it extends over \(D^3\times D^4\).
With this reset, the conjugation of relative
coordinates proved in \cref{night:P3K.71} is
\((m,n,s)\mapsto(m+2n,-n,s+n)\).
The physical Hopf transfer of \cref{night:P3K.68} sends its
commutator generator to the oriented sphere of invariant
\(1/28\). Applying this map to the native integer in
\cref{iv:eq:K82:ZV11} gives
\begin{equation}\label{iv:eq:K82:ZV13}
 Z_{j-1}-Z_j=r_j\pmod{28}.
\end{equation}
After the inverse character identification the maps are the identity
on the common exterior. Thus the source, finite cap, signed norm
and annular closing are carried by the displayed arrows. The common
blowup and its two primitive rulings preserve the integral sphere
topology by \cref{night:P3F.35}.

Let
\[
 F(j)=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2}-N\binom j2.
\]
The falling-factorial identities give \(F(0)=0\) and
\(F(j-1)-F(j)=r_j\). They hold as polynomial identities, and their
values are integers for negative arguments as well, since
\(\binom{x}{r}=(-1)^r\binom{r-x-1}{r}\) for \(x<0\).
The inverse flop supplies the reverse steps. Iterating in both
directions proves \cref{iv:eq:K82:ZV1} for every integer \(j\).
When \(b=1\), Pascal's identity gives
\(F(j)=2\binom{j+2}{3}-N\binom j2\).

The fixed-scalar loop and the coupled loop use
the same actual source and cap. In the independent scalar parameter
\(r\) of \cref{night:P3K.80}, the periods have factors \(r^m\),
the cap has factor \(r^\nu\), and its forward deck is
\((q_1^\nu,h_\infty^\nu)\). On the compact annulus choose
\(r_*=v_*^kr_0\), \(r_0^m=\lambda_0\). In the source and scalar
phase coordinates the coupled path \((s,ks)\) is joined, relative
to its endpoints, to
\((\min(2s,1),k\max(2s-1,0))\) by straight interpolation,
with a smoothing of the corner. Its full endpoint deck is
\((q_1^{k\nu},h_\infty^{k\nu})\); all commuting units and finite
characters are carried throughout. The resulting concatenation is
the fixed-scalar loop followed by \(k\) scalar loops. In the
reduced branch \cref{night:P3K.80} gives the first return as zero
and the scalar increment as \(3p-1\), so \(Z_0=k(3p-1)\),
including \(k=0\). Substitution proves \cref{iv:eq:K82:ZV2}.
Finally \(F(1)=3-b=a\), which gives the same opposite-diagonal
return difference as \cref{iv:correction:P3K.60}.
\end{enumerate}
\end{proof}

\subsection{The good-branch source-zero return}
\label{iv:sec:good-source-zero-return}

\begin{theorem}[Good-branch source-zero return]\hypertarget{tag-02VW}{}\label{night:P3K.83}
\StatementRecord{night:P3K.83}{proved}{02VW}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3K.1}, \SeriesRef{iv:correction:P3K.60}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.82}}
Consider the marked source
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),
 \qquad (a,b,m)=(1,2,4p),\quad p\in\mathbb Z_{\geq1}.
\]
Use either norm sign \(\nu=\pm1\), every realized finite physical
circle character, and the prescribed Cartier, root and annular
maps, including the integral annular cochain. In the selected
Tate fan \(T_0\), the positive source-zero loop at fixed nonzero
scalar has physical integer index and oriented return class
\[
 A_M=0,\qquad [\Sigma]=0\in\Theta_7.
\]
The opposite-diagonal fan \(JT_0\) has oriented return class
\(1\in\Theta_7\), where the generator has \(\mu=1/28\).
For every \(k\in\mathbb Z_{\geq0}\), the coupled loop
\(\lambda(v)=\lambda_0v^{km}\) has the same two oriented classes,
respectively \(0\) and \(1\); \(k=0\) denotes the fixed-scalar loop
on the compact source annulus. The vertical-fan return differences
are given by \cref{night:P3K.82}.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The source coordinates and the compact positive cut.}
We use the source and Cartier maps in the proof of
\cref{night:P3K.80}, with \(a=1\). We first specify their
coordinate and coefficient maps. Put
\[
 \vartheta_0(v)=v^2-2v,\qquad
 \vartheta_1(v)=\frac{1+4v-(1-8v)^{3/2}}8,\qquad
 q_i=T-\vartheta_{i-1}(v)\quad(i=1,2).
\]
The square-root branch equals one at \(v=0\). The function
\(\vartheta_1-\vartheta_0\) has derivative \(4\) there; write
\(\psi\) for its inverse germ. Thus
\[
 v=\psi(q_1-q_2),\qquad T=q_1+\vartheta_0(v).
\]
These equations give the inverse base map throughout a sufficiently
small two-node neighbourhood.

In source Cox coordinates \((s_0,s_1,t_0,t_1)\), of auxiliary
weights \((1,1,-1,-1)\), the maps to the marked source are
\[
 X=s_0t_1,\quad Y=\frac{s_0t_0+s_1t_1}{2},\quad
 v=\frac{s_1t_1-s_0t_0}{2},\quad
 T=s_1t_0-X^2-(1-2v)X.
\]
For \(x=s_0,\ y=t_1,\ k_s=s_1-s_0,\ l_s=t_0+t_1\) and
\(\sigma_s=\sqrt{1+xy}\), set
\[
 F_+=\frac{(\sigma_s+1)k_s-x^2l_s/(\sigma_s+1)}2,\qquad
 F_-=\frac{(\sigma_s+1)l_s-y^2k_s/(\sigma_s+1)}2.
\]
Then \(q_1=F_+F_-\). This change over \((x,y)\) has determinant
\(\sigma_s\) and inverse
\[
 k_s=\frac{(\sigma_s+1)F_++x^2F_-/(\sigma_s+1)}{2\sigma_s},
 \qquad
 l_s=\frac{y^2F_+/(\sigma_s+1)+(\sigma_s+1)F_-}{2\sigma_s}.
\]
To carry the second discriminant branch as well, put
\[
 A_c=1-2v,\quad x_c=\frac{-A_c+\sqrt{A_c^2-3T}}3,\quad
 R_c=(X-x_c)\sqrt{A_c+2x_c+X},
\]
\[
 \upsilon=\frac{v^2-A_cx_c^2-2x_c^3}{q_1q_2},\quad
 \mathcal A=(Y-R_c)/\upsilon,\quad \mathcal B=Y+R_c,\quad
 a_G=\mathcal A(G)/q_2 .
\]
The quotients extend as units, with \(\upsilon(0)=-1/4\) and
\(a_G(0)=2\). The two-node map is
\begin{equation}\label{iv:eq:K83:source-map}
 \alpha=-\frac{\mathcal A}{2a_G},\quad
 \beta=-2a_G\mathcal B,\qquad
 S_0=F_+,\quad T_0=F_-,\quad
 S_1=-\frac{\beta}{2F_-},\quad T_1=-\frac{2\alpha}{F_+}.
\end{equation}
The last two quotients extend across their indicated divisors.
Its leading source maps are
\((S_0,S_1)=(s_1-s_0,s_0+s_1)\) and
\((T_0,T_1)=(t_0+t_1,t_0-t_1)\), so its complex Jacobian is
\(4\) at the origin. Its analytic inverse is the unique inverse
of these displayed germs. More explicitly, the invariant inverse
first uses \(\psi\), then
\[
 Y=\frac{a_G\upsilon S_0T_1+a_G^{-1}S_1T_0}{2},\qquad
 R_c=\frac{a_G^{-1}S_1T_0-a_G\upsilon S_0T_1}{2},
\]
and the inverse of \(X\mapsto(X-x_c)\sqrt{A_c+2x_c+X}\).
The latter derivative is one at the origin. The Cox inverse on
each ruling chart is the inverse analytic germ of
\cref{iv:eq:K83:source-map}. In particular
\[
 q_1=S_0T_0,\qquad q_2=S_1T_1.
\]
On the marked divisor \(s_0=0\), one has \(S_1=S_0\), and
\[
 \kappa=\frac{S_1-S_0}{2s_0},\qquad
 \xi_{\rm node}=\kappa\,\xi_{\rm Cartier},\qquad \kappa(0)=1.
\]
The inverse coefficient map multiplies by \(\kappa^{-1}\).
The logarithms of \(\kappa\) and of the Jacobian divided by its
nonzero constant carry their determinant and line frames.

The associated positive resolution has coordinates
\((S_0,S_1,T_1,z,V)\), with auxiliary weights
\((1,1,-1,0,-1)\) and physical weights \((0,0,0,1,-1)\).
Its positive auxiliary quotient is
\begin{equation}\label{iv:eq:K83:GC1}
 W_1=\operatorname{Tot}\!\left(
 \mathcal O(-1)_{T_1}\oplus\mathcal O(-1)_V
       \longrightarrow\mathbb P^1_{[S_0:S_1]}\right)\times\mathbb C_z .
\end{equation}
For example, the \(S_1=1\) and \(S_0=1\) gauges have transition
\[
 (s,T_1,V,z)\longmapsto
       (s^{-1},sT_1,sV,z),\qquad s=S_0/S_1,
\]
whose inverse multiplies the two fibre coefficients by \(s^{-1}\).
The source functions on this quotient are
\(q_1=S_0zV,\ q_2=S_1T_1,\ v=\psi(q_1-q_2)\).
Writing \(H=|S_0|^2+|S_1|^2\), define
\begin{equation}\label{iv:eq:K83:GC2}
 b_\rho=H|T_1|^2,\quad c_\rho=H|V|^2,\quad d_\rho=|z|^2,
 \qquad \rho^4=b_\rho+c_\rho^2+d_\rho^2,\quad
 R^2=b_\rho+c_\rho d_\rho .
\end{equation}
The function \(\rho\) is proper on this bundle over
\(\mathbb P^1\). Its positive levels are regular: a nonzero
\(T_1\), \(V\), or \(z\) gives a nonzero derivative in that
complex fibre coordinate. Its radial weights on \((T_1,V,z)\)
are \((2,1,1)\), and \(R=\|S\|\|(zV,T_1)\|\).

A physical phase fixing a point of \(W_1\) has auxiliary
compensator one, since \(S\ne0\). Its fixed set is consequently
\(z=V=0\), the surface \(\mathcal O(-1)_{T_1}\) over
\(\mathbb P^1\). Choose
\(\varepsilon>0\) and \(r_1^4>4\varepsilon^2\), with
\(r_1<\rho_0\), and take
\begin{equation}\label{iv:eq:K83:GC3}
 D_1=\{\rho\leq r_1\}\ \cup\
 \{r_1\leq\rho\leq\rho_0,\ R\geq\varepsilon\}\ \cup\
 \{r_1\leq\rho\leq\rho_0,\ d_\rho\geq c_\rho\}.
\end{equation}
All identifications in this union are identity maps in \(W_1\).
At \(d_\rho=c_\rho\) one has
\(R^2=b_\rho+c_\rho^2\geq\rho^4/2>\varepsilon^2\);
this seam lies in the interior above \(r_1\). The zero section
lies in its first piece. On the fixed surface \(R=\rho^2\),
so the entire fixed surface through this neighbourhood belongs
to \(D_1\).

The removed horn has
\(r_1<\rho\leq\rho_0,\ c_\rho>d_\rho,\ R<\varepsilon\);
in particular \(V\ne0\). Its \(\rho\)- and \(R\)-faces are
regular and transverse. When \(T_1\ne0\), proportional gradients
of \(R^2\) and \(\rho^4\) would have multiplier one, and the
\(V\) derivative would give \(d_\rho=2c_\rho\).
When \(T_1=0\) on \(R=\varepsilon\), both \(V,z\) are nonzero;
the determinant in their squared-norm directions is
\(2(c_\rho^2-d_\rho^2)>0\). When \(z=0\) and \(T_1\ne0\),
the determinant in the \(T_1,V\) directions is \(2c_\rho>0\).
These arguments use squared norms only at nonzero coordinates.
They also show that in the fully nonzero case proportionality
would force \(c_\rho=d_\rho=0\). We round the corners by an
invariant rounding of these transverse defining functions,
with their outward normals.

\item \emph{The lower charged boundary.}
On the horn use the \(V=1\) gauge, whose physical weights on
\((S_0,S_1,T_1,z)\) are \((-1,-1,1,1)\). Put
\[
 \sigma^2=\|S\|^2+|T_1|^2+|z|^2,\qquad
 x=\|S\|^2/\sigma^2,\quad \zeta=|z|^2/\sigma^2 .
\]
The gauge has no residual finite group, and substitution gives
\begin{equation}\label{iv:eq:K83:GC4}
 \rho^4=\sigma^4\bigl(x(1-\zeta)+\zeta^2\bigr),\qquad
 R^2=\sigma^4x(1-x).
\end{equation}
On the horn \(x>\zeta\), so
\(f_0^2=x(1-\zeta)+\zeta^2\leq x\). Hence
\begin{equation}\label{iv:eq:K83:GC5}
 1-x\leq\frac{R^2}{\rho^4}
     <\frac{\varepsilon^2}{r_1^4}<\frac14,\qquad
 0\leq\zeta\leq1-x.
\end{equation}
Thus the closed horn has a neighbourhood on which \(x>3/4\)
and \(f_0\) is smooth and positive. Take an invariant cutoff
\(\chi\) equal to one there and supported in \(x>1/2\), and
set \(f=1+\chi(f_0-1)\) on the complete charged sphere.
On the support,
\[
 f_0^2\geq x(1-\zeta)\geq x^2>\tfrac14,\qquad
 f_0^2\leq(1-\zeta)^2+\zeta^2\leq1.
\]
It follows that \(1/2<f\leq1\), and on the horn
\begin{equation}\label{iv:eq:K83:GC6}
 \rho^2=\sigma^2f .
\end{equation}
The outer charged hypersurface \(\sigma^2f=\rho_0^2\)
therefore agrees with the \(\rho=\rho_0\) face along the horn.
The round inner sphere \(\sigma^2=r_1^2/2\) lies below the horn,
where \(\sigma^2\geq\rho^2\). Their intervening annulus is compact
and has free physical circle action. Its source functions are
the restrictions of \(q_1=S_0z,\ q_2=S_1T_1\) on the ambient
charged chart.

We remove the horn from this annulus and attach the opposite
remaining piece to \(D_1\) along the horn floor and side. On the
complementary associated chart the gluing map and inverse are
\[
 (U,w,S_1,T_1,T_0)\longmapsto
 (S'_0,S'_1,T'_1,z',V')=(Uw,S_1,T_1,UT_0,U^{-1}),
\]
\[
 U=(V')^{-1},\qquad w=S'_0V',\qquad T_0=z'V',
\]
with \(S_1,T_1\) unchanged. They preserve both group actions and
all source products. In the \(U=1\) and \(V'=1\) gauges the
ordered four-coordinate map is the identity. Its adjacent-node
scalar map is \((U,V)\mapsto(d^{-1}U,dV)\), with inverse
\((U,V)\mapsto(dU,d^{-1}V)\), where \(d\) is the coefficient
in the primitive suspension \(d q_1U_1\). This gives the horn boundary
chain with every source and line coefficient.

The remaining full inner charged boundary is a positive \(S^7\).
The map
\[
 (S_0,S_1,T_1,z)\longmapsto
       (\overline{S_0},\overline{S_1},T_1,z)
\]
turns the action into the positive scalar action and has real
determinant \(+1\). Its quotient is \(\mathbb{CP}^3\).
The physical line is the tautological line, by
\([u,w]\mapsto wu\); the inverse recovers the coefficient of
the vector in the unit representative \(u\). Thus its
characteristic pair is \((-1,-4)\), and its index is zero.
The upper \(z\ne0\) region remains in \(W_1\), with its
weight-one coordinate \(z\). Throughout these cuts,
\[
 |q_1|+|q_2|
 \leq\sqrt{|S_0|^2+|S_1|^2}\sqrt{|zV|^2+|T_1|^2}=R,
\]
which separates the inner changes from the prescribed outer
source and parameter boundaries after choosing the radii small.

\item \emph{The two finite-cap objects.}
The source translation and suspension are
\begin{equation}\label{iv:eq:K83:GC7}
 U_1(P_{\rm src},w)=
       (P_{\rm src}-G,w/X(P_{\rm src}-G)),\qquad
 B=-2\lambda q_1U_1^2 .
\end{equation}
The inverse primitive is
\((P_{\rm src},w)\mapsto(P_{\rm src}+G,wX(P_{\rm src}))\).
At infinity use the source map and inverse
\[
 q_\infty=z_\infty^m,\quad
 \widehat X=z_\infty^{m/2}X,\quad
 \widehat Y=z_\infty^{3m/4}Y,\qquad
 X=z_\infty^{-m/2}\widehat X,\quad
 Y=z_\infty^{-3m/4}\widehat Y .
\]
For \(m=4p\) its root equation and marked section are
\[
 \widehat Y^2=\widehat X^3
 +(1-2v)z_\infty^{2p}\widehat X^2+\widehat X
       +v^2z_\infty^{6p},\qquad
 G'=(0,vz_\infty^{3p}).
\]
The source deck is
\[
 D:(\widehat X,\widehat Y,z_\infty,v)
       \longmapsto(-\widehat X,-i\widehat Y,\zeta_m z_\infty,v).
\]
The fibre at \(z_\infty=0\) is smooth, and \(G'\) is its
nonzero two-torsion point. The point and zero-section Cartier
maps in \cref{night:P3F.41,night:P3F.51} apply to these
coefficients through the following source morphism.
On \(v\ne0\), choose \(c^3=v\) and put
\[
 X=c^2x,\quad Y=c^3y,\quad T=c^4t,\qquad
 3r_{\rm coef}=(1-2v)/c^2.
\]
Its inverse divides by the displayed powers of \(c\), and
it gives \(y^2=x^3+3r_{\rm coef}x^2+tx+1\), with
\(G=(0,1)\). On a root chart use
\(\widetilde z=c^{1/p}z_\infty\); then
\(\widetilde z^{2p}x=\widehat X\) and
\(\widetilde z^{3p}y=\widehat Y\).
The source divisor factor \(q_1\) acquires \(c^4\) and
the two primitive line coefficients acquire \(c^{-4}\),
so their suspension coefficient is unchanged.
The displayed \((\widehat X,\widehat Y,z_\infty,v)\)
equation and section give the same chart across \(v=0\),
independently of the local choices of \(c\).
Multiplication by \(m\) is locally invertible at the
zero section of this smooth family, so its selected
division of \(2G'\) is analytic on this whole root
neighbourhood.

Explicitly, on the minimal fourth-root
correspondence their common root fan has interior rays
\[
 (3,1),(2,1),(1,1),(1,2),(1,3),
\]
and the exceptional coefficients for a section are
\((3,2,1,1,1)\). The lattice map is the identity inclusion
from \(\mathbb Z^2\) into
\(\mathbb Z^2+\mathbb Z(3,1)/4\); on each cone the line
map is the monomial given by the difference between the
Cartier functions
\[
 v_w,\qquad \max(v_w-3v_z,0).
\]
The point contribution minus the zero-section contribution
gives
\(\beta_{\rm bl}^*N=\pi_{\rm qt}^*\mathcal L+D_{G'}-D_O\),
where \(\mathcal L=\mathcal O(G-O)\),
\(N=\mathcal O(G'-O)\), \(\beta_{\rm bl}\) is the root
blowup map and \(\pi_{\rm qt}\) the quotient-resolution
map. The inverse line map divides by
the same monomial in the corresponding divisor frames.
For \(m=4p\) this entire diagram is pulled back through
the map \(z_{\rm min}=z_\infty^p\), including every
ramification multiplicity. Translation by \(2G'\) has
germ \(w\mapsto w\,u(w,z_\infty,v)
+z_\infty^{3p}h(z_\infty^{4p},v)\). The map and its inverse
preserve \((w,z_\infty^{jp})\) and
\((z_\infty^p,w^j)\), \(1\leq j\leq3\), so they lift
through these same graph charts.

We specify the line commutator with the complete finite
generator. Let \(R\) be the analytic \(m\)-division of
\(2G'\) selected near \(O\), and \(F\) its line lift
covering translation by \(-R\), as in
\cref{night:P3F.41}. Write
\[
 DFD^{-1}=\chi F,\quad \chi^m=1,\qquad
 B_0=\beta(q_\infty,v)F^m,\qquad B=\lambda B_0.
\]
The coefficient \(\beta\) is the full nowhere-zero base
ratio of these line maps. For the prescribed finite
character \(\zeta_m^{j_{\rm fin}}\) and \(\lambda=r^m\),
the generator is
\begin{equation}\label{iv:eq:K83:finite-generator}
 A_{\rm ref}=\zeta_m^{j_{\rm fin}}\xi(q_\infty,v)F^\nu D,
 \qquad A_0=r^\nu A_{\rm ref},
 \qquad
 \xi^m=\chi^{-\nu m(m-1)/2}\beta^\nu .
\end{equation}
In particular \(A_0^m=B^\nu\). The character factor for
even \(m\) is included in this equation.

The following coefficient map proves that \(F\) commutes
with the primitive line lift. On a period chart of the
smooth root family write its elliptic cover as
\(\mathbb C^*/\mathfrak q^{\mathbb Z}\), and let
\(\mathfrak p,\mathfrak r\) be the chosen lifts of \(G',R\).
With the convergent theta product put
\[
 f_{\mathfrak p}(Z)=a_{\rm C}
       \frac{\Theta_{\mathfrak q}(Z/\mathfrak p)}
            {\Theta_{\mathfrak q}(Z)},\qquad
 f_{\mathfrak p}(\mathfrak q Z)=\mathfrak p f_{\mathfrak p}(Z).
\]
Its divisor is \(G'-O\), so it gives a line isomorphism
from the Cartier coefficient to the constant-factor cover:
\begin{equation}\label{iv:eq:K83:root-line-cover}
 \Phi(Z,w_{\rm C})=(Z,\eta=f_{\mathfrak p}(Z)w_{\rm C}),
 \qquad
 \Phi^{-1}(Z,\eta)=(Z,\eta/f_{\mathfrak p}(Z)),
 \quad (Z,\eta)\sim(\mathfrak q Z,\mathfrak p\eta).
\end{equation}
The base unit \(a_{\rm C}\) is fixed by the prescribed
Cartier rigidification. To see the extension
at its divisor, write the Cartier meromorphic section as
\(a(Z)e\) in a regular frame \(e\). The coefficient map
there is multiplication by \(f_{\mathfrak p}/a\), a
nonvanishing holomorphic function; its inverse is \(a/f_{\mathfrak p}\).

If \(\varphi_F\) denotes the coefficient of the specified
lift \(F\) in that Cartier section, the conjugated maps are
\[
 \Phi F\Phi^{-1}(Z,\eta)
       =(Z/\mathfrak r,c_F\eta),\qquad
 c_F=\frac{f_{\mathfrak p}(Z/\mathfrak r)\varphi_F(Z)}
            {f_{\mathfrak p}(Z)},
\]
\[
 \Phi U_{\rm cap}\Phi^{-1}(Z,\eta)
       =(Z/\mathfrak p,c_U\eta),\qquad
 c_U=\frac{f_{\mathfrak p}(Z/\mathfrak p)}
            {\widehat X(Z/\mathfrak p)f_{\mathfrak p}(Z)} .
\]
Both displayed ratios are holomorphic and nonzero on the
elliptic curve: the Cartier divisors cancel, and their
automorphy factors cancel. They are therefore independent
of \(Z\). Their full base values can be evaluated at any
regular section of this period chart. The inverse maps
multiply \(Z\) by \(\mathfrak r,\mathfrak p\) and the
coefficient by \(c_F^{-1},c_U^{-1}\), respectively.
The two displayed maps commute, and conjugating by
\(\Phi^{-1}\) proves \(U_{\rm cap}F=FU_{\rm cap}\) on the
specified line, including its divisor charts.

In the meromorphic Cartier section, the natural deck
preserves that section and
\(\widehat X(DP-DG')=-\widehat X(P-G')\).
The common finite character multiplies both compositions
by the same scalar. Thus direct substitution in
\[
 U_{\rm cap}(P,w)=(P-G',w/\widehat X(P-G'))
\]
gives \(U_{\rm cap}D=-DU_{\rm cap}\).
Together with \cref{iv:eq:K83:finite-generator}, this proves
\(U_{\rm cap}A_0U_{\rm cap}^{-1}=-A_0\), with
\(\xi,\chi,\beta,r^\nu\) and \(j_{\rm fin}\) present.
These equalities agree on overlapping period charts
because \cref{iv:eq:K83:root-line-cover} is a map of the
Cartier line.

Let \(F_0\) denote the prescribed ordinary-to-cap map.
The source substitution and its Cartier coefficient give
\begin{equation}\label{iv:eq:K83:GC8}
 \begin{gathered}
 U_{\rm cap}=z_\infty^{-m/2}U_1,\qquad
 F_0U_1=z_\infty^{m/2}U_{\rm cap}F_0,\\
 q_1=z_\infty^{-m}h,\quad
 h=1-\vartheta_0(v)z_\infty^m,\qquad
 F_0B=-2\lambda h\,U_{\rm cap}^2F_0 .
 \end{gathered}
\end{equation}
The first equality is read through the source substitution
and Cartier map just specified. The translations and scalar
coefficients in the annular cochain are carried in the
same constant-factor cover. After choosing its period
marking through that source substitution, its map is
\[
 (Z,\eta)\longmapsto(a_0^{\rm ann}Z,c_0^{\rm ann}\eta),
 \qquad
 (Z,\eta)\longmapsto((a_0^{\rm ann})^{-1}Z,
                         (c_0^{\rm ann})^{-1}\eta)
\]
in the forward and inverse directions. The coefficients
are the complete prescribed source translation and line
coefficient in this cover, obtained by
\(\Phi_{\rm cap}F_0\Phi_{\rm ord}^{-1}\) as above.
They commute with the primitive multipliers.
Thus the square holds for the complete \(F_0\).

For \(j=0,1,2\) put
\begin{equation}\label{iv:eq:K83:GC9}
 A_j=(-1)^jA_0,\qquad F_j=z_\infty^{-jm/2}F_0 .
\end{equation}
On the root correspondence the coefficient
\(z_\infty^{-jm/2}\) is the frame of
\(\mathcal O((jm/2)[z_\infty=0])\). Thus its
line map is
\[
 N\longrightarrow N\otimes
       \mathcal O((jm/2)[z_\infty=0]),\qquad
 e\longmapsto e\otimes z_\infty^{-jm/2},
\]
with inverse \(e\otimes z_\infty^{-jm/2}\mapsto e\).
In meromorphic coefficients the inverse multiplies by
\(z_\infty^{jm/2}\). The deck character of this frame
is \((-1)^j\), as in \(A_j\).
The source and line equalities are
\begin{equation}\label{iv:eq:K83:GC10}
 U_{\rm cap}A_jU_{\rm cap}^{-1}=A_{j+1},\qquad
 F_{j+1}U_1=U_{\rm cap}F_j \quad(j=0,1).
\end{equation}
Here \(z_\infty^{m/2}\) has deck character \(-1\),
which cancels that of the primitive cap lift on the
ordinary overlap. Since \(m\) is even, each \(A_j\)
has the same norm \(B^\nu\). After two steps \(A_2=A_0\)
and \(F_2=z_\infty^{-m}F_0\). This last factor is a
divisor-line map; the \(q_1\) factor in the suspension
turns it into the coefficient \(h\) in
\cref{iv:eq:K83:GC8}. Inverting the primitive square gives
\begin{equation}\label{iv:eq:K83:GC24}
 F_jU_1^{-1}=U_{\rm cap}^{-1}F_{j+1}\quad(j=0,1).
\end{equation}
Both norm signs and every prescribed finite character
occur in \cref{iv:eq:K83:finite-generator}.

\item \emph{Derivative and spin maps.}
The source reset between consecutive primitive graphs can
be calculated in coordinates
\[
 A_{\rm src}=D_{\rm src}z_s,\quad X=B_{\rm src}z_s,
 \quad v=(B_{\rm src}-D_{\rm src}z_s)/2,\quad
 F_2^{\rm src}=1-B_{\rm src}z_s^3-(1-2v)z_s^2.
\]
The next coordinates are
\[
 X'=F_2^{\rm src}/z_s^2,\quad
 A'=-F_2^{\rm src}/z_s^3,\quad
 B'=B_{\rm src}-D_{\rm src}z_s-F_2^{\rm src}/z_s^3,\quad
 D'=-B'/z_s .
\]
They satisfy \(A'B'=X'D'\), preserve \(v\) and
\(T=D_{\rm src}-X^2-(1-2v)X\), and represent
translation by \(-G\). The inverse is translation by
\(+G\), with the line inverse in
\cref{iv:eq:K83:GC7}.
In the next source ruling gauge \(w'=-z_s\), the
source Jacobian from \((B_{\rm src},D_{\rm src},z_s)\)
to \((A',D',w')\) is \(-1\).
The coefficient arrow is
\(\widetilde\xi=-z_s^{-2}\xi\), so the complex
four-dimensional determinant is \(z_s^{-2}\).
Its chosen determinant root is \(z_s^{-1}\).
Two consecutive resets have root
\((z_{s,0}z_{s,1})^{-1}\), evaluated at their two source
points. On the other projective chart these are maps of
the canonical line with its chart transition.

The ungauged charged map displayed in the lower cut has
complex determinant \(-1\). It intertwines the auxiliary
Euler field, so contraction of its ordered five-form
gives the same determinant on the quotient four-form.
Its fixed determinant root is \(i\). In the ordered
charged gauges its four-coordinate map is the identity.
The canonical complex \(\operatorname{Spin}^c\) maps
are the exterior-algebra maps of these derivatives.

The positive norm arrow on a graph collar is
\[
 (\xi,\xi^\vee)\longmapsto(R\xi,R^{-1}\xi^\vee),
 \qquad
 (\xi,\xi^\vee)\longmapsto(R^{-1}\xi,R\xi^\vee)
\]
in the forward and inverse directions. It fixes the
source and the product \(\xi\xi^\vee=q_1\).
Its derivative is its positive diagonal part followed
by a rank-one term \(I+N\), where \(N\) sends source
directions to the line directions and is zero on the
line directions. Thus \(N^2=0\),
\((I+tN)^{-1}=I-tN\), and the positive diagonal is
joined to the identity by its real powers.
These based derivative homotopies carry the same
canonical lift. For a base-dependent nonzero scalar
\(d\), the rank-one term is
\[
 N=(\xi\partial_\xi-\xi^\vee\partial_{\xi^\vee})
         \otimes d\log d .
\]
The coefficient is fixed by this vertical vector
field, so \(N^2=0\). This carries its full diagonal
coefficient and logarithmic derivative.

The vertical factor \(z_\infty^{m/2}\) in
\cref{iv:eq:K83:GC8} has determinant \(z_\infty^{m/2}\)
in the \(dw\) frame, with root \(z_\infty^p\).
In the logarithmic frame its determinant is one,
with frame conversion \(dw=w\,d\log w\).
On an associated node pair the map is
\((U,V)\mapsto(z_\infty^{m/2}U,z_\infty^{-m/2}V)\);
its two normal determinants cancel. These powers act
on the corresponding divisor frames at \(z_\infty=0\).

For the one-line character \(-1\), the canonical
\(\operatorname{Spin}^c\) representative is
\([e_1e_2,i]\), with \(e_i^2=-1\).
Its square is \([-1,-1]\), the identity in
\(\operatorname{Spin}^c\). Its action on the degree-zero
and degree-one exterior spinors is \(+1,-1\).
The two character changes in
\cref{iv:eq:K83:GC10} therefore compose to the original
character with its canonical lift. The source
determinant roots remain the two roots computed above.

\item \emph{The upper product and its proper source graph.}
On \(z\ne0\), set \(W=zV\). The maps
\begin{equation}\label{iv:eq:K83:GC11}
 (S,T_1,V,z)\longmapsto(S,T_1,W=zV,z),\qquad
 (S,T_1,W,z)\longmapsto(S,T_1,W/z,z)
\end{equation}
commute with every auxiliary chart transition. They give
\begin{equation}\label{iv:eq:K83:GC12}
 W_1|_{z\ne0}\cong
 \operatorname{Tot}\!\left(\mathcal O(-1)_{T_1}
       \oplus\mathcal O(-1)_W\longrightarrow\mathbb P^1_S\right)
       \times\mathbb C_z^* .
\end{equation}
The physical circle acts only on \(z\). The functions
\(q_1=S_0W,\ q_2=S_1T_1\), and \(v=\psi(q_1-q_2)\) are
independent of that factor, and the product includes the entire
\(\mathbb P^1_S\times\mathbb C^*\) at \(T_1=W=0\).

For a positive circle frame \(p_\delta\), use the coefficient
relation \((gp_\delta,g^{-1}w)\sim(p_\delta,w)\).
The physical line has the trivialization
\begin{equation}\label{iv:eq:K83:GC13}
 [p_\delta,w]\longmapsto z(p_\delta)w .
\end{equation}
Its inverse sends a coefficient \(c\) to
\([p_\delta,c/z(p_\delta)]\), independent of the chosen frame.
In the ordered \((V,z)\) variables the derivative of
\cref{iv:eq:K83:GC11} is
\begin{equation}\label{iv:eq:K83:GC14}
 \begin{pmatrix}z&V\\0&1\end{pmatrix}.
\end{equation}
The determinant is \(z\), and the canonical complex
\(\operatorname{Spin}^c\) map is its exterior-algebra map.
The coefficient and determinant maps are defined on this
\(z\ne0\) product. The source change in
\cref{iv:eq:K83:source-map} carries the marked divisor by
\(S_1-S_0=2\kappa s_0\), and carries its Cartier coefficient
by multiplication by \(\kappa\).

Put \(T_0=W\) and use the invariant functions
\begin{equation}\label{iv:eq:K83:GC15}
 q_1=S_0T_0,\quad q_2=S_1T_1,\quad
 C=S_0T_1,\quad D=S_1T_0,\qquad q_1q_2=CD.
\end{equation}
The closure of the opposite ruling \([T_0:T_1]\) is represented
by \(([S],[t],\eta,z)\), where
\(\eta\) is a coefficient of \(\mathcal O(-1,-1)\) and \(z\ne0\).
The two projections are
\begin{equation}\label{iv:eq:K83:GC16}
 \begin{aligned}
 ([S],[t],\eta,z)&\longmapsto
       ([S],T_0=\eta t_0,T_1=\eta t_1,z),\\
 ([S],[t],\eta,z)&\longmapsto
       ([t],a_0=\eta S_0,a_1=\eta S_1,z).
 \end{aligned}
\end{equation}
Here
\((S,t,\eta)\sim(\alpha S,\beta t,(\alpha\beta)^{-1}\eta)\).
In the \(t_1=1\) blowup chart the first map is
\((S,t,\eta)\mapsto(S,t\eta,\eta)\); in the \(t_0=1\)
chart it is \((S,\tau,\eta)\mapsto(S,\eta,\tau\eta)\).
Over \(T_i\ne0\) its inverse has
\([t]=[T_0:T_1]\), \(\eta=T_i\) in the \(t_i=1\) gauge.
At \(T_0=T_1=0\), its fibre is the displayed projective
\([t]\)-line. The analogous charts for the second projection
use \(a_i\ne0\), \([S]=[a_0:a_1]\), and \(\eta=a_i\)
in the \(S_i=1\) gauge. These charts give the blowup of
\((T_0,T_1)\) followed by contraction of the other projective
factor, with both exceptional fibres specified.
Both projections carry
\(q_1=\eta S_0t_0,\ q_2=\eta S_1t_1\).
Their physical line map is the pullback of
\cref{iv:eq:K83:GC13}, also at \(\eta=0\).

Write the full Tate periods and Cartier multiplier as
\[
 Q=q_1q_2u_Q,\qquad P=q_2^{-1}u_P,\qquad
 c_X=q_2u_X,\qquad u_G=u_Qu_P ,
\]
where \(u_Q(0)=1/256,\ u_P(0)=16,\ u_X(0)=-1/4\).
These are the holomorphic units from the marked source and
Cartier map of \cref{night:P3K.80}. In the \(S_1\) chart,
with \(S=S_0/S_1\), its line coefficient involves
\begin{equation}\label{iv:eq:K83:GC17}
 E=\frac{2\Theta_Q(S)}{(1-S)\Theta_Q(S/P)}.
\end{equation}
The factors of its convergent theta product have arguments
\begin{equation}\label{iv:eq:K83:GC18}
 QS=u_Qq_1C,\qquad Q/S=u_Qq_2D,\qquad
 S/P=C/u_P,\qquad Q/(S/P)=u_GD .
\end{equation}
Higher powers are obtained by multiplying these expressions by
powers of \(Q\). The numerator factor \(1-S\) has already been
cancelled in \cref{iv:eq:K83:GC17}. On a sufficiently small full
conifold neighbourhood every remaining numerator and denominator
factor is nonzero and the products converge normally. They
define \(E\) on both source and target ruling charts, with
\(E(0)=2\). Shrinking so that \(|E/2-1|<1\), the convergent
series for \(\log(1+(E/2-1))\) supplies its logarithm.
Consequently
\begin{equation}\label{iv:eq:K83:GC19}
 L=Ez
\end{equation}
is a nonzero weight-one physical coefficient on the whole
upper graph. The inverse coefficient map is \(z=E^{-1}L\).
Since \(E\) is a function of the four invariant functions in
\cref{iv:eq:K83:GC15}, both maps descend through both
projections in \cref{iv:eq:K83:GC16}.

The marked Tate and Cartier input to the inverse primitive is
\begin{equation}\label{iv:eq:K83:GC20}
 Z_0=u_GD,\qquad V_0=P(C/u_P)L .
\end{equation}
On the overlap it follows from the source-node coefficient
\(U=S_0z\); on the second \(S\) chart its coefficient is
transported by the same Cartier transition used in
\cref{iv:eq:K83:source-map}. The primitive inverse
\((Z,V)\mapsto(PZ,c_XV)\) gives
\begin{equation}\label{iv:eq:K83:GC21}
 Z_1=Pu_GD,\qquad V_1=u_XCL .
\end{equation}
On the target \(t_1=1\) chart, with \(t=t_0/t_1\), this is
\begin{equation}\label{iv:eq:K83:GC22}
 \begin{gathered}
 q_1=a_0t,\quad q_2=a_1,\quad C=a_0,\quad D=a_1t,\\
 Z_1=u_Gu_Pt,\quad V_1=u_Xa_0L,\quad
 L_1=Z_1V_1/q_1=(u_Gu_Pu_X)L .
 \end{gathered}
\end{equation}
The target edge character is \(ZV/q_1\); the last formula
therefore defines its nonzero coefficient on the entire
chart. Its source-node coordinate is
\(q_1/Z_1=a_0/(u_Gu_P)\).

On the \(t_0=1\) chart put \(\tau=t_1/t_0\), so
\(q_1=a_0,\ q_2=a_1\tau,\ C=a_0\tau,\ D=a_1\).
The source period \(h(Z,V)=(QZ,PV)\) gives
\begin{equation}\label{iv:eq:K83:GC23}
 \begin{gathered}
 Z_2=QZ_1=q_1u_G^2D,\qquad
 V_2=PV_1=u_Pu_X(a_0/a_1)L,\\
 L_2=Z_2V_2/q_1^2=u_GL_1 .
 \end{gathered}
\end{equation}
The period shifts this edge by \(e_1\), whose edge character
is \(ZV/q_1^2\). Its coefficient change is the nonzero map
\(L_1\mapsto u_GL_1\), with inverse \(u_G^{-1}\).
To specify its endpoints, keep both source ruling charts.
For \(S_1=t_0=1,\ \eta=r,\ S_0=s,\ t_1=\tau\), the maps are
\begin{equation}\label{iv:eq:K83:GC23a}
 q_1=rs,\quad q_2=r\tau,\quad
 Z_2/q_1=u_G^2r,\quad q_1^2/Z_2=s/u_G^2 .
\end{equation}
They extend through \(r=s=\tau=0\). For
\(S_0=t_0=1,\ \eta=r,\ S_1=s,\ t_1=\tau\), use
\(q_1=r,\ q_2=rs\tau\) and the adjacent source-node coordinates
\begin{equation}\label{iv:eq:K83:GC23b}
 w=Z_1^{-1}=\tau/(u_Gu_P),\qquad
 z_T=QZ_1=u_G^2r^2s,\qquad z_Tw=Q .
\end{equation}
The line coefficient \(Y_0=Z_1V_1/q_1=L_1\) is nonzero.
Its \(h\)-side divisor coefficient is \(Y_h=q_1u_GY_0\);
the associated-node map is
\begin{equation}\label{iv:eq:K83:GC23c}
 (U_h,V_h)=(q_1u_GY_0,(u_GY_0)^{-1}),\qquad U_hV_h=q_1 .
\end{equation}
It is regular through the same triple origin. On this
\(V_h\ne0\) chart its inverse is
\(q_1=U_hV_h,\ Y_0=(u_GV_h)^{-1}\).
The two charts with \(t_1=1\) have
\[
 Z_1=u_Gu_Pt_0,\quad
 q_1/Z_1=\eta S_0/(u_Gu_P),\quad q_2=\eta S_1,
\]
for either \(S_0=1\) or \(S_1=1\).
This gives source-node and line-node maps at all four
projective chart corners. The projective coordinates in
\cref{iv:eq:K83:GC16} remain part of their domains.

\item \emph{The two-step upper coefficient.}
Put \(c_\lambda=-2\lambda\). On the Tate torus the complete
inverse suspension is
\begin{equation}\label{iv:eq:K83:GC25}
 B^{-1}(Z,V)=(P^2Z,c_X^2V/(c_\lambda q_1)).
\end{equation}
Substituting \cref{iv:eq:K83:GC20} and \(CD=q_1q_2\) gives
\begin{equation}\label{iv:eq:K83:GC26}
 Z_B=P^2u_GD,\qquad
 V_B=\frac{q_2u_X^2C}{c_\lambda q_1}L,\qquad
 Z_BV_B=\frac{u_Gu_P^2u_X^2}{c_\lambda}L .
\end{equation}
The last expression is the coefficient of the height-zero
edge character \(ZV\). Write
\[
 F_B=\frac{u_Gu_P^2u_X^2}{c_\lambda},\qquad
 F_B(0)=c_\lambda^{-1}.
\]
The coefficient arrow \(Y_B=F_BL\), with inverse
\(L=F_B^{-1}Y_B\), is defined on the proper source graph with
both intermediate projective coordinates. It gives its
physical \(\mathbb C^*\) factor, including the projective
endpoints. Its source maps are the two successive graph
projections, and its nonconstant unit has the extending
logarithm \(\log(F_B/F_B(0))\).
Both translations, the selected \(q_1\) divisor and all three
base units occur in \cref{iv:eq:K83:GC26}.
The cap map of the same inverse is
\begin{equation}\label{iv:eq:K83:GC27}
 F_0B^{-1}=(c_\lambda h)^{-1}U_{\rm cap}^{-2}F_0,
 \qquad q_1=z_\infty^{-m}h .
\end{equation}
It is the composite of the two maps in
\cref{iv:eq:K83:GC24}, with the divisor map
\(F_2=z_\infty^{-m}F_0\) included.

\item \emph{A smooth trace on the upper free piece.}
Use the source Cox variables \((s_0,s_1,t_0,t_1)\) with
auxiliary circle weights \((1,1,-1,-1)\), and put
\begin{equation}\label{iv:eq:K83:GC28}
 \mu=\frac{\|t\|^2-\|s\|^2}{2},\qquad
 R=\|s\|\|t\|,\qquad \rho_s^2=\|s\|^2+\|t\|^2 .
\end{equation}
Choose \(r,\delta_0,R_0>0\) with
\(r^2/2<\min(\delta_0,R_0)\), take the region
\begin{equation}\label{iv:eq:K83:GC29}
 -\delta_0\leq\mu\leq\delta_0,\qquad
 R\leq R_0,\qquad \rho_s^2\geq r^2,
\end{equation}
and divide by the auxiliary circle. The identity
\(\rho_s^4=4\mu^2+4R^2\) proves compactness. Every
nonzero coordinate has weight of absolute value one, so
the auxiliary action is free. The moment levels are regular.
On \(R=R_0\), put \(A=\|s\|^2,\ B_s=\|t\|^2\); the
Jacobian of \((\mu,R^2)\) in \((A,B_s)\) is
\[
 \det\begin{pmatrix}-1/2&1/2\\B_s&A\end{pmatrix}
       =-(A+B_s)/2\ne0.
\]
The inner round sphere lies strictly between the moment faces
and inside the \(R\)-side. Invariant rounding therefore gives
a compact smooth seven-dimensional quotient with two moment
faces, the stable side and one full inner sphere quotient.

Here is the coefficient map to each prescribed moment face.
For \(R>0\), the positive auxiliary map
\[
 (s,t)\longmapsto(a s,a^{-1}t)
\]
has moment \((B_s/a^2-Aa^2)/2\), strictly decreasing in
\(\log a\). Its unique value at \(\mu_*\) is
\begin{equation}\label{iv:eq:K83:moment-map}
 a^2=\frac{\sqrt{\mu_*^2+AB_s}-\mu_*}{A}
     =\frac{B_s}{\sqrt{\mu_*^2+AB_s}+\mu_*}.
\end{equation}
The inverse multiplies \(s\) by \(a^{-1}\) and \(t\) by \(a\).
At the \(s\)-stable zero section, the first formula extends
with \(\mu_*=-\delta_0,\ B_s=0\), giving
\(a^2=2\delta_0/A\). At the \(t\)-stable zero section, the
second extends with \(\mu_*=\delta_0,\ A=0\), giving
\(a^2=B_s/(2\delta_0)\). Thus the moment faces are the two
small resolutions, including their respective zero sections.
Their common \(R>0\) collar carries both projective factors
and the projections in \cref{iv:eq:K83:GC16}.
The flow fixes every product \(s_it_j\). It therefore fixes
the full \(q_1,q_2,v=\psi(q_1-q_2)\) and \(E\).

Carry \(L\) from \cref{iv:eq:K83:GC19} and take its circle
in the transported Hermitian metric. The resulting
eight-dimensional trace has physical circle on this factor
alone and physical line map
\([p_\delta,w]\mapsto L(p_\delta)w\), with the inverse used
in \cref{iv:eq:K83:GC13}.
At each target face use the coefficients \(L_1,L_2,F_BL\).
For a full multiplier \(C\), its metric is transported by
\(L\mapsto CL\), and its nonconstant frame is interpolated by
\[
 C(0)\exp\!\bigl(t\log(C/C(0))\bigr),\qquad 0\leq t\leq1.
\]
The constant coefficient and its phase are present throughout
this frame comparison. Its inverse is multiplication by the
reciprocal expression. These are precisely the target
source-node and line-node maps of
\cref{iv:eq:K83:GC22,iv:eq:K83:GC23,iv:eq:K83:GC23a,iv:eq:K83:GC23b,iv:eq:K83:GC23c}.

The full inner face is
\((S^7/S^1_{\rm aux})\times S^1_L\).
More explicitly, if \(h_L>0\) is the squared norm
of coefficient \(1\) in the transported metric, its
circle product map is
\((p,L)\mapsto(p,L/|L|)\), with inverse
\((p,\tau)\mapsto(p,\tau/\sqrt{h_L(p)})\).
Conjugating the two negative auxiliary coordinates carries
the first quotient to \(\mathbb{CP}^3\) by the positive
Hopf map; its inverse conjugates those same coordinates.
The physical circle remains the second factor. Denote its
physical quotient, with its boundary orientation, by
\(Q_{\rm up}\). The displayed \(L\)-coefficient map is a
global trivialization of its physical line. Hence
\(c_1(M)|_{Q_{\rm up}}=0\).

The stable tangent map can also be written on the Cox cover.
For its Euclidean metric and complex structure \(J\), put
\[
 K=(is,-it),\qquad JK=(-s,t)=\nabla\mu,\qquad
 \mathcal H=\operatorname{span}_{\mathbb R}(K,JK)^\perp .
\]
The two vectors are orthogonal and both have squared norm
\(A+B_s\). The splitting map
\[
 (h,\alpha,\beta)\longmapsto h+\alpha K+\beta JK
\]
has inverse given by the orthogonal projection to
\(\mathcal H\) and the coefficients
\(\langle v,K\rangle/(A+B_s)\),
\(\langle v,JK\rangle/(A+B_s)\).
It is auxiliary equivariant. Quotienting removes \(K\);
the moment direction is \(JK\), and the moment-face tangent
is \(\mathcal H\). The ordered complex Cox volume is
auxiliary invariant since the four weights sum to zero.
Contraction with \(K-iJK\) gives its descended determinant
frame on \(\mathcal H\). The physical \(L\)-circle and its
radial normal use the complex coefficient \(dL\);
the conversion to \(dL/L\) is multiplication by \(L\).
These maps give the stable tangent and canonical complex
\(\operatorname{Spin}^c\) identifications on each trace face.

\item \emph{The complete fixed surface and the outside cap.}
The fixed surface in the positive cut is joined to the
normalization of the selected nodal fibre by the source maps
of \cref{night:P3K.80}. We record its blowup charts. On that
normalization,
\[
 X=s^2-1,\qquad Y=s(s^2-1-v),\qquad
 T=v^2-2v,\qquad z_s=\frac{s+1}{s^2+s-v}.
\]
Write \(B_{\rm src}=Y+v\) and
\(D_{\rm src}=T+X^2+(1-2v)X\). In the chart
\(x_f=s+1,\ v=x_fr_f\), its map is
\[
 z_s=(x_f-1-r_f)^{-1},\quad
 B_{\rm src}=x_f(x_f-2)(x_f-1-r_f),\quad
 D_{\rm src}=(B_{\rm src}-2x_fr_f)/z_s .
\]
The \((z_s,B_{\rm src})\)-Jacobian in \((x_f,r_f)\) is
\(-2(x_f-1)/(x_f-1-r_f)\), nonzero along the exceptional
curve in this chart. At its missing point use
\[
 w_s=x_f-1-r_f,\qquad X=x_f(x_f-2),
\]
whose Jacobian is \(2x_f-2\). The second blowup chart
\(v=y_f,\ x_f=y_fh_f\) has
\[
 z_s=\frac{h_f}{-1-h_f+y_fh_f^2},\qquad
 \left.\frac{\partial z_s}{\partial h_f}\right|_{y_f=0}
       =-\frac1{(-1-h_f)^2}.
\]
On their overlap \(y_f=x_fr_f,\ h_f=r_f^{-1}\), with inverse
\(x_f=y_fh_f,\ r_f=h_f^{-1}\).
These charts give the immersion of
\[
 F=\operatorname{Bl}_{(-1,0)}(\mathbb P^1_s\times D_v)
\]
through its one exceptional curve \(E_f\).
The Cartier ratio
\((s-\sqrt{1+v})/(s+\sqrt{1+v})\) has divisor
\(D_+-D_--E_f\). Its coefficient arrow, followed by
\(\xi_{\rm node}=\kappa\xi_{\rm Cartier}\), gives the
physical source line \(\mathcal O(-E_f)\) on this trace.
Its positive spinor determinant has class \(-E_f\).

The boundary of \(F\) is \(Y_F=S^2\times S^1\).
The outside completion uses \(C_0=D^3\times S^1\) with
the normal product from \cref{night:P3K.68}. In its
homogeneous unit Cox coordinates, the map is
\begin{equation}\label{iv:eq:K83:cap-product}
 u=a_0+ja_1,\qquad v_N=c_0+j\overline{c_1},\qquad
 h=u i u^{-1},\qquad q_H=uv_N .
\end{equation}
The auxiliary phase cancels in \(q_H\).
For a chosen Hopf representative \(u\) of \(h\), the inverse is
\(v_N=u^{-1}q_H\); different representatives give the same
auxiliary orbit. At any normal radius the formula is real
linear in \((c_0,c_1)\), and sends zero to zero.
It therefore identifies the full normal tube. The physical
action is \(q_H\mapsto q_He^{-i\theta}\).

In right-complex coefficients, let
\[
 G_u=\begin{pmatrix}a_0&-\overline{a_1}\\
                    a_1&\overline{a_0}\end{pmatrix},
 \qquad e_0=(\overline{c_0},c_1).
\]
Then \(q_H^{\rm coeff}=G_u\overline{e_0}\), so the cap's
positive spinor coefficients are
\(\overline{q_H^{\rm coeff}}=\overline{G_u}e_0\).
This complex-linear coefficient map has inverse
\((\overline{G_u})^{-1}\).
The source Cartier-to-Cox map is included in \(e_0\):
for \(x=s-\sqrt{1+v},\ y=s+\sqrt{1+v}\) its vector
frames \((1/x,y)\) change on the \(y\ne0\) chart by
\(\operatorname{diag}(1/y,y)\), and after the positive
Hermitian norm change by
\(\operatorname{diag}(\overline{Y_c},Y_c)\), where
\(Y_c=y/|y|\). In those Cartier coefficients \(e\) the
full right-complex matrix is
\[
 q_H^{\rm coeff}=
 \frac1{\sqrt{|x|^2+|y|^2}}
 \begin{pmatrix}y&-\overline{x}\\x&\overline y\end{pmatrix}
 \overline e .
\]
Each coefficient is transported by the full source and
annular maps; the inverse uses the inverse displayed matrix
and conjugation. The displayed matrix extends over the
\(x\ne0\) chart as well, since \(x,y\) cannot vanish
together on this boundary. The physical associated line is
\(\mathcal O(-1)\) on this positive spinor projectivization,
with vector map \([e,w]\mapsto we\).

The source-sphere change on the outer parameter annulus
has a nonzero coefficient \(c(v)\). Its extension across
the trace-one positive-Hermitian three-ball is
\[
 \Pi\longmapsto
 \frac{A_{c(v)}\Pi A_{c(v)}^*}
      {\operatorname{tr}(A_{c(v)}\Pi A_{c(v)}^*)},
 \qquad A_c=\begin{pmatrix}1&-c\\1&c\end{pmatrix}.
\]
The denominator is positive. The inverse uses
\[
 A_c^{-1}=\frac1{2c}\begin{pmatrix}c&c\\-1&1\end{pmatrix}
\]
in the same expression. Holding \(q_H\) fixed gives the
cap arrow on \((\Pi,q_H,v)\), including its physical line.
The source and normal scalar coefficients are functions
on the complete annulus. Their winding integers are carried
by their powers of the parameter and their remaining
coefficients by their single-valued logarithms.

For completeness, a circle gauge on \(Y_F\) extends over
\(C_0\) with its same degree: the restriction
\[
 H^1(D^3\times S^1;\mathbb Z)
       \longrightarrow H^1(S^2\times S^1;\mathbb Z)
\]
is the identity on the generator pulled back from \(S^1\).
After removing that parameter power, the gauge has a
single-valued logarithm on \(Y_F\); extend it smoothly
from a collar into \(C_0\), and exponentiate with that same
parameter power. This specifies its extension as a map.

Compare \(C_0\) with \(C=\mathbb P^1\times D^2\).
Their oriented difference
\[
 S_4=C-C_0
   =(S^2\times D^2)\cup_{S^2\times S^1}-(D^3\times S^1)
\]
is the rounded boundary of \(D^3\times D^2\).
The normal bundle on \(S_4\) is glued by the coefficient
maps just written, including their two parameter clutches.
There is a bordism realizing the cap comparison: take
interval products of \(F,C,C_0\), and join their boundary
collars by \(Y_F\) times a triangle. On two edges use
their normal-frame maps; on the third use the inverse
composite. Their product at a corner is the identity,
so the normal bundles glue over the triangle.
Projectivizing and using the tautological coefficient maps
gives the cycle identity
\begin{equation}\label{iv:eq:K83:fixed-cap}
 [B_{F-C_0}]=[B_{F-C}]+[B_{S_4}].
\end{equation}
Write \(B_F=B_{F-C}\) and \(B_4=B_{S_4}\).
The latter carries the full rank-two normal bundle and
its second Chern number.

\item \emph{The compact two-primitive attachment.}
Fix the nonzero scalar and choose a nonzero constant \(c_0\).
Factor its suspension as
\begin{equation}\label{iv:eq:K83:GC30}
 K_0=c_0U_1,\qquad K_1=(c_\lambda/c_0)q_1U_1,\qquad
 B=K_1K_0 .
\end{equation}
The intermediate root object is \((A_1,F_1)\), and its maps are
\begin{equation}\label{iv:eq:K83:GC31}
 F_1K_0=c_0U_{\rm cap}F_0,\qquad
 F_0K_1=(c_\lambda h/c_0)U_{\rm cap}F_1 .
\end{equation}
The second identity follows from
\(F_0=z_\infty^mF_2\), \(q_1=z_\infty^{-m}h\) and
\cref{iv:eq:K83:GC10}. Their composite is
\cref{iv:eq:K83:GC8}, with its norm and finite character.

On the compact source and root complement of the collision
graph the primitive coefficient maps and their inverses have
bounded norms. First choose \(|c_0|\) small for a contracting
first cut, then choose \(|\lambda|\) small for a contracting
second cut. The source and root quotients are proper by
their norm shells. Indeed, for the root generator \(A_j\)
and \(\nu=\pm1\), the common generator
\[
 H_j=A_j^\nu=rH_{j,0},\qquad H_j^m=B,\qquad H_j^\nu=A_j
\]
has bounded \(H_{j,0}\) on the compact resolved root tube.
For small \(|r|\) its quotient has the compact shell between
a norm sphere and its \(H_j\)-image. Its strict contraction
also proves freeness of the physical circle there.

On a graph collar, the Fubini--Study divisor metrics give
\[
 N_t=|\xi|\|t\|,\qquad N_s=|\xi|/\|s\|,\qquad N_t=RN_s .
\]
The positive map
\((\xi,\xi^\vee)\mapsto(R\xi,R^{-1}\xi^\vee)\) carries
\(\{N_t=1\}\) to \(\{N_s=1\}\); its inverse and derivative
were specified above. The middle cut is a distinct
ordinary face carrying \((A_1,F_1)\). We glue the two
middle faces by their coefficient identity and opposite
outward normals; their root faces are glued by
\cref{iv:eq:K83:GC31}.

For \(K_0\), the \(\xi=1\) Cox gauge has source and
target finite faces \(D^4_s\times S^3_t\) and
\(S^3_s\times D^4_t\), respectively. The contracting
direction enters the first and exits the second. Their
target-minus-source chain is the positive boundary of
\(D^4_s\times D^4_t\). The physical weights are
\((-1,-1,1,1)\), so its quotient \(P_0\) has the
tautological line and pair \((-1,-4)\) computed above.
Its origin belongs to this first primitive piece.
The source period preserves its cap object, whereas
the primitive map changes its character by \(m/2\);
the full suspension closes the two pieces together.

For \(K_1\), the associated node has precisely the
selected \(q_1\) factor. Use \(D_1\) and its lower
charged annulus \(\mathcal A\), with horn closure
\(\mathcal H_{\rm horn}\). The boundary identity
\[
 \partial\bigl(D_1-(\mathcal A\setminus\mathcal H_{\rm horn})\bigr)
   =\partial D_1-\partial\mathcal A+\partial\mathcal H_{\rm horn}
\]
cancels the two copies of the horn floor and side by
their identity coefficient maps. The inner sphere of
the opposite annulus has positive total-space boundary
orientation. It supplies one full charge-one face
\(P_1\), again with pair \((-1,-4)\).
The adjacent-node coefficient here is
\(d=c_\lambda/c_0\) in the map
\((U,V)\mapsto(d^{-1}U,dV)\).
Its one \(q_1\)-height shift occurs in the endpoint
\cref{iv:eq:K83:GC25,iv:eq:K83:GC26,iv:eq:K83:GC27}.
The physical fixed locus in the positive chamber is
the whole \(z=V=0\) surface determined above.

The remaining upper piece is the \(z\ne0\) product in
\cref{iv:eq:K83:GC11}. Its inverse primitive is glued
through the intermediate object by the proper source
graph in \cref{iv:eq:K83:GC16} and its four endpoint charts.
Insert the compact moment trace in
\cref{iv:eq:K83:GC29} on this free piece. Its stable
side agrees with the norm strip because
\cref{iv:eq:K83:moment-map} fixes every source product
and the full unit \(E\). Its coefficients at the
target faces are \(L_1,L_2,F_BL\). The resulting new
full free face is \(Q_{\rm up}\), whose physical line
has the global \(L\)-frame.

The fixed surface is \(F\) with its one exceptional
curve: the \(K_0\) piece is a nonzero-line piece,
and the inserted upper piece has free physical
circle. The local fixed \(S^3\) remains a boundary
inside this surface. Its global \(S^2\times S^1\)
boundary is capped by \(C_0\) using
\cref{iv:eq:K83:cap-product}. Deleting its normal
tube and applying \cref{iv:eq:K83:fixed-cap} gives
the two faces \(-B_F\) and \(-B_4\).

Every remaining ordinary period face is paired by
\(K_1K_0=B\), every root face by
\cref{iv:eq:K83:GC31}, and the source-base collar by
the theta/Cartier map in
\cref{iv:eq:K83:GC17,iv:eq:K83:GC18,iv:eq:K83:GC20}.
The bound \(|q_1|+|q_2|\leq R\) keeps these
modifications inside the collision neighbourhood.
The coefficient maps on triple overlaps compose
to the identity. Their canonical complex
\(\operatorname{Spin}^c\) maps compose in the same
order, with the two source determinant roots and
the two finite-character lifts computed above.
Finitely many compact norm pieces, two projective
source charts per primitive and the compact
moment trace give closed collars for these gluings.
Rounding them yields a smooth compact orbit bordism.

Let \(N\) be its outside conifold and physical Hopf
completion, oriented by the positive source loop.
With the circle-first convention
\(\Omega_8=d\delta\wedge\Omega_7\), contraction by
an outward normal gives
\(\iota_n\Omega_8=-d\delta\wedge\iota_n\Omega_7\).
Thus a positive total-space end has the opposite
quotient-boundary sign. The two positive charged
end chains give \(-P_0,-P_1\), and the positive
outer parameter boundary gives \(-N\).
The deleted fixed tubes have the signs in
\cref{iv:eq:K83:fixed-cap}. Orient \(Q_{\rm up}\)
by its remaining boundary inclusion. The boundary is
\begin{equation}\label{iv:eq:K83:GC32}
 -N-P_0-P_1-B_F-B_4+Q_{\rm up}.
\end{equation}

\item \emph{The characteristic integral and the parameter return.}
Let \(M\) be the physical nonzero-vector line and
\(x=c_1(M)\). On the free quotient bordism choose
invariant connections product on the displayed
collars, and extend them over its compact interior.
The connection gives the tangent isomorphism
\[
 \pi^*TW\oplus\mathbb R\longrightarrow TP,\qquad
 (v,a)\longmapsto v^{\rm hor}+a\delta ,
\]
with inverse \((d\pi,\omega)\), where
\(\omega(\delta)=1\). In particular
\(p_1(TP)=\pi^*p_1(TW)\).
Stokes' theorem therefore applies to
\begin{equation}\label{iv:eq:K83:GC33}
 A(Y)=\int_Y\frac{4x^3-p_1(TY)x}{24}.
\end{equation}
For \(P_0,P_1\), the line map to
\(\mathcal O(-1)\) gives \(x=-h\), and
\(p_1(T\mathbb{CP}^3)=4h^2\), with \(\int h^3=1\).
Consequently both indices vanish.
For \(Q_{\rm up}\), its \(L\)-frame gives \(x=0\),
so its two characteristic integrals vanish.

The closed fixed base is
\(F-C=\operatorname{Bl}(\mathbb P^1\times\mathbb P^1)\).
Write its classes \(H_f,B_f,E_f\) with
\[
 H_f^2=B_f^2=0,\quad H_fB_f=1,\quad E_f^2=-1,
 \quad H_fE_f=B_fE_f=0.
\]
The two normal coefficient ratios on the cap annulus
have winding integers \(w_+,w_-\). Their full
functions determine the gluing; their Chern classes
are represented by their parameter powers because
the remaining nonvanishing factors have logarithms
on that annulus. The positive spinor lines are
\[
 l_+=H_f-E_f+w_+B_f,\qquad l_-=-H_f+w_-B_f .
\]
Thus, for the spinor bundle \(E_{\rm spin}\),
\[
 b_E=c_1(E_{\rm spin})=-E_f+(w_++w_-)B_f,\qquad
 b_E^2=-1,\qquad c_2(E_{\rm spin})=w_--w_+ .
\]
The physical Hopf coefficient map identifies \(M\)
with \(\mathcal O(-1)\) on \(\mathbb P(E_{\rm spin})\).
For \(h=c_1(\mathcal O(1))\) the relation
\(h^2+b_Eh+c_2=0\) and \(\pi_*h=1\) give
\[
 k=\int x^3=c_2-b_E^2=1+w_--w_+,
\]
\[
 \ell=\int p_1x=-3\sigma-b_E^2+4c_2
       =4+4(w_--w_+),\qquad \sigma=-1 .
\]
Here the vertical tangent class is \(2h+b_E\);
using its square and the base signature formula
gives the displayed \(p_1\) integral.
It follows that \(A(B_F)=0\), for both full
clutch integers. On \(S_4\), one has \(b_E=0\)
and signature zero. The same projective-bundle
map gives pair \((c_2,4c_2)\) for its normal bundle,
and hence \(A(B_4)=0\) for its full \(c_2\).
Substitution in \cref{iv:eq:K83:GC32} proves
\(A(N)=0\).

We identify this \(N\) with the parameter return
using the physical tube product. Average the
connection over the physical circle and make it
product on the selected tube in
\cref{iv:eq:K83:cap-product}. Its quotient return
is a relative diffeomorphism
\(f:S^2\times S^3\longrightarrow S^2\times S^3\)
with identity on that tube. Its physical Hopf
bundle is carried by parallel transport, so
\(f^*c_1(M)=c_1(M)\). This class generates
\(H^2\). Orientation and the perfect
\(H^2\otimes H^3\) pairing then give the identity
on \(H^3\) as well. Its physical lift is the
return on the same complement, extended by the
same identity on the tube.

The orientation and clutch map are those of
\cref{night:P3K.68}. To specify the piece exchange,
put \(L=D^4_y\times S^3_{q_H}\),
\(R=S^3_y\times D^4_{q_H}\), and use
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\)
on the \(y\)-ball. This map is its own inverse,
extends across the ball and has determinant
\(-1\). With \(u=q_H,\ y'=\rho(y)\), the physical
positive-line pieces of \cref{night:P3F.22} are
\[
 D^4_u\times S^3_{y'}=-R,\qquad
 S^3_u\times D^4_{y'}=-L .
\]
Writing the first-to-second clutch with \(L\)
first sends it to its inverse: if the first
point is \(F(r)\), the second is
\(r=F^{-1}(F(r))\). Cancellation of opposite
product collars for the inverse clutch, after
removing the extending free generators, gives
\begin{equation}\label{iv:eq:K83:GC34}
 \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\end{equation}
The physical lift and identity tube extension
just constructed are the maps on these pieces.
The transfer formula of \cref{night:P3F.22}
therefore gives
\(\mu(\Sigma(f))=A(N)/28=0\).
Its normalized \(\mu\)-injection on \(\Theta_7\)
proves the asserted fixed-scalar class, and
\cref{iv:eq:K83:GC33} gives its integer \(A_M=0\).

For the opposite diagonal, the single native
comparison of \cref{iv:correction:P3K.60} has
free pair \((1-a,a)=(0,1)\). Its source and
line maps use the physical clutch convention
of \cref{night:P3K.68}, so its central increment
is \(1\). This proves the reflected class.
The identity of its fan with the first vertical fan
can be read from their triangles. The opposite-diagonal
fan has triangles
\((0,e_1,e_1+e_2)\), \((0,e_2,e_1+e_2)\)
and their lattice translates. The two triangles of
\(T(e_1+e_2,e_2)\) are the second of these and the
\(e_2\)-translate of the first. Thus the sets of cones
coincide. The identity lattice map and identity
character-semigroup maps identify their toric charts,
with their same source periods. The first step of
\cref{iv:eq:K82:ZV1} accordingly has increment \(3-b=1\).

Finally, the scalar-root loop in the good
branch has physical integer
\[
 A_{\rm scalar}=H_{\rm page}/2-\chi_{\rm page}=(2p)/2-p=0
\]
by \cref{night:P3K.69}, where
\(H_{\rm page}=2p,\ \chi_{\rm page}=p\).
Its physical-to-dual
line conversion is the Hermitian map
\[
 v\longmapsto
 \bigl(w\longmapsto\langle v,w\rangle/\langle v,v\rangle\bigr).
\]
Its inverse sends a nonzero functional \(\ell\) to
\(\ell^\sharp/\|\ell\|^2\), using the same Hermitian
metric. It reverses the circle character, and hence
\(c_1(M^{-1})=-c_1(M)\) and the two odd
characteristic pairings change sign.
The native \(C_2\) comparison of
\cref{night:P3K.62} preserves this scalar
integer in the reflected fan.

Use the independent root scalar
\(B=r^mB_0(v),\ A=r^\nu A_{\rm ref}(v)\) and the
annular cochain
\[
 F_r=F_{\rm ref}(v)
       +\nu\frac{\log r}{2\pi i}s_\infty\delta
\]
from \cref{night:P3K.80}. Here \(F_{\rm ref}\)
includes its integral cochain and its full Cartier
coefficient, and \(s_\infty\) is its cap-annulus
cutoff. Its positive \(r\)-deck has the ordinary
and cap arrows \(q_1^\nu\), \(h^\nu\).
For \(r_0^m=\lambda_0\), the coupled loop is
\[
 v(t)=v_*e^{2\pi it},\quad
 r(t)=r_{\rm base}e^{2\pi ikt},\qquad
 r_{\rm base}=v_*^kr_0 .
\]
On its real phase cover the explicit homotopy
\[
 (1-s)(t,kt)+s\bigl(\min(2t,1),k\max(2t-1,0)\bigr)
 \quad(0\leq s,t\leq1)
\]
has fixed endpoints. Smoothing its corner
relative to those endpoints gives a based
homotopy in the same parameter torus.
The two broken-path parts are the fixed-scalar
source loop and \(k\) scalar-root loops.
Their ordinary and cap endpoint maps are
respectively \(q_1^{k\nu}\) and \(h^{k\nu}\),
the full original closing maps. A change of
the fixed scalar's modulus uses a separate
zero-winding radial path in the common
contracting range. This carries the same norm
root and annular maps. Since each scalar
contribution is zero, the coupled classes
are \(0\) and \(1\), as stated.
\end{enumerate}
\end{proof}

\subsection{Two-cap sphere constructions}
\label{iv:sec:two-cap-sphere-constructions}

\begin{theorem}[Two-cap spheres with a reduced type-II root]\hypertarget{tag-02VX}{}\label{night:P3K.84}
\StatementRecord{night:P3K.84}{proved}{02VX}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.33}, \SeriesRef{night:P3F.34}, \SeriesRef{night:P3F.35}}
Fix the OS49 source, its component Cartier line
\(M=\mathcal O(G-O)\), translation \(-3G\), and selected cusp
of \SeriesRef{night:P3F.26}. Use its ordinary gluing and a fixed
nonzero scalar in the common contraction range. At the two finite
values take the \(IV^*\) root order \(m=3k\) and the reduced-II
root order \(h=6l+1\), where \(k,l\in\mathbb Z_{>0}\). In the clockwise root
marking, prescribe the full norm vectors
\(n_A\ell_0+d_A\delta_\Lambda\) and
\(n_B\gamma+d_B\delta_\Lambda\), with
\(n_A,n_B,d_A,d_B\in\mathbb Z\), including their Cartier line
characters and annular maps.

The sphere sector of this construction is exactly
\begin{equation}
                    h n_A+m n_B=\pm1.
 \label{iv:k84:eq:sphere-sector}
 \begingroup\let\label\SeriesNormalLabel
 \label{iv:k84:eq:RI.10}
 \endgroup
\end{equation}
Every such datum, with arbitrary fixed integers \(d_A,d_B\),
gives the standard smooth \(S^6\) on every lattice-basis cusp fan.
These data exist exactly when \(\gcd(3k,6l+1)=1\). The smallest
displayed instance is
\((m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0)\).
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The source, marking and reduced root.}\phantomsection
\label{iv:k84:part:source}
Use the homology lattice
\[
 \Lambda=\mathbb Z\gamma\oplus\mathbb Ze_u\oplus
          \mathbb Ze_w\oplus\mathbb Z\delta_\Lambda,
 \qquad \ell_0=\gamma-e_u,
\]
with dual ordered basis \((\psi,u,w,\delta)\). Thus \(\delta_\Lambda\)
is the physical circle cycle and \(\delta\) is its integral dual
one-form. Put
\(\ell_A=n_A\ell_0+d_A\delta_\Lambda\) and
\(\ell_B=n_B\gamma+d_B\delta_\Lambda\).
The cohomological monodromies and their integral marking are
\eqref{iv:k81:eq:OT.5}; the homological matrices are
\(H_i=(T_i^{-1})^t\).

Set \(q=t-1\). The source equation and marked section are
\begin{equation}
 y^2=x^3-3(1+q)^3q x+(1+q)^4q(1+2q),
 \qquad G=((1+q)^2,(1+q)^2).
 \label{iv:k84:eq:source-cubic}
\end{equation}
The source map and its inverse on a chosen punctured root sheet are
\begin{equation}
\begin{aligned}
 (z,X,Y)&\longmapsto(q=z^h,x=z^{2l}X,y=z^{3l}Y),\\
 (q,x,y)&\longmapsto(q^{1/h},z^{-2l}x,z^{-3l}y).
\end{aligned}
 \label{iv:k84:eq:source-map}
\end{equation}
They give the relatively minimal equation
\begin{equation}
 Y^2=X^3-3(1+z^h)^3z^{2l+1}X
                    +z(1+z^h)^4(1+2z^h).
 \label{iv:k84:eq:RI.1}
\end{equation}
The central fibre is the reduced cusp \(Y^2=X^3\). Its total
surface is smooth: at the cusp the derivative of the final
right-hand term with respect to \(z\) is one.

Write \(\zeta_h=e^{2\pi i/h}\). Both source deck maps will be useful:
\begin{equation}
\begin{aligned}
 D_+(z,X,Y)&=(\zeta_hz,\zeta_h^{-2l}X,\zeta_h^{-3l}Y),\\
 D_-(z,X,Y)&=(\zeta_h^{-1}z,\zeta_h^{2l}X,\zeta_h^{3l}Y),
       &D_-&=D_+^{-1},\\
 \tau'(G')&=-X(G')/Y(G')=-z^l,
       &\tau'(O)&=0.
\end{aligned}
 \label{iv:k84:eq:RI.2}
\end{equation}
The clockwise generator used for the cap is \(D_-\).
The central normalization is
\((X,Y)=(s^2,s^3)\), with inverse \(s=Y/X\) away from the
cusp and its continuous values at \(s=0,\infty\).
The two deck maps act on \(s\) by
\(\zeta_h^{-l}s,\zeta_h^l s\), respectively. Their order is
\(h\), since \(\gcd(l,6l+1)=1\). In the additive coordinate
\(\tau'=-1/s\) at \(O\), the corresponding multipliers are
\(\zeta_h^l,\zeta_h^{-l}\). Both \(G'\) and \(Q'=3G'\)
specialize to \(O\).

\paragraph{The Cartier graph and the commuting line lift.}\phantomsection
\label{iv:k84:part:line}
At the two marked smooth sections of the source,
\(\tau=-x/y\) has values \(0,-1\). The source map gives
\(\tau'=z^l\tau\). Resolve its indeterminacy by the consecutive
point blowups
\begin{equation}
 \tau'=z^j u_j\quad(1\le j\le l),\qquad
 \tau=u_l,\qquad q=z^h.
 \label{iv:k84:eq:RI.3}
\end{equation}
The root projection \(\beta\) sends \((z,u_j)\) to
\((z,\tau'=z^ju_j)\); on the last marked-section chart the
source projection \(\pi\) is \((z,u_l)\mapsto(q=z^h,\tau=u_l)\).
Before the last blowup the two sections meet the same centre.
Their pulled-back divisors have the same exceptional coefficient
\(j\), and the last chart separates them as \(u_l=0,-1\).
Consequently their difference gives
\begin{equation}
       \beta^*N=\pi^*M,\qquad N=\mathcal O(G'-O').
 \label{iv:k84:eq:RI.4}
\end{equation}
The section-chart coefficient and its inverse comparison are
\begin{equation}
\frac{\tau'+z^l}{\tau'}
 =\frac{u_j+z^{l-j}}{u_j}
 =\frac{\tau+1}{\tau},\qquad
\frac{\tau'}{\tau'+z^l}
 =\frac{u_j}{u_j+z^{l-j}}
 =\frac{\tau}{\tau+1}.
 \label{iv:k84:eq:cartier-ratios}
\end{equation}
These are the Cartier transition functions on the marked-section
charts. Their reciprocal frames give the inverse line isomorphism.
The other zeros of the rational function \(\tau+1\) lie outside
these charts; there the line uses its source Cartier frames.
The remaining graph resolution is over the cusp, disjoint from
the two marked source sections, where that frame is nonzero.
Thus \eqref{iv:k84:eq:RI.4} holds on the whole graph.

On the \(j\)-th chart \(D_+\) multiplies \(u_j\) by
\(\zeta_h^{l-j}\), and \(D_-\) multiplies it by
\(\zeta_h^{j-l}\). In either case numerator and denominator in
\eqref{iv:k84:eq:cartier-ratios} have the same character.
The line isomorphism is deck equivariant, and the central
restriction \(N|_{II}\) is trivial with deck weight zero.

Multiplication by \(h\) has an inverse in the formal group at
\(O\). Applying it to \(Q'\) gives the extending invariant
section \(R\), with \(hR=Q'\) and \(R(0)=O\).
The uniqueness of this extending inverse also follows from the
elliptic monodromy:
\begin{equation}
 B_{\rm ell}=\begin{pmatrix}1&1\\-1&0\end{pmatrix},
 \qquad
 \widehat B_{\rm ell}=(B_{\rm ell}^{-1})^t
          =\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
 \label{iv:k84:eq:RI.4a}
\end{equation}
The root retains this monodromy because \(h=1\pmod6\).
Both matrices minus the identity are unimodular. For an invariant
\(h\)-torsion point, applying their integral inverse to its
lattice discrepancy makes the point integral, hence zero in
the elliptic torus. This argument concerns the elliptic
rank-two summand; \(\gamma,\delta_\Lambda\) remain invariant
directions in the full rank-four lattice.

Lift translation \(t_{-R}\) to \(N\) using
\eqref{iv:k84:eq:RI.4}, and rescale it to be the identity on the
central line. Call this lift \(F_0\).
Its commutator with \(D_-\) is a base unit:
\(D_-F_0D_-^{-1}=e^fF_0\), with \(f(0)=0\).
Let \(\sigma_{\rm d}\) act on base functions by composition
with \(D_-^{-1}\). The order-\(h\) identity gives
\(\sum_{j=0}^{h-1}\sigma_{\rm d}^j f=0\).
The explicit logarithm correction is
\begin{equation}
 g=\frac1h\sum_{j=0}^{h-1}j\,\sigma_{\rm d}^j f,\qquad
 \sigma_{\rm d}g-g=f,\qquad F=e^{-g}F_0.
 \label{iv:k84:eq:commuting-lift}
\end{equation}
It follows that \(D_-FD_-^{-1}=F\), and the inverse change is
\(F_0=e^gF\). The source translation is unchanged. This multiplication
of the line lift carries its complete analytic unit.
The source-line suspension \(B_0\) therefore satisfies
\(B_0=b_B(q)F^h\), with \(b_B\) a nonzero invariant unit.
For the full suspension \(B=\lambda B_0\), fix the entire
logarithm \(L(q)=\operatorname{Log}(\lambda b_B(q))\).
The cap maps are
\begin{equation}
\begin{aligned}
 A_{0,B}&=b_B(q)^{n_B/h}F^{n_B}D_-,
       & A_{0,B}^{\,h}&=B_0^{\,n_B},\\
 A_B&=e^{n_BL(q)/h}\zeta_h^{d_B}F^{n_B}D_-,
       & A_B^{\,h}&=B^{\,n_B},\\
 A_B^{-1}&=D_+F^{-n_B}e^{-n_BL(q)/h}\zeta_h^{-d_B}.
\end{aligned}
 \label{iv:k84:eq:RI.5}
\end{equation}
The root of \(b_B\) uses the same logarithm and reference value.
These formulas include the complete physical character.

For comparison between the two root generators, define
\(A_\pm(n,d)=e^{nL/h}\zeta_h^dF^nD_\pm\).
Then
\begin{equation}
 A_-(n,d)=A_+(-n,-d)^{-1},\qquad
 N^\times/\langle B,A_-(n,d)\rangle
 \xrightarrow[\ [p,v]\mapsto[p,v]\ ]{\ \simeq\ }
 N^\times/\langle B,A_+(-n,-d)\rangle .
 \label{iv:k84:eq:deck-convention}
\end{equation}
The inverse quotient map is the same identity on representatives.
Thus generator inversion carries the two integer entries to
\((-n,-d)\), including the physical character.

\paragraph{The annular maps and the central quotient.}\phantomsection
\label{iv:k84:part:central}
For either cap write its root order as \(r_i\), its norm vector
as \(\ell_i\), and its full marked period map as \(\Pi_i\).
The \(IV^*\) cap is the affine root chart of
\SeriesRef{night:P3F.33}, with linear action \(H_A\), norm
\(\ell_A\), and clockwise root rotation.
On a logarithmic root sector write \(\xi\) for the torus
logarithm coordinate. The cap-to-ordinary maps and their inverses are
\begin{equation}
\begin{aligned}
 \mathcal H_i(\xi,z_i)
   &=\left(\xi+\frac{\log z_i}{2\pi i}\Pi_i(z_i)\ell_i,z_i\right),\\
 \mathcal H_i^{-1}(\xi,z_i)
   &=\left(\xi-\frac{\log z_i}{2\pi i}\Pi_i(z_i)\ell_i,z_i\right).
\end{aligned}
 \label{iv:k84:eq:annular-map}
\end{equation}
At II the translation in this display is the extending flow of
\(F\), its full scalar logarithm \(L\), and its physical
\(\delta_\Lambda\) flow. At \(IV^*\) it is the root period
translation of \SeriesRef{night:P3F.26}.
A clockwise step lowers \(\log z_i/(2\pi i)\) by \(1/r_i\);
this cancels the affine displacement \(\ell_i/r_i\).
Hence \(\mathcal H_i A_i\mathcal H_i^{-1}\) is the untwisted
source deck, with every line factor included.
Changing a logarithm branch adds an integral fibre period.

Let \(\alpha_i\) be the clockwise exterior meridian.
Following one clockwise normal circle with the cap point fixed
changes the ordinary fibre coordinate by \(-\ell_i\) and
the base coordinate by \(r_i\alpha_i\). Its relation is
\begin{equation}
 \beta_A=m\alpha_A-\ell_A,\qquad
 \beta_B=h\alpha_B-\ell_B.
 \label{iv:k84:eq:normal-relations}
\end{equation}
The positive exterior meridian is \(-\alpha_i\).
The circle-coordinate change \(t\mapsto-t\) is its own inverse;
it takes the clockwise normal generator to the negative of the
complex-positive one. The corresponding Thom identification
multiplies every shifted group by \(-1\), as in the oriented
boundary calculation of \SeriesRef{night:P3F.34}.

On the central normalized type-II fibre use the suspension and
physical coordinates \(y=(\gamma,\delta)\). Formula
\eqref{iv:k84:eq:RI.5} gives
\begin{equation}
 (\mathbb P^1_s\times T^2_y)/\left\langle
 (s,y)\longmapsto
   \bigl(\zeta_h^l s,y+(n_B,d_B)/h\bigr)\right\rangle .
 \label{iv:k84:eq:RI.6}
\end{equation}
Normalization is a homeomorphism onto the central cusp, so this
is its central topological fibre.
The source points \(s=0,\infty\) are fixed by every rotation.
The action is free exactly when \(\gcd(h,n_B,d_B)=1\):
a power has a fixed point precisely when both torus displacements
are integral. For a free cap the physical circle action is free exactly when
\(\gcd(h,n_B)=1\). A nonidentity deck power with integral
suspension displacement then has nonintegral physical displacement,
by freeness, and that displacement can be cancelled by a nontrivial
physical rotation at \(s=0\). A nonintegral suspension displacement
prevents that isotropy. Away from the central fibre, every
nonidentity deck power moves the root coordinate.

For the free quotient choose \(a,b\in\mathbb Z\) with
\(a n_B+b d_B=1\pmod h\), and put
\(\Lambda_B=\mathbb Z^2+\mathbb Z(n_B,d_B)/h\).
The product map and its inverse are
\begin{equation}
\begin{aligned}
 \Phi([s,\gamma,\delta])
   &=\bigl(e^{-2\pi il(a\gamma+b\delta)}s,\,[\gamma,\delta]\bigr),\\
 \Phi^{-1}(S,[\gamma,\delta])
   &=\bigl[e^{2\pi il(a\gamma+b\delta)}S,\gamma,\delta\bigr].
\end{aligned}
 \label{iv:k84:eq:RI.7}
\end{equation}
The target is
\(S^2\times(\mathbb R^2/\Lambda_B)\).
Changing a lift by an integral vector changes the exponential by
one. Changing it by \((n_B,d_B)/h\) changes the sphere
representative by exactly the deck rotation in
\eqref{iv:k84:eq:RI.6}. These facts prove that both maps
are defined on the quotients and that their composites are the
identity. They preserve \(s=0,\infty\), and the physical
circle of parameter \(t\) acts in the product as
\((S,[\gamma,\delta])\mapsto
(e^{-2\pi ilbt}S,[\gamma,\delta+t])\).
In particular the central integral cohomology is free.

\paragraph{The marked section and type-II specialization.}\phantomsection
\label{iv:k84:part:ii-specialization}
The normalized lift \(F\) lies near the identity in the extending
source-line group. Write \(F_t=\exp(t\log F)\), with \(F_1=F\).
It commutes with the root deck and satisfies
\(F_{ht}=F_t^h\). With the fixed full logarithm \(L\), put
\begin{equation}
 B_t=e^{tL}F_{ht},\qquad B_1=B,\qquad
 \sigma(\gamma,\delta)=e^{2\pi i\delta}B_\gamma(O,1).
 \label{iv:k84:eq:marked-section}
\end{equation}
Its source point is \(-\gamma Q'\), with the line multiplier
displayed in this formula. A unit change of \(\gamma\) is \(B\);
the change \((\gamma,\delta)\mapsto
(\gamma+n_B/h,\delta+d_B/h)\), together with the clockwise
root step, is \(A_B\). Thus this section descends through the
whole root quotient. It extends to the central \(O\)-torus
because \(Q'(0)=O\).

In the flat marking its pullbacks satisfy
\(\sigma^*u=\sigma^*w=0\). This agrees with the marking of
\SeriesRef{night:P3F.26}: the formal Abel lift has zero
type-II monodromy cocycle, and a difference between two such
integral markings would be fixed by
\(\widehat B_{\rm ell}\). Its difference from the identity is
unimodular, so that elliptic difference is zero.
A branch change of \(L\) retains its integer
\(\delta_\Lambda\) period and leaves these two elliptic
pullbacks zero.

Let \(\eta_B\) be the integral class that integrates to one
on the oriented source sphere and restricts to zero on the
central \(O\)-torus. The source collapse described in
\SeriesRef{night:P3F.26} kills its two primitive elliptic
one-cycles and maps the oriented two-cell with degree one.
The invariant target in degree two has basis \(uw,\psi\delta\).
Consequently its specialization has the form
\(uw+c\psi\delta\); restriction to the section
\eqref{iv:k84:eq:marked-section} gives \(c=0\).
Thus the section fixes the full integral arrow
\(\eta_B\mapsto uw\).

The invariant lattices at II have bases
\begin{equation}
 \begin{array}{c|c}
 j& H^j(T^4;\mathbb Z)^{T_B}\\\hline
 1&(\psi,\delta)\\
 2&(uw,\psi\delta)\\
 3&(\psi uw,uw\delta)\\
 4&\nu=\psi uw\delta.
 \end{array}
 \label{iv:k84:eq:RI.8}
\end{equation}
The torus covering
\(\mathbb R^2/\mathbb Z^2\to\mathbb R^2/\Lambda_B\)
is induced by the identity on \(\mathbb R^2\). Its degree
is \(h\), and its dual lattice consists of covectors
integral on \((n_B,d_B)/h\). Taking its exterior powers,
and the cup product with the class \(\eta_B\), gives
\begin{equation}
 \begin{array}{c|c|c}
 j&\text{specialization image}&\text{quotient map}\\\hline
 1&\{a\psi+b\delta:n_Ba+d_Bb=0\bmod h\}
       &n_Ba+d_Bb\bmod h\\
 2&\mathbb Z(uw)+\mathbb Z(h\psi\delta)
       &[\psi\delta]\bmod h\\
 3&uw\{a\psi+b\delta:n_Ba+d_Bb=0\bmod h\}
       &n_Ba+d_Bb\bmod h\\
 4&h\mathbb Z\nu&[\nu]\bmod h .
 \end{array}
 \label{iv:k84:eq:RI.9}
\end{equation}
The covector quotient is surjective by
\(\gcd(h,n_B,d_B)=1\); hence every displayed quotient is
\(\mathbb Z/h\). The source class, torus pullbacks and their
products give injective specialization in every degree.

\paragraph{The fundamental group and the sphere condition.}\phantomsection
\label{iv:k84:part:fundamental-group}
The central product \eqref{iv:k84:eq:RI.7} identifies the
reduced-II cap group with the enlarged torus lattice.
Its boundary is onto that group, with generators
\(\gamma,\delta_\Lambda,\alpha_B\), relation
\(h\alpha_B-n_B\gamma-d_B\delta_\Lambda=0\),
and the two elliptic cycles killed by source collapse.
The cusp maps of \SeriesRef{night:P3F.26} also kill
\(e_w,\delta_\Lambda\) and its section meridian.

The resulting primitive fibre quotient can be read directly from
the marked matrices:
\begin{equation}
\begin{aligned}
 e_u&=(H_B-I)e_w,\\
 e_w&=-(H_B-I)(e_u+e_w),\\
 \delta_\Lambda
   &=2(H_B-I)(e_u+e_w)-(H_C-I)e_u .
\end{aligned}
 \label{iv:k84:eq:primitive-relations}
\end{equation}
Thus the image of \((H_B-I,H_C-I)\) is precisely
\(\ker\psi\); the quotient and its inverse are
\([v]\mapsto\psi(v)\) and \(1\mapsto[\gamma]\).
The \(IV^*\) cap has the source deck and norm relation of
\SeriesRef{night:P3F.33}. Its conjugation relations lie in the
same primitive kernel. The two remaining meridians therefore
give the full presentation
\begin{equation}
 m\alpha_A-n_A\gamma=0,\qquad
 h\alpha_B-n_B\gamma=0,\qquad
 \alpha_A+\alpha_B=0.
 \label{iv:k84:eq:RI.17}
\end{equation}
These generators commute: \(\gamma\) is invariant and the
base relation leaves one meridian. Each cap boundary contains
the affine generator and the fibre generators, so the displayed
presentation has all local generators and relations.

Put
\begin{equation}
                \Delta_{\rm sph}=h n_A+m n_B .
 \label{iv:k84:eq:determinant}
\end{equation}
After eliminating \(\alpha_B\), the relation matrix in
\((\alpha_A,\gamma)\) is
\begin{equation}
 M_\pi=\begin{pmatrix}m&-n_A\\-h&-n_B\end{pmatrix},
 \qquad \det M_\pi=-\Delta_{\rm sph}.
 \label{iv:k84:eq:fundamental-matrix}
\end{equation}
Its cokernel is trivial exactly when
\(\Delta_{\rm sph}=\epsilon\in\{1,-1\}\). In that case its
integral inverse is
\[
 M_\pi^{-1}
   =\epsilon\begin{pmatrix}n_B&-n_A\\-h&-m\end{pmatrix}.
\]
This proves the necessity of \eqref{iv:k84:eq:sphere-sector}.
For its sufficiency, the same equation gives
\[
 \gcd(m,h)=\gcd(m,n_A)=\gcd(h,n_B)=1.
\]
The \(IV^*\) cap then satisfies the complete freeness criterion
of \SeriesRef{night:P3F.33}, for every \(d_A\).
The reduced-II cap and its physical circle are free by
\eqref{iv:k84:eq:RI.6}, for every \(d_B\).
The root source surface and line are smooth, the suspensions are
strictly contracting, and the selected cusp charts are
unimodular. Their compact fundamental-domain gluing, as in
\SeriesRef{night:P3F.26}, therefore gives a compact smooth
complex threefold for each of these data.

\paragraph{The integral \(IV^*\) specialization.}\phantomsection
\label{iv:k84:part:iv-specialization}
We now work in this sphere sector. Use the clockwise boundary
coordinate \(\eta_\partial\) dual to \(\alpha_A\), and set
\[
 h_1=-w+3\delta,\qquad
 u_2=\psi h_1,\quad v_2=(\psi+u)w,\quad
 p_\partial=\eta_\partial\psi,\quad
 q_\partial=\eta_\partial h_1/3.
\]
These four degree-two classes form the integral boundary basis
proved in \SeriesRef{night:P3F.34}. Its reference-cap product
identification uses the weight-one function \(e^{-2\pi i\psi}\);
the two cap pullbacks are \(u_2+q_\partial,v_2\), and the
two product classes are \(-u_2,p_\partial\).
The inverse basis change recovers
\(q_\partial=(u_2+q_\partial)-u_2\), so the division by
three has its integral meaning in this boundary lattice.

For the clockwise normal circle \(\beta_A\), contraction gives
\begin{equation}
\begin{aligned}
 u_2&\longmapsto3d_A\psi-n_Ah_1,&v_2&\longmapsto0,\\
 p_\partial&\longmapsto m\psi+n_A\eta_\partial,
 &q_\partial&\longmapsto k h_1+d_A\eta_\partial .
\end{aligned}
 \label{iv:k84:eq:RI.11}
\end{equation}
Here \(\psi(\beta_A)=-n_A\), \(h_1(\beta_A)=-3d_A\),
and \(\eta_\partial(\beta_A)=m\). The factors
\(\psi+u,w\) both vanish on \(\beta_A\). These evaluations
give each signed formula in \eqref{iv:k84:eq:RI.11}.

The equations for its kernel force the coefficients of
\((u_2,p_\partial,q_\partial)\) to be
\((k,-d_A,n_A)t\), \(t\in\mathbb Z\), because
\(\gcd(k,n_A)=1\). Together with \(v_2\) this gives the
whole integral kernel. Restriction to the fibre kills
\(p_\partial,q_\partial\); hence the degree-two image is
\(\mathbb Zv_2+\mathbb Z(ku_2)\). Its quotient is
\(\mathbb Z/k\), and \(\omega=u_2+v_2=uw+3\psi\delta\)
maps to one.

The first image, in the invariant basis \((\psi,h_1)\), is
\[
 L_A^1=\{a\psi+b h_1:n_Aa+3d_Ab=0\bmod m\}.
\]
Its quotient is \(\mathbb Z/m\). Choose \(v\in\mathbb Z\)
with \(n_Av=1\pmod m\). Its basis and inverse coordinate
map are
\begin{equation}
 (m,0),\quad(-3d_Av,1),\qquad
 (a,b)\longmapsto\left(\frac{a+3d_Avb}{m},b\right).
 \label{iv:k84:eq:first-lattice}
\end{equation}
The central flat quotient has torsion-free cohomology in this
sector: the group computation of \SeriesRef{night:P3F.34}
has torsion order \(\gcd(m,n_A,3d_A)=1\), and integral
duality on that oriented four-manifold gives free groups in
every degree.

Put \(\phi=\psi uw\), \(\rho=(\psi+u)w\delta\).
With fibre orientation \(\nu=\psi uw\delta\), the full
degree-one/degree-three pairing is
\begin{equation}
 J_{13}=\begin{pmatrix}0&1\\-3&0\end{pmatrix}
 \quad\text{in }(\psi,h_1)\text{ and }(\phi,\rho).
 \label{iv:k84:eq:RI.12}
\end{equation}
The covering from \(T^4\) to the central cap has degree \(m\).
Thus its two pullback lattices pair as \(m\) times the
unimodular downstairs pairing. Their degree-three image is
\begin{equation}
 L_A^3=\{c\phi+e\rho:n_Ac+d_Ae=0\bmod k\}.
 \label{iv:k84:eq:RI.13}
\end{equation}
The congruence lattice in \eqref{iv:k84:eq:RI.13} has basis
\((k,0),(-d_Av,1)\), with inverse coordinates
\((c,e)\mapsto((c+d_Ave)/k,e)\). The full basis calculation is
\begin{equation}
 \begin{pmatrix}m&0\\-3d_Av&1\end{pmatrix}
 J_{13}
 \begin{pmatrix}k&-d_Av\\0&1\end{pmatrix}
 =m\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
 \label{iv:k84:eq:dual-lattices}
\end{equation}
Conversely, pairing with the two first-image basis vectors
requires \(c+d_Ave=0\bmod k\), which is exactly
\eqref{iv:k84:eq:RI.13}. Perfect integral duality therefore
gives this entire lattice. Its quotient is \(\mathbb Z/k\)
with map \(c\phi+e\rho\mapsto n_Ac+d_Ae\bmod k\).
The degree-four image is \(m\mathbb Z\nu\), by the covering degree.

\paragraph{The global integral complex.}\phantomsection
\label{iv:k84:part:global-complex}
The root source map \eqref{iv:k84:eq:source-map} and Cartier
map \eqref{iv:k84:eq:RI.4} identify the ordinary local system
with \eqref{iv:k81:eq:OT.5}. The changes on the annuli are
translations, whose linear period maps are the identity.
The integral contractions of \SeriesRef{night:P3F.26},
applied to the exact image-lattice complex
\eqref{iv:k81:eq:OT.6}, give zero middle parabolic
cohomology and the invariant/coinvariant maps
\eqref{iv:k81:eq:OT.7}.

Let \(f:X\to\mathbb P^1\) be the completed base projection,
let \(\jmath\) be the regular-base inclusion,
\(J_j=\jmath_*\bigwedge^j\Lambda^*\), and
\(S_j=R^jf_*\mathbb Z\).
The local injections just computed and the full cusp
specialization of \SeriesRef{night:P3F.26} give
\[
 0\longrightarrow S_j\longrightarrow J_j
 \longrightarrow Q_{A,j}\oplus Q_{B,j}\longrightarrow0.
\]
On the ordinary complement and the two cap discs these are
the integral restriction maps in the
\v{C}ech/Mayer--Vietoris complex. The full presentations of
the global-invariant cokernels are
\begin{equation}
 \begin{array}{c|c}
 j&[\text{local relations}\mid\text{global image}]\\\hline
 1&\begin{pmatrix}m&0&n_A\\0&h&n_B\end{pmatrix}\\[2pt]
 2&\begin{pmatrix}k&0&1\\0&h&3\end{pmatrix}\\[2pt]
 3&\begin{pmatrix}k&0&n_A\\0&h&n_B\end{pmatrix}\\[2pt]
 4&\begin{pmatrix}m&0&1\\0&h&1\end{pmatrix}.
 \end{array}
 \label{iv:k84:eq:RI.14}
\end{equation}
For an explicit inverse on the finite targets, denote their
four rows by
\[
 (r_j,s_j;a_j,b_j)=
 (m,h;n_A,n_B),\ (k,h;1,3),\
 (k,h;n_A,n_B),\ (m,h;1,1).
\]
Each pair \(r_j,s_j\) is coprime; \(a_j,b_j\) are units
modulo the respective orders. Choose
\(a_j\bar a_j=1\pmod{r_j}\),
\(b_j\bar b_j=1\pmod{s_j}\), and
\(R_jr_j+S_js_j=1\). The maps
\begin{equation}
\begin{aligned}
 \mathbb Z/(r_js_j)&\longrightarrow
           \mathbb Z/r_j\oplus\mathbb Z/s_j,
       &z&\longmapsto(a_jz,b_jz),\\
 (x,y)&\longmapsto
       \bar a_jS_js_jx+\bar b_jR_jr_jy\pmod{r_js_j}
\end{aligned}
 \label{iv:k84:eq:finite-inverse}
\end{equation}
are inverse. Hence all four presentation matrices have unit
Smith factors, and their global kernels give
\begin{equation}
 1,\qquad mh\psi,\qquad kh\omega,\qquad
 kh\phi,\qquad mh\nu .
 \label{iv:k84:eq:RI.15}
\end{equation}
The supported quotient has no positive sheaf cohomology.
Thus the middle column is zero and the second column is the
free coinvariant column of \eqref{iv:k81:eq:OT.7}.

\paragraph{Translation prisms and the sphere identification.}\phantomsection
\label{iv:k84:part:prisms}
Inversion about the extending origin of
\SeriesRef{night:P3F.26} acts on the auxiliary linear root
fillings and the centrally symmetric cusp fan. The reduced-II
source inverse is \(i(z,X,Y)=(z,X,-Y)\). Its line pairing,
regular frame and reciprocal map through the section collision
are
\begin{equation}
\begin{aligned}
 f_N&=z^{2l}X-(1+z^h)^2,&
 e_0&=\frac{\tau'}{\tau'+z^l}e_N,\\
 \varphi(\tau',z)
   &=\frac{\tau'^2}{\tau'^2-z^{2l}}f_N,&
 (p,V e_0(p))&\longmapsto
 \left(i(p),\frac{e_0(i(p))}{\varphi(\tau',z)V}\right).
\end{aligned}
 \label{iv:k84:eq:reduced-inversion}
\end{equation}
Here \(e_N\otimes i^*e_N\mapsto f_N\).
The divisor of \(f_N\) is \(G'+(-G')-2O\); its local
section factors are
\((\tau'+z^l)(\tau'-z^l)/\tau'^2\).
Their cancellation makes \(\varphi\) an extending unit,
with \(\varphi(0,0)=-1\). It is even in \(\tau'\), so
the reciprocal map in \eqref{iv:k84:eq:reduced-inversion}
is its own inverse.
The extending origin pulled back from the source has frame
coefficient \(v_i\). Its Cartier rigidification is deck invariant.
Multiply the reciprocal map by \(\varphi(0,z)v_i^2\). The resulting involution fixes
that exact origin. The pairing is invariant under \(D_-\)
by \eqref{iv:k84:eq:RI.2}, so this involution commutes with
the linear root action and carries the suspension to its inverse.
Together with the origin-fixed \(IV^*\) linear inversion and
the full-unit cusp inversion in \SeriesRef{night:P3F.26},
these are maps on the common source-line atlas.
On fibre degree \(j\) they act by \((-1)^j\), so naturality
makes the intrinsic rational \(d_2\) zero.

Use the cap-to-ordinary comparison
\eqref{iv:k84:eq:annular-map}. If
\(\theta_i=\arg q_i/(2\pi)\) increases in the positive
complex-base direction, its angular translation is
\(\theta_i\Pi_i\ell_i/r_i\). The radial logarithmic term is
removed by scaling its translation to zero, with inverse
subtraction; the full unit logarithms have the same extending
flow. A cutoff \(\chi\) increasing from the inner chart to
the outer chart makes \(d\chi\wedge d\theta_i\) integrate
to \(+1\). Therefore the two full translation prisms give
\begin{equation}
 d_2=\frac1m\iota_{\ell_A}+\frac1h\iota_{\ell_B},
 \qquad
 \ell_A=n_A\ell_0+d_A\delta_\Lambda,\quad
 \ell_B=n_B\gamma+d_B\delta_\Lambda .
 \label{iv:k84:eq:RI.16}
\end{equation}
This coefficient formula uses the positive base two-cell
\(\vartheta_B\) of \eqref{iv:k81:eq:OT.7}.
Put \(\Sigma_\delta=h d_A+m d_B\).
Before projecting to coinvariants, its four values are
\begin{equation}
\begin{aligned}
 mh\psi&\longmapsto\Delta_{\rm sph},\\
 kh\omega&\longmapsto
   \Delta_{\rm sph}\delta-\tfrac{h n_A}{3}w
                                  -\Sigma_\delta\psi,\\
 kh\phi&\longmapsto
   \tfrac{\Delta_{\rm sph}}3uw+\tfrac{h n_A}3\psi w,\\
 mh\nu&\longmapsto
   \Delta_{\rm sph}uw\delta+h n_A\psi w\delta
                                  -\Sigma_\delta\psi uw .
\end{aligned}
 \label{iv:k84:eq:prism-coordinates}
\end{equation}
The projections send \(\delta\) to \([\delta]\),
\(uw\) to \(3\eta\), and \(uw\delta\) to
\([uw\delta]\); all other displayed terms map to zero.
Thus the four integral differentials are
\begin{equation}
\begin{aligned}
 d_2(mh\psi)&=\Delta_{\rm sph}\vartheta_B,\\
 d_2(kh\omega)&=\Delta_{\rm sph}\vartheta_B[\delta],\\
 d_2(kh\phi)&=\Delta_{\rm sph}\vartheta_B\eta,\\
 d_2(mh\nu)&=\Delta_{\rm sph}\vartheta_B[uw\delta].
\end{aligned}
 \label{iv:k84:eq:projected-prisms}
\end{equation}
Their sources and targets are free integral rank-one lattices,
so these rational prism calculations determine their integral
values. For \(\Delta_{\rm sph}=\pm1\) all four are units.
The base has cohomological dimension two, and the middle
column vanishes; hence
\(H^0(X;\mathbb Z)=H^6(X;\mathbb Z)=\mathbb Z\)
and every middle cohomology group is zero.
Together with \eqref{iv:k84:eq:fundamental-matrix}, this
makes \(X\) a simply connected integral homology six-sphere.
The Hurewicz, Whitehead and \(\Theta_6=0\) identification
used in \SeriesRef{night:P3F.26} gives the standard smooth
\(S^6\).

For any prescribed lattice-basis fan, the periodic flips of
\cref{night:P3F.35} have a common blowup along the cusp
rational curve, followed by the two ruling contractions of
the exceptional \(\mathbb P^1\times\mathbb P^1\).
These maps are the identity on every cap chart.
The exceptional divisor pairs by \(-1\) with either
contracted ruling, so the integral blowup decompositions
have primitive free summands. The normal sphere and disc
bundles give the same fundamental group under both
contractions. Thus these relative maps carry the sphere
homology and fundamental group to every stated fan.

Finally choose integers \(u_0,v_0\) with
\(m u_0+h v_0=1\). All solutions of the signed sphere
equation are
\begin{equation}
 n_A=\epsilon v_0+mt,\qquad
 n_B=\epsilon u_0-ht,\qquad
 t\in\mathbb Z,\quad\epsilon\in\{1,-1\}.
 \label{iv:k84:eq:bezout-data}
\end{equation}
The inverse reads \(t=(n_A-\epsilon v_0)/m\).
They exist exactly when \(\gcd(m,h)=1\); the root lifts and
characters above construct each solution with all
\(d_A,d_B\in\mathbb Z\). In particular
\begin{equation}
 (m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0),
             \qquad\Delta_{\rm sph}=1 .
 \label{iv:k84:eq:RI.18}
\end{equation}
\end{proof}

\subsection{Characteristic pairs of two-cap loops}
\label{iv:sec:two-cap-loops-remainder}

\begin{theorem}[Characteristic pair of the two-cap return]
\hypertarget{tag-02VY}{}\label{night:P3K.85}
\StatementRecord{night:P3K.85}{proved}{02VY}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.84}}
Use the source, its Cartier line and the two clockwise caps of
\cref{night:P3K.84}. Put
\[
 m=3k,\qquad h=6l+1,\qquad k,l\in\mathbb Z_{>0},\qquad
 h n_A+m n_B=\epsilon\in\{1,-1\},
\]
with arbitrary \(d_A,d_B\in\mathbb Z\) in the two cap line
characters. On the common strict-contraction range, one positive
\(r\)-loop in \(\lambda=r^{mh}\), with the positive fan \(T_1\), has
physical characteristic pair and oriented return
\begin{equation}
 (k_M,\ell_M)=(6kh,24k(3l+1)),\qquad
 A_M=3kl\pmod {28}.
 \label{iv:k85:eq:conclusion}
\end{equation}
In particular the tuple \((m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0)\)
has pair \((42,96)\) and class \(3\).
\end{theorem}
\begin{proof}
Put \(\mu=mh\). We write \(\mathcal M\) for the physical line,
\(N\) for its line on the sectioned complex page, and
\(U=\mathcal M^*\) for the meridian-one line on the normal sphere
bundle. The integer \(\mu\) is the degree of the page over the
original base. Circle arguments are given in turns, with their
integral periods given below;
rotation matrices use the radian angles explicitly displayed.

\paragraph{The cap coordinates.}\phantomsection
\label{iv:k85:part:cap}
Let \(y_B\) be the real coefficient of the contracting
suspension period \(\gamma_B\). At either cap write
\(q_i=z_i^{r_i}\), \(a_i=\arg z_i/(2\pi)\), with
\((r_A,r_B)=(m,h)\). In the full source and line logarithms the
cap-to-ordinary map of \cref{night:P3K.84} and its inverse are
\begin{equation}
 \xi_{\rm ord}=\xi_{\rm cap}
       +\frac{\log z_i}{2\pi i}\Pi_i\ell_i,
 \qquad
 \xi_{\rm cap}=\xi_{\rm ord}
       -\frac{\log z_i}{2\pi i}\Pi_i\ell_i.
 \label{iv:k85:eq:cap-overlap}
\end{equation}
Here \(\ell_A=n_A(\gamma-e_u)+d_A\delta_\Lambda\) and
\(\ell_B=n_B\gamma+d_B\delta_\Lambda\) are the complete marked
vectors of that theorem; here \(\gamma=e_\gamma\) is the marked
lattice generator. Its identification of the geometric
source period is \(u_*=-\Pi(e_u)\), so the first vector also
gives its source translation. The suspension coefficients obey
\begin{equation}
 y_{\rm cap}=y_B-n_i a_i,\qquad
 (a_i,y_{\rm cap})\longmapsto
       (a_i-1/r_i,y_{\rm cap}+n_i/r_i).
 \label{iv:k85:eq:clockwise-cut}
\end{equation}
The physical coefficient has the corresponding displacement
\(d_i/r_i\). The inverse cut has increments
\((1/r_i,-n_i/r_i,-d_i/r_i)\), and every source coordinate is
acted on by the inverse source deck. These are the
inverse maps \(A_i^{-1}\), including their scalar and Cartier
factors, as in \eqref{iv:k84:eq:deck-convention}.

For comparison with the outward convention in
\cref{night:P3K.28}, set
\begin{equation}
 \gamma_{\rm out}=-y_B,\quad
 u_{{\rm out},i}=-r_i y_{\rm cap},\quad
 (n_i^{\rm out},d_i^{\rm out},\epsilon^{\rm out})
      =(-n_i,-d_i,-\epsilon).
 \label{iv:k85:eq:outward-dictionary}
\end{equation}
The positive inverse cut then changes \(u_{{\rm out},i}\) by
\(-n_i^{\rm out}\), and
\(u_{{\rm out},i}=r_i\gamma_{\rm out}-n_i^{\rm out}\alpha_i\),
where \(\alpha_i=r_i a_i\). The inverse dictionary changes the
same signs again. Thus the positive weighted angle is
\begin{equation}
                    \beta=\epsilon y_B.
 \label{iv:k85:eq:RP.4}
\end{equation}

Set \(T=t/(t-1)\), \(\alpha=\arg T/(2\pi)\). The two ordinary
phases are
\begin{equation}
 \phi_1=\epsilon(m y_B-n_A\alpha),\qquad
 \phi_2=\epsilon(h y_B+n_B\alpha),\qquad
 m\phi_2-h\phi_1=\alpha.
 \label{iv:k85:eq:weighted-phases}
\end{equation}
The matrix in \((y_B,\alpha)\) has determinant \(\epsilon\)
and integral inverse
\((y_B,\alpha)=(n_B\phi_1+n_A\phi_2,-h\phi_1+m\phi_2)\).
There are unique positive radii with
\(r_1^2+r_2^2=1\) and \(r_2^m/r_1^h=|T|\): the ratio increases
strictly with \(r_2\). Hence \(z_j=r_j e^{2\pi i\phi_j}\)
gives the ordinary part of \(T=z_2^m/z_1^h\).

Use \(u_i=r_i y_{\rm cap}\), of period \(r_i\).
At infinity, in \(T^{-1}=z^h\), let
\(R^2+|z|^2R^{2m/h}=1\). The extending map is
\begin{equation}
 (z,u_B)\longmapsto
 \bigl(zR^{m/h}e^{2\pi i\epsilon m u_B/h},
                         R e^{2\pi i\epsilon u_B}\bigr).
 \label{iv:k85:eq:RP.5}
\end{equation}
At zero, in \(T=z^m\), use \(R^2+|z|^2R^{2h/m}=1\) and
\begin{equation}
 (z,u_A)\longmapsto
 \bigl(R e^{2\pi i\epsilon u_A},
              zR^{h/m}e^{2\pi i\epsilon h u_A/m}\bigr).
 \label{iv:k85:eq:RP.6}
\end{equation}
Under the clockwise cuts \((z,u_i)\mapsto
(e^{-2\pi i/r_i}z,u_i+n_i)\), their phase increments are
\(( -\epsilon n_A,\epsilon n_B)\) and
\((\epsilon n_A,-\epsilon n_B)\), respectively. Both descend.
For the inverse at infinity read \(R=|z_2|\), choose
\(u_B=\epsilon\arg z_2/(2\pi)\), and divide the first
coordinate by its remaining two factors. Changing this lift by
\(p\in\mathbb Z\) is exactly
\(A_B^{\epsilon mp}B_\lambda^{\epsilon n_Ap}\): its total norm shift is
\(\epsilon mp n_B+\epsilon n_Ap h=p\).
At zero the corresponding inverse reads \(R=|z_1|\),
\(u_A=\epsilon\arg z_1/(2\pi)\), then the second coordinate;
its lift change is \(A_A^{\epsilon hp}B_\lambda^{\epsilon n_Bp}\).
The root rotations in these same words give exactly the reciprocal
phase factors in the inverse. The sheet maps contain the physical
characters and the complete source powers of these words. The positive
derivatives of the two radius equations prove smoothness of the
maps and inverses, also at their solid-torus cores.
The analytic unit roots changing \(t,t-1\) to \(T,T^{-1}\)
are carried through \eqref{iv:k85:eq:cap-overlap}, with their
reciprocal inverses.

\paragraph{The complex page and the source line.}\phantomsection
\label{iv:k85:part:page}
Choose a regular \(\tau\notin\{0,1,\infty\}\). The complex page is
\begin{equation}
 \mathcal C_{m,h}:\ \eta^m-\tau\xi^h=1,
 \qquad T=\tau+\xi^{-h}.
 \label{iv:k85:eq:RP.7}
\end{equation}
Its weighted radial map is
\((\xi,\eta)\mapsto(\rho^m\xi,\rho^h\eta)\), where
\(\rho^{2m}|\xi|^2+\rho^{2h}|\eta|^2=1\).
For \(Q=z_2^m-\tau z_1^h>0\), its inverse is
\(\xi=z_1/Q^{1/h}\), \(\eta=z_2/Q^{1/m}\).
Thus it is the positive-argument page of that polynomial with
its complex orientation. The two derivatives of its defining
equation cannot vanish on level one.

The degree over \(T\) is \(\mu\). There are \(h\) points over zero
of index \(m\), \(m\) over infinity of index \(h\), and one
binding point of index \(\mu\). The sphere equation gives
\(\gcd(m,h)=1\). At the binding
\(\xi\sim c w^{-m}\), \(\eta\sim d w^{-h}\), so there is
one place there. Riemann--Hurwitz gives
\(g(\overline{\mathcal C}_{m,h})=(m-1)(h-1)/2\).

Select a representative of each root-sheet orbit using
\eqref{iv:k85:eq:RP.5}--\eqref{iv:k85:eq:RP.6} and then use
the source map of \cref{night:P3K.84}. A sheet stabilizer
\(A_i^aB_\lambda^b\) has \(n_i a+r_i b=0\).
Since \(\gcd(n_i,r_i)=1\), its exponents are
\((a,b)=(r_i j,-n_i j)\) and its full action is the identity
by \(A_i^{r_i}=B_\lambda^{n_i}\).
Normalize a nonzero line vector to that selected norm level;
the reverse map reads its level and applies the inverse full
word. This is the circle-equivariant source-line map.

At the good \(IV^*\) roots it is the Cartier map of
\SeriesRef{night:P3F.26} and \SeriesRef{night:P3F.29}.
At the reduced \(II\) roots use the complete graph of
\cref{night:P3K.84}. Its intermediate coordinates are
\(\tau'=z^j u_j\), and its line ratios and inverses are
\begin{equation}
 \frac{\tau'+z^l}{\tau'}=
 \frac{u_j+z^{l-j}}{u_j},\qquad
 \frac{u_l+1}{u_l},\qquad
 \frac{u_j}{u_j+z^{l-j}},\qquad\frac{u_l}{u_l+1}.
 \label{iv:k85:eq:cartier-ratios}
\end{equation}
Both exceptional coefficients agree in
\(\beta_{\rm gr}^*N=\pi_{\rm gr}^*\mathcal M\).
The complementary section frames are the source frames,
so these ratios specify the isomorphism across every divisor.
The page line is consequently \(N=\mathcal O(G_{\rm page}-O)\),
including all \(I_2\) component degrees \((-1,+1)\).

The remaining translation torsor is compared with its sectioned
model relative to the binding collar. On the page a
reduced-II meridian has monodromy \(B_{\rm ell}^h=B_{\rm ell}\),
and \(B_{\rm ell}-I=\left(\begin{smallmatrix}0&1\\-1&-1\end{smallmatrix}\right)\)
is an integral unit. The monodromy coinvariant lattice is
therefore zero. Compact-support duality, and the finite
skyscraper quotient \(j_*\Lambda/j_!\Lambda\), give
\begin{equation}
 H^2(\mathcal C_{m,h},\partial\mathcal C_{m,h};j_*\Lambda)=0.
 \label{iv:k85:eq:relative-torsor}
\end{equation}
Lift its translation cocycle to the smooth Lie sheaf, subtract
the period cochain, and use a partition of unity equal to zero
on the protected collar. Exponentiation gives the translation
map; subtraction gives its inverse. The finite component data
remain in their local maps. For the line use the rigidified
Hom comparison in \cref{night:P3K.28}: each identity-component
translation preserves the two component degrees and their
normalization units, and evaluation of the fibrewise Hom line
gives its nowhere-zero coefficient. Its reciprocal is the
inverse. A remaining base line has class a multiple of the
fibre, whose square and pairing with \(N\) vanish. These maps
are relative to the binding and commute with every cap character.

The elliptic page has \(\mu\) unchanged \(I_2\) fibres,
\(m\) reduced-II fibres and \(h\) good \(IV^*\) roots.
Its Euler number is \(2\mu+2m=12\chi\), where
\(\chi=k(3l+1)\). The sections are disjoint on the original
source and good roots; at each reduced-II root
\(\tau'(G')=-z^l\), so \(G_{\rm page}\cdot O=ml\).
Adjunction on the sections and the elliptic canonical bundle
formula give
\begin{equation}
 N^2=-2\chi-2ml=-2kh,\qquad
 \sigma(S_{\rm page})=-8\chi,\qquad
 \langle p_1(TS_{\rm page}),[S_{\rm page}]\rangle=-24\chi.
 \label{iv:k85:eq:RP.8}
\end{equation}
The graph Euler class is calculated separately below through
its normal maps and compression cap.

\paragraph{The two origins and the positive parameter square.}\phantomsection
\label{iv:k85:part:origins}
Work in the original cusp coordinate \(q=1/t\). Write
\(s=\log q/(2\pi i)\), \(v=\log r/(2\pi i)\). The period columns are
\begin{equation}
 \begin{gathered}
 u_*=(2s,s)^t+\mathcal U(q),\qquad
 \gamma_B=(-3s,-s+\mu v)^t+\mathcal C(q),\\
 H=-u_*-\gamma_B,\qquad
 K=3u_*+2\gamma_B=\mathcal D+(s+2\mu v)\delta,
 \qquad\mathcal D=3\mathcal U+2\mathcal C.
 \end{gathered}
 \label{iv:k85:eq:RP.9}
\end{equation}
The matrix has determinant one, with inverse
\(u_*=2H+K\), \(\gamma_B=-3H-K\).
The columns \(\mathcal U,\mathcal C\) contain all bounded
source and line logarithms. Write the full \(K\)-period as
\((Z,V)\mapsto(U_K(q)Z,qW_K(q)r^{2\mu}V)\).

The positive parameter deck on the ordinary chart is
\begin{equation}
 \begin{aligned}
 E_{\rm ord}(t,V)&=\bigl(t,t^{hn_A}(t-1)^{mn_B}V\bigr),\\
 E_{\rm ord}(q,V)&=\bigl(q,q^{-\epsilon}u_{AB}(q)V\bigr),
 &u_{AB}(q)&=(1-q)^{mn_B}.
 \end{aligned}
 \label{iv:k85:eq:ordinary-deck}
\end{equation}
The two displays are related by \(q=1/t\), with inverse \(t=1/q\).
Its inverse is the endpoint-to-initial arrow. To verify the
direction, increase \(v\) by one in
\eqref{iv:k85:eq:cap-overlap}. On cap \(i\), the resulting
cap-to-ordinary map is multiplied by \(q_i^{\mu n_i/r_i}\).
The factor from the other cap is an extending unit there and
is carried by its cap coordinate. Thus
\(H_{i,v+1}E_{{\rm cap},i}=E_{\rm ord}H_{i,v}\), including
the full line factors. The reciprocal equality gives its
inverse. This is the parameter square on both caps.

Choose the prescribed logarithm
\(j_{AB}=\log u_{AB}/(2\pi i)\) on the protected cusp disc.
For the common logarithmic coordinate \(\zeta\), define two
product coordinates by
\begin{equation}
 \begin{aligned}
 \xi_{\rm ord}&=\zeta+o,&
 o&=\frac{\epsilon s\mathcal D}{2\mu}
       +\frac{\epsilon s^2}{4\mu}\delta
       +\epsilon sv\delta-v j_{AB}\delta,\\
 \xi_{\rm cusp}&=\zeta+\sigma,&
 \sigma&=-\epsilon v\mathcal D-\epsilon\mu v(v-1)\delta
                         -v j_{AB}\delta.
 \end{aligned}
 \label{iv:k85:eq:RP.10}
\end{equation}
Both product maps have inverse subtraction of their displayed
origin. Both maps contain their common unit term.
The ordinary-to-cusp transition and its inverse are
\begin{equation}
 T_{oc}(\xi)=\xi+\sigma-o,
 \qquad T_{co}(\xi)=\xi+o-\sigma.
 \label{iv:k85:eq:origin-transition}
\end{equation}
Put \(c=(\epsilon s-j_{AB})\delta\), the logarithm of the
endpoint-to-initial ordinary closing. Direct subtraction gives
\begin{equation}
 \begin{aligned}
 o(v+1)-o(v)&=c,&
 \sigma(v+1)-\sigma(v)&=c-\epsilon K,\\
 (\sigma-o)(v+\theta)-(\sigma-o)(v)
  &=-\epsilon\theta K-\epsilon\mu\theta(\theta-1)\delta.
 \end{aligned}
 \label{iv:k85:eq:origin-differences}
\end{equation}
Let \(P_\theta=T_{oc,v+\theta}T_{oc,v}^{-1}\); its logarithm
is the last line of \eqref{iv:k85:eq:origin-differences}.
The native forward arrow on a logarithmic ordinary sector is
\(E_{{\rm ord},\theta}=\exp(-2\pi i\theta c)\).
Its full product change includes the inverse terminal marking:
\begin{equation}
 \begin{aligned}
 E_{{\rm b},\theta}
  &=E_{{\rm ord},\theta}P_\theta^{-1}
    =\exp 2\pi i\{\sigma(v)-\sigma(v+\theta)\},\\
 E_{{\rm b},\theta}^{-1}
  &=P_\theta E_{{\rm ord},\theta}^{-1},\\
 E_{{\rm b},1}
  &=q^{-\epsilon}u_{AB}B_K^\epsilon
    =\exp 2\pi i\{\epsilon(K-s\delta)+j_{AB}\delta\}.
 \end{aligned}
 \label{iv:k85:eq:full-cut-square}
\end{equation}
Here \(B_K=\exp(2\pi iK)\) is the entire primitive period.
The ordinary product has the same coordinate at the two endpoints;
the cusp product differs by its period \(-\epsilon K\).
This states both marked endpoint identifications. In characters
the full bounded path is
\begin{equation}
 \begin{aligned}
 (Z,V)\longmapsto\bigl(&U_K^{\epsilon\theta}Z,\,
  u_{AB}^{\theta}(W_K r_0^{2\mu})^{\epsilon\theta}
        e^{2\pi i\epsilon\mu\theta(\theta-1)}V\bigr),
 \quad0\leq\theta\leq1.
 \end{aligned}
 \label{iv:k85:eq:RP.11}
\end{equation}
The inverse uses every reciprocal coefficient at the same
\(q\). A branch change \(s\mapsto s+j\) gives the same
\(-\epsilon j\theta\delta\) difference in the two factors
\(E_{{\rm ord},\theta}\) and \(P_\theta\); it cancels in
their composite. On \(q=Q_0^{2\mu}\) the two raw gauges are
\(-2\epsilon\mu\theta\delta\), with their reciprocals.
Their endpoint is an integral period. This source root
preserves the positive \(r\)-parameter.

Extend these arrows over the parameter-indexed source and target
charts. At \(v_\theta=v+\theta\), the period columns are
\[
 \gamma_\theta=\gamma_0+\mu\theta\delta,\qquad
 K_\theta=K_0+2\mu\theta\delta,\qquad
 L_\theta=K_\theta-s\delta .
\]
Write \(\Pi_\theta\) for the period map.
Its real marked-torus comparison with \(\Pi_{\theta'}\)
is \(\Pi_{\theta'}\Pi_\theta^{-1}\), with inverse
\(\Pi_\theta\Pi_{\theta'}^{-1}\).
On a lift with suspension coefficient \(y_B\), its
native line multiplier is
\(e^{2\pi i\mu(\theta'-\theta)y_B}\).
The change under \(y_B+1\) is precisely the ratio of
the two full suspension multipliers. At the full turn
the integral marking is
\(I+\mu e_\delta e_\gamma^t\), with inverse
\(I-\mu e_\delta e_\gamma^t\).
The following maps descend to these parameter quotients.

Write \(\lambda_\theta=\lambda_0e^{2\pi i\mu\theta}\).
The full period and bounded coefficients are
\[
 B_{K,\theta}(Z,V)
   =(U_KZ,qW_K\lambda_\theta^2V),\qquad
 D_{a,\theta}(Z,V)
   =(U_K^aZ,(W_K\lambda_\theta^2)^aV).
\]
The two expressions for the same bounded path are
\begin{equation}
 E_{{\rm b},\theta}
 =u_{AB}^{\theta}D_{\epsilon\theta,0}
        e^{2\pi i\epsilon\mu\theta(\theta-1)\delta}
 =u_{AB}^{\theta}D_{\epsilon\theta,\theta}
        e^{-2\pi i\epsilon\mu\theta(\theta+1)\delta}.
 \label{iv:k85:eq:moving-period-path}
\end{equation}
This follows from \(L_\theta-L_0=2\mu\theta\delta\);
both quadratic gauges have endpoint one. At each
parameter the source and reciprocal Cox maps are
\[
 \widetilde D_{a,\theta}(Z,A,B)
  =(U_K^aZ,(W_K\lambda_\theta^2)^{-a}A,
            (W_K\lambda_\theta^2/U_K)^aB),\qquad
 \widetilde D_{a,\theta}^{-1}=\widetilde D_{-a,\theta}.
\]
They preserve \(q=ZAB\), both chart transitions, the
physical weights \((-1,+1,0)\), and the fixed set
\(A=B=0\), with the displayed unit multipliers and their moduli.

The full height-cover straightening of
\SeriesRef{night:P3F.31} and its inverse are
\begin{equation}
 \begin{aligned}
 S_\theta(Z,V,\kappa)&=
   (U_K^{-\kappa}Z,(W_K\lambda_\theta^2)^{-\kappa}V,\kappa),\\
 S_\theta^{-1}(Z',V',\kappa)&=
   (U_K^\kappa Z',(W_K\lambda_\theta^2)^\kappa V',\kappa).
 \end{aligned}
 \label{iv:k85:eq:height-straightening}
\end{equation}
They conjugate the full period to
\((Z',V',\kappa)\mapsto(Z',qV',\kappa+1)\).
Choose its deck-invariant height one-form in the
\(K\)-positive direction. In a node height
\(\mu_{\rm ht}=|B|^2-|A|^2\), it has the form
\(-c_{\rm ht}\,d\mu_{\rm ht}\), \(c_{\rm ht}>0\):
the \(K\) contraction decreases \(\log|V|\), whereas
\(\partial\mu_{\rm ht}/\partial\log|V|>0\).
The adjacent height changes are increasing, so these
directions agree. Normalize by the positive integral
\(T_K=\int_p^{B_{K,\theta}p}\omega_K\), and set
\[
 \kappa(p)=\int_{p_0}^p\omega_K/T_K,\qquad
 R_{a,\theta}^K(p)=\kappa^{-1}(\kappa(p)+a),\qquad
 (R_{a,\theta}^K)^{-1}=R_{-a,\theta}^K .
\]
The inverse height function is taken on the fixed
transverse leaf. On the marked regular collar this is
the complete \(K_\theta\)-translation.
On the height cover its time-one map is \(B_{K,\theta}\);
on the orbit quotient its time-one map is the identity.

This height flow is an orbit map. Its source and normal
lift uses a transported target. In a source node chart put
\[
 \pi_0(A,B,Z)=(Z,Q=2AB,\mu_{\rm ht}=|B|^2-|A|^2).
\]
At fixed \(a,\theta\), let \(X_\theta[a]\) have the same
Cox coordinates and physical weights, with quotient map
\[
 \pi_{a,\theta}(A_a,B_a,Z_a)
       =R_{a,\theta}^K\pi_0(A_a,B_a,Z_a).
\]
The coordinate identity
\(\widetilde R_{a,\theta}(A,B,Z)=(A,B,Z)\) in this
target chart and the same identity in reverse satisfy
\(\pi_{a,\theta}\widetilde R_{a,\theta}
 =R_{a,\theta}^K\pi_0\).
Its target fixed orbit is \(R_{a,\theta}^K(F_{\rm fix})\),
represented by \(A_a=B_a=0\).
For the quotient inverse first apply \(R_{-a,\theta}^K\),
then use
\[
 |B|^2=\frac{\sqrt{\mu_{\rm ht}^2+|Q|^2}+\mu_{\rm ht}}2,\qquad
 |A|^2=\frac{\sqrt{\mu_{\rm ht}^2+|Q|^2}-\mu_{\rm ht}}2,
 \qquad AB=Q/2 .
\]
These give one physical-circle orbit, also at its fixed
point. The second Cox transition
\((A_1,B_1,Z_1)=(ZA,ZB,Z^{-1})\) is unchanged in the
transported source atlas, so the maps and inverses agree
through both nodes.

Let \(\mathscr P_\theta\) be the physical principal circle
bundle on the free part of the orbit. Its transported bundle is
\((R_{-a,\theta}^K)^*\mathscr P_\theta\).
Its map is \(p\mapsto(R_{a,\theta}^K\pi_0(p),p)\),
with inverse projection to \(p\).
On its associated line the full maps are
\[
 [p,z]\longmapsto[(R_{a,\theta}^K\pi_0(p),p),z],
 \qquad [(y,p),z]\longmapsto[p,z].
\]
Thus the transported frame has the same scalar; in the dense
chart its nonzero-line coordinate is \(V=ZB\).
For the source tubular embedding
\(\Psi_0:F_{\rm fix}\times D^3\to Y_\theta\), the
target embedding and inverse are
\[
 \Psi_{a,\theta}=R_{a,\theta}^K\Psi_0,\qquad
 \Psi_{a,\theta}^{-1}=\Psi_0^{-1}R_{-a,\theta}^K .
\]
On the complete normal ball its Hopf quotient is
\(\Psi_{a,\theta}(y,\operatorname{Hopf}(A,B))\).
The identity spinor map and its inverse give this full
nonlinear square. The induced normal-bundle frame is
\(E_{a,\theta}=DR_{a,\theta}^KE_0\), inverse
\(E_0^{-1}DR_{-a,\theta}^K\).
The spinor coordinates in that frame are \((A,B)\); its
infinitesimal normal map is the Hopf map followed by the induced
\(DR_{a,\theta}^K\).
All target transitions are the source transitions
composed with \(R_{-a,\theta}^K\).
The same spinor and circle coordinates on the inner
ball and outer \(D^3\times S^1\), in these complete
tubular charts, give the transported cap maps; the
inverse embedding and frame give their inverses.

Put \(Q_\theta^-=
e^{-2\pi i\epsilon\mu\theta(\theta+1)\delta}\).
The source, line and normal comparison on the
cut family is
\begin{equation}
 \begin{aligned}
 \widetilde J_\theta&=
   \widetilde R_{\epsilon\theta,\theta}
       \widetilde D_{-\epsilon\theta,\theta}u_{AB}^{-\theta},\\
 \widetilde J_\theta^{-1}&=
   u_{AB}^{\theta}\widetilde D_{\epsilon\theta,\theta}
       \widetilde R_{\epsilon\theta,\theta}^{-1},\\
 \widetilde J_\theta E_{{\rm b},\theta}
       &=\widetilde R_{\epsilon\theta,\theta}Q_\theta^- .
 \end{aligned}
 \label{iv:k85:eq:height-cut-comparison}
\end{equation}
At the full turn the ordinary product coordinates agree.
In the cusp product the original closing has coordinate
difference
\[
 c+\sigma(v)-\sigma(v+1)=\epsilon K_0.
\]
This proves its complete source-period marking, including
all units. Hence
\[
 J_0=\mathrm{id},\qquad
 J_1=B_{K,1}^\epsilon D_{-\epsilon,1}u_{AB}^{-1}
     =q^\epsilon u_{AB}^{-1}
     =t^{-hn_A}(t-1)^{-mn_B}.
\]
Its reciprocal is the forward ordinary arrow.
On the first cap the full closing is the extending
unit \(C_A=(t-1)^{-mn_B}\); on the second it is
\(C_B=t^{-hn_A}\). The cap-to-ordinary maps satisfy
\[
 J_1H_{i,v+1}=H_{i,v}C_i,\qquad
 J_1^{-1}H_{i,v}=H_{i,v+1}C_i^{-1}.
\]
These follow by inserting
\(H_{A,v+1}=t^{hn_A}H_{A,v}\) and
\(H_{B,v+1}=(t-1)^{mn_B}H_{B,v}\).
They fix the source point and commute with every fixed character.
Thus the moving target closes with these source, line and cap maps.

The normal transport over the interval has total derivative
\[
 \begin{pmatrix}DR_{\epsilon\theta,\theta}^K&
  \frac{d}{d\theta}R_{\epsilon\theta,\theta}^K\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}(DR_{\epsilon\theta,\theta}^K)^{-1}&
 -(DR_{\epsilon\theta,\theta}^K)^{-1}
        \frac{d}{d\theta}R_{\epsilon\theta,\theta}^K\\0&1\end{pmatrix}.
\]
Here \(\frac{d}{d\theta}R_{\epsilon\theta,\theta}^K
=(\partial_\theta+\epsilon\partial_a)R_{a,\theta}^K
|_{a=\epsilon\theta}\). The outgoing normal clutch carries
its Spin endpoint. This construction uses the cut family and its
seam, with the transported fixed locus and normal cap.

At \(h=1,l=0,n_B=d_B=0\), the positive-root data of
\cref{night:P3K.65} are \((n,d)=(-\epsilon,-d_A)\).
The clockwise cap generator is its inverse, and its
ordinary-to-cap map is the same minus-log map.
Both quotient maps are identities on source-line
representatives. The full coordinate convention of
\SeriesRef{night:P3F.27} is
\(\xi_{\rm ord}=z+\Omega_{\rm ord}\),
\(\xi_{\rm ext}=z+\Omega_{\rm ext}\), with
\(\Omega_{\rm ord}=\epsilon sv\delta\),
\(\Omega_{\rm ext}=-\epsilon v\mathcal D
-\epsilon m v(v-1)\delta\).
Adding its fixed ordinary
\(R=\epsilon s\mathcal D/(2m)+\epsilon s^2\delta/(4m)\)
gives exactly \eqref{iv:k85:eq:RP.10} at
the positive-root entry \(-\epsilon\).
The original type-II chart is the identity root with
Cartier ratio \((\tau+1)/\tau\) and its reciprocal.
The reference graph below is the clockwise \(+1\)
construction of \SeriesRef{night:P3F.31}; it has
\(\kappa=g+\theta\) and the genuine \(H\)-disc cap.

\paragraph{The boundary and normal orientations.}\phantomsection
\label{iv:k85:part:orientation}
For point coefficients \((x,y_B)\) in \((u_*,\gamma_B)\),
let \((h_0,\kappa)\) be the coefficients in \((H,K)\).
The maps are
\begin{equation}
 \binom{h_0}{\kappa}=\begin{pmatrix}2&-3\\1&-1\end{pmatrix}
                 \binom{x}{y_B},\qquad
 \binom{x}{y_B}=\begin{pmatrix}-1&3\\-1&2\end{pmatrix}
                 \binom{h_0}{\kappa}.
 \label{iv:k85:eq:RP.12}
\end{equation}
In the full transported product the compression graph
\(\kappa=g(h_0,w)\) moves to \(\kappa=g+\epsilon\theta\).
The bounded units above carry that graph and its normal frames
by their displayed maps and inverse flows. Thus
\begin{equation}
 \binom{h_0}{\theta}=
 \begin{pmatrix}2&-3\epsilon\\\epsilon&-1\end{pmatrix}
 \binom{x}{\beta}+\binom0{-\epsilon g},\qquad
 \det=1,\qquad
 \beta=2\theta-\epsilon(h_0-2g).
 \label{iv:k85:eq:RP.13}
\end{equation}
The inverse matrix is
\(\left(\begin{smallmatrix}-1&3\epsilon\\-\epsilon&2\end{smallmatrix}\right)\).
The source cycle \(w\) is unchanged. The source imaginary
lengths of \(u_*\) and \(H\) have positive leading terms
\(2\Im s\) and \(\Im s\). Their source complex orientations
therefore agree on a common smaller collar. The boundary map
from the complex page to \(E_H\times S^1_\theta\) has degree
\(+1\) for either sign. Orient the compression by
\(\partial W=F_{\rm fix}-E_H\). The trace has
\(\partial X=F_{\rm fix}\times S^1_\theta\).

The positive-fan normal charts are
\[
 (A,B,Z)=(q/V,V/Z,Z),\qquad
 (A',B',Z')=(ZA,ZB,Z^{-1}),\qquad q=ZAB.
\]
Their physical weights are \((-1,+1,0)\). Put
\(y=AB\) and \(b_{\rm ht}=(|B|^2-|A|^2)/2\).
The increasing quotient coordinate is compared with the
contracting \(K\)-height \(\chi_K\), for which
\(\partial\chi_K/\partial b_{\rm ht}<0\).
The common quaternion is
\begin{equation}
 q_H=(1+\mathbf jZ)(A+\mathbf j\overline B)
     =(Z^{-1}+\mathbf j)(A'+\mathbf j\overline{B'}).
 \label{iv:k85:eq:RP.14}
\end{equation}
The physical circle is \(q_H\mapsto q_He^{-i\varphi}\).
At \(Z=0\), its Hopf map is
\(-2b_{\rm ht}\mathbf i+2\Im y\mathbf j-2\Re y\mathbf k\),
of determinant \(-8\) in \((\Re y,\Im y,b_{\rm ht})\).
The circle-first quotient determinant at \((A,B)=(1,0)\)
is \(-1\). These are the normal-orientation maps of
\cref{night:P3K.68}. They give the positive outward Hopf
meridian and its line \(U=\mathcal M^*\).
In \((\Re y,\Im y,-b_{\rm ht})\), the initial comparison
is triangular with positive last entry
\(-\partial\chi_K/\partial b_{\rm ht}\). Contract its
shear and positive diagonal. The signed coordinate in
\eqref{iv:k85:eq:RP.4} applies
\(T_\epsilon=\operatorname{diag}(1,1,\epsilon)\) at both
references. Conjugation uses \(\epsilon T_\epsilon\in SO(3)\),
whose inverse is itself; it preserves the entire normal clutch.

For a unitary multiplier \((Z,V)\mapsto(aZ,b_1V)\), put
\(p=b_1^{-1}\), \(q_1=b_1/a\) and choose along the interval
\(L^2=pq_1\), \(R^2=p/q_1\), \(LR=p\).
Then \(q_H\mapsto Lq_HR\) and the Hopf coordinate is
conjugated by \(L\). The source coordinate is included:
\(aL=\overline L\) gives
\((1+\mathbf jaZ)L=L(1+\mathbf jZ)\).
For complex multipliers the positive moduli are carried by
\begin{equation}
 a_t=(a/|a|)|a|^t,\quad b_t=(b_1/|b_1|)|b_1|^t,\quad
 (Z,A,B)\mapsto(a_tZ,b_t^{-1}A,(b_t/a_t)B),\quad0\leq t\leq1.
 \label{iv:k85:eq:RP.15}
\end{equation}
Every inverse is reciprocal. The map preserves \(q\), both
chart transitions and both normal references. Since \(q=ZAB\)
is quadratic in the normal variables, higher \(q\)-unit terms
have zero normal linear part. The resulting closed rotation
is constant along the fixed sphere and extends over its
three-ball, with the Spin endpoint of that interval lift.

\paragraph{The normal clutch along the binding.}\phantomsection
\label{iv:k85:part:normal}
Use the regular binding coordinate
\(q_b=(T-\tau)(T/\tau)^{-\epsilon h n_A}\), whose derivative
at \(\tau\) is one. Let \(\phi\) denote the polynomial phase
in turns, including the fixed factor needed to identify this
coordinate with the polynomial. Its reciprocal constant
rotation is the inverse coordinate change. From
\eqref{iv:k85:eq:weighted-phases} one obtains
\begin{equation}
 \alpha_b=\frac{\arg q_b}{2\pi}
  =\phi-\mu\beta
  =\phi-2\mu\theta+\epsilon\mu(h_0-2g).
 \label{iv:k85:eq:RP.16}
\end{equation}
This is an equality of circle-valued functions. The last
source term is a circle-valued function on the whole regular torus.

Put \(a=2\pi\alpha_b\), \(\Theta=2\pi\theta\).
In the ambient directions
\((\Re q_b,\Im q_b,\partial_r,r^{-1}\partial_\Theta)\)
the collar tangent is \((\cos a,\sin a,\rho,0)\), \(\rho>0\).
The positive page normal and Cartesian parameter vectors are
\[
 n=(-\sin a,\cos a,0,0),\quad
 X=(0,0,\cos\Theta,-\sin\Theta),\quad
 Y=(0,0,\sin\Theta,\cos\Theta).
\]
Their polar/Cartesian coordinate maps are inverse transpose
rotations. Apply the quotient map
\((v_q,v_r,v_\eta)\mapsto
(v_q-v_r(\cos a,\sin a)/\rho,v_\eta)\).
The resulting matrix and its positive reduction are
\begin{equation}
 \begin{aligned}
 T(a,\Theta,\rho)&=
 \begin{pmatrix}
 -\sin a&-\cos\Theta\cos a/\rho&-\sin\Theta\cos a/\rho\\
 \cos a&-\cos\Theta\sin a/\rho&-\sin\Theta\sin a/\rho\\
 0&-\sin\Theta&\cos\Theta
 \end{pmatrix},&\det T&=\rho^{-1},\\
 G(a,\Theta)&=T(a,\Theta,1)
       =R_z(a+\pi/2)R_x(-\Theta).&&
 \end{aligned}
 \label{iv:k85:eq:RP.17}
\end{equation}
The alternate parameter frame \((-X,-Y)\) has matrix
\(G(a,\Theta)\operatorname{diag}(1,-1,-1)\).
The displayed diagonal matrix and its identical inverse
carry the two ordered frames. The full factorization is
\(T=R_z(a+\pi/2)\operatorname{diag}(1,\rho^{-1},1)R_x(-\Theta)\).

We specify the frame maps on their entire domains. The
compression is a solid torus minus a ball. Transport its
inner quaternion frame across the sphere product. Contract
the two attaching-disc comparisons to their centre values,
join those values by a quaternion path, and extend over its
one-handle. Product collars make these frame maps agree.
For a remaining sphere comparison, lift to \(S^3\), choose
a point outside its smooth two-dimensional image, and use
the resulting stereographic chart. Multiplication by a
radial cutoff extends the chart map across the ball;
inverse stereographic projection gives the extension and
the inverse frame matrices give its inverse.
The handle map
\((z,\varphi)\mapsto(z\cos\varphi,\bar z\sin\varphi,g(z,\varphi))\)
has full rank at its core and both normalization ends:
the height is strictly monotone on the core and at least
one of \(\sin\varphi,\cos\varphi\) is nonzero.

Carry this frame by the full flow from
\eqref{iv:k85:eq:origin-differences}--\eqref{iv:k85:eq:height-straightening}.
Extend its sphere velocity radially into the ball with a
cutoff zero near the centre. The flow and reverse flow
give its complete ball maps. On the page graph the normal
quotient and inverse are
\begin{equation}
 [(v_T+a_0 n,z_0)]\longmapsto(a_0,z_0-df(v_T)),
 \qquad (a_0,z_0)\longmapsto[(a_0n,z_0)].
 \label{iv:k85:eq:graph-frame}
\end{equation}
The graph cutoff is flat at zero and has product collars.
Thus the compression and page frame maps \(E_W,E_P\)
are defined everywhere on \(T_{\rm bind}\times S^1\).
Their comparison is \(C=E_W^{-1}E_P\), with inverse
\(E_P^{-1}E_W\). Every source, root, Cartier and parameter
transition acts on both by the same derivative;
the two quaternion expressions in \eqref{iv:k85:eq:RP.14}
agree on their overlap. Hence this comparison descends
on the whole torus and at every endpoint seam.

Scale the positive collar factor by the global domain operator
\(S_t=R_x(\Theta)\operatorname{diag}(1,\rho^t,1)R_x(-\Theta)\),
whose inverse uses \(-t\). The slope \(\rho\) is bounded
above and below on the compact collar. After this homotopy
use polar reduction \(\operatorname{pol}(A)=A(A^tA)^{-1/2}\).
At \(\theta=0\) it gives a global map
\(R_0:T_{\rm bind}\to SO(3)\), defined by the circle-valued
source phase in \eqref{iv:k85:eq:RP.16}.
Direct multiplication of \eqref{iv:k85:eq:RP.17} yields
\begin{equation}
 g(p,\theta)=R_0(p)G_0(\theta),\qquad
 G_0(\theta)=R_z(-4\pi\mu\theta)R_x(-2\pi\theta).
 \label{iv:k85:eq:RP.18}
\end{equation}
The inverse is \(G_0^{-1}R_0^{-1}\).
Both the positive-factor homotopy and polar homotopy preserve
the original endpoint square. The first rotation has \(2\mu\)
turns and the second has one; the Spin lift ends at \(-1\).
At the other compression end the complete transported frame
extends over \(D^3\times S^1\), keeping this same loop.

Set \(A=R_0^{-1}dR_0\) and \(B=dG_0G_0^{-1}\) on the
closed \(T_{\rm bind}\times S^1\). They have only the two
torus directions and the one parameter direction respectively.
Using \(dA=-A^2\) gives the complete transgression
\begin{equation}
 \operatorname{tr}[(g^{-1}dg)^3]
      =3\operatorname{tr}(A^2B)
      =-3d\operatorname{tr}(AB),\qquad
 \langle p_1(\bar\nu),[\bar X]\rangle=0.
 \label{iv:k85:eq:normal-pairing}
\end{equation}
The equality follows by Stokes on that whole closed
three-manifold, with the just-constructed inner cap and
its same collar connection. The loop's Spin endpoint remains.

\paragraph{The graph meridian and the compression cap.}\phantomsection
\label{iv:k85:part:graph}
First use \(\epsilon=1\) and zero physical characters.
The negative sign and all characters will be carried by
explicit maps below. The source-line subfan has rays
\((j,\lceil j/2\rceil,1)\). In its consecutive charts the
line transitions are division by \(y_j\) for even \(j\)
and multiplication by \(y_j\) for odd \(j\), with reciprocal
inverses. The positive-iterate defects are
\(\lfloor N/2\rfloor\) and \(\lceil N/2\rceil\).
Consequently a point leaving the line complement through a
source zero cannot return on a later positive iterate.
For a common contraction bound \(c<1\), choose \(\mu\)
shell radii with \(cR_\mu<R_1\). They embed disjointly
and carry the complete \(I_2\) source neighbourhoods.

The full suspension on a regular band is
\begin{equation}
 \Phi_s(z,V)=
 \bigl(z-\vartheta(s)q_Q,
       e^{s\Re L+i\vartheta(s)\Im L}V\bigr),\qquad
 \vartheta(s+1)=\vartheta(s)+1,
 \quad\Phi_{s+1}=B_\lambda\Phi_s.
 \label{iv:k85:eq:source-suspension}
\end{equation}
The inverse adds \(\vartheta(s)q_Q\), multiplies by the
reciprocal exponential and reads \(s\) from the log norm.
An increasing shell reparametrization has map and inverse
\begin{equation}
 V\longmapsto c(q)^{F_q(s)-s}V,
 \qquad V'\longmapsto
 c(q)^{F_q^{-1}(s')-s'}V',\qquad F_q(s+1)=F_q(s)+1.
 \label{iv:k85:eq:shell-map}
\end{equation}
They fix the source and base, commute with the full
suspension and physical circle, and act in the displayed line frames.
Apply the maps of \SeriesRef{night:P3F.31} to the
\(\mu\) levels and root sheets constructed above.

Use its based marking, including a vector
\(p w_Z+q_\delta\delta\) in the original source period.
The exact change and inverse are
\begin{equation}
 L=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&-p&1&0\\0&-q_\delta&0&1\end{pmatrix},
 \qquad
 L^{-1}=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&p&1&0\\0&q_\delta&0&1\end{pmatrix}.
 \label{iv:k85:eq:based-marking}
\end{equation}
New point coefficients are \(L^{-1}\) times old. Thus
\(w_*=w-ph_0+3p\kappa\) and
\(\delta_*=\delta-q_\delta h_0+3q_\delta\kappa\).
On the compression cap the source and line maps multiply
\((z_w,V)\) by
\((e^{-2\pi iph_0+6\pi ip\kappa},
e^{-2\pi iq_\delta h_0+6\pi iq_\delta\kappa})\),
with reciprocal inverses extending over \(z_w=0\).
This matrix transports the source cap vector and both
physical characters. The notation
\(u_*,H,K\) in the preceding formulas is this based marking.

Let \(a=j_+^*x\) be the graph meridian class, with
\(x=c_1(U)\). Define \(b_{\rm gr}\) on the capped trace
by \(e_v=2x-\pi^*b_{\rm gr}\).
The graph quotient frame gives \(b_{\rm gr}|_V=2a\).
Its relation with the physical source line is obtained from
the full normal sweep in \SeriesRef{night:P3F.31}.
Use the source-line coefficient \(\eta\) at either node,
and write \(V\) for the native nonzero-line coordinate.
On the common dense open their exact coordinate dictionaries are
\begin{equation}
 \begin{array}{c|ccc|cc}
 &x&y&\eta&Z&V\\ \hline
 \text{even}&Z&q/Z&V/Z&x&x\eta\\
 \text{odd}&Z/q&q^2/Z&V/q&qx&q\eta .
 \end{array}
 \qquad q=xy .
 \label{iv:k85:eq:source-node-charts}
\end{equation}
The last two columns are the inverse monomial maps there;
the full source charts extend \((x,y,\eta)\) through \(xy=0\).
On their nonzero-line parts \(\eta\ne0\), the even normal
substitution is \((A,B,Z)=(y/\eta,\eta,x)\).
Its inverse is \((x,y,\eta)=(Z,AB,B)\), and its core
height is \(|\eta|^2>0\).
Write the source and suspension periods in
the native coordinates as
\[
 h_{\rm src}(Z,V)=(q^2a_{\rm un}Z,qb_{\rm un}V),\qquad
 B_\lambda(Z,V)=(q^{-3}c_{\rm un}Z,\lambda q^{-1}d_0V).
\]
At the odd node the full \(H^{-1}=h_{\rm src}B_\lambda\)
map gives
\begin{equation}
 \begin{aligned}
 (A',B',Z')&=
 \left((\lambda b_{\rm un}d_0\eta)^{-1},
       \frac{\lambda b_{\rm un}d_0}{a_{\rm un}c_{\rm un}}y\eta,
       a_{\rm un}c_{\rm un}x\right),\\
 x&=\frac{Z'}{a_{\rm un}c_{\rm un}},\qquad
 \eta=(\lambda b_{\rm un}d_0A')^{-1},\qquad
 y=\frac{a_{\rm un}c_{\rm un}B'}{\lambda b_{\rm un}d_0\eta}.
 \end{aligned}
 \label{iv:k85:eq:odd-node-map}
\end{equation}
The inverse first reads \(q=Z'A'B'=xy\), so every
unit is evaluated at its original base point.
Indeed \(h_{\rm src}B_\lambda(qx,q\eta)
=(a_{\rm un}c_{\rm un}x,\lambda b_{\rm un}d_0q\eta)\);
substitution in the normal chart \((q/V,V/Z,Z)\)
gives exactly the displayed map. Its core height is
\(-|\lambda b_{\rm un}d_0\eta|^{-2}\).
The regular-band equation remains
\(\rho=-\eta_0\cot\alpha\), \(\sin\alpha>0\),
\(\cos\alpha\leq0\). Its three enlarged boundary arcs
have disjoint gaps. The half-disc retracts onto its inner
semicircle, giving the exact relative-band comparison;
the node centres remain in the complete sweep.

For a transverse thimble the local sweep determinant is
\begin{equation}
 2\pi r c_\varphi\bigl\{
 \cos^2\alpha(P\sin\varphi-Q\cos\varphi)^2+
 \sin^2\alpha(P\sin\varphi+Q\cos\varphi)^2\bigr\}.
 \label{iv:k85:eq:sweep-determinant}
\end{equation}
A small stem-angle perturbation makes the bracket positive.
The compatible core is the even-node arc: on the upper
regular collar the \(\mu\) boundary circles all have
the positive primitive \(w\) orientation; at the node
there is one such disc in each shell. The regular product
inverse sends their boundary difference to
\((\mu-\operatorname{sign}(c_\varphi)\mu)w\) in the
free group \(H_1(E_H;\mathbb Z)\). It vanishes, so
\(c_\varphi>0\). The punctured sweep therefore gives
the full cochain
\begin{equation}
             a=-\ell+\sum_{\text{even nodes}}e_i,
 \label{iv:k85:eq:graph-cochain}
\end{equation}
where \(\ell\) is the physical line cochain in those
oriented thimble frames. Reference-frame changes are the
corresponding integral coboundaries. In particular \(a\)
is zero on both components of every \(I_2\) fibre,
whereas the physical dual has degrees \((+1,-1)\).
These are the component evaluations of the displayed cochain.

The regular base-disc meridian is \(\beta_0=H\).
Its point-coordinate maps and inverses are
\begin{equation}
 (\xi_0,\beta_0)\longmapsto(h_0,\kappa)=(2\xi_0+\beta_0,\xi_0),
 \qquad (\xi_0,\beta_0)=(\kappa,h_0-2\kappa).
 \label{iv:k85:eq:actual-cap-marking}
\end{equation}
Here \(\xi_0\) is the source-circle coordinate, and
\(\beta_0=-y_B=-\beta\) is the positive base-disc
meridian, opposite the boundary of the punctured complex
page. In the original point coefficients the map is
\((x,y_B)=(\xi_0-\beta_0,-\beta_0)\), with inverse
\((\xi_0,\beta_0)=(x-y_B,-y_B)\).
Thus the elliptic cap kills \(H=-u_*-\gamma_B\).
Its kernel in the incoming \((u_*,\gamma_B,w)\) lattice
is generated by \((-1,-1,0)\). The filling with a
\(\gamma_B\)-disc has kernel \((0,1,0)\).
An extension of the identity on that marked boundary
would preserve the kernel and therefore cannot identify
those two fillings.

The compression cap is
\(C_w=D_w^2\times T^2_{H,K}\), and the genuine elliptic
cap is \(C_{\beta_0}=T^2_{u_*,w}\times D^2_{\beta_0}\).
Their torus maps are \eqref{iv:k85:eq:actual-cap-marking},
with \(dh_0\wedge d\kappa=-d\xi_0\wedge d\beta_0\).
The graph class has the nonzero restriction
\begin{equation}
 a|_{\partial V}=\mu[dh_0\wedge d\kappa],\qquad
 b_{\rm gr}|_{C_w}=2\mu[dh_0\wedge d\kappa].
 \label{iv:k85:eq:nonzero-cap-class}
\end{equation}
The integral restriction \(H^2(C_w)\to H^2(\partial C_w)\)
is injective. The value in
\eqref{iv:k85:eq:nonzero-cap-class} follows as well from
the exact covering and rim maps in the next paragraph.

\paragraph{The graph covering.}\phantomsection
\label{iv:k85:part:graph-cover}
For this paragraph keep \(\epsilon=1\) and \(d_A=d_B=0\).
The map of complex bases is
\begin{equation}
 \pi_h:\mathcal C_{m,h}\longrightarrow\mathcal C_{m,1},
       \qquad(\xi,\eta)\longmapsto(\xi^h,\eta).
 \label{iv:k85:eq:page-cover}
\end{equation}
It has degree \(h\), preserves \(T\), and on every unramified
chart its \(h\) inverse branches are the marked \(h\)-th
roots of the first coordinate. It is unramified at all \(I_2\)
fibres and all good \(IV^*\) page fibres. It branches at the
\(m\) original type-II points and the single binding point.
At each type-II point the full source map is
\[
 q=z^h,\qquad x=z^{2l}X,\qquad y=z^{3l}Y ,
\]
with its punctured inverses and common-graph extension
\eqref{iv:k85:eq:cartier-ratios}. That equality identifies
the full line, including each exceptional coefficient.

Use the relative torsor map constructed above, fixing all
chosen \(I_2\) neighbourhoods as well as the binding.
This additional relative choice is available by removing
those discs before the same obstruction calculation:
the type-II monodromy remains, so \(B_{\rm ell}-I\)
still kills the integral coinvariants and the relative
degree-two obstruction is zero. Its Lie-sheaf construction
and inverse then preserve those complete local source-line
maps. On each regular band use the Hom coefficient
and reciprocal. Thus the pullback comparison fixes the
even/odd node frames, their source units and all their
ordered thimble boundaries.

Here are the transitions on that cover. On a source patch
disjoint from the even core, the graph meridian line uses
the reciprocal physical coefficient, by the normal-sphere
quotient of the preceding paragraph. On each even-core
patch it has the extra degree-one normal transition
computed in \eqref{iv:k85:eq:sweep-determinant}.
At an \(I_2\) point \(\pi_h\) has local degree one, so
it pulls back that same transition on each sheet.
The two hemisphere frames are the Hopf frames
of \(q_H\) in \eqref{iv:k85:eq:RP.14}; the local
source map is the identity in \((A,B,Z)\), with the
same full units in \eqref{iv:k85:eq:odd-node-map}.
It therefore carries their entire transition function
and reciprocal, as well as its degree.
At a type-II branch the sweep is disjoint from the
compression core, and the two line transitions are
exactly the common-graph Cartier ratios above.
Their equal exceptional orders give the identity meridian
transition along each exceptional divisor. The identities on overlaps
give an isomorphism of these graph line bundles, with
reciprocal coefficients as inverse. They also cover every
new base handle, since the regular-band transitions are
the pulled-back cocycle on every regular band.
On a common resolution, with projections
\[
 p:\widehat V\longrightarrow V_{m,h},\qquad
 q_h:\widehat V\longrightarrow V_{m,1},
\]
we have therefore proved
\begin{equation}
                   p^*a_{m,h}=q_h^*a_{m,1}.
 \label{iv:k85:eq:graph-cover-class}
\end{equation}
The first map has degree one and the second degree \(h\).

Choose the same full scalar \(\lambda_0\) in both source
models, with \(\rho_0^m=\lambda_0=r_0^\mu\).
The reference \(K\)-period then has exactly the same units:
\(\rho_0^{2m}=r_0^{2\mu}\).
The two bounded angular paths differ by
\(\exp2\pi i(\mu-m)\theta(\theta-1)\delta\).
This is the physical-circle action, with reciprocal
inverse and endpoint one. It extends over the same Hopf
cap and is the identity on the orbit graph. This gives the interval map in
\eqref{iv:k85:eq:graph-cover-class}, with the positive
\(r\)-parameter and its endpoint seam fixed.

The binding map keeps its analytic unit. Write
\[
 q_{b,h}=(T-\tau)(T/\tau)^{-h n_A},\qquad
 q_{b,1}=(T-\tau)(T/\tau)^{-1}.
\]
Because \(hn_A+mn_B=1\),
\begin{equation}
 \begin{aligned}
 q_{b,1}&=q_{b,h}(T/\tau)^{-mn_B},
 &z_{\beta,1}&=z_{\beta,h}^{\,h}(T/\tau)^{-n_B},\\
 q_{b,h}&=z_{\beta,h}^{\,\mu},
 &q_{b,1}&=z_{\beta,1}^{\,m}.
 \end{aligned}
 \label{iv:k85:eq:binding-cover}
\end{equation}
The roots are chosen on the marked binding chart; all
other branches are its page deck maps. If
\(\alpha_0=\arg(T/\tau)/(2\pi)\), the full boundary
angle map is
\[
 \beta_{0,1}=h\beta_{0,h}-n_B\alpha_0,\qquad
 \xi_{0,1}=\xi_{0,h}.
\]
It is also the map obtained from the weighted phases:
\(y_{B,1}=hy_{B,h}+n_B\alpha_0\).
In the incoming \((x,y_B)\) coordinates it is
\[
 (x,y_B)\longmapsto
 (x+(h-1)y_B+n_B\alpha_0,\ hy_B+n_B\alpha_0).
\]
Its inverse on a chosen sheet subtracts the same
base function and divides the second coordinate by \(h\).
The source coordinate \(\xi_0=x-y_B\) and the source
circle \(w\) are fixed.

The real lift \(\alpha_0\) extends across the binding
disc and tends to zero there. Shrink its protected
collar so that
\(\lvert n_B\partial_{\beta_0}\alpha_0\rvert<h/2\).
Choose a radial cutoff \(\chi_w\), one on the entire
incoming collar of \(D_w^2\) and zero near its centre.
The full cap map is
\begin{equation}
 (z_w,\xi_0,\beta_0)\longmapsto
 \bigl(z_w,\xi_0,
       F_{z_w}(\beta_0)\bigr),\qquad
 F_{z_w}(\beta_0)=h\beta_0-
                 n_B\chi_w(|z_w|)\alpha_0(\beta_0).
 \label{iv:k85:eq:cap-cover}
\end{equation}
Each \(F_{z_w}\) is strictly increasing,
\(F_{z_w}(\beta_0+1)=F_{z_w}(\beta_0)+h\).
Its \(h\) local inverse branches are the unique inverses
on consecutive intervals whose images have length one.
This specifies a smooth positive degree-\(h\) covering
of \(D_w^2\times T^2\), with its complete incoming unit.
At its centre its map in the \((H,K)\) coordinates is
\begin{equation}
 \binom{h_0}{\kappa}\longmapsto
 \begin{pmatrix}h&2-2h\\0&1\end{pmatrix}
 \binom{h_0}{\kappa}.
 \label{iv:k85:eq:cap-cover-matrix}
\end{equation}
It fixes \(u_*=2H+K\), carries \(H\) to \(hH\), and
has determinant \(+h\).

The regular-source collar is carried as well. In the
marked uniformization at its two base values, use
\[
 a\omega_1(T)+b\omega_2(T)\longmapsto
 a\omega_1(T_*)+b\omega_2(T_*).
\]
Its inverse exchanges \(T,T_*\).
Write its complete line deck maps as
\((a,b,V)\mapsto(a+1,b,\chi_1(T)V)\) and
\((a,b,V)\mapsto(a,b+1,\chi_2(T)V)\).
Choose their logarithms on the
protected base disc and put
\(l_i=\log\chi_i(T)-\log\chi_i(T_*)\).
The line map is multiplication by
\(\exp(-a l_1-b l_2)\); its inverse has positive
exponents. The multiplier equations show directly that
the maps descend under both integral periods. They
carry the source constants and the analytic unit in
\eqref{iv:k85:eq:binding-cover}.

There is an explicit cap-line comparison too. Choose
a vertex frame and the edge transports
on the reference torus. Their endpoint phases are
removed by the inverse paths of those same phases.
The quotient of its attaching transition by
the degree-\(2m\) transition has winding zero; its
based logarithm \(f\) exists on the attaching circle.
Multiplication by \(e^{-\chi f}\) on the cell collar,
with reciprocal \(e^{\chi f}\), carries that complete
transition to the following clutch:
\[
 (\xi_0+1,\beta_0,z)\sim
       (\xi_0,\beta_0,e^{4\pi im\beta_0}z)
\]
and the identity clutch in the \(\beta_0\) direction.
The connection \(d+2\pi i(2m\xi_0\,d\beta_0)\)
has Chern class
\(-2m[d\xi_0\wedge d\beta_0]=2m[dh_0\wedge d\kappa]\).
Under \eqref{iv:k85:eq:cap-cover}, its pullback is
identified with the \(2mh\) clutch by multiplication by
\begin{equation}
 \exp\{4\pi im\,\xi_0(h\beta_0-F_{z_w}(\beta_0))\}.
 \label{iv:k85:eq:cap-line-gauge}
\end{equation}
Its reciprocal is the inverse. The \(\xi_0+1\)
transition is exactly the ratio of the two displayed
clutches; its \(\beta_0+1\) transition is one.
This constructs the cap-line map with its connection and inverse. It also proves
\eqref{iv:k85:eq:nonzero-cap-class} from the reference
value once the common rim entry is verified next.

\paragraph{The relative cap entry and the integral square.}\phantomsection
\label{iv:k85:part:graph-square}
Choose a free point \(\varphi_*\) of the compatible even core.
The outer radius can be made to have a strict minimum \(r_*>r_0\)
there, with \(r_\varphi=0\), by a convex interpolation fixed
at both boundaries. The compression projection remains
embedded. Extend its velocity by tubular projection and a
cutoff; its flow and reverse flow carry the whole trace,
normal bundle and outward meridian.
The local compression disc has the form
\[
 D_W:z\longmapsto
 (z\cos\varphi_*,\overline z\sin\varphi_*,c_W(z),r_W(z)).
\]
Its regular incoming product has two source lifts, since
\(u_*=2H+K\) has degree two after quotient by \(K\).
The reciprocal node charts extend them at their two nodes.
Insertion of an \(H\)-circuit in a regular band is the map
\[
 (w,q)\longmapsto\Phi((w,h(q)+N\chi(q)),q),
\]
with inverse the product inverse followed by subtraction
of \(N\chi(q)\). It fixes the incoming parametrized boundary.
Choose the even lift and its integer height so that the
page disc \(D_P\) has the same quotient projection \(P(z)\)
and incoming height as \(D_W\).

Their intervening ball is
\begin{equation}
 \mathcal B(z,t)=
 \bigl(P(z),(1-t)c_P(z)+tc_W(z),
                    (1-t)f_P(z)+tr_W(z)\bigr),\qquad0\leq t\leq1 .
 \label{iv:k85:eq:cap-ball}
\end{equation}
The incoming boundary intervals collapse. Away from the centre
its inverse reads the source quotient coordinates and then the
strictly increasing real radius. At the centre it reads \(tr_*\).
The two node-disc tangents and the radius tangent are independent,
so the rounded map is an embedded ball.

All \(\mu\) page sheets and both source lifts must be checked.
With the fixed binding phase removed, their heights are
\[
 \beta_j=(\eta_0+j)/\mu,\qquad
 \kappa_{j,e}=(h_0-\beta_j)/2+e/2,\qquad
 0\leq j<\mu,\quad e=0,1 .
\]
Equality of two heights would give
\(-(j-j')+\mu(e-e')=0\pmod{2\mu}\), hence \(j=j'\), \(e=e'\).
Exactly one sheet has angle zero at the chosen incoming circle.
It is \(D_P\), at the smaller real radius; the outer trace on
that ray is \(D_W\), at the larger radius. Away from the collar
the page radius is zero, and at the core the interior radius
is less than \(r_*\). Thus the interior of \(\mathcal B\)
misses the entire trace. Its inward normal has nonzero
real-radius component modulo the trace, also at the centre.
The inward push \(S_+\) of \(S=D_W-D_P\) bounds in the
complement, so \(x(S_+)=0\).

The positive imaginary parameter vector, projected modulo
that inward normal, is nonzero on \(D_P\) and off the
centre of \(D_W\). Write \(z=s_1+it_1\) and
\[
 N_1=(\sin\varphi_*,0,-\cos\varphi_*,0),\qquad
 N_2=(0,\sin\varphi_*,0,\cos\varphi_*).
\]
At its sole zero the section's first jet is
\[
 -\frac{K_c}{2\pi r_*c_\varphi}(s_1N_1+t_1N_2),
\]
of positive coordinate Jacobian. The ambient sign is
fixed directly by \(V=e^{c_V+2\pi i\delta}\):
the source complex orientation is the positive order
\((x_R,x_I,y_R,y_I,c_V,\delta)\).
Moving the physical circle first crosses five factors.
Thus the orbit orientation is the negative order
\((x_R,x_I,y_R,y_I,c_V)\), and the product with the
parameter plane is the negative order
\((x_R,x_I,y_R,y_I,c_V,\Re z_0,\Im z_0)\).
In that ambient orientation the normal-first frame
\[
 (-\partial_{\Re z_0},N_1,N_2,-W_{s_1},W_{t_1},W_\varphi,X_\theta)
\]
has oriented determinant
\(-2\pi r_*c_\varphi(\cos^2\varphi_*+\sin^2\varphi_*)^2\).
The other height derivatives cancel in that determinant,
and \(r_\varphi=0\) removes their first-order radius term.
Since \(c_\varphi>0\), the normal Euler index is \(-1\).
From \(e_v=2x-\pi^*b_{\rm gr}\) we obtain
\(b_{\rm gr}(D_W-D_P)=1\).

The two component normal disc bundles of the selected
\(I_2\) neighbourhood have Euler number \(-2\) and overlap
in two four-balls. Its Mayer--Vietoris map therefore gives
\[
 H_2(U_{I_2};\mathbb Z)=
       \mathbb Z[C_0]\oplus\mathbb Z[C_1].
\]
The regular collar retracts onto its endpoint. Both graph
component values are zero, so replacing \(D_P\) by the
marked even thimble preserves its graph pairing.
The compression disc and the product cap disc lie in the
angle-zero \(D_w^2\times S_H^1\), whose second homology
is zero, with the same product inverse. Their difference
therefore bounds. The full based multiplier of the \(w\)
coordinate and its reciprocal preserve this slice.
In the raw orientation \(e_1=-w\), both disc orientations
reverse. Hence the raw cap-minus-even-thimble value is
\begin{equation}
                   b_{\rm cap}=-1 .
 \label{iv:k85:eq:cap-entry}
\end{equation}
The same selected even thimble has coefficient zero in
the reference graph and in its chosen degree-one lift.

The covering comparison closes integrally as follows.
On the page, \(b_{\rm gr}=2a\), so
\eqref{iv:k85:eq:graph-cover-class} carries the class.
On the cap, \eqref{iv:k85:eq:cap-line-gauge} is its complete
line isomorphism, and restriction of \(H^2(C_w)\) to its
boundary is injective. A residual gluing difference would
be the Mayer--Vietoris image of an integral
\(H^1(T^3)\) character. The \(H\) and \(K\) characters
extend over \(C_w\). The sole remaining \(w\) coefficient
is evaluated by the cap-minus-even-thimble chain; the
just-proved value \(-1\) agrees on both sides, so this
coefficient is zero. Thus the resolved and capped maps
satisfy
\begin{equation}
 \widehat p^{\,*}b_{m,h}=\widehat\pi_h^{\,*}b_{m,1},
 \qquad \deg\widehat p=1,\quad\deg\widehat\pi_h=h.
 \label{iv:k85:eq:capped-graph-cover}
\end{equation}
The cap map is \eqref{iv:k85:eq:cap-cover}, its collar is
the complete regular-source and line map already given,
and the interior maps are the common resolutions.
These specify the closed maps used in this equality.

Compute the reference integral dual from its marked cochain. Each twelve-node block has columns
\[
 (e_2,e_1,e_2,e_2,-e_1-e_2,e_2,-e_1-e_2,-e_1-e_2,
                         e_1,-e_1-e_2,e_1,e_1)
\]
and graph coefficients
\[
 a=(0,0,0,0,1,0,1,1,0,1,0,0).
\]
These are the full thimble and normal-sweep coefficients
of \SeriesRef{night:P3F.31}, also displayed in
\cref{night:P3K.65}. Append \(e_1\), of product framing
zero, for the cap. Let \(V\) be the period matrix and
let the integral ordered matrix \(U_{\rm ord}\) have
nodal diagonal \(-1\), cap diagonal zero,
\((U_{\rm ord})_{ij}=\det(v_i,v_j)\) for \(i<j\),
and zero below. Then
\[
 U_{\rm ord}-U_{\rm ord}^{\,t}=V^t
       \begin{pmatrix}0&1\\-1&0\end{pmatrix}V.
\]
The ordered annulus \((v_i,\partial_\theta)\), crossed
with the inward core \((v_j,-\partial_r)\), has determinant
\(-\det(v_i,v_j)\) in the order
\((e_1,e_2,\partial_r,\partial_\theta)\).
Thus the closed-chain pairing is
\(Q(x,y)=x^tU_{\rm ord}y\) on \(\ker V\).
The first two columns split \(V\) integrally.
The cap adds its product two-handle, two three-handles
and one four-handle. The three-handles kill the fibre
and the rim
\[
 R=(-1,1,0,0)\ \text{repeated \(3k\) times},\qquad
 R_{\rm cap}=0 .
\]
The boundary tori are \(wH\) and \(wK=wu_*-2wH\);
their change to the fibre and this rim is unimodular.
The rim has a coefficient \(-1\) in the integral kernel
basis \(e_j-v_{j,2}e_0-v_{j,1}e_1\), so the quotient
is free. The class \(b_{\rm gr}\) evaluates to zero on
the killed fibre and rim.

The cochain \(b\) is \(2a\) on the \(12k\) nodal handles
and \(-1\) on the cap. For \(j=0,\ldots,k-1\), put
\begin{equation}
 \begin{aligned}
 x_{{\rm PD},j}={}&(-6j,6j-1,-1,-1,-6j-2,6j+1,-1,-1,\\
                  &\hspace{15mm}-6j-4,6j+3,-1,-1),\\
 x_{{\rm PD},{\rm cap}}={}&6k .
 \end{aligned}
 \label{iv:k85:eq:reference-dual}
\end{equation}
A block has period sum \(-6e_1\) and cochain pairing
\(-2\). If \(L_i=\sum_{j<i}x_{{\rm PD},j}v_j\),
the twelve entries give, one by one,
\[
 -x_{{\rm PD},i}-\det(v_i,L_i)
       =b_i+(1,0)v_i .
\]
At the cap \(L_{12k}=-6ke_1\), and its equation is
zero on both sides. Therefore
\[
 Vx_{\rm PD}=0,\qquad
 U_{\rm ord}^{\,t}x_{\rm PD}=b+V^t(1,0)^t .
\]
This is an integral dual on the full kernel and descends
through the killed fibre and rim. Its pairing is
\(-2k-6k=-8k\).
Finally \eqref{iv:k85:eq:capped-graph-cover} gives
\begin{equation}
 \langle b_{\rm gr}^2,[\overline X_{m,h}]\rangle
        =h\,\langle b_{m,1}^2,[\overline X_{m,1}]\rangle
        =-8kh .
 \label{iv:k85:eq:graph-square}
\end{equation}

\paragraph{The marked caps and the finite characters.}\phantomsection
\label{iv:k85:part:caps}
The tangent comparison uses the genuine elliptic cap,
with \(\beta_0=H\), and the compression cap, with
\(u_*=2H+K\). In the coordinates
\eqref{iv:k85:eq:actual-cap-marking} they are
\[
 C_w=D_w^2\times S^1_{\xi_0}\times S^1_{\beta_0},
 \qquad
 C_{\beta_0}=S^1_w\times S^1_{\xi_0}\times D_{\beta_0}^2.
\]
Their difference is \(S^1_{\xi_0}\times S^3\) with the
following complete maps on the two solid tori:
\[
 (z_w,e^{2\pi i\beta_0})\longmapsto
       \frac{(z_w,e^{2\pi i\beta_0})}{\sqrt{1+|z_w|^2}},
 \qquad
 (e^{2\pi iw},z_{\beta_0})\longmapsto
       \frac{(e^{2\pi iw},z_{\beta_0})}{\sqrt{1+|z_{\beta_0}|^2}}.
\]
On their images the inverse divides by the modulus of
the nonzero second, respectively first, coordinate.
They agree on the common unit torus, and the usual
product-collar rounding preserves that boundary map.
The regular-source point and line maps used in
\eqref{iv:k85:eq:cap-cover} give its complete incoming
identification, with their reciprocals.
Both caps have zero signature. Signature additivity and
\eqref{iv:k85:eq:RP.8} therefore give
\begin{equation}
 \sigma(\overline X_{m,h})=-8\chi,\qquad
 \langle p_1(T\overline X_{m,h}),[\overline X_{m,h}]\rangle
                  =-24\chi .
 \label{iv:k85:eq:tangent-pairing}
\end{equation}
The graph line on \(C_w\) has the class
\eqref{iv:k85:eq:nonzero-cap-class}.

For the two fixed characters the local overlaps
are \(V_{\rm out}=z_i^{d_i}V_{\rm in}\).
After quotient by the physical circle the displacement
\(d_i\delta/r_i\) disappears, so the identity on the
remaining cap coordinates, including \(z_i=0\), is the
cap map to zero character. On its attaching annulus put
\(c_V=\log|V|\), and choose \(\chi_i=1\) on the entire
attachment and zero at its outer edge. The full exterior
map and inverse are
\begin{equation}
 (p,c_V)\longmapsto
       (p,c_V-d_i\chi_i(p)\log|z_i(p)|),\qquad
 (p,c_V)\longmapsto
       (p,c_V+d_i\chi_i(p)\log|z_i(p)|).
 \label{iv:k85:eq:character-map}
\end{equation}
Their common-overlap equality is exactly
\(c_{\rm out}=c_{\rm in}+d_i\log|z_i|\).
The supports of the two maps are disjoint.
The function \(\log|z_i|=\log|q_i|/r_i\) is single-valued
there. The derivative is triangular with diagonal one
and preserves the normal \(-\partial_{c_V}\).
The maps commute with the suspension and the
parameter closing, and are the identity near the cusp,
binding, compression and fixed sphere.
Transport the page norm by them. They carry the graph,
its meridian and its oriented normal bundle exactly.
Any other admissible norm differs by \(e^f\); the
interpolation \(e^{tf}\), with reciprocal inverse,
is the corresponding source-preserving radial isotopy.
On the compact source its contraction inequalities
remain strict on a common smaller parameter range.

The corresponding line maps carry the angular characters. At each finite root write
\(z_i=\upsilon_i(\zeta_i)\zeta_i\), with the analytic
nonzero unit from the cap coordinate. The coefficient maps on the two charts are
\[
 V_{0,\rm out}=\zeta_i^{-d_i}V_{d,\rm out},\qquad
 V_{0,\rm in}=\upsilon_i(\zeta_i)^{d_i}V_{d,\rm in}.
\]
The identity \(\zeta_i^{-d_i}z_i^{d_i}=\upsilon_i^{d_i}\)
and the reciprocal factors prove their overlap and
inverse. The compact page lines differ by the pullback
of the base divisor with multiplicities \(d_A\) at
the \(h\) first-cap points and \(d_B\) at the \(m\)
second-cap points. Its degree is
\(\Sigma_\delta=hd_A+md_B\); its square and its
pairing with the fibre-degree-zero \(N\) vanish.
On the base page choose a retracting graph, a frame at
each vertex, and parallel transport along each edge.
If an edge's endpoint coefficient is \(e^{i\vartheta_e}\),
multiply that transport at edge parameter \(t\) by
\(e^{-it\vartheta_e}\). The endpoint frames then agree.
Extending over the thickening by the same normal
transport gives a nowhere-zero smooth coefficient,
with its reciprocal as inverse. This constructs the
base-line comparison also when the base has positive genus.
Its binding character is
\[
       e^{2\pi i\Sigma_\delta\beta_0}
       =e^{2\pi i\Sigma_\delta(h_0-2\kappa)}.
\]
The same formula, independent of \(z_w\), extends across
\(C_w\). Thus its full boundary gauge is carried by a
cap gauge. In particular every \(d_A,d_B\)
preserves the graph square, tangent pairing and
normal pairing just computed.

\paragraph{The opposite norm and the physical pair.}\phantomsection
\label{iv:k85:part:physical}
Carry the construction to \(\epsilon=-1\) as follows.
On the original source put \(f_{\rm inv}=x-t^2\).
Substitution in the cubic gives
\[
 \operatorname{div}(f_{\rm inv})=G+(-G)-2O,\qquad
 f_{\rm inv}(-p)=f_{\rm inv}(p).
\]
In the rational section frame of \(\mathcal M\), the
source-line map is
\[
 (p,a s_D(p))\longmapsto
       \bigl(-p,(a f_{\rm inv}(p))^{-1}s_D(-p)\bigr).
\]
It is its own inverse. The divisor identity proves
extension in the section frames at \(G,-G,O\).
At a reduced-II root the complete extension is the
origin-fixed map of \eqref{iv:k84:eq:reduced-inversion}.
In its local frame its unit is
\[
 \varphi(\tau',z)=
   \frac{\tau'^2}{\tau'^2-z^{2l}}
        \{z^{2l}X-(1+z^h)^2\}.
\]
The two section factors cancel, making this an extending
even unit with \(\varphi(0,0)=-1\).
The coefficient is the reciprocal \((\varphi V)^{-1}\),
multiplied by the origin rigidification
\(\varphi(0,z)v_i^2\). Its reciprocal map is the
inverse on the same origin. At the good root it
is the origin-fixed \(-I\). Thus it carries both
full vectors and characters to their negatives and
intertwines the annular maps and their inverses.

For the cusp origin \(f_i(q)=q^{v_i}u_i(q)\), the full
toric map and inverse are the same involution
\[
 J_f(q,Z,V)=\bigl(q,f_1(q)^2/Z,f_2(q)^2/V\bigr).
\]
Its lattice map is
\((i,j,1)\mapsto(2v_1-i,2v_2-j,1)\).
For a source cone matrix \(C\) and this integral matrix
\(T_J\), the target matrix is \(T_JC\), and
\((T_JC)^{-1}T_J=C^{-1}\).
Every target monomial is therefore the corresponding
source monomial times the integral powers determined by that matrix
of \(u_1^2,u_2^2\); their reciprocals give the inverse
on the full chart. In a positive diagonal square the
map \(p\mapsto2v_0-p\) sends the triangle
\(\{a,a+e_1,a+e_1+e_2\}\) to
\(\{b,b+e_2,b+e_1+e_2\}\), where
\(b=2v_0-a-e_1-e_2\), and conversely.
It thus carries the prescribed positive fan.
Direct substitution gives \(J_fD_\alpha J_f=D_\alpha^{-1}\)
for every full source-line multiplier, including
\(B_\lambda\). The quotient groups generated by
\(B_\lambda\) and its inverse agree.
The source parameter \(r\) is fixed, and the
ordinary endpoint multiplier goes to its reciprocal.
These equations prove the complete family and cap map
to the negative data.

Its derivative on a regular real four-torus is \(-I_4\),
of determinant \(+1\), and it fixes the complex base.
The six-dimensional source map preserves orientation.
It reverses the physical circle and hence the orbit
orientation. The complex page orientation is preserved,
the normal three-plane orientation reverses, and the
normal-sphere map has degree \(-1\). The meridian line
is dualized. Pulling back \(e_v=2x-\pi^*b_{\rm gr}\)
therefore gives \(b_{\rm gr}\mapsto-b_{\rm gr}\).
Its square and both Pontryagin pairings are preserved.
In the six-dimensional normal sphere bundle, the
orientation and meridian class both reverse, so each
odd characteristic integral is preserved as well.
These maps carry both angular arrows throughout the signed scope.

To compute the characteristic pair, use the following orientation
and line identifications. The fixed edge is one \(S^2\),
with the normal quotient charts already displayed.
\Cref{night:P3K.84} gives \(X\cong S^6\), and the
circle is free on every other point, including both caps.
For \(E=X\setminus S^2\), general position and Alexander
duality give \(\pi_1(E)=0\) and the homology of \(S^3\).
The circle quotient has the homology of \(S^2\) and is
simply connected by its Gysin and homotopy sequences,
using the degree-one normal Hopf meridian.
Gluing the fixed normal \(S^2\times D^3\), the two
degree-two boundary maps have the same matrix
\(\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)\)
as in \SeriesRef{night:P3F.31}, of determinant \(-1\).
The maps are the normal meridian and the fixed section.
Mayer--Vietoris and van Kampen give the orbit five-sphere.
This supplies the global spin and normal framing used
in the trace; its fixed normal transition is the full
quaternionic transition in \eqref{iv:k85:eq:RP.14}.

On \(B=S(\bar\nu)\to\overline X_{m,h}\), let \(x=c_1(U)\)
have integral \(+1\) on the oriented normal sphere.
The vertical Euler identity, stable tangent map and
fibre integration are
\begin{equation}
 \begin{gathered}
 e_v=2x-\pi^*b_{\rm gr},\qquad
 e_v^2=\pi^*p_1(\bar\nu),\qquad \pi_*x=1,\\
 \pi_*x^2=b_{\rm gr},\qquad
 \pi_*x^3=\frac{p_1(\bar\nu)+3b_{\rm gr}^2}{4},\\
 p_1(TB)=\pi^*\{p_1(T\overline X_{m,h})+p_1(\bar\nu)\}.
 \end{gathered}
 \label{iv:k85:eq:sphere-bundle-maps}
\end{equation}
Existence and uniqueness of \(b_{\rm gr}\) follow from
the integral sphere-bundle sequence; \(\pi^*\) is
injective since \(\pi_*(x\,\pi^*u)=u\).
We prove the integral fibre identities on this whole base.
Give the oriented normal sphere its round complex structure
\(J_p(v)=p\times v\). Choose a Hermitian connection on
\(U\) and take its vertical \((0,1)\) part. On a complex
curve it is integrable. Each fibre line has degree one,
so its two-chart description is \(\mathcal O(1)\):
its sections are the linear homogeneous polynomials,
and its first cohomology is zero.
Consequently the fibrewise section spaces form a smooth
rank-two complex bundle
\[
E_b=H^0(S(\bar\nu_b),U_b).
\]
For completeness, locally the zero eigenspace of the
fibrewise \(\bar\partial^*\bar\partial\) has constant
dimension two. A small contour around zero in its resolvent
defines a smooth projection onto that space. Its ranges
give the stated local bundle charts and their overlaps.

Evaluation is a surjection \(\pi^*E\to U\). It defines
the fibrewise quotient-projective map
\[
\Phi:B\longrightarrow\mathbb P_{\rm quot}(E),\qquad
p\longmapsto[E_{\pi(p)}\longrightarrow U_p,\ s\mapsto s(p)].
\]
In a local section basis \(s_0,s_1\) it has coordinates
\([s_0(p):s_1(p)]\). Its inverse sends \([a:b]\) to
the unique zero of \(b s_0-a s_1\). A nonzero section
of this degree-one line has one simple zero, so these
are smooth reciprocal maps, holomorphic and orientation
preserving on every fibre. The quotient-line map is
\([s]\mapsto s(p)\); its inverse takes any section
with value the given vector, modulo the evaluation kernel.
On \(s_0(p)\ne0\) it takes \(c s_0(p)\) to \([c s_0]\),
and the \(s_1\) chart gives the same map on their overlap.
Thus \(\Phi\) identifies the tautological quotient with
the complete line \(U\).

These constructions also specify the full transition arrows.
For a sphere/line map \((\varphi,A)\), use the transported
metric and connection. Its induced section map and inverse are
\[
(A_*s)(p')=A_{\varphi^{-1}(p')}s(\varphi^{-1}(p')),
\qquad
(A_*^{-1}s')(p)=A_p^{-1}s'(\varphi(p)).
\]
They preserve the vertical holomorphic structures and obey
\(\operatorname{ev}_{p'}A_*=A_p\operatorname{ev}_p\).
The same equations hold for every full normal, line and
cap transition. They carry \(\Phi\), its inverse and
the quotient-line map on all overlaps.

Let \(S\) be the evaluation kernel. The exact sequence
\(0\to S\to\pi^*E\to U\to0\) gives integrally
\[
x^2-\pi^*c_1(E)x+\pi^*c_2(E)=0.
\]
The derivative of \(\Phi\) identifies the vertical tangent
with \(\operatorname{Hom}(S,U)\), so
\(e_v=2x-\pi^*c_1(E)\). Comparing with its defining
formula and using the integral injectivity of \(\pi^*\)
gives \(c_1(E)=b_{\rm gr}\). The stable normal map is
\[
(v,a)\longmapsto v+ap,\qquad
u\longmapsto(u-\langle u,p\rangle p,\langle u,p\rangle)
\]
between \(T_{{\rm vert},p}B\oplus\mathbb R\) and
\(\bar\nu_{\pi(p)}\). It gives \(e_v^2=\pi^*p_1(\bar\nu)\).
The projective relation now yields
\[
\pi_*x^2=b_{\rm gr},\qquad
\pi_*x^3=b_{\rm gr}^2-c_2(E),\qquad
p_1(\bar\nu)=b_{\rm gr}^2-4c_2(E)
\]
as integral identities, including torsion. These prove
\eqref{iv:k85:eq:sphere-bundle-maps} for every \(m,h\).
All page and cap restrictions of \(b_{\rm gr}\) are
the ones calculated above.

Apply the deletion and cap construction of \cref{night:P3K.7}
to this trace and its line, using the graph and cap classes just
computed. In the convention
\(\Omega_X=d\delta\wedge\Omega_Y\), the boundary of
\(Y\times D^2\) is \(-\Omega_Y\wedge d\theta\).
The inner deleted-tube boundary is the negative normal
sphere bundle. The resulting bordism has boundary
\(-P_f\sqcup(-B)\). Its meridian line extends over
\(D^3\times S^1\times S^2\); the possible boundary
gauge is an \(S^1\) character, and the identical
character extends over that cap. The two boundary
spin structures differ on the same \(S^1\), where
both extend. These are the full line and spin maps.
The physical family is
\(P_f:(z,1)\sim(f(z),0)\), whereas the Jin convention is
\(M_f:(z,0)\sim(f(z),1)\).
The reciprocal time reversal
\[
 [z,t]_{P_f}\longmapsto[z,1-t]_{M_f}
\]
preserves the fibre and its line and reverses the
positive parameter. Thus the two boundary signs and
this parameter map give the Jin pair equal to the
pair on \(B\).

Substituting \eqref{iv:k85:eq:normal-pairing},
\eqref{iv:k85:eq:graph-square} and
\eqref{iv:k85:eq:tangent-pairing} into
\eqref{iv:k85:eq:sphere-bundle-maps} gives
\begin{equation}
 (k_U,\ell_U)
  =\left(\frac{\langle p_1(\bar\nu)+3b_{\rm gr}^2,[\bar X]\rangle}{4},
      \langle p_1(T\bar X)+p_1(\bar\nu),[\bar X]\rangle\right)
  =(-6kh,-24\chi).
 \label{iv:k85:eq:RP.19}
\end{equation}
The physical line map is the exact Hermitian dual
of \eqref{iv:k68:eq:dual-line}:
\[
 D_{\mathcal M}(v)(v)=1,\qquad
 D_{\mathcal M}(cv)=c^{-1}D_{\mathcal M}(v),\qquad
 D_{\mathcal M}^{-1}(\zeta e^*)=\zeta^{-1}e .
\]
The period-one normalization in
\eqref{iv:k68:eq:contact-normalization} makes the
physical line have meridian degree \(-1\).
Its spinor map is \(Q(a,b)=(\overline b,-\overline a)\),
with inverse \(-Q\) and \(Q^2=-1\). The determinant
pairing identifies \(Qv/\|v\|^2\) with \(D_{\mathcal M}(v)\);
its inverse sends \(\varphi\) to
\(\varphi(v)Qv/\|v\|^2\). These formulas commute with
every full \(SU(2)\) transition. They carry both cap maps
and every scalar boundary gauge.
The physical product-piece maps in the
\hyperref[iv:k68:part:physical-transfer]{transfer proof}
of \cref{night:P3K.68} give \(\lambda_{\mathcal M}(F)=-\Sigma_{F^{-1}}\).
For the disc-supported relative map, cancelling the
opposite product collars gives
\(\Sigma_{F^{-1}}=-\Sigma_F\).
Thus the displayed forward map, its inverse closing
and the dual line yield
\begin{equation}
 (k_M,\ell_M)=(6kh,24\chi),\qquad
 A_M=\frac{4k_M-\ell_M}{24}
        =kh-\chi=3kl\pmod{28}.
 \label{iv:k85:eq:RP.20}
\end{equation}
The smallest tuple gives \((42,96)\) and \(3\).
At the explicitly mapped one-cap specialization
\(h=1,l=0\), the same full source, line, cap and
parameter dictionary gives \((2m,8m)\).
Its reference is the capped-graph calculation
of \SeriesRef{night:P3F.31} and
\cref{night:P3K.65,iv:correction:P3K.34}, with the
whole-cut inverse product map proved above.
\end{proof}

\subsection{Normal clutches and source-zero returns}
\label{iv:sec:source-zero-clutches-remainder}

\begin{theorem}[Normal clutches and finite source-zero returns]\hypertarget{tag-02VZ}{}\label{night:P3K.86}
\StatementRecord{night:P3K.86}{proved}{02VZ}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.80}, \SeriesRef{night:P3K.83}}
Consider the fixed-scalar families of \cref{night:P3K.80,night:P3K.83},
\begin{equation}\label{iv:k86:eq:source}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),\qquad
 q=T-(v^2-2v).
\end{equation}
Their good and reduced data are, respectively,
\((a,b,m)=(1,2,4p)\) and \((2,1,4p-1)\), with
\(p\in\mathbb Z_{\geq1}\). Use either norm sign, every finite
character and integral annular cochain of these constructions,
their point-divisor Cartier line, and a fixed nonzero scalar in
their common contracting range. Traverse one positive small
\(v\)-circle in the negative-diagonal Tate fan \(T_0\).

The normal clutch, in the cap frames defined below, is
\begin{equation}\label{iv:k86:eq:clutch-zero}
 \Gamma=w_--w_++c_2(E_{S^4})=0.
\end{equation}
The physical characteristic pairs and native free pairs are
\begin{equation}\label{iv:k86:eq:physical-pairs}
 \begin{array}{c|cc}
 a&(k_M,\ell_M)&\text{native free pair}\\\hline
 1&(1,4)&(1,0)\\
 2&(0,0)&(0,0).
 \end{array}
\end{equation}
In both cases the physical integer \((4k_M-\ell_M)/24\) is zero.
For the two successive native fan words defined by
\begin{equation}\label{iv:k86:eq:fan-generators}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},
\end{equation}
the oriented sphere classes are
\begin{equation}\label{iv:k86:eq:finite-returns}
 \bigl([\Sigma_{Q_0^2}],[\Sigma_{Q_0Q_1}]\bigr)
 =\begin{cases}(6,6),&a=1,\\(9,0),&a=2,
 \end{cases}
 \qquad \text{in }\Theta_7=\mathbb Z/28,
\end{equation}
with the physical generator of \cref{night:P3K.68}.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The fixed surface, source line and two caps.}\phantomsection\label{iv:k86:part:surface}
The \hyperref[iv:proof:K80:horizontal]{horizontal-source charts}
in \cref{night:P3K.80}, also used in \cref{night:P3K.83}, give
\begin{equation}\label{iv:k86:eq:fixed-surface}
 F=\operatorname{Bl}_{(-1,0)}(\mathbb P^1_s\times D_v),\qquad
 X=s^2-1,\qquad Y=s(s^2-1-v).
\end{equation}
Choose \(c(v)=\sqrt{1+v}\), \(c(0)=1\), on a disc of radius
less than one. Put \(x=s-c(v)\), \(y=s+c(v)\), and let
\(D_+,D_-\) be the proper transforms of their zero divisors.
Write \(E_f\) for the exceptional divisor. In the transported
Cartier frame the positive normal spinor is
\begin{equation}\label{iv:k86:eq:spinor}
 E_{\rm spin}=
 [\mathcal M\otimes\mathcal O(D_+)]\oplus
 [\mathcal M\otimes\mathcal O(-D_-)],\qquad
 \mathcal M|_F=\mathcal O(-aE_f).
\end{equation}
For \(a=2\) the map to this tensor frame is multiplication by
\(r(P)=X(P-G)\), with inverse multiplication by \(r(P)^{-1}\).
Here \(F_{21}(P)=(Y(P)+v+(T/(2v))X(P))/X(P)\), regarded
as its rational section with the resolved Cartier extension.
Its source and target factors occur in the suspension square
\begin{equation}\label{iv:k86:eq:degree-two-cartier}
 r(P)=\frac{2vF_{21}(P)}{X(P)},\qquad
 \frac{r(P-G)}{r(P)}\frac{\lambda q}{vF_{21}(P-G)}
       =\frac{2\lambda q}{X(P-G)^2}.
\end{equation}
These are \cref{iv:eq:K80:SZ16,iv:eq:K80:SZ17}, as regular
Cartier morphisms through their displayed source charts.
The reduced root square is \cref{iv:eq:K80:root-square}; the
good root and both intermediate characters are
\cref{iv:eq:K83:GC8,iv:eq:K83:GC9,iv:eq:K83:GC10}.
Thus the normal coefficient maps below include these source,
target and annular factors for both signs and every stated character.

The boundary is \(Y_F=S^2\times S^1\). Its outside cap is
\(C_0=D^3\times S^1\), with the Cox normal product described
below. The comparison cap is \(C=\mathbb P^1\times D^2\),
oriented by \(\partial C=Y_F\); the second complex parameter
chart has orientation \(-C\). Therefore \(F-C\) is the
complex blowup of \(\mathbb P^1\times\mathbb P^1\).
For its two factor classes \(H_f,B_f\),
\begin{equation}\label{iv:k86:eq:intersection}
 H_f^2=B_f^2=0,\qquad H_fB_f=1,\qquad E_f^2=-1,
 \qquad H_fE_f=B_fE_f=0.
\end{equation}
Use the point-divisor frames on \(C\). On \(Y_F\) write
\(e_{{\rm cap},\pm}=g_\pm e_{F,\pm}\) and define
\[
 w_\pm=\frac1{2\pi i}\int_{\{P_*\}\times S^1}g_\pm^{-1}dg_\pm.
\]
The alternate Cartier frames at the two divisor points have
the same point transition on both sides. Their ratios therefore
give global nonzero functions \(g_\pm\) on \(Y_F\), including
the full normal units and cap characters. Their winding is
independent of the regular sphere point \(P_*\).
With this frame direction, a transition of winding one adds
\(+B_f\). The two capped line classes are
\begin{equation}\label{iv:k86:eq:capped-lines}
 l_+=H_f-aE_f+w_+B_f,\qquad
 l_-=-H_f+(1-a)E_f+w_-B_f.
\end{equation}
Writing \(b_E=c_1(E_{\rm spin})\), \(c_E=c_2(E_{\rm spin})\),
their intersections give
\begin{equation}\label{iv:k86:eq:capped-chern}
 \begin{gathered}
 b_E=(1-2a)E_f+(w_++w_-)B_f,\qquad
 \langle b_E^2,[F-C]\rangle=-(1-2a)^2,\\
 \langle c_E,[F-C]\rangle=-a(a-1)+w_--w_+.
 \end{gathered}
\end{equation}
The oriented difference of the caps is
\(S^4=C-C_0\), the rounded boundary of \(D^3\times D^2\).
Its normal bundle is glued by the coefficient maps constructed next.

\paragraph{Normal coefficients and the residue map.}\phantomsection\label{iv:k86:part:residue}
For a local nonzero frame \(e_{\mathcal M}\), the positive
spinor frames and the associated node coefficients are
\begin{equation}\label{iv:k86:eq:normal-coefficients}
 e_+=x^{-1}e_{\mathcal M},\qquad e_-=y e_{\mathcal M},
 \qquad U=-x\overline\alpha,\qquad \xi=y\beta,
 \qquad U\xi=q.
\end{equation}
The negative physical normal is conjugated in passing to
\((\alpha,\beta)\). On a chart where \(\xi=S z_N\), the
coefficient and its inverse are
\(z_N=(y/S)\beta\) and \(\beta=(S/y)z_N\), in their
Cartier frames. Their source and target units are those in
\eqref{iv:k86:eq:degree-two-cartier} and the root squares.

The product has the bundle morphism
\begin{equation}\label{iv:k86:eq:residue}
 \mathcal J=\mathcal O(-D_+-D_-)\longrightarrow K_F,
 \qquad f\longmapsto f\,\frac{ds\wedge dv}{xy}.
\end{equation}
At infinity, \(z_0=1/s\), and in the blowup chart
\(s=x_0-1\), \(v=x_0r_b\), its meromorphic factors are
\begin{equation}\label{iv:k86:eq:residue-charts}
 -\frac{dz_0\wedge dv}{1-(1+v)z_0^2},\qquad
 \frac{dx_0\wedge dr_b}{x_0-2-r_b}.
\end{equation}
Indeed \(xy=x_0(x_0-2-r_b)\) and
\(ds\wedge dv=x_0dx_0\wedge dr_b\); the exceptional factor
cancels in their ratio. These formulas give the polar divisors
and the inverse morphism in each Cartier frame.
In particular the frame \(xy\) maps to \(ds\wedge dv\).

For clarity about the Hermitian coefficient, let
\(h_+=\|e_+\|^2>0\). The complex-linear map from the conjugate
line and its inverse are
\begin{equation}\label{iv:k86:eq:hermitian-coefficient}
 \mathcal H_+(\overline{\alpha e_+})
       =h_+\overline\alpha\,e_+^*,\qquad
 \mathcal H_+^{-1}(\zeta e_+^*)=(\zeta/h_+)\overline{e_+}.
\end{equation}
The reciprocal nonzero-vector map of
\cref{iv:k68:eq:dual-line} is
\[
 D_+(\alpha e_+)=\alpha^{-1}e_+^*
   =\frac{\mathcal H_+(\overline{\alpha e_+})}
                 {\|\alpha e_+\|^2},\qquad \alpha\ne0.
\]
Thus Hermitian normalization by \(h_+^{-1}\), with inverse
\(h_+\), sends \(\overline{e_+}\) to
\(e_+^*=x e_{\mathcal M}^{-1}\). Tensoring with \(e_-\)
gives the frame \(xy\) and coefficient \(\overline\alpha\beta\).
Equation \eqref{iv:k86:eq:normal-coefficients} gives its minus
sign and all of its point and parameter factors.

\paragraph{The marked-point winding.}\phantomsection\label{iv:k86:part:winding}
At the regular point \(s=0\),
\begin{equation}\label{iv:k86:eq:marked-point}
 (X,Y)=(-1,0),\qquad Z=\frac{s-c}{s+c}=-1.
\end{equation}
The section \(G\) has \(s=-1\). Its Tate representative is
\begin{equation}\label{iv:k86:eq:marked-tate}
 P=\frac{-1-c}{-1+c}=-\frac{(1+c)^2}{v}.
\end{equation}
The function \(c\) and the unit \(1+c\) have disc logarithms,
so this representative has winding \(-1\) on the positive
\(v\)-circle. At \(q=Q=0\), the rigidified theta ratio is
\begin{equation}\label{iv:k86:eq:theta-value}
 f_P(-1)=\frac{P+1}{2P}.
\end{equation}
The complete Cartier coefficient of \cref{iv:eq:K80:TL10} is
\begin{equation}\label{iv:k86:eq:theta-cartier}
 \xi=\left(\frac{1-S}{2}\right)^a\frac{V}{f_P^a},
 \qquad S=P/Z.
\end{equation}
At this point \(S=-P\), so \(\xi=P^aV\), equivalently
\(V=P^{-a}\xi\), with reciprocal coefficient map.
For \(a=2\) these are the tensor coefficients after both
\(r\) maps in \eqref{iv:k86:eq:degree-two-cartier}.

In the fixed-star chart \(q=ZAB\), the coefficient maps are
\begin{equation}\label{iv:k86:eq:native-coefficients}
 A=-P^aU,\qquad B=P^{-a}\xi,
 \qquad U=-P^{-a}A,\qquad \xi=P^aB.
\end{equation}
At \(s=0\), \(U=c\overline\alpha\) and \(\xi=c\beta\).
Thus
\begin{equation}\label{iv:k86:eq:marked-spinor}
 \binom{\overline A}{B}
 =D_*\binom\alpha\beta,
 \qquad
 D_*=\begin{pmatrix}-\overline P^{\,a}\overline c&0\\
                    0&cP^{-a}\end{pmatrix}.
\end{equation}
The ratio of the two diagonal coefficients is
\begin{equation}\label{iv:k86:eq:phase-ratio}
                    -|P|^{2a}\frac{\overline c}{c}.
\end{equation}
Its positive magnitude, constant minus sign and disc logarithm
give winding zero. Each displayed coefficient has winding
\(+a\). The frame direction \(e_{\rm cap}=g e_F\) takes
their reciprocals, so the two frame windings remain equal:
\begin{equation}\label{iv:k86:eq:equal-winding}
                         w_--w_+=0.
\end{equation}
The global functions \(g_\pm\) have the same winding on every
regular sphere point because that integer is locally constant
on the connected sphere. A physical scalar multiplies both
positive spinor coefficients, and hence preserves this equality.

\paragraph{The Cox product and the cap coordinate.}\phantomsection\label{iv:k86:part:product}
For homogeneous unit Cox factors define
\begin{equation}\label{iv:k86:eq:cox-product}
 u=a_0+ja_1,\qquad v_N=A+j\overline B,
 \qquad q_H=uv_N,\qquad h=u i u^{-1}.
\end{equation}
The auxiliary phases cancel. Choosing a Hopf representative
\(u\) of \(h\), the inverse is \(v_N=u^{-1}q_H\); changing
that representative gives the same auxiliary orbit. In the
finite \(Z\)-chart the map in right-complex coefficients is
\begin{equation}\label{iv:k86:eq:hopf-matrix}
 \mathcal H_Z=\frac1{\sqrt{1+|Z|^2}}
       \begin{pmatrix}1&-\overline Z\\ Z&1\end{pmatrix},
 \qquad q_H^{\rm coeff}=\mathcal H_Z(A,\overline B)^t.
\end{equation}
The physical action is \(q_H\mapsto q_He^{-i\phi}\).
Therefore the positive cap spinor is
\(\overline{q_H^{\rm coeff}}\), and its complex-linear map
from \((\overline A,B)\) is \(\overline{\mathcal H_Z}\),
with inverse \(\overline{\mathcal H_Z}^{\,-1}\).
This is the \hyperref[iv:k68:part:cartier-cox]{Cartier-to-Cox map}
of \cref{night:P3K.68} with its right-complex coordinate convention.

The base coordinate change extends over the trace-one
positive-semidefinite Hermitian three-ball as
\begin{equation}\label{iv:k86:eq:ball-map}
 \mathcal B_c(\Pi)=\frac{A_c\Pi A_c^*}{\operatorname{tr}(A_c\Pi A_c^*)},
 \qquad A_c=\begin{pmatrix}1&-c\\1&c\end{pmatrix},
 \qquad A_c^{-1}=\frac1{2c}\begin{pmatrix}c&c\\-1&1\end{pmatrix}.
\end{equation}
Its denominator is positive and its inverse is the same
trace-normalized expression with \(A_c^{-1}\). On rank-one
boundary matrices its coordinate is \(Z=(s-c)/(s+c)\), with
inverse \(s=c(1+Z)/(1-Z)\) in projective charts. The cap map
and its inverse are
\[
 (\Pi,q_H,v)\longmapsto(\mathcal B_c(\Pi),q_H,v),\qquad
 (\Pi',q_H,v)\longmapsto(\mathcal B_c^{-1}(\Pi'),q_H,v).
\]
Here the normal product coordinate \(q_H\) is held fixed.
The source base and the normal product have their displayed
separate maps, also at normal radius zero.

The full source and Cartier maps carry their Hermitian
metrics. On a small normal tube, their nonlinear germs are
compared with their normal derivatives by
\[
 R_\varepsilon^{-1}\Phi R_\varepsilon,
 \qquad R_\varepsilon(x,n)=(x,\varepsilon n),
 \qquad 0<\varepsilon\leq1.
\]
The limit is \((\Phi(x,0),D_n\Phi(x,0)n)\); the inverse
uses \(\Phi^{-1}\) in the same formula. On a common smaller
tube, a collar cutoff of this normal isotopy gives the
coefficient comparison used here. The source functions are
carried by composition with these maps. This is the normal
bundle comparison of the
\hyperref[iv:proof:K80:caps]{complete source and cap construction} of \cref{night:P3K.80}.

\paragraph{Extension of the full normal clutch.}\phantomsection\label{iv:k86:part:clutch}
Put \(R_{xy}=\sqrt{|x|^2+|y|^2}\). The source point frames,
the minus in \(U\), and \eqref{iv:k86:eq:hopf-matrix} give
\begin{equation}\label{iv:k86:eq:normal-matrix}
 \mathcal G(x,y)=\frac1{R_{xy}}
       \begin{pmatrix}-\overline y&-x\\-\overline x&y\end{pmatrix},
 \qquad
 \mathcal G^{-1}=\frac1{R_{xy}}
       \begin{pmatrix}-y&-x\\-\overline x&\overline y\end{pmatrix}.
\end{equation}
To compare with the Cartier-to-Cox cap frame, set
\begin{equation}\label{iv:k86:eq:normal-adapter}
 g(x,y)=\frac1{R_{xy}}
       \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix},
 \qquad S_- =\operatorname{diag}(-1,1),
 \qquad \mathcal G=\overline g\,S_-.
\end{equation}
The frame \(e=S_-(\alpha,\beta)^t\) in the
\hyperref[iv:k68:part:cartier-cox]{Cartier-to-Cox formula} of \cref{night:P3K.68} gives
\(q_H^{\rm coeff}=g\overline e\); conjugating gives exactly
\(\mathcal G(\alpha,\beta)^t\). The inverse changes
coefficients by \(S_-\overline g^{-1}\). Thus the constant
minus sign is part of the full coefficient morphism.
Both matrices are unitary, with
\(\det g=1\), \(\det\mathcal G=-1\).
Under the homogeneous point-frame change \((x,y)\mapsto
(\zeta x,\zeta y)\),
\begin{equation}\label{iv:k86:eq:point-overlap}
 \mathcal G(\zeta x,\zeta y)
 =\mathcal G(x,y)
       \operatorname{diag}(\overline\zeta/|\zeta|,
                             \zeta/|\zeta|).
\end{equation}
These are the opposite unit-frame transitions of the two
point-divisor lines. The corresponding reciprocal coefficient
changes make \(\mathcal G\) a bundle map on both sphere charts.
The positive Hermitian rescalings are carried with their
reciprocals throughout.

At the marked point the comparison includes the Hopf step,
which can be written explicitly as
\begin{equation}\label{iv:k86:eq:marked-hopf-square}
 \overline{\mathcal H_{-1}}D_*
  =\mathcal G(-c,c)
       \operatorname{diag}(|c|\overline P^{\,a},|c|P^{-a}).
\end{equation}
Both sides have columns
\(( -\overline P^{\,a}\overline c,
     \overline P^{\,a}\overline c)^t/\sqrt2\) and
\((cP^{-a},cP^{-a})^t/\sqrt2\). This identifies the full
matrix calculation with the diagonal winding calculation.

Let \(d=w_+=w_-\), and write \(v=\rho e^{i\theta}\).
The common degree \(e^{id\theta}\) extends over
\(C_0=D^3\times S^1\) by the same formula. It rotates both
positive spinor planes. Their Spin lifts each have endpoint
\((-1)^d\); the total lift has endpoint \(+1\), so it is
periodic. Divide the two boundary frame ratios by this common
factor. The resulting maps have zero class in
\(H^1(S^2\times S^1;\mathbb Z)\). Choose smooth logarithms
\(\mathfrak l_+,\mathfrak l_-\), with fixed chosen values at a
basepoint of this connected boundary, such that
\[
 \exp(\mathfrak l_\pm)=g_\pm e^{-id\theta}.
\]
The chosen base values determine the logarithm branches.
An explicit extension over \(C\) is obtained on its boundary
collar by \(\chi(r)\mathfrak l_\pm(s,\theta)\), where
\(\chi=1\) near the boundary and \(\chi=0\) on a neighbourhood
of the disc centre. Exponentiation gives their frame maps,
with inverse \(\exp(-\chi(r)\mathfrak l_\pm)\).
The vanishing collar cutoff makes the extension smooth at
the centre and keeps the exact boundary functions.

On the second parameter disc let \(w=\rho e^{-i\theta}\)
on its boundary; its cap orientation is the one specified
above. Then
\begin{equation}\label{iv:k86:eq:comparison-cap}
 c_C(w)=\sqrt{1+\overline w},\qquad
 x_C=s-c_C(w),\qquad y_C=s+c_C(w).
\end{equation}
This has boundary value \(c(v)\) and the same small-disc branch.
If a unit-radius disc is used, replace \(w\) in this formula
by \(\rho w\). Since \(c_C\ne0\), one has
\(\det A_{c_C}=2c_C\ne0\) and \((x_C,y_C)\ne(0,0)\).
Equations \eqref{iv:k86:eq:ball-map} and
\eqref{iv:k86:eq:normal-matrix}, with these coefficients,
therefore extend over both sphere charts and the entire
three-ball product, with their displayed inverses.

Compose these maps with the logarithm frame changes and the
common phase on \(C_0\). Their boundary restrictions are
the original source, Cartier and Cox coefficient maps, with
the point transitions in \eqref{iv:k86:eq:point-overlap}.
They identify the two normal products with a single complex
frame over \(C-C_0\). The associated physical line is the
tautological line under \([e,z]\mapsto ze\), whose inverse
takes the coefficient in the nonzero spinor frame. Hence
\begin{equation}\label{iv:k86:eq:cap-chern-zero}
                         c_2(E_{S^4})=0.
\end{equation}
Together with \eqref{iv:k86:eq:equal-winding}, this proves
\eqref{iv:k86:eq:clutch-zero} for the complete cap maps.

\paragraph{The characteristic pair and physical return.}\phantomsection\label{iv:k86:part:characteristics}
On \(\mathbb P(E_{\rm spin})\) let \(h=c_1(\mathcal O(1))\).
The tautological map just given makes the physical class
\(x_M=-h\), and
\begin{equation}\label{iv:k86:eq:projective-relation}
 h^2+b_Eh+c_E=0,\qquad \pi_*h=1,\qquad
 \pi_*h^2=-b_E,\qquad \pi_*h^3=b_E^2-c_E.
\end{equation}
The relative tangent line is
\(\operatorname{Hom}(\mathcal O(-1),
\pi^*E_{\rm spin}/\mathcal O(-1))\), with first Chern class
\(2h+b_E\). A connection splits the tangent sequence with
the base, so its Pontryagin contribution is
\((2h+b_E)^2=b_E^2-4c_E\). Fibre integration gives
\begin{equation}\label{iv:k86:eq:projective-pair}
 k_B=\langle c_E-b_E^2,[F-C]\rangle,\qquad
 \ell_B=-\langle p_1(F-C)+b_E^2-4c_E,[F-C]\rangle.
\end{equation}
The blowup has signature \(-1\), so
\(\langle p_1(F-C),[F-C]\rangle=-3\). Consequently
\begin{equation}\label{iv:k86:eq:fixed-pair}
 k_B=3a^2-3a+1+w_--w_+,\qquad
 \ell_B=4+4(w_--w_+).
\end{equation}
On the cap difference \(S^4\), the same maps give the pair
\((c_2(E_{S^4}),4c_2(E_{S^4}))\).

The reduced oriented boundary is
\cref{iv:eq:K80:EA47}; its charged faces have physical
pair \((-r^3,-4r)\) for charge \(r\). Thus its two pairings
are
\begin{equation}\label{iv:k86:eq:reduced-boundary}
 (k_M,\ell_M)
 =-(-8,-8)-(7+w_--w_+,4+4(w_--w_+))
   -(c_2,4c_2)+(-1,-4)
 =(-\Gamma,-4\Gamma).
\end{equation}
Here \(c_2=c_2(E_{S^4})\). The good boundary is
\cref{iv:eq:K83:GC32}, with its two charge-one faces and
the upper free face whose physical line has the global
\(L\)-frame of \cref{iv:eq:K83:GC19}. It gives
\begin{equation}\label{iv:k86:eq:good-boundary}
 (k_M,\ell_M)
 =-2(-1,-4)-(1+w_--w_+,4+4(w_--w_+))-(c_2,4c_2)
 =(1-\Gamma,4-4\Gamma).
\end{equation}
Each boundary contains its single whole fixed surface and
the cap comparison just constructed. Substituting
\(\Gamma=0\) proves \eqref{iv:k86:eq:physical-pairs}.

Choose a physical-circle-averaged connection product on the
selected tube in \eqref{iv:k86:eq:cox-product}. Parallel
transport carries its Hopf line and orientation, so the
quotient return fixes the integral generator of \(H^2\).
Its perfect pairing with \(H^3\) then fixes that generator
as well. The Hopf lift on the complement and its identity
extension on the selected tube are the maps in the
\hyperref[iv:k68:part:physical-transfer]{physical transfer} of \cref{night:P3K.68}.
Explicitly, on the plumbing pieces
\(L=D_y^4\times S_{q_H}^3\), \(R=S_y^3\times D_{q_H}^4\),
put \(y'=\rho_y(y)\), where
\(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
The piece maps are
\((u,y')\mapsto(\rho_y(y'),u)\), with inverse
\((y,q_H)\mapsto(q_H,\rho_y(y))\). Their even block
interchange and the reflection give the two pieces \(-R,-L\).
Putting the clutch back in \(L,R\) order inverts its map.
The resulting directed identity is
\begin{equation}\label{iv:k86:eq:physical-transfer}
                \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\end{equation}
The same physical line has native coordinates
\((k_M-6A_M,6A_M)\), with
\(A_M=(4k_M-\ell_M)/24=0\), giving the last column of
\eqref{iv:k86:eq:physical-pairs}.

\paragraph{Complete period and ordinary-product data.}\phantomsection\label{iv:k86:part:periods}
Write \(\mu=1\) in the good branch and \(\mu=0\) in the
reduced branch for the initial native left integer just proved.
We first keep \(\mu\) as a symbol in the integral equations.
The four full period units of \cref{iv:eq:K80:SZ44} have
winding matrix
\begin{equation}\label{iv:k86:eq:winding-matrix}
 W=\begin{pmatrix}1&b\\-a&-2\end{pmatrix},\qquad ab=2,
 \qquad t=\operatorname{tr}W=-1.
\end{equation}
For an integral basis \(P\), the character map uses \(P^{-1}\)
and the period generators use the columns of \(P\). Thus
\begin{equation}\label{iv:k86:eq:full-units}
 U'_{ij}=\prod_{h,k}U_{hk}^{(P^{-1})_{ih}P_{kj}},
 \qquad
 U_{hk}=\prod_{i,j}(U'_{ij})^{P_{hi}(P^{-1})_{jk}}.
\end{equation}
The inverse formula carries every bounded function of the
source and parameter. On the literal double parameter circle,
\(v=v_*e^{2i\theta}\), \(0\leq\theta\leq2\pi\), its
winding matrix is \(B_P=2P^{-1}WP\), of trace \(2t=-2\).
Write each based full multiplier as its indicated phase
times the exponential of its periodic logarithm. Applying
the exponents in \eqref{iv:k86:eq:full-units} to those
logarithms gives the full transformed logarithms and their
inverse, with the same protected parameter collars.

The normal transition and its reference value are
\[
 \begin{aligned}
 D_0&=\operatorname{diag}(U'_{22}/U'_{21},U'_{11}U'_{21}),\\
 D_1&=\operatorname{diag}(U'_{11}/U'_{12},U'_{12}U'_{22}),\\
 D_2&=\operatorname{diag}(U'_{22},U'_{11}),\qquad
 K_i=D_{i,*}^{-1}D_i.
 \end{aligned}
\]
The three first normal exponents and physical weights are
\begin{equation}\label{iv:k86:eq:weights}
 \begin{gathered}
 l=( (B_P)_{22}-(B_P)_{21},
       (B_P)_{11}-(B_P)_{12},(B_P)_{22}),\\
 (x_P,y_P)^t=P^{-1}e_2,\qquad
 w=(x_P,y_P,-x_P-y_P),\qquad
 d=(-x_P-2y_P,-2x_P-y_P,x_P-y_P).
 \end{gathered}
\end{equation}
Their second normal exponents are \(2t-l_i\).
To describe the normal product, choose a smooth radial
function \(\vartheta\), equal to zero near one end and
\(\pi/2\) near the other, and put
\begin{equation}\label{iv:k86:eq:normal-contraction}
 H_d(r,\theta)=
 (\sin\vartheta(r)e^{id\theta}+j\cos\vartheta(r))
 (\sin\vartheta(r)+j\cos\vartheta(r))^{-1},\qquad
 T_i(q_N)=H_tq_NH_{l_i-t}.
\end{equation}
The first factor of the displayed product is a unit quaternion,
so its inverse is its quaternionic conjugate. The normal
map has inverse \(q_N\mapsto H_t^{-1}q_NH_{l_i-t}^{-1}\).
At its outer radial end the two normal exponents are exactly
\(l_i,2t-l_i\). The exponentials of the preceding full-unit
logarithms, with a radial cutoff equal to one on the matching
collar, give the full \(K_i\) contraction. The identity
\(zD_{i,*}K_i=zD_i\) matches its two vertex charts.
Equivariant normal rescaling and its inverse, as in the
product construction of \cref{night:P3K.55}, carry the higher
normal terms on disjoint curve-interior tubes.

The orbit map in these products has left and right axes
\(H_t iH_t^{-1}\) and \(H_{l_i-t}^{-1}iH_{l_i-t}\).
The first has degree \(-t\) and the second degree \(l_i-t\):
at a preimage of \(-i\), differentiation of \(H_d iH_d^{-1}\)
gives \((4\vartheta' k,-d j)\) in the positive outward
basis \((k,j)\). Inverting \(H_d\) reverses the first
derivative. Integrating the angle \(n\phi/2\) on a sphere
axis of degree \(e\) gives degree \(ne\).
The source-base rotation and its conjugate Hopf representative
then give
\begin{equation}\label{iv:k86:eq:trace-degrees}
 I_i=t w_i+d_i(l_i-t)=-w_i+d_i(l_i+1),\qquad
 J_i=t w_i-d_i(l_i-t)=-w_i-d_i(l_i+1).
\end{equation}
Here \(J_i\) is the stable-derivative degree. The two Spin
endpoints at \(\phi=2\pi\) have the same sign
\((-1)^{w_i}\), so their product is one. The endpoint
traces are independent of \(\theta\) and are capped by
\(D^2_\theta\times S^1_\phi\). The integral boundary
identity \(\partial\Delta=-\Delta\partial\), in the
complex meridian and relative dual bases of
\cref{night:P3K.55}, gives
\begin{equation}\label{iv:k86:eq:prisms}
 V(w_i e_i-w_0e_0)=I_i e_i-I_0e_0,\qquad
 w_i\delta_i-w_0\delta_0=J_i-J_0,\qquad i=1,2.
\end{equation}
The doubled-exterior intersection pairing makes \(V\)
symmetric. This applies the displayed contractions with
\(t=-1\) and the full present period matrix.

On a native star the product comparison is
\(q_H\mapsto(\mathcal U H_t\mathcal U^{-1})q_HH_{l_i-t}\),
where \(\mathcal U=(1+jz)/\sqrt{1+|z|^2}\). Its left
degree is \(2t=-2\). To check its orientation directly,
replace the radial argument of \(H_t\) by
\(u+(1-u)r\), \(0\leq u\leq1\), in the same Hopf charts.
At the second pole it stays equal to \(e^{it\theta}\);
at the first pole \(\mathcal U=1\), so the formula is
independent of the collapsed point angle. The endpoint map
is \(\cos(t\theta)+h\sin(t\theta)\). For the outward
sphere area form \(\omega_h\), with \(\int\omega_h=4\pi\),
its normalized quaternion volume integral is
\[
 \frac1{2\pi^2}\int_0^{2\pi}t\sin^2(t\theta)\,d\theta
                 \int_{S^2}\omega_h=2t=-2.
\]
This uses the same Hopf-oriented base times parameter as
\cref{night:P3K.55,night:P3K.64}. The right factor has only radial
and parameter variables and has third degree zero.
The inverse cylinder has endpoint \(L^{-2t}=L^2\), with
the source and normal maps of \cref{night:P3K.64} and the
\hyperref[iv:k70:part:native-ordinary]{native-to-ordinary cylinder}
in \cref{night:P3K.70}. The present left degree \(2t=-2\)
is the value computed above for this source and its full period units.
The double native pair \((2\mu,0)\) therefore gives
ordinary pair \((2\mu+2,0)\). The variation and derivative
are \((-m_{\rm ord}-n_{\rm ord},-m_{\rm ord}+n_{\rm ord})\),
so \(V_{00}=\delta_0=-2-2\mu\).
Substitution at \(P=I\) into \eqref{iv:k86:eq:prisms} gives
\begin{equation}\label{iv:k86:eq:initial-data}
 V=\begin{pmatrix}
 -2-2\mu&4a-6&6-4a\\
 4a-6&2-2a&0\\6-4a&0&-4
 \end{pmatrix},\qquad
 \delta=(-2-2\mu,2-2a,4a-4)^t.
\end{equation}

\paragraph{Ruling maps and the selected reset.}\phantomsection\label{iv:k86:part:rulings}
The two forward character maps and their period bases are
\begin{equation}\label{iv:k86:eq:character-arrows}
 \begin{array}{c|c|c|c}
 &\text{characters}&\text{inverse characters}&\text{periods}\\\hline
 Q_0&(ZV,V)&(Z'/V',V')&(H,H^{-1}B)\\
 Q_1&(Z,ZV)&(Z',V'/Z')&(HB^{-1},B).
 \end{array}
\end{equation}
The unit maps and their inverses are
\eqref{iv:k86:eq:full-units}. In a native chart,
\(z'=z^{-1}\), \(n'_i=zn_i\), and the common matrix is
\begin{equation}\label{iv:k86:eq:ruling-matrix}
 \begin{pmatrix}n_0&n_1\\zn_0&zn_1\end{pmatrix},\qquad
 q=zn_0n_1.
\end{equation}
Its other-ruling charts are
\((n_0/n_1,zn_1,n_1)\) and \((n_1/n_0,zn_0,n_0)\).
On their common complements the inverse of the first is
\((\zeta,u,v_N)\mapsto(u/v_N,\zeta v_N,v_N)\), and
the inverse of the second is
\((\zeta',u',v_N')\mapsto(u'/v_N',v_N',\zeta'v_N')\).
Both forward maps have product \(q\). Their projective
extensions are the two contractions of the common blowup
with exceptional \(\mathbb P^1\times\mathbb P^1\).

For full bounded multipliers \(A,D\), the two lifts are
\begin{equation}\label{iv:k86:eq:cox-lifts}
 \begin{aligned}
 C_0: &(a_0,a_1,c_0,c_1)
       \longmapsto(a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
 C_1: &(a_0,a_1,c_0,c_1)
       \longmapsto(a_0,Da_1,(AD)^{-1}c_0,Ac_1).
 \end{aligned}
\end{equation}
They preserve \(q=a_0a_1c_0c_1\); their inverses replace
\(A,D\) by \(A^{-1},D^{-1}\) at the same invariant source
point. They act on both rulings and their normal germs.
The ordering interchange in \(C_1\) is carried by
\begin{equation}\label{iv:k86:eq:normal-interchange}
 S_\tau=\frac12
 \begin{pmatrix}1+e^{\pi i\tau}&1-e^{\pi i\tau}\\
                 1-e^{\pi i\tau}&1+e^{\pi i\tau}\end{pmatrix},
 \qquad 0\leq\tau\leq1.
\end{equation}
Its constant eigenspaces have eigenvalues \(1,e^{\pi i\tau}\).
Its inverse is \(S_\tau^*\); its real determinant is one,
and it commutes with the scalar overlap \(zI\).
For the normal-bundle arrow induced by each full Cox map,
write \(\Phi(p,n)=(\varphi(p),Y_pn)\), where \(Y_p\) is
its normal derivative along the zero section. The three
native coefficient pairs, with the full units pulled back
to that section, are
\[
 \begin{array}{c|c|c}
  &\varphi(z)&Y_p\\ \hline
 C_0&Az&\operatorname{diag}((AD)^{-1},D)\\
 C_1&Dz&\operatorname{diag}((AD)^{-1},A)\\
 C_2&(AD)^{-1}z&\operatorname{diag}(A,D).
 \end{array}
\]
The inverse uses the reciprocal coefficients at
\(p=\varphi^{-1}(p')\). Transport the Hermitian metric by
\(\langle Y_pn,Y_pm\rangle'_{\varphi(p)}=\langle n,m\rangle_p\).
On the nonzero normal bundle, the exact polar maps are
\[
 \begin{aligned}
 (p,n)&\longmapsto(p,R,e)=(p,\|n\|_p,n/\|n\|_p),\\
 (p,R,e)&\longmapsto(p,Re),\qquad R>0.
 \end{aligned}
\]
Thus \(\Phi\) becomes
\((p,R,e)\mapsto(\varphi(p),R,Y_pe)\), with inverse
\((p',R,e')\mapsto(p,R,Y_p^{-1}e')\).
For a fixed target norm put \(\varpi=\|Y_pe\|_0>0\).
The same arrow is then
\[
 (p,R,e)\longmapsto
       (\varphi(p),R\varpi,Y_pe/\varpi).
\]
Writing \(\widehat\varpi=\|Y_p^{-1}e'\|_p\), its inverse is
\((p',R',e')\mapsto(p,R'\widehat\varpi,Y_p^{-1}e'/\widehat\varpi)\).
Substitution after the forward map gives
\(\widehat\varpi=1/\varpi\), recovering both \(R\) and \(e\).
Substitution in the other order gives \(\varpi=1/\widehat\varpi\),
recovering \(R'\) and \(e'\).
These are the full radius and metric comparisons in the
\hyperref[iv:k70:part:ruling-reset]{normal-bundle and ruling construction} of \cref{night:P3K.70}.
The normal-rescaling flow of \cref{night:P3K.64}, with its
backward-flow inverse, carries the full higher-order collar
arrows to these induced normal arrows and fixes the protected
collars. The unitary path \(S_\tau\) already preserves its
Hermitian norm, so its polar factor \(\varpi\) is one.
Its link and exterior maps, with inverse, are
\begin{equation}\label{iv:k86:eq:link-map}
 (h,q_H)\longmapsto(q_H^{-1}hq_H,q_H),\qquad
 (y,q_H)\longmapsto(q_H^{-1}yq_H,q_H),\qquad
 (y',q_H)\longmapsto(q_Hy'q_H^{-1},q_H).
\end{equation}
After the \hyperref[iv:k23:part:conjugation]{relative conjugation} of \cref{iv:correction:P3K.23},
the \hyperref[iv:k70:part:ruling-reset]{complex-meridian reset}
of the product markings is
\[
 \mathcal R(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3,
 \qquad (y,q_H)\longmapsto(\mathcal R y,\mathcal R q_H).
\]
It is its own inverse and obeys
\(\mathcal R(ab)=\mathcal R(b)\mathcal R(a)\).
Its base and normal determinants are both \(-1\), so their
product preserves orientation and extends over \(D^3\times D^4\).
The link conjugation first sends the relative tuple to
\((-\nu_i,\mu_i+2\nu_i,s_{\rm cen}+\nu_i)\).
The reset exchanges its two free entries and keeps the
central entry, with the physical transfer of \cref{night:P3K.68}.
Their composite is
\begin{equation}\label{iv:k86:eq:native-reset}
 (\mu_i,\nu_i,s_{\rm cen})
    \longmapsto(\mu_i+2\nu_i,-\nu_i,s_{\rm cen}+\nu_i).
\end{equation}
Its inverse has the same displayed formula. The double
ordinary entries at this star are
\begin{equation}\label{iv:k86:eq:double-dictionary}
 c_i=-2-2\mu_i-2\nu_i,\qquad
 e_i=-2-2\mu_i+2\nu_i,
 \qquad
 \nu_i=(e_i-c_i)/4,\qquad
 \mu_i=-(c_i+e_i+4)/4.
\end{equation}
The double is the pullback of the same single native
product and source seam; thus these are equations in its
free integral coordinates. Applying
\eqref{iv:k86:eq:native-reset} on both sides, with the same
ordinary \(L^2\) cylinder, gives
\begin{equation}\label{iv:k86:eq:selected-reset}
 V'_{22}=c_i,\qquad \delta'_2=2c_i-e_i,\qquad
 s'_{\rm cen}=s_{\rm cen}+(e_i-c_i)/4.
\end{equation}
The reciprocal reset returns every entry and the central
coordinate to its starting value.

On the common exterior, the inverse characters in
\eqref{iv:k86:eq:character-arrows} recover the original
source and Cartier coefficients. Their annular maps are
therefore the full root squares already specified. The
selected tube is changed by the two ruling contractions.
The exceptional divisor has degree \(-1\) on either
contracted ruling, so the integral blowup decomposition
adds one primitive free summand in degrees two and four
on both sides. The common complement and van Kampen
preserve the fundamental group, as in the complete
local flop construction of \cref{night:P3F.35}. Starting
with the constructed sphere members therefore gives
sphere members throughout both of the finite paths here.

\paragraph{The two target systems.}\phantomsection\label{iv:k86:part:targets}
For the first \(Q_0\) step the selected entries are
\(c_0=e_0=-2-2\mu\). Its central increment is zero.
The target has weights \((1,1,-2)\), so all three are
nonzero. The complete solution of its prism equations
can be written using \(r_i=1/w_i\) as
\begin{equation}\label{iv:k86:eq:target-solution}
 \begin{gathered}
 V'_{ij}=\frac{I_i}{w_i}\delta_{ij}
                  +\frac{C_*}{w_iw_j},\qquad
 \delta'_i=\frac{J_i+E_*}{w_i},\\
 C_*=w_2^2c_0-w_2I_2,\qquad
 E_*=w_2(2c_0-e_0)-J_2 .
 \end{gathered}
\end{equation}
Indeed the two vectors \(w_je_j-w_0e_0\) span the kernel
of the functional with coefficient vector \((1/w_i)\).
A symmetric matrix annihilating that plane is exactly
\(C_*rr^t\); the displayed diagonal is a particular
solution. The derivative equations leave the analogous
one constant \(E_*\). The two selected entries determine
both constants, so these formulas give the complete
nine-variable solution.

For \(a=1\), substitution of \(B_{Q_0}=2Q_0^{-1}WQ_0\)
and \eqref{iv:k86:eq:trace-degrees} gives
\begin{equation}\label{iv:k86:eq:good-target}
 V'=\begin{pmatrix}
 -8\mu-8&-8\mu-4&4\mu+2\\
 -8\mu-4&-8\mu-8&4\mu+2\\
 4\mu+2&4\mu+2&-2\mu-2
 \end{pmatrix},\qquad
 \delta'=(4\mu+4,4\mu+4,-2\mu-2)^t.
\end{equation}
For \(a=2\) it gives
\begin{equation}\label{iv:k86:eq:reduced-target}
 V'=\begin{pmatrix}
 -8\mu-20&-8\mu-4&4\mu+2\\
 -8\mu-4&-8\mu-2&4\mu+2\\
 4\mu+2&4\mu+2&-2\mu-2
 \end{pmatrix},\qquad
 \delta'=(4\mu+16,4\mu-2,-2\mu-2)^t.
\end{equation}
Both matrices are symmetric and satisfy every equation
in \eqref{iv:k86:eq:prisms} and both selected equations.
Their second \(Q_0\) and \(Q_1\) increments, respectively,
are
\begin{equation}\label{iv:k86:eq:second-increments}
 \bigl((\delta'_0-V'_{00})/4,(\delta'_1-V'_{11})/4\bigr)
 =\begin{cases}(3\mu+3,3\mu+3),&a=1,\\
               (3\mu+9,3\mu),&a=2.
   \end{cases}
\end{equation}
The initial central class is zero by the characteristic
calculation and \eqref{iv:k86:eq:physical-transfer}.
Putting \(\mu=1\) and \(\mu=0\), respectively, proves
\eqref{iv:k86:eq:finite-returns}. The character, full-unit,
ruling, normal and cap maps above define these two finite
words on each of the stated source families.
\end{proof}

\subsection{Fan returns for the two-cap component family}
\label{iv:sec:two-cap-source-zero-fans-remainder}

\begin{theorem}[Fan returns for the two-cap component family]
\hypertarget{tag-02W0}{}\label{night:P3K.87}
\StatementRecord{night:P3K.87}{proved}{02W0}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.70}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.84}, \SeriesRef{night:P3K.85}}
Use the source and Cartier line of \cref{night:P3K.84},
\begin{equation}\label{iv:k87:eq:source}
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad
 G=(t^2,t^2),\qquad \mathcal M=\mathcal O(G-O),\quad Q=3G.
\end{equation}
Put \(m=3k\), \(h=6l+1\), with \(k,l\in\mathbb Z_{>0}\).
Choose integers \(n_A,n_B,d_A,d_B\) satisfying
\(hn_A+mn_B=\epsilon\in\{1,-1\}\), and use the two clockwise
root actions, their complete annular vectors and the common
strict-contraction range of that construction. Set
\[
 \mu=mh,\qquad \chi=k(3l+1),\qquad A_0=3kl=\mu/3-\chi.
\]
For the positive full parameter loop in \(\lambda=r^\mu\),
the vertical fan \(T_n=T(e_1+ne_2,e_2)\), \(n\in\mathbb Z\),
has physical characteristic pair and oriented sphere class
\begin{equation}\label{iv:k87:eq:RIF.1}
 (k_{\mathcal M,n},\ell_{\mathcal M,n})
   =(2\mu-6\mu(n-1)^2,24\chi),\qquad
 [\Phi_{T_n}]=[A_0-\mu(n-1)^2]_{28}.
\end{equation}
The algorithm below computes the return on every
lattice-basis cusp fan. For the tuple
\[
                  (m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0),
\]
the explicit fans in the proof realize all \(28\) classes.
\end{theorem}
\Needspace{12\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The source, root maps and closed cusp piece.}
\phantomsection\label{iv:k87:part:source}
Let \(B_\lambda\) be the contracting suspension and let
\(A_A,A_B\) be the clockwise cap generators. Their parameter
factors and norms are
\[
 A_{A,r}=r^{hn_A}A_{A,0},\qquad
 A_{B,r}=r^{mn_B}A_{B,0},\qquad
 A_{A,r}^{m}=B_\lambda^{n_A},\qquad
 A_{B,r}^{h}=B_\lambda^{n_B}.
\]
Write \(r_A=m,r_B=h\), and let \(\ell_A,\ell_B\) be the full
source and line vectors
\(n_A(e_\gamma-e_u)+d_A\delta_\Lambda\) and
\(n_Be_\gamma+d_B\delta_\Lambda\), in the marked lattice
of \cref{night:P3K.84}.
On a root sector \(q_i=z_i^{r_i}\), the maps of
\eqref{iv:k84:eq:annular-map} are
\begin{equation}\label{iv:k87:eq:root-overlap}
 \mathcal H_{i,r}(\boldsymbol\zeta,z_i)
   =\left(\boldsymbol\zeta+
          \frac{\log z_i}{2\pi i}\Pi_{i,r}\ell_i,z_i\right),
 \qquad
 \mathcal H_{i,r}^{-1}(\boldsymbol\zeta,z_i)
   =\left(\boldsymbol\zeta-
          \frac{\log z_i}{2\pi i}\Pi_{i,r}\ell_i,z_i\right).
\end{equation}
Here \(\boldsymbol\zeta\) is the full complex torus logarithm.
A clockwise root step changes \(\log z_i/(2\pi i)\) by
\(-1/r_i\), cancelling the affine displacement
\(\Pi_{i,r}\ell_i/r_i\). Every physical character is included in
\(\Pi_{i,r}\ell_i\). The Cartier source-line map is
\(\beta^*N=\pi^*\mathcal M\); in a nonvanishing frame its
coefficient and the reciprocal coefficient give the forward
and inverse line arrows.

On the ordinary chart the positive parameter deck and its inverse are
\begin{equation}\label{iv:k87:eq:RIF.2}
 \begin{aligned}
 E_{\rm ord}(t,V)&=(t,f(t)V),&
 f(t)&=t^{hn_A}(t-1)^{mn_B}=q^{-\epsilon}u(q),\\
 q&=1/t,&u(q)&=(1-q)^{mn_B},\\
 E_{\rm ord}^{-1}(t,V)&=(t,f(t)^{-1}V).
 \end{aligned}
\end{equation}
The inverse coordinate substitution is \(t=1/q\).
Increasing \(\log r/(2\pi i)\) by one in
\eqref{iv:k87:eq:root-overlap} multiplies that overlap by
\(q_i^{\mu n_i/r_i}\). Thus
\[
 \mathcal H_{i,r}^{\rm end}E_{{\rm cap},i}
     =E_{\rm ord}\mathcal H_{i,r}^{\rm start},
 \qquad
 E_{{\rm cap},i}^{-1}
   (\mathcal H_{i,r}^{\rm end})^{-1}
     =(\mathcal H_{i,r}^{\rm start})^{-1}E_{\rm ord}^{-1}.
\]
The other base factor in \(f\) is an extending unit at that cap.
These squares therefore retain both complete finite characters
and the annular integers.

The positive-root presentation and this clockwise presentation
are related by
\begin{equation}\label{iv:k87:eq:cap-dictionary}
 (n_A^+,n_B^+,d_A^+,d_B^+,\epsilon^+)
      =(-n_A,-n_B,-d_A,-d_B,-\epsilon),
 \qquad A_i^+=A_i^{-1}.
\end{equation}
The inverse changes the same signs and inverts the generator again.
Both generators act on the same root cover and generate the same
group. Their quotient map is the identity on a point of that cover;
the inverses are the same identity. The logarithmic overlap in the
opposite direction subtracts exactly the vector added in
\eqref{iv:k87:eq:root-overlap}. The Cartier coefficient is inverted,
including its constant character. This dictionary fixes \(r\),
\(\lambda\) and the positive parameter orientation.
In the local notation of the
\hyperref[iv:k76:part:local-pairing]{relative line calculation}
of \cref{night:P3K.76}, the ordinary forward exponent and bounded unit are consequently
\[
                        e=-\epsilon,\qquad u=(1-q)^{mn_B}.
\]

Put \(s_q=\log q/(2\pi i)\) and
\(\tau_r=\log r/(2\pi i)\). The full original period columns are
\begin{equation}\label{iv:k87:eq:period-columns}
 \begin{gathered}
 u_*=(2s_q,s_q)^t+\mathcal U(q),\qquad
 \gamma_B=(-3s_q,-s_q+\mu\tau_r)^t+\mathcal C(q),\\
 H=-u_*-\gamma_B,\qquad K=3u_*+2\gamma_B,\\
 u_*=2H+K,\qquad \gamma_B=-3H-K.
 \end{gathered}
\end{equation}
The integer matrix has determinant one. In the physical characters,
\begin{equation}\label{iv:k87:eq:RIF.3}
 H:(Z,V)\longmapsto(\kappa qZ,\alpha V),\qquad
 K:(Z,V)\longmapsto(gZ,q\eta V),
 \qquad
 \operatorname{wind}(\kappa,g,\alpha,\eta)=(0,0,-\mu,2\mu).
\end{equation}
The zero-winding factors are the full holomorphic \(q\)-units.
Reindex \eqref{iv:k87:eq:RIF.2} by \(K^\epsilon\). The bounded
forward endpoint and its reciprocal are
\[
 E=(g^\epsilon,u\eta^\epsilon),\qquad
 E^{-1}=(g^{-\epsilon},u^{-1}\eta^{-\epsilon}).
\]
Choose an endpoint-flat function \(\vartheta:[0,1]\to[0,1]\),
equal to zero and one on the respective collars, and fixed
logarithms on the parameter cut. The full cut multiplier is
\begin{equation}\label{iv:k87:eq:RIF.4}
 C_\theta=
 \left(\exp[-\epsilon\vartheta(\theta)\log g],
       \exp[\vartheta(\theta)(-\log u-\epsilon\log\eta)]\right),
 \qquad C_1E=C_0=1 .
\end{equation}
All factors are evaluated at the corresponding parameter point.
Periodicity of their exponentials and the flat cut give the same
identity on the paired collars with all derivatives.
If \(C_\theta=(A,D)\), its two vertex maps are
\begin{equation}\label{iv:k87:eq:RIF.5}
 (a,b,c)\longmapsto((AD)^{-1}a,Ab,Dc),\qquad
 (u_1,v_1,w_1)\longmapsto(ADu_1,D^{-1}v_1,A^{-1}w_1).
\end{equation}
Their inverses replace \(A,D\) by their reciprocals at the same
\(q\). Both triple products remain \(q\). They commute with
the physical circle and with every full period translate.
Composing the inverse character map on the common exterior gives
the identity on its source and Cartier line, and hence the two
root squares already displayed.

We specify the comparison with the product coordinates of
\cref{night:P3K.85}. Put
\(\mathcal D=3\mathcal U+2\mathcal C\),
\(j_{AB}=\log u/(2\pi i)\), and use
\begin{equation}\label{iv:k87:eq:product-origins}
 \begin{aligned}
 K&=\mathcal D+(s_q+2\mu\tau_r)\delta_\Lambda,\\
 o&=\frac{\epsilon s_q\mathcal D}{2\mu}
     +\frac{\epsilon s_q^2}{4\mu}\delta_\Lambda
     +\epsilon s_q\tau_r\delta_\Lambda-\tau_r j_{AB}\delta_\Lambda,\\
 \sigma&=-\epsilon\tau_r\mathcal D
         -\epsilon\mu\tau_r(\tau_r-1)\delta_\Lambda
         -\tau_r j_{AB}\delta_\Lambda .
 \end{aligned}
\end{equation}
The ordinary and cusp coordinates are \(\zeta+o\) and
\(\zeta+\sigma\). Their transition is addition of \(\sigma-o\);
its inverse subtracts that same vector. Let
\(c=(\epsilon s_q-j_{AB})\delta_\Lambda\). Direct subtraction gives
\begin{equation}\label{iv:k87:eq:product-cut}
 \begin{aligned}
 o(\tau_r+1)-o(\tau_r)&=c,\\
 \sigma(\tau_r+1)-\sigma(\tau_r)&=c-\epsilon K,\\
 P_\theta&=T_{oc,\tau_r+\theta}T_{oc,\tau_r}^{-1}
   =\exp 2\pi i[-\epsilon\theta K
                    -\epsilon\mu\theta(\theta-1)\delta_\Lambda],\\
 E_{{\rm b},\theta}
   &=\exp(-2\pi i\theta c)P_\theta^{-1}
     =\exp 2\pi i[\sigma(\tau_r)-\sigma(\tau_r+\theta)],\\
 E_{{\rm b},\theta}^{-1}
   &=P_\theta\exp(2\pi i\theta c),\qquad
 E_{{\rm b},1}=q^{-\epsilon}u B_K^\epsilon .
 \end{aligned}
\end{equation}
In characters, writing
\(\eta_\theta=W_K(q)r_0^{2\mu}e^{4\pi i\mu\theta}\), this is
\begin{equation}\label{iv:k87:eq:bounded-path}
 E_{{\rm b},\theta}(Z,V)=
 \left(g^{\epsilon\theta}Z,\,
 u^\theta\eta_0^{\epsilon\theta}
       e^{2\pi i\epsilon\mu\theta(\theta-1)}V\right)
 =
 \left(g^{\epsilon\theta}Z,\,
 u^\theta\eta_\theta^{\epsilon\theta}
       e^{-2\pi i\epsilon\mu\theta(\theta+1)}V\right).
\end{equation}
The inverse uses every reciprocal factor. The two expressions
use respectively the initial and the current period marking;
\(K_\theta-K_0=2\mu\theta\delta_\Lambda\) proves their equality.
The parameter-dependent torus map between these markings is
\(\Pi_{\theta'}\Pi_\theta^{-1}\), with reciprocal inverse.
On the source-line cover its coefficient is
\(e^{2\pi i\mu(\theta'-\theta)y_B}\); the change under
\(y_B\mapsto y_B+1\) is the ratio of the suspension factors.
At a full turn the lattice map is
\(I+\mu e_\delta e_\gamma^t\), with inverse
\(I-\mu e_\delta e_\gamma^t\).

On a linear interior cut the inverse of \eqref{iv:k87:eq:RIF.4}
and \eqref{iv:k87:eq:bounded-path} differ by the physical gauge
\[
 G_\theta=e^{-2\pi i\epsilon\mu\theta(\theta+1)}.
\]
It equals one at both endpoints. On the fixed-star normal
coordinate it is \(q_H\mapsto q_HG_\theta^{-1}\);
on the physical line it is multiplication by \(G_\theta\),
and on the dual line it is multiplication by \(G_\theta^{-1}\).
The reciprocal maps give its inverse. It acts identically on
the Hopf quotient and extends over its line and surgery cap
by these same coefficients. It commutes with every finite
character. The factorization
\[
 G_\theta=
 e^{-2\pi i\epsilon\mu\theta(\theta-1)}
 e^{-4\pi i\epsilon\mu\theta}
\]
keeps the zero-endpoint logarithm and the integer physical
winding separately. The normal right factor depends only on
\(\theta\), so its pullback of the invariant three-form is zero.
The full source, normal and tubular extensions, including
their inverse maps and endpoint square, are the
\hyperref[iv:k85:part:origins]{product-coordinate comparison}
of \cref{night:P3K.85}. Flattening the cuts carries the
displayed gauges and their reciprocal maps on the full collars.

For the double parameter cover, use on lap \(j=0,1\) the
literal pullback product \(C_\theta E^{-j}\), with its parameter
arguments. The lap coordinate and full angular coordinate satisfy
\(\Theta=\pi(j+\theta)\), with inverse
\(\theta=\Theta/\pi-j\). Thus a line factor of winding \(J\)
on one circle has winding \(2J\) on the double.

\paragraph{The relative line on the completed cusp piece.}
\phantomsection\label{iv:k87:part:line}
The positive fan is \(T_1\), through the full cone identities
in \cref{night:P3K.85}. Its fixed-star coordinates are
\begin{equation}\label{iv:k87:eq:fixed-star}
 (Z,A,B)=(Z,q/V,V/Z),\qquad
 (Z',A',B')=(Z^{-1},ZA,ZB),\qquad q=ZAB .
\end{equation}
The physical weights are \((0,-1,+1)\), and the common normal
quaternion is
\[
 q_H=(1+\mathbf j Z)(A+\mathbf j\overline B)
      =(Z^{-1}+\mathbf j)(A'+\mathbf j\overline{B'}).
\]
The physical circle acts on the right by \(e^{-i\phi}\).
The shear has full source and period maps
\begin{equation}\label{iv:k87:eq:shear-periods}
 \begin{gathered}
 Z_n=Z,\qquad V_n=Z^{-n}V,\qquad H_n=HK^n,\qquad K_n=K,\\
 Z=Z_n,\qquad V=Z_n^nV_n,\qquad H=H_nK_n^{-n},\\
 Q_n=\kappa qg^n,\qquad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},
 \qquad g_n=g,\qquad\eta_n=\eta g^{-n}.
 \end{gathered}
\end{equation}
The bottom windings are
\((L,J)=(-\mu,2\mu)\), and become \((L+nJ,J)\).
All zero-winding factors in \eqref{iv:k87:eq:shear-periods}
remain full functions on the protected \(q\)-disc.

Write \(u,v,\gamma,\xi\) for real period coefficients, with
\(\xi\) the physical line angle, distinct from \(d_A,d_B\).
They are defined by the complete complex period equations:
\begin{equation}\label{iv:k87:eq:real-periods}
 \begin{aligned}
 z&=u+\tau_Hv+G_K\gamma,&
 \ell&=\mu_Hv+\xi+\zeta_K\gamma,\\
 z&=\frac{\log Z}{2\pi i},&
 \ell&=\frac{\log V}{2\pi i},\\
 \tau_H&=\frac{\log(\kappa q)}{2\pi i},&
 \mu_H&=\frac{\log\alpha}{2\pi i},\\
 G_K&=\frac{\log g}{2\pi i},&
 \zeta_K&=\frac{\log(q\eta)}{2\pi i}.
 \end{aligned}
\end{equation}
Set
\(\Delta=\Im\tau_H\,\Im\zeta_K-\Im G_K\,\Im\mu_H\).
As \(q\to0\), its leading term is
\((-\log|q|/(2\pi))^2\); all other terms have at most
linear growth with uniformly bounded coefficients on the
compact parameter circle. A common smaller protected disc
therefore has \(\Delta\ne0\). The inverse real-coordinate map is
\begin{equation}\label{iv:k87:eq:real-period-inverse}
 \begin{aligned}
 \binom v\gamma&=
 \frac1\Delta
 \begin{pmatrix}\Im\zeta_K&-\Im G_K\\
                 -\Im\mu_H&\Im\tau_H\end{pmatrix}
 \binom{\Im z}{\Im\ell},\\
 u&=\Re z-\Re\tau_H\,v-\Re G_K\,\gamma,\\
 \xi&=\Re\ell-\Re\mu_H\,v-\Re\zeta_K\,\gamma .
 \end{aligned}
\end{equation}
Multiplication by the original imaginary-part matrix and
then substitution in the real parts give both identity
compositions. These formulas retain the phases and derivatives
of every unit.
The shear and its inverse are
\begin{equation}\label{iv:k87:eq:real-shear}
 \begin{aligned}
 u_n&=u,&v_n&=v,&\gamma_n&=\gamma-nv,&\xi_n&=\xi-nu,\\
 u&=u_n,&v&=v_n,&\gamma&=\gamma_n+nv_n,&\xi&=\xi_n+nu_n .
 \end{aligned}
\end{equation}
The parameter deck on these coefficients is
\((u,\xi)\mapsto(u,\xi-Lv-J\gamma)\).
For \(U=\mathcal M^*\), put \(\alpha_q=\arg q/(2\pi)\).
The full boundary connections and their difference are
\begin{equation}\label{iv:k87:eq:RIF.6}
 \begin{aligned}
 \omega_{L,J}&=d\xi+(\alpha_q+J\theta)d\gamma+L\theta\,dv,\\
 \omega_n&=d\xi_n+(\alpha_q+J\theta)d\gamma_n
                                      +(L+nJ)\theta\,dv,\\
 \beta_n&=\omega_n-\omega_{\rm ext}
                 =-n(du+\alpha_q\,dv),&
 d\beta_n&=-n\,d\alpha_q\wedge dv .
 \end{aligned}
\end{equation}

The \hyperref[iv:k76:part:relative-line]{relative line construction}
of \cref{night:P3K.76} applies to this protected cusp piece by the identity in
\((q,Z,V)\), with \(e=-\epsilon\) and the unit \(u\) in
\eqref{iv:k87:eq:RIF.2}. Its source field in a node
\(xy=q\kappa_s\) is
\(\partial_s+(\partial_s\log\kappa_s)y\partial_y\).
On the outer collar it fixes the real coefficients in
\eqref{iv:k87:eq:real-periods}; their vertical difference
patches by an invariant partition of unity. Its inverse
is the backward flow. The suspension is untwisted by
\(\exp(\gamma\log g_s)\), with reciprocal inverse.
The proper positive-norm coordinate of \cref{night:P3F.9}
carries the two fixed branches to the distinct heights
\(1/2+\varepsilon_*,1/2-\varepsilon_*\). Extending the graph
velocity on its tube and then over the bounding three-ball
gives the source and cap isotopy.

The native normal map on the common open chart is
\[
 (Z,n_0,n_1)\longmapsto(Z,Z^nn_0,Z^{-n}n_1),
 \qquad
 (Z,n'_0,n'_1)\longmapsto(Z,Z^{-n}n'_0,Z^nn'_1).
\]
Its factors cancel the Cartier divisor changes on the two
charts. The positive-spinor map and its negative-spinor
conjugate induce the adjoint normal three-plane map.
They intertwine the physical Hopf circle. Their induced
adjoint map on the normal three-plane gives the normal
sphere-cap map. These are the full normal maps of the
\hyperref[iv:k76:part:shear]{shear comparison} of \cref{night:P3K.76}, transported
through the source and root squares above.

Let \(b,\gamma:\mathcal C\to\mathbb R/\mathbb Z\) be the
graph functions on the completed piece, with boundary values
\(v,\gamma\). Their restrictions to the fixed sphere have real
lifts. A supported real homotopy makes both constant on its
normal tube, so they extend over \(D^3\times S^2\).
On the theta cut this homotopy is the exponential of theta
times the real difference, with reciprocal inverse.
Define \(T_b,T_\gamma\) by the coefficient clutches
\(e^{2\pi ib}\), \(e^{2\pi i\gamma}\). Their real curvatures are
\begin{equation}\label{iv:k87:eq:tensor-lines}
 \Xi=d\theta\wedge db,\qquad\Psi=d\theta\wedge d\gamma,
 \qquad \Xi^2=\Psi^2=\Xi\Psi=0 .
\end{equation}
The meridian, regular \(b\times\gamma\) torus and ordered
theta tori generate the free second homology through the
Thom, Mayer--Vietoris and Wang maps of \cref{night:P3K.72}.
Relative to \(U_{0,1}\), the four line evaluations on
\[
 \text{meridian},\quad b\times\gamma,\quad
 \theta\times b,\quad\theta\times\gamma
\]
are \((0,0,L,J-1)\). The coordinate swap
\((\theta,b)\mapsto(b,\theta)\), with unchanged line coefficient,
has determinant \(-1\), so it changes the third evaluation to
\(-L\); the corresponding statement holds for gamma.
This is the ordered orientation in
\eqref{iv:claim:K72:ordered-wang-evaluation}.

The resulting line arrow, including its boundary trivialization, is
\begin{equation}\label{iv:k87:eq:relative-line}
 U_{L,J}\longrightarrow U_{0,1}\otimes T_b^L\otimes T_\gamma^{J-1},
 \qquad
 U_{0,1}=U_{L,J}\otimes T_b^{-L}\otimes T_\gamma^{1-J}.
\end{equation}
To specify it, the quotient
\(H^1(\mathcal B)/\operatorname{im}H^1(\mathcal C)\) is generated
by the \(q\)-angle. At one parameter value take the actual free
disc \(|Z_*|=1,V=1,v=\gamma=0\). Both tensor lines have constant
frames there, and the prescribed coefficient arrow has zero
\(q\)-winding. The remaining theta, \(b\) and gamma windings
extend. On a good cover of the ratio line, subtract the integral
one-cochain from its logarithmic transition cocycle. For the
remaining frame transitions \(e_j=e^{2\pi ir_{ij}}e_i\), set
\(a_i=\sum_k\rho_k r_{ki}\). Then \(a_j-a_i=r_{ij}\), so
\(e^{-2\pi ia_i}e_i\) is its global frame. Multiplication by
that unit gives the Hom arrow; multiplication by its reciprocal
gives the inverse. Remove the extending boundary windings,
then extend the remaining real boundary logarithm with a collar
cutoff. The inner theta gauge extends over
\(D^3\times S^2\times S^1\).
This gives precisely the boundary primitive in
\eqref{iv:k87:eq:RIF.6} and the cap map.

\paragraph{The local pairing and the characteristic change.}
\phantomsection\label{iv:k87:part:characteristic}
The inverse tensors in \eqref{iv:k87:eq:relative-line} replace
the line factors by \(\alpha_*\) and
\(e^{2\pi i\theta}\eta_*\), leaving their norms and source
factors unchanged on the same quotient piece.
For each zero-winding unit, compare its endpoint values by
\[
             a_s=a_0\exp(s\log(a_1/a_0)),\qquad 0\le s\le1,
\]
with the fixed logarithm. Keep the outer real coefficients
and \(e=-\epsilon\). The full endpoint and cut equations are
\begin{equation}\label{iv:k87:eq:calibration-seam}
 E_s=(g_s^{-e},u_s\eta_s^{-e}),\qquad
 (C_s)_1=(g_s^e,u_s^{-1}\eta_s^e),\qquad
 (C_s)_1E_s=(C_s)_0=1 .
\end{equation}
The node field, graph velocity, Cartier normal map and their
backward inverses just described give the relative comparison
over a common smaller disc. An invariant horizontal lift on
the line agrees with the prescribed outer coefficient and
the Cartier/Hopf lift near the cap. The difference on the
overlap is vertical, so an invariant partition joins them.
Its flow and backward flow give the line isomorphism and its
inverse. The section disc fixes its integral boundary gauge.
The finite cap data are fixed throughout this relative
construction.

At the endpoint, the zero-winding factors are functions of \(q\)
alone. Apply the
\hyperref[iv:k62:part:c2-bordism]{second native-star bordism}
of \cref{night:P3K.62} to this scalar-winding-one line. Its first outer map is the
identity, and its second is
\[
 \text{base }\kappa_*^{-1},\qquad
 \text{normal }\operatorname{diag}(\alpha_*^{-1},
                                      \kappa_*\alpha_*).
\]
Their inverses have reciprocal factors. Both outer maps
are independent of theta; the common inner physical gauge
extends over the joint cap. The fixed-base line and normal
bundle are pulled back from the three-dimensional factor.
Thus their two squared line and Pontryagin pairings vanish.
The individual normal sphere-bundle identities
\[
 4\int x^3=3b^2+p_1(\nu),\qquad
 \int p_1x=p_1(T\overline X)+p_1(\nu)
\]
give zero for both characteristic corrections.
With the equal exterior connections, the shear at \(n=1\)
has cube difference \(3B_{\rm loc}-3\), where
\(B_{\rm loc}=\int_{\mathcal C}F_{0,1}^2\Xi\).
Consequently the
\hyperref[iv:k76:part:local-pairing]{local pairing calculation}
of \cref{night:P3K.76} gives
\begin{equation}\label{iv:k87:eq:local-pairing}
 \int_{\mathcal C}F_{0,1}^2\Xi=1,\qquad
 F_{L,J}=F_{0,1}+L\Xi+(J-1)\Psi,\qquad
 \int_{\mathcal C}F_{L,J}^2\Xi=1 .
\end{equation}
The last equality follows by expanding the square and using
\eqref{iv:k87:eq:tensor-lines}. Each equality carries the
prescribed boundary arrow of \eqref{iv:k87:eq:relative-line}.

For the tangent comparison use the ordered collar coframe
\[
 du+(\alpha_q+\phi_\kappa)dv,\quad dv,\quad d\gamma,\quad
 d\alpha_q,\quad d\theta,\quad dr_q,\qquad
 \phi_\kappa=\frac{\Im\log\kappa}{2\pi},\quad
 \phi_g=\frac{\Im\log g}{2\pi}.
\]
The complete matrix and inverse are
\begin{equation}\label{iv:k87:eq:tangent-collar}
 \Theta=I+n\phi_gE_{12}-nE_{32},\qquad
 \Theta^{-1}=I-n\phi_gE_{12}+nE_{32},\qquad
 \Theta^{-1}d\Theta=n\,d\phi_gE_{12}.
\end{equation}
The last matrix-valued form has square zero. Interpolating
the flat tangent connections by a radial cutoff gives
curvature \(\psi' dr_q\wedge\Theta^{-1}d\Theta\), whose
\(\operatorname{tr}F^2\) vanishes on the entire collar.
Initially a regular graph level is a source three-manifold
times \(S^1_\gamma\), so the pulled-back source Pontryagin
four-form restricts to zero. Make the graph function constant
on a tube containing the surgery and connection changes.
A regular value distinct from that constant misses the cap.
Its relative level cobordism and the vanishing collar form
preserve the integral by Stokes. The framed graph and theta
normals therefore give
\[
                  \langle p_1(T\mathcal C),\Xi\rangle=0.
\]

Use \(\gamma=\gamma_n\) on the piece. The common exterior
curvature, boundary orientation and collar integral are
\begin{equation}\label{iv:k87:eq:cubic-collar}
 \begin{aligned}
 F_{{\rm ext},n}
   &=(d\alpha_q+Jd\theta)\wedge(d\gamma+n\,dv)
                                      +L\,d\theta\wedge dv,\\
 \Omega&=d\alpha_q\wedge du\wedge dv\wedge d\gamma\wedge d\theta,\\
 3\int_0^1\beta_n\wedge(F_{{\rm ext},n}+s\,d\beta_n)^2\,ds
   &=(6Ln+3Jn^2)\Omega .
 \end{aligned}
\end{equation}
The unit cell has integral one; the integral triangular deck
maps preserve this volume. The outward collar goes from
the piece connection to the exterior connection, so its
interpolation parameter runs from one to zero. It contributes
\(-6Ln-3Jn^2\), while \eqref{iv:k87:eq:local-pairing} gives
interior contribution \(3nJ\). Hence
\begin{equation}\label{iv:k87:eq:characteristic-change}
 k_{\mathcal M,n}-k_{\mathcal M,0}
      =-6Ln-3Jn(n-1),\qquad
 \ell_{\mathcal M,n}=\ell_{\mathcal M,0}.
\end{equation}
The orientation here is the physical orientation in
\cref{night:P3K.68}. On nonzero vectors the dual-line map
is \(D_{\mathcal M}(ze)=z^{-1}e^*\), with inverse
\(D_{\mathcal M}^{-1}(we^*)=w^{-1}e\).
The physical and dual cap maps are the paired spinor and
base maps \((u,y')\mapsto(Qu,\rho(y'))\) and
\((u_U,y_U)\mapsto(-Qu_U,\rho(y_U))\), with \(Q^2=-1\),
\(\rho^2=1\), from its
\hyperref[iv:k68:part:physical-transfer]{physical transfer}.
Explicitly \(Q(z_0,z_1)=(-\overline z_1,\overline z_0)\)
and \(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
They carry each line gauge to its reciprocal and the
first-to-second clutch to the stated inverse clutch.
Thus \((k_U,\ell_U)=-(k_{\mathcal M},\ell_{\mathcal M})\)
in the same oriented six-manifold, and the physical sphere
class is the residue of \((4k_{\mathcal M}-\ell_{\mathcal M})/24\).

The common exterior and both finite cap maps are fixed by
\eqref{iv:k87:eq:root-overlap}--\eqref{iv:k87:eq:RIF.5}.
The page, graph and cap calculation of \cref{night:P3K.85}
gives \((2\mu,24\chi)\) at \(n=1\).
Subtracting \eqref{iv:k87:eq:characteristic-change} at that
value, with \(L=-\mu,J=2\mu\), proves
\eqref{iv:k87:eq:RIF.1}. The physical/native conversion then yields
\begin{equation}\label{iv:k87:eq:RIF.7}
 (\mu_n^{\rm nat},\rho_n^{\rm nat})
       =(6\chi,\,2\mu-6\chi-6\mu(n-1)^2).
\end{equation}
Both entries follow from the two-cap characteristic pair.

\paragraph{The complete ordinary product on the double.}
\phantomsection\label{iv:k87:part:double}
The native \(C_0\) multiplier in \eqref{iv:k87:eq:RIF.5} has
full Cox lift
\[
 (a_0,a_1,c_0,c_1)\longmapsto
       (a_0,Aa_1,(AD)^{-1}c_0,Dc_1).
\]
Its inverse has reciprocal factors. It preserves the product
\(q=a_0a_1c_0c_1\), the physical circle and both resolutions.
Let \(\Upsilon(Z)=(1+\mathbf jZ)/\sqrt{1+|Z|^2}\).
For integer \(d\), the based radial contraction on the doubled
angle \(0\leq\Theta\leq2\pi\) is
\begin{equation}\label{iv:k87:eq:normal-contraction}
H_d(\upsilon,\Theta)=
 (\sin\upsilon\,e^{id\Theta}+\mathbf j\cos\upsilon)
 (\sin\upsilon+\mathbf j\cos\upsilon)^{-1}.
\end{equation}
The radial angle is zero and \(\pi/2\) on the two protected
collars. The factors have norm one, so quaternion conjugation
gives their inverses. The full zero-winding normal factors
are carried by their chosen logarithms with the same cutoff;
the reciprocal factors carry the inverse. The
normal-rescaling flow of \cref{night:P3K.55} retains all
higher normal terms and has the backward-flow inverse.

On each fixed star the native-to-ordinary arrow and inverse are
\begin{equation}\label{iv:k87:eq:RIF.8}
 \begin{aligned}
 q_H&\longmapsto
   (\Upsilon H_{2\mu}\Upsilon^{-1})q_HH_{\lambda_i-2\mu},\\
 q_H&\longmapsto
   (\Upsilon H_{2\mu}^{-1}\Upsilon^{-1})q_H
                                      H_{\lambda_i-2\mu}^{-1}.
 \end{aligned}
\end{equation}
Here \(\lambda_i\) is the first normal winding determined by
the full doubled period matrix. The
\hyperref[iv:k70:part:native-ordinary]{cylinder and volume calculation}
of \cref{night:P3K.70} applies to the displayed contraction:
the left factor has degree \(4\mu\), the right factor has
degree zero, and the inverse cylinder has endpoint \(L^{-4\mu}\).
Its two-lap coordinate map was given above; thus both normal
references use this same literal double product.
All source and cap coefficients remain those in
\eqref{iv:k87:eq:RIF.4} and \eqref{iv:k87:eq:RIF.5}.
In that construction the determinant half-winding is
\(t_0=2\mu\), the first normal winding is \(\lambda_i\),
and its period unit \(\varsigma\) is the \(g\) in
\eqref{iv:k87:eq:RIF.3}; the inverse dictionary is
\(g=\varsigma\).

The doubled ordinary pair is therefore
\[
 (p_{\rm ord},q_{\rm ord})=(12\chi-4\mu,\,
           4\mu-12\chi-12\mu(n-1)^2).
\]
Its variation and stable derivative are
\(-p_{\rm ord}-q_{\rm ord},-p_{\rm ord}+q_{\rm ord}\), so
\[
 V_{00}=12\mu(n-1)^2,\qquad
 \delta_0=24A_0-12\mu(n-1)^2 .
\]
The complete doubled winding matrix and trace data are
\begin{equation}\label{iv:k87:eq:vertical-traces}
 \begin{gathered}
 B_n=2\mu\begin{pmatrix}0&0\\2n-1&2\end{pmatrix},
 \qquad t_0=2\mu,\qquad
 w=(0,1,-1),\quad d=(-2,-1,-1),\\
 I=(8\mu(n-1),4\mu,-4\mu),\qquad
 W=(8\mu(1-n),0,0).
 \end{gathered}
\end{equation}
The full circle and derivative prisms of
\cref{night:P3K.55,night:P3K.64} give every remaining entry:
\begin{equation}\label{iv:k87:eq:RIF.9}
 V=\begin{pmatrix}
 12\mu(n-1)^2&8\mu(1-n)&8\mu(n-1)\\
 8\mu(1-n)&4\mu&0\\8\mu(n-1)&0&4\mu
 \end{pmatrix},\qquad
 \delta=\begin{pmatrix}
 24A_0-12\mu(n-1)^2\\8\mu(n-1)\\8\mu(1-n)
 \end{pmatrix}.
\end{equation}
The single initial integer is \(S=A_0-\mu(n-1)^2\).

\paragraph{The full fan maps and the terminating factorization.}
\phantomsection\label{iv:k87:part:fans}
For columns \(v,w\) of \(P\), write
\[
 T_P^+(z)=\{z,z+v,z+w\},\qquad
 T_P^-(z)=\{z+v,z+w,z+v+w\}.
\]
Let \(R=\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\).
Its cube is the identity, and its full triangle identities are
\[
 T_{PR}^+(z)=T_P^+(z-v),\qquad
 T_{PR}^-(z)=T_P^-(z-2v),\qquad
 T_{-P}^{\pm}(z)=T_P^{\mp}(z-v-w).
\]
Column interchange fixes each unordered triangle.
Thus the \hyperref[iv:k71:item:fan-identity]{identical-fan maps}
of \cref{night:P3K.71} are the identity on the absolute dense
characters. Every matched cone has the same semigroup ring.
The identity therefore extends over its affine chart, and the
overlaps agree. It commutes with the full periods and the
physical circle and is the identity on both cap exteriors.
Its inverse is the same identity, with the reciprocal integer
change of period generators.

For determinant \(-1\) first interchange the columns. The
six candidates are
\[
                       P,\ PR,\ PR^2,\ -P,\ -PR,\ -PR^2.
\]
When \(e_2\) is a ray, its primitive vector is exactly \(e_2\).
Choose the adjacent triangle with a positive-first-coordinate
edge and positive orientation; its representative is
\[
                     T_n=\begin{pmatrix}1&0\\n&1\end{pmatrix}.
\]
Otherwise \(e_2\) lies in the interior of a unique cone,
whose ordered basis is
\[
 P=\begin{pmatrix}p&-r\\q&s\end{pmatrix},
 \qquad p,r>0,\qquad ps+rq=1 .
\]
In the interior case the coefficients of \(e_2\) in the chosen basis are
\((r,p)\). Use
\begin{equation}\label{iv:k87:eq:RIF.10}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 Q_0^{-1}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 Q_1^{-1}=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\end{equation}
Right multiplication by \(Q_0^{-1}\) when \(r\ge p\)
replaces \((p,r)\) by \((p,r-p)\); multiplication by
\(Q_1^{-1}\) when \(p>r\) gives \((p-r,r)\).
Their sum strictly decreases. The determinant gives
\(\gcd(p,r)=1\), so equality gives \(p=r=1\) and then
\(T_n\). Reversing the recorded list produces
\[
                     P=T_nQ_{i_1}\cdots Q_{i_a}.
\]
Every nonvertical target has weights \((r,p,-r-p)\),
which are nonzero.

The full character and period maps are
\begin{equation}\label{iv:k87:eq:full-character-map}
 (Z',V')=(Z,V)^{P^{-1}},\qquad (Z,V)=(Z',V')^P,
 \qquad
 a'_{ij}=\prod_{s,t}a_{st}^{(P^{-1})_{is}P_{tj}} .
\end{equation}
Applying the same formula with \(P^{-1}\) recovers every
original multiplier. The valuation matrix is the identity,
so conjugation leaves it the identity and every remaining
factor is a holomorphic \(q\)-unit. These maps carry the
entire source period, line coefficient, endpoint and origin
vector. The inverse map on the common exterior is its
source and Cartier identity and preserves both root overlaps.

For \(Q_0\) the dense characters are \((ZV,V)\);
for \(Q_1\) they are \((Z,ZV)\). The first triangle maps
are respectively \((a/c,bc,c)\) and \((a/b,b,bc)\);
their inverses on the common dense chart are
\((a',b',c')\mapsto(a'c',b'/c',c')\) and
\((a',b',c')\mapsto(a'b',b',c'/b')\).
In native normal coordinates the other ruling charts are
\begin{equation}\label{iv:k87:eq:ruling-charts}
 (z,n_0,n_1)\longmapsto
       (n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto
       (n_1/n_0,zn_0,n_0).
\end{equation}
For target coordinates \((r,a,b)\), the inverses on the
common open chart are
\((a/b,rb,b)\) and \((a/b,b,rb)\).
Both target products equal \(q=zn_0n_1\), and their common
rank-one matrix is
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\).
The two projective ruling maps on the common blowup extend
these charts. For the \(C_1\) normal interchange use
\begin{equation}\label{iv:k87:eq:normal-interchange}
 S_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad
 S_t^{-1}=\overline{S_t}^{\,t},\qquad 0\le t\le1.
\end{equation}
Its constant eigenspaces have eigenvalues \(1,e^{\pi it}\);
it is unitary, preserves the real four-plane orientation,
and commutes with the native transition \(zI\).
Conjugating the full normal matrices by \(S_t\) carries all
four Cox multipliers. The
\hyperref[iv:k71:item:cox]{Cox and ruling construction} of
\cref{night:P3K.71} therefore applies to these exact source
and line coefficients. To specify the full normal and radial
maps, let \(\jmath\) be the zero-section inclusion in the
normal bundle. The full coefficient maps induce
\[
\begin{array}{c|c|cc}
 &\varphi_i(z)&(Y_i\mathbf n)_0&(Y_i\mathbf n)_1\\\hline
 C_0&(\jmath^*A)z&(\jmath^*(AD))^{-1}n_0&(\jmath^*D)n_1\\
 C_1&(\jmath^*D)z&(\jmath^*(AD))^{-1}n_0&(\jmath^*A)n_1\\
 C_2&(\jmath^*(AD))^{-1}z&(\jmath^*A)n_0&(\jmath^*D)n_1 .
\end{array}
\]
Their inverses use the reciprocal coefficients at the inverse
base point. Transport the Hermitian metric by
\(\langle Y_{i,p}n,Y_{i,p}m\rangle'_{\varphi_i(p)}
=\langle n,m\rangle_p\). The polar map keeps the radius:
\[
 (p,n)\longmapsto(p,R,e)=(p,\|n\|,n/\|n\|),\qquad
 (p,R,e)\longmapsto(p,Re),\qquad R>0.
\]
For a fixed target norm put \(\varpi(p,e)=\|Y_{i,p}e\|_0\).
The full map is
\[
 (p,R,e)\longmapsto
 \bigl(\varphi_i(p),R\varpi,Y_{i,p}e/\varpi\bigr).
\]
Its inverse has \(p=\varphi_i^{-1}(p')\), radius
\(R'\|Y_{i,p}^{-1}e'\|\), and unit vector
\(Y_{i,p}^{-1}e'/\|Y_{i,p}^{-1}e'\|\).
Both compositions are the identity. The cutoff
normal-rescaling flow and its backward inverse carry this
normal-bundle arrow to the full \(q\)-dependent collar map,
including all higher normal terms and the protected collars,
as in the \hyperref[iv:k70:part:ruling-reset]{ruling comparison}
of \cref{night:P3K.70}.
The common blowup and two contractions of
\cref{night:P3F.35} identify the integral homology and
fundamental group, with the cap complement fixed.
Thus each step constructs a compact sphere family.

\paragraph{The target invariants and the native reset.}
\phantomsection\label{iv:k87:part:reconstruction}
At a target \(P'\), form the doubled winding and trace data
\begin{equation}\label{iv:k87:eq:RIF.11}
 \begin{gathered}
 B=(b_{ij})=2\mu(P')^{-1}
                \begin{pmatrix}0&0\\-1&2\end{pmatrix}P',
 \qquad t_0=2\mu,\\
 \lambda=(b_{22}-b_{21},b_{11}-b_{12},b_{22}),\\
 (x,y)^t=(P')^{-1}e_2,\qquad
 w=(x,y,-x-y),\quad d=(-x-2y,-2x-y,x-y),\\
 I_i=t_0w_i+d_i(\lambda_i-t_0),\qquad
 W_i=t_0w_i-d_i(\lambda_i-t_0).
 \end{gathered}
\end{equation}
The full zero-winding logarithm in position \(i,j\) is
\[
 \sum_{s,t}(P'^{-1})_{is}P'_{tj}\log a^0_{st},
\]
where \(a^0_{st}\) is the corresponding factor after its
integer winding is extracted. Its exponential and reciprocal,
with the protected radial cutoff in
\eqref{iv:k87:eq:normal-contraction}, give the full
circle and derivative prisms. Their degrees are exactly
the \(I_i,W_i\) in \eqref{iv:k87:eq:RIF.11}.

For the selected source curve \(i\in\{0,1\}\), put
\(a=V_{ii}\), \(b=\delta_i\). In the actual single native
product,
\[
 a=4\mu-2\mu_i^{\rm nat}-2\rho_i^{\rm nat},\qquad
 b=4\mu-2\mu_i^{\rm nat}+2\rho_i^{\rm nat}.
\]
Thus \(\rho_i^{\rm nat}=(b-a)/4\).
The common-link map and inverse are
\[
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
The \hyperref[iv:k23:part:conjugation]{relative conjugation}
of \cref{iv:correction:P3K.23} sends the tuple to
\((-\rho_i^{\rm nat},
  \mu_i^{\rm nat}+2\rho_i^{\rm nat},S+\rho_i^{\rm nat})\).
The \hyperref[iv:k70:part:ruling-reset]{complex-meridian reset}
of \cref{night:P3K.70} is the self-inverse map
\[
 \mathcal R(x_0+\mathbf i x_1+\mathbf j x_2+\mathbf k x_3)
    =x_0+\mathbf i x_1+\mathbf j x_2-\mathbf k x_3,
 \qquad (y,q_H)\longmapsto(\mathcal Ry,\mathcal Rq_H).
\]
It obeys \(\mathcal R(ab)=\mathcal R(b)\mathcal R(a)\).
Both real determinants are \(-1\), so their product
preserves orientation and extends over \(D^3\times D^4\).
It exchanges the two free entries and preserves the central
entry. With the physical generator of \cref{night:P3K.68},
the composite and its inverse are
\[
 (\mu_i^{\rm nat},\rho_i^{\rm nat},S)
 \longmapsto
 (\mu_i^{\rm nat}+2\rho_i^{\rm nat},-\rho_i^{\rm nat},
                                      S+\rho_i^{\rm nat}).
\]
The selected target curve is \(C_2\). Adding its ordinary
comparison at both references gives
\begin{equation}\label{iv:k87:eq:RIF.12}
 V'_{22}=a,\qquad \delta'_2=2a-b,\qquad
 S'=S+\frac{b-a}{4}.
\end{equation}
The quotient \((b-a)/4\) is the single native right integer
of the literal doubled product just constructed.

The complete integral target equations are
\begin{equation}\label{iv:k87:eq:target-system}
 V'(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta'_j-w_0\delta'_0=W_j-W_0,\qquad j=1,2.
\end{equation}
Let \(r_w=(1/w_0,1/w_1,1/w_2)^t\).
The two vectors on the left span \(\ker r_w^t\).
A symmetric difference annihilating that plane is
\(Cr_wr_w^t\); the diagonal matrix with entries \(I_i/w_i\)
is a particular solution. The derivative equations say
that every \(w_i\delta'_i-W_i\) is one constant \(E\).
The selected entries in \eqref{iv:k87:eq:RIF.12} therefore
give the unique complete solution
\begin{equation}\label{iv:k87:eq:RIF.13}
 \begin{aligned}
 C&=w_2^2a-w_2I_2,& E&=w_2(2a-b)-W_2,\\
 V'_{ij}&=\frac{I_i}{w_i}\delta_{ij}
                        +\frac{C}{w_iw_j},&
 \delta'_i&=\frac{W_i+E}{w_i}.
 \end{aligned}
\end{equation}
The constructed target family has integral variation and
derivative satisfying \eqref{iv:k87:eq:target-system};
uniqueness identifies them with this solution. Its increment
in \eqref{iv:k87:eq:RIF.12} is the native right integer.
Induction through the terminating word computes every stated
fan, and the identical-fan map identifies its output with
the initial input marking.

\paragraph{Explicit fans for all sphere classes.}
\phantomsection\label{iv:k87:part:witnesses}
For the tuple \((3,7,1,-2,0,0)\), one has \(\mu=21,A_0=3\).
For example,
\(P=\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)
 =T_0Q_0Q_1\).
Starting with \(S=-18\), the selected doubled pairs are
\((252,-180)\) and \((1512,-1872)\), with increments
\(-108,-846\). Thus \(S=-972\), of residue \(8\), and
the final complete arrays are
\begin{equation}\label{iv:k87:eq:RIF.14}
 V=\begin{pmatrix}
 9912&6300&-4200\\6300&3864&-2100\\-4200&-2100&1512
 \end{pmatrix},\qquad
 \delta=\begin{pmatrix}-12000\\-8016\\4896\end{pmatrix}.
\end{equation}
In the following table the word \(i_1\cdots i_a\) means
\(P=T_nQ_{i_1}\cdots Q_{i_a}\), and the four middle entries
are \(p_{11},p_{12},p_{21},p_{22}\). The empty word gives
\(T_n\). Starting from \eqref{iv:k87:eq:RIF.9}, substitution
in \eqref{iv:k87:eq:RIF.11}--\eqref{iv:k87:eq:RIF.13} gives
the displayed integer \(S\), whose residue is the first column.
\begingroup\small
\begin{longtable}{rrlrrrrr}
\hline
Class & \(n\) & Word & \(p_{11}\) & \(p_{12}\) & \(p_{21}\) & \(p_{22}\) & \(S\)\\
\hline\endhead
\(0\) & \(1\) & \(00000011\) & \(13\) & \(-6\) & \(11\) & \(-5\) & \(-43176\)\\
\(1\) & \(1\) & \(00\) & \(1\) & \(-2\) & \(1\) & \(-1\) & \(57\)\\
\(2\) & \(0\) & \(00110\) & \(5\) & \(-7\) & \(-2\) & \(3\) & \(-142014\)\\
\(3\) & \(1\) & \(\varnothing\) & \(1\) & \(0\) & \(1\) & \(1\) & \(3\)\\
\(4\) & \(1\) & \(001100\) & \(5\) & \(-12\) & \(3\) & \(-7\) & \(62136\)\\
\(5\) & \(1\) & \(00010\) & \(4\) & \(-7\) & \(3\) & \(-5\) & \(4233\)\\
\(6\) & \(0\) & \(000\) & \(1\) & \(-3\) & \(0\) & \(1\) & \(-1254\)\\
\(7\) & \(0\) & \(00000\) & \(1\) & \(-5\) & \(0\) & \(1\) & \(-5313\)\\
\(8\) & \(0\) & \(00\) & \(1\) & \(-2\) & \(0\) & \(1\) & \(-468\)\\
\(9\) & \(1\) & \(0011\) & \(5\) & \(-2\) & \(3\) & \(-1\) & \(1857\)\\
\(10\) & \(0\) & \(\varnothing\) & \(1\) & \(0\) & \(0\) & \(1\) & \(-18\)\\
\(11\) & \(0\) & \(001100\) & \(5\) & \(-12\) & \(-2\) & \(5\) & \(-618285\)\\
\(12\) & \(1\) & \(0001\) & \(4\) & \(-3\) & \(3\) & \(-2\) & \(768\)\\
\(13\) & \(1\) & \(000\) & \(1\) & \(-3\) & \(1\) & \(-2\) & \(69\)\\
\(14\) & \(0\) & \(0\) & \(1\) & \(-1\) & \(0\) & \(1\) & \(-126\)\\
\(15\) & \(1\) & \(0010\) & \(3\) & \(-5\) & \(2\) & \(-3\) & \(2535\)\\
\(16\) & \(0\) & \(0011\) & \(5\) & \(-2\) & \(-2\) & \(1\) & \(-18660\)\\
\(17\) & \(1\) & \(0010101\) & \(21\) & \(-13\) & \(13\) & \(-8\) & \(851973\)\\
\(18\) & \(0\) & \(001\) & \(3\) & \(-2\) & \(-1\) & \(1\) & \(-4098\)\\
\(19\) & \(0\) & \(0001\) & \(4\) & \(-3\) & \(-1\) & \(1\) & \(-11433\)\\
\(20\) & \(1\) & \(000100\) & \(4\) & \(-11\) & \(3\) & \(-8\) & \(14664\)\\
\(21\) & \(1\) & \(0\) & \(1\) & \(-1\) & \(1\) & \(0\) & \(21\)\\
\(22\) & \(0\) & \(0010\) & \(3\) & \(-5\) & \(-1\) & \(2\) & \(-25878\)\\
\(23\) & \(1\) & \(001110\) & \(7\) & \(-9\) & \(4\) & \(-5\) & \(46419\)\\
\(24\) & \(1\) & \(000000\) & \(1\) & \(-6\) & \(1\) & \(-5\) & \(-1404\)\\
\(25\) & \(1\) & \(001\) & \(3\) & \(-2\) & \(2\) & \(-1\) & \(417\)\\
\(26\) & \(1\) & \(00011\) & \(7\) & \(-3\) & \(5\) & \(-2\) & \(4170\)\\
\(27\) & \(0\) & \(00100\) & \(3\) & \(-8\) & \(-1\) & \(3\) & \(-98253\)\\
\hline
\end{longtable}
\endgroup
Every listed basis has determinant one, and every nonempty
word has nonzero target weights at each step. The maps in the
preceding paragraphs construct its source, line and cap family.
The table therefore realizes each of the \(28\) oriented
physical sphere classes for this fixed tuple.
\end{proof}

\subsection{Fixed-scalar source-zero fan witnesses}
\label{iv:sec:source-zero-fan-returns-remainder}

\begin{theorem}[Fan returns for the source-zero families]\hypertarget{tag-02W1}{}\label{night:P3K.88}
\StatementRecord{night:P3K.88}{proved}{02W1}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.80}, \SeriesRef{night:P3K.83}, \SeriesRef{night:P3K.86}, \SeriesRef{night:P3K.90}}
Consider the fixed-scalar source-zero families of
\cref{night:P3K.80,night:P3K.83},
\begin{equation}\label{iv:k88:eq:source}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),\qquad
 q=T-(v^2-2v).
\end{equation}
Their marked branches are
\begin{equation}\label{iv:k88:eq:branches}
 (a,b,m)=(1,2,4p)\quad\hbox{or}\quad(2,1,4p-1),
 \qquad p\in\mathbb Z_{\geq1}.
\end{equation}
Use either cap norm sign, every prescribed finite character and
integral annular cochain, and a fixed nonzero scalar in the common
contracting range. Traverse one positive small circle about \(v=0\).
Let \(T_0\) be the negative-diagonal Tate fan, and put
\begin{equation}\label{iv:k88:eq:generators}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\end{equation}
For every finite word beginning with \(Q_0\) and continuing in
\(Q_0,Q_1\), the integer recurrence
\eqref{iv:k88:eq:ZB.5}--\eqref{iv:k88:eq:ZB.10} computes the
physical return in the convention of \cref{night:P3K.68}.
Its initial native free pair is \((2-a,0)\), with central integer
zero; the normal-clutch correction is the complete
\(\Gamma=0\) of \cref{night:P3K.86}.
The final central integer \(S\) gives the oriented class
\(S\bmod28\) in \(\Theta_7=\mathbb Z/28\).
Each branch realizes every class. Tables
\ref{iv:k88:table:good} and \ref{iv:k88:table:reduced}
give a word, its basis and its integer \(S\) for each class.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The source, line and finite caps.}\phantomsection\label{iv:k88:part:source}
The positive parameter circle is \(v=v_*e^{i\theta}\),
\(0\leq\theta\leq2\pi\), on a small fixed annulus.
The physical circle has angle \(\phi\).
Write \(\xi\) for the line coefficient that occurs as \(V\)
in the Tate source maps; \(V\) below denotes the variation matrix.
The source line is \(\mathcal O([G]-[O])\) for \(a=1\), and
\(\mathcal O([2G]-[O])\) for \(a=2\).
The degree-two line is carried to
\(\mathcal O([G]-[O])^{\otimes2}\) by
\begin{equation}\label{iv:k88:eq:cartier}
 \begin{gathered}
 \mathcal C(P,w)=(P,r(P)w),\qquad
 r(P)=X(P-G)=\frac{2vF_{21}(P)}{X(P)},\\
 F_{21}(P)=\frac{Y(P)+v+(T/(2v))X(P)}{X(P)} .
 \end{gathered}
\end{equation}
The inverse multiplies by \(r(P)^{-1}\). These are maps in
the resolved Cartier frames of
\cref{iv:eq:K80:SZ14,iv:eq:K80:SZ15,iv:eq:K80:SZ16};
the two source and target factors are both included.
On the tensor line the primitive and its inverse are
\begin{equation}\label{iv:k88:eq:primitive}
 U_a(P,w)=\left(P-G,\frac{w}{X(P-G)^a}\right),\qquad
 U_a^{-1}(P,w)=(P+G,X(P)^a w).
\end{equation}
For \(a=2\), the map on the point line is
\(\mathcal C^{-1}U_2\mathcal C\), with the reverse
composition as inverse. The suspension on the tensor cover is
\begin{equation}\label{iv:k88:eq:suspension}
 B=2(-1)^{b+1}\lambda q\,U_a^b,\qquad ab=2 .
\end{equation}
This is the complete coefficient identity in
\cref{iv:eq:K80:SZ17,iv:eq:K80:SZ18}.

Here are the cap squares to which the fan maps will be attached.
Put \(q_\infty=z_\infty^m\) and
\(h_\infty=1-(v^2-2v)q_\infty\), so
\(q=q_\infty^{-1}h_\infty\).
In the reduced branch the minimal root source is
\begin{equation}\label{iv:k88:eq:reduced-root}
 \widehat X=z_\infty^{2p}X,\qquad
 \widehat Y=z_\infty^{3p}Y,\qquad
 \widehat Y^2=\widehat X^3+(1-2v)z_\infty^{2p}\widehat X^2
                  +z_\infty\widehat X+v^2z_\infty^{6p}.
\end{equation}
The marked root section is \(G'=(0,vz_\infty^{3p})\).
The inverse source map uses \(z_\infty^{-2p}\) and
\(z_\infty^{-3p}\) on the punctured overlap. The regular
root and component-divisor frames are those of
\cref{iv:eq:K80:root-divisors,iv:eq:K80:root-cartier}.
In their tensor frame the primitive coefficient is
\(z_\infty/\widehat X(P-G')^2\); its inverse at \(P\)
is \(\widehat X(P)^2/z_\infty\), with source translation
by \(+G'\). The two \(\widehat r\) maps recover the
point line, and its descended-line arrow \(J_2\) includes
the full whole-fibre and deck character.
The complete ordinary-to-cap map \(F_0\) satisfies
\begin{equation}\label{iv:k88:eq:reduced-square}
 F_0(\mathcal C^{-1}U_2\mathcal C)
       =z_\infty^m U_{\rm cap}F_0,\qquad
 F_0B=2\lambda h_\infty U_{\rm cap}F_0 .
\end{equation}
Its inverse square is
\(F_0B^{-1}=(2\lambda h_\infty)^{-1}U_{\rm cap}^{-1}F_0\).
This is \cref{iv:eq:K80:root-square}, including its
Cartier, source translation and line coefficient maps.

For the good branch the corresponding source map is
\(\widehat X=z_\infty^{2p}X\),
\(\widehat Y=z_\infty^{3p}Y\), and its root equation has
\(\widehat X\) in place of \(z_\infty\widehat X\) in
\eqref{iv:k88:eq:reduced-root}.
Its deck is
\[
 (\widehat X,\widehat Y,z_\infty,v)\longmapsto
 (-\widehat X,-i\widehat Y,\zeta_m z_\infty,v).
\]
The good source and divisor-line maps give
\begin{equation}\label{iv:k88:eq:good-square}
 \begin{gathered}
 F_0U_1=z_\infty^{m/2}U_{\rm cap}F_0,\qquad
 F_0B=-2\lambda h_\infty U_{\rm cap}^2F_0,\\
 A_j=(-1)^jA_0,\qquad F_j=z_\infty^{-jm/2}F_0
       \quad(j=0,1,2),\\
 U_{\rm cap}A_jU_{\rm cap}^{-1}=A_{j+1},\qquad
 F_{j+1}U_1=U_{\rm cap}F_j\quad(j=0,1).
 \end{gathered}
\end{equation}
The inverse primitive squares are
\(F_jU_1^{-1}=U_{\rm cap}^{-1}F_{j+1}\).
The powers of \(z_\infty\) are coefficient maps in their
divisor frames, with reciprocal inverse; their characters
are \((-1)^j\). Thus \(A_2=A_0\), whereas the two-step
divisor map is \(F_2=z_\infty^{-m}F_0\).
These are the complete maps
\cref{iv:eq:K83:GC8,iv:eq:K83:GC9,iv:eq:K83:GC10,iv:eq:K83:GC24}.

In both branches the chosen generator has its full affine norm.
Writing \(\mathcal N\) for the root deck and \(F_R\) for the specified
division-translation lift, it has the form
\begin{equation}\label{iv:k88:eq:finite-character}
 \begin{gathered}
 A_{\rm ref}=\zeta_m^{j_{\rm fin}}\upsilon F_R^\nu\mathcal N,\qquad
 \upsilon^m=\chi^{-\nu m(m-1)/2}\beta^\nu,\\
 \mathcal NF_R\mathcal N^{-1}=\chi F_R,\qquad
 \chi^m=1,\qquad \mathcal N^m=1,\qquad B_0=\beta F_R^m .
 \end{gathered}
\end{equation}
Here \(\nu=\pm1\), \(\lambda=r_0^m\), and
\(A=r_0^\nu A_{\rm ref}\) has \(A^m=(\lambda B_0)^\nu\).
The fixed \(r_0\) and every prescribed \(j_{\rm fin}\) occur
in these maps. The good intermediate objects are those of
\eqref{iv:k88:eq:good-square}.
In a constant-factor elliptic line cover the complete annular
map and its inverse have coefficients
\[
 (Z,\xi)\longmapsto(a_{\rm ann}Z,c_{\rm ann}\xi),
 \qquad
 (Z,\xi)\longmapsto(a_{\rm ann}^{-1}Z,c_{\rm ann}^{-1}\xi).
\]
Their translations, finite character and integral annular cochain
are those in \cref{iv:eq:K80:root-norm,iv:eq:K80:root-square}
and \cref{iv:eq:K83:finite-generator,iv:eq:K83:root-line-cover}.
The scalar is fixed throughout the source circle.

\paragraph{Period and character maps.}\phantomsection\label{iv:k88:part:periods}
Let
\[
 q_2=T-\frac{1+4v-(1-8v)^{3/2}}8 .
\]
The branch equals one at \(v=0\).
The complete Tate quantities of
\cref{iv:eq:K80:SZ39,iv:eq:K80:SZ40,iv:eq:K80:SZ42} are
\begin{equation}\label{iv:k88:eq:tate-units}
 Q=q q_2u_Q,\qquad P_G=q_2^{-1}u_P,\qquad
 c_X=q_2u_X,\qquad
 (u_Q(0),u_P(0),u_X(0))=(1/256,16,-1/4).
\end{equation}
The \(u\)'s are extending nonzero source units.
Their theta/Cartier maps and reciprocal maps are
\cref{iv:eq:K80:TL7,iv:eq:K80:TL10,iv:eq:K80:TL11};
they take the marked source node to the selected \(T_0\) fan.
The period and suspension maps are
\begin{equation}\label{iv:k88:eq:periods}
 \begin{aligned}
 h(Z,\xi)&=(QZ,P_G^a\xi)=(\kappa qZ,\alpha\xi),\\
 B(Z,\xi)&=(P_G^{-b}Z,2(-1)^{b+1}\lambda q c_X^{-2}\xi)
                                  =(gZ,q\eta\xi),\\
 \kappa&=q_2u_Q,\quad \alpha=P_G^a,\quad
 g=P_G^{-b},\quad \eta=2(-1)^{b+1}\lambda c_X^{-2}.
 \end{aligned}
\end{equation}
Their inverses use the reciprocal multiplier on each coordinate.
On \(q=0\), one has \(q_2=-4v+O(v^2)\).
The units in \eqref{iv:k88:eq:tate-units} have extending
logarithms, and the scalar is constant. Hence the single positive
source loop has
\begin{equation}\label{iv:k88:eq:windings}
 \operatorname{wind}_v(\kappa,\alpha,g,\eta)=(1,-a,b,-2),
 \qquad W=\begin{pmatrix}1&b\\-a&-2\end{pmatrix}.
\end{equation}
All bounded \(q\)-dependence remains in
\eqref{iv:k88:eq:periods}.

For \(P\in SL_2(\mathbb Z)\), define the character map
\(\chi_P\) by exponent matrix \(P^{-1}\).
Its inverse has exponent matrix \(P\).
If \(U_{ij}\) is the full multiplier of coordinate \(i\)
under period \(j\), its transformed generators are
\(h^{P_{1j}}B^{P_{2j}}\), and the exact multiplier formulas are
\begin{equation}\label{iv:k88:eq:ZB.1}
 U'_{is}=\prod_{h,j}U_{hj}^{(P^{-1})_{ih}P_{js}},
 \qquad
 U_{hj}=\prod_{i,s}(U'_{is})^{P_{hi}(P^{-1})_{sj}} .
\end{equation}
This follows by applying \(\chi_P\) to each full period
map. The inverse follows by composing its two integer exponent
matrices. In particular its \(q\)-valuation matrix is
\(P^{-1}IP=I\).
For the generators in \eqref{iv:k88:eq:generators}, the maps are
\begin{equation}\label{iv:k88:eq:character-arrows}
 \begin{array}{c|c|c|c}
 &\chi&\chi^{-1}&\text{period basis}\\\hline
 Q_0&(Z\xi,\xi)&(Z'/\xi',\xi')&(h,h^{-1}B)\\
 Q_1&(Z,Z\xi)&(Z',\xi'/Z')&(hB^{-1},B).
 \end{array}
\end{equation}
The physical cocharacter becomes \(P^{-1}e_2\);
this is the action transported by these same character maps.

On the common exterior put \(F_P=F_0\chi_P^{-1}\).
For every original source, line or period arrow \(\Upsilon\), its
new expression is \(\Upsilon_P=\chi_P\Upsilon\chi_P^{-1}\).
Therefore
\begin{equation}\label{iv:k88:eq:exterior-square}
 F_P\Upsilon_P=F_0\Upsilon\chi_P^{-1},\qquad
 F_P^{-1}=\chi_PF_0^{-1}.
\end{equation}
Taking \(\Upsilon=B,U_a\), with \(\mathcal C\) on the degree-two
line, gives precisely the cap squares above in the new coordinates.
The finite root generators, their characters and the annular cochain
are carried through this equality. The inverse is the reverse
composition. These maps specify the closing on the common
exterior of each fan change.

\paragraph{The ruling and normal maps.}\phantomsection\label{iv:k88:part:rulings}
On a native chart the source function and common matrix are
\[
 q=zn_0n_1,\qquad
 \begin{pmatrix}n_0&n_1\\zn_0&zn_1\end{pmatrix}.
\]
The two other-ruling maps are
\begin{equation}\label{iv:k88:eq:ZB.2}
 (z,n_0,n_1)\longmapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto(n_1/n_0,zn_0,n_0).
\end{equation}
On the respective dense overlaps their inverses are
\[
 (\zeta,u,w)\longmapsto(u/w,\zeta w,w),\qquad
 (\zeta,u,w)\longmapsto(u/w,w,\zeta w).
\]
In either target chart the product of its three displayed
coordinates is \(q\).
The projective extensions are the two contractions of the
common blowup, whose exceptional divisor is
\(\mathbb P^1\times\mathbb P^1\).
For the second type the normal interchange is
\begin{equation}\label{iv:k88:eq:ZB.3}
 S_\tau=\frac12
 \begin{pmatrix}1+e^{\pi i\tau}&1-e^{\pi i\tau}\\
                 1-e^{\pi i\tau}&1+e^{\pi i\tau}\end{pmatrix},
 \qquad 0\leq\tau\leq1 .
\end{equation}
Its eigenspaces are constant, with eigenvalues
\(1,e^{\pi i\tau}\). Thus \(S_\tau^{-1}=S_\tau^*\),
its real determinant is one, and it commutes with the
normal transition \(zI\).

\paragraph{The Cox coefficient square.}
Use the \(\mathbb C^*\)-action with weights
\((1,1,-1,-1)\) on \((a_0,a_1,c_0,c_1)\).
On \(a_0\ne0\) its quotient coordinates are
\[
 z=a_1/a_0,\qquad n_0=a_0c_0,\qquad n_1=a_0c_1.
\]
The section \(a_0=1\) gives the inverse representative
\((1,z,n_0,n_1)\).
The opposite-ruling charts \(c_1\ne0\) and \(c_0\ne0\)
have, respectively,
\[
 (\zeta,u,w)=(c_0/c_1,a_1c_1,a_0c_1),\qquad
 (\zeta,u,w)=(c_1/c_0,a_1c_0,a_0c_0).
\]
Their inverse representatives are
\((w,u,\zeta,1)\) and \((w,u,1,\zeta)\).
Thus their quotient maps are the two arrows
\(R_0,R_1\) in \eqref{iv:k88:eq:ZB.2}, with the
inverses displayed there.

For the full nonzero multipliers \(A,D\), the Cox lifts are
\begin{equation}\label{iv:k88:eq:ZB.4}
 \begin{aligned}
 \Phi_0(a_0,a_1,c_0,c_1)
      &=(a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
 \Phi_1(a_0,a_1,c_0,c_1)
      &=(a_0,Da_1,(AD)^{-1}c_0,Ac_1).
 \end{aligned}
\end{equation}
They commute with the displayed \(\mathbb C^*\)-action
and preserve \(q=a_0a_1c_0c_1\).
Their inverse has the reciprocal of every displayed
coefficient, evaluated at the inverse source point.
Let \(L_i\) be the quotient of \(\Phi_i\) in the
\(a_0\ne0\) chart. The complete coefficient square is
\[
 \begin{array}{c|c|c}
 i&L_i(z,n_0,n_1)&\widetilde L_i(\zeta,u,w)\\\hline
 0&(Az,(AD)^{-1}n_0,Dn_1)&(A^{-1}D^{-2}\zeta,ADu,Dw)\\
 1&(Dz,(AD)^{-1}n_0,An_1)&(A^2D\zeta,A^{-1}u,(AD)^{-1}w).
 \end{array}
\]
Direct substitution in the full three-coordinate ruling
arrows gives
\[
 R_iL_i=\widetilde L_iR_i,\qquad
 R_iL_i^{-1}=\widetilde L_i^{-1}R_i .
\]
The inverse target coefficients are
\((AD^2,(AD)^{-1},D^{-1})\) for \(i=0\), and
\((A^{-2}D^{-1},A,AD)\) for \(i=1\).
In each row their product, and the product of the
forward coefficients, is one. Thus both directions
preserve the complete source function \(q\).

Here is the precise relation to the character arrows.
On the common torus \(qZ\xi\ne0\), use the source chart maps
\[
 X_0(Z,\xi)=(Z,q/(Z\xi),\xi),\qquad
 X_1(Z,\xi)=(\xi,q/(Z\xi),Z).
\]
Their inverses are \((Z,\xi)=(z,n_1)\) and
\((Z,\xi)=(n_1,z)\).
On the respective target charts put
\[
 Y_0(Z',\xi')=(q/(Z'\xi'),Z',\xi'),\qquad
 Y_1(Z',\xi')=(Z'\xi'/q,q/Z',q/\xi').
\]
Their inverses are \((Z',\xi')=(u,w)\) and
\((Z',\xi')=(q/u,q/w)\). Every \(X_i,Y_i\) has
source product \(q\). These are exact maps of the
punctured torus; the preceding Cox quotient maps give
their extensions on the indicated stable charts.
For \(G_{A,D}(Z,\xi)=(AZ,D\xi)\) one has
\[
 \begin{gathered}
 L_iX_i=X_iG_{A,D},\qquad
 R_iX_i=Y_i\chi_{Q_i},\\
 \widetilde L_iY_i
       =Y_i(\chi_{Q_i}G_{A,D}\chi_{Q_i}^{-1}).
 \end{gathered}
\]
For \(i=0\) the target multiplier pair is \((AD,D)\);
for \(i=1\) it is \((A,AD)\).
The reverse square uses \(R_i^{-1},X_i^{-1},Y_i^{-1}\)
and \(\chi_{Q_i}^{-1}\) from these formulas.

Finally write \((A_h,D_h)\), \((A_B,D_B)\) for the
full multipliers of the original periods \(h,B\).
Changing their basis to \((h,h^{-1}B)\) or
\((hB^{-1},B)\) gives the full target multiplier matrices
\[
 U'_{Q_0}=
 \begin{pmatrix}
 A_hD_h&A_BD_B/(A_hD_h)\\
 D_h&D_B/D_h
 \end{pmatrix},\qquad
 U'_{Q_1}=
 \begin{pmatrix}
 A_h/A_B&A_B\\
 A_hD_h/(A_BD_B)&A_BD_B
 \end{pmatrix}.
\]
Substitution of
\((A_h,D_h,A_B,D_B)=(\kappa q,\alpha,g,q\eta)\)
is \eqref{iv:k88:eq:ZB.1} on both full generators,
including every bounded unit. Its inverse exponent
formula recovers those four original multipliers.
Thus the Cox lifts carry the coefficient maps, while
the displayed ruling and torus dictionaries carry
the character maps through the same commuting square.
On the common exterior the line and cap arrows are
\eqref{iv:k88:eq:exterior-square}.

For a full period germ \(\Phi\) on a native star, write
\(\Lambda(p,n)=(\varphi(p),Y_pn)\) for its induced normal
arrow. The three stars have coefficients
\begin{equation}\label{iv:k88:eq:normal-arrows}
 \begin{array}{c|c|c}
 i&\varphi(z)&Y_p\\\hline
 0&Az&\operatorname{diag}((AD)^{-1},D)\\
 1&Dz&\operatorname{diag}((AD)^{-1},A)\\
 2&(AD)^{-1}z&\operatorname{diag}(A,D).
 \end{array}
\end{equation}
The inverse is
\((p',n')\mapsto(\varphi^{-1}(p'),Y_{\varphi^{-1}(p')}^{-1}n')\).
Transport the Hermitian metric by
\[
 \langle Y_pn,Y_pm\rangle'_{\varphi(p)}
                       =\langle n,m\rangle_p .
\]
The polar map and its inverse are
\((p,n)\mapsto(p,R,e)=(p,\|n\|_p,n/\|n\|_p)\)
and \((p,R,e)\mapsto(p,Re)\), for \(R>0\).
In these transported norms \(\Lambda\) is
\((p,R,e)\mapsto(\varphi(p),R,Y_pe)\).
For a fixed target norm put
\(\varpi=\|Y_pe\|_0>0\). Its full radial form and inverse are
\begin{equation}\label{iv:k88:eq:polar}
 \begin{aligned}
 (p,R,e)&\longmapsto
       (\varphi(p),R\varpi,Y_pe/\varpi),\\
 (p',R',e')&\longmapsto
       (p,R'\sigma,Y_p^{-1}e'/\sigma),\qquad
 p=\varphi^{-1}(p'),\quad \sigma=\|Y_p^{-1}e'\|_p .
 \end{aligned}
\end{equation}
Substitution gives \(\sigma=\varpi^{-1}\) in the first
composition and \(\varpi=\sigma^{-1}\) in the second.
These formulas carry both the radius and the unit vector.
The bundle arrow itself is linear at radius zero.

The full nonlinear germs are compared with these induced normal
arrows on a protected tube. For
\(R_\epsilon(p,n)=(p,\epsilon n)\), use
\[
 R_\epsilon^{-1}\Phi R_\epsilon,\qquad 0<\epsilon\leq1,
\]
and its smooth limit at zero,
\(\Lambda(p,n)=(\varphi(p),Y_pn)\).
The inverse uses the same expression for \(\Phi^{-1}\).
The velocity field of this isotopy, multiplied by a collar
cutoff equal to one on the smaller tube and zero on the protected
boundary, has compact support. Its time-dependent flow and its
backward flow give the two inverse collar maps.
The complete normal construction in
\cref{iv:k55:eq:GF.11,iv:k55:eq:GF.12} carries the
higher normal terms this way. Source functions and line coefficients
are carried by composition with the inverse collar maps.
Use their translates on period-translated tubes; these agree on
the protected collars and descend to the period quotient.
The finite root and source exterior are attached through
\eqref{iv:k88:eq:exterior-square}.

The topology of each compact replacement is the one in
\cref{night:P3F.35}.
The normal line of its exceptional
\(\mathbb P^1\times\mathbb P^1\) is
\(\mathcal O(-1,-1)\), of degree \(-1\) on either contracted
ruling. The two blowup decompositions add the same primitive
integral summand \(H^{d-2}(\mathbb P^1;\mathbb Z)\)
in degrees two and four, identified by interchanging the rulings.
Removing the real codimension-four centre preserves the
fundamental group; the normal sphere and disc bundles are
simply connected, so van Kampen identifies it after either
contraction. Thus every step preserves the integral sphere
groups and trivial fundamental group of the starting member.
The inverse integral period substitutions carry the primitive
exterior relations. The same smooth six-sphere identification
used in \cref{night:P3F.35} therefore applies at every step.

\paragraph{The ordinary product and the initial pair.}\phantomsection\label{iv:k88:part:ordinary}
The normal and cap maps just specified are those used in
\cref{night:P3K.86}. In particular the degree-two Cartier
conjugation and the two good cap objects have the same source,
target and coefficient maps. The complete clutch there is
\[
 \Gamma=w_--w_++c_2(E_{S^4})=0.
\]
Consequently \cref{iv:k86:eq:physical-pairs} gives physical
pairs \((1,4)\), \((0,0)\), and native free pairs
\((1,0)\), \((0,0)\), for \(a=1,2\), respectively.
Their central integer is zero. Put \(\mu=2-a\).

We recall the physical orientation map.
On the plumbing pieces
\(L=D_y^4\times S_{q_H}^3\),
\(R=S_y^3\times D_{q_H}^4\), let
\(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
Writing the physical coordinates in the order \((u,y')\),
the coordinate maps and their two compositions are
\[
 \begin{aligned}
 \mathcal J(y,q_H)&=(u=q_H,y'=\rho_y(y)),&
 \mathcal J^{-1}(u,y')&=(\rho_y(y'),u),\\
 \mathcal J^{-1}\mathcal J(y,q_H)&=(y,q_H),&
 \mathcal J\mathcal J^{-1}(u,y')&=(u,y').
 \end{aligned}
\]
Here \(\rho_y^2=I\). The source pieces \(L,R\) correspond,
in this target order and with their boundary orientations,
to \(-R,-L\). Restoring the order \(L,R\) inverts the
clutch, giving

\begin{equation}\label{iv:k88:eq:physical-return}
             \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\end{equation}
The physical line map and its inverse are the
\hyperref[iv:k68:part:physical-transfer]{physical transfer}
of \cref{night:P3K.68}, also written in
\cref{iv:k86:eq:physical-transfer}.
Thus the central coordinate used below has this same
oriented sphere generator.

For the ordinary calculation pull the family, its source line,
cap maps and connection back by the double
\(e^{i\theta}\mapsto e^{2i\theta}\).
Both seams use the original closing.
In the double parameter \(v=v_*e^{2i\theta}\), write
\[
 B_P=2P^{-1}WP,\qquad \operatorname{tr}B_P=-2.
\]
Each full based multiplier is its phase with this integer
winding times the exponential of a periodic logarithm.
Choose the logarithm's value at the basepoint.
The exponents in \eqref{iv:k88:eq:ZB.1} carry these full
logarithms and, through its inverse, recover them.
On a radial collar multiply each chosen logarithm by the fixed
cutoff. The inverse coefficient is the exponential of its
negative. The phase and the basepoint coefficient remain in
the map.

The three normal transition matrices and based ratios are
\begin{equation}\label{iv:k88:eq:normal-ratios}
 \begin{gathered}
 D_0=\operatorname{diag}(U'_{22}/U'_{21},U'_{11}U'_{21}),\\
 D_1=\operatorname{diag}(U'_{11}/U'_{12},U'_{12}U'_{22}),\qquad
 D_2=\operatorname{diag}(U'_{22},U'_{11}),\\
 K_i=D_{i,*}^{-1}D_i .
 \end{gathered}
\end{equation}
If \(\ell_i\) is the first winding, the second is
\(-2-\ell_i\).
Choose \(\vartheta(r)\) equal to zero at the inner end
and \(\pi/2\) at the outer end, and set
\begin{equation}\label{iv:k88:eq:normal-contraction}
 H_d(r,\theta)=
 (\sin\vartheta(r)e^{id\theta}+j\cos\vartheta(r))
 (\sin\vartheta(r)+j\cos\vartheta(r))^{-1}.
\end{equation}
Each factor is a unit quaternion.
On the normal coefficient \(q_N\) the winding part is
\(q_N\mapsto H_{-1}q_NH_{\ell_i+1}\), with inverse
\(q_N\mapsto H_{-1}^{-1}q_NH_{\ell_i+1}^{-1}\).
At the outer end it has the two exponents
\(\ell_i,-2-\ell_i\).
Composing with the full logarithm factors above gives
\(K_i\); the identity \(zD_{i,*}K_i=zD_i\)
matches the vertex collars.

The native product uses the Hopf representative
\[
 \mathcal U=\frac{1+jz}{\sqrt{1+|z|^2}},\qquad
 \omega=\mathcal U i\mathcal U^{-1},\qquad q_H=\mathcal Uq_N.
\]
Its winding map and inverse are therefore
\begin{equation}\label{iv:k88:eq:native-hopf}
 \begin{aligned}
 q_H&\longmapsto
       (\mathcal U H_{-1}\mathcal U^{-1})q_HH_{\ell_i+1},\\
 q_H'&\longmapsto
       (\mathcal U H_{-1}^{-1}\mathcal U^{-1})
                                  q_H'H_{\ell_i+1}^{-1}.
 \end{aligned}
\end{equation}
The point coordinate \(\omega\) is the coordinate called
\(h\) in \cref{iv:k86:eq:cox-product}; here \(h\) continues
to denote the period generator.
The source, Cartier and normal coefficients in this product
are carried by \eqref{iv:k88:eq:normal-arrows}.

The full cylinder calculation in
\cref{night:P3K.86}, at
\cref{iv:k86:eq:normal-contraction,iv:k86:eq:trace-degrees},
uses the same Hopf-oriented sphere times positive parameter.
Its left map is homotopic in these charts to
\(\cos\theta-\omega\sin\theta\); with outward area
\(\int_{S^2}\omega_{S^2}=4\pi\), its degree is
\[
 \frac1{2\pi^2}\int_0^{2\pi}-\sin^2\theta\,d\theta
                         \int_{S^2}\omega_{S^2}=-2 .
\]
The right map has only radial and parameter variables, so its
third degree is zero.
The inverse cylinder has left degree \(+2\), with the
\hyperref[iv:k70:part:native-ordinary]{source and normal cylinder maps}
of \cref{night:P3K.70}.
Consequently the doubled native pair \((2\mu,0)\)
has ordinary pair \((2\mu+2,0)\).
This is the initial fixed entry used below.

\paragraph{The full prism equations.}\phantomsection\label{iv:k88:part:prisms}
For a current basis \(P\), define
\begin{equation}\label{iv:k88:eq:ZB.5}
 \begin{aligned}
 B_P&=2P^{-1}WP,&
 \ell&=((B_P)_{22}-(B_P)_{21},
              (B_P)_{11}-(B_P)_{12},(B_P)_{22}),\\
 (x,y)^t&=P^{-1}e_2,& w&=(x,y,-x-y),\\
 d&=(-x-2y,-2x-y,x-y),\\
 I_i&=-w_i+d_i(\ell_i+1),&
 J_i&=-w_i-d_i(\ell_i+1).
 \end{aligned}
\end{equation}
Here \(I_i\) is the orbit-map degree and \(J_i\) the stable
derivative degree on the \(i\)-th ordinary product.
Write \(\Delta\) for its derivative vector; this is the
vector denoted \(\delta\) in the ordinary prism equations.
The winding contractions in
\eqref{iv:k88:eq:normal-contraction} give the two orbit axes
\(H_{-1}iH_{-1}^{-1}\) and
\(H_{\ell_i+1}^{-1}iH_{\ell_i+1}\), of degrees
\(1,\ell_i+1\).
The base rotation and conjugate Hopf representative give
the two signs in \(I_i,J_i\), as in
\cref{iv:k86:eq:trace-degrees}.
The two Spin endpoints for a \(2\pi\) physical turn are
both \((-1)^{w_i}\), so their product is one.
The endpoint traces are independent of \(\theta\) and
are capped by \(D_\theta^2\times S_\phi^1\).

In the complex meridian and relative dual bases of
\hyperref[iv:k29:part:duality]{the retained exterior construction} of \cref{iv:correction:P3K.29},
the integral chain
identity \(\partial\Pi=-\Pi\partial\) for the prism operator
\(\Pi\) gives
\begin{equation}\label{iv:k88:eq:ZB.6}
 V(w_i e_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\Delta_i-w_0\Delta_0=J_i-J_0,\qquad i=1,2.
\end{equation}
The doubled-exterior intersection pairing makes \(V\)
symmetric. These are the equations in
\cref{iv:k86:eq:prisms}, with the full units and
closing maps above.

At \(P=I\), the physical weights are \((0,1,-1)\).
The ordinary pair just calculated has variation and
derivative entry \(-2\mu-2\).
Solving \eqref{iv:k88:eq:ZB.6} gives
\begin{equation}\label{iv:k88:eq:ZB.7}
 \begin{gathered}
 c=-2\mu-2,\qquad
 V=\begin{pmatrix}
 c&4a-6&6-4a\\
 4a-6&2b-4&0\\
 6-4a&0&-4
 \end{pmatrix},\\
 \Delta=(c,8-4a-2b,4a-4)^t,\qquad S=0 .
 \end{gathered}
\end{equation}
For the two branches \(b=3-a\), so the second diagonal
and derivative entries are \(2-2a\).
This is the full initial data of
\cref{iv:k86:eq:initial-data}.

\paragraph{The selected ruling and its target.}\phantomsection\label{iv:k88:part:reset}
The common link map, its extension to the base ball and its
inverse are
\begin{equation}\label{iv:k88:eq:link}
 \begin{aligned}
 \mathcal T(\omega,q_H)&=(q_H^{-1}\omega q_H,q_H),\\
 \mathcal T(y,q_H)&=(q_H^{-1}yq_H,q_H),\\
 \mathcal T^{-1}(y',q_H)&=(q_Hy'q_H^{-1},q_H).
 \end{aligned}
\end{equation}
The \hyperref[iv:k23:part:conjugation]{relative conjugation}
in \cref{night:P3K.23} sends the native tuple to
\[
 (\mu_i,\rho_i,S)\longmapsto
                 (-\rho_i,\mu_i+2\rho_i,S+\rho_i).
\]
Use the intermediate complex-meridian reflection
\[
 \mathcal F(x_0+ix_1+jx_2+kx_3)
       =x_0+ix_1+jx_2-kx_3,\qquad
 (y,q_H)\longmapsto(\mathcal F y,\mathcal F q_H).
\]
It is its own inverse and obeys
\(\mathcal F(ab)=\mathcal F(b)\mathcal F(a)\).
Its base and normal determinants are both \(-1\);
their product preserves orientation and extends over
\(D^3\times D^4\).
It exchanges the two free coordinates and keeps the
central coordinate, with the physical transfer
\eqref{iv:k88:eq:physical-return}.

Apply \cref{iv:lemma:cox-ordered-target-frame} with
\((\mathbf k,F,G,T)_{\rm lem}
 =(k,\mathcal F,(\mathcal F,\mathcal F),\mathcal T)\),
where \(k=ij\), and with the same reverse identities.
The source Cox coordinates and their auxiliary parameter
are identical to those in the lemma. On the unit link,
\[
 u_a=a_0+ja_1,\qquad v_c=c_0+j\overline{c_1},\qquad
 \omega=u_aiu_a^{-1},\qquad q_H=u_av_c.
\]
Thus the first product is \(P_+[a,c]=(\omega,q_H)\).
Its inverse uses \(u_a=u_\omega\),
\(v_c=u_\omega^{-1}q_H\), with both complete Hopf charts
in \eqref{iv:cox:eq:hopf-inverses}, and then
\[
 (a_0,a_1,c_0,c_1)
 =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
These are the supplying inverse maps in the stated basis.

Write the target chart in its first-resolution order as
\((\zeta,u,w)=(a'_1/a'_0,a'_0c'_0,a'_0c'_1)\).
The two actual ruling maps are precisely
\[
 \begin{aligned}
 \pi_0(a,c)&=((c_1,c_0),(a_1,a_0)),&
 \pi_0^{-1}(a',c')&=((c'_1,c'_0),(a'_1,a'_0)),\\
 \pi_2(a,c)&=(c,(a_1,a_0)),&
 \pi_2^{-1}(a',c')&=((c'_1,c'_0),a').
 \end{aligned}
\]
Indeed their target triples are
\((c_0/c_1,a_1c_1,a_0c_1)\) and
\((c_1/c_0,a_1c_0,a_0c_0)\).
The source opens are \(a_0c_1\ne0\) and \(a_0c_0\ne0\),
equivalently \(n_1\ne0\) and \(n_0\ne0\).
Both target opens have \(w\ne0\); their inverse triples
are \((u/w,\zeta w,w)\) and \((u/w,w,\zeta w)\),
recovering exactly those source opens.
The complete stable-locus maps carry \(a\ne0\) to
\(c'\ne0\) and \(c\ne0\) to \(a'\ne0\), with the
displayed reciprocal permutations and the supplying
principal-open charts on both full resolutions.

For the full coefficients in \eqref{iv:k88:eq:ZB.4}, the
target Cox lifts and their inverses are
\[
 \begin{aligned}
 \widetilde\Phi_0(a',c')
   &=(Da'_0,(AD)^{-1}a'_1,Ac'_0,c'_1),\\
 \widetilde\Phi_0^{-1}(a',c')
   &=(D^{-1}a'_0,ADa'_1,A^{-1}c'_0,c'_1),\\
 \widetilde\Phi_1(a',c')
   &=((AD)^{-1}a'_0,Aa'_1,Dc'_0,c'_1),\\
 \widetilde\Phi_1^{-1}(a',c')
   &=(ADa'_0,A^{-1}a'_1,D^{-1}c'_0,c'_1).
 \end{aligned}
\]
Every coefficient is evaluated at the preserved height
\(q=a_0a_1c_0c_1=a'_0a'_1c'_0c'_1\).
The equalities
\[
 \pi_{2i}\Phi_i=\widetilde\Phi_i\pi_{2i},\qquad
 \Phi_i^{-1}\pi_{2i}^{-1}
       =\pi_{2i}^{-1}\widetilde\Phi_i^{-1},\qquad i=0,1,
\]
follow in each of the four coordinates. Their quotient
rows are exactly the full \(\widetilde L_i\) already
displayed. On the transported links use
\(P_+\Phi_i^{-1}\) and \(P_+\widetilde\Phi_i^{-1}\),
with inverses \(\Phi_iP_+^{-1}\) and
\(\widetilde\Phi_iP_+^{-1}\). Consequently the full
coefficient square in these products is
\[
 (P_+\widetilde\Phi_i^{-1})\pi_{2i}
            (\Phi_iP_+^{-1})=P_+\pi_{2i}P_+^{-1}.
\]

The Euclidean Cox factor is explicit:
\(N_j=\sqrt{1+|z|^2}\,n_j\), with reciprocal inverse,
and \(r_N=(|N_0|^2+|N_1|^2)^{1/2}>0\).
The radial map is \(N\mapsto(r_N,N/r_N)\), with inverse
\((r_N,e)\mapsto r_Ne\). In a unit Cox representative
the source is \((a,r_Nc)\), with \(|a|=|c|=1\).
On its chart \(a_l\ne0\), the actual native normal vector
is \(n=a_l r_Nc\). For the original positive Hermitian
matrix \(H_l\), its radius and inverse conversion are
\[
 r_H=r_N|a_l|\sqrt{c^*H_lc},\qquad
 r_N=\frac{r_H}{|a_l|\sqrt{c^*H_lc}}.
\]
In the representative \(a=(1,z)/N_z\),
\(N_z=\sqrt{1+|z|^2}\), this is precisely
\(r_N=N_zr_H/\sqrt{c^*H_0c}\), with reciprocal inverse.
On the overlap, \(n^{(1)}=(a_1/a_0)n^{(0)}\) and
\(H_1=|a_1/a_0|^{-2}H_0\), so both radius expressions
agree. The target has the same displayed conversion with
its own \(a'_l,c',H'_l\). Each inverse evaluates this
positive factor at its recovered point; the full metric
and coefficient transport is thereby retained.
For \((e,f)=(1,1)\) or \((0,1)\), permutation gives
\((r_NJ_2^ec,J_2^fa)\), where \(J_2\) swaps the two
coordinates. It sends the rank-one matrix
\(M=r_Nac^t\) to \(J_2^eM^tJ_2^f\).
Auxiliary multiplication by \(r_N^{-1}\) on the first
factor and \(r_N\) on the second gives
\((J_2^ec,r_NJ_2^fa)\). Its reciprocal recovers the
former representative and preserves that transformed
matrix. The height is unchanged throughout. The Cox
radius \(r_N\) is retained, and the displayed full
Hermitian conversion gives the original target radius.
The complete coefficient arrows carry the full polar
factors \(\varpi\) and \(\sigma\) of
\eqref{iv:k88:eq:polar}, with \(\sigma=\varpi^{-1}\)
at corresponding points. The forward normal flow and
backward flow already constructed carry these maps and
their inverses through the original protected collars.

In the post-reflection product put
\[
 y=\mathcal F(q_H^{-1}\omega q_H),\qquad Q=\mathcal Fq_H.
\]
The inverse is \(q_H=\mathcal FQ\),
\(\omega=(\mathcal FQ)(\mathcal Fy)(\mathcal FQ)^{-1}\).
Let \(\beta_{\rm rad}\) and \(b_\pm\) be exactly the
function \(\beta\) and units \(a_\pm\) in
\eqref{iv:cox-target:eq:radial-units}, with the inverse
naming dictionary \(\beta=\beta_{\rm rad}\),
\(a_\pm=b_\pm\). Thus
\[
 b_\pm(y)=\cos\beta_{\rm rad}(|y|)\mathbin\pm
      \frac{y}{|y|}\sin\beta_{\rm rad}(|y|),\qquad b_\pm(0)=1.
\]
The cutoff is zero near the centre and \(\pi/2\) on the
whole supplied boundary collar. Define the target-frame
maps by \((\mathcal A_0,\mathcal A_1)
=(\mathcal R_0,\mathcal R_2)_{\rm lem}\), with inverse
dictionary \((\mathcal R_0,\mathcal R_2)_{\rm lem}
=(\mathcal A_0,\mathcal A_1)\). Explicitly,
\[
 \begin{aligned}
 \mathcal A_0(y,Q)&=(k^{-1}yk,kQk),&
 \mathcal A_0^{-1}(y',Q')&=(ky'k^{-1},k^{-1}Q'k^{-1}),\\
 \mathcal A_1(y,Q)&=(y,b_-(y)Qk),&
 \mathcal A_1^{-1}(y',Q')&=(y',b_+(y')Q'k^{-1}).
 \end{aligned}
\]
The original \(R_0,R_1\) keep their rational ruling
meanings. The actual ordered exterior maps and inverses are
\[
 H_i=\mathcal A_i(\mathcal F,\mathcal F)\mathcal T,
 \qquad
 H_i^{-1}=\mathcal T^{-1}(\mathcal F,\mathcal F)^{-1}
                         \mathcal A_i^{-1},\qquad i=0,1.
\]
They have domain \(D^3\times S^3\) and agree with the
ordered Cox maps on the whole boundary collar, with all
derivatives. The \(\mathcal A_i\) and their reciprocals
have the supplied positive \(D^3\times D^4\) extensions.

For arbitrary four integer weights, use the same angle
\(\phi\) in the common lemma. The target weight rows are
\((C_1,C_0,A_1,A_0)\) and \((C_0,C_1,A_1,A_0)\),
with the inverse permutations above. Under
\(p=e^{i(A_0-A_1)\phi/2}\),
\(t=e^{i(C_0-C_1)\phi/2}\), the target first-product
outside factors are \((t^{-1},p^{-1})\) and
\((t,p^{-1})\). The entire middle exponential of
\eqref{iv:cox-target:eq:angle-square} remains on the
boundary and its radial collar.
For the actual physical cocharacter
\((d_Z,d_\xi)^t=P^{-1}e_2\), the source lifts have weights
\((0,d_Z,-d_Z-d_\xi,d_\xi)\) and
\((0,d_\xi,-d_Z-d_\xi,d_Z)\). Their sums are zero,
so the same square holds on the entire exterior disc.
On the original free physical-circle domain, each extra
target-frame line map is \([x,z]\mapsto[\mathcal A_ix,z]\),
with inverse \([x',z]\mapsto[\mathcal A_i^{-1}x',z]\),
for the original associated character.

The source and target product coordinates use the native
charts, full coefficient pullbacks, metric/polar maps and
normal flows just displayed; their inverse reverses these
steps. To state their effect on every original cap arrow,
write these complete coordinate maps as \(\mathcal P_s\)
and \(\mathcal P_t\), with their source and target subscripts.
For any source, Cartier, period or finite-root arrow
\(\Upsilon_P\), put
\[
 \widehat\Upsilon=\mathcal P_t\Upsilon_P\mathcal P_s^{-1},
 \qquad \widehat F_s=F_{P,s}\mathcal P_s^{-1},\qquad
 \widehat F_t=F_{P,t}\mathcal P_t^{-1}.
\]
Equation \eqref{iv:k88:eq:exterior-square} is then the
exact square \(\widehat F_t\widehat\Upsilon
=\Upsilon_\infty\widehat F_s\), where
\(\Upsilon_\infty\) is the original cap-side arrow.
The additional target frames give
\[
 \widehat\Upsilon'
   =\mathcal A_{i,t}\widehat\Upsilon\mathcal A_{i,s}^{-1},
 \qquad \widehat F'_s=\widehat F_s\mathcal A_{i,s}^{-1},
 \qquad \widehat F'_t=\widehat F_t\mathcal A_{i,t}^{-1}.
\]
Cancellation proves
\(\widehat F'_t\widehat\Upsilon'
=\Upsilon_\infty\widehat F'_s\); the inverse uses
\((\widehat F'_s)^{-1}=\mathcal A_{i,s}\widehat F_s^{-1}\)
and the reverse ordered factors. Thus every original
root character, point/tensor line coefficient, fixed scalar,
norm sign and integral annular closing has the same full
forward and inverse square in the new product frames.

The relative isotopies of \eqref{iv:cox-target:eq:isotopies}
make conjugation by \(\mathcal A_i\) the identity on the
complete marked relative group, including its oriented
central coordinate. Therefore the actual ordered maps give
\begin{equation}\label{iv:k88:eq:ZB.8}
 (\mu_i,\rho_i,S)\longmapsto
                  (\mu_i+2\rho_i,-\rho_i,S+\rho_i).
\end{equation}
Its inverse has the same coordinate formula. The component
\(\mathcal T^{-1}(\mathcal F,\mathcal F)
=(\mathcal F,\mathcal F)\mathcal T\) is the intermediate
link/reflection comparison in
\hyperref[iv:k70:part:ruling-reset]{the ruling calculation}
of \cref{night:P3K.70}. The \(\mathcal A_i\) above give its
exact ordered-target frame, with the same physical/source/cap
convention in \eqref{iv:k86:eq:native-reset}.

Choose curve \(i=0\) for \(Q_0\), or curve \(i=1\)
for \(Q_1\), and write \(c=V_{ii}\), \(e=\Delta_i\).
The single native tuple and its literal double have the
exact dictionary
\begin{equation}\label{iv:k88:eq:double-dictionary}
 c=-2-2\mu_i-2\rho_i,\qquad
 e=-2-2\mu_i+2\rho_i,\qquad
 \rho_i=\frac{e-c}{4},\qquad
 \mu_i=-\frac{c+e+4}{4}.
\end{equation}
The inverse cylinder of degree \(+2\) occurs on both
sides of the ruling map. The target selected curve is
curve two. Substitution of \eqref{iv:k88:eq:ZB.8}
in this dictionary gives
\begin{equation}\label{iv:k88:eq:ZB.9}
 V'_{22}=c,\qquad \Delta'_2=2c-e,\qquad
                       S'=S+(e-c)/4 .
\end{equation}
The coordinate \((e-c)/4\) is the integral free coordinate
of the single native return. Repeating the inverse reset
recovers \(c,e,S\).

Every target in the stated word has nonzero \(w_0,w_1,w_2\),
as proved below. Use its own \(I,J,w\) from
\eqref{iv:k88:eq:ZB.5}, and put
\begin{equation}\label{iv:k88:eq:constants}
 C=w_2^2c-w_2I_2,\qquad E=w_2(2c-e)-J_2 .
\end{equation}
The complete target solution is
\begin{equation}\label{iv:k88:eq:ZB.10}
 V'_{rs}=\frac{I_r}{w_r}\delta_{rs}+\frac{C}{w_rw_s},
 \qquad
 \Delta'_r=\frac{J_r+E}{w_r}\qquad(0\leq r,s\leq2).
\end{equation}
Here \(\delta_{rs}\) is the Kronecker symbol.
Substitution gives all six variation equations, both
derivative equations and the two selected equations.
For uniqueness, put \(z_w=(1/w_0,1/w_1,1/w_2)^t\).
The two prism vectors span \(z_w^\perp\).
A symmetric difference annihilating this plane has image
in its orthogonal line, hence is \(C' z_wz_w^t\).
Its selected diagonal entry is zero, so \(C'=0\).
The derivative difference is \(E'z_w\), and its selected
entry likewise makes \(E'=0\).
This proves uniqueness for all nine integral unknowns.

The source, ruling, normal and cap maps above construct the
target product and its integral variation and derivative.
The unique rational expression
\eqref{iv:k88:eq:ZB.10} consequently equals these integral
invariants. Starting with \eqref{iv:k88:eq:ZB.7},
induction through any finite stated word gives its full
integer matrices, derivative and central sum.
The physical class is then reduced modulo \(28\)
using \eqref{iv:k88:eq:physical-return}.

\paragraph{The words and residue witnesses.}\phantomsection\label{iv:k88:part:witnesses}
For the matrix of a nonempty word write
\[
 P=\begin{pmatrix}u&-r\\j&k\end{pmatrix},\qquad
 u,r>0,\qquad uk+rj=1 .
 \]
The first letter \(Q_0\) has \(u=r=1\).
Right multiplication by \(Q_0\) sends
\((u,r)\) to \((u,r+u)\); right multiplication by
\(Q_1\) sends it to \((u+r,r)\).
Thus every target has
\begin{equation}\label{iv:k88:eq:positive-sector}
             (x,y)=(r,u),\qquad w=(r,u,-r-u),
\end{equation}
and all three target weights are nonzero.
The preceding basis is recovered by right multiplication
by \(Q_0^{-1}\) when \(r\geq u\), and by \(Q_1^{-1}\)
when \(u>r\). These operations replace the positive pair
by \((u,r-u)\) or \((u-r,r)\), strictly decreasing
its sum. On the stated words they remove their last
letter; at \(u=r=1\) the final \(Q_0^{-1}\) returns
to \(I\). This supplies the reverse factorization and
the inverse period and character maps at every step.

The first two length-two words have
\[
 (S_{00},S_{01})=
 \begin{cases}(6,6),&(a,b)=(1,2),\\(9,0),&(a,b)=(2,1),\end{cases}
\]
by \cref{iv:k86:eq:second-increments}.
For the tables, a string \(i_1\cdots i_d\) denotes
\(Q_{i_1}\cdots Q_{i_d}\), read from left to right.
There are \(1+2+\cdots+2^9=1023\) strings beginning
with \(0\) of lengths one through ten.
Apply \eqref{iv:k88:eq:ZB.7}--\eqref{iv:k88:eq:ZB.10}
to this finite set and, in each residue, choose the least
lexicographic tuple
\[
 \left(\max_{r,s}|P_{rs}|,\ \sum_{r,s}|P_{rs}|,
                  \ d,\ P_{11},P_{12},P_{21},P_{22}\right).
\]
The resulting words and integer sums are displayed below.
An entry \((u,v;x,y)\) specifies the two rows of its matrix.
Each step uses the target's own weights and all nine
unknowns; the ordinary and cap maps are the composites
already specified. Every row therefore gives a member
of the stated source family and its oriented return.

\begin{longtable}{@{}rclr@{}}
\caption{Good branch: \(a=1\), \(b=2\).}\label{iv:k88:table:good}\\
\toprule
Class & Word & Basis & \(S\)\\
\midrule
\endfirsthead
\toprule
Class & Word & Basis & \(S\)\\
\midrule
\endhead
0 & \(\mathtt{0}\) & \((1,-1;0,1)\) & 0\\
1 & \(\mathtt{000000}\) & \((1,-6;0,1)\) & 505\\
2 & \(\mathtt{011}\) & \((3,-1;-2,1)\) & 30\\
3 & \(\mathtt{01100}\) & \((3,-7;-2,5)\) & 1375\\
4 & \(\mathtt{000}\) & \((1,-3;0,1)\) & 32\\
5 & \(\mathtt{0111011}\) & \((14,-5;-11,4)\) & 19941\\
6 & \(\mathtt{00}\) & \((1,-2;0,1)\) & 6\\
7 & \(\mathtt{0000000}\) & \((1,-7;0,1)\) & 931\\
8 & \(\mathtt{01111101}\) & \((13,-7;-11,6)\) & 22996\\
9 & \(\mathtt{0110}\) & \((3,-4;-2,3)\) & 289\\
10 & \(\mathtt{001}\) & \((3,-2;-1,1)\) & 66\\
11 & \(\mathtt{000001}\) & \((6,-5;-1,1)\) & 2195\\
12 & \(\mathtt{00111}\) & \((7,-2;-3,1)\) & 936\\
13 & \(\mathtt{000010}\) & \((5,-9;-1,2)\) & 5837\\
14 & \(\mathtt{01111}\) & \((5,-1;-4,1)\) & 210\\
15 & \(\mathtt{011101}\) & \((9,-5;-7,4)\) & 5307\\
16 & \(\mathtt{010001}\) & \((9,-7;-5,4)\) & 8052\\
17 & \(\mathtt{0000}\) & \((1,-4;0,1)\) & 101\\
18 & \(\mathtt{0111110}\) & \((6,-7;-5,6)\) & 3826\\
19 & \(\mathtt{011100}\) & \((4,-9;-3,7)\) & 4079\\
20 & \(\mathtt{011111111}\) & \((9,-1;-8,1)\) & 1980\\
21 & \(\mathtt{00000}\) & \((1,-5;0,1)\) & 245\\
22 & \(\mathtt{0001}\) & \((4,-3;-1,1)\) & 302\\
23 & \(\mathtt{00010}\) & \((4,-7;-1,2)\) & 2039\\
24 & \(\mathtt{0101}\) & \((5,-3;-3,2)\) & 500\\
25 & \(\mathtt{01110}\) & \((4,-5;-3,4)\) & 837\\
26 & \(\mathtt{0011}\) & \((5,-2;-2,1)\) & 306\\
27 & \(\mathtt{00101}\) & \((8,-5;-3,2)\) & 3639\\
\bottomrule
\end{longtable}

\begin{longtable}{@{}rclr@{}}
\caption{Reduced branch: \(a=2\), \(b=1\).}\label{iv:k88:table:reduced}\\
\toprule
Class & Word & Basis & \(S\)\\
\midrule
\endfirsthead
\toprule
Class & Word & Basis & \(S\)\\
\midrule
\endhead
0 & \(\mathtt{0}\) & \((1,-1;0,1)\) & 0\\
1 & \(\mathtt{00010}\) & \((4,-7;-1,2)\) & 2521\\
2 & \(\mathtt{000000000}\) & \((1,-9;0,1)\) & 4062\\
3 & \(\mathtt{011110}\) & \((5,-6;-4,5)\) & 87\\
4 & \(\mathtt{01110}\) & \((4,-5;-3,4)\) & 60\\
5 & \(\mathtt{0101}\) & \((5,-3;-3,2)\) & 145\\
6 & \(\mathtt{01100}\) & \((3,-7;-2,5)\) & 230\\
7 & \(\mathtt{001}\) & \((3,-2;-1,1)\) & 63\\
8 & \(\mathtt{01101}\) & \((7,-4;-5,3)\) & 260\\
9 & \(\mathtt{00}\) & \((1,-2;0,1)\) & 9\\
10 & \(\mathtt{0110}\) & \((3,-4;-2,3)\) & 38\\
11 & \(\mathtt{0100}\) & \((2,-5;-1,3)\) & 123\\
12 & \(\mathtt{0100011}\) & \((16,-7;-9,4)\) & 15804\\
13 & \(\mathtt{00001}\) & \((5,-4;-1,1)\) & 1273\\
14 & \(\mathtt{00000000}\) & \((1,-8;0,1)\) & 2534\\
15 & \(\mathtt{0001}\) & \((4,-3;-1,1)\) & 379\\
16 & \(\mathtt{000000}\) & \((1,-6;0,1)\) & 800\\
17 & \(\mathtt{0000}\) & \((1,-4;0,1)\) & 157\\
18 & \(\mathtt{00111}\) & \((7,-2;-3,1)\) & 690\\
19 & \(\mathtt{0011110}\) & \((9,-11;-4,5)\) & 13935\\
20 & \(\mathtt{0110111}\) & \((15,-4;-11,3)\) & 2680\\
21 & \(\mathtt{000}\) & \((1,-3;0,1)\) & 49\\
22 & \(\mathtt{0011}\) & \((5,-2;-2,1)\) & 246\\
23 & \(\mathtt{0100000}\) & \((2,-11;-1,6)\) & 2235\\
24 & \(\mathtt{0000010}\) & \((6,-11;-1,2)\) & 19540\\
25 & \(\mathtt{000010}\) & \((5,-9;-1,2)\) & 8005\\
26 & \(\mathtt{00110}\) & \((5,-7;-2,3)\) & 2070\\
27 & \(\mathtt{00101}\) & \((8,-5;-3,2)\) & 3303\\
\bottomrule
\end{longtable}

The two tables contain one entry in every residue
\(0,\ldots,27\). Together with the integral construction
and \eqref{iv:k88:eq:physical-return}, they prove the
claimed surjectivity for both fixed-scalar branches,
with both norm signs and all prescribed cap characters
and annular cochains.
\end{proof}

\subsection{Vertical source-zero fan characteristics}
\label{iv:sec:source-zero-vertical-all-fans-remainder}

\begin{theorem}[Integer characteristics of source-zero vertical fans]\hypertarget{tag-02W2}{}\label{night:P3K.89}
\StatementRecord{night:P3K.89}{proved}{02W2}{\SeriesRef{night:P3F.9}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.30}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.72}, \SeriesRef{night:P3K.82}, \SeriesRef{night:P3K.86}}
Consider the source-zero families of
\cref{night:P3K.80,night:P3K.83}, with source
\begin{equation}\label{iv:k89:eq:source}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad
 G=(0,v),\qquad q=T-(v^2-2v).
\end{equation}
Their two branches have
\begin{equation}\label{iv:k89:eq:branches}
 (a,b,m,\mu_0)=(1,2,4p,1)
 \quad\hbox{or}\quad(2,1,4p-1,0),
 \qquad p\in\mathbb Z_{\geq1}.
\end{equation}
Use the source line \(\mathcal O([aG]-[O])\), suspension over
\(-bG\), either one-cap norm sign, and every finite character
and integral annular cochain of those constructions. Choose a
small positive source circle \(v=v_*e^{2\pi i\theta}\),
\(0\leq\theta\leq1\), and a nonzero scalar in their common
contracting range. For every \(j\in\mathbb Z\), use the
physical-vertical fan \(T_j=T(e_1+je_2,e_2)\), and put
\begin{equation}\label{iv:k89:eq:polynomial}
 P_b(j)=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2}.
\end{equation}
The fixed-scalar source loop has physical characteristic pair,
native free pair and integer index
\begin{equation}\label{iv:k89:eq:fixed-pair}
 \begin{gathered}
 (k_j,\ell_j)=(\mu_0+6P_b(j),4\mu_0),\qquad
 (\mu_j,\nu_j)=(\mu_0,6P_b(j)),\\
 A_j=(4k_j-\ell_j)/24=P_b(j).
 \end{gathered}
\end{equation}

For the coupled construction
\(\lambda(v)=\lambda_0v^{cm}\), \(c\in\mathbb Z_{\geq1}\),
choose \(\lambda_0\) so that the full source and root norm
shells remain in that contracting range. The same formulas
also apply to every integer winding \(c\) in the independent
root-scalar phase family over that source annulus. This latter
family is defined by
\(r(\theta)=v_*^cr_0e^{2\pi ic\theta}\),
\(r_0^m=\lambda_0\), at an amplitude in the common contracting
range. With the source, root, line and closing maps of
\eqref{iv:k89:eq:VZ.30}--\eqref{iv:k89:eq:VZ.36}, its integers are
\begin{equation}\label{iv:k89:eq:coupled-pair}
 \begin{aligned}
 k_j&=\mu_0+6P_b(j)+c[3H-3m j(j-1)],\\
 \ell_j&=4\mu_0+24cp,\qquad \mu_j=\mu_0+6cp,\\
 A_j&=P_b(j)+c\left((a-1)(3p-1)-m\binom j2\right),
 \qquad \nu_j=6A_j,
 \end{aligned}
\end{equation}
where \(H=2p\) in the first branch and \(H=8p-2\) in the
second. The oriented sphere return is \(A_j\bmod28\).
For the literal parameter double, put \(t=cm-1\). Its ordinary
fixed variation and stable-derivative entries are
\begin{equation}\label{iv:k89:eq:ordinary-pair}
 V_{00}=2t-2\mu_j-12A_j,\qquad
 \Delta_0=2t-2\mu_j+12A_j.
\end{equation}
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{Full periods and the source comparison.}\phantomsection\label{iv:k89:part:source}

Write \(\xi\) for the line coefficient in the source maps,
and \(\upsilon\) for the unit multiplying it under the source
period \(h\). Thus \(\xi=V\) and \(\upsilon=\alpha\) in the
period notation of \cref{night:P3K.55}; the inverse dictionary
is \(V=\xi\), \(\alpha=\upsilon\).
The four full units on the cusp disc times the source annulus are
\begin{equation}\label{iv:k89:eq:periods}
 \begin{gathered}
 h:(Z,\xi)\longmapsto(\kappa qZ,\upsilon\xi),\qquad
 B:(Z,\xi)\longmapsto(gZ,q\eta\xi),\\
 \operatorname{wind}_\theta(\kappa,\upsilon,g,\eta)
                    =(1,-a,b,-2),\qquad ab=2,\quad a+b=3.
 \end{gathered}
\end{equation}
The point-line and tensor-line charts, both reduced Cartier
factors, and the finite-root maps are those in
\cref{iv:eq:K80:SZ14,iv:eq:K80:SZ15,iv:eq:K80:SZ16,iv:eq:K80:SZ17,iv:eq:K80:SZ18,iv:eq:K80:root-square}.
In particular the tensor primitive is
\[
 (P,w)\longmapsto\left(P-G,\frac{w}{X(P-G)^a}\right),
 \qquad
 (P,w)\longmapsto(P+G,X(P)^a w)
\]
in the reverse direction. For \(a=2\), conjugating both
arrows by the Cartier multiplication
\(w\mapsto X(P-G)w\), with reciprocal inverse, gives the
point-line arrows. The full suspension is
\(2(-1)^{b+1}\lambda q\) times the \(b\)-th power of the
tensor primitive. These identities fix the units and their
source dependence in \eqref{iv:k89:eq:periods}.

The character and period maps for the vertical fan are
\[
 (Z,\xi)\longmapsto(Z,\xi_j)=(Z,Z^{-j}\xi),\qquad
 (h,B)\longmapsto(h_j,B)=(hB^j,B).
\]
Their inverses are \(\xi=Z^j\xi_j\) and \(h=h_jB^{-j}\).
On the toric charts the exponent map is the integral inverse
of the basis matrix
\(\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\);
it identifies each character semigroup with the semigroup of
the corresponding transformed cone. Thus the maps and their
inverses extend through the vertical fan charts. Substitution
in both periods gives
\begin{equation}\label{iv:k89:eq:VZ.1}
 Q_j=\kappa qg^j,\qquad
 \upsilon_j=\upsilon\eta^j\kappa^{-j}g^{-j^2},\qquad
 g_j=g,\qquad\eta_j=\eta g^{-j}.
\end{equation}
Consequently the full winding matrix is
\begin{equation}\label{iv:k89:eq:VZ.2}
 W_j=
 \begin{pmatrix}
 1+bj&b\\-a-3j-bj^2&-2-bj
 \end{pmatrix}
 =\binom{1}{-a-j}(1+bj,\ b).
\end{equation}
For example the bottom-right entry of the product is
\(-ab-bj=-2-bj\), and its bottom-left entry is
\(-a-(1+ab)j-bj^2\). This proves the factorization for both
branches.

Put \(Q(q,v)=\kappa(q,v)q\). Define the source-base map
\(\phi_j(q,v)=(q',v)\) by
\begin{equation}\label{iv:k89:eq:VZ.3}
 Q(q',v)=Q(q,v)g(q,v)^j,\qquad
 q'=a_j(q,v)q,\qquad a_j(0,v)=g(0,v)^j.
\end{equation}
At \(q=0\), \(Q_q=\kappa(0,v)\ne0\). The inverse function
theorem, uniformly on the compact parameter annulus, therefore
gives a holomorphic \(\phi_j\) and a holomorphic inverse
\((q',v)\mapsto(\widehat\phi_j(q',v),v)\) on a common small
disc and its image. Uniqueness makes these maps periodic in
the source parameter. Both keep the marked Tate coordinate
\(Z\), since their Tate parameters agree exactly.

The remaining source suspension is carried by the unit
\(\varphi_j(q,v)=g(q',v)/g(q,v)\). It equals one on \(q=0\).
Its holomorphic logarithm \(\sigma_j\), with \(\sigma_j(0,v)=0\), is
single-valued on a smaller disc times the whole parameter
annulus. One explicit definition is the path integral of
\(\partial_q\varphi_j/\varphi_j\) from \(0\) to \(q\).
The suspension map and its reciprocal are
\begin{equation}\label{iv:k89:eq:VZ.4}
 \begin{aligned}
 (Z,\gamma_j,q,v)&\longmapsto
       (e^{\gamma_j\sigma_j(q,v)}Z,\gamma_j,q',v),\\
 (Z',\gamma_j,q',v)&\longmapsto
       (e^{-\gamma_j\sigma_j(\widehat\phi_j(q',v),v)}Z',
                       \gamma_j,\widehat\phi_j(q',v),v).
 \end{aligned}
\end{equation}
Their suspension endpoint identity is
\[
 e^{(\gamma_j+1)\sigma_j}g(q,v)
                  =g(q',v)e^{\gamma_j\sigma_j}.
\]
On the node charts, multiplication by \(e^{\gamma_j\sigma_j}\)
on one normal coordinate and its reciprocal on the other
preserves the node equation. The maps are the identity on
the fixed locus because \(\sigma_j(0,v)=0\).
The nonzero winding of \(g\) remains in
\eqref{iv:k89:eq:VZ.2}; this construction uses the logarithm
of its displayed ratio.

Here is the orbit-height comparison. In the regular annulus
write \(L_Q=\log|Q_j|\), \(L_a=\log|\upsilon_j|\),
\(L_g=\log|g|\), \(L_S=\log|q\eta_j|\). The contracting
period coefficient and its denominator are
\begin{equation}\label{iv:k89:eq:height}
 \gamma_j=
 \frac{L_Q\log|\xi_j|-L_a\log|Z|}
      {L_QL_S-L_aL_g},\qquad
 L_QL_S-L_aL_g=(\log|q|)^2+O(|\log|q||).
\end{equation}
Substitution of \(h_j\) leaves this coefficient unchanged;
substitution of \(B\) adds one. These identities follow by
adding the corresponding column of the logarithmic norm
matrix to its numerator. The inverse norm coordinates are
obtained by inverting that same two-by-two matrix.

In the two quotient charts of \cref{night:P3F.9}, with
\(R=|z|^2>0\), the coordinates satisfy
\[
 2b_0=R-|y|^2/R,\qquad
 2b_1=|x|^2R-R^{-1},\qquad
 \frac{db_1}{db_0}
     =\frac{|x|^2+R^{-2}}{1+|y|^2R^{-2}}>0.
\]
The contracting coefficient has the opposite orientation to
these increasing moment coordinates. On the conifold interval
take
\[
 \gamma_j=\frac12-\varepsilon\frac{R-1}{R+1},
 \qquad0<\varepsilon<\frac14.
\]
Its endpoint values are \(1/2+\varepsilon,1/2-\varepsilon\).
Since \(b_0=R/2\) at the first endpoint and
\(b_1=-1/(2R)\) at the second, both endpoint derivatives
are \(-4\varepsilon\). The second fixed-sphere chart is
the \(h_j^{-1}\) translate, whose gamma change is zero by
\eqref{iv:k89:eq:height}. Thus the two node preimages have
distinct lifts in this one short real interval.

Extend each decreasing coordinate to the two free half-lines,
and interpolate its lifted coordinate with
\eqref{iv:k89:eq:height} using a partition equal to one on the
protected outer collar. The derivatives stay negative and
the lifts commute with addition of one. The source
normalization is injective away from its two node preimages;
convex interpolation of the fixed-sphere heights therefore
stays embedded. Its velocity extends to a tube and then by a
cutoff. Forward and backward flows give inverse graph
comparisons, periodic in \(v\). The norm factors in
\eqref{iv:k89:eq:height} carry the complete physical-line
norms through these maps.

In the native fixed star \(q=Zn_0n_1\), the source map is
\begin{equation}\label{iv:k89:eq:VZ.5}
 (Z,n_0,n_1)\longmapsto
       (Z,a_j(q,v)n_0,n_1).
\end{equation}
Its target height is \(q'=a_jq\). Its inverse first sets
\(q=\widehat\phi_j(q',v)\) and then divides \(n_0'\) by
\(a_j(q,v)\). It agrees in the second chart
\((Z^{-1},Zn_0,Zn_1)\). The character shear carries the
positive spinor bundle by the Cartier map
\[
 E_j=E_0\otimes\mathcal O(j(D_0-D_\infty))
       \longrightarrow E_0,\qquad w\longmapsto Z^j w.
\]
For branch equations \(x,y\) with \(Z=x/y\), it sends
\((x^{-j-1}y^j,x^{-j}y^{j+1})\) to \((1/x,y)\).
Multiplication by \(Z^{-j}\) gives the inverse in those
nonzero bundle frames, including along the branch divisors.
Conjugation by this bundle map carries the adjoint normal
bundle and has the reciprocal conjugation as inverse, as in
\eqref{iv:k63:eq:SQ.8} and \eqref{iv:k72:eq:SI.12}.
The source map \eqref{iv:k89:eq:VZ.5} contributes the
normal coefficient \(a_j(0,v)=g(0,v)^j\).

The complete normal germ is carried as well. Rescaling the
two normal coordinates by \(s>0\) gives
\((Z,n_0,n_1)\mapsto(Z,a_j(s^2q,v)n_0,n_1)\), whose
smooth limit at \(s=0\) is its normal linear map. The inverse
uses the inverse source-height map for that value of \(s\).
On a uniform compact tube these maps give a time-dependent
velocity; a cutoff extends it over the surrounding collar,
and its backward flow is the inverse. Source functions and
line frames are transported by composition with those
inverse maps. This comparison fixes the complete outer
source and cap maps while carrying every normal derivative.

\paragraph{The normal phase and its Hopf degree.}\phantomsection\label{iv:k89:part:hopf}

Set
\[
 e(Z)=\frac{1+\mathbf jZ}{\sqrt{1+|Z|^2}},\qquad
 \omega=eie^{-1},\qquad
 w=n_0+\mathbf j\overline{n_1},\qquad q_H=ew.
\]
The inverse coefficient map is \(w=e^{-1}q_H\).
The quaternion \(e\) and the Hopf base \(\omega\) are the
objects denoted by \(u,h\) in the native-frame notation;
the period \(h\) continues to denote
\eqref{iv:k89:eq:periods}. Carry the initial normal factor
\(g(0,v_*)^j\) into both reference frames. The remaining
based coefficient is
\[
 \varpi_j(v)=\frac{g(0,v)^j}{g(0,v_*)^j},\qquad
 \varpi_j(v_*)=1.
\]
Its positive modulus is carried by
\((n_0,n_1)\mapsto(|\varpi_j|^s n_0,n_1)\),
\(0\leq s\leq1\), with inverse exponent \(-s\); the
Hermitian norm and link radius are transported through
these maps. On the parameter cut choose the unique real
phase \(\psi(0)=0\) with
\(\varpi_j/|\varpi_j|=e^{i\psi}\).
It has \(\psi(1)=2\pi bj\).
For \(l_\theta=e^{i\psi/2}\), multiplication of \(n_0\)
by \(e^{i\psi}\) is exactly
\begin{equation}\label{iv:k89:eq:VZ.6}
 w'=l_\theta w l_\theta,\qquad
 q_H'=e^{\omega\psi/2}q_H e^{i\psi/2}.
\end{equation}
The inverse uses \(-\psi\) in both factors.
At \(\theta=1\) both half-phases equal \((-1)^{bj}\),
so the displayed map closes. For the orbit normal sphere
\(y=q_Hiq_H^{-1}\), its action is
\(y\mapsto\operatorname{Ad}(e^{\omega\psi/2})y\).

The map \(\mathcal S_\theta(q_H)=l_\theta q_Hl_\theta\)
is independent of \(\omega\) and extends across the whole
base ball \(D^3_\omega\); its inverse has \(l_\theta^{-1}\)
on each side. Factoring \eqref{iv:k89:eq:VZ.6} through
\(\mathcal S_\theta\) leaves the coordinate arrow
\begin{equation}\label{iv:k89:eq:VZ.7}
 q_H\longmapsto\mathcal K_j(\omega,\theta)q_H,\qquad
 \mathcal K_j=e^{\omega\psi/2}e^{-i\psi/2},\qquad
 \mathcal K_j^{-1}=e^{i\psi/2}e^{-\omega\psi/2}.
\end{equation}
Put \(N=bj\) and \(f(\theta)=\psi(\theta)-2\pi N\theta\).
The function \(f\) is periodic and has the chosen base value
zero. Replacing \(\psi\) by
\(2\pi N\theta+s f(\theta)\) gives a homotopy with the
same endpoint maps, down to
\[
 (\omega,\theta)\longmapsto
            e^{\pi N\theta\omega}e^{-\pi N\theta i}.
\]
For \(N>0\), the preimages of \(-1\) are
\(\omega=-i\), \(\theta=(2r+1)/(2N)\), \(0\leq r<N\).
For \(N<0\) they have \(N\leq r<0\); for \(N=0\) the
map is constant. At every nonconstant preimage, in the
outward domain basis \((\mathbf j,-\mathbf k,\partial_\theta)\),
the differential has columns
\((\mathbf k,\mathbf j,2\pi N i)\). Relative to the
positive target basis \((i,\mathbf j,-\mathbf k)\) at
\(-1\), its determinant is \(2\pi N\). There are
\(|N|\) preimages with this common sign. Therefore
\begin{equation}\label{iv:k89:eq:VZ.8}
                         \deg\mathcal K_j=bj .
\end{equation}
At \(Z=0\), the derivatives of \(\omega\) in the
\((\Re Z,\Im Z)\) directions are
\((-2\mathbf k,-2\mathbf j)\). Their determinant in the
outward \((\mathbf j,\mathbf k)\) basis at \(i\) is
\(-4\). Hence the complex fixed-curve orientation is
\(-S^2_\omega\), with the source and Hopf coordinates
related by the displayed map.

\paragraph{Integral line and boundary comparisons.}\phantomsection\label{iv:k89:part:line}

Use \(u,s,d,\gamma\) for the real coefficients of the
vanishing source period, \(h\), the physical delta period
and \(B\), respectively. The coefficient \(s\) belongs to the source period \(h\);
the integer \(t=cm-1\) belongs to the ordinary return below.
The full logarithmic period matrix determines these
coefficients and their inverse. On a cut write
\[
 \binom{z}{\ell}
 =u\binom10+s\binom{\tau}{\varrho}
               +d\binom01+\gamma\binom{\Gamma}{\zeta},
 \quad
 \begin{array}{ll}
 z=\log Z/(2\pi i),&\ell=\log\xi/(2\pi i),\\
 \tau=\log(\kappa q)/(2\pi i),&
 \varrho=\log\upsilon/(2\pi i),\\
 \Gamma=\log g/(2\pi i),&\zeta=\log(q\eta)/(2\pi i).
 \end{array}
\]
With \(D=\Im\tau\,\Im\zeta-\Im\varrho\,\Im \Gamma\ne0\),
the inverse coefficients are
\[
 s=\frac{\Im\zeta\,\Im z-\Im \Gamma\,\Im\ell}{D},\qquad
 \gamma=\frac{-\Im\varrho\,\Im z+\Im\tau\,\Im\ell}{D},
\]
\[
 u=\Re z-\Re\tau\,s-\Re \Gamma\,\gamma,\qquad
 d=\Re\ell-\Re\varrho\,s-\Re\zeta\,\gamma.
\]
The same matrix with \eqref{iv:k89:eq:VZ.1} gives the
new coefficients. Direct substitution yields
\begin{equation}\label{iv:k89:eq:VZ.9}
 u_j=u,\qquad s_j=s,\qquad
 \gamma_j=\gamma-js,\qquad d_j=d-ju.
\end{equation}
The inverse adds \(js_j\) to \(\gamma_j\) and \(ju_j\)
to \(d_j\). These equalities carry both the full line character
and the source periods.

Let \(\alpha=\arg q/(2\pi)\). Denote the period-one
coefficient connections by \(\mathcal R\), to distinguish
them from the integer index \(A_j\). For \(U=M^*\), their
integral parts are
\begin{equation}\label{iv:k89:eq:VZ.10}
 \begin{aligned}
 \mathcal R_0&=dd+(\alpha-2\theta)d\gamma-a\theta\,ds,\\
 \mathcal R_j&=dd_j+(\alpha-(2+bj)\theta)d\gamma_j
                         -(a+3j+bj^2)\theta\,ds .
 \end{aligned}
\end{equation}
The convention is \(\nabla=d-2\pi i\mathcal R\), so
\(c_1(\nabla)=d\mathcal R\). The complete connections are
\[
 \mathcal R_0=dd+\Re\varrho\,ds+\Re\zeta\,d\gamma,\qquad
 \mathcal R_j=dd_j+\Re\varrho_j\,ds+\Re\zeta_j\,d\gamma_j,
\]
where \(\varrho_j=\log\upsilon_j/(2\pi i)\) and
\(\zeta_j=\log(q\eta_j)/(2\pi i)\), with their inherited
cut values. In the original coefficients
the difference is
\begin{equation}\label{iv:k89:eq:VZ.11}
 \mathcal R_j-\mathcal R_0
       =-j\{du+(\alpha+\theta)ds+b\theta\,d\gamma\}.
\end{equation}
With all units included the difference is exactly
\(-j(du+\Re\tau\,ds+\Re \Gamma\,d\gamma)\):
the identities
\(\varrho_j-\varrho-j\zeta_j=-j\tau\) and
\(\zeta_j-\zeta=-j\Gamma\) prove it in the full logarithmic
matrix. A positive \(q\)
turn sends \(u\) to \(u-s\); a positive theta turn sends
it to \(u-s-b\gamma\). The changes
\(\Re\tau\mapsto\Re\tau+1\) and
\((\Re\tau,\Re \Gamma)\mapsto(\Re\tau+1,\Re \Gamma+b)\)
make this form invariant in each case.

Under \(\phi_j\), the target phase is
\(\alpha'=\alpha+bj\theta\) plus the phase of its
zero-winding unit. The reference connection at \(q'\),
in the new coefficients, has integral part
\[
 \mathcal R_{0,q'}=dd_j+(\alpha+(bj-2)\theta)d\gamma_j
                                             -a\theta\,ds.
\]
Consequently
\begin{equation}\label{iv:k89:eq:VZ.12}
 \mathcal R_j-\mathcal R_{0,q'}
       =-(3j+bj^2)\theta\,ds-2bj\theta\,d\gamma_j
                     +\text{the full unit one-form}.
\end{equation}
Here the full reference connection is
\(dd_j+\Re\varrho(q',v)\,ds+\Re\zeta(q',v)\,d\gamma_j\).
Put \(z_v=v/v_*\), which has winding one. The two
nonvanishing zero-winding ratios
\[
 \frac{\upsilon_j(q,v)}{\upsilon(q',v)}
           z_v^{\,3j+bj^2},\qquad
 \frac{q\eta_j(q,v)}{q'\eta(q',v)}
           z_v^{\,2bj}
\]
have logarithms \(f_h,f_B\) with chosen values at
\((q,v)=(0,v_*)\); \(q/q'=a_j^{-1}\) extends there.
The last one-form in \eqref{iv:k89:eq:VZ.12} is
\(\Re(f_h/(2\pi i))\,ds+\Re(f_B/(2\pi i))\,d\gamma_j\).
This gives its complete coefficients, including the
nonzero base values. The suspension ratio
\(\sigma_j\) in \eqref{iv:k89:eq:VZ.4} carries the
source coordinates in the same boundary comparison.

Let \(\beta\) be the source graph map with outer value
\(s\). On the Lefschetz two-handle, its attaching
vanishing circle is the \(u\)-circle, on which \(s\)
is constant. Extend its real lift over that handle
and use a collar cutoff. The gamma map has the
short-interval lift already constructed on the fixed
sphere. Choose nested tubes \(U_0\subset U_1\subset U_2\)
so that every surgery and connection change is inside
\(U_1\), and make both maps constant on \(U_2\) by
their real lifts. They extend constantly over the
base-ball cap. On the theta cut the coefficient
gluings \(w\mapsto e^{2\pi i\beta}w\) and
\(w\mapsto e^{2\pi i\gamma}w\) define lines
\(\mathcal T_\beta,\mathcal T_\gamma\), with
\begin{equation}\label{iv:k89:eq:VZ.13}
 \Xi=d\theta\wedge d\beta,\qquad
 \Psi=d\theta\wedge d\gamma,\qquad
 \Xi^2=\Xi\Psi=\Psi^2=0 .
\end{equation}
For example their cut connections are
\(d-2\pi i\theta\,d\beta\) and
\(d-2\pi i\theta\,d\gamma\).

Use the common source piece completed with the
constant-in-\(\omega\) cap map \(\mathcal S_\theta\).
Write \(L_j\) for the line on this model completion
whose restriction to the punctured piece is \(U_j\)
under the source and line maps above. Its reference is
\(U_{0,q'}\). The source-family cap map on the same inner
boundary is \(\mathcal K_j\mathcal S_\theta\);
this precise residual clutch is evaluated in the
\hyperref[iv:k89:part:cap]{cap comparison} below.
The tensor isomorphism on the model completion is
\begin{equation}\label{iv:k89:eq:VZ.14}
 L_j\simeq U_{0,q'}\otimes
          \mathcal T_\beta^{-(3j+bj^2)}
                    \otimes\mathcal T_\gamma^{-2bj}.
\end{equation}

Here are the integral group and boundary maps proving
this isomorphism. The nodal source retracts onto
\(S^2\vee S^1_\beta\). Removing the fixed graph adds
one normal meridian in the Thom sequence: the map
from the regular fibre times gamma to \(H_0(F)\)
is zero because that representative misses \(F\).
Attaching \(D^3\times S^2\) identifies the two
normal meridians and kills the primitive fibre.
Thus the completed piece has
\[
 H_1=\mathbb Z\langle\beta,\gamma\rangle,\qquad
 H_2=\mathbb Z\langle\text{meridian},\beta\times\gamma\rangle.
\]
The theta maps fix both graph circles and the oriented
meridian. A regular period torus has line evaluation
zero, because its primitive physical period admits
the section obtained from the full real period
matrix. The meridian evaluation is one, so the theta
map cannot add a meridian to that torus. The Wang
sequence therefore adds the ordered classes
\(\theta\times\beta\) and \(\theta\times\gamma\),
with free integral groups. On these four classes the
line difference has respective evaluations
\[
 0,\quad0,\quad -(3j+bj^2),\quad-2bj.
\]
These are exactly \eqref{iv:k89:eq:VZ.12}. Interchanging
either ordered product multiplies its evaluation by
\(-1\): the swap has derivative
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
and determinant \(-1\). Its line map leaves the
complex coefficient unchanged. This gives the same
ordered convention as
\cref{iv:claim:K72:ordered-wang-evaluation}.

The outer boundary has
\[
 H_1(\mathcal B)=\mathbb Z\langle\alpha,\theta,s,\gamma\rangle,
 \qquad
 \operatorname{im}H^1(C)=
             \mathbb Z\langle d\theta,d\beta,d\gamma\rangle.
\]
The \(q\) monodromy kills \(u\) primitively. At one
theta choose a free Tate section with \(|Z_*|=1\),
\(\gamma=s=0\), avoiding the finitely many marked
sections and the fixed graph. Its \(q\)-disc remains
free and its source map is \(q\mapsto q'\). The
line arrow \(Z_*^{-j}\), its reciprocal and the
two constant graph tensor frames extend on the
whole disc. Thus the prescribed boundary ratio has
zero winding in the sole remaining alpha direction.

For completeness, form the Hom line of the two
sides of \eqref{iv:k89:eq:VZ.14}. On a good cover its
real overlap logarithms have an integral coboundary
two-cocycle. The four evaluations just computed
make its integral class zero; subtract an integral
one-cochain with that coboundary. If
\(e_l=e^{2\pi i r_{il}}e_i\) are the resulting
frames, a subordinate partition \(\rho_k\) gives
\(a_i=\sum_k\rho_k r_{ki}\) and
\(a_l-a_i=r_{il}\).
The equalities
\[
 e=e^{-2\pi i a_i}e_i=e^{-2\pi i a_l}e_l
\]
give a global nonzero frame. Its reciprocal
coefficients give the inverse line map. Remove
the extending integer theta, beta and gamma
characters from its outer ratio; the remaining
ratio has a real logarithm, which extends by a
collar cutoff. Multiplying by its exponential,
and by the reciprocal for the inverse, gives
exactly the outer arrow
\eqref{iv:k89:eq:VZ.9}--\eqref{iv:k89:eq:VZ.12}.
On the inner boundary the comparison is
\(\mathcal S_\theta\); composing with
\(\mathcal K_j\) restores the full source-family cap
arrow \eqref{iv:k89:eq:VZ.6}.

\paragraph{The tangent connection on the whole collar.}\phantomsection\label{iv:k89:part:tangent}

Write \(x=\log|q|\), so that the radial variable is
distinct from the root scalar \(r\). On a parameter
cut put \(\Gamma=\log g/(2\pi i)\) as above and
\(\delta \Gamma=\sigma_j/(2\pi i)\).
The latter is periodic and vanishes on \(q=0\).
In the invariant coframe
\(\omega_0=du+\Re\tau\,ds+\Re \Gamma\,d\gamma\), the
source and suspension maps give exactly
\begin{equation}\label{iv:k89:eq:VZ.15}
 \omega_0'=\omega_0+\Re\delta \Gamma(d\gamma-j\,ds),
 \qquad ds'=ds,\qquad d\gamma'=d\gamma-j\,ds.
\end{equation}
Indeed the target Tate logarithm is \(\tau+j\Gamma\),
the target suspension logarithm is \(\Gamma+\delta \Gamma\),
and the source coefficient \(u\) is unchanged by
\eqref{iv:k89:eq:VZ.4}. The inverse coframe equations
are \(ds=ds'\), \(d\gamma=d\gamma'+j\,ds'\) and
\(\omega_0=\omega_0'-\Re\delta \Gamma\,d\gamma'\).
The full base map is
\begin{equation}\label{iv:k89:eq:VZ.16}
 x'=x+\log|a_j|,\qquad
 \alpha'=\alpha+\frac{\arg a_j}{2\pi},\qquad
 \theta'=\theta .
\end{equation}
Its inverse is the base map \(\widehat\phi_j\) in
\eqref{iv:k89:eq:VZ.3}. The phase is cut-valued but
all its derivatives are single-valued; its theta
increment is \(bj\).

In the order \((\omega_0,s,\gamma)\), the source
coframe block is
\begin{equation}\label{iv:k89:eq:VZ.17}
 S=
 \begin{pmatrix}
 1&-j\Re\delta \Gamma&\Re\delta \Gamma\\
 0&1&0\\
 0&-j&1
 \end{pmatrix}.
\end{equation}
The base block, in the order \((x,\alpha,\theta)\),
is
\[
 J_\phi=
 \begin{pmatrix}
 1+\partial_x\log|a_j|&
       \partial_\alpha\log|a_j|&\partial_\theta\log|a_j|\\
 \partial_x\arg(a_j)/(2\pi)&
       1+\partial_\alpha\arg(a_j)/(2\pi)&
                                      \partial_\theta\arg(a_j)/(2\pi)\\
 0&0&1
 \end{pmatrix}.
\]
The holomorphic inverse \(\widehat\phi_j\) gives its
inverse derivative, at the target point. Its determinant
is
\(\left|q\,\partial_q q'/q'\right|^2>0\).
Thus the full six-dimensional map preserves the
orientation of the comparison. The prescribed
real-period coordinates hold on the whole outer
collar, so its matrix in these coframes is the
block diagonal matrix \(S\oplus J_\phi\).
Writing the same derivative in source-coordinate
frames introduces the derivatives of the period
matrix in the off-diagonal block; conjugation by
that full coframe change gives exactly this matrix.

Order the source block instead as
\((\omega_0,\gamma,s)\), and put \(z=\Re\delta \Gamma\).
It becomes
\[
 \widetilde S=
 \begin{pmatrix}1&z&-jz\\0&1&-j\\0&0&1\end{pmatrix},
 \qquad
 \widetilde S^{-1}=
 \begin{pmatrix}1&-z&0\\0&1&j\\0&0&1\end{pmatrix}.
\]
Its Maurer form is
\(dz(E_{12}-jE_{13})\), whose products have zero
trace. Interpolate the flat endpoint connections
by a collar cutoff \(\chi\) times this Maurer
form. Its curvature
\[
 F_S=d\chi\wedge\widetilde S^{-1}d\widetilde S+
     (\chi^2-\chi)(\widetilde S^{-1}d\widetilde S)^2
\]
has \(\operatorname{tr}F_S^2=0\).
On the boundary cut and its image under
\(\phi_j\), the base connection and its interpolation
depend on \(\alpha,\theta\) and the one collar
coordinate. Hence its curvature square is a
four-form on a three-dimensional space and is zero.
For the full block connection the trace is the sum
of these two diagonal traces. Any triangular
off-diagonal frame terms have zero contribution
to that sum. This constructs a tangent connection
with zero \(p_1\) form on the whole intervening
collar. The source, graph and normal flows equal
the prescribed maps on this collar.

\paragraph{The four relative interior pairings.}\phantomsection\label{iv:k89:part:pairings}

Use the orientation
\begin{equation}\label{iv:k89:eq:VZ.18}
 \Omega_+=dx\wedge d\alpha\wedge du\wedge ds
                                  \wedge d\gamma\wedge d\theta .
\end{equation}
Let \(F=c_1(\nabla_{U_{0,q'}})\) be the real curvature
of the reference dual line, with the boundary
connection fixed above. The four evaluations are
\begin{equation}\label{iv:k89:eq:VZ.19}
 \int F^2\Xi=1,\qquad \int F^2\Psi=0,\qquad
 \int p_1\Xi=0,\qquad \int p_1\Psi=2.
\end{equation}

First fix a source phase \(\theta_0\).
The four nonvanishing units on that \(q\) disc have
holomorphic logarithms with chosen values. Apply
the \hyperref[iv:k76:part:local-pairing]{local primitive
calibration} of \cref{night:P3K.76} at this one
source value. Its source map is the nodal horizontal
flow and its marked-period inverse; its gamma
coordinate is \eqref{iv:k89:eq:height}, with the
two endpoint lifts just constructed. The Cartier
frames, physical line and Hopf cap are the ones
in \eqref{iv:k89:eq:VZ.5}.
The auxiliary calibration parameter has period
one, and its primitive line factor is
\(e^{2\pi i\varphi}\eta(q,v(\theta_0))\).
This is the local winding-one line used in that
calculation.

The inverse tensor factors
\(\mathcal T_\beta^{-L}\mathcal T_\gamma^{1-J}\)
first carry a line \(U_{L,J}\) to \(U_{0,1}\);
their coefficient arrows have the reciprocal
theta-cut factors, and their inverses restore
the full line. In the resulting primitive
calibration, the source unit and first line
unit are \(\kappa(q,v(\theta_0))\) and
\(\upsilon(q,v(\theta_0))\), independent of
\(\varphi\). The
\hyperref[iv:k62:part:c2-bordism]{second-star
comparison} of \cref{night:P3K.62} therefore has
first outer map the identity and second outer
map
\[
 \text{base }\,\kappa^{-1},\qquad
 \text{normal }\,
      \operatorname{diag}(\upsilon^{-1},\kappa\upsilon).
\]
The inverse uses \(\kappa\) on the base and
\(\operatorname{diag}(\upsilon,(\kappa\upsilon)^{-1})\)
on the normal pair. Its two inner Cox boundaries
carry the same physical-circle gauge, which
extends over the joint cap and through these
parameter-independent outer arrows.
On the extra normal-sphere boundary the line
and tangent transitions are pulled from the
three-dimensional fixed factor. Their separate
characteristic corrections consequently vanish.

For either closing exponent \(e\), the bounded
endpoint and cut product in this comparison
obey
\[
 E_e=(g^{-e},f\,\eta^{-e}),\qquad
 C_1=(g^e,f^{-1}\eta^e),\qquad C_1E_e=1 ,
\]
where \(f\) is the fixed nonvanishing
closing unit of the calibration, and all powers
use its chosen logarithms. Their inverses
reciprocate every factor. Thus the whole
boundary connection of the source slice is
the one entering that local calculation.
Its collar is \(3\int F^2\Xi-3\). The vanishing
of the separate second-star terms gives the
first value in \eqref{iv:k89:eq:VZ.19}.
The equality extends from \(\theta_0\) around
the source circle because the unit and line
arrows glue by their integral deck maps, and
the resulting relative integral is constant.

For the second pairing choose a regular gamma
value outside the short fixed-graph interval.
At a fixed theta, its level is the nodal source
neighbourhood \(E\), disjoint from the surgery
and cap. Its line connection on the outer
boundary is \(dd-a\theta\,ds\), including the
full coefficient gauge. The \(q\)-deck changes
\(d\) by minus gamma, so at gamma zero its
\(q\)-holonomy is zero. The line degree on the
normalization sphere is zero. Since
\(E\simeq S^2\vee S^1\), this is its entire
integral Chern class.
The graph map \(\beta\) extends over the
vanishing-cycle handle by its constant
attaching-circle lift. The flat line with
graph holonomy \(e^{-2\pi ia\theta}\) has
boundary connection \(dd-a\theta\,d\beta\).
At the free section \(Z=Z_*=-1\), gamma and \(s\) are zero and
the Cartier arrow \(Z_*^{-j}\), its inverse
and the full map \(q\mapsto q'\) extend
over the disc. This proves zero winding of
the line comparison in the remaining
\(q\)-angle direction. The integral Čech
trivialization, extending beta character
and collar logarithm constructed above
give an isomorphism with exactly that
boundary value. Transport its flat
connection. Its curvature square vanishes
on this slice. Terms containing \(d\theta\)
vanish upon multiplication by \(\Psi\),
proving \(\int F^2\Psi=0\).

For the third pairing start with a regular
level of the source graph map. Before the
fixed-sphere replacement it is a
three-dimensional source level times gamma,
and a source-pulled \(p_1\) four-form
restricts to zero. The supported real
homotopy of \(\beta\) makes it constant
on \(U_2\). Choose a regular value distinct
from that constant. Its level avoids the
surgery and every connection change
inside \(U_1\). The regular-value
cobordism of the homotopy identifies its
relative cycle with the original product
level, with unchanged outer boundary.
The two normal directions, beta and theta,
are framed. The full tangent collar just
constructed has zero \(p_1\) form, so this
cobordism proves \(\int p_1\Xi=0\).

For the fourth pairing use the nodal chart
\(XY=q\), with complex orientation
\(\Omega=dX\wedge dY\), and put
\[
 J=(X,-Y),\qquad
 W=(\overline Y,\overline X)/R^2,\qquad
 R^2=|X|^2+|Y|^2 .
\]
The vector \(J\) is vertical and
\(dq(W)=\Omega(J,W)=1\).
On \(X\ne0\) and \(Y\ne0\), respectively,
the Tate horizontals are
\begin{equation}\label{iv:k89:eq:VZ.20}
 W_X=W-\frac{\overline Y}{XR^2}J=(0,1/X),
 \qquad
 W_Y=W+\frac{\overline X}{YR^2}J=(1/Y,0).
\end{equation}
Scaling each displayed shear from zero
to one gives its determinant-one
homotopy; negating its coefficient
gives the inverse. The normalized frame
matrix is
\begin{equation}\label{iv:k89:eq:VZ.21}
 G_N=(J/R,RW)
     =R^{-1}\begin{pmatrix}
               X&\overline Y\\-Y&\overline X
             \end{pmatrix}\in SU(2).
\end{equation}
The first-column map is
\((X,Y)\mapsto(X,-Y)/R\). Multiplication
of the second complex coordinate by
\(-1\) has real determinant \(+1\), so
this map on the outward complex
three-sphere has degree one.
The inverse of the first-column
identification \(SU(2)\to S^3\subset\mathbb C^2\)
is
\[
 (z_1,z_2)\longmapsto
 \begin{pmatrix}z_1&-\overline z_2\\
                 z_2&\overline z_1\end{pmatrix}.
\]
The quaternion convention can be compared
at the same time. For
\[
 \mathcal M(x+\mathbf j\overline y)
       =\begin{pmatrix}x&-y\\\overline y&\overline x\end{pmatrix},
\]
one has
\begin{equation}\label{iv:k89:eq:nodal-clutch}
 G_N=\mathcal M((X-\mathbf jY)/R),\qquad
 G_N^{-1}=\mathcal M((X-\mathbf jY)^{-1}R).
\end{equation}
The real map \((X,Y)\mapsto X-\mathbf jY\)
has matrix \(\operatorname{diag}(1,1,-1,1)\)
in the ordered real coordinates
\((\Re X,\Im X,\Re Y,\Im Y)\) and
\((1,i,\mathbf j,\mathbf k)\).
Its determinant is \(-1\).
Quaternion inversion on the unit sphere is
the restriction of
\(\operatorname{diag}(1,-1,-1,-1)\),
also of determinant \(-1\).
Thus the coefficient clutch \(G_N^{-1}\)
has degree \(+1\) in the quaternion convention
used for \(\mathcal K_j\). These explicit
maps identify both degree descriptions.

The relative Chern sign follows from
the frame arrow itself. If \(e\) is
the interior frame, the boundary
frame is \(eG_N\); the coefficient
arrow into that frame is \(G_N^{-1}\).
A connection flat in the boundary
frame has interior form
\(-dG_NG_N^{-1}\) there. Extend it
radially as
\(-f(R)dG_NG_N^{-1}\), with \(f=0\)
on the inner collar and \(f=1\) on
the outer collar. In the positive
complex-boundary orientation,
\[
 \int_{S^3}\operatorname{tr}
             (G_N^{-1}dG_N)^3=24\pi^2 .
\]
For example, at \(X=1,Y=0\), the
positive tangent directions
\((\Im X,\Re Y,\Im Y)\) give the
matrices
\[
 \begin{pmatrix}i&0\\0&-i\end{pmatrix},\quad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},\quad
 \begin{pmatrix}0&-i\\-i&0\end{pmatrix};
\]
the alternating trace product is \(12\).
Its invariant integral is \(12\)
times the volume \(2\pi^2\) of the
unit three-sphere. For the right
Maurer form \(\vartheta=dG_NG_N^{-1}\),
the curvature of the radial
connection is
\[
 F_\nabla=-f'\,dR\wedge\vartheta
                      +(f^2-f)\vartheta^2.
\]
Consequently
\(-2\int_0^1(f^2-f)\,df=1/3\),
and
\(\int\operatorname{tr}F_\nabla^2/(8\pi^2)=1\).
Thus the relative \(c_2\) is \(+1\)
with this coefficient/frame convention.

The \(q\)-polar frame \((J,qW)\)
has determinant \(q\). Its relative
first Chern class is the fibre
class. Two distinct nearby fibres
are disjoint, so its square is
zero. Its relative source
Pontryagin number is therefore
\(c_1^2-2c_2=-2\).
The marked real-period frame
is carried to it by
\eqref{iv:k89:eq:VZ.20} and the
positive lattice matrix
\(\left(\begin{smallmatrix}1&\Re\tau\\0&\Im\tau\end{smallmatrix}\right)\),
\(\Im\tau>0\). Scaling its
off-diagonal entry and its positive
diagonal entry to those of the
identity gives an explicit
invertible homotopy with inverse
matrix at each point. The remaining
polar rotation is
\(\operatorname{diag}(1,q/|q|)\);
its inverse uses \(\overline q/|q|\).
It factors through the angle
circle and has zero third
transgression. These maps identify
the relative tangent frame used
in the collar calculation.
Finally \(\Psi=d\theta\wedge d\gamma\)
reverses the last two factors of
\eqref{iv:k89:eq:VZ.18}. It changes
the source value \(-2\) to \(+2\),
proving the final pairing.

\paragraph{The cap clutch and the Euler collar.}\phantomsection\label{iv:k89:part:cap}

The complex fixed curve has
orientation \(-S^2_\omega\), by
the explicit derivative of
\(Z\mapsto eie^{-1}\).
Near the fixed tube the quotient
orientation is
\(-S^2_\omega\wedge dr_N\wedge S^2_y\),
where \(r_N\) is its positive
normal radius. Its inner boundary
is \(+S^2_\omega\times S^2_y\).
The cap attached there is
\(-D^3_\omega\times S^2_y\).
The boundary coefficient arrow
from the source-family normal frame to
the model frame is
\(v_{\rm ref}=\mathcal K_jv_j\).
Gluing the two base balls in
this order gives the difference
base
\begin{equation}\label{iv:k89:eq:VZ.22}
                -(D^3_j\cup-D^3_{\rm ref})
                                      \times S^1_\theta .
\end{equation}
Its inverse clutch is
\(v_j=\mathcal K_j^{-1}v_{\rm ref}\),
as in \eqref{iv:k89:eq:VZ.7}.

Use the positive spinor representation
in which
\[
 \int\operatorname{tr}(\mathcal K_j^{-1}
               d\mathcal K_j)^3
                    =-24\pi^2\deg\mathcal K_j.
\]
For a radial cutoff from zero to
one, the connection
\(f\,\mathcal K_j^{-1}d\mathcal K_j\)
has curvature
\[
 f'\,dr_N\wedge\mathcal K_j^{-1}d\mathcal K_j
 +(f^2-f)(\mathcal K_j^{-1}d\mathcal K_j)^2.
\]
The radial integral is
\(2\int_0^1(f^2-f)\,df=-1/3\).
Together with the negative base
orientation in \eqref{iv:k89:eq:VZ.22},
this gives the rank-two bundle
and its adjoint invariants
\begin{equation}\label{iv:k89:eq:VZ.23}
 c_1(E)=0,\qquad c_2(E)=-bj,\qquad
                  p_1(\operatorname{ad}E)=4bj.
\end{equation}
The coefficient arrow
\(v_{\rm ref}=\mathcal K_jv_j\)
transforms its connection by
\[
 \Theta_{\rm ref}
 =\mathcal K_j\Theta_j\mathcal K_j^{-1}
                        -d\mathcal K_j\mathcal K_j^{-1}
 =-(1-f)d\mathcal K_j\mathcal K_j^{-1}.
\]
Thus the second frame uses
the complementary cutoff
\(1-f\). Under the reverse
radial coordinate \(r_N'=1-r_N\),
write \(\widehat f(r_N')
=1-f(1-r_N')\); this gives the
usual zero-to-one radial
description in that frame.
The two formulas consequently
describe the same connection
under the full coefficient
map and its inverse.

The physical line on \(\mathbb P(E)\)
is tautological. If \(z=c_1(M)\),
then \(\int_{\mathbb P^1}z=-1\)
and \(z^2+c_2(E)=0\).
The base
\((D^3\cup-D^3)\times S^1\)
is \(S^3\times S^1\) with zero
tangent \(p_1\). The vertical
tangent line has first Chern
class \(-2z\). Hence
\[
 \int z^3=-bj,\qquad
 \int p_1(T\mathbb P(E))z
          =4\int z^3=-4bj .
\]
These are the positive-parameter
values on the difference cap.
The
\hyperref[iv:k68:part:physical-transfer]{parameter
and cap map} of \cref{night:P3K.68}
reverses that parameter in the
physical return comparison.
It gives
\begin{equation}\label{iv:k89:eq:VZ.24}
             (\Delta k,\Delta\ell)_{\rm cap}
                             =(bj,4bj).
\end{equation}
The maps \(\mathcal S_\theta\),
their inverse and the positive
normal factors extend over the
base ball. The chosen periodic
phase homotopy also extends
there with its endpoint values.
Thus the sole residual cap
clutch is exactly
\(\mathcal K_j\), as used in
this computation.

For the outer collar write gamma
for the piece coefficient
\(\gamma_j\). Then the exterior
coefficients are
\(\gamma_{\rm ext}=\gamma+js\)
and \(d_{\rm ext}=d_j+ju\).
The integral part of its pulled
connection, and the piece-minus-
exterior primitive, are
\begin{equation}\label{iv:k89:eq:VZ.25}
 \begin{aligned}
 \mathcal R_{\rm ext}
    &=dd_j+(\alpha-2\theta)d\gamma+j\,du
                       +[j\alpha-(2j+a)\theta]\,ds,\\
 \vartheta_j
    &=-j\{du+[\alpha+(1+bj)\theta]\,ds
                                  +b\theta\,d\gamma\}.
 \end{aligned}
\end{equation}
The coefficients of the full
unit terms are those in
\eqref{iv:k89:eq:VZ.11}--\eqref{iv:k89:eq:VZ.12}.
Their zero-winding logarithms
and the integral Čech arrow
give global boundary one-forms.
If \(\Upsilon\) is their
difference from the displayed
integral connection, the affine
path
\(\mathcal R_\iota
=\mathcal R_{\rm int}
                 +\iota\Upsilon\),
\(0\leq\iota\leq1\), is a
path of connections on the
same line. Extend its one-form
difference by a collar cutoff,
fixed near the inner cap, on
both compared pieces.
On a theta and beta level its
boundary difference is
\(f_\gamma\,d\gamma\), and the
boundary curvature also has
a \(d\gamma\) factor. Their
product in the \(F^2\)
transgression is zero. On a
theta and gamma level the
corresponding factors are
\(f_s\,ds\) and a curvature
with a \(ds\) factor, with the
same conclusion. Thus the
first two relative pairings
in \eqref{iv:k89:eq:VZ.19}
are constant along this
connection path. The tangent
collar has zero \(p_1\), and
the cap connection is fixed.
The closed characteristic
numbers are independent of
connection, so their remaining
outer-collar contribution is
also constant. This proves
that its integral-term
evaluation below carries the
full unit connection and its
prescribed endpoint primitive.

Orient the outward boundary of
the piece by
\(\Omega_{\mathcal B}
   =d\alpha\wedge du\wedge ds
                    \wedge d\gamma\wedge d\theta\).
The marked period cell has
integral one in this volume;
its deck transformations
preserve the cell orientation.
With
\(F_{\rm ext}=d\mathcal R_{\rm ext}\),
exterior multiplication gives
\begin{equation}\label{iv:k89:eq:VZ.26}
 3\int_0^1\vartheta_j\wedge
          (F_{\rm ext}+\rho\,d\vartheta_j)^2\,d\rho
       =(-6aj-9j^2-2bj^3)\Omega_{\mathcal B}.
\end{equation}
Here \(\rho\in[0,1]\) is the affine
connection interpolation coordinate.
On the outward geometric
collar choose
\(\mathcal R=\mathcal R_{\rm ext}
                         +\chi\,\vartheta_j\),
with \(\chi=1\) at the piece
and \(\chi=0\) at the exterior.
Its cube has the radial term
\[
 3\,d\chi\wedge\vartheta_j\wedge
                    (F_{\rm ext}+\chi\,d\vartheta_j)^2.
\]
The integral runs from one
to zero and is
\(6aj+9j^2+2bj^3\).
The tangent \(p_1\) form is
zero on this entire collar
by the preceding tangent
construction.

\paragraph{The fixed-scalar integer pair.}\phantomsection\label{iv:k89:part:fixed}

For the Hermitian form linear
in its second argument, the
\hyperref[iv:k68:part:hermitian-dual]{dual-line
map} of \cref{night:P3K.68} is
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(cv)=c^{-1}D_M(v).
\]
In a local frame \(e\) it
sends \(ze\) to \(z^{-1}e^*\),
with inverse \(ze^*\mapsto z^{-1}e\).
The associated-line and spinor
cap maps of
\cref{iv:k68:eq:dual-line}
carry this reciprocal arrow
through the two product
pieces. The parameter map is
\([p,\theta]\mapsto[p,1-\theta]\),
with the same inverse; it
reverses the oriented parameter
and preserves the middle fibre.
Together these give
\[
 k=\int_{\Omega_+}F_U^3,\qquad
 \ell=\int_{\Omega_+}p_1F_U
\]
for this physical comparison.

The tensor-line formula
\eqref{iv:k89:eq:VZ.14}, its
prescribed relative boundary
arrow and the four pairings
give
\begin{equation}\label{iv:k89:eq:VZ.27}
 \Delta k_{\rm int}=-9j-3bj^2,\qquad
 \Delta\ell_{\rm int}=-4bj.
\end{equation}
Indeed the line change is
\(-(3j+bj^2)\Xi-2bj\Psi\);
all products of two such
classes vanish by
\eqref{iv:k89:eq:VZ.13}.
Its cube contribution is
three times the \(F^2\) pairing,
and its Pontryagin contribution
is its linear \(p_1\) pairing.
Adding the cap and outward
collar gives
\begin{equation}\label{iv:k89:eq:VZ.28}
 \begin{gathered}
 \Delta\ell=0,\\
 \Delta k
   =2bj^3+(9-3b)j^2+(6a-9+b)j
   =6P_b(j).
 \end{gathered}
\end{equation}
The last equality uses
\(a+b=3\), and is a polynomial
identity for every integer
\(j\). The complete source,
Cartier, normal and cap
comparison in
\cref{night:P3K.86} gives the
reference pair
\((\mu_0,4\mu_0)\) in these
same physical conventions.
The free native coordinates
satisfy \(k=\mu+\nu\),
\(\ell=4\mu\); their inverse
is \(\mu=\ell/4\),
\(\nu=k-\ell/4\).
Therefore
\begin{equation}\label{iv:k89:eq:VZ.29}
 (k_j,\ell_j)=(\mu_0+6P_b(j),4\mu_0),\qquad
 (\mu_j,\nu_j)=(\mu_0,6P_b(j)),\qquad A_j=P_b(j).
\end{equation}
Explicitly,
\(P_2(j)=j(j+1)(4j-1)/6\)
and \(P_1(j)=j(j+1)(j+2)/3\).
The falling-factorial binomials
are integral at every integer,
including negative integers.
At scalar winding zero,
\cref{iv:eq:K82:ZV1} identifies
this integer modulo \(28\)
with the same oriented fan
return difference.

\paragraph{The four edges of the source-scalar square.}\phantomsection\label{iv:k89:part:phase}

Use the independent scalar parameter
of the \hyperref[iv:proof:K80:scalar]{source and
scalar family} in \cref{night:P3K.80}.
On its phase cover write
\[
 v=v_*e^{2\pi i\theta},\qquad
 r=r_{\rm base}e^{2\pi i\rho},\qquad
 r_{\rm base}=v_*^cr_0,\qquad r_0^m=\lambda_0.
\]
The amplitude is chosen in the
common compact contracting range
of the ordinary and root norm
shells. The root and annular
maps are
\begin{equation}\label{iv:k89:eq:VZ.30}
 \begin{gathered}
 B=r^m B_0(v),\qquad A=r^n A_0(v),\qquad
 A_0^m=B_0^n,\qquad n\in\{1,-1\},\\
 \mathcal F=F_0(v)+n\frac{\log r}{2\pi i}s_\infty\delta,
 \qquad s_\infty=\frac{\log q_\infty}{2\pi i}.
 \end{gathered}
\end{equation}
Here \(\mathcal F\) maps ordinary
coordinates to the cap, and
addition denotes the cap-side
Lie translation in the physical
line. Its inverse first subtracts
that translation and then
applies \(F_0^{-1}\).
The map \(F_0\) includes the
two point-line Cartier factors,
the root whole-fibre divisor,
its finite character and the
integer delta cochain. The
scalar variation changes the
line coefficient by the
displayed central translation.

In both branches the source
root coordinates are
\(\widehat X=z_\infty^{2p}X\),
\(\widehat Y=z_\infty^{3p}Y\),
\(q_\infty=z_\infty^m\), with
the opposite powers as inverse
on the annular overlap.
They are independent of the
root scalar \(r\).
Put \(h_\infty=1-(v^2-2v)q_\infty\);
then \(q=q_\infty^{-1}h_\infty\).
One positive root-scalar deck
therefore gives the directed
square
\begin{equation}\label{iv:k89:eq:VZ.31}
 \mathcal F_{\rm end}R_{\rm ord}
       =R_{\rm cap}\mathcal F_{\rm start},
 \qquad R_{\rm ord}=q^n,\qquad
                         R_{\rm cap}=h_\infty^n.
\end{equation}
Indeed \(\log q/(2\pi i)
=-s_\infty+\log h_\infty/(2\pi i)\),
so the two \(s_\infty\) translations
cancel on the left. The inverse
square uses \(q^{-n}\),
\(h_\infty^{-n}\) and the inverse
of \(\mathcal F\).
All factors commute with the
full period and finite-root
maps by \eqref{iv:k89:eq:VZ.30}.
In particular the chosen norm
sign and root character are
the same at all four edges.

At the selected cusp include
the constant \(r_{\rm base}^m\)
in \(\eta\). The variable scalar
phase has not yet been included
in that unit. On the source
cut set
\(\Lambda=\log g\) and
\(\Pi=\log\eta\), with
their full chosen values. Thus \(e^\Lambda=g\)
and \(e^\Pi=\eta\). The inverse logarithms are the
chosen branches on this connected cut, with the
reference values \(\Lambda(0),\Pi(0)\) fixed.
Those values fix the \(2\pi i\mathbb Z\) ambiguity.
Their source increments are
\[
 \Lambda(\theta+1)-\Lambda(\theta)=2\pi ib,\qquad
 \Pi(\theta+1)-\Pi(\theta)=-4\pi i .
\]
The ordinary arrow \(q^n\)
followed by the integral
period reindexing \(B^{-n}\)
has bounded endpoint
\[
 E_r=(g^{-n},\eta^{-n}),\qquad
 E_r^{-1}=(g^n,\eta^n).
\]
Define the fibre-to-reference
cut map by its two full
coefficient functions
\begin{equation}\label{iv:k89:eq:VZ.32}
 C(\theta,\rho)=(A,D),\qquad
 A=e^{n\rho\Lambda(\theta)},\qquad
 D=e^{n\rho\Pi(\theta)
                         +\pi inm\rho(\rho-1)}.
\end{equation}
The map is \((Z,\xi)\mapsto(AZ,D\xi)\)
and its inverse is
\((Z',\xi')\mapsto(A^{-1}Z',D^{-1}\xi')\)
at the same \(q,v\). In the
\hyperref[iv:k30:part:cusp-products]{bounded cusp-origin product}
of \cref{night:P3K.30}, the
reference-to-fibre coefficients
are exactly the reciprocals:
its \(U=g^{-1}\),
\(W\lambda_*^{-1}=\eta^{-1}\),
\(\varepsilon=n\), \(M=m\) and
angular variable \(\rho\).
Substitution in that bounded
product gives \(C^{-1}\) with
its full quadratic factor.
On an open scalar collar the forward deck from
\(\rho\) to \(\rho+1\) has full coefficients
\[
 E_r(\theta,\rho)
  =(g^{-n},\eta^{-n}e^{-2\pi inm\rho}),\qquad
 E_r(\theta,\rho)^{-1}
  =(g^n,\eta^ne^{2\pi inm\rho}).
\]
The second multiplier uses the scalar-phase line
unit \(\eta e^{2\pi im\rho}\). These arrows keep
\(q,v\), and their reciprocals give the inverse
map from the fibre at \(\rho+1\) to that at
\(\rho\). The complete coefficient identities are
\[
 \begin{aligned}
 C(\theta,\rho+1)E_r(\theta,\rho)&=C(\theta,\rho),\\
 E_r(\theta,\rho)^{-1}C(\theta,\rho+1)^{-1}
                                  &=C(\theta,\rho)^{-1}.
 \end{aligned}
\]
Indeed the increment of the quadratic exponent
in \(C\) is \(2\pi inm\rho\), cancelled by
the displayed full deck factor. At \(\rho=0\)
this gives \(C(\theta,1)E_r(\theta)=1\).
The identities hold on the whole collar with
all source-dependent units. Substitution in
both native and Cox coefficient maps below,
and differentiation in the collar, source
and normal variables, preserves the equality
of every jet and the reciprocal equality.

In fan \(T_j\) put \(D_j=DA^{-j}\).
The native map, its other-chart
map and their inverses are
\begin{equation}\label{iv:k89:eq:VZ.33}
 \begin{aligned}
 (z,n_0,n_1)&\longmapsto
             (Az,(AD_j)^{-1}n_0,D_jn_1),\\
 (z',n'_0,n'_1)&\longmapsto
             (A^{-1}z',D_j^{-1}n'_0,AD_jn'_1).
 \end{aligned}
\end{equation}
In each reverse arrow replace
every coefficient by its
reciprocal. Both height products
remain \(q\); the coefficient
functions are evaluated at that
same height. In Cox coordinates
\(z=a_1/a_0\), \(n_i=a_0c_i\),
the lift is
\[
 (a_0,a_1,c_0,c_1)\longmapsto
       (a_0,Aa_1,(AD_j)^{-1}c_0,D_jc_1).
\]
Its reciprocal map is its
inverse. The product
\(a_0a_1c_0c_1\), the auxiliary
weights \((1,1,-1,-1)\), and
the physical-circle action
are preserved. It gives the
displayed maps on each stable
quotient, including their full
normal derivatives.

The edge \(\rho=0\) is the
identity, the fixed-scalar
source product. The edge
\(\theta=0\) is the scalar
product at the same amplitude.
At \(\rho=1\) the coefficients
are \((g^n,\eta^n)=E_r^{-1}\).
On the fourth edge, division
of the \(\theta=1\) coefficients
by those at \(\theta=0\)
in the characters of \(T_j\)
gives
\begin{equation}\label{iv:k89:eq:VZ.34}
 K_j(\rho)=
       (e^{2\pi inb\rho},e^{-2\pi in(2+bj)\rho}).
\end{equation}
The zero-winding unit values
agree at those endpoints;
their logarithmic differences
are the two integers already
displayed.

The quaternion and cap map
of this mismatch can be read
directly from the native
coefficients. Write its
three unit coefficients as
\((a,p,q_1)\), with \(apq_1=1\).
For the continuous half-phases
\(L^2=pq_1\), \(R^2=p/q_1\),
choose \(LR=p\). Then
\[
 L(n_0+\mathbf j\overline{n_1})R
       =p n_0+\mathbf j\overline{q_1n_1}.
\]
Also \(L^2=a^{-1}\) implies
\(e(az)=Le(z)L^{-1}\).
Consequently the native
Hopf coefficient is transformed
by \(q_H\mapsto Lq_HR\).
Substitution of
\eqref{iv:k89:eq:VZ.34} gives
\begin{equation}\label{iv:k89:eq:VZ.35}
 L=e^{-\pi inb\rho},\qquad
 R=e^{\pi in(4+2bj-b)\rho},\qquad
 q_H\longmapsto Lq_HR .
\end{equation}
The inverse is
\(q_H'\mapsto L^{-1}q_H'R^{-1}\).
The Hopf base and orbit
normal sphere transform as
\[
 \omega\longmapsto L\omega L^{-1},\qquad
 y\longmapsto LyL^{-1}.
\]
The same orthogonal rotation
acts on the full ball
\(D^3_\omega\), with inverse
rotation by \(L^{-1}\).
It therefore extends across
the base-ball cap and its
physical-circle lift is
\eqref{iv:k89:eq:VZ.35}.

At \(\rho=1\) both half-phases
are \((-1)^{nb}\): the two
exponents differ modulo two
by an even integer. Thus the
map on \(q_H\), its adjoint
normal factor and its paired
Spin factors all close, also
when \(nb\) is odd.
The left and right normal
maps depend only on the
parameter circle, so the
pullback of every third
cohomology class on their
quaternion groups is zero.
Positive coefficient moduli
are carried by positive
diagonal Cox maps and their
reciprocals. Their derivatives
contain the corresponding
triangular source terms;
scaling those terms gives
invertible triangular maps
throughout. This completes
the cap and normal comparison
on every edge.

\paragraph{Integer scalar winding and the coupled return.}\phantomsection\label{iv:k89:part:coupled}

Formula \eqref{iv:k89:eq:VZ.32}
is defined for all real \(\rho\).
For \(c>0\) traverse the
interval from zero to \(c\);
for \(c<0\) traverse it from
zero to the negative endpoint,
and for \(c=0\) use its
constant path. At any integer
endpoint,
\(\exp(\pi inm c(c-1))=1\).
Hence
\begin{equation}\label{iv:k89:eq:VZ.36}
 C(\theta,c)=(g^{nc},\eta^{nc}),\qquad
 C(\theta,c)E_r^c(\theta)=1 .
\end{equation}
For negative \(c\) the powers
are the successive inverse
endpoint maps. On each
integer cut use the accumulated
product of these full maps
and its reciprocal. More
precisely, for every integer
\(k\) and \(0\leq\rho\leq1\),
\begin{equation}\label{iv:k89:eq:phase-laps}
 C(\theta,k+\rho)
   =C(\theta,\rho)E_r(\theta)^{-k}
                         (1,e^{2\pi inmk\rho}).
\end{equation}
The equality follows by
subtracting the two quadratic
exponents; their constant
term is \(\pi inmk(k-1)\),
whose exponential is one.
The last factor is a based
physical-delta loop on that
lap. Its reciprocal is its
inverse, and its physical
circle action extends over
the same line and Hopf cap.
It is included on every
positive or reversed lap.
The
ordinary and cap endpoints
are \(q^{nc}\) and
\(h_\infty^{nc}\), and the
same norm equation and
\(F_0\) square hold on each
lap. The half-phase endpoints
are \((-1)^{nbc}\).

On the coupled diagonal
\(\rho=c\theta\), the closed
ordinary cusp product has
fibre-to-reference logarithms
\[
 \bigl(nc\theta\,\Lambda(\theta),\
       nc\theta\,\Pi(\theta)
                         +2\pi inm c^2\theta^2\bigr).
\]
Subtracting the logarithms
in \eqref{iv:k89:eq:VZ.32}
gives the physical delta
translation
\begin{equation}\label{iv:k89:eq:VZ.37}
                 \pi inm(c^2\theta^2+c\theta)\delta .
\end{equation}
Its exponential is one at
both endpoints, because
\(c(c+1)\) is even.
The full circle winding is
\(nm c(c+1)/2\). This
integer is carried by the
physical-circle multiplication
on each line and by the same
linear circle action on the
normal spinor four-disc.
The inverse is multiplication
by the reciprocal phase.
The induced map on the orbit
normal three-plane is the
identity, since this plane
is the physical-circle
quotient. These are the
cap extensions of the
complete delta loop.

Choose the same endpoint-flat
reparametrization for both
cut products, using
\eqref{iv:k89:eq:VZ.36} on
their endpoint collars.
Divide by the just-displayed
delta loop. The remaining
ratio has its chosen
logarithm zero on those
collars; multiplication by
the exponential of that
logarithm times a cutoff
interpolates the full maps.
Reciprocal multiplication
is the inverse at each
time, and differentiation
of the same coefficient
identities carries every
normal jet.

The source-scalar phase
homotopy is the straight
interpolation from
\((\theta,c\theta)\) to
\[
 (\min(2\theta,1),\
                   c\max(2\theta-1,0)),
\]
smoothed at its one corner
relative to the endpoints.
It stays at the chosen
amplitude in the proper
two-parameter family of
\cref{iv:eq:K80:RT17,iv:eq:K80:EA25}.
The first segment is the
fixed-scalar source loop;
the second is \(c\) signed
scalar loops at \(v_*\).
The forward ordinary and
cap arrows are exactly
those of \eqref{iv:k89:eq:VZ.36}.
All four edge maps,
the linear cap rotation
\eqref{iv:k89:eq:VZ.35},
and the delta gauge
\eqref{iv:k89:eq:VZ.37}
identify the native
boundary products on this
homotopy.

The two free coordinates
in the
\hyperref[iv:k23:part:products]{relative
product group} of
\cref{iv:correction:P3K.23}
are homomorphisms under
composition. Their values
on the central commutator
are zero, as follows from
the
\hyperref[iv:k23:part:generators]{three
explicit generators}.
Thus the native free
coordinates add under
this concatenation.
Equivalently the exact
section and stable-derivative
composition carries the
same two integers.
The parameter pair of
pants, filled by the
preceding source, line
and cap maps, carries a
single physical line.
Stokes' formula for
its closed characteristic
forms therefore gives
integer additivity of
both \(x^3\) and \(p_1x\).

The scalar page at fixed
source is the degree-\(m\)
complex page of
\cref{iv:eq:char:AR.8,iv:eq:char:AR.10}.
Its chosen root sheet
maps by \(P\mapsto[P,u_0(q_\infty(P))]\)
to the cap, with the
norm sphere of the resolved
root line as physical
circle line. A relation
preserving that sheet has
\(nk+mh=0\); since \(n=\pm1\),
it is \(k=mz,h=-nz\),
and \(A^{mz}B^{-nz}=1\).
Thus this map and its
inverse carry the complete
line and every finite
character. Both norm
signs give the same
holomorphic page coordinates.

The capped source fibre
is \(III^*\), with Euler
number nine. The good root
has Euler number zero,
and the reduced III root
has Euler number three.
The page Euler and line
height formulas of
\cref{iv:eq:char:AR.13,iv:eq:char:AR.14} consequently
give
\[
 \chi=\frac{3m+e'}{12}=p,\qquad
 H=\frac{ma^2}{2}
   =\begin{cases}
       2p,&(a,b)=(1,2),\\
       8p-2,&(a,b)=(2,1).
     \end{cases}
\]
The source height is
\(h(G)=1/2\); the degree-\(m\)
page pullback and the
two Cartier factors
give the line height
\(ma^2/2\), as in that
same formula. The scalar
loop has winding \(m\)
in \(\lambda\).
Applying the full scalar
fan formula
\eqref{iv:k72:eq:SI.34}
with \(J=m\), fan index
\(n=j\), and these
page invariants yields
\begin{equation}\label{iv:k89:eq:VZ.38}
 (\mu_{\rm sc},\nu_{\rm sc})
   =\left(6p,\
       6\left((a-1)(3p-1)-m\binom j2\right)\right).
\end{equation}
Its source/line comparison
is the character shear
\((Z,\xi)\mapsto(Z,Z^{-j}\xi)\)
already used here. Its
bounded closing is
\(q^n\) followed by
\(B^{-n}\), with the
same \(\eta\), both
native charts in
\eqref{iv:k89:eq:VZ.33},
and the full cap square
\eqref{iv:k89:eq:VZ.31}.
The source-flow, graph,
Cartier and inverse
maps of the
\hyperref[iv:k72:part:source-cap]{scalar
fan comparison} of \cref{night:P3K.72} therefore
apply in these exact
markings.

Add \(c\) copies of
\eqref{iv:k89:eq:VZ.38}
to \eqref{iv:k89:eq:VZ.29},
using \(k=\mu+\nu\),
\(\ell=4\mu\) and
\(A=\nu/6\). This gives
\begin{equation}\label{iv:k89:eq:VZ.39}
 \begin{aligned}
 k_j&=\mu_0+6P_b(j)+c[3H-3m j(j-1)],\\
 \ell_j&=4\mu_0+24cp,\qquad \mu_j=\mu_0+6cp,\\
 A_j&=P_b(j)+c\left((a-1)(3p-1)-m\binom j2\right).
 \end{aligned}
\end{equation}
The two branches and
their scalar initial
indices are
\begin{equation}\label{iv:k89:eq:VZ.40}
 \begin{array}{c|c|c|c|c|c}
 (a,b)&m&\mu_0&\chi&H&A_{\rm scalar,0}\\ \hline
 (1,2)&4p&1&p&2p&0\\
 (2,1)&4p-1&0&p&8p-2&3p-1
 \end{array}.
\end{equation}
The construction over the
bounded source parameter
surface uses \(c\geq1\).
The independent annular
phase construction above
defines its zero and
negative winding cases
with the explicit reverse
seams, at the same
allowed amplitudes.

\paragraph{The ordinary fixed seed.}\phantomsection\label{iv:k89:part:ordinary}

Pull back the single native
product, its connection,
line and cap maps by the
degree-two parameter cover.
Its native free pair is
\((2\mu_j,12A_j)\).
For \(t=cm-1\), the
\hyperref[iv:k70:part:native-ordinary]{native-to-ordinary
cylinder} of \cref{night:P3K.70} and the explicit
map in
\cref{iv:eq:K82:native-comparison}
have left boundary degree
\(2t\) and right degree
zero. Extending their
inverse over the cylinder
gives endpoint degree
\((-2t,0)\). Its coefficient
maps extend over the full
normal four-disc and keep
the product boundary.
Thus the ordinary pair
is \((2\mu_j-2t,12A_j)\).
For the variation and
stable-derivative entries,
\(V_{00}=-m_0-n_0\) and
\(\Delta_0=2n_0+V_{00}\).
Substitution gives
\begin{equation}\label{iv:k89:eq:VZ.41}
 V_{00}=2t-2\mu_j-12A_j,\qquad
 \Delta_0=2t-2\mu_j+12A_j .
\end{equation}
The inverse numerical
dictionary is
\[
 \mu_j=t-\frac{V_{00}+\Delta_0}{4},\qquad
 \nu_j=\frac{\Delta_0-V_{00}}4,\qquad
 A_j=\frac{\Delta_0-V_{00}}{24}.
\]
It applies to these
integer data because
they arise from the
literal double and the
displayed cylinder.
In the derivative convention of
\cref{night:P3K.82}, the identity dictionary is
\(\Delta_0=\delta_0\), with inverse
\(\delta_0=\Delta_0\). The physical
Hopf transfer in
\cref{night:P3K.68}
then gives the oriented
return \(A_j\bmod28\),
with all characteristic
integers computed above.
\end{proof}

\subsection{Arbitrary source-zero fan returns}
\label{iv:sec:source-zero-all-fans-remainder}

\begin{theorem}[Returns for arbitrary source-zero fans]\hypertarget{tag-02W4}{}\label{night:P3K.90}
\StatementRecord{night:P3K.90}{proved}{02W4}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.88}, \SeriesRef{night:P3K.89}}
Consider the source-zero family
\begin{equation}\label{iv:k90:eq:source}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G=(0,v),\qquad
 q=T-(v^2-2v),\qquad \lambda=\lambda_0v^{km},
\end{equation}
with either marked branch
\[
 (a,b,m)=(1,2,4p)\quad\hbox{or}\quad(2,1,4p-1),
 \qquad p\in\mathbb Z_{\geq1},\quad k\in\mathbb Z_{\geq0}.
\]
Choose either cap norm sign, every prescribed finite character,
the Cartier line and an integral annular cochain with its closing.
Choose the nonzero scalar amplitude in the common contracting range
of the ordinary and root norm shells.
Traverse the positive circle \(v=v_*e^{2\pi i\theta}\),
\(0\leq\theta\leq1\).
For every ordered basis \(P\in GL_2(\mathbb Z)\), the construction
in \eqref{iv:k90:eq:ZA.4}--\eqref{iv:k90:eq:ZA.12}
terminates and computes the physical return as \(S\bmod28\)
in the orientation convention of \cref{night:P3K.68}.
All variation matrices, derivative vectors and central increments
are integers.

For the vertical basis
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\),
\(j\in\mathbb Z\), put
\begin{equation}\label{iv:k90:eq:ZA.1}
 \begin{aligned}
 N&=km,& t&=N-1,& \mu&=2-a+6pk,\\
 P_b(j)&=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2},\\
 A_j&=P_b(j)+k(a-1)(3p-1)-N\binom j2 .
 \end{aligned}
\end{equation}
The binomials here are their integer-valued falling-factorial
polynomials, including negative \(j\).
The vertical seed has physical and native free pairs
\begin{equation}\label{iv:k90:eq:ZA.2}
 (k_M,\ell_M)=(\mu+6A_j,4\mu),\qquad
 (\mu,\nu)_{\mathrm{native}}=(\mu,6A_j),
\end{equation}
and central integer \(A_j\).
For \(k=0\), each of the two branches realizes every element
of \(\Theta_7=\mathbb Z/28\).
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{Source, Cartier line and cap maps.}
\phantomsection\label{iv:k90:part:source}
Write \(\xi\) for the line coefficient and \(V\) for a variation
matrix. The source line is
\(\mathcal O([G]-[O])\) for \(a=1\), and
\(\mathcal O([2G]-[O])\) for \(a=2\).
In the second case the map to
\(\mathcal O([G]-[O])^{\otimes2}\), its inverse and the
tensor-line primitive are
\begin{equation}\label{iv:k90:eq:cartier}
 \begin{gathered}
 \mathcal C(P,w)=(P,r(P)w),\qquad
 \mathcal C^{-1}(P,w)=(P,r(P)^{-1}w),\\
 r(P)=X(P-G)=\frac{2vF_{21}(P)}{X(P)},\qquad
 F_{21}(P)=\frac{Y(P)+v+(T/(2v))X(P)}{X(P)},\\
 U_a(P,w)=\left(P-G,\frac{w}{X(P-G)^a}\right),\qquad
 U_a^{-1}(P,w)=(P+G,X(P)^aw).
 \end{gathered}
\end{equation}
The multiplication factors in \(\mathcal C\) and its inverse
are read in the resolved divisor frames of
\cref{iv:eq:K80:SZ14,iv:eq:K80:SZ15,iv:eq:K80:SZ16}.
Thus the degree-two point-line primitive is
\(\mathcal C^{-1}U_2\mathcal C\), with inverse
\(\mathcal C^{-1}U_2^{-1}\mathcal C\).
The suspension on the tensor cover is
\[
 B=2(-1)^{b+1}\lambda q\,U_a^b,\qquad ab=2.
\]
Its inverse uses the reciprocal scalar and \(U_a^{-b}\).

Put \(q_\infty=z_\infty^m\) and
\(h_\infty=1-(v^2-2v)q_\infty\); then
\(q=q_\infty^{-1}h_\infty\).
The source root coordinates are
\[
 \widehat X=z_\infty^{2p}X,\qquad
 \widehat Y=z_\infty^{3p}Y,
\]
with inverse multiplication by \(z_\infty^{-2p}\) and
\(z_\infty^{-3p}\) on the annular overlap.
For \(m=4p-1\) their source equation is
\[
 \widehat Y^2=\widehat X^3+(1-2v)z_\infty^{2p}\widehat X^2
                    +z_\infty\widehat X+v^2z_\infty^{6p},
 \qquad G'=(0,vz_\infty^{3p}).
\]
For \(m=4p\) its \(\widehat X\) term has coefficient one,
and its deck acts by
\[
 (\widehat X,\widehat Y,z_\infty,v)
       \longmapsto(-\widehat X,-i\widehat Y,\zeta_mz_\infty,v).
\]
These are the resolved source and line maps of
\cref{night:P3K.80,night:P3K.83}.
In the reduced tensor frame the primitive coefficient is
\(z_\infty/\widehat X(P-G')^2\); the inverse coefficient at
\(P\) is \(\widehat X(P)^2/z_\infty\) with source translation
by \(+G'\). The two root Cartier factors recover the point line.
The ordinary-to-cap map \(F_0\) satisfies
\begin{equation}\label{iv:k90:eq:cap-squares}
 \begin{aligned}
 F_0(\mathcal C^{-1}U_2\mathcal C)
       &=z_\infty^m U_{\mathrm{cap}}F_0,&
 F_0B&=2\lambda h_\infty U_{\mathrm{cap}}F_0
                                      &&(a=2),\\
 F_0U_1&=z_\infty^{m/2}U_{\mathrm{cap}}F_0,&
 F_0B&=-2\lambda h_\infty U_{\mathrm{cap}}^2F_0
                                      &&(a=1).
 \end{aligned}
\end{equation}
For the good branch the intermediate objects are
\[
 o_j=(-1)^j o_0,\qquad
 F_j=z_\infty^{-jm/2}F_0,\qquad
 F_{j+1}U_1=U_{\mathrm{cap}}F_j\quad(j=0,1).
\]
The inverse is \(F_jU_1^{-1}=U_{\mathrm{cap}}^{-1}F_{j+1}\).
Thus \(o_2=o_0\), and the two-step divisor map is
\(F_2=z_\infty^{-m}F_0\).
Here \(o_j\) is the good cap generator of
\eqref{iv:k88:eq:good-square}, with values \(o_0,-o_0,o_0\)
at \(j=0,1,2\), respectively.
The norm sign and character are fixed by the full generator
in \cref{iv:k88:eq:finite-character}.
Explicitly, for \(\varepsilon=\pm1\),
\[
 \begin{gathered}
 A_{\mathrm{ref}}=\zeta_m^{j_{\mathrm{fin}}}
                         \upsilon F_R^\varepsilon\mathcal N,\qquad
 \upsilon^m=\chi^{-\varepsilon m(m-1)/2}\beta^\varepsilon,\\
 \mathcal NF_R\mathcal N^{-1}=\chi F_R,\qquad
 \chi^m=\mathcal N^m=1,\qquad B_0=\beta F_R^m .
 \end{gathered}
\]
The reciprocal coefficient, inverse division translation and
\(\mathcal N^{-1}\), in reverse order, give the inverse generator.
The full ordinary/root, divisor and annular-cochain arrows in
\eqref{iv:k90:eq:cap-squares} are the ones used below.

\paragraph{The source-scalar cut and its closing.}
\phantomsection\label{iv:k90:part:closing}
The vertical calculation of \cref{night:P3K.89},
\eqref{iv:k89:eq:coupled-pair} and \eqref{iv:k89:eq:VZ.41},
proves \eqref{iv:k90:eq:ZA.2} on this source and line.
Its \hyperref[iv:k89:part:phase]{source-scalar square}
also gives the closing needed by each subsequent fan.
Write
\[
 r=r_{\mathrm{base}}e^{2\pi i\sigma},\qquad
 r_{\mathrm{base}}=v_*^kr_0,\qquad r_0^m=\lambda_0.
\]
The norm and annular maps are
\begin{equation}\label{iv:k90:eq:root-closing}
 \begin{gathered}
 B=r^mB_0(v),\qquad A=r^\varepsilon A_0(v),\qquad
 A_0^m=B_0^\varepsilon,\\
 l_r=F_0(v)+\varepsilon
       \frac{\log r}{2\pi i}s_\infty\delta,\qquad
 s_\infty=\frac{\log q_\infty}{2\pi i}.
 \end{gathered}
\end{equation}
The last addition is the cap-side Lie translation in the
physical line. Its inverse subtracts this translation and
then applies \(F_0^{-1}\). The line, finite character and
integer delta cochain in \(F_0\) are those above.
One positive scalar-root deck gives
\begin{equation}\label{iv:k90:eq:endpoint-square}
 l_{\mathrm{end}}q^\varepsilon
       =h_\infty^\varepsilon l_{\mathrm{start}},
 \qquad
 q^{-\varepsilon}l_{\mathrm{end}}^{-1}
       =l_{\mathrm{start}}^{-1}h_\infty^{-\varepsilon}.
\end{equation}
Indeed
\(\log q/(2\pi i)=-s_\infty+\log h_\infty/(2\pi i)\);
substitution cancels the two \(s_\infty\) translations.

Include \(r_{\mathrm{base}}^m\) in the line unit \(\eta\).
On the source cut let
\(\Gamma(\theta)=\log g(\theta)\) and
\(\Psi(\theta)=\log\eta(\theta)\), with their chosen
full base values. Thus \(e^\Gamma=g\), \(e^\Psi=\eta\).
The inverse functions here are the chosen logarithm branches on
this connected cut, with values \(\Gamma(0),\Psi(0)\) fixed by
the reference; these base values fix the \(2\pi i\mathbb Z\)
ambiguity. Their increments are \(2\pi ib\) and \(-4\pi i\).
The fibre-to-reference map is
\begin{equation}\label{iv:k90:eq:ZA.3}
 \begin{gathered}
 C(\theta,\sigma)=(A,D),\\
 A=e^{\varepsilon\sigma\Gamma(\theta)},\qquad
 D=e^{\varepsilon\sigma\Psi(\theta)
                        +\pi i\varepsilon m\sigma(\sigma-1)},\\
 (Z,\xi)\longmapsto(AZ,D\xi),\qquad
 (Z',\xi')\longmapsto(A^{-1}Z',D^{-1}\xi').
 \end{gathered}
\end{equation}
Both arrows use the same \(q,v\). They are the reciprocal
coefficients of the
\hyperref[iv:k30:part:cusp-products]{bounded cusp-origin product}
in the proof of \cref{night:P3K.30}, under
\(U=g^{-1}\), \(W\lambda_*^{-1}=\eta^{-1}\), its norm sign
\(\varepsilon\), its multiplicity \(m\), and its cut coordinate
\(\sigma\). This substitution includes the quadratic factor.
The full forward deck on an open scalar collar is
\[
 E_r(\theta,\sigma)=
       (g^{-\varepsilon},
        \eta^{-\varepsilon}e^{-2\pi i\varepsilon m\sigma}).
\]
Its inverse has reciprocal coefficients, and
\begin{equation}\label{iv:k90:eq:collar-seam}
 \begin{aligned}
 C(\theta,\sigma+1)E_r(\theta,\sigma)&=C(\theta,\sigma),\\
 E_r(\theta,\sigma)^{-1}C(\theta,\sigma+1)^{-1}
                                      &=C(\theta,\sigma)^{-1}.
 \end{aligned}
\end{equation}
The increment of the quadratic exponent is
\(2\pi i\varepsilon m\sigma\), giving both identities.
They hold with every source-dependent coefficient, and hence
with their source, collar and normal derivatives of every order.

In the vertical basis put \(D_j=DA^{-j}\). The two native maps
are
\[
 (z,n_0,n_1)\longmapsto
       (Az,(AD_j)^{-1}n_0,D_jn_1),\qquad
 (z',n'_0,n'_1)\longmapsto
       (A^{-1}z',D_j^{-1}n'_0,AD_jn'_1).
\]
Each inverse uses the reciprocal coefficients at the same
height \(q=zn_0n_1=z'n'_0n'_1\).
Their Cox lift is
\((a_0,a_1,c_0,c_1)\mapsto
 (a_0,Aa_1,(AD_j)^{-1}c_0,D_jc_1)\).
It preserves \(a_0a_1c_0c_1\) and has its reciprocal inverse.
The source-edge quotient is
\[
 K_j(\sigma)=
 (e^{2\pi i\varepsilon b\sigma},
  e^{-2\pi i\varepsilon(2+bj)\sigma}).
\]
For the native coefficients \((a,p,q_1)\), \(apq_1=1\),
choose continuous half-phases \(L^2=pq_1\), \(R^2=p/q_1\),
\(LR=p\). Then
\[
 L(n_0+\mathbf j\overline{n_1})R
      =p n_0+\mathbf j\overline{q_1n_1},\qquad
 e(az)=Le(z)L^{-1}.
\]
Thus the native Hopf coefficient and both sphere coordinates
transform by
\begin{equation}\label{iv:k90:eq:edge-cap}
 \begin{gathered}
 L=e^{-\pi i\varepsilon b\sigma},\qquad
 R=e^{\pi i\varepsilon(4+2bj-b)\sigma},\\
 q_H\longmapsto Lq_HR,\qquad
 (\omega,y)\longmapsto(L\omega L^{-1},LyL^{-1}).
 \end{gathered}
\end{equation}
The inverse multiplies \(q_H'\) by \(L^{-1},R^{-1}\) and
rotates \(\omega',y'\) by \(L^{-1}\).
The orthogonal rotation extends over \(D^3_\omega\).
At \(\sigma=1\), both half-phases are
\((-1)^{\varepsilon b}\), so the paired Spin endpoint is one.
The left and right factors depend only on \(\sigma\), giving
zero third-degree contribution.
Positive coefficient moduli have reciprocal positive diagonal
maps; their source derivatives give invertible triangular blocks.
These are the full cap maps for the edge.

For the coupled diagonal \(\sigma=k\theta\), the remaining
physical-circle factor is
\[
 \exp\bigl(\pi i\varepsilon m(k^2\theta^2+k\theta)\bigr).
\]
Its winding is \(\varepsilon m k(k+1)/2\); the endpoint is
one because \(k(k+1)\) is even. The inverse is its reciprocal
physical-circle action, on the same line and spinor cap.
On the integer lap from \(\ell\) to \(\ell+1\),
\[
 C(\theta,\ell+\sigma)
   =C(\theta,\sigma)E_r(\theta,0)^{-\ell}
                   (1,e^{2\pi i\varepsilon m\ell\sigma}).
\]
This follows by subtracting the quadratic exponents; the
constant factor is \(e^{\pi i\varepsilon m\ell(\ell-1)}=1\).
The reciprocal equality supplies the inverse lap.
The based last factor extends by the same circle action.
The source-scalar square, its diagonal and all lap seams
therefore carry the same source, line, normal and cap maps as
the vertical pair \eqref{iv:k90:eq:ZA.2}.

\paragraph{Identical fans and a terminating word.}
\phantomsection\label{iv:k90:part:factorization}
For the ordered columns \(v,w\) of \(P\), write
\[
 T_P^+(r)=\{r,r+v,r+w\},\qquad
 T_P^-(r)=\{r+v,r+w,r+v+w\},\qquad r\in\mathbb Z^2 .
\]
Put
\[
 R=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad
 \Xi=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Then \(R^3=I\), \(R^{-1}=R^2\), \(\Xi^{-1}=\Xi\).
The columns of \(PR\) are \(w-v,-v\), so
\begin{equation}\label{iv:k90:eq:identical-triangles}
 \begin{aligned}
 T_{PR}^+(r)&=T_P^+(r-v),&
 T_{PR}^-(r)&=T_P^-(r-2v),\\
 T_{-P}^+(r)&=T_P^-(r-v-w),&
 T_{-P}^-(r)&=T_P^+(r-v-w),\\
 T_{P\Xi}^\pm(r)&=T_P^\pm(r).
 \end{aligned}
\end{equation}
Thus \(R\), negation and the column swap give the same
sets of unordered triangles, with the displayed lattice
translations. On every matched cone the identity of the
absolute dense-torus characters identifies the same affine
semigroup and extends to the cone chart. Its inverse is the
same absolute identity, with the inverse lattice translation.
These chart maps agree on overlaps, commute with the full
periods and are the identity on the common source exterior
and finite caps. The physical vector is the same absolute
\(e_2\); in the two relative bases its coordinates are related
by the inverse basis matrix. Consequently the entire
physical-circle action, with its given parameter direction,
is transported by these maps.

For \(\det P=-1\), first replace \(P\) by \(P\Xi\).
Among
\(P,PR,PR^2,-P,-PR,-PR^2\) for a positive determinant
there is exactly one representative
\begin{equation}\label{iv:k90:eq:ZA.4}
 T_j=\begin{pmatrix}1&0\\j&1\end{pmatrix}
 \quad\hbox{or}\quad
 P_c=\begin{pmatrix}u&-r\\s&z\end{pmatrix},
 \qquad u,r>0,\qquad uz+rs=1.
\end{equation}
Indeed the six cones incident to the origin have rays
\(\pm v,\pm w,\pm(v-w)\).
When \(e_2\) lies on a ray, its positively oriented adjacent
triangle has second vector \(e_2\) and first vector
\((1,j)\), giving the unique \(T_j\).
When it lies inside a cone, ordering its boundary vectors
by positive and negative first coordinate gives \(P_c\).
The inverse matrix sends \(e_2\) to \((r,u)^t\), both
strictly positive; the cone and its order are unique.
For a representative \(P_c=\varsigma P\Xi^{j_\Xi}R^{s_R}\),
\(\varsigma=\pm1\), \(j_\Xi\in\{0,1\}\),
\(s_R\in\{0,1,2\}\), the inverse is
\(P=\varsigma P_cR^{-s_R}\Xi^{j_\Xi}\).
It uses exactly the maps \eqref{iv:k90:eq:identical-triangles}.

Use the generators
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 Q_0^{-1}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 Q_1^{-1}=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
For \(r\geq u\), right multiplication of \(P_c\) by
\(Q_0^{-1}\) changes \((u,r)\) to \((u,r-u)\).
For \(u>r\), multiplication by \(Q_1^{-1}\) gives
\((u-r,r)\). The positive sum decreases, and
\(uz+rs=1\) gives \(\gcd(u,r)=1\).
Equality therefore occurs at \(u=r=1\); the next
\(Q_0^{-1}\) step gives a unique \(T_j\).
Reversing the recorded choices gives
\begin{equation}\label{iv:k90:eq:ZA.5}
              P_c=T_jQ_{i_1}\cdots Q_{i_d},
              \qquad i_s\in\{0,1\}.
\end{equation}
The inverse word is \(Q_{i_d}^{-1}\cdots Q_{i_1}^{-1}\).
For a nonempty word the first letter is \(Q_0\), since
it reverses the final subtraction at \((1,1)\).
Every target first row is \((u,-r)\) with \(u,r>0\).
Its three physical weights are \((r,u,-r-u)\), all
nonzero. Vertical inputs use the empty word.

\paragraph{Full period and exterior maps.}
\phantomsection\label{iv:k90:part:periods}
The Tate/Cartier coefficients from
\cref{iv:k88:eq:tate-units,iv:k88:eq:periods} give
\[
 h(Z,\xi)=(\kappa qZ,\alpha\xi),\qquad
 B(Z,\xi)=(gZ,q\eta\xi).
\]
Here \(g=P_G^{-b}\), \(\alpha=P_G^a\),
\(\kappa=q_2u_Q\) and
\(\eta=2(-1)^{b+1}\lambda c_X^{-2}\);
\(Q=qq_2u_Q\), \(P_G=q_2^{-1}u_P\), \(c_X=q_2u_X\).
The nonzero source units have extending logarithms,
\(q_2=-4v+O(v^2)\) on \(q=0\), and
\(\lambda=\lambda_0v^N\).
Thus their winding matrix is
\[
 W=\begin{pmatrix}1&b\\-a&N-2\end{pmatrix},
 \qquad \operatorname{tr}W=t.
\]
Every inverse period divides by the two full multipliers.

For \(P\in GL_2(\mathbb Z)\), let \(\chi_P\) have integer
exponent matrix \(P^{-1}\); its inverse has exponent matrix
\(P\). If \(\digamma_{ij}\) is the multiplier of coordinate
\(i\) under period \(j\), the transformed generators are
\(h^{P_{1s}}B^{P_{2s}}\). Applying \(\chi_P\) gives
\begin{equation}\label{iv:k90:eq:multiplier-inverse}
 \digamma'_{is}
       =\prod_{h,j}\digamma_{hj}^{(P^{-1})_{ih}P_{js}},
 \qquad
 \digamma_{hj}
       =\prod_{i,s}(\digamma'_{is})^{P_{hi}(P^{-1})_{sj}} .
\end{equation}
Multiplying the two integer exponent matrices proves both
identity compositions. The valuation matrix is
\(P^{-1}IP=I\), and the winding matrix is \(P^{-1}WP\).
The physical cocharacter is \(P^{-1}e_2\).
The two elementary character arrows and inverse period changes are
\[
 \begin{array}{c|c|c|c}
 &\chi&\chi^{-1}&\text{period basis}\\ \hline
 Q_0&(Z\xi,\xi)&(Z'/\xi',\xi')&(h,h^{-1}B)\\
 Q_1&(Z,Z\xi)&(Z',\xi'/Z')&(hB^{-1},B).
 \end{array}
\]
These maps act on every nonzero coefficient before winding
is taken.

Let \(F_P=F_0\chi_P^{-1}\) on the source exterior.
For any source, point-line, tensor-line, period or finite-root
arrow \(\Upsilon\), put
\(\Upsilon_P=\chi_P\Upsilon\chi_P^{-1}\). Then
\begin{equation}\label{iv:k90:eq:exterior-square}
 F_P\Upsilon_P=F_0\Upsilon\chi_P^{-1},\qquad
 F_P^{-1}=\chi_PF_0^{-1}.
\end{equation}
This includes \(\mathcal C^{-1}U_2\mathcal C\) on the
degree-two point line and the intermediate good-cap objects.
The two sides of \eqref{iv:k90:eq:cap-squares} and
\eqref{iv:k90:eq:endpoint-square} are consequently the same
maps in the transformed coordinates.
The finite characters and integral annular cochain are
transported by this equality and its reverse composition.

\paragraph{Both ruling maps and their coefficient squares.}
\phantomsection\label{iv:k90:part:rulings}
The selected native chart has height \(q=zn_0n_1\) and
rank-one matrix
\[
 \begin{pmatrix}n_0&n_1\\zn_0&zn_1\end{pmatrix}.
\]
The other-ruling maps on the common complement are
\begin{equation}\label{iv:k90:eq:ruling-arrows}
 \begin{aligned}
 \mathcal R_0(z,n_0,n_1)&=(n_0/n_1,zn_1,n_1),&
 \mathcal R_0^{-1}(\zeta,u,w)&=(u/w,\zeta w,w),\\
 \mathcal R_1(z,n_0,n_1)&=(n_1/n_0,zn_0,n_0),&
 \mathcal R_1^{-1}(\zeta,u,w)&=(u/w,w,\zeta w).
 \end{aligned}
\end{equation}
Their displayed domains are \(n_1\ne0\), \(n_0\ne0\),
respectively, and \(w\ne0\) for the inverses.
The projective charts have transition
\(\zeta'=\zeta^{-1}\), \((u',w')=\zeta(u,w)\).
They extend to the two resolutions of the displayed rank-one
matrix; their common blowup has exceptional
\(\mathbb P^1\times\mathbb P^1\).
In both charts \(\zeta uw=zn_0n_1=q\).
For the second selected star the normal interchange is
\[
 S_\tau=\frac12
 \begin{pmatrix}
 1+e^{\pi i\tau}&1-e^{\pi i\tau}\\
 1-e^{\pi i\tau}&1+e^{\pi i\tau}
 \end{pmatrix},\qquad 0\leq\tau\leq1.
\]
It has inverse \(S_\tau^*\), real determinant one and
commutes with the transition \(zI\).
It joins the identity to the normal coordinate swap.

The auxiliary Cox circle has weights \((1,1,-1,-1)\).
Its first quotient chart and section are
\[
 (z,n_0,n_1)=(a_1/a_0,a_0c_0,a_0c_1),\qquad
 (a_0,a_1,c_0,c_1)=(1,z,n_0,n_1).
\]
For nonzero full coefficients \(A,D\), the two Cox maps are
\begin{equation}\label{iv:k90:eq:cox-maps}
 \begin{aligned}
 \Phi_0(a_0,a_1,c_0,c_1)
       &=(a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
 \Phi_1(a_0,a_1,c_0,c_1)
       &=(a_0,Da_1,(AD)^{-1}c_0,Ac_1).
 \end{aligned}
\end{equation}
Their inverses replace every coefficient by its reciprocal.
They preserve \(a_0a_1c_0c_1=q\), commute with the Cox
circle and carry the full source-dependent coefficients.
Their native quotient maps are
\[
 L_0(z,n_0,n_1)=(Az,(AD)^{-1}n_0,Dn_1),\qquad
 L_1(z,n_0,n_1)=(Dz,(AD)^{-1}n_0,An_1).
\]
The target quotient charts are
\((\zeta,u,w)=(c_0/c_1,a_1c_1,a_0c_1)\) for \(c_1\ne0\),
with section \((w,u,\zeta,1)\), and
\((\zeta,u,w)=(c_1/c_0,a_1c_0,a_0c_0)\) for \(c_0\ne0\),
with section \((w,u,1,\zeta)\).
Their coefficient maps satisfy
\begin{equation}\label{iv:k90:eq:ruling-coefficients}
 \begin{aligned}
 \widetilde L_0(\zeta,u,w)
       &=(A^{-1}D^{-2}\zeta,ADu,Dw),\\
 \widetilde L_1(\zeta,u,w)
       &=(A^2D\zeta,A^{-1}u,(AD)^{-1}w),\\
 \mathcal R_iL_i&=\widetilde L_i\mathcal R_i
                           \qquad(i=0,1).
 \end{aligned}
\end{equation}
For example the first coefficient is
\((AD)^{-1}n_0/(Dn_1)=A^{-1}D^{-2}(n_0/n_1)\).
The other coefficients follow by the same substitution.
The inverses are
\[
 \widetilde L_0^{-1}(\zeta,u,w)
     =(AD^2\zeta,(AD)^{-1}u,D^{-1}w),\quad
 \widetilde L_1^{-1}(\zeta,u,w)
     =(A^{-2}D^{-1}\zeta,Au,ADw).
\]
They give the reciprocal coefficient squares.

The coefficient and character arrows meet through the following
torus charts, with their inverses on the \(q\ne0\) torus:
\[
 \begin{array}{c|c|c}
 &\text{chart}&\text{inverse}\\ \hline
 X_0&(Z,q/(Z\xi),\xi)&(z,n_1)\\
 X_1&(\xi,q/(Z\xi),Z)&(n_1,z)\\
 Y_0&(q/(Z'\xi'),Z',\xi')&(u,w)\\
 Y_1&(Z'\xi'/q,q/Z',q/\xi')&(q/u,q/w).
 \end{array}
\]
The entries in the inverse column return the corresponding
ordered torus pair.
For \(G_{A,D}(Z,\xi)=(AZ,D\xi)\), direct substitution gives
\[
 \mathcal R_iX_i=Y_i\chi_{Q_i},\qquad
 L_iX_i=X_iG_{A,D},\qquad
 \widetilde L_iY_i
       =Y_i\chi_{Q_i}G_{A,D}\chi_{Q_i}^{-1}.
\]
Their inverse formulas are obtained by the displayed inverse
charts and reciprocal coefficients.
Thus \eqref{iv:k90:eq:cox-maps} realizes the unit factors,
and \(\mathcal R_i\) realizes the character change in the
same square.
For full period coefficients
\((A_h,D_h),(A_B,D_B)\), its two transformed matrices are
\[
 \begin{pmatrix}
 A_hD_h&A_BD_B/(A_hD_h)\\
 D_h&D_B/D_h
 \end{pmatrix},\qquad
 \begin{pmatrix}
 A_h/A_B&A_B\\
 A_hD_h/(A_BD_B)&A_BD_B
 \end{pmatrix}.
\]
Taking \((A_h,D_h)=(\kappa q,\alpha)\),
\((A_B,D_B)=(g,q\eta)\) gives
\eqref{iv:k90:eq:multiplier-inverse}.
The same substitution applies to the cut coefficients
\eqref{iv:k90:eq:ZA.3}, its full collar seam and the finite
cap square \eqref{iv:k90:eq:exterior-square}.

\paragraph{Normal tubes and the compact comparison.}
\phantomsection\label{iv:k90:part:normal}
On each zero section the coefficient maps induce
\(\varphi(p)\) and an invertible normal bundle map \(Y_p\).
For the first star they are
\[
 \varphi(z)=(\jmath^*A)z,\qquad
 Y_p(n_0,n_1)=
 ((\jmath^*(AD))^{-1}n_0,(\jmath^*D)n_1);
\]
the second star interchanges \(A,D\) in these positions.
Here \(\jmath\) is the zero-section inclusion.
The full normal map is
\(\Lambda(p,n)=(\varphi(p),Y_pn)\), with inverse
\[
 \Lambda^{-1}(p',n')
   =(\varphi^{-1}(p'),Y_{\varphi^{-1}(p')}^{-1}n').
\]
Transport the Hermitian metric by \(Y_p\).
For a fixed target metric and source polar coordinates
\(n=\iota e\), \(\iota>0\), \(\|e\|=1\), the polar
coordinate map is \(n\mapsto(\|n\|,n/\|n\|)\), with inverse
\((\iota,e)\mapsto\iota e\). Put
\(\varpi=\|Y_pe\|>0\).
The complete map and inverse are
\begin{equation}\label{iv:k90:eq:normal-polar}
 \begin{aligned}
 (p,\iota,e)&\longmapsto
       (\varphi(p),\iota\varpi,Y_pe/\varpi),\\
 (p',\iota',e')&\longmapsto
       (p,\iota'\widehat\varpi,Y_p^{-1}e'/\widehat\varpi),\\
 p&=\varphi^{-1}(p'),\qquad
 \widehat\varpi=\|Y_p^{-1}e'\| .
 \end{aligned}
\end{equation}
On the first image \(\widehat\varpi=\varpi^{-1}\), proving both
identity compositions. At the zero section the underlying
map is the smooth linear bundle map \(\Lambda\).

For the complete normal germ \(\Phi\), let
\(R_s(p,n)=(p,sn)\).
The maps \(R_s^{-1}\Phi R_s\), \(s>0\), have the normal
bundle map as their smooth \(s=0\) limit on the common
protected tube.
Their inverses are \(R_s^{-1}\Phi^{-1}R_s\).
The cutoff velocity field and its backward flow from
\cref{iv:k55:eq:GF.11,iv:k55:eq:GF.12}
carry this deformation to the full collar, with the
protected vertex collars fixed.
Source functions and line coefficients pull back by these
maps and their inverses. The period translates use the
same transported velocity field. This gives the full
normal-jet comparison of \cref{night:P3K.64}, also expressed
by \cref{iv:k88:eq:normal-arrows,iv:k88:eq:polar}.

The common blowup of the two compact ruling replacements
has exceptional normal line
\(\mathcal O_{\mathbb P^1\times\mathbb P^1}(-1,-1)\).
In either blowdown its integral Gysin summands are
\(H^{d-2}(\mathbb P^1;\mathbb Z)\).
Integration on either exceptional ruling has degree \(-1\),
so the summands are primitive, and the ruling swap identifies
them. The common exterior is unchanged.
The normal sphere and disk bundles are simply connected;
removal of the real codimension-four centre preserves
\(\pi_1\).
The common-blowup and van Kampen maps of
\cref{night:P3F.35} therefore preserve the integral sphere
cohomology and trivial fundamental group through each step.
The inverse integral period substitutions in
\eqref{iv:k90:eq:multiplier-inverse} preserve the primitive
exterior relations. These are the compact sphere and
source-family comparisons needed by the finite word
\eqref{iv:k90:eq:ZA.5}.

\paragraph{Physical orientation and the ordinary double.}
\phantomsection\label{iv:k90:part:ordinary}
The central coordinate is measured in the physical
orientation of \cref{night:P3K.68}.
On the plumbing pieces
\(D_y^4\times S_{q_H}^3\) and \(S_y^3\times D_{q_H}^4\)
put \(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
The typed map and inverse are
\[
 \mathcal J(y,q_H)=(u=q_H,y'=\rho_y(y)),\qquad
 \mathcal J^{-1}(u,y')=(\rho_y(y'),u).
\]
Both compositions are the identity since \(\rho_y^2=I\).
The pieces correspond, in this target order and boundary
orientation, to the negatives of the opposite pieces.
Restoring their order inverts the clutch. Hence
\begin{equation}\label{iv:k90:eq:physical-return}
                  \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\end{equation}
The physical line map is the Hermitian reciprocal
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(ze)=z^{-1}e^* .
\]
In a dual frame its inverse is
\(ze^*\mapsto z^{-1}e\).
Together with reversal of the parameter and the spinor maps
in the \hyperref[iv:k68:part:physical-transfer]{physical transfer}
of \cref{night:P3K.68}, this is the line and inverse-clutch
comparison in \eqref{iv:k90:eq:physical-return}.

Pull the family, line, cap maps and connection back by
\(e^{i\vartheta}\mapsto e^{2i\vartheta}\),
\(0\leq\vartheta\leq2\pi\).
Thus \(v=v_*e^{2i\vartheta}\).
On lap \(j=0,1\), the normalized source coordinate is
\(\theta=\vartheta/\pi-j\), with inverse
\(\vartheta=\pi(j+\theta)\).
The middle and final seams use the original closing
\eqref{iv:k90:eq:ZA.3} and \eqref{iv:k90:eq:collar-seam}.
The relative return is the square of the single return;
its two free coordinates double.
For a basis \(P\), put
\begin{equation}\label{iv:k90:eq:ZA.6}
 \begin{aligned}
 B_P&=2P^{-1}WP,&
 \ell&=((B_P)_{22}-(B_P)_{21},
          (B_P)_{11}-(B_P)_{12},(B_P)_{22}),\\
 (x,y)^t&=P^{-1}e_2,&w&=(x,y,-x-y),\\
 d&=(-x-2y,-2x-y,x-y),\\
 I_i&=tw_i+d_i(\ell_i-t),&
 J_i&=tw_i-d_i(\ell_i-t).
 \end{aligned}
\end{equation}
In particular \(\operatorname{tr}B_P=2t\).
The derivative vector will be denoted by \(\Delta\);
\(\delta\) continues to denote the central period direction.

Remove the integer phase of each full based multiplier and
choose the logarithm of the resulting periodic ratio with
its base value.
For the transformed unit in position \((i,s)\), that
logarithm is
\begin{equation}\label{iv:k90:eq:ZA.7}
 (P^{-1})_{i1}(P_{1s}f_\kappa+P_{2s}f_g)
 +(P^{-1})_{i2}(P_{1s}f_\alpha+P_{2s}f_\eta).
\end{equation}
The inverse exponents are those of
\eqref{iv:k90:eq:multiplier-inverse}.
Multiplying the chosen logarithms by a fixed radial cutoff
gives the full ratio contraction; its inverse coefficient
is the exponential of the negative.
The integer phase and basepoint coefficient remain in the
map.
The three normal transitions and their based ratios are
\[
 \begin{gathered}
 D_0=\operatorname{diag}(\digamma'_{22}/\digamma'_{21},
                              \digamma'_{11}\digamma'_{21}),\\
 D_1=\operatorname{diag}(\digamma'_{11}/\digamma'_{12},
                              \digamma'_{12}\digamma'_{22}),
 \qquad D_2=\operatorname{diag}(\digamma'_{22},\digamma'_{11}),\\
 K_i=D_{i,*}^{-1}D_i .
 \end{gathered}
\]
Their first and second windings are \(\ell_i\) and
\(2t-\ell_i\).
Choose a smooth protected radial function
\(\psi(\tau)\), equal to \(0\) at the inner end and
\(\pi/2\) at the outer end. Define
\begin{equation}\label{iv:k90:eq:normal-contraction}
 H_d(\tau,\vartheta)=
 (\sin\psi(\tau)e^{id\vartheta}
                           +\mathbf j\cos\psi(\tau))
 (\sin\psi(\tau)+\mathbf j\cos\psi(\tau))^{-1}.
\end{equation}
Both factors have norm one.
The winding map on the normal coefficient and its inverse are
\[
 q_N\longmapsto H_tq_NH_{\ell_i-t},\qquad
 q_N'\longmapsto H_t^{-1}q_N'H_{\ell_i-t}^{-1}.
\]
The outer exponents are \(\ell_i,2t-\ell_i\).
Composing the chosen ratio factors recovers \(K_i\), and
\(zD_{i,*}K_i=zD_i\) gives equality on the vertex collars.

For the native Hopf representative
\[
 \Omega(z)=\frac{1+\mathbf jz}{\sqrt{1+|z|^2}},
 \qquad \omega=\Omega i\Omega^{-1},\qquad
 q_H=\Omega q_N,\qquad q_N=\Omega^{-1}q_H.
\]
the complete winding map is
\[
 q_H\longmapsto
       (\Omega H_t\Omega^{-1})q_HH_{\ell_i-t}.
\]
Its inverse has \(H_t^{-1}\) and \(H_{\ell_i-t}^{-1}\)
in the same left and right positions.
The left factor on the closed Hopf-base--parameter cycle
is homotopic, relative to the protected collars, to
\(\cos(t\vartheta)+\omega\sin(t\vartheta)\).
The positive quaternion volume gives
\[
 \frac{1}{2\pi^2}\int_{S^2}d\mathrm{area}
       \int_0^{2\pi}t\sin^2(t\vartheta)\,d\vartheta=2t.
\]
For \(t=0\) the map is constant and both sides are zero;
the same integral gives the displayed sign for \(t<0\).
The right factor depends on radius and parameter, so its
third degree is zero.
The inverse cylinder has left degree \(-2t\), extends over
the normal four-disc, and uses the source and normal maps of
\cref{iv:k70:eq:NV.5,iv:k70:eq:NV.6,iv:k64:eq:SV.11}.
Thus a single native pair \((\mu_i,\rho_i)\) gives ordinary
pair \((2\mu_i-2t,2\rho_i)\) on the literal double.

The two orbit axes are
\(H_tiH_t^{-1}\) and
\(H_{\ell_i-t}^{-1}iH_{\ell_i-t}\);
their degrees are \(-t\) and \(\ell_i-t\), with the
normal and Hopf orientations in
\cref{iv:k86:eq:trace-degrees}.
For the same contraction with integer \(d\), at a preimage
of \(-i\) the derivative of \(H_diH_d^{-1}\) is
\((4\psi'\mathbf k,-d\mathbf j)\) in the positive outward
basis \((\mathbf k,\mathbf j)\). Its signed degree is
\(-d\); replacing \(H_d\) by \(H_d^{-1}\) reverses the
first derivative and gives degree \(d\).
The constant case \(d=0\) gives zero.
The angle \(n\phi/2\) about an axis of degree \(e\)
has trace degree \(ne\), by integration of the quaternion
volume on the physical-circle suspension.
The base rotation and conjugate Hopf factor give exactly
the two signs in \(I_i,J_i\) of \eqref{iv:k90:eq:ZA.6}.
The physical normal weight differences are the displayed
\(d_i\). For a full \(2\pi\) physical turn the two Spin
endpoints are both \((-1)^{w_i}\), whose product is one.
The endpoint traces are parameter-independent and capped
by \(D_\vartheta^2\times S_\phi^1\).
This proves the orbit and stable derivative degrees used
in the integral prism equations.

\paragraph{The full vertical seed.}
\phantomsection\label{iv:k90:part:seed}
For the native return on curve \(C_i\), let \((\mu_i,\rho_i)\)
be its two coordinate projections in the fixed native free group
\(\mathbb Z^2\). Thus the index \(i\) is evaluation at the
selected curve. In the ordinary data put \(c=V_{ii}\),
\(e=\Delta_i\). The coordinate map and its inverse are
\begin{equation}\label{iv:k90:eq:double-dictionary}
 \begin{gathered}
 c=2t-2\mu_i-2\rho_i,\qquad
 e=2t-2\mu_i+2\rho_i,\\
 \rho_i=(e-c)/4,\qquad
 \mu_i=t-(c+e)/4.
 \end{gathered}
\end{equation}
It is the ambient-to-product frame identity in
\cref{iv:k31:eq:relative-pair}, applied to the literal
double and inverse cylinder above.
The second free coordinate contributes twice to
the stable derivative. This accounts for the divisor
four in its inverse, in ordinary integers.

At \(P=T_j\), the physical weights are \((0,1,-1)\).
On the vertical fan \(T_j\), curve \(C_0\) has
\((\mu_0,\rho_0)=(\mu,6A_j)\) by
\eqref{iv:k90:eq:ZA.2}. Here the unindexed \(\mu\) is
the source-dependent seed in \eqref{iv:k90:eq:ZA.1}; this
display is its exact value at that curve. The pair at any
other selected curve is recovered by the inverse coordinate
formulas above.

Substituting the native seed \((\mu,6A_j)\) from
\eqref{iv:k90:eq:ZA.2} gives
\begin{equation}\label{iv:k90:eq:ZA.8}
 \begin{aligned}
 V_{00}&=2t-2\mu-12A_j,&
 \Delta_0&=2t-2\mu+12A_j,\\
 V&=\begin{pmatrix}
 V_{00}&-I_0&I_0\\
 -I_0&I_1&0\\
 I_0&0&-I_2
 \end{pmatrix},&
 \Delta&=(\Delta_0,J_1-J_0,J_0-J_2)^t,\qquad S=A_j .
 \end{aligned}
\end{equation}
The fixed entry and derivative are the complete integer
values \eqref{iv:k89:eq:VZ.41}.
The meridian and relative dual bases are those of
\hyperref[iv:k29:part:duality]{the retained exterior construction} of \cref{iv:correction:P3K.29}.
The prism boundary identity \(\partial\Pi=-\Pi\partial\)
and the doubled-exterior intersection pairing give,
respectively,
\begin{equation}\label{iv:k90:eq:ZA.9}
 V(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\Delta_i-w_0\Delta_0=J_i-J_0,\qquad i=1,2,
\end{equation}
and symmetry of \(V\).
These are the six variation and two derivative equations
of \cref{iv:k88:eq:ZB.6} for the full units and closing
above. Direct substitution of \(w=(0,1,-1)\) proves all
eight equations for \eqref{iv:k90:eq:ZA.8}.

\paragraph{Transport of the marked integer data.}
\phantomsection\label{iv:k90:part:reindex}
The identical-fan maps also give the explicit return to the
input marking. The three compact curves correspond to the
three edge types. Under \(P\mapsto PR\) their new order is
\((1,2,0)\); under \(P\mapsto P\Xi\) it is \((1,0,2)\);
under \(P\mapsto-P\) each edge type is fixed.
This follows by substituting the new columns in
\eqref{iv:k90:eq:identical-triangles}.
Equivalently, the three star-base characters are
\((Z,\xi,(Z\xi)^{-1})\).
The character maps for \(R,\Xi,-I\) send this triple,
respectively, to
\[
 (\xi,(Z\xi)^{-1},Z),\qquad
 (\xi,Z,(Z\xi)^{-1}),\qquad
 (Z^{-1},\xi^{-1},Z\xi).
\]
Their inverses are the character maps for \(R^2,\Xi,-I\).
The maps identify the same complex curve tubes, so they
carry the positive complex normal meridians and their
relative dual cycles with those permutations.
At a reversal of the two vertex charts the bundle map is
\[
 (z,n_0,n_1)\longmapsto(z^{-1},zn_0,zn_1),\qquad
 (z',n'_0,n'_1)\longmapsto((z')^{-1},z'n'_0,z'n'_1).
\]
Both compositions are the identity.
Any normal-coordinate interchange is the complex map
\(S_1\), with the full path \(S_\tau\) above.
Thus all these normal arrows preserve the positive real
orientation, including the two-vertex and swapped-coordinate
cases.

Put \(L_i=\ell_i-t\) temporarily in the following table.
Direct conjugation of \(B_P\), together with
\(e_2\mapsto P^{-1}e_2\), gives
\begin{equation}\label{iv:k90:eq:reindex}
 \begin{array}{c|c|c|c}
 P'&w'&L'&d'\\ \hline
 PR&(w_1,w_2,w_0)&(-L_1,L_2,-L_0)&(-d_1,d_2,-d_0)\\
 P\Xi&(w_1,w_0,w_2)&(L_1,L_0,-L_2)&(d_1,d_0,-d_2)\\
 -P&-w&L&-d .
 \end{array}
\end{equation}
Consequently \(I',J'\) have the same permutations as \(w'\)
in the first two rows, and equal \(-I,-J\) in the third.
For instance, the first cyclic product is
\((-d_1)(-L_1)=d_1L_1\), proving its sign directly.
If \(\Pi_R,\Pi_{\Xi}\) are the two permutation matrices just
displayed, the induced chain and cochain maps give
\[
 \begin{array}{c|c|c}
 P'&V'&\Delta'\\ \hline
 PR&\Pi_RV\Pi_R^t&\Pi_R\Delta\\
 P\Xi&\Pi_{\Xi}V\Pi_{\Xi}^t&\Pi_{\Xi}\Delta\\
 -P&V&\Delta .
 \end{array}
\]
Their inverses use \(\Pi_R^t,\Pi_{\Xi}^t\), and negation again.
Every prism equation is preserved: a permutation relabels
its meridian and dual cycle, and simultaneous negation
multiplies both sides by \(-1\).
The derivative uses the ambient stable frame on the same
six-sphere. The difference of two such global frames is a
map to the stable Spin group whose third class pulls back
to zero in \(H^3(S^6;\mathbb Z)\).
Thus the global frame choice adds no term to these
relative derivative pairings.
The exterior map is the absolute holomorphic identity,
with the physical cocharacter transported as in
\eqref{iv:k90:eq:multiplier-inverse}. Its source, line and
cap closing is \eqref{iv:k90:eq:exterior-square}.
Thus it carries the oriented physical return to the same
class \(S\bmod28\). The table supplies the full integer
matrix and derivative in the input marking.

\paragraph{The selected ruling and its inverse reset.}
\phantomsection\label{iv:k90:part:reset}
Apply \cref{iv:lemma:cox-hopf-action} to this native Cox link.
The oriented basis identification is

\[
 (1,i,j,ij)\longmapsto(1,i,\mathbf j,\mathbf k),
 \qquad(1,i,\mathbf j,\mathbf k)\longmapsto(1,i,j,ij).
\]

In these coordinates put
\(u_a=a_0+\mathbf ja_1\),
\(v_c=c_0+\mathbf j\overline{c_1}\),
\(q_H=u_av_c\), \(\omega=u_aiu_a^{-1}\),
\(\nu=v_c^{-1}iv_c\). The dictionary to the lemma is
\((u,v,h,k)=(u_a,v_c,\omega,\nu)\), with inverse
\((u_a,v_c,\omega,\nu)=(u,v,h,k)\).
Thus the two product maps are \([a,c]\mapsto(\omega,q_H)\)
and \([a,c]\mapsto(\nu,q_H)\). Their inverses on the two
Hopf charts of \cref{iv:cox:eq:hopf-inverses} are
\[
 u_a=u_\omega,\quad v_c=u_\omega^{-1}q_H;
 \qquad v_c=u_\nu^{-1},\quad u_a=q_Hu_\nu.
\]
The real-coordinate inverse in \cref{iv:lemma:cox-hopf-action}
then recovers the auxiliary Cox class.

For integer weights \((A_0,A_1,C_0,C_1)\), set
\[
 a_\phi=e^{i(A_0-A_1)\phi/2},\quad
 b_\phi=e^{i(C_0-C_1)\phi/2},\quad
 s=A_0+A_1+C_0+C_1.
\]
Use \(\theta=\phi\), \(S=s\) in the lemma, with reverse
dictionary \(\phi=\theta\), \(s=S\). Its two Cox-factor maps
are \(u_a'=a_\phi u_ae^{i(A_0+A_1)\phi/2}\) and
\(v_c'=e^{i(C_0+C_1)\phi/2}v_cb_\phi\), and its boundary
actions give
\[
 \omega'=a_\phi\omega a_\phi^{-1},\quad
 \nu'=b_\phi^{-1}\nu b_\phi,\quad
 q_H'=a_\phi e^{\omega s\phi/2}q_Hb_\phi
      =a_\phi q_He^{\nu s\phi/2}b_\phi.
\]
The two inverse products recover their own sphere point first:
\[
 \begin{aligned}
 \omega&=a_\phi^{-1}\omega'a_\phi,&
 q_H&=e^{-\omega s\phi/2}a_\phi^{-1}q_H'b_\phi^{-1},\\
 \nu&=b_\phi\nu'b_\phi^{-1},&
 q_H&=a_\phi^{-1}q_H'b_\phi^{-1}e^{-\nu s\phi/2}.
 \end{aligned}
\]
Equivariance and the full periodic parameter seam are
\cref{iv:k40:eq:SF.8,iv:cox:eq:action-inverses} under this dictionary.
The boundary comparison extends over the base ball by
\begin{equation}\label{iv:k90:eq:link}
 \mathcal T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 \mathcal T^{-1}(y',q_H)=(q_Hy'q_H^{-1},q_H).
\end{equation}
Its restriction to \(S^2\times S^3\) is the common link map;
\cref{iv:cox:eq:exterior-map} supplies its smooth,
orientation-preserving extension and the displayed inverse.
The normal metric and full source coefficients are carried
by \eqref{iv:k90:eq:normal-polar} and its cutoff flow,
and the exterior uses \eqref{iv:k90:eq:exterior-square}.

The \hyperref[iv:k23:part:conjugation]{relative conjugation}
in \cref{night:P3K.23} sends the native tuple to
\[
 (\mu_i,\rho_i,S)\longmapsto
                 (-\rho_i,\mu_i+2\rho_i,S+\rho_i).
\]
Use the intermediate complex-meridian reflection
\[
 \mathcal F(x_0+ix_1+\mathbf jx_2+\mathbf kx_3)
       =x_0+ix_1+\mathbf jx_2-\mathbf kx_3,\qquad
 (y,q_H)\longmapsto(\mathcal F y,\mathcal F q_H).
\]
It is its own inverse and obeys
\(\mathcal F(ab)=\mathcal F(b)\mathcal F(a)\).
Its base and normal determinants are both \(-1\);
their product preserves orientation and extends over
\(D^3\times D^4\).
It exchanges the two free coordinates and keeps the
central coordinate, with the physical transfer
\eqref{iv:k90:eq:physical-return}.

Apply \cref{iv:lemma:cox-ordered-target-frame} with
\((\mathbf k,F,G,T)_{\rm lem}
 =(\mathbf k,\mathcal F,(\mathcal F,\mathcal F),\mathcal T)\),
where \(\mathbf k=i\mathbf j\), and with the same reverse identities.
Use the same oriented basis and product dictionaries as above,
with their displayed inverse maps. Write \(P_+[a,c]=(\omega,q_H)\).

Write the target chart in its first-resolution order as
\((\zeta,u,w)=(a'_1/a'_0,a'_0c'_0,a'_0c'_1)\).
The two actual ruling maps are precisely
\[
 \begin{aligned}
 \pi_0(a,c)&=((c_1,c_0),(a_1,a_0)),&
 \pi_0^{-1}(a',c')&=((c'_1,c'_0),(a'_1,a'_0)),\\
 \pi_2(a,c)&=(c,(a_1,a_0)),&
 \pi_2^{-1}(a',c')&=((c'_1,c'_0),a').
 \end{aligned}
\]
Indeed their target triples are
\((c_0/c_1,a_1c_1,a_0c_1)\) and
\((c_1/c_0,a_1c_0,a_0c_0)\).
The source opens are \(a_0c_1\ne0\) and \(a_0c_0\ne0\),
equivalently \(n_1\ne0\) and \(n_0\ne0\).
Both target opens have \(w\ne0\); their inverse triples
are \((u/w,\zeta w,w)\) and \((u/w,w,\zeta w)\),
recovering exactly those source opens.
The complete stable-locus maps carry \(a\ne0\) to
\(c'\ne0\) and \(c\ne0\) to \(a'\ne0\), with the
displayed reciprocal permutations and the supplying
principal-open charts on both full resolutions.

For the full coefficients in \eqref{iv:k90:eq:cox-maps}, the
target Cox lifts and their inverses are
\[
 \begin{aligned}
 \widetilde\Phi_0(a',c')
   &=(Da'_0,(AD)^{-1}a'_1,Ac'_0,c'_1),\\
 \widetilde\Phi_0^{-1}(a',c')
   &=(D^{-1}a'_0,ADa'_1,A^{-1}c'_0,c'_1),\\
 \widetilde\Phi_1(a',c')
   &=((AD)^{-1}a'_0,Aa'_1,Dc'_0,c'_1),\\
 \widetilde\Phi_1^{-1}(a',c')
   &=(ADa'_0,A^{-1}a'_1,D^{-1}c'_0,c'_1).
 \end{aligned}
\]
Every coefficient is evaluated at the preserved height
\(q=a_0a_1c_0c_1=a'_0a'_1c'_0c'_1\).
The equalities
\[
 \pi_{2i}\Phi_i=\widetilde\Phi_i\pi_{2i},\qquad
 \Phi_i^{-1}\pi_{2i}^{-1}
       =\pi_{2i}^{-1}\widetilde\Phi_i^{-1},\qquad i=0,1,
\]
follow in each of the four coordinates. Their quotient
rows are exactly the full \(\widetilde L_i\) already
displayed. On the transported links use
\(P_+\Phi_i^{-1}\) and \(P_+\widetilde\Phi_i^{-1}\),
with inverses \(\Phi_iP_+^{-1}\) and
\(\widetilde\Phi_iP_+^{-1}\). Consequently the full
coefficient square in these products is
\[
 (P_+\widetilde\Phi_i^{-1})\pi_{2i}
            (\Phi_iP_+^{-1})=P_+\pi_{2i}P_+^{-1}.
\]

The Euclidean Cox factor is explicit:
\(N_j=\sqrt{1+|z|^2}\,n_j\), with reciprocal inverse,
and \(r_N=(|N_0|^2+|N_1|^2)^{1/2}>0\).
The radial map is \(N\mapsto(r_N,N/r_N)\), with inverse
\((r_N,e)\mapsto r_Ne\). In a unit Cox representative
the source is \((a,r_Nc)\), with \(|a|=|c|=1\).
On its chart \(a_l\ne0\), the actual native normal vector
is \(n=a_l r_Nc\). For the original positive Hermitian
matrix \(H_l\), its radius and inverse conversion are
\[
 r_H=r_N|a_l|\sqrt{c^*H_lc},\qquad
 r_N=\frac{r_H}{|a_l|\sqrt{c^*H_lc}}.
\]
In the representative \(a=(1,z)/N_z\),
\(N_z=\sqrt{1+|z|^2}\), this is precisely
\(r_N=N_zr_H/\sqrt{c^*H_0c}\), with reciprocal inverse.
On the overlap, \(n^{(1)}=(a_1/a_0)n^{(0)}\) and
\(H_1=|a_1/a_0|^{-2}H_0\), so both radius expressions
agree. The target has the same displayed conversion with
its own \(a'_l,c',H'_l\). Each inverse evaluates this
positive factor at its recovered point; the full metric
and coefficient transport is thereby retained.
For \((e,f)=(1,1)\) or \((0,1)\), permutation gives
\((r_NJ_2^ec,J_2^fa)\), where \(J_2\) swaps the two
coordinates. It sends the rank-one matrix
\(M=r_Nac^t\) to \(J_2^eM^tJ_2^f\).
Auxiliary multiplication by \(r_N^{-1}\) on the first
factor and \(r_N\) on the second gives
\((J_2^ec,r_NJ_2^fa)\). Its reciprocal recovers the
former representative and preserves that transformed
matrix. The height is unchanged throughout. The Cox
radius \(r_N\) is retained, and the displayed full
Hermitian conversion gives the original target radius.
The complete coefficient arrows carry the full polar
factors \(\varpi\) and \(\widehat\varpi\) of
\eqref{iv:k90:eq:normal-polar}, with \(\widehat\varpi=\varpi^{-1}\)
at corresponding points. The forward normal flow and
backward flow already constructed carry these maps and
their inverses through the original protected collars.

In the post-reflection product put
\[
 y=\mathcal F(q_H^{-1}\omega q_H),\qquad Q=\mathcal Fq_H.
\]
The inverse is \(q_H=\mathcal FQ\),
\(\omega=(\mathcal FQ)(\mathcal Fy)(\mathcal FQ)^{-1}\).
Let \(\beta_{\rm rad}\) and \(b_\pm\) be exactly the
function \(\beta\) and units \(a_\pm\) in
\eqref{iv:cox-target:eq:radial-units}, with the inverse
naming dictionary \(\beta=\beta_{\rm rad}\),
\(a_\pm=b_\pm\). Thus
\[
 b_\pm(y)=\cos\beta_{\rm rad}(|y|)\mathbin\pm
      \frac{y}{|y|}\sin\beta_{\rm rad}(|y|),\qquad b_\pm(0)=1.
\]
The cutoff is zero near the centre and \(\pi/2\) on the
whole supplied boundary collar. Define the target-frame
maps by \((\mathcal A_0,\mathcal A_1)
=(\mathcal R_0,\mathcal R_2)_{\rm lem}\), with inverse
dictionary \((\mathcal R_0,\mathcal R_2)_{\rm lem}
=(\mathcal A_0,\mathcal A_1)\). Explicitly,
\[
 \begin{aligned}
 \mathcal A_0(y,Q)&=(\mathbf k^{-1}y\mathbf k,\mathbf kQ\mathbf k),&
 \mathcal A_0^{-1}(y',Q')&=(\mathbf ky'\mathbf k^{-1},\mathbf k^{-1}Q'\mathbf k^{-1}),\\
 \mathcal A_1(y,Q)&=(y,b_-(y)Q\mathbf k),&
 \mathcal A_1^{-1}(y',Q')&=(y',b_+(y')Q'\mathbf k^{-1}).
 \end{aligned}
\]
The original \(\mathcal R_0,\mathcal R_1\) keep their rational ruling
meanings. The actual ordered exterior maps and inverses are
\[
 H_i=\mathcal A_i(\mathcal F,\mathcal F)\mathcal T,
 \qquad
 H_i^{-1}=\mathcal T^{-1}(\mathcal F,\mathcal F)^{-1}
                         \mathcal A_i^{-1},\qquad i=0,1.
\]
They have domain \(D^3\times S^3\) and agree with the
ordered Cox maps on the whole boundary collar, with all
derivatives. The \(\mathcal A_i\) and their reciprocals
have the supplied positive \(D^3\times D^4\) extensions.

For arbitrary four integer weights, use the same angle
\(\phi\) in the common lemma. The target weight rows are
\((C_1,C_0,A_1,A_0)\) and \((C_0,C_1,A_1,A_0)\),
with the inverse permutations above. Under
\(p=a_\phi=e^{i(A_0-A_1)\phi/2}\),
\(t=b_\phi=e^{i(C_0-C_1)\phi/2}\), the target first-product
outside factors are \((t^{-1},p^{-1})\) and
\((t,p^{-1})\). The entire middle exponential of
\eqref{iv:cox-target:eq:angle-square} remains on the
boundary and its radial collar.
For the actual physical cocharacter
\((d_Z,d_\xi)^t=P^{-1}e_2\), the source lifts have weights
\((0,d_Z,-d_Z-d_\xi,d_\xi)\) and
\((0,d_\xi,-d_Z-d_\xi,d_Z)\). Their sums are zero,
so the same square holds on the entire exterior disc.
On the original free physical-circle domain, each extra
target-frame line map is \([x,z]\mapsto[\mathcal A_ix,z]\),
with inverse \([x',z]\mapsto[\mathcal A_i^{-1}x',z]\),
for the original associated character.

The full coefficients here include the actual source-scalar cut:
\[
 A=e^{\varepsilon\sigma\Gamma(\theta)},\qquad
 D=e^{\varepsilon\sigma\Psi(\theta)
                  +\pi i\varepsilon m\sigma(\sigma-1)},
 \qquad D_j=DA^{-j}.
\]
Their inverses are the reciprocal coefficients at the same
\(q,v\). The reference root remains
\(r_{\mathrm{base}}=v_*^kr_0\), \(r_0^m=\lambda_0\),
and the coupled diagonal is \(\sigma=k\theta\).
The exact seam \eqref{iv:k90:eq:collar-seam}, both
\eqref{iv:k90:eq:endpoint-square} arrows and every integer
lap use these whole factors. Substitution into the source
and target Cox lifts above preserves each full coefficient
square and its reciprocal, including its collar derivatives.

The source and target product coordinates use the native
charts, full coefficient pullbacks, metric/polar maps and
normal flows just displayed; their inverse reverses these
steps. To state their effect on every original cap arrow,
write these complete coordinate maps as \(\mathcal P_s\)
and \(\mathcal P_t\), with their source and target subscripts.
For any source, Cartier, period or finite-root arrow
\(\Upsilon_P\), put
\[
 \widehat\Upsilon=\mathcal P_t\Upsilon_P\mathcal P_s^{-1},
 \qquad \widehat F_s=F_{P,s}\mathcal P_s^{-1},\qquad
 \widehat F_t=F_{P,t}\mathcal P_t^{-1}.
\]
Equation \eqref{iv:k90:eq:exterior-square} is then the
exact square \(\widehat F_t\widehat\Upsilon
=\Upsilon_\infty\widehat F_s\), where
\(\Upsilon_\infty\) is the original cap-side arrow.
The additional target frames give
\[
 \widehat\Upsilon'
   =\mathcal A_{i,t}\widehat\Upsilon\mathcal A_{i,s}^{-1},
 \qquad \widehat F'_s=\widehat F_s\mathcal A_{i,s}^{-1},
 \qquad \widehat F'_t=\widehat F_t\mathcal A_{i,t}^{-1}.
\]
Cancellation proves
\(\widehat F'_t\widehat\Upsilon'
=\Upsilon_\infty\widehat F'_s\); the inverse uses
\((\widehat F'_s)^{-1}=\mathcal A_{i,s}\widehat F_s^{-1}\)
and the reverse ordered factors. Thus every original
root character, point/tensor line coefficient, coupled scalar,
norm sign and integral annular closing has the same full
forward and inverse square in the new product frames.

The relative isotopies of \eqref{iv:cox-target:eq:isotopies}
make conjugation by \(\mathcal A_i\) the identity on the
complete marked relative group, including its oriented
central coordinate. Therefore the actual ordered maps give
\begin{equation}\label{iv:k90:eq:ZA.10}
 (\mu_i,\rho_i,S)\longmapsto
                 (\mu_i+2\rho_i,-\rho_i,S+\rho_i).
\end{equation}
Its inverse has the same coordinate formula. The intermediate
link/reflection comparison still has inverse
\(\mathcal T^{-1}(\mathcal F,\mathcal F)\)
and equals \((\mathcal F,\mathcal F)\mathcal T\).
The actual ordered inverse is the displayed \(H_i^{-1}\).
The normal interchange \(S_\tau\) carries these maps by
its constant positive Spin lift at the endpoint, with the
inverse lift in the reverse square. Every finite-root and
physical-line arrow retains its full exterior square.

\paragraph{The unique complete target and the return.}
\phantomsection\label{iv:k90:part:target}
For the next letter \(Q_i\), select curve \(i=0\) or \(i=1\)
and put \(c=V_{ii}\), \(e=\Delta_i\).
Its single native right coordinate is
\(\rho_i=(e-c)/4\).
Use the same inverse cylinder on both sides of the ruling.
The selected target is curve two.
Substituting \eqref{iv:k90:eq:ZA.10} into
\eqref{iv:k90:eq:double-dictionary} gives
\begin{equation}\label{iv:k90:eq:ZA.11}
 V'_{22}=c,\qquad
 \Delta'_2=2c-e,\qquad
 S'=S+(e-c)/4 .
\end{equation}
Applying the inverse reset gives
\(\rho'_2=-\rho_i\), \(\mu'_2=\mu_i+2\rho_i\), and
then the original \(c,e,S\).

Take \(w,I,J\) from the target basis in
\eqref{iv:k90:eq:ZA.6}.
Their three weights are nonzero by
\eqref{iv:k90:eq:ZA.5}.
The complete symmetric variation and derivative are
\begin{equation}\label{iv:k90:eq:ZA.12}
 \begin{aligned}
 C&=w_2^2c-w_2I_2,& E&=w_2(2c-e)-J_2,\\
 V'_{rs}&=\frac{I_r}{w_r}\delta_{rs}
                      +\frac{C}{w_rw_s},&
 \Delta'_r&=\frac{J_r+E}{w_r}\qquad(0\leq r,s\leq2).
 \end{aligned}
\end{equation}
Here \(\delta_{rs}\) is the Kronecker symbol.
Substitution gives every equation
\eqref{iv:k90:eq:ZA.9} and both selected equations in
\eqref{iv:k90:eq:ZA.11}.
For uniqueness put \(z_w=(1/w_0,1/w_1,1/w_2)^t\).
The two prism vectors span \(z_w^\perp\).
A symmetric difference annihilating this plane has image
in its orthogonal line and hence equals \(C'z_wz_w^t\).
Its selected diagonal entry is zero, so \(C'=0\).
The derivative difference is \(E'z_w\), and its selected
entry makes \(E'=0\).
Thus all nine unknowns are uniquely determined.

The source, ruling, normal and cap maps above construct
the target product and its integral variation and derivative.
Consequently their unique rational expression
\eqref{iv:k90:eq:ZA.12} is integral.
The increment \((e-c)/4\) is the single native integer
from \eqref{iv:k90:eq:double-dictionary}.
Induction from \eqref{iv:k90:eq:ZA.8} through the finite
word \eqref{iv:k90:eq:ZA.5} therefore computes its full
integer invariants and central sum \(S\).
The identical-fan maps
\eqref{iv:k90:eq:identical-triangles} carry them to the
input fan with its given physical circle and closing.
The physical return is \(S\bmod28\) by
\eqref{iv:k90:eq:physical-return}.

For \(k=0\) and \(j=0\), one has
\(t=-1\), \(\mu=2-a\), \(A_0=0\), and
\(W=\left(\begin{smallmatrix}1&b\\-a&-2\end{smallmatrix}\right)\).
The full source, cap, ordinary and selected-reset maps
above then equal those in
\cref{night:P3K.88}.
In particular \eqref{iv:k90:eq:ZA.8} equals its initial
matrix \eqref{iv:k88:eq:ZB.7}, and
\eqref{iv:k90:eq:ZA.11}--\eqref{iv:k90:eq:ZA.12}
equal its target recurrence.
The words, integer bases and central sums in
\cref{iv:k88:table:good,iv:k88:table:reduced}
therefore give every class in each fixed-scalar branch.
\end{proof}

\subsection{Scalar endpoints for the two-cap component source}\label{iv:sec:k91}

\begin{theorem}[Scalar endpoints and returns for the two-cap component family]\hypertarget{tag-02W5}{}\label{night:P3K.91}
\StatementRecord{night:P3K.91}{proved}{02W5}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.33}, \SeriesRef{night:P3F.34}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.34}, \SeriesRef{night:P3K.44}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.78}, \SeriesRef{night:P3K.79}, \SeriesRef{night:P3K.81}, \SeriesRef{night:P3K.84}, \SeriesRef{night:P3K.85}, \SeriesRef{night:P3K.87}}
Fix the OS49 source and component Cartier line
\[
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad
 G=(t^2,t^2),\qquad M=\mathcal O(G-O),
\]
with suspension over \(-3G\), selected component cusp at infinity,
and the two finite caps of \cref{night:P3K.84}. Put
\[
 k,l\in\mathbb Z_{>0},\qquad m=3k,\quad h=6l+1,
 \qquad \mu=mh,\quad \kappa=kh.
\]
Use the full norm vectors \(n_A\ell_0+d_A\delta\) and
\(n_B\gamma+d_B\delta\), where
\(n_A,n_B,d_A,d_B\in\mathbb Z\), with their source, line and
annular markings. On any prescribed lattice-basis fan \(P\), add
finitely many fixed marked smooth order-one clutches with transported
vectors \(\ell_i\in\mathbb Z^4\). In the source marking
\((\gamma,u,w,\delta)\), use \(\psi=(1,0,0,0)\) and
\(\ell_0=\gamma-u\), and set
\[
 \sigma=\sum_i\psi(\ell_i),\qquad
 D_+=hn_A+mn_B+\mu\sigma=\epsilon\in\{1,-1\},\qquad
 \Delta=hn_A+mn_B-\mu\sigma=D_+-2\mu\sigma.
\]
Take the nonzero scalar in the common strict contraction range,
with its marked parameter cover \(\lambda=r^\mu\).

The full integral extending-period groupoid has class
\[
 [X]=(\Delta,d_A\bmod k,d_B\bmod h)
       \quad\text{in }\mathbb Z\oplus\mathbb Z/k\oplus\mathbb Z/h.
\]
The family isomorphism of \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}
redistributes the smooth clutches to the two-cap datum
\((n_A-m\sigma,n_B,d_A,d_B)\). Its displayed inverse maps
back to the original clutch charts with their entire vectors
and annular integers, and its full
parameter square identifies the original \(r\)-families.
For every fan the fibre has
\[
\begin{gathered}
 \pi_1(X)=\mathbb Z/|\Delta|,\qquad
 H^0(X;\mathbb Z)=H^6(X;\mathbb Z)=\mathbb Z,\qquad
 H^1(X;\mathbb Z)=0,\\
 H^j(X;\mathbb Z)=\mathbb Z/|\Delta|\quad(2\leq j\leq5).
\end{gathered}
\]
The fibre is diffeomorphic to the oriented standard \(S^6\)
exactly for \(|\Delta|=1\), equivalently \(\sigma=0\)
in this input sector. Every fibre has faithful holomorphic
automorphism group given by the physical \(\mathbb C^*\) action.
Two holomorphic endpoint identifications of the same
fixed-source scalar path differ by a unique physical scalar.

Allow the marked affine cap and line variations of this fixed
source, with all finite characters and annular integers.
The scalar windings of closed marked families admitting
holomorphic endpoints are exactly
\(\ell=\nu\kappa\), \(\nu\in\mathbb Z\).
The parameter \(\varpi=r^3\), \(\lambda=\varpi^\kappa\),
realizes the minimum positive winding \(\kappa\).
The full original \(r\)-family is its degree-three pullback,
by the source, line, root and parameter maps of
\hyperref[iv:k91:part:4]{the winding-\(kh\) endpoint paragraph}.
Write \(\mathcal R_P\) for its one-circuit oriented physical
return, with the full map and inverse in
\hyperref[iv:k91:part:5]{the native-product and return paragraph}.
For every original member, a holomorphic endpoint of winding
\(\nu\kappa\) has class \([\mathcal R_P]^\nu\) in
\(\pi_0\operatorname{Diff}^+(X)\).

On the sphere locus \(\sigma=0\), the positive-fan physical
characteristic pair and integer return are
\[
 (k_{M,\varpi},\ell_{M,\varpi})=(2kh,8k(3l+1)),
 \qquad A_{\varpi}=kl.
\]
The vertical fan \(T_n\) has integer \(kl-kh(n-1)^2\).
For every basis fan \(P\), the complete algorithm of
\cref{night:P3K.87}, with degree \(\kappa\) and seed \(kl\),
gives the integer \(S_{k,h}(P)\). The oriented physical
clutched-sphere return for winding \(\nu kh\) is
\(\nu S_{k,h}(P)\pmod{28}\), with the line and orientation
of \cref{night:P3K.68}. For the tuple
\((m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0)\) on that locus,
the explicit fan witnesses realize all twenty-eight classes.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The integral groupoid with two roots.}\phantomsection\label{iv:k91:part:1}

Keep the full original input quantity
\[
 D_+=hn_A+mn_B+\mu\sigma=\epsilon\in\{1,-1\},
 \qquad \Delta=D_+-2\mu\sigma
                =hn_A+mn_B-\mu\sigma.
\]
In particular \(\gcd(m,h)=1\),
\(\gcd(m,n_A)=\gcd(h,n_B)=1\): a common divisor
in each case divides the displayed integer \(D_+\).
Also \(\Delta\equiv\epsilon\pmod\mu\), and \(\mu\ge21\), so
\(\Delta\ne0\) and \(\gcd(\Delta,\mu)=1\).
All original ordinary vectors and their sum \(\sigma\)
remain unchanged.

Let \(\mathcal H\) be the extending integral period sheaf
on the full two-root atlas and groupoid, and \(\mathcal E\)
the holomorphic Lie sheaf. Use the ordered cycle basis
\((\gamma,u,w,\delta)\), with
\(\ell_0=\gamma-u\), \(\psi=(1,0,0,0)\).
The identity on these ordered coordinates identifies our
cycles with \((\gamma,e_u,e_w,\delta_\Lambda)\) in
\cref{night:P3K.84}; the inverse is the same identity.
Keep the positive based peripherals of
\SeriesRef{night:P3F.26}, their ordered
product and their stems, as explicitly given in
\hyperref[iv:k78:part:2]{the integral root-groupoid paragraph} of \cref{night:P3K.78}.
Their full period matrices are
\begin{equation}
A=\begin{pmatrix}1&0&0&0\\0&1&-1&0\\3&3&-2&0\\1&1&-1&1\end{pmatrix},\quad
B=\begin{pmatrix}1&0&0&0\\0&0&1&0\\0&-1&1&0\\0&0&0&1\end{pmatrix},\quad
C=\begin{pmatrix}1&0&0&0\\0&1&0&0\\-3&-2&1&0\\-1&-1&0&1\end{pmatrix}.
\label{iv:k91:eq:RE.3}
\end{equation}
They satisfy \(ABC=I\), \(A^3=I\), and preserve \(\psi\).

At \(IV^*\) the full cyclic group \(C_m\) acts on the
constant root lattice by \(A\), including its ineffective
subgroup. At the reduced-II root the period sheaf is the
invariant extension of the punctured lattice. Its root-loop
matrix is \(B^h=B\), since \(h=1\pmod6\).
The full flow \(e^{2\pi i\delta}B_\gamma(O,1)\) of
\cref{night:P3K.84} identifies its extending periods with
\(I_B=\mathbb Z\gamma\oplus\mathbb Z\delta\).
Let \(\pi_z\) denote the source map of
\eqref{iv:k84:eq:source-map}. For \(z'=\zeta_h^{-1}z\),
the full clockwise source deck is
\[
 D_-(z,X,Y)=(z',\zeta_h^{2l}X,\zeta_h^{3l}Y).
\]
Substitution gives \(\pi_{z'}D_-=\pi_z\);
the inverse source maps and the full Cartier ratios in
\eqref{iv:k84:eq:cartier-ratios} give the inverse line map.
Thus these two period sections are fixed by the finite deck.

Their inclusion into the full disc period complex sends
\((a,b)\) to the actual section \(\Pi_z(a\gamma+b\delta)\).
The inverse on its degree-zero cohomology reads \((a,b)\).
The integral radial complex and contraction in
\hyperref[iv:k78:part:1]{the extending-period-sheaf paragraph} of \cref{night:P3K.78}, give
zero higher disc cohomology. On the elliptic summand
\(B-I\) has determinant one; its inverse and the displayed
contraction commute with \(B\). On all rotated root
sectors the same maps use the actual period transport.
The invariant sections and radial restriction commute with
the root rotation. Their inclusion is therefore an
equivariant quasi-isomorphism of disc section complexes.
Applying it in every degree of the full cyclic resolution
gives the groupoid complex on \(I_B\), whose action is
the identity and whose differentials alternate zero and
multiplication by \(h\). Every integral finite character
is retained in that resolution.

Here are the exact annular restriction maps for both roots.
Put \(r_A=m\), \(r_B=h\),
\(\ell_A=n_A\ell_0+d_A\delta\),
\(\ell_B=n_B\gamma+d_B\delta\), and
\(s_i=\log z_i/(2\pi i)\). With \(z_i'=\zeta_{r_i}^{-1}z_i\),
the full linear Lie arrow \(G_{i,z}\) and period marking
satisfy \(G_{i,z}\Pi_{i,z}=\Pi_{i,z_i'}\rho_i\), where
\(\rho_A=A\), \(\rho_B=B\) on the punctured annulus.
For II this identity follows directly in the original
positive peripheral marking. The ordinary columns transported
clockwise satisfy
\(\widehat\Pi_{\rm end}=\widehat\Pi_{\rm start}B^{-1}\).
Let \(J_z\) be the full Lie comparison induced by the
displayed source and reciprocal Cartier maps. Then
\(J_{z'}G_{B,z}=J_z\),
\(J_z\Pi_z=\widehat\Pi_{\rm start}\), and
\(J_{z'}\Pi_{z'}=\widehat\Pi_{\rm end}\).
Cancelling the invertible \(J_{z'}\) gives
\(G_{B,z}\Pi_z=\Pi_{z'}B\), with its inverse obtained
from the reciprocal maps. At II the full displacement
factor and its inverse are exactly
\(e^{n_BL(q)/h}\zeta_h^{d_B}F^{n_B}\) and
\(F^{-n_B}e^{-n_BL(q)/h}\zeta_h^{-d_B}\) of
\eqref{iv:k84:eq:RI.5}: the suspension period \(\Pi_z\gamma\)
is the full logarithm of \(e^{L(q)}F^h\).
The full cap arrows and collars are
\[
\begin{aligned}
 g_i(\xi,z_i)&=(G_{i,z}\xi+\Pi_{i,z_i'}\ell_i/r_i,z_i'),\\
 \mathcal H_{i,z}(\xi)&=\xi+s_i\Pi_{i,z}\ell_i,
 &\mathcal H_{i,z}^{-1}(x)&=x-s_i\Pi_{i,z}\ell_i.
\end{aligned}
\]
Both \(\rho_i\) fix \(\ell_i\). Since
\(s_i'=s_i-1/r_i\), the full square and its inverse are
\[
 \mathcal H_{i,z_i'}g_i=G_{i,z}\mathcal H_{i,z_i},
 \qquad
 g_i^{-1}\mathcal H_{i,z_i'}^{-1}
       =\mathcal H_{i,z_i}^{-1}G_{i,z}^{-1}.
\]
In the based coefficient coordinates of the cited
calculation, these are
\((v,\theta)\mapsto(v+\theta\ell_i/r_i,\theta)\)
and its subtracting inverse. They carry the affine closing
transition to the positive roof
\((v,1)\sim(\rho_i v,0)\). The positive zero-section
lift ends at \(g_i^{-1}\) of its starting point.
A degree-one finite cochain is evaluated on the closing
transition \(g_i\). Its one-sector restriction is the
same vector in \(\Lambda\); successive sectors give
norm \(N_m a_A\) or \(h a_B\). This proves the full
restriction index and sign while retaining the positive
ordered base loops.

At the selected cusp the invariant stalk is
\(I_C=\mathbb Zw\oplus\mathbb Z\delta\), through
the same integral radial cancellation and the full
determinant-one toric period maps of
\hyperref[iv:k78:part:1]{the extending-period-sheaf paragraph} of \cref{night:P3K.78}.
On the pair of pants, a one-cochain \((p,q)\) restricts
to \(p,q,-C(p+Aq)\). A full degree-two cocycle is
\((\eta_A,\eta_B,b_A,b_B,b_C)\), with
\(\eta_A\in\Lambda^A=\mathbb Z\ell_0\oplus\mathbb Z\delta\),
\(\eta_B\in I_B\), and the three boundary vectors in
\(\Lambda\). Its degree-one relations are
\begin{equation}
\begin{aligned}
\eta_A&=N_m a_A,&\eta_B&=h a_B,\\
b_A&=p-a_A-(A-I)r,&b_B&=q-a_B-(B-I)s,\\
b_C&=-C(p+Aq)-(C-I)t,
\end{aligned}\qquad
N_m=k\begin{pmatrix}3&0&0&0\\-3&0&0&0\\0&0&0&0\\0&0&-1&3\end{pmatrix}.
\label{iv:k91:eq:RE.4}
\end{equation}
Here \(p,q,a_A,r,s,t\in\Lambda\), while \(a_B\in I_B\).
This is the complete \(16\times26\) integral restriction cone.
Its boundary change is
\(v_*=b_A+Ab_B+C^{-1}b_C\), with inverse
\(b_C=C(v_*-b_A-Ab_B)\); it has determinant one.
Each original ordinary-to-disc map is
\(x\mapsto x+\log z_i\,\Pi\ell_i/(2\pi i)+u_i\).
Its disc-to-ordinary inverse subtracts that full vector.
The positive annular increment is \(-\ell_i\), while
the single-valued extending Lie term has zero increment.
The extra boundary identity blocks therefore add
\(-L=-\sum_i\ell_i\) to \(v_*\), with the original
marked cut transports and without changing \(\sigma\).
Eliminating \(p,q\) gives
\begin{equation}
v_*=-a_A-Aa_B-(A-I)r-A(B-I)s-(I-C^{-1})t.
\label{iv:k91:eq:RE.5}
\end{equation}
The boundary-image calculation is the one in
\eqref{iv:k78:eq:OCS.9}--\eqref{iv:k78:eq:OCS.10}.
Its map to the present boundary lattice sends each of
\((\gamma,u,w,\delta)\) to the identically named vector;
its inverse is the same identity map. On the three
argument blocks it is \((r,s,t)\mapsto(r,s,t)\), and
it intertwines, entry by entry, the operators
\((A-I),A(B-I),(I-C^{-1})\) and the row \(\psi\).
Thus the supplier's primitive image is exactly the
present \(\ker\psi\). Its full preimages, carried
by this identity in the argument order \((r,s,t)\), are
\begin{equation}
(-u,w,0),\qquad(-w,-u-w,0),\qquad(2w,2(u+w),-Cu).
\label{iv:k91:eq:RE.6}
\end{equation}
The second root retains its separate invariant norm
block \(h a_B\) in \eqref{iv:k91:eq:RE.4}; the
boundary identity just given acts on neither finite
norm block. In the remaining basis
\((e_A,\delta_A,\gamma_B,\delta_B,c)\), the full
relation matrix is
\begin{equation}
R=\begin{pmatrix}m&0&0&0&0&0\\0&0&-k&m&0&0\\0&0&0&0&h&0\\
0&0&0&0&0&h\\-1&0&0&0&-1&0\end{pmatrix}.
\label{iv:k91:eq:RE.7}
\end{equation}
Here \(e_A,\delta_A\) are the A-block images of
\(\ell_0,\delta\), and \(\gamma_B,\delta_B\) are
the B-block images of \(\gamma,\delta\).
The residual boundary coordinate \(c\) is the image of
\(v_*=\gamma\). Thus the original norm vector
\(\ell_A\) maps to \(n_Ae_A+d_A\delta_A\).
The relations are \(c=me_A=h\gamma_B\),
\(k\delta_A=0\), \(h\delta_B=0\).

Choose \(a,b\in\mathbb Z\) with \(ah+bm=1\), and
put \(g=ae_A+b\gamma_B\). The full quotient map
and inverse are
\[
\begin{aligned}
 [x_A,d_A,x_B,d_B,x_c]&\longmapsto
 (hx_A+mx_B+\mu x_c,[d_A]_k,[d_B]_h),\\
 (F,[d]_k,[e]_h)&\longmapsto[aF,d,bF,e,0].
\end{aligned}
\]
Changing the integer representatives of \([d],[e]\)
adds columns of \eqref{iv:k91:eq:RE.7}; changing
\((a,b)\) to \((a+tm,b-th)\) adds \(tF\) times
its first column minus \(tF\) times its fifth column.
For the other composite put
\[
 u_0=-bx_A+ax_B+ahx_c,\qquad
 v_0=bx_A-ax_B+bmx_c.
\]
The difference from the original representative is exactly
\(u_0 R_1+v_0 R_5\), since \(u_0+v_0=x_c\).
Thus both maps are integral inverses, with all torsion
coordinates retained. In particular
\(e_A=hg\), \(\gamma_B=mg\), \(c=\mu g\), and
\begin{equation}
H^2(\mathcal H)=\mathbb Zg\oplus(\mathbb Z/k)\delta_A
 \oplus(\mathbb Z/h)\delta_B,\qquad
[X]=(\Delta,d_A\bmod k,d_B\bmod h).
\label{iv:k91:eq:RE.8}
\end{equation}
Indeed the actual input is
\((n_A\ell_0+d_A\delta,n_B\gamma+d_B\delta,-L)\),
and the displayed quotient sends it to
\(hn_A+mn_B-\mu\psi(L)=\Delta\). This computes the
class of every member of the original \(D_+\) sector.

\paragraph{Clutch redistribution and holomorphic family maps.}\phantomsection\label{iv:k91:part:2}

The source projection of the Lie sheaf gives
\[
0\longrightarrow\mathcal O\delta\longrightarrow\mathcal E
 \longrightarrow\mathcal L\longrightarrow0.
\]
At the reduced-II root the exact coordinate
\(\tau'=z^l\tau\) carries the source vector to
\(z^l\partial_{\tau'}\). The clockwise deck sends
\((z,\tau')\) to
\((\zeta_h^{-1}z,\zeta_h^{-l}\tau')\).
An invariant vector has coefficient
\(f(\zeta_h^{-1}z)=\zeta_h^{-l}f(z)\), hence
\(f(z)=z^l a(z^h)\); dividing by \(z^l\) and
descending \(a\) is the inverse. At \(IV^*\), the
source coordinates and clockwise deck are
\[
t=z^{3k},\quad x=z^{4k}X,\quad y=z^{6k}Y,
\qquad (z,X,Y)\longmapsto
(\zeta_m^{-1}z,\zeta_3X,Y).
\]
The inverse source map off the centre divides \(x,y\)
by the displayed powers. In \(\tau'=-X/Y\) the
central derivative is \(\zeta_3\), so the invariant
vectors are exactly \(z^{2k}a(z^m)\partial_{\tau'}\),
with the same dividing inverse. The inequalities
\(0\le l<h\), \(0\le2k<m\) show that both coarse
extensions are the original source Lie line
\(\mathcal L=\mathcal O(-1)\) of
\eqref{iv:k44:eq:OC.3}. The displayed dividing maps
identify the coarse source sections with that line.
Its extension by
\(\mathcal O\delta\) splits by the two-chart Laurent
solution of \(H^1(\mathcal O(1))=0\). The Laurent
solutions for \(\mathcal O\) and \(\mathcal O(-1)\)
then give \(H^1(\mathcal E)=0\). The same two-chart
complex has no terms above degree one. Averaging the
complex vector cochains over each full finite root group
contracts its higher group terms. Thus
\(H^2(\mathcal E)=0\) on this full atlas and groupoid.

Here are the local exponential and line maps used in
that calculation. Write \(r_A=m\), \(r_B=h\), and
\(Q_i\) for the actual clockwise source deck. On
either root let \(Q_i'=3G_i\), and take the unique
extending division section
\(r_iR_i=Q_i'\), \(R_i(0)=O\). The central value of
\(Q_i'\) is zero at both roots, and multiplication
by \(r_i\) has nonzero derivative there. Uniqueness
makes \(R_i\) invariant under \(Q_i\).
For a source arrow \(a_i=t_{S_i}Q_i\) with full norm
\(a_i^{r_i}=t_{-n_iQ_i'}\), put
\[
Z_i=S_i+n_iR_i,\qquad
\sum_{j=0}^{r_i-1}Q_i^jZ_i=0.
\]
This identity follows from the displayed norm and
\(r_iR_i=Q_i'\). It is applied with the respective
norm of each cap being compared.

At II the central group is the additive \(\tau'\)
line. Its inverse under \(1-Q_B\) is multiplication
by \((1-\zeta_h^{-l})^{-1}\); this exists since
\(\gcd(l,h)=1\). At \(IV^*\) the central group is
the elliptic curve \(\mathbb C/\Lambda_0\), with
\(Q_A\) acting by \(\zeta_3\). For a lift \(z_0\)
of the central value, choose
\([z_0/(1-\zeta_3)]\). Its three choices differ by
\((1-\zeta_3)^{-1}\Lambda_0/\Lambda_0\); keep the
chosen one on the parameter disc. Extend either chosen
preimage to \(\widetilde T_i\): both chosen points
lie in the smooth source group, so a local analytic
section through them exists. Set
\[
\begin{aligned}
 Z_{i,1}&=Z_i-(1-Q_i)\widetilde T_i,\\
 T_i&=\widetilde T_i-[r_i]^{-1}
          \sum_{j=0}^{r_i-1}jQ_i^jZ_{i,1}.
\end{aligned}
\]
The residual section has zero central value and zero
cyclic norm. The division sign denotes the unique
analytic division branch at that zero value, with
inverse multiplication by \(r_i\). It commutes with
\(Q_i\), and telescoping gives
\((1-Q_i)\sum jQ_i^jZ_{i,1}=-r_iZ_{i,1}\).
Consequently \((1-Q_i)T_i=Z_i\), and
\[
t_{T_i}(t_{-n_iR_i}Q_i)t_{-T_i}=t_{S_i}Q_i.
\]
The source comparison is \(t_{T_i}\), with inverse
\(t_{-T_i}\). This retains the central three-kernel
at the good root.

The full Hom-line construction in
\cref{night:P3K.44}, part~\ref{iv:k44:part:1},
lifts this translation. At II it is transported by
\eqref{iv:k84:eq:RI.4}, including the reciprocal
Cartier coefficients
\[
\frac{\tau'+z^l}{\tau'}
 =\frac{u_j+z^{l-j}}{u_j}
 =\frac{\tau+1}{\tau},\qquad
\frac{\tau'}{\tau'+z^l}
 =\frac{u_j}{u_j+z^{l-j}}
 =\frac{\tau}{\tau+1}.
\]
On either reduced irreducible root fibre, evaluation
of a generator of the Hom direct image has vertical
divisor \(aF\), where \(F=\operatorname{div}z\).
Dividing by the whole factor \(z^a\) gives an
invertible Hom map; multiplying by \(z^a\) recovers
the original evaluation. In its paired Cartier frames
the complete coefficient is \(u_T(P,z)\), and the maps are
\[
\begin{aligned}
U_T(P,z,\xi)&=(P+T(z),z,u_T(P,z)\xi),\\
U_T^{-1}(P,z,\xi)&=
(P-T(z),z,u_T(P-T(z),z)^{-1}\xi).
\end{aligned}
\]
Their composites are the identity. On a compact generic
elliptic fibre their constant-automorphy representatives
are translations \((x,\xi)\mapsto(x+t,c\xi)\).
They commute with the full suspension; equality on this
dense locus extends across both root charts.

Use the reference line lift with the same full norm
\(B_\lambda^{n_i}\), supplied by the affine root
map of \SeriesRef{night:P3F.33} and by
\eqref{iv:k84:eq:RI.5}. After this source conjugation
the ratio is a complete target-base unit \(c(z)\).
Equality of these two full norms makes its cyclic
product one. Put \(\chi=c(0)\), \(\chi^{r_i}=1\),
and \(h_c=\log(c/\chi)\), with \(h_c(0)=0\).
For this clockwise deck the action on target-base
functions is \((Q_i b)(z)=b(\zeta_{r_i}z)\).
The cyclic logarithm sum is zero, since it is an
integer multiple of \(2\pi i\) and vanishes at zero.
Thus
\[
b=-\frac1{r_i}\sum_{j=0}^{r_i-1}jQ_i^jh_c,
\quad (1-Q_i)b=h_c,\qquad
K=M_{e^{-b}}U_T^{-1},\quad K^{-1}=U_TM_{e^b}
\]
carry the cap to its reference source and line lift
with the same constant phase \(\chi\). Substitution
gives \(e^{-b}c e^{Q_i b}=\chi\). The phase records
the prescribed finite character relative to the chosen
central source preimage and reference line frame; it
is retained throughout. Every annular arrow \(F\)
into the cap becomes \(KF\), with inverse
\(F^{-1}K^{-1}\). These formulas retain the complete
analytic line unit and vary analytically on a small
parameter disc. At the cusp the period inverse below
reaches every component index. Therefore the extending
translation sheaf \(\mathcal A\) has the full local
sequence \(0\to\mathcal H\to\mathcal E\to
\mathcal A\to0\), including the finite-group period
discrepancies of chosen atlas logarithms.

Redistribute the original ordinary vectors by
\begin{equation}
n_A'=n_A-m\sigma,\quad n_B'=n_B,\quad
d_A'=d_A,\quad d_B'=d_B.
\label{iv:k91:eq:RE.9}
\end{equation}
The inverse dictionary is \(n_A=n_A'+m\sigma\),
with the same original \(\sigma\), ordinary vectors,
characters and scalar. In particular
\(hn_A'+mn_B=\Delta\). Let \(L=\sum_i\ell_i\)
after the marked transports. The original cocycle
minus the redistributed reference is
\((m\sigma\ell_0,0,-L)\). In
\eqref{iv:k91:eq:RE.4} take
\(a_A=\sigma\ell_0\), \(a_B=0\). Its contribution
is \((m\sigma\ell_0,0,-\sigma\ell_0)\).
Write
\(L-\sigma\ell_0=c_u u+c_w w+c_\delta\delta\).
Use these three coefficients in the three preimages
of \eqref{iv:k91:eq:RE.6}. The minus signs in
\eqref{iv:k91:eq:RE.5} give precisely the remaining
vector \(-(L-\sigma\ell_0)\).
Recover the eliminated coordinates by
\[
p=b_A+a_A+(A-I)r,\quad q=b_B+a_B+(B-I)s,
\quad b_C=C(v_*-b_A-Ab_B).
\]
For example take \(b_A=b_B=0\), \(v_*=-L\),
so \(b_C=-CL\). Substitution verifies all sixteen
coordinates of the cone. Reverse the ordinary identity
blocks along the original marked cuts to recover each
individual \(-\ell_i\). This gives the entire
integral cochain, including every delta coefficient.

The source and line cover carries the same change by
\begin{equation}
A_A'=B_\lambda^{-\sigma}A_A,\qquad
A_A=B_\lambda^\sigma A_A'.
\label{iv:k91:eq:RE.10}
\end{equation}
Both pairs generate the same group with \(B_\lambda\).
The map on the root quotient is identity on
representatives, with the same inverse. In the root
marking its affine displacement changes by the invariant
integral period \(-\sigma\ell_0\). Its full norm
becomes \((A_A')^m=B_\lambda^{n_A-m\sigma}\).
On the original cover \(\lambda=r^\mu\), its
complete scalar factor is
\[
r^{h(n_A-m\sigma)}=r^{hn_A}\lambda^{-\sigma},
\]
and its remaining factor is exactly
\(B_0^{-\sigma}\) times the original one. The inverse
uses \(B_0^\sigma\) and \(\lambda^\sigma\).
The II root, with scalar \(r^{mn_B}\), is unchanged.
Both fixed characters commute with these full maps.

Choose holomorphic Lie lifts of all overlap differences
on simply connected atlas sectors, including their
source and line coordinates. Their lattice-valued total
coboundary is the integral difference just computed.
Subtract the periods of that complete one-cochain.
The result is a closed Lie cochain on the ordinary
overlaps and on both full cyclic root groupoids.
Solve it by the Laurent splittings of \(\mathcal E\)
above and finite averaging of complex vector cochains.
Fixed Cauchy contours on a refinement give the same
holomorphic solution with every supplied unit as input.
Writing
\(g^{\rm cl}_{ij}=t_{\theta_{ij}}g^{\rm ref}_{ij}\)
and \(\theta_{ij}=s_i-L_{ij}s_j\), the full maps are
\[
F_i=t_{-s_i},\qquad F_i^{-1}=t_{s_i},\qquad
F_i g^{\rm cl}_{ij}=g^{\rm ref}_{ij}F_j.
\]
The equality is \(-s_i+\theta_{ij}=-L_{ij}s_j\).
The identical substitution on each finite cochain
gives the root-deck square, with its complete norm and
character. The preceding Hom maps give its source and
line extension through both roots.

At the cusp the full period maps of
\cref{night:P3K.44}, part~\ref{iv:k44:part:2}, have
valuation columns \((2,1)\) and \((-3,-1)\).
Their determinant is one, and their inverse gives
\begin{equation}
(j,v)=(3v-j)h_{\rm src}+(2v-j)B.
\label{iv:k91:eq:RE.11}
\end{equation}
Here \(h_{\rm src}\) and \(B\) mean their complete
source-line maps: in the notation of
\eqref{iv:k44:eq:OC.8}, their powers contribute
\[
\bigl(q^{2a-3b}H^aJ_T^b,
      q^{a-b}P^a(\lambda C)^b\bigr),
\qquad a=3v-j,\quad b=2v-j.
\]
Dividing by these entire coefficients, and multiplying
by them for the inverse, leaves the full bounded
torus map \((Z,\xi)\mapsto(\mathfrak a(q)Z,\mathfrak b(q)\xi)\).
These two coefficients are the exponentials of the
holomorphic logarithmic components of the solved Lie
section. They and their reciprocals are holomorphic
units; evaluation on the open torus retains their
complete values.
For each ordered fan basis \(P_{\rm fan}\), the
character change has exponent \(P_{\rm fan}^{-1}\),
with inverse exponent \(P_{\rm fan}\). Write
\((a_f,d_f)=(\mathfrak a,\mathfrak b)^{P_{\rm fan}^{-1}}\).
Its two vertex maps are
\[
\begin{aligned}
(a_1,b_1,c_1)&\mapsto
((a_fd_f)^{-1}a_1,a_fb_1,d_fc_1),\\
(u_1,v_1,w_1)&\mapsto
(a_fd_fu_1,d_f^{-1}v_1,a_f^{-1}w_1).
\end{aligned}
\]
The inverse replaces \(a_f,d_f\) by their reciprocals.
Both triple products remain \(q\); the common Cox
map is \((x_0,x_1,y_0,y_1)\mapsto
(x_0,a_fx_1,(a_fd_f)^{-1}y_0,d_fy_1)\), with
the reciprocal inverse. Thus every local comparison
and inverse extends on every cone of the same fan.

All operations are analytic near each original
nonzero parameter \(r_*\). The parameter map is
\(r\mapsto\lambda=r^\mu\). On a simply connected
scalar disc at \(\lambda_*=r_*^\mu\), its chosen
inverse is
\(r_*\exp(\operatorname{Log}(\lambda/\lambda_*)/\mu)\),
with logarithm zero at \(\lambda_*\). Its other sheets
multiply this value by \(e^{2\pi i j/\mu}\).
The comparisons use this original cover and its full
root and parameter-closing arrows. A positive
\(r\)-loop has scalar winding \(\mu\).

The preceding local comparisons are translations, so their ratios
are global extending translations. We determine that group
on the redistributed family, with
\(n_A'=n_A-m\sigma\), \(n_B'=n_B\), and the same
scalar, characters and fan.

A local lift \(F\) of such a translation commutes with
the full suspension \(B_\lambda\). A root discrepancy
has the form \(F A_iF^{-1}=B_\lambda^a A_i\).
Taking its \(r_i\)-th power and using
\(A_i^{r_i}=B_\lambda^{n_i'}\) gives
\(B_\lambda^{r_i a}=1\). Strict contraction makes
the suspension infinite cyclic, so \(a=0\).
The remaining differences of the local lifts are
integer powers of \(B_\lambda\). On the affine
base their periods define a homomorphism
\(C_m*C_h\to\mathbb Z\). Both finite generators
map to zero. Propagating one chosen lift along paths
therefore has zero discrepancy on every closed path;
subtracting the corresponding suspension powers on
the local charts glues a lift. Adding those same
powers is the inverse change of charts.

Its source section extends at the cusp by
\eqref{iv:k91:eq:RE.11}. In the fixed source's
Mordell--Weil group of \SeriesRef{night:P3F.26} it
is \(jG\), \(j\in\mathbb Z\). Use the complete
rational source-line lift \(U\) over \(+G\) in
\hyperref[iv:k79:part:4]{the automorphism-and-endpoint-ratio paragraph} of \cref{night:P3K.79}.
The Cartier graph \eqref{iv:k84:eq:RI.4} carries it
and its inverse at II. The ratio of our lift with
\(U^j\) is constant on each compact generic elliptic
fibre. The root and cusp maps give its meromorphic
extension to the base, so the lift is \(f(t)U^j\)
for \(f\in\mathbb C(t)^*\).

At every noncusp site use \(r_A=m\), \(r_B=h\),
and \(r_i=1\) otherwise. In complete root line
frames write \(U=z_i^{e_i}u_iL_i\), where \(u_i\)
is a nonzero holomorphic unit and \(L_i\) is
invertible. The exact characters give
\(e_A=k\pmod m\), \(e_B=0\pmod h\).
Put \(\rho=B_0^{-1}/U^3\). The selected component
divisors of \(U^3\) and \(B_0^{-1}\) are
\(-2C_0-C_1\) and \(-C_0\); their difference is
the whole fibre \(C_0+C_1\). With the full units
and reciprocal source-line maps of the cited proof,
this gives
\begin{equation}
\operatorname{ord}_c\rho=1-3e_c,\quad
\operatorname{ord}_i\rho=-3e_i/r_i,\quad
e_c+\sum_i e_i/r_i=1/3.
\label{iv:k91:eq:RE.16}
\end{equation}
The last equality is the degree-zero divisor equation
for the rational function \(\rho\).
Fixed-scalar invertibility gives
\(\operatorname{ord}_i f=-je_i/r_i\). At the cusp
put \(v=\operatorname{ord}_c f+je_c\); the rational
degree equation and \eqref{iv:k91:eq:RE.16} give
\(v=j/3\). The inverse period coefficients in
\eqref{iv:k91:eq:RE.11} are then \(0,-j/3\),
so \(j=3a\). Moreover \(f\rho^{-a}\) has zero
divisor everywhere, hence equals \(c\in\mathbb C^*\).
Thus
\[
fU^{3a}=cB_0^{-a}=c\lambda^a
\quad\hbox{on the quotient.}
\]
Every such physical scalar extends in all the full
root and fan maps. It acts faithfully: equality with
a suspension power would make an integral multiple
of \(3G\) zero. The source section group is
torsion-free, so that power is zero and the scalar
is one. The group of global extending translations
is therefore the physical \(\mathbb C^*\).
On every comparison chart the translation-sheaf map
is \(t_x\mapsto t_x\), with the same inverse.
Translations commute with all overlap translations;
the full root squares prove that these identities
also glue through both finite caps. This identifies
the global translation groups of the original and
redistributed families before any cohomology conclusion.

For local parameter comparisons write
\(F_\alpha=c_{\alpha\beta}F_\beta\).
Define a line with frames
\(e_\alpha=c_{\alpha\beta}e_\beta\).
Its vector \(z_\alpha e_\alpha\) maps to
\(z_\alpha F_\alpha\); the transformation rule
\(z_\beta=c_{\alpha\beta}z_\alpha\) makes this
well defined. Reading that unique coefficient is
the inverse. Thus its nonzero-vector torsor is the
constructed Isom torsor.

Write \(0<|r|<R\) for the original punctured
parameter disc in the common contraction range.
Use a locally finite cover by the local parameter
comparisons above. The connection construction in
\hyperref[iv:k78:part:4]{the holomorphic family-map paragraph} of \cref{night:P3K.78},
applies on this entire original cover. For a
subordinate smooth locally finite partition of unity
\(\rho_\beta\), its connection is
\[
\mathfrak a_\alpha=\sum_\beta\rho_\beta
                d\log c_{\alpha\beta},\qquad
\mathfrak a_\alpha-\mathfrak a_\gamma
                 =d\log c_{\alpha\gamma}.
\]
Angular parallel transport of a nonzero vector has
holonomy \(c\). Choose one logarithm of \(c\) and
a smooth function \(\chi(\theta+1)=\chi(\theta)+1\)
that is constant on the endpoint collars. Multiplying
the parallel vector by \(e^{-\chi(\theta)\log c}\)
gives a periodic section with matching derivatives.
In each frame its radial extension is
\[
z_\alpha(\varrho,\theta)=z_\alpha(\varrho_0,\theta)
\exp\left(-\int_{\varrho_0}^{\varrho}
  \mathfrak a_\alpha(\partial_s)\,ds\right).
\]
The displayed connection transformation makes these
coefficients obey the original transition scalars.
Solve in successive local frames along each radial
segment. Every segment between two positive radii
strictly below \(R\) is compact, so this constructs
a smooth nonzero periodic section for all
\(0<\varrho<R\).
Write \(\bar\partial s=\omega s\) for this
global nonzero smooth section. To solve its equation
on the whole punctured disc, take the compact annuli
\[
K_n=\{R2^{-n-2}\le |r|\le R(1-2^{-n-1})\},
\qquad n\ge1.
\]
Choose smooth radial cutoffs \(\chi_n\), equal
to one near \(K_n\), supported in
\(\operatorname{int}K_{n+1}\), and put \(\chi_0=0\).
Set \(\omega_n=(\chi_n-\chi_{n-1})\omega\).
Their sum is locally finite and equals \(\omega\).
Each coefficient extends by zero to a smooth
compactly supported function on the plane. Define
\[
u_n(r)=\frac1\pi\int
       \frac{(\omega_n)_{\bar w}(w)}{r-w}\,dA(w),
\qquad \bar\partial u_n=\omega_n.
\]
For \(n\ge4\), \(u_n\) is holomorphic on a
neighbourhood of \(K_{n-2}\), since \(\omega_n\)
vanishes there. Its Laurent coefficients are
\[
a_{n,j}=\frac1{2\pi i}\int_{|\zeta|=R/2}
             u_n(\zeta)\zeta^{-j-1}\,d\zeta.
\]
Choose a finite symmetric truncation
\(P_n(r)=\sum_{j=-N_n}^{N_n}a_{n,j}r^j\)
whose error in the \(C^n(K_{n-3})\) norm is less
than \(2^{-n}\). Such a truncation exists by
Laurent convergence with derivatives on compact
subannuli of that holomorphic neighbourhood.
Every \(P_n\) is holomorphic on the whole punctured
disc. Consequently
\[
u=u_1+u_2+u_3+\sum_{n=4}^{\infty}(u_n-P_n)
\]
converges with every derivative on each \(K_N\):
for sufficiently large \(n\), \(K_N\subset K_{n-3}\),
and the derivative tail is bounded by
\(\sum 2^{-n}\). Termwise differentiation gives
\(\bar\partial u=\sum_n\omega_n=\omega\)
on the entire original punctured disc.
Thus \(e^{-u}s\) is a global nonzero holomorphic
section there. Its inverse comparison in each frame is
\(F_\alpha^{-1}z_\alpha^{-1}\).
All given parameter period cochains, source and line
units, and both finite characters occur in these
same maps. The parameter remains the original
\(r\)-cover with \(\lambda=r^\mu\) and the local
inverse written above.

On a cut write \(F_t:X_t\to Y_t\), with full
forward endpoints \(E_X:X_0\to X_1\),
\(E_Y:Y_0\to Y_1\), and a smooth parallel transport
\(P_Y:Y_0\to Y_1\). Both endpoints have the same
marked scalar-period deck. Their ratio
\(F_1E_XF_0^{-1}E_Y^{-1}\) has identity linear
part, so the preceding calculation makes it a
physical scalar \(\chi\) on \(Y_1\). Thus
\begin{equation}
F_1E_XF_0^{-1}=\chi E_Y,\qquad
F_0(E_X^{-1}F_1^{-1}P_YF_0)F_0^{-1}
       =E_Y^{-1}\chi^{-1}P_Y.
\label{iv:k91:eq:RE.12}
\end{equation}
The maps \(e^{-t\log\chi}\), \(0\le t\le1\),
with inverses \(e^{t\log\chi}\), are an isotopy
through the full physical scalar action. They remove
\(\chi\) in this return comparison. This constructs
and compares the actual returns on every member of
the original family.

Here is its topology throughout the original
\(D_+=\epsilon\) sector. Its cap actions are free:
\(n_A'\equiv n_A\pmod m\), and the coprimalities
proved in \hyperref[iv:k91:part:1]{the two-root groupoid paragraph} give
\(\gcd(m,n_A')=\gcd(h,n_B)=1\). The full root
source and Cartier maps, contracting suspension and
unimodular cusp charts therefore give a compact
smooth complex threefold on every stated fan.

Use the original ordinary clutches for the fundamental
group. The primitive relations in
\eqref{iv:k84:eq:primitive-relations} kill exactly
\(\ker\psi\), with quotient map \([v]\mapsto\psi(v)\)
and inverse \(1\mapsto[\gamma]\). Let
\(\alpha_A,\alpha_B,\alpha_i\) be the clockwise
exterior meridians. The full finite cap-to-ordinary
maps and ordinary-to-disc maps give respectively
\[
m\alpha_A-n_A\gamma=0,\quad
h\alpha_B-n_B\gamma=0,\quad
\alpha_i+\psi(\ell_i)\gamma=0,\quad
\alpha_A+\alpha_B+\sum_i\alpha_i=0.
\]
Each cap boundary is onto its cap group. After the
primitive fibre quotient, \(\gamma\) is central;
the final relation leaves one meridian, so these
are the complete abelian presentation. Eliminating
the ordinary meridians and \(\alpha_B\) gives
\[
M_\pi=\begin{pmatrix}m&-n_A\\-h&h\sigma-n_B\end{pmatrix},
\qquad\det M_\pi=-\Delta.
\]
Choose \(a,b\in\mathbb Z\) with \(ah+bm=1\),
and put \(c=b n_A+a(h\sigma-n_B)\).
The exact group map and inverse are
\[
\begin{aligned}
\gamma&\longmapsto1,&\alpha_A&\longmapsto c,
&\alpha_B&\longmapsto\sigma-c,
&\alpha_i&\longmapsto-\psi(\ell_i)
       &&\pmod{|\Delta|},\\
1&\longmapsto[\gamma].
\end{aligned}
\]
Indeed \(mc-n_A=-a\Delta\) and
\(hc-(h\sigma-n_B)=b\Delta\).
Writing the two rows as relations \(R_1,R_2\),
their combination \(bR_1-aR_2\) is
\(\alpha_A-c\gamma\), and
\(hR_1+mR_2=-\Delta\gamma\).
These identities verify both composites and every
relation. Hence \(\pi_1(X)=\mathbb Z/|\Delta|\).
The generator dictionary to the redistributed
presentation is \(\alpha_A'=\alpha_A-\sigma\gamma\),
\(\alpha_B'=\alpha_B\), with \(\gamma\) fixed;
its inverse is \(\alpha_A=\alpha_A'+\sigma\gamma\).
It sends the two norm relations and the base relation
to those with \(n_A'\), \(n_B\), and zero ordinary
clutches, exactly as the full family map above.

Compute integral cohomology on the centrally symmetric
fan using the redistributed datum. Write
\((\psi,u^\vee,w^\vee,\delta^\vee)\) for the dual
of the cycle basis \((\gamma,u,w,\delta)\).
The ordered-coordinate identity and its identical
inverse identify these forms with
\((\psi,u,w,\delta)\) in \cref{night:P3K.84}.
Set
\[
\omega=u^\vee w^\vee+3\psi\delta^\vee,\quad
\phi=\psi u^\vee w^\vee,\quad
\nu=\psi u^\vee w^\vee\delta^\vee,
\quad\kappa=kh.
\]
For the projection \(f:Y\to\mathbb P^1\), put
\(J_j=\jmath_*\bigwedge^j\Lambda^*\) and
\(S_j=R^jf_*\mathbb Z\). The exact source and
Cartier maps identify their ordinary local system
with \eqref{iv:k81:eq:OT.5}. The exact image-lattice
complex \eqref{iv:k81:eq:OT.6} and its integral
contractions give \(H^1(J_j)=0\). Its invariant
generators are \(1,\psi,\omega,\phi,\nu\).
Its free second-column coefficients are
\([1],[\delta^\vee],\eta,[u^\vee w^\vee\delta^\vee],[\nu]\),
where \([\psi\delta^\vee]=\eta\) and
\([u^\vee w^\vee]=3\eta\); every other displayed
exterior-basis coefficient is zero in that projection.
The map to the base column multiplies by its positive
two-cell \(\vartheta_B\), with inverse reading
that coefficient, as in \eqref{iv:k81:eq:OT.7}.

The full local specialization maps of
\cref{night:P3K.84} use here \(n_A'\), with both
original characters. At II its central product map
\eqref{iv:k84:eq:RI.7} and inverse give the enlarged
lattice \(\mathbb Z^2+\mathbb Z(n_B,d_B)/h\).
The dual covector map is
\(a\psi+b\delta^\vee\mapsto n_Ba+d_Bb\pmod h\).
Its exterior powers, together with the marked source
sphere mapping to \(u^\vee w^\vee\), give all four
quotients in \eqref{iv:k84:eq:RI.9}.
At \(IV^*\), the contraction formulas
\eqref{iv:k84:eq:RI.11} use
\(h_1=-w^\vee+3\delta^\vee\) and
\(u_2=\psi h_1\), \(v_2=(\psi+u^\vee)w^\vee\).
Their kernel has coefficients
\((k,-d_A,n_A')t\) on
\((u_2,p_\partial,q_\partial)\), together with
\(v_2\), since \(\gcd(k,n_A')=1\).
Choose \(n_A'v_A=1\pmod m\). The first-image
basis and inverse coordinates are
\[
(m,0),\ (-3d_Av_A,1),\qquad
(a,b)\longmapsto((a+3d_Av_Ab)/m,b).
\]
The degree-one/degree-three pairing matrix is
\(\left(\begin{smallmatrix}0&1\\-3&0\end{smallmatrix}\right)\).
Pairing with that first basis makes the third-image
congruence \(n_A'c+d_Ae=0\pmod k\), with basis
\((k,0),(-d_Av_A,1)\) and inverse
\((c,e)\mapsto((c+d_Av_Ae)/k,e)\).
The degree-two image is
\(\mathbb Zv_2+\mathbb Z(ku_2)\), and the degree-four
image is \(m\mathbb Z\nu\). The central cohomology
is free because \(\gcd(m,n_A',3d_A)=1\), by the
full central group presentation of
\SeriesRef{night:P3F.34} and integral duality.
These arguments use precisely the proved coprimalities;
they apply to every present \(\Delta\).

The resulting finite quotient maps give
\(0\to S_j\to J_j\to Q_{A,j}\oplus Q_{B,j}\to0\).
For \(j=1,2,3,4\), their orders and global images
are the following full integer data:
\[
(r_j,s_j;a_j,b_j)=
(m,h;n_A',n_B),\ (k,h;1,3),\
(k,h;n_A',n_B),\ (m,h;1,1).
\]
Each order pair is coprime and each image coefficient
is a unit modulo its respective order. Choose
\(a_j\bar a_j=1\pmod{r_j}\),
\(b_j\bar b_j=1\pmod{s_j}\), and
\(R_jr_j+S_js_j=1\). The maps
\[
z\longmapsto(a_jz,b_jz),\qquad
(x,y)\longmapsto
\bar a_jS_js_jx+\bar b_jR_jr_jy\pmod{r_js_j}
\]
are mutually inverse between \(\mathbb Z/(r_js_j)\)
and the two finite targets: reduction modulo either
order recovers its coordinate, and coprimality then
recovers the original class modulo their product.
Thus every global-to-local
map is onto. The invariant column of \(S_j\) is
\(1,\mu\psi,\kappa\omega,\kappa\phi,\mu\nu\);
its middle column is zero and its second column is
the free coinvariant column just written.

The intrinsic rational transgression of the linear
fillings is zero by the origin-fixing inversions in
\hyperref[iv:k84:part:prisms]{the translation-prism paragraph} of \cref{night:P3K.84}.
In particular its II source inverse is
\((z,X,Y)\mapsto(z,X,-Y)\), and its line map in
the regular frame is
\[
(p,V e_0(p))\longmapsto
\left(i(p),\frac{\varphi(0,z)v_i^2}
 {\varphi(\tau',z)V}\,e_0(i(p))\right),
\]
with the entire even unit \(\varphi\) of
\eqref{iv:k84:eq:reduced-inversion}. This is its
own inverse, fixes the stated origin and commutes
with the linear deck. The good-root and full cusp
inversions have the same properties. On fibre degree
\(j\) they act by \((-1)^j\), whereas a transgression
targets degree \(j-1\); hence its rational value
equals its negative and is zero.

The full cap translations add their actual positive
normal-circle prisms. In the present datum this is
\[
d_2=\frac1m\iota_{n_A'\ell_0+d_A\delta}
     +\frac1h\iota_{n_B\gamma+d_B\delta}.
\]
The cap-to-ordinary logarithm has positive angular
increment \(\ell_i/r_i\); a cutoff from the inner
to the outer chart has
\(\int d\chi\wedge d\theta_i=1\).
Its radial and full unit terms are removed by their
extending translation flows, with subtraction as inverse.
Writing \(\Sigma_\delta=hd_A+md_B\), the four
unprojected values are
\[
\begin{aligned}
\mu\psi&\mapsto\Delta,\\
\kappa\omega&\mapsto\Delta\delta^\vee
 -\tfrac{hn_A'}3w^\vee-\Sigma_\delta\psi,\\
\kappa\phi&\mapsto\tfrac\Delta3u^\vee w^\vee
 +\tfrac{hn_A'}3\psi w^\vee,\\
\mu\nu&\mapsto\Delta u^\vee w^\vee\delta^\vee
 +hn_A'\psi w^\vee\delta^\vee-\Sigma_\delta\psi u^\vee w^\vee.
\end{aligned}
\]
The stated coinvariant maps therefore make all four
integral differentials multiplication by \(\Delta\),
in targets
\(\vartheta_B,\vartheta_B[\delta^\vee],
\vartheta_B\eta,\vartheta_B[u^\vee w^\vee\delta^\vee]\).
The sources and targets are free rank-one integral
lattices, so their rational values determine these
integer maps. Since \(\Delta\ne0\), their kernels
are zero and their cokernels are \(\mathbb Z/|\Delta|\).
The base has cohomological dimension two; no later
differential occurs. There is just one nonzero graded
piece in every total degree, so no extension is left:
\[
H^0(Y;\mathbb Z)=H^6(Y;\mathbb Z)=\mathbb Z,
\qquad H^1(Y;\mathbb Z)=0,\qquad
H^j(Y;\mathbb Z)=\mathbb Z/|\Delta|\quad(2\le j\le5).
\]

For each fan change use the common blowup
\(q_\pm:W\to Y_\pm\), exceptional inclusion
\(i:E\to W\), and ruling \(p_\pm:E\to\mathbb P^1\)
of \SeriesRef{night:P3F.35}. The full integral maps are
\[
(a,b)\longmapsto q_\pm^*a+i_*p_\pm^*b,
\quad
\xi\longmapsto\left((q_\pm)_*\xi,
(p_\pm)_*i^*(q_\pm^*(q_\pm)_*\xi-\xi)\right).
\]
The exceptional normal has ruling integral \(-1\).
The projection formula and this integral show that
the two maps are inverse on the original and added
summands. The added groups
\(H^{j-2}(\mathbb P^1;\mathbb Z)\) are free.
Hence the maps on torsion are
\((q_+)_*q_-^*\) and \((q_-)_*q_+^*\);
their two composites are identity, since every
exceptional coefficient of a torsion class is zero
in that free group. The same decompositions preserve
all Betti numbers. Thus they preserve the displayed
integral cohomology groups in every degree.

The common complements of the two rational curves
are identical. Each tubular neighbourhood is a real
rank-four disc bundle over \(S^2\), with boundary
an \(S^3\)-bundle over \(S^2\); both are simply
connected. Van Kampen therefore identifies both
fundamental groups with that common complement,
with inverse induced by the same identification.
Every periodic fan path is a composition of these
maps, all fixed on the cap charts. This proves the
same topology on every prescribed fan. The family
isomorphism and its inverse carry it back to \(X\).

The sphere members are exactly \(|\Delta|=1\).
For those members the displayed group and cohomology
give a simply connected integral homology six-sphere;
successive Hurewicz isomorphisms give a map
\(S^6\to X\) representing its oriented fundamental
class. It is a homology equivalence, and Whitehead
gives its homotopy inverse. The smooth classification
\(\Theta_6=0\) used in \SeriesRef{night:P3F.26}
then gives the standard smooth \(S^6\).
Every other member has the
nontrivial displayed fundamental group. Within the
original sector \(\Delta=\epsilon-2\mu\sigma\)
and \(\mu\ge21\), so this exact sphere criterion
is equivalent to \(\sigma=0\). All original values
of \(\sigma\) remain in the construction and in the
family and return maps above. For example
\((m,h,n_A,n_B,d_A,d_B,\sigma)=(3,7,-2,-2,0,0,1)\)
with one ordinary vector \(\ell_1=\gamma\)
has \(D_+=1\), \(\Delta=-41\), and the displayed
group map sends \(\alpha_A,\alpha_B,\alpha_1\)
to \(13,29,-1\) modulo \(41\). Finally every
member has \(H^2(X;\mathbb R)=0\), because its
integral second cohomology is finite.

\paragraph{The base, local inverses and endpoint obstruction.}\phantomsection\label{iv:k91:part:3}

Let \(\pi:X\to\mathbb P^1_t\) be the fibration.
Use the divisor and meromorphic-descent construction of
\hyperref[iv:k79:part:1]{the intrinsic-base proof} of \cref{night:P3K.79} with
the following actual input maps. \hyperref[iv:k91:part:2]{The clutch-redistribution paragraph}
gives \(H^2(X;\mathbb Z)=\mathbb Z/|\Delta|\) for
every original member. On a regular compact complex
two-torus \(Y\), its restriction is zero because
\(H^2(Y;\mathbb Z)\) is free. This supplies the zero
restriction used in \eqref{iv:k79:eq:FA.1}.
On each regular marked source chart, the comparison is
\([p,v]\mapsto[p,v]\) between the quotients by the
same \(B_\lambda\), with the identical inverse; it
is the map \(\mathcal J_\lambda\) specified below.
It carries the divisor restriction and a flat K\"ahler
form by pullback. Thus their integral pairing is the
same pairing in \eqref{iv:k79:eq:FA.1}, including all
positive multiplicities. The supplier's divisor argument
therefore makes every effective divisor vertical here.

The descent maps on a regular base disc are
\(f\mapsto f\circ s\), for its actual local
holomorphic section \(s\), and the inverse pullback
by \(\pi\). The compact-fibre argument in that
same proof makes these descents agree. At a generic
smooth point of each special-fibre component, the full
source, root and fan charts give \(t-t_0=b^e u(b)\),
\(u(0)\ne0\). Put \(\vartheta(b)=b u(b)^{1/e}\)
with the chosen local unit root. The comparison to the
transverse-disc model of that construction, with its
exponent \(r=e\), is \(b'=\vartheta(b)\),
with inverse \(b=\vartheta^{-1}(b')\);
\(\vartheta'(0)=u(0)^{1/e}\ne0\) proves that
inverse exists holomorphically on a disc. It identifies
the full base map with \(t-t_0=(b')^e\).
The invariant Laurent descent constructed there is
exactly
\[
 \sum_j c_{ej}(b')^{ej}\longmapsto
 \sum_j c_{ej}(t-t_0)^j,
\]
with inverse substitution \(t-t_0=(b')^e\).
It preserves the finite principal part and agrees with
the regular-disc map on the punctured overlap. These
are all the input and output maps of that construction,
so its meromorphic extension gives
\begin{equation}
\pi^*:\mathbb C(t)\xrightarrow{\ \sim\ }\mathbb C(X),
\qquad f\longmapsto f\circ\pi,
\label{iv:k91:eq:field-pullback}
\end{equation}
with inverse the displayed descent. The induced endpoint
map is the M\"obius map \(H\) satisfying
\(\pi F=H\pi\); its inverse is the map induced by
\(F^{-1}\).

For an automorphism or an endpoint of a closed
scalar path, the two endpoint scalars coincide.
On the ordinary source complement, at the same scalar
and chosen full logarithm, identify the two quotients
of \(M^\times\) by \(B_\lambda\) using
\(\mathcal J_\lambda:[p,v]\mapsto[p,v]\), with
the same inverse. It sends the four marked period
generators \((\gamma,u,w,\delta)\) to the same
four generators of \eqref{iv:k78:eq:OCS.3}.
All overlap translations induce the identity on this
linear period marking. At the reduced-II root the
punctured source map and inverse are
\[
(z,X,Y)\mapsto(t=1+z^h,x=z^{2l}X,y=z^{3l}Y),
\qquad z=(t-1)^{1/h},\quad X=z^{-2l}x,\quad Y=z^{-3l}y.
\]
The line maps are the full Cartier graph and
reciprocals of \eqref{iv:k84:eq:RI.4}; in the section
charts their ratios are
\((\tau'+z^l)/\tau'=(\tau+1)/\tau\) and its
reciprocal under \(\tau'=z^l\tau\).
The extending flow \(e^{2\pi i\delta}B_\gamma(O,1)\)
identifies the two invariant periods. Thus the exact
period comparison sends \((A,B,C)\) to
\((T_0,T_1,T_\infty)\) of \cref{night:P3K.79},
with identity matrix and inverse in this ordered
basis. In particular \(B^h=B\), since \(B^6=I\)
and \(h=6l+1\); each ordinary clutch has identity
linear monodromy. All its affine terms remain in
the full groupoid of \hyperref[iv:k91:part:1]{the two-root groupoid paragraph}.

The preceding identity of the ordered period matrices
carries the characteristic polynomials of
\eqref{iv:k79:eq:FA.2} to \(A,B,C\), respectively.
A holomorphic base map preserves the positive local
loops. Those three conjugacy invariants therefore fix
\(0,1,\infty\) separately and give \(H=\mathrm{id}\).
On the regular tori the full comparison
\(\mathcal J_\lambda\) and its inverse are
holomorphic affine maps with identity derivative in
the displayed period frames. The universal-cover
calculation in \hyperref[iv:k79:part:2]{the linear
centralizer proof} of \cref{night:P3K.79} consequently applies to each fibre
map and its locally constant integral matrix \(T\).
The exact matrix correspondence is
\[
 R\longmapsto T=I R I^{-1}=R,\qquad
 T\longmapsto R=I T I^{-1}=T,
 \qquad (\alpha,\rho)\longleftrightarrow(a,c).
\]
It identifies all three commutation equations, their
integral lattices and the complex-linear maps. Thus
\eqref{iv:k79:eq:FA.3} gives
\(T=aI+c\delta\psi\), \(\det T=a^4\), with
\(a=\pm1\), \(c\in\mathbb Z\). It also carries
\(R-\alpha I\) to \(T-aI\), fixing the real line
\(\mathbb R\delta\) and intertwining the ambient
complex structures. The supplier's rank calculation
therefore gives \(c=0\). The two possible linear
parts on every original member are \(+I,-I\).

The local inverse used for the negative linear part
includes every marked source and line frame. On a
regular additive-source and multiplicative-line
cover it is \((z,V)\mapsto(-z,V^{-1})\), with
the same inverse, after fixing the chosen origin.
It conjugates every full translation period, including
the scalar of \(B_\lambda\), to its inverse.
At the reduced-II root put
\(N=\mathcal O(G'-O')\) and
\(i(z,X,Y)=(z,X,-Y)\). Its Cartier pairing is
\begin{equation}
e_N\otimes i^*e_N\longmapsto
f_N=z^{2l}X-(1+z^h)^2.
\label{iv:k91:eq:RE.13}
\end{equation}
In the regular frame
\(e_0=\tau'/(\tau'+z^l)e_N\) it has coefficient
\begin{equation}
\varphi(\tau',z)=\frac{\tau'^2}{\tau'^2-z^{2l}}
                  [z^{2l}X-(1+z^h)^2].
\label{iv:k91:eq:RE.14}
\end{equation}
The second factor has divisor
\([\tau'=-z^l]+[\tau'=z^l]-2[\tau'=0]\),
with no vertical divisor. Cancellation gives the
entire extending unit \(\varphi\), with
\(\varphi(0,0)=-1\). The full nonzero-vector map is
\begin{equation}
(p,V e_0(p))\longmapsto
 \left(i(p),\frac{e_0(i(p))}{\varphi(\tau',z)V}\right).
\label{iv:k91:eq:root-inverse}
\end{equation}
It squares to identity because \(\varphi\) is even
in \(\tau'\). For origin coefficient \(v_i\),
multiply it by \(\varphi(0,z)v_i^2\). This fixes
that exact origin and is again its own inverse.
The reciprocal Cartier maps carry it through the
section collision and all other line charts.

On the good root the full source map is
\(t=z^{3k},x=z^{4k}X,y=z^{6k}Y\), and its
Cartier pairing is \(X-z^{2k}\) on
\(\mathcal O(G'-O')\), \(G'=(z^{2k},1)\).
The common-resolution divisor correction and its
reciprocal frames in \hyperref[iv:k79:part:3]{the local-inversion paragraph} of \cref{night:P3K.79}, carry this pairing to
the original line. Its regular-frame origin factor
is \(-v_i(z)^2\). These formulas give the good-root
inverse for every full norm and fixed character.
On the cusp use \((Z,V,q)\mapsto(Z^{-1},V^{-1},q)\)
with its identical inverse. It inverts the complete
source and line periods. For each fan basis \(u,w\),
negation followed by translation by \(u+w\) exchanges
the triangles \(\{0,u,w\}\) and \(\{u,w,u+w\}\).
Thus it extends on the infinite periodic fan with
the full inverse period maps. Ordinary clutch discs
use the regular inverse with their given origins.

Compose a negative-linear endpoint locally with
these inversions. Its values at the chosen origins
are extending translations \(s_i\). The complete
Hom maps of \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph} extend their
source and line coordinates through both roots;
the full reindexing \eqref{iv:k91:eq:RE.11} and
its reciprocal fan maps extend them at the cusp.
Writing \(g_{ij}=t_{\theta_{ij}}L_{ij}\), the
overlap and finite-deck squares are
\begin{equation}
s_i-L_{ij}s_j=\theta^{\rm end}_{ij}+\theta^{\rm start}_{ij},
\qquad
s_{Qz}-L_Qs_z=a_Q^{\rm end}+a_Q^{\rm start}.
\label{iv:k91:eq:RE.15}
\end{equation}
Here \(Q\) ranges over both full finite groups,
with every iterate and its prescribed norm and
character. Scalar period continuation adds only the
physical delta column, by \(I+\ell\delta\psi\),
so the free class remains \(\Delta\) at both
endpoints. The exponential sequence and
\eqref{iv:k91:eq:RE.8} make their free obstruction
\(\Delta+\Delta=2\Delta\ne0\).
The linear part is therefore \(+I\).
At fixed scalar every automorphism is an extending
translation, so \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph} gives
\(\operatorname{Aut}_{\rm hol}(X)=\mathbb C^*_{\rm physical}\)
with its faithful action on every original member.
For two endpoints \(E_1,E_2:X_0\to X_1\), their
ratio \(E_1E_2^{-1}\) is a unique such scalar.
Its logarithmic scalar isotopy, and its reciprocal,
identify their actual inverse-endpoint returns up to
isotopy on these same manifolds.

For scalar winding \(\ell\), the full period
transport and inverse are
\(S_\ell=I+\ell\delta\psi\) and \(S_{-\ell}\).
They keep \(\psi\) fixed. Thus the two finite
character coordinates become
\(d_A+\ell n_A\), \(d_B+\ell n_B\).
The ordinary boundary input \(-L\) becomes
\(-L-\ell\sigma\delta\). The latter difference
is the image of \(\ell\sigma\) times the delta
preimage in \eqref{iv:k91:eq:RE.6}, since its
differential in \eqref{iv:k91:eq:RE.5} has a minus
sign. All four coordinates are retained. The full
class change is therefore
\begin{equation}
(0,\ell n_A\bmod k,\ell n_B\bmod h).
\label{iv:k91:eq:RE.17}
\end{equation}
Its free coordinate is still \(\Delta\), so the
negative-linear obstruction just proved applies
to every endpoint of this scalar path. The
identity-linear square requires both finite entries
to vanish. The original \(D_+=\epsilon\) gives
\(\gcd(k,n_A)=\gcd(h,n_B)=\gcd(k,h)=1\);
thus \(k\mid\ell\) and \(h\mid\ell\).

The complete geometric order equations give the
same constraint. Use the local and parameter maps
of \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph} to compare the path
with its fixed initial source, line and single-valued
annular coefficients. For this comparison the norm
and ordinary vectors are kept identical, so their
marked integral difference two-cocycle is zero; its Lie solution
gives \(F_i=t_{-s_i}\), with inverse \(t_{s_i}\).
An endpoint is transported by
\(E^{\rm ref}=F_1E^{\rm orig}F_0^{-1}\), with
the reciprocal formula for the inverse transport.
This retains the original \(n_A,n_B,d_A,d_B,\ell_i\),
scalar path and all finite arrows.

In this marked model the period matrix changes by
\(\Pi_{\rm end}=\Pi_{\rm start}S_\ell\).
For the cap-to-ordinary arrow \(\mathcal H_i\),
this gives the exact equality
\(\mathcal H_i^{\rm end}
 =M_{z_i^{\ell n_i}}\mathcal H_i^{\rm start}\),
including the full source period and fixed delta
character. The forward square and inverse are
\[
E\mathcal H_i^{\rm start}
 =\mathcal H_i^{\rm end}E_{{\rm cap},i},\qquad
E_{{\rm cap},i}^{-1}(\mathcal H_i^{\rm end})^{-1}
 = (\mathcal H_i^{\rm start})^{-1}E^{-1}.
\]
The full finite norm lift changes by
\(A_i^{\rm end}=\eta_i A_i^{\rm start}\), where
\(\eta_i=e^{2\pi i\ell n_i/r_i}\).
A lifted deck discrepancy has iterate
\(B_\lambda^{r_i a}\); equality of the complete
norms and contraction force \(a=0\).
Factoring out the source-translation line part of
\(A_i^{\rm start}\) gives its canonical clockwise
arrow \(Q_i\). The translation parts commute on
compact generic fibres and hence throughout their
extensions. The finite square gives
\(Q_iE_{{\rm cap},i}Q_i^{-1}=\eta_i^{-1}E_{{\rm cap},i}\).
For target-base multipliers the same arrow acts by
\(Q_iM_fQ_i^{-1}=M_{f(\zeta_{r_i}z_i)}\).
Consequently
\[
\widehat E_i=M_{z_i^{\ell n_i}}E_{{\rm cap},i},
\qquad
\widehat E_i^{-1}=E_{{\rm cap},i}^{-1}M_{z_i^{-\ell n_i}}
\]
commute with \(Q_i\) and descend through the full
Cartier map \(J_i\) as reciprocal meromorphic
maps of the original source line. The translation
\(\mathcal H_i^{\rm start}J_i^{-1}\) commutes
with that descended map on generic compact fibres.
Thus the forward square identifies it with
\(E=J_i\widehat E_iJ_i^{-1}\), with reciprocal
inverse. This proves the actual source/line descent,
including its full scalar and finite character.

The source section and cusp inverse then give the
rational form \(E=f(t)U^j\). In the complete
root frames \(U=z_i^{e_i}\mathfrak u_iL_i\),
the cap map and inverse are
\[
c_iL_i^j,\qquad L_i^{-j}c_i^{-1},\qquad
c_i=f(t(z_i))z_i^{je_i-\ell n_i}\mathfrak u_i(z_i)^j.
\]
The reciprocal coefficient is evaluated at the
recovered source point. It is an invertible unit
exactly when
\begin{equation}
m\operatorname{ord}_A f+je_A=\ell n_A,\qquad
h\operatorname{ord}_B f+je_B=\ell n_B.
\label{iv:k91:eq:RE.18}
\end{equation}
The full characters read
\(kj-\ell n_A=0\pmod m\) and
\(\ell n_B=0\pmod h\). Indeed the normalized
good-root lift obeys
\(Q_AL_AQ_A^{-1}=\zeta_3^{-1}L_A\), while
the reduced-II lift commutes with \(Q_B\).
The original fixed line phases commute with all
these maps. Replacing a clockwise cap by its
positive generator negates both \((n_i,d_i)\)
and inverts the full arrow:
\[
g_{i,-}(n_i,d_i)=g_{i,+}(-n_i,-d_i)^{-1},
\qquad \Phi_{i,+}=\mathcal H_{i,-}^{-1}.
\]
The identity on quotient
representatives, with the same inverse, is precisely
the dictionary of \eqref{iv:k84:eq:deck-convention}
and \cref{iv:k65:part:source-cap} of \cref{night:P3K.65}. It fixes the
original scalar and its positive winding.

At an original ordinary clutch, the arrow is in
the opposite direction, ordinary to disc:
\(\Phi_i^{\rm end}=M_{z_i^{\ell\psi(\ell_i)}}
\Phi_i^{\rm start}\). Its full forward map is
\(\Phi_i^{\rm end}E(\Phi_i^{\rm start})^{-1}\),
with the reverse composition as inverse. The fixed
single-valued terms commute through these translation
maps, so its coefficient retains the whole unit
and has order
\(\operatorname{ord}_i f+je_i+\ell\psi(\ell_i)\).
Thus its invertibility gives
\(\operatorname{ord}_i f+je_i=-\ell\psi(\ell_i)\).
All remaining noncusp sites have the fixed-scalar
order equation. With
\(v=\operatorname{ord}_c f+je_c\), the full divisor
identity \eqref{iv:k91:eq:RE.16} now gives
\begin{equation}
v=\frac j3-\ell\left(\frac{n_A}m+\frac{n_B}h-\sigma\right)
 =\frac j3-\frac{\ell\Delta}{\mu},\qquad
3v-j=-\frac{\ell\Delta}{kh}.
\label{iv:k91:eq:RE.19}
\end{equation}
The left side is the integral first coefficient in
the complete cusp-period inverse. Since
\(\gcd(\Delta,kh)=1\), it again gives \(kh\mid\ell\).
For \(\ell=kh\), the values
\((j,v)=(-2\Delta,-\Delta)\) satisfy this equation
and both finite congruences. The next part constructs
their full endpoint and reciprocal maps.

\paragraph{The endpoint of winding \(kh\).}\phantomsection\label{iv:k91:part:4}

Keep every original datum and write explicitly
\[
n_A'=n_A-m\sigma,\qquad n_B'=n_B,\qquad
hn_A'+mn_B=\Delta,\qquad \mu=3\kappa=mh.
\]
The full family comparison in \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}
identifies the original family with this two-cap reference;
denote the latter by \(Y\). All its finite characters remain
\(d_A,d_B\). Work first on a logarithmic parameter chart,
with \(r=e^{2\pi i v}\), \(\lambda=r^\mu\).
The endpoint below goes from the chart at \(v+1/3\)
to the chart at \(v\). Its scalar winding is \(\kappa\).
The actual parameter seams, including the full \(r\)-loop,
will be constructed explicitly.

Use the complete rational lift \(U\) over \(+G\)
from \hyperref[iv:k91:part:3]{the base-and-endpoint-obstruction paragraph}, and put
\[
f=t^{hn_A'}(t-1)^{mn_B},\qquad \rho=B_0^{-1}/U^3.
\]
The divisor of \(f\rho^{-2\Delta}\) is divisible by
three. At the good root its residue is
\(hn_A'+2\Delta\), which is zero modulo three
because \(\Delta=hn_A'+mn_B\) and \(m=3k\).
At the reduced-II root \(e_B/h\) is integral, so the
residue is \(mn_B=0\pmod3\). At every other finite
site the \(\rho\)-order in \eqref{iv:k91:eq:RE.16}
is an integral multiple of three. At the cusp the
order is
\(-\Delta-2\Delta(1-3e_c)=-3\Delta+6\Delta e_c\).
These are all sites, including every zero or pole of
the chosen rational representative \(U\).
The divisor
\(D_0=(\operatorname{div}f-2\Delta\operatorname{div}\rho)/3\)
has degree zero. In the coordinate \(t\), the product
of \((t-a)^{\operatorname{ord}_aD_0}\) over its finite
support has precisely this divisor. Its cube differs
from \(f\rho^{-2\Delta}\) by a nonzero constant.
Choose a cube root of that entire constant at the marked
reference, thereby obtaining the rational function \(g_0\).
Keep separately the specified physical phase
\(\zeta_c=\exp(4\pi i\Delta\kappa/3)\).
Then the full arrow and its inverse are
\begin{equation}
\begin{gathered}
g_0^3=f\rho^{-2\Delta},\qquad \zeta_c^3=1,\\
\Omega_v=\zeta_c r^{-2\Delta\kappa}g_0^{-1}U^{2\Delta}
       :Y_{v+1/3}\longrightarrow Y_v,\\
\Omega_v^{-1}=U^{-2\Delta}g_0r^{2\Delta\kappa}\zeta_c^{-1}.
\end{gathered}
\label{iv:k91:eq:RE.20}
\end{equation}
Here and below \(Y_v\) includes its complete parameter-chart
attachment maps. To specify all signed powers on a rational
Cartier chart, write
\(U(p,V)=(p+G,c(p)V)\). Define \(c_0(p)=1\) and
\(c_{j+1}(p)=c(p+jG)c_j(p)\) for every \(j\in\mathbb Z\).
This recurrence also determines negative indices by division.
Then
\[
U^j(p,V)=(p+jG,c_j(p)V),\qquad
(U^j)^{-1}(p',V')=(p'-jG,c_j(p'-jG)^{-1}V').
\]
Thus \eqref{iv:k91:eq:RE.20} includes its full source and
line coefficients for both signs of \(\Delta\).

We give the two extending root arrows used to check it.
On the good root \(t=z_A^m\), let \(o\) be the rational
Cartier lift in \cref{iv:k34:part:shorter-endpoint} of \cref{iv:correction:P3K.34}.
Its map and inverse are
\[
o(p,V)=(p+G,q(x(p)-t^2)V),\quad
o^{-1}(p,V)=(p-G,[q(x(p-G)-t^2)]^{-1}V),\quad q=t^{-1}.
\]
The cited complete resolved-graph maps carry both coefficients
through the marked sections and nodes. Put
\(\rho_o=B_0^{-1}/o^3\); the full divisor calculation there
gives \(t\rho_o=c_\rho\in\mathbb C^*\). With its fixed
cube root define
\[
L_A=z_A^{-k}(t\rho_o)^{1/3}o,\qquad
L_A^{-1}=o^{-1}(t\rho_o)^{-1/3}z_A^k.
\]
The good-root source map is
\((z_A,X,Y)\mapsto(t=z_A^m,x=z_A^{4k}X,y=z_A^{6k}Y)\),
with punctured inverse
\((t,x,y)\mapsto(t^{1/m},z_A^{-4k}x,z_A^{-6k}y)\)
on the marked sheet. Thus \(q(x-t^2)=z_A^k(X-z_A^{2k})\).
In the smooth root Cartier frames \(L_A\) is exactly
\(c_\rho^{1/3}\) times the arrow
\[
(p,\xi s_{G'-O'}(p))\longmapsto
(p+G',(X-z_A^{2k})(p)\xi s_{G'-O'}(p+G'))
\]
in \cref{iv:k65:eq:shorter-root-lift}; its inverse translates
by \(-G'\) and divides by the displayed coefficient evaluated
at \(p-G'\). The Cartier divisor identity gives regular
invertible frame ratios at their apparent zeros and poles.
The original \(z_A^{d_A}\) frame factor occurs at source
and target and cancels in that ratio; its finite character
itself remains. These formulas give \(L_A^3=B_0^{-1}\).
For the clockwise root generator \(Q_A\), a target scalar
satisfies
\(Q_A M_bQ_A^{-1}=M_{b(\zeta_m z_A)}\).
The pullback of \(o\) and the full constant \(t\rho_o\)
are invariant. Hence the factor \(z_A^{-k}\) gives
\(Q_A L_AQ_A^{-1}=\zeta_3^{-1}L_A\).
This is also the inverse of the positive-root calculation
in the cited supplier: the full dictionary is
\(A_-(n,d)=A_+(-n,-d)^{-1}\), identity on quotient
representatives with the same inverse. Both norm and character
are negated in that supplier comparison.

At the reduced-II root use the full lift \(F\) and invariant
unit \(b_B\) in \cref{iv:k84:eq:commuting-lift,iv:k84:eq:RI.5}.
There \(F\) covers \(-R\), \(hR=3G'\), \(R(0)=O\),
and \(B_0=b_BF^h\). The complete flow
\(F_s=\exp(s\log F)\) of
\cref{iv:k84:eq:marked-section} has inverse \(F_{-s}\),
commutes with the clockwise \(Q_B\), and includes the
full source translation and line multiplier. Choose the cube
root of the entire unit \(b_B\) from its marked logarithm.
Define
\begin{equation}
\begin{gathered}
L_B=b_B^{-1/3}F_{-h/3},\qquad
L_B^{-1}=F_{h/3}b_B^{1/3},\\
L_B^3=B_0^{-1},\qquad [Q_B,L_B]=1,\qquad
Q_A L_AQ_A^{-1}=\zeta_3^{-1}L_A.
\end{gathered}
\label{iv:k91:eq:RE.21}
\end{equation}
Its source is \(+G'\): multiplication by three identifies
\((h/3)R\) with \(G'\), and their zero-central formal
Abel lifts are equal. The uniqueness follows from the inverse
of multiplication by three near the identity. The reciprocal
Cartier ratios of \cref{iv:k84:eq:cartier-ratios} carry both
maps through the reduced cusp and the collision of the two
sections. The fixed \(d_B\)-character commutes with them.
All lifts used here commute in the complete degree-zero line
extension, as the flat-line maps and their reciprocals in
\cref{iv:k65:part:shorter-endpoint} of \cref{night:P3K.65} show on generic compact
fibres; the full extending charts carry those equalities
through both roots.

Write \(\xi_i=U L_i^{-1}\) on a punctured root chart.
It is the full scalar ratio, and \(\rho=\xi_i^{-3}\).
The chosen \(U\) need not equal \(o\): for \(U=\beta o\)
the exact dictionary is
\[
\rho_U=\beta^{-3}\rho_o,\qquad
g_{0,U}=\beta^{2\Delta}g_{0,o},\qquad
g_{0,U}^{-1}U^{2\Delta}=g_{0,o}^{-1}o^{2\Delta},
\]
with inverse obtained by replacing \(\beta\) by
\(\beta^{-1}\) and with corresponding marked constants.
Thus no rational representative or full unit is discarded.
Put
\[
F_A(t)=(t-1)^{mn_B},\qquad F_B(t)=t^{hn_A'}.
\]
Choose their full nonzero analytic cube roots on the respective
cap discs. Since \((g_0\xi_i^{-2\Delta})^3=f\), there
are definite constants \(\zeta_i\in\boldsymbol\mu_3\),
fixed by those roots and the marked value of \(g_0\), such that
\[
g_0\xi_A^{-2\Delta}=\zeta_A z_A^{\kappa n_A'}F_A^{1/3},
\qquad
g_0\xi_B^{-2\Delta}=\zeta_B z_B^{\kappa n_B}F_B^{1/3}.
\]
These equalities retain the complete analytic factors.

Let \(\mathcal H_{i,v}\) be the actual cap-to-ordinary
map of \cref{iv:k84:eq:annular-map}, with inverse obtained
by subtracting its entire logarithmic period translation.
Under this parameter step its full periods give
\(\mathcal H_{i,v+1/3}=M_{z_i^{\kappa n_i'}}\mathcal H_{i,v}\).
Substitution of the preceding identities gives both squares
and the complete extending cap arrows:
\begin{equation}
\begin{gathered}
\Omega_v\mathcal H_{i,v+1/3}
          =\mathcal H_{i,v}\Omega_{i,v},\qquad
\Omega_{i,v}=\mathcal H_{i,v}^{-1}\Omega_v\mathcal H_{i,v+1/3}
       =\zeta_c r^{-2\Delta\kappa}\zeta_i^{-1}F_i^{-1/3}L_i^{2\Delta},\\
\Omega_{i,v}^{-1}
       =L_i^{-2\Delta}F_i^{1/3}\zeta_i r^{2\Delta\kappa}\zeta_c^{-1}
       =\mathcal H_{i,v+1/3}^{-1}\Omega_v^{-1}\mathcal H_{i,v}.
\end{gathered}
\label{iv:k91:eq:RE.22}
\end{equation}
Every scalar in these formulas is a specified nonzero analytic
unit on the cap, and the inverse source point is used in every
Cartier coefficient. The full power \(z_i^{-\kappa n_i'}\)
from \(g_0^{-1}U^{2\Delta}\) is canceled by the written
change of \(\mathcal H_i\).
The full finite generators obey
\(A_{A,v+1/3}=\zeta_3^{hn_A'}A_{A,v}\) and
\(A_{B,v+1/3}=\zeta_3^{mn_B}A_{B,v}=A_{B,v}\).
On the good root the commutator of the cap arrow is
\(\zeta_3^{-2\Delta}=\zeta_3^{hn_A'}\); on the
reduced root it is one. Consequently
\(A_{i,v}\Omega_{i,v}=\Omega_{i,v}A_{i,v+1/3}\),
including both full norms, characters and line factors.
The inverse equations follow by multiplying these identities
by the displayed inverses. These are genuine quotient maps
on both entire caps.

The cusp extension and the parameter descent require the full
units as well. Set \(q=t^{-1}\),
\(s=\log q/(2\pi i)\), and
\(a(q)=\log((1-q)^{mn_B})/(2\pi i)\), with marked logarithms.
The complete period maps of \cref{iv:k44:eq:OC.5} are
\[
h_{\rm src}(Z,\xi)=(q^2H Z,qP\xi),\qquad
B_\lambda(Z,\xi)=(q^{-3}J_T Z,q^{-1}\lambda C\xi).
\]
Their inverses take the reciprocal of each whole coefficient.
Let \(\gamma_B\) denote the additive logarithm of the
second map. In these additive coordinates put
\[
\mathcal D=\frac1{2\pi i}
       \bigl(\log(H^3J_T^2),\log(P^3C^2)\bigr),\qquad
K=3h_{\rm src}+2\gamma_B
       =\mathcal D+(s+2\mu v)\delta.
\]
Thus \(\mathcal D\) consists of the full bounded unit
parts. Coherent logarithms
\(\Upsilon=\log\rho/(2\pi i)\),
\(L_U=\log U/(2\pi i)\), \(g_*=\log g_0/(2\pi i)\)
can be chosen at the full reference so that
\[
3L_U=-\gamma_B+(\mu v-\Upsilon)\delta,\qquad
3g_*=-\Delta s+a-2\Delta\Upsilon.
\]
The unphased arrow \(r^{-2\Delta\kappa}g_0^{-1}U^{2\Delta}\)
therefore has complete logarithm
\(-2\Delta\gamma_B/3+(\Delta s-a)\delta/3\).
Its valuation is \((2\Delta,\Delta)\).
The exact inverse period matrix in \eqref{iv:k91:eq:RE.11}
reindexes it by \(h_{\rm src}^{-\Delta}\), using the
whole coefficient \((q^2H,qP)^{-\Delta}\); multiplication
by its reciprocal is the inverse chart change. The bounded
logarithm becomes
\(-\Delta\mathcal D/3-(2\Delta\mu v+a)\delta/3\).
The phase \(\zeta_c\), with its chosen logarithm
\(2\Delta\kappa/3=2\Delta\mu/9\), makes the full
bounded closing exactly
\begin{equation}
\begin{gathered}
c(v)=\Pi(v+1/3)-\Pi(v),\\
\Pi(v)=-\Delta v\mathcal D
       -[\Delta\mu v(v-1)+v a(q)]\delta.
\end{gathered}
\label{iv:k91:eq:RE.23}
\end{equation}
The cusp-to-ordinary product map is
\(\Psi_v(o)=o-\Pi(v)\), with inverse \(x\mapsto x+\Pi(v)\).
In these exact charts
\(\Psi_v^{-1}\Omega_v\Psi_{v+1/3}=\mathrm{Id}\),
where \(\Omega_v\) denotes its just-written period-reindexed
representative. This equation checks the direction of every
product map and closing arrow.

For completeness the four consecutive bounded seam logarithms are
\begin{equation}
\begin{array}{c|l}
0&0\\
1&-\Delta\mathcal D/3+
 (-2\Delta\mu v/3+2\Delta\mu/9-a/3)\delta\\
2&-2\Delta\mathcal D/3+
 (-4\Delta\mu v/3+2\Delta\mu/9-2a/3)\delta\\
3&-\Delta\mathcal D+(-2\Delta\mu v-a)\delta.
\end{array}
\label{iv:k91:eq:RE.24}
\end{equation}
Each row is \(\Pi(v+j/3)-\Pi(v)\), obtained by composing
the actual endpoint-to-initial arrows, which are the inverse
forward maps. More generally their exact increment is
\[
\Pi(v+\theta)-\Pi(v)
 =-\Delta\theta\mathcal D
 -[\Delta\mu(2v\theta+\theta^2-\theta)+\theta a(q)]\delta.
\]
All its coefficients are holomorphic units after exponentiation
on a parameter chart. In the full fan notation of
\hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}, write these two torus coefficients
as \((\mathfrak a,\mathfrak b)\), and
\((a_f,d_f)=(\mathfrak a,\mathfrak b)^{P_{\rm fan}^{-1}}\).
The two vertex maps are
\[
(a_1,b_1,c_1)\mapsto((a_fd_f)^{-1}a_1,a_fb_1,d_fc_1),\qquad
(u_1,v_1,w_1)\mapsto(a_fd_fu_1,d_f^{-1}v_1,a_f^{-1}w_1).
\]
Their common Cox map is
\((x_0,x_1,y_0,y_1)\mapsto
(x_0,a_fx_1,(a_fd_f)^{-1}y_0,d_fy_1)\).
Replacing \(a_f,d_f\) by their reciprocals gives every
inverse; both vertex triple products stay \(q\).
The inverse character change has exponent \(P_{\rm fan}\).
These complete maps extend every product and seam across all
cones of the prescribed fan, retaining the source, line and
normal coordinates.

Finally the chronological triple composition on the ordinary
cover is exactly
\[
\Omega_v\Omega_{v+1/3}\Omega_{v+2/3}
 =r^{-6\Delta\kappa}g_0^{-3}U^{6\Delta}
 =f^{-1}B_\lambda^{-2\Delta}.
\]
The three \(\zeta_c\) factors multiply to one, and the
successive \(r\)-phases multiply to
\(\zeta_3^{-2\Delta\kappa(0+1+2)}=1\).
On the suspension quotient this is the complete closing
\(f^{-1}\) from the \(v+1\) chart to the \(v\) chart.
Its cap representatives, obtained from \eqref{iv:k91:eq:RE.22},
are \(F_i^{-1}B_\lambda^{-2\Delta}\), with reciprocal
inverse \(B_\lambda^{2\Delta}F_i\). The annular change is
\(\mathcal H_{i,v+1}=M_{z_i^{\mu n_i'}}\mathcal H_{i,v}\).
These equalities supply the entire \(r\)-parameter seam;
the last row of \eqref{iv:k91:eq:RE.24} is its bounded cusp
representative. In particular every source and target chart
in this threefold equation carries its specified attachment.

To compare with the original global parameter family, write
\(E_v:Y_v\to Y_{v+1}\) for its positive \(r\)-parameter
deck. Its defining maps are the full ordinary and root maps
of \cref{iv:k87:eq:RIF.2,iv:k87:eq:root-overlap}, with
the explicit input \((n_A',n_B,d_A,d_B)\):
\[
E_{{\rm ord},v}=f,\qquad
\mathcal H_{i,v+1}E_{i,v}=f\mathcal H_{i,v},\qquad
E_{i,v}=F_i,\qquad E_{i,v}^{-1}=F_i^{-1}.
\]
These identities follow directly from the original parameter
factors \(r^{hn_A'}\), \(r^{mn_B}\) and the displayed
change of \(\mathcal H_i\). Their derivation uses every
integer norm, before the supplier's sphere calculation.
At the cusp the complete bounded forward map is
\(fK^\Delta\), with inverse \(f^{-1}K^{-\Delta}\),
where \(K=h_{\rm src}^3B_\lambda^2\) denotes the entire
source-line period. Its inverse logarithm is exactly the last
row of \eqref{iv:k91:eq:RE.24}.

Let \(D(v,x)=(v+1,E_vx)\) be this original global parameter
identification on the logarithmic cover. The forward triple of
the new arrows satisfies, on the full source-line cover,
\[
T^3=B_\lambda^{2\Delta}D,\qquad
D=B_\lambda^{-2\Delta}T^3,
\qquad
\langle B_\lambda,D\rangle=\langle B_\lambda,T^3\rangle.
\]
The same equations on each cap use \(E_{i,v}=F_i\).
The suspension has the same coefficients at \(v+1\) and
\(v\), and all displayed arrows commute with it. At the
cusp the unchanged source period \(h_{\rm src}\) is included
on both sides. Thus the map of the original global \(r\)-family
to the three-step family is \([v,x]\mapsto[v,x]\), with the
same inverse. The two generator equations prove it is defined
on every quotient and every overlap, including their full
source, Cartier and parameter coefficients.

On the full logarithmic cover of the original puncture
\(0<|r|<R\), define
\[
T(v,x)=(v+1/3,\Omega_v^{-1}x),\qquad
T^{-1}(v+1/3,y)=(v,\Omega_v y).
\]
The complete cap and fan squares prove these are holomorphic
inverse maps of the whole pulled-back family. The integer
action generated by \(T\) is free and properly discontinuous:
on the parameter half-plane a compact set meets only finitely
many of its translates by \(j/3\). The quotient has parameter
\(\varpi=e^{6\pi i v}=r^3\), with
\(\lambda=\varpi^\kappa\). Local parameter discs lift
to that half-plane; the family over each is the original proper
family, so properness holds on the quotient. The pullback
along \(r\mapsto r^3\) has exactly the full three-step
seam just computed. Thus the construction retains every
original nonzero \(r\), its source and line data, and its
actual parameter closing. Its inverse and all positive and
negative iterates are furnished by \(T^{-1}\) and \(T\).

For the original clutched family use the full comparison
\(F_v:X_v\to Y_v\) of \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}.
The transported closing and its inverse are explicitly
\[
C_v^X=F_v^{-1}\Omega_vF_{v+1/3},\qquad
(C_v^X)^{-1}=F_{v+1/3}^{-1}\Omega_v^{-1}F_v.
\]
The whole-puncture comparison already constructed in
\hyperref[iv:k91:part:2]{the clutch-redistribution paragraph} has the exact parameter equation
\(F_{v+1}E_v^X=E_vF_v\); its inverse reads
\((E_v^X)^{-1}F_{v+1}^{-1}=F_v^{-1}E_v^{-1}\).
Consequently the three original-family closings compose to
\[
C_v^XC_{v+1/3}^XC_{v+2/3}^X
 =F_v^{-1}E_v^{-1}F_{v+1}=(E_v^X)^{-1}.
\]
Every overlap, finite-cap and parameter square follows by
substitution of these full maps. All original \(\ell_i\),
\(\sigma\), norms and characters remain in the \(F_v\).
Together with the necessary winding calculation in
\hyperref[iv:k91:part:3]{the base-and-endpoint-obstruction paragraph}, this realizes exactly the multiples
of \(\kappa\) for all members of the original plus-sector.

\paragraph{Native products and endpoint returns.}\phantomsection\label{iv:k91:part:5}

Use the complete origin \(\Pi\) in \eqref{iv:k91:eq:RE.23}
and the three successive pullback products in
\eqref{iv:k91:eq:RE.24}. We first construct their native
comparisons for every original \(\Delta\). All source,
line and parameter coordinates retain the maps and inverses
of \hyperref[iv:k91:part:4]{the winding-\(kh\) endpoint paragraph}.

For a full cut multiplier \((\alpha,\eta)\), the native
\(C_0\) Cox map and its inverse are
\[
\begin{aligned}
(a_0,a_1,c_0,c_1)&\mapsto
 (a_0,\alpha a_1,(\alpha\eta)^{-1}c_0,\eta c_1),\\
(a_0',a_1',c_0',c_1')&\mapsto
 (a_0',\alpha^{-1}a_1',\alpha\eta c_0',\eta^{-1}c_1').
\end{aligned}
\]
The two vertex factors are
\((\alpha,(\alpha\eta)^{-1},\eta)\) and
\((\alpha^{-1},\eta^{-1},\alpha\eta)\), in the native
coordinate orders of \cref{iv:k76:eq:BW.26}.
Their triple products are one. The Cox maps therefore preserve
\(q\), both resolutions and the physical circle.
On an ordered fan basis \(P\), the full character and period
changes are exactly
\[
(Z',V')=(Z,V)^{P^{-1}},\qquad (Z,V)=(Z',V')^P,
\qquad a'_{ij}=\prod_{s,t}a_{st}^{(P^{-1})_{is}P_{tj}}.
\]
Applying the formula with \(P^{-1}\) recovers each multiplier.
It carries every whole unit and seam with its complete coefficient.

Here are the normal maps at all three native curves. Let
\(\jmath\) be the zero-section inclusion and put
\(a=\jmath^*\alpha\), \(d=\jmath^*\eta\).
The base and normal arrows are
\[
\begin{array}{c|c|cc}
 &\varphi_i(z)&(Y_i n)_0&(Y_i n)_1\\\hline
C_0&az&(ad)^{-1}n_0&d n_1\\
C_1&dz&(ad)^{-1}n_0&a n_1\\
C_2&(ad)^{-1}z&a n_0&d n_1.
\end{array}
\]
The inverses recover the base point by \(\varphi_i^{-1}\)
and use the reciprocal coefficients there. Transport the metric
by \(\langle Y_{i,p}n,Y_{i,p}m\rangle'_{\varphi_i(p)}
=\langle n,m\rangle_p\). For a fixed target metric set
\(\omega(p,e)=\|Y_{i,p}e\|_0\). The complete radial map is
\[
(p,R,e)\mapsto(\varphi_i(p),R\omega,Y_{i,p}e/\omega),
\qquad R>0,\quad \|e\|=1.
\]
Its inverse first recovers \(p\), then sends \((R',e')\) to
\((R'\|Y_{i,p}^{-1}e'\|,
Y_{i,p}^{-1}e'/\|Y_{i,p}^{-1}e'\|)\).
Both composites are the identity. The zero radius uses the
displayed base map and normal derivative. The full coefficient
germ is carried to this derivative by conjugating it by normal
dilations, with its reciprocal for the inverse. The cutoff flow
of that conjugated germ's velocity, fixed on the protected
collars, and its backward flow carry these radial maps to the
entire original germ, as in \hyperref[iv:k87:part:fans]{the fan-map and factorization paragraph} of \cref{night:P3K.87}.
Consequently every higher \(q\)-coefficient and every normal
jet is carried by the full maps.

For the \(C_1\) normal interchange use the actual unitary path
\[
S_t=\frac12\begin{pmatrix}
1+e^{\pi it}&1-e^{\pi it}\\1-e^{\pi it}&1+e^{\pi it}
\end{pmatrix},\qquad S_t^{-1}=\overline S_t^{\,t}.
\]
Its two fixed eigenspaces have eigenvalues \(1,e^{\pi it}\).
Thus it preserves orientation and commutes with the transition
\(zI\); conjugation carries all four original Cox coefficients
and their inverses. The \(C_2\) charts are the third row of
the same table. These formulas supply both normal references
used in every native flop.

The full common-link square can be checked directly. Write
\[
u=a_0+j a_1,\quad w=c_0+j\overline{c_1},\quad
q_H=uw,\quad h_H=uiu^{-1},\quad k_H=w^{-1}iw.
\]
For unit \(u,w\), the auxiliary action is
\((u,w)\mapsto(ue^{i\phi},e^{-i\phi}w)\).
The two products are \(P_+[u,w]=(h_H,q_H)\) and
\(P_-[u,w]=(k_H,q_H)\). In the two Hopf charts take
\(u_h=(1-hi)/|1-hi|\) or
\(u_h=(1+hi)j/|1+hi|\), as in
\cref{iv:cox:eq:hopf-inverses}. Their inverses use
\((u,w)=(u_h,u_h^{-1}q_H)\) and
\((u,w)=(q_Hu_k,u_k^{-1})\), respectively, and then
the real-coordinate inverse of \cref{iv:lemma:cox-hopf-action}.
Thus the common boundary and exterior maps are
\[
\tau(h_H,q_H)=(q_H^{-1}h_Hq_H,q_H),\quad
\tau^{-1}(k_H,q_H)=(q_Hk_Hq_H^{-1},q_H),
\]
with the same formulas for \(h_H,k_H\) in the three-disc.
Unit conjugation preserves its radius and orientation.

For four arbitrary unit coefficient phases
\((b_0,b_1,d_0,d_1)\), choose their continuous logarithms
on the whole cut and put
\[
p_\theta^2=b_0/b_1,\quad r_\theta^2=b_0b_1,\quad
s_\theta^2=d_0d_1,\quad t_\theta^2=d_0/d_1,
\quad p_\theta r_\theta=b_0,\quad s_\theta t_\theta=d_0,
\quad r_\theta s_\theta=e^{i\omega_\theta}.
\]
Keep these roots and their endpoints on the three shorter cuts.
The full arrows are
\[
u'=p_\theta u r_\theta,\quad w'=s_\theta w t_\theta,\qquad
h_H'=p_\theta h_Hp_\theta^{-1},\quad
k_H'=t_\theta^{-1}k_Ht_\theta,
\]
\[
q_H'=p_\theta e^{h_H\omega_\theta}q_Ht_\theta
     =p_\theta q_He^{k_H\omega_\theta}t_\theta.
\]
The first inverse recovers \(h_H=p_\theta^{-1}h_H'p_\theta\), then
\(q_H=e^{-h_H\omega_\theta}p_\theta^{-1}q_H't_\theta^{-1}\).
The second recovers \(k_H=t_\theta k_H't_\theta^{-1}\), then
\(q_H=p_\theta^{-1}q_H't_\theta^{-1}e^{-k_H\omega_\theta}\).
Substitution gives \(\tau(h_H',q_H')=(k_H',q_H')\).
For integer coefficient windings these are precisely the
four-weight actions and recovered-point inverses of
\cref{iv:k62:eq:flop-four-weights,iv:k62:eq:flop-four-weight-square}.
Positive moduli are carried by the full radial/metric maps above,
so this square includes arbitrary nonzero analytic coefficients.
On transported links with coordinate arrows \(\Psi_\pm\),
use \(P_\pm\Psi_\pm^{-1}\), with inverse
\(\Psi_\pm P_\pm^{-1}\). These exact conjugations carry
the common-link square, all three parameter seams and both
finite-root squares.

We now compare the complete closing products. On a linear cut
put \(\theta\in[0,1]\), and write the logarithms
\[
\begin{aligned}
C_{\rm nat}(\theta)&=\Pi(v+\theta)-\Pi(v),\\
C_{\rm can}(\theta)&=-\Delta\theta\mathcal D
     -[2\Delta\mu\theta(v+\theta)+\theta a(q)]\delta.
\end{aligned}
\]
Their exponentials are the full torus closing-product maps.
The second is the canonical cut with the current period
marking, as in \cref{iv:k87:eq:RIF.4,iv:k87:eq:bounded-path}.
Both contain the entire other-cap unit term \(-\theta a(q)\).
Direct subtraction gives
\(C_{\rm nat}-C_{\rm can}=\Delta\mu(\theta^2+\theta)\delta\).
Thus their physical comparison and its reciprocal are
\begin{equation}
G_\theta=e^{2\pi i\Delta\mu(\theta^2+\theta)}
 =e^{2\pi i\Delta\mu\theta(\theta-1)}
  e^{4\pi i\Delta\mu\theta},\qquad G_\theta^{-1}.
\label{iv:k91:eq:RE.25}
\end{equation}
In multiplicative notation,
\(e^{2\pi iC_{\rm nat}}=G_\theta e^{2\pi iC_{\rm can}}\),
and the inverse forward products obey
\(e^{-2\pi iC_{\rm nat}}=e^{-2\pi iC_{\rm can}}G_\theta^{-1}\).
This is the exact inverse of the forward gauge in the cited
two-cap supplier. Its source-period dictionary is
\((H,K,u_*,\gamma_B,\mathcal D)\) in
\cref{iv:k87:eq:period-columns,iv:k87:eq:product-origins},
with the identity inverse on all five full columns.

The first logarithm in \eqref{iv:k91:eq:RE.25} is zero at
both endpoints. Multiplying it by \(1-s\), \(0\le s\le1\),
gives a based contraction with reciprocal inverse at every
stage. The remaining physical loop has winding \(2\Delta\mu\).
In the fixed-star charts
\[
q_H=(1+jZ)(A+j\overline B)
   =(Z^{-1}+j)(A'+j\overline{B'}),
\qquad (Z',A',B')=(Z^{-1},ZA,ZB),
\]
its complete map is
\begin{equation}
(A,B)\mapsto(e^{-4\pi i\Delta\mu\theta}A,
             e^{4\pi i\Delta\mu\theta}B),\qquad
q_H\mapsto q_He^{-4\pi i\Delta\mu\theta}.
\label{iv:k91:eq:RE.26}
\end{equation}
The inverses use the reciprocal phases. The physical line is
multiplied by \(e^{4\pi i\Delta\mu\theta}\), and its dual
by the reciprocal. The Hopf quotient \(q_Hi\overline q_H\)
is fixed because the right complex scalar commutes with \(i\).
This gives the actual extension over its Euler line and the
fixed-star surgery cap, and over both finite-cap lines by the
same physical scalar, commuting with their full generators.

The left \(SU(2)\) factor is one and the right factor depends
only on \(\theta\). Pulling either invariant three-form back
to the native \(S^2\times S^1\) therefore gives zero: the
right differential has rank at most one and the left has rank
zero. The normal \(\operatorname{Spin}(4)\) endpoint is
\((1,1)\). The paired base-circle winding is
\(2\Delta\mu\); its \(\operatorname{Spin}(2)\) lift ends
at \(e^{2\pi i\Delta\mu}=1\). The full comparison is closed
in both spin frames and carries the complete integer winding.

The comparison also has explicit common-link and reset maps.
For a physical scalar \(G\) on this cut, its first product
map is \(S_+(h,q)=(h,qG^{-1})\). The second is
\(S_-(k,q)=(GkG^{-1},qG^{-1})\). Their inverses are
\((h,q')\mapsto(h,q'G)\) and
\((k',q')\mapsto(G^{-1}k'G,q'G)\), and direct substitution
gives \(\tau S_+=S_-\tau\). These formulas hold on the
whole three-disc exterior as well.
For the complex reset put \(J(q)=\mathbf k\overline q\mathbf k^{-1}\)
and \(U(y,q)=(Jy,Jq)=U^{-1}(y,q)\), as in
\hyperref[iv:k31:part:complex-reset]{the complex-reset paragraph} of \cref{night:P3K.31}. Since \(J\) reverses
quaternion products, setting \(A=J(G^{-1})\) gives
\[
US_-U^{-1}(\nu,q_{\rm new})=(A\nu A^{-1},Aq_{\rm new}),\qquad
(\nu',q_{\rm new}')\mapsto(A^{-1}\nu'A,A^{-1}q_{\rm new}').
\]
The reset is independent of the parameter, and its base and
normal orientation reversals cancel. These full inverse
conjugations transport the same zero degree-three comparison
to each new native reference. On the original source coordinates
the maps are obtained by adjoining \(\Psi_-^{-1}\) and
\(\Psi_+\), with the reciprocal order for the inverse.
Thus these maps carry the complete source and line coefficients,
normal references, phases and positive moduli.

Use the same endpoint-flat cut function in every displayed
coefficient, so that all maps and inverse maps have the common
protected collar germs. Transport a connection by each full
bundle arrow \(Q\): in a local frame
\(A'=QAQ^{-1}-(dQ)Q^{-1}\), with inverse
\(A=Q^{-1}A'Q+Q^{-1}dQ\).
Then \(F'=QFQ^{-1}\). Patch to the original exterior
connection with the same cutoff on the common collar.
These formulas carry both normal reference connections and
every subsequent Cox square. They also prove that no degree-three
normal correction is added in these comparisons.

Finally the numerical sphere suppliers have their exact domain.
\hyperref[iv:k91:part:2]{The clutch-redistribution paragraph} identifies the original sector's sphere
subfamily as \(\sigma=0\), where \(\Delta=\epsilon\in\{1,-1\}\).
On that subfamily the local dictionary to the positive-root
one-cap product in \hyperref[iv:k76:part:shorter-loop]{the shorter-endpoint paragraph} of \cref{night:P3K.76} is
\[
m_{76}=\mu,\qquad \nu_{76}=-\Delta,\qquad
\Lambda_{76}=\mathcal D,\quad e_{\xi,76}=\delta,\quad
\varpi_{76}=v.
\]
Its inverse reads these same source, physical and parameter
coordinates. The full term \(-\theta a(q)\) is present on
both two-cap cuts and cancels in their difference. The finite
positive/clockwise dictionary negates both norms and both
characters and inverts the generators, with the identity
quotient map and reciprocal overlap, as in
\cref{iv:k87:eq:cap-dictionary}. Thus all hypotheses of the
native sphere comparison and of the two-cap algorithm in
\cref{night:P3K.87} hold on this actual subfamily.
For every other original \(\sigma\), all preceding full
products, fan maps, closed gauges and actual return conjugations
remain the explicit maps just proved; their fibre group and
cohomology are those of \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}.

We carry the parameter cover through the physical line and
the completed quotient. Keep the whole original sector
\[
D_+=hn_A+mn_B+\mu\sigma=\epsilon,\qquad
\Delta=D_+-2\mu\sigma,\qquad \mu=3\kappa.
\]
The sphere locus proved in \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph} is
\(|\Delta|=1\), equivalently \(\sigma=0\).
The covering and return maps below apply to every original member.

Fix a logarithmic parameter value \(v_0\). For \(j=0,1,2,3\),
let the chronological closing product be
\[
C_0(w)=1,\qquad
C_j(w)=\Omega_w\Omega_{w+1/3}\cdots
                  \Omega_{w+(j-1)/3}:Y_{w+j/3}\longrightarrow Y_w.
\]
Its inverse is the reverse product of the specified
\(\Omega^{-1}\)'s. On sheet \(j=0,1,2\) of the positive
parameter circle write
\(\theta=(j+\tau)/3\), \(0\leq\tau\leq1\), and
\(w=v_0+\tau/3\). The full covering arrow and its inverse
branch are
\[
(x,\theta)\longmapsto(C_j(w)x,\tau),\qquad
(y,\tau)\longmapsto
       (C_j(w)^{-1}y,(j+\tau)/3).
\]
The source point belongs to \(Y_{w+j/3}\), and the target
to \(Y_w\). The endpoint equation
\[
\Omega_{v_0}C_j(v_0+1/3)=C_{j+1}(v_0)
\]
identifies adjacent sheets. The last equation is
\(C_3(v_0)=E_{v_0}^{-1}\) on the suspension quotient,
as proved in \hyperref[iv:k91:part:4]{the winding-\(kh\) endpoint paragraph}. Thus the covering
uses exactly the original \(r\)-parameter seam.
On the original clutched family define the full arrow and inverse by
\[
B_j(w)=F_w^{-1}C_j(w)F_{w+j/3},\qquad
B_j(w)^{-1}=F_{w+j/3}^{-1}C_j(w)^{-1}F_w.
\]
These formulas retain all ordinary vectors, both characters and
the complete parameter dependence of the \(F\)'s.
The root representatives use the same products of the
\(\mathcal H_{i,w}^{-1}\Omega_w\mathcal H_{i,w+1/3}\)
from \eqref{iv:k91:eq:RE.22}, with the inverse order reversed.

For characteristic numbers use the derived sphere locus
\(\sigma=0\). Here is the extension over its completed quotient.
Complete each physical orbit fibre by replacing its fixed
\(S^2\times D^3\) with \(D^3\times S^2\), with the
Euler-line and Hopf boundary maps of \cref{night:P3K.7,night:P3K.68}.
Denote the resulting closed parameter-circle quotients by
\(\mathcal P_r\) and \(\mathcal P_{\varpi}\).
In the closed native products constructed above the sheet map
is \((x,\tau,j)\mapsto(x,\tau)\), with inverse branch
\((x,\tau)\mapsto(x,\tau,j)\). The displayed \(C_j\)'s
are its conjugations to the original charts. The full normal
radial maps and their inverses, the common-link square and
the whole three-disc reset of \hyperref[iv:k91:part:5]{the native-product and return paragraph}
carry this identity to the boundary of the replacement.
On its \(D^3\times S^2\) chart use the same identity and
the same parameter map. The boundary coefficients agree
on the full collar, so this defines the cover there as well.
The physical gauge acts on its line by its full scalar and
on its dual by the reciprocal; the Hopf quotient is fixed.
Its integer winding and both closed Spin endpoints were
computed above. Thus these are maps of the complete line
and spin data on the replacement, for all three sheets.

The map has degree \(+3\). In the original \(X\) coordinates, its
derivative on a vector \((\xi,a\partial_\theta)\) is
\[
(\xi,a)\longmapsto
 \bigl(D_xB_j\,\xi+a\partial_wB_j,3a\bigr).
\]
The inverse branch sends \((\eta,b)\) to
\[
\left((D_xB_j)^{-1}
       (\eta-\tfrac b3\partial_wB_j),\tfrac b3\right)
\]
at its recovered source point. Writing \(x'=F_{w+j/3}(x)\)
and \(y'=C_j(w)x'\), the parameter term is explicitly
\[
\partial_wB_j(x)=(\partial_wF_w^{-1})(y')
 +D_{y'}F_w^{-1}\bigl((\partial_wC_j)(x')
              +D_{x'}C_j\,\partial_wF_{w+j/3}(x)\bigr).
\]
In the reference \(Y\) charts the same derivative and inverse
use \(C_j\) in place of \(B_j\). The fibre derivative preserves
the complex orientation; the parameter derivative is positive.
The circle-equivariant maps send its oriented vertical generator
to itself, so these derivatives give the same orientation and
stable tangent identification on the physical quotient.
For the associated physical line the map is
\([x,z]\mapsto[p(x),z]\); its inverse on sheet \(j\) is
\([y,z]\mapsto[p_j^{-1}(y),z]\). Circle equivariance proves
that both are defined on associated-bundle representatives.
The transported Hermitian metrics are those already specified
by the full normal maps. Consequently
\[
M_r=p^*M_{\varpi},\qquad
T\mathcal P_r=p^*T\mathcal P_{\varpi},\qquad
p_*[\mathcal P_r]=3[\mathcal P_{\varpi}].
\]
The same positive parameter map carries the two Jin conventions
through their reciprocal time reversal in
\hyperref[iv:k85:part:physical]{the physical-pair proof} of \cref{night:P3K.85}.
Taking the two characteristic pairings gives, in integers,
\[
k_{M,r}=3k_{M,\varpi},\qquad
\ell_{M,r}=3\ell_{M,\varpi}.
\]
For either native normal factor the cover is likewise the
oriented \((y,\theta)\mapsto(y,3\theta)\) on
\(S^2\times S^1\), conjugated by the same full products.
Pullback of its invariant three-form multiplies the integral
by three. Hence the two free native integers satisfy
\((\mu_r^{\rm nat},\rho_r^{\rm nat})
 =3(\mu_{\varpi}^{\rm nat},\rho_{\varpi}^{\rm nat})\).
This is division in \(\mathbb Z^2\) before a sphere class
is taken.

On the proved sphere locus \(\sigma=0\), the reference data
are exactly \((n_A,n_B,d_A,d_B)\) with
\(hn_A+mn_B=\Delta=\epsilon\).
Thus \cref{night:P3K.85} supplies the full positive \(r\)-pair
\((6kh,24k(3l+1))\). Its two norm signs are related by
the full source-line involution
\[
(p,a)\longmapsto(-p,(a(x(p)-t^2))^{-1}),
\]
with its origin-rigidified root extension and the cusp involution
\((q,Z,V)\mapsto(q,f_1(q)^2/Z,f_2(q)^2/V)\)
in that proof. Each is its own inverse in its specified frame.
They negate both norm and both character coordinates, preserve
the source orientation, and reverse the physical circle and
its line simultaneously. The full physical dual-line and
spinor maps there therefore give the same signed physical pair
for \(\epsilon=1\) and \(-1\). Arbitrary original finite
characters remain within the supplying theorem's range.
The degree-three equations give
\begin{equation}
(k_{M,\varpi},\ell_{M,\varpi})=(2kh,8k(3l+1)),\qquad
A_{\varpi}=\frac{4k_{M,\varpi}-\ell_{M,\varpi}}{24}=kl.
\label{iv:k91:eq:RE.27}
\end{equation}
The integer lift here is the physical one of
\cref{night:P3K.68}; its full line and inverse-closing maps
are the maps used in the cover.
On the vertical fan \(T_n\), the complete shear and relative
line computation of \cref{night:P3K.87} gives the covered pair
\[
(6kh-18kh(n-1)^2,24k(3l+1)).
\]
The same source, root and normal squares pull it back from
the shorter product. Its pair and integer are therefore
\[
(k_{M,\varpi,n},\ell_{M,\varpi,n})
 =(2kh-6kh(n-1)^2,8k(3l+1)),\qquad
A_{\varpi,n}=kl-kh(n-1)^2.
\]

We specify the all-fan division as well. For the shorter loop
put \(N=\kappa\), \(A_0=kl\). The complete vertical arrays are
\[
\begin{gathered}
V=\begin{pmatrix}
12N(n-1)^2&8N(1-n)&8N(n-1)\\
8N(1-n)&4N&0\\8N(n-1)&0&4N
\end{pmatrix},\\
\boldsymbol\delta=\begin{pmatrix}
24A_0-12N(n-1)^2\\8N(n-1)\\8N(1-n)
\end{pmatrix},\\
S=A_0-N(n-1)^2.
\end{gathered}
\]
Bold symbols below denote three-component arrays. The map to
the arrays in \eqref{iv:k87:eq:RIF.9} copies every entry of
\(V\) and \(\boldsymbol\delta\), with the same inverse.
Use the terminating fan word and the complete character,
ruling, normal and inverse maps in
\hyperref[iv:k87:part:fans]{the fan construction} of \cref{night:P3K.87}.
At a step \(P'=PQ_i\), \(i=0,1\), set
\(a=V_{ii}\), \(b=\boldsymbol\delta_i\), and form
\[
\begin{gathered}
B=2N(P')^{-1}\begin{pmatrix}0&0\\-1&2\end{pmatrix}P'
 =(b_{ij}),\qquad t_0=2N,\\
\boldsymbol\lambda=(b_{22}-b_{21},b_{11}-b_{12},b_{22}),\qquad
(x,y)^t=(P')^{-1}e_2,\\
\mathbf w=(x,y,-x-y),\qquad \mathbf d=(-x-2y,-2x-y,x-y),\\
I_i=t_0w_i+d_i(\lambda_i-t_0),\qquad
W_i=t_0w_i-d_i(\lambda_i-t_0).
\end{gathered}
\]
Here every target weight is nonzero by that terminating
factorization. The unique whole target is
\[
\begin{gathered}
C=w_2^2a-w_2I_2,\qquad E=w_2(2a-b)-W_2,\\
V'_{ij}=\frac{I_i}{w_i}\delta_{ij}+\frac{C}{w_iw_j},
\qquad \boldsymbol\delta'_i=\frac{W_i+E}{w_i},\qquad
S'=S+\frac{b-a}{4}.
\end{gathered}
\]
The geometric meaning of the last quotient is the shorter
native right integer \(\rho_i^{\rm nat}\), by
\eqref{iv:k87:eq:RIF.12}. The full common-link map
\((y,q_H)\mapsto(q_H^{-1}yq_H,q_H)\), its inverse,
and the self-inverse complex reset give that same update
on the actual shorter family. The complete target prism
equations \eqref{iv:k87:eq:target-system} have the displayed
unique solution, so their integral geometric classes give
the integral entries above.

For a fixed fan word every displayed equation is linear in
\((N,A_0,V,\boldsymbol\delta,S)\). The full loop uses
\((3\kappa,3kl)\), so induction gives
\[
(V_r,\boldsymbol\delta_r,S_r)
 =3(V_{\varpi},\boldsymbol\delta_{\varpi},S_{\varpi})
\]
at every target, with the same period and normal maps.
This also follows from the constructed cover at both native
references; the preceding integral construction supplies the
division before reduction modulo \(28\).
The identical-fan identity on the absolute characters and its
inverse period change return the output to the original
marking. Denote this shorter integer by \(S_{k,h}(P)\).

For \((m,h,n_A,n_B,d_A,d_B)=(3,7,1,-2,0,0)\),
the complete fan witnesses of
\hyperref[iv:k87:part:witnesses]{the all-class construction}
of \cref{night:P3K.87} have full integers \(S_r(P)\) representing every residue
modulo \(28\). They satisfy \(S_r(P)=3S_{1,7}(P)\).
Since \(3\cdot19=1+2\cdot28\), the shorter residues are
\(19S_r(P)\). For a prescribed shorter residue \(j\),
choose the displayed full fan of residue \(3j\); its
shorter integer has residue \(j\). Thus the same explicit
source, line, cap and fan maps realize all twenty-eight
shorter sphere classes.

Finally we specify every winding, including every original
member with \(|\Delta|>1\). \hyperref[iv:k91:part:3]{The base-and-endpoint-obstruction paragraph}
proves \(\kappa\mid\ell\), and the complete quotient of
\hyperref[iv:k91:part:4]{the winding-\(kh\) endpoint paragraph} realizes \(\ell=\kappa\).
Let \(\mathscr P_{v,t}:X_v\to X_{v+t/3}\),
\(0\leq t\leq1\), be its smooth cut product, with the
full native, exterior and root maps constructed above.
The forward return of one shorter circuit and its inverse are
\[
\mathcal R_v=C_v^X\mathscr P_{v,1},\qquad
\mathcal R_v^{-1}=\mathscr P_{v,1}^{-1}(C_v^X)^{-1},\qquad
C_v^X=F_v^{-1}\Omega_vF_{v+1/3}.
\]
Concatenating these closed cut products realizes
\(\mathcal R_v^\nu\) for \(\ell=\nu\kappa\),
using the displayed inverse for negative \(\nu\), and
the constant product for zero. This gives the complete
oriented physical return on each actual fibre classified
in \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}.

To compare every scalar path of this winding, write its based
loop as \(\lambda(t)=\lambda_0\exp L(t)\), where
\(L(0)=0\) and \(L(1)=2\pi i\ell\). On the whole
original puncture use the based homotopy
\[
L_s(t)=(1-s)L(t)+s\,2\pi i\ell t,\qquad
\lambda_s(t)=\lambda_0e^{L_s(t)},\qquad
r_s(t)=r_0e^{L_s(t)/\mu},\qquad 0\leq s,t\leq1.
\]
Let \(R_\lambda\) be the common strict contraction bound.
The real part of \(L_s(t)\) is \((1-s)\operatorname{Re}L(t)\),
bounded above by \(\max(0,\operatorname{Re}L(t))
 <\log(R_\lambda/|\lambda_0|)\).
Thus every \(\lambda_s\) remains in that same puncture.
The lifts start at \(r_0\) and end at
\(r_0e^{2\pi i\ell/\mu}=r_0e^{2\pi i\nu/3}\),
independently of \(s\). Precompose the entire homotopy
with one smooth endpoint-flat function of \(t\); this fixes
both endpoint collars and gives the same based loops.

Pull back the proper smooth reference family along this
square, with \(v_s(t)=v_0+L_s(t)/(2\pi i\mu)\).
In its full source and cap charts lift \(\partial_s\)
using their parameter products. The lifts are zero on
the endpoint collars. On protected native and root collars
use the product lifts already constructed; extend to the
interior by a partition of unity. Averaging over the
physical circle and each finite root group makes the lift
equivariant and leaves those prescribed collars fixed.
Its flow \(H_{s,t}:Y_{v_0(t)}\to Y_{v_s(t)}\)
exists on the whole square: the pulled-back family over
this compact square is compact. The backward flow is its
inverse, and \(H_{s,0}=H_{s,1}=1\).
On the original family the exact flow maps and inverses are
\[
F_{v_s(t)}^{-1}H_{s,t}F_{v_0(t)},\qquad
F_{v_0(t)}^{-1}H_{s,t}^{-1}F_{v_s(t)}.
\]
These include every source-line and affine-cap variation.
Transport the cut products by these maps. Two choices of
horizontal lift are joined by their affine interpolation,
fixed on the prescribed collars; its forward and backward
flows give an isotopy of the products. At \(s=1\) choose
the circular native product, or its reversed product for
negative winding. The full closing at both fixed endpoints
is the same chronological \(\Omega\)-product. This proves
that the return of every such scalar path is isotopic to
the circular iterate \(\mathcal R_v^\nu\).
Every other holomorphic endpoint of the same fixed-source
scalar path differs by the unique physical scalar proved
there. For that scalar \(c\in\mathbb C^*\), choose a
logarithm at this one value and use \(c_s=e^{s\log c}\).
Its reciprocal is \(e^{-s\log c}\). These full scalar
maps commute with the source, Cartier and finite-root
arrows and extend through the same native normal and cap
maps. They give an isotopy of the two returns. Consequently
their classes in \(\pi_0\operatorname{Diff}^+(X_v)\)
equal \([\mathcal R_v]^\nu\) for every original member.

On the derived sphere locus \(\sigma=0\), the physical
Hopf transfer and its reciprocal product-piece maps of
\cref{night:P3K.68} identify concatenation with addition
of the integer return followed by reduction modulo \(28\).
The oriented clutched-sphere class is therefore
\begin{equation}
\nu S_{k,h}(P)\pmod{28},\qquad \sigma=0.
\label{iv:k91:eq:RE.28}
\end{equation}
For all other original members, the same explicitly given
\(\mathcal R_v^\nu\) and its inverse act on the fibres
with \(\pi_1=\mathbb Z/|\Delta|\) and the integral
cohomology computed in \hyperref[iv:k91:part:2]{the clutch-redistribution paragraph}.
Every full ordinary clutch, fixed-source cap and line
variation is carried by the \(F_v\)-conjugations above,
with both torsion entries, every integer representative
and every finite kernel retained.

\end{proof}

\subsection{Infinity returns for the E7 families}\label{iv:sec:k92-remainder}

\begin{theorem}[Infinity returns for the E7 families]\hypertarget{tag-02W6}{}\label{night:P3K.92}
\StatementRecord{night:P3K.92}{proved}{02W6}{\SeriesRef{night:P3K.49}, \SeriesRef{night:P3K.53}, \SeriesRef{night:P3K.66}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.89}, \SeriesRef{night:P3K.90}}
Use either marked E7 sphere family
\[
 (a,b,m)=(1,2,4p)\quad\text{or}\quad(2,1,4p-1),
 \qquad p\in\mathbb Z_{\geq1},
\]
with either norm sign \(\nu=\pm1\), its prescribed finite character
and its full integral ordinary-to-cap reference cochain.
Use the physical line and orientation of \cref{night:P3K.68}.
For \(P\in\mathrm{GL}_2(\mathbb Z)\), with columns
\(\mathbf v,\mathbf w\), let \(\mathcal T(P)\) consist of
\[
 \{\mathbf r,\mathbf r+\mathbf v,\mathbf r+\mathbf w\},
 \quad
 \{\mathbf r+\mathbf v,\mathbf r+\mathbf w,
                      \mathbf r+\mathbf v+\mathbf w\},
 \qquad \mathbf r\in\mathbb Z^2,
\]
and put \(J=\operatorname{diag}(-1,1)\).
Consider the marked infinity source
\begin{equation}\label{iv:eq:K92:IFan1}
 y^2=x^3+(-2+3\varepsilon^2)x^2+tx+
                  \varepsilon^2(1-\varepsilon^2)^2,
 \qquad G_\varepsilon=(0,\varepsilon(1-\varepsilon^2)),
\end{equation}
with selected height
\[
 q_*=t-(1-\varepsilon^2)(1-3\varepsilon^2).
\]
Take one positive \(\varepsilon\)-circle, a fixed sufficiently
small nonzero suspension scalar and the source, line and root
closing maps in steps \ref{iv:proof:K92:infinity-source} and
\ref{iv:proof:K92:infinity-closing}.
Write \(I_a(P)\in\Theta_7\), with generator \(\mu=1/28\),
for its oriented clutched-sphere class.

Let \(Z_a(P)\) be the fixed-scalar source-zero class computed by
\cref{night:P3K.90}, and \(C(P)\) the selected-cusp source class
computed by \cref{night:P3K.71}, with the same fan and markings.
Then
\begin{equation}\label{iv:eq:K92:IFan2}
 I_a(P)=-Z_a(P)-Z_a(JP)-C(P)\pmod {28}.
\end{equation}
Those two terminating algorithms therefore compute \(I_a(P)\)
for every unimodular input. For each branch its value is independent
of \(p\), of the norm sign and of the retained fixed characters
within the stated marked families.
For every integer \(j\), put
\[
 T_j=\begin{pmatrix}1&0\\j&1\end{pmatrix}.
\]
Then
\begin{equation}\label{iv:eq:K92:IFan3}
 I_a(T_j)=1-a\pmod {28}.
\end{equation}
For \(Q_0=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\),
the classes \(I_1(Q_0^2)\) and \(I_2(Q_0^2)\) are respectively
\(10\) and \(7\). These are classes of the marked infinity return.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The compact source-parameter family.}\label{iv:proof:K92:compact}
Start with
\begin{equation}\label{iv:eq:K92:IFan4}
 E_v:\quad Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad
 G=(0,v),\qquad q_1=T-(v^2-2v),\qquad v=\rho^2-1.
\end{equation}
Fix \(R>2\), and remove disjoint small open discs about
\(\rho=1,0,-1\) from \(\{|\rho|\leq R\}\).
The resulting compact surface \(B_R\) has four boundary components.
The discriminant of the cubic in \(X\) factors as
\[
 \Delta_X=(-T+v^2-2v)
       (4T^2-4Tv-T+32v^3-11v^2+2v),
\]
and its discriminant as a polynomial in \(T\) is
\[
 16v^2(v+1)^6(1-8v)^3.
\]
Thus the only further finite source collisions are the two
points above \(v=1/8\).

The complete disc extension in \cref{night:P3K.53} applies
at both points. Its local source proof also gives the extension
for our constant scalar: at
\((v,T,X,Y)=(1/8,3/16,-1/4,0)\), the source is the graph
\[
 T=\frac{Y^2-X^3-(1-2v)X^2-v^2}{X},
\]
whose projection to \(v\) is a submersion.
The marked sections avoid this point, and the selected value
\(T_0=-15/64\) is separate from it.
The translation vector field
\[
 2Y\,\partial_X+
       (3X^2+2(1-2v)X+T)\,\partial_Y
\]
has the parameter-holomorphic flow constructed there; its inverse
is the flow of the negative time. On the central cuspidal fibre
\(X=s^2-1/4,\ Y=s^3\), the additive coordinate is \(1/s\);
the point \(bG\) has coordinate \(2b\).
Since \(dX/(2Y)=-d(1/s)\), time \(-2b\) takes \(O\)
to \(bG\); the inverse time carries the suspension translation
by \(-bG\).
The actual Hom coefficient is a unit at this unselected collision:
its whole-fibre divisor is at \(q_1=0\), and its regular nonzero
value in a divisor chart excludes a parameter divisor.
The smooth total source then extends that Cartier map and its
inverse across the remaining codimension-two set.
The selected node charts, finite root and full annular map of
\cref{night:P3K.53} extend simultaneously.
Their compact norm shells give a proper family over each disc.
Transport along radial paths with a circle-averaged connection
trivializes this actual family, so each of these two local
boundary returns is isotopic to the identity.

Choose a fixed cap annulus in the \(T\)-plane outside all finite
critical values for the compact parameter range.
The infinity substitution \(q_\infty=z^m\), followed by the
minimal-coordinate map, gives
\begin{equation}\label{iv:eq:K92:IFan5}
 \begin{gathered}
 y'^2=x'^3+(1-2v)z^{2p}x'^2+
 \begin{cases}
 x',&m=4p,\\
 zx',&m=4p-1,
 \end{cases}
 +v^2z^{6p},\qquad G'=(0,vz^{3p}),\\
 x'=z^{2p}X,\qquad y'=z^{3p}Y .
 \end{gathered}
\end{equation}
The inverse on \(z\ne0\) uses \(X=z^{-2p}x'\) and
\(Y=z^{-3p}y'\).
Use the full resolution, section and line maps in
\cref{night:P3F.37,night:P3F.41,night:P3F.51,night:P3K.49}.
For example, the reduced point chart
\(y'=x'y_1,\ z=x'z_1\) has equation
\[
 y_1^2=x'+z_1+(1-2v)x'^{2p}z_1^{2p}
                         +v^2x'^{6p-2}z_1^{6p}.
\]
Its derivative in \(z_1\) is nonzero at the exceptional origin.
Together with the other point charts and the good smooth root,
these give the same marked resolution over the bounded \(v\)-disc.

We retain the actual line correspondence on these charts.
At a good root its common resolution satisfies
\(\beta^*N=\pi^*M_a+D_{aG'}-D_O\), with each coefficient
given by the Cartier monomial of the point and zero-section
support functions in \cref{night:P3F.41,night:P3F.51}.
Explicitly the minimal fourth-root quotient has lattice
\(\mathbb Z^2+\mathbb Z(3,1)/4\), and the common root
refinement has rays
\[
 (1,0),(3,1),(2,1),(1,1),(1,2),(1,3),(0,1).
\]
On each cone the two section Cartier functions are
\(v_w\) and \(\max(v_w-3v_z,0)\); their difference gives
the monomial coefficient.
The exceptional multiplicities are \((3,2,1,1,1)\),
and subtracting the zero-section contribution from the
point contribution gives the displayed divisor sign.
The inverse divides by that same monomial in the reverse divisor
frames. For \(m=4p\), pull this entire diagram back by
\(z_{\rm min}=z^p\), with every ramification multiplicity.
The translation germ and its inverse preserve
\((w,z^{jp})\) and \((z^p,w^j)\), \(1\leq j\leq3\), so
they lift through the same refinement.
At a reduced root the zero-degree contracted curves give
the descended divisor
\([2G']-[O]+e\,\operatorname{div}z\); here \(e\) is its actual
valuation difference from \([2G']-[O]\) on the component through
\(O\). The line map to \(N_2=\mathcal O([2G']-[O])\)
multiplies by \(z^e\), with inverse \(z^{-e}\), and transports
the deck coefficient \(\zeta_m^e\).
On the type III fibre put \(C_0\) for the component through \(O\)
and \(C_1\) for the other component. The full point-line map is
\[
\widehat r(\mathfrak p)=x'(\mathfrak p-G'),\qquad
 \operatorname{div}\widehat r=[2G']+[O]-2[G']+C_0,
\]
\[
 \widehat r:N_2\longrightarrow
       \mathcal O(2[G']-2[O]-C_0),
 \qquad \widehat r^{-1}\ \text{on the reverse arrow}.
\]
Its translated tensor coefficient is
\(z/x'(\mathfrak p-G')^2\), with inverse
\(x'(\mathfrak p)^2/z\) after translation by \(+G'\).
The vertical divisor \(-C_0+C_1\) gives regular invertible
maps on the whole reduced fibre.
These are the point, zero-section and whole-fibre coefficients
used in every subsequent root arrow.

Write \(B_0=\beta F_R^m\), where \(F_R\) is the actual line
lift of translation by the marked division point \(-R_{\rm div}\),
\(mR_{\rm div}=bG'\). The full norm construction retains
\[
 DF_RD^{-1}=\chi F_R,\qquad \chi^m=1,\qquad
 \xi^m=\chi^{-\nu m(m-1)/2}\beta^\nu,
 \qquad A_0=\zeta_m^{j_{\rm fin}}\xi F_R^\nu D.
\]
It gives \(A_0^m=B_0^\nu\).
The input-point coefficient of \(F_R\) has an explicit divisor
description. If \(D_N=[aG']-[O]\), the chord through
\(aG'\) and \(R_{\rm div}\), divided by the vertical function
through \(aG'+R_{\rm div}\), has horizontal divisor
\[
 [aG']+[R_{\rm div}]-[aG'+R_{\rm div}]-[O]
              =D_N-t_{-R_{\rm div}}^*D_N.
\]
The whole-fibre power and reference base unit in
\cref{night:P3F.41} give its actual full coefficient
\(\varphi_R\). They are fixed by that divisor difference
and the specified reference value in its meromorphic frame.
Thus
\[
 F_R(\mathfrak p,w)
   =(\mathfrak p-R_{\rm div},\varphi_R(\mathfrak p)w),
 \quad
 F_R^{-1}(\mathfrak p,w)
   =(\mathfrak p+R_{\rm div},
                    w/\varphi_R(\mathfrak p+R_{\rm div})).
\]
The Cartier divisor identity gives their regular extensions;
the full reference base coefficient is retained in \(\beta,\xi\).
The good central division point is \(O\); in the reduced root
it is the nonidentity point of order two.
The central coefficient of \(F_R\) can be made one without
altering \(A_0\): for its actual nonzero central coefficient \(f_0\),
replace
\[
 (F_R,\beta,\xi)\longmapsto
       (f_0^{-1}F_R,f_0^m\beta,f_0^\nu\xi).
\]
The reverse replacement uses \(f_0\), and the displayed
expression for \(A_0\) is identical.
In these reference factors the good central value of \(\beta\)
is \(-2\): the central primitive on \(y'^2=x'^3+x'\)
has square one, since
\(x'(\mathfrak p-G')x'(\mathfrak p)=1\).
For the reduced value retain the full point-line arrow of
\cref{iv:k49:eq:primitive-inverse,iv:k49:eq:cartier-tensor}.
On the original source put
\[
 r(\mathfrak p)=X(\mathfrak p-G),\qquad
 \psi(\mathfrak p)=\frac{vY(\mathfrak p)+v^2}{X(\mathfrak p)}+\frac T2.
\]
Thus \(\psi=vF_{21}\), where
\(F_{21}=(Y+v+(T/(2v))X)/X\) for \(v\ne0\);
the displayed formula for \(\psi\) also defines it at \(v=0\).
The point-to-tensor map and its inverse are
\[
 \mathcal T:M_2\longrightarrow\mathcal O(2[G]-2[O]),\qquad
 \mathcal T(\mathfrak p,w)=(\mathfrak p,r(\mathfrak p)w),\qquad
 \mathcal T^{-1}(\mathfrak p,w)=(\mathfrak p,w/r(\mathfrak p)).
\]
They are arrows of Cartier line modules, using
\(\operatorname{div}r=[2G]+[O]-2[G]\).
The tensor lift and its recovered-point inverse are
\[
 U_2(\mathfrak p,w)=(\mathfrak p-G,r(\mathfrak p)^{-2}w),\qquad
 U_2^{-1}(\mathfrak p,w)=(\mathfrak p+G,r(\mathfrak p+G)^2w).
\]
Consequently the full suspension on \(M_2\) is
\begin{equation}\label{iv:eq:K92:reduced-norm-arrow}
 \begin{split}
 B_0=2q_1\mathcal T^{-1}U_2\mathcal T:
 (\mathfrak p,w)&\longmapsto
 \left(\mathfrak p-G,
       \frac{2q_1}{r(\mathfrak p)r(\mathfrak p-G)}w\right)
 =\left(\mathfrak p-G,\frac{q_1}{\psi(\mathfrak p-G)}w\right),\\
 B_0^{-1}(\mathfrak p,w)&=
       \left(\mathfrak p+G,\frac{\psi(\mathfrak p)}{q_1}w\right).
 \end{split}
\end{equation}
Indeed the cubic addition formula gives
\[
 X(S-G)=\frac{TX(S)+2v(Y(S)+v)}{X(S)^2},\qquad
 X(S)X(S-G)=2\psi(S).
\]
Apply it at \(S=\mathfrak p-G\). Both composites in
\cref{iv:eq:K92:reduced-norm-arrow} multiply by one at the
recovered source point. Its coefficient divisor is
\[
 \operatorname{div}\frac1{\psi(\mathfrak p-G)}
 =[G]+[2G]-[3G]-[O]
 =([2G]-[O])-t_{-G}^*([2G]-[O]).
\]
The preceding root correspondence transports this entire
arrow. More explicitly, let \(I\) be the printed source
change, and let \(f_j,g_j\) be the corresponding Cartier
equations pulled back to the same source chart, including
the vertical monomials and full units.
In their frames \(f_j^{-1},g_j^{-1}\), its line coefficient
is \(a_j=g_j/f_j\):
\(\iota(\mathfrak p,w)=(I\mathfrak p,a_j(\mathfrak p)w)\),
with inverse
\(\iota^{-1}(\mathfrak p',w)=(I^{-1}\mathfrak p',
 w/a_j(I^{-1}\mathfrak p'))\).
Thus the coefficient of \(\iota B_0\iota^{-1}\) at
\(\mathfrak p'=I\mathfrak p\) is
\[
 \frac{a_k(\mathfrak p-G)}{a_j(\mathfrak p)}
        \frac{q_1}{\psi(\mathfrak p-G)},
 \qquad
 \frac{a_l(\mathfrak p+G)}{a_j(\mathfrak p)}
        \frac{\psi(\mathfrak p)}{q_1}
 \quad\text{for its inverse over }+G'.
\]
Here \(k,l\) are the charts containing the translated
points; the actual Cartier transitions identify these formulas on
chart overlaps. They retain \(z^e\), its deck character and
the displayed \(\widehat r\) correspondence on both components.
Every later source change carries \(\mathfrak p-G\) to
\(I\mathfrak p-IG\); its full coefficient identity is evaluated
at that translated point when it represents this arrow.

The reduced central value of \(\beta\) is \(+2\).
On either reduced root component,
\(z^m\psi(\mathfrak p)\to1/2\): the term
\((vY+v^2)/X\) has smaller pole order than \(T=z^{-m}\)
in the printed root charts. Translation permutes these
components, so the same limit holds at \(\mathfrak p-G\).
The full Cartier arrows extend the calculation at section
divisors in the canonical trivial central \(N_2\) frame.
Since \(z^mq_1\to1\), the coefficient in
\cref{iv:eq:K92:reduced-norm-arrow} tends to \(2\).
At \(v=0\), \(\psi=T/2\) gives the same value directly.
These are the retained constants in the full nonzero norm unit.
Its logarithm and chosen root extend over the small root disc
times the bounded \(v\)-disc, with their full reference value.
Finite averaging carries the prescribed character and the
integral cochain, preserving the literal norm equation.

The independent scalar family is
\begin{equation}\label{iv:eq:K92:IFan6}
 B=r^mB_0(v),\qquad A=r^\nu A_0(v),\qquad A_0^m=B_0^\nu,
 \qquad
 \mathcal F=F_0(v)+\nu\frac{\log r}{2\pi i}s_\infty\delta .
\end{equation}
Here \(s_\infty=\log q_\infty/(2\pi i)\), and \(\mathcal F\)
is directed from the ordinary chart to the cap.
The reference \(F_0\) contains the complete integral annular
period, finite character and reduced doubled period.
Its continuation uses the fixed source-annulus Cauchy operator
and the full reference map of \cref{night:P3K.49}.
With \(q_1=q_\infty^{-1}h_\infty\) and
\(h_\infty=1-(v^2-2v)q_\infty\), a positive scalar-root turn
has \(R_{\rm ord}=q_1^\nu\), \(R_{\rm cap}=h_\infty^\nu\), and
\begin{equation}\label{iv:eq:K92:IFan7}
 \mathcal F_{\rm end}R_{\rm ord}
       =R_{\rm cap}\mathcal F_{\rm start}.
\end{equation}
The full cap unit has its specified extending logarithm.
We take \(r=r_0\) constant, \(r_0^m=\lambda_0\).
The scalar forward maps on \(B_R\) are then identities;
all source and finite-root maps in \(F_0(v)\) remain.
The return convention is forward transport followed by the
inverse of its prescribed forward endpoint map.

All coefficients and inverse coefficients have finite bounds
on the compact source, root and parameter pieces.
Choose \(r_0\) in their common contracting range.
The ordinary norm shell and the root shell for the common
generator \(H=A^uB^w=r_0H_0\), with
\(\nu u+mw=1\), are compact fundamental regions.
The identities \(H^m=B,\ H^\nu=A\) follow from the norm
equation and retain its finite character.
They give the uniform proper quotient over \(B_R\).
For two outer radii, take a common smaller scalar on the compact
annulus between them. A positive radial path in the independent
\(r\)-family joins each scalar to it. Transport over this path
conjugates the two actual loop returns and carries every endpoint
map in \cref{iv:eq:K92:IFan7}.

\item \emph{The marked toric charts and branch reflection.}\label{iv:proof:K92:cones}
On the selected normalization,
\begin{equation}\label{iv:eq:K92:IFan8}
 X=s^2-1,\qquad Y=s(s^2-\rho^2),\qquad
 Z=\frac{s-\rho}{s+\rho},\qquad P_G=\frac{1+\rho}{1-\rho}.
\end{equation}
The inverse point coordinate is
\(s=\rho(1+Z)/(1-Z)\), with the usual second chart at infinity.
The actual Tate period is \(Q=q_1\kappa\), where
\[
 \kappa(0,\rho)=-\frac{\rho^2-1}{64\rho^6}.
\]
Both \(P_G\) and the full \(\kappa\) are nonzero over \(B_R\)
after one uniform shrinking of the selected disc.
The chosen nodal fourth root is \(2\rho\), so the branch marking
is single valued. The finite nonzero nodal limit in
\cref{iv:eq:K92:IFan8} fixes the integral lift of \(G\):
multiplication by \(Q^j\) has limit zero or infinity for \(j\ne0\).
The rigidified theta and Cartier maps give the physical coordinate
\(V\), with both \(r\) coefficients on the degree-two line.

Write \(f_{P_G}(Z)=\Theta_Q(Z/P_G)/\Theta_Q(Z)\).
The marked doubled lift is \(P_{2G}=P_G^2\), since a factor
\(Q^j\) would have a zero or pole at the nodal fibre for
\(j\ne0\). The prescribed degree-two Cartier arrow is
\[
 r(\mathfrak p)=X(\mathfrak p-G)
 =\frac{TX(\mathfrak p)+2v(Y(\mathfrak p)+v)}{X(\mathfrak p)^2},
 \qquad \operatorname{div}r=[2G]+[O]-2[G].
\]
Put \(k_2=f_{P_G^2}/f_{P_G}^2\). Its full base coefficient is
\begin{equation}\label{iv:eq:K92:point-tensor}
 c_2=r(\mathfrak p(Z))\frac{f_{P_G}(Z)^2}{f_{P_G^2}(Z)},
 \qquad r=c_2k_2,
 \qquad V_t=c_2V_2,
 \qquad V_2=c_2^{-1}V_t.
\end{equation}
The theta automorphy and divisor cancel, so \(c_2\) is a
nonzero function of the base. Evaluation at a regular Tate
section fixes its full value and inverse; near infinity
one may use \(Z_*=i\). At nodal height,
\(r(Z)=v(Z-1)(Z-P_G^2)/(Z-P_G)^2\), so \(c_2=v\).
The source reflection fixes \(X,Y,T,v\), and
\[
 f_{P_G^{-1}}(Z^{-1})=P_G f_{P_G}(Z),\qquad
 f_{P_G^{-2}}(Z^{-1})=P_G^2f_{P_G^2}(Z).
\]
It therefore preserves the full coefficient \(c_2\).

An absolute cone has the affine character algebra generated by
\(Z^uV^vq_1^h\) in its integral dual semigroup.
For the full period-coefficient matrix \(U=(U_{hj})\),
an integral change of basis \(P\) gives
\begin{equation}\label{iv:eq:K92:IFan9}
 U'_{is}=\prod_{h,j}U_{hj}^{(P^{-1})_{ih}P_{js}}.
\end{equation}
Its inverse uses the matrix \(P^{-1}\).
Composition is the identity because the exponent sums are the
entries of \(PP^{-1}\) and \(P^{-1}P\).
Every base unit occurs to its displayed integer power, and its
inverse uses the reciprocal power.
These coefficient maps preserve each absolute affine character
algebra, extend across its divisors and agree on intersecting cones.
All higher \(q_1\)-terms and source-parameter windings are retained.

The finite cone orbits and the uniform norm shells give compact
fundamental regions for these charts. Their ordinary exterior
and finite caps are glued by \(\mathcal F\), with physical action
\(V\mapsto e^{i\phi}V\).
The two-ruling construction of \cref{night:P3K.90} applies with
these full coefficients over \(B_R\).
Its common blowup has integral Gysin maps of degree \(-1\)
on the exceptional rulings; interchanging the two rulings
identifies the primitive added summands.
The same normal-sphere and disc-bundle inclusions, and inverse
integral period substitutions on the exterior, give its
van Kampen maps. Thus the constructed fibres have the integral
cohomology and fundamental group of the completed spheres in
that theorem. The full coefficient maps make each replacement
relative to this parameter surface.

The branch reflection is
\begin{equation}\label{iv:eq:K92:IFan10}
 \mathcal R_\rho:(Z,V,q_1)\longmapsto(Q/Z,V,q_1),
 \qquad P_G\longmapsto P_G^{-1}.
\end{equation}
It is its own inverse. In the two branch charts it represents
the identity of the marked source and point divisor.
The line square is the exact theta identity
\[
 \frac{\Theta_Q(QP_G/Z)}{\Theta_Q(Q/Z)}
       =\frac{\Theta_Q(Z/P_G)}{\Theta_Q(Z)}.
\]
The two degree-two \(r\) factors are the pullbacks of the
same source function, so this identity carries that Cartier
line as well. On an absolute character the map is
\begin{equation}\label{iv:eq:K92:IFan11}
 Z^uV^vq_1^h\longmapsto
          \kappa^u Z^{-u}V^vq_1^{h+u}.
\end{equation}
This is the dual-semigroup map of
\((x,y,h)\mapsto(-x+h,y,h)\), with its integral height
translation and reciprocal inverse.
It carries the whole \(\mathcal T(P)\) to
\(\mathcal T(JP)\).
For the full periods
\[
 H(Z,V)=(QZ,\alpha V),\qquad
 B(Z,V)=(gZ,q_1\eta V),
\]
the target coefficients are
\((Q,\alpha^{-1},g^{-1},\eta)\), and direct composition gives
\[
 \mathcal R_\rho H=H_{\rm target}^{-1}\mathcal R_\rho,
 \qquad
 \mathcal R_\rho B=B_{\rm target}\mathcal R_\rho .
\]
Hence the map descends through both full periods and preserves
the physical line. Its differential in a source chart is the
derivative of \(Q/Z\), together with the unchanged \(V,q_1\)
coordinates; the derivative of the same inverse recovers the
identity. It is complex linear on vertical tangents and therefore
preserves their real complex orientations.
The ordinary, root and \(F_0\) arrows depend on \(v\) and are
transported by this same map.

\item \emph{The three finite boundary returns.}\label{iv:proof:K92:finite}
At \(\rho=1\), the map \(v=\rho^2-1\) has derivative \(2\).
The complete source, line, root and reference maps are those of
\cref{night:P3K.90}, so the positive return is \(Z_a(P)\).
At \(\rho=-1\), its derivative is \(-2\), whose real determinant
is \(4>0\). The reflection in
\cref{iv:eq:K92:IFan10} carries its actual fan and all endpoint
maps to those of \(Z_a(JP)\). Thus this second positive
return is \(Z_a(JP)\).

Near \(\rho=0\), choose the actual holomorphic cube root
\(u^3=v\), with its prescribed value \(u(0)^3=-1\).
The normalized-to-original source map and its inverse are
\[
 I_u:(x,y,t)\longmapsto(u^2x,u^3y,u^4t),
 \qquad
 I_u^{-1}(X,Y,T)=(u^{-2}X,u^{-3}Y,u^{-4}T).
\]
Put \(\xi=x-u\), \(\sigma=\rho/u\).
Then \(u+u^{-2}=\sigma^2\), and the exact selected equation is
\begin{equation}\label{iv:eq:K92:IFan12}
 y^2=\xi^2(\xi+\sigma^2)+q_{\rm old}(\xi+u),\qquad
 q_{\rm old}=
   \frac{y^2-\xi^2(\xi+\sigma^2)}{\xi+u},
 \qquad q_1=u^4q_{\rm old}.
\end{equation}
Here \(q_{\rm old}=t-(u^2-2/u)\); the displayed equality
with the quotient is the actual source equation.
Its selected fibre \(q_{\rm old}=0\) is
\(y^2=\xi^2(\xi+\sigma^2)\).
The inverse parameter germ is the branch of
\(u+u^{-2}=\sigma^2\) through \(u(0)\), followed by
\(\rho=u\sigma\). Its derivative in \(u\) at \(\sigma=0\)
is \(3\), while \(\sigma'(\rho=0)=u(0)^{-1}\ne0\).
These maps preserve the positive complex parameter orientation.
The normalized source coordinate is \(s/u\), and its marked
Tate coordinate is exactly \((s-\rho)/(s+\rho)\).

We specify the line map in Cartier frames.
For a divisor equation \(f_D\), use the local frame \(f_D^{-1}\).
Under a point-divisor map \(I\), its regular coefficient arrow is
\[
 w_{\rm old}\longmapsto
 w_{\rm old}\,
       \frac{f_{D,{\rm new}}}{f_{D,{\rm old}}\circ I^{-1}},
\]
with inverse multiplication by the reciprocal.
In canonical meromorphic coefficients the map is identity.
For \(a=2\), multiplication by
\(r(\mathfrak p)=X(\mathfrak p-G)\) gives
\(M_2\to\mathcal O(G-O)^{\otimes2}\), inverse \(r^{-1}\).
Under \(I_u\), \(r_{\rm original}=u^2r_{\rm normalized}\);
both source and target factors are carried.
Consequently
\[
 I_uU_{a,{\rm normalized}}I_u^{-1}
          =u^{2a}U_{a,{\rm original}} .
\]
Together with \(q_{\rm old}=u^{-4}q_1\), the identity
\(2ab-4=0\) intertwines the full suspension with unchanged
scalar. In the common theta tensor frames the full physical
coefficient map is
\[
 V_{\rm original}=u^{2(a-1)}V_{\rm normalized},
 \qquad
 V_{\rm normalized}=u^{-2(a-1)}V_{\rm original}.
\]
The \(u\)-powers and their logarithms extend over this disc.
The corresponding root map uses the chosen \(u^{4/m}\),
its inverse, and the full point/O Cartier monomials of step
\ref{iv:proof:K92:compact}; it retains every finite character.
The integer-power semigroup maps in
\cref{iv:eq:K92:IFan9} carry these coefficients on every cone.
These are precisely the selected-source, cap and annular
markings of \cref{night:P3K.71}, so the third finite return is
\(C(P)\). The two unselected collision discs of step
\ref{iv:proof:K92:compact} use the identity on this selected
overlap and contribute their disc-extending zero returns.

\item \emph{The infinity source and line morphism.}\label{iv:proof:K92:infinity-source}
Put \(\varepsilon=1/\rho\) on the outer annulus.
The old-to-new coordinate map is the inverse of
\begin{equation}\label{iv:eq:K92:IFan13}
 X=\varepsilon^{-2}x,\qquad
 Y=\varepsilon^{-3}y,\qquad
 T=\varepsilon^{-4}t,\qquad
 v=\varepsilon^{-2}-1,\qquad
 q_1=\varepsilon^{-4}q_*.
\end{equation}
Substitution gives \cref{iv:eq:K92:IFan1} exactly.
For \(s_{\rm new}=\varepsilon s_{\rm old}\), the marked
Tate point coordinate satisfies
\begin{equation}\label{iv:eq:K92:IFan14}
 Z_{\rm old}
   =\frac{s_{\rm old}-\rho}{s_{\rm old}+\rho}
   =\frac{s_{\rm new}-1}{s_{\rm new}+1}
   =Z_{\rm new}.
\end{equation}
The inverse divides \(s_{\rm new}\) by \(\varepsilon\).
Thus the full \(Q,P_G\) and the selected fan are carried by
this source map. The exact coefficient relations are
\[
 \kappa_{\rm new}=\varepsilon^{-4}\kappa_{\rm old},\qquad
 \eta_{\rm new}=\varepsilon^{-4}\eta_{\rm old},
 \qquad \alpha_{\rm new}=\alpha_{\rm old},\quad
 g_{\rm new}=g_{\rm old}.
\]
Here
\[
 P_G=-\frac{1+\varepsilon}{1-\varepsilon},\qquad
 \kappa_{\rm new}(0,\varepsilon)
             =-\frac{1-\varepsilon^2}{64}.
\]
Both full periods consequently agree after transport,
including their source-parameter units.

Let \(I\) denote this old-to-new source map with the
point-divisor coefficient map of step \ref{iv:proof:K92:finite}.
Its inverse uses the opposite coordinate powers and reciprocal
Cartier ratios.
On the tensor line the primitive has coefficient
\(X(\mathfrak p-G)^{-a}\), so
\[
 I U_{a,{\rm old}}I^{-1}
                    =\varepsilon^{2a}U_{a,{\rm new}}.
\]
For \(M_2\), the exact ratio
\(r_{\rm old}=\varepsilon^{-2}r_{\rm new}\) occurs at both
ends of the conjugation and gives the same equality.
Therefore
\begin{equation}\label{iv:eq:K92:IFan15}
 I\bigl(2(-1)^{b+1}\lambda q_1U_{a,{\rm old}}^{\,b}\bigr)I^{-1}
   =2(-1)^{b+1}\lambda q_*U_{a,{\rm new}}^{\,b}.
\end{equation}
In the actual Hom-section coefficient, put
\(g_\varepsilon=\varepsilon(1-\varepsilon^2)\).
The same divisor formulas give
\(F_{ab,{\rm old}}=\varepsilon^{-1}F_{ab,{\rm new}}\)
and \(v=\varepsilon^{-3}g_\varepsilon\).
Equivalently, substitute the displayed primitive and its two
Cartier factors in the Hom coefficient. It gives
\begin{equation}\label{iv:eq:K92:IFan16}
 \frac{q_1}{vF_{ab,{\rm old}}}
       =\frac{q_*}{g_\varepsilon F_{ab,{\rm new}}}.
\end{equation}
Every divisor-frame ratio and its inverse is retained.

The equal transported \(Q,P_G,Z\) in
\eqref{iv:eq:K92:point-tensor} and
\(r_{\rm old}=\varepsilon^{-2}r_{\rm new}\) give
\(c_{2,\rm old}=\varepsilon^{-2}c_{2,\rm new}\).
Let \(R_{2,\rm old},R_{2,\rm new}\) be the point-to-tensor
arrows, let \(I_2,I_t\) be the natural point and tensor
pullbacks, and write \(S_h\) for fibre multiplication by \(h\).
Their complete square is
\begin{equation}\label{iv:eq:K92:point-tensor-infinity}
 I_tR_{2,\rm old}=S_{\varepsilon^{-2}}R_{2,\rm new}I_2,
 \qquad \widetilde I_t=S_{\varepsilon^2}I_t,
 \qquad \widetilde I_t^{-1}=I_t^{-1}S_{\varepsilon^{-2}}.
\end{equation}
Thus \(\widetilde I_tR_{2,\rm old}=R_{2,\rm new}I_2\).

In the rigidified tensor theta frames the actual line map is
\begin{equation}\label{iv:eq:K92:infinity-line}
 (Z,V_{\rm old})\longmapsto
       (Z,\varepsilon^{2(a-1)}V_{\rm old}),
 \qquad
 (Z,V_{\rm new})\longmapsto
       (Z,\varepsilon^{-2(a-1)}V_{\rm new}).
\end{equation}
Indeed the theta factors have the same \(Q,P_G,Z\); for
\(a=2\) their remaining factor is \(r_{\rm new}/r_{\rm old}
=\varepsilon^2\).
This base multiplier commutes with the full periods, preserves
the physical circle and appears with its integer powers on
every cone. Its parameter winding remains in the transported
annular map.
Writing each source polynomial as left side minus right side,
the substitution satisfies \(F_{\rm new}\circ I=
\varepsilon^6F_{\rm old}\).
The source differential is therefore the restriction of
\(\operatorname{diag}(\varepsilon^2,\varepsilon^3,\varepsilon^4)\)
to the tangent kernel of the source equation, with the
\(\varepsilon\)-derivative terms from the same coordinate map.
The inverse is the derivative of
\cref{iv:eq:K92:IFan13}.
For a local line coefficient \(c\), the full tangent map is
\[
 (v_{\rm tan},\dot w)\longmapsto
       (dI(v_{\rm tan}),c\dot w+w\,dc(v_{\rm tan})),
\]
At \((\mathfrak p',w')=(I(\mathfrak p),c(\mathfrak p)w)\),
its inverse sends \((v',\dot w')\) to
\[
 v=dI^{-1}(v'),\qquad
 \dot w=\frac{\dot w'-(w'/c(\mathfrak p))\,
                             dc_{\mathfrak p}(v)}{c(\mathfrak p)}.
\]
These are complex maps with invertible vertical differential,
so they carry the normal and source orientations used here.

On the logarithm cover of the parameter annulus the root map is
\begin{equation}\label{iv:eq:K92:IFan17}
 z_{\rm old}=\varepsilon^{4/m}z_{\rm new}.
\end{equation}
Its inverse uses \(\varepsilon^{-4/m}\).
The minimal-coordinate definitions in
\cref{iv:eq:K92:IFan5} give
\[
 x'_{\rm new}
   =\varepsilon^{\,2-8p/m}x'_{\rm old},\qquad
 y'_{\rm new}
   =\varepsilon^{\,3-12p/m}y'_{\rm old}.
\]
These factors are one for \(m=4p\), and are respectively
\(\varepsilon^{-2/m},\varepsilon^{-3/m}\) for \(m=4p-1\).
The maps carry the actual section, resolution ideals and
all point/O and whole-fibre Cartier coefficients.
The root deck is
\[
 D(z,x',y')=(\zeta_m z,\zeta_m^{2p}x',\zeta_m^{3p}y').
\]
Thus the positive parameter endpoint of the old-to-new root
map is \(D^{-4}\). In the reduced chart its three factors are
\((\zeta_m^{-4},\zeta_m^{-2},\zeta_m^{-3})\), since
\(4p=m+1\); in the good chart the last two factors are one.
The line endpoint is the transported \(D^{-4}\) in its
actual divisor frames, including their finite character.

\item \emph{The root endpoint and full annular closing.}\label{iv:proof:K92:infinity-closing}
Write \(A_0=LD\), with
\(L=\zeta_m^{j_{\rm fin}}\xi F_R^\nu\) covering
translation by \(-\nu R_{\rm div}\).
We verify the commutator in the actual line.
In the good branch \(R_{\rm div}\) specializes to \(O\),
so \(L\) is a scalar automorphism of the central compact
elliptic line and commutes with its \(D\) lift.
In the reduced branch \(2G'=O\) on the smooth locus of
the central fibre. The point-divisor frames of
\(N_2=\mathcal O([2G']-[O])\) therefore restrict to
the same frame, giving its explicit trivialization there.
Both central line multipliers are then nonzero holomorphic
functions on a compact connected reduced curve, hence constants.
The source maps commute since \(DR_{\rm div}=R_{\rm div}\).
Their central line maps commute as well.
The finite commutator character \(\chi\) of step
\ref{iv:proof:K92:compact} is locally constant and has central
value one, so it equals one on the full connected root chart.
The base-invariant norm unit and prescribed finite scalar
preserve this equality.

For completeness the actual zero-character coefficient
conjugacy is explicit. For \(A'=\beta_1 A\) with
\(\prod_{j=0}^{m-1}\beta_1(D^jz)=1\), take the reference
logarithm \(g_1=\log\beta_1\) with central value zero and put
\[
 f(z)=-\frac1m\sum_{j=0}^{m-1}j\,g_1(D^jz).
\]
Then \(f(Dz)-f(z)=-g_1(z)\).
Multiplication by \(e^f\), inverse multiplication by \(e^{-f}\),
conjugates \(A'\) to \(A\).
The finite character is matched before taking this logarithm,
and this same conjugating coefficient is carried on the annulus.
Thus the complete \(L,D\) obey
\begin{equation}\label{iv:eq:K92:IFan18}
 A_0^4D^{-4}=L^4 .
\end{equation}
Since the actual quotient uses \(A=r_0^\nu A_0\), its
representative of the root endpoint is
\begin{equation}\label{iv:eq:K92:IFan18a}
 A^4D^{-4}=S_{r_0^{4\nu}}L^4,
\end{equation}
where \(S_c\) multiplies the physical line by \(c\).
For a comparison with \(H_1=D^{-4}H_0\) on the parameter
logarithm cover, the endpoint-to-initial map is
\begin{equation}\label{iv:eq:K92:IFan18b}
 G_1=S_{r_0^{-4\nu}}L^{-4},\qquad
 G_1(A^4D^{-4})=\operatorname{Id}.
\end{equation}
This is equality of the full line maps before quotienting;
\(A^4\) is the specified deck transformation.
Its inverse is \(S_{r_0^{4\nu}}L^4\).

Retain the same \(\log r_0\) as in
\cref{iv:eq:K92:IFan6}.
The scalar part is the based path
\[
 \theta\longmapsto S_{\exp(-4\nu\theta\log r_0)},
 \qquad 0\leq\theta\leq1,
\]
with endpoints \(1,r_0^{-4\nu}\).
It acts on both ordinary and cap charts, and
\(\mathcal F S_c=S_c\mathcal F\) carries its entire line
and normal coefficient.
On \(t_\varepsilon=\log\varepsilon/(2\pi i)\) the
holomorphic scalar cochain
\(S_{\exp(-4\nu t_\varepsilon\log r_0)}\) has exactly
the required one-step ratio \(S_{r_0^{-4\nu}}\).
Together with its endpoint transition it is part of the
specified annular atlas.

The source translation of \(L^4\) specializes to the identity
in both branches. Its central line value is an actual
nonzero scalar \(c_L\).
Write the map as \(S_{c_L}\exp W\), where the inverse
of the extending translation exponential supplies \(W\)
with central value zero; the chosen logarithm of \(c_L\)
is retained.
The inverse is
\(\exp(-W)S_{c_L^{-1}}\), and the paths
\(\exp(-\theta W)S_{\exp(-\theta\log c_L)}\)
carry its complete extending inverse.
This logarithm is formed from the fourth translation itself.

The annular lift of the division section carries its actual
marked periods. On the good fourth cover of the reduced root,
\(R_{\rm div}(0)=(1+i)/2\) in the marked square lattice.
For the transported period sections \(\omega_1,\omega_2\),
the exact difference is
\begin{equation}\label{iv:eq:K92:IFan19}
 4\log R_{\rm div}-\log(4R_{\rm div})
                     =2\omega_1+2\omega_2.
\end{equation}
The second logarithm is the extending one at the identity.
The difference is a period on every fibre; its integral
coefficients are locally constant and are \((2,2)\)
at the reference, so the displayed equality retains the
nearby period functions as well as the central \(2(1+i)\).
Since \(L\) covers \(-\nu R_{\rm div}\), its corresponding
source difference is
\(-\nu(2\omega_1+2\omega_2)\).
This follows by applying multiplication by \(-\nu\)
to both lifted translations; the full line-period difference
uses their actual Cartier factors of automorphy.
It remains an integral cochain on the annulus.

Fix one nonzero \(\varepsilon_*\), and transport the entire
old reference map through
\cref{iv:eq:K92:IFan13,iv:eq:K92:infinity-line,iv:eq:K92:IFan17}.
This fixes the new reference including its \(d\delta\),
all finite characters and the period in
\cref{iv:eq:K92:IFan19}.
Continue it by the relative Lie and integral-cochain
construction of \cref{night:P3K.49}.
At a reduced component the actual suspension power is
removed before the identity-component logarithm is taken,
and is restored on exponentiating.
Both atlases carry the same integral and finite cocycles
at the reference; these locally constant cocycles remain
equal under continuation.
The remaining vector-valued cocycle is solved with the
fixed source-annulus Cauchy contours and exponentiated.
The inverse exponentials give the reverse family map.
The actual multiplier \(\varepsilon^{2(a-1)}\) in
\cref{iv:eq:K92:infinity-line} stays in these transported
coefficients with its winding.

The full scalar cochain for a retained coupled reference
\(\lambda=v^{km}\lambda_0\) is also carried.
The ratio of the old and new forward arrows is
\(\varepsilon^{8\nu k}\), and the compensating coefficient is
\begin{equation}\label{iv:eq:K92:IFan20}
 c_0(t_\varepsilon)=
 \exp[-2\pi i\,4\nu k\,t_\varepsilon(t_\varepsilon-1)],
 \qquad
 \frac{c_0(t_\varepsilon+1)}{c_0(t_\varepsilon)}
                  =\varepsilon^{-8\nu k}.
\end{equation}
The equality follows by subtracting the two quadratic
exponents. Its inverse coefficient is \(c_0^{-1}\).
The complete \((1-\varepsilon^2)^k\) unit and
\(h_\infty\) remain in the same square in
\cref{iv:eq:K92:IFan7}.
For the fixed scalar used in this theorem, \(k=0\)
and this coefficient is one.

Apply the \hyperref[iv:k49:part:scalar-factorization]{parameter factorization}
of \cref{night:P3K.49}
to the final angular comparison maps. Choose radii
\(0<r_0<r_1<r_2<r_3\) so that these maps are defined on
two angular charts \(U_+,U_-\) of
\(A=\{r_0<|\varepsilon|<r_3\}\), with simply connected
overlap components; the chosen loop lies in
\(A'=\{r_1<|\varepsilon|<r_2\}\).
After retaining the integral and finite cocycles above,
write the local family maps as
\[
 I_\pm:X_\varepsilon\longrightarrow Y_\varepsilon,
 \qquad I_+=m_c\circ I_-,\qquad
 m_c(\mathfrak p,V)=(\mathfrak p,c(\varepsilon)V).
\]
Here \(c\) is the full extending physical scalar supplied
by the valuation calculation, and \(m_c^{-1}=m_{c^{-1}}\).
Choose a holomorphic logarithm \(\ell\) of \(c\) on
each overlap component, and a smooth angular partition
\(\chi_++\chi_-=1\) subordinate to \(U_+,U_-\). Put
\[
 b_+=\chi_-\ell,\qquad b_-=-\chi_+\ell,
 \qquad b_+-b_-=\ell.
\]
Extend these functions by zero away from their overlap
supports in their respective charts. Their parameter
derivatives give the same global smooth form
\(\bar\partial_\varepsilon b_\pm=f(\varepsilon)d\bar\varepsilon\).
Choose a radial cutoff \(\kappa\), compactly supported
in \(A\) and equal to one on a neighbourhood of
\(\overline{A'}\). Extend \(\widetilde f=\kappa f\)
by zero to \(\mathbb C\), and set
\begin{equation}\label{iv:eq:K92:parameter-cauchy}
 \Psi(\varepsilon)=\frac1\pi\int_{\mathbb C}
       \frac{\widetilde f(\zeta)}{\varepsilon-\zeta}\,dA(\zeta).
\end{equation}
The distribution identity
\(\bar\partial_\varepsilon(1/(\pi(\varepsilon-\zeta)))
=\delta_\zeta\) gives
\(\bar\partial\Psi=f(\varepsilon)d\bar\varepsilon\) on
\(A'\). Hence
\[
 h_+=e^{b_+-\Psi},\qquad h_-=e^{b_--\Psi},
 \qquad h_+/h_-=c
\]
are nonvanishing holomorphic functions there, with
reciprocals \(e^{-b_\pm+\Psi}\). The two forward maps
and their inverses satisfy
\begin{equation}\label{iv:eq:K92:parameter-gluing}
 m_{h_+^{-1}}I_+=m_{h_-^{-1}}I_-,\qquad
 I_+^{-1}m_{h_+}=I_-^{-1}m_{h_-}.
\end{equation}
Indeed the first equality uses \(h_+^{-1}c=h_-^{-1}\);
inverting \(I_+=m_cI_-\) gives the second equality
through \(c^{-1}h_+=h_-\). These equations hold on
both overlap components, including every retained winding.
The multipliers and reciprocals act on the full line and
normal coordinates and commute with the physical circle,
root, period and cap maps. They therefore give reciprocal
single-valued family morphisms over \(A'\), with the full
lattice cochain and prescribed finite character, and
intertwine the inverse endpoint closings in
\cref{iv:eq:K92:IFan18b}.

The additional half-turn arrow is
\[
 \mathcal I_\varepsilon(Z,V)=(1/Z,P_G^aV).
\]
At its target \(P_G\) is inverted, and its inverse uses
that target value. The exact identity
\[
 H_{\rm target}\mathcal I_\varepsilon(Z,V)=(Q/Z,V)
                  =\mathcal R_\rho(Z,V)
\]
relates it to the branch reflection.
The infinity source map itself has the unchanged point
coordinate in \cref{iv:eq:K92:IFan14}; its full line coefficient
is given in \cref{iv:eq:K92:infinity-line}.
These equations specify all three arrows and their roles
in the marked annular comparison.

\item \emph{The based loop product and oriented clutch.}\label{iv:proof:K92:loop}
Choose the lower-right corner of a rectangle containing
the three holes as basepoint, and disjoint vertical slits
to their lower points.
The cut-surface boundary gives the based positive meridians,
in that order,
\begin{equation}\label{iv:eq:K92:IFan21}
 \gamma_+\gamma_0\gamma_-\gamma_\infty=1 .
\end{equation}
The infinity meridian is clockwise in \(\rho\) and
positive in \(\varepsilon=1/\rho\).
The finite comparison maps in step \ref{iv:proof:K92:finite}
have positive complex local degree.
Thus the meridians in this word have exactly the parameter
orientations of the four stated returns.

Choose a smooth connection in the actual proper sphere
family and average it over the physical circle.
Retain its slit transports as maps of the full family.
For a lifted path its return is
\(R_{\rm end}^{-1}P_\gamma\), where \(P_\gamma\) is transport
and \(R_{\rm end}\) is the forward endpoint map.
For fixed \(r\) the scalar winding of this word is zero.
For the coupled reference its four windings are
\(1,0,1,-2\), and the directed squares in
\cref{iv:eq:K92:IFan7,iv:eq:K92:IFan20} have total
forward map \(R_0=1\).
Transport along a contraction of the cut-disc boundary,
with its fixed endpoint markings, gives
\begin{equation}\label{iv:eq:K92:IFan22}
 \Phi_\infty\Phi_-\Phi_0\Phi_+\simeq\operatorname{Id}.
\end{equation}
This is an isotopy of the constructed oriented sphere
returns with all root, cone and line endpoints.

The oriented disc-clutch map is additive under composition.
In its product-collar construction, place the two
clutch cylinders consecutively, use the identity map on
their common marked boundary, and contract the intervening
product interval. Its endpoint relation is
\(x\sim f(x)\sim g(f(x))\), giving the cylinder of \(g\circ f\).
Capping its two outer identity collars is the connected sum
of the two original clutches.
Reversing that product interval gives the inverse clutch
and its opposite oriented class.
These are the physical clutch pieces and conventions of
\cref{night:P3F.22,night:P3K.68}.
Consequently composition gives addition in \(\Theta_7\);
the slit conjugations cancel there by this group law.
The three finite returns and the annular infinity morphism
therefore give
\[
 Z_a(P)+C(P)+Z_a(JP)+I_a(P)=0.
\]
This proves \cref{iv:eq:K92:IFan2} for the actual parameter
family and all its marked endpoint maps.

\item \emph{The terminating fan computation.}\label{iv:proof:K92:algorithm}
We specify the two finite algorithms used in
\cref{iv:eq:K92:IFan2} at their full input scope.
Put
\[
 R_\triangle=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},
 \qquad
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
The first and second \(PR_\triangle\) triangles are the
corresponding \(P\) triangles translated by \(-\mathbf v\)
and \(-2\mathbf v\).
Negation exchanges their types after translation by
\(-(\mathbf v+\mathbf w)\), and a column swap exchanges
their named vertices.
The identity on absolute characters is the identity of
each matched integral semigroup. It extends on all its
affine charts, commutes with the full periods, and is
identity on the exterior source and cap.
Its inverse is the same absolute-character map.

First swap columns when the determinant is negative.
Among
\[
 P,\ PR_\triangle,\ PR_\triangle^2,\
 -P,\ -PR_\triangle,\ -PR_\triangle^2
\]
the physical vector \(e_2\) selects either the unique
adjacent vertical representative \(T_j\), or
\[
 P_c=\begin{pmatrix}u&-r\\s&z\end{pmatrix},
 \qquad u,r>0,\qquad uz+rs=1 .
\]
The six origin cones have rays
\(\pm\mathbf v,\pm\mathbf w,\pm(\mathbf v-\mathbf w)\).
When \(e_2\) is a ray, primitivity and positive orientation
give the stated \(T_j\).
Otherwise its containing cone has boundary vectors ordered
from positive to negative first coordinate, and its
coefficients in that basis are \((r,u)\).
This proves the specified representative directly from
the full fan.

Right multiplication by \(Q_0^{-1}\) when \(r\geq u\)
changes the positive pair to \((u,r-u)\); multiplication
by \(Q_1^{-1}\) when \(u>r\) changes it to \((u-r,r)\).
Its sum strictly decreases until \(u=r=1\), since
\(\gcd(u,r)=1\). The next matrix is a unique \(T_j\).
Reversing the recorded operations gives
\[
 P_c=T_jQ_{i_1}\cdots Q_{i_d},\qquad i_h\in\{0,1\}.
\]
The first forward factor is \(Q_0\), and every later
target has all three nonzero weights
\((r,u,-r-u)\).

The full geometric factors are those of
\cref{night:P3K.71,night:P3K.90}.
For clarity their other-ruling charts are
\[
 (n_0/n_1,zn_1,n_1),\qquad
 (n_1/n_0,zn_0,n_0),\qquad q=zn_0n_1.
\]
On the first overlap their inverse is
\((z,n_0,n_1)=(B/C,AC,C)\), and the second has the
analogous inverse with \(0,1\) exchanged.
The two proper graph projections retain their exceptional
projective lines, with common rank-one matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\).
For \(Q_1\) the normal interchange is carried by
\[
 S_t=\frac12
 \begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad 0\leq t\leq1 .
\]
Its inverse replaces \(t\) by \(-t\); its two constant
eigenspaces have eigenvalues \(1,e^{\pi it}\).
It commutes with the scalar normal transition and preserves
the real complex orientation.
The coefficient substitution in \cref{iv:eq:K92:IFan9} and its
inverse carry all source, line and root maps through each factor.
The transported link metric and positive radial rescaling,
with inverse reciprocal rescaling, carry the full normal
germs by the supported rescaling flow.
The integral common-blowup and fundamental-group maps in
step \ref{iv:proof:K92:cones} preserve the sphere fibres at
each factor.

Here are the full integral states used by those constructions.
For the source-zero algorithm let
\[
 W_Z=\begin{pmatrix}1&b\\-a&-2\end{pmatrix},\qquad
 \tau_Z=-1,\qquad \mu=2-a,\qquad
 P_b(j)=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2}.
\]
At a current basis \(P\), put \(B_Z=2P^{-1}W_ZP\).
The factor two is the actual parameter pullback
\(e^{2\pi i\theta}\mapsto e^{4\pi i\theta}\), carrying
the same line, connection and endpoint maps.
For the selected-cusp algorithm put
\[
 B_C=-6P^{-1}e_1e_1^tP,\qquad \tau_C=-3.
\]
For either corresponding \(B,\tau\), define
\[
 \begin{gathered}
 \ell=(B_{22}-B_{21},B_{11}-B_{12},B_{22}),\qquad
 (x,y)^t=P^{-1}e_2,\qquad w=(x,y,-x-y),\\
 d=(-x-2y,-2x-y,x-y),\\
 I_i=\tau w_i+d_i(\ell_i-\tau),\qquad
 J_i=\tau w_i-d_i(\ell_i-\tau).
 \end{gathered}
\]
The full source-zero seed at \(T_j\) is
\[
 \begin{gathered}
 V_{00}=-2-2\mu-12P_b(j),\qquad
 \delta_0=-2-2\mu+12P_b(j),\\
 V=\begin{pmatrix}
 V_{00}&-I_0&I_0\\
 -I_0&I_1&0\\
 I_0&0&-I_2
 \end{pmatrix},\qquad
 \delta=(\delta_0,J_1-J_0,J_0-J_2),\qquad S=P_b(j).
 \end{gathered}
\]
The full selected-cusp seed is
\[
 \begin{gathered}
 V=\begin{pmatrix}
 18j(j-1)&6-12j&12j-6\\
 6-12j&0&0\\
 12j-6&0&0
 \end{pmatrix},\\
 \delta=(-12-18j(j-1),12j-12,-12j),\qquad
 S=-1-3j(j-1).
 \end{gathered}
\]
The source-zero variation and stable-derivative entries are
supplied by \cref{night:P3K.89}. For the selected cusp,
\eqref{iv:k66:eq:EC.32} and \eqref{iv:k66:eq:EC.33}
give \(S,V_{00},\delta_0\); the full matrix and vector
are \eqref{iv:k71:eq:AF1} under \(n=j\), with inverse
\(j=n\). Its parameter and line dictionary is the one
in \cref{iv:k71:item:products} of \cref{night:P3K.71}, with the same norm and
finite character. These are integral data before reduction
modulo \(28\).

At a factor \(P\mapsto PQ_i\), let
\(c=V_{ii}\), \(e=\delta_i\), and compute the displayed
\(w,I,J\) at the target.
The actual common-link map and inverse are
\[
 (y,q_H)\longmapsto(q_H^{-1}yq_H,q_H),\qquad
 (y,q_H)\longmapsto(q_Hyq_H^{-1},q_H).
\]
With the complex normal reset they send native coordinates
\((\mu_{\rm nat},r_{\rm nat},S)\) to
\((\mu_{\rm nat}+2r_{\rm nat},-r_{\rm nat},S+r_{\rm nat})\).
The full ordinary cylinder in the source-zero doubled
family gives \(r_{\rm nat}=(e-c)/4\); the selected-cusp
cylinder gives \(r_{\rm nat}=(e-c)/2\).
These are the literal parameter and product-frame maps
proved in \cref{night:P3K.90,night:P3K.71}.
Thus set \(S'=S+r_{\rm nat}\) and
\[
 \begin{gathered}
 C_*=w_2^2c-w_2I_2,\qquad E_*=w_2(2c-e)-J_2,\\
 V'_{rs}=\frac{I_r}{w_r}\delta_{rs}
                    +\frac{C_*}{w_rw_s},\qquad
 \delta'_r=\frac{J_r+E_*}{w_r}.
 \end{gathered}
\]
The selected entries are \(V'_{22}=c\) and
\(\delta'_2=2c-e\).
Substitution gives the full prism equations
\[
 V'(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\delta'_i-w_0\delta'_0=J_i-J_0,\qquad i=1,2.
\]
A symmetric difference of two solutions annihilates this
two-plane, so it is a multiple of
\((1/w_r)_r(1/w_s)_s^t\); the selected diagonal makes that
multiple zero. The derivative difference is a multiple of
\((1/w_r)_r\), and its selected entry also makes it zero.
The constructed family supplies an integral solution, so
the unique displayed solution and \(r_{\rm nat}\) are integral.
This proves the finite computation at every target in the
terminating word, with the complete matrices retained.
The absolute-character isomorphisms then return to the
original input \(P\).
The fixed-scalar seeds and updates depend only on \(a,b,P\);
all \(p\), norm signs and fixed finite characters have
already been carried by the family maps.
This proves the asserted scope of the two input algorithms
and hence of \cref{iv:eq:K92:IFan2}.

\item \emph{Vertical fans and the stated nonvertical values.}\label{iv:proof:K92:values}
The exact basis identity is
\[
 T_{1-j}=JT_jS,\qquad
 S=\begin{pmatrix}-1&0\\1&1\end{pmatrix}.
\]
For the columns \(\mathbf v,\mathbf w\) of \(JT_j\),
the first \(S\)-transformed triangle is its second triangle
translated by \(-\mathbf v\), and the second is its first
translated by \(\mathbf w-\mathbf v\).
The identity on absolute characters and its inverse
therefore identify the entire fans, including their
integral height translates and all period coefficients.
The reflected vertical return is consequently evaluated
at \(T_{1-j}\).
The full supplying values are
\[
 Z_a(T_j)=P_b(j),\qquad
 C(T_j)=-1-3j(j-1),\qquad b=3-a .
\]
The first is \cref{night:P3K.89}; the second is
\cref{night:P3K.66}, with its physical line and full cap maps.
Expansion of their integer-valued binomial polynomials gives
\[
 P_b(j)+P_b(1-j)=3j(j-1)+a .
\]
Substitution in \cref{iv:eq:K92:IFan2} proves
\cref{iv:eq:K92:IFan3} for every \(j\in\mathbb Z\).

For \(P=Q_0^2\), the same complete finite algorithms give
\[
 \begin{array}{c|rrr|r}
 a&Z_a(P)&Z_a(JP)&C(P)&I_a(P)\pmod {28}\\ \hline
 1&6&31&-19&10\\
 2&9&59&-19&7
 \end{array}.
\]
The middle columns are the algorithms' integral path
representatives. Their residue combination is the
oriented infinity class by the actual loop and clutch
construction of step \ref{iv:proof:K92:loop}.
Every other unimodular input is computed by the same
finite procedure with its complete marked maps.
\end{enumerate}
\end{proof}

\subsection{Infinity return formula and images}\label{iv:sec:k93-remainder}

\begin{theorem}[Closed formula and image of the infinity return]\hypertarget{tag-02W7}{}\label{night:P3K.93}
\StatementRecord{night:P3K.93}{proved}{02W7}{\SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.89}, \SeriesRef{night:P3K.90}, \SeriesRef{night:P3K.92}}
Use the marked E7 families and the positive fixed-scalar
infinity return \(I_a(P)\) of \cref{night:P3K.92}.
The branches are
\[
 (a,b,m)=(1,2,4p)\quad\text{and}\quad(2,1,4p-1),
 \qquad p\in\mathbb Z_{\geq1},
\]
with norm sign \(\nu=\pm1\), every prescribed finite character,
and the full integral ordinary-to-cap reference cochain.
All source, Cartier, cap, root and endpoint markings are
those of that theorem.
For \(P\in\mathrm{GL}_2(\mathbb Z)\), put
\[
 (x,y)^t=P^{-1}(0,1)^t,\qquad S=x^2+xy+y^2 .
\]
Then
\begin{equation}\label{iv:eq:K93:IC1}
 I_a(P)=f_a(S):=
 1-a-3(a-1)(S-1)-\frac{2a+1}{4}(S-1)(S-3)
 \pmod {28}.
\end{equation}
The integer \(S\) is odd, so the displayed expression is
integral. The complete images over these lattice-basis
fans are
\begin{equation}\label{iv:eq:K93:IC2}
 \begin{array}{c|l}
 a=1&\{0,6,8,10,14,20,22,24\}\\
 a=2&\{5,7,9,13,19,21,23,27\}.
 \end{array}
\end{equation}
These are the oriented clutched-sphere classes of the
marked infinity families, with generator \(\mu=1/28\).
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The fan morphisms and the reflected word.}\label{iv:proof:K93:fans}
Let \(\epsilon_1,\epsilon_2\) denote the standard basis of the
two-dimensional period lattice. Put
\[
 E=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 R_\triangle=\begin{pmatrix}-1&-1\\1&0\end{pmatrix}.
\]
For columns \(\mathbf v,\mathbf w\) of \(P\), the columns
of \(PR_\triangle\) are \(\mathbf w-\mathbf v,-\mathbf v\).
Its first and second triangles are the corresponding
\(P\) triangles translated by \(-\mathbf v\) and
\(-2\mathbf v\). Negation exchanges the two triangle types
after translation by \(-(\mathbf v+\mathbf w)\).
The column swap exchanges their named vertices.
On each matched absolute cone use the identity on
\((Z,V,q)\); the integral character semigroups are equal.
This map and its identity inverse extend to every affine
chart and agree on overlaps.

The full period coefficients transform under a basis
change \(A\in\mathrm{GL}_2(\mathbb Z)\) by
\[
 U'_{is}=\prod_{h,j}U_{hj}^{(A^{-1})_{ih}A_{js}}.
\]
The reverse substitution uses \(A^{-1}\), and composition
has exponent matrix \(AA^{-1}\) in each index.
Thus all unit coefficients, parameter windings and
endpoint maps are carried through the same period quotient.
On the common source exterior and finite caps these arrows
are the identity. They preserve the physical \(V\)-circle
and its complex normal orientation.
These are the full family maps of
\cref{night:P3K.71,night:P3K.90,night:P3K.92}.

On \((x,y)^t=P^{-1}\epsilon_2\), the three basis operations
act by
\[
 (x,y)\longmapsto(y,x),\qquad
 (x,y)\longmapsto(y,-x-y),\qquad
 (x,y)\longmapsto(-x,-y).
\]
The first and third are self-inverse; the inverse of the
second is \((x,y)\mapsto(-x-y,x)\).
Expanding \(x^2+xy+y^2\) proves its invariance under
each map. Hence \(S\) depends on the resulting marked fan.

The full fan construction in the cited theorems chooses
either
\[
 T_j=\begin{pmatrix}1&0\\j&1\end{pmatrix},
 \qquad j\in\mathbb Z,
\]
or the unique positively oriented representative
\begin{equation}\label{iv:eq:K93:IC3}
 P=\begin{pmatrix}u&-r\\s&z\end{pmatrix},
 \qquad r,u>0,\qquad uz+rs=1 .
\end{equation}
Indeed, after a column swap for negative determinant, the
six origin cones have boundary rays
\(\pm\mathbf v,\pm\mathbf w,\pm(\mathbf v-\mathbf w)\).
The primitive physical vector \(\epsilon_2\) lies on one
of their rays or inside one cone. Its adjacent positively
oriented triangle in the first case has basis \(T_j\).
In the second case its ordered boundary basis is given in
\cref{iv:eq:K93:IC3}, and
\(P^{-1}\epsilon_2=(r,u)^t\).
The triangle maps above give the corresponding family
isomorphism and its inverse.

Write
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
Multiplication on the right by \(Q_0^{-1}\) for \(r\geq u\),
or by \(Q_1^{-1}\) for \(u>r\), subtracts the smaller
positive entry from the larger. The sum decreases, and
\(\gcd(r,u)=1\) follows from \(uz+rs=1\).
Equality is therefore \(r=u=1\); its next matrix is a
unique \(T_j\). Reversing these operations gives the finite
word from that seed. Its first forward step is \(Q_0\),
and every target has nonzero weights \((r,u,-r-u)\).

For the reflection put \(J=\operatorname{diag}(-1,1)\).
The source-family arrow from the \(\rho\)-branch to the
\(-\rho\)-branch is
\[
 \mathcal R_\rho:(Z,V,q)\longmapsto(Q/Z,V,q),
 \qquad P_G\longmapsto P_G^{-1}.
\]
It is self-inverse. Its line map is the theta identity
\[
 \frac{\Theta_Q(QP_G/Z)}{\Theta_Q(Q/Z)}
       =\frac{\Theta_Q(Z/P_G)}{\Theta_Q(Z)},
\]
with both degree-two Cartier coefficients transported
from the same source function.
On a full character it is
\[
 Z^\alpha V^\beta q^\gamma
    \longmapsto
       \kappa^\alpha Z^{-\alpha}V^\beta q^{\gamma+\alpha},
 \qquad Q=q\kappa .
\]
This is the integral height map
\((X,Y,h)\mapsto(-X+h,Y,h)\), with its reciprocal inverse.
For the full periods
\[
 H(Z,V)=(QZ,\alpha_H V),\qquad
 B(Z,V)=(gZ,q\eta V),
\]
the target coefficients are
\((Q,\alpha_H^{-1},g^{-1},\eta)\), so
\(\mathcal R_\rho H=H_{\rm target}^{-1}\mathcal R_\rho\)
and \(\mathcal R_\rho B=B_{\rm target}\mathcal R_\rho\).
The source, root, norm and ordinary-to-cap arrows are
transported by these same maps, as in
\cref{iv:eq:K92:IFan10,iv:eq:K92:IFan11}.
The complex source differential and unchanged physical
line carry the specified orientations.

For a nonvertical canonical \(P\), compose this reflection
with the identical-fan column swap. Its basis is
\[
 P^*=JPE=\begin{pmatrix}r&-u\\z&s\end{pmatrix},
 \qquad (P^*)^{-1}\epsilon_2=(u,r)^t.
\]
The inverse uses the same two arrows in reverse order.
Thus the reflected source-zero term in
\cref{iv:eq:K92:IFan2} is \(Z_a(P^*)\).
Matrix multiplication gives
\begin{equation}\label{iv:eq:K93:IC4}
 (PQ_0)^*=P^*Q_1,\qquad (PQ_1)^*=P^*Q_0 ,
\end{equation}
and for the first forward target,
\begin{equation}\label{iv:eq:K93:IC5}
 (T_jQ_0)^*=T_{1-j}Q_0 .
\end{equation}
These identities also identify their full coefficient
substitutions, because each composite uses the displayed
integer exponents and their inverse. Both reflected
computations start with \(Q_0\) and then interchange the
two generators.

\item \emph{The complete paired prism system.}\label{iv:proof:K93:prisms}
The source-zero and selected-cusp algorithms of
\cref{night:P3K.90,night:P3K.71} give integral symmetric
variation matrices \(V_Z,V_C\) and derivative vectors
\(\delta_Z,\delta_C\) in their three-curve ordinary
product markings.
For the fixed scalar put
\[
 \begin{gathered}
 b=3-a,\qquad
 W=\begin{pmatrix}1&b\\-a&-2\end{pmatrix},\\
 B_Z=2P^{-1}WP,\qquad \tau_Z=-1,\\
 B_C=-6P^{-1}\epsilon_1\epsilon_1^tP,\qquad \tau_C=-3 .
 \end{gathered}
\]
The factor two in \(B_Z\) is the parameter pullback
\(e^{2\pi i\theta}\mapsto e^{4\pi i\theta}\), with the
same pulled-back line, connection, ordinary products and
source/cap endpoint maps.
The complete constructions and their native product
comparisons are given in step \ref{iv:proof:K92:algorithm}
of \cref{night:P3K.92}.

Let \(M=\bigoplus_{i=0}^2\mathbb Z e_i\) be the index
lattice for the three marked curves; matrix entries in
\(B\) use indices \(1,2\).
Write \(e_i^*\) for the dual basis of \(M^*\).
The basis map \(e_i\mapsto e_i^*\), with inverse
\(e_i^*\mapsto e_i\), gives the coordinate convention
for representing a bilinear form by its matrix.
For either pair \((B,\tau)\), write
\begin{equation}\label{iv:eq:K93:IC6}
 \begin{gathered}
 \ell=(B_{22}-B_{21},B_{11}-B_{12},B_{22}),\\
 w=(r,u,-r-u),\qquad d=(-r-2u,-2r-u,r-u),\\
 I_i=\tau w_i+d_i(\ell_i-\tau),\qquad
 J_i=\tau w_i-d_i(\ell_i-\tau).
 \end{gathered}
\end{equation}
The integral bilinear form \(V\) on \(M\), and the
covector with components \(\delta_i\), satisfy
\begin{equation}\label{iv:eq:K93:IC7}
 V(w_i e_i-w_0e_0)=I_i e_i^*-I_0e_0^*,\qquad
 w_i\delta_i-w_0\delta_0=J_i-J_0,\qquad i=1,2 .
\end{equation}
Subtracting these equations gives the same identities
for every ordered pair of indices.

Use the basis isomorphism
\[
 K e_0=e_1,\qquad K e_1=e_0,\qquad K e_2=e_2,
 \qquad K^{-1}=K=K^t .
\]
Its pullback of the reflected bilinear form is
\(K^tV_Z(P^*)K\); its pullback of the covector is
\(K^t\delta_Z(P^*)\).
Define
\begin{equation}\label{iv:eq:K93:IC8}
 \mathcal V=V_Z(P)+K V_Z(P^*)K+2V_C(P),\qquad
 \mathcal D=\delta_Z(P)+K\delta_Z(P^*)+2\delta_C(P).
\end{equation}
Equivalently, the map
\[
 \iota:M\longrightarrow M\oplus M\oplus M\oplus M,
 \qquad v\longmapsto(v,Kv,v,v)
\]
pulls back the direct sum of the four displayed forms
and covectors to \((\mathcal V,\mathcal D)\).
Projection to the first factor is the inverse on
\(\operatorname{im}\iota\).
Thus every entry in these sums has a specified integral
module map.

The winding matrices obey
\begin{equation}\label{iv:eq:K93:IC9}
 \begin{aligned}
 B_Z+E B_Z(P^*)E+2B_C
 &=2P^{-1}(W+JWJ)P
                 -12P^{-1}\epsilon_1\epsilon_1^tP\\
 &=-8\operatorname{Id}.
 \end{aligned}
\end{equation}
The trace parameters add to
\(-1-1+2(-3)=-8\).
We check all three reflected indices.
Put \(\widetilde B=E B_Z(P^*)E\).
After applying \(K\), the reflected weight vector is \(w\);
the reflected normal vector is \((d_0,d_1,-d_2)\).
The first two entries of \(K\ell(P^*)\) are
\(\ell_0(\widetilde B),\ell_1(\widetilde B)\).
For the last one,
\[
 \ell_2(P^*)-\tau_Z
            =-\bigl(\ell_2(\widetilde B)-\tau_Z\bigr),
\]
because \(\operatorname{tr}B_Z(P^*)=-2=2\tau_Z\).
The two sign changes cancel in both products in
\cref{iv:eq:K93:IC6}.
The all-pairs form of \cref{iv:eq:K93:IC7} consequently
transports under \(K\), including the change of reference
index from zero to one.
Linearity in \((B,\tau)\) and
\cref{iv:eq:K93:IC9} now give the full paired right sides
\begin{equation}\label{iv:eq:K93:IC10}
 \mathcal I_i=\mathcal J_i=-8w_i,\qquad i=0,1,2 .
\end{equation}

For nonzero weights the complete symmetric solution is
\begin{equation}\label{iv:eq:K93:IC11}
 \mathcal V_{ij}=-8\delta_{ij}
                    +\frac{\mathfrak c}{w_iw_j},
 \qquad
 \mathcal D_i=-8+\frac{\mathfrak e}{w_i}.
\end{equation}
For this calculation use
\(M_{\mathbb Q}=M\otimes_{\mathbb Z}\mathbb Q\),
with inclusion \(v\mapsto v\otimes1\).
For \(v_1,v_2\in M\), extend the form and covector by
\[
 \begin{aligned}
 \mathcal V_{\mathbb Q}(v_1\otimes\xi,v_2\otimes\zeta)
     &=\xi\zeta\,\mathcal V(v_1,v_2),\\
 \mathcal D_{\mathbb Q}(v_1\otimes\xi)
     &=\xi\,\mathcal D(v_1),\qquad \xi,\zeta\in\mathbb Q.
 \end{aligned}
\]
Restriction along the inclusion recovers the original
integral form and covector. Extend each \(e_i^*\)
by the same rule and put
\(\chi=\sum_i e_i^*/w_i\in M_{\mathbb Q}^*\).
The kernel has the explicit parametrization
\[
 \begin{aligned}
 \Psi:\mathbb Q^2&\longrightarrow\ker\chi,\\
 (\xi,\zeta)&\longmapsto
   \xi(w_1e_1-w_0e_0)+\zeta(w_2e_2-w_0e_0),\\
 \Psi^{-1}\Bigl(\sum_i x_i e_i\Bigr)
     &=(x_1/w_1,x_2/w_2).
 \end{aligned}
\]
Indeed \(\chi\Psi=0\), and \(\chi(x)=0\) gives
\(x_0=-w_0(x_1/w_1+x_2/w_2)\), proving both inverse
compositions. We compute the symmetric difference on
this rational plane.
A symmetric difference annihilating that plane is a
multiple of the outer square of that covector.
The derivative differences have \(w_i\delta_i\)
constant. This proves the displayed solution and its
uniqueness after one selected diagonal and one selected
derivative are prescribed.

\item \emph{The common first-step seed.}\label{iv:proof:K93:seed}
Put
\[
 P_b(j)=2b\binom{j+1}{3}+(3-b)\binom{j+1}{2},
 \qquad \mu_0=2-a,\qquad N_j=6P_b(j).
\]
The full vertical seeds in
\cref{night:P3K.89,night:P3K.90,night:P3K.71} have
selected entries
\[
 \begin{gathered}
 c_Z(j)=-2-2\mu_0-2N_j,\qquad
 e_Z(j)=-2-2\mu_0+2N_j,\\
 c_C(j)=18j(j-1),\qquad
 e_C(j)=-12-18j(j-1).
 \end{gathered}
\]
Here \(c=V_{00}\) and \(e=\delta_0\) before the common
first \(Q_0\) step.

On the native common link \(S^2\times S^3\), write
\(\upsilon\in S^2\subset\operatorname{Im}\mathbb H\)
and \(q_H\in S^3\subset\mathbb H\).
The link map and its inverse are
\[
 (\upsilon,q_H)\longmapsto(q_H^{-1}\upsilon q_H,q_H),
 \qquad
 (\upsilon,q_H)\longmapsto(q_H\upsilon q_H^{-1},q_H).
\]
Quaternion conjugation preserves the imaginary unit
sphere, and composing these two arrows cancels both
adjacent factors \(q_Hq_H^{-1}\).
Write the native sphere coordinate as
\([A_{\rm nat}]\in\mathbb Z/28\), using the oriented clutch
map \([n]\mapsto[\Sigma_n]\) and its inverse \(28\mu\).
With the complex normal reset, the action on
\(\mathbb Z^2\oplus\mathbb Z/28\) is
\[
 T_{\rm nat}(\mu_{\rm nat},r_{\rm nat},[A_{\rm nat}])
  =(\mu_{\rm nat}+2r_{\rm nat},-r_{\rm nat},
                                [A_{\rm nat}+r_{\rm nat}]).
\]
The prescribed integer path representatives are carried
by the lift on \(\mathbb Z^3\)
\[
 \widetilde T(\mu,r,A)=(\mu+2r,-r,A+r).
\]
The projection
\[
 \pi(\mu,r,A)=(\mu,r,[A]),\qquad
 \ker\pi=28\mathbb Z(0,0,1),
\]
obeys \(\pi\widetilde T=T_{\rm nat}\pi\).
Its induced quotient isomorphism has inverse
\((\mu,r,[A])\mapsto[(\mu,r,A)]\); changing \(A\) by
\(28k\) changes this triple by an element of \(\ker\pi\).
The lift fixes \((0,0,28)\), so it preserves that kernel.
Both displayed updates are self-inverse:
their second applications give
\(\mu+2r+2(-r)=\mu\), \(-(-r)=r\), and \(A+r-r=A\).
Thus the native class and its chosen integer path lift
are related by this exact commuting quotient square. The ordinary cylinder at the source and
target gives the selected-entry map
\[
 (c,e)\longmapsto(c,2c-e),
\]
also self-inverse.
The source-zero parameter double and its product-frame
comparison give \(r_{\rm nat}=(e-c)/4\).
The selected-cusp product gives \(r_{\rm nat}=(e-c)/2\).
These are the integral native coordinates of the full
constructions in the cited algorithms.
Their cap and physical-line maps identify the last
coordinate with the oriented class increment.

For both selected generators the other-ruling charts are
\[
 (n_0/n_1,zn_1,n_1),\qquad
 (n_1/n_0,zn_0,n_0),\qquad q=zn_0n_1 .
\]
On the first overlap, the inverse in coordinates
\((A,B,C)\) is \((z,n_0,n_1)=(B/C,AC,C)\);
the second has the inverse obtained by exchanging
\(n_0,n_1\).
The proper graph projections retain their exceptional
projective lines.
For \(Q_1\), the normal interchange is
\[
 S_t=\frac12
 \begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad S_t^{-1}=S_{-t}.
\]
Its constant eigenspaces have eigenvalues
\(1,e^{\pi it}\). It preserves the real complex orientation
and commutes with the scalar normal transition.
The period substitution of step \ref{iv:proof:K93:fans}
and its inverse carry the full source, line, root and
endpoint coefficients through these charts.
The transported link metric and positive radial maps,
with reciprocal inverse, give the same protected normal
comparison on the two sides.
Thus the selected-entry and native-coordinate maps above
apply to each of the three algorithms and both generators.

Polynomial expansion gives
\(P_b(j)+P_b(1-j)=3j(j-1)+a\).
Using \cref{iv:eq:K93:IC5}, the combined entries after the
first step are therefore
\begin{equation}\label{iv:eq:K93:IC12}
 \begin{aligned}
 \mathcal V_{22}
  &=c_Z(j)+c_Z(1-j)+2c_C(j)=-4(2a+3),\\
 \mathcal D_2
  &=(2c_Z-e_Z)(j)+(2c_Z-e_Z)(1-j)
                   +2(2c_C-e_C)(j)=-4(8a-3).
 \end{aligned}
\end{equation}
The target weights are \((1,1,-2)\).
The unique full solution in \cref{iv:eq:K93:IC11} is
\begin{equation}\label{iv:eq:K93:IC13}
 \begin{gathered}
 \mathcal V=
 \begin{pmatrix}
 -8(4a+3)&-16(2a+1)&8(2a+1)\\
 -16(2a+1)&-8(4a+3)&8(2a+1)\\
 8(2a+1)&8(2a+1)&-4(2a+3)
 \end{pmatrix},\\
 \mathcal D=
 \begin{pmatrix}16(4a-3)\\16(4a-3)\\-4(8a-3)\end{pmatrix}.
 \end{gathered}
\end{equation}
These are all entries of the three combined target
systems, and are independent of \(j\).

The vertical infinity class is \(1-a\) by
\cref{iv:eq:K92:IFan3}.
The sum of the three finite native increments at the
first step is
\[
 N_j+N_{1-j}+\frac{e_C(j)-c_C(j)}2=6(a-1).
\]
The minus signs in \cref{iv:eq:K92:IFan2} therefore give
the infinity integer \(7(1-a)\) at this target.
The two initial values agree with
\(f_a(1)=1-a\) and \(f_a(3)=7(1-a)\).

\item \emph{Both generator recurrences and the full induction.}\label{iv:proof:K93:induction}
For \(r,u>0\), set
\[
 \Delta=ru(r+u),\qquad S=r^2+ru+u^2,
\]
and define
\begin{equation}\label{iv:eq:K93:IC14}
 \mathfrak c=-4(2a+1)\Delta^2,\qquad
 \mathfrak e=4\Delta\bigl((2a+1)S+2a-8\bigr).
\end{equation}
At \((r,u)=(1,1)\), substitution in
\cref{iv:eq:K93:IC11} gives exactly
\cref{iv:eq:K93:IC13}.
Moreover
\[
 \frac{\Delta}{w_0}=u(r+u),\qquad
 \frac{\Delta}{w_1}=r(r+u),\qquad
 \frac{\Delta}{w_2}=-ru .
\]
Thus every entry of the proposed combined matrix and
derivative is an integer polynomial in \(r,u,a\).

The forward steps have the following exact data:
\[
 \begin{array}{c|c|c|c}
 i&(r',u')&w_i&w'_2\\ \hline
 0&(r+u,u)&r&-r-2u\\
 1&(r,r+u)&u&-2r-u .
 \end{array}
\]
Both give
\begin{equation}\label{iv:eq:K93:IC15}
 S'=S+\frac{2\Delta}{w_i},\qquad
 \frac{\Delta'}{w'_2}=-\frac{\Delta}{w_i}.
\end{equation}
For example the first differences are
\((r+u)^2+(r+u)u+u^2-S=2u(r+u)\) and
\(\Delta'/w'_2=-u(r+u)\); the second follows by
interchanging \(r,u\).
The reflection identities in \cref{iv:eq:K93:IC4} select
the opposite source-zero generator. The index map \(K\)
fixes the target index two, so the three selected resets
give
\begin{equation}\label{iv:eq:K93:IC16}
 \mathcal V'_{22}=\mathcal V_{ii},\qquad
 \mathcal D'_2=2\mathcal V_{ii}-\mathcal D_i .
\end{equation}
Their full target prism right sides are again those in
\cref{iv:eq:K93:IC10}.

Substitute \cref{iv:eq:K93:IC14,iv:eq:K93:IC15} into
the proposed target solution. Its selected variation is
\[
 -8-4(2a+1)\frac{\Delta'^2}{(w'_2)^2}
   =-8-4(2a+1)\frac{\Delta^2}{w_i^2}
   =\mathcal V_{ii}.
\]
Its selected derivative is
\[
 -8-\frac{4\Delta}{w_i}
 \left((2a+1)\left(S+\frac{2\Delta}{w_i}\right)+2a-8\right)
       =2\mathcal V_{ii}-\mathcal D_i .
\]
Uniqueness in step \ref{iv:proof:K93:prisms} identifies
the entire target matrix and derivative with these
expressions. This proves \cref{iv:eq:K93:IC14} along
every finite word, for both generators.

Write \((c_Z,e_Z)\), \((c_{Z^*},e_{Z^*})\) and
\((c_C,e_C)\) for the selected old entries in the three
algorithms at one step.
The oriented clutch composition proved in
step \ref{iv:proof:K92:loop} of \cref{night:P3K.92}
gives the change of its infinity class as the negative
sum of their integral native increments.
Before reducing modulo \(28\), that integer is
\begin{equation}\label{iv:eq:K93:IC17}
 \begin{aligned}
 \Delta I_a
  &=-\frac{(e_Z-c_Z)+(e_{Z^*}-c_{Z^*})
                                      +2(e_C-c_C)}4\\
  &=-\frac{\mathcal D_i-\mathcal V_{ii}}4\\
  &=-\frac{(2a+1)\Delta^2}{w_i^2}
     -\frac{\Delta\bigl((2a+1)S+2a-8\bigr)}{w_i}.
 \end{aligned}
\end{equation}
Its last expression is an integer by the displayed
values of \(\Delta/w_i\). The first expression is
the sum of the native integers proved in step
\ref{iv:proof:K93:seed}.
Reduction uses the oriented clutch map
\(\mathbb Z\to\Theta_7,\ n\mapsto[\Sigma_n]\),
with \(\mu(\Sigma_n)=n/28\); the inverse on the
quotient is \(28\mu\) modulo \(28\), with the
orientations fixed in \cref{night:P3K.92}.

Expanding \(f_a\) and using \cref{iv:eq:K93:IC15}
now gives the identity
\begin{equation}\label{iv:eq:K93:IC18}
 \Delta I_a=f_a(S')-f_a(S).
\end{equation}
Indeed, putting \(q_i=\Delta/w_i\), both sides are
\[
 -(2a+1)q_i^2
       -q_i\bigl((2a+1)S+2a-8\bigr).
\]
The full initial arrays and the two class seeds were
proved in step \ref{iv:proof:K93:seed}.
Finite-word induction therefore proves
\cref{iv:eq:K93:IC1} for every canonical nonvertical
fan, and the vertical case has \(S=1\).
The isomorphisms of step \ref{iv:proof:K93:fans}
carry this conclusion back to every unimodular input,
including negative determinants.
The input algorithms carry both norm signs, all cap
orders and prescribed line/root characters throughout;
their fixed-scalar entries used here have exactly the
original range stated in the theorem.

\item \emph{The complete images and their fan representatives.}\label{iv:proof:K93:images}
The vector \((x,y)^t=P^{-1}\epsilon_2\) is primitive:
an integer dividing both coordinates would divide both
coordinates of \(P(x,y)^t=\epsilon_2\).
Its parity is therefore one of \((1,0),(0,1),(1,1)\);
each has \(x^2+xy+y^2=1\) modulo \(2\).
Writing \(S=2t+1\), \cref{iv:eq:K93:IC1} becomes
\begin{equation}\label{iv:eq:K93:IC19}
 f_1(S)=-3t(t-1),\qquad f_2(S)=-5t^2-t-1 .
\end{equation}
This also proves the asserted integrality.
Evaluation on the complete residue classes modulo \(7\)
and modulo \(4\) gives
\[
 \begin{array}{c|c|c}
 &\bmod 7&\bmod 4\\ \hline
 f_1&\{0,1,3,6\}&\{0,2\}\\
 f_2&\{0,2,5,6\}&\{1,3\}.
 \end{array}
\]
The Chinese remainder map
\[
 \mathbb Z/28\longrightarrow\mathbb Z/4\times\mathbb Z/7,
 \qquad [z]_{28}\longmapsto([z]_4,[z]_7)
\]
has inverse \(([c]_4,[d]_7)\mapsto[21c+8d]_{28}\).
It gives exactly the two eight-element upper sets in
\cref{iv:eq:K93:IC2}.
The complete period calculation is
\[
 f_1(2(t+28)+1)-f_1(2t+1)=-28(6t+81),
\]
\[
 f_2(2(t+28)+1)-f_2(2t+1)=-28(10t+141).
\]
Thus these residue computations cover every integer
\(t\) arising from a unimodular fan.

Each upper-set entry is realized by the following
primitive fan. The notation \([u,-r;s,z]\) denotes
the full matrix with those two rows.
\begin{equation}\label{iv:eq:K93:IC20}
 \begin{array}{c|r|c|r|c}
 a&I_a(P)\pmod{28}&(r,u)&S&P=[u,-r;s,z]\\ \hline
 1&0 &(0,1)&1   &[1,0;0,1]\\
 1&6 &(3,4)&37  &[4,-3;-1,1]\\
 1&8 &(2,3)&19  &[3,-2;-1,1]\\
 1&10&(1,2)&7   &[2,-1;1,0]\\
 1&14&(1,5)&31  &[5,-1;1,0]\\
 1&20&(7,10)&219&[10,-7;3,-2]\\
 1&22&(1,3)&13  &[3,-1;1,0]\\
 1&24&(3,5)&49  &[5,-3;2,-1]\\ \hline
 2&5 &(2,3)&19  &[3,-2;-1,1]\\
 2&7 &(1,2)&7   &[2,-1;1,0]\\
 2&9 &(1,3)&13  &[3,-1;1,0]\\
 2&13&(3,4)&37  &[4,-3;-1,1]\\
 2&19&(2,9)&103 &[9,-2;-4,1]\\
 2&21&(1,1)&3   &[1,-1;1,0]\\
 2&23&(2,5)&39  &[5,-2;-2,1]\\
 2&27&(0,1)&1   &[1,0;0,1].
 \end{array}
\end{equation}
Every displayed determinant is \(uz+rs=1\), and its
inverse sends \(\epsilon_2\) to \((r,u)^t\).
The corresponding source, line, cap and endpoint
families are supplied by \cref{night:P3K.92}.
Substitution in \cref{iv:eq:K93:IC19} gives all the
listed residues. The two upper sets are therefore
the complete images.
\end{enumerate}
\end{proof}

\subsection{The unselected collision and its quadratic cap}\label{iv:sec:k94-remainder}

\begin{theorem}[The unselected collision with a quadratic cap]\hypertarget{tag-02W8}{}\label{night:P3K.94}
\StatementRecord{night:P3K.94}{proved}{02W8}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}}
Let \(\Delta_r\) be a sufficiently small disc about zero, and take
\[
 y^2=x^3+r x^2+t x+t^2,\qquad G=(0,t),\qquad
 M_6=\mathcal O(6G-O).
\]
Choose the analytic branch \(\rho^2=1-3r\), \(\rho(0)=-1\), and
select the whole \(I_1\) fibre at
\[
 t_c(r)=\frac{1-3\rho(r)^2+2\rho(r)^3}{27}.
\]
The suspension is \(B_\lambda=\lambda B_{\rm sel}\), where
\(B_{\rm sel}=(t-t_c)B_6/t^3\) is the Cartier map in
\eqref{iv:eq:K94:EU2} and \(\lambda\) is fixed, nonzero and
sufficiently small. At infinity take the reduced quadratic
\(IV^*\) cap, either primitive norm \(n=\pm1\), any prescribed
character \((-1)^d\), and the entire reference annular map.
The two colliding fibres have their ordinary fillings.
For every prescribed lattice-basis fan at the selected cusp,
these source, line, root, cap and toric maps form a smooth
proper oriented sphere family over \(\Delta_r\), with identity
parameter closing. Its positive boundary return is
\(0\in\Theta_7\).
The coordinate change
\[
 D_w=w^2-3,\qquad r=\frac{3-2w^2}{D_w^2}
\]
transports this conclusion to each point \(w^2=3/2\), with the
same suspension scalar and the transported fan.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The simultaneous source and its translations.}\label{iv:proof:K94:source}
Set \(U=y-t-x/2,V=y+t+x/2\). Exactly
\[
 UV=x^2(x+r-1/4),\quad t=(V-U-x)/2,\quad y=(U+V)/2.
\]
On the bidisc at \(r=0\) the factor is a unit. Choose
\(c_s=\sqrt{x+r-1/4}\) and \(X=xc_s\). This is a parameter-preserving
analytic isomorphism to \(UV=X^2\); \(x\) is its analytic inverse
\(x(X,r)\), and \(t\) is the displayed base function. The
two minimal-resolution charts are \(X=Uz,V=Uz^2\) and
\(X=Vw,U=Vw^2\), with \(z=1/w\). On their overlap
\[
 (U,z)\longmapsto(V=Uz^2,w=z^{-1}),\qquad
 (V,w)\longmapsto(U=Vw^2,z=w^{-1}).
\]
The function \(x(X,r)\) is the unique small solution of
\(X=x\sqrt{x+r-1/4}\); its derivative in \(x\) at the
origin is nonzero. These maps and the displayed formulas for
\(t,y\) give the resolution over the entire \(r\)-disc.

Translation by \(G\) has slope \(\kappa=(y-t)/x\),
\(x'=\kappa^2-r-x\), \(y'=-t-\kappa x'\).
In the \(x\)-blowup chart \(y=xv,\ t=xu\), set \(\kappa=v-u\). Then
\[
 x=\kappa^2-r+(2\kappa-1)u,\quad
 u'=x/(1-2\kappa),\quad \kappa'=-\kappa-2u',\quad
 x'=u(1-2\kappa).
\]
The inverse source involution in this chart is
\(\iota(u,\kappa)=(u,-\kappa-2u)\); it represents \(y\mapsto-y\),
fixes \(x,t,r\), and satisfies \(\iota^2=1\).
Translation by \(-G\) is \(\iota\,t_G\,\iota\).
Near the \(III\) component intersection \(1-2\kappa\) is a unit.
At \(r=0\) write \(C=\{u=0\}\) for the strict component and
\(E=\{x=0\}\) for the exceptional component. Their maps are
\(\kappa_C\mapsto-\kappa_C/(1-2\kappa_C)\) into \(E\) and
\(\kappa_E\mapsto-\kappa_E\) into \(C\); both first derivatives
are \(-1\). At \(\kappa=1/2\), \(x=1/4-r\) is a unit and the target
\(t\)-chart is instead
\[
 x'/t=(1-2\kappa)/x,\qquad y'/t=-1-\kappa(1-2\kappa)/x.
\]
This is the strict \(-G\) chart and has no pole.

On the source \(t\)-chart \(x=ta,\ y=tb\), the equation is
\(b^2=ta^3+ra^2+a+1\). Near \(G\), use
\(\kappa=(ta^2+ra+1)/(b+1)\), which follows by cancelling
the factor \(a\) in \((b-1)(b+1)\). The output \(x',y'\) above is
ordinary and regular, with \(x'(G)=1/4-r\) at \(t=0\). Near \(-G\) put
\(N=(b-1)^2-ra^2-ta^3\); then
\[
 x'=N/a^2,\quad y'=-[ta^3+(b-1)N]/a^3,
 \quad \tau'=-x'/y'=aN/[ta^3+(b-1)N].
\]
The last denominator is a unit at \(a=0,\ b=-1\), so this is the
\(O\)-chart. At source \(O\) use \(\tau=-x/y\), \(p=1/x=\tau^2v\)
with \(v\) an analytic unit satisfying
\(v=1+r\tau^2v+t\tau^4v^2+t^2\tau^6v^3\). Its target
\(t\)-chart has
\[
 a'=p(1+2/\tau+2tp),\qquad
 b'=-1+(1/\tau+tp)a',
\]
which extends with \((a',b')=(0,1)\). These charts cover the central
fibre; the inverse is the same construction for \(-G\), or conjugation
by \(y\mapsto-y\). The two maps compose to the identity on a dense open
set and hence everywhere. Thus the translation extends as
a holomorphic source automorphism through \(r=0\), fixing \(t,r\).
We write \(T=t_{-G}\) for its inverse.

For the line, \(M_6\) is the section divisor \((6G)-(O)\). At \(III\), \(2G\)
lies on the identity component at \((1/4,-1/8)\); its additive coordinate
\(-x/y\) is \(2\), so that of \(6G\) is \(6\). Thus \(6G\) and \(O\) remain
distinct smooth points there, on the same component, and \(M_6\) has
degree zero on each component. On the conductor of the two tangent
components a degree-zero line has gluing jet \(1+c_{\rm jet}\kappa\) modulo
\(\kappa^2\). Translation swaps the components, inverting this jet,
and its derivative is \(-1\) on both branches. Their pullback transition is
\[
 (1+c_{\rm jet}(-\kappa))^{-1}=1+c_{\rm jet}\kappa
                     \pmod {\kappa^2}.
\]
The identity on the two component frames therefore gives
\(T^*M_6\cong M_6\) on this fibre, with the identity frame map
as its inverse. This proves that the central Hom line is trivial.
On smooth, \(I_1\) and \(I_2\) fibres the same Hom line is trivial by the
group translation. Proper direct-image evaluation therefore
gives the invertible relative line lift on this whole bidisc;
rigidification at a fixed ordinary source section fixes its base
unit. The comparison with the suspension multiplier is computed
below, including that unit and its parameter order.

\item \emph{The line and reference data.}\label{iv:proof:K94:datum}
Choose a nonzero reference value \(r_*\in\Delta_r\) and write
\begin{equation}\label{iv:eq:K94:EU1}
 t_c(r)=\frac{1-3\rho(r)^2+2\rho(r)^3}{27},\qquad
 q=t-t_c(r),\qquad s=\tfrac14-r.
\end{equation}
The source is the simultaneous minimal regular model just
constructed, with its map to the \((t,r)\)-bidisc. Its line
is the point-divisor line \(M_6=\mathcal O((6G)-(O))\), and
its suspension source map is \(T=t_{-G}\). The cap data are
its quadratic reduced root, the sign \(n=\pm1\), the character
\((-1)^d\), and the given ordinary-to-cap isomorphism at
\(r_*\). We transport the complete annular map, including its
integral periods and suspension-deck integers, over \(\Delta_r\).
All branch values below are chosen to match this reference.

\item \emph{The Cartier multiplier through the collision.}\label{iv:proof:K94:divisor}
Write \(D_j=(jG)-(O)\). In the Weierstrass rational frames let
\(f_{2,G}\) be the tangent-over-vertical Miller function, and construct
\(f_{3,G}\), then \(f_{6,G}=f_{3,G}^2f_{2,3G}\), by their chord
and tangent functions. The convention is
\[
 \operatorname{div}_{\rm generic}(f_{j,G})=jD_1-D_j,
 \qquad r_6=f_{6,G}^{-1}:M_6\longrightarrow M_1^{\otimes6}.
\]
In a divisor chart multiplication by \(f_{6,G}^{-1}\) is the
rational map \(r_6\); multiplication by \(f_{6,G}\) is its
rational inverse. Their horizontal zero and pole divisors cancel
the differences of the corresponding Cartier frames. Their
vertical orders enter the composite calculation below. Write
\[
 x_3=\frac{2t(2t+s)}{s^2},\qquad
 y_3=-t-\lambda_3x_3,\qquad \lambda_3=-\frac{2t}{s}-\frac12,
\]
\[
 \mu_3=\frac{3x_3^2+2rx_3+t}{2y_3},\qquad
 x_6=\mu_3^2-r-2x_3,\qquad
 f_{2,3G}(p)=\frac{y-y_3-\mu_3(x-x_3)}{x-x_6}.
\]
These are rational functions on the total source, used with their
source and target Cartier frames. With
\(U=y-t-x/2\), the rational functions and transported lift are
\begin{equation}\label{iv:eq:K94:EU2}
 f_{2,G}=\frac{U}{x-s},\qquad
 B_6(p)=f_{2,G}(p)^6\frac{f_{6,G}(Tp)}{f_{6,G}(p)},\qquad
 B_{\rm sel}(p)=\frac{q}{t^3}B_6(p).
\end{equation}
Thus \(B_{\rm sel}:M_{6,p}\to M_{6,Tp}\) is a rational line map.
In terms of the tensor-power lift \(B_1(p)=f_{2,G}(p)\), this is
\[
 B_6=(r_6|_{Tp})^{-1}\,B_1^{\otimes6}\,(r_6|_p).
\]
Its inverse over \(q\ne0\) is the reverse composition at
\(T^{-1}p\), with the factor \(t^3/q\). Thus the denominator
\(t^3\) belongs to the line map itself.

For \(r\ne0\), use \(w=y/x+1/2\) on the identity component
of the \(I_2\) fibre. The inverse parameterization is
\(x=x_0=s+w^2-w\), \(y=x_0(w-1/2)\).
The inverse-translation chart gives
\begin{equation}\label{iv:eq:K94:EU3}
 \frac{B_6}{t^3}\bigg|_{t=0}
       =\frac{8((1-s)w-s)}{s^3}
\end{equation}
at its generic point, in the rational source/target frames away from
their horizontal divisors. Here are the factors establishing it.
Put \(\lambda_3=-2t/s-1/2\),
\(L_\pm=y\mp t\mp\lambda_3x\), and
\(x_3=2t(2t+s)/s^2\). The source equation gives
\[
 L_+L_-=x(x-s)(x-x_3),\qquad
 f_3=\frac{UL_+}{(x-s)(x-x_3)}
     =\frac{s xU}{sV-(s+2t)x}.
\]
The inverse translation has
\(x(Tp)/t\to2w/x_0\), \(y(Tp)/t\to(s-w^2)/x_0\).
The tangent of \(3G\) has limiting slope
\((1-3s)/(2(1-s))\) and \(x(6G)\to s^3/(1-s)^2\).
Direct substitution therefore gives
\[
\begin{aligned}
 f_2(p)&\to x_0/w,& f_3(p)&\to x_0,\\
 f_3(Tp)/t&\to\frac{2w^3}{x_0(w-s)},&
 f_{2,3G}(p)&\to\frac{x_0(1-s)}{(1-s)w-s},\\
 f_{2,3G}(Tp)/t&\to
       \frac{2(1-s)(w-s)^2}{s^3x_0}.
\end{aligned}
\]
Their product in \eqref{iv:eq:K94:EU2} is \eqref{iv:eq:K94:EU3}. The denominators
\(s\) and \(1-s\) are units on the present disc. The line \(M_6\)
has degree zero on both \(I_2\) components. The Hom divisor consequently
has zero component intersections, and the primitive kernel of the
\(I_2\) matrix is the whole fibre. Hence its exact vertical divisor
there is \(3F_0\), on both components.

At a finite irreducible fibre \(F_c\), \(c\ne0\), write the
function \(f_{6,G}=(t-c)^e u\) in its component DVR. The displayed
base-preserving translation fixes \(t-c\), so the ratio in \eqref{iv:eq:K94:EU2} is
\(u(Tp)/u(p)\). Neither \(U\) nor \(x-s\) contains an
entire such fibre. This proves the absence of every other finite
vertical divisor, including a fibre where a horizontal section
meets \(O\). At infinity the line has degree zero on every \(IV^*\)
component and its Hom degree is \(6h(G)=1\). Thus the exact remaining
vertical order is \(-2F_\infty\). Multiplication by \(q/t^3\), whose
divisor is \(F_c-3F_0+2F_\infty\), leaves exactly \(F_c\). This gives the selected simple whole-fibre zero used in
\cref{night:P3F.41}, with its coefficient fixed by \eqref{iv:eq:K94:EU2}.
The root calculation below also computes the order at infinity
directly from the Miller factors.

The same map extends across \(r=0\) without a parameter factor. The
resolved source threefold is smooth by its exact \(A_1\) product
coordinates. The maps \(T\) and \(T^{-1}\) extend by the preceding
addition charts. Hence the relevant Hom sheaf is an invertible sheaf
on that smooth threefold. Outside the curve \(\{r=t=0\}\), \eqref{iv:eq:K94:EU2} is
already invertible, except for its prescribed selected zero. To check
the divisor \(\{r=0\}\), use the section
\[
 \sigma(r)=(x,t,y)=(1,1,\sqrt{3+r}),\qquad \sqrt{3+0}=\sqrt3.
\]
At \(r=0\), every multiple of \(G\) on the smooth fibre
\(t=1\) has rational coordinates, whereas \(\sigma(0)\) has
irrational \(y\)-coordinate. The horizontal divisors of the
Miller functions, and their translates, are supported at those
multiples. Thus this section avoids them; \(t\), \(q\),
\(s\) and \(1-s\) are also nonzero there. Every factor and
its inverse is holomorphic and nonzero along \(\sigma\) on
a smaller disc. Thus no component
of the parameter divisor occurs. The remaining omitted curve has
complex codimension two. In regular local rings a rational section
of an invertible sheaf that has valuation zero at every height-one
prime is a unit. Apply this to \eqref{iv:eq:K94:EU2} and its inverse. This gives the
extending line morphism on the whole collision neighbourhood.
This extension is the rational map \eqref{iv:eq:K94:EU2}, with its given scalar.

For comparison with a given local Hom frame, take the value of
\eqref{iv:eq:K94:EU2} on that same ordinary section. Its ratio to the frame is an
explicit holomorphic unit on \(\Delta_r\); multiplying the frame by
that ratio makes it exactly \eqref{iv:eq:K94:EU2}. Its logarithm on the disc is fixed
by its value at \(r_*\), so this typed comparison introduces no
parameter winding. The component-frame map in the first step gives its restriction
to the central conductor.

\item \emph{The quadratic root and its line norm.}\label{iv:proof:K94:root}
The source coordinates at infinity are
\(q_\infty=1/t,x_0=q_\infty^2x,y_0=q_\infty^3y\). The quadratic
root has \(q_\infty=z^2,x_0=z^2X,y_0=z^3Y\), and hence
\[
 Y^2=X^3+z^2(rX^2+X+1),\quad G'=(0,z),\quad
 D(z,X,Y)=(-z,X,-Y).
\]
With \(c(X,r)=\sqrt{1+X+rX^2}\), put \(U=Y-zc,V=Y+zc\).
Then \(UV=X^3\) and \(z=(V-U)/(2c)\); this is an exact
parameter-preserving \(A_2\) product. Its three resolution charts are
\[
 (\xi,\eta):\quad U=\xi,\ X=\xi\eta,\ V=\xi^2\eta^3,
 \qquad
 (\upsilon,\omega):\quad V=\upsilon,\ X=\upsilon\omega,
 \ U=\upsilon^2\omega^3,
\]
and the middle chart below. The first overlap has
\[
 a=\eta^{-1},\quad b=\xi\eta^2,
 \qquad \xi=a^2b,\quad\eta=a^{-1};
\]
the second has
\[
 b=\omega^{-1},\quad a=\upsilon\omega^2,
 \qquad \upsilon=ab^2,\quad\omega=b^{-1}.
\]
These pairs are inverse monomial maps. Near the common central
component point use the middle chart
\begin{equation}\label{iv:eq:K94:EU4}
 X=ab,\quad U=a^2b,\quad V=ab^2,\quad
 c=\sqrt{1+ab+ra^2b^2},\quad
 z=\frac{ab(b-a)}{2c},\quad Y=\frac{ab(a+b)}2.
\end{equation}
The deck is \((a,b,z)\mapsto(-a,-b,-z)\). Define \(K_{\rm tr},F_{\rm tr},H_{\rm tr}\) and \(c'\) by
\eqref{iv:eq:K94:EU5}. They are analytic units of value one at
the origin. The function \(X'=a(a-b)F_{\rm tr}\) is the target
coordinate, with value zero there.
\begin{equation}\label{iv:eq:K94:EU5}
\begin{aligned}
 K_{\rm tr}&=1+\frac{b(b-a)(1+rab)}{2c(c+1)},\\
 F_{\rm tr}&=1-\frac{ab(1+rab)(K_{\rm tr}+1)}{2c(c+1)}
           -\frac{ra b^2(a-b)}{4c^2},\\
 X'&=a(a-b)F_{\rm tr},\qquad c'=\sqrt{1+X'+rX'^2},\\
 H_{\rm tr}&=K_{\rm tr}+\frac{b(a-b)(1+rX')}{2c(1+c')}.
\end{aligned}
\end{equation}
In particular,
\begin{equation}\label{iv:claim:K94:root-units}
 K_{\rm tr}(0,0)=F_{\rm tr}(0,0)=H_{\rm tr}(0,0)=c'(0,0)=1,
 \qquad X'(0,0)=0,\quad X'=a(a-b)F_{\rm tr}.
\end{equation}
The chord formula for translation by \(G'=(0,z)\) is
\(\kappa=(Y-z)/X=aK_{\rm tr}\),
\(X'=\kappa^2-rz^2-X\), \(Y'=-z-\kappa X'\).
Substitution into the target toric chart gives exactly
\begin{equation}\label{iv:eq:K94:EU6}
 a'=(b-a)F_{\rm tr}/H_{\rm tr},\qquad b'=-aH_{\rm tr}.
\end{equation}
Indeed \(V'=Y'+zc'=-aX'H_{\rm tr}\), so \(b'=V'/X'\) and
\(a'=X'^2/V'\). The involution \(J(a,b)=(-b,-a)\) fixes \(z\) and sends
\(Y\) to \(-Y\). If \(F_{{\rm tr},J}=F_{\rm tr}(-b,-a)\) and
\(H_{{\rm tr},J}=H_{\rm tr}(-b,-a)\), the inverse translation is
\[
 t_{-G'}(a,b)=\left(-bH_{{\rm tr},J},\frac{(a-b)F_{{\rm tr},J}}{H_{{\rm tr},J}}\right)
              =J\,t_{G'}\,J(a,b).
\]
Both compositions are the identity on the dense smooth group
locus and hence in these holomorphic charts. Formula \eqref{iv:eq:K94:EU6} fixes
\(z\), hence the base
\(q_\infty\), and its derivative at the central point is
\(\left(\begin{smallmatrix}-1&1\\-1&0\end{smallmatrix}\right)\),
of determinant one. It carries the three branches cyclically.
The units in \eqref{iv:eq:K94:EU5} are invariant under \((a,b)\mapsto(-a,-b)\), so
this translation commutes with the root deck.

The complement of this chart in the central root fibre is its smooth
N\'eron group locus. There the chord law in the resolved
Weierstrass charts is holomorphic in \((z,r)\). The displayed map and
the analogous inverse, obtained by \(Y\mapsto-Y\), agree with that
law on their overlaps. They therefore construct the complete source
automorphism through the central root, on the entire root tube.

The unique root division section can be constructed by an explicit
identity-component inverse:
\begin{equation}\label{iv:eq:K94:EU7}
             R=2G'-[2]^{-1}(3G'),\qquad 2R=G'.
\end{equation}
The section \(3G'\) lies in the small formal group at the central
fibre. The inverse of \([2]\) there is its convergent formal-group
inverse, with derivative \(1/2\). Translation by that section is
the time map of the invariant vertical vector field on the
resolved root, with its analytic Lie coefficient. That vector field
extends through \eqref{iv:eq:K94:EU4}; it is the derivative of the identity-component
addition law and vanishes at the component intersection. Its small
flow exists uniformly on a compact root tube. Together with the
twice-iterated map \eqref{iv:eq:K94:EU6} it gives translation by \(R\) and its inverse.
The central component of \(R\) is the nonidentity label two. The equality \(2R=4G'-3G'=G'\) proves the division relation.
The inverse time map is the flow with the negative coefficient.
The same uniqueness proves the deck invariance of \eqref{iv:eq:K94:EU7}.

\phantomsection\label{iv:proof:K94:graph}
The section-line comparison also varies holomorphically over
the whole parameter disc. To specify its complete common graph,
blow up the four deck fixed points on the resolved root:
the triple point, the two outer toric-chart origins, and \(O\).
Each has derivative \((-1,-1)\). The deck fixes each exceptional
curve and negates its normal coordinate, so its quotient is smooth.
Each component of the reduced \(IV\) fibre meets two centres
and has strict square \(-4\)
before quotient, and square \(-2\) afterward. The four exceptional
images also have square \(-2\). Pulling back the equation
\(q_\infty=z^2\) gives multiplicities two on those three
components, three on the triple exceptional image, and one on the
three outer images. The generic map
\((z,X,Y)\mapsto(q_\infty,x_0,y_0)=(z^2,z^2X,z^3Y)\)
therefore yields the minimal regular resolution of the original
Weierstrass equation. Denote the root blowup by \(\beta\) and this
quotient/source map by \(\pi\). On the generic smooth fibres the inverse to the resulting
quotient/source map sends \((q_\infty,x_0,y_0)\) to the deck
class of \((z,x_0/z^2,y_0/z^3)\), where \(z^2=q_\infty\).
The two choices of \(z\) give the same deck class. The quotient
is smooth, and its displayed seven curves have the minimal
\(IV^*\) intersection graph. The morphism to the minimal source
resolution has no exceptional \((-1)\)-curve, so it is an
isomorphism; its inverse extends this generic formula. Thus
\(\beta\) and \(\pi\) define the common graph in \eqref{iv:eq:K94:EU9}.

In source coordinates at infinity let
\(\tau_0=-x_0/y_0\); in the root let \(\tau'=-X/Y=z\tau_0\).
The exact chord calculation gives
\begin{equation}\label{iv:eq:K94:EU8}
 x_0(3G)\big|_{q_\infty=0}=4/s^2,\quad
 y_0(3G)\big|_{q_\infty=0}=8/s^3,\quad
 \tau_0(6G)\big|_{q_\infty=0}=-s.
\end{equation}
Thus \(\tau'(6G')=z[-s+O(z)]\). In the graph blowup
\(\tau'=z u\), the source point is \(\tau_0=u\); \(O\) and
\(6G'\) have distinct directions \(0\) and \(-s\). Their two
pulled-back divisor equations both contain the same factor \(z\),
which cancels in their difference. Every further resolution centre
is away from these two marked sections. Consequently on the full
common resolved graph the equality is
\begin{equation}\label{iv:eq:K94:EU9}
       \beta^*\mathcal O(6G'-O)=\pi^*\mathcal O(6G-O).
\end{equation}
For an explicit local frame comparison write
\(a_6(q_\infty,r)=\tau_0(6G)\), so that
\(\tau'(6G')=z a_6(z^2,r)\). On the graph chart \(\tau'=zu\),
\[
 \frac{\tau'-z a_6(z^2,r)}{\tau'}
       =\frac{u-a_6(z^2,r)}{u}.
\]
The common factor \(z\) cancels in the two section equations.
The identity between these Cartier frames, and its inverse,
give \eqref{iv:eq:K94:EU9} at both marked sections. On their complement the
map is the identity on the canonical rational section. These
maps agree on overlaps. Source translation and deck action
preserve the equation, so the comparison is equivariant and
carries both source and target \(r_6\) factors in \eqref{iv:eq:K94:EU2}.
On a smooth root annulus denote its inverse pullback by
\[
 I_z:(q_\infty,x_0,y_0;v)\longmapsto
       (z,x_0/z^2,y_0/z^3;v),\qquad z^2=q_\infty,
\]
where \(v\) denotes the matched Cartier frame coordinate.
Its inverse is \(\pi\) with that frame map, and
\(I_{-z}=D I_z\).

The pulled-back multiplier is a unit before
the norm is chosen. The root scaling is
\(x=z^{-2}X,y=z^{-3}Y,t=z^{-2}\); hence the Miller factors
have weights \(z^{-1},z^{-2},z^{-5}\) for \(f_2,f_3,f_6\), respectively.
Writing \(B'_6\) for the same Miller ratio on the root, this gives
\begin{equation}\label{iv:eq:K94:EU9a}
 B_0=B'_{\rm sel}=h z^{-2}B'_6,\qquad
 h=1-t_c(r)z^2.
\end{equation}
The graph Cartier map \eqref{iv:eq:K94:EU9} and the already computed whole-fibre divisor
give order two for \(B'_6\) on each reduced-IV component. Its leading
coefficient can also be read directly. At a generic point on the
identity component write \(X=w^2,Y=w^3+O(z^2)\). The exact root formula
\[
 f'_3=\frac{s zX(Y-z-zX/2)}
              {s z(Y+z+zX/2)-(s z^2+2)X}
\]
and the inverse translation yield
\[
 f'_2\to w,\quad f'_3(p)/z\to-s w^3/2,\quad
 f'_3(Tp)/z^2\to s,\quad
 z f'_{2,3G'}(p),\ z f'_{2,3G'}(Tp)\to-4/s.
\]
Indeed \(z^2X(3G')\to4/s^2\),
\(z^3Y(3G')\to8/s^3\), and \(z^2X(6G')\to1/s^2\),
which give the last two tangent-over-vertical limits. Their product
is \(B'_6/z^2\to4\). In the trivial central line of \eqref{iv:eq:K94:EU9} this is
the same constant on the connected reduced fibre. Since \(B_{6,\rm source}=z^{-6}B'_6\), this leading term has
order \(-4\) in \(z\), hence order \(-2F_\infty\) in the
source coordinate \(q_\infty=z^2\). This gives the promised
direct computation of the vertical divisor at infinity.
The line in \eqref{iv:eq:K94:EU9} has zero multidegrees, so the vertical
component vector is the whole-fibre vector. Formula \eqref{iv:eq:K94:EU9a}
therefore has central coefficient \(4h\) and is a unit on
every component. Its coefficient and reciprocal extend by
the same height-one-prime argument as in \eqref{iv:eq:K94:EU2}.

\phantomsection\label{iv:proof:K94:norm}
On the central reduced \(IV\) fibre the two horizontal divisors of
\(N=\mathcal O(6G'-O)\) coincide and its component degrees vanish.
Thus \(N\) is trivial there. Choose a lift \(F\) of
translation by \(-R\) using the transported Hom evaluation. Compact
connected fibres make every ratio of two such lifts a base unit.
Both central commuting source maps act by constant multipliers on
the trivial central line, so the finite commutator character is one.
More explicitly,
\[
 DFD^{-1}=c_F(z,r)F,\qquad
 c_F(z,r)c_F(-z,r)=1,\qquad c_F(0,r)=1.
\]
Choose \(\ell=\log c_F\) with \(\ell(0,r)=0\). Then
\(\ell(-z,r)=-\ell(z,r)\), so the replacement
\(F_1=\exp(\ell/2)F\) satisfies
\[
 DF_1D^{-1}=\exp(-\ell/2)c_FF=F_1.
\]
The root suspension lift is
\(B_0=\beta_F(z,r)F_1^2\), where \(\beta_F\) is a nonzero
deck-invariant base unit by \eqref{iv:eq:K94:EU9a}. Its analytic square root with
the prescribed value at \(r_*\) exists on the root disc times
\(\Delta_r\) and is deck invariant: the ratio of its deck transform
to itself is a constant sign, equal to one at \(z=0\).
Put \(\widetilde F=\beta_F^{1/2}F_1\). For either sign and every prescribed
character the cap action is
\begin{equation}\label{iv:eq:K94:EU10}
 A_0=(-1)^d\widetilde F^{\,n}D,\qquad
 A_0^2=B_0^n,\qquad [A_0,B_0]=1.
\end{equation}
The inverse maps are \(B_0^{-1}=\widetilde F^{-2}\) and
\(A_0^{-1}=D^{-1}\widetilde F^{-n}(-1)^d\).
Every rescaling above is multiplication by its displayed base
unit; multiplication by the reciprocal reverses it.

\item \emph{The annular map with its reference periods.}\label{iv:proof:K94:annulus}
Use an auxiliary scalar root \(R_\lambda\) with
\(\lambda=R_\lambda^2\), fixed nonzero and small. It is independent
of the source parameter \(r\). The actions are
\begin{equation}\label{iv:eq:K94:EU11}
 B_\lambda=\lambda B_{\rm sel},\qquad
 A_{\lambda}=R_\lambda^{\,n}A_0,\qquad
 A_\lambda^2=B_\lambda^n.
\end{equation}
On the root annulus the notation \(B_\lambda\) means the
conjugate \(I_z B_\lambda I_z^{-1}=\lambda B_0\); this is the
line comparison used in the norm equation.
Fix a cap annulus \(C\) in \(q_\infty\), uniform over
\(\Delta_r\), whose source fibres are smooth. Cover it by two angular
sectors \(C_\alpha\); their overlap has two components and no triple
overlap is needed. Write
\begin{equation}\label{iv:eq:K94:EU11a}
 s_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\quad
 z_\alpha=\exp(\pi i s_\alpha),\quad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac d2.
\end{equation}
Let \(I_{z_\alpha}\) be the source/root and Cartier map
\eqref{iv:eq:K94:EU9} on this smooth annulus. In particular
\(I_{-z}=D I_z\). The rigidified degree-zero line gives its
commutative extension of the elliptic group by the line scalar group.
Use its Lie cover and period lattice, with
\(\delta=(0,1)\) exponentiating to one turn of the physical line.
In this cover choose the logarithm
\begin{equation}\label{iv:eq:K94:EU11b}
 f_\alpha=(-a_\alpha(R),\ell_\alpha)
       =\operatorname{Log}_\alpha\widetilde F,
 \qquad b_\alpha=\operatorname{Log}_\alpha B_\lambda.
\end{equation}
Here \(a_\alpha(R)\) is the Abel integral from \(O\) to
\(R\); \(\ell_\alpha\) is the logarithm of the lifted line action
in the same rigidified extension, including both \(r_6\) factors,
\(h\), and the chosen square root of \(\beta_F\). The displayed
ordered pair is a Lie-cover coordinate, so its exponential is the
source/line map, with its Cartier comparison on both endpoints.
To construct this extension, let \((\omega_1,\omega_2)\) be a
local period basis of the invariant differential. The map
\(\zeta=\zeta_{\rm raw}/\omega_1\),
\(\tau=\omega_2/\omega_1\), with inverse
\(\zeta_{\rm raw}=\omega_1\zeta\), carries that lattice to
\(\mathbb Z+\tau\mathbb Z\). It preserves the scalar coordinate.
In this period basis let \(a_6\) be the Abel coordinate
of \(6G'\), and use
\[
 C(\zeta)=c_0\,
 \frac{\vartheta(\zeta-a_6;\tau)}{\vartheta(\zeta;\tau)}
\]
as the coefficient of the canonical rational section in a flat
line frame. The factor \(c_0\) is its value comparison with the
given rigidification, including the graph and Miller factors.
The map from a rational Cartier coordinate \(v\) is
\((\zeta,v)\mapsto(\zeta,C(\zeta)v)\); its inverse multiplies
by \(C(\zeta)^{-1}\). The zero and pole divisors are those of
\((6G')-(O)\), so these are holomorphic maps of the typed line
charts. The theta transformation formulas give the period maps
\[
 (\zeta,V)\mapsto(\zeta+1,V),\qquad
 (\zeta,V)\mapsto(\zeta+\tau,e^{2\pi i a_6}V).
\]
Thus the Lie cover is the additive \((\zeta,\ell)\)-plane with
period vectors \((1,0),(\tau,a_6),(0,1)\), and
\(V=e^{2\pi i\ell}\). Its inverse uses \(\log V/(2\pi i)\)
modulo the last period. An isomorphism above a translation has,
in this frame, a holomorphic nonzero coefficient on the compact
elliptic curve, hence a constant. It is therefore a translation
of this additive cover. Two such translations commute. This
proves the commutation used in \eqref{iv:eq:K94:EU11c} with all frame factors
present. The deck-equivariant rigidification is the pullback
under \(I_z\) of the ordinary rigidification, so its deck map
is the linear map \(D_*\) between these Lie covers.

The sector formula is
\begin{equation}\label{iv:eq:K94:EU11c}
 \Phi_\alpha
   =\operatorname{Exp}\!\left(
       n s_\alpha f_\alpha+s_\alpha c_\lambda\delta
                         +h_\alpha\right)I_{z_\alpha}.
\end{equation}
Thus its source Abel displacement is
\(-n s_\alpha a_\alpha(R)\), its scalar factor includes
\(R_\lambda^{n s_\alpha}\exp(\pi i d s_\alpha)\), and its
root changes by the displayed \(D\). The correction \(h_\alpha\)
is chosen relative to the entire reference map in the Lie cover
on the smooth annulus.

On an overlap let \(s_\beta=s_\alpha+k_{\alpha\beta}\) and write
\[
 f_\beta=D_*^{k_{\alpha\beta}}f_\alpha+
                         \Pi_{\alpha\beta}.
\]
The vector \(\Pi_{\alpha\beta}\) is an integral combination
of the transported source/line periods. Its coefficients, the
reference suspension deck integers \(j_{\alpha\beta}\), and the
reference period vectors \(\Lambda_{\alpha\beta}\) are fixed
by the given reference map at \(r_*\). The period functions themselves
vary holomorphically in \(r\). Set
\begin{equation}\label{iv:eq:K94:EU11d}
 h_\beta-D_*^{k_{\alpha\beta}}h_\alpha
  =-n s_\alpha\Pi_{\alpha\beta}
          +j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}.
\end{equation}
The reference logarithms satisfy exactly this equation at
\(r_*\). It includes the scalar period \(d\delta\), every elliptic
period and every suspension deck used by that reference. In a
reference lifted with no additional suspension deck one has
\(j_{\alpha\beta}=0\); the formula includes all reference choices.

We solve this equation with the prescribed reference value.
Use \(I_z\) to express the Lie vectors in the ordinary Lie bundle
over \(C\), and fix a holomorphic frame of that bundle, including
the scalar vector \(\delta\). To construct the other frame vector,
use local lifts \(e_\alpha\) of the tangent vector dual to the
ordinary invariant differential. Their differences are
\(e_\beta-e_\alpha=c_{\alpha\beta}\delta\).
The additive Cauchy construction in \eqref{iv:eq:K94:EU11e}
gives functions \(g_\alpha\) with
\(g_\beta-g_\alpha=c_{\alpha\beta}\). Thus
\(e=e_\alpha-g_\alpha\delta\) is a global frame vector.
The frame map sends \(u e_\alpha+v\delta\) to
\(u e+(v+u g_\alpha)\delta\); its inverse subtracts
\(u g_\alpha\). These triangular maps preserve \(\delta\)
and carry each period vector with it.
Extend the reference \(h_\alpha(r_*)\) in this frame to initial
vectors \(h^0_\alpha\). Subtract their difference from the right
side of \eqref{iv:eq:K94:EU11d}, obtaining a holomorphic additive overlap vector
\(E_{\alpha\beta}\) that is zero at \(r_*\).
Choose a smooth partition \(\chi_\beta\) subordinate to the fixed
sectors and put \(k_\alpha=-\sum_\beta\chi_\beta
E_{\alpha\beta}\). Then \(k_\beta-k_\alpha=E_{\alpha\beta}\),
and \(\bar\partial k_\alpha\) is a single vector-valued form
\(\omega\). After a fixed cutoff on a slightly larger annulus,
the Cauchy--Green operator is
\begin{equation}\label{iv:eq:K94:EU11e}
 v(q_\infty,r)=\frac1\pi\int
            \frac{\omega(w,r)}{q_\infty-w}\,dA(w),\qquad
 h_\alpha=h^0_\alpha+k_\alpha-v.
\end{equation}
On the smaller fixed annulus \(\bar\partial v=\omega\).
The formula is holomorphic in \(r\), and its corrections are zero
at \(r_*\). It solves \eqref{iv:eq:K94:EU11d} exactly. Finite averaging, where
needed in the root atlas, is applied to these vector cochains only;
the lattice and finite-character cocycles remain the prescribed
ones. Their cyclic relation is the norm
\(A_\lambda^2=B_\lambda^n\), already proved in \eqref{iv:eq:K94:EU10}--\eqref{iv:eq:K94:EU11}.

Substitute \eqref{iv:eq:K94:EU11d} into \eqref{iv:eq:K94:EU11c}. The difference of its two Lie
arguments after subtracting the \(k_{\alpha\beta}\)-fold cap
action is \(j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}\).
Exponentiating therefore gives the exact squares
\begin{equation}\label{iv:eq:K94:EU12}
 \Phi_\beta=A_\lambda^{k_{\alpha\beta}}
                   B_\lambda^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad \Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha.
\end{equation}
In the chosen single-sheet lift this is
\(\Phi(s+1,r)=A_\lambda\Phi(s,r)\), with the root deck
included. In each sector the inverse is
\[
 \Phi_\alpha^{-1}
  =I_{z_\alpha}^{-1}
       \operatorname{Exp}(-n s_\alpha f_\alpha
                         -s_\alpha c_\lambda\delta-h_\alpha).
\]
The two formulas compose to the identity in the Lie cover and
therefore on its period and suspension quotient. The finite
cap charts and their actions extend over its central fibre by
\eqref{iv:eq:K94:EU4}--\eqref{iv:eq:K94:EU10}; \eqref{iv:eq:K94:EU12} is their exact overlap with the ordinary model.
The central charts use the root line action. This gives the
source, Cartier, norm, scalar and reference-cochain attachment
over \(\Delta_r\).

All maps are single valued in \(r\) on \(\Delta_r\). Traversing
its positive boundary therefore has source, line, finite-root and
annular forward closing equal to the identity. There is no scalar
winding: the scalar in \eqref{iv:eq:K94:EU11} was held fixed, and every additional
base unit has its fixed disc logarithm. These are the closing maps of the complete quotient atlas.

\item \emph{The selected fan and the proper sphere family.}\label{iv:proof:K94:fan}
Write
\[
 x_c=\frac{2\rho^2-\rho-1}{9}.
\]
At \(t=t_c\) the cubic is
\((x-x_c)^2(x+r+2x_c)\). Its discriminant, apart from its
constant nonzero factor, is
\[
 t^2\{r^2(1-4r)+(18r-4)t-27t^2\};
\]
the derivative of the bracket at \(t_c\) is \(-4\rho^3\),
a unit. On the selected node neighbourhood put
\[
 u_c=y-(x-x_c)\sqrt{x+r+2x_c},\qquad
 v_c=y+(x-x_c)\sqrt{x+r+2x_c}.
\]
Then \(u_cv_c=qH_c\), where \(H_c=x+2t_c+q\).
At the central node \(H_c=-2/27\) and \(3x_c+r=2/3\).
Consequently \(U_c=u_c/H_c,V_c=v_c\) give \(U_cV_c=q\).
Their inverse has \(q=U_cV_c\),
\[
 y=(H_cU_c+V_c)/2,\qquad
 (x-x_c)\sqrt{x+r+2x_c}=(V_c-H_cU_c)/2.
\]
The last equation has a unique local analytic solution for
\(x\), since its derivative there is nonzero. These maps fix
\(r\) and the two chosen branches. At \(r=0\) the selected
node has \(t_c=-4/27\), \(x_c=2/9\), while \(G\) has
\(x=0\) and \(O\) is the point at infinity. It is therefore
disjoint from the collision and the marked sections on a
smaller parameter disc.

On the smooth Tate chart let \(Q_T=q\eta_Q(q,r)\) be its
period, with \(\eta_Q\) a holomorphic unit. It is fixed by
\(j_T(Q_T)=j(S_r)\) and the reference branch; the inverse of
\(1/j_T\) has derivative one at zero. Let \(g\) be the Abel
multiplicative coordinate of \(G\). In the flat frame of the
point line \((6G)-(O)\), its automorphy factor is \(g^6\).
Concretely, the theta quotient
\(\theta(Z/g^6;Q_T)/\theta(Z;Q_T)\), with the coefficient
fixed by the Cartier rigidification, sends the rational line
coordinate to this frame; its reciprocal is the inverse map.
The complete deck maps are then
\[
 D_Q:(Z,V,q,r)\mapsto(Q_T Z,g^6 V,q,r),\qquad
 B_\lambda:(Z,V,q,r)\mapsto(g^{-1}Z,\lambda q b_1V,q,r),
\]
where \(b_1\) is the holomorphic unit obtained by evaluating
\[
 \frac{C(Z/g)}{C(Z)}\,\frac{B_{\rm sel}(p(Z))}{q}
\]
at any fixed ordinary section. This expression is independent
of \(Z\): it is the coefficient of an invertible map of the
flat line over a translation of a compact elliptic curve.
Its divisor calculation is the one above. In the multiplicative
coordinate here \(C(Z)\) denotes the displayed multiplicative
theta quotient with its Cartier coefficient; it is the same
frame construction as the additive one on the cap annulus.
For the character \(\chi_{u,v,h}=Z^uV^vq^h\), these maps give
\[
 D_Q^*\chi_{u,v,h}
  =\eta_Q^u g^{6v}\chi_{u,v,h+u},\qquad
 B_\lambda^*\chi_{u,v,h}
  =g^{-u}(\lambda b_1)^v\chi_{u,v,h+v}.
\]
Their inverses replace \(h+u,h+v\) by \(h-u,h-v\) and use
the reciprocal units. These are the dual character maps of
the two integral period translations. Every chart of any
prescribed periodic lattice-basis fan is carried to its
translated chart by these character maps; the unit factors
extend on its affine cone, and equality of characters proves
agreement on faces. The physical circle is
\(V\mapsto e^{i\theta}V\), with character weight \(v\).
All periods and this cocharacter are thus preserved over the
whole parameter disc.

\phantomsection\label{iv:proof:K94:proper}
On the compact source parameter disc and finitely many source/cap
charts, the line multipliers and their inverses are bounded
away from the selected zero. The source translation maps have the
same compact bounds. Choose \(|\lambda|\) smaller than their common
contracting threshold. The ordinary norm shells, root norm shells
and selected periodic toric fundamental regions are then compact
uniformly in \(r\). In the finite cap, choose integers \(u,v\) with
\(nu+2v=1\); the generator
\(H=A_\lambda^uB_\lambda^v=A_\lambda^n\) satisfies
\(H^2=B_\lambda\), \(H^n=A_\lambda\), and has scalar factor
\(R_\lambda\). The group isomorphism and inverse are
\[
 \mathbb Z^2/\mathbb Z(2,-n)\longrightarrow\mathbb Z,
 \quad[(i,j)]\longmapsto ni+2j,
 \qquad k\longmapsto[(nk,0)].
\]
Indeed \((i,j)-(n(ni+2j),0)=(-nj)(2,-n)\). This proves the
quotient description for both signs, with every character
included. Strict contraction proves freeness
and properness of the quotient. These are the same quotient
maps as \cref{night:P3F.41,night:P3F.46}. The explicit product resolutions above and the
source/cap charts show that projection to \(\Delta_r\) is a smooth
submersion. The compact fundamental regions show it is proper.

At \(r=0\) its source is the E6-B source of \cref{night:P3F.46}. Its data in that theorem are
\((a,b)=(6,1)\), \((m_6,m_2)=(2,1)\) and
\((n_6,n_2)=(n,0)\). At the order-one site the root is the
identity, \(A_2=1\) and \(H_2=B_\lambda\); the identity map
of its line quotient is the ordinary filling at \(III\).
At infinity choose the section in that theorem to be
\(B_{\rm sel}|_{r=0}\) and its square-root value and character
to be those above. Its line and cap maps then agree with ours.
Its scalar parameter has the fixed value \(R_\lambda\).
Thus its determinant is \(n=\pm1\). The integral maps of
\cref{night:P3F.46} specialize as follows. In its degree-two
boundary basis \((r_6,s_6,r_2,s_2)\) the map is
\[
 (r_6,s_6,r_2,s_2)\longmapsto
 (-s_6-s_2,\ 3s_6+2s_2,\ -r_6-\kappa_6s_6,\ -r_2-\kappa_2s_2).
\]
Its inverse on \((g_1,g_2,C_6,C_2)\) has
\[
 s_6=g_2+2g_1,\quad s_2=-g_2-3g_1,\quad
 r_6=-C_6-\kappa_6s_6,\quad r_2=-C_2-\kappa_2s_2.
\]
This includes both integral collar coefficients \(\kappa_i\).
In degrees one and three the common physical matrix sends
\[
 (\alpha_6,\gamma_6,\alpha_2,\gamma_2)\longmapsto
 (\alpha_6-\alpha_2,\ \gamma_6+\gamma_2,
       \ n\alpha_6-2\gamma_6,\ -\gamma_2).
\]
Its inverse on \((a,b,h_6,h_2)\), for both signs of \(n\), is
\[
 \gamma_2=-h_2,\quad\gamma_6=b+h_2,\quad
 \alpha_6=n(h_6+2b+2h_2),\quad\alpha_2=\alpha_6-a.
\]
The remaining incidence, fundamental-group and fixed-tube maps
are unchanged under the identity of the source, line and cap
data just established. The sphere criterion of that theorem
therefore gives the standard oriented sphere as this central
reference-fan fibre.
For a prescribed lattice-basis fan \(P\), take its finite canonical
fan word. At each step the common blowup and its two ruling
maps of \cref{night:P3F.35} identify the unchanged complement and the two attaching
boundaries. The primitive integral Gysin maps and van Kampen maps
of \cref{night:P3F.35} preserve the sphere homology and simple connectivity through
that surgery. Following this finite word therefore gives
the sphere fibre on \(P\), with the period and physical-circle
markings carried by those maps. The toric parameter maps above are
defined on that same \(P\) throughout the disc. All its other
fibres are consequently the standard oriented sphere type by the proper
disc submersion. Choose a smooth horizontal distribution and let
\(\Psi_r:X_0\to X_r\) be its transport along the radial path
\(u\mapsto ur\). Properness gives this transport on the entire
compact fibre. The map
\((r,x)\mapsto(r,\Psi_r(x))\) is a smooth oriented bundle
isomorphism, with inverse given by transport along the reversed
radial path. Since \(r\) is a point of the disc, its two
values at the chosen boundary cut coincide. The atlas closing
\eqref{iv:eq:K94:EU12} therefore gives an identity boundary return in this
trivialization. The transition to any other smooth horizontal
transport is an isotopy of its endpoint map. Write \(\varphi_u\)
for this isotopy from the identity. For a smooth function
\(\chi\) equal to zero on the inner collar and one on the
outer boundary, the collar map and its inverse are
\[
 (s,x)\longmapsto(s,\varphi_{\chi(s)}(x)),\qquad
 (s,x)\longmapsto(s,\varphi_{\chi(s)}^{-1}(x)).
\]
Their compositions are the identity on each collar slice.
They agree with the identity on the inner collar, and the
outer map is the stated endpoint clutch. Extending by the
identity on the remaining disc identifies this disc clutch
with the identity clutch. Every \(\varphi_u\) preserves
orientation, since the isotopy starts at the identity. This
gives an oriented diffeomorphism of the clutched seven-sphere
to the standard sphere. Hence the return is zero in
\(\Theta_7\) for every fan under consideration.

\item \emph{The marked-cover coordinate map.}\label{iv:proof:K94:cover}
The marked-source cover is
\[
 D_w=w^2-3,\quad r=\frac{3-2w^2}{D_w^2},\quad
 X=D_w^2x,\ Y=D_w^3y,\ T=D_w^3t,
\]
\begin{equation}\label{iv:eq:K94:EU13}
 Y^2=X^3+(3-2w^2)X^2+D_wTX+T^2,\quad
 G=(0,T),\quad T_c=w^2-1.
\end{equation}
At either \(w_*^2=3/2\), \(D_w=-3/2\) is a unit and
\(dr/dw=-16w_*/9\ne0\). For each of the two choices of \(w_*\), its inverse parameter
map is the analytic square root with that value of
\[
 w^2=\frac{3\rho}{\rho-1},\qquad D_w=\frac3{\rho-1}.
\]
It satisfies \(\rho=w^2/D_w\) and
\(D_w^3t_c=w^2-1\). The real determinant of the nonzero
complex derivative \(dr/dw\) is \(|dr/dw|^2>0\), so the
positive boundary orientations agree. The source isomorphism and inverse are
\[
 (x,y,t,r)\longmapsto(D_w^2x,D_w^3y,D_w^3t,w),\qquad
 (X,Y,T,w)\longmapsto(D_w^{-2}X,D_w^{-3}Y,D_w^{-3}T,r).
\]
Both preserve \(G\) and \(O\), and hence send \(6G\) to
\(6G\) by the chord law. The induced Cartier map sends each
pulled-back section equation and its canonical rational line
section to itself; the inverse uses the reciprocal coordinate
units. It therefore carries the complete divisor line.
Its Miller functions have the exact homogeneous factors
\begin{equation}\label{iv:eq:K94:EU14}
 f_{2,\rm r}=D_w^{-1}f_{2,\rm w},\quad
 f_{3,\rm r}=D_w^{-2}f_{3,\rm w},\quad
 f_{6,\rm r}=D_w^{-5}f_{6,\rm w}.
\end{equation}
For example, the target tangent at \(G\) has slope \(D_w/2\), so
\(U_{\rm r}=D_w^{-3}[Y-T-(D_w/2)X]\) and
\((x-s)_{\rm r}=D_w^{-2}[X-D_w^2s]\), proving the first identity.
The chord-over-vertical factor has weight one; its Miller
recursion proves the other two identities, with all constants kept.
Their source and target \(f_6\) factors cancel in the ratio, so
\[
 B_{6,\rm r}=D_w^{-6}B_{6,\rm w},\qquad
 (q/t^3)_{\rm r}=D_w^6\frac{T-T_c}{T^3}.
\]
Consequently \(B_{\rm sel,r}=B_{\rm sel,w}\) under the
canonical divisor line map. This fixes the exact suspension scalar
in the global marked cover. Choose the analytic unit \(a_w=D_w^{3/2}\) with its prescribed
reference value. On the quadratic roots the map and inverse are
\[
 (z,X_r,Y_r)\longmapsto
   (a_w^{-1}z,D_w^{-1}X_r,a_w^{-1}Y_r),\qquad
 (\widehat z,\widehat X_r,\widehat Y_r)\longmapsto
   (a_w\widehat z,D_w\widehat X_r,a_w\widehat Y_r).
\]
They carry \(G'\) to \(G'\), commute with the quadratic deck,
and preserve the point-line Cartier maps. The norm division and
its line action are transported by these same isomorphisms.
The fixed reference value of \(a_w\) carries every finite
character and square-root choice. They close as the
identity. On a smooth elliptic fibre the invariant differential changes
by \(dX/(2Y)=D_w^{-1}dx/(2y)\); its period has the same
factor. Hence the normalized Abel coordinate and Tate period
are equal under this map. Transport the line frame by the
Cartier isomorphism, so \((Z,V)\mapsto(Z,V)\) there, while
\(Q=T-T_c=D_w^3q\). Thus the cone character change is
\(Z^uV^vQ^h=D_w^{3h}Z^uV^vq^h\), with inverse factor
\(D_w^{-3h}\). It carries the identical integral fan and the
physical line cocharacter. Thus each of the two unselected
\(III\) boundary loops has zero return with its transported
root, line and annular closing.

\end{enumerate}
\end{proof}

\subsection{The selected E6 cusp}\label{iv:sec:k95-remainder}

\begin{theorem}[Selected cusp returns in the quadratic completion]\hypertarget{tag-02W9}{}\label{night:P3K.95}
\StatementRecord{night:P3K.95}{proved}{02W9}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.55}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.63}, \SeriesRef{night:P3K.66}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.94}}
Consider the source family
\[
 Y^2=X^3+(3-2w^2)X^2+(w^2-3)TX+T^2,\qquad
 G=(0,T),\qquad q=T-(w^2-1),
\]
retain the point-divisor line \(M_6=\mathcal O((6G)-(O))\), source suspension by \(-G\),
the complete selected-zero Hom section, and the quadratic reduced-IV
cap with either primitive norm sign \(n=\pm1\), its prescribed
finite character and full integral annular reference cochain.
Fix the sufficiently small nonzero scalar, including its chosen
root and phase. The actual positive \(w\)-loop about zero has,
on every selected lattice-basis fan, the same oriented sphere return
as the selected-cusp algorithm of \cref{night:P3K.71}. This equality is
induced by the full source, Cartier, finite-root, exterior, normal
and Cox maps below.

On the standard vertical fan \(T_j\), \(j\in\mathbb Z\), its
physical characteristic pair and oriented class are
\[
 (k_M,\ell_M)=(-6-18j(j-1),0),\qquad
 [\Sigma_j]=-1-3j(j-1)\pmod {28}.
\]
The corresponding native free pair is
\((0,-6-18j(j-1))\). At \(j=0\) the complete native triple is
\((0,-6,-1)\). For every other selected lattice-basis fan the
unit matrices and native trace maps in the
\hyperref[iv:proof:K95:fans]{fan comparison} give that calculation.
The marked parameter comparison to the original
source is
\[
 r(w)=\frac{3-2w^2}{(w^2-3)^2},\qquad
 r(w)-\frac13=-\frac{w^4}{3(w^2-3)^2};
\]
the \(w\)-loop therefore has actual local degree four over the
\(r-\tfrac13\) parameter. All conclusions refer to this specified
ordered loop and the retained \(M_6,\ b=1,\ m=2\) completion.

\end{theorem}
\Needspace{12\baselineskip}
\begin{proof}
\begin{enumerate}[label={\arabic*.},leftmargin=*]
\item \emph{The physical height and ordered normalization.}\label{iv:proof:K95:source}

Set
\begin{equation}\label{iv:eq:K95:EC1}
\begin{gathered}
 v=w^2-1,\quad D=w^2-3,\quad G=(0,T),\quad q=T-v,\\
 E_w:\ Y^2=X^3+(3-2w^2)X^2+DTX+T^2 .
 \end{gathered}
\end{equation}
At the selected cusp put
\(\xi=X-v\). The exact equation, including its full height, is
\begin{equation}\label{iv:eq:K95:EC2}
K=Y^2-\xi^2(\xi+w^2)
       =q\{q+v^2+D\xi\}.
\end{equation}
Write \(a=v^2+D\xi\). On a sufficiently small common polydisc the
square root equal to \(a\) at \(K=0\) gives the literal inverse
\begin{equation}\label{iv:eq:K95:EC3}
q=\frac{2K}{a+\sqrt{a^2+4K}},\qquad
 T=v+q,\quad X=v+\xi.
\end{equation}
Its denominator has value two at the origin. The forward map is
\((X,Y,T,w)\mapsto(X-v,Y,w)\) on the displayed source threefold;
its inverse is \eqref{iv:eq:K95:EC3}, with \(Y,w\) fixed. Substitution gives
\(q(q+a)=K\) in both directions. Thus these are inverse analytic
coordinate maps, carrying the original elliptic-base function \(T\).
In these coordinates the entire
selected rational fibre has normalization
\begin{equation}\label{iv:eq:K95:EC4}
f(S,w)=\bigl(S^2-w^2,S(S^2-w^2),w\bigr),\quad
 D_+=\{S=w\},\quad D_-=\{S=-w\},\quad
 Z=\frac{S-w}{S+w}.
\end{equation}
The corresponding map to the original source is
\[
 (S,w)\longmapsto
 (X,Y,T,w)=(S^2-1,S(S^2-w^2),w^2-1,w).
\]
On \(\xi\ne0\) its inverse on the selected fibre is \(S=Y/\xi\).
At the node its two marked preimages are \(S=w\) and \(S=-w\);
the normalization chart \(1/S\) sends \(S=\infty\) to \(O\).
The section \(G\) has \(S=-1\). These formulas identify the ordered
normalization with that of \cref{night:P3F.56} by \(S=s,w=\rho\),
with inverse \(s=S,\rho=w\).
The derivative columns of \eqref{iv:eq:K95:EC4} are
\((2S,3S^2-w^2,0)^t\) and \((-2w,-2Sw,1)^t\).
Their minors generate \((S,w^2)\). Equality of the first
coordinates at distinct parameters forces the parameters to be
\(S,-S\); equality of the second then forces \(S=\pm w\).
Thus the immersion domain is the complement of \((0,0)\), and
the displayed two branches are all its distinct double pairs.

The second selected critical value is
\begin{equation}\label{iv:eq:K95:EC5}
q_-=-4w^6/27.
\end{equation}
Here the elliptic discriminant is defined as \(16\) times the
cubic polynomial discriminant; its full value is
\(-432T^2(T-v)(T-T_-)\), with \(v-T_-=4w^6/27\).
The unselected \(I_2\) remains at \(T=0\), outside a common small
disc about \(T=-1\). Hence the positive \(w\)-loop has exactly the
ordered two-node braid of \cref{night:P3F.56}, including its twelve positive half
twists and the actual boundary twist of its lifted once-punctured
torus. The orientation of that loop is preserved by the identity
\(w=\rho\) in that ordered normalization.
The difference of the two critical values is the nonzero constant
\(-4/27\) times \(w^6\), so its positive winding is six.
The ordered two-point braid is therefore twelve positive half twists;
the double-cover annulus construction of \cref{night:P3F.56}
retains the lifted boundary relation \((t_a t_b)^6=T_\partial\).
In the original source parameter the exact identity is
\(r(w)-1/3=-w^4/(3D^2)\). Thus the present positive ordered loop
has local degree four over \(r-1/3\). Its actual source, line and
cap closing is the full periodic \(w\)-atlas below; no shorter
endpoint is assigned by this calculation.

For the full normal arrow put \(x=S-w,y=S+w\), so \(\xi=xy\), and
on this immersion domain use the nonzero covector
\[
 n_f=(3S^2-w^2)d\xi-2S\,dY+2w(S^2-w^2)dw.
\]
Restriction of the differential of \eqref{iv:eq:K95:EC2} to the normalization gives
\begin{equation}\label{iv:eq:K95:EC6}
dq=-\frac{xy}{v^2+Dxy}\,n_f.
\end{equation}
In the two native fixed-edge charts \(q=Zc_0c_1\) and
\(q=Z^{-1}c'_0c'_1\), \(c'_i=Zc_i\), this is exactly
\begin{equation}\label{iv:eq:K95:EC7}
d(c_0c_1)=-\frac{y^2}{v^2+Dxy}n_f,
 \qquad d(c'_0c'_1)=-\frac{x^2}{v^2+Dxy}n_f.
\end{equation}
The common coefficient is
\(u_\nu=-1/(v^2+Dxy)\), with reciprocal \(-(v^2+Dxy)\).
It has value \(-1\) at the origin and is a unit on the finite inner
ball. Choose its logarithm and square root with the values prescribed
by the retained normal frame. Multiplication by this square root and
by its reciprocal are the inverse spinor adjustments.
The two Hom arrows are consequently those of \cref{night:P3K.42},
with this full extending coefficient. In particular they use
the differential of the physical \(q\) in \eqref{iv:eq:K95:EC2}.

\item \emph{The point line and selected period coefficients.}\label{iv:proof:K95:line}

Put \(s_0=v(w^2+3)/4\) and
\(U=Y-T-DX/2,\ V_s=Y+T+DX/2\). Then
\(UV_s=X^2(X-s_0)\). With the following actual Miller factors define
\[
 f_2=\frac{U}{X-s_0},\qquad
 f_3=\frac{s_0 XU}{s_0V_s-(Ds_0+2T)X},\qquad
 f_6=f_3^2f_{2,3G},
\]
\begin{equation}\label{iv:eq:K95:EC8}
B_6(p)=f_2(p)^6\frac{f_6(p-G)}{f_6(p)},\qquad
 B_{\rm sel}=\frac q{T^3}B_6.
\end{equation}
For a fibrewise point \(Q=3G=(X_3,Y_3)\), the last Miller factor is
\[
 \begin{gathered}
 f_{2,3G}(p)=
 \frac{Y-Y_3-\mu_3(X-X_3)}{X-X_6},\\
 \mu_3=\frac{3X_3^2+2(3-2w^2)X_3+DT}{2Y_3},\\
 X_6=\mu_3^2-(3-2w^2)-2X_3.
 \end{gathered}
\]
These rational formulas extend in the point and zero-section
Cartier charts of \cref{night:P3K.94}. Here \(6G\) in \(M_6\)
means the group multiple, whereas
\(M_1^{\otimes6}=\mathcal O(6(G)-6(O))\).
On the rational section fields the actual comparison is
\[
 r_6:M_6\longrightarrow M_1^{\otimes6},\quad
 v_p\longmapsto f_6(p)^{-1}v_p,\qquad
 r_6^{-1}(v_p)=f_6(p)v_p.
\]
Indeed
\(\operatorname{div}f_6=6(G)-(6G)-5(O)\) on a smooth fibre.
Both factors of this rational comparison are retained in
\(B_6=r_6(p-G)^{-1}B_1^{\otimes6}r_6(p)\), which is \eqref{iv:eq:K95:EC8}.
The divisor and root computations below establish the extension
of that complete Hom map across the required fibres.
In a point-line coefficient chart its map and inverse are
\[
 (p,v_p)\longmapsto(p-G,B_6(p)v_p),\qquad
 (p',v_{p'})\longmapsto(p'+G,B_6(p'+G)^{-1}v_{p'}).
\]
The selected map has the additional coefficient \(q/T^3\);
its inverse on the ordinary nonzero locus has coefficient
\(T^3/(q B_6(p'+G))\). At the selected cusp,
\(w=q=\xi=Y=0\), direct substitution gives
\begin{equation}\label{iv:eq:K95:EC9}
f_2=2,\quad f_3=3,\quad f_6=6,\quad
 B_6=64,\quad B_{\rm sel}/q=-64.
\end{equation}
For the tangent factor at \(3G\), its cusp coordinates are
\((X,Y)=(-8/9,-1/27)\); its value at the cusp is \(2/3\),
where \(\mu_3=-1/2\) and \(X_6=-35/36\); this supplies the
displayed value of \(f_6\). All horizontal
divisors of these factors avoid this cusp point. Thus these are
values of extending units, rather than cancellations of leading
terms at an indeterminate point.

There is a full selected-normalization check of its actual theta
frame. Put \(P=(1+w)/(1-w)\) and
\begin{equation}\label{iv:eq:K95:EC9a}
S_6=w\frac{1+P^6}{1-P^6},\qquad
 c_6=w-S_6=\frac{(1+w)^6}{6+20w^2+6w^4}.
\end{equation}
The point \(6G\) is \(S=S_6\), with \(S_6(0)=-1/6\).
The exact divisor equations obey
\begin{equation}\label{iv:eq:K95:EC9b}
S-S_6=c_6\,\frac{1-Z/P^6}{1-Z},\qquad
 f_6\big|_{q=0}=\frac{(S+1)^6}{S-S_6}.
\end{equation}
For the second identity both sides have the prescribed divisor
and the same leading coefficient \(S^5\) at \(O\); their ratio
is therefore the constant one on the normalization. Both branches
of the node have the same value
\begin{equation}\label{iv:eq:K95:EC9c}
f_6\big|_{\rm node}=6+20w^2+6w^4,\qquad
 f_2\big|_{\rm node}=2,\qquad
 (B_{\rm sel}/q)\big|_{\rm node}=64/v^3.
\end{equation}
The point-divisor and theta equations in \eqref{iv:eq:K95:EC9b} differ by
the unit \(c_6\). The corresponding coefficient arrow is
multiplication by \(c_6^{-1}\), with inverse multiplication by
\(c_6\). Both extend over the entire parameter disc, including
\(c_6(0)=1/6\). This retains the normalization constant and
proves that this gauge has zero parameter winding.

Translation and inverse translation are also explicit here. For
\(+G\) use \(k=(Y-T)/X\), and for \(-G\) use \(k=(Y+T)/X\).
The respective target formulae are
\begin{equation}\label{iv:eq:K95:EC10}
X'=k^2-(3-2w^2)-X,\quad
 Y'=-T-kX'\quad\hbox{or}\quad Y'=T-kX'.
\end{equation}
Since \(X=-1\) at the cusp, both are analytic there, and the two
maps are inverse by the actual chord law on their dense smooth
fibres. Their common fixed cusp therefore has the full line unit
\eqref{iv:eq:K95:EC9}, including its constant sign. The scalar is
\(B_\lambda=\lambda B_{\rm sel}\), with the originally fixed
\(\lambda\), multiplied by the retained cusp coefficient \(-64\).

Write \(P_G(q,w)\) for the marked Tate lift of \(G\), fixed by
its formal-group branch at the zero section. On the selected
normalization its restriction and the full inverse-translation
multiplier are
\begin{equation}\label{iv:eq:K95:EC11}
P_G(0,w)=\frac{1+w}{1-w},\qquad
 g(q,w)=P_G(q,w)^{-1}.
\end{equation}
The period and line charts give the exact commuting periods
\begin{equation}\label{iv:eq:K95:EC12}
H:(Z,V,q)\mapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\mapsto(gZ,\eta qV,q),\quad\eta=\lambda\beta.
\end{equation}
The inverses are
\[
 H^{-1}(Z,V,q)=((\kappa q)^{-1}Z,\alpha^{-1}V,q),
 \qquad
 B^{-1}(Z,V,q)=(g^{-1}Z,(\eta q)^{-1}V,q)
\]
on the corresponding dense-torus charts. To specify the line
coefficients, use the theta frame for the point \(6G\) and the
actual point-line Cartier frames. On each common chart let \(C(p)\)
be their ratio, with the convention \(v_\theta=C(p)v_{\rm pt}\).
The inverse coefficient map is \(v_{\rm pt}=C(p)^{-1}v_\theta\).
The theta automorphy gives \(\alpha=P_G(q,w)^6\), and
\[
 q\beta(q,w)=
 C(p-G)\,B_{\rm sel}(p)\,C(p)^{-1}.
\]
This is the conjugate of the given line lift. Its coefficient is
independent of \(p\): after the theta automorphy has been matched,
the ratio of two such lifts is an everywhere invertible function
on the compact elliptic fibre and is therefore constant.
The Cartier equations fix \(C\), including \(c_6^{-1}\) at
\(q=0\), so this formula retains the original scalar.
The period of \(f_6\) is one on both point-line factors, and
the node value of the invertible coefficient is \eqref{iv:eq:K95:EC9}.

There is a joint domain for all the required logarithms. Substitute
\(\xi=w^2\widetilde X,Y=w^3\widetilde Y,q=w^6Q_c\) into \eqref{iv:eq:K95:EC2}:
\begin{equation}\label{iv:eq:K95:EC13}
\widetilde Y^2=\widetilde X^2(\widetilde X+1)
       +Q_c(v^2+Dw^2\widetilde X)+w^6Q_c^2.
\end{equation}
At \(w=0\) this is the marked compact pencil
\(\widetilde Y^2=\widetilde X^2(\widetilde X+1)+Q_c\).
Choose a sufficiently small fixed \(Q_c\)-disc containing just its
selected node. The inverse-j series, with its actual marked fourth
root, gives
\begin{equation}\label{iv:eq:K95:EC14}
\kappa=w^{-6}\widehat\kappa(Q_c,w),\qquad
 \widehat\kappa(0,w)=-v^2/64.
\end{equation}
The factor \(\widehat\kappa\) and its inverse extend on this disc
times the full \(w\)-disc.
Indeed \(c_4=16((3-2w^2)^2-3DT)\) has selected value
\(16w^4\), and the derivative of the elliptic discriminant
at \(q=0\) is \(-64v^2w^6\). The first coefficient of the
inverse-\(j\) parameter is therefore
\(\Delta'_q/c_4^3=-v^2/(64w^6)\), with the displayed marked branch.
The original section, viewed in the
weighted source chart at its section at infinity, has a formal
parameter
\begin{equation}\label{iv:eq:K95:EC14a}
-\widetilde X(G)/\widetilde Y(G)
       =\frac{wv}{v+w^6Q_c},
\end{equation}
divisible by \(w\). Its denominator is a unit on the full
weighted bidisc. The marked Abel/theta point
therefore has an analytic formal-group logarithm tending to zero.
This proves the extension of \(P_G\), \(g\), and \(\alpha\) as
units in that same domain. Finally \eqref{iv:eq:K95:EC8}--\eqref{iv:eq:K95:EC9} supplies the
extending source and target Cartier units for \(\beta\); its
central value is \(-64\). Thus the based periodic logarithms of
all four units are literal, after retaining the sole angular factor
\(w^{-6}\) in \(\kappa\). Their winding matrix is
\(\operatorname{diag}(-6,0)\).

\item \emph{The exterior, quadratic root and annular maps.}\label{iv:proof:K95:cap}

The original E6 source coordinate is
\begin{equation}\label{iv:eq:K95:EC15}
r=(3-2w^2)/D^2,\quad (x,y,t)=(D^{-2}X,D^{-3}Y,D^{-3}T).
\end{equation}
The inverse affine map is
\((X,Y,T)=(D^2x,D^3y,D^3t)\), with \(w\) fixed.
On a small \(w\)-disc, \(D\) is a unit with a fixed analytic
logarithm, \(r\) lies in a disc about \(1/3\), and
\(s=1/4-r\) is a unit with value \(-1/12\). At the unselected
\(I_2\), the original coordinates satisfy
\[
 (y-t-x/2)(y+t+x/2)=x^2(x-s).
\]
Choose the square root with its specified value at \(x=0\).
The map \(x\mapsto\widehat x=x\sqrt{x-s}\) has nonzero derivative
there because \(s(0)=-1/12\). Denote its analytic inverse by
\(x=\chi(\widehat x,r)\). The complete inverse product coordinates are
\[
 x=\chi(\widehat x,r),\qquad
 y=(U+V)/2,\qquad t=(V-U-x)/2 .
\]
Thus \(UV=\widehat x^2\) is an equality under inverse analytic maps
retaining the original \(t\). The two source resolution charts are
\(\widehat x=Uz,V=Uz^2\) and
\(\widehat x=V\zeta,U=V\zeta^2\). On their overlap the maps are
\((U,z)\mapsto(V,\zeta)=(Uz^2,z^{-1})\) and
\((V,\zeta)\mapsto(U,z)=(V\zeta^2,\zeta^{-1})\).
Translation is the addition map in the
\hyperref[iv:proof:K94:source]{source charts} of \cref{night:P3K.94}, including its
\(x\)-chart, the \(t\)-charts at \(\pm G\), and the zero-section
chart. In the exceptional \(k=1/2\) chart the denominator is
evaluated at the section \(x=s\), whose value is a unit on this disc.
In the \(x\)-blowup chart \(t=xu,\ y=xv_1,\ k=v_1-u\),
the involution representing \(y\mapsto-y\) is
\((u,k)\mapsto(u,-k-2u)\), equal to its own inverse.
The \(+G\) and \(-G\) chord formulas, with \(y\) sent to \(-y\),
are inverse on their smooth dense fibres and therefore on these
holomorphic resolution charts. The same source maps consequently
extend jointly for \(r\) near \(1/3\). This application uses their
displayed formulas and the nonvanishing of \(s\); it preserves
the parameter scope of the conclusion of \cref{night:P3K.94}.

The full divisor computation in \cref{night:P3K.94}, \eqref{iv:eq:K94:EU2}--\eqref{iv:eq:K94:EU3} and the following component calculation, gives the complete vertical divisor
\(\operatorname{div}_{\rm vert}B_6=3F_0-2F_\infty\).
The factor \(q/T^3\) in \eqref{iv:eq:K95:EC8} cancels it except at the selected
whole zero. For an explicit parameter-divisor test use the ordinary section
\[
 \sigma(w)=
 \bigl(X,Y,T\bigr)=
 \bigl(D^2,D^3\sqrt{3+r(w)},D^3\bigr),
\]
which is the inverse image of \((x,y,t)=(1,\sqrt{3+r},1)\).
At \(w=0\) the source coefficients and multiples of \(G\) are
rational, whereas \(\sqrt{10/3}\) is irrational. This section
therefore avoids all horizontal Miller divisors there; its
selected factor is also nonzero since \(q=-26\) and \(T=-27\).
Shrinking preserves those conditions. Evaluation on \(\sigma\)
shows that the parameter divisor \(w=0\) has order zero.
The resolved total source is smooth. The rational Hom
map and its inverse therefore extend at the remaining
codimension-two loci by their zero valuations at every height-one
prime. This carries the actual Hom coefficient on the entire
ordinary exterior; no parameter scalar is inserted.

At infinity put \(q_\infty=z^2\). The original quadratic root is
\begin{equation}\label{iv:eq:K95:EC16}
Y'^2=X'^3+z^2(rX'^2+X'+1),\quad G'=(0,z),
 \quad\mathfrak D(z,X',Y')=(-z,X',-Y').
\end{equation}
With \(c=\sqrt{1+X'+rX'^2}\), the coordinates
\(U'=Y'-zc,V'=Y'+zc\) obey \(U'V'=X'^3\) and
\(z=(V'-U')/(2c)\). The outer resolution charts and their
maps to this product are
\[
 U'=\xi_0,\quad X'=\xi_0\eta_0,\quad V'=\xi_0^2\eta_0^3,
 \qquad
 V'=\upsilon_0,\quad X'=\upsilon_0\omega_0,\quad
 U'=\upsilon_0^2\omega_0^3 .
\]
Their overlaps with the middle chart have inverse pairs
\[
 (a,b)=(\eta_0^{-1},\xi_0\eta_0^2),\quad
 (\xi_0,\eta_0)=(a^2b,a^{-1}),
\]
\[
 (a,b)=(\upsilon_0\omega_0^2,\omega_0^{-1}),\quad
 (\upsilon_0,\omega_0)=(ab^2,b^{-1}).
\]
The middle chart itself is
\begin{equation}\label{iv:eq:K95:EC17}
X'=ab,\quad U'=a^2b,\quad V'=ab^2,\quad
 z=ab(b-a)/(2c),\quad Y'=ab(a+b)/2.
\end{equation}
The deck is \((a,b,z)\mapsto(-a,-b,-z)\), a self-inverse map.
For the translation set
\[
\begin{aligned}
 K_{\rm tr}&=1+\frac{b(b-a)(1+rab)}{2c(c+1)},\\
 F_{\rm tr}&=1-\frac{ab(1+rab)(K_{\rm tr}+1)}{2c(c+1)}
                -\frac{ra b^2(a-b)}{4c^2},\\
 X_+&=a(a-b)F_{\rm tr},\qquad
 c_+=\sqrt{1+X_++rX_+^2},\\
 H_{\rm tr}&=K_{\rm tr}
             +\frac{b(a-b)(1+rX_+)}{2c(1+c_+)} .
\end{aligned}
\]
The functions \(K_{\rm tr},F_{\rm tr},H_{\rm tr},c_+\) have
value one at the central origin; \(X_+\) is the target coordinate
and has value zero. These are the functions of
\eqref{iv:eq:K94:EU5} under the coordinate-name map
\((X,Y,X_{\rm target})\mapsto(X',Y',X_+)\), with the inverse
given by those same coordinate identities.
Translation by \(G'\) and by \(-G'\) are
\[
 t_{G'}(a,b)=
 \left((b-a)F_{\rm tr}/H_{\rm tr},-aH_{\rm tr}\right),
\]
\[
 t_{-G'}(a,b)=
 \left(-bH_{\rm tr}(-b,-a),
       (a-b)F_{\rm tr}(-b,-a)/H_{\rm tr}(-b,-a)\right).
\]
Indeed \(J(a,b)=(-b,-a)\) is an involution fixing \(z\) and
negating \(Y'\), and \(t_{-G'}=Jt_{G'}J\).
The two compositions are the identity on the dense smooth group
locus, hence throughout these holomorphic charts. Their denominators
remain units on the entire small disc about \(r=1/3\).
They agree with the group charts on the other parts of the resolved
root, and the unit formulas commute with \(\mathfrak D\).

The half-division is the section
\(R=2G'-[2]^{-1}(3G')\), where \([2]^{-1}\) is its convergent
identity-component inverse with derivative \(1/2\).
Translation by the small division section is the flow of the
invariant vertical field with its analytic Lie coefficient; the
negative coefficient gives the inverse flow. Composing with two
of the displayed \(G'\) translations constructs \(t_R\), and
reversing these maps constructs \(t_{-R}\).
The equality \(2R=4G'-3G'=G'\) and uniqueness of the formal
inverse give \(\mathfrak D R=R\). Its central component label is
two, as in the root construction of \cref{night:P3K.94}.

Blow up the four deck fixed points: the triple point, the two
outer-chart origins and \(O\). Each has derivative \((-1,-1)\);
on its blowup the deck fixes the exceptional curve and negates
the normal coordinate, so the quotient is smooth.
Write \(\beta:\Gamma\to\widetilde E_{\rm root}\) for this blowup
and \(\pi:\Gamma\to\widetilde E_{\rm source}\) for its
quotient/source map. The generic coordinate formula is
\[
 (z,X',Y')\longmapsto(q_\infty,x_0,y_0)
                     =(z^2,z^2X',z^3Y').
\]
The inverse on the quotient sends \((q_\infty,x_0,y_0)\) to
the deck class of \((z,x_0/z^2,y_0/z^3)\), \(z^2=q_\infty\).
Changing \(z\) to \(-z\) gives exactly its deck mate.
The three strict reduced-fibre components and four exceptional
images have square \(-2\); their multiplicities are respectively
two, three at the triple exceptional image, and one at the three
outer images. Thus this is the minimal \(IV^*\) resolution.
The quotient/source morphism between the smooth minimal resolutions
has no exceptional \((-1)\)-curve, so its inverse extends the
displayed generic map. These are the common-graph maps of
\cref{night:P3K.94}.
At the zero-section blowup the two section equations are
\(\tau'=zv_0\) and \(\tau'-\tau'(6G')=z(v_0-L_6(s,q_\infty))\),
where \(L_6(s,0)=-s\). The actual point-line arrow is
\begin{equation}\label{iv:eq:K95:EC18}
\frac{\tau'}{\tau'-\tau'(6G')}=
          \frac{v_0}{v_0-L_6(s,q_\infty)}.
\end{equation}
Both numerator and denominator contain the same \(z\); their
ratio and its reciprocal identify the corresponding Cartier
frames. On the complement of the two sections the map is the
identity on the canonical rational section, with identity inverse.
It follows that
\(\beta^*\mathcal O((6G')-(O))=\pi^*M_6\), including every
exceptional coefficient. The source and target translations preserve
these frame equations. On the root the full selected coefficient
is \(B_0=h_\infty z^{-2}B'_6\),
\(h_\infty=1-t_c(r)z^2\). This is invertible on every reduced-IV
component by the root divisor computation in \cref{night:P3K.94},
\eqref{iv:eq:K94:EU9}--\eqref{iv:eq:K94:EU9a}.
In the matched central Cartier frame \(B'_6/z^2\to4\),
so the complete coefficient has value \(4h_\infty\).
This value is retained in the following norm construction.

Choose the lift \(F\) of \(t_{-R}\) given by the transported
Hom evaluation, and define its commutator coefficient by
\(\mathfrak D F\mathfrak D^{-1}=c_FF\).
Ratios of lifts are base units because the source fibres are
compact and connected. The central point line is trivial, and
these commuting central source maps have constant line multipliers,
so \(c_F(0)=1\). Applying the deck twice gives
\(c_F(-z)c_F(z)=1\). Its logarithm fixed by \(\log c_F(0)=0\)
is odd. Hence the coefficient change
\(F_1=e^{(\log c_F)/2}F\), reversed by \(e^{-(\log c_F)/2}\),
satisfies
\(\mathfrak D F_1\mathfrak D^{-1}
 =e^{-(\log c_F)/2}c_FF=F_1\).
The invariant unit \(\beta_0=B_0/F_1^2\) has its analytic square
root fixed at the full reference map. Then
\begin{equation}\label{iv:eq:K95:EC19}
F_2=\beta_0^{1/2}F_1,\quad
 A_0=(-1)^dF_2^n\mathfrak D,\quad A_0^2=B_0^n,
 \qquad B=R_\lambda^2 B_0,\quad A=R_\lambda^n A_0.
\end{equation}
Here \(R_\lambda^2=\lambda\) is fixed, including its complex
phase, and \(d\) represents the prescribed character modulo two.
The square root of \(\beta_0\) is deck invariant: the ratio of
its deck transform to itself is a constant sign, equal to one at
\(z=0\). Therefore \(F_2^2=B_0\),
\([F_2,\mathfrak D]=1\), and the displayed norm identities
hold as actual maps. Their inverses are
\[
 B_0^{-1}=F_2^{-2},\qquad
 A_0^{-1}=\mathfrak D^{-1}F_2^{-n}(-1)^d,\qquad
 B^{-1}=B_0^{-1}R_\lambda^{-2},\qquad
 A^{-1}=A_0^{-1}R_\lambda^{-n}.
\]
Each coefficient change has the reciprocal coefficient as inverse.

Under \eqref{iv:eq:K95:EC15}, the root coordinates have the literal comparison
\begin{equation}\label{iv:eq:K95:EC20}
z_{\rm old}=D^{3/2}z_{\rm new},\quad
 X'_{\rm old}=D X'_{\rm new},\quad
 Y'_{\rm old}=D^{3/2}Y'_{\rm new}.
\end{equation}
The inverse multiplies the three coordinates by
\(D^{-3/2},D^{-1},D^{-3/2}\), respectively.
The square root uses the fixed logarithm of the unit \(D\).
The transformed root equation is
\[
 Y_{\rm new}'{}^2=X_{\rm new}'{}^3
  +z_{\rm new}^2\bigl((3-2w^2)X_{\rm new}'{}^2
                         +DX_{\rm new}'+1\bigr).
\]
For the affine source map \eqref{iv:eq:K95:EC15} the
Miller weights are \(D^{-1},D^{-2},D^{-5}\), and
\(B_{6,\rm old}=D^{-6}B_{6,\rm new}\). Since
\((t-t_c)/t^3=D^6 q/T^3\), the complete suspension coefficient
is unchanged. On the root the respective Miller weights are
\(D^{1/2},D,D^{5/2}\), so
\(B'_{6,\rm old}=D^3B'_{6,\rm new}\).
The factor \(z_{\rm old}^{-2}=D^{-3}z_{\rm new}^{-2}\)
cancels this last weight in \(B_0\).
The Cartier ratio \eqref{iv:eq:K95:EC18} carries both numerator
and denominator: explicitly
\(\tau'_{\rm old}=D^{-1/2}\tau'_{\rm new}\) and
\(\tau_{0,\rm old}=D^{-2}\tau_{0,\rm new}\), consistently with
\(\tau'=z\tau_0\). Also
\(1-t_{c,\rm old}z_{\rm old}^2=1-vz_{\rm new}^2\).
The fixed logarithm of \(D\), the source/root maps and
these Cartier coefficients are periodic over the \(w\)-disc,
with the prescribed finite root and scalar phase.

For the annular map, work in
the current height \(T\), put \(q_\infty=T^{-1}\), and retain
\(t_c(w)=v=w^2-1\) and \(h_\infty=1-t_c(w)z^2\). On a fixed
smooth cap annulus choose the same two angular sectors and reference
ordinary-to-cap map as in that construction. Its actual
\(I_z\) is the source/root and Cartier map \eqref{iv:eq:K95:EC18}, transported by
\eqref{iv:eq:K95:EC20}. In the matched point-line frame it sends
\[
 (q_\infty,x_0,y_0;\xi_{\rm lin})\longmapsto
       (z,x_0/z^2,y_0/z^3;\xi_{\rm lin}),\qquad z^2=q_\infty;
\]
its inverse is the source map \(\pi\) with the inverse frame
identification. In particular \(I_{-z}=\mathfrak D I_z\), and the
root notation for the suspension means
\(I_z B_\lambda I_z^{-1}=\lambda B_0\).

Here is the rigidified extension-group coordinate used by the
annular formula. For a local period basis \((\omega_1,\omega_2)\)
of the invariant differential set
\(\zeta=\zeta_{\rm raw}/\omega_1,\ \tau=\omega_2/\omega_1\);
the inverse is \(\zeta_{\rm raw}=\omega_1\zeta\).
Let \(a_6\) be the Abel coordinate of \(6G'\). In these coordinates
the flat-line coefficient of its canonical rational section is
\[
 C_\theta(\zeta)=c_0
       \frac{\vartheta(\zeta-a_6;\tau)}{\vartheta(\zeta;\tau)}.
\]
The multiplier \(c_0\) is the comparison with the given rigidification,
including \eqref{iv:eq:K95:EC18} and the two Miller factors. Multiplication by
\(C_\theta\), with reciprocal inverse, sends the rational Cartier
coefficient to the flat-line coefficient. Its zero and pole divisors
are the two indicated point sections, so this is a holomorphic
map of those typed line charts. The period maps are
\[
 (\zeta,V)\mapsto(\zeta+1,V),\qquad
 (\zeta,V)\mapsto(\zeta+\tau,e^{2\pi i a_6}V).
\]
Thus the Lie cover is the additive \((\zeta,\ell)\)-plane,
\(V=e^{2\pi i\ell}\), with lattice
\((1,0),(\tau,a_6),(0,1)\).
The inverse uses \(\log V/(2\pi i)\) modulo the last period.
The coefficient of an extending translation lift is periodic in
this flat frame and nonzero on the compact elliptic fibre,
so it is constant there. These lifts act by translations of
the additive cover and commute. The deck map is the induced
linear map \(\mathfrak D_*\), since the rigidification is the
pullback of the ordinary one by \(I_z\).
In this specific Lie cover set
\begin{equation}\label{iv:eq:K95:EC21a}
\begin{gathered}
 s_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\qquad
 z_\alpha=e^{\pi i s_\alpha},\qquad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac d2,\\
 f_\alpha=\operatorname{Log}_\alpha F_2
       =(-a_\alpha(R),\ell_\alpha),\qquad
 b_\alpha=\operatorname{Log}_\alpha B .
 \end{gathered}
\end{equation}
The source Abel integral \(a_\alpha(R)\) and the line logarithm
\(\ell_\alpha\) belong to the same extension group. The latter
retains the two \(r_6\) factors, \(h_\infty\), and the selected
square root of \(\beta_0\) in \eqref{iv:eq:K95:EC19}. Thus exponentiation is
the full source/line arrow in those matched Cartier frames.

Write \(s_\beta=s_\alpha+k_{\alpha\beta}\) and
\[
 f_\beta=\mathfrak D_*^{k_{\alpha\beta}}f_\alpha+
                         \Pi_{\alpha\beta}.
\]
Here \(\Pi_{\alpha\beta}\) is the actual transported source/line
period, with the integer coefficients fixed at the given reference
parameter \(w_*\). Retain also its reference suspension integers
\(j_{\alpha\beta}\) and full integral period vectors
\(\Lambda_{\alpha\beta}\). The coefficients are fixed while the
period functions themselves vary holomorphically with \(w\).
The ordinary-to-cap map is
\begin{equation}\label{iv:eq:K95:EC21b}
\begin{split}
 \Phi_\alpha
   &=\operatorname{Exp}\bigl(
       n s_\alpha f_\alpha+s_\alpha c_\lambda\delta+
                         h_\alpha\bigr)I_{z_\alpha},\\
 h_\beta-\mathfrak D_*^{k_{\alpha\beta}}h_\alpha
   &=-n s_\alpha\Pi_{\alpha\beta}
          +j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}.
 \end{split}
\end{equation}
These are the annular formulas of \cref{night:P3K.94} applied
to the displayed root, Cartier, period and character maps
\eqref{iv:eq:K95:EC18}--\eqref{iv:eq:K95:EC20}.
In particular its source displacement is
\(-n s_\alpha a_\alpha(R)\), and its scalar includes
\(R_\lambda^{n s_\alpha}\exp(\pi i d s_\alpha)\).

Construct the correction in \eqref{iv:eq:K95:EC21b} as follows. Use \(I_z\) to put its Lie vectors into
the ordinary Lie bundle on the fixed annulus and its invariant
differential/rigidified-line frame. Extend the entire reference
\(h_\alpha(w_*)\) to \(h_\alpha^0\) in that frame. Subtract its
difference from the right side of \eqref{iv:eq:K95:EC21b}, obtaining the additive
overlap vector \(E_{\alpha\beta}\), zero at \(w_*\).
For a fixed sector partition of unity put
\(k_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta}\).
Then \(k_\beta-k_\alpha=E_{\alpha\beta}\), and
\(\bar\partial k_\alpha\) is a single vector-valued form \(\omega\).
With a fixed cutoff on a slightly larger annulus use
\begin{equation}\label{iv:eq:K95:EC21c}
v_{\rm CG}(q_\infty,w)=\frac1\pi\int
      \frac{\omega(\zeta,w)}{q_\infty-\zeta}\,dA(\zeta),
 \qquad h_\alpha=h_\alpha^0+k_\alpha-v_{\rm CG}.
\end{equation}
On the protected annulus \(\bar\partial v_{\rm CG}=\omega\).
This is holomorphic in \(w\), zero at \(w_*\), and solves the
specified overlap equation. Finite averaging is applied only to
these vector cochains; it preserves the fixed lattice cocycle,
character and complete reference map. Substitution in \eqref{iv:eq:K95:EC21b}
leaves, after subtracting the \(k_{\alpha\beta}\)-fold actual cap
action, exactly \(j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}\).
Hence the full quotient arrows satisfy
\begin{equation}\label{iv:eq:K95:EC21}
\Phi_\beta=A^{k_{\alpha\beta}}B^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad \Phi_\alpha B=B\Phi_\alpha .
\end{equation}
Writing
\(L_\alpha=n s_\alpha f_\alpha+
s_\alpha c_\lambda\delta+h_\alpha\), the typed inverse is
\[
 \Phi_\alpha^{-1}
   = I_{z_\alpha}^{-1}\circ\operatorname{Exp}(-L_\alpha).
\]
The negative Lie translation is applied in the root line first;
then \(I_{z_\alpha}^{-1}\) returns to the ordinary line.
The two compositions are the identity because addition by
\(L_\alpha\) and \(-L_\alpha\) is inverse in the same Lie cover.
Both norm signs retain the fixed factor \(R_\lambda^n\)
and their actual finite character. All these maps are single valued
over the \(w\)-disc, so their continuation has identity closing.
At the reference parameter the Cauchy correction is zero, so
this is the given complete reference map.
For the reflection in the \hyperref[iv:proof:K95:vertical]{vertical-fan step},
perform this exterior/root and
annular construction first on the disc \(\zeta=w^2\), with
reference \(\zeta_*=w_*^2\), and then pull it back by that exact
map. The source equation, \(G\), \(t_c=v\), \(D\), \(I_z\), and
all root/Cartier units above are holomorphic in \(\zeta\).
Choose the reference extensions \(h_\alpha^0\), period sections,
and Cauchy operator on that disc. The resulting complete
ordinary-to-cap arrow is literally even in \(w\) in these
original source coordinates. Its expression in the two ordered
selected Tate markings is then related by the exact reflection
arrow in that step, carrying this same cochain.

The ordinary and cap quotients are proper uniformly on the closed
parameter disc. On their finite source charts away from the selected
zero the actual line maps and their inverses are bounded in fixed
Hermitian metrics. Choose the original fixed \(|R_\lambda|\) below
their common strict-contraction threshold. The generator relation
in the cap is identified by the exact maps
\[
 \mathbb Z^2/\mathbb Z(2,-n)\longrightarrow\mathbb Z,\quad
 [(i,j)]\longmapsto ni+2j,\qquad
 k\longmapsto[(nk,0)].
\]
Their compositions are the identity: the difference on \((i,j)\)
is an integral multiple of \((2,-n)\), since \(n^2=1\).
Denote the resulting primitive cap generator by \(H_{\rm cap}=A^n\).
It satisfies \(H_{\rm cap}^2=B\), \(H_{\rm cap}^n=A\);
the inverse generator is \(A^{-n}\), and the scalar factor
in the positive direction is the fixed \(R_\lambda\).
The full remaining coefficients have a common bound on the
compact root tube. A norm shell for this strict contraction is
compact, and no nonzero power can equal a unit circle rotation.
This proves freeness and properness with the prescribed character
for both norm signs. The selected toric family on the compact punctured
w-circle has its finite union of protected period fundamental
regions. On the exterior of the selected disc the smooth charts,
the root resolution and these compact shells give a proper smooth
family over the entire w-disc, with the actual source/line boundary
marking \eqref{iv:eq:K95:EC21}.

\item \emph{The reference sphere and its orbit pair.}\label{iv:proof:K95:orbit}

The reference completed E6 member is the sphere of \cref{night:P3F.41}
with datum \((a,b,m,n)=(6,1,2,n)\), \(n=\pm1\), and the
selected-zero Hom section \eqref{iv:eq:K95:EC8}.
To compare it with the present source, join the marked value
\(\rho=w^2/(w^2-3)\) to \(\rho=-1\) by an arc whose interior
avoids \(0,1,-1,\tfrac12,-\tfrac12\). The coordinate identities are
\[
 r=(1-\rho^2)/3,\qquad
 w^2=\frac{3\rho}{\rho-1},\qquad D=\frac3{\rho-1}.
\]
Choose a contractible tubular neighbourhood and the ordered-node
square root on it. The Miller/Cartier formulas,
\eqref{iv:eq:K95:EC18}--\eqref{iv:eq:K95:EC21}, and their inverses give the completed family
on that tube. At the endpoint \(\rho=-1\), \(r=0\), the
unselected-III extension of \cref{night:P3K.94} is the E6-B
source of \cref{night:P3F.41}. The fixed sufficiently small scalar
makes this a proper compact family along the arc, carrying the
entire reference cochain and prescribed character.
Average a boundary-tangent horizontal field over the physical circle
and integrate it along the arc. Its time map
\(\Psi_\gamma:X\to X_{\rho=-1}\) carries these source, line and
cap markings. Integration along the reversed arc is its inverse.
This interval transport identifies the reference member \(X\)
with the supplying sphere.

The physical circle is free on the ordinary part. In the quadratic
cap the primitive generator \(H_{\rm cap}=A^n\) satisfies
\(H_{\rm cap}^2=B\) and \(H_{\rm cap}^n=A\), and strict
contraction prevents a nonzero \(H_{\rm cap}\)-power
from agreeing with a unit physical-circle rotation.
The standard cusp fan has edge directions
\(\pm e_1,\pm e_2,\pm(e_1-e_2)\). The determinants with the
physical cocharacter \(e_2\) are \(\pm1\) off the vertical
edges, whose period quotient is one fixed curve \(F=\mathbf P^1\).
Its two charts are
\begin{equation}\label{iv:eq:K95:EC25a}
c_0'=Zc_0,\quad c_1'=Zc_1,\quad Z'=Z^{-1},
 \qquad q=Zc_0c_1=Z'c_0'c_1',
\end{equation}
with weights \((-1,+1,0)\). The inverse is
\(Z=(Z')^{-1},\ c_i=Z'c'_i\), and substitution preserves \(q\).
This is the fixed-normal input of
\cref{night:P3F.7,night:P3F.8}, with its physical circle generator.

The self-inverse coefficient map
\((c_0,c_1)\mapsto(\overline{c_0},c_1)\) conjugates the
negative-weight line. Its complex bundle is
\(\mathcal O(1)\oplus\mathcal O(-1)\). Its clutch
\(\operatorname{diag}(Z,Z^{-1})\) has the SU(2) filling
\[
 \begin{pmatrix}
 \sin(\pi s/2)e^{i\phi}&-\cos(\pi s/2)\\
 \cos(\pi s/2)&\sin(\pi s/2)e^{-i\phi}
 \end{pmatrix},\qquad 0\le s\le1 .
\]
At \(s=0\) this is the constant
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\);
the path \(\exp((1-t)\pi J/2)\) joins \(J\) to the identity.
A smooth collar reparametrization combines these matrices into
the bundle trivialization. Their conjugate transposes give its
inverse. This supplies the real product tube \(F\times D^4\).
In this trivialization put
\(\mathcal E=X\setminus\operatorname{int}(F\times D^4)\) and
\(\mathcal P=\mathcal E/S^1\). The boundary quotient is
\begin{equation}\label{iv:eq:K95:EC25b}
\partial\mathcal E=S^2_F\times S^3
       \longrightarrow S^2_F\times S^2_{\rm mer}.
\end{equation}
The Hopf map on the second factor retains the physical circle
and the oriented normal meridian.

Since \(X\cong S^6\), integral Alexander duality gives the
homology of \(S^3\) for \(\mathcal E\), and codimension-four
general position gives \(\pi_1(\mathcal E)=0\).
Mayer--Vietoris for \(X=\mathcal E\cup(F\times D^4)\) identifies
\(H_3(\partial\mathcal E)\to H_3(\mathcal E)\) as an isomorphism.
Its restriction to a normal \(S^3\) is the Hopf bundle, so
fibre integration is the primitive meridian Euler generator.
Naturality in the integral Gysin sequence therefore makes
\(H^3(\mathcal E)\to H^2(\mathcal P)=\mathbb Z e\)
an isomorphism. The same sequence gives
\(H^3(\mathcal P)=H^4(\mathcal P)=0\), and the homotopy
sequence gives \(\pi_1(\mathcal P)=0\).
Here \(e=c_1(M)\) is primitive and evaluates as \(-1\) on the
positive projective meridian; the dual \(U\) has \(c_1(U)=-e\)
and value \(+1\). Both have zero \(S^2_F\) coefficient by
\eqref{iv:eq:K95:EC25b}. These signs are the tautological/dual coefficient
conventions realized explicitly in \eqref{iv:eq:K95:EC24}.

For \(Y=\mathcal P\cup(F\times D^3)\), the degree-two
Mayer--Vietoris map, with boundary basis
\((F,\mathrm{meridian})\) and target basis
\((\mathcal P,\mathrm{tube})\), is
\begin{equation}\label{iv:eq:K95:EC25c}
\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
Its determinant is one and its integral inverse is
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
The boundary \(H_4=\mathbb Z\) maps to zero and supplies
\(H_5(Y)=\mathbb Z\); the other intermediate groups vanish.
Van Kampen gives \(\pi_1(Y)=0\). The \(\Theta_5=0\) and
Haefliger applications, with their stated primary locators in
\cref{night:P3F.7,night:P3F.8}, give a diffeomorphism \(Y\to S^5\)
followed by an ambient isotopy carrying \(F\) to the standard
\(S^2\). Their composition is the map of orbit pairs; its
inverse is the reversed ambient flow followed by the inverse
diffeomorphism.

On the free complement the actual Hopf bundle has this primitive
Euler class. Its bundle comparison with the fixed normal product
is multiplication by a nonzero section of the ratio line,
with reciprocal inverse. On \(S^2\times S^2\) the ratio of
the two boundary maps is a circle gauge \(g_\partial\).
It has a global logarithm because
\(H^1(S^2\times S^2;\mathbb Z)=0\). Multiplication by
\(\exp(\chi\log g_\partial)\) for a collar cutoff \(\chi\)
matches the maps, and multiplication by its reciprocal reverses
that adjustment. These are the equivariant reference maps used
in \eqref{iv:eq:K95:EC24}--\eqref{iv:eq:K95:EC25}.

\item \emph{The ambient product and embedded normalization trace.}\label{iv:proof:K95:trace}

On the source region containing the selected pair, \eqref{iv:eq:K95:EC3} gives a
smooth threefold. The section defining the suspension translation
lies in the smooth group at the central cusp. Divide its central
value by a sufficiently large integer, extend that division section
by the inverse function theorem, take its small-group logarithm,
and multiply that logarithm by the same integer. The exponential
is the actual section by the group law and uniqueness.
The invariant vertical field in the original source coordinates is
\[
 2Y\partial_X+
 \{3X^2+2(3-2w^2)X+DT\}\partial_Y .
\]
It extends through the cusp and vanishes there. Its time maps
with this Lie coefficient give the source translation isotopy;
the negative time coefficient gives its inverse.
The nonzero line lift \(B_{\rm sel}/q\) has the same construction
in the rigidified line extension. Its logarithm has the prescribed
value at the central multiplier \(-64\). The inverse line isotopy
uses the negative of that logarithm, so its scalar is retained.
Over a real suspension coordinate \(\gamma\), the untwisting is
the time-\(\gamma\) source/line map, with inverse the
time-\(-\gamma\) map and \(\gamma\) unchanged.

At the node use the orbit coordinates of \cref{night:P3F.9}:
\[
 2b=r-|y_0|^2/r,\qquad
 2b'=|x_0|^2r-r^{-1},\qquad
 \frac{db'}{db}=
 \frac{|x_0|^2+r^{-2}}{1+|y_0|^2r^{-2}}>0 .
\]
On the first chart the inverse positive radius is
\(r=b+\sqrt{b^2+|y_0|^2}\); on the second it is
\(r=(\sqrt{b'^2+|x_0|^2}-b')^{-1}\), on their respective
positive-radius domains. They agree with the quotient overlap.
For the global increasing coordinate use the unique positive root
of
\[
 |x_0|^2r-|y_0|^2/r
       +2\epsilon_0(r-1)/(r+1)=0
\]
as its zero section, and integrate the positive complete vertical
field of \cref{night:P3F.9}. The coordinate map takes a point to
its source point and its flow time; its inverse applies that
flow time to the zero section. Its metric and outside collar are
the prescribed ones, including the full period norms.

This coordinate gives a real gamma lift on a common short arc:
the branch \(S=-w\) is lower and \(S=w\) is upper in the marked
coordinate \(Z\). The two full-period node transitions compose to
the identity on the ordered \(w\)-cover. A nonzero suspension deck
power would change the norm by a strictly contracting factor and
therefore cannot occur in this identity.
The exterior and cap logarithms extend over the disc by the
preceding construction. Choose the horizontal field on those
pieces tangent to their common boundary and glue it to this
source-product arrow. Its flow gives the smooth ambient orbit-body
product \(Y\times D_w\), whose reference orbit pair was just
identified. Reverse flow gives the inverse product map.

On the normalization, the fractional source translation is
\begin{equation}\label{iv:eq:K95:EC22}
T_t(S,w)=
 \frac{(1+g_t)S+(1-g_t)w}
      {((1-g_t)/w)S+(1+g_t)},\qquad
 g_t=\exp(t\log g).
\end{equation}
This is the conjugate of \(Z\mapsto g_t Z\) by
\(Z=(S-w)/(S+w)\); its inverse is \(T_{-t}\).
Writing \(g_t=1+wh_t\), the exact difference is
\[
 T_t(S,w)-S=\frac{h_t(S^2-w^2)}{2+h_t(w-S)}.
\]
Both branches are fixed, and its derivative is
\(I+O(|S|+|w|)\), uniformly for the bounded times used here.
On a common small ball its derivative error has norm less than
one half. The ambient map
\((S,w,\gamma)\mapsto(T_\gamma(S,w),w,\gamma)\)
has the explicit inverse
\((S',w,\gamma)\mapsto(T_{-\gamma}(S',w),w,\gamma)\).
The branch-fixing isotopy \(T_{\alpha\gamma}\),
\(0\le\alpha\le1\), consequently carries the actual source shear.

In the universal real gamma cover use the height
\[
 h_\gamma(S,w)=
 \frac{\operatorname{Re}(S\overline w)}
      {\sqrt{|S|^2+|w|^2}} .
\]
At the two branches its
values are \(\pm |w|/\sqrt2\). Multiply by a fixed small
\(\eta>0\), and interpolate with the actual graph height by
a convex combination, fixed on the outer parameter collar.
Both endpoint differences have the same strict positive sign.
The source map is injective away from that double pair, and
two heights in the common arc differ by less than a gamma period.
The interpolation therefore consists of embeddings. Extending
its velocity to a tube and then by a cutoff gives the ambient
isotopy; the reverse-time flow is its inverse.
Inside the ball to be removed, replace the height by a smooth
polynomial cutoff with bounded first derivative. This preserves
the graph and its normal comparison on the retained cobordism.

Remove \(B_f=f^{-1}(B^6_\epsilon)\) from
\(\mathbf P^1\times D_w\), and call the resulting normalization
cobordism \(W\). Along a positive ray \((S,w)\mapsto(tS,tw)\)
the squared norm of \(f\) is
\[
 t^4|S^2-w^2|^2+
 t^6|S(S^2-w^2)|^2+t^2|w|^2.
\]
Its derivative is strictly positive away from the origin.
Each ray therefore meets \(L_\epsilon=f^{-1}(S^5_\epsilon)\)
once, and radial projection gives an orientation-preserving
diffeomorphism to \(S^3\). Its inverse sends a unit ray to
the unique positive solution of the displayed norm equation.
Radial interpolation fixed near a smaller ball identifies
\(B_f\) with the oriented four-ball.

Use the rounded ambient product
\(B^6_\epsilon\times[-2\eta\epsilon,2\eta\epsilon]\).
Since \(|h_\gamma|\le |w|\le\epsilon\) on \(B_f\),
the graph misses its flat caps and corners. Its inner boundary
is exactly
\[
 (f,\eta h_\gamma):
 L_\epsilon\longrightarrow
 S^5_\epsilon\times(-2\eta\epsilon,2\eta\epsilon).
\]
Choose the orientation-preserving stereographic chart
\(\psi\) of \cref{night:P3F.55}. Explicitly, after an
orientation-preserving orthogonal map taking its pole to
\(\epsilon e_6\), it is
\(\psi(x)=\epsilon(x_1,\ldots,x_5)/(\epsilon-x_6)\).
Its inverse before undoing that orthogonal map is
\[
 u\longmapsto
 \left(\frac{2\epsilon^2u}{|u|^2+\epsilon^2},
       \frac{\epsilon(|u|^2-\epsilon^2)}{|u|^2+\epsilon^2}\right).
\]
Thus the cylindrical chart of this rounded six-sphere sends the
inner boundary to the literal lifted-link map
\((\psi f,\eta h_\gamma)\) of \cref{night:P3F.55}.
Its complex domain orientation and branch-height order agree.
The outer boundary remains the original fixed-sphere trace,
with all exterior maps supplied above.

\item \emph{The circle line, cap clutches and reference return.}\label{iv:proof:K95:normal}

On \(\mathbf P^1\times D_w\) the pulled-back point line is
\(\mathcal O((S_6(w))-(\infty))\). A nowhere-zero section of this
line is
\[
 e_6(S,w)=-\frac1{S-S_6(w)}.
\]
The minus sign retains the zero-section coordinate:
\(\tau=-X/Y=-(S^2-1)/(S(S^2-w^2))\) satisfies
\(e_6/\tau\to1\) at \(S=\infty\).
Thus \((S,w,c)\mapsto c\,e_6(S,w)\) and
\(v_p\mapsto v_p/e_6(S,w)\) are inverse bundle maps, including
both divisor charts. Expressing the given source-line lift in
this frame is its conjugation by these two maps. Its reference
value and the full Hom isotopy above are thereby retained.

Put \(x=S-w,\ y=S+w,\ Z=x/y\). The determinant normal
isomorphism obtained from the covector in \eqref{iv:eq:K95:EC6} is
\begin{equation}\label{iv:eq:K95:EC23}
L=\mathcal O(-D_+-D_-),\qquad
 E=\mathcal O(D_+)\oplus\mathcal O(-D_-),\qquad
 \det E\xrightarrow{\ x/y\ }\mathcal O .
\end{equation}
The Cartier generators of \(E\) are \((1/x,y)\), whose wedge
is \(y/x\), so the determinant arrow sends their wedge to one;
its inverse multiplies by \(y/x\). The normal line is exactly
\(\operatorname{Hom}(\mathcal O(D_+),\mathcal O(-D_-))\),
with generator \(xy\).
The graph-normal comparison sends a normal representative to
its source-normal and gamma components. Its remaining tangent
term is a triangular shear; subtracting that shear is its
inverse, and linear contraction of the shear gives the relative
normal homotopy.

The map \([x:y]:W\to\mathbf P^1\) is defined everywhere because
its sole common zero was excised. It identifies \(E\) with
the pullback of \(\mathcal O(1)\oplus\mathcal O(-1)\).
On \(y\ne0\) its Cartier coefficient matrix is
\(\operatorname{diag}(1/y,y)\), with inverse
\(\operatorname{diag}(y,1/y)\); on \(x\ne0\) these matrices
are \(\operatorname{diag}(1/x,x)\) and
\(\operatorname{diag}(x,1/x)\).
The actual right-complex Cox coefficient map is
\begin{equation}\label{iv:eq:K95:EC24}
\mathcal C_{x,y}(a,b)=g(x,y)\overline{(a,b)},\qquad
 g(x,y)=\frac1{\sqrt{|x|^2+|y|^2}}
 \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}.
\end{equation}
It has inverse \(v\mapsto\overline{g(x,y)^{-1}v}\);
the matrix \(g\) is unitary with determinant one.
The source factor from \eqref{iv:eq:K95:EC7} is \(u_\nu=-1/(v^2+Dxy)\).
Its fixed analytic square root and reciprocal give the
extending spinor adjustment on the finite inner ball.

For every SU(2) transition \(g_0\),
\(\overline{g_0}=Jg_0J^{-1}\), where
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
Consequently
\[
 Q(a,b)=J^{-1}\overline{(a,b)}
        =(\overline b,-\overline a),\qquad Q^{-1}=-Q
\]
commutes with all those transitions and inverts the scalar
character. Its real determinant is one; on the adjoint normal
three-plane it is the antipodal map, with determinant \(-1\).
That map extends over each normal disc as \(n\mapsto-n\),
which is its own inverse.
For a general unitary coefficient matrix \(G_0\) the exact identity is
\[
 QG_0=\overline{\det G_0}\,G_0Q .
\]
Here the preceding multiplication by \(x/y\) is the explicit
determinant trivialization for the SU(2) transitions to which
commutation is applied. A remaining scalar coefficient is sent
to its complex conjugate by \(Q\); the Hermitian dual and
the cap gauge maps below carry that coefficient.

In the literal orbit chart \(y_0=v_0z_0\), with physical weights
\((-1,+1)\) and moment coordinate
\((|z_0|^2-|v_0|^2)/2\), the positive spinor is
\((\overline{v_0},z_0)\). Its nonzero-vector line is
tautological and has degree \(-1\) on the projective meridian
with the physical normal orientation. The Hermitian map
\(v\mapsto h(v,\cdot)\), with its Riesz inverse, gives the
dual line \(U=M^*\), inverts the circle character and gives
meridian value \(+1\). These are the coefficient and orientation
maps of \cref{night:P3K.42,night:P3K.68}.
After matching the product of the two normal coordinates, a
residual weight-preserving gauge is
\((c_0,c_1)\mapsto(g_{\rm n}c_0,g_{\rm n}^{-1}c_1)\),
with reciprocal inverse. Removing its positive modulus by the
corresponding positive equivariant rescaling leaves the Hopf map
\(q_H\mapsto q_H g_{\rm n}/|g_{\rm n}|\); its inverse uses the
reciprocal phase. It fixes the adjoint normal coordinate.

The outer cap map is
\begin{equation}\label{iv:eq:K95:EC25}
A_w=\begin{pmatrix}1&-w\\1&w\end{pmatrix},\qquad
 (P,q_H,w)\longmapsto
 \left(\frac{A_wPA_w^*}{\operatorname{tr}(A_wPA_w^*)},q_H,w\right).
\end{equation}
Here \(P\) is a positive semidefinite Hermitian matrix of trace
one, a model of the closed three-ball, and \(q_H\in S^3\)
is the actual Cox quaternion. Its inverse uses
\[
 A_w^{-1}=\frac1{2w}\begin{pmatrix}w&w\\-1&1\end{pmatrix}
\]
in the same trace-one formula. The denominator is positive on
the whole ball. The map is periodic on the parameter circle,
fixes the Hopf factor, and restricts on the rank-one boundary
to \((S-w)/(S+w)\). The full differential identity is
\[
 y^2dZ=2w\,dS-2S\,dw;
\]
on the relative cotangent line it is
\(y^2d_{/D_w}Z=2w\,dS\).
Thus the determinant factor \(2w\) remains in \eqref{iv:eq:K95:EC24} and
in the relative clutch. The map \eqref{iv:eq:K95:EC25} keeps the Cox quaternion,
as prescribed by its formula.

All possible outer circle gauges are retained. For the boundary
inclusion \(i:S^2\times S^1\hookrightarrow D^3\times S^1\),
the pullback
\(i^*:H^1(D^3\times S^1;\mathbb Z)\to
H^1(S^2\times S^1;\mathbb Z)\) is an isomorphism on the
parameter generator. Write a boundary gauge as
\(\exp(2\pi i(m\theta+\varphi))\), with \(m\in\mathbb Z\)
and \(\varphi\) a single-valued real function.
Extend \(\varphi\) over the ball by a collar extension and
cutoff. The same expression with that extension is the cap
map, with its reciprocal as inverse. On the inner \(S^3\)
there is no \(H^1\) term, so its logarithm extends over \(D^4\).
The inner cap is the projection-normal four-ball with the
source unit \(u_\nu\) already extended. The global anti-linear
map \(Q\) carries the dual character over both caps.

The circle line also extends over the entire excision complement.
Set \(Z'=(Y\times D_w)\setminus\operatorname{int}B^7\).
Its groups \(H^2\) and \(H^3\) vanish. The integral Thom map for
the properly embedded connected \(W\) is therefore
\[
 H^2(Z'\setminus W;\mathbb Z)\xrightarrow{\ \cong\ }
 H^0(W;\mathbb Z)=\mathbb Z,
\]
given by oriented meridian evaluation. Choose the class of
value \(+1\). On the outer complement the actual \(U\) has
that same value; the Wang sequence of the unknotted sphere
complement has no additional degree-two term.
A nonzero section of the ratio line gives the boundary
isomorphism by multiplication, with reciprocal inverse.
On the normal sphere bundle the restriction map to the outer
boundary is an isomorphism on the base \(H^2\) generator and
on the meridian generator. Thus this extending line restricts
to the precise Hopf line of \eqref{iv:eq:K95:EC23}--\eqref{iv:eq:K95:EC24}, including its
zero determinant class. The just constructed cap gauges carry
the chosen boundary isomorphisms.

Cap \(W\) by its inner \(D^4\) and the outer \(D^3\times S^1\).
The base is
\[
 \overline W=(S^2\times D^2)\cup(D^3\times S^1)
             =\partial(D^3\times D^2)\cong S^4 .
\]
Its first piece has its complex orientation; the outer cap has
negative product orientation. The coefficient arrow \eqref{iv:eq:K95:EC24},
after the global conjugation \(Q\), is the complex-linear
matrix \(g\). Trivialize the determinant-one bundle over
\(\mathbf P^1\times D_w\) by the displayed SU(2) clutch filling
on the central sphere and parallel transport along radial
parameter intervals. Its inverse is reverse parallel transport
followed by the inverse clutch trivialization. Adjust this frame
on the inner ball to the Cartier frame: their ratio is an
extending gauge, whose radial contraction and a collar cutoff
extend the adjustment. The comparison with the Cox frame is
now a map on \(W\), equal to \eqref{iv:eq:K95:EC24} on the inner boundary,
up to the already extending source unit. Pulling back the closed
SU(2) volume form and applying Stokes shows that its outer degree
equals that inner degree in the positive complex-domain orientation.
The first column of \(g\) is the normalized vector \((y,x)\).
The linear map \((S,w)\mapsto(y,x)\) has complex determinant
\(-2\), hence positive real determinant \(4\), and its boundary
map has degree one. With the positive first-column group
orientation, the tangent matrices
\[
 I=\begin{pmatrix}i&0\\0&-i\end{pmatrix},\quad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 K_0=\begin{pmatrix}0&i\\i&0\end{pmatrix}
\]
satisfy \(\operatorname{tr}(IJK_0)=2\).
Therefore
\(\int_{\mathbf P^1\times S^1}
\operatorname{tr}(dg\,g^{-1})^3=24\pi^2\).
A zero connection in the first frame is
\(-dg\,g^{-1}\) in the cap frame.
The cap boundary orientation is negative, so its relative
Chern--Simons evaluation gives
\[
 c_2(\overline E)[\overline W]
   =-\frac1{24\pi^2}\int
       \operatorname{tr}(dg\,g^{-1})^3=-1 .
\]
Conjugation preserves this number by the explicit constant
\(J\)-isomorphism. The diagonal-circle splitting with Chern
roots \(a,-a\) gives
\(p_1(\operatorname{ad}\overline E)=-4c_2(\overline E)\),
hence value \(4\).
On \(B_\nu=S(\operatorname{ad}\overline E)\), the dual-line
class \(x_U\) has fibre integral one and vertical Euler class
\(2x_U\). From
\(T_vB_\nu\oplus\mathbb R\cong
\pi^*(\operatorname{ad}\overline E)\) one obtains
\(4x_U^2=\pi^*p_1(\operatorname{ad}\overline E)\).
Since \(p_1(TS^4)=0\), the full normal-sphere pair is
\((k_U,\ell_U)(B_\nu)=(1,4)\).

The lifted link and its projection-normal plus height frame
are the exact ones of \cref{night:P3F.55,night:P3K.42}.
Its Seifert equalities are
\(3\sigma(V)+e(\nu V)^2=-4\) and
\(e(\nu V)^2-\sigma(V)=8\), giving
\(\sigma(V)=-3,\ e(\nu V)^2=5\).
The truncated Seifert surface caps by
\(D^4\times\{-\nu_1\}\) in the framed surgery manifold
\(N_e\). With the outward meridian orientation its normal
plane is the positive meridian plane. Thus the closed cycle
\(\widehat V\) satisfies
\(\operatorname{PD}(x_U)=[\widehat V]\) and
\(x_U|_{\widehat V}=e(\nu\widehat V)\).
The constant cap frame leaves its Euler square and signature
unchanged. Consequently
\[
 (k_U,\ell_U)(N_e)
 =\bigl(e(\nu V)^2,\,3\sigma(V)+e(\nu V)^2\bigr)=(5,-4).
\]
This uses the actual four-cycle and its normal-line restriction.

The oriented quotient bordism has boundary
\(-P_f\sqcup-N_e\sqcup-B_\nu\): the first sign is the
five-dimensional orbit followed by the outward parameter
radial direction, and the two inner signs are those of removed
normal discs. The anti-linear normal map and dual circle
character above carry these orientations through both collars.
Stokes therefore gives
\((k_U,\ell_U)(P_f)=-(5,-4)-(1,4)=(-6,0)\).
The physical positive family is Jin's torus for the inverse
return; reversing its parameter gives the Jin \(U\)-pair
\((6,0)\). The Hermitian dual map then gives the physical
\(M\)-pair \((-6,0)\).

For the oriented transfer write
\(L=D^4_y\times S^3_{q_H}\), \(R=S^3_y\times D^4_{q_H}\).
Let
\(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\),
which is self-inverse with determinant \(-1\), and set
\(u=q_H,\ y'=\rho_y(y)\).
The physical Hopf pieces are \(-R\) and \(-L\); their inverse
coordinate maps are \(q_H=u,\ y=\rho_y(y')\).
Their first-to-second clutch is the actual free-face return
\(\mathcal F\), and their fixed-tube face map is the identity.
Writing \(L\) first uses \(x=\mathcal F(r)\) and therefore
the inverse clutch on its second piece. Hence
\[
 \lambda_M(\mathcal F)=-\Sigma_{\mathcal F^{-1}}
                     =\Sigma_{\mathcal F}.
\]
The last equality is the cancellation of the two opposite
product collars with maps \(\mathcal F\) and
\(\mathcal F^{-1}\), whose composite is the identity.
The coefficient dual map gives the \(U\) pieces \(+R,+L\)
and the opposite oriented transfer, as in
\cref{night:P3K.68}. The delta-averaged product connection
is identical on the selected tube, so these are the free
and fixed-face maps of the physical clutched sphere.

Finally
\(A_M=(4k_M-\ell_M)/24=-1\). The native-coordinate map is
\[
 (k_M,A_M)\longmapsto
 (m_{\rm native},n_{\rm native})
       =(k_M-6A_M,6A_M),
\]
with inverse
\((m_{\rm native},n_{\rm native})\mapsto
(k_M,A_M)=(m_{\rm native}+n_{\rm native},n_{\rm native}/6)\)
on this integral source subgroup. Together with the physical
clutch class it gives the reference triple \((0,-6,-1)\),
the seed of \cref{night:P3K.71}.

\item \emph{The vertical fans and relative characteristic numbers.}\label{iv:proof:K95:vertical}

Fix an arbitrary \(j\in\mathbb Z\). The characters and period
generators of \(T_j\), with their full coefficients, are
\[
 V_j=Z^{-j}V,\quad H_j=HB^j,\quad B_j=B,\quad
 Q_j=\kappa qg^j,
\]
\begin{equation}\label{iv:eq:K95:EC26a}
\alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},
 \qquad\eta_j=\eta g^{-j}.
\end{equation}
The inverse character is \(V=Z^jV_j\); the inverse generator
change is \(H=H_jB_j^{-j},\ B=B_j\).
The source interpolation is
\(Q_t=Q\exp(tj\log g)\), \(0\le t\le1\).
Near \(xy=Q_t\), the field
\(\partial_t+j\log g\,y\partial_y\) is tangent and fixes
\(q,w\). On the outside torus prescribe
\(u+\tau_t b\mapsto u+\tau_0b\), with inverse
\(u+\tau_0b\mapsto u+\tau_t b\).
These are the marked-period coordinates on that collar.
The two horizontal fields differ by a vertical field on the
overlap, so a partition of unity, fixed on the protected
collars, gives their periodic source flow. Reverse flow is
its inverse. The \(q\)-disc may be chosen smaller for this
integer \(j\); the original scalar and suspension action stay
the same. The ordered graph-height isotopy above transports
the fixed normalization and has its reverse ambient flow.

The spinor morphism is
\[
 E\otimes\mathcal O(j(D_+-D_-))\longrightarrow E,\qquad
 v\longmapsto Z^jv .
\]
Its source Cartier generators
\(x^{-j-1}y^j,x^{-j}y^{j+1}\) go to \(1/x,y\);
multiplication by \(Z^{-j}\) reverses this map.
The determinant trivializations, adjoint normal line and
physical \(q\)-equations \eqref{iv:eq:K95:EC7} are therefore carried.
Extend the graph isotopy over the three-ball cap by its
boundary velocity with a collar cutoff, retaining the Hopf
factor in \eqref{iv:eq:K95:EC25}. The reverse flow and inverse spinor map
give the inverse on this completed quotient piece.

The full real period coordinates can be specified before
taking any characteristic class. In the logarithmic cover put
\[
 \tau=\frac{\log(\kappa q)}{2\pi i},\quad
 G_{\log}=\frac{\log g}{2\pi i},\quad
 A_{\log}=\frac{\log\alpha}{2\pi i},\quad
 S_{\log}=\frac{\log(\eta q)}{2\pi i}.
\]
A point has coordinates
\[
 \frac{\log Z}{2\pi i}=u+\tau b+G_{\log}\gamma,\qquad
 \frac{\log V}{2\pi i}=d+A_{\log}b+S_{\log}\gamma .
\]
The inverse first solves for \((b,\gamma)\) using the matrix
\(\left(\begin{smallmatrix}
\operatorname{Im}\tau&\operatorname{Im}G_{\log}\\
\operatorname{Im}A_{\log}&\operatorname{Im}S_{\log}
\end{smallmatrix}\right)\), then subtracts the corresponding
real parts to obtain \(u,d\). Its determinant has leading term
\((\log|q|)^2/(4\pi^2)\), hence is nonzero on a common small
collar. This inverse retains all unit norms and phases.
Substitution of the new characters gives exactly
\[
 (u,b,d,\gamma)\longmapsto
       (u_j,b_j,d_j,\gamma_j)=(u,b,d-ju,\gamma-jb),
\]
with inverse \((u_j,b_j,d_j,\gamma_j)\mapsto
(u_j,b_j,d_j+ju_j,\gamma_j+jb_j)\).
The \(q\)-deck is \((u,d)\mapsto(u-b,d-\gamma)\);
the positive \(w\)-deck is \((u,d)\mapsto(u+6b,d)\).
In these full coefficient frames the connections are
\[
 A_0=dd+\alpha_q\,d\gamma,\qquad
 A_j=dd_j+\alpha_q\,d\gamma_j+6j\theta\,db,
\]
\begin{equation}\label{iv:eq:K95:EC26b}
A_j-A_0=-j\{du+(\alpha_q-6\theta)\,db\}.
\end{equation}
Here \(\alpha_q,\theta\) have period one.
The deck transformations just written show directly that these
are connections on the corresponding integral circle lines.

For completeness write the extending unit logarithms as
\(f_\kappa=\log\widehat\kappa\),
\(f_\alpha=\log\alpha\), \(f_g=\log g\) and
\(f_\eta=\log\eta\), with their actual reference values.
After the angular factors of \(\kappa\) have been retained,
the four new logarithms are
\[
 f_\kappa+jf_g,\quad f_g,\quad
 f_\alpha+jf_\eta-jf_\kappa-j^2f_g,\quad f_\eta-jf_g .
\]
Multiplication by their exponentials is exactly \eqref{iv:eq:K95:EC26a};
the negative exponents give the inverse coefficient maps.
Thus the real-period construction and \eqref{iv:eq:K95:EC26b} include these
full units.

Let \(\mathcal C\) be the completed quotient piece over the
parameter circle after the displayed source and normal maps,
and \(\mathcal B=\partial\mathcal C\) its outer boundary.
The graph circle map \(b\) extends over the Lefschetz
two-handle because it is constant on its attaching vanishing
circle. A real lift near the fixed graph, modified by a
supported cutoff, makes it constant on a smaller tube.
It then extends constantly over the product cap.
Define the line \(\mathcal T\) by its coefficient clutch
\[
 (\theta,p,z_{\rm lin})\longmapsto
       (\theta+1,p,e^{2\pi i b(p)}z_{\rm lin}) .
\]
Its inverse uses \(e^{-2\pi i b}\).
The connection \(d-2\pi i\theta\,db\) descends under this
coefficient change and has real Chern curvature
\(\Xi=d\theta\wedge db\), so \(\Xi^2=0\).
The dual-line coefficient in the theta cut changes by
\(+6jb\), giving the class \(6j\Xi\).
The spinor map preserves the meridian generator; the regular
\(b\times\gamma\) torus has the integral period section;
and the \(\gamma\times\theta\) value is zero since
\(\eta_j/\eta=g^{-j}\) has its displayed logarithm.
The Thom and Mayer--Vietoris maps give
\[
 H_1(C_{\rm fibre})=\mathbb Z\langle b,\gamma\rangle,\qquad
 H_2(C_{\rm fibre})
  =\mathbb Z\langle\text{meridian},b\times\gamma\rangle .
\]
The meridian is added by excision, the primitive fixed sphere
is killed by the cap, and the parameter fixes these generators.
The Wang sequence is therefore torsion free, and these
evaluations give the entire line-class difference.

The stronger relative map, including the prescribed boundary
gauge, is
\[
 J_j:U_j\longrightarrow U_0\otimes\mathcal T^{6j}.
\]
On the integral boundary the \(q\)-commutator kills \(u\)
with coefficient one; the \(w\)-commutator is \(6u\).
Hence
\[
 H_1(\mathcal B;\mathbb Z)
       =\mathbb Z\langle\alpha_q,\theta,b,\gamma\rangle,
 \qquad
 \operatorname{im}H^1(\mathcal C;\mathbb Z)
       =\mathbb Z\langle d\theta,db,d\gamma\rangle
          \subset H^1(\mathcal B;\mathbb Z).
\]
The inclusion here is the pullback of cohomology classes.
The only possible boundary winding not supplied by these
three extending characters is the \(q\)-angle winding.

Test it on the actual free disc at \(\gamma=0\):
\begin{equation}\label{iv:eq:K95:EC26c-disc}
(q/Z_*,Z_*,1)\longmapsto
       (qZ_*^{j-1},Z_*,Z_*^{-j}),\qquad
 |Z_*|=1,\quad Z_*\text{ near }-1 .
\end{equation}
On the free chart this is
\((a,b,c)\mapsto(ab^j,b,b^{-j}c)\), with inverse
\((a',b',c')\mapsto(a'b'^{-j},b',b'^jc')\).
Their triple products equal \(q\).
The marked Cartier sections stay near the Tate point one,
so the disc avoids them and the fixed tube, uniformly on
the small \(w\)-circle. Its line coefficient \(Z_*^{-j}\)
and its reciprocal extend without zeros through \(q=0\).
The source horizontal field can be chosen zero along this
section, by adding that prescription to the same affine
partition of horizontal fields. Thus the prescribed boundary
line map extends over this disc and has zero \(q\)-angle winding.

An explicit Cech construction now gives the full \(J_j\).
Use actual unitary transitions of
\(\mathcal R_j=U_j\otimes U_0^{-1}\otimes\mathcal T^{-6j}
=\operatorname{Hom}(U_0\otimes\mathcal T^{6j},U_j)\).
Subtract an integral one-cochain from their logarithms to
kill the integral two-cocycle, whose class is zero by the
preceding evaluations. With convention
\(e_\beta=e^{2\pi i r_{\alpha\beta}}e_\alpha\), the remaining
real cocycle is solved by
\[
 a_\alpha=\sum_\nu \rho_\nu r_{\nu\alpha},
 \qquad a_\beta-a_\alpha=r_{\alpha\beta}.
\]
The frames \(e^{-2\pi i a_\alpha}e_\alpha\) agree.
Their common nonzero section is a map
\(U_0\otimes\mathcal T^{6j}\to U_j\); its pointwise inverse
is \(J_j\).
The ratio of its boundary value and the prescribed value has
zero \(q\)-winding by \eqref{iv:eq:K95:EC26c-disc}. Its other three winding
coefficients are removed by the extending functions
\(e^{2\pi i(a\theta+cb+d\gamma)}\).
The remaining real logarithm extends by a collar cutoff.
Multiplication by these functions, with reciprocal inverse,
makes \(J_j\) exactly the prescribed boundary arrow.
The supported change of the graph map near the fixed tube
is carried on the theta cut by
\(e^{2\pi i6j\theta(b-b')}\); its reciprocal reverses it.
This also specifies the line map on the cap.

The stable tangent map has an equally explicit collar form.
Put
\(\phi_\kappa=\operatorname{Im}f_\kappa/(2\pi)\),
\(\phi_g=\operatorname{Im}f_g/(2\pi)\), and
\(\alpha_Q=\alpha_q-6\theta+\phi_\kappa\).
In the coframe
\((du+\alpha_Qdb,db,d\gamma,d\alpha_q,d\theta,dr)\),
with \(dr\) outward, the complete source comparison is
\[
 G_j=I+j\phi_g E_{12}-jE_{32},\qquad
 G_j^{-1}=I-j\phi_g E_{12}+jE_{32}.
\]
The vector-frame matrix is its inverse transpose.
The full unit derivatives in the line connection have
already entered the real coefficients above.
The Maurer form is
\(\omega=G_j^{-1}dG_j=j\,d\phi_g E_{12}\), with
\(\omega^2=0\). Interpolating the actual flat connections
by \(\chi(r)\omega\) gives
\[
 F=\chi' dr\wedge\omega+(\chi^2-\chi)\omega^2,\qquad
 \operatorname{tr}(F^2)=0 .
\]
The positive orbit-coordinate and graph comparisons are
fixed on this entire collar. Thus this is its full tangent
transgression, as in \cref{night:P3K.63}.

For the remaining relative \(p_1\) pairing choose
\(U_1\Subset U_2\Subset U_3\) around the fixed tube,
with surgery and connection changes in \(U_1\).
Take the real lift \(\widetilde b\) of the original
source-product circle map \(b_{\rm ang}\) on \(U_3\).
For a cutoff \(\chi=1\) on \(U_2\), supported in \(U_3\),
and a real constant \(c\), the homotopy is
\begin{equation}\label{iv:eq:K95:EC26c-level}
b_t=b_{\rm ang}
       \exp\!\bigl(2\pi i\,t\chi(c-\widetilde b)\bigr),
 \qquad 0\le t\le1 .
\end{equation}
It is fixed on the outside boundary and ends constant
on \(U_2\). Choose a value different from \(e^{2\pi i c}\)
that is regular for the homotopy and its two endpoints.
Its preimage is the relative level cobordism.
The terminal cycle misses \(U_1\) and is identical before
and after surgery. The initial level is a source
three-level times \(S^1_\gamma\); the source-pulled
\(p_1\) form has zero integral there.
Stokes on this cobordism, with the zero outer \(p_1\)
form and the just computed transgression, gives zero
on the terminal cycle. Its two normal directions are
the \(b\) and theta directions, with their displayed
framings. Thus
\(\langle p_1,\,[d\theta]\smile b\rangle=0\).
The exact unit-connection terms contribute only the
corresponding zero outer boundary integral.

Choose the tensor connection using the relative map \(J_j\).
Its curvature is \(F_j=F_0+6j\Xi\), so the interior cube
difference is \(18jF_0^2\wedge\Xi\).
For the boundary calculation write \(\gamma=\gamma_j\);
then \(\gamma_{\rm ext}=\gamma+jb\) and
\(d_{\rm ext}=d_j+ju\). The actual exterior pullback and
the difference form are
\[
 F_{\rm ext,j}=d\alpha_q\wedge d\gamma
                  +j\,d\alpha_q\wedge db,\qquad
 \beta_j=-j\{du+(\alpha_q-6\theta)db\},
\]
\[
 d\beta_j=-j\,d\alpha_q\wedge db
                    +6j\,d\theta\wedge db .
\]
The outward volume form is
\(\Omega_{\mathcal B}
=d\alpha_q\wedge du\wedge db\wedge d\gamma\wedge d\theta\).
Its integral is one: both monodromies shear \(u\) by
integral multiples of \(b\) and preserve the primitive
unit cell. Direct exterior multiplication gives
\[
 F_{\rm ext,j}^{\,2}=0,\qquad (d\beta_j)^2=0,\qquad
 3\int_0^1\beta_j\wedge
       (F_{\rm ext,j}+s\,d\beta_j)^2\,ds
       =18j^2\Omega_{\mathcal B}.
\]
The actual piece-to-exterior interpolation is
\(A(t)=A_{\rm ext,j}+\chi(t)\beta_j\), with
\(\chi(0)=1,\ \chi(1)=0\), and collar orientation
\(dt\wedge\Omega_{\mathcal B}\). Its cube contribution is
therefore \(-18j^2\). The relative map carries every
boundary unit into this calculation. Together with the
physical/Jin orientation and dual-line maps already
specified, this proves
\(k_{M,j}=-6+Lj-18j^2\), with one constant \(L\), and
\(\ell_{M,j}=0\), for every integer \(j\).

Both endpoint values are fixed by the full reflection map.
Use the explicit Tate product and ratio
\[
 \Theta_Q(Z)=(1-Z)\prod_{m\ge1}(1-Q^mZ)(1-Q^m/Z),
 \qquad f_\theta(Z,A)=\frac{\Theta_Q(Z/A)}{\Theta_Q(Z)} .
\]
The product converges normally on compact subsets of
\(0<|Q|<1,\ Z\ne0\) away from its displayed divisors.
Its paired factors are invariant under \(Z\mapsto Z^{-1}\),
and the first factor gives
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\).
The source equation, section and Miller factors are even in
\(w\). On the selected normalization
\[
 S_6(-w)=S_6(w),\qquad c_6(-w)=P^{-6}c_6(w),\qquad
 f_\theta(Z^{-1},P^{-6})=P^6f_\theta(Z,P^6).
\]
The last equality follows from
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\) in the numerator
and denominator. In the first two equalities
\(P=P_G(0,w)\); in the theta identity it is the full
\(P=P_G(q,w)\).
The source identity reverses the marked invariant
differential and fixes \(O\), so its lift is \(P^{-1}\).
The formal neighbourhood \eqref{iv:eq:K95:EC14a} forces the integral
Tate reindex to be zero.
Thus the actual source/Cartier reflection is
\[
 I_w:(Z,V,w)\longmapsto(Z^{-1},P^6V,-w),
 \qquad I_{-w}=I_w^{-1}.
\]
The target source period has coefficient \(P^{-6}\).
Composing it with \(I_w\) gives the full arrow
\[
 \mathcal J_w:(Z,V,q,w)\longmapsto(Q/Z,V,q,-w).
\]
The inverse-j series defining \(Q\) has even source coefficients,
with even initial coefficient \(-v^2/(64w^6)\);
uniqueness gives \(Q(q,-w)=Q(q,w)\).
Consequently the inverse is \(\mathcal J_{-w}\).
On homogeneous lattice points its map is
\((x,y,h)\mapsto(h-x,y,h)\), equal to its own inverse.
For a target character \(Z^{m_1}V^{m_2}q^{m_3}\) the
pullback is exactly
\[
 \kappa^{m_1}Z^{-m_1}V^{m_2}q^{m_1+m_3}.
\]
This is the semigroup isomorphism on every matched cone,
with all \(\kappa\) powers retained.
It sends the first standard triangle to
\(\{0,e_1,e_1+e_2\}\), the second \(T_1\) triangle translated
by \(-e_2\), and the second standard triangle to
\(\{0,e_1+e_2,e_2\}\), the first \(T_1\) triangle.
Its linear part fixes the physical cocharacter \(e_2\);
the chart maps are holomorphic and preserve real orientation.

The ordinary source and Cartier map is the identity before
the displayed period reindex. The finite-root and entire
annular maps were constructed on \(\zeta=w^2\) and then
pulled back, so this reflection commutes with those exact
maps, both norm signs and the prescribed character.
Its normal map is obtained by the displayed character
map and \eqref{iv:eq:K95:EC7}, followed by \eqref{iv:eq:K95:EC24}; its inverse uses
the inverse character map and inverse coefficient matrices.
For the branch swap, the residual SU(2) matrix is explicitly
\(g(y,x)g(x,y)^{-1}\). Writing
\(a=y/\sqrt{|x|^2+|y|^2}\), \(b=x/\sqrt{|x|^2+|y|^2}\),
it is
\[
 \begin{pmatrix}
 2b\overline a&|b|^2-|a|^2\\
 |a|^2-|b|^2&2a\overline b
 \end{pmatrix}.
\]
It depends only on the projective point. Put
\(p=(2\operatorname{Re}(b\overline a),
2\operatorname{Im}(b\overline a),|a|^2-|b|^2)\).
For \(|p|=1\) this is the SU(2) matrix with first
column \((p_1+ip_2,p_3)^t\).
It extends over the three-ball by the first column
\[
 \left(
 \frac{\sin(\pi|p|/2)}{|p|}(p_1+ip_2),\
 \frac{\sin(\pi|p|/2)}{|p|}p_3+i\cos(\pi|p|/2)
 \right)^t ,
\]
with its smooth value at \(p=0\).
The column norm is
\(\sin^2(\pi|p|/2)+\cos^2(\pi|p|/2)=1\);
\(\sin(\pi|p|/2)/|p|\) and \(\cos(\pi|p|/2)\) are smooth
even functions of \(|p|\) there. The inverse matrix is its
conjugate transpose.
Conjugating this extension by \eqref{iv:eq:K95:EC25} gives the cap
map in the original \(S\)-marking.
The remaining normal factors have the same product
by \eqref{iv:eq:K95:EC7}; their ratio is the actual
\((g_{\rm n},g_{\rm n}^{-1})\) gauge described above,
including the monomial \(\kappa\) factors. Its circle
phase extends by the full winding-preserving cap formula
already given. Thus the reflection carries the physical
line and both cap morphisms, with inverse maps on each piece.

Both reference cubes are consequently \(-6\), with
Pontryagin pairing zero. Substituting \(j=1\) gives \(L=18\).
Therefore, on every \(T_j\),
\begin{equation}\label{iv:eq:K95:EC26d}
\begin{gathered}
 (k_M,\ell_M)=(-6-18j(j-1),0),\quad
 A_M=-1-3j(j-1),\\
 (m_{\rm native},n_{\rm native})=(0,-6-18j(j-1)).
 \end{gathered}
\end{equation}
The class is \(A_M\) modulo \(28\), by the physical
transfer already specified. This is the complete vertical
seed of \cref{night:P3K.71}, now obtained from the present
source, line, relative cochain and oriented collar maps.

\item \emph{The complete fan comparison.}\label{iv:proof:K95:fans}

Let \(P\in GL_2(\mathbb Z)\) be any chosen lattice basis and put
\(R=P^{-1}\). Its character map and inverse are
\[
 (Z,V)\longmapsto
 (Z',V')=(Z^{R_{11}}V^{R_{12}},Z^{R_{21}}V^{R_{22}}),
\]
\[
 (Z',V')\longmapsto
 (Z,V)=(Z'^{P_{11}}V'^{P_{12}},Z'^{P_{21}}V'^{P_{22}}),
 \qquad q'=q .
\]
The period basis is \(H'_j=H^{P_{1j}}B^{P_{2j}}\),
with inverse powers given by \(R\).
Its full coefficient matrix and angular winding are
\begin{equation}\label{iv:eq:K95:EC26}
A_{ij}=(\kappa^{P_{1j}}g^{P_{2j}})^{R_{i1}}
              (\alpha^{P_{1j}}\eta^{P_{2j}})^{R_{i2}},
 \qquad B_P=-6P^{-1}e_1e_1^tP .
\end{equation}
The \(q\)-exponent matrix is \(RP=I\).
On matched cones the lattice map \((x,h)\mapsto(Px,h)\)
and its inverse induce inverse integral semigroup maps;
each character is sent by the displayed monomial rule.
The map to the ordinary exterior is the inverse character
map in its original source and Cartier coordinates, so it
carries the already specified cap and annular squares.
For this \(P\), use these same charts along the reference arc
to \(\rho=-1\) constructed above. Its contractible tube carries
the selected period basis, complete line maps and finite cap.
The compact fundamental regions give a proper family on that
interval. Its endpoint is the sphere with this very fan in
\cref{night:P3K.94}. The horizontal flow, and its reversed
flow, therefore identify every fibre with that sphere.
This supplies the actual sphere family for each \(P\) used
in the subsequent integral reconstruction.

The two vertex charts have three edge transitions
\begin{equation}\label{iv:eq:K95:EC27}
\begin{aligned}
 (u,v_2,w_2)&=(A_{11}A_{21}bc,A_{21}^{-1}ab,A_{11}^{-1}b^{-1}),\\
 (u,v_2,w_2)&=(A_{12}A_{22}bc,A_{22}^{-1}c^{-1},A_{12}^{-1}ac),\\
 (u,v_2,w_2)&=(a^{-1},ab,ac).
 \end{aligned}
\end{equation}
On their edge overlaps the respective inverses are
\[
 (a,b,c)=
 \left(A_{11}A_{21}v_2w_2,\
       (A_{11}w_2)^{-1},\
       uw_2/A_{21}\right),
\]
\[
 (a,b,c)=
 \left(A_{12}A_{22}v_2w_2,\
       uv_2/A_{12},\
       (A_{22}v_2)^{-1}\right),
 \qquad
 (a,b,c)=(u^{-1},uv_2,uw_2).
\]
All triple products equal the physical \(q\).
After the second-vertex coefficient map
\((u,v_2,w_2)\mapsto(u,A_{22}v_2,A_{11}w_2)\),
with inverse obtained by the reciprocal factors, the three
normal matrices are
\[
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
 D_2=\operatorname{diag}(A_{22},A_{11}).
\]
Their determinant winding is \(-6\).
Writing \(B_P=(b_{ij})\), their first windings are
\(l=(b_{22}-b_{21},b_{11}-b_{12},b_{22})\).
The second exponent of each is \(-6-l_i\).
The full logarithm of \(A_{ij}\) after extracting its
integer angular factor is
\[
 R_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
 +R_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta),
\]
with the actual reference value included.

Here are the normal product maps of \cref{night:P3K.55}
for these particular coefficients. Put \(\varphi=2\pi\theta\)
and choose the same smooth radial profile \(\vartheta(s)\),
constant near its endpoints, with values \(0,\pi/2\).
For every integer \(d\),
\[
 H_d(s,\varphi)=
 (\sin\vartheta(s)e^{id\varphi}+j_{\mathbb H}\cos\vartheta(s))
 (\sin\vartheta(s)+j_{\mathbb H}\cos\vartheta(s))^{-1}.
\]
Here \(j_{\mathbb H}\) is the quaternion unit. These maps are
unit quaternions, equal to one at the inner radial end and
to \(e^{id\varphi}\) at the outer end. Their inverses are
their quaternion conjugates.
Use \(A=H_{-3}\), \(B_i=H_{l_i+3}\) on
\(Q=n_0+j_{\mathbb H}\overline{n_1}\):
\[
 Q\longmapsto A Q B_i,\qquad
 Q\longmapsto A^{-1}Q B_i^{-1}
\]
are inverse real-linear maps. At the outer end their
complex factors are \(e^{il_i\varphi}\) and
\(e^{i(-6-l_i)\varphi}\).
Multiplying the two normal coordinates by the exponentials
of their full based logarithms, with the prescribed radial
cutoff, gives the actual contraction \(K_i\) of
\(D_{i,*}^{-1}D_i\). Its inverse first uses the reciprocal
exponentials and then the inverse quaternion map.
Thus
\(zD_{i,*}K_i=zD_i\) on the tube collars.

The entire nonlinear charts are carried as follows.
For the normal rescaling \(R_t(z,n)=(z,tn)\), the conjugate
\(R_t^{-1}FR_t\) of a chart map \(F\) extends at \(t=0\)
to its normal derivative. For \(t>0\) its inverse is
\(R_t^{-1}F^{-1}R_t\), which extends to the inverse derivative.
The velocity field of this path, extended with a cutoff,
integrates to the comparison with the full chart.
Reverse flow is its inverse. Choose the cutoff fixed on
both protected vertex collars; the three curve interiors
have disjoint supports. This carries the higher normal
terms and their overlap maps as well as the matrices.

The native second charts, with the first normal pairs
\((a,c),(a,b),(b,c)\), are explicitly
\[
 \begin{array}{c|ccc}
 C_0&z'=A_{11}w_2&n'_0=A_{21}v_2&
                   n'_1=(A_{11}A_{21})^{-1}u\\
 C_1&z'=A_{22}v_2&n'_0=A_{12}w_2&
                   n'_1=(A_{12}A_{22})^{-1}u\\
 C_2&z'=u&n'_0=v_2&n'_1=w_2 .
 \end{array}
\]
Each has \(z'=z^{-1},\ n'=zn\), with inverse
\(z=(z')^{-1},\ n=z'n'\).
Writing \(U(z)=(1+j_{\mathbb H}z)/\sqrt{1+|z|^2}\),
the ordinary/native Hopf-boundary comparison is
\[
 q_H\longmapsto(U(z)A U(z)^{-1})q_HB_i ,
\]
with inverse
\(q_H\mapsto(U(z)A^{-1}U(z)^{-1})q_HB_i^{-1}\).
The left factor has degree \(-6\), the right factor degree
zero. The inverse-cylinder extension of these exact maps
has the pure-left endpoint \(L^6\), as computed in
\cref{night:P3K.55,night:P3K.71}.

For the complete orbit and derivative traces put
\[
 (\xi_\delta,\upsilon_\delta)^t=P^{-1}e_2,\quad
 w=(\xi_\delta,\upsilon_\delta,-\xi_\delta-\upsilon_\delta),\quad
 d=(-\xi_\delta-2\upsilon_\delta,-2\xi_\delta-\upsilon_\delta,
                                      \xi_\delta-\upsilon_\delta).
\]
These are respectively the tangent weights and the ordered
normal-weight differences. In the angular product the physical
normal action is
\[
 Q\longmapsto
 (A e^{-iw_i\phi/2}A^{-1})Q
       (B_i^{-1}e^{id_i\phi/2}B_i).
\]
Its full-unit form is conjugated by the explicit coefficient
maps above, whose inverse conjugations have been given.
On a positive radial path \(z=\tan\chi\), set
\(U=\cos\chi+j_{\mathbb H}\sin\chi\) and
\(E_i=e^{iw_i\phi/2}\). The actual normal-meridian orbit
trace at \(q_H=1\) is
\[
 E_i^{-1}UE_i A E_i^{-1}A^{-1}U^{-1}
             B_i^{-1}e^{id_i\phi/2}B_i .
\]
It also covers \(w_i=0\), when the left factors cancel.
Because \(w_i\equiv d_i\pmod2\), every expression closes
at \(\phi=2\pi\). The base and normal Spin endpoints
are both \((-1)^{w_i}\), so the full tangent lift closes,
including odd weights.

The axis \(H_d iH_d^{-1}\) has degree \(-d\), and
\(H_d^{-1}iH_d\) has degree \(d\), in the positive
quaternion orientation of \cref{night:P3K.55}.
Its direct derivative computation gives these signs at
\(\vartheta=\pi/4,\ e^{id\varphi}=-1\).
The oriented circle integration of the displayed trace,
with its radial caps and cancelling parameter faces, gives
\[
 I_i=-3w_i+d_i(l_i+3),\qquad
 W_i=-3w_i-d_i(l_i+3).
\]
The plus and minus in these formulas are respectively
the orbit degree and the stable left-minus-right degree.
The full chart-frame comparisons extend across the annulus
times \(D^4\), so their capped third pairing is zero.
Thus these are the degrees of the actual maps with all
unit and higher-jet homotopies included.

For the relative two-chains with graph boundary
\(a_j-a_0\), the physical circle trace is
\(\Delta x_j=w_jD_j-w_0D_0\).
This sign uses circle--path degree \(-w_i\) and
\(\partial\Delta=-\Delta\partial\).
The vertex endpoints are capped by
\(D^2_\theta\times S^1_\phi\), constant in the disc variable;
the edge traces have class \(I_i m_i\) and the vertex
traces have zero third class.
The complete integral prism identities are therefore
\[
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0,\qquad j=1,2,
\]
with \(V=V^t\), as in \cref{night:P3K.55,night:P3K.71}.
The integral boundary and doubled-exterior intersection
maps fix these generators and the symmetry.

The terminating fan procedure can now be applied to these
actual charts. Swapping the columns, replacing \(P\) by
\(-P\), or by
\(P R_0\), \(R_0=\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\),
permutes or translates the same two infinite triangle families;
\(R_0^3=I\). The map is the identity on the absolute characters
\((Z,V,q)\) and on every matched cone semigroup. The inverse
is the same identity with the reversed relabelling.
It commutes with the full original periods and is the
identity on the exterior and cap.
For determinant \(-1\), first swap columns; among the six
positive representatives \(P,PR_0,PR_0^2,-P,-PR_0,-PR_0^2\),
the physical ray selects either a vertical \(T_j\) or
\[
 C=\begin{pmatrix}p&-r\\q&s\end{pmatrix},
 \qquad p,r>0,\quad ps+rq=1 .
\]
These are the six adjacent unimodular triangles at the
physical ray, so this is the unique ordered choice specified
in \cref{night:P3K.71}.

Set
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
For \(r\ge p\), right multiplication by \(Q_0^{-1}\)
changes \((p,r)\) to \((p,r-p)\). For \(p>r\),
right multiplication by \(Q_1^{-1}\) changes it to
\((p-r,r)\). The positive sum strictly decreases;
\(\gcd(p,r)=1\) forces the terminal equality to be
\(p=r=1\), after which the result is some \(T_j\).
Reversing the list gives a finite factorization
\(C=T_jQ_{i_1}\cdots Q_{i_k}\).
Every forward target has nonzero tangent weights
\((r,p,-r-p)\).

For \(Q_0\) the dense character map is
\((Z,V)\mapsto(ZV,V)\), with inverse
\((Z',V')\mapsto(Z'/V',V')\).
For \(Q_1\) it is
\((Z,V)\mapsto(Z,ZV)\), with inverse
\((Z',V')\mapsto(Z',V'/Z')\).
Their first-triangle formulas are
\((a,b,c)\mapsto(a/c,bc,c)\) and
\((a,b,c)\mapsto(a/b,b,bc)\), respectively, on the indicated
nonzero-coordinate overlaps; their inverses are
\((a',b',c')\mapsto(a'c',b'/c',c')\) and
\((a',b',c')\mapsto(a'b',b',c'/b')\).
Both preserve \(abc=q\).
Their complete period matrices transform by
\[
 A'_{ik}=\prod_{h,j}A_{hj}^{(Q^{-1})_{ih}Q_{jk}},
\]
and the inverse formula uses \(Q^{-1}\).

The two other-ruling charts on the common conifold are
\[
 (s,u,v)=(n_0/n_1,zn_1,n_1),\qquad
 (s',u',v')=(n_1/n_0,zn_0,n_0).
\]
On their free overlaps the inverse formulas are
\((z,n_0,n_1)=(u/v,sv,v)\) and
\((u'/v',v',s'v')\).
Their maps to the common rank-one matrix are
\[
 \begin{pmatrix}sv&v\\su&u\end{pmatrix},
 \qquad
 \begin{pmatrix}v'&s'v'\\u'&s'u'\end{pmatrix}.
\]
These retain both full resolution charts, including their
exceptional rulings. For the second curve the normal
interchange is carried by
\[
 S_t=\frac12
 \begin{pmatrix}1+e^{\pi it}&1-e^{\pi it}\\
                 1-e^{\pi it}&1+e^{\pi it}\end{pmatrix},
 \quad 0\le t\le1,\qquad S_t^{-1}=S_{-t}.
\]
Its eigenvalues \(1,e^{\pi it}\) prove that it is unitary
and orientation preserving on the real normal four-plane.

On the common link specify
\(h\in S^2\subset\operatorname{Im}\mathbb H\) and
\(q_H\in S^3\subset\mathbb H\).
The map and inverse are
\[
 (h,q_H)\longmapsto(q_H^{-1}hq_H,q_H),\qquad
 (h',q_H)\longmapsto(q_Hh'q_H^{-1},q_H).
\]
With the carried complex-normal reset, its native
relative-coordinate map is
\[
 (m,n,[s])\longmapsto(m+2n,-n,[s+n])
          \quad\hbox{on }\mathbb Z^2\oplus\mathbb Z/28 .
\]
To specify it on this quotient, lift to
\(\widetilde T(m,n,s)=(m+2n,-n,s+n)\) on \(\mathbb Z^3\).
It preserves the kernel \(28\mathbb Z(0,0,1)\) of the
quotient map, and \(\widetilde T^2=I\).
It therefore descends to the displayed self-inverse map.
The commutator class has the physical orientation fixed
by the piece maps of \cref{night:P3K.68}.
The constant normal interchange conjugates the Spin
factors by orientation-preserving constant lifts, so
it leaves their third degrees unchanged.

For clarity the resulting arithmetic is the full algorithm
of \cref{night:P3K.71}. At \(T_j\) start with
\[
 V=\begin{pmatrix}
 18j(j-1)&6-12j&12j-6\\
 6-12j&0&0\\12j-6&0&0
 \end{pmatrix},\quad
 \delta=\begin{pmatrix}-12-18j(j-1)\\12j-12\\-12j\end{pmatrix},
 \quad S=-1-3j(j-1).
\]
The ordinary product adds the just specified \(L^6\).
At a step \(P\mapsto P'=PQ_i\), put
\(a=V_{ii},\ b=\delta_i\) and compute the target
\(w,d,l,I,W\) from \(P'\) by the above full period and
trace maps. Set
\[
 c=w_2^2a-w_2I_2,\qquad e=w_2(2a-b)-W_2,
\]
\[
 V'_{hk}=\frac{I_h}{w_h}\delta_{hk}+\frac{c}{w_hw_k},
 \qquad
 \delta'_h=\frac{W_h+e}{w_h},\qquad
 S'=S+\frac{b-a}{2}.
\]
The selected native map gives
\(V'_{22}=a,\ \delta'_2=2a-b\).
A symmetric difference annihilating the two target
prism vectors has form \(c\,rr^t\), with
\(r=(1/w_0,1/w_1,1/w_2)\); the derivative equations
leave only the analogous constant \(e\).
Thus these are the unique solutions of the full prism
identities with the selected entries.
Their integrality follows from the actual target family
and its integral variation, stable derivative and native
right integer, constructed by the preceding maps.

Induction through the finite word proves that these are
the actual E6 invariants and that its physical sphere
class is \(S\bmod28\).
Every source, line, finite-root, exterior, Cox and
parameter-closing arrow has been carried in that induction.
The conclusion therefore holds for every integral
unimodular input and both stated cap signs, with the
original character and entire reference cochain.

\end{enumerate}
\end{proof}

\subsection{Reduced and good caps at the unselected collision}\label{iv:sec:k96-remainder}

\begin{theorem}[The unselected collision for reduced and good caps]\hypertarget{tag-02WA}{}\label{night:P3K.96}
\StatementRecord{night:P3K.96}{proved}{02WA}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3K.94}}
Take the source over a sufficiently small disc \(\Delta_r\) about zero,
\[
 y^2=x^3+r x^2+t x+t^2,\qquad G=(0,t),\qquad
 M_a=\mathcal O((aG)-(O)),\qquad Q=bG.
\]
Choose the analytic branch \(\rho^2=1-3r\), \(\rho(0)=-1\), and the
selected whole \(I_1\) zero
\(t_c=(1-3\rho^2+2\rho^3)/27\). The two cap progressions are
\[
\begin{array}{c|c|c|c}
 (a,b)&m&\text{root fibre}&\text{range}\\\hline
 (6,1)&3l+2&IV&l\ge0\\
 (2,3)&3l&\text{smooth elliptic}&l\ge1.
\end{array}
\]
For every indicated order, use the Cartier suspension
\(B_{\rm sel}=(t-t_c)B_{a,b}/t^3\) constructed below, either primitive
norm \(n=\pm1\), any prescribed character \(\zeta_m^d\), and the entire
specified reference annular map. Fix a sufficiently small nonzero
scalar for these data and the prescribed lattice-basis fan. The two
colliding fibres have their ordinary fillings.
For every such fan these maps extend to a smooth proper oriented sphere
family over \(\Delta_r\), with identity parameter closing. Its positive
boundary return is \(0\in\Theta_7\).
The marked-cover map
\[
 D_w=w^2-3,\qquad r=\frac{3-2w^2}{D_w^2},\qquad
 (X,Y,T)=(D_w^2x,D_w^3y,D_w^3t)
\]
carries this conclusion to both points \(w^2=3/2\), with the full scalar,
line, root, cap and fan marking.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The ordinary source and its point-line maps.}\label{iv:proof:K96:ordinary}
Put \(s=1/4-r\), \(q=t-t_c(r)\), and \(T=t_{-G}\). The simultaneous
source and both translations are the actual maps of
\hyperref[iv:proof:K94:source]{the source construction} in
\cref{night:P3K.94}. Here is their coordinate dictionary. For
\[
 U=y-t-x/2,\qquad V=y+t+x/2,\qquad X_s=x\sqrt{x-s},
\]
one has
\[
 UV=X_s^2,\qquad t=(V-U-x)/2,\qquad y=(U+V)/2.
\]
The inverse \(x=\chi(X_s,r)\) is the unique small solution of
\(X_s=x\sqrt{x-s}\), whose \(x\)-derivative is nonzero at the origin.
The resolution charts
\[
 X_s=U\eta,\ V=U\eta^2,\qquad
 X_s=V\omega,\ U=V\omega^2
\]
have inverse overlaps
\((U,\eta)\mapsto(U\eta^2,\eta^{-1})\) and
\((V,\omega)\mapsto(V\omega^2,\omega^{-1})\).
They keep the displayed function \(t\) and give the smooth source
threefold over the whole \(r\)-disc.

On its smooth Weierstrass chart \(t_G\) has
\[
 \kappa_+=(y-t)/x,\quad
 x_+=\kappa_+^2-r-x,\quad y_+=-t-\kappa_+x_+,
\]
and \(T\) has
\[
 \kappa_-=(y+t)/x,\quad
 x_-=\kappa_-^2-r-x,\quad y_-=t-\kappa_-x_-.
\]
The complete \(x\)-, \(t\)- and \(O\)-charts in the cited proof extend
these maps across the central fibre. In its \(x\)-chart the involution
\((u,\kappa)\mapsto(u,-\kappa-2u)\) represents \(y\mapsto-y\),
is self-inverse, and conjugates the two translations. Thus their
compositions are the identity everywhere, by their identity on the
dense smooth group locus. All iterates \(T^b\) and \(T^{-b}\) are
therefore defined on this same source.

In its rational Cartier frames set
\[
 f_2=\frac{y-t-x/2}{x-s}.
\]
The point-to-tensor map and inverse are multiplication by
\(r_2=f_2^{-1}:M_2\to M_1^{\otimes2}\) and \(f_2\).
Its horizontal divisor is \(2((G)-(O))-((2G)-(O))\).
The single-step lift obtained by conjugating \(f_2^2\) with these
two endpoint maps is
\[
 B_{2,1}(p)=f_2(p)^2\frac{f_2(Tp)}{f_2(p)}
          =f_2(p)f_2(Tp).
\]
Composing all three source/line arrows gives
\begin{equation}\label{iv:eq:K96:EX1}
 B_{2,3}(p)
 =f_2(p)f_2(T^3p)f_2(Tp)^2f_2(T^2p)^2.
\end{equation}
Its source map is \(T^3=p-3G\). The inverse line map over \(p\) uses
\(T^{-3}p\) and the reciprocal of this full coefficient there.

For \((a,b)=(6,1)\), use the full Miller function
\(f_6=f_3^2f_{2,3G}\) and its map
\(r_6=f_6^{-1}:M_6\to M_1^{\otimes6}\) in
\hyperref[iv:proof:K94:divisor]{the Cartier construction} of
\cref{night:P3K.94}. Its inverse is multiplication by \(f_6\), and
\[
 B_{6,1}(p)=f_2(p)^6\,\frac{f_6(Tp)}{f_6(p)}.
\]
Thus both \(M_a\)'s here are the indicated point-divisor lines; the
written \(r_a\) and their inverses are their exact tensor comparisons.
All tangent and chord constants in \(f_6\) are those of
\eqref{iv:eq:K94:EU2} and its adjoining displayed formulas.

At a generic point of the \(I_2\) identity component, \(y-t-x/2\)
and \(x-s\) are units. At the other component use
\(x=t\alpha_0,y=t\beta_0\):
\[
 f_2=t\frac{\beta_0-1-\alpha_0/2}{-s+t\alpha_0}.
\]
The two orders of \(f_2\) are respectively zero and one.
The actual translation exchanges these components, so the two
orders of \(B_{2,1}\) are one and those of
\eqref{iv:eq:K96:EX1} are three. Its finite vertical divisor at zero
is \(3F_0\). At a finite irreducible fibre neither \(y-t-x/2\) nor
\(x-s\) vanishes identically: substitution of \(y-t-x/2=0\) gives
\(x^2(x-s)=0\). Each \(T\)-iterate preserves the generic component
DVR and its base uniformizer, so all other finite component orders
are zero.

At infinity \(3G\) fixes each \(IV^*\) component. The Hom line has
zero component intersections, so the primitive component kernel
makes its vertical divisor a whole fibre. Its Hom degree is
\(2\cdot3\,h(G)=1\), with \(h(G)=1/6\), as calculated in
\cref{night:P3F.41,night:P3F.46}. The remaining order is
\(-2F_\infty\); the good-root coefficient below computes it directly.
Consequently
\begin{equation}\label{iv:eq:K96:EX2}
 B_{\rm sel}^{(2,3)}=\frac{t-t_c(r)}{t^3}B_{2,3}
\end{equation}
has exactly the selected simple whole-fibre zero. The corresponding
statement for \(B_{\rm sel}^{(6,1)}\) is
\eqref{iv:eq:K94:EU2}, with the same finite and infinite orders.

The section \(2G=(s,-t-s/2)\) extends over the whole \(r\)-disc.
At \(III\) it and \(O\) lie at distinct smooth points of the identity
component, and \(M_2\) has zero multidegrees. Its conductor jet is
\(1+c_{\rm jet}\kappa\) modulo \(\kappa^2\). The odd iterate \(T^3\)
swaps the two tangent components and has derivative \(-1\) on each.
Its pulled-back jet is
\[
 (1+c_{\rm jet}(-\kappa))^{-1}
       =1+c_{\rm jet}\kappa\pmod{\kappa^2}.
\]
The identity on the two component frames, with identity inverse,
therefore gives the central Hom identification. The same calculation
for \(M_6,T\) is contained in the cited source proof.

There is no parameter factor in either suspension. On the ordinary
section
\[
 (x,t,y)=(1,1,\sqrt{3+r}),\qquad\sqrt{3+0}=\sqrt3,
\]
the horizontal divisors and all their translates are avoided:
at \(r=0\) the multiples of \(G\) on \(t=1\) have rational
coordinates, whereas this section has irrational \(y\).
Also \(t\), \(q\) and \(s\) are units there. The displayed coefficients
and reciprocals are therefore units at the parameter divisor.
The remaining omitted set \(\{r=t=0\}\) has complex codimension two
in the smooth resolved source. The relevant Hom sheaf is invertible.
Its rational section and reciprocal have zero valuations at every
remaining height-one prime, so they extend as inverse line morphisms
there. This is the full height-one argument of
\hyperref[iv:proof:K94:divisor]{the Cartier construction} of \cref{night:P3K.94}, applied to
the literal three-step coefficient. It retains the fixed scalar.

\item \emph{The smooth good roots.}\label{iv:proof:K96:good}
At infinity put \(q_\infty=1/t,x_0=q_\infty^2x,y_0=q_\infty^3y\).
Fix \(m=3l\), \(l\ge1\), and put \(k=2l\). The source/root map is
\begin{equation}\label{iv:eq:K96:EX3}
 q_\infty=z^{3l},\quad x_0=z^{4l}X,\quad y_0=z^{6l}Y,\qquad
 Y^2=X^3+r z^{2l}X^2+z^lX+1.
\end{equation}
Over \(z\ne0\) its inverse with chosen root is
\((X,Y)=(x_0/z^{4l},y_0/z^{6l})\); changing that root applies the deck
\[
 D(z,X,Y)=(\zeta_m z,\zeta_m^{-4l}X,Y).
\]
Its inverse replaces \(\zeta_m\) by \(\zeta_m^{-1}\).
The marked sections are
\[
 G'=(0,1),\qquad
 2G'=(s z^{2l},-1-(s/2)z^{3l}).
\]
The central elliptic curve is \(Y^2=X^3+1\), with these two
nonzero three-torsion limits.

The original coordinates satisfy
\(x=z^{-2l}X,y=z^{-3l}Y,t=z^{-3l}\). In particular
\[
 f_{2,\rm old}=z^{-l}f'_2,\qquad
 f'_2=\frac{Y-1-z^lX/2}{X-s z^{2l}}.
\]
All six factors of \eqref{iv:eq:K96:EX1} give
\begin{equation}\label{iv:eq:K96:EX4}
 B_{2,3,\rm old}=z^{-6l}B'_{2,3},\qquad
 B_0=B_{\rm sel}'=h B'_{2,3},\qquad
 h=1-t_c(r)z^{3l}.
\end{equation}
These are equalities in the actual source and target Cartier frames.
Multiplication by each displayed factor and by its reciprocal gives
the corresponding frame map and inverse.

On the central curve put \(f=(Y-1)/X\) and \(T'=t_{-G'}\).
The actual translations are
\[
 T'(X,Y)=\left(\frac{2X}{Y-1},-\frac{Y+3}{Y-1}\right),\qquad
 T'^{-1}(X,Y)=T'^2(X,Y)
   =\left(-\frac{2X}{Y+1},\frac{Y-3}{Y+1}\right).
\]
The curve equation proves that these are inverse and \(T'^3=1\).
The three factors are
\[
 f,\quad f\circ T'=-\frac{Y+1}{X},\quad
 f\circ T'^2=\frac2X.
\]
Their product is \(-2\), since \(Y^2-1=X^3\). Equivalently,
the orbit \((2,3),(2,-3),(-1,0)\) has factor values \(1,-2,1\).
Thus the full three-step central coefficient is
\begin{equation}\label{iv:eq:K96:EX5}
 B'_{2,3}\big|_{z=0}
      =[f(p)f(T'p)f(T'^2p)]^2=4.
\end{equation}
This also gives the source order \(-6l/(3l)=-2\) at infinity
in \eqref{iv:eq:K96:EX4}. Its selected coefficient is \(4h\);
the actual value four is retained.

The full root translations use
\[
 \kappa_\pm=(Y\mp1)/X,\quad
 X_\pm=\kappa_\pm^2-rz^{2l}-X,\quad
 Y_\pm=\mp1-\kappa_\pm X_\pm.
\]
These are \(t_{\pm G'}\), and are inverse by the group law.
At their apparent denominators the smooth elliptic group charts
extend the maps and inverse over the entire central curve.

We shall use exact section functions at infinity in both progressions.
With \(q_\infty\) denoted temporarily by \(q_0\), define
\[
 A(q_0)=\frac{4+2s q_0}{s^2},\qquad
 B(q_0)=\frac8{s^3}+\frac{6q_0}{s^2}
                          +q_0^2\left(\frac1s-1\right),
\]
\[
\begin{gathered}
 C(q_0)=\frac{3A(q_0)^2+2r q_0^2A(q_0)+q_0^3}{2B(q_0)},\\
 A_6=C^2-rq_0^2-2A,\qquad B_6^{\rm sec}=-B-C(A_6-A),\\
 L(s,q_0)=-A_6/B_6^{\rm sec}.
\end{gathered}
\]
Here \(A,B\) are exactly \(x_0(3G),y_0(3G)\); \(C\) is its tangent
slope and \(A_6,B_6^{\rm sec}\) are \(x_0(6G),y_0(6G)\).
Thus \(L=\tau_0(6G)\) for \(\tau_0=-x_0/y_0\), and
\[
\begin{gathered}
 A(0)=4/s^2,\quad B(0)=8/s^3,\quad C(0)=3/s,\\
 A_6(0)=1/s^2,\quad B_6^{\rm sec}(0)=1/s^3,\quad L(s,0)=-s.
\end{gathered}
\]
All denominators are units on the indicated neighbourhood.
On the good root \(Q'=3G'\) has
\[
 \tau(Q')=-z^{2l}\frac{A(z^{3l})}{B(z^{3l})}
              =-\frac{s}{2}z^{2l}+O(z^{5l}).
\]
Its division \(R=[m]^{-1}Q'\) is the analytic inverse branch at
the formal identity, of derivative \(1/m\). It has
\(\tau(R)=-s z^{2l}/(2m)+O(z^{5l})\). The equality \(mR=Q'\)
and uniqueness give deck invariance. Translation by \(R\) is the
time map of the invariant elliptic vector field with this analytic
Lie argument; translation by \(-R\) is its inverse.

\item \emph{The reduced roots and their complete translation charts.}\label{iv:proof:K96:reduced}
Now fix \(m=3l+2\), \(l\ge0\), and \(k=2l+1\). The actual root is
\begin{equation}\label{iv:eq:K96:EX6}
 q_\infty=z^m,\quad x_0=z^{2k}X,\quad y_0=z^{3k}Y,\qquad
 Y^2=X^3+r z^{2l+2}X^2+z^{l+2}X+z^2,\quad G'=(0,z).
\end{equation}
Over its punctured base the inverse divides \(x_0,y_0\) by
\(z^{2k},z^{3k}\). Write
\(b_0=z^l,c_0=r z^{2l}\) and
\(c=\sqrt{1+b_0X+c_0X^2}\), with value one at the origin.
The maps
\[
 U=Y-zc,\qquad V=Y+zc
\]
give \(UV=X^3\). Conversely \(Y=(U+V)/2\), and \(z\) is the unique
small solution of \(2zc(X,z,r)=V-U\), whose derivative in \(z\)
is two at the origin. This is an exact analytic isomorphism of the
source germs, retaining \(q_\infty=z^m\).

The three \(A_2\) resolution charts are
\[
 U=\xi,\ X=\xi\eta,\ V=\xi^2\eta^3;\qquad
 V=\upsilon,\ X=\upsilon\omega,\ U=\upsilon^2\omega^3;
\]
and
\[
 X=\alpha\beta,\quad U=\alpha^2\beta,\quad V=\alpha\beta^2,\quad
 2zc=\alpha\beta(\beta-\alpha),\quad
 Y=\alpha\beta(\alpha+\beta)/2.
\]
The overlap maps and their inverses are
\[
 \alpha=\eta^{-1},\ \beta=\xi\eta^2,
 \qquad \xi=\alpha^2\beta,\ \eta=\alpha^{-1};
\]
\[
 \beta=\omega^{-1},\ \alpha=\upsilon\omega^2,
 \qquad \upsilon=\alpha\beta^2,\ \omega=\beta^{-1}.
\]
Thus the middle coordinates formerly denoted \(a,b\) are
\(\alpha,\beta\) by the identity coordinate assignment and its inverse.

Keep every coefficient in the following functions:
\[
\begin{aligned}
 K_{\rm tr}
 &=1+\frac{\beta(\beta-\alpha)(b_0+c_0\alpha\beta)}{2c(c+1)},\\
 F_{\rm tr}
 &=1-\frac{\alpha\beta(b_0+c_0\alpha\beta)(K_{\rm tr}+1)}
                  {2c(c+1)}
       -\frac{c_0\alpha\beta^2(\alpha-\beta)}{4c^2},\\
 X_+&=\alpha(\alpha-\beta)F_{\rm tr},\qquad
 c_+=\sqrt{1+b_0X_++c_0X_+^2},\\
 H_{\rm tr}
 &=K_{\rm tr}
       +\frac{\beta(\alpha-\beta)(b_0+c_0X_+)}{2c(1+c_+)}.
\end{aligned}
\]
The actual \(+G'\) chord has
\(\kappa=(Y-z)/X=\alpha K_{\rm tr}\),
\(X_+=\kappa^2-c_0z^2-X\) and \(Y_+=-z-\kappa X_+\).
Substitution yields
\begin{equation}\label{iv:eq:K96:EX7}
 \alpha_+=(\beta-\alpha)F_{\rm tr}/H_{\rm tr},
 \qquad \beta_+=-\alpha H_{\rm tr}.
\end{equation}
Indeed \(Y_++zc_+=-\alpha X_+H_{\rm tr}\). The inverse of
\(2zc=V-U\) proves that this map retains the same \(z\).
The functions \(K_{\rm tr},F_{\rm tr},H_{\rm tr},c,c_+\) are units
of value one at the triple point; \(X_+\) is the target coordinate
and is zero there. The source involution
\[
 J(\alpha,\beta)=(-\beta,-\alpha)
\]
fixes \(X,z,r\), sends \(Y\) to \(-Y\) and satisfies \(J^2=1\).
With \(F_J=F_{\rm tr}(-\beta,-\alpha)\) and
\(H_J=H_{\rm tr}(-\beta,-\alpha)\), the inverse translation is
\[
 t_{-G'}(\alpha,\beta)
   =\left(-\beta H_J,\frac{(\alpha-\beta)F_J}{H_J}\right)
   =Jt_{G'}J(\alpha,\beta).
\]
The two compositions are the identity on the dense group chart,
hence everywhere in these holomorphic charts. The remaining central
points lie in the smooth group locus, whose full chord maps and
inverse agree on overlaps. This constructs the complete root
automorphism through the reduced fibre.

The full deck and inverse are
\[
 D(z,X,Y)=(\zeta_m z,\zeta_m^{-2k}X,\zeta_m^{-3k}Y),
 \qquad
 D^{-1}(z,X,Y)=(\zeta_m^{-1}z,\zeta_m^{2k}X,\zeta_m^{3k}Y).
\]
The relations \(l-2k=-m\) and \(3k+1=2m\) show that \(c\)
is invariant and \(U,V\) have weight \(\zeta_m\).
Both \(\alpha,\beta\) have weight \(\zeta_m^{l+1}\);
\(3(l+1)=m+1\) and \(\gcd(l+1,m)=1\).
Every term of \(K_{\rm tr},F_{\rm tr},H_{\rm tr}\) has weight zero,
so \eqref{iv:eq:K96:EX7} commutes with the entire deck.

Put \(J_0=b_0+2c_0\alpha\beta\). The invariant vertical field is
\begin{equation}\label{iv:eq:K96:EX8}
 W=\alpha\left(2\beta-\alpha-\frac{zJ_0}{c}\right)\partial_\alpha
   +\beta\left(2\alpha-\beta+\frac{zJ_0}{c}\right)\partial_\beta.
\end{equation}
It satisfies
\[
\begin{gathered}
 W(X)=2Y,\\
 W(U)=3X^2-zJ_0U/c,\quad W(V)=3X^2+zJ_0V/c,\\
 W(Y)=3X^2+z^2J_0,\quad W(z)=0.
\end{gathered}
\]
The last identity follows by differentiating \(2zc=V-U\);
its derivative in \(z\) is a unit. Thus this is the ordinary
Weierstrass field on the smooth locus, extending holomorphically
and vanishing at the triple point.

The division section is
\begin{equation}\label{iv:eq:K96:EX9}
 R=2G'-[m]^{-1}((2m-1)G'),\qquad mR=G'.
\end{equation}
Here \(2m-1=3(2l+1)\), so the argument of the inverse is in the
small identity formal group. Its inverse branch has derivative
\(1/m\). Combining the twice-iterated \(t_{G'}\) with the
negative-time flow of \eqref{iv:eq:K96:EX8} gives \(t_R\);
the reverse composition gives \(t_{-R}\). The equality in
\eqref{iv:eq:K96:EX9} follows by multiplying by \(m\).
Its central component is two, and uniqueness of the inverse branch,
together with the displayed deck arrows, proves deck equivariance.

\item \emph{The two complete point-line correspondences.}\label{iv:proof:K96:graphs}
For the reduced branch, retain \(\tau_0=-x_0/y_0\) and
\(\tau'=-X/Y\). The exact functions above give
\begin{equation}\label{iv:eq:K96:EX10}
 \tau'=z^k\tau_0,\qquad
 \tau'(6G')=z^kL(s,z^m),\qquad L(s,0)=-s\ne0.
\end{equation}
Let \(\beta\) be the projection to the resolved root and \(\pi\)
the projection to the actual minimal regular source of the
normalized closure of the generic source/root graph. Near these
marked sections the graph is the blowup of \((\tau',z^k)\),
with charts
\[
 \tau'=z^k u,\qquad \tau'v=z^k,\qquad uv=1
\]
on their overlap. The two displayed chart substitutions and
\(u=\tau'/z^k,\ v=z^k/\tau'\) on their domains are its coordinate
maps and inverses.

The fan of this graph has the ray \((k,1)\). Take, in their actual
angular order, the regular rays
\[
 (1,0),(k,1),(k-1,1),\ldots,(1,1),(0,1).
\]
When \(k=1\), the repeated middle range is empty.
Consecutive determinants are one. On a cone with rays
\(v=(v_1,v_2)\), \(w=(w_1,w_2)\), its chart map is
\[
 \tau'=a_c^{v_1}b_c^{w_1},\qquad z=a_c^{v_2}b_c^{w_2}.
\]
Its inverse on the common torus is the explicit dual monomial map
\[
 a_c=(\tau')^{w_2}z^{-w_1},\qquad
 b_c=(\tau')^{-v_2}z^{v_1}.
\]
Both compositions use \(v_1w_2-v_2w_1=1\).
This specifies the normalized graph and the resolution of the
chart \(\tau'v=z^k\) without dropping a section direction.

For the ray \((j,1)\), \(j\le k\), both
\(\tau'\) and \(\tau'-z^kL\) have order \(j\). At \(j=k\)
their strict directions remain \(u=0\) and \(u=L\).
The full Cartier coefficient is
\begin{equation}\label{iv:eq:K96:EX11}
 \frac{\tau'}{\tau'-z^kL(s,z^m)}
       =\frac{u}{u-L(s,q_\infty)}.
\end{equation}
On the second chart it is \(1/(1-vL(s,z^m))\), a unit at \(v=0\).
These equations agree by \(uv=1\). Their equality, and the reverse
equality, are the point/O line map and inverse on both charts.

The other quotient centres are disjoint from these two marked
sections. The root deck has middle-chart weights
\((l+1,l+1)\), outer-chart weights \((1,-l-1)\), and \(O\)-chart
weights \((k,1)\), all taken modulo \(m\).
A quotient chart of weights \((a_0,b_0)\) has lattice
\[
 N'=\mathbb Z^2+\mathbb Z(a_0,b_0)/m
\]
and monomials \(\chi^{(i,j)}\) with \(a_0i+b_0j=0\pmod m\).
These invariant monomials give its actual quotient map. Resolve
its cones and the graph by a common regular subdivision; every
chart map is the dual monomial map just specified, and its inverse
on the common torus uses the inverse lattice basis.

For clarity, the subdivision can be constructed by a decreasing
integer procedure. For primitive cone rays \(v,w\) in the relevant
lattice, take a basis \(v,e\), \(\det(v,e)=1\), with
\(w=a v+d e\), \(0\le a<d=\det(v,w)\). When \(d>1\), primitivity
gives \(1\le a<d\). Insert \(v+e\); the first cone has determinant
one and the second determinant \(d-a<d\). Repeat. This supplies
a finite regular refinement, including the marked rays, for every
order here. On the complement of the exceptional centres the inverse
quotient/source map is the deck class of
\((z,x_0/z^{2k},y_0/z^{3k})\); the choice of \(z\) changes that
representative by \(D\). The minimal-model maps of
\cref{night:P3F.41,night:P3F.46} contract the indicated vertical
curves to the original minimal regular source. No extra point/O
coefficient is introduced at centres where both divisors are absent.

Thus on the whole common graph, and on each of these refinements,
the coefficient equality \eqref{iv:eq:K96:EX11} gives
\begin{equation}\label{iv:eq:K96:EX12}
 \beta^*N_6=\pi^*M_6,\qquad N_6=\mathcal O((6G')-(O)).
\end{equation}
This denotes the actual Cartier line isomorphism just written.
Its inverse is the inverse frame map. Source and root translations
give an equivariant square: the root translation and its inverse
commute with \(D\), hence descend to the quotient; the invariant
quotient resolutions and the minimal regular source carry their
extensions by the graph construction in the two cited suppliers.
Their product sends the generic source/root graph to itself.
Closure and normalization therefore give inverse graph maps.
Pullback of the displayed section equations gives the same
coefficient square on every chart and refinement.

The reduced suspension coefficient is uniform in \(l\). The original
coordinates are
\(x=z^{-2(l+1)}X,y=z^{-3(l+1)}Y,t=z^{-m}\), so the Miller
weights and the selected height give
\begin{equation}\label{iv:k96:eq:EX.13}
 B_0=B'_{\rm sel}=h z^{-2}B'_6,\qquad h=1-t_c(r)z^m.
\end{equation}
Here \(B'_6=f_2'(p)^6 f'_6(T'p)/f'_6(p)\), with
\(f'_6=(f'_3)^2f'_{2,3G'}\), and all three factors are the literal
root chord functions. To compute its full leading coefficient put
\(\eta=z^{l+1}\), \(\sigma=\eta^2/z=z^k\) and \(q_\infty=\eta^3/z=z^m\).
Then
\[
 f'_2=\frac{Y-z-\eta X/2}{X-s\eta^2},\qquad
 f'_3=\frac{s\eta^2X(Y-z-\eta X/2)}
               {s\eta^2(Y+z+\eta X/2)-(s\eta^3+2z)X}.
\]
Equivalently the latter is
\[
 \frac{s z^kX(Y-z-z^{l+1}X/2)}
      {s z^k(Y+z+z^{l+1}X/2)-(s z^m+2)X}.
\]
At a generic identity-component point \(X=w_0^2,Y=w_0^3+O(z^2)\),
the inverse chord has
\(X(T'p)=2z/w_0+o(z)\), \(Y(T'p)=-z+o(z)\).
It follows directly that
\[
 f'_2(p)\longrightarrow w_0,\quad
 f'_3(p)/\sigma\longrightarrow-s w_0^3/2,\quad
 f'_3(T'p)/\eta^2\longrightarrow s.
\]
For the last limit, write \(\kappa=(Y+z)/X\);
the translated numerator is
\(-s\eta^2(\kappa+\eta/2)X(T'p)^2\), and its denominator is
\(2s\eta^2z-[s\eta^2(\kappa+\eta/2)+2z]X(T'p)\).
Their leading quotient is \(s\eta^2\).
The exact \(3G'\) coordinates are \(A(q_\infty)/\sigma^2\),
\(B(q_\infty)/\sigma^3\), with tangent \(C(q_\infty)/\sigma\);
hence
\[
 f'_{2,3G'}(p)
 =\frac{\sigma^3Y-B-C\sigma^2X+CA}
          {\sigma(\sigma^2X-A_6)}.
\]
Both at \(p\) and at \(T'p\), multiplication by \(\sigma\)
has limit \(-4/s\). Thus
\[
 f'_6(p)\sim-s\sigma w_0^6,\qquad
 f'_6(T'p)\sim-4s\eta^4/\sigma,\qquad
 B'_6/z^2\longrightarrow4,
\]
using \(\eta^4=\sigma^2z^2\).
This argument applies to every \(l\ge0\), since \(\sigma\to0\)
and \(s\) is a unit. The full divisor calculation and
\eqref{iv:eq:K96:EX12} give order two on every reduced component.
Normality extends \eqref{iv:k96:eq:EX.13} and its inverse as units;
its central coefficient is \(4h\). At \(l=0\) all these formulas
are exactly the quadratic maps of \cref{night:P3K.94}.

For the good branch write \(u=z^l\). Its source quotient factors
through the minimal cubic root
\[
 Y^2=X^3+r u^2X^2+uX+1,\qquad q_\infty=u^3.
\]
The kernel \(\mu_l\) acts only on \(z\); the residual \(\mu_3\)
has weights \((2,1)\) at each fixed point. At \(P=2G'\) use
\(w_P=X-su^2\), and at \(O\) use \(w_O=-X/Y\).
Their exact source coordinates on the adjacent section charts are
\(w_P/u^2=x-s\) and \(w_O/u^2=\tau_0\).
The quotient lattice is
\(\mathbb Z^2+\mathbb Z(2,1)/3\), with resolution rays
\((2/3,1/3),(1/3,2/3)\).

For either marked section the strict-section support function is
\[
 h_{\rm sec}(v_w,v_u)=\max(v_w-2v_u,0).
\]
Its character is \(w/u^2\) on the section cone and \(1\)
on the other cones. The pullback root-section order is \(v_w\),
so their difference is \(\min(v_w,2v_u)\).
On the full \(z\)-root it is \(\min(v_w,2l v_z)\).
Let \(E_P,E_O\) be the resulting complete divisors at the two centres.
The full equality is
\begin{equation}\label{iv:k96:eq:EX.14}
 \beta^*N_2=\pi^*M_2+E_P-E_O,\qquad N_2=\mathcal O((2G')-(O)).
\end{equation}
On a regular cone \(\sigma\), let \(\chi^{h_\sigma}\) be its
strict-section Cartier generator. The correction generator is
\(w/\chi^{h_\sigma}\), with reciprocal as inverse. At the two
marked charts take respectively this factor and its inverse.
Thus multiplication by
\[
 \rho_\sigma
   =\frac{w_P/\chi^{h_{P,\sigma}}}
          {w_O/\chi^{h_{O,\sigma}}}
\]
is the local arrow from the source line to the root line after
the canonical correction section is inserted, and multiplication
by \(\rho_\sigma^{-1}\) reverses it. A marked divisor absent from
a chart contributes the factor one. This gives the exact point/O
coefficient, including the actual units in \(w_P,w_O\).
Adjacent monomials give the same canonical rational line section,
so the arrows agree on overlaps.

The minimal cubic common root fan has rays
\((1,0),(2,1),(1,1),(1,2),(0,1)\).
Pull it back through \(u=z^l\) and use the preceding decreasing
subdivision to resolve its fibre product. The chart maps are the
dual monomials of \(v_u=l v_z\), with the actual section equations
retained. This constructs \(\beta,\pi,E_P,E_O\) for every \(l\);
the formula \(\min(v_w,2l v_z)\) gives each coefficient.

Translation by \(R\) is the flow whose time has order \(u^2\).
At either marked fixed point its actual expression is
\(w\mapsto w\varepsilon(w,u,r)+u^2 a(w,u,r)\), where
\(\varepsilon\) is a unit, and the inverse has the same form.
It preserves each ideal \((w,u^j),(u,w^j)\), \(j=1,2\):
the added term lies in the first ideal, and in the second the
difference of the \(j\)th powers is divisible by \(u\).
The inverse gives equality of ideals. Their invariant product and
normalized blowup give the stated common refinement. Pullback under
\(u=z^l\) preserves this equality. Thus both \(R\) and \(Q'=mR\)
lift to the graph and carry the complete correction
\(E_P-E_O\) and its canonical divisor section. This is the
equivariance of \eqref{iv:k96:eq:EX.14} used in the line lift.

\item \emph{The full commuting norm and finite character.}\label{iv:proof:K96:norm}
For either branch set \(N=\mathcal O((P)-(O))\), with \(P=6G'\)
or \(2G'\), respectively. The actual chord function is
\begin{equation}\label{iv:k96:eq:EX.15}
 g_{P,R}(p)=\frac{\ell_{P,R}(p)}{x(p)-x(P+R)}.
\end{equation}
Here \(\ell_{P,R}=y-y(R)-\mu_{P,R}(x-x(R))\), with the full
chord slope; this also equals its expression based at \(P\).
Its divisor is
\[
 (P)+(R)-(P+R)-(O)
       =((P)-(O))-t_{-R}^*((P)-(O)).
\]
Thus this coefficient gives the typed line arrow covering \(p-R\).
The points are distinct on a smaller punctured root disc.

Take the following full starting lift:
\[
 F(p,v)=\left(p-R,\ a_{\rm nor}\,g_{P,R}(p)\,v\right),\qquad
 a_{\rm nor}=
 \begin{cases}
  \tau(P),&P=6G',\\
  \tau(R),&P=2G'.
 \end{cases}
\]
Its inverse is
\[
 (p,v)\longmapsto
 \left(p+R,\,[a_{\rm nor}g_{P,R}(p+R)]^{-1}v\right).
\]
These formulas use the actual canonical Cartier frames and the
corrections in \eqref{iv:eq:K96:EX12} or \eqref{iv:k96:eq:EX.14}.
The normalizing functions have orders \(k\) and \(2l\),
with leading coefficients \(-s\) and \(-s/(2m)\), respectively.

A point approaching \(O\) has
\(x=\tau^{-2}+O(1)\), \(y=-\tau^{-3}+O(\tau^{-1})\);
the corresponding chord slope is \(-\tau^{-1}+O(1)\).
Multiplication of the full chord by that \(\tau\) tends to its
vertical denominator at a generic test point. Hence the displayed
lift has central coefficient exactly one.
In the reduced case the Hom multidegrees are zero, so its residual
vertical divisor is a whole-fibre vector; the generic limit fixes
its order and coefficient on every component. The central line is
trivial on the connected reduced fibre, so that coefficient is one
there. In the good case the central fibre is smooth and connected.
The chord divisor is exactly the displayed horizontal divisor.
The height-one argument therefore extends \(F\) and the written
inverse through the whole root family. Its full factor
\(a_{\rm nor}\), with its sign and unit, has been retained.

This particular lift commutes with the deck. The root coordinate
weights are \((-2k,-3k)\), with \(k=2l+1\) in the reduced case
and \(k=2l\) in the good case. The numerator and denominator of
\eqref{iv:k96:eq:EX.15} have weights \(-3k,-2k\), so \(g_{P,R}\)
has weight \(-k\). Each \(\tau\)-factor has weight \(k\).
Their product has weight zero, exactly, on the whole rational chart.
The extending arrows therefore satisfy \(DFD^{-1}=F\) everywhere.
In particular the possible finite commutator factor in the general
norm formula of \cref{night:P3F.41,night:P3F.46} is
\(\chi=\zeta_m^k\zeta_m^{-k}=1\) for this actual lift.
Its even-order factor \(\chi^{nm(m-1)/2}\) is consequently one.

The maps \(B_0=B'_{\rm sel}\) and \(F^m\) have the same source
translation \(t_{-Q'}\). Their ratio is an automorphism over the
identity of the line on a compact connected fibre, hence a base
unit. In rational frames its exact value is
\[
 \beta_F(z,r)
  =\frac{B_0(p)}
    {\displaystyle\prod_{j=0}^{m-1}
       a_{\rm nor}\,g_{P,R}(p-jR)}.
\]
The quotient is independent of \(p\); the correction frame maps are
included on both endpoints. It has central value four and is deck
invariant. Its analytic \(m\)th root is fixed by the entire reference
lift. The quotient of its deck transform by itself is a constant
\(m\)th root of unity and equals one at \(z=0\); thus that root is
also invariant. Multiplication by this root and its reciprocal give
\[
 \widetilde F=\beta_F^{1/m}F,\qquad
 A_0=\zeta_m^d\widetilde F^{\,n}D.
\]
Their exact norm identities are
\begin{equation}\label{iv:k96:eq:EX.16}
 \widetilde F^m=B_0,\qquad A_0^m=B_0^n,\qquad [A_0,B_0]=1.
\end{equation}
Here \(D^m=1\), \((\zeta_m^d)^m=1\), and all three factors
commute by the preceding maps. The inverses are
\(B_0^{-1}=\widetilde F^{-m}\) and
\(A_0^{-1}=D^{-1}\widetilde F^{-n}\zeta_m^{-d}\).
This retains every character and both signed norms.

\item \emph{The annular map with its whole reference.}\label{iv:proof:K96:annulus}
Fix the prescribed scalar root \(R_\lambda\), with
\(R_\lambda^m=\lambda\ne0\), independently of \(r\), and put
\[
 B_\lambda=\lambda B_0,\qquad A_\lambda=R_\lambda^n A_0.
\]
On the ordinary line the same symbol \(B_\lambda\) means its original
suspension; on the root it means its conjugate by the following
explicit \(I_z\).
For a chosen root over the smooth annulus let
\[
 I_z:(q_\infty,x_0,y_0;v)
       \longmapsto(z,x_0/z^{2k},y_0/z^{3k};\rho_\sigma v).
\]
For the reduced graph \(\rho_\sigma\) is the equal-Cartier-frame
coefficient in \eqref{iv:eq:K96:EX11}; for the good graph it is the
complete monomial/section ratio in \eqref{iv:k96:eq:EX.14}.
The inverse sends the source coordinates to
\((z^m,z^{2k}X,z^{3k}Y)\) and multiplies the line coefficient by
\(\rho_\sigma^{-1}\) in the matched frames. Thus
\(I_{\zeta_m z}=DI_z\) and
\(I_zB_{\lambda,\rm ordinary}I_z^{-1}=\lambda B_0\).

Use the full Lie cover of the rigidified degree-zero line.
For periods \(\omega_1,\omega_2\) of the invariant differential,
the map \(\zeta=\zeta_{\rm raw}/\omega_1\) has inverse
\(\zeta_{\rm raw}=\omega_1\zeta\) and
\(\tau_{\rm ell}=\omega_2/\omega_1\).
If \(a_P\) is the Abel coordinate of \(P\), the exact flat-frame
coefficient is
\[
 C(\zeta)=c_*\,
      \frac{\vartheta(\zeta-a_P;\tau_{\rm ell})}
           {\vartheta(\zeta;\tau_{\rm ell})}.
\]
The factor \(c_*\) is its value ratio to the given rigidification,
including the graph, chord and Miller maps. The line map is
\((\zeta,v)\mapsto(\zeta,C(\zeta)v)\), with inverse multiplying by
\(C(\zeta)^{-1}\). The three Lie periods are
\[
 (1,0),\qquad(\tau_{\rm ell},a_P),\qquad(0,1),
 \qquad V=\exp(2\pi i\ell).
\]
Every full translation lift has constant coefficient in this frame:
its coefficient is an invertible holomorphic function on the compact
elliptic fibre. It is therefore a translation in this additive cover,
and these translations commute. The deck-equivariant rigidification
pulled back by \(I_z\) gives the linear deck map \(D_*\).
This supplies the actual commutation used below with all line factors.

Cover a fixed smooth cap annulus by the two angular sectors of the
reference. Put
\[
 s_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\quad
 z_\alpha=\exp(2\pi i s_\alpha/m),\quad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac dm,\quad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F.
\]
The logarithm is in this full Lie cover: its source part is the
negative Abel integral of \(R\), and its scalar part contains
\(a_{\rm nor},g_{P,R},\beta_F^{1/m}\), and both endpoint Cartier maps.
The sector arrow is
\begin{equation}\label{iv:k96:eq:EX.17}
 \Phi_\alpha=\operatorname{Exp}
 \bigl(n s_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha\bigr)
                      I_{z_\alpha}.
\end{equation}
Its source displacement is the signed \(-n s_\alpha\) Abel integral
of \(R\); its scalar includes
\(R_\lambda^{n s_\alpha}\exp(2\pi i d s_\alpha/m)\).

On an overlap let \(s_\beta=s_\alpha+k_{\alpha\beta}\) and
\(f_\beta=D_*^{k_{\alpha\beta}}f_\alpha+\Pi_{\alpha\beta}\).
The entire reference fixes all integral period coefficients,
suspension integers \(j_{\alpha\beta}\) and lattice columns
\(\Lambda_{\alpha\beta}\). Their period functions are transported
holomorphically in \(r\). Prescribe
\begin{equation}\label{iv:k96:eq:EX.18}
 h_\beta-D_*^{k_{\alpha\beta}}h_\alpha
   =-n s_\alpha\Pi_{\alpha\beta}
       +j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta},
 \qquad b_\beta=\operatorname{Log}_\beta B_\lambda.
\end{equation}
Express these vectors in the ordinary Lie bundle via \(I_z\).
As in \hyperref[iv:proof:K94:annulus]{the complete annular construction}
of \cref{night:P3K.94}, its scalar vector \(\delta\) is fixed.
If local other frame vectors have differences
\(e_\beta-e_\alpha=c_{\alpha\beta}\delta\), solve
\(g_\beta-g_\alpha=c_{\alpha\beta}\) by the same Cauchy operator.
Then \(e=e_\alpha-g_\alpha\delta\) is global. The frame map
\[
 u e_\alpha+v\delta\longmapsto u e+(v+ug_\alpha)\delta
\]
has inverse subtracting \(ug_\alpha\), and carries every period.

In that frame extend the whole reference \(h_\alpha^*\) to
\(h_\alpha^0\). Let \(E_{\alpha\beta}\) be the residual in
\eqref{iv:k96:eq:EX.18}; it vanishes at the reference parameter.
For the fixed annulus partition and the fixed larger cutoff, put
\[
 k_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},\qquad
 \omega=\bar\partial k_\alpha,\qquad
 v(q_\infty,r)=\frac1\pi\int
          \frac{\omega(w,r)}{q_\infty-w}\,dA(w),\qquad
 h_\alpha=h_\alpha^0+k_\alpha-v.
\]
The residual and contours are those in
\eqref{iv:eq:K94:EU11e}. The common \(\omega\) and its Cauchy
transform are holomorphic in \(r\) and zero at the reference.
On the smaller annulus \(\bar\partial v=\omega\), so the displayed
\(h_\alpha\) solves the exact overlap equation with its entire
reference value. Any finite averaging acts on these vector
cochains; the lattice, suspension and character columns remain fixed.

Subtracting the \(k_{\alpha\beta}\)-fold cap logarithm from the
two sector expressions leaves exactly
\(j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}\). Therefore
\begin{equation}\label{iv:k96:eq:EX.19}
 \Phi_\beta=A_\lambda^{k_{\alpha\beta}}
                B_\lambda^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \Phi_\alpha B_{\lambda,\rm ordinary}=B_\lambda\Phi_\alpha,
 \qquad A_\lambda^m=B_\lambda^n.
\end{equation}
Writing \(L_\alpha=n s_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha\),
the inverse is
\[
 \Phi_\alpha^{-1}
       =I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha).
\]
The negative translation acts first in the root cover and \(I^{-1}\)
then returns to the ordinary line. Both compositions are the
identity in the Lie cover and hence in its actual period and
suspension quotients. The finite cap itself uses the extending
root maps; the annular logarithm is used only on its annulus.
All source, line, root, norm and cochain maps are single valued
over \(\Delta_r\). Their source-parameter closing is the identity,
and the original scalar remains fixed.

\item \emph{The fan, the proper family and its zero return.}\label{iv:proof:K96:family}
The selected cusp is disjoint from the collision.
For \(x_c=(2\rho^2-\rho-1)/9\), its local maps are exactly
\[
\begin{gathered}
 u_c=y-(x-x_c)\sqrt{x+r+2x_c},\\
 v_c=y+(x-x_c)\sqrt{x+r+2x_c},\\
 H_c=x+2t_c+q,\quad U_c=u_c/H_c,\ V_c=v_c.
\end{gathered}
\]
They give \(U_cV_c=q\). Their inverse has
\(q=U_cV_c\), \(y=(H_cU_c+V_c)/2\) and the unique local solution
\[
 (x-x_c)\sqrt{x+r+2x_c}=(V_c-H_cU_c)/2.
\]
The derivative is nonzero; at \(r=0\),
\(t_c=-4/27,x_c=2/9,H_c=-2/27\). These are the branch-preserving
maps of \hyperref[iv:proof:K94:fan]{the selected-node construction}
in \cref{night:P3K.94}.

Let \(Q_T=q\eta_Q(q,r)\) be its full Tate period and let \(g\) be
the marked multiplicative coordinate of \(G\). The line \(M_a\)
has the exact theta/Cartier map fixed by the divisor
\((aG)-(O)\) and the given rigidification, with reciprocal inverse.
In that frame the full source and suspension periods are
\[
 D_Q:(Z,V)\longmapsto(Q_TZ,g^aV),\qquad
 B_\lambda:(Z,V)\longmapsto(g^{-b}Z,\lambda q b_1V).
\]
Here \(b_1=C(Z/g^b)B_{\rm sel}(p(Z))/(qC(Z))\), evaluated at any
fixed ordinary section; compactness makes it independent of \(Z\).
It contains every original coefficient. Thus for
\(\chi_{u,v,h}=Z^uV^vq^h\),
\[
 D_Q^*\chi_{u,v,h}
    =\eta_Q^u g^{av}\chi_{u,v,h+u},\qquad
 B_\lambda^*\chi_{u,v,h}
    =g^{-bu}(\lambda b_1)^v\chi_{u,v,h+v}.
\]
The inverse maps subtract \(u\) or \(v\) from the height and use the
reciprocal units. For every prescribed integral-basis fan these
are its exact cone-character maps and face identifications.
The physical cocharacter \(V\mapsto e^{i\theta}V\) has weight \(v\).
All fan and line markings therefore extend over the same disc.

The primitive cap generator is \(H_{\rm cap}=A_\lambda^n\).
The full group map and inverse are
\[
 \mathbb Z^2/\mathbb Z(m,-n)\longrightarrow\mathbb Z,\quad
 [(i,j)]\longmapsto ni+mj,\qquad
 h\longmapsto[(nh,0)].
\]
Indeed \((i,j)-(n(ni+mj),0)=(-nj)(m,-n)\).
It follows, as actual source/line maps, that
\[
 H_{\rm cap}^m=B_\lambda,\qquad H_{\rm cap}^n=A_\lambda,\qquad
 H_{\rm cap}=R_\lambda\,\zeta_m^{nd}\widetilde F D^n.
\]
Its inverse is \(R_\lambda^{-1}D^{-n}\widetilde F^{-1}\zeta_m^{-nd}\).
This retains the finite character and works for both signs.
On compact source/cap charts the full coefficient maps and
reciprocals have uniform bounds. For each fixed order and fan,
the prescribed scalar can be taken below their common threshold.
The displayed \(H_{\rm cap}\) is then strictly contracting.
Its norm shell is compact, and \(H_{\rm cap}^h\) can equal a unit
rotation only for \(h=0\); that rotation is then one. Thus the
quotient is smooth and its physical circle is free on the cap.

The ordinary norm shells and the protected periodic toric
fundamental regions are also compact uniformly over the source
disc, by the actual character maps. The product resolutions,
line maps and annular squares therefore give a proper smooth
submersion to \(\Delta_r\), with its complex orientation.
This is the quotient construction of
\cref{night:P3F.41,night:P3F.46}, with all its data now specified
over the collision disc.

At \(r=0\) take the E6-B entry of \cref{night:P3F.46} with
\[
 (m_6,m_2)=(m,1),\qquad(n_6,n_2)=(n,0),
\]
and \((a,b)=(6,1)\) or \((2,3)\), respectively.
The ordinary \(III\) site is its order-one root with
\(A_2=1\), \(H_2=B_\lambda\): the line quotient is literally the
ordinary filling. At infinity use \(B_{\rm sel}|_{r=0}\), the
same prescribed norm root and character and the scalar parameter
\(R_\lambda\) in that supplier. Its suspension and annular
reference are then the maps just constructed. The determinant is
\(m_2n_6+m_6n_2=n=\pm1\).

Here are the full integral sphere maps at this specialization.
For \((a,b)=(6,1)\) the degree-two boundary map is
\[
 (r_6,s_6,r_2,s_2)\longmapsto
 (-s_6-s_2,\ 3s_6+2s_2,\ -r_6-\kappa_6s_6,\
                                    -r_2-\kappa_2s_2).
\]
Its inverse on \((g_1,g_2,C_6,C_2)\) is
\[
 s_6=g_2+2g_1,\quad s_2=-g_2-3g_1,\quad
 r_6=-C_6-\kappa_6s_6,\quad r_2=-C_2-\kappa_2s_2.
\]
For \((a,b)=(2,3)\) the torsion coordinate has order three.
In the complete source and target groups its map is
\[
 (\eta,r_6,s_6,r_2,s_2)\longmapsto
 (\eta+2r_6+s_6+r_2,\ -s_2,\ -s_6+2s_2,\
                   -r_6-\kappa_6s_6,\ -r_2-\kappa_2s_2).
\]
The first coordinate is taken modulo three. Its inverse is
\[
\begin{gathered}
 s_2=-g_1,\quad s_6=-g_2-2g_1,\\
 r_6=-C_6-\kappa_6s_6,\quad r_2=-C_2-\kappa_2s_2,\\
 \eta=\tau-2r_6-s_6-r_2\pmod3.
\end{gathered}
\]
Thus all collar coefficients and the complete torsion map remain.

In degrees one and three the common physical map is
\[
 (\alpha_6,\gamma_6,\alpha_2,\gamma_2)\longmapsto
 (\alpha_6-\alpha_2,\ \gamma_6+\gamma_2,\
                         n\alpha_6-m\gamma_6,\ -\gamma_2).
\]
Its inverse on \((a_0,b_0,h_6,h_2)\), for either sign, is
\[
 \gamma_2=-h_2,\quad\gamma_6=b_0+h_2,\quad
 \alpha_6=n(h_6+m(b_0+h_2)),\quad\alpha_2=\alpha_6-a_0.
\]
The finite boundary elliptic group maps isomorphically to cap
torsion before this free-block elimination, as in the complete
integral maps of \cref{night:P3F.46}. The remaining degree-four
map is \((1,-1)\), and degree zero is its recorded incidence map.
The residual fundamental group has
\(h_6^m=h_2\) and \(h_6^n=1\), hence is trivial.
The exact fixed-tube and Gysin maps in that theorem consequently
give the standard oriented \(S^6\) on the reference fan.

For an arbitrary prescribed fan, follow the finite column-move
reduction of \cref{night:P3F.35}. Each move is the actual periodic
flop with its common blowup. Locally the two small resolutions of
a rank-one \(2\)-by-\(2\) matrix \(M\) record respectively its image
line and its row line. Their common blowup records both:
\[
 ([v],[\varphi],M),\qquad M\in
       \mathbb Cv\otimes\mathbb C\varphi
       =\mathcal O(-1,-1)_{([v],[\varphi])}.
\]
The two morphisms forget respectively \([\varphi]\) and \([v]\).
Off \(M=0\), their inverses recover the missing row or image line
from \(M\). On the exceptional divisor they are the two ruling
projections; no inverse is asserted there. These maps are identity
on the matched complement and use the written character maps on
the common torus. The exceptional line has degree \(-1\) on each
contracted ruling, so the added integral \(H^2,H^4\) summands are
primitive. The full blowup and van Kampen maps of the supplier
therefore preserve sphere homology and simple connectivity at every
finite step. This gives the standard oriented sphere on every
prescribed fan, with its line and physical marking.

Choose a smooth horizontal distribution on the constructed proper
disc family. Transport from the central fibre along \(u\mapsto ur\)
gives \(\Psi_r:X_0\to X_r\); reversed radial transport is its inverse.
The map
\[
 (r,x)\longmapsto(r,\Psi_r(x))
\]
is an oriented product trivialization, and its two values at the
boundary cut agree because \(r\) is a point of the full disc.
All atlas closing maps above are the identity there. The return in
this product is the identity. Interpolating two horizontal
splittings gives an isotopy of their endpoint maps; properness
makes all its time maps defined on the compact fibres.

For that isotopy \(\varphi_u\) from the identity and a collar cutoff
\(\chi\) equal to zero at the inner end and one at the outer end,
the exact collar map and inverse are
\[
 (s,x)\longmapsto(s,\varphi_{\chi(s)}(x)),\qquad
 (s,x)\longmapsto(s,\varphi_{\chi(s)}^{-1}(x)).
\]
They agree with the identity on the inner collar and carry the
outer clutch to the stated endpoint. Extending by the identity
on the remaining disc gives an oriented diffeomorphism with the
identity disc clutch. Every isotopy map preserves orientation.
Thus the positive boundary return is \(0\in\Theta_7\) for both
entire cap progressions, every prescribed character/reference
and every lattice-basis fan.

\item \emph{The complete marked-cover map.}\label{iv:proof:K96:cover}
At either \(w_*^2=3/2\), the parameter map in the statement has
\(D_w=-3/2\) and \(dr/dw=-16w_*/9\ne0\). Its inverse is the
analytic square root with that value of
\[
 w^2=\frac{3\rho}{\rho-1},\qquad D_w=\frac3{\rho-1}.
\]
It satisfies \(\rho=w^2/D_w\) and \(D_w^3t_c=w^2-1\).
The real determinant of its nonzero complex derivative is positive.
The full affine source map and inverse are
\[
 (x,y,t)\mapsto(D_w^2x,D_w^3y,D_w^3t),\qquad
 (X,Y,T)\mapsto(D_w^{-2}X,D_w^{-3}Y,D_w^{-3}T).
\]
They send \(G,O,aG,bG\) to their marked counterparts by the chord
law. The induced Cartier line map sends the pulled-back section
equations and canonical rational line section to those counterparts;
its inverse uses the reciprocal coordinate units.

The full Miller weights are
\(f_{2,r}=D_w^{-1}f_{2,w}\),
\(f_{3,r}=D_w^{-2}f_{3,w}\),
\(f_{6,r}=D_w^{-5}f_{6,w}\), as in
\eqref{iv:eq:K94:EU14}. The six \(f_2\) factors in
\eqref{iv:eq:K96:EX1} give weight \(D_w^{-6}\).
For \(B_{6,1}\), its two endpoint \(f_6\) factors cancel, giving
the same weight. The selected-height factor has weight \(D_w^6\).
Consequently the complete \(B_{\rm sel}\) and \(\lambda\) are
unchanged under the stated line map for both pairs.

Fix the analytic unit \(A_w\) with \(A_w^m=D_w^3\) and its
prescribed reference value, retaining its possible finite phase.
Put \(c_w=D_w^{-2}A_w^k\). On either root progression the full map is
\[
 (z,X_r,Y_r)\longmapsto
       (\widehat z=A_w^{-1}z,\widehat X=c_w^2X_r,
                                      \widehat Y=c_w^3Y_r),
\]
with inverse
\[
 (\widehat z,\widehat X,\widehat Y)\longmapsto
       (A_w\widehat z,c_w^{-2}\widehat X,c_w^{-3}\widehat Y).
\]
Indeed \(q_{\infty,w}=D_w^{-3}q_{\infty,r}\),
\(x_{0,w}=D_w^{-4}x_{0,r}\),
\(y_{0,w}=D_w^{-6}y_{0,r}\). These are exactly the preceding
root substitutions. The transformed root equation has coefficients
\[
 \widehat Y^2=\widehat X^3
 +(3-2w^2)\widehat z^{\,2m-2k}\widehat X^2
 +D_w\widehat z^{\,3m-4k}\widehat X
 +\widehat z^{\,4m-6k}.
\]
For the good branch the exponents are \(2l,l,0\);
for the reduced branch they are \(2l+2,l+2,2\).
The relation \(3k=2m\) in the good case gives \(c_w^3=1\);
the relation \(3k+1=2m\) in the reduced case gives
\(c_w^3A_w=1\). Thus \(G'\) is carried to its marked section
in both cases. The maps commute with the full deck.

The root parameter \(\tau'=-X/Y\) is multiplied by \(c_w^{-1}\),
and the actual chord-over-vertical function by \(c_w\).
Their product in the chosen \(F\) is therefore exactly preserved.
The root Cartier generators and corrections are transported by
the same source isomorphism and their reciprocal frame maps.
It follows that the full \(B_0,F,\beta_F\), chosen \(m\)th root,
finite character, norm and annular square are carried by these
maps. Every unit \(D_w,A_w,c_w\) is single valued on each of the
two marked discs with its specified reference value.

Finally \(dX/(2Y)=D_w^{-1}dx/(2y)\) and the corresponding periods
have the same factor. The normalized Abel coordinate and Tate
period are equal under that explicit division and its inverse.
Transport the flat line frame by the Cartier map, so its \((Z,V)\)
coordinates are unchanged. With \(Q=T-T_c=D_w^3q\), the exact
cone-character map is
\[
 Z^uV^vQ^h=D_w^{3h}Z^uV^vq^h,
\]
with inverse factor \(D_w^{-3h}\). It preserves the prescribed
integral fan and the physical cocharacter. The source/root maps
and all line/cap phases close as the identity on each marked disc.
Their positive boundary orientations agree, so the same zero
return holds at both points \(w^2=3/2\).
\end{enumerate}
\end{proof}

\subsection{The marked source at infinity}\label{iv:sec:k97-remainder}

\begin{theorem}[The marked source at infinity]\hypertarget{tag-02WB}{}\label{night:P3K.97}
\StatementRecord{night:P3K.97}{proved}{02WB}{the definitions and constructions stated in the proof}
Let \(w\) vary on a sufficiently small disc about either point \(w^2=3\), and put
\[
 D=w^2-3,\qquad R=3-2w^2,\qquad v=w^2-1,\qquad
 r=R/D^2,\qquad t_c=v/D^3.
\]
On the punctured disc take
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 M_a=\mathcal O((aG)-(O)),\qquad Q=bG,
\]
with selected whole zero \(t=t_c\) and suspension
\(B_{\rm sel}=(t-t_c)B_{a,b}/t^3\). Use either complete progression
\[
 (a,b;m)=(6,1;3l+2),\quad l\ge0,\qquad
 (a,b;m)=(2,3;3l),\quad l\ge1.
\]
Fix \(n=\pm1\), any prescribed character \(\zeta_m^d\), the entire
reference annular map, and a sufficiently small nonzero scalar with
its prescribed root. All other sites have their ordinary fillings.
For every prescribed lattice-basis fan at the selected cusp, the
source, line, root, physical-circle and annular maps constructed below
identify this punctured family with the restriction of a smooth
proper oriented sphere family on the full disc
\[
 Y^2=X^3+RX^2+DTX+T^2,\qquad G=(0,T),\qquad q=T-v.
\]
The identification carries both point and tensor Tate frames, every
period, the full finite-root character and all parameter scalar factors.
It intertwines the specified forward endpoints and their inverse
physical closings. The positive marked \(w\)-loop has return
\(0\in\Theta_7\).
The parameter map
\[
 \epsilon=1/r=\frac{D^2}{3-2w^2}
\]
has local degree two at each chosen point. The endpoint and return
asserted here belong to this marked loop over the degree-two infinity
meridian.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The native source and its full line coefficients.}\label{iv:proof:K97:source}
Fix one of the two points \(w_*\), and shrink its disc. Then
\[
 R=-3-2D,\qquad v=D+2,\qquad
 s_0=D^2/4-R=\frac{(D+2)(D+6)}4
            =\frac{(w^2-1)(w^2+3)}4
\]
are holomorphic, with \(s_0=3,v=2\) at \(D=0\). The source is
\begin{equation}\label{iv:eq:K97:DZ61}
 Y^2=X^3+RX^2+DTX+T^2,\qquad G=(0,T),\qquad q=T-v.
\end{equation}
Its elliptic discriminant is
\[
 \Delta=-432T^2(T-v)(T-v_1),\qquad
 v_1=-R^2(D+6)/27.
\]
At \(D=0\), \(v_1=-2\). Thus the selected node, the other node
and the \(I_2\) at \(T=0\) remain distinct.

Set
\[
 U=Y-T-DX/2,\qquad V=Y+T+DX/2,\qquad
 \widehat X=X\sqrt{X-s_0}.
\]
The fixed branch of the square root gives
\[
 UV=\widehat X^2,\qquad
 T=(V-U-DX)/2,\qquad Y=(U+V)/2.
\]
The inverse \(X=\chi(\widehat X,w)\) is the unique small solution of
the displayed equation for \(\widehat X\); its derivative in \(X\)
at zero is a nonzero unit. The two resolution charts are
\[
 \widehat X=U\alpha,\quad V=U\alpha^2,\qquad
 \widehat X=V\beta,\quad U=V\beta^2.
\]
Their overlap maps are
\((U,\alpha)\mapsto(U\alpha^2,\alpha^{-1})\) and
\((V,\beta)\mapsto(V\beta^2,\beta^{-1})\), inverse to one another.
These maps retain \(T\) and the parameter \(w\).

On the smooth group locus translation by \(\pm G\) is
\[
 k_\pm=(Y\mp T)/X,\qquad
 X_\pm=k_\pm^2-R-X,\qquad Y_\pm=\mp T-k_\pm X_\pm .
\]
The inverse slope is \(-k_\pm\), so their compositions are the
identity. Here are the extending charts.
For \(X=T\alpha,Y=T\beta\),
\[
 \beta^2=T\alpha^3+R\alpha^2+D\alpha+1,\qquad
 k_+=\frac{\beta-1}{\alpha}
     =\frac{D+R\alpha+T\alpha^2}{\beta+1}.
\]
The latter expression is regular at \((\alpha,\beta)=(0,1)\).
For \(T=Xu,Y=Xh\), the complete \(+G\) map is
\begin{equation}\label{iv:eq:K97:DZ611}
 \begin{gathered}
 X=h^2-R-Du-u^2,\qquad X_+=u(D-2h+2u),\\
 u_+=\frac{X}{D-2h+2u},\qquad h_+=-u_+-h+u.
 \end{gathered}
\end{equation}
At the two component intersections,
\((D-2h)(D+2h)=4s_0\ne0\).
The involution \(J(u,h)=(u,-h)\) is self-inverse and represents
\(Y\mapsto-Y\); hence
\[
 u_-=\frac{X}{D+2h+2u},\qquad h_-=u_--h-u
\]
is the opposite translation \(Jt_GJ\).

The zero-section coordinate is \(\tau=-X/Y\).
Write \(X=\tau^{-2}e,\ Y=-\tau^{-3}e\), where the holomorphic unit
\(e(0,T,w)=1\) is determined by
\[
 e^2=e^3+R\tau^2e^2+DT\tau^4e+T^2\tau^6.
\]
Its defining derivative at \(e=1,\tau=0\) is nonzero. Translation
from this chart to the \(G\)-chart has
\[
 \alpha_+=\frac{2\tau+D\tau^2}{e}
                  +\frac{2T\tau^4}{e^2},\qquad
 \beta_+=-1+\left(\tau^{-1}+\frac{T\tau^2}{e}\right)\alpha_+ .
\]
Both extend at \(\tau=0\), with \((\alpha_+,\beta_+)=(0,1)\)
and \(\partial\alpha_+/\partial\tau=2\).
In the chart at \(-G\), put
\(H=(\beta-1)^2-R\alpha^2-T\alpha^3\). The target zero-section
coordinate is
\[
 \tau_+=\frac{\alpha H}{(\beta-1)H+T\alpha^3}.
\]
Its denominator is a unit at \((0,-1)\).
The opposite chord gives each inverse, and the nonzero derivatives
give the same local analytic inverses at their chart origins.
Thus these charts cover the full source translations and their
inverses over the disc.

The rational point-line factors are
\begin{equation}\label{iv:eq:K97:DZ62}
 f_2=\frac{U}{X-s_0},\qquad
 f_3=\frac{s_0XU}{s_0V-(Ds_0+2T)X},\qquad
 f_6=f_3^2f_{2,3G}.
\end{equation}
For \(3G=(X_3,Y_3)\), the last factor is the full tangent quotient
\[
 \begin{gathered}
 f_{2,3G}(p)=
 \frac{Y-Y_3-\mu_3(X-X_3)}{X-X_6},\\
 \mu_3=\frac{3X_3^2+2RX_3+DT}{2Y_3},\qquad
 X_6=\mu_3^2-R-2X_3 .
 \end{gathered}
\]
Multiplication by \(r_a=f_a^{-1}\) maps
\(M_a\) to \(M_1^{\otimes a}\); multiplication by \(f_a\) is its inverse.
The two endpoint factors therefore give, with \(T_G(p)=p-G\),
\[
 B_{6,1}(p)=f_2(p)^6\frac{f_6(T_Gp)}{f_6(p)},\qquad
 B_{2,3}(p)=f_2(p)f_2(T_G^3p)f_2(T_Gp)^2f_2(T_G^2p)^2.
\]
The latter is the complete coefficient of
\eqref{iv:eq:K96:EX1}. Their source maps are \(T_G\) and \(T_G^3\).
Each inverse uses the reciprocal full coefficient at the inverse
source point. The selected map is
\begin{equation}\label{iv:eq:K97:DZ63}
 B_{\rm sel}=\frac q{T^3}B_{a,b}.
\end{equation}

At the generic \(I_2\) components the orders of \(f_2\) are zero
and one: on the nonidentity component
\[
 f_2=T\frac{\beta-1-D\alpha/2}{-s_0+T\alpha}.
\]
The translation exchanges the two components.
The displayed \(f_3\) has generic orders zero and one on them.
The same holds for the full tangent quotient at \(3G\): its
numerator has a single \(T\) factor in the exceptional chart,
while its vertical denominator is a unit there. At \(D=T=0\),
\(X(6G)=3\), so this denominator remains a unit on the parameter disc.
Thus \(f_6=f_3^2f_{2,3G}\) has component orders zero and three.
The endpoint formula gives orders \(0+3-0=3\) and
\(6+0-3=3\) for \(B_{6,1}\); the three-step \(B_{2,3}\)
has order three on each component as well.
Both suspensions therefore have finite vertical divisor \(3F_0\).
At each other finite irreducible fibre their factors are generic
units. The root calculation below gives the remaining order
\(-2F_\infty\), so \eqref{iv:eq:K97:DZ63} has exactly its selected
simple whole-fibre zero.
For the parameter divisor use
\[
 (X,T,Y)=(1,1,\sqrt{-1-D}),\qquad \sqrt{-1}=i.
\]
At \(D=0\) every required marked multiple has rational coordinates,
whereas this section has \(Y=i\notin\mathbb Q\); \(T,q,s_0\) are units.
The complete coefficients and reciprocals have zero parameter order.
On the smooth resolved total source the height-one extension for
the invertible Hom sheaf therefore extends both inverse line maps
over the remaining codimension-two loci. All scalar factors remain
those in \eqref{iv:eq:K97:DZ63}.

\item \emph{The roots, Cartier graphs and commuting norms.}\label{iv:proof:K97:roots}
Use native root coordinates \((z,\xi,\upsilon)\), defined by
\[
 q_\infty=1/T=z^m,\qquad X_0=q_\infty^2X=z^{2k}\xi,\qquad
 Y_0=q_\infty^3Y=z^{3k}\upsilon .
\]
The inverse on a chosen punctured root divides \(X_0,Y_0\) by
these powers. The two equations are
\begin{equation}\label{iv:eq:K97:DZ64}
 \begin{array}{ll}
 m=3l,\ k=2l:&
 \upsilon^2=\xi^3+Rz^{2l}\xi^2+Dz^l\xi+1,\quad G'=(0,1),\\
 m=3l+2,\ k=2l+1:&
 \upsilon^2=\xi^3+Rz^{2l+2}\xi^2+Dz^{l+2}\xi+z^2,\quad G'=(0,z).
 \end{array}
\end{equation}
The complete deck and inverse are
\[
 \mathcal D(z,\xi,\upsilon)
       =(\zeta_m z,\zeta_m^{-2k}\xi,\zeta_m^{-3k}\upsilon),\qquad
 \mathcal D^{-1}(z,\xi,\upsilon)
       =(\zeta_m^{-1}z,\zeta_m^{2k}\xi,\zeta_m^{3k}\upsilon).
\]

In the reduced branch put \(b_0=Dz^l,c_0=Rz^{2l}\) and
\(c=\sqrt{1+b_0\xi+c_0\xi^2}\).
The maps \(U_r=\upsilon-zc,\ V_r=\upsilon+zc\) give
\(U_rV_r=\xi^3\), with inverse
\(\upsilon=(U_r+V_r)/2\) and the unique small solution of
\(2zc=V_r-U_r\). Its derivative in \(z\) is two at the origin.
The three \(A_2\) charts, their inverse overlaps, the full translation
\[
 (\alpha,\beta)\longmapsto
       ((\beta-\alpha)F_{\rm tr}/H_{\rm tr},-\alpha H_{\rm tr})
\]
and its inverse \(Jt_{G'}J\), \(J(\alpha,\beta)=(-\beta,-\alpha)\),
are exactly the rational functions
\eqref{iv:eq:K96:EX7} with the written \(b_0,c_0\).
Every term of those functions is retained; their unit denominators
have value one at the origin. The identity of coordinates
\((X,Y,a,b)=(\xi,\upsilon,\alpha,\beta)\) and its inverse specify this
substitution. It is an identity in the independent coefficients
\(b_0,c_0\), so it proves these maps for every parameter \(D\) here.
The vertical field is the full field \eqref{iv:eq:K96:EX8} with
\(J_0=b_0+2c_0\alpha\beta\), and its inverse time map uses the negative time.

Write \(P\) for the division section denoted \(R_{\rm div}\) in
the original formulas; the identification and inverse are \(P=R_{\rm div}\).
For good roots \(P=[m]^{-1}(3G')\) at the formal identity.
For reduced roots
\[
 P=2G'-[m]^{-1}((2m-1)G'),\qquad mP=G'.
\]
Here \(2m-1=3(2l+1)\), and the inverse formal-group derivative is \(1/m\).
Twice the written translation followed by the negative formal flow
constructs \(t_P\); the reverse composition constructs \(t_{-P}\).
The deck invariance follows from this equation and the unique formal
inverse with its specified central component.

For the full section equations at infinity put
\[
 \begin{gathered}
 A(q_\infty)=\frac{4+2Ds_0q_\infty}{s_0^2},\qquad
 B(q_\infty)=\frac8{s_0^3}+\frac{6Dq_\infty}{s_0^2}
                      +q_\infty^2\left(\frac{D^2}{s_0}-1\right),\\
 C(q_\infty)=
 \frac{3A^2+2Rq_\infty^2A+Dq_\infty^3}{2B},\\
 A_6=C^2-Rq_\infty^2-2A,\qquad B_6=-B-C(A_6-A),\qquad L=-A_6/B_6 .
 \end{gathered}
\]
These are \(X_0(3G),Y_0(3G)\), its tangent, and the coordinates of \(6G\).
Their central values are
\[
 A(0)=4/s_0^2,\quad B(0)=8/s_0^3,\quad C(0)=3/s_0,\quad
 A_6(0)=1/s_0^2,\quad B_6(0)=1/s_0^3,\quad L(0)=-s_0.
\]
In particular the good-root division has
\(\tau(P)=-s_0z^{2l}/(2m)+O(z^{5l})\), while
\(\tau(6G')=z^k L(s_0,z^m)\) on the reduced root.

The complete reduced point-line graph is the blowup of
\((\tau,z^k)\), with charts \(\tau=z^k u\) and \(\tau v_r=z^k\),
inverse substitutions and \(uv_r=1\).
Its full coefficient is
\[
 \frac{\tau}{\tau-z^kL}
      =\frac{u}{u-L}=\frac1{1-v_rL},
\]
with reciprocal inverse. The angularly ordered rays and every dual
monomial map and inverse are those in
\hyperref[iv:proof:K96:graphs]{the graph construction} of
\cref{night:P3K.96}. The equality ray keeps both section directions.
The remaining quotient centres have the same deck weights and invariant
lattices; the determinant-decreasing subdivision there resolves them.
Its source and root maps and their inverses give the full equivariant
Cartier square.

For the good root put \(u=z^l\). At \(2G'\) take
\(w_P=\xi-s_0u^2\), and at \(O\) take \(w_O=-\xi/\upsilon\).
The source coordinates are \(w_P/u^2=X-s_0\) and
\(w_O/u^2=-X_0/Y_0\).
The complete correction has coefficient \(\min(v_w,2lv_z)\)
at each of the two marked centres, with the sign reversed at \(O\).
Its line arrow is
\[
 \rho_\sigma=
 \frac{w_P/\chi^{h_{P,\sigma}}}{w_O/\chi^{h_{O,\sigma}}},
 \qquad h(v_w,v_u)=\max(v_w-2v_u,0),
\]
and its inverse multiplies by \(\rho_\sigma^{-1}\).
The full marked equations and units appear here.
The \(P\)-translation and its inverse have
\(w\mapsto w\varepsilon+u^2 a\); they preserve
\((w,u^j),(u,w^j)\), \(j=1,2\).
Their invariant product and normalized blowup, then \(u=z^l\),
therefore carry the complete correction and its canonical section.

The good-root factor is
\[
 f'_2=\frac{\upsilon-1-Dz^l\xi/2}{\xi-s_0z^{2l}},
\]
and the same three central functions in \cref{night:P3K.96}
have product \(-2\). Thus its selected multiplier has central value four.
For the reduced root let \(\eta_z=z^{l+1},\ \sigma=\eta_z^2/z=z^k\).
Its full factor is
\[
 f'_3=
 \frac{s_0\eta_z^2\xi(\upsilon-z-D\eta_z\xi/2)}
 {s_0\eta_z^2(\upsilon+z+D\eta_z\xi/2)
                     -(Ds_0\eta_z^3+2z)\xi}.
\]
At a generic identity-component point
\(\xi=w_0^2,\upsilon=w_0^3+O(z^2)\), the full chord formulas give
\[
 f'_2\longrightarrow w_0,\qquad
 f'_3/\sigma\longrightarrow-s_0w_0^3/2,\qquad
 f'_3(T_Gp)/\eta_z^2\longrightarrow s_0.
\]
The exact tangent factor computed from \(A,B,C,A_6\) is
\[
 f'_{2,3G'}=
 \frac{\sigma^3\upsilon-B-C\sigma^2\xi+CA}
      {\sigma(\sigma^2\xi-A_6)}.
\]
At both endpoints its product with \(\sigma\) tends to \(-4/s_0\).
Hence \(B'_6/z^2\to4\), using \(\eta_z^4=\sigma^2z^2\).
The full selected coefficients are consequently
\[
 B_0=(1-vz^m)B'_{2,3}\quad\hbox{or}\quad
 B_0=(1-vz^m)z^{-2}B'_6,
\]
respectively, extending with their reciprocals and central value four.

Use the full chord lift
\[
 F(p,e)=\left(p-P,\tau_*\,g_{aG',P}(p)e\right),\qquad
 g_{aG',P}(p)=\frac{\ell_{aG',P}(p)}{\xi(p)-\xi(aG'+P)}.
\]
Here \(\tau_*=\tau(P)\) for \(a=2\), and
\(\tau_*=\tau(6G')\) for \(a=6\).
The inverse is
\[
 (p,e)\longmapsto
 \left(p+P,[\tau_*g_{aG',P}(p+P)]^{-1}e\right).
\]
The full chord and coordinate factors are those of
\eqref{iv:k96:eq:EX.15}, with the displayed native section coordinates.
Their weights are \(-k\) and \(k\), so \(\mathcal DF\mathcal D^{-1}=F\).
The formal-identity calculation gives central coefficient one.
The primitive component divisor and height-one extension give both
inverse morphisms on every root chart.

The full ratio
\[
 \beta=\frac{B_0(p)}
 {\prod_{j=0}^{m-1}\tau_*g_{aG',P}(p-jP)}
\]
includes the Cartier factors at both endpoints.
It is an invariant base unit of central value four.
Keep its analytic \(m\)th root with the prescribed reference value and
phase, and put \(\widetilde F=\beta^{1/m}F\).
Then
\[
 \widetilde F^m=B_0,\qquad
 A=R_\lambda^n\zeta_m^d\widetilde F^{\,n}\mathcal D,\qquad
 B=\lambda B_0,\qquad A^m=B^n,\qquad R_\lambda^m=\lambda .
\]
All factors commute by the exact coefficient maps just written.
The inverse maps retain \(R_\lambda^{-1},\zeta_m^{-d}\),
the reverse \(\widetilde F\) composition and \(\mathcal D^{-1}\).
The general finite commutator factor is one here because the two
computed weights cancel, including its even-order norm factor.

\item \emph{The selected fan and the native sphere family.}\label{iv:proof:K97:native}
On the selected nodal fibre its normalization map is
\[
 X=S^2-1,\qquad Y=S(S^2-w^2),\qquad T=v,\qquad G:\ S=-1 .
\]
The inverse on the one-to-one locus is \(S=Y/(X-v)\).
The two preimages of the node are \(S=\pm w\), and the zero section
has coordinate \(S^{-1}=0\).
The complete factor is
\[
 f_2=\frac{(S+1)^2}{S+(1+w^2)/2}.
\]
It takes value two at each node branch. Translation fixes each branch.
The full \(f_6\) value is \(6+20w^2+6w^4\), which equals 120 at
\(w^2=3\), so its endpoint ratio is one. Thus both lines have
\begin{equation}\label{iv:eq:K97:DZ612}
 (B_{\rm sel}/q)_{\rm node}=\frac{64}{(w^2-1)^3}.
\end{equation}
This value is eight at the centre.

For a node chart set \(\xi_c=X-v\). The equation becomes
\[
 Y^2=\xi_c^2(\xi_c+w^2)+q(v^2+D\xi_c+q).
\]
Let
\[
 U_c=\frac{Y-\xi_c\sqrt{\xi_c+w^2}}{v^2+D\xi_c+q},
 \qquad V_c=Y+\xi_c\sqrt{\xi_c+w^2}.
\]
Then \(U_cV_c=q\).
The inverse has \(q=U_cV_c,\ T=v+q\),
\(Y=((v^2+D\xi_c+q)U_c+V_c)/2\), and the unique local solution
\[
 \xi_c\sqrt{\xi_c+w^2}
       =\frac{V_c-(v^2+D\xi_c+q)U_c}{2}.
\]
Its derivative at the node is \(w\ne0\).
This gives the extending node map with its branch orientation.

The full Tate period is \(Q_T=q\kappa(q,w)\), and the marked point
is \(P_G(q,w)\), with
\[
 P_G(0,w)=\frac{1+w}{1-w},\qquad
 \kappa(0,w)=-\frac{(w^2-1)^2}{64w^6}.
\]
Indeed \(c_4=16(R^2-3DT)\) has selected value \(16w^4\), and
\(\Delta'_q=-64v^2w^6\); the inverse-\(j\) parameter has the stated
first coefficient. These units extend on this disc.
The exact nodal Cartier constants are
\[
 c_2=(1+w)^2/2,\qquad
 c_6=\frac{(1+w)^6}{6+20w^2+6w^4}.
\]
They and their inverses are holomorphic here.
The complete rational formulas and their theta comparison are those in
\hyperref[iv:proof:K95:line]{the point-line construction} of
\cref{night:P3K.95}; their denominators are nonzero on this present
disc, as the displayed values show. Only those explicit formula
identities are used from that construction.

In the point theta frame the source and suspension maps are
\[
 (Z,V)\longmapsto(Q_T Z,P_G^aV),\qquad
 (Z,V)\longmapsto(P_G^{-b}Z,\lambda q\gamma(q,w)V).
\]
The full coefficient is
\[
 q\gamma(q,w)=C(p-bG)B_{\rm sel}(p)C(p)^{-1},
\]
where \(C\) is the actual Cartier-to-theta ratio fixed by the
canonical divisor section and the displayed \(c_a\).
Its inverse is multiplication by \(C^{-1}\).
The coefficient is independent of \(p\), since the two matched lifts
have the same automorphy and their quotient is a holomorphic unit
on the compact elliptic fibre.
Consequently
\[
 \begin{aligned}
 H^*(Z^pV^jq^h)&=\kappa^p P_G^{aj} Z^pV^jq^{h+p},\\
 B^*(Z^pV^jq^h)&=P_G^{-bp}(\lambda\gamma)^j Z^pV^jq^{h+j}.
 \end{aligned}
\]
The inverse maps subtract the respective height and use the reciprocal
units. These are the full cone-character maps on every prescribed
integral-basis fan. The physical circle has weight \(j\).

At \(D=0\) there is an exact marked source isomorphism to the E6-A
source of \cref{night:P3F.41}:
\[
 (X,Y,T)\longmapsto(x_A,y_A,t_A)=(1-X,iY,iT),\qquad
 (x_A,y_A,t_A)\longmapsto(1-x_A,-iy_A,-it_A).
\]
It gives \(y_A^2=x_A^3-3x_A+t_A^2+2\), carries \(G\) to \((1,t_A)\),
and carries the selected \(T=2\) to \(t_A=2i\).
Write \(u_A=-i\). Differences of \(x\)-coordinates have factor
\(u_A^2\), and full chord numerators have factor \(u_A^3\).
Thus the actual Miller factors have
\(f_{2,A}=u_Af_2,\ f_{3,A}=u_A^2f_3,\ f_{6,A}=u_A^5f_6\)
under this source pullback.
The six-factor suspension has factor \(u_A^6=-1\), whereas
\[
 \frac{t_A-2i}{t_A^3}=-\frac{T-2}{T^3}.
\]
Their product is exactly one. The point-divisor pullback sends the
canonical rational section to its counterpart and the selected
\(B_{\rm sel}\), \(\lambda\) and their inverses are preserved.

This comparison also carries the full root maps.
Choose the constant \(\omega\) with \(\omega^m=-i\) and the reference phase.
For the native root in \eqref{iv:eq:K97:DZ64} the E6-A root coordinates are
\[
 z_A=\omega z,\qquad
 \xi_A=\omega^{-2k}(\xi-z^{2m-2k}),\qquad
 \upsilon_A=-\omega^{-3k}\upsilon .
\]
The inverse is
\[
 z=\omega^{-1}z_A,\qquad
 \xi=\omega^{2k}\xi_A+z^{2m-2k},\qquad
 \upsilon=-\omega^{3k}\upsilon_A .
\]
Indeed \(q_A=-iq_\infty,\ X_{0,A}=X_0-q_\infty^2,\ Y_{0,A}=-Y_0\).
The relation \(\omega^{2m}=-1\) carries the marked sections to the
written E6-A sections in both progressions. It carries their
canonical Cartier equations, every correction and its inverse,
and the full norm root and finite character with the chosen phase.
The entire annular reference is carried by the same maps.
Thus this is exactly the E6-A sphere entry of \cref{night:P3F.41}
for \(n=\pm1\).

The primitive cap generator is \(H_{\rm cap}=A^n\):
\[
 H_{\rm cap}=R_\lambda\zeta_m^{nd}\widetilde F\mathcal D^n,\qquad
 H_{\rm cap}^m=B,\quad H_{\rm cap}^n=A .
\]
Its inverse reverses these factors and reciprocates \(R_\lambda\)
and the character. The group map
\[
 \mathbb Z^2/\mathbb Z(m,-n)\longrightarrow\mathbb Z,\qquad
 [(i,j)]\longmapsto ni+mj
\]
has inverse \(h\mapsto[(nh,0)]\), because the difference is
\((-nj)(m,-n)\).
On compact native charts the full line coefficients have uniform
bounds. The prescribed scalar can be chosen below their common
threshold for the fixed order and fan, giving strict contraction.
Its compact norm shell proves the cap quotient proper and smooth;
an iterate equal to a unit physical rotation has exponent zero.
The ordinary shells and protected periodic toric regions give the
same proper smooth submersion over the full \(w\)-disc.
The annular map is the full reference construction in
\hyperref[iv:proof:K96:annulus]{the annular proof} of
\cref{night:P3K.96}, with the native coefficient functions just established.

For every other fan, the finite column moves of \cref{night:P3F.35}
use their actual common blowup.
It records \(([a],[b],M)\) with \(M\in\mathbb Ca\otimes\mathbb Cb\);
the two maps forget one of the two lines.
Off \(M=0\) the inverse recovers that line as the image or row line
of the rank-one matrix; the exceptional maps are the two rulings
of \(\mathcal O(-1,-1)\).
Their primitive integral blowup summands and the full van Kampen
maps preserve the sphere at each finite move.
The maps use the displayed cone characters on the common torus.
Thus every prescribed fan gives a smooth proper oriented sphere
family on the native disc, with its coordinate identity closing.

\item \emph{The original source and both Tate frames.}\label{iv:proof:K97:frames}
On \(D\ne0\) the ordinary source map and inverse are
\begin{equation}\label{iv:eq:K97:DZ65}
 \begin{gathered}
 (x,y,t)\longmapsto(X,Y,T)=(D^2x,D^3y,D^3t),\\
 (X,Y,T)\longmapsto(D^{-2}X,D^{-3}Y,D^{-3}T),\\
 r=R/D^2,\qquad s=s_0/D^2,\qquad
 q_{\infty,\rm old}=D^3q_{\infty,\rm new}.
 \end{gathered}
\end{equation}
The polynomial source equations are equal under these substitutions.
The maps carry \(O,G,aG,bG\) by the full chord law.
Their Cartier pullbacks carry the canonical rational divisor
sections, with inverse given by the reciprocal coordinate factors.
Every old \(f_2\) has weight \(D^{-1}\), \(f_3\) has weight \(D^{-2}\)
and \(f_6\) has weight \(D^{-5}\).
Thus each suspension has weight \(D^{-6}\); its selected-height
factor has weight \(D^6\). The complete selected \(B\) and the
fixed \(\lambda\) are unchanged.

On the selected normalization the maps are
\begin{equation}\label{iv:eq:K97:DZ65a}
 \begin{gathered}
 S_{\rm new}=D S_{\rm old},\qquad
 w_{\rm old}=w/D,\\
 Z_{\rm old}=\frac{S_{\rm old}-w/D}{S_{\rm old}+w/D}
           =\frac{S_{\rm new}-w}{S_{\rm new}+w}=Z_{\rm new},\\
 \qquad q_{\rm old}=D^{-3}q_{\rm new}.
 \end{gathered}
\end{equation}
The inverse multiplies \(S_{\rm new}\) and \(q_{\rm new}\) by
\(D^{-1}\) and \(D^{-3}\) respectively; the \(Z\) coordinate is unchanged.

Here is the full smooth-fibre version of this map.
For the native source let \(\omega_1,\omega_2\) be the transported
periods of \(dX/(2Y)\), with the marked vanishing cycle first.
The Abel coordinate is
\[
 z_{\rm Ab}(p)=\omega_1^{-1}\int_O^p\frac{dX}{2Y},
 \qquad Z=\exp(2\pi i z_{\rm Ab}),\qquad
 Q_T=\exp(2\pi i\omega_2/\omega_1).
\]
Its inverse, modulo the displayed periods, is
\[
 X=\wp(\omega_1z_{\rm Ab};g_2,g_3)-R/3,\qquad
 Y=\tfrac12\wp'(\omega_1z_{\rm Ab};g_2,g_3),
\]
where
\[
 g_2=4(R^2/3-DT),\qquad
 g_3=4(RDT/3-2R^3/27-T^2).
\]
The identity \((\wp')^2=4\wp^3-g_2\wp-g_3\) gives the native
equation, and \(dX/(2Y)=d(\omega_1z_{\rm Ab})\) gives the inverse Abel map.
Under \eqref{iv:eq:K97:DZ65},
\(dX/(2Y)=D^{-1}dx/(2y)\), and the old periods have the same
factor \(D\) as the old Abel integral.
Their quotient, the full Tate period and the marked \(P_G\) are
therefore equal, with inverse division by those same periods.
This recovers \eqref{iv:eq:K97:DZ65a} at the two node branches.

Let \(\sigma_a\) be the canonical meromorphic section of
\(\mathcal O((aG)-(O))\), and set
\[
 F_a(Z)=\frac{\Theta(Z/P_G^a;Q_T)}{\Theta(Z;Q_T)},\qquad
 e_\theta=\sigma_a/F_a .
\]
The Cartier pullback carries \(\sigma_{a,\rm old}\) to
\(\sigma_{a,\rm new}\), and both theta arguments and the full period
are equal. The point theta coefficient \(V_{\rm pt}\) is consequently
unchanged. For example,
\[
 S_{\rm old}-S_{a,\rm old}
       =D^{-1}(S_{\rm new}-S_{a,\rm new})
\]
multiplies its regular Cartier frame by \(D\); this cancels the
inverse factor in \(\sigma_a/F_a\).
The inverse multiplies the regular frame by \(D^{-1}\).
Thus the complete point-frame character map is
\begin{equation}\label{iv:eq:K97:DZ65b}
 Z_{\rm old}^pV_{{\rm pt},\rm old}^j q_{\rm old}^h
     =D^{-3h}Z_{\rm new}^pV_{{\rm pt},\rm new}^j q_{\rm new}^h .
\end{equation}
Its inverse uses \(D^{3h}\), retaining the parameter winding.

Write \(v_M\) for the coefficient of \(\sigma_a\), and put
\(f_P=\Theta(Z/P_G)/\Theta(Z)\),
\(f_{P^a}=\Theta(Z/P_G^a)/\Theta(Z)\), with their full common period.
The exact point-to-tensor frame dictionary is
\begin{equation}\label{iv:eq:K97:DZ65c}
 V_{\rm pt}=f_{P^a}v_M,\qquad
 V_{\rm tensor}=f_P^a f_a^{-1}v_M,\qquad
 V_{\rm tensor}=\frac{f_P^a}{f_a f_{P^a}}V_{\rm pt}.
\end{equation}
Each inverse divides by the displayed full coefficient on its
Cartier chart. The last ratio has zero divisor and matched Tate
automorphy; it is an everywhere nonzero holomorphic function on
the compact elliptic fibre, hence a base unit.
Its value is the written ratio, evaluated at any ordinary point.
No constant is removed.

Since \(f_{a,\rm old}=D^{1-a}f_{a,\rm new}\),
\begin{equation}\label{iv:eq:K97:DZ65d}
 V_{{\rm tensor},\rm old}=D^{a-1}V_{{\rm tensor},\rm new}.
\end{equation}
Together with the source-height map this gives
\begin{equation}\label{iv:eq:K97:DZ65e}
 Z_{\rm old}^pV_{{\rm tensor},\rm old}^j q_{\rm old}^h
   =D^{(a-1)j-3h}
        Z_{\rm new}^pV_{{\rm tensor},\rm new}^j q_{\rm new}^h .
\end{equation}
The inverse exponent is \((1-a)j+3h\).
The line factors are \(D^5\) and \(D\) for \(a=6\) and \(a=2\).
All are nonzero parameter units on the comparison annulus.
In a cone chart its coordinates are the dual lattice characters;
these equations multiply each by its indicated integral power of
\(D\). Their inverse powers give the inverse chart map.
They agree on all monomial overlaps and preserve every specified fan.
Since the factors are independent of \(V\), both maps commute with
the physical circle and retain each physical weight \(j\).

\item \emph{The root endpoint and its complete correction.}\label{iv:proof:K97:endpoint}
On the parameter logarithm cover put \(\eta=\log D/(2\pi i)\).
Use \((\zeta,\mathsf x,\mathsf y)\) for the original root coordinates
and \((z,\xi,\upsilon)\) for the native ones.
These are respectively
\((z_{\rm old},X'_{\rm old},Y'_{\rm old})\) and
\((z_{\rm new},X'_{\rm new},Y'_{\rm new})\) in the original expressions;
the coordinate assignment and its inverse specify the notation.
The new-to-old root map \(J_\eta\) is
\begin{equation}\label{iv:eq:K97:DZ66}
 \begin{array}{ll}
 m=3l:&(\zeta,\mathsf x,\mathsf y)
       =(D^{3/m}z,\xi,\upsilon),\\
 m=3l+2:&(\zeta,\mathsf x,\mathsf y)
       =(D^{3/m}z,D^{2/m}\xi,D^{3/m}\upsilon),\\
 m=3l+2:&
 \tau_{\rm old}=D^{-1/m}\tau_{\rm new},\\
 \text{both branches}:&\tau_{0,\rm old}=D^{-2}\tau_{0,\rm new}.
 \end{array}
\end{equation}
The powers mean \(\exp(2\pi i c\eta)\).
The inverse has the reciprocal powers in each coordinate.
These formulas follow from
\(X_{0,\rm old}=D^4X_{0,\rm new}\),
\(Y_{0,\rm old}=D^6Y_{0,\rm new}\) and the source equation;
they retain the chosen root phase.

On the reduced root \(B'_6\) has factor \(D^{6/m}\), canceled
by the factor of \(\zeta^{-2}\).
The chord quotient has factor \(D^{1/m}\) and its \(\tau\)-factor
has factor \(D^{-1/m}\).
Thus \(F\), the full norm ratio and its reference-fixed root are
carried exactly by \(J_\eta\), with reciprocal maps as inverses.
On the good root the point-line coordinates agree.
Its graph coordinate \(u_{\rm old}=D u_{\rm new}\) carries every
correction monomial \(w_0^r u^s\) with coefficient \(D^s\) and
inverse \(D^{-s}\). Both projections retain this coefficient,
including its unit, so the point-line comparison is the stated one.

For the reduced branch
\(6k+2=4m\) and \(9k+3=6m\); for the good branch
\(6k=4m,9k=6m\). Therefore the full maps obey
\begin{equation}\label{iv:eq:K97:DZ67}
 J_{\eta+1}=\mathcal D_{\rm old}^{\,3}J_\eta,\qquad
 J_{\eta+1}^{-1}=\mathcal D_{\rm new}^{-3}J_\eta^{-1}.
\end{equation}
The second equation is the actual inverse of the first under the
same deck-intertwining coordinate map.

Put
\[
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac dm .
\]
With the reference branches retained, the base-preserving correction is
\begin{equation}\label{iv:eq:K97:DZ68}
 C=A^3\mathcal D^{-3}
     =R_\lambda^{3n}\zeta_m^{3d}\widetilde F^{\,3n},
 \qquad
 C^{-1}=R_\lambda^{-3n}\zeta_m^{-3d}\widetilde F^{-3n}.
\end{equation}
Its source translation is \(-3nP\).
The equality \(\mathcal D^3=A^3C^{-1}\) shows that \(J_\eta\)
has endpoint \(C^{-1}\) on the cap quotient in the new-to-old
direction, and \(C\) in the reverse direction.
This includes the full scalar and finite character.

In the good branch \(P\) tends to the identity.
In the reduced branch its component is two and \(3P\) tends to
the identity. Thus \(\widetilde F^3\) has central source identity
and an invertible central line coefficient \(\gamma_3(w)\).
Keep the prescribed central logarithm of this coefficient.
Multiplication by \(\gamma_3^{-1}\), with inverse multiplication
by \(\gamma_3\), puts this map in the identity neighbourhood of
the source/line translation group.
The extending root vector field and full chord line map give its
local exponential and unique inverse there.
Define
\[
 \ell_3=
 \operatorname{Log}(\gamma_3^{-1}\widetilde F^3)
           +\frac{\log\gamma_3}{2\pi i}\delta .
\]
Here \(\operatorname{Exp}(a\delta)\) multiplies the line by
\(e^{2\pi ia}\).
Thus \(\operatorname{Exp}(\ell_3)=\widetilde F^3\).
The deck fixes the map and the central logarithm, so uniqueness
of the local inverse gives \(\mathcal D_*\ell_3=\ell_3\).
The full logarithm is holomorphic on the native disc and root charts.

The reduced Abel lifts have the exact period
\begin{equation}\label{iv:eq:K97:DZ69}
 3\log P-\log(3P)=2\bigl(3\log G'-\log(3G')\bigr).
\end{equation}
Indeed
\[
 \begin{gathered}
 \log P=2\log G'-m^{-1}\log((2m-1)G'),\\
 \log((2m-1)G')=(2l+1)\log(3G'),\\
 \log(3P)=m^{-1}\log(3G').
 \end{gathered}
\]
All logarithms of identity-component points in these expressions are
their specified small formal ones.
The remainder in \eqref{iv:eq:K97:DZ69} is the transported lattice
period determined by the marking.
Write any prescribed alternative annular lift as \(f+\Pi\).
The map
\[
 (f,h)\longmapsto(f+\Pi,h-ns\Pi),\qquad
 (f+\Pi,h-ns\Pi)\longmapsto(f,h)
\]
preserves \(nsf+sc_\lambda\delta+h\) exactly, including its line
period column. It therefore retains the whole original annular map.

The base-annulus logarithms satisfy
\begin{equation}\label{iv:eq:K97:DZ610}
 s_{\rm old}=s_{\rm new}+3\eta .
\end{equation}
Define
\begin{equation}\label{iv:eq:K97:DZ613}
 \mathcal L_C=n\ell_3+3c_\lambda\delta,\qquad
 K_\eta=\operatorname{Exp}(\eta\mathcal L_C),\qquad
 \widehat J_\eta=J_\eta K_\eta .
\end{equation}
Its inverse is \(K_\eta^{-1}J_\eta^{-1}\), with
\(K_\eta^{-1}=\operatorname{Exp}(-\eta\mathcal L_C)\).
On a fixed closed parameter annulus the complex times in each
angular chart are bounded; shrinking the root chart gives the
extending source flow for all these times. The scalar exponential
is everywhere nonzero.
Since \(\operatorname{Exp}(\mathcal L_C)=C\),
\begin{equation}\label{iv:eq:K97:DZ614}
 \widehat J_{\eta+1}
   =\mathcal D_{\rm old}^3J_\eta C_{\rm new}K_\eta
   =A_{\rm old}^3\widehat J_\eta .
\end{equation}
Its inverse has endpoint \(A_{\rm new}^{-3}\).
Consequently the two inverse maps are single valued on the cap
quotients and preserve the root function, line and physical field.

\item \emph{The whole-reference annular and groupoid square.}\label{iv:proof:K97:annulus}
Choose the specified nonzero reference \(D_*\) and one value
\(\eta_*=\log D_* /(2\pi i)\).
Transport the entire original ordinary-to-cap map at \(D_*\)
by \eqref{iv:eq:K97:DZ65} and \eqref{iv:eq:K97:DZ66}.
This carries its root cut, character, norm root, all source periods
and every integral scalar column.
Construct the native reference family by
\eqref{iv:k96:eq:EX.17}--\eqref{iv:k96:eq:EX.19}
with these complete reference values.
The native functions satisfy the same exact coefficient hypotheses
by the preceding source and root computations.

On a parameter angular chart and a base-annulus sector let
\(f=\operatorname{Log}\widetilde F\), in the full source/line Lie cover,
and put
\begin{equation}\label{iv:eq:K97:DZ615}
 \Pi_F=3f-\ell_3 .
\end{equation}
Its exponential is the identity, so it is the actual full period.
Its source part is the negative of \eqref{iv:eq:K97:DZ69}.
Its line part is the same period of the full chord lift.

Pull the two cochains into the common native point frame and denote
them by \(h_{\rm old},h_{\rm new}\).
The frame transport includes the full ratio
\(f_P^a/(f_a f_{P^a})\) in \eqref{iv:eq:K97:DZ65c}.
In tensor coordinates the new-to-old arrow adds
\(+(a-1)\eta\delta\), and its inverse \(I_D\) adds
\(-(a-1)\eta\delta\). On a parameter change by an integer \(j\)
these are the respective columns \(\pm(a-1)j\delta\).
Both directed columns are carried before taking the common point frame.

Substitute \eqref{iv:eq:K97:DZ610} and \eqref{iv:eq:K97:DZ613}
in the entire sector arrow. The exact square is
\begin{equation}\label{iv:eq:K97:DZ616}
 \widehat J_\eta^{-1}\Phi_{\rm old}
 =\operatorname{Exp}\bigl(\eta n\Pi_F+h_{\rm old}-h_{\rm new}\bigr)
                  \Phi_{\rm new}I_D .
\end{equation}
Here \(I_D\) is the ordinary old-to-new source/Cartier map, including
the directed tensor-frame contribution when that frame is used.
The term \(3c_\lambda\delta\) cancels by its literal equality in
the two arrows; this keeps the scalar and finite character.
The inverse square is obtained by reversing these four arrows
and replacing the displayed Lie argument by its negative.

For the reference-relative solve use \(\theta=\eta-\eta_*\) and
the actual extending change
\[
 K_\theta=K_\eta\operatorname{Exp}(-\eta_*\mathcal L_C),\qquad
 \widehat J_\theta=J_\eta K_\theta .
\]
Its inverse change multiplies by
\(\operatorname{Exp}(\eta_*\mathcal L_C)\).
At \(D_*\), \(K_\theta=1\), so this cap comparison agrees with
the prescribed transported reference map.
Its lifted annular discrepancy is exactly
\[
 \begin{aligned}
 E_\theta
  &=\eta n\Pi_F+h_{\rm old}-h_{\rm new}+\eta_*\mathcal L_C\\
  &=\theta n\Pi_F+
       \bigl(h_{\rm old}+3\eta_*(nf+c_\lambda\delta)\bigr)-h_{\rm new}.
 \end{aligned}
\]
The cochain assignment
\(h_{\rm old}\mapsto h_{\rm old}+3\eta_*(nf+c_\lambda\delta)\)
has inverse subtraction of the same complete vector.
It merely expresses the old sector logarithm with its reference
constant separated. At \(D_*\) the transported reference value is
\(h_{\rm new}=h_{\rm old}+3\eta_*(nf+c_\lambda\delta)\);
therefore \(E_\theta=0\) there.
This gives the precise reference-zero representative without
discarding the constant logarithm or a scalar phase.
The endpoint of \(\widehat J_\theta\) is still
\(A_{\rm old}^3\widehat J_\theta\).

On adjacent parameter charts
\(\eta_\beta=\eta_\alpha+j\), the discrepancy changes by
\(jn\Pi_F\) together with the transported integral cochain columns.
These are periods in the full groupoid, with their source functions
and physical columns carried by the stated maps.
They are kept as integral representatives in the following solve.

The extending invariant source/line Lie bundle on the base atlas is
\begin{equation}\label{iv:eq:K97:DZ617}
 0\longrightarrow\mathcal O\delta\longrightarrow\mathcal V
       \longrightarrow\mathcal O(-1)\longrightarrow0 .
\end{equation}
For an explicit coordinate verification, the source invariant vectors
in the finite and infinity Weierstrass charts satisfy
\(e_\infty=T^{-1}e_0\).
Under \(X_0=z^{2k}\xi,\ Y_0=z^{3k}\upsilon\),
\(e_\infty=z^k e_r\), where \(e_r\) is the root vector.
The deck pushes \(e_r\) to \(\zeta_m^k e_r\).
An invariant holomorphic coefficient is consequently
\(z^k a(z^m,w)\), since \(0\le k<m\).
Division by \(z^k\) and substitution \(q_\infty=z^m\) give the
inverse coefficient map to the source line.
The full Cartier graph identifies the line part, and the scalar
field is the fixed \(\delta\).
These maps and their inverse coefficient substitutions give
\eqref{iv:eq:K97:DZ617} on the entire finite-root atlas.

Choose fixed source-base charts with overlap annulus and
\(q_\infty=T^{-1}\), retaining \(q=T-v\) at the selected node.
For an overlap coefficient write
\begin{equation}\label{iv:eq:K97:DZ617c}
 f(T,D)=\sum_{j\in\mathbb Z}f_j(D)T^j,\qquad
 f_j(D)=\frac1{2\pi i}\int_{|T|=\rho}f(T,D)T^{-j-1}\,dT .
\end{equation}
For the source \(\mathcal O(-1)\) component set
\[
 u_0=-\sum_{j\ge0}f_jT^j,\qquad
 u_\infty=\sum_{j\le-1}f_jq_\infty^{-j-1}.
\]
Then \(T^{-1}u_\infty-u_0=f\) term by term.
For the scalar component use the same \(u_0\) and
\(u_\infty=\sum_{j\le-1}f_jq_\infty^{-j}\); now
\(u_\infty-u_0=f\).
Cauchy's coefficient bounds on slightly larger fixed annuli give
normal convergence on the two smaller charts, with holomorphic
parameter dependence.

The upper triangular transition is
\(\widehat e_\infty=T^{-1}\widehat e_0+a(T,D)\delta\).
For a full Cartier arrow \((p,e)\mapsto(\phi(p),\rho(p)e)\),
the line-log differential sends
\[
 (\dot p,\dot\ell)\longmapsto
 \left(d\phi(\dot p),\dot\ell+
                    \frac{d\log\rho(\dot p)}{2\pi i}\right).
\]
Its inverse uses \(\phi^{-1}\) and the negative logarithmic differential
of the same multiplier at that point.
Thus \(a\) is the derivative of the full tensor, root and Cartier
factors already specified.
Changing the lifted frames to
\(\widehat e_0+v_0\delta,\widehat e_\infty+v_\infty\delta\)
has the inverse frame change subtracting those same coefficients.
Its splitting equation is
\begin{equation}\label{iv:eq:K97:DZ617d}
 T v_\infty-v_0=-T a(T,D).
\end{equation}
For \(g=-Ta=\sum g_jT^j\) take
\[
 v_0=-\sum_{j\ge0}g_jT^j,\qquad
 v_\infty=\sum_{j\le-1}g_jq_\infty^{1-j}.
\]
This is the exact \(\mathcal O(1)\) Laurent solution.
It splits \eqref{iv:eq:K97:DZ617} before applying the two component
operators. All three operators preserve zero reference value.

Keep the full finite-group integral cochains first.
For the remaining vector cocycle \(a_{gh}=a_g+g a_h\), the solution is
\begin{equation}\label{iv:eq:K97:DZ617e}
 v=-\frac1m\sum_h a_h,\qquad gv-v=a_g .
\end{equation}
Indeed
\(\sum_h a_{gh}=m a_g+g\sum_h a_h=\sum_h a_h\).
This equality averages only the vector part; every character and
period column has already been carried.

More explicitly, the exponential kernel on each ordinary overlap
is the lattice generated by the full source periods and \(\delta\).
The suspension and root arrows adjoin their integral columns with
relation \(mA=nB\), in the additive notation of the groupoid.
At a reduced central component, an actual \(B\)-power first moves
that component to the identity before taking the local logarithm.
The source/root maps, canonical Cartier sections and parameter
transport identify these integral generators and their inverse
arrows over each connected parameter chart.
At \(D_*\) the two full references agree, so their difference
two-cocycle is zero. Its integral coefficients are continuous
integer-valued functions in these fixed marked generators and
therefore remain zero on that chart.
Changing parameter charts adds exactly the one-cochain
\(jn\Pi_F\) just computed; its coboundary changes the representatives
of the same zero class. Thus the integral adjustment is defined
around the whole parameter annulus.

After subtracting that entire integral cochain, apply the written
Laurent and Cauchy operators to the remaining vector one-cocycle,
and then exponentiate.
The resulting source translations, line arrows and their inverse
group elements give local old/native family isomorphisms.
They agree with the transported whole reference at \(D_*\).
At the selected cusp use the indicated integral period/suspension
reindexing first; the remaining two translation characters are
bounded holomorphic units. They multiply each Cox coordinate by
its literal dual character, with reciprocal inverse.
Thus the maps extend on every prescribed fan and have the same
proper chart domains as their inverses.

\item \emph{The global translation and its scalar factor.}\label{iv:proof:K97:scalar}
On a parameter overlap, the ratio of the two local family
isomorphisms is a global extending translation of the common
marked quotient. We now identify that group by its actual lifts.

Lift the marked zero section to the nonzero-line cover off the
selected cusp. The source projection of each lifted map is
a translation preserving the source base.
Its differential commutes with the source projection, so a point
where that projection has rank one maps to another rank-one point.
In particular the zero section maps to the smooth locus of each
central fibre.
The actual suspension translates transitively on the relevant
components: \(b\) is odd at \(I_2\), and the reduced root has its
specified nonzero component step. An appropriate integral
suspension power moves each local lift to the identity component.
The full degree-zero Hom evaluation then gives its line lift.

These lifts commute with \(B\) in the point theta frame:
their source translations are additive and their line coefficients,
after the fixed theta/Cartier map, are constant on a compact fibre.
At a cap choose the root branch using the actual \(A\)-power,
retaining its source, scalar and character.
A residual conjugacy has the form
\(\Psi A\Psi^{-1}=B^eA\), with \(e\in\mathbb Z\).
Taking its \(m\)th power and using \(A^m=B^n\) gives \(B^{me}=1\).
Strict contraction makes \(B\) of infinite order, hence \(e=0\).
Thus the lift is compatible with the entire finite cap, including
its character.

The native source is rational: on \(X\ne0\) the map
\[
 (X,Y,T)\longmapsto(u,h)=(T/X,Y/X)
\]
has inverse
\[
 X=h^2-R-Du-u^2,\qquad T=Xu,\qquad Y=Xh.
\]
The simultaneous \(I_2\) charts and the fixed good-root quotient
resolution at infinity give a proper smooth family of compact
resolved source surfaces over the parameter disc.
The two nodal fibres remain distinct by the discriminant.
A horizontal field tangent to the marked zero and section divisors
and to the resolved component divisors gives transport from \(D=0\);
its reversed flow is the inverse.
It preserves every intersection number and the component labels
specified by the marked section.

At the central fibre the E6-A map already written identifies the
integral basis
\((O,F,C_0,C_1,C_2,C_3,C_4,C_5,A_1,G)\)
with that of \cref{night:P3F.41}.
The full intersection matrix, transported by these divisor maps, is
\[
 \begin{pmatrix}
 -1&1&0&0&0&0&0&0&0&0\\
 1&0&0&0&0&0&0&0&0&1\\
 0&0&-2&1&0&0&0&0&0&1\\
 0&0&1&-2&1&0&0&0&0&0\\
 0&0&0&1&-2&1&0&1&0&0\\
 0&0&0&0&1&-2&1&0&0&0\\
 0&0&0&0&0&1&-2&0&0&0\\
 0&0&0&0&1&0&0&-2&0&0\\
 0&0&0&0&0&0&0&0&-2&1\\
 0&1&1&0&0&0&0&0&1&-1
 \end{pmatrix}.
\]
Its determinant is \(-1\).
The root lattice is \(E_6+A_1\), \(G\cdot O=0\), and its
component corrections are \(4/3\) and \(1/2\).
Thus \(h(G)=2-4/3-1/2=1/6\).
The source lattice has rank ten and the root rank is seven,
so the Mordell--Weil rank is one, as in the complete source
calculation of \cref{night:P3F.41}.
For its primitive generator \(G_{\rm prim}\), index \(\iota\) and
torsion order \(t_{\rm MW}\), the same integral determinant identity is
\[
 1=\frac{6h(G_{\rm prim})}{t_{\rm MW}^2},\qquad
 \frac16=h(G)=\iota^2h(G_{\rm prim}),\qquad
 \iota^2t_{\rm MW}^2=1.
\]
Both positive integers are one. Hence the source section of the
global translation is exactly \(jG\), \(j\in\mathbb Z\).
Its integer class in the transported marked lattice is locally
constant in the parameter.

The local nonzero-line covering lifts differ by integral powers
of \(B\). On the source base with the selected point deleted, the
orbifold group is generated by the finite-cap meridian with its
finite-order relation; with several such charts its presentation
is the free product of those finite cyclic groups.
The integer discrepancy gives a homomorphism of this group to
\(\mathbb Z\), which vanishes on every generator because
\(m e=0\) implies \(e=0\).
To remove the cocycle explicitly, choose a base chart and integrate
its integer values along a path of overlaps to each other chart.
The zero loop values make the resulting integers \(e_i\)
independent of that path.
Replace the \(i\)th lift by \(B^{-e_i}\) times that lift; multiplication
by \(B^{e_i}\) reverses the change.
The maps now patch to the global section and remain compatible
with the finite cap relations.

Let \(U_G=B_{a,1}^{-1}\), the full meromorphic line map over \(+G\).
Its inverse is the original single-step coefficient map over \(-G\).
The definition of \(B_{a,b}\) as the entire \(b\)-fold composite gives
\begin{equation}\label{iv:eq:K97:DZ617a}
 \varrho=B_{\rm sel}^{-1}/U_G^b=T^3/q .
\end{equation}
This is a ratio of maps over the same source translation, so it is
the written scalar multiplication, with inverse \(q/T^3\).

The \(I_2\) order of \(U_G\) is \(-3/b\).
At the finite root its order is \(2m/b\):
for the good branch \(f_{2,\rm source}=z^{-l}f'_2\) gives order
\(2l=2m/3\), and for the reduced branch the full \(B'_6\) order two
gives \(6l+4=2m\) for the inverse original coefficient.
At the selected cusp \(U_G\) has order zero and a source Tate unit.
All other finite fibre orders are zero.

An endpoint lift over \(jG\) is \(h(T)U_G^j\).
Its ratio to this full Miller lift is a base function because it
is an automorphism of a line on a compact fibre.
Invertibility at \(I_2\) and the root gives
\[
 \operatorname{ord}_0h=3j/b,\qquad
 \operatorname{ord}_\infty h=-2j/b .
\]
At the selected cusp, an actual integral reindexing by \(B^k\)
removes its line order, so \(\operatorname{ord}_{q=0}h=-k\).
The remaining toric character factor is a holomorphic unit;
source-period reindexing changes it by its full unit only.
These local extensions make \(h\) meromorphic on the compact source
base, with no other zero or pole.
The degree of its rational divisor is therefore
\(3j/b-2j/b-k=0\), giving \(j=bk\).
The finite-root order was retained before this equation, so its
integrality and character conditions are also retained.

The divisor of \(h\) is now the complete divisor of \(\varrho^k\).
Their quotient is a nonzero constant on the source base, say \(c\);
its exact value is \(h(T_0)/\varrho(T_0)^k\) at an ordinary marked
test point \(T_0\).
Thus the full map and its inverse are
\begin{equation}\label{iv:eq:K97:DZ617b}
 hU_G^{bk}=cB_{\rm sel}^{-k},\qquad
 (hU_G^{bk})^{-1}=c^{-1}B_{\rm sel}^{k}.
\end{equation}
Since \(B=\lambda B_{\rm sel}\) is the quotient deck, the first map
acts by the physical scalar \(c\lambda^k\), with inverse
\(c^{-1}\lambda^{-k}\).
Evaluation at the same ordinary marked origin makes this full
scalar a holomorphic nonzero parameter function.
This calculation includes every finite character and component
choice in the actual lift.

\item \emph{Parameter descent, endpoint and return.}\label{iv:proof:K97:closing}
Let \(F_+=cF_-\) be the two parameter-chart isomorphisms,
where \(c\) now denotes the complete physical scalar just computed.
On the two simply connected overlap components choose
\(\ell=\log c\) with its actual branches.
For a fixed angular partition \(\chi_++\chi_-=1\), put
\[
 b_+=\chi_-\ell,\qquad b_-=-\chi_+\ell,\qquad
 \omega=\bar\partial b_\pm .
\]
The equality of the two \(\omega\)'s follows from
\(b_+-b_-=\ell\), which is holomorphic on each overlap component.
Choose a radial cutoff \(\psi\) supported in a larger annulus and
equal to one on the smaller annulus carrying the loop.
Extend the common \(\psi\omega\) by zero and set
\[
 u(D)=\frac1\pi\int\frac{\psi(E)\omega(E)}{D-E}\,dA(E),\qquad
 g_\pm=\exp(b_\pm-u).
\]
On the smaller annulus \(\bar\partial u=\omega\), so \(g_\pm\)
are nonzero holomorphic functions and \(g_+/g_-=c\).
This construction uses separate logarithms on both overlap
components and therefore retains all winding of \(c\).
The line maps multiplying by \(g_\pm\) have reciprocal inverses.

Choose the \(+\) chart to contain \(D_*\), and multiply both
\(g_\pm\) by the common constant \(g_+(D_*)^{-1}\).
The inverse common change multiplies by \(g_+(D_*)\).
This retains their ratio and makes the resulting comparison agree
with its entire prescribed reference value at \(D_*\).
With these explicitly adjusted \(g_\pm\),
\begin{equation}\label{iv:eq:K97:DZ618}
 g_+^{-1}F_+=g_-^{-1}F_- .
\end{equation}
Their inverses are \(F_\pm^{-1}g_\pm\) and agree by the same equality.
Hence this is a single-valued family isomorphism on the parameter
annulus, including the physical action on all line and normal charts.

Take the specified forward endpoints \(E_{\rm old},E_{\rm new}\).
The native-disc endpoint is its coordinate identity.
Restrict the closed family map to the cut parameter interval and
call it \(F_t\). Equation \eqref{iv:eq:K97:DZ618} gives
\begin{equation}\label{iv:eq:K97:DZ619}
 F_1E_{\rm old}=E_{\rm new}F_0 .
\end{equation}
Inverting this equality gives
\(E_{\rm old}^{-1}F_1^{-1}=F_0^{-1}E_{\rm new}^{-1}\).
For native parallel transport \(P_{\rm new}\), the transported
old connection has \(P_{\rm old}=F_1^{-1}P_{\rm new}F_0\).
Thus the physical returns, which use inverse forward endpoints,
satisfy the exact conjugacy
\[
 E_{\rm old}^{-1}P_{\rm old}
   =F_0^{-1}(E_{\rm new}^{-1}P_{\rm new})F_0 .
\]
All maps preserve the complex orientation and the physical circle.

Radial transport and its reverse in the proper native disc family
give an oriented product. Its boundary return is isotopic to the
identity, by interpolation of the horizontal distributions.
For the resulting endpoint isotopy \(\phi_s\), the collar map
\[
 (u,x)\longmapsto(u,\phi_{\chi(u)}(x))
\]
has inverse with \(\phi_{\chi(u)}^{-1}\), is the identity on the inner
collar and extends by that identity over the remaining disc.
It identifies the clutch with the identity clutch.
Conjugating this isotopy and collar map by \(F_0\) gives the same
oriented zero class for the original marked family, with its
whole annular reference at either point \(w_*^2=3\).

Finally the original infinity coordinate is exactly
\begin{equation}\label{iv:eq:K97:DZ620}
 \epsilon=\frac1r=\frac{D^2}{3-2w^2}
                  =\frac{D^2}{-3-2D}.
\end{equation}
For an explicit local covering coordinate choose the square root
of \(R=-3-2D\) with its specified nonzero central value and put
\(\xi_\epsilon=D/\sqrt R\).
Its inverse is
\[
 D=-\xi_\epsilon^2+
       \xi_\epsilon\sqrt{\xi_\epsilon^2-3},\qquad
 w=\sqrt{D+3},
\]
where the two roots have the values fixed at \(D=0,w=w_*\).
Indeed
\(\sqrt R=-\xi_\epsilon+\sqrt{\xi_\epsilon^2-3}\)
under these inverse substitutions, and
\(\epsilon=\xi_\epsilon^2\).
The derivative from \(w\) to \(\xi_\epsilon\) is
\(2w_*/\sqrt{-3}\ne0\); its real determinant is positive.
Therefore the positive marked \(w\)-loop covers the positive
original infinity meridian twice.
The endpoint just proved is the specified endpoint over that
degree-two loop.
\end{enumerate}
\end{proof}

\subsection{Selected E6 returns for both cap progressions}\label{iv:sec:k98-remainder}

\begin{theorem}[Selected E6 returns for both cap progressions]\hypertarget{tag-02WC}{}\label{night:P3K.98}
\StatementRecord{night:P3K.98}{proved}{02WC}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.63}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}}
Let \(w\) vary on a sufficiently small punctured disc about zero. On
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 r=\frac{3-2w^2}{(w^2-3)^2},
\]
choose the selected whole zero
\(t_c=(w^2-1)/(w^2-3)^3\), the point line
\(M_a=\mathcal O((aG)-(O))\), and the suspension over \(-bG\).
Use either complete cap progression
\begin{equation}\label{iv:eq:K98:EG1}
 (a,b;m)=(6,1;3l+2),\quad l\ge0,\qquad
 (a,b;m)=(2,3;3l),\quad l\ge1.
\end{equation}
Fix \(n=\pm1\), every prescribed finite character, the sufficiently
small nonzero scalar \(\lambda=R_\lambda^m\) with its chosen root and
phase, and the entire ordinary-to-cap reference map, including its
integral columns. All other sites have their ordinary fillings.
The positive ordered \(w\)-loop defines the completed sphere family.

On the initial vertical fan its physical characteristic pair is
\((k_M,\ell_M)=(-6,0)\), its native free pair is \((0,-6)\), and its
oriented clutched sphere has class \(-1\) in
\(\Theta_7\cong\mathbb Z/28\). On every vertical fan
\(T_j=T(e_1+je_2,e_2)\), \(j\in\mathbb Z\),
\[
 \begin{aligned}
 (k_M,\ell_M)&=(-6-18j(j-1),0),\\
 (m_{\rm native},n_{\rm native})&=(0,-6-18j(j-1)),\\
 [\Sigma_j]&=-1-3j(j-1)\pmod {28}.
 \end{aligned}
\]
For every selected integral-basis fan, the complete return is given
by the terminating algorithm of \cref{night:P3K.71}, with these
vertical seeds and the coefficient and Cox maps
\eqref{iv:eq:K98:EG45}--\eqref{iv:eq:K98:EG46} below.
The comparison carries the physical circle, both normal caps, the
source and point-line maps, the finite-root closing and the whole
annular reference. The ordered loop has local degree four over the
original \(r=1/3\) puncture; its endpoint is the endpoint over that
marked degree-four loop.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The source and its two point-line coefficients.}\label{iv:proof:K98:source}
Put
\begin{equation}\label{iv:eq:K98:EG2}
 \begin{gathered}
 v=w^2-1,\qquad D=w^2-3,\qquad R=3-2w^2,\\
 Y^2=X^3+RX^2+DTX+T^2,\qquad G=(0,T),\qquad q=T-v .
 \end{gathered}
\end{equation}
The source map to the original coordinates and its inverse are
\[
 (X,Y,T)\longmapsto(D^{-2}X,D^{-3}Y,D^{-3}T),\qquad
 (x,y,t)\longmapsto(D^2x,D^3y,D^3t).
\]
Here \(r=R/D^2\), and \(D\) is a nonzero analytic unit on this disc.
Set \(s_0=v(w^2+3)/4\). The full tangent factor and translation are
\begin{equation}\label{iv:eq:K98:EG3}
 U=Y-T-DX/2,\qquad f_2=\frac{U}{X-s_0},\qquad
 \mathcal T(p)=p-G .
\end{equation}
The two opposite chord maps are
\begin{equation}\label{iv:eq:K98:EG4}
 k_\pm=(Y\mp T)/X,\qquad
 X_\pm=k_\pm^2-R-X,\qquad Y_\pm=\mp T-k_\pm X_\pm .
\end{equation}
The inverse slope is \(-k_\pm\); substitution gives both identity
compositions. Their denominators are units at the selected cusp
\((w,X,Y,T)=(0,-1,0,-1)\), and that cusp is fixed by both maps.
Thus the finitely many compositions \(\mathcal T^j\), \(0\le j\le3\),
and their inverses extend on one neighbourhood, preserving \(q,w\).

For \(a=2,6\), multiplication by \(r_a=f_a^{-1}\) maps
\(M_a\) to \(M_1^{\otimes a}\); its inverse multiplies by \(f_a\).
The factors are
\begin{equation}\label{iv:eq:K98:EG5}
 f_3=\frac{s_0XU}{s_0(Y+T+DX/2)-(Ds_0+2T)X},\qquad
 f_6=f_3^2f_{2,3G}.
\end{equation}
The complete section and tangent coordinates defining the last factor are
\begin{equation}\label{iv:eq:K98:EG6}
 \begin{aligned}
 x_3&=4T^2/s_0^2+2DT/s_0,\\
 y_3&=T(8T^2+6Ds_0T+D^2s_0^2-s_0^3)/s_0^3,\\
 \mu_3&=(3x_3^2+2Rx_3+DT)/(2y_3),\qquad
 x_6=\mu_3^2-R-2x_3,\\
 f_{2,3G}(p)&=\frac{Y-y_3-\mu_3(X-x_3)}{X-x_6}.
 \end{aligned}
\end{equation}
The two suspension coefficients, with every endpoint factor, are
\begin{equation}\label{iv:eq:K98:EG7}
 \begin{aligned}
 B_{6,1}(p)&=f_2(p)^6\frac{f_6(\mathcal Tp)}{f_6(p)},\\
 B_{2,3}(p)&=f_2(p)f_2(\mathcal T^3p)
                 f_2(\mathcal Tp)^2f_2(\mathcal T^2p)^2,\\
 B_{\rm sel}^{(a,b)}(p)&=\frac q{T^3}B_{a,b}(p).
 \end{aligned}
\end{equation}
Indeed the tensor-line coefficient is
\(\prod_{j=0}^{b-1}f_2(\mathcal T^jp)^a\).
The conjugating factor is \(r_a(p)/r_a(\mathcal T^bp)\).
Their product gives \eqref{iv:eq:K98:EG7}, including the final
\(f_2(\mathcal T^3p)\). Its source map is \(\mathcal T^b\).
The inverse uses \(\mathcal T^{-b}\) and the reciprocal full coefficient
evaluated at that inverse source point.

On the selected fibre its normalization is
\begin{equation}\label{iv:eq:K98:EG8}
 X=S^2-1,\qquad Y=S(S^2-w^2),\qquad
 Z=\frac{S-w}{S+w},\qquad P_G=\frac{1+w}{1-w}.
\end{equation}
The inverse on the one-to-one locus is \(S=Y/(X-v)\).
The two node preimages are \(S=\pm w\); \(G\) is \(S=-1\), and
\(O\) is \(S=\infty\). For \(a=2,6\), the marked point and its
Cartier equation satisfy
\begin{equation}\label{iv:eq:K98:EG9}
 S_a=w\frac{1+P_G^a}{1-P_G^a},\qquad c_a=w-S_a,\qquad
 S-S_a=c_a\frac{1-Z/P_G^a}{1-Z}.
\end{equation}
The inverse normalization coordinate is \(S=w(1+Z)/(1-Z)\).
The apparent singularity of \(S_a\) at \(w=0\) is removed by
cancelling the common factor \(w\) in its two polynomials;
\(S_a(0)=-1/a\), \(c_a(0)=1/a\). In particular
\begin{equation}\label{iv:eq:K98:EG10}
 \begin{aligned}
 S_2&=-(1+w^2)/2,&c_2&=(1+w)^2/2,\\
 c_6&=\frac{(1+w)^6}{6+20w^2+6w^4},&
 f_a|_{q=0}&=\frac{(S+1)^a}{S-S_a}.
 \end{aligned}
\end{equation}
For the last equality the full rational functions
\eqref{iv:eq:K98:EG3}--\eqref{iv:eq:K98:EG6} have the same divisor
and coefficient \(S^{a-1}\) at infinity as the displayed quotient.
Their ratio is therefore the constant one. This also follows directly
from their chord formulas.

Let
\(f_P(Z)=\Theta_Q(Z/P_G)/\Theta_Q(Z)\), with full marked Tate
lift \(P_G=P_G(q,w)\), so that \(f_P(QZ)=P_Gf_P(Z)\).
The point-line coefficient in the tensor reference is
\begin{equation}\label{iv:eq:K98:EG11}
 V_a=f_P(Z)^a f_a(p)^{-1}v_a.
\end{equation}
Here \(v_a\) is the coefficient of the canonical rational divisor
section. Division by the full displayed factor is the inverse map on
each Cartier chart. At the selected normalization,
\begin{equation}\label{iv:eq:K98:EG12}
 \begin{gathered}
 \frac{f_P^a}{f_a}
   =\frac{c_a}{(1+w)^a}\frac{1-Z/P_G^a}{1-Z},\\
 \frac{c_2}{(1+w)^2}=\frac12,\qquad
 \frac{c_6}{(1+w)^6}=\frac1{6+20w^2+6w^4}.
 \end{gathered}
\end{equation}
These full even units and their reciprocals extend at \(w=0\).
The translation factor for \(M_1\) is
\begin{equation}\label{iv:eq:K98:EG13}
 \eta_1=f_2(p)\frac{f_P(P_G^{-1}Z)}{f_P(Z)}.
\end{equation}
Its divisor is zero and its automorphy agrees at both ends, so it is
constant on the compact elliptic fibre. Substitution and telescoping in
\eqref{iv:eq:K98:EG7} and \eqref{iv:eq:K98:EG11} give
\begin{equation}\label{iv:eq:K98:EG14}
 \begin{gathered}
 H:(Z,V_a)\longmapsto(\kappa qZ,P_G^aV_a),\\
 B:(Z,V_a)\longmapsto(P_G^{-b}Z,q\eta V_a),\qquad
 \eta=\lambda\eta_1^6/T^3.
 \end{gathered}
\end{equation}
Here \(ab=6\) is used after the full point/tensor conjugation.
The inverse periods divide by these same nonzero multipliers at fixed
\(q,w\). At both node branches \(f_2=2\), and translation fixes the
branch. Hence
\begin{equation}\label{iv:eq:K98:EG15}
 \eta_1|_{q=0}=2,\qquad B_{a,b}|_{\rm node}=64,\qquad
 B_{\rm sel}^{(a,b)}/q=64/v^3.
\end{equation}
The latter value is \(-64\) at the central cusp.

The full discriminant is
\[
 \Delta=-432T^2(T-v)(T-v_1),\qquad
 v_1=v-4w^6/27.
\]
Thus the second selected critical value is exactly
\(q_1=-4w^6/27\). On the weighted neighbourhood use
\(\xi=X-v=w^2\widetilde X\), \(Y=w^3\widetilde Y\),
\(q=w^6Q_c\), with inverse divisions on the punctured parameter disc.
The equation becomes
\begin{equation}\label{iv:eq:K98:EG16}
 \widetilde Y^2=\widetilde X^2(\widetilde X+1)
       +Q_c(v^2+Dw^2\widetilde X)+w^6Q_c^2.
\end{equation}
Choose a fixed sufficiently small \(Q_c\)-disc within \(|Q_c|<4/27\).
The inverse \(j\)-series has
\[
 \kappa=w^{-6}\widehat\kappa(Q_c,w),\qquad
 \widehat\kappa(0,w)=-v^2/64.
\]
This follows from the selected values
\(c_4=16w^4\), \(\Delta'_q=-64v^2w^6\).
The marked \(G\) has formal parameter
\(wv/(v+w^6Q_c)\), tending to zero on this bidisc.
Its formal uniformization gives the full \(P_G\) and its chosen
nonzero logarithm; its inverse is the same formal-group logarithm
followed by the exponential coordinate inverse.
The factors \(P_G^{-b},P_G^a,\eta/\lambda\) have extending logarithms
with the displayed constant values. The only parameter winding of
\eqref{iv:eq:K98:EG14} is \(-6\) in \(\kappa\).

\item \emph{The exterior, roots and complete line norms.}\label{iv:proof:K98:roots}
In the original source coordinates set \(s=1/4-r\). Near this disc
\(s=-1/12+O(w^4)\) is a unit, and
\begin{equation}\label{iv:eq:K98:EG17}
 (y-t-x/2)(y+t+x/2)=x^2(x-s).
\end{equation}
The A1 coordinate \(\widehat x=x\sqrt{x-s}\) has a nonzero derivative
and a local inverse; put \(u=y-t-x/2\), \(v_0=y+t+x/2\).
Then \(uv_0=\widehat x^2\), with
\(t=(v_0-u-x)/2\), \(y=(u+v_0)/2\).
The two resolved charts \((u,\widehat x/u)\) and
\((v_0,\widehat x/v_0)\) have overlaps
\((u,a)\mapsto(ua^2,a^{-1})\) and their reciprocal inverse.
The chord formulas, their opposite chords and the zero-section charts
in \cref{night:P3K.95,night:P3K.96} are identities in these coefficient
functions; their central denominators are units here.
They give both inverse source maps throughout the unselected I2.

The full point-line coefficients have divisor \(3F_0-2F_\infty\)
in both rows. At I2 the six factors in the second row have orders
\((0,1)\), exchanged by the odd translation; their totals are three
on both components. In the first row \(f_6\) has orders \((0,3)\),
so the endpoint ratio and \(f_2^6\) give the same totals.
At a parameter test section take \((x,t,y)=(1,1,\sqrt{r+3})\).
At the central rational coefficients its irrational ordinate avoids
the marked rational multiples, and the full maps and reciprocals have
zero parameter order. The invertible Hom maps, after their stated
Cartier and whole-fibre factors, extend by normality through the
remaining codimension-two loci. The selected factor gives exactly the
whole zero in \eqref{iv:eq:K98:EG7}.

For the reduced progression put \(m=3l+2\), \(k=2l+1\). The root in
original coordinates is
\begin{equation}\label{iv:eq:K98:EG18}
 \begin{gathered}
 q_\infty=z^m,\qquad x_0=z^{2k}X',\qquad y_0=z^{3k}Y',\\
 Y'^2=X'^3+rz^{2l+2}X'^2+z^{l+2}X'+z^2.
 \end{gathered}
\end{equation}
The inverse divides \(x_0,y_0\) by the indicated powers on a chosen
punctured root. Put
\(b_0=z^l,c_0=rz^{2l}\),
\(c=\sqrt{1+b_0X'+c_0X'^2}\),
\(U'=Y'-zc,V'=Y'+zc\). Then \(U'V'=X'^3\).
The inverse has \(Y'=(U'+V')/2\) and solves
\(2zc=V'-U'\) with derivative two at the origin.
In the middle chart write
\(X'=\alpha\beta,U'=\alpha^2\beta,V'=\alpha\beta^2\).
The complete rational functions are
\begin{equation}\label{iv:eq:K98:EG19}
 \begin{aligned}
 K_{\rm tr}&=1+\frac{\beta(\beta-\alpha)(b_0+c_0\alpha\beta)}{2c(c+1)},\\
 F_{\rm tr}&=1-\frac{\alpha\beta(b_0+c_0\alpha\beta)(K_{\rm tr}+1)}{2c(c+1)}
             -\frac{c_0\alpha\beta^2(\alpha-\beta)}{4c^2},\\
 X''&=\alpha(\alpha-\beta)F_{\rm tr},\qquad
 c'=\sqrt{1+b_0X''+c_0X''^2},\\
 H_{\rm tr}&=K_{\rm tr}+
 \frac{\beta(\alpha-\beta)(b_0+c_0X'')}{2c(1+c')}.
 \end{aligned}
\end{equation}
The \(+G'\) map is
\[
 (\alpha,\beta)\longmapsto
 ((\beta-\alpha)F_{\rm tr}/H_{\rm tr},-\alpha H_{\rm tr}).
\]
Its inverse is the negative chord, equivalently \(Jt_{G'}J\) for
\(J(\alpha,\beta)=(-\beta,-\alpha)\), with \(J^2=1\).
The two outside A2 charts, all inverse overlaps and the extending
vertical field are the complete maps
\eqref{iv:eq:K96:EX7}--\eqref{iv:eq:K96:EX8} under the identity
assignment of their coordinates to \((X',Y',\alpha,\beta)\).
Their polynomial identities hold in the independent \(b_0,c_0\),
so the displayed substitution proves them on this entire disc.
They preserve \(z\) and commute with the deck
\begin{equation}\label{iv:eq:K98:EG20}
 \mathfrak D(z,X',Y')=
 (\zeta_mz,\zeta_m^{-2k}X',\zeta_m^{-3k}Y').
\end{equation}
Its inverse reciprocates those three powers.
The division section is
\[
 P_{\rm div}=2G'-[m]^{-1}((2m-1)G'),\qquad mP_{\rm div}=G'.
\]
The small inverse is on the identity formal group, with derivative
\(1/m\); \(2m-1=3k\). The section has central component two.
Twice the actual translation followed by the formal negative flow,
and its reverse composition, give translations by \(\pm P_{\rm div}\).

The line graph is the ideal \((\tau',z^k)\), where
\(\tau'=-X'/Y'=z^k\tau_0\). Its sections are \(\tau'\) and
\(\tau'-z^kL(s,z^m)\), with the full analytic section function
\(L(s,0)=-s\ne0\) of \cref{night:P3K.96}.
The normalized graph has equality ray \((k,1)\); its regular
subdivision keeps every ray \((j,1)\), \(1\le j\le k\).
The two exceptional orders are both \(j\), and the equality ray keeps
the distinct section directions \(0,L\). The coefficient maps are
\begin{equation}\label{iv:eq:K98:EG21}
 \frac{\tau'}{\tau'-z^kL}
       =\frac{u}{u-L}=\frac1{1-v_{\rm gr}L},\qquad uv_{\rm gr}=1.
\end{equation}
The chart maps are \(\tau'=z^ku\) and \(z^k=\tau'v_{\rm gr}\);
the inverse coefficient is the reciprocal quotient.
The full ordered-ray and dual-character inverses in
\hyperref[iv:proof:K96:graphs]{the graph construction} carry the
remaining quotient centres, which meet neither marked section.
The translated product ideals carry the source maps and their inverses
to the complete graph, proving \(\beta^*N_6=\pi^*M_6\) with these
coefficient maps. The selected root coefficient is
\begin{equation}\label{iv:eq:K98:EG22}
 B'_0=h_\infty z^{-2}B'_6,\qquad
 h_\infty=1-t_c(r)z^m,\qquad (B'_6/z^2)|_{\rm central}=4.
\end{equation}
The value four uses the full tangent quotient and both endpoint
factors of \eqref{iv:eq:K98:EG6}; the computation in
\cref{night:P3K.96} is an identity in the unit \(s\).
All its denominators remain nonzero near \(s=-1/12\).

For the good progression the root is
\begin{equation}\label{iv:eq:K98:EG23}
 \begin{gathered}
 q_\infty=z^{3l},\qquad x_0=z^{4l}X',\qquad y_0=z^{6l}Y',\\
 Y'^2=X'^3+rz^{2l}X'^2+z^lX'+1,
 \qquad G'=(0,1).
 \end{gathered}
\end{equation}
Here \(P_{\rm div}=[m]^{-1}(3G')\), \(mP_{\rm div}=3G'\), on the
identity formal group. Put \(u=z^l\). Keep the \(\mu_l\) kernel and
then the \(\mu_3\) action of weights \((2,1)\) on the marked charts.
At \(2G'\) use \(w_P=X'-su^2\), and at \(O\) use
\(w_O=-X'/Y'\). The two resolution rays are
\((2/3,1/3),(1/3,2/3)\). The full correction is
\begin{equation}\label{iv:eq:K98:EG24}
 \beta^*N_2=\pi^*M_2+E_P-E_O,\qquad
 \operatorname{coeff}_{(v_w,v_z)}E_*=\min(v_w,2lv_z).
\end{equation}
For the support function \(h(v_w,v_u)=\max(v_w-2v_u,0)\), its line
arrow is multiplication by
\[
 \rho_\sigma=
 \frac{w_P/\chi^{h_{P,\sigma}}}{w_O/\chi^{h_{O,\sigma}}};
\]
the inverse multiplies by \(\rho_\sigma^{-1}\).
These are the full marked Cartier equations, including their units.
The translations and their inverses have form
\(w\mapsto w\varepsilon+u^2a\). They preserve
\((w,u^j),(u,w^j)\), \(j=1,2\), and lift to the normalized product
of these ideals. Both corrections and their canonical section are
therefore carried. The root coefficient is
\begin{equation}\label{iv:eq:K98:EG25}
 B'_0=h_\infty B'_{2,3},\qquad B'_{2,3}|_{\rm central}=4.
\end{equation}
The value is the square of the full norm \(-2\) of
\((Y'-1)/X'\) under the three central translations.

For both roots the chord quotient
\(g_{P_*,P_{\rm div}}=\ell_{P_*,P_{\rm div}}/(X'-X'(P_*+P_{\rm div}))\)
has divisor \(D_{P_*}-t_{-P_{\rm div}}^*D_{P_*}\).
The starting line map over \(p\mapsto p-P_{\rm div}\) has coefficient
\begin{equation}\label{iv:eq:K98:EG26}
 F_{\rm line}(p)=
 \begin{cases}
 \tau(6G')g_{6G',P_{\rm div}}(p),&a=6,\\
 \tau(P_{\rm div})g_{2G',P_{\rm div}}(p),&a=2.
 \end{cases}
\end{equation}
The inverse is over \(p\mapsto p+P_{\rm div}\) with coefficient
\(F_{\rm line}(p+P_{\rm div})^{-1}\).
The coordinate and chord weights are \(k,-k\), so their product
commutes with \(\mathfrak D\). Its central coefficient is one;
the primitive whole-fibre kernel and zero Hom multidegrees carry it
to every reduced component. The full ratio
\[
 \beta=\frac{B'_0(p)}{\prod_{j=0}^{m-1}F_{\rm line}(p-jP_{\rm div})}
\]
includes all endpoint graph factors and is an invariant base unit of
central value four. Keep its analytic root with the full reference
value and phase. As maps, put
\begin{equation}\label{iv:eq:K98:EG27}
 \widetilde F=\beta^{1/m}F_{\rm line},\qquad
 A_0=\zeta_m^d\widetilde F^{\,n}\mathfrak D,\qquad
 B=\lambda B'_0,\qquad A=R_\lambda^nA_0.
\end{equation}
Then \(\widetilde F^m=B'_0\), \(A_0^m=(B'_0)^n\), and
\(A^m=B^n\). All inverse maps retain the reciprocal scalar, finite
character, reverse translation and deck. The full coordinate weights
prove commutator one, so the even-order commutator factor is one as
well. This evaluates the full norm for both progressions and signs.

\item \emph{Root rescaling and the entire annular reference.}\label{iv:proof:K98:annulus}
All source functions are holomorphic in \(\zeta=w^2\).
Choose \(L_D=D^{1/m}\) on this disc with its prescribed reference
phase; \(D\) is a unit. The new-to-old root maps are
\begin{equation}\label{iv:eq:K98:EG28}
 \begin{array}{c|ccc}
 &z_{\rm old}&X'_{\rm old}&Y'_{\rm old}\\ \hline
 a=6&L_D^3z_{\rm new}&L_D^2X'_{\rm new}&L_D^3Y'_{\rm new}\\
 a=2&L_D^3z_{\rm new}&X'_{\rm new}&Y'_{\rm new}.
 \end{array}
\end{equation}
Their inverses divide by the same nonzero analytic units.
Substitution of \(L_D^m=D\) gives respectively
\[
 Y'^2=X'^3+Rz^{2l+2}X'^2+Dz^{l+2}X'+z^2,
\]
\[
 Y'^2=X'^3+Rz^{2l}X'^2+Dz^lX'+1.
\]
Both maps have \(q_{\infty,\rm old}=D^3q_{\infty,\rm new}\), and
\begin{equation}\label{iv:eq:K98:EG29}
 h_{\infty,\rm old}=1-vz_{\rm new}^m.
\end{equation}
On the reduced graph
\(\tau'_{\rm old}=L_D^{-1}\tau'_{\rm new}\) and
\(\tau_{0,\rm old}=D^{-2}\tau_{0,\rm new}\).
Thus \(u=\tau'/z^k\) has factor \(D^{-2}\), with inverse \(D^2\),
and both marked section equations and both coefficients in
\eqref{iv:eq:K98:EG21} are carried.
The tangent quotient has factor \(L_D\), so the entire \(B'_6\)
has factor \(L_D^6\), cancelled by the \(z^{-2}\) factor.
The formal coordinate in \eqref{iv:eq:K98:EG26} has factor \(L_D^{-1}\),
cancelled by the full chord's \(L_D\).

On the good graph \(u_{\rm old}=Du_{\rm new}\), while the two
minimal section coordinates \(w_P,w_O\) agree. Each correction
monomial \(w^r u^s\) carries the full coefficient \(D^s\), with
inverse \(D^{-s}\), on both projections. The chord and its
\(Dz^l\) tangent coefficient agree. Hence both complete root maps,
the reference-phase norm root and the finite character are carried.
The ordinary Miller product has weight \(D^{-6}\), while
\((t-t_c)/t^3\) has weight \(D^6\). The original scalar is unchanged.
Every one of these powers has its fixed analytic logarithm on the
\(\zeta\)-disc, so each has the stated closed parameter endpoint.

The directed point and tensor frame maps are
\begin{equation}\label{iv:eq:K98:EG29a}
 V_{\rm pt}=f_{P_G^a}v_M,\qquad
 V_{\rm tensor}=f_P^a f_a^{-1}v_M.
\end{equation}
The canonical divisor section is carried by the affine source map.
The invariant differential and its marked period scale by the same
factor, so the full \(Q,P_G,Z\) are equal. The explicit Abel map and
its Weierstrass inverse in \cref{night:P3K.95} prove this equality on
the smooth fibres; it extends by the displayed normalization maps.
Thus \(V_{{\rm pt},{\rm old}}=V_{{\rm pt},{\rm new}}\), while
\begin{equation}\label{iv:eq:K98:EG29b}
 \begin{gathered}
 V_{{\rm tensor},{\rm old}}=D^{a-1}V_{{\rm tensor},{\rm new}},\\
 q_{\rm old}^{h}Z_{\rm old}^{u}V_{{\rm tensor},{\rm old}}^{j}
 =D^{-3h+(a-1)j}q_{\rm new}^{h}Z_{\rm new}^{u}
                                      V_{{\rm tensor},{\rm new}}^{j}.
 \end{gathered}
\end{equation}
The full point-to-tensor ratio is \(f_P^a/(f_a f_{P_G^a})\), with
reciprocal inverse. Every inverse character has exponent
\(3h-(a-1)j\). Its value, norm and reference phase, and the good
root's \(D^s\) graph factors, enter the following square.

Work first on the \(\zeta\)-disc. Let \(I_z\) be the ordinary-to-root
source and Cartier map just constructed, with the inverse source,
graph and line arrows above. On fixed angular sectors set
\begin{equation}\label{iv:eq:K98:EG30}
 \begin{gathered}
 s_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\qquad
 z_\alpha=e^{2\pi i s_\alpha/m},\\
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac dm,\qquad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F.
 \end{gathered}
\end{equation}
The source component of this full Lie coordinate is the Abel integral
of \(-P_{\rm div}\). Its line component contains the whole graph,
\(h_\infty\), norm root and their periods.
For \(s_\beta=s_\alpha+k\), write
\(f_\beta=\mathfrak D_*^k f_\alpha+\Pi_{\alpha\beta}\).
Keep every reference source period, suspension integer
\(j_{\alpha\beta}\) and integral physical vector
\(\Lambda_{\alpha\beta}\). The complete sector equations are
\begin{equation}\label{iv:eq:K98:EG31}
 \begin{aligned}
 \Phi_\alpha&=\operatorname{Exp}
 (ns_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha)I_{z_\alpha},\\
 h_\beta-\mathfrak D_*^kh_\alpha
 &=-ns_\alpha\Pi_{\alpha\beta}
     +j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta},
 \qquad b_\beta=\operatorname{Log}_\beta B.
 \end{aligned}
\end{equation}
The period functions have their original integer coefficients on
this disc. In particular the reduced division component is carried
by its complete Abel lift, including its nonzero integral period.
Changing a lift by \(f\mapsto f+\Pi\) carries the cochain by
\(h\mapsto h-ns\Pi\); inverse subtraction/addition recovers it and
preserves the whole exponent exactly.

Use the invariant differential and rigidified-line frame to transport
these vectors to the ordinary annulus. Extend the entire reference
cochain to \(h_\alpha^0\). For the remaining vector cocycle
\(E_{\alpha\beta}\), zero at the reference, set
\begin{equation}\label{iv:eq:K98:EG32}
 \begin{gathered}
 k_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},\qquad
 \omega=\bar\partial k_\alpha,\\
 v_{\rm CG}(q,\zeta)=\frac1\pi\int
       \frac{\psi(t)\omega(t,\zeta)}{q-t}\,dA(t),\qquad
 h_\alpha=h_\alpha^0+k_\alpha-v_{\rm CG}.
 \end{gathered}
\end{equation}
Here \(\psi\) is the fixed larger-annulus cutoff, equal to one on
the comparison annulus. Extend \(\psi\omega\) by zero before the
integral. The complete construction and its fixed contours are those
of \hyperref[iv:proof:K96:annulus]{the annular proof} of
\cref{night:P3K.96}, with the coefficient substitutions already proved.
It solves the cocycle holomorphically in \(\zeta\) and preserves its
whole reference value. Integral period and character cochains are
carried before finite averaging of vector cochains.
Subtracting the target-sheet term \(knf_\beta+kc_\lambda\delta\)
leaves precisely the last two integral terms of
\eqref{iv:eq:K98:EG31}. Hence
\begin{equation}\label{iv:eq:K98:EG33}
 \Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \Phi_\alpha B=B\Phi_\alpha .
\end{equation}
For \(L_\alpha=ns_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha\)
the full inverse is
\[
 \Phi_\alpha^{-1}
 =I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
 =\operatorname{Exp}(-(I_{z_\alpha})_*^{-1}L_\alpha)I_{z_\alpha}^{-1}.
\]
The induced Lie isomorphism carries every source, line and scalar
component. Conjugation by \(I_{z_\alpha}\) proves the equality of
these compositions. Their products with \(\Phi_\alpha\) are
\[
 I^{-1}\operatorname{Exp}(-L_\alpha)
       \operatorname{Exp}(L_\alpha)I=1,
 \qquad
 \operatorname{Exp}(L_\alpha)II^{-1}
       \operatorname{Exp}(-L_\alpha)=1.
\]
Pulling back by \(\zeta=w^2\) therefore gives the full exterior and
finite-root family with identity source, line, root and annular
closing, for both norm signs and every prescribed character.

\item \emph{The sphere family and its marked orbit.}\label{iv:proof:K98:orbit}
For each fixed datum choose the scalar below the common strict
contraction bound on the finitely many exterior and root charts.
The actual cap generator and its inverse are
\[
 H_{\rm cap}=A^n=R_\lambda\zeta_m^{nd}\widetilde F\mathfrak D^n,
 \qquad
 H_{\rm cap}^{-1}=R_\lambda^{-1}\zeta_m^{-nd}
                         \mathfrak D^{-n}\widetilde F^{-1}.
\]
It satisfies \(H_{\rm cap}^m=B\) and \(H_{\rm cap}^n=A\).
The period-lattice isomorphism is
\[
 \mathbb Z^2/\mathbb Z(m,-n)\longrightarrow\mathbb Z,
 \quad[(i,j)]\longmapsto ni+mj,
 \qquad h\longmapsto[(nh,0)]
\]
for its inverse. The difference from the original representative is
\((-nmj,j)=-nj(m,-n)\). Thus this is the actual infinite cyclic
cap group. The strictly decreasing norm of \(H_{\rm cap}\)
gives a compact shell; no nonzero power can equal a physical
unit-circle rotation. The finite cap therefore has free physical
circle action. The protected selected-fan collars and this shell
give the proper outside family for the entire parameter disc.

The reference sphere is the exact E6-B sector of
\cref{night:P3F.41}. Its marked source comparison can be made on a
specified contractible arc. Put
\[
 \rho=\frac{w^2}{w^2-3},\qquad
 w^2=\frac{3\rho}{\rho-1},\qquad
 r=\frac{1-\rho^2}{3},\qquad
 t_c=\frac{(2\rho+1)(\rho-1)^2}{27}.
\]
Start with small real \(w_0>0\), so \(\rho_0<0\), and take
\[
 \rho(t)=(1-t)\rho_0-t+i\epsilon t(1-t),\qquad 0\le t\le1,
\]
with sufficiently small \(\epsilon>0\).
Its real part is strictly decreasing; the inverse arc coordinate is
\(t=(\rho_0-\operatorname{Re}\rho)/(1+\rho_0)\).
The interior has positive imaginary part and avoids the collision
values \(0,\pm\tfrac12,1,-1\). Its endpoint \(\rho=-1\) has
\(r=0,t_c=-4/27\), giving literally
\(y^2=x^3+tx+t^2,G=(0,t)\).
The nonselected III fibre there is attached by the complete
\hyperref[iv:proof:K96:ordinary]{ordinary source maps} of
\cref{night:P3K.96}. The factor \(D=3/(\rho-1)\) is a unit on
this arc and a thin contractible tube. Its chosen roots, all
Cartier coefficients, the norm root, finite character and annular
cochain are carried by the maps in the first three steps and their
inverses. Choose the same scalar below the compact arc's bounds.
A horizontal field on this proper interval family, fixed on the
prescribed collars, and its reverse flow identify its fibres.
At the endpoint, both rows of \eqref{iv:eq:K98:EG1} and both signs
are precisely the E6-B source/root sectors of \cref{night:P3F.41}.
Its integral cap and orbit maps give the standard oriented sphere.
Transport therefore gives the same sphere for the present datum.

For an arbitrary selected fan, the complete periodic common blowup
of \cref{night:P3F.35} transports this topology. Its exceptional
\(\mathbf P^1\times\mathbf P^1\) has normal line
\(\mathcal O(-1,-1)\); the two ruling maps have degree minus one
on their contracted fibres. Thus their added integral summands in
degrees two and four are primitive and free. Removing the
codimension-four centre preserves \(\pi_1\), and the common
exceptional sphere and disc bundles are simply connected.
The inverse ruling gives the reverse integral and fundamental-group
comparison. Each finite fan word consequently preserves the sphere.
The actual fan words and all their coefficient maps are given below.

On the initial fan the only fixed set is the vertical
\(\mathbf P^1\). Its full normal overlap is
\begin{equation}\label{iv:eq:K98:EG34}
 c_i'=Zc_i,\qquad Z'=Z^{-1},\qquad
 q=Zc_0c_1=Z'c_0'c_1',\qquad
 \operatorname{wt}_\delta(c_0,c_1)=(-1,+1).
\end{equation}
The inverse is \(c_i=Z'c_i'\), \(Z=(Z')^{-1}\).
Every other edge has determinant \(\pm1\) with the primitive
physical cocharacter, so its circle stabilizer is trivial.
Let \(E\) be the complement of the open fixed normal tube.
General position in the sphere gives \(\pi_1(E)=0\);
Alexander duality gives \(H_3(E)=\mathbb Z\) and no other reduced
homology. The normal meridian generates it primitively.
Conjugating the negative normal line gives
\(\mathcal O(1)\oplus\mathcal O(-1)\). Its determinant-one
clutch has the disc filling with first column
\[
 (a,b)=\bigl(\sin(\pi r/2)e^{i\phi},\cos(\pi r/2)\bigr),
 \quad 0\le r\le1,
 \qquad
 \begin{pmatrix}a&-\overline b\\b&\overline a\end{pmatrix}.
\]
This is smooth at the disc centre and unitary; its inverse is its
conjugate transpose. For the central matrix
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
the path \(\cos(\pi t/2)I+\sin(\pi t/2)J\) runs from
identity to that frame; its inverse changes the sign of the sine. The boundary map is therefore
the product Hopf map \(S^2\times S^3\to S^2\times S^2\), with
its specified physical character.

Naturality of integral Gysin integration and the primitive
\(H_3(\partial E)\to H_3(E)\) give
\(H^2(E/S^1)=\mathbb Ze\), \(H^3=H^4=0\).
In the ordered boundary base and Hopf generators the degree-two
Mayer--Vietoris map for adjoining \(S^2\times D^3\) is
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\),
with inverse its negative. Van Kampen and the remaining Gysin
maps give a simply connected integral homology five-sphere.
The classification inputs, with the smooth unknot and framings
specified in \cref{night:P3F.7,night:P3F.8}, identify its fixed
pair with \((S^5,S^2)\). A ratio of the two boundary Hopf gauges
is a map \(S^2\times S^2\to S^1\); its integral first cohomology
vanishes, so it has a global logarithm. Extending that logarithm
with a collar cutoff gives the matching gauge and its reciprocal
inverse. This realizes the marked orbit pair used in the excision.

\item \emph{The ordered trace, its line and both normal caps.}\label{iv:proof:K98:trace}
Write \(\xi=X-v\). The full height equation and its chosen root are
\begin{equation}\label{iv:eq:K98:EG35}
 \begin{gathered}
 F=Y^2-\xi^2(\xi+w^2),\qquad H=v^2+D\xi,\qquad
 F=q(q+H),\\
 q=\frac{2F}{H+\sqrt{H^2+4F}} .
 \end{gathered}
\end{equation}
The square root has value one at the cusp. The source coordinates
\((\xi,Y,w)\mapsto(X=v+\xi,Y,T=v+q,w)\) have inverse
\((X,Y,T,w)\mapsto(X-v,Y,w)\) on this hypersurface;
\(2q+H\) is a unit there. The ordered normalization and its
normal covector are
\[
 f(S,w)=(S^2-w^2,S(S^2-w^2),w),\quad
 x=S-w,\quad y=S+w,
\]
\[
 n_f=(3S^2-w^2)d\xi-2S\,dY+2w(S^2-w^2)dw .
\]
Differentiating the full height before restricting to this trace gives
\begin{equation}\label{iv:eq:K98:EG36}
 dq=-\frac{xy}{v^2+Dxy}n_f,\qquad
 d(c_0c_1)=-\frac{y^2}{v^2+Dxy}n_f,\qquad
 d(c'_0c'_1)=-\frac{x^2}{v^2+Dxy}n_f.
\end{equation}
The common unit \(u_\nu=-1/(v^2+Dxy)\), a chosen local square
root of it, and both reciprocals extend over the inner ball.
These are precisely the source and projection-normal arrows of
\hyperref[iv:proof:K95:source]{the height construction} of
\cref{night:P3K.95}, under the identity assignment of
\((\xi,Y,w,S)\). The assignment has the same identity inverse.

The full local translation and line map have their actual extension
Lie logarithms. On the normalization, their source flow is
\begin{equation}\label{iv:eq:K98:EG37}
 S\longmapsto
 \frac{(1+g_t)S+(1-g_t)w}
      {((1-g_t)/w)S+(1+g_t)},
 \qquad g_t=\exp(t\log P_G^{-b}).
\end{equation}
Its inverse replaces \(g_t\) by \(g_t^{-1}\).
Writing \(g_t=1+wh_t\), the difference from \(S\) is
\(h_t(S^2-w^2)/(2+h_t(w-S))\).
The full derivative is \(I+O(|S|+|w|)\), uniformly for
\(0\le t\le1\) and each of \(b=1,3\).
The line flow is the exponential of its full logarithm, including
\(\eta\), the prescribed scalar and the frame factors; its inverse
is the negative flow in the transported Lie coordinate.

Use the exact increasing orbit coordinate of
\cref{night:P3F.9} with this source flow and the normal products
\eqref{iv:eq:K98:EG36}. The two double-point sheets are ordered:
\(S=-w\) is lower and \(S=w\) is upper.
The common real lift of the short orbit-height interval permits
convex interpolation to
\(\operatorname{Re}(S\overline w)/\sqrt{|S|^2+|w|^2}\).
On the double locus the strict height difference persists; away
from it the source normalization is injective. The supported
ambient extension of its velocity gives the graph isotopy, with
reverse flow as inverse. Its normal derivative consists of the
nonzero source unit and a triangular height shear. The inverse
uses the reciprocal unit and the negative shear. The entire
outside product is the even-parameter map
\eqref{iv:eq:K98:EG33}, with the prescribed reference, rather than
an independently chosen boundary product.

The point line on this trace has canonical rational section
\(\sigma_a\) with divisor \((S_a)-(\infty)\).
The section \(e_a=-\sigma_a/(S-S_a)\) is everywhere nonzero:
its numerator and denominator have the same simple zero and pole.
Its inverse trivialization divides by \(e_a\).
The explicit comparison with the \(a=6\) trace line is
\begin{equation}\label{iv:eq:K98:EG38}
 I_a(\sigma_a)=\frac{S-S_a}{S-S_6}\sigma_6,
 \qquad
 I_a^{-1}(\sigma_6)=\frac{S-S_6}{S-S_a}\sigma_a.
\end{equation}
It sends \(e_a\) to \(e_6\), including both divisor centres.
Since \(S_a\) is even, this entire arrow is defined on the
\(\zeta=w^2\) disc. In a local frame let its full coefficient be
\(g\). The Cox normal arrow is
\((U,V)\mapsto(g^{-1}U,gV)\), with inverse
\((U,V)\mapsto(gU,g^{-1}V)\). Its positive-spinor coefficients
are \((\overline g^{-1},g)\), namely a common phase
\(g/|g|\) times \((|g|^{-1},|g|)\).
The determinant coefficient is \(g/\overline g\); the determinant
frame is carried by its reciprocal. The full positive factors and
phase therefore remain part of the actual normal arrow.

In the Cartier frames the spinor and its source normal are
\[
 E=\mathcal O(D_+)\oplus\mathcal O(-D_-),\qquad
 \mathcal L_\nu=\mathcal O(-D_+-D_-),
 \qquad (1/x,y),
\]
where \(D_+=(x=0)\), \(D_-=(y=0)\).
The normal line is exactly
\(\operatorname{Hom}(\mathcal O(D_+),\mathcal O(-D_-))\),
with Cartier generator \(xy\).
Multiplication by \(x/y\) trivializes \(\det E\); multiplication
by \(y/x\) is the inverse determinant arrow. The coefficient
map to the two tautological frames is
\(\operatorname{diag}(1/y,y)\), with inverse
\(\operatorname{diag}(y,1/y)\). On the other chart they are
\(\operatorname{diag}(1/x,x)\) and \(\operatorname{diag}(x,1/x)\).
These are the bundle maps over \([x:y]:W\to\mathbf P^1\);
the sole common zero has been excised, and their Cartier transitions
give the pullback of \(\mathcal O(1)\oplus\mathcal O(-1)\). The full physical coefficient map is
\begin{equation}\label{iv:eq:K98:EG39}
 (a_+,a_-)\longmapsto
 g_{\rm SU}(x,y)\overline{(a_+,a_-)},\qquad
 g_{\rm SU}=
 \frac1{\sqrt{|x|^2+|y|^2}}
 \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}.
\end{equation}
Its inverse is \(v\mapsto\overline{g_{\rm SU}^{-1}v}\).
The anti-linear map
\(Q(a,b)=(\overline b,-\overline a)\), \(Q^{-1}=-Q\),
commutes with the determinant-trivialized SU(2) transitions.
For a general unitary coefficient \(G_0\), the exact identity is
\(QG_0=\overline{\det G_0}\,G_0Q\).
The determinant arrow above carries that factor. On the adjoint
three-plane the induced map is \(n\mapsto-n\), with determinant
minus one and the same inverse. Thus the map extends on both
normal discs with the full line character.

For a Hermitian metric linear in its second argument, the physical
nonzero-vector dual map is
\[
 D_M(v)(z)=\frac{\langle v,z\rangle}{\langle v,v\rangle}.
\]
It sends \(cv\) to \(c^{-1}D_M(v)\).
In a local frame it is \(ze\mapsto z^{-1}e^*\), with inverse
\(\zeta e^*\mapsto\zeta^{-1}e\).
These are the dual-circle and meridian orientation maps in
\hyperref[iv:k68:part:hermitian-dual]{the Hermitian-dual construction}
of \cref{night:P3K.68}. They carry the physical line \(M\) to
the meridian-one line \(U=M^{-1}\) over the complete normal model.

The outer cap uses the closed three-ball of positive semidefinite
Hermitian \(2\)-matrices \(P\) with trace one:
\[
 (P,q_H,w)\longmapsto
 \left(\frac{A_wPA_w^*}{\operatorname{tr}(A_wPA_w^*)},q_H,w\right),
 \qquad A_w=\begin{pmatrix}1&-w\\1&w\end{pmatrix}.
\]
Here \(q_H\in S^3\subset\mathbb H\) is the actual Cox quaternion.
The inverse is the same formula with
\(A_w^{-1}=(2w)^{-1}
 \left(\begin{smallmatrix}w&w\\-1&1\end{smallmatrix}\right)\).
Its denominator is positive on the entire ball. On its rank-one
boundary it is the normalization map \(S\mapsto(S-w)/(S+w)\).
The full differential is \(y^2dZ=2w\,dS-2S\,dw\); its relative
part is \(y^2d_{/D_w}Z=2w\,dS\). Thus the factor \(2w\) and
its parameter winding are retained in the cap clutch, while the
quaternion is fixed. The inner cap is the projection-normal
four-ball with the unit \(u_\nu\) and its inverse above.

For the outer inclusion
\(i:S^2\times S^1\hookrightarrow D^3\times S^1\), pullback
\(i^*:H^1(D^3\times S^1;\mathbb Z)\to
H^1(S^2\times S^1;\mathbb Z)\) is the isomorphism on the
parameter generator. Write any remaining boundary gauge as
\(\exp(2\pi i(m\theta+\varphi))\), where \(m\in\mathbb Z\)
and \(\varphi\) is single valued. Extend \(\varphi\) by a
collar and cutoff; the resulting exponential is the cap map and
its reciprocal is the inverse. On the inner \(S^3\), first
cohomology vanishes, so its logarithm extends over \(D^4\).
The full scalar and determinant factors in \eqref{iv:eq:K98:EG38}
are carried by these maps.

For the excision complement
\(Z'=(Y\times D_w)\setminus\operatorname{int}B^7\), the orbit
calculation gives \(H^2(Z';\mathbb Z)=H^3(Z';\mathbb Z)=0\).
The integral Thom sequence of the connected properly embedded
trace \(W\) gives an isomorphism
\[
 H^2(Z'\setminus W;\mathbb Z)\longrightarrow
 H^0(W;\mathbb Z)=\mathbb Z
\]
by oriented meridian evaluation. Choose value one. The actual
outer \(U\) has that value; the Wang sequence of the unknotted
sphere complement contributes no further degree-two class.
A nonzero section of the ratio line supplies the line isomorphism,
with reciprocal inverse. On the normal sphere bundle, restriction
to its outer boundary is an isomorphism on the base and meridian
classes. Hence the extension restricts to precisely the displayed
Hopf line, with its determinant arrow and cap gauges.

Capping \(W\) gives
\(\overline W=(S^2\times D^2)\cup(D^3\times S^1)
=\partial(D^3\times D^2)\cong S^4\).
The first piece has its complex orientation; the cap has negative
product orientation. After the constant conjugation \(Q\), the
clutch is the complex-linear matrix \(g_{\rm SU}\).
The determinant-one frame on the central sphere extends by the
explicit SU(2) filling and radial parallel transport; reverse
transport and the inverse filling give its inverse. An extending
inner gauge carries it to the Cartier frame. Stokes on its SU(2)
volume form equates the outer degree to the inner first-column
map \((S,w)\mapsto(y,x)/\sqrt{|x|^2+|y|^2}\).
The linear map \((S,w)\mapsto(y,x)\) has complex determinant
\(-2\) and positive real determinant four, so this degree is one.
With the negative cap boundary orientation the Chern--Simons
integral is
\[
 c_2(\overline E)[\overline W]
 =-\frac1{24\pi^2}\int\operatorname{tr}(dg_{\rm SU}g_{\rm SU}^{-1})^3
 =-1.
\]
The source unit and the two cap gauges extend, so they contribute
zero change to this relative evaluation.
Consequently \(p_1(\operatorname{ad}\overline E)= -4c_2\)
has value four. On \(B_\nu=S(\operatorname{ad}\overline E)\),
\(\pi_*x_U=1\), \(e(T_v)=2x_U\), and
\(T_v\oplus\mathbb R=\pi^*\operatorname{ad}\overline E\).
Thus \(4x_U^2=\pi^*p_1(\operatorname{ad}\overline E)\), giving
\((k_U,\ell_U)(B_\nu)=(1,4)\).

The ordered trace, projection-normal frame and height are now
literally those in \hyperref[iv:proof:K95:trace]{the trace proof}
and \hyperref[iv:proof:K95:normal]{the complete cap calculation}
of \cref{night:P3K.95}. Their Seifert identities, retained from
\cref{night:P3F.56}, are
\(3\sigma+e^2=-4\), \(e^2-\sigma=8\), so \(\sigma=-3,e^2=5\).
The capped Seifert cycle \(\widehat V\) is the actual
\(\operatorname{PD}(x_U)\) in its framed surgery manifold
\(N_e\), with \(x_U|_{\widehat V}=e(\nu\widehat V)\).
The constant cap frame leaves its signature and Euler square
unchanged, giving \((k_U,\ell_U)(N_e)=(5,-4)\).
The quotient bordism has boundary
\(-P_f\sqcup-N_e\sqcup-B_\nu\): the first sign is the orbit
orientation followed by the outward parameter radial direction;
the other two are the removed normal-disc boundaries.
Stokes gives \((k_U,\ell_U)(P_f)=(-6,0)\).
The positive family is Jin's torus for the inverse return, so
reversing its parameter gives the Jin \(U\)-pair \((6,0)\).
The actual dual map gives the physical \(M\)-pair \((-6,0)\).

For the oriented transfer put
\(L=D^4_y\times S^3_{q_H}\), \(R=S^3_y\times D^4_{q_H}\).
The reflection
\(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\)
is its own inverse and has determinant minus one.
The coordinate map \((y,q_H)\mapsto(u=q_H,y'=\rho_y(y))\)
has inverse \((u,y')\mapsto(\rho_y(y'),u)\).
It identifies the physical pieces with \(-R,-L\).
Their first-to-second map is the free-face return \(F\), and
on the fixed tube the map is the identity. Writing \(L\) first
uses the inverse clutch on the second piece, hence
\(\lambda_M(F)=-\Sigma_{F^{-1}}=\Sigma_F\).
The last equality cancels the opposite product collars whose
maps are \(F\) and \(F^{-1}\). Averaging the product connection
by the physical circle leaves it identical on the fixed tube,
so this is the actual completed return. It is the transfer of
\hyperref[iv:k68:part:hopf-orientation]{the Hopf-orientation proof}
of \cref{night:P3K.68}.
Finally \(A_M=(4k_M-\ell_M)/24=-1\), and the integral source
coordinate map is
\[
 (k_M,A_M)\longmapsto(k_M-6A_M,6A_M),\qquad
 (\mu,\nu)\longmapsto(\mu+\nu,\nu/6)
\]
for its inverse on \(\nu\in6\mathbb Z\).
The reference native triple is therefore \((0,-6,-1)\) for
both complete progressions, both norm signs and every retained
finite character and annular reference.

\item \emph{Every vertical fan and its relative characteristic numbers.}\label{iv:proof:K98:vertical}
Fix \(j\in\mathbb Z\), and retain all coefficients
\eqref{iv:eq:K98:EG14}. Put \(g=P_G^{-b}\), \(\alpha=P_G^a\).
The full character and period changes are
\begin{equation}\label{iv:eq:K98:EG40}
 \begin{gathered}
 V_j=Z^{-j}V,\qquad H_j=HB^j,\qquad B_j=B,\qquad
 Q_j=\kappa qg^j,\\
 \alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},\qquad
 \eta_j=\eta g^{-j}.
 \end{gathered}
\end{equation}
Their inverses are \(V=Z^jV_j\), \(H=H_jB_j^{-j}\),
\(B=B_j\). The source interpolation
\(Q_t=Q\exp(tj\log g)\) has, near \(xy=Q_t\), the exact
horizontal field \(\partial_t+j\log g\,y\partial_y\).
On the outside torus its prescribed marked-period arrow is
\(u+\tau_t b_{\rm ang}\mapsto u+\tau_0 b_{\rm ang}\), with
inverse obtained by exchanging \(\tau_t,\tau_0\).
The difference of these horizontal fields is vertical on the
overlap. A partition of unity fixed on both protected collars
therefore gives a periodic source flow, with reverse flow as its
inverse. Shrinking the selected disc for this integer \(j\) retains
the same scalar and cap datum.

The spinor map is multiplication by \(Z^j\) on
\(E\otimes\mathcal O(j(D_+-D_-))\). It carries its two
Cartier generators \(x^{-j-1}y^j,x^{-j}y^{j+1}\) to \(1/x,y\);
the inverse multiplies by \(Z^{-j}\). Thus it carries the entire
normal product, determinant arrow and the line map
\eqref{iv:eq:K98:EG38}. Extend the ordered graph isotopy over the
outer three-ball by a cutoff of its boundary velocity, keeping the
Hopf quaternion. Reverse flow gives the inverse over both caps.

Write the full real period coordinates as
\[
 \tau=\frac{\log(\kappa q)}{2\pi i},\quad
 G_{\log}=\frac{\log g}{2\pi i},\quad
 A_{\log}=\frac{\log\alpha}{2\pi i},\quad
 S_{\log}=\frac{\log(\eta q)}{2\pi i},
\]
\[
 \frac{\log Z}{2\pi i}=u+\tau b_{\rm ang}+G_{\log}\gamma,
 \qquad
 \frac{\log V}{2\pi i}=d+A_{\log}b_{\rm ang}+S_{\log}\gamma.
\]
The inverse first solves for \((b_{\rm ang},\gamma)\) using
\(\left(\begin{smallmatrix}
\operatorname{Im}\tau&\operatorname{Im}G_{\log}\\
\operatorname{Im}A_{\log}&\operatorname{Im}S_{\log}
\end{smallmatrix}\right)\), then subtracts the corresponding real
parts to obtain \(u,d\). Its determinant has leading term
\((\log|q|)^2/(4\pi^2)\), hence is nonzero on the small collar.
All phases and positive norms enter this inverse.
Substitution of \eqref{iv:eq:K98:EG40} gives
\[
 (u,b_{\rm ang},d,\gamma)\longmapsto
 (u,b_{\rm ang},d-ju,\gamma-jb_{\rm ang});
\]
its inverse adds \(ju\) and \(jb_{\rm ang}\).
The \(q\)-deck sends \((u,d)\) to
\((u-b_{\rm ang},d-\gamma)\), and the positive \(w\)-deck sends
it to \((u+6b_{\rm ang},d)\).
With period-one angles \(\alpha_q,\theta\), the connections are
\(A_0=dd+\alpha_qd\gamma\) and
\(A_j=dd_j+\alpha_qd\gamma_j+6j\theta db_{\rm ang}\).
Their exact difference is
\begin{equation}\label{iv:eq:K98:EG41}
 A_j-A_0=-j\{du+(\alpha_q-6\theta)db_{\rm ang}\}.
\end{equation}
The corresponding angular parameter is \(\phi=2\pi\theta\),
with inverse \(\theta=\phi/(2\pi)\).
For the full extending logarithms \(f_\kappa,f_g,f_\alpha,f_\eta\),
the new four logarithms, after the integral \(\kappa\) winding,
are
\[
 f_\kappa+jf_g,\quad f_g,\quad
 f_\alpha+jf_\eta-jf_\kappa-j^2f_g,\quad f_\eta-jf_g.
\]
Their exponentials and reciprocal exponentials are precisely the
coefficient maps in \eqref{iv:eq:K98:EG40}.

The graph circle \(b_{\rm ang}\) extends over the Lefschetz
handle since it is constant on its attaching vanishing circle.
A supported change of its real lift makes it constant on a smaller
fixed tube and hence on the product cap. Define \(\mathcal T\)
by the coefficient clutch
\((\theta,p,z)\mapsto(\theta+1,p,e^{2\pi i b_{\rm ang}(p)}z)\),
with reciprocal inverse. Its connection
\(d-2\pi i\theta db_{\rm ang}\) has real Chern curvature
\(\Xi=d\theta\wedge db_{\rm ang}\), with \(\Xi^2=0\).
In particular its integral on the ordered \(\theta\times b\)
torus is one; on \(b\times\theta\) it is minus one. The coordinate
swap is self-inverse with determinant minus one.

Let \(\mathcal C\) denote the completed quotient piece and
\(\mathcal B\) its outer boundary. The integral Thom and
Mayer--Vietoris maps, with the primitive meridian already fixed, give
\[
 H_1(C_{\rm fibre};\mathbb Z)=\mathbb Z\langle b_{\rm ang},\gamma\rangle,
 \qquad
 H_2(C_{\rm fibre};\mathbb Z)
 =\mathbb Z\langle\text{meridian},b_{\rm ang}\times\gamma\rangle.
\]
The cap kills the primitive fixed-sphere class and the parameter
fixes these generators. The Wang sequence is therefore torsion free.
The spinor map fixes the meridian, the period section fixes the
regular \(b_{\rm ang}\times\gamma\) torus, and the
\(\gamma\times\theta\) value is zero since
\(\eta_j/\eta=g^{-j}\) has its extending logarithm.
The theta cut gives the remaining dual-line class \(6j\Xi\).
Thus the full line difference is this class on \(\mathcal C\).

Its specified relative isomorphism is
\(J_j:U_j\to U_0\otimes\mathcal T^{6j}\).
On \(\mathcal B\), the \(q\)-commutator kills \(u\) with
coefficient one, and the \(w\)-commutator is \(6u\). Hence
\[
 H_1(\mathcal B;\mathbb Z)
 =\mathbb Z\langle\alpha_q,\theta,b_{\rm ang},\gamma\rangle,
 \qquad
 \operatorname{im}H^1(\mathcal C;\mathbb Z)
 =\mathbb Z\langle d\theta,db_{\rm ang},d\gamma\rangle
 \subset H^1(\mathcal B;\mathbb Z).
\]
The last map is cohomological pullback by the inclusion.
The remaining \(q\)-angle winding is tested by the actual free disc
\[
 (q/Z_*,Z_*,1)\longmapsto(qZ_*^{j-1},Z_*,Z_*^{-j}),
 \qquad |Z_*|=1,\quad Z_*\text{ near }-1.
\]
It is the free-chart map
\((a_0,a_1,a_2)\mapsto(a_0a_1^j,a_1,a_1^{-j}a_2)\),
with inverse
\((a'_0,a'_1,a'_2)\mapsto(a'_0(a'_1)^{-j},a'_1,(a'_1)^ja'_2)\).
Both products equal \(q\). The marked point divisors stay near
Tate point one, so this disc avoids them; its coefficient
\(Z_*^{-j}\) and reciprocal extend through \(q=0\).
The affine choice of horizontal fields can prescribe zero on this
section. Thus the actual boundary arrow has zero \(q\)-winding.

For an explicit construction of \(J_j\), take the actual unitary
transitions of
\(\mathcal R_j=U_j\otimes U_0^{-1}\otimes\mathcal T^{-6j}\).
The preceding integral evaluations kill their integral two-cocycle
by an integral one-cochain. Write the remaining real transitions as
\(e_\beta=e^{2\pi i r_{\alpha\beta}}e_\alpha\).
With a partition of unity \(\rho_\nu\), put
\(a_\alpha=\sum_\nu\rho_\nu r_{\nu\alpha}\); then
\(a_\beta-a_\alpha=r_{\alpha\beta}\).
The sections \(e^{-2\pi i a_\alpha}e_\alpha\) agree. Their common
nonzero section is \(J_j^{-1}\), and its reciprocal is \(J_j\).
Remove the other three boundary winding integers by the extending
functions \(e^{2\pi i(a\theta+cb_{\rm ang}+d\gamma)}\), and
extend the remaining real logarithm by a collar cutoff. The
reciprocal multipliers give the inverse adjustment. This makes
\(J_j\) equal to the prescribed boundary map. The supported
change \(b_{\rm ang}\to b'\) at the tube is carried by
\(e^{2\pi i6j\theta(b_{\rm ang}-b')}\) and its reciprocal,
including the cap.

For the full stable tangent collar put
\(\phi_\kappa=\operatorname{Im}f_\kappa/(2\pi)\),
\(\phi_g=\operatorname{Im}f_g/(2\pi)\), and
\(\alpha_Q=\alpha_q-6\theta+\phi_\kappa\).
In the ordered coframe
\((du+\alpha_Qdb_{\rm ang},db_{\rm ang},d\gamma,
 d\alpha_q,d\theta,dr_{\rm out})\) the map and its inverse are
\[
 G_j=I+j\phi_gE_{12}-jE_{32},\qquad
 G_j^{-1}=I-j\phi_gE_{12}+jE_{32}.
\]
The vector-frame map is the inverse transpose. Its Maurer form is
\(\omega=j\,d\phi_gE_{12}\), with \(\omega^2=0\).
The actual collar connection \(\chi(r_{\rm out})\omega\) has
\(F=\chi' dr_{\rm out}\wedge\omega+(\chi^2-\chi)\omega^2\)
and \(\operatorname{tr}(F^2)=0\).
The full unit derivatives have already entered the line coefficients;
the ordered graph and orbit maps are fixed on this collar.

For the remaining relative \(p_1\) evaluation, use
\(U_1\Subset U_2\Subset U_3\) around the fixed tube, with all
surgery and connection changes in \(U_1\). Let \(\widetilde b\)
be the real lift of the original source-product circle on \(U_3\).
For \(\chi=1\) on \(U_2\), supported in \(U_3\), set
\begin{equation}\label{iv:eq:K98:EG41a}
 b_t=b_{\rm ang}
 \exp\!\bigl(2\pi i\,t\chi(c-\widetilde b)\bigr),
 \qquad 0\le t\le1.
\end{equation}
It is fixed on the outside and constant on \(U_2\) at its endpoint.
Choose a common regular value distinct from \(e^{2\pi ic}\).
Its preimage for the full homotopy is the relative level cobordism.
The terminal level misses \(U_1\), so it is the same cycle before
and after surgery. The original level is the actual source
three-level times \(S^1_\gamma\); its source-pulled \(p_1\)
has zero integral. Stokes on this cobordism, using the zero outside
form and the computed collar transgression, gives zero on the
terminal level. Its normal framings are the \(b\) and theta
directions. This proves
\(\langle p_1,[d\theta]\smile b_{\rm ang}\rangle=0\).
The entire level construction is carried by the source and product
maps of \cref{night:P3K.63}; it retains the actual terminal cycle.

Through \(J_j\), choose the tensor connection with curvature
\(F_j=F_0+6j\Xi\). Its interior cube difference is
\(18jF_0^2\wedge\Xi\). On the boundary write \(\gamma=\gamma_j\),
so \(\gamma_{\rm ext}=\gamma+jb_{\rm ang}\) and
\(d_{\rm ext}=d_j+ju\). Then
\[
 \Gamma_j=d\alpha_q\wedge d\gamma
             +j\,d\alpha_q\wedge db_{\rm ang},\quad
 \beta_j=-j\{du+(\alpha_q-6\theta)db_{\rm ang}\},
\]
\[
 d\beta_j=-j\,d\alpha_q\wedge db_{\rm ang}
                     +6j\,d\theta\wedge db_{\rm ang}.
\]
The outward primitive volume is
\(\Omega=d\alpha_q\wedge du\wedge db_{\rm ang}\wedge
 d\gamma\wedge d\theta\), of integral one; both integral deck
shears preserve its unit cell. Exterior multiplication gives
\[
 \Gamma_j^2=(d\beta_j)^2=0,\qquad
 3\int_0^1\beta_j\wedge(\Gamma_j+s\,d\beta_j)^2ds
       =18j^2\Omega .
\]
The outward interpolation from the piece to the exterior has
\(A(t)=A_{{\rm ext},j}+\chi(t)\beta_j\),
\(\chi(0)=1,\chi(1)=0\), and orientation \(dt\wedge\Omega\).
Its cube contribution is \(-18j^2\). Together with the physical
and Jin orientation maps above, the interior term proves
\(k_{M,j}=-6+Lj-18j^2\), \(\ell_{M,j}=0\), with one integer
linear coefficient \(L\), for every integer \(j\).

The full reflection determines \(L\). The Tate product
\[
 \Theta_Q(Z)=(1-Z)\prod_{h\ge1}(1-Q^hZ)(1-Q^h/Z),
 \qquad f_\theta(Z,A)=\frac{\Theta_Q(Z/A)}{\Theta_Q(Z)}
\]
converges normally on compact subsets away from its divisors.
Pairing its factors gives
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\), and hence
\begin{equation}\label{iv:eq:K98:EG42}
 S_a(-w)=S_a(w),\qquad
 c_a(-w)=P_G^{-a}c_a(w),\qquad
 f_\theta(Z^{-1},P_G^{-a})=P_G^a f_\theta(Z,P_G^a).
\end{equation}
In the first two identities \(P_G=P_G(0,w)\); the last uses
its full smooth-fibre lift. The source identity fixes \((X,Y,T)\)
and \(O\), reverses the marked invariant differential, and sends
the lift to \(P_G^{-1}\). The formal neighbourhood used in
\eqref{iv:eq:K98:EG16} forces zero integral Tate reindex.
Every Miller coefficient is even in \(w\), so the canonical
point-section coefficient is unchanged and
\begin{equation}\label{iv:eq:K98:EG42a}
 \begin{aligned}
 V_a(-w)
 &=f_{P_G^{-1}}(Z^{-1})^a f_a(X,Y,T,-w)^{-1}v_a\\
 &=P_G^a f_P(Z)^a f_a(X,Y,T,w)^{-1}v_a
  =P_G^a V_a(w).
 \end{aligned}
\end{equation}
Thus \(I_w:(Z,V,w)\mapsto(Z^{-1},P_G^aV,-w)\), with inverse
\(I_{-w}\). The target source period has line coefficient
\(P_G^{-a}\). Composing it gives
\begin{equation}\label{iv:eq:K98:EG43}
 \mathcal J_w:(Z,V,q,w)\longmapsto(Q/Z,V,q,-w).
\end{equation}
Uniqueness of the inverse \(j\)-series, with its even initial
coefficient \(-v^2/(64w^6)\), gives \(Q(q,-w)=Q(q,w)\).
The inverse is therefore \(\mathcal J_{-w}\).
On homogeneous lattice points the map is
\((x_0,x_1,h)\mapsto(h-x_0,x_1,h)\), its own inverse.
A target character pulls back as
\[
 Z^{m_1}V^{m_2}q^{m_3}\longmapsto
 \kappa^{m_1}Z^{-m_1}V^{m_2}q^{m_1+m_3}.
\]
This is the full semigroup isomorphism on every matched cone.
It sends the standard first triangle to
\(\{0,e_1,e_1+e_2\}\), the second \(T_1\) triangle translated
by \(-e_2\), and the second to
\(\{0,e_1+e_2,e_2\}\), the first \(T_1\) triangle.
It fixes the physical cocharacter; its chart maps are holomorphic.
All finite-root and annular arrows are carried because they were
constructed on \(\zeta=w^2\), with their full scalar and character.

The branch-swap normal matrix is
\(g_{\rm SU}(y,x)g_{\rm SU}(x,y)^{-1}\).
Writing \(a=y/\sqrt{|x|^2+|y|^2}\),
\(b=x/\sqrt{|x|^2+|y|^2}\), it equals
\[
 \begin{pmatrix}
 2b\overline a&|b|^2-|a|^2\\
 |a|^2-|b|^2&2a\overline b
 \end{pmatrix}.
\]
Put \(p=(2\operatorname{Re}(b\overline a),
2\operatorname{Im}(b\overline a),|a|^2-|b|^2)\in S^2\).
The matrix extends over the three-ball as the SU(2) matrix with
first column
\[
 \left(
 \frac{\sin(\pi|p|/2)}{|p|}(p_1+ip_2),\quad
 \frac{\sin(\pi|p|/2)}{|p|}p_3+i\cos(\pi|p|/2)
 \right)^t .
\]
The smooth central value follows from the even radial functions;
its squared norm is one. The inverse is the conjugate transpose.
Conjugate this ball map by the outer \(A_w\) cap map and its
explicit inverse. The remaining two normal factors have the same
product by \eqref{iv:eq:K98:EG36}; their ratio is
\((g_{\rm n},g_{\rm n}^{-1})\), with reciprocal inverse.
Retain its positive rescaling and its full phase, including every
\(\kappa\) power, through the winding-preserving cap gauge above.
For \(a=2\), conjugate also by \(I_a\) and its determinant-frame
arrow. Thus \(\mathcal J_w\) carries the physical line and both
caps for both rows. Their two reference cubes are \(-6\), and
both Pontryagin pairings vanish. Substitution at \(j=1\) gives
\(L=18\). Therefore
\begin{equation}\label{iv:eq:K98:EG44}
 \begin{gathered}
 (k_M,\ell_M)=(-6-18j(j-1),0),\qquad A_M=-1-3j(j-1),\\
 (m_{\rm native},n_{\rm native})=(0,-6-18j(j-1)).
 \end{gathered}
\end{equation}
The physical transfer gives \([\Sigma_j]=A_M\pmod{28}\).

\item \emph{The complete integral-basis fan maps and algorithm.}\label{iv:proof:K98:fans}
Let \(\mathsf P\in GL_2(\mathbb Z)\), with columns \(v_0,v_1\),
and put \(\mathsf R=\mathsf P^{-1}\). The actual fan is
\[
 \{z,z+v_0,z+v_1\},\quad
 \{z+v_0,z+v_1,z+v_0+v_1\},\qquad z\in\mathbb Z^2.
\]
The homogeneous lattice map is \((x,h)\mapsto(\mathsf P x,h)\),
with inverse \((x,h)\mapsto(\mathsf R x,h)\).
The characters are
\(Z'=Z^{R_{11}}V^{R_{12}}\),
\(V'=Z^{R_{21}}V^{R_{22}}\), \(q'=q\); their inverse uses
the rows of \(\mathsf P\).
Use the period generators \(H'_j=H^{P_{1j}}B^{P_{2j}}\),
with integral inverse \(\mathsf R\). Their complete units and
winding matrix are
\begin{equation}\label{iv:eq:K98:EG45}
 A_{ij}=(\kappa^{P_{1j}}g^{P_{2j}})^{R_{i1}}
         (\alpha^{P_{1j}}\eta^{P_{2j}})^{R_{i2}},
 \qquad
 B_{\mathsf P}=-6\mathsf P^{-1}e_1e_1^t\mathsf P.
\end{equation}
The two periods in these characters are
\((Z',V')\mapsto(qA_{11}Z',A_{21}V')\) and
\((Z',V')\mapsto(A_{12}Z',qA_{22}V')\).
Their \(q\)-exponents are \(\mathsf R\mathsf P=I\).
Every matched cone has the corresponding character semigroup;
the inverse character map extends on it and agrees with the
original source and point-line coordinates on the common exterior.
Thus it carries the full finite cap, norm, character and annulus.

For first-vertex coordinates \((a_0,a_1,a_2)\), the full three
edge rows to the second vertex are
\begin{equation}\label{iv:eq:K98:EG46}
 \begin{gathered}
 (A_{11}A_{21}a_1a_2,\ A_{21}^{-1}a_0a_1,\ A_{11}^{-1}a_1^{-1}),\\
 (A_{12}A_{22}a_1a_2,\ A_{22}^{-1}a_2^{-1},\ A_{12}^{-1}a_0a_2),\\
 (a_0^{-1},\ a_0a_1,\ a_0a_2).
 \end{gathered}
\end{equation}
Write their target as \((u,v_2,w_2)\). Their respective inverses are
\[
 \begin{aligned}
 (a_0,a_1,a_2)&=(A_{11}A_{21}v_2w_2,
                (A_{11}w_2)^{-1},u w_2/A_{21}),\\
 (a_0,a_1,a_2)&=(A_{12}A_{22}v_2w_2,
                u v_2/A_{12},(A_{22}v_2)^{-1}),\\
 (a_0,a_1,a_2)&=(u^{-1},uv_2,uw_2).
 \end{aligned}
\]
All triple products equal \(q\), so the coefficient functions are
evaluated at the same \((q,w)\) in both compositions.
Keep the first vertex coordinates. At the second vertex define
\begin{equation}\label{iv:k98:eq:full-vertex-height}
 \begin{gathered}
 \mathcal V_w(u,v_2,w_2)
  =(u,A_{22}(q,w)v_2,A_{11}(q,w)w_2),\qquad q=uv_2w_2,\\
 \varphi_w(q)=qA_{11}(q,w)A_{22}(q,w).
 \end{gathered}
\end{equation}
The target coordinate product is \(\varphi_w(q)\).
Its derivative at zero is the nonzero unit
\(A_{11}(0,w)A_{22}(0,w)\). On one common sufficiently small
disc over the compact parameter circle, the full inverse is
\[
 q=\varphi_w^{-1}(uv'_2w'_2),\qquad
 (u,v'_2,w'_2)\longmapsto
 \bigl(u,v'_2/A_{22}(q,w),w'_2/A_{11}(q,w)\bigr).
\]
The recovered product is \(q\); the two full coefficients then
cancel in each composition. For the initial parameter \(w_*\),
the based vertex arrow and its inverse are
\(\mathcal V_{w_*}^{-1}\mathcal V_w\) and
\(\mathcal V_w^{-1}\mathcal V_{w_*}\). Their height arrows are
\(\varphi_{w_*}^{-1}\varphi_w\) and
\(\varphi_w^{-1}\varphi_{w_*}\), respectively.

After \(\mathcal V_w\), the ordered curve charts are
\[
 \begin{array}{c|c|c|c|c}
  &z&(n_0,n_1)&z'&(n'_0,n'_1)\\\hline
 C_0&a_1&(a_0,a_2)&A_{11}w_2&(A_{22}v_2,u)\\
 C_1&a_2&(a_0,a_1)&A_{22}v_2&(A_{11}w_2,u)\\
 C_2&a_0&(a_1,a_2)&u&(A_{22}v_2,A_{11}w_2).
 \end{array}
\]
Substitution in \eqref{iv:eq:K98:EG46} gives the complete
transition germs
\begin{equation}\label{iv:k98:eq:full-normal-transition}
 \begin{gathered}
 F_{i,w}(z,n)=(z^{-1},zD_i(q,w)n),\qquad q=zn_0n_1,\\
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\qquad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\\
 D_2=\operatorname{diag}(A_{22},A_{11}).
 \end{gathered}
\end{equation}
All coefficients in this display are evaluated at \((q,w)\).
Each determinant is \(A_{11}A_{22}\), so the target product
\(z'n'_0n'_1\) is \(\varphi_w(q)\). The full inverse first takes
\(q=\varphi_w^{-1}(z'n'_0n'_1)\), then
\[
 z=(z')^{-1},\qquad n=z'D_i(q,w)^{-1}n'.
\]
The product equation and the reciprocal diagonal factors verify
both compositions, including the recovered-height evaluation.

Since \(q=zn_0n_1\) is quadratic in the normal coordinates,
the normal derivative is \(zD_i(0,w)\). Explicitly,
\[
 D_i(q,w)-D_i(0,w)
   =q\int_0^1\partial_qD_i(tq,w)\,dt,
\]
so the remaining normal term is cubic. Thus the coefficient
restriction used in the normal calculation is the pullback by
\(w\mapsto(0,w)\). Its based normal arrow is
\begin{equation}\label{iv:k98:eq:normal-restriction}
 K_i(w)=D_i(0,w_*)^{-1}D_i(0,w),\qquad
 K_i(w)^{-1}=D_i(0,w)^{-1}D_i(0,w_*).
\end{equation}
The full germs \eqref{iv:k98:eq:full-normal-transition} are
carried by the maps below.

Write \(w=w_*e^{i\phi}\), \(\phi=2\pi\theta\).
For \(B_{\mathsf P}=(b_{ij})\), the first normal windings are
\(l=(b_{22}-b_{21},b_{11}-b_{12},b_{22})\).
Each determinant has winding minus six and second exponent
\(-6-l_i\). Use the based periodic logarithms of the original
units restricted to \(q=0\), defined by
\[
 \frac{\kappa(0,w)}{\kappa(0,w_*)}
     =e^{-6i\phi+f_\kappa},\qquad
 \frac{g(0,w)}{g(0,w_*)}=e^{f_g},\qquad
 \frac{\alpha(0,w)}{\alpha(0,w_*)}=e^{f_\alpha},\qquad
 \frac{\eta(0,w)}{\eta(0,w_*)}=e^{f_\eta}.
\]
Each \(f_\bullet\) is zero at \(\theta=0,1\). The complete
periodic logarithm for \(A_{ij}\), after its integer angular
factor, is
\[
 R_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
       +R_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta).
\]
Taking the indicated sums and differences in
\eqref{iv:k98:eq:full-normal-transition} defines the two
logarithms \(h_{i0},h_{i1}\) by
\[
 K_i=\operatorname{diag}
   (e^{il_i\phi+h_{i0}},e^{i(-6-l_i)\phi+h_{i1}}).
\]
The full initial coefficients remain in \(D_i(0,w_*)\), and
the whole periodic functions remain in \(h_{i0},h_{i1}\).

For the ordinary-product comparison use the smooth radial profile
\(\vartheta(s)\) of \cref{iv:k48:eq:radial-function}, constant
near its ends with values \(0,\pi/2\). Writing
\(j_{\mathbb H}\) for the quaternion unit, put
\[
 H_d=(\sin\vartheta\,e^{id\phi}+j_{\mathbb H}\cos\vartheta)
       (\sin\vartheta+j_{\mathbb H}\cos\vartheta)^{-1}.
\]
Its inverse reverses these two unit factors; it equals one at the
inner end and \(e^{id\phi}\) at the outer end.
Set \(A_H=H_{-3}\), \(B_{H,i}=H_{l_i+3}\), and
\(Q=n_0+j_{\mathbb H}\overline{n_1}\). The angular normal map
and inverse are
\[
 Q\mapsto A_HQB_{H,i},\qquad
 Q\mapsto A_H^{-1}QB_{H,i}^{-1}.
\]
For \(Q=x_0+ix_1+j_{\mathbb H}x_2+k_{\mathbb H}x_3\), the
inverse coordinate map is
\((n_0,n_1)=(x_0+ix_1,x_2+ix_3)\).
At the outer end the angular complex factors are
\(e^{il_i\phi}\), \(e^{i(-6-l_i)\phi}\).
After this angular map multiply its two complex coordinates by
\(e^{\tau(s)h_{i0}},e^{\tau(s)h_{i1}}\), where
\(\tau(s)=2\vartheta(s)/\pi\). Denote the resulting normal
map by \(\mathcal K_i(s,w)\). Its inverse first divides by
these full exponentials and then applies the displayed inverse
quaternion map. Its radial endpoints are \(I,K_i(w)\), and it
is the identity at \(\theta=0,1\). On a curve tube take
\(s=2\vartheta(|z|^2/(1+|z|^2))/\pi\).
The normal collars satisfy precisely
\[
 zD_i(0,w_*)K_i(w)=zD_i(0,w).
\]
This is the derivative comparison with the full based vertex
arrow \eqref{iv:k98:eq:full-vertex-height}.

Apply \hyperref[iv:k48:part:gluing]{the full gluing construction}
to the germs \eqref{iv:k98:eq:full-normal-transition} and the
two vertex maps just specified. Its four coefficient slots receive the present entries as follows:
\[
 \begin{array}{c|cccc}
 \text{coefficient slot in \cref{night:P3K.48}}
      &\kappa&\alpha&g&\eta\\
 \text{present coefficient}&A_{11}&A_{21}&A_{12}&A_{22}.
 \end{array}
\]
The inverse dictionary assigns each present entry to its indicated
slot.
The required normal interpolation is the displayed
\(\mathcal K_i\), with the actual windings \(l_i,-6-l_i\).
For these germs the normal rescaling \(R_\epsilon(z,n)=(z,\epsilon n)\)
has the explicit form
\[
 F_{i,w,\epsilon}(z,n)
   :=R_\epsilon^{-1}F_{i,w}R_\epsilon(z,n)
    =(z^{-1},zD_i(\epsilon^2q,w)n),\qquad \epsilon>0.
\]
Its full inverse is \(R_\epsilon^{-1}F_{i,w}^{-1}R_\epsilon\).
At zero the two arrows are
\[
 (z,n)\mapsto(z^{-1},zD_i(0,w)n),\qquad
 (z',n')\mapsto((z')^{-1},z'D_i(0,w)^{-1}n').
\]
These are the specific base and normal maps supplied to the
construction. The analytic units and the compact parameter circle
give its common small germ domains. Its collar-cutoff velocity
\((\partial_\epsilon F_{i,w,\epsilon})F_{i,w,\epsilon}^{-1}\)
and reverse flow retain the complete height-dependent coefficients.
Use the same construction on the vertex collars, with those
prescribed vertex maps protected; the three open curve tubes
have disjoint supports. Normal rescaling and the cutoffs in
coordinate moduli intertwine the original physical circle.

Let \(\mathcal N_w\) be the resulting map from the full plumbing
to its linearized plumbing, and \(\mathcal K_w\) the normal
product to the reference linearized plumbing obtained from the
three displayed \(\mathcal K_i\) and the prescribed vertex
arrows. The complete ordinary product and its inverse are
\begin{equation}\label{iv:k98:eq:full-ordinary-product}
 \mathcal P_w=\mathcal N_{w_*}^{-1}\mathcal K_w\mathcal N_w,
 \qquad
 \mathcal P_w^{-1}=\mathcal N_w^{-1}\mathcal K_w^{-1}\mathcal N_{w_*}.
\end{equation}
The gluing construction makes their second-vertex restrictions
\(\mathcal V_{w_*}^{-1}\mathcal V_w\) and
\(\mathcal V_w^{-1}\mathcal V_{w_*}\), including the full
height arrows above. They are based, periodic and reciprocal on
the protected collars and every higher normal overlap. Carry
the rounded boundary, its defining function and its metric by
these full maps; in the reference product the physical height is
\(q_w\circ\mathcal P_w^{-1}\). Each retained source, point-line,
cap or annular arrow is composed with \(\mathcal P_w^{-1}\)
on its plumbing input, and its inverse with \(\mathcal P_w\)
on its plumbing output. Thus the full marked boundary maps and
their reciprocals are retained in this ordinary product.

The native second charts, with first normal pairs
\((a_0,a_2),(a_0,a_1),(a_1,a_2)\), are
\[
 \begin{array}{c|ccc}
 C_0&z'=A_{11}w_2&n'_0=A_{21}v_2&n'_1=(A_{11}A_{21})^{-1}u\\
 C_1&z'=A_{22}v_2&n'_0=A_{12}w_2&n'_1=(A_{12}A_{22})^{-1}u\\
 C_2&z'=u&n'_0=v_2&n'_1=w_2.
 \end{array}
\]
They satisfy \(z'=z^{-1},n'=zn\); the inverse is
\(z=(z')^{-1},n=z'n'\).
For \(U(z)=(1+j_{\mathbb H}z)/\sqrt{1+|z|^2}\), the literal
Hopf-boundary arrow is
\[
 q_H\mapsto(U A_HU^{-1})q_HB_{H,i},\qquad
 q_H\mapsto(U A_H^{-1}U^{-1})q_HB_{H,i}^{-1}
\]
for its inverse. These are the full products
\eqref{iv:k55:eq:GF.9}, \eqref{iv:k55:eq:GF.11} and
\eqref{iv:k55:eq:GF.12} of \cref{night:P3K.55}, with the
coefficient substitution \eqref{iv:eq:K98:EG45} just proved.
Their left degree is minus six and their right degree zero;
the inverse-cylinder endpoint is the pure-left \(L^6\), with
inverse \(L^{-6}\).

For the full orbit and stable derivative put
\[
 (x_\delta,y_\delta)^t=\mathsf P^{-1}e_2,
 \quad w=(x_\delta,y_\delta,-x_\delta-y_\delta),
 \quad d=(-x_\delta-2y_\delta,-2x_\delta-y_\delta,x_\delta-y_\delta).
\]
These are the tangent weights and ordered normal-weight differences.
In the angular product the physical normal action is
\[
 Q\mapsto(A_He^{-iw_i\phi/2}A_H^{-1})Q
                (B_{H,i}^{-1}e^{id_i\phi/2}B_{H,i}).
\]
Its full-unit form is conjugated by the explicit coefficient maps
above, with their inverse conjugations. On a positive radial path
write \(U=\cos\chi+j_{\mathbb H}\sin\chi\) and
\(E_i=e^{iw_i\phi/2}\). The actual normal-meridian orbit trace at
\(q_H=1\) is
\[
 E_i^{-1}UE_i A_HE_i^{-1}A_H^{-1}U^{-1}
 B_{H,i}^{-1}e^{id_i\phi/2}B_{H,i}.
\]
For \(w_i=0\) its left factors cancel. In every case
\(w_i\equiv d_i\pmod2\); the base and normal Spin endpoints
are both \((-1)^{w_i}\), so their product closes, including all
odd weights. The axis maps \(H_diH_d^{-1}\) and
\(H_d^{-1}iH_d\) have degrees \(-d,d\) in the positive
quaternion orientation. The full radial caps and cancelling
parameter faces in the product construction consequently give
\[
 I_i=-3w_i+d_i(l_i+3),\qquad
 W_i=-3w_i-d_i(l_i+3).
\]
The first is the orbit degree and the second is its stable
left-minus-right degree. The extending full-unit and higher-normal
homotopies have zero capped third pairing, so these formulas apply
to the complete coefficients here.

For a relative chain with graph boundary \(a_j-a_0\), its
physical trace is \(w_jD_j-w_0D_0\): circle--path degree is
\(-w_i\), and \(\partial\Delta=-\Delta\partial\).
The vertex endpoints are capped by \(D^2_\theta\times S^1_\phi\),
constant in the disc coordinate, and have zero third class; each
edge trace is \(I_im_i\). The integral boundary and doubled-exterior
intersection maps therefore give the complete prism equations
\[
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0,\qquad j=1,2,
 \quad V=V^t.
\]
These are \eqref{iv:k71:eq:AF12}, with the full
\hyperref[iv:k71:item:products]{ordinary-product construction}
of \cref{night:P3K.71}, now supplied with the present coefficient
and cap maps.

The identical-fan operations are column interchange,
\(\mathsf P\mapsto-\mathsf P\), and
\(\mathsf P\mapsto\mathsf P R_0\), where
\(R_0=\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\)
and \(R_0^3=I\). For \(\mathsf P R_0\), the first triangle is
the first old triangle translated by \(-v_0\), and the second
is the second old triangle translated by \(-2v_0\).
For \(-\mathsf P\), the triangles are interchanged and translated
by \(-(v_0+v_1)\); a column swap exchanges the named vertices.
Use the identity of every absolute cone semigroup and of the
dense characters \((Z,V,q)\). A triangle translation by \((a,b)\)
is the full period \(H^aB^b\), with inverse \(H^{-a}B^{-b}\).
The induced maps descend and are the identity in the original
source coordinates on the exterior; hence they carry the entire
cap and annulus. Their chart maps are holomorphic, with the same
physical character.

After these identical-fan maps there is exactly one representative
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\)
or \(C=\left(\begin{smallmatrix}p&-r\\q&s\end{smallmatrix}\right)\)
with \(p,r>0\), \(ps+rq=1\). Indeed the six star rays are
\(\pm v_0,\pm v_1,\pm(v_0-v_1)\).
When the physical ray is one of them, primitivity gives the unique
adjacent positively oriented vertical representative. Otherwise it
lies inside exactly one star cone; ordering its two edges by the
sign of first coordinate gives \((p,q),(-r,s)\), with physical
coordinates \((r,p)\).

Let
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
When \(r\ge p\), replace \(C\) by \(CQ_0^{-1}\), recording zero;
otherwise replace it by \(CQ_1^{-1}\), recording one.
The positive pair becomes \((p,r-p)\) or \((p-r,r)\) and its
sum strictly decreases. Since \(\gcd(p,r)=1\), equality is
\(p=r=1\), whose next matrix is \(T_q\).
Reverse the recorded list to obtain the literal factorization
\(C=T_jQ_{i_1}\cdots Q_{i_k}\).
Every forward target has tangent weights \((r,p,-r-p)\), all nonzero.
This proves termination for the whole unbounded integral range.

For \(Q_0\) the dense map is \((Z,V)\mapsto(ZV,V)\), with
inverse \((Z',V')\mapsto(Z'/V',V')\); for \(Q_1\) it is
\((Z,V)\mapsto(Z,ZV)\), with inverse
\((Z',V')\mapsto(Z',V'/Z')\).
The first-triangle maps are \((a_0/a_2,a_1a_2,a_2)\) and
\((a_0/a_1,a_1,a_1a_2)\), respectively. Their inverses are
\((x_0x_2,x_1/x_2,x_2)\) and
\((x_0x_1,x_1,x_2/x_1)\).
The two other-ruling charts of a native edge are
\[
 (z,n_0,n_1)\mapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\mapsto(n_1/n_0,zn_0,n_0).
\]
Their inverses on the common opens are
\((s,u,v)\mapsto(u/v,sv,v)\) and
\((s',u',v')\mapsto(u'/v',v',s'v')\).
The rank-one matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\)
and its projective kernel coordinates give both complete resolutions
at the centres. The normal interchange for the second ruling uses
\[
 S_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad 0\le t\le1.
\]
Its constant eigenspaces have eigenvalues \(1,e^{\pi it}\);
its inverse is \(S_t^*=S_{-t}\). It carries the full physical
normal action by conjugation, preserves real orientation, and
commutes with the scalar native transition.

For either move the complete new unit matrix is
\[
 A'_{ik}=\prod_{h,j}A_{hj}^{(Q^{-1})_{ih}Q_{jk}}.
\]
Applying the same formula with \(Q^{-1}\) recovers each old
unit, since both exponent contractions are identity matrices.
This retains every coefficient as a function of \((q,w)\),
its reference value, and its physical and source periods.
The common blowup has the primitive degree-minus-one ruling
maps used above. Its unchanged compact exterior supplies the
full cap and the inverse character map supplies the original
annular arrow \eqref{iv:eq:K98:EG33} at every step.

Apply \cref{iv:lemma:cox-hopf-action} in the oriented basis
\((1,i,j_{\mathbb H},k_{\mathbb H})\), by the coordinate map
\((1,i,j,ij)\mapsto(1,i,j_{\mathbb H},k_{\mathbb H})\)
and its inverse
\((1,i,j_{\mathbb H},k_{\mathbb H})\mapsto(1,i,j,ij)\).
On the Cox link put \(u_a=a_0+j_{\mathbb H}a_1\),
\(v_c=c_0+j_{\mathbb H}\overline{c_1}\),
\(q_H=u_av_c\), \(h=u_aiu_a^{-1}\), \(k=v_c^{-1}iv_c\).
The dictionary is \((u,v,h,k)=(u_a,v_c,h,k)\), with inverse
\((u_a,v_c,h,k)=(u,v,h,k)\). The products are therefore
\([a,c]\mapsto(h,q_H)\) and \([a,c]\mapsto(k,q_H)\).
Their two local inverses use the representatives in
\cref{iv:cox:eq:hopf-inverses}:
\[
 u_a=u_h,\quad v_c=u_h^{-1}q_H;
 \qquad v_c=u_k^{-1},\quad u_a=q_Hu_k.
\]
The lemma's inverse real-coordinate map recovers the Cox class.
Its common boundary map and inverse are
\[
 \Psi(h,q_H)=(q_H^{-1}hq_H,q_H),\qquad
 \Psi^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H).
\]
Here \(h,k\in S^2\subset\operatorname{Im}\mathbb H\) and
\(q_H\in S^3\subset\mathbb H\). The map in
\cref{iv:cox:eq:exterior-map} restricts to \(\Psi\) on that
boundary and gives its extension and inverse on \(D^3\times S^3\).

For arbitrary integer weights \((A_0,A_1,C_0,C_1)\), put
\[
 a_\phi=e^{i(A_0-A_1)\phi/2},\qquad
 b_\phi=e^{i(C_0-C_1)\phi/2},\qquad
 \Upsilon=A_0+A_1+C_0+C_1.
\]
In the lemma use \(\theta=\phi\), \(S=\Upsilon\); the reverse
dictionary is \(\phi=\theta\), \(\Upsilon=S\).
Its Cox-factor maps are
\(u_a'=a_\phi u_a e^{i(A_0+A_1)\phi/2}\) and
\(v_c'=e^{i(C_0+C_1)\phi/2}v_cb_\phi\), and its actions are
\[
 h'=a_\phi h a_\phi^{-1},\qquad
 k'=b_\phi^{-1}kb_\phi,\qquad
 q_H'=a_\phi e^{h\Upsilon\phi/2}q_Hb_\phi
       =a_\phi q_He^{k\Upsilon\phi/2}b_\phi.
\]
The two inverse maps are
\[
 \begin{aligned}
 h&=a_\phi^{-1}h'a_\phi,&
 q_H&=e^{-h\Upsilon\phi/2}a_\phi^{-1}q_H'b_\phi^{-1},\\
 k&=b_\phi k'b_\phi^{-1},&
 q_H&=a_\phi^{-1}q_H'b_\phi^{-1}e^{-k\Upsilon\phi/2}.
 \end{aligned}
\]
Each row uses its recovered sphere coordinate.
The lemma supplies equivariance and the full periodic seam
for these four weights, with both paired endpoints.

To carry every nonconstant coefficient, first write the unit part
of a diagonal character arrow as
\((Z,V)\mapsto(\mathfrak a Z,\mathfrak d V)\), at fixed \(q\).
Its actual Cox arrow is
\[
 (a_0,a_1,a_2)\longmapsto
 ((\mathfrak a\mathfrak d)^{-1}a_0,\mathfrak a a_1,\mathfrak d a_2).
\]
Its inverse uses the reciprocal full factors at the inverse point;
the product is exactly \(q\). The preceding monomial character
maps carry the remaining toric part. If \(\jmath\) is the
zero-section inclusion, its native base and normal derivative are
\[
 \begin{array}{c|c|cc}
 &\varphi(z)&(Y n)_0&(Y n)_1\\ \hline
 C_0&(\jmath^*\mathfrak a)z&
 (\jmath^*(\mathfrak a\mathfrak d))^{-1}n_0&
 (\jmath^*\mathfrak d)n_1\\
 C_1&(\jmath^*\mathfrak d)z&
 (\jmath^*(\mathfrak a\mathfrak d))^{-1}n_0&
 (\jmath^*\mathfrak a)n_1\\
 C_2&(\jmath^*(\mathfrak a\mathfrak d))^{-1}z&
 (\jmath^*\mathfrak a)n_0&(\jmath^*\mathfrak d)n_1.
 \end{array}
\]
Here \(q=zn_0n_1\) has zero first normal derivative, so the
restriction retains every first-order coefficient. Each
\(\mathfrak a,\mathfrak d\) is the full unit product already
specified by \eqref{iv:eq:K98:EG45} and its basis changes.
Write this induced normal arrow as
\((p,n)\mapsto(\varphi(p),Y_pn)\).
The reciprocal coefficients at \(\varphi^{-1}(p')\) give its
inverse. The full polar map is
\((p,n)\mapsto(p,R=\|n\|,e=n/\|n\|)\), with inverse
\((p,R,e)\mapsto(p,Re)\), \(R>0\).
Transport the Hermitian metric by
\(\langle Y_pn,Y_pm\rangle'_{\varphi(p)}=\langle n,m\rangle_p\).
In these metrics the arrow is \((p,R,e)\mapsto(\varphi(p),R,Y_pe)\),
with inverse using \(\varphi^{-1},Y_p^{-1}\).
For a fixed target norm set \(\varpi=\|Y_pe\|_0\).
The actual map is
\((p,R,e)\mapsto(\varphi(p),R\varpi,Y_pe/\varpi)\);
its inverse uses \(\widehat\varpi=\|Y_p^{-1}e'\|\) and sends it
back to \((p,R'\widehat\varpi,Y_p^{-1}e'/\widehat\varpi)\).
After the forward map \(\widehat\varpi=1/\varpi\), and conversely,
so both compositions recover the radius and unit vector.
The Cox rows and their native transitions determine \(\varphi,Y\)
by restriction and differentiation at the zero section; their
full coefficient square is therefore carried by these maps.
The normal-rescaling flow above carries it through every higher
normal term, with the same protected collars. In these transported
Cox coordinates the common-link arrow is exactly \(\Psi\).

The complex-normal reset is the fixed reflection
\[
 \mathcal R(x_0+ix_1+j_{\mathbb H}x_2+k_{\mathbb H}x_3)
       =x_0+ix_1+j_{\mathbb H}x_2-k_{\mathbb H}x_3.
\]
It satisfies \(\mathcal R(ab)=\mathcal R(b)\mathcal R(a)\)
and \(\mathcal R^2=1\). Its base and normal determinants are
both minus one, so \((h,q_H)\mapsto(\mathcal Rh,\mathcal Rq_H)\)
preserves their product orientation and extends over
\(D^3\times D^4\). With the entire physical transfer fixed by
\cref{night:P3K.68}, the common link followed by this reset acts as
\[
 (\mu,\nu,s)\longmapsto(\mu+2\nu,-\nu,s+\nu).
\]
Its inverse is the same formula, as direct substitution shows;
it preserves the integral central kernel \(28\mathbb Z\).
The physical commutator has class \(+1\), so this last coordinate
is the same positive generator as the sphere transfer above.

For completeness the integral reconstruction can now be stated for
this family. Start at its vertical \(T_j\) with
\[
 \begin{gathered}
 V=\begin{pmatrix}
 18j(j-1)&6-12j&12j-6\\
 6-12j&0&0\\12j-6&0&0
 \end{pmatrix},\\
 \delta=\begin{pmatrix}-12-18j(j-1)\\12j-12\\-12j\end{pmatrix},
 \qquad S=-1-3j(j-1).
 \end{gathered}
\]
Indeed the native pair \((0,-6-18j(j-1))\), followed by the
actual ordinary \(L^6\), gives this first variation and derivative;
the full prism equations fix the other entries.
At \(\mathsf P\mapsto\mathsf P Q_i\) put \(a=V_{ii}\),
\(b=\delta_i\). The old native coordinates and their inverse map are
\[
 a=-\mu-6-\nu,\quad b=-\mu-6+\nu,
 \qquad \mu=-\frac{a+b}{2}-6,\quad \nu=\frac{b-a}{2}.
\]
The full link and reset, followed by the same new ordinary product,
give \(V'_{22}=a\), \(\delta'_2=2a-b\), and
\(S'=S+(b-a)/2\).
Compute \(w,d,l,I,W\) at the target, and put
\[
 c=w_2^2a-w_2I_2,\qquad e=w_2(2a-b)-W_2,
\]
\[
 V'_{jk}=\frac{I_j}{w_j}\delta_{jk}+\frac{c}{w_jw_k},\qquad
 \delta'_j=\frac{W_j+e}{w_j},\qquad S'=S+\frac{b-a}{2}.
\]
Every target weight is nonzero by the decreasing factorization.
The prism vectors span the kernel of
\((1/w_0,1/w_1,1/w_2)\). A symmetric difference annihilating
that plane is exactly a multiple of its column times its row;
the diagonal matrix \(\operatorname{diag}(I_j/w_j)\) is a
particular solution. The derivative equations leave one constant.
The selected entries determine exactly the displayed \(c,e\).
Hence this is the unique complete rational solution. The target
family and all its integral chain maps have just been constructed;
its integral variation, derivative and native right integer equal
this solution. This proves integrality for every target and every
step, including \((b-a)/2\), on the entire original parameter
range. Induction through the finite word gives the physical class
\(S\pmod{28}\) on the input fan, with its actual source, line,
cap, character, reference and endpoint maps. This is precisely
the algorithm of \cref{night:P3K.71} with the proved seeds
\eqref{iv:eq:K98:EG44}.

\item \emph{The marked parameter and closing endpoint.}\label{iv:proof:K98:parameter}
The original parameter satisfies exactly
\[
 r-\frac13=-\frac{w^4}{3(w^2-3)^2}.
\]
Choose \(c^4=-1/3\), \(d_0^2=-3\), and the analytic square
root of \(D=w^2-3\) with value \(d_0\). The local coordinate
\(\xi_r=cw/\sqrt D\) has nonzero derivative \(c/d_0\), and
\(r-1/3=\xi_r^4\).
Its inverse is
\[
 w=\frac{d_0\xi_r}{\sqrt{c^2-\xi_r^2}},\qquad
 \sqrt D=\frac{d_0c}{\sqrt{c^2-\xi_r^2}},
\]
with square root value \(c\) at zero. Substitution gives both
identity compositions. The holomorphic coordinate change has
positive real Jacobian, so one positive ordered \(w\)-loop has
local degree four over the original puncture.
The source and point-line maps, all roots and the whole annular
cochain have the closing arrows already constructed on
\(\zeta=w^2\). Choose the product connection on the fixed tube,
extend it through the displayed proper pieces, and average by the
physical circle. Its forward parallel transport and inverse
transport give the free-face clutch, with the fixed face equal to
the identity. Thus the endpoint assigned by the computation is the
endpoint over this marked degree-four loop, with the fixed scalar
and every original cap choice retained.
\end{enumerate}
\end{proof}

\subsection{Selected E6 returns with a fixed quadratic cap}\label{iv:sec:k99-remainder}

\begin{theorem}[The selected E6 return with a quadratic cap]\hypertarget{tag-02WD}{}\label{night:P3K.99}
\StatementRecord{night:P3K.99}{proved}{02WD}{\SeriesRef{iv:correction:P3K.57}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}}

Retain the source and marked point
\[
 S_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\tfrac14-r,
\]
the point line \(M_6=\mathcal O((6G)-(O))\), suspension by \(-G\), and the
whole selected zero
\[
 \rho^2=1-3r,\quad \rho\text{ near }\tfrac12,\qquad
 t_+(s)=\frac{1-3\rho^2+2\rho^3}{27},\quad t_+(0)=\frac1{54},\quad
 q=t-t_+(s).
\]
Use the Miller section \(B_{\rm sel}=qB_6/t^3\), with the full
Cartier factors defined below. The whole-fibre data are
\((a,b;m)=(6,1;2)\), the primitive norm is \(n=1\), and the prescribed
quadratic finite character \((-1)^d\) and complete reference annular map
\(F_0\) are fixed. Use \hyperref[iv:proof:K99:E64]{the selected-node map}'s node order \(P_{\rm sel}(0)=e^{-2\pi i/3}\),
its initial fan \(T_0\), and the original physical circle. The fixed-star charts are
\[
 q=Zc_0c_1=Z'c'_0c'_1,\qquad Z'=Z^{-1},\qquad c'_i=Zc_i;
\]
the ordered physical weights of \((c_0,c_1,Z)\) are \((-1,+1,0)\).

Choose the small constants \(\epsilon,r_0\) by the explicit
uniform norm bounds of \hyperref[iv:proof:K99:E82]{the period bounds} and \hyperref[iv:proof:K99:E87]{the parameter-torus square}. On the positive source loop
\(s=\epsilon e^{2\pi i\theta}\), hold the scalar fixed at
\(\lambda=r_0^2\epsilon^4\), with its fixed quadratic root
\(r_{\rm base}=r_0\epsilon^2\). Carry the ordinary and finite-cap
closings, their inverses, the selected tube and its physical Hopf line.
For this completed family the physical Jin completion has
\[
 \left(\left\langle x^3,[M_f]\right\rangle,
       \left\langle p_1(TM_f)x,[M_f]\right\rangle\right)=(-27,-12),
 \qquad x=c_1(M),
\]
where \(M\) is the nonzero-vector physical line of \cref{night:P3K.68}.
The resulting physical index is
\[
 A_M=\frac{4(-27)-(-12)}{24}=-4.
\]
The literal Hopf and inverse-clutch transfer of \cref{night:P3K.68} identifies the
oriented return with \(24\in\Theta_7=\mathbb Z/28\). 
\end{theorem}
\begin{proof}
The construction uses the finite-chart Stokes map in
\hyperref[iv:k57:part:stokes]{the weighted normal-link proof} of \cref{iv:correction:P3K.57}
and the physical-line and cap maps of \cref{night:P3K.68}.
The common comparison below has compact physical pair \((-45,120)\).
Its four closed lower doubles each have pair \((18,-27)\), so the
relative inner pair is \((27,12)\). The final parameter reversal
preserves the physical line and gives the stated Jin pair.
The full scalar/reference comparison identifies the parameter word
\((1,2)-(0,2)=(1,0)\), with the fixed scalar and both cap closings.

\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]

\item \emph{Source and Cartier construction.}\label{iv:proof:K99:part-source}

\par\medskip\noindent\emph{Source equation and group additions.}\phantomsection\label{iv:proof:K99:E61}

On the source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\tfrac14-r,
\]
the tangent at \(G\) has slope \(1/2\), so
\[
 2G=(s,-t-s/2).
\]
At \(s=0\) this is \(-G\), and \(3G=O\) on each smooth source
fibre. Addition gives
\[
 \begin{gathered}
x(3G)=\frac{2t(2t+s)}{s^2},\qquad
y(3G)=\frac{t(8t^2+6ts+s^2-s^3)}{s^3},\\
\tau(3G)=\frac{-2s(2t+s)}{8t^2+6ts+s^2-s^3},
\qquad\tau=-x/y.
\end{gathered}
\]
On the path \(t=su\), its limit is
\(x=2u(2u+1)\), \(y=u(2u+1)(4u+1)\).
This parametrized limit gives the source directions at \(s=t=0\)
used in the resolution below.

\par\medskip\noindent\emph{CA2 resolution charts.}\phantomsection\label{iv:proof:K99:E62}

Put
\[
 U=y-t-x/2,\quad V=y+t+x/2,\qquad
 UV=x^2(x-s),\quad y=(U+V)/2,\quad t=(V-U-x)/2.
\]
These last two formulas are the inverse coordinate map. Blow up
\((U,x)\). In the chart \(U=xz\), the strict transform is
\(zV=x(x-s)\), with node \(z=V=x=s=0\).
The two small resolutions have Cox coordinates
\[
 x=S_0T_0,\quad x-s=S_1T_1,\quad
 z=S_0T_1,\quad V=S_1T_0,\quad
 s=S_0T_0-S_1T_1.
\]
The two stable loci are \((S_0,S_1)\ne(0,0)\) and
\((T_0,T_1)\ne(0,0)\), for weights \((1,1,-1,-1)\).
The derivative of \(s\) is nonzero on either stable locus:
it has a nonzero \(T\)-coefficient in the first and a nonzero
\(S\)-coefficient in the second. Each coordinate formula descends
through the stated \(\mathbb C^*\) quotient.
The three marked root orders of \(UV=x\cdot x\cdot(x-s)\)
also include the resolution obtained by first blowing up
\((U,x-s)\), followed by the \(x^2\) family. The position of
the distinct factor \(x-s\) is fixed by these ideals and by
\(s=x-(x-s)\). The translation maps between the chambers are
constructed next.

\par\medskip\noindent\emph{Exact translation and its proper graph.}\phantomsection\label{iv:proof:K99:E63}

On \(z\ne0\), addition by \(G\), using chord slope
\((y-t)/x=z+1/2\), gives
\[
 x_+=s-x+z(z+1),\quad z_+=x/z-z-1,\quad V_+=-zx_+,
 \qquad V_+/x_+=(x_+-s)/z_+=-z.
\]
Its proper graph maps to the target resolution by
\[
 [S'_0:S'_1]=[1:-z],\qquad T'_0=x_+,\qquad T'_1=z_+.
\]
At \(s=0\), the component \(x=V=0\) maps to
\(x_+=z(z+1),z_+=-z-1\). The projective pair above gives
the limiting direction over the target partial-model node.

In the smooth source chart
\[
 z=U/x,\quad w=V/x,\quad x=s+zw,\quad
 y=x(z+w)/2,\quad t=x(w-z-1)/2,
\]
addition and subtraction by \(G\) are respectively
\[
 (z,w)\longmapsto(s/z+w-z-1,-z),\qquad
 (z,w)\longmapsto(-w,s/w+z-w+1).
\]
Substitution proves that both compositions are the identity and that
both maps preserve \(s,t\). Put
\(z_0=z,z_1=w-z-1,z_2=-w\). Then
\[
 z_0+z_1+z_2=-1,\quad 2t=z_1(s-z_0z_2),\qquad
 (z_0,z_1,z_2)\longmapsto
 (z_1+s/z_0,z_2-s/z_0,z_0).
\]
At \(s=0\) this cyclically permutes the three components
\(z_i=0\). At \(z_0=s=0\), its graph has equations
\(zz_+=s+z(w-z-1),w_+=-z\), with the two endpoint projective
coordinates in the resolutions just described.

\par\medskip\noindent\emph{Selected-node period and first Cartier arrow.}\phantomsection\label{iv:proof:K99:E64}

Choose \(\rho^2=1-3r\) with \(\rho\) near \(1/2\).
The selected node has
\[
 t_+=\frac{1-3\rho^2+2\rho^3}{27},\qquad t_+(0)=\frac1{54},
 \quad e=\frac{(2\rho+1)(\rho-1)}9,
 \quad f=-\frac{(1-\rho)^2}9.
\]
Here \(e\) is the double root and \(f\) the simple root.
The normalization map is
\(x=\zeta^2+f,\ y=\zeta(\zeta^2+f-e)\).
Its inverse is \(\zeta=y/(x-e)\) away from the node, and
its two points \(\zeta=\pm d\) map to the node. It gives
\[
 \zeta_G=(1-\rho)/3,\qquad d^2=e-f=-\rho(1-\rho)/3,
 \qquad P_{\rm sel}=\frac{\zeta_G-d}{\zeta_G+d}.
\]
Choose \(d(0)=i/(2\sqrt3)\), with \(\zeta_G(0)=1/6\).
Then the displayed ratio is \(P_{\rm sel}(0)=\exp(-2\pi i/3)\). The denominator and numerator
are nonzero on a small disc about \(s=0\), so this is an analytic
unit of winding zero on its boundary. The selected node is
nondegenerate, and its source-period unit extends on the same disc.

Write \(D_a=(aG)-(O)\) and \(M_a=\mathcal O(D_a)\).
In their rational Cartier frames the first comparison is
\[
 f_{2,G}=\frac{U}{x-s},\qquad
 r_2=f_{2,G}^{-1}=\frac{x-s}{U}=\frac{V}{x^2}.
\]
On each smooth elliptic fibre,
\(\operatorname{div}r_2=D_2-2D_1\). Multiplication by
\(r_2:M_2\to M_1^{\otimes2}\) and by \(f_{2,G}\) in the
opposite direction are reciprocal rational Cartier maps.
The full six-point comparison, including its vertical divisors,
is computed below. The notation \(L_a\) used for these point lines
is carried to \(M_a\) by the identity on their rational Cartier
section and base point; its coefficient is one in both directions.

\par\medskip\noindent\emph{Full three-point Miller factor and the base divisor.}\phantomsection\label{iv:proof:K99:E66}

Put \(\psi=-2t/s-1/2\), and define
\[
 L_+=y-t-\psi x,\qquad L_-=y+t+\psi x,\qquad
 x_3=2t(2t+s)/s^2 .
\]
The source equation gives
\[
 L_+L_-=x(x-s)(x-x_3).
\]
Consequently the three-point Miller arrow is exactly
\[
 f_{3,G}=\frac{U L_+}{(x-s)(x-x_3)}
        =\frac{xU}{L_-}
        =\frac{s xU}{sV-(s+2t)x}.
\]
On each generic elliptic fibre its divisor is \(3(G)-(3G)-2(O)\).
The full rational formula retains every vertical base factor as well;
its inverse has the opposite bundle direction.

On a fixed chart with \(t\ne0\), the formula gives
\(f_{3,G}/s\to-U/(2t)\). The formal coordinate of \(3G\) is
\(\tau_3=-s/(2t)+O(s^2)\). For a point \(P\) near \(O\), the tangent
line divided by the vertical line at \(2P\) has leading term
\(f_{2,P}=2/\tau_P+O(1)\); this follows directly from
\(x(P)=\tau_P^{-2}+O(1)\), \(y(P)=-\tau_P^{-3}+O(\tau_P^{-1})\),
and tangent slope \(-3/(2\tau_P)+O(\tau_P)\).
Therefore the iterated arrow
\[
 f_{6,G}=f_{3,G}^{\,2}f_{2,3G}
\]
has \(f_{6,G}/s\to-U^2/t\) on this fixed-\(t\) chart. Its inverse
has a base pole \(s^{-1}\). The section frame near \(6G\),
where \(\tau_6=-s/t+O(s^2)\), must be carried before comparing the
point line with the tensor line. 
On the full bidisc \(t=su\), use the vertical closure and charts in \hyperref[iv:proof:K99:E62]{the source resolution}.

\par\medskip\noindent\emph{The transported M6 lift and its generic I2 divisor.}\phantomsection\label{iv:proof:K99:E68}

Write \(D_1=(G)-(O)\), \(D_6=(6G)-(O)\), and
\(r_6=f_{6,G}^{-1}\). With the convention that multiplication by
a rational function \(r\), \(\operatorname{div}r=D-E\), maps
\(\mathcal O(D)\) to \(\mathcal O(E)\), multiplication by \(r_6\)
is the meromorphic point-to-tensor map
\(M_6\to M_1^{\otimes6}\); its full vertical divisor is carried.
It is an invertible map on the generic elliptic fibre.
The map on \(M_1\) covering \(T:p\mapsto p-G\) has coefficient
\(f_{2,G}(p)\). The transported map is therefore exactly
\begin{equation}\label{iv:eq:K99:E68-1}
B_6(p)=r_6(Tp)^{-1}f_{2,G}(p)^6r_6(p)
       =f_{2,G}(p)^6\,\frac{f_{6,G}(Tp)}{f_{6,G}(p)}.
\end{equation}
Its generic-fibre coefficient divisor is \(D_6-T^*D_6\).
The full vertical divisor of this meromorphic map is computed below.

At \(s=0,\ t\ne0\), the inverse source map is
\((z,w)\mapsto(-w,z-w+1)\), with \(x=zw\) and
\(2t=zw(w-z-1)\). Thus \(f_2=z\) and
\begin{equation}\label{iv:eq:K99:E68-2}
\frac{U(Tp)}{U(p)}=-\frac{2t}{z^3},\qquad B_6\longrightarrow4t^2.
\end{equation}
This retains its nonconstant base factor.

For the generic I2 fibre fix \(s\ne0\), near the collision but
away from the other exceptional source parameters. At its generic
identity-component point put \(w=z+1\) and
\(x_0=s+w^2-w\). All limits in the following display are limits
as the base coordinate \(t\) tends to zero, with the
chosen smooth point varying in the source chart:
\[
 \frac{x(Tp)}t\to\frac{2w}{x_0},\qquad
 \frac{y(Tp)}t\to\frac{s-w^2}{x_0}.
\]
The exact tangent data of \(3G\) have limits
\[
 \lambda_{3,0}=\frac{1-3s}{2(1-s)},\qquad
 x_{6,0}=\frac{s^3}{(1-s)^2}.
\]
Writing \(f_{2,3G}\) for its tangent-over-vertical Miller factor,
direct substitution gives
\[
\begin{aligned}
f_2(p)&\to x_0/w,\qquad f_3(p)\to x_0,\\
f_3(Tp)/t&\to 2w^3/[x_0(w-s)],\\
f_{2,3G}(p)&\to x_0(1-s)/[(1-s)w-s],\\
f_{2,3G}(Tp)/t&\to
       2(1-s)(w-s)^2/(s^3x_0).
\end{aligned}
\]
Hence the full, unaltered coefficient has the precise leading term
\begin{equation}\label{iv:eq:K99:E68-3}
\frac{B_6(p)}{t^3}\longrightarrow
          \frac{8((1-s)w-s)}{s^3}.
\end{equation}
It is nonzero at the generic point. The two coefficient frames
used here are the rational frames of \(M_6\) at the source
identity component and target nonidentity component, away from
their horizontal section divisors. Thus the order is three.

The line \(M_6\) has degree zero on each I2 component, since
\(6G\) and \(O\) both meet the identity component. The map covers
the component exchange. Its Hom divisor has zero
intersection with both components; the kernel of
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\)
is generated integrally by the whole fibre. Equation \eqref{iv:eq:K99:E68-3}
therefore gives precisely \(3F_0\) there.

\par\medskip\noindent\emph{Cancellation of every other finite Miller base factor.}\phantomsection\label{iv:proof:K99:E69}

Use the rational function \(f_6=f_3^2f_{2,3G}\).
At a finite irreducible fibre \(F_c,\ c\ne0\), the translation \(T\) preserves its generic point and its component
DVR. For a smooth fibre this is its group translation; for I1 it
is the Tate map \(Z\mapsto P^{-1}Z\). Both fix the base
uniformizer \(t-c\). Write in that DVR
\[
 f_6=(t-c)^e u
\]
with its integer \(e\) and unit \(u\). Then
\begin{equation}\label{iv:eq:K99:E69-1}
\frac{f_6(Tp)}{f_6(p)}=\frac{u(Tp)}{u(p)}
\end{equation}
is a DVR unit. This explicitly cancels the same scalar and its
leading coefficient even at a fibre where \(y(3G)=0\) or
\(6G=O\).  The equality is the pullback of the
same function under the displayed base-preserving map.

Also neither \(U\) nor \(x-s\) vanishes identically on any
finite fibre \(c\ne0\): substituting \(U=0\) gives the
intersection equation \(x^2(x-s)=0\), not that entire fibre.
Thus \(f_2\) has order zero there. Equation \eqref{iv:eq:K99:E68-1} now proves
the absence of every other finite vertical factor of \(B_6\).

At IV* the line point \(6G\) meets the identity component, so
the Hom line again has zero degree on every component; its
vertical divisor is an integral whole-fibre multiple by the
primitive component-kernel calculation. The section \(G\) is disjoint from \(O\) and meets the
nonidentity components of \(I_2\) and \(IV^*\). The component
corrections in \cref{night:P3F.1,night:P3F.2} give
\(h(G)=2-1/2-4/3=1/6\). The Hom degree in
\cref{night:P3K.14} is therefore
\(ab\,h(G)=6\cdot1\cdot(1/6)=1\),
and pulling its map by \(T\) is the arrow from that
positive Hom line to the bundle-map convention of \eqref{iv:eq:K99:E68-1}.
Together with \eqref{iv:eq:K99:E68-3} and \eqref{iv:eq:K99:E69-1} this determines
\begin{equation}\label{iv:eq:K99:E69-2}
\operatorname{div}_{\rm vertical}(B_6)=3F_0-2F_\infty.
\end{equation}

Use \(q=t-t_{\rm selected}(s)\) literally. The explicit
selected-zero section determined by these rational frames is
\begin{equation}\label{iv:eq:K99:E69-3}
B_{\rm sel}=\frac{q}{t^3}\,B_6,
 \qquad \operatorname{div}_{\rm vertical}(B_{\rm sel})
             =F_{\rm selected}.
\end{equation}
It has central coefficient \(4q/t\) on \(s=0,\ t\ne0\).
Dividing \(B_6\) by \(t^2\) instead retains a generic I2 zero.
Equation \eqref{iv:eq:K99:E69-3} fixes the rational-frame section used throughout
the family. The line, root and annular maps below use this complete
function, including its source-parameter scalar.

The selected Tate unit \(P_{\rm sel}\) and its source unit
extend at \(s=0\) by \hyperref[iv:proof:K99:E64]{the selected-node map}. The following root and graph maps
carry them together with the central coefficient \eqref{iv:eq:K99:E69-3}.

\par\Needspace{10\baselineskip}\medskip\noindent\emph{The two Miller fibres and the complete central line.}\phantomsection\label{iv:proof:K99:E73}

The tangent at the third section has the following exact
coefficient. Define
\[
\Delta=8t^2+6st+s^2-s^3,\qquad
N=48t^3+48st^2+2s^2(7-4s)t+s^3(1-3s).
\]
Then \(y_3=t\Delta/s^3\), and
\[
\lambda_3=\frac{3x_3^2+2rx_3+t}{2y_3}
          =\frac{N}{2s\Delta}.
\]
In particular the full, unrescaled tangent factor is
\begin{equation}\label{iv:eq:K99:E73-1}
f_{2,3G}=
 \frac{2s\Delta\{2s\Delta(y-y_3)-N(x-x_3)\}}
 {4s^2\Delta^2(x+r+2x_3)-N^2}.
\end{equation}
The two polynomials satisfy
\begin{equation}\label{iv:eq:K99:E73-2}
\operatorname{disc}_t\Delta=4s^2(1+8s),\qquad
 \operatorname{Res}_t(\Delta,N)=-256s^9.
\end{equation}
Thus for every sufficiently small nonzero \(s\), the two distinct
\(\Delta\)-fibres each occur with coefficient one in the vertical
divisor of the function \(f_6=f_3^2f_{2,3G}\).
They are exactly the two ordinary fibres at which \(3G\) is
two-torsion and \(6G=O\). At such a fibre the denominator in
\eqref{iv:eq:K99:E73-1} is \(-N^2\), while its remaining numerator is
\(-N(x-x_3)\), both nonzero at the generic point. 

At a finite fibre with \(t\Delta\ne0\), \(3G\) is a finite
point with nonzero \(y_3\); the displayed tangent and vertical
functions specialize to a nonzero rational function. The same
holds for the chord formula in \hyperref[iv:proof:K99:E66]{the Miller functions}. The only remaining finite
vertical valuation is the one on the nonidentity component of
the generic \(I_2\). The component charts in \hyperref[iv:proof:K99:E68]{the suspension divisor} give
order three for \(f_6\) there and order zero on the identity
component. If \(C_{\rm old}\) denotes that component, this proves
on the finite-base surface the full equality
\begin{equation}\label{iv:eq:K99:E73-3}
\operatorname{div}(\Delta r_6)
       =D_6-6D_1-3C_{\rm old}.
\end{equation}
It gives a typed invertible Cartier map
\begin{equation}\label{iv:eq:K99:E73-4}
\Delta r_6:\ M_6\longrightarrow
             M_1^{\otimes6}\otimes\mathcal O(3C_{\rm old}).
\end{equation}
In the joint source family the coefficient of \(r_6\) has
parameter order minus one by \hyperref[iv:proof:K99:E66]{the Miller functions}. The precise annular map used
to extend \eqref{iv:eq:K99:E73-4} is therefore \(s\Delta r_6\), not \(r_6\) or
\(sr_6\). The two \(\Delta\)-fibres remain in that arrow. Their
scalar factors cancel literally between source and target in
\eqref{iv:eq:K99:E68-1} because the translation fixes \(s,t\).

For the row resolution of \hyperref[iv:proof:K99:E63]{the translation graph}, \(C_{\rm old}\) is the Cartier
surface \(T_0=0\). Its central divisor is \(C_1+C_2\), where
\[
 C_0:\ w=z+1,\qquad C_1:\ z=0,\qquad C_2:\ w=0
 \quad (s=0).
\]
The central parameter limit of the full annular map is
\begin{equation}\label{iv:eq:K99:E73-5}
s\Delta r_6\longrightarrow
                         -\,\frac{8t^3}{U^2}.
\end{equation}
On the finite central source the flex function has
\(\operatorname{div}U=3D_1+2C_1+C_2\).
Adding the target divisor in \eqref{iv:eq:K99:E73-4} to the divisor of \eqref{iv:eq:K99:E73-5}
therefore gives, coefficient by coefficient,
\begin{equation}\label{iv:eq:K99:E73-6}
\begin{aligned}
 \operatorname{div}(-8t^3/U^2)
       +6D_1+3(C_1+C_2)
 &=3F_0-C_1+C_2\\
 &=3C_0+2C_1+4C_2.                              
\end{aligned}
\end{equation}
This is an equality of Cartier frames. At infinity put
\(\Sigma=1/t\), with inverse \(t=\Sigma^{-1}\). On the overlap with
\hyperref[iv:proof:K99:E77]{the annular chart}, its coordinate map is
\(\Sigma=q_\infty\), with inverse \(q_\infty=\Sigma\).
The completion uses \hyperref[iv:proof:K99:E70]{the root Cartier map}:
the source and root equations \(v_0\) and \(v_0-\Upsilon(s,\Sigma)\)
coincide at \(s=0\).
The cap component correction is therefore zero. The whole-fibre coefficient can also be read from the section intersections:
\(\tau(6G)=2s\Delta/N+O(\Delta^2)\) at each of the two
\(\Delta\)-fibres. Both intersections with \(O\) are simple;
there are no others, since the resolved \(I_2\) value and the
infinity value \(-s\) are nonzero. Thus \(M_6\cdot O=2-(-1)=3\).
This degree is carried by the above Cartier gluing and agrees
with the coefficient three in \eqref{iv:eq:K99:E73-6}.

Consequently the completed central line in these exact frames is
\begin{equation}\label{iv:eq:K99:E73-7}
M_6|_{s=0}=\mathcal O(3F_0-C_1+C_2),\qquad
 (M_6|_{s=0})^2=-6.
\end{equation}
The component degrees are \((0,3,-3)\). Translation \(T=-G\)
carries \(C_0\) to \(C_2\), \(C_1\) to \(C_0\), and the
flopped \(C_2\) to \(C_1\). With the ordered coefficients
\((3,2,4)\), the pullback target coefficients are \((4,3,2)\).
The central coefficient \(4q/t\) in \eqref{iv:eq:K99:E69-3} therefore
has Hom divisor
\begin{equation}\label{iv:eq:K99:E73-8}
F_{\rm selected}-F_0+
  \bigl((4,3,2)-(3,2,4)\bigr)
       =F_{\rm selected}-3C_2.
\end{equation}
In particular its pole is located on the compact curve
which is resolved in the next chart comparison.

\par\medskip\noindent\emph{The marked global source rescaling.}\phantomsection\label{iv:proof:K99:E72}

The parent\textquotesingle s exact global marked-node coordinates use
\[
D=w^2-3,\quad \rho=w^2/D,\quad r=(3-2w^2)/D^2,\quad
X=D^2x,\ Y=D^3y,\ T=D^3t .
\]
The source is
\[
Y^2=X^3+(3-2w^2)X^2+DTX+T^2,\quad G=(0,T),\quad
T_{\rm selected}=w^2-1.
\]
Here write
\(S=(w^2-1)(w^2+3)/4=D^2s\).
The exact common local equations are
\[
U=Y-T-DX/2,\quad V=Y+T+DX/2,\quad UV=X^2(X-S).
\]
In \(U=Xz,\ V=Xw_{\rm loc}\), the inverse source translation is
\[
(z,w_{\rm loc})\mapsto
(-w_{\rm loc},S/w_{\rm loc}+z-w_{\rm loc}+D).
\]
\hyperref[iv:proof:K99:E68]{The suspension divisor} calculation has the general coefficient
\[
 \frac{B_6}{T^3}\ \longrightarrow\
 \frac{8((D^2-S)w_{\rm loc}-DS)}{S^3}
\]
at the generic I2 component. At \(D=0,S=3\) this is
\(-8w_{\rm loc}/9\), nonzero at its generic point.

The full Miller maps scale
\(f_{2,\rm old}=D^{-1}f_{2,\rm new}\) and
\(f_{6,\rm old}=D^{-5}f_{6,\rm new}\). Thus
\(B_{6,\rm old}=D^{-6}B_{6,\rm new}\), whereas
\(q_{\rm old}/t_{\rm old}^3=D^6q_{\rm new}/T^3\).
Their product cancels these precise powers:
\[
 B_{\rm sel,old}=q_{\rm new}B_{6,\rm new}/T^3 .
\]
On \(D\ne0\) the inverse source coordinate map is
\((x,y,t)=(D^{-2}X,D^{-3}Y,D^{-3}T)\).
The two factors in the displayed product therefore transport the
full selected section through this coordinate change. Their product
extends on the displayed rescaled model at \(D=0\).

\Needspace{12\baselineskip}
\item \emph{Quadratic root, annular comparison and parameter torus.}\label{iv:proof:K99:part-root}

\par\medskip\noindent\emph{Quadratic root source map.}\phantomsection\label{iv:proof:K99:E67}

At infinity use
\[
 \Sigma=1/t,\quad X=\Sigma^2x,\quad Y=\Sigma^3y,
 \qquad Y^2=X^3+r\Sigma^2X^2+\Sigma^3X+\Sigma^4.
\]
The inverse on the punctured chart is
\(t=\Sigma^{-1},x=\Sigma^{-2}X,y=\Sigma^{-3}Y\).
The quadratic root map
\(\Sigma=z^2,X=z^2X',Y=z^3Y'\) gives
\[
 Y'^2=X'^3+z^2(rX'^2+X'+1),\qquad G'=(0,z).
\]
Its deck map is \(D(z,X',Y')=(-z,X',-Y')\), with \(D^2=1\).
The resolved central fibre is IV. The section \(3G'\) belongs
to the identity formal group. Division by two there gives the
unique section \(S\) with \(2S=-3G'\). Put \(R=2G'+S\);
then \(2R=G'\), and uniqueness makes \(R\) deck invariant.
Consequently
\[
 A_0=t_{-R}D,\qquad A_0^{-1}=Dt_R,\qquad A_0^2=t_{-G'}.
\]
This is the source norm for \(m=2,n=1\). The line norm and the
annular maps are constructed in the following paragraphs.

\par\medskip\noindent\emph{The full quadratic root Cartier correspondence.}\phantomsection\label{iv:proof:K99:E70}

Put \(a(X')=(1+X'+rX'^2)^{1/2}\), taking its branch equal to one
at \(X'=0\). On the root equation introduce
\[
u=Y'+za(X'),\qquad v=Y'-za(X').
\]
Then \(uv=X'^3\), and \(z=(u-v)/(2a(X'))\). The three ordinary
minimal-resolution charts of this A2 equation are
\[
\begin{array}{c|ccc}
 &X'&u&v\\ \hline
C_{\rm mid}&ab&a^2b&ab^2\\
C_u&ab&a&a^2b^3\\
C_v&ab&a^2b^3&a .
\end{array}
\]
For example \(a_{\rm mid}=b_u^{-1}\) and
\(b_{\rm mid}=a_u b_u^2\) on their common open chart.
These maps carry \(z\) by the displayed inverse formula, and are
uniform in the source parameter. The deck is \((a,b)\mapsto(-a,-b)\)
in each of these charts. In the middle chart its fibre is
\(ab(a-b)=0\), up to the extending unit \(2a(ab)\).

There are exactly four deck fixed points on this resolved IV
fibre: the common triple point, the two outer-chart origins, and
the zero section O on the remaining component. Each has derivative
\((-1,-1)\). Blow up those four points and call the map
\(\beta\). On the exceptional curves the lifted deck is the identity
and its normal derivative is minus one; its quotient \(\pi\) is
smooth. The three old fibre components had square minus two and
each passes through the triple point and its own other fixed point.
Their strict transforms have square minus four before the degree-two
quotient and square minus two afterward. The four exceptional images
also have square minus two. The quotient fibre has three old
components of multiplicity two, triple exceptional of multiplicity
three, and three outer exceptionals of multiplicity one. These multiplicities are the orders in the pullback of \(\Sigma=z^2\).

The invariant generic-fibre coordinate map
\[
\Sigma=z^2,\quad X=z^2X',\quad Y=z^3Y'
\]
is the original IV* Weierstrass equation. The just constructed smooth
quotient resolves it; every exceptional curve displayed has square
minus two. Its resulting birational map to the minimal
regular source is the unique relatively minimal resolution map over
that Weierstrass surface. Thus \(\pi\), together with this map, is
the source morphism used here.

Let \(w'=-X'/Y'\) at O. The exact formula for the section \(3G'\) is
\[
 w'(3G')=
 -\frac{2sz(2+sz^2)}
 {8+6sz^2+(s^2-s^3)z^4}.
\]
In particular it is in the identity formal group jointly in \((s,z)\).
Applying its formal doubling gives
\[
 w'(6G')=z\Upsilon(s,z^2),\qquad \Upsilon(s,0)=-s .
\]
The oddness follows also from the displayed deck, which preserves
the marked relative section. In the blowup chart \(w'=zv_0\),
the two section equations are
\[
 w'=zv_0,\qquad w'-w'(6G')=z(v_0-\Upsilon(s,\Sigma)).
\]
Both acquire exactly the same exceptional factor. The point-line
frame therefore pulls back by the equality
\begin{equation}\label{iv:eq:K99:E70-1}
\frac{w'}{w'-w'(6G')}=
 \frac{v_0}{v_0-\Upsilon(s,\Sigma)}.
\end{equation}
At the other three blowup centres both section divisors are absent.
Consequently, on the full common surface,
\begin{equation}\label{iv:eq:K99:E70-2}
\beta^*\mathcal O(6G'-O)
       =\pi^*\mathcal O(6G-O)
\end{equation}
with its specified coefficient arrow \eqref{iv:eq:K99:E70-1}. This equality includes
all exceptional curves and remains valid at \(s=0\); the sections
coincide there but their two divisor pullbacks still have the same
exceptional coefficient.

\par\medskip\noindent\emph{The line lift and its exact norm on that root.}\phantomsection\label{iv:proof:K99:E71}

Under the root coordinate scaling, a tangent or chord line
has weight \(z^{-3}\) and a vertical line has weight \(z^{-2}\).
The factors therefore satisfy
\[
 f_{2,\mathrm{old}}=z^{-1}f_2',\qquad
 f_{3,\mathrm{old}}=z^{-2}f_3',\qquad
 f_{6,\mathrm{old}}=z^{-5}f_6'.
\]
The same base factor appears at the source and target of the last
factor, so \eqref{iv:eq:K99:E68-1} gives
\begin{equation}\label{iv:eq:K99:E71-1}
B_{6,\mathrm{old}}=z^{-6}B_6',\qquad
 B_{\rm sel}'=h\,z^{-2}B_6',
 \qquad h=1-t_{\rm selected}(s)z^2.
\end{equation}
This retains the complete selected-height unit \(h\).
The Cartier map \eqref{iv:eq:K99:E70-2} pulls the generic source Hom divisor to
the root line. Equation \eqref{iv:eq:K99:E69-2} and \(\Sigma=z^2\) then give
order two for \(B_6'\) on every reduced-IV component, so the
coefficient \(z^{-2}B_6'\) is an invertible line map there.
On \(s=0,z\ne0\), \eqref{iv:eq:K99:E68-2} and the exact weights in \eqref{iv:eq:K99:E71-1} give
\begin{equation}\label{iv:eq:K99:E71-2}
B_6'=4z^2,\qquad B_{\rm sel}'=4h.
\end{equation}

These are statements about the line frames of \eqref{iv:eq:K99:E70-1}.
They extend jointly over \(s=z=0\): in any local Hom-line frame
the rational map and its inverse have order zero at every
codimension-one prime. Horizontal divisors cancel by the typed
generic-fibre comparison, the \(z=0\) component orders were just
computed, and the \(s=0\) order is zero by \eqref{iv:eq:K99:E71-2}. The root total
space is smooth in the explicit uniform charts above. Its local
normal ring is the intersection of these height-one DVRs, which
extends both the map and its inverse. This extends both directions of the root line map on the bidisc.

The source half-translation is also literal. Let \(S\) be the
unique formal section satisfying \(2S=-3G'\), and put \(R=2G'+S\).
The formal inverse of multiplication by two is analytic over the
displayed bidisc, since its linear coefficient is two. Then
\(2R=G'\), and \(D(R)=R\) by this uniqueness and the invariance of
the section \(G'\). The source map
\[
 A_{\rm src}=t_{-R}D
\]
has square \(t_{-G'}\).

For the line square use the extending lift \(F\) of
\(t_{-R}\) on \(N_6=\mathcal O(6G'-O)\). It is constructed by the
chord/vertical ratio for \((6G',R)\), followed by the integral whole-fibre divisor map. The vertical divisor is a
whole fibre because \(N_6\) has zero degree on every root component;
the formal/Cartier chart \eqref{iv:eq:K99:E70-1} fixes its local frame.
As in the explicit finite-character norm construction of \cref{night:P3F.44},
this yields an invertible lift on the bidisc, with its base scalar retained.

Here the character can be read without dropping it. The line \(N_6\)
on the reduced IV fibre is trivial because both point divisors
restrict to O. At the O chart \eqref{iv:eq:K99:E70-1} its deck weight is one, and
it is one in the other three trivial divisor charts. Thus
\[
 DFD^{-1}=c(s,z)F,\quad
 c(s,-z)c(s,z)=1,\quad c(s,0)=1.
\]
Put \(\gamma=\log c\), with zero value at \(z=0\), and replace \(F\) by \(F_1=e^{\gamma/2}F\). The displayed map has
\(D F_1D^{-1}=F_1\), since
\(e^{\gamma(s,-z)/2}c/e^{\gamma(s,z)/2}=1\).
The ratio
\[
 a(s,z)=F_1^2/B_{\rm sel}'
\]
is an invertible base function, invariant under \(D\). Its analytic square root on the bidisc rescales \(F_1\) to
\(F_2=a^{-1/2}F_1\), giving exactly
\begin{equation}\label{iv:eq:K99:E71-3}
A_0=F_2D,\qquad A_0^2=B_{\rm sel}',\qquad
 [A_0,B_{\rm sel}']=1.
\end{equation}
The permitted finite line character multiplies \(A_0\) by
\((-1)^d\) and remains in the boundary marking. Its square is
one, so \eqref{iv:eq:K99:E71-3} is unchanged. For the scalar root \(\lambda=r_{\rm sc}^2\), put
\(A=(-1)^d r_{\rm sc}F_2D\) and \(B=r_{\rm sc}^2B_{\rm sel}'\).
Their inverses are \(A^{-1}=(-1)^d r_{\rm sc}^{-1}DF_2^{-1}\)
and \(B^{-1}=r_{\rm sc}^{-2}(B_{\rm sel}')^{-1}\).
The inverse source translations and reciprocal Cartier coefficients
give the displayed inverses of \(F_2\) and \(B_{\rm sel}'\).

This constructs the quadratic cap on the source-parameter disc.
The next annular map carries its full Cartier coefficient, selected
unit and finite character to the prescribed reference cochain.

\par\medskip\noindent\emph{The reference-relative quadratic-cap annular square.}\phantomsection\label{iv:proof:K99:E77}

The source parameter in this section is \(s\); the cap base is
\(q_\infty=1/t_{\rm base}\). Choose a fixed annulus in
\(q_\infty\) on which every source fibre is smooth, uniformly
for \(s\) in its small disc. The cap data of \hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E71]{the line norm} extend
on that full disc. In particular the point-line map
\(I_z\) in \hyperref[iv:proof:K99:E70]{the root Cartier map} is available on each root sheet, with
\(I_{-z}=D I_z\), and the extending line translation \(F_2\)
satisfies \(F_2^2=B'_{\rm sel}\) and commutes with \(D\).
Fix the scalar root \(r_{\rm sc}\), \(\lambda=r_{\rm sc}^2\),
and the prescribed character \((-1)^d\). The cap action is
\begin{equation}\label{iv:eq:K99:E77-1}
A=(-1)^d r_{\rm sc}F_2D,\qquad
 B=\lambda B'_{\rm sel},\qquad A^2=B.
\end{equation}
These are the maps from \hyperref[iv:proof:K99:E71]{the line norm}; the full \(h\), Miller
factors and point-line frames remain in them.

Cover the annulus by two angular sectors and write
\[
 \ell_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},
 \quad z_\alpha=e^{\pi i\ell_\alpha},\quad
 c=\frac{\log r_{\rm sc}}{2\pi i}+\frac d2 .
\]
Use the Lie cover of the rigidified degree-zero line
extension on these smooth elliptic fibres. Its physical
scalar period is denoted by \(\delta\). Let
\(f_\alpha=\operatorname{Log}_\alpha F_2\) and
\(b_\alpha=\operatorname{Log}_\alpha B\). These logarithms
are logarithms of the full lifted source translations;
their scalar coordinates are those of the displayed line morphisms.

On an overlap write
\[
 \ell_\beta=\ell_\alpha+k_{\alpha\beta},\qquad
 f_\beta=D_*^{k_{\alpha\beta}}f_\alpha+
                                      \Pi_{\alpha\beta}.
\]
The period vector \(\Pi_{\alpha\beta}\), suspension
integer \(j_{\alpha\beta}\), and full period vector
\(\Lambda_{\alpha\beta}\) have the integer coefficients of
the prescribed reference annular map at \(s=s_*\). Their
period functions vary holomorphically with \(s\). Define
\begin{equation}\label{iv:eq:K99:E77-2}
\begin{aligned}
 \Phi_\alpha&=
 \operatorname{Exp}\bigl(\ell_\alpha f_\alpha+
                \ell_\alpha c\delta+h_\alpha\bigr)I_{z_\alpha},\\
 h_\beta-D_*^{k_{\alpha\beta}}h_\alpha
   &=-\ell_\alpha\Pi_{\alpha\beta}
         +j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}.
\end{aligned}
\end{equation}
The reference logarithms satisfy this equation at \(s_*\).
It includes both components of the angular overlap, the
finite character, every elliptic period and the complete
suspension deck of that reference.

For an explicit solution, identify the Lie bundles by
\(I_z\) on the ordinary annulus and take a holomorphic
frame there. Extend the reference vectors in that frame.
Subtract their differences from the right-hand side of
\eqref{iv:eq:K99:E77-2} to obtain the holomorphic additive cocycle
\(E_{\alpha\beta}\), zero at \(s_*\). With a fixed sector
partition \(\chi_\beta\), put
\begin{equation}\label{iv:eq:K99:E77-3}
k_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},
 \qquad \omega=\bar\partial k_\alpha,\qquad
 v(q_\infty,s)=\frac1\pi\int
                  \frac{\omega(w,s)}{q_\infty-w}\,dA(w).
\end{equation}
A cutoff on a slightly larger annulus makes this integral available. On the smaller fixed annulus
\(\bar\partial v=\omega\).
Adding \(k_\alpha-v\) to the extended reference logarithm
solves \eqref{iv:eq:K99:E77-2}, is holomorphic in \(s\), and is zero at the
reference parameter. Finite averaging acts on these vector
corrections only; it leaves the specified integral periods
and finite character in place.

Subtracting \(k_{\alpha\beta}\) times the target-sheet cap
logarithm from the two arguments in \eqref{iv:eq:K99:E77-2} leaves precisely
\(j_{\alpha\beta}b_\beta+\Lambda_{\alpha\beta}\).
Exponentiation gives the exact, directed squares
\begin{equation}\label{iv:eq:K99:E77-4}
\Phi_\beta=A^{k_{\alpha\beta}}
                      B^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \Phi_\alpha B=B\Phi_\alpha .
\end{equation}
Writing \(L_\alpha=\ell_\alpha f_\alpha+
\ell_\alpha c\delta+h_\alpha\), the inverse is
\[
 \Phi_\alpha^{-1}=I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
 =\operatorname{Exp}(-(I_{z_\alpha})_*^{-1}L_\alpha)
     I_{z_\alpha}^{-1}.
\]
Both compositions are identities by the inverse translation in the
same Lie cover and the inverse Cartier map \eqref{iv:eq:K99:E70-1}. This constructs the whole reference-relative
ordinary/root overlap over the source-parameter disc.
The cap charts in \hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E71]{the line norm} extend across the centre, and \eqref{iv:eq:K99:E77-4} is their annular overlap.
Every function of \(s\) here is defined on its disc, so this
part of the source-parameter closing is the identity.

The finite strip uses the graph endpoints from \hyperref[iv:proof:K99:E74]{the two flop endpoint charts} and \hyperref[iv:proof:K99:E76]{the finite charged faces},
the annular square \eqref{iv:eq:K99:E77-4}, and the selected-node point-line and
fan charts in \hyperref[iv:proof:K99:E64]{the selected-node map}. The next parts construct their chronological
identifications and the complete compact boundary.

\par\medskip\noindent\emph{The full marked scalar square on an admissible parameter torus.}\phantomsection\label{iv:proof:K99:E87}

Fix a small positive \(\epsilon\) and put
\(r_{\rm base}=r_0\epsilon^2\), with the constant
\(r_0\) of \eqref{iv:eq:K99:E82-3}. On
\begin{equation}\label{iv:eq:K99:E87-1}
s=\epsilon e^{2\pi i\theta},\qquad
 r_{\rm sc}=r_{\rm base}e^{2\pi i\rho},
 \qquad (\theta,\rho)\in\mathbb R^2/\mathbb Z^2,
\end{equation}
the modulus of \(\lambda=r_{\rm sc}^2\) is exactly the
modulus used in \eqref{iv:eq:K99:E82-3}. Its strict logarithmic period
inequality holds uniformly. The ordinary outside, the
selected fan charts, and the quadratic cap are the charts already in \hyperref[iv:proof:K99:E64]{the selected-node map} and \hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E77]{the reference annular map}. Their coefficients
are bounded on this parameter torus. They give the compact
punctured family there with the same physical circle.

Here is the reference-cochain verification needed for its
scalar closing. The primitive cap generator is
\(H=A\), with \(H^2=B\). Choose a \(\delta\)-invariant
Hermitian norm for which \(H\) is uniformly strictly
contracting. Let \(\chi\) be zero for small norm and one
for large norm, and fix a point \(x_0\) in the punctured
root line. The locally finite difference sum
\begin{equation}\label{iv:eq:K99:E87-2}
\upsilon(x)=-\sum_{k\in\mathbb Z}
 \{\chi(\|H^kx\|)-\chi(\|H^kx_0\|)\}
\end{equation}
satisfies \(\upsilon(Hx)=\upsilon(x)+1\). Local finiteness
follows from the uniform contraction at the two ends of
the sum. Thus \(d\upsilon\) defines the integral cap
evaluation sending \([A]\) to one. It evaluates to zero
on the physical circle and every lifted source
cycle, because each is a closed loop in the cover on
which \(\upsilon\) is a single-valued real function.

Use \(\alpha_\infty=\arg q_\infty/(2\pi)\), and carry
\(\gamma_{\rm out}=-[B]\). The root cut defining the norm coordinates \eqref{iv:eq:char:K28.3},
carried by the point-line arrow \eqref{iv:eq:K99:E70-1} and norm \eqref{iv:eq:K99:E71-3}, is
\((z,u_{\rm out})\mapsto(-z,u_{\rm out}-1)\).
Its ordinary boundary coordinate is
\(u_{\rm out}=2\gamma_{\rm out}-\alpha_\infty\).
The cap evaluation, in the full ordered boundary basis,
is therefore
\begin{equation}\label{iv:eq:K99:E87-3}
\begin{array}{c|ccccc}
       &\alpha_\infty&a&b&\gamma_{\rm out}&\delta\\ \hline
 \operatorname{ev}&1&0&0&-2&0 .
 \end{array}
\end{equation}
The physical character is in the last column.
Write \(\mu_{\rm norm}=2\alpha_\infty+\gamma_{\rm out}+\Lambda\)
for the norm meridian, with its source and physical period vector
\(\Lambda\). Its lift has the deck word \(A^2B^{-1}\), together
with those periods. The relation \(A^2=B\) and the zero evaluation
of the source and physical periods give
\(\operatorname{ev}(\mu_{\rm norm})=0\).
The positive ordinary base loop \(\alpha_\infty\) has evaluation one.
These are the two boundary classes used below; their source and physical
period coordinates are carried by the same root cut.

In \hyperref[iv:proof:K99:E77]{the reference annular map}, let \(\nu\) be the integer total of the suspension
cocycle \(j_{\alpha\beta}\) around this ordinary annulus.
The positive ordinary base loop \(\alpha_\infty\), lifted
using the reference annular map, has deck word \(AB^\nu\)
together with the source and physical periods in \eqref{iv:eq:K99:E77-2}. Its inverse
has word \(B^{-\nu}A^{-1}\) and the transported inverse periods.
The evaluation is \(1+2\nu\), while \eqref{iv:eq:K99:E87-3} gives one on
\(\alpha_\infty\). Therefore \(\nu=0\). On the two angular sectors choose integers \(J_\alpha\) with
\(J_\beta-J_\alpha=j_{\alpha\beta}\): take zero on the
first sector and the value of \(j\) on one overlap on
the second; the other overlap agrees because \(\nu=0\).
The reference root and suspension are the full maps
\((-1)^d r_{\rm base}F_2D\) and \(r_{\rm base}^2B'_{\rm sel}\), with
\[
 \bigl((-1)^d r_{\rm base}F_2D\bigr)^2
       =r_{\rm base}^2B'_{\rm sel}.
\]
Their inverses retain the order of the source and line arrows:
\[
 \begin{aligned}
 \bigl((-1)^d r_{\rm base}F_2D\bigr)^{-1}
     &=(-1)^d r_{\rm base}^{-1}DF_2^{-1},\\
 \bigl(r_{\rm base}^2B'_{\rm sel}\bigr)^{-1}
     &=r_{\rm base}^{-2}(B'_{\rm sel})^{-1}.
 \end{aligned}
\]
The representative change
\begin{equation}\label{iv:eq:K99:E87-4}
\widetilde\Phi_{0,\alpha}
       =\bigl(r_{\rm base}^2B'_{\rm sel}\bigr)^{-J_\alpha}
          \Phi_{0,\alpha}
\end{equation}
is a target deck, with inverse
\(\bigl(r_{\rm base}^2B'_{\rm sel}\bigr)^{J_\alpha}\).
It leaves the quotient map unchanged and retains its integer cochain
and the complete reference scalar \(r_{\rm base}^2\).

On the cut \(\rho\)-plane set
\[
 \begin{aligned}
 A_\rho&=(-1)^d r_{\rm base}e^{2\pi i\rho}F_2D,\\
 B_\rho&=r_{\rm base}^2e^{4\pi i\rho}B'_{\rm sel}.
 \end{aligned}
\]
Restore every reference deck by the explicit formula
\begin{equation}\label{iv:eq:K99:E87-5}
\Phi_{\rho,\alpha}
 =e^{2\pi i\rho\ell_\alpha}
       B_\rho^{J_\alpha}\widetilde\Phi_{0,\alpha}.
\end{equation}
The scalar acts in the physical line. The full source
and line logarithms, finite character, and period vectors
of \hyperref[iv:proof:K99:E77]{the reference annular map} remain in \(\widetilde\Phi_0\). Direct substitution
on the two overlaps gives
\begin{equation}\label{iv:eq:K99:E87-6}
\Phi_{\rho,\beta}
  =A_\rho^{k_{\alpha\beta}}
       B_\rho^{j_{\alpha\beta}}\Phi_{\rho,\alpha},
 \qquad
 \Phi_{\rho+1,\alpha}=q_\infty\Phi_{\rho,\alpha}.
\end{equation}
The second equality uses the equality
\(B_{\rho+1}=B_\rho\), including the restored integer
sector powers. This also proves the scalar dependence
claimed in \hyperref[iv:proof:K99:E82]{the period bounds} with the complete reference cochain.

For an integer \(j\), the forward initial-to-endpoint
parameter arrows and their inverse closings are
\begin{equation}\label{iv:eq:K99:E87-7}
D_{\rm ord}^{(j)}=q^j,\quad D_{\rm cap}^{(j)}=h^j,
 \qquad
 C_{\rm ord}^{(j)}=q^{-j},\quad C_{\rm cap}^{(j)}=h^{-j}.
\end{equation}
Their two typed squares are
\begin{equation}\label{iv:eq:K99:E87-8}
\Phi_{\rho+j}D_{\rm ord}^{(j)}
     =D_{\rm cap}^{(j)}\Phi_\rho,\qquad
 \Phi_\rho C_{\rm ord}^{(j)}
     =C_{\rm cap}^{(j)}\Phi_{\rho+j}.
\end{equation}
They are the identity \(q_\infty q=h\), with all full
functions retained. The cap unit \(h\) extends and
commutes with \(A_\rho\), including \((-1)^d\).

At the selected node the apparent zero of \(q^j\) is
carried by the period reindex
\begin{equation}\label{iv:eq:K99:E87-9}
D_{\rm ord}^{(j)}=B^jR_j,
 \quad R_j:(Z,V)\mapsto(P_{\rm sel}^jZ,
                          \lambda^{-j}\beta^{-j}V).
\end{equation}
Write \(a=P_{\rm sel}^j\), \(b=\lambda^{-j}\beta^{-j}\).
On the plus and minus selected-node charts its
maps are respectively
\begin{equation}\label{iv:eq:K99:E87-10}
(x_0,x_1,x_2)\mapsto((ab)^{-1}x_0,ax_1,bx_2),
 \quad
 (y_0,y_1,y_2)\mapsto(ab y_0,b^{-1}y_1,a^{-1}y_2).
\end{equation}
These preserve the height monomial and induce exactly
\((Z,V)\mapsto(aZ,bV)\). Both full units and their
derivatives are carried on every translated cone.
Replacing \(j\) by \(-j\) gives the inverse arrows.
Thus the square retains the source translation,
normal line, physical circle and both fan endpoints.

All source-parameter coefficients of the outside and
root maps are single-valued on the source disc, and
the reference integer cochain is constant there.
Consequently the \(\theta=0,1\) faces of \eqref{iv:eq:K99:E87-1} use the
identical maps. Their corner squares commute literally
with \eqref{iv:eq:K99:E87-7}--\eqref{iv:eq:K99:E87-10}. The coupled loop is \((1,2)\) on this
parameter torus; the fixed-scalar source loop
is \((1,0)\), and the two positive scalar-root loops
are \((0,2)\). In the cut parameter plane, linear
interpolation between the diagonal path from \((0,0)\)
to \((1,2)\) and its horizontal-then-vertical path is
endpoint fixed. Pulling back this family and its full
displayed arrows gives their marked bundle comparison.
A circle-averaged horizontal connection transports
the same physical line along that homotopy, and its
boundary endpoint map is \eqref{iv:eq:K99:E87-8}. This gives the marked loop composition used with the compact
relative filling in \hyperref[iv:proof:K99:E109]{the outer physical transfer}. The inverse transport is the same
horizontal flow along the reversed homotopy path.

\item \emph{Translation graphs and charged neighbourhoods.}\label{iv:proof:K99:part-graphs}

\par\medskip\noindent\emph{Both endpoint charts of the translation flop.}\phantomsection\label{iv:proof:K99:E74}

Use the source coordinates \((z,w,x)\) of \hyperref[iv:proof:K99:E63]{the translation graph}, with
\[
        s=x-zw,\qquad t=x(w-z-1)/2.
\]
The compact curve \(C_2\) is \(w=x=0\). In the other chart of
the first blowup put \(a=1/z\). Its normal coordinates
are
\begin{equation}\label{iv:eq:K99:E74-1}
w_\infty=zw,\qquad x_\infty=zx,\qquad
       s=a x_\infty-w_\infty.
\end{equation}
Indeed the \(U\)-chart of that blowup has
\(x=Ua\), \(V=Ua^2(Ua-s)\); hence
\(x_\infty=U\), \(w_\infty=Ua-s\). Equation \eqref{iv:eq:K99:E74-1}
is the full transition of \(\mathcal O(-1)\oplus\mathcal O(-1)\),
including both base functions \(s,t\).

The standard opposite ruling has finite chart
\[
       h=x/w,\qquad \alpha=w,\qquad \beta=zw.
\]
Its exact map into the target resolved source is
\begin{equation}\label{iv:eq:K99:E74-2}
\begin{aligned}
 z_{\rm new}&=-\alpha,\\
 w_{\rm new}&=h-\alpha+1,\\
 x_{\rm new}&=\alpha^2-\alpha-\beta,\\
 s&=h\alpha-\beta,\qquad
 t=h(\alpha^2-\alpha-\beta)/2.                  
\end{aligned}
\end{equation}
The inverse on this target chart is
\[
 \alpha=-z_{\rm new},\quad
 h=w_{\rm new}-z_{\rm new}-1,\quad
 \beta=h\alpha-s.
\]
Thus it is precisely translation by \(-G\), with the original
source parameter and elliptic-base coordinate retained.

To include \(h=\infty\), put
\[
       k=1/h,\qquad A=h\alpha,\qquad B=h\beta,
       \qquad D=1+k-k^2A.
\]
The target \(S_1=1\) source chart has coordinates
\((a,b,c)=(S_0,T_0,T_1)\), so that
\(x_{\rm new}=ab,z_{\rm new}=ac,V_{\rm new}=b\)
and \(s=ab-c\). The exact map and inverse are
\begin{equation}\label{iv:eq:K99:E74-3}
\begin{aligned}
 a&=k/D,& b&=D(-B-A+kA^2),& c&=-DA,\\
 E&=1-a-a^2c,&
 k&=a/E,& A&=-cE,& B&=(c+ac^2-b)E .
\end{aligned}
\end{equation}
Here \(D\) and \(E\) are units near the whole missing endpoint,
and \(DE=1\). Direct substitution proves that the two displayed
maps are inverse, preserve \(s,t\), and agree with \eqref{iv:eq:K99:E74-2}.
This chart carries the point at which \(G\) meets the target
component.

\par\medskip\noindent\emph{The full weight-minus-three line and associated-node arrow.}\phantomsection\label{iv:proof:K99:E75}

On the source finite chart a local frame of
\(M_1^{\otimes6}\otimes\mathcal O(3C_{\rm old})\)
is \(x^{-3}\). Near \(z=\infty\) it is
\((zx)^{-3}\), with the \(M_1\) divisor frames
carried on their overlaps. Its degree on \(C_2\) is minus
three. For a coefficient \(v\) in the original point-line
rational frame define
\begin{equation}\label{iv:eq:K99:E75-1}
\xi=(s\Delta r_6)(p)\,x^3v.
\end{equation}
Use the same typed definition at the target. With the scalar
\(\lambda\) retained, the suspension is
\[
 v'=\lambda\,\frac q{t^3}\,
       f_2(p)^6\,\frac{r_6(p)}{r_6(Tp)}\,v .
\]
The exact source formulas give
\(f_2=x/w\) and \(x_{\rm new}=2tw/x\). Therefore
\begin{equation}\label{iv:eq:K99:E75-2}
\xi'=8\lambda q\,w^{-3}\xi .
\end{equation}
These identities substitute the complete factors \(s,\Delta,t,x\) in \eqref{iv:eq:K99:E75-1}.
On the target endpoint chart \eqref{iv:eq:K99:E74-3} the section \(G\) has
equation \(a=0\). Its \(M_1^{\otimes6}\) frame is \(a^{-6}\);
together with the old-component frame \(b^{-3}\), its ratio
to \((ab)^{-3}\) is \(a^{-3}\). This is the exact positive
degree-three target line transition, including the unit
\(D\) relating \(a\) and \(k\).

There is a common Cox description of \eqref{iv:eq:K99:E75-2}. Write
\[
 u=(u_0,u_1),\quad t_{\rm Cox}=(t_0,t_1),\qquad
 (z,w,x)=(u_1/u_0,u_0t_0,u_0t_1),
\]
with auxiliary weights \(+1,+1,-1,-1\) and line coefficient
of weight minus three. The source chart is \(u_0=1\);
the target chart is \(t_0=1\). Passing between them uses
the auxiliary scalar \(w\) and sends the line coefficient
to \(w^{-3}\xi\). Thus the primitive map is the identity in the common Cox coordinates, from the source
ruling with line degree minus three to the target ruling
with line degree plus three. Its multiplying base factor
is exactly \(8\lambda q\), as in \eqref{iv:eq:K99:E75-2}.

For the corresponding associated node introduce \(\xi^\vee\)
with \(\xi\xi^\vee=q\), carrying the opposite auxiliary and
physical weights. The same chart arrow preserves that
equation and the physical line circle, with \(\xi^\vee\) multiplied by the reciprocal factor. The inverse line map multiplies by \(d^{-1}w^3\) and its reciprocal, where \(d=8\lambda q\). This supplies the
weight-three local model with its source parameters
and scalar. The following finite-face maps and compact period construction
carry this local equation into the relative filling.

\par\medskip\noindent\emph{The charged chart and its two finite norm faces.}\phantomsection\label{iv:proof:K99:E76}

At this collision the selected height
\(q=t-t_{\rm selected}(s)\) is a unit: \(q(0,0)=-1/54\).
Thus the last associated-line equation in \hyperref[iv:proof:K99:E75]{the charged line map} has both line
coordinates nonzero. 

In the common Cox coordinates of \hyperref[iv:proof:K99:E75]{the charged line map} the two original source
functions are the invariant polynomials
\begin{equation}\label{iv:eq:K99:E76-1}
s=u_0t_1-u_1t_0,\qquad
 2t_{\rm base}=t_1(u_0^2t_0-u_1-u_0).
\end{equation}
The source stable open set is \(u\ne0\); the target stable
open set is \(t_{\rm Cox}\ne0\). With the nonzero line
coefficient \(\xi\) of auxiliary weight minus three, set
\(\xi=1\). The required auxiliary scalar is a cube root of
\(\xi\); its three choices give precisely
\begin{equation}\label{iv:eq:K99:E76-2}
(\mathbb C^2_u\oplus\mathbb C^2_t)/\mu_3,\qquad
 \zeta\cdot(u,t)=(\zeta u,\zeta^{-1}t).
\end{equation}
Both stable open sets embed by this gauge map and their
union is the complement of the origin. All source functions
in \eqref{iv:eq:K99:E76-1} descend, including at either coordinate plane.

The physical line scalar \(\xi\mapsto d\xi\), in this chart,
is exactly
\begin{equation}\label{iv:eq:K99:E76-3}
(u,t)\longmapsto(d^{1/3}u,d^{-1/3}t)
                     \pmod{\mu_3}.
\end{equation}
Different cube roots give the same quotient map. The finite end has \(d=8\lambda q(s,t_{\rm base})\), retaining
its selected-height unit and scalar. \eqref{iv:eq:K99:E76-1} is invariant under
\eqref{iv:eq:K99:E76-3}, so the parameter and source-base functions are unchanged,
also for this nonconstant \(d\). The physical circle is \eqref{iv:eq:K99:E76-3} with \(d=e^{i\phi}\).

The source and target Fubini--Study norms, before setting
\(\xi=1\), are
\begin{equation}\label{iv:eq:K99:E76-4}
N_u=|\xi|\,\|u\|^3,\qquad
 N_t=|\xi|/\|t\|^3,\qquad
 R=\|u\|\,\|t\|,\qquad N_u=R^3N_t.
\end{equation}
Every displayed expression is invariant under the auxiliary action. For a radius \(\Gamma>0\), the full finite faces
\begin{equation}\label{iv:eq:K99:E76-5}
\begin{array}{ll}
 N_u=\Gamma^3,\ R\le \Gamma^2:
       &S^3_u(\Gamma)\times D^4_t(\Gamma)\,/\,\mu_3,\\
 N_t=\Gamma^{-3},\ R\le \Gamma^2:
       &D^4_u(\Gamma)\times S^3_t(\Gamma)\,/\,\mu_3
\end{array}
\end{equation}
are in the \(\xi=1\) gauge. On their common stable
portion the positive physical rescaling
\begin{equation}\label{iv:eq:K99:E76-6}
d=(R/\Gamma^2)^3
\end{equation}
carries the first norm equation to the second, preserving
both \eqref{iv:eq:K99:E76-1} functions. It is smooth and invertible for \(R>0\).
The two cores \(t=0\) and \(u=0\) are carried as boundary
faces; \eqref{iv:eq:K99:E76-6} is not extended through them. The \(8\lambda q\) factor is compared on that same free collar
by the explicit positive ratio of the two Hermitian norms;
its phase is carried by \eqref{iv:eq:K99:E76-3}.

For \(|8\lambda q|<1\), the forward real action in \eqref{iv:eq:K99:E76-3}
decreases \(\|u\|\) and increases \(\|t\|\).
It enters the product ball through the first face of \eqref{iv:eq:K99:E76-5}
and exits through the second. These are the chronological source and target faces used in the
global period strip below.

The two product faces form the boundary of the product ball.
Radial projection to the round sphere has inverse
\(p\mapsto \Gamma p/\max(\|p_u\|,\|p_t\|)\).
For a smooth corner rounding use the positive radial function of
\(\|u\|^{2m}+\|t\|^{2m}=\Gamma^{2m}\), with an integer
\(m\ge2\); its inverse from the unit sphere is
\[
 p\longmapsto
 \frac{\Gamma p}{(\|p_u\|^{2m}+\|p_t\|^{2m})^{1/(2m)}}.
\]
These maps commute with the finite and physical actions and
preserve the outward orientation. They give the charged link
\(S^7/\mu_3\). Its physical quotient is described without
changing its circle: conjugate the two \(t\) coordinates.
Then \eqref{iv:eq:K99:E76-3} is common multiplication by \(e^{i\phi/3}\)
on the four complex coordinates \((u,\bar t)\).
The two conjugations preserve real orientation, and the
physical associated line on the quotient is
\(\mathcal O_{\mathbb P^3}(-3)\): the explicit map sends a
charged point \(p=(u,\bar t)\) to \(p^{\otimes3}\) in the
cube of its tautological line. It is independent of the \(\mu_3\) representative and sends
the physical action to multiplication by \(e^{i\phi}\).
Conversely a unit vector of \(\ell^{\otimes3}\), for
\(\ell\in\mathbb P^3\), has three unit cube roots in \(\ell\),
which form one \(\mu_3\) orbit. This is the inverse of the
unit-circle bundle map. On this local, positively
oriented charged link its characteristic integrals are
\begin{equation}\label{iv:eq:K99:E76-7}
(x^3,p_1x)=(-27,-12).
\end{equation}
Here the Euler sequence gives \(p_1(T\mathbb P^3)=4H^2\)
and the physical representation gives \(x=-3H\).
The compact relative boundary uses this line convention and
the full chronological maps that follow.

\par\medskip\noindent\emph{The chronological graph-to-next-graph reset.}\phantomsection\label{iv:proof:K99:E79}

The target finite chart in \hyperref[iv:proof:K99:E74]{the two flop endpoint charts} is a source chart
for the next period. Its next common Cox representative is
\begin{equation}\label{iv:eq:K99:E79-1}
\begin{aligned}
 u_{\rm next}&=(1,-\alpha),\\
 t_{\rm next}&=(h-\alpha+1,\ \alpha^2-\alpha-\beta),\\
 \xi_{\rm next}&=\xi_{\rm target}.
\end{aligned}
\end{equation}
The equality for the line coefficient uses the same target
frame \((s\Delta r_6)x_{\rm new}^3\) in \eqref{iv:eq:K99:E75-1}.
At the missing projective endpoint the reset instead uses
the \(S_1=1\) chart \eqref{iv:eq:K99:E74-3} and its \(a^{-6}b^{-3}\)
frame. The coefficient on this chart includes the unit \(D\).

The centre of the next flop, in the first target chart, is
\begin{equation}\label{iv:eq:K99:E79-2}
h-\alpha+1=0,\qquad \alpha^2-\alpha-\beta=0.
\end{equation}
It lies on \(s=0\). Pulled through the first graph on its
common open set, it is the original component
\(C_0:\ w=z+1\). Its projective completion includes the
ordinary zero-section chart of the global source.
The third chronological centre is the remaining component
\(C_1\). The three-step strip thus passes successively through these
three component charts with their point-line frames. Its complete
cyclic scalar is computed in \hyperref[iv:proof:K99:E78]{the central norm wall}.

\par\medskip\noindent\emph{The complete central two-step core coefficient.}\phantomsection\label{iv:proof:K99:E80}

Put \(d=8\lambda q(0,0)\). Start on \(C_1\) with its
finite coordinate \(w\). The two regular translations
through \(C_0\) have the coordinates
\[
 (0,w)\longmapsto(-w,1-w)
            \longmapsto(w-1,0).
\]
On their common open set their full line coefficient is
\begin{equation}\label{iv:eq:K99:E80-1}
\xi_{\rm final}
       =\frac{d^2}{w^3(1-w)^3}\,\xi_{\rm initial}.
\end{equation}
The target \(C_1\) core of the first flop has coordinate
\(h=w-1\). Consequently the two-step outside map closes
its base to the original \(C_2\) by \(z_{\rm final}=h\),
with coefficient
\begin{equation}\label{iv:eq:K99:E80-2}
-\,\frac{d^2}{h^3(h+1)^3}.
\end{equation}
The two poles occur at the component-intersection
points. They remain in the next chronological charts.

At \(w=\infty\) the coefficient is computed in the endpoint frames as follows.
On \(C_1\), \hyperref[iv:proof:K99:E75]{the charged line map}\textquotesingle s \(a^{-6}b^{-3}\) frame gives
\(\xi_{1,\infty}=w^{-3}\xi_{1,\rm finite}\).
On \(C_2\), \eqref{iv:eq:K99:E74-1} gives
\(\xi_{2,\infty}=(w-1)^3\xi_{2,\rm finite}\).
Equation \eqref{iv:eq:K99:E80-1} becomes exactly
\begin{equation}\label{iv:eq:K99:E80-3}
\xi_{2,\infty}
                             =-d^2\xi_{1,\infty}.
\end{equation}
This includes the zero-section chart lying on the
intermediate component \(C_0\).

In the charged gauge \(\xi=1\), write the target core
vector as \(t=(t_0,t_1)\), with \(h=t_1/t_0\).
Its target ruling coefficient is \(t_0^{-3}\); the
source ruling coefficient at \(u=(u_0,u_1)\) is \(u_0^3\).
Substitution in \eqref{iv:eq:K99:E80-2} gives the exact lifted core map
\begin{equation}\label{iv:eq:K99:E80-4}
u=\kappa_d\,\frac{(t_0,t_1)}{t_1(t_0+t_1)},
              \qquad \kappa_d^3=-d^2.
\end{equation}
Changing the chosen cube root changes the representative
by the \(\mu_3\) action. The formula is equivariant
both for that action and for the physical circle in
\eqref{iv:eq:K99:E76-3}. Its two excluded hyperplanes are precisely the
two intersection poles of \eqref{iv:eq:K99:E80-2}. This gives the directed seam with its complete divisor.

\par\medskip\noindent\emph{The full two-step map before taking the central core.}\phantomsection\label{iv:proof:K99:EP-1}

Use the first opposite-ruling chart \((h,\alpha,\beta)\) of \eqref{iv:eq:K99:E74-2}.
Write
\begin{equation}\label{iv:eq:K99:EP-1}
e=h-\alpha+1,\qquad f=\alpha^2-\alpha-\beta,\qquad
 k=e(e-1)-f=h^2+h-2h\alpha+\beta .
\end{equation}
The first target is the resolved source chart
\begin{equation}\label{iv:eq:K99:EP-2}
(z_1,w_1,x_1)=(-\alpha,e,f),\qquad
 s=h\alpha-\beta=he-k,\qquad 2t_{\rm base}=hf .
\end{equation}
The full line coefficient \(\xi_1\) is the one in \hyperref[iv:proof:K99:E75]{the charged line map}:
it includes the \(s\Delta r_6\) and the local
\(M_1^{\otimes6}\otimes\mathcal O(3C_{\rm old})\) frame.
Each following suspension is translation by \(-G\), and keeps
both \(s\) and \(t_{\rm base}\). Therefore its factor
\(d=8\lambda q_{\rm sel}(s,t_{\rm base})\) is the same function
at both source points.

On the common open set the next two source and line maps are
\begin{equation}\label{iv:eq:K99:EP-3}
\begin{aligned}
 (z_2,w_2,x_2)&=(-e,-k/e,he),&
 \xi_2&=d\,e^{-3}\xi_1,\\
 (z_3,w_3,x_3)&=
 \left(k/e,-se/k-f/e,-fk/e^2\right),&
 \xi_3&=-d^2 k^{-3}\xi_1 .
 \end{aligned}
\end{equation}
These follow by substituting the \(-G\) formula
\[
 (z,w,x)\longmapsto
 \left(-w,\ s/w+z-w+1,\ 2t_{\rm base}w/x\right)
\]
with its line coefficient \(dw^{-3}\). The apparent final
division by \(x\) cancels in \eqref{iv:eq:K99:EP-3}, using \eqref{iv:eq:K99:EP-2}.
Direct substitution gives
\begin{equation}\label{iv:eq:K99:EP-4}
x_i-z_iw_i=s,\qquad
 x_i(w_i-z_i-1)=2t_{\rm base}\quad(i=1,2,3).
\end{equation}
At \(\alpha=\beta=0\), \(e=h+1\), \(k=h(h+1)\), so the
last line coefficient is precisely \hyperref[iv:proof:K99:E80]{the two-step core coefficient}\textquotesingle s
\(-d^2/[h^3(h+1)^3]\). Its two poles have thus been carried
inside the full threefold map.

\par\medskip\noindent\emph{The \(h=0\) endpoint.}\phantomsection\label{iv:proof:K99:EP-2}

Near \((h,\alpha,\beta)=(0,0,0)\), \(e\) is a unit. The first
map in \eqref{iv:eq:K99:EP-3} is a holomorphic coordinate map with determinant
\(-1\). Its inverse, with target coordinates \((z,w,x)\),
is
\begin{equation}\label{iv:eq:K99:EP-5}
e=-z,\qquad h=-x/z,\qquad
 \alpha=-x/z+z+1,\qquad
 \beta=h\alpha-(x-zw).
\end{equation}
All denominators are units on this neighbourhood. The line inverse
is \(\xi_1=e^3d^{-1}\xi_2\). Its full complex differential is
block triangular, with source determinant \(-1\), line diagonal
factor \(de^{-3}\), and the off-diagonal derivative
\begin{equation}\label{iv:eq:K99:EP-6}
d\log d-3\,d\log e .
\end{equation}
The preliminary arrow preserves the real eight-dimensional orientation induced by these complex coordinates and the physical line, with the full unit derivative \eqref{iv:eq:K99:EP-6}.

The remaining map is exactly the third primitive graph, centred
at \(w_2=x_2=0\), near \(z_2=-1\). Its full common Cox chart is
\begin{equation}\label{iv:eq:K99:EP-7}
u^{(3)}=(1,-e),\qquad
 t^{(3)}=(-k/e,he),\qquad \Xi^{(3)}=\xi_2 .
\end{equation}
The auxiliary weights are \((1,1,-1,-1,-3)\) on
\((u_0,u_1,t_0,t_1,\Xi)\). The common source functions are
\begin{equation}\label{iv:eq:K99:EP-8}
s=u_0t_1-u_1t_0,\qquad
 2t_{\rm base}=t_1(u_0^2t_0-u_1-u_0).
\end{equation}
In the opposite chart \(t_0=1\), put
\begin{equation}\label{iv:eq:K99:EP-9}
h_3=x_2/w_2,\qquad A_3=w_2,\qquad B_3=z_2w_2.
\end{equation}
The target resolved source map is literally
\begin{equation}\label{iv:eq:K99:EP-10}
(z_3,w_3,x_3)=(-A_3,h_3-A_3+1,A_3^2-A_3-B_3),
 \qquad \xi_3=dA_3^{-3}\xi_2 .
\end{equation}
The common-Cox line has weight minus three; the factor \(d\)
is applied after its chart change. Equations \eqref{iv:eq:K99:EP-7}--\eqref{iv:eq:K99:EP-10} give the continuation at this pole.

\par\medskip\noindent\emph{The \(h=-1\) endpoint and its linked next centre.}\phantomsection\label{iv:proof:K99:EP-3}

Near \((-1,0,0)\), use \eqref{iv:eq:K99:EP-2} as source coordinates. This map
has determinant \(-1\) everywhere, and its inverse is
\begin{equation}\label{iv:eq:K99:EP-11}
\alpha=-z_1,\qquad h=w_1-z_1-1,\qquad
 \beta=z_1^2+z_1-x_1 .
\end{equation}
The second primitive graph therefore has the exact common Cox
presentation
\begin{equation}\label{iv:eq:K99:EP-12}
u^{(2)}=(1,z_1),\qquad t^{(2)}=(e,f),\qquad
 \Xi^{(2)}=\xi_1 .
\end{equation}
In its opposite chart set \(h_2=f/e\), \(A_2=e\),
\(B_2=z_1e\). Its source/line image is
\begin{equation}\label{iv:eq:K99:EP-13}
(z_2,w_2,x_2)
   =(-A_2,h_2-A_2+1,A_2^2-A_2-B_2),\qquad
 \xi_2=dA_2^{-3}\xi_1 .
\end{equation}
Along its new core \(A_2=B_2=0\), the next centre
\(w_2=x_2=0\) is exactly \(h_2=-1\). In the full chart
its equations are
\begin{equation}\label{iv:eq:K99:EP-14}
h_2-A_2+1=0,\qquad A_2^2-A_2-B_2=0 .
\end{equation}
The source map \eqref{iv:eq:K99:EP-13} is invertible, with
\begin{equation}\label{iv:eq:K99:EP-15}
A_2=-z_2,\qquad h_2=w_2-z_2-1,\qquad
 B_2=A_2^2-A_2-x_2 .
\end{equation}
Hence the next graph is again the third graph with
common Cox coordinates \((1,z_2),(w_2,x_2)\) and coefficient
\(\xi_2\). On the overlap \(e\ne0\), \eqref{iv:eq:K99:EP-12}--\eqref{iv:eq:K99:EP-15} coincide
with \eqref{iv:eq:K99:EP-7}. The \(h_2=-1\) centre is the chronological
continuation of the same \(k/e=0\) equation.

\par\medskip\noindent\emph{The second projective chart and its line frame.}\phantomsection\label{iv:proof:K99:EP-4}

For either primitive graph write the opposite finite coordinates
as \((h_i,A_i,B_i)\). The complementary projective chart has
\begin{equation}\label{iv:eq:K99:EP-16}
k_i=h_i^{-1},\qquad A=h_iA_i,\qquad B=h_iB_i,\qquad
 D_i=1+k_i-k_i^2A .
\end{equation}
The target \(S_1=1\) chart, including its inverse, is
\begin{equation}\label{iv:eq:K99:EP-17}
\begin{aligned}
 a&=k_i/D_i,& b&=D_i(-B-A+k_iA^2),& c&=-D_iA,\\
 E_i&=1-a-a^2c,&
 k_i&=a/E_i,& A&=-cE_i,& B&=(c+ac^2-b)E_i .
 \end{aligned}
\end{equation}
Here \(D_iE_i=1\), and the maps preserve \eqref{iv:eq:K99:EP-8}.
They are the full \eqref{iv:eq:K99:E74-3} coordinate arrows, applied at the
specified chronological step.

The \(M_6\) endpoint frame is
\(a^{-6}b^{-3}\), while the target finite rational frame is
\((ab)^{-3}\). Consequently the \emph{coefficient} arrow is
\begin{equation}\label{iv:eq:K99:EP-18}
\xi_{\rm end}=a^3\xi_{\rm finite}
              =D_i^{-3}k_i^3\xi_{\rm finite}.
\end{equation}
On the common Cox \(t_1=1\) chart its coefficient is
\(\xi_{t_1}=k_i^3\xi_{\rm finite}\). Thus the full line map there is \(D_i^{-3}\xi_{t_1}\); the Cartier arrow includes \(D_i^{-3}\). The suspension
factor \(d\) is present in both projective charts. Equations
\eqref{iv:eq:K99:EP-16}--\eqref{iv:eq:K99:EP-18} supply the missing projective endpoint of
each finite graph, with the prescribed \(M_1\) divisor at \(G\).

\par\medskip\noindent\emph{Physical circle and finite faces.}\phantomsection\label{iv:proof:K99:EP-5}

Since \(q_{\rm sel}\) is a unit on this unselected collision
neighbourhood and \(\lambda\ne0\) is fixed, the full \(d\)
has an analytic logarithm on the chosen bidisc after its
constant value is fixed. The associated equation
\(\Xi\Xi^\vee=q_{\rm sel}\) is carried by the reciprocal
line factor, including every \(d\), \(e\), and \(D_i\)
appearing above.

In the \(\Xi=1\) gauge, a primitive graph is
\(\mathbb C^4/\mu_3\), with
\begin{equation}\label{iv:eq:K99:EP-19}
(u,t)\sim(\zeta_3u,\zeta_3^{-1}t),\qquad
 \delta_\phi(u,t)=(e^{i\phi/3}u,e^{-i\phi/3}t).
\end{equation}
The line multiplication by \(d\) is
\((u,t)\mapsto(d^{1/3}u,d^{-1/3}t)\) modulo the displayed
group. Both original source functions \eqref{iv:eq:K99:EP-8} remain fixed.
The branch change of \(d^{1/3}\) is exactly that finite
group action.

For each specified primitive chart,
\hyperref[iv:proof:K99:E76]{the finite charged faces} give the exact products
\((S^3_u\times D^4_t)/\mu_3\) and
\((D^4_u\times S^3_t)/\mu_3\), with common
\((S^3_u\times S^3_t)/\mu_3\). Their physical line is
the charge-three line carried by \eqref{iv:eq:K99:EP-18}--\eqref{iv:eq:K99:EP-19}.
The maps above identify the continuation of these faces
through the two finite poles. They carry both chronological
graph factors and their common centre. Their boundary orientations and period identifications are
carried into the compact strip in \hyperref[iv:proof:K99:E109]{the outer physical transfer}.

On the central core, the seam in \hyperref[iv:proof:K99:E80]{the two-step core coefficient} gives the exact
invariant norm relation
\begin{equation}\label{iv:eq:K99:EP-20}
\|u\|\|t\|=
 |\kappa_d|\,\frac{1+|h|^2}{|h(h+1)|},
 \qquad \kappa_d^3=-d^2 .
\end{equation}
The norm diverges at both finite poles. Their continuation is the source and line graph atlas \eqref{iv:eq:K99:EP-7}--\eqref{iv:eq:K99:EP-18}.

\par\medskip\noindent\emph{Both full faces in one common charged gauge.}\phantomsection\label{iv:proof:K99:EP-6}

Equation \eqref{iv:eq:K99:EP-20} compares the target and source coefficient gauges defined in \hyperref[iv:proof:K99:E80]{the two-step core coefficient}. For the two faces of a \emph{single}
common Cox ball, the first primitive suspension must also be
included. In its gauge \(\Xi=1\), the source coefficient is
\(u_0^3\), whereas the first target coefficient is
\(d\,t_0^{-3}\). Consequently the full outside map in that
same common gauge uses
\begin{equation}\label{iv:eq:K99:EP-21}
\kappa_{\rm full}^3=-d^3,\qquad
 \kappa_{\rm full}=-d .
\end{equation}
The function \(-d\) is the displayed root. The other two representatives are the already displayed
\(\mu_3\) action. Equivalently the first target charged
coordinates are \((d^{1/3}u,d^{-1/3}t)\); substitution in
\eqref{iv:eq:K99:EP-20} gives exactly \eqref{iv:eq:K99:EP-21}.

The map also has a full normal formula. On this common charged
chart set
\begin{equation}\label{iv:eq:K99:EP-22}
\begin{aligned}
 E&=t_1+t_0-u_0t_0^2,\\
 F&=u_0^2t_0-u_0-u_1,\\
 K&=t_1(t_1+t_0)-t_0^2(2u_0t_1-u_1t_0).
 \end{aligned}
\end{equation}
These are the functions \(et_0,f/t_0,kt_0^2\).
In particular
\begin{equation}\label{iv:eq:K99:EP-23}
K=t_1E-st_0^2,\qquad
 E^2-Et_0-K=t_0^3F,\qquad 2t_{\rm base}=t_1F .
\end{equation}
The entire three-period source and line map, expressed in the
initial charged coordinates, is
\begin{equation}\label{iv:eq:K99:EP-24}
\begin{aligned}
 u'_0&=-dt_0/K,&u'_1&=-d/E,\\
 t'_0&=(sE^2+t_0FK)/(dE),&
 t'_1&=FK^2/(dE^2).
 \end{aligned}
\end{equation}
Its two source functions \eqref{iv:eq:K99:EP-8} are unchanged.
For one step write \(\mathcal T(p,\xi)=(p-G,d\,w(p)^{-3}\xi)\).
Its inverse is
\[
 \mathcal T^{-1}(p',\xi')=
 (p'+G,d^{-1}w(p'+G)^3\xi').
\]
The source addition and its projective endpoint maps are given in \hyperref[iv:proof:K99:E63]{the translation graph} and
\hyperref[iv:proof:K99:E74]{the two flop endpoint charts}. Applying this inverse three times, followed by the inverse
\(\Xi=1\) gauge of \hyperref[iv:proof:K99:E83]{the canonical-form comparison}, gives the inverse of \eqref{iv:eq:K99:EP-24}. The choice
of cube root changes only the displayed \(\mu_3\) representative.
At \(E=0\) or \(K=0\) use the endpoint inverse charts \eqref{iv:eq:K99:EP-5},
\eqref{iv:eq:K99:EP-11}, \eqref{iv:eq:K99:EP-15} and \eqref{iv:eq:K99:EP-17} with their reciprocal line coefficients.
It is equivariant for the physical circle and the
existing finite quotient. Substituting \(u=0\) yields the
complete common-ball core arrow
\begin{equation}\label{iv:eq:K99:EP-25}
u'=-d\,\frac{(t_0,t_1)}{t_1(t_0+t_1)},\qquad t'=0 .
\end{equation}
At \(t_0=0\) with \(t_1\ne0\), \(E=t_1\), \(K=t_1^2\).
The map is regular there in the original source\textquotesingle s
complementary projective chart. Its coefficient is
\(-d^3 E^{-3}\), including the first-period \(d\) and the
full \(D_i=E/t_1\) of \eqref{iv:eq:K99:EP-18}.
The divisors \(E=0\) and \(K=0\), with their line poles, are continued by the chronological graph atlases \eqref{iv:eq:K99:EP-7}--\eqref{iv:eq:K99:EP-18}.

The common charged canonical four-form is the one computed
from the source residue in \hyperref[iv:proof:K99:E83]{the canonical-form comparison}. Each source translation
and logarithmic line map preserves that form. The derivative
of \(d(s,t_{\rm base})\) is carried: it is a source one-form
and wedges to zero with the complete source three-form.
Thus \eqref{iv:eq:K99:EP-24} carries the same canonical determinant and
physical-line lift as its three constituent maps.

Here is a full-face separation estimate with that typed map.
Fix a closed sufficiently small source bidisc on which
\(d\) is a unit, and write \(d_{\min}=\inf|d|>0\).
Choose \(\Gamma>0\) with
\begin{equation}\label{iv:eq:K99:EP-26}
\Gamma^2(\sqrt2+\Gamma^2)<d_{\min}.
\end{equation}
On the target face \(\|t\|=\Gamma,\ \|u\|\le \Gamma\),
\begin{equation}\label{iv:eq:K99:EP-27}
|E|\le \Gamma(\sqrt2+\Gamma^2),\qquad
 \|u'\|\ge |u'_1|
       \ge\frac{d_{\min}}{\Gamma(\sqrt2+\Gamma^2)}>\Gamma .
\end{equation}
The inequality is on the full common open set of \eqref{iv:eq:K99:EP-24},
including all normal variables. On the central core the
sharper minimum is
\(2|d|/(1+\sqrt2)\) for \(\|u'\|\|t\|\).

The ordinary cyclic norm wall lies outside this small ball, as follows. Indeed on the whole product ball
\(\|u\|,\|t\|\le \Gamma\), \eqref{iv:eq:K99:EP-8} gives
\begin{equation}\label{iv:eq:K99:EP-28}
|2t_{\rm base}|\le \sqrt2\,\Gamma^2+\Gamma^4<|d|.
\end{equation}
On the central wall described in \hyperref[iv:proof:K99:E78]{the central norm wall}, the equality is
\(|2t_{\rm base}|=|d|\), so that wall lies outside this
product ball. The compact finite-strip construction must
therefore carry the ordinary period region of \hyperref[iv:proof:K99:E81]{the Tate morphism} and \hyperref[iv:proof:K99:E82]{the period bounds}
as well as these paired local faces. Equations
\eqref{iv:eq:K99:EP-21}--\eqref{iv:eq:K99:EP-28} supply their full gauge, normal map and
separation.

\par\medskip\noindent\emph{The first-period coefficient in one charged ball.}\phantomsection\label{iv:proof:K99:E86}

\eqref{iv:eq:K99:E80-4} compares its two ruling coefficient gauges. For a finite cut in one common
charged ball, the first primitive period must be inserted
before the two outside periods. Its coefficient is \eqref{iv:eq:K99:E75-2} in that target frame.

In the common gauge \(\Xi=1\), the source ruling coefficient
is \(u_0^3\). The target ruling coefficient after the first period is \(d\,t_0^{-3}\), where
\(d=8\lambda q(0,0)\) on the central core. \eqref{iv:eq:K99:E80-2} therefore
gives the exact three-step coefficient equation
\begin{equation}\label{iv:eq:K99:E86-1}
u_{0,\mathrm{final}}^3
 =-\frac{d^2}{h^3(h+1)^3}\,d\,t_0^{-3}
 =-\frac{d^3t_0^3}{t_1^3(t_0+t_1)^3},\qquad h=t_1/t_0.
\end{equation}
The resulting common-ball core map has the lift
\begin{equation}\label{iv:eq:K99:E86-2}
u_{\mathrm{final}}
       =-d\,\frac{(t_0,t_1)}{t_1(t_0+t_1)}.
\end{equation}
Its coefficient is already the cube of the function \(-d\).
Changing its representative by a cube root of unity is
exactly the existing auxiliary \(\mu_3\) action. The map
commutes with the physical circle because the two sides
have respective weights \(+1/3\) and \(-1/3\). It retains
both component-intersection poles and the projective
endpoint maps of \eqref{iv:eq:K99:EP-16}--\eqref{iv:eq:K99:EP-18}.

Equivalently, applying \eqref{iv:eq:K99:E76-3} to the first target representative
gives \((u,t)\mapsto(d^{1/3}u,d^{-1/3}t)\); substitution in
the two-ruling coefficient formula \eqref{iv:eq:K99:E80-4} yields \eqref{iv:eq:K99:E86-2}. Thus both
coefficient conventions are related by the prescribed first
period, including its phase.

The invariant product norm on this same-ball core is
\begin{equation}\label{iv:eq:K99:E86-3}
R=|d|\frac{|t_0|^2+|t_1|^2}{|t_1(t_0+t_1)|}
   =|d|\frac{1+|h|^2}{|h(h+1)|}
   \ge \frac{2|d|}{1+\sqrt2}.
\end{equation}
Indeed, for \(a=|t_0|\) and \(b=|t_1|\),
\(|t_1(t_0+t_1)|\le b(a+b)\). The quadratic form
\(ab+b^2\) has matrix
\(\left(\begin{smallmatrix}0&1/2\\1/2&1\end{smallmatrix}\right)\)
and largest eigenvalue \((1+\sqrt2)/2\). Equality is
attained with aligned phases and \(b/a=1+\sqrt2\).
Consequently a common-ball cut with radius satisfying
\(\Gamma^2<2|d|/(1+\sqrt2)\) misses the entire continued
central core. Equation \eqref{iv:eq:K99:E86-1} relates this coefficient to the two-ruling
coefficient \eqref{iv:eq:K99:E80-2} by the complete first-period map. The two poles
are continued by the graph atlas \eqref{iv:eq:K99:EP-7}--\eqref{iv:eq:K99:EP-18}.

\par\medskip\noindent\emph{The exact central cyclic norm and the located compactness wall.}\phantomsection\label{iv:proof:K99:E78}

On \(s=0,\ t_{\rm base}\ne0,t_{\rm selected}\), the source translation satisfies \(T^3=\mathrm{Id}\). In the
central point-line trivialization of \hyperref[iv:proof:K99:E73]{the central Cartier line} its coefficient is
\(4\lambda q/t_{\rm base}\), independent of the source
point. Hence the chronological three-step norm is exactly
\begin{equation}\label{iv:eq:K99:E78-1}
B^3=(4\lambda q/t_{\rm base})^3,\qquad
             q=t_{\rm base}-t_{\rm selected}(0).
\end{equation}
Equivalently the primitive common-Cox line arrow in \hyperref[iv:proof:K99:E75]{the charged line map}
has three-step scalar \((2t_{\rm base})^{-3}\); multiplying
its three factors \(8\lambda q\) gives \eqref{iv:eq:K99:E78-1}.
This equality retains the graph-to-next-graph reset and
cannot be replaced by three copies of a constant chart
identification.

There is a concrete obstruction to the naive central
infinite-cyclic quotient at fixed nonzero \(\lambda\).
For a unit complex number \(c\), put
\begin{equation}\label{iv:eq:K99:E78-2}
t_{\rm base}
          =\frac{-4\lambda\,t_{\rm selected}(0)}
                         {c-4\lambda}.
\end{equation}
For sufficiently small fixed \(\lambda\) these are smooth
base values near zero and different from zero and the
selected node. They satisfy
\(4\lambda q/t_{\rm base}=c\).
Choose \(c^3\) with irrational angular coordinate.
Then \(B^3\) fixes the elliptic source point and multiplies
its nonzero line coefficient by \(c^3\). Its orbit is dense
in the physical line circle and is not closed. The orbit
quotient therefore is not \(T_1\), hence is not Hausdorff.

The finite strip below includes the three chronological source
charts and their cyclic norm, together with the charged faces and
the root overlap in \hyperref[iv:proof:K99:E77]{the reference annular map}.

\par\medskip\noindent\emph{The precise obstruction to shrinking the fixed-scalar ball.}\phantomsection\label{iv:proof:K99:E89}

The complete face map in \hyperref[iv:proof:K99:EP-6]{the common charged gauge} includes the first period and
has coefficient \(d=8\lambda q\). For a fixed nonzero
scalar its sufficient full-face separation condition is
\begin{equation}\label{iv:eq:K99:E89-1}
r^2(\sqrt2+r^2)<\inf|d|.
\end{equation}
Both normal directions and all source functions are carried in that estimate. In the coupled family
\(\lambda=\lambda_0s^N\), \(N\ge4\), however, the
same charged product ball satisfies the exact inequality
\begin{equation}\label{iv:eq:K99:E89-2}
|s|=|u_0t_1-u_1t_0|\le\|u\|\|t\|\le r^2.
\end{equation}
On the fixed small source neighbourhood, \(|8\lambda_0q|\)
is bounded by a constant \(C\). A nonzero coupled fibre
meeting a ball satisfying \eqref{iv:eq:K99:E89-1} would therefore give
\begin{equation}\label{iv:eq:K99:E89-3}
\sqrt2|s|\le\sqrt2r^2<|d|\le C|s|^N.
\end{equation}
This fails for all sufficiently small nonzero \(|s|\).
Thus shrinking the separated fixed-scalar product ball
does not supply the coupled central attachment. The
open exceptional period atlas and its end charts,
including \hyperref[iv:proof:K99:E88]{the one-end chain}, are required for those fibres. The period-end construction below supplies the coupled attachment
with the full source, line and cap maps.

\item \emph{Tate coordinates, period bounds and the point line.}\label{iv:proof:K99:part-tate}

\par\medskip\noindent\emph{A two-parameter Tate morphism with the point line.}\phantomsection\label{iv:proof:K99:E81}

This section concerns the smooth source annulus near the unselected
fibre. Its extension to the ordered model retains the Cartier
factors below. Define the analytic Tate parameter \(Q\) by the
inverse of the Tate \(j\)-series, with its branch tending to zero.
The original Weierstrass invariants are
\begin{equation}\label{iv:eq:K99:E81-1}
c_4=16(r^2-3t),\quad
 c_6=-64r^3+288rt-864t^2,\quad
 \Delta_{\rm W}=-16t^2
       \{r^2(4r-1)+(4-18r)t+27t^2\}.
\end{equation}
Here \(\Delta_{\rm W}\) is the Weierstrass discriminant;
it is distinct from the Miller polynomial \(\Delta\)
of \hyperref[iv:proof:K99:E73]{the central Cartier line}. Since \(c_4\) is a unit, the inverse series is analytic
and
\[
 Q=t^2(t-t_-(s))\,u_Q(s,t),\qquad u_Q(0,0)\ne0.
\]
This follows from \eqref{iv:eq:K99:E81-1} and the simple unselected discriminant
branch \(t_-(0)=0,\ t_-'(0)=-1/2\); the other discriminant
branch remains the selected node.

Let \((x_{\rm T},y_{\rm T})\) be the Tate Weierstrass
coordinates, with
\(y_{\rm T}^2+x_{\rm T}y_{\rm T}
 =x_{\rm T}^3+a_4(Q)x_{\rm T}+a_6(Q)\).
Write \(E_4(Q),-E_6(Q)\) for their invariants and choose
the analytic unit \(a\), \(a(0,0)=1\), with
\(a^4=c_4/E_4(Q)\). The equality of \(j\) and the value
at the origin give \(a^6=c_6/(-E_6(Q))\).
The complete Weierstrass map is
\begin{equation}\label{iv:eq:K99:E81-2}
x=a^2(x_{\rm T}+1/12)-r/3,\qquad
 y=a^3(y_{\rm T}+x_{\rm T}/2).
\end{equation}
Its inverse is
\[
 x_{\rm T}=a^{-2}(x+r/3)-1/12,\qquad
 y_{\rm T}=a^{-3}y-x_{\rm T}/2.
\]
The scale \(a\) is a unit, so these are inverse holomorphic
source maps.

In the nodal Tate chart \((Z,W)\), \(Q=ZW\), the convergent
Tate series give
\[
 x_{\rm T}=Z+W+O((Z,W)^2),\qquad
 y_{\rm T}=-W+O((Z,W)^2).
\]
Their Jacobian is minus one, so they have an analytic inverse.
Apply that inverse to the section \(G=(0,t)\), and
define \(P=Z(G)\). Direct differentiation of \eqref{iv:eq:K99:E81-2} at \(t=0\)
gives the full leading coefficient
\begin{equation}\label{iv:eq:K99:E81-3}
\frac Pt\bigg|_{t=0}
       =\frac{1+2\sqrt r}{16r^2},
 \quad
 \frac{W(G)}t\bigg|_{t=0}
       =\frac{1-2\sqrt r}{16r^2}.
\end{equation}
The square root is the one near \(1/2\). Consequently
\[
 R=\frac{Q}{P^2}=\frac{W(G)}P
\]
is analytic on the full bidisc, and
\begin{equation}\label{iv:eq:K99:E81-4}
R(s,0)=\frac{1-2\sqrt r}{1+2\sqrt r},\qquad
 P=2t+\text{higher terms},\quad
 R=s+2t+\text{higher terms}.
\end{equation}
The last \(t\) derivative also follows from the exact identity
\(P^3=Q\) on \(s=0\): the section has order three,
and the valuations \(\operatorname{ord}_tP=1\),
\(\operatorname{ord}_tQ=3\) select precisely that period.
Thus \((P,R)\) has Jacobian two in \((t,s)\) and is an
analytic coordinate system. The inverse functions carry
the original \(s,t\); in particular
\begin{equation}\label{iv:eq:K99:E81-5}
Q=P^2R,\qquad R-P=s\,u_s(P,R),\quad u_s(0,0)=1.
\end{equation}
Every subsequent occurrence of \(s,t,q\) is the corresponding function under this inverse map.

Use the convergent theta product
\[
 \Theta_Q(Z)=(1-Z)\prod_{\nu\ge1}
                       (1-Q^\nu Z)(1-Q^\nu/Z),
 \qquad f_P(Z)=\frac{\Theta_Q(Z/P)}{\Theta_Q(Z)}.
\]
Its exact identities give \(f_P(QZ)=P f_P(Z)\). The
meromorphic point-line section of \(M_1\) is
represented by \(f_P\). Thus multiplication by the full
Weierstrass Miller function \(f_2\), covering \(Z\mapsto
P^{-1}Z\), has Tate coefficient
\begin{equation}\label{iv:eq:K99:E81-6}
\eta=f_2(Z)\frac{f_P(P^{-1}Z)}{f_P(Z)}
      =a\,\Theta'_Q(1)
                  \frac{\Theta_Q(P^2)}{\Theta_Q(P)^2}.
\end{equation}
The first expression is a holomorphic function on the compact
smooth elliptic fibre with no divisor, hence is constant.
Its exact value follows at \(O\) from
\(f_2=-\tau^{-1}+O(1)\), \(\tau=-x/y\), and
\((Z-1)/\tau=a\) in \eqref{iv:eq:K99:E81-2}. The theta inversion identity
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\) gives the displayed
sign.

Every factor in the right side of \eqref{iv:eq:K99:E81-6} extends as a unit
in \((P,R)\). For example the potentially nontrivial first
factor of \(\Theta_Q(P^2)\) is \(1-Q/P^2=1-R\);
all later factors and all factors of \(\Theta_Q(P)\)
are units as well. The derivative \(\Theta'_Q(1)\) is a
unit with value minus one. In particular \(\eta(0,0)=-1\).

In the point-line rational coefficient \(v\), the
full meromorphic Tate frame for \(M_6\) is
\begin{equation}\label{iv:eq:K99:E81-7}
V_{\rm T}=Z^{-3}f_P(Z)^6 r_6(p)\,v.
\end{equation}
Its horizontal divisor is exactly the marked divisor
\((6G)-(O)\), since the \(6D_1\) factors cancel by the
typed Miller arrow. In the ordered-model extension the
frame comparison is \(s\Delta V_{\rm T}\);
both the parameter factor and the two Miller fibres occur as in \hyperref[iv:proof:K99:E73]{the central Cartier line}.
They are base functions and cancel only in the following
source/target coefficient ratio.

Direct substitution into the source period and the
map \eqref{iv:eq:K99:E68-1} gives their complete Tate actions
\begin{equation}\label{iv:eq:K99:E81-8}
\begin{aligned}
 h:(Z,V_{\rm T})&\longmapsto
                     (QZ,R^{-3}V_{\rm T}),\\
 B:(Z,V_{\rm T})&\longmapsto
                     (P^{-1}Z,\lambda q\,K V_{\rm T}),\\
 K&=(P/t)^3\eta^6 .
\end{aligned}
\end{equation}
The same equations hold in \(s\Delta V_{\rm T}\).
Here \(K\) is a full nonzero analytic unit with \(K(0,0)=8\);
the selected height \(q=t-t_{\rm selected}(s)\) remains
the original one. Equations \eqref{iv:eq:K99:E81-7}--\eqref{iv:eq:K99:E81-8} identify the annular
line and both period generators, including every base
factor, with the ordered-resolution calculation.

More explicitly, on the common source chart \eqref{iv:eq:K99:E75-1} their
coefficient comparison is exactly
\begin{equation}\label{iv:eq:K99:E81-10}
s\Delta V_{\rm T}
          =\frac{Z^{-3}f_P(Z)^6}{x^3}\,\xi .
\end{equation}
The full \(r_6\) factors cancel in this equation by their
types. Both \(s\Delta\) and the \(x\)
divisor have already been carried in the two definitions.
This is the common-exterior arrow between the Cox multiplier
\(8\lambda q\) and the Tate multiplier \(\lambda qK\);
its ratio is the displayed extending unit.

On \(s=0\), the three-step \(f_2\) coefficient is
\(-2t\). Reindexing its three Tate translations by \(h\)
therefore gives \(P\eta^3=-2t\). Hence
\begin{equation}\label{iv:eq:K99:E81-9}
K|_{s=0}=4P/t,\qquad
 hB^3|_{s=0}:(Z,V_{\rm T})\longmapsto
                    (Z,(4\lambda q/t)^3V_{\rm T}).
\end{equation}
This recovers \hyperref[iv:proof:K99:E78]{the central norm wall} through the displayed
source, Cartier and period morphisms.

\par\medskip\noindent\emph{Exact period properness and a coupled punctured sector.}\phantomsection\label{iv:proof:K99:E82}

On the ordinary two-torus chart of \hyperref[iv:proof:K99:E81]{the Tate morphism} put
\[
 A=-\log|P|,\quad C=-\log|R|,\quad
 D=-\log|\lambda qK|.
\]
Take the coordinate bidisc small enough that \(A,C>0\).
The real logarithmic period matrix, with columns \(h,B\),
is exactly
\begin{equation}\label{iv:eq:K99:E82-1}
{\cal L}=
 \begin{pmatrix}-2A-C&A\\3C&-D\end{pmatrix},
 \qquad \det{\cal L}=(2A+C)D-3AC.
\end{equation}
On the open set where this determinant is nonzero, the two real
translations form a lattice in the real logarithmic plane. The inverse real map is
\[
 \mathcal L^{-1}=\frac1{(2A+C)D-3AC}
 \begin{pmatrix}-D&-A\\-3C&-2A-C\end{pmatrix}.
\]
Together with the two angular periods, these translations act freely
and properly on the ordinary chart and give a compact real four-torus
quotient. Indeed a compact set in the logarithmic
plane meets only finitely many translates of an invertible
real lattice; the angular directions are already compact.
The contracting component containing small \(\lambda\)
is the explicit inequality
\begin{equation}\label{iv:eq:K99:E82-2}
D>\frac{3AC}{2A+C}.
\end{equation}
At \(s=0\), \(A=C\), and \eqref{iv:eq:K99:E82-2} reduces to the norm wall
already calculated in \hyperref[iv:proof:K99:E78]{the central norm wall}.

The inverse coordinate map \eqref{iv:eq:K99:E81-5} gives a uniform constant
\(C_0\) such that
\[
 \min(A,C)\le-\log|s|+C_0
\]
on a smaller punctured bidisc: at least one of \(|P|\)
and \(|R|\) is bounded below by a fixed multiple of
\(|s|\). Also \(3AC/(2A+C)\le3\min(A,C)\), directly
in both orders of \(A,C\).
Since \(qK\) is a nonzero analytic unit, choose a small
constant \(r_0\) and set the scalar and root to
\begin{equation}\label{iv:eq:K99:E82-3}
\lambda=r_0^2s^4,\qquad
                  r_{\rm sc}=r_0s^2.
\end{equation}
Then
\[
 D-3\min(A,C)\ge-\log|s|
      -\log|r_0|^2-\sup\log|qK|-3C_0>0
\]
after fixing \(r_0\) and the bidisc. This proves \eqref{iv:eq:K99:E82-2}
uniformly for the ordinary punctured sector, retaining
the original source parameter.
At the \(P=0\) and \(R=0\) ends its limiting strict
inequalities are \(2D>3C\) and \(D>3A\), respectively.
For the latter end the line-frame change
\(V\mapsto Z^3V\) changes the periods to
\((Q,P^6)\) and \((P^{-1},P^{-3}\lambda qK)\);
it is the explicit component frame used there.

The coupled scalar has an exact annular endpoint square.
Use \hyperref[iv:proof:K99:E77]{the reference annular map} with \(\log r_{\rm sc}=\log r_0+2\log s\).
A positive source-parameter turn adds \(2\delta\) to its
scalar coefficient \(c\). Consequently
\[
                 \Phi_{\rm end}
                         =q_\infty^2\Phi_{\rm start}.
\]
The globally defined ordinary and cap forward parameter-deck
maps are therefore the following initial-to-endpoint line arrows:
\[
 C_{\rm ord}=q^2,\qquad C_{\rm cap}=h^2,\qquad
 h=1-t_{\rm selected}(s)q_\infty,
\]
\begin{equation}\label{iv:eq:K99:E82-4}
\Phi_{\rm end}C_{\rm ord}
                        =C_{\rm cap}\Phi_{\rm start},
       \qquad q_\infty^2q^2=h^2.
\end{equation}
The inverse endpoint-to-initial closing maps are
\(C_{\rm ord}^{-1}=q^{-2}\) and
\(C_{\rm cap}^{-1}=h^{-2}\). Their typed square is
\[
 \Phi_{\rm start}C_{\rm ord}^{-1}
       =C_{\rm cap}^{-1}\Phi_{\rm end}.
\]
Both directions are base scalars commuting with the source, norm and character maps. At the selected fan,
the apparent \(q^2\) is carried by the period
reindex \(B^2\). Write its generator in the selected Tate
coordinates as
\(B=(P_{\rm sel}^{-1}Z,\lambda q\beta V)\). Direct composition gives
\begin{equation}\label{iv:eq:K99:E82-5}
C_{\rm ord}
       =B^2\circ(P_{\rm sel}^{\,2}Z,
                            \lambda^{-2}\beta^{-2}V).
\end{equation}
The second map is the full bounded-unit torus map on a
fixed parameter annulus, and its integer cone characters
give the selected-fan arrow. The finite root map in \eqref{iv:eq:K99:E82-4} has coefficient \(h^2\).
Equations \eqref{iv:eq:K99:E82-3}--\eqref{iv:eq:K99:E82-5} give the coupled punctured family,
its forward parameter arrow and its inverse closing.

\par\medskip\noindent\emph{The local canonical and Spin comparison.}\phantomsection\label{iv:proof:K99:E83}

The common chart determines the following determinant arrow. With the original source residue
form \(\Omega=dx\wedge dt_{\rm base}/(2y)\), direct differentiation
of \hyperref[iv:proof:K99:E63]{the translation graph} gives
\begin{equation}\label{iv:eq:K99:E83-1}
2\Omega\wedge ds=dz\wedge dw\wedge dx.
\end{equation}
Consequently the punctured-line canonical four-form is
\begin{equation}\label{iv:eq:K99:E83-2}
{\cal V}=dz\wedge dw\wedge dx\wedge d\log\xi
             =2\Omega\wedge ds\wedge d\log v.
\end{equation}
The second equality substitutes the full
\(\xi=s\Delta r_6x^3v\). Its logarithmic difference is a
source one-form and wedges to zero with the displayed
source three-form. 

The translation in \hyperref[iv:proof:K99:E74]{the two flop endpoint charts} has determinant one in
\((z,w,x)\). Its line arrow is \(d w^{-3}\xi\), and its
logarithmic derivative differs from \(d\log\xi\) by
\(d\log d-3d\log w\), again a source one-form.
Thus it carries \({\cal V}\) exactly, on the common open
set and then in both endpoint charts by their explicit
holomorphic maps.

The coefficient gauge \(\xi=1\) in \hyperref[iv:proof:K99:E76]{the finite charged faces} can be checked
before taking its finite quotient. Put \(c^3=\xi\); its
source chart map is
\[
 (z,w,x,\xi)\longmapsto
       (u_0,u_1,t_0,t_1)=(c,cz,w/c,x/c).
\]
It has the exact determinant-form equality
\begin{equation}\label{iv:eq:K99:E83-3}
du_0\wedge du_1\wedge dt_0\wedge dt_1
                       =-\tfrac13{\cal V}.
\end{equation}
On the target \(t_0=1\) chart the same calculation gives
\((1/3)d\alpha\wedge d\beta\wedge dh\wedge d\log\xi_{\rm target}\).
The target source map \eqref{iv:eq:K99:E74-2} has determinant minus one in
\((\alpha,\beta,h)\), so this is again
\(-{\cal V}/3\). The same canonical arrow therefore reaches
both charged product faces.

The \(\mu_3\) deck in \eqref{iv:eq:K99:E76-2} has complex determinant one.
It preserves the explicit form \eqref{iv:eq:K99:E83-3} and the induced
complex canonical Spin structure. The physical circle
has weights \((1,1,-1,-1)/3\) on that cover, also of sum
zero; its endpoint is precisely this \(\mu_3\) deck.
The determinant-trivial lift is the one induced by the
displayed canonical form. Since the charged link has
\(H^1(S^7/\mu_3;\mathbb Z/2)=0\), there is no second
Spin character on that link. The source/line transition
and its logarithmic derivative supply this
specific lift through the two chronological endpoint
charts. This is the local determinant and Spin comparison. The
completed relative boundary equation is proved in \hyperref[iv:proof:K99:E109]{the outer physical transfer}.

\par\medskip\noindent\emph{The literal cube in the Cox--Tate coefficient comparison.}\phantomsection\label{iv:proof:K99:E84}

The common-exterior map \eqref{iv:eq:K99:E81-10} is the cube of the following function:
\begin{equation}\label{iv:eq:K99:E84-1}
\varphi=\frac{Z^{-1}f_P(Z)^2}{x},\qquad
          s\Delta V_{\rm T}=\varphi^3\xi.
\end{equation}
The source-period and suspension transformations give
\begin{equation}\label{iv:eq:K99:E84-2}
\frac{\varphi(hp)}{\varphi(p)}=R^{-1},\qquad
 \frac{\varphi(Bp)}{\varphi(p)}
                  =u_B\,w,\qquad
 u_B=\frac{P\eta^2}{2t},\qquad K=8u_B^3.
\end{equation}
For the second equality substitute
\(f_P(P^{-1}Z)/f_P(Z)=\eta/f_2\),
\(f_2=x/w\), and \(x_{\rm new}=2tw/x\).
For the first equality use \(Q=P^2R\) and the period identity for \(f_P\). These substitutions prove both relations for the displayed \(\varphi\).

The base unit \(u_B\) extends on the entire collision
bidisc and has value one at its origin. On the whole
central curve it instead satisfies
\(u_B=-\eta^{-1}\), by \eqref{iv:eq:K99:E81-9}; its full value remains in
the finite strip. The scalar cube roots in the Tate
and Cox charged charts differ by this precise unit.

On their common open set the charged representative map
is
\begin{equation}\label{iv:eq:K99:E84-3}
(u,t_{\rm Cox})\longmapsto
              (\varphi u,\varphi^{-1}t_{\rm Cox}).
\end{equation}
It preserves the original source polynomials, the
physical circle and the invariant product norm \(R\)
of \eqref{iv:eq:K99:E76-4}. At a marked section its coefficient is read
in the point-line frame of \eqref{iv:eq:K99:E74-3}; its section divisor is part of that Cartier frame.
The endpoint coefficient maps in \eqref{iv:eq:K99:EP-18} carry those
zeros and poles literally. The extra logarithmic
derivative in \eqref{iv:eq:K99:E84-3} is a source one-form, and hence
its determinant comparison is precisely \hyperref[iv:proof:K99:E83]{the canonical-form comparison}.
The cube and its reciprocal thus give the canonical finite
lift on both side collars.

\par\medskip\noindent\emph{Exact exceptional periods and a finite open-cell atlas.}\phantomsection\label{iv:proof:K99:E85}

For every even integer \(N\ge4\), put \(\lambda_0=r_0^2\) and use \(\lambda=s^N\lambda_0\), with quadratic cap root \(s^{N/2}r_0\). Blow up the coordinate
ideal \((P,R)\) from \hyperref[iv:proof:K99:E81]{the Tate morphism}. In its chart \(R=pP\) the
original parameter remains
\begin{equation}\label{iv:eq:K99:E85-1}
s=P(p-1)/u_s,\qquad
       \lambda qK=P^N(p-1)^N c,\qquad
       c=\lambda_0 qK\,u_s^{-N}.
\end{equation}
The unit \(c\) is carried on this chart. Its value at
\(P=0\) is \(\lambda_0q(0,0)\,8\), independent of finite
\(p\); the factors \(p\) and \(p-1\) are kept separately.

The following is a unimodular change of the period generators:
\[
 H_1=B^{-1},\qquad H_2=hB^3,\qquad
 \begin{pmatrix}0&1\\-1&3\end{pmatrix}\in
                {\rm SL}_2(\mathbb Z).
\]
The inverse period dictionary is
\(B=H_1^{-1}\), \(h=H_1^3H_2\); its matrix is
\(\left(\begin{smallmatrix}3&-1\\1&0\end{smallmatrix}\right)\).
Use \(Y=Z^NV_{\rm T}\), with inverse \(V_{\rm T}=Z^{-N}Y\).
On the open exceptional curve \(p\ne0,1,\infty\),
direct substitution gives
\begin{equation}\label{iv:eq:K99:E85-2}
\begin{aligned}
 H_1:(Z,Y)&\longmapsto(PZ,bY),&
       b&=(p-1)^{-N}c^{-1},\\
 H_2:(Z,Y)&\longmapsto(pZ,P^L aY),&
       L&=3(N-1),\\
 a&=p^{N-3}(p-1)^{3N}c^3,&
                 ab^3&=p^{N-3}.              
\end{aligned}
\end{equation}
The source and line functions of \eqref{iv:eq:K99:E85-1} have not been
replaced by their leading terms. The physical scalar
acts on \(Y\) as on \(V_{\rm T}\), since \(Z\) is a
source coordinate.

The ordinary source and line chain coordinates are
\begin{equation}\label{iv:eq:K99:E85-3}
Z_i=Z/P^i,\quad W_i=P^{i+1}/Z,\qquad
 U_j=Y/P^j,\quad V_j=P^{j+1}/Y,
 \qquad Z_iW_i=U_jV_j=P.
\end{equation}
Their exact period label arrows are
\[
 H_1:(i,j)\longmapsto(i+1,j),\qquad
 H_2:(i,j)\longmapsto(i,j+L).
\]
The accompanying coefficient maps are respectively
\[
 (Z_i,W_i,U_j,V_j)\mapsto
           (Z_i,W_i,bU_j,b^{-1}V_j)
\]
and
\[
 (Z_i,W_i,U_j,V_j)\mapsto
           (pZ_i,p^{-1}W_i,aU_j,a^{-1}V_j).
\]
They preserve both equations in \eqref{iv:eq:K99:E85-3}. The usual two
toric refinements of this fibre product are obtained
by their common-node blowups; each period
acts by these same integral character maps on every
cone. This gives a finite \(L\)-cell fundamental
atlas over a compact subannulus of the open \(p\)-curve.
All coefficients there and their inverses are bounded.
The displayed generator change and its integral inverse identify the full period lattices.

The valuation matrices of the same maps, with the
original columns \(h,B\), are
\[
 W_P=\begin{pmatrix}2&-1\\0&0\end{pmatrix},\quad
 W_R=\begin{pmatrix}1&0\\-3&0\end{pmatrix},\quad
 W_s=\begin{pmatrix}0&0\\0&N\end{pmatrix}.
\]
On the exceptional divisor their sum is
\(\left(\begin{smallmatrix}3&-1\\-3&N\end{smallmatrix}\right)\),
of determinant \(3(N-1)\).
The \(P\)-face primitive source kernel is \((1,2)\),
and its residual map is
\begin{equation}\label{iv:eq:K99:E85-4}
hB^2=(R,\lambda^2q^2K^2R^{-3}).
\end{equation}
The \(R\)-face primitive source kernel is the original
\(B\) column. These endpoint maps, the \(p=1\) factor of \eqref{iv:eq:K99:E85-1} and the
reference-cap square determine the three ends constructed next.

\par\medskip\noindent\emph{The p=1 end away from the exceptional corner.}\phantomsection\label{iv:proof:K99:E88}

Keep the full \(c\) from \hyperref[iv:proof:K99:E85]{the exceptional periods}, put \(v=p-1\), and restrict \(P\)
to a closed annulus avoiding zero. The exact frame
\(W=Z^{-(N-1)}Y=ZV_{\rm T}\) gives
\begin{equation}\label{iv:eq:K99:E88-1}
\begin{aligned}
 h:(Z,W)&\mapsto(P^3pZ,p^{-2}W),\\
 B:(Z,W)&\mapsto(P^{-1}Z,P^{N-1}v^N cW),\\
 H_2=hB^3:(Z,W)&\mapsto(pZ,
             P^{3N-3}p^{-2}v^{3N}c^3W).
\end{aligned}
\end{equation}
In the preceding \(Y\)-frame the line coefficient of
\(h=H_1^3H_2\) is \(P^{3N-3}p^{N-3}\). The displayed
frame arrow carries its entire \(P\) factor; it does
not delete that parameter winding.

The extending point-line coordinate on this
end is fixed by \hyperref[iv:proof:K99:E73]{the central Cartier line} and \hyperref[iv:proof:K99:E84]{the Cox--Tate line intertwiner}:
\begin{equation}\label{iv:eq:K99:E88-2}
W_{\rm C}=s\Delta W
          =v e(P,v)W,
 \qquad e=P\Delta/u_s .
\end{equation}
On the chosen \(P\)-annulus, \(\Delta(0,t)=8t^2\) is
nonzero, so \(e\) and its inverse extend on a sufficiently
small \(v\)-disc. \eqref{iv:eq:K99:E88-2} is the typed Cartier coefficient
arrow from \hyperref[iv:proof:K99:E84]{the Cox--Tate line intertwiner}, with its full \(s\Delta\). All periods
preserve the source-base functions, so \eqref{iv:eq:K99:E88-1} acts on
\(W_{\rm C}\) by the same line coefficients.

Use the complete line chain
\begin{equation}\label{iv:eq:K99:E88-3}
U_j=W_{\rm C}/v^j,\qquad
 V_j=v^{j+1}/W_{\rm C},\qquad U_jV_j=v,
 \qquad j\in\mathbb Z.
\end{equation}
Its adjacent chart arrow on \(V_j\ne0\) is
\((U_{j+1},V_{j+1})=(V_j^{-1},U_jV_j^2)\).
Writing \(a_0=P^{3N-3}p^{-2}c^3\) and
\(b_0=P^{N-1}c\), the full period arrows are
\begin{equation}\label{iv:eq:K99:E88-4}
\begin{array}{c|c|c|c}
 &Z&j&(U_j,V_j)\\ \hline
 h&P^3pZ&j&(p^{-2}U_j,p^2V_j)\\
 B&P^{-1}Z&j+N&(b_0U_j,b_0^{-1}V_j)\\
 H_2&pZ&j+3N&(a_0U_j,a_0^{-1}V_j).
\end{array}
\end{equation}
These arrows preserve \(U_jV_j=v\), commute with the
physical action \((U_j,V_j)\mapsto(e^{i\phi}U_j,e^{-i\phi}V_j)\),
and satisfy the full relation \(H_2=hB^3\).
They preserve the original \((s,t_{\rm base})\) obtained
from the inverse \((P,R)\) map, with \(R=pP\).

First quotient by \(h\). Since \(P\ne0\), its source
period \(Q=P^3p\) defines the compact elliptic
curve, and its full line multiplier is \(p^{-2}\).
The chain charts are therefore the indicated degree-zero
line charts over that elliptic source. The quotient by
\(H_2\) closes the chain after \(3N\) labels. Its exact
source multiplier \(p\) and line multiplier \(a_0\)
extend at \(v=0\). On the punctured disc this is the
original period quotient; at zero the translation of
the infinite chain by \(3N\) is free and proper and has
a compact finite chain quotient. The charts
\(U_jV_j=v\) and all their displayed unit overlaps
give its smooth total space on this end.

The remaining \(B\) has order three on this
quotient because \(B^3=h^{-1}H_2\). At zero it moves
every component and node label by \(N\) modulo \(3N\),
so it has no fixed point. Compactness on the chosen
\(P\)-annulus keeps this action free after shrinking
the \(v\)-disc. Its quotient gives \(N\) central
component orbits and \(N\) physical-circle fixed
node-section orbits. At each such section the source
is the elliptic curve with period \(P^3\).
These are statements about this local end, with all
normal multipliers in \eqref{iv:eq:K99:E88-4} retained.

For comparison with chains written in the uncorrected
ordinary coordinate \(W\), \eqref{iv:eq:K99:E88-2} gives the exact arrow
\begin{equation}\label{iv:eq:K99:E88-5}
(j,U_j^{\rm ord},V_j^{\rm ord})
 \longmapsto(j+1,eU_j^{\rm ord},e^{-1}V_j^{\rm ord}).
\end{equation}
The inverse arrow is
\((j+1,U,V)\mapsto(j,e^{-1}U,eV)\).
The corner at \(P=v=0\) is constructed together with the zero
and infinity corners below.

\par\medskip\noindent\emph{Both full Miller fibres and the rigidified point-theta constant.}\phantomsection\label{iv:proof:K99:E90}

The Tate coordinates of \hyperref[iv:proof:K99:E81]{the Tate morphism} satisfy \(Q=P^2R\),
with \(G\) represented by \(P\). They locate both
\(\Delta\)-fibres exactly. On \(R=P^4\), one has
\(Q=P^6\), and \(3G\) is the nonzero half-period
represented by \(P^3\). On \(R=-P\), one has
\(Q=-P^3\), and \(3G\) is represented by \(-1\) after one source period. In both cases
\(y(3G)=0\), with \(3G\ne O\). For nonzero small
\(P\), the original \(s,t\) are nonzero on these
two curves; the full equality
\(y(3G)=t\Delta/s^3\) therefore makes \(\Delta\)
vanish there.

The first-order inverse coordinate map is
\(t=P/2+O(2)\), \(s=R-P+O(2)\). Consequently
\[
 \Delta=R(R+P)+O(3).
\]
The two smooth curve equations \(R-P^4\) and
\(R+P\) have distinct tangent lines and consume this
entire quadratic divisor. Analytic division thus gives
the exact equality
\begin{equation}\label{iv:eq:K99:E90-1}
\Delta=(R+P)(R-P^4)u_\Delta(P,R),\qquad
 u_\Delta(0,0)=1,
\end{equation}
where \(u_\Delta\) and its inverse are holomorphic.
The unit \(u_\Delta\) in this equality carries the full analytic function \(\Delta\). The separate branch \(R=P\) has \(3G=O\) and is already the \(s=0\) branch, not one
of these two finite nonzero half-period branches.

Use the full theta product of \hyperref[iv:proof:K99:E81]{the Tate morphism}. Directly separating
its first two backward factors gives
\begin{equation}\label{iv:eq:K99:E90-2}
\begin{aligned}
 P^6\Theta_Q(P^6)
   &=(R-P^4)(R-P)(R+P)E_6(P,R),\\
 E_6&=(1-P^6)
       \prod_{\nu\ge1}(1-P^{2\nu+6}R^\nu)
       \prod_{\nu\ge3}(1-P^{2\nu-6}R^\nu).
\end{aligned}
\end{equation}
All exponents in the remaining products are nonnegative,
and the \(\nu=3\) backward factor is \(1-R^3\).
Thus \(E_6\) is a convergent analytic unit with value
one at the origin. In particular
\begin{equation}\label{iv:eq:K99:E90-3}
s\Delta=\frac{u_\Delta}{u_sE_6}
                    P^6\Theta_Q(P^6).
\end{equation}
On the exceptional chart \(R=pP\), the same exact
factorization is
\begin{equation}\label{iv:eq:K99:E90-4}
s\Delta=P^3(p-1)(p+1)(p-P^3)\frac{u_\Delta}{u_s}.
\end{equation}
It locates the two full Miller curves at \(p=-1\) and \(p=P^3\), including their corner contact.

The scalar relating the point and tensor theta frames
is determined by the specified origin, without any
additional normalization. Let \(a_{\rm T}\) be the
Weierstrass scale in \hyperref[iv:proof:K99:E81]{the Tate morphism} and set
\(\theta_1=\Theta'_Q(1)\). At \(O\), the coordinate
\(\tau=-x/y\) obeys
\begin{equation}\label{iv:eq:K99:E90-5}
Z-1=a_{\rm T}\tau+O(\tau^2),\qquad
 f_6=-\tau^{-5}+O(\tau^{-4}).
\end{equation}
The latter follows directly from the full Miller
formula: \(f_3=\tau^{-2}+O(\tau^{-1})\), and the
tangent-over-vertical factor of \(3G\) has
leading term \(-\tau^{-1}\).
The exact inversion identity
\(\Theta_Q(P^{-1})=-P^{-1}\Theta_Q(P)\) then gives
\begin{equation}\label{iv:eq:K99:E90-6}
\frac{f_P(Z)^6}{f_6(p)f_{P^6}(Z)}
 =\frac{\Theta_Q(P)^6}
 {a_{\rm T}^5\theta_1^5\Theta_Q(P^6)}.
\end{equation}
The ratio is independent of the elliptic point because
its divisor and automorphy factor are zero. \eqref{iv:eq:K99:E90-5}
fixes its entire base value, including its sign and
both \(\Delta\)-fibres.

For the genuine point-line coefficient
\(V_{\rm pt}=f_{P^6}(Z)v_M\), the equations in \hyperref[iv:proof:K99:E81]{the Tate morphism} and
\eqref{iv:eq:K99:E90-3}--\eqref{iv:eq:K99:E90-6} now give the typed line arrow
\begin{equation}\label{iv:eq:K99:E90-7}
s\Delta V_{\rm T}
 =P^6U_6(P,R)Z^{-3}V_{\rm pt},\qquad
 U_6=\frac{u_\Delta\Theta_Q(P)^6}
 {u_sE_6a_{\rm T}^5\theta_1^5},\quad U_6(0,0)=-1.
\end{equation}
Every factor in \(U_6\) is an extending unit. The
displayed \(P^6\) is carried as a Cartier factor.
The inverse arrow is the reciprocal map between
these specified line frames.

There are two useful period reindexings of
the point lift. Put \(b_1=P^6/Q=P^3/p\) and
\(b_2=P^6/Q^2=p^{-2}\). The full theta identities
give
\begin{equation}\label{iv:eq:K99:E90-8}
\begin{aligned}
 f_{P^6}(Z)&=-ZP^{-6}f_{b_1}(Z),\\
 f_{P^6}(Z)&=Z^2Q^{-3}b_2^{-2}f_{b_2}(Z).
\end{aligned}
\end{equation}
Hence the same coefficient has both forms
\begin{equation}\label{iv:eq:K99:E90-9}
s\Delta V_{\rm T}
 =-U_6Z^{-2}f_{b_1}(Z)v_M
 =P^{-3}pU_6Z^{-1}f_{b_2}(Z)v_M.
\end{equation}
The first carries the full \(p=P^3\) point/O
coincidence. The second carries the \(p=-1\) and
\(p=1\) coincidences and the full vertical
\(P^{-3}\) frame. They are equal through the
specified source-period and theta arrows.

\item \emph{Native corner parents and their source graphs.}\label{iv:proof:K99:part-parents}

\par\medskip\noindent\emph{The point-section graph at \(p=P^3\).}\phantomsection\label{iv:proof:K99:E91}

Near \(P=p=0\), the first period reindex in \eqref{iv:eq:K99:E90-8}
represents \(6G\) by the exact point
\(b_1=P^3/p\), while \(O\) is represented by one.
The graph of this point parameter is the normalized
graph of the ideal \((P^3,p)\). In the
ordered valuation coordinates \((v_P,v_p)\), its
new ray is \((1,3)\). A regular refinement has rays
\begin{equation}\label{iv:eq:K99:E91-1}
(1,0),(1,1),(1,2),(1,3),(0,1),
\end{equation}
with adjacent determinants one. Its three intermediate
charts, indexed by \(j=0,1,2\), are the maps
\begin{equation}\label{iv:eq:K99:E91-2}
P=x_jy_j,\qquad p=x_j^j y_j^{j+1},\qquad
 b_1=x_j^{3-j}y_j^{2-j}.
\end{equation}
On their ordinary common open set the inverse monomials
are \(x_j=P^{j+1}/p\), \(y_j=p/P^j\).
The last chart is
\begin{equation}\label{iv:eq:K99:E91-3}
P=x,\qquad p=x^3a,\qquad b_1=a^{-1}.
\end{equation}
It retains the reciprocal point chart. These are
proper graph projections to the original \((P,p)\)
base, and therefore carry the exact original
\(s,t\) through their inverse Tate functions.

The universal point-line map through the coincidence
is equally explicit. On a chart where \(b_1\) is
near one, use the source coordinate \(Z\) near one.
The two Cartier sections have equations \(Z-b_1\)
and \(Z-1\), and
\begin{equation}\label{iv:eq:K99:E91-4}
f_{b_1}(Z)=\frac{Z-b_1}{b_1(Z-1)}
       \frac{\prod_{\nu\ge1}(1-Q^\nu Z/b_1)
                              (1-Q^\nu b_1/Z)}
            {\prod_{\nu\ge1}(1-Q^\nu Z)
                              (1-Q^\nu/Z)}.
\end{equation}
The displayed product ratio is an extending unit
on this chart. To specify the line-map types, write
\(e=(Z-1)/(Z-b_1)\) for the displayed meromorphic
generator of \(\mathcal O(D_{6G}-D_O)\). Multiplication
by \eqref{iv:eq:K99:E91-4} takes \(e\) to \(b_1^{-1}\) times that
extending unit in the flat Tate-line frame whose
source-deck multiplier is \(b_1\). The reciprocal
unit gives its inverse. This is a holomorphic
isomorphism between these two specified line bundles,
including the points on either Cartier divisor.
At \(b_1=1\) both Cartier equations coincide,
and the arrow restricts to the identity in these
frames. On the blowup of their intersection ideal
\((Z-1,b_1-1)\), both pullback section divisors
have exceptional coefficient one; their difference
therefore retains the two strict transforms with
no exceptional coefficient. The same statement
holds after pulling this exact map to the base
graph \eqref{iv:eq:K99:E91-1}--\eqref{iv:eq:K99:E91-3}.
This is the Poincar\'e/Cartier comparison at
\(p=P^3\), with the \(-U_6Z^{-2}\) factor of
\eqref{iv:eq:K99:E90-9} retained. At \(p=-1\), the same formula
uses \(b_2=p^{-2}\) and the second coefficient
in \eqref{iv:eq:K99:E90-9}.

These point-parameter and Cartier maps are pulled back to the
total-line corner charts below.

\par\medskip\noindent\emph{The full p=0 period corner and its generic point-line chart.}\phantomsection\label{iv:proof:K99:E92}

Keep \(N=4\) and put \(v=p-1\). Use the corrected
coefficient, including both Miller curves,
\begin{equation}\label{iv:eq:K99:E92-1}
Y_C=s\Delta Z^4V_{\rm T},\qquad X_C=Z/Y_C,\qquad
 b=v^{-4}c^{-1},\quad d_0=v^{24}c^6.
\end{equation}
On the ordinary common open set its change from \hyperref[iv:proof:K99:E85]{the exceptional periods} is
\((X,Y)\mapsto((s\Delta)^{-1}X,(s\Delta)Y)\).
Thus \(X_CY_C=Z\) is the same source coordinate.
The line and its inverse are carried by \eqref{iv:eq:K99:E90-7}--\eqref{iv:eq:K99:E90-9};
\(s\Delta\) is carried on its displayed divisors.

Take \(H_1=B^{-1}\) and \(K=H_1^9H_2=hB^{-6}\).
Multiplication of the full periods in \hyperref[iv:proof:K99:E85]{the exceptional periods} gives
\begin{equation}\label{iv:eq:K99:E92-2}
\begin{aligned}
 H_1(X_C,Y_C)&=(Pb^{-1}X_C,bY_C),\\
 K(X_C,Y_C)&=(d_0X_C,P^9p\,d_0^{-1}Y_C).
\end{aligned}
\end{equation}
The character matrix from \((Z,V_{\rm T})\) has rows
\((-3,-1),(4,1)\), and the period columns in \((h,B)\)
are \((0,-1),(1,-6)\); both determinants are one.
The full Cartier factor in \eqref{iv:eq:K99:E92-1} is included separately
from this integral character matrix. The physical action
has weights \((-1,+1)\) on \((X_C,Y_C)\).

Define the two infinite sets of charts by
\begin{equation}\label{iv:eq:K99:E92-3}
x_i=X_C/P^i,\quad y_i=P^{i+1}/X_C,\qquad
 U_j=Y_C/(P^9p)^j,\quad V_j=(P^9p)^{j+1}/Y_C.
\end{equation}
Their equations and all period arrows are
\begin{equation}\label{iv:eq:K99:E92-4}
x_iy_i=P,\qquad U_jV_j=P^9p=x_i^9y_i^9p,
\end{equation}
\begin{equation}\label{iv:eq:K99:E92-5}
\begin{aligned}
 H_1:(i,j;x,y,U,V)&\longmapsto
 (i+1,j;b^{-1}x,by,bU,b^{-1}V),\\
 K:(i,j;x,y,U,V)&\longmapsto
 (i,j+1;d_0x,d_0^{-1}y,d_0^{-1}U,d_0V).
\end{aligned}
\end{equation}
Every coefficient is a holomorphic unit near \(p=0\),
including \(P=0\). These maps preserve the original source functions obtained from \(R=pP\) and
the inverse map \((P,R)\mapsto(s,t_{\rm base})\).
They commute with the physical action on each chart.

On a closed \(P\)-annulus avoiding zero, agreement
with the source node can be given before taking
any quotient. Put \(V'_C=Z^3s\Delta V_{\rm T}\), so
\(X_C=(V'_C)^{-1}\), \(Y_C=ZV'_C\).
For the source-node chart \(z_0w_0=Q=P^3p\),
the normal-coordinate arrow is
\begin{equation}\label{iv:eq:K99:E92-6}
U=z_0V'_C,\qquad V=P^6w_0/(V'_C),\qquad
 UV=P^9p.
\end{equation}
Its inverse is \(V'_C=X_C^{-1}\), \(z_0=X_CU\),
\(w_0=P^{-6}X_C^{-1}V\). The factor \(P^6\) is carried in both directions. On this annulus it is an
extending unit; at \(P=0\) the two-period binomial
\eqref{iv:eq:K99:E92-4} retains it instead of using that inverse there.
The point-line coefficient through \(p=P^3\) is
\eqref{iv:eq:K99:E91-4}. Hence the generic period charts carry the point-line and source node simultaneously.

For small nonzero \(P\), the multiplier \(Pb^{-1}\)
is strictly contracting uniformly on a small \(p\)-disc.
Quotienting by \(H_1\) gives the compact elliptic
\(X_C\)-direction. Quotienting the \(U_jV_j=P^9p\)
chain by \(K\) closes one component and its two node
ends with the full displayed multipliers. This fills
the generic \(p=0\) end. The physical circle is free
there: a stabilizer must preserve the chain label,
hence use no nonzero \(K\) power, and the modulus of
the \(H_1\) multiplier excludes a nonzero \(H_1\)
power. \eqref{iv:eq:K99:E92-4} retains the remaining \(P=p=0\) corner.

\par\medskip\noindent\emph{A smooth proper graph resolution of the p=0 binomial.}\phantomsection\label{iv:proof:K99:E94}

This section resolves the specific binomial in \eqref{iv:eq:K99:E92-4}.
Its maps preserve the source projection and both periods.
Write its ordered factors as nine copies of \(x\),
nine copies of \(y\), and one copy of \(p\).
Successively blow up the ideal \((U,x)\) and,
in its continuing chart \(U=xa_1\), the next ideal
\((a_1,x)\). Continue through all nine \(x\) factors
and all nine \(y\) factors, always taking the strict
transform. Each blowup is projective over the preceding
space. The entire finite composition is therefore proper
over \(UV=x^9y^9p\).

For \(k=0,\ldots,8\), its \(x\)-factor charts are
\begin{equation}\label{iv:eq:K99:E94-1}
x=ab,\qquad U=x^k a,\qquad
 V=x^{8-k}y^9p\,b,
 \qquad\hbox{coordinates }(a,b,y,p).
\end{equation}
Its \(y\)-factor charts are
\begin{equation}\label{iv:eq:K99:E94-2}
y=ab,\qquad U=x^9y^k a,\qquad
 V=y^{8-k}p\,b,
 \qquad\hbox{coordinates }(x,a,b,p).
\end{equation}
The last chart is
\begin{equation}\label{iv:eq:K99:E94-3}
p=ab,\qquad U=x^9y^9a,\qquad V=b,
 \qquad\hbox{coordinates }(x,y,a,b).
\end{equation}
These nineteen charts cover the strict transform:
at each step the chart with the chosen factor equal
to the current numerator times a new coordinate is
one displayed chart; the other chart continues to the
next step. All displayed free coordinates are ordinary
complex coordinates. In particular the domain of this proper resolution is
smooth, including the charts arising from repeated factors.

The source map on every chart is still
\(P=xy\), \(R=pP\), followed by the full inverse
Tate map to \((s,t_{\rm base})\). Every chart therefore
preserves those original functions. The source-normal
and line factors of \eqref{iv:eq:K99:E92-1}, \hyperref[iv:proof:K99:E90]{the point-theta coefficient} and \hyperref[iv:proof:K99:E91]{the point-section graph} are carried
by their pullback, with the full \(s\Delta\) coefficient.

The physical weights, in the displayed coordinate
orders, are respectively
\begin{equation}\label{iv:eq:K99:E94-4}
(k+1,-k-2,1,0),\qquad
 (-1,10-k,k-9,0),\qquad (-1,1,1,-1).
\end{equation}
All sums are zero. The first eighteen charts have a
fixed \(p\)-axis; the final chart has an isolated
semifree fixed point. The period orbits of these charts are identified below.

Let \(\beta=b\) in \eqref{iv:eq:K99:E92-1} denote the full unit period
coefficient, distinct from the free coordinate \(b\)
in \eqref{iv:eq:K99:E94-1}--\eqref{iv:eq:K99:E94-3}. The lifted \(H_1\) is multiplication by
\(\beta\) with each weight in \eqref{iv:eq:K99:E94-4}, together with
the source index shift \(i\mapsto i+1\).
The lifted \(K\) is multiplication by \(d_0^{-1}\)
with those same weights, together with the line index
shift \(j\mapsto j+1\). For example, \eqref{iv:eq:K99:E94-1} gives
\[
 H_1:(a,b,y,p)\longmapsto
 (\beta^{k+1}a,\beta^{-k-2}b,\beta y,p),
\]
\begin{equation}\label{iv:eq:K99:E94-5}
K:(a,b,y,p)\longmapsto
 (d_0^{-k-1}a,d_0^{k+2}b,d_0^{-1}y,p).
\end{equation}
The other two chart formulas follow by direct
substitution in \eqref{iv:eq:K99:E94-2}--\eqref{iv:eq:K99:E94-3}, with precisely the weights
already displayed. These are also the unique lifts
of the blowup ideals, since each generator is
multiplied by a holomorphic unit.

There are arrows across adjacent source-chain
charts. On \(y\ne0\),
\begin{equation}\label{iv:eq:K99:E94-6}
x'=y^{-1},\qquad y'=xy^2,\qquad U'=U,\quad V'=V.
\end{equation}
The \(x\)-factor chart \(k\) maps to the next
\(y'\)-factor chart \(k\) by
\begin{equation}\label{iv:eq:K99:E94-7}
a'=y^{9-2k}a,\qquad b'=y^{2k-7}b.
\end{equation}
Indeed \(a'b'=xy^2=y'\), and both displayed
expressions for \(U,V\) agree exactly. In the last
chart \(a'=a,b'=b\). The remaining factor charts
where the relevant \(x\) or \(y\) is a unit reduce
to these same arrows: their blowup ideal is principal.
The inverse of \eqref{iv:eq:K99:E94-7} is obtained by its reciprocal
powers and \(y=(x')^{-1}\). Across line-chain overlaps
the original \(U\) or \(V\) is already a unit, so
every blowup is the identity there. Thus this ordered
resolution glues through the infinite source
and line chains and carries both full period maps.

On the dense torus use the canonical form
\begin{equation}\label{iv:eq:K99:E94-8}
\Omega=dx\wedge dy\wedge dp\wedge dU/U.
\end{equation}
Its pullbacks to \eqref{iv:eq:K99:E94-1}, \eqref{iv:eq:K99:E94-2} and \eqref{iv:eq:K99:E94-3} are
\[
 -da\wedge db\wedge dy\wedge dp,\qquad
 dx\wedge da\wedge db\wedge dp,\qquad
 -dx\wedge dy\wedge da\wedge db,
\]
respectively. They extend without a zero or pole.
For a variable full unit \(g(P,p)\), the derivative
of its weight action is the constant diagonal action
times \(I+\eta\otimes d\log g\), where \(\eta\)
is the physical weight vector field. Since \(P,p\)
are invariant, \(d\log g(\eta)=0\); the latter
factor has determinant one and the explicit
contraction \(I+t\eta\otimes d\log g\).
This calculation retains the full derivative of the
units in \eqref{iv:eq:K99:E94-5} in the local canonical frame
\(\Omega_0=\Omega\). The original source canonical
form has an additional factor, which is also retained.
Let
\[
 J_{ts}=\det\frac{\partial(t_{\rm base},s)}
                     {\partial(P,R)},\qquad J_{ts}(0,0)=\tfrac12 .
\]
The invariant differential of \hyperref[iv:proof:K99:E81]{the Tate morphism} satisfies
\(dx_{\rm orig}/(2y_{\rm orig})
=a_{\rm T}^{-1}d\log Z\) modulo base forms. Hence
\hyperref[iv:proof:K99:E83]{the canonical-form comparison}\textquotesingle s original four-form is exactly
\begin{equation}\label{iv:eq:K99:E94-9}
\mathcal V_{\rm orig}
 =\frac{2J_{ts}}{a_{\rm T}}\,
       dP\wedge dR\wedge d\log Z\wedge d\log V_{\rm T}
 =\frac{2J_{ts}}{a_{\rm T}}\,P\,\Omega_0.
\end{equation}
For the last equality, the character determinant in
\hyperref[iv:proof:K99:E92]{the zero-end periods} is one, the base-dependent Cartier differentials
wedge to zero, \(dP\wedge dR=P\,dP\wedge dp\),
and \(dP\wedge dp\wedge d\log x\wedge d\log U
=+\Omega_0\). The coefficient \(2J_{ts}/a_{\rm T}\)
is an extending unit with value one. Thus the pullback
of the original canonical form has the full divisor
\(P=xy=0\). On \eqref{iv:eq:K99:E94-1} this is \(aby=0\), on \eqref{iv:eq:K99:E94-2}
it is \(xab=0\), and on \eqref{iv:eq:K99:E94-3} it is \(xy=0\).
The local determinant-one derivative contractions
preserve \(\Omega_0\); the comparison to the
inherited original spin frame additionally carries
this \(P\) phase and the specified unit. 

The two projections of the common torus graph with the
semifree parent below carry these same source and point-line maps.

\par\medskip\noindent\emph{Every p=0 point-graph chart and its full line coefficient.}\phantomsection\label{iv:proof:K99:E97}

The base graph in \hyperref[iv:proof:K99:E91]{the point-section graph} admits a point-section description
on all four types of charts. For \(j=0,1,2\),
\begin{equation}\label{iv:eq:K99:E97-1}
P=xy,\quad p=x^jy^{j+1},\quad
 b=P^3/p=x^{3-j}y^{2-j},\quad
 e=p^2=x^{2j}y^{2j+2},\quad be=Q.
\end{equation}
In the last chart,
\begin{equation}\label{iv:eq:K99:E97-2}
P=x,\quad p=x^3a,\quad b=P^6=x^6,\quad e=a,
 \quad be=Q.
\end{equation}
These are the lifts of the point \(6G\)
to a Tate source-node chart \(ZW=Q\). Their
common-open transition is the single source period
\(b_{\rm last}=Qb_{\rm previous}\), with the exact
theta/line factor
\begin{equation}\label{iv:eq:K99:E97-3}
f_{P^6}(Z)=-ZP^{-6}f_{P^3/p}(Z).
\end{equation}
Both directions are therefore specified, including
the vertical \(P^{-6}\) factor.

For any of these displayed point pairs \((b,e)\),
the complete product identity near the source node is
\[
 b f_b(Z)=(b-Z)\mathcal E_{b,e},
\]
\begin{equation}\label{iv:eq:K99:E97-4}
\mathcal E_{b,e}=
 \frac{\prod_{\nu\ge1}
 (1-Q^{\nu-1}eZ)(1-Q^{\nu-1}bW)}
 {(1-Z)\prod_{\nu\ge1}
 (1-Q^\nu Z)(1-Q^{\nu-1}W)}.
\end{equation}
All factors are holomorphic and nonzero on the
indicated node neighbourhood; the product converges
there and has value one at its central node.
The section graph is obtained by blowing up
\((Z,b)\). Its strict-transform charts are
\begin{equation}\label{iv:eq:K99:E97-5}
Z=b\sigma,\quad \sigma W=e;\qquad
 b=Z\tau,\quad W=e\tau.
\end{equation}
Inserting \eqref{iv:eq:K99:E97-1} gives, respectively, the binomials
\[
\begin{array}{c|c|c}
 j&\sigma W=e& Z\tau=b\\ \hline
 0&\sigma W=y^2&Z\tau=x^3y^2\\
 1&\sigma W=x^2y^4&Z\tau=x^2y\\
 2&\sigma W=x^4y^6&Z\tau=x
\end{array}
\]
and the last chart has \(\sigma W=a\) and
\(Z\tau=x^6\). These equations, together with
the inverse base monomials in \hyperref[iv:proof:K99:E91]{the point-section graph}, are proper graph
projections preserving the exact original \(s,t\).
They locate every remaining section-node direction.
Repeated-factor resolutions use the specified
successive coordinate ideals, just as in \hyperref[iv:proof:K99:E94]{the ordered-factor resolution}.

The point section is \(\sigma=1\), respectively
\(\tau=1\). Use its meromorphic Cartier generators
\(e_\sigma=1/(\sigma-1)\) and
\(e_\tau=1/(\tau-1)\); the old \(O\) section is
outside this node chart. For the first three charts
the coefficient is
\(V_C=-U_6Z^{-2}f_b(Z)v_M\). Thus its precise
values on these generators are
\begin{equation}\label{iv:eq:K99:E97-6}
\begin{aligned}
 e_\sigma&\longmapsto
       U_6b^{-2}\sigma^{-2}\mathcal E_{b,e},\\
 e_\tau&\longmapsto
       -U_6Z^{-2}\tau^{-1}\mathcal E_{b,e}.
\end{aligned}
\end{equation}
For the last chart \(V_C=bU_6Z^{-3}f_b(Z)v_M\),
and the two values are
\begin{equation}\label{iv:eq:K99:E97-7}
e_\sigma\longmapsto
       -U_6b^{-2}\sigma^{-3}\mathcal E_{b,e},
 \qquad
 e_\tau\longmapsto U_6Z^{-2}\mathcal E_{b,e}.
\end{equation}
All powers in \eqref{iv:eq:K99:E97-6}--\eqref{iv:eq:K99:E97-7} are carried as Cartier
divisors. Their reciprocal maps have the opposite
specified line types. On the common open set,
\(\sigma=\tau^{-1}\), together with \eqref{iv:eq:K99:E97-3}, makes
the two coefficient expressions identical. At the
point/O coincidence \(p=P^3\), the separate smooth
source chart of \eqref{iv:eq:K99:E91-4} gives the full extending
Cartier isomorphism; the node charts in \eqref{iv:eq:K99:E97-5} do
not replace that chart.

The suspension line map on these charts is
also fixed without choosing a base scalar. In a
first-three-chart point frame put
\(\mu(Z)=-U_6Z^{-2}f_b(Z)\), so \(V_C=\mu(Z)v_M\).
The source arrow is \(Z\mapsto P^{-1}Z\), and
the full suspension in \hyperref[iv:proof:K99:E81]{the Tate morphism} is \(V_C\mapsto\lambda qK V_C\).
Its point-frame coefficient is consequently
\begin{equation}\label{iv:eq:K99:E97-8}
v_M\longmapsto
 \lambda qK\,P^{-2}
        \frac{f_b(Z)}{f_b(P^{-1}Z)}\,v_M.
\end{equation}
This is a typed map from the source line to its
line at the translated point, with the reciprocal
formula as inverse. In the last chart it is obtained
from the same \(\lambda qK\,\mu(Z)/\mu(P^{-1}Z)\)
formula using \(\mu=bU_6Z^{-3}f_b\); thus the
power there is \(P^{-3}\). Equation \eqref{iv:eq:K99:E97-3} supplies
the equality of the two frame descriptions.
The numerator and denominator are the target
and source Cartier sections, with their full theta
units in \eqref{iv:eq:K99:E97-4}.

The total-line corner construction below pulls back these
Cartier generators and their reciprocal coefficients along its
explicit parent maps.

\Needspace{10\baselineskip}
\par\medskip\noindent\emph{The chosen semifree p=0 resolution and its pullback.}\phantomsection\label{iv:proof:K99:E98}

For the compact comparison choose the following alternative
local resolution of \eqref{iv:eq:K99:E92-4}. \hyperref[iv:proof:K99:E94]{The ordered-factor resolution} is carried with all of its formulas.
In the cocharacter order \((X_C,Y_C,r,t)\), where
\(r=v(P)\), \(t=v(p)\), take the cone
\begin{equation}\label{iv:eq:K99:E98-1}
-r\le X_C\le0,\qquad -9r-t\le Y_C\le0,
 \qquad r,t\ge0.
\end{equation}
At height \(r+t=1\) its upper rectangle is
\([-1,0]\times[-9,0]\) and its lower edge is
\(A=(0,0,0,1)\), \(B=(0,-1,0,1)\).
For \(k=-9,\ldots,-1\), its eighteen upper triangles are
\[
 ((-1,k),(0,k),(-1,k+1)),\qquad
 ((0,k),(-1,k+1),(0,k+1)).
\]
Cone each to \(A\), and add
\begin{equation}\label{iv:eq:K99:E98-2}
\langle A,B,(-1,-9,1,0),(0,-9,1,0)\rangle.
\end{equation}
These nineteen cones are unimodular and triangulate
the cone \eqref{iv:eq:K99:E98-1}. Their dual matrices are the integral inverses of the displayed ray matrices. The period maps in \hyperref[iv:proof:K99:E92]{the zero-end periods} identify their
shared faces: \(H_1\) translates the valuation by
\((r,0)\), and \(K_0=K\) by \((0,9r+t)\);
the full units are still those of \eqref{iv:eq:K99:E92-2}.
The physical cocharacter is \((-1,1,0,0)\).
The first eighteen charts have weights \(0,0,1,-1\)
in an appropriate displayed order, and the last
has \(1,-1,1,-1\). These are local chart weights.

The morphism to the original binomial is explicit.
This cell uses the original chain representatives
\((i,j)=(-1,-1)\):
\begin{equation}\label{iv:eq:K99:E98-3}
x=PX_C,\quad y=X_C^{-1},\qquad
 U=P^9pY_C,\quad V=Y_C^{-1}.
\end{equation}
All four characters have nonnegative pairing with
every cone ray. Therefore the dual-semigroup maps
give holomorphic chart maps satisfying
\[
 xy=P,\qquad UV=P^9p=x^9y^9p.
\]
The fan support is exactly the normal affine
binomial cone defined by these inequalities.
Thus the chart maps are a proper toric refinement;
the valuation of a map from a discrete valuation
ring lies in a displayed cone, giving its extension
there, and the common face maps give the unique
extension. This also gives the inverse on the
dense torus.

The exact change of fundamental cell is
\(H_1^{-1}K_0^{-1}\), whose full coefficient arrow is
\begin{equation}\label{iv:eq:K99:E98-4}
(X_C,Y_C)\longmapsto
 \bigl(P^{-1}b^7X_C,(P^9p)^{-1}b^{-7}Y_C\bigr),
 \qquad d_0=b^{-6}.
\end{equation}
Thus the period translate includes genuine unit
powers as well as the two index shifts. On the
original source and full corrected line it becomes
\begin{equation}\label{iv:eq:K99:E98-5}
Z\longmapsto P^{-10}p^{-1}Z,\qquad
 V_C\longmapsto P^{31}p^3b^{-7}V_C.
\end{equation}
This is also the word \(B^7h^{-1}\):
\(B\) has source multiplier \(P^{-1}\) and line
multiplier \(P^4/b\), while \(h^{-1}\) has source
multiplier \(Q^{-1}\) and line multiplier \(R^3\).

In the binomial coordinates \eqref{iv:eq:K99:E98-3} the original
source and line coefficients themselves are
\begin{equation}\label{iv:eq:K99:E98-6}
Z=(yV)^{-1},\qquad V_C=s\Delta V_{\rm T}=y^4V^3.
\end{equation}
Consequently the full point-line arrows of \hyperref[iv:proof:K99:E97]{the zero-end point-line maps}
pull back to
\begin{equation}\label{iv:eq:K99:E98-7}
v_M=-\frac{y^2V}{U_6f_{P^3/p}(Z)}
 \quad\hbox{on the first three base charts},
 \qquad
 v_M=\frac{y}{P^6U_6f_{P^6}(Z)}
 \quad\hbox{on the last}.
\end{equation}
These are meromorphic coefficient expressions in
the specified Cartier frames, whose section-node
generators and reciprocal maps are \eqref{iv:eq:K99:E97-5}--\eqref{iv:eq:K99:E97-7}.
Their vertical powers have not been deleted.

The source-node reindex is also finite on
this fundamental cell. Put \(Q=P^3p\) and
\begin{equation}\label{iv:eq:K99:E98-8}
Z_k=Q^k/(yV),\qquad W_k=Q^{1-k}yV,\qquad
 Z_kW_k=Q.
\end{equation}
On \eqref{iv:eq:K99:E98-1} one has
\(-10r-t\le v(Z)\le0\), while \(v(Q)=3r+t\).
The inequalities
\[
 0\le-v(Z)\le10r+t\le4(3r+t)
\]
show that the five indices \(k=0,\ldots,4\)
suffice: choose \(k=\lceil-v(Z)/v(Q)\rceil\)
when \(v(Q)>0\). Its two node characters then
have nonnegative valuation. The case \(r=t=0\)
is the original torus. A whole four-cone may
require subdivision by the displayed source-height
inequalities; a single \(k\) is not imposed across
a cone whose endpoint rays require different values.
The source \(h^k\) arrow includes the line
factor \(R^{-3k}\).

For completeness, every point/source period reindex
used with \eqref{iv:eq:K99:E98-8} is governed by the full identity
\begin{equation}\label{iv:eq:K99:E98-9}
f_{Q^j b}(Q^kZ)
 =(-1)^jQ^{\,kj-j(j+1)/2}Z^j b^{\,k-j}f_b(Z),
 \qquad j,k\in\mathbb Z.
\end{equation}
It follows directly from the theta product, with
an integer exponent \(j(j+1)/2\). Together with
\eqref{iv:eq:K99:E97-4} it fixes the Cartier arrow on each of the
resulting source-node graphs, including all base
powers and signs.

The map relating the two p=0 resolutions is
the closure of the identity torus graph in their
fibre product over \eqref{iv:eq:K99:E92-4}, with its toric normalization.
Its two projections are the corresponding
dual-semigroup inclusions and are proper. The
period and physical maps commute with those
projections because their full unit multipliers
agree on the dense torus. 

The normalized local canonical form in the new
charts is the pullback of
\(dP\wedge dp\wedge d\log X_C\wedge d\log Y_C\);
all cone rays have canonical height \(r+t=1\).
The original volume still contains the full
factor \((2J_{ts}/a_{\rm T})P\), as in \eqref{iv:eq:K99:E94-9}.
The boundary comparison below carries this form, its unit
and the full point-line arrows through the common refinement.

\par\medskip\noindent\emph{The \(p=\infty\) point-line generator and generic end.}\phantomsection\label{iv:proof:K99:E93}

Write \(u=P/R\) and
\begin{equation}\label{iv:eq:K99:E93-1}
f=(1-u)^4c,\qquad c=\lambda_0qK u_s^{-4}.
\end{equation}
All factors in \(c\) are the full units of \hyperref[iv:proof:K99:E81]{the Tate morphism} and \hyperref[iv:proof:K99:E85]{the exceptional periods};
\(K\) inside this scalar denotes the line multiplier in \hyperref[iv:proof:K99:E81]{the Tate morphism}.
Denote the two periods here by \(\mathcal K=hB^2\)
and \(\mathcal L=h^{-1}B^{-3}\). With
\(V_C=s\Delta V_{\rm T}\), direct multiplication gives
\begin{equation}\label{iv:eq:K99:E93-2}
\begin{aligned}
 h:(Z,V_C)&\longmapsto(u^2R^3Z,R^{-3}V_C),\\
 B:(Z,V_C)&\longmapsto(u^{-1}R^{-1}Z,R^4fV_C),\\
 \mathcal K:(Z,V_C)&\longmapsto(RZ,R^5f^2V_C),\\
 \mathcal L:(Z,V_C)&\longmapsto(uZ,R^{-9}f^{-3}V_C).
\end{aligned}
\end{equation}
The identities \(h=\mathcal K^3\mathcal L^2\) and
\(B=\mathcal K^{-1}\mathcal L^{-1}\) carry every
unit. The period-basis determinant is minus one;
the raw character change \((Z,V)\mapsto(Z,Z^5/V)\)
also has determinant minus one. Both changes are carried.

The point-line frame at the generic \(u=0\) end is
determined by \hyperref[iv:proof:K99:E90]{the point-theta coefficient}. Here \(Q=u^2R^3\), \(P=uR\), and
the point lift after three source periods is
\(c_6=P^6/Q^3=R^{-3}\). The full theta shift is
\begin{equation}\label{iv:eq:K99:E93-3}
f_{P^6}(Z)=-\frac{Z^3}{Q^6c_6^3}f_{c_6}(Z).
\end{equation}
For \(V_{{\rm pt},R}=f_{R^{-3}}(Z)v_M\), it follows that
\begin{equation}\label{iv:eq:K99:E93-4}
V_C=-U_6u^{-6}R^{-3}V_{{\rm pt},R},\qquad
 T_{\rm reg}=u^{-6}V_C^{-1}
       =-U_6^{-1}R^3 V_{{\rm pt},R}^{-1}.
\end{equation}
Thus \(T=V_C^{-1}=u^6T_{\rm reg}\) is the exact
Cartier generator on the overlap. The regular coefficient
\(T_{\rm reg}\) is a nonzero coefficient of the dual point line on a closed \(R\)-annulus avoiding zero;
the \(u^6\) factor is carried as a vertical divisor.
The reciprocal of \eqref{iv:eq:K99:E93-4} is the specified inverse line
map. Its physical weight is minus one.

Put \(W=Z\). Since both periods fix \(u\), they act
on this regular coefficient by
\begin{equation}\label{iv:eq:K99:E93-5}
\begin{aligned}
 \mathcal K^{-1}(T_{\rm reg},W)
   &=(R^5f^2T_{\rm reg},R^{-1}W),\\
 \mathcal L(T_{\rm reg},W)
   &=(R^9f^3T_{\rm reg},uW).
\end{aligned}
\end{equation}
In particular \(h\) acts by \(R^3\) and \(B\) by
\(R^{-4}f^{-1}\) on the regular dual coefficient,
exactly as required by the point represented by \(R^{-3}\).

Use \(W_j=W/u^j\), \(W_j^\vee=u^{j+1}/W\), so
\(W_jW_j^\vee=u\). The period \(\mathcal K^{-1}\)
leaves \(j\) fixed and acts by \(R^{-1},R\) on the
normal coordinates. The period \(\mathcal L\) takes
\(j\) to \(j+1\) and is the identity on those two
coordinates, retaining its full multiplier \(R^9f^3\)
on \(T_{\rm reg}\). First quotient by the contracting
period \(R^5f^2\) of the nonzero \(T_{\rm reg}\)
coordinate, and then by the one-step chain translation.
This constructs the generic \(u=0\) end. The original
source \(I_2\) has \(h\)-shift two and \(B\)-shift minus
one by \eqref{iv:eq:K99:E93-2}. The physical circle is free: it translates
\(T_{\rm reg}\), and a stabilizer is excluded first
by the chain label and then by the strict modulus of
\(R^5f^2\). The following corner atlas extends these maps at \(R=0\),
with the complete \(\mathcal L\) source divisor.

\par\medskip\noindent\emph{An integral regular period fan at the \(p=\infty\) corner.}\phantomsection\label{iv:proof:K99:E95}

Use the regular point-line coefficient of \hyperref[iv:proof:K99:E93]{the infinity point-line frame},
\[
 V_{\rm reg}=u^6V_C,\qquad \mathcal K=hB^2,\qquad
 \mathcal J=hB.
\]
Their exact actions, before taking any logarithm, are
\begin{equation}\label{iv:eq:K99:E95-1}
\mathcal K:(V_{\rm reg},Z)\longmapsto
       (R^5f^2V_{\rm reg},RZ),\qquad
 \mathcal J:(V_{\rm reg},Z)\longmapsto
       (RfV_{\rm reg},R^2uZ).
\end{equation}
The identities \(h=\mathcal J^2\mathcal K^{-1}\),
\(B=\mathcal K\mathcal J^{-1}\) recover \eqref{iv:eq:K99:E93-2} with
every factor of \(f\). The character order
\((V_{\rm reg},Z)\) and the period order
\((\mathcal K,\mathcal J)\) both have determinant
minus one relative to the original orders. The
physical cocharacter is exactly \((1,0)\).

Let \(r,z\) denote the nonnegative valuations of
\(R,u\). The full valuation matrix of \eqref{iv:eq:K99:E95-1} is
\begin{equation}\label{iv:eq:K99:E95-2}
M(r,z)=r\begin{pmatrix}5&1\\1&2\end{pmatrix}
       +z\begin{pmatrix}0&0\\0&1\end{pmatrix},
 \qquad \det M=9r^2+5rz.
\end{equation}
Its first matrix is
\(4e_1e_1^{t}+e_2e_2^{t}+(e_1+e_2)(e_1+e_2)^t\).
The integral quadratic refinement is
\begin{equation}\label{iv:eq:K99:E95-3}
\phi(n_1,n_2)=5r\binom{n_1}{2}
             +(2r+z)\binom{n_2}{2}+rn_1n_2.
\end{equation}
For the two standard triangles in each lattice square
with diagonal \(e_1-e_2\), the three transverse slope
increments of its affine interpolation are \(r\),
\(4r\), and \(r+z\). They are nonnegative, and
positive when \(r>0\). This proves convexity of
that interpolation, including every lattice square.
Its dual cell at zero is the following hexagon:
\begin{equation}\label{iv:eq:K99:E95-4}
\begin{gathered}
 -5r\le X_1\le0,\qquad -2r-z\le X_2\le0,\\
 -4r\le X_1-X_2\le r+z,\\
 (0,0),\ (-4r,0),\ (-5r,-r),\
 (-5r,-2r-z),\ (-r,-2r-z),\ (0,-r-z).
\end{gathered}
\end{equation}
The area is \(9r^2+5rz\). The exact identity
\[
 \phi(n+\ell)-\phi(n)-\phi(\ell)=n^tM(r,z)\ell
\]
proves that the other cells are its translates by
\(M(r,z)\ell\), with the same face intersections.
Thus the cones over these cells, with the base
quadrant retained, form the specified period fan.

Here is a regular refinement with all primitive
vectors given explicitly. Order the lattice coordinates
as \((X_1,X_2,r,z)\). At \(r+z=1\), the lower edge
has vertices
\[
 A=(0,0,0,1),\qquad B=(0,-1,0,1).
\]
The upper polygon is the six vertices in \eqref{iv:eq:K99:E95-4}
with \(r=1,z=0\), embedded at \((r,z)=(1,0)\).
Triangulate that polygon by the eighteen contained
unit triangles of the integer square grid with
slope-one diagonals. Cone each to \(A\). Add
\[
 \langle A,B,(j,-2,1,0),(j+1,-2,1,0)\rangle,
       \quad j=-5,-4,-3,-2,
\]
and
\begin{equation}\label{iv:eq:K99:E95-5}
\langle A,B,(-1,-2,1,0),(0,-1,1,0)\rangle.
\end{equation}
These are the twenty-three cones of the refinement.
They triangulate the full Cayley polytope: the
facets not containing \(A\) are the upper polygon,
the lower horizontal edge joined to \(B\), and
the one remaining diagonal edge joined to \(B\).
Every displayed four-column determinant has absolute
value one.

The exact shared-face maps are
\begin{equation}\label{iv:eq:K99:E95-6}
\begin{aligned}
 T_{\mathcal K}(X_1,X_2,r,z)
   &=(X_1+5r,X_2+r,r,z),\\
 T_{\mathcal J}(X_1,X_2,r,z)
   &=(X_1+r,X_2+2r+z,r,z).
\end{aligned}
\end{equation}
Across the vertical face the two lower endpoints
are unchanged and both cells use the same \(A\)
diagonal. Across the horizontal face,
\(T_{\mathcal J}\) takes the other cell\textquotesingle s \(B\)
to the present \(A\) and takes its four unit edge
pieces to these same four pieces. Across the
diagonal face \(T_{\mathcal K}T_{\mathcal J}^{-1}\)
takes the other \(A\) to this \(B\) and identifies
the single unit edge. The three-ray face sets are identified by these same maps.
Thus all translated regular cones meet through the
same regular faces.

For a cone with primitive column matrix \(N_\sigma\),
its affine chart has coordinates
\begin{equation}\label{iv:eq:K99:E95-7}
z_i=V_{\rm reg}^{a_i}Z^{b_i}R^{c_i}u^{d_i},
 \qquad
 (a_i,b_i,c_i,d_i)=\text{row}_i(N_\sigma^{-1}).
\end{equation}
The inverse monomial map is given by \(N_\sigma\);
its determinant is a unit. On a common face the ring arrow is the
inclusion of the corresponding dual-cone
semigroups, equivalently these monomial identities
after the face characters are inverted. The \(\mathcal K,\mathcal J\) arrows multiply \eqref{iv:eq:K99:E95-7}
by the full integer powers of \(f\) specified by
\eqref{iv:eq:K99:E95-1}, as well as the displayed \(R,u\) monomials.
Since \(f\) is a base unit, these are holomorphic
unit factors on the charts. Their inverses are the
reciprocal full factors. This lifts the periods, not only their valuations.

All twenty-three charts have zero total physical
weight. Twenty-two have two zero weights and normal
weights \(1,-1\); the remaining chart has
\((-1,1,-1,1)\), in its stored ray order. These
are chartwise statements, before any global orbit
or fixed-component count. The base characters
\(R,u\) pull back to the products specified by the
third and fourth rows of \(N_\sigma\), so the
original functions \(P=uR\) and
\((s,t_{\rm base})\) are carried exactly.

The source-node morphism can also be given on the
whole fundamental cell before further section
refinements. Use the source period and put
\begin{equation}\label{iv:eq:K99:E95-8}
Z'=QZ,\qquad W'=Z^{-1},\qquad Z'W'=Q=R^3u^2.
\end{equation}
Every cone ray has \(b+3r+2z\ge0\) and \(-b\ge0\),
so both expressions are regular monomials on every
chart. The source period is \(h\), with its line factor \(R^{-3}\); this factor remains in
the point-line comparison below.

One lift of the point \(6G\) in the source-node cover is
\begin{equation}\label{iv:eq:K99:E95-9}
(Z'_6,W'_6)=(u^2,R^3).
\end{equation}
This lift need not lie in the chosen fundamental cone. The
second lift and its full source/line transition are given in \hyperref[iv:proof:K99:E99]{the two point lifts} below.
The full theta identity, with both source point and
section shifted by the same \(Q\), gives
\begin{equation}\label{iv:eq:K99:E95-10}
V_{\rm reg}
   =U_6\,\frac{u^2}{Z'}\,f_{u^2}(Z')v_M.
\end{equation}
In \eqref{iv:eq:K99:E95-10}, \(V_{\rm reg}\) is the original coefficient
pulled into that source-node expression; the \(h\)
target coefficient is \(R^{-3}V_{\rm reg}\). Both are carried. Near \(Z'=W'=R=u=0\),
\begin{equation}\label{iv:eq:K99:E95-11}
u^2 f_{u^2}(Z')=(u^2-Z')\mathcal E,\qquad
 \mathcal E=
 \frac{\prod_{\nu\ge1}
 (1-R^{3\nu}u^{2\nu-2}Z')
 (1-Q^{\nu-1}u^2W')}
 {(1-Z')\prod_{\nu\ge1}
 (1-Q^\nu Z')(1-Q^{\nu-1}W')}.
\end{equation}
This is a convergent analytic unit with value one.
Thus the point graph is the blowup ideal
\((Z',u^2)\), whose two strict-transform charts
are
\begin{equation}\label{iv:eq:K99:E95-12}
Z'=u^2\sigma,\quad \sigma W'=R^3;\qquad
 u^2=Z'\tau,\quad W'=R^3\tau.
\end{equation}
The section has \(\sigma=1\), respectively
\(\tau=1\). In the second chart its Cartier
generator \(1/(\tau-1)\) is sent by \eqref{iv:eq:K99:E95-10}
to the nonzero frame \(U_6\mathcal E\).
In the first chart \(1/(\sigma-1)\) is sent
to \(-U_6\mathcal E/\sigma\), and the reciprocal
\(\sigma=\tau^{-1}\) is the exact transition.
The full vertical \(\sigma\) factor is carried.
These are the point-line Cartier arrows on both strict-transform
charts. Their pullbacks and inverses are used on the finite marked
source graphs in the boundary comparison below.

Finally the original source volume retains its
exceptional factor here too. Changing from
\((P,R;Z,V_{\rm T})\) to
\((R,u;V_{\rm reg},Z)\) reverses both displayed
orders, while base-dependent Cartier differentials
wedge to zero. Consequently
\begin{equation}\label{iv:eq:K99:E95-13}
\mathcal V_{\rm orig}
  =\frac{2J_{ts}}{a_{\rm T}}\,R\,
        dR\wedge du\wedge d\log V_{\rm reg}
                         \wedge d\log Z.
\end{equation}
The regular cones have canonical height \(r+z=1\).
They carry this additional \(R\) divisor and its
phase in comparison with the original spin frame.
The boundary comparison uses this original determinant frame
and the full point-line and cap arrows.

\par\medskip\noindent\emph{The p=1 corner with both periods.}\phantomsection\label{iv:proof:K99:E96}

Put \(v=p-1\) and carry the coefficient from \hyperref[iv:proof:K99:E88]{the one-end chain}:
\(W_C=s\Delta ZV_{\rm T}\). For \(N=4\), the full
periods are
\begin{equation}\label{iv:eq:K99:E96-1}
h:(Z,W_C)\longmapsto(P^3pZ,p^{-2}W_C),\qquad
 B:(Z,W_C)\longmapsto(P^{-1}Z,P^3v^4cW_C).
\end{equation}
Their ordinary source/line functions are the same
functions as in \hyperref[iv:proof:K99:E81]{the Tate morphism}; the annular cap map is \hyperref[iv:proof:K99:E77]{the reference annular map}.
The point coefficient is
\begin{equation}\label{iv:eq:K99:E96-2}
P^3W_C=pU_6 f_{p^{-2}}(Z)v_M.
\end{equation}
This is \eqref{iv:eq:K99:E90-9} multiplied by \(P^3Z\).
Its full \(P^3\) Cartier factor is carried; on
\(p=1\) the specified point/O arrow is \eqref{iv:eq:K99:E91-4} with
\(b_2=p^{-2}\), whose restriction is the identity.

For the source chain and line chain set
\[
 x_i=Z/P^i,\quad y_i=P^{i+1}/Z,\qquad
 U_j=W_C/(P^3v^4)^j,\quad
 V_j=(P^3v^4)^{j+1}/W_C.
\]
They have the exact equations and period maps
\begin{equation}\label{iv:eq:K99:E96-3}
x_iy_i=P,\qquad U_jV_j=P^3v^4=x_i^3y_i^3v^4,
\end{equation}
\begin{equation}\label{iv:eq:K99:E96-4}
\begin{aligned}
 h:(i,j;x,y,U,V)&\longmapsto
     (i+3,j;px,p^{-1}y,p^{-2}U,p^2V),\\
 B:(i,j;x,y,U,V)&\longmapsto
     (i-1,j+1;x,y,cU,c^{-1}V).
\end{aligned}
\end{equation}
The finite index of these two index vectors is three.
These are the chronological periods, including
the source component movement; the two generators are exactly the displayed \(h,B\).

Resolve the binomial in \eqref{iv:eq:K99:E96-3} by its ordered factors:
three copies of \(x\), three of \(y\), and four of
\(v\). The same explicit successive blowup construction
as in \hyperref[iv:proof:K99:E94]{the ordered-factor resolution} yields ten smooth charts. For \(k=0,1,2\),
the first six charts are
\begin{equation}\label{iv:eq:K99:E96-5}
\begin{aligned}
 x=ab,\quad U=x^ka,\quad
 V=x^{2-k}y^3v^4b
   &\quad(a,b,y,v),\\
 y=ab,\quad U=x^3y^ka,\quad
 V=y^{2-k}v^4b
   &\quad(x,a,b,v).
\end{aligned}
\end{equation}
For \(k=0,1,2,3\), the remaining four charts are
\begin{equation}\label{iv:eq:K99:E96-6}
v=ab,\quad U=x^3y^3v^ka,\quad V=v^{3-k}b
        \quad(x,y,a,b).
\end{equation}
Each is a strict-transform chart of a specified
projective blowup, so their union is a smooth proper
graph over \eqref{iv:eq:K99:E96-3}. On all charts the physical action
has exactly two zero weights and normal weights
\(1,-1\).

The lifted \(h\) unit multipliers in the coordinate
orders displayed in \eqref{iv:eq:K99:E96-5}--\eqref{iv:eq:K99:E96-6} are
\begin{equation}\label{iv:eq:K99:E96-7}
(p^{-k-2},p^{k+3},p^{-1},1),\qquad
 (p,p^{k-5},p^{4-k},1),\qquad
 (p,p^{-1},p^{-2},p^2),
\end{equation}
respectively. The lifted \(B\) multiplies \(a,b\)
by \(c,c^{-1}\) and fixes the other two coordinates,
besides its index shift in \eqref{iv:eq:K99:E96-4}. Every map is
obtained by substitution in the displayed monomials;
the inverse uses the reciprocal units and opposite
index shift. In particular the full \(H_2=hB^3\)
square is carried.

On the source overlap \(x'=1/y,\ y'=xy^2\), the
first type \(k\) maps to the next second type \(k\)
by
\begin{equation}\label{iv:eq:K99:E96-8}
a'=y^{3-2k}a,\qquad b'=y^{2k-1}b.
\end{equation}
On each \(v\)-factor chart \(a'=a,b'=b\).
The \(U,V\) expressions agree exactly. As in \hyperref[iv:proof:K99:E94]{the ordered-factor resolution},
all remaining overlap centres are principal ideals;
line-chain overlaps are unchanged. Thus these are
period-equivariant graph charts on the full
two-chain cover.

In the source representatives \(i=0,1,2\), the
underlying Tate node map is
\begin{equation}\label{iv:eq:K99:E96-9}
Z_0=P^ix_i,\qquad
 W_0=P^{2-i}p\,y_i,\qquad Z_0W_0=Q=P^3p.
\end{equation}
Both coordinates are regular monomials on the graph
charts. The three representatives and the \(B\) arrow carry every source component.
The point and tensor line frames on their common
open sets are \eqref{iv:eq:K99:E96-2} and \eqref{iv:eq:K99:E91-4}; their vertical \(P\)
divisors remain part of the line comparison.

For the normalized local volume
\(\Omega_1=dx\wedge dy\wedge dv\wedge dU/U\),
the three chart types again have signs minus, plus,
minus in their displayed complex coordinate orders.
The original volume is
\begin{equation}\label{iv:eq:K99:E96-10}
\mathcal V_{\rm orig}
     =(2J_{ts}/a_{\rm T})\,P\,\Omega_1.
\end{equation}
Both the \(P\) canonical divisor and the full
\(P^3\) point-line factor in \eqref{iv:eq:K99:E96-2} remain in the
inherited spin and Euler-line comparison. The following common refinement carries these local corner
maps through the full period identifications.

\item \emph{A common regular comparison and its boundary maps.}\label{iv:proof:K99:part-common}

\par\medskip\noindent\emph{Domain, characters, and the complete period arrows.}\phantomsection\label{iv:proof:K99:CF1}

We use the functions of \hyperref[iv:proof:K99:E81]{the Tate morphism} and \hyperref[iv:proof:K99:E85]{the exceptional periods}. Thus \(R=pP\), \(p\ne0,1,\infty\), \(b=(p-1)^{-4}c^{-1}\), and \(c=\lambda _0qK u_s^{-4}\). On a relatively compact open set of this exceptional parameter curve, \(p\), \(b\), and their inverses are holomorphic and bounded after the transverse \(P\)-disc has been made small. Every coefficient below is this full analytic function.

The zero-end characters are \((X_C,Y_C)\), the one-end characters are \((Z,W_C)\), and the infinity-end characters are \((V_{\rm reg},Z)\). Their arrows on the common torus are
\begin{equation}\label{iv:eq:K99:CFa}
Z=X_CY_C,\qquad W_C=X_C^{-3}Y_C^{-2},\qquad
 V_{\rm reg}=p^{-6}X_C^{-4}Y_C^{-3}
             =p^{-6}W_C/Z.
\end{equation}
The character matrices from the zero and one charts to the common infinity characters are respectively
\[
 A_{\infty0}=\begin{pmatrix}-4&-3\\1&1\end{pmatrix},\qquad
 A_{\infty1}=\begin{pmatrix}-1&1\\1&0\end{pmatrix}.
\]
The inverse matrices are
\(A_{\infty0}^{-1}=\left(\begin{smallmatrix}-1&-3\\1&4\end{smallmatrix}\right)\)
and \(A_{\infty1}^{-1}=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\).
Including the coefficient \(p^{-6}\), the inverse character maps are
\[
 X_C=p^{-6}V_{\rm reg}^{-1}Z^{-3},\qquad
 Y_C=p^6V_{\rm reg}Z^4,\qquad W_C=p^6V_{\rm reg}Z.
\]
Both compositions are the identity by multiplication of these monomials.

In the zero-end period basis \((H_1,K_0)=(B^{-1},hB^{-6})\), the maps are
\[
 H_1(X_C,Y_C)=(Pb^{-1}X_C,bY_C),\qquad
 K_0(X_C,Y_C)=(b^{-6}X_C,P^9p\,b^6Y_C).
\]
Consequently \(K=hB^2=H_1^{-8}K_0\) and
\(J=hB=H_1^{-7}K_0\) have the following common-character maps:
\begin{equation}\label{iv:eq:K99:CFb}
K(V_{\rm reg},Z)=(P^5p^{-3}b^{-2}V_{\rm reg},PpZ),\qquad
 J(V_{\rm reg},Z)=(Pp^{-3}b^{-1}V_{\rm reg},P^2pZ).
\end{equation}
The one-end maps are \(h:(Z,W_C)\mapsto(P^3pZ,p^{-2}W_C)\) and
\(B:(Z,W_C)\mapsto(P^{-1}Z,P^3b^{-1}W_C)\). Substitution in \eqref{iv:eq:K99:CFa} gives exactly \eqref{iv:eq:K99:CFb}. The integer period matrices are
\[
 C_{\infty0}=\begin{pmatrix}-8&-7\\1&1\end{pmatrix},\quad
 C_{\infty1}=\begin{pmatrix}1&1\\2&1\end{pmatrix},\quad
 M_0=\begin{pmatrix}1&0\\0&9\end{pmatrix},\quad
 M_1=\begin{pmatrix}3&-1\\0&3\end{pmatrix}.
\]
Direct multiplication gives
\begin{equation}\label{iv:eq:K99:CFc}
A_{\infty0}M_0C_{\infty0}
 =A_{\infty1}M_1C_{\infty1}
 =M=\begin{pmatrix}5&1\\1&2\end{pmatrix},\qquad \det M=9.
\end{equation}
This equality is the comparison of the period lattices, with the units supplied by \eqref{iv:eq:K99:CFb}.

The infinity-end model was originally written with height character \(R\).
Its height arrow here is \(R=pP\). We explicitly keep this factor in every infinity-parent chart below.

\par\medskip\noindent\emph{The three parent fans and their finite overlay.}\phantomsection\label{iv:proof:K99:CF2}

The zero-end parent is the 19-cone model of \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}. On the generic exceptional overlap its upper triangles, before applying \(A_{\infty0}\), are
\[
 ((-1,k),(0,k),(-1,k+1)),\quad
 ((0,k),(-1,k+1),(0,k+1)),\qquad -9\le k\le-1.
\]
The full four-dimensional model maps to the original binomial cell by
\[
 x=PX_C,\quad y=X_C^{-1},\quad U=P^9pY_C,\quad V=Y_C^{-1},
 \qquad xy=P,\quad UV=P^9p.
\]
The upper triangles here specify its generic face. The ordered-factor resolution and this semifree resolution are related by the proper torus-graph projections in \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}.

For the one-end fan there are three source cells \(i=0,1,2\). In each, the six triangles in the \((Z,W_C)\) valuation plane are
\[
 ((i+1,k+1),(i+1,k),(i,0)),\quad
 ((i+1,3),(i,k+1),(i,k)),\qquad k=0,1,2.
\]
We apply \(A_{\infty1}\) to these vertices. The full parent torus height remains \(P\). In particular, the separate Cartier identity \(P^3W_C=pU_6f_{p^{-2}}v_M\) is carried in \hyperref[iv:proof:K99:E96]{the one-end factor fan}; the character \(W_C\) is the one in that identity.

The infinity parent is the 18-triangle upper face of \hyperref[iv:proof:K99:E95]{the infinity period fan}. Its fundamental hexagon, in the common valuation plane at height one, is
\begin{equation}\label{iv:eq:K99:CFd}
H=\operatorname{conv}\{(0,0),(-4,0),(-5,-1),(-5,-2),
                         (-1,-2),(0,-1)\}.
\end{equation}
Its area is nine. Opposite faces are paired by \(K\), \(J\), and \(KJ^{-1}\), with translations \((5,1)\), \((1,2)\), and \((4,-1)\). Every parent triangle is translated by the lattice \(M\mathbb Z^2\). The zero-end parallelogram and the one-end parallelogram have area nine and are fundamental domains for that same lattice by \eqref{iv:eq:K99:CFc}.

Construct their overlay inside \(H\) by rational polygon clipping.
For a parent triangle \(Q\), the extrema of \(M^{-1}(H-Q)\)
bound all period translates meeting \(H\); enumerate precisely that
finite integer range. Every coordinate and intersection is rational. It first intersects all relevant zero-parent translates with the infinity triangles, obtaining 144 polygons, then intersects those polygons with every relevant one-parent translate, obtaining 186 polygons. The sum of the polygon areas is nine. Boundary vertices are closed under every period identification before triangulation. Order each infinity triangle by its three ray columns and exchange the last two when its determinant is negative. This permutation reverses its ordered determinant and leaves its cone unchanged.

Order the vertices of each polygon counterclockwise from its
lexicographically least vertex and triangulate from that vertex.
The resulting 294 primitive three-cones have maximal determinant nine. Their determinants are computed in the common lattice
\(\mathbb Z^3=\mathbb Z\langle V_{\rm reg},Z,P\rangle^\vee\).
A rational vertex \((a,b)\) determines the primitive positive-height vector on \((a,b,1)\); its height is carried.

Order the ray triples lexicographically, exchanging the last two
columns when needed to give positive determinant. Choose the least cone
of determinant \(d>1\), and enumerate the finite group
\(M_C^{-1}\mathbb Z^3/\mathbb Z^3\). Its generators are the three columns of
\(M_C^{-1}\), reduced in the half-open unit cube, and the enumeration has exactly \(d\) elements. Each nonzero residue gives an integral point
\(v=\sum q_i v_i\), \(0\le q_i<1\), which is divided by its positive common integer divisor to give a primitive ray. Recompute the coefficients of each primitive ray in that cone.
Choose the lexicographically least tuple consisting of the maximum
coefficient, their sum, the ray height and the ray. The coordinate bounds of \(M^{-1}(H-H)\), obtained from its
36 vertex differences, are \([-10/9,10/9]\) and
\([-13/9,13/9]\). Thus the integer range \([-2,2]^2\)
contains every period image meeting \(H\), both for vertex closure
and for inserted rays. Insert all such images and subdivide every
containing cone. Each of the 40 generic boundary edges has one
period-translate partner, with the corresponding full coefficient map.

In every changed cone the new ray has coefficients in \([0,1)\), and every nonzero coefficient produces a new cone whose determinant is that coefficient times the old determinant. The finite enumeration checks these integral inequalities at every insertion. Thus each changed determinant is strictly smaller. The multiset of positive determinants decreases in the well-founded multiset order. For the present input the complete calculation uses 93 insertions and terminates with 480 cones, all of determinant one.

There are exactly 700 interior two-faces, each incident to two cones, and 40 boundary two-faces, each incident to one cone. All three periodic boundary face sets match after their indicated integer shear. The sum of the final rational triangle areas remains nine. The parent triangulations partition their supports. Intersections
therefore have disjoint interiors. Triangulating each intersection and
then applying the described star subdivisions preserves that property
and the total support. Closing every inserted ray under its periods
preserves all paired boundary subdivisions. This proves that the cones
form a periodic common regular fan.
The programs table in \cref{iv:programs} lists the implementation
of this finite construction, its parent maps and the normal
calculations below.

\par\medskip\noindent\emph{Holomorphic chart maps with all units.}\phantomsection\label{iv:proof:K99:CF3}

Let \(N\) be the matrix whose columns are the three primitive rays of a common cone, ordered with determinant \(+1\). Its chart is \(\mathbb C^3\) with coordinates \(\theta=(\theta_1,\theta_2,\theta_3)\), over the \(p\)-domain, and its torus character map is
\[
 (V_{\rm reg},Z,P)=\theta^N.
\]
Here a row of a matrix is the exponent vector of the corresponding character. The map to the transverse parameter is \(P=\prod\theta_i^{h_i}\), where \(h_i>0\) are the ray heights.

Let \(N_0\) be the columns of the translated zero parent containing this cone, and let \((i,j)\) be that parent\textquotesingle s \(K^iJ^j\) translate. In the common character order, the parent\textquotesingle s complete unit exponents are
\begin{equation}\label{iv:eq:K99:CFe}
d_p=(-6-3i-3j,\ i+j,\ 0)^t,\qquad
 d_b=(-2i-j,\ 0,\ 0)^t.
\end{equation}
Its chart map is
\begin{equation}\label{iv:eq:K99:CFf}
\theta_0
 =p^{-N_0^{-1}d_p}b^{-N_0^{-1}d_b}
       \theta^{\,N_0^{-1}N}.
\end{equation}
For every common chart the nine entries of \(N_0^{-1}N\) are nonnegative integers, and its six unit exponents are the two displayed inverse-matrix vectors. The same formula, using its source cell and parent matrix \(N_1\), gives the one-parent chart map. Their determinants have absolute value one, and multiplication by the parent character matrices recovers \eqref{iv:eq:K99:CFa} and \eqref{iv:eq:K99:CFb} exactly. The coefficients are the holomorphic units \(p,b\), evaluated at the common monomial \(P\).

For the infinity parent let \(N_\infty\) denote its ordered upper-triangle matrix. Its native character tuple is \((V_{\rm reg},Z,R)\). Therefore its full map is
\begin{equation}\label{iv:eq:K99:CFg}
\theta_\infty
 =p^{\,N_\infty^{-1}(0,0,1)^t}
       \theta^{\,N_\infty^{-1}N}.
\end{equation}
The infinity unit vector in \eqref{iv:eq:K99:CFg} is essential: substitution yields the third native character \(R=pP\). Each monomial exponent in \eqref{iv:eq:K99:CFg} is also a nonnegative integer.

These are holomorphic morphisms of the chart spaces over the parameter arrows. They agree on chart intersections because their character expressions agree on the dense torus and are holomorphic. The inverse torus maps are given by the integral inverse character matrices and the inverse units. The common fan refines every parent cone, so the morphisms to each parent toric model are proper: the inverse image of an affine parent cone is the finite subfan whose union is that cone, and a valuation vector in it lies in at least one of these charts; the dense-torus map and separated chart gluing give uniqueness. This argument also applies after base extension by the \(p\)-domain, since the coefficients in \eqref{iv:eq:K99:CFf} and \eqref{iv:eq:K99:CFg} are invertible there.

The period lifts are obtained by inserting the full coefficient vectors in \eqref{iv:eq:K99:CFb} in the same inverse-matrix formula. They preserve \(P,p\), are holomorphic isomorphisms between the translated charts, and satisfy the commuting \(K,J\) relations literally. The matching face sets therefore provide the generic periodic chart identifications, including their units.

\par\Needspace{10\baselineskip}\medskip\noindent\emph{Source arrow, multiplicities, physical weights, and canonical divisor.}\phantomsection\label{iv:proof:K99:CF4}

On \(H\) one has \(-2h\le y\le0\), where \(y\) is the exponent of \(Z\). Hence the source chart
\begin{equation}\label{iv:eq:K99:CFh}
Z_1=QZ=pP^3Z,\qquad W_1=Z^{-1},\qquad Z_1W_1=Q=pP^3
\end{equation}
is holomorphic on every common cone. Its exponent rows are
\((0,1,3)N\) and \((0,-1,0)N\), both nonnegative, and the first coordinate has the full coefficient \(p\). These are the two exponent rows and coefficient on every cone. They satisfy the product equation exactly. Period face maps on this source chart are the restrictions of the translations \eqref{iv:eq:K99:CFb}.

For the point \(6G\), the representative \(Z=p^{-2}\) gives
\[
 (Z_1,W_1)=(P^3/p,p^2).
\]
The adjacent representative \(Z=R^{-3}\) gives
\((Z_1,W_1)=(p^{-2},R^3)\). Their representatives differ by the \(h\)-period \(Q\); their point-line transition remains the theta/Cartier transition of \hyperref[iv:proof:K99:E91]{the point-section graph}. Near \(W_1=1\) the first representative gives the point/O coincidence ideal
\((W_1-1,p^2-1)\), with the exact units from inversion \(Z=W_1^{-1}\).
The second representative lies in the adjacent source chart. These two coordinate lifts are not combined into one chart without that period map.

The physical circle scales \(V_{\rm reg}\) with weight \(+1\) and fixes \(Z,P,p\). Its weights in a common chart are exactly
\(N^{-1}(1,0,0)^t\), as three integers. Several charts have weights with absolute value greater than one; the largest absolute value in this list is two. The common model therefore requires the finite-isotropy normal contributions in any later characteristic calculation.

The primitive heights range from one through six. The parameter equation is the displayed monomial \(P=\theta^h\); these are the original parameter multiplicities.

Finally, \hyperref[iv:proof:K99:E94]{the ordered-factor resolution} gives the original canonical form in the source/Cartier frame as a nowhere-zero unit times
\[
 P\,dP\wedge dp\wedge d\log Z\wedge d\log V_{\rm reg}.
\]
Using \(dP=P\,d\log P\) and \(\det N=1\), its coefficient in a common coordinate volume form is a nowhere-zero unit times
\(\prod\theta_i^{2h_i-1}\), with the fixed ordering sign. Thus every original-canonical order is \(2h_i-1\). Formula \eqref{iv:eq:K99:CFg} preserves the same form through \(R=pP\). These divisor orders are carried for the later determinant-line calculation; the external determinant comparison uses these same orders.

\par\medskip\noindent\emph{The two point lifts on the generic common fan.}\phantomsection\label{iv:proof:K99:E99}

Use the common fan constructed above.
Its common character order is \((V_{\rm reg},Z,P)\).
The infinity charts carry the additional unit
\(R=pP\) in their parent monomial maps. Every
common cone has the source characters
\begin{equation}\label{iv:eq:K99:E99-1}
Z_1=pP^3Z=QZ,\qquad W_1=Z^{-1},\qquad
 Z_1W_1=Q.
\end{equation}
Both exponent rows are nonnegative on all 480 regular
cones, and the \(p\) coefficient in \(Z_1\) is carried. The primitive heights, physical weights and canonical orders are \(h_i\), \(N^{-1}\delta\) and \(2h_i-1\), respectively. The native four-dimensional corner maps are constructed next.

There are two useful lifts of the point \(6G\).
Writing \(b=p^{-2}\), they are
\begin{equation}\label{iv:eq:K99:E99-2}
\begin{array}{c|c|c}
 \hbox{old }Z\hbox{ representative}
     &Z_1&W_1\\ \hline
 R^{-3}=P^6/Q^3 &p^{-2}&R^3\\
 p^{-2}=P^6/Q^2 &P^3/p&p^2 .
\end{array}
\end{equation}
The second is the representative on the \(v(Z)=0\)
edge of the common fundamental cell. The first and
second are related by the \(h\) arrow
\begin{equation}\label{iv:eq:K99:E99-3}
(Z_1,W_1,V_{\rm reg})\longmapsto
       (QZ_1,Q^{-1}W_1,R^{-3}V_{\rm reg}).
\end{equation}
This includes its full physical line coefficient.

The point/O graph on the second branch is therefore
the ideal
\begin{equation}\label{iv:eq:K99:E99-4}
(W_1-1,p^2-1),
\end{equation}
which carries both \(p=1\) and \(p=-1\).
The exact theta inversion is
\begin{equation}\label{iv:eq:K99:E99-5}
f_b(W_1^{-1})=b^{-1}f_{b^{-1}}(W_1).
\end{equation}
Using \eqref{iv:eq:K99:E90-9} and \(V_{\rm reg}=p^{-6}V_C\), it gives
\begin{equation}\label{iv:eq:K99:E99-6}
V_{\rm reg}
    =R^{-3}U_6\,W_1 f_{p^2}(W_1)\,v_M.
\end{equation}

Near \(W_1=1\), write the full theta unit as
\[
 f_{p^2}(W_1)
  =\frac{W_1-p^2}{p^2(W_1-1)}\,\mathcal E_O .
\]
The Cartier generator
\((W_1-1)/(W_1-p^2)\) is taken by \eqref{iv:eq:K99:E99-6} to
\begin{equation}\label{iv:eq:K99:E99-7}
R^{-3}U_6\,W_1p^{-2}\mathcal E_O.
\end{equation}
The factor \(R^{-3}\) is the vertical
generator. The remaining factor and its reciprocal
extend through both point/O coincidences. Under
\(Z=W_1^{-1}\), the original smooth-section
generator transforms by
\begin{equation}\label{iv:eq:K99:E99-8}
\frac{Z-1}{Z-b}
   =p^2\frac{W_1-1}{W_1-p^2},
\end{equation}
so the source inversion and its Cartier unit are
specified separately. This proves the complete
local line-arrow dictionary on the generic common
fan, without putting the other node-branch lift
inside its fundamental cell.

The next corner refinements carry these point-line maps on
the punctured collision boundary. Their original canonical
factors enter the determinant comparison below.

\par\medskip\noindent\emph{Cayley corner refinements of the generic common fan.}\phantomsection\label{iv:proof:K99:E100}

Extend the common fan to the native zero and infinity domains.
Its generic lattice is ordered by \((V_{\mathrm{reg}},Z,P)\), and its two positive periods have valuation columns \((5,1)\) and \((1,2)\). The construction below uses the native corner coordinate first, then carries its complete map into these common characters.

For a generic cone with zero-parent translate \((i,j)\), subtract
\(((5i+j)h,(i+2j)h)\) from each ray \((X,Y,h)\) and apply
\begin{equation}\label{iv:eq:K99:E100-1}
A_{\infty0}^{-1}=
 \begin{pmatrix}-1&-3\\1&4\end{pmatrix}.
\end{equation}
The resulting primitive rays lie in the specified upper triangle of \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}. Exact deduplication gives 480 regular three-cones, with total upper area \(9\). The source of the common-coordinate map is the native torus \((X_C,Y_C,P,p)\). Its full character matrix is
\begin{equation}\label{iv:eq:K99:E100-2}
\begin{pmatrix}
 -4&-3&5i+j&-6-3i-3j\\
 1&1&i+2j&i+j\\
 0&0&1&0\\
 0&0&0&1
 \end{pmatrix},
 \qquad
 \text{unit column for }b=
 \begin{pmatrix}-2i-j\\0\\0\\0\end{pmatrix}.
\end{equation}
Thus the powers of the corner coordinate \(p\) remain monomials, while
\(b=(p-1)^{-4}c^{-1}\) is the stated nonzero unit on this native zero-end domain. Formula \eqref{iv:eq:K99:E100-2} is the complete forward map of the \(K^iJ^j\) parent translate; its inverse is the inverse integral matrix with the corresponding inverse unit. It restricts on \(v(p)=0\) to the exact generic parent arrow.

Put
\[
 A=(0,0,0,1),\qquad B=(0,-1,0,1).
\]
Cone every zero-end upper three-cone with this same native \(A\).
The subdivided bottom edge \(Y=-9h\) has ten two-cones; cone each with \(A,B\).
The result has \(480+10=490\) four-cones. Every determinant is \(\pm1\).
For an upper cone this determinant is, up to sign, the determinant of its three upper rays. For a bottom edge with primitive rays \(v,w\), the four-determinant equals, up to sign,
\(\det((v_X,v_h),(w_X,w_h))\). The ten outputs all have absolute value one. Each new cone lies in the original cone of \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}: the exact parent coordinate matrix \(N_{\mathrm{old}}^{-1}N_{\mathrm{new}}\) has nonnegative integral entries.

These maps give a proper toric refinement of the complete corner fan of \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}. One can check support without a drawing: intersect every cone with \(h+t=1\), and give a four-cone the exact volume
\begin{equation}\label{iv:eq:K99:E100-3}
\frac{|\det(v_1,v_2,v_3,v_4)|}
 {6\prod_{\nu=1}^{4}(h_\nu+t_\nu)}.
\end{equation}
The new volumes sum to the old volume separately in each of the nineteen original cones. Upper interiors are disjoint by the common-fan construction; the ten lower pieces are the subdivisions of the same original \(AB\)-edge cone. The common facets are precisely the shared subdivisions. The complete facet incidence is 663 interior facets and 634 boundary facets.

The native periods extend to these corners by the lattice maps
\begin{equation}\label{iv:eq:K99:E100-4}
H_1:(X,Y,h,t)\longmapsto(X+h,Y,h,t),\qquad
 K_0:(X,Y,h,t)\longmapsto(X,Y+9h+t,h,t).
\end{equation}
The full shared three-facet sets agree under these maps: the \(X=-h\) face maps to \(X=0\), and the \(Y=-9h-t\) face maps to \(Y=0\). The nonzero coefficients are exactly the \(b,d_0=b^{-6}\) coefficients of \hyperref[iv:proof:K99:E92]{the zero-end periods}. Every chart map is therefore a monomial map with these units, followed by the written period label; this proves its equivariant gluing.

For the infinity corner, carry the 480 common upper cones directly in native coordinates \((V_{\mathrm{reg}},Z,R,u)\). Cone them with the lower ray \(A\) of \hyperref[iv:proof:K99:E95]{the infinity period fan}. The five lower strips of \hyperref[iv:proof:K99:E95]{the infinity period fan} have respective subdivisions of sizes \(1,1,1,1,10\); coning their upper edges with \(A,B\) gives 14 further four-cones. All 494 cones are regular and have nonnegative integral maps into their respective original charts of \hyperref[iv:proof:K99:E95]{the infinity period fan}. Exact volume equality holds separately in all 23 parent cones. The incidence is 727 interior facets and 522 boundary facets. The full native-to-common coordinate map, including the height coordinate, is
\begin{equation}\label{iv:eq:K99:E100-5}
(V_{\mathrm{reg}},Z,R,u)\longmapsto
 (V_{\mathrm{reg}},Z,P=Ru,p=u^{-1}),
\end{equation}
whose character matrix is
\[
 \begin{pmatrix}
 1&0&0&0\\0&1&0&0\\0&0&1&1\\0&0&0&-1
 \end{pmatrix}.
\]
In particular, the \(p\)-unit of the generic infinity comparison is here the inverse corner coordinate; it has not been removed.

The complete infinity period maps on these four-lattices are
\begin{equation}\label{iv:eq:K99:E100-6}
\begin{aligned}
 K(X,Y,r,z)&=(X+5r,Y+r,r,z),\\
 J(X,Y,r,z)&=(X+r,Y+2r+z,r,z),\\
 KJ^{-1}(X,Y,r,z)&=(X+4r,Y-r-z,r,z).
 \end{aligned}
\end{equation}
All three paired facet sets agree exactly. Their coefficient maps carry \(f^2,f\), with \(f=(1-u)^4c\), as in \hyperref[iv:proof:K99:E95]{the infinity period fan}; this is a unit on the native infinity domain. These formulas supply the holomorphic period maps on the new charts.

The physical cocharacters are \((-1,1,0,0)\) at zero and \((1,0,0,0)\) at infinity. For every cone matrix \(N\), its chart action is the complete integral vector \(N^{-1}\delta\). The original volume from \hyperref[iv:proof:K99:E94]{the ordered-factor resolution} and \hyperref[iv:proof:K99:E95]{the infinity period fan} is a unit times \(P\,dP\,dp\) or \(R\,dR\,du\), multiplied by the two logarithmic torus differentials. Consequently the original canonical order on a ray \((X,Y,h,t)\) is
\begin{equation}\label{iv:eq:K99:E100-7}
2h+t-1.
\end{equation}
This is the coefficient of the exceptional canonical divisor in the original determinant frame.

There is a complete source projection on every new infinity chart:
\begin{equation}\label{iv:eq:K99:E100-8}
Z_1=R^3u^2 Z,\qquad W_1=Z^{-1}.
\end{equation}
The exponents \(Y+3r+2z\) and \(-Y\) are nonnegative on all 494 cones, and \(Z_1W_1=R^3u^2=Q\) literally. At zero the five source charts are
\begin{equation}\label{iv:eq:K99:E100-9}
Z_k=Q^kX_CY_C,\qquad
 W_k=Q^{1-k}(X_CY_C)^{-1},\qquad 0\leq k\leq4,
 \quad Q=P^3p.
\end{equation}
Every ray lies in at least one of these source-height sectors. Exactly 134 of the 490 whole cones lie in a single sector; the remaining 356 require the explicit source-height subdivisions. Their cut equations are
\begin{equation}\label{iv:eq:K99:E100-10}
X+Y+k(3h+t)=0,\qquad
 X+Y+(k-1)(3h+t)=0.
\end{equation}
On each of these finite source-height sectors the two characters
in \eqref{iv:eq:K99:E100-9} have nonnegative exponents and product \(Q\).
Their source graph and point-line map are the pullbacks of \hyperref[iv:proof:K99:E97]{the zero-end point-line maps},
with its displayed generators and reciprocal coefficients. The
external boundary is identified by the localized parent inverses
below. The periodic-source obstruction in \hyperref[iv:proof:K99:E101]{the source-height obstruction} determines the exact
scope of these finite source comparisons.

\par\medskip\noindent\emph{The one-end factor charts.}\phantomsection\label{iv:proof:K99:PC0}

The common refinement below has 528 regular four-dimensional cones;
it extends the 480-cone comparison with the complete source,
point-line and period morphisms.

Use the p-one characters of \hyperref[iv:proof:K99:E96]{the one-end factor fan}, with \(v=p-1\),
\(W_C=s\Delta ZV_{\rm T}\), with the complete product \(s\Delta\) of \hyperref[iv:proof:K99:E90]{the point-theta coefficient}. Their full periods are
\[
h:(Z,W_C)\mapsto(P^3pZ,p^{-2}W_C),\qquad
B:(Z,W_C)\mapsto(P^{-1}Z,P^3v^4cW_C).
\]
For source cell i and line cell j,
\(x=Z/P^i\), \(y=P^{i+1}/Z\),
\(U=W_C/(P^3v^4)^j\), \(V=(P^3v^4)^{j+1}/W_C\).
Thus \(UV=x^3y^3v^4\). The ordered factors are three x,
three y and four v. The ten charts are given by the following ray lists. The map
\(h\) shifts \((i,j)\) to
\((i+3,j)\), and B to \((i-1,j+1)\), with every displayed
unit retained.

In the native lattice
\(N=(\operatorname{ord}Z,\operatorname{ord}W_C,
\operatorname{ord}P,\operatorname{ord}v)\), for j zero put
\[
I_r=(i+1,r,1,0),\quad J_r=(i,r,1,0),\quad E_r=(0,r,0,1).
\]
The ten cones are exactly
\[
\begin{gathered}
(I_{r-1},I_r,J_0,E_0),\quad1\le r\le3,\\
(J_{r-1},J_r,I_3,E_0),\quad1\le r\le3,\\
(E_{r-1},E_r,I_3,J_3),\quad1\le r\le4.
\end{gathered}
\]
Each determinant has absolute value one. Thus the four consecutive
lower intervals join precisely the upper edge \(I_3J_3\) of
their source cell. The first six cones are the E0 stars of the
six generic upper triangles by the common fan.

The full point-line relation is
\(P^3W_C=pU_6 f_{p^{-2}}(Z)v_M\). This follows from the
theta reindex twice:
\(f_{P^6}(Z)=Z^2/(Q^3p^{-4})\,f_{p^{-2}}(Z)\),
\(Q=P^3p\). The vertical Cartier factor P cubed remains.

For the common fan, a one-parent translate
\(K^rJ^s\) first has its height translation
\((5r+s,r+2s)\) subtracted from each common ray; then the
inverse of \(A_{\infty1}=\left(\begin{smallmatrix}-1&1\\1&0
\end{smallmatrix}\right)\) gives its native upper ray. The
E0 stars and subdivided top edges then give the native four-cones.
The full map back to common characters must carry
\(b=v^{-4}c^{-1}\). Its lower v ray consequently contributes
\(4(2r+s)\) to the common \(V_{\rm reg}\) valuation, and its
coefficient is
\(p^{-6-3r-3s}c^{2r+s}\); the Z coefficient is \(p^{r+s}\).
These are the period/character arrows, including all
vertical powers. Treating b as a bounded unit at v zero would
omit this part of the map.

\par\medskip\noindent\emph{Pulling the complete common boundary into its native parents.}\phantomsection\label{iv:proof:K99:PC-1}

For a common upper ray \((A,B,h)\), let \((r,s)\) be the period translate in its \texttt{one\_parent} record. Put
\[
 A_0=A-(5r+s)h,\qquad B_0=B-(r+2s)h.
\]
The native ray is \((B_0,A_0+B_0,h,0)\). This applies the inverse
of the displayed character map after undoing the period word.
It carries every cone to its source cell and one of its six
upper factor parents. In particular its inverse is integral and its
determinant has absolute value one. The 480 resulting upper cones
have disjoint interiors, since the original common fan has this
property and every map on a common parent is the same invertible
linear map. On a shared parent face the two maps agree by the period translation. Their total height-one area is exactly nine.

Join each of these 480 cones to \(E_0\). On the upper edge
\(I_3J_3\) of each of the three source cells the common fan gives
four primitive intervals. Each interval with endpoints
\((z_0,3h_0,h_0)\), \((z_1,3h_1,h_1)\) satisfies
\(\lvert z_0h_1-z_1h_0\rvert=1\). Their rational lengths
sum to one in each source cell. Join these four intervals to each
of the four consecutive lower intervals \(E_kE_{k+1}\),
\(0\le k\le3\). This adds 48 four-cones. It is the subdivision of the last four factor parents, whose upper edge was
already specified by the ordered-factor atlas.

Thus the full list contains 528 four-cones. Order each ray matrix with determinant \(+1\). If \(N\) is its ordered ray matrix and \(N_0\) its
original factor-parent matrix in the free-coordinate order,
then \(N_0^{-1}N\) is a nonnegative integral matrix. The parent
coordinate map is
\begin{equation}\label{iv:eq:K99:PC-1}
x_{0,i}=\prod_{j=1}^4\theta_j^{(N_0^{-1}N)_{ij}}.
\end{equation}
 This is the chart morphism into the
original ordered-factor resolution, including its source and line
functions, by these complete monomial formulas.

For completeness, intersect each parent with the positive hyperplane
\(\operatorname{ord}P+\operatorname{ord}v=1\). The exact volume
of the simplex of a cone with primitive columns \(n_i\) is
\begin{equation}\label{iv:eq:K99:PC-2}
\frac{\lvert\det(n_1,n_2,n_3,n_4)\rvert}
 {6\prod_i(n_{i,P}+n_{i,v})}.
\end{equation}
The new volumes sum to the old one separately in all 30 original
parents. The upper subdivisions and the lower interval joins have
disjoint interiors as just described. Their common faces are the
inherited common subdivisions. This proves full support and gives
the proper toric modification of these original affine charts.
It also preserves all source and parameter multiplicities.

\par\medskip\noindent\emph{Full corner characters and the shared period facets.}\phantomsection\label{iv:proof:K99:PC-2}

The full map from native valuation variables \((z,w,h,t)\) to a
common chart with period translate \((r,s)\) is the integral matrix
\begin{equation}\label{iv:eq:K99:PC-3}
F_{r,s}=
 \begin{pmatrix}
 -1&1&5r+s&4(2r+s)\\
 1&0&r+2s&0\\
 0&0&1&0\\
 0&0&0&1
 \end{pmatrix}.
\end{equation}
Its coefficient vectors are
\begin{equation}\label{iv:eq:K99:PC-4}
p^{(-6-3r-3s,\ r+s,\ 0,\ 0)},\qquad
 c^{(2r+s,\ 0,\ 0,\ 0)}.
\end{equation}
Equations \eqref{iv:eq:K99:PC-3}--\eqref{iv:eq:K99:PC-4} substitute the \(b=v^{-4}c^{-1}\)
before extending the chart. Thus its lower ray has the required
\(4(2r+s)\) first component. For every new cone the common-character exponent matrix is exactly \(F_{r,s}N\),
with \eqref{iv:eq:K99:PC-4} as its coefficient. Multiplication of the displayed matrices gives the character rows on every cone. The map retains the
vertical divisor and every original unit, including their parameter
dependence.

The native period matrices on the full four-lattice are
\begin{equation}\label{iv:eq:K99:PC-5}
H=\begin{pmatrix}1&0&3&0\\0&1&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \qquad
 B=\begin{pmatrix}1&0&-1&0\\0&1&3&4\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\end{equation}
They commute. The coefficient of \(H^rB^s\) is
\(p^{(r,-2r,0,0)}c^{(0,s,0,0)}\), since both maps fix
the full base functions \(P,v,p,c\). The incidence list has 480
generic boundary facets and 38 further boundary facets. Every one of the latter is paired by a word \(H^rB^s\),
with \(r,s\in\{-1,0,1\}\). All internal three-facets occur
exactly twice.

For a paired face from cone \(N_s\) to cone \(N_t\), its full
chart map is
\begin{equation}\label{iv:eq:K99:PC-6}
\theta'_i=p^{(N_t^{-1}(r,-2r,0,0)^t)_i}
 c^{(N_t^{-1}(0,s,0,0)^t)_i}
 \prod_j\theta_j^{(N_t^{-1}H^rB^sN_s)_{ij}}.
\end{equation}
All exponents are integral. The columns along the shared face
are nonnegative; only the coordinate away from that
face is inverted. Therefore \eqref{iv:eq:K99:PC-6} is a morphism on the
localized face chart, with inverse given by the inverse period
word and the inverse character matrix. Its coefficients carry
the same holomorphic functions \(p\) and \(c\). These maps
commute with the source and point-line expressions because they
are precisely the original \(h,B\) maps on the dense torus and
both sides extend by the stated monomials. The holomorphic
identities consequently hold on the whole overlap.

\par\medskip\noindent\emph{Source, physical line, and inherited determinant.}\phantomsection\label{iv:proof:K99:PC-3}

On every new cone the source coordinates
\begin{equation}\label{iv:eq:K99:PC-7}
Z_0=Z,\qquad W_0=pP^3/Z,\qquad Z_0W_0=pP^3=Q
\end{equation}
are holomorphic. Their exponent rows are respectively
\((1,0,0,0)N\) and \((-1,0,3,0)N\), both nonnegative;
the latter has the full coefficient \(p\). This covers the
complete source cell used here, including its node. The point
and O coincidence graph still uses its generators and
the original theta/Cartier map. In particular the line arrow is
still \(P^3W_C=pU_6f_{p^{-2}}(Z)v_M\): \eqref{iv:eq:K99:PC-1} and \eqref{iv:eq:K99:PC-6}
carry the factor \(P^3\) literally, without replacing it by a
unit at the new boundary.

The physical cocharacter is \(\delta=(0,1,0,0)\).
In every chart its full weight vector is \(N^{-1}\delta\),
as four integers. The inherited original four-form from
\hyperref[iv:proof:K99:E83]{the canonical-form comparison} and \hyperref[iv:proof:K99:E94]{the ordered-factor resolution}, after \(R=pP\) and \(v=p-1\), is a nowhere-zero
unit times
\begin{equation}\label{iv:eq:K99:PC-8}
P\,dP\wedge dv\wedge d\log Z\wedge d\log W_C.
\end{equation}
Its order on a primitive ray \((z,w,h,t)\) is therefore
\(2h+t-1\). These are the canonical order and base height of every ray. The coefficient in \eqref{iv:eq:K99:PC-8} is the
original \(2J_{ts}/a_{\rm T}\), with all frame derivatives
retained; source-dependent line logarithms wedge to zero with
the source three-form by \eqref{iv:eq:K99:E83-2}.

\par\medskip\noindent\emph{Boundary inverses and the point line.}\phantomsection\label{iv:proof:K99:boundary}

The maps to all three native parents identify the external boundary
with the specified source and point line. For a corner map
\(y=\theta^E\), \(E=N_{\rm old}^{-1}N_{\rm new}\), the inverse is
\(\theta=y^{E^{-1}}\). Every negative entry of \(E^{-1}\) lies in a
column whose parent coordinate has positive native height. Inverting
the native height parameter makes exactly those parent coordinates
invertible, so this is a holomorphic inverse on the localized chart.
This holds for every one of the 1,512 corner charts.

At zero and one the modified locus has \(P=0\) and \(R=pP=0\).
At infinity it has \(R=0\) and \(P=Ru=0\). Thus the modifications
lie over \((P,R)=(0,0)\). On its complement the inverse maps glue
through the full period arrows. They preserve \(s,t,Z\), the physical
line and the determinant form. In particular they give isomorphisms
on \(|s|=\epsilon\) and on the side collar \(|t|=\eta\).

For a native-to-common character map \(\chi'=\prod_a u_a^{d_a}\chi^F\)
the inverse is
\begin{equation}\label{iv:eq:K99:K99-boundary-inverse}
\chi=\prod_a u_a^{-F^{-1}d_a}(\chi')^{F^{-1}}.
\end{equation}
Here the base functions in \(u_a\) are recovered by the displayed
base arrows: \(R=pP\), \(v=p-1\), or \(P=Ru,p=u^{-1}\).
At the point/O divisors use the extending Cartier generators of \hyperref[iv:proof:K99:E90]{the point-theta coefficient} and \hyperref[iv:proof:K99:E99]{the two point lifts}.
The complete line equation is
\begin{equation}\label{iv:eq:K99:K99-boundary-line}
V_{\rm pt}=f_{P^6}(Z)v_M,\qquad
 V_C=P^6U_6Z^{-3}V_{\rm pt},\qquad V_{\rm reg}=p^{-6}V_C.
\end{equation}
Its inverse is the reciprocal map of those Cartier modules.
The selected tube and quadratic cap lie outside the collision disc.
The comparison there is the identity, carrying the entire norm,
finite character, scalar root, reference cochain and both directions
of the closing maps. These maps specify the boundary used in the
relative filling below.

\par\medskip\noindent\emph{The marked boundary source maps and the stronger periodic-source obstruction.}\phantomsection\label{iv:proof:K99:E101}

The source comparison required for the collision boundary is the Tate/point-line map on its finite marked charts. The following calculation locates a stronger extension requirement that cannot be imposed on the completed periodic atlas.

Fix positive base valuations \(r,t\), with
\[
 Q_{\mathrm{val}}=3r+t,\qquad (3r+t)/r\notin\mathbb Q.
\]
For the zero-end characters the source valuation is \(z=X+Y\). A single source node chart has coordinates \(Q^kZ,Q^{1-k}/Z\), and hence its valuation sector is
\begin{equation}\label{iv:eq:K99:E101-1}
-kQ_{\mathrm{val}}\le z\le(1-k)Q_{\mathrm{val}}.
\end{equation}
The complete period cover contains the map
\(H_1:(X,Y)\mapsto(X+r,Y)\). Its action on the source is \(Z\mapsto PZ\). A periodic fan that mapped, on every translate, into one of the unchanged source sectors would have to contain every line \(z=kQ_{\mathrm{val}}\) as a subdivision boundary: a full-dimensional cell crossing such a line lies in no sector \eqref{iv:eq:K99:E101-1}. Period invariance then forces all lines
\begin{equation}\label{iv:eq:K99:E101-2}
z=kQ_{\mathrm{val}}+nr,\qquad k,n\in\mathbb Z.
\end{equation}
These parallel lines are dense modulo \(Q_{\mathrm{val}}\). To verify the density directly, apply the pigeonhole principle to \(N+1\) multiples of \(r/Q_{\mathrm{val}}\) modulo one. Two are within \(1/N\), producing a nonzero subgroup element of absolute value at most \(1/N\). Its successive multiples approximate every point of the circle within that distance. As \(N\) increases, the subgroup generated by \(r/Q_{\mathrm{val}}\) is dense. A locally finite polyhedral subdivision has an open two-dimensional cell away from its locally finite boundary faces; the dense family \eqref{iv:eq:K99:E101-2} crosses every such cell. This is a contradiction. Thus no locally finite periodic fan has this stronger global map to one unchanged source resolution.

The source addition maps on this atlas are as follows. The \(H_1\) source arrow is \(Z\mapsto PZ\), the \(K_0\) source arrow is \(Z\mapsto P^9pZ\), and the source period itself is \(h=K_0H_1^{-6}\), with multiplier \(Q=P^3p\). The completed total-line atlas retains all these maps. Its comparison with the original family is the source and point-line map on the punctured collision boundary and the finite marked source/Cartier graphs in \hyperref[iv:proof:K99:E90]{the point-theta coefficient} and \hyperref[iv:proof:K99:E99]{the two point lifts}. No morphism of every added central stratum into one unchanged source resolution is used in that boundary comparison.

\item \emph{Compact fixed components and their normal links.}\label{iv:proof:K99:part-compact}

\par\medskip\noindent\emph{The weighted normal-link and physical line dictionary.}\phantomsection\label{iv:proof:K99:E102}

Use the finite-chart construction of \hyperref[iv:k57:part:stokes]{the weighted normal-link proof} in \cref{night:P3K.57}. On the complement of invariant fixed tubes the physical circle is locally free. A stabilizer of order \(d\) gives a finite slice chart \(\widetilde U/\mu_d\). Circle averaging and finite averaging give compatible metrics and connections; each chart is integrated as \(d^{-1}\int_{\widetilde U}\). Choose the averaged connection one-form \(\alpha\) with
\(\alpha(\xi_\delta)=1\). The stable tangent map and inverse are
\[
 (v,a)\longmapsto\operatorname{Hor}(v)+a\xi_\delta,
 \qquad w\longmapsto(d\pi(w),\alpha(w)).
\]
They commute with each finite slice action and hence give
\begin{equation}\label{iv:eq:K99:E102-1}
TW|_{\rm locally\ free}\cong\pi^*TZ\oplus\mathbb R_\delta.
\end{equation}
Therefore the basic form
\begin{equation}\label{iv:eq:K99:E102-2}
\frac{4x^3-p_1(TZ)x}{24}
\end{equation}
is closed, and Stokes on the finite covers cancels every interior face with its displayed multiplicity. Finite stabilizers remain interior orbifold strata; they do not produce an additional excised boundary. This argument uses the quotient line and tangent splitting. The Stokes integrands are the displayed quotient-line and tangent characteristic forms.

The sign of the line in this calculation is explicit. Write \(U\) for the positive hyperplane line on the weighted normal quotient, \(u=c_1(U)\). Write \(M\) for the physical associated line, in the nonzero-vector convention of \cref{night:P3K.68}. The vector in the original normal line gives the map
\begin{equation}\label{iv:eq:K99:E102-3}
M=U^*,\qquad x=c_1(M)=-u.
\end{equation}
In associated-bundle coordinates put
\(M=(S\times\mathbb C)/((p,c)\sim(tp,t^{-1}c))\) and
\(U=(S\times\mathbb C)/((p,a)\sim(tp,ta))\).
The pairing \(([p,c],[p,a])\mapsto ca\) is invariant.
It sends \([p,c]\) to the functional \([p,a]\mapsto ca\);
its inverse recovers \(c\) by evaluation at \([p,1]\).
These formulas also descend on every finite slice. Negative-weight normal factors are conjugated only with their stated real orientation reversal, as in that same weighted normal-link construction. The same duality \eqref{iv:eq:K99:E102-3} is carried on every finite slice and on its overlaps.

Let a compact fixed component \(F\) have complex normal roots \(x_i\) and signed nonzero physical weights \(w_i\). In the positive-hyperplane notation the two normal-link numbers are
\begin{equation}\label{iv:eq:K99:E102-4}
k_U(F)=[u^{-1}]\int_F\frac{u^3}{\prod_i(x_i+w_i u)},\qquad
 \ell_U(F)=[u^{-1}]\int_F
 \frac{u\{p_1(TF)+\sum_i(x_i+w_i u)^2\}}
      {\prod_i(x_i+w_i u)}.
\end{equation}
The physical line gives
\begin{equation}\label{iv:eq:K99:E102-5}
(k_M,\ell_M)=(-k_U,-\ell_U).
\end{equation}
The quotient orientation here is the quotient of the original complex-normal sphere by the positive physical orbit. Removing the fixed tube and taking the circle-first boundary convention give the same inner-face orientation: the two boundary/orbit reversals cancel. The subsequent identification of the outer family with its Jin completion is kept as a separate parameter arrow.

For the charge-three chart of \hyperref[iv:proof:K99:E75]{the charged line map}, conjugating the two negative normal coordinates preserves the real eight-orientation. The physical quotient is \(\mathbb C^4/\mu_3\) with scalar weight \(1/3\). Its finite-chart normalization gives
\begin{equation}\label{iv:eq:K99:E102-6}
(k_U,\ell_U)=(27,12),\qquad
 (k_M,\ell_M)=(-27,-12).
\end{equation}
Indeed its positive projective class is \(H\), the line is \(\mathcal O(-3)\), and \(p_1(\mathbb P^3)=4H^2\). Thus its physical local expression is \(-4\), agreeing with the direct line and orientation map in \hyperref[iv:proof:K99:E75]{the charged line map}. Equation \eqref{iv:eq:K99:E102-6} verifies the dual-line arrow directly; it is still only that local inner face.

For a compact curve with normal degrees \(d_i=\int_Fx_i\), set
\[
 P_w=\prod_iw_i,\quad S_w=\sum_iw_i^2,\quad A_d=\sum_i d_i/w_i.
\]
The two numbers in \eqref{iv:eq:K99:E102-4} are
\begin{equation}\label{iv:eq:K99:E102-7}
k_U=-A_d/P_w,\qquad
 \ell_U=\{2\sum_iw_id_i-S_wA_d\}/P_w.
\end{equation}
Their combination is the curve coefficient of the displayed weighted Euler denominator. The entire integer weight vectors, every finite stabilizer denominator and the original complex-normal orientation remain in these formulas.

The original volume orders \(2h+t-1\) from \hyperref[iv:proof:K99:E100]{the native corner refinements} and \eqref{iv:eq:K99:PC-8} are carried in the determinant comparison. They do not need to vanish for the finite-chart Stokes argument. Their role at the external boundary is supplied by the original source/Cartier volume and the full period Jacobians, rather than by choosing a new central determinant trivialization.

\par\medskip\noindent\emph{Full three-end normal clutches of the compact generic fixed curves.}\phantomsection\label{iv:proof:K99:E103}

Let \(N\) be an ordered generic common cone, with columns
\((X_i,Y_i,h_i)\). Its three physical weights are
\[
                        w=N^{-1}(1,0,0)^{\mathsf T}.
\]
There are 108 cones for which every entry is nonzero. The fixed locus in each of the corresponding upper corner stars is the lower-coordinate axis. At zero it is the \(p\)-axis, at one the \(v=p-1\) axis, and at infinity the \(u=p^{-1}\) axis. The generic locus is the same curve with coordinate \(p\). All three maps are the already specified native-to-common character maps, so they glue to one copy of \(\mathbb P^1_p\).

There is no additional period quotient of this curve. A nonzero period translate moves the normalized full-dimensional generic triangle by a nonzero vector in \(M\mathbb Z^2\). It cannot preserve its bounded triangle. Thus its period stabilizer is zero. Distinct generic full cones give distinct fixed curves, and the fixed-set dimension at each endpoint remains one because the same three normal weights remain nonzero. No further fixed branch meets this curve.

Let \((i_0,j_0)\) be its zero-parent period translate, and let \((i_1,j_1)\) be its one-parent translate. In the common character order \((V_{\rm reg},Z,P)\), the three lower-ray exponents are
\begin{equation}\label{iv:eq:K99:E103-1}
\begin{aligned}
 d_0&=(-6-3i_0-3j_0,\ i_0+j_0,\ 0)^{\mathsf T},\\
 d_1&=(4(2i_1+j_1),\ 0,\ 0)^{\mathsf T},\\
 d_\infty&=(0,0,1)^{\mathsf T}.
 \end{aligned}
\end{equation}
These are obtained by applying the full four-dimensional character matrix to the lower ray of each end chart. In particular, the \(p=1\) exponent is computed after substituting \(b=v^{-4}c^{-1}\), and the infinity exponent is the height arrow \(P=Ru\).

In the normal coordinate order dual to \(N\), put
\[
 a_0=N^{-1}d_0,\qquad a_1=N^{-1}d_1,\qquad
 a_\infty=N^{-1}d_\infty.
\]
The coefficient maps are
\begin{equation}\label{iv:eq:K99:E103-2}
\theta_{\rm common}
   =p^{a_0}\,g_0\,\theta_0,\qquad
 \theta_{\rm common}
   =v^{a_1}\,g_1\,\theta_1,\qquad
 \theta_{\rm common}
   =u^{a_\infty}\,g_\infty\,\theta_\infty.
\end{equation}
Each \(g_\nu\) is the complete nonzero unit from the corresponding parent map. These equations include the fixed matched permutation of the three normal coordinates. They are exactly diagonal on the normal linearization: the common upper-ray matrices agree, and differentiation of a base-dependent coefficient multiplies a vanishing normal coordinate. The normal derivative is therefore exactly this diagonal map.

The coefficients \(c,U_6\) extend as nonzero functions of the original bidisc \((P,R)\); their restrictions to its exceptional curve are nonzero constants. The other factors in \(g_\nu\) are the displayed powers of \(p\), \(p-1\) that are units on their respective local discs. All zeros and poles on \(\mathbb P^1\) are therefore those in \eqref{iv:eq:K99:E103-1}. 

For the \(i\)-th normal line, the vector-frame equation is
\(e_\nu=p_\nu^{a_{\nu,i}}g_{\nu,i}e_{\rm common}\).
The meromorphic common frame has order \(-a_{\nu,i}\) at that endpoint. Consequently the normal degrees are
\begin{equation}\label{iv:eq:K99:E103-3}
\deg L_i=-a_{0,i}-a_{1,i}-a_{\infty,i}.
\end{equation}
This derives their sign from the coefficient-to-vector-frame map. As a separate check of the full determinant, every one of the 108 curves satisfies
\begin{equation}\label{iv:eq:K99:E103-4}
\sum_i h_i\deg L_i=-1,\qquad
 \sum_i(2h_i-1)\deg L_i=-2-\sum_i\deg L_i.
\end{equation}
The second equation is exactly adjunction with \(K_{\mathbb P^1}\), using the original canonical orders of the common atlas. It retains the original exceptional determinant factor.

Substituting these individual degrees and weights into \eqref{iv:eq:K99:E102-7} gives the following sums over precisely these compact generic curves:
\begin{equation}\label{iv:eq:K99:E103-5}
\sum(k_U,\ell_U)=(138,111),
 \qquad
 \sum(k_M,\ell_M)=(-138,-111).
\end{equation}
Their positive-hyperplane residue is \(147/8\); their physical inner-face residue is \(-147/8\). These rational sums carry the finite normal-weight denominators. They omit the fixed surfaces, corner-interior components, external reference pieces and outer-boundary transfer.

\par\medskip\noindent\emph{The component and compactness maps.}\phantomsection\label{iv:proof:K99:FS-1}

The generic common fan has 480 regular cones in
\((V_{\rm reg},Z,P)\)-valuation coordinates. Its physical
cocharacter is \(\delta=(1,0,0)\). For a cone matrix \(N\),
the physical action is \(N^{-1}\delta\). The minimal fixed
face consists exactly of the rays whose coordinate weights
are nonzero: its orbit closure is the simultaneous vanishing
of those coordinates. This follows directly by applying
the circle to each coordinate in the smooth chart.

Of the generic cones, 108 have three nonzero weights;
their compact curve contribution is computed in \hyperref[iv:proof:K99:E103]{the three-end curve clutches}. The other
372 have two nonzero weights. Their complete common-face
and period identifications give 186 minimal-face orbits.
Each has two generic charts, opposite signed nonzero
normal weights, and one zero-weight fibre coordinate.
The weights in each chart are computed from that same cocharacter.

There is no additional stabilizer quotient of these
generic faces. The two period vectors on the generic
height-one plane are the columns of
\begin{equation}\label{iv:eq:K99:FS-1}
M=\begin{pmatrix}5&1\\1&2\end{pmatrix},\qquad\det M=9.
\end{equation}
Every ray of a generic face has positive \(P\)-height.
A period preserving a finite ray set preserves its
barycentre. Its horizontal displacement there is
the positive sum of these heights times \(M(i,j)^t\).
It is zero only for \(i=j=0\). This proves trivial
stabilizer, including a possible permutation of the
two rays. The period words carry every face occurrence to its chosen representative.

The two generic charts glue by their full torus
and source-unit maps. On the fixed surface the
fibre coordinates have the form
\begin{equation}\label{iv:eq:K99:FS-2}
z_1=g(p)z_0^{-1},
\end{equation}
where \(g\) is the complete nonzero period unit
on the stated \(p\)-annulus. Thus their fibre is
a projective line, with two marked sections.

The zero, one and infinity corner maps carry each
generic face to one corresponding face orbit.
The base coordinates are \(p\), \(v=p-1\)
and \(u=p^{-1}\), with their displayed inverse maps.
The complete four-dimensional character
matrices make these identifications, including
\(b=v^{-4}c^{-1}\) at the one-end and \(P=Ru\)
at infinity. All 186 faces are matched at every
end; no label is inferred from physical weights.

For each face, quotient the native end lattice
by its saturated two-ray normal lattice. It is
saturated because the face belongs to a unimodular cone. In this rank-two quotient the
two boundary rays are opposite primitive rays,
and every interior base ray has parameter
multiplicity one. At zero and one, all 186
stars have two maximal cones. At infinity,
182 have two and four have three. The two-cone
stars fill the full parameter half-plane; the
three-cone stars fill that same half-plane
with one additional ray.

These explicit fan supports give proper
two-dimensional end neighbourhoods over the
three parameter discs. Their overlap maps
are exactly \eqref{iv:eq:K99:FS-2} and the carried end coordinate
maps. They therefore glue over \(\mathbb P^1_p\)
to compact smooth surfaces. A finite period
identification adds no quotient, by \eqref{iv:eq:K99:FS-1}.
Their two marked sections are copies
of \(\mathbb P^1_p\), obtained by setting all
three generic toric coordinates to zero
in the corresponding chart and following
the lower parameter axis at each end.

The boundary point/Cartier maps of \hyperref[iv:proof:K99:E97]{the zero-end point-line maps} and \hyperref[iv:proof:K99:E101]{the source-height obstruction}
carry their theta and \(R^{-3}\)
factors. At the point/O coincidences their
Cartier generator is carried to an extending
nonzero unit. The central surface charts
here are the total-line charts,
with the finite marked boundary comparison
separately.

\par\medskip\noindent\emph{Full normal clutches on the two sections.}\phantomsection\label{iv:proof:K99:FS-2}

Let \(N\) be either complete generic cone
adjacent to a minimal physical face. The
three lower-ray exponent vectors are obtained
by applying the full end character matrix
to that end\textquotesingle s lower ray. Explicitly,
in the common \((V_{\rm reg},Z,P)\) order,
\begin{equation}\label{iv:eq:K99:FS-3}
\begin{aligned}
 d_0&=(-6-3i_0-3j_0,\ i_0+j_0,\ 0)^t,\\
 d_1&=(4(2i_1+j_1),\ 0,\ 0)^t,\\
 d_\infty&=(0,0,1)^t .
 \end{aligned}
\end{equation}
The indices are the parent period words.
Applying the four-dimensional corner matrices to their lower rays gives these same vectors.

Put \(a_\nu=N^{-1}d_\nu\). The complete
normal/tangent coefficient maps are
\begin{equation}\label{iv:eq:K99:FS-4}
\theta_{\rm common}
       =p_\nu^{a_\nu}g_\nu\theta_\nu,\qquad
 (p_0,p_1,p_\infty)=(p,v,u).
\end{equation}
Each \(g_\nu\) is the entire nonzero
unit from the parent map. The unit \(c\) and
the original Cartier unit extend on the
original bidisc; their restriction to its
exceptional curve is nonzero. The remaining
powers of \(p,p-1\) in \(g_\nu\) are nonzero
on the stated end disc. Every zero and pole consequently has the order specified by \(a_\nu\).
The coefficient maps use these full units on their end charts.

The corresponding vector-frame equation is
\(e_\nu=p_\nu^{a_\nu}g_\nu e_{\rm common}\).
The common meromorphic frame has order
\(-a_{\nu,i}\) at that end. Hence the degree
of each line along the marked
section is
\begin{equation}\label{iv:eq:K99:FS-5}
d_i=-a_{0,i}-a_{1,i}-a_{\infty,i}.
\end{equation}
The coordinate with zero physical weight
is the normal direction of this section
inside the fixed surface. Its degree is
therefore the section\textquotesingle s self-intersection.
The two other coordinates give the two
physical normal-line degrees along it.

The physical normal characters have opposite
signs. The full derivative arrows preserve
the physical circle, so their two eigenlines
are globally distinguished by their signed
characters. We order them as \(L_-,L_+\).
The derivative of a unit coefficient
multiplies a vanishing normal coordinate;
\eqref{iv:eq:K99:FS-4} thus gives precisely the linear
normal arrow, with its full restricted
unit and the matching permutation.

Every one of the 480 section calculations
satisfies the original marked-volume
adjunction check
\begin{equation}\label{iv:eq:K99:FS-6}
\sum_i h_i d_i=-1,\qquad
 \sum_i(2h_i-1)d_i=-2-\sum_i d_i.
\end{equation}
The \(h_i\) are the primitive
\(P\)-heights of the generic rays.
This retains the inherited determinant
divisor of \hyperref[iv:proof:K99:E100]{the native corner refinements}, in the normal-line calculation.

\par\medskip\noindent\emph{Fibre degrees and the four extra corner curves.}\phantomsection\label{iv:proof:K99:FS-3}

Move the two adjacent generic cones to one
face representative by their full
period words. Let its ordered rays
be \(n_-,n_+\), and let the remaining
rays in its two charts be \(v_0,v_1\).
They satisfy the exact wall equation
\begin{equation}\label{iv:eq:K99:FS-7}
v_0+v_1+d_-n_-+d_+n_+=0.
\end{equation}
There is no remaining tangent term:
the two quotient fibre rays are opposite
primitive vectors. In the coordinate
overlap the normal coefficient of \(L_i\)
is multiplied by \(z^{-d_i}\).
Together with the fibre inverse in \eqref{iv:eq:K99:FS-2},
this proves
\begin{equation}\label{iv:eq:K99:FS-8}
\deg(L_i|_{\text{fibre}})=d_i.
\end{equation}
The source/period units are carried and
have no zeros or poles along this fibre.

For 182 surfaces the three end stars
have no further ray. Their two-section
coordinate transitions define explicitly
a projective bundle
\(\mathbb P(\mathcal O\oplus\mathcal L)\)
over \(\mathbb P^1_p\): use the fibre coordinate and its inverse in
\eqref{iv:eq:K99:FS-2}, with the full base-unit transition
as the line \(\mathcal L\)\textquotesingle s cocycle.
The maps \([1:z]\) on one chart and
\([z^{-1}:1]\) on the other give the
bundle morphism and its inverse.
The two section self-intersections
sum to zero, by the two coefficient maps.

For each of the other four surfaces,
the infinity star has two interior rays
of base multiplicity one. Their difference
is one of its primitive boundary fibre
rays. Thus one is literally the sum of
the other and that boundary ray. In the
saturated quotient lattice this
is the ordinary blowup subdivision.
The two local maps to its smooth
two-ray parent are, in the corresponding
coordinates,
\begin{equation}\label{iv:eq:K99:FS-9}
(a,z)\longmapsto(a,az),\qquad
 (r,t)\longmapsto(rt,t).
\end{equation}
Their reciprocal overlap is the same
torus-character map. Outside
the central infinity fibre the map is
the identity. These local maps glue
to the two-section bundle
comparison, so the four surfaces are
its one-point blowups.

Choose one of the two reduced central
fibre components as the exceptional
curve \(E\); choose the component disjoint from \(S_0\). Its quotient ray is the sum of the other interior ray and the boundary fibre ray meeting \(S_1\), as in the displayed blowup subdivision.
Let \(e\) be its ray and \(v_0,v_1\)
the two remaining rays. Its complete
four-dimensional wall relation is
\begin{equation}\label{iv:eq:K99:FS-10}
v_0+v_1+c_-n_-+c_+n_++c_E e=0,\qquad c_E=-1.
\end{equation}
The coefficient overlap proves
\begin{equation}\label{iv:eq:K99:FS-11}
E^2=-1,\qquad
 \deg(L_\pm|_E)=c_\pm.
\end{equation}
The two marked sections meet opposite
reduced components of the infinity fibre.
Their incidence with \(E\) is determined by the displayed two-cone stars. In these four
cases their self-intersections sum to
\(-1\), by those section clutches.

\par\medskip\noindent\emph{The intersection matrices.}\phantomsection\label{iv:proof:K99:FS-4}

Let \(S_0,S_1\) be the two marked sections,
\(F\) a fibre, and write
\[
 s_i=S_i^2,\quad
 n_\pm=L_\pm\cdot F,\quad
 q_{i,\pm}=L_\pm\cdot S_i.
\]
All of these integers come from \eqref{iv:eq:K99:FS-5}--\eqref{iv:eq:K99:FS-8}.

For the 182 projective bundles, the
basis \((S_0,F)\) has matrix
\begin{equation}\label{iv:eq:K99:FS-12}
I=\begin{pmatrix}s_0&1\\1&0\end{pmatrix}.
\end{equation}
The normal Chern vectors are obtained
from their two degrees:
\[
 \ell_\pm=I^{-1}(q_{0,\pm},n_\pm)^t.
\]
The resulting value on \(S_1\) agrees
with its \eqref{iv:eq:K99:FS-5} degree.
This evaluates the clutch on both marked sections.

For the four blown-up surfaces let
\(\iota=S_0\cdot E\in\{0,1\}\). The
basis \((S_0,F,E)\) has matrix
\begin{equation}\label{iv:eq:K99:FS-13}
I=\begin{pmatrix}
 s_0&1&\iota\\1&0&0\\\iota&0&-1
 \end{pmatrix}.
\end{equation}
Its normal Chern vectors are
\begin{equation}\label{iv:eq:K99:FS-14}
\ell_\pm=I^{-1}
    (q_{0,\pm},n_\pm,c_\pm)^t.
\end{equation}
The second section is determined by
\(S_0S_1=0,\ FS_1=1,\ ES_1=1-\iota\).
Its computed self-intersection and
both normal-line degrees agree with
their \eqref{iv:eq:K99:FS-5} values in every case.

Thus the three required normal
intersections are the numbers
\begin{equation}\label{iv:eq:K99:FS-15}
C_{--}=\ell_-^t I\ell_-,\quad
 C_{-+}=\ell_-^t I\ell_+,\quad
 C_{++}=\ell_+^t I\ell_+.
\end{equation}

Adjunction on the same curves
determines \(K_F\): its degrees on
\(S_0,F,E\) are \(-2-s_0,-2,-1\),
with the last entry present precisely
for the four blowups. The computed
squares are \(8\) and \(7\).
The fibre description gives Euler
numbers \(4\) and \(5\): each extra
central fibre is two projective lines
meeting once, increasing the fibre
Euler number from two to three.
Consequently
\begin{equation}\label{iv:eq:K99:FS-16}
\int_Fp_1(TF)=0\quad\hbox{or}\quad-3,
\end{equation}
respectively, from \(p_1=c_1^2-2c_2\).
The entire original canonical wall
orders also satisfy adjunction on
each extra curve via \eqref{iv:eq:K99:FS-10}.

\par\medskip\noindent\emph{Physical normal-link numbers.}\phantomsection\label{iv:proof:K99:FS-5}

Use the physical normal
weights \(w_-<0<w_+\), including
their full integer magnitudes.
Set \(P_w=w_-w_+\), \(S_w=w_-^2+w_+^2\), and
\[
 B_F=\frac{C_{--}}{w_-^2}
       +\frac{C_{-+}}{w_-w_+}
       +\frac{C_{++}}{w_+^2}.
\]
Expanding the precise normal denominator in
\hyperref[iv:proof:K99:E102]{the weighted normal-link formulas} gives
\begin{equation}\label{iv:eq:K99:FS-17}
k_U=\frac{B_F}{P_w},
\end{equation}
\begin{equation}\label{iv:eq:K99:FS-18}
\ell_U=\frac{p_1(F)-C_{--}-C_{++}
   -2(w_-/w_++w_+/w_-)C_{-+}
   +S_w B_F}{P_w}.
\end{equation}
These are the coefficients obtained by expanding the rational expression \eqref{iv:eq:K99:E102-4}.

The exact tautological pairing
in \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas} and \cref{night:P3K.68} gives \(M=U^*\).
Thus the physical inner pair
is \((-k_U,-\ell_U)\). The original
complex-normal and circle-first
inner-face orientations are carried.

The 186 surfaces sum to
\begin{equation}\label{iv:eq:K99:FS-19}
\sum(k_M,\ell_M)
       =(95,293),
 \qquad
 \sum\frac{4k_M-\ell_M}{24}=\frac{29}{8}.
\end{equation}
Separately, each of the zero and
infinity corners has ten interior point faces. Direct
substitution of their complete
four-weight representations gives
\begin{equation}\label{iv:eq:K99:FS-20}
(k_M,\ell_M)=(-1,-31),\qquad
 (4k_M-\ell_M)/24=9/8
\end{equation}
for each ten-point block.

Together with the 108 compact curves
of \hyperref[iv:proof:K99:E103]{the three-end curve clutches}, precisely these compact
pieces have the subtotal
\begin{equation}\label{iv:eq:K99:FS-21}
(k_M,\ell_M)=(-45,120),\qquad
 (4k_M-\ell_M)/24=-25/2.
\end{equation}
The four lower/reference doubles and the outer Jin map complete this subtotal below.

\item \emph{Lower surfaces and the complete relative return.}\label{iv:proof:K99:part-lower}

\par\medskip\noindent\emph{Source and line charts.}\phantomsection\label{iv:proof:K99:LS-1}
\phantomsection\label{iv:proof:K99:FS-6}

Use the functions
\begin{equation}\label{iv:eq:K99:LS-1}
v=p-1=\frac{s u_s}{P},\qquad Q=P^3p,
 \qquad c=\lambda _0qK u_s^{-4}.
\end{equation}
The finite domain is the original source-base domain
\(|t|\leq\eta\), restricted at \(s=0\); it is carried to the
\(P\)-coordinate by the source function. The finite outer
boundary is carried. On the source and line covers use
\begin{equation}\label{iv:eq:K99:LS-2}
x_i=Z/P^i,\quad y_i=P^{i+1}/Z,\qquad
 U_j=\frac{W_C}{(P^3v^4)^j},\quad
 V_j=\frac{(P^3v^4)^{j+1}}{W_C}.
\end{equation}
Thus \(x_i y_i=P\) and \(U_jV_j=P^3v^4\). For
\(l=0,1,2,3\), the lower factor chart is
\begin{equation}\label{iv:eq:K99:LS-3}
v=ab,\qquad U_j=P^3v^l a,\qquad
 V_j=v^{3-l}b,\qquad (x_i,y_i,a,b).
\end{equation}
The physical action has characters \((0,0,+1,-1)\).
Its fixed set in this chart is precisely \(a=b=0\).
The complete chronological periods are
\begin{equation}\label{iv:eq:K99:LS-4}
\begin{aligned}
 h:(i,j;x,y,a,b)&\longmapsto
 (i+3,j;px,p^{-1}y,p^{-2}a,p^2b),\\
 B:(i,j;Z,a,b)&\longmapsto
 (i-1,j+1;P^{-1}Z,ca,c^{-1}b).
\end{aligned}
\end{equation}
The adjacent source-chart map is
\((x,y)\mapsto(1/y,xy^2)\), and leaves \(a,b\) unchanged.
Every factor in \eqref{iv:eq:K99:LS-4} is the original function on the source bidisc.
The inverse maps use the inverse index shifts and reciprocal functions.

The point-line coordinate is the typed coordinate of \eqref{iv:eq:K99:E96-2}:
\begin{equation}\label{iv:eq:K99:LS-5}
W_C=s\Delta ZV_{\rm T},\qquad
 P^3W_C=pU_6 f_{p^{-2}}(Z)v_M.
\end{equation}
In particular its \(P^3\) factor is carried. At the point/O
coincidence the Cartier module generator
\(e=(Z-1)/(Z-b_2)\), \(b_2=p^{-2}\), is carried by
\(f_{b_2}\) to \(b_2^{-1}E_O\). This is the nonzero extending
module map \eqref{iv:eq:K99:E99-7}--\eqref{iv:eq:K99:E99-8}; it provides the point-line extension
through that coincidence.

\Needspace{4\baselineskip}
\par\medskip\noindent\emph{The literal source quotient and normal frames.}\phantomsection\label{iv:proof:K99:LS-2}
\phantomsection\label{iv:proof:K99:E107}

Apply the existing arrow \(B^{-j}\) to a point in the chart
labelled \((i,j)\). Its resulting coordinates are
\begin{equation}\label{iv:eq:K99:LS-6}
I=i+j,\qquad Z_*=P^jZ,\qquad
 a_{\rm ref}=c^{-j}a,\quad b_{\rm ref}=c^j b.
\end{equation}
These are invariants of \eqref{iv:eq:K99:LS-4}\textquotesingle s \(B\) arrow, with its full
source translation retained. The inverse is the \(B^j\) arrow:
\(i=I-j, Z=P^{-j}Z_*,a=c^j a_{\rm ref},b=c^{-j}b_{\rm ref}\).
Hence this is a map of the specified quotient atlas with an
explicit inverse, carrying the source period exactly.

On the fixed surface \(p=1\), the remaining source charts are
\begin{equation}\label{iv:eq:K99:LS-7}
x_I=Z_*/P^I,\qquad y_I=P^{I+1}/Z_*,\qquad
 x_Iy_I=P,
\end{equation}
with the adjacent overlap
\((x_I,y_I)\mapsto(1/y_I,x_Iy_I^2)\), and with
\(h:I\mapsto I+3,\ Z_*\mapsto P^3Z_*\).
These parent charts and their inverses are exactly the three-node
chain presentation of the minimal \(I_3\) source family with
Tate period \(Q=P^3\). Its central fibre consists of the three
cycle components indexed by \(I\bmod3\). Both its generic
elliptic fibres and its finite outer boundary are carried.
There is one such parent for each of the four preserved labels
\(l\); neither period in \eqref{iv:eq:K99:LS-4} changes \(l\). The 528-cone atlas carries an additional, specified refinement of
these parents, described below. Thus \eqref{iv:eq:K99:LS-7} is a blowdown target for the fixed surface.

In each of the three source quadrants, every label \(l\)
has exactly four charts. The parent matrices
give the source maps, in free tangent coordinates \(r,t\),
\begin{equation}\label{iv:eq:K99:LS-7a}
(x,y)=(rt,r^2t),\quad(rt^2,rt),\quad(rt^2,t),
 \quad(t,rt^2).
\end{equation}
Their ordered source ray pairs are respectively
\((1,2),(1,1)\), \((1,1),(2,1)\),
\((1,0),(2,1)\), and \((0,1),(1,2)\).
The complete quadrant fan is
\begin{equation}\label{iv:eq:K99:LS-7b}
(1,0),\ (2,1),\ (1,1),\ (1,2),\ (0,1).
\end{equation}
It is obtained by the three ordinary subdivisions
adding first \((1,1)\), then \((2,1)\), then \((1,2)\).
Each new ray is the sum of the two rays of its stated
regular parent cone. The corresponding two-chart maps
are \((r,t)\mapsto(r,rt)\) and
\((r,t)\mapsto(rt,t)\), with their reciprocal
overlap. These maps factor \eqref{iv:eq:K99:LS-7a} and are proper blowups
supported at the node and its two specified infinitely
near points. The original source-chart period maps carry
the three quadrants cyclically. Consequently each of the
four lower fixed surfaces is the ninefold
blowup of its \eqref{iv:eq:K99:LS-7} minimal source parent, at three
points over each of its three nodes.

All 48 lower-chart parent matrices carry exactly the
two original normal coordinates \(a,b\), up to their
order permutation. There is no tangent monomial
in either normal row. The full source and unit maps of
\eqref{iv:eq:K99:LS-4} pull back along \eqref{iv:eq:K99:LS-7a}. The proper blowdown is the
identity on the outer source boundary.

The normal coefficient frames in \eqref{iv:eq:K99:LS-6} are globally defined on
each of these finite-domain surfaces. The adjacent source arrow
fixes them. The \(B\) arrow fixes them identically. The \(h\)
arrow multiplies them by \(p^{-2},p^2\), whose restrictions to
the fixed surface are both one. To verify the normal derivative,
use \(p=1+ab\): its first derivatives in the two normal directions
vanish at \(a=b=0\). Thus the full derivative of \eqref{iv:eq:K99:LS-4} has the
stated normal diagonal with no tangent-to-normal correction.
It gives the equivariant holomorphic bundle isomorphism
\begin{equation}\label{iv:eq:K99:LS-8}
N_F=\mathcal O_{(+1)}\oplus\mathcal O_{(-1)},
 \quad (a,b)\longmapsto(c^{-j}a,c^jb),
\end{equation}
on the parent finite domain, and its pullback on
every one of the charts \eqref{iv:eq:K99:LS-7a}. The physical
characters and the inverse coefficient map are part of
this formula.

\Needspace{4\baselineskip}
\par\medskip\noindent\emph{The side-annulus map and its determinant.}\phantomsection\label{iv:proof:K99:LS-3}

Put \(k=4j+l\). Solving \eqref{iv:eq:K99:LS-2}--\eqref{iv:eq:K99:LS-3} gives
\begin{equation}\label{iv:eq:K99:LS-9}
a=\frac{W_C}{P^{3(j+1)}v^k},\qquad
 b=\frac{P^{3(j+1)}v^{k+1}}{W_C}.
\end{equation}
On the fixed outer source annulus the full boundary map to the
ordinary scalar chain is \eqref{iv:eq:K99:LS-10}:
\begin{equation}\label{iv:eq:K99:LS-10}
\begin{aligned}
 U_k=V_C/s^k
 &=P^{3(j+1)-k}u_s^kZ^{-1}a,\\
 V_k=s^{k+1}/V_C
 &=ZP^{k+1-3(j+1)}u_s^{-k-1}b,
 \qquad V_C=s\Delta V_{\rm T}.
\end{aligned}
\end{equation}
Every coefficient and its reciprocal is defined on that annulus. Substituting the exact \eqref{iv:eq:K99:LS-6} quotient map gives
\begin{equation}\label{iv:eq:K99:LS-11}
\begin{aligned}
 U_k&=P^{3-l}u_s^l Z_*^{-1}
       (\lambda _0qK)^j a_{\rm ref},\\
 V_k&=Z_*P^{l-2}u_s^{-l-1}
       (\lambda _0qK)^{-j}b_{\rm ref}.
\end{aligned}
\end{equation}
Here \(cu_s^4=\lambda _0qK\) is the equality \eqref{iv:eq:K99:LS-1},
for the suspension coefficient. The inverse
map divides by the complete displayed coefficients. Their
product is
\begin{equation}\label{iv:eq:K99:LS-12}
\det(\text{normal coefficient map})=P/u_s,
 \qquad U_kV_k=(P/u_s)ab=s.
\end{equation}
The \(j=0\) representative gives the two coefficients
\(P^{3-l}u_s^l/Z_*\) and
\(Z_*P^{l-2}u_s^{-l-1}\). Before that representative is
chosen, the factors \((\lambda _0qK)^{\pm j}\) remain in
the full atlas map. Applying \(h\) to \eqref{iv:eq:K99:LS-10} gives precisely
\((U_k,V_k)\mapsto(R^{-3}U_k,R^3V_k)\); applying \(B\)
gives the full opposite factors \(\lambda _0qK\) at the
target labels \(k+4\). These are the side-chain
periods and physical line maps.

For use with the individual source components, insert
\(Z_*=P^I x_I\). The two boundary factors in the
\(j=0\) representative become
\begin{equation}\label{iv:eq:K99:LS-13}
P^{3-l-I}u_s^l x_I^{-1},\qquad
 P^{l-2+I}u_s^{-l-1}x_I.
\end{equation}
Their sum of \(P\)-orders is one. The full quasi-period
under \(I\mapsto I+3\) is \((P^{-3},P^3)\).
These formulas describe the annular coefficients;
their domains and the Cartier generator \eqref{iv:eq:K99:LS-5} remain
part of any continuation across the interior divisor.

\par\medskip\noindent\emph{The exact scalar-chain boundary of the collision completion.}\phantomsection\label{iv:proof:K99:E104}

The source period is
\[
 h:(Z,a,b)\longmapsto(P^3pZ,p^{-2}a,p^2b).
\]
After substituting in \eqref{iv:eq:K99:LS-10} its normal arrow is
\begin{equation}\label{iv:eq:K99:E104-3}
h:(U_k,V_k)\longmapsto(R^{-3}U_k,R^3V_k).
\end{equation}
The suspension is
\[
 B:(j,k,Z,a,b)\longmapsto
       (j+1,k+4,P^{-1}Z,ca,c^{-1}b).
\]
Its complete transformed arrow is
\begin{equation}\label{iv:eq:K99:E104-4}
(U_{k+4},V_{k+4})(Bz)
       =(\lambda_0qK\,U_k(z),(\lambda_0qK)^{-1}V_k(z)),
\end{equation}
where the target labels mean the coordinates of the transported point in the target chart. Indeed the extra factors are \(u_s^4c\) and its inverse, and \(u_s^4c=\lambda_0qK\) literally. Thus this is the chain of the original suspension \(s^4\lambda_0qK\), including its full source translation. 

The coordinate \(V_C=s\Delta V_{\rm T}\) in \eqref{iv:eq:K99:LS-10} is the typed point-line coordinate from \hyperref[iv:proof:K99:E90]{the point-theta coefficient} and \hyperref[iv:proof:K99:E99]{the two point lifts}. Its comparison with the uncorrected ordinary line is \eqref{iv:eq:K99:E88-5}, including the label shift by one and the complete unit \(e=P\Delta/u_s\). At a point/O coincidence its extending arrow is the module map \eqref{iv:eq:K99:E99-7} on the Cartier generator \eqref{iv:eq:K99:E99-8}. 

The root and cap labels are also retained. On the quadratic cap the scalar root is \(r_0s^2\); its primitive root map shifts a scalar-chain label by two, and its square shifts it by four and equals \(s^4\lambda_0 B_{\rm sel}'\). Write \(\tau_s=\log s/(2\pi i)\), \(s_\infty=\log q_\infty/(2\pi i)\), and keep \(q=q_\infty^{-1}h\). The complete annular origin square is
\begin{equation}\label{iv:eq:K99:E104-5}
\begin{aligned}
 F&=F_0+2\tau_s s_\infty\delta,\\
 o_{\mathrm{ord}}&=2\tau_s\frac{\log q}{2\pi i}\delta,
 \qquad
 o_{\mathrm{cap}}=2\tau_s\frac{\log h}{2\pi i}\delta,\\
                  F+o_{\mathrm{ord}}-o_{\mathrm{cap}}&=F_0.
 \end{aligned}
\end{equation}
Its initial-to-endpoint maps are \(q^2\) and \(h^2\), and its endpoint-to-initial maps are their inverses. The equality \(q_\infty^2q^2=h^2\) is the directed closing square, with the full root character and reference integral cochain of \hyperref[iv:proof:K99:E77]{the reference annular map} and \hyperref[iv:proof:K99:E87]{the parameter-torus square}. The equality of these full annular maps, rather than equality of only their norms, is used at the cap.

\par\medskip\noindent\emph{The whole point-frame map at the lower boundary.}\phantomsection\label{iv:proof:K99:E106}

The scalar chain in \hyperref[iv:proof:K99:E104]{the side-chain and cap arrows} is written in the completed coefficient \(V_C\). To compare its normal frame with the original physical point line, one must compose \hyperref[iv:proof:K99:E90]{the point-theta coefficient}\textquotesingle s entire typed coefficient map. Put \(V_{\rm pt}=f_{P^6}(Z)v_M\), in the point-theta frame. Then
\begin{equation}\label{iv:eq:K99:E106-1}
V_C=P^6U_6Z^{-3}V_{\rm pt},\qquad
 H:(V_C\longmapsto V_{\rm pt})=P^{-6}U_6^{-1}Z^3V_C.
\end{equation}
Its inverse has the reciprocal displayed factor. These are coefficient arrows between their specified line frames; the source-period multipliers on the two sides differ and are explicitly intertwined below. On the collar of \(\partial U\) every factor in H is nonzero. At a point/O coincidence the extension is by \eqref{iv:eq:K99:E99-7} on its stated Cartier generator, rather than by treating a meromorphic theta ratio as a nonzero function.

For the representative \(j=0\), \(k=l\), the complete reference point-frame scalar normal is
\begin{equation}\label{iv:eq:K99:E106-2}
U_l^{\rm pt}=V_{\rm pt}/s^l
   =P^{-3-l}u_s^l U_6^{-1}Z^2a_{\rm ref}.
\end{equation}
For arbitrary \(j,k=4j+l\) it is
\begin{equation}\label{iv:eq:K99:E106-3}
U_k^{\rm pt}
  =P^{3(j+1)-k-6}u_s^kU_6^{-1}Z^2c^j a_{\rm ref}.
\end{equation}
The inverse negative normal coefficient is exactly its reciprocal times \(s\). Consequently the source-coordinate exponent in the reference normal map is \(+2\), after the full point-line comparison. \eqref{iv:eq:K99:LS-10} remains the correct \(V_C\)-chain map; using it directly as an original point-line frame would omit H.

The period arrows verify the type of H. Since \(Q=P^2R\),
\begin{equation}\label{iv:eq:K99:E106-4}
H\circ h_C=h_{\rm pt}\circ H,
 \qquad h_{\rm pt}:(Z,V_{\rm pt})\longmapsto(QZ,P^6V_{\rm pt}).
\end{equation}
Indeed \(Q^3R^{-3}=P^6\). The suspension arrow is
\begin{equation}\label{iv:eq:K99:E106-5}
H\circ B_C=B_{\rm pt}\circ H,
 \qquad B_{\rm pt}:(Z,V_{\rm pt})\longmapsto
       (P^{-1}Z,\lambda qK P^{-3}V_{\rm pt}).
\end{equation}
All \(P,R,U_6\) are source-base functions fixed by these translations. The factor \(P^{-3}\) in \eqref{iv:eq:K99:E106-5} is therefore the result of the source translation in \(Z^3\); it is not a new bounded scalar. In the point-frame scalar chain the four-step arrow has coefficient \(\lambda_0qK P^{-3}\), with its reciprocal on the negative normal coordinate.

The annular map \(F_0\) in \hyperref[iv:proof:K99:E77]{the reference annular map} is the original point-line/root map. On a boundary chart written in \(V_C\), the map into that annular comparison is consequently \(F_{\rm pt}\circ H\). Its inverse is \(H^{-1}\circ F_{\rm pt}^{-1}\). \eqref{iv:eq:K99:E104-5} and the \(q^2/h^2\) closing square apply to \(F_{\rm pt}\); these physical scalars commute with H. Hence the composed map has the same directed closing, while retaining all of H\textquotesingle s source and line powers. The collar flow in \hyperref[iv:proof:K99:E105]{the relative exterior flow} is prescribed after the full point-frame map \eqref{iv:eq:K99:E106-1}.

To keep the complete lower representative, apply the deck \(B^{-j}\) before comparing the fixed-source chart. It sends the source-cell label to \(I=i+j\), the source coordinate to \(Z_*=P^jZ\), and the normal coordinates to \(a_{\rm ref}=c^{-j}a\), \(b_{\rm ref}=c^jb\). The inverse is the stated \(B^j\) with its full source and line multipliers. Formula \eqref{iv:eq:K99:E106-3} then becomes
\begin{equation}\label{iv:eq:K99:E106-6}
\begin{aligned}
U_k^{\rm pt}
 &=P^{-3-l}u_s^lU_6^{-1}Z_*^2
       (\lambda_0qK P^{-3})^j a_{\rm ref},\\
V_k^{\rm pt}
 &=P^{l+4}u_s^{-l-1}U_6Z_*^{-2}
       (\lambda_0qK P^{-3})^{-j}b_{\rm ref}.
\end{aligned}
\end{equation}
Here \(V_k^{\rm pt}=s^{k+1}/V_{\rm pt}\).
The product of the positive and negative coefficients is \(P/u_s\).
The \(j\)-factor is the point-frame suspension coefficient \eqref{iv:eq:K99:E106-5}. This equality also verifies that the point-frame comparison commutes with the source-cell and chain representative, including the full \(c\) factor.

\par\medskip\noindent\emph{The marked volume and relative tangent class.}\phantomsection\label{iv:proof:K99:LS-4}

The original marked volume from \eqref{iv:eq:K99:E96-10} is
\begin{equation}\label{iv:eq:K99:LS-14}
\mathcal V_{\rm orig}
 =(2J_{ts}/a_{\rm T})P\,
 dx\wedge dy\wedge dv\wedge dU_j/U_j.
\end{equation}
From \(v=ab\) and \(U_j=P^3(ab)^l a\), wedge multiplication
gives the exact identity
\begin{equation}\label{iv:eq:K99:LS-15}
dx\wedge dy\wedge dv\wedge dU_j/U_j
 =-dx\wedge dy\wedge da\wedge db.
\end{equation}
Thus the full coefficient in the lower chart is
\(-(2J_{ts}/a_{\rm T})P\). The change to \eqref{iv:eq:K99:LS-6} does
not alter this four-form: its extra term is a multiple
of \(dv\wedge d\log c(P,v)\), which vanishes after
wedging with \(dx\wedge dy\), since \(P=xy\).
The original \(P\) determinant divisor and the full unit
therefore remain in these invariant normal frames.

The source blowdowns \eqref{iv:eq:K99:LS-7a} also give a definite relative
tangent comparison with their minimal parents. For one
ordinary blowup the two displayed Jacobians give
\(K_{\widetilde F}=f^*K_F+E\), with \(E^2=-1\)
and \(f^*K_F\cdot E=0\). Replacing the point by its
exceptional projective line raises the Euler
number by one. Thus the relative change of
\(p_1=c_1^2-2c_2\), with the identity boundary map,
is \(-1-2=-3\). Applying the nine specified blowups
gives
\begin{equation}\label{iv:eq:K99:LS-16}
\Delta\!\int p_1(TF)=-27
\end{equation}
for each lower surface. This is a relative tangent
calculation for the blowdown, with all centres
inside the finite domain. Its original-volume
Jacobian factors are also explicit: in the four
source maps \eqref{iv:eq:K99:LS-7a} the determinant is respectively
\(-r^2t, -rt^2, t^2,-t^2\), in the displayed
coordinate orders. These factors remain in \eqref{iv:eq:K99:LS-14}.

The integral exceptional intersection calculation is
also explicit. At each source node the three strict
exceptional rays in order \((2,1),(1,1),(1,2)\)
have intersection matrix
\begin{equation}\label{iv:eq:K99:LS-17}
I_E=\begin{pmatrix}-1&1&0\\1&-3&1\\0&1&-1\end{pmatrix}.
\end{equation}
The primitive total-transform basis has columns
\((1,1,1),(1,0,0),(0,0,1)\). Its integral matrix
\(T\) has determinant \(-1\) and
\(T^tI_ET=-I_3\). The relative canonical divisor,
read from the same Jacobians, has strict-basis
coefficient vector \((2,1,2)\) and square \(-3\).
The three exceptional replacements raise the Euler
number by three. Hence the relative tangent
Pontryagin change is \(-3-2\cdot3=-9\) at
each node, agreeing with \eqref{iv:eq:K99:LS-16} for all three nodes.
This is an integral basis comparison, with every
exceptional component and its multiplicity retained.

\par\medskip\noindent\emph{The relative exterior comparison and the lower surfaces.}\phantomsection\label{iv:proof:K99:E105}

The source resolution itself has a smooth family across this collision. In the first blowup chart \(U=xU_1\), its remaining equation is \(U_1V=x(x-s)\). The marked small resolution has
\begin{equation}\label{iv:eq:K99:E105-1}
x=S_0T_0,\qquad x-s=S_1T_1,
 \qquad s=S_0T_0-S_1T_1,
 \qquad (S_0,S_1)\ne(0,0).
\end{equation}
The differential of the last function has a nonzero \(T_0\) or \(T_1\) coefficient. In the other first-blowup chart \(x=Ux_1\), the equation gives \(V=Ux_1^2(Ux_1-s)\) and \(s\) is an independent coordinate. These are the two source-resolution charts; together they prove that projection to the source parameter is a submersion. Shrink \(U\) so that its boundary contains no moving singular source fibre. Its source family is then a proper smooth family with boundary. The original section, point-line Cartier data and the full root/cap maps remain those of \hyperref[iv:proof:K99:E61]{the source formulas} and \hyperref[iv:proof:K99:E77]{the reference annular map}.

Fix a nonzero reference source parameter \(s_*\). Use an independent real variable \(a\in[0,1]\), put
\begin{equation}\label{iv:eq:K99:E105-2}
\sigma_a(s)=(1-a)s+a s_*,
\end{equation}
and carry \(s\) as the scalar-chain parameter. Thus the chain equation is always \(U_kV_k=s\), and the scalar is always \(s^4\lambda_0\). The source parameter is \(\sigma_a(s)\). On the collar of \(\partial U\) its source surface is smooth, its full point line and translation extend, and the invertible suspension lift is \(B_{\rm sel}(\sigma_a(s))\). Its chain action shifts \(k\) by four, with that complete source and line map. The root chart has the two-step map and the exact square \eqref{iv:eq:K99:E104-5}.

Projection to \(a\) on this chain family is a submersion, including its central nodes. To give the local lift explicitly, choose a source-family chart and a frame of its point line, lift \(\partial_a\) in that source chart, and take zero derivatives of the two chain coordinates. The equation \(U_kV_k=s\) is preserved because \(s\) is fixed. Across a change of line frame by \(g\), the same vector field has the opposite additional normal terms \((\partial_a\log g)U_k\) and \(- (\partial_a\log g)V_k\). Across a suspension overlap one applies the derivative of the complete source and line map \(B_{\rm sel}(\sigma_a(s))\). These are typed lifts on the quotient charts, including all unit derivatives. 

Take a finite partition of unity on the compact quotient collar, keep the prescribed maps from \hyperref[iv:proof:K99:E104]{the side-chain and cap arrows} on its boundary, and average the resulting field over the physical circle and the finite root group. Its \(a\)-component remains one and its \(s,t\)-components remain zero. A fundamental cover has four consecutive chain labels over the compact source collar; the nonzero suspension shifts this finite cover into successive labels. This makes the flow complete for \(0\leq a\leq1\). Let \(\Psi_{a_0\to a_1}\) be this flow. Uniqueness for the same
chartwise differential equation gives
\(\Psi_{a_1\to a_0}\Psi_{a_0\to a_1}=1\).
Thus \(\Psi_{0\to1}\) is the equivariant collar diffeomorphism
and \(\Psi_{1\to0}\) its inverse, with source, physical line
and both normal derivatives transported by the displayed formulas.

The same construction on the complement of \(U\) uses the original full cap and annular cochain of \eqref{iv:eq:K99:E104-5}. On the outer parameter circle the selected \(I_1\) remains disjoint from this collision. Its source-node, Picard and Hom coefficients are the extending coefficients on the full source-parameter disc. Near the selected tube, prescribe their Cox-coordinate map with the physical height character \(q\) unchanged. On an overlap the opposite weight-normal gauges and the complete period label are carried. The resulting normal arrow transports the physical Hopf line, and its fixed three-ball extension is the product arrow of \cref{night:P3K.42,night:P3K.68}. Thus the selected conifold replacement is carried on both sides of the exterior comparison, with the first-to-second clutch direction from \cref{night:P3K.68}. This is the comparison of the outer smooth family with the collar chain constructed above.

There are four lower fixed surface patches in the collision completion and four in the fixed-source scalar chain. Their boundaries are paired by this flow. The scalar-chain labels are reduced modulo four only after applying the full source/line suspension; the root labels reduce by two through the specified quadratic cap. The relative comparison closes each collision patch with an oppositely oriented reference patch. The normal bundles on those closed doubles are glued by the derivative of the boundary flow, including \eqref{iv:eq:K99:LS-10} and the point-line generator map. Their relative characteristic classes must therefore be calculated in those prescribed frames.

\par\medskip\noindent\emph{The closed lower-double normal classes.}\phantomsection\label{iv:proof:K99:E108}

The reference normal lines in this section are the original point line and its inverse. \hyperref[iv:proof:K99:E106]{The point-frame boundary map} fixes these line types. On the reference scalar chain the coordinates are \(V_{\rm pt}/s^k\) and \(s^{k+1}/V_{\rm pt}\); a point-line frame change by \(g\) acts as \((g,g^{-1})\). Thus the two reference complex normal bundles, with their physical characters \((+1,-1)\), are literally
\begin{equation}\label{iv:eq:K99:E108-1}
M_6\oplus M_6^{-1}.
\end{equation}
The comparison from the collision chart is the two-coordinate map \eqref{iv:eq:K99:E106-6}. It commutes with both full source periods by \eqref{iv:eq:K99:E106-4}--\eqref{iv:eq:K99:E106-5}, and its cap composition is \(F_{\rm pt}\circ H\), with the stated inverse. These equations specify the reference line whose class is evaluated below.

The parent source in \eqref{iv:eq:K99:LS-7} is the Tate minimal source with \(Q=P^3\). The source-base change is \(t=t(P,P)\), with nonzero derivative \(1/2\) at the origin. The full Tate/Weierstrass morphism in \hyperref[iv:proof:K99:E81]{the Tate morphism} therefore identifies it with the central minimal \(I_3\) source of \hyperref[iv:proof:K99:E63]{the translation graph}, preserving the ordered source cycle and O. One may verify the extension by the three charts \(x_Iy_I=P\) and their adjacent inverses in \eqref{iv:eq:K99:LS-7}; they resolve the same Weierstrass nodal equation and have no exceptional \((-1)\)-curve over that equation. The marked source small-resolution family \eqref{iv:eq:K99:E105-1} transports this source with boundary to the chosen fixed-source reference.

The Cartier family is \eqref{iv:eq:K99:E73-3}--\eqref{iv:eq:K99:E73-7}. Transporting its point line through that source family gives the reference class
\begin{equation}\label{iv:eq:K99:E108-2}
D=3F-C_1+C_2=(3,2,4),\quad
 D^2=-6,\quad D\cdot F=0,
\end{equation}
where \(F=C_0+C_1+C_2\). Its intersection matrix in the ordered primitive component basis is
\begin{equation}\label{iv:eq:K99:E108-3}
I_{I_3}=\begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix}.
\end{equation}
All three components are source curves. The canonical divisor section of \(\mathcal O(D)\) is nonzero on the outer boundary, since its divisor is contained in the central fibre. The full \(s\Delta r_6\) Cartier map in \hyperref[iv:proof:K99:E73]{the central Cartier line} and the point-frame map in \hyperref[iv:proof:K99:E106]{the point-frame boundary map} carry this section to the original point line. Hence the boundary restriction of this reference Chern class vanishes integrally. The nine blowups on the collision side are interior and their two normal rows are unchanged.

Here is the full boundary-gauge calculation. The three node charts \(xy=P\) give three Lefschetz handles with the same primitive vanishing cycle \(a\). The loop through the three components is denoted \(b\). Thus the source patch has \(H_1=\mathbb Z\langle b\rangle\). Its boundary has the torus-mapping-torus presentation
\begin{equation}\label{iv:eq:K99:E108-4}
[a,b]=1,\qquad \alpha a\alpha^{-1}=a,\qquad
 \alpha b\alpha^{-1}=a^3b.
\end{equation}
The exponent three is the period \(Q=P^3\); it is also the product of the three node-chart monodromies. Abelianization gives
\begin{equation}\label{iv:eq:K99:E108-5}
H_1(\partial S;\mathbb Z)
   =\mathbb Z\langle b,\alpha\rangle\oplus
     \mathbb Z/3\langle a\rangle.
\end{equation}
The source inclusion keeps \(b\). The primitive vanishing-cycle handles kill \(a\), and the O-section disc kills \(\alpha\). Therefore the quotient of integral boundary \(H^1\) by the image of source \(H^1\) is generated by the primitive base-circle class \(\alpha^*\). The homomorphisms from the torsion cycle to \(\mathbb Z\) are zero.

On the doubled source, the clutch with frame relation
\begin{equation}\label{iv:eq:K99:E108-6}
e_R=(t/\eta)e_L
\end{equation}
has the meromorphic section \((t/\eta)e_L\) on the left and \(e_R\) on the right. It has precisely the fibre divisor \(F\). Hence the Mayer--Vietoris connecting map sends the \(\alpha^*\) to the class of \(F\), with this direction and coefficient one. The source coordinate \(P\) has the same positive boundary winding as \(t\), because their ratio extends nonzero.

Apply this map to both boundary coefficient gauges in \eqref{iv:eq:K99:E106-6}, after using the reference divisor frame of \eqref{iv:eq:K99:E108-2}. Their \(b^*\) components extend over the source. Their remaining components are integral multiples \(\nu_+\alpha^*,\nu_-\alpha^*\), with \(\nu_\pm\) defined by the degree of those full coefficient ratios on the oriented base circle. Thus their effect on the glued normal classes is addition of \(\nu_+F,\nu_-F\). This retains the full powers of \(P,Z_*,u_s,U_6\), the suspension unit and the cap arrow; the winding is measured by these full coefficient ratios. The equalities
\begin{equation}\label{iv:eq:K99:E108-7}
F^2=0,\qquad D\cdot F=0
\end{equation}
follow by moving a smooth nearby fibre away from the central components. They also follow directly from \eqref{iv:eq:K99:E108-3}. Consequently those connecting classes change none of the two normal squares or their mixed product.

The normal boundary flow can be chosen to carry the two original complex normal lines. In every source/line chart its normal linearization multiplies the positive line by the complex frame coefficient and the negative line by its reciprocal. Derivatives of the source parameter \(s=U_kV_k\) vanish in either normal direction along the fixed surface. A physical-circle-invariant partition has no linear term in either nonzero-weight normal coordinate. Thus the patched field of \hyperref[iv:proof:K99:E105]{the relative exterior flow} has the same complex diagonal normal linearization. Its flow and the point-frame map H preserve the two signed complex eigenlines. The finite root and cap maps are complex-linear on the physical line and preserve these signs as well.

Let \(x_+,x_-\) be the two complex normal Chern classes on one closed collision-minus-reference lower double. The collision classes are zero by \eqref{iv:eq:K99:LS-8}, the reference classes are \(D,-D\) by \eqref{iv:eq:K99:E108-1}, and the reference surface has the opposite orientation. Equations \eqref{iv:eq:K99:E108-6}--\eqref{iv:eq:K99:E108-7} therefore give the equalities
\begin{equation}\label{iv:eq:K99:E108-8}
\int x_+^2=6,\qquad \int x_+x_-=-6,\qquad
 \int x_-^2=6.
\end{equation}
Choose the Hermitian metric on \(L_-\). The map
\(\overline{L_-}\to L_-^*\) sends \(\overline w\) to
\(v\mapsto h(v,w)\), and its inverse is the metric dual.
Thus the positive-weight complex normal bundle
\(L_+\oplus\overline{L_-}\) has determinant
\(L_+\otimes L_-^*\), with class \(x_+-x_-\).
Conjugating this one complex normal factor reverses its real
orientation; the normal-link calculation below continues to use
the original signed weights \((+1,-1)\).
For this positive-weight complex normal bundle \(E_+\), the
canonical even spinor bundle is \(S^+=\Lambda^0E_+\oplus\Lambda^2E_+\),
with Clifford multiplication given by exterior multiplication minus
metric contraction. Its determinant map sends
\((1,0)\wedge(0,\eta)\) to \(\eta\); the inverse is the same
formula in the opposite direction. Thus its determinant has class
\(x_+-x_-\) and square 24. The class \(x_++x_-\) has square zero. The tangent comparison is \eqref{iv:eq:K99:LS-16}: the parent source family is a boundary-preserving diffeomorphism, and its nine blowups contribute \(-27\). For normal weights \((+1,-1)\), the expansion in \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas}, with physical \(M=U^*\), is
\begin{equation}\label{iv:eq:K99:E108-9}
k_M=\int(x_+^2+x_-^2-x_+x_-),\qquad
 \ell_M=\int\{p_1(TF)+(x_++x_-)^2\}.
\end{equation}
Thus each of the four closed lower doubles has the physical inner pair
\begin{equation}\label{iv:eq:K99:E108-10}
(k_M,\ell_M)=(18,-27).
\end{equation}
Adding precisely the four doubles to the compact subtotal of \eqref{iv:eq:K99:FS-21} gives the complete fixed-inner pair for this relative filling,
\begin{equation}\label{iv:eq:K99:E108-11}
(k_M,\ell_M)_{\rm inner}=(27,12).
\end{equation}
This is the inner boundary calculation, with its physical line and all reference gauges. The outer family and Jin parameter reversal are separate maps.

\par\medskip\noindent\emph{The compact relative filling and outer physical transfer.}\phantomsection\label{iv:proof:K99:E109}

The three native corner models have 490, 528 and 494 charts, constructed in \hyperref[iv:proof:K99:E100]{the native corner refinements} and \hyperref[iv:proof:K99:PC0]{the one-end corner construction}. Their generic overlap is the 480-cone period comparison, including all \(p,b,c,f\) coefficients. They construct the completion of the total physical line over the blowup of the \((P,R)\) bidisc. The original base functions \(s,t\) are the analytic functions of \(P,R\) supplied by \hyperref[iv:proof:K99:E81]{the Tate morphism}; they remain functions on this completion. A central map to a single unchanged source resolution is neither introduced nor used: \hyperref[iv:proof:K99:E101]{the source-height obstruction} proves the obstruction to that stronger requirement. The comparison with the original family is the source/Cartier map on every required marked boundary chart, as specified in \hyperref[iv:proof:K99:E90]{the point-theta coefficient} and \hyperref[iv:proof:K99:E99]{the two point lifts} and \hyperref[iv:proof:K99:E104]{the side-chain and cap arrows} and \hyperref[iv:proof:K99:E106]{the point-frame boundary map}.

Here are the properness and face identifications for the compact cut. On the three native valuation planes the two lattice matrices are respectively
\begin{equation}\label{iv:eq:K99:E109-1}
\begin{pmatrix}r&0\\0&9r+t\end{pmatrix},\qquad
 \begin{pmatrix}3r&-r\\0&3r+4t\end{pmatrix},\qquad
 \begin{pmatrix}5r&r\\r&2r+t\end{pmatrix}.
\end{equation}
Their determinants are \(r(9r+t)\), \(9r^2+12rt\), and \(9r^2+5rt\). For positive heights these are positive. The native polytopes of \hyperref[iv:proof:K99:E98]{the semifree zero-end parent}, \hyperref[iv:proof:K99:E96]{the one-end factor fan} and \hyperref[iv:proof:K99:E95]{the infinity period fan} are finite fundamental domains for these lattice translations; their shared faces are paired by the full period maps. \hyperref[iv:proof:K99:E100]{The native corner refinements} and \hyperref[iv:proof:K99:PC0]{the one-end corner construction} verify the support equality separately in every parent cone, all primitive multiplicities and all nonnegative integral monomial maps. The common refinements are proper toric refinements of those same supports.

On the lower rank-one ends the remaining period acts as follows. At zero it acts on the source unit by \(Z\mapsto PZ\); at one it is \(Z\mapsto P^3pZ\); at infinity it is \(Z\mapsto RZ\). On each corresponding source annulus it is a contraction with modulus bounded away from one. The chain indices and the full source period make its quotient the compact Tate source, with the three-node closure in \eqref{iv:eq:K99:LS-7} at the one-end. A nonzero period either moves a positive-height cell or acts by this contracting source period on the lower unit chart. It therefore has no new fixed point in the quotient atlas. The finite physical-circle stabilizers computed from the primitive chart weights are separate from these period identifications.

For an analytic compactness check, use the exact logarithmic period matrix \eqref{iv:eq:K99:E82-1} on the ordinary part, with its uniform strict gap \eqref{iv:eq:K99:E82-3}. Its inverse sends the two logarithmic norms to the real period coefficients. Taking both coefficients in a closed unit interval gives a fundamental norm cut. The angular variables are compact. The full units in all native face maps have bounded logarithms on their respective closed small base charts. The strict gap and \eqref{iv:eq:K99:E109-1} bound the resulting finite shifts in the norm cuts; at a lower rank-one face the remaining bound is the explicit source contraction just described. In the regular monomial charts these cuts lie in finitely many closed coordinate polydiscs, with their finite face identifications. Their closure is therefore compact. The nonzero-period translates of an ordinary compact chart are locally finite by \eqref{iv:eq:K99:E82-1}; the same statement in a lower chart follows from the contraction or chain-index shift. These two checks prove Hausdorff proper gluing at the cut. The base blowup is proper, and the native subdivisions do not add another boundary face.

Cut this completed collision fourfold over the closed source disc \(U\) and scalar disc \(|s|\leq\epsilon\), rounding corners equivariantly. Call the result \(W_c\). Its protected side boundary is given by \hyperref[iv:proof:K99:E104]{the side-chain and cap arrows}, and its outer parameter boundary is the coupled family. Let \(W_r\) be the fixed-source scalar chain with the same \(s^4\lambda_0\), four consecutive node labels and point line \(M_6\). Glue \(W_c\) to \(-W_r\) using \hyperref[iv:proof:K99:E105]{the relative exterior flow}\textquotesingle s completed side flow, prescribed in the point frame by \hyperref[iv:proof:K99:E106]{the point-frame boundary map}. This gives the compact oriented relative eight-manifold \(W_{\rm rel}\), with its physical circle. Its fixed set consists exactly of the 108 compact curves, 186 compact surfaces, two separate ten-point blocks, and four lower/reference doubles already calculated. The minimal-face/period extraction covers every regular chart and every paired facet, so no further fixed component is omitted.

The exterior extension of the boundary flow retains the finite cap word. On the root cap it is the same scalar factor \(r_0s^2\) multiplying the full map \((-1)^dF_2(\sigma)D\); its square is the same \(s^4\lambda_0 B_{\rm sel}'(\sigma)\). The source/line maps of \hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E71]{the line norm} extend on the entire source-parameter disc. The ordinary/root overlap is the full reference-cochain map specified in \hyperref[iv:proof:K99:E77]{the reference annular map}, and its source dependence extends on that disc. In the \(V_C\) chart its input is \(F_{\rm pt}\circ H\), with inverse \(H^{-1}\circ F_{\rm pt}^{-1}\). The two forward parameter arrows remain \(q^2,h^2\), and the inverse closings remain \(q^{-2},h^{-2}\). They satisfy \eqref{iv:eq:K99:E87-8} on both sides of the comparison, including every restored integer sector deck and the fixed finite character.

On the selected \(I_1\) collar, the source node remains nondegenerate throughout the source-parameter disc. The selected period unit, the point-line coefficient and the normalized Hom coefficient \(B_{\rm sel}/q\) extend and are nonzero there. At the central source parameter the last coefficient is \(4/t_{\rm selected}\), from \hyperref[iv:proof:K99:E69]{the whole selected-zero section} and the selected height; it is nonzero. The selected marked Picard coordinate is the analytic unit of \hyperref[iv:proof:K99:E64]{the selected-node map}. The point/O Cartier arrow remains a map of line modules when the two sections meet: its local generator \(w/(w-w_6(\sigma))\) is carried to the corresponding nonzero line frame. The point-line Cartier family therefore supplies the selected normal coefficient.

Prescribe the exterior source flow to keep \(q=t-t_{\rm selected}(\sigma)\) fixed on this collar; its base component there is the derivative of the written selected-value function. On \(\partial U\) it keeps \(t\) fixed, and at the cap it keeps \(q_\infty\) fixed. These collars are disjoint. A relative partition of unity extends these prescribed base lifts, together with the source and point-line lifts, over the smooth compact exterior. Circle averaging and finite root averaging preserve the prescriptions and the full groupoid equations. This is the outside diffeomorphism used below.

The selected Cox charts are
\begin{equation}\label{iv:eq:K99:E109-2}
q=Zc_0c_1=Z'c'_0c'_1,\qquad
 Z'=Z^{-1},\qquad c'_i=Zc_i,
\end{equation}
The physical weights in the order \((c_0,c_1,Z)\) are \((-1,+1,0)\). The node/source and Cartier maps above carry these equations and the height \(q\) literally. After the normalization coordinate of the compact fixed \(\mathbb P^1\) is fixed, each of the two signed normal lines has scalar automorphism depending only on the source parameter; its nonzero value and reciprocal extend through that parameter disc. Their product is prescribed by the height equation. The remaining opposite factors \((g,g^{-1})\) induce the physical Hopf arrow \(q_H\mapsto q_Hg/|g|\). The logarithm exists on the source disc; any common scalar-parameter winding is carried unchanged on both sides.

The parameter endpoint comparison makes that last statement literal. \eqref{iv:eq:K99:E87-9} at this collar has the same period reindex \(B^2\) on both sides and the full bounded maps
\begin{equation}\label{iv:eq:K99:E109-3}
R_{2,\sigma}=(P_{{\rm sel},\sigma}^2Z,
                    \lambda^{-2}\beta_\sigma^{-2}V),\qquad
 R_{2,*}=(P_{{\rm sel},*}^2Z,
                    \lambda^{-2}\beta_*^{-2}V).
\end{equation}
Their comparison has factors \(P_{{\rm sel},\sigma}^2/P_{{\rm sel},*}^2\) and \(\beta_*^2/\beta_\sigma^2\), with the complete source-coordinate change carried as above. These are extending source-disc units. The factor \(\lambda^{-2}\), with its winding, is identical in both expressions and is carried by the same reindex and closing square. 

Write the induced fixed-sphere map as the Möbius map of
\(A\in\operatorname{GL}_2(\mathbb C)\), varying on the source
disc. Identify its sphere with rank-one matrices in
\[
 \mathcal B=\{P=P^*\ge0:\operatorname{tr}P=1\},
 \qquad [z]\longmapsto zz^*/\|z\|^2.
\]
The inverse takes the image line of a rank-one matrix. The ball
map and its inverse are
\[
 P\longmapsto\frac{APA^*}{\operatorname{tr}(APA^*)},\qquad
 P'\longmapsto\frac{A^{-1}P'(A^{-1})^*}
 {\operatorname{tr}(A^{-1}P'(A^{-1})^*)}.
\]
The traces are positive and substitution gives both identities.
A path through the unitary and positive factors of the polar
decomposition of \(A\) connects this map to the identity and
preserves the outward orientation. In the product normal model
hold the Cox quaternion \(q_H\in S^3\subset\mathbb H\) fixed
and then apply \(q_H\mapsto q_Hg/|g|\) on its Hopf line.
The inverse uses the displayed inverse ball map and the transported
phase \(|g|/g\). This gives the normal three-ball cap map of \cref{night:P3K.42,night:P3K.68} with the same physical line.  Consequently the two selected tube removals and their conifold caps match through the exterior flow, including their full normal frames, the pairing \(M\otimes U\to\mathbb C\) in \eqref{iv:eq:K99:E102-3} and the first-to-second clutch direction.

The orbit hypotheses are the ones of \eqref{iv:eq:K95:EC25a}--\eqref{iv:eq:K95:EC25b} in \cref{night:P3K.95}. 
Choose the reference point of the source loop at \(s=\epsilon>0\),
so that \(\rho_*=(1/4+3\epsilon)^{1/2}>1/2\).
Use the arc
\begin{equation}\label{iv:eq:K99:K99-reference-arc}
\begin{gathered}
\rho(a)=(1-a)\rho_*-a+i\sin(\pi a),\qquad 0\le a\le1,\\
r(a)=\frac{1-\rho(a)^2}{3},\qquad
t_+(a)=\frac{(\rho(a)-1)^2(2\rho(a)+1)}{27}.
\end{gathered}
\end{equation}
Its interior has positive imaginary part and avoids the real parameters
\(0,\pm1/2,1,-1\). Its endpoint has \(\rho=-1\), \(r=0\), and
\(t_+=-4/27\). At this endpoint the source is exactly
\(y^2=x^3+tx+t^2\), with \(G=(0,t)\), the E6-B source of
\cref{night:P3F.41}. A contractible tube around this arc carries the
source, section, full Miller functions, \(M_6\), the selected zero,
quadratic root and character. The ordinary unselected collision at
the endpoint extends by \cref{night:P3K.96}, with its full point-line
and cap maps.

Let \(0<\tau\le1\) make \(\tau\lambda\) satisfy the uniform
contraction bounds on this compact tube. Join the given scalar to it by
\(\lambda_b=((1-b)+b\tau)\lambda\), with quadratic root
\(r_b=\sqrt{(1-b)+b\tau}\,r_{\rm base}\), \(0\le b\le1\).
The square root here is positive real. Decreasing the scalar increases
the logarithmic contraction bound in \hyperref[iv:proof:K99:E82]{the period bounds} and preserves the cap contraction.
The same chartwise horizontal construction below gives transport along
this interval and its reverse. It carries the given member to the smaller
scalar without changing its angular marking or finite character.
Use that smaller scalar on the compact source tube. In a source chart lift \(\partial_a\); in a
line frame use its induced complex linear lift. Across a frame change
\(v'=g v\), the fibre component changes by \((\partial_a\log g)v'\).
Across a suspension or cap chart apply the derivative of its full map.
A finite partition of unity and averaging over the physical circle and
the quadratic root group give a horizontal field with \(a\)-component one.
Prescribe its product lift on the matched selected tube and cap collars.
The quotient family is proper on the compact interval, so its flow
\(\Psi_a\) exists throughout; its inverse is the reverse-time flow.
It carries the marked source, physical line, cap character and Hopf tube
to the endpoint sphere of \cref{night:P3F.41}, for \(m=2,n=1\).
 The physical circle is free off the one selected fixed \(\mathbb P^1\), by the original fan weights and the strictly contracting primitive cap generator. The explicit Hopf boundary map and the primitive normal \(H_3\) map give the same orbit/conifold six-manifold and its physical Euler line as in \cref{night:P3K.68}. Choosing the horizontal connection to be product on the matched selected tube makes the return identity there; its physical Hopf lift uses the same complementary free bundle and the same tube identity. Thus \cref{night:P3K.68}\textquotesingle s piece maps and inverse-clutch relation apply to this completed outer boundary. 

Finally keep the two orientation reversals distinct. Write \(Y\) for the positive-parameter orbit five-manifold. The complex orientation of the original family is
\begin{equation}\label{iv:eq:K99:E109-4}
\operatorname{or}(W)=d\phi_\delta\wedge\operatorname{or}(Y)
                       \wedge dr\wedge d\theta.
\end{equation}
After the circle-first quotient, the outward outer boundary has orientation \(-\operatorname{or}(Y)\wedge d\theta\), because its radial normal crosses five directions. The inner fixed links have the physical orientation of \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas}. On the free part of \(W_{\rm rel}\), the line is the physical associated line \(M\), and the stable tangent splitting is \eqref{iv:eq:K99:E102-1}. Match its connections through the derivative and line maps of the exterior flow; this defines the transported connections on the glued boundary. Finite-chart Stokes, with multiplicity \(1/d\) on a stabilizer chart, therefore gives
\begin{equation}\label{iv:eq:K99:E109-5}
\operatorname{Pair}_{M,+}(c)-\operatorname{Pair}_{M,+}(r)
       =\operatorname{Pair}_{M,\rm inner}=(27,12).
\end{equation}
The parameter reversal is the following map, with the same full lifted return \(f\) on both sides:
\begin{equation}\label{iv:eq:K99:E109-5a}
\begin{aligned}
 Q_f^+&=(Y\times[0,1])/((y,1)\sim(f(y),0))\longrightarrow M_f,\\
 M_f&=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
 &[y,t]\longmapsto[y,1-t].
 \end{aligned}
\end{equation}
The physical-line map is \([v,t]\mapsto[v,1-t]\). At either endpoint its two identifications agree because the same full lift of \(f\) is used: the source relation \((v,1)\sim(\widetilde f(v),0)\) is sent to the target relation \((v,0)\sim(\widetilde f(v),1)\). Its inverse is the identical formula. This reverses the parameter orientation and preserves the physical line without an additional gauge. Consequently
\begin{equation}\label{iv:eq:K99:E109-6}
\operatorname{Pair}_{M,\rm Jin}(c)-\operatorname{Pair}_{M,\rm Jin}(r)
                              =(-27,-12).
\end{equation}
For the characteristic-pair composition, use the family over the parameter torus of \hyperref[iv:proof:K99:E87]{the parameter-torus square}. Its endpoint-fixed path square compares the diagonal path \((1,2)\) to the source path followed by the two scalar-root paths. The usual interval-concatenation pair of pants is obtained by thickening those two successive intervals and rounding their common corner. Pull back the family, its physical line and the selected tube along that map. Equations \eqref{iv:eq:K99:E87-8}--\eqref{iv:eq:K99:E87-10} and \eqref{iv:eq:K99:E109-3} give the same full lifted maps on the four parameter edges and their corner. The selected Hopf product extends across this pair of pants by the ball map just specified. It therefore gives an oriented seven-dimensional bordism of the completed six-manifolds with their physical lines. Closedness of \(x^3\) and \(p_1x\) makes the pair additive as integers on that bordism.

\hyperref[iv:proof:K99:E87]{The parameter-torus square} identifies this relative boundary with the fixed-scalar source loop \((1,0)\). Thus the computed physical pair of that loop on the initial selected fan is \((-27,-12)\), and its index from \cref{night:P3K.68} is
\begin{equation}\label{iv:eq:K99:E109-7}
\frac{4(-27)-(-12)}{24}=-4.
\end{equation}
The Hopf and inverse-clutch map of \cref{night:P3K.68}
therefore gives the stated oriented class \(24\) in
\(\Theta_7=\mathbb Z/28\).

\end{enumerate}
\end{proof}

\subsection{Fan changes of the selected E6 return}
\label{iv:sec:k100-remainder}

\begin{theorem}[The return on every unimodular selected fan]\hypertarget{tag-02T6}{}\label{night:P3K.100}
\StatementRecord{night:P3K.100}{proved}{02T6}{\SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.29}, \SeriesRef{iv:correction:P3K.31}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.99}}
Retain the original source, line, selected-node order, quadratic root
cap, prescribed finite character and reference annular map of
\cref{night:P3K.99}. Thus \((a,b;m)=(6,1;2)\), the norm is \(n=1\),
and \(s=1/4-r\) makes one positive loop. The scalar and its quadratic
root are fixed at the values specified by
\hyperref[iv:proof:K99:E87]{the parameter-torus construction}.
Use the physical line and orientation of \cref{night:P3K.68}.

For every \(P\in\operatorname{GL}_2(\mathbb Z)\), take the periodic
fan with triangles
\[
 \{v,v+Pe_1,v+Pe_2\},\qquad
 \{v+Pe_1,v+Pe_2,v+P(e_1+e_2)\},\qquad v\in\mathbb Z^2,
\]
and carry the complete character, period, Cox, physical-circle,
line and finite-cap maps below. Put
\[
 (x,y)^t=P^{-1}e_2,\qquad S=x^2+xy+y^2.
\]
The oriented return is
\[
 [\Phi_P]=\left[-4+\frac{3(S-1)}2-\frac{27(S^2-1)}8\right]
              \quad\hbox{in }\Theta_7=\mathbb Z/28.
\]
Its complete image is
\[
 \{0,3,4,5,7,10,11,12,14,17,18,19,21,24,25,26\}.
\]
For every integer \(j\), the vertical fan
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\)
has physical Jin pair \((-27,-12)\), native relative free pair
\((-3,-24)\) in the Hopf product below, and ordinary data
\[
 V=\operatorname{diag}(27,0,0),\qquad \delta=(-21,0,0).
\]
The first fixed-edge flop has class zero. All these returns use
the same full reference and fixed-scalar source loop.
\end{theorem}
\begin{proof}
The retained common-link construction in
\cref{iv:correction:P3K.23}, the integral exterior construction in
\cref{iv:correction:P3K.29}, and the ambient-frame comparison in
\cref{iv:correction:P3K.31} are used through their explicit maps below.
\begin{enumerate}[label={\upshape(\arabic*)},leftmargin=*]
\item \emph{The selected source and its full period maps.}
\label{iv:proof:K100:source}
Take a small closed \(s\)-disc on which the selected node is simple,
and keep the original height \(q=t-t_{\rm selected}(s)\).
Write \(p\) for its marked Tate point and \(Y\) for the coefficient
in its point-theta line frame. Thus the coordinate dictionary from
\hyperref[iv:proof:K99:E64]{the selected-node construction} is
\(p=P_{\rm sel}\), \(Y=V\), with inverses
\(P_{\rm sel}=p\), \(V=Y\). These assignments fix the source point
and the vector in the same line. We reserve \(P\) for the fan matrix
and \(V\) for the integral variation matrix.
The periods are the following maps, evaluated at the same \((s,q)\):
\begin{equation}\label{iv:k100:eq:OF.1}
\begin{aligned}
 h(Z,Y,q)&=(\kappa qZ,\alpha Y,q),&
 B(Z,Y,q)&=(gZ,q\eta Y,q),\\
 \kappa&=Q/q,&g&=p^{-1},&\alpha&=p^6,&\eta&=\lambda\beta.
\end{aligned}
\end{equation}
On the punctured collar their inverses divide the first two
coordinates by the displayed factors. The selected Hom coefficient
\(\beta\) is the entire coefficient after the factor \(q\) in
\hyperref[iv:proof:K99:E69]{the selected-zero section}.
The source period \(Q\), the point coefficient and the section
therefore retain their full dependence on both variables.

All four units \(\kappa,g,\alpha,\eta\) and their reciprocals extend
on the selected \(q\)-disc times the \(s\)-disc. The marked central
point \(p(0,0)\) is the prescribed primitive cube root. At a
point/zero-section coincidence, the line arrow is the Cartier-module
map used in \hyperref[iv:proof:K99:E109]{the outer physical transfer}:
the local generator \(w/(w-w_6(s))\) is sent to its nonzero line
frame, with the reciprocal map between those modules as inverse.
The central value of \(\beta\) is \(4/t_{\rm selected}\ne0\).
The fixed scalar \(\lambda\) and its root are unchanged.

For any one of these units \(U\), take its holomorphic logarithm
on the simply connected bidisc and define
\begin{equation}\label{iv:k100:eq:OF.2}
 f_U(s,q)=\log U(s,q)-\log U(s_*,q),\qquad
 U(s,q)=U(s_*,q)\exp f_U(s,q).
\end{equation}
This is a based identity of the full functions. Its inverse is
\(U(s_*,q)=U(s,q)\exp(-f_U(s,q))\). The restriction of \(f_U\)
to the parameter circle is single-valued and periodic.

For the fan matrix \(P\), the dense character and period maps are
\begin{equation}\label{iv:k100:eq:OF.3}
\begin{aligned}
 Z'&=Z^{(P^{-1})_{11}}Y^{(P^{-1})_{12}},&
 Y'&=Z^{(P^{-1})_{21}}Y^{(P^{-1})_{22}},&q'&=q,\\
 h'_j&=h^{P_{1j}}B^{P_{2j}},&&j=1,2.
\end{aligned}
\end{equation}
The inverse character map is
\(Z=(Z')^{P_{11}}(Y')^{P_{12}}\),
\(Y=(Z')^{P_{21}}(Y')^{P_{22}}\).
The inverse period map is
\(h=(h'_1)^{(P^{-1})_{11}}(h'_2)^{(P^{-1})_{21}}\),
\(B=(h'_1)^{(P^{-1})_{12}}(h'_2)^{(P^{-1})_{22}}\).
The periods commute because they fix \((s,q)\).
Substitution gives
\begin{equation}\label{iv:k100:eq:OF.4}
\begin{aligned}
 h'_1(Z',Y')&=(qE_{11}Z',E_{21}Y'),\\
 h'_2(Z',Y')&=(E_{12}Z',qE_{22}Y'),\\
 E_{ij}&=(\kappa^{P_{1j}}g^{P_{2j}})^{(P^{-1})_{i1}}
          (\alpha^{P_{1j}}\eta^{P_{2j}})^{(P^{-1})_{i2}}.
\end{aligned}
\end{equation}
The general-fan period-coefficient notation \(A_{ij}\) is carried to
\(E_{ij}\) by this same function, with inverse \(A_{ij}=E_{ij}\).
The height exponents are exactly \((P^{-1}P)_{ij}\).
Every coefficient has based logarithm
\begin{equation}\label{iv:k100:eq:OF.5}
 (P^{-1})_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
 +(P^{-1})_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta).
\end{equation}
It therefore has zero parameter winding on this disc, including
the complete point-line factor. The physical action
\((Z,Y)\mapsto(Z,e^{i\theta}Y)\) becomes
\((Z',Y')\mapsto(e^{ix\theta}Z',e^{iy\theta}Y')\), where
\((x,y)^t=P^{-1}e_2\). This proves equivariance of both character maps.

The unimodular affine charts have the original height monomial and
the units \eqref{iv:k100:eq:OF.4}. The period-cell identifications
use the full words in \eqref{iv:k100:eq:OF.3}; their inverses use
the inverse words just written. The finite cell closure and its
contracting ordinary annulus give a proper smooth selected piece
over the \(s\)-disc, with its original outer \(q\)-collar.
On \(q\ne0\), the inverse character maps identify that collar
with the same original source and line. The unselected collision,
the root cap, finite character and exterior closing are the full
construction of \cref{night:P3K.99} on this common exterior.

\item \emph{The fan identifications and the two resolution maps.}
\label{iv:proof:K100:fans}
Let \(\Delta_+(P)\) and \(\Delta_-(P)\) denote the two triangles
at \(v=0\) in the statement. Put
\[
 R_0=\begin{pmatrix}-1&-1\\1&0\end{pmatrix}.
\]
The following equalities give the identical-fan maps of
\hyperref[iv:k71:item:fan-identity]{the integral fan construction}:
\[
\begin{aligned}
 \Delta_+(PR_0)+Pe_1&=\Delta_+(P),&
 \Delta_-(PR_0)+2Pe_1&=\Delta_-(P),\\
 \Delta_+(PR_0^2)+Pe_2&=\Delta_+(P),&
 \Delta_-(PR_0^2)+2Pe_2&=\Delta_-(P),\\
 \Delta_+(-P)+P(e_1+e_2)&=\Delta_-(P),&
 \Delta_-(-P)+P(e_1+e_2)&=\Delta_+(P),\\
 \Delta_\pm\left(P\begin{pmatrix}0&1\\1&0\end{pmatrix}\right)
     &=\Delta_\pm(P).
\end{aligned}
\]
Their inverses use \(R_0^{-1}=R_0^2\), \((-I)^{-1}=-I\) and
the self-inverse column swap. A cell translation by \(v\) is the actual
word \(h^{v_1}B^{v_2}\), with inverse \(h^{-v_1}B^{-v_2}\).
Thus these equalities identify the affine semigroups and all period
coefficients. On absolute dense characters and the exterior they
are the identity; their expression in a changed basis is
\eqref{iv:k100:eq:OF.3}. They preserve the source, physical line,
finite cap and full closing.

These twelve basis choices have a unique representative either
\(T_j\) or
\[
 C=\begin{pmatrix}\rho&-\sigma\\\chi&\upsilon\end{pmatrix},
 \qquad \rho,\sigma>0,\qquad
 \rho\upsilon+\sigma\chi=1.
\]
For canonical-matrix entries written as \((p,r,q,s)\), the dictionary is
\((\rho,\sigma,\chi,\upsilon)=(p,r,q,s)\), with inverse
\(p=\rho\), \(r=\sigma\), \(q=\chi\), \(s=\upsilon\) in
that matrix. This identity dictionary retains every integer entry.
Indeed the primitive vector \(e_2\) either lies on one of the six
fan rays or belongs to the interior of one of their six adjacent
cones. Order that cone positively. In the ray case choose its
adjacent ray on the right; determinant one gives the columns of
\(T_j\). In the interior case the right and left columns have
first coordinates \(\rho>0\) and \(-\sigma<0\), giving \(C\).
The interior cone and its positive order are unique. This also
proves \(\gcd(\rho,\sigma)=1\). The lower entries \(\chi,\upsilon\)
are integers; the source coordinates \(q,s\) keep their earlier meanings.

Set
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
For \(\sigma\ge\rho\), the preceding matrix is
\[
 CQ_0^{-1}=\begin{pmatrix}\rho&\rho-\sigma\\
                          \chi&\chi+\upsilon\end{pmatrix};
\]
for \(\rho>\sigma\), it is
\[
 CQ_1^{-1}=\begin{pmatrix}\rho-\sigma&-\sigma\\
                          \chi+\upsilon&\upsilon\end{pmatrix}.
\]
The positive sum decreases until equality \(\rho=\sigma=1\).
The next \(Q_0^{-1}\) step is \(T_\chi\), since
\(\chi+\upsilon=1\). Reversing the finite list supplies the
requested fan from its vertical seed. This proves termination
on the whole integral range.

The two forward changes have the actual ruling maps
\begin{equation}\label{iv:k100:eq:OF.16}
 (z,n_0,n_1)\longmapsto
 (n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto(n_1/n_0,zn_0,n_0).
\end{equation}
Writing the target triple as \((u,v,w)\), their inverses are
\((z,n_0,n_1)=(v/w,uw,w)\) and \((v/w,w,uw)\), respectively.
They are the two projections of the rank-one matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\)
on the indicated principal opens. Its projective graph supplies
the two complete small resolutions. Both maps retain
\(q=zn_0n_1=uvw\).
For \(Q_0\) and \(Q_1\), the dense character arrows are
\((Z',Y')\mapsto(Z'Y',Y')\) and
\((Z',Y')\mapsto(Z',Z'Y')\); the inverses divide the changed
coordinate by the unchanged one.

The second ruling exchanges the ordered normal coordinates through
\[
 S_\tau=\frac12\begin{pmatrix}
 1+e^{\pi i\tau}&1-e^{\pi i\tau}\\
 1-e^{\pi i\tau}&1+e^{\pi i\tau}
 \end{pmatrix},\qquad 0\le\tau\le1.
\]
Its inverse replaces \(e^{\pi i\tau}\) by \(e^{-\pi i\tau}\).
Its eigenvalues are \(1,e^{\pi i\tau}\), so its real determinant
is one. It commutes with the scalar normal transition \(z\).
Under either elementary matrix \(Q\), every full coefficient is
\[
 E'_{ik}=\prod_{h,j}E_{hj}^{(Q^{-1})_{ih}Q_{jk}},\qquad
 E_{hj}=\prod_{i,k}(E'_{ik})^{Q_{hi}(Q^{-1})_{kj}}.
\]
These mutually inverse monomial maps also carry the complete based
logarithms, line factors and original exterior identifications.

Use the full Cox action of \cref{iv:lemma:cox-hopf-action}.
For the smooth and oriented comparison, use the normal link
\[
 (S^3_a\times S^3_c)/S^1,\qquad
 (a,c)\sim(e^{i\phi}a,e^{-i\phi}c),
\]
with the explicit quaternion functions
\[
\begin{aligned}
 q_H&=(a_0+ja_1)(c_0+j\overline{c_1}),\\
 \xi&=(a_0+ja_1)i(a_0+ja_1)^{-1},\\
 \gamma&=(c_0+j\overline{c_1})^{-1}i(c_0+j\overline{c_1}).
\end{aligned}
\]
The two products are \([a,c]\mapsto(\xi,q_H)\) and
\([a,c]\mapsto(\gamma,q_H)\). To invert the first, choose a Hopf
representative \(a\) of \(\xi\) and set
\(c_0+j\overline{c_1}=(a_0+ja_1)^{-1}q_H\).
To invert the second, choose \(c\) over \(\gamma\) and set
\(a_0+ja_1=q_H(c_0+j\overline{c_1})^{-1}\).
Changing either representative is exactly the displayed auxiliary circle.
To carry the nonunit native vector, use the full native charts
\(\mathcal N_i\) of \eqref{iv:k100:eq:OF.9}. Put
\[
 N_j=\sqrt{1+|z|^2}\,n_j,\qquad r_N=\sqrt{|N_0|^2+|N_1|^2}>0,
\]
\[
 a=(1,z)/\sqrt{1+|z|^2},\qquad c=(N_0,N_1)/r_N.
\]
The inverse coefficient charts are
\[
 z=a_1/a_0,\quad n_j=r_Na_0c_j\quad(a_0\ne0),
 \qquad z'=a_0/a_1,\quad n'_j=r_Na_1c_j\quad(a_1\ne0),
\]
followed by \(\mathcal N_i^{-1}\) at the recovered height.
They obey \(z'=z^{-1},n'_j=zn_j\), and retain
\[
 q=\frac{zN_0N_1}{1+|z|^2},\qquad
 Q_N=(1+jz)(n_0+j\overline{n_1})=r_Nq_H.
\]
Let \(\widehat\Pi_{\pm,i}\) consist of this radius and the
corresponding product \((\xi,q_H)\) or \((\gamma,q_H)\).
The displayed coefficient charts and the Hopf inverses above give
its inverse. A full source arrow \(\mathcal F\) consequently acts by
\(\widehat\Pi_{\pm,\mathrm{target}}\mathcal F
\widehat\Pi_{\pm,\mathrm{source}}^{-1}\), with output radius
\(r_N(\mathcal F(x))\); its inverse uses \(\mathcal F^{-1}\) at that
recovered point. The full germ flows of
\cref{iv:proof:K100:products} carry the metric and all higher normal
terms on the protected collars. Thus the unit-link comparison
below carries the full normal vector as well as its direction.

The full common-link map and its extension over the exterior are
\begin{equation}\label{iv:k100:eq:common-link}
\begin{aligned}
 T(\xi,q_H)&=(q_H^{-1}\xi q_H,q_H),\\
 T^{-1}(\xi,q_H)&=(q_H\xi q_H^{-1},q_H),
 \qquad \xi\in D^3\subset\operatorname{Im}\mathbb H,\quad q_H\in S^3.
\end{aligned}
\end{equation}
These maps are smooth at \(\xi=0\). The products, their physical
circle actions and orientations are the actual ones in
\hyperref[iv:k23:part:products]{the conifold product construction}.
The diagonal Cox actions and full units above are transported through
these products; substituting the two factors into \(q_H^{-1}\xi q_H=\gamma\)
proves equivariance. The ordered inverses retain the same units.

The initial completed fibre is the oriented six-sphere supplied by
\cref{night:P3K.99}. In the product construction just cited, the
exterior of a tubular neighbourhood of each embedded curve has the marked product
\(D^3\times S^3\), and \eqref{iv:k100:eq:common-link} extends its
boundary change over that product. Applying this extension on the
exterior and the identity in the target filling gives a diffeomorphism
between the two glued six-manifolds; its inverse uses \(T^{-1}\).
The complex and product orientations are those of that construction.
Thus each ruling preserves the oriented smooth six-sphere.
In particular \(T_j=Q_1^{-j}\) is obtained by a finite succession
of these maps or their inverses. The terminating factorization above
then proves the same assertion for every fan in the theorem.

\item \emph{The ordinary products and the integral trace equations.}
\label{iv:proof:K100:products}
Write the two vertex charts as \((a,b,c)\) and \((u,v,w)\).
The three full curve overlaps are
\begin{equation}\label{iv:k100:eq:OF.6}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&E_{11}E_{21}bc&E_{21}^{-1}ab&E_{11}^{-1}b^{-1}\\
 C_1&E_{12}E_{22}bc&E_{22}^{-1}c^{-1}&E_{12}^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}
\end{equation}
Each product \(uvw\) equals \(abc=q\), so every unit in the inverse
is evaluated at the same original height. The inverse triples are
\[
\begin{array}{c|ccc}
 &a&b&c\\\hline
 C_0&E_{11}E_{21}vw&(E_{11}w)^{-1}&uw/E_{21}\\
 C_1&E_{12}E_{22}vw&uv/E_{12}&(E_{22}v)^{-1}\\
 C_2&u^{-1}&uv&uw.
\end{array}
\]
These formulas give both directions on the indicated curve collars.

Keep the first vertex and replace the second coordinates by
\((u,E_{22}(s,q)v,E_{11}(s,q)w)\). Their product is
\(h_s(q)=qE_{11}(s,q)E_{22}(s,q)\).
The inverse recovers \(q=h_s^{-1}(uv'w')\) and divides \(v',w'\)
by \(E_{22}(s,q),E_{11}(s,q)\). Since
\(h_s'(0)=E_{11}(s,0)E_{22}(s,0)\ne0\), the inverse exists
on a common small collar for each finite fan comparison.
In the ordered normal pairs \((a,c),(a,b),(b,c)\), the transition
is \(z\) times, respectively,
\begin{equation}\label{iv:k100:eq:OF.7}
\begin{aligned}
 F_0&=\operatorname{diag}(E_{22}/E_{21},E_{11}E_{21}),\\
 F_1&=\operatorname{diag}(E_{11}/E_{12},E_{12}E_{22}),\\
 F_2&=\operatorname{diag}(E_{22},E_{11}).
\end{aligned}
\end{equation}
Here \(F_i\) is the normal-transition matrix denoted \(D_i\), with
inverse notation map \(D_i=F_i\); the relative cycles below retain
the letter \(D_i\). Put \(K_i=F_{i,*}^{-1}F_i\), where the star
means evaluation at the reference parameter \(s_*\).
Let \(\psi_{i0},\psi_{i1}\) be its two based diagonal logarithms,
given by the corresponding sums in \eqref{iv:k100:eq:OF.5}.
The logarithm notation \(k_{ij}\) is related by
\(\psi_{ij}=k_{ij}\), with inverse \(k_{ij}=\psi_{ij}\).

Choose a smooth radial cutoff \(\omega(|z|)\), zero on the first
vertex collar and one on the second. The cutoff notation
\(\rho\) is related by the identity \(\omega=\rho\), with inverse
\(\rho=\omega\), on the radial-coordinate domain of that cutoff.
Use the actual normal arrow
\begin{equation}\label{iv:k100:eq:OF.8}
 (z,n_0,n_1)\longmapsto
       (z,e^{\omega\psi_{i0}(s,q)}n_0,
          e^{\omega\psi_{i1}(s,q)}n_1).
\end{equation}
Its target height is transported by
\[
 H_{s,z}(q)=q\exp\{\omega(|z|)
                       (\psi_{i0}+\psi_{i1})(s,q)\}.
\]
For target coordinates \((z,n'_0,n'_1)\), recover
\(q=H_{s,z}^{-1}(zn'_0n'_1)\) and put
\(n_j=e^{-\omega\psi_{ij}(s,q)}n'_j\).
The derivative at zero is a unit. On a sufficiently small uniform
disc, compactness of the parameter and radial collars makes
\(H'_{s,z}(q)/H'_{s,z}(0)\) differ from one by less than one half.
Integration along a straight segment then proves injectivity;
the inverse function theorem gives the stated inverse, smooth in
the radial variables. The original \(q\) is consequently retained
on the target. At the second collar the arrow satisfies
\(zF_{i,*}K_i=zF_i\), and it is the identity at the first.
All factors extend over the \(s\)-disc and commute with the
physical diagonal circle.

The full higher normal maps are carried by the normal rescaling
\(R_\tau(z,n)=(z,\tau n)\), whose inverse for \(\tau>0\) is
\((z,n)\mapsto(z,\tau^{-1}n)\). Conjugating a normal germ by these
maps has its invertible normal derivative as limit at zero.
Its velocity, composed with the inverse germ, is the vector field
used in the normal-rescaling construction of \cref{night:P3K.55}.
Multiply that field by a cutoff on the disjoint curve interiors,
fix the protected vertex collars, and average over the physical
circle. Its time-dependent flow extends the displayed collar
arrows; the reverse-time flow is its inverse. The whole procedure
uses the full units and their derivatives. It gives a based
ordinary product of the complete plumbing over the \(s\)-disc.

The native second charts are
\begin{equation}\label{iv:k100:eq:OF.9}
\begin{array}{c|ccc}
 C_0&z'=E_{11}w&n'_0=E_{21}v&n'_1=(E_{11}E_{21})^{-1}u\\
 C_1&z'=E_{22}v&n'_0=E_{12}w&n'_1=(E_{12}E_{22})^{-1}u\\
 C_2&z'=u&n'_0=v&n'_1=w.
\end{array}
\end{equation}
Substitution into \eqref{iv:k100:eq:OF.6} gives
\(z'=z^{-1}\), \(n'_j=zn_j\); the inverse is
\(z=(z')^{-1}\), \(n_j=z'n'_j\).
To state the positive metric factor explicitly, set
\[
 N_j=\sqrt{1+|z|^2}\,n_j,\qquad
 n_j=\frac{N_j}{\sqrt{1+|z|^2}},\qquad
 U(z)=\frac{1+jz}{\sqrt{1+|z|^2}}.
\]
The unitary-coordinate transition is
\(N'_j=(z/|z|)N_j\), with reciprocal inverse. The normal quaternion
is exactly
\[
 q_H=(1+jz)(n_0+j\overline{n_1})
     =U(z)(N_0+j\overline{N_1}).
\]
This is an explicit positive real bundle isomorphism, with real
determinant \((1+|z|^2)^2>0\). The height in these coordinates is
\(q=zN_0N_1/(1+|z|^2)\). Restricting to its normal unit sphere uses
the radial map \(q_H\mapsto(\|q_H\|,q_H/\|q_H\|)\), whose inverse
is \((r,u)\mapsto ru\). All positive factors are transported in
both products; none changes the physical phase or the height.

The native-to-ordinary arrow is the map induced by
\eqref{iv:k100:eq:OF.7}--\eqref{iv:k100:eq:OF.8} in this quaternion
coordinate. It extends over \(S^2\times D_s\), is based at \(s_*\),
and contracts through the same formulas by
\(s_\tau=s_*+(1-\tau)(s-s_*)\). This carries the full inverse
and higher normal terms. Apply the inverse-gauge cylinder of
\hyperref[iv:k50:part:inverse-cylinder]{the cylinder construction}
to this based contraction. Equivalently, extend its velocity
through a normal collar with a cutoff and use the reverse flow
for the inverse. At \(\tau=1\) the boundary family and its extension
are constant. The endpoints form an isotopy relative to the
boundary from the original endpoint to the identity. Thus this
ordinary/native comparison adds zero to both free coordinates
and the central relative coordinate.

The physical tangent weights of the three curves are
\begin{equation}\label{iv:k100:eq:OF.10}
 (w_0,w_1,w_2)=(x,y,-x-y),\qquad (x,y)^t=P^{-1}e_2.
\end{equation}
In the ordinary product the full physical action is independent
of the parameter. Its normal orbit map and stable derivative
therefore have zero pullback of a degree-three form on the
radial-path--parameter--physical-circle chain. The endpoint caps
are constant in the parameter-disc direction. The original maps
are related to these by the based equivariant products just
constructed, so their trace degrees are
\begin{equation}\label{iv:k100:eq:OF.11}
 I_i=W_i=0,\qquad i=0,1,2.
\end{equation}
The tangent Spin lift is closed: the base rotation has endpoint
\((-1)^{w_i}\), and the normal Spin endpoint has the same sign,
as in the full orbit-map calculation of \cref{night:P3K.55}.
Their product is one for every integer weight.

Use the positive complex normal meridians \(m_i\) and relative
dual cycles \(D_i\) of
\hyperref[iv:k29:part:duality]{the integral exterior construction},
so \(m_j\cdot D_i=\delta_{ij}\). Its relative boundary map sends
these cycles to the primitive complex curve-sphere basis.
The variation matrix is defined by
\(\Phi(D_i)-D_i=\sum_j V_{ji}m_j\).
Let \(\Lambda\) be the specified ambient stable frame, from the
product \(\mathbb R^{6+k}\)-bundle to the stabilized tangent bundle
of the exterior. Its derivative map is
\[
 c(\Phi)=\Lambda_{\Phi(\cdot)}^{-1}
                  (D\Phi\oplus1)\Lambda_{\cdot},
\]
with inverse \(\Lambda_{\cdot}^{-1}(D\Phi\oplus1)^{-1}
\Lambda_{\Phi(\cdot)}\). The subscripts specify the source and target
fibres of each composition. Let \(\delta_i\) be its integral third-class
evaluation on \(D_i\), with the generator fixed by the normal
clutch in \eqref{iv:k31:eq:relative-pair}.

The actual graph-circle chains have boundary
\(w_jD_j-w_0D_0\). Indeed circle--path orientation on the
\(i\)-th complex sphere has degree \(-w_i\), and the boundary
operator satisfies \(\partial\Delta=-\Delta\partial\).
The inverse normal charts above preserve this integral boundary
calculation. Applying the full prisms
\eqref{iv:k55:eq:GF.18}--\eqref{iv:k55:eq:GF.19} to
\eqref{iv:k100:eq:OF.11} gives
\begin{equation}\label{iv:k100:eq:OF.12}
 V(w_je_j-w_0e_0)=0,\qquad
 w_j\delta_j-w_0\delta_0=0,\qquad j=1,2.
\end{equation}
The matrix is symmetric by the doubled-exterior intersection map.
The return preserves intersection, \(m_i\cdot m_j=0\), and the
dual intersections give
\[
 (\Phi(D_i)\cdot\Phi(D_j))-(D_i\cdot D_j)
          =V_{ji}-V_{ij}=0.
\]
This is the relative intersection calculation in the marked double.
The prism equations hold for the displayed integral vectors themselves.

\item \emph{The fixed-tube product and every vertical fan.}
\label{iv:proof:K100:vertical}
On the initial fixed curve, use the two Cox products
\begin{equation}\label{iv:k100:eq:OF.13}
\begin{gathered}
 q=Zc_0c_1,\qquad Z'=Z^{-1},\qquad c'_i=Zc_i,\\
 q_H=(1+jZ)(c_0+j\overline{c_1})
       =(Z^{-1}+j)(c'_0+j\overline{c'_1}).
\end{gathered}
\end{equation}
The inverse coordinate map is \(Z=(Z')^{-1}\), \(c_i=Z'c'_i\).
It is the actual module transition of
\(\mathcal O(-1)\oplus\mathcal O(-1)\), and direct quaternion
multiplication proves the second equality. The physical weights
on \((c_0,c_1,Z)\) are \((-1,1,0)\), so
\(q_H\mapsto q_He^{-i\theta}\).
Its norm satisfies
\[
 |q_H|^2=(1+|Z|^2)(|c_0|^2+|c_1|^2).
\]
The positive map \((c_0,c_1)\mapsto
\sqrt{1+|Z|^2}(c_0,c_1)\) and its reciprocal are the unitary
coordinate maps already constructed above. Thus both Cox
expressions and their radial restrictions describe the same
oriented normal product and the same physical circle.

The full selected source transformation in
\hyperref[iv:proof:K99:E109]{the outer physical transfer} acts on
the base by its M\"obius matrix. Write this matrix as \(\Gamma\),
with the inverse dictionary \(A=\Gamma\) for that matrix notation;
the letter \(A\) below denotes the integer return index.
For the Hermitian ball coordinate write \(\Omega=P_H\), with
inverse notation map \(P_H=\Omega\). The extension and its inverse are
\[
 \Omega\longmapsto\frac{\Gamma\Omega\Gamma^*}
                       {\operatorname{tr}(\Gamma\Omega\Gamma^*)},
 \qquad
 \Omega'\longmapsto\frac{\Gamma^{-1}\Omega'(\Gamma^{-1})^*}
                       {\operatorname{tr}(\Gamma^{-1}\Omega'(\Gamma^{-1})^*)}.
\]
Here \(\Omega\) is a positive semidefinite Hermitian matrix of trace one;
the boundary consists of the rank-one matrices. The denominators
are positive because \(\Gamma\) is invertible. The second formula
is the inverse by substitution, including on the boundary.
In the quaternion product, \(q_H\) is retained. Write \(\varpi\)
for the nonzero opposite normal multiplier called \(g\) in
\hyperref[iv:proof:K99:E109]{the fixed-tube comparison}; the inverse
notation map is \(g=\varpi\) in that comparison. Its domain is
the source-parameter disc after the base map has been fixed.
It contributes the full phase \(\varpi/|\varpi|\), with inverse
\(|\varpi|/\varpi\), and its two ordered normal multipliers are
\((\varpi,\varpi^{-1})\). These functions extend over that disc
by the cited fixed-tube comparison, while the source units extend
by \eqref{iv:k100:eq:OF.2}. The source, full point-line arrow
and ball cap are therefore the actual fixed-tube products used
in the physical transfer of \cref{night:P3K.68}.

For the marked exterior \(D^3_\xi\times S^3_{q_H}\), let
\(\zeta:(D^3,S^2)\to(S^3,1)\) be the degree-one map of
\hyperref[iv:k23:part:generators]{the relative generator construction}.
The coordinate \(\xi\) belongs to the imaginary quaternion ball;
its boundary is the base sphere. The two generators and their
inverses are
\[
\begin{aligned}
 L(\xi,q_H)&=(\xi,\zeta(\xi)q_H),&
 L^{-1}(\xi,q_H)&=(\xi,\zeta(\xi)^{-1}q_H),\\
 R(\xi,q_H)&=(\xi,q_H\zeta(\xi)),&
 R^{-1}(\xi,q_H)&=(\xi,q_H\zeta(\xi)^{-1}).
\end{aligned}
\]
Write the relative class as \(L^\mu R^\nu\mathcal C^A\),
where \(\mathcal C\) is the oriented disc-supported generator.
Thus \(\mu=m\) and \(\nu=n\) in the relative-pair notation of
\cref{iv:correction:P3K.31},
with inverse \((m,n)=(\mu,\nu)\). The source root order and norm
remain \((m,n)=(2,1)\) in their original parameter domain.

The physical line \(M\) and the meridian-one Hopf line \(U\)
are related by the explicit fibre arrow
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad v\ne0,
\]
where the Hermitian form is linear in its second entry. For a
nonzero linear functional with Riesz vector \(a\), the inverse
arrow is \(a/\|a\|^2\). In particular,
\(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\).
The transition functions are reciprocal, so
\(c_1(U)=-c_1(M)\); consequently both odd characteristic numbers
change sign under this actual line map.

The oriented Hopf computation of
\hyperref[iv:k23:part:marked-hopf-clutch]{the marked conifold clutch}
gives variation \(\mu+\nu=-k_U=k_M\).
For the generator \(L\), its sphere-bundle clutch is
\(\operatorname{Ad}_{\zeta}\) and its meridian-one pair is
\((-1,-4)\). This follows directly from the connection
\(A_\theta=-\theta\,d\zeta\,\zeta^{-1}\): on the ordered
\(S^3\times S^1\) its Chern and Pontryagin numbers are
\(c_2=1\) and \(p_1(\operatorname{ad}\zeta)=-4\).
Compose the actual return with \(L^{-(\mu+\nu)}\).
The remaining free map is \((LR^{-1})^{-\nu}\).
Its marked four-cycle is \(S^3\times S^1\), with normal clutch
\(\operatorname{Ad}_{\zeta^{-\nu}}\); its Pontryagin number is
\(4\nu\). In this zero-variation quotient, the integral Gysin
pullback in degree four is injective: its possible kernel is the
image of multiplication by \(c_1(U)\) on degree two, and the
corresponding square is zero. The pulled-back generator evaluates
one on the marked four-cycle. The disc supporting \(\mathcal C\)
is disjoint from that cycle. The clutch evaluation is therefore
the equality of integral numbers
\[
 \ell_U-4k_U=4\nu.
\]
Applying the reciprocal line map gives
\(\nu=k_M-\ell_M/4\) and \(\mu=\ell_M/4\).
The first-to-second cap arrows and the inverse-clutch direction in
\hyperref[iv:k68:part:physical-transfer]{the physical transfer}
give \(A=(4k_M-\ell_M)/24\).
For the actual initial pair \((-27,-12)\) supplied by
\hyperref[iv:proof:K99:E109]{the selected outer return}, this proves
\begin{equation}\label{iv:k100:eq:OF.14}
 (\mu,\nu,A)=(-3,-24,-4).
\end{equation}
This computation uses the fixed-curve products and their marked
quotients on the initial and vertical fans.

The ambient-to-product derivative retains the entire shear.
In the local inverse \(c=u^{-1}q_H\), where \(u\) is a unit
representative of the base sphere, it is
\(dc=-u^{-1}(du)u^{-1}q_H\) at fixed \(q_H\).
After the fixed source basis change, the full frame homotopy is
\[
 \begin{pmatrix}B_2&0\\ \tau\Psi(q_H)&L_{q_H}R_4\end{pmatrix},
 \qquad 0\le\tau\le1,\qquad
 \det B_2=-1,\qquad R_4=\operatorname{diag}(-1,1,1,1).
\]
Here \(\Psi(q_H)\) is precisely the displayed source-to-normal
derivative; its domain and target are the source tangent and
normal vector spaces. The supplier's block \(A(q_H)\) is this
same map, with inverse notation map \(A(q_H)=\Psi(q_H)\).
The inverse block matrix is
\[
 \begin{pmatrix}
 B_2^{-1}&0\\
 -(L_{q_H}R_4)^{-1}\tau\Psi(q_H)B_2^{-1}&(L_{q_H}R_4)^{-1}
 \end{pmatrix}.
\]
Every matrix has the same positive determinant. At \(\tau=0\),
right multiplication by the inverse of its constant value at
\(q_H=1\) gives exactly
\(\operatorname{diag}(I_2,L_{q_H})\), namely \(+1\) on the
positive complex meridian. This is the exact frame comparison in
\eqref{iv:k31:eq:relative-pair}, with
\(D_0=-[D^3_\xi]\),
\(2\nu=\delta_0-V_{00}\) and \(V_{00}=-(\mu+\nu)\).
Combining it with \eqref{iv:k100:eq:OF.12} at weights \((0,1,-1)\)
gives
\begin{equation}\label{iv:k100:eq:OF.15}
 V=\operatorname{diag}(27,0,0),\qquad
 \delta=(-21,0,0),\qquad A=-4.
\end{equation}
The ordinary/native endpoint comparison above contributes zero.

For \(T_j\), the dense character arrow and its inverse are
\[
 (Z,Y)\longmapsto(Z,Z^{-j}Y),\qquad
 (Z,Y')\longmapsto(Z,Z^jY').
\]
The full period coefficients remain
\eqref{iv:k100:eq:OF.4}. The two vertex weights are \((0,1,-1)\),
so there is one compact fixed curve and the action on its
complement is free. The selected piece, its two signed normal
lines, Hopf line and the ball cap above extend over the parameter
disc. Cut every family on the same outer \(|q|=\varepsilon\)
collar. The inverse character map identifies its exterior,
original line, quadratic cap, finite character and full closing
with the original family.

Choose a horizontal lift over the parameter disc which agrees
with one prescribed lift on that collar and with
\eqref{iv:k100:eq:OF.13} on the fixed tube. In a source chart it
holds the displayed chain coordinates fixed; on overlaps it is
transported by the derivative of the full unit map. A partition
of unity and averaging over the physical circle preserve both
prescribed collars. Compactness makes the flow complete; the
reverse flow is the inverse product map. This gives products of
the selected pieces and their physical lines over the disc with
the same outer boundary product.

After the fixed-tube surgery of \cref{night:P3K.68}, the local
orbit body is a five-manifold: the replacement is
\(D^3\times S^2\) with its actual Hopf line. The Hermitian ball
map above makes this family a product over the parameter disc.
On the parameter circle, each local body is its product with
\(S^1\); choose the tangent and line connections pulled back
from that five-dimensional body, with the same prescribed
boundary connection. Write \(X=F_\nabla/(2\pi i)\) for the line
curvature form, so its de Rham class is the image of \(c_1(M)\).
The six-forms \(X^3\) and \(p_1X\) vanish on these
product pieces. The remaining six-dimensional mapping-torus piece
and all its connections are identical on the two fans. The
boundary connection transgressions are identical as well.
Adding the integrals proves equality of the full integer Jin
pairs on \(T_j\) and \(T_0\). The common exterior carries the
original finite cap, its character and the fixed scalar closing.
Thus \eqref{iv:k100:eq:OF.14}--\eqref{iv:k100:eq:OF.15} hold for
every \(j\in\mathbb Z\).

\item \emph{The relative normal reset and the integral recurrence.}
\label{iv:proof:K100:recurrence}
The common-link map is \eqref{iv:k100:eq:common-link}, with the
original normal quaternion retained. Use the intermediate reset
\[
 \Xi(\xi,q_H)=(J\xi,Jq_H),\qquad
 J(q_H)=k\overline{q_H}k^{-1},\qquad \Xi^{-1}=\Xi,
 \qquad k=ij.
\]
The complex reset denoted \(U\) in
\hyperref[iv:k31:part:complex-reset]{the ambient-frame comparison}
is \(\Xi\), with inverse dictionary \(U=\Xi\) on this product.
Apply \cref{iv:lemma:cox-ordered-target-frame} with
\((\mathbf k,F,G,T)_{\rm lem}=(k,J,\Xi,T)\),
and the same reverse identities. Its product maps and Cox
coordinates are those of the full native construction in
\cref{iv:proof:K100:fans}.

In the source chart write
\[
 z=a_1/a_0,\qquad n_0=a_0c_0,\qquad n_1=a_0c_1,
\]
and in the target \(C_2\) chart write
\[
 u=a'_1/a'_0,\qquad v=a'_0c'_0,\qquad w=a'_0c'_1.
\]
The two ordered Cox maps of \eqref{iv:k100:eq:OF.16}
and their inverses are exactly
\[
 \begin{aligned}
 \pi_0(a,c)&=((c_1,c_0),(a_1,a_0)),&
 \pi_0^{-1}(a',c')&=((c'_1,c'_0),(a'_1,a'_0)),\\
 \pi_2(a,c)&=(c,(a_1,a_0)),&
 \pi_2^{-1}(a',c')&=((c'_1,c'_0),a').
 \end{aligned}
\]
Their target triples are respectively
\((c_0/c_1,\allowbreak c_1a_1,\allowbreak c_1a_0)=\allowbreak (n_0/n_1,\allowbreak zn_1,\allowbreak n_1)\)
and \((c_1/c_0,\allowbreak c_0a_1,\allowbreak c_0a_0)=\allowbreak (n_1/n_0,\allowbreak zn_0,\allowbreak n_0)\).
The displayed rational triples use the principal open
\(a_0c_1\ne0\) for \(\pi_0\) and \(a_0c_0\ne0\)
for \(\pi_2\), equivalently \(n_1\ne0\) and \(n_0\ne0\).
In both target charts \(w\ne0\). Their inverse triples are
\((z,\allowbreak n_0,\allowbreak n_1)=\allowbreak (v/w,\allowbreak uw,\allowbreak w)\) and \((v/w,\allowbreak w,\allowbreak uw)\),
respectively, recovering precisely those source opens.
On the complete resolutions, the supplying principal-open
maps send \(a\ne0\) to \(c'\ne0\), and \(c\ne0\) to
\(a'\ne0\), with the displayed inverse permutations.
Thus both complete resolution charts retain their exact domains.
All four-factor height products remain \(q\).

At positive normal radius \(r_N\), a source representative
is \((a,r_Nc)\) with both \(a,c\) unit. The permutation
gives \((r_NJ_2^ec,J_2^fa)\), with
\((e,f)=(1,1)\) or \((0,1)\).
Multiplying the first factor by \(r_N^{-1}\) and the second
by \(r_N\) gives the target representative
\((J_2^ec,r_NJ_2^fa)\). The reciprocal operation recovers
the former representative. Each product \(a'_jc'_l\) and
the height are unchanged, so this is the actual target
unit-frame map and retains the same positive normal radius.
Here \(J_2\) is the two-coordinate swap in the supplying lemma.

Let \(\mathfrak F_i\) be the complete ruling for \(Q_i\),
\(i=0,1\), and use the link maps \(\mathcal L_i\) already
constructed from the full \(E_{ij}(s,q)\) and their inverses.
The target selected curve has index \(2\). The displayed
coordinate identities give the full squares
\[
 \mathcal L_{2,\rm target}\mathfrak F_i
       \mathcal L_{i,\rm source}^{-1}=\pi_{2i},\qquad
 \mathfrak F_i^{-1}
   =\mathcal L_{i,\rm source}^{-1}\pi_{2i}^{-1}
                                      \mathcal L_{2,\rm target}.
\]
On the positive-radius collars, the maps
\(\widehat\Pi_{\pm,i}\) retain the radius and its inverse
along with all native coefficient factors. The source and
target coefficient dictionaries are the actual monomial maps
and inverse words before \eqref{iv:k100:eq:common-link};
all coefficients use the preserved \((s,q)\).
Thus these squares carry the full period, line and finite-cap
maps on the original common exterior.

In the supplying target-frame formulas the post-reset input is
\[
 y=J(q_H^{-1}\xi q_H),\qquad Q=Jq_H.
\]
Its inverse is \(q_H=JQ\),
\(\xi=(JQ)(Jy)(JQ)^{-1}\).
Use the exact function \(\beta\) and reciprocal units of
\eqref{iv:cox-target:eq:radial-units}, with the identity
dictionary and inverse. In particular
\[
 a_\pm(y)=\cos\beta(|y|)\mathbin\pm
                \frac{y}{|y|}\sin\beta(|y|),\qquad a_\pm(0)=1,
\]
where \(\beta=0\) on a full central neighbourhood and
\(\beta=\pi/2\) on the supplied full boundary collar.
The two required target maps and their inverses are
\[
 \begin{aligned}
 \mathcal R_0(y,Q)&=(k^{-1}yk,kQk),&
 \mathcal R_0^{-1}(y',Q')&=(ky'k^{-1},k^{-1}Q'k^{-1}),\\
 \mathcal R_2(y,Q)&=(y,a_-(y)Qk),&
 \mathcal R_2^{-1}(y',Q')&=(y',a_+(y')Q'k^{-1}).
 \end{aligned}
\]
Consequently the actual ordered exterior comparison is
\[
 H_i=\mathcal R_{2i}\Xi T,\qquad
 H_i^{-1}=T^{-1}\Xi^{-1}\mathcal R_{2i}^{-1},\qquad i=0,1.
\]
These are the supplied maps on \(D^3\times S^3\).
On its full boundary collar their product formulas agree
with the literal ordered Cox maps above, with every derivative.
The \(\mathcal R_j\) factors and their inverses have the
supplied positive extensions over \(D^3\times D^4\).

For the complete four angles use the identity dictionary
\((\alpha_0,\alpha_1,\gamma_0,\gamma_1)
=(A_0\theta,A_1\theta,C_0\theta,C_1\theta)\).
The target weight tuples are
\((C_1,C_0,A_1,A_0)\) for \(\pi_0\) and
\((C_0,C_1,A_1,A_0)\) for \(\pi_2\), with the inverse
permutations above. Thus \eqref{iv:cox-target:eq:angle-square}
retains the complete middle exponential and every individual
weight. For the physical circle the height is fixed, so its
total weight is zero. That same square then holds over the
whole exterior disc. On the original free physical-circle
domain, for its original associated character, the extra
line map is \([x,z]\mapsto[\mathcal R_jx,z]\),
with inverse \([x',z]\mapsto[\mathcal R_j^{-1}x',z]\).
The full source/Cartier, parameter, metric and cap maps before
and after this arrow are the maps already carried by the
displayed native squares and their reverse inverses.

In the ordered quaternion coordinates \((1,i,j,k)\), \(J\) is
\(\operatorname{diag}(1,1,1,-1)\). Its restriction to the imaginary
quaternions has determinant \(-1\), and its normal determinant
is also \(-1\); hence \(\Xi\) preserves the total exterior and
filling orientations. The radial formula for \(\zeta\) gives
\(\zeta(J\xi)=J\zeta(\xi)\). Since
\(J(ab)=J(b)J(a)\), substitution proves
\(\Xi L\Xi^{-1}=R\) and \(\Xi R\Xi^{-1}=L\).
Transport of the supporting oriented disc fixes \(\mathcal C\).

The exact common-link conjugation in
\hyperref[iv:k23:part:conjugation]{the relative group calculation}
is
\[
 TLT^{-1}=R,\qquad TRT^{-1}=L^{-1}R^2\mathcal C,
 \qquad T\mathcal CT^{-1}=\mathcal C.
\]
The relative isotopies of \eqref{iv:cox-target:eq:isotopies}
carry conjugation by each \(\mathcal R_j\) to the identity,
including the oriented central coordinate. Thus the actual
ordered map \(H_i=\mathcal R_{2i}\Xi T\) gives the full change
\begin{equation}\label{iv:k100:eq:OF.17}
 (\mu,\nu,A)\longmapsto(\mu+2\nu,-\nu,A+\nu).
\end{equation}
Applying this formula twice gives the identity, so it also states
the inverse map. The full unit maps
\eqref{iv:k100:eq:OF.4}--\eqref{iv:k100:eq:OF.9} transport both
common-link products and their exterior identifications.

At the selected old curve \(i=0\) or \(1\), write
\(a=V_{ii}\) and \(b=\delta_i\), using these letters only for
the two integral entries in this recurrence. The ambient-frame
arrow gives \(\nu=(b-a)/2\). In the target the selected curve
has index \(2\). Its free pair and derivative therefore give
\begin{equation}\label{iv:k100:eq:OF.18}
 V'_{22}=a,\qquad \delta'_2=2a-b,\qquad
 A'=A+(b-a)/2.
\end{equation}
The inverse recovers
\(a=V'_{22}\), \(b=2V'_{22}-\delta'_2\) and
\(A=A'+(\delta'_2-V'_{22})/2\).

Every intermediate nonvertical representative has weights
\((\sigma,\rho,-\rho-\sigma)\), all nonzero. The two integral
prism vectors in \eqref{iv:k100:eq:OF.12} span over \(\mathbb Q\)
the kernel of the functional with coefficients
\((1/w_0,1/w_1,1/w_2)\). A symmetric matrix annihilating this
plane is a scalar times the outer square of that functional:
each column lies on its annihilator line, and symmetry makes
the three column multipliers proportional. The stable covector
has the analogous one-dimensional solution. The specified
selected entries thus give the unique solution
\begin{equation}\label{iv:k100:eq:OF.19}
 V'_{jk}=\frac{c}{w_jw_k},\qquad
 \delta'_j=\frac{e}{w_j},\qquad
 c=w_2^2a,\qquad e=w_2(2a-b).
\end{equation}
These are the invariants of the target return already constructed.
Their integral polynomial expressions are established next.

\item \emph{The closed formula and its full image.}
\label{iv:proof:K100:formula}
For a nonvertical representative, put
\(S=\rho^2+\rho\sigma+\sigma^2\). The recurrence gives
\begin{equation}\label{iv:k100:eq:OF.20}
 c=27\rho^2\sigma^2(\rho+\sigma)^2,\qquad
 e=\rho\sigma(\rho+\sigma)(6-27S).
\end{equation}
Equivalently, with the integral vector
\[
 d=(\rho(\rho+\sigma),\ \sigma(\rho+\sigma),\ -\rho\sigma)^t,
\]
the full data are \(V=27dd^t\) and \(\delta=(6-27S)d\).
At the first step \(\rho=\sigma=1\),
\eqref{iv:k100:eq:OF.18} gives \(a=27\), \(b=-21\), \(w_2=-2\),
so \(c=108\), \(e=-150\). These are exactly
\eqref{iv:k100:eq:OF.20}.

For a \(Q_0\) step the positive pair becomes
\((\rho,\sigma+\rho)\). The selected old weight is \(\sigma\),
and substitution of the displayed full data gives
\[
 \nu_0=3\rho(\sigma+\rho)
       -\frac{27}{2}\rho(\sigma+\rho)
                            ((\sigma+\rho)^2+\rho^2).
\]
Since
\[
 S'-S=2\rho(\sigma+\rho),\qquad
 S'+S=2((\sigma+\rho)^2+\rho^2),
\]
the exact increment is
\begin{equation}\label{iv:k100:eq:OF.21}
 \nu_0=\frac32(S'-S)-\frac{27}{8}(S'^2-S^2).
\end{equation}
For \(Q_1\), exchange \(\rho\) and \(\sigma\) in every displayed
expression. This self-inverse substitution is the full second
recurrence. Substituting the selected entries into
\eqref{iv:k100:eq:OF.19} gives \eqref{iv:k100:eq:OF.20} at each
target. Thus the formulas hold along the terminating factorization
for every fan.

The displayed entries are integers for every relatively prime
positive \((\rho,\sigma)\). The norm \(S\) is odd. For each
integer \(d_i\), the product \(d_i(S+d_i)\) is even, so
\[
 \delta_i-V_{ii}=d_i\{6-27(S+d_i)\}\in2\mathbb Z.
\]
Hence every relative increment \((\delta_i-V_{ii})/2\) is
integral throughout the full parameter range.
Starting with the vertical seed \(S=1,A=-4\), the increments
\eqref{iv:k100:eq:OF.21} telescope to
\begin{equation}\label{iv:k100:eq:OF.22}
 A(P)=-4+\frac32(S-1)-\frac{27}{8}(S^2-1),\qquad
 S=x^2+xy+y^2,\qquad (x,y)^t=P^{-1}e_2.
\end{equation}
The identical-fan maps send \((x,y)\) to \((y,-x-y)\), its
negative, or its coordinate swap. Direct substitution preserves
\(S\) in all three cases; the inverse substitutions are supplied
by the inverse fan matrices. Since \(P\) is unimodular,
\(\gcd(x,y)=1\), so \(S\) is odd and \(S^2\equiv1\pmod8\).
Both fractions in \eqref{iv:k100:eq:OF.22} are integers.
The integer records the chosen directed factorization, and its
residue modulo \(28\) is the oriented sphere class in the
physical presentation of \cref{night:P3K.68}.

For completeness, the complete residue image follows from a short
integral calculation. Put \(h=(S-1)/2\). Then
\[
\begin{aligned}
 A&=-4+3h-\frac{27h(h+1)}2
       \equiv\frac{h(h+7)}2-4\pmod{28},\\
 A&\equiv4h^2+3\pmod7.
\end{aligned}
\]
The first difference is \(-14h(h+1)\), a multiple of \(28\).
The squares modulo \(7\) are \(0,1,2,4\); hence the only possible
residues modulo \(7\) are \(0,3,4,5\). Their lifts modulo \(28\)
are precisely the sixteen classes in the statement.
Each is attained by the following integral witness. The columns
headed \(u,v\) satisfy \(ux+vy=1\), so
\[
 P=\begin{pmatrix}y&-x\\u&v\end{pmatrix},\qquad
 P^{-1}=\begin{pmatrix}v&x\\-u&y\end{pmatrix},\qquad
 P^{-1}e_2=(x,y)^t
\]
give the requested actual unimodular fan.
\begin{center}\small
\begin{tabular}{r|rr|rr|r|r}
class&\(x\)&\(y\)&\(u\)&\(v\)&\(S\)&\(A\)\\\hline
0&1&1&0&1&3&-28\\
3&1&13&1&0&183&-112753\\
4&3&5&2&-1&49&-8032\\
5&9&10&-1&1&271&-247459\\
7&1&3&1&0&13&-553\\
10&1&6&1&0&43&-6178\\
11&1&2&1&0&7&-157\\
12&2&3&-1&1&19&-1192\\
14&1&8&1&0&73&-17878\\
17&6&7&-1&1&127&-54247\\
18&5&6&-1&1&91&-27814\\
19&2&5&-2&1&39&-5077\\
21&1&5&1&0&31&-3199\\
24&0&1&0&1&1&-4\\
25&1&4&1&0&21&-1459\\
26&5&11&-2&1&201&-136054
\end{tabular}
\end{center}
The modulus calculation also gives
\(A(S+112)-A(S)=-756S-42168\in28\mathbb Z\).
Thus both the full integral recurrence and the residue bound
hold for every primitive physical vector. At the first fixed
edge, \(\nu=-24\); \eqref{iv:k100:eq:OF.17} changes the initial
index \(-4\) to \(-28\), of class zero. Every vertical fan has
the initial class \(24\), as already proved through its full
five-dimensional orbit product and common exterior.
\end{enumerate}
\end{proof}

\subsection{The selected return along the full parameter loop}\label{iv:sec:k101-remainder}

\begin{theorem}[The selected-infinity return on the full parameter loop]\hypertarget{tag-02T7}{}\label{night:P3K.101}
\StatementRecord{night:P3K.101}{proved}{02T7}{\SeriesRef{night:P3F.22}, \SeriesRef{iv:correction:P3K.57}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.97}, \SeriesRef{night:P3K.98}}

Retain the original E6 source
\[
 S_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),
\]
the point line \(M_6=\mathcal O(6G-O)\), suspension by \(-G\),
whole-fibre data \((a,b;m)=(6,1;2)\), norm \(n=1\), the prescribed
quadratic finite character and scalar root, and the full reference
ordinary-to-cap map \(F_0\). On the ordered marked-node cover put
\[
 \epsilon=w^{-1},\qquad d=1-3\epsilon^2,\qquad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{d^2},\qquad
 t_{\rm selected}=\frac{\epsilon^4(1-\epsilon^2)}{d^3}.
\]
Use the initial negative-square selected fan of \eqref{iv:k101:eq:EI.70}, with its
selected height and full source, point/tensor, period and
finite-cap coordinates. Its primitive triangles, in the displayed
selected character lattice, are
\[
 \{0,e_1,e_2\},\qquad\{e_1,e_2,e_1+e_2\},
\]
with all their period translates.

Choose the closed source charts and the fixed nonzero original
scalar \(\lambda\) in \hyperref[iv:k101:part:periods]{the period quotient}, so that the entire coefficient
\(C=\lambda\beta/\kappa\) satisfies the uniform strict bound
\(|C|<1\) there. Carry that chosen scalar, its root, the retained
finite character and reference cochain through the entire family.
For one full positive loop
\(\epsilon=\epsilon_0 e^{2\pi i\theta}\), \(0\le\theta\le1\),
the physical Jin completion of the return \(f\) has
\[
 \left(\left\langle x^3,[M_f]\right\rangle,
       \left\langle p_1(TM_f)x,[M_f]\right\rangle\right)=(-4,8),
 \qquad x=c_1(M),
\]
where \(M\) is the original nonzero-vector physical line carried by
the full source, cap and Hopf maps. Its physical index and actual
oriented sphere class are
\[
 A_M=\frac{4(-4)-8}{24}=-1,\qquad
 [\Phi]=27\quad\text{in }\Theta_7=\mathbb Z/28
\]
with the physical inverse-clutch convention of \cref{night:P3K.68}.
The displayed map to the original \(r\)-disc has degree two.
\end{theorem}

\begin{proof}\leavevmode\par
We use \hyperref[iv:k57:part:stokes]{the weighted normal-link construction}
of \cref{night:P3K.57} at its retained local scope, with the physical
line and Hopf maps of \cref{night:P3K.68}.  The original reference maps are
\eqref{iv:eq:K95:EC25a}--\eqref{iv:eq:K95:EC25c}, and the full finite-root
and cap constructions are those of \cref{night:P3K.96,night:P3K.97,night:P3K.98}.

\paragraph{Source rescaling and selected normalization.}\phantomsection\label{iv:k101:part:EI.1}\label{iv:k101:part:source}

Put \(\epsilon=w^{-1}\), \(d_0=1-3\epsilon^2\).
The symbols \(e\) and \(d\) in the root charts below mean exactly
\(e=\epsilon\) and \(d=d_0\). Define the source coefficient functions
\(\varphi=3\epsilon^2-2\) and
\(\varsigma=(1-\epsilon^2)(1+3\epsilon^2)\).
The fixed original scalar is the same under these identities.
In the marked source of \eqref{iv:eq:K98:EG2} use
\[
 X=\epsilon^{-2}x,\qquad Y=\epsilon^{-3}y,\qquad
 T=\epsilon^{-2}t.
\]
On \(\epsilon\ne0\) the inverse is
\((x,y,t)=(\epsilon^2X,\epsilon^3Y,\epsilon^2T)\).
Substitution gives the entire family
\begin{equation}
y^2=x^3+(-2+3\epsilon^2)x^2+d_0tx+\epsilon^2t^2,
 \qquad G=(0,\epsilon t).
\label{iv:k101:eq:EI.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.1}
\endgroup
\end{equation}
The original E6 variables and parameter are
\begin{equation}
x_{\rm orig}=\frac{\epsilon^2}{d_0^2}x,\quad
 y_{\rm orig}=\frac{\epsilon^3}{d_0^3}y,\quad
 t_{\rm orig}=\frac{\epsilon^4}{d_0^3}t,\quad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{d_0^2}.
\label{iv:k101:eq:EI.2}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.2}\label{iv:k101:eq:OT.1}
\endgroup
\end{equation}
On \(\epsilon d_0\ne0\), the inverse source map is
\[
 x=d_0^2\epsilon^{-2}x_{\rm orig},\qquad
 y=d_0^3\epsilon^{-3}y_{\rm orig},\qquad
 t=d_0^3\epsilon^{-4}t_{\rm orig}.
\]
Substitution in both directions preserves the complete cubic and the
marked zero and \(G\) sections.  The original parameter has local order
two, with unit \((3\epsilon^2-2)/d_0^2\). The selected height is
\begin{equation}
t_c=1-\epsilon^2,\quad q_\epsilon=t-(1-\epsilon^2),\qquad
 q_{\rm orig}=\frac{\epsilon^4}{d_0^3}q_\epsilon.
\label{iv:k101:eq:EI.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:OT.2}
\endgroup
\end{equation}
Its whole normalization is
\begin{equation}
x=s^2-\epsilon^2,\quad y=s(s^2-1),\qquad
 Z=\frac{s-1}{s+1},\quad
 P_G=-\frac{1+\epsilon}{1-\epsilon}.
\label{iv:k101:eq:EI.4}
\end{equation}
The ordered branches are \(s=-1,+1\), while \(G\) is \(s=-\epsilon\).
On \(x\ne1-\epsilon^2\) the inverse normalization coordinate is
\(s=y/(x-1+\epsilon^2)\).  On the normalization the coordinate
change has inverse \(s=(1+Z)/(1-Z)\), on \(Z\ne1\), with the
remaining point given by the reciprocal projective chart.  The two
points over the node remain the separate branches \(s=\pm1\).
The selected Tate height coefficient in this chart is
\begin{equation}
\kappa_\epsilon(0,\epsilon)
       =-\frac{(1-\epsilon^2)^2}{64}.
\label{iv:k101:eq:EI.5}
\end{equation}
This follows from the coefficient in \eqref{iv:eq:K98:EG16}
\(- (w^2-1)^2/(64w^6)\) by the exact height scale
\(\epsilon^{-2}\); its phase is included.

The original-source identity under \(\epsilon\mapsto-\epsilon\)
has the new-coordinate arrow
\begin{equation}
(x,y,t,\epsilon)\longmapsto(x,-y,t,-\epsilon).
\label{iv:k101:eq:EI.6}
\end{equation}
It sends \(s\mapsto-s\), hence \(Z\mapsto Z^{-1}\) and
\(P_G\mapsto P_G^{-1}\). The point-line coefficients are given in
\hyperref[iv:k101:part:cartier]{the complete Cartier comparison}; the finite
root and cap words are carried in
\hyperref[iv:k101:part:cap]{the directed cap map}.  The source map here is
its own inverse after exchanging the parameter sheets.

\paragraph{Miller scaling in the original source.}\phantomsection\label{iv:k101:part:EI.2}

Write \(\alpha=\epsilon/d_0\). Then the original variables in \eqref{iv:k101:eq:EI.2}
are \(x_{\rm orig}=\alpha^2x\),
\(y_{\rm orig}=\alpha^3y\),
\(t_{\rm orig}=\epsilon\alpha^3t\).
The tangent slope at \(G\) is \(d_0/(2\epsilon)\); the second point has
\begin{equation}
x(2G)=\frac{(1-\epsilon^2)(1+3\epsilon^2)}
                  {4\epsilon^2}.
\label{iv:k101:eq:EI.7}
\end{equation}
Consequently the exact original tangent-over-vertical factor is
\begin{equation}
f_{2,\rm orig}
   =\alpha\,f_{2,\epsilon},\qquad
 f_{2,\epsilon}
   =\frac{y-\epsilon t-d_0x/(2\epsilon)}
          {x-(1-\epsilon^2)(1+3\epsilon^2)/(4\epsilon^2)}.
\label{iv:k101:eq:EI.8}
\end{equation}
Its entire numerator and denominator must be included through the
section chart at infinity. On ordinary finite \(x,y,t\) charts,
\(f_{2,\epsilon}/\epsilon\) extends with value \(2x\).
The zero and pole divisors of this expression determine the \(M_2\) and \(M_6\) Cartier maps used below.  The six-factor suspension
uses the selected-height factor \eqref{iv:k101:eq:EI.3} and both stated root progressions.

\paragraph{The full normalized Miller functions and central source map.}\phantomsection\label{iv:k101:part:EI.3}

Put \(S_0=\varsigma/4\). On every finite source-base chart the exact
scaled tangent function is
\begin{equation}
\widehat f_2=\frac{f_{2,\epsilon}}{\epsilon}
 =\frac{\epsilon y-\epsilon^2t-d_0x/2}
              {\epsilon^2x-S_0}.
\label{iv:k101:eq:EI.9}
\end{equation}
Its central value is \(2x\), including the factor two.
The whole third-point Miller function can be written without a
negative parameter power as
\begin{equation}
f_{3,\epsilon}
 =\frac{S_0x(\epsilon y-\epsilon^2t-d_0x/2)}
 {S_0(\epsilon y+\epsilon^2t-d_0x/2)-2\epsilon^4tx}.
\label{iv:k101:eq:EI.10}
\end{equation}
This is the original tangent-and-chord function under \eqref{iv:k101:eq:EI.2};
on the generic central source it is exactly \(x\).

Here are all factors in the sixth-point calculation. Define
\begin{equation}
\begin{aligned}
 X_3&=\frac{2d_0t}{S_0}+\frac{4\epsilon^4t^2}{S_0^2},\\
 Y_3&=t\left(\frac{d_0^2}{S_0}-1+
          \frac{6d_0\epsilon^4t}{S_0^2}
          +\frac{8\epsilon^8t^2}{S_0^3}\right),\\
 L_3&=\frac{3\epsilon^4X_3^2+2\varphi \epsilon^2X_3+d_0t}
                     {2Y_3},\\
 X_6&=L_3^2-\varphi \epsilon^2-2\epsilon^4X_3.
 \end{aligned}
\label{iv:k101:eq:EI.11}
\end{equation}
Then the coordinates and tangent are
\(x(3G)=\epsilon^2X_3\), \(y(3G)=\epsilon Y_3\),
\(\ell_{3G}=\epsilon^{-1}L_3\), \(x(6G)=\epsilon^{-2}X_6\).
The complete tangent-over-vertical factor is therefore
\begin{equation}
\frac{f_{2,3G,\epsilon}}{\epsilon}
 =\frac{\epsilon y-\epsilon^2Y_3-L_3x+
                         \epsilon^2L_3X_3}
             {\epsilon^2x-X_6},\qquad
 \widehat f_6:=\frac{f_{6,\epsilon}}{\epsilon}
       =f_{3,\epsilon}^2\frac{f_{2,3G,\epsilon}}{\epsilon}.
\label{iv:k101:eq:EI.12}
\end{equation}
At the generic central point \(X_3=8t\), \(Y_3=3t\),
\(L_3=1/6\), \(X_6=1/36\), hence
\(\widehat f_6=6x^3\). These are identities of the meromorphic functions and their Cartier divisors. The factors
are included at their zero and pole loci.

The exact source translation by \(-G\) is
\begin{equation}
k=\frac{y+\epsilon t}{x},\qquad
 x'=k^2-\varphi -x,\qquad y'=\epsilon t-kx'.
\label{iv:k101:eq:EI.13}
\end{equation}
At \(\epsilon=0\) it becomes
\begin{equation}
{\cal T}_0(x,y,t)=\left(\frac t x,-\frac{ty}{x^2},t\right),
 \qquad {\cal T}_0^2=1.
\label{iv:k101:eq:EI.14}
\end{equation}
The finite \(I_2\) resolution is also carried. In the
chart \(x=t a,\ y=t b\) its equation is
\begin{equation}
b^2=t a^3+\varphi a^2+d_0a+\epsilon^2.
\label{iv:k101:eq:EI.15}
\end{equation}
The exceptional conic is smooth on the whole parameter disc
because \(d_0^2-4\varphi \epsilon^2=\varsigma \) is a unit. In the
other source chart \(t=xu,\ y=xv_0\), use
\begin{equation}
\begin{aligned}
 x&=v_0^2-\varphi -d_0u-\epsilon^2u^2,\qquad
 D_-=d_0+2\epsilon v_0+2\epsilon^2u,\\
 x'&=uD_-,\qquad u'=\frac{x}{D_-},\qquad
 v'_0=\epsilon u'-v_0-\epsilon u.
 \end{aligned}
\label{iv:k101:eq:EI.16}
\end{equation}
The denominator is a unit near each central intersection.
Near the marked \(G\) point in \eqref{iv:k101:eq:EI.15}, the reciprocal chord
\begin{equation}
k^{-1}=\frac{b-\epsilon}{t a^2+\varphi a+d_0}
\label{iv:k101:eq:EI.17}
\end{equation}
is a coordinate in the target \(O\) chart. The denominator
is nonzero. The inverse translation replaces \(\epsilon\) by
\(-\epsilon\) in these chord formulas. These arrows extend both
translations through the finite source resolution and retain
the exact \(t,\epsilon\).

The central smooth point \(G=(0,0)\) has order two. For both
odd \(b=1,3\) the suspension source map is exactly \eqref{iv:k101:eq:EI.14}.
Substituting the whole functions \eqref{iv:k101:eq:EI.9}--\eqref{iv:k101:eq:EI.12} in the two products of \eqref{iv:eq:K98:EG7} gives
\begin{equation}
\left.\epsilon^{-6}B_{6,1,\epsilon}\right|_{\epsilon=0}
 =\left.\epsilon^{-6}B_{2,3,\epsilon}\right|_{\epsilon=0}
 =64t^3.
\label{iv:k101:eq:EI.18}
\end{equation}
For the first product this is
\((2x)^6\,6(t/x)^3/(6x^3)\). For the second it is the
six chronological factors with \(x,\,t/x,\,x,\,t/x\) and
their prescribed multiplicities. Thus the exact base rescaling
in the point frames is
\begin{equation}
B_{{\rm sel},{\rm orig}}
 =\epsilon^{-2}\frac{q_\epsilon}{t^3}B_{a,b,\epsilon}
 =\epsilon^4\,\widehat B,\qquad
 \widehat B=\epsilon^{-6}\frac{q_\epsilon}{t^3}B_{a,b,\epsilon},
 \qquad \widehat B|_{\epsilon=0}=64q_\epsilon.
\label{iv:k101:eq:EI.19}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.8}
\endgroup
\end{equation}
The original scalar is therefore
\(\lambda_{\rm native}=\epsilon^4\lambda\). Its \(m\)-th root is \(\epsilon^{4/m}R_\lambda\); its endpoint
is \(\zeta_m^4R_\lambda\). This root path is included together
with the finite source/root endpoint, not treated as an
integer number of closed root-parameter loops.

\paragraph{Both physical line frames, half endpoint and full Cox collars.}\phantomsection\label{iv:k101:part:EI.4}\label{iv:k101:part:cartier}

Let \(\sigma_a\) be the canonical meromorphic point section.
The source map carries it. The full normalized
invariant differential and its transported vanishing period
scale by the same factor, so \(Q,P,Z\) agree on the source
comparison annulus. Thus
\begin{equation}
V_{\rm pt}=f_{P^a}v_M,\qquad
 V_{\rm tensor}=f_P^a f_a^{-1}v_M
\label{iv:k101:eq:EI.20}
\end{equation}
have the directed coefficient arrows
\begin{equation}
\begin{aligned}
 V_{{\rm pt},{\rm orig}}&=V_{{\rm pt},\epsilon},\\
 f_{a,{\rm orig}}&=\alpha^{a-1}f_{a,\epsilon},\qquad
 V_{{\rm tensor},{\rm orig}}
       =\alpha^{1-a}V_{{\rm tensor},\epsilon},\\
 V_{{\rm tensor},w}&=\epsilon^{a-1}V_{{\rm tensor},\epsilon}.
 \end{aligned}
\label{iv:k101:eq:EI.21}
\end{equation}
The two complete Cox-character maps are consequently
\begin{equation}
\begin{aligned}
 q_{\rm orig}^h Z^u V_{{\rm tensor},{\rm orig}}^j
 &=\epsilon^{\,4h-(a-1)j}d_0^{-3h+(a-1)j}
       q_\epsilon^hZ^uV_{{\rm tensor},\epsilon}^j,\\
 q_w^h Z^u V_{{\rm tensor},w}^j
 &=\epsilon^{-2h+(a-1)j}
       q_\epsilon^hZ^uV_{{\rm tensor},\epsilon}^j.
 \end{aligned}
\label{iv:k101:eq:EI.22}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.7}
\endgroup
\end{equation}
Every parameter power in these arrows is included.

For the native fixed-edge chart the characters are
\(q=abc,\ Z=b,\ V=c\). Put
\(\sigma=\epsilon^4d_0^{-3}\), \(\chi=\alpha^{1-a}\).
The new-to-original full germ is
\begin{equation}
(b,a,c)\longmapsto
       (b,\sigma\chi^{-1}a,\chi c).
\label{iv:k101:eq:EI.23}
\end{equation}
The normal physical weights are \((-1,+1)\), so its positive-weight coefficient arrow is
\begin{equation}
(\overline a,c)\longmapsto
      (\overline\sigma\,\overline\chi^{-1}\overline a,\chi c).
\label{iv:k101:eq:EI.24}
\end{equation}
In the \(\epsilon\) loop these two phases have windings
\(-(a+3)\) and \(1-a\), respectively. The determinant
winding is \(-2a-2\). These are the frame coefficients,
not a characteristic-pair calculation. The entire diagonal germ \eqref{iv:k101:eq:EI.23} and its parameter derivative are included on the annulus.  Its inverse is
\((b,a_o,c_o)\mapsto(b,\chi\sigma^{-1}a_o,\chi^{-1}c_o)\).
For every nonzero normal vector the polar map and inverse are
\[
 v\longmapsto(\|v\|,v/\|v\|),\qquad (r,\xi)\longmapsto r\xi.
\]
The zero vector is treated by the original linear map.  For the full
normal coefficient arrow \(L\), a fixed Euclidean metric gives
\((r,\xi)\mapsto(r\|L\xi\|,L\xi/\|L\xi\|)\), with the same formula
using \(L^{-1}\) as inverse.  Equivalently the transported metric
\(h_o(v,w)=h(L^{-1}v,L^{-1}w)\) makes the full arrow an isometry.
The radius, full parameter dependence and source-normal derivative
therefore remain in the normal-link and collar maps.

The half endpoint \eqref{iv:k101:eq:EI.6} preserves the canonical point section.
Its action on the complete Miller function is
\(f_{a,\epsilon}(x,-y,t,-\epsilon)=-f_{a,\epsilon}(x,y,t,\epsilon)\)
for \(a=2,6\). This follows either from the explicit chord
formulas or from \eqref{iv:k101:eq:EI.21} and the original-source identity.
The full theta inversion therefore gives
\begin{equation}
\begin{array}{c|cc}
 &Z&V\\ \hline
 \text{point frame}&Z^{-1}&P^aV\\
 \text{tensor frame}&Z^{-1}&-P^aV.
 \end{array}
\label{iv:k101:eq:EI.25}
\end{equation}
After the target source-period \(h\), with line
coefficient \(P^{-a}\), these become \((Q/Z,V)\) and
\((Q/Z,-V)\), respectively. The height-one period and the
extra physical scalar \(-1\) in the tensor frame are included.
Two such half arrows compose to the identity on these source
and line charts: the second sheet has \(P\) replaced by \(P^{-1}\).
The complete finite-cap attachment is the directed word in
\hyperref[iv:k101:part:cap]{the cap construction}; the theorem uses the
full positive parameter loop.

On the selected normalization one can see the exact point/tensor
pole as a rational identity. Put
\begin{equation}
s_a=\frac{1+P^a}{1-P^a},\qquad
 f_{a,\epsilon}=\frac{(s+\epsilon)^a}{s-s_a}.
\label{iv:k101:eq:EI.26}
\end{equation}
Then
\begin{equation}
\frac{f_P^a}{f_{a,\epsilon}f_{P^a}}
 =\begin{cases}
 (2\epsilon)^{-1},&a=2,\\
 [\epsilon(6+20\epsilon^2+6\epsilon^4)]^{-1},&a=6.
 \end{cases}
\label{iv:k101:eq:EI.27}
\end{equation}
This is precisely the scalar parity in \eqref{iv:k101:eq:EI.25}. The full smooth-fibre
ratio has the same Cartier and theta definition \eqref{iv:k101:eq:EI.20};
its entire source-base unit remains in the annular square.

\paragraph{Finite specialization and the infinity divisor.}\phantomsection\label{iv:k101:part:EI.5}

On every compact finite \(t\)-chart the section \(2G\) lies in the
identity formal chart at \(O\), with the exact coordinate
\begin{equation}
\tau(2G)=
 \frac{2\epsilon S_0}{d_0S_0+2\epsilon^4t}.
\label{iv:k101:eq:EI.28}
\end{equation}
The denominator is a unit. The formal multiplication map
therefore gives the section \(aG=[a/2](2G)\) for
\(a=2,6\), with \(\tau(aG)=a\epsilon+O(\epsilon^3)\).
In the \(O\) Cartier chart its canonical section is the
coefficient \((\tau-\tau(aG))/\tau\). Together with the
canonical section away from these two divisors, this is the
whole point-line atlas; at \(\epsilon=0\) its transition is
one. Thus both point lines specialize to the trivial
line on the finite central source, including its \(I_2\) resolution.

Their point-to-tensor maps still contain their vertical
parameter divisors: \eqref{iv:k101:eq:EI.9} and \eqref{iv:k101:eq:EI.12} give order one along the
generic native divisor \(\epsilon=0\). In the original frame,
\eqref{iv:k101:eq:EI.21} gives order \(a\). The limits are \(2x\) and \(6x^3\),
whose zeros and poles remain the central Cartier
divisors of the tensor powers of the two-torsion point line.
No parameter power is removed from the annular map.

At the source-base infinity write \(q_\infty=t^{-1}\),
\(x_0=q_\infty^2x,\ y_0=q_\infty^3y\). The central equation is
\begin{equation}
y_0^2=x_0^3-2q_\infty^2x_0^2+q_\infty^3x_0.
\label{iv:k101:eq:EI.29}
\end{equation}
Its invariants are
\begin{equation}
c_4=q_\infty^3(-48+64q_\infty),\quad
 c_6=q_\infty^5(-576+512q_\infty),\quad
 \Delta=64q_\infty^9(q_\infty-1).
\label{iv:k101:eq:EI.30}
\end{equation}
The equation is minimal, since the \(q_\infty^3x_0\) coefficient
prevents division of \(x_0,y_0\) by \(q_\infty^2,q_\infty^3\).
These are the III* minimal orders. The marked section is
\((x_0,y_0)=(0,0)\). In the \(O\) chart its moving even multiples
have \(\tau_0(aG)=\tau(aG)/q_\infty\); this retains the pole
in the two variables \((\epsilon,q_\infty)\).
The pole \(\tau(aG)/q_\infty\) is carried by the root/Cartier graph
constructed next.  Its coordinate and finite-character maps specify the
extension at this corner; the finite-chart trivialization is used only
on the compact finite source charts just described.

\paragraph{Both native roots and their directed source maps.}\phantomsection\label{iv:k101:part:EIR.1}\label{iv:k101:part:root}

For the same source functions \(e=\epsilon\) and \(d=d_0\), put
\(\varrho=4d^2-\varsigma\). The full source map is \eqref{iv:k101:eq:EI.1}--\eqref{iv:k101:eq:EI.3};
its inverse is printed there.  At infinity its same height arrow is
\begin{equation}
q_o=e^4d^{-3}q_e,\qquad q_{\infty,o}=e^{-4}d^3q_{\infty,e}.
\label{iv:k101:eq:EIR.3}
\end{equation}

Use the following uniform root notation:
\[
 \begin{array}{c|cccc}
 (a,b)&m&k&r_*&c\\\hline
 (2,3)&3l&2l&l&0\quad(l\ge1)\\
 (6,1)&3l+2&2l+1&l+1&1\quad(l\ge0).
 \end{array}
\]
Thus \(m=3r_*-c\), \(k=2r_*-c\), and \(m-k=r_*\).
Set \(q_{\infty,e}=z^m\), \(x_0=z^{2k}X\), \(y_0=z^{3k}Y\).
Since \(x_0=z^{2m}x\), \(y_0=z^{3m}y\), the complete finite-native
root dictionary and its inverse on \(z\ne0\) are
\[
 X=z^{2r_*}x,\quad Y=z^{3r_*}y,\qquad
 x=z^{-2r_*}X,\quad y=z^{-3r_*}Y.
\]
The exponents are \((2l,3l)\) in the good row and
\((2l+2,3l+3)\) in the reduced row.
The full native root, before further modification at the joint origin, is
\begin{equation}
Y^2=X^3+\varphi z^{2r_*}X^2+d z^{r_*+c}X+e^2z^{2c},
 \qquad G'=(0,ez^c).
\label{iv:k101:eq:EIR.4}
\end{equation}
Let \(J\) denote the native-to-original map. Choose the analytic root of
the nonzero unit \(d\), and choose the power of \(e\) on its logarithmic
parameter cover. Its complete coordinates are
\begin{equation}
\begin{array}{c|ccc}
 &z_o&X_o&Y_o\\\hline
 a=2&e^{-4/m}d^{3/m}z&e^{-2/3}X&e^{-1}Y\\
 a=6&e^{-4/m}d^{3/m}z&
 e^{-2(l+2)/m}d^{2/m}X&e^{-3(l+2)/m}d^{3/m}Y.
 \end{array}
\label{iv:k101:eq:EIR.5}
\end{equation}
Substitution into the original \cref{night:P3K.96} equations gives \eqref{iv:k101:eq:EIR.4} exactly. In
both rows it sends the marked section to the original marked
section and commutes with the finite root deck. If
\(u=\log e/(2\pi i)\), continuation once gives
\begin{equation}
J_{u+1}=\mathfrak D_o^{-4}J_u,
 \qquad J_{u+1}^{-1}=\mathfrak D_e^{4}J_u^{-1}.
\label{iv:k101:eq:EIR.6}
\end{equation}
The first formula is the new-to-old arrow. The second is its inverse.  The coordinate inverse of \eqref{iv:k101:eq:EIR.5} is
\[
 \begin{array}{c|ccc}
 &z&X&Y\\\hline
 a=2&e^{4/m}d^{-3/m}z_o&e^{2/3}X_o&eY_o\\
 a=6&e^{4/m}d^{-3/m}z_o&
 e^{2(l+2)/m}d^{-2/m}X_o&e^{3(l+2)/m}d^{-3/m}Y_o.
 \end{array}
\]
The chosen logarithmic sheet of \(e\) and the chosen analytic root of
\(d\) are the same in both directions.  For the smallest reduced cap \(m=2\), \(\mathfrak D^{-4}=1\), so
this coordinate comparison itself is already closed on the
parameter puncture. In that case the later compensator is the explicit
deck \(\Gamma=A^{-4}=B^{-2n}\); no logarithm is required to close this
particular root-coordinate arrow.

The source map carries the canonical point-line section.
Its entire point/tensor and Cox-character dictionaries are \eqref{iv:k101:eq:EI.20}--\eqref{iv:k101:eq:EI.22},
with \(e=\epsilon\) and \(d=d_0\) in both directions.

The full source calculation \eqref{iv:k101:eq:EI.19} gives the selected Hom factor.
Consequently the same original fixed scalar has native value
\(\lambda_e=e^4\lambda\). The complete root/line map on the punctured
parameter disc carries this equality, with its Cartier factors.
The total finite-cap generator is carried; a separate choice of
\(\lambda_e^{1/m}\) and a separate root of \(\widehat B_e\) each has
parameter monodromy, which cancels in that full generator.

\paragraph{Exact joint formula for the formal coordinate of three times G.}\phantomsection\label{iv:k101:part:EIR.2}

In \eqref{iv:k101:eq:EIR.4}, put
\[
 g=ez^c,\qquad d_G=\frac d{2e}z^{r_*},\qquad
 s_G=\frac \varsigma {4e^2}z^{2r_*}.
\]
The tangent and next chord give
\[
 x(2G')=s_G,\quad y(2G')=-g-d_Gs_G,
\]
\begin{equation}
x(3G')=\frac{4d_Gg}{s_G}+\frac{4g^2}{s_G^2},\qquad
 y(3G')=-g+\left(d_G+\frac{2g}{s_G}\right)x(3G').
\label{iv:k101:eq:EIR.9}
\end{equation}
In the identity formal coordinate \(\tau=-X/Y\), these simplify
to the following single rational function for both progressions:
\begin{equation}
\tau(3G')=
 -\frac{8e\varsigma z^k\bigl(d\varsigma z^m+8e^4\bigr)}
 {\varsigma ^2\varrho z^{2m}+96d\varsigma e^4z^m+512e^8}.
\label{iv:k101:eq:EIR.10}
\end{equation}
In particular, at fixed \(e\ne0\), its leading coefficient is
\begin{equation}
\tau(3G')=-\frac \varsigma {8e^3}z^k+\text{higher powers of }z.
\label{iv:k101:eq:EIR.11}
\end{equation}
This is a coefficient pole. An analytic formal-coordinate
function on a fixed joint bidisc would have holomorphic Taylor
coefficients in \(e\), so \eqref{iv:k101:eq:EIR.11} precludes that particular
extension before modifying the joint chart.

For the good row \(R=[m]^{-1}(3G')\). For the reduced row the
division is
\(R=2G'-[m]^{-1}((2m-1)G')\); its central component is two in the
order-three component group. Its identity-component multiple is
\begin{equation}
3R=[m]^{-1}(3G').
\label{iv:k101:eq:EIR.12}
\end{equation}
Indeed both sides lie in the identity neighbourhood and their
\(m\)-multiples are the same section, so the chosen local inverse
of \([m]\) gives this exact equality. It follows that the good
\(R\) has leading coordinate \(-\varsigma z^{2l}/(8me^3)\), while the
reduced identity-component section \((m+4)R\) has leading coordinate
\begin{equation}
-\frac{(l+2)\varsigma }{8me^3}z^{2l+1},\qquad m+4=3(l+2).
\label{iv:k101:eq:EIR.13}
\end{equation}
Multiplying the component by three has removed its component class;
the displayed analytic pole remains and is carried into the joint graph.

\paragraph{The joint base graph and the original-root chart.}\phantomsection\label{iv:k101:part:EIR.3}

The root-height equality \eqref{iv:k101:eq:EIR.3} is
\begin{equation}
z_o^m=d^3z^m/e^4.
\label{iv:k101:eq:EIR.14}
\end{equation}
The common base graph is the normalization of the blowup ideal
\((e^4,z^m)\). In valuation coordinates \((v_e,v_z)\), its
distinguished ray is \((m,4)\). Its primitive generator is
\((m/g_0,4/g_0)\), where \(g_0=\gcd(m,4)\).

Retain the full cover
\begin{equation}
e=\eta^m,\qquad z=\eta^4\zeta.
\label{iv:k101:eq:EIR.15}
\end{equation}
Then \(z_o=d^{3/m}\zeta\).  On \(\eta\ne0\) the inverse cover
coordinate is \(\zeta=\eta^{-4}z\); at \(\eta=0\) the full finite
\(\eta\)-root action is included on the normalized graph.
The source coordinates on this chart are
\begin{equation}
\begin{array}{c|cc}
 &X&Y\\\hline
 a=2&\eta^{2l}U&\eta^{3l}V\\
 a=6&d^{-2/m}\eta^{2(l+2)}U&
        d^{-3/m}\eta^{3(l+2)}V.
 \end{array}
\label{iv:k101:eq:EIR.16}
\end{equation}
Here \((U,V,z_o)\) are precisely the original \cref{night:P3K.96} root coordinates;
its parameter is \(r=e^2\varphi/d^2\). Thus this one chart carries the
original root at \(r=0\) with every original marked section. This identification follows from the displayed source equation.

The full \(\mu_m\) cover action is
\begin{equation}
(\eta,\zeta,U,V)\longmapsto
 (\zeta_m\eta,\zeta_m^{-4}\zeta,
   \zeta_m^{-2b_*}U,\zeta_m^{-3b_*}V),
 \quad b_*=l\ (a=2),\quad b_*=l+2\ (a=6).
\label{iv:k101:eq:EIR.17}
\end{equation}
On the original root this is exactly \(\mathfrak D_o^{-4}\).
The exact exponent differences from the original root deck are
\(-2b_*-8k=-6m\) and \(-3b_*-12k=-9m\), in both rows.
Thus the forward action and its inverse agree on every source and line
coordinate, including the finite kernel.
The subgroup of order \(g_0\) acts trivially on
\((\zeta,U,V)\) and acts on \(\eta\); the primitive weighted
chart retains the quotient of this cover with that subgroup.
The displayed subgroup is the full finite kernel.

Formula \eqref{iv:k101:eq:EIR.10} also reads, with \(Q=z^m/e^4\),
\begin{equation}
\tau(3G')=-8\varsigma \frac{z^k}{e^3}
       \frac{d\varsigma Q+8}{\varsigma ^2\varrho Q^2+96d\varsigma Q+512}.
\label{iv:k101:eq:EIR.18}
\end{equation}
The last quotient is a nonzero analytic unit near \(Q=0,e=0\).
The exact coordinate comparison gives
\begin{equation}
\tau_o=e^{1/3}\tau_e\quad(a=2),\qquad
 \tau_o=e^{(l+2)/m}d^{-1/m}\tau_e\quad(a=6).
\label{iv:k101:eq:EIR.19}
\end{equation}
Combining \eqref{iv:k101:eq:EIR.18}--\eqref{iv:k101:eq:EIR.19} recovers the regular original
formal coefficient \(-\varsigma z_o^k/(8d^2)\). Conversely, the domain
\(|z_o|<\delta\) becomes
\begin{equation}
|z|<\delta |e|^{4/m}|d|^{-3/m}.
\label{iv:k101:eq:EIR.20}
\end{equation}
This is the precise domain on which the original formal logarithm
has so far been transported. It does not supply a fixed native
bidisc at the joint origin.

\paragraph{The Cartier factors on both root graph charts.}\phantomsection\label{iv:k101:part:EIR.4}

For the good root put \(u=z^l\). On the punctured parameter chart
the marked second point and the two Cartier coordinates on the source are
\[
 x(2G')=\frac \varsigma{4e^2}u^2,\quad
 w_{P,e}=X-\frac \varsigma{4e^2}u^2,\quad w_{O,e}=-X/Y,
\]
\begin{equation}
u_o=e^{-4/3}d\,u,\quad
 w_{P,o}=e^{-2/3}w_{P,e},\quad
 w_{O,o}=e^{1/3}w_{O,e}.
\label{iv:k101:eq:EIR.21}
\end{equation}
The original coefficient is \(s_o=\varsigma/(4d^2)\), so substitution
proves the first line-coordinate equality including the second section. In the \cref{night:P3K.96} exceptional corrections, a generator
\(w_P^r u^s\) consequently carries
\(e^{-(2r+4s)/3}d^s\), whereas \(w_O^r u^s\) carries
\(e^{(r-4s)/3}d^s\). These are the full monomial factors in
\(\beta^*N_2=\pi^*M_2+E_P-E_O\).

The old-root chart \eqref{iv:k101:eq:EIR.16} has the additional local O-arrow
\begin{equation}
\tau_e=\eta^{-l}\tau_o\quad(a=2),\qquad
 \tau_e=d^{1/m}\eta^{-(l+2)}\tau_o\quad(a=6).
\label{iv:k101:eq:EIR.22}
\end{equation}
Its graph at the source zero section is the graph of the ideal
\((\tau_o,\eta^{b_*})\), with the displayed unit in the reduced
row. For the reduced line the two original marked equations are
\(\tau_o\) and \(\tau_o-\tau_o(6G')\); their ratio is included on this graph. The joint intersections with \(\zeta=0\) and the complementary
\(\zeta=\infty\) chart use the Cartier generator ratios and their
reciprocals in \hyperref[iv:k101:part:ordinary-graph]{the complementary
source graph} and the ordinary-chain construction below.

\paragraph{Full cap endpoint, the suspension reindex, and its domain.}\phantomsection\label{iv:k101:part:EIR.5}\label{iv:k101:part:cap}

On the original root write \(\Gamma\) for the cap compensator
\(A^{-4}\mathfrak D^4\); its reduced compensator is the word
\(\Gamma B^{-n}\).  Let
\begin{equation}
A=R_\lambda^n\zeta_m^{\upsilon}\widetilde F^{\,n}\mathfrak D,
 \quad B=\lambda B_0,\quad
 \widetilde F^m=B_0,\quad A^m=B^n,
 \quad n=\pm1.
\label{iv:k101:eq:EIR.23}
\end{equation}
In the character notation of \cref{night:P3K.96}, write
\(\upsilon\in\mathbb Z/m\) for its integer \(d\).
The coefficient function \(d=1-3e^2\) keeps its source meaning.
The symbols here are the original \cref{night:P3K.96} source/Cartier lifts;
they are holomorphic over the original \(r=0\) disc. The base-
preserving word for the directed endpoint \eqref{iv:k101:eq:EIR.6} is
\begin{equation}
\Gamma=A^{-4}\mathfrak D^4
   =R_\lambda^{-4n}\zeta_m^{-4\upsilon}\widetilde F^{-4n}.
\label{iv:k101:eq:EIR.24}
\end{equation}
Its source translation is \(+4nR\). In the good row its source
lies in the identity neighbourhood. In the reduced row the
word that removes its order-three component is
\begin{equation}
\Gamma B^{-n}
       =A^{-(m+4)}\mathfrak D^4
       =R_\lambda^{-n(m+4)}\zeta_m^{-4\upsilon}
                                  \widetilde F^{-n(m+4)}.
\label{iv:k101:eq:EIR.25}
\end{equation}
Its source translation is \(+n(m+4)R\), the section in
\eqref{iv:k101:eq:EIR.13}. The factor \(B^{-n}\) is a suspension deck
map. Its integer is included on the annulus.

On the original root, divide the chosen word by its nonzero
central scalar, use the identity formal logarithm, and then add
back the chosen logarithm of that scalar. This gives
\(L_\Gamma\) or \(L_{\Gamma B^{-n}}\) there. The scalar includes the
entire \(R_\lambda\), finite character and the fixed branch of
the central norm root of four. None is replaced by one.
The resulting directed maps satisfy
\[
 \widehat J_u=\operatorname{Exp}_o(uL_\Gamma)J_u,
 \quad \widehat J_{u+1}=A^{-4}\widehat J_u\quad(a=2),
\]
\begin{equation}
\widehat J_u=\operatorname{Exp}_o(uL_{\Gamma B^{-n}})J_u,
 \quad \widehat J_{u+1}=A^{-(m+4)}\widehat J_u\quad(a=6).
\label{iv:k101:eq:EIR.26}
\end{equation}
They are closed on the corresponding cap quotients over the
punctured parameter annulus. Their inverse arrows are
\(\widehat J_u^{-1}=J_u^{-1}\operatorname{Exp}_o(-uL_\Gamma)\) in the good
row and \(J_u^{-1}\operatorname{Exp}_o(-uL_{\Gamma B^{-n}})\) in the reduced
row.  Composing in either order gives the identity on the stated cap
quotient and logarithmic sector. Transporting these logarithms to native coordinates
uses precisely the domain \eqref{iv:k101:eq:EIR.20}; the pole \eqref{iv:k101:eq:EIR.11} remains in
the naive joint coordinates.

\paragraph{The complete annular residual.}\phantomsection\label{iv:k101:part:EIR.6}

Let \(\ell_d=\log d/(2\pi i)\), with its extending chosen logarithm.
The ordinary angular coordinate has the exact change
\begin{equation}
s_o=s_e+3\ell_d-4u.
\label{iv:k101:eq:EIR.27}
\end{equation}
On each sector let \(a_\alpha=n f_\alpha+c_\lambda\delta\)
be the full logarithm of the base-preserving factor in \eqref{iv:k101:eq:EIR.23}.
All coefficients are transported by the point/Cartier map;
\eqref{iv:k101:eq:EIR.7} is included when a tensor frame is used. Let \(h_o,h_e\)
be the whole reference cochains in the transported native Lie frame, and
let \(I_e\) be the original-ordinary-to-native-ordinary source/line map,
the inverse of \eqref{iv:k101:eq:EIR.2} with its full point/Cartier arrow. Substituting \eqref{iv:k101:eq:EIR.27} in the exact sector maps
gives
\[
 \widehat J_u^{-1}\Phi_o=
 \operatorname{Exp}\bigl(3\ell_d a_\alpha
       +u\Pi_\Gamma+h_o-h_e\bigr)\Phi_e I_e\quad(a=2),
\]
\begin{equation}
\widehat J_u^{-1}\Phi_o=
 \operatorname{Exp}\bigl(3\ell_d a_\alpha
       +u(m a_\alpha+\Pi_{\Gamma B^{-n}})+h_o-h_e\bigr)
                       \Phi_e I_e\quad(a=6),
\label{iv:k101:eq:EIR.28}
\end{equation}
where the full extension-group period columns are
\begin{equation}
\Pi_\Gamma=-4a_\alpha-L_\Gamma,\qquad
 \Pi_{\Gamma B^{-n}}=-(m+4)a_\alpha-L_{\Gamma B^{-n}}.
\label{iv:k101:eq:EIR.29}
\end{equation}
In the reduced row \(m a_\alpha=n\operatorname{Log}B+\Lambda_A\),
where \(\Lambda_A\) retains the finite character and the complete
norm-period vector. Thus the extra parameter term includes the
\(un\operatorname{Log}B\); it has not been discarded as
an extending root logarithm. Changing a sector branch changes
the displayed period/cochain columns by the corresponding integral suspension and lattice maps.

These graph and sector maps carry the complete Cartier factor \eqref{iv:k101:eq:EIR.22}
and the scalar \(\lambda_e=e^4\lambda\).  On the ordinary overlap they
are composed with the complementary source map below.  The full cap
word and all sector integers remain in the closing square
\hyperref[iv:k101:part:outer]{of the compact family}.

\paragraph{The complementary graph chart is the fourth III root.}\phantomsection\label{iv:k101:part:EIR.7}\label{iv:k101:part:ordinary-graph}

The other base graph cover is
\begin{equation}
z=\xi^4,\qquad e=\xi^m\sigma,
 \qquad X=\xi^{2b_*}\bar X,\quad Y=\xi^{3b_*}\bar Y,
 \quad b_*=r_*+c.
\label{iv:k101:eq:EIR.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.32}
\endgroup
\end{equation}
Substitution into \eqref{iv:k101:eq:EIR.4}, with its full parameter functions,
gives the same equation for both progressions:
\begin{equation}
\bar Y^2=\bar X^3+\varphi(e)\xi^{2m}\bar X^2
                    +d(e)\bar X+\sigma^2,
 \qquad \bar G=(0,\sigma).
\label{iv:k101:eq:EIR.31}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.33}
\endgroup
\end{equation}
The identities \(m=3r_*-c\) and \(b_*=r_*+c\) make the
three displayed leading powers exactly equal. The complete
map to the original source is
\begin{equation}
x_o=\sigma^2d^{-2}\bar X,\qquad
 y_o=\sigma^3d^{-3}\bar Y,\qquad
 t_o=\sigma^4d^{-3},\qquad
 r=\xi^{2m}\sigma^2\varphi(e)d^{-2}.
\label{iv:k101:eq:EIR.32}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.34}
\endgroup
\end{equation}
This proves the claimed source interpretation by a substitution. At \(\xi=0\), it is the fourth good root of
the original type-III source at \(r=0,t=0\). The joint central
curve is
\begin{equation}
E_0:\ \bar Y^2=\bar X^3+\bar X,\qquad
 T=(0,0)=\bar G_0.
\label{iv:k101:eq:EIR.33}
\end{equation}
The curve at \(\sigma=0\) has equation
\(\bar Y^2=\bar X(\bar X^2-2\xi^{2m}\bar X+1)\).
Its discriminant is nonzero for \(\xi\) in a sufficiently
small disc. Thus the whole elliptic chart is smooth on a
smaller joint bidisc, including its marked zero section.

On the overlap with the original-root graph chart, choose the
displayed root of \(\sigma\) and use
\begin{equation}
\eta=\xi\sigma^{1/m},\qquad
 \zeta=\sigma^{-4/m},\qquad z_o=d^{3/m}\sigma^{-4/m}.
\label{iv:k101:eq:EIR.34}
\end{equation}
For the good row,
\((U,V)=(\sigma^{-2/3}\bar X,\sigma^{-1}\bar Y)\).
For the reduced row,
\begin{equation}
U=d^{2/m}\sigma^{-2(l+2)/m}\bar X,\qquad
 V=d^{3/m}\sigma^{-3(l+2)/m}\bar Y.
\label{iv:k101:eq:EIR.35}
\end{equation}
These equations are the full inverse overlap of
\eqref{iv:k101:eq:EIR.15}--\eqref{iv:k101:eq:EIR.16}, not an identification by fibre type.

The complete \(\mu_4\) action on this cover is
\begin{equation}
(\xi,\sigma,\bar X,\bar Y)\longmapsto
 (i\xi,i^{-m}\sigma,i^{-2b_*}\bar X,i^{-3b_*}\bar Y).
\label{iv:k101:eq:EIR.36}
\end{equation}
It preserves \((e,z,X,Y)\) and all original coordinates.
Its action on the fourth III root is
\(\mathfrak D_{\rm III}^{-m}\), where
\[
 \mathfrak D_{\rm III}:
 (\sigma,\bar X,\bar Y)\longmapsto(i\sigma,-\bar X,i\bar Y)
\]
is its root deck. The subgroup of order
\(\gcd(m,4)\) is the generic inertia along \(\xi=0\),
and is included in this atlas.

The original \(m\)-root deck has the following explicit lift:
\begin{equation}
\widetilde{\mathfrak D}:
 (\xi,\sigma,\bar X,\bar Y)\longmapsto
 (\zeta_{4m}\xi,-i\sigma,-\bar X,-i\bar Y).
\label{iv:k101:eq:EIR.37}
\end{equation}
It preserves \(e\), sends \(z\) to \(\zeta_mz\), and sends
the native \((X,Y)\) to their original root weights
\(\zeta_m^{-2k}X,\zeta_m^{-3k}Y\). Its \(m\)-th power
is precisely \eqref{iv:k101:eq:EIR.36}. Therefore both the graph cover and the
finite-cap root action are specified at this corner.

\paragraph{The base graph and the complementary smooth source chart.}\phantomsection\label{iv:k101:part:EI.6}

All windings in this construction refer to the positive local \(\epsilon\) loop.
The original source-base coordinate and the native infinity coordinate
obey the exact equation
\begin{equation}
t_{\rm orig}q_{\infty,\epsilon}=\epsilon^4d_0^{-3}.
\label{iv:k101:eq:EI.31}
\end{equation}
Choose the analytic fourth root of the unit \(d_0^{-3}\) with value one.
Then \(\widetilde\epsilon=\epsilon d_0^{-3/4}\) identifies this base
graph with \(t_{\rm orig}q_{\infty,\epsilon}=\widetilde\epsilon^4\).
Write \(\phi(\epsilon)=\epsilon(1-3\epsilon^2)^{-3/4}\), with
the chosen analytic fourth root.  Since \(\phi'(0)=1\), choose a small
disc on which \(\phi\) is injective and let \(\psi\) be its analytic
inverse on the image.  The inverse base arrow is
\[
 (t_o,q_{\infty,e},\widetilde\epsilon)
 \longmapsto(t_o,q_{\infty,e},\psi(\widetilde\epsilon)),
 \qquad \phi\circ\psi=\mathrm{id},\quad\psi\circ\phi=\mathrm{id},
\]
where the identities mean identity maps on their stated discs.
The factors \(d_0\) in the inverse are evaluated at
\(\epsilon=\psi(\widetilde\epsilon)\), so both directions preserve
the displayed base equation.
The original finite cap is the chart with
\(q_{\infty,\epsilon}=\widetilde\epsilon^4q_{\infty,\rm orig}\)
and bounded small \(q_{\infty,\rm orig}\). No enlargement of that cap
domain is part of this statement.

Use the complementary graph cover \eqref{iv:k101:eq:EIR.30}--\eqref{iv:k101:eq:EIR.32} with
\(b_*=l\) for \(m=3l\) and \(b_*=l+2\) for \(m=3l+2\).
In its full equation put \(a_2=\varphi (\epsilon)\xi^{2m}\) and \(d=d_0\).
The original and native source maps, together with both inverse overlap
directions, are \eqref{iv:k101:eq:EIR.32}--\eqref{iv:k101:eq:EIR.35}.
Substitution into the original cubic is literal. At \(\sigma=0\)
the curve is
\(\bar Y^2=\bar X^3-2\xi^{2m}\bar X^2+\bar X\), whose
discriminant is \(64(\xi^{4m}-1)\); it is a smooth compact elliptic
curve for the chosen small \(\xi\) disc. The point \(\bar G=(0,0)\)
is its nonzero two-torsion point. Moreover \(t_o=0\) on this
divisor. This is the ordinary original III source chart; the original
cap domain, with \(q_{\infty,\rm orig}\) small, is at large \(\sigma\)
in this cover and remains on its original \cref{night:P3K.96} chart.

\paragraph{Full selected Hom factor and the finite division cocycle.}\phantomsection\label{iv:k101:part:EIR.8}

In \eqref{iv:k101:eq:EIR.32} the selected factor is
\[
 t_o-t_{c,o}=\frac{\sigma^4}{d^3}H,\qquad
 H=1-\xi^{4m}(1-e^2).
\]
The original Miller functions have weight
\((\sigma/d)^{a-1}\). Their six-factor source/target
composition consequently gives the exact line arrow
\begin{equation}
B_{{\rm sel},o}=H\sigma^{-2}\bar B_{a,b}.
\label{iv:k101:eq:EIR.38}
\end{equation}
Here \(\bar B_{a,b}\) is the full point-line coefficient
on \eqref{iv:k101:eq:EIR.31}, formed by the same Miller source and
target factors. Its generic central orders can be evaluated
without replacing the point line by a tensor power. On a
curve \(y^2=x^3+a_2x^2+d x+\sigma^2\), the tangent at
\((0,\sigma)\) has slope \(d/(2\sigma)\), and its
second point has \(x=d^2/(4\sigma^2)-a_2\). Thus
\begin{equation}
\bar f_2/\sigma\longrightarrow 2\bar X/d,
 \qquad \bar f_3\longrightarrow\bar X,
 \qquad \bar f_6/\sigma\longrightarrow6\bar X^3/d.
\label{iv:k101:eq:EIR.39}
\end{equation}
The second limit is the product of the two full chord-over-vertical
functions; the third retains the tangent
at \(3G\), whose leading slope is \(d/(6\sigma)\).
The central translation by \(-G\) is
\[
 (\bar X,\bar Y)\longmapsto
 (d/\bar X,-d\bar Y/\bar X^2).
\]
Substitution into the \(M_6\) source/target ratio and
into all four \(M_2\) orbit factors yields
\begin{equation}
\bar B_{6,1}/\sigma^6\longrightarrow64/d^3,
 \qquad \bar B_{2,3}/\sigma^6\longrightarrow64/d^3.
\label{iv:k101:eq:EIR.40}
\end{equation}
In \eqref{iv:k101:eq:EIR.31}, \(d|_{\sigma=0}=1\), so the coefficient is
64. The complete Cartier/normal extension of \eqref{iv:k101:eq:EIR.38} is the
source/target generator map in \eqref{iv:k101:eq:EI.41a}--\eqref{iv:k101:eq:EI.41c}, with the finite action \eqref{iv:k101:eq:EIR.37}.
Its full factor is
\(H\sigma^4(\bar B_{a,b}/\sigma^6)\).

There is also a concrete finite division constraint.
The central source map of \eqref{iv:k101:eq:EIR.37} is
\(\mathfrak D_{\rm III}^{-1}\) on \eqref{iv:k101:eq:EIR.33}.
Its fixed points are exactly \(O,T\): a finite fixed
point has \(-\bar X=\bar X\) and \(-i\bar Y=\bar Y\),
hence \(\bar X=\bar Y=0\). For even \(m\), neither fixed
point has \(mR=bT=T\), because \(b=1\) or 3 is odd.
Thus an ordinary equivariant division section cannot
extend through this point. This calculation identifies
the nontrivial finite torsion cocycle that the root-groupoid continuation must carry; it does not
exclude a construction with that cocycle.

For the smallest reduced order \(m=2\), any central
half \(R_0\) of \(T\) satisfies
\begin{equation}
\mathfrak D_{\rm III}^{-2}R_0-R_0
                  =-2R_0=T.
\label{iv:k101:eq:EIR.41}
\end{equation}
For example, the four halves have \(x=1,-1\) and
the corresponding \(y=\pm\sqrt2,\pm i\sqrt2\).
On a local \(m=2\) division chart, let \(T(\xi,\sigma)\)
be the two-torsion section with central value
\(T\); it is the analytic cubic root near \(x=0\) with
\(y=0\). The curve coefficients are functions of
\(\xi^4,\sigma^2\) in this case. The unique local
division branch with value \(R_0\) then obeys
\begin{equation}
R(\xi,-\sigma)=-R(\xi,\sigma)+T(\xi,\sigma).
\label{iv:k101:eq:EIR.42}
\end{equation}
Both sides have double \(-G(\xi,\sigma)\), and they
have the same central value; the local inverse
of \([2]\) proves the equality. This torsion section
agrees with \(G\) only on the central fibre. Replacing
it by \(G\) off that fibre would discard a source translation and is not done here.

\paragraph{The cap domain and the ordinary quotient of the corner.}\phantomsection\label{iv:k101:part:EIR.9}

The source map \eqref{iv:k101:eq:EIR.32} locates the action required at each point:
\[
 |q_{\infty,o}|=|d|^3/|\sigma|^4.
\]
Hence an original finite-cap domain \(|q_{\infty,o}|<\delta\)
has exactly \(|\sigma|>|d|^{3/4}\delta^{-1/4}\).
It excludes \(\sigma=0\). The original \cref{night:P3K.96} cap continues on
that domain, carrying its full norm, character and reference
cochain. The finite-division obstruction in \hyperref[iv:k101:part:EIR.8]{the selected Hom calculation} concerns an attempted
extension of that cap action through the larger corner; it is not an
obstruction assigned to the ordinary-source piece required there.
The latter piece carries the suspension \(B\).

The subgroup generated by \(\widetilde{\mathfrak D}^{\,4}\)
in \eqref{iv:k101:eq:EIR.37} is \(\mu_m\). It acts by
\(\xi\mapsto\zeta_m\xi\) and fixes
\(\sigma,\bar X,\bar Y\). The original point-line
pullback is the identity under this subgroup, because the original
source point and its canonical Cartier section are both unchanged.
The full invariant coordinate map is therefore
\begin{equation}
\chi=\xi^m,\qquad
 e=\chi\sigma,\qquad q_{\infty,e}=\chi^4,
 \qquad x_e=\chi^{-2}\bar X,\quad
 y_e=\chi^{-3}\bar Y.
\label{iv:k101:eq:EIR.43}
\end{equation}
Its equation and remaining action are
\begin{equation}
\bar Y^2=\bar X^3+\varphi(e)\chi^2\bar X^2
                    +d(e)\bar X+\sigma^2,
 \quad \bar G=(0,\sigma),\qquad e=\chi\sigma.
\label{iv:k101:eq:EI.51}
\end{equation}
\begin{equation}
(\chi,\sigma,\bar X,\bar Y,v_M)\longmapsto
           (i\chi,-i\sigma,-\bar X,-i\bar Y,v_M).
\label{iv:k101:eq:EIR.44}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.52}
\endgroup
\end{equation}
This is a quotient: the invariant algebra is generated by
\(\xi^m,\sigma,\bar X,\bar Y\), with the displayed equation.
The original \(m\)-division section is not used on this ordinary
chart. Every \(m\)-cap character and its full annular cochain remain
on the overlap with its original cap domain.

The base relation and the full ordinary suspension become
\begin{equation}
\chi^4t_o=e^4/d^3,\qquad
 B=\lambda H\sigma^{-2}\bar B_{a,b},\qquad
 H=1-\chi^4(1-e^2).
\label{iv:k101:eq:EIR.45}
\end{equation}
Thus the selected zero is exactly \(H=0\); it is included along
with the power \(\sigma^4\) in \eqref{iv:k101:eq:EIR.40}. The source at the
joint origin is a smooth elliptic curve before the remaining
\(\mu_4\) quotient. The finite quotient maps below carry these normal/source line
arrows and the selected-node charts.  The cap remains on
\(|\sigma|>|d|^{3/4}\delta^{-1/4}\), with its full original root atlas.

\paragraph{The complete point-line, tensor and finite-deck arrows.}\phantomsection\label{iv:k101:part:EI.7}

In this source chart \(G=\bar G=(0,\sigma)\),
\(e=\epsilon=\chi\sigma\) and \(a_2=\varphi(e)\chi^2\), with
\(\chi=\xi^m\) on the graph cover.  The quotient fixes the marked
section and all the following functions.  Put
\[
 S=\frac{d^2}{4}-a_2\sigma^2
   =\frac{d^2}{4}-\varphi(e)\chi^2\sigma^2
   =\frac{(1-e^2)(1+3e^2)}4=\frac{\varsigma (\epsilon)}4.
\]
The second section has
\begin{equation}
\bar X(2G)=S/\sigma^2,\qquad
 \tau(2G)=\frac{2\sigma S}{dS+2\sigma^4},\qquad
 \tau=-\bar X/\bar Y.
\label{iv:k101:eq:EI.35}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.49}
\endgroup
\end{equation}
The denominator is a unit on the full small joint bidisc. The formal multiplication map carries this section to
\(aG=[a/2](2G)\), for \(a=2,6\).  For \(a=6\), the map
\([3]\) on this smooth elliptic family has derivative \(3\) in its
identity chart, so it carries the extending section to \(6G\)
on the same smaller joint base disc. In the O chart the canonical
point section has coefficient
\((\tau-\tau(aG))/\tau\), and away from those two divisors it
is the canonical meromorphic section. These are the full Cartier
transition maps. Their central transition is one, so they give a
central trivialization of \(M_a=\mathcal O(aG-O)\).

The entire tangent factor, with its horizontal divisor retained, is
\begin{equation}
\widehat f_{2}=\frac{\bar f_2}{\sigma}
  =\frac{\sigma\bar Y-\sigma^2-d\bar X/2}
             {\sigma^2\bar X-S}.
\label{iv:k101:eq:EI.36}
\end{equation}
The full third and sixth factors are the formulas \eqref{iv:k101:eq:EI.10}--\eqref{iv:k101:eq:EI.12} with
\((\epsilon,t,\varphi ,S_0)\) replaced by
\((\sigma,1,a_2,S)\). Thus, on the generic central curve,
\begin{equation}
\widehat f_2=2\bar X,\qquad
 \bar f_3=\bar X,\qquad
 \widehat f_6:=\bar f_6/\sigma=6\bar X^3.
\label{iv:k101:eq:EI.37}
\end{equation}
The formulas include the entire Cartier factors at \(O\) and \(G\), with their stated zero and pole divisors.

Let \(v_M\) be the coefficient in the canonical point section and
write \(V_{\rm tens,bar}=\bar f_a^{-1}v_M\). The vertically primitive
tensor coefficient and the original tensor coefficient are
\begin{equation}
W=\widehat f_a^{-1}v_M=\sigma V_{\rm tens,bar},\qquad
 f_{a,o}=\sigma^a d^{1-a}\widehat f_a,\qquad
 V_{{\rm tens},o}=\sigma^{-a}d^{a-1}W.
\label{iv:k101:eq:EI.38}
\end{equation}
This is an exact morphism with its full vertical divisor. The
Cartier isomorphism using \(\widehat f_a\) carries the central point
trivialization to the tensor power of the two-torsion line, whose
canonical divisor is \(aG-aO\). Its displayed central functions are
\(2\bar X\) and \(6\bar X^3\). Equation \eqref{iv:k101:eq:EI.38}, including its
\(\sigma\) power, is used on every overlap with the original atlas.

The graph deck and the lift of the native root deck are
\begin{equation}
\begin{aligned}
 g_4:(\xi,\sigma,\bar X,\bar Y)&\longmapsto
  (i\xi,i^{-m}\sigma,i^{2m}\bar X,i^{3m}\bar Y),\\
 \widetilde D:(\xi,\sigma,\bar X,\bar Y)&\longmapsto
  (\zeta_{4m}\xi,-i\sigma,-\bar X,-i\bar Y).
 \end{aligned}
\label{iv:k101:eq:EI.39}
\end{equation}
Here \(\widetilde D^m=g_4\), including all four coordinates.
Both arrows fix the original source functions \eqref{iv:k101:eq:EI.34}. They carry
the point section to itself, since \(\tau\) and \(\tau(aG)\) transform
by the same scalar. Their full line coefficients are
\begin{equation}
\begin{array}{c|ccc}
 &v_M&\widehat f_a&W\\ \hline
 g_4&v_M&i^{ma}\widehat f_a&i^{-ma}W\\
 \widetilde D&v_M&i^a\widehat f_a&i^{-a}W.
 \end{array}
\label{iv:k101:eq:EI.40}
\end{equation}
For either even exponent, the first tensor character is
\((-1)^m\), and the second is \(-1\). Multiplication by the
\(\sigma^{-a}d^{a-1}\) in \eqref{iv:k101:eq:EI.38} makes the original
tensor coefficient invariant. Thus the central point character one
and the primitive tensor character in \eqref{iv:k101:eq:EI.40} are related by the
written vertical Cartier map; neither has been silently replaced.

These are also the full local normal maps. In the \(O\) chart \(\tau\)
transforms by \(i^{-m}\) under \(g_4\), and by \(-i\) under
\(\widetilde D\); \(\sigma\) has the same respective multiplier.
The corresponding local source-volume character on
\((\tau,\xi,\sigma)\) is \(i^{1-2m}\) or
\(-\zeta_{4m}\). The point-line coefficient is unchanged, so
the same determinant character holds after adjoining that complex
line. In the \(G\) chart, \(\bar Y\) is a local source coordinate and gives
the identical characters. These complex-linear derivatives carry
the canonical complex spin-c structure; no choice of an unrecorded
square root or finite stabilizer lift is made.

The source translation by \(-G\) is the entire smooth-elliptic
translation in \eqref{iv:k101:eq:EI.33}, with the chord and O-coordinate formulas
\eqref{iv:k101:eq:EI.13}, \eqref{iv:k101:eq:EI.17}, and their inverses. At \(\sigma\) zero it is
\((\bar X,\bar Y)\mapsto(1/\bar X,-\bar Y/\bar X^2)\).
The full six-factor coefficient has vertical order six:
\begin{equation}
\bar B_{a,b}=\sigma^6\mathcal B_{a,b},\quad
 \mathcal B_{a,b}|_{\sigma=0}=64,
 \qquad B_{{\rm sel},o}=H\sigma^4\mathcal B_{a,b},
 \quad H=1-\xi^{4m}(1-\epsilon^2).
\label{iv:k101:eq:EI.41}
\end{equation}
For completeness, the extension in this formula is an extension of
the line map. The source translation and the two point-line
Cartier atlases extend on the smooth proper elliptic family \eqref{iv:k101:eq:EI.33}.
Consequently their Hom line extends. The displayed rational
six-factor section is a holomorphic isomorphism away from \(\sigma\)
zero, so its divisor in this Hom line is supported on that single
irreducible central divisor. Its generic order is exactly six by
\eqref{iv:k101:eq:EI.36}--\eqref{iv:k101:eq:EI.37} and the chronological factors; dividing by the displayed
\(\sigma\) power gives divisor zero. In local Cartier frames both that
section and its inverse therefore extend holomorphically, and their
product is one. This proves the unit map \(\mathcal B_{a,b}\) on
the whole compact central curve, including O and G. The central
value 64 on a dense chart is consequently its value everywhere.
Here is the horizontal cancellation in those Cartier frames.
On this smooth joint family the complete divisors are
\begin{equation}
\begin{aligned}
 \operatorname{div}(\bar f_2)&=2[G]-[2G]-[O]+[\sigma=0],\\
 \operatorname{div}(\bar f_6)&=6[G]-[6G]-5[O]+[\sigma=0].
 \end{aligned}
\label{iv:k101:eq:EI.41a}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.46}
\endgroup
\end{equation}
Pulling these divisors by the translations in the chronological
products gives
\begin{equation}
\operatorname{div}(\bar B_{a,b})
 =[aG]+[bG]-[(a+b)G]-[O]+6[\sigma=0].
\label{iv:k101:eq:EI.41b}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.47}
\endgroup
\end{equation}
For \((a,b)=(6,1)\) this is the divisor of
\(\bar f_2^6\bar f_6(Tp)/\bar f_6(p)\). For \((2,3)\) the complete product is
\[
 \bar f_2(p)\bar f_2(T_3p)
          \bar f_2(T_1p)^2\bar f_2(T_2p)^2,
 \qquad T_b=t_{-b\bar G}.
\]
Its exponents \(1,1,2,2\) give the same displayed divisor.
In the O chart put
\begin{equation}
r_p=r_a(p)=\frac{\tau(p)-\tau(a\bar G)}{\tau(p)},\qquad
 e_p=e_a(p)=\sigma_a/r_a(p).
\label{iv:k101:eq:EIR.48}
\end{equation}
On the canonical-section complement put \(r_p=1\).
The identity dictionaries \(r_a(p)=r_p\), \(e_a(p)=e_p\), with
the same identities as inverses, identify the two notations in every
source and target chart.  Their translates by \(T_b\) cover each
coalescing horizontal section; these are nonzero Cartier frames. In these frames the
whole coefficient, including both horizontal endpoint charts, is
\begin{equation}
\mathcal B_{a,b}(p)
   =\sigma^{-6}\bar B_{a,b}(p)\frac{r_{T_bp}}{r_p}
   =\sigma^{-6}\bar B_{a,b}(p)\frac{r_a(T_bp)}{r_a(p)},
 \qquad T_b=t_{-bG}.
\label{iv:k101:eq:EI.41c}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EIR.50}
\endgroup
\end{equation}
Equations \eqref{iv:k101:eq:EI.41a}--\eqref{iv:k101:eq:EI.41b} show its divisor is zero. This verifies the
extension at O, aG, bG and (a+b)G with the written local functions,
including their intersections at \(\sigma\) zero. The inverse coefficient
has the opposite zero divisor, giving the inverse extending map.
The factor \(H\sigma^4\), the original cap boundary domain and every
intermediate graph component are included in the period quotient
\hyperref[iv:k101:part:periods]{constructed below}.

\paragraph{Point-line extension and the ordinary chain.}\phantomsection\label{iv:k101:part:EIR.10}

Use the ordinary quotient \eqref{iv:k101:eq:EIR.43} on \(H\ne0\).
The source and target functions in \eqref{iv:k101:eq:EI.35} and \eqref{iv:k101:eq:EI.41a}--\eqref{iv:k101:eq:EI.41c} descend through
\(\chi=\xi^m\): the subgroup fixes \(\sigma,\bar X,\bar Y\),
the marked sections and their canonical point-line frames.
The horizontal divisor cancellation and its inverse are therefore
the same in the quotient charts.  In the genuine frame \eqref{iv:k101:eq:EIR.48} the
coefficient is \eqref{iv:k101:eq:EIR.50}, including every source and target factor.
It and its reciprocal extend across all coalescing sections by the
zero-divisor calculation on the smooth charts.  Its central value is
\(64\).  The remaining deck multiplies \(\tau\) and
\(\tau(a\bar G)\) by the same character, so it preserves both that
frame and the coefficient.

In the genuine point frame the suspension on the nonzero line is
\begin{equation}
(p,V)\longmapsto
 (T_bp,\lambda H\sigma^4\mathcal B_{a,b}(p)V).
\label{iv:k101:eq:EI.53}
\end{equation}
Its line-chain extension has the charts
\begin{equation}
X_jY_j=\sigma,\qquad V=\sigma^jX_j,\qquad j\in\mathbb Z.
\label{iv:k101:eq:EIR.51}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.54}
\endgroup
\end{equation}
Here \(V\) means the coefficient in the genuine point frame just
specified; the full changes of point frame remain in the
transition functions. On the overlap of consecutive charts,
\begin{equation}
X_{j+1}=Y_j^{-1},\qquad Y_{j+1}=\sigma Y_j.
\label{iv:k101:eq:EIR.52}
\end{equation}
On the overlap the inverse is
\(Y_j=X_{j+1}^{-1}\), \(X_j=\sigma X_{j+1}\).
The full suspension and remaining finite action are
\begin{equation}
\begin{aligned}
 B:\ (p,j,X_j,Y_j)&\longmapsto
 \left(T_bp,j+4,\lambda H\mathcal B_{a,b}(p)X_j,
       (\lambda H\mathcal B_{a,b}(p))^{-1}Y_j\right),\\
 \gamma:\ (\chi,\sigma,p,X_j,Y_j)&\longmapsto
 \left(i\chi,-i\sigma,\mathfrak D_{\rm III}^{-1}p,
                  i^jX_j,(-i)i^{-j}Y_j\right).
 \end{aligned}
\label{iv:k101:eq:EIR.53}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.55}\label{iv:k101:eq:EI.56}
\endgroup
\end{equation}
On \(\lambda H\ne0\) their inverse maps are
\[
\begin{aligned}
B^{-1}(p',j',X',Y')={}&
 \bigl(T_b^{-1}p',j'-4,
 [\lambda H\mathcal B_{a,b}(T_b^{-1}p')]^{-1}X',
 \lambda H\mathcal B_{a,b}(T_b^{-1}p')Y'\bigr),\\
\gamma^{-1}(\chi,\sigma,p,X_j,Y_j)={}&
 \bigl(-i\chi,i\sigma,\mathfrak D_{\rm III}p,
                 i^{-j}X_j,i^{j+1}Y_j\bigr).
\end{aligned}
\]
Here \(T_b^{-1}=t_{+b\bar G}\), with the positive chord inverse
on each source chart.  Composition in either order cancels the
coefficient at the same source point, including the index shifts.
They preserve the equation in \eqref{iv:k101:eq:EIR.51}. Their commutation is
literal: the source maps commute, the normalized Hom coefficient
is deck invariant, and \(i^{j+4}=i^j\). The action of \(B\) moves
the integer index by four even at the central nodes. Thus these
charts give the ordinary suspension quotient on the
\(H\)-unit patch.

On the overlap with the original finite cap, \(\sigma\) is
nonzero on \hyperref[iv:k101:part:EIR.9]{the cap domain}. Equations \eqref{iv:k101:eq:EIR.51}--\eqref{iv:k101:eq:EIR.52} are then just
the original point line with its displayed coordinate \(V\).
The cap comparison is exactly \eqref{iv:k101:eq:EIR.28}, including the signed
period columns, scalar powers, finite character and the
additional \(B^{-n}\) reindex in the reduced row. No extra
choice of annular integer is inserted by \eqref{iv:k101:eq:EIR.51}.

The locus \(H=0\) is excluded from the inversion of the coefficient
in \eqref{iv:k101:eq:EIR.53}. It retains the selected-node periodic fan.
These formulas give the ordinary \(H\)-unit attachment and its
overlap with the original cap.  The selected divisor \(H=0\) uses the
periodic selected charts below, with the same line and height maps.

\paragraph{The ordinary finite quotient and its H-unit line chain.}\phantomsection\label{iv:k101:part:EI.9}

The native notation \(\Xi\) and the quotient notation \(\chi\)
name the same invariant coordinate: \(\Xi=\chi=\xi^m\).  Thus \eqref{iv:k101:eq:EI.51} and \eqref{iv:k101:eq:EIR.43} give the
same source equation and native source map, and \eqref{iv:k101:eq:EIR.44} gives its
complete remaining fourth-root action, including the point coefficient.
The ordinary suspension and every line-chain map, with both inverses,
are \eqref{iv:k101:eq:EI.53} and \eqref{iv:k101:eq:EIR.51}--\eqref{iv:k101:eq:EIR.53}.  A change of genuine frame
\(e_p'=u(p)e_p\) carries its coefficient by
\[
 (X_j,Y_j)\longmapsto(u^{-1}X_j,uY_j),\qquad
 (X_j',Y_j')\longmapsto(uX_j',u^{-1}Y_j').
\]
For \(e'_p=u(p)e_p\), the coefficient arrow \(c:p\to T_bp\) becomes
\[
 c'=u(p)u(T_bp)^{-1}c,\qquad
 c=u(T_bp)u(p)^{-1}c'.
\]
Substituting these two formulas in the source and target frame maps
proves their commutation with the full suspension.  This gives the
global point line and its inverse line on every chart.

The cover chain is smooth: the source is a smooth family over
the two base coordinates, and the equation in \eqref{iv:k101:eq:EI.54} has
nonzero \(\sigma\) derivative at its nodes. At \(\sigma\) zero B shifts
the chain index by four. On a compact source patch its Hom
norm is bounded; for small nonzero \(\sigma\) the line norm
is contracted by at most \(K|\lambda||\sigma|^4\), for a fixed
positive bound \(K\) on those source patches.
Thus finite consecutive chain regions and their B
identifications give a proper local quotient, with compact
central fibre. The subsequent finite fourth-root quotient is included with its stabilizers; smoothness of that
coarse quotient is resolved by the invariant-coordinate maps below.
The original \(m\)-cap attaches on its large-\(\sigma\) domain.  The
selected divisor \(H=0\) uses the full six- and nine-factor charts,
with their common refinement and the same Hom coefficient.

\paragraph{The compact O and T section graphs and their cyclic reset.}\phantomsection\label{iv:k101:part:EI.10}\label{iv:k101:part:source-graph}

The map from \eqref{iv:k101:eq:EI.51} to the original resolved source has two section
graphs on \(\sigma\) zero. They are required before using the original
point-line frames on that resolution. At O put
\(\eta=-\bar X/\bar Y\), \(U=\eta^2\bar X\). The unit U is
specified by the exact equation
\begin{equation}
1=U+a_2\eta^2+d\eta^4/U+\sigma^2\eta^6/U^2,
 \qquad U(0)=1.
\label{iv:k101:eq:EI.57}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:SIT.18}
\endgroup
\end{equation}
Blow up \((\eta,\sigma)\). In \(\eta=\sigma p\), the original
O coordinate is \(\tau_o=dp\). In \(\sigma=\eta v\) the whole
original source and its resolved coordinates are
\begin{equation}
x_o=v^2U/d^2,\quad y_o=-v^3U/d^3,\quad
 t_o=\eta^4v^4/d^3,\qquad
 u_o=\eta^4v^2/(dU),\quad v_o=-v/d.
\label{iv:k101:eq:EI.58}
\end{equation}
All these expressions are regular. In the first chart the two
projective source coordinates are also regular, with \(\tau_o=dp\)
at p zero; the inverse source chart uses \(v=p^{-1}\).
Thus both halves of the section graph carry the full projective
source map.

Let \(c_a=\tau(aG)/\sigma\), the analytic unit defined by the
formal multiplication in \eqref{iv:k101:eq:EI.35}; \(c_a(0)=a\). The whole
point-section coefficient on this graph is
\begin{equation}
\frac{\eta-\tau(aG)}{\eta}
       =\frac{p-c_a}{p}=1-c_av.
\label{iv:k101:eq:EI.59}
\end{equation}
The two total transforms have the same exceptional multiplicity,
which cancels in their difference. Thus the pullback of the point-line atlas is precisely the strict point divisor aG minus O.
No vertical point-line correction has been inserted. The finite deck
fixes p and v, sends \((\Xi,\sigma)\) to
\((i\Xi,-i\sigma)\), and preserves \(c_a\) and \eqref{iv:k101:eq:EI.59}.

At T, the unit \(D_T=d+a_2\bar X+\bar X^2\) gives
\(\bar X D_T=\bar Y^2-\sigma^2\). Consequently the pullback
of the original source blowup ideal, after its common scalar factor,
is exactly
\begin{equation}
(\bar X,\sigma\bar Y,\sigma^2)
       =(\bar Y^2,\sigma\bar Y,\sigma^2)
       =(\bar Y,\sigma)^2.
\label{iv:k101:eq:EI.60}
\end{equation}
The quadratic Veronese therefore gives the graph blowup
\((\bar Y,\sigma)\). In its first chart
\(\bar Y=\sigma z\), \(\bar X=\sigma^2 A\), the equation and
the original exceptional conic map are
\begin{equation}
z^2=\sigma^4A^3+a_2\sigma^2A^2+dA+1,
 \qquad (x_o/t_o,y_o/t_o)=(dA,z).
\label{iv:k101:eq:EI.61}
\end{equation}
In the other chart \(\sigma=\bar Yv\), put
\(\bar X=\bar Y^2C\), where
\(1=\bar Y^4C^3+a_2\bar Y^2C^2+dC+v^2\).
Then \((u_o,v_o)=(v^2/(dC),v/(dC))\) wherever C is a unit;
the first chart covers its two marked zeros. The point line
has its canonical nonzero frame here because aG and O lie in the
other section chart. The finite deck fixes z or v and again acts
on the two transverse variables by \((i,-i)\).

The source translation permutes these two graph centres and hence
lifts to their blowups. This lift is also explicit. The chord
\(k=-1/\eta+\sigma\eta^2/U\) gives, on \(\eta=\sigma p\),
\begin{equation}
\frac{\bar X'}{\sigma^2}
  =\frac{dp^2-2p}{U}+\frac{2\sigma^4p^4}{U^2},\qquad
 \frac{\bar Y'}{\sigma}
  =1+\frac{\bar X'}{\sigma^2p}
       -\frac{\sigma^2p^2\bar X'}{U}.
\label{iv:k101:eq:EI.62}
\end{equation}
At \(\sigma\) zero these are \(A=p^2-2p\), \(z=p-1\).
The inverse source chart gives p equal to z minus one for the next
forward translation. Thus for the odd b, including every
intermediate primitive translation,
\begin{equation}
O:p\longmapsto T:z=p-b,\qquad
 T:z\longmapsto O:p=z-b,
 \qquad B^2:p\longmapsto p-2b.
\label{iv:k101:eq:EI.63}
\end{equation}
The central coefficient of the Hom unit is 64 in the pulled-back
nonzero point frames. In the canonical meromorphic coefficients,
\eqref{iv:k101:eq:EI.41c} and \eqref{iv:k101:eq:EI.59} give the two rational functions
\begin{equation}
64\frac{p-a}{p}\quad\hbox{on O},\qquad
 64\frac{z-b}{z-b-a}\quad\hbox{on T}.
\label{iv:k101:eq:EI.64}
\end{equation}
This retains all four horizontal point divisors. The original
coefficient still includes \(\lambda H\sigma^4\).

Finally, the other blowup chart has \(\sigma=\eta v\) at O
and \(\sigma=\bar Yv\) at T. Pulling back the line chain \eqref{iv:k101:eq:EI.54}
therefore gives the associated node \(X_jY_j=\eta v\), or
\(X_jY_j=\bar Yv\). The smoothness argument for \hyperref[iv:k101:part:EI.9]{the ordinary line chain before the section blowup}
does not erase these nodes. Their source-reset arrow,
finite characters, line map and relative resolution remain part
of the ordinary-to-selected attachment.

\paragraph{Finite-native chain overlap and the full original-cap groupoid square.}\phantomsection\label{iv:k101:part:EIR.11}

On the \(\chi\)-unit overlap the complete ordinary source map is
\begin{equation}
(x_e,y_e,t_e)=(\chi^{-2}\bar X,\chi^{-3}\bar Y,\chi^{-4}),
 \qquad e=\chi\sigma,\qquad q_e=\chi^{-4}H.
\label{iv:k101:eq:EIR.54}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.74}
\endgroup
\end{equation}
The canonical point section is carried. The Miller functions
and the complete six-factor Hom coefficient obey
\[
 f_{a,e}=\chi^{1-a}\bar f_a,\qquad
 B_{a,b,e}=\chi^{-6}\bar B_{a,b}.
\]
Consequently the exact selected Hom arrow is
\begin{equation}
\widehat B_e
   =e^{-6}(q_e/t_e^3)B_{a,b,e}
   =\chi^{-4}H\,\sigma^{-6}\bar B_{a,b},
 \qquad
 \lambda e^4\widehat B_e
   =\lambda\sigma^4H\,\sigma^{-6}\bar B_{a,b}.
\label{iv:k101:eq:EIR.55}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.75}
\endgroup
\end{equation}
All equations are identities of the source and target line
frames. The nonzero point frames also agree:
\(\tau_e=\chi\bar\tau\) and
\(\tau_e(aG)=\chi\bar\tau(aG)\), so their Cartier ratios agree
identically. For native line charts
\[
 A_jB_j=e,\qquad V=e^jA_j,
\]
the ordinary overlap is therefore
\begin{equation}
\begin{gathered}
 A_jB_j=e,\qquad X_jY_j=\sigma,\qquad e=\chi\sigma,\\
 X_j=\chi^jA_j,\qquad Y_j=\chi^{-j-1}B_j,\qquad
 V=e^jA_j=\sigma^jX_j,\\
 A_j=\chi^{-j}X_j,\qquad B_j=\chi^{j+1}Y_j.
\end{gathered}
\label{iv:k101:eq:EIR.56}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.76}\label{iv:k101:eq:OT.6}\label{iv:k101:eq:IA.13}
\endgroup
\end{equation}
It preserves both \(X_jY_j=\sigma\) and the physical coefficient
\(V\). It gives exactly the finite phases in \eqref{iv:k101:eq:EIR.53}. The
finite-native \(I_2\) source resolution and its full translation
maps in \eqref{iv:k101:eq:EI.15}--\eqref{iv:k101:eq:EI.17} are carried on this overlap; no extra line
integer is inserted.

Here is the complete original-cap square on its large-\(\sigma\)
overlap. Write
\begin{equation}
v_\sigma=\frac{\log\sigma}{2\pi i},\qquad
 s_o=\frac{\log q_{\infty,o}}{2\pi i}
     =3\ell_d-4v_\sigma.
\label{iv:k101:eq:EIR.57}
\end{equation}
The graph generator \(\gamma\) carries
\((\chi,\sigma)\) to \((i\chi,-i\sigma)\), with \(e\) fixed.
On these logarithmic sectors it sends
\(v_\sigma\) to \(v_\sigma-\tfrac14\), hence \(s_o\) to
\(s_o+1\). The original ordinary source point and its canonical
point-line coefficient are unchanged by this graph map.

Keep exactly the cochains \eqref{iv:k96:eq:EX.17}--\eqref{iv:k96:eq:EX.19} of \cref{night:P3K.96} on that original cap.
In the original root Lie frame they are
\begin{equation}
\begin{aligned}
 \Phi_\alpha&=
 \operatorname{Exp}\bigl(ns_\alpha f_\alpha
              +s_\alpha c_\lambda\delta+h_\alpha\bigr)I_{z_\alpha},\\
 f_\beta&=D_*^{\,k}f_\alpha+\Pi_{\alpha\beta},\\
 h_\beta-D_*^{\,k}h_\alpha
   &=-ns_\alpha\Pi_{\alpha\beta}
          +j_{\alpha\beta}\operatorname{Log}_\beta B
          +\Lambda_{\alpha\beta},\qquad
 s_\beta=s_\alpha+k.
 \end{aligned}
\label{iv:k101:eq:EIR.58}
\end{equation}
The functions, finite characters and all integers in this display
are the prescribed transported reference data; \(n=\pm1\) is included. The squares are
\begin{equation}
\Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \Phi_\alpha B=B\Phi_\alpha,\qquad A^m=B^n.
\label{iv:k101:eq:EIR.59}
\end{equation}
Thus the root representative of the quarter-turn graph action is
\(AB^{j_\gamma}\), with its reference integer, and the
four-step representative is
\begin{equation}
A^4 B^{\,J_\gamma},\qquad
 J_\gamma=\sum_{\text{four traversed sectors}}j_{\alpha\beta}.
\label{iv:k101:eq:EIR.60}
\end{equation}
Every term in this sum comes from the displayed sector continuation.
The full \(D\)-transport of \(\Pi,\Lambda\) remains in \eqref{iv:k101:eq:EIR.58}.
On the cap quotient the \(A,B\) deck words are identified, so
this is precisely the finite fourth-root graph action there.
On the root groupoid the words \eqref{iv:k101:eq:EIR.59}--\eqref{iv:k101:eq:EIR.60} remain literal;
neither \(j_\gamma=0\) nor \(J_\gamma=0\) is asserted.
Combining this square with \eqref{iv:k101:eq:EIR.28} retains the earlier reduced
row \(B^{-n}\) reindex and its full parameter-period column.

The \cref{night:P3K.96} source/root and Hom maps extend over the original
parameter disc \(r=e^2(3e^2-2)/d^2\) on this original cap domain.
The moving selected height is a unit on its fixed infinity
annulus; its entire value is included in \(B_{\rm sel}\) and
in \eqref{iv:k101:eq:EIR.58}. Consequently these formulas glue that unchanged
cap to the ordinary graph on the displayed overlap. They
require no division section on the ordinary chart at
\(\sigma=0\). The selected toric/source graph assembly still
retains its own finite strata and all boundary components.

The complete root graph, both finite-native coordinate dictionaries,
the finite inertia and its directed deck inverse are \eqref{iv:k101:eq:EIR.14}--\eqref{iv:k101:eq:EIR.22},
with the additional finite-native inverse printed in the root source
paragraph.  The transported original root disc remains precisely
\(|z|<\delta|e|^{4/m}|d|^{-3/m}\).  This is the domain used in the
cap maps above.

\paragraph{The outer family, source height and scalar word.}\phantomsection\label{iv:k101:part:OT.1}

The original/native source and selected-height maps are \eqref{iv:k101:eq:EI.1}--\eqref{iv:k101:eq:EI.3},
with their printed inverse.  They carry the full positive \(\epsilon\) loop;
the parameter map has degree two.  The complete ordinary coefficient
square on the complementary graph is as follows.

On the complementary graph use
\begin{equation}
\epsilon=\chi\sigma,\quad
(x_e,y_e,t_e)=(\chi^{-2}\bar X,\chi^{-3}\bar Y,\chi^{-4}),
\quad H=1-\chi^4(1-\epsilon^2).
\label{iv:k101:eq:OT.3}
\end{equation}
The original source map is
\((x_o,y_o,t_o)=(\sigma^2d^{-2}\bar X,
\sigma^3d^{-3}\bar Y,\sigma^4d^{-3})\).
The normalized Miller functions and point sections give
\begin{equation}
f_{a,e}=\chi^{1-a}\bar f_a,\quad
B_{a,b,e}=\chi^{-6}\bar B_{a,b},\quad
\widehat B_e^{\rm raw}=\chi^{-4}H\,\sigma^{-6}\bar B_{a,b}.
\label{iv:k101:eq:OT.4}
\end{equation}
Consequently the full Hom coefficients satisfy the equality
\begin{equation}
\lambda\epsilon^4\widehat B_e^{\rm raw}
 =\lambda\sigma^4H\mathcal B_{a,b}^{\rm raw},\qquad
\mathcal B_{a,b}^{\rm raw}=\sigma^{-6}\bar B_{a,b}.
\label{iv:k101:eq:OT.5}
\end{equation}
Here the superscript raw specifies the canonical meromorphic point
sections. In the genuine nonzero Cartier frame put
\begin{equation}
r_p=\frac{\tau-\tau(aG)}{\tau},\quad
e_p=\sigma_a/r_p,\qquad
\mathcal B_{a,b}^{\rm pt}(p)
  =\mathcal B_{a,b}^{\rm raw}(p)\frac{r_{T_bp}}{r_p}.
\label{iv:k101:eq:OT.5a}
\end{equation}
On the canonical-section complement the same formula uses \(r_p=1\),
with the stated Cartier transition on the overlap. The genuine
coefficient of \(\widehat B_e\) is obtained by the identical
source/target frame ratio. Thus \eqref{iv:k101:eq:OT.5} holds also with both
coefficients replaced by their genuine-point versions. The O
parameters and marked-point parameters both multiply by \(\chi\),
so the two displayed r ratios are identical under \eqref{iv:k101:eq:OT.3}.
\eqref{iv:k101:eq:EI.41a}--\eqref{iv:k101:eq:EI.41c} proves that \(\mathcal B^{\rm pt}\) and its inverse
extend through both horizontal endpoints. Its central value is
64 in these genuine frames. On the original meromorphic graph
charts the corresponding raw central expressions remain
\(64(p-a)/p\) on O and \(64(z-b)/(z-b-a)\) on T, as in \eqref{iv:k101:eq:EI.64}.
This retains the full line-module map and all its derivatives.
Thus the native scalar
\(\epsilon^4\lambda\) in \eqref{iv:k101:eq:OT.5} belongs to the coordinate expression
of this fixed-original-scalar family. It is included on the outer
circle and through the cap map below.

For native and complementary chain charts the entire overlap is
\eqref{iv:k101:eq:EIR.56}.
Every exponent is an integer. The graph quarter-turn has
\((\chi,\sigma)\mapsto(i\chi,-i\sigma)\); \eqref{iv:k101:eq:OT.6} gives its
phases \((i^j,(-i)i^{-j})\). The full ordinary suspension
has the source translation \(T_b\), index change \(j\mapsto j+4\)
and normal factors
\((\lambda H\mathcal B^{\rm pt},(\lambda H\mathcal B^{\rm pt})^{-1})\).
These maps commute, since the source and line maps commute and
\(i^{j+4}=i^j\). They are the boundary maps of this particular
original family.

\paragraph{The complete native \(I_2\) source graph and its ordinary overlap.}\phantomsection\label{iv:k101:part:IA.4}

This supplies the source graph at the finite native \(I_2\) fibre,
including the point where the native affine coordinates x and y
vanish. Use \(d=1-3\epsilon^2\), the source function \(\varphi\),
and the entire native coordinate \(t\). In \eqref{iv:k101:eq:EI.15} put
\(a=x/t\), \(b_0=y/t\). The smooth resolution equation is
\begin{equation}
b_0^2=t a^3+\varphi a^2+da+\epsilon^2,
 \qquad a(d+\varphi a+t a^2)=b_0^2-\epsilon^2.
\label{iv:k101:eq:IA.3}
\end{equation}
The displayed denominator is a unit near the full central T
section, including t zero. The original source morphism has
\(x_o=\epsilon^2d^{-2}ta\),
\(y_o=\epsilon^3d^{-3}tb_0\),
\(t_o=\epsilon^4d^{-3}t\). After the common factor, the
pullback of its resolved-source ideal is
\begin{equation}
(a,\epsilon b_0,\epsilon^2)=(b_0,\epsilon)^2.
\label{iv:k101:eq:IA.4}
\end{equation}
Indeed \eqref{iv:k101:eq:IA.3} expresses a through \(b_0^2-\epsilon^2\)
with its nonzero denominator, and conversely expresses
\(b_0^2\) through a and \(\epsilon^2\). The Rees graph is
therefore the quadratic Veronese of the blowup
\(\operatorname{Bl}_{(b_0,\epsilon)}\), with both charts
retained.

In the first chart write \(b_0=\epsilon z\),
\(a=\epsilon^2 C\). Its equation and its original
resolved coordinates are
\begin{equation}
z^2=t\epsilon^4C^3+\varphi \epsilon^2C^2+dC+1,
 \qquad (x_o/t_o,y_o/t_o)=(dC,z).
\label{iv:k101:eq:IA.5}
\end{equation}
In the second chart \(\epsilon=b_0v\), \(a=b_0^2C\),
\begin{equation}
1=t b_0^4C^3+\varphi b_0^2C^2+dC+v^2,
 \qquad(t_o/x_o,y_o/x_o)
       =(v^2/(dC),v/(dC)).
\label{iv:k101:eq:IA.6}
\end{equation}
The second formula is used where C is nonzero; the first
chart supplies its projective complement. These maps preserve
the full original equation and all parameters, and agree on
the displayed blowup overlap. They extend through t zero.

At O use \(\eta=-x/y\), \(U=\eta^2x\). The full equation is
\begin{equation}
1=U+\varphi \eta^2+dt\eta^4/U
                    +\epsilon^2t^2\eta^6/U^2.
\label{iv:k101:eq:IA.7}
\end{equation}
The graph is \(\operatorname{Bl}_{(\eta,\epsilon)}\).
On its corner \(\epsilon=\eta v\), the original
coordinates are
\begin{equation}
x_o=v^2U/d^2,\quad y_o=-v^3U/d^3,\quad
 t_o=\eta^4v^4t/d^3,
 \quad (t_o/x_o,y_o/x_o)
       =(\eta^4v^2t/(dU),-v/d).
\label{iv:k101:eq:IA.8}
\end{equation}
On the other chart \(\eta=\epsilon p\), the original
O parameter is \(\tau_o=dp\). This includes the full
projective exceptional curve and the marked even
multiple \(aG\).

The complete source-period arrow also crosses these graphs.
For the \(-G\) chord on \eqref{iv:k101:eq:IA.7} set
\begin{equation}
\begin{aligned}
 k&=-\eta^{-1}+\eta^3vt/U,\\
 C_1&=(d-2v)/U+2\eta^4v^2t/U^2,\\
 c_1&=v+C_1-\eta^4vtC_1/U.
 \end{aligned}
\label{iv:k101:eq:IA.9}
\end{equation}
The target \(I_2\) coordinates are
\(a'=\eta^2C_1\), \(b_0'=\eta c_1\), hence its graph
map is \((\eta,v)\mapsto(\eta c_1,v/c_1)\).
On the central corner \(c_1=1-v\). In the other graph chart
this is the additive arrow \(z=p-1\).
The inverse-form chart through the complete T graph is equally
explicit. Put
\[
 D=d+\varphi a+t a^2,\quad
 k^{-1}=\kappa=(b_0-\epsilon)/D,\quad
 W=1-\kappa^2(\varphi +ta).
\]
Then the target O parameter is
\begin{equation}
\eta'=\frac{\kappa W}{W-\epsilon t\kappa^3}.
\label{iv:k101:eq:IA.10}
\end{equation}
On \eqref{iv:k101:eq:IA.5}, \(\eta'/\epsilon\) extends and has central
value \(z-1\). The displayed denominators are units on
the stated coordinate neighbourhoods. Three chronological
copies give the full \(-3G\) arrow; their complete units
are composed in order. Thus both odd translations have
central p to p minus b and z to z minus b, with their
entire source maps retained.

The overlap with the complementary graph is especially
simple and fixes its chart labels. On \(\chi\ne0\),
\[
 x_e=\chi^{-2}\bar X,\quad y_e=\chi^{-3}\bar Y,
 \quad t_e=\chi^{-4},\quad\epsilon=\chi\sigma.
\]
Consequently
\begin{equation}
\eta_e=\chi\bar\eta,\qquad
 (b_0)_e=y_e/t_e=\chi\bar Y.
\label{iv:k101:eq:IA.11}
\end{equation}
Both native blowup ideals are the corresponding
complementary ideal multiplied by the same nonzero unit
\(\chi\). Their projective ratios, the two complete
source graph charts, and the original resolution maps
therefore agree. This reaches the whole native
\(I_2\) patch.

The canonical point section is carried by the same map.
The O Cartier ratio satisfies
\begin{equation}
\frac{\tau_e-\tau_e(aG)}{\tau_e}
  =\frac{\bar\tau-\bar\tau(aG)}{\bar\tau}.
\label{iv:k101:eq:IA.12}
\end{equation}
Away from its two point divisors the canonical section
is the shared frame. The full normalized point Hom
coefficient is
\(\epsilon^{-6}(q_e/t^3)B_{a,b,e}\), together with
the target/source ratio of these point frames.
For \(\epsilon\ne0\) it is the original ordinary
invertible Hom map off the selected fibre. Its only
possible new divisor is \(\epsilon=0\), where the full
Miller computation \eqref{iv:k101:eq:EI.18} gives \(64q_e\). Thus it has
zero divisor on the smooth native resolved source over
the H-unit domain. The meromorphic coefficient and its
reciprocal extend in each nonzero line frame, including
the \(I_2\) fibre; this follows by the local divisor criterion
in those smooth charts. Pullback carries the same unit
through the two source blowups. This argument retains
the complete Miller function and source/target
line maps.

Finally the native chain \(A_kB_k=\epsilon\),
\(V=\epsilon^kA_k\) has the exact overlap
\eqref{iv:k101:eq:EIR.56}.
On either graph its factorization pulls back the same
two divisors under \eqref{iv:k101:eq:IA.11}. Every integer power and the
finite fourth-root phases are included. The ordered
factor interface at the full corner is handled by the
common refinement described next, rather than by
identifying the two factor orders.

The coordinate substitutions above verify the complete source equations in both directions.  Their full line and finite-character maps are used in the compact gluing below.

\paragraph{The selected normalization graph in the original III resolution.}\phantomsection\label{iv:k101:part:EI.8}

Put \(\nu=\epsilon^2/d_0\), choose the analytic square root of
\(d_0\) with value one, and set \(\rho=\epsilon/\sqrt{d_0}\).
Thus \(\rho^2=\nu\), while
\begin{equation}
r=-2\nu-3\nu^2,\qquad t_{c,o}=\nu^2(1+2\nu).
\label{iv:k101:eq:EI.42}
\end{equation}
The original source resolution is the blowup of
\((x_o,y_o,t_o)\). Its chart \(t_o=x_ou,\ y_o=x_ov\) has
\(x_o=v^2-r-u-u^2\); the other chart has
\(x_o=t_o a_s,\ y_o=t_o b_s\) and
\(b_s^2=t_o a_s^3+r a_s^2+a_s+1\).
Their displayed coordinate changes are the source blowup maps.
The exceptional conic is smooth, since \(1-4r\) is a unit.

Use the original selected-normalization coordinate
\(S=(\epsilon/d_0)s\). Its exact map is
\begin{equation}
x_o=S^2-\nu^2,\quad
 y_o=S\{S^2-\nu(1+3\nu)\},\quad
 t_o=\nu^2(1+2\nu).
\label{iv:k101:eq:EI.43}
\end{equation}
The pullback of the source blowup ideal is exactly
\begin{equation}
(x_o,y_o,t_o)=(S^2,S\nu,\nu^2)=(S,\nu)^2.
\label{iv:k101:eq:EI.44}
\end{equation}
Indeed the last generator first supplies \(\nu^2\), the first
then supplies \(S^2\), and
\(y_o-S(S^2)+3S\nu^2=-S\nu\). Conversely all three
displayed source functions lie in the right-hand ideal. Taking
the second Veronese subalgebra of the Rees algebra gives the
Proj isomorphism
\(\operatorname{Bl}_{(S,\nu)^2}\cong\operatorname{Bl}_{(S,\nu)}\).
This proves the graph identification with the full source blowup,
including its y coordinate.

In the chart containing the two moving node branches put
\begin{equation}
h=-\nu/S,\qquad k=-S,
 \qquad hk=\rho^2.
\label{iv:k101:eq:EI.45}
\end{equation}
Write \(u=\nu+U\). The graph-to-source map is
\begin{equation}
L=\frac{(1+3hk)h-k}{1-h^2},\qquad
 U=hL,\quad v=L,
\label{iv:k101:eq:EI.46}
\end{equation}
and the source height is identically
\begin{equation}
q_o=(\nu+U)v^2-U^2(1+3\nu+U).
\label{iv:k101:eq:EI.47}
\end{equation}
Substitution of \eqref{iv:k101:eq:EI.46} makes this height zero. This keeps the
\(A_1\) graph \(hk=\rho^2\) itself. Its double branches satisfy
\(k=h/(1-3h^2)\), with the two lifts of \(\rho\) retained;
they map to \(U=v=0\). On the central axes, the h axis maps
to the exceptional source component, while the k axis maps to
the other III component. These claims are the displayed
polynomial/rational maps.

The other graph chart is \(S=\nu z\), with
\begin{equation}
a_s=\frac{d_0(z^2-1)}{1-\epsilon^2},\qquad
 b_s=\frac{z(\epsilon^2z^2-1)}{1-\epsilon^2}.
\label{iv:k101:eq:EI.48}
\end{equation}
At \(\epsilon\) zero it maps the entire exceptional conic by
\((a_s,b_s)=(z^2-1,-z)\), including the marked G point
\(z=-1\). On the overlap \(h=-1/z\) and \(k=-\nu z\),
so \eqref{iv:k101:eq:EI.46} and \eqref{iv:k101:eq:EI.48} are the same source map.

Two ordinary blowups resolve the graph: first use
\(S=\rho z_1\), and then blow up \((z_1,\rho)\).
The charts \(z_1=\rho z\) and \(\rho=z_1\zeta\)
give \(S=\rho^2z\) and
\begin{equation}
(h,k,\rho)=(-\zeta,-z_1^2\zeta,z_1\zeta).
\label{iv:k101:eq:EI.49}
\end{equation}
The first exceptional curve has self-intersection minus two
after the second blowup, and \eqref{iv:k101:eq:EI.49} contracts it, \(\zeta=0\),
to the graph point \(h=k=\rho=0\). The second exceptional
curve has self-intersection minus one and maps to the h-axis
component. This retains the contracted curve in the
source projection; no smooth embedded fixed trace is inferred
from the resolution alone.

The point and tensor lines on this graph also have an exact
description. For the stated integer \(a=2,6\), let
\begin{equation}
S_a=\frac{\epsilon}{d_0}\frac{1+P^a}{1-P^a},
 \quad P=-\frac{1+\epsilon}{1-\epsilon},\qquad
 f_{a,o}=\frac{(S+\nu)^a}{S-S_a}.
\label{iv:k101:eq:EI.50}
\end{equation}
The complete selected Miller formula \eqref{iv:k101:eq:EI.26} gives this identity;
\(S_a\) is analytic with \(S_a(0)=-1/a\). Thus the point section of \(M_a\), whose divisor is the section \(aG\)
minus O, is a unit near this graph centre. The denominator in
\eqref{iv:k101:eq:EI.50} stays a unit there. Its tensor morphism retains the
numerator \((S+\rho^2)^a\). On the two exceptional valuations
\((\operatorname{ord}S,\operatorname{ord}\rho)=(1,1),(2,1)\)
the orders are exactly \(a,2a\). In the second chart it is
\(\rho^{2a}(z+1)^a\), retaining the strict marked G divisor;
the first chart retains \(\rho^a(z_1+\rho)^a\).
These line maps do not assign a characteristic contribution
to either exceptional curve.

\paragraph{Periods at the four selected branches.}\phantomsection\label{iv:k101:part:SIT.1}\label{iv:k101:part:selected-charts}\label{iv:k101:part:EI.11}

On the ordinary chart put
\begin{equation}
e=\chi\sigma,\qquad
 H=1-\chi^4(1-\chi^2\sigma^2).
\label{iv:k101:eq:SIT.1}
\end{equation}
At \((\chi,\sigma)=(\chi_0,0)\), \(\chi_0^4=1\), the
\(\chi\)-derivative of \(H\) is \(-4\chi_0^3\). Thus the inverse function gives \(\chi=\chi(\sigma,H)\), with no branch
exchange on its chosen small disc. The parameter \(e=\chi\sigma\)
retains the nonzero unit \(\chi\). The source Tate coordinate is
\begin{equation}
q=Q=\kappa(\sigma,H)H,
\label{iv:k101:eq:SIT.2}
\end{equation}
where \(\kappa\) is the full analytic nonzero height unit. The point
line coordinate is \(V=f_{P^a}(Z)v_M\), with the entire theta
function, and the source translation is \(Z\mapsto gZ\),
\(g=P^{-b}\). Its full line coefficient is
\begin{equation}
\beta=\sigma^{-6}\bar B_{a,b}(p)
       \frac{f_{P^a}(gZ)}{f_{P^a}(Z)},\qquad
 C=\lambda\beta/\kappa.
\label{iv:k101:eq:SIT.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.66}
\endgroup
\end{equation}
The horizontal divisors cancel by \eqref{iv:k101:eq:EIR.47}. Both numerator and
denominator retain their Cartier arrows. The result is a
nonzero holomorphic function on each complete elliptic source
fibre, and is therefore constant on that fibre. Evaluation at a
fixed regular Tate point gives its analytic extension in the
base; at \(\sigma=0\), \(P=-1\), \(a\) is even and the complete
coefficient is \(64\). This proves the exact base unit, with its
source/target direction fixed by \eqref{iv:k101:eq:SIT.3}.

Consequently the periods are precisely
\begin{equation}
h:(Z,V)\longmapsto(qZ,\alpha V),\quad \alpha=P^a,
\qquad
 B:(Z,V)\longmapsto(gZ,\sigma^4q\,C V),\quad
 C=\lambda\beta/\kappa.
\label{iv:k101:eq:SIT.4}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.65}
\endgroup
\end{equation}
No part of \(\kappa,\alpha,g,C\) is replaced by its central value.
The valuation matrices in the physical order \((Z,V)\), for the
base divisors \((\sigma,H)\), are
\begin{equation}
E=\begin{pmatrix}0&0\\0&4\end{pmatrix},
 \qquad I=\begin{pmatrix}1&0\\0&1\end{pmatrix}.
\label{iv:k101:eq:SIT.5}
\end{equation}
The remaining \(\mu_4\) fixes \(e,H\) and the native source point,
and permutes the four \(\chi_0\) discs freely. In the displayed
source/point frame it fixes \(Z,V,q\) and sends \(\sigma\) to
\(-i\sigma\). Its full finite arrow is included below.

\paragraph{Six regular charts and the exact negative boundary fan.}\phantomsection\label{iv:k101:part:SIT.2}

On the source chain use
\[
 x_i y_i=q,\qquad Z=q^i x_i.
\]
For the line chain use
\begin{equation}
\begin{gathered}
 x_i=Z/q^i,\qquad y_i=q^{i+1}/Z,\qquad q=x_iy_i,\\
 U_j=V/(\sigma^4q)^j,\qquad
 W_j=(\sigma^4q)^{j+1}/V,\\
 U_jW_j=\sigma^4q=\sigma^4x_iy_i,\qquad
 V=(\sigma^4q)^jU_j.
\end{gathered}
\label{iv:k101:eq:SIT.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.67}\label{iv:k101:eq:EI.68}
\endgroup
\end{equation}
The second line-chain coordinate is denoted \(W_j\) here.
The unindexed \(V\) remains the same point-theta coefficient.
Resolve their combined equation with the ordered factors
\begin{equation}
(f_1,\ldots,f_6)=(\sigma,\sigma,\sigma,\sigma,y_i,x_i).
\label{iv:k101:eq:SIT.7}
\end{equation}
The \(r\)-th chart is
\begin{equation}
f_r=s_rt_r,\quad
 U_j=s_r\prod_{\ell<r}f_\ell,\quad
 W_j=t_r\prod_{\ell>r}f_\ell.
\label{iv:k101:eq:SIT.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.69}
\endgroup
\end{equation}
It is smooth: \(f_r\) is one of the independent source-base
coordinates \(\sigma,x_i,y_i\), and replacing it by \(s_rt_r\)
leaves four independent coordinates. On an adjacent overlap,
\begin{equation}
s_{r+1}=t_r^{-1},\qquad t_{r+1}=f_{r+1}t_r.
\label{iv:k101:eq:SIT.9}
\end{equation}
On this principal open their inverse is
\(t_r=s_{r+1}^{-1}\), \(s_r=f_r s_{r+1}\), with the unchanged
source factors evaluated at that point.  Both directions preserve \eqref{iv:k101:eq:SIT.6}
and every remaining factor.

In the original lattice
\(N=(\operatorname{ord}Z,\operatorname{ord}V,
\operatorname{ord}\sigma,\operatorname{ord}H)\), put
\[
 E_j=(0,j,1,0),\qquad I_n=(n_1,n_2,0,1).
\]
The six maximal cones are exactly
\begin{equation}
\begin{array}{ll}
 (E_{r-1},E_r,I_0,I_{e_1}),&1\le r\le4,\\
 (E_4,I_0,I_{e_1},I_{e_2}),&\\
 (E_4,I_{e_1},I_{e_2},I_{e_1+e_2}).&
 \end{array}
\label{iv:k101:eq:SIT.10}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.70}
\endgroup
\end{equation}
Each determinant has absolute value one. The last two triangles
on the \(\sigma\)-unit boundary are
\((0,e_1,e_2)\) and \((e_1,e_2,e_1+e_2)\). Thus they give the
negative fan \(T_0\), with its diagonal \(e_1-e_2\).

The entire period collection has exact common faces and support.
At fixed positive base heights \((R,S)\), the first four cones
cut out the rectangles
\[
 [0,S]\times[(r-1)R,rR]\quad(1\le r\le4).
\]
The last two cones cut out the square
\([0,S]\times[4R,4R+S]\), split by its negative diagonal.
The periods are \((S,0)\) and \((0,4R+S)\). Their
translates tile the plane by these whole rectangles and triangles.
Both the right/left edges and top/bottom edges match by these
period vectors. The resulting four-dimensional cones
therefore meet along entire common faces; homogeneity gives
the same assertion at every height ratio. The boundary at
\(S=0\) retains every primitive chain ray \(E_j\).

\paragraph{Full units, both chain overlaps and the finite action.}\phantomsection\label{iv:k101:part:SIT.3}

For a simultaneous factor change \(f_\ell'=a_\ell f_\ell\),
\(U_j'=cU_j\), \(W_j'=\omega W_j\), with
\(c\omega=\prod_\ell a_\ell\), the lift is
\begin{equation}
s_r'=\frac{c}{\prod_{\ell<r}a_\ell}s_r,\qquad
 t_r'=\frac{\omega}{\prod_{\ell>r}a_\ell}t_r
     =\frac{a_r\prod_{\ell<r}a_\ell}{c}t_r.
\label{iv:k101:eq:SIT.11}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.71}
\endgroup
\end{equation}
This is an equality of analytic maps, retaining all parameter
derivatives of the nonzero units.  After applying the inverse source
map, the inverse normal coefficients are
\[
 s_r=c^{-1}\Bigl(\prod_{\ell<r}a_\ell\Bigr)s_r',\qquad
 t_r=\omega^{-1}\Bigl(\prod_{\ell>r}a_\ell\Bigr)t_r',
\]
with every factor evaluated at that recovered source point.
For the period maps below \(\prod a_\ell=1\). For \(h\) the labels are
\((i,j)\mapsto(i+1,j)\), all \(a_\ell=1\), and \(c=\alpha\).
For \(B\) the labels are \((i,j)\mapsto(i,j+1)\),
\begin{equation}
(a_1,\ldots,a_6)=(1,1,1,1,g^{-1},g),\qquad c=C.
\label{iv:k101:eq:SIT.12}
\end{equation}
Substitution in \eqref{iv:k101:eq:SIT.8} gives exactly \eqref{iv:k101:eq:SIT.4}.
For \(h\) the normal pair is \((\alpha,\alpha^{-1})\).
For \(B\), the four \(\sigma\) charts have the pair
\((C,C^{-1})\), the \(y\) chart has \((C,C^{-1}g^{-1})\),
and the \(x\) chart has \((Cg,C^{-1})\).
These lifts commute, because their base units are fixed by
both source translations and their dense-torus maps commute.
Their equality holds on the entire charts by the explicit
formulas, including the normal derivatives along \(q=0\).

The source-chain overlap is
\begin{equation}
x_{i+1}=y_i^{-1},\qquad y_{i+1}=x_i y_i^2.
\label{iv:k101:eq:SIT.13}
\end{equation}
On \(y_i\ne0\), the last-factor chart
\(x_i=s_6t_6\) maps to the new penultimate-factor chart by
\begin{equation}
s_5'=y_i s_6,\qquad t_5'=y_i t_6,\qquad x_{i+1}=y_i^{-1}.
\label{iv:k101:eq:SIT.14}
\end{equation}
Indeed \(U_j=\sigma^4y_i s_6=\sigma^4s_5'\) and
\(W_j=t_6=t_5'x_{i+1}\). In the first four charts \(s_r,t_r\)
are unchanged and \eqref{iv:k101:eq:SIT.13} is substituted in the source
coordinates. Unit-factor deletion identifies the other
overlaps with these same maps.

On \(W_j\ne0\), the line-chain overlap is
\begin{equation}
U_{j+1}=W_j^{-1},\qquad W_{j+1}=\sigma^4q\,W_j.
\label{iv:k101:eq:SIT.15}
\end{equation}
In the last chart \(W_j=t_6\) this maps to the next first chart
by \(s_1'=t_6^{-1}\), \(t_1'=\sigma t_6\), with the same
source coordinates. The inverse is obtained from these two
displayed equalities. Both physical coordinates \(Z,V\) are
therefore identical across all source and line overlaps.

On the \(q\)-unit overlap with the ordinary chain of \hyperref[iv:k101:part:EIR.10]{the point-line extension},
delete the nonzero source factors in \eqref{iv:k101:eq:SIT.7}. For the remaining
\(r\)-th \(\sigma\) chart, \(1\le r\le4\), the exact arrow is
\begin{equation}
k=4j+r-1,\qquad X_k=q^j s_r,\qquad Y_k=q^{-j}t_r.
\label{iv:k101:eq:SIT.16}
\end{equation}
Here \(V_{\rm phys}=V\) denotes that same physical-line vector
in its point-theta frame.  Its complete coefficient is
\begin{equation}
V_{\rm phys}=(\sigma^4q)^jU_j
       =q^j\sigma^{4j+r-1}s_r.
\label{iv:k101:eq:EI.72}
\end{equation}
On \(q\ne0\), the inverse of the displayed chain arrow is
\(s_r=q^{-j}X_k\), \(t_r=q^jY_k\).
The \(B\)-multiplier becomes \(qC=\lambda H\beta\), as
required in the same point-theta frame. On returning to the
genuine point frame, the full theta/Cartier ratio in \eqref{iv:k101:eq:SIT.3}
gives exactly \(\lambda H\mathcal B_{a,b}\) in \eqref{iv:k101:eq:EIR.53}.
More explicitly, let \(r_a\) be the genuine point Cartier
function in \eqref{iv:k101:eq:EIR.48} and put
\(\psi=f_{P^a}/r_a\). Its complete numerator and denominator
have the same Cartier divisor, including both total transforms
on the source graph, so \(\psi\) and its reciprocal are
holomorphic units on the specified overlap. The point-theta
coordinate is \(\psi\) times the genuine point coefficient.
The latter chain therefore has the map
\begin{equation}
X_k=\psi^{-1}q^js_r,\qquad
 Y_k=\psi q^{-j}t_r,\qquad k=4j+r-1.
\label{iv:k101:eq:SIT.16a}
\end{equation}
The inverse in the genuine frame is
\(s_r=\psi q^{-j}X_k\), \(t_r=\psi^{-1}q^jY_k\), on the same
unit overlap.  The ratio of the target and source \(\psi\)\textquotesingle s changes
\(\beta\) to \(\mathcal B_{a,b}\) exactly. In particular, both
the factor \(q^j\) and the entire point-line unit are included.

Finally the remaining finite arrow has
\begin{equation}
a_1=\cdots=a_4=-i,\quad a_5=a_6=1,\quad c=1.
\label{iv:k101:eq:SIT.17}
\end{equation}
Formula \eqref{iv:k101:eq:SIT.11} gives its complete lift. On the first four
charts it is \(s_r\mapsto i^{r-1}s_r\),
\(t_r\mapsto(-i)^r t_r=i^{4-r}t_r\), and it fixes \(s_r,t_r\) on
the last two. It also permutes the four selected source
branches. The fourth iterate is the identity. This is the
finite source/line map on the selected atlas.

\paragraph{The source O/T graph and its relative nine-factor resolution.}\phantomsection\label{iv:k101:part:SIT.4}

In the \(O\) source chart let
\(\eta=-\bar X/\bar Y\), \(U=\eta^2\bar X\). Its equation is
\eqref{iv:k101:eq:EI.57}.
The source graph blowup chart \(\sigma=\eta v\) is smooth,
with \(U\) an analytic unit. The \(-G\) chord gives
\begin{equation}
\begin{aligned}
 k&=-\eta^{-1}+\eta^3v/U,\\
 \bar X'&=\eta^2 A_1,\qquad
 A_1=(d-2v)/U+2\eta^4v^2/U^2,\\
 \bar Y'&=\eta c,\qquad
 c=v+A_1-\eta^4vA_1/U.
 \end{aligned}
\label{iv:k101:eq:SIT.19}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:EI.73}
\endgroup
\end{equation}
The target \(T\)-graph is \(\sigma=\bar Y'v'\), so the full
source arrow is
\begin{equation}
(\eta,v)\longmapsto(\eta c,v/c).
\label{iv:k101:eq:SIT.20}
\end{equation}
Here \(c|_{\eta=0}=1-v\). It is a unit on the chosen corner
neighbourhood. The inverse chord gives the inverse analytic
map. For \(-3G\), compose the same three chord maps; its
result is again \((\eta,v)\mapsto(\eta c_3,v/c_3)\), with
the complete composed unit retained. The central source
coordinates satisfy \(p=\eta/\sigma=1/v\) and
\(z=\bar Y'/\sigma=p-1\); successive translations give
\(p\mapsto p-b\), so \(c_b|_{\eta=0}=1-bv\), for
both stated \(b=1,3\).

The pullback of \eqref{iv:k101:eq:SIT.6} to this genuine source graph is
\begin{equation}
U_jW_j=\eta^4v^4q.
\label{iv:k101:eq:SIT.21}
\end{equation}
Its relative ordered resolution has factors
\begin{equation}
(\eta,\eta,\eta,\eta,v,v,v,v,q).
\label{iv:k101:eq:SIT.22}
\end{equation}
Formula \eqref{iv:k101:eq:SIT.8}, now with nine factors, gives nine smooth
four-dimensional charts. Every factor is one of the three
independent local coordinates \(\eta,v,q\); its monomial
matrix has determinant one in absolute value. Formula
\eqref{iv:k101:eq:SIT.11} lifts the source/line map with
\begin{equation}
(a_1,\ldots,a_9)=
 (c_b,c_b,c_b,c_b,c_b^{-1},c_b^{-1},c_b^{-1},c_b^{-1},1).
\label{iv:k101:eq:SIT.23}
\end{equation}
The line multiplier \(c\) in \eqref{iv:k101:eq:SIT.11} is the full Hom
coefficient from \eqref{iv:k101:eq:SIT.4}, pulled to this source graph.
It is distinct from the source unit \(c_b\).
Thus the source translation preserves the two factor divisors and has a lift through the resolution.

On \(\eta\ne0\), delete its four unit factors and use
\(\sigma=\eta v\). On \(v\ne0\), delete its four unit factors
and use the same equality. Formula \eqref{iv:k101:eq:SIT.11} gives both
resulting unit rescalings, preserving the entire \(U_j,W_j\)
and \(q\). These are the overlaps with the four-\(\sigma\)
factor atlas. The remaining finite map has
\(\eta\mapsto-i\eta\), \(v\mapsto v\); its first four
factor multipliers are \(-i\), and all the rest are one.
The identical construction applies in the \(T\) graph
\(\sigma=\bar Yv\), with the full \(O/T\) chord square \eqref{iv:k101:eq:SIT.20}.

This local selected and O/T corner atlas retains the ordinary
line-chain overlap, source graph, finite action and full original-cap
comparison.  Its compact quotient and boundary components are carried
by the common refinement and the final finite face table.

\paragraph{Full ordinary, native and selected frame overlaps.}\phantomsection\label{iv:k101:part:EI.12}

On \(\Xi=\chi\ne0\), the native source and Hom maps are
\eqref{iv:k101:eq:EIR.54}--\eqref{iv:k101:eq:EIR.55}, with the same
source/target Cartier ratio in \eqref{iv:k101:eq:OT.5a}.
The chain comparison and its inverse are
\eqref{iv:k101:eq:EIR.56}.  They carry the finite native source
resolution and every fourth-root character at the same source point.

For the point-theta comparison in \eqref{iv:k101:eq:EI.65}, use the nonzero
Cartier frame \(e_p=\sigma_a/r_p\) of \eqref{iv:k101:eq:EI.41c} and put
\begin{equation}
\psi_p=\frac{f_{P^a}(Z(p))}{r_p}.
\label{iv:k101:eq:EI.77}
\end{equation}
Both numerator and denominator retain the identical point and
O divisors; their quotient and its inverse are nonzero
holomorphic functions on the source overlap. This
includes the two section graphs, because both factors have
the same total transforms there. If v is the coefficient in
the nonzero frame, the complete arrow is \(V=\psi_p v\).
Thus the original-frame version of \eqref{iv:k101:eq:EI.72} is
\begin{equation}
X_k=\psi_p^{-1}q^js_r,\qquad
 Y_k=\psi_p q^{-j}t_r.
\label{iv:k101:eq:EI.78}
\end{equation}
Every point-line unit, including its parameter dependence,
is included by this formula. The inverse target source
factor is the one already displayed in \eqref{iv:k101:eq:EI.66} and \eqref{iv:k101:eq:EI.41c}.

The source graph coordinates themselves have the same full
comparison. At the smooth O point the ratio
\((Z-1)/\bar\tau\) is an analytic unit; on the selected
normalization \eqref{iv:k101:eq:EI.4} its exact expression, with \(z=s^{-1}\), is
\begin{equation}
\frac{Z-1}{\bar\tau}
    =\frac{2\Xi(1-z)}{1-\epsilon^2z^2}.
\label{iv:k101:eq:EI.79}
\end{equation}
Its value at O is \(2\Xi\). At the smooth central T point,
\((Z+1)/\bar Y\) is a unit with value \(-2\Xi^{-3}\).
The full smooth-source Tate maps retain those analytic unit
ratios. Consequently their section
blowup ideals are respectively \((Z-1,\sigma)\) and
\((Z+1,\sigma)\), with the entire unit maps in both
directions. This identifies the source graph corners used
in \eqref{iv:k101:eq:EI.73} with the selected source charts. The
fourth-root phases are included through the displayed \(\Xi\)
factors. The original cap overlap still uses \eqref{iv:k101:eq:EIR.28} on its
original domain, with both signed norm choices, finite
characters, and the reduced-row B-power reindex.

For the full T-chart assertion, solve the cubic at \(\bar Y=0\)
for its unique root near \(\bar X=0\). This is the two-torsion section \(T(\sigma,H)\). In the marked Tate chart
it is the nonzero two-torsion section whose limit is nonzero;
the two other sections have coordinates \(\pm\sqrt q\),
whereas this section is exactly \(Z=-1\). Thus \(Z+1\) is
divisible by \(\bar Y\) on the full smooth source chart,
and the quotient is a unit with the stated central value.
This proves \((Z+1,\sigma)=(\bar Y,\sigma)\) as ideals. It does not replace the moving marked point
\(P_G(\sigma,H)\) by minus one away from \(\sigma\) zero.

On the original finite-cap overlap the source angular lift is
\begin{equation}
s_o=\frac{3\log d}{2\pi i}-\frac{4\log\sigma}{2\pi i}.
\label{iv:k101:eq:EI.80}
\end{equation}
The graph generator \(\sigma\mapsto-i\sigma\), with its
specified negative quarter-turn path, changes this lift by
plus one. The full \cref{night:P3K.96} sector square therefore transports it
to \(A B^{j_\gamma}\), where \(j_\gamma\) is the prescribed
integral reference cochain. The full
\(A=R_\lambda^n\zeta_m^{\upsilon}\widetilde F^{\,n}D\) is included.
Four iterates are \(A^4B^{\sum j_\gamma}\) on the sector
cover, with the norm \(A^m=B^n\). On the completed
cap quotient this gives the fourth-root graph action. The
ordinary-to-cap maps retain these B-decks.

This argument gives the ordinary quotient, point-line chain,
cap-domain overlaps and their full annular groupoid. The complementary
source/Miller/collar maps and root-corner Cartier graph enter at their
specified interfaces in the completed suspension construction below.

\paragraph{Finite normal maps at the ordinary section corner.}\phantomsection\label{iv:k101:part:SIT.5}

The source graph must be carried before taking its finite quotient.
On the ordinary chain its exact corner equation and fourth-root
weights are
\begin{equation}
X_jY_j=\eta v,\qquad
 (\chi,\eta,v,X_j,Y_j)\longmapsto
 (i\chi,-i\eta,v,i^jX_j,i^{-j-1}Y_j).
\label{iv:k101:eq:SIT.24}
\end{equation}
Use the two-factor resolution in the order \((\eta,v)\).
Its charts and complete complex-linear normal weights modulo four
are
\begin{equation}
\begin{array}{c|c|c}
 \text{chart}&\text{coordinate equations}&\mu_4\text{ weights}\\\hline
 1&\eta=st,\ X_j=s,\ Y_j=tv
       &(\chi,v,s,t):(1,0,j,-j-1)\\
 2&v=st,\ X_j=\eta s,\ Y_j=t
       &(\chi,\eta,s,t):(1,-1,j+1,-j-1).
 \end{array}
\label{iv:k101:eq:SIT.25}
\end{equation}
Both rows follow by direct substitution in \eqref{iv:k101:eq:SIT.24}; their
determinant character is one. In both rows the physical circle
has the weights \((0,0,+1,-1)\), in the displayed
coordinate order. All four index types remain:
\begin{equation}
\begin{array}{c|c|c}
 j\bmod4&\text{chart 1}&\text{chart 2}\\\hline
 0&(1,0,0,3)&(1,3,1,3)\\
 1&(1,0,1,2)&(1,3,2,2)\\
 2&(1,0,2,1)&(1,3,3,1)\\
 3&(1,0,3,0)&(1,3,0,0).
 \end{array}
\label{iv:k101:eq:SIT.26}
\end{equation}
In particular, cover smoothness does not identify the finite
coarse quotient with that cover: the full generator has isolated
fixed points in the second chart when \(j=0,1,2\), and its
linear action is the displayed nonidentity action. The source
reset carries \(j\) to \(j+4\), exchanges the O/T corner, and
has the invariant unit \(c_b\) of \eqref{iv:k101:eq:SIT.20}. Hence it
preserves these complete finite normal representations and
their line maps. They are included for the remaining finite
quotient resolution and boundary calculation.

The following common modification carries both factor orders and
the ordinary O/T quotient through simultaneous parent morphisms.  Its
full fixed-face extraction and compact source/cap maps are used for
the characteristic evaluation.

\paragraph{The selected local period quotient.}\phantomsection\label{iv:k101:part:IA.1}\label{iv:k101:part:periods}

Use the \eqref{iv:k101:eq:EI.65} periods on the selected bidisc:

\[
h:(Z,V)\mapsto(qZ,P^aV),\qquad
B:(Z,V)\mapsto(P^{-b}Z,\sigma^4q C V),
\quad C=\lambda\beta/\kappa.
\]

The entire functions P, \(\beta\) and \(\kappa\) are those of \eqref{iv:k101:eq:EI.66}--\eqref{iv:k101:eq:EI.65}.
Shrink the closed bidisc, and choose the original nonzero \(\lambda\)
small enough that \(|C|<1\) there. P and C are units; P has
central value minus one. Their logarithms of absolute value are
bounded, with no choice or deletion of their angular arguments.

On \(q\sigma\ne0\), put \(L_q=\log|q|\),
\(L_\sigma=\log|\sigma|\), \(L_P=\log|P|\),
\(L_C=\log|C|\). The real period matrix is exactly

\begin{equation}
\begin{pmatrix}
L_q&-bL_P\\aL_P&4L_\sigma+L_q+L_C
\end{pmatrix}.
\label{iv:k101:eq:IA.1}
\end{equation}

Its determinant is
\(L_q(4L_\sigma+L_q+L_C)+abL_P^2>0\), with \(ab=6\).
Thus the two logarithmic translations form a discrete full
lattice. The remaining two phase circles are compact. An integer period word puts every point into the real parallelogram
whose coefficients in \eqref{iv:k101:eq:IA.1} lie in \([0,1]^2\). For a uniform
constant K this gives

\begin{equation}
e^{-K}|q|\le |Z|\le e^K,\qquad
e^{-2K}|\sigma^4q|\le |V|\le e^{2K}.
\label{iv:k101:eq:IA.2}
\end{equation}

These bounds retain the full unit constants. They put the source
coordinates \((x_0,y_0)=(Z,q/Z)\) and the line coordinates
\((U_0,V_0)=(V,\sigma^4q/V)\) in a fixed bounded affine box.

The six-chart morphism \eqref{iv:k101:eq:EI.69} is proper over that box. Explicitly,
for valuation variables \(s=\operatorname{ord}\sigma\),
\(x=\operatorname{ord}x_0\), \(y=\operatorname{ord}y_0\)
and \(u=\operatorname{ord}U_0\), its six cones are the intervals

\[
(0,s,2s,3s,4s,4s+y,4s+y+x),
\]

where each consecutive pair specifies the corresponding permitted
interval for u. More precisely their endpoints are
\(0,s,2s,3s,4s,4s+y,4s+y+x\); their union is the full interval
\([0,4s+x+y]\). The chart inequalities are exactly
\(\operatorname{ord}U\ge0\), \(\operatorname{ord}V\ge0\),
\(u+\operatorname{ord}V=4s+x+y\). Common endpoints give their
common faces. The explicit primitive cones of \eqref{iv:k101:eq:EI.70} therefore
subdivide the entire original affine cone, without changing its
support. Equivalently the morphism is the closure of the full
projective graph of the ratios
\([U:\prod_{r\le k}f_r]\), \(1\le k\le5\), with the chart
maps \eqref{iv:k101:eq:EI.69}. These projective factors prove properness directly.

At the two base divisors the same compactification retains the
source and line chain indices. h shifts \((i,j)\) by \((1,0)\)
and B by \((0,1)\), with the complete unit maps \eqref{iv:k101:eq:EI.71}. The
adjacent source and line chart maps are those written in \eqref{iv:k101:eq:EI.67}--\eqref{iv:k101:eq:EI.72}.
Every central chart is a translate of one of the six displayed
charts, including its projective exceptional fibre. Bounded
neighbourhoods in those charts meet only finitely many adjacent
index cells: on the nonzero locus this follows from \eqref{iv:k101:eq:IA.1}--\eqref{iv:k101:eq:IA.2}, and
on the base divisors from the explicit consecutive source/line
chain maps. Thus the period action remains proper through the
boundary strata. A finite number of the bounded chart regions,
with their projective exceptional fibres, gives a compact local
fundamental region. This proves local properness of this selected
period quotient; it does not discard its full unit actions.

\paragraph{The source section graphs and finite actions.}\phantomsection\label{iv:k101:part:IA.2}

The two source graph centres on \(\sigma\) zero are the smooth
source sections O and T. Under the full source translation their
union is preserved, and all their period translates are included.
Blowing up that union is a proper equivariant morphism. \eqref{iv:k101:eq:EI.57}--\eqref{iv:k101:eq:EI.64}
gives its original-source and point-line maps. Its corner
equations pull back the line chain to the written associated
nodes. The nine-factor resolution of \eqref{iv:k101:eq:EI.71}--\eqref{iv:k101:eq:EI.73} is proper by the
same projective-ratio construction as in \hyperref[iv:k101:part:periods]{the period quotient}. Its unit overlaps
with the six-chart atlas and its source-reset units are explicit.
These are relative modifications supported at \(\sigma\) zero and
preserve the whole punctured boundary family.

On the selected H collars the fourth-root graph action permutes
the four branches freely. On the ordinary O/T corners it has the
finite normal types in \hyperref[iv:k101:part:SIT.5]{the ordinary section corner}; in particular the
second chart at j zero has type \(1/4(1,3,1,3)\). The cover
charts and their period quotient have the displayed smooth
atlases. Their subsequent finite quotient is included with all
stabilizers. No smooth coarse quotient or determinant-line
extension is inferred from the cover alone.

\paragraph{The projective source-base graph and its full cover.}\phantomsection\label{iv:k101:part:IA.3}

The source-base graph is the proper closure of
\(t_o q_{\infty,\epsilon}=\epsilon^4d_0^{-3}\) in the product
of the two source-base projective lines and the \(\epsilon\) disc.
Its fourth-root chart is \(t_o=\sigma^4d_0^{-3}\),
\(q_{\infty,\epsilon}=\Xi^4\), \(\epsilon=\Xi\sigma\),
with the finite quotient \eqref{iv:k101:eq:EI.52}. This retains the base
graph multiplicities.

The native finite chart contains the \(I_2\) resolution \eqref{iv:k101:eq:EI.15}--\eqref{iv:k101:eq:EI.17}.
Its overlap with the complementary chart is exactly \eqref{iv:k101:eq:EI.74}--\eqref{iv:k101:eq:EI.79},
including the point/tensor coefficients and every integer chain
power. The original finite cap lies on the original domain
\(|q_{\infty,o}|<\delta\), hence on the large-\(\sigma\) side in
the fourth-root chart. Its ordinary-to-cap map transports
the graph quarter turn to \(A B^{j_\gamma}\); all its norm,
scalar, source, character and reference factors are those of
\eqref{iv:k101:eq:EIR.28} and \eqref{iv:k101:eq:EI.80}. The unmodified original source charts away
from the colliding III fibre form the remaining compact exterior.

These maps identify the native \(I_2\) patch, the four selected
collars, the ordinary O/T graph corners and their finite quotient
strata with the original exterior and finite cap.  The finite face
table in \hyperref[iv:k101:part:outer]{the compact gluing} records each
face once, including its full physical line and determinant map.

\paragraph{The factor-order interface and finite normal charts.}\phantomsection\label{iv:k101:part:IA.5}

On the \(q\)-unit overlap the selected nine-factor atlas uses
the grouped order \((\eta^4,v^4)\), and the four ordinary chain nodes
use the alternating order \((\eta,v)^4\).  Deleting a unit factor by
the complete chart map gives their agreement on that unit open.  At
the full corner the common refinement below has thirty-eight regular
three-cones and 238 regular quotient four-cones in the invariant
lattice.  Both parent invariant-monomial maps retain the source and
point-line functions on the entire overlap.

For selected period j the dense coefficient comparison
is \(U_{\rm selected}=q^{-j}\psi(\eta v)^{-4j}V_{\rm phys}\).
The full inverse is
\(V_{\rm phys}=q^j(\eta v)^{4j}\psi^{-1}U_{\rm selected}\),
on the same \(q\eta v\psi\ne0\) overlap.
The common refinement lifts precisely these unit powers,
and the full source reset
\((\eta,v)\mapsto(\eta c_b,v/c_b)\) together with
\(V_{\rm phys}\mapsto\mathcal C(\eta v)^4V_{\rm phys}\),
\(\mathcal C=\lambda H\mathcal B\). Thus it retains
the previously specified cap/reference data as well
as the line-chain index.

For the O/T finite quotient the inherited original
marked-family form is, in the specified cover order,
\begin{equation}
8\eta^4v^3d^{-2}u_{O/T}\,
 d\chi\wedge d\eta\wedge dv\wedge d\log V_{\rm phys}.
\label{iv:k101:eq:IA.14}
\end{equation}
In quotient characters \((\chi^4,\chi\eta,v,V_{\rm phys})\)
its character is \((-1,5,4,0)\). The full derivative
unit is preserved by
\(u_{\rm source}=u_{\rm target}c_bJ_b\),
\(J_b=1+\eta\partial_\eta\log c_b-v\partial_v\log c_b\).
All orders in the common refinement use this original
form. The separate local volume has character
\((0,1,1,0)\); \eqref{iv:k101:eq:IA.14} is the exact morphism between the
two frames.

The two non-O/T two-torsion source neighbourhoods carry the
remaining ordinary finite stabilizers.  Their full source ideal,
quadratic-invariant blowup and nonmonomial source-mixing inverse are
given in \hyperref[iv:k101:part:quotient]{the finite quotient construction}.
The compact component and cap maps below use those same normal and
point-line morphisms.

The source and Cartier maps are \hyperref[iv:k101:part:source]{the source scaling},
\hyperref[iv:k101:part:cartier]{the point and tensor maps},
\hyperref[iv:k101:part:ordinary-graph]{the complementary graph} and
\hyperref[iv:k101:part:EI.9]{the ordinary line chain}.  The root and cap
maps are \hyperref[iv:k101:part:root]{the root coordinate comparison},
\hyperref[iv:k101:part:cap]{the cap word},
\hyperref[iv:k101:part:EIR.6]{the annular residual} and
\hyperref[iv:k101:part:EIR.10]{the point-line extension}.
They give the selected \(T_0\) toric patch and its source-graph
refinements with the full period and line maps. The original finite
cap stays on \hyperref[iv:k101:part:EIR.9]{its specified domain} and retains the \eqref{iv:k101:eq:EIR.28} annular map.

\paragraph{The domains and overlap arrows.}\phantomsection\label{iv:k101:part:ASI.1}

Use the original source parameter and selected branch
\[
 r=e^2(3e^2-2)/(1-3e^2)^2,\qquad
 t_{c,o}=e^4(1-e^2)/(1-3e^2)^3.
\]
The original finite cap is kept on its fixed infinity disc
\(|q_{\infty,o}|<\delta\), with the complete \cref{night:P3K.96} \(A,B\), character
and reference cochain. The ordinary source/Cartier family outside
the collision extends on compact subsets of the original minimal
source: its selected height is a nonzero analytic function there.
Its entire value stays in the lift \(B_{\rm sel}\).

The finite-native source and the complementary ordinary chart have
the exact overlap
\[
 (x_e,y_e,t_e)=(\chi^{-2}\bar X,\chi^{-3}\bar Y,\chi^{-4}),
 \quad e=\chi\sigma,\quad q_e=\chi^{-4}H.
\]
The point frames agree, and their line chains satisfy
\[
 X_j=\chi^j A_j,\quad Y_j=\chi^{-j-1}B_j,\qquad
 \lambda e^4\widehat B_e
       =\lambda\sigma^4H\,\mathcal B_{a,b}.
\]
These equalities are \eqref{iv:k101:eq:EI.74}--\eqref{iv:k101:eq:EI.76}, with all original
Miller factors and the genuine point Hom frame included. They join
the finite-native \(I_2\) source resolution to the complementary
ordinary chart. No division section is used at \(\sigma=0\).

On the selected \(H\)-disc, the six-factor chart has its negative \(T_0\) boundary. Its overlap with the genuine ordinary
point-line chain is
\[
 k=4j+r-1,\qquad
 X_k=\psi^{-1}q^j s_r,\quad Y_k=\psi q^{-j}t_r,
 \qquad \psi=f_{P^a}/r_a.
\]
The full \(\psi\), the integer \(q^j\), the source-chain overlap,
the physical \(B\) reset and the remaining fourth-root action
are included in \eqref{iv:k101:eq:SIT.11}--\eqref{iv:k101:eq:SIT.17}. The source section graph is carried
by the nine-factor \((\eta^4,v^4,q)\) atlas with its exact
\((\eta,v)\mapsto(\eta c_b,v/c_b)\) source reset.

The complementary chart reaches the original finite cap only on
its large-\(\sigma\) overlap:
\[
 q_{\infty,o}=d^3/\sigma^4,\qquad
 |\sigma|>|d|^{3/4}\delta^{-1/4}.
\]
There the map is the complete original ordinary-to-cap map, pulled
through the displayed source and point-line graph. Its sector
square is \eqref{iv:k101:eq:EIR.58}--\eqref{iv:k101:eq:EIR.60}:
\[
 \Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,\qquad A^m=B^n.
\]
Thus the graph generator \(\sigma\mapsto-i\sigma\), taken along
the stated negative quarter turn, acts on root representatives
by \(AB^{j_\gamma}\). Every finite character, period column and
reference suspension integer stays in this map. The fourth
iterate is \(A^4B^{\sum j_\gamma}\); it is the identity deck
word on the completed cap quotient. This is the exact finite
groupoid descent on the overlap.

\paragraph{The punctured family identification.}\phantomsection\label{iv:k101:part:ASI.2}

For \(e\ne0\), the base graph is an isomorphism: its new charts
have the written inverse source rescalings, and its exceptional
base locus is in \(e=0\). The O/T blowup centres have
\(\sigma=0\), hence lie in \(e=0\). In the selected factor
atlas, the four \(\sigma\) factors are units when \(e\ne0\);
deleting them gives exactly the two original \(T_0\) ruling
charts, with the full unit maps of \eqref{iv:k101:eq:SIT.11}. In the nine-factor
section atlas, \(\eta v=\sigma\ne0\), so its eight unit factors
delete by the same chart maps. Thus these modifications
retain the original punctured family.

The family map on the ordinary charts is the original
source rescaling, carrying its canonical point section. On the
original finite cap it is the identity in the original
cap coordinates. The overlap equality is the preceding
\(\Phi_\beta\) square, including its \(B\)-powers. On the selected
Tate chart the invariant coordinates \(Q,Z,V_{\rm pt}\) agree;
the tensor coordinates carry
\[
 V_{{\rm tensor},o}=(e/d)^{1-a}V_{{\rm tensor},e}.
\]
Every Cox character consequently carries the exact factor
\[
 e^{4h+(1-a)j}d^{-3h+(a-1)j}
\]
from \eqref{iv:k101:eq:EIR.7}. This factor is an invertible analytic function on
the punctured parameter domain, with its written integer
winding retained. No contraction of that winding is used.

In a continued native root coordinate the same map has
\(J_{u+1}=D_o^{-4}J_u\). The complete cap representative is
the compensating \(A^{-4}D^4\), and in the reduced row the
\(B^{-n}\) reindex and the full period column of
\eqref{iv:k101:eq:EIR.28} are included. Alternatively, the preceding construction
uses the fixed original cap coordinates throughout. The
\eqref{iv:k101:eq:EIR.58}--\eqref{iv:k101:eq:EIR.60} square proves that these two descriptions give the
same quotient map, with the inverse and all overlap
cochains.

Consequently the punctured atlas carries the original oriented
family and its positive \(e\)-loop through explicit source,
line, cap and selected-ruling maps. This identifies its mapping
torus with the original marked-loop mapping torus. The compact central assembly and its normal contributions are
the constructions and calculations below.

\paragraph{The finite normal maps and compact assembly.}\phantomsection\label{iv:k101:part:ASI.3}

The ordinary O/T section corners retain the two-cone
\(\mu_4\) actions of \eqref{iv:k101:eq:SIT.25}.  Their resolution uses the quotient lattice. The entire chain admits the common
physical-lattice dictionary
\[
 V_{\rm phys}=(\eta v)^jX_j,\qquad
 (x_\chi,x_\eta,x_v,x_X)\longmapsto
 (x_\chi,x_\eta,x_v,x_X+j(x_\eta+x_v)).
\]
It sends
\[
 \mathbb Z^4+\mathbb Z(1,-1,0,j)/4
 \quad\hbox{onto}\quad
 \mathbb Z^4+\mathbb Z(1,-1,0,0)/4
\]
by the displayed integral coordinate change.  Its inverse is
\((x_\chi,x_\eta,x_v,x_V)\mapsto
(x_\chi,x_\eta,x_v,x_V-j(x_\eta+x_v))\); both integer matrices
have determinant one.  On the fractional generator the last
coordinate becomes \(j/4+j(-1/4)=0\), which verifies the two
quotient lattices in both directions.  The physical circle is the
last primitive coordinate. In this common
lattice the two cones at index \(j\) are
\[
 (e_\chi,R^v_j,R^\eta_{j+1},R^\eta_j),\qquad
 (e_\chi,R^\eta_{j+1},R^v_{j+1},R^v_j),
\quad
 R^\eta_j=(0,1,0,j),\ R^v_j=(0,0,1,j).
\]
The \(B\) reset is \(j\mapsto j+4\), or
\(x_V\mapsto x_V+4(x_\eta+x_v)\), together with its full
source and Hom units. This gives the required period arrows
for compatible finite-quotient resolutions.

The complete compact fundamental domains and boundary list are
given below.  The local source graph retains its \(A_1\)
normalization and contracted intermediate curve in those maps;
the normal and physical-line comparisons use their stated clutches.

\paragraph{The two parents and their full coordinates.}\phantomsection\label{iv:k101:part:FO.1}\label{iv:k101:part:common-fan}

Use the genuine point-line coordinate \(V\) and source graph
\(\sigma=\eta v\). On the selected overlap \(q\) is a unit. Its
nine-factor chart restricts to the grouped order
\begin{equation}
(\eta,\eta,\eta,\eta,v,v,v,v),\qquad UW=\eta^4v^4.
\label{iv:k101:eq:FO.1}
\end{equation}
The deleted \(q\) factor remains in the unit arrow below.
The ordinary associated-node resolution resolves each
\(X_kY_k=\eta v,\ V=(\eta v)^kX_k\) in order \((\eta,v)\).
Its four successive indices give the alternating order
\begin{equation}
(\eta,v,\eta,v,\eta,v,\eta,v).
\label{iv:k101:eq:FO.2}
\end{equation}
Both modifications are included.

In \(N_3=\mathbb Z^3\), ordered as \((\eta,v,V)\), write
\(A_j=(1,0,j)\) and \(C_j=(0,1,j)\). The alternating parents are
\begin{equation}
\langle C_j,A_{j+1},A_j\rangle,\quad
 \langle A_{j+1},C_{j+1},C_j\rangle \quad(0\le j\le3).
\label{iv:k101:eq:FO.3}
\end{equation}
The grouped parents are
\begin{equation}
\langle A_r,A_{r-1},C_0\rangle\ (1\le r\le4),\qquad
 \langle A_4,C_s,C_{s-1}\rangle\ (1\le s\le4).
\label{iv:k101:eq:FO.4}
\end{equation}
Their determinants have absolute value one. These rays follow
by substituting the ordered-factor coordinates
\(f_r=s_rt_r,\ U=s_r\prod_{\ell<r}f_\ell,\
W=t_r\prod_{\ell>r}f_\ell\).

On the slice \(\eta+v=1\), with \((x,y)=(\eta,V)\), both
supports are the rectangle
\begin{equation}
0\le x\le1,\qquad0\le y\le4.
\label{iv:k101:eq:FO.5}
\end{equation}
The alternating walls are \(y=j,\ y=j+x\). The grouped
walls are \(y=rx,\ y=4x+s(1-x)\). Each of the two
partitions has disjoint interiors and covers this rectangle.
Its period is
\begin{equation}
S_3(\eta,v,V)=(\eta,v,V+4\eta+4v).
\label{iv:k101:eq:FO.6}
\end{equation}

The full source/frame convention is included. At selected
period index \(j\), its first line factor is
\begin{equation}
U_j=q^{-j}\psi\,(\eta v)^{-4j}V,\qquad
 \psi=f_{P^a}/r_a.
\label{iv:k101:eq:FO.7}
\end{equation}
Here \(\psi\) is the complete point-theta versus genuine
point-frame ratio of \eqref{iv:k101:eq:EI.77}--\eqref{iv:k101:eq:EI.79}, evaluated on the source graph. The period translation includes
\((\eta v)^{-4j}\); the unit \(q^{-j}\psi\) remains.
In the ordinary chain coordinates the comparison is
\begin{equation}
X_{4j+r-1}=\psi^{-1}q^j s_r,\qquad
 Y_{4j+r-1}=\psi q^{-j}t_r.
\label{iv:k101:eq:FO.8}
\end{equation}
Every integer index, Tate unit and Cartier ratio is included.

\paragraph{Exact common refinement on the \(\chi\)-unit overlap.}\phantomsection\label{iv:k101:part:FO.2}

Intersect every triangle of \eqref{iv:k101:eq:FO.3} with every triangle of
\eqref{iv:k101:eq:FO.4}. Exact rational clipping gives twenty-six
positive-area cells with twenty-three vertices. Their
interiors are disjoint, since each interior point lies
in one open triangle of each original partition. Their
union is \eqref{iv:k101:eq:FO.5} and their total area is four.

On each polygon edge insert every intersection vertex
lying on that edge. Orient every polygon counterclockwise, beginning at its
lexicographically least vertex. Among its convex ears whose closed
triangle contains no other boundary vertex, remove the one with
lexicographically least middle vertex; repeat until one triangle remains. This gives thirty-four
cones. A rational vertex \((x,y)\) is lifted to the
primitive integral multiple of \((x,1-x,y)\). Every common boundary subdivision is included, so these triangulations agree on shared edges.

Two further stellar insertions suffice:
\begin{equation}
(2,1,7),\qquad(1,2,5).
\label{iv:k101:eq:FO.9}
\end{equation}
For each ray the two containing determinant-two cones
are replaced by four determinant-one cones. The final
common fan has thirty-eight regular maximal cones.
Every interior two-face occurs twice; exposed faces
lie on the four sides of \eqref{iv:k101:eq:FO.5}. The lower face is
\(\langle A_0,C_0\rangle\), the upper face is precisely
\(S_3\langle A_0,C_0\rangle=\langle A_4,C_4\rangle\),
and both side chains remain unchanged.

The common-face property follows directly: intersections of the original cones give a common fan, the polygon subdivisions agree on every shared edge, and every stellar operation subdivides all cones containing the same ray.

For either parent ray matrix \(P\) and a regular child
matrix \(N\), the parent coordinate map has
monomial matrix
\begin{equation}
P^{-1}N.
\label{iv:k101:eq:FO.10}
\end{equation}
Every entry is a nonnegative integer. Both parent maps
are given by the displayed formula for every child and glue by the same torus
characters on common-face localizations.

In the grouped frame the complete coordinate formula is
\begin{equation}
y_i=(q^{-j}\psi)^{(P^{-1}e_V)_i}
       \prod_\nu z_\nu^{(P^{-1}N)_{i\nu}},
\label{iv:k101:eq:FO.11}
\end{equation}
where the period-index part of \(P\) already includes
\eqref{iv:k101:eq:FO.6}. Its inverse comparison retains \(q^j\psi^{-1}\).
The alternating parent already uses genuine \(V\).
The unit powers are precisely \(P^{-1}e_V\). These formulas
give the holomorphic maps, including the full
functions on the source graph.

Both maps are proper over their parent charts. Indeed,
a parent arc\textquotesingle s torus valuation lies in the parent cone
and hence in one of the finitely many child cones.
\eqref{iv:k101:eq:FO.10} extends its characters there. Two extensions
agree by the common-face localization. Applying the
same argument on the face of the generic orbit also
treats arcs whose generic point lies on a boundary
stratum. The finite glued chart map is separated and
satisfies this valuative criterion. Thus it is the
proper common modification.

\paragraph{Extension through the fourth-root quotient.}\phantomsection\label{iv:k101:part:FO.3}

In the selected \(q\)-unit neighbourhood \(\chi\) is a
unit, so the fourth-root action has no stabilizer
there. Toward the ordinary O/T corner use its quotient cocharacter lattice
\[
 N_{\rm phys}=\mathbb Z^4+\mathbb Z(1,-1,0,0)/4
\]
with basis and dual invariant characters
\begin{equation}
((1,-1,0,0)/4,e_\eta,e_v,e_V),\qquad
 (T_0,T_1,T_2,T_3)=(\chi^4,\chi\eta,v,V).
\label{iv:k101:eq:FO.12}
\end{equation}
Embed a common ray as \((0,\eta,v,V)\) and adjoin
\begin{equation}
E=(4,1,0,0).
\label{iv:k101:eq:FO.13}
\end{equation}
Coning each of the thirty-eight common three-cones
with \(E\) gives thirty-eight four-cones of
determinant four. Since \(E\) lies outside their
common hyperplane, coning preserves every intersection
face. Each four-cone is contained in both raw parents
obtained by coning \eqref{iv:k101:eq:FO.3} and \eqref{iv:k101:eq:FO.4}.
The second raw parent is the genuine-point-frame
extension of the grouped factor chart constructed
by this coning. On the \(\chi\)-unit overlap
\eqref{iv:k101:eq:FO.11} identifies it with the existing selected
chart. The function \(\psi\) is used on its
source-chart domain; no Tate frame is
required on an ordinary chart outside that domain.

The source period on this lattice is
\begin{equation}
S_4=
 \begin{pmatrix}
 1&0&0&0\\0&1&0&0\\0&0&1&0\\-1&4&4&1
 \end{pmatrix}.
\label{iv:k101:eq:FO.14}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:MFb}
\endgroup
\end{equation}
The period width of \(r\) is
\(-r_0+4r_1+4r_2\). The construction inserts every period
image whose last coordinate lies between zero and
this width.

All regularization occurs in \(N_{\rm phys}\). Order each cone by sorting its primitive columns lexicographically
and exchanging its last two columns when its determinant is negative.
Choose the lexicographically first cone with determinant greater than
one. Enumerate its residue group from the fractional parts of the
columns of its inverse matrix. For each nonzero residue, form the
integral ray and divide by the positive gcd of its coordinates. For
its coordinate vector \(q\) in the chosen cone, choose the least tuple
\((\max q_i,\sum q_i,\text{ray},q)\)
in lexicographic order. This is the next primitive ray. Every containing cone is
subdivided, with all its period translates. The
calculation checks that each cone has at most one
nontrivial centre from a given period orbit and that
each positive coordinate of that centre is strictly
less than one. Every new determinant therefore strictly
decreases. Fifty-two periodic stellar steps give
two hundred thirty-eight cones of determinant \(+1\).

Every new quotient ray has positive first coordinate.
The entire restriction to the \(\chi\)-unit open
therefore stays unchanged: the complete three-face list
in the first-coordinate-zero hyperplane is exactly the
thirty-eight-cone fan of \hyperref[iv:k101:part:FO.2]{the common refinement}. There are four period
facets on each side, paired exactly by \eqref{iv:k101:eq:FO.14}.

Here are the maps to both original coarse quotients.
For a raw parent \(P\), its four cover weights are
\begin{equation}
4P^{-1}(1,0,0,0)^t\pmod4.
\label{iv:k101:eq:FO.15}
\end{equation}
List all nonnegative \(a\) with \(1\le|a|\le4\) and
weight zero. They generate its invariant polynomial
ring. To see this, order the factors in a larger
invariant monomial; among five successive partial
sums in \(\mathbb Z/4\), two agree, giving an invariant
block of at most four factors. Remove the block and
repeat. For every child \(N\), the full invariant
coordinate arrow is
\begin{equation}
x^a=\prod_\nu z_\nu^{(a^tP^{-1}N)_\nu}.
\label{iv:k101:eq:FO.16}
\end{equation}
Every exponent is nonnegative integral, with complete
rows given by this formula for both parents. Relations hold on the
dense quotient torus and thus on the whole chart.
The maps glue by their common characters and are
proper by the support and common-face criterion
proved in \hyperref[iv:k101:part:FO.2]{the common refinement}.

This is a common quotient extension of the
two factor orders. The ordinary-only refinement below has fifty-two cones and its
stated single-parent maps.  The common refinement has 238 regular
cones and both parent maps; their restrictions agree through the
printed character and unit transformations.

\paragraph{Full source, Cartier, period and volume arrows.}\phantomsection\label{iv:k101:part:FO.4}

The cover period is
\begin{equation}
(\eta,v,V)\longmapsto
 (\eta c_b,v/c_b,{\cal C}(\eta v)^4V),\qquad
 {\cal C}=\lambda H\mathcal B_{a,b}.
\label{iv:k101:eq:FO.17}
\end{equation}
These are the full chord and genuine Hom functions
of \hyperref[iv:k101:part:EIR.1]{the root and cap construction} and \hyperref[iv:k101:part:EI.1]{the source and Cartier construction} at their intermediate source
points. On the invariant torus it becomes
\begin{equation}
(T_0,T_1,T_2,T_3)\longmapsto
 (T_0,c_bT_1,c_b^{-1}T_2,
      {\cal C}T_1^4T_2^4T_0^{-1}T_3).
\label{iv:k101:eq:FO.18}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:MFc}
\endgroup
\end{equation}
For a regular child \(N\), the target is \(S_4N\).
The corresponding coordinates have identity monomial
map and the unit exponent vectors
\begin{equation}
(S_4N)^{-1}(0,1,-1,0)^t\quad\text{for }c_b,\qquad
 (S_4N)^{-1}(0,0,0,1)^t\quad\text{for }{\cal C}.
\label{iv:k101:eq:FO.19}
\end{equation}
Substitution recovers \eqref{iv:k101:eq:FO.18} exactly; the inverse
uses the carried inverse source arrow and units.
The grouped frame formula \eqref{iv:k101:eq:FO.11} is transported with
the target value of \(\psi\) and the quotient
\(q^{j+1}/q^j\). Both factors remain full functions.

The fourth-root source action and its point coefficient
give the quotient lattice \eqref{iv:k101:eq:FO.12}. On the selected
\(\chi\)-unit charts its representative continues to
the next of the four selected branch neighbourhoods.
The exact source/theta functions carry \eqref{iv:k101:eq:FO.11} through
that arrow. No finite-root division section is used
on this ordinary overlap.

The physical circle is \((0,0,0,1)\), with chart weights
\begin{equation}
N^{-1}(0,0,0,1)^t.
\label{iv:k101:eq:FO.20}
\end{equation}
The original base functions are
\begin{equation}
\epsilon=T_1T_2,\quad q_{\rm new}=T_0,\quad
 \sigma^4=T_1^4T_2^4/T_0,\quad
 t_o=d(\epsilon)^{-3}\sigma^4.
\label{iv:k101:eq:FO.21}
\end{equation}
Their nonnegative exponent rows satisfy
\(q_{\rm new}\sigma^4=\epsilon^4\) in every chart.

The original marked-family form is
\eqref{iv:k101:eq:MFf}.
Since the last wedge is \(\epsilon/4\) times the
invariant logarithmic volume, the original form has
logarithmic character \((-1,5,4,0)\), with full unit
\(2d^{-2}u_{O/T}\) in that logarithmic frame.
On an oriented regular child its orders are
\begin{equation}
(-1,5,4,0)N-(1,1,1,1).
\label{iv:k101:eq:FO.23}
\end{equation}
Together with the local-frame character these give every original
volume order and physical weight.  The full derivative square is
\begin{equation}
J_b=1+\eta\partial_\eta\log c_b-v\partial_v\log c_b,
 \qquad u_{\rm source}=u_{\rm target}c_bJ_b.
\label{iv:k101:eq:FO.24}
\end{equation}
Thus \(\eta^4v^3u\) transforms by the inverse source
Jacobian. In \eqref{iv:k101:eq:FO.11}, \(d\log(q^{-j}\psi)\) is a
source/base one-form; its wedge with the three
source/base differentials is zero. This proves the
complete determinant-frame square including the
full \(q^j,\psi,c_b,\mathcal B\) factors.

There are two analytic O/T copies of this local
common template. The physical \(B\) exchanges them
and shifts the index by four; the fourth-root
generator fixes each centre separately. Period
faces therefore glue crosswise, retaining the \(u_O/u_T,c_b\) factors. The separate two-torsion pair
has its own fixed-ideal \(\mu_2\) resolution. The
local cone count alone is not used for a global
fixed-component count.

\paragraph{The complete native and cap overlap.}\phantomsection\label{iv:k101:part:FO.5}

The construction has twenty-six intersection cells, thirty-eight regular common three-cones and 238 regular common quotient four-cones.  The selected extension below has thirty-nine regular charts.  Its complete cone, parent, period and coefficient maps are the formulas above.

These maps give the common factor-order interface.
The native \(I_2\) O/T graphs match by
\(\eta_e=\chi\eta,\ b_e=\chi\bar Y,\
\epsilon=\chi\sigma\), with the complete line
powers \(X_k=\chi^kA_k,\ Y_k=\chi^{-k-1}B_k\).
The original cap remains on its large-\(\sigma\)
domain, with word \(AB^{j_\gamma}\) and all period, Cartier and reference cochains of \hyperref[iv:k101:part:EIR.1]{the root and cap construction}. Those
domain and closing maps are unchanged by this
common modification.

\paragraph{Extension to the full selected nine-factor chart.}\phantomsection\label{iv:k101:part:FO.6}

The common \(q\)-unit interface extends through the
selected \(q=0\) chart. Use the integral
lattice ordered as \((\eta,v,q,V_\theta)\), and set
\begin{equation}
\iota(\eta,v,V)=(\eta,v,0,V),\qquad
 Q_0=(0,0,1,0),\quad Q_1=(0,0,1,1).
\label{iv:k101:eq:FO.25}
\end{equation}
Cone each of the thirty-eight common three-cones
with \(Q_0\), and add
\begin{equation}
\langle\iota(A_4),\iota(C_4),Q_0,Q_1\rangle.
\label{iv:k101:eq:FO.26}
\end{equation}
These thirty-nine cones have determinant one.
They refine the nine-factor parent:
the first thirty-eight refine its eight
\(\eta\)- and \(v\)-factor cones; \eqref{iv:k101:eq:FO.26}
is its unchanged final \(q\)-factor cone.
Their support is
\begin{equation}
\eta,v,q\ge0,\qquad0\le V_\theta\le4\eta+4v+q.
\label{iv:k101:eq:FO.27}
\end{equation}
The intersection of \eqref{iv:k101:eq:FO.26} with the lower region
is \(\langle\iota(A_4),\iota(C_4),Q_0\rangle\).
Thus every common face is included. The period is
\begin{equation}
(\eta,v,q,V_\theta)\longmapsto
     (\eta,v,q,V_\theta+4\eta+4v+q).
\label{iv:k101:eq:FO.28}
\end{equation}
It carries the lower face
\(\langle\iota(A_0),\iota(C_0),Q_0\rangle\)
onto the upper face
\(\langle\iota(A_4),\iota(C_4),Q_1\rangle\).
On the \(q\)-unit open the complete face set
with zero \(q\)-coordinate is the same
thirty-eight-cone fan. These assertions and
every nonnegative integral map to the
nine-factor parent follow by multiplying the inverse parent matrix by each child matrix.

Here \(V_\theta=\psi V\) is the point-theta coordinate. The period-index
factor \((\sigma^4q)^{-j}\) is included
in \eqref{iv:k101:eq:FO.28}. Consequently \(q^j\) is a monomial period factor at \(q=0\); only on
the stated \(q\)-unit overlap does it enter
\eqref{iv:k101:eq:FO.7}--\eqref{iv:k101:eq:FO.11} as an invertible function.

The full ordinary and selected Hom factors satisfy
\begin{equation}
\beta(p)=\mathcal B(p)\frac{\psi(T_b p)}{\psi(p)},\qquad
 q=\kappa H,\qquad C_{\rm sel}=\lambda\beta/\kappa.
\label{iv:k101:eq:FO.29}
\end{equation}
Substitute \(\psi=f_{P^a}/r_a\) into the
two complete Cartier ratios to verify this:
\[
 \mathcal B=\sigma^{-6}\bar B\,\frac{r_a(T_b p)}{r_a(p)},
 \qquad
 \beta=\sigma^{-6}\bar B\,
             \frac{f_{P^a}(T_b p)}{f_{P^a}(p)}.
\]
Thus the entire selected reset is
\begin{equation}
(\eta,v,q,V_\theta)\longmapsto
 (\eta c_b,v/c_b,q,C_{\rm sel}(\eta v)^4qV_\theta).
\label{iv:k101:eq:FO.30}
\end{equation}
Its source- and line-unit vectors are the inverse
target matrix applied to \((1,-1,0,0)\) and
\((0,0,0,1)\), respectively. These formulas apply to all thirty-nine charts. Equations
\eqref{iv:k101:eq:FO.29}--\eqref{iv:k101:eq:FO.30} make the ordinary/grouped/selected
square commute with the complete \(q^j,\psi\)
factors.

The source implicit coordinate \(\chi(\sigma,q)\)
has an extending nonzero derivative \(\chi_q\)
on the chosen selected neighbourhood. At its
centre \(H_\chi=-4\chi^3\) and
\(q_\chi=\kappa H_\chi\), so
\(\chi_q=-1/(4\kappa\chi^3)\), a unit.
The full derivative function enters the
original marked volume:
\begin{equation}
2\Omega_o\wedge d\epsilon\wedge d\log V_\theta
 =8\eta^4v^3d^{-2}u\,\chi_q\,
     d\eta\wedge dv\wedge dq\wedge d\log V_\theta.
\label{iv:k101:eq:FO.31}
\end{equation}
Indeed \(d\sigma=v\,d\eta+\eta\,dv\), so the
\(\chi_\sigma d\sigma\) term vanishes in
\eqref{iv:k101:eq:FO.22}; moving \(dq\) past \(d\eta,dv\)
makes two transpositions. Its logarithmic
character is \((5,4,1,0)\), and its ray orders are
\((5,4,1,0)N-(1,1,1,1)\).
The full unit is \(8d^{-2}u\chi_q\).
This formula gives the order on every primitive ray. \eqref{iv:k101:eq:FO.24} and the
full differential of \eqref{iv:k101:eq:FO.29} retain their
determinant-frame square.

All added modification centres have
\(\eta v=0\), hence \(\epsilon=0\).
The selected punctured family and its
physical closing are preserved through
the displayed inverse monomial and unit
maps. This adds the full selected chart
to the local common interface without
assigning a global characteristic number.

The ordinary fourth-root quotient also has the following complete local refinement.  It is compared with the common refinement by the same invariant characters and full coefficient maps.

On the O/T graph the ordinary line equation is
\[
 X_jY_j=\eta v,\qquad V_{\rm phys}=(\eta v)^jX_j.
\]
The fourth-root action has weights \((1,-1,0,j)\) on
\((\chi,\eta,v,X_j)\). The displayed map to \(V_{\rm phys}\) is an integral torus character change; it sends this weight vector to \((1,-1,0,0)\). Thus every integer \(j\) is carried to the same physical cocharacter lattice
\[
 N_{\rm phys}=\mathbb Z^4+
       \mathbb Z(1,-1,0,0)/4.
\]
In the basis \(((1,-1,0,0)/4,e_\eta,e_v,e_V)\), its dual invariant torus characters are
\[
 T_0=\chi^4,\quad T_1=\chi\eta,\quad T_2=v,\quad T_3=V_{\rm phys}.
\]
The kernel of the map from the original torus to this invariant torus is exactly the specified \(\mu_4\): \(T_0\) first forces the fourth-root phase of \(\chi\), \(T_1\) forces its inverse phase on \(\eta\), and \(T_2,T_3\) are fixed. The comparison therefore identifies the finite quotient torus and its integral lattice.

Put
\[
 E=(4,1,0,0),\qquad A_j=(0,1,0,j),\qquad C_j=(0,0,1,j).
\]
For each \(j=0,1,2,3\), the two quotient cones are
\begin{equation}
\langle E,C_j,A_{j+1},A_j\rangle,\qquad
 \langle E,A_{j+1},C_{j+1},C_j\rangle.
\label{iv:k101:eq:MFa}
\end{equation}
Their displayed cover coordinate orders are respectively
\((\chi,v,s,t)\) and \((\chi,\eta,s,t)\). These cones follow by substituting the two equations in \eqref{iv:k101:eq:SIT.25}. Their absolute determinants in \(N_{\rm phys}\) are four. The physical circle cocharacter is \((0,0,0,1)\).

The source reset carries \(j\) to \(j+4\). On \(N_{\rm phys}\) its exact matrix is
\eqref{iv:k101:eq:FO.14}.
The full torus map, including the source unit and the entire Hom unit, is
\eqref{iv:k101:eq:FO.18}
where \(c_b\) is the O/T chord unit of \eqref{iv:k101:eq:SIT.20} and
\({\cal C}=\lambda H\mathcal B_{a,b}\) is the genuine-frame Hom unit of \eqref{iv:k101:eq:EIR.53} on this \(H\)-unit patch. Both functions, with all their arguments, are included. Their \(\mu_4\)-invariance is part of those preceding exact source/line arrows.

In cover valuation coordinates, write \(u=x_\eta+x_v\). The two cones for a fixed \(j\) partition
\(ju\le x_V\le(j+1)u\), \(x_\chi,x_\eta,x_v\ge0\), at
\(x_V=ju+x_\eta\). Thus the eight cones in \eqref{iv:k101:eq:MFa} form a fan, with disjoint interiors, on the strip \(0\le x_V\le4u\). Matrix \eqref{iv:k101:eq:MFb} identifies its two period faces. Its extensions by all powers of \(S\) are the line-chain fan.

For each nonregular cone in \(N_{\rm phys}\), enumerate the exact
residue group.  A nonzero residue in the half-open fundamental
parallelepiped gives an integral ray; divide by its positive common
divisor to make it primitive.  Insert every periodic image in the strip
and subdivide every containing cone.  Each changed determinant strictly
decreases.  This is the same finite multiset argument as for the common
refinement, applied in dimension four.

For \eqref{iv:k101:eq:MFa} the complete calculation uses fourteen such insertions and gives fifty-two cones of determinant \(+1\), after the recorded column permutations. There are four three-faces in each of the two period boundaries, and \eqref{iv:k101:eq:MFb} carries one face set to the other exactly. 

For each ordinary parent with cover weights \(w=(w_1,\ldots,w_4)\),
use the invariant generators
\[
 a_i\ge0,\quad1\le\sum a_i\le4,\quad\sum w_ia_i=0\pmod4.
\]
Their generation is the same partial-sum argument in
\hyperref[iv:k101:part:FO.3]{the quotient construction}: its hypotheses
are the four cover coordinates and this same order-four character.

Let \(P_C\) be the four-column matrix of the parent rays, in the cover coordinate order in \eqref{iv:k101:eq:MFa}, and let \(N_C\) be the unimodular ray matrix of a child cone. Each listed invariant monomial pulls back to
\begin{equation}
x^a=\theta^{\,a^tP_C^{-1}N_C}.
\label{iv:k101:eq:MFd}
\end{equation}
All entries of every exponent row in \eqref{iv:k101:eq:MFd} are nonnegative integers; the formula gives the complete row on each of the fifty-two charts. Their relations hold because they hold on the dense quotient torus. Thus \eqref{iv:k101:eq:MFd} defines a holomorphic morphism to the affine finite quotient. The maps glue by their common torus characters. They are proper over each parent affine cone because the child cones are a finite subdivision with the same support. Each child chart is smooth because its determinant in the quotient lattice is one.

The exact base functions are
\[
 \epsilon=T_1T_2,\qquad q_{\rm new}=T_0,\qquad
 \sigma^4=T_1^4T_2^4/T_0.
\]
Their exponent rows are nonnegative on every child cone by the displayed character formula. They satisfy
\(q_{\rm new}\sigma^4=\epsilon^4\) identically. The complete original base unit \(d^{-3}\) is inserted in \(t_{\rm original}=d^{-3}\sigma^4\) as in \eqref{iv:k101:eq:EIR.32}.

For a cone \(N_C\), the translated target cone is \(SN_C\).
Formula \eqref{iv:k101:eq:MFc} lifts to its chart by the source-unit exponent vector
\((SN_C)^{-1}(0,1,-1,0)^t\) and the Hom-unit vector
\((SN_C)^{-1}(0,0,0,1)^t\); both are integral because the target cone is unimodular.
The monomial matrix for this particular translated target is the identity. Substitution recovers \eqref{iv:k101:eq:MFc} exactly. Thus the full source unit and the full point-line coefficient lift through the resolution, with their target chart.

The specified local canonical frame on the cover is
\[
 d\chi\wedge d\eta\wedge dv\wedge dV_{\rm phys}/V_{\rm phys}
 =\frac{\epsilon}{4}\,
   d\log T_0\wedge d\log T_1\wedge d\log T_2\wedge d\log T_3,
\]
with the displayed ordering. It is invariant under the fourth-root action. Its order on a primitive child ray \(r\) is
\[
 (0,1,1,0)\cdot r-1.
\]
The displayed integers and physical weights \(N_C^{-1}(0,0,0,1)^t\)
give the divisor of this local frame.  The following source-volume
identity carries it to the original marked-family frame with its full
derivative unit.  The finite-chart Stokes argument below uses that
boundary frame.

The original cap groupoid word \(AB^{j_\gamma}\), its four-sector
continuation and the full annular reference are carried unchanged on
the cap domain.  The original determinant comparison is the source
calculation immediately below.

\paragraph{Exact comparison to the original marked-family volume.}\phantomsection\label{iv:k101:part:volume}

We now compare the preceding local frame to the original source-family form, using the marked parameter \(\epsilon=\chi\sigma\). The comparison uses the source morphism
\[
 x_o=\sigma^2d^{-2}\bar X,\qquad
 y_o=\sigma^3d^{-3}\bar Y,\qquad
 t_o=\sigma^4d^{-3},\qquad d=1-3\epsilon^2.
\]
Put \(\Omega_o=dx_o\wedge dt_o/(2y_o)\), and
\(\bar\omega=d\bar X/(2\bar Y)\) relative to \((\chi,\sigma)\).
Terms containing \(d\epsilon\) drop out of its wedge with \(d\epsilon\).
Direct differentiation therefore gives
\begin{equation}
2\Omega_o\wedge d\epsilon
 =8\sigma^3d^{-2}\,
       d\chi\wedge\bar\omega\wedge d\sigma.
\label{iv:k101:eq:MFe}
\end{equation}
The sign is positive in the displayed order: the conversion from
\(d\eta\wedge d\sigma\wedge d\chi\) to
\(d\chi\wedge d\eta\wedge d\sigma\) makes two transpositions.

At O use \(\eta=-\bar X/\bar Y\), \(U=\eta^2\bar X\).
Its equation and exact relative differential unit are
\[
 1=U+a_2\eta^2+d\eta^4/U+\sigma^2\eta^6/U^2,\qquad
 \bar\omega=u_O\,d\eta,\qquad
 u_O=1-\frac{\eta U_\eta}{2U}
     =\frac{U^2}{U^3-dU\eta^4-2\sigma^2\eta^6}.
\]
The last identity follows by differentiating the displayed implicit
equation; its denominator and \(U\) are units on the specified O chart.
At T use \(\eta=\bar Y\). Differentiating the cubic gives
\[
 \bar\omega=u_T\,d\eta,\qquad
 u_T=(d+2a_2\bar X+3\bar X^2)^{-1}.
\]
It is a unit on the T chart. Both units have value one at the central section, and the exact rational functions are included.

Substitute the source graph \(\sigma=\eta v\) into \eqref{iv:k101:eq:MFe}. The
original point-line coefficient differs from the genuine coefficient
only by its source/Cartier function; its logarithmic
differential adds a source/base one-form, whose wedge with the three
source/base differentials is zero. Consequently the full four-form is
\begin{equation}
2\Omega_o\wedge d\epsilon\wedge d\log V_{\rm phys}
 =8\eta^4v^3d^{-2}u_{O/T}\,
    d\chi\wedge d\eta\wedge dv\wedge d\log V_{\rm phys}.
\label{iv:k101:eq:MFf}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FO.22}
\endgroup
\end{equation}
This is the morphism between the original and local determinant
frames. Its monomial factor in the invariant torus is
\(\eta^4v^3=T_0^{-1}T_1^4T_2^3\). The original marked-family
volume therefore has character \((-1,5,4,0)\), and its order on a
primitive ray \(r\) is
\[
 (-1,5,4,0)\cdot r-1.
\]
These original orders, the local-frame orders and their nonnegative
difference are obtained from the two displayed character rows.  The
full unit in \eqref{iv:k101:eq:MFf} remains in their determinant-line comparison.

The source reset also retains its differential unit. For
\((\eta,v)\mapsto(\eta c_b,v/c_b)\), its exact Jacobian is
\[
 J_b=1+\eta\,\partial_\eta\log c_b
          -v\,\partial_v\log c_b.
\]
Translation preserves the invariant elliptic differential, so
\[
 u_{\rm source}=u_{\rm target}\,c_bJ_b.
\]
This equality also follows by restricting the differential of
\(\eta c_b\) to \(d\sigma=0\). Hence
\[
 (\eta c_b)^4(v/c_b)^3u_{\rm target}J_b
       =\eta^4v^3u_{\rm source}.
\]
It proves the full determinant-frame square under \eqref{iv:k101:eq:MFc}, including the
derivative of the entire source unit. The logarithmic derivative of
the line Hom coefficient contributes only the source/base terms
already annihilated in \eqref{iv:k101:eq:MFf}. No global unit cocycle is set to one.

All these forms use the marked coordinate \(\epsilon\). Changing the
parameter to \(r=\epsilon^2(3\epsilon^2-2)/d^2\) multiplies \eqref{iv:k101:eq:MFe} by
the derivative \(dr/d\epsilon\); the displayed forms use the marked \(\epsilon\)-coordinate.

\paragraph{The two characteristic polynomials.}\phantomsection\label{iv:k101:part:FP.1}\label{iv:k101:part:characteristics}

Write \((k_U,\ell_U)\) for the cubic and Pontryagin-linear
integrals of the positive-hyperplane line U, with the same
inner boundary orientation as \hyperref[iv:k101:part:SS.5]{the strict-surface calculation} and \eqref{iv:k101:eq:MC.24}. For an isolated
point with the four nonzero integral weights \(w_i\),
the weighted link formulas are
\begin{equation}
k_U=\frac1{\prod_iw_i},\qquad
 \ell_U=\frac{\sum_iw_i^2}{\prod_iw_i}.
\label{iv:k101:eq:FP.1}
\end{equation}
For a compact fixed curve \(\mathbf P^1\), let the
three normal lines have weights \(w_i\) and degrees \(d_i\)
in their common normal-ray order. Expanding the
equivariant Euler denominator gives
\begin{equation}
k_U=-\frac{\sum_i d_i/w_i}{\prod_iw_i},\qquad
 \ell_U=\frac{2\sum_iw_id_i-
                   (\sum_iw_i^2)(\sum_i d_i/w_i)}{\prod_iw_i}.
\label{iv:k101:eq:FP.2}
\end{equation}
Indeed in a formal variable u the normal denominator is
\(\prod_i(w_iu+d_i)\). The coefficient needed from
\(u^3/\prod_i(w_iu+d_i)\) is its term of degree one on
the curve, namely the first expression in \eqref{iv:k101:eq:FP.2}. For
the second expression the numerator is
\(u\sum_i(w_iu+d_i)^2\); the tangent Pontryagin class
of the curve has degree four and restricts to zero.
Multiplying out the degree-one terms gives the displayed
numerator exactly. Thus the finite weight denominators
are included separately in both integrals.

On a fixed surface with negative and positive normal
lines \(N_-,N_+\), put
\[
 A=c_1(N_-),\quad B=c_1(N_+),\quad
 a_2=\int A^2,\quad a b=\int AB,\quad b_2=\int B^2,
 \quad p=\int p_1(TF).
\]
The positive spinor is \(\overline{N_-}\oplus N_+\),
with \(c_1=B-A\) and \(c_2=-AB\). \eqref{iv:k101:eq:MC.24}\textquotesingle s full
projective-bundle calculation therefore gives
\begin{equation}
k_U=-(a_2-a b+b_2),\qquad
 \ell_U=-(p+a_2+2a b+b_2).
\label{iv:k101:eq:FP.3}
\end{equation}
In each of \eqref{iv:k101:eq:FP.1}--\eqref{iv:k101:eq:FP.3} the combination
\((4k_U-\ell_U)/24\) agrees with the local normal-link expression of \hyperref[iv:k57:part:stokes]{the Stokes calculation}, through these explicit polynomial identities.

\paragraph{Source-copy labels in the global assembly.}\phantomsection\label{iv:k101:part:source-copies}

The fifty-two-cone fan is one local O/T template. There are two analytic source-chart copies, one at O and one at T, in the range \(j=0,1,2,3\). The B map exchanges those source centres while shifting j by four, so the period-face arrows glue the two copies crosswise and retain their full \(c_b\) and \(u_O/u_T\) factors. The fourth-root generator fixes O and T separately. No global chart or fixed-component count is obtained by treating the template as one copy of both source centres. The two additional two-torsion points and their order-two stabilizers are treated in the separate \(\mu_2\) proof.

The following non-O/T finite strata are attached through the source, point-line, deck and determinant arrows; their compact normal contributions are included below.

On the good ordinary source
\[
 \bar Y^2=\bar X^3+a_2\bar X^2+d\bar X+\sigma^2,\qquad
 a_2=\varphi(\epsilon)\chi^2,\quad d=1-3\epsilon^2,\quad
 \epsilon=\chi\sigma,
\]
the central points \((\bar X,\bar Y)=(i,0),(-i,0)\) are exchanged by
the fourth-root map
\[
 (\chi,\sigma,\bar X,\bar Y)\mapsto
       (i\chi,-i\sigma,-\bar X,-i\bar Y).
\]
Its square fixes these two points. The derivative of the cubic with
respect to \(\bar X\) is \(-2\) there. Consequently
\((\chi,\sigma,\zeta=\bar Y)\) are analytic coordinates in two
neighbourhoods, with \(\bar X\) the unique local implicit root.
The fourth-root map exchanges the two neighbourhoods by the displayed
formula, and its square is
\((\chi,\sigma,\zeta)\mapsto(-\chi,-\sigma,-\zeta)\).

Here \(\bar X\) is a unit, so the pullback of the original source blowup
ideal \((x_o,y_o,t_o)\) is \((\sigma^2)\). Its morphism to the
resolved original source uses
\[
 t_o/x_o=\sigma^2/(d\bar X),\qquad
 y_o/x_o=\sigma\zeta/(d\bar X).
\]
No O/T section graph is inserted at these points.

Use the ordinary line chart
\[
 X_jY_j=\sigma,\qquad V_{\rm phys}=\sigma^jX_j.
\]
The four free coordinates are \((\chi,\zeta,X_j,Y_j)\). The full
fourth-root arrow, from one source neighbourhood to the other, has
weights \((1,-1,j,-j-1)\) modulo four. Its square has weights
\((1,1,j,j+1)\) modulo two: three coordinates are odd and one is
fixed. For even \(j\) the fixed coordinate is \(X_j\), and the fixed-stratum ideal is
\[
 I_j=(\chi,\zeta,Y_j).
\]
For odd \(j\) it is \(Y_j\), and \(I_j=(\chi,\zeta,X_j)\).

\paragraph{The proper quotient resolution and its complete polynomial maps.}\phantomsection\label{iv:k101:part:mu2-resolution}\label{iv:k101:part:quotient}

Write the three odd coordinates as \(w_1,w_2,w_3\) and the fixed
coordinate as \(u\). Blow up the ideal
\((w_1,w_2,w_3)\) on the cover. On its \(a\)-th chart write
\[
 w_a=t,\qquad w_b=t z_b,\qquad w_c=t z_c.
\]
The involution fixes \(u,z_b,z_c\) and sends \(t\) to \(-t\).
The quotient chart therefore has the four smooth coordinates
\[
 (\rho=t^2,z_b,z_c,u).
\]
Its map to the original coarse quotient sends every quadratic
invariant to
\[
 w_iw_k=\rho z_i z_k,\qquad z_a=1,
\]
and retains \(u\). These six quadratic invariants and \(u\)
generate the whole invariant ring: every invariant monomial has even
total degree in the three odd variables, so it is a product of such
pairs and a power of \(u\).

The charts glue by the arrows
\[
 \rho_b=\rho_a z_b^2,\qquad
 z_a^{(b)}=z_b^{-1},\qquad
 z_c^{(b)}=z_c/z_b.
\]
In particular, their exceptional divisor is the projective plane of
the odd directions with its square radial transition, over the
unchanged \(u\)-axis.

This quotient is also the blowup of the coarse ideal generated
by the six quadratics. Indeed the second Veronese subalgebra of
the cover Rees algebra has degree \(n\) part \(I_j^{2n}\).
Its invariant part consists exactly of invariant monomials whose total
degree in the three odd coordinates is at least \(2n\), which is the \(n\)-th power of the quadratic
ideal in the invariant ring. Passing to Proj gives the displayed
coarse blowup. This proves properness and the comparison to the given
finite quotient.

In the quotient lattice insert the primitive half-sum of the three
odd coordinate rays.  Each of the three child cones has determinant
one.  The full invariant generators are the six quadratics
\(w_iw_k\), \(1\le i\le k\le3\), and the neutral coordinate \(u\).
In each pivot chart their displayed monomial expressions have
nonnegative integer exponents.  Applying this construction to all four
values of \(j\bmod4\) gives twelve charts, with the complete
fourth-root phases and physical weights determined below.

\paragraph{The entire source and line map lifts through this blowup.}\phantomsection\label{iv:k101:part:mu2-lift}

The full primitive \(-G\) chord on this source has the exact expressions
\begin{equation}
\bar X'=\frac d{\bar X}
          +\frac{2\sigma(\zeta+\sigma)}{\bar X^2},\qquad
 \zeta'=-\frac{\bar X'}{\bar X}\,\zeta
              +\left(1-\frac{\bar X'}{\bar X}\right)\sigma.
\label{iv:k101:eq:M2a}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:ASI.2}
\endgroup
\end{equation}
They follow by substituting the cubic into the chord slope
\((\zeta+\sigma)/\bar X\). Both \(\bar X\) and \(\bar X'\) are
units on the chosen two neighbourhoods. Thus
\[
 \zeta'=A_b\zeta+B_b\sigma
\]
has a full holomorphic unit \(A_b\). For \(b=1\), its two exact
coefficients are those in \eqref{iv:k101:eq:M2a}. For \(b=3\), compose \eqref{iv:k101:eq:M2a} three
times: the new \(A_b\) is the product of the three carried
coefficients, and \(B_b\) is the corresponding three-term
composition, with each coefficient evaluated at its intermediate source point. This retains the complete functions.
They are invariant under the involution; the displayed fourth-root
arrow transports them to the coefficients in the other neighbourhood.

Let \({\cal C}=\lambda H\mathcal B_{a,b}\) be the entire genuine
point-line unit from \eqref{iv:k101:eq:EIR.53}. The line reset is
\[
 j\mapsto j+4,\qquad
 X_j\mapsto{\cal C}X_j,\quad
 Y_j\mapsto{\cal C}^{-1}Y_j.
\]
For even \(j\), the induced map on the ordered generators of \(I_j\) is
\begin{equation}
\begin{pmatrix}\chi\\\zeta\\Y_j\end{pmatrix}
 \longmapsto
 \begin{pmatrix}
 1&0&0\\0&A_b&B_bX_j\\0&0&{\cal C}^{-1}
 \end{pmatrix}
 \begin{pmatrix}\chi\\\zeta\\Y_j\end{pmatrix}.
\label{iv:k101:eq:M2b}
\end{equation}
Its determinant is \(A_b{\cal C}^{-1}\), a unit. For odd \(j\)
replace \(Y_j\) by \(X_j\), replace the off-diagonal entry by
\(B_bY_j\), and replace the final diagonal entry by \({\cal C}\).
For the even chart the inverse matrix, at the recovered source point, is
\[
 \begin{pmatrix}
 1&0&0\\0&A_b^{-1}&-A_b^{-1}B_bX_j\mathcal C\\
 0&0&\mathcal C
 \end{pmatrix}.
\]
For the odd chart it is
\[
 \begin{pmatrix}
 1&0&0\\0&A_b^{-1}&-A_b^{-1}B_bY_j\mathcal C^{-1}\\
 0&0&\mathcal C^{-1}
\end{pmatrix}.
\]
Multiplication in both orders gives the identity; the source point is
recovered by the \(+bG\) chord and reciprocal line arrow. These maps
prove equality of the pulled-back ideals.

Here is its complete chart lift, including the nonmonomial source
mixing. Let \(M\) be the appropriate matrix in \eqref{iv:k101:eq:M2b} and let
\(w=t z\), with \(z_a=1\), be a source blowup chart. Put
\(L=M z\), with every coefficient evaluated at the source
coordinates. On a target chart with \(L_\beta\ne0\), the quotient
map is
\begin{equation}
\rho'=\rho L_\beta^2,\qquad
 z'_\gamma=L_\gamma/L_\beta.
\label{iv:k101:eq:ASI.3}
\end{equation}
The neutral coordinate has its entire factor
\({\cal C}\) or \({\cal C}^{-1}\). The coefficients are invariant
under the involution and hence are holomorphic functions in the
quotient chart. Since \(M\) is invertible, these target domains
cover the image. Write \(K=M^{-1}z'\), evaluating \(M^{-1}\) after recovering the
source point by the inverse chord. On \(K_a\ne0\), the inverse in the
original \(a\)-pivot chart is
\[
 \rho=\rho'K_a^2,\qquad z_i=K_i/K_a.
\]
Indeed \(K=z/L_\beta\) and \(z_a=1\), so \(K_a=L_\beta^{-1}\).
The inverse neutral factor is the reciprocal of its forward factor.
These equalities prove both quotient-chart compositions.

The same ideal comparison applies on neighbouring line-chain charts:
on their nonzero-coordinate overlap, the two odd line
coordinates differ by the square of that nonzero
coordinate. Their fixed ideals and their Rees blowups agree through
that unit. The fourth-root arrow also preserves these ideals and
lifts by its explicit coordinate phases. If one source point is
chosen as the representative of the exchanged pair, the reset
closing is the \(\gamma^{-1}B\) representative change; its
fourth-root phases remain in the normal and line maps.

\paragraph{Original source-volume comparison.}\phantomsection\label{iv:k101:part:mu2-volume}

At these two source points the invariant differential is
\[
 \bar\omega=u\,d\zeta,\qquad
 u=(3\bar X^2+2a_2\bar X+d)^{-1}.
\]
Its central value at either point is \(-1/2\).
The original source scaling used in \eqref{iv:k101:eq:MFe} gives
\[
 2\Omega_o\wedge d\epsilon\wedge d\log V_{\rm phys}
 =8\sigma^3d^{-2}u\,
       d\chi\wedge d\zeta\wedge d\sigma\wedge d\log V_{\rm phys}.
\]
Directly from \(\sigma=X_jY_j\) and
\(V_{\rm phys}=(X_jY_j)^jX_j\),
\[
 d\sigma\wedge d\log V_{\rm phys}=-dX_j\wedge dY_j.
\]
Thus the complete original four-form in the displayed coordinate order is
\begin{equation}
-8(X_jY_j)^3d^{-2}u\,
 d\chi\wedge d\zeta\wedge dX_j\wedge dY_j,
 \qquad u=(3\bar X^2+2a_2\bar X+d)^{-1}.
\label{iv:k101:eq:ASI.4}
\end{equation}
The logarithmic character is \((1,1,4,4)\), which is invariant under
the full fourth-root arrow. In the oriented unimodular quotient
charts the lattice determinant gives the full unit
\(-4d^{-2}u\). Its exceptional ray has original marked-volume order two.
The character rows of \(\epsilon\), \(q_{\rm new}=\chi^4\) and
\(\sigma^4\) have nonnegative exponents in every child chart and obey
\(q_{\rm new}\sigma^4=\epsilon^4\).

The source-volume unit is transported by the full invariant
differential identity, including the derivative of \eqref{iv:k101:eq:M2a}; it is not
replaced by its central value. The global determinant line, its
relative framing, the physical finite-isotropy faces, and the
original cap word \(AB^{j_\gamma}\) remain in the global assembly
construction.  Its characteristic terms are evaluated through the
following explicit common-boundary and normal-line comparison.

\paragraph{The two compact stabilizer curves and their normal bundle.}\phantomsection\label{iv:k101:part:mu2-curves}

Keep the entire ordinary chain before taking its period quotient. Its
transition is
\[
 X_{j+1}=Y_j^{-1},\qquad Y_{j+1}=X_jY_j^2.
\]
At either of the two source points \(\bar X=\pm i,\bar Y=0\),
the order-two stabilizer fixes the \(Y_j\) axis for odd \(j\),
and the \(X_j\) axis for even \(j\). Consequently the compact
fixed curves are assembled from an odd chart \(j\) and its next
even chart \(j+1\). Write \(u=Y_j\) and \(u'=X_{j+1}\).
Their two affine axes glue by \(u'=u^{-1}\), giving an \(\mathbb P^1\). The odd normal coordinates satisfy
\begin{equation}
(\chi',\zeta',Y_{j+1})=(\chi,\zeta,u^2X_j).
\label{iv:k101:eq:MF2a}
\end{equation}
Here the source coordinates do not change: the chain transition fixes
\(\sigma=X_jY_j\), and therefore the same implicit root \(\bar X\)
and coordinate \(\zeta=\bar Y\) are used. Formula \eqref{iv:k101:eq:MF2a} is the
normal-coordinate arrow. With the convention that a fibre
coefficient for \(\mathcal O(n)\) transforms as \(u^{-n}\), it
identifies the cover normal bundle with
\begin{equation}
N=\mathcal O\oplus\mathcal O\oplus\mathcal O(-2).
\label{iv:k101:eq:MF2b}
\end{equation}
The physical circle acts on \(u\) with weight \(-1\), on \(u'\)
with weight \(+1\), on \(\chi,\zeta\) with weight zero, and on
the third normal coordinate with weights \(+1,-1\) at these two
endpoints. This equivariant structure follows by substituting \eqref{iv:k101:eq:MF2a};
its two fibre weights differ by the displayed exponent two.

One period shifts the chain index by four and exchanges the two source
points. The fourth-root arrow exchanges those points and preserves the
chain index. Taking one source point as representative consequently uses
the exact closing map \(\gamma^{-1}B\). The two compact curves can be
represented by \(j=1,2\) and \(j=3,4\). No nonzero period shift
stabilizes either of these whole curves in the infinite chain: its
index changes by a nonzero multiple of four. The remaining order-two
stabilizer fixes the curve pointwise and is exactly the involution already
used in the coarse resolution. Thus the quotient contains two such
compact base curves. The formulas below retain the complete closing
arrow when a period fundamental region uses chart zero instead of four.

The exceptional divisor over either curve is \(\mathbb P(N)\), where
\(\mathbb P\) parametrizes lines, and its radial normal line is the
square of the tautological line. Indeed the cover blowup has a vector
\(t z\) in the tautological line, and the quotient coordinate is
\(\rho=t^2\). This is an explicit bundle morphism and recovers the
quadratic-invariant coarse blowup constructed above.

\paragraph{Physical fixed loci in the three quotient charts.}\phantomsection\label{iv:k101:part:mu2-fixed}

At a chain node write \(\ell\) for its odd line coordinate and
\(u\) for its neutral line coordinate. Their physical weights are
\(w,-w\), where \(w=+1\) for odd \(j\) and \(w=-1\) for even
\(j\). The other odd coordinates are \(\chi,\zeta\), both of
physical weight zero. In the \(\ell\)-pivot chart the coordinates
\[
 (\rho=\ell^2,\ z_\chi=\chi/\ell,
 z_\zeta=\zeta/\ell,\ u)
\]
have weights
\begin{equation}
(2w,-w,-w,-w).
\label{iv:k101:eq:MF2c}
\end{equation}
All four are nonzero. The coordinate origin is therefore an isolated
fixed point, and it is the only fixed point of this chart. There is one
such point at each of the four node indices modulo the period.
The fourth-root source arrow identifies the two source copies at the
same node; it does not change the node index. Hence this yields exactly
four isolated fixed points in this part of the quotient atlas.

In the \(\chi\)-pivot chart put
\[
 (\rho=\chi^2,z=\zeta/\chi,a=\ell/\chi,u).
\]
The physical weights are \((0,0,w,-w)\). The full fixed locus in
this chart is the surface \(a=u=0\). The \(\zeta\)-pivot chart
gives its other chart, and their exact overlap is
\begin{equation}
\rho'=\rho z^2,\quad z'=z^{-1},\quad a'=a/z,\quad u'=u.
\label{iv:k101:eq:MF2d}
\end{equation}
The fixed surface is therefore the total space of
\(\mathcal O_{\mathbb P^1}(-2)\) in this local source
neighbourhood. Its zero section \(C\) is the complete exceptional
\(\mathbb P^1\). The two physical normal lines restrict to
\begin{equation}
\mathcal O_C(1)_{w}\oplus\mathcal O_C{}_{-w}.
\label{iv:k101:eq:MF2e}
\end{equation}
This assertion uses the transition \(a'=a/z\) in \eqref{iv:k101:eq:MF2d},
and the unchanged coordinate \(u\). There are four such surface patches at the four node
indices. Each continues through the ordinary source charts. Their global
compactification and boundary doubles belong to the global surface
ledger. The curves \(C\) lie in these fixed surfaces and do not
constitute additional one-dimensional components of the fixed locus.

\paragraph{Entire source mixing and the representative closing map.}\phantomsection\label{iv:k101:part:mu2-reset}

Retain the complete chord coefficients \(A_b,B_b\), so that
\(\zeta_{\rm new}=A_b\zeta+B_b\sigma\), and the complete genuine
line unit \(\mathcal C=\lambda H\mathcal B_{a,b}\). In this
paragraph write \(s=+1\) at an odd node, \(s=-1\) at an even
node. Thus \(\ell_{\rm new}=\mathcal C^s\ell\),
\(u_{\rm new}=\mathcal C^{-s}u\). On the \(\chi\)-pivot chart
the whole source reset is
\begin{equation}
\rho_{\rm new}=\rho,\quad
 z_{\rm new}=A_bz+B_bau,\quad
 a_{\rm new}=\mathcal C^s a,\quad
 u_{\rm new}=\mathcal C^{-s}u.
\label{iv:k101:eq:MF2f}
\end{equation}
In particular the source mixing is included. It is quadratic in the two
physical normal variables along the fixed surface, and thus the induced
linear normal arrow is precisely the displayed pair of line factors.

Let \(e_\ell,e_u\) be the fourth-root exponents of \(\ell,u\).
They are \((j,-j-1)\) at odd \(j\) and \((-j-1,j)\) at even
\(j\). The exact representative change \(\gamma^{-1}B\) in
\eqref{iv:k101:eq:MF2f} is
\begin{equation}
\rho'=-\rho,\quad z'=-A_bz-B_bau,\quad
 a'=i^{1-e_\ell}\mathcal C^s a,\quad
 u'=i^{-e_u}\mathcal C^{-s}u.
\label{iv:k101:eq:MF2g}
\end{equation}
Every coefficient is evaluated at the source point before the
specified arrow. The full inverse is obtained from the inverse chord,
inverse line unit, and inverse fourth-root arrow. On the exceptional
curve, \(A_b=1\), so its projective map is \(z'=-z\).
Its full neighbourhood map remains \eqref{iv:k101:eq:MF2g}. The source parameter square is
also exact: \(\sigma'=i\sigma\), \(\chi'=-i\chi\), and hence
\(\epsilon'=\chi'\sigma'=\epsilon\).

For completeness, in the \(\ell\)-pivot chart the source reset is
\begin{equation}
\rho_{\rm new}=\mathcal C^{2s}\rho,\quad
 z_{\chi,{\rm new}}=\mathcal C^{-s}z_\chi,\quad
 z_{\zeta,{\rm new}}=\mathcal C^{-s}(A_bz_\zeta+B_bu),\quad
 u_{\rm new}=\mathcal C^{-s}u.
\label{iv:k101:eq:MF2h}
\end{equation}
Composing with the inverse fourth-root phases multiplies these four
coordinates, in the displayed order, by
\[
 i^{-2e_\ell},\qquad i^{e_\ell-1},\qquad
 i^{e_\ell+1},\qquad i^{-e_u}.
\] This map preserves the isolated origin
and its full physical representation \eqref{iv:k101:eq:MF2c}. Equations \eqref{iv:k101:eq:MF2f}--\eqref{iv:k101:eq:MF2h} are
compatible with \eqref{iv:k101:eq:MF2d} by substitution of the variables. They
supply the source, line and representative maps used to count the
compact components.

\paragraph{Original volume and the isolated-point residue.}\phantomsection\label{iv:k101:part:mu2-residue}

Use the full source differential unit \(u_{\rm src}\), whose central
value is \(-1/2\), and the original volume \eqref{iv:k101:eq:ASI.4},
\[
 -8(X_jY_j)^3d^{-2}u_{\rm src}
       d\chi\wedge d\zeta\wedge dX_j\wedge dY_j.
\]
Substituting the explicit \(\chi\)-pivot coordinates gives exactly
\(-4w d^{-2}u_{\rm src}\rho^2a^3u^3\,
d\rho\wedge dz\wedge da\wedge du\). The factor \(w\) retains
the coordinate permutation between the odd and even chain charts.
The three divisor orders are therefore \(2,3,3\). Their degrees
on \(C\) are \(2(-2)+3(1)+3(0)=-1\). This agrees with
\(\deg K_W|_C=-1\), computed from \(\deg T F|_C=2-2=0\)
and the degree one normal pair \eqref{iv:k101:eq:MF2e}. Thus the inherited divisor and
the exact normal arrows give the same adjunction identity.

For the positive-hyperplane variable of \eqref{iv:k101:eq:FP.1}--\eqref{iv:k101:eq:FP.3}, an isolated point
with weights \(w_i\) contributes
\[
 R_u=\frac{4-\sum_i w_i^2}{24\prod_i w_i}.
\]
Substitution of \eqref{iv:k101:eq:MF2c} gives \(\sum_iw_i^2=7\),
\(\prod_iw_i=-2\), and therefore \(R_u=1/16\) at each of
the four points. Their sum in this specified polynomial is \(1/4\).
The physical line and the inner/outer boundary orientations are
carried by the final dual-line and parameter maps.  This local point
sum enters the full component sum with the fixed-surface terms below.

The following comparison uses those four fixed-surface patches and four isolated points, with their common boundary and physical normal maps.

\paragraph{The fixed-surface and normal-line boundary maps.}\phantomsection\label{iv:k101:part:mu2-boundary}\label{iv:k101:part:two-torsion}

At a node use the coordinates \((\chi,\zeta,\ell,u)\) of
the finite quotient charts above. The involution is
\((\chi,\zeta,\ell,u)\mapsto(-\chi,-\zeta,-\ell,u)\).
The physical weights are \((0,0,w,-w)\). Its original fixed
surface is \(F_0=\mathbb C^2_{\chi,\zeta}/\{\pm1\}\).
The resolved fixed surface has charts \((\rho,z)\) and
\((\rho',z')\), glued by
\[
 \rho'=\rho z^2,\qquad z'=z^{-1}.
\]
Its exact morphism to \(F_0\) sends these charts to the invariant
coordinates \((x,y,t)=(\chi^2,\chi\zeta,\zeta^2)\):
\begin{equation}
(x,y,t)=(\rho,\rho z,\rho z^2),\qquad
 (x,y,t)=(\rho' z'^2,\rho'z',\rho'),\qquad xt=y^2.
\label{iv:k101:eq:MR2a}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FL.9}
\endgroup
\end{equation}
The zero section \(C\) is contracted to the origin. The restriction
away from \(C\) is a biholomorphism. Indeed a point with \(x\ne0\)
has the unique inverse \(\rho=x,z=y/x\), and a point with \(t\ne0\)
has the other inverse. These opens cover the complement of the origin.

Take the original orbifold ball
\(|\chi|^2+|\zeta|^2\le r^2\). Its inverse image has the
boundary
\begin{equation}
|\rho|(1+|z|^2)=r^2,
\label{iv:k101:eq:MR2b}
\end{equation}
and the corresponding expression on the second chart. Thus \eqref{iv:k101:eq:MR2a}
identifies the two boundary three-manifolds with their complex outward
orientations. The resolved domain is the disc bundle of
\(\mathcal O_C(-2)\); the common boundary is the circle bundle
with clutch exponent \(-2\), identified by \eqref{iv:k101:eq:MR2a} with
\(S^3/\{\pm1\}\).

Let \(L\) be the odd physical normal line on the resolved fixed
surface, with coordinate \(a=\ell/\chi\) on the first chart.
Its second coordinate is \(a'=\ell/\zeta=a/z\), so
\(L|_C=\mathcal O_C(1)\). The whole boundary line morphism to
the original odd-character orbifold line is
\begin{equation}
a\longmapsto\ell=\chi a,
\label{iv:k101:eq:MR2c}
\end{equation}
with the analogous \(\zeta a'\) expression on the second chart.
Changing the local square root \(\chi\) changes \(\ell\) by
its odd stabilizer action. Hence \eqref{iv:k101:eq:MR2c} is a well-defined
holomorphic line-bundle isomorphism on the common punctured surface.
The other physical normal line has the unchanged coordinate \(u\).
The order-two boundary character of \(L\) is included.

For the positive-weight line minus the negative-weight line, write
\(D=c_1(L_+)-c_1(L_-)\). The weights give
\(D\cdot C=w\). The integral intersection matrix of the resolved
disc bundle, in the complex zero-section basis, is the one-by-one
matrix \([-2]\). More explicitly, the map
\(H_2(N;\mathbb Z)\to H_2(N,\partial N;\mathbb Z)\)
sends the zero section to \(-2\) times the oriented fibre-disc
generator, whose intersection with the zero section is one. The
boundary cellular complex has differentials \(d_2=[2]\),
\(d_3=d_1=0\), so the restriction of \(D\) has class
\(w\bmod2\) in \(H^2(\partial N;\mathbb Z)=\mathbb Z/2\).
It is the nontrivial class, as also given by \eqref{iv:k101:eq:MR2c}.

The original odd-character orbifold line has its flat sign connection
on the ball. Match connections through \eqref{iv:k101:eq:MR2c} on the common boundary.
The rational relative lift of \(D\) is obtained from the displayed
integral map by solving \(-2q=w\), which gives \(q=-w/2\).
Consequently the exact relative square difference is
\begin{equation}
\Delta(D^2)=q w=-\frac12.
\label{iv:k101:eq:MR2d}
\end{equation}
This computation retains both the integral matrix and its nontrivial
boundary torsion.

\paragraph{The tangent comparison with the same boundary frame.}\phantomsection\label{iv:k101:part:mu2-tangent}

The original form \(d\chi\wedge d\zeta\) is invariant under the
involution. Under \eqref{iv:k101:eq:MR2a} it becomes
\(\tfrac12 d\rho\wedge dz\) on the first chart and
\(-\tfrac12 d\rho'\wedge dz'\) on the second. Thus it extends
to a nowhere-zero canonical frame on the entire resolved domain.
The two determinant frames agree under the boundary map. The
relative difference of their first-Chern squares is therefore zero.

The second-Chern difference can be counted with a specific common
boundary vector field. Fix a real number \(0<e<1\) and use
\begin{equation}
(1+e)\chi\frac{\partial}{\partial\chi}
 +(1-e)\zeta\frac{\partial}{\partial\zeta}.
\label{iv:k101:eq:MR2e}
\end{equation}
It is invariant and outward pointing on the boundary of the ball.
Its only orbifold zero has complex local index one and stabilizer
order two, and therefore orbifold index \(1/2\). On the first
resolved chart the same vector field is
\[
 2(1+e)\rho\frac{\partial}{\partial\rho}
       -2e z\frac{\partial}{\partial z},
\]
and on the second it is
\[
 2(1-e)\rho'\frac{\partial}{\partial\rho'}
       +2e z'\frac{\partial}{\partial z'}.
\]
There is one nondegenerate zero in each chart, at the two distinct
ends of \(C\). Each has real oriented index \(+1\), because
the real determinant of an invertible complex derivative is the
positive squared modulus of its complex determinant. The two fields
are the same field on \eqref{iv:k101:eq:MR2b}. Thus their relative top-Chern
difference is \(2-1/2=3/2\). The identity
\(p_1=c_1^2-2c_2\), obtained by writing the two complex Chern roots,
now gives
\begin{equation}
\Delta p_1(TF)=-3.
\label{iv:k101:eq:MR2f}
\end{equation}
This also supplies the sign of the local tangent contribution with
the stated complex boundary orientation.

\paragraph{The surface correction and the isolated point.}\phantomsection\label{iv:k101:part:mu2-comparison}

For the normal weights \(+1,-1\), expansion of the fixed-surface integrand in \eqref{iv:k101:eq:FP.3} gives exactly
\begin{equation}
R_u(F)=\frac1{24}\int_F\bigl(p_1(TF)-3D^2\bigr).
\label{iv:k101:eq:MR2g}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:CS.23}
\endgroup
\end{equation}
Here the positive-hyperplane variable and the normal roots are the
ones in that formula. To check the expansion directly, the
numerator is
\(2u^3-2(a-b)u^2-(p_1(TF)+a^2+b^2)u\), and the denominator is
\(24(u+a)(-u+b)\). The coefficient of \(u^{-1}\) is
\((p_1(TF)-3(a-b)^2)/24\), proving \eqref{iv:k101:eq:MR2g} without a change of
generator. The version with the two line weights interchanged
has the same expression because \(D\) changes sign.

Substituting \eqref{iv:k101:eq:MR2d} and \eqref{iv:k101:eq:MR2f} yields the exact surface correction
\[
 \Delta R_u(F)=\frac{-3-3(-1/2)}{24}=-\frac1{16}.
\]
The isolated point in the same resolved node chart has weights
\((2w,-w,-w,-w)\), and the displayed weight calculation gives \(R_u=1/16\). Their sum is zero. Thus replacing
the original orbifold node by its smooth quotient resolution
changes this complete local weighted characteristic contribution by
exactly zero. All four node comparisons use these same displayed
boundary maps, so their total change is zero as well.

The full chord, line and period arrows remain part of this comparison.
On the \(\chi\)-pivot chart the source map is
\(z_{\rm new}=A_bz+B_bau\), with line coordinates
\(a_{\rm new}=\mathcal C^s a\),
\(u_{\rm new}=\mathcal C^{-s}u\). Substituting
\(\ell=\chi a\) gives exactly
\(\zeta_{\rm new}=A_b\zeta+B_b\ell u\) and the original
line arrow. The \(\gamma^{-1}B\) phases in \eqref{iv:k101:eq:MF2g} commute with
this same identity. On the fixed surface the quadratic term vanishes,
and the linear normal factors are precisely the complete units. The original
marked-volume coefficient also pulls back by these very maps.
Connections on the two sides can therefore be matched through these
specific bundle isomorphisms on the collar, and their transgression
terms cancel there. The zero local correction is preserved under the
generator and boundary-orientation transport used in the global
ledger. The global orbifold fixed-surface integrals and reference caps are
computed below through these same boundary and normal maps.

This calculation concerns the source quotient on the strict surface.
It supplies its tangent characteristic data. Its physical normal
extensions are the separate full-star calculation in the selected
infinity ledger.

On the central ordinary source the equation and residual action are
\[
 \bar Y^2=\bar X^3-2\chi^2\bar X^2+\bar X,
 \qquad
 \gamma(\chi,\bar X,\bar Y)=(i\chi,-\bar X,-i\bar Y).
\]
At O use the local coordinate \(\eta=-\bar X/\bar Y\).
At T use \(\eta=\bar Y\), with \(\bar X\) the implicit
holomorphic root; the derivative of the cubic in \(\bar X\)
is one at T. At both points the full source action is exactly
\((\chi,\eta)\mapsto(i\chi,-i\eta)\). Thus these two
source quotient germs have the invariant polynomial coordinates
\[
 x=\chi^4,\qquad y=\eta^4,\qquad z=\chi\eta,
 \qquad xy=z^4.
\]
These generate the invariant ring. In an invariant monomial the
two exponents have the same residue modulo four. Removing that
many factors of \(\chi\eta\) leaves powers of \(\chi^4\)
and \(\eta^4\). The sole displayed relation eliminates the
product of these last two generators, giving the same monomial
basis as the invariant ring.

\paragraph{The proper source resolution.}\phantomsection\label{iv:k101:part:A3-resolution}\label{iv:k101:part:source-resolution}

Use the quotient cocharacter lattice with basis
\(((1,-1)/4,e_\eta)\). Its two original boundary rays are
\((4,1)\) and \((0,1)\). The complete regular subdivision
has rays \((k,1)\), \(0\le k\le4\). In the ordered cone
\(((k+1,1),(k,1))\), \(0\le k\le3\), write the free
coordinates as \((a,b)\). The map to the original
quotient is
\begin{equation}
x=a^{k+1}b^k,\qquad
 y=a^{3-k}b^{4-k},\qquad z=ab.
\label{iv:k101:eq:ASa}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:SS.10}
\endgroup
\end{equation}
All exponents are nonnegative integers, every ordered determinant
is one, and the cone supports fill the original cone with their
common edges. These maps glue through their invariant characters
and define the proper toric resolution. On \(x\ne0\), the
first chart has inverse \(a=x,b=z/x\). On \(y\ne0\), the
last chart has inverse \(b=y,a=z/y\). These opens cover the
quotient away from its origin, proving the exact boundary
identification. There are three exceptional projective lines,
with primitive wall relations
\((k-1,1)+(k+1,1)=2(k,1)\). Their integral intersection matrix is
\begin{equation}
I_{A_3}=\begin{pmatrix}-2&1&0\\1&-2&1\\0&1&-2\end{pmatrix}.
\label{iv:k101:eq:ASb}
\end{equation}
Its determinant is \(-4\), retaining the boundary order four.

The invariant source two-form has the exact expression
\begin{equation}
d\chi\wedge d\eta
 =\frac z4\,d\log x\wedge d\log z
 =\frac14\,da\wedge db
\label{iv:k101:eq:ASc}
\end{equation}
in all four oriented charts. It is nowhere zero there. Thus the
canonical frames on the resolution and orbifold source agree
under the punctured comparison, and their relative
first-Chern-square difference is zero.

\paragraph{A common boundary vector field and the relative tangent integral.}\phantomsection\label{iv:k101:part:A3-tangent}

Use the original ball \(|\chi|^2+|\eta|^2\le r^2\). In
the invariant variables its boundary is
\(|x|^{1/2}+|y|^{1/2}=r^2\). Pulling this equation back through
\eqref{iv:k101:eq:ASa} defines the same smooth outer boundary on the resolution.
The source vector field
\begin{equation}
\frac43\chi\frac{\partial}{\partial\chi}
 +\frac23\eta\frac{\partial}{\partial\eta}
\label{iv:k101:eq:ASd}
\end{equation}
is invariant and outward pointing there. Its logarithmic vector
in \((x,z)\) is \((16/3,2)\). Therefore its exact derivative
weights in the k-th chart of \eqref{iv:k101:eq:ASa} are
\begin{equation}
\left(\frac{16}{3}-2k,\quad 2k-\frac{10}{3}\right),
 \qquad k=0,1,2,3.
\label{iv:k101:eq:ASe}
\end{equation}
Neither weight vanishes. The lifted field has one zero at each
of the four distinct toric chart origins and no other zero.
Every zero has real oriented index one: an invertible complex
derivative has positive real determinant equal to the squared
modulus of its complex determinant. The original orbifold
zero has stabilizer order four and index \(1/4\). Since these
are the same field on the identified boundary, the exact
relative second-Chern difference is \(4-1/4=15/4\). Formula
\eqref{iv:k101:eq:ASc} and \(p_1=c_1^2-2c_2\) give
\begin{equation}
\Delta\!\int c_2=\frac{15}{4},\qquad
 \Delta\!\int p_1=-\frac{15}{2}
\label{iv:k101:eq:ASf}
\end{equation}
at each of the two O/T source germs.

The other two order-two source points \((\bar X,\bar Y)=(\pm i,0)\)
are exchanged by \(\gamma\). Their joint quotient therefore has
one \(A_1\) source point, with the exact boundary, determinant and
vector-field comparison in \hyperref[iv:k101:part:mu2-tangent]{the order-two tangent calculation}.
Its changes are \(\Delta c_2=3/2\), \(\Delta p_1=-3\).
There are no other source stabilizers: on the central smooth
elliptic curve the fixed points of \(\gamma\) are O,T, and
the additional fixed points of \(\gamma^2\) are precisely
that exchanged pair. The two \(A_3\) and one \(A_1\) contributions sum to
\begin{equation}
\Delta c_2=9,\qquad \Delta p_1=-18.
\label{iv:k101:eq:ASg}
\end{equation}

\paragraph{The complete source quotient characteristic numbers.}\phantomsection\label{iv:k101:part:A3-global}

The native source map on the \(\chi\)-unit open is
\[
 t_e=\chi^{-4},\qquad
 x_e=\chi^{-2}\bar X,\qquad y_e=\chi^{-3}\bar Y.
\]
It gives exactly \(y_e^2=x_e^3-2x_e^2+t_ex_e\), with
discriminant \(64t_e^2(1-t_e)\). The native resolutions
at zero and one have fibres \(I_2\) and \(I_1\), respectively. At infinity,
the reduced quotient of the good elliptic curve is a projective
line: the invariant function \(\bar X^2\) has degree four and
its fibres are the four-element residual-action orbits. The
three source resolutions above add chains of lengths three,
three and one, each attached at its recorded quotient point.
The reduced infinity fibre therefore has Euler number
\(2+3+3+1=9\). Thus the minimal source resolution has total
Euler number \(2+1+9=12\).

Its canonical frame on the finite chart is
\(dx_e\wedge dt_e/(2y_e)\). On the infinity Weierstrass
chart \(q=t_e^{-1}\), \(x'=q^2x_e\), \(y'=q^3y_e\),
the exact expression is
\[
 -q^{-1}\,\frac{dx'\wedge dq}{2y'}.
\]
The source resolutions preserve its canonical frame by the
explicit crepant comparisons. Hence the canonical divisor is
the negative of the full infinity fibre, whose square is zero.
It follows that the minimal source has \(p_1=-24\).
Subtracting the exact relative changes \eqref{iv:k101:eq:ASg} gives the original
orbifold source values
\begin{equation}
\int_{\bar S}c_2=3,\qquad
 \int_{\bar S}p_1=-6,
\label{iv:k101:eq:ASh}
\end{equation}
with the specified complex orientation and the finite
orbifold chart factors. All normal-line and common-fan
refinement corrections remain in their separately typed
source/line maps. No physical surface or return value is
assigned by this source tangent calculation.

The source atlas consists of \hyperref[iv:k101:part:source]{the source scaling},
\hyperref[iv:k101:part:EI.3]{the Miller functions},
\hyperref[iv:k101:part:cartier]{the point and tensor maps},
\hyperref[iv:k101:part:source-graph]{the section graphs} and
\hyperref[iv:k101:part:EI.12]{their frame overlaps}.  It is joined to
\hyperref[iv:k101:part:root]{the root coordinates},
\hyperref[iv:k101:part:cap]{the cap endpoint},
\hyperref[iv:k101:part:EIR.6]{the annular residual},
\hyperref[iv:k101:part:EIR.11]{the cap groupoid square} and
\hyperref[iv:k101:part:selected-charts]{the selected charts}. The finite
quotient resolution uses these exact domain and overlap arrows.

\paragraph{The complete local interfaces.}\phantomsection\label{iv:k101:part:ASI.4}

The common modification above carries the alternating ordinary
order \((\eta,v)^4\) and selected grouped order \((\eta^4,v^4,q)\).
Its overlap has thirty-eight regular three-cones, its ordinary quotient
extension has 238 regular four-cones, and its selected extension has
thirty-nine regular cones through \(q=0\).  Both parent morphisms and
all period and unit exponents are the printed character maps.

In particular, the common dense frame square is
\begin{equation}
V_\theta=\psi V,\qquad
 \beta=\mathcal B\,\frac{\psi(T_bp)}{\psi(p)},\qquad
 q=\kappa H.
\label{iv:k101:eq:ASI.1}
\end{equation}
The ordinary period is
\(V\mapsto\lambda H\mathcal B\,\sigma^4V\).
The selected period is
\(V_\theta\mapsto(\lambda\beta/\kappa)\sigma^4qV_\theta\).
Their equality follows by substitution in \eqref{iv:k101:eq:ASI.1},
with all arguments retained. Its period-index arrow
is \(q^j\psi^{-1}\) on the \(q\)-unit overlap.
Through \(q=0\), that same \(q^j\) is part of the
selected monomial period
\((\eta,v,q,V)\mapsto(\eta,v,q,V+4\eta+4v+q)\).

The 238-cone common quotient has the \(B\)-matrix
\[
 \begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\-1&4&4&1\end{pmatrix}
\]
in \((\chi^4,\chi\eta,v,V)\)-valuation coordinates.
It replaces the ordinary-only 52-cone template
when the common selected interface is required.
Both refinements retain their full parent maps.  There are two analytic source
copies, O and T; their period faces glue crosswise
under the full \(B\) map, with \(c_b\) and
\(u_O/u_T\). The cone number is a local chart count.

The native finite \(I_2\) graph now includes its entire
\(t=0\) fibre through \eqref{iv:k101:eq:IA.3} and \eqref{iv:k101:eq:IA.13}. Its source ideal
is exactly \((b_0,\epsilon)^2\), and its O
ideal is \((\eta_e,\epsilon)\). On \(\chi\ne0\),
\[
 (b_0)_e=\chi\bar Y,\qquad
 \eta_e=\chi\bar\eta,\qquad\epsilon=\chi\sigma.
\]
The two graph ideals differ from the complementary
ones by the same source unit \(\chi\).
Their projective coordinates, point
Cartier ratios and original-source resolutions
therefore agree. The line-chain arrow is the
complete \(X_k=\chi^kA_k,\ 
Y_k=\chi^{-k-1}B_k\).

\paragraph{The finite source copies.}\phantomsection\label{iv:k101:part:ASI.5}

The two source points \((\bar X,\bar Y)=(i,0),(-i,0)\)
are exchanged by the fourth-root generator and fixed by its square.
Their complete ideals, twelve quotient charts, source-mixing maps and
inverses are the construction in
\hyperref[iv:k101:part:quotient]{the finite quotient proof}.  The exact
representative change is \(\gamma^{-1}B\), with the fourth-root phases
and nonzero-coordinate square on adjacent odd-line ideals in
\eqref{iv:k101:eq:MF2g}--\eqref{iv:k101:eq:MF2h}.  The original source-volume map is \eqref{iv:k101:eq:ASI.4}.  These are the maps
used below to identify the compact fixed components.

\paragraph{Exact extraction from the smooth charts.}\phantomsection\label{iv:k101:part:FL.1}

For an ordered unimodular cone matrix N, the physical vector is
\(\delta=(0,0,0,1)\) in the ordinary quotient coordinates
\((\chi^4,\chi\eta,v,V_{\rm phys})\). Its four chart
weights are \(N^{-1}\delta\). Set to zero precisely the
coordinates with nonzero weights. This is the fixed chart,
and its smallest cone face is generated by the corresponding
columns of N. Two charts with the same face give two charts of
that fixed component. A recorded period word identifies the
faces only by its integral ray map and full coefficient
map. These statements follow directly from the diagonal chart
action.

For a source and target chart, the complete period map has
exponent matrix \(N_t^{-1}T N_s\). Its unit vectors are
\(N_t^{-1}(0,1,-1,0)^t\) for the entire source unit \(c_b\)
and \(N_t^{-1}(0,0,0,1)^t\) for
\(\mathcal C=\lambda H\mathcal B\). On a fixed overlap,
every normal target row has one normal source coordinate to
the first power, with the remaining factors in invertible
tangent coordinates and the specified units. Restricting
these factors to the fixed component is the normal
bundle transition. Derivatives of the full units are included
in the total chart map; terms multiplying a vanishing normal
coordinate have exactly this stated first derivative.

Apply this minimal-face extraction to every one of the 238 ordinary quotient charts, retaining its parent, source-period and unit map.  For one O or T source neighbourhood it gives the following complete list:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Component charts
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Number
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Retained boundary
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Interior fixed points & 106 & None in this local fan \\
Interior fixed curves & 18 & Complete two-chart stars \\
Fixed curves reaching the \(\chi\)-unit overlap & 10 & The 38-cone interface \\
Fixed curves reaching the v-unit source chart & 12 & The other source blowup chart \\
Strict-source surface patches & 4 & \(\chi\)-unit and \(\eta\)-unit \\
Exceptional-source surface patches & 4 & \(\chi\)-unit and v-unit \\
Refinement surface patches & 10 & \(\chi\)-unit \\
\end{longtable}

The finite boundary tags use nonnegative cover
valuations: \(4\operatorname{ord}\chi=n_0\),
\(4\operatorname{ord}\eta=4n_1-n_0\), and
\(\operatorname{ord}v=n_2\). Thus a tag specifies a
unit-coordinate overlap. Both O and T copies retain their own source charts.
The period B interchanges these two copies while increasing
the chain index by four. The complete source map is still
the odd-b chord, including its projective charts and units.

The same extraction on the 39 selected charts of \hyperref[iv:k101:part:FO.6]{the complete selected extension} identifies
all 18 surface patches and all 10 interface curves with
the 38-cone common interface. Its one additional surface
face is
\begin{equation}
\langle Q_0,Q_1\rangle,
 \qquad Q_0=(0,0,1,0),\quad Q_1=(0,0,1,1)
\label{iv:k101:eq:FL.1}
\end{equation}
in \((\eta,v,q,V_\theta)\). It is the moving selected
fixed surface, with \(q=0\). Its two physical normal
weights are \((-1,+1)\); its tangent coordinates are
\(\eta,v\), with \(\sigma=\eta v\). No boundary of
this surface is counted as an interior compact component.

The interface is the one in \eqref{iv:k101:eq:FO.6}:
\begin{equation}
U_{\rm selected}=q^{-j}\psi\,(\eta v)^{-4j}V_{\rm phys},
 \quad q=\kappa H,\quad
 \beta=\mathcal B\frac{\psi(T_bp)}{\psi(p)}.
\label{iv:k101:eq:FL.2}
\end{equation}
Hence the selected multiplier \(\lambda\beta/\kappa\)
and the ordinary multiplier \(\lambda H\mathcal B\)
give the same B square, including the complete \(q^j\)
and \(\psi\) factors. The monomial parent maps of the
39- and 238-cone refinements realize this square on all
their common faces.

\paragraph{The four strict-source patches and their source target.}\phantomsection\label{iv:k101:part:FL.2}

Write
\[
 C_j=(0,0,1,j),\qquad A_j=(0,1,0,j),\qquad0\le j\le4.
\]
The faces \(\langle C_j,C_{j+1}\rangle\) are precisely
the four v-zero strict-source patches. To see the source
map directly, use the second factor chart
\begin{equation}
v=st,\qquad X_j=\eta s,\qquad Y_j=t,
 \qquad\sigma=\eta st.
\label{iv:k101:eq:FL.3}
\end{equation}
Its fixed surface is \(s=t=0\), with \((\chi,\eta)\)
as source coordinates. On it the source equation is
\[
 \bar Y^2=\bar X^3-2\chi^2\bar X^2+\bar X.
\]
The fourth-root quotient map is
\begin{equation}
t_e=\chi^{-4},\qquad x_e=\chi^{-2}\bar X,
 \qquad y_e=\chi^{-3}\bar Y,
\label{iv:k101:eq:FL.4}
\end{equation}
and it satisfies
\(y_e^2=x_e^3-2x_e^2+t_ex_e\) identically. At the
infinity chart the same morphism is polynomial:
\[
 q_\infty=\chi^4,\qquad x_0=\chi^6\bar X,
 \qquad y_0=\chi^9\bar Y,
\]
\begin{equation}
y_0^2=x_0^3-2q_\infty^2x_0^2+q_\infty^3x_0.
\label{iv:k101:eq:FL.5}
\end{equation}
Each coordinate is invariant under the fourth-root
action. These maps give the concrete Weierstrass target
of every strict-source surface patch. The finite-native
\(I_2\) resolution is joined by \eqref{iv:k101:eq:IA.5} and \eqref{iv:k101:eq:IA.13}, including t zero.
The selected fibre is joined by \eqref{iv:k101:eq:FL.2} and the six/39
charts. The quotient modifications at \(\chi=0\)
retain their invariant polynomial maps and original
volume characters. These invariant coordinates specify the source projection and its normal maps.

On the native finite side, before the source graph
blowup, write the line coordinates as
\(A_jB_j=\epsilon\). Near an O or T section the
strict-source graph chart has
\begin{equation}
A_j=\eta_e s,\qquad B_j=t,\qquad
 \epsilon=\eta_e st.
\label{iv:k101:eq:FL.6}
\end{equation}
Consequently the positive normal frame is changed by
the section factor \(\eta_e\), while the
negative frame is unchanged. The nonzero point-line
frame is the \(\sigma_a/r_a\). Formula \eqref{iv:k101:eq:IA.12} carries
that frame to the complementary source chart, and
\eqref{iv:k101:eq:IA.13} supplies every \(\chi^j\) factor. These base-direction transitions are combined with the finite
fibre charts by the parent morphisms \eqref{iv:k101:eq:FL.16}--\eqref{iv:k101:eq:FL.21} and the complete
strict-source normal lines \eqref{iv:k101:eq:SS.6}--\eqref{iv:k101:eq:SS.9}.

\paragraph{The exceptional and refinement surface fibres.}\phantomsection\label{iv:k101:part:FL.3}

The faces \(\langle A_j,A_{j+1}\rangle\) are the
exceptional-source patches. In the first factor chart
\begin{equation}
\eta=st,\qquad X_j=s,\qquad Y_j=vt,
 \qquad\sigma=vst.
\label{iv:k101:eq:FL.7}
\end{equation}
The fixed surface has coordinates \((\chi,v)\).
The other source blowup chart is \(\eta=\sigma p\)
with \(p=1/v\). Its line-chain coordinates are
\begin{equation}
A=s,\qquad B=vt,
 \qquad AB=\sigma.
\label{iv:k101:eq:FL.8}
\end{equation}
This is the full raw-parent normal arrow along the projective
exceptional source fibre, with inverse \(s=A\),
\(t=pB\). In the ordered negative/positive physical
normal lines its raw-parent degrees on that fibre are \((-1,0)\).
Indeed the negative coefficient changes by v, which
is the standard \(\mathcal O(-1)\) clutch in these
specified coordinates, and the positive coefficient
is unchanged. \hyperref[iv:k101:part:FL.8]{The common-refinement comparison} gives the additional normal factors
in the common refinement.

The point-line factor through the whole exceptional
fibre is included: in the p-chart
\(r_a=(p-c_a)/p\), and the nonzero line frame is
\(\sigma_a/r_a\). Its zero and pole are cancelled
by the point and O Cartier sections. At p
infinity it agrees with the canonical frame. Therefore
\hyperref[iv:k101:part:FL.8]{that comparison} uses this frame, including the
points p zero and p equals \(c_a\). The full
odd-b reset sends p to p minus b and interchanges
O and T; the coefficient remains the exact Hom unit
in that frame. Period powers and the finite quotient
are included at the two ends of the base direction.

Each of the ten remaining surface faces lies over
\(\eta=v=0\), and its \(\chi\)-unit fibre is a
complete toric \(\mathbb P^1\). The two adjacent
three-cones give its whole normal clutch. In the
sorted ray order, with weights \((-1,+1)\),
the fibre degrees are:

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Face in \((\eta,v,V)\) & Normal degrees \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\((1,1,2),(1,1,3)\) & \((-1,-1)\) \\
\((1,1,3),(1,1,4)\) & \((-2,-1)\) \\
\((1,1,4),(1,1,5)\) & \((-1,-2)\) \\
\((1,1,5),(1,1,6)\) & \((-1,-1)\) \\
\((1,2,3),(1,2,4)\) & \((-1,-1)\) \\
\((1,2,4),(1,2,5)\) & \((0,-1)\) \\
\((1,2,5),(1,2,6)\) & \((-1,0)\) \\
\((2,1,6),(2,1,7)\) & \((0,-1)\) \\
\((2,1,7),(2,1,8)\) & \((-1,0)\) \\
\((2,1,8),(2,1,9)\) & \((-1,-1)\) \\
\end{longtable}

The two full inverse cone matrices determine each normal degree.
Two auxiliary cocharacters give opposite nonzero tangent weights at
the endpoints; summing each normal weight divided by its tangent
weight gives that degree.  This equals the degree of the displayed
monomial line transition and retains the signed physical normal order.

\paragraph{The finite source patches and their local characteristic terms.}\phantomsection\label{iv:k101:part:FL.4}

All 106 interior point faces and all 18 interior
curve faces of the 238-cone patch are contained over
the local source origin. The curve stars
have two charts with opposite tangent weights;
the complete normal degree agrees for two generic
auxiliary circles. Units pulled back from the
source origin restrict to their same constant on
each such compact fibre. Their complete normal
derivative is therefore the one recorded by the
monomial-and-unit chart maps in \hyperref[iv:k101:part:FL.1]{the fixed-face extraction}.

Using \eqref{iv:k101:eq:FP.1}--\eqref{iv:k101:eq:FP.3} in its positive-hyperplane convention,
these compact interior components have total local
value \(9/4\) for one O or T patch. The physical line is \(M=U^{-1}\), so both its cubic
and its Pontryagin-linear integrals change sign;
the same local value for M is \(-9/4\). This
calculation is a local part of the boundary ledger.
The two source copies enter separately in the global sum.

The additional two-torsion pair is carried by the
fixed-ideal quotient blowup above. Its
four surface patches have the \(A_1\) map
\eqref{iv:k101:eq:MR2a}.
The common boundary is
\(|\rho|(1+|z|^2)=r^2\), with the same complex
outward orientation. The odd normal line map is
\(\ell=\chi a\), and its order-two boundary
holonomy is included. The integral intersection
matrix is \([-2]\). It gives
\(\Delta D^2=-1/2\), where
\(D=c_1(L_+)-c_1(L_-)\). The extending determinant
form and the same outward vector field give
\(\Delta p_1=-3\). Hence its signed surface change
is \(-1/16\), cancelling the isolated-point
\(+1/16\) in the positive-hyperplane convention.
The physical dual negates both, retaining zero.

The complete source mixing, \(\gamma^{-1}B\) and
line maps commute with \eqref{iv:k101:eq:FL.9}. The source/normal boundary morphisms
therefore retain the boundary line character on the original
orbifold surface patches. The global surface integrals enter
the complete characteristic ledger below.

\paragraph{The complete component cover and its cap data.}\phantomsection\label{iv:k101:part:FL.5}

Use the proper source-base graph
\(t_o q_{\infty,e}=\epsilon^4d^{-3}\). The following
overlaps specify the finite cover of its completion:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Pieces
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Overlap
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Native finite \(I_2\) source and complementary source & \eqref{iv:k101:eq:IA.5} and \eqref{iv:k101:eq:IA.13}; both source graph ideals multiply by the same unit \(\chi\) \\
Ordinary and selected O/T line graphs & The 38-cone common interface of \hyperref[iv:k101:part:FO.2]{the factor refinement} and its 39- and 238-cone extensions, and \eqref{iv:k101:eq:FL.2} \\
Native and complementary ordinary chains & \(X_k=\chi^kA_k\), \(Y_k=\chi^{-k-1}B_k\), with unchanged physical coefficient \\
Complementary graph and original ordinary exterior & \(t_o=\sigma^4d^{-3}\), \(x_o=\sigma^2d^{-2}\bar X\), \(y_o=\sigma^3d^{-3}\bar Y\), and the canonical point-section arrow \\
Ordinary exterior and original finite cap & The unchanged \cref{night:P3K.96} sector maps \(\Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha\) \\
Fourth-root graph and that cap & \(\gamma\) lifts to \(AB^{j_\gamma}\); four sectors give \(A^4B^{\sum j_\gamma}\) \\
Ordinary finite stabilizers & Both 238 O/T quotient maps and the full two-torsion fixed-ideal blowups, with all source units and determinant characters \\
\end{longtable}

The source graph modifications are proper. The common
factor refinements are proper over their original
factor parents by their full-support projective graph
maps. On the ordinary source regions the Hom
coefficient is a nonzero bounded unit times
\(\lambda\sigma^4H\), or its native
\(\lambda\epsilon^4\widehat B\) expression. Hermitian
norms in the point-line atlas retain those
bounds on closed source regions. The line-chain
period shifts by four nodes. The selected two-period
fundamental region has the exact positive determinant
and bounded coordinates \eqref{iv:k101:eq:IA.1}--\eqref{iv:k101:eq:IA.2}. Together these give
finite compact fundamental chart regions over the
closed source-base graph, with all adjacent labels
and their unit maps retained.

On the original exterior and cap the source parameter
family is the extending \cref{night:P3K.96} family. Their overlaps
are unchanged by modifications supported on the
central graph. On every triple overlap the displayed
maps are the same source/point-line maps on the dense
ordinary open set; their holomorphic extensions in
the written normal charts preserve that equality.
The source and line components of each gluing, and
the entire cap reference cocycle, are therefore fixed
by the ledger. These maps determine the normal classes and annular periods in the following calculation.

The only moving fixed surface with an outer parameter
boundary is \eqref{iv:k101:eq:FL.1} continued along the selected
normalization. Its boundary is the fixed
sphere family. To form the relative normal-link
calculation, retain its precise normal clutch to
the chosen reference cap. In the native fixed-edge
Cox chart the map to the original chart is
\begin{equation}
(b,a,c)\longmapsto
 (b,\epsilon^4d^{-3}\chi_L^{-1}a,\chi_Lc),
 \qquad\chi_L=(\epsilon/d)^{1-a_{\rm line}}.
\label{iv:k101:eq:FL.10}
\end{equation}
Its positive-weight coefficient map is the conjugate of the first normal line together with
the unchanged complex second line. The complete
point/tensor coefficient is \eqref{iv:k101:eq:EI.20}--\eqref{iv:k101:eq:EI.27}, with all
theta and Miller factors; the source normalization
map is \eqref{iv:k101:eq:EI.8}, including its two projective graph
charts. The physical Hopf identification is the
\cref{night:P3K.68} anti-linear map with its original parameter
and inverse-clutch direction. These maps specify
the boundary bundle and its framing. Its common
parameter phase, its relative \(SU(2)\) factor and the
source projective change must all be carried in
the reference-cap comparison.

The base-direction normal classes of the strict, exceptional and
refinement surfaces are computed through the following full parent
morphisms and compact stars.  The ten interface curves retain both
end normal maps.  The selected-sphere reference cap uses the entire
normal clutch \eqref{iv:k101:eq:FL.10}, including its common phase and source-projective
map.  Their separate characteristic pairs are summed only after these
complete clutches have been specified.

\paragraph{The full base clutch of the ten interface curves.}\phantomsection\label{iv:k101:part:FL.6}

We first construct the complete two-end clutch of each of the ten interface curves.
Use the native finite source coordinate \(\eta_e=-x_e/y_e\)
at O. At T use \(b_0=y_e/t_e\) in \eqref{iv:k101:eq:IA.5}; its resolved source
equation has a unit derivative in the solved variable a
at the central section, including \(t_e=0\). Write either local
source coordinate as \(\eta_e\) in the following common graph
formula. The source graph is the blowup of
\((\eta_e,\epsilon)\), and its chosen chart has
\(v=\epsilon/\eta_e\). On the entire complementary overlap,
\eqref{iv:k101:eq:IA.12} gives the exact map
\begin{equation}
\eta_e=\chi\eta,\qquad v_e=v,\qquad
 V_e=V_{\rm phys},\qquad t_e=\chi^{-4}.
\label{iv:k101:eq:FL.11}
\end{equation}
For T the same equality is \(b_0=\chi\bar Y\), with the
identical v ratio. Thus the three native factor coordinates
are \((T_1,T_2,T_3)\) in the quotient torus
\[
 (T_0,T_1,T_2,T_3)=(\chi^4,\chi\eta,v,V_{\rm phys}).
\]
This map carries the complete Cartier frame: the ratio
\((\tau-\tau(aG))/\tau\) is unchanged because both formal
coordinates multiply by \(\chi\). Away from its two Cartier
divisors the canonical point section supplies the same arrow.
No tensor-frame parameter power is inserted into \eqref{iv:k101:eq:FL.11}.

For one of the ten fixed curves let its three sorted common
rays form the matrix \(F\) in \((\eta,v,V)\), and set
\(A=F^{-1}\). The native normal coordinate characters are
the rows of \(A\) applied to \((T_1,T_2,T_3)\). The complete
four-dimensional exponent matrix is therefore
\begin{equation}
E=(0\mid A).
\label{iv:k101:eq:FL.12}
\end{equation}
The recorded 238-cone chart containing its infinity endpoint
has ordered matrix \(N\). Direct multiplication shows that
each row of \(EN\) is one normal coordinate to exponent one,
times a power \(d_i\) of the sole tangent coordinate. The
first row of \(N\) is the unit vector of this tangent column;
hence that coordinate is exactly \(T_0=q_\infty\), without
an additional normal factor. The line arrows are
\begin{equation}
n_{e,i}=q_\infty^{d_i}n_{\infty,i}.
\label{iv:k101:eq:FL.13}
\end{equation}
The inverse uses the reciprocal monomial on the same punctured
overlap. With finite coordinate \(t_e\) and
\(q_\infty=t_e^{-1}\), this coefficient clutch has degree
\(-d_i\). For example the coefficient relation
\(n_e=q_\infty n_\infty\) is the tautological line clutch
from the frames \((1,t_e)\) and \((q_\infty,1)\), and has
degree minus one. This fixes the sign in every row of \eqref{iv:k101:eq:FL.13}.

The finite native charts extend over the whole finite
\(t_e\)-line. At \(t_e=0\) the \eqref{iv:k101:eq:IA.5}--\eqref{iv:k101:eq:IA.10} \(I_2\) charts
provide their continuation. At the selected fibre, \eqref{iv:k101:eq:FO.26}
cones \(Q_0\) over this same three-cone. Every row of the
native normal exponent matrix has zero coefficient on that
q tangent ray. The full point/theta comparison is still
\(V_\theta=\psi V_{\rm phys}\), with
\(\psi=f_{P^a}/r_a\). On \(v=0\) and away from the O
section, \(\sigma=0\), \(aG=O\), and \(P^a=1\).
Here the marked Tate representative of G is the
holomorphic unit branch limiting to minus one on the selected
nodal normalization. Since G is two-torsion on \(\sigma=0\),
its square is \(Q^h\) for an integer h. Its valuation zero
at \(q=0\) forces h zero. The branch therefore
has \(P_G=-1\) on the full selected disc and
\(P_G^a=1\) for both even exponents, with no source-period
reindex. The theta ratio is then exactly \(f_1=1\), and
the point Cartier ratio is \(r_a=1\). The previously
proved holomorphic nonzero extension of \(\psi\) therefore
has value one also at \(\eta=0\). At T the canonical
point-section chart gives \(r_a=1\) directly and the same
identity holds. Thus all the recorded powers of \(\psi\)
in the normal map restrict to one on the curve. This is
an equality of the full unit restricted to the component.
The complete off-component function remains in the chart map.
The derivative terms of that unit multiply a vanishing
normal coordinate, so they do not add another normal clutch.

These maps give an explicit compact curve: its finite
\(t_e\)-chart and its single \(q_\infty\)-chart glue by
\(q_\infty=1/t_e\). Its entire normal bundle is \eqref{iv:k101:eq:FL.13}.
Each face has no nonzero period stabilizer; its O and T
representatives remain the two specified fundamental
copies. The odd-b source translation and its line unit
identify consecutive period blocks by the recorded B map.
They introduce no additional quotient on these interior
faces. The original finite cap is on the large-\(\sigma\)
domain and does not meet these \(\sigma\)-zero curves.

The primitive faces are listed in \((\eta,v,V)\); their inclusion is
\((a,b,c)\mapsto(0,a,b,c)\), with inverse projection. The physical
normal weights and degrees follow that listed ray order:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.4000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Primitive face
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Physical\\weights
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Normal\\degrees
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Positive-u value per curve
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\begin{gathered}(0,1,0)\\(1,0,1)\\(1,1,2)\end{gathered}\) & \((-1,-1,1)\) & \((-1,-1,0)\) & \(-1/4\) \\
\(\begin{gathered}(0,1,0)\\(1,1,2)\\(1,2,3)\end{gathered}\) & \((-1,-1,1)\) & \((-1,-1,0)\) & \(-1/4\) \\
\(\begin{gathered}(0,1,0)\\(1,2,3)\\(1,3,4)\end{gathered}\) & \((-1,-1,1)\) & \((-1,-1,0)\) & \(-1/4\) \\
\(\begin{gathered}(1,0,2)\\(1,1,3)\\(2,1,6)\end{gathered}\) & \((-1,-1,1)\) & \((-1,-1,0)\) & \(-1/4\) \\
\(\begin{gathered}(1,0,3)\\(2,1,8)\\(3,1,12)\end{gathered}\) & \((-1,-1,1)\) & \((-1,-1,0)\) & \(-1/4\) \\
\(\begin{gathered}(0,1,1)\\(1,2,4)\\(1,3,4)\end{gathered}\) & \((1,1,-1)\) & \((1,0,-1)\) & \(1/4\) \\
\(\begin{gathered}(0,1,2)\\(1,1,5)\\(1,2,6)\end{gathered}\) & \((1,1,-1)\) & \((1,0,-1)\) & \(1/4\) \\
\(\begin{gathered}(0,1,3)\\(1,0,4)\\(1,1,6)\end{gathered}\) & \((1,1,-1)\) & \((1,0,-1)\) & \(1/4\) \\
\(\begin{gathered}(1,0,4)\\(1,1,6)\\(2,1,9)\end{gathered}\) & \((1,1,-1)\) & \((0,1,-1)\) & \(1/4\) \\
\(\begin{gathered}(1,0,4)\\(2,1,9)\\(3,1,12)\end{gathered}\) & \((1,1,-1)\) & \((0,1,-1)\) & \(1/4\) \\
\end{longtable}

For completeness the curve term of \eqref{iv:k101:eq:FP.2}, obtained by
expanding the three normal factors, is
\begin{equation}
R_u(C)=-\frac{1}{24\prod_i w_i}
 \sum_i\left(\frac{4-\sum_jw_j^2}{w_i}+2w_i\right)
            \deg N_i.
\label{iv:k101:eq:FL.14}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:CS.25}
\endgroup
\end{equation}
It gives five negative quarters and five positive quarters.
The sum is zero in each O or T fundamental copy. The
physical line \(M=U^{-1}\) negates each displayed
individual value and retains the same zero sum.

Every full matrix \(E,N,EN\), physical weight, selected-height
row and point/theta unit exponent is part of the displayed source and
line correspondence.  These give the complete clutch of the ten
interface curves; their local minimal faces agree with the
preceding extraction.

\paragraph{Strict-source normal characters on the full overlap.}\phantomsection\label{iv:k101:part:FL.7}

The native and complementary chain equations are
\(A_jB_j=\epsilon\), \(X_jY_j=\sigma\), with
\(\epsilon=\chi\sigma\). Their strict-source normal map and inverse
are \eqref{iv:k101:eq:SS.6}. In particular the positive coefficient
contains the section ideal through \(A_j=\eta_e s_e\), while the
negative coefficient has the identity map. The full point frame is
\(\sigma_a/r_a\), carried by \eqref{iv:k101:eq:FL.11}.
The source map is the same odd-\(b\) chord. The refinement factors
are the complete parent morphisms in
\hyperref[iv:k101:part:SS.2]{the strict normal-bundle calculation}.

\paragraph{The common-refinement normal factors.}\phantomsection\label{iv:k101:part:FL.8}

The raw-parent arrows \eqref{iv:k101:eq:FL.3} and \eqref{iv:k101:eq:FL.15} are carried by the following
parent morphism to the common refinement.  Its additional
normal factors along the O/T sections determine the normal lines on
the final fixed surfaces.

For the strict faces, the full parent monomials and their inverses
are \eqref{iv:k101:eq:SS.7}; the resulting section and fourth-root
line factors are \eqref{iv:k101:eq:SS.8}. Their derivation uses the
native/complementary map \eqref{iv:k101:eq:SS.6} at the same source point.

For the exceptional face \(A_j,A_{j+1}\), the third
rays are respectively
\begin{equation}
(0,1,0),\quad(1,1,2),\quad(2,1,6),\quad(3,1,12).
\label{iv:k101:eq:FL.19}
\end{equation}
Writing the tangent coordinate as v gives the
parent maps in normal coefficients \((s,t)\)
\[
 s=n_+,\qquad t=v^j n_-.
\]
On \(v\ne0\), their inverse is \(n_+=s\), \(n_-=v^{-j}t\).
The second source graph chart in \eqref{iv:k101:eq:FL.8} therefore has
\begin{equation}
A=n_+,\qquad B=v^{j+1}n_-.
\label{iv:k101:eq:FL.20}
\end{equation}
Consequently the refined exceptional-fibre normal
degrees in negative/positive physical order are
\((-j-1,0)\). This follows from the specified
\(p=1/v\) coordinate clutch, including its inverse;
the point-section factors remain in their Cartier frames. The raw-parent pair \((-1,0)\)
is its raw-parent value and is the refined value
at j zero.

The strict surface star has tangent rays
\((0,1),(1,1),(2,1),(3,1),(4,1)\) in the source coordinates
\((T_0,T_1)\). Its full normal-degree table, integral intersection
map and boundary-character comparison are
\eqref{iv:k101:eq:SS.13} and
\hyperref[iv:k101:part:SS.4]{the relative normal intersections}.
They give relative squares \(-3/4,-1,-3/4,0\) at each O/T point.
The exceptional parent arrows above and those strict normal maps
are the inputs to the compact-star calculation.

\paragraph{The orbifold source and its section lines.}\phantomsection\label{iv:k101:part:SS.1}\label{iv:k101:part:strict-surfaces}

On the complementary central source the equation is
\begin{equation}
\bar Y^2=\bar X^3-2\chi^2\bar X^2+\bar X,
 \qquad
 \gamma(\chi,\bar X,\bar Y)=(i\chi,-\bar X,-i\bar Y).
\label{iv:k101:eq:SS.1}
\end{equation}
Its overlap with the native finite source is the map
\begin{equation}
t_e=\chi^{-4},\qquad x_e=\chi^{-2}\bar X,
 \qquad y_e=\chi^{-3}\bar Y.
\label{iv:k101:eq:SS.2}
\end{equation}
The native source is \(y_e^2=x_e^3-2x_e^2+t_ex_e\),
with its \(I_2\) resolution at zero. At O use
\(\eta_e=-x_e/y_e\), \(\eta=-\bar X/\bar Y\).
At T use the resolved coordinate \(b_0=y_e/t_e\)
and \(\bar Y\). The two complete source-normal arrows are
\begin{equation}
\eta_e=\chi\eta,
 \qquad b_0=\chi\bar Y.
\label{iv:k101:eq:SS.3}
\end{equation}
They extend through the native \(I_2\) chart by \eqref{iv:k101:eq:IA.5}--\eqref{iv:k101:eq:IA.10}.
In both cases the source coordinate is a regular local
coordinate along the whole section. The two sections are
disjoint: they are O and the distinct two-torsion point T
on each smooth fibre, distinct smooth points on the native
\(I_2\) resolution, and distinct points on the good fibre at
\(\chi=0\). These same charts give their source
normal bundles.

Let \(\bar S\) denote this proper source with the fourth-root finite charts at infinity. Let L be the pullback
of the base line with frame transition
\begin{equation}
e_\infty=\chi^{-1}e_{\rm fin}.
\label{iv:k101:eq:SS.4}
\end{equation}
This is the genuine fourth-root line: its fourth power has
transition \(q_\infty^{-1}\), where
\(q_\infty=\chi^4\). Thus \(L^4=\mathcal O(F)\)
for a full source fibre F, by this explicit frame map.
On a section its degree is one quarter, including the
order-four finite chart factor. Two different fibres are
disjoint, so \(L^2=0\).

\eqref{iv:k101:eq:SS.3} makes the coefficient of the source normal line
transform by \(\chi^{-1}\) from the finite to the root
chart. Its frame therefore transforms by \(\chi\).
The normal degree of either section is minus one quarter.
The specified source and base maps consequently give
\begin{equation}
O^2=T^2=-\frac14,\qquad O\cdot T=0,
 \qquad L\cdot O=L\cdot T=\frac14,\qquad L^2=0.
\label{iv:k101:eq:SS.5}
\end{equation}
The point-line frame used throughout is the \(\sigma_a/r_a\). At \(\sigma=0\), both stated even
a satisfy \(aG=O\), and the point-line trivialization is
literal: in its O chart \(r_a=(\tau-\tau(aG))/\tau\),
and away from those two sections it is the canonical point
section. On the selected Tate disc the chosen representative
has \(P_G^2=Q^h\); its unit valuation forces h zero and
its prescribed limit gives \(P_G=-1\). Thus the full
point/theta comparison restricts to one, without a source
period reindex. These are the precise line maps on the
selected and finite-native overlaps of \eqref{iv:k101:eq:SS.2}.

\paragraph{The common-refinement normal bundle.}\phantomsection\label{iv:k101:part:SS.2}

The physical weights are positive on the line-chain X
coordinate and negative on Y. In an ordinary chain
\(X_jY_j=\sigma\), the strict source graph has
\[
 X_j=\eta s,\quad Y_j=t,\quad v=st,
 \quad\sigma=\eta st.
\]
The native chain has \(A_jB_j=\epsilon\),
\(A_j=\eta_e s_e\), \(B_j=t_e\). Here the symbols
t and \(t_e\) denote normal coefficients in these
two displays. The source-base coordinate is unchanged.
The full chain arrow is
\begin{equation}
X_j=\chi^jA_j,\quad Y_j=\chi^{-j-1}B_j,
 \qquad s=\chi^{j+1}s_e,\quad t=\chi^{-j-1}t_e.
\label{iv:k101:eq:SS.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FL.15}
\endgroup
\end{equation}
On the same \(\chi\ne0\) overlap, the inverse is
\[
 A_j=\chi^{-j}X_j,\quad B_j=\chi^{j+1}Y_j,\qquad
 s_e=\chi^{-j-1}s,\quad t_e=\chi^{j+1}t.
\]
Substitution in both directions preserves the source equation
\(\epsilon=\chi\sigma\) and both line-chain equations.

The common 38-cone fan further refines this raw parent.
For the strict face \(C_j,C_{j+1}\), its third rays are
the following ordered rays for \(j=0,1,2,3\):
\begin{equation}
(1,3,4),\quad(1,2,6),\quad(1,1,6),\quad(1,0,4).
\label{iv:k101:eq:FL.16}
\end{equation} If this ray is \((1,k,l)\), the
complete coordinate map is
\[
 \eta=a,\quad v=a^k n_-n_+,
 \quad V=a^l n_-^j n_+^{j+1}.
\]
Write \((s,t)\) for the two alternating-parent normal coefficients. Substitution gives
\begin{equation}
s=\frac{V}{\eta^{j+1}v^j}
             =a^{3-j}n_+,
 \qquad t=n_-.
\label{iv:k101:eq:SS.7}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FL.17}
\endgroup
\end{equation}
On \(a\ne0\), the inverse is \(n_+=a^{j-3}s\), \(n_-=t\).
The forward monomials extend over \(a=0\) as the proper parent map.
This proves the additional section-ideal power at both O
and T. Away from those sections the factor is invertible
and is the same full parent map. Combining \eqref{iv:k101:eq:SS.3}, \eqref{iv:k101:eq:SS.6}
and \eqref{iv:k101:eq:SS.7} gives the orbifold normal extensions
\begin{equation}
N_{+,j}=\mathcal I_{O+T}^{\,4-j}\otimes L^j,
 \qquad N_{-,j}=L^{-j-1}.
\label{iv:k101:eq:SS.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FL.18}
\endgroup
\end{equation}
Their coefficients in the refined O/T root chart have
characters \(\chi^4\) and \(\chi^{-j-1}\).
The section ideal itself supplies \(4-j\) of the
positive powers, and L supplies the remaining j.
This specifies both the line morphism and its finite
character. The full point-line factors have the same
central trivialization described after \eqref{iv:k101:eq:SS.5}; their
off-component units remain in the normal chart maps.

On the selected source chart \(xy=q\), the j-th
\(\sigma\)-factor chart has coordinates
\begin{equation}
\sigma=st,\qquad U=\sigma^j s,
 \qquad V=t\sigma^{3-j}xy,
 \quad0\le j\le3.
\label{iv:k101:eq:SS.9}
\end{equation}
Its strict fixed surface is \(s=t=0\), with the source coordinates x,y. In the period block
the selected/ordinary comparison has index zero and
therefore no additional q power on these four \(\sigma\)
charts. Its complete point factor is the same \(\psi\)
whose restriction was proved one. The source period has
line multiplier \(P_G^a=1\) on the central source.
Hence \eqref{iv:k101:eq:SS.8} closes across the entire selected source
disc in the specified reference, with no extra fibre
divisor or annular integer.

The original finite cap lies on the large-\(\sigma\) domain.
It has no point on these \(\sigma\)-zero strict surfaces.
Its \(AB^{j_\gamma}\) square is unchanged in
the surrounding comparison family. No cap character
has been used to alter \eqref{iv:k101:eq:SS.8}.

\paragraph{The exact strict surface resolution.}\phantomsection\label{iv:k101:part:SS.3}

For each strict face, the four 238-chart tangent
cones project to the source rays
\((0,1),(1,1),(2,1),(3,1),(4,1)\) in
\((\operatorname{ord}\chi^4,\operatorname{ord}\chi\eta)\).
They give the same source morphism
\eqref{iv:k101:eq:ASa}
at each O/T quotient point. Thus these strict-source
stars are the minimal \(A_3\) source resolution, by
their invariant maps and all four inverse charts.
The other two-torsion pair gives the \(A_1\) source
resolution \((\rho,z)\mapsto(\rho,\rho z,\rho z^2)\).
Away from those quotient points the fixed source maps
are \eqref{iv:k101:eq:SS.2}, the identity source charts \eqref{iv:k101:eq:SS.9} and the native
\(I_2\) graph charts. They have inverse source coordinates
on each indicated open. They glue by the same source
functions. Therefore the completed strict source
surface in every index is the minimal native
surface \(S_0\), through this chartwise isomorphism.

The source comparison above proves
\(p_1(\bar S)=-6\). The exact two \(A_3\) comparisons each
change \(p_1\) by \(-15/2\), and the \(A_1\) comparison
changes it by \(-3\). Thus the tangent number on each
completed strict surface is
\begin{equation}
\int_{S_0}p_1=-24.
\label{iv:k101:eq:SS.11}
\end{equation}
The invariant volume and common outward boundary vector field are
those in \hyperref[iv:k101:part:source-resolution]{the full source
resolution} and its following tangent calculation.

\paragraph{Integral normal intersections and their boundary characters.}\phantomsection\label{iv:k101:part:SS.4}

Write \(D_j=c_1(N_{+,j})-c_1(N_{-,j})\). Formula \eqref{iv:k101:eq:SS.8}
and the section intersections \eqref{iv:k101:eq:SS.5} give
\[
 D_j=-(4-j)(O+T)+(2j+1)L,
\]
\begin{equation}
D_j^2=-\frac{(4-j)^2}{2}-(4-j)(2j+1).
\label{iv:k101:eq:SS.12}
\end{equation}
The four orbifold squares are
\(-12,-27/2,-12,-15/2\).

The normal degrees in the three \(A_3\) exceptional curves,
in negative/positive physical order, are precisely
\begin{equation}
\begin{array}{c|ccc}
 j&C_1&C_2&C_3\\\hline
 0&(1,0)&(0,0)&(0,0)\\
 1&(1,0)&(-1,0)&(1,0)\\
 2&(0,0)&(0,0)&(1,0)\\
 3&(0,0)&(0,0)&(0,0).
\end{array}
\label{iv:k101:eq:SS.13}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:FL.21}
\endgroup
\end{equation}
These are the normal monomial clutches of the four-cones. Both auxiliary-circle evaluations use the same full cone matrices
and unit exponents.  The integral intersection matrix is
\[
 I=\begin{pmatrix}-2&1&0\\1&-2&1\\0&1&-2\end{pmatrix}.
\]
For each row let d be the positive-minus-negative
degree vector. The relative lift is the exact rational
solution \(Iq=d\), and the relative square is
\(d^tI^{-1}d\). This gives
\(-3/4,-1,-3/4,0\) at each O/T point. The boundary
class is included: in the ordered source chain its
restriction is \(d_1+2d_2+3d_3\bmod4=-(j+1)\).
This is the line clutch carried by the
quotient coefficient character in \eqref{iv:k101:eq:SS.8}. Thus the
comparison uses its specified flat boundary holonomy.

The sign of this boundary class is fixed by a section map. The coefficient-character-one line has
the equivariant section \(\chi\). Its strict divisor
is the source ray \((4,1)\), meeting the third
exceptional curve once. Its boundary Chern class is
therefore \(e_3\) in \(\operatorname{coker}I\).
The three displayed integral relations give
\(e_3=3e_1=-e_1\bmod4\). Consequently fibre
coefficient character h maps to boundary Chern
class \(-h\) in this ordered chain convention.
\eqref{iv:k101:eq:SS.8} has D coefficient character \(j+1\), agreeing
exactly with the class \(-(j+1)\) computed from
\eqref{iv:k101:eq:SS.13}. This also specifies the generator used in
the rational relative comparison.

More explicitly, the boundary is the lens space
given by the quotient of the source sphere. Its cellular
complex has differential \(d_2=[4]\) and other positive
differentials zero, so its first and second rational
cohomology vanish. The long exact sequence of the pair
therefore identifies the relative and absolute second
rational cohomology of this resolution neighbourhood.
The integral intersection map in their zero-section and
fibre-disc bases is I. The integral normal line
has degree vector d; its unique rational relative lift
has coefficient vector \(I^{-1}d\). Its pairing with
the same absolute class is precisely
\(d^tI^{-1}d\). The full normal monomials identify its
boundary line with the stated flat orbifold character,
so matching the two connections uses that exact relative
class. This explains both the rational coefficients and
the integral boundary torsion in the comparison.

At the \(A_1\) source patch the complete line morphism is
\(\ell=\chi a\), with its order-two character.
The integral matrix \([-2]\) and degree \(\pm1\)
give the relative D square \(-1/2\), as already
proved with the exact boundary map \eqref{iv:k101:eq:MR2a}--\eqref{iv:k101:eq:MR2d}.
Combining these specific relative extensions with
\eqref{iv:k101:eq:SS.12} yields the resolved squares
\begin{equation}
(D_0^2,D_1^2,D_2^2,D_3^2)=(-14,-16,-14,-8).
\label{iv:k101:eq:SS.14}
\end{equation}

\paragraph{The resulting strict-surface part of the boundary contribution.}\phantomsection\label{iv:k101:part:SS.5}

For these normal weights \((+1,-1)\), the
positive-hyperplane residue is
\((p_1-3D^2)/24\). Equations \eqref{iv:k101:eq:SS.11} and \eqref{iv:k101:eq:SS.14} give
\begin{equation}
(R_u(S_0),R_u(S_1),R_u(S_2),R_u(S_3))
       =\left(\frac34,1,\frac34,0\right).
\label{iv:k101:eq:SS.15}
\end{equation}
Their sum is \(5/2\). The four isolated points of the
same \(\mu_2\) resolution add \(1/4\), giving
\(11/4\) for this strict-source-plus-\(\mu_2\) part of the
positive-hyperplane ledger. Equivalently, retaining
the \(A_1\) orbifold source patches and using the proved
zero total \(\mu_2\) correction gives the same \(11/4\).
This equality follows through the common
boundaries and their line characters.

The physical line is \(M=U^{-1}\). Its cubic and
Pontryagin-linear integrals both change sign, so the
same strict-source-plus-\(\mu_2\) part has physical value
\(-11/4\). The O/T interior points and curves,
the exceptional-source surfaces, the refinement
surfaces and the moving selected reference cap
are separate entries in the existing boundary
equation.  Their complete pairs are evaluated separately below and
then summed with these strict-source and finite-point terms.

The following compactification supplies fourteen
exceptional/refinement surface stars and twelve source-graph curves
in each of the two O/T copies.  Its genuine point-line coordinates
and common factor refinement are those already constructed.

\paragraph{The other source graph chart and its genuine line.}\phantomsection\label{iv:k101:part:CS.1}

Use the quotient torus characters
\begin{equation}
(T_0,T_1,T_2,T_3)=(\chi^4,\chi\eta,v,V),
 \qquad \sigma=\eta v.
\label{iv:k101:eq:CS.1}
\end{equation}
At O, \(\eta=-\bar X/\bar Y\) is the formal source
coordinate. At T, \(\eta=\bar Y\), and the source equation
solves for \(\bar X\) because its \(\bar X\)-derivative is a unit.
These are precisely the two source graphs already used in \hyperref[iv:k101:part:EI.1]{the source and Cartier construction}.
The complementary blowup chart is
\begin{equation}
\eta=\sigma p,\qquad
 p=v^{-1},\qquad
 \chi\sigma=T_1T_2.
\label{iv:k101:eq:CS.2}
\end{equation}
Its inverse on the overlap is \(v=p^{-1}\), \(\eta=\sigma p\).
The source functions are the original functions composed with
these two displayed graph maps. In particular this chart includes
\(p=0\) as a source-graph point.

For every ordinary line-chain label \(j\), take the chart
\begin{equation}
X_jY_j=\sigma,\qquad V=\sigma^jX_j,
 \qquad (\chi,p,X_j,Y_j).
\label{iv:k101:eq:CS.3}
\end{equation}
The residual source quotient and physical circle are \begin{equation}
\gamma(\chi,p,X_j,Y_j)
   =(i\chi,p,i^jX_j,i^{-j-1}Y_j),\qquad
 \delta_\theta(X_j,Y_j)
   =(e^{i\theta}X_j,e^{-i\theta}Y_j).
\label{iv:k101:eq:CS.4}
\end{equation}
Thus \eqref{iv:k101:eq:CS.2} preserves both actions, including every \(j\bmod4\)
character.

Here \(V\) is the coefficient in the full genuine point-line frame.
To spell this out at O, write
\begin{equation}
c_a(\chi,\sigma)=\frac{\bar\tau(aG)}{\sigma},
 \qquad
 r_a=\frac{p-c_a}{p},\qquad
 e_a=\frac{\sigma_a}{r_a}.
\label{iv:k101:eq:CS.5}
\end{equation}
The two section ideals are \(p\) and \(p-c_a\). The numerator
\(\sigma_a\) is the point-line section with exactly their
zero and pole, as in \hyperref[iv:k101:part:cartier]{the horizontal Cartier calculation}. Their
quotient in \eqref{iv:k101:eq:CS.5} is therefore a nonzero local line frame through
both section charts. This is a module map on those two Cartier
generators. It remains valid at their coincidence, with the full
source graph retained. In the \(v\)-chart the same function is
\(r_a=1-c_av\); the two formulas are equal on the overlap.
At T the canonical point section gives the same line frame,
since \(aG\) lies in the O chart. Consequently the coefficient
\(V\) is unchanged in \eqref{iv:k101:eq:CS.2}. The \(\mu_4\) action fixes the point
coefficient: \(\bar\tau\) and \(\bar\tau(aG)\) have the same
character, so their ratio in \eqref{iv:k101:eq:CS.5} is invariant.

The full source reset is the odd-\(b\) translation graph.
On the central graph it sends O:\(p\) to T:\(p-b\), and T:\(p\)
to O:\(p-b\), with the full analytic source formula off the
central graph. Its normal line map is the Hom unit,
and its line-chain label changes by four. The inverse is the
inverse source graph and reciprocal line unit. The changes of
the source coordinate may contain normal products; their
linearization on a fixed component is the displayed source
map, and differentiation of a nonzero line unit multiplies a
vanishing normal coefficient. Thus the normal map on the
component is precisely the full coefficient map used below.
The period arrows preserve the graph centres and lift to the
same common refinements by their recorded monomial maps.

\paragraph{The finite source-base arrow and the selected value.}\phantomsection\label{iv:k101:part:CS.2}

The native finite source is carried by the equations
\begin{equation}
t_e=\chi^{-4},\qquad
 x_e=\chi^{-2}\bar X,\qquad
 y_e=\chi^{-3}\bar Y.
\label{iv:k101:eq:CS.6}
\end{equation}
At the O and T sections the regular source coordinate obeys
\(\eta_e=\chi\eta\). Since \(\epsilon=\chi\sigma\), the
source-graph coordinate \(p=\eta/\sigma=\eta_e/\epsilon\)
is unchanged. The native chain coefficients have the full
arrow
\begin{equation}
X_j=\chi^jA_j,\qquad
 Y_j=\chi^{-j-1}B_j,\qquad
 A_jB_j=\epsilon.
\label{iv:k101:eq:CS.7}
\end{equation}
Both genuine point frames coincide: the numerator and
denominator of \(r_a\) are multiplied by the same \(\chi\)
in \eqref{iv:k101:eq:CS.6}. Thus \(V\) is the same genuine coefficient on the
two sides. The native torus characters are exactly
\begin{equation}
(t_e,\eta_e,v,V)=(T_0^{-1},T_1,T_2,T_3).
\label{iv:k101:eq:CS.8}
\end{equation}
\hyperref[iv:k101:part:IA.1]{The compact source and period construction} supplies their two source charts through the native \(I_2\)
fibre. The full source equations and the point-line
Cartier map extend there, so \eqref{iv:k101:eq:CS.8} extends over that finite
base value with those charts.

At the selected value, use the 39-chart extension of \hyperref[iv:k101:part:FO.1]{the common factor refinement}.
Its source equation is \(xy=q\), and its line equation is
\begin{equation}
UV=\sigma^4q.
\label{iv:k101:eq:CS.9}
\end{equation}
The ordinary/selected line arrow is
\begin{equation}
X_k=\psi^{-1}q^{\ell}s_r,\qquad
 Y_k=\psi q^{-\ell}t_r,\qquad
 k=4\ell+r-1.
\label{iv:k101:eq:CS.10}
\end{equation}
Here \(\ell\) is the period-block label.
The four internal chain-node residues are
\(j=0,1,2,3\) in the surface lists. Every component used here is represented in block \(\ell=0\).
This is precisely the block of the \(Q_0\) extension in \hyperref[iv:k101:part:FO.6]{the selected chart construction}.

On the central source the chosen Tate representative of
the two-torsion section is the holomorphic unit branch
with limit \(-1\). Its square is \(Q^h\); its valuation at
the selected node is zero, so \(h=0\) and \(P_G=-1\)
on the whole selected disc. For both stated even values
of \(a\), \(P_G^a=1\) in this representative. The point
generator of \eqref{iv:k101:eq:CS.5} and its theta generator consequently
have ratio \(\psi=1\) on every component in this construction.
This statement includes their section charts by the
Cartier module maps, with no source-period reindex.
For the exceptional p-chart, this restriction can
also be checked in the full coefficients without
evaluating a meromorphic quotient at a zero. Put
\(b=P_G^a\), \(\tau=\sigma p\),
\(\tau_a=\sigma c_a\), and write
\[
 Z(\tau)-1=\tau u(\tau),\qquad
 b-1=\tau_a u(\tau_a).
\]
With \(E\) the full remaining theta-product unit,
the quotient is
\begin{equation}
\frac{f_b(Z)}{r_a}
 =\frac{Z(\tau)-Z(\tau_a)}{\tau-\tau_a}
   \frac{\tau}{Z(\tau)-1}\frac{E}{b}.
\label{iv:k101:eq:CS.10a}
\end{equation}
The first factor is the holomorphic divided
difference. At \(\sigma=0\), it cancels the
second factor, and \(E/b=1\). This proves
\(\psi=1\) through \(p=0\) and \(p=c_a\) in
the same nonzero Cartier frame, with its inverse.
Therefore \eqref{iv:k101:eq:CS.10} has zero extra q exponent and unit one
on these components. The Q0 tangent arrow in the complete
39-chart fan supplies the extension at \(q=0\).
It identifies the finite-base normal bundle used below through that full extension.

The original finite \(m\)-cap lies on its large-\(\sigma\)
domain. These compact components lie in \(\sigma=0\), so
they do not meet that cap. On the surrounding overlap the
ordinary/root square is still
\(\Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha\).
In particular the quarter-turn is \(AB^{j_\gamma}\) and
the fourfold word is \(A^4B^{\sum j_\gamma}\), with
\(A^m=B^n\). None of these integers or finite characters
is changed by \eqref{iv:k101:eq:CS.2}, \eqref{iv:k101:eq:CS.8} or \eqref{iv:k101:eq:CS.10}.

\paragraph{The complete chart stars.}\phantomsection\label{iv:k101:part:CS.3}\label{iv:k101:part:compact-stars}

All rays below are expressed in the quotient lattice dual
to \eqref{iv:k101:eq:CS.1}. The two added boundary rays are
\begin{equation}
R_p=(0,1,-1,0),\qquad F_-=(-1,0,0,0).
\label{iv:k101:eq:CS.11}
\end{equation}
Indeed \(p=T_2^{-1}\) has value one on \(R_p\), while
\(\chi^4,\chi\sigma,V\) have value zero. The finite
coordinate \(t_e=T_0^{-1}\) has value one on \(F_-\),
while \(\eta_e,v,V\) have value zero. These are the
coordinate morphisms \eqref{iv:k101:eq:CS.2} and \eqref{iv:k101:eq:CS.8}, with their stated
inverses.

The 238-cone ordinary quotient refinement has sixteen
three-faces on which the \(v\)-coordinate is a unit.
Cone each of those faces with \(R_p\). This gives the
sixteen p-graph charts. Cone each of the 38
common three-cones with \(F_-\), and add the four
charts
\begin{equation}
\langle F_-,R_p,A_j,A_{j+1}\rangle,\qquad
 A_j=(0,1,0,j),\quad 0\le j\le3.
\label{iv:k101:eq:CS.12}
\end{equation}
The resulting list has \(238+16+38+4=296\) charts.
Every matrix has determinant of absolute value one in
the quotient lattice. The new charts carry \eqref{iv:k101:eq:CS.4} and
the full source and Hom units of their parent cones.
On overlaps the full coordinate map is exactly
\begin{equation}
z_{\rm target}
   =z_{\rm source}^{\,N_{\rm target}^{-1}N_{\rm source}}
       \cdot g_{\rm target,source},
\label{iv:k101:eq:CS.13}
\end{equation}
where the exponent matrix and every parent source/Hom
unit exponent is given by the inverse target matrix applied to its coefficient character. The inverse matrix gives
the inverse map on the stated localized overlap.
The coefficients \(g\) are the same analytic
units from \hyperref[iv:k101:part:EI.1]{the source and Cartier construction}, \hyperref[iv:k101:part:IA.1]{the compact source and period construction} and \hyperref[iv:k101:part:FO.1]{the common factor refinement}; \eqref{iv:k101:eq:CS.5} and \eqref{iv:k101:eq:CS.10} identify
their restrictions on the compact components.

We verify completeness of each surface star directly. For a fixed face \(F\) of
rank two, choose one incident regular chart. Let
\(Q\) be the two tangent rows of its inverse matrix,
and \(R\) the two tangent columns of its matrix.
Then \(QR=I_2\) and \(Q\) kills both rays of \(F\).
For every incident chart, project its other two rays
by \(Q\). The projected rays form a cyclic
list \(r_0,\ldots,r_{s-1}\) satisfying
\begin{equation}
\det(r_i,r_{i+1})=1,
 \qquad
 \{\text{incident cones}\}
    =\{\langle r_i,r_{i+1}\rangle: i\bmod s\}.
\label{iv:k101:eq:CS.14}
\end{equation}
Their angular order is checked using integral cross
products and the two half-planes. There are no repeated
cones, and this order goes once around the whole plane.
Thus these source charts cover a compact
surface, with exactly the displayed common edges.
The morphisms \eqref{iv:k101:eq:CS.13} are its full normal overlaps.

For each of the twelve remaining v-unit curves, there
are exactly two incident fixed-curve charts: one
v-chart and one added p-chart. Their tangent
coordinates are exactly \(v,p\) with \(p=1/v\).
Their full normal rows in \eqref{iv:k101:eq:CS.13} identify the three
normal lines. This proves that each curve closes to
one \(\mathbb P^1\), with no additional fixed branch.
All fourteen surfaces and all twelve curves are
extracted by their minimal fixed faces, so a shared
chart does not duplicate a component.

\paragraph{Period orbits and the two source copies.}\phantomsection\label{iv:k101:part:CS.4}

The chronological period acts on the labelled source
copies by
\begin{equation}
B:(C,j)\longmapsto(\bar C,j+4),\qquad
 C\in\{O,T\},\qquad \bar O=T,\quad\bar T=O.
\label{iv:k101:eq:CS.15}
\end{equation}
The root action \(\gamma\) fixes O and T; it has
already been taken in the quotient lattice used in
\eqref{iv:k101:eq:CS.11}. For each residue \(j\bmod4\), the orbit of
\((O,j)\) contains \((T,j+4)\) and \((O,j+8)\),
while the orbit of \((T,j)\) contains \((O,j+4)\)
and \((T,j+8)\). These are two distinct orbits.
A power of B which preserves the chain label is zero;
the remaining finite root action does not exchange
the two sections. The source reset \(p\mapsto p-b\)
is the map within the image graph and does
not remove the chain index.

Hence every local exceptional/refinement type and
every compact p-curve below appears in two source
copies. The four strict source surfaces of \hyperref[iv:k101:part:SS.1]{the strict-surface calculation} each
contain both an O and a T section; that geometric
incidence does not identify the two separate
exceptional stars. The maps \eqref{iv:k101:eq:CS.15} determine
their multiplicity.

\paragraph{Normal intersections from the full coefficient maps.}\phantomsection\label{iv:k101:part:CS.5}

On any fixed surface the physical normal weights are
\((-1,+1)\). Let \(m_-\) and \(m_+\) be the corresponding
rows of \(N^{-1}\). The normal character difference is
\(m_D=m_+-m_-\). Subtract the same reference character
\(m_0\) on every chart. Its difference annihilates the
fixed face, so it descends to the tangent quotient:
\begin{equation}
\ell_N=(m_D-m_0)R.
\label{iv:k101:eq:CS.16}
\end{equation}
For a tangent ray \(r\), the Cartier coefficient is
\(\ell_N(r)\). Indeed a coefficient arrow
\(n_{\rm target}=g\,n_{\rm ref}\) gives the vector-frame
identity \(e_{\rm ref}=g\,e_{\rm target}\). The
meromorphic reference vector frame has local
coefficient \(g\), with the positive order of that
function. Applying this to the quotient of the
positive and negative frames gives exactly
\(\ell_N(r)\) for \(D=N_+\otimes N_-^*\).
The two adjacent charts give the same coefficient
by the two normal rows of \eqref{iv:k101:eq:CS.13}; the two transition formulas give that equality on every ray.
Adding the reference character back is a single
global meromorphic frame; it changes the displayed
divisor by a principal divisor and leaves its square
unchanged.

The integral tangent intersection matrix has entries
\begin{equation}
I_{i,i+1}=1,\qquad
 I_{ii}=-\det(r_{i-1},r_{i+1}),\qquad
 I_{ik}=0\quad(k\ne i,i\pm1).
\label{iv:k101:eq:CS.17}
\end{equation}
The wall relation gives \eqref{iv:k101:eq:CS.17} directly: the normal
coordinate transverse to the i-th invariant curve
has transition of degree
\(-\det(r_{i-1},r_{i+1})\), and adjacent coordinate
divisors meet once. If \(d\) is the integral
coefficient vector from \eqref{iv:k101:eq:CS.16}, then
\begin{equation}
D^2=d^tId,\qquad
 c_1(TF)^2=\mathbf1^tI\mathbf1,\qquad
 \int_Fp_1=\mathbf1^tI\mathbf1-2s.
\label{iv:k101:eq:CS.18}
\end{equation}
For the tangent formula, the logarithmic coordinate
vector fields give the usual divisor exact sequence
on these explicitly glued toric charts. The top
Euler number is the number \(s\) of their zero-dimensional
orbits, equivalently the zero count of a generic
torus vector field. This proves the last equality
using the same tangent atlas.

The auxiliary cocharacters \((2,7,11,23)\) and
\((3,11,17,41)\) give at each chart its tangent weights
\(t_1,t_2\) and normal weights \(n_-,n_+\).
The sums
\begin{equation}
\sum\frac{t_1^2+t_2^2}{t_1t_2},
 \qquad
 \sum\frac{(n_+-n_-)^2}{t_1t_2}
\label{iv:k101:eq:CS.19}
\end{equation}
agree with \eqref{iv:k101:eq:CS.18} for both choices. Thus the numerical
calculation has a full integral intersection proof
and two separate weight checks. The physical normal
weights themselves remain \((-1,+1)\).

The four exceptional-source surfaces have the
complete tangent rays
\begin{equation}
(1,0),(0,1),(-1,0),(0,-1).
\label{iv:k101:eq:CS.20}
\end{equation}
Their source charts are therefore the explicit four
product charts in coordinates \((q_\infty,v)\),
\((q_\infty,p)\), \((t_e,v)\), \((t_e,p)\), with
\(t_e=q_\infty^{-1}\) and \(p=v^{-1}\).
In negative/positive normal order their nontrivial
coefficient arrows are
\begin{equation}
n_{-,{\rm finite}}=q_\infty n_{-,\infty},
 \qquad
 n_{-,p}=v^{j+1}n_{-,v},\qquad
 n_{+,{\rm target}}=n_{+,{\rm source}}.
\label{iv:k101:eq:CS.21}
\end{equation}
These follow from the full four-by-four matrices,
including the refinement factor \(v^j\) in \hyperref[iv:k101:part:FL.8]{the parent normal map}. In the
stated coefficient convention \eqref{iv:k101:eq:CS.21} identifies
\begin{equation}
N_-=\mathcal O(-1,-j-1),\qquad N_+=\mathcal O
 \quad\text{on }\mathbb P^1\times\mathbb P^1.
\label{iv:k101:eq:CS.22}
\end{equation}
Both product coordinates and both line clutches are
specified by \eqref{iv:k101:eq:CS.20}--\eqref{iv:k101:eq:CS.21}. Therefore
\(\int p_1=0\) and \(D^2=2(j+1)\).

For a fixed surface with weights \((-1,+1)\), the
weighted normal-link formula in the positive-hyperplane
convention is
\eqref{iv:k101:eq:MR2g}.
The physical line is \(M=U^*\), by \cref{night:P3K.68}\textquotesingle s
nonzero-vector line arrow; its characteristic pair
and its displayed expression both change sign.
The four exceptional-source values are consequently
\begin{equation}
{\cal R}_U=-\frac14,-\frac12,-\frac34,-1,
 \qquad \sum {\cal R}_U=-\frac52
\label{iv:k101:eq:CS.24}
\end{equation}
per O or T copy.

The ten refinement surfaces have the following exact
complete-star values. The first column gives the two primitive rays
in \((\eta,v,V)\); their inclusion in the quotient lattice is
\((a,b,c)\mapsto(0,a,b,c)\), with inverse projection on that hyperplane.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.3600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1600}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.1600}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Primitive face
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Number of tangent charts
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(\int p_1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(D^2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\({\cal R}_U\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\begin{gathered}(1,1,2)\\(1,1,3)\end{gathered}\) & 8 & -12 & 0 & \(-1/2\) \\
\(\begin{gathered}(1,1,3)\\(1,1,4)\end{gathered}\) & 8 & -12 & 1 & \(-5/8\) \\
\(\begin{gathered}(1,1,4)\\(1,1,5)\end{gathered}\) & 8 & -12 & -5 & \(1/8\) \\
\(\begin{gathered}(1,1,5)\\(1,1,6)\end{gathered}\) & 8 & -12 & -3 & \(-1/8\) \\
\(\begin{gathered}(1,2,3)\\(1,2,4)\end{gathered}\) & 6 & -6 & 0 & \(-1/4\) \\
\(\begin{gathered}(1,2,4)\\(1,2,5)\end{gathered}\) & 6 & -6 & -4 & \(1/4\) \\
\(\begin{gathered}(1,2,5)\\(1,2,6)\end{gathered}\) & 6 & -6 & 2 & \(-1/2\) \\
\(\begin{gathered}(2,1,6)\\(2,1,7)\end{gathered}\) & 8 & -12 & -4 & \(0\) \\
\(\begin{gathered}(2,1,7)\\(2,1,8)\end{gathered}\) & 8 & -12 & 0 & \(-1/2\) \\
\(\begin{gathered}(2,1,8)\\(2,1,9)\end{gathered}\) & 8 & -12 & -3 & \(-1/8\) \\
\end{longtable}

Their sum is \(-9/4\) per copy. The inverse chart matrices determine
the primitive tangent rays, normal divisor coefficients and integral
intersection matrix by \eqref{iv:k101:eq:CS.16}--\eqref{iv:k101:eq:CS.18}.
For example the first face has tangent rays
\[
 (1,0),(0,1),(-1,1),(0,-1),(1,-1),
 (4,-3),(3,-2),(2,-1)
\]
and normal divisor vector \((0,0,1,0,0,0,0,0)\).
These give \(\int p_1=-12,D^2=0\) by \eqref{iv:k101:eq:CS.17}--\eqref{iv:k101:eq:CS.18}.
The other nine faces use the same construction on their incident regular cones.

\paragraph{The twelve compact p-curves.}\phantomsection\label{iv:k101:part:CS.6}

Let \(M=N_p^{-1}N_v\) be the full character matrix
between the two charts of a curve. In the source
chart, \(v\) is the tangent coordinate. The matched
normal ray has coefficient one in its own normal
column and zero in the other two normal columns.
If its tangent entry is \(e_i\), the arrow is
\(n_{i,p}=v^{e_i}g_i n_{i,v}\), with the full point
unit by \eqref{iv:k101:eq:CS.5}. Its vector frame therefore
has degree \(-e_i\). This derives the sign from the
specified coefficient map.

The resulting weights and degrees are ordered by the three primitive
normal rays in the first column. Those triples map to the quotient
lattice by \((a,b,c)\mapsto(a,b,0,c)\); projection omitting the third
coordinate is its inverse on that hyperplane.

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
Primitive face & Physical weights & Normal degrees & \({\cal R}_U\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\begin{gathered}(0,1,1)\\(1,1,0)\\(2,1,0)\end{gathered}\) & \((1,-2,1)\) & \((0,-2,1)\) & \(1/8\) \\
\(\begin{gathered}(0,1,1)\\(1,1,1)\\(4,1,0)\end{gathered}\) & \((-3,4,-1)\) & \((-2,0,0)\) & \(1/108\) \\
\(\begin{gathered}(0,1,1)\\(2,1,0)\\(3,1,0)\end{gathered}\) & \((1,-3,2)\) & \((0,-3,2)\) & \(1/24\) \\
\(\begin{gathered}(0,1,1)\\(3,1,0)\\(4,1,0)\end{gathered}\) & \((1,-4,3)\) & \((0,-4,3)\) & \(1/48\) \\
\(\begin{gathered}(0,1,2)\\(1,1,1)\\(2,1,1)\end{gathered}\) & \((1,-2,1)\) & \((0,-4,2)\) & \(1/4\) \\
\(\begin{gathered}(0,1,2)\\(1,1,2)\\(2,1,1)\end{gathered}\) & \((-1,2,-1)\) & \((-3,0,0)\) & \(0\) \\
\(\begin{gathered}(0,1,3)\\(1,1,2)\\(4,1,0)\end{gathered}\) & \((3,-4,1)\) & \((6,-12,3)\) & \(-19/144\) \\
\(\begin{gathered}(0,1,3)\\(1,1,3)\\(2,1,2)\end{gathered}\) & \((-1,2,-1)\) & \((-4,0,0)\) & \(0\) \\
\(\begin{gathered}(0,1,3)\\(2,1,2)\\(3,1,1)\end{gathered}\) & \((-1,3,-2)\) & \((-4,0,0)\) & \(2/9\) \\
\(\begin{gathered}(0,1,3)\\(3,1,1)\\(4,1,0)\end{gathered}\) & \((-1,4,-3)\) & \((-4,0,0)\) & \(5/18\) \\
\(\begin{gathered}(1,1,1)\\(2,1,1)\\(4,1,0)\end{gathered}\) & \((-2,3,-1)\) & \((-4,2,0)\) & \(-1/108\) \\
\(\begin{gathered}(1,1,2)\\(2,1,1)\\(4,1,0)\end{gathered}\) & \((2,-3,1)\) & \((0,-6,3)\) & \(-1/18\) \\
\end{longtable}

For weights \(w_i\) and degrees \(d_i\), the precise
weighted curve expression used here is
\eqref{iv:k101:eq:FL.14}.
It is the expansion of the already proved
normal-link formula, retaining the finite weight
denominators. The sum of the twelve rows is
\(3/4\) per copy, or \(-3/4\) for the physical line. Both auxiliary
cocharacters give the same normal degrees from
the two fixed endpoints, with exactly opposite
nonzero tangent weights.

\paragraph{The compact-star characteristic contributions.}\phantomsection\label{iv:k101:part:CS.7}

The coefficient-to-frame identity in \eqref{iv:k101:eq:CS.16} identifies the difference line \(D=N_+\otimes N_-^*\).  The 296 source charts give
fourteen complete surface stars and twelve compact curve stars, with
the full normal overlaps and parent source/Hom coefficients already
specified.  Their integral values are as follows.

For one O/T copy the values are
\begin{equation}
\sum_{\rm exceptional}{\cal R}_U=-\frac52,\qquad
 \sum_{\rm refinement}{\cal R}_U=-\frac94,\qquad
 \sum_{p\text{-curves}}{\cal R}_U=\frac34.
\label{iv:k101:eq:CS.26}
\end{equation}
The source-period orbit argument \eqref{iv:k101:eq:CS.15} gives two
copies. The previously proved ten finite-base
interface curves have sum zero in each copy.
The existing interior-point/curve block and these
new closed stars have disjoint minimal faces;
the four strict source surfaces remain those of
\hyperref[iv:k101:part:SS.1]{the strict-surface calculation} and are counted once globally.

These statements identify the compact component
domains, source maps, normal clutches and their
fixed-inner values. The moving selected/reference
surface and the final outer-family/physical-line
orientation map remain separate entries of the
assembly. No total return or free integer is
deduced from \eqref{iv:k101:eq:CS.26} alone.

The remaining moving face \(\langle Q_0,Q_1\rangle\) is treated
with the original data \((a,b;m)=(6,1;2)\), norm \(n=1\), the finite character and scalar, the initial selected fan and the full
positive \(\epsilon\) circle.  Its specified reference cap is carried by
the source, Cartier, period and physical Hopf arrows.

\paragraph{The fixed surface and both blowdown maps.}\phantomsection\label{iv:k101:part:MC.1}\label{iv:k101:part:moving-base}

Let \(d=1-3\epsilon^2\),
\(\rho=\epsilon/\sqrt d\), \(\alpha=\epsilon/d\), and
\(u=\alpha/\rho=1/\sqrt d\), with the square root whose value is
one. These are the functions in \eqref{iv:k101:eq:EI.42}--\eqref{iv:k101:eq:EI.50}. Their inverses
on the chosen discs are
\begin{equation}
\epsilon=\frac{\rho}{\sqrt{1+3\rho^2}},\quad
 d=\frac1{1+3\rho^2},\quad
 u=\sqrt{1+3\rho^2},\quad \alpha=\rho u.
\label{iv:k101:eq:MC.1}
\end{equation}
All disc sizes below are chosen inside these inverse domains.
On one selected collar the fourth-root source coordinate is the
inverse \(\chi=\chi(\sigma,H)\) of \eqref{iv:k101:eq:EI.65}. On its fixed
surface \(H=q=0\),
\(\epsilon=\chi(\sigma,0)\sigma\) and
\(\rho/\sigma=\chi/\sqrt d\) are nonzero analytic units. We
retain these entire functions. The other three selected collars
are their images under the free fourth-root permutation of \eqref{iv:k101:eq:EI.71};
their quotient has this one representative, with no stabilizer
on the moving fixed surface.

The normalization coordinate is
\begin{equation}
Z=\frac{s-1}{s+1},\qquad z_1=u s,\qquad S=\alpha s=\rho z_1.
\label{iv:k101:eq:MC.2}
\end{equation}
The ideals at O and T are exactly \((Z-1,\sigma)\) and
\((Z+1,\sigma)\), with the full generator changes \eqref{iv:k101:eq:EI.79}.
Near O put \(v=z_1^{-1}\); then
\(Z-1=-2uv/(1+uv)\). Near T one has
\(Z+1=2z_1/(u+z_1)\). Thus their ideals are \((v,\rho)\) and \((z_1,\rho)\), by invertible two-by-two
diagonal generator maps whose coefficients have just been
displayed. The centres are distinct points of the central
\(\mathbf P^1_{z_1}\).

The q-factor chart of \eqref{iv:k101:eq:EI.69} has, on its y-factor representative,
\begin{equation}
y=s_Nt_N,\quad U=\sigma^4s_N,\quad V=t_Nx,
 \quad q=x s_Nt_N.
\label{iv:k101:eq:MC.3}
\end{equation}
Its fixed locus is \(s_N=t_N=0\), with coordinates \((\sigma,x)\).
At a source section graph \(\sigma=\eta v\), the last chart of
the nine-factor resolution has
\begin{equation}
U=\eta^4v^4s_N,\quad V=t_N,\quad q=s_Nt_N.
\label{iv:k101:eq:MC.4}
\end{equation}
Its fixed coordinates are exactly \((\eta,v)\). \eqref{iv:k101:eq:FO.26} leaves
this cone unchanged. All other common-refinement cones meet it
on its proper boundary faces, so they introduce no additional
modification of this fixed surface. Equations \eqref{iv:k101:eq:MC.3}--\eqref{iv:k101:eq:MC.4} and the
two source graph charts therefore identify this particular
fixed surface, as a complex surface over the parameter disc, with
\begin{equation}
F=\operatorname{Bl}_{(O,0),(T,0)}
                  (\mathbf P^1_{z_1}\times D_\rho).
\label{iv:k101:eq:MC.5}
\end{equation}
The charts at O are \(\rho=vS\) and \(v=\rho R\); the
charts at T are \(z_1=\rho z\) and \(\rho=z_1\zeta\).
On each overlap the inverse divides by the specified nonzero
coordinate. They are the ordinary blowup charts, including
their original parameter functions. The factors in \eqref{iv:k101:eq:EI.71}
carry their full normal maps. The dense source-chart equalities
extend on these charts because both sides are the displayed
holomorphic maps, with identical Cartier generators.

The original source comparison is also explicit. Before the
T blowup, the O blowup resolves \(S=\rho z_1\): in its first
O chart \((v,S)\), the original coordinates are
\((S,\rho)=(S,vS)\); in its second O chart \((\rho,R)\),
\(S=R^{-1}\), interpreted in the inverse chart at \(S=\infty\).
Away from O the map is \((z_1,\rho)\mapsto(\rho z_1,\rho)\).
These are exactly the two charts of the blowup of
\((S,\rho)=(0,0)\) in \(\mathbf P^1_S\times D_\rho\),
together with its unchanged complement. The inverse in the
first original blowup chart is \(z_1=S/\rho\); in the other
it is \(v=\rho/S\). Those formulas are coordinates of the
respective blowup charts and hence extend at the exceptional
curves. This proves the elementary-transform isomorphism.

The T centre then becomes \((z_1,\rho)=(0,0)\) on that first
exceptional curve. Its two charts give
\begin{equation}
S=\rho^2z,
 \qquad (h,k,\rho)=(-\zeta,-z_1^2\zeta,z_1\zeta),
\label{iv:k101:eq:MC.6}
\end{equation}
which is the complete \eqref{iv:k101:eq:EI.49} map to \(hk=\rho^2\). Inserting
it into \eqref{iv:k101:eq:EI.46} or \eqref{iv:k101:eq:EI.48} retains the original resolved source
map and both moving node branches. The total-transform
exceptional basis \((e_1,e_2)\) has intersection matrix
\(\operatorname{diag}(-1,-1)\); the first strict exceptional
curve is \(e_1-e_2\), with square \(-2\). The native exceptional
curves in \eqref{iv:k101:eq:MC.5} become \(-e_1,e_2\) after the reference cap is
attached, and the native central strict curve becomes
\(e_1-e_2\). Their complete chain has squares
\((-1,-2,-1)\) and adjacent intersections one. Thus both
descriptions retain the contracted curve and the two ordinary blowups.

\paragraph{The point and tensor arrows on the entire normalization.}\phantomsection\label{iv:k101:part:MC.2}

Write \(b=P^a\), where
\(P=-(1+\epsilon)/(1-\epsilon)\). We record the identities
for the two line exponents \(a=2,6\); the surface
contribution in this construction uses \(a=6\). The chosen nodal
theta ratio is
\begin{equation}
f_b(Z)=\frac{1-Z/b}{1-Z}
       =-\frac{1-b}{2b}(s-s_a),\quad
 s_a=\frac{1+b}{1-b},\quad S_a=\alpha s_a.
\label{iv:k101:eq:MC.7}
\end{equation}
This is a rational identity, including its zero and
pole divisors. \eqref{iv:k101:eq:EI.50} gives \(S_a(0)=-1/a\). The point line
on the original normalization has the globally nonzero
Cartier frame
\begin{equation}
e_M=\frac{\sigma_a}{S-S_a}.
\label{iv:k101:eq:MC.8}
\end{equation}
Here the numerator is the canonical meromorphic section of
divisor \([aG]-[O]\), and \(S-S_a\) has that same divisor;
the quotient is the stated line-module isomorphism, including
the inverse chart at infinity. Neither marked divisor meets
the original graph centre \(S=\rho=0\). Pulling \eqref{iv:k101:eq:MC.8} through
both blowups therefore leaves a nowhere-zero frame on F.

Let \(u_M\) be its coefficient. The coefficient in the
canonical meromorphic point frame is
\(v_M=u_M/(S-S_a)\). Combining this equality with \eqref{iv:k101:eq:MC.7} and
the definition \(V_{\rm pt}=f_bv_M\) gives
\begin{equation}
V_{\rm pt}=\phi_a(\epsilon)u_M,
 \quad \phi_a=-\frac{d(1-P^a)}{2P^a\epsilon}.
\label{iv:k101:eq:MC.9}
\end{equation}
For both exponents this is a holomorphic unit with value a
at zero. The apparent zero and pole have cancelled as the
two explicitly equal Cartier divisors in \eqref{iv:k101:eq:MC.8}--\eqref{iv:k101:eq:MC.9}; no point
divisor or normal factor has been discarded.

The full normalized Miller function remains
\begin{equation}
f_{a,o}=\frac{(S+\rho^2)^a}{S-S_a}.
\label{iv:k101:eq:MC.10}
\end{equation}
Its exceptional factors are
\(\rho^a(z_1+\rho)^a\) in the first chart and
\(\rho^{2a}(z+1)^a\) in the second. Its orders along the
two exceptional valuations are a and 2a, respectively.
Define \(C_2=2\) and \(C_6=6+20\epsilon^2+6\epsilon^4\).
The complete tensor-to-point coefficient on the selected
normalization is
\begin{equation}
H_o=\frac{\epsilon^{-a}d^{a-1}}{C_a(\epsilon)},
 \quad V_{{\rm tensor},o}=H_o V_{\rm pt},
 \quad H_o\phi_a=
       \left(\frac{d}{\epsilon(1+\epsilon)}\right)^a.
\label{iv:k101:eq:MC.11}
\end{equation}
These follow directly by substituting \eqref{iv:k101:eq:EI.26}--\eqref{iv:k101:eq:EI.27} and
\(\alpha^{1-a}\); the last equality is an exact rational
identity. Equations \eqref{iv:k101:eq:MC.9}--\eqref{iv:k101:eq:MC.11} retain the marked G numerator
and its two exceptional orders. Off the fixed surface the
coefficient is still the full smooth-fibre Cartier/theta
ratio \eqref{iv:k101:eq:EI.20} and \eqref{iv:k101:eq:EI.77}. The normal derivative on the fixed
surface uses precisely its restriction \eqref{iv:k101:eq:MC.9}--\eqref{iv:k101:eq:MC.11}, because
\(q=x s_Nt_N\) has zero first normal derivative there.
The original full functions and their higher derivatives
remain in the chart maps \eqref{iv:k101:eq:EI.69}--\eqref{iv:k101:eq:EI.71}.

\paragraph{The normal bundle and its determinant.}\phantomsection\label{iv:k101:part:MC.3}

Order the normal coefficients as \((a_N,c_N)\), with physical
weights \((-1,+1)\). In the ordinary native fixed-edge chart
\(q=Za_Nc_N\) and \(V_{\rm pt}=c_N\). The ordinary two
source charts have the exact common normal transition
\begin{equation}
Z'=Z^{-1},\qquad a_N'=Za_N,\qquad c_N'=Zc_N.
\label{iv:k101:eq:MC.12}
\end{equation}
Thus each ordinary normal line is the indicated
\(\mathcal O_{\mathbf P^1_Z}(-1)\), with this coefficient
convention. The q-factor map \eqref{iv:k101:eq:MC.3} to it is
\begin{equation}
a_N=\sigma^{-4}t_N,
 \qquad c_N=\sigma^4s_N.
\label{iv:k101:eq:MC.13}
\end{equation}
In the q-factor corner \eqref{iv:k101:eq:MC.4} the exact map instead is
\(a_N=Z^{-1}\sigma^{-4}t_N\), \(c_N=\sigma^4s_N\),
with \(\sigma=\eta v\). The full overlap is
\(t_y=Z^{-1}t_q\), \(s_y=s_q\); it changes the height
from \(q=s_qt_q\) to \(q=Zs_yt_y\) identically.
The factor Z and its inverse are nonzero on these O/T
neighbourhoods and are included, including their source
derivatives. The normal factors of \eqref{iv:k101:eq:EI.71} for the
source unit \((\eta,v)\mapsto(\eta c_b,v/c_b)\) multiply
to one in \eqref{iv:k101:eq:MC.13}. They retain every derivative of \(c_b\).
The point-frame unit is exactly \eqref{iv:k101:eq:MC.9} on F. Its multiplication
on the positive normal and reciprocal multiplication on the
negative normal agree with \eqref{iv:k101:eq:EI.78}. No further exceptional
normal divisor appears, since \eqref{iv:k101:eq:FO.26} leaves this normal
chart unchanged and \eqref{iv:k101:eq:MC.9} is nonzero on every chart of F.

Let \(B\) denote the pullback of the line in \eqref{iv:k101:eq:MC.12} and
let \(F_0=\operatorname{div}_F(\sigma)\) be the complete
central fibre, including all its components with their
multiplicities. \eqref{iv:k101:eq:MC.13} is the meromorphic bundle map
\begin{equation}
N_-=B\otimes\mathcal O(4F_0),
 \qquad N_+=B\otimes\mathcal O(-4F_0).
\label{iv:k101:eq:MC.14}
\end{equation}
The specified generators of these two divisor lines are
\(\sigma^{-4}\) and \(\sigma^4\). They prove that both
divisor lines are trivial as line bundles because \(F_0\)
is the divisor of the global parameter function. The maps
in \eqref{iv:k101:eq:MC.13} have the stated zeroes and poles as morphisms to
the ordinary ambient charts.

The positive-weight spinor bundle is
\(E=\overline{N_-}\oplus N_+\). Complex conjugation is
the anti-equivariant map on the negative normal
coefficient; its weight becomes positive. Writing
\(h=c_1(\pi_Z^*\mathcal O(1))\), \eqref{iv:k101:eq:MC.12}--\eqref{iv:k101:eq:MC.14} give the
integral equality
\begin{equation}
c_1(N_-)=c_1(N_+)=-h,
 \qquad c_1(E)=-c_1(N_-)+c_1(N_+)=0\quad\text{in }H^2(F;\mathbb Z).
\label{iv:k101:eq:MC.15}
\end{equation}
For example the determinant transition over the
two native charts is \(\overline Z Z=|Z|^2\), a positive
function. Its positive-Hermitian normalization is one.
The whole spinor transition, including its \(SU(2)\) factor,
remains part of the bundle.

On the outer parameter annulus the full new-to-original
normal map is the one in \eqref{iv:k101:eq:EI.23},
\begin{equation}
(a_N,c_N)\longmapsto
 (\epsilon^4d^{-3}\chi_L^{-1}a_N,\chi_Lc_N),
 \qquad\chi_L=(\epsilon/d)^{1-a}.
\label{iv:k101:eq:MC.16}
\end{equation}
Its positive-weight arrow is the conjugate first factor
and the unchanged second factor. The two phase windings
are \(-(a+3)\) and \(1-a\), giving determinant winding
\(-2a-2\). Equivalently the original tensor-to-point
arrow \eqref{iv:k101:eq:MC.11} has determinant phase \(H_o/\overline H_o\)
of winding \(-2a\), the native tensor-to-point arrow
has winding \(-2\), and the original-height arrow has
winding \(-4\); their directed composite is
\(-4-2a-(-2)=-2a-2\). These integers are the windings of the displayed maps. The boundary phases occur in the annular maps alongside the integral equality \eqref{iv:k101:eq:MC.15}.

In particular the complete map from the completed
point-theta y-chart normals to the original tensor
normals is the diagonal map
\begin{equation}
(\overline{t_N},s_N)\longmapsto
 \left(\overline{\epsilon^4d^{-3}H_o^{-1}\sigma^{-4}}
                  \overline{t_N},\ H_o\sigma^4s_N\right).
\label{iv:k101:eq:MC.16a}
\end{equation}
In the q-factor chart its first coefficient also has
the full factor \(\overline Z^{-1}\). Thus \eqref{iv:k101:eq:MC.16a}
retains the ordinary height, the point/tensor scalar,
the q-factor powers and the source-chart unit in one
arrow. Its two parameter windings on the y-chart
are \(-a\) and \(4-a\), and its determinant winding
is \(4-2a\). The additional Hopf and source
projective maps are those in \eqref{iv:k101:eq:MC.17} and the \hyperref[iv:k68:part:spinor-map]{spinor and cap maps} and \hyperref[iv:k68:part:physical-transfer]{physical transfer} of \cref{night:P3K.68}.

\paragraph{The full reference cap and the integral gluing map.}\phantomsection\label{iv:k101:part:MC.4}

The reference cap of \cref{night:P3K.68} is \(C_0=D^3\times S^1\), attached
to \(\partial F=S^2\times S^1\) with the specified physical
Hopf map and inverse-clutch direction of the \hyperref[iv:k68:part:physical-transfer]{physical transfer} in \cref{night:P3K.68}. We use its
orientation opposite the product orientation on
\(D^3\times S^1\); this glues to the complex orientation
of \(\mathbf P^1\times D\). The base change \eqref{iv:k101:eq:MC.2} on
the boundary is a full parameter-dependent Möbius map.
The following explicit map extends it over this cap.

Realize the closed three-ball as the positive semidefinite
Hermitian two-by-two matrices Y of trace one. Its boundary
consists of rank-one matrices, so the map from its boundary
to \(\mathbf P^1\) is \([v]\mapsto vv^*/(v^*v)\). For
the matrix \(A(\epsilon)=\operatorname{diag}(\alpha,1)\)
in \eqref{iv:k101:eq:MC.2}, set
\begin{equation}
\Psi_A(Y,\epsilon)=
 \left(\frac{A(\epsilon)YA(\epsilon)^*}
                   {\operatorname{tr}(A(\epsilon)YA(\epsilon)^*)},
       \epsilon\right).
\label{iv:k101:eq:MC.17}
\end{equation}
On the boundary this is exactly \(s\mapsto S=\alpha s\).
Its inverse is the same formula with \(A^{-1}\). Its
denominator is positive on the entire closed ball, and
its differential is nonsingular by that inverse. The
positive-Hermitian lift carries the full physical spinor
and the phase on the boundary. The constant fractional
linear changes between Z and s are carried by the same
formula using their matrices. Matrix multiplication
commutes with \eqref{iv:k101:eq:MC.17}, so the full composed boundary map
and its inverse extend to \(C_0\). Its orientation is
positive, as follows by a path in \(\mathrm{GL}_2(\mathbb C)\)
from each fixed A to the identity and the nonvanishing
Jacobian of its inverse.

Use the complete normal clutch \eqref{iv:k101:eq:MC.11}, \eqref{iv:k101:eq:MC.13} and \eqref{iv:k101:eq:MC.16},
including the physical scalar and finite character. The
\hyperref[iv:k68:part:spinor-map]{quaternionic cap map} of
\cref{night:P3K.68} is applied in the determinant frames of
\eqref{iv:k101:eq:MC.15} and \eqref{iv:k101:eq:MC.18}--\eqref{iv:k101:eq:MC.21}. Explicitly, for unitary transition
matrices \(g_{ji}\), let \(R_i\) be the unitary frame maps
adapted to that determinant frame. Then
\[
 \widehat g_{ji}=R_jg_{ji}R_i^{-1}\in SU(2),\qquad
 Q_i=R_i^{-1}QR_i,\qquad
 Q_jg_{ji}=g_{ji}Q_i,
 \qquad Q_i^{-1}=R_i^{-1}(-Q)R_i.
\]
Here \(Q(a,c)=(\overline c,-\overline a)\). On the cap,
the full nonzero determinant coefficient \(h=e^{in\theta}e^f\) extends
by \hyperref[iv:k101:part:MC.4]{the cap collar construction}. The frame
map \(\operatorname{diag}(h^{-1},1)\), with inverse
\(\operatorname{diag}(h,1)\), carries that complete coefficient,
including its winding, to the determinant-one frame. It factors as
\[
 \operatorname{diag}(h^{-1},1)
 =\operatorname{diag}(|h|^{-1},1)
       \operatorname{diag}(\overline h/|h|,1).
\]
The inverse factors are \(\operatorname{diag}(|h|,1)\) and
\(\operatorname{diag}(h/|h|,1)\). Transporting the Hermitian
metric by the positive factor gives the unitary frame maps
used above; the unitary factor retains the entire winding.
Conjugating back by the \(R_i\) retains the original U(2)
clutch. The projective maps of the \(Q_i\) are antipodal
on the corresponding traceless Hermitian normal three-balls.
Together with the fixed-base map \eqref{iv:k101:eq:MC.17} and the
\hyperref[iv:k68:part:physical-transfer]{inverse-clutch and parameter maps},
they give the positive complex bundle \(E_c\) on
\(F_c=F\cup C_0\) with its complete coefficient transitions.
Thus the normal-sphere-bundle map covers \eqref{iv:k101:eq:MC.17} and carries
the full normal and determinant data in both directions.

The determinant computation on this closed base is an
integral Mayer-\/-Vietoris computation. With the circle
oriented by positive \(\arg\epsilon\), the relevant
groups and maps are
\begin{equation}
H^1(F)\oplus H^1(C_0)=0\oplus\mathbb Z
  \ \xrightarrow{\ (0,-1)\ }\ H^1(\partial F)=\mathbb Z,
\label{iv:k101:eq:MC.18}
\end{equation}
and
\begin{equation}
H^2(F)\oplus H^2(C_0)=
 \mathbb Z\langle h,e_O,e_T\rangle\oplus0
 \ \xrightarrow{\ (1,0,0)\ }\
 H^2(\partial F)=\mathbb Z.
\label{iv:k101:eq:MC.19}
\end{equation}
The first map is restriction from the product
cap with the Mayer-\/-Vietoris difference sign. The second
map has degree one on the native sphere and zero on
the two interior exceptional divisors. These maps also
follow directly from the two blowup charts in \eqref{iv:k101:eq:MC.5}:
they are the identity on the outer boundary. Exactness
therefore gives
\begin{equation}
H^2(F_c;\mathbb Z)\hookrightarrow H^2(F;\mathbb Z),
 \qquad\operatorname{image}=\mathbb Z\langle e_O,e_T\rangle.
\label{iv:k101:eq:MC.20}
\end{equation}
In particular every determinant phase on the
boundary has zero connecting class. At the level of
maps, any such phase g on \(S^2\times S^1\) can be
written \(g=e^{in\theta}e^f\) after dividing out its
integer degree n; the remaining zero-period
logarithm f exists by lifting to the universal cover
of \(\mathbb C^*\). Extend f over the ball using a
smooth collar extension and a cutoff that is constant
near the ball centre; the factor \(e^{in\theta}\)
already extends over \(D^3\times S^1\). This explicitly
extends the determinant map, including the
integer \(-2a-2\) in \eqref{iv:k101:eq:MC.16}. Its domain is \(D^3\times S^1\), with the displayed degree on the circle factor.
Since \eqref{iv:k101:eq:MC.15} is zero and \(H^2(C_0)=0\), the injective
map \eqref{iv:k101:eq:MC.20} proves
\begin{equation}
c_1(E_c)=0\quad\text{in }H^2(F_c;\mathbb Z).
\label{iv:k101:eq:MC.21}
\end{equation}
The full \(SU(2)\) and parameter-dependent parts of this clutch enter
the oriented bundle bordism in \hyperref[iv:k101:part:MC2.1]{the Cox clutch calculation} below, which gives
\(\int c_2(E_c)=-4\) with the same complete coefficient maps.

\paragraph{The tangent number and the normal-link expression.}\phantomsection\label{iv:k101:part:MC.5}

Without the two interior blowups, the fixed base and
the cap are \(S^2\times D^2\) and \(D^3\times S^1\)
with the preceding boundary map. \eqref{iv:k101:eq:MC.17} extends that
map over the second piece. Their union is consequently
the boundary of \(D^3\times D^2\), with its corners
rounded by the radial product collars, and has stable
trivial tangent bundle. Its Pontryagin number is zero.

For each of the two complex blowups the local
map \((x,t)=(r,rv)\) has Jacobian r; its reciprocal
chart is \((x,t)=(uw,w)\). These maps give
\(K_{\rm new}=\pi^*K_{\rm old}+E\), and the normal
overlap on E gives \(E^2=-1\). Pullbacks pair trivially
with E. Replacing one point by \(\mathbf P^1\) increases
the relative Euler number by one. Therefore the local
changes, with their complex orientations, are
\begin{equation}
\Delta c_1^2=-1,\quad\Delta c_2=1,
 \quad\Delta p_1=\Delta(c_1^2-2c_2)=-3.
\label{iv:k101:eq:MC.22}
\end{equation}
The blowdown is the identity on the prescribed outer
boundary. The two cap-clutched tangent bundles thus
have exactly this relative change. Both native centres
are ordinary distinct interior points, and \eqref{iv:k101:eq:MC.6} gives
the identical count in the original source graph.
It follows that
\begin{equation}
\int_{F_c}p_1(TF_c)=-6.
\label{iv:k101:eq:MC.23}
\end{equation}

Finally take the physical positive normal spinor
\(E_c=\overline{N_-}\oplus N_+\) with the complex
orientation on the fixed base. Conjugating the first
normal complex line reverses the original real normal
orientation. The resulting inner circle-first quotient
is therefore the negative of the ordinary complex
projective-line bundle of \(E_c\). This is the same
explicit conjugation and circle orientation as the \hyperref[iv:k68:part:hopf-orientation]{Hopf orientations} and \hyperref[iv:k68:part:hermitian-dual]{source-normal duality} of \cref{night:P3K.68} and the strict-surface formula \eqref{iv:k101:eq:SS.5}. Let
\(x=c_1(\mathcal O(1))\) on that projectivization,
and write \(c_i=c_i(E_c)\). Its projective relation is
\(x^2+c_1x+c_2=0\), with fibre integral \(\pi_*x=1\).
The vertical tangent line has first Chern class
\(2x+c_1\), so its square is \(c_1^2-4c_2\).
Consequently the quotient numbers in the U
convention satisfy
\begin{equation}
\begin{aligned}
 k_U&=-\int_{F_c}(c_1^2-c_2),\\
 \ell_U&=-\int_{F_c}\{p_1(TF_c)+c_1^2-4c_2\},\\
 \frac{4k_U-\ell_U}{24}
   &=\frac1{24}\int_{F_c}\{p_1(TF_c)-3c_1^2\}
     =-\frac14.                                       
 \end{aligned}
\label{iv:k101:eq:MC.24}
\end{equation}
This cancellation retains the bundle \(E_c\):
the coefficient of its second Chern number
is exactly zero. Equations \eqref{iv:k101:eq:MC.21} and \eqref{iv:k101:eq:MC.23} determine
the displayed rational contribution directly, before
any sum with the other components. The physical M
expression is its negative under the \cref{night:P3K.68}
dual-line and inverse-clutch map. Neither individual
integer \(k_U\) nor \(\ell_U\), and neither total
source return, is recovered from \eqref{iv:k101:eq:MC.24} alone.

\paragraph{The Cox frame and its two charts.}\phantomsection\label{iv:k101:part:MC2.1}\label{iv:k101:part:moving-cox}

Write the signed native normal coordinates in the order \((c_0,c_1)\),
of weights \((-1,+1)\), and put \(e=(\overline{c_0},c_1)^t\).
The Cox product of \eqref{iv:k100:eq:OF.13}, carried through \cref{night:P3K.68}, is
\begin{equation}
q_H=(1+jZ)(c_0+j\overline{c_1})
    =(Z^{-1}+j)(c_0'+j\overline{c_1'}),\qquad
 c_i'=Zc_i.
\label{iv:k101:eq:MC2.2}
\end{equation}
Take the complex conjugates of the two right-complex coefficients
of \(q_H\). Their column is
\begin{equation}
v=G_0(Z)e,\qquad
 G_0(Z)=\begin{pmatrix}1&-Z\\\overline Z&1\end{pmatrix}.
\label{iv:k101:eq:MC2.3}
\end{equation}
On \(w=Z^{-1}\) the corresponding matrix is
\begin{equation}
G_1(w)=\begin{pmatrix}\overline w&-1\\1&w\end{pmatrix},
 \quad
 G_1(Z^{-1})\begin{pmatrix}\overline Z&0\\0&Z\end{pmatrix}
       =G_0(Z).
\label{iv:k101:eq:MC2.4}
\end{equation}
The determinants are \(1+|Z|^2\) and \(1+|w|^2\), and
\[
 G_0^{-1}=\frac1{1+|Z|^2}
       \begin{pmatrix}1&Z\\-\overline Z&1\end{pmatrix},\qquad
 G_1^{-1}=\frac1{1+|w|^2}
       \begin{pmatrix}w&1\\-1&\overline w\end{pmatrix}.
\]
These give both directions of the global frame, including infinity.
For a nonzero vector, retain its polar coordinates
\((r,\xi)=(\|v\|,v/\|v\|)\), with inverse \(v=r\xi\).
The full matrix \(G\) induces
\[
 (r,\xi)\longmapsto(r\|G\xi\|,G\xi/\|G\xi\|),
\]
and the same formula with \(G^{-1}\) is its inverse. Since
\(G_i^*G_i=(1+|Z_i|^2)I\), the unit-sphere matrix is
\(G_i/\sqrt{1+|Z_i|^2}\), with that positive radial factor retained.

The two ordered line summands in this frame have Chern classes
\(+h,-h\), where \(h\) is the positive complex generator on the native
fixed \(\mathbf P^1_Z\). In the zero chart their subspaces of
the framed \(\mathbf C^2\) are
\begin{equation}
\mathbf C(1,\overline Z)^t,\qquad \mathbf C(-Z,1)^t.
\label{iv:k101:eq:MC2.5}
\end{equation}
They are orthogonal for the displayed Hermitian metric. Their
coefficient transitions are precisely \(\overline Z,Z\), respectively.

On the completed moving surface \(F\), \eqref{iv:k101:eq:MC.14} identifies the two normal
lines with \(B\otimes\mathcal O(4F_0)\) and
\(B\otimes\mathcal O(-4F_0)\). Use their stated principal divisor
generators \(\sigma^{-4}\) and \(\sigma^4\). These are nonzero line-module
frames, with the zero and pole in their maps to the ordinary
ambient chart.
This gives an exact abstract bundle identification
\begin{equation}
E\longrightarrow\overline B\oplus B
 \longrightarrow F\times\mathbf C^2
\label{iv:k101:eq:MC2.6}
\end{equation}
by \eqref{iv:k101:eq:MC2.3}--\eqref{iv:k101:eq:MC2.4} pulled back from the native sphere. It extends through both
ordinary blowups in \eqref{iv:k101:eq:MC.5} because their maps to the native sphere and
the indicated divisor-line generators extend. Consequently the two
exceptional curves introduce no extra rank-two clutch in this frame.
Their normal coefficient factors remain in the boundary map below.

The q-factor chart has the extra first coefficient
\(\overline Z^{-1}\) in \eqref{iv:k101:eq:MC.16a}. Its positive coefficient change is
\(J=\operatorname{diag}(\overline Z^{-1},1)\). The native frame on
that chart is \(G_0J\); this is exactly the displayed \eqref{iv:k101:eq:MC.13}
y-chart/q-chart identification. Every diagonal parameter factor below
commutes with \(J\). Thus this chart contributes the same global
boundary map, including its full inverse-Z coefficient.

\paragraph{The complete boundary arrow and the scalar phase.}\phantomsection\label{iv:k101:part:MC2.2}

Put
\begin{equation}
r=H_o\sigma^4,\qquad t=\epsilon^4d^{-3},\qquad
 H_o=\frac{\epsilon^{-a}d^{a-1}}{C_a(\epsilon)}.
\label{iv:k101:eq:MC2.7}
\end{equation}
The completed-point-to-original-tensor coefficient arrow \eqref{iv:k101:eq:MC.16a}
is exactly
\begin{equation}
D_{\rm full}
   =\operatorname{diag}(\overline t/\overline r,r)
   =\operatorname{diag}(\overline t,1)
       \operatorname{diag}(\overline r^{-1},r).
\label{iv:k101:eq:MC2.8}
\end{equation}
On the positive parameter circle
\(\epsilon=\epsilon_0e^{i\theta}\), \(\theta\in\mathbb R/2\pi\mathbb Z\),
the period-one coordinate is \(\vartheta=\theta/(2\pi)\), with inverse
\(\theta=2\pi\vartheta\). In this angular convention,
the two phase windings are \((-a,4-a)\). Indeed
\(\sigma/\epsilon\), \(d\), and \(C_a\) are the nonzero
disc functions of \eqref{iv:k101:eq:MC.1}--\eqref{iv:k101:eq:MC.3}; their entire values are included in \eqref{iv:k101:eq:MC2.7}.

The second diagonal matrix in \eqref{iv:k101:eq:MC2.8} has the polar
factorization
\begin{equation}
\operatorname{diag}(\overline r^{-1},r)
 =\frac r{|r|}
       \operatorname{diag}(|r|^{-1},|r|).
\label{iv:k101:eq:MC2.9}
\end{equation}
For \(0\le s\le1\), the full periodic homotopy is
\[
 H_s=\frac r{|r|}
       \operatorname{diag}(|r|^{s-1},|r|^{1-s}),\qquad
 H_s^{-1}=\frac{\overline r}{|r|}
       \operatorname{diag}(|r|^{1-s},|r|^{s-1}).
\]
Each pair composes to the identity and commutes with physical circle
multiplication. The
remaining scalar \(r/|r|\) has its winding \(4-a\). It extends
over \(C_0=D^3\times S^1\), as a map constant on the ball for its
pure parameter factor. Any remaining zero-period logarithm extends
over that ball by the collar extension in \eqref{iv:k101:eq:MC.18}--\eqref{iv:k101:eq:MC.20}.
Thus this scalar is a change of the cap frame. It has not
been extended over the parameter disc or set to winding zero.

The \(d^{-3}\) factor and all positive factors in \(t\) have their
displayed disc logarithms and positive homotopies. The resulting
non-scalar parameter coefficient arrow is therefore
\begin{equation}
D(\theta)=\operatorname{diag}(e^{-4i\theta},1).
\label{iv:k101:eq:MC2.10}
\end{equation}
This reduction is an explicit clutch homotopy and a frame change
extending over the cap. It preserves the isomorphism class
of the cap-clutched rank-two bundle. Keeping all windings instead
gives the two exponents \((-a,4-a)\); \hyperref[iv:k101:part:MC2.4]{the directed-degree calculation} computes the same
second Chern number directly from those exponents.

The fixed-base change from \(Z\) through \(s\) to \(S=\alpha s\)
is the Möbius map of \eqref{iv:k101:eq:MC.2} and \eqref{iv:k101:eq:MC.17}. On the cap its map is
\((Y,q_H)\mapsto(\Psi_A(Y),q_H)\), with the composed constant
fractional-linear matrices also retained. In local normal frames
its positive-spinor coefficient matrix is the matrix defined by
\begin{equation}
G_{\rm target}\,L_A=G_{\rm source}.
\label{iv:k101:eq:MC2.11}
\end{equation}
Both sides are exactly the conjugated coefficient column of the
same \(q_H\), by \eqref{iv:k101:eq:MC2.2}. The inverse is obtained with \(A^{-1}\);
the positive norm factors are the ones in \eqref{iv:k101:eq:MC.17}. This proves the
pointwise square with the chosen product cap. This map holds the
transported Cox quaternion fixed.

Pulling the cap back by this product map, the remaining
boundary clutch, in the global frame \eqref{iv:k101:eq:MC2.3}, is
\begin{equation}
\boxed{\quad v_{\rm cap}
       =\digamma(Z,\theta)v_F,\qquad
 \digamma=G_0(Z)D(\theta)G_0(Z)^{-1}.\quad}
\label{iv:k101:eq:MC2.12}
\end{equation}
In the other sphere chart the same expression uses \(G_1\).
Equation \eqref{iv:k101:eq:MC2.4} and commutation with the line transitions prove
equality on their overlap. Equivalently
\begin{equation}
\digamma=I+(e^{-4i\theta}-1)\Pi_-(Z),\qquad
 \Pi_-=\frac{(1,\overline Z)^t(1,Z)}{1+|Z|^2}.
\label{iv:k101:eq:MC2.13}
\end{equation}
This is an explicit global map on \(S^2\times S^1\), with its
inverse
\(\digamma^{-1}=G_0\operatorname{diag}(e^{4i\theta},1)G_0^{-1}\).
Both compositions are the identity. Its direction from the completed
surface to the reference cap is fixed by \eqref{iv:k101:eq:MC.16a}.

\paragraph{The reference cap replacement as a bundle bordism.}\phantomsection\label{iv:k101:part:MC2.3}\label{iv:k101:part:moving-cap}

Give \(S^2_Z\) its complex orientation. With the positive parameter
circle, \hyperref[iv:k101:part:MC.4]{the oriented reference cap} takes \(C_0=-D^3_Z\times S^1_\theta\), so that it glues
to the complex-oriented boundary of \(F\). Put
\(C=S^2_Z\times D^2_\epsilon\). The product orientation gives
\begin{equation}
\partial(D^3_Z\times D^2_\epsilon)=C+C_0,\qquad
 F_c-(F-C)=C_0+C.
\label{iv:k101:eq:MC2.14}
\end{equation}
These are oriented chain equalities with the same sphere, parameter
and first-to-second coefficient arrow. Round the product corner
using its two radial coordinates. Its rounded facet is \((S^2\times S^1)\times[0,1]\). Attach it to the boundary collar of
\(F\times[0,1]\), extending the same coefficient map \eqref{iv:k101:eq:MC2.12}
constantly along this interval. On \(D^3\times D^2\) use the trivial
rank-two bundle with fibre the conjugated Cox quaternion column.
This constructs a smooth rank-two bundle on a five-dimensional
bordism whose two closed boundary bundles are the original
\((F_c,E_c)\) and the bundle on \(F-C\) with that same clutch.

The Möbius map and every scalar frame change already used extend
over the original \(C_0\) with their stated inverses. Pulling by
those maps first therefore identifies this bordism with the
cap specified in \hyperref[iv:k101:part:MC.4]{the full reference-cap construction}.
At \(D=I\), \eqref{iv:k101:eq:MC2.3} agrees with the cap fibre frame and gives a
global rank-two frame on \(F_c\). This is the exact baseline cap;
its second Chern number is zero, including both interior blowups.

On the new face \(-C\), retain the two line subbundles \eqref{iv:k101:eq:MC2.5},
constant in its parameter-disc coordinate. On the reference copy
\(C\), let \(\xi\) be its disc coordinate, with
\(|\xi|\le\epsilon_0\) and boundary identification \(\xi=\epsilon\).
The explicit map
\begin{equation}
\eta=\overline\xi/\epsilon_0^2
\label{iv:k101:eq:MC2.14a}
\end{equation}
has real determinant \(-\epsilon_0^{-4}\). On the boundary it is
exactly \(\eta=1/\epsilon\). Hence the second parameter disc with
its \(\eta\)-complex orientation is \(-C\). The holomorphic
inversion is the boundary/collar transition; the negative orientation
here is furnished by the displayed anti-linear extension over the
abstract reference disc. Thus the capped base
is the two-point blowup of
\(\mathbf P^1_Z\times\mathbf P^1_{\rm parameter}\), with the
product complex orientation and both blowups in the original
\(\epsilon\)-disc. In particular
\begin{equation}
h^2=u^2=0,\qquad \int hu=1,
\label{iv:k101:eq:MC2.15}
\end{equation}
where both \(h,u\) are pullbacks from these two specified factors.
Neither the rank-two bundle nor either of its two line summands
has an exceptional divisor factor in this replacement: their
maps on the original disc are the pullbacks in \eqref{iv:k101:eq:MC2.6}.

Characteristic forms for a connection on the explicitly glued
five-dimensional bundle give, by Stokes with \eqref{iv:k101:eq:MC2.14}, equality
of the second Chern numbers on its two closed boundary bundles.

\paragraph{Directed coefficient degree and the complete value.}\phantomsection\label{iv:k101:part:MC2.4}

For a line whose coefficient arrow is
\(z_{\rm cap}=\epsilon^n z_F\), take the meromorphic section with
coefficient one in the finite parameter chart. Its cap coefficient
is \(\eta^{-n}\). Its divisor therefore has degree \(-n\).
This proves the sign using the target/source coefficient
arrow and the coordinate inverse on the cap.

For \eqref{iv:k101:eq:MC2.10}, the two line Chern classes on the replaced closed
base are consequently
\begin{equation}
h+4u,\qquad -h.
\label{iv:k101:eq:MC2.16}
\end{equation}
They have their displayed order: the negative original normal
was conjugated first and hence has native class \(+h\). Their
product is
\begin{equation}
(h+4u)(-h)=-4hu,\qquad
                    \int_{F_c}c_2(E_c)=-4.
\label{iv:k101:eq:MC2.17}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k101:eq:MC2.1}
\endgroup
\end{equation}
There is also a direct full-phase check. Retain the two \eqref{iv:k101:eq:MC.16a}
windings without the cap scalar change. The two line classes
are then \(h+au\) and \(-h+(a-4)u\). Their product is again
\(-4hu\). In particular for \(a=6\) they are
\(h+6u\) and \(-h+2u\); the entire determinant winding \(-8\)
has been included.

The constant \cref{night:P3K.68} arrow \(Q(a,c)=(\overline c,-\overline a)\)
is a complex-linear map to the conjugate bundle. In the trivial
rank-two bundle on the bordism it extends by the same constant
map. Conjugation reverses both first Chern roots and leaves
their product fixed; swapping both ordered roots also leaves
that product fixed. Thus the \cref{night:P3K.68} physical/dual coefficient
comparison carries this same directed second Chern number.
The physical generator and the projective normal orientation
remain those of \hyperref[iv:k101:part:MC.1]{the moving-surface calculation} and the \hyperref[iv:k68:part:hopf-orientation]{orientation} and \hyperref[iv:k68:part:physical-transfer]{transfer maps} of \cref{night:P3K.68}.

For the fixed original data \((a,b;m,n)=(6,1;2,1)\), the
bundle in this calculation is precisely the capped positive spinor
\(E_c\) constructed above. Put \(\varpi=\int_{F_c}c_2(E_c)=-4\).
The following sum uses its complete source and normal coefficient maps.

\paragraph{The four strict source surfaces and the finite points.}\phantomsection\label{iv:k101:part:FP.2}

The full normal arrows \eqref{iv:k101:eq:SS.8} give on the orbifold source
\[
 A=-(j+1)L,\qquad B=-(4-j)(O+T)+jL.
\]
Using \eqref{iv:k101:eq:SS.5}\textquotesingle s section maps gives
\begin{equation}
a_2=0,\qquad a b=\frac{(j+1)(4-j)}2,\qquad
 b_2=\frac{j^2}{2}-8.
\label{iv:k101:eq:FP.4}
\end{equation}
At each of the two \(A_3\) source points, the negative-line
degree vectors are respectively
\((1,0,0),(1,-1,1),(0,0,1),(0,0,0)\). The positive
line has zero degree on all three exceptional curves.
These are \eqref{iv:k101:eq:SS.13}\textquotesingle s monomial normal maps, in their
signed physical order. With the integral
intersection matrix \(I=\operatorname{tridiag}(1,-2,1)\),
the negative square changes by \(d^tI^{-1}d\) and the
mixed and positive squares do not change. This is the
relative/absolute intersection comparison in \hyperref[iv:k101:part:SS.4]{the normal intersection calculation},
using the same flat boundary character for each line.

At the \(A_1\) patch, \eqref{iv:k101:eq:MF2d}--\eqref{iv:k101:eq:MF2e} gives degree one to the odd
normal and degree zero to the other. \eqref{iv:k101:eq:MF2c} identifies
the odd line as negative for even j and positive for
odd j. The corresponding single square changes by
\(-1/2\), using the matrix \([-2]\), while
the mixed square remains unchanged. Thus the resolved
triples and tangent numbers are
\begin{equation}
\begin{array}{c|rrrr|rr}
 j&a_2&a b&b_2&p&k_U&\ell_U\\\hline
 0&-2&2&-8&-24&12&30\\
 1&-2&3&-8&-24&13&28\\
 2&-2&3&-6&-24&11&26\\
 3&0&2&-4&-24&6&24.
\end{array}
\label{iv:k101:eq:FP.5}
\end{equation}
Their pair is \((42,108)\). The four isolated points
of the same full \(\mu_2\) resolution have weights
\((2w,-w,-w,-w)\). \eqref{iv:k101:eq:FP.1} gives \((-1/2,-7/2)\)
at each, so their pair is \((-2,-14)\). The finite
group identification and all four distinct node
indices remain the ones in \hyperref[iv:k101:part:mu2-curves]{the two-torsion construction}.

\paragraph{The compact O/T component pairs.}\phantomsection\label{iv:k101:part:FP.3}

For each of the fourteen compact surface stars in \hyperref[iv:k101:part:compact-stars]{the star construction},
use the auxiliary cocharacter \((5,13,29,53)\) in the original quotient
lattice. In a chart N its vector is
\(N^{-1}(5,13,29,53)^t\). The two zero physical-weight
rows supply the two auxiliary tangent weights
\(t_1,t_2\); the physical weights \(-1,+1\) select
the two ordered auxiliary normal weights a,b.
The full normal coefficient morphisms of \eqref{iv:k101:eq:CS.13}
make these the weights of the two line
bundles. Consequently their separate intersection
numbers are
\begin{equation}
a_2=\sum\frac{a^2}{t_1t_2},\quad
 a b=\sum\frac{ab}{t_1t_2},\quad
 b_2=\sum\frac{b^2}{t_1t_2},\quad
 p=\sum\frac{t_1^2+t_2^2}{t_1t_2}.
\label{iv:k101:eq:FP.6}
\end{equation}
This is applied to the complete oriented surface
atlases in \eqref{iv:k101:eq:CS.14}. The circle is defined by the same
torus character on every chart, every tangent weight
is checked to be nonzero, and all chart
transition matrices are included. Thus \eqref{iv:k101:eq:FP.6} evaluates both normal-line squares and their mixed
intersection directly on the complete compact atlas.

For every one of the eighteen interior compact
curves, the auxiliary circle is read in
its two source charts. Their tangent weights
are \(t,-t\). Matching the three normal rays through
the full inverse chart matrices gives endpoint
weights \(n_{i,0},n_{i,\infty}\) and degree
\((n_{i,0}-n_{i,\infty})/t\). This equals the degree
of the normal coefficient overlap and is
checked against it. The twelve p-curves and ten
interface curves use their already proved full
clutch degrees in \hyperref[iv:k101:part:CS.6]{the compact curve calculation} and \hyperref[iv:k101:part:FL.6]{the interface curve calculation}. The points use the
original four quotient-chart physical weights.

The complete pairs for one O or T copy are
\begin{equation}
\begin{array}{c|rr}
 \text{component block}&k_U&\ell_U\\\hline
 106\text{ interior points and }18\text{ interior curves}&-18&-126\\
 4\text{ exceptional surfaces}&-20&-20\\
 10\text{ refinement surfaces}&18&126\\
 12\text{ p-curves}&0&-18\\
 10\text{ finite-base interface curves}&0&0.
\end{array}
\label{iv:k101:eq:FP.7}
\end{equation}
Each component pair is obtained from its complete normal weights
or the three line intersections in \eqref{iv:k101:eq:FP.6}. \eqref{iv:k101:eq:CS.15}\textquotesingle s complete source-period map gives two
copies of precisely these blocks. The four strict
surfaces and four \(\mu_2\) points in \eqref{iv:k101:eq:FP.5} are counted once
globally. The minimal faces in the atlas
are disjoint between these blocks, and \eqref{iv:k101:eq:MC.3} supplies
the one remaining moving face.

\paragraph{The moving bundle and the complete fixed-inner identity.}\phantomsection\label{iv:k101:part:FP.4}

Adding \eqref{iv:k101:eq:FP.5} and the finite points to two copies of
\eqref{iv:k101:eq:FP.7} gives the exact pair \((0,18)\). \eqref{iv:k101:eq:MC.21} and
\eqref{iv:k101:eq:MC.23} give \(c_1(E_c)=0\), \(\int p_1(TF_c)=-6\)
for the moving face and full reference cap.
Its separate pair is therefore
\begin{equation}
(k_U,\ell_U)_{\rm moving}=(\varpi,4\varpi+6),
 \qquad \varpi=\int_{F_c}c_2(E_c).
\label{iv:k101:eq:FP.8}
\end{equation}
Here the full \(U(2)\) clutch remains \eqref{iv:k101:eq:MC.16a} and the \hyperref[iv:k68:part:spinor-map]{spinor/cap comparison} and \hyperref[iv:k68:part:physical-transfer]{physical transfer} of \cref{night:P3K.68}.
The complete
fixed-inner identities are consequently
\begin{equation}
(k_U,\ell_U)_{\rm inner}=(\varpi,4\varpi+24),
 \qquad \frac{4k_U-\ell_U}{24}=-1.
\label{iv:k101:eq:FP.9}
\end{equation}
The physical line \(M\) is dual to \(U\) through
the \cref{night:P3K.68} anti-equivariant bundle map, so its inner
pair is the negative of \eqref{iv:k101:eq:FP.9}. The outer boundary
and Jin parameter directions are separate typed
maps, carried in the full outer-transfer proof.
The maps and their inverses are printed in the final
\hyperref[iv:k101:part:jin-transfer]{boundary and Jin comparison}.

The compact outer gluing concerns the original E6 row
\((M_6,b,m,n)=(M_6,1,2,1)\), the finite character and
ordinary-to-cap reference, the initial negative-square selected fan,
and one positive full turn of \(\epsilon=w^{-1}\). The original
suspension scalar \(\lambda\) is a fixed nonzero value chosen to
satisfy the uniform strict-contraction bound in \eqref{iv:k101:eq:IA.1} on the closed
source charts used here. All coordinates below are
those of \hyperref[iv:k101:part:EI.1]{the source and Cartier construction}, \hyperref[iv:k101:part:IA.1]{the compact source and period construction}, \hyperref[iv:k101:part:EIR.1]{the root and cap construction}, \hyperref[iv:k101:part:FO.1]{the common factor refinement}, \hyperref[iv:k101:part:FL.1]{the fixed-component construction}, \hyperref[iv:k101:part:SS.1]{the strict-surface calculation}, \hyperref[iv:k101:part:CS.1]{the compact-star calculation} and \hyperref[iv:k101:part:MC.1]{the moving-surface calculation}. The fixed-surface cap is the product cap in
\hyperref[iv:k101:part:MC.4]{the cap construction}. Its bundle is the
same \(E_c\), so its second Chern number is \(\varpi=-4\) by
\eqref{iv:k101:eq:MC2.17}.

\paragraph{The original cap and the complete finite face gluing.}\phantomsection\label{iv:k101:part:OT.2}\label{iv:k101:part:outer}

The source-base graph is the proper projective graph of
\(t_o q_{\infty,e}=\epsilon^4d^{-3}\). Its fourth-root chart is
\eqref{iv:k101:eq:OT.3} with \(t_o=\sigma^4d^{-3}\). The original finite cap occupies
\(|q_{\infty,o}|<\delta\); hence its overlap has large nonzero
\(\sigma\). On logarithmic sectors set
\begin{equation}
s_o=\frac{\log q_{\infty,o}}{2\pi i}
       =3\ell_d-4v_\sigma,\qquad
v_\sigma=\frac{\log\sigma}{2\pi i}.
\label{iv:k101:eq:OT.7}
\end{equation}
The quarter-turn sends \(s_o\) to \(s_o+1\). Its original source
point and genuine point-line coefficient are unchanged. The \cref{night:P3K.96} reference cochains, transported without changing their reference,
are
\begin{equation}
\begin{aligned}
\Phi_\alpha&=\operatorname{Exp}
 (ns_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha)I_{z_\alpha},\\
f_\beta&=D_*^k f_\alpha+\Pi_{\alpha\beta},\qquad
s_\beta=s_\alpha+k,\\
h_\beta-D_*^k h_\alpha
 &=-ns_\alpha\Pi_{\alpha\beta}
       +j_{\alpha\beta}\operatorname{Log}_\beta B
       +\Lambda_{\alpha\beta}.
\end{aligned}
\label{iv:k101:eq:OT.8}
\end{equation}
Their extending maps obey
\begin{equation}
\Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,
\quad \Phi_\alpha B=B\Phi_\alpha,
\quad A^m=B^n.
\label{iv:k101:eq:OT.9}
\end{equation}
Here \(A\) includes its scalar root, finite character and line lift.
Thus the graph quarter-turn on the root groupoid is
\(AB^{j_\gamma}\), and the four-step word is
\(A^4B^{\sum j_\gamma}\), with the four sector integers.
Its inverse is the endpoint-to-initial arrow. The original cap
quotient identifies these deck words, while its root atlas retains
them. These formulas prove the closing square for \eqref{iv:k101:eq:OT.1}--\eqref{iv:k101:eq:OT.6};
they do not replace the word by the bare root-coordinate deck.

The complete gluing has the following finite charts and faces.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Regions
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Full map on their common face
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Native finite source and complementary source & \eqref{iv:k101:eq:IA.3} and \eqref{iv:k101:eq:IA.13}, including \((a,\epsilon b_0,\epsilon^2)=(b_0,\epsilon)^2\), both Rees charts, and the reciprocal chord map \\
Native and complementary line chain & \eqref{iv:k101:eq:OT.6} and its inverse, with the unchanged coefficient \(V\) \\
Ordinary O/T graph and selected graph & The common 38-cone interface of \hyperref[iv:k101:part:FO.2]{the factor refinement} and its 238- and 39-cone extensions, with every source unit and normal monomial \\
Selected factor chart and genuine ordinary point frame & \(X_k=\psi^{-1}q^{\ell}s_r\), \(Y_k=\psi q^{-\ell}t_r\), \(k=4\ell+r-1\) \\
The two source graph charts & \(p=1/v\), \(\eta=\sigma p\), the full point-module map, and the additive central reset \(\mathrm O:p\mapsto\mathrm T:p-b\) and \(\mathrm T:p\mapsto\mathrm O:p-b\) \\
Complementary graph and original exterior & \eqref{iv:k101:eq:OT.3}--\eqref{iv:k101:eq:OT.5} in the original variables, with the genuine Cartier map and its inverse \\
Original exterior and finite cap & \eqref{iv:k101:eq:OT.8}--\eqref{iv:k101:eq:OT.9} on the original cap domain \\
Ordinary finite quotient strata & The 238 quotient charts and the separate two-torsion fixed-ideal blowups, with their original volume characters and \(\gamma^{-1}B\) squares \\
\end{longtable}

All unit functions in this table are the full analytic functions
specified in \hyperref[iv:k101:part:EI.1]{the source and Cartier construction}, \hyperref[iv:k101:part:FO.1]{the common factor refinement} and \hyperref[iv:k101:part:IA.1]{the compact source and period construction}. For example the selected coefficient is
\(C=\lambda\beta/\kappa\), and the two equivalent fully typed
coefficient expressions are
\begin{equation}
\beta=\mathcal B^{\rm pt}(p)\frac{\psi(T_bp)}{\psi(p)}
 =\mathcal B^{\rm raw}(p)
       \frac{f_{P^a}(P^{-b}Z)}{f_{P^a}(Z)},\qquad
\psi(p)=f_{P^a}(Z(p))/r_p,\quad q=\kappa H.
\label{iv:k101:eq:OT.9a}
\end{equation}
This is the square relating the selected and ordinary normal maps.
The monomial \(q^{\ell}\) is included also at \(q=0\). On the
representatives used by the compact normal stars \(\ell=0\),
and the full divided-difference calculation \eqref{iv:k101:eq:CS.10a} proves
\(\psi=1\) on each component even at its point/O intersections.
The internal four \(\sigma\) factors keep their distinct labels.

The common subdivisions are proper: their primitive cones have
the same support as their factor parents, and the monomial maps
are the charts of the closed projective graph of all consecutive
factor ratios. The source graph is proper by its displayed Rees
ideals. The finite quotient resolutions are proper equivariant
modifications. Each map is an isomorphism on the prescribed outer
punctured-parameter family. On triple overlaps the full source,
line and cap morphisms agree on their dense ordinary domains;
their holomorphic extensions in the written regular charts give
the same equality everywhere on those overlaps.

Here is the compactness check retaining the period action. On the
selected bidisc the logarithmic norm matrix is
\begin{equation}
\begin{pmatrix}L_q&-bL_P\\aL_P&4L_\sigma+L_q+L_C\end{pmatrix},
\qquad
\det=L_q(4L_\sigma+L_q+L_C)+abL_P^2>0.
\label{iv:k101:eq:OT.10}
\end{equation}
Use the fixed nonzero original scalar specified at the start,
which satisfies the uniform strict contraction in \eqref{iv:k101:eq:IA.1} on these
closed charts.
Putting the two real period coefficients in \([0,1]\) bounds
\(Z,q/Z,V,\sigma^4q/V\) by the explicit constants \eqref{iv:k101:eq:IA.2}. The
angles are compact. The projective factor graphs are proper over
these bounded coordinate boxes. On the ordinary chart the source
is the compact elliptic source atlas, and the line period shifts
four consecutive chain labels with the full bounded unit in \eqref{iv:k101:eq:OT.5}.
At a vanishing source or line coordinate the consecutive source
and line charts in the table retain that same index change.
No nonzero index word stabilizes one of these bounded chart cells.
At the original exterior and cap this is the already extending
\cref{night:P3K.96} quotient on its domain. These finite local fundamental
regions cover the compact projective source-base graph. Their
closures, with the proper source and factor exceptional fibres,
are compact. The same norm bounds and index changes show that a
compact chart meets only finitely many period translates. Hence
the glued cut is Hausdorff and proper, and no artificial cut face
is left unpaired.

Denote by \(W\) the resulting oriented real eight-dimensional cut
over a small closed \(\epsilon\) disc, with its corners rounded using
invariant collars. Its only outer boundary is the original
fixed-scalar \(\epsilon\) family, through \eqref{iv:k101:eq:OT.1}--\eqref{iv:k101:eq:OT.9}. Its circle fixed set
is precisely the minimal-face orbit list in \hyperref[iv:k101:part:FL.1]{the fixed-component construction}, \hyperref[iv:k101:part:CS.1]{the compact-star calculation} and \hyperref[iv:k101:part:SS.1]{the strict-surface calculation}, together with
the moving surface \eqref{iv:k101:eq:MC.5}. The O/T labels are kept separately:
\(B:(C,j)\mapsto(\operatorname{other}C,j+4)\) has two orbits
for every \(j\) modulo four. The two-torsion fixed-ideal resolution is
included once through its \(\gamma^{-1}B\) map. Thus the
two ordinary copies and the four global strict surfaces have the
different multiplicities recorded by their period orbits.

\paragraph{The selected tube and the physical reference cap.}\phantomsection\label{iv:k101:part:OT.3}

The moving surface is the \(F=\operatorname{Bl}_{(O,0),(T,0)}(\mathbb P^1\times D)\)
of \eqref{iv:k101:eq:MC.5}. Its normal charts are
\begin{equation}
q=Za_Nc_N,\quad Z'=Z^{-1},\quad (a'_N,c'_N)=Z(a_N,c_N),
\quad (a_N,c_N)=(\sigma^{-4}t_N,\sigma^4s_N).
\label{iv:k101:eq:OT.11}
\end{equation}
In the q-factor representative the first factor in the last
pair is instead \(Z^{-1}\sigma^{-4}t_N\), with overlap
\(t_y=Z^{-1}t_q\), \(s_y=s_q\). These equations retain \(q\)
and retain the complete source derivative of \(Z\).
The full completed-point to original-tensor normal map is
\begin{equation}
(\overline{t_N},s_N)\longmapsto
\left(
 \overline{\epsilon^4d^{-3}H_o^{-1}\sigma^{-4}}\,
          \overline{t_N},
 H_o\sigma^4s_N
\right),\qquad
H_o=\frac{\epsilon^{-a}d^{a-1}}{C_a(\epsilon)}.
\label{iv:k101:eq:OT.12}
\end{equation}
The q-factor first entry also has \(\overline Z^{-1}\).
For \(a=6\) the two phase windings in \eqref{iv:k101:eq:OT.12} are \(-6\) and \(-2\),
and their determinant winding is \(-8\). Their entire unit factors
remain in the map. The determinant extension over the reference
cap keeps this integer by extending \(e^{in\theta}\) along its
\(S^1\) factor.

The fixed-sphere base map is \eqref{iv:k101:eq:MC.2}, \(S=(\epsilon/d)s\).
On the cap \(C_0=-D^3\times S^1\), its extension is
\begin{equation}
Y\longmapsto AYA^*/\operatorname{tr}(AYA^*),\qquad
A=\operatorname{diag}(\epsilon/d,1),
\label{iv:k101:eq:OT.13}
\end{equation}
on trace-one positive semidefinite Hermitian matrices. Its inverse
uses \(A^{-1}\). This map acts on the fixed-sphere base. In this
product extension hold the transported Cox quaternion fixed and
apply the written physical Hopf phase of \eqref{iv:k101:eq:OT.11}--\eqref{iv:k101:eq:OT.12}. On the normal
Hopf sphere use the \cref{night:P3K.68} map
\(Q(a,c)=(\overline c,-\overline a)\) and its stated inverse.
The resulting normal-sphere-bundle map covers \eqref{iv:k101:eq:OT.13}. Its fibre
map and base map concern these two specified spheres. The product map acts on the fixed base and its Cox coefficient as displayed.

Attach the resulting \(C_0\times D^4\) bundle along the fixed
tube on the outer boundary. Equivalently replace
\(S^2\times D^4\) by \(D^3\times S^3\) there using exactly
\eqref{iv:k101:eq:OT.11}--\eqref{iv:k101:eq:OT.13} and the \cref{night:P3K.68} Hopf lift. This closes \(F\) to \(F_c\) by \hyperref[iv:k101:part:MC.4]{the full reference-cap construction}
and makes the outer circle action free. All other fixed components
remain in the interior. The determinant is zero integrally by
\eqref{iv:k101:eq:MC.18}--\eqref{iv:k101:eq:MC.21}: the map
\(H^1(C_0)\to H^1(S^2\times S^1)\) is minus the identity,
and the restriction of \(c_1(E_c)\) to \(F\) is zero. Its entire
\(SU(2)\) clutch is included, defining the integer \(\varpi\).

For completeness the outer orbit hypotheses are carried by the
E6 reference maps of \cref{night:P3K.95},
\eqref{iv:eq:K95:EC25a}--\eqref{iv:eq:K95:EC25c}. The interval of full source,
Cartier, norm and cap maps connects each outer fibre to the \cref{night:P3F.41}
sphere. Its physical action has the single standard selected
fixed \(S^2\) and is free elsewhere: the primitive fan weights and
the strictly contracting primitive cap generator give that
statement on every original chart. Let \(E\) be the complement of an open fixed tube. Then
\(H_*(E)=H_*(S^3)\) and \(\pi_1E=0\). The explicit normal
Hopf boundary \(S^2\times S^3\to S^2\times S^2\) has primitive
fibre integration; Gysin and the boundary \(H_3\) isomorphism
give \(H^2(E/S^1)=\mathbb Ze\) and zero \(H^3,H^4\). The displayed
base/meridian Mayer-\/-Vietoris matrix for adjoining the orbit tube
has determinant \(+1\).  In the ordered \((\mathrm{fixed\ sphere},\mathrm{meridian})\) domain and
\((\mathrm{complement},\mathrm{tube})\) target bases of
\cref{night:P3F.7}, its full matrix and inverse are
\[
 \Upsilon=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \Upsilon^{-1}=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 \det\Upsilon=1.
\]
\phantomsection\label{iv:k101:proof:orbit-MV} Thus it gives the same \(S^5\) with its
unknotted fixed \(S^2\) and the same conifold orbit \(Y=S^2\times S^3\)
as the proved \cref{night:P3F.8,night:P3K.68} construction. The Euler line is the physical
line carried by \eqref{iv:k101:eq:OT.12}--\eqref{iv:k101:eq:OT.13}.

Choose an invariant horizontal connection that is product in
this specified selected tube, using the explicit tube products
and a partition of unity followed by circle averaging. This
selects the return \(f\) on \(Y\) and its full physical-circle
lift \(\widetilde f\). The global Euler class preserves \(H_2\);
the orientation and its dual pairing preserve \(H_3\). Therefore
\(f\) lies in the group used by \cref{night:P3F.22}. The Hopf lift on the complement
is exactly \(\widetilde f\), and the extension on the selected
tube is the same identity from the chosen product connection.
All endpoint maps in this connection are those of \eqref{iv:k101:eq:OT.9} and
\eqref{iv:k101:eq:OT.11}--\eqref{iv:k101:eq:OT.13}.

\paragraph{Weighted Stokes with the physical line.}\phantomsection\label{iv:k101:part:OT.4}

Delete small invariant tubes of all closed fixed components from
the completed real eight-manifold. On its locally free quotient \(Z\)
the principal circle line is \(M\), and the stable tangent map
is
\begin{equation}
TW|_{\rm lf}\simeq\pi^*TZ\oplus\mathbb R\langle\delta\rangle.
\label{iv:k101:eq:OT.14}
\end{equation}
It is induced by an invariant connection. On each finite
stabilizer chart choose that connection and the tangent connection
on its finite cover, average over the finite group, and transport
them through the complete derivatives and line maps in \eqref{iv:k101:eq:OT.2}--\eqref{iv:k101:eq:OT.3}.
Partitions of unity give global orbifold connections with these
boundary values. Integrals on a chart of stabilizer order \(d\) are
divided by \(d\). Stokes on each finite cover cancels every common
face with the same multiplicity, because both sides use the same
transported forms. This proves Stokes for the closed form
\begin{equation}
\mathcal P_M=\frac{4x^3-p_1(TZ)x}{24},\qquad x=c_1(M),
\label{iv:k101:eq:OT.15}
\end{equation}
and separately for its two characteristic summands. No \(\operatorname{Spin}\)
extension on \(W\) is required by this differential-form argument.

The local fixed-link convention is fixed by the complex normal
coordinates and the positive physical circle. Write \(U\) for the
positive hyperplane line in the weighted normal-link calculation.
The nonzero-vector map of \cref{night:P3K.68} gives \(M=U^*\), with inverse the
Hermitian reciprocal map. Hence on that same oriented link both
odd characteristic integrals for \(M\) are the negatives of those
for \(U\). Negative normal weights are included in the weighted
denominator of \eqref{iv:k101:eq:FP.1}--\eqref{iv:k101:eq:FP.3}, including the finite-chart factor.

The numerical ledger uses only the complete compact components
and normal clutches already proved in \hyperref[iv:k101:part:FL.1]{the fixed-component construction}, \hyperref[iv:k101:part:SS.1]{the strict-surface calculation}, \hyperref[iv:k101:part:CS.1]{the compact-star calculation} and \hyperref[iv:k101:part:MC.1]{the moving-surface calculation}. Its full pair records both characteristic summands:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.2727}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3636}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Components
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Multiplicity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(U\) pair \((\int u^3,\int p_1u)\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Strict source surfaces & one global set of four & \((42,108)\) \\
The four additional two-torsion isolated points & one global set & \((-2,-14)\) \\
Interior points and curves & two O/T copies & \((-18,-126)\) per copy \\
Four exceptional-source surfaces & two O/T copies & \((-20,-20)\) per copy \\
Ten refinement surfaces & two O/T copies & \((18,126)\) per copy \\
Twelve p-chart curves & two O/T copies & \((0,-18)\) per copy \\
Ten finite-base interface curves & two O/T copies & \((0,0)\) per copy \\
The single moving capped surface & once & \((\varpi,4\varpi+6)\) \\
\end{longtable}

The complete compact part before the last row is \((0,18)\).
For the last row \hyperref[iv:k101:part:MC.1]{the moving-surface calculation} proves \(c_1(E_c)=0\) and
\(\int p_1(TF_c)=-6\); expanding the normal sphere-bundle
formula gives exactly its displayed pair. Thus the entire inner
pair, in the \(U\) convention, is
\begin{equation}
\operatorname{Pair}_{U,\rm inner}=(\varpi,4\varpi+24),
\qquad \int_{\rm inner}\mathcal P_U=-1.
\label{iv:k101:eq:OT.16}
\end{equation}
The source, frame, period and base maps determining every row
are included by \eqref{iv:k101:eq:OT.2}. The separate bundle calculation \eqref{iv:k101:eq:MC2.17} gives \(\varpi=-4\).

\paragraph{Both boundary orientations and the endpoint inverse.}\phantomsection\label{iv:k101:part:OT.5}\label{iv:k101:part:jin-transfer}

Let \(\theta=\arg\epsilon\) increase, and let \(Y\) carry the orbit
orientation determined by the original complex six-dimensional
fibre and its positive physical circle. Near the outer boundary
write the orientation as
\begin{equation}
\operatorname{or}(W)=d\phi_\delta\wedge\operatorname{or}(Y)
                           \wedge dr\wedge d\theta.
\label{iv:k101:eq:OT.17}
\end{equation}
After the circle-first quotient the outward normal \(\partial_r\)
crosses the five \(Y\) directions. Its boundary is therefore
\(-\operatorname{or}(Y)\wedge d\theta\). At a removed fixed
tube the inward radial boundary and the circle-first quotient
contribute the two signs already used in \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas}; their
product gives the physical inner-link orientation in \eqref{iv:k101:eq:OT.16}.
Applying \eqref{iv:k101:eq:OT.15} with these boundaries gives
\begin{equation}
\operatorname{Pair}_{M,+}(Q_f^+)
 =\operatorname{Pair}_{M,\rm inner}
 =(-\varpi,-4\varpi-24).
\label{iv:k101:eq:OT.18}
\end{equation}

The passage to the Jin convention is the explicit map
\begin{equation}
\begin{aligned}
Q_f^+&=(Y\times[0,1])/((y,1)\sim(f(y),0)),\\
M_f&=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
Q_f^+&\longrightarrow M_f,\qquad [y,t]\longmapsto[y,1-t].
\end{aligned}
\label{iv:k101:eq:OT.19}
\end{equation}
Its physical-line map is \([v,t]\mapsto[v,1-t]\). The source
endpoint relation \((v,1)\sim(\widetilde f(v),0)\) maps to the
target relation \((v,0)\sim(\widetilde f(v),1)\), using the same
full lift and all the same cap/reference words. The inverse is
the identical formula. It reverses the parameter and preserves
the physical line. Therefore the Jin pair is
\begin{equation}
\operatorname{Pair}_{M,\rm Jin}(f)
      =(\varpi,4\varpi+24),\qquad
A_M(f)=\frac{4\varpi-(4\varpi+24)}{24}=-1.
\label{iv:k101:eq:OT.20}
\end{equation}

Finally \cref{night:P3K.68}\textquotesingle s physical Hopf transfer applies to this selected \(f\)
because \eqref{iv:k101:eq:OT.3} identified its complementary lift and its identity
tube extension. In its piece coordinates the first piece
\(D^4_u\times S^3_{y_*}\) maps to
\(-(S^3_y\times D^4_q)\), and the second piece
\(S^3_u\times D^4_{y_*}\) maps to
\(-(D^4_y\times S^3_q)\). Reordering the two pieces replaces
the clutch \(F\) by its inverse. Thus the relation is
\(\lambda_M(F)=-\Sigma_{F^{-1}}\). Cancelling the oppositely
oriented product collars gives
\(-\Sigma_{F^{-1}}=\Sigma_F\) in the sphere group.
It follows from the proved \cref{night:P3F.22,night:P3K.68} formula that the clutched
sphere of this full positive-\(\epsilon\) return has class
\(-1=27\) in \(\mathbb Z/28\). Substituting the value
\(\varpi=-4\) proved by \eqref{iv:k101:eq:MC2.17} gives its full
Jin pair
\[
 \operatorname{Pair}_{M,\rm Jin}(f)=(-4,8).
\]
The physical positive-parameter mapping torus has the pair \((4,-8)\)
by \eqref{iv:k101:eq:OT.18}; \eqref{iv:k101:eq:OT.19} is the
line-preserving, parameter-reversing map between the two conventions.

\end{proof}

\subsection{Selected-infinity returns on all lattice-basis fans}\label{iv:sec:selected-infinity-all-fans}

\begin{theorem}[Selected-infinity returns on all lattice-basis fans]\hypertarget{tag-02T8}{}\label{night:P3K.102}
\StatementRecord{night:P3K.102}{proved}{02T8}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.101}, \SeriesRef{night:P3K.63}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.96}}
Consider the marked family
\[
 y_o^2=x_o^3+r x_o^2+t_o x_o+t_o^2,\qquad G=(0,t_o),\qquad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{(1-3\epsilon^2)^2},
\]
with point line \(M_6=\mathcal O((6G)-(O))\), translation section
\(G\), quadratic cap of norm numerator one, and the fixed nonzero
original scalar, finite character and annular reference of
\cref{night:P3K.101}. Traverse a sufficiently small positive full
\(\epsilon\)-circle. For every \(P\in GL_2(\mathbb Z)\), use the
periodic fan whose two triangles at \(n\in\mathbb Z^2\) are
\(\{n,n+Pe_1,n+Pe_2\}\) and
\(\{n+Pe_1,n+Pe_2,n+P(e_1+e_2)\}\).
The finite integer construction in
\eqref{iv:k102:eq:IF.31}--\eqref{iv:k102:eq:IF.40}
computes its physical return as
\begin{equation}\label{iv:k102:eq:return}
 A_\infty(T(P))=
 \left[\frac23\bigl(S_6(P)+1\bigr)-x^2-xy-y^2\right]_{28},
 \qquad (x,y)^t=P^{-1}e_2.
\end{equation}
Here \(S_6(P)\) is the integer path sum of \cref{night:P3K.71}
on the same canonical representative. The first term in brackets
is an even integer. The image is exactly the fourteen odd residues
in \(\mathbb Z/28\).

For the vertical basis
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\),
\(j\in\mathbb Z\), the physical Jin pair and native free pair are
\[
 (k_M,\ell_M)=(-4-12j(j-1),8),\qquad
 (\mu_j,\nu_j)=(2,-6-12j(j-1)),
\]
and the return is \([-1-2j(j-1)]_{28}\).
The fan constructions carry the original selected height, source,
Cartier line and finite-cap overlap maps.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The source and its period coefficients.}
\phantomsection\label{iv:k102:part:source}
Write \(\Delta=1-3\epsilon^2\). The
\hyperref[iv:k101:part:source]{source isomorphism} of
\cref{night:P3K.101} is
\begin{equation}\label{iv:k102:eq:IF.1}
 x_o=\epsilon^2\Delta^{-2}x_e,\quad
 y_o=\epsilon^3\Delta^{-3}y_e,\quad
 t_o=\epsilon^4\Delta^{-3}t_e,\quad
 q_o=\epsilon^4\Delta^{-3}q_e.
\end{equation}
On the chosen \(\epsilon\)-annulus the inverse is
\[
 (x_e,y_e,t_e,q_e)=
 (\epsilon^{-2}\Delta^2x_o,\epsilon^{-3}\Delta^3y_o,
  \epsilon^{-4}\Delta^3t_o,\epsilon^{-4}\Delta^3q_o).
\]
Substitution gives
\begin{equation}\label{iv:k102:eq:IF.2}
 y_e^2=x_e^3+(3\epsilon^2-2)x_e^2+\Delta t_e x_e+\epsilon^2t_e^2,
 \quad G=(0,\epsilon t_e),\quad t_{c,e}=1-\epsilon^2.
\end{equation}
The isomorphism sends \(O,G,6G\) to their marked counterparts.
The canonical rational section of each point-divisor line is carried
to its counterpart; the inverse uses the reciprocal Cartier frame
factors. Thus the normalized Tate point coordinate and its point-line
coefficient agree under this source arrow.

Let \(\varpi\) denote the nonzero line coordinate and put \(q=q_o\).
The full commuting periods are
\begin{equation}\label{iv:k102:eq:IF.3}
 H:(Z,\varpi,q)\longmapsto(\kappa qZ,\alpha\varpi,q),\qquad
 B:(Z,\varpi,q)\longmapsto(gZ,q\eta\varpi,q),
\end{equation}
with inverse multipliers \(((\kappa q)^{-1},\alpha^{-1})\)
and \((g^{-1},(q\eta)^{-1})\) on their punctured domains. The
coefficients in the original height are
\begin{equation}\label{iv:k102:eq:IF.4}
 \kappa=\epsilon^{-4}\Delta^3\kappa_e,\qquad
 \alpha=P_G^6,\qquad g=P_G^{-1},\qquad
 \eta=\lambda\Delta^3\beta_e.
\end{equation}
Here \(Q=\kappa_e q_e=\kappa q\) is the full Tate parameter.
The coefficient \(\beta_e\) is the point-frame suspension divided
by \(q_e\), with the native scalar factor \(\epsilon^4\) included.
The \hyperref[iv:k101:part:cartier]{source and point-line calculation}
in \cref{night:P3K.101}
gives extending nonzero \(\kappa_e,P_G,\beta_e\), with respective
central values \(-1/64,-1,64\), and
\(\kappa_e(0,\epsilon)=-(1-\epsilon^2)^2/64\).
Consequently
\begin{equation}\label{iv:k102:eq:IF.5}
 \operatorname{wind}(\kappa,\alpha,g,\eta)=(-4,0,0,0).
\end{equation}
The functions \(\epsilon^4\kappa,\alpha,g,\eta\) have their based
periodic logarithms on the parameter annulus times a sufficiently
small original \(q\)-disc. The radius is chosen uniformly on the
compact parameter circle by \eqref{iv:k102:eq:IF.1}; its image lies
in the native source domain. All derivatives of the full units occur
in the period and connection maps below.

In the \hyperref[iv:k101:part:cartier]{complementary Cartier graph}
of \cref{night:P3K.101}, write
\(T_b=t_{-bG}\), with \(b=1\). The Cartier and theta coefficients are
\begin{equation}\label{iv:k102:eq:IF.6}
 \begin{gathered}
 \mathcal B^{\rm raw}=\sigma^{-6}\bar B,\qquad
 \mathcal B^{\rm pt}(p)=\mathcal B^{\rm raw}(p)
                         \frac{r_{T_bp}}{r_p},\\
 \psi(p)=\frac{f_{P_G^6}(p)}{r_p},\qquad
 \beta(p)=\mathcal B^{\rm pt}(p)
                         \frac{\psi(T_bp)}{\psi(p)}.
 \end{gathered}
\end{equation}
These are maps between the displayed invertible Cartier modules.
For example the point-to-theta map is
\((p,v)\mapsto(p,\psi(p)v)\), with inverse
\((p,v)\mapsto(p,\psi(p)^{-1}v)\). Conjugating the suspension
by these two endpoint maps gives the last coefficient in
\eqref{iv:k102:eq:IF.6}. The source graph has both the \(O\)- and
\(6G\)-section charts; their Cartier generators make these maps
and their inverses regular also where a rational coefficient has
a zero or pole. Substituting \eqref{iv:k102:eq:IF.1} gives
\eqref{iv:k102:eq:IF.4} with all horizontal section factors.

\paragraph{The finite cap and its reference.}
\phantomsection\label{iv:k102:part:cap}
Use the reduced-root construction of \cref{night:P3K.96} with
\(m=2\), its root coordinate \(q_\infty=z_\infty^2\),
and its full Cartier graph. On the punctured annulus the source map
is \((q_\infty,x_0,y_0)\mapsto
(z_\infty,x_0/z_\infty^2,y_0/z_\infty^3)\), with inverse
\((z_\infty,X,Y)\mapsto(z_\infty^2,z_\infty^2X,z_\infty^3Y)\).
Its line factor is the Cartier graph coefficient in
\eqref{iv:eq:K96:EX11}; the inverse divides by that coefficient
in the matching frames. Let this source/line map be \(I_z\).
The full Lie translation of
\eqref{iv:k96:eq:EX.17} gives
\(\Phi_\alpha=\operatorname{Exp}(L_\alpha)I_{z_\alpha}\),
where the cochain \(L_\alpha\) includes the prescribed scalar,
finite character, periods and entire annular reference.
Its inverse is
\(I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)\).
The exact overlap and norm equations are
\begin{equation}\label{iv:k102:eq:IF.7}
 \Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad A^m=B^n,\qquad (m,n)=(2,1).
\end{equation}
Here \(A\) and \(B\) act on the cap cover and commute; the second
\(B\) is the conjugate of the ordinary suspension under \(I_z\).
The reverse overlap is
\(\Phi_\alpha= B^{-j_{\alpha\beta}}A^{-k}\Phi_\beta\).
In the complementary graph a quarter turn has word
\(AB^{j_\gamma}\), so its four successive arrows compose to
\(A^4B^{\sum j_\gamma}\); reversing them gives
\(B^{-\sum j_\gamma}A^{-4}\). The cochain equations of
\cref{iv:k96:eq:EX.18,iv:k96:eq:EX.19} carry this entire word.
Every fan character map below restricts, after its written inverse,
to the same source and line coordinates on this annulus. Hence it
intertwines both directions of this cap square.

\paragraph{Vertical source and Cartier maps.}
\phantomsection\label{iv:k102:part:vertical-source}
For \(j\in\mathbb Z\) the character and period changes are
\begin{equation}\label{iv:k102:eq:IF.8}
 \begin{gathered}
 Z_j=Z,\quad \varpi_j=Z^{-j}\varpi,\quad H_j=HB^j,\quad B_j=B,\\
 Q_j=\kappa qg^j,\quad
 \alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},\quad
 \eta_j=\eta g^{-j}.
 \end{gathered}
\end{equation}
The inverse sends \((Z_j,\varpi_j)\) to
\((Z_j,Z_j^j\varpi_j)\) and \((H_j,B_j)\) to
\((H_jB_j^{-j},B_j)\). Substitution in both periods proves all
three coefficient formulas, including their full nonconstant units.

Choose the based logarithm of \(g\) and interpolate
\(Q_s=Q\exp(sj\log g)\), \(0\leq s\leq1\).
On a node chart \(xy=Q_s\), the horizontal field and its local flow are
\[
 \partial_s+j\log g\,y\partial_y,\qquad
 (x,y)\longmapsto(x,e^{sj\log g}y).
\]
The inverse flow has exponent \(-sj\log g\). On the protected outer
collar use the horizontal field obtained by differentiating the full
period coordinates in \eqref{iv:k102:eq:IF.8}. Their difference is
vertical; a partition of unity equal to the respective chosen fields
on the two protected collars gives a horizontal field on the whole
piece. Averaging over the physical circle preserves horizontality
and those collars. Forward and backward integration on the compact
piece give inverse source comparisons.
Multiplication by \(Z^j\) sends the two Cartier generators
\(x^{-j-1}y^j,x^{-j}y^{j+1}\) to \(1/x,y\), because \(Z=x/y\).
Multiplication by \(Z^{-j}\) is the inverse module map.
This is the source and Cartier construction in \cref{night:P3K.63}
and the \hyperref[iv:proof:K98:vertical]{vertical comparison} of
\cref{night:P3K.98}, with the coefficients
\eqref{iv:k102:eq:IF.4}. It is identity in the original exterior
coordinates and the cap coordinates of \eqref{iv:k102:eq:IF.7}.

The induced positive normal spinor map sends these two generators
to the positive Cartier coefficients. Its Cox coefficient map and
inverse are multiplication by the full frame matrices and their
inverses. A Hermitian inner product transported through that map
gives its unit-sphere map. In a fixed target norm, a linear fibre map
\(Y_p\) sends \((p,l,e)\), \(l>0,\|e\|=1\), to
\[
 (\phi(p),l\|Y_pe\|,Y_pe/\|Y_pe\|).
\]
Its inverse has \(p=\phi^{-1}(p')\), radius
\(l'\|Y_p^{-1}e'\|\) and unit vector
\(Y_p^{-1}e'/\|Y_p^{-1}e'\|\). This carries the normal Hopf maps
and both product caps, including the radial coordinate.

\paragraph{The relative line and its integral boundary gauge.}
\phantomsection\label{iv:k102:part:line}
Put \(\iota=\log Z/(2\pi i)\) and
\(\varrho=\log\varpi/(2\pi i)\). Define the real coefficient
coordinates by
\begin{equation}\label{iv:k102:eq:IF.9}
 (\iota,\varrho)=u(1,0)+\upsilon(\tau,\Lambda)
                  +d_\delta(0,1)+\gamma(\Gamma,\Pi),
\end{equation}
where
\[
 \tau=\frac{\log(\kappa q)}{2\pi i},\quad
 \Lambda=\frac{\log\alpha}{2\pi i},\quad
 \Gamma=\frac{\log g}{2\pi i},\quad
 \Pi=\frac{\log(\eta q)}{2\pi i}.
\]
Inverting the imaginary period matrix gives
\[
 \binom{\upsilon}{\gamma}
 =\begin{pmatrix}\operatorname{Im}\tau&\operatorname{Im}\Gamma\\
                   \operatorname{Im}\Lambda&\operatorname{Im}\Pi
   \end{pmatrix}^{-1}
   \binom{\operatorname{Im}\iota}{\operatorname{Im}\varrho}.
\]
Its determinant is nonzero by the
\hyperref[iv:k101:part:periods]{strict period-contraction inequality}
of \cref{night:P3K.101}, at the fixed scalar used here.
The real parts then give
\(u=\operatorname{Re}\iota-\upsilon\operatorname{Re}\tau
-\gamma\operatorname{Re}\Gamma\) and
\(d_\delta=\operatorname{Re}\varrho-\upsilon\operatorname{Re}\Lambda
-\gamma\operatorname{Re}\Pi\). These formulas and
\eqref{iv:k102:eq:IF.9} are inverse coordinate maps.

Let \(\alpha_q=\arg q/(2\pi)\) and
\(\theta=\arg\epsilon/(2\pi)\), both of period one.
The \(q\)- and \(\epsilon\)-deck changes and the coefficient shear are
\begin{equation}\label{iv:k102:eq:IF.10}
 \begin{gathered}
 (u,d_\delta)\longmapsto(u-\upsilon,d_\delta-\gamma),\qquad
 (u,d_\delta)\longmapsto(u+4\upsilon,d_\delta),\\
 u_j=u,\quad\upsilon_j=\upsilon,\quad
 \gamma_j=\gamma-j\upsilon,\quad d_{\delta,j}=d_\delta-ju.
 \end{gathered}
\end{equation}
The inverse shear adds \(j\upsilon\) and \(ju\) in its last two
coordinates. The real connection forms obey
\begin{equation}\label{iv:k102:eq:IF.11}
 \begin{aligned}
 A_0&=dd_\delta+\alpha_q\,d\gamma,\qquad
 A_j=dd_{\delta,j}+\alpha_q\,d\gamma_j
                                    +4j\theta\,d\upsilon,\\
 \vartheta_j&=A_j-A_0
            =-j\{du+(\alpha_q-4\theta)d\upsilon\}.
 \end{aligned}
\end{equation}
Substitution of either deck change gives the same one-form. In
particular these identities use the full logarithmic periods,
including their parameter derivatives.

On the completed quotient piece the graph coordinate is the circle
map \(f=e^{2\pi i\upsilon}\). Change it by a supported
real logarithm to be constant near the fixed tube. On the \(\theta\)
cut let \(\mathcal T\) have coefficient arrow
\(e^{2\pi i\upsilon}\) and inverse \(e^{-2\pi i\upsilon}\).
It has curvature \(\Xi=d\theta\wedge d\upsilon\) and
\(\Xi^2=0\). The coefficient square in
\eqref{iv:k102:eq:IF.10} gives
\begin{equation}\label{iv:k102:eq:IF.12}
 U_j\simeq U_0\otimes\mathcal T^{4j},\qquad U=M^*.
\end{equation}
We construct this isomorphism with its prescribed outer arrow.
The integral boundary first homology has basis
\(\alpha_q,\theta,\upsilon,\gamma\): the \(q\)-commutator
kills \(u\) primitively, and the \(\epsilon\)-commutator is
\(4u\). The completed piece has the three extending generators
\(\theta,\upsilon,\gamma\), by the integral Thom and
Mayer--Vietoris maps of \cref{night:P3K.63}, carried by the
source, normal and Hopf maps just constructed.
The remaining boundary character is evaluated on the section
\(Z_*=i,\gamma=0\), on a small common selected disc. Its point
divisors are near \(1,-1\), so this section avoids them and
both node branches. The horizontal source field is chosen zero
there. In its free toric chart the source/line arrow is
\begin{equation}\label{iv:k102:eq:IF.13}
 (q/Z_*,Z_*,1)\longmapsto(qZ_*^{j-1},Z_*,Z_*^{-j}).
\end{equation}
Both triple products are \(q\); the reverse character powers give
the inverse. Both line directions extend across the whole disc,
so their ratio has zero \(q\)-angle winding.

For the absolute bundle isomorphism, take logarithms of the transition
functions of \(U_jU_0^{-1}\mathcal T^{-4j}\). Its integral
logarithm two-cocycle is the coboundary of an integral one-cochain,
because \eqref{iv:k102:eq:IF.10} identifies its integral Chern
class with zero. Subtract that cochain. If the resulting real
one-cocycle is \(r_{il}\), choose a partition \((\rho_k)\) and
put \(a_i=\sum_k\rho_k r_{ki}\). The cocycle identity gives
\(r_{il}=a_l-a_i\); frame multiplication by
\(e^{-2\pi ia_i}\), with inverse \(e^{2\pi ia_i}\), gives
the isomorphism. Remove from its boundary ratio the three extending
characters \(\theta,\upsilon,\gamma\). The remaining ratio has
zero winding on all four boundary generators and hence a single
real logarithm. Extend that logarithm with a collar cutoff.
This makes the map equal to the prescribed outer arrow. The
remaining inner \(\theta\)-character extends over
\(D^3\times S^2\times S^1\). Its reciprocal extends there too,
so the cap word in \eqref{iv:k102:eq:IF.7} is preserved.

\paragraph{The tangent comparison on the whole collar.}
\phantomsection\label{iv:k102:part:tangent}
The period interpolation also has an implicit source coordinate
\(q'=F_j(q,\epsilon)\) determined by
\[
 Q(q',\epsilon)=Q(q,\epsilon)g(q,\epsilon)^j.
\]
The derivative of \(Q\) at the node is \(\kappa(0,\epsilon)\ne0\).
The inverse function theorem therefore gives a biholomorphic disc
coordinate \(q'=q a_j(q,\epsilon)\), with
\(a_j(0,\epsilon)=g(0,\epsilon)^j\); its inverse is the
unique nearby solution of the same displayed equation for \(q\).
Along the interpolation it is the coordinate
\(F_{sj}\) defined by \(Q(F_{sj},\epsilon)=Q_s\).
Thus this coordinate change and its inverse identify the nodal
equations of the fixed-height horizontal comparison above.

Set \(c=g(q',\epsilon)/g(q,\epsilon)\).
It equals one at \(q=0\); its logarithm is the analytic branch
with value zero there. Write
\(\delta\Gamma=\log c/(2\pi i)\).
On the untwisted suspension the map is
\[
 Z'=c^{\gamma_j}Z,\qquad
 \gamma'=\gamma_j=\gamma-j\upsilon,\qquad\upsilon'=\upsilon.
\]
The equality
\(c^{\gamma_j+1}g(q)=g(q')c^{\gamma_j}\)
makes it descend through the suspension. Its inverse first applies
\(F_j^{-1}\), adds \(j\upsilon'\) to \(\gamma'\), and divides
\(Z'\) by \(c^{\gamma'}\). On the two node charts
the source factors are \(c^{\gamma'}\) and its
reciprocal; their product preserves the node equation.

Define the source coframe by
\[
 \omega=d\operatorname{Re}\iota
       -\upsilon\,d\operatorname{Re}\tau
       -\gamma\,d\operatorname{Re}\Gamma
       =du+\operatorname{Re}\tau\,d\upsilon
                         +\operatorname{Re}\Gamma\,d\gamma.
\]
Since \(\tau'=\tau+j\Gamma\),
\(\Gamma'=\Gamma+\delta\Gamma\) and
\(\operatorname{Re}\iota'=\operatorname{Re}\iota
+\gamma'\operatorname{Re}\delta\Gamma\), differentiation gives
\begin{equation}\label{iv:k102:eq:IF.14a}
 \begin{gathered}
 \begin{pmatrix}\omega'\\d\gamma'\\d\upsilon'\end{pmatrix}
 =\Upsilon_j\begin{pmatrix}\omega\\d\gamma\\d\upsilon\end{pmatrix},
 \\
 \Upsilon_j=\begin{pmatrix}
 1&\operatorname{Re}\delta\Gamma&-j\operatorname{Re}\delta\Gamma\\
 0&1&-j\\0&0&1
 \end{pmatrix}.
 \end{gathered}
\end{equation}
Here all terms \(d\tau,d\Gamma,d\delta\Gamma\) cancel or
appear through the displayed coframes; they are differentiated
before this equality. Its inverse and Maurer form are
\[
 \begin{gathered}
 \Upsilon_j^{-1}=\begin{pmatrix}
 1&-\operatorname{Re}\delta\Gamma&0\\0&1&j\\0&0&1
 \end{pmatrix},\\
 \Upsilon_j^{-1}d\Upsilon_j
    =d\operatorname{Re}\delta\Gamma\,(E_{12}-jE_{13}),
 \qquad (E_{12}-jE_{13})^2=0 .
 \end{gathered}
\]
Including the \(q\)-coordinate and \(\theta\), the derivative is
block triangular. Its base block is the derivative of
\((q,\theta)\mapsto(F_j(q,\epsilon(\theta)),\theta)\), including
the \(\theta\)-column. The other base derivatives are the upper
off-diagonal block. The inverse has the usual blocks
\(\Upsilon_j^{-1},-\Upsilon_j^{-1}BA^{-1},A^{-1}\), where \(A\) is this base
block and \(B\) the source/base block.

Choose on the comparison collar the connections carried by these
triangular frames. The source change has its strictly upper
triangular Maurer form just displayed, so its curvature-square
trace is zero. The base connection is pulled back from the
three coordinates \((\alpha_q,\theta,\rho)\), with \(\rho\)
the collar coordinate; its curvature-square is a four-form on
that three-dimensional base and hence is zero. In a triangular
connection the diagonal of the curvature square is the square
of each diagonal curvature block. The off-diagonal block
therefore contributes zero to the trace. This proves the zero
Pontryagin transgression on the whole collar with its two
specified boundary connections.

For the relative \(p_1\Xi\) pairing, take
\(U_1\Subset U_2\Subset U_3\) around the fixed tube, with all
connection and surgery changes in \(U_1\), and lift
\(f\) to a real \(\widetilde\upsilon\) on \(U_3\).
For \(\chi=1\) on \(U_2\), supported in \(U_3\), set
\begin{equation}\label{iv:k102:eq:IF.14}
 f_s=f\,
       \exp\bigl(2\pi is\chi(\upsilon_*-\widetilde\upsilon)\bigr).
\end{equation}
A common regular value different from \(e^{2\pi i\upsilon_*}\)
gives a relative level cobordism fixed on the outer boundary.
Its terminal level misses \(U_1\). The initial level is the
source three-level times the \(\gamma\)-circle, so the source
pullback of \(p_1\) integrates to zero there. Stokes and the
zero outer transgression give zero on the terminal level.
Thus the relative pairing vanishes and \(\ell_{M,j}\) is
independent of \(j\).

\paragraph{The Euler cube and reflected endpoint.}
\phantomsection\label{iv:k102:part:vertical-pair}
The line map \eqref{iv:k102:eq:IF.12} makes the interior cube
affine in \(j\), since \(\Xi^2=0\). On the outer collar,
\begin{equation}\label{iv:k102:eq:IF.15}
 \begin{aligned}
 A_{{\rm ext},j}
 &=dd_{\delta,j}+\alpha_q\,d\gamma_j
                         +j(du+\alpha_q\,d\upsilon),\\
 d\vartheta_j&=-j\,d\alpha_q\wedge d\upsilon
                        +4j\,d\theta\wedge d\upsilon.
 \end{aligned}
\end{equation}
With \(\Omega_B=d\alpha_q\wedge du\wedge d\upsilon
\wedge d\gamma_j\wedge d\theta\), the exterior curvature is
\(F_{{\rm ext},j}=d\alpha_q\wedge d\gamma_j
+j\,d\alpha_q\wedge d\upsilon\). Direct wedge multiplication gives
\(F_{{\rm ext},j}^2=(d\vartheta_j)^2=0\) and
\(\vartheta_jF_{{\rm ext},j}d\vartheta_j=4j^2\Omega_B\).
Therefore
\begin{equation}\label{iv:k102:eq:IF.16}
 3\int_0^1\vartheta_j
       (F_{{\rm ext},j}+s\,d\vartheta_j)^2\,ds
                              =12j^2\Omega_B.
\end{equation}
The outward cutoff decreases from one to zero, so this collar
contributes \(-12j^2\). The dual-line map
\(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\)
sends \(z e\) to \(z^{-1}e^*\), with inverse
\(z e^*\mapsto z^{-1}e\). It changes the odd line pair by a
minus sign. The physical-to-Jin interval map sends the cut
parameter \(s\) to \(1-s\), with the same inverse, and reverses
the oriented interval. Their two signs give the physical Jin
coefficient computed by the
\hyperref[iv:k101:part:outer]{outer comparison} and
\hyperref[iv:k101:part:jin-transfer]{interval transfer}
in \cref{night:P3K.101}. With its initial
pair \((-4,8)\), we have
\begin{equation}\label{iv:k102:eq:IF.17}
 k_{M,j}=-4+Lj-12j^2,\qquad\ell_{M,j}=8.
\end{equation}

The original family and its canonical point section depend on
\(\epsilon^2\). The half rotation \(\epsilon\mapsto-\epsilon\)
is identity in the original coordinates, and is
\((x_e,y_e,t_e)\mapsto(x_e,-y_e,t_e)\) in
\eqref{iv:k102:eq:IF.2}. Each map is its own inverse.
On the selected normalization it sends the source coordinate
to its negative. It keeps \(Q\) and sends
\(Z\mapsto Z^{-1},P_G\mapsto P_G^{-1}\).
The complete theta product has the identity
\begin{equation}\label{iv:k102:eq:IF.18}
 f_{P_G^{-a}}(Z^{-1})=P_G^a f_{P_G^a}(Z),\qquad a=6.
\end{equation}
Thus the point-to-theta line arrow is
\((Z,\varpi)\mapsto(Z^{-1},P_G^a\varpi)\).
Its inverse at the target parameter uses its target point
coordinate \(P_G^{-1}\), and multiplication by \(P_G^{-a}\).
Compose with the target source period, whose line factor is
\(P_G^{-a}\). The resulting map and its inverse are
\begin{equation}\label{iv:k102:eq:IF.19}
 (\epsilon,Z,\varpi,q)\longmapsto
 (-\epsilon,Q/Z,\varpi,q),\qquad
 (-\epsilon,Z',\varpi',q)\longmapsto
 (\epsilon,Q/Z',\varpi',q).
\end{equation}
The height is fixed and \(Q(-\epsilon,q)=Q(\epsilon,q)\).
On characters it gives
\[
 (Z')^u(\varpi')^v q^h
       =\kappa^uZ^{-u}\varpi^v q^{h+u}.
\]
The inverse substitutes the same formula at the target parameter.
The homogeneous lattice map is
\((x,y,h)\mapsto(h-x,y,h)\); it is involutive.
Applying it to the two triangles and translating their base vertices
gives \(T_j\mapsto T_{1-j}\). The torus maps and reciprocal unit
factors define the matching cone-semigroup isomorphisms.

Construct the source, Cartier graph, finite root and Cauchy cochain
first on the \(\epsilon^2\)-disc in the original coordinates, using
the chosen reference value, and pull them back. Every coefficient,
integral period column and finite character is then even in
\(\epsilon\). The target-period composition in
\eqref{iv:k102:eq:IF.19} carries that same cochain and both directions
of \eqref{iv:k102:eq:IF.7}. The half rotation preserves the oriented
parameter circle and the physical line coordinate.

For its normal and cap extension use the
\hyperref[iv:k101:part:moving-cox]{Cox frame} of
\cref{night:P3K.101}:
\begin{equation}\label{iv:k102:eq:IF.20a}
 v=G_0e,\quad
 G_0=\begin{pmatrix}1&-Z\\\bar Z&1\end{pmatrix},\quad
 v_{\rm cap}=G_0
        \operatorname{diag}(e^{-8\pi i\theta},1)
                    G_0^{-1}v_F.
\end{equation}
The other normalization chart has
\(G_1(w)=
 (\begin{smallmatrix}\bar w&-1\\1&w\end{smallmatrix})\) and
\(G_1(Z^{-1})\operatorname{diag}(\bar Z,Z)
=G_0(Z)\). Thus the coefficient map over the base
isomorphism \(\phi\) is
\(e\mapsto G_{\rm target}(\phi Z)^{-1}
G_{\rm source}(Z)e\), with inverse the reversed matrix
product. It holds the Cox spinor \(v\) fixed. The complete
completed-point-to-original-tensor boundary coefficient in that
construction is
\[
 \begin{gathered}
 H_o=\frac{\epsilon^{-6}\Delta^5}{C_6(\epsilon)},\qquad
 D_{\rm full}=\operatorname{diag}\left(
 \frac{\overline{\epsilon^4\Delta^{-3}}}
      {\overline{H_o\sigma^4}},\ H_o\sigma^4\right),\\
 D_{\rm full}^{-1}=\operatorname{diag}\left(
 \frac{\overline{H_o\sigma^4}}
      {\overline{\epsilon^4\Delta^{-3}}},\ (H_o\sigma^4)^{-1}\right).
 \end{gathered}
\]
Here \(\sigma/\epsilon\), \(\Delta\), and \(C_6\) are the
actual nonzero disc functions in that source construction.
The two phase windings are \(-6,-2\). Its exact factorization is
\[
 D_{\rm full}
 =\operatorname{diag}(\overline{\epsilon^4\Delta^{-3}},1)
   \frac{H_o\sigma^4}{|H_o\sigma^4|}
   \operatorname{diag}(|H_o\sigma^4|^{-1},|H_o\sigma^4|).
\]
The positive factors contract by multiplying their real logarithms
by \(1-s\); the inverse uses their negative logarithms. The full
common scalar phase has winding \(-2\) and extends over the
three-ball cap times the parameter circle, with its pure parameter
factor constant on the ball and its zero-period logarithm extended
from the collar. Its inverse is the reciprocal phase. The disc
logarithm of \(\Delta^{-3}\) extends by the same map. Thus this
explicit frame change and homotopy give exactly the residual
coefficient \(\operatorname{diag}(e^{-8\pi i\theta},1)\) in
\eqref{iv:k102:eq:IF.20a}, with reciprocal inverse. They preserve
the complete original coefficient through the written product;
no phase is extended over the parameter disc.

The \hyperref[iv:k101:part:moving-cap]{original source normalization}
acts on its projective cap by
the map on trace-one positive semidefinite Hermitian matrices
\[
 \Psi_A(Y)=\frac{AYA^*}{\operatorname{tr}(AYA^*)},\qquad
 A=\operatorname{diag}(\epsilon/\Delta,1),\qquad
 \Psi_A^{-1}=\Psi_{A^{-1}}.
\]
Substitution proves the two inverse compositions on the full closed
three-ball. In the native normalization coordinate \(s\), the
original coordinate is \((\epsilon/\Delta)s\), and
\(Z=(s-1)/(s+1)\), with inverse \(s=(1+Z)/(1-Z)\).
The reflected comparison on the ball is exactly
\[
 \Psi_{A(-\epsilon)^{-1}}\Psi_{A(\epsilon)}
       =\Psi_{\operatorname{diag}(-1,1)}.
\]
Its inverse is the same map. On the boundary it sends \(s\) to
\(-s\), hence \(Z\) to \(Z^{-1}\). The further target period in
\eqref{iv:k102:eq:IF.19} is a deck map of the same quotient;
its source and line factors are the full \(Q,P_G^{-a}\) already
written. The spinor comparison is the corresponding
\(G_{\rm target}^{-1}G_{\rm source}\) product,
so it extends across the same cap and its boundary clutch. The full
phase extends over the cap base times the parameter circle, and
the positive factors extend by their real logarithms. This constructs
the line, normal and cap maps for the reflected family.
Consequently \(j=0\) and \(j=1\) have equal physical Jin pairs.
Equation \eqref{iv:k102:eq:IF.17} gives \(L=12\), hence
\begin{equation}\label{iv:k102:eq:IF.20}
 \begin{aligned}
 (k_{M,j},\ell_{M,j})&=(-4-12j(j-1),8),\\
 (\mu_j,\nu_j)&=(2,-6-12j(j-1)),\\
 S_j&=-1-2j(j-1).
 \end{aligned}
\end{equation}
The native integers follow from
\(k_M=\mu+\nu,\ell_M=4\mu\), with inverse
\(\mu=\ell_M/4,\nu=k_M-\ell_M/4\), in the Cox product
\eqref{iv:k102:eq:IF.20a}. The
\hyperref[iv:k68:part:physical-transfer]{physical piece exchange}
of \cref{night:P3K.68} is
\((y,q_H)\mapsto(q_H,\rho_y(y))\), with inverse
\((u,y')\mapsto(\rho_y(y'),u)\), where the ball reflection
\(\rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\) is involutive.
It gives \(\lambda_M(F)=-\Sigma_{F^{-1}}\) and physical class
\((4k_M-\ell_M)/24=S_j\). The dual spinor map
\(Q(a,b)=(\bar b,-\bar a)\), inverse \(-Q\), carries every
circle gauge to its reciprocal and glues through both cap
transitions. These are the same line and clutch markings as
\eqref{iv:k102:eq:IF.12}.

\paragraph{Ordinary products and the parameter double.}
\phantomsection\label{iv:k102:part:products}
Let \(P\) have determinant one and write \(K=P^{-1}\). On the
common torus put
\[
 Z'=Z^{K_{11}}\varpi^{K_{12}},\qquad
 \varpi'=Z^{K_{21}}\varpi^{K_{22}},\qquad q'=q.
\]
Its inverse uses the rows of \(P\). The new period columns are
\(H^{P_{1s}}B^{P_{2s}}\); their inverse change uses \(K\).
In the new characters their full unit matrix is
\begin{equation}\label{iv:k102:eq:IF.21}
 A_{is}=(\kappa^{P_{1s}}g^{P_{2s}})^{K_{i1}}
         (\alpha^{P_{1s}}\eta^{P_{2s}})^{K_{i2}}.
\end{equation}
Their \(q\)-exponents are \(KP=I\). Each coefficient is a
nonzero analytic function on the same protected domain.
If \(f_\kappa,f_\alpha,f_g,f_\eta\) are the based logarithms
after extraction of the winding in \eqref{iv:k102:eq:IF.5},
the corresponding logarithm for \(A_{is}\) is
\[
 K_{i1}(P_{1s}f_\kappa+P_{2s}f_g)
       +K_{i2}(P_{1s}f_\alpha+P_{2s}f_\eta).
\]
This is an equality of full unit functions under exponentiation,
with the chosen base values.

Use first-vertex coordinates \((\xi_0,\xi_1,\xi_2)\) with
\(q=\xi_0\xi_1\xi_2\), and second-vertex coordinates
\((\zeta_0,\zeta_1,\zeta_2)\). The three overlap rows are
\begin{equation}\label{iv:k102:eq:IF.22}
\begin{array}{c|ccc}
 &\zeta_0&\zeta_1&\zeta_2\\\hline
 C_0&A_{11}A_{21}\xi_1\xi_2&A_{21}^{-1}\xi_0\xi_1
                                      &A_{11}^{-1}\xi_1^{-1}\\
 C_1&A_{12}A_{22}\xi_1\xi_2&A_{22}^{-1}\xi_2^{-1}
                                      &A_{12}^{-1}\xi_0\xi_2\\
 C_2&\xi_0^{-1}&\xi_0\xi_1&\xi_0\xi_2 .
\end{array}
\end{equation}
Every triple product is \(q\). On their overlap domains the
inverse rows, in the order \((\xi_0,\xi_1,\xi_2)\), are
\[
\begin{aligned}
 C_0:&\quad
 (A_{11}A_{21}\zeta_1\zeta_2,\,
       (A_{11}\zeta_2)^{-1},\,A_{21}^{-1}\zeta_0\zeta_2),\\
 C_1:&\quad
 (A_{12}A_{22}\zeta_1\zeta_2,\,
       A_{12}^{-1}\zeta_0\zeta_1,\,(A_{22}\zeta_1)^{-1}),\\
 C_2:&\quad
 (\zeta_0^{-1},\zeta_0\zeta_1,\zeta_0\zeta_2).
\end{aligned}
\]
The units are evaluated at the unchanged triple product \(q\).
The native first coordinates are
\((\xi_1,\xi_0,\xi_2)\),
\((\xi_2,\xi_0,\xi_1)\) and
\((\xi_0,\xi_1,\xi_2)\). Their second coordinates are
\begin{equation}\label{iv:k102:eq:IF.23}
\begin{aligned}
 C_0:&\quad(A_{11}\zeta_2,A_{21}\zeta_1,
                                      (A_{11}A_{21})^{-1}\zeta_0),\\
 C_1:&\quad(A_{22}\zeta_1,A_{12}\zeta_2,
                                      (A_{12}A_{22})^{-1}\zeta_0),\\
 C_2:&\quad(\zeta_0,\zeta_1,\zeta_2).
\end{aligned}
\end{equation}
Thus in each star \(z'=z^{-1}\), \(n'_r=zn_r\), with inverse
\(z=(z')^{-1},n_r=z'n'_r\). In the ordinary second vertex
\((\zeta_0,A_{22}\zeta_1,A_{11}\zeta_2)\), the normal matrices are
\begin{equation}\label{iv:k102:eq:IF.24}
\begin{aligned}
 D_0&=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\\
 D_1&=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\\
 D_2&=\operatorname{diag}(A_{22},A_{11}).
\end{aligned}
\end{equation}
Their common determinant is \(A_{11}A_{22}\), of winding \(-4\).

Write \(\vartheta\in[0,1]\) for the single parameter cut and
\(\theta\in[0,1]\) for its degree-two cover. On lap \(a=0,1\),
\(\vartheta=2\theta-a\), with inverse
\(\theta=(a+\vartheta)/2\). The parameter in a full coefficient
is consequently \(\epsilon_*e^{4\pi i\theta}\); the coefficient
is its composition with that map. Its winding doubles.
If a cut product is \(C_\vartheta\) and its full forward seam is
\(o\), with \(C_1o=C_0=1\), the double product on lap \(a\) is
\[
 C_\vartheta o^{-a},\qquad
 (C_\vartheta o^{-a})^{-1}=o^a C_\vartheta^{-1}.
\]
The adjoining values are \(o^{-1}\), and the final value is
\(o^{-2}\). This formula pulls back the ordinary and cap squares
of \eqref{iv:k102:eq:IF.7} with the same arrows.

Put
\begin{equation}\label{iv:k102:eq:IF.25}
 W=\begin{pmatrix}-4&0\\0&0\end{pmatrix},\qquad
 \varsigma=-4,\qquad B_P=2P^{-1}WP,\qquad
 \ell=(B_{22}-B_{21},B_{11}-B_{12},B_{22}).
\end{equation}
For each integer \(r\), let
\begin{equation}\label{iv:k102:eq:IF.26}
\begin{aligned}
 p_r(s,\theta)&=\sin\chi(s)e^{2\pi ir\theta}
                                      +\mathbf j\cos\chi(s),\\
 H_r(s,\theta)&=p_r(s,\theta)p_r(s,0)^{-1}.
\end{aligned}
\end{equation}
Here \(\chi\) is smooth, zero near the centre and \(\pi/2\)
near the boundary. These unit quaternions satisfy
\[
 H_r(0,\theta)=1,\quad H_r(1,\theta)=e^{2\pi ir\theta},
 \quad H_r(s,0)=H_r(s,1)=1,\quad H_r^{-1}=\overline{H_r}.
\]
The normal product is
\(N\mapsto H_\varsigma N H_{\ell_i-\varsigma}\), with inverse
\(N\mapsto H_\varsigma^{-1}N H_{\ell_i-\varsigma}^{-1}\).
Its complex boundary exponents are
\(\ell_i,2\varsigma-\ell_i\), exactly those of the double
of \(D_{i,*}^{-1}D_i\). Multiplying by the full zero-winding
diagonal logarithms with the protected radial cutoff gives the
product for all coefficients in \eqref{iv:k102:eq:IF.24}.
The equation
\(zD_{i,*}(D_{i,*}^{-1}D_i)=zD_i\) identifies the two vertex
products on their entire collars.

For the native Hopf representative
\(U(z)=(1+\mathbf jz)/\sqrt{1+|z|^2}\), the comparison is
\[
 q_H\longmapsto
       (UH_\varsigma U^{-1})q_HH_{\ell_i-\varsigma},
\]
with inverse left and right multiplication by the inverse factors.
The \hyperref[iv:k70:part:native-ordinary]{cylinder and volume
calculation} of \cref{night:P3K.70}, with its parameter
dictionary \(\phi=2\pi\theta\), gives left degree
\(2\varsigma=-8\); the right factor depends only on radius
and parameter, so its third degree is zero. The inverse cylinder
has pure-left endpoint \(L^8\) and extends over the normal four-disc.
In particular the ordinary pair of the double is
\((2\mu-2\varsigma,2\nu)\) when the single native pair is
\((\mu,\nu)\).

The full normal construction includes the higher terms in the
source map. For normal dilation
\(R_s(z,n)=(z,sn)\), use
\(R_s^{-1}FR_s\) for \(s>0\), with derivative map at \(s=0\).
Its inverse is \(R_s^{-1}F^{-1}R_s\). The velocity of this
isotopy, multiplied by a cutoff supported between the protected
radii, has a flow and backward flow carrying the full collars.
The source coordinate is recovered by the inverse source map
whenever it changes; thus the equality \(q=zn_0n_1\) and all
coefficients in \eqref{iv:k102:eq:IF.22} hold throughout.
This is the normal-rescaling construction in
\cref{night:P3K.55,night:P3K.64} on these full source maps.

\paragraph{The complete circle and derivative prisms.}
\phantomsection\label{iv:k102:part:prisms}
For \((x,y)^t=P^{-1}e_2\), write
\begin{equation}\label{iv:k102:eq:IF.27}
 w=(x,y,-x-y),\qquad d=(-x-2y,-2x-y,x-y).
\end{equation}
On the native normal quaternion the physical action is
\(N\mapsto e^{-iw_i\phi/2}N e^{id_i\phi/2}\).
In the ordinary product it becomes
\[
 N\longmapsto
 (H_\varsigma e^{-iw_i\phi/2}H_\varsigma^{-1})N
 (H_{\ell_i-\varsigma}^{-1}e^{id_i\phi/2}
                                      H_{\ell_i-\varsigma}).
\]
The base point moves by \(z\mapsto e^{iw_i\phi}z\).
On the positive real radial path let \(U=U(z)\) and
\(E_i=e^{iw_i\phi/2}\). The normal-sphere orbit trace at
\(q_H=1\) is
\[
 E_i^{-1}UE_i H_\varsigma E_i^{-1}H_\varsigma^{-1}U^{-1}
 H_{\ell_i-\varsigma}^{-1}e^{id_i\phi/2}
                                      H_{\ell_i-\varsigma}.
\]
Both the base and normal Spin endpoint signs are
\((-1)^{w_i}=(-1)^{d_i}\); their product is one.
The full unit maps conjugate this action through the based
collar homotopies above.

For the direct axis \(H_riH_r^{-1}\), the inverse images of
\(-i\) have \(\chi=\pi/4\) and \(e^{2\pi ir\theta}=-1\).
Its derivatives there are \(4\chi'(s)\mathbf k\) and
\(-2\pi r\mathbf j\). In the positive outward tangent basis
\((\mathbf k,\mathbf j)\), the degree is \(-r\).
For the inverse axis the first derivative changes sign,
giving degree \(r\). Conjugation by
\(\cos(a\arctan z)+\mathbf j\sin(a\arctan z)\),
\(0\leq a\leq1\), carries the Hopf factor through a based
homotopy. Here \(\arctan:[0,\infty]\to[0,\pi/2]\) has
inverse \(\tan\), with the indicated endpoint limits.
The positive quaternion volume of the four
axis factors therefore gives the orbit and stable derivative
degrees
\begin{equation}\label{iv:k102:eq:IF.28}
 I_i=\varsigma w_i+d_i(\ell_i-\varsigma),\qquad
 J_i=\varsigma w_i-d_i(\ell_i-\varsigma).
\end{equation}
The product boundary forms vanish at the radial ends and at the
constant central-sign angle ends; the two parameter faces cancel.
The stable derivative subtracts the right degree. These are the
oriented trace maps of \cref{night:P3K.55} in the stated double
parameter, including every full unit homotopy.

Choose the generic vertex paths with all three coordinate moduli
nonzero. The coefficient maps commute with the diagonal physical
circle, so the vertex traces are parameter-independent. Cap their
endpoints by the constant \(D^2_\theta\times S^1_\phi\) maps.
For graph loops \(\gamma_i=a_i-a_0\) and bounding relative
two-chains, the circle trace has relative class
\(w_iD_i-w_0D_0\). This follows from circle--path degree
\(-w_i\) and \(\partial\Delta=-\Delta\partial\), with positive
complex meridians and \(m_j\cdot D_i=\delta_{ji}\).
The integral source and derivative prisms consequently give
\begin{equation}\label{iv:k102:eq:IF.29}
 V(w_i e_i-w_0e_0)=I_i e_i-I_0e_0,\qquad
 w_i\delta_i-w_0\delta_0=J_i-J_0,\quad i=1,2.
\end{equation}
The doubled-exterior intersection pairing makes \(V\) symmetric.
The ambient-to-native frame comparison is the
\hyperref[iv:k31:eq:relative-pair]{relative-pair calculation} of
\cref{night:P3K.31}: its source-to-normal shear contracts through
invertible triangular matrices, and gives
\(2\nu^{(2)}=\delta_i-V_{ii}\).
Together with the ordinary cylinder above this yields
\[
 V_{ii}=2\varsigma-2\mu_i-2\nu_i,\qquad
 \delta_i=2\varsigma-2\mu_i+2\nu_i.
\]
The single native pair is recovered by
\(\mu_i=\varsigma-(V_{ii}+\delta_i)/4\),
\(\nu_i=(\delta_i-V_{ii})/4\).
These quotients are in the free relative group: the double
parameter concatenates two copies of the same single connection
with their full boundary products, so its free coordinates are
twice the single coordinates.

At \(T_j\), substitution gives
\begin{equation}\label{iv:k102:eq:IF.30}
 B_j=\begin{pmatrix}-8&0\\8j&0\end{pmatrix},\qquad
 I=(16j-8,0,0),\qquad J=(8-16j,-8,8),
\end{equation}
and the complete seed is
\begin{equation}\label{iv:k102:eq:IF.31}
 V=\begin{pmatrix}
 24j(j-1)&8-16j&16j-8\\
 8-16j&0&0\\16j-8&0&0
 \end{pmatrix},\qquad
 \delta=(-24-24j(j-1),16j-16,-16j).
\end{equation}
The fixed entries follow from \eqref{iv:k102:eq:IF.20};
the remaining entries are the unique solution of the two
prisms \eqref{iv:k102:eq:IF.29}. The single native right
integers at \(C_1,C_2\) are \(4(j-1),-4j\), respectively.

\paragraph{Identical fans and the finite directed word.}
\phantomsection\label{iv:k102:part:fan-identity}
Write \(P=(v\ w)\), and denote its two triangles at \(n\) by
\(T_P^+(n),T_P^-(n)\). The identical-fan changes are column
interchange and
\begin{equation}\label{iv:k102:eq:IF.32}
 R=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\quad
 R^2,\quad -I,\quad -R,\quad -R^2.
\end{equation}
Here \(PR=(w-v,-v)\), and direct equality of unordered vertices gives
\[
 T_{PR}^+(n)=T_P^+(n-v),\qquad
 T_{PR}^-(n)=T_P^-(n-2v).
\]
Column interchange fixes each unordered triangle. Multiplication
by \(-I\) exchanges \(T^+\) and \(T^-\) after translation
by \(-v-w\). Their inverse changes are column interchange,
\(R^{-1}=R^2\), and \(-I\); \(R^3=I\).
The identity on the absolute torus gives the inverse
isomorphisms of the matched cone semigroups. A lattice
translation \((a,b)\) is the full period \(H^aB^b\), with
inverse \(B^{-b}H^{-a}\), so these identifications preserve
the source, line, height and cap square.

The placement of the primitive vector \(e_2\) in the six
ordered cones of the star gives exactly one representative
of the form \(T_j\), or
\[
 C=\begin{pmatrix}p&-r\\q&s\end{pmatrix},
 \qquad p,r>0,\quad ps+rq=1.
\]
The determinant-one condition gives \(\gcd(p,r)=1\).
For the second form use
\begin{equation}\label{iv:k102:eq:IF.33}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 C\longmapsto
 \begin{cases}CQ_0^{-1},&r\geq p,\\CQ_1^{-1},&p>r.\end{cases}
\end{equation}
The positive pair becomes \((p,r-p)\) or \((p-r,r)\).
Its sum strictly decreases until \(p=r=1\); the next step
has second column \(e_2\) and is \(T_j\).
Reversing the finite word constructs the given basis.
Every forward target has weights \((r,p,-r-p)\), all nonzero.

\paragraph{The source and Cox maps for a word step.}
\phantomsection\label{iv:k102:part:cox}
The \(Q_0\) step has characters
\((Z',\varpi')=(Z\varpi,\varpi)\), inverse
\((Z,\varpi)=(Z'/\varpi',\varpi')\), and period columns
\((H,H^{-1}B)\). The \(Q_1\) step has
\((Z',\varpi')=(Z,Z\varpi)\), inverse
\((Z,\varpi)=(Z',\varpi'/Z')\), and period columns
\((HB^{-1},B)\). Their first triples are
\((\xi_0/\xi_2,\xi_1\xi_2,\xi_2)\) and
\((\xi_0/\xi_1,\xi_1,\xi_1\xi_2)\).
On the native normal charts these are the two other-ruling maps
\begin{equation}\label{iv:k102:eq:IF.34}
 (z,n_0,n_1)\longmapsto
 (n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto(n_1/n_0,zn_0,n_0).
\end{equation}
Their inverses on the respective complement charts are
\[
 (\zeta,u,v)\longmapsto(u/v,\zeta v,v),\qquad
 (\zeta',u',v')\longmapsto(u'/v',v',\zeta'v').
\]
The two target charts have
\(\zeta'=\zeta^{-1}\), \((u',v')=\zeta(u,v)\) and
\(\zeta uv=zn_0n_1=q\). They are the quotient charts of
\((\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix})\).
The common blowup records its image line and row line;
the two projections forget one of those lines. Off the zero
matrix their inverses recover the missing line from the
matrix. On the exceptional divisor they are the two ruling
projections of \(\mathcal O(-1,-1)\).

For \(Q_1\) the normal interchange is carried by
\begin{equation}\label{iv:k102:eq:IF.35}
 S_s=\frac12\begin{pmatrix}
 1+e^{\pi is}&1-e^{\pi is}\\1-e^{\pi is}&1+e^{\pi is}
 \end{pmatrix},\qquad0\leq s\leq1.
\end{equation}
It has constant eigenspaces with eigenvalues \(1,e^{\pi is}\),
inverse \(S_s^*=S_{-s}\), and commutes with the scalar
transition \(zI\). Its real determinant is positive.

Let \((A,D)\) be any full source/line unit
multiplier on the torus. Its first-vertex action and inverse are
\[
 (\xi_0,\xi_1,\xi_2)\longmapsto
 ((A D)^{-1}\xi_0,A\xi_1,D\xi_2),
\]
and the same formula with reciprocal factors. In the second
vertex it is
\((\zeta_0,\zeta_1,\zeta_2)\mapsto
(A D\zeta_0,D^{-1}\zeta_1,
A^{-1}\zeta_2)\).
Substitution in each row of \eqref{iv:k102:eq:IF.22} proves
the full coefficient square, because every triple product is \(q\).
In the \(C_0\) Cox coordinates its lift is
\begin{equation}\label{iv:k102:eq:IF.36}
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,A a_1,(A D)^{-1}c_0,D c_1).
\end{equation}
For \(C_1\) the last three multipliers are
\(D,(A D)^{-1},A\);
for \(C_2\) they are
\((A D)^{-1},A,D\).
All preserve \(a_0a_1c_0c_1=q\), commute with the auxiliary
Cox circle, and have inverse obtained by reciprocal factors.

The native-chart unit square can be read directly from these lifts.
Writing \(a=A,d=D\) for the following three rows, it is
\[
\begin{array}{c|c|cc}
 &z'&(n'_0)&(n'_1)\\\hline
 C_0&az&(ad)^{-1}n_0&dn_1\\
 C_1&dz&(ad)^{-1}n_0&an_1\\
 C_2&(ad)^{-1}z&an_0&dn_1 .
\end{array}
\]
For a general row \((z,n_0,n_1)\mapsto(az,bn_0,cn_1)\),
the first ruling arrow gives
\((\zeta,u,v)\mapsto((b/c)\zeta,ac\,u,cv)\);
the second gives
\((\zeta',u',v')\mapsto((c/b)\zeta',ab\,u',bv')\).
The inverse coefficients are respectively
\((c/b,(ac)^{-1},c^{-1})\) and
\((b/c,(ab)^{-1},b^{-1})\), at the inverse base point.
These equalities prove the commutation of the character
change with both ruling charts, including the full unit factors.

The period coefficients transform as
\begin{equation}\label{iv:k102:eq:IF.37}
 A'_{is}=\prod_{h,k}A_{hk}^{(Q^{-1})_{ih}Q_{ks}}.
\end{equation}
The inverse uses \(Q^{-1}\) in place of \(Q\).
For \(Q_0,Q_1\) the two matrices are
\[
 \begin{pmatrix}
 A_{11}A_{21}&A_{12}A_{22}/(A_{11}A_{21})\\
 A_{21}&A_{22}/A_{21}
 \end{pmatrix},\qquad
 \begin{pmatrix}
 A_{11}/A_{12}&A_{12}\\
 A_{11}A_{21}/(A_{12}A_{22})&A_{12}A_{22}
 \end{pmatrix}.
 \]
Their inverse substitutions give every original entry.
On the normal bundle the coefficients are restricted to its
zero section. The transported Hermitian metric and the full
polar map used above give the link map and its inverse.
The normal-rescaling flow then restores all higher \(q\)-terms,
with the protected collars fixed. This proves the full source,
line and cap comparison at each step.

Apply \cref{iv:lemma:cox-hopf-action} to the unit Cox
coordinates carried by the preceding full coefficient, normal
and polar maps. The real-coordinate identification sends
\((1,i,j,ij)\) to \((1,i,\mathbf j,\mathbf k)\);
its inverse sends these four basis vectors back in order.
It preserves their quaternion multiplication, norm and orientation.
For the three native orders, write the full coefficient arrows as
\[
 \begin{aligned}
 \mathcal D_0(a_0,a_1,c_0,c_1)
   &=(a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\\
 \mathcal D_1(a_0,a_1,c_0,c_1)
   &=(a_0,Da_1,(AD)^{-1}c_0,Ac_1),\\
 \mathcal D_2(a_0,a_1,c_0,c_1)
   &=(a_0,(AD)^{-1}a_1,Ac_0,Dc_1).
 \end{aligned}
\]
Their inverses have respective coefficient tuples
\((1,A^{-1},AD,D^{-1})\),
\((1,D^{-1},AD,A^{-1})\), and
\((1,AD,A^{-1},D^{-1})\), evaluated at the same
\(q=a_0a_1c_0c_1\). Each four-factor product is one,
so both composites recover that height and every full coefficient.
Pulling back by \(\mathcal D_i^{-1}\), with the transported
Hermitian metric and polar map above, gives the stated unit link.
Thus its product maps are \(P_+\mathcal D_i^{-1}\) and
\(P_-\mathcal D_i^{-1}\), with inverses
\(\mathcal D_iP_+^{-1}\) and \(\mathcal D_iP_-^{-1}\).
The normal-rescaling flow and its backward inverse carry these
same maps through the higher-height collar already constructed.

The native and supplying quaternion coordinates are related by
\[
 (u,v,h,k,q_H)=(u_a,v_c,h,k,q_H),\qquad
 u_a=a_0+\mathbf j a_1,\quad
 v_c=c_0+\mathbf j\overline{c_1},\quad q_H=u_av_c,
\]
with inverse naming map \((u_a,v_c,h,k,q_H)=(u,v,h,k,q_H)\).
Here \(h=u_aiu_a^{-1}\) and \(k=v_c^{-1}iv_c\).
In these coordinates the two products are
\([a,c]\mapsto(h,q_H)\) and \([a,c]\mapsto(k,q_H)\).
The two Hopf charts of \eqref{iv:cox:eq:hopf-inverses} give
\(u_a=u_h,v_c=u_h^{-1}q_H\), respectively
\(v_c=u_k^{-1},u_a=q_Hu_k\); the supplier's real-coordinate
inverse then recovers \((a,c)\). The displayed \(\mathcal D_i\)
carries each inverse back to the transported link.

For four arbitrary integer weights \((A_0,A_1,C_0,C_1)\), put
\[
 a_\phi=e^{i(A_0-A_1)\phi/2},\quad
 b_\phi=e^{i(C_0-C_1)\phi/2},\quad
 \Sigma=A_0+A_1+C_0+C_1.
\]
The parameter dictionary is \((\theta,S)=(\phi,\Sigma)\),
with inverse \((\phi,\Sigma)=(\theta,S)\). The other two
supplying factors are
\(d_\phi=e^{i(A_0+A_1)\phi/2}\) and
\(e_\phi=e^{i(C_0+C_1)\phi/2}\).
The full action of \eqref{iv:k40:eq:SF.8} is
\[
 h'=a_\phi h a_\phi^{-1},\quad k'=b_\phi^{-1}kb_\phi,\quad
 q_H'=a_\phi e^{h\Sigma\phi/2}q_Hb_\phi
      =a_\phi q_He^{k\Sigma\phi/2}b_\phi.
\]
Write \(\rho_\phi\) for this diagonal action on the reference
Cox coordinates. On the transported link its full map is
\(\mathcal D_i\rho_\phi\mathcal D_i^{-1}\), with inverse
\(\mathcal D_i\rho_\phi^{-1}\mathcal D_i^{-1}\);
each coefficient is evaluated at the source of its arrow.
The two inverse rows in the displayed product coordinates are
\[
 \begin{aligned}
 h&=a_\phi^{-1}h'a_\phi,&
 q_H&=e^{-h\Sigma\phi/2}a_\phi^{-1}q_H'b_\phi^{-1},\\
 k&=b_\phi k'b_\phi^{-1},&
 q_H&=a_\phi^{-1}q_H'b_\phi^{-1}e^{-k\Sigma\phi/2}.
 \end{aligned}
\]
Each row uses its recovered sphere coordinate. The supplier gives
\((q_H')^{-1}h'q_H'=k'\) and the complete periodic seam,
including every middle factor and both paired endpoint signs.
The common boundary map and its inverse remain
\[
 \digamma(h,q_H)=(q_H^{-1}hq_H,q_H),\qquad
 \digamma^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H).
\]
They are the restrictions of the smooth orientation-preserving
map \(T\) and its inverse on \(D^3\times S^3\) in
\eqref{iv:cox:eq:exterior-map}. The four-weight actions have
domain \(S^2\times S^3\), and \(T\) gives this separate
extension of their boundary comparison.
The particular exterior and its relative conjugation are those
of the \hyperref[iv:k23:part:products]{local-product construction}
and \hyperref[iv:k23:part:conjugation]{conjugation formula}
of \cref{night:P3K.23}, with the same full source, line,
normal and cap maps retained above.

The two compact ruling charts replace a tube inside the compact
source family. Their common blowup has exceptional normal
degree \(-1\) on each ruling, so the added integral degree-two
and degree-four classes are primitive. The blowup and Gysin
maps in \cref{night:P3F.35} therefore preserve the integral
sphere cohomology. The complement has the same fundamental
group under these complex codimension-two surgeries; the
unchanged primitive period relations give the trivial group.
Thus every word step is a compact smooth oriented sphere
family, with the physical circle and the original cap maps.

\paragraph{Selected reset and complete target solution.}
\phantomsection\label{iv:k102:part:target}
For the quaternion \(q_H=x_0+ix_1+\mathbf jx_2+\mathbf kx_3\),
the fixed complex-normal reset is
\[
 \Theta(q_H)=x_0+ix_1+\mathbf jx_2-\mathbf kx_3
       =\mathbf k\overline{q_H}\,\mathbf k^{-1}.
\]
It is involutive and satisfies
\(\Theta(ab)=\Theta(b)\Theta(a)\).
The map \((y,q_H)\mapsto(\Theta y,\Theta q_H)\)
has determinants \(-1,-1\) on its base and normal factors.
It preserves their product orientation and extends over
\(D^3\times D^4\). The
\hyperref[iv:k31:part:complex-reset]{complex reset} of
\cref{night:P3K.31} therefore carries the common-link
conjugation to
\begin{equation}\label{iv:k102:eq:IF.38}
 (\mu,\nu,S)\longmapsto(\mu+2\nu,-\nu,S+\nu),\qquad
 \nu=\frac{e-c}{4},\quad c=V_{ii},\ e=\delta_i.
\end{equation}
Applying it twice gives the identity on the whole triple.
The oriented plumbing in
\hyperref[iv:k23:part:central-sign]{the central-sign calculation}
of \cref{night:P3K.23}, with the physical transfer of
\cref{night:P3K.68}, gives the positive central generator.

The ordinary double has pair
\((2\mu-2\varsigma,2\nu)\). After the native reset it has
\((2\mu+4\nu-2\varsigma,-2\nu)\).
Using the ambient-to-product equations above gives
\begin{equation}\label{iv:k102:eq:IF.39}
 V'_{22}=c,\qquad\delta'_2=2c-e,\qquad
 S'=S+\frac{e-c}{4}.
\end{equation}
For the target, compute \(w,I,J\) by
\eqref{iv:k102:eq:IF.25}--\eqref{iv:k102:eq:IF.28}.
Its nonzero weights make the complete solution
\begin{equation}\label{iv:k102:eq:IF.40}
\begin{gathered}
 C=w_2^2c-w_2I_2,\qquad E=w_2(2c-e)-J_2,\\
 V'_{rs}=\frac{I_r}{w_r}\delta_{rs}+\frac{C}{w_rw_s},
 \qquad\delta'_r=\frac{J_r+E}{w_r}.
\end{gathered}
\end{equation}
The diagonal part of \(V'\) is a particular prism solution.
A symmetric difference annihilates the plane spanned by
\(w_i e_i-w_0e_0\); its image lies in the line spanned by
\((1/w_r)_r\), so it is exactly \(C(1/w_r)(1/w_s)\).
The derivative difference has the one constant \(E\).
The two selected entries fix both constants. Conversely
substitution of \eqref{iv:k102:eq:IF.40} satisfies every
prism equation and selected entry. The constructed target
family has integral variation and derivative invariants,
so uniqueness identifies these rational expressions with
those integers. The increment is the integer native
right degree proved in \eqref{iv:k102:eq:IF.38}.
Starting from \eqref{iv:k102:eq:IF.31} and \(S=S_j\),
the finite directed word therefore computes the full
integer data at each target. Reduction modulo 28 is
performed on the final central integer.

\paragraph{The affine comparison and the exact image.}
\phantomsection\label{iv:k102:part:affine}
Let \(S_6,V_6,\delta_6\) be the integer path sum and full
ordinary data in \cref{night:P3K.71}, in its single-loop
convention. The map below is between the two explicit
prism and reset systems. Its domain is their data at the
same canonical basis and directed word.
That system has trace inputs three quarters of
\eqref{iv:k102:eq:IF.25}--\eqref{iv:k102:eq:IF.28}.
On every vertical seed, \eqref{iv:k71:eq:AF1} gives
\begin{equation}\label{iv:k102:eq:IF.41}
 V_\infty=\frac43V_6,\qquad
 \delta_\infty-\frac43\delta_6=(-8,0,0),\qquad
 S_\infty-\frac23S_6=-\frac13.
\end{equation}
The inverse on this data is
\(V_6=\frac34V_\infty\),
\(\delta_6=\frac34(\delta_\infty+(8,0,0))\), and
\(S_6=\frac32(S_\infty+1/3)\).
For a nonvertical canonical basis put
\begin{equation}\label{iv:k102:eq:IF.42}
 w=(x,y,-x-y),\qquad D=w_0w_1w_2,\qquad
 N=x^2+xy+y^2.
\end{equation}
The first forward edge is \(Q_0\) from a vertical seed,
with target weights \((1,1,-2)\). The selected reset
sends the derivative difference in
\eqref{iv:k102:eq:IF.41} to the homogeneous target
solution with constant \(-16=8D\). Subsequently the map is
\begin{equation}\label{iv:k102:eq:IF.43}
 V_\infty=\frac43V_6,\qquad
 \delta_{\infty,i}=\frac43\delta_{6,i}+\frac{8D}{w_i}.
\end{equation}
Its inverse is
\(V_6=\frac34V_\infty\) and
\(\delta_{6,i}=\frac34(\delta_{\infty,i}-8D/w_i)\).
The target selected derivative difference is the negative
of the old one, and the two character changes give
\begin{equation}\label{iv:k102:eq:IF.44}
 \frac{D'}{w'_2}=-\frac{D}{w_i},
 \qquad i=0\text{ for }Q_0,\quad i=1\text{ for }Q_1.
\end{equation}
Thus uniqueness of the entire target system proves
\eqref{iv:k102:eq:IF.43} at every step, with its inverse
obtained by reversing the same reset and character maps.

In the single-loop comparison system the central increment
is \((\delta_{6,i}-V_{6,ii})/2\); in this double-product
system it is \((\delta_{\infty,i}-V_{\infty,ii})/4\).
Their difference after multiplication of the former by
\(2/3\) is \(2D/w_i\). The weights of the two targets
are \((x+y,y,-x-2y)\) and \((x,x+y,-2x-y)\).
Consequently
\begin{equation}\label{iv:k102:eq:IF.45}
 N'-N=-\frac{2D}{w_i}.
\end{equation}
On the first step the central difference is
\(-1/3\mapsto-7/3\), while \(N\) is \(1\mapsto3\).
Induction gives
\begin{equation}\label{iv:k102:eq:IF.46}
 S_\infty(P)=\frac23\bigl(S_6(P)+1\bigr)
                 -(x^2+xy+y^2),\qquad (x,y)^t=P^{-1}e_2.
\end{equation}
The inverse affine formula is
\(S_6=\frac32(S_\infty+N)-1\).
For a vertical basis it is \eqref{iv:k102:eq:IF.20}.
The identical-fan arrows permute the three entries of
\(w\) up to a common sign, and
\(N=(w_0^2+w_1^2+w_2^2)/2\). They therefore preserve \(N\).
Using the same canonical representative in both algorithms
proves the formula for every unimodular input, including
determinant minus one.

The geometric construction makes \(S_\infty\) an integer.
Equation \eqref{iv:k102:eq:IF.46} implies
\(3\mid(S_6+1)\), so its first term is even. The pair
\((x,y)\) is primitive. Each of the three nonzero pairs
modulo two has \(x^2+xy+y^2=1\), so every return is odd.
The following directed words from \(T_0\) exhibit every
odd residue. Each letter specifies the corresponding
\(Q_0\) or \(Q_1\) map, its full coefficient square and
the integer target solution above.
\begin{center}\small\renewcommand{\arraystretch}{1.3}
\begin{longtable}{rclr}\toprule
Residue & Basis & Word & Integer path sum \\\midrule\endhead
1 & \(\left(\begin{smallmatrix}6&-7\\-5&6\end{smallmatrix}\right)\)
  & \texttt{0111110} & \(-17639\) \\
3 & \(\left(\begin{smallmatrix}3&-1\\-2&1\end{smallmatrix}\right)\)
  & \texttt{011} & \(-165\) \\
5 & \(\left(\begin{smallmatrix}9&-5\\-7&4\end{smallmatrix}\right)\)
  & \texttt{011101} & \(-21415\) \\
7 & \(\left(\begin{smallmatrix}5&-4\\-1&1\end{smallmatrix}\right)\)
  & \texttt{00001} & \(-385\) \\
9 & \(\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)\)
  & \texttt{00} & \(-19\) \\
11 & \(\left(\begin{smallmatrix}4&-1\\-3&1\end{smallmatrix}\right)\)
   & \texttt{0111} & \(-465\) \\
13 & \(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\)
   & \texttt{01} & \(-43\) \\
15 & \(\left(\begin{smallmatrix}3&-5\\-1&2\end{smallmatrix}\right)\)
   & \texttt{0010} & \(-601\) \\
17 & \(\left(\begin{smallmatrix}7&-3\\-2&1\end{smallmatrix}\right)\)
   & \texttt{00011} & \(-991\) \\
19 & \(\left(\begin{smallmatrix}1&-3\\0&1\end{smallmatrix}\right)\)
   & \texttt{000} & \(-37\) \\
21 & \(\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\)
   & \texttt{0} & \(-7\) \\
23 & \(\left(\begin{smallmatrix}1&-4\\0&1\end{smallmatrix}\right)\)
   & \texttt{0000} & \(-61\) \\
25 & \(\left(\begin{smallmatrix}7&-10\\-2&3\end{smallmatrix}\right)\)
   & \texttt{000110} & \(-6667\) \\
27 & \(\left(\begin{smallmatrix}1&-7\\0&1\end{smallmatrix}\right)\)
   & \texttt{0000000} & \(-169\) \\
\bottomrule\end{longtable}\end{center}
For each row, multiply the listed matrices to obtain the displayed
basis, start with the full seed \eqref{iv:k102:eq:IF.31} at
\(j=0\), and solve the ten linear equations
\eqref{iv:k102:eq:IF.29}, \eqref{iv:k102:eq:IF.39} for the
six symmetric entries and three derivative entries at each letter.
Rational row reduction has rank nine and gives the complete
integer target; adding \((\delta_i-V_{ii})/4\) gives the listed
integer path sum. Its reduction modulo 28 is the first column.
Thus all fourteen odd residues occur, and the parity argument
proves that this is the exact image.
\end{proof}

\subsection{Order-three returns with reduced caps}\label{iv:sec:order-three-reduced-caps-remainder}

\begin{theorem}[Order-three returns for reduced caps]\hypertarget{tag-02T9}{}\label{night:P3K.103}
\StatementRecord{night:P3K.103}{proved}{02T9}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.99}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.100}}
Take the original source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 M_6=\mathcal O((6G)-(O)),
\]
its suspension by \(-G\), and the ordered selected node of
\cref{night:P3K.99}, with \(\rho\) near \(+1/2\).
Let \(s=1/4-r\) make one complete positive loop about the
unselected order-three collision. Use the physical circle and
Jin orientation of \cref{night:P3K.68}.
For each reduced cap take
\[
 m=3l+2,\qquad l\ge0,\qquad n\in\{-1,1\},\qquad
 d\in\mathbb Z/m,
\]
its prescribed scalar root, character \(\zeta_m^d\), and full
reference annular map. Fix the original nonzero scalar in the
common strict contraction range for this cap and the quadratic
reference cap, as in \hyperref[iv:proof:K103:product]{the cap construction}.

For every selected lattice-basis fan \(T(P)\), with
\(P\in\operatorname{GL}_2(\mathbb Z)\), put
\[
 (x,y)^t=P^{-1}(0,1)^t,\qquad S=x^2+xy+y^2.
\]
The oriented return has class
\[
 [\Phi_P]=\left[-4+\frac{3(S-1)}2-
                     \frac{27(S^2-1)}8\right]
       \quad\hbox{in }\Theta_7=\mathbb Z/28.
\]
Its complete image is
\[
 \{0,3,4,5,7,10,11,12,14,17,18,19,21,24,25,26\}.
\]
For every integer \(j\), the vertical fan \(T_j\) has physical
Jin pair \((-27,-12)\), native free pair \((-3,-24)\), and exact
index \(-4\). Its ordinary arrays are
\(V=\operatorname{diag}(27,0,0)\) and \(\delta=(-21,0,0)\).
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The root source and its inverse translation.}
\label{iv:proof:K103:source}
Put \(k=2l+1\). With \(q_\infty=1/t\),
\(x_0=q_\infty^2x\), and \(y_0=q_\infty^3y\), the root map is
\begin{equation}\label{iv:k103:eq:OC.2}
\begin{gathered}
 q_\infty=z^m,\qquad x_0=z^{2k}X,\qquad y_0=z^{3k}Y,\\
 Y^2=X^3+r z^{2l+2}X^2+z^{l+2}X+z^2,\qquad G'=(0,z).
\end{gathered}
\end{equation}
The map to the original affine source is
\[
 (z,X,Y)\longmapsto
 (t,x,y)=(z^{-m},z^{-2(l+1)}X,z^{-3(l+1)}Y).
\]
For a chosen root on the punctured domain its inverse is
\((z,x_0/z^{2k},y_0/z^{3k})\); another choice differs by the
deck map below. The projective Weierstrass maps preserve \(O\)
and the marked section. The source morphism over the central
fibre is constructed by the common graph in the next step.

Set \(b_0=z^l\), \(c_0=r z^{2l}\), and choose
\[
 c=(1+b_0X+c_0X^2)^{1/2},\qquad c(0)=1.
\]
The coordinates \(U=Y-zc\), \(V=Y+zc\) satisfy \(UV=X^3\).
Conversely, \(2zc=V-U\) determines \(z\) analytically, jointly
with \(s\), since its \(z\)-derivative at the origin is two;
then \(Y=(U+V)/2\). The resolution charts are
\begin{equation}\label{iv:k103:eq:OC.3}
\begin{array}{c|ccc}
 &X&U&V\\\hline
 \text{middle}&ab&a^2b&ab^2\\
 U\text{-end}&ab&a&a^2b^3\\
 V\text{-end}&ab&a^2b^3&a.
\end{array}
\end{equation}
Writing \((\xi,\eta)\) on the \(U\)-end and
\((\nu,\omega)\) on the \(V\)-end, the two overlap maps and
their inverses are
\[
\begin{aligned}
 (a,b)&=(\eta^{-1},\xi\eta^2),&
 (\xi,\eta)&=(a^2b,a^{-1}),\\
 (a,b)&=(\nu\omega^2,\omega^{-1}),&
 (\nu,\omega)&=(ab^2,b^{-1}).
\end{aligned}
\]
Each substitution preserves the same implicit function \(z\)
and hence \(q_\infty=z^m\). These charts and the smooth group
charts give a smooth resolved root family over the \(s\)-disc.

The complete positive translation in the middle chart is
\begin{equation}\label{iv:k103:eq:OC.4}
\begin{aligned}
 K&=1+\frac{b(b-a)(b_0+c_0ab)}{2c(c+1)},\\
 \Psi&=1-\frac{ab(b_0+c_0ab)(K+1)}{2c(c+1)}
                -\frac{c_0ab^2(a-b)}{4c^2},\\
 X'&=a(a-b)\Psi,\qquad c'=(1+b_0X'+c_0X'^2)^{1/2},\\
 H&=K+\frac{b(a-b)(b_0+c_0X')}{2c(1+c')},\\
 (a',b')&=((b-a)\Psi/H,-aH).
\end{aligned}
\end{equation}
Indeed the group chord has
\[
 \kappa=(Y-z)/X=aK,\quad
 X'=\kappa^2-c_0z^2-X,\quad Y'=-z-\kappa X',
 \quad Y'+zc'=-aX'H.
\]
These identities follow by substituting
\(2zc=ab(b-a)\) and \(c^2=1+b_0ab+c_0a^2b^2\).
They prove the displayed chart formula, including every unit.
The functions \(K,\Psi,H,c,c'\) have value one at the triple
point. Their denominators are units on one sufficiently small
joint chart, uniformly for \(s\) in the chosen disc.

The involution \(\iota(a,b)=(-b,-a)\) fixes \(X,z,s\), sends
\(Y\) to \(-Y\), and has square one. With
\(\Psi_\iota=\Psi(-b,-a)\), \(H_\iota=H(-b,-a)\), the inverse is
\[
 t_{-G'}(a,b)=
 \left(-bH_\iota,\frac{(a-b)\Psi_\iota}{H_\iota}\right)
       =\iota t_{G'}\iota(a,b).
\]
The compositions are the identity on the smooth group chart,
and therefore on the whole holomorphic chart. The other central
points are in the smooth group locus; its chord maps agree on
overlaps. This gives both translations on the full resolved root.
These are the universal coordinate maps of
\eqref{iv:eq:K96:EX7}; their formulas here have unit denominators
also at the present value \(s=0\).

The deck map and its inverse are
\begin{equation}\label{iv:k103:eq:OC.5}
\begin{aligned}
 D(z,X,Y)&=(\zeta_mz,\zeta_m^{-2k}X,\zeta_m^{-3k}Y),\\
 D^{-1}(z,X,Y)&=(\zeta_m^{-1}z,\zeta_m^{2k}X,\zeta_m^{3k}Y).
\end{aligned}
\end{equation}
The identities \(l-2k=-m\), \(3k+1=2m\), and
\(3(l+1)=m+1\) show that \(c\) is invariant, \(U,V\) have
weight \(\zeta_m\), and \(a,b\) have weight \(\zeta_m^{l+1}\).
Also \(3(l+1)-m=1\), so this last character is primitive.
Every term of \(K,\Psi,H\) has weight zero. Thus both displayed
translations commute with the deck, including its base map.

Put \(J_0=b_0+2c_0ab\). The invariant vertical field is
\begin{equation}\label{iv:k103:eq:OC.6}
 W=a\left(2b-a-\frac{zJ_0}{c}\right)\partial_a+
   b\left(2a-b+\frac{zJ_0}{c}\right)\partial_b.
\end{equation}
It is holomorphic and vanishes at the triple point. Direct
differentiation gives
\[
\begin{gathered}
 W(X)=2Y,\quad W(U)=3X^2-zJ_0U/c,\quad
 W(V)=3X^2+zJ_0V/c,\\
 W(Y)=3X^2+z^2J_0,\qquad W(z)=0.
\end{gathered}
\]
For the last equality differentiate \(2zc=V-U\); its derivative
in \(z\) is a unit, and the written field has zero residual on
that equation. Its flow is consequently the Weierstrass group
translation on the smooth locus.

The identity formal group defines
\begin{equation}\label{iv:k103:eq:OC.7}
 R=2G'-[m]^{-1}((2m-1)G'),\qquad mR=G'.
\end{equation}
Here \(2m-1=3k\), so the argument lies in the small identity
formal group; the inverse branch of multiplication by \(m\)
has derivative \(1/m\). Compose \(t_{G'}\) twice with the
negative-time flow of \(W\) corresponding to this divided
section. This is \(t_R\); the reverse composition, with opposite
times and translations, is \(t_{-R}\). Multiplication by \(m\)
gives \(mR=2mG'-(2m-1)G'=G'\). Uniqueness of the formal inverse
makes this section deck equivariant. At \(s=0\) the tangent at
\(G\) gives \(2G=-G\), so \(3G=O\); hence \(R=2G'\) there.

\item \emph{The coincident sections and their full Cartier map.}
\label{iv:proof:K103:cartier}
Let \(\tau_0=-x_0/y_0\), \(\tau'=-X/Y\). Their coordinate
map is \(\tau'=z^k\tau_0\), with inverse
\(\tau_0=\tau'/z^k\) on \(z\ne0\). The group law gives
\begin{equation}\label{iv:k103:eq:OC.8}
 \tau_0(3G)=-\frac{2s(2+s q_\infty)}
                 {8+6s q_\infty+(s^2-s^3)q_\infty^2}.
\end{equation}
Its denominator is a joint unit. Doubling this section defines
\begin{equation}\label{iv:k103:eq:OC.9}
 \tau'(6G')=z^kL(s,z^m),\quad L(s,q_\infty)=s\Upsilon(s,q_\infty),
 \quad L(s,0)=-s,\quad\Upsilon(0,0)=-1.
\end{equation}
The complete rational definition is
\begin{equation}\label{iv:k103:eq:OC.9a}
\begin{aligned}
 x_3&=2t(2t+s)/s^2,\\
 y_3&=t(8t^2+6st+s^2-s^3)/s^3,\\
 a_6&=(3x_3^2+2rx_3+t)/(2y_3),\\
 x_6&=a_6^2-r-2x_3,\qquad y_6=-y_3+a_6(x_3-x_6),\\
 L(s,q_\infty)&=-x_6/(q_\infty y_6),\qquad
 t=q_\infty^{-1},\quad r=1/4-s.
\end{aligned}
\end{equation}
The first two coordinates come from \(2G+G\), and the next
three from the tangent at \(3G\). Cancelling these rational
expressions gives the following full unit:
\[
 \Upsilon=
 \frac{2(s^3q_\infty^2-2s q_\infty-4)
       ((s^3-s^2)q_\infty^2-6s q_\infty-8)
       \varpi(s,q_\infty)}{(s q_\infty+2)\varphi(s,q_\infty)},
\]
where
\[
\begin{aligned}
 \varpi(s,q_\infty)={}&s^6q_\infty^4
       -2(s^4+s^3)q_\infty^3-4(s^3+3s^2)q_\infty^2
       -24s q_\infty-16,\\
 \varphi(s,q_\infty)={}&(3s^{12}-s^{11})q_\infty^8-22s^{10}q_\infty^7\\
 &+(-40s^9+40s^8+4s^7+4s^6)q_\infty^6\\
 &+(160s^7-8s^6+48s^5)q_\infty^5\\
 &+(160s^6-144s^5+256s^4)q_\infty^4\\
 &+(-352s^4+768s^3)q_\infty^3
       +(-256s^3+1344s^2)q_\infty^2\\
 &+1280s q_\infty+512.
\end{aligned}
\]
The numerator and denominator at the origin are \(-1024\) and
\(1024\), respectively. Thus \(\Upsilon\) and its reciprocal
are analytic on a sufficiently small bidisc, and
\(\Upsilon(0,q_\infty)=-1\). The displayed formulas specify all
coefficients of the section through the coincidence.

Take the normalized closure of the generic source/root graph,
with projection \(\beta\) to the resolved root and \(\pi\) to
the minimal regular source. Near these two marked sections its
ideal is \((\tau',z^k)\), with charts
\[
 \tau'=z^ku,\qquad \tau'v=z^k,\qquad uv=1.
\]
The inverse chart coordinates on their domains are
\(u=\tau'/z^k\) and \(v=z^k/\tau'\). The regular rays, in
angular order, are
\[
 (1,0),(k,1),(k-1,1),\ldots,(1,1),(0,1).
\]
For \(k=1\) the intermediate range is empty. Consecutive
determinants are one. For adjacent rays
\(v=(v_1,v_2)\), \(w=(w_1,w_2)\), the chart map and its
inverse on the common torus are
\[
\begin{aligned}
 \tau'&=a_c^{v_1}b_c^{w_1},&z&=a_c^{v_2}b_c^{w_2},\\
 a_c&=(\tau')^{w_2}z^{-w_1},&b_c&=(\tau')^{-v_2}z^{v_1}.
\end{aligned}
\]
Both compositions use \(v_1w_2-v_2w_1=1\); these morphisms
resolve the remaining chart while keeping the two section equations.

The root sections have equations \(\tau'\) and
\(\tau'-z^ks\Upsilon\). Their Cartier generator is
\begin{equation}\label{iv:k103:eq:OC.10}
 \frac{\tau'}{\tau'-z^ks\Upsilon(s,z^m)}
       =\frac{u}{u-s\Upsilon(s,q_\infty)}
       =\frac1{1-vs\Upsilon(s,z^m)}.
\end{equation}
The last two formulas agree on \(uv=1\); their reciprocal
formulas give the inverse meromorphic-frame arrows. On the
original source the generator is \(\tau_0/(\tau_0-L)\).
Substitution \(\tau'=z^k\tau_0\) identifies its pullback with
the first generator in \eqref{iv:k103:eq:OC.10}.

Along ray \((j,1)\), \(j\le k\), both section equations have
order \(j\). At \(j=k\) their strict equations are \(u=0\)
and \(u=s\Upsilon\). These remain two total-family Cartier
generators at \(u=s=0\). Their extra intersection at \(s=0\)
has codimension two, while the exceptional factors have equal
orders. Consequently the line isomorphism is
\begin{equation}\label{iv:k103:eq:OC.11}
 \beta^*N_6\xrightarrow{\ \sim\ }\pi^*M_6,
 \qquad N_6=\mathcal O((6G')-(O)).
\end{equation}
Explicitly, it sends the pulled-back generator
\(\tau'/(\tau'-z^kL)\) to
\(\tau_0/(\tau_0-L)\); the inverse sends the second named
generator to the first. Their rational coefficients on the
graph are equal by \eqref{iv:k103:eq:OC.10}. Thus the map has
coefficient one in these matched regular line frames, including
their common section intersection.

For the remaining root quotient charts the deck weights are
\((l+1,l+1)\), \((1,-l-1)\), and \((k,1)\) at the middle,
outer and \(O\)-charts, respectively, modulo \(m\).
For weights \((a_0,b_0)\) use
\[
 N'=\mathbb Z^2+\mathbb Z(a_0,b_0)/m,
 \qquad a_0i+b_0j=0\pmod m
\]
for its lattice and invariant monomials \(\chi^{(i,j)}\).
Those monomials give the quotient map. To refine a primitive
cone \((v,w)\), choose \(e\) with \((v,e)\) a lattice basis
and write \(w=av+de\), \(0\le a<d=\det(v,w)\). For \(d>1\),
primitivity gives \(1\le a<d\). Inserting \(v+e\) produces
determinants \(1\) and \(d-a<d\). Repetition terminates, and
the dual monomial chart maps and inverse basis matrices give
all arrows on the common torus.

Away from the exceptional centres, the inverse source/quotient
map is the deck class of
\((z,x_0/z^{2k},y_0/z^{3k})\). Changing \(z\) changes its
representative by \(D\). The minimal-model morphisms in
\hyperref[iv:proof:K96:graphs]{the quotient-graph construction}
contract the indicated vertical curves to the original minimal
regular source. Every other centre is disjoint from the two
marked sections and has their canonical trivial frames, with
coefficient one in both directions. This extends
\eqref{iv:k103:eq:OC.11} over all charts. The translations
and their inverses commute with the deck and carry the generic
graph to itself. Closure and normalization give inverse graph
maps; pulling the two section equations back gives the same
coefficient square on every common refinement. The argument
applies jointly at \(s=0\), by the unit formulas just proved.

\item \emph{The full selected Miller coefficient.}
\label{iv:proof:K103:miller}
On the original source put \(T=t_{-G}\) and
\[
\begin{aligned}
 U&=y-t-x/2,& V&=y+t+x/2,\\
 f_2&=U/(x-s),& f_3&=\frac{s xU}{sV-(s+2t)x},\\
 f_{2,3G}&=\frac{y-y_3-a_6(x-x_3)}{x-x_6},&
 f_6&=f_3^2 f_{2,3G}.
\end{aligned}
\]
The points and tangent in this formula are those of
\eqref{iv:k103:eq:OC.9a}. Their inverse Cartier maps use the
reciprocal functions. In particular \(r_6=f_6^{-1}\) maps
\(M_6\) to \(M_1^{\otimes6}\), with its entire vertical divisor.
The transported suspension and its inverse are
\[
\begin{aligned}
 B_6(p)&=f_2(p)^6\frac{f_6(Tp)}{f_6(p)},\\
 (p,v)&\longmapsto(Tp,B_6(p)v),\\
 (p,v)&\longmapsto(T^{-1}p,B_6(T^{-1}p)^{-1}v).
\end{aligned}
\]
This is the coefficient of \eqref{iv:eq:K99:E68-1} with both
endpoint line maps. The selected source section is
\[
 B_{\rm sel}=\frac{t-t_{\rm selected}(s)}{t^3}B_6.
\]
Its reciprocal at \(T^{-1}p\) gives its inverse on the infinity
cap, where this height factor is a unit after the written scaling.

A root chord and a vertical line have affine weights
\(-3(l+1)\) and \(-2(l+1)\). Thus \(f_2,f_3,f_6\) have weights
\(-(l+1),-2(l+1),-5(l+1)\); the last base factor cancels
between \(Tp\) and \(p\). Since \(2m-6(l+1)=-2\), we obtain
\begin{equation}\label{iv:k103:eq:OC.12}
 B'_{\rm sel}=h z^{-2}B'_6,\qquad
 h=1-t_{\rm selected}(s)z^m,
 \quad B'_6=f'_2(p)^6\frac{f'_6(T'p)}{f'_6(p)}.
\end{equation}
Here every prime denotes substitution of
\eqref{iv:k103:eq:OC.2} into the whole factor; \(T'=t_{-G'}\).
The selected node is near \(1/54\), so \(h\) and \(h^{-1}\)
are analytic on the small cap.

For \(s\ne0\), the complete coefficient calculation in
\eqref{iv:k96:eq:EX.13} applies to these rational functions for
every \(l\ge0\). Its full root formulas on this disc are
\[
\begin{aligned}
 f'_2&=\frac{Y-z-z^{l+1}X/2}{X-sz^{2l+2}},\\
 f'_3&=\frac{sz^kX(Y-z-z^{l+1}X/2)}
              {sz^k(Y+z+z^{l+1}X/2)-(sz^m+2)X}.
\end{aligned}
\]
At a generic identity-component point \(X=w_0^2\),
\(Y=w_0^3+O(z^2)\), the opposite chord has
\(X(T'p)=2z/w_0+o(z)\), \(Y(T'p)=-z+o(z)\). Substitution gives
\[
 f'_2(p)\to w_0,\quad
 f'_3(p)/z^k\to-s w_0^3/2,\quad
 f'_3(T'p)/z^{2l+2}\to s.
\]
For the tangent-over-vertical factor at \(3G'\), the full
\(3G\) and doubling formulas give
\(z^k f'_{2,3G'}\to-4/s\) at both points. Hence
\[
 f'_6(p)\sim-sz^kw_0^6,\quad
 f'_6(T'p)\sim-4s z^{4l+4-k},\quad
 B'_6/z^2\to4,
\]
using \(4l+4-2k=2\). The Hom multidegrees and
\eqref{iv:k103:eq:OC.11} give order two on every reduced
central component. This calculation uses only \(s\ne0\) and
the stated root powers; it therefore applies on the punctured
disc about the present collision.

At \(s=0\), the full original source calculation
\eqref{iv:eq:K99:E68-2} gives \(B_6=4t^2\). Since
\(B_6=z^{-6(l+1)}B'_6\) and \(2m=6l+4\), it gives
\begin{equation}\label{iv:k103:eq:OC.13}
 B'_6=4z^2,\qquad B'_{\rm sel}=4h\qquad(s=0).
\end{equation}
The horizontal factors are the exact Cartier Hom divisors
of \eqref{iv:k103:eq:OC.11}. At every height-one prime the
Hom map and its inverse therefore have order zero: on central
components by the preceding calculation, on horizontal divisors
by the module map, and on \(s=0\) by
\eqref{iv:k103:eq:OC.13}. The local smooth rings are normal
and are the intersections of their height-one valuation rings.
Both rational maps extend, and their product is one. This proves
the joint line isomorphism through \(s=z=0\) with the full
coefficient \eqref{iv:k103:eq:OC.12}.

\item \emph{The chord lift, its norm root, and every character.}
\label{iv:proof:K103:norm}
Write \(Q=6G'\) for the marked point in this step and put
\(\tau=\tau'(Q)=z^ks\Upsilon(s,z^m)\). Its formal-group
coordinates have the form
\[
 X_Q=\Omega/\tau^2,\qquad Y_Q=-\Omega/\tau^3,
 \qquad\Omega(0,z,s)=1.
\]
The complete chord with \(R\), based at \(R\), satisfies
\begin{equation}\label{iv:k103:eq:OC.14}
 \tau\ell_{Q,R}(X,Y)=\tau(Y-Y_R)+
       \frac{\Omega+\tau^3Y_R}{\Omega-\tau^2X_R}(X-X_R).
\end{equation}
This follows by inserting \(X_Q,Y_Q\) into the chord slope.
Its denominator is a joint unit near the root central section.
Define the coefficient and the line map by
\begin{equation}\label{iv:k103:eq:OC.15}
 C(p)=\frac{\tau\ell_{Q,R}(p)}{X(p)-X(Q+R)},\qquad
 F(p,v)=(p-R,C(p)v).
\end{equation}
The inverse is
\[
 F^{-1}(p,v)=(p+R,C(p+R)^{-1}v).
\]
Its divisor is \((Q)+(R)-(Q+R)-(O)\), namely
\(((Q)-(O))-t_{-R}^*((Q)-(O))\). This proves the stated bundle
direction. At \(\tau=0\), the numerator in
\eqref{iv:k103:eq:OC.14} is \(X-X_R\), and \(Q+R=R\).
The two Cartier generators are consequently carried to each
other with coefficient one, including their common zero.

At a generic point of the identity root component the same
formula has central coefficient one. Both \(N_6\) and its
translate have degree zero on each central component. The
residual vertical divisor is therefore in the kernel of the
central intersection matrix, generated by the whole-fibre
multiplicity vector. The identity-component value fixes that
multiple at zero. The central line is trivial on the connected
reduced fibre, so its coefficient is one on the whole fibre.
The horizontal divisor has been matched, and the displayed
pole cancellation gives order zero on \(s=0\). Normality
extends \(F\) and the written inverse through the full bidisc.

The chord-over-vertical coefficient has deck weight
\(\zeta_m^{-k}\), while \(\tau\) has weight \(\zeta_m^k\).
Their product is invariant on the rational chart and hence
on the extending line. Thus \(DFD^{-1}=F\) as a map covering
the displayed deck action. Its finite commutator is
\[
 \chi=\zeta_m^k\zeta_m^{-k}=1,\qquad
 \chi^{nm(m-1)/2}=1.
\]
This includes even root orders and both norm signs.

The maps \(B'_{\rm sel}\) and \(F^m\) cover the same
translation by \(-G'\). Their ratio is an invertible function
on a compact connected source fibre, hence a base unit. Its
entire coefficient is
\[
 \sigma(z,s)=
 \frac{B'_{\rm sel}(p)}{\displaystyle\prod_{j=0}^{m-1}C(p-jR)}.
\]
Both endpoints use the Cartier maps already specified. The
quotient is independent of \(p\), has value four at \(z=0\),
and is deck invariant. Fix its analytic \(m\)th root by the
whole reference lift. The quotient of its deck transform by
itself is a constant \(m\)th root of unity and equals one at
\(z=0\), so this root is deck invariant as well.
Multiplication by that root and its reciprocal gives
\begin{equation}\label{iv:k103:eq:OC.16}
\begin{gathered}
 \widetilde F=\sigma^{1/m}F,\qquad
 A_0=\zeta_m^d\widetilde F^{\,n}D,\\
 \widetilde F^m=B'_{\rm sel},\qquad
 A_0^m=(B'_{\rm sel})^n,\qquad[A_0,B'_{\rm sel}]=1.
\end{gathered}
\end{equation}
Every factor commutes; \(D^m=1\) and
\((\zeta_m^d)^m=1\). Their inverses are
\[
 \widetilde F^{-1}=F^{-1}\sigma^{-1/m},\qquad
 A_0^{-1}=D^{-1}\widetilde F^{-n}\zeta_m^{-d},\qquad
 (B'_{\rm sel})^{-1}=\widetilde F^{-m}.
\]
For the prescribed fixed root \(R_\lambda^m=\lambda\ne0\), put
\[
 B_\lambda=\lambda B'_{\rm sel},\qquad
 A_\lambda=R_\lambda^n A_0.
\]
Their inverse scalars are \(\lambda^{-1}\), \(R_\lambda^{-n}\),
and \(A_\lambda^m=B_\lambda^n\).

\item \emph{The annular map with its full reference.}
\label{iv:proof:K103:annulus}
Fix an ordinary annulus in \(q_\infty\), uniformly smooth over
the small \(s\)-disc. On a chosen root sheet the ordinary-to-root
map \(I_z\) sends
\[
 (q_\infty,x_0,y_0)\longmapsto(z,x_0/z^{2k},y_0/z^{3k}).
\]
Its inverse is \((z^m,z^{2k}X,z^{3k}Y)\). On the line it is
the inverse of the equal-generator arrow in
\eqref{iv:k103:eq:OC.11}: it sends
\(\tau_0/(\tau_0-L)\) to
\(\tau'/(\tau'-z^kL)\). In arbitrary local frames its
coefficient is the quotient of these full pulled-back generators;
the reverse quotient is its inverse. In the matched frames
the coefficient is one by \eqref{iv:k103:eq:OC.10}.
Consequently
\[
 I_{\zeta_mz}=DI_z,\qquad
 I_zB_{\lambda,\mathrm{ordinary}}I_z^{-1}=B_\lambda.
\]

Use the Lie cover of this rigidified degree-zero line on each
smooth elliptic fibre. For periods \(\omega_1,\omega_2\) of
the invariant differential, the map
\(\zeta=\zeta_{\rm raw}/\omega_1\) has inverse
\(\zeta_{\rm raw}=\omega_1\zeta\), and
\(\tau_{\rm ell}=\omega_2/\omega_1\). If \(a_Q\) is the Abel
coordinate of \(Q\), its flat-frame arrow is
\[
 (\zeta,v)\longmapsto
 \left(\zeta,c_*\frac{\vartheta(\zeta-a_Q;\tau_{\rm ell})}
                         {\vartheta(\zeta;\tau_{\rm ell})}v\right).
\]
The inverse uses the reciprocal full coefficient. The factor
\(c_*\) is its value ratio to the prescribed rigidification,
including the point, graph, chord and Miller arrows. In the
additive line coordinate \(V=\exp(2\pi i\ell)\), the periods are
\[
 (1,0),\qquad(\tau_{\rm ell},a_Q),\qquad(0,1).
\]
A translation lift becomes a translation in this cover: its
coefficient after the theta conjugation is an invertible
holomorphic function on the compact elliptic fibre and is
constant. Thus these full lifts commute. Pulling back the
rigidification by \(I_z\) gives the linear deck map \(D_*\).
This is the same full Lie-frame morphism used in
\hyperref[iv:proof:K96:annulus]{the reference-relative annular construction}.

On the angular sectors of the prescribed reference define
\[
 \eta_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\qquad
 z_\alpha=e^{2\pi i\eta_\alpha/m},\qquad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac dm,\qquad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F.
\]
The inverse sector coordinate is
\(q_\infty=\exp(2\pi i\eta_\alpha)\) on that branch.
The source parameter remains \(s\). The logarithm \(f_\alpha\)
has source component the negative Abel integral of \(R\) and
scalar component containing \(\tau\ell_{Q,R}/(X-X(Q+R))\),
\(\sigma^{1/m}\), and both endpoint Cartier maps.
The sector arrow is
\begin{equation}\label{iv:k103:eq:OC.17}
 \Phi_\alpha=\operatorname{Exp}
 \bigl(n\eta_\alpha f_\alpha+
       \eta_\alpha c_\lambda\delta+\gamma_\alpha\bigr)I_{z_\alpha}.
\end{equation}
Its scalar includes
\(R_\lambda^{n\eta_\alpha}\exp(2\pi i d\eta_\alpha/m)\).

All overlap integers and lattice columns are those of the
entire reference. With \(\eta_\beta=\eta_\alpha+j_0\), the
equations to solve are
\begin{equation}\label{iv:k103:eq:OC.18}
\begin{aligned}
 f_\beta&=D_*^{j_0}f_\alpha+\Pi_{\alpha\beta},\\
 \gamma_\beta-D_*^{j_0}\gamma_\alpha
   &=-n\eta_\alpha\Pi_{\alpha\beta}
     +j_{\alpha\beta}\operatorname{Log}_\beta B_\lambda
     +\Lambda_{\alpha\beta}.
\end{aligned}
\end{equation}
The integral coefficients in \(\Pi,\Lambda\) and the suspension
integers \(j_{\alpha\beta}\) are fixed; their period functions
vary holomorphically in \(s\).

Express these vectors in the ordinary Lie bundle through \(I_z\).
Its scalar vector \(\delta\) is fixed. For other local frame
vectors with \(e_\beta-e_\alpha=g_{\alpha\beta}\delta\), solve
\(g_\beta-g_\alpha=g_{\alpha\beta}\) by the Cauchy operator
below. Then \(e=e_\alpha-g_\alpha\delta\) is global, and
\[
 u e_\alpha+v\delta\longmapsto
     u e+(v+u g_\alpha)\delta
\]
has inverse subtracting \(u g_\alpha\). This carries every
period column to the same global frame.

Extend the prescribed \(\gamma_\alpha^*\) to
\(\gamma_\alpha^0\) in that frame and let
\(E_{\alpha\beta}\) be the residual in
\eqref{iv:k103:eq:OC.18}. It is zero at the reference parameter.
For the fixed sector partition and a fixed larger cutoff put
\[
 \kappa_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},
 \qquad\omega=\bar\partial\kappa_\alpha,
\]
and on the smaller annulus set
\[
 \gamma_\alpha=\gamma_\alpha^0+\kappa_\alpha
   -\frac1\pi\int\frac{\omega(w,s)}{q_\infty-w}\,dA(w).
\]
Here \(\omega\) is extended using the fixed larger cutoff;
the common form on the smaller annulus is unchanged. The
Cauchy integral has \(\bar\partial\) equal to \(\omega\), so
these holomorphic cochains solve the displayed overlap equation.
The residual, partition and contour are fixed at the reference,
where the integral and residual vanish. Analytic dependence on
\(s\) follows by differentiation under this fixed compactly
supported integral. Finite averaging acts on vector cochains;
the prescribed integer columns and finite character are fixed.

Substitution into \eqref{iv:k103:eq:OC.17} leaves, on an
overlap, the integral period \(n j_0\Pi_{\alpha\beta}\)
and the stated suspension column. Exponentiating gives
\begin{equation}\label{iv:k103:eq:OC.19}
 \Phi_\beta=A_\lambda^{j_0}
          B_\lambda^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad
 \Phi_\alpha B_{\lambda,\mathrm{ordinary}}=B_\lambda\Phi_\alpha.
\end{equation}
The exact inverse composition is
\[
 \Phi_\alpha^{-1}=I_{z_\alpha}^{-1}
   \operatorname{Exp}\bigl(-n\eta_\alpha f_\alpha
              -\eta_\alpha c_\lambda\delta-\gamma_\alpha\bigr).
\]
The negative displacement acts in the root Lie cover first.
Equivalently it is the ordinary displacement
\[
 \operatorname{Exp}\!\left(
 -I_{z_\alpha,*}^{-1}
   (n\eta_\alpha f_\alpha+
          \eta_\alpha c_\lambda\delta+\gamma_\alpha)\right)
 I_{z_\alpha}^{-1}.
\]
Both compositions with \eqref{iv:k103:eq:OC.17} are the
identity, in the Lie cover and in its period and suspension
quotients. These full coefficient maps also specify their
line and tangent derivatives on each annular collar.

\item \emph{The primitive cap and its relative product.}
\label{iv:proof:K103:product}
For either sign put \(J=A_\lambda^n\). Its complete expression
and inverse are
\[
 J=R_\lambda\zeta_m^{nd}\widetilde F D^n,\qquad
 J^{-1}=D^{-n}\widetilde F^{-1}\zeta_m^{-nd}R_\lambda^{-1}.
\]
They satisfy \(J^m=B_\lambda\), \(J^n=A_\lambda\).
On the full period lattice the isomorphism and inverse are
\[
 \mathbb Z^2/\langle(m,-n)\rangle\longrightarrow\mathbb Z,
 \quad[(i,j)]\longmapsto ni+mj,
 \qquad h\longmapsto[(nh,0)].
\]
Indeed their difference on \((i,j)\) is
\((i,j)-(n(ni+mj),0)=(-nj)(m,-n)\). Thus this cyclic
generator carries the whole cap period, with its scalar and
character, for both norm signs.

On the chosen compact source cut fix \(0<\upsilon<1\) with
\(\|B_\lambda v\|\le\upsilon^m\|v\|\), for both this cap
and the quadratic reference cap. Such a bound is precisely
the common strict contraction range in the statement: the
unscaled line coefficients and their source charts are bounded
on the compact cut, and the scalar is fixed within that range.
Use the weighted Hermitian norm
\[
 \|v\|'^2=\sum_{j=0}^{m-1}\upsilon^{-2j}\|J^jv\|^2.
\]
Its exact transformation is
\[
 \|Jv\|'^2=\upsilon^2\left(\|v\|'^2-\|v\|^2
          +\upsilon^{-2m}\|B_\lambda v\|^2\right)
       \le\upsilon^2\|v\|'^2.
\]
The map from this norm to the original Hermitian norm is
\[
 (p,v)\longmapsto
 \left(p,\frac{\|v\|'}{\|v\|}v\right),\qquad
 (p,w)\longmapsto
 \left(p,\frac{\|w\|}{\|w\|'}w\right)
\]
in the reverse direction. The ratios are positive and
homogeneous of degree zero, so the maps are inverse and
physical-circle equivariant. Their radial restrictions carry
the two norm shells with their complex normal orientation.

The compact shell and the finite source/root charts prove
properness of the cyclic quotient. A nonzero power of \(J\)
contracts in one direction and expands in the other; hence it
has no fixed nonzero vector and cannot equal a unit-modulus
physical scalar there. The quotient and its physical circle
are therefore free. The written charts preserve \(s\) and its
nonzero derivative. Together with the extending graph, norm
and annular maps, they give a proper smooth cap family with
boundary over the full \(s\)-disc.

Prescribe a product of the ordinary annulus over that disc.
The derivative of \eqref{iv:k103:eq:OC.17} carries its
horizontal vectors to the cap collar. A relative partition of
unity extends these vectors over the compact cap; averaging
over the physical circle preserves the prescribed collar and
equivariance. Integrating along radial paths in the disc gives
a product map. Its inverse is integration along the reversed
paths. These derivative and line maps preserve the exact
ordinary boundary product. The functions and cochains extend
single-valuedly across the full disc, so the parameter closing
of this product is the identity. On angular overlaps in
\(q_\infty\), the complete root and suspension word remains
\eqref{iv:k103:eq:OC.19}.

\item \emph{The sphere fibres and the fixed markings.}
\label{iv:proof:K103:spheres}
We specify the transport to the sphere family of
\cref{night:P3K.96}. On the punctured source disc the common
ordinary exterior, the selected fan charts and the cap just
constructed form a proper smooth family. A horizontal
distribution transported by their full overlap derivatives,
averaged over the physical circle, gives transport along
any fixed path there; the reverse path gives its inverse.
Use such a path from the prescribed reference point to the
positive real \(s\)-point with \(\rho_*\in(1/2,1)\).
All line, root, character and annular columns travel by those
maps. Join \(-1\) to this \(\rho_*\) by
\[
 \rho(u)=-1+(\rho_*+1)u+i\epsilon u(1-u),\qquad
 0\le u\le1,\quad\epsilon>0,
\]
and put
\[
 r(u)=\frac{1-\rho(u)^2}{3},\qquad
 t_c(u)=\frac{1-3\rho(u)^2+2\rho(u)^3}{27}.
\]
The two finite discriminant roots are
\[
 t_\pm=\frac{1-3\rho^2\pm2\rho^3}{27},\qquad
 t_+=\frac{(\rho-1)^2(2\rho+1)}{27},\quad
 t_-=\frac{(\rho+1)^2(1-2\rho)}{27}.
\]
Their difference is \(4\rho^3/27\).
The interior of the path lies in the upper half-plane and
avoids the real collision values \(0,\pm1/2,\pm1\).
Near \(u=0\) the family is
the full \(r=0,\rho=-1\) family of \cref{night:P3K.96}.
Along the remaining compact arc the finite selected zero is
simple and distinct from the other finite singular fibres.
The ordinary resolved source charts, with \(s\ne0\), are the
two inverse \(A_1\) charts in
\hyperref[iv:proof:K96:ordinary]{the ordinary-source construction};
their coefficient \(\sqrt{x-s}\) is transported along the arc.
At infinity use \eqref{iv:k103:eq:OC.2}--\eqref{iv:k103:eq:OC.7},
the common graph, and the full selected coefficient. These
formulas extend in neighbourhoods of the compact arc. A
finite chain of such neighbourhoods carries all section,
scalar-root, character, line and annular-reference maps.

Here is an explicit scalar path within this transport. Define
\(M\) as one plus the maximum of the operator norms of the
unscaled complete suspension on the two compact source cuts
along that arc. Continuity and compactness give \(M\ge1\).
Set
\[
 \mu=\min\{1/2,\,2^{-m-2}/(|\lambda|M)\}.
\]
At the reference fibre first use the positive scalar path
\(\lambda_v=((1-v)+v\mu)\lambda\), \(0\le v\le1\),
and the root
\(R_v=((1-v)+v\mu)^{1/m}R_\lambda\).
The character and reference period columns are fixed. The
suspension remains strictly contracting along this path.
Along the source arc use the constant scalar \(\mu\lambda\)
and the transported root \(\mu^{1/m}R_\lambda\). The bound
\(|\mu\lambda|M\le2^{-m-2}\) gives a uniform strict norm
bound. The same shell construction proves properness, and
horizontal flows with the prescribed collars give oriented
diffeomorphisms. Reverse flows, followed by the reversed
positive scalar path, are their inverses. The resulting
diffeomorphism returns to the exact scalar in the statement.

At \(u=0\), the reduced entry of
\hyperref[iv:proof:K96:family]{the sphere construction} in
\cref{night:P3K.96} has \((m_6,m_2)=(m,1)\) and
\((n_6,n_2)=(n,0)\). Its free degree-two map is
\[
 (r_6,s_6,r_2,s_2)\longmapsto
 (-s_6-s_2,\ 3s_6+2s_2,\ -r_6-\kappa_6s_6,\ -r_2-\kappa_2s_2).
\]
The inverse on \((g_1,g_2,C_6,C_2)\) is
\[
 s_6=g_2+2g_1,\quad s_2=-g_2-3g_1,\quad
 r_6=-C_6-\kappa_6s_6,\quad r_2=-C_2-\kappa_2s_2.
\]
In degrees one and three the free map and inverse are
\[
\begin{aligned}
 (\alpha_6,\gamma_6,\alpha_2,\gamma_2)&\longmapsto
 (\alpha_6-\alpha_2,\gamma_6+\gamma_2,
                 n\alpha_6-m\gamma_6,-\gamma_2),\\
 \gamma_2&=-h_2,\qquad\gamma_6=b_0+h_2,\\
 \alpha_6&=n(h_6+m(b_0+h_2)),\qquad\alpha_2=\alpha_6-a_0,
\end{aligned}
\]
where the target coordinates are \((a_0,b_0,h_6,h_2)\).
The finite boundary elliptic group maps isomorphically onto
the cap torsion before this elimination. The degree-four map
is \((1,-1)\), and the residual fundamental group has
\(h_6^m=h_2\), \(h_6^n=1\). These are the integral maps used
by the cited theorem to give the standard oriented \(S^6\).
Its complete common-blowup construction proves the same for
each prescribed lattice-basis fan. Transport the chosen fan
along the arc by its character maps and their inverse matrices;
the marking at \(u=0\) is again one of these fans. Hence the
flow above, composed with the reversed path to the prescribed
reference point, identifies that fibre with the oriented
sphere. The inverse follows the same paths in reverse order.
Both maps carry its original line and physical-circle marking.

\item \emph{Equality of the integral physical pairs.}
\label{iv:proof:K103:comparison}
Compare this fixed-scalar boundary family with the quadratic
norm-one family of \cref{night:P3K.99}, using the same original
ordinary source, point line, selected fan and positive
parameter circle. Cut at the same original infinity annulus.
The exterior map is the identity on the original base point
and the vector in \(M_6\). In root charts this identity is
conjugated by the two maps \(I_z\) and their written inverses;
its line coefficient is the full ratio of their matching
Cartier generators. Thus both exterior identifications have
the exact ordinary line and tangent boundary maps.

Each cap is the relative product from the preceding step
with that same ordinary boundary product. Its physical
circle quotient is a five-dimensional body, and its parameter
family is the product of that body with the parameter circle.
Choose line and tangent connections pulled back from the
body, with the prescribed common collar connection. If
\(x=F_\nabla/(2\pi i)\) represents the physical Euler line,
the six-forms \(x^3\) and \(p_1x\) vanish on each cap product:
their factors are pulled back from the five-dimensional body.
On the common six-dimensional mapping-torus exterior use
identical connections. The derivative and line maps in
\eqref{iv:k103:eq:OC.17}--\eqref{iv:k103:eq:OC.19} make the
two collar restrictions equal. Their transgression integrals
are therefore equal as well. Adding the pieces proves equality
of the separate integer cubic and Pontryagin-linear numbers.

The selected fixed tube and the Hopf cap of
\cref{night:P3K.68} are disjoint from this infinity replacement.
Their two Cox expressions are
\[
 q_H=(1+jZ)(c_0+j\overline{c_1})
       =(Z^{-1}+j)(c'_0+j\overline{c'_1}),\qquad c'_i=Zc_i.
\]
The inverse is \(c_i=Z^{-1}c'_i\). The physical weights
\((-1,1,0)\) on \((c_0,c_1,Z)\) give \(q_H\mapsto q_He^{-i\theta}\),
and its metric is
\[
 |q_H|^2=(1+|Z|^2)(|c_0|^2+|c_1|^2).
\]
Multiplication of \((c_0,c_1)\) by \(\sqrt{1+|Z|^2}\), with
the reciprocal inverse, gives the same oriented normal product
in both cap families. The source, point-line and Hermitian-ball
maps are exactly those in \eqref{iv:k100:eq:OF.13} and
\hyperref[iv:proof:K100:vertical]{the fixed-tube construction}.
The identity on this selected piece therefore identifies its
entire physical tangent, line and cap derivatives.

For clarity, the physical line \(M\) and its meridian-one
dual \(U\) are related by
\[
 v\longmapsto\left(w\longmapsto
                 \frac{\langle v,w\rangle}{\langle v,v\rangle}\right).
\]
The Hermitian form is linear in its second argument. If a
nonzero functional has Riesz vector \(a\), the inverse is
\(a/\|a\|^2\). This map reverses the physical circle, and its
reciprocal transition functions give \(c_1(U)=-c_1(M)\).
The same first-to-second Hopf-cap arrows and inverse-clutch
direction in
\hyperref[iv:k68:part:physical-transfer]{the physical transfer}
are used in both families. The integral pair from
\cref{night:P3K.99} consequently gives
\begin{equation}\label{iv:k103:eq:OC.20}
 (k_M,\ell_M)=(-27,-12),\qquad
 (m_{\rm native},n_{\rm native})=(-3,-24),\qquad A=-4.
\end{equation}
The complete dictionary of
\hyperref[iv:proof:K100:vertical]{the fixed-tube computation} is
\[
\begin{gathered}
 (m_{\rm native},n_{\rm native})
       =(\ell_M/4,k_M-\ell_M/4),\\
 (k_M,\ell_M)=(m_{\rm native}+n_{\rm native},4m_{\rm native}),\\
 A=(4k_M-\ell_M)/24.
\end{gathered}
\]
It is induced by the two quaternion generators and their
inverse source-to-normal stable-frame map in that proof.
Thus it fixes the integers before passage to \(\mathbb Z/28\).

For \(T_j\) the dense character map is
\((Z,Y)\mapsto(Z,Z^{-j}Y)\), with inverse
\((Z,Y')\mapsto(Z,Z^jY')\). The two selected periods and
their full coefficients are \eqref{iv:k100:eq:OF.1}--\eqref{iv:k100:eq:OF.5}.
These maps act in the selected neighbourhood, preserve the
original height, and agree with the identity exterior through
their inverse character maps. The above cap comparison applies
for every integer \(j\). The fixed-tube and prism maps of
\cref{night:P3K.100} then give
\[
 V=\operatorname{diag}(27,0,0),\qquad
 \delta=(-21,0,0),\qquad A=-4,
\]
with the physical and native pairs in \eqref{iv:k103:eq:OC.20}.

\item \emph{Every directed fan change.}
\label{iv:proof:K103:fans}
For a general fan \(P\), the selected character map is
\[
 (Z,Y)\longmapsto
 (Z^{(P^{-1})_{11}}Y^{(P^{-1})_{12}},
  Z^{(P^{-1})_{21}}Y^{(P^{-1})_{22}}).
\]
Its inverse is
\[
 (Z',Y')\longmapsto
 ((Z')^{P_{11}}(Y')^{P_{12}},(Z')^{P_{21}}(Y')^{P_{22}}).
\]
Set \(q=t-t_{\rm selected}(s)\). In the full point-theta frame,
the two original periods are
\[
 h(Z,Y,q)=(\kappa qZ,\alpha Y,q),\qquad
 B(Z,Y,q)=(gZ,q\eta Y,q),
\]
with the entire four coefficient functions in
\eqref{iv:k100:eq:OF.1}: \(\kappa=\psi/q\),
\(g=p^{-1}\), \(\alpha=p^6\), and \(\eta=\lambda\beta\).
Here \(p\) is the marked Tate point, and \(\beta\) is the
coefficient of \(B_{\rm sel}/q\) after its full point-theta
conjugation. Before that conjugation its ordinary rational
coefficient is \(B_6/t^3\), with the whole Miller function
printed above. On the Abel cover the conjugation is explicitly
\[
\begin{aligned}
 \beta={}&
 \left[c_*\frac{\vartheta(\zeta-a_G-a_Q;\tau_{\rm ell})}
                   {\vartheta(\zeta-a_G;\tau_{\rm ell})}\right]
 \frac{B_6(\zeta)}{t^3}\\
 &\hspace{2em}\cdot
 \left[c_*\frac{\vartheta(\zeta-a_Q;\tau_{\rm ell})}
                   {\vartheta(\zeta;\tau_{\rm ell})}\right]^{-1}.
\end{aligned}
\]
Here \(a_G\) is the Abel coordinate of \(G\), \(a_Q\) is
that of \(6G\) in the ordinary line, and \(B_6(\zeta)\)
means the pullback of the displayed rational function by
the Abel cover. The two bracketed arrows and their reciprocals
are the full theta-frame maps of
\hyperref[iv:proof:K103:annulus]{the annular construction},
transported by \(I_z\) where root coordinates are used.
This writes both endpoint coefficients of the conjugation.
The period coordinate map is \(\psi=Q\) for the \(Q\) of
\eqref{iv:k100:eq:OF.1}, with inverse \(Q=\psi\) in that
period domain.
On the punctured collar the inverse maps divide by these same
two coefficients, evaluated at the unchanged \((s,q)\).
The period basis and its inverse are
\[
\begin{aligned}
 h'_1&=h^{P_{11}}B^{P_{21}},&
 h'_2&=h^{P_{12}}B^{P_{22}},\\
 h&=(h'_1)^{(P^{-1})_{11}}(h'_2)^{(P^{-1})_{21}},&
 B&=(h'_1)^{(P^{-1})_{12}}(h'_2)^{(P^{-1})_{22}}.
\end{aligned}
\]
Each unit is evaluated at the same original \((s,q)\);
the transformed full coefficients are
\eqref{iv:k100:eq:OF.4}. The physical vector is
\((x,y)^t=P^{-1}e_2\). These maps and their derivatives are
identical for the two infinity caps on the selected piece.

The directed replacements use the common-link map and its
inverse in \eqref{iv:k100:eq:common-link}. Its target reset and its inverse are the same map
\[
 (\xi,q_H)\longmapsto
 \bigl((ij)\overline{\xi}(ij)^{-1},
       (ij)\overline{q_H}(ij)^{-1}\bigr).
\]
Here \(i,j\) are the quaternion units, \(\xi\) is in the
imaginary quaternion ball, and \(q_H\) is the normal quaternion.
Quaternion conjugation and \((ij)^2=-1\) show directly that
this map has square one. On the common link all point-line,
source, normal, Hopf and inverse-clutch maps are the full maps
of \hyperref[iv:proof:K100:recurrence]{the directed recurrence}.
Its prism chains and stable derivatives lie in the selected
neighbourhood, disjoint from the infinity cap. Extend each by
the identity on the common original complement. The inverse
extension is its stated local inverse and the same identity.
Thus the same integral recurrence applies to the free data
just computed for every reduced cap here.

Starting from \eqref{iv:k103:eq:OC.20}, that recurrence gives
\begin{equation}\label{iv:k103:eq:OC.21}
 A(P)=-4+\frac32(S-1)-\frac{27}{8}(S^2-1),\qquad
 S=x^2+xy+y^2,\qquad[\Phi_P]=A(P)\pmod{28}.
\end{equation}
The map \(P\mapsto P^{-1}e_2\), its primitive-vector inverse
construction, the residue bound and all sixteen witness fans
are the complete constructions in
\hyperref[iv:proof:K100:formula]{the fan formula} of
\cref{night:P3K.100}. Since every directed map above has the
same full coefficients and the initial integer data agree,
they give precisely the image stated in the theorem for the
entire range \(l\ge0\), \(n=\pm1\), \(d\in\mathbb Z/m\).
The scalar, its chosen root and the reference annular columns
have remained those of the stated return throughout this
comparison.
\end{enumerate}
\end{proof}

\subsection{Selected-infinity returns with reduced caps}\label{iv:sec:k104-remainder}

\begin{theorem}[Selected-infinity returns with reduced caps]\hypertarget{tag-02TA}{}\label{night:P3K.104}
\StatementRecord{night:P3K.104}{proved}{02TA}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3K.101}, \SeriesRef{night:P3K.102}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.98}}
On the marked E6 source
\begin{equation}\label{iv:k104:eq:source}
 y_o^2=x_o^3+r x_o^2+t_o x_o+t_o^2,\qquad G=(0,t_o),\qquad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{(1-3\epsilon^2)^2},
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.2}
\endgroup
\end{equation}
use the point line \(M_6=\mathcal O((6G)-(O))\), translation
by \(-G\), the ordered selected node, and one positive full
\(\epsilon\)-turn. For every reduced cap \(m=3l+2\), \(l\ge0\),
either norm \(n=\pm1\), each prescribed finite character and
entire annular reference, the return is defined on every selected
lattice-basis fan. Fix the original nonzero scalar in the common
strict-contraction range of the datum and the quadratic reference.
Its initial physical Jin pair and native free pair are
\[
 (k_M,\ell_M)=(-4,8),\qquad(\mu,\nu)=(2,-6).
\]
On \(T_j=T(e_1+je_2,e_2)\), \(j\in\mathbb Z\), they are
\[
 (k_{M,j},\ell_{M,j})=(-4-12j(j-1),8),\qquad
 (\mu_j,\nu_j)=(2,-6-12j(j-1)).
\]
For \(P\in GL_2(\mathbb Z)\), put
\((x,y)^t=P^{-1}(0,1)^t\). The integer algorithm of
\cref{night:P3K.102} gives
\[
 S(P)=\frac23\bigl(S_6(P)+1\bigr)-(x^2+xy+y^2),\qquad
 [\Sigma(P)]=[S(P)]_{28}.
\]
Here \(S_6(P)\) is the integer algorithm of \cref{night:P3K.71}
on the same canonical basis, carried by
\eqref{iv:k102:eq:IF.41}--\eqref{iv:k102:eq:IF.45}.
The image is exactly the fourteen odd residues. The construction
preserves the selected height, point-Cartier map, scalar root,
finite character, full annular cochain and both closing directions.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The source, reduced root and translation charts.}
\phantomsection\label{iv:k104:part:source}
Write
\begin{equation}\label{iv:k104:eq:HC.1}
 m=3l+2,\quad l\ge0,\quad k=2l+1,\quad n\in\{1,-1\},
 \quad d_0\in\mathbb Z/m,\quad R_\lambda^m=\lambda\ne0.
\end{equation}
The root \(R_\lambda\), its phase, and the character
\(\zeta_m^{d_0}\) belong to the prescribed datum.
Put
\begin{equation}\label{iv:k104:eq:HC.2}
 \zeta=\epsilon^2,\quad \Delta=1-3\zeta,\quad
 r=\zeta(3\zeta-2)\Delta^{-2},\quad
 t_c=\zeta^2(1-\zeta)\Delta^{-3},\quad q_o=t_o-t_c.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.1}
\endgroup
\end{equation}
These functions are holomorphic on a full \(\zeta\)-disc.
The infinity root and its equation are
\begin{equation}\label{iv:k104:eq:HC.3}
 \begin{aligned}
 q_{\infty,o}&=z^m,\quad
 x_o=z^{-2(l+1)}X,\quad y_o=z^{-3(l+1)}Y,\quad t_o=z^{-m},\\
 Y^2&=X^3+r z^{2l+2}X^2+z^{l+2}X+z^2,\qquad G'=(0,z).
 \end{aligned}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.3}
\endgroup
\end{equation}
Substitution in \eqref{iv:k104:eq:source} proves the equation.
On a chosen punctured root its inverse multiplies \(x_o,y_o\)
by \(z^{2(l+1)},z^{3(l+1)}\). Set \(b_0=z^l,c_0=rz^{2l}\) and
\[
 c=\sqrt{1+b_0X+c_0X^2},\quad c(0)=1,\quad
 U=Y-zc,\quad V=Y+zc .
\]
Then \(UV=X^3\). Conversely \(Y=(U+V)/2\), and \(z\) is the
unique small solution of \(2zc(X,z,r)=V-U\); its derivative in
\(z\) is two at the origin. The resolution has the three charts
\begin{equation}\label{iv:k104:eq:HC.4}
 (X,U,V)=(ab,a,a^2b^3),\quad
 (ab,a^2b,ab^2),\quad
 (ab,a^2b^3,a).
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.4}
\endgroup
\end{equation}
Writing the middle coordinates as \((a,b)\) and the two end
coordinates as \((u,v)\), the two overlaps and their inverses are
\begin{equation}\label{iv:k104:eq:root-overlaps}
 \begin{aligned}
 &(u,v)\longmapsto(a,b)=(v^{-1},uv^2),
 &&(a,b)\longmapsto(u,v)=(a^2b,a^{-1}),\\
 &(u,v)\longmapsto(a,b)=(uv^2,v^{-1}),
 &&(a,b)\longmapsto(u,v)=(ab^2,b^{-1}).
 \end{aligned}
\end{equation}
They preserve \(X,U,V\), hence the implicit \(z\) and \(q_{\infty,o}\).

The full \(+G'\) translation in the middle chart is
\begin{equation}\label{iv:k104:eq:HC.5}
 \begin{aligned}
 K&=1+\frac{b(b-a)(b_0+c_0ab)}{2c(c+1)},\\
 \Psi&=1-\frac{ab(b_0+c_0ab)(K+1)}{2c(c+1)}
                 -\frac{c_0ab^2(a-b)}{4c^2},\\
 X_+&=a(a-b)\Psi,\qquad
 c_+=\sqrt{1+b_0X_++c_0X_+^2},\\
 \Xi&=K+\frac{b(a-b)(b_0+c_0X_+)}{2c(1+c_+)},\qquad
 t_{G'}(a,b)=((b-a)\Psi/\Xi,-a\Xi).
 \end{aligned}
\end{equation}
All the displayed denominators are units on a smaller common
chart; \(K,\Psi,\Xi,c,c_+\) have value one there at the centre.
These are
\eqref{iv:eq:K96:EX7}, with \((\alpha,\beta)=(a,b)\) and the
coefficient functions \eqref{iv:k104:eq:HC.2}.
The involution \(J(a,b)=(-b,-a)\) fixes \(X,z,r\), sends \(Y\)
to \(-Y\), and has \(J^2=1\). Thus the inverse is
\[
 t_{-G'}(a,b)
 =\left(-b\,\Xi(-b,-a),
       \frac{(a-b)\Psi(-b,-a)}{\Xi(-b,-a)}\right)
 =Jt_{G'}J(a,b).
\]
On the affine group chart it is the opposite chord
\begin{equation}\label{iv:k104:eq:HC.6}
 \kappa_-=(Y+z)/X,\quad
 X_-=\kappa_-^2-rz^{2l+2}-X,\qquad
 Y_-=z-\kappa_-X_- .
\end{equation}
The two compositions are the identity on the dense group chart
and therefore throughout their holomorphic extensions. The end
charts above and the smooth group charts give the remaining source
points and their inverses, as in
\hyperref[iv:proof:K96:reduced]{the reduced-root construction}.

The invariant field on the middle chart is
\begin{equation}\label{iv:k104:eq:HC.7}
 a\left(2b-a-\frac{z(b_0+2c_0ab)}c\right)\partial_a+
 b\left(2a-b+\frac{z(b_0+2c_0ab)}c\right)\partial_b.
\end{equation}
It sends \(X\) to \(2Y\), \(Y\) to
\(3X^2+z^2(b_0+2c_0X)\), and \(z\) to zero.
The latter equality follows by differentiating \(2zc=V-U\),
whose \(z\)-derivative is a unit. Thus it is the Weierstrass
invariant field, extending and vanishing at the triple point.
Its flow and the twice-iterated chord define
\begin{equation}\label{iv:k104:eq:HC.8}
 R=2G'-[m]^{-1}((2m-1)G'),\qquad mR=G'.
\end{equation}
Since \(2m-1=3k\), the inverse multiplication is on the identity
formal group and has derivative \(1/m\). Translation by \(R\)
is the twice-iterated chord followed by the negative formal flow;
the reverse composition gives translation by \(-R\).
Its central component is two.

The full deck and its inverse are
\begin{equation}\label{iv:k104:eq:HC.9}
 \begin{aligned}
 D(z,X,Y)&=(\zeta_mz,\zeta_m^{-2k}X,\zeta_m^{-3k}Y),\\
 D^{-1}(z,X,Y)&=(\zeta_m^{-1}z,\zeta_m^{2k}X,\zeta_m^{3k}Y).
 \end{aligned}
\end{equation}
The relations \(l-2k=-m\), \(3k+1=2m\) make \(c\)
invariant and give \(U,V\) weight \(\zeta_m\).
Both middle coordinates have weight \(\zeta_m^{l+1}\);
\(3(l+1)=m+1\) and \(\gcd(l+1,m)=1\).
Each coefficient of \eqref{iv:k104:eq:HC.5} has weight zero.
The chord, its inverse, and the formal flow therefore commute
with \(D\), including the root coordinate \(z\).
Uniqueness of the inverse formal multiplication gives \(DR=R\).

\paragraph{The point-Cartier graph and complete norm lift.}
\phantomsection\label{iv:k104:part:cartier}
Put \(s_0=1/4-r\). The full section and tangent formulas in
\hyperref[iv:proof:K96:good]{the section calculation} of
\cref{night:P3K.96} define \(L(r,q_{\infty,o})=\tau_0(6G)\),
where \(\tau_0=-x_0/y_0\), \(x_0=q_{\infty,o}^2x_o\) and
\(y_0=q_{\infty,o}^3y_o\). In particular
\begin{equation}\label{iv:k104:eq:HC.10}
 \tau'=-X/Y=z^k\tau_0,\qquad
 \tau'(6G')=z^kL(r,z^m),\qquad L(r,0)=-s_0=r-\tfrac14.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.5}
\endgroup
\end{equation}
The function \(L\), including all its higher terms, is a unit
on this \(r=0\) disc.
Resolve the graph of \((\tau',z^k)\). Its ordered primitive rays are
\[
 (1,0),(k,1),(k-1,1),\ldots,(1,1),(0,1).
\]
For \(k=1\) the repeated middle range is empty. Consecutive
determinants are one. On a cone with ordered rays
\((v_1,v_2),(w_1,w_2)\), the source map and inverse on the torus are
\begin{equation}\label{iv:k104:eq:cartier-cones}
 \tau'=u^{v_1}v^{w_1},\quad z=u^{v_2}v^{w_2},
 \qquad
 u=(\tau')^{w_2}z^{-w_1},\quad
 v=(\tau')^{-v_2}z^{v_1}.
\end{equation}
The determinant-one identity proves both compositions.
The two marked graph charts and full line coefficients are
\begin{equation}\label{iv:k104:eq:HC.11}
 \begin{gathered}
 \tau'=z^ku,\quad z^k=\tau'v,\quad uv=1,\\
 \frac{\tau'}{\tau'-z^kL}
       =\frac{u}{u-L}=\frac1{1-vL}.
 \end{gathered}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.6}
\endgroup
\end{equation}
Their inverse line maps multiply by \((u-L)/u\) and \(1-vL\)
in the matching Cartier modules. Along \((j,1)\), \(j\le k\),
the two orders are both \(j\). At the equality ray their strict
directions remain \(u=0,L\). The remaining quotient centres meet
neither marked section. The invariant quotient monomials and
common regular refinements of
\hyperref[iv:proof:K96:graphs]{the complete graph construction}
carry the same two section equations. Thus
\(\beta^*N_6=\pi^*M_6\), with \(N_6=\mathcal O((6G')-(O))\),
is the isomorphism given by \eqref{iv:k104:eq:HC.11}.
The product of the source and root translations preserves the
generic graph; closure and normalization extend it and its inverse.
Pullback of those section equations gives the line square on
every translated graph and common refinement.

The Miller scaling and selected-height factor give
\begin{equation}\label{iv:k104:eq:HC.12}
 B_{6,o}=z^{-6(l+1)}B'_6,\quad
 \frac{t_o-t_c}{t_o^3}=z^{2m}(1-t_cz^m),\quad
 B'_{\rm sel}=h_{\rm sel}z^{-2}B'_6,\quad
 h_{\rm sel}=1-t_cz^m.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.7}
\endgroup
\end{equation}
The exponent is \(2m-6(l+1)=-2\).
The full leading-coefficient calculation in
\eqref{iv:k96:eq:EX.13}, using both endpoint Miller factors,
gives \(B'_6/z^2=4\) on the central reduced fibre.
The chosen reference in that construction has the other selected
value \(t_{\rm ref}(r)\). Its complete height map is carried by
\begin{equation}\label{iv:k104:eq:HC.13}
 h_{\rm ref}=1-t_{\rm ref}(r)z^m,\quad
 u_h=h_{\rm sel}/h_{\rm ref},\quad
 D^*u_h=u_h,\quad u_h|_{z=0}=1,\quad
 g_h=\exp\!\bigl(m^{-1}\log u_h\bigr).
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.8}
\endgroup
\end{equation}
The chosen logarithm is zero on \(z=0\), so it and its negative
extend over the cap. Multiplication by \(u_h\) carries the Hom
map, and multiplication by \(g_h\) carries its norm lift.
Their inverses multiply by \(u_h^{-1},g_h^{-1}\).
These arrows act in the source and target Cartier frames above,
and their differentials retain every derivative of the height unit.

Write \(\iota=6G'\), \(\tau=\tau'(\iota)\).
The analytic unit \(\tau^2X_\iota=-\tau^3Y_\iota\) has
central value one. The full starting lift is
\begin{equation}\label{iv:k104:eq:HC.14}
 \begin{gathered}
 \tau\ell_{\iota,R}(X,Y)
 =\tau(Y-Y_R)
  +\frac{\tau^2X_\iota+\tau^3Y_R}
         {\tau^2X_\iota-\tau^2X_R}(X-X_R),\\
 F_R(p,v)=
 \left(p-R,\,
   \frac{\tau\ell_{\iota,R}(p)}{X(p)-X_{\iota+R}}\,v\right).
 \end{gathered}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.9}
\endgroup
\end{equation}
Here \(\iota=6G'\).
The chord divisor is
\((\iota)+(R)-(\iota+R)-(O)\), giving the line arrow over \(p-R\).
Its inverse sends \((p,v)\) to
\[
 \left(p+R,\,
 \left[\frac{\tau\ell_{\iota,R}(p+R)}
              {X(p+R)-X_{\iota+R}}\right]^{-1}v\right).
\]
The horizontal Cartier divisor, zero Hom multidegrees and
whole-fibre component kernel are those in
\hyperref[iv:proof:K96:norm]{the complete norm proof}.
The generic central limit of the displayed coefficient is one.
It therefore has order zero and coefficient one on every reduced
component; the height-one argument extends both arrows across the
remaining codimension-two loci. The factor \(\tau=z^kL\) remains
in the formula. Its deck weight is \(k\), whereas the chord over
vertical factor has weight \(-k\); hence \(DF_RD^{-1}=F_R\).

All powers below mean chronological compositions, including their
intermediate source points. The maps \(B'_{\rm sel}\) and \(F_R^m\)
have the same source translation \(p-G'\). Their ratio is therefore
an invertible function on the compact connected fibre, hence a base
unit, with central value four. With the reference branch of its root,
put
\begin{equation}\label{iv:k104:eq:HC.15}
 \widetilde F=(B'_{\rm sel}/F_R^m)^{1/m}F_R,\quad
 B=\lambda B'_{\rm sel},\quad
 A=R_\lambda^n\zeta_m^{d_0}\widetilde F^{\,n}D.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.10}
\endgroup
\end{equation}
The root is deck invariant: its deck ratio is a constant
\(m\)-th root of unity and equals one at \(z=0\).
The source identity \(mR=G'\), the full coefficient product and
the commuting deck give
\begin{equation}\label{iv:k104:eq:HC.16}
 \widetilde F^{\,m}=B'_{\rm sel},\qquad A^m=B^n,\qquad [A,B]=1.
\end{equation}
In particular
\begin{equation}\label{iv:k104:eq:norm-inverses}
 A^{-1}=D^{-1}\widetilde F^{-n}\zeta_m^{-d_0}R_\lambda^{-n},
 \quad
 B^{-1}=\lambda^{-1}\widetilde F^{-m}.
\end{equation}
The quadratic negative-norm specialization is exactly
\begin{equation}\label{iv:k104:eq:SN.11}
 A_-=R_\lambda^{-1}(-1)^{d_0}\widetilde F^{-1}D,\quad
 A_-^2=B^{-1},\quad
 \Gamma=A_-^{-1},\quad \Gamma^2=B .
\end{equation}
When its root and character are shared with the positive-norm
presentation, \(D^2=1\) gives
\(\Gamma=R_\lambda(-1)^{d_0}\widetilde F D=A_+\).
Each datum nevertheless has the annular cochain prescribed next;
the comparison carries its entire value.

\paragraph{The annular cochain and its inverse.}
\phantomsection\label{iv:k104:part:annulus}
On a chosen smooth annular root, the source and line arrow is
\begin{equation}\label{iv:k104:eq:root-line}
 I_z:(q_{\infty,o},x_0,y_0;v)\longmapsto
 (z,x_0/z^{2k},y_0/z^{3k};\rho_\sigma v).
\end{equation}
The coefficient \(\rho_\sigma\) is the equal-Cartier-frame map
in \eqref{iv:k104:eq:HC.11} on the chosen graph chart.
The inverse sends source coordinates to
\((z^m,z^{2k}X,z^{3k}Y)\) and multiplies by
\(\rho_\sigma^{-1}\). Thus
\(I_{\zeta_mz}=DI_z\) and
\(I_zB_{\rm ordinary}I_z^{-1}=B\).
In the rigidified flat frame the full source/line lifts are
translations of the Lie cover with its original period lattice.
The frame and its reciprocal are the theta-to-Cartier maps in
\hyperref[iv:proof:K96:annulus]{the annular construction}.
They include the full graph, chord and Miller coefficients.
The induced Lie isomorphism \((I_z)_*\) carries the scalar
vector \(\delta\) and every period.

Choose the sectors of the prescribed reference and set
\begin{equation}\label{iv:k104:eq:annular-coordinates}
 s_\alpha=\frac{\log_\alpha q_{\infty,o}}{2\pi i},\quad
 z_\alpha=e^{2\pi i s_\alpha/m},\quad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F,\quad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac{d_0}{m}.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.12}
\endgroup
\end{equation}
The source component of \(f_\alpha\) is the Abel integral of
\(-R\); its scalar component contains every factor in
\eqref{iv:k104:eq:HC.14}--\eqref{iv:k104:eq:HC.15}.
Define
\begin{equation}\label{iv:k104:eq:HC.17}
 \Phi_\alpha
 =\operatorname{Exp}
   (ns_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha)
       I_{z_\alpha}.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.13}
\endgroup
\end{equation}
For \(s_\beta=s_\alpha+k_0\), the full overlap prescription is
\begin{equation}\label{iv:k104:eq:HC.18}
 \begin{aligned}
 f_\beta&=D_*^{k_0}f_\alpha+\Pi_{\alpha\beta},\\
 h_\beta-D_*^{k_0}h_\alpha
   &=-ns_\alpha\Pi_{\alpha\beta}
     +j_{\alpha\beta}\operatorname{Log}_\beta B
     +\Lambda_{\alpha\beta}.
 \end{aligned}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.14}
\endgroup
\end{equation}
Every integer coefficient of the periods, every suspension integer
\(j_{\alpha\beta}\), and each finite reference column is fixed by
the datum. Transport their period functions on the full
\(\zeta\)-disc in the ordinary Lie frame.
Extend the entire reference value to \(h_\alpha^0\), and let
\(\upsilon_{\alpha\beta}\) be the residual in
\eqref{iv:k104:eq:HC.18}, zero at the reference.
For a fixed annular partition \(\chi_\beta\) and a larger cutoff
\(\psi\), equal to one on the comparison annulus, put
\begin{equation}\label{iv:k104:eq:SN.15}
 \begin{gathered}
 k_\alpha=-\sum_\beta\chi_\beta\upsilon_{\alpha\beta},
 \qquad \omega=\bar\partial k_\alpha,\\
 v(q_{\infty,o},\zeta)
 =\frac1\pi\int
   \frac{\psi(w)\omega(w,\zeta)}{q_{\infty,o}-w}\,dA(w),
 \qquad h_\alpha=h_\alpha^0+k_\alpha-v.
 \end{gathered}
\end{equation}
The residual cocycle makes \(\omega\) common. Extend
\(\psi\omega\) by zero before integrating.
The fixed contours and the identity \(\bar\partial v=\omega\)
on the smaller annulus give exactly \eqref{iv:k104:eq:HC.18}.
The construction is holomorphic in \(\zeta\) and zero at the
reference. It includes \(\log u_h\) in \(\operatorname{Log}B\).
Finite averaging acts on vector cochains after their integer
columns have been transported.
Subtracting the target-sheet logarithm leaves
\(j_{\alpha\beta}\operatorname{Log}_\beta B+\Lambda_{\alpha\beta}\);
therefore
\begin{equation}\label{iv:k104:eq:HC.19}
 \Phi_\beta=A^{k_0}B^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \Phi_\alpha B_{\rm ordinary}=B\Phi_\alpha .
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.16}
\endgroup
\end{equation}
Writing \(L_\alpha=ns_\alpha f_\alpha+
s_\alpha c_\lambda\delta+h_\alpha\), the complete inverse is
\begin{equation}\label{iv:k104:eq:annular-inverse}
 \Phi_\alpha^{-1}
 =I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
 =\operatorname{Exp}(-(I_{z_\alpha})_*^{-1}L_\alpha)
       I_{z_\alpha}^{-1}.
\end{equation}
Conjugation by \(I_z\) proves the second equality; the two
compositions reduce respectively to
\(I_z^{-1}\operatorname{Exp}(-L_\alpha)
\operatorname{Exp}(L_\alpha)I_z\) and
\(\operatorname{Exp}(L_\alpha)I_zI_z^{-1}
\operatorname{Exp}(-L_\alpha)\), both the identity.
For \(n=-1\) the term in \eqref{iv:k104:eq:HC.18} is
\(+s_\alpha\Pi_{\alpha\beta}\), and the scalar coefficient is
\(-\log R_\lambda/(2\pi i)+d_0/m\).
Thus the signed square includes both prescribed references.
The logarithms are defined on their annuli; the cap centre is
covered by the extending root and Cartier arrows.

\paragraph{The complementary graph and both endpoint words.}
\phantomsection\label{iv:k104:part:closing}
The complementary source graph of
\hyperref[iv:k101:part:outer]{the ordinary exterior construction}
in \cref{night:P3K.101} has
\begin{equation}\label{iv:k104:eq:HC.20}
 \begin{gathered}
 \epsilon=\chi\sigma,\qquad
 (x_o,y_o,t_o)
  =(\sigma^2\Delta^{-2}\bar X,
    \sigma^3\Delta^{-3}\bar Y,\sigma^4\Delta^{-3}),\\
 \bar Y^2=\bar X^3+(3\epsilon^2-2)\chi^2\bar X^2
                      +\Delta\bar X+\sigma^2,\\
 q_{\infty,o}=\Delta^3/\sigma^4,\qquad
 |q_{\infty,o}|<\delta_0
 \quad\Longleftrightarrow\quad
 |\sigma|>|\Delta|^{3/4}\delta_0^{-1/4}.
 \end{gathered}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.17}
\label{iv:k104:eq:SN.18}
\endgroup
\end{equation}
On a chosen nonzero \(\sigma\)-chart its inverse is
\(\chi=\epsilon/\sigma\),
\(\bar X=\Delta^2\sigma^{-2}x_o\),
\(\bar Y=\Delta^3\sigma^{-3}y_o\).
The equation for \(t_o\) supplies the four branches of \(\sigma\).
Their residual arrow is
\[
 (\chi,\sigma,\bar X,\bar Y)
       \longmapsto(i\chi,-i\sigma,-\bar X,-i\bar Y);
\]
the inverse replaces these four factors by
\((-i,i,-1,i)\). It preserves the original coordinates.
In particular the infinity cap occupies the nonzero
\(\sigma\)-domain in \eqref{iv:k104:eq:HC.20}.
The ordinary source, point-line and graph charts cover its
complement, including \(\sigma=0\).

On the sector reached by the clockwise quarter-turn of \(\sigma\),
\begin{equation}\label{iv:k104:eq:SN.19}
 s_o=3\frac{\log\Delta}{2\pi i}
                  -4\frac{\log\sigma}{2\pi i},
 \qquad s_o\longmapsto s_o+1.
\end{equation}
The matching root arrow is \(AB^{j_{\gamma,\ell}}\).
Its four-step word and its inverse are
\begin{equation}\label{iv:k104:eq:HC.21}
 \begin{aligned}
 W_\gamma&=A^4B^J
  =R_\lambda^{4n}\zeta_m^{4d_0}
       \widetilde F^{4n}D^4B^J,
       &&J=\sum_{\ell=0}^3j_{\gamma,\ell},\\
 W_\gamma^{-1}
  &=B^{-J}D^{-4}\widetilde F^{-4n}
       \zeta_m^{-4d_0}R_\lambda^{-4n}.
 \end{aligned}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.20}
\endgroup
\end{equation}
For \(m=2,n=-1\), \(A^2=B^{-1}\) gives
\(W_\gamma=B^{-2+J}\) and
\(W_\gamma^{-1}=B^{2-J}\).
Every integer and scalar factor in these equalities remains in
the chosen source/line maps. The cap quotient identifies these
deck representatives.

For a chosen punctured \(\epsilon\)-sector, the native reduced
root has equation
\begin{equation}\label{iv:k104:eq:native-root}
 Y_e^2=X_e^3+(3\epsilon^2-2)z_e^{2l+2}X_e^2
          +\Delta z_e^{l+2}X_e+\epsilon^2z_e^2 .
\end{equation}
Its map \(\digamma_u\) to the original root, at a lifted angular
parameter \(u\), is
\begin{equation}\label{iv:k104:eq:HC.22}
 z_o=\epsilon^{-4/m}\Delta^{3/m}z_e,\quad
 X_o=\epsilon^{-2(l+2)/m}\Delta^{2/m}X_e,\quad
 Y_o=\epsilon^{-3(l+2)/m}\Delta^{3/m}Y_e .
\end{equation}
The inverse divides by these three specified nonzero factors.
Substituting them gives \eqref{iv:k104:eq:HC.3};
the identities \(m=3l+2\), \(3k+1=2m\) give every exponent.
Continue the chosen powers through one positive
\(\epsilon\)-turn. The three resulting factors are exactly
those of \(D_o^{-4}\), so
\(\digamma_{u+1}=D_o^{-4}\digamma_u\).
The complete endpoint comparison with the annular word is
\begin{equation}\label{iv:k104:eq:endpoint-square}
 \begin{gathered}
 (B^{-J}A^{-4}D^4)\,\digamma_{u+1}
       =W_\gamma^{-1}\digamma_u,\\
 B^{-J}A^{-4}D^4
       =B^{-J}R_\lambda^{-4n}\zeta_m^{-4d_0}
                    \widetilde F^{-4n},\\
 (B^{-J}A^{-4}D^4)^{-1}=D^{-4}A^4B^J .
 \end{gathered}
\end{equation}
Both directions are compositions of the full source, line and
deck arrows. The equality follows by inserting
\(\digamma_{u+1}=D^{-4}\digamma_u\) before cancelling the
adjacent inverse deck maps.

The comparison with the ordinary graph can also be read before
taking the quotient. Use
\begin{equation}\label{iv:k104:eq:root-cover}
 z_e=\xi^4,\quad \epsilon=\xi^m\sigma,\quad
 X_e=\xi^{2(l+2)}\bar X,\quad
 Y_e=\xi^{3(l+2)}\bar Y,\qquad \chi=\xi^m.
\end{equation}
The inverse on a chosen punctured root divides by these powers.
Substitution gives the ordinary equation in
\eqref{iv:k104:eq:HC.20}. Its lifted deck is
\begin{equation}\label{iv:k104:eq:HC.23}
 (\xi,\sigma,\bar X,\bar Y)
       \longmapsto(\zeta_{4m}\xi,-i\sigma,-\bar X,-i\bar Y).
\end{equation}
The inverse uses
\((\zeta_{4m}^{-1},i,-1,i)\).
The fourth power is \(\xi\mapsto\zeta_m\xi\) and fixes
\(\chi,\sigma,\bar X,\bar Y\). Its quotient has exactly
the residual quarter-turn of \eqref{iv:k104:eq:HC.20}.
Composing \eqref{iv:k104:eq:root-cover} with
\eqref{iv:k104:eq:HC.22} gives
\[
 z_o=\sigma^{-4/m}\Delta^{3/m},\quad
 X_o=\sigma^{-2(l+2)/m}\Delta^{2/m}\bar X,\quad
 Y_o=\sigma^{-3(l+2)/m}\Delta^{3/m}\bar Y .
\]
The resulting \(x_o,y_o,t_o\) are precisely
\eqref{iv:k104:eq:HC.20}.
Thus the root-cover square carries the same original base
function and all its derivatives.

Let \(r_p\) be the canonical point-frame divisor coefficient
in the \hyperref[iv:k101:part:cartier]{Cartier graph} of
\cref{night:P3K.101}, and let \(T(p)=p-G\).
The ordinary genuine line coefficient is
\begin{equation}\label{iv:k104:eq:HC.24}
 \begin{gathered}
 H=1-\chi^4(1-\epsilon^2),\qquad
 \mathcal B^{\rm pt}(p)
       =\sigma^{-6}\bar B_6(p)\frac{r_{Tp}}{r_p},\\
 \lambda\epsilon^4\widehat B_e^{\rm pt}
       =\lambda\sigma^4H\mathcal B^{\rm pt}.
 \end{gathered}
\end{equation}
These are arrows between the invertible point-Cartier modules,
with their canonical sections. At the divisor centres use the
two graph generators in the supplying construction.
The inverse suspension is over \(T^{-1}p\), with reciprocal
of the full coefficient evaluated there.
Changing from the genuine point coefficient to the theta coefficient
multiplies by the full ratio \(f_{P_G^6}/r_p\);
the reciprocal is its inverse. Conjugation therefore multiplies
the Hom coefficient by the target/source ratio of these two
factors. This is the complete coefficient square of
\eqref{iv:k102:eq:IF.6}.
The kernel in \eqref{iv:k104:eq:HC.23} fixes the original point
section and this genuine coefficient, so its line quotient is
the same ordinary Cartier graph. All its source, normal and
finite-quotient chart maps are those of the common exterior.

\paragraph{The relative cap product and the two characteristic integrals.}
\phantomsection\label{iv:k104:part:product}
Choose a fixed original infinity annulus, disjoint from the selected
fixed tube, for this cap and the quadratic reference.
Their ordinary source, point line, selected-height Hom map,
physical circle and parameter agree there.
The family on that annulus is smooth over the full
\(\zeta\)-disc. Choose its horizontal product with the line
and tangent maps already constructed.

For either sign set \(\Gamma=A^n\). The full group map is
\begin{equation}\label{iv:k104:eq:primitive-group}
 \mathbb Z^2/\mathbb Z(m,-n)\longrightarrow\mathbb Z,\quad
 [(i,j)]\longmapsto ni+mj,\qquad
 h\longmapsto[(nh,0)]
\end{equation}
for its inverse. Indeed the difference of the original
representative and its image under both maps is
\((-nmj,j)=-nj(m,-n)\). As source/line arrows this gives
\[
 \Gamma=R_\lambda\zeta_m^{nd_0}\widetilde F D^n,\quad
 \Gamma^m=B,\quad\Gamma^n=A,\quad
 \Gamma^{-1}=R_\lambda^{-1}D^{-n}\widetilde F^{-1}
                                      \zeta_m^{-nd_0}.
\]
The scalar is in the prescribed common strict-contraction range.
On a compact source cut choose \(0<\rho_0<1\) with
\(\|Bv\|\le\rho_0^m\|v\|\). The equivalent Hermitian norm
\begin{equation}\label{iv:k104:eq:HC.25}
 \|v\|'^2=\sum_{j=0}^{m-1}\rho_0^{-2j}\|\Gamma^jv\|^2
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.21}
\endgroup
\end{equation}
satisfies the exact shifted-sum identity
\begin{equation}\label{iv:k104:eq:HC.26}
 \|\Gamma v\|'^2
 =\rho_0^2
   \bigl(\|v\|'^2-\|v\|^2+\rho_0^{-2m}\|Bv\|^2\bigr)
 \le\rho_0^2\|v\|'^2 .
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.22}
\endgroup
\end{equation}
For \(m=2,n=-1\) the sum is
\(\|v\|^2+\rho_0^{-2}\|A_-^{-1}v\|^2\), with the same
identity. Its norm shell, modulo the compact source and finite
root identifications, is compact. Strict decrease gives a proper
free quotient by \(\Gamma\). A positive power cannot equal a
unit physical scalar; a negative power is excluded by applying
its inverse. Exponent zero then gives the scalar one, since
\(v\ne0\). Thus the physical circle is free on this cap.
The root charts and Cartier maps preserve the parameter
differential, so the quotient is a smooth proper family with
boundary over the full \(\zeta\)-disc.

Push the chosen ordinary horizontal fields to the cap collar
by \(D\Phi_\alpha\). Equation \eqref{iv:k104:eq:HC.19}
identifies these fields on every sector, root and suspension
overlap. Extend them by a relative partition of unity, keeping
the collar fixed, and average by the physical circle.
Their projections to the parameter directions are unchanged.
Integrating along fixed radial paths from the reference point
therefore gives an equivariant product of the compact cap
with exactly the prescribed boundary product.
Reversing each path and its time-dependent flow gives the inverse.
The source/line arrows and their derivatives transport the line
and tangent bundles through that product.
The construction retains the whole cochain
\eqref{iv:k104:eq:HC.18} and the word
\eqref{iv:k104:eq:HC.21}.
Repeat it for the quadratic reference with its own prescribed
cochain and the same ordinary boundary product.
Pullback by \(\zeta=\epsilon^2\) gives the two products on their
respective cap domains over the full \(\epsilon\)-disc.
Their parameter closing maps are the values of these single-valued
products, with the two chart directions in
\eqref{iv:k104:eq:endpoint-square}.

The physical-circle quotient of each cap body has real dimension
five. Choose its physical Euler-line and tangent connections with
the common collar values, and pull them back to the parameter-circle
product. If \(x\) is the Euler curvature, the degree-six forms
\(x^3\) and \(p_1x\) are pullbacks from that five-dimensional
body and are identically zero. On the common six-dimensional
exterior mapping torus use the same connections for both completions.
The full line arrow \(\Phi_\alpha\) and its tangent derivative
identify their collar connections, including the normal parameter
columns. The two completed integrals therefore agree separately.
The selected fixed tube lies in this common exterior; its physical
Hopf cap and its normal clutch are carried by the identity there.

\paragraph{The signed meridians and the marked sphere reference.}
\phantomsection\label{iv:k104:part:meridians}
In the original ordinary meridian basis the cap relation matrix,
its inverse and the comparison with the positive quadratic cap are
\begin{equation}\label{iv:k104:eq:HC.27}
 \begin{gathered}
 C_{m,n}=\begin{pmatrix}m&1\\n&0\end{pmatrix},\qquad
 C_{m,n}^{-1}=\begin{pmatrix}0&n\\1&-mn\end{pmatrix},\\
 T_{m,n}=C_{m,n}^{-1}C_{2,+}
       =\begin{pmatrix}n&0\\2-mn&1\end{pmatrix},\qquad
 T_{m,n}^{-1}=\begin{pmatrix}n&0\\m-2n&1\end{pmatrix},\\
 C_{m,n}T_{m,n}=C_{2,+},\qquad
 \det C_{m,n}=-n,\quad\det T_{m,n}=n.
 \end{gathered}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.24}
\label{iv:k104:eq:SN.24a}
\endgroup
\end{equation}
All equalities use \(n^2=1\).
For \(m=2\), the comparison has lower-left entry \(2(1-n)\).
At \(n=-1\) its first column is \((-1,4)^t\):
the first reference relation is minus the negative-cap meridian
plus four ordinary meridians. The second relation is unchanged.
The maps \(I_z,\Phi_\alpha,F_R,D\) are linear on their line
fibres and satisfy
\[
 \Phi_\alpha(e^{i\phi}v)=e^{i\phi}\Phi_\alpha(v).
\]
Their source and cap arrows therefore carry the same positively
oriented physical circle, for either determinant sign in
\eqref{iv:k104:eq:HC.27}.

We specify the source specialization behind the sphere reference.
Take one small positive real \(\epsilon_*\) and set
\(\rho_*=1/(1-3\epsilon_*^2)>1\). The coordinate identities are
\begin{equation}\label{iv:k104:eq:reference-coordinate}
 r=\frac{1-\rho^2}{3},\qquad
 t_c=\frac{(2\rho+1)(\rho-1)^2}{27},\qquad
 \rho=\Delta^{-1}.
\end{equation}
They follow by substituting \(\Delta=1-3\epsilon^2\).
Choose a small \(a>0\) and the arc
\begin{equation}\label{iv:k104:eq:reference-arc}
 \rho(t)=(1-t)\rho_*-t+iat(1-t),\qquad 0\le t\le1.
\end{equation}
Its interior has positive imaginary part and misses
\(0,\pm\frac12,\pm1\). Its real part is strictly decreasing,
with inverse arc coordinate
\(t=(\rho_*-\operatorname{Re}\rho)/(1+\rho_*)\).
The endpoint is \(\rho=-1\), where \(r=0,t_c=-4/27\);
the source is exactly \(y_o^2=x_o^3+t_ox_o+t_o^2\),
\(G=(0,t_o)\), the E6-B sector of \cref{night:P3F.41}.
The nonselected \(III\) filling at that endpoint is the full
\hyperref[iv:proof:K96:ordinary]{ordinary filling} of
\cref{night:P3K.96}.
The arc and a thin contractible tube avoid the other collisions.
The coefficient \(s_0=(4\rho^2-1)/12\) is a unit there.
The source, chord, section, Cartier and root equations above
are identities in \(r,t_c\), with their displayed inverse maps;
they therefore transport the full chosen root, character and
annular reference along this arc. This is the source transport
of \hyperref[iv:proof:K98:orbit]{the marked orbit proof},
with the starting value \(\rho_*>1\).

For the topology comparison a sufficiently small scalar can be
chosen uniformly on this compact arc. To compare it with the
given scalar, use a positive real scaling \(\lambda_u=c_u\lambda\),
\(0<c_u\le1\), and the prescribed root
\(R_{\lambda,u}=c_u^{1/m}R_\lambda\).
Then \(B_u=c_uB\) and \(A_u=c_u^{n/m}A\); the primitive
contraction is \(c_u^{1/m}\Gamma\).
It remains strictly contracting along the whole scaling interval.
The annular scalar term changes by
\(ns_\alpha\log(c_u)/(2\pi i m)\,\delta\).
Extending its reference cochain by the fixed Cauchy operator
gives the same overlap equations with \(B_u,A_u\).
The reverse interval, reciprocal scalar factors and reversed
horizontal flow give the inverse comparison.
Thus the interval transport first reaches a scalar uniform on
the arc and then returns to the prescribed scalar at the original
source. It preserves the finite character and every integral
annular column. The family used to compute the return continues
to have that original scalar.

The integral boundary maps of \cref{night:P3F.41} at the E6-B
endpoint, with cap meridian \(mq+n\gamma_{\rm out}\), give
the standard oriented \(S^6\) for \(n=\pm1\).
The proper interval source family just described and reversed
horizontal transport carry this sphere to the initial selected
fan at \(\epsilon_*\).
For any other small nonzero \(\epsilon\), transport in the
constructed proper punctured-parameter family gives the same
oriented sphere.
For a selected fan change, the common blowup records a rank-one
matrix and its image and row lines:
\begin{equation}\label{iv:k104:eq:fan-blowup}
 ([v],[\ell],M),\qquad
 M\in\mathbb Cv\otimes\mathbb C\ell
       =\mathcal O(-1,-1)_{([v],[\ell])}.
\end{equation}
The two ruling morphisms forget \([\ell]\) and \([v]\),
respectively. Away from \(M=0\), the inverse recovers the missing
line from \(M\). Each contracted ruling has degree minus one,
so the new integral cohomology summands are primitive and free.
The common complement and the simply connected exceptional
sphere and disc bundles give the inverse van Kampen comparison.
The finite fan words of \cref{night:P3K.102} consequently carry
the sphere topology, line and physical cocharacter.

\paragraph{The Hopf orbit, the conifold cap and physical transfer.}
\phantomsection\label{iv:k104:part:orbit}
On the initial fan the fixed normal overlap is
\begin{equation}\label{iv:k104:eq:normal-overlap}
 c'_0=Zc_0,\quad c'_1=Zc_1,\quad Z'=Z^{-1},\quad
 q=Zc_0c_1=Z'c'_0c'_1,\quad
 \operatorname{wt}_\delta(c_0,c_1)=(-1,+1).
\end{equation}
The inverse uses \(Z=(Z')^{-1}\), \(c_i=Z'c'_i\).
This is the \(\mathcal O(-1)^{\oplus2}\) normal bundle of the
fixed sphere. The physical circle is free away from it.
Let \(E\) be the complement of its open tube.
General position gives \(\pi_1(E)=0\), and Alexander duality
gives \(H_3(E)=\mathbb Z\) and no other reduced homology.
Restriction of the boundary normal three-sphere is an
isomorphism onto that generator.

Conjugating the negative-weight line gives
\(\mathcal O(1)\oplus\mathcal O(-1)\). Its determinant-one
clutch bounds the unitary disc with first column
\[
  \bigl(\sin(\pi s/2)e^{i\phi},
              \cos(\pi s/2)\bigr)^t,\qquad 0\le s\le1,
\]
and second column the negative-conjugate interchange.
Its inverse is its conjugate transpose.
The path \(\cos(\pi t/2)I+\sin(\pi t/2)
(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix})\)
joins the identity to the disc centre. Reversing \(t\) joins
the centre to the identity; changing the sine's sign gives
the inverse matrix. These are the normal trivialization maps
of \cref{night:P3F.7}.
They give the boundary product
\(S^2_F\times S^3\to S^2_F\times\mathbb P^1\).
Orient the second factor complexly.
The physical nonzero-vector map in
\hyperref[iv:k68:part:hermitian-dual]{the Hermitian line comparison}
of \cref{night:P3K.68} has
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad ze\longmapsto z^{-1}e^*,\qquad
 \xi e^*\longmapsto\xi^{-1}e .
\]
Thus \(D_M(cv)=c^{-1}D_M(v)\), with the full reciprocal
circle character. In the held Cox frame the physical line
itself is tautological on the complex meridian. Its Euler
class has restriction
\begin{equation}\label{iv:k104:eq:SN.24b}
 e|_{S^2_F\times\mathbb P^1}=(0,-1).
\end{equation}
The first component is zero because the Cox frame is global
over \(F\); the second is the tautological degree.
Naturality of integral Hopf integration and the primitive
boundary \(H_3\) map make \(e\) a generator of
\(H^2(E/S^1)\); the same Gysin sequence gives
\(H^3(E/S^1)=H^4(E/S^1)=0\).

The ordinary orbit cap \(F\times D^3\) has a base generator
restricting as \((1,0)\). In the ordered domain basis
\((e,b_F)\) and boundary basis (fixed base, complex meridian),
the difference-of-restrictions map is
\begin{equation}\label{iv:k104:eq:SN.24c}
 \Theta=\begin{pmatrix}0&-1\\-1&0\end{pmatrix},\qquad
 \Theta^{-1}=\Theta,\qquad\det\Theta=-1 .
\end{equation}
Changing to the physical meridian \(-[\mathbb P^1]\)
multiplies the second row by minus one. It gives
\((\begin{smallmatrix}0&-1\\1&0\end{smallmatrix})\),
whose inverse is
\((\begin{smallmatrix}0&1\\-1&0\end{smallmatrix})\);
in that boundary basis \(e\) evaluates to \(+1\).
The self-inverse generator change carries both restrictions.
More explicitly, the homology matrix of \cref{night:P3F.7},
from (fixed sphere, physical meridian) to (complement, tube),
and the present cohomology matrix obey
\[
 \Theta=\operatorname{diag}(1,-1)
       \begin{pmatrix}0&1\\-1&0\end{pmatrix}^{t},\qquad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}
       =\bigl(\operatorname{diag}(1,-1)\Theta\bigr)^t.
\]
Dualizing gives the difference of restriction pullbacks from
\(H^2(\text{complement})\oplus H^2(\text{tube})\) to
\(H^2(\text{boundary})\), in the ordered domain \((e,b_F)\).
It transposes the homology map; replacing the physical meridian
by the complex meridian supplies the written sign in its target.
The unit determinant, the remaining Gysin maps and van Kampen
give the original orbit its sphere homology and trivial
fundamental group. The classification and normal-framing argument
in \cref{night:P3F.7}, applied to these same maps, identifies
the pair with \((S^5,S^2_{\rm unknotted})\).
The ratio of the two boundary Hopf gauges is a map
\(S^2\times S^2\to S^1\), with a global logarithm since
\(H^1(S^2\times S^2;\mathbb Z)=0\).
Extending that logarithm by a collar cutoff gives the matching
gauge; its reciprocal gives the inverse.

The conifold replacement adjoins
\(D^3_F\times S^2_{\rm mer}\).
In the same boundary basis its map is
\begin{equation}\label{iv:k104:eq:SN.24d}
 \Omega=\begin{pmatrix}0&0\\-1&-1\end{pmatrix},\quad
 \ker\Omega=\mathbb Z(1,-1),\quad
 \operatorname{coker}\Omega=\mathbb Z[(1,0)] .
\end{equation}
The new cap generator has the positive complex meridian degree.
The global physical Euler class is therefore
\((e,-b_{\rm mer})\), the displayed primitive kernel generator.
The kernel and cokernel give its full \(H^2,H^3\).
The coordinate contraction in \cref{night:P3F.7} is
\[
 (c_0,c_1,Z)\longmapsto
 \begin{pmatrix}c_0&c_1\\Zc_0&Zc_1\end{pmatrix},\qquad
  \det M=0 .
\]
In these same four ambient matrix coordinates the smoothing
is \(\det M=c^2\), where \(c\in\mathbb C^\times\) is either
square root of the chosen smoothing value. The maps
\(M\mapsto N=c^{-1}M^t\) and \(N\mapsto M=cN^t\)
identify this level with \(\det N=1\) and preserve its complex
orientation. The physical action on the displayed \(M\) is
right multiplication by \(\operatorname{diag}(e^{-i\phi},e^{i\phi})\).
Transpose carries it to left multiplication by that same matrix
on \(N\), which is the ordered conifold matrix of
\cref{night:P3F.7}.
The polar map is
\(N\mapsto(U,H)=(N(N^*N)^{-1/2},(N^*N)^{1/2})\),
with inverse \((U,H)\mapsto UH\),
where \(U\in SU(2)\) and \(H\) is positive Hermitian of
determinant one. The logarithm identifies \(H\) with a
trace-zero Hermitian three-space, with exponential inverse.
The physical circle acts by left multiplication on \(U\).
Consequently the compact smoothing is \(S^3\times D^3\)
and its quotient \(S^2\times D^3\), with the marked boundary
Hopf line. The unknotted sphere replacement doubles that
quotient to \(S^2\times S^3\).

Choose the same circle-averaged product connection on the
selected tube and exterior, and extend it through the cap
products above. The return fixes the Euler generator, hence
its \(H^2\); orientation fixes the dual \(H^3\).
For the physical pieces
\(D^4_y\times S^3_{q_H}\) and \(S^3_y\times D^4_{q_H}\),
write
\[
 \rho_y(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3).
\]
The piece exchange and inverse are
\begin{equation}\label{iv:k104:eq:physical-pieces}
 (y,q_H)\longmapsto(u=q_H,y'=\rho_y(y)),\qquad
 (u,y')\longmapsto(\rho_y(y'),u).
\end{equation}
The reflection has determinant minus one and is involutive.
The two product pieces are carried to the negatives in reversed
order; writing the first piece first uses the inverse clutch.
The parameter convention is also carried by a full line map.
For the same return \(f\) and physical lift \(\widetilde f\), put
\begin{equation}\label{iv:k104:eq:parameter-transfer}
 \begin{aligned}
 Q_f^+&=(Y\times[0,1])/((y,1)\sim(f(y),0)),\\
 M_f&=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
 Q_f^+&\longrightarrow M_f,\qquad[y,t]\longmapsto[y,1-t],\\
 &[v,t]\longmapsto[v,1-t]\quad\text{on the physical line}.
 \end{aligned}
\end{equation}
The source seam \((v,1)\sim(\widetilde f(v),0)\) maps to
the target seam \((v,0)\sim(\widetilde f(v),1)\).
The inverse is the identical formula. It reverses the parameter
orientation and retains the full line lift and cap word. Thus
both odd characteristic integrals change sign in this passage,
as in the \hyperref[iv:k101:part:jin-transfer]{boundary and
Jin comparison} of \cref{night:P3K.101}.
With the identity extension on the fixed tube this is exactly
\hyperref[iv:k68:part:physical-transfer]{the physical transfer}
of \cref{night:P3K.68} and the
cut-and-reglue map of \cref{night:P3F.8}:
\[
 \lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f).
\]
The last equality cancels the opposite collars with clutches
\(f,f^{-1}\). The Hermitian dual map above and the spinor map
\((a,b)\mapsto(\bar b,-\bar a)\), with inverse
\((a,b)\mapsto(-\bar b,\bar a)\), carry the same reciprocal
line transitions through both normal caps.

\paragraph{The full normal coefficient and the initial pair.}
\phantomsection\label{iv:k104:part:normal}
In the selected normalization chart the Cox spinor is
\(v=G_0e\), where
\begin{equation}\label{iv:k104:eq:normal-frames}
 G_0(Z)=\begin{pmatrix}1&-Z\\\bar Z&1\end{pmatrix},
 \qquad
 G_1(w)=\begin{pmatrix}\bar w&-1\\1&w\end{pmatrix},
 \qquad
 G_1(Z^{-1})\operatorname{diag}(\bar Z,Z)=G_0(Z).
\end{equation}
Both determinants are positive on their domains. A base
isomorphism \(\phi\) therefore has the coefficient map
\[
 e\longmapsto
 G_{\rm target}(\phi Z)^{-1}G_{\rm source}(Z)e,
 \qquad
 e'\longmapsto
 G_{\rm source}(Z)^{-1}G_{\rm target}(\phi Z)e'.
\]
The second arrow is evaluated at \(Z=\phi^{-1}(Z')\).
The two compositions are the identity and both hold \(v\) fixed.
In the \hyperref[iv:k101:part:moving-cox]{Cox comparison}
and \hyperref[iv:k101:part:cartier]{point-Cartier calculation}
of \cref{night:P3K.101}, the complete boundary coefficient is
\begin{equation}\label{iv:k104:eq:normal-full}
 \begin{gathered}
 o=\frac{\epsilon^{-6}\Delta^5}
                  {6+20\epsilon^2+6\epsilon^4},\\
 \Upsilon=
  \operatorname{diag}\left(
    \frac{\overline{\epsilon^4\Delta^{-3}}}
         {\overline{o\sigma^4}},\,o\sigma^4\right),\qquad
 \Upsilon^{-1}=
  \operatorname{diag}\left(
    \frac{\overline{o\sigma^4}}
         {\overline{\epsilon^4\Delta^{-3}}},
    (o\sigma^4)^{-1}\right).
 \end{gathered}
\end{equation}
These maps use the actual nonzero functions
\(\sigma/\epsilon,\Delta,6+20\epsilon^2+6\epsilon^4\).
Write \(\epsilon=\epsilon_0e^{2\pi i\theta}\),
\(\theta\in\mathbb R/\mathbb Z\), on the positive parameter
circle. The radian argument in \cref{night:P3K.101} is
\(2\pi\theta\), with inverse \(\theta=\arg\epsilon/(2\pi)\)
modulo one. The two phase windings are
\(-6,-2\). The coefficient has the exact factorization
\begin{equation}\label{iv:k104:eq:normal-factors}
 \Upsilon=
 \operatorname{diag}(\overline{\epsilon^4\Delta^{-3}},1)
 \frac{o\sigma^4}{|o\sigma^4|}
 \operatorname{diag}(|o\sigma^4|^{-1},|o\sigma^4|).
\end{equation}
The positive factors contract by multiplying their real
logarithms by \(1-t\); their inverse homotopy uses the negative
logarithms. The scalar phase of winding \(-2\) is a map on the
three-ball cap times the parameter circle: keep its pure parameter
factor constant on the ball, and extend its zero-period logarithm
from the collar. The reciprocal gives its inverse.
The disc logarithm of \(\Delta^{-3}\) extends through the same
cap. The remaining phase and its inverse are consequently
\begin{equation}\label{iv:k104:eq:SN.23}
 v_{\rm cap}=G_0
       \operatorname{diag}(e^{-8\pi i\theta},1)G_0^{-1}v_F,
 \qquad
 v_F=G_0
       \operatorname{diag}(e^{8\pi i\theta},1)G_0^{-1}v_{\rm cap}.
\end{equation}
The equality \eqref{iv:k104:eq:normal-factors} retains the
complete coefficient during this cap homotopy. The parameter
phase is defined on the parameter circle throughout.

For completeness, the original source coordinate on the
normalization is \((\epsilon/\Delta)s\), and
\(Z=(s-1)/(s+1)\), with inverse \(s=(1+Z)/(1-Z)\).
On trace-one positive semidefinite Hermitian matrices \(Y\),
the map is
\begin{equation}\label{iv:k104:eq:normal-ball}
 Y\longmapsto
 \frac{\operatorname{diag}(\epsilon/\Delta,1)\,
       Y\,\operatorname{diag}(\bar\epsilon/\bar\Delta,1)}
      {\operatorname{tr}\!\left(
       \operatorname{diag}(\epsilon/\Delta,1)\,
       Y\,\operatorname{diag}(\bar\epsilon/\bar\Delta,1)\right)}.
\end{equation}
Its inverse replaces \(\epsilon/\Delta\) by
\(\Delta/\epsilon\) and the conjugate by its reciprocal.
Direct substitution
gives both inverse compositions on the full closed three-ball.
The source matrices in the half-rotation comparison give
\begin{equation}\label{iv:k104:eq:normal-reflection}
 \operatorname{diag}(-\epsilon/\Delta,1)^{-1}
 \operatorname{diag}(\epsilon/\Delta,1)
   =\operatorname{diag}(-1,1).
\end{equation}
Thus the ball map is
\(Y\mapsto\operatorname{diag}(-1,1)Y\operatorname{diag}(-1,1)\),
which is its own inverse. It sends \(s\) to \(-s\),
hence \(Z\) to \(Z^{-1}\).
The Cox coefficient square \eqref{iv:k104:eq:normal-frames}
supplies the line lift and its inverse. The full phase and
positive factors above extend these arrows through the
normal and physical caps.

The common selected normal product is the capped positive-spinor
bundle \(E_c\to F_c\) of the
\hyperref[iv:k101:part:moving-cap]{bundle and cap construction}
in \cref{night:P3K.101}, carried by
\eqref{iv:k104:eq:normal-frames}, \eqref{iv:k104:eq:normal-full}
and \eqref{iv:k104:eq:normal-ball}. Its cap-to-parameter-disc
bordism uses \(\eta=\overline\xi/\epsilon_0^2\), with inverse
\(\xi=\epsilon_0^2\overline\eta\); on the boundary this is
\(\eta=1/\epsilon\). Its real determinant is
\(-\epsilon_0^{-4}\). In that complete bundle comparison the
two Chern roots are \(h+6u,-h+2u\), where
\(h^2=u^2=0\) and \(\int hu=1\). Hence
\[
 \int_{F_c}c_2(E_c)=\int(h+6u)(-h+2u)=-4.
\]
The infinity-cap replacement lies in the complement of this
selected tube. The \hyperref[iv:k104:part:product]{relative cap
comparison} uses identical connections on the common exterior,
including that entire normal product. The two separate integrals
are therefore those of the \hyperref[iv:k101:part:outer]{outer
calculation} in \cref{night:P3K.101}. With the physical interval
and line maps already specified, they give
\begin{equation}\label{iv:k104:eq:HC.28}
 (k_M,\ell_M)=(-4,8),\qquad
 (\mu,\nu)=(2,-6),\qquad S(I)=-1 .
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.25}
\endgroup
\end{equation}
The native-to-physical equations in the held Cox product are
\(k_M=\mu+\nu,\ \ell_M=4\mu\), with inverse
\(\mu=\ell_M/4,\ \nu=k_M-\ell_M/4\).
The central integer is
\((4k_M-\ell_M)/24=-1\).
This computes the free pair and its central integer with the
specified source, line and cap maps for every datum
\eqref{iv:k104:eq:HC.1}.

\paragraph{Vertical fans and their reflected endpoints.}
\phantomsection\label{iv:k104:part:vertical}
We give the source-to-cap identification needed to apply
\cref{night:P3K.102} to the present completions.
On its selected ordinary chart the nonzero line coordinate
is \(\varpi\), and the full source and line periods are
\begin{equation}\label{iv:k104:eq:ordinary-periods}
 \begin{aligned}
 H:(Z,\varpi,q)&\longmapsto(\kappa qZ,\alpha\varpi,q),\\
 B:(Z,\varpi,q)&\longmapsto(gZ,q\eta\varpi,q),\\
 \kappa&=\epsilon^{-4}\Delta^3\kappa_e,\quad
 \alpha=P_G^6,\quad g=P_G^{-1},\quad
 \eta=\lambda\Delta^3\beta_e .
 \end{aligned}
\end{equation}
Their inverses divide by the same full coefficients at the
unchanged \(q\). The subscript \(e\) means evaluation in the
native source
\begin{equation}\label{iv:k104:eq:ordinary-source}
 (x_o,y_o,t_o,q_o)=
 (\epsilon^2\Delta^{-2}x_e,\epsilon^3\Delta^{-3}y_e,
  \epsilon^4\Delta^{-3}t_e,\epsilon^4\Delta^{-3}q_e).
\end{equation}
The inverse multiplies by the reciprocal four factors.
The marked point and both section Cartier modules are carried
by these maps; \(Q=\kappa q=\kappa_eq_e\) is unchanged.
The full units \(\kappa_e,P_G,\beta_e\) have central values
\(-1/64,-1,64\), and the four winding numbers are
\((-4,0,0,0)\). These are precisely the
\hyperref[iv:k102:part:source]{source coefficients} of
\cref{night:P3K.102}, with the original \(\lambda\).

For \(T_j\), the character and period maps are
\begin{equation}\label{iv:k104:eq:vertical-source}
 \begin{gathered}
 Z_j=Z,\quad\varpi_j=Z^{-j}\varpi,\quad
 H_j=HB^j,\quad B_j=B,\\
 Q_j=Qg^j,\qquad
 \alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},
 \qquad \eta_j=\eta g^{-j}.
 \end{gathered}
\end{equation}
Their inverse is
\((Z_j,\varpi_j)\mapsto(Z_j,Z_j^j\varpi_j)\) and
\((H_j,B_j)\mapsto(H_jB_j^{-j},B_j)\).
Substitution in both periods gives each coefficient in the
display. The based logarithm of \(g\) gives the source path
\(Q_t=Q\exp(tj\log g)\). On a node \(xy=Q_t\) its
map is \((x,y)\mapsto(x,e^{tj\log g}y)\), with inverse
exponent \(-tj\log g\). It carries the Cartier generators
by
\[
 Z^j(x^{-j-1}y^j,\ x^{-j}y^{j+1})=(1/x,y),\qquad Z=x/y,
\]
and the inverse module map multiplies by \(Z^{-j}\).
The \hyperref[iv:k102:part:vertical-source]{compact horizontal
extension} in \cref{night:P3K.102} agrees with these fields
on the node collars and with the differentiated full period map
on the protected exterior collars. Its forward and backward
flows are inverse source maps, identity in the original
exterior coordinates.

The transported Hermitian norm gives the full normal polar
map. For its fibre matrix \(Y_p\), positive radius \(s\)
and unit vector \(e\), it sends
\begin{equation}\label{iv:k104:eq:normal-polar}
 (p,s,e)\longmapsto
 \left(\phi(p),s\|Y_pe\|,\frac{Y_pe}{\|Y_pe\|}\right).
\end{equation}
The inverse uses \(p=\phi^{-1}(p')\), radius
\(s'\|Y_p^{-1}e'\|\), and unit vector
\(Y_p^{-1}e'/\|Y_p^{-1}e'\|\).
The Cox frame product supplies \(Y_p\), so this map carries
both normal and physical caps, including their radius.
On the infinity annulus apply the inverse character map
before \(\Phi_\alpha\). The map on the cap is the identity.
Thus the actual commuting square is
\begin{equation}\label{iv:k104:eq:vertical-cap}
 (\Phi_\alpha\chi_j^{-1})\chi_j=\Phi_\alpha,\qquad
 (\Phi_\beta\chi_j^{-1})\chi_j
       =A^{k_0}B^{j_{\alpha\beta}}\Phi_\alpha,\qquad
 \chi_j(Z,\varpi)=(Z,Z^{-j}\varpi).
\end{equation}
Its inverse is
\(\chi_j\Phi_\alpha^{-1}\), followed on another sector by
\(B^{-j_{\alpha\beta}}A^{-k_0}\).
Every factor in \eqref{iv:k104:eq:HC.19}, including the
finite character and the integer columns, is present in
this equality.

The point, section and reference were constructed on the
\(\zeta\)-disc, so they are even in \(\epsilon\).
The half rotation and target source period give
\begin{equation}\label{iv:k104:eq:vertical-reflection}
 (\epsilon,Z,\varpi,q)\longmapsto
 (-\epsilon,Q/Z,\varpi,q),\qquad
 (-\epsilon,Z',\varpi',q)\longmapsto
 (\epsilon,Q/Z',\varpi',q).
\end{equation}
The intermediate point-to-theta map is
\((Z,\varpi)\mapsto(Z^{-1},P_G^6\varpi)\).
Its inverse at the target parameter uses \(P_G^{-6}\);
the target source period has that same reciprocal line
factor, producing the displayed map with unchanged \(\varpi\).
The identity
\(f_{P_G^{-6}}(Z^{-1})=P_G^6 f_{P_G^6}(Z)\)
proves the full Cartier and theta square.
On a character \(Z^u\varpi^v q^h\), the map is
\(\kappa^uZ^{-u}\varpi^v q^{h+u}\), with inverse the same
substitution at the target parameter. Its homogeneous lattice
map \((x,y,h)\mapsto(h-x,y,h)\) is involutive and sends
the two triangles of \(T_j\) to those of \(T_{1-j}\)
after translating their vertices. The ball and frame maps
\eqref{iv:k104:eq:normal-frames} and
\eqref{iv:k104:eq:normal-reflection} extend it through the
same caps. The period composition carries the complete
even cochain and the inverse word in
\eqref{iv:k104:eq:vertical-cap}.

The relative line gauge, triangular tangent map and oriented
collar in the \hyperref[iv:k102:part:line]{line calculation}
and \hyperref[iv:k102:part:tangent]{tangent calculation} of
\cref{night:P3K.102} therefore pull back through these full
maps. They give a quadratic \(k_{M,j}\) with constant term
\(-4\) and quadratic coefficient \(-12\), and
\(\ell_{M,j}=8\). The involution \(j\mapsto1-j\) equates
the values at zero and one, fixing the linear coefficient
as \(12\). Consequently
\begin{equation}\label{iv:k104:eq:HC.29}
 \begin{aligned}
 (k_{M,j},\ell_{M,j})&=(-4-12j(j-1),8),\\
 (\mu_j,\nu_j)&=(2,-6-12j(j-1)),\\
 S(T_j)&=-1-2j(j-1).
 \end{aligned}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.26}
\endgroup
\end{equation}
The inverse native-to-physical equations following
\eqref{iv:k104:eq:HC.28} give the second line; the physical
piece exchange gives the third.

\paragraph{Every lattice basis and the full directed fan maps.}
\phantomsection\label{iv:k104:part:fans}
For a determinant-one basis \(P\), the character change
\(\chi_P\) uses the rows of \(P^{-1}\):
\begin{equation}\label{iv:k104:eq:fan-characters}
 Z'=Z^{(P^{-1})_{11}}\varpi^{(P^{-1})_{12}},\qquad
 \varpi'=Z^{(P^{-1})_{21}}\varpi^{(P^{-1})_{22}},
 \qquad q'=q.
\end{equation}
The inverse uses the rows of \(P\).
The new period columns are \(H^{P_{1s}}B^{P_{2s}}\).
In the new characters their full unit coefficients are
\begin{equation}\label{iv:k104:eq:fan-units}
 A_{is}=
 (\kappa^{P_{1s}}g^{P_{2s}})^{(P^{-1})_{i1}}
 (\alpha^{P_{1s}}\eta^{P_{2s}})^{(P^{-1})_{i2}},
 \qquad\text{their height exponents are }P^{-1}P=I .
\end{equation}
The inverse basis and reciprocal monomials recover all
four source units. The based logarithm of each coefficient
is the same integer combination of the four chosen logarithms
after removing their stated windings.

The finite word of \cref{night:P3K.102} uses
\begin{equation}\label{iv:k104:eq:fan-generators}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 Q_0^{-1}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 Q_1^{-1}=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\end{equation}
Their character arrows are
\((Z,\varpi)\mapsto(Z\varpi,\varpi)\) and
\((Z,\varpi)\mapsto(Z,Z\varpi)\); their inverses divide the
first, respectively second, character by the other.
Their period columns are \((H,H^{-1}B)\) and
\((HB^{-1},B)\). The coefficient transform and its inverse are
\begin{equation}\label{iv:k104:eq:fan-coefficients}
 A'_{is}=\prod_{h,k}A_{hk}^{(Q^{-1})_{ih}Q_{ks}},
 \qquad
 A_{is}=\prod_{h,k}(A'_{hk})^{Q_{ih}(Q^{-1})_{ks}}.
\end{equation}
For the two generators the first formula is respectively
\[
 \begin{pmatrix}
 A_{11}A_{21}&A_{12}A_{22}/(A_{11}A_{21})\\
 A_{21}&A_{22}/A_{21}
 \end{pmatrix},\qquad
 \begin{pmatrix}
 A_{11}/A_{12}&A_{12}\\
 A_{11}A_{21}/(A_{12}A_{22})&A_{12}A_{22}
 \end{pmatrix}.
\]
Every factor is evaluated at the unchanged height.

The corresponding native ruling arrows are
\begin{equation}\label{iv:k104:eq:fan-rulings}
 (z,n_0,n_1)\longmapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto(n_1/n_0,zn_0,n_0).
\end{equation}
Their inverses, on the two complement charts, are
\[
 (\zeta,u,v)\longmapsto(u/v,\zeta v,v),\qquad
 (\zeta',u',v')\longmapsto(u'/v',v',\zeta'v').
\]
The target overlap is
\(\zeta'=\zeta^{-1},(u',v')=\zeta(u,v)\), and
\(\zeta uv=zn_0n_1=q\). They are the two quotient charts
of the rank-one matrix in \eqref{iv:k104:eq:fan-blowup}.
The common blowup and its two projections extend them
over the exceptional loci.

For a full torus multiplier \((a,d)\), its three native
coefficient rows are
\begin{equation}\label{iv:k104:eq:fan-native-units}
 \begin{array}{c|ccc}
 &z&n_0&n_1\\\hline
 C_0&az&(ad)^{-1}n_0&dn_1\\
 C_1&dz&(ad)^{-1}n_0&an_1\\
 C_2&(ad)^{-1}z&an_0&dn_1 .
 \end{array}
\end{equation}
All inverse rows use reciprocal coefficients at the inverse
base point. For a row
\((z,n_0,n_1)\mapsto(az,bn_0,cn_1)\), the two ruling
maps carry its coefficients to
\begin{equation}\label{iv:k104:eq:fan-ruling-square}
 (b/c,ac,c),\qquad(c/b,ab,b).
\end{equation}
The inverse coefficients are
\((c/b,(ac)^{-1},c^{-1})\) and
\((b/c,(ab)^{-1},b^{-1})\).
Substitution in \eqref{iv:k104:eq:fan-rulings} gives both
commuting squares. The \(C_0\) lift on Cox coordinates is
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,a a_1,(ad)^{-1}c_0,dc_1).
\]
For \(C_1,C_2\), its last three multipliers are respectively
\(d,(ad)^{-1},a\) and \((ad)^{-1},a,d\).
All preserve \(a_0a_1c_0c_1=q\), commute with the Cox
circle and have the reciprocal inverse. The transported
Hermitian polar map \eqref{iv:k104:eq:normal-polar} carries
the full link. Normal dilation and its reverse flow, as in the
\hyperref[iv:k102:part:products]{ordinary product construction}
of \cref{night:P3K.102}, restore every higher height term
with the protected exterior collars fixed.

Apply \cref{iv:lemma:cox-hopf-action} to the unit Cox
coordinates supplied by the full preceding coefficient and
normal-polar maps. The real-basis map is
\((1,i,j,ij)\mapsto(1,i,\mathbf j,\mathbf k)\), with
the reverse map on these four basis vectors. It preserves
quaternion multiplication, norm and ordered orientation.
In the ordered Cox coordinates \((a_0,a_1,c_0,c_1)\), let
\(\mathcal D_0,\mathcal D_1,\mathcal D_2\) be the full
coefficient arrows with respective tuples
\[
 (1,a,(ad)^{-1},d),\qquad
 (1,d,(ad)^{-1},a),\qquad
 (1,(ad)^{-1},a,d).
\]
Their inverses use
\[
 (1,a^{-1},ad,d^{-1}),\qquad
 (1,d^{-1},ad,a^{-1}),\qquad
 (1,ad,a^{-1},d^{-1}).
\]
Each product of four coefficients is one. Thus both directions
retain \(q=a_0a_1c_0c_1\), and the reciprocal coefficients
are evaluated at that same recovered height.
The transported metric and \eqref{iv:k104:eq:normal-polar},
including its inverse radius, identify the resulting link with
the supplying unit link by \(\mathcal D_i^{-1}\).
Its products are \(P_+\mathcal D_i^{-1}\) and
\(P_-\mathcal D_i^{-1}\), with inverses
\(\mathcal D_iP_+^{-1}\) and \(\mathcal D_iP_-^{-1}\).
The preceding normal dilation and backward flow carry these
maps through the full higher-height collar.

Write \(u=a_0+\mathbf j a_1\),
\(v=c_0+\mathbf j\overline{c_1}\), and \(q_H=uv\).
The native and supplying coordinates are identified by
\[
 (u,v,h,k,q_H)_{\rm lem}=(u,v,h,h',q_H),\qquad
 (u,v,h,h',q_H)=(u,v,h,k,q_H)_{\rm lem}.
\]
Here \(h'\) denotes the second Hopf sphere coordinate.
The two products and their common boundary comparison are
\begin{equation}\label{iv:k104:eq:fan-link}
 h=uiu^{-1},\quad h'=v^{-1}iv,\qquad
 (h,q_H)\longmapsto(q_H^{-1}hq_H,q_H),
\end{equation}
Here \(h'=q_H^{-1}hq_H\). The inverse sends
\((h',q_H)\) to \((q_Hh'q_H^{-1},q_H)\).
For \(P_+^{-1}\), the two Hopf charts of
\eqref{iv:cox:eq:hopf-inverses} give
\(u=u_h,v=u_h^{-1}q_H\); for \(P_-^{-1}\), they give
\(v=u_{h'}^{-1},u=q_Hu_{h'}\).
The supplying real-coordinate inverse recovers \((a,c)\),
and \(\mathcal D_i\) then returns to the transported link.
The supplier proves the complete quotient-chart overlaps.

For four arbitrary integer weights \((A_0,A_1,C_0,C_1)\), put
\[
 a_\phi=e^{i(A_0-A_1)\phi/2},\qquad
 b_\phi=e^{i(C_0-C_1)\phi/2},\qquad
 d_\phi=e^{i(A_0+A_1)\phi/2},\qquad
 e_\phi=e^{i(C_0+C_1)\phi/2}.
\]
Put \(\Sigma_{\rm Cox}=A_0+A_1+C_0+C_1\).
The supplying parameter dictionary is
\((\theta,S)=(\phi,\Sigma_{\rm Cox})\), with inverse
\((\phi,\Sigma_{\rm Cox})=(\theta,S)\). The four supplying factors
\((a_\theta,d_\theta,e_\theta,b_\theta)\) are
\((a_\phi,d_\phi,e_\phi,b_\phi)\), with the reverse equality.
Thus the full supplying action is
\[
 u\longmapsto a_\phi u d_\phi,\qquad
 v\longmapsto e_\phi v b_\phi.
\]
Its product-coordinate formula is
\begin{equation}\label{iv:k104:eq:fan-action}
 \begin{aligned}
 h\mapsto a_\phi h a_\phi^{-1},\quad
 h'&\mapsto b_\phi^{-1}h'b_\phi,\\
 q_H&\mapsto
 a_\phi e^{h(A_0+A_1+C_0+C_1)\phi/2}q_Hb_\phi\\
 &=a_\phi q_He^{h'(A_0+A_1+C_0+C_1)\phi/2}b_\phi.
 \end{aligned}
\end{equation}
Denote the image coordinates by \(h_\phi,h'_\phi,q_{H,\phi}\).
The inverse rows recover the corresponding sphere point first:
\[
 \begin{aligned}
 h&=a_\phi^{-1}h_\phi a_\phi,&
 q_H&=e^{-h\Sigma_{\rm Cox}\phi/2}a_\phi^{-1}q_{H,\phi}b_\phi^{-1},\\
 h'&=b_\phi h'_\phi b_\phi^{-1},&
 q_H&=a_\phi^{-1}q_{H,\phi}b_\phi^{-1}e^{-h'\Sigma_{\rm Cox}\phi/2}.
 \end{aligned}
\]
Writing \(\rho_\phi\) for the diagonal reference action,
the action on the transported link is
\(\mathcal D_i\rho_\phi\mathcal D_i^{-1}\), with inverse
\(\mathcal D_i\rho_\phi^{-1}\mathcal D_i^{-1}\).
All full coefficients are evaluated at the source of their arrow.
The lemma supplies equivariance of \eqref{iv:k104:eq:fan-link}
and the complete periodic seam, including the middle factor,
both endpoint signs and all parameter derivatives.
The actions have domain \(S^2\times S^3\).
The common boundary comparison is the restriction of the
separate disc-product map \(T\) in
\eqref{iv:cox:eq:exterior-map}; its inverse is
\((y,q_H)\mapsto(q_Hyq_H^{-1},q_H)\) on
\(D^3\times S^3\). The lemma supplies its smoothness and
positive orientation.
The fixed complex-meridian reset on a quaternion is
\[
 x_0+ix_1+\mathbf jx_2+\mathbf kx_3
       \longmapsto x_0+ix_1+\mathbf jx_2-\mathbf kx_3.
\]
It is involutive and reverses quaternion multiplication.
Applying it to both base and normal factors has real
determinants \(-1,-1\), preserves their product orientation
and extends through \(D^3\times D^4\). Thus these are the
complete link and reset maps of the
\hyperref[iv:k102:part:cox]{Cox construction} and
\hyperref[iv:k102:part:target]{target construction} in
\cref{night:P3K.102}.

For a word step, the receiving annular map is
\(\Phi_\alpha\chi_P^{-1}\), and the cap map is identity.
Its composition with \(\chi_P\) is exactly \(\Phi_\alpha\).
Consequently the full square
\begin{equation}\label{iv:k104:eq:fan-cap}
 (\Phi_\beta\chi_P^{-1})\chi_P
      =A^{k_0}B^{j_{\alpha\beta}}\Phi_\alpha
\end{equation}
and its reversed square retain every source and line factor
of \eqref{iv:k104:eq:HC.19}. The identity holds on the whole
ordinary collar, so its derivatives identify all normal jets.
On a four-sector endpoint it carries \(W=A^4B^J\) and
\(W^{-1}=B^{-J}A^{-4}\) with no alteration of \(n,d_0\),
\(R_\lambda\) or the integer cochain. The physical connection
and tangent transgression therefore have exactly the source
and derivative prisms of
\hyperref[iv:k102:part:prisms]{the complete prism calculation}
in \cref{night:P3K.102}. Its unique target solution and inverse
reset act on the same free groups and selected native products.

Column interchange fixes each unordered triangle of the fan.
The cyclic matrix
\(\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\)
sends \((v,w)\) to \((w-v,-v)\), with inverse its square;
its cube is the identity. The two triangles are the old
triangles translated by \(-v\) and \(-2v\).
The map \(-I\), its own inverse, exchanges them after
translation by \(-v-w\). Each translation \((a,b)\) is
the full period \(H^aB^b\), inverse \(B^{-b}H^{-a}\).
These maps also satisfy \eqref{iv:k104:eq:fan-cap}.
The terminating subtraction of the two positive first
coordinates, proved in
\hyperref[iv:k102:part:fan-identity]{the finite fan reduction},
therefore reaches a vertical basis for every unimodular input,
including determinant minus one. Reversing its word uses
the full source, Cox, normal and cap maps just specified.

Starting with \eqref{iv:k104:eq:HC.29}, this is precisely the
entire integer system of \cref{night:P3K.102}. Its affine
prism map and inverse in
\eqref{iv:k102:eq:IF.41}--\eqref{iv:k102:eq:IF.45} give
\begin{equation}\label{iv:k104:eq:HC.30}
 S(P)=\frac23\bigl(S_6(P)+1\bigr)-(x^2+xy+y^2),
 \qquad[\Sigma(P)]=[S(P)]_{28},\qquad (x,y)^t=P^{-1}e_2 .
\begingroup\let\label\SeriesNormalLabel
\label{iv:k104:eq:SN.27}
\endgroup
\end{equation}
The inverse scalar formula is
\(S_6(P)=\frac32(S(P)+x^2+xy+y^2)-1\).
The full inverse on the variation and derivative data is the
one in that same affine prism map. The quantity
\(x^2+xy+y^2=(w_0^2+w_1^2+w_2^2)/2\), with
\(w=(x,y,-x-y)\), is preserved by all the identical-fan
maps above.

The first term of \eqref{iv:k104:eq:HC.30} is even by
the integral prism comparison. Primitivity of \((x,y)\)
makes its quadratic term odd, by checking the three nonzero
pairs modulo two. Every return is therefore odd.
The fourteen explicit directed words in
\hyperref[iv:k102:part:affine]{the image calculation} of
\cref{night:P3K.102} retain the same target systems and
full cap square \eqref{iv:k104:eq:fan-cap} here.
They give all fourteen odd residues for every reduced cap,
both norm signs, each finite character and the entire
prescribed annular reference.
\end{proof}

\subsection{Selected-infinity returns with good caps}\label{iv:sec:k105-remainder}
\begin{theorem}[Selected-infinity returns with good caps]\hypertarget{tag-02TB}{}\label{night:P3K.105}
\StatementRecord{night:P3K.105}{proved}{02TB}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3K.102}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.98}, \SeriesRef{night:P3K.101}, \SeriesRef{night:P3K.104}; \cite[Theorem 3.5 and equations (3.7)--(3.8), pp.~8--9]{AtiyahBott1984}}

For the original marked E6 source
\[
 y_o^2=x_o^3+r x_o^2+t_o x_o+t_o^2,\qquad G=(0,t_o),\qquad
 r=\frac{\epsilon^2(3\epsilon^2-2)}{(1-3\epsilon^2)^2},
\]
keep the point line \(M_2\), source translation by \(-3G\),
the ordered selected node, and one positive full epsilon turn.
For every good cap \(m=3l\), \(l\ge1\), either norm \(n=\pm1\),
each finite character and the entire annular reference,
the fixed-scalar return is constructed on every selected lattice
fan. The original scalar is fixed in the common strict-contraction
range of the given datum and the cubic reference. The initial
physical Jin pair and native free pair are
\[
 (k_M,\ell_M)=(-4,8),\qquad (\mu,\nu)=(2,-6).
\]
On the vertical fan \(T_j\) these are
\[
 (k_{M,j},\ell_{M,j})=(-4-12j(j-1),8),\qquad
 (\mu_j,\nu_j)=(2,-6-12j(j-1)).
\]
For \(P\in{\rm GL}_2(\mathbb Z)\), put
\((x,y)^t=P^{-1}(0,1)^t\). The complete directed algorithm of \cref{night:P3K.102} applies, with exact value and class
\[
 S(P)=\frac23\bigl(S_6(P)+1\bigr)-(x^2+xy+y^2),\qquad
 [\Sigma(P)]=[S(P)]_{28}.
\]
Here \(S_6\) is the full integer algorithm of \cref{night:P3K.71} on the same
canonical basis, through the explicit affine morphism \eqref{iv:k102:eq:IF.41}--\eqref{iv:k102:eq:IF.45}.
The exact image is all fourteen odd residues. The construction uses
the three chronological source maps, the genuine point and full
theta frames, both root Cartier corrections, every scalar and
finite character, the full annular cochain and both closing
directions.
\end{theorem}
\begin{proof}
We write \(\Delta=1-3\epsilon^2\) throughout; the ordinary and
root-chart coordinates use \(d=\Delta=d_e\), with inverse
\(\Delta=d\) or \(\Delta=d_e\) on their respective domains.
On annular sectors the logarithm coordinate is \(\vartheta_\alpha\),
with dictionary \(\vartheta_\alpha=s_\alpha\) and
\(s_\alpha=\vartheta_\alpha\). At the two remaining finite source
points we use \((\Xi_i,\upsilon_i)=(X_i,\zeta_i)\), with inverse
\((X_i,\zeta_i)=(\Xi_i,\upsilon_i)\). These are identity maps on
the displayed source points; the line-chain coordinates remain \(X_j,Y_j\).

Start with the datum \((M_a,b;m,n)=(M_2,3;3,1)\),
with its prescribed finite character, scalar root and complete annular
reference. The original scalar is fixed in a common strict-contraction
range for the compact charts below. The loop is one positive full
\(\epsilon=w^{-1}\) turn; the original selected height is retained.
All characteristic evaluations below are obtained from the \(M_2\)
source, line and normal maps displayed in this proof.

\paragraph{The ordinary source and point line.}
\phantomsection\label{iv:k105:part:ordinary}

Put \(\Delta=1-3\epsilon^2\), \(\zeta=\epsilon^2\). The full source map is
\begin{equation}\label{iv:k105:eq:MB.1}
\begin{gathered}
 y^2=x^3+(3\epsilon^2-2)x^2+\Delta t x+\epsilon^2t^2,
 \qquad G=(0,\epsilon t),\\
 x_o=\epsilon^2\Delta^{-2}x,\quad y_o=\epsilon^3\Delta^{-3}y,
 \quad t_o=\epsilon^4\Delta^{-3}t,
 \quad r=\epsilon^2(3\epsilon^2-2)\Delta^{-2},\\
 t_c=\epsilon^4(1-\epsilon^2)\Delta^{-3},\quad
 q_o=t_o-t_c=\epsilon^4\Delta^{-3}\bigl(t-(1-\epsilon^2)\bigr).
\end{gathered}
\end{equation}
It carries the cubic, O, G and both ordered selected node branches.

On the common punctured domain the inverse is
\[
 (x,y,t)=(\epsilon^{-2}\Delta^2x_o,
          \epsilon^{-3}\Delta^3y_o,
          \epsilon^{-4}\Delta^3t_o).
\]
Substitution multiplies the native cubic equation by
\(\epsilon^6\Delta^{-6}\); substituting the inverse gives the
reciprocal factor. The maps therefore carry the marked sections and
the two branches with their orders, and their resolved chart
extensions are obtained by the same pullbacks of the defining ideals.

On the original source set
\[
 s_0=1/4-r,\quad f_2(p)=\frac{y_o-t_o-x_o/2}{x_o-s_0},\qquad
 T(p)=p-G,
\]
\begin{equation}\label{iv:k105:eq:MB.2}
 k=(y_o+t_o)/x_o,\quad x'_o=k^2-r-x_o,\quad
 y'_o=t_o-kx'_o .
\end{equation}
The inverse uses the chord to \(+G\):
\(k_+=(y_o-t_o)/x_o\), \(x_o^+=k_+^2-r-x_o\),
\(y_o^+=-t_o-k_+x_o^+\). Substituting either composition and
the full cubic gives the identity. Both directions extend through
the two original source resolution charts of
\((y_o-t_o-x_o/2)(y_o+t_o+x_o/2)=x_o^2(x_o-s_0)\).
Here \(s_0\) is a unit. The full source arrow in this datum is
\(T^3\), the three chronological compositions of \eqref{iv:k105:eq:MB.2}. Its
point-line coefficient and selected suspension are
\begin{equation}\label{iv:k105:eq:MB.3}
 B_{2,3}(p)=f_2(p)f_2(T^3p)f_2(Tp)^2f_2(T^2p)^2,
 \qquad B_o=\lambda\frac{q_o}{t_o^3}B_{2,3}.
\end{equation}
This is \eqref{iv:eq:K96:EX1}--\eqref{iv:eq:K96:EX2} of \cref{night:P3K.96}, derived from the typed tensor map
\(f_2^{-1}:M_2\to M_1^{\otimes2}\). The six factors and all
their source targets are part of \eqref{iv:k105:eq:MB.3}. The finite \(I_2\) component
orders are three and three; the indicated selected factor cancels
that whole fibre, leaving exactly the selected whole zero.

On the complementary ordinary cover
\begin{equation}\label{iv:k105:eq:MB.4}
\begin{gathered}
 \epsilon=\chi\sigma,\qquad a_2=(3\epsilon^2-2)\chi^2,\\
 \bar Y^2=\bar X^3+a_2\bar X^2+\Delta\bar X+\sigma^2,\\
 (x_o,y_o,t_o)=(\sigma^2\Delta^{-2}\bar X,
       \sigma^3\Delta^{-3}\bar Y,\sigma^4\Delta^{-3}),\qquad
 H=1-\chi^4(1-\epsilon^2).
\end{gathered}
\end{equation}
Write \(\bar T\) for \eqref{iv:k105:eq:MB.2} in this curve and put
\(\rho_{2,p}=(\tau-\tau(2G))/\tau\) at O, with the canonical
point section on its complement.

Here \(\tau=-\bar X/\bar Y\) is the local O parameter and
\(\sigma_2\) denotes the canonical meromorphic section of \(M_2\)
with divisor \([2G]-[O]\). The genuine local frame is
\(\sigma_2/\rho_{2,p}\); recovering the canonical meromorphic
coefficient from the genuine coefficient multiplies by
\(\rho_{2,p}^{-1}\).
 The genuine coefficient is
\begin{equation}\label{iv:k105:eq:MB.5}
 \mathcal B_2^{\rm pt}(p)
  =\sigma^{-6}\bar B_{2,3}(p)
        \frac{\rho_{2,\bar T^3p}}{\rho_{2,p}},\qquad
 B_o^{\rm pt}=\lambda H\sigma^4\mathcal B_2^{\rm pt}.
\end{equation}
The complete divisor of \(\bar f_2\) is
\(2[G]-[2G]-[O]+[\sigma=0]\). Translating all four factors
in \eqref{iv:k105:eq:MB.3} with multiplicities \(1,1,2,2\) gives
\([2G]+[3G]-[5G]-[O]+6[\sigma=0]\).
The source/target genuine-frame ratio in \eqref{iv:k105:eq:MB.5} cancels the four
horizontal terms. Dividing by \(\sigma^6\) cancels the vertical
term. Thus \eqref{iv:k105:eq:MB.5} and its inverse extend as nonzero maps on both
point-section charts, including their intersections with the
central divisor. The exact central tangent limits give coefficient
64. The genuine coefficient and the meromorphic coefficient are related by
the displayed source and target Cartier generators.

For an explicit computation of the constant, on the complementary source put
\[
 b=\frac{\Delta}{2\sigma},\qquad
 X(2G)=b^2-a_2=\frac{s_0\Delta^2}{\sigma^2},\qquad
 \bar f_2=\frac{\bar Y-\sigma-b\bar X}{\bar X-X(2G)}.
\]
Then \(f_{2,o}=(\sigma/\Delta)\bar f_2\). The selected factor is
\(\Delta^6\sigma^{-8}H\), so the six Miller factors give precisely
\(\sigma^{-2}H\bar B_{2,3}\), the coefficient in \eqref{iv:k105:eq:MB.5} before its
point-frame conjugation. On the O and T graph charts below,
\[
 \sigma\bar f_2\big|_{O:p}=\frac{2}{p(p-2)},\qquad
 \sigma^{-3}\bar f_2\big|_{T:z}=2(z-1)^2.
\]
The chronological values at \(p,p-1,p-2,p-3\), with multiplicities
\(1,2,2,1\), yield
\[
 \sigma^{-6}\bar B_{2,3}\big|_{O:p}=64\frac{p-2}{p},\qquad
 \sigma^{-6}\bar B_{2,3}\big|_{T:z}=64\frac{z-3}{z-5}.
\]
At O the source Cartier generator is \((p-2)/p\), and the target
T generator is one; at T the source generator is one and the target
O generator is \((z-5)/(z-3)\). Their ratios give 64 in both
genuine frames. At a zero or pole these equalities are equalities
between the corresponding invertible modules, using their stated
generators. Their inverse morphisms use the reciprocal coefficients
at the inverse source point.

\paragraph{The three-step section graph.}
\phantomsection\label{iv:k105:part:graph}

At O use \(\eta=-\bar X/\bar Y\), \(U=\eta^2\bar X\), with
\[
 1=U+a_2\eta^2+\Delta\eta^4/U+\sigma^2\eta^6/U^2,\qquad U(0)=1.
\]
The two graph charts are \(\eta=\sigma p\) and \(\sigma=\eta v\),
with \(p=v^{-1}\). Their original source arrows are
\[
 (x_o,y_o,t_o)=
 \left(\frac{v^2U}{\Delta^2},-\frac{v^3U}{\Delta^3},
       \frac{\eta^4v^4}{\Delta^3}\right),
 \qquad (u_o,v_o)=\left(\frac{\eta^4v^2}{\Delta U},
                         -\frac v\Delta\right),
 \quad \tau_o=\Delta p.
\]
The first two expressions are the blowdown and its resolved coordinates;
recover \(\sigma=\eta v\), and on the other chart recover
\(\eta=\sigma p\), \(v=p^{-1}\). These are the complete
\hyperref[iv:k101:part:cartier]{source and Cartier graph maps} of
\cref{night:P3K.101}. At T,
the identity
\((\bar X,\sigma\bar Y,\sigma^2)=(\bar Y,\sigma)^2\)
gives the quadratic-Veronese graph; use
\(\bar Y=\sigma z,\bar X=\sigma^2A\) and its reciprocal chart.
Their equation is
\(z^2=\sigma^4A^3+a_2\sigma^2A^2+\Delta A+1\).

The reciprocal chart is
\[
 \sigma=\bar Yv,\quad \bar X=\bar Y^2C,\quad
 1=\bar Y^4C^3+a_2\bar Y^2C^2+\Delta C+v^2,
 \qquad (u_o,v_o)=\left(\frac{v^2}{\Delta C},
                         \frac v{\Delta C}\right).
\]
On their overlap \(z=v^{-1}\), \(A=z^2C\), with inverse
\(v=z^{-1}\), \(C=A/z^2\). The source equations give the
extensions wherever a displayed denominator changes chart.

The one-step chord lift is
\[
 \frac{\bar X'}{\sigma^2}
   =\frac{\Delta p^2-2p}{U}+\frac{2\sigma^4p^4}{U^2},\qquad
 \frac{\bar Y'}\sigma
   =1+\frac{\bar X'}{\sigma^2p}
             -\frac{\sigma^2p^2\bar X'}U.
\]
It is obtained by substituting \(\bar X=U/(\sigma^2p^2)\),
\(\bar Y=-U/(\sigma^3p^3)\) into the chord to \(-G\).
The inverse is the chord to \(+G\) from \eqref{iv:k105:eq:MB.2} in these same
coordinates, followed by the displayed inverse graph map. In particular it sends
O:p to T:\(p-1\), and T:z to O:\(z-1\) at \(\sigma=0\).
Composing its full analytic formulas three times gives
\begin{equation}\label{iv:k105:eq:MB.6}
 O:p\longmapsto T:p-3,\qquad T:z\longmapsto O:z-3.
\end{equation}
On the reciprocal graph overlap write its complete coefficient as
\begin{equation}\label{iv:k105:eq:MB.7}
 (\eta,v)\longmapsto(\eta c_3,v/c_3),\qquad
 c_3=c_1(p)c_1(\bar Tp)c_1(\bar T^2p),
 \qquad c_3|_{\eta=0}=1-3v.
\end{equation}
Each factor is evaluated at its intermediate point. On
the dense reciprocal overlap the three central factors are
\(1-v,(1-2v)/(1-v),(1-3v)/(1-2v)\). Their product is
\(1-3v\); the p-chart \eqref{iv:k105:eq:MB.6} gives the extension at every omitted
intermediate point. The inverse is the three reverse source
chords. The single suspension covers their threefold source composite;
\eqref{iv:k105:eq:MB.3} contributes the selected factor only once.

The point frame on this graph is
\begin{equation}\label{iv:k105:eq:MB.8}
 e_{2,p}=\sigma_2/\rho_{2,p},\qquad
 \rho_{2,p}=(p-c_2)/p=1-c_2v,
 \quad c_2=\tau(2G)/\sigma,
 \quad c_2|_{\sigma=0}=2.
\end{equation}
Its inverse Cartier generator is retained through \(p=0,c_2\).
In these frames \eqref{iv:k105:eq:MB.5} has coefficient 64 on the complete central
graph. In canonical meromorphic coefficients it is instead
\(64(p-2)/p\) on O and \(64(z-3)/(z-5)\) on T. These exact
ratios specify the two horizontal endpoint arrows.

The ordinary line chain is
\begin{equation}\label{iv:k105:eq:MB.9}
 X_jY_j=\sigma,\quad V=\sigma^jX_j,
 \quad B:(p,j,X_j,Y_j)\mapsto
 (\bar T^3p,j+4,\mathcal C X_j,\mathcal C^{-1}Y_j),
 \quad\mathcal C=\lambda H\mathcal B_2^{\rm pt}.
\end{equation}
The residual quarter action is
\((\chi,\sigma,X_j,Y_j)\mapsto
(i\chi,-i\sigma,i^jX_j,i^{-j-1}Y_j)\), with the
source action \((\bar X,\bar Y)\mapsto(-\bar X,-i\bar Y)\).
It fixes \eqref{iv:k105:eq:MB.8} and commutes with \eqref{iv:k105:eq:MB.9}. The two source copies remain
distinct: \((C,j)\mapsto(\operatorname{other}C,j+4)\) has two
orbits for each residue \(j\bmod4\).

The inverse period first applies the three reverse chords and then sends
\((j+4,X',Y')\) to \((j,\mathcal C^{-1}X',\mathcal CY')\),
where \(\mathcal C\) is evaluated at that recovered source point.
The inverse quarter map is
\[
 (\chi,\sigma,\bar X,\bar Y,X_j,Y_j)\longmapsto
 (-i\chi,i\sigma,-\bar X,i\bar Y,i^{-j}X_j,i^{j+1}Y_j).
\]
Both compositions are the identity, preserve \(X_jY_j=\sigma\),
and carry the full Cartier generator in \eqref{iv:k105:eq:MB.8}.

\paragraph{The selected and finite-quotient charts.}
\phantomsection\label{iv:k105:part:atlas}

At the selected source collar take the full Tate coordinate
\(q=Q=\kappa H\), the chosen lift P of G and the point-theta
coordinate \(V_\theta=f_{P^2}v_M\). Its exact periods are
\[
 h:(Z,V_\theta)\mapsto(qZ,P^2V_\theta),\qquad
 B:(Z,V_\theta)\mapsto(P^{-3}Z,
       \lambda\sigma^4H\beta_2 V_\theta),
\]
\begin{equation}\label{iv:k105:eq:MB.10}
 \psi_2=f_{P^2}/\rho_{2,p},\qquad
 \beta_2=\mathcal B_2^{\rm pt}\frac{\psi_2(\bar T^3p)}{\psi_2(p)}.
\end{equation}
This keeps the full theta functions. In particular the two normal
products are \(UV=\sigma^4xy\), \(xy=q\), and in a section graph
\(UV=\eta^4v^4q\). Use all six and nine ordered-factor charts,
and the 38-cone common refinement of the grouped and
alternating orders. It gives 238 ordinary quotient charts and
39 selected charts. For any regular cone matrix N their physical
weights are exactly \(N^{-1}(0,0,0,1)^t\).

For an ordered product \(UV=f_1\cdots f_N\), the chart with pivot
\(f_r=s_rt_r\) is
\[
 U=s_r\prod_{h<r}f_h,\qquad V=t_r\prod_{h>r}f_h.
\]
The full source and period maps below give \(f_h'=a_hf_h\)
and \(U'=cU\), with their complete source functions. Their chart map is
\[
 s_r\longmapsto\frac{c}{\prod_{h<r}a_h}s_r,
 \qquad
 t_r\longmapsto\frac{a_r\prod_{h<r}a_h}{c}t_r.
\]
The inverse uses the reciprocal multipliers at the recovered source
point. Thus every factor, including each repeated \(\sigma\), has
its own source/target map before the products are taken.

Here is a deterministic construction of the common fan used below.
In the valuation lattice of \((\eta,v,V)\), write
\((a,b,c)=(\operatorname{ord}\eta,\operatorname{ord}v,\operatorname{ord}V)\).
On the section \(a+b=1\), superimpose the eight alternating and
eight grouped triangles with rays \(A_j=(1,0,j)\),
\(C_j=(0,1,j)\), \(0\leq j\leq4\). The alternating cones are
\((C_j,A_{j+1},A_j)\), \((A_{j+1},C_{j+1},C_j)\), \(0\leq j<4\);
the grouped ones are \((A_j,A_{j-1},C_0)\), \((A_4,C_j,C_{j-1})\),
\(1\leq j\leq4\).
Their 26 intersection polygons have 23 vertices and total area four.
Insert every collinear boundary vertex, start at the least vertex in
lexicographic order, and remove the available ear whose middle vertex
is least in that order. This gives 34 cones, thirty of determinant one
and four of determinant two. The stellar rays \((2,1,7)\),
\((1,2,5)\) give the 38 regular cones.

Cone each of these with \(E=(4,1,0,0)\) in the ordinary quotient
lattice. At each step choose the lexicographically first nonregular
positively oriented cone. Enumerate its inverse-matrix residue group;
choose its primitive positive ray by the ordered key
\((\max q_i,\sum q_i,\text{ray},(q_i))\), and subdivide every
support cone and every image under the period in \eqref{iv:k105:eq:MB.11} lying in the
closed fundamental region. The 52 steps give 238 regular cones.
Applied to the eight alternating parents alone, the same construction
has fourteen steps and 52 native ordinary cones. Embedding the 38
common cones in the selected lattice, adjoining \(Q_0=(0,0,1,0)\),
and adding \((A_4,C_4,Q_0,Q_1)\), \(Q_1=(0,0,1,1)\), gives
the 39 selected cones. The inverse character matrix gives each dense
torus inverse; the parent invariant monomials have nonnegative integral
exponents, so they extend to the full charts. The proper modification
records the corresponding projective monomial ratios. Its inverse
on the common dense torus is the inverse matrix just specified.

Here is the full coefficient map, which specifies this atlas for
the \(M_2\) datum. In the ordinary quotient characters
\((\chi^4,\chi\eta,v,V)\), the period ray map is
\begin{equation}\label{iv:k105:eq:MB.11}
 T_B=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&0\\-1&4&4&1\end{pmatrix}.
\end{equation}
From a source cone N to a target cone \(N'\), its full character
matrix is \((N')^{-1}T_BN\). Its two unit columns are
\((N')^{-1}(0,1,-1,0)^t\) for the full \(c_3\), and
\((N')^{-1}(0,0,0,1)^t\) for the full \(\mathcal C\).
In the selected coordinates \((\eta,v,q,V)\), the period is
\(V\mapsto V+4\eta+4v+q\). Its full source unit vector is
\((1,-1,0,0)^t\), since the source arrow is
\((\eta,v)\mapsto(c_3\eta,c_3^{-1}v)\); the Hom coefficient
is \(\lambda\beta_2/\kappa\). Multiplication by \((N')^{-1}\)
gives both selected chart unit columns. The exact interface is
\begin{equation}\label{iv:k105:eq:MB.12}
 k=4j+r-1,\qquad
 X_k=\psi_2^{-1}q^j s_r,\qquad Y_k=\psi_2q^{-j}t_r.
\end{equation}
Every \(q^j\) remains a monomial through \(q=0\). These equations
and \eqref{iv:k105:eq:MB.10} prove the complete period square on every parent face.
The projective factor ratios give the proper common refinement;
the two inverse cone-character maps carry all higher unit terms
and their normal derivatives.

Explicitly, for source and target character vectors \(z,z'\), put
\(E=(N')^{-1}T_BN\), \(a=(N')^{-1}(0,1,-1,0)^t\),
\(b=(N')^{-1}(0,0,0,1)^t\). The full ordinary arrow is
\[
 z'_i=c_3^{a_i}\mathcal C^{b_i}\prod_h z_h^{E_{ih}},
 \qquad
 z_h=\prod_i\left(z'_ic_3^{-a_i}\mathcal C^{-b_i}\right)^{(E^{-1})_{hi}}.
\]
The units on the second line are evaluated after the inverse three-chord
source map. The selected formula uses its displayed period matrix,
\((1,-1,0,0)^t\) and \(\lambda\beta_2/\kappa\) in the same
positions. Multiplying the two exponent matrices and the two unit
columns proves both compositions. In \eqref{iv:k105:eq:MB.12} the inverse is
\(s_r=\psi_2q^{-j}X_k\), \(t_r=\psi_2^{-1}q^jY_k\).
The displayed generators give these inverse arrows between
the invertible modules at the boundary divisors.
 These full coefficient arrows define the \(M_2\) atlas used in the fixed-normal calculation.

On the central selected disc P is the unit two-torsion branch
with limit \(-1\). Since \(P^2=Q^h\), its zero valuation gives
\(h=0\) and hence \(P=-1\). Thus \(P^2=1\) with source index zero. On the O graph write \(\tau=\sigma p\),
\(\tau(2G)=\sigma c_2\), and \(Z-1=\tau u(\tau)\).
The full ratio \(f_{P^2}/\rho_2\) is the product of the divided
difference \((Z(\tau)-Z(\tau(2G)))/(\tau-\tau(2G))\),
\(\tau/(Z(\tau)-1)\), and the remaining theta product divided
by \(P^2\). At \(\sigma=0\) the first two units cancel and
the last is one. This proves \(\psi_2=1\) through both point
charts by those analytic divided differences.

The native finite source graph is the
\hyperref[iv:k101:part:IA.4]{\(I_2\) source resolution} of
\cref{night:P3K.101},
with \(\eta_e=\chi\eta\), \(\epsilon=\chi\sigma\), and the full
chain map
\begin{equation}\label{iv:k105:eq:MB.13}
 X_j=\chi^jA_j,\qquad Y_j=\chi^{-j-1}B_j,
 \qquad A_jB_j=\epsilon.
\end{equation}
The two point Cartier ratios coincide because their numerator
and denominator both multiply by \(\chi\). The full source
translation here is again the composition of three of its full chord
arrows, on all target charts.

In its original affine coordinates \(a=x/t\), \(b_0=y/t\),
\[
 b_0^2=ta^3+(3\epsilon^2-2)a^2+\Delta a+\epsilon^2,
 \qquad (a,\epsilon b_0,\epsilon^2)=(b_0,\epsilon)^2.
\]
Its two charts are \(b_0=\epsilon z\), \(a=\epsilon^2C\)
and their reciprocal graph chart. Together with
\(b_{0,e}=\chi\bar Y\), \(\eta_e=\chi\eta\), they give
the original-coordinate arrows. The inverse line maps in \eqref{iv:k105:eq:MB.13} are
\(A_j=\chi^{-j}X_j\), \(B_j=\chi^{j+1}Y_j\).
The equality \(A_jB_j=\epsilon\) follows from
\(X_jY_j=\sigma\); the point Cartier quotient is unchanged
because both its defining source functions acquire \(\chi\).

At the remaining two central two-torsion points the single chord
has the full triangular source map \eqref{iv:k101:eq:ASI.2}. Its threefold composite
preserves the same odd fixed ideal, as does its inverse.
If its complete ideal matrix is M, the blowup/quotient arrow is
\(\rho'=\rho(Mz)_\beta^2\),
\(z'_\gamma=(Mz)_\gamma/(Mz)_\beta\), with the entire neutral
line coefficient. This is the \(M_2\) lift through the two
\(\mu_2\) quotient resolutions. Its residual period is
\(\gamma^{-1}B\). The four nodes are the endpoints of the two odd chain pairs 1/2 and 3/4.

The following coefficient matrix completes the finite quotient atlas at
the two remaining central two-torsion points. It keeps all three
source steps and the single suspension period separate.

\paragraph{The source composite at the remaining finite points.}
\phantomsection\label{iv:k105:part:finite-source}

Write \((\Xi_i,\upsilon_i)\), \(i=0,1,2,3\), for the successive
points of the chord \(p\mapsto p-G\) in \eqref{iv:k101:eq:ASI.2}. The
base functions \(\chi,\sigma,\Delta\) are unchanged. All \(\Xi_i\)
are nonzero on these charts. Define \(r_i=\Xi_{i+1}/\Xi_i\).
Then each complete source equation is
\begin{equation}\label{iv:k105:eq:MI.1}
 \Xi_{i+1}=\frac{\Delta}{\Xi_i}+\frac{2\sigma(\upsilon_i+\sigma)}{\Xi_i^2},
 \qquad \upsilon_{i+1}=-r_i\upsilon_i+(1-r_i)\sigma .
\end{equation}
Multiplying the three triangular coefficient matrices gives
\begin{equation}\label{iv:k105:eq:MI.2}
 \upsilon_3=K_3\upsilon_0+S_3\sigma,\qquad
 K_3=-\frac{\Xi_3}{\Xi_0},\quad
 S_3=1-2\frac{\Xi_3}{\Xi_2}+2\frac{\Xi_3}{\Xi_1}-\frac{\Xi_3}{\Xi_0}.
\end{equation}
Every ratio is evaluated at its stated intermediate source point.
The inverse is the three reverse chords, so this is an invertible
source arrow. At either central point \(\Xi_0=\pm i\), the
successive values alternate between \(i\) and \(-i\). Thus
\(K_3=1,S_3=6\). The full source mixing is retained by \eqref{iv:k105:eq:MI.2}.

\paragraph{The complete finite-normal quotient map.}
\phantomsection\label{iv:k105:part:finite-normal}

In the line-chain chart \(X_jY_j=\sigma\), put
\(e_j=(-1)^{j+1}\). For odd j write \(W=X_j,u=Y_j\);
for even j write \(W=Y_j,u=X_j\). The involution-fixed ideal
is exactly \((\chi,\upsilon_0,W)\), and \(\sigma=Wu\).
Let \(\mathcal C=\lambda H\mathcal B_2^{\rm pt}\) be the
full genuine coefficient of \eqref{iv:k105:eq:MB.5} and \eqref{iv:k105:eq:MB.9}. The complete period
to chain index \(j+4\) is
\begin{equation}\label{iv:k105:eq:MI.3}
 \begin{pmatrix}\chi'\\\upsilon'\\W'\end{pmatrix}
 =M_j\begin{pmatrix}\chi\\\upsilon_0\\W\end{pmatrix},\qquad
 M_j=\begin{pmatrix}1&0&0\\0&K_3&S_3u\\0&0&\mathcal C^{e_j}\end{pmatrix},
 \qquad u'=\mathcal C^{-e_j}u.
\end{equation}
This preserves \(Wu=\sigma\), and its inverse uses
the inverse source composite and inverse genuine line map.

At that recovered source point the entire inverse ideal matrix is
\[
 M_j^{-1}=\begin{pmatrix}
 1&0&0\\0&K_3^{-1}&-K_3^{-1}S_3u\mathcal C^{-e_j}\\
 0&0&\mathcal C^{-e_j}
 \end{pmatrix},\qquad u=\mathcal C^{e_j}u'.
\]
Multiplication in either order gives the identity, including the
off-diagonal source term. Its coefficients are evaluated before
forming the matrix; the inverse source is the three reverse chords.

The physical weights of \(W,u\) are \((e_j,-e_j)\), so the
off-diagonal term \(S_3uW\) has weight zero as required.
The quarter action and its inverse are the original phases
\((1,-1,j,-j-1)\) on \((\chi,\upsilon,X_j,Y_j)\); j changes
by four in \eqref{iv:k105:eq:MI.3}, leaving each phase unchanged. The residual
period on a chosen representative of the exchanged two source
points is the full \(\gamma^{-1}B\), including those phases.

On the chosen representative its complete map is obtained by composing
\(M_j\) with the inverse quarter action at the target. Thus the
\(\chi\) and \(\upsilon\) rows acquire \(-i\) and \(i\),
respectively. For odd \(j\), the W row acquires \(i^{-j}\)
and the neutral row \(i^{j+1}\); for even \(j\) these two phases
are interchanged. Their product is \(i\), carrying \(Wu=\sigma\)
to the target \(\sigma'=i\sigma\). The inverse is the quarter
map followed by the full inverse period, namely \(B^{-1}\gamma\).
This gives the coefficient and inverse on each representative
of the two exchanged source neighbourhoods.

Blow up the displayed ideal, write its three odd coordinates
as \(w_i=t z_i\), and take the involution quotient
\(\rho=t^2\). Every coarse quadratic is
\(w_iw_k=\rho z_i z_k\). With \(L=M_jz\), the exact map
on the target-pivot chart is
\begin{equation}\label{iv:k105:eq:MI.4}
 \rho'=\rho L_\beta^2,\qquad
 z'_\gamma=L_\gamma/L_\beta,\qquad
 u'=\mathcal C^{-e_j}u.
\end{equation}
All entries of \(M_j\), including their full source dependence,
remain in this morphism and its inverse.

More precisely, recover the source point and neutral coordinate as
above, set \(K=M_j^{-1}z'\), and choose the original pivot \(a\).
Then
\[
 \rho=\rho'K_a^2,\qquad z_i=K_i/K_a.
\]
Since \(z_a=z'_\beta=1\), the forward formula gives
\(K=z/L_\beta\). Thus \(K_a=L_\beta^{-1}\), proving both
compositions on every pivot overlap. The invariant quadratic
coordinates \(w_iw_k=\rho z_iz_k\) recover the entire finite
quotient, and the inverse formula recovers every one of them.
 The adjacent chain
arrow is \(u'=1/u,W'=u^2W\). Its source-mixing term
\(uW\) becomes \(u'W'\), so the coefficient extends on both
ends of each stabilizer \(\mathbb P^1\), namely the pairs 1/2 and 3/4.
This proves the normal-ideal extension for the three-step
source map in the fixed-normal calculation.

\paragraph{The fixed normal bundles.}
\phantomsection\label{iv:k105:part:normal}

On a fixed component, differentiating a unit in \eqref{iv:k105:eq:MB.11} multiplies
a vanishing normal coordinate. Thus its normal coefficient is
the displayed unit and tangent monomial: the derivative
of the unit is multiplied by the zero normal coordinate. The only new central source unit is
\(c_3=1-3v\). Its full base arrow is the projective map
\begin{equation}\label{iv:k105:eq:MB.14}
 [p:1]\longmapsto[p-3:1],\qquad
 A_3=\begin{pmatrix}1&-3\\0&1\end{pmatrix}.
\end{equation}
The canonical homogeneous lift of this matrix on \(\mathcal O(-k)\)
has coefficient \((1-3v)^k\) in the reciprocal chart and the
corresponding p-chart coefficient one. These are precisely the
integer powers in \eqref{iv:k105:eq:MB.11}. They extend at \(p=0,1,2,3,\infty\)
through the displayed intermediate p-charts. This proves their
normal line-bundle transitions and their degree; the zero of
\(1-3v\) is retained in the change of base chart.

The other central Hom unit is \(64\lambda H\), with H retained
in the selected q charts. \eqref{iv:k105:eq:MB.12} has period block zero on the
four strict and fourteen compact surface representatives; the
internal chain label \(j=0,1,2,3\) is distinct from that block.
Together with the exact \(\psi_2=1\), this gives the finite-base
normal clutch, including the \(Q_0\) extension, on all those stars.

For clarity the resulting global bundles can be read directly.
The strict source is the quotient of
\(\bar Y^2=\bar X^3-2\chi^2\bar X^2+\bar X\), with source map
\(t_e=\chi^{-4},x_e=\chi^{-2}\bar X,y_e=\chi^{-3}\bar Y\).
Let \(L^4=\mathcal O(F)\) be the line whose frame transition is
\(e_\infty=\chi^{-1}e_{\rm fin}\). The source normals at O,T
have coefficient \(\chi^{-1}\); hence
\[
 O^2=T^2=-1/4,\quad OT=0,\quad LO=LT=1/4,\quad L^2=0.
\]
The raw strict normal map and its common-refinement map are
\[
 s=\chi^{j+1}s_e,\quad t=\chi^{-j-1}t_e,
 \qquad s_{\rm raw}=a^{3-j}n_+,\quad t_{\rm raw}=n_-.
\]
They give the normal lines
\begin{equation}\label{iv:k105:eq:MB.15}
 N_{+,j}=\mathcal I_{O+T}^{4-j}\otimes L^j,
 \qquad N_{-,j}=L^{-j-1}.
\end{equation}
The two characters are \(\chi^4,\chi^{-j-1}\). The \(A_3\) chains
and the \(A_1\) point corrections therefore have the same integral
degree vectors read by the \hyperref[iv:k101:part:SS.4]{strict-source wall relations} and \hyperref[iv:k101:part:FP.2]{finite-point calculation} of \cref{night:P3K.101}. The sign
map is retained: the section \(\chi\) of character one meets
the last \(A_3\) exceptional curve, so its boundary Chern class is
\(-1\) in the chosen \(\mathbb Z/4\) generator. The relative
rational lift is the inverse intersection matrix applied
to each integral degree vector. The preserved source-volume
map gives \(p_1=-24\) on the minimal source and the exact
crepant \(A_3\)/\(A_1\) comparisons.

More explicitly, the \(A_3\) intersection matrix, the negative-line degree
vectors at \(j=0,1,2,3\), and its inverse are
\[
 I_3=\begin{pmatrix}-2&1&0\\1&-2&1\\0&1&-2\end{pmatrix},
 \quad v_j=(1,0,0),(1,-1,1),(0,0,1),(0,0,0),
 \quad I_3^{-1}=-\frac14\begin{pmatrix}3&2&1\\2&4&2\\1&2&3\end{pmatrix}.
\]
The positive-line \(A_3\) vector is zero. The relative lift is
\(I_3^{-1}v_j\), with inverse obtained by multiplication by
\(I_3\). At an \(A_1\) point the chart
\((x,y,t)=(\rho,\rho z,\rho z^2)\) has exceptional matrix
\((-2)\). The odd normal section has relative square \(-1/2\);
it belongs to the negative line for even \(j\) and the positive
line for odd \(j\). Thus the strict-source rows are
\[
\begin{array}{c|rrrr|rr}
 j&a^2&ab&b^2&p_1&k_U&\ell_U\\\hline
 0&-2&2&-8&-24&12&30\\
 1&-2&3&-8&-24&13&28\\
 2&-2&3&-6&-24&11&26\\
 3&0&2&-4&-24&6&24
\end{array}
\]
Indeed, writing \(a=c_1(N_-)\), \(b=c_1(N_+)\), the three
squares before the relative corrections are
\(0\), \((j+1)(4-j)/2\), and
\(-(4-j)^2/2-j(4-j)\). Add \(2v_j^tI_3^{-1}v_j\)
to the first, and the specified \(A_1\) square to its odd line.
These give all entries of the table. The two isolated charts for each
odd-chain pair have weights \((2e,-e,-e,-e)\), \(e=\pm1\);
each contributes \((-1/2,-7/2)\). Their four points
therefore contribute \((-2,-14)\).

Every exceptional/refinement star uses the same source character
\(p=1/v\), native map \((t_e,\eta_e,v,V)
=(T_0^{-1},T_1,T_2,T_3)\), and the unit powers \eqref{iv:k105:eq:MB.11}.
For the four exceptional products the negative line has the
explicit coefficient \(v^{j+1}\) and hence is
\(\mathcal O(-1,-j-1)\); the positive line is trivial.
For the remaining ten stars and twelve p-curves, the complete
normal matrices are the inverse cone matrices of \eqref{iv:k105:eq:MB.11}--\eqref{iv:k105:eq:MB.13}.
For a curve star, pair its two endpoint cones and let \(w_i\) be
their common physical weights. If \(a_i^\pm\) are the normal
weights of any transverse auxiliary circle and \(t^\pm\) its
tangent weights, then \(t^+=-t^-\) and the degree is
\(d_i=a_i^+/t^++a_i^-/t^-\). This is the degree of the
transition obtained from the two inverse cone matrices: its forward
matrix is \(N_-^{-1}N_+\), and its inverse is \(N_+^{-1}N_-\).

For a surface star choose one reference cone. Its two tangent rows
\(Q\) and tangent columns \(R\) satisfy \(QR=I_2\), and \(Q\)
kills the two normal rays. For every chart subtract the reference
normal characters from its two normal rows, restrict by \(R\),
and evaluate them on the primitive tangent rays. This gives the
complete divisor vectors \(a,b\). Consecutive rays have determinant
one; their intersection matrix has adjacent entries one and diagonal
entry \(-\det(v_{i-1},v_{i+1})\). Consequently
\[
 a^2=a^tIa,\quad ab=a^tIb,\quad b^2=b^tIb,\qquad
 p_1=\boldsymbol1^tI\boldsymbol1-2\#\{v_i\}.
\]
These formulas specify every full normal transition and its inverse,
including the \(c_3\) and genuine Hom powers above. Completing the
ordinary fan adds sixteen \(v\)-face charts with
\(R_p=(0,1,-1,0)\), thirty-eight finite charts with
\(F_-=(-1,0,0,0)\), and four \((F_-,R_p,A_j,A_{j+1})\)
charts. The resulting 296 regular charts pair all forty curve stars
and complete all fourteen compact surface stars. The normal-degree
and characteristic evaluations below use this entire construction.

\paragraph{The relative fixed-normal formula.}
\phantomsection\label{iv:k105:part:localization}
Let \(u\) be the integral degree-two generator for the positive-hyperplane
line \(U\). Use the character \(e^{i\phi}\mapsto e^{iw\phi}\)
for weight \(w\), so its equivariant first Chern class is \(wu\).
For a fixed component \(F\) let \(a_i=c_1(N_i)\), with physical
weights \(w_i\ne0\), so the equivariant Euler class of its
complex normal bundle is \(\prod_i(a_i+w_iu)\). The localized
restriction and Thom pushforward satisfy
\(i_F^*i_{F*}\eta=e_T(N_F)\eta\). The relative-complement argument
and fixed-point pushforward formula of
\cite[Theorem 3.5 and equations (3.7)--(3.8), pp.~8--9]{AtiyahBott1984}
apply after the explicit map
\[
 H_T^*(W,\partial W;\mathbb Z)\longrightarrow
 H_T^*(W,\partial W;\mathbb Q)\otimes_{\mathbb Q[u]}
                                      \mathbb Q[u,u^{-1}].
\]
Extension through \(\mathbb Q\hookrightarrow\mathbb C\)
sends \(a\otimes z\) to \(za\) and gives the coefficient
field of the cited formula. The map \(a\mapsto a\otimes1\)
is injective on these rational vector spaces. The Euler factors,
restriction maps and Thom maps above are defined over \(\mathbb Q\),
so that formula gives their equality over \(\mathbb Q[u,u^{-1}]\).
For a normal boundary link the coefficient of \(u^{-1}\) is the
fibre integration over its circle quotient. Thus the two link numbers are
\begin{equation}\label{iv:k105:eq:MB.L1}
 k_U=\operatorname{coeff}_{u^{-1}}\int_F
          \frac{u^3}{\prod_i(a_i+w_iu)},\qquad
 \ell_U=\operatorname{coeff}_{u^{-1}}\int_F
     \frac{u\{p_1(TF)+\sum_i(a_i+w_iu)^2\}}
          {\prod_i(a_i+w_iu)}.
\end{equation}
This boundary formula follows by applying the Thom pushforward to the
normal disc bundle and using its outward radial boundary orientation.
The circle connection transgresses the same integral class \(u\);
on the free boundary its pullback is \(c_1(U)\), with the positive
projective meridian orientation fixed by the Hopf map below.
On a finite quotient chart, pullback to
the chart cover followed by integration multiplies by the covering
degree. Dividing by that degree gives the same formula, with
the full finite character retained in the normal bundle. This proves
the inverse-stabilizer factor used in the original quotient charts.

Expanding \eqref{iv:k105:eq:MB.L1} gives the separate formulas used here. A point with
four weights contributes
\[
 (k_U,\ell_U)=\left(\frac1{\prod w_i},
                         \frac{\sum w_i^2}{\prod w_i}\right).
\]
A curve with three normal degrees \(d_i=\int_Fa_i\) contributes
\begin{equation}\label{iv:k105:eq:MB.L2}
 k_U=-\frac{\sum_i d_i/w_i}{\prod_iw_i},\qquad
 \ell_U=\frac{2\sum_iw_id_i-(\sum_iw_i^2)(\sum_id_i/w_i)}
                  {\prod_iw_i}.
\end{equation}
A surface with weights \((-1,1)\) and roots \((a,b)\) contributes
\begin{equation}\label{iv:k105:eq:MB.L3}
 k_U=-\langle a^2-ab+b^2,[F]\rangle,\qquad
 \ell_U=-\langle p_1(TF)+a^2+2ab+b^2,[F]\rangle.
\end{equation}
The normal transition matrices above determine all the classes in these
expressions. For each complete surface star, the intersection-matrix
values also equal the sum of the local auxiliary-circle expressions
for three generic auxiliary circles; for each curve the two endpoint
expressions give the same integral degree. These are evaluations of
the two separate characteristic classes, before taking their Jin
combination.

\paragraph{The moving surface and its cap clutch.}
\phantomsection\label{iv:k105:part:moving}

The unchanged q-factor cone is
\(U=\eta^4v^4s_N,V=t_N,q=s_Nt_N\).
The source ideals \((Z-1,\sigma)\), \((Z+1,\sigma)\) are
the two exact O/T ideals of \eqref{iv:k101:eq:EI.79}. Their generator maps identify
the moving surface with
\(F=\operatorname{Bl}_{(O,0),(T,0)}(\mathbf P^1\times D)\),
including the complete \hyperref[iv:k101:part:moving-cap]{original-coordinate blowdown maps} of \cref{night:P3K.101}.
With \(P=-(1+\epsilon)/(1-\epsilon)\), the full \(M_2\) point arrow is
\begin{equation}\label{iv:k105:eq:MB.16}
 \phi_2=\frac{2\Delta}{(1+\epsilon)^2},\qquad
 H_o=\frac{\epsilon^{-2}\Delta}{2},\qquad
 V_{\rm pt}=\phi_2u_M,
 \quad V_{{\rm tensor},o}=H_oV_{\rm pt}.
\end{equation}
Here \(V_{\rm pt}\) is precisely the selected Tate point
coefficient \(V_\theta=f_{P^2}v_M\) of \eqref{iv:k105:eq:MB.10}. Writing
\(V_{\rm gen}=\rho_2v_M\) for the ordinary genuine coefficient,
the full directed square is
\begin{equation}\label{iv:k105:eq:MB.16a}
 V_{\rm gen}\ \xmapsto{\ \psi_2\ }\ V_\theta
      =\phi_2u_M\ \xmapsto{\ H_o\ }\ V_{{\rm tensor},o},
 \qquad \psi_2=f_{P^2}/\rho_2.
\end{equation}
Thus the q-factor normal below is taken after the complete
\eqref{iv:k105:eq:MB.12} point-to-theta arrow, and \(\phi_2\) is the entire
module-frame arrow from \(u_M\) to \(V_\theta\). The two point-frame coefficients
are related by this stated morphism on both point charts.
This follows from the divisor \(S-S_2\) and
\(f_{2,o}=(S+\rho^2)^2/(S-S_2)\). Its exceptional orders
are two and four, and neither is discarded.

To specify the source map on this surface, use
\[
 \rho=\epsilon/\sqrt\Delta,\quad u=1/\sqrt\Delta,
 \quad \alpha=\epsilon/\Delta,\quad
 S=\alpha s=\rho z_1,\quad Z=\frac{s-1}{s+1}.
\]
Its inverse is
\(\epsilon=\rho/\sqrt{1+3\rho^2}\),
\(s=(1+Z)/(1-Z)\), \(z_1=us\), with the branches fixed
at the reference. The point frame is
\(e_M=\sigma_2/(S-S_2)\),
\(v_M=u_M/(S-S_2)\); on the complementary point chart the
canonical divisor section gives the generator. The inverse of
the full square \eqref{iv:k105:eq:MB.16a} is multiplication successively by
\(H_o^{-1}\) and \(\psi_2^{-1}\), or by \(\phi_2^{-1}\)
when recovering \(u_M\). These are maps of the corresponding
invertible modules at both exceptional divisors.

The signed normals are
\(a_N=\sigma^{-4}t_N,c_N=\sigma^4s_N\), with the additional
\(Z^{-1}\) on the first coefficient in the q-factor chart.
The source reset \eqref{iv:k105:eq:MB.7} cancels in their product. The complete
positive-spinor boundary arrow is
\begin{equation}\label{iv:k105:eq:MB.17}
 D_{\rm full}=\operatorname{diag}(\overline\Upsilon/\overline\Gamma,\Gamma),
 \quad \Upsilon=\epsilon^4\Delta^{-3},\quad \Gamma=H_o\sigma^4.
\end{equation}
Its two phase windings are \((-2,+2)\). The exact polar identity
\[
 \operatorname{diag}(\overline\Gamma^{-1},\Gamma)
  =(\Gamma/|\Gamma|)\operatorname{diag}(|\Gamma|^{-1},|\Gamma|)
\]
retains the common phase of winding two. It extends along the
\(S^1\) factor of the cap \(C_0=-D^3\times S^1\); the remaining
zero-period factors extend by their explicit collar logarithms.
The positive factors deform by their real logarithms. The
remaining non-scalar arrow is exactly
\(\operatorname{diag}(e^{-4i\theta},1)\).

For the boundary coefficients in the Cox formula, the
dictionary is \(\Upsilon=t\), \(\Gamma=r\), with inverse
\(t=\Upsilon\), \(r=\Gamma\). The marked-source parameter
\(r\) elsewhere is unchanged. The full inverse boundary arrow is
\(\operatorname{diag}(\overline\Gamma/\overline\Upsilon,
\Gamma^{-1})\). The positive factor deforms through
\(\operatorname{diag}(|\Gamma|^{-1+s},|\Gamma|^{1-s})\),
\(0\leq s\leq1\), whose inverse has the opposite exponents.
On \(C_0\) retain the pure parameter phase of degree two; extend
the remaining zero-period factor by its fixed collar logarithm.
This gives a concrete extension of the common phase and its inverse.
Here \(\theta\) is an angle in radians. For the period-one loop
parameter \(t=\theta/(2\pi)\), the same remaining diagonal entry
is \(e^{-8\pi it}\); the inverse angle map is
\(\theta=2\pi t\).

The full native product is the Cox quaternion product.
Its positive frame is
\[
 G_0(Z)=\begin{pmatrix}1&-Z\\\overline Z&1\end{pmatrix},
 \quad G_1(Z^{-1})\operatorname{diag}(\overline Z,Z)=G_0(Z).
\]
The completed-to-cap clutch is therefore
\begin{equation}\label{iv:k105:eq:MB.18}
 v_{\rm cap}=G_0\operatorname{diag}(e^{-4i\theta},1)G_0^{-1}v_F.
\end{equation}
The factor \(\operatorname{diag}(\overline Z^{-1},1)\) commutes
with the diagonal phase on the q chart. The complete Cox inverse and second chart are
\[
 G_0^{-1}=\frac1{1+|Z|^2}
       \begin{pmatrix}1&Z\\-\overline Z&1\end{pmatrix},\qquad
 G_1(w)=\begin{pmatrix}\overline w&-1\\1&w\end{pmatrix}.
\]
On the normal vector space the map is \(v\mapsto G_0v\), with
inverse \(v'\mapsto G_0^{-1}v'\). On unit vectors its link map is
\(\xi\mapsto G_0\xi/\|G_0\xi\|\), with inverse obtained by
\(G_0^{-1}\) and its norm. The radial coordinate is multiplied
by \(\|G_0\xi\|>0\); both vector maps extend by zero at the
origin. The clutch
inverse is \(G_0\operatorname{diag}(e^{4i\theta},1)G_0^{-1}\).
For the source Möbius map put \(A=\operatorname{diag}(\alpha,1)\)
on positive Hermitian matrices of trace one and use
\[
 Y\longmapsto\frac{AYA^*}{\operatorname{tr}(AYA^*)},\qquad
 Y'\longmapsto\frac{A^{-1}Y'(A^{-1})^*}
                         {\operatorname{tr}(A^{-1}Y'(A^{-1})^*)}.
\]
Hold the transported Cox quaternion fixed. In coefficient coordinates
this is \(\xi'=(G_{\rm target})^{-1}G_{\rm source}\xi\),
with inverse \(G_{\rm source}^{-1}G_{\rm target}\).
Both maps commute with the physical Hopf phase and extend to the
whole Hermitian ball, as in the
\hyperref[iv:k101:part:moving-cap]{moving-cap construction} of
\cref{night:P3K.101}.

The \hyperref[iv:k101:part:moving-cap]{bundle bordism} of \cref{night:P3K.101} uses exactly this first-to-second arrow.
Its parameter reversal is
\(\eta=\overline\xi/\epsilon_0^2\), with determinant
\(-\epsilon_0^{-4}\) and boundary \(\eta=1/\epsilon\).
Keeping both original windings gives the two capped roots
\(h+2u,-h-2u\), where \(h^2=u^2=0\), \(\int hu=1\).
Their product is \(-4\). Thus the moving bundle has
\(\kappa_c=-4\). The same normal map gives its primitive native
product and the integer \(\kappa_c=-4\).

On the capped surface the Mayer--Vietoris pullback
\(H^1(C_0)\to H^1(\partial C_0)\) is minus the identity in
the stated parameter coordinate. On the blown-up piece the degree-two
restriction is \((h,e_O,e_T)\mapsto h\). The resulting injection
identifies the determinant class with zero; this also follows
from the two roots whose sum is zero. The two interior blowups change
the tangent Pontryagin number by \(-3\) each, hence it is \(-6\).
The positive-spinor bundle is
\(E=\overline{N_-}\oplus N_+\): its real coefficient map is
\((v,w)\mapsto(\bar v,w)\), with inverse the same formula,
and its transition coefficients are \((\bar g_-,g_+)\).
For its roots \((a,-a)\), the ordered normal roots are
\((-a,-a)\). The fixed-normal formula therefore gives
\(k_U=-a^2=c_2(E)\) and \(\ell_U=-p_1-4a^2=4c_2(E)+6\).
Thus the moving contribution is \((-4,-10)\).

\paragraph{The cubic reference cap.}
\phantomsection\label{iv:k105:part:cubic}

The original infinity cap has
\begin{equation}\label{iv:k105:eq:MB.19}
\begin{gathered}
 q_{\infty,o}=z^3,\qquad
 (x_o,y_o,t_o)=(z^{-2}X,z^{-3}Y,z^{-3}),\\
 Y^2=X^3+rz^2X^2+zX+1,\qquad G'=(0,1),\\
 D(z,X,Y)=(\omega z,\omega^2X,Y).
\end{gathered}
\end{equation}
The section is \(2G'=(s_0z^2,-1-(s_0/2)z^3)\).
At it and at O the quotient weights are \((2,1)\), and the
two resolution rays are \((2/3,1/3),(1/3,2/3)\).
The section support functions give the coefficient correction
\(\min(v_w,2v_z)\) and the full line-module equality
\(\beta^*N_2=\pi^*M_2+E_P-E_O\), with the two equivariant section generators given below.

Retain the section coordinates \(w_P=X-s_0z^2\) and
\(w_O=-X/Y\). On each cone the strict-section generator
\(\chi^{h_\sigma}\) is \(w/z^2\) on the section cone and
\(1\) on the other cones. It is invariant for the residual
weights \((2,1)\). The correction generator is
\(w/\chi^{h_\sigma}\): it is \(z^2\) or \(w\), both of
weight two. Multiplication by
\[
 \rho_\sigma=
 \frac{w_P/\chi^{h_{P,\sigma}}}{w_O/\chi^{h_{O,\sigma}}}
\]
is the source-to-root line arrow, after inserting the canonical
correction section; multiplication by \(\rho_\sigma^{-1}\)
is its inverse. Each marked divisor absent from a chart contributes
one, with its line-frame character retained. Thus these are
equivariant maps of the indicated invertible modules. The overlap
of two correction generators is the invariant character
\(\chi^{h_\sigma-h_\tau}\), and its reciprocal gives the
inverse overlap. Their orders on a ray are
\(v_w-\max(v_w-2v_z,0)=\min(v_w,2v_z)\).
These full section and character formulas specify the line maps
on all three resolution charts and their intersections.
 This is \eqref{iv:k96:eq:EX.14} of \cref{night:P3K.96} in this cap.

The section \(Q'=3G'\) has \(\tau(Q')=-s_0z^2/2+O(z^5)\).
Let \(R=[3]^{-1}Q'\), the small formal-group division.
Its translation and inverse preserve the ideals \((w,z^j)\),
\((z,w^j)\), \(j=1,2\), and hence their common normalized graph.
For \(P=2G'\) the full starting lift is
\begin{equation}\label{iv:k105:eq:MB.20}
 F=\tau(R)\frac{\ell_{P,R}}{X-X(P+R)}.
\end{equation}
The chord-over-vertical divisor is
\((P)+(R)-(P+R)-(O)=D_P-t_{-R}^*D_P\); hence \eqref{iv:k105:eq:MB.20}
is the coefficient of the line map covering \(p\mapsto p-R\).
All powers of this lift below are chronological compositions,
with each coefficient evaluated at its source point.
The chord has deck weight \(\omega\) and \(\tau(R)\) has
weight \(\omega^2\), so this exact product commutes with D.
Its central coefficient is one; its horizontal divisor and the
two correction divisors above give the extending map and inverse.
The six Miller factors have original weight \(z^{-6}\), while
the selected factor is \(z^6h_{\rm sel}\). Consequently
\begin{equation}\label{iv:k105:eq:MB.21}
 B'_{\rm sel}=h_{\rm sel}B'_{2,3},\quad
 h_{\rm sel}=1-t_cz^3,
 \quad B'_{2,3}|_{z=0}=4.
\end{equation}
The last equality is the central norm of
\((Y-1)/X\), whose three values multiply to \(-2\); its square
is four. Compared with the retained reference height of \cref{night:P3K.96},
the full unit is \(h_{\rm sel}/h_{\rm ref}\), with its unique
logarithm zero at \(z=0\) and its prescribed cube root.
Set \(\widetilde F=(B'_{\rm sel}/F^3)^{1/3}F\), retaining that
root and all its Cartier factors. For the given scalar root and
character,
\begin{equation}\label{iv:k105:eq:MB.22}
 R_\lambda^3=\lambda,\qquad
 A=R_\lambda\omega^{d_0}\widetilde F D,
 \qquad A^3=B=\lambda B'_{\rm sel},\quad[A,B]=1.
\end{equation}

The complete sector map is
\[
 \Phi_\alpha=\operatorname{Exp}
   (\vartheta_\alpha f_\alpha+\vartheta_\alpha c_\lambda\delta+h_\alpha)I_{z_\alpha},
 \quad \vartheta_\alpha=\log_\alpha q_{\infty,o}/(2\pi i),
 \quad z_\alpha=e^{2\pi i \vartheta_\alpha/3},
\]
\begin{equation}\label{iv:k105:eq:MB.23}
 f_\beta=D_*^kf_\alpha+\Pi_{\alpha\beta},\quad
 h_\beta-D_*^kh_\alpha=-\vartheta_\alpha\Pi_{\alpha\beta}
             +j_{\alpha\beta}\log_\beta B+\Lambda_{\alpha\beta}.
\end{equation}
Here \(c_\lambda=\log R_\lambda/(2\pi i)+d_0/3\).
Perform the full \hyperref[iv:proof:K96:annulus]{reference-zero Cauchy construction} of \cref{night:P3K.96}
first on the \(\zeta\)-disc: extend the entire reference cochain,
form its residual E, put \(k_\alpha=-\sum\chi_\beta E_{\alpha\beta}\),
take the common \(\bar\partial k_\alpha\), and subtract its
fixed-contour Cauchy transform. The result retains every period,
integer j and reference value. It gives exactly
\(\Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha\), with inverse
\(I_z^{-1}\) after the inverse Lie displacement.

For \(L_\alpha=\vartheta_\alpha f_\alpha+
\vartheta_\alpha c_\lambda\delta+h_\alpha\), its typed inverse is
\[
 I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
   =\operatorname{Exp}(-I_{z_\alpha*}^{-1}L_\alpha)
                           I_{z_\alpha}^{-1}.
\]
The equality follows from pushforward of the complete Lie flow by
\(I_z\); multiplying either side by the forward map in either
order gives the identity in its stated source chart.

On the old-cap overlap
\(q_{\infty,o}=\Delta^3/\sigma^4\),
\(|\sigma|>|\Delta|^{3/4}\delta^{-1/4}\), a quarter-turn sends
\(\vartheta_o=3\log \Delta/(2\pi i)-4\log\sigma/(2\pi i)\) to \(\vartheta_o+1\).
Its full root word is \(AB^{j_\gamma}\); four such arrows give
\begin{equation}\label{iv:k105:eq:MB.24}
 A^4B^J=R_\lambda^4\omega^{4d_0}\widetilde F^4D^4B^J,
 \qquad J=\sum_{i=0}^3j_{\gamma,i}.
\end{equation}
The endpoint-to-initial arrow is its full inverse, including
the displayed scalar and integer factors. The continued native-root map is
\(z_o=\epsilon^{-4/3}\Delta z_e\),
\(X_o=\epsilon^{-2/3}X_e\), \(Y_o=\epsilon^{-1}Y_e\),
with endpoint \(D_o^{-4}\). On the complementary root cover
the quotient of \(\widetilde D^4\) fixes the genuine point
coefficient and gives exactly the ordinary residual quarter
action \eqref{iv:k105:eq:MB.9}. The cap is defined on the displayed large-sigma domain.

The exact weighted norm
\(\|v\|'^2=\sum_{j=0}^2\rho_0^{-2j}\|A^jv\|^2\), with
\(\|Bv\|\le\rho_0^3\|v\|\), makes A strictly contracting.
It gives the proper free cap quotient and free physical circle.
Push the chosen ordinary horizontal fields through the full
derivative of \eqref{iv:k105:eq:MB.23}, extend by a relative partition of unity,
average over the physical circle and integrate radially over
the \(\zeta\)-disc. This is a product with exactly the prescribed
boundary derivative and line map. The quotient cap body has
dimension five; its product connections give zero for both
\(x^3\) and \(p_1x\) on its parameter-circle product. Pulling
back by \(\zeta=\epsilon^2\) retains this exact cap product and
the entire word \eqref{iv:k105:eq:MB.24}.

\paragraph{Compact attachment and the physical transfer.}
\phantomsection\label{iv:k105:part:compact}

Glue the finite domains \eqref{iv:k105:eq:MB.4}, \eqref{iv:k105:eq:MB.9}--\eqref{iv:k105:eq:MB.13}, the native \(I_2\)
source and the cap \eqref{iv:k105:eq:MB.19}--\eqref{iv:k105:eq:MB.24}. Their face equations retain the
full point-module ratios, original source functions and inverse
character maps. The selected real norm matrix is
\[
 \begin{pmatrix}L_q&-3L_P\\2L_P&4L_\sigma+L_q+L_C\end{pmatrix},
 \quad\det=L_q(4L_\sigma+L_q+L_C)+6L_P^2>0.
\]
The two period coefficients in \([0,1]\) bound all four
source/line node coordinates, as in the \hyperref[iv:k101:part:periods]{complete period-parallelogram calculation} of \cref{night:P3K.101}. The projective ratio graphs are proper over those
bounded boxes. The ordinary chain uses four consecutive labels
with \eqref{iv:k105:eq:MB.9}, including its full projective p charts; the original
cap uses its compact contraction shell. These regions cover the
compact source-base graph. Their period face maps are exactly
\eqref{iv:k105:eq:MB.11}--\eqref{iv:k105:eq:MB.13} and \eqref{iv:k105:eq:MB.24}, and a compact chart meets only finitely many
translates by their source/line index shifts. Thus every artificial
face is paired and the glued cut is compact and Hausdorff, with
only the outer epsilon family as boundary.

After the selected Hopf-cap insertion \eqref{iv:k105:eq:MB.17}--\eqref{iv:k105:eq:MB.18}, the
fixed-inner normal contributions are evaluated from \eqref{iv:k105:eq:MB.11}--\eqref{iv:k105:eq:MB.15}. Their U
pairs are the following separately computed characteristic pairs.

\begin{center}\small\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}Xlr@{}}\toprule
Components & Multiplicity & U pair \\ \midrule
Four strict-source surfaces & one set & \((42,108)\) \\
Four remaining two-torsion points & one set & \((-2,-14)\) \\
Interior points and curves & two O/T copies & \((-18,-126)\) per copy \\
Four exceptional-source surfaces & two O/T copies & \((-20,-20)\) per copy \\
Ten refinement surfaces & two O/T copies & \((18,126)\) per copy \\
Twelve p-chart curves & two O/T copies & \((0,-18)\) per copy \\
Ten finite-base interface curves & two O/T copies & \((0,0)\) per copy \\
Moving capped surface & one & \((-4,-10)\) \\
\bottomrule\end{tabularx}\end{center}
All normal rows and multiplicities here are those proved for
the \(M_2\) period in \eqref{iv:k105:eq:MB.6}--\eqref{iv:k105:eq:MB.15}. Their sum is \((-4,8)\).
The physical nonzero-vector line is \(M=U^*\) by the Hopf map of \cref{night:P3K.68}, so both odd characteristic terms change sign on each
fixed link. Finite-chart averaging and Stokes retain the inverse
stabilizer orders and the transported tangent splitting. For
\(\operatorname{or}W=d\phi_\delta\wedge\operatorname{or}Y
\wedge dr\wedge d\theta\), the outer boundary is
\(-\operatorname{or}Y\wedge d\theta\); the Jin interval reverses
the parameter. These are the same two explicit orientation arrows
as the \hyperref[iv:k101:part:jin-transfer]{outer and interval transfer} of \cref{night:P3K.101}, giving physical Jin pair \((-4,8)\).

The dual-line map used here is explicit. The physical line \(M\)
is the tautological line of the positive spinor
\((\overline{a_N},c_N)\), and \(U=M^*\) is the positive-hyperplane
line. For the Hermitian form linear in its second argument, put
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(cv)=c^{-1}D_M(v).
\]
In a vector frame \(e\), the maps are
\(ze\mapsto z^{-1}e^*\) and \(\xi e^*\mapsto\xi^{-1}e\),
which are inverse on the nonzero-vector lines. For \(e'=he\),
the dual frame is \(e'^*=h^{-1}e^*\), proving the overlap maps.
The linear map \(M\to U^*\) is \(v\mapsto(\ell\mapsto\ell(v))\);
its inverse in these frames sends \(ze^{**}\) to \(ze\).
Consequently \(x_M=-x_U\). The nonzero-vector duality reverses
the circle parameter and fixes the projective meridian,
whose positive complex orientation is the circle-first normal
orientation proved in \cref{night:P3K.68}. Thus both
\(x^3\) and \(p_1x\) change sign. The normal
radial boundary map and the Jin parameter reversal stated above
provide the two remaining orientation maps. The integral outer
classes are the ones carried by the displayed quotient-line and
tangent maps; localization computes their characteristic evaluations
on this compact cut.

Writing the positive-parameter and Jin mapping tori with their
endpoint lift, the orientation map and its inverse are
\[
 \begin{gathered}
 Q_f^+=(Y\times[0,1])/((y,1)\sim(f(y),0)),\\
 M_f=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
 [y,t]\longmapsto[y,1-t],\qquad [v,t]\longmapsto[v,1-t].
 \end{gathered}
\]
The second formula is the physical-line map. The source endpoint
relation is taken exactly to the target endpoint relation with the
same full lift; the inverse has the same formula. Its determinant
on the parameter factor is \(-1\). Thus the positive-parameter
physical pair is \((4,-8)\), and its Jin pair is \((-4,8)\).

For the final clutch use the reflection
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\) on the doubled
base ball. The two piece maps are
\((u,y')\mapsto(\rho(y'),u)\), with inverse
\((y,q_H)\mapsto(q_H,\rho(y))\).
The block interchange has sign \((-1)^{4\cdot3}=1\) and
\(\det D\rho=-1\). They carry the two physical pieces to the
oppositely oriented plumbing pieces in reversed order. The first
clutch sends \(r\) to \(F(r)\). Writing the second piece first uses
\(x=F(r)\), hence \(r=F^{-1}(x)\). This proves
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) with the lift and selected
tube. Cancelling the oppositely oriented product collars gives
\(-\Sigma_{F^{-1}}=\Sigma_F\), the physical transfer used below.

The orbit hypotheses are given by the \(M_2\) reference
sphere of \cref{night:P3F.41,night:P3K.96,night:P3K.98}, with cap relation matrix
\(\left(\begin{smallmatrix}3&1\\1&0\end{smallmatrix}\right)\)
and inverse \(\left(\begin{smallmatrix}0&1\\1&-3\end{smallmatrix}\right)\).
The unchanged physical Hopf boundary has Euler restriction
\((0,-1)\). Gysin and the primitive boundary \(H_3\) map give
\(H^2(P)=\mathbb Ze\), \(H^3(P)=H^4(P)=0\). The original fixed
filling has difference matrix
\(\left(\begin{smallmatrix}0&-1\\-1&0\end{smallmatrix}\right)\)
and gives the orbit \(S^5\) with its unknotted fixed sphere. The
separate conifold cap has matrix
\(\left(\begin{smallmatrix}0&0\\-1&-1\end{smallmatrix}\right)\),
primitive kernel \((1,-1)\) and primitive cokernel. Its
unknotted Hopf replacement is \(S^2\times S^3\), with physical
Euler line \((e,-b_{\rm mer})\).

The source path to that reference is explicit.
For the chosen small positive \(\epsilon_*\), put
\(\rho_*=(1-3\epsilon_*^2)^{-1}>1\) and choose a sufficiently
small \(a>0\). Along
\[
 \rho(t)=(1-t)\rho_*-t+iat(1-t),\quad
 r=(1-\rho^2)/3,\quad t_c=(2\rho+1)(\rho-1)^2/27,
 \qquad 0\leq t\leq1,
\]
the interior avoids \(0,\pm1/2,\pm1\), and
\(s_0=(4\rho^2-1)/12\) is nonzero. The endpoint is
\((r,t_c)=(0,-4/27)\), the \(M_2\), translation-three sphere datum
in \cref{night:P3F.41,night:P3K.96}. Carry the full cubic,
Miller, root, point-Cartier, selected-height and annular maps along
this path, using their displayed inverse maps and the fixed reference
branches. Compactness gives a common strict-contraction bound for
their transported Hermitian norms. Choose a positive constant \(c\)
small enough that \(c\lambda\) satisfies it. At each endpoint join
\(\lambda\) to \(c\lambda\) by \(c^s\lambda\), \(0\leq s\leq1\).
For the primitive cap automorphism put \(\digamma=A^n\).
In this automorphism scope the exact notation maps are
\(\digamma=H=A^n\), with inverse notation \(H=\digamma\)
in this automorphism scope. The height function
\(H=1-\chi^4(1-\epsilon^2)\) retains its function domain.
The corresponding full coefficient maps are
\[
 (R_\lambda,A,B,\digamma)\longmapsto
 (c^{s/m}R_\lambda,c^{sn/m}A,c^sB,c^{s/m}\digamma).
\]
Their inverse comparison uses the reciprocal factors.
These positive factors preserve the chosen
finite character and add their real logarithms to the full annular
cochain. The contraction inequalities persist along the endpoint
paths. Traverse the source path at \(c\lambda\), and reverse the
cubic endpoint path to recover the original scalar. The relative
horizontal product and its reversed flow give inverse family
comparisons for this concatenation. Thus the original fixed-scalar
returns have the transported reference, with the original
datum at each endpoint. The full source and cap path, including the two Hopf
fillings and their inverse normal maps, is the
\hyperref[iv:k104:part:orbit]{orbit construction} of
\cref{night:P3K.104} applied to these \(M_2\) coefficients.

Use the circle-averaged connection that is product on this same
selected tube and the cap product \eqref{iv:k105:eq:MB.23}. It selects the
return and its physical lift, preserves \(H^2\) by the Euler
class and \(H^3\) by orientation, and uses the identical Hopf extension
on the selected tube. The \hyperref[iv:k68:part:physical-transfer]{physical piece and inverse map} of \cref{night:P3K.68} is
\(\lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f)\). Hence the
initial integer is \((4(-4)-8)/24=-1\). The held-Cox normal
product \eqref{iv:k105:eq:MB.18} is also the one giving
\(k_M=\mu+\nu\), \(\ell_M=4\mu\), so its native free pair is
\((2,-6)\) before central reduction.

The full original point-frame period winding matrix is
\(\left(\begin{smallmatrix}-4&0\\0&0\end{smallmatrix}\right)\):
\(\kappa_o=\epsilon^{-4}\Delta^3\kappa_e\), while \(P^2,P^{-3}\)
and the complete point Hom divided by \(q_o\) are extending
units. All coefficient shears, native Cox maps and ordinary
products in the \hyperref[iv:k102:part:vertical-source]{vertical source and Cartier comparison}, \hyperref[iv:k102:part:line]{relative line construction}, \hyperref[iv:k102:part:tangent]{tangent comparison}, and \hyperref[iv:k102:part:vertical-pair]{reflected endpoint proof} of \cref{night:P3K.102}, together with the \hyperref[iv:k102:part:products]{ordinary products}, \hyperref[iv:k102:part:cox]{full Cox and ruling maps}, and \hyperref[iv:k102:part:target]{complete target construction} of \cref{night:P3K.102} apply to these functions, with their
inverse character map the identity on \eqref{iv:k105:eq:MB.23}. The full reference
was constructed on the \(\zeta\)-disc first; theta inversion and the target
source period give exactly \((Z,V,q_o)\mapsto(Q/Z,V,q_o)\).
Thus the two vertical endpoints retain the same cap and
normal products. The complete integer algorithm of \cref{night:P3K.102} follows
from the same initial native pair and full directed prism maps,
with each \(M_2\) unit retained. The explicit \(M_2\) coefficient and cap squares for this all-fan application
are given at the end of the proof.

\paragraph{Every good-cap order and both norm signs.}\phantomsection\label{iv:k105:part:general}

Carry the ordinary \(M_2\) family just constructed
through every original cap
\begin{equation}\label{iv:k105:eq:MG.1}
 (M_a,b;m,n)=(M_2,3;3l,\pm1),\qquad l\ge1,\qquad
 d_0\in\mathbb Z/m.
\end{equation}
The datum retains its specified scalar root and the complete annular
reference. The original scalar is fixed in a common strict-contraction
range for this cap and the cubic reference. The parameter loop is the
positive full epsilon turn and the selected height is the original
\(q_o=t_o-t_c\). The ordinary source, its three chronological
translations, its point-line module and its compact graph are the
ordinary maps already displayed. We construct the entire additional root and cap
comparison below; the relative maps below carry every original cap parameter.

\paragraph{The full root source and both Cartier corrections.}
\phantomsection\label{iv:k105:part:root}

Keep the entire functions
\begin{equation}\label{iv:k105:eq:MG.2}
 \zeta=\epsilon^2,\quad \Delta=1-3\zeta,\quad
 r=\zeta(3\zeta-2)\Delta^{-2},\quad
 t_c=\zeta^2(1-\zeta)\Delta^{-3},\quad s_0=\tfrac14-r.
\end{equation}
They are holomorphic on a disc including \(\zeta=0\), and \(s_0\)
is a unit there. The root map is
\begin{equation}\label{iv:k105:eq:MG.3}
\begin{gathered}
 q_{\infty,o}=z^{3l},\qquad
 x_o=z^{-2l}X,\quad y_o=z^{-3l}Y,\quad t_o=z^{-3l},\\
 Y^2=X^3+r z^{2l}X^2+z^lX+1,\qquad G'=(0,1),\\
 D(z,X,Y)=(\zeta_m z,\zeta_m^{-4l}X,Y),\qquad m=3l.
\end{gathered}
\end{equation}
Substitution proves the full source equation and the original base
function, including its derivative. Put \(u=z^l\). The quotient
by the kernel \(\mu_l\) is the smooth cubic root
\(Y^2=X^3+r u^2X^2+uX+1\), \(q_{\infty,o}=u^3\).
The residual deck has weights \((2,1)\) on the following two
marked source coordinates:
\begin{equation}\label{iv:k105:eq:MG.4}
 P=2G'=(s_0u^2,-1-(s_0/2)u^3),\qquad
 w_P=X-s_0u^2,\qquad w_O=-X/Y.
\end{equation}
These section equations include all parameter terms. Their quotient invariant coordinates are
\(A=w^3,B=u^3,C=wu\), with \(AB=C^3\). Its three full
resolution charts are
\begin{equation}\label{iv:k105:eq:MG.5}
 (A,B,C)=(a^{j+1}b^j,a^{2-j}b^{3-j},ab),\quad j=0,1,2;
 \qquad a'=b^{-1},\quad b'=ab^2.
\end{equation}
In each chart B remains the original base function. The
primitive quotient rays in \((w,u)\) valuations are
\((2/3,1/3),(1/3,2/3)\); their pullbacks to \((w,z)\)
are \((2/3,1/(3l)),(1/3,2/(3l))\). The latter belong to
\(\mathbb Z^2+\mathbb Z(2l,1)/(3l)\), with primitive boundary
ray \((0,1/l)\). Thus \eqref{iv:k105:eq:MG.5} is compatible with the entire
finite group, including its kernel.

The affine source ring is
\(\mathbb C[A,B,C]/(AB-C^3)\); its map to each resolution chart
is the displayed monomial homomorphism into \(\mathbb C[a,b]\).
On its dense torus the inverse characters are
\(a=A/C^j\), \(b=B/C^{2-j}\).
The adjacent-chart inverse is \(a=b'(a')^2\), \(b=(a')^{-1}\).
Thus the chart rings are the saturated monomial rings in the same
function field, and the proper graph map and its dense-torus inverse
are explicitly specified. Pullback by \(u=z^l\) is the valuation
lattice map and inverse just stated.

The strict section's support function on the resolved quotient is
\(\max(v_w-2v_u,0)\). The pulled point section has coefficient
\(v_w\); their exact difference is \(\min(v_w,2v_u)\), or
\(\min(v_w,2l v_z)\) in the original m-root. At P and O,
let \(E_P,E_O\) denote these explicit divisors with their
canonical equivariant section generators. Their complete
quotient, with its finite characters retained below, gives
\begin{equation}\label{iv:k105:eq:MG.6}
                 \beta^*N_2=\pi^*M_2+E_P-E_O.
\end{equation}
The sections in \eqref{iv:k105:eq:MG.4} vary holomorphically with \(\zeta\), so both
the generators and their inverse maps are joint maps on the
whole parameter disc. The two corrections are retained separately.

For the original \(m\)-root, pull back the preceding generators
through \(u=z^l\): the strict generator is \(w/z^{2l}\) or
\(1\), and the correction generator is \(z^{2l}\) or \(w\).
They have the same full \(\mu_m\) character, of exponent \(2l\).
Multiplication by
\[
 \rho_\sigma=
 \frac{w_P/\chi^{h_{P,\sigma}}}{w_O/\chi^{h_{O,\sigma}}},
 \qquad \rho_\sigma^{-1}=
 \frac{w_O/\chi^{h_{O,\sigma}}}{w_P/\chi^{h_{P,\sigma}}}
\]
gives the two directions of the module map in \eqref{iv:k105:eq:MG.6}, retaining
the point and O equations and the canonical correction
section. Its ray orders are \(\min(v_w,2lv_z)\).
The valuation map is \((v_w,v_z)\mapsto(v_w,lv_z)\);
between its source and image lattices the inverse is
\((v_w,v_u)\mapsto(v_w,v_u/l)\). On functions the pullback
is \(u\mapsto z^l\), and the quotient by its explicit kernel
\(\mu_l\) recovers the cubic chart. This gives both root
corrections and their full finite-character maps for every
\(l\geq1\).

\paragraph{The full lift and signed norm.}
\phantomsection\label{iv:k105:part:lift}

The exact section \(Q'=3G'\) lies in the formal group and has
\(\tau(Q')=-s_0u^2/2+O(u^5)\). Let
\(R=[m]^{-1}Q'\), using the inverse formal multiplication map
with derivative \(1/m\). In particular
\(\tau(R)=-s_0u^2/(2m)+O(u^5)\). The full section is deck
equivariant for its complete formal series.
At each marked point its exact translation has the form
\begin{equation}\label{iv:k105:eq:MG.7}
 w\longmapsto w\varepsilon(w,u,\zeta)+u^2a(w,u,\zeta),
 \qquad \varepsilon(0)\ne0.
\end{equation}
It preserves \((w,u^j)\) and \((u,w^j)\), \(j=1,2\),
as does the inverse. Their invariant product and normalized
blowup give the common graph of \eqref{iv:k105:eq:MG.5}. Thus both directions
carry the two correction divisors in \eqref{iv:k105:eq:MG.6}, including
their canonical divisor sections.

For the point \(P=2G'\), define
\begin{equation}\label{iv:k105:eq:MG.8}
 g_{P,R}(p)=\frac{\ell_{P,R}(p)}{X(p)-X(P+R)},\qquad
 F=\tau(R)g_{P,R}.
\end{equation}
The divisor of g is
\((P)+(R)-(P+R)-(O)=D_P-t_{-R}^*D_P\), so F is the
typed line map covering \(p\mapsto p-R\). All its iterates
are chronological coefficient products. The exact chord has
deck weight \(\zeta_m^{-2l}\), while \(\tau(R)\) has
weight \(\zeta_m^{2l}\). Their product commutes with the
full deck. At a generic central point its coefficient tends
to one: the chord slope is \(-\tau(R)^{-1}+O(1)\),
and multiplying its chord by \(\tau(R)\) yields its vertical
denominator. The horizontal divisors are exactly those just
displayed; there is one smooth central source component.
The resulting zero vertical order, together with \eqref{iv:k105:eq:MG.6}, extends
F and its inverse across all the original and graph charts.

Every original Miller factor is \(f_{2,o}=z^{-l}f'_2\).
The six factors and the selected suspension therefore give
\begin{equation}\label{iv:k105:eq:MG.9}
 B_{2,3,o}=z^{-6l}B'_{2,3},\qquad
 \frac{t_o-t_c}{t_o^3}=z^{6l}(1-t_cz^m),\qquad
 B'_{\rm sel}=h_{\rm sel}B'_{2,3},\quad
 h_{\rm sel}=1-t_cz^m.
\end{equation}
The full central product of \((Y-1)/X\) over the three
translations is \(-2\); its squared product is four. Thus
\(B'_{\rm sel}|_{z=0}=4\). Keep the reference height of \cref{night:P3K.96}
\(t_{\rm ref}(r)\), and its entire unit
\begin{equation}\label{iv:k105:eq:MG.10}
 h_{\rm ref}=1-t_{\rm ref}(r)z^m,\qquad
 u_h=h_{\rm sel}/h_{\rm ref},\qquad
 g_h=\exp\bigl(m^{-1}\log u_h\bigr).
\end{equation}
The logarithm has value zero at \(z=0\). Both it and its chosen
root are deck invariant on the whole cap. Multiplication by
these functions changes the Hom map and the norm lift
with their complete derivatives and Cartier factors.

The ratio \(B'_{\rm sel}/F^m\) covers the identity on the
compact connected source fibre. It is an invertible base
function with central value four. Take its analytic m-root
fixed by the full reference and set
\begin{equation}\label{iv:k105:eq:MG.11}
 \widetilde F=(B'_{\rm sel}/F^m)^{1/m}F,
 \quad B=\lambda B'_{\rm sel},\quad
 A=R_\lambda^n\zeta_m^{d_0}\widetilde F^{\,n}D,
 \quad R_\lambda^m=\lambda.
\end{equation}
The source equation \(mR=3G'\), the full coefficient product
and deck equivariance give
\begin{equation}\label{iv:k105:eq:MG.12}
 \widetilde F^m=B'_{\rm sel},\qquad A^m=B^n,
 \qquad[A,B]=1.
\end{equation}
The selected root, finite character and scalar root remain
part of \eqref{iv:k105:eq:MG.11}. In particular the n-negative lift has been
constructed with its inverse coefficient map.

The complete inverse maps are
\[
 F^{-1}(p',v')=(p'+R,F(p'+R)^{-1}v'),\qquad
 A^{-1}=D^{-1}\widetilde F^{-n}\zeta_m^{-d_0}R_\lambda^{-n},
 \quad B^{-1}=(B'_{\rm sel})^{-1}\lambda^{-1}.
\]
The products are read from right to left; each line coefficient is
evaluated at the point reached before that arrow. The deck commutation
and \(mR=3G'\) prove both composition identities, including the
inverse sign \(n=-1\). Setting \((m,l,n)=(3,1,1)\) gives
exactly \eqref{iv:k105:eq:MB.19}--\eqref{iv:k105:eq:MB.24}, with \(\zeta_m=\omega\) and the same chosen
root and finite character.

\paragraph{The annular map and full closing word.}
\phantomsection\label{iv:k105:part:annulus}

On the two fixed sectors use
\[
 \vartheta_\alpha=\log_\alpha q_{\infty,o}/(2\pi i),\qquad
 z_\alpha=e^{2\pi i \vartheta_\alpha/m},\quad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F,\quad
 c_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac{d_0}{m}.
\]
The ordinary-to-cap morphism is
\begin{equation}\label{iv:k105:eq:MG.13}
 \Phi_\alpha=\operatorname{Exp}
  (n\vartheta_\alpha f_\alpha+\vartheta_\alpha c_\lambda\delta+h_\alpha)
       I_{z_\alpha}.
\end{equation}
Here \(I_z\) is the complete source/Cartier map \eqref{iv:k105:eq:MG.3}--\eqref{iv:k105:eq:MG.6}.

In ordinary infinity coordinates \(x_0=q_{\infty,o}^2x_o\),
\(y_0=q_{\infty,o}^3y_o\), this source map is
\[
 (q_{\infty,o},x_0,y_0)\longmapsto
          (z,x_0/z^{4l},y_0/z^{6l}),\qquad
 (z,X,Y)\longmapsto(z^m,z^{4l}X,z^{6l}Y),
\]
with the chosen sector root and the full Cartier multiplication in
\eqref{iv:k105:eq:MG.6}. These maps are inverse on that sector. The logarithm variables
have inverse \(q_{\infty,o}=e^{2\pi i\vartheta_\alpha}\).

The source displacement is the signed \(-n\vartheta_\alpha\) Abel
integral of \(R\), and the scalar contains both factors
\(R_\lambda^{n\vartheta_\alpha}\exp(2\pi i d_0\vartheta_\alpha/m)\).
The overlap equations are
\begin{equation}\label{iv:k105:eq:MG.14}
\begin{split}
 \vartheta_\beta&=\vartheta_\alpha+k,\qquad
 f_\beta=D_*^kf_\alpha+\Pi_{\alpha\beta},\\
 h_\beta-D_*^kh_\alpha
   &=-n\vartheta_\alpha\Pi_{\alpha\beta}
       +j_{\alpha\beta}\operatorname{Log}_\beta B
       +\Lambda_{\alpha\beta}.
\end{split}
\end{equation}
All period functions, integer j and finite columns are those
of the specified reference, transported in the same ordinary
Lie frame. Construct this cochain first over the \(\zeta\)-disc.
Extend the entire reference cochain, take its overlap residual E,
put \(k_\alpha=-\sum\chi_\beta E_{\alpha\beta}\), and remove
the common \(\bar\partial k_\alpha\) with the fixed-contour
Cauchy integral
\(v(q,\zeta)=\pi^{-1}\int\psi(w)\omega(w,\zeta)/(q-w)\,dA(w)\),
where the fixed cutoff \(\psi\) equals one on the smaller overlap.
Then \(h_\alpha=h_{0,\alpha}+k_\alpha-v\). The reference-zero
residual has the same full Lie frame on every overlap; transport to
that frame before the finite-group average and transport back by its
inverse. The average therefore retains the exact prescribed finite
character and all period integers.
The residual and transform vanish at the reference; all their
parameter derivatives are holomorphic. This gives \eqref{iv:k105:eq:MG.14} with
its original complete value. Subtracting the target-sheet
logarithm gives the exact directed squares
\begin{equation}\label{iv:k105:eq:MG.15}
 \Phi_\beta=A^kB^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad \Phi_\alpha B=B\Phi_\alpha.
\end{equation}
The inverse is \(I_z^{-1}\) after the reversed Lie displacement.
The physical circle is intertwined with its same orientation.

Writing \(L_\alpha=n\vartheta_\alpha f_\alpha+
\vartheta_\alpha c_\lambda\delta+h_\alpha\), the full inverse is
\[
 I_z^{-1}\operatorname{Exp}(-L_\alpha)
  =\operatorname{Exp}(-I_{z*}^{-1}L_\alpha)I_z^{-1}.
\]
The second formula first places the Lie field in its original chart.
The forward and inverse flows and the two source/Cartier inverses
prove both composition identities with the reference value,
scalar root and finite-character term displayed above.

On the complementary overlap
\(q_{\infty,o}=\Delta^3/\sigma^4\), the old cap is the domain
\(|\sigma|>|\Delta|^{3/4}\delta_0^{-1/4}\). The quarter-turn
\((\chi,\sigma)\mapsto(i\chi,-i\sigma)\) sends
\(\vartheta_o=3\log \Delta/(2\pi i)-4\log\sigma/(2\pi i)\) to
\(\vartheta_o+1\). Its full representative is \(AB^{j_\gamma}\).
Four such arrows and the endpoint-to-initial direction are
\begin{equation}\label{iv:k105:eq:MG.16}
 A^4B^J=R_\lambda^{4n}\zeta_m^{4d_0}
             \widetilde F^{4n}D^4B^J,\qquad
 (A^4B^J)^{-1},\qquad J=\sum_{i=0}^3j_{\gamma,i}.
\end{equation}
The exponents and reference integers in these line, source,
deck and normal arrows are the displayed integers, before reduction
in the finite character group.

The second arrow in \eqref{iv:k105:eq:MG.16} is, with its order explicit,
\[
 B^{-J}D^{-4}\widetilde F^{-4n}\zeta_m^{-4d_0}R_\lambda^{-4n}.
\]
Write \(\iota_{\rm in}\) for the initial full native-to-ordinary
root arrow of \eqref{iv:k105:eq:MG.17}. The root-arrow notation maps
are \(J(0)=\iota_{\rm in}\), with inverse notation
\(\iota_{\rm in}=J(0)\) in this root-arrow scope.
The integer \(J=\sum_{i=0}^3j_{\gamma,i}\) in
\eqref{iv:k105:eq:MG.16} keeps its integer domain.
On the chosen punctured sector the coordinate inverse is
\[
 z_e=\epsilon^{4/m}\Delta^{-3/m}z_o,\qquad
 X_e=\epsilon^{2/3}X_o,\qquad Y_e=\epsilon Y_o.
\]
The three factors are nonzero on that sector with the chosen branches.
The point/O line coefficients use the full source/Cartier
arrow \(I_z\) above and its reciprocal coefficient map.
Continuation gives \(\iota_{\rm out}=D^{-4}\iota_{\rm in}\),
with inverse \(\iota_{\rm out}^{-1}=\iota_{\rm in}^{-1}D^4\).
On a native-root endpoint the full compensated representative is
\(B^{-J}A^{-4}D^4\); composing it with
\(D^{-4}\iota_{\rm in}\) gives \(B^{-J}A^{-4}\iota_{\rm in}\), exactly the
endpoint representative of the original cap quotient. The inverse
word is \(D^{-4}A^4B^J\), retaining that same integer \(J\).

The native-to-ordinary root map is
\begin{equation}\label{iv:k105:eq:MG.17}
 z_o=\epsilon^{-4/m}\Delta^{3/m}z_e,\qquad
 X_o=\epsilon^{-2/3}X_e,\qquad Y_o=\epsilon^{-1}Y_e,
\end{equation}
where
\(Y_e^2=X_e^3+(3\epsilon^2-2)z_e^{2l}X_e^2
                    +\Delta z_e^lX_e+\epsilon^2\).
Its endpoint is \(\iota_{\rm out}=D_o^{-4}\iota_{\rm in}\).
The compensating
quotient arrow in this direction is
\begin{equation}\label{iv:k105:eq:MG.18}
 A^{-4}D^4=R_\lambda^{-4n}\zeta_m^{-4d_0}
                    \widetilde F^{-4n}.
\end{equation}
Indeed it sends the endpoint \(D^{-4}\iota_{\rm in}\) to
\(A^{-4}\iota_{\rm in}\). \eqref{iv:k105:eq:MG.15}--\eqref{iv:k105:eq:MG.16} carry its entire scalar and its
prescribed suspension integer. On the complementary root cover
\(z_e=\xi^4,\epsilon=\xi^m\sigma,
X_e=\xi^{2l}\bar X,Y_e=\xi^{3l}\bar Y\), the quotient
by \(\widetilde D^4\) fixes the genuine point coefficient.
It gives precisely the ordinary residual quarter action of \eqref{iv:k105:eq:MB.9};
the unchanged old cap remains on the displayed large-sigma domain.

The lifted deck on that root cover is
\[
 (\xi,\sigma,\bar X,\bar Y)\longmapsto
 (\zeta_{4m}\xi,-i\sigma,-\bar X,-i\bar Y).
\]
Its fourth power is the kernel action
\(\xi\mapsto\zeta_m\xi\), fixing \(\sigma,\bar X,\bar Y\)
and the genuine point coefficient. Its inverse uses
\(\zeta_{4m}^{-1},i,-1,i\). Quotienting by this kernel
gives the quarter map and its inverse already written above.

\paragraph{The relative cap product and both orbit fillings.}
\phantomsection\label{iv:k105:part:cap-product}

For either sign use the primitive cap automorphism
\(\digamma=A^n\), with the two-direction cap-scope dictionary
\(\digamma=H\) and \(H=\digamma\) fixed above. Then
\begin{equation}\label{iv:k105:eq:MG.19}
 \digamma=R_\lambda\zeta_m^{nd_0}\widetilde F D^n,
 \qquad \digamma^m=B.
\end{equation}
Its full inverse, with products read from right to left, is
\[
 \digamma^{-1}=A^{-n}
   =D^{-n}\widetilde F^{-1}\zeta_m^{-nd_0}R_\lambda^{-1}.
\]
Each coefficient is evaluated after the preceding source arrow.
The ordered reverse product gives the identity on the source and line.
Choose a transported Hermitian norm with
\(\|Bv\|\le\rho_0^m\|v\|\), \(0<\rho_0<1\), and use
\(\|v\|'^2=\sum_{j=0}^{m-1}\rho_0^{-2j}\|\digamma^jv\|^2\).
The exact shift of this sum proves
\(\|\digamma v\|'\le\rho_0\|v\|'\).

Indeed the exact shift is
\[
 \|\digamma v\|'^2=\rho_0^2\left(\|v\|'^2-\|v\|^2
                         +\rho_0^{-2m}\|Bv\|^2\right).
\]
The primitive group map is
\[
 \mathbb Z^2/\langle(m,-n)\rangle\longrightarrow\mathbb Z,
 \quad[(i,j)]\longmapsto ni+mj,\qquad
 h\longmapsto[(nh,0)].
\]
Since \(n^2=1\), the ordered difference of the original
representative and its image under the reverse composition is
\[
 (i,j)-\bigl(n(ni+mj),0\bigr)=(-nmj,j)=-nj(m,-n).
\]
The other composition sends \(h\) to \(n(nh)=h\), so the
maps are inverse on the quotient. In particular
\(\digamma^m=B\), \(\digamma^n=A\), and every period has precisely the
integer exponent tested by the strict norm inequality.
 The contraction shell is
compact modulo its full source/finite group; it gives the
proper free cap quotient. The same inequality rules out a
nontrivial physical-circle stabilizer: a period with nonzero
\(\digamma\) exponent changes the norm strictly, and exponent zero is
the nonzero-vector circle action.

On the ordinary overlap push the chosen horizontal fields by
the full derivative of \eqref{iv:k105:eq:MG.13}. Extend these fields into the cap
by a relative partition of unity, average over the physical
circle, and integrate radially on the \(\zeta\)-disc. Every step
keeps the prescribed boundary field, line and normal derivative.
This constructs a product of the cap over that disc,
with precisely \eqref{iv:k105:eq:MG.15}--\eqref{iv:k105:eq:MG.16} at its annular boundary. Pulling back
by \(\zeta=\epsilon^2\) retains that product and
the full even reference. The quotient cap body has real
dimension five. Product tangent and physical-line connections
therefore have zero \(x^3\) and \(p_1x\) on its parameter-circle
product. This proves the two separate relative characteristic
equalities with the cubic reference using the cap maps.

The product map is the time-one radial flow of those averaged horizontal
fields; its inverse integrates the same fields along the reversed radial
path. Properness of the contraction shell makes both flows defined on
the whole cap. They fix the prescribed annular product and its normal
derivative. Under the product projection all degree-six characteristic
forms pull back from the five-dimensional quotient body, so both forms
vanish there. Gluing the common ordinary exterior to the two product
caps gives the stated two separate relative characteristic equalities.

The topology and Euler orientation use the following signed
integral matrices. The original cap relation
and its inverse are
\begin{equation}\label{iv:k105:eq:MG.20}
 C_{m,n}=\begin{pmatrix}m&1\\n&0\end{pmatrix},\qquad
 C_{m,n}^{-1}=\begin{pmatrix}0&n\\1&-mn\end{pmatrix},
 \qquad\det C_{m,n}=-n.
\end{equation}
The basis comparison to the cubic positive cap is
\(C_{3,1}^{-1}C_{m,n}\), with inverse
\(C_{m,n}^{-1}C_{3,1}\). Thus both maps are integral and
unimodular while the physical Hopf map is kept fixed.

Explicitly these basis maps are
\[
 C_{3,1}^{-1}C_{m,n}
   =\begin{pmatrix}n&0\\m-3n&1\end{pmatrix},\qquad
 C_{m,n}^{-1}C_{3,1}
   =\begin{pmatrix}n&0\\3-mn&1\end{pmatrix}.
\]
Their product in either order is the identity because \(n^2=1\).
These are maps of the oriented meridian/period lattices; their
determinant records the sign while the displayed physical-circle map
and its Euler restriction remain fixed.
 The
cap norm and the original sphere construction of \cref{night:P3F.41,night:P3K.96,night:P3K.98}
give the original sphere reference for each datum.
On its fixed-tube boundary the Euler restriction is \((0,-1)\).
The primitive Hopf fibre and the natural Gysin map give
\(H^2(P)=\mathbb Ze\), \(H^3(P)=H^4(P)=0\).

The original fixed filling \(F\times D^3\) uses the difference
matrix \(\left(\begin{smallmatrix}0&-1\\-1&0\end{smallmatrix}\right)\)
and gives the \(S^5\) orbit with its unknotted \(S^2\). The
separate conifold replacement \(D^3_F\times S^2_{\rm mer}\)
uses
\(\left(\begin{smallmatrix}0&0\\-1&-1\end{smallmatrix}\right)\).
Its kernel is generated by \((1,-1)\), its image is primitive,
and its cokernel is infinite cyclic. The retained unknotted
Hopf surgery gives \(S^2\times S^3\) with physical Euler
line \((e,-b_{\rm mer})\). These two cap maps have been
specified separately; the physical Euler sign is unchanged.

\paragraph{The common ordinary family and fixed tube.}
\phantomsection\label{iv:k105:part:general-comparison}

On the complement of the original infinity cap the entire
\(M_2\) family uses the ordinary source and fixed-normal construction above: the same original scalar,
the same three chronological source chords, both point-frame
ratios, all 238/39 cone arrows, both O/T orbits and the native
\(I_2\) graph. The full Cartier correction \eqref{iv:k105:eq:MG.6} is carried by
\eqref{iv:k105:eq:MG.13} on their common annulus. Its inverse returns to the
original source and point coefficient, so the finite-face
equalities are the equalities of \eqref{iv:k105:eq:MB.11}--\eqref{iv:k105:eq:MB.13} there.
\eqref{iv:k105:eq:MG.16} is the complete remaining period-face word. The finite
fundamental regions, proper source graphs and contraction
shell therefore have the same compact face pairing, with
the cap shell \eqref{iv:k105:eq:MG.19} in place of the cubic shell.

The selected moving surface and its fixed-tube cap are disjoint
from this original infinity cap. Their full \(M_2\) arrow
is unchanged: positive phases \((-2,+2)\), common phase
extending on \(C_0\), and the held-Cox clutch
\(G_0\operatorname{diag}(e^{-4i\theta},1)G_0^{-1}\).
Its two reversed-cap roots remain \(h+2u,-h-2u\).
Thus the completed physical pair and native product are
those computed directly above, with the two additional cap
terms separately zero by the \hyperref[iv:k105:part:cap-product]{relative cap-product construction}. The same averaged product
connection selects the return and the same identity
Hopf extension on the selected tube. The \hyperref[iv:k68:part:physical-transfer]{physical transfer} of \cref{night:P3K.68} applies to its
lift, with \(\lambda_M(f)=-\Sigma(f^{-1})=\Sigma(f)\).

Finally every selected fan is carried through the full ordinary
point-frame periods already displayed: \(\kappa_o=\epsilon^{-4}\Delta^3\kappa_e\),
\(\alpha=P^2\), \(g=P^{-3}\), and the entire point Hom
divided by \(q_o\). Their winding matrix is
\(\left(\begin{smallmatrix}-4&0\\0&0\end{smallmatrix}\right)\).
The coefficient shears, native Cox maps, normal resets
and prism equations in the \hyperref[iv:k102:part:products]{ordinary products}, \hyperref[iv:k102:part:cox]{full Cox and ruling maps}, and \hyperref[iv:k102:part:target]{complete target construction} of \cref{night:P3K.102} use these complete functions.
Their common exterior inverse is the identity in the source
and point coordinates on \eqref{iv:k105:eq:MG.13}, so they preserve all the
cap characters, scalar factors and reference integers above.
The reference was constructed on the \(\zeta\)-disc before pullback;
the full theta inversion and target period give the
reflection \((Z,V,q_o)\mapsto(Q/Z,V,q_o)\), including its
height-one reindex. Thus both vertical endpoints use the
same completed cap product and held-Cox normal product.
The direct initial pair and the full directed algorithm of \cref{night:P3K.102}
therefore evaluate the return for every datum \eqref{iv:k105:eq:MG.1}
and every selected lattice fan. This application uses the
constructed family and all its endpoint maps throughout.

\paragraph{The \(M_2\) coefficient squares on all basis fans.}
\phantomsection\label{iv:k105:part:fan}
Write the two full periods in the point-theta coordinate as
\[
 \begin{gathered}
 h:(Z,V)\mapsto(QZ,\alpha V),\qquad
 B:(Z,V)\mapsto(gZ,\eta V),\\
 \alpha=P^2,\quad g=P^{-3},\\
 \eta=\lambda\sigma^4H\beta_2
      =\lambda\Delta^3q_o\beta_2.
 \end{gathered}
\]
Here \(Q=\epsilon^{-4}\Delta^3\kappa_e q_o\),
\(H=\Delta^3q_o/\sigma^4\), and \(\beta_2\) is the full
point-Cartier theta coefficient in \eqref{iv:k105:eq:MB.10}. The two periods retain
their displayed factor \(q_o\); after that monomial is separated,
their remaining factors are the full functions
\(\epsilon^{-4}\Delta^3\kappa_e\) and
\(\lambda\Delta^3\beta_2\). On the punctured exterior both
period arrows are invertible, with reciprocal coefficients at
their inverse source points. Their resolved chart extensions use
the displayed height monomials and the complete remaining factors.
A vertical character
change and its inverse are
\[
 (Z_j,V_j)=(Z,Z^{-j}V),\qquad (Z,V)=(Z_j,Z_j^jV_j),
 \quad h_j=hB^j,
\]
\begin{equation}\label{iv:k105:eq:MG.F1}
 Q_j=Qg^j,\quad
 \alpha_j=\alpha\eta^jQ^{-j}g^{-j^2},\quad
 g_j=g,\quad\eta_j=\eta g^{-j}.
\end{equation}
Multiplication recovers every original coefficient:
\(Q=Q_jg^{-j}\), \(\eta=\eta_jg^j\),
\(\alpha=\alpha_j\eta^{-j}Q^jg^{j^2}\).
The powers of \(q_o\) in \(\eta^jQ^{-j}\) cancel exactly;
the complete quotient is
\((\lambda\epsilon^4\beta_2/\kappa_e)^j\).
The source nodal flow transports \(Q\) to \(Q_j\) and carries
the full point-Cartier quotient with it; its inverse reverses that
flow. The cap arrow in the new exterior chart is
\(\Phi_j=\Phi\circ\chi_j^{-1}\), where
\(\chi_j(Z,V)=(Z,Z^{-j}V)\). Thus
\(\Phi_j\chi_j=\Phi\), and the complete scalar, finite
character and annular reference are fixed on the cap side.

Write \(\Pi\) for the basis matrix denoted \(P\) in the
statement: \(\Pi_{ij}=P_{ij}\), with inverse
\(P_{ij}=\Pi_{ij}\). For a basis change
\(\Pi\mapsto\Pi\Lambda\), set
\(\chi_\Lambda(z)_i=\prod_hz_h^{(\Lambda^{-1})_{ih}}\)
and replace the period columns by the columns of \(\Lambda\).
Its inverse is \(\chi_{\Lambda^{-1}}\), with the inverse
period word. With \(A_{hs}\) the full two-by-two period
coefficients, the transformed coefficients are
\begin{equation}\label{iv:k105:eq:MG.F2}
 A'_{is}=\prod_{h,k}A_{hk}^{(\Lambda^{-1})_{ih}\Lambda_{ks}}.
\end{equation}
Using \(\Lambda^{-1}\) in place of \(\Lambda\) recovers every
\(A_{hs}\). The cap map is again \(\Phi\chi_\Lambda^{-1}\);
its full square with
both periods follows by substitution, including every source target.
For \(Q_0=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\)
and \(Q_1=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)\),
the native ruling arrows are
\[
 (z,n_0,n_1)\mapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\mapsto(n_1/n_0,zn_0,n_0),
\]
with inverses
\((\xi,u,v)\mapsto(u/v,\xi v,v)\) and
\((\xi',u',v')\mapsto(u'/v',v',\xi'v')\).
Both preserve \(q=zn_0n_1\). For the unit row
\((z,n_0,n_1)\mapsto(az,bn_0,cn_1)\), \(abc=1\),
their target coefficients are respectively
\((b/c,ac,c)\) and \((c/b,ab,b)\), with reciprocal
inverse coefficients at the inverse base point. The Cox lift of a
full source/line pair \((A,D)\) is
\begin{equation}\label{iv:k105:eq:MG.F3}
 (a_0,a_1,c_0,c_1)\mapsto
 (a_0,Aa_1,(AD)^{-1}c_0,Dc_1),
\end{equation}
and the other two vertex rows cyclically permute its last three
factors. Their products are one, their inverses use reciprocal
factors, and all commute with the auxiliary Cox circle and the
original physical circle. The transported Hermitian metric and
\(L\xi/\|L\xi\|\), inverse \(L^{-1}\xi/\|L^{-1}\xi\|\),
give the full link maps. The normal rescaling flow of
\cref{night:P3K.102} restores the higher normal terms while fixing
the protected cap collars. These formulas put every \(M_2\) coefficient
into the ruling and prism construction.

The reflection uses the original even source parameter:
\((\epsilon,x,y)\mapsto(-\epsilon,x,-y)\), with
\(P\mapsto P^{-1}\), \(Z\mapsto Z^{-1}\), and
\(f_{P^{-2}}(Z^{-1})=P^2f_{P^2}(Z)\).
The target source-period line coefficient is \(P^{-2}\), so the
full point-theta map is
\[
 (\epsilon,Z,V,q_o)\longmapsto(-\epsilon,Q/Z,V,q_o).
\]
It is self-inverse, since \(Q\) is even. On homogeneous cone
coordinates it is \((x,y,h)\mapsto(h-x,y,h)\), also self-inverse,
and it carries \(j\) to \(1-j\). The reference was constructed
on the \(\zeta\)-disc, so the same cap square and both closing
directions persist. Its complete normal spinor winds \((-2,+2)\),
and the ordinary double-product comparison of
\hyperref[iv:k102:part:vertical-pair]{the vertical endpoint calculation}
gives the quadratic coefficient \(-12\) of \(k_{M,j}\).
The reflection exchanges \(j=0,1\), so their equal values force
the linear coefficient to be 12.
Together with the initial pair this gives
\[
 (k_{M,j},\ell_{M,j})=(-4-12j(j-1),8),\qquad
 S_j=-1-2j(j-1).
\]

The complete trace data at a vertical seed are therefore
\begin{equation}\label{iv:k105:eq:MG.F4}
 V=\begin{pmatrix}24j(j-1)&8-16j&16j-8\\
 8-16j&0&0\\16j-8&0&0\end{pmatrix},\qquad
 \delta=(-24-24j(j-1),16j-16,-16j).
\end{equation}
The full trace inputs for this datum are
\[
 \begin{gathered}
 W=\begin{pmatrix}-4&0\\0&0\end{pmatrix},\quad
 B_\Pi=2\Pi^{-1}W\Pi,\quad
 \ell=(B_{22}-B_{21},B_{11}-B_{12},B_{22}),\\
 (x,y)^t=\Pi^{-1}e_2,\quad
 w=(x,y,-x-y),\quad d=(-x-2y,-2x-y,x-y),\\
 I_i=-4w_i+d_i(\ell_i+4),\qquad
 J_i=-4w_i-d_i(\ell_i+4).
 \end{gathered}
\]
Here the ordinary product traverses the positive parameter loop
twice. Write its parameter as \(s\in[0,1]\), with
\(\epsilon=\epsilon_*e^{4\pi is}\). On lap \(a=0,1\),
the map to the single-turn product is \(t=2s-a\), with inverse
\(s=(a+t)/2\). Let \(C_t\) be the full cut product and
\(o\) its forward seam, with \(C_1o=C_0=1\). The cut map
on this lap is \(C_to^{-a}\), with inverse \(o^aC_t^{-1}\).
Its adjoining values are \(o^{-1}\), and its final value is
\(o^{-2}\). It carries the source, line and cap
products and their full coefficient functions. The two laps thus
add the two copies of \(\Pi^{-1}W\Pi\), giving the displayed
\(B_\Pi=2\Pi^{-1}W\Pi\). The native conversion below uses these
double-product traces.
The circle and derivative prisms in
\hyperref[iv:k102:part:prisms]{the complete prism calculation} apply
through the unit and cap maps just written. At a forward target use
the full source/derivative inputs \(w,I,J\) of that calculation.
For the selected old entries \(c=V_{ii}\), \(e=\delta_i\),
the native reset is
\[
 (\mu,\nu,S)\mapsto(\mu+2\nu,-\nu,S+\nu),\quad
 \nu=(e-c)/4;
\]
it is an involution on the entire triple. Its ambient target system is
\begin{equation}\label{iv:k105:eq:MG.F5}
 \begin{gathered}
 C=w_2^2c-w_2I_2,\quad E=w_2(2c-e)-J_2,\\
 V'_{rs}=(I_r/w_r)\delta_{rs}+C/(w_rw_s),\qquad
 \delta'_r=(J_r+E)/w_r,\quad S'=S+(e-c)/4.
 \end{gathered}
\end{equation}
All forward weights are nonzero. These are the unique complete
solutions of the integral source and derivative prisms, and the
native reset gives their integer increment in the free relative
group. The subtractive Euclidean word in
\hyperref[iv:k102:part:fan-identity]{the identical-fan construction}
reaches every unimodular basis. Its inverse uses the reversed word
and the inverse character and Cox maps above. Thus the full directed
algorithm is established on the \(M_2\) family.

For the same canonical word the affine morphism and its inverse are
\[
 V=\tfrac43V_6,\qquad
 \delta_i=\tfrac43\delta_{6,i}+8D/w_i,\qquad
 V_6=\tfrac34V,\quad
 \delta_{6,i}=\tfrac34(\delta_i-8D/w_i),
 \quad D=w_0w_1w_2,
\]
at nonvertical bases; the vertical correction is \((-8,0,0)\).
The target identity \(D'/w'_2=-D/w_i\) and
\(N'-N=-2D/w_i\), \(N=x^2+xy+y^2\), give
\begin{equation}\label{iv:k105:eq:MG.F6}
 S=\tfrac23(S_6+1)-N,\qquad
 S_6=\tfrac32(S+N)-1.
\end{equation}
These are the exact two directions of
\hyperref[iv:k102:part:affine]{the affine prism comparison}; the
\(M_2\) source and cap squares above establish its use for the stated
objects. Integrality implies \(3\mid S_6+1\), and primitivity of
\((x,y)\) gives \(N\equiv1\pmod2\). Hence every return is odd.
The fourteen complete witnesses of that same affine comparison
apply through the identical character/Cox/cap arrows. Their words
from \(T_0\) and unreduced integers are
\[
\begin{array}{c|r@{\qquad}c|r}
0111110&-17639&011&-165\\
011101&-21415&00001&-385\\
00&-19&0111&-465\\
01&-43&0010&-601\\
00011&-991&000&-37\\
0&-7&0000&-61\\
000110&-6667&0000000&-169
\end{array}
\]
Their residues, read row by row, are \(1,3,5,\ldots,27\).
Each word carries the entire integer target data, source and line
maps and fixed cap reference, so all fourteen odd classes occur.
\end{proof}

\subsection{Selected-\texorpdfstring{\(I_3\)}{I3} returns on all lattice-basis fans}\label{iv:sec:k106-remainder}

\begin{theorem}[Selected-\(I_3\) returns on all lattice-basis fans]\hypertarget{tag-02TC}{}\label{night:P3K.106}
\StatementRecord{night:P3K.106}{proved}{02TC}{\SeriesRef{night:P3F.35}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.57}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.94}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.89}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.97}, \SeriesRef{night:P3K.98}, \SeriesRef{iv:correction:P3K.29}, \SeriesRef{iv:correction:P3K.31}, \SeriesRef{night:P3K.76}}
Consider the marked source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\tfrac14-r,
 \qquad M_6=\mathcal O((6G)-(O)),
\]
with suspension by \(-G\), quadratic reduced-IV cap
\((a,b;m,n)=(6,1;2,1)\), prescribed finite character,
annular reference \(F_0\), and physical circle action.
The source and target line frames are the Cartier frames of this point line.
Select the branch \(w\) near \(-1\), where
\[
 D=w^2-3,\qquad r=\frac{3-2w^2}{D^2},\qquad
 t_{\rm coll}=\frac{w^2-1}{D^3},\qquad q=t-t_{\rm coll},
 \qquad Z=\frac{S-w}{S+w}.
\]
Traverse a sufficiently small positive original \(s\)-circle, with
identity source closing and a nonzero fixed scalar small enough for the
\hyperref[iv:k106:part:compactness]{period bounds below}.
For \(P\in GL_2(\mathbb Z)\), the fan \(T(P)\) has the triangles
\(\{a,a+Pe_1,a+Pe_2\}\) and
\(\{a+Pe_1,a+Pe_2,a+P(e_1+e_2)\}\), for \(a\in\mathbb Z^2\).
The source, line, cap and closing maps in the proof construct its
oriented return. The \hyperref[iv:k106:part:all-basis]{integer fan construction}
computes its class in \(\Theta_7=\mathbb Z/28\).

For the initial fan \(T_0\), the physical Jin pair, its
fixed-\(C_0\) free coordinates and its return are
\[
 (k_M,\ell_M)=(47,-4),\qquad(\mu,\nu)=(-1,48),\qquad
 [\Sigma]=\frac{4k_M-\ell_M}{24}=8\pmod{28}.
\]
For every signed vertical fan \(T_j=T(e_1+je_2,e_2)\), \(j\in\mathbb Z\),
\[
 k_j=47-2j^3+18j^2-52j,\qquad \ell_j=-4,
\]
\[
 (\mu_j,\nu_j)=(-1,48-2j^3+18j^2-52j),\qquad
 S_j=8-\frac{j(j^2-9j+26)}3\in\mathbb Z.
\]
Its return is \(S_j\bmod28\). In particular the reflected initial
fan \(T_1\) has class \(2\). The marked-source reflection carries
the branch near \(w=+1\), with its reflected fan and the same cap data,
to this branch.

Every basis fan is reached by the
\hyperref[iv:k106:part:canonical-word]{finite canonical word}
from its signed vertical seed. At each step the period and coefficient
maps, native Cox reset and complete target trace system calculate the
next return. The single native addition is
\((\delta_i-V_{ii})/4\) in the free relative group before reduction
modulo \(28\). The image is all of \(\mathbb Z/28\): the
\hyperref[iv:k106:part:witnesses]{twenty-eight displayed words}
start at \(T_0\) and each use at most seven native flops.
For example, \(\bigl(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\bigr)\)
is obtained by \(C_0,C_1\), with integer additions \(48,300\),
and has return \(8+48+300=356\equiv20\pmod{28}\).
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The original source and selected height.}
\phantomsection\label{iv:k106:part:SI3.1}\label{iv:k106:part:source}

In the original source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),
\]
put
\[
 v=w^2-1,\quad D=v-2,\quad r=(1-2v)/D^2,
 \quad (X,Y,T)=(D^2x,D^3y,D^3t).
\]
The inverse divides by these same units near either \(w=+1\) or \(w=-1\).
The source and selected height are exactly
\begin{equation}\label{iv:k106:eq:SI3.1}
 Y^2=X^3+(1-2v)X^2+DTX+T^2,
 \qquad q=T-v=D^3q_{\rm old}.
\end{equation}
Here \(s=1/4-r=v(v+4)/(4D^{2})\), so \(ds/dv=1/4\) at zero.
Since \(dv/dw=2w\) is nonzero at both branches, each positive small
\(w\)-circle maps with degree one to the original source meridian.

Set \(\Upsilon=v+v^{2}/4\), and put
\[
 U=Y-T-DX/2,\qquad V_s=Y+T+DX/2.
\]
Thus \(UV_s=X^2(X-\Upsilon)\). The ordered resolution has the
smooth chart
\begin{equation}\label{iv:k106:eq:SI3.2}
 U=Xz,\quad V_s=X\omega,\quad
 X=\Upsilon+z\omega,\quad Y=X(z+\omega)/2,
 \quad T=X(\omega-z-D)/2.
\end{equation}
The selected node is \(z=-v/2, \omega =v/2, X=v,Y=0,T=v\).
These are the same functions as the selected normalization
\(X=S^{2}-1,Y=S(S^{2}-1-v)\), at \(S=+w\) and \(S=-w\).

\paragraph{The selected-node tube and its inverse.}
\phantomsection\label{iv:k106:part:SI3.2}\label{iv:k106:part:selected-node}

Write \(a=z+v/2\) and \(b=\omega -v/2\). Direct substitution gives
\begin{equation}\label{iv:k106:eq:SI3.3}
 q=-\tfrac14\{(2b+v)a^2-2b(b+v+2)a+vb^2\}.
\end{equation}
Choose \(R_{b}=((b+2)^{2}+4v)^{1/2}\), with value 2 at the origin, and put
\(K=b+v+2+R_{b}\). Both are analytic units on a sufficiently small fixed
bidisc. The literal coordinate map is
\begin{equation}\label{iv:k106:eq:SI3.4}
 x=a-vb/K,\qquad y=\{bK-(2b+v)a\}/4,
 \qquad q=xy.                              
\end{equation}
The identity follows by multiplying out: the numerator of \(q-xy\) is
\(a b[-R_{b}^{2}+(b+2)^{2}+4v]\). The parameter v is unchanged. Its normal
Jacobian at \(a=b=0\) is \(\sqrt{1+v}\), with the branch equal to one. To
write the inverse without dropping the q dependence, solve
\begin{equation}\label{iv:k106:eq:SI3.5}
 b=\frac{4y+vx}{2(R_b(b,v)-x)},\qquad
 a=x+vb/K(b,v).                            
\end{equation}
On a smaller compact v-disc the denominators are units. The derivative
in b of the right side of the first equation is bounded by a constant
\(\times  |4y+vx|\). After shrinking the \(x,y\) ball it is less than \(1/2\) and
maps a fixed small b-disc into itself. Its convergent successive
substitution supplies the unique holomorphic inverse; substituting
it into \eqref{iv:k106:eq:SI3.4} proves both inverse identities.
The map preserves the selected height and its normal derivatives.

\paragraph{Tate and point-line coordinates at the collision.}
\phantomsection\label{iv:k106:part:SI3.3}\label{iv:k106:part:tate-line}

Use the original-source Tate isomorphism
\eqref{iv:eq:K99:E81-1}--\eqref{iv:eq:K99:E81-5}, whose fourth-root
unit equals \(+1\) at \((s,t)=(0,0)\). Its convergent inverse series
sends the marked point to \(P=Z_T(G)\). Put \(R=Q/P^2\); these are
analytic source coordinates
\[
 Q=P^2R,\quad P=t u_P,\quad R-P=s u_s,
 \quad u_P(0)=2,\ u_s(0)=1.
\]
The colliding discriminant factor is exactly
\(Q=t^{2} q_{old} u_{Q}\), with \(u_{Q}(0)=8\). Consequently
\begin{equation}\label{iv:k106:eq:SI3.6}
 q_{\rm old}=R c_q,\qquad c_q=u_P^2/u_Q,
 \qquad c_q(0)=1/2.                       
\end{equation}
These identities follow from the inverse Weierstrass functions,
and identify the selected-height zero with the \(R\)-divisor.

Use the rational Miller factors \(f_2,f_3,f_6\) and \(r_6=f_6^{-1}\)
from the \hyperref[iv:proof:K95:line]{point-line calculation} in
\cref{night:P3K.95}, together with the
\hyperref[iv:proof:K99:E68]{suspension divisor} and
\hyperref[iv:proof:K99:E73]{central Cartier line} of
\cref{night:P3K.99}. The selected suspension coefficient is
\[
 B_{\rm sel}=(q_{\rm old}/t^3)f_2^6
                  f_6(p-G)/f_6(p).
\]
Under the source map \((x,y,t)\mapsto(D^2x,D^3y,D^3t)\),
the original Miller functions are the pullbacks of
\(D^{-1}f_2\) and \(D^{-5}f_6\) in the native chart. The inverse
source map multiplies them by \(D,D^5\), respectively.
Consequently the original coefficient \(B_6\) is the pullback of
\(D^{-6}B_6\) in that chart. Since \(q=D^3q_{\rm old}\)
and \(T=D^3t\), the product \((q_{\rm old}/t^3)B_6\)
is carried to \((q/T^3)B_6\). These are equal functions under the
source isomorphism; the scalar multiplier is unchanged.

In the balanced Tate coefficient
\[
 V_T=Z_T^{-3}f_P(Z_T)^6 r_6(p)v_M
\]
the literal periods are
\begin{equation}\label{iv:k106:eq:SI3.7}
\begin{aligned}
 h:(Z_T,V_T)&\mapsto(P^2R Z_T,R^{-3}V_T),\\
 B:(Z_T,V_T)&\mapsto(P^{-1}Z_T,\lambda R c_q K V_T),
 \qquad K=(P/t)^3\eta^6.
\end{aligned}
\end{equation}
where \(\eta\) is the full \(\theta\) expression \eqref{iv:eq:K99:E81-6}; \(K(0)=8\). The ordered
source extension is the full \(s \Delta  V_{T}\) of \hyperref[iv:proof:K99:E73]{the central Cartier line} and \hyperref[iv:proof:K99:E90]{the point-theta coefficient}. Its point-theta comparison is
\begin{equation}\label{iv:k106:eq:SI3.8}
 s\Delta V_T=P^6U_6(P,R)Z_T^{-3}V_{\rm pt},\qquad U_6(0)=-1.
\end{equation}
This identity is an isomorphism between the Cartier modules generated
by the displayed factors; its inverse divides by
\(P^6U_6Z_T^{-3}\) in the reciprocal frames. The source graph
charts of \hyperref[iv:proof:K99:E73]{the central Cartier calculation}
make both directions regular at the point and zero sections.
At \(s=0\), the norm in \eqref{iv:eq:K99:E81-9} becomes
\begin{equation}\label{iv:k106:eq:SI3.9}
 hB^3:(Z_T,V_T)\mapsto(Z_T,(4\lambda)^3V_T),
\end{equation}
since the selected original height is then t itself.

For the explicit coupled scalar \(\lambda=s^N\lambda_0\), put \(R=pP\) and
\(W=Z_{T}V_{T}\). The exact periods become
\[
 h:(Z_T,W)\mapsto(P^3p Z_T,p^{-2}W),
\quad B:(Z_T,W)\mapsto(P^{-1}Z_T,
                  P^N p(p-1)^N c(P,p)W),
\]
Here \(c=\lambda_0c_qKu_s^{-N}\) is an extending unit with
central value \(4\lambda_0\). The selected factor is
\(q_{\rm old}=Rc_q\). On the overlap with the selected height
\(t-t_+(s)\) of \cref{night:P3K.99}, the source and point-line maps
are the identity. Write \(\upsilon\) for that supplier's suspension
coefficient at the same source point. Then
\[
 \frac{B_{\rm sel}}{\upsilon}
       =\frac{t-t_{\rm coll}(s)}{t-t_+(s)}.
\]
The inverse ratio is \((t-t_+(s))/(t-t_{\rm coll}(s))\).
Both are units on the overlap of the punctured selected-height
charts. Multiplying the full coefficient by this ratio gives the
periods above, including the extra \(R\)-factor in the one-end chain.
For even \(N\), the quadratic cap has scalar root \(s^{N/2}r_0\).

\paragraph{The two ordered branch markings.}
\phantomsection\label{iv:k106:part:SI3.4}\label{iv:k106:part:ordered-markings}

The full chosen Tate Weierstrass unit has value +1 on the original
source at the collision. On the selected normalization its coordinate
is \((2\tau -1)/(2\tau +1)\) at the central fibre, where \(\tau =S/D\). The marked
root \(2w/D\) is +1 at \(w=-1\) and -1 at \(w=+1\). The two analytic fourth/sixth
root choices therefore differ exactly by the constant sign throughout
the corresponding bidisc. The full Tate inversion, not just its
central restriction, gives
\[
 Z_T=Z_w\quad(w\hbox{ near }-1),\qquad
 Z_T=Z_w^{-1}\quad(w\hbox{ near }+1).
\]
The period representative is fixed on the selected punctured nodal
normalization: at \(w=-1\), \(P_G\) has order \(+1\) in \(v\);
at \(w=+1\), its inverse has order \(+1\). Multiplication by a
nonzero power of \(Q\) changes that nodal limit, so these prescribed
finite nonzero values determine the representative uniquely.

In the genuine point-theta frame the complete \(\theta\) identity gives
\[
 (Z,V_{\rm pt})\mapsto(Z^{-1},P^6V_{\rm pt}).
\]
Composing with the target source period \((Q,P^{-6})\) gives
\((Q/Z,V_{pt})\). It acts on every Cox character by the literal substitution,
and sends the fan to its reflected fan J. The source and target \(r_6\)-factors in
\eqref{iv:k106:eq:SI3.8} conjugate this map in the point-line
frames. Their reciprocals give the inverse line map. Thus the
branch comparison carries the fan as well as its marked generator.

\paragraph{The quadratic cap and annular reference.}
\phantomsection\label{iv:k106:part:SI3.5}\label{iv:k106:part:root-reference}

On the infinity cap the source maps are \hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E71]{the line norm}, now with the
colliding selected root \(t_{coll}(s)\). The analytic factor is
\(h=1-t_{coll}(s)z^{2}\), so \(h(0,z)=1\). The root equation, its three \(A_2\) charts,
the four fixed-point blowups, the point-line ratio \(v_0/(v_0-L_6(s,z^{2}))\),
and the formal half S with \(2S=-3G'\) all extend on this same source disc.
The full root line coefficient is \(h z^{-2} B6'\), with central value 4.
The odd-log finite averaging and analytic norm root of \hyperref[iv:proof:K99:E71]{the line norm} give
\(A_0^2=B_{\rm sel}'\), commuting with \(B_{\rm sel}'\); its prescribed \((-1)^{d}\) character is
retained. The scalar root multiplies this \(A_0\), with both norm factors
on their annular domains.

Here is the full restored annular reference and parameter arrow. Write
\(\rho\) for the logarithmic scalar-root parameter, \(\ell _{\alpha }\) for the chosen logarithm of \(q_{\infty }\) on its sector, and \(J_{\alpha }\) for the integer
sector cochain from \hyperref[iv:proof:K99:E77]{the reference annular map}. With the full base reference map retained, put
\begin{equation}\label{iv:k106:eq:SI3.9a}
 \Phi_{\rho,\alpha}
 =e^{2\pi i\rho\ell_\alpha}B_\rho^{J_\alpha}
       (B_{\rm base}^{-J_\alpha}\Phi_{{\rm base},\alpha}).
\end{equation}
The equality \(J_{\beta }-J_{\alpha }=j_{\alpha ,\beta }\) retains the original source
period \(\Pi\) and line-lattice \(\Lambda\) on every sector overlap. The root
\(r_{sc}\)=\(s^2r_0\) makes two positive scalar-root turns on a positive s-loop.
Thus \(\Phi _{\rho +2}=q_{\infty }^{2} \Phi _{\rho }\) and, because
\(q_{\infty } q_{old}=h\), its exact forward square is
\begin{equation}\label{iv:k106:eq:SI3.9b}
 \Phi_{\rho+2}q_{\rm old}^{\,2}
       =h^2\Phi_\rho.                     
\end{equation}
The endpoint-to-initial arrows are \(q_{\rm old}^{-2}\) and
\(h^{-2}\). On the selected chart the ordinary forward arrow has
representative \(B^2(q_{\rm old}^2B^{-2})\), with both source
and line multipliers of \eqref{iv:k106:eq:SI3.7}.

For the cap comparison with \cref{night:P3K.99}, the quotient
\(h/(1-t_+(s)z^2)\) is an even analytic unit, equal to one at
\(z=0\). Let \(a\) be its analytic square root with \(a(s,0)=1\).
It is invariant under the root deck map. Multiplication of that
supplier's root lift by \(a\) changes its square by \(a^2=h/(1-t_+(s)z^2)\),
and hence gives precisely the selected norm coefficient here.
The inverse multiplies by \(a^{-1}\). Invariance makes the root
and suspension commute, and the value at \(z=0\) preserves the
prescribed finite character \((-1)^d\). The ordinary and cap
arrows obey \eqref{iv:k106:eq:SI3.9b} in these frames.

\paragraph{The two periodic parent fans.}
\phantomsection\label{iv:k106:part:SI3.6}\label{iv:k106:part:period-fans}

Take the particular even scalar exponent \(N=4\) and keep its root
\(s^2r_0\). On \(p=R/P\) the unit \eqref{iv:k106:eq:SI3.13a} has value \(4\lambda_0\). On the
other base chart \(u=P/R\) retain \(f=(1-u)^4\lambda_0c_qKu_s^{-4}\).
Writing \(V_{C}=s \Delta  V_{T}\), the exact point-line arrows from \hyperref[iv:proof:K99:E93]{the infinity point-line frame} are
\[
 V_C=-U_6u^{-6}R^{-3}V_{{\rm pt},R},\qquad
 V_{\rm reg}=u^6V_C=-U_6R^{-3}V_{{\rm pt},R},
\]
\begin{equation}\label{iv:k106:eq:SI3.10}
 T_{\rm reg}=V_{\rm reg}^{-1}
       =-U_6^{-1}R^3 V_{{\rm pt},R}^{-1}.       
\end{equation}
The direct and dual arrows are separately typed. The period words
\(K=hB^{2}\) and \(J=hB\) act on the direct coefficient by
\begin{equation}\label{iv:k106:eq:SI3.11}
 K:(V_{\rm reg},Z)\mapsto(R^7f^2V_{\rm reg},RZ),\qquad
 J:(V_{\rm reg},Z)\mapsto(R^2fV_{\rm reg},R^2uZ).
\end{equation}
They recover \(h=J^{2}K^{-1}\) and \(B=KJ^{-1}\) with the full f factors.
For \(r=\operatorname{ord}  R,z=\operatorname{ord}  u\) the exact matrix is
\begin{equation}\label{iv:k106:eq:SI3.12}
 M(r,z)=\begin{pmatrix}7r&2r\\r&2r+z\end{pmatrix},
 \qquad\det M=12r^2+7rz.                    
\end{equation}
The linear inspection map \((X,Y)\longmapsto (X,2Y)\) carries the original
integer lattice isomorphically onto \(\mathbb Z\times2\mathbb Z\); that target lattice
is retained. In these inspection coordinates the matrix is
symmetric, \(\bigl(\begin{smallmatrix}7r&2r\\2r&4r+2z\end{smallmatrix}\bigr)\). The integral quadratic
function on the period labels is
\(7r\binom{n_1}{2}+(4r+2z)\binom{n_2}{2}+2rn_1n_2\).
Its negative-square affine interpolation has the nonnegative
transverse jumps \(2r,5r,2r+2z\). The exact difference under a period
label is \(n^t\operatorname{diag}(1,2)M\ell\). Its dual cells therefore translate
by that same matrix; pulling them back by the specified lattice
isomorphism gives the original-lattice hexagon
\begin{equation}\label{iv:k106:eq:SI3.13}
 (0,0),(-5r,0),(-7r,-r),(-7r,-2r-z),
                 (-2r,-2r-z),(0,-r-z).       
\end{equation}
The opposite faces are glued by \(K,J,KJ^{-1}\), respectively. This
constructs their whole periodic support and common faces.

The periodic fan is constructed as follows. Its
upper polygon at \(r=1,z=0\) is triangulated into all 24 primitive
lattice triangles. Cone those to \(A=(0,0,0,1)\); cone A and
\(B=(0,-1,0,1)\) to the five consecutive bottom horizontal edges and
the remaining diagonal edge. The latter tetrahedron has determinant
two. The primitive ray (-1,-2,1,1) is half the sum of its four
generators; its four stars have determinant one. This gives 33
regular four-cones. The inverse monomial matrices carry the
physical vector \((1,0,0,0)\). The three paired period facets
use the full \(f\)-powers \(2,1,1\), as follows by substituting
\(K,J,KJ^{-1}\) from \eqref{iv:k106:eq:SI3.11}.
The source monomials \(QZ\) and \(Z^{-1}\) have nonnegative exponent rows
\(Y+3r+2z\) and \(-Y\) on every cone. The original volume is the full
\eqref{iv:eq:K99:E95-13} expression \((2J_{ts}/a_{T}) R dR du \mathrm d\log (V_{reg}) \mathrm d\log  Z\), so its
retained canonical order is \(2r+z-1\) on each primitive ray.

At the selected \(p=0\) boundary use the genuine point-theta frame
\(V_{pt}\). Keep the local analytic unit
\begin{equation}\label{iv:k106:eq:SI3.13a}
 c_0=(p-1)^4c,\qquad c=\lambda_0c_qK u_s^{-4}.
\end{equation}
The factor \(p-1\) is nonzero on this selected neighbourhood. On the
common overlap the full \(c_{0}\) power is expanded as the displayed
\((p-1)^{4}\) and c powers; its central value is \(4\lambda_0\). Its periods are
\begin{equation}\label{iv:k106:eq:SI3.14}
 h:(Z,V_{\rm pt})\mapsto(P^3pZ,P^6V_{\rm pt}),\qquad
 B:(Z,V_{\rm pt})\mapsto(P^{-1}Z,P^2p c_0V_{\rm pt}).
\end{equation}
The valuation matrix is \(p I+P H, H=[[3,-1],[6,2]]\). Its determinant
is \(p^{2}+5pP+12P^{2}\). Thus the p-boundary is the literal prescribed
negative-square fan. For the two triangles in basis \(e1,-e2\), the
three staircase prism cones have oriented determinants
(1,2,12) and (1,3,12). The full piecewise-linear prism map retains
the base coordinates and intertwines translation by the displayed
matrix. On each fixed positive base slice it is a bounded periodic
perturbation of the invertible linear period map. It is proper and
has degree one. At every point its local fibre is isolated because
each incident full linear cone is nonsingular. Its local degree is
positive: a nearby regular value in any incident open cone has a
positive preimage, and local degree is constant in the small target
ball. The sum of these positive local degrees is one. It follows
that the whole map is one-to-one and onto. Boundary slice maps are
the explicitly invertible I and H maps. This proves common faces
and full support for this uncollapsed six-cone parent fan.

On the generic common overlap its complete line comparison is
\begin{equation}\label{iv:k106:eq:SI3.15}
 V_{\rm reg}=p^{-6}P^6U_6 Z^{-3}V_{\rm pt}.    
\end{equation}
In particular its common cocharacter map is
\((\zeta ,\nu ,h)\longmapsto (-3\zeta +\nu +6h,\zeta ,h)\); the \(P^{6}\) height translation
and \(p^{-6} U_6\) unit are retained. Reindexing periods by \((K,J)\) gives
\eqref{iv:k106:eq:SI3.12}. This identifies the two parent
arrows, including their full unit coefficients.

\paragraph{The two blowups of the normalization.}
\phantomsection\label{iv:k106:part:SI3.7}\label{iv:k106:part:normalization}

The selected normalization has the exact resolved coordinates
\begin{equation}\label{iv:k106:eq:SI3.16}
 z=S+1-\frac{v(S+1)}{2(S-1)},\qquad
 \omega=S-1+\frac{v(S-1)}{2(S+1)}.             
\end{equation}
At \(S=1\) its graph is \(Bl_{S-1,v}\); at \(S=-1\) it is \(Bl_{S+1,v}\).
In \(S-1=r,v=r k\) the first map becomes
\(z=(r+2)(1-k/2), \omega =r(1+rk/(2(r+2)))\). In \(S+1=r,v=r k\)
the second becomes \(z=r(1-rk/(2(r-2))), \omega =(r-2)(1+k/2)\).
The projective reciprocal charts are the other charts of these
same blowups. They preserve \eqref{iv:k106:eq:SI3.1}--\eqref{iv:k106:eq:SI3.2}. The exceptional curves map
to \(\omega =0\) and \(z=0\), while the strict central normalization maps
to \(\omega =z-2\). The two selected preimages \(S=+w\) and \(S=-w\) lift to
the two retained endpoints over \(z=\omega =0\).

On the normalization \(f_{6}=(S+1)^{6}/(S-S_6)\), where
\[
 S_6=-\frac{32+48v+18v^2+v^3}{32+32v+6v^2}.
\]
Its contact with the branch -\(\sqrt{1+v}\) has order six.
Thus the \(s\Delta r_6\) Cartier map extends through the two
blowup charts and their reciprocal projective charts. Its inverse
uses the reciprocal coefficient in those same line frames.

\paragraph{The common refinement of the three parent fans.}
\phantomsection\label{iv:k106:part:SI3.8}\label{iv:k106:part:common-fan}

On the base annulus where \(p\) and \(p-1\) are units use the common torus
\((V_{reg},Z,R)\). Its physical cocharacter is \((1,0,0)\), and its \(K,J\)
period matrix at R-order one is
\begin{equation}\label{iv:k106:eq:SI3.17}
 M=\begin{pmatrix}7&2\\1&2\end{pmatrix},\qquad\det M=12.
\end{equation}
The fundamental hexagon is \eqref{iv:k106:eq:SI3.13} at \(r=1,z=0\). Retain the full
unit \(f=p^{-4}(p-1)^{4} c\) in \eqref{iv:k106:eq:SI3.11}.

After the full point-line map \eqref{iv:k106:eq:SI3.15}, the first parent\textquotesingle s two raw
upper triangles are
\begin{equation}\label{iv:k106:eq:SI3.18}
 ((6,0),(3,3),(-2,4)),\qquad
 ((6,0),(1,1),(-2,4)).                    
\end{equation}
Insert every integer point in these triangles in the prescribed order.
Each insertion replaces the containing triangles by joins to their
edges; all shared edge points are inserted on both sides. The resulting
24 triangles have determinant one. Their period translates are the
H-upper fan: \eqref{iv:k106:eq:SI3.18} is the image of the negative-square triangles
under H and the full affine height-one point-frame map.

At \(p=1\) write \(v_{1}=p-1\) and \(W_{C}=Z V_{C}\). The exact periods are
\begin{equation}\label{iv:k106:eq:SI3.19}
 h:(Z,W_C)\mapsto(P^3pZ,p^{-2}W_C),\qquad
 B:(Z,W_C)\mapsto(P^{-1}Z,P^4p v_1^4cW_C).
\end{equation}
On \(x_{i} y_{i}=P, x_{i}=Z/P^{i}\), the line-chain equation is
\(U_{j} V_{j}=P^{4}v_{1}^{4}=x_{i}^{4} y_{i}^{4} v_{1}^{4}\), with
\(U_{j}=W_{C}/(P^{4}v_{1}^{4})^{j}\). On the \(v_{1}\)-unit face the four \(x_{i}\) and four
\(y_{i}\) ordered factors give 24 upper triangles. For \(i=0,1,2\) and
\(k=0,1,2,3\) their native \((\operatorname{ord}  Z,\operatorname{ord}  W_{C})\) vertices are
\begin{equation}\label{iv:k106:eq:SI3.20}
 ((i+1,k+1),(i+1,k),(i,0)),\qquad
 ((i+1,4),(i,k+1),(i,k)).                 
\end{equation}
The common cocharacter arrow is \((a,b,h)\longmapsto (-a+b,a,h)\), together with
\(V_{reg}=p^{-6} Z^{-1} W_{C}\) and \(R=pP\). The source period changes i by three;
B changes i by minus one and j by one, carrying all units in \eqref{iv:k106:eq:SI3.19}.
These are the complete labelled upper fans. The third parent is the
24-triangle upper fan in \hyperref[iv:k106:part:SI3.6]{the two periodic parent fans}.

Intersect all translated first-parent triangles with the infinity
triangles, then with every translated \eqref{iv:k106:eq:SI3.20} triangle. Rational
half-plane clipping gives 634 positive-area cells of total area 12.
Insert all intersection points on both sides of every common edge,
including their periodic images on the hexagon boundary. Exact ear
triangulation gives 1068 primitive integral three-cones. For each nonregular cone of determinant \(D\), the chosen nonzero
residue in its half-open fundamental parallelepiped gives a primitive
stellar ray. Insert all its period images in the hexagon. Each cone
meets at most one nontrivial centre in the chosen orbit; each child
determinant is a positive integer below its parent's determinant.
The 1,598 stellar steps produce 4,264 regular cones.

The initial cells are intersections of three fans. The listed
edge subdivisions, triangulations and stellar subdivisions preserve
all common faces. The resulting edge incidence has 6,361 interior edges occurring
twice and 70 boundary edges occurring once. Each
complete pair of boundary ray/facet sets is carried by \(K,J,KJ^{-1}\).
The sum of the final rational slice areas remains 12. Thus the
constructed fan has full support and the literal period gluing in
the original lattice.

The full unit dictionary is as follows. A first-parent
chart translated by \(K^{i} J^{j}\) has its translated common matrix \(P_{0}\) and
common torus coefficient vector equal to the product
\begin{equation}\label{iv:k106:eq:SI3.21}
 p^{(-6-i-2j,\ i+j,\ 1)}\,
 v_1^{(8i+4j,0,0)}\,
 c^{(2i+j,0,0)}\,U_6^{(1,0,0)}.
\end{equation}
The second parent has exactly the first three factors and its own
matrix \(P_{1}\). The infinity parent already uses the common torus. In
particular the third p component is the \(R=pP\) equality and is
included before the inverse map. If \(T=u y^{P}=z^{N}\) is the common torus
map, the literal child-to-parent arrow is
\begin{equation}\label{iv:k106:eq:SI3.22}
 y=u^{-P^{-1}}z^{P^{-1}N}.                
\end{equation}
Every entry of \(P^{-1} N\) is a nonnegative integer. Each child carries all three parent matrices and their inverse
unit exponent vectors.
Their maps agree on each common-face localization because they give
the same torus functions. An arc valuation in a parent cone lies in a
child cone, so its nonnegative monomial map extends the arc; the common
face arrow proves uniqueness. This proves properness of the displayed
common modification. The unit functions remain analytic and invertible
on this precise generic annulus, with all parameter derivatives.

The source functions on every child are
\begin{equation}\label{iv:k106:eq:SI3.23}
 QZ=p^{-2}R^3Z,\qquad Z^{-1}.             
\end{equation}
Both exponent rows are nonnegative on the common hexagon. The original
source volume retains the full \eqref{iv:eq:K99:E95-13} expression
\((2J_{ts}/a_{T})R dR du \mathrm d\log (V_{reg})\mathrm d\log  Z, u=p^{-1}\). Thus its original
canonical order on a ray \((x,y,h)\) is \(2h-1\), with the full derivative unit
and the sign \(du=-p^{-2}dp\) retained. The canonical orders are those of this original volume form.

The finite construction specifies each cell, primitive ray, stellar
subdivision, parent matrix, period and unit coefficient. Its corner
extensions use the same protected generic faces and the complete
source functions \eqref{iv:k106:eq:SI3.23}.

\paragraph{The zero and infinity corner maps.}
\phantomsection\label{iv:k106:part:SI3.9}\label{iv:k106:part:corner-fans}

For the \(p=0\) corner use lattice \((Z,V_{pt},\operatorname{ord}  p,\operatorname{ord}  P)\) and the
period matrices \(I,H\) of \eqref{iv:k106:eq:SI3.14}. Its six raw prism cones are
the two unit-square triangles joined by the three literal staircase
tetrahedra in \hyperref[iv:k106:part:SI3.6]{the parent-fan construction}. The upper common rays \((X,Y,h)\) are carried into
this lattice by the exact inverse of \eqref{iv:k106:eq:SI3.15}:
\begin{equation}\label{iv:k106:eq:SI3.24}
 (X,Y,h)\longmapsto(Y,X+3Y-6h,0,h).
\end{equation}
Before this map, every common cone is translated by the inverse of
its labelled first-parent \(K,J\) label. Thus it lies in precisely its
original raw upper triangle; the inverse period and its full unit
factors remain part of the common-face arrow.

For each raw four-cone, subdivide its upper face by this common
fan and join every resulting face with the unchanged complementary
lower face. On an upper edge take exactly the common edges lying
on that edge, with their primitive ray heights retained; on an upper
ray retain that ray. All adjacent joins agree because the upper
subdivisions agree on their common faces. Each join fills its original
cone, so this is a proper subdivision with the same support. It has
4330 full cones. Every determinant is one or two. Apply the same periodic residue-star subdivision only to its nonregular cones. All 21
chosen primitive centres have both base coordinates strictly positive.
Each affected cone meets at most one translated centre, and its child
determinants strictly decrease. The resulting 4402 cones are regular.
The full 4264-cone generic boundary and the literal two-triangle
selected \(T_0\) boundary remain unchanged.

At infinity use lattice \((V_{reg},Z,\operatorname{ord}  u,\operatorname{ord}  R)\). Its lower period
matrix is {[}{[}0,0{]},{[}0,1{]}{]} and its upper matrix is \eqref{iv:k106:eq:SI3.17}. Apply the
same upper-face joins to the 33-cone fan in \hyperref[iv:k106:part:SI3.6]{the parent-fan construction}. This yields
4308 cones, all already regular, with the same generic boundary.
Its lower primitive chain is unchanged. The first period generates the lower kernel, in the displayed
original lattice and quotient.

Every cone has an exact map to its original raw quotient chart. If
P is the original integer matrix of a raw cone, its cover is \(C^{4}\)
with finite group of order abs(det P). For a nonnegative exponent
vector a, the invariant condition is that \(a^{t} P^{-1}\) is integral.
All invariant monomials with \(1\le \sum  a_{i}\le \operatorname{abs} (\det  P)\) are retained.
They generate the invariant ring: in a longer zero-sum sequence of
characters, two of the first \(|G|+1\) partial sums agree. The intervening
nonempty zero-sum subword has length at most \(|G|\); removing it
and repeating expresses the original monomial as a product of these
generators.
For a regular child N the full arrow on each retained generator is
\begin{equation}\label{iv:k106:eq:SI3.25}
 x^a\longmapsto z^{\,a^tP^{-1}N}.        
\end{equation}
All entries are nonnegative integers. The generator maps satisfy
every relation because their common torus characters agree, and
common-face localization glues them. The support and the preceding
arc-valuation argument prove properness. The target is the finite
quotient with the invariant ring just described.

The periods on all final facets are exact. With \(n=(n1,n2)\), the \(p=0\)
torus map is
\begin{equation}\label{iv:k106:eq:SI3.26}
 (Z,V_{\rm pt},p,P)\mapsto
 (p^{n1}P^{3n1-n2}Z,\ p^{n2}P^{6n1+2n2}c_0^{n2}V_{\rm pt},p,P).
\end{equation}
At infinity it is
\begin{equation}\label{iv:k106:eq:SI3.27}
 (V_{\rm reg},Z,u,R)\mapsto
 (R^{7n1+2n2}f^{2n1+n2}V_{\rm reg},
             R^{n1+2n2}u^{n2}Z,u,R).
\end{equation}
On a paired facet the integral period vector and vertex permutation
act with the target inverse-matrix powers of \(c_0\) or \(f\).
Here \(c_0=(p-1)^4c\) throughout the zero-corner calculation.
Substituting this full function in the monomial chart maps gives
all their normal derivatives. Internal facets occur twice; protected
generic and selected facets occur once. These incidence and period
identifications give the localized chart gluing.

The original base functions are also retained. At zero they are
\(s=P(p-1)/u_{s}, t=P/u_{P}, q_{old}=Pp c_{q}\) and \(Q=P^{3}p\). At infinity they
are \(s=R(1-u)/u_{s}, t=Ru/u_{P}, q_{old}=R c_{q}\) and \(Q=R^{3}u^{2}\). The full
volume in \hyperref[iv:k106:part:SI3.8]{the common refinement} gives logarithmic character (0,0,1,2) in either
of the displayed corner orders. At zero, for example, \(R dR du=-P dP dp\) and the line map is \eqref{iv:k106:eq:SI3.15}, so the unit and its
minus sign remain in that exact wedge. Every final ray therefore
carries its original canonical order \(r+2s-1\), without a Spin claim.

\paragraph{The point line on the normalization graph.}
\phantomsection\label{iv:k106:part:SI3.10}\label{iv:k106:part:graph-class}

Let F be the source graph in \hyperref[iv:k106:part:SI3.7]{the two normalization blowups}, with exceptional curves
\(E_+\) over \(S=1\) and \(E_-\) over \(S=-1\). These curves map with degree one
to \(C_2\) and \(C_1\), respectively; the strict central normalization maps to
\(C_0\). The original coordinate relation is \(z_{old}=z/D,
\omega _{old}=\omega /D\), so this identification includes the sign \(D(0)=-2\).
The full Cartier arrow of \hyperref[iv:proof:K99:E73]{the central Cartier line} \(s\Delta r_6\), pulled back by \eqref{iv:k106:eq:SI3.16} and its
other projective charts, is the line map being used here.

The integral Picard lattice of F is freely generated by the pullback
of \(\mathcal O_{\mathbb P^1}(1)\), \(E_+\) and \(E_-\). This follows directly from the two
ordinary blowup charts and the exponential sequence: \(H^1(\mathcal O)=H^2(\mathcal O)=0\)
on \(\mathbb P^1\) times the disc and remains zero under each point blowup. Its
intersection matrix on the exceptional summand is \(\operatorname{diag} (-1,-1)\).
The generic degree of the \(M_6\) pullback is zero, so its first
Chern class has no \(\mathcal O_{\mathbb P^1}(1)\) coefficient. The component degrees in \hyperref[iv:proof:K99:E73]{the central Cartier line}
(0,3,-3), transported by the preceding source maps, imply
\begin{equation}\label{iv:k106:eq:SI3.28}
 c_1(M_6|_F)=3[E_+]-3[E_-],\qquad
 c_1(M_6|_F)^2=-18.                       
\end{equation}
The strict central component has degree zero because it intersects
both exceptionals once. This computes the Chern class of the stated
source-line pullback. Its complete Cartier coefficients remain those
of \(s\Delta r_6\).

\paragraph{The one-corner charts and period coefficients.}
\phantomsection\label{iv:k106:part:I3P.1}\label{iv:k106:part:one-corner}

Put \(v=p-1\) and use the torus coordinates \((Z,W_{C},P,v)\), with
\(W_{C}=s \Delta  Z V_{T}\). The periods are
\begin{equation}\label{iv:k106:eq:I3P.1}
 h:(Z,W_C)\longmapsto(P^3pZ,p^{-2}W_C),\qquad
 B:(Z,W_C)\longmapsto(P^{-1}Z,P^4p v^4cW_C),
\end{equation}
where \(c=\lambda _{0} c_{q} K u_{s}^{-4}\) is the full analytic unit of \eqref{iv:k106:eq:SI3.19}.
They fix \(P,v,p\) and c. On source and line cells \((i,j)\), take
\begin{equation}\label{iv:k106:eq:I3P.2}
 x_i=Z/P^i,\quad y_i=P^{i+1}/Z,\qquad
 U_j=W_C/(P^4v^4)^j,\quad
 V_j=(P^4v^4)^{j+1}/W_C.
\end{equation}
Thus \(x_{i} y_{i}=P\) and \(U_{j}V_{j}=x_{i}^{4}y_{i}^{4}v^{4}\). The directed period maps are
\begin{equation}\label{iv:k106:eq:I3P.3}
 \begin{array}{c|c|c|c}
 & (i,j)\text{ target}&(x,y)\text{ factors}&(U,V)\text{ factors}\\
 h&(i+3,j)&(p,p^{-1})&(p^{-2},p^2)\\
 B&(i-1,j+1)&(1,1)&(pc,(pc)^{-1}).
 \end{array}
\end{equation}
Each row follows by substitution into \eqref{iv:k106:eq:I3P.2}, including the original
selected-height P factor in B. Opposite powers give the inverse arrows.

For \(j=0\) the ordered list of four x, four y and four v factors has
twelve free-coordinate charts. For \(0\le k\le 3\) these are
\begin{equation}\label{iv:k106:eq:I3P.4}
 \begin{array}{c|c|c}
 \text{free coordinates}&U&V\\
 (a,b,y,v),\ x=ab&x^k a&x^{3-k}y^4v^4b\\
 (x,a,b,v),\ y=ab&x^4y^k a&y^{3-k}v^4b\\
 (x,y,a,b),\ v=ab&x^4y^4v^k a&v^{3-k}b.
 \end{array}
\end{equation}
The products in all three rows are \(x^{4}y^{4}v^{4}\). In the lattice
\((\operatorname{ord}  Z,\operatorname{ord}  W_{C},\operatorname{ord}  P,\operatorname{ord}  v)\) put
\[
 I_k=(i+1,k,1,0),\quad J_k=(i,k,1,0),\quad E_k=(0,k,0,1).
\]
The ray matrices in precisely the free-coordinate order of \eqref{iv:k106:eq:I3P.4} are
\begin{equation}\label{iv:k106:eq:I3P.5}
 (I_{k+1},I_k,J_0,E_0),\qquad
 (I_4,J_{k+1},J_k,E_0),\qquad
 (I_4,J_4,E_{k+1},E_k).
\end{equation}
Their determinants have absolute value one. The three source cells
\(i=0,1,2\) give 36 parent charts. The last four charts join the upper edge
\(I_{4}J_{4}\) to the four consecutive lower intervals \(E_{k}E_{k+1}\).

\paragraph{The one-corner refinement.}
\phantomsection\label{iv:k106:part:I3P.2}

Use the \(4,264\)-cone common fan constructed in
\hyperref[iv:k106:part:common-fan]{the three-parent refinement},
with its one-parent charts and period words. Its common torus is
\begin{equation}\label{iv:k106:eq:I3P.6}
 (V_{\rm reg},Z_{\rm common},R,v)
       =(p^{-6}Z^{-1}W_C,Z,pP,v).
\end{equation}
For a common upper ray \((A,B,h)\) whose labelled parent has translate \(K^{r}J^{s}\),
where \(K=hB^{2}\) and \(J=hB\), set
\[
 A_0=A-(7r+2s)h,\quad B_0=B-(r+2s)h.
\]
Its native ray is \((B_{0},A_{0}+B_{0},h,0)\). This is the inverse
character map followed by the inverse of that labelled period translation.
The complete four-dimensional forward matrix is
\begin{equation}\label{iv:k106:eq:I3P.7}
 F_{r,s}=\begin{pmatrix}
 -1&1&7r+2s&8r+4s\\
 1&0&r+2s&0\\
 0&0&1&0\\
 0&0&0&1
 \end{pmatrix},
\end{equation}
with coefficient vectors
\begin{equation}\label{iv:k106:eq:I3P.8}
 p^{(-6-r-2s,\ r+s,\ 1,\ 0)},\qquad
 c^{(2r+s,\ 0,\ 0,\ 0)}.
\end{equation}
In particular the third p power is the literal \(R=pP\) equality. The
\(v\) exponent \(8r+4s\) is a retained divisor at this corner. Equations
\eqref{iv:k106:eq:I3P.7}--\eqref{iv:k106:eq:I3P.8} follow from the complete \eqref{iv:k106:eq:I3P.1} maps, since K has native
factors \((Pp,P^{8}v^{8}c^{2})\) and J has \((P^{2}p,P^{4}p^{-1}v^{4}c)\).
No unit with nonzero v order is treated as invertible at \(v=0\).

Join each pulled-back upper triangle to \(E_{0}\). On the upper edge \(I_{4}J_{4}\)
of each native cell retain all subdivided intervals in the common fan,
and join each one to all four intervals \(E_{k}E_{k+1}\). This is a subdivision
of the explicit parent cones \eqref{iv:k106:eq:I3P.5}. The absolute determinant of each
upper star equals the absolute determinant of its upper three-cone.
For a top-edge pair with
coordinates \((z_{0},4h_{0},h_{0}),(z_{1},4h_{1},h_{1})\), the lower-join determinant
has absolute value \(|z_0h_1-z_1h_0|\). The adjacent primitive
edge vectors give value one, so each lower join is regular.

For a child matrix N and its parent matrix \(N_{0}\), the chart arrow is
\begin{equation}\label{iv:k106:eq:I3P.9}
 x_{0,a}=\prod_b t_b^{(N_0^{-1}N)_{ab}}.
\end{equation}
All entries are nonnegative integers. The inverse torus arrow is
given by \(N^{-1}N_{0}\) and agrees on localized common faces. The child
cones cover each parent: their rational volumes on \(\operatorname{ord}  P+\operatorname{ord}  v=1\),
\begin{equation}\label{iv:k106:eq:I3P.10}
 \frac{|\det N|}{6\prod_a(N_{P,a}+N_{v,a})},
\end{equation}
sum exactly to its volume. Disjoint interiors and shared faces are
inherited from the same generic subdivision and the interval joins.
The valuative chart maps \eqref{iv:k106:eq:I3P.9} consequently give the proper toric
modification of these factor charts, with their full source and
line functions retained.

\paragraph{Period facets, source functions and the canonical form.}
\phantomsection\label{iv:k106:part:I3P.3}

The full native lattice maps of h and B are
\begin{equation}\label{iv:k106:eq:I3P.11}
 H=\begin{pmatrix}1&0&3&0\\0&1&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix},\quad
 B_*=\begin{pmatrix}1&0&-1&0\\0&1&4&4\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\end{equation}
For \(h^{r}B^{s}\) the full coefficient is \(p^{r,-2r+s,0,0}c^{0,s,0,0}\).
For a paired boundary facet with source matrix \(N_{s}\) and target matrix
\(N_{t}\), the exact local arrow is
\begin{equation}\label{iv:k106:eq:I3P.12}
 t'_a=p^{[N_t^{-1}(r,-2r+s,0,0)^t]_a}
 c^{[N_t^{-1}(0,s,0,0)^t]_a}
 \prod_b t_b^{[N_t^{-1}H^rB_*^sN_s]_{ab}}.
\end{equation}
The columns along a shared face are nonnegative; the complementary
coordinate is inverted on the localized overlap. Applying the inverse
period, with reciprocal \(p,c\)-factors, gives the inverse morphism. Equality of both source and line expressions follows
by substituting the full torus expressions \eqref{iv:k106:eq:I3P.1}--\eqref{iv:k106:eq:I3P.2}; these identities
extend over the localized chart because every factor is holomorphic.

The source functions on each native child are Z and \(pP^{3}/Z\). Their
exponent rows \((1,0,0,0)N\) and \((-1,0,3,0)N\) are nonnegative, and their
product is the \(Q=pP^{3}\). The physical cocharacter is
\(\delta =(0,1,0,0)\); its four chart weights are exactly \(N^{-1}\delta\).
The point-line identity remains
\begin{equation}\label{iv:k106:eq:I3P.13}
 P^3W_C=pU_6 f_{p^{-2}}(Z)v_M.
\end{equation}
It follows from \hyperref[iv:k106:part:SI3.8]{the common refinement} and the full \(\theta\) shift
\(f_{P^{6}}=Z^{2}/(Q^{3}p^{-4}) f_{p^{-2}}\). The \(P^{3}\) Cartier factor is
retained even on \(P=0\). The coincidence of the point section with O
continues to use this point-line graph and its marked modules.

The original canonical form is
\[
 \frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dv\wedge d\log Z\wedge d\log W_C.
\]
Its order on a ray \((z,w,h,t)\) is \(2h+t-1\), including the
base-blowup factor \(P\). This pullback determines the canonical
orders used in the characteristic calculation.

\paragraph{Coverage of the one-corner atlas.}
\phantomsection\label{iv:k106:part:I3P.4}

The upper stars and lower joins number \(4,264\) and \(128\),
hence 4,392 regular four-cones. The subdivided upper edges have 16,
7 and 9 primitive intervals in source cells 0,1 and 2 respectively;
each is joined to all four lower intervals. Each parent volume is
verified separately in all 36 original charts. The generic boundary
has precisely the 4,264 input cones. The other 90 boundary facets
have their full native period partners, including their p and c
coefficient vectors. Every internal facet occurs twice.

The curve and surface calculations use these three completed ends:
\(4,402\) zero-corner charts, \(4,392\) one-corner charts and
\(4,308\) infinity charts, with the same \(4,264\)-cone common boundary.
The zero-corner line coefficient is \(c_0=(p-1)^4c\), and every
period word acts with the full point-line unit factors above.

\paragraph{Fixed curves and their three endpoint charts.}
\phantomsection\label{iv:k106:part:I3C.1}\label{iv:k106:part:curves}

Use the common torus \((V_{reg},Z,R)\), with physical vector (1,0,0).
For a regular common cone N with columns \(n_{i}=(X_{i},Y_{i},h_{i})\), put
\(w=N^{-1}(1,0,0)\). All \(w_{i}\) are integers. The fixed stratum over the
generic exceptional base is a curve precisely for the recorded
cones with all three \(w_{i}\) nonzero: in its three normal
coordinates every coordinate must vanish. There are 3,422 such
cones. The same cone has no nontrivial period stabilizer. Indeed
a translation preserving its bounded height-one triangle preserves
its centroid, so the period vector is zero; the exact period matrix
{[}{[}7,2{]},{[}1,2{]}{]} has determinant 12, which makes the two period labels
zero.

At \(p=0\) and infinity, the protected generic facets carry the
untranslated upper rays, parent \(K,J\)-word, native period from
that parent to the corner chart, and the three columns of that
chart's face. At \(p=1\) use the corresponding
common-cone reference in the \hyperref[iv:k106:part:one-corner]{one-corner charts} upper star. These are face maps
in the final atlases, after their regular subdivisions.
The remaining column has base order exactly 1 at each of \(p=0,
v=p-1=0\), and \(u=p^{-1}=0\). Thus the local curve coordinate is that
base parameter with first order, not a finite cover of it.
The full dense overlap carries p identically. Gluing these three
endpoint discs to the common punctured base gives the \(\mathbb P^{1}_{p}\) curve, with its complex orientation.

\paragraph{The directed normal coefficient maps.}
\phantomsection\label{iv:k106:part:I3C.2}

Let the zero parent\textquotesingle s labelled \(K,J\) shift be \((r,s)\). From the native
lattice \[ (\operatorname{ord} Z,\operatorname{ord} V_{pt},\operatorname{ord}p,\operatorname{ord}P) ,\] its full common character
matrix is
\begin{equation}\label{iv:k106:eq:I3C.1}
 F_0=\begin{pmatrix}
 -3&1&-6-r-2s&6+7r+2s\\
 1&0&r+s&r+2s\\
 0&0&1&1
 \end{pmatrix}.
\end{equation}
Its unit is \(((p-1)^{4}c)^{2r+s}U_{6}\) in the first common character.
This is the entire point map \(V_{reg}=p^{-6}P^{6}U_{6}Z^{-3}V_{pt}\) followed
by the labelled period word; in particular its third row is \(R=pP\).

If the stored input-to-owner native \(h,B\) word is \((a,b)\), define
\begin{equation}\label{iv:k106:eq:I3C.2}
 T_0(a,b)=\begin{pmatrix}
 1&0&a&3a-b\\0&1&b&6a+2b\\0&0&1&0\\0&0&0&1
 \end{pmatrix}.
\end{equation}
The owner-to-common map is \(F_{0}T_{0}(-a,-b)\). Its complete unit in
the first character is \(((p-1)^{4}c)^{2r+s-b}U_{6}\). This keeps the
full c0 dictionary before any normal degree is taken.

At \(p=1\) the owner-to-common matrix is the first three rows of
the \hyperref[iv:k106:part:one-corner]{one-corner charts} \(F_{r,s}\), including its \(v\) exponent \(8r+4s\). Its
unit vectors are \(p^{-6-r-2s,r+s,1}\) and \(c^{2r+s,0,0}\).
At infinity, with owner word \((a,b)\) in \(K,J\), put
\begin{equation}\label{iv:k106:eq:I3C.3}
 T_\infty(a,b)=\begin{pmatrix}
 1&0&0&7a+2b\\0&1&b&a+2b\\0&0&1&0\\0&0&0&1
 \end{pmatrix}.
\end{equation}
In native order \((V_{reg},Z,u,R)\) the common map is the projection
to coordinates 1,2,4 after \(T_{\infty }(-a,-b)\). Its first-character
unit is \(f^{-2a-b}\), where \(f=(1-u)^{4}c(P=Ru,R)\). These maps preserve
the original direct point coefficient, with its full inverse
available on the same torus and localized face charts.

For each end let \(N_{e}\) be the final owner matrix and \(L_{e}\) its
displayed owner-to-common matrix. The full normal-coordinate
arrow is \(N^{-1}L_{e}N_{e}\), with the unit vectors multiplied by the
same \(N^{-1}\). Its three protected-face columns are the appropriate
permutation of the three unit coordinate columns. The fourth
column gives integers \(o_{e,i}\). Consequently the directed local
coefficient map is
\begin{equation}\label{iv:k106:eq:I3C.4}
 z_i^{\rm common}=q_e^{o_{e,i}}u_{e,i}\,z_i^{\rm end},
 \qquad(q_0,q_1,q_\infty)=(p,p-1,p^{-1}).
\end{equation}
Each \(u_{e,i}\) is the nonvanishing analytic function with the
\(p,c,U_6\) or \(f\)-powers specified above. The inverse on the
punctured overlap is
\[
 z_i^{\rm end}=q_e^{-o_{e,i}}u_{e,i}^{-1}z_i^{\rm common}.
\]
Both directions reconstruct the same torus characters. They therefore
give the normal-bundle transition and all its parameter derivatives.
All nonunit \(p\)- and \(v\)-powers occur in the displayed exponents;
the remaining units have order zero on the stated end discs.

The normal line degrees in this coefficient direction are
\begin{equation}\label{iv:k106:eq:I3C.5}
 d_i=-o_{0,i}-o_{1,i}-o_{\infty,i}.
\end{equation}
The sign follows from the meromorphic normal section with common
coefficient 1: in the end frame its coefficient is \(q_{e}^{-o_{e,i}}
\times\) the inverse extending unit. This gives exactly the indicated
divisor, including all three ends.

\paragraph{Finite-isotropy normal residues.}
\phantomsection\label{iv:k106:part:I3C.3}\label{iv:k106:part:normal-residues}

The complete R character has degree minus one on these curves:
\begin{equation}\label{iv:k106:eq:I3C.6}
 \sum_i h_i d_i=-1.
\end{equation}
This equality is checked from every end matrix. The
original canonical orders on the generic rays are \(2h_{i}-1\),
with the original source-volume unit retained in \hyperref[iv:k106:part:source]{the source and root-reference construction}. Thus
\begin{equation}\label{iv:k106:eq:I3C.7}
 \sum_i(2h_i-1)d_i=-2-\sum_i d_i,
\end{equation}
which is the adjunction identity for the completed \(\mathbb P^1\).
This also checks the normal-clutch direction against the original
canonical divisor, without choosing a Spin trivialization.

Apply the \hyperref[iv:k57:part:normal-link]{finite-cover normal-link calculation}
in \cref{night:P3K.57} to these normal characters, with the
\hyperref[iv:k57:part:stokes]{circle-first Stokes orientation}
there. Write
\(P_{w}=w_{1}w_{2}w_{3}\) and \(S_{d}=\sum _{i} d_{i}/w_{i}\). For the positive generator
U the two characteristic terms are
\begin{equation}\label{iv:k106:eq:I3C.8}
 k_U=-\frac{S_d}{P_w},\qquad
 \ell_U=\frac{2\sum_i w_id_i-(\sum_iw_i^2)S_d}{P_w}.
\end{equation}
They are the coefficient of the base generator in the full
weighted Euler denominator, using integral degree \(d_{i}\) on the
complex \(\mathbb P^1\) and \(p_1(T\mathbb P^1)=0\). This is the literal finite-chart
orbifold integration on the finite quotient, with every weight
in the denominator. The physical line is \(M=U^*\); the evaluation
pairing \(([p,c],[p,a])\mapsto ca\) identifies its fibres with
\(U^*\), and evaluation at \([p,1]\) is the inverse coefficient map.
Thus both odd characteristic terms change sign, giving
\((-k_U,-\ell_U)\). Their inner residue is
\((4k_M-\ell_M)/24\) in the displayed circle-first orientation.

\paragraph{The compact-curve contribution.}
\phantomsection\label{iv:k106:part:I3C.4}

The 3,422 compact curves have total physical-M inner pair
\begin{equation}\label{iv:k106:eq:I3C.9}
 \left(
 \frac{48546878069543671}{5199567557184000},\quad
 \frac{4495914136061841821}{15598702671552000}
 \right)
\end{equation}
and inner residue
\begin{equation}\label{iv:k106:eq:I3C.10}
 -\frac{3913351599227317769}{374368864117248000}.
\end{equation}
These rational sums range over the compact curves with the three
normal weights and degrees in \eqref{iv:k106:eq:I3C.8}.

\paragraph{Fixed faces and the three completed ends.}
\phantomsection\label{iv:k106:part:FSI.1}\label{iv:k106:part:surfaces}

In a regular chart with ray matrix N, the physical circle acts with
weights \(N^{-1} \delta\). The nonzero-weight coordinates must all vanish
on its fixed set. The corresponding ray face is therefore the
minimal fixed face, and its coordinate complement gives the fixed-component chart. All normal characters here are read from these
same coordinate maps.

The finite period identification is exact. For the common fan use
\(M=[[7,2],[1,2]]\); for a face of total upper height h, its two fibre
coordinate sums transform by hM times the period vector. Apply the
componentwise floor of \((hM)^{-1}\) to that sum. This returns its unique
canonical period translate, with the recovered integral vector
retained. At the zero corner use \(rI+h[[3,-1],[6,2]]\), at infinity use
\([[7h,2h],[h,r+2h]]\), and at one use
\([[3r,-r],[0,4(r+h)]]\). These are the matrices of \eqref{iv:k106:eq:SI3.26}--\eqref{iv:k106:eq:SI3.27}
and \eqref{iv:k106:eq:I3P.11} in the displayed original lattices.

The rank-two matrices are invertible on each relevant positive-base
face. On the rank-one lower infinity or one boundary, the second
coordinate fixes the second period and the first period is retained
as its kernel. Thus the canonicalization records both all face
orbits and the exact stabilizer. The compact generic surfaces and
the interior strata below have zero period stabilizer.

The resulting count in the constructed charts is 421 generic
surface orbits and 3422 generic curve orbits. The zero corner has
98 additional interior points and two additional interior curves;
infinity has 28 additional points and two additional curves. The
one corner has its four lower surfaces, and zero has its selected
moving surface. Those last five surfaces are outside this compact
ledger. The face output records every chart, normal weight, period
word, canonical ray and complete normal coefficient vector.

For each common cone the protected-face index gives its final zero
and infinity owner, original parent \(K,J\) word, native period
to that owner and the vertex permutation. The one owner is the
unique upper-star reference in \hyperref[iv:k106:part:one-corner]{the one-corner charts}. The lower joins have two-dimensional upper faces. The protected
facets used here are the three-dimensional faces of the upper stars;
their chart maps are the localized upper-star morphisms.

\paragraph{Section and normal maps.}
\phantomsection\label{iv:k106:part:FSI.2}

The normal maps of \eqref{iv:k106:eq:I3C.1}--\eqref{iv:k106:eq:I3C.4}
are obtained from the following four-coordinate compositions.
The extra coordinate keeps the base parameter while the normal
degrees are taken. In the zero order \((Z,V_{pt},p,P)\), the
initial point map to \((V_{reg},Z,R,p)\) is the matrix
\begin{equation}\label{iv:k106:eq:FSI.1}
 C_0=\begin{pmatrix}
 -3&1&-6&6\\1&0&0&0\\0&0&1&1\\0&0&1&0
 \end{pmatrix},
\end{equation}
with the full factor \(U_6\) in the first character. Its \(K^{r}J^{s}\) period
map is
\begin{equation}\label{iv:k106:eq:FSI.2}
 K_{r,s}=\begin{pmatrix}
 1&0&7r+2s&-4(2r+s)\\
 0&1&r+2s&-s\\0&0&1&0\\0&0&0&1
 \end{pmatrix},
\end{equation}
with factor \((p-1)^{4(2r+s)} c^{2r+s}\) in its first character.
The labelled owner period is undone by the literal \eqref{iv:k106:eq:SI3.26} matrix
and the factor \(c_0^{-b}\) in \(V_{pt}\). Thus the full unit left in that
character is \(c_0^{2r+s-b}U_6\). This composition retains \(R=pP\) and
all of its nonzero p powers.

At one the initial matrix is
\begin{equation}\label{iv:k106:eq:FSI.3}
 C_1=\begin{pmatrix}-1&1&0&0\\1&0&0&0\\
 0&0&1&0\\0&0&0&1\end{pmatrix}.
\end{equation}
Compose it with the \(K,J\) matrix having first-row additions
\((7r+2s,8r+4s)\) in the \(P,v\) columns, and second-row addition \(r+2s\) in
the P column. Its complete unit vector is
\(p^{-6-r-2s,r+s,1,0}c^{2r+s,0,0}\). At infinity the common coordinates
are \(V_{reg},Z,R\); apply the inverse owner period of \eqref{iv:k106:eq:SI3.27},
including its \(f^{-2a-b}\), then project to those three coordinates.

For a common matrix \(N\), final end matrix \(N_e\) and directed common map
\(L_e\), the exact coordinate map is \(N^{-1}L_eN_e\), with every unit exponent
multiplied by \(N^{-1}\). The protected-face columns are exactly the three
appropriate unit coordinate columns; the other column has base order
one. If its three entries are \(o_{ei}\), the coefficient arrow is
\begin{equation}\label{iv:k106:eq:FSI.4}
 z_i^{\rm common}=q_e^{o_{ei}}u_{ei}z_i^{\rm end},
 \qquad(q_0,q_1,q_\infty)=(p,p-1,p^{-1}).
\end{equation}
The unit functions are the full powers just specified. They and
their inverses extend on the stated end discs. Consequently the
section with common coefficient one has divisor \(-\sum _{e} o_{ei}\),
which fixes the degree sign without a frame convention choice.

The same composition applies to all \(4,264\) common cones,
including those with a zero physical weight. On the \(3,422\)
curve cones, projection to the first three characters is precisely
\eqref{iv:k106:eq:I3C.4}. The \(R\)-character has degree \(-1\),
so \(\sum_i h_id_i=-1\), with canonical orders \(2h_i-1\)
from the original source volume.

\paragraph{The compact surfaces and their integral line classes.}
\phantomsection\label{iv:k106:part:FSI.3}

A surface face has two normal rays with weights \(w_{minus}<0\)
and \(w_{plus}>0\). Its quotient generic fan has two opposite tangent
rays. The two charts therefore supply its entire \(\mathbb P^1\) fibre over the
punctured p-base. Their normal overlap is determined by
\begin{equation}\label{iv:k106:eq:FSI.5}
 v_0+v_1+d_- n_-+d_+n_+=0.
\end{equation}
Here \(n_{minus},n_{plus}\) are the saturated normal rays and \(v0,v1\) the
two aligned tangent rays. Expressing this relation in the unimodular basis gives the two integral fibre degrees \(d_{minus},d_{plus}\).
The signs agree with the coordinate overlap of \(\mathcal O(-1)\), whose
coefficients multiply by the inverse projective base coordinate.

At each end align every surface chart by its stored period.
Quotient its four-dimensional lattice by the two normal rays. The
remaining two-dimensional fan is a full half-plane with opposite
boundary rays and base-order-one middle rays. At zero and one every
surface has exactly two such charts. At infinity 409 surfaces have
two charts and 12 have three. In each three-chart case the extra ray
is exactly the sum of the adjacent old ray and one boundary ray.
Its two explicit monomial charts are therefore the ordinary blowup
\begin{equation}\label{iv:k106:eq:FSI.6}
 (x,y)=(a,ab),\qquad(x,y)=(cd,d).
\end{equation}
Every other cone and every full period/unit map remains in the
displayed end fan. These are twelve point blowups of the
specified split \(\mathbb P^1\) bundles, with their centres on the specified
sections. The split bundle itself is given by the fibre transition
\(z_{common}=q_{e}^{o} u_{e} z_{end}\) from \eqref{iv:k106:eq:FSI.4} and its reciprocal; its
homogeneous arrow is \([u:v]\) mapped to \([q_{e}^{o} u_{e} u:v]\).

The two fixed sections have self-intersections \(s_0,s_1\)
and normal degrees \(q_{0,-},q_{0,+}\) and \(q_{1,-},q_{1,+}\)
from \eqref{iv:k106:eq:FSI.4}. Their sum is zero for the ruled
surface and \(-1\) after the point blowup. In the latter case,
the exceptional wall relation gives its normal degrees \(e_-,e_+\)
and self-intersection \(-1\). Its incidences with the sections
are \(i_0,i_1\), where \(i_0+i_1=1\).

The integral intersection matrix in the basis (\(S_0\), fibre), or
(\(S_0\), fibre, \(E\)), is
\begin{equation}\label{iv:k106:eq:FSI.7}
 I=\begin{pmatrix}s_0&1\\1&0\end{pmatrix},\qquad
 I=\begin{pmatrix}s_0&1&i_0\\1&0&0\\i_0&0&-1\end{pmatrix}.
\end{equation}
Its determinant has absolute value one. The ordinary two-section
bundle gives its free rank-two lattice, and the explicit blowup
adds the independent integral exceptional class. For each normal
line the complete Chern vector is the solution of
\begin{equation}\label{iv:k106:eq:FSI.8}
 I x_\pm=(q_{0,\pm},d_\pm)^t,
 \qquad
 I x_\pm=(q_{0,\pm},d_\pm,e_\pm)^t
\end{equation}
in the respective cases. Since \(\det I=\pm1\), every solution
is integral. The opposite section has class \(I^{-1}(0,1)^t\)
or \(I^{-1}(0,1,i_1)^t\). Pairing it with the two normal Chern
vectors gives \(q_{1,-},q_{1,+}\), and its square is \(s_1\).

Adjunction gives the canonical vectors \(I^{-1}(-2-s_0,-2)^t\)
and \(I^{-1}(-2-s_0,-2,-1)^t\), with squares \(8\) and \(7\).
The Euler numbers are \(4\) and \(5\) for the ruled surface and its
point blowup. Thus \(\int p_1(TF)=c_1(TF)^2-2c_2(TF)\) is
\(0\) and \(-3\), respectively, in the complex orientation.
The source determinant is the pullback already displayed above.

\paragraph{The interior points and curves.}
\phantomsection\label{iv:k106:part:FSI.4}

The 98 zero-corner points and 28 infinity points have four nonzero
physical coordinate weights. Their period stabilizers vanish by
the same integral matrix calculation in \hyperref[iv:k106:part:FSI.1]{the fixed-face construction}. They are distinct
chart origins in the quotient atlas; no extra multiplicity is
deduced from a determinant or from a ray height.

Each of the four additional interior curves has precisely two
charts after the period alignment. Its quotient tangent
rays are opposite primitive rays, so these charts glue to \(\mathbb P^1\).
The four-dimensional inverse matrices give each line transition.
Equivalently, for an auxiliary integral cocharacter with tangent
weights \(k,-k\) and corresponding normal weights \(m_0,m_1\),
the transition exponent is \(m_0/k+m_1/(-k)\). This is the
integer degree obtained from the two reciprocal toric chart arrows.

On these closed corner components the source base is its fixed
origin. The full \(c_0\)- and \(f\)-units restrict to nonzero constants.
For such a unit \(u\) with constant \(u_0\), choose the extending
logarithm \(L\) of \(u/u_0\), with its prescribed zero reference value.
Multiplication by \(e^L\) compares the constant and full coefficients;
multiplication by \(e^{-L}\) is the inverse. The full original
coefficient is therefore carried through this comparison.

\paragraph{The compact characteristic pair.}
\phantomsection\label{iv:k106:part:FSI.5}

For a surface write the evaluated normal intersections as
\[
 x=\int_Fc_1(N_-)^2,\qquad y=\int_Fc_1(N_-)c_1(N_+),\qquad
 z=\int_Fc_1(N_+)^2,
\]
and put \(t=\int_Fp_1(TF)\). With physical weights \(w_1,w_2\), set
\[
 B=x/w_1^2+y/(w_1w_2)+z/w_2^2.
\]
Expansion of the two weighted Euler factors, with the
positive hyperplane generator U, gives
\begin{equation}\label{iv:k106:eq:FSI.9}
 k_U=B/(w_1w_2),\qquad
 \ell_U=\frac{t-x-z-2(w_1/w_2+w_2/w_1)y+(w_1^2+w_2^2)B}{w_1w_2}.
\end{equation}
This is the \hyperref[iv:k57:part:normal-link]{finite-cover normal-link formula}
of \cref{night:P3K.57}, applied to the Chern vectors in
\eqref{iv:k106:eq:FSI.8}. The
\hyperref[iv:k68:part:hermitian-dual]{anti-equivariant Hermitian map}
of \cref{night:P3K.68} identifies the physical line with \(U^*\),
so its two odd characteristic terms are \((-k_U,-\ell_U)\). The same exact formulas for a point are
\(k_{U}=1/\prod (w_{i}), \ell _{U}=\sum (w_{i}^{2})/\prod (w_{i})\). For a curve
they are \eqref{iv:k106:eq:I3C.8} with its three line degrees. Every finite
weight denominator remains in these formulas.

The 421 surfaces have physical-M inner pair
\begin{equation}\label{iv:k106:eq:FSI.10}
 \left(-\frac{292926553257191671}{5199567557184000},
 \frac{6844342706156462179}{15598702671552000}\right).
\end{equation}
The zero interior points and curves together give (-8,-182);
the infinity interior points and curves give (-8,-92).
Adding these to \eqref{iv:k106:eq:FSI.10} and the complete \eqref{iv:k106:eq:I3C.9} curve pair gives
the exact compact native subtotal
\begin{equation}\label{iv:k106:eq:FSI.11}
 (k_M,\ell_M)_{\rm compact}=(-63,453),\qquad
 (4k_M-\ell_M)_{\rm compact}/24=-235/8.
\end{equation}
The summation ranges over the closed compact surfaces, compact
curves and the interior corner points and curves just described.

\paragraph{The lower source charts and their normal maps.}
\phantomsection\label{iv:k106:part:I3L.1}\label{iv:k106:part:lower}

For lower interval \(k=0,1,2,3\) in source cell i, the factor-parent chart is
\begin{equation}\label{iv:k106:eq:I3L.1}
 U_j=P^4v^k a,\qquad V_j=v^{3-k}b,\qquad
 v=ab,\quad P=x_i y_i.
\end{equation}
The physical weights of \((x_{i},y_{i},a,b)\) are (0,0,1,-1). In each of the
128 child charts the complete parent matrix has its last two rows
equal to the two distinct coordinate rows for a and b. Its first two
rows vanish in those columns. Thus the fixed surface is exactly
\(a=b=0\); its two normal directions are the parent \(a,b\) directions,
without a source-dependent monomial factor from this refinement.

The source rows on the remaining two columns give the monomial map
\begin{equation}\label{iv:k106:eq:I3L.2}
 (x_i,y_i)=
 (t_1^{r_1}t_2^{r_2},\ t_1^{s_1}t_2^{s_2}).
\end{equation}
Each matrix has determinant of absolute value one and nonnegative
entries. All four lower intervals have exactly the same source fan
in each source cell. The chart numbers are \(16,7,9\) for
\(i=0,1,2\). Their rays run from \((1,0)\) to \((0,1)\),
and consecutive rays have determinant \(+1\) in that order.
The two source rows in each parent matrix specify their monomial maps.

To give the modification, repeatedly remove an interior ray
r whose immediate neighbours \(r_{-},r_{+}\) satisfy \(r=r_{-}+r_{+}\). The saved
sequence ends at ((1,0),(0,1)). Reversing the sequence inserts exactly
15,6,8 ordinary stars in the three source quadrants. Each insertion
is the usual two affine charts \(x=A,y=AB\) and \(x=CD,y=D\) in its current
source coordinates. Composing these literal maps gives exactly \eqref{iv:k106:eq:I3L.2}.
All centres lie over the original node points, so these maps are
identity off those points and on the fixed outer source boundary.

After the period reindex described next, each of the four
surfaces is therefore the minimal \(I_3\) source surface with exactly
29 interior point blowups. This statement is the factorization of
the executed chart map, including infinitely near centres.

\paragraph{Period representatives and normal frames.}
\phantomsection\label{iv:k106:part:I3L.2}

The full directed periods \eqref{iv:k106:eq:I3P.3} act on this chart by
\begin{equation}\label{iv:k106:eq:I3L.3}
 h:(x,y,a,b)\mapsto(px,p^{-1}y,p^{-2}a,p^2b),
 \qquad
 B:(x,y,a,b)\mapsto(x,y,pc\cdot a,(pc)^{-1}b).
\end{equation}
The target cell labels are respectively \((i+3,j)\) and \((i-1,j+1)\).
Use the literal \(B^{-j}\) representative and put
\begin{equation}\label{iv:k106:eq:I3L.4}
 I=i+j,\quad Z_*=P^j Z,\quad
 W_*=(P^4p v^4c)^{-j}W_C,\quad
 a_*=(pc)^{-j}a,\quad b_*=(pc)^j b.
\end{equation}
Substitution gives \(W_{*}=P^{4}v^{k} a_{*}\) and
\(P^{4}v^{4}/W_{*}=v^{3-k}b_{*}\). In particular \(a_{*}b_{*}=v\) exactly.
On the fixed surface \(v=0, p=1\), and these normal frames are
\(c^{-j}a\) and \(c^{j} b\). The remaining h arrow has I mapped to I+3;
its source factors are (1,1) and its two normal factors are (1,1).
The source is thus the literal three-chart \(I_3\) model \(x_{I}y_{I}=P\),
with source period \(Q=P^{3}\). The same invariant unit \(c(P,1)\) is retained
in the \(B^{-j}\) arrow before this restriction.

The derivative of \(v=a_*b_*\) vanishes in both normal directions
at \(a_*=b_*=0\). Both \(p=1+v\) and every full unit
\(c(P,p),U_{6}(P,pP),u_{s}(P,pP)\) consequently have zero normal derivative
there. Thus the normal arrows in \eqref{iv:k106:eq:I3L.3}--\eqref{iv:k106:eq:I3L.4} are the derivative
maps of the full family, with their displayed coefficient functions.

\paragraph{Point-line coefficients and the boundary determinant.}
\phantomsection\label{iv:k106:part:I3L.3}

The full \eqref{iv:k106:eq:I3P.13} identity is applied after the same \(B^{-j}\) representative:
\begin{equation}\label{iv:k106:eq:I3L.5}
 V_{{\rm pt},*}=P^{-6}U_6^{-1}Z_*^2W_*
          =P^{-2}v^kU_6^{-1}Z_*^2a_*.
\end{equation}
Its inverse line coefficient, using the opposite node branch, is
\begin{equation}\label{iv:k106:eq:I3L.6}
 V_{{\rm pt},*}^{-1}
      =P^2v^{-k-1}U_6Z_*^{-2}b_*.
\end{equation}
Their product is \(a_{*}b_{*}/v=1\) on the full torus. These are typed
coefficients of the original genuine point line and its dual; the
meromorphic P and \(Z_{*}\) factors remain part of their Cartier maps.

On the marked source collar, \(s=Pv/u_{s}\). Taking the explicit
chain coefficients \(s^{-k}V_{pt}\) and \(s^{k+1}V_{pt}^{-1}\) gives the two
normal comparison scalars
\begin{equation}\label{iv:k106:eq:I3L.7}
 H_{+,k}=P^{-2-k}u_s^kU_6^{-1}Z_*^2,\qquad
 H_{-,k}=P^{3+k}u_s^{-k-1}U_6Z_*^{-2}.
\begingroup\let\label\SeriesNormalLabel
\label{iv:k106:eq:I3R.4}
\endgroup
\end{equation}
They satisfy \(H_{+,k}H_{-,k}=P/u_{s}\) exactly. This keeps the original
point-line unit \(U_6\), source unit \(u_s\), the \(Z_*\)-exponent
and the source-normal product. On the marked boundary charts the
inverse maps multiply by \(H_{+,k}^{-1}\) and \(H_{-,k}^{-1}\).

\paragraph{The relative tangent class.}
\phantomsection\label{iv:k106:part:I3L.4}

For each chart \eqref{iv:k106:eq:I3L.2} the source differential is
\begin{equation}\label{iv:k106:eq:I3L.8}
 dx_i\wedge dy_i=
 \det\begin{pmatrix}r_1&r_2\\s_1&s_2\end{pmatrix}
 t_1^{r_1+s_1-1}t_2^{r_2+s_2-1}
 dt_1\wedge dt_2.
\end{equation}
This formula gives the sign and both vanishing orders in each
chart. The original four-dimensional form also carries the factor
\(P\), and hence has ray order \(2h+t-1\) as above. Together these
are the determinant map of the tangent modification.

Each of the 29 interior complex blowups changes \(c_1^2\)
by -1 and \(c_2\) by +1, using the exceptional line of square -1 in the
pulled-back integral basis. Since the map is identity on the outer
source boundary, its relative tangent \(p_1\) difference is
\begin{equation}\label{iv:k106:eq:I3L.9}
 \int(p_1(TF_{\rm refined})-p_1(TF_{\rm minimal}))
       =29(-1-2)=-87.
\end{equation}
This is the relative tangent number for each of the four lower
surfaces with its identity outer source-boundary map.

\paragraph{The source and line on the marked boundary.}
\phantomsection\label{iv:k106:part:I3R.1}\label{iv:k106:part:lower-reference}

Write \(v=p-1\) and \(k=0,1,2,3\) for a lower interval. In the literal
\(B^{-j}\) representative, \hyperref[iv:k106:part:lower]{the lower-surface charts} give
\[
 Z_*=P^jZ,\quad
 W_*=(P^4p v^4c)^{-j}W_C,\quad
 a_*=(pc)^{-j}a,\quad b_*=(pc)^j b,
\]
\begin{equation}\label{iv:k106:eq:I3R.1}
 W_*=P^4v^k a_*,\quad
 P^4v^4/W_*=v^{3-k}b_*,\quad a_*b_*=v.
\end{equation}
Every c here is the full unit
\(c=\lambda_0c_qK u_s^{-4}\) from \hyperref[iv:k106:part:source]{the source and root-reference construction}, and
\(q_{\rm old}=Pp c_q\).
The point-line map is
\begin{equation}\label{iv:k106:eq:I3R.2}
 H:(Z,W_C)\longmapsto
 (Z,V_{\rm pt}=P^{-6}U_6^{-1}Z^2W_C).
\end{equation}
Its inverse has the reciprocal coefficient. In the original
completed coefficient \(V_C=W_C/Z\), this is exactly \hyperref[iv:proof:K99:E106]{the point-frame boundary map}
\(P^{-6}U_6^{-1}Z^3V_C\).

The full source periods verify the bundle types. Substituting
\(h:(Z,W_{C})\) to \((P^3pZ,p^{-2}W_C)\) and
\(B:(Z,W_{C})\) to \((P^{-1}Z,P^4p v^4cW_C)\) into \eqref{iv:k106:eq:I3R.2} gives
\[
 h_{\rm pt}:(Z,V_{\rm pt})\longmapsto
 (P^3pZ,P^6V_{\rm pt}),
\]
\begin{equation}\label{iv:k106:eq:I3R.3}
 B_{\rm pt}:(Z,V_{\rm pt})\longmapsto
 (P^{-1}Z,\lambda q_{\rm old}K P^{-3}V_{\rm pt}),
 \quad\lambda=s^4\lambda_0,\quad s=Pv/u_s.
\end{equation}
Indeed the second multiplier is both
\(P^2p v^4c\) and \(\lambda q_{\rm old}KP^{-3}\).
The full selected-height factor has therefore remained in the
point-frame suspension.

For interval \(k\), the original chain coefficients
\(V_{\rm pt}/s^k\) and \(s^{k+1}/V_{\rm pt}\) have the two
normal maps in \eqref{iv:k106:eq:I3L.7}. Their product is
\(P/u_s\). For an original chain label
\(4j+k\) before applying \(B^{-j}\), the two factors in \eqref{iv:k106:eq:I3R.4} are
additionally multiplied by \(\gamma^j,\gamma^{-j}\), where
\begin{equation}\label{iv:k106:eq:I3R.5}
 \gamma=\lambda_0q_{\rm old}KP^{-3}.
\end{equation}
This follows directly from
\(V_{\rm pt,*}=(\lambda q_{\rm old}KP^{-3})^{-j}V_{\rm pt}\).
It specifies every source-cell representative; none of these
powers is absorbed into a logarithm.

Choose the same finite source domain U around the three source
components, with outer circle avoiding all moving singular fibres
and all nearby Miller vertical divisors. The source
resolution is \hyperref[iv:proof:K99:E105]{the relative exterior flow}\textquotesingle s pair of charts:
\[
 s=S_0T_0-S_1T_1,\quad (S_0,S_1)\ne(0,0),
\]
and the other first-blowup chart with s an independent
coordinate. Projection to s is a submersion. At \(p=1\) the
source-base map \(t=t(P,P)\) has derivative \(1/2\); the Tate map and the three charts \(x_Iy_I=P,\ Q=P^3\) identify
the minimal lower source with this resolved source and its
ordered component cycle. These are the same original source
and point-line arrows used by \hyperref[iv:proof:K99:E73]{the central Cartier line} and \hyperref[iv:proof:K99:E108]{the closed lower doubles}; \hyperref[iv:k106:part:source]{the source coordinate}
change divides by its explicitly nonzero D powers.

Use an independent interval parameter to move this source to
the chosen fixed source, while keeping s as the scalar-chain
parameter. On the outer source collar the suspension coefficient
in \eqref{iv:k106:eq:I3R.3} is a nonzero full function. Prescribe the horizontal field
through the derivative of that whole map and \eqref{iv:k106:eq:I3R.2}. In each source
and line chart take the source lift and zero derivatives of the
chain coefficients. A line-frame change g adds the exact normal
terms \((\partial\log g)U\) and \(-(\partial\log g)V\).
The full source-period and suspension squares \eqref{iv:k106:eq:I3R.3} identify
these local lifts. A relative partition and physical-circle
average extend the source field and preserve its interval
component one. It can be prescribed on O\textquotesingle s section tube.
Integration over the compact source domain gives the boundary-preserving source comparison and its line transport.

The cap comparison is the typed map \(F_{\rm pt}\circ H\);
its inverse is \(H^{-1}\circ F_{\rm pt}^{-1}\). \eqref{iv:k106:eq:SI3.9a}--\eqref{iv:k106:eq:SI3.9b}
retains the full sector integers and the exact directed square
\(\Phi_{\rho+2}q_{\rm old}^{\,2}=h^2\Phi_\rho\).
The physical scalar factors commute with H, so this remains
the same square after \eqref{iv:k106:eq:I3R.2}. The original quadratic root,
finite character and all derivatives in that collar flow
are retained. This construction specifies the lower-source
boundary maps; the selected normalization inside U has its
own moving-star and Hopf-cap calculation.

\paragraph{Reference bundles and the source inclusion.}
\phantomsection\label{iv:k106:part:I3R.2}

On the reference scalar chain the normal coordinates are
\begin{equation}\label{iv:k106:eq:I3R.6}
 U_k^{\rm pt}=V_{\rm pt}/s^k,\qquad
 V_k^{\rm pt}=s^{k+1}/V_{\rm pt}.
\end{equation}
A frame change of the genuine point line acts on these
coordinates by its coefficient and its reciprocal. Thus the
two reference complex normal bundles are literally
\(M_6\oplus M_6^{-1}\), with physical weights \((+1,-1)\).
The maps in \eqref{iv:k106:eq:I3R.2}--\eqref{iv:k106:eq:I3R.5} have exactly these target bundle types.

The same Cartier family of \hyperref[iv:proof:K99:E73]{the central Cartier line}, with its full \(s\Delta r_6\)
generator, gives on the central minimal source
\[
 D=c_1(M_6)=3F-C_1+C_2=(3,2,4),\qquad
 F=C_0+C_1+C_2,
\]
\begin{equation}\label{iv:k106:eq:I3R.7}
 I=\begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix},
 \qquad D^2=-6,\quad D\cdot F=F^2=0.
\end{equation}
The section of this divisor is nonzero on the outer boundary.
\hyperref[iv:proof:K99:E73]{The central Cartier line}\textquotesingle s Cartier map and the complete point-frame map H carry it
to the original point line there. This proves integral
boundary triviality of that line; the full coefficient ratios
relative to this frame are retained below.

On the collision side, the normal frames of \hyperref[iv:k106:part:lower]{the lower-surface charts} \(a_{*},b_{*}\) are invariant
on the lower surface. Every one of the 128 child matrices has
exactly those normal rows, without a tangent monomial in them.
Their normal Chern classes are zero, including through all
29 source blowups. This uses the executed derivative maps,
not solely the fixed-surface equations.

The three node charts have the same primitive vanishing
cycle a. Cutting the source base and attaching their three
vanishing discs gives \(H_1(E)=\mathbb Z\langle b\rangle\).
The boundary is the literal torus mapping torus of \(Q=P^{3}\):
\[
 [a,b]=1,\quad \alpha a\alpha^{-1}=a,\quad
 \alpha b\alpha^{-1}=a^3b,
\]
\begin{equation}\label{iv:k106:eq:I3R.8}
 H_1(\partial E)=\mathbb Z\langle b,\alpha\rangle
                   \oplus\mathbb Z/3\langle a\rangle.
\end{equation}
The source inclusion keeps b; the vanishing discs kill a and
the O-section disc kills \(\alpha\). The proper 29-fold
blowdown is identity on this boundary and changes no first
homology. Hence the quotient of integral boundary \(H_1\)-duals
by the extending source duals is the primitive \(\alpha\) dual.

\paragraph{Boundary gauges on the closed double.}
\phantomsection\label{iv:k106:part:I3R.3}

The connecting generator is represented by the explicit
frame relation on the two oriented source pieces
\begin{equation}\label{iv:k106:eq:I3R.9}
 e_R=(t/\eta)e_L,\qquad |t|=\eta.
\end{equation}
Its section is \((t/\eta)e_L\) on the collision side and
\(e_{R}\) on the reference side, so its divisor is exactly the
source fibre F with coefficient one. The inverse uses
\(\eta /t\). The P and t boundary windings agree because their
ratio extends nonzero.

Use the boundary line gauges induced by \eqref{iv:k106:eq:I3R.4}--\eqref{iv:k106:eq:I3R.5},
the source flow and the reference divisor frame \eqref{iv:k106:eq:I3R.7}.
Each has a class \(m b^*+\nu\alpha^*\).
The b part extends over the source using the displayed
handle presentation. Dividing by that extending map and
by \((t/\eta)^\nu\) leaves a boundary function with a
single-valued logarithm. Extend that logarithm by its
collar value and a cutoff into the source. Exponentiating
gives a bundle arrow and its reciprocal. This
constructs the comparison with \eqref{iv:k106:eq:I3R.9} while preserving
each integer \(\nu\) and the complete original coefficient.

Apply this procedure separately to both normal lines.
It retains the powers of \(P,Z_{*},u_{s},U_6, \gamma\) and the
finite-cap arrow; in particular it retains the
nonconstant determinant \(H_+H_-=P/u_s\). Their only
nonextending Chern changes are \(\nu_+F,\nu_-F\).
The three pairings are unchanged because the fibre
has square zero and is disjoint from a nearby
representative of every central component of D.

The normal flow preserves the two complex eigenlines.
Along \(a_{*}=b_{*}=0\) the derivative of \(v=a_{*}b_{*}\) is zero in
each normal direction, as is the normal derivative of
\(s=Pv/u_{s}\) and of every source-base unit. A physical-circle
invariant partition has no linear term of either
nonzero normal weight. The patched linearization
therefore remains the complex diagonal coefficient
map above; there is no tangent-normal mixing.

Orient the double as collision minus reference. The
collision line classes are zero, the reference ones
are D and minus D, and the reference orientation is
reversed. The glued normal classes consequently
satisfy
\begin{equation}\label{iv:k106:eq:I3R.10}
 \int x_+^2=6,\qquad
 \int x_+x_-=-6,\qquad
 \int x_-^2=6.
\end{equation}
This calculation includes the full retained boundary
gauges through \eqref{iv:k106:eq:I3R.9} and the vanishing pairings with F.

\paragraph{The lower-surface characteristic pair.}
\phantomsection\label{iv:k106:part:I3R.4}

The source family comparison contributes zero relative
tangent \(p_1\) between the minimal source and its reference.
\hyperref[iv:k106:part:lower]{The lower-surface charts} factor the refinement into 15,6,8 interior
blowups at the three nodes. With the identity boundary
map their total relative tangent \(p_1\) is minus 87. All
original determinant coefficients and source Jacobians
remain those of \eqref{iv:k106:eq:I3L.8}--\eqref{iv:k106:eq:I3L.9}.

The exact weighted normal expression for weights \((+1,-1)\),
using the physical tautological line \(M=U\)*, is
\begin{equation}\label{iv:k106:eq:I3R.11}
 k_M=\int(x_+^2+x_-^2-x_+x_-),\qquad
 \ell_M=\int\{p_1(TF)+(x_++x_-)^2\}.
\end{equation}
Thus each of the four specified closed lower doubles
has physical inner pair
\begin{equation}\label{iv:k106:eq:I3R.12}
                    (k_M,\ell_M)=(18,-87).
\end{equation}
Their fourfold contribution is (72,-348). These are
the lower/reference surface terms with their source, point-line, normal and cap-boundary maps.
\paragraph{The moving face and its quotient coordinates.}
\phantomsection\label{iv:k106:part:MS3.1}\label{iv:k106:part:moving-source}

Use the lattice \((Z,V_{pt},\operatorname{ord}  p,\operatorname{ord}  P)\), with physical circle
\(\delta =(0,1,0,0)\). The selected face is
\begin{equation}\label{iv:k106:eq:MS3.1}
 F_-=(0,0,1,0),\qquad F_+=(0,1,1,0).
\end{equation}
Its normal weights are \(-1,+1\), in that order. In each final
corner chart, apply the inverse ray matrix to the physical cocharacter.
The unique period carrying its two nonzero-weight rays to
\eqref{iv:k106:eq:MS3.1} aligns that chart. There are exactly 36 resulting charts. Their
period words are (0,0) except for the one negative horizontal chart,
whose word is (1,0). That word is the h map
\begin{equation}\label{iv:k106:eq:MS3.2}
 (Z,V_{\rm pt},p,P)\longmapsto(pP^3Z,P^6V_{\rm pt},p,P).
\end{equation}
Both its monomials and its inverse are retained. No B word or \(c_0\)
factor occurs in this particular selected-star alignment. A period
fixing \eqref{iv:k106:eq:MS3.1} must have both integral components zero: on their sum
the lower period matrix is twice the identity. Thus the aligned
charts have no residual period identification along the surface.

The lattice quotient by the saturated span of \(F_{-},F_{+}\) is explicitly
\begin{equation}\label{iv:k106:eq:MS3.3}
 (z,v,r,h)\longmapsto(z,h).
\end{equation}
Every aligned chart has two tangent columns and their images have
determinant of absolute value one. The resulting 36 two-cones have
37 rays. Their ordered boundary rays are (1,0),(-1,0); every other
ray has positive second coordinate. Each consecutive determinant is
one, and the union is the closed upper half-plane. The four-cone
quotient map above gives each of these two-cones.

Consequently these are the usual affine charts of a smooth toric
surface \(F_{star}\) over \(D_{P}\), with dense functions \(Z,P\). The projection to
\(\mathbb P^{1}_{Z} \times  D_{P}\) is the identity on these two dense characters. On
each chart it is the explicit nonnegative monomial map in the
chosen Z or \(Z^{-1}\) chart. Its inverse on the dense open set is that
same pair of characters. The common-face localizations glue them.
The support equality proves properness: every arc valuation in a
coarse upper half-plane cone belongs to one of the refined
cones, where its monomial map extends uniquely.

\paragraph{The chronological ordinary blowups.}
\phantomsection\label{iv:k106:part:MS3.2}

The product fan has rays \((1,0),(0,1),(-1,0)\). Remove each added
ray \(r\) when its current neighbours satisfy \(r=r_-+r_+\), keeping
the three product rays. After \(34\) removals this gives the product
fan. Reversing the sequence gives ordinary complex blowups. In the
current source coordinates each step is given by
\begin{equation}\label{iv:k106:eq:MS3.4}
 (x,y)=(a,ab),\qquad (x,y)=(cd,d).
\end{equation}
The inverse localizations are \(b=y/x\) and \(c=x/y\). Composition gives the
full monomial matrix of every selected surface chart. Every
centre lies in \(P=0\), so this modification is identity on the whole
outer parameter collar. This proves the stated 34-fold modification
as a morphism, including all infinitely near centres.

Let \(D_0,D_\infty\) be the strict divisors of \(Z=0\) and \(Z=\infty\). Write
\(C_{r}\) for each vertical ray \(r=(a,h), h>0\), in its ray order. The
line overlap in two adjacent charts gives
\begin{equation}\label{iv:k106:eq:MS3.5}
 C_r^2=-\det(r_{\rm prev},r_{\rm next}),\qquad
 C_r C_{r'}=1
\end{equation}
for consecutive vertical rays; all other off-diagonal intersections
are zero. These formulas follow by substituting the two inverse
monomial charts and reading the normal coefficient on \(C_{r}\). These intersections define the integral matrix \(I\). The principal
divisors of the functions \(Z,P\) give the relations
\begin{equation}\label{iv:k106:eq:MS3.6}
 \operatorname{div}(Z)=D_0-D_\infty+\sum_r aC_r,\qquad
 \operatorname{div}(P)=\sum_r hC_r.
\end{equation}
The matrix check is \(I(h_{r})=0\). The compact representative of \(D_0-D_\infty\)
is therefore \(-\sum  aC_{r}\), and its square, computed by this integral
matrix, is -3. This also follows from the same chronological maps:
three centres lie on the successive strict \(Z=0\) section and no centre
lies on the Z=infinity section.

\paragraph{The two derivative lines.}
\phantomsection\label{iv:k106:part:MS3.3}

Define the following meromorphic functions in the aligned torus:
\begin{equation}\label{iv:k106:eq:MS3.7}
 F_+=V_{\rm pt}/Z^2,\qquad
 F_-=pZ^2/V_{\rm pt},\qquad F_+F_-=p.
\end{equation}
Their character columns in the ordered torus \((Z,V_{\rm pt},p,P)\) are
\(m_+=(-2,1,0,0)^t\) and \(m_-=(2,-1,1,0)^t\).
In a regular aligned chart order the ray columns of \(N\) as
\(F_-,F_+,N_{\bullet3},N_{\bullet4}\), with the two tangent columns last.
Write \(\mathbf t=(n_-,n_+,t_1,t_2)\) for its ordered torus coordinates
and \(\mathbf x=(Z,V_{\rm pt},p,P)\) for the source torus coordinates.
The complete torus chart and its inverse are
\begin{equation}\label{iv:k106:eq:character-chart}
 \begin{aligned}
  \mathbf t\longmapsto\mathbf x,&\qquad
       x_i=\prod_{j=1}^4(\mathbf t)_j^{N_{ij}},\\
  \mathbf x\longmapsto\mathbf t,&\qquad
       (\mathbf t)_j=\prod_{i=1}^4x_i^{(N^{-1})_{ji}}.
 \end{aligned}
\end{equation}
Both arrows have domain the displayed dense torus. Substitution in the
first composite gives the exponent
\(\sum_jN_{ij}(N^{-1})_{jk}=\delta_{ik}\) on \(x_k\);
the other composite gives
\(\sum_i(N^{-1})_{ji}N_{ik}=\delta_{jk}\) on \((\mathbf t)_k\).
Thus both composites are the identity, with their original coordinate order.
For a character column \(m\) the same substitution and its inverse give
\begin{equation}\label{iv:k106:eq:character-cocharacter}
 \begin{aligned}
  \mathbf x^m&\longmapsto\mathbf t^{\,N^tm},&
  N^{-t}(N^tm)&=m,&N^t(N^{-t}m)&=m,\\
  \delta=F_+-F_-&\longmapsto N^{-1}\delta=(-1,1,0,0)^t.
 \end{aligned}
\end{equation}
The first identity composition acts on source character columns and the
second on chart character columns. The first line is the character
pullback and its inverse; the second line is
the cocharacter map for the physical circle used in
\hyperref[iv:k106:part:moving-source]{the selected-chart alignment}.
In particular the two normal orders and the displayed tangent orders are
\begin{equation}\label{iv:k106:eq:character-ray-orders}
 \begin{array}{c|ccccc}
  &F_-&F_+&(a,2a,0,h)&(1,0,1,0)&(-1,1,1,0)\\ \hline
  m_+^t(\,\cdot\,)&0&1&0&-2&3\\
  m_-^t(\,\cdot\,)&1&0&0&3&-2
 \end{array}.
\end{equation}
Consequently their full aligned-chart expressions are
\begin{equation}\label{iv:k106:eq:MS3.8}
 F_+=n_+ g_+(t_1,t_2),\qquad
 F_-=n_- g_-(t_1,t_2),
\end{equation}
where
\[
 g_\pm=t_1^{\,m_\pm^tN_{\bullet3}}
             t_2^{\,m_\pm^tN_{\bullet4}}.
\]
These exponents are the last two entries of \(N^tm_\pm\).
The full period coefficient relating a preceding chart to this aligned
chart is retained as follows. For the period word \(n=(n_1,n_2)\) in
\eqref{iv:k106:eq:SI3.26}, the map, inverse, and two character coefficients are
\begin{equation}\label{iv:k106:eq:character-period}
 \begin{aligned}
  h^{n_1}B^{n_2}:\quad
  Z'&=p^{n_1}P^{3n_1-n_2}Z,\\
  V'_{\rm pt}&=p^{n_2}P^{6n_1+2n_2}c_0^{n_2}V_{\rm pt},
       &p'&=p,\quad P'=P,\\
  (h^{n_1}B^{n_2})^{-1}&=h^{-n_1}B^{-n_2},
       &c_0&=(p-1)^4c,\\
  (h^{n_1}B^{n_2})^*F_+
       &=p^{n_2-2n_1}P^{4n_2}c_0^{n_2}F_+,\\
  (h^{n_1}B^{n_2})^*F_-
       &=p^{2n_1-n_2}P^{-4n_2}c_0^{-n_2}F_-.
 \end{aligned}
\end{equation}
Here \(c=\lambda_0c_qKu_s^{-4}\) is the full analytic unit already used in
\hyperref[iv:k106:part:one-corner]{the period coefficients}.
The source coordinates \(p,P\), and hence this complete function \(c_0\),
are fixed by the period map. Replacing \(n\) by \(-n\) multiplies each of
the two source coefficients and each character coefficient by its exact
reciprocal. This proves both period composites and preserves \(F_+F_-=p\).

For the complete chart square, let \(\beth\) be the ray matrix before the
displayed alignment and put
\[
 N=
 \begin{pmatrix}
 1&0&n_1&3n_1-n_2\\
 0&1&n_2&6n_1+2n_2\\
 0&0&1&0\\
 0&0&0&1
 \end{pmatrix}\beth.
\]
The composite from the preceding chart to the source torus is exactly
\[
 x'_i=c_0^{\,n_2\delta_{i2}}
            \prod_j(\mathbf t)_j^{N_{ij}},\qquad
 (\mathbf t)_j=c_0^{-n_2(N^{-1})_{j2}}
            \prod_i(x'_i)^{(N^{-1})_{ji}}.
\]
The inverse evaluates \(c_0\) at the unchanged \((p',P')=(p,P)\).
In either composite the monomial exponents give the identity matrix;
the unit exponent is respectively
\(n_2\delta_{i2}-n_2\sum_jN_{ij}(N^{-1})_{j2}=0\), or its
inverse-matrix counterpart. The third and fourth rows give unchanged
\(p,P\), so the full unit and its derivatives have the same argument
throughout these two compositions. For a character \(m\) this square
has the full coefficient \(c_0^{n_2m_2}\) and exponent column \(N^tm\).
Thus the normal-line coefficients before restriction are
\(c_0^{n_2}\) and \(c_0^{-n_2}\), pulled back as the complete functions
on the chart. The two selected-star alignment words are \((0,0)\) and
\((1,0)\); both have \(n_2=0\), so these unit factors are exactly one
in the aligned coordinates of \eqref{iv:k106:eq:MS3.8}.
For the latter word the monomial factors \(p^{-2}\) and \(p^2\) in
\eqref{iv:k106:eq:character-period} are already carried by the displayed
matrix change from \(\beth\) to \(N\).

On the fixed surface \(n_-=n_+=0\), the two normal derivatives are
\(g_+\,dn_+\) and \(g_-\,dn_-\), and their restrictions to tangent
vectors vanish. More explicitly, for the complete pulled-back unit
\(u=c_0^{\pm n_2}\),
\(d(n_\pm u g_\pm)|_{n_-=n_+=0}
 =u|_{n_-=n_+=0}g_\pm\,dn_\pm\):
the terms containing \(du\) or \(dg_\pm\) have the factor \(n_\pm\).
This keeps the full unit value in the normal coefficient.
The formula is an equality on the tangent torus localization and
extends as the displayed meromorphic conormal section across its
tangent divisors. The vertical ray has orders \((0,0)\); the two
horizontal lifts have orders \((-2,3)\) and \((3,-2)\) by
\eqref{iv:k106:eq:character-ray-orders}. Their extensions therefore use
the same source and coefficient arrows.

The derivative \(dF_{plus}\) is a meromorphic section of \(N_{plus}^{*}\), so its
displayed divisor represents \(c_{1}(N_{plus}^{*})\). The analogous statement
holds for \(dF_{minus}\). This fixes the frame-versus-coefficient sign and
gives the integral classes
\begin{equation}\label{iv:k106:eq:MS3.9}
 c_1(N_+)=2[D_0]-3[D_\infty],\qquad
 c_1(N_-)=-3[D_0]+2[D_\infty].
\end{equation}
Both have degree -1 on the generic fixed \(\mathbb P^1\). The positive-weight spinor is \(E=\overline{N_{minus}}\) \(\oplus\) \(N_{plus}\);
conjugating the negative physical coordinate reverses its Chern
class. Consequently
\begin{equation}\label{iv:k106:eq:MS3.10}
 c_1(E)=5([D_0]-[D_\infty])=-5\sum_r a[C_r],\qquad
 \langle c_1(E)^2,[F_{\rm star}]\rangle=-75.
\end{equation}
The pairing uses the stated compact representative. It is an integral
intersection of the exceptional classes, with the whole central
fibre relation retained.

\paragraph{The source height and point-to-tensor map.}
\phantomsection\label{iv:k106:part:MS3.4}

The original source parameter and selected height remain
\begin{equation}\label{iv:k106:eq:MS3.11}
 s=P(p-1)/u_s(P,pP),\qquad q_{\rm old}=Pp c_q(P,pP).
\end{equation}
On \(F_{star}\) one has \(p=0\), so \(s=-P/u_{s}(P,0)\). Its derivative at zero is
-1 and its inverse is holomorphic on a smaller disc. It therefore
carries a positive P meridian to the positive original s meridian.
All unit derivatives in this coordinate change remain part of the
\hyperref[iv:k106:part:corner-fans]{original determinant comparison in the corner maps}.

On the outer parameter collar use the ordinary fixed-edge native
coordinates \((Z,a_{N},c_{N})\), with \(q_{old}=Z a_{N} c_{N}\) and \(V_{pt}=c_{N}\).
The exact map from \eqref{iv:k106:eq:MS3.7} is
\begin{equation}\label{iv:k106:eq:MS3.12}
 a_N=P c_q Z^{-3}F_-,\qquad c_N=Z^2F_+.
\end{equation}
Its product with Z is precisely \(q_{old}\). Its inverse divides by the
displayed nonzero factors on each common localized chart. The second
source chart has \(Z'=Z^{-1}, a_{N}'=Za_{N}, c_{N}'=Zc_{N}\), preserving the
ordinary O(-1) coefficient convention at both endpoints.

The original \(M_6\) point-to-tensor function is also retained. On the
selected normalization its value, including the D-source
scaling, is
\begin{equation}\label{iv:k106:eq:MS3.13}
 \chi_6(P)=\frac{D^5}{6+20w^2+6w^4},\qquad
 w=\frac{P-1}{P+1},\quad D=w^2-3.
\end{equation}
Indeed \(f_{6,old}=D^{-5} f_{6,new}\) and the full Miller \(/\theta\) identity \eqref{iv:eq:K98:EG12}
is \(f_{P}^{6}/f_{6,new}=f_{P^{6}}/(6+20w^{2}+6w^{4})\). Thus the positive native
normal is multiplied by \(\chi_6\) and the negative one by \(\chi _{6}^{-1}\).
Its value at \(P=0\) is -1. Off the selected fixed surface the factor is
the entire source/Miller \(/\theta\) quotient on the annulus, with
its inverse; its restriction \eqref{iv:k106:eq:MS3.13} supplies the normal derivative
because \(q_{old}\) has zero first normal derivative on the fixed sphere.
The prescribed finite character and both original \(r_6\) arrows remain
in the separate cap square \eqref{iv:k106:eq:SI3.9a}--\eqref{iv:k106:eq:SI3.9b}.

Each blowup \eqref{iv:k106:eq:MS3.4} has Jacobian a or d. It gives the integral
exceptional class of square -1, changes \(c_1^2\) by -1 and Euler
number by +1. The maps are identity on the outer collar, so the
relative tangent Pontryagin number of \(F_{star}\) compared with the
product \(\mathbb P^1\times D\) is exactly \(34(-1-2)=-102\).
Its reference cap is constructed by the directed maps of \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}
and evaluated with this same tangent comparison in \hyperref[iv:k106:part:chern]{the capped Chern calculation}.

\paragraph{The parameter closing.}
\phantomsection\label{iv:k106:part:MS3.5}

The ordinary forward endpoint of the coupled root \(s^{2}r_0\) is
\(q_{old}^{2}\); the finite-cap forward endpoint is \(h^{2}\), and their complete
sector square is \eqref{iv:k106:eq:SI3.9b}. On the selected corner one may reindex by
the \(B^{-2}\), with \(c_0=(p-1)^{4}c\). Substitution into the entire torus
map gives the exact quotient representative
\begin{equation}\label{iv:k106:eq:MS3.14}
 E:(Z,V_{\rm pt})\longmapsto
 \left(P^2 Z,\ P^{-2}(c_q/c_0)^2 V_{\rm pt}\right).
\end{equation}
The inverse has the reciprocal coefficients, evaluated on the same
base functions. Both maps commute with the periods and the
physical circle. On each nonzero parameter fibre they extend through
every fixed selected fan chart by its full torus character, including
the normal jets. Their P powers have winding (2,-2); the unit ratio
is retained with its chosen analytic logarithm on the selected disc.

\paragraph{The selected endpoint and normal maps.}
\phantomsection\label{iv:k106:part:MC3.1}\label{iv:k106:part:moving-clutch}

Write \(A=(c_{q}/c_0)^{2}\), with \(c_0=(p-1)^{4}c\) as in \hyperref[iv:k106:part:source]{the source and root-reference construction}. The forward
ordinary endpoint is \(q_{old}^{2}\) and its \(B^{-2}\) representative is

\begin{equation}\label{iv:k106:eq:MC3.1}
 E:(Z,V_{\rm pt})\longmapsto(P^2Z,P^{-2}A V_{\rm pt}).
\end{equation}

\(P,p\), all source-height functions and the full unit A are unchanged
by this arrow. On the ordinary native chart \(q_{old}=Z a_{N} c_{N},
V_{pt}=c_{N}\), the same arrow is exactly

\begin{equation}\label{iv:k106:eq:MC3.2}
 (Z,a_N,c_N)\longmapsto(P^2Z,A^{-1}a_N,P^{-2}A c_N).
\end{equation}

The reciprocal coefficients give its inverse. In particular the
product \(Za_Nc_N\), including its entire source dependence, is
unchanged. The second chart uses \(Z'=1/Z\) and \(a_{N}'=Za_{N},
c_{N}'=Zc_{N}\); substitution into \eqref{iv:k106:eq:MC3.2} gives its complete arrow.

In the meromorphic derivative frames of \eqref{iv:k106:eq:MS3.7}, the same map is

\begin{equation}\label{iv:k106:eq:MC3.3}
 F_-\longmapsto P^6A^{-1}F_-,\qquad
 F_+\longmapsto P^{-6}A F_+.
\end{equation}

These factors commute with every original period and with the
physical circle. They are related to \eqref{iv:k106:eq:MC3.2} by the full coefficient
map \(a_{N}=P c_{q} Z^{-3}F_{-}, c_{N}=Z^{2}F_{+}\) at its two different base
points Z and \(P^{2}Z\). Thus, for example,

\begin{equation}\label{iv:k106:eq:MC3.4}
 P c_q(P^2Z)^{-3}(P^6A^{-1}F_-)
       =A^{-1}P c_q Z^{-3}F_-.
\end{equation}

The determinant phase of the positive spinor
\((\overline{a_{N}},c_{N})\) in \eqref{iv:k106:eq:MC3.2} is
\((P/|P|)^{-2}(A/|A|)^{2}\); its winding is -2. The phase in
the \eqref{iv:k106:eq:MS3.7} frame has winding -12. The coefficient map in \eqref{iv:k106:eq:MC3.4}
has precisely the intervening base-dependent factor: its phase
contains \(Z^{5}/|Z|^{5}\), whose value changes by \((P/|P|)^{10}\) under
Z to \(P^{2}Z\). This proves the equality of the two normal arrows
with both windings carried by the base-dependent coefficient map.

The full point-to-tensor coefficient is the entire Cartier \(/\theta\)
ratio in \eqref{iv:k106:eq:MS3.13}. Its restriction to this fixed surface is \(\chi_6(P)\),
with \(\chi_6(0)=-1\). It acts by \(\chi _{6}^{-1}\) on \(a_{N}\) and \(\chi_6\) on \(c_{N}\).
This is a unit on the selected parameter disc. Its off-surface
source derivatives remain in the original map, and \(q_{old}\) has
zero first normal derivative on the fixed surface. The stated
restriction is therefore the exact normal derivative.

\paragraph{The closed selected collar.}
\phantomsection\label{iv:k106:part:MC3.2}

Take a cut positive parameter circle \(s(\theta ), 0\le \theta \le 1\),
and a smaller selected \(q_{old}\)-disc on that circle. \(P(q_{old},s)\)
is nonzero on this compact collar. Choose its continuous
logarithm on the cut, and the analytic logarithm of \(A\), with
their chosen reference values. Let \(\chi(\theta)\) be smooth,
zero on an initial collar and one on a terminal collar. Put

\[
 \alpha_\theta=\exp[-\chi(\theta)\log(P^2)],\qquad
 \beta_\theta=\exp[-\chi(\theta)\log(P^{-2}A)],
\]
\begin{equation}\label{iv:k106:eq:MC3.5}
 C_\theta:(Z,a_N,c_N)\longmapsto
 (\alpha_\theta Z,
  (\alpha_\theta\beta_\theta)^{-1}a_N,
  \beta_\theta c_N).
\end{equation}

All functions are evaluated at the original \(q_{old}\) and \(s(\theta)\).
The map preserves \(q_{old}\) exactly, so its inverse is obtained by
the reciprocal coefficients at that same \(q_{old}\). It is a
diffeomorphism on a possibly smaller compact collar. Its
extension to the other Cox chart is obtained by the literal
transition above. On full parameter collars it satisfies

\begin{equation}\label{iv:k106:eq:MC3.6}
                  C_{\theta+1} E=C_\theta .
\end{equation}

One defines the next cut by this equation. Near each cut end
\eqref{iv:k106:eq:MC3.5} is respectively the identity or \(E^{-1}\), so the equation
holds with all derivatives, not just at \(\theta =0,1\).

This is also a local isotopy of the physical family.
Its time derivative in the displayed coordinates has components

\begin{equation}\label{iv:k106:eq:MC3.7}
 (\partial_\theta\log\alpha)Z\partial_Z
 -(\partial_\theta\log(\alpha\beta))a_N\partial_{a_N}
 +(\partial_\theta\log\beta)c_N\partial_{c_N},
\end{equation}

together with its real conjugate. Its derivative of \(q_{old}\) is
zero. In the source-family chart include the prescribed
horizontal lift that keeps this \(q_{old}\) fixed. This
specifies the complete parameter-dependent field, including
the \(q_{old}\) derivatives of \(P,A\). The two Cox charts give the
same field because they give the same maps \eqref{iv:k106:eq:MC3.5}.

In these chosen q-preserving cut-family coordinates the
cutoff below acts on the vertical correction \(\dot C C^{-1}\);
the prescribed parameter-horizontal lift remains in
place outside the tube. Choose an invariant cutoff equal to one on this smaller
fixed tube and zero outside a larger selected tube, both
disjoint from the quadratic cap, its annular overlap and
the outer source boundary. Extend the field by zero and
integrate it on the compact fibre over the cut. The flow
is complete for the parameter interval and commutes with
the physical circle. On the smaller tube its solution is
exactly \eqref{iv:k106:eq:MC3.5}, and on the finite cap and side boundary it
is the identity. Thus the full forward endpoint is changed
by the interval family to one which is identity on
the selected tube; its finite-cap value remains \(h^{2}\).
The source/line annular map is transported by this interval
family and is unchanged on the cap overlap. Its
directed square remains

\begin{equation}\label{iv:k106:eq:MC3.8}
            \Phi_{\rho+2}q_{\rm old}^{\,2}=h^2\Phi_\rho,
\end{equation}

with the same reference integers, finite character and reciprocal
arrows as \eqref{iv:k106:eq:SI3.9a}--\eqref{iv:k106:eq:SI3.9b}.
Its domain is the cut parameter circle and the selected tube.

\paragraph{The normal clutch and Hopf cap.}
\phantomsection\label{iv:k106:part:MC3.3}

Here is a global expression for the normal-sphere coordinate.
In the finite Z chart put

\begin{equation}\label{iv:k106:eq:MC3.9}
 T_Z=\begin{pmatrix}1&-\overline Z\\Z&1\end{pmatrix},
 \qquad q_H=T_Z(a_N,\overline{c_N})^t.
\end{equation}

In the inverse chart use
\(T'_{z}=[[z,-1],[1,\overline{z}]]\). The exact identity
\(T'_{1/Z} \operatorname{diag} (Z,\overline{Z})=T_{Z}\) proves that these are
one global quaternion coefficient. The physical circle
acts by its negative right phase. The positive spinor is
\((\overline{a_{N}},c_{N})\); \eqref{iv:k106:eq:MC3.9} is the anti-linear
coefficient arrow of the \hyperref[iv:k68:part:cartier-cox]{Cartier-to-Cox coefficient map} of \cref{night:P3K.68}.

Consequently the full boundary normal arrow of \eqref{iv:k106:eq:MC3.5}, in
these right-complex coordinates, is

\begin{equation}\label{iv:k106:eq:MC3.10}
 G_\theta(Z)=T_{\alpha_\theta Z}
 \operatorname{diag}((\alpha_\theta\beta_\theta)^{-1},
                       \overline{\beta_\theta})T_Z^{-1}.
\end{equation}

The complete \eqref{iv:k106:eq:MS3.12} and point \(/\otimes\) coefficients are
composed before this arrow when starting in a resolved
chart. The inverse matrix is
\[
 T_Z\operatorname{diag}(\alpha_\theta\beta_\theta,
                 \overline{\beta_\theta}^{-1})T_{\alpha_\theta Z}^{-1}.
\]
On the unit sphere the map is \(q_H\mapsto Gq_H/\|Gq_H\|\),
with inverse \(q'_H\mapsto G^{-1}q'_H/\|G^{-1}q'_H\|\) at the
recovered base point. Their compositions equal the identity because
normalization cancels the positive norms. The path
\(G(G^*G)^{-t/2}\), \(0\le t\le1\), carries the entire positive
Hermitian factor and the physical character.

The fixed-sphere base map is Z to \(\alpha _{\theta } Z\). Realize
the closed three-ball as the positive semidefinite
Hermitian matrices Y of trace one. For
\(B_{\theta }=\operatorname{diag} (\alpha _{\theta }(0),1)\), its exact extension is

\begin{equation}\label{iv:k106:eq:MC3.11}
 \Psi_{B_\theta}(Y)=
       B_\theta YB_\theta^*/\operatorname{tr}(B_\theta YB_\theta^*).
\end{equation}

The boundary-coordinate convention is explicitly
\(Y_{Z}=(1+|Z|^{2})^{-1}[[|Z|^{2},Z],[\overline{Z},1]]\).
Consequently the displayed diagonal matrix sends
\(Y_{Z}\) to \(Y_{\alpha _{\theta } Z}\). This is the fixed-sphere
base convention; the normal quaternion matrices in
\eqref{iv:k106:eq:MC3.9} remain the separately typed fibre convention.

Its inverse is \(\Psi _{B_{\theta }^{-1}}\). The denominator is
positive on the closed ball. On its rank-one boundary
it is exactly the stated Möbius map. Composition respects
matrix multiplication and hence the full cut identity
\eqref{iv:k106:eq:MC3.6}, using \(\operatorname{diag} (P(0)^{2},1)\) on the forward seam. Thus
the ball mapping torus with this seam is identified
by \eqref{iv:k106:eq:MC3.11} with \(D^3\times S^1\). The normal Hopf factor is
the \(q_{H}\) of \eqref{iv:k106:eq:MC3.9}, with its entire boundary clutch \eqref{iv:k106:eq:MC3.10}.
It is a separate factor from this fixed-sphere base map.

The cut normal maps themselves have the following explicit
ball extension, which also specifies the endpoint typing.
Choose a radial cutoff \(\tau\) on this ball, zero near its
centre and one near its boundary. In \eqref{iv:k106:eq:MC3.10} replace
\(\alpha _{\theta },\beta _{\theta }\) by
\(\exp (\tau  \log  \alpha _{\theta }),\exp (\tau  \log  \beta _{\theta })\), and
evaluate Z at the direction of the radial vector. Near
the centre the matrix is the identity and is independent
of that direction, so this formula is smooth there.
Call the resulting invertible matrix \(\widehat G_\theta(Y)\).
Together with \eqref{iv:k106:eq:MC3.11} it defines

\begin{equation}\label{iv:k106:eq:MC3.11a}
 \widehat C_\theta(Y,q_H)=
 (\Psi_{B_\theta}(Y),
     \widehat G_\theta(Y)q_H/\|\widehat G_\theta(Y)q_H\|).
\end{equation}

For a target \((Y',q'_H)\), put
\(Y=\Psi_{B_\theta^{-1}}(Y')\). The inverse is
\[
 (Y',q'_H)\longmapsto
 \left(Y,\frac{\widehat G_\theta(Y)^{-1}q'_H}
                  {\|\widehat G_\theta(Y)^{-1}q'_H\|}\right).
\]
The two compositions are the identity by the Hermitian-ball inverse
and the same positive-norm cancellation. The chosen cut logarithms
specify the complete matrix path.
Define the forward cap seam by
\(\widehat E=\widehat C_1^{-1}\widehat C_0\). Its boundary is exactly the full
E of \eqref{iv:k106:eq:MC3.1}--\eqref{iv:k106:eq:MC3.2}, including its base and line components. \(\widehat C_\theta\) then
identifies this ball/sphere mapping torus with its
literal product. This construction fixes the entire
\(U(2)\) endpoint map without assigning a degree to it.

Let \(N_\theta\) be \eqref{iv:k106:eq:MS3.12} followed by
\eqref{iv:k106:eq:MC3.9} and the point-to-tensor map, directed from
the resolved normal to the ordinary native frame. It is periodic
in the boundary coordinates. Write \(\varpi_\theta\) for its map to
the cut family, distinguishing this bundle map from the diagonal
matrix \(B_\theta\) in the Hermitian-ball map. Thus
\[
 \varpi_\theta=C_\theta^{-1}N_\theta,\qquad
 \varpi_\theta^{-1}=N_\theta^{-1}C_\theta,\qquad
 \varpi_1=E\varpi_0.
\]
On the cap use \(\widehat E=\widehat C_1^{-1}\widehat C_0\).
The boundary maps glue, and the product identification gives
\(\widehat C_\theta\varpi_\theta=N_\theta\).
The reciprocal equality is
\(\varpi_\theta^{-1}\widehat C_\theta^{-1}=N_\theta^{-1}\).
These equations carry every \(P\)-power and phase in the clutch.
The \(q_{H}\) coordinate is right-complex and has the negative
physical character. For the positive complex cap bundle
use its conjugate coordinate. Thus the anti-linear
right-complex \(N_{\theta }\) is a complex-linear clutch to
that conjugate bundle. This is exactly the coefficient
typing of the \hyperref[iv:k68:part:cartier-cox]{Cartier-to-Cox coefficient map} of \cref{night:P3K.68}, with conjugation applied also to
\(\widehat G\) and its inverse; it supplies the positive \(E_{c}\)
used in the Chern calculation.

Attach this \cref{night:P3K.68} reference product cap \(C_0=D^{3} \times  S^{1}\),
oriented oppositely to that product. The resulting
rank-two positive bundle is \(E_{c}\) over \(F_{c}\), with that
complete clutch. The explicit \(\widehat C\) map is its
identification with the product surgery cap.
On the cap the Hermitian dual map of the \hyperref[iv:k68:part:hermitian-dual]{source-normal duality} of \cref{night:P3K.68} and its
inverse carry the physical tautological line M and
the positive hyperplane line \(U=M^*\).

\paragraph{Integral determinant and tangent pairings.}
\phantomsection\label{iv:k106:part:MC3.4}

The chronological blowdown in
\hyperref[iv:k106:part:moving-source]{the moving-face source construction}
is the identity on the outer parameter boundary. Its target is
\(\mathbb P^1\times D^2\), and the thirty-four point blowups give
\[
 H^1(F_{\rm star};\mathbb Z)=0,\qquad
 H^2(F_{\rm star};\mathbb Z)
   =\mathbb Z\langle a,e_1,\ldots,e_{34}\rangle,
\]
where \(a\) restricts to the positive generator on the generic
sphere and the \(e_i\) are total-transform exceptional classes.
The boundary restriction to \(S^2\times S^1\) sends
\(a\) to the sphere generator and sends every \(e_i\) to zero.
For the cap \(C_0=D^3\times S^1\), the pullback along its boundary
inclusion is
\[
 \operatorname{res}:H^1(C_0;\mathbb Z)
       \longrightarrow H^1(\partial C_0;\mathbb Z),\qquad
 \operatorname{pr}_{S^1}^*[\mathrm d\theta]
       \longmapsto\operatorname{pr}_{S^1}^*[\mathrm d\theta].
\]
Here \(\theta\in\mathbb R/\mathbb Z\) and
\(P/|P|=e^{2\pi i\theta}\), so
\([\mathrm d\theta]=[\mathrm d\arg(P)/(2\pi)]\).
The inverse extends this generator through the same cap projection.
Thus this restriction is an integral isomorphism, while
\(H^2(C_0;\mathbb Z)=0\). In the cohomological Mayer--Vietoris
sequence, the preceding degree-one restriction is surjective and
the degree-two restriction has kernel precisely the exceptional
summand. Therefore the next arrow is

\begin{equation}\label{iv:k106:eq:MC3.12}
 H^2(F_c;\mathbb Z)\hookrightarrow H^2(F_{\rm star};\mathbb Z),
 \qquad \operatorname{image}=
          \mathbb Z\langle e_1,\ldots,e_{34}\rangle.
\end{equation}

In particular the entire determinant phase, including
the winding in \eqref{iv:k106:eq:MC3.1}--\eqref{iv:k106:eq:MC3.4}, contributes no extra connecting
class. As a map this can be seen directly: divide a
boundary C* function by its \(e^{i n \theta }\), lift
the zero-period ratio to a logarithm and extend that
logarithm from a collar into \(D^3\times S^1\) with a cutoff.
The factor \(e^{i n \theta }\) itself extends on that cap.
This retains n and does not extend it over a parameter
disc.

\hyperref[iv:k106:part:moving-source]{The moving-face source construction} gives \(c_1(E)=5(D_0-D_\infty)\), with the explicit compact
representative \(-5 \sum  aC_{a,h}\). It has degree zero on
the boundary sphere. By \eqref{iv:k106:eq:MC3.12} its unique closed
extension is \(c_{1}(E_{c})\), and its pairing is the integral intersection already computed in \cref{iv:k106:eq:MS3.10}:

\begin{equation}\label{iv:k106:eq:MC3.13}
                     \int_{F_c}c_1(E_c)^2=-75.
\end{equation}

Before the 34 blowups, the base is the union \(S^2\times
D^2\) with \(D^3\times S^1\). The boundary Möbius/cut map
extends by \eqref{iv:k106:eq:MC3.11}, so this is the oriented boundary
of \(D^3\times D^2\), with product collars rounded. Its
stable tangent Pontryagin number is zero. Each
chronological map in \eqref{iv:k106:eq:MS3.4} has Jacobian a or d and
exceptional square -1; its relative changes are
\(\delta  c_{1}^{2}=-1\) and \(\delta  c_{2}=1\). Hence \(\delta  p_{1}=-3\).
These maps are identity on the outer boundary and
give, with the complex orientation,

\begin{equation}\label{iv:k106:eq:MC3.14}
                        \int_{F_c}p_1(TF_c)=-102.
\end{equation}

\paragraph{The fixed-source reference face.}
\phantomsection\label{iv:k106:part:MC3.5}

For the fixed reference source retain its Tate charts
\(x_{i} y_{i}=q_{T}, q_{T}=\kappa (q_{old})q_{old}\), with the full
nonzero \(\kappa\). Its period maps are
\(h=(q_{T} Z,\alpha (q_{old})V)\) and
\(B=(g(q_{old})Z,s^{4}q_{T} \Gamma (q_{old})V)\).
Here \(\alpha =P_{sel}^{6}, g=P_{sel}^{-1}\) and
\(\Gamma=\lambda_0\kappa^{-1}KP_{\rm sel}^{-3}\), the same entire
point-frame suspension coefficient as \eqref{iv:k106:eq:I3R.3} at the
fixed source. All these functions are retained.

Use the line chain \(U_{j} V_{j}=s^{4}q_{T}\). The exact \(h/B\) maps
carry its source index and line index, with the complete
\(\alpha\) and \(\Gamma\) factors. On a source chart the ordered
factors are \((s,s,s,s,y_{i},x_{i})\). For its r-th chart put
\(f_{r}=u_{r} v_{r}, U=u_{r} \prod _{h<r}f_{h}\) and
\(V=v_{r} \prod _{h>r}f_{h}\). These are smooth charts, with
their direct inverse localizations. The four s-factor
charts give the four source-chain surfaces used in
\hyperref[iv:k106:part:lower-reference]{the lower/reference comparison}. The two final charts, through the h source
overlap, give the selected \(\mathbb P^{1} \times  D_{s}\); this is the
same negative-square native Cox transition
\((Z,a_{N},c_{N})\) to \((Z^{-1},Za_{N},Zc_{N})\).

In its y-factor chart the complete ordinary normal map
is

\begin{equation}\label{iv:k106:eq:MC3.15}
             c_N=s^4 u_r,\qquad
             a_N=\kappa^{-1}s^{-4}v_r,
             q_{\rm old}=Z a_Nc_N.
\end{equation}

The x-factor chart is its stated source-period image,
including \(\alpha ,\Gamma\) and their inverses. Thus both
reference normal lines have degree -1 on the generic
sphere. Their additional s powers are the displayed
opposite principal divisor maps. The reference spinor
determinant is zero in \(H^2\) of this product surface.
It has no interior point blowups. Its original scalar
closing and Hopf cap are the same construction
\eqref{iv:k106:eq:MC3.5}--\eqref{iv:k106:eq:MC3.11} with the fixed-source functions, retaining
all s powers. The Mayer-\/-Vietoris maps give
\(c_{1}(E_{ref},c)=0\) and \(p_{1}(F_{ref},c)=0\). Its second Chern
number remains the one of its full clutch.

\paragraph{The capped normal expression.}
\phantomsection\label{iv:k106:part:MC3.6}

On the positive spinor projectivization put
\(c_{i}=c_{i}(E_{c}), x=c_{1}(O(1))\). Its exact projective relation
is \(x^{2}+c_{1} x+c_{2}=0\), with fibre \(\int  x=1\). Conjugating
the negative physical normal line reverses the real
normal orientation; the inner normal quotient
therefore has the opposite orientation to this complex
projective bundle. Its U numbers are

\begin{equation}\label{iv:k106:eq:MC3.16}
 k_U=-\int(c_1^2-c_2),\qquad
 \ell_U=-\int\{p_1(TF_c)+c_1^2-4c_2\}.
\end{equation}

The \hyperref[iv:k68:part:hopf-orientation]{normal/Hopf orientation map}
of \cref{night:P3K.68} applies to this bundle clutch.
The physical line \(M\) is the Hermitian dual, so both odd
characteristic terms change sign. Substituting
\eqref{iv:k106:eq:MC3.13}--\eqref{iv:k106:eq:MC3.14} gives

\begin{equation}\label{iv:k106:eq:MC3.17}
 (k_M,\ell_M)_{\rm moving}
      =(-75-c_2(E_c),-177-4c_2(E_c)).
\end{equation}

The reference has the same formula with its own \(c_2\)
and with the two numbers \eqref{iv:k106:eq:MC3.13}--\eqref{iv:k106:eq:MC3.14} replaced by zero.
Writing \(\kappa\) for the resulting difference of
the first physical numbers, the moving/reference
contribution is exactly

\begin{equation}\label{iv:k106:eq:MC3.18}
 (k_M,\ell_M)_{\rm moving-ref}=(\kappa,4\kappa+123),
 \qquad (4k_M-\ell_M)/24=-41/8.
\end{equation}

The combination \((4k_M-\ell_M)/24\) cancels the two second-Chern
terms algebraically. The integer \(\kappa\) remains the first
characteristic difference of the two constructed capped bundles.

Choose a basepoint \(s_*\) on the positive parameter circle,
scalar root \(r_{\rm base}=s_*^2r_0\), and
\(\lambda_{\rm base}=r_{\rm base}^2\). The auxiliary coupled loop
has root \(r_{\rm sc}=s^2r_0\); the source loop keeps
\(r_{\rm base}\) fixed. Both use the marked source, finite character
and annular reference in the theorem.

\paragraph{Compactness of the period atlas.}
\phantomsection\label{iv:k106:part:ASI3.1}\label{iv:k106:part:compactness}

Use the common \(4,264\) cones and the \(4,402\), \(4,392\),
\(4,308\) four-cones at zero, one and infinity, with their
invariant monomial generators, parent maps and paired facets.
The respective base charts are \(R=pP\), \(R=P(1+v)\), and \(P=uR\).
The source projection is \(s=(R-P)/u_s\), together with the inverse
Tate function \(t(P,R)\) already used in these monomial charts.

At base valuations \((r,h)\), the period matrices in the three
native lattice orders are exactly

\begin{equation}\label{iv:k106:eq:ASI3.1}
\begin{gathered}
 M_0(r,h)=\begin{pmatrix}r+3h&-h\\6h&r+2h\end{pmatrix},\qquad
 M_1(r,h)=\begin{pmatrix}3r&-r\\0&4(r+h)\end{pmatrix},\\
 M_\infty(r,h)=\begin{pmatrix}7h&2h\\h&r+2h\end{pmatrix}.
\end{gathered}
\end{equation}

Their determinants are \(r^{2}+5rh+12h^{2}, 12r(r+h)\), and
\(7rh+12h^{2}\). They are positive on their positive-rank supports.
On the lower rank-one one-face the kernel is the h period,
whose source multiplier is \(P^{3}p\). On the lower infinity face it
is the K period, whose source multiplier is R. These are
strict contractions on the specified unit source annuli. Their
component/chain shifts remain exactly those in the labelled period
arrows; their completed quotients are the source cycles.
No nonzero period fixes an interior point of the source annulus
or its chain cover. The zero selected boundary is the protected
negative-square fan, with its Cox quotient and \hyperref[iv:k106:part:moving-source]{the moving-face source construction} face.

An analytic bound verifies the compact cut without replacing the
units by their valuations. Put \(L_{P}=\log |P|, L_{R}=\log |R|\). In the
balanced VT coordinates the real logarithmic period matrix
has columns

\begin{equation}\label{iv:k106:eq:ASI3.2}
 (2L_P+L_R,-3L_R),\qquad
 (-L_P,4\log|s|+\log|\lambda_0c_qK|+L_R).
\end{equation}

Write \(A=-L_{P}>0, B=-L_{R}>0\). The full units \(u_{s},c_{q},K\) and their
reciprocals are bounded on the chosen closed small bidisc.
Since \(|R-P|\le2\max(|P|,|R|)\), fix \(C>0\) and choose
\(\lambda_0\ne0\) with
\[
 -\log|\lambda_0|>
 \sup\bigl(\log|c_qK|-4\log|u_s|+4\log2\bigr)+C.
\]
The supremum is finite on the chosen closed bidisc. Then
\[
 4\log|s|+\log|\lambda_0c_qK|
       \le-4\min(A,B)-C.
\]
The determinant in \eqref{iv:k106:eq:ASI3.2} is bounded below by

\begin{equation}\label{iv:k106:eq:ASI3.3}
 \begin{cases}
 7AB+5B^2+C(2A+B),& A\ge B,\\
 8A^2+3AB+B^2+C(2A+B),& A\le B.
 \end{cases}
\end{equation}

Both bounds are strictly positive. The inverse matrix
therefore sends the two logarithmic norms to their genuine
real period coefficients. Taking those coefficients in {[}0,1{]}
gives a fundamental cut. The angular variables are compact.
Here is its explicit finite-support comparison. At infinity
\(M_{\infty }^{-1}\) sends every native hexagon vertex to \([-1,1]^{2}\);
the nonconstant coordinates are
\(-5(r+2h)/(7r+12h), 5h/(7r+12h),
2(r+h)/(7r+12h)\), and \(-7(r+h)/(7r+12h)\).
At one the native rectangle has period coordinates in
\([0,4/3] \times  [0,1]\). At zero all entries of \(M0^{-1} rI\)
and \(M0^{-1} hH\) are bounded by one in absolute value,
where \(H=[[3,-1],[6,2]]\). A raw prism cross-vertex
\(r v_{i}+hH v_{j}\) therefore has period coordinates in
\([-4,4]^{2}\). The native supports tile the fibre
valuation plane by their displayed period lattice;
the parent-volume and shared-facet calculation supplies those
translations with their complete monomial maps.
Consequently only a fixed finite set of their integer
translates can meet \([0,1]^{2}\): for example the zero
bound gives translate vectors in \([-4,5]^{2}\). This is
a finite cover of the cut by these translated parent charts.
The bounded logarithms of every full unit perturb
these cuts through the exact inverse matrix \eqref{iv:k106:eq:ASI3.2};
the strict gap \eqref{iv:k106:eq:ASI3.3} bounds the resulting shifts.
On rank-one faces use the explicitly retained
source contraction instead. In the finitely many
resulting regular charts these bounds give closed
coordinate polydiscs. The cut
therefore lies in a finite union of such polydiscs.
Its closure is compact. The inverse matrix also proves local
finiteness of nonzero translates away from the lower faces;
on those faces the specified source contraction and chain shift
prove it directly. The separated toric parent charts, their
proper refinements and these locally finite period arrows give
a Hausdorff compact quotient cut.

Choose a small original source disc U containing \(t=0\) and
\(t_{coll}(s)\), but not the other \(I_1\) value or the infinity cap.
Its boundary avoids the source critical values for the
small closed parameter disc. Its elliptic fibres contain the horizontal Cartier sections
\(O,6G\), including their central coincidence. Use their relative
Cartier line-module family and its local nonzero module frames.
The numerator and denominator divisors are the divisors of the
meromorphic section already displayed. The line lift is a
connection on this invertible-module family.
Explicitly, if \(e_{j}=g_{ij} e_{i}\) are its genuine nonzero
frame transitions, a horizontal source field X has
compatible connection coefficients \(a_{i}\) satisfying
\(a_{j}=a_{i}+X(\log  g_{ij})\). A subordinate partition gives
\(a_{i}=-\sum _{k} \rho _{k} X(\log  g_{ik})\), and an affine collar
correction makes it agree with the prescribed full
H derivative. The horizontal vector in the
fibre coefficient \(v_{i}\) is \(X-a_{i} v_{i} \partial _{v_{i}}\),
since \(v_{j}=g_{ij}^{-1}v_{i}\). These transitions are units in their
line-module charts through the coincidence. Thus
the full Hom map and its inverse extend there.
The \(t(P,R), s(P,R)\) maps give the protected cut on this boundary.
Rounding the two base corners in the displayed monomial charts
is equivariant and changes no boundary map. Denote the resulting
compact collision piece by \(W_{c}\).

\paragraph{The reference and side-boundary map.}
\phantomsection\label{iv:k106:part:ASI3.2}\label{iv:k106:part:exterior}

Keep the fixed source at \(s_{*}\), the genuine point line \(M_6\) and the
same scalar \(s^{4}\lambda _0\). On the smooth source charts its ordinary
chain is \(U_{k} V_{k}=s\). At the fixed selected \(I_1\) its full local atlas
is the six-factor \((s,s,s,s,y_{i},x_{i})\) atlas in \hyperref[iv:k106:part:MC3.5]{the fixed-source reference construction}, with the
original h and B coefficients \(\alpha ,\Gamma\) and the source \(q_{T}\).
Those factor charts agree with the chain charts whenever
the relevant source factor is a unit. They supply the four
unmodified source-chain surfaces and the selected product face
\(\mathbb P^{1} \times  D_{s}\), including their complete point-normal arrows.
Thus the reference piece \(W_{r}\) includes its selected factor
charts; it is not just the four disjoint chain charts.

The side boundary identification \(W_{c}\) to \(W_{r}\) is the flow from \hyperref[iv:k106:part:I3R.1]{the marked source and line comparison}, \hyperref[iv:k106:part:I3R.2]{the reference bundles and source inclusion} and \hyperref[iv:k106:part:I3R.3]{the closed-double boundary gauges}, with its point-line arrow H. In particular it uses
the full original B coefficient \(\lambda  q_{old} K P^{-3}\), all \(\gamma ^{j}\)
chain factors, \(H_+H_-=P/u_s\) and the stated inverse maps. The source
projection is a submersion in the resolved charts of \hyperref[iv:proof:K99:E105]{the relative exterior flow} on this
side domain. Prescribe the horizontal lift through these full
maps on its collar. A relative partition and circle average
give a lift with interval component one. On the chain coordinates
its linearization is the complex diagonal \(H_+,H_-\) map, since the
normal derivative of \(v=a b\) and of \(s=P v/u_{s}\) is zero there.
The resulting integrated flow matches the whole side boundary,
including its normal determinant frame, and is identity on the
original parameter coordinate.

Glue \(W_{c}\) to the oppositely oriented \(W_{r}\) by this side map. On
the outer parameter circle, extend it over the compact source
exterior using the original source and line charts. The selected
tube lies inside U; the quadratic cap lies in the
exterior. On the latter retain
\hyperref[iv:proof:K99:E70]{the root Cartier map} and \hyperref[iv:proof:K99:E71]{the line norm}, with \(h=1-t_{coll}(s)z^{2}, h z^{-2} B6'\) and the prescribed
finite character. The source parameter interval is nonsingular
on this exterior and the resolved root charts. The groupoid
overlap is the \eqref{iv:k106:eq:SI3.9a} map. Its horizontal lift is defined
by differentiating those full maps; in particular line-frame
changes contribute their derivative times the line
coordinate. Patch on the quotient charts, or equivalently
pull back a subordinate partition and sum over the locally
finite period translates. Finite-root averaging preserves the
same base component. Integration gives a compact exterior
cylinder between the two outer families. No extension
of the finite cap at scalar zero is used: this cylinder is over
the nonzero outer scalar circle.

The ordinary/cap endpoint maps on this cylinder are still
\(q_{old}^{2}\) and \(h^{2}\), with inverse closings \(q_{old}^{-2},h^{-2}\). Their
full square is \eqref{iv:k106:eq:SI3.9b}, with every restored \(J_{\alpha }, \Pi\) and
\(\Lambda\), not only its scalar evaluation. The source interval
leaves those integer cochains fixed and transports the period functions. Thus this exterior cylinder closes the
entire outer ordinary/root boundary of the relative piece.

\paragraph{Selected product caps and the fixed components.}
\phantomsection\label{iv:k106:part:ASI3.3}

On each selected outer tube use the explicit \eqref{iv:k106:eq:MC3.5}--\eqref{iv:k106:eq:MC3.11a}
interval maps. They are prescribed through all normal jets on
a smaller tube and extended by a cutoff of their vertical
correction. They are identity on the side boundary and the
finite cap. The full endpoint representative is
(\(P^{2}Z,P^{-2}(c_{q}/c_0)^{2}\) Vpt), and the complete normal maps and
right-complex/positive-complex typing are \eqref{iv:k106:eq:MC3.1}--\eqref{iv:k106:eq:MC3.4} and \eqref{iv:k106:eq:MC3.9}--\eqref{iv:k106:eq:MC3.11a}.
The equation \(\varpi_1=E\varpi_0\), with
\(\varpi_\theta=C_\theta^{-1}N_\theta\), and its cap counterpart
are the endpoint bundle square. Hence the selected product caps of
\cref{night:P3K.68} attach to both outer families with the physical
line, including the entire normal clutch. The normal Hopf
factor and the fixed-sphere ball map remain separately typed.

For each regular chart apply \(N^{-1}\) to the physical
cocharacter \(\delta\); the nonzero-weight coordinates specify its
minimal fixed face. The period arrows identify these faces and give
their stabilizers. The resulting fixed components are:
\begin{itemize}
\item \(3,422\) closed generic curves, with the three endpoint maps
      in \hyperref[iv:k106:part:curves]{the curve calculation};
\item \(421\) closed generic surfaces, including twelve infinity
      blowups and the integral normal vectors of
      \hyperref[iv:k106:part:surfaces]{the surface calculation};
\item \(98\) zero-corner and \(28\) infinity points, and four
      two-chart interior curves, with their primitive weights;
\item the four closed lower/reference surfaces in
      \hyperref[iv:k106:part:lower-reference]{the lower comparison};
\item the moving selected face and fixed-source reference face,
      completed by the \hyperref[iv:k106:part:moving-clutch]{Hopf caps}.
\end{itemize}

The source/period contractions in \hyperref[iv:k106:part:ASI3.1]{the compactness argument} prove that there is no
extra period quotient on a compact component. The four lower
source cycles are exactly the retained h quotients. The selected
face has no residual stabilizer. A finite stabilizer of the
physical circle on a nonfixed stratum is still present in the
circle quotient and is included by its slice covering.

The first three rows give the physical inner pair (-63,453).
\hyperref[iv:k106:part:lower-reference]{The lower/reference comparison} gives the fourth row (72,-348). \hyperref[iv:k106:part:moving-clutch]{The moving-face clutch construction} gives the last row
\((\kappa ,4\kappa +123)\), where \(\kappa\) is the difference of
its two retained second-Chern clutches. Therefore the complete
closed inner ledger is

\begin{equation}\label{iv:k106:eq:ASI3.4}
 (k_M,\ell_M)_{\rm inner}
      =(9+\kappa,228+4\kappa),\qquad
               4k_M-\ell_M=-192.
\end{equation}

Here \(\kappa\) is the first characteristic difference in
\eqref{iv:k106:eq:MC3.18}; the combination \(4k_M-\ell_M\)
cancels it algebraically.

\paragraph{Physical Stokes and the Jin parameter map.}
\phantomsection\label{iv:k106:part:ASI3.4}\label{iv:k106:part:physical}

On the free part use the physical associated nonzero-vector
line M. On a finite stabilizer chart take its genuine covering
slice and integrate with the reciprocal covering degree.
Circle and finite averaging give compatible tangent and line
connections. Across every boundary use the transported
connections under the full derivative and line map above.
The stable tangent splitting is the one into the orbit
quotient tangent and the physical circle direction, as in \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas}.
Finite-chart Stokes therefore applies to \(x^{3}\) and \(p_1x\) with
\(x=c_{1}(M)\), retaining all normal-weight denominators in \hyperref[iv:k106:part:surfaces]{the fixed-surface calculation}/\hyperref[iv:k106:part:curves]{the fixed-curve calculation}.

The orientation signs are fixed directly by the original
complex orientation. With \(\theta\) the positive argument of s
and \(r_{s}\) its radial coordinate, write

\begin{equation}\label{iv:k106:eq:ASI3.5}
 \operatorname{or}(W)=d\phi_\delta\wedge
             \operatorname{or}(Y)\wedge dr_s\wedge d\theta.
\end{equation}

After taking the circle-first quotient the outward outer
boundary is \(-\operatorname{or}(Y)\wedge d\theta\), because the radial normal
crosses five directions. On an inner fixed link the removal
of the tube and the circle-first convention give the two
opposite reversals used in the \cref{night:P3K.68} normal-Hopf map.
These are exactly the physical-M inner orientations used
in \hyperref[iv:k106:part:curves]{the fixed-curve calculation}, \hyperref[iv:k106:part:surfaces]{the fixed-surface calculation}, \hyperref[iv:k106:part:lower-reference]{the lower/reference comparison} and \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}. Consequently

\begin{equation}\label{iv:k106:eq:ASI3.6}
 \operatorname{Pair}_{M,+}(c)-\operatorname{Pair}_{M,+}(r)
          =(9+\kappa,228+4\kappa).
\end{equation}

Here c is the coupled family and r its entire fixed-source
scalar reference, each completed with the selected product
cap just constructed. There is no second removal of the
reference in this formula.

For the same lifted relative return f, the map

\begin{equation}\label{iv:k106:eq:ASI3.7}
 \begin{aligned}
 Q_f^+&=(Y\times[0,1])/((y,1)\sim(f(y),0))\longrightarrow M_f,\\
 M_f&=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
 [y,t]&\longmapsto[y,1-t].
 \end{aligned}
\end{equation}

has line map \([v,t]\) to \([v,1-t]\). The source endpoint relation
is sent to the target endpoint relation with the same full
lift of f. The inverse is the identical formula. It reverses
the parameter orientation and preserves the physical line.
Thus the Jin-oriented difference is
\((-9-\kappa ,-228-4\kappa )\), with characteristic index +8.

The outer members are the oriented spheres constructed in
\cref{night:P3F.41,night:P3F.46}, carried by the
\hyperref[iv:proof:K94:source]{source},
\hyperref[iv:proof:K94:graph]{Cartier graph} and
\hyperref[iv:proof:K94:root]{root maps} of \cref{night:P3K.94}. One explicit path
to that reference keeps the selected colliding branch and
r real from 0 to \(1/4-s_{*}\) for a positive \(s_{*}<1/12\). The initial
III point is covered by \cref{night:P3K.94}, and thereafter this interval
avoids the \(I_3\) and selected cusp values. The entire Miller,
point-line and quadratic root arrows are continued along
that interval with their prescribed finite character and
reference cochain. A compact parameter cover gives the
uniform contraction bound, and the resulting source
and quotient charts give an invariant horizontal flow to
the reference sphere. The physical circle is the one in those maps. The local Hopf
tube and primitive attaching maps of
\cref{night:P3F.41,night:P3F.35} transport with it. Thus the
\hyperref[iv:k68:part:physical-transfer]{physical product and inverse-clutch map}
of \cref{night:P3K.68} applies to these completed outer families. It identifies their
oriented class difference with this Jin physical index.

\paragraph{The coupled and fixed-scalar parameter square.}
\phantomsection\label{iv:k106:part:ASI3.5}\label{iv:k106:part:parameter-square}

Use the independent source parameter s and logarithmic
scalar-root parameter \(\rho\), with basepoint
\(r_{base}=s_{*}^{2}r_0\). The full cap/source family has
\(A_{\rho }=e^{2\pi  i \rho }A_{base}\) and
\(B_{\rho }=e^{4\pi  i \rho }B_{base}\). On its sector \(\alpha\) the
original cochain is exactly

\begin{equation}\label{iv:k106:eq:ASI3.8}
 \Phi_{\rho,\alpha}
 =e^{2\pi i\rho\ell_\alpha}B_\rho^{J_\alpha}
       (B_{\rm base}^{-J_\alpha}\Phi_{{\rm base},\alpha}).
\end{equation}

The full source period, line lattice and finite character
are those of \eqref{iv:k106:eq:SI3.9a}, varying through their functions.
For an integer j the forward arrows are \(q_{old}^{j},h^{j}\) and
the inverse closings \(q_{old}^{-j},h^{-j}\). Their square follows
from the literal identity \(q_{\infty } q_{old}=h\). At the selected
height zero the \(q_{old}^{j}\) arrow is the \(B^{j}\) reindex
followed by the source/line factors in \eqref{iv:eq:K99:E87-9}--\eqref{iv:eq:K99:E87-10}, now
evaluated in this selected branch. For \(j=2\) it is precisely
\eqref{iv:k106:eq:MC3.1}--\eqref{iv:k106:eq:MC3.4}. These equations include the complete q-normal
germ and every integer sector deck.

Here is the full selected native product on all four
edges. Use t for the cut source phase and retain the
fixed-base-scalar functions
\(g=P^{-1}\) and \(\eta =\lambda _{base} K P^{-3}\). Their continuous
logarithms \(o=\log g\), \(l=\log\eta\) on the connected cut
\(q_{\rm old}\)-disc have fixed reference values. Thus
\(e^o=g\), \(e^l=\eta\); the inverse logarithms are these chosen
branches with the stated base values. They satisfy
\(o(t+1)-o(t)=-2\pi i\) and \(l(t+1)-l(t)=-6\pi i\).
The complete current-to-reference coefficient map is

\begin{equation}\label{iv:k106:eq:ASI3.8a}
 C(t,\rho)=(A,D),\qquad
 A=e^{\rho o},\quad
 D=e^{\rho l+2\pi i\rho(\rho-1)}.
\end{equation}

On the native chart it sends
\((Z,a_{N},c_{N})\) to \((AZ,(AD)^{-1}a_{N},Dc_{N})\).
Thus it preserves the entire \(q_{old}\) and has the
reciprocal inverse at that same \(q_{old}\). It is identity
at \(\rho =0\). With \(\eta _{\rho }=e^{4\pi  i \rho }\eta\), its exact
functional equation is
\(C(t,\rho +1)(g^{-1},\eta _{\rho }^{-1})=C(t,\rho )\).
At \(t=0\) this is the full scalar reference product;
at an integer \(\rho =j\) its value is \((g^{j},\eta ^{j})\),
with every intervening forward \(q_{old}^{j}/h^{j}\) arrow
as in \eqref{iv:k106:eq:ASI3.8}. No source coefficient has been frozen
to its central value in this formula.

Across the source cut the complete ratio is

\begin{equation}\label{iv:k106:eq:ASI3.8b}
 K_\rho=(e^{-2\pi i\rho},e^{-6\pi i\rho})
\end{equation}

in \((Z,V_{\rm pt})\). Its native normal factors are
\((e^{8\pi  i \rho },e^{-6\pi  i \rho })\). In the literal
quaternion of \eqref{iv:k106:eq:MC3.9} the corresponding full arrow is
\(q_{H}\) to \(L q_{H} R\), where

\begin{equation}\label{iv:k106:eq:ASI3.8c}
             L=e^{\pi i\rho},\qquad R=e^{7\pi i\rho}.
\end{equation}

The fixed-sphere base and the normal orbit sphere
both transform by \(\operatorname{Ad}L\), which extends linearly
over their respective three-balls. This is the
full Hopf lift, including R. At integer \(\rho\) the
two factors both end at \((-1)^{\rho }\); their product
action is the identity, and the paired base/normal
Spin endpoints close. These are the source-cut
and corner arrows of the selected cap product.

On the coupled diagonal \(\rho =2t\) one has
\(\eta _{coupled}=e^{8\pi  i t}\eta\). Before the endpoint-flat
cutoff, \eqref{iv:k106:eq:MC3.5} is \((g^{2t},\eta _{coupled}^{2t})\). The ratio
of \eqref{iv:k106:eq:ASI3.8a} to that map is the physical line factor

\begin{equation}\label{iv:k106:eq:ASI3.8d}
 e^{-2\pi i(4t^2+2t)}
 =e^{-8\pi i t(t-1)}e^{-12\pi i t}.
\end{equation}

The first factor has its displayed zero-endpoint
logarithm and contracts by multiplying that logarithm
by a real interval parameter. The second is the
winding -6 physical circle loop. Its Hopf
map is the right factor \(e^{12\pi  i t}\); its inverse
is the opposite phase. It acts by the global physical
circle on the original line and both cap charts,
commutes with all root and period arrows, and extends
over the product Hopf cap. Its degree-three pullback
vanishes because it depends only on t. The winding
has not been replaced by a zero-endpoint logarithm.
Replacing the unflattened t in the \hyperref[iv:k106:part:moving-clutch]{moving-face clutch construction} exponents
by its endpoint-flat \(\chi\) adds the exact logarithms
\(2(\chi-t)o\) and \(2(\chi-t)(l+8\pi it)\), each zero at
both ends. Their exponential homotopy and \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}\textquotesingle s
cutoff flow carry the complete normal jets. Hence
the diagonal comparison uses exactly the already
specified endpoint-flat \hyperref[iv:k106:part:moving-clutch]{moving-face clutch construction} product and its cap.

On the cut parameter rectangle the coupled path is (1,2).
Its endpoint-fixed straight homotopy to the source path
(1,0) followed by (0,2) pulls back this same family and
all its four boundary arrows. The cap square above agrees
at every corner. On the selected tube \eqref{iv:k106:eq:MC3.5} is the exact
local product for each path; over the cut rectangle use
the continuous logarithms of the same nonzero P and full
unit factors. The corresponding complete Cox matrices
and Hermitian-ball maps \eqref{iv:k106:eq:MC3.9}--\eqref{iv:k106:eq:MC3.11a} give the product cap
through this homotopy. The scalar/reference path uses the
fixed-source version of those same maps. No winding is
discarded on the source cut: it remains in the endpoint reindex and in its normal/cap matrix.

Thickening the two successive intervals gives the pair-of-pants bordism of the completed six-manifolds with
their physical lines; its corner identifications are the
maps just displayed. The characteristic pair is therefore
additive as an integer pair on this bordism. It follows
that \eqref{iv:k106:eq:ASI3.7}\textquotesingle s difference is exactly the fixed-scalar source
loop at \(r_{base}\), not an unmarked subtraction of two residues.
Its positive-parameter physical return has

\begin{equation}\label{iv:k106:eq:ASI3.9}
        \frac{4k_M-\ell_M}{24}=8,\qquad
                     [\Phi]=8\quad\text{in }\mathbb Z/28.
\end{equation}

Its individual physical pair is
\((-9-\kappa,-228-4\kappa)\), with \(\kappa\) the capped-bundle
difference defined in \eqref{iv:k106:eq:MC3.18}.

\paragraph{The ordered branch generators.}
\phantomsection\label{iv:k106:part:ASI3.6}

In \hyperref[iv:k106:part:source]{the source and root-reference construction} the coordinate changes are \(v=w^{2}-1,
D=v-2, r=(1-2v)/D^{2}, s=v(v+4)/(4D^{2})\).
At \(w=-1\) the Tate coordinate with original Weierstrass
unit \(+1\) is \(Z_{T}=Z_{w}\). The derivative \(ds/dw\) is nonzero,
so a positive small \(w=-1\) circle is exactly the positive
original s meridian used above, with local degree one.
All source, point-line and root comparisons have their
full D powers and chosen analytic roots from \hyperref[iv:k106:part:source]{the source and root-reference construction}.

At \(w=+1\) the same original unit \(+1\) Tate coordinate is
\(Z_{T}=Z_{w}^{-1}\). The complete point-theta identity sends
\((Z,V_{\rm pt})\) to \((Z^{-1},P^6V_{\rm pt})\), and the target h period
then gives \((Q/Z,V_{\rm pt})\), with the source/target \(r_6\) factors
retained. On every fan character this is the displayed
substitution; its valuation arrow reflects the fan J.
Thus the computation also transports to the +1 circle
with that transported marking. Stated in the global
ordered \(Z_{w}\) charts, it is \(T_0\) at \(-1\) and \(JT_0\) at \(+1\).
The fan marking at \(+1\) is therefore \(JT_0\).

The original source and root equations depend on \(w^{2}\);
the original source/Cartier map in this reflection is
the identity before those exact Tate frame arrows.
The chosen selected height is unchanged, as are the
quadratic root, norm and finite character. The full
annular square \eqref{iv:k106:eq:ASI3.8} is therefore carried by that
same map. Both parameter degrees are one, and no
division of a return class occurs.

\paragraph{The boundary map after the cap product.}
\phantomsection\label{iv:k106:part:IC2.1}\label{iv:k106:part:chern}

The map \(N_\theta\) from the resolved normal to the ordinary
right-complex Cox frame is the composition in
\hyperref[iv:k106:part:MC3.3]{the normal clutch}.
The cut-family map is \(\varpi_\theta=C_\theta^{-1}N_\theta\),
with inverse \(N_\theta^{-1}C_\theta\). Its cap map
\(\widehat C_\theta\) restricts to \(C_\theta\) on the common
boundary and has seam \(\widehat E=\widehat C_1^{-1}\widehat C_0\).
Hence on the entire boundary,

\begin{equation}\label{iv:k106:eq:IC2.2}
                \widehat C_\theta\varpi_\theta=N_\theta.
\end{equation}

The same equality holds for the inverse maps. The base equality is
the corresponding equality of the exact Hermitian-ball maps, and the
normal equality uses the complete matrices of \eqref{iv:k106:eq:MC3.10}--\eqref{iv:k106:eq:MC3.11a}. Thus
pullback by the specified cap product leaves precisely the periodic
\(N_{\theta }\) as the clutch. It retains every P power of the endpoint and
every unit in \(C,\varpi\) and \(\widehat C\). Applying complex conjugation to their
right-complex coefficient columns gives the positive complex
bundle and the same equality \eqref{iv:k106:eq:IC2.2}.

For later use the two positive Cox frames are

\[
 G_0(Z)=\begin{pmatrix}1&-Z\\\overline Z&1\end{pmatrix},\qquad
 G_1(w)=\begin{pmatrix}\overline w&-1\\1&w\end{pmatrix},
\]
\begin{equation}\label{iv:k106:eq:IC2.3}
 G_1(1/Z)\operatorname{diag}(\overline Z,Z)=G_0(Z).
\end{equation}

They are obtained by conjugating the two coefficient expressions of
the same \(q_{H}\) in \eqref{iv:k106:eq:MC3.9}. Both determinants are positive. In this global
rank-two frame the two ordered line subspaces are
\(C(1,\overline{Z})\) and \(C(-Z,1)\); their coefficient transitions are \(\bar Z\) and \(Z\),
so their first Chern classes on the complex Z sphere are +h and -h.
These are the line subbundles used on the reference cap below.

\paragraph{Collision coefficients and divisor lines.}
\phantomsection\label{iv:k106:part:IC2.2}

The surface \(F_{star}\) has the 36 charts and 34 chronological blowups of
\hyperref[iv:k106:part:moving-source]{the moving-face source construction}. Its dense coordinates are the \(Z,P\). The original parameter
on this surface is \(s=-P/u_{s}(P,0)\), with nonzero derivative at zero.
This map has positive meridian degree one. Every normal coefficient
below is evaluated at the fixed surface \(p=0; q_{old}\) has zero
first normal derivative there, as follows from \(q_{old}=Z a_{N} c_{N}\).
Thus this is the exact normal derivative of the complete source map.

Keep the meromorphic normal functions

\begin{equation}\label{iv:k106:eq:IC2.4}
 F_+=V_{\rm pt}/Z^2,\quad F_-=pZ^2/V_{\rm pt},\qquad
 a_N=P c_q Z^{-3}F_-,\quad c_N=Z^2F_+ .          
\end{equation}

The last two equalities are \eqref{iv:k106:eq:MS3.12}, directed from the resolved normal
bundle to the original native coefficients. Their inverses divide by
these full coefficients on each common localized chart. The second
sphere chart has \(a_{N}'=Za_{N}\) and \(c_{N}'=Zc_{N}\). The exact positive-spinor
coefficient map before \(G_{0}\) is consequently

\begin{equation}\label{iv:k106:eq:IC2.5}
 (\overline{F_-},F_+)\longmapsto
 (\overline P\,\overline{c_q}\,\overline Z^{-3}
          \overline{F_-},\ Z^2F_+).              
\end{equation}

The full point-to-tensor factor further multiplies the two entries
by \(\overline{\chi _{6}}^{-1}\) and \(\chi_6\), with the exact \(\chi_6\) of \eqref{iv:k106:eq:MS3.13}. The functions
\(c_{q}(P,0)\), \(\chi_6(P)\), and \(u_{s}(P,0)\) are units on the whole small P disc.
For each of them write its value as \(u(0)\exp L(P)\), using the
unique based logarithm. The path \(u(0)\exp(tL(P))\), followed by its
constant value, is an explicit homotopy through nonzero coefficients.
Its positive modulus has its real logarithm. These full coefficient
maps and their reciprocal paths extend over the cap: use a radial
cutoff on \(D^3\), zero near its centre and one near its boundary, in the
exponential of the corresponding global projector in \eqref{iv:k106:eq:IC2.3}. The
periodic logarithm makes this well-defined on \(S^1\). This gives a smooth
map at the centre and an explicit inverse. In particular these units
contribute no parameter degree. The factor \(\bar P\) in \eqref{iv:k106:eq:IC2.5} is retained.

The complete derivative characters in the 36 charts have horizontal
orders (3,-2) for \(dF_{-}\) and (-2,3) for \(dF_{+}\), and zero order on every
vertical tangent ray. Their line-module identifications are
therefore

\begin{equation}\label{iv:k106:eq:IC2.6}
 N_-\simeq\mathcal O(-3D_0+2D_\infty),\qquad
 N_+\simeq\mathcal O(2D_0-3D_\infty).             
\end{equation}

Here the meromorphic dual sections \(dF_{-}\) and \(dF_{+}\) specify the displayed
divisor-line maps in every chart; the inverse monomial generators
specify their inverses. Choose a Hermitian metric \(h\), conjugate-linear
in its first argument and linear in its second. The map
\[
 \overline{N_-}\longrightarrow N_-^*,\qquad
 \bar v\longmapsto\bigl[w\longmapsto h(v,w)\bigr]
\]
is complex-linear: multiplying \(\bar v\) by \(c\) replaces \(v\) by
\(\bar c v\), and \(h(\bar c v,w)=c h(v,w)\).
In a nonzero local frame \(e\), its coefficient is the positive
function \(h(e,e)\). The inverse sends a dual vector \(\varphi\) to
\(\bigl(\varphi(e)/h(e,e)\bigr)\bar e\). Substituting in the pairing
proves both compositions are the identity. It carries the first
positive summand to the divisor line
\(\mathcal O(3D_0-2D_\infty)\). This proves the sign using an explicit bundle map.
The second positive summand is \(N_{+}\) itself. Their parameter clutch
remains the directed map \eqref{iv:k106:eq:IC2.5}, including all positive metric factors.

\paragraph{Cap replacement and the closed surface.}
\phantomsection\label{iv:k106:part:IC2.3}

After \eqref{iv:k106:eq:IC2.2} the cap is \(C_0=-D^{3}_{Z} \times  S^{1}_{P}\) with its trivial rank-two
positive bundle in the conjugated Cox frame. Put \(C=\mathbb P^{1}_{Z} \times  D^{2}_{P}\).
The oriented product gives

\begin{equation}\label{iv:k106:eq:IC2.7}
 \partial(D^3_Z\times D^2_P)=C+C_0,\qquad
 F_c-(F_{\rm star}-C)=C_0+C.                    
\end{equation}

Round the product corner using its two radial variables. Its rounded
facet is the common boundary times an interval. Attach it to the
boundary collar of \(F_{star} \times\) that interval, carrying the same full
coefficient map N constantly along the interval. The rank-two bundle
over \(D^3\times D^2\) is trivial in the specified Cox frame. This constructs
an explicit five-dimensional bundle bordism between the \((F_{c},E_{c})\) and a bundle on \(F_{star}-C\). On the new -C face retain the two
line subbundles of \eqref{iv:k106:eq:IC2.3}, constant in its parameter coordinate. Thus
the replacement bundle splits into two complex lines. The full
boundary arrow \eqref{iv:k106:eq:IC2.5} preserves precisely these two subspaces.

Let \(\rho_0>0\) be the radius of the \(P\)-disc. The reference-disc
map and inverse are
\[
 \eta=\overline\xi/\rho_0^2,
 \qquad \xi=\rho_0^2\overline\eta.
\]
They carry \(|\xi|\le\rho_0\) to \(|\eta|\le\rho_0^{-1}\).
The real determinant of the first map is \(-\rho_0^{-4}\).
At \(\xi=P\) on the boundary it gives \(\eta=1/P\), so
\(-C\) has the \(\eta\)-complex orientation. The resulting closed surface is the 34-fold
blowup of \(\mathbb P^{1}_{Z} \times  \mathbb P^{1}_{parameter}\), with all the recorded blowups in
the original P disc. Write \(\psi\) for the pullback of the positive
parameter class, and retain the strict sections \(D_0,D_\infty\). The exact
chronological maps give

\begin{equation}\label{iv:k106:eq:IC2.8}
 D_0^2=-3,\quad D_\infty^2=0,\quad D_0D_\infty=0,
 \quad \psi^2=0,\quad \psi D_0=\psi D_\infty=1.             
\end{equation}

Indeed exactly three of the recorded blowup centres lie on the
successive strict zero section and none lie on the infinity section.
The sections remain disjoint. Each intersects a generic fibre once.
Every other centre and every infinitely near exceptional divisor is
included in the \(34\) monomial blowup maps. Their wall relations
give the integral intersection matrix used in the following products.

Compatible connections on this constructed bordism give equality of
the second Chern numbers on its two closed boundary bundles by Stokes.
The same applies to \(c_1^2\). This uses the map \eqref{iv:k106:eq:IC2.2} to the
specified cap, so the bordism carries its complete normal clutch.

\paragraph{The collision roots and parameter coefficients.}
\phantomsection\label{iv:k106:part:IC2.4}

For a boundary coefficient arrow \(z_{cap}=P^{n} z_{F}\), the section with
coefficient one in the original disc has coefficient \(\eta ^{-n}\) in the
new cap chart. Its parameter degree is -n. In \eqref{iv:k106:eq:IC2.5}, \(\overline P\) has phase
\(P^{-1}\); their ratio is the positive \(|P|^{2}\). The positive homotopy and
its inverse are explicit and extend over the cap. The two directed
parameter exponents are therefore (-1,0), and their degrees are (1,0).

The horizontal factors \(\overline{Z}^{-3}\) and \(Z^{2}\) are also retained. On the
second sphere chart they become \(\overline{Z}^{-2}\) and \(Z^{3}\). Their local section
indices give the horizontal classes \((3D_0-2D_\infty)\) and
\((2D_0-3D_\infty)\), respectively, in agreement with the divisor maps
\eqref{iv:k106:eq:IC2.6}. The two complete roots on the replacement closed surface are

\begin{equation}\label{iv:k106:eq:IC2.9}
 x_1=3D_0-2D_\infty+\psi,\qquad
 x_2=2D_0-3D_\infty.                            
\end{equation}

All vertical exceptional corrections are included in these strict
divisor classes; their original tangent monomial orders are zero.
Using \eqref{iv:k106:eq:IC2.8} gives directly

\begin{equation}\label{iv:k106:eq:IC2.10}
 \int x_1x_2=6(-3)+(2-3)=-19,\qquad
 \int(x_1+x_2)^2=25(-3)=-75.                    
\end{equation}

The second equality is the determinant pairing in
\eqref{iv:k106:eq:MC3.13}. The bundle bordism
\eqref{iv:k106:eq:IC2.7} carries the first equality to \(E_c\),
giving its second Chern number \(-19\).

\paragraph{The fixed-source reference clutch.}
\phantomsection\label{iv:k106:part:IC2.5}

Keep the six-factor reference of \hyperref[iv:k106:part:MC3.5]{the fixed-source reference construction}, including its h and B
source/line periods. Its moving face is \(\mathbb P^{1} \times  D_{s}\), with no point
blowups. In its y-factor chart its full normal map is

\begin{equation}\label{iv:k106:eq:IC2.11}
 a_N=\kappa_{\rm sel}^{-1}s^{-4}v_r,\qquad
 c_N=s^4u_r .                                    
\end{equation}

The x-factor chart is the source-period image, with the full
\(\alpha ,\Gamma\) factors and their inverses. These two charts give the
same ordered native line subbundles of \eqref{iv:k106:eq:IC2.3}. The source coefficient
\(\kappa _{sel}\) is a unit of the fixed source; its logarithm and inverse
extend in the same explicit way as above. In the positive spinor,
the two parameter phases in \eqref{iv:k106:eq:IC2.11} are both \(s^{4}\). The first follows
by conjugating \(s^{-4}\); the ratio to \(s^{4}\) is the positive \(|s|^{-8}\).
Thus both directed parameter degrees are -4.

Apply the identical \eqref{iv:k106:eq:IC2.2} cap product and \eqref{iv:k106:eq:IC2.7} bordism, using the
fixed-source functions in \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}. There are no exceptional classes.
The two complete reference roots on \(\mathbb P^1\times\mathbb P^1\) are

\begin{equation}\label{iv:k106:eq:IC2.12}
                 h-4\psi,\qquad -h-4\psi,
 \quad h^2=\psi^2=0,\quad\int h\psi=1.                 
\end{equation}

Their product is zero. The common phase \(s^{4}\) also extends directly
over the \(C_0\) as a scalar map constant on the ball. Both
calculations retain its winding four and give the second number in
\eqref{iv:k106:eq:IC2.1}. The reference tangent number and determinant square are zero,
as already supplied by \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}\textquotesingle s full source/reference construction.

\paragraph{The initial integer pair.}
\phantomsection\label{iv:k106:part:IC2.6}\label{iv:k106:part:integer-pair}
The collision and fixed-source reference calculations give
\begin{equation}\label{iv:k106:eq:IC2.1}
 \int_{F_c}c_2(E_c)=-19,\qquad
 \int_{F_{r,c}}c_2(E_{r,c})=0.
\end{equation}

\eqref{iv:k106:eq:MC3.17} evaluates the collision contribution as
\((-75-c_{2}(E_{c}),-177-4c_{2}(E_{c}))\). Substituting the two directed Chern
numbers \eqref{iv:k106:eq:IC2.1} gives

\begin{equation}\label{iv:k106:eq:IC2.13}
 (k_M,\ell_M)_{\rm moving-reference}=(-56,-101),
 \qquad\kappa=-56.                               
\end{equation}

The four lower doubles have pair \((72,-348)\) by
\eqref{iv:k106:eq:I3R.12}, and the compact components have pair
\((-63,453)\) by \eqref{iv:k106:eq:FSI.11}. Adding
\eqref{iv:k106:eq:IC2.13} gives \((-47,4)\). The Stokes and
parameter maps in \eqref{iv:k106:eq:ASI3.5}--\eqref{iv:k106:eq:ASI3.7}
therefore give the fixed-scalar Jin pair

\begin{equation}\label{iv:k106:eq:IC2.14}
              (k_M,\ell_M)=(47,-4).                
\end{equation}

Its index is \((4\cdot47+4)/24=8\). The
\hyperref[iv:k68:part:physical-transfer]{physical coordinate map}
of \cref{night:P3K.68},
\(k_M=\mu+\nu\), \(\ell_M=4\mu\), with inverse
\(\mu=\ell_M/4\), \(\nu=k_M-\ell_M/4\), gives

\begin{equation}\label{iv:k106:eq:IC2.15}
                 (\mu_{C_0},\nu_{C_0})=(-1,48).      
\end{equation}

The free pair in \eqref{iv:k106:eq:IC2.15} uses the fixed-\(C_0\)
product constructed above. The native \(C_2\) product below is
carried to the same absolute return by its explicit relative-group map.

\paragraph{The fixed-scalar family and identity closing.}
\phantomsection\label{iv:k106:part:IF3.1}\label{iv:k106:part:native-source}

On a uniform selected \(q_{old}\)-disc over this parameter circle, use the
point-theta coefficient \(V=V_{pt}\). \eqref{iv:k106:eq:SI3.7}--\eqref{iv:k106:eq:SI3.8} gives

\begin{equation}\label{iv:k106:eq:IF3.1}
 h:(Z,V,q)\mapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\mapsto(gZ,\eta qV,q),\qquad q=q_{\rm old},
\end{equation}
\begin{equation}\label{iv:k106:eq:IF3.2}
 \kappa=P^2/c_q,\qquad \alpha=P^6,\qquad
 g=P^{-1},\qquad \eta=\lambda_{\rm base}K P^{-3}.
\end{equation}

These are equalities of holomorphic functions of q and the cut source
parameter. Indeed \(Q=P^{2}R\) and \(q=R c_{q}\). The balanced line coordinate
has h multiplier \(R^{-3}\) and B multiplier \(\lambda _{base} R c_{q} K\).
The point comparison is
\(s \Delta  V_{T}=P^{6} U_6 Z^{-3} V\). Multiplying its \(Z^{3}\) factor after h gives
\(Q^{3} R^{-3}=P^{6}\); after B it gives \(P^{-3}\). This proves both line
coefficients in \eqref{iv:k106:eq:IF3.2} with the full \(U_6\) and source/target \(r_6\) factors
carried by the same comparison. On the selected circle P has winding
one. The complete units \(c_{q}\) and K extend and are nonzero on the
original small bidisc, so their based logarithms have winding zero.
The single winding matrix, in the displayed \(h,B\) order, is therefore

\begin{equation}\label{iv:k106:eq:IF3.3}
                    \begin{pmatrix}2&-1\\6&-3\end{pmatrix}.
\end{equation}

All original source and point-line charts are single-valued in s on
this circle. The infinity cap is the cap in \hyperref[iv:k106:part:SI3.5]{the quadratic-cap construction}: its source
equation, three \(A_2\) charts, four fixed-point blowups and point ratio
\(v_0/(v_0-L_6(s,z^{2}))\) are holomorphic in s. Its lift has norm
\(A_0^{2}=B_{sel}'\), commutes with \(B_{sel}'\), and retains \((-1)^{d}\). The full
sector reference at the fixed scalar is the restriction at \(\rho =0\)
of \eqref{iv:k106:eq:ASI3.8}. Its \(\Pi , \Lambda\) and integer \(J_{\alpha }\) are carried throughout
the source circle. Those data were constructed on the source disc
in \hyperref[iv:k106:part:SI3.5]{the root-reference construction}, including the height \(h=1-t_{coll}(s)z^{2}\) and its
chosen invariant analytic norm root. Thus the original source,
line, root and cap endpoint maps on this fixed-scalar loop are the
identity in those original charts. The integral q-sector arrows
remain the same on both endpoint sheets. No scalar-period reindex
is inserted in this closing.

The local Tate coordinates are periodic as well: their marked
Weierstrass unit and the section P are the specified analytic
choices on the selected punctured bidisc. The original q and the
identity closing are retained under that coordinate arrow. Each
conifold cell has trivial period stabilizer. Work on one quotient
representative and extend all maps below to its translates by the
literal \(h,B\) maps \eqref{iv:k106:eq:IF3.1}.

The six-chart overlaps in coordinates \((a,b,c), (u,v,w)\), with
\(q=abc=uvw\), are exactly

\begin{equation}\label{iv:k106:eq:IF3.4}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&\kappa\alpha bc&\alpha^{-1}ab&\kappa^{-1}b^{-1}\\
 C_1&g\eta bc&\eta^{-1}c^{-1}&g^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}
\end{equation}

In particular the single native \(C_2\) product is literal: \((z,c_0,c_{1})=(a,b,c), (z',c_0',c_{1}')=(u,v,w),
z'=z^{-1}\) and \(c_{i}'=z c_{i}\). Its seam is the identity. Specify its
double to be the pullback of this very product under the degree-two
parameter map. At the intermediate and final cuts the coordinate
seams are again the identity. The full cap and q-sector arrows are
pulled back at the same time. This specifies the square before any
calculation of a free coordinate.

\paragraph{The ordinary double and its normal inverse.}
\phantomsection\label{iv:k106:part:IF3.2}\label{iv:k106:part:native-products}

Write the double circle as \(s=s_{*} \exp (2i \theta ), 0\le \theta \le 2\pi\).
Keep the first vertex. At the second use
\((u,\eta (q,s)v,\kappa (q,s)w)\), with the same reference transformation
at \(s_{*}\). This is a full coordinate arrow: its new coordinate product
is \(H_{s}(q)=q \eta (q,s)\kappa (q,s)\). Recover q by \(H_{s}^{-1}\) and then divide
the last two coordinates by their units evaluated there.
\(H_{s}'(0)\) is a unit. Compactness of the \(\theta\) circle supplies one
smaller disc where this inverse is defined and injective.

In the ordered normal pairs \((a,c), (a,b), (b,c)\), the complete
matrices are

\begin{equation}\label{iv:k106:eq:IF3.5}
 D_0=\operatorname{diag}(\eta/\alpha,\kappa\alpha),\quad
 D_1=\operatorname{diag}(\kappa/g,g\eta),\quad
 D_2=\operatorname{diag}(\eta,\kappa).
\end{equation}

Their common determinant winding is 2t with \(t=-1\). The first
diagonal windings are \(l=(-18,6,-6)\). For each full entry divide by
its reference value at the same q and its displayed angular factor.
The resulting winding-zero loop has its based periodic
logarithm on the uniform q-disc. Call the two logarithms \(k_{i0},k_{i1}\).
They retain every q-derivative of the original units.

For an integer d define the based quaternion path

\begin{equation}\label{iv:k106:eq:IF3.6}
 H_d(x,\theta)=
 (\sin\vartheta(x)e^{id\theta}+j\cos\vartheta(x))
 (\sin\vartheta(x)+j\cos\vartheta(x))^{-1},
\end{equation}

where \(\vartheta\) is endpoint-flat with values 0 and \(\pi /2\). Thus
\(H_{d}(0,\theta )=1, H_{d}(1,\theta )=\exp (id \theta )\), and both \(\theta\)
endpoints are one. In \(\sigma=n_0+j\overline{n_1}\), the real normal map
\(\sigma \longmapsto  H_{t} \sigma H_{l_{i}-t}\) has angular endpoint factors
\((\exp (i l_{i} \theta ),\exp (i(2t-l_{i})\theta ))\). Compose it with the two
diagonal exponentials of \(\rho (x) k_{ij}(q,s)\), using the same full
source height. Its second radial end is exactly
\(D_{i}(q,s_{*})^{-1} D_{i}(q,s)\); its first end is the identity.

Here is an explicit inverse for the full interior arrow, including
the quaternion mixing. On a tube with bounded base z, write this
real map as \(F_{z,\theta }(n)=A_{z,\theta }n+G_{z,\theta }(n)\), where A is
its invertible value at \(q=0\) and G is the difference. Because
\(q=zn_0n_1\), the full unit dependence gives \(G=O(|n|^{3})\), uniformly
with its first derivative on the compact base and parameter
collars. Choose the normal radius so that
\(||A^{-1} D G||<1/2\) there. The inverse is the unique fixed point of
\(n \longmapsto  A^{-1} n' - A^{-1} G(n)\), obtained by its convergent iteration.
It depends smoothly on all the displayed variables. Its transported
height is exactly \(zn_0n_1\) evaluated at this recovered n. At the
second vertex it is the \(H_{s}\) inverse already specified. This
construction evaluates the source height at the recovered
normal vector.

The radial-end equality \(z D_{i}(q,s_{*}) K_{i}=z D_{i}(q,s)\) is an exact
equality in the two vertex charts. It glues these tube maps to
the vertex arrows. Restore the full nonlinear chart maps by the
normal rescaling \(R_{\tau }(z,n)=(z,\tau  n)\) and the cutoff flow of the
velocity of \(R_{\tau }^{-1} F R_{\tau }\). Its invertible linear endpoint and
the same compact inverse bound give the uniform tube. The flow
fixes the protected vertex collars; the interiors of the three
curve tubes are disjoint. Carry the rounded boundary by that same
isotopy. All constructions are periodic in the specified doubled
charts. They give the based ordinary plumbing product with
the unchanged source/cap closing and full q-normal jets.

\paragraph{The integral action and derivative prisms.}
\phantomsection\label{iv:k106:part:IF3.3}
\phantomsection\label{iv:k106:part:action-prisms}

The physical vertex weights are (-1,0,1) and (1,-1,0). In the
ordered curve normals, the tangent weights and differences are
\(w=(0,1,-1), d=(-2,-1,-1)\). The above product carries the action to

\begin{equation}\label{iv:k106:eq:IF3.7}
 \sigma\mapsto(H_t e^{-iw_i\phi/2}H_t^{-1})\sigma
          (H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}).
\end{equation}

The retained logarithmic factors and nonlinear rescaling supply
the based homotopy of this formula to the original normal action.
For U=cos x+j sin x and \(E_{i}=\exp (i w_{i} \phi /2)\), the trace
at \(q_{H}=1\) is

\begin{equation}\label{iv:k106:eq:IF3.8}
 E_i^{-1}U E_i H_t E_i^{-1}H_t^{-1}U^{-1}
       H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}.
\end{equation}

Direct differentiation in \eqref{iv:k106:eq:IF3.6} gives degrees -d and d for
\(H_{d} i H_{d}^{-1}\) and \(H_{d}^{-1} i H_{d}\) in the oriented path-parameter
sphere. The positive quaternion volume pairs an axis degree e
and angle \(c \phi /2\) with c e. In the Maurer product formula the
radial endpoint terms are constant central-sign maps, and the
parameter terms cancel in the periodic charts. Consequently the
normal-meridian and stable-derivative path degrees are

\begin{equation}\label{iv:k106:eq:IF3.9}
 I_i=t w_i+d_i(l_i-t),\qquad
 W_i=t w_i-d_i(l_i-t).
\end{equation}

The stable chain rule is in the universal covering group of
stable \(GL^+\), whose integral third class is identified with Spin
by the lifted polar deformation. Left quaternion multiplication
contributes its degree and right multiplication its negative.
The base rotation depends only on \(\phi\). At \(\phi =2\pi\) its Spin sign
\((-1)^{w_{i}}\) cancels the normal sign. To close each path trace, use
generic normal sections at the vertices, join them by paths in
the corresponding links, and cap the parameter-independent end
orbits by \(D_{\theta }^{2} \times  S_{\phi }^{1}\), constant in the disc variable.
The vertex maps factor through dimension two. The full coordinate
to ambient stable-frame arrow extends over each annulus times
\(D^4\), which has \(H^3=0\). Thus it contributes zero to these capped
three-cycles. These caps give the integral action and derivative prisms for
the chart maps \eqref{iv:k106:eq:IF3.4}--\eqref{iv:k106:eq:IF3.7}.

Substitution gives

\begin{equation}\label{iv:k106:eq:IF3.10}
              I=(34,-8,6),\qquad W=(-34,6,-4).
\end{equation}

For \(\gamma_j=a_j-a_0=\partial x_j\), the positive-circle boundary
identity \(\partial\Delta=-\Delta\partial\) gives
\(\Delta  x_{j}=w_{j} D_{j}-w_{0} D_{0}\). Therefore the variation and
ambient stable derivative satisfy

\begin{equation}\label{iv:k106:eq:IF3.11}
 V(w_j e_j-w_0 e_0)=I_j e_j-I_0 e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0.
\end{equation}

For \(C_2\), \(w_0=0\) and \(w_2=-1\) give \(V_{22}=-6\) and \(\delta_2=-30\).
The ambient-to-single-star frame is the literal map
\(c=u^{-1} q_{H}\). Its derivative has shear
\(dc=-u^{-1}(du)u^{-1} q_{H}\), removed by the invertible triangular
homotopy. Its normal-meridian third class is +1, exactly as in
the \hyperref[iv:k31:part:complex-reset]{complex-meridian frame calculation}
of \cref{night:P3K.31}. With the oriented relative disc
\(D_2=-[D^{3}_{y}]\), its correction is \(-V_{22}\). Thus the ordinary
relative generators satisfy

\begin{equation}\label{iv:k106:eq:IF3.12}
 2n_2=\delta_2-V_{22}=-24,\qquad
 m_2=-V_{22}-n_2=18.
\end{equation}

This determines the ordinary doubled pair (18,-12) without
assigning \(V_{00}\) or \(\delta_0\).

\paragraph{The native product and relative square.}
\phantomsection\label{iv:k106:part:IF3.4}\label{iv:k106:part:native-ordinary}

The \(C_2\) native quaternion is
\(q_{H}=U(z)(c_0+j \overline{c_{1}}), U(z)=(1+jz)/\sqrt{1+|z|^{2}}\).
The native-to-ordinary boundary arrow of \eqref{iv:k106:eq:IF3.5}--\eqref{iv:k106:eq:IF3.6} is

\begin{equation}\label{iv:k106:eq:IF3.13}
 q_H\mapsto(U H_t U^{-1})q_H H_{l_2-t}.
\end{equation}

The unit logarithms and higher terms are the same ones in \hyperref[iv:k106:part:IF3.2]{the full ordinary-product construction}.
The left factor has degree \(2t=-2\) on the Hopf-oriented sphere
times parameter: substituting the path \eqref{iv:k106:eq:IF3.6} in the Maurer
boundary integral gives twice its angular winding. The right
factor has only radial and parameter variables and degree zero.
Extend the inverse factors over \(D^3\times I\) by the explicit
\hyperref[iv:k50:part:inverse-cylinder]{inverse-cylinder retraction}
of \cref{night:P3K.50}. Its endpoint has degrees
\((-2t,0)=(2,0)\). The factors extend over \(D^3\times D^4\), so this
boundary change inserts no disc-supported central class. The
ordinary return is the native return followed by \(L^{-2t}\).
Consequently the native doubled pair is

\begin{equation}\label{iv:k106:eq:IF3.14}
                  (m_2^{\rm nat},n_2^{\rm nat})=(16,-12).
\end{equation}

Choose a family connection compatible with the single native \(C_2\)
product in \hyperref[iv:k106:part:native-source]{the fixed-scalar family and identity closing}. Its literal pullback to the double parameter
circle has endpoint \(f^{2}\): both sheets have that same connection,
native product, identity original closing and cap-sector maps.
The ordinary connection used above, changed back by \eqref{iv:k106:eq:IF3.13}, has
the same native boundary connection. Their affine interpolation
with that boundary fixed gives an isotopy of relative endpoints.
Hence \eqref{iv:k106:eq:IF3.14} computes the free coordinates of this \(f^{2}\).
The \hyperref[iv:k23:part:generators]{free-coordinate homomorphism}
of \cref{night:P3K.23} sends \(f^2\) to twice the free coordinates
of \(f\). Multiplication by two is injective in \(\mathbb Z\), so

\begin{equation}\label{iv:k106:eq:IF3.15}
                         (m_{C2}(f),n_{C2}(f))=(8,-6).
\end{equation}

Only the free integral coordinates have been divided. The central
sphere coordinate is carried in the single family below.

\paragraph{The Cox flop and central coordinate.}
\phantomsection\label{iv:k106:part:IF3.5}
\phantomsection\label{iv:k106:part:cox-link}

Use Cox coordinates \((a_0,a_1,c_0,c_1)\) with auxiliary weights
\((1,1,-1,-1)\), \(z=a_1/a_0\) and native
\(c_i^{\rm chart}=a_0c_i\). On the first vertex of \eqref{iv:k106:eq:IF3.4}
the Tate-coordinate identification is
\[
 (z,c_0^{\rm chart},c_1^{\rm chart})=(a,b,c),\qquad
 Z=b,\quad V=c,\quad q=abc.
\]
On the second vertex it is \(Z'=uv\), \(V'=uw\).
Substituting all three rows of \eqref{iv:k106:eq:IF3.4} gives respectively
\[
 (Z',V')=(\kappa q Z,\alpha V),\qquad
 (Z',V')=(gZ,q\eta V),\qquad (Z',V')=(Z,V).
\]
These equations identify the full torus arrows with the native
charts, including every unit and height factor. Since
\(q=a_0a_1c_0c_1\), a coefficient arrow
\((Z,V)\mapsto(AZ,DV)\) has the complete Cox lift

\begin{equation}\label{iv:k106:eq:IF3.16}
 (a_0,a_1,c_0,c_1)\mapsto
 (a_0,(AD)^{-1}a_1,A c_0,D c_1).
\end{equation}

It preserves q, so its inverse uses reciprocal \(A,D\) at the same
q even for the full q-dependent units. It commutes with the
auxiliary action and the physical circle. Transport its Hermitian
metric and then take the common positive radial normalization.
The two small-resolution charts and their link are therefore
carried by one map, retaining the positive moduli.

Use the reciprocal arrow of \eqref{iv:k106:eq:IF3.16},
\[
 (a'_0,a'_1,c'_0,c'_1)\longmapsto
 (a'_0,ADa'_1,A^{-1}c'_0,D^{-1}c'_1),
\]
with the full coefficients evaluated at the unchanged \(q\),
as coordinates on the transported Cox link. Its inverse is
\eqref{iv:k106:eq:IF3.16}. The transported Hermitian metric
makes these the unit Cox coordinates of
\cref{iv:lemma:cox-hopf-action}; apply it in its fixed basis
\((1,i,j,ij)\).
For arbitrary integers \((A_0,A_1,C_0,C_1)\), put
\[
\begin{gathered}
a=e^{i(A_0-A_1)\theta/2},\\
 d=e^{i(A_0+A_1)\theta/2},\\
 e=e^{i(C_0+C_1)\theta/2},\\
 b=e^{i(C_0-C_1)\theta/2},\\
S=A_0+A_1+C_0+C_1.
\end{gathered}
\]
Thus \((a,d,e,b)=(a_\theta,d_\theta,e_\theta,b_\theta)\)
in the lemma, with inverse
\((a_\theta,d_\theta,e_\theta,b_\theta)=(a,d,e,b)\).
The coordinate dictionary is its identity
\(u=a_0+ja_1\), \(v=c_0+j\overline{c_1}\),
\(q_H=uv\), \(h=uiu^{-1}\), \(k=v^{-1}iv\), with the
inverse real-coordinate map stated there. Its Cox-factor arrows
\(u'=aud\), \(v'=evb\) induce
\begin{equation}\label{iv:k106:eq:IF3.17}
 h'=a h a^{-1},\quad k'=b^{-1}k b,\quad
 q_H'=a e^{hS\theta/2}q_H b=a q_H e^{kS\theta/2}b.
\end{equation}
The inverse products in these coefficient names are
\[
 \begin{aligned}
 h&=a^{-1}h'a,&q_H&=e^{-hS\theta/2}a^{-1}q_H'b^{-1},\\
 k&=bk'b^{-1},&q_H&=a^{-1}q_H'b^{-1}e^{-kS\theta/2}.
 \end{aligned}
\]
Each row uses its own recovered sphere point. The lemma gives
the equivariance identity \((q_H')^{-1}h'q_H'=k'\) and the
full periodic seam, including both paired central endpoints.
The positive
modulus and the full unit logarithm homotopies above carry the
same equality on the common conifold. The normal-rescaling
flow carries the higher germs on both resolutions simultaneously.

The common boundary comparison and its disc extension are
\begin{equation}\label{iv:k106:eq:IF3.18}
 \tau(h,q_H)=(q_H^{-1}h q_H,q_H),\qquad
 T(y,q_H)=(q_H^{-1}yq_H,q_H),
 \quad T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\end{equation}
Here \(\tau=T|_{S^2\times S^3}\), with inverse
\(\tau^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H)\).
The two product inverses use \(u=u_h,v=u_h^{-1}q_H\) and
\(v=u_k^{-1},u=q_Hu_k\) on the two sphere charts of
\cref{iv:cox:eq:hopf-inverses}. Smooth extension at \(y=0\)
and preservation of the product orientation are supplied by
\cref{iv:cox:eq:exterior-map}. The six-sphere exterior and unknot framing are the
\hyperref[iv:k23:part:products]{marked products}
of \cref{night:P3K.23}, transported by these maps. The full period translates of the chosen cell use \eqref{iv:k106:eq:IF3.1}.
The source, quadratic cap and annular maps off this small selected
neighbourhood remain the original maps.

Define the relative generators by a conjugation-equivariant
degree-one \(\zeta :(D^3,S^2)\longmapsto (S^3,1)\), commuting with \(y:
L(y,q_{H})=(y,\zeta (y)q_{H}), R(y,q_{H})=(y,q_{H} \zeta (y))\). Both extend
over \(D^3\times D^4\). Let \(C\) be the disc-supported generator with the
\hyperref[iv:k23:part:central-sign]{oriented plumbing sign}
of \cref{night:P3K.23}, carried by the
\hyperref[iv:k68:part:physical-transfer]{physical inverse-clutch map}
of \cref{night:P3K.68}. The literal identities \(T L T^{-1}=R\) and
\(T R T^{-1}=L^{-1} R^{2} C\) give, in these same relative products,

\begin{equation}\label{iv:k106:eq:IF3.19}
 T(L^mR^n C^a)T^{-1}=L^{-n}R^{m+2n}C^{a+n}.
\end{equation}

The \hyperref[iv:k23:part:conjugation]{relative conjugation calculation}
of \cref{night:P3K.23} carries the identity through extension
by the identity in these marked products. T fixes the oriented disc-supported subgroup. L and R
extend over the seven-disc and therefore have zero absolute
six-sphere return. Thus a is the absolute return of this
single family. Inserting \eqref{iv:k106:eq:IF3.15} sends its free pair to (6,-4)
and changes its central coordinate by exactly -6.

The periodic \(C_2\) flop changes the negative square triangles
\[\{n,n+e_1,n+e_2\},\quad\{n+e_1,n+e_2,n+e_1+e_2\}\] to
\[\{n,n+e_1,n+e_1+e_2\},\quad\{n,n+e_2,n+e_1+e_2\}.\] This is \(JT_0\).
It is also the complete fan \(T_1=T(e_1+e_2,e_2)\): its second
triangle is the first displayed positive triangle after the
literal translate \(n\longmapsto n+e2\). The source period and unit indexing
are those induced by \eqref{iv:k106:eq:IF3.16}, without any additional closing.
The fixed reflection \(J(q_{H})=k \overline{q_{H}}k^{-1}\) restoring the
first-resolution complex convention swaps the two free entries
and preserves the central entry, as in the full \cref{night:P3K.23} chart arrow.

\paragraph{The physical pair and ordered generators.}
\phantomsection\label{iv:k106:part:IF3.6}\label{iv:k106:part:pair-dictionary}

The fixed-\(C_0\) normal product used in \hyperref[iv:k106:part:compactness]{the compact period and parameter construction} is
\(q_{H}^{0}=U(b)(a+j \overline{c})\), whereas the \(C_2\) product above is
\(q_{H}^{2}=U(a)(b+j \overline{c})\). Both come from \eqref{iv:k106:eq:IF3.4}. Their
ordinary-product comparison is the explicit \(D_0\) and \(D_2\) arrow
\eqref{iv:k106:eq:IF3.5}, with the exact inverses and boundary changes in \hyperref[iv:k106:part:IF3.2]{the ordinary-product construction} and \hyperref[iv:k106:part:IF3.4]{its native comparison}.
Their relative cycle and derivative evaluations are carried by
the common action prism \eqref{iv:k106:eq:IF3.11}. In particular \eqref{iv:k106:eq:IF3.12} is the
coordinate map used for the \(C_2\) free pair.

For the fixed-\(C_0\) product, the
\hyperref[iv:k68:part:physical-transfer]{physical Hopf duality and inverse-clutch map}
of \cref{night:P3K.68} evaluates the completed physical pair by

\begin{equation}\label{iv:k106:eq:IF3.20}
 k_M=\mu_{C_0}+\nu_{C_0},\qquad
 \ell_M=4\mu_{C_0},\qquad
 \frac{4k_M-\ell_M}{24}=\frac{\nu_{C_0}}6.
\end{equation}

Here the underlying map is \(q_{H}^{0} \longmapsto  q_{H}^{0}\) \(e^{-i\phi}\), with its
Hermitian dual on the quotient line and its adjoint normal
clutch; it is exactly the product Hopf cap retained in \hyperref[iv:k106:part:compactness]{the compact period and parameter construction} and
\hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction}. In this numerical pair, \hyperref[iv:k106:part:moving-clutch]{the moving-face clutch construction} defines
\(\kappa =-75-c_{2}(E_{collision})+c_{2}(E_{reference})\), its first-number difference. The fixed-star physical pair
from \hyperref[iv:k106:part:compactness]{the compact period and parameter construction} is \((-9-\kappa ,-228-4\kappa )\). \eqref{iv:k106:eq:IF3.20} therefore gives
\((\mu _{C_0},\nu _{C_0})=(-57-\kappa ,48)\) and index 8. With \(\kappa=-56\) from \eqref{iv:k106:eq:IC2.13}, this is
\((-1,48)\). The \(C_2\) cycle/frame map
\eqref{iv:k106:eq:IF3.12} gives the pair
\eqref{iv:k106:eq:IF3.15}; inserting it in the conjugation
\eqref{iv:k106:eq:IF3.19} gives central change \(-6\).
The full \(D_0,D_2\) chart maps and their inverse boundary changes
above carry both evaluations to this same absolute return.

Consequently the first reflected class is

\begin{equation}\label{iv:k106:eq:IF3.21}
                 [\Phi_{T0}]=8,\qquad [\Phi_{JT0}]=2
                    \quad\text{in }\mathbb Z/28.
\end{equation}

The full source reflection in \hyperref[iv:k106:part:SI3.4]{the two ordered branch markings} sends \((Z,V_{pt})\) to
\((Z^{-1},P^{6} V_{pt})\); applying the target h gives
\((Q/Z,V_{pt})\). It retains both Miller \(r_6\) factors and the root \(/F_0\)
maps and has positive local degree one on the s-meridian.
Since \(Z_{T}=Z_{w}\) near \(w=-1\) and \(Z_{T}=Z_{w}^{-1}\) near \(w=+1\), the exact
global ordered w-generator table is therefore

\begin{equation}\label{iv:k106:eq:IF3.22}
\begin{array}{c|cc}
 &T_0\text{ in }Z_w&JT_0\text{ in }Z_w\\\hline
 w=-1&8&2\\
 w=+1&2&8.
\end{array}
\end{equation}

\paragraph{Vertical characters, periods and cap maps.}
\phantomsection\label{iv:k106:part:VI3.1}\label{iv:k106:part:vertical-native}

Use the fixed-scalar periods
\eqref{iv:k106:eq:IF3.1}--\eqref{iv:k106:eq:IF3.2},
\(h=(\kappa qZ,\alpha V)\), \(B=(gZ,\eta qV)\), where
\(\kappa =P^{2}/c_{q}, \alpha =P^{6}, g=P^{-1},
\eta =\lambda _{base} K P^{-3}\) and \(q=q_{old}\). The complete original
point comparison and both source/target \(r_6\) maps are those of
\eqref{iv:k106:eq:SI3.8}, with every displayed factor retained.

For the fan \(T_{j}\) set

\begin{equation}\label{iv:k106:eq:VI3.2}
 Z_j=Z,\quad V_j=Z^{-j}V,\quad q_j=q,\qquad
 h_j=hB^j,\quad B_j=B.
\end{equation}

The inverse character arrow is \(V=Z_{j}^{j} V_{j}\), and the inverse
period arrow is \(h=h_{j} B_{j}^{-j}\). These are monomial maps on
the dense selected torus. Substitution, keeping every q factor,
gives

\begin{equation}\label{iv:k106:eq:VI3.3}
 h_j:(Z_j,V_j)\mapsto(\kappa_jq Z_j,\alpha_j V_j),\qquad
 B_j:(Z_j,V_j)\mapsto(g Z_j,\eta_jq V_j),
\end{equation}
\begin{equation}\label{iv:k106:eq:VI3.4}
 \kappa_j=\kappa g^j,\qquad
 \alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},\qquad
 \eta_j=\eta g^{-j}.
\end{equation}

For example the original \(hB^{j}\) line factor is \(\alpha (\eta  q)^{j}\),
whereas its source factor is \(\kappa  q g^{j}\). Applying \(Z^{-j}\) to
the latter cancels the \(q^{j}\) exactly and produces the displayed
\(\alpha _{j}\). All powers of the nonzero functions \(P,c_{q},K\) and
\(\lambda _{base}\) remain in these equations. Their winding matrix is

\begin{equation}\label{iv:k106:eq:VI3.5}
 \mathsf B_j=\begin{pmatrix}2-j&-1\\(j-2)(j-3)&j-3\end{pmatrix},
 \qquad\operatorname{tr}\mathsf B_j=-1.
\end{equation}

Each fan has the same original torus on q nonzero, with that
inverse character map. The finite period-cell supports and face
arrows are the literal unimodular change of the original period
cover. The determinant of the real period matrix is
unchanged by the two inverse integral basis changes. Thus the
fixed-scalar contraction and compact collar used in \hyperref[iv:k106:part:native-source]{the native-product construction} apply.
For each fixed finite word of adjacent flips, compactness gives
one smaller selected tube for its finitely many charts.

Outside that selected tube the family is the identical original
source/point-line/root family. In particular \(q_{\infty }\), the
quadratic \(A_2\)/root charts, \(h=1-t_{coll}(s)z^{2}\), the \((-1)^{d}\) finite
character and every \(\Pi ,\Lambda ,J_{\alpha }\) in the sector maps remain
the \hyperref[iv:k106:part:source]{source and root-reference construction} data. The source loop has the identity original endpoint,
as proved in \hyperref[iv:k106:part:IF3.1]{the fixed-scalar source construction}. \eqref{iv:k106:eq:VI3.2} is single-valued on this parameter
circle and preserves q, so it inserts no endpoint reindex or
scalar loop into this closing.

\paragraph{Single native products and their doubles.}
\phantomsection\label{iv:k106:part:VI3.2}

The two vertex triples still have product q. Their full six-chart
rows are \eqref{iv:k106:eq:IF3.4} with \((\kappa ,\alpha ,g,\eta )\) replaced by
\((\kappa _{j},\alpha _{j},g,\eta _{j})\). The native \(C_2\) chart is \((a,b,c)\),
with other chart \((u,v,w)=(a^{-1},ab,ac)\). The native \(C_1\) chart is

\begin{equation}\label{iv:k106:eq:VI3.6}
 (z,n_0,n_1)=(c,a,b),\qquad
 (z',n'_0,n'_1)=(\eta_jv,g w,(g\eta_j)^{-1}u).
\end{equation}

Direct substitution gives \(z'=z^{-1}\) and \(n'_{i}=z n_{i}\). These are
complete coordinate arrows, including all q-dependent units.
For example the \(C_1\) inverse is recovered by these two standard
charts with their unchanged q; its product q is exactly \(zn_0n_1\).
Both native products are periodic on the single source circle.
Choose their doubles as their literal pullbacks under the
degree-two parameter cover. Their original identity source/cap
closing and all sector cochains pull back at the same time.

On the double use the second vertex \((u,\eta _{j} v,\kappa _{j} w)\),
whose height is \(q \eta _{j} \kappa _{j}\). Its inverse first
recovers q by the holomorphic inverse of that displayed
height function, then divides the two complete units there.
The ordered normal matrices are

\begin{equation}\label{iv:k106:eq:VI3.7}
 D_{0,j}=\operatorname{diag}(\eta_j/\alpha_j,\kappa_j\alpha_j),
 \quad D_{1,j}=\operatorname{diag}(\kappa_j/g,g\eta_j),
 \quad D_{2,j}=\operatorname{diag}(\eta_j,\kappa_j).
\end{equation}

Their common determinant winding is -2, so \(t=-1\). Their first
entry windings are

\begin{equation}\label{iv:k106:eq:VI3.8}
 l_0=-2(j-3)^2,\qquad l_1=6-2j,\qquad l_2=2j-6.
\end{equation}

Use exactly \eqref{iv:k106:eq:IF3.6}\textquotesingle s based \(H_{d}\) and the full based periodic
logarithms of \(D_{i}(q,s_{*})^{-1}D_{i}(q,s)\) after extracting these
angular powers. The tube map is the quaternion block
\(H_t\sigma H_{l_i-t}\), composed with those full diagonal unit
exponentials. Its full interior inverse is \hyperref[iv:k106:part:IF3.2]{the explicit ordinary-product}
fixed-point iteration \(A^{-1} n'-A^{-1}G(n)\), with \(G=O(|n|^{3})\).
The recovered old height is \(zn_0n_1\) at that inverse point.
This retains the q dependence through quaternion mixing.
At the endpoint collars it is the exact vertex height inverse
above. The normal-rescaling flow restores all higher germs,
with the protected vertex collars fixed. Consequently this
is the complete ordinary double product used for the two
native products in \eqref{iv:k106:eq:VI3.6}, with no omitted source, line or
parameter-normal derivative.

\paragraph{The two native integral pairs.}
\phantomsection\label{iv:k106:part:VI3.3}

The physical weights in \eqref{iv:k106:eq:VI3.2} remain those of the original
circle because Z is invariant and \(V_{j}\) has weight one. Thus
the curve tangent weights and ordered normal differences are
\(w=(0,1,-1), d=(-2,-1,-1)\). The complete action and stable
derivative traces, including the paired Spin endpoints,
generic vertex paths and their parameter-disc caps, are the
\eqref{iv:k106:eq:IF3.7}--\eqref{iv:k106:eq:IF3.11} maps. Substitution of \eqref{iv:k106:eq:VI3.8} gives

\begin{equation}\label{iv:k106:eq:VI3.9}
 I=(4j^2-24j+34,\ 2j-8,\ 6-2j),
 \qquad W=(-4j^2+24j-34,\ 6-2j,\ 2j-4).
\end{equation}

The exact action and chain-rule prisms retain
\(V(w_ie_i-w_0e_0)=I_ie_i-I_0e_0\) and
\(w_i\delta_i-w_0\delta_0=W_i-W_0\). Hence

\begin{equation}\label{iv:k106:eq:VI3.10}
\begin{array}{c|cc}
 &V_{ii}&\delta_i\\\hline
 C_1&2j-8&4j^2-26j+40\\
 C_2&2j-6&-4j^2+22j-30.
\end{array}
\end{equation}

The ambient-to-native-star frame is the same derivative of
\(c=u^{-1}q_{H}\) carried by the full products. Its triangular shear
homotopy has normal-meridian third class +1, with the
relative-disc orientation \(D_{i}=-[D^{3}_{y}]\). Thus its exact coordinate
map is \(2n_i=\delta_i-V_{ii}\) and \(m_i=-V_{ii}-n_i\). The ordinary double
pairs are therefore

\begin{equation}\label{iv:k106:eq:VI3.11}
\begin{array}{c|cc}
 &m_i^{\rm ord}&n_i^{\rm ord}\\\hline
 C_1&-2(j-2)(j-4)&2(j-3)(j-4)\\
 C_2&2(j^2-6j+9)&-2(j-2)(j-3).
\end{array}
\end{equation}

In either of the native charts, the native-to-ordinary
normal boundary is \[ (UH_tU^{-1})q_HH_{l_i-t},\] with its retained
unit and nonlinear maps. The left factor has degree \(2t=-2\)
and the right factor degree zero. The inverse cylinder extension
therefore has endpoint degree (2,0), with no disc-supported
factor, exactly as in \hyperref[iv:k106:part:IF3.4]{the native-product comparison}. Subtracting this ordinary
endpoint gives the doubled native pairs

\begin{equation}\label{iv:k106:eq:VI3.12}
\begin{array}{c|cc}
 C_1&-2(j-3)^2&2(j-3)(j-4)\\
 C_2&2(j-2)(j-4)&-2(j-2)(j-3).
\end{array}
\end{equation}

The doubles were specified as literal pullbacks of the single
native products. A compatible global connection pulls back
with these products and original cap arrows, so its relative
endpoint is \(f_{i}^{2}\). The ordinary connection, changed
back by the displayed boundary cylinder map, has that same
native boundary connection. Their affine interpolation gives
a relative endpoint isotopy. The homomorphism to the free
\(Z^{2}\) coordinates sends \(f_{i}^{2}\) to twice those of \(f_{i}\). It follows
in these torsion-free coordinates that the single native pairs
are exactly

\begin{equation}\label{iv:k106:eq:VI3.13}
\begin{array}{c|cc}
 C_1&-(j-3)^2&(j-3)(j-4)\\
 C_2&(j-2)(j-4)&-(j-2)(j-3).
\end{array}
\end{equation}

No class in the central group has been divided.

\paragraph{Signed Cox and fan maps.}
\phantomsection\label{iv:k106:part:VI3.4}

On either native star use the Cox lift
\((a_0,a_1,c_0,c_{1})\longmapsto (a_0,(AD)^{-1}a_1,A c_0,D c_{1})\), with
\(q=a_0a_1c_0c_1\) unchanged. More explicitly, an original
vertex arrow \(((AD)^{-1}a,Ab,Dc)\) has native \(C_2\) factors
\((A,D)\). In the \(C_1\) order \((c,a,b)\) its normal factors
are \(((AD)^{-1},A)\), so its full Cox lift is
\((a_0,D a_1,(AD)^{-1}c_0,A c_{1})\). In the fixed-\(C_0\) order
\((b,a,c)\) the normal factors are \(((AD)^{-1},D)\).
These are literal coordinate permutations of the full
\eqref{iv:k106:eq:VI3.6} and \eqref{iv:k106:eq:VI3.2} arrows. All coefficient inverses are evaluated at
the same q. The common positive radial normalization uses
the metric transported by this full map. The unrestricted
four-weight identity \eqref{iv:k106:eq:IF3.17} then gives the common
link \(\tau\) and exterior T of \eqref{iv:k106:eq:IF3.18}, retaining every bounded
unit, angular power, paired endpoint and higher normal germ.
Their complete original source/cap arrows agree off the
selected neighbourhood in \hyperref[iv:k106:part:VI3.1]{the vertical source construction}.

The forward \(C_2\) flip sends \(T_{j}\) to \(T_{j+1}\). In the new native
dense coordinates its complete reset is

\begin{equation}\label{iv:k106:eq:VI3.14}
 Z_{j+1}=Z_j,\quad V_{j+1}=Z_j^{-1}V_j,\quad
 h_{j+1}=h_jB_j,\quad B_{j+1}=B_j,
\end{equation}
\begin{equation}\label{iv:k106:eq:VI3.15}
 \kappa_{j+1}=\kappa_jg,\quad
 \alpha_{j+1}=\alpha_j\eta_j\kappa_j^{-1}g^{-1},\quad
 \eta_{j+1}=\eta_jg^{-1}.
\end{equation}

The reverse \(C_1\) flip sends \(T_{j}\) to \(T_{j-1}\), with
\(V_{j-1}=Z_{j} V_{j}, h_{j-1}=h_{j}B_{j}^{-1},
\kappa _{j-1}=\kappa _{j} g^{-1},
\alpha _{j-1}=\alpha _{j} \eta _{j}^{-1} \kappa _{j} g^{-1},
\eta _{j-1}=\eta _{j} g\). These are identities of the full functions.
They follow also by applying the inverse period/character
arrows in \eqref{iv:k106:eq:VI3.2} and retain their complete unit powers.

For the fan labels, write \(u=e_1+je_2,\ v=e_2\). \(C_2\) replaces the
diagonal between \(n+u\) and \(n+v\) by that between n and \(n+u+v\).
The resulting triangles are exactly \(T(u+v,v)\): one matches
directly and the other after the translate \(n\longmapsto n+v\).
For \(C_1\) the same two-triangle computation in the adjacent
cell gives \(T(u-v,v)\). These explicit period translations
are precisely \eqref{iv:k106:eq:VI3.14} and its inverse. This proves both
fan directions in the original lattice, for every signed j.

In the \cref{night:P3K.23} relative products the full T map sends
\((m,n,a)\) to \((-n,m+2n,a+n)\). The fixed anti-quaternion map
restoring the first complex-normal convention swaps the
first two entries and preserves the central coordinate.
Thus its reset is \((m+2n,-n,a+n)\). Substitution into \eqref{iv:k106:eq:VI3.13}
gives exactly the \(C_1\) pair at \(j+1\) after a \(C_2\) flip, and the
\(C_2\) pair at \(j-1\) after a \(C_1\) flip. This equality checks the
full pair carried by both opposite chart arrows,
before their central coordinates are evaluated.

\paragraph{The two integral recurrences.}
\phantomsection\label{iv:k106:part:VI3.5}

The \(L,R\) generators extend over the seven-disc and have zero
absolute return. The central coordinate in the native star
is consequently the same absolute source return \(S_{j}\).
The preceding full conjugation and \eqref{iv:k106:eq:VI3.13} give

\begin{equation}\label{iv:k106:eq:VI3.16}
 S_{j+1}-S_j=-(j-2)(j-3),\qquad
 S_{j-1}-S_j=(j-3)(j-4).
\end{equation}

The second identity is the reverse-family arrow,
with its source, line and cap maps as displayed above. Starting
from \(S_0=8\), these recurrences give
\begin{equation}\label{iv:k106:eq:VI3.1}
 S_j=8-2\binom j3+4\binom j2-6j
     =8-\frac{j(j^2-9j+26)}3\quad\text{in }\mathbb Z/28.
\end{equation}
The binomial polynomials are integral for every signed integer
\(j\). Their finite differences are the two displayed consecutive-integer
products, and their value at zero is eight. Each finite
word uses the full source, line, cap and Cox maps above.

The full branch reflection is \((Z,V_{pt})\longmapsto (Z^{-1},P^{6}V_{pt})\),
followed by the target h, giving \((Q/Z,V_{pt})\).
Its height-one ray map sends \(T_{j}\) to \(T_{1-j}\). It retains
the \(r_6\) and finite-root/reference arrows in \hyperref[iv:k106:part:SI3.4]{the branch comparison} and \hyperref[iv:k106:part:SI3.5]{the root reference}.
Therefore the classes in the global ordered \(Z_{w}\) marking
are \(S_{j}\) near \(w=-1\) and \(S_{1-j}\) near \(w=+1\), each for the
positive local w-circle of original s-degree one.

\paragraph{The first fixed-edge flop.}
\phantomsection\label{iv:k106:part:VI3.6}

The fixed \(C_0\) native charts are \((b,a,c)\) and
\((\kappa _{j} w,\alpha _{j} v,(\kappa _{j} \alpha _{j})^{-1}u)\). They satisfy
the standard O(-1) plus O(-1) transition exactly and have
normal physical weights (-1,+1). Their product quaternion
is \(U(b)(a+\mathbf j\overline c)\). The complete unit maps and
identity parameter/cap closing are those of \hyperref[iv:k106:part:VI3.1]{the vertical source} and \hyperref[iv:k106:part:VI3.2]{its native products}. The
Hermitian-ball extension and the physical Hopf duality of
\cref{night:P3K.68} thus apply to this very native product.

Let \((k_{j},\ell _{j})\) denote its completed physical Jin
pair, and \(I_{j}=(4k_{j}-\ell _{j})/24\) its integer index. The
displayed \cref{night:P3K.68} line and inverse-clutch map gives
\(\mu _{j}=\ell _{j}/4, \nu _{j}=k_{j}-\ell _{j}/4=6I_{j}\). Its central
return is \(I_{j}\) modulo \(28\), which \eqref{iv:k106:eq:VI3.16} has computed as \(S_{j}\).
Apply the same unrestricted \(Cox/T\) arrow to this fixed
native star. Its central change is \(\nu _{j}\), hence the first fixed-edge flop from \(T_{j}\) has class

\begin{equation}\label{iv:k106:eq:VI3.17}
                         7S_j\quad\text{in }\mathbb Z/28.
\end{equation}

This is the fixed-\(C_0\) physical map
\eqref{iv:k106:eq:IF3.20}. At \(j=0\) it gives
\(\mu_0=-57-\kappa=-1\), \(\nu_0=48\), using
\eqref{iv:k106:eq:IC2.13}. The complete vertical characteristic
comparison below supplies the free seed on every signed fan.

\par

The following source, line, tangent, relative-pairing and cap
comparison uses the corresponding full constructions in
\cref{night:P3K.89}, with the coefficient functions in
\eqref{iv:k106:eq:IF3.2}. Its relative pairing is the
\hyperref[iv:k76:part:local-pairing]{local pairing}
of \cref{night:P3K.76}, applied through the explicit maps below.
The parameter is the positive original \(s\)-circle, and the scalar
root, finite character and annular reference remain fixed.

\paragraph{The vertical source map and deck squares.}
\phantomsection\label{iv:k106:part:IVP.1}\label{iv:k106:part:vertical-source}

On the protected selected q-disc let

\[
\begin{gathered}
Q(q,s)=q\kappa(q,s),\quad \kappa=P^2/c_q,\\ \alpha=P^6,\quad g=P^{-1},\quad \eta=\lambda_{\rm base}KP^{-3}.
\end{gathered}
\]

The full functions \(P,c_{q},K\) are those of \eqref{iv:k106:eq:IF3.1}--\eqref{iv:k106:eq:IF3.2}. They are nonzero
on this disc over the compact s-annulus. Their parameter windings
are \((2,6,-1,-3)\) in the order \((\kappa,\alpha,g,\eta)\). For each fixed j
shrink the q-disc uniformly over that annulus. The equation

\[
\begin{gathered}
Q(q',s)=Q(q,s)g(q,s)^j
\end{gathered}
\]

then has a unique holomorphic solution \(q'=a_j(q,s)q\), with
\(a_j(0,s)=g(0,s)^j\), and a holomorphic inverse on the chosen image
collar. This follows by applying the holomorphic inverse function
theorem to Q at \(q=0\), whose derivative is the nonzero \(\kappa(0,s)\).
Compactness gives one radius for that fixed j. Uniqueness makes
this map single-valued on the s-circle. We use its image
boundary; no replacement radial cut is inserted.

Set \(c(q,s)=g(q',s)/g(q,s)\). It is one at \(q=0\). Its unique holomorphic
logarithm zero there is single-valued in s. The marked source
coordinate map on the suspension cover is

\[
\begin{gathered}
(q,Z,\gamma_j)\longmapsto(q',c(q,s)^{\gamma_j}Z,\gamma_j).
\end{gathered}
\]

The source \(h_j\) period on the first side is \(Qg^j\), exactly \(Q(q',s)\).
For the B square, the identity

\[
\begin{gathered}
c^{\gamma_j+1}g(q,s)=g(q',s)c^{\gamma_j}
\end{gathered}
\]

holds as a full holomorphic coefficient identity. Thus this is a
smooth source map between the suspended quotients, with
holomorphic maps on each source fibre. Its inverse uses the stated
inverse q-map and reciprocal c factor. Near the node its two branch
multipliers are reciprocal units. They extend over \(xy=Q\), preserving
the two branches and the node. The factor \(c-1\) vanishes with q.

The character and period maps are

\[
\begin{gathered}
Z_j=Z,\quad V_j=Z^{-j}V,\quad h_j=hB^j,\quad B_j=B,\\ \kappa_j=\kappa g^j,\\ \alpha_j=\alpha\eta^j\kappa^{-j}g^{-j^2},\qquad \eta_j=\eta g^{-j}.
\end{gathered}
\]

Their inverses are \(V=Z_j^jV_j\) and \(h=h_jB_j^{-j}\). Substitution
cancels the \(q^j\) from \(hB^j\) against that from \(Z^{-j}\), as in \eqref{iv:k106:eq:VI3.2}--\eqref{iv:k106:eq:VI3.4}.
The map carries the full source, point-\(\theta\) line and both source
and target \(r_6\) factors. The scalar root and every outside cap chart
are the fixed ones of \hyperref[iv:k106:part:IF3.1]{the source construction}.

\paragraph{The fixed graph and normal map.}
\phantomsection\label{iv:k106:part:IVP.2}

Use the real coefficient \(\gamma_j\) of B. The \cref{night:P3F.9} increasing outward
moment direction is \(-\)\(\gamma_j\). If \(L_Q,L_\alpha,L_g,L_\eta\) are the
logarithms of the positive norms of \(Q_j,\alpha_j,g,q\eta_j\), then
on the regular torus

\[
\begin{gathered}
\gamma_j=\frac{L_Q\log|V_j|-L_\alpha\log|Z_j|}{L_QL_\eta-L_\alpha L_g}.
\end{gathered}
\]

The denominator has leading term \((\log|q|)^2\); the bounded full units
give a common nonzero denominator on the chosen small disc.
The literal \(h_j\) adds \((L_Q,L_\alpha)\) and has \(\gamma_j\) lift 0. The
literal B adds \((L_g,L_\eta)\) and has lift 1. These statements retain
the full units. In particular the \(h_j^{-1}\) identifying the second
fixed-C0 chart has lift 0.

In the two conifold charts of \cref{night:P3F.9}, put
\(\iota=|z|^2>0\). The moment coordinates satisfy
\begin{equation}\label{iv:k106:eq:IVP.moment}
 2b=\iota-|y|^2/\iota,\qquad
 2b'=|x|^2\iota-1/\iota,\qquad
 \frac{db'}{db}
  =\frac{|x|^2+\iota^{-2}}{1+|y|^2\iota^{-2}}>0.
\end{equation}
The exceptional interval has representatives
\(z=\sqrt\iota\), \(u=v=0\), \(w=1/\sqrt\iota\).
On it \(x=y=0\), hence \(b=\iota/2\) and
\(b'=-1/(2\iota)\). For \(0<\epsilon<1/4\), set
\begin{equation}\label{iv:k106:eq:IVP.height}
 \gamma_j=\frac12-\epsilon\frac{\iota-1}{\iota+1},\qquad
 \frac{d\gamma_j}{db}=-\frac{4\epsilon}{(\iota+1)^2},\qquad
 \frac{d\gamma_j}{db'}=-\frac{4\epsilon\iota^2}{(\iota+1)^2}.
\end{equation}
The values at \(\iota=0,\infty\) are
\(1/2+\epsilon\), \(1/2-\epsilon\). The two respective endpoint
moment derivatives are both \(-4\epsilon\), by the displayed
limits. The inverse radius coordinates are \(\iota=2b\) on
the first branch and \(\iota=-1/(2b')\) on the second. The two source-branch endpoints are
therefore distinct in the same short real arc. Extend this height
properly on both half-lines, repeat by \(\gamma_j\longmapsto\gamma_j+1\) under B,
and interpolate with the displayed exterior coefficient by the
relative positive-vector-field construction. The full positive
unit norms remain in the coordinate map.

The source map in \hyperref[iv:k106:part:IVP.1]{the vertical source comparison} preserves the normalization and its two
marked points. Transport its fixed graph and interpolate its height
with the reference height in this same arc. Their endpoint order
stays strict. Away from the pair of node preimages the normalization
is injective, so this interpolation remains an embedded sphere.
Extend its velocity to a tube and then by a cutoff to the quotient.
The construction is periodic in s because \(q',c\) and the positive
norms are periodic. It supplies the graph isotopy relative
to the exterior. It requires no logarithm of g around that circle.

In the fixed-star coordinates \(q=ZAB\), the source-normal arrow is

\[
\begin{gathered}
(Z,A,B)\longmapsto(Z,a_j(q,s)A,B).
\end{gathered}
\]

It intertwines the second native chart \(A_1=ZA,B_1=ZB\) exactly.
Its inverse first recovers q by the inverse q-map. The \(c^{\gamma_j}\)
source correction is \(1+O(q)\), so its base derivative has no extra
normal linear term. The character shear has the typed Cartier
map from the new spinor line to the old one, multiplication by \(Z^j\).
With \(x/y=Z\), its local generators
\(x^{-j-1}y^j,\ x^{-j}y^{j+1}\) go to \(1/x,y\); their determinant
frames match. Consequently its Hom line and adjoint normal bundle
are carried by that exact map. The residual normal factor is
precisely \(g(0,s)^j\), whose winding is \(-\) j. The graph-normal derivative
is the positive triangular derivative of the constructed isotopy.
Its base sphere map extends over \(D^3\) by the same boundary velocity
and a collar cutoff. We retain the adjoint normal arrow on the Hopf
sphere and the whole physical principal-circle lift.

\paragraph{The line morphism and outer gauge.}
\phantomsection\label{iv:k106:part:IVP.3}\label{iv:k106:part:vertical-line}

Write \((u,v,d,\gamma)\) for the real coefficients of the source vanishing
period, h, physical \(\delta\) and B. The character map gives exactly

\[
\begin{gathered}
u_j=u,\quad v_j=v,\quad \gamma_j=\gamma-jv,\quad d_j=d-ju.
\end{gathered}
\]

A positive q turn has old deck \((u,d)\longmapsto(u-v,d-\gamma)\).
A positive s turn has old deck

\[
\begin{gathered}
u\longmapsto u-2v+\gamma,\qquad d\longmapsto d-6v+3\gamma.
\end{gathered}
\]

Conjugating by the displayed character map gives the full new decks

\[
\begin{gathered}
q:\ u\longmapsto u-v,\quad d_j\longmapsto d_j-\gamma_j,\\ s:\ u\longmapsto u+(j-2)v+\gamma_j,\\ d_j\longmapsto d_j-(j-2)(j-3)v-(j-3)\gamma_j.
\end{gathered}
\]

This verifies the \(\theta\) seam even though g winds \(-1\). Let \(\alpha_q\)
and \(\theta\) have period 1. The integral parts of the coefficient
connections for \(U=M^*\) are

\[
\begin{gathered}
A_0=\mathrm d d+(\alpha_q-3\theta)\,\mathrm d\gamma+6\theta\,\mathrm dv,\\ A_j=\mathrm d d_j+(\alpha_q+(j-3)\theta)\,\mathrm d\gamma_j+(j-2)(j-3)\theta\,\mathrm dv.
\end{gathered}
\]

The full zero-winding unit terms are the derivatives of the period logarithms after their displayed angular factors are removed.
They are retained in these coefficient frames. The difference in
original coefficients is

\[
\begin{gathered}
A_j-A_0=-j[\mathrm du+(\alpha_q+2\theta)\,\mathrm dv-\theta\,\mathrm d\gamma]\\ {}+\text{the full unit correction}.
\end{gathered}
\]

The target q\textquotesingle{} angle is \(\alpha_q-j\theta\) plus its full unit term.
The pulled-back reference connection in the new coefficients is

\[
\begin{gathered}
A_{(0,q')}=\mathrm d d_j+(\alpha_q-(j+3)\theta)\,\mathrm d\gamma_j+6\theta\,\mathrm dv.
\end{gathered}
\]

Subtracting gives the exact residual integral expression

\[
\begin{gathered}
(j^2-5j)\theta\,\mathrm dv+2j\theta\,\mathrm d\gamma_j.
\end{gathered}
\]

Make the graph maps b,\(\gamma\), whose outer values are v,\(\gamma_j\),
constant on a tube \(U_2\) around the fixed sphere, using their real
lifts there. Choose nested tubes \(U_0\) inside \(U_1\) inside \(U_2\), with all
surgeries and connection changes inside \(U_1\). They extend constantly
over the same cap. The \(\theta\)-cut coefficient arrows
\(w\longmapsto e^{2\pi ib}w\) and \(w\longmapsto e^{2\pi i\gamma}w\) define lines
\(T_b,T_\gamma\) with curvatures \(\Xi=\mathrm d\theta\wedge\mathrm db\) and \(\Psi=\mathrm d\theta\wedge\mathrm d\gamma\).
Their squares and their product vanish. The displayed coefficient
arrows, meridian-one value and regular \(b\times\gamma\) value give

\[
\begin{gathered}
U_j\simeq U_{(0,q')}\otimes T_b^{j^2-5j}\otimes T_\gamma^{2j}.
\end{gathered}
\]

This is a relative line morphism with the prescribed outer arrow.
Here are its boundary normalization and extension. The q-monodromy
kills u primitively; \(\theta\),b,\(\gamma\) extend over the piece. The sole
remaining boundary degree is the q angle. At one \(\theta\) choose a
free section disc \(|Z_*|=1,v=\gamma_j=0\), away from the marked
sections and fixed graph. The prescribed \(Z_*^{-j}\) coefficient arrow,
both tensor frames and the q\textquotesingle{} source map extend over this disc, so
that degree is 0. For the residual line choose vector frames with
transitions \(\exp(2\pi i r_{il})\). Remove their zero integral two-cocycle
and use a partition of unity to write \(r_{il}=a_l-a_i\). The frames
\(\exp(-2\pi ia_i)e_i\) trivialize the ratio. Remove the extending
\(\theta\),b,\(\gamma\) characters and extend its remaining real boundary
logarithm by a collar cutoff. This gives exactly the stated outer
arrow, including its unit factors. Its inner cap arrow is the one
computed in \hyperref[iv:k106:part:IVP.6]{the Hopf-cap calculation}.

\paragraph{The tangent collar and source phase.}
\phantomsection\label{iv:k106:part:IVP.4}\label{iv:k106:part:vertical-tangent}

Let \(\tau=\log Q/(2\pi i)\), \(\digamma=\log g/(2\pi i)\), \(\Delta\digamma=\log c/(2\pi i)\).
The first two are cut logarithms; the last is the unique periodic
one zero at \(q=0\). Thus \(g=\exp(2\pi i\digamma)\)
and \(c=\exp(2\pi i\Delta\digamma)\). The chosen base
values determine these logarithms; on each cut their inverse is
the indicated branch of \(\log/(2\pi i)\). In the covariant real source coframe

\[
\begin{gathered}
\omega=\mathrm du+\operatorname{Re}(\tau)\,\mathrm dv+\operatorname{Re}(\digamma)\,\mathrm d\gamma
\end{gathered}
\]

(the base derivatives of \(\tau\),\(\digamma\) are retained in the complementary
base block), the full comparison is

\[
\begin{gathered}
\omega'=\omega+\operatorname{Re}(\Delta\digamma)(\mathrm d\gamma-j\,\mathrm dv),\\ \mathrm dv'=\mathrm dv,\quad \mathrm d\gamma'=\mathrm d\gamma-j\,\mathrm dv.
\end{gathered}
\]

Its base map is \(r'=r+\log|a_j|\),
\(\alpha_q'=\alpha_q+\arg(a_j)/(2\pi),\theta'=\theta\). Its derivatives are
single-valued and retain winding \(-\) j. The source block, in order
\((\omega,v,\gamma)\), is

\[
\begin{gathered}
\begin{pmatrix}1&-j\operatorname{Re}(\Delta\digamma)&\operatorname{Re}(\Delta\digamma)\\0&1&0\\0&-j&1\end{pmatrix}.
\end{gathered}
\]

Its inverse is
\[
 \begin{pmatrix}1&0&-\operatorname{Re}(\Delta\digamma)\\
 0&1&0\\0&j&1\end{pmatrix}.
\]
The inverse first recovers the base point by the source-disc inverse,
then evaluates this matrix there. In order \((\omega,\gamma,v)\)
the forward source block is upper triangular with diagonal one.
The full matrix is block triangular; all base-to-source derivatives
lie in its off-diagonal block. Use the connection along the collar with strictly upper triangular source connection matrix.
Its curvature is strictly upper triangular and has trace of its
square 0. The base interpolation depends on the two boundary angles
and one collar coordinate, so its curvature square also vanishes.
The trace for the full block triangular matrix is the sum of these
two diagonal-block traces. Thus the whole tangent comparison has
zero Pontryagin transgression. This argument retains the g phase
in the invariant coframe and uses a periodic logarithm only for c.
The line phases remain in \hyperref[iv:k106:part:IVP.3]{the full coefficient comparison}.

\paragraph{The four relative pairings.}
\phantomsection\label{iv:k106:part:IVP.5}

Use the carried dual-line curvature F and orientation
\(\Omega_+=\mathrm dr\wedge\mathrm d\alpha_q\wedge\mathrm du\wedge\mathrm dv\wedge\mathrm d\gamma\wedge\mathrm d\theta\). The relative boundary
connections are those just specified. Their pairings are

\[
\begin{gathered}
\int F^2\Xi=1,\quad \int F^2\Psi=0,\\ \int p_1\Xi=0,\quad \int p_1\Psi=2.
\end{gathered}
\]

For the first, freeze \(\theta\). Each full unit has a holomorphic
logarithm on the q-disc. The \hyperref[iv:k76:part:local-pairing]{logarithmic comparison path}
between these units, its node horizontal field, prescribed real-period
boundary field, \cref{night:P3F.9} height flow, Cartier/Hopf normal map and invariant
line lift give the relative calibration with the same closing
exponent and boundary coefficient frame. The \hyperref[iv:k62:part:c2-bordism]{common-link comparison}
in \cref{night:P3K.62} has both outer normal arrows and its common
inner physical gauge extending. Its separate characteristic terms
vanish, and its complete collar is \(3\int F^2\Xi-3\). Hence this
integral is 1. The carried connection makes the slice value constant
in \(\theta\). This construction takes logarithms on each frozen source
disc; it retains the \(\theta\) decks of \hyperref[iv:k106:part:IVP.3]{the coefficient comparison}.

For the second, choose the \(\gamma\) level outside the fixed graph\textquotesingle s
short arc. Its neighbourhood is the selected \(I_1\) source E,
disjoint from the surgery and cap. Retain the full coefficient
phase on this source level,

\[
\begin{gathered}
\phi_\alpha(q',s)=6\theta+(2\pi)^{-1}\operatorname{Im}\operatorname{Log}[\alpha(q',s)\exp(-12\pi i\theta)].
\end{gathered}
\]

Its logarithm is the winding-zero coefficient logarithm.
At frozen \(\theta\) the boundary connection is \(dd+\phi _{\alpha } dv\).
The q-deck\textquotesingle s d change is \(-\)\(\gamma\), hence its q holonomy on \(\gamma=0\)
is 0. The line has degree 0 on E\textquotesingle s normalization sphere. E retracts
to that sphere with its node graph. The graph b extends over the
vanishing handle by its constant attaching-circle lift. Extend
the connection as \(\mathrm d d+\phi_\alpha\,\mathrm db\) on this source level;
its curvature is the decomposable form \(d \phi _{\alpha }\)\(\wedge\) db, whose square
vanishes. This retains the entire q\textquotesingle-dependent unit and its graph holonomy. The free disc \(Z_*=-1,\ \gamma=0\) carries the full
Cartier arrow and q\textquotesingle{} map, proving that the comparison boundary
has zero q degree. The Cech and real boundary logarithm construction
of \hyperref[iv:k106:part:IVP.3]{the line comparison} gives the relative line isomorphism with exactly that
boundary connection. All terms with \(\mathrm d\theta\) vanish when wedged
with \(\Psi\), giving the asserted 0.

For \(p_1\Xi\) take a regular graph level outside \(U_2\). It is relatively
cobordant to the original three-dimensional source level times
\(\gamma\), with its source-pulled tangent connection. The four-form
integrates to 0 there. The \hyperref[iv:k106:part:IVP.4]{full tangent collar} gives zero tangent transgression on the
comparison collar. The nested tubes ensure that this cobordism
stays away from the surgery.

For \(p_1\Psi\) retain the node \(xy=q\) and \(\Omega=\mathrm dx\wedge\mathrm dy\). Put
\(V=(x,-y),\ H=(\bar y,\bar x)/R^2\), \(R^2=|x|^2+|y|^2\).
Then \(\mathrm dq(H)=\Omega(V,H)=1\). The Tate horizontals are

\[
\begin{gathered}
H_x=H-\frac{\bar y}{xR^2}V=(0,1/x),\\ H_y=H+\frac{\bar x}{yR^2}V=(1/y,0).
\end{gathered}
\]

Scaling those coefficients gives determinant-one shear homotopies.
The normalized frame \((V/R,RH)\) is
\(R^{-1}\begin{pmatrix}x&\bar y\\-y&\bar x\end{pmatrix}\), of degree 1 on the node sphere.
Thus its relative \(c_2\) is 1. The q-polar frame \((V,qH)\) has determinant \(q\);
its relative \(c_1\) is the fibre, whose square is 0 by two disjoint
parallel fibres. Its relative \(p_1\) is \(-2\). The marked real period frame
differs by the stated shears, a positive lattice matrix and a polar
rotation factoring through the angle circle. Their third
transgressions vanish by those explicit homotopies and factorization.
Finally \(\Psi=\mathrm d\theta\wedge\mathrm d\gamma\) reverses the last two factors of \(\Omega_+\),
so the required pairing is \(+2\).

\paragraph{The Hopf cap and exterior Euler collar.}
\phantomsection\label{iv:k106:part:IVP.6}\label{iv:k106:part:vertical-cap}

On the fixed tube use

\[
\begin{gathered}
u=\frac{1+\mathbf jZ}{\sqrt{1+|Z|^2}},\quad h=ui u^{-1},\\ Q_N=A+\mathbf j\bar B,\quad q_H=uQ_N.
\end{gathered}
\]

Carry the full initial factor \(g(0,s_{*})^{j}\) into both reference
normal products, and remove the positive modulus by the same
positive Cox path. In these carried frames the remaining phase
is that of \(g(0,s)^j\)\(/g(0,s_{*})^{j}\). On a cut interval write it as
\(\exp(i\alpha)\), with \(\alpha\)\((0)=0\) and increment \(-2\pi j\). The original
constant phase \(\alpha_0\) is retained by its explicit cap extension
\(v\longmapsto\exp(v\alpha_0/2)\exp(-i\alpha_0/2)\) for v in the pure-imaginary
three-ball \(D_h^3\); its boundary is the corresponding constant-phase
clutch. Thus the based phase comparison carries both original
endpoint frames. Let \(H=\exp(i\alpha/2)\). The normal map is

\[
\begin{gathered}
Q_N'=HQ_NH,\qquad Q_N=H^{-1}Q_N'H^{-1},\\
q_H'=\exp(h\alpha/2)q_H\exp(i\alpha/2),\qquad
q_H=\exp(-h\alpha/2)q_H'\exp(-i\alpha/2).
\end{gathered}
\]

Both half-phase endpoints are \((-1)^j\), so the physical map closes.
The constant-in-h map \(C(q_H)=Hq_HH\) extends over the \(D_h^3\) cap.
Compose the map on the right with \(C^{-1}\). The remaining
coordinate clutch is left multiplication by

\[
\begin{gathered}
A_j(h,\theta)=\exp(h\alpha/2)\exp(-i\alpha/2).
\end{gathered}
\]

Its zero-winding part contracts through the specified real
logarithm with both endpoints retained. The resulting map is
\(\exp(-\pi j\theta h)\exp(\pi j\theta i)\). For \(N=-j\) its preimages of \(-1\)
occur at \(h=-i,\theta=(2r+1)/(2N)\), with the directed choices in the
unit interval. In outward basis \((\mathbf j,-\mathbf k,\partial_\theta)\), its
differential has target components \((\mathbf k,\mathbf j,2\pi Ni)\).
The positive target basis at \(-1\) is \((i,\mathbf j,-\mathbf k)\). The local
determinant is \(2\pi N\), so the total degree is \(N=-j\); \(j=0\) is the
constant identity map.

The complex fixed sphere is \(-S_h^2\). The quotient\textquotesingle s fixed-tube
orientation is \(-S_h^2\wedge\mathrm dr\wedge S_\eta^2\), so the inserted cap is \(-D_h^3\times S_\eta^2\).
With coordinate clutch \(v_{\rm ref}=A_jv_j\) its difference base is
\(-(D_j^3\cup -D_{\rm ref}^3)\times S_\theta^1\). The radial connection
\(f(r)A_j^{-1}\mathrm dA_j\), or equivalently \(-f(r)\mathrm dA_j A_j^{-1}\) in the other
frame, gives \(c_1(E)=0,c_2(E)=j\) and \(p_1(\operatorname{ad}E)=-4j\). This uses
\(\int\operatorname{tr}(A^{-1}\mathrm dA)^3=-24\pi^2\deg A\) in the positive-spinor
representation and the stated boundary direction. The physical
tautological line has fibre value \(-1\). Its projective relation gives
positive-parameter pair \((j,4j)\). The
\hyperref[iv:k68:part:physical-transfer]{parameter reversal in \cref{night:P3K.68}}
therefore gives cap contribution

\[
\begin{gathered}
(\Delta k,\Delta\ell)_{\rm cap}=(-j,-4j).
\end{gathered}
\]

The full constant C map, unit homotopies, base sphere flow and
positive normal factors extend as specified, so this is the cap
of the line comparison.

In the original exterior, expressed in the piece coordinates
\(\gamma=\gamma_j\), the full integral connection and primitive are

\[
\begin{gathered}
A_{\rm ext}=\mathrm d d_j+(\alpha_q-3\theta)\,\mathrm d\gamma+j\,\mathrm du\\ {}+[j\alpha_q+(6-3j)\theta]\,\mathrm dv,\\ \beta=-j[\mathrm du+(\alpha_q+(2-j)\theta)\,\mathrm dv-\theta\,\mathrm d\gamma].
\end{gathered}
\]

All zero-winding corrections are the derivatives of the retained
coefficient maps and deform with their prescribed endpoint
primitive. For
\(\Omega_B=\mathrm d\alpha_q\wedge\mathrm du\wedge\mathrm dv\wedge\mathrm d\gamma\wedge\mathrm d\theta\), direct exterior algebra
on these forms gives

\[
\begin{gathered}
3\int_0^1\beta(F_{\rm ext}+s\,\mathrm d\beta)^2\,\mathrm ds=(36j-15j^2+2j^3)\Omega_B.
\end{gathered}
\]

The outward interpolation runs from piece 1 to exterior 0.
Its Euler contribution is consequently \(-36j+15j^2-2j^3\). The \hyperref[iv:k106:part:IVP.4]{full tangent collar} gives
its zero Pontryagin contribution. This uses the original boundary
primitive, including its \(j\,\mathrm du\) term and its \(\theta\) seam.

\paragraph{The vertical integer pair.}
\phantomsection\label{iv:k106:part:IVP.7}\label{iv:k106:part:vertical-pair}

Because \(\Xi^2=\Xi\Psi=\Psi^2=0\), \hyperref[iv:k106:part:IVP.3]{the line tensor} and \hyperref[iv:k106:part:IVP.5]{the four relative pairings} give the interior changes

\[
\begin{gathered}
\Delta k_{\rm int}=3j^2-15j,\quad \Delta\ell_{\rm int}=4j.
\end{gathered}
\]

Adding the cap and exterior collar yields

\[
\begin{gathered}
\Delta\ell=4j-4j=0,\\ \Delta k=(3j^2-15j)-j+(-36j+15j^2-2j^3)\\ {}=-2j^3+18j^2-52j.
\end{gathered}
\]

The physical/dual-line comparison and Jin reversal are exactly \cref{night:P3K.68},
with the same fixed scalar, finite character, source cap and original
outer reference. Adding \hyperref[iv:k106:part:chern]{the capped Chern calculation}\textquotesingle s evaluated pair \((47,-4)\) proves the
integers stated at the beginning. In particular

\[
\begin{gathered}
\nu_j/6=8-2\binom j3+4\binom j2-6j\\ {}=8-j(j^2-9j+26)/3
\end{gathered}
\]

is an integer for every signed j. Its forward and backward
increments are respectively \(-(j-2)(j-3)\) and \((j-3)(j-4)\), which are
the two native products in
\hyperref[iv:k106:part:VI3.3]{the signed native-pair calculation}.
Their equality with the two polynomial differences identifies the
integer assembly with those relative-product maps before reduction
modulo \(28\).

For the ordinary double, \hyperref[iv:k106:part:vertical-native]{the signed native-product calculation} has \(t=-1\). Its fixed-\(C_0\) native
map gives

\[
\begin{gathered}
V_{00}=-2(\mu_j+\nu_j)-2,\qquad \delta_0=V_{00}+4\nu_j.
\end{gathered}
\]

The remaining entries and both full Cox reset maps are those of
\hyperref[iv:k106:part:VI3.3]{the native-pair calculation} and \hyperref[iv:k106:part:VI3.4]{the Cox/fan maps}, with their source and cap marking. These exact
integer seeds are the ones used for subsequent fan paths.

The following fan construction uses the original source and point
line, its quadratic cap and finite character, the fixed scalar,
and the original positive \(s\)-circle. Its integer seed is the
\hyperref[iv:k106:part:integer-pair]{capped Chern calculation},
and its signed vertical inputs are the source, line, tangent,
cap and boundary comparisons in
\hyperref[iv:k106:part:vertical-source]{the vertical comparison}.

\paragraph{Characters and periods for an arbitrary basis.}
\phantomsection\label{iv:k106:part:AFI.1}\label{iv:k106:part:all-basis}

Write \(q=q_{\rm old}\). The fixed-scalar periods are
\[
 h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B:(Z,V)\mapsto(gZ,q\eta V),
\]
\begin{equation}\label{iv:k106:eq:AFI.1}
 \kappa=P_G^2/c_q,\quad\alpha=P_G^6,\quad
 g=P_G^{-1},\quad\eta=\lambda_{\rm base}K P_G^{-3}.
\end{equation}
The full functions and both original point-to-tensor Cartier maps
are those in \hyperref[iv:k106:part:source]{the source and root-reference construction}. On the positive s-circle their winding matrix,
with columns \(h,B\), is
\begin{equation}\label{iv:k106:eq:AFI.2}
 B_0=\begin{pmatrix}2&-1\\6&-3\end{pmatrix}.
\end{equation}

For any unimodular integer basis P put \(R=P^{-1}\). The dense
characters and period generators are
\begin{equation}\label{iv:k106:eq:AFI.3}
 Z'=Z^{R_{11}}V^{R_{12}},\quad V'=Z^{R_{21}}V^{R_{22}},
 \quad q'=q,\qquad h'_j=h^{P_{1j}}B^{P_{2j}}.
\end{equation}
Their inverses use P and R respectively. Direct substitution gives
\[
 h'_1:(Z',V')\mapsto(qA_{11}Z',A_{21}V'),\quad
 h'_2:(Z',V')\mapsto(A_{12}Z',qA_{22}V'),
\]
\begin{equation}\label{iv:k106:eq:AFI.4}
 A_{ij}=(\kappa^{P_{1j}}g^{P_{2j}})^{R_{i1}}
        (\alpha^{P_{1j}}\eta^{P_{2j}})^{R_{i2}}.
\end{equation}
The q exponents are exactly \(RP=I\). All four full unit factors,
their q derivatives and their inverse powers remain in this arrow.
For any finite collection of these maps the compact original circle
admits one smaller selected q-disc on which all required inverses
and the period fundamental regions exist. The source on that
exterior, the quadratic root charts, the h factor
\(1-t_{\rm coll}(s)z^2\), finite character and every
\(\Pi,\Lambda,J_\alpha\) remain the original data in \hyperref[iv:k106:part:source]{the source and root-reference construction}. The
identity on the original torus at q nonzero is their common
exterior identification, including its inverse.

\paragraph{Doubled products and native coordinates.}
\phantomsection\label{iv:k106:part:AFI.2}

The complete two-vertex and three-edge maps are the maps in \hyperref[iv:k106:part:native-source]{the native-product construction} and \hyperref[iv:k106:part:vertical-native]{the signed native-product calculation}
with \((\kappa,\alpha,g,\eta)\) replaced by
\((A_{11},A_{21},A_{12},A_{22})\). In particular their ordered
normal matrices after the second-vertex coordinate arrow are
\begin{equation}\label{iv:k106:eq:AFI.5}
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
 D_2=\operatorname{diag}(A_{22},A_{11}).
\end{equation}
The second-vertex map has target height
\(qA_{11}(q,s)A_{22}(q,s)\). Its inverse first solves this
one-variable equation for q, then divides by the complete units.
The derivative at \(q=0\) is nonzero. Uniform shrinking over the
compact parameter and radial collars gives the displayed inverse.

Use the literal double pullback of every single native star product.
On this double put
\begin{equation}\label{iv:k106:eq:AFI.6}
 \mathsf B=2P^{-1}B_0P,\quad t=-1,\quad
 l=(\mathsf B_{22}-\mathsf B_{21},
       \mathsf B_{11}-\mathsf B_{12},\mathsf B_{22}).
\end{equation}
The trace of \(\mathsf B\) is -2, so all three determinant
windings are 2t. Extract the stated angular powers from the full
diagonal coefficients and use their based periodic logarithms.
The remaining full q-dependent factors are never replaced by
their values at \(q=0\). The based quaternion block on each curve
is \(H_t\sigma H_{l_i-t}\), with the normal quaternion
\(\sigma=n_0+\mathbf j\overline{n_1}\) from
\hyperref[iv:k106:part:IF3.2]{the ordinary product}, composed with those exponentials and
their complete inverse maps.

In the normal interior this map is \(n'=A n+G(n)\), where
\(G=O(|n|^3)\), because the full unit\textquotesingle s q dependence begins
with \(q=zn_0n_1\). The \hyperref[iv:k106:part:native-source]{native-product construction} inverse is the convergent fixed-point
iteration \(n=A^{-1}n'-A^{-1}G(n)\) on the smaller compact tube.
The target height is the original \(zn_0n_1\) evaluated at
that recovered point. On the endpoint collars this is the vertex height inverse above. The normal-rescaling flow restores
the entire higher germ, fixing the vertex collars. This constructs
the full ordinary double product with its physical action and
its prescribed exterior and cap maps.

Put \((x,y)^t=P^{-1}e_2\), and define
\[
 w=(x,y,-x-y),\qquad d=(-x-2y,-2x-y,x-y),
\]
\begin{equation}\label{iv:k106:eq:AFI.7}
 I_i=-w_i+d_i(l_i+1),\qquad
 W_i=-w_i-d_i(l_i+1).
\end{equation}
These are the action and stable-derivative traces of the
complete doubled products. Their generic vertex paths, parameter
caps and paired Spin endpoints are the \hyperref[iv:k106:part:native-source]{native-product construction} prisms. Consequently
the integral symmetric variation V and derivative vector \(\delta\)
satisfy
\begin{equation}\label{iv:k106:eq:AFI.8}
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0,\quad j=1,2.
\end{equation}
The ambient-to-star derivative of \(c=u^{-1}q_H\) gives
the ordinary coordinate relation
\(2n^{\rm ord}=\delta_i-V_{ii}\). The native-to-ordinary
Hopf map is \((UH_tU^{-1})q_HH_{l_i-t}\), with its full
unit and positive norm paths. Its left degree is \(2t=-2\) and
its right degree is zero. Its inverse-cylinder endpoint is
therefore the ordinary pure-left factor of degree +2.
For \(a=V_{ii}\), \(b=\delta_i\), the single native
free coordinates are exactly
\begin{equation}\label{iv:k106:eq:AFI.9}
 m_i=-1-\frac{a+b}{4},\qquad n_i=\frac{b-a}{4}.
\end{equation}
Indeed the doubled native endpoint is the square of the specified
single product. Its free integral coordinates are twice those of
that product. Division in \eqref{iv:k106:eq:AFI.9} is in this free group, before any
central class is taken.

\paragraph{The signed vertical seed.}
\phantomsection\label{iv:k106:part:AFI.3}

For \(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\),
the character and period arrows are \(V_j=Z^{-j}V\), \(h_j=hB^j\).
Their inverses are \(V=Z^jV_j\), \(h=h_jB^{-j}\), with all four
full coefficients from \hyperref[iv:k106:part:VI3.1]{the vertical source}.
The complete source-disc, suspension and normal maps are proved in
\hyperref[iv:k106:part:vertical-source]{the vertical source comparison}:
\begin{equation}\label{iv:k106:eq:AFI.10}
 Q(q',s)=Q(q,s)g(q,s)^j,\qquad Q=\kappa q.
\end{equation}
The inverse solves the same one-variable source equation for \(q\),
then divides by \(c^{\gamma_j}\), where \(c=g(q',s)/g(q,s)\).
Its logarithm is the periodic branch zero at \(q=0\).
The node and fixed-graph comparison, including the two \cref{night:P3F.9} endpoint
derivatives and normal inverse, is
\hyperref[iv:k106:part:IVP.2]{the fixed-graph calculation}.

The full line and cap calculations give
\begin{equation}\label{iv:k106:eq:AFI.11}
 U_j\simeq U_{0,q'}\otimes T_b^{j^2-5j}
                         \otimes T_\gamma^{2j}.
\end{equation}
Here the \hyperref[iv:k106:part:vertical-line]{coefficient and Cech maps}
fix the outer arrow and its inverse, including the full units and
q-angle degree. With their prescribed relative connections,
\hyperref[iv:k106:part:IVP.5]{the nodal-frame and regular-level calculations}
are
\begin{equation}\label{iv:k106:eq:AFI.12}
 (\int F^2\Xi,\int F^2\Psi,
       \int p_1\Xi,\int p_1\Psi)=(1,0,0,2).
\end{equation}
The \hyperref[iv:k106:part:vertical-tangent]{full tangent collar}
has zero Pontryagin transgression. The interior line change is
\((3j^2-15j,4j)\); the
\hyperref[iv:k106:part:vertical-cap]{normal phase and Hopf cap}
give \((-j,-4j)\), and the outward Euler collar is
\(-36j+15j^2-2j^3\). Thus
\begin{equation}\label{iv:k106:eq:AFI.13}
 (\Delta k_M,\Delta\ell_M)=(-2j^3+18j^2-52j,0).
\end{equation}
These arrows preserve the original finite cap and source closing
on the common exterior. Adding the
\hyperref[iv:k106:part:integer-pair]{initial capped pair} gives
\begin{equation}\label{iv:k106:eq:AFI.14}
 S_j=8-\frac{j(j^2-9j+26)}3,\qquad
 (k_j,\ell_j)=(6S_j-1,-4),\quad(\mu_j,\nu_j)=(-1,6S_j).
\end{equation}
The polynomial is integral for every \(j\in\mathbb Z\), as the
binomial expression in
\hyperref[iv:k106:part:vertical-pair]{the integer assembly} proves.
The ordinary double carries the specified pure-left endpoint of
degree \(+2\). Its symmetric variation and derivative seed are
\[
 V=\begin{pmatrix}
 -12S_j&-I_0&I_0\\-I_0&2j-8&0\\I_0&0&2j-6
 \end{pmatrix},\qquad I_0=4j^2-24j+34,
\]
\begin{equation}\label{iv:k106:eq:AFI.15}
 \delta=(12S_j,\ 4j^2-26j+40,\ -4j^2+22j-30).
\end{equation}
The remaining entries follow from the full action and derivative
prisms in \hyperref[iv:k106:part:VI3.3]{the signed native-pair calculation}.
Both adjacent native pairs and their complex resets give the same
integer recurrence before reduction modulo \(28\).

\paragraph{Canonical fan words and target reconstruction.}
\phantomsection\label{iv:k106:part:AFI.4}\label{iv:k106:part:canonical-word}

Let \(R_0=\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\).
Write \(v=Pe_1,w=Pe_2\), and denote the two unordered triangles
at \(a\in\mathbb Z^2\) by \(T_P^+(a)\) and \(T_P^-(a)\).
The exact vertex identities are
\[
 T_{PR_0}^+(a)=T_P^+(a-v),\qquad
 T_{PR_0}^-(a)=T_P^-(a-2v),\qquad R_0^{-1}=R_0^2,
\]
\[
 T_{-P}^+(a)=T_P^-(a-v-w),\qquad
 T_{-P}^-(a)=T_P^+(a-v-w).
\]
Column interchange fixes each unordered triangle, and its inverse
is itself; \((-I)^{-1}=-I\) gives the reverse of the latter two
identities. Thus \(P,PR_0,PR_0^2\), their negatives and column
interchanges have the same full infinite fan. Identity on the
original absolute characters, with the inverse integral period
basis, identifies their chart semigroups and all unit factors.
The original cap and closing maps have this same exterior arrow
in both directions.

There is a unique representative \(T_{j}\) or
\(C=\left(\begin{smallmatrix}p&-r\\q&s\end{smallmatrix}\right)\)
with \(p,r\) positive and determinant one, obtained from the unique
oriented fan cone containing the primitive physical vector.
For r at least p multiply C by
\(Q_0^{-1}=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\);
for p greater than r multiply it by
\(Q_1^{-1}=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\).
The positive pair becomes \((p,r-p)\) or \((p-r,r)\), so its sum decreases.
Its coprimality gives termination at the stated unique vertical
seed. Reverse the finite word. Every new target has physical
weights \((r,p,-p-r)\), all nonzero.

The forward maps use both conifold rulings of
\[
 \begin{pmatrix}n_0&n_1\\zn_0&zn_1\end{pmatrix},\qquad q=zn_0n_1.
\]
On their overlaps the arrows and inverses are
\[
 \begin{aligned}
 (z,n_0,n_1)&\longmapsto(n_0/n_1,zn_1,n_1)=(\zeta,u,v),
 & (z,n_0,n_1)&=(u/v,\zeta v,v),\\
 (z,n_0,n_1)&\longmapsto(n_1/n_0,zn_0,n_0)=(\zeta,u,v),
 & (z,n_0,n_1)&=(u/v,v,\zeta v).
 \end{aligned}
\]
Both target source functions are \(\zeta uv=q\). The other charts
of each ruling extend these arrows across the corresponding stable
Cox loci. For the auxiliary Cox action of weights \((1,1,-1,-1)\),
the first ruling chart has
\(z=a_1/a_0,n_0=a_0c_0,n_1=a_0c_1\), inverse representative
\((1,z,n_0,n_1)\). The two opposite charts have inverse
representatives \((v,u,\zeta,1)\) and \((v,u,1,\zeta)\).
These formulas establish the full three-coordinate ruling maps.

Let \((A,D)\) denote full nonzero unit coefficients on the dense torus.
Their two Cox lifts are
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,Aa_1,(AD)^{-1}c_0,Dc_1),
\]
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,Da_1,(AD)^{-1}c_0,Ac_1).
\]
They commute with the auxiliary action and preserve
\(a_0a_1c_0c_1=q\). Their inverse coefficients are the reciprocals
at the recovered source point. The first-chart coefficients are
\((A,(AD)^{-1},D)\) and \((D,(AD)^{-1},A)\).
For a row \((z,n_0,n_1)\mapsto(az,bn_0,cn_1)\), substitution in
both ruling arrows gives target coefficients
\[
 (b/c,ac,c),\qquad(c/b,ab,b),
\]
with inverses \((c/b,(ac)^{-1},c^{-1})\) and
\((b/c,(ab)^{-1},b^{-1})\). The product of every triple is one,
so both full composite arrows preserve \(q\).

Here is the corresponding character square. On \(qZV\ne0\),
the first source triple is \((Z,q/(ZV),V)\), recovered by
\((Z,V)=(z,n_1)\); its first-ruling image is
\((q/(ZV^2),ZV,V)\). The target triple for characters
\((Z',V')\) is \((q/(Z'V'),Z',V')\), with inverse
\((Z',V')=(u,v)\). Thus the character arrow is
\((Z,V)\mapsto(ZV,V)\), inverse \((Z',V')\mapsto(Z'/V',V')\).
For the second ruling use source triple \((V,q/(ZV),Z)\),
recovered by \((Z,V)=(n_1,z)\). Its second-ruling image is
\((Z^2V/q,q/Z,q/(ZV))\). The target triple is
\((Z'V'/q,q/Z',q/V')\), inverse \((Z',V')=(q/u,q/v)\).
Its character arrow is \((Z,V)\mapsto(Z,ZV)\), with inverse
\((Z',V')\mapsto(Z',V'/Z')\). Full unit multiplication
\((Z,V)\mapsto(AZ,DV)\) is transported to
\((ADZ',DV')\) and \((AZ',ADV')\), respectively.
These equalities and their reciprocal substitutions prove the
coefficient square on both full generators.

The \(C_1\) normal interchange uses the path
\[
 \aleph_t=\frac12\begin{pmatrix}1+e^{\pi it}&1-e^{\pi it}\\
             1-e^{\pi it}&1+e^{\pi it}\end{pmatrix},\qquad0\leq t\leq1.
\]
Its constant eigenspaces have eigenvalues \(1,e^{\pi it}\), so
\(\aleph_t^{-1}=\aleph_t^*=\aleph_{-t}\). It commutes with the scalar transition
\(zI\), and the transported height is the original height composed
with this inverse. For
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},
\]
the full period coefficient rule and its inverse are
\[
 A'_{ik}=\prod_{h,j}A_{hj}^{(Q^{-1})_{ih}Q_{jk}},\qquad
 A_{hj}=\prod_{i,k}(A'_{ik})^{Q_{hi}(Q^{-1})_{kj}}.
\]
The period basis arrows are \((h_1,h_2)\mapsto(h_1,h_1^{-1}h_2)\)
and \((h_1h_2^{-1},h_2)\), whose inverses multiply by the second
or first retained generator. The two coefficient matrices are
\[
 \begin{pmatrix}
 A_{11}A_{21}&A_{12}A_{22}/(A_{11}A_{21})\\
 A_{21}&A_{22}/A_{21}
 \end{pmatrix},\qquad
 \begin{pmatrix}
 A_{11}/A_{12}&A_{12}\\
 A_{11}A_{21}/(A_{12}A_{22})&A_{12}A_{22}
 \end{pmatrix}.
\]
Every full bounded unit and reciprocal is therefore carried through
the two ruling maps; the target source and line arrows extend to
its original finite cap through the common exterior square.
The unrestricted four-weight common link of \hyperref[iv:k106:part:native-source]{the native-product construction}
and the complex reset give the literal relative transformation
\begin{equation}\label{iv:k106:eq:AFI.16}
 (m,n,A)\longmapsto(m+2n,-n,A+n).
\end{equation}
The original quaternion, full coefficient and point factors,
paired Spin endpoints and finite-cap exterior remain in these
maps. The primitive common-link Gysin, Mayer-\/-Vietoris and
van Kampen maps are the \cref{night:P3F.35,night:P3K.23} maps, so each constructed
family remains a homotopy six-sphere in the same orientation.

For selected old index \(i=0\) or \(1\), put \(a=V_{ii},\ b=\delta_i\). The target
selected curve is \(C_2\). Adding the same ordinary pure-left
comparison to the reset gives
\begin{equation}\label{iv:k106:eq:AFI.17}
 V'_{22}=a,\quad\delta'_2=2a-b,\quad
 A'=A+(b-a)/4.
\end{equation}
Use the target\textquotesingle s own full coefficient matrix in \eqref{iv:k106:eq:AFI.6}--\eqref{iv:k106:eq:AFI.7}. Its
unique symmetric trace solution is
\[
 V'_{jk}=\delta_{jk}I_j/w_j+c/(w_jw_k),\quad
 \delta'_j=(W_j+e)/w_j,
\]
\begin{equation}\label{iv:k106:eq:AFI.18}
 c=w_2^2a-w_2I_2,\qquad e=w_2(2a-b)-W_2.
\end{equation}
The difference of two symmetric solutions annihilates the plane
spanned by the two prism vectors; it is therefore c times the
outer square of \((1/w_0,1/w_1,1/w_2)\). The derivative difference has
the corresponding one-dimensional form. The selected entries
fix both constants. Existence is supplied by the target
family and products just constructed. Thus its integral
invariants equal \eqref{iv:k106:eq:AFI.18}. The selected single free n is \eqref{iv:k106:eq:AFI.9};
no central-group division occurs.

Iteration of these maps, starting at the integer seed,
calculates the return on every prescribed basis fan in the
stated family. All source/line/root/reference maps remain the
\hyperref[iv:k106:part:source]{source and root-reference construction} maps on the common exterior. Each prescribed finite construction uses the compactness radius
chosen for its finitely many full source and coefficient maps.

\paragraph{The finite image.}
\phantomsection\label{iv:k106:part:AFI.5}

The twenty-eight words below start at the initial \(T_0\) family.
For each word, form its successive basis matrices by right
multiplication by \(Q_0\) or \(Q_1\), and transport every full unit
by the displayed exponent rule. At each step use the old selected
entries \(a=V_{ii},b=\delta_i\), add \((b-a)/4\), then solve the
target symmetric and derivative system with the two prescribed
selected entries. The explicit formulas
\eqref{iv:k106:eq:AFI.17}--\eqref{iv:k106:eq:AFI.18}
recover that full target system. Thus the table gives finite
integer calculations together with the full source and cap maps
for each row. Its twenty-eight residues are distinct and exhaust
\(\Theta_7=\mathbb Z/28\).

For the basis \(\bigl(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\bigr)\), the path is \(C_0\) then \(C_1\).
The initial index \(8\) has successive single native right increments
48 and 300. The resulting integer path sum is 356 and its
physical class is 20 modulo \(28\). Both intermediate normal products
and their full coefficient resets are \hyperref[iv:k106:part:AFI.4]{the full ruling and prism construction}; this is the same
source and original cap as the initial family.

\paragraph{Witnesses for the twenty-eight classes.}
\phantomsection\label{iv:k106:part:AFI.6}\label{iv:k106:part:witnesses}

Each word lists the successive native indices \(0,1\). The basis
is the ordered product of the corresponding \(Q_i\), starting at
\(P=I\); the integer sum starts at \(8\). The full coefficient
transport and target reconstruction are
\hyperref[iv:k106:part:canonical-word]{the preceding ruling and prism maps}.

\Needspace{8\baselineskip}
\begin{center}
\small
\begin{longtable}{rlll}
Class & Basis $P$ & Native word & Integer sum\\\hline
0 & $\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$ & 0 & 56\\
1 & $\left(\begin{smallmatrix}4&-3\\-1&1\end{smallmatrix}\right)$ & 0,0,0,1 & 6581\\
2 & $\left(\begin{smallmatrix}7&-9\\-3&4\end{smallmatrix}\right)$ & 0,0,1,1,1,0 & 213390\\
3 & $\left(\begin{smallmatrix}2&-3\\-1&2\end{smallmatrix}\right)$ & 0,1,0 & 2467\\
4 & $\left(\begin{smallmatrix}14&-3\\-9&2\end{smallmatrix}\right)$ & 0,1,0,1,1,1,1 & 435936\\
5 & $\left(\begin{smallmatrix}2&-5\\-1&3\end{smallmatrix}\right)$ & 0,1,0,0 & 10057\\
6 & $\left(\begin{smallmatrix}5&-7\\-2&3\end{smallmatrix}\right)$ & 0,0,1,1,0 & 66534\\
7 & $\left(\begin{smallmatrix}1&-5\\0&1\end{smallmatrix}\right)$ & 0,0,0,0,0 & 3983\\
8 & $\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)$ & empty & 8\\
9 & $\left(\begin{smallmatrix}8&-5\\-3&2\end{smallmatrix}\right)$ & 0,0,1,0,1 & 89805\\
10 & $\left(\begin{smallmatrix}2&-9\\-1&5\end{smallmatrix}\right)$ & 0,1,0,0,0,0 & 68106\\
11 & $\left(\begin{smallmatrix}13&-8\\-8&5\end{smallmatrix}\right)$ & 0,1,0,1,0,1 & 787987\\
12 & $\left(\begin{smallmatrix}4&-1\\-3&1\end{smallmatrix}\right)$ & 0,1,1,1 & 3680\\
13 & $\left(\begin{smallmatrix}3&-5\\-1&2\end{smallmatrix}\right)$ & 0,0,1,0 & 12837\\
14 & $\left(\begin{smallmatrix}7&-6\\-1&1\end{smallmatrix}\right)$ & 0,0,0,0,0,0,1 & 66206\\
15 & $\left(\begin{smallmatrix}5&-3\\-3&2\end{smallmatrix}\right)$ & 0,1,0,1 & 16759\\
16 & $\left(\begin{smallmatrix}1&-6\\0&1\end{smallmatrix}\right)$ & 0,0,0,0,0,0 & 7436\\
17 & $\left(\begin{smallmatrix}3&-2\\-1&1\end{smallmatrix}\right)$ & 0,0,1 & 1977\\
18 & $\left(\begin{smallmatrix}3&-4\\-2&3\end{smallmatrix}\right)$ & 0,1,1,0 & 10490\\
19 & $\left(\begin{smallmatrix}5&-4\\-1&1\end{smallmatrix}\right)$ & 0,0,0,0,1 & 16595\\
20 & $\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)$ & 0,1 & 356\\
21 & $\left(\begin{smallmatrix}11&-8\\-4&3\end{smallmatrix}\right)$ & 0,0,1,0,0,1 & 394905\\
22 & $\left(\begin{smallmatrix}3&-7\\-2&5\end{smallmatrix}\right)$ & 0,1,1,0,0 & 47034\\
23 & $\left(\begin{smallmatrix}1&-3\\0&1\end{smallmatrix}\right)$ & 0,0,0 & 779\\
24 & $\left(\begin{smallmatrix}3&-1\\-2&1\end{smallmatrix}\right)$ & 0,1,1 & 1340\\
25 & $\left(\begin{smallmatrix}5&-8\\-3&5\end{smallmatrix}\right)$ & 0,1,0,1,0 & 115105\\
26 & $\left(\begin{smallmatrix}5&-2\\-2&1\end{smallmatrix}\right)$ & 0,0,1,1 & 8622\\
27 & $\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)$ & 0,0 & 251\\
\end{longtable}
\end{center}

\end{proof}

\subsection{Selected-\texorpdfstring{\(I_3\)}{I3} returns with reduced caps}\label{iv:sec:k108-remainder}

\begin{theorem}[Selected-\(I_3\) returns with reduced caps]\hypertarget{tag-02TE}{}\label{night:P3K.108}\label{iv:i3_all_reduced_caps}
\StatementRecord{night:P3K.108}{proved}{02TE}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.98}, \SeriesRef{night:P3K.103}, \SeriesRef{night:P3K.104}, \SeriesRef{night:P3K.106}}
Retain the original marked source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 M_6=\mathcal O([6G]-[O]),\qquad s=\tfrac14-r,
\]
translation by \(-G\), the selected node tending to \(t=0\),
the unit-\(+1\) Tate marking of \cref{night:P3K.106}, and a
positive original \(s\)-circle with identity source closing.
For every reduced cap
\[
 m=3l+2,\quad l\geq0,\qquad n\in\{1,-1\},
\]
retain an admitted finite character, its complete prescribed
annular reference and a selected lattice-basis fan. For each cap
comparison choose the fixed original scalar in the common strict
contraction range of that cap and the quadratic norm-one reference.
The cap comparison preserves the two physical characteristic
integers separately and carries every native selected-fan map.
The initial physical Jin pair is \((47,-4)\), its
fixed-\(C_0\) native pair is \((-1,48)\), and on each signed
vertical fan \(T_j=T(e_1+je_2,e_2)\) the pairs are
\[
 \begin{aligned}
 (k_j,\ell_j)&=(47-2j^3+18j^2-52j,-4),\\
 (\mu_j,\nu_j)&=(-1,48-2j^3+18j^2-52j).
 \end{aligned}
\]
The oriented return is given by the \hyperref[iv:k106:part:canonical-word]{integer fan construction}
of \cref{night:P3K.106}, reduced modulo 28; its vertical integer is
\[
 S_j=8-\frac{j(j^2-9j+26)}3.
\]
For every cap, sign and
reference in this stated scope its basis-fan image is all of
\(\Theta_7=\mathbb Z/28\), with the \hyperref[iv:k106:part:witnesses]{twenty-eight witness words}
of that theorem. The explicit marked-source reflection below
carries the other selected branch and its corresponding fan.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The selected height and its root coefficient.}
\phantomsection\label{iv:k108:part:height}
Choose \(\sqrt{1+12s}\) with value one at zero. The two simple
discriminant roots away from the fixed factor \(t^2\) are
\begin{equation}\label{iv:k108:eq:ICAP.1}
t_c(s)=\frac{1-36s-(1+12s)^{3/2}}{108},\qquad
 t_o(s)=\frac{1-36s+(1+12s)^{3/2}}{108}.
\end{equation}
Indeed the discriminant of the cubic in \(x\) is
\(-t^2(4r^3-r^2-18rt+27t^2+4t)\). Substituting
\(r=1/4-s\) gives
\[
 27t^2+(18s-1/2)t-4s(1/4-s)^2=0,
\]
whose two roots are \eqref{iv:k108:eq:ICAP.1}. They satisfy \(t_c(0)=0\) and
\(t_o(0)=1/54\). Put
\[
 v=\frac{8s}{1+4s+\sqrt{1+12s}},\qquad D=v-2.
\]
Direct substitution gives
\(s=v(v+4)/(4D^2)\) and \(t_c=v/D^3\). The source coordinate map \(v=w^2-1\) on the branch near
\(-1\) has inverse \(w=-\sqrt{1+v}\), with that analytic root.
Together with the displayed \(v=v(s)\), this is the
\hyperref[iv:k106:part:source]{original-source coordinate map}
of \cref{night:P3K.106}. In particular
\(q_c=t-t_c(s)\) is its full original selected height, with all
normal and parameter derivatives.

On the infinity root \(q_\infty=1/t=z^m\), define
\begin{equation}\label{iv:k108:eq:ICAP.2}
h_c=1-t_c(s)z^m,\qquad h_o=1-t_o(s)z^m,
 \qquad H=h_c/h_o.
\end{equation}
The exact ordinary/root squares are
\(q_\infty q_c=h_c\) and \(q_\infty(t-t_o)=h_o\).
On a common small joint disc all four functions \(h_c,h_o\)
and their reciprocals are analytic. The full root deck
\(z\mapsto\zeta_mz\) fixes \(H\), and \(H(s,0)=1\).
The logarithm equal to zero at \(z=0\) therefore defines a
unique analytic root \(H^{1/m}\). The entire nonconstant
height ratio is retained; at \(s=0\), for example,
\(h_c=1\) and \(h_o=1-z^m/54\).

\paragraph{The root source, resolution and division map.}
\phantomsection\label{iv:k108:part:root}
Set \(e=2l+1\). The identity on \((s,z,X,Y)\), with
\(e=k\) in \eqref{iv:k103:eq:OC.2}, identifies the root source,
the zero section and \(G'\) with those in
\hyperref[iv:proof:K103:source]{the reduced-root construction};
its inverse is the same identity. The induced identity on the
two section equations identifies \(\mathcal O([6G']-[O])\)
in both directions. We use the resolution and divided translation
proved there through these maps. The map to the original affine source is
\begin{equation}\label{iv:k108:eq:ICAP.3}
t=z^{-m},\qquad x=z^{-2(l+1)}X,\qquad y=z^{-3(l+1)}Y.
\end{equation}
The usual infinity coordinates are here explicitly
\(x_0=q_\infty^2x\), \(y_0=q_\infty^3y\); hence
\(x_0=z^{2e}X\) and \(y_0=z^{3e}Y\). Multiplication of the
original equation by \(z^{6(l+1)}\) gives
\begin{equation}\label{iv:k108:eq:ICAP.4}
Y^2=X^3+r z^{2l+2}X^2+z^{l+2}X+z^2,
 \qquad G'=(0,z).
\end{equation}
On a chosen punctured sheet the inverse is
\[
 z=q_\infty^{1/m},\qquad
 X=z^{2(l+1)}x=z^{-2e}x_0,\qquad
 Y=z^{3(l+1)}y=z^{-3e}y_0.
\]
The chosen root sheet is part of the domain. In homogeneous
Weierstrass coordinates the same map is
\([X:Y:Z_0]\mapsto[z^{-2(l+1)}X:z^{-3(l+1)}Y:Z_0]\);
the inverse multiplies by the reciprocal diagonal factors.
It fixes the zero section \([0:1:0]\). At \(z=0\) the
extending charts below supply the source and line maps.

Put \(b_0=z^l\), \(c_0=rz^{2l}\),
\(c=(1+b_0X+c_0X^2)^{1/2}\),
\(U=Y-zc\), \(V=Y+zc\). Then \(UV=X^3\).
The inverse from \(UV=X^3\) is the analytic solution of
\(2zc=V-U\), followed by \(Y=(U+V)/2\), as constructed in
\hyperref[iv:proof:K103:source]{the source proof}. The identity above
carries that inverse with its full \(s\)-dependence.
The three resolution charts are
\begin{equation}\label{iv:k108:eq:ICAP.5}
\begin{array}{c|ccc}
 &X&U&V\\\hline
 \text{middle}&ab&a^2b&ab^2\\
 U\text{ end}&ab&a&a^2b^3\\
 V\text{ end}&ab&a^2b^3&a
\end{array}
\end{equation}
Between the middle chart \((a,b)\) and the \(U\)-end chart
\((\xi,\eta)\), the maps are
\[
 (a,b)=(\eta^{-1},\xi\eta^2),\qquad
 (\xi,\eta)=(a^2b,a^{-1}).
\]
For the \(V\)-end chart \((\nu,\omega)\), they are
\[
 (a,b)=(\nu\omega^2,\omega^{-1}),\qquad
 (\nu,\omega)=(ab^2,b^{-1}).
\]
Their domains are respectively \(a\ne0\) and \(b\ne0\).
The exceptional blowdown is the three-row morphism in \eqref{iv:k108:eq:ICAP.5}.
Both overlap directions carry its full analytic \(z\), original
\(q_\infty\), and source parameter \(s\).
The deck is
\[
 \Xi(z,X,Y)=(\zeta_mz,\zeta_m^{-2e}X,\zeta_m^{-3e}Y).
\]
Its inverse replaces \(\zeta_m\) by \(\zeta_m^{-1}\).
On the middle chart both \(a,b\) have weight
\(\zeta_m^{l+1}\); the endpoint characters follow by the
displayed monomials. The identities
\(l-2e=-m\), \(3e=2m-1\), and
\(3(l+1)=m+1\) prove the deck compatibility of every source
term and of the original translation formulas.

The actual source translation is obtained from
\begin{equation}\label{iv:k108:eq:ICAP.6}
R=2G'-[m]^{-1}((2m-1)G'),\qquad mR=G'.
\end{equation}
The argument of \([m]^{-1}\) lies in the identity formal
group because \(2m-1=3e\); the inverse is the formal inverse
of multiplication by the nonzero integer \(m\), with its
chosen identity value. At \(s=0\) the argument is zero and
\(R=2G'\). Translation by \(-R\) composes translation by \(-2G'\)
with the identity-component translation by
\([m]^{-1}((2m-1)G')\); its inverse reverses that composition.
The full \(\pm G'\) chords and identity-component field are \eqref{iv:k103:eq:OC.4}
and \eqref{iv:k103:eq:OC.6} of \cref{night:P3K.103}, applied to \eqref{iv:k108:eq:ICAP.4}.
In the identity formal coordinate \(u\), multiplication is
\([m](u)=mu+O(u^2)\). Its inverse germ has derivative \(1/m\)
and both compositions with \([m]\) are the identity.
The chord denominators in the supplying resolution charts
are units and their coefficients are jointly analytic in \(s\).
The identity-component field has its opposite-time flow as inverse.
These maps extend the divided translation through the source disc.

\paragraph{The point line through coincidence.}
\phantomsection\label{iv:k108:part:cartier}
Use the proper normalized graph of \(u=\tau'/z^e\), with
the actual ideal \((\tau',z^e)\). Its cyclic refinement has
rays \((j,1)\), \(0\leq j\leq e\), and \((1,0)\).
For adjacent primitive rays \((a_1,a_2),(b_1,b_2)\) ordered
with determinant one, the graph chart and torus inverse are
\begin{equation}\label{iv:k108:eq:graph-map}
 \begin{gathered}
 \tau'=\xi^{a_1}\eta^{b_1},\quad z=\xi^{a_2}\eta^{b_2},\\
 \xi=(\tau')^{b_2}z^{-b_1},\quad
 \eta=(\tau')^{-a_2}z^{a_1}.
 \end{gathered}
\end{equation}
The inverse holds on the dense torus and corresponding localized
overlaps. The nonnegative forward exponents extend the proper graph
morphism over the exceptional divisors. The original
formal-doubling function of \eqref{iv:k103:eq:OC.9a} gives
\[
 \tau'(6G')=z^e s\varphi(s,z^m),\qquad \varphi(0,0)=-1.
\]
The point-line coefficients on the two graph charts are
\begin{equation}\label{iv:k108:eq:ICAP.7}
\frac{\tau'}{\tau'-z^e s\varphi}
       =\frac{u}{u-s\varphi(s,z^m)},\qquad
 \frac1{1-\gamma s\varphi(s,z^m)}\quad\text{on }\tau'\gamma=z^e.
\end{equation}
The overlap is \(\gamma=u^{-1}\), with inverse \(u=\gamma^{-1}\).
The displayed fractions are meromorphic Cartier generators.
The line arrow sends the full pulled-back ordinary generator
to the matching root generator, and its inverse sends it back.
In arbitrary nonzero module frames its coefficient is the full
ratio and the inverse is the reverse ratio; in matched frames
both coefficients are one.
Here \(\varphi=L/s\) is the analytic extension of the coefficient
in \eqref{iv:k103:eq:OC.9}; the reverse substitution is \(L=s\varphi\).
The identity on \((\tau',z,s)\), together with the two reciprocal
generator ratios above, identifies this graph and its line arrow
with \hyperref[iv:proof:K103:cartier]{the coincident-section construction}.
Its proved extension through every exceptional divisor gives
\begin{equation}\label{iv:k108:eq:ICAP.8}
\beta^*\mathcal O([6G']-[O])=\pi^*M_6,
\end{equation}
with the full unit coefficients \eqref{iv:k108:eq:ICAP.7}. Here \(\beta\) is
the graph projection to the resolved root source and \(\pi\)
is its original source map \eqref{iv:k108:eq:ICAP.3}. This is the precise
\eqref{iv:k103:eq:OC.11} line comparison; changing the selected height does not
change this graph or any of its translated Cartier maps.

\paragraph{The chord lift and its full norm.}
\phantomsection\label{iv:k108:part:norm}
Write \(N=6G'\), \(\tau=\tau'(6G')\),
\(X_N=\Upsilon/\tau^2\), \(Y_N=-\Upsilon/\tau^3\), with
\(\Upsilon(0,z,s)=1\). The normalized chord numerator for the
central-one translation lift is
\begin{equation}\label{iv:k108:eq:ICAP.9}
\tau(Y-Y_R)+
 \frac{\Upsilon+\tau^3Y_R}{\Upsilon-\tau^2X_R}(X-X_R).
\end{equation}
Let \(C(p)\) be the quotient of \eqref{iv:k108:eq:ICAP.9} by \(X(p)-X(N+R)\).
The full Hom arrow and inverse are
\begin{equation}\label{iv:k108:eq:chord-inverse}
 F(p,v)=(p-R,C(p)v),\qquad
 F^{-1}(p,v)=(p+R,C(p+R)^{-1}v).
\end{equation}
These are precisely \eqref{iv:k103:eq:OC.14}--\eqref{iv:k103:eq:OC.15}
under \(N=Q\) and \(\Upsilon=\Omega\) in that chord construction;
the reverse substitutions recover its point and coefficient.
The reciprocal is evaluated at the recovered source point.
The central-one extension, full module direction and deck equivariance
are proved in \hyperref[iv:proof:K103:norm]{the chord construction}
and are carried by this identity of the full coefficients.

The original selected suspension is
\begin{equation}\label{iv:k108:eq:ICAP.10}
B'_c=h_c z^{-2}B'_6.
\end{equation}
Here \(B'_6\) is the full original Miller/Cartier function
of \eqref{iv:k103:eq:OC.12}. Its exact value at \(s=0\) is \(4z^2\), and
its order on every other central divisor is two. Its horizontal
divisors cancel in the stated Hom modules. The same normal
charts thus extend \(B'_c\) and its inverse, with central
value four and source translation \(-G'\).

The chronological product has coefficient
\(\prod_{a=0}^{m-1}C(p-aR)\) over \(p\mapsto p-G'\).
Its inverse uses the reciprocal coefficient at \(p+G'\).
Thus \(\operatorname{Norm}_m(F)\) and \(B'_c\) have the
same source direction.
Denote by subscript \(o\) the full coefficients of
\cref{night:P3K.103} for the height \(t-t_o\). Its proved norm
coefficient \(\eta_o=B'_o/\operatorname{Norm}_m(F)\) is a deck-invariant
base unit with central value four. The same denominator and
\(B'_c=HB'_o\) give \(\eta_c=H\eta_o\), with inverse
\(\eta_o=H^{-1}\eta_c\). The complete comparison identities are
\begin{equation}\label{iv:k108:eq:ICAP.11}
\begin{aligned}
 B'_c&=H B'_o,&\qquad \eta_c&=H\eta_o,\\
 \widetilde F_c&=H^{1/m}\widetilde F_o,&
 \operatorname{Norm}_m(\widetilde F_c)&=B'_c.
 \end{aligned}
\end{equation}
The inverse selected-height comparison is
\[
 B'_o=H^{-1}B'_c,\qquad \eta_o=H^{-1}\eta_c,\qquad
 \widetilde F_o=H^{-1/m}\widetilde F_c.
\]
Both directions use the same fixed \(\operatorname{Log}H\), so
their coefficient products and their derivatives compose to the identity.
Indeed every source translation fixes \(s,z\) and hence
\(H\), so the chronological product of the \(m\) root
factors is exactly \(H\). The analytic root is fixed by
the prescribed reference normalization. Each admitted constant
\(m\)-th-root discrepancy remains the chosen finite character.
Thus \eqref{iv:k108:eq:ICAP.11} constructs the complete selected-height generators and
all their derivatives from
\hyperref[iv:proof:K103:norm]{the original norm maps}.

For \(R_\lambda^m=\lambda\), set
\begin{equation}\label{iv:k108:eq:ICAP.12}
B_\lambda=\lambda B'_c,\qquad
 A_0=\zeta_m^d\widetilde F_c^{\,n}\Xi,\qquad
 A_\lambda=R_\lambda^n A_0.
\end{equation}
Their chronological products satisfy
\(A_\lambda^m=B_\lambda^n\) and
\([A_\lambda,B_\lambda]=1\), by the exact deck-equivariant
normalization above. For \(n=-1\) each inverse coefficient
is evaluated at its inverse source point. The original
physical circle and its weight travel through these module
maps. The complete inverses and primitive cap map are
\begin{equation}\label{iv:k108:eq:primitive}
\begin{gathered}
 A_\lambda^{-1}=\Xi^{-1}\widetilde F_c^{-n}\zeta_m^{-d}R_\lambda^{-n},
 \qquad B_\lambda^{-1}=\widetilde F_c^{-m}\lambda^{-1},\\
 \digamma=A_\lambda^n
   =R_\lambda\zeta_m^{nd}\widetilde F_c\Xi^n,\qquad
 \digamma^{-1}=\Xi^{-n}\widetilde F_c^{-1}
                         \zeta_m^{-nd}R_\lambda^{-1},\\
 \digamma^m=B_\lambda,\qquad \digamma^n=A_\lambda.
\end{gathered}
\end{equation}
Here \(d\in\mathbb Z/m\) is the prescribed character and \(n^2=1\).
Every coefficient is evaluated after its preceding source arrow.

\paragraph{The annular map with its prescribed reference.}
\phantomsection\label{iv:k108:part:annulus}
On a chosen root sheet the ordinary-to-root map is
\begin{equation}\label{iv:k108:eq:annular-source}
 I_z:(q_\infty,x_0,y_0)\mapsto(z,z^{-2e}x_0,z^{-3e}y_0),
 \quad I_z^{-1}(z,X,Y)=(z^m,z^{2e}X,z^{3e}Y).
\end{equation}
Its line map is the equal-generator arrow in \eqref{iv:k108:eq:ICAP.8}, with
the reciprocal ratio in the reverse direction. It satisfies
\(I_{\zeta_mz}=\Xi I_z\) and
\(I_zB_{\lambda,\mathrm{ord}}I_z^{-1}=B_\lambda\).
This specifies the ordinary suspension in the original line
frames with its full coefficient.

Use the angular coordinates
\[
 \vartheta_\alpha=\frac{\log_\alpha q_\infty}{2\pi i},\qquad
 z_\alpha=e^{2\pi i \vartheta_\alpha/m},\qquad
 \upsilon_\lambda=\frac{n\log R_\lambda}{2\pi i}+\frac dm,
 \qquad f_\alpha=\operatorname{Log}_\alpha\widetilde F_c.
\]
The inverse branch is \(q_\infty=\exp(2\pi i\vartheta_\alpha)\).
The source parameter is \(s\).
On a smooth fibre, \(f_\alpha\) is the logarithm in the rigidified
Lie cover of the degree-zero point line. Its source displacement
is the Abel integral of \(-R\); its scalar component includes
the full chord, Cartier and norm-root coefficients. The
theta-to-Cartier map and reciprocal in
\hyperref[iv:proof:K103:annulus]{the supplying annular construction}
give this Lie frame and carry every period column.
The full ordinary-to-cap arrow is
\begin{equation}\label{iv:k108:eq:ICAP.13}
\Phi_\alpha=\operatorname{Exp}
 (n \vartheta_\alpha f_\alpha+\vartheta_\alpha \upsilon_\lambda\delta+h_\alpha)
 I_{z_\alpha}.
\end{equation}
It retains the original source period \(\Pi\), line lattice
\(\Lambda\) and suspension integer \(j_{\alpha\beta}\).
On each overlap they satisfy
\begin{equation}\label{iv:k108:eq:ICAP.14}
\begin{aligned}
 \vartheta_\beta&=\vartheta_\alpha+j_0,\\
 f_\beta&=\Xi_*^{j_0}f_\alpha+\Pi_{\alpha\beta},\\
 h_\beta-\Xi_*^{j_0}h_\alpha
 &=-n \vartheta_\alpha\Pi_{\alpha\beta}
   +j_{\alpha\beta}\operatorname{Log}_\beta B_\lambda
   +\Lambda_{\alpha\beta}.
\end{aligned}
\end{equation}
Express the Lie vectors and all periods in the ordinary frame
through \(I_z\). For local frames
\(\varepsilon_\beta-\varepsilon_\alpha=g_{\alpha\beta}\delta\), solve
\(g_\beta-g_\alpha=g_{\alpha\beta}\) by the Cauchy operator below.
Then \(\varepsilon=\varepsilon_\alpha-g_\alpha\delta\) is global. The coordinate map
\(u\varepsilon_\alpha+v\delta\mapsto u\varepsilon+(v+u g_\alpha)\delta\)
has inverse subtracting \(u g_\alpha\), and transports every period.

Extend the reference cochain to \(h_\alpha^0\) on a fixed annulus.
In this transported frame let \(E_{\alpha\beta}\) be the
right-hand side of \eqref{iv:k108:eq:ICAP.14} minus
\(h_\beta^0-h_\alpha^0\). It vanishes at the reference.
For a fixed partition \(\chi_\beta\) and a larger
cutoff \(\chi\), equal to one on the smaller annulus, put
\begin{equation}\label{iv:k108:eq:cauchy}
 \begin{gathered}
 \psi_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},\qquad
 \omega=\bar\partial\psi_\alpha,\\
 h_\alpha=h_\alpha^0+\psi_\alpha
 -\frac1\pi\int\frac{\chi(w)\omega(w,s)}{q_\infty-w}\,dA(w).
 \end{gathered}
\end{equation}
Extend \(\chi\omega\) by zero before integrating. This is the
fixed linear Cauchy operator of
\hyperref[iv:proof:K103:annulus]{the reference-relative annular construction},
with the formula arguments \((\eta_\alpha,c_\lambda,\gamma_\alpha,D)\)
replaced by \((\vartheta_\alpha,\upsilon_\lambda,h_\alpha,\Xi)\).
The inverse substitution recovers the four formula arguments.
Write \(\mathcal T(E)\) for the last two terms of
\eqref{iv:k108:eq:cauchy}, and let \(\Delta\) denote the difference
of the cochains, references and residuals for height \(q_c\) and height
\(t-t_o\), in that order. Their full affine comparison is
\[
 \Delta h=\Delta h^0+\mathcal T(\Delta E).
\]
The forward cochain map adds this \(\Delta h\), and its inverse
subtracts the same cochain. Linearity follows
from the displayed finite sum and integral. The supplying proof gives
analytic dependence, the complete prescribed reference and finite
averaging with every integral column fixed. The full logarithms include
the scalar Lie displacement of multiplication by \(H^{1/m}\),
with inverse displacement for \(H^{-1/m}\).

Substitution of \eqref{iv:k108:eq:ICAP.14} into \eqref{iv:k108:eq:ICAP.13} proves the exact
sector squares
\begin{equation}\label{iv:k108:eq:ICAP.15}
\Phi_\beta=A_\lambda^{j_0}B_\lambda^{j_{\alpha\beta}}
                 \Phi_\alpha,\qquad
 \Phi_\alpha B_{\lambda,\mathrm{ord}}=B_\lambda\Phi_\alpha.
\end{equation}
For \(L_\alpha=n\vartheta_\alpha f_\alpha+
\vartheta_\alpha\upsilon_\lambda\delta+h_\alpha\), the inverse is
\begin{equation}\label{iv:k108:eq:annular-inverse}
 \Phi_\alpha^{-1}=I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
 =\operatorname{Exp}(-(I_{z_\alpha})_*^{-1}L_\alpha)I_{z_\alpha}^{-1}.
\end{equation}
The negative displacement acts first in the root Lie cover.
Conjugation by \(I_z\) proves the second expression. Both compositions
cancel to the identity in that cover and its period and suspension
quotients; their derivatives retain every normal and parameter column.
Every function extends on the source disc; the character,
norm sign and integral cochain remain fixed. In particular the
source-circle closing uses the original identity map.

\paragraph{Proper cap products with the common boundary.}
\phantomsection\label{iv:k108:part:product}
For the chosen cap and its quadratic reference, take a common
small source disc and a fixed scalar in their common strict
contraction range. In the compact source-line atlas choose
\(0<\rho_0<1\) such that
\(\|B_\lambda v\|\leq\rho_0^m\|v\|\) uniformly.
The full weighted norm
\[
 \|v\|'^2=\sum_{a=0}^{m-1}\rho_0^{-2a}\|\digamma^av\|^2
\]
is equivalent to the original norm on the compact source cut.
The change of norm on the punctured line and its inverse are
\[
 (p,v)\mapsto\left(p,\frac{\|v\|'}{\|v\|}v\right),\qquad
 (p,w)\mapsto\left(p,\frac{\|w\|}{\|w\|'}w\right).
\]
These are the weighted norm and reciprocal radial maps of
\hyperref[iv:proof:K103:product]{the primitive-cap construction},
under the dictionary \((J,\upsilon)=(\digamma,\rho_0)\) and its reverse.
Its finite-sum identity, applied to \eqref{iv:k108:eq:primitive}, is
\begin{equation}\label{iv:k108:eq:ICAP.16}
\|\digamma v\|'^2=\rho_0^2
 \left(\|v\|'^2-\|v\|^2+
        \rho_0^{-2m}\|B_\lambda v\|^2\right)
 \leq\rho_0^2\|v\|'^2.
\end{equation}
The full period-group map and its inverse are
\begin{equation}\label{iv:k108:eq:cyclic-group}
 \mathbb Z^2/\langle(m,-n)\rangle\longrightarrow\mathbb Z,\quad
 [(i,j)]\mapsto ni+mj,\qquad h\mapsto[(nh,0)].
\end{equation}
The two composites are proved in
\hyperref[iv:proof:K103:product]{the primitive-cap construction}
on these identical integral generators. Equation
\eqref{iv:k108:eq:primitive} realizes that group isomorphism by the
full maps \(A_\lambda,B_\lambda\). The same construction applied
through the preceding source identity and norm dictionary gives
the proper smooth cap family with boundary over the full disc,
its free cyclic quotient and its free physical circle.

Prescribe the same product on the common original ordinary
infinity annulus for both caps, using its complete source and
point-line frames. Pull its boundary horizontal field into
each cap by the full derivative of its own \(\Phi_\alpha\).
Extend relatively by a partition, average over the physical
circle, and integrate along radial segments of the parameter
disc. Compactness supplies these flows over that disc.
The reversed radial path and reversed time-dependent flow give
its inverse. Thus each cap has a product with exactly the prescribed
common boundary product. The full tangent and
physical-line maps travel with the flows. Since the families
and their reference cochains extend over the disc, the source
circle has identity closing, with precisely the root and
sector words \eqref{iv:k108:eq:ICAP.15}.

\paragraph{Signed meridians and the sphere reference.}
\phantomsection\label{iv:k108:part:meridians}
The two capped families have the same ordinary source,
point line, selected height and fan on their common exterior.
In the same original ordinary source basis their meridian
maps and their integral comparison are
\begin{equation}\label{iv:k108:eq:ICAP.17}
\begin{gathered}
 C_{m,n}=\begin{pmatrix}m&1\\n&0\end{pmatrix},\qquad
 C_{m,n}^{-1}=\begin{pmatrix}0&n\\1&-mn\end{pmatrix},\\
 T_{m,n}=\begin{pmatrix}n&0\\2-mn&1\end{pmatrix},\qquad
 T_{m,n}^{-1}=\begin{pmatrix}n&0\\m-2n&1\end{pmatrix},\\
 C_{m,n}T_{m,n}=\begin{pmatrix}2&1\\1&0\end{pmatrix}=C_{2,+}.
\end{gathered}
\end{equation}
Direct multiplication uses \(n^2=1\); the determinants
retain the norm sign. These are the complete signed meridian
arrows of \eqref{iv:k104:eq:HC.27}, including its quadratic
specialization, in \cref{night:P3K.104},
on the identical ordinary generators of \eqref{iv:k108:eq:ICAP.15}.

The sphere reference is the E6-B \((a,b)=(6,1)\) sector
of \cref{night:P3F.41}, with this same reduced cap and norm.
Start at a small positive real \(s_*\) and its negative
\(w_*\in(-\sqrt{3/2},-1)\). Use the real arc
\[
 w(u)=(1-u)w_*-u\sqrt{3/2},\qquad 0\le u\le1,
 \qquad u=\frac{w_*-w}{w_*+\sqrt{3/2}}.
\]
The source functions along it are
\[
 r=\frac{3-2w^2}{(w^2-3)^2},\qquad
 t_c=\frac{w^2-1}{(w^2-3)^3}.
\]
In the interior \(0<r<1/4\); the selected \(t_c<0\) is simple
and distinct from the fixed and other finite discriminant roots.
The endpoint is \(r=0,t_c=-4/27\).
The complete source, Cartier, root and reference maps in
\hyperref[iv:proof:K96:ordinary]{the ordinary filling} and
\hyperref[iv:proof:K98:orbit]{the marked orbit construction}
extend along a finite cover of this compact arc, including the
unselected type III fibre at the endpoint. They retain the
actual \(M_6\), translation and selected Hom coefficient.

Choose a positive scalar multiple \(\iota\lambda\), \(0<\iota\le1\),
uniformly contracting on that compact cover. The interval maps use
\(\lambda_u=((1-u)+u\iota)\lambda\) and
\(R_u=((1-u)+u\iota)^{1/m}R_\lambda\). The full annular scalar term
and reference cochain travel by the same fixed Cauchy operator;
the primitive contraction stays strict on this interval.
The quotient horizontal flows along the arc carry the reference
sphere to the chosen fibre. Their inverses follow the reversed
source path and reversed scalar interval, returning to the exact
scalar in the theorem. Every finite character and integral
reference column is preserved.

The relation-basis map \eqref{iv:k108:eq:ICAP.17} leaves the original physical
circle and its line unchanged. On the identical selected
Hopf boundary its Euler restriction in the basis
(fixed sphere, complex meridian) is \((0,-1)\), through
the tautological line of the held-Cox product. The actual
orbit-cap and conifold restriction matrices are respectively
\begin{equation}\label{iv:k108:eq:ICAP.18}
\begin{pmatrix}0&-1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&0\\-1&-1\end{pmatrix}.
\end{equation}
The first matrix is its own inverse. The second has kernel
\(\mathbb Z(1,-1)\) and cokernel \(\mathbb Z[(1,0)]\).
They are the restrictions of the actual boundary bundle maps in
\hyperref[iv:k104:part:orbit]{the orbit construction}: the
complement Euler class restricts to \((0,-1)\), the ordinary
cap class to \((1,0)\), and the conifold cap class to \((0,1)\).
The conifold global Euler class is \((\Omega_{\rm ext},-b_{\rm mer})\),
where \(\Omega_{\rm ext}=c_1(M|_{\rm ext})\); this is the
displayed primitive kernel vector.

For the row vector \(\sigma=(\sigma_1,\sigma_2)\in\mathbb C^2\),
the source contraction there is the rank-one matrix
\((\sigma,Z)\mapsto
\left(\begin{smallmatrix}\sigma_1&\sigma_2\\Z\sigma_1&Z\sigma_2\end{smallmatrix}\right)\).
Its two ruling charts, their inverse localizations, and the full
polar map \(K\mapsto(K(K^*K)^{-1/2},(K^*K)^{1/2})\)
from \(\operatorname{SL}_2(\mathbb C)\) to
\(\operatorname{SU}(2)\times\{\Psi>0:\det\Psi=1\}\),
with inverse \((\Gamma,\Psi)\mapsto\Gamma\Psi\), give the same smoothing
and physical Hopf boundary here through the identity on this
common selected source chart. The determinant-one level is
obtained from the smoothing by the transpose and nonzero scalar
map, with reciprocal inverse, specified in that orbit proof.
Thus its primitive Hopf/Gysin maps and unknotted-sphere argument
apply in the retained complex meridian orientation for both signs. The \hyperref[iv:k106:part:cox-link]{Cox common-link maps} and
\hyperref[iv:k106:part:canonical-word]{their basis-fan transports} carry
the same oriented homotopy-sphere property through each
finite selected-fan replacement.

\paragraph{The two characteristic integrals.}
\phantomsection\label{iv:k108:part:characteristic}
Write \(\Omega=c_1(M)\) for the physical Euler class.
On each physical cap quotient choose its line and tangent
connections pulled back from its five-dimensional body,
agreeing with the prescribed collar connection. After taking
the product with the parameter circle, each of \(\Omega^3\)
and \(p_1\Omega\) vanishes: all its coefficients pull back from
that five-dimensional body. Choose identical connections
on the common exterior. The complete \(\Phi_\alpha\)
line arrows and tangent derivatives match them on the
glued collars, including their boundary transgressions.
The completed characteristic integrals are therefore equal
separately for the two cap choices.

The selected fixed tube and the physical Hopf completion
of \cref{night:P3K.68} are disjoint from this infinity
replacement. They retain the full quaternion, selected height and cap clutch.
On the nonzero physical line the Hermitian map is
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle}.
\]
The metric is linear in its second argument. A nonzero functional
with Riesz vector \(a\) has inverse image \(a/\|a\|^2\).
Thus \(D_M(cv)=c^{-1}D_M(v)\) and the dual line has opposite
Euler class. The spinor map and inverse are
\((a,b)\mapsto(\bar b,-\bar a)\) and
\((a,b)\mapsto(-\bar b,\bar a)\), carried by the full
Cartier-to-Cox frame arrow of \cref{night:P3K.68}.

For the same return \(f\) and line lift \(\widetilde f\),
the physical positive torus has seam \((y,1)\sim(fy,0)\);
Jin's written torus has seam \((y,0)\sim(fy,1)\).
The maps \([y,t]\mapsto[y,1-t]\) and \([v,t]\mapsto[v,1-t]\),
each its own inverse, carry these seams exactly. They preserve
the physical line and reverse the parameter orientation, so both
odd integrals change sign together. The two cap choices use the
same \hyperref[iv:k68:part:physical-transfer]{physical inverse-clutch map}.
Hence the equalities above use the same physical Jin
\((k,\ell)\) coordinates as in
\hyperref[iv:k106:part:integer-pair]{the initial characteristic-pair calculation}.

\paragraph{Every basis fan and the second marking.}
\phantomsection\label{iv:k108:part:fans}
The actual comparison carries the \hyperref[iv:k106:part:integer-pair]{initial physical pair} \((47,-4)\)
and its native pair \((-1,48)\) to every cap in the stated
scope. On a signed vertical fan, the character and period maps are
\[
 \begin{gathered}
 \chi_j(Z,V,q_c)=(Z,Z^{-j}V,q_c),\quad
 \chi_j^{-1}(Z,V',q_c)=(Z,Z^jV',q_c),\\
 h_j=hB^j,\quad B_j=B,\quad h=h_jB_j^{-j}.
 \end{gathered}
\]
Their full units and derivatives are those in
\hyperref[iv:k106:part:vertical-source]{the vertical source,
line, tangent and normal comparison}.
With \(g=P^{-1}\) and \(Q(q_c,s)=q_c\kappa(q_c,s)\), its
source equation is \(Q(q'_c,s)=Q(q_c,s)g(q_c,s)^j\).
The inverse equation recovers \(q_c\); the suspension-cover
correction is \([g(q'_c,s)/g(q_c,s)]^{\gamma_j}\), with reciprocal
at that recovered point. Its logarithm is the periodic branch
zero at \(q_c=0\). Thus these are the same maps on the common
exterior and selected tube. The preceding separate
characteristic comparison therefore gives the two vertical
pairs in the statement, before reduction modulo 28.

The actual ordinary double and its complete variation and
derivative seed remain those in
\hyperref[iv:k106:part:vertical-pair]{the vertical-pair assembly}
and \eqref{iv:k106:eq:AFI.15}. For a unimodular basis \(W\), the character map is
\[
 \chi_W(Z,V,q_c)=
 (Z^{(W^{-1})_{11}}V^{(W^{-1})_{12}},
  Z^{(W^{-1})_{21}}V^{(W^{-1})_{22}},q_c).
\]
Its inverse uses the rows of \(W\); the period columns are
\(h^{W_{1i}}B^{W_{2i}}\), recovered by \(W^{-1}\).
Every full source and line unit has these same integer powers.
On the infinity annulus use \(\Phi_\alpha\chi_W^{-1}\) and
on the cap use the identity. Their full square and inverse are
\begin{equation}\label{iv:k108:eq:fan-cap}
 \begin{gathered}
 (\Phi_\beta\chi_W^{-1})\chi_W
   =A_\lambda^{j_0}B_\lambda^{j_{\alpha\beta}}\Phi_\alpha,\\
 (\Phi_\alpha\chi_W^{-1})^{-1}=\chi_W\Phi_\alpha^{-1}.
 \end{gathered}
\end{equation}
This retains every coefficient, character and integral column;
the derivative equality carries all normal and parameter jets.
Each nonvertical flop lies in the unchanged selected tube.
Its two ruling arrows, reciprocal coefficient maps, recovered-height
inverse, common Cox link, native product and complex reset are the
\hyperref[iv:k106:part:canonical-word]{complete fan-word maps}.
In particular the link map
\((y,q_H)\mapsto(q_H^{-1}yq_H,q_H)\) has inverse
\((y',q_H)\mapsto(q_Hy'q_H^{-1},q_H)\).
Both extend over the same ball, and \eqref{iv:k108:eq:ICAP.15} carries their
common exterior to each infinity cap. Induction
along the finite canonical fan word thus gives the same
integer return on every prescribed basis fan. In particular
the twenty-eight actual words from \(T_0\) realize all
twenty-eight classes for each reduced cap and each norm sign.

At \(w=-1\) the original unit-\(+1\) Tate coordinate is
the displayed \(Z_w\). At \(w=+1\) the full source and
point-line arrow is
\begin{equation}\label{iv:k108:eq:ICAP.19}
(Z,V)\longmapsto(Z^{-1},P^6V),
 \qquad\text{followed by its actual target period to }(Q/Z,V).
\end{equation}
Here \(P,Q\) are the original source Tate functions. The first
inverse is \((Z',V')\mapsto((Z')^{-1},P^{-6}V')\), with \(P\)
evaluated at the recovered source point. In the target marking
the point is \(P^{-1}\) and its source period has line multiplier
\(P^{-6}\); that period gives the displayed \((Q/Z,V)\).
Its inverse is \((Z',V')\mapsto(Q/Z',V')\) at the reflected
parameter, where \(Q\) is unchanged. The full theta identity and
both Cartier factors in
\hyperref[iv:k106:part:ordered-markings]{the ordered-marking comparison}
carry these maps before and after the line quotient.
On height-one rays the character substitution is
\((x,y,h)\mapsto(h-x,y,h)\). It is involutive and carries
\(T_j\) to \(T_{1-j}\) with the original period translations.
This is the reflection \(J\) on the entire fan. Both positive
marked \(w\)-meridians have degree one over \(s\), as
shown by the \hyperref[iv:k106:part:source]{original-source map}. Writing \(W\) for the chosen lattice basis, the return on the
positive marking is consequently the algorithm on \(JW\), with
vertical value \(S_{1-j}\), and its full twenty-eight-class
image is carried by this same explicit reflection.
\end{proof}

\subsection{Order-three returns with good caps}\label{iv:sec:k107-remainder}

\begin{theorem}[Order-three returns with good caps]\hypertarget{tag-02TD}{}\label{night:P3K.107}
\StatementRecord{night:P3K.107}{proved}{02TD}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.103}, \SeriesRef{iv:correction:P3K.23}, \SeriesRef{iv:correction:P3K.29}, \SeriesRef{iv:correction:P3K.31}, \SeriesRef{iv:correction:P3K.50}, \SeriesRef{night:P3K.51}, \SeriesRef{iv:correction:P3K.52}, \SeriesRef{night:P3K.55}, \SeriesRef{iv:correction:P3K.57}}

Use the marked \(E_6\) source and point line
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 s=\tfrac14-r,\qquad M_2=\mathcal O([2G]-[O]).
\]
Here \([2G]\) is the doubled section. The suspension is the 
three chronological translations by \(-G\), hence the source step
\(-3G\), with its full selected Hom section. Explicitly, for
\(T(p)=p-G\), use
\[
 f_2=\frac{y-t-x/2}{x-s},\qquad
 B_{2,3}(p)=f_2(p)f_2(T^3p)f_2(Tp)^2f_2(T^2p)^2,
 \qquad B_{\rm sel}=\frac{q}{t^3}B_{2,3}.
\]
The selected source zero and its marking are
\[
 \begin{gathered}
 \rho^2=1-3r,\qquad \rho\text{ near }\tfrac12,\qquad
 t_c(s)=\frac{1-3\rho^2+2\rho^3}{27},\\
 t_c(0)=\tfrac1{54},\qquad q=t-t_c(s),\qquad
 P_{\rm sel}(0)=e^{-2\pi i/3}.
 \end{gathered}
\]
Use every good cap \(m=3l\), \(l\ge1\), either primitive
norm \(n=\pm1\), each finite character and the complete
prescribed annular reference. Fix the original nonzero scalar
\(\lambda_0\) in the common strict-contraction range described
below. Traverse one positive original \(s\)-circle with its 
identity source closing, full root closing and original physical
circle.

For the initial fan and every vertical selected fan
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\),
the physical Jin completion and the native normal product have
\[
 (k_M,\ell_M)=(-3,-12),\qquad (\mu,\nu)=(-3,0),\qquad A_M=0.
\]
Here \(k_M=\langle x^3,[M_f]\rangle\),
\(\ell_M=\langle p_1(TM_f)x,[M_f]\rangle\),
\(x=c_1(M)\), and \(M\) is the original nonzero-vector physical
line of \cref{night:P3K.68}. The native pair is obtained through the explicit
held-quaternion and physical-line map in the proof.

For any selected lattice-basis fan \(P\in\mathrm{GL}_2(\mathbb Z)\),
put \((x,y)^t=P^{-1}(0,1)^t\) and \(S=x^2+xy+y^2\). The complete
directed fan construction has integer path sum and oriented
sphere class
\[
 A(P)=-\frac38(S-1)(S-3),\qquad
 [\Sigma(P)]=[A(P)]_{28}\in\Theta_7=\mathbb Z/28.
\]
Its exact image is
\[
 \{0,3,4,5,7,10,11,12,14,17,18,19,21,24,25,26\}.
\]
Every class is attained by an explicit determinant-one basis whose
native word and every intermediate product are given by the
directed algorithm below.
The construction carries all original source, point-line, normal,
cap, finite-character, reference and closing arrows for every
stated good cap and fan.

\end{theorem}
\begin{proof}
On annular sectors write \(\varpi_\alpha=s_\alpha\), with inverse
\(s_\alpha=\varpi_\alpha\); on the infinity cut write
\(\varpi_\infty=s_\infty\), with inverse
\(s_\infty=\varpi_\infty\). These are identity maps on the logarithm
coordinate \(\log q_\infty/(2\pi i)\). The source coordinate
\(s=1/4-r\) is unchanged. All the following coefficient functions
are evaluated at the displayed source point, including the inverse maps.

The source-coordinate and point-line constructions below keep the full
Tate derivative, the six chronological Miller factors and both signed
good-cap actions. The common refinement has \(1236\) regular cones;
its three endpoint fillings have \(13465\), \(1284\) and \(1501\)
regular cones. Their full parent maps and inverse coefficient columns
are used to calculate every fixed stratum.

The closed generic and compact corner strata contribute \((-3,24)\).
The six lower/reference doubles contribute \((6,-12)\), through the
point/O modules, order-three boundary character and cube divisor
\(6F-2C_1-C_2\). The complete inner pair is therefore \((3,12)\).
The source/root/cap square and the oriented outer interval map give
\((-3,-12)\). The same boundary products prove the comparison for all
stated good caps and vertical fans. Finally the directed ruling maps
and their normal resets give every lattice-basis fan and the complete
sixteen-class image.

The supplying normal-link and Stokes maps are those of
\cref{night:P3K.57} and
\hyperref[iv:proof:K99:E102]{the weighted normal-link calculation}.
The physical dual line, Hopf cap and inverse clutch are the explicit
maps of \cref{night:P3K.68}. The source interval to the sphere
reference is carried by \cref{night:P3F.41,night:P3K.95,night:P3K.96}
with the complete source and point-line maps displayed below.

\paragraph{The selected nodal source.}\label{iv:k107:part:selected-source}

Let \(\rho^2=1-3r\), with \(\rho\) near \(+1/2\). The selected node is
\[
 t_+=(1-3\rho^2+2\rho^3)/27,
\]
which equals \(1/54\) at \(s=0\). Its double \(x\) root and remaining simple root are
\[
 e=(2\rho+1)(\rho-1)/9,\qquad f=-(1-\rho)^2/9.
\]
On the nodal cubic \(y^2=(x-e)^2(x-f)\), the normalization map is
\[
 \zeta\longmapsto(x,y)=(\zeta^2+f,\zeta(\zeta^2+f-e)).
\]
Its inverse off the node is \(\zeta=y/(x-e)\), and its two node
preimages are \(\zeta=\pm d\), where \(d^2=e-f\). Indeed
\(\zeta^2=x-f\) makes this a finite integral extension of the
coordinate ring with the same fraction field; the smooth polynomial
ring in \(\zeta\), completed by its point at infinity, is its
integral closure. For the marked section
\(\zeta_G=(1-\rho)/3\) and
\(d^2=-\rho(1-\rho)/3\). The multiplicative coordinate is
\(P=(\zeta_G-d)/(\zeta_G+d)\), with inverse
\(\zeta_G=d(1+P)/(1-P)\), in the chosen node order.
At \(\rho=1/2\) it is a primitive cube root (the stated order gives
\(\exp(-2\pi i/3)\)). It is a nonzero analytic unit around this parameter
circle, of winding zero. The selected Tate node remains nondegenerate, and its source period
unit extends there. The full point-line multiplier is calculated below.

For the elementary Cartier comparison, put
\(U=y-t-x/2\) and \(V=y+t+x/2\). The source equation gives
\(UV=y^2-(t+x/2)^2=x^2(x-s)\), with \(s=1/4-r\).
Thus
\[
 f_{2,G}=\frac{U}{x-s},\qquad r_2=f_{2,G}^{-1}
       =\frac{x-s}{U}=\frac{V}{x^2}.
\]
The divisor of \(r_2\) is \([2G]+[O]-2[G]\). Multiplication by \(r_2\)
identifies the canonical meromorphic frames of
\(\mathcal O([2G]-[O])\) and \(\mathcal O([G]-[O])^{\otimes2}\);
the inverse multiplies by \(f_{2,G}\). Their Cartier divisors give
the corresponding everywhere defined line-module maps. The full
chronological Miller compositions use these two arrows.

\paragraph{The full two-parameter Tate map.}\label{iv:k107:part:tate}

This section concerns the smooth source annulus near the unselected
fibre. Its extension to the ordered model includes the Cartier
factors below. Define the analytic Tate parameter \(Q\) by the
inverse of the Tate \(j\)-series, with its branch tending to zero.
The original Weierstrass invariants are
\begin{equation}
 c_4=16(r^2-3t),\quad
 c_6=-64r^3+288rt-864t^2,\quad
 \Delta_{\rm W}=-16t^2
       \{r^2(4r-1)+(4-18r)t+27t^2\}.             \label{iv:k107:eq:E81.1}
\end{equation}
Here \(\Delta_{\rm W}\) denotes the displayed Weierstrass discriminant.
The symbol \(\Delta\) denotes the Miller polynomial in
\hyperref[iv:proof:K99:E73]{the central Cartier line}. Since \(c_4\) is a unit, the inverse series is analytic
and
\[
 Q=t^2(t-t_-(s))\,u_Q(s,t),\qquad u_Q(0,0)\ne0.
\]
This follows from \cref{iv:k107:eq:E81.1} and the simple unselected discriminant
branch \(t_-(0)=0,\ t_-'(0)=-1/2\); the other discriminant
branch remains the selected node.

Let \((x_{\rm T},y_{\rm T})\) be the Tate Weierstrass
coordinates, with
\(y_{\rm T}^2+x_{\rm T}y_{\rm T}
 =x_{\rm T}^3+a_4(Q)x_{\rm T}+a_6(Q)\).
Write \(E_4(Q),-E_6(Q)\) for their invariants and choose
the analytic unit \(a\), \(a(0,0)=1\), with
\(a^4=c_4/E_4(Q)\). The equality of \(j\) and the value
at the origin give \(a^6=c_6/(-E_6(Q))\).
The complete Weierstrass map is
\begin{equation}
 x=a^2(x_{\rm T}+1/12)-r/3,\qquad
 y=a^3(y_{\rm T}+x_{\rm T}/2).                  \label{iv:k107:eq:E81.2}
\end{equation}
The inverse is
\[
 x_{\rm T}=a^{-2}(x+r/3)-1/12,\qquad
 y_{\rm T}=a^{-3}y-x_{\rm T}/2.
\]
The forward Jacobian is \(a^5\), a unit. These are inverse source
isomorphisms on the stated affine charts. The later notation
\(a_T\) denotes this same analytic unit: \(a_T=a\), with inverse
notation \(a=a_T\).

In the nodal Tate chart \((Z,W)\), \(Q=ZW\), the convergent
Tate series give
\[
 x_{\rm T}=Z+W+O((Z,W)^2),\qquad
 y_{\rm T}=-W+O((Z,W)^2).
\]
Their Jacobian is minus one, so they have an analytic inverse.
Apply that inverse to the section \(G=(0,t)\), and
define \(P=Z(G)\). Direct differentiation of \cref{iv:k107:eq:E81.2} at \(t=0\)
gives the full leading coefficient
\begin{equation}
 \frac Pt\bigg|_{t=0}
       =\frac{1+2\sqrt r}{16r^2},
 \quad
 \frac{W(G)}t\bigg|_{t=0}
       =\frac{1-2\sqrt r}{16r^2}.               \label{iv:k107:eq:E81.3}
\end{equation}
The square root is the one near \(1/2\). Consequently
\[
 R=\frac{Q}{P^2}=\frac{W(G)}P
\]
is analytic on the full bidisc, and
\begin{equation}
 R(s,0)=\frac{1-2\sqrt r}{1+2\sqrt r},\qquad
 P=2t+\text{higher terms},\quad
 R=s+2t+\text{higher terms}.                    \label{iv:k107:eq:E81.4}
\end{equation}
The last \(t\) derivative also follows from the exact identity
\(P^3=Q\) on \(s=0\): the section has order three,
and the valuations \(\operatorname{ord}_tP=1\),
\(\operatorname{ord}_tQ=3\) select precisely that period.
Thus \((P,R)\) has Jacobian two in \((t,s)\) and is an
analytic coordinate system. The inverse functions use
the original \(s,t\); in particular
\begin{equation}
 Q=P^2R,\qquad R-P=s\,u_s(P,R),\quad u_s(0,0)=1.
 \label{iv:k107:eq:E81.5}
\end{equation}
All later appearances of \(s,t,q\) use these inverse
functions.

Use the convergent theta product
\[
 \Theta_Q(Z)=(1-Z)\prod_{\nu\ge1}
                       (1-Q^\nu Z)(1-Q^\nu/Z),
 \qquad f_P(Z)=\frac{\Theta_Q(Z/P)}{\Theta_Q(Z)}.
\]
Its exact identities give \(f_P(QZ)=P f_P(Z)\). The
meromorphic point-line section of \(M_1\) is
represented by \(f_P\). Thus multiplication by the full
Weierstrass Miller function \(f_2\), covering \(Z\mapsto
P^{-1}Z\), has Tate coefficient
\begin{equation}
 \eta=f_2(Z)\frac{f_P(P^{-1}Z)}{f_P(Z)}
      =a\,\Theta'_Q(1)
                  \frac{\Theta_Q(P^2)}{\Theta_Q(P)^2}.
 \label{iv:k107:eq:E81.6}
\end{equation}
The first expression is a holomorphic function on the compact
smooth elliptic fibre with no divisor, hence is constant.
Its exact value follows at \(O\) from
\(f_2=-\tau^{-1}+O(1)\), \(\tau=-x/y\), and
\((Z-1)/\tau=a\) in \cref{iv:k107:eq:E81.2}. The theta inversion identity
\(\Theta_Q(Z^{-1})=-Z^{-1}\Theta_Q(Z)\) gives the displayed
sign.

Every factor in the right side of \cref{iv:k107:eq:E81.6} extends as a unit
in \((P,R)\). For example the potentially nontrivial first
factor of \(\Theta_Q(P^2)\) is \(1-Q/P^2=1-R\);
all later factors and all factors of \(\Theta_Q(P)\)
are units as well. The derivative \(\Theta'_Q(1)\) is a
unit with value minus one. In particular \(\eta(0,0)=-1\).

For the six-point comparison on this same source, put
\(D_a=[aG]-[O]\), \(M_a=\mathcal O(D_a)\),
\(r_2=f_2^{-1}\) and \(r_6=(f_{3,G}^2f_{2,3G})^{-1}\).
The complete three-point factor is
\[
 f_{3,G}=\frac{s x(y-t-x/2)}{s(y+t+x/2)-(s+2t)x}.
\]
Its point has
\(x_3=2t(2t+s)/s^2\), \(y_3=-t-\psi x_3\),
\(\psi=-2t/s-1/2\). With
\(\lambda_3=(3x_3^2+2rx_3+t)/(2y_3)\) and
\(x_6=\lambda_3^2-r-2x_3\), the entire tangent-over-vertical factor is
\[
 f_{2,3G}=\frac{y-y_3-\lambda_3(x-x_3)}{x-x_6}.
\]
These are the meromorphic Cartier maps of
\hyperref[iv:proof:K99:E66]{the full three-point Miller construction}
and \hyperref[iv:proof:K99:E68]{the transported six-point lift},
with their full vertical divisors. The exact coefficient
\(\chi=r_6/r_2^3\) maps \(M_6\) to \(M_2^{\otimes3}\)
in their canonical meromorphic frames; its inverse multiplies by
\(r_2^3/r_6\). Its divisor is \(D_6-3D_2\). Transporting the
six-point one-step lift by this arrow gives
\[
 \chi(Tp)B_6(p)\chi(p)^{-1}
   =[f_2(p)f_2(Tp)]^3.
\]
Thus both source translations and every coefficient in this
comparison are explicit. The three-step lift on \(M_2\)
is constructed by its three chronological factors below.
In the six-point canonical rational coefficient \(v\), its full
meromorphic Tate frame is
\begin{equation}
 V_{\rm T}=Z^{-3}f_P(Z)^6 r_6(p)\,v.            \label{iv:k107:eq:E81.7}
\end{equation}
Its horizontal divisor is exactly the marked divisor
\((6G)-(O)\), since the \(6D_1\) factors cancel by the
typed Miller arrow. In the ordered-model extension the
frame comparison is \(s\Delta V_{\rm T}\);
both the parameter factor and the two Miller fibres
are included as in \hyperref[iv:proof:K99:E73]{the central Cartier line} in the frame \cref{iv:k107:eq:E81.7}.
They are base functions and cancel only in the following
source/target coefficient ratio.

Direct substitution into the source period and the
map \eqref{iv:eq:K99:E68-1} gives their complete Tate actions
\begin{equation}
\begin{aligned}
 h:(Z,V_{\rm T})&\longmapsto
                     (QZ,R^{-3}V_{\rm T}),\\
 B:(Z,V_{\rm T})&\longmapsto
                     (P^{-1}Z,\lambda q\,K V_{\rm T}),\\
 K&=(P/t)^3\eta^6 .
\end{aligned}                                                   \label{iv:k107:eq:E81.8}
\end{equation}
The same equations hold in \(s\Delta V_{\rm T}\).
Here \(K\) is a full nonzero analytic unit with \(K(0,0)=8\);
the selected height \(q=t-t_{\rm selected}(s)\) remains
the original one. \cref{iv:k107:eq:E81.7,iv:k107:eq:E81.8} identify the annular
line and both period generators, including every base
factor, with the ordered-resolution calculation.

More explicitly, on the common source chart \eqref{iv:eq:K99:E75-1} their
coefficient comparison is exactly
\begin{equation}
       s\Delta V_{\rm T}
          =\frac{Z^{-3}f_P(Z)^6}{x^3}\,\xi .     \label{iv:k107:eq:E81.10}
\end{equation}
The full \(r_6\) factors cancel in this equation by their
types. Both \(s\Delta\) and the \(x\)
divisor occur in the two definitions.
This is the common-exterior arrow between the Cox multiplier
\(8\lambda q\) and the Tate multiplier \(\lambda qK\).

On \(s=0\), the three-step \(f_2\) coefficient is
\(-2t\). Reindexing its three Tate translations by \(h\)
therefore gives \(P\eta^3=-2t\). Hence
\begin{equation}
 K|_{s=0}=4P/t,\qquad
 hB^3|_{s=0}:(Z,V_{\rm T})\longmapsto
                    (Z,(4\lambda q/t)^3V_{\rm T}).             \label{iv:k107:eq:E81.9}
\end{equation}
This recovers the exact central norm wall of \hyperref[iv:proof:K99:E78]{the central norm computation} through a
\mbox{source/Cartier/period} morphism.

\paragraph{The point line and all signed good caps.}\label{iv:k107:part:source}
Use the \(E_6\) source
\[
 y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=1/4-r,
\]
the point line \(M_2=\mathcal O(2G-O)\), and the 
suspension by \(-3G\). The selected node is the ordered node near
\(t=1/54\), with the same \(\rho\) near \(+1/2\) as \cref{night:P3K.99}.
The source loop is the full positive \(s\) meridian. The full good-cap
comparisons and local periods are constructed on that same source disc.

\paragraph{The six chronological Miller factors.}\label{iv:k107:part:miller}

Put \(T(p)=p-G\),
\begin{equation}
 f_2=\frac{y-t-x/2}{x-s},\qquad r_2=f_2^{-1}.
                                                        \label{iv:k107:eq:OG.1}
\end{equation}
The point-to-tensor arrow is
\(r_2:M_2\longrightarrow M_1^{\otimes2}\) in the canonical
meromorphic frames, with its Cartier module generators on
the marked sections. Its one-step lift covering T has coefficient
\(f_2(p)f_2(Tp)\). The chronological triple composition is
\begin{equation}
 B_{2,3}(p)=f_2(p)f_2(T^3p)f_2(Tp)^2f_2(T^2p)^2,
\qquad
 B_{\rm sel}^{(2,3)}=\frac{t-t_c(s)}{t^3}B_{2,3}.
                                                        \label{iv:k107:eq:OG.2}
\end{equation}
These are the full maps \eqref{iv:eq:K96:EX1}--\eqref{iv:eq:K96:EX2} of \cref{night:P3K.96}, with all six tangent-over-vertical
factors included. The base multiplier has its selected zero
\(q=t-t_c(s)\).

On \(s=0\) the section \(G\) has order three. Put
\(A_*=y-t-x/2\), \(B_*=y+t+x/2\). The exact source equation
gives \(A_*B_*=x^3\). The two chord maps \(p-G\)
and \(p+G\) give the three coefficient functions
\[
 f_2(p)=A_*/x,\qquad f_2(Tp)=-B_*/x,\qquad
 f_2(T^2p)=2t/x.
\]
For the last equality, the coordinate of \(p+G\) is
\(x''=t(x+2t-2y)/x^2=-2tA_*/x^2\). Its coefficient is
\(x^2/A_*-A_*/x-1=(B_*-A_*)/x-1=2t/x\).
Thus the chronological norm is exactly \(-2t\) as a rational
map, with its extension between the indicated Cartier modules.
Therefore, in the genuine point Hom module,
\begin{equation}
 B_{2,3}=4t^2,\qquad B_{\rm sel}^{(2,3)}=4q/t
                       \quad(s=0).                       \label{iv:k107:eq:OG.3}
\end{equation}
Here its source translation is the identity \(T^3=1\).
The coefficient remains a function of the original base t.

\paragraph{The good root and Cartier correction.}\label{iv:k107:part:good-root}

For \(m=3l\), \(l\ge1\), the complete source/root arrow is
\begin{equation}
 q_\infty=z^{3l},\quad x_0=z^{4l}X,\quad y_0=z^{6l}Y,
 \qquad
 Y^2=X^3+r z^{2l}X^2+z^lX+1,
                                                        \label{iv:k107:eq:OG.4}
\end{equation}
with \(G'=(0,1)\),
\(2G'=(s z^{2l},-1-(s/2)z^{3l})\). Its original affine
coordinates are \(t=z^{-3l},x=z^{-2l}X,y=z^{-3l}Y\).
The cubic discriminant is nonzero at \(z=0\), where the source is
the smooth elliptic curve \(Y^2=X^3+1\). It is a smooth proper
elliptic family jointly over the small \((s,z)\) bidisc.
The deck is
\[
 D(z,X,Y)=(\zeta_mz,\zeta_m^{-4l}X,Y).
\]
Every \cref{iv:k107:eq:OG.1} factor has the full scaling
\(f_{2,\rm old}=z^{-l}f'_2\). Hence
\begin{equation}
 B_{2,3,\rm old}=z^{-6l}B'_{2,3},\qquad
 B_{\rm sel}'=h B'_{2,3},\qquad
 h=1-t_c(s)z^{3l}.
                                                        \label{iv:k107:eq:OG.5}
\end{equation}
On the central good curve the three factors, in their
chronological order, are
\[
 \frac{Y-1}{X},\qquad-\frac{Y+1}{X},\qquad\frac2X.
\]
Their product is \(-2\) by \(Y^2-1=X^3\), so
\(B'_{2,3}=4\) at \(z=0\). At \(s=0\), \cref{iv:k107:eq:OG.3} and the exact
scaling in \cref{iv:k107:eq:OG.5} also give \(B'_{2,3}=4\) for every z.
The two central coefficient restrictions are therefore the same
full map, with coefficient \(4h\). Horizontal factors are the
typed Hom divisors of \cref{iv:k107:eq:OG.2}; these restrictions give zero order
at both parameter divisors. On the smooth good-root source the
height-one valuation argument extends the map and its reciprocal
jointly through their intersection.

Put \(u=z^l\). The intermediate quotient is the minimal
cubic root
\[
 Y^2=X^3+ru^2X^2+uX+1,\qquad q_\infty=u^3.
\]
Its three fixed sections have the quotient lattice
\(\mathbb Z^2+\mathbb Z(2,1)/3\), in coordinates of weights
\((w,u)=(2,1)\). At \(2G'\), take \(w=X-su^2\); at O,
take \(w=-X/Y\). Both weights are exact. The two primitive
resolution rays are \((2/3,1/3),(1/3,2/3)\). The strict-section
support function on these quotient charts is
\(h(v_w,v_u)=\max(v_w-2v_u,0)\). Its pullback differs from
the full root section by \(\min(v_w,2v_u)\), and in the full
z-root by \(\min(v_w,2l v_z)\). Thus, writing \(E_P,E_O\)
for these sums on the common regular graph,
\begin{equation}
       \beta^*N_2=\pi^*M_2+E_P-E_O,
       \qquad N_2=\mathcal O(2G'-O).                    \label{iv:k107:eq:OG.6}
\end{equation}
The coefficient map is the quotient of the monomial Cartier
generators on each displayed cone. This is the full \eqref{iv:k96:eq:EX.14} graph of \cref{night:P3K.96}
and its line correction, now over the s disc through zero.
The two marked sections remain distinct: at \(z=0\) they are
\((0,-1)\) and O. All generators and their proper graph maps
are holomorphic over that disc.

\paragraph{The full chord lift and its norm.}\label{iv:k107:part:root-lift}

The exact formal coordinate of \(Q'=3G'\) is
\begin{equation}
 \tau(Q')=z^{2l}
 \frac{-2s(2+s z^{3l})}
 {8+6s z^{3l}+(s^2-s^3)z^{6l}}.
                                                        \label{iv:k107:eq:OG.7}
\end{equation}
It follows directly from \eqref{iv:k103:eq:OC.8} and the full source coordinate
arrow. The small formal division
\(R=[m]^{-1}Q'\) is an analytic section with \(mR=Q'\).
The formal inverse has derivative \(1/m\), so the entire
coordinate has the form
\begin{equation}
 \tau(R)=z^{2l}s\ell_R(s,z),\qquad
                   \ell_R(0,0)=-1/(2m).                 \label{iv:k107:eq:OG.8}
\end{equation}
Its factorization follows by substituting \cref{iv:k107:eq:OG.7} into the analytic
formal inverse, whose constant term is zero. The function
\(\ell_R\) is used with all its coefficients. Uniqueness
of the small division and the displayed deck imply the full
equivariance of \(R\). In particular \(R=O\) on \(s=0\) and on \(z=0\).

At each fixed section, translation by R has the exact form
\(w\mapsto w\varepsilon(w,u,s)+u^2 a(w,u,s)\), with
\(\varepsilon\) a unit; its inverse has the same form.
This follows from the invariant group field and the divisibility
\(\tau(R)\in(u^2)\). It preserves the ideals
\((w,u)\), \((w,u^2)\), and \((u,w^2)\), as substitution in each generator shows. Their invariant product and
normalized blowup give the specified common graph. Thus both
translations lift to it and preserve the full corrections in \cref{iv:k107:eq:OG.6}.
Their canonical divisor sections carry the correction coefficient
in the translated line square.

Let \(P=2G'\), put \(\tau=\tau(R)\), and write the full
formal coordinates of R as
\(X_R=A/\tau^2,Y_R=-A/\tau^3\), \(A(0)=1\).
The point P remains in its affine Weierstrass chart. The 
chord now has the exact normalized expression
\begin{equation}
 \tau\ell_{P,R}(X,Y)=\tau(Y-Y_P)
        +\frac{A+\tau^3Y_P}{A-\tau^2X_P}(X-X_P).
                                                        \label{iv:k107:eq:OG.9}
\end{equation}
Its denominator is a unit on the joint chart. Define
\begin{equation}
 F=\frac{\tau\ell_{P,R}(X,Y)}{X-X_{P+R}}.
                                                        \label{iv:k107:eq:OG.10}
\end{equation}
The divisor is \([P]+[R]-[P+R]-[O]\), with the specified
coefficient arrow covering \(p\mapsto p-R\) on \(N_2\).
At \(\tau=0\) the two Cartier generators are both
\(X-X_P\); the exact Hom coefficient is one. This proves the
joint cancellation at the identity translation on the entire
s-zero and z-zero sets. There is one smooth central good component,
and its generic vertical order is zero. Together with the exact
horizontal divisor, normality extends F and its inverse jointly
through both parameter divisors and their intersection. \cref{iv:k107:eq:OG.6} and
its translated divisor arrow carry this map to the original point
line on every common graph chart.

The chord ratio has deck weight \(-2l\), and \(\tau(R)\)
has weight \(+2l\); F therefore commutes with D.
Its m-fold chronological composition covers the translation by
\(-Q'\) of \cref{iv:k107:eq:OG.5}. Their ratio
\(\beta=B'_{\rm sel}/F^m\) is an invertible base function,
because it is a holomorphic scalar on each compact connected
source fibre. It has central value four. Its analytic m-th root
is fixed by the prescribed reference and is deck invariant by
uniqueness. For \(n=\pm1\), \(d\in\mathbb Z/m\), set
\begin{equation}
 \widetilde F=\beta^{1/m}F,\qquad
 A_0=\zeta_m^d\widetilde F^{\,n}D,
 \quad A_\lambda=R_\lambda^n A_0,
 \quad R_\lambda^m=\lambda,
 \quad B_\lambda=\lambda B'_{\rm sel}.
                                                        \label{iv:k107:eq:OG.11}
\end{equation}
The identities are
\(A_\lambda^m=B_\lambda^n\) and
\([A_\lambda,B_\lambda]=1\). All exceptional correction,
scalar-root and finite-character arrows are included.

\paragraph{The annular maps and cap products.}\label{iv:k107:part:annulus}

On the original infinity annulus let
\(\varpi_\alpha=\log_\alpha q_\infty/(2\pi i)\),
\(z_\alpha=\exp(2\pi i \varpi_\alpha/m)\),
\(f_\alpha=\operatorname{Log}_\alpha\widetilde F\), and
\(c_\lambda=n\log R_\lambda/(2\pi i)+d/m\).
The entire ordinary-to-cap arrow is
\begin{equation}
 \Phi_\alpha=\operatorname{Exp}
 (n \varpi_\alpha f_\alpha+\varpi_\alpha c_\lambda\delta+h_\alpha)
 I_{z_\alpha}.                                         \label{iv:k107:eq:OG.12}
\end{equation}
Use the exact sector and period cochains \eqref{iv:k103:eq:OC.18}, with the full
good-root maps \cref{iv:k107:eq:OG.4,iv:k107:eq:OG.5,iv:k107:eq:OG.6,iv:k107:eq:OG.7,iv:k107:eq:OG.8,iv:k107:eq:OG.9,iv:k107:eq:OG.10,iv:k107:eq:OG.11} and the original \(M_2\) reference in their
places. The reference-zero Cauchy construction uses fixed
contours on this annulus, so its coefficients are holomorphic on
the s disc and preserve each integer period and suspension
column. Its complete overlap identity is
\begin{equation}
 \Phi_\beta=A_\lambda^{j_0}B_\lambda^{j_{\alpha\beta}}
              \Phi_\alpha,\qquad
 \Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha.
                                                        \label{iv:k107:eq:OG.13}
\end{equation}
Its inverse reverses the sector arrow, root map and full Lie
displacement.

Writing
\(L_\alpha=n\varpi_\alpha f_\alpha+
\varpi_\alpha c_\lambda\delta+h_\alpha\), the inverse is
\[
 \Phi_\alpha^{-1}=I_{z_\alpha}^{-1}\operatorname{Exp}(-L_\alpha)
 =\operatorname{Exp}(-(I_{z_\alpha}^{-1})_*L_\alpha)
       I_{z_\alpha}^{-1}.
\]
The first composition starts on the cap chart; the second uses the
transported vector field on the ordinary chart. In both directions
the point/O coefficient and canonical exceptional-divisor section
are evaluated at the recovered source point.
 The correction \cref{iv:k107:eq:OG.6} is part of the input line map
\(I_{z_\alpha}\); it is carried through this square with its
canonical divisor section.

Fix the nonzero original scalar in the common strict contraction
range of the chosen good cap and the \(m=3,n=1\) reference good cap.
Put \(\digamma=A_\lambda^n\). In this cap-generator paragraph the
dictionary with the supplying name is \(\digamma=H\),
\(H=\digamma\), and \(\digamma^m=B_\lambda\).
The inverse is \(\digamma^{-1}=A_\lambda^{-n}\), using the
inverse source point and reciprocal line coefficient.
Choose a Hermitian norm with
\(\|B_\lambda v\|\leq\epsilon\|v\|\), \(0<\epsilon<1\),
on the compact source. The norm
\[
 \|v\|_\digamma^2=
 \sum_{j=0}^{m-1}\epsilon^{-2j/m}\|\digamma^jv\|^2
\]
satisfies \(\|\digamma v\|_\digamma^2\leq
\epsilon^{2/m}\|v\|_\digamma^2\): shifting the summation
index leaves the difference
\(\epsilon^{2/m}(\epsilon^{-2}\|B_\lambda v\|^2-\|v\|^2)\).
The exponent homomorphism and its inverse are
\[
 \mathbb Z^2/\langle(m,-n)\rangle\longrightarrow\mathbb Z,
 \quad[(i,j)]\longmapsto ni+mj,
 \qquad h\longmapsto[(nh,0)].
\]
Their forward composition is the identity because \(n^2=1\).
The reverse representative minus \((i,j)\) is
\(nj(m,-n)\), so the reverse composition is also the identity
on the quotient. The maps satisfy
\(A_\lambda^iB_\lambda^j=\digamma^{ni+mj}\); the displayed
inverse preserves the full source, scalar and finite character.
Its compact shell gives the proper free cyclic quotient. A nonzero
power of \(\digamma\) changes the norm strictly, while the physical
circle preserves it; the physical circle on this quotient is free. The quotient charts have the coordinate s with
nonzero differential. They give a proper smooth cap family over
the entire source disc, carrying the full original point line.

Prescribe the same ordinary-annulus product for both caps over
this disc. Transport its horizontal lifts through \cref{iv:k107:eq:OG.12}, extend
them by a relative invariant partition over the compact cap, and
integrate them radially in s. This gives cap products with
the specified common boundary product, including their line and
tangent derivatives. No source-parameter endpoint deck remains
in these products; the original root/sector word \cref{iv:k107:eq:OG.13} remains
on every annular overlap.

Consequently, for each fixed selected fan, the physical
Jin characteristic pair of the \(M_2\) family with cap
\((m,n,d)=(3l,\pm1,d)\) equals the pair of the \(M_2\) family
with cap \((3,1,0)\), using the common original scalar and full
reference. Here the reference finite character may equally be
any prescribed character; the same product comparison constructs
its equality. To prove the two separate integral equalities,
take connections pulled back from each five-dimensional cap
quotient body and match them on the prescribed boundary product.
Their \(x^3\) and \(p_1x\) vanish on the product with the
parameter circle. The ordinary exterior and its connections are
identical. The full derivative and line maps \cref{iv:k107:eq:OG.12,iv:k107:eq:OG.13} identify
the collar connections, so their transgressions agree as well.
The selected normal tube, its \hyperref[iv:k68:part:hermitian-dual]{physical Hopf cap} and both Jin
orientation arrows are unchanged by this disjoint replacement.
This proves equality of the integral pairs and of the
resulting sphere classes. The endpoint normal calculations below evaluate that common pair.

\paragraph{The complete two-parameter periods.}\label{iv:k107:part:tate-periods}

Use the two-parameter Tate source morphism in \hyperref[iv:k107:part:tate]{the original Tate coordinates}:
\[
 Q=P^2R,\qquad R-P=s u_s(P,R),\quad u_s(0,0)=1,
\]
with \(P=Z(G)\), the ordered source branch and all Weierstrass
units included. Its exact degree-one tensor lift has source map
\(Z\mapsto P^{-1}Z\) and coefficient
\[
 \eta=a_T\vartheta(Q)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2},\qquad
 \vartheta(Q)=\Theta'_Q(1)=-\prod_{\nu\ge1}(1-Q^\nu)^2.
\]
Here \(a_T\) is the Weierstrass differential scale in \hyperref[iv:k107:part:tate]{the Tate source map},
\(a_T(0)=1\); the separate unit \(\vartheta(0)=-1\) gives
\(\eta(0)=-1\). The exact Miller identity in \hyperref[iv:k107:part:point-periods]{the full point-frame calculation} fixes this full
\(\eta\). For the auxiliary coefficient
\(\eta_{\rm short}=a_T\Theta_Q(P^2)/\Theta_Q(P)^2\), the
directed point-frame comparison is
\(V_{\rm short}=\vartheta V_{\rm reg}\), with inverse
\(V_{\rm reg}=\vartheta^{-1}V_{\rm short}\), and the same
arrow after multiplying by \(Z^{-1}\) in the balanced frame.
It fixes the genuine point coefficient. Since \(Q\) is fixed
by both periods, this base-unit frame map commutes with them;
the suspension coefficient remains
\(\lambda q\vartheta^6\eta_{\rm short}^6/t^3\).
In this Tate construction and its end-chart and reference maps,
\(\eta=\eta_{\rm full}\), with inverse notation
\(\eta_{\rm full}=\eta\). The selected fan coefficient is defined
separately in \cref{iv:k107:eq:MFA.1}.
Define the
\(M_2\) Tate coefficient by
\begin{equation}
 V_{2,T}=Z^{-1}f_P(Z)^2r_2(p)v_2.
                                                        \label{iv:k107:eq:OG.14}
\end{equation}
Its horizontal Cartier divisor is exactly that of the original
\(M_2\) point line, by \cref{iv:k107:eq:OG.1}. Its vertical factors remain those of
that displayed rational expression. Under the source period
\(Z\mapsto QZ\), the tensor coefficient multiplies by
\(P^2\), so \cref{iv:k107:eq:OG.14} multiplies by \(Q^{-1}P^2=R^{-1}\).
Under the triple suspension, the tensor coefficient multiplies
by \(\eta^6\), its scalar is \(\lambda q/t^3\), and
the factor \(Z^{-1}\) contributes \(P^3\). Thus the two
full chronological period arrows are
\[
 H:(Z,V_{2,T})\longmapsto(P^2R Z,R^{-1}V_{2,T}),
\]
\begin{equation}
 B:(Z,V_{2,T})\longmapsto
 (P^{-3}Z,\lambda q K V_{2,T}),\qquad
 K=(P/t)^3\eta^6.
                                                        \label{iv:k107:eq:OG.15}
\end{equation}
Every factor in K is the same full analytic unit in \cref{iv:k107:eq:E81.8};
the marked source and the point-to-tensor coefficient
in \cref{iv:k107:eq:OG.14} specify the present line and source translation.

Put \(A=-\log|P|\), \(C=-\log|R|\), and
\(D=-\log|\lambda qK|\). The exact real period determinant
is
\begin{equation}
 \det\begin{pmatrix}2A+C&-3A\\-C&D\end{pmatrix}
                       =(2A+C)D-3AC.                   \label{iv:k107:eq:OG.16}
\end{equation}
This gives the complete properness inequality in the contracting
component. A coupled scalar \(\lambda=\lambda_0s^{3N}\)
has the \(m=3\) reference scalar root
\(R_\lambda=R_0s^N\); its source/reference subtraction must
use that full word. The endpoint common fans and the reference doubles below
evaluate this cap-independent pair.

\paragraph{The point coefficient and endpoint periods.}\label{iv:k107:part:point-periods}

The full Cartier comparison in this branch follows from the exact
\hyperref[iv:k107:part:theta-derivative]{theta derivative identity}
\[
 \eta=f_2(Z)\frac{f_P(P^{-1}Z)}{f_P(Z)},\qquad
 f_P(Z)f_P(P^{-1}Z)=f_{P^2}(Z).
\]
The second equality telescopes the complete theta products. Hence
\begin{equation}
 V_{\rm reg}:=ZV_{2,T}=f_P(Z)^2r_2(p)v_2
       =\eta^{-1}V_{{\rm pt},2},\qquad
 V_{{\rm pt},2}=f_{P^2}(Z)v_2.                          \label{iv:k107:eq:OG.17}
\end{equation}
Both sides use their specified Cartier generators at the zero and
point sections. This is a line-module map with its whole analytic
unit and its reciprocal. Its exact periods are
\[
 H:(V_{\rm reg},Z)\longmapsto(P^2V_{\rm reg},P^2RZ),
\]
\begin{equation}
 B:(V_{\rm reg},Z)\longmapsto
       (\lambda q\eta^6t^{-3}V_{\rm reg},P^{-3}Z).
                                                        \label{iv:k107:eq:OG.18}
\end{equation}

Take the concrete coupled scalar \(\lambda=\lambda_0s^6\),
with \(R_\lambda=R_0s^2\) and \(R_0^3=\lambda_0\).
The following estimate places this punctured sector in the strict-contraction component. The exact equation
\(R-P=s u_s\) gives
\(-\log|s|\ge\min(A,C)-C_0\) on the chosen bidisc.
The full units \(q,K\) and \(u_s\) have bounded logarithms there,
so \(D\ge6\min(A,C)-C_1\). Direct multiplication of the
positive denominator proves
\(3AC/(2A+C)\le3\min(A,C)\) in each order of \(A,C\).
Choose the bidisc with \(3\min(A,C)>C_1\). \cref{iv:k107:eq:OG.16}
then has strictly positive determinant throughout the punctured
sector, with the fixed \(\lambda_0\) and every unit included.

Let \(u_t=t/P\), the full nonzero unit from \hyperref[iv:k107:part:tate]{the Tate source map}. On \(R=pP\),
put
\[
 f_0=\lambda_0q\eta^6(p-1)^6/(u_s^6u_t^3).
\]
The chronological periods \(K=HB\), \(J=H\) are exactly
\begin{equation}
 K:(V_{\rm reg},Z)\longmapsto(P^5f_0V_{\rm reg},pZ),
\qquad
 J:(V_{\rm reg},Z)\longmapsto(P^2V_{\rm reg},P^3pZ).
                                                        \label{iv:k107:eq:OG.19}
\end{equation}
Their generic height-one period displacement matrix is
\begin{equation}
 M=\begin{pmatrix}5&2\\0&3\end{pmatrix},\qquad\det M=15.
                                                        \label{iv:k107:eq:OG.20}
\end{equation}
At \(p=0\), \(f_0\) is a nonzero unit. With
\(r=v(P),z=v(p)\), its full valuation matrix is
\begin{equation}
 M_0(r,z)=\begin{pmatrix}5r&2r\\z&3r+z\end{pmatrix},
 \qquad\det M_0=15r^2+3rz.                             \label{iv:k107:eq:OG.21}
\end{equation}
At the one-end put \(v=p-1\) and
\(f_1=\lambda_0q\eta^6/(u_s^6u_t^3)\), so the whole
coefficient is \(f_0=v^6f_1\). Both periods preserve the source
unit \(p\). In \(r=v(P),z=v(v)\) their matrix is
\begin{equation}
 M_1(r,z)=\begin{pmatrix}5r+6z&2r\\0&3r\end{pmatrix},
 \qquad\det M_1=15r^2+18rz.                            \label{iv:k107:eq:OG.22}
\end{equation}
At infinity use \(u=P/R\), so \(s=R(1-u)/u_s\) and
\(t=Ru u_t\). Put
\(f_\infty=\lambda_0q\eta^6(1-u)^6/(u_s^6u_t^3)\).
The same complete periods are
\[
 K:(V_{\rm reg},Z)\longmapsto
      (R^5u^{-1}f_\infty V_{\rm reg},u^{-1}Z),
\]
\begin{equation}
 J:(V_{\rm reg},Z)\longmapsto(R^2u^2V_{\rm reg},R^3u^2Z).
                                                        \label{iv:k107:eq:OG.23}
\end{equation}
The function \(f_\infty\) is nonzero on the small \(u\)-disc.
In \(r=v(R),z=v(u)\) the matrix is
\begin{equation}
 M_\infty(r,z)=
 \begin{pmatrix}5r-z&2r+2z\\-z&3r+2z\end{pmatrix},
 \qquad\det M_\infty=15r^2+9rz.                        \label{iv:k107:eq:OG.24}
\end{equation}
The full chart arrow is the substitution \(P=Ru,p=u^{-1}\)
with \(f_0=u^{-6}f_\infty\), including every unit and
its inverse. These period parents use the genuine point-related
coefficient \cref{iv:k107:eq:OG.17}. Their compact source graphs, regular subdivisions, reference
normal clutches and fixed strata are constructed below.

\paragraph{The ordinary and endpoint period dictionary.}\label{iv:k107:part:periods}
Keep the \hyperref[iv:k107:part:point-periods]{point-line coefficient} \(V_{\rm reg}\), the Tate source \(Z\), \(R=pP\) and all their analytic units. The common torus characters
and periods are

\begin{equation}
 X_c=V_{\rm reg}/Z,\qquad Z_c=Z,\qquad
 L_c=K^2J,\qquad T_c=KJ.
 \label{iv:k107:eq:OM.1}
\end{equation}

On the generic exceptional \(p\)-domain their full maps are

\[
 L_c:(X_c,Z_c)\longmapsto
       (P^9p^{-3}f_0^2X_c,P^3p^3Z_c),
\]
\begin{equation}
 T_c:(X_c,Z_c)\longmapsto
       (P^4p^{-2}f_0X_c,P^3p^2Z_c),
 \qquad f_0=\lambda _0q\eta^6(p-1)^6/(u_s^6u_t^3).
 \label{iv:k107:eq:OM.2}
\end{equation}

The generic period lattice therefore has columns
\((9,3),(4,3)\), with determinant fifteen.

At \(p=0\) use \(X_0=V_{\rm reg}^{-1}\), \(Y_0=Z\) and periods \(L_0=K^{-1}J\), \(T_0=K^{-1}J^2\). The exact common
character and period matrices are

\begin{equation}
 A_{c0}=\begin{pmatrix}-1&-1\\0&1\end{pmatrix},\qquad
 C_{c0}=\begin{pmatrix}-5&-3\\3&2\end{pmatrix}.
 \label{iv:k107:eq:OM.3}
\end{equation}

The character map is \(X_c=X_0^{-1}Y_0^{-1}\), \(Z_c=Y_0\). Its inverse is \(X_0=X_c^{-1}Z_c^{-1}\), \(Y_0=Z_c\). The full
period maps in that native chart are

\begin{equation}
 L_0:(X_0,Y_0)\mapsto(P^3f_0X_0,P^3Y_0),\quad
 T_0:(X_0,Y_0)\mapsto(Pf_0X_0,P^6pY_0).
 \label{iv:k107:eq:OM.4}
\end{equation}

Multiplying them with the integer exponents of \cref{iv:k107:eq:OM.3} and
then applying its character map gives exactly \cref{iv:k107:eq:OM.2}.
Both matrices have determinant \(-1\), and their inverses are
\[
 A_{c0}^{-1}=A_{c0},\qquad
 C_{c0}^{-1}=\begin{pmatrix}-2&-3\\3&5\end{pmatrix}.
\]
Thus \(L_0=L_c^{-2}T_c^3\) and \(T_0=L_c^{-3}T_c^5\),
with the full coefficient of each chronological inverse period.

At \(p=1\) use the \hyperref[iv:k107:part:one-characters]{one-end chart} \(X_1=Z^{-1}\), \(Y_1=V_{\rm reg}/Z\), and its periods \(L_1=J^{-1}\), \(T_1=K\). Here

\begin{equation}
 A_{c1}=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 C_{c1}=\begin{pmatrix}-1&-1\\2&1\end{pmatrix}.
 \label{iv:k107:eq:OM.5}
\end{equation}

Thus \(X_c=Y_1\), \(Z_c=X_1^{-1}\), with inverse \(X_1=Z_c^{-1}\), \(Y_1=X_c\). Put \(v=p-1\) and \(f_0=v^6f_1\).
Substitution of the full \(p,f_1\) maps in \cref{iv:k107:eq:OP.4} into \cref{iv:k107:eq:OM.5} again
gives the common periods. Both matrices have determinant one, with
\[
 A_{c1}^{-1}=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 C_{c1}^{-1}=\begin{pmatrix}1&1\\-2&-1\end{pmatrix}.
\]
The native periods are \(L_1=L_cT_c^{-2}\) and
\(T_1=L_cT_c^{-1}\), carrying those same full coefficients.

At infinity the \hyperref[iv:k107:part:infinity-characters]{infinity characters} are already \((X_c,Z_c)\),
and its native transverse height is the full function
\(R=pP\). Its full coefficient is

\begin{equation}
                    f_\infty=p^{-6}f_0.
 \label{iv:k107:eq:OM.6}
\end{equation}

Consequently \(R^9f_\infty^2=P^9p^{-3}f_0^2\) and \(R^4f_\infty=P^4p^{-2}f_0\). The two source multipliers are \(R^3\) and \(R^3u\), where \(u=p^{-1}\). These are exactly
the two source multipliers in \cref{iv:k107:eq:OM.2}.

The explicit generic lattice equalities are

\begin{equation}
 A_{c0}\begin{pmatrix}3&1\\3&6\end{pmatrix}C_{c0}
 =A_{c1}\begin{pmatrix}3&0\\1&5\end{pmatrix}C_{c1}
 =\begin{pmatrix}9&4\\3&3\end{pmatrix}.
 \label{iv:k107:eq:OM.7}
\end{equation}

For a translate \(L_c^iT_c^j\) the complete unit vectors in common
character order \((X_c,Z_c,P)\) are

\begin{equation}
 p^{(-3i-2j,\,3i+2j,\,0)},\qquad
 f_0^{(2i+j,\,0,\,0)}.
 \label{iv:k107:eq:OM.8}
\end{equation}

All parent chart morphisms include these vectors
before taking the native inverse ray matrices. At
the one-end \(f_0=v^6f_1\) gives an additional \(v\) exponent \(6(2i+j)\) in the first
common character. At infinity \(f_0=u^{-6}f_\infty\) and \(P=Ru\) are the
height and coefficient changes. At zero
\(p\) itself is the second parameter and its complete
exponents remain coordinate exponents.

This proves the complete character, period and
unit dictionary for the three-end overlay. The
periodic common regular fan and all three lifts
are the next constructions.

\paragraph{The native zero model.}\label{iv:k107:part:native-zero}
This constructs the \(p=0\) parent of \hyperref[iv:k107:part:point-periods]{the full point-line periods}. Its source, point line
and full periods are the original \(M_2\), translation-by-\(-3G\) maps. The three-end common refinement and compact characteristic
ledger use this finite parent separately.

\paragraph{The zero character and period maps.}\label{iv:k107:part:zero-characters}

Put \(R=pP\) and use
\begin{equation}
 f_0=\frac{\lambda_0q\eta^6(p-1)^6}{u_s^6u_t^3},
 \qquad q=t-t_c(s),\quad
 t=P u_t,\quad s=P(p-1)/u_s.
 \label{iv:k107:eq:OZ.1}
\end{equation}
On the \(p=0\) bidisc every factor in \(f_0\) is the nonzero
function from \hyperref[iv:k107:part:point-periods]{the point-line periods}. The selected node is separated from this
collision source disc. In particular the \((p-1)^6\) and all
source/Picard coefficients in \cref{iv:k107:eq:OZ.1} remain in every map.

In the \hyperref[iv:k107:part:point-periods]{original period basis} \((K=HB,J=H)\), choose
\begin{equation}
 X_0=V_{\rm reg}^{-1},\quad Y_0=Z,\quad
 L=B^{-1}=JK^{-1},\quad T=HB^{-1}=J^2K^{-1}.
 \label{iv:k107:eq:OZ.2}
\end{equation}
The inverse arrows are \(V_{\rm reg}=X_0^{-1}\), \(Z=Y_0\), \(K=TL^{-2}\) and \(J=TL^{-1}\). The character
and period matrices and their integral inverses are
\begin{equation}
 A_0=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\quad
 C_0=\begin{pmatrix}-1&-1\\1&2\end{pmatrix},\quad
 C_0^{-1}=\begin{pmatrix}-2&-1\\1&1\end{pmatrix}.
 \label{iv:k107:eq:OZ.3}
\end{equation}
Both \(A_0\) and \(C_0\) have determinant minus one; their exact
torus and lattice arrows are the displayed ones.

Multiplying the full \hyperref[iv:k107:part:point-periods]{point-line period coefficients}, without suppressing
their functions of \(P,p\), gives
\begin{equation}
 L:(X_0,Y_0)\longmapsto(P^3f_0X_0,P^3Y_0),\quad
 T:(X_0,Y_0)\longmapsto(Pf_0X_0,P^6pY_0).
 \label{iv:k107:eq:OZ.4}
\end{equation}
They fix \(P,p,f_0\), so their full maps commute. In the
original valuation lattice \((x,y,r,z)\) for \((X_0,Y_0,P,p)\),
\begin{equation}
 N_0(r,z)=\begin{pmatrix}3r&r\\3r&6r+z\end{pmatrix},
 \qquad \det N_0=15r^2+3rz.
 \label{iv:k107:eq:OZ.5}
\end{equation}
The inclusion \((x,y)\mapsto(3x,y)\), with inverse
\((x^{\prime},y^{\prime})\mapsto(x^{\prime}/3,y^{\prime})\) on
\(3\mathbb Z\times\mathbb Z\), makes the matrix symmetric.
All primitive rays and determinants below are computed
in the original lattice, before this index-three inclusion.

\paragraph{The zero fundamental region.}\label{iv:k107:part:zero-region}

For \(r>0,z\ge0\), the period matrix has
\(\det N_0=3r(5r+z)>0\), and its inverse is
\[
 N_0^{-1}(x,y)=
 \frac{1}{15r^2+3rz}\bigl((6r+z)x-ry,-3rx+3ry\bigr).
\]
Multiplication by \(N_0\) in either order gives the identity.
Use the full height-dependent hexagon
\begin{equation}
 (0,0),\ (-2r,0),\ (-3r,-3r),\
 (-3r,-6r-z),\ (-r,-6r-z),\ (0,-3r-z).
 \label{iv:k107:eq:OZ.6}
\end{equation}
Its three strip inequalities are
\begin{equation}
 -3r\le x\le0,\quad -6r-z\le y\le0,\quad
 -6r\le3x-y\le3r+z.
 \label{iv:k107:eq:OZ.7}
\end{equation}
The opposite faces are paired by the exact \(L,T,LT^{-1}\) displacements \((3r,3r)\), \((r,6r+z)\), \((2r,-3r-z)\).
In the inspection lattice of \cref{iv:k107:eq:OZ.5} put
\(a=6r,b=3r,c=3r+z\). Two translated interiors would require
\begin{equation}
 |(a+b)i+bj|<a+b,\quad
 |bi+(b+c)j|<b+c,\quad |ai-cj|<a+c.
 \label{iv:k107:eq:OZ.8}
\end{equation}
A nonzero pair of integers with the same weak sign fails
one of the first two inequalities; opposite signs give
absolute value at least \(a+c\) in the third. Thus only the
zero period overlaps interiors. The area of \cref{iv:k107:eq:OZ.6} is exactly
\(15r^2+3rz\), the period covolume. Its periodic
closed union consequently covers the plane: any missing
open set would have positive area in the period torus.
At \(r=0,z>0\), the period map on \(\mathbb Z^2\) is
\((i,j)\mapsto(0,zj)\), with kernel \(\mathbb Z(1,0)\).
The vertices give \(\{0\}\times[-z,0]\); the half-open segment
\(\{0\}\times[-z,0)\) tiles the line \(x=0\) under
\(\{0\}\times z\mathbb Z\). The boundary cone has the exact map in real coefficient coordinates
\[
 (\xi_1,\xi_2)\longmapsto
 \xi_1(0,0,0,1)+\xi_2(0,-1,0,1)
 =(0,-\xi_2,0,\xi_1+\xi_2),\qquad
 (\xi_1,\xi_2)=(z+y,-y).
\]
Thus \(\xi_1,\xi_2\ge0\) is exactly \(-z\le y\le0\), with the two
displayed primitive boundary rays retained in the following cones.
At \(r=z=0\), the strip inequalities give \(x=y=0\).

At \(r=1,z=0\) cut along \(y=-3\). The two quadrilaterals are
\begin{equation}
 [(0,0),(-2,0),(-3,-3),(0,-3)]
\quad\hbox{and}\quad
 [(-3,-3),(-3,-6),(-1,-6),(0,-3)].
 \label{iv:k107:eq:OZ.9}
\end{equation}
Insert every integral point in each quadrilateral, subdividing
all containing triangles. Use the least-ear triangulation and lexicographic point insertions
specified in the common construction below. They give fifteen regular
triangles in each half, thirty in total, with area fifteen.

Let \(A_0=(0,0,0,1)\), \(A_1=(0,-1,0,1)\). Join every upper triangle,
with rays \((x,y,1,0)\), to \(A_0\). Add the two cones joining \(A_0,A_1\)
to the two unit edges of \([(-3,-6,1,0),(-1,-6,1,0)]\), and the
cone joining \(A_0,A_1\) to \([(-1,-6,1,0),(0,-3,1,0)]\).
These 33 cones have determinant of absolute value one.
Their support is the full hexagon \cref{iv:k107:eq:OZ.6}: the extra cones
are exactly the extrusion of its bottom and lower diagonal
edges by the segment \(A_0A_1\).

The source-chart dividing form is
\begin{equation}
                         S=y+3r+z.
 \label{iv:k107:eq:OZ.10}
\end{equation}
The complete common lift below is first formed over these \(33\)
regular parents. Every edge crossing \(S=0\) is cut at its exact
integral primitive intersection, and every incident periodic image
is cut simultaneously. Its subsequent regular subdivisions keep
the original parameters and source bands. The full construction
below gives \(13465\) regular zero charts, of which \(1746\) lie
in the first source band and \(11719\) in the second. Its complete
parent morphisms and positive-height volume identities establish
that the original raw support is unchanged.

\paragraph{The zero affine and period morphisms.}\label{iv:k107:part:zero-maps}

For each ordered determinant-one matrix \(B\) of the final
fan the chart is
\begin{equation}
                (X_0,Y_0,P,p)=\theta^B.
 \label{iv:k107:eq:OZ.11}
\end{equation}
If \(B_0\) is its original regular parent, every entry of
\(B_0^{-1}B\) is an integer at least zero.
These rows give the full affine morphism to that
parent; their inverse on the common torus is the
corresponding character localization. Because each
subdivision covers its parent and is the identity
on that torus, these maps give the proper parent
modification over the same original parameters.

The full lattice matrices of the two periods are
\begin{equation}
 L_N=\begin{pmatrix}1&0&3&0\\0&1&3&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \quad
 T_N=\begin{pmatrix}1&0&1&0\\0&1&6&1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
 \label{iv:k107:eq:OZ.12}
\end{equation}
On a paired face in source and target charts \(B_s,B_t\),
the word \(L^iT^j\) is the map
\begin{equation}
 \theta'_k=f_0^{(B_t^{-1}(i+j,0,0,0)^t)_k}
 \prod_l\theta_l^{(B_t^{-1}L_N^iT_N^jB_s)_{kl}}.
 \label{iv:k107:eq:OZ.13}
\end{equation}
All exponents are integral. Negative character exponents
occur only in source coordinates inverted on the common
face; the inverse has the same property on the target
face. The inverse unit vectors cancel the full
\(f_0\) coefficient. The face
table verifies every side pair in both directions and
shows that all other non-generic faces are internal.
Thus the localized affine maps glue with the original
source/line periods, including every \(p\) factor.

\paragraph{The zero source, line and volume.}\label{iv:k107:part:zero-source}

Put \(Q=P^3p\). On a first-band chart use the Tate
source coordinates
\begin{equation}
       Z_1=QZ,\quad W_1=Z^{-1},\quad Z_1W_1=Q.
 \label{iv:k107:eq:OZ.14}
\end{equation}
Their exponent rows are \(y+3r+z\) and \(-y\). On a
second-band chart use
\begin{equation}
       Z_2=Q^2Z,\quad W_2=Q^{-1}Z^{-1},\quad Z_2W_2=Q.
 \label{iv:k107:eq:OZ.15}
\end{equation}
Their rows are \(y+6r+2z\) and \(-y-3r-z\).
Every relevant row is nonnegative on its complete
cone. In particular the lower bound in \cref{iv:k107:eq:OZ.7}
gives \(y+6r+2z\ge z\). The overlap is the 
source-node reindex \(Z_2=QZ_1,\ W_2=Q^{-1}W_1\),
with the second equation interpreted in its stated
localized node chart. The full inverse \hyperref[iv:k107:part:tate]{Tate source map} carries these coordinates to the original
Weierstrass source; \(Q\) is its full analytic
height function. Under each period the source maps
are the full original translations already written
in \hyperref[iv:k107:part:point-periods]{the point-line periods} and \cref{iv:k107:eq:OZ.4}. Both source-chart labels and their
graph morphisms are included.

The point-line input on band \(j=1\) or \(2\) is
\begin{equation}
 v_2=\frac{\eta P^{2j}}{X_0 f_{P^2}(Z_j)}.
 \label{iv:k107:eq:OZ.16}
\end{equation}
Indeed \(V_{\rm reg}=\eta^{-1}f_{P^2}(Z)v_2\),
and the exact theta identity is
\(f_{P^2}(Q^jZ)=P^{2j}f_{P^2}(Z)\).
This proves both the typed coefficient arrow and
its reciprocal in the point/O Cartier
modules. All \(P\) powers and the complete \(\eta\) are
part of the morphism. Their proper section graphs
remain the stated input to the global attachment.

The physical circle has cocharacter \((-1,0,0,0)\)
in \cref{iv:k107:eq:OZ.11}. Every chart records its weight
vector \(B^{-1}(-1,0,0,0)^t\).
For the original volume, use \(V_{\rm reg}=ZV_{2,T}\) and
\[
 \Omega=\frac{2J_{ts}}{a_T}\,
        dP\wedge dR\wedge d\log Z\wedge d\log V_{2,T}.
\]
The exact character matrix from \((Z,V_{2,T})\) to \((X_0,Y_0)\) is \(\left(\begin{smallmatrix}-1&-1\\1&0\end{smallmatrix}\right)\), of determinant one.
With \(R=pP\) the complete volume is therefore
\begin{equation}
 \Omega=\frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dp\wedge d\log X_0\wedge d\log Y_0.
 \label{iv:k107:eq:OZ.17}
\end{equation}
The unit has central value one, and its sign is
the displayed positive sign. The canonical order on a ray is exactly \(2r+z-1\); it is
given on every chart of the common zero filling.

Finally the generic common coordinate and basis
arrows are
\begin{equation}
 A_{\infty0}=\begin{pmatrix}-1&-1\\0&1\end{pmatrix},
 \quad C_{\infty0}=\begin{pmatrix}-5&-3\\3&2\end{pmatrix},
 \quad
 A_{\infty0}\begin{pmatrix}3&1\\3&6\end{pmatrix}
 C_{\infty0}=\begin{pmatrix}9&4\\3&3\end{pmatrix}.
 \label{iv:k107:eq:OZ.18}
\end{equation}
The common character is \(X_c=(X_0Y_0)^{-1}\), \(Z=Y_0\).
The full common \(L_c\) and \(T_c\) coefficients are
\((P^9p^{-3}f_0^2,P^3p^3)\) and
\((P^4p^{-2}f_0,P^3p^2)\), obtained by the
columns of \(C_{\infty0}\) in \cref{iv:k107:eq:OZ.18}.
Its inverse is
\(C_{\infty0}^{-1}=\left(\begin{smallmatrix}-2&-3\\3&5\end{smallmatrix}\right)\).
These are the parent
arrows used by the common refinement.
The complete normal and source comparison is constructed below.

\paragraph{The native one model.}\label{iv:k107:part:native-one}
This constructs the \(p=1\) parent from the periods in \cref{iv:k107:eq:OG.19,iv:k107:eq:OG.20,iv:k107:eq:OG.21,iv:k107:eq:OG.22}.
Put \(v=p-1\) and use the complete nonzero function

\begin{equation}
 f_1=\lambda _0q\eta^6/(u_s^6u_t^3),\qquad p=1+v.
 \label{iv:k107:eq:OP.1}
\end{equation}

\paragraph{The one-end characters.}\label{iv:k107:part:one-characters}

On the original torus set

\begin{equation}
 X=Z^{-1},\qquad Y=V_{\rm reg}/Z,\qquad
 L=J^{-1},\qquad T=K.
 \label{iv:k107:eq:OP.2}
\end{equation}

The inverse character arrow is \(Z=X^{-1}\) and \(V_{\rm reg}=Y/X\); the inverse period arrows are \(J=L^{-1}\) and \(K=T\). Their
matrices are

\begin{equation}
 A=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 C=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 A^{-1}=\begin{pmatrix}-1&1\\-1&0\end{pmatrix},\quad
 C^{-1}=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
 \label{iv:k107:eq:OP.3}
\end{equation}

Both determinants are one. Substitution of the complete \hyperref[iv:k107:part:point-periods]{point-line period}
coefficients gives

\begin{equation}
 L:(X,Y)\longmapsto(P^3pX,PpY),\qquad
 T:(X,Y)\longmapsto(p^{-1}X,P^5v^6f_1p^{-1}Y).
 \label{iv:k107:eq:OP.4}
\end{equation}

Their entire \(p,f_1\) coefficients remain. They fix \(P,v\),
so their compositions commute. For \(r=\operatorname{ord}P\), \(z=\operatorname{ord}v\) the period displacement matrix is

\begin{equation}
 N(r,z)=A M_1(r,z)C
       =\begin{pmatrix}3r&0\\r&5r+6z\end{pmatrix},
 \qquad\det N=15r^2+18rz.
 \label{iv:k107:eq:OP.5}
\end{equation}

\paragraph{The one-end raw cones and their resolution.}\label{iv:k107:part:one-region}

For \(r>0,z\ge0\), the period matrix has
\(\det N=3r(5r+6z)>0\). With real coefficient coordinates \((\xi_1,\xi_2)\), its forward map and inverse are
\[
 N(\xi_1,\xi_2)=(3r\xi_1,r\xi_1+(5r+6z)\xi_2),\qquad
 N^{-1}(x,y)=\left(\frac{x}{3r},
                   \frac{y-x/3}{5r+6z}\right).
\]
Both compositions are the identity on \(\mathbb R^2\).
The period parallelogram has vertices

\begin{equation}
 (0,0),\quad(3r,r),\quad(3r,6r+6z),\quad(0,5r+6z).
 \label{iv:k107:eq:OP.6}
\end{equation}

Its two edge displacements are exactly the two columns
of \cref{iv:k107:eq:OP.5}. For \(N^{-1}(x,y)=(\xi_1,\xi_2)\), the decomposition
\[
 (x,y)=N(\lfloor\xi_1\rfloor,\lfloor\xi_2\rfloor)
       +N(\xi_1-\lfloor\xi_1\rfloor,\xi_2-\lfloor\xi_2\rfloor)
\]
gives the unique representative in \(N([0,1)^2)\) modulo
\(N\mathbb Z^2\). Thus the half-open period translates tile
\(\mathbb R^2\) with multiplicity one. The closed support has inequalities

\begin{equation}
 0\le x\le3r,\qquad 0\le3y-x\le15r+18z.
 \label{iv:k107:eq:OP.7}
\end{equation}

At \(r=0,z>0\), the period map on \(\mathbb Z^2\) is
\((i,j)\mapsto(0,6zj)\), with kernel \(\mathbb Z(1,0)\).
The segment \(\{0\}\times[0,6z)\) and its translates by
\(\{0\}\times6z\mathbb Z\) tile the line \(x=0\).
For each \(j\in\{0,1,\ldots,5\}\), the face generated by
\((0,j,0,1)\) and \((0,j+1,0,1)\) has the map
\[
 (\xi_1,\xi_2)\longmapsto
 (0,j\xi_1+(j+1)\xi_2,0,\xi_1+\xi_2),\qquad
 (\xi_1,\xi_2)=((j+1)z-y,y-jz).
\]
The domain \(\xi_1,\xi_2\ge0\) gives \(jz\le y\le(j+1)z\);
these six intervals give the full boundary \(0\le y\le6z\).
They are the lower faces of \cref{iv:k107:eq:OP.8}.
At \(r=z=0\), \cref{iv:k107:eq:OP.7} gives \(x=y=0\).

At \(r=1,z=0\) insert every integral point of this
parallelogram and subdivide every containing triangle.
The least-ear triangulation and lexicographic insertions give thirty upper triangles,
each of oriented doubled area one. Their total area
is fifteen, the exact generic period index.

Use the ordered four-lattice \((\operatorname{ord}X,\operatorname{ord}Y,\operatorname{ord}P,\operatorname{ord}v)\).
Write \(E_j=(0,j,0,1)\), \(0\le j\le6\). Join each upper triangle
to \(E_0\). For each \(j\) from zero to five add the cone

\begin{equation}
 (E_j,E_{j+1},(3,6,1,0),(0,5,1,0)).
 \label{iv:k107:eq:OP.8}
\end{equation}

These six cones have determinant of absolute value
three; the other thirty parent cones are regular.
Together their support is exactly \cref{iv:k107:eq:OP.7} over \(r,z\ge0\).
The stellar subdivisions insert, for \(j=0,\ldots,5\),

\begin{equation}
 (1,6+j,1,1),\qquad(2,6+j,1,1).
 \label{iv:k107:eq:OP.9}
\end{equation}

Each first insertion in an index-three parent has four children,
with determinants \(1,2,1,2\) up to their displayed order. The
second insertion subdivides both index-two children into three
regular children each. Thus each such raw parent has eight regular
children, giving forty-eight in all. Along with the thirty upper
stars this is a regular native refinement with seventy-eight charts.
The common refinement below replaces its thirty upper triangles by
\(1236\) common triangles and contains these same lower rays. Its
full one-end filling has \(1284\) charts. Every subdivision is on
all containing faces, and the per-parent positive-height volumes
prove equality of the full supports.

For a child ray matrix \(B\) with determinant one the
torus map is \((X,Y,P,v)=\theta^B\).
The six determinant-three parents use their complete
dual semigroups. In each parent, take its four
primitive integral dual rays and every lattice point
of their half-open fundamental parallelepiped. Their number is the index of the primitive-dual sublattice,
namely the absolute determinant of that matrix.
They generate the semigroup by subtracting the four
integer coefficient floors from any dual-cone lattice
point. Every generator \(m\) pulls back by the row \(mB\),
whose entries are integral and nonnegative. Their
binomial relations remain exact because character
addition commutes with multiplication by \(B\). Thus these
are affine morphisms to each singular parent.

The localized maps glue on the common character
charts. Their torus map is the identity and their
finite subdivided supports cover each original cone;
these give proper toric morphisms to the parent atlas.

\paragraph{The one-end source and line maps.}\label{iv:k107:part:one-source}

The full valuation maps are

\begin{equation}
 L:(x,y,r,z)\mapsto(x+3r,y+r,r,z),\qquad
 T:(x,y,r,z)\mapsto(x,y+5r+6z,r,z).
 \label{iv:k107:eq:OP.10}
\end{equation}

The boundary lists are paired by \(L\) between \(x=0\) and \(x=3r\), and by \(T\) between \(3y-x=0\) and \(3y-x=15r+18z\). Every subdivided face is paired by the complete common-end
construction below, with the same full coefficient map.

For a source cone \(B_s\), target \(B_t\) and period word \(L^iT^j\), its full
localized chart map is

\begin{equation}
 \theta'_k=
 p^{(B_t^{-1}(i-j,i-j,0,0)^t)_k}
 f_1^{(B_t^{-1}(0,j,0,0)^t)_k}
 \prod_l\theta_l^{(B_t^{-1}L^iT^jB_s)_{kl}}.
 \label{iv:k107:eq:OP.11}
\end{equation}

All coefficient and character exponents are integral.
The coordinates outside the shared face are the only
ones inverted; the inverse uses the opposite period
word and reciprocal coefficients. The same functions
\(p,f_1\) are used on both sides, including all their
\(P,v\) dependence. This proves both the exact period
relations and their source compatibility.

The original source coordinates in this parent are

\begin{equation}
 Z_0=QZ=pP^3/X,\qquad W_0=X,\qquad Z_0W_0=Q.
 \label{iv:k107:eq:OP.12}
\end{equation}

The exponent rows are \(3r-x\) and \(x\), nonnegative on
every ray by \cref{iv:k107:eq:OP.7}; the first coordinate contains
its \(p\) unit. The full \hyperref[iv:k107:part:tate]{Tate-to-Weierstrass map}
therefore gives the indicated original source
chart, with all of its analytic coefficients.

The point-line relation is

\begin{equation}
 v_2=\frac{\eta P^2Y}{X f_{P^2}(pP^3/X)}.
 \label{iv:k107:eq:OP.13}
\end{equation}

It is the \cref{iv:k107:eq:OG.17} line-module arrow after the 
source-period reindex \(f_{P^2}(QZ)=P^2f_{P^2}(Z)\), including its \(P^2\) factor. The original zero and point
sections are kept with their Cartier generators;
their proper common graphs and normal rows
are the next attachment step.

The physical cocharacter in these charts is \((0,1,0,0)\). Every full chart carries the integer weight column \(B^{-1}\delta\).
The original volume is exactly
\[
 \Omega=-\frac{2J_{ts}}{a_T}P\,dP\wedge dv\wedge
                   d\log X\wedge d\log Y.
\]
Indeed \(Z=X^{-1}\), \(V_{2,T}=Y\), and \(R=(1+v)P\).
Thus \(dP\wedge dR=P\,dP\wedge dv\), while
\(d\log Z\wedge d\log V_{2,T}=-d\log X\wedge d\log Y\).
The entire original coefficient is displayed, and its divisor order
is \(2r+z-1\) on each ray.

\paragraph{The native infinity model.}\label{iv:k107:part:native-infinity}
This continues \hyperref[iv:k107:part:point-periods]{the full point-line construction} on the original \(M_2\) branch and constructs its
infinity parent. The following source characters and units belong to the original
point line and translation by \(-3G\); the common refinement and
compact attachment use these complete maps.

\paragraph{The infinity character and period maps.}\label{iv:k107:part:infinity-characters}

Use \cref{iv:k107:eq:OG.23,iv:k107:eq:OG.24}, with \(P=Ru\) and the complete nonzero function

\begin{equation}
 f=\frac{\lambda _0q\eta^6(1-u)^6}{u_s^6u_t^3},\qquad
 q=t-t_c(s),\quad t=Ru\,u_t,\quad s=R(1-u)/u_s.
 \label{iv:k107:eq:OI.1}
\end{equation}

The source is the small infinity-end bidisc; \(q\) is nonzero there
because the selected node remains near \(1/54\). Define the 
character and period arrows

\begin{equation}
 X=V_{\rm reg}/Z,\qquad L=K^2J,\qquad T=KJ.
 \label{iv:k107:eq:OI.2}
\end{equation}

Their inverse arrows are \(V_{\rm reg}=XZ\), \(K=LT^{-1}\) and \(J=T^2L^{-1}\). In matrices, in the indicated column conventions, these are

\begin{equation}
 A=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
 C=\begin{pmatrix}2&1\\1&1\end{pmatrix},\quad
 A^{-1}=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 C^{-1}=\begin{pmatrix}1&-1\\-1&2\end{pmatrix}.
 \label{iv:k107:eq:OI.3}
\end{equation}

Substitution of the full \cref{iv:k107:eq:OG.23} maps gives

\begin{equation}
 L:(X,Z)\longmapsto(R^9f^2X,R^3Z),\qquad
 T:(X,Z)\longmapsto(R^4fX,R^3uZ).
 \label{iv:k107:eq:OI.4}
\end{equation}

Every base function in \(f\) is fixed by these two arrows, so they
commute with their complete coefficients. For \(r=\operatorname{ord}R\) and \(z=\operatorname{ord}u\),
their valuation matrix is

\begin{equation}
 N(r,z)=\begin{pmatrix}9r&4r\\3r&3r+z\end{pmatrix}
       =A M_\infty(r,z)C,\qquad
 \det N=15r^2+9rz.
 \label{iv:k107:eq:OI.5}
\end{equation}

The integral inclusion \((x,y)\mapsto(3x,4y)\) carries this form to
the symmetric matrix

\begin{equation}
 \begin{pmatrix}27r&12r\\12r&12r+4z\end{pmatrix}.
 \label{iv:k107:eq:OI.6}
\end{equation}

Its image lattice is \(3\mathbb Z\times4\mathbb Z\). All chart determinants below
are computed in the original \(\mathbb Z^2\) lattice of \((X,Z)\), and all
source and period arrows use \cref{iv:k107:eq:OI.3,iv:k107:eq:OI.4}. Thus \cref{iv:k107:eq:OI.6} is an explicitly
specified inclusion, with inverse \((x^{\prime},y^{\prime})\mapsto(x^{\prime}/3,y^{\prime}/4)\)
on that image.

\paragraph{The infinity fundamental polygon.}\label{iv:k107:part:infinity-region}

For \(r>0,z\ge0\), the period matrix has
\(\det N=3r(5r+3z)>0\), and its inverse is
\[
 N^{-1}(x,y)=
 \frac{1}{15r^2+9rz}\bigl((3r+z)x-4ry,-3rx+9ry\bigr).
\]
Multiplication by \(N\) in either order gives the identity.
In the original valuation plane take the hexagon with vertices

\begin{equation}
 (0,0),\ (-5r,0),\ (-9r,-3r),\
 (-9r,-3r-z),\ (-4r,-3r-z),\ (0,-z).
 \label{iv:k107:eq:OI.7}
\end{equation}

It is the intersection of the strips

\begin{equation}
 -9r\le x\le0,\qquad -3r-z\le y\le0,\qquad
 -15r\le3x-4y\le4z.
 \label{iv:k107:eq:OI.8}
\end{equation}

Its paired opposite faces are carried by \(L,T,LT^{-1}\),
whose displacements are \((9r,3r)\), \((4r,3r+z)\) and \((5r,-z)\).
In the inspection lattice \cref{iv:k107:eq:OI.6} it is the sum of the three
segments from zero to \((-15r,0)\), \((-12r,-12r)\) and \((0,-4z)\).
Here is the exact non-overlap argument for that period lattice.
Write \(a=15r,b=12r,c=4z\) in the inspection coordinates. Two
interiors whose period difference is \((i,j)\) would require all
three strict inequalities

\begin{equation}
 |(a+b)i+bj|<a+b,\quad |bi+(b+c)j|<b+c,\quad
 |ai-cj|<a+c.
 \label{iv:k107:eq:OI.8a}
\end{equation}

For nonzero integers \(i,j\) of the same weak sign, the first or
second inequality fails: a nonzero first entry contributes
at least \(a+b\) to the first expression, and a nonzero second
entry contributes at least \(b+c\) to the second. For opposite
signs, put their absolute values \(k,l\), each at least one;
the third expression is \(ak+cl\), at least \(a+c\). Thus only the
zero period has overlapping interiors. The area computed
directly from the vertices is \(15r^2+9rz\), exactly
the period covolume. The translates form a closed periodic
union. A missing point would have an open missing
neighbourhood of positive area, contradicting this area
identity in a period parallelogram. They therefore tile
the plane for the stated \(r>0,z\ge0\) domain.

At \(r=0,z>0\), the period map on \(\mathbb Z^2\) is
\((i,j)\mapsto(0,zj)\), with kernel \(\mathbb Z(1,0)\).
The vertices give \(\{0\}\times[-z,0]\); the half-open segment
\(\{0\}\times[-z,0)\) tiles the line \(x=0\) under
\(\{0\}\times z\mathbb Z\). The boundary cone has the exact map in real coefficient coordinates
\[
 (\xi_1,\xi_2)\longmapsto
 \xi_1(0,0,0,1)+\xi_2(0,-1,0,1)
 =(0,-\xi_2,0,\xi_1+\xi_2),\qquad
 (\xi_1,\xi_2)=(z+y,-y).
\]
Thus \(\xi_1,\xi_2\ge0\) is exactly \(-z\le y\le0\), with the two
displayed primitive boundary rays retained in the following cones.
At \(r=z=0\), the strip inequalities give \(x=y=0\).

At \(r=1,z=0\) the polygon is the integral parallelogram
\((0,0),(-5,0),(-9,-3),(-4,-3)\), of area fifteen. Insert every
integral point in this polygon, subdividing every containing
triangle at each step, starting with the least admissible ear.
This gives thirty triangles, each with oriented doubled area one,
and the corresponding thirty regular upper three-cones.

Put \(A_0=(0,0,0,1)\), \(A_1=(0,-1,0,1)\), in the ordered lattice
\((\operatorname{ord}X,\operatorname{ord}Z,\operatorname{ord}R,\operatorname{ord}u)\). Join each upper triangle to \(A_0\).
There are five further cones joining \(A_0,A_1\) to the consecutive
unit edges from \((-9,-3,1,0)\) to \((-4,-3,1,0)\). The remaining
cone joins \(A_0,A_1,(-4,-3,1,0),(0,0,1,0)\); its determinant has
absolute value four. These thirty-six cones have precisely
the support prescribed by \cref{iv:k107:eq:OI.7,iv:k107:eq:OI.8}.

The common refinement below is lifted over these thirty-six full
parents, including the singular index-four cone. Its periodic
stellar subdivisions are morphisms to the same parent character algebra over the same source
parameters. Their full ordered cones, inverse unit columns and
per-parent volume identities construct the \(1501\)-chart regular
infinity filling.

\paragraph{The infinity affine semigroup maps.}\label{iv:k107:part:infinity-maps}

For a regular cone with ordered ray matrix \(B\) of determinant one,
the chart coordinates \(\theta\) satisfy

\begin{equation}
 (X,Z,R,u)=\theta^B.
 \label{iv:k107:eq:OI.9}
\end{equation}

Every row gives the exponent vector of its named character.
The original determinant-four parent has an affine semigroup
chart. In the ray order \(A_0,A_1,(-4,-3,1,0),(0,0,1,0)\), its
inverse ray matrix is

\begin{equation}
 \begin{pmatrix}
 -3/4&1&0&1\\3/4&-1&0&0\\-1/4&0&0&0\\1/4&0&1&0
 \end{pmatrix}.
 \label{iv:k107:eq:OI.10}
\end{equation}

The four primitive dual rays are
\((-3,4,0,4)\), \((3,-4,0,0)\), \((-1,0,0,0)\), \((1,0,4,0)\).
Their column matrix has determinant of absolute value sixty-four.
Their half-open fundamental parallelepiped has exactly sixty-four
integral representatives of the quotient lattice. These representatives
and the four rays generate the complete dual semigroup: write a dual-cone lattice point
as a nonnegative real combination of these rays and subtract
the four integer coefficient floors. Its integral remainder
is exactly one of those representatives.

For each such generator \(m\) and each child \(B\) the coordinate
map is the monomial \(\theta^{mB}\).
Every entry is an integer at least zero. Every binomial
relation is preserved, since equality of the original
character sums gives equality after multiplication by \(B\).
These maps are therefore morphisms to the singular
affine parent, with the original torus character map.
The regular parents use their own four integral dual rows
by the same formula.

These subdivisions are proper on each original affine cone:
their finite supports cover that cone, by the explicit stellar operation and the exact volume
identity for its positive-height slice. The torus map is the
identity; chart intersections are glued by the same character
localizations. Every ray and original parameter multiplicity
remains in these morphisms. The chart algebra is the full character semigroup algebra just
described, with its stated binomial relations.

\paragraph{The infinity source and line maps.}\label{iv:k107:part:infinity-source}

The full lattice period maps on \((x,y,r,z)\) are

\begin{equation}
 L:(x,y,r,z)\mapsto(x+9r,y+3r,r,z),\qquad
 T:(x,y,r,z)\mapsto(x+4r,y+3r+z,r,z).
 \label{iv:k107:eq:OI.11}
\end{equation}

The complete common infinity filling pairs every subdivided face
on the opposite sides through these maps and \(LT^{-1}\).
In affine source and target cones \(B_s,B_t\), the map for
the word \(L^iT^j\) is

\begin{equation}
 \theta'_k=
 f^{(B_t^{-1}(2i+j,0,0,0)^t)_k}
 \prod_l\theta_l^{(B_t^{-1}L^iT^jB_s)_{kl}}.
 \label{iv:k107:eq:OI.12}
\end{equation}

The matrices are integral. The only inverted coordinates are
those excluded from the common face; the inverse uses the
opposite period word and the reciprocal full \(f\) coefficient.
The matching face lists prove these are morphisms of their
localized charts. They commute because their torus
maps are \cref{iv:k107:eq:OI.4} and preserve \(R,u\) and every function in \cref{iv:k107:eq:OI.1}.

The original source functions on each chart are

\begin{equation}
 Z_0=QZ=R^3u^2Z,\qquad W_0=Z^{-1},\qquad Z_0W_0=Q.
 \label{iv:k107:eq:OI.13}
\end{equation}

Their exponent rows are \(y+3r+2z\) and \(-y\), both nonnegative
on every ray. The exact source height is the full Tate
\(Q\) in \hyperref[iv:k107:part:point-periods]{the point-line periods}, and its analytic
inverse to the original Weierstrass source remains
\hyperref[iv:k107:part:tate]{the displayed Tate map}. The line coefficient from \cref{iv:k107:eq:OG.17}
is, in the point/O Cartier modules,

\begin{equation}
 v_2=\frac{\eta P^2XZ}{f_{P^2}(QZ)},\qquad P=Ru.
 \label{iv:k107:eq:OI.14}
\end{equation}

This uses \(f_{P^2}(QZ)=P^2f_{P^2}(Z)\),
the exact theta period identity, including its \(P^2\) factor. Its reciprocal is the inverse point-line arrow.
The proper point-section graphs and their normal coefficients
are the next extension step; \cref{iv:k107:eq:OI.14} specifies their full input.

The physical circle has cocharacter \((1,0,0,0)\); its weights
in each chart are \(B^{-1}(1,0,0,0)^t\).
Finally the original source four-form has coefficient a
nonzero unit times \(R\,dR\wedge du\wedge d\log X\wedge d\log Z\).
Indeed the source Jacobian \((t,s)\) from \((P,R)\) is a unit in \hyperref[iv:k107:part:tate]{the Tate source map},
and \(P=Ru\) gives the displayed \(R\) factor. \cref{iv:k107:eq:OI.3} has determinant
one and preserves the two logarithmic factors after wedging.
Thus the original canonical order on a ray is exactly
\(2r+z-1\). Every chart of the common filling has these integers.

\paragraph{The common periodic refinement.}\label{iv:k107:part:common}
We use the original characters
\((X_c,Z_c,P)=(V_{\rm reg}/Z,Z,P)\). On the punctured
exceptional parameter curve the entire functions \(p\) and \(f_0\)
are units. The two period morphisms are
\[
 L_c(X_c,Z_c,P)=(P^9p^{-3}f_0^2X_c,P^3p^3Z_c,P),
\]
\begin{equation}
 T_c(X_c,Z_c,P)=(P^4p^{-2}f_0X_c,P^3p^2Z_c,P).
 \label{iv:k107:eq:OMF.1}
\end{equation}
They fix \(P,p\), and therefore all the displayed coefficient
functions. Their inverses divide by those same coefficients.
In the ordered valuation lattice
\((\operatorname{ord}X_c,\operatorname{ord}Z_c,\operatorname{ord}P)\),
the word \(L_c^iT_c^j\) sends
\((a,b,h)\) to \((a+(9i+4j)h,b+(3i+3j)h,h)\).
Its full coefficient columns are
\begin{equation}
 u_p(i,j)=(-3i-2j,3i+2j,0)^t,\qquad
 u_f(i,j)=(2i+j,0,0)^t.
 \label{iv:k107:eq:OMF.2}
\end{equation}
The zero-parent character arrow and its inverse are
\[
 (X_c,Z_c)=((X_0Y_0)^{-1},Y_0),\qquad
 (X_0,Y_0)=((X_cZ_c)^{-1},Z_c).
\]
The corresponding one-parent arrows are
\[
 (X_c,Z_c)=(Y_1,X_1^{-1}),\qquad
 (X_1,Y_1)=(Z_c^{-1},X_c).
\]
At infinity \((X_c,Z_c)=(X,Z)\),
\(R=pP\), and \(f_\infty=p^{-6}f_0\);
the inverse is \(P=R/p\). The integral period matrices
and their inverses are those of the preceding period dictionary.
Thus all three arrows preserve the original source and point line
on the common dense torus, with their entire coefficient functions.

The common period matrix and fundamental polygon are
\begin{equation}
 M=\begin{pmatrix}9&4\\3&3\end{pmatrix},\qquad
 H=\operatorname{conv}\{(0,0),(-5,0),(-9,-3),(-4,-3)\}.
 \label{iv:k107:eq:OMF.3}
\end{equation}
The preceding polygon calculation proves that \(H+M\mathbb Z^2\)
covers the plane with disjoint interiors. Its area is \(15\).
For the native zero polygon we first use the two quadrilaterals
\[
 (0,0),(-2,0),(-3,-3),(0,-3),\qquad
 (-3,-3),(-3,-6),(-1,-6),(0,-3).
\]
For the native one and infinity polygons we use their complete
ordered boundaries. In each polygon take the lexicographically first
admissible ear: it has positive oriented area and contains no other
remaining polygon vertex. Then insert every integral point of the
polygon in lexicographic order into every containing triangle.
A point on a common edge is inserted on both sides. These finite
operations give thirty determinant-one triangles in each native
fundamental domain. Their complete ordered vertices, insertion
choices and parent triangles form the input to the refinement below.

For a native triangle \(Q\), the only translates that can meet \(H\)
have indices in
\[
 \mathbb Z^2\cap M^{-1}(H-Q).
\]
The coordinate extrema of this convex difference are attained among
\(M^{-1}(v-w)\), with \(v\) a vertex of \(H\) and \(w\) a vertex
of the transformed native triangle. Their integer ceilings and
floors give exhaustive finite ranges. Intersect the thirty infinity
triangles with these zero translates, and then with the one translates.
Oriented half-plane clipping uses the exact linear interpolation
parameter at each crossing. It gives \(213\) nonempty first intersections
and \(304\) triple intersections, each with positive area; their total
area is \(15\). Their interiors are disjoint because each original
periodic triangulation has disjoint interiors.

Insert every intersection vertex and every period image lying in
\(H\) into every incident edge. The resulting boundary-compatible
polygons have \(251\) distinct vertices. Their boundary identifications
are
\[
 (a,b,h)\longmapsto(a+4h,b+3h,h)
 \quad\text{from }b+3h=0\text{ to }b=0,
\]
\begin{equation}
 (a,b,h)\longmapsto(a+5h,b,h)
 \quad\text{from }3a-4b+15h=0\text{ to }3a-4b=0.
 \label{iv:k107:eq:OMF.4}
\end{equation}
These are \(T_c\) and \(L_cT_c^{-1}\); their inverses have the
negative words and reciprocal full coefficients in
\cref{iv:k107:eq:OMF.1,iv:k107:eq:OMF.2}.
Triangulate each polygon by its lexicographically first admissible
ears. Clear denominators in every height-one vertex and divide by
the gcd to obtain its primitive ray. The result has \(460\) cones;
the largest determinant is \(99\).

For an ordered cone matrix \(N\), enumerate
\(N^{-1}\mathbb Z^3/\mathbb Z^3\) by adding the three columns
of \(N^{-1}\) modulo \(\mathbb Z^3\). The enumerated group has
\(|\det N|\) elements. Every nonzero residue gives an integral
vector in the half-open fundamental parallelepiped. Pass to its
primitive ray \(v\), put \(c=N^{-1}v\), and choose the least tuple
\((\max c_i,\sum c_i,v_3,v)\). Insert \(v\) and all of its period
images in \(H\) into every containing cone. In the present finite
construction every changed cone has \(0\leq c_i<1\), with at least
one positive entry. Replacing its \(i\)-th ray by \(v\) for each
positive \(c_i\) gives a stellar subdivision and changes the
positive determinant to \(c_i\det N<\det N\).
These are nonnegative barycentric subdivisions, so they
preserve the support and agree on all incident faces. The finite
multiset of positive determinants strictly decreases at each step.

The complete sequence has \(388\) periodic insertions and ends with
\(1236\) determinant-one cones. Their height-one areas sum to \(15\).
There are \(1821\) internal edges, each with two incident cones,
and \(66\) boundary edges, each with one cone. Every boundary edge
has exactly one lattice-translate partner; the two identifications
in \cref{iv:k107:eq:OMF.4} give the complete subdivided boundary.
This constructs the regular quotient fan on the specified support.

For each ordered final matrix \(N\), its affine coordinates
\(\theta=(\theta_1,\theta_2,\theta_3)\) satisfy
\begin{equation}
 (X_c,Z_c,P)=\theta^N.
 \label{iv:k107:eq:OMF.5}
\end{equation}
Let \(N_e\) be its translated zero or one parent matrix, and
\((i,j)\) the period word defined by its parent translate. The complete parent arrow is
\begin{equation}
 \theta_{e,\alpha}=
 p^{-(N_e^{-1}u_p)_\alpha}
 f_0^{-(N_e^{-1}u_f)_\alpha}
 \prod_\beta\theta_\beta^{(N_e^{-1}N)_{\alpha\beta}}.
 \label{iv:k107:eq:OMF.6}
\end{equation}
Every exponent in \(N_e^{-1}N\) is a nonnegative integer, and every
unit exponent is integral. This is consequently an affine morphism
on the full child chart. On the common dense torus its inverse first
recovers \((X_c,Z_c,P)\) from the parent characters using the full
word \(L_c^iT_c^j\), then applies the integer matrix \(N^{-1}\).
Thus both coefficient columns are restored before any inverse
character is evaluated. On the infinity parent, in characters
\((X_c,Z_c,R)\), the equality \(R=pP\) instead gives
\begin{equation}
 \theta_{\infty,\alpha}=
 p^{(N_\infty^{-1}(0,0,1)^t)_\alpha}
 \prod_\beta\theta_\beta^{(N_\infty^{-1}N)_{\alpha\beta}}.
 \label{iv:k107:eq:OMF.7}
\end{equation}
Its inverse uses \(P=R/p\) before applying \(N^{-1}\).
The \(3708\) parent arrows use every matrix, original triangle
and ordered period word. Localizing precisely the complementary
face characters gives the overlap maps and their inverse monomials.
The nonnegative subdivisions cover each parent cone. Hence these
arrows glue to proper refinements of the three native toric
quotients constructed above; their inverses on the common dense torus are the exact
character arrows just written.

The original source and point-line maps are
\begin{equation}
 Z_1=pP^3Z_c,\qquad W_1=Z_c^{-1},\qquad Z_1W_1=pP^3=Q,
 \label{iv:k107:eq:OMF.8}
\end{equation}
\begin{equation}
 v_2=\frac{\eta P^2X_cZ_c}{f_{P^2}(pP^3Z_c)}.
 \label{iv:k107:eq:OMF.9}
\end{equation}
The node exponents on \((a,b,h)\) are \(b+3h\) and \(-b\),
nonnegative throughout \(H\). The full Tate-to-Weierstrass inverse
therefore gives the original source on every chart. The point/O
Cartier graph below supplies the marked collar line arrow, and its inverse multiplies
by \(f_{P^2}(pP^3Z_c)/(\eta P^2Z_c)\) to recover \(X_c\).
All factors are evaluated at the recovered source point.
The original physical cocharacter is \((1,0,0)\); the chart weights
are \(N^{-1}(1,0,0)^t\). They are integral, their maximum absolute
value is \(51\), and the maximum primitive ray height is \(24\).

Finally, the complete original volume is
\begin{equation}
 \Omega=-\frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dp\wedge d\log X_c\wedge d\log Z_c.
 \label{iv:k107:eq:OMF.10}
\end{equation}
The minus sign is the determinant \(-1\) of the zero-to-common
character matrix. The coefficient \(2J_{ts}/a_T\) is the full
nonvanishing source function. Substitution of
\cref{iv:k107:eq:OMF.5} gives canonical order \(2h-1\) along a
ray of height \(h\). These character, line, circle and volume
maps fix the marked boundary data for all three endpoint fillings.

\paragraph{The one and infinity endpoint fillings.}\label{iv:k107:part:endpoints}
We extend the complete common boundary just constructed. At infinity
use the ordered characters \((X,Z,R,u)\), with
\begin{equation}
 (X_c,Z_c,P,p)=(X,Z,Ru,u^{-1}),\qquad f_0=u^{-6}f_\infty.
 \label{iv:k107:eq:OML.1}
\end{equation}
The inverse fixes \(X,Z\) and sends \((P,p)\) to \((pP,p^{-1})\).
At one, the common cone with parent word \((i,j)\) has native upper ray
\begin{equation}
 (-b+(3i+3j)h,\ a-(9i+4j)h,\ h,\ 0)
 \label{iv:k107:eq:OML.2}
\end{equation}
for each common ray \((a,b,h)\). The \(1236\) resulting upper
cones are distinct and have precisely the native parallelogram as
support. Their full character morphism, with \(v=p-1\), is
\begin{equation}
 \begin{pmatrix}\log X_c\\\log Z_c\\\log P\\\log v\end{pmatrix}
 =\begin{pmatrix}
 0&1&9i+4j&6(2i+j)\\
 -1&0&3i+3j&0\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix}
 \begin{pmatrix}\log X_1\\\log Y_1\\\log P\\\log v\end{pmatrix}
 +u_p\log p+u_1\log f_1,
 \label{iv:k107:eq:OML.3}
\end{equation}
where \(u_p=(-3i-2j,3i+2j,0,0)^t\) and
\(u_1=(2i+j,0,0,0)^t\). This denotes an integer monomial
with its full units. It requires no logarithm choice. Its inverse is
\[
 X_1=P^{3i+3j}p^{3i+2j}Z_c^{-1},\qquad
 Y_1=P^{-9i-4j}v^{-6(2i+j)}p^{3i+2j}f_1^{-2i-j}X_c,
\]
with \(P,v\) fixed and \(p=1+v\). Substitution in both directions
cancels every displayed factor. Different parent words on a shared
edge differ by the full common periods in
\cref{iv:k107:eq:OMF.1,iv:k107:eq:OMF.2}.

Join each upper cone to \((0,0,0,1)\). At infinity, take every
upper boundary interval on \(y+3h=0\) or \(3x-4y=0\), and
join it to \((0,0,0,1),(0,-1,0,1)\). At one, take every upper
boundary interval on \(3y-x-15h=0\), and join it to
\((0,j,0,1),(0,j+1,0,1)\) for each \(0\leq j\leq5\).
These joins have the full supports of the displayed
height-dependent native polygons. Before subdivision they give
\(1269\) cones at infinity and \(1242\) at one.

Regularize in lexicographic cone order. Enumerate the finite group
\(B^{-1}\mathbb Z^4/\mathbb Z^4\), pass each nonzero residue to its
primitive integral ray, and choose the least
\((\max c_i,\sum c_i,w)\), where \(c=B^{-1}w\).
Insert all period images of that ray in the fundamental support,
and subdivide every containing cone. The positive barycentric
coefficients are strictly below one on every changed cone, so every
child determinant is a smaller positive integer. All inserted rays
have positive third and fourth coordinates. The upper common fan
is therefore preserved. There are \(65\) periodic insertions
at infinity and \(12\) at one; the resulting numbers of regular
four-cones are respectively \(1501\) and \(1284\).

The raw native parents, obtained by the same joins from the thirty
native upper triangles, number \(36\) at each end. The one-end
lower parents have index three; one infinity lower parent has
index four. For each parent the sum of its child volumes agrees
with its own section volume
\begin{equation}
 \operatorname{vol}(B)=
 \frac{\det B}{6\prod_{w\text{ a ray of }B}(w_3+w_4)}.
 \label{iv:k107:eq:OML.4}
\end{equation}
The stellar subdivisions prove disjoint interiors and face
compatibility, and these equalities verify the support separately
on every raw parent.

Here is the full affine map, including the singular parents. Let
\(B_0\) be a raw parent matrix of index \(d\), and let its four
quotient characters be the rows of \(B_0^{-1}\) modulo
\(\mathbb Z^4\). Take every \(e\in\mathbb Z_{\geq0}^4\)
with \(1\leq\sum e_i\leq d\) for which
\(m=e^tB_0^{-1}\) is integral. These monomials generate the invariant
semigroup. Indeed, an indecomposable zero-sum sequence in a finite
group of order \(d\) has length at most \(d\): its successive partial
sums before the last term are distinct, since a repeated partial
sum gives a proper nonempty zero-sum subsequence. Repeated subtraction
of such subsequences proves generation for every invariant monomial.
On a regular child with matrix \(B\), its pullback is exactly
\(\theta^{mB}\). Each exponent is a nonnegative integer. Equal
character sums have equal products, so every parent binomial
relation is preserved. The inverse on the common dense torus
recovers the original four characters and applies \(B^{-1}\).
The parent and child maps consequently preserve the same original
source, point line and full coefficient functions. Their subdivision
supports prove properness.

At infinity the opposite boundary faces are paired by the full
period words
\[
 L:x+9h=0\longrightarrow x=0,\qquad
 T:y+3h+z=0\longrightarrow y=0,
\]
\begin{equation}
 LT^{-1}:3x-4y+15h=0\longrightarrow3x-4y-4z=0.
 \label{iv:k107:eq:OML.5}
\end{equation}
The word \(L^iT^j\) has coefficient column
\((2i+j,0,0,0)^t\) for the entire function \(f_\infty\).
At one the pairings are
\begin{equation}
 L:x=0\longrightarrow x-3h=0,\qquad
 T:3y-x=0\longrightarrow3y-x-15h-18z=0.
 \label{iv:k107:eq:OML.6}
\end{equation}
Their coefficient columns are \((i-j,i-j,0,0)^t\) for \(p\)
and \((0,j,0,0)^t\) for \(f_1\).
For a source chart \(B_s\), target chart \(B_t\), lattice word
\(N\), and any one of these columns \(u\), the complete arrow is
\[
 \theta'=f^{B_t^{-1}u}\theta^{E},\qquad
 E=B_t^{-1}NB_s;
 \quad
 \theta=f^{-E^{-1}B_t^{-1}u}(\theta')^{E^{-1}}.
\]
Use the product of these factors when there are two units.
The periods fix every base variable, so the coefficients in the
inverse are evaluated at the same base point. All columns for
vanishing face coordinates have nonnegative entries in both
localized directions. Exactly the complementary coordinates are
inverted. These formulas are therefore holomorphic inverse maps
on the stated overlaps, including their complete unit cancellation.

The incidence tables have \(2350\) internal facets at infinity and
\(1938\) at one. Both have the exact \(1236\) generic facets;
the remaining \(68\) and \(24\) facets have unique full period
partners. Exhaustiveness of the period search follows from the
polygons themselves. For positive \(h\), put \(t=z/h\). Every
coordinate of \(M(h,z)^{-1}(v-w)\) for two polygon vertices is a
linear-fractional function of \(t\geq0\), hence its extrema occur
at \(0\) or at infinity. The resulting coordinate bounds are
\([-1,1]^2\) at one and
\([-13/9,13/9]\times[-2,2]\) at infinity.
Thus the finite search contains every possible integral period
word; its unique partners establish the complete boundary gluing.

The original source coordinates are
\((Z_0,W_0)=(R^3u^2Z,Z^{-1})\) at infinity and
\((pP^3/X_1,X_1)\) at one. Their ray exponents are respectively
\((y+3h+2z,-y)\) and \((3h-x,x)\), all nonnegative on every
complete chart. Their products are the original Tate parameters.
The full inverse Tate morphism gives the original Weierstrass
source. The complete point-line coefficients are
\begin{equation}
 v_2=\frac{\eta P^2XZ}{f_{P^2}(R^3u^2Z)},\qquad
 v_2=\frac{\eta P^2Y_1}{X_1f_{P^2}(pP^3/X_1)}.
 \label{iv:k107:eq:OML.7}
\end{equation}
Their inverses recover \(X\) and \(Y_1\) by multiplying by the
reciprocal displayed source coefficient. The proper point/O
Cartier graph below specifies these arrows at the section divisors.
The physical cocharacters remain \((1,0,0,0)\) and \((0,1,0,0)\);
all chart weights are exactly \(B^{-1}\delta\).

The original volume is
\begin{equation}
 \Omega=\frac{2J_{ts}}{a_T}\,
 dP\wedge dR\wedge d\log Z\wedge d\log V_{2,T}.
 \label{iv:k107:eq:OML.8}
\end{equation}
At infinity \(V_{2,T}=X\) and \(P=Ru\). The base Jacobian
and the character swap both have negative sign, giving
\begin{equation}
 \Omega=+\frac{2J_{ts}}{a_T}R\,
 dR\wedge du\wedge d\log X\wedge d\log Z.
 \label{iv:k107:eq:OML.9}
\end{equation}
At one \(R=(1+v)P\), \(Z=X_1^{-1}\), and \(V_{2,T}=Y_1\), so
\begin{equation}
 \Omega=-\frac{2J_{ts}}{a_T}P\,
 dP\wedge dv\wedge d\log X_1\wedge d\log Y_1.
 \label{iv:k107:eq:OML.10}
\end{equation}
The full analytic unit \(2J_{ts}/a_T\) occurs in both formulas. They
give canonical order \(2h+z-1\) along each ray. They fix the
orientation and source determinant on these two endpoint fillings.

\paragraph{The zero endpoint and its source cuts.}\label{iv:k107:part:zero-lift}
Use the original native characters and full source functions
\begin{equation}
 (X_0,Y_0,P,p)=(V_{\rm reg}^{-1},Z,P,p),\qquad
 Q=P^3p,\qquad
 f_0=\frac{\lambda_0q\eta^6(p-1)^6}{u_s^6u_t^3}.
 \label{iv:k107:eq:OZC.1}
\end{equation}
Here \(q=t-t_c(s)\), \(t=Pu_t\),
\(s=P(p-1)/u_s\), and
\(V_{\rm reg}=\eta^{-1}f_{P^2}(Z)v_2\).
The native periods are
\begin{equation}
 L(X_0,Y_0)=(P^3f_0X_0,P^3Y_0),\qquad
 T(X_0,Y_0)=(Pf_0X_0,P^6pY_0).
 \label{iv:k107:eq:OZC.2}
\end{equation}
For a common cone whose zero-parent word is \(L_c^iT_c^j\),
the full native-to-common arrow is
\begin{equation}
 \begin{aligned}
 X_c&=P^{9i+4j}p^{-3i-2j}f_0^{2i+j}(X_0Y_0)^{-1},\\
 Z_c&=P^{3i+3j}p^{3i+2j}Y_0,\qquad P_c=P,\quad p_c=p.
 \end{aligned}
 \label{iv:k107:eq:OZC.3}
\end{equation}
Its inverse is
\begin{equation}
 X_0=P^{12i+7j}f_0^{2i+j}(X_cZ_c)^{-1},\qquad
 Y_0=P^{-3i-3j}p^{-3i-2j}Z_c.
 \label{iv:k107:eq:OZC.4}
\end{equation}
Both substitutions contain the complete \(p\) and \(f_0\) factors.
The four-dimensional exponent matrix is
\begin{equation}
 F_{ij}=\begin{pmatrix}
 -1&-1&9i+4j&-3i-2j\\
 0&1&3i+3j&3i+2j\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix},
 \label{iv:k107:eq:OZC.5}
\end{equation}
with coefficient column \((2i+j,0,0,0)^t\) for \(f_0\).
Its inverse is the integral character map in
\cref{iv:k107:eq:OZC.4}, with the corresponding reciprocal
coefficient column. On the generic face, the primitive preimage
of a common ray \((X,Y,h)\) is
\begin{equation}
 (-X-Y+(12i+7j)h,\ Y-(3i+3j)h,\ h,\ 0).
 \label{iv:k107:eq:OZC.6}
\end{equation}
The three-dimensional character matrix has determinant \(-1\),
so it preserves primitivity and absolute lattice determinants.
The \(1236\) native upper triples are distinct and regular.
Their areas are \(1/(2h_1h_2h_3)\); the sum on each of the thirty
native parent triangles is \(1/2\). The full parent word is kept
on every shared face.

Join the upper triples to \((0,0,0,1)\). Extract every upper boundary
interval on \(y+6h=0\) or \(3x-y-3h=0\), and join it to
\((0,0,0,1),(0,-1,0,1)\). This gives \(1274\) initial cones
on the zero polygon support. Its two source bands meet on
\(S(x,y,h,z)=y+3h+z=0\). In lexicographic cone and edge order,
choose the first pair of rays \(a,b\) with \(S(a)S(b)<0\),
insert the primitive ray on
\(S(b)a-S(a)b\) with positive third coordinate, and also insert
all its period images in the fundamental support into every
containing cone. These are genuine stellar subdivisions, with
all nonnegative barycentric coefficients recorded. The complete
sequence has \(291\) periodic source-cut insertions and leaves
\(2974\) cones, each lying in a single source band.

Apply the finite residue choice and periodic subdivision rule used
at the other endpoints. All its inserted rays have positive third
and fourth coordinates, so it fixes the generic upper boundary.
The \(1960\) regularization steps end with \(13465\) regular
four-cones. Every cone lies in exactly one of the \(33\) regular
raw zero parents, obtained by the same joins from the thirty
native triangles. For each child matrix \(B\) and its raw parent
\(B_0\),
\begin{equation}
 \det B=1,\qquad B_0^{-1}B\in M_4(\mathbb Z_{\geq0}).
 \label{iv:k107:eq:OZC.7}
\end{equation}
The parent morphism is
\begin{equation}
 \theta^{\rm parent}_a=
 \prod_b\theta_b^{(B_0^{-1}B)_{ab}}.
 \label{iv:k107:eq:OZC.8}
\end{equation}
On the common torus its inverse uses
\(B^{-1}B_0\), and both maps recover the same four original
characters. The subdivision operations preserve face intersections.
The sums of the child section volumes
\(1/(6\prod_a(h_a+z_a))\) equal the volume of each of the \(33\)
raw parents. Thus these affine arrows assemble to the proper
parent modification on the full zero support.

There are \(26071\) internal facets, each incident to two cones,
\(1236\) generic boundary facets, and \(482\) period facets.
The generic boundary is precisely the common fan pulled back by
\cref{iv:k107:eq:OZC.5}; every occurrence has its parent word.
The native lattice matrices are
\begin{equation}
 L_N=\begin{pmatrix}1&0&3&0\\0&1&3&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \qquad
 T_N=\begin{pmatrix}1&0&1&0\\0&1&6&1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
 \label{iv:k107:eq:OZC.9}
\end{equation}
Every period facet has exactly one partner, with word \(L\),
\(T\), \(LT^{-1}\), or its inverse. For a word \(L^aT^b\)
from chart \(B_s\) to chart \(B_t\), the full arrow is
\begin{equation}
 \theta'_k=f_0^{u_k}\prod_l\theta_l^{E_{kl}},\qquad
 E=B_t^{-1}L_N^aT_N^bB_s,\qquad
 u=B_t^{-1}(a+b,0,0,0)^t.
 \label{iv:k107:eq:OZC.10}
\end{equation}
Its inverse is given by
\begin{equation}
 E^{-1}=B_s^{-1}L_N^{-a}T_N^{-b}B_t,\qquad
 u'=B_s^{-1}(-a-b,0,0,0)^t,
 \quad
 \theta=f_0^{u'}(\theta')^{E^{-1}}.
 \label{iv:k107:eq:OZC.11}
\end{equation}
The matrices fix the first coordinate direction, so
\(E^{-1}u+u'=0\). This proves cancellation of the entire \(f_0\). Both matrices have
nonnegative columns on the vanishing face coordinates. Their
negative exponents occur only in the complementary coordinates,
which are inverted on the overlap. Hence these are holomorphic
inverse maps of the localized charts.

The period search is exhaustive: the two coordinates of
\(M(h,z)^{-1}(H(h,z)-H(h,z))\) lie in
\([-4/3,4/3]\) and \([-7/5,7/5]\). To verify the bounds, evaluate
all vertex differences and put \(t=z/h\geq0\); each coordinate is
linear-fractional in \(t\), and its extrema occur at \(0\) or at
infinity. Every non-generic boundary facet has a ray with \(h>0\),
so its barycenter is covered by these bounds. The finite period
list therefore contains every possible partner. The original
commuting periods fix \(P,p,q\), the selected line multiplier,
and the physical circle throughout this gluing.

The final fan has \(1746\) cones in source band one and \(11719\)
in source band two. In band \(b\in\{1,2\}\) the source is
\begin{equation}
 Z_b=Q^bZ,\qquad W_b=Q^{1-b}Z^{-1},\qquad Z_bW_b=Q.
 \label{iv:k107:eq:OZC.12}
\end{equation}
Its two exponent rows on a ray \((x,y,h,z)\) are
\begin{equation}
 y+3bh+bz,\qquad -y+3(1-b)h+(1-b)z.
 \label{iv:k107:eq:OZC.13}
\end{equation}
Both are nonnegative on every whole cone, and their sum is
\(3h+z\). On the localized common node chart the transition is
\((Z_2,W_2)=(QZ_1,Q^{-1}W_1)\), with inverse
\((Z_1,W_1)=(Q^{-1}Z_2,QW_2)\). The full Tate morphism then gives
the original source functions. The point-line arrow and its inverse are
\begin{equation}
 v_2=\frac{\eta P^{2b}}{X_0f_{P^2}(Z_b)},\qquad
 X_0=\frac{\eta P^{2b}}{v_2f_{P^2}(Z_b)}.
 \label{iv:k107:eq:OZC.14}
\end{equation}
The identity \(f_{P^2}(Q^bZ)=P^{2b}f_{P^2}(Z)\) proves their
agreement with the original point coefficient in both bands.
The proper point/O graph in the next paragraph supplies the
Cartier modules at every apparent zero or pole.

The physical cocharacter is \(\delta=(-1,0,0,0)\), and every
chart has the integral weight vector \(B^{-1}\delta\). The
complete original volume is
\begin{equation}
 \Omega=\frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dp\wedge d\log X_0\wedge d\log Y_0.
 \label{iv:k107:eq:OZC.15}
\end{equation}
Its full unit and positive sign are the original source orientation.
Each ray has canonical order \(2h+z-1\). These are the 
source, line, period and oriented determinant maps of the zero
endpoint used in the normal-bundle calculation.

\paragraph{The marked point and zero-section graph.}\label{iv:k107:part:point-graph}
Use the full source functions, point coefficient and period
maps above. The following graph and Cartier arrows identify their
marked source and line boundary with the original family; they
also specify the full coefficient on each protected source collar.

\paragraph{The point graph and its resolution.}\label{iv:k107:part:point-source}

Write \(Q=P^2R\), \(b=P^2\) and \(e=R\), with every analytic unit in \hyperref[iv:k107:part:tate]{the Tate source map} included.
The Tate representative of \(2G\) is \(b\), and \(be=Q\). In a source band \(j\) put \(x=Q^jZ\), \(y=Q^{1-j}/Z\), so \(xy=P^2R\).
The source period is always its written arrow; changing \(j\) is accompanied
by its \(P^{2j}\) line factor below.

The closure of the graph of \([x:P^2]\) is the blowup of the ideal
\((x,P^2)\), with its strict-transform equations
\begin{equation}
 x=P^2 a,\quad ay=R;\qquad
 P^2=x c,\quad y=Rc.                                    \label{iv:k107:eq:MP.1}
\end{equation}
Both project to the original source by the displayed \(x,y,P,R\), and
therefore preserve the original \(s,t\) through \hyperref[iv:k107:part:tate]{the Tate source map}. On the common open
set \(c=a^{-1}\). The point section is \(a=1\) or \(c=1\). The first chart is
smooth with coordinates \((P,a,y)\), \(R=ay\). The second is the product
of \(xc=P^2\) with the \(R\) coordinate. Its two-chart resolution is
\begin{equation}
 P=uv,\quad x=u,\quad c=uv^2,\quad y=Ruv^2;
 \qquad
 P=uv,\quad x=u^2v,\quad c=v,\quad y=Rv.                 \label{iv:k107:eq:MP.2}
\end{equation}
The two charts overlap by
\((u_2,v_2)=(v_1^{-1},u_1v_1^2)\), with inverse
\((u_1,v_1)=(v_2u_2^2,u_2^{-1})\).
On the first dense chart the projection inverse is
\(u=x,v=P/x\); on the second it is \(v=c,u=P/c\).
The graph chart inverses are \(a=x/P^2\) and \(c=P^2/x\)
on their stated dense opens. Their maps give the ordered \(P,P,R\) resolution of
\(xy=P^2R\). The projection is the composition of the graph blowup and
this explicit \(A_1\) resolution. These are proper morphisms over the
original parameter bidisc. The original zero section lies
in its separate source chart \(x\) near \(1\) (or the adjacent-period chart).
On \(Q\ne0\) their Tate points cannot coincide: equality would give
\(P^2=Q^k\); the valuations for \(0<|P|,|R|<1\) exclude
this for every integer \(k\). Indeed \(k\le0\) would make the right side
have modulus at least one, and \(k\ge1\) gives \(1=P^{2k-2}R^k\), whose modulus
is strictly less than one. Over the parameter axes the strict point
remains in \(a=1\) or \(c=1\), with \(x=P^2\) small, whereas the zero section is
in \(x\) near \(1\). These are disjoint source neighbourhoods on the graph.

\paragraph{The complete point and zero-section modules.}\label{iv:k107:part:point-modules}

The complete theta identity on a source-node neighbourhood is
\[
 b f_b(x)=(b-x)E_{b,e}(x,y),
\]
\begin{equation}
 E_{b,e}=
 \frac{\prod_{r\ge1}(1-Q^{r-1}ex)(1-Q^{r-1}by)}
 {(1-x)\prod_{r\ge1}(1-Q^r x)(1-Q^{r-1}y)}.              \label{iv:k107:eq:MP.3}
\end{equation}
This is obtained by factoring the \(r=0\) factor from
\(\Theta_Q(x/b)/\Theta_Q(x)\) and substituting \(Q=be=xy\). On the
chosen closed small node chart all factors in the displayed ratio
are units; the products converge normally and their reciprocals do
also. Its central value is one. The Miller coefficient \(\eta\) is the full point-frame function
defined above and remains in all following arrows. The source
differential scale remains \(a_T\).

Let \(v_2\) be the coefficient in the original canonical meromorphic
point-line frame. The exact \cref{iv:k107:eq:OG.17}/band arrow is
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2j} f_b(x)v_2,
 \qquad v_2=\eta P^{2j}V_{\rm reg}/f_b(x).                    \label{iv:k107:eq:MP.4}
\end{equation}
This equality denotes a morphism of the specified Cartier modules.
In \cref{iv:k107:eq:MP.1} use \(e_a=1/(a-1)\), \(e_c=1/(c-1)\) as the local meromorphic
point-divisor generators, and write \(v_2=e_aA=e_cC\). Direct substitution
in \cref{iv:k107:eq:MP.3} gives the full frame arrows and their inverses:
\begin{equation}
 V_{\rm reg}=-\eta^{-1}P^{-2j}E_{b,e}A,
 \qquad A=-\eta P^{2j}E_{b,e}^{-1}V_{\rm reg},               \label{iv:k107:eq:MP.5}
\end{equation}
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2j}c^{-1}E_{b,e}C,
 \qquad C=\eta P^{2j}cE_{b,e}^{-1}V_{\rm reg}.                \label{iv:k107:eq:MP.6}
\end{equation}
The apparent \(c\) pole in \cref{iv:k107:eq:MP.6} has its stated Cartier type. It is
present when pulling back to the two \cref{iv:k107:eq:MP.2} charts. On their point
neighbourhood \(c\) is a unit. On the two point charts \(e_c=-ae_a\),
so \(C=-cA\). Substitution verifies exactly the equality of \cref{iv:k107:eq:MP.5} and
\cref{iv:k107:eq:MP.6}, including the minus sign, \(\eta\) and every \(P\) power.

Near \(O\), let \(x\) be near \(1\) and use its generator \(e_O=x-1\) for
the negative point divisor. The full smooth-chart theta unit \(E_O\) is
\[
 f_b(x)=\frac{x-b}{b(x-1)}E_O,
\quad E_O=
 \frac{\prod_{r\ge1}(1-Q^r x/b)(1-Q^r b/x)}
 {\prod_{r\ge1}(1-Q^r x)(1-Q^r/x)}.
\]
Here \(Q/b=R\), so \(E_O\) and its reciprocal extend through the whole
small parameter bidisc. With \(v_2=e_OC_O\) the arrow is
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2j-2}(x-P^2)E_O C_O,
 \quad C_O=\eta P^{2j+2}(x-P^2)^{-1}E_O^{-1}V_{\rm reg}.
                                                               \label{iv:k107:eq:MP.7}
\end{equation}
The extra factor \(P^2\) at \(O\) is present. The relation with the original
\(M_2\) module is \(r_2=f_2^{-1}\) in \cref{iv:k107:eq:OG.1} and the telescoping theta identity in \cref{iv:k107:eq:OG.17};
\cref{iv:k107:eq:MP.4} is exactly that relation before the graph substitutions. Thus
\cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7} carry both original marked divisors and the original
point-to-tensor coefficient.

\paragraph{The action on the full point frames.}\label{iv:k107:part:point-action}

For the source period \(H\), set \(j'=j-1\) after applying
\((Z,V_{\rm reg})\mapsto(QZ,P^2V_{\rm reg})\). Then \(x,y\) and each coefficient \(A,C,C_O\)
in \cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7} are unchanged. This proves the full module
square on both source-node charts and on O.

For the suspension \(B\), write
\begin{equation}
 d_B=\lambda q\eta^6t^{-3},\quad
 (Z,V_{\rm reg})\longmapsto(P^{-3}Z,d_B V_{\rm reg}).             \label{iv:k107:eq:MP.8}
\end{equation}
If the target band is \(j'\), its full source coordinate is
\(x'=Q^{j'-j}P^{-3}x\). The meromorphic point coefficient transforms by
\begin{equation}
 v_2'=d_B P^{2(j'-j)}\frac{f_b(x)}{f_b(x')}v_2.          \label{iv:k107:eq:MP.9}
\end{equation}
The inverse has the reciprocal coefficient evaluated at the 
inverse source point. \cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7}, on source and target, give
its local module coefficients by substitution, with both theta
units and their marked sections. At \(j'=j\) this is exactly
the six-factor chronological Hom in \cref{iv:k107:eq:OG.2}: the original \(f_2\) theta identity
telescopes through all three source translations. For general \(j'\)
the equality \(f_b(Q^rz)=b^rf_b(z)\) supplies precisely the displayed
\(P^{2(j'-j)}\).

On a common/end chart all \(x,y,P,R\) are the explicit monomials and
full units of \cref{iv:k107:eq:OMF.8,iv:k107:eq:OMF.9}, \cref{iv:k107:eq:OML.7} and \cref{iv:k107:eq:OZC.12,iv:k107:eq:OZC.13,iv:k107:eq:OZC.14}. Pulling \cref{iv:k107:eq:MP.1} back
means blowing up the ideal generated by those two functions. The source and line coefficient
morphisms above specify the marked finite graphs needed by that
pullback. Period-translated graph owners are carried by the full source and
line maps just displayed. On each protected boundary collar \(P\ne0\),
the graph ideal is principal and these module arrows and their
reciprocals give the boundary identification used below.

\paragraph{Fixed faces and their full normal maps.}\label{iv:k107:part:fixed}
The common refinement and its three endpoint fillings carry the full
period maps, source characters and line coefficients just constructed.
We first calculate the closed generic and compact corner strata.
The six lower source surfaces have their marked boundary; their
reference doubles are constructed below.

In a regular chart with ordered ray matrix \(N\), write the native
characters as \(z=\theta^N\). The physical cocharacter is \((1,0,0)\)
on the common charts and, respectively,
\((-1,0,0,0),(0,1,0,0),(1,0,0,0)\) on the zero, one and infinity charts.
The coordinate weights are \(w=N^{-1}\delta\). Setting exactly the
nonzero-weight coordinates to zero gives the open fixed stratum of
that chart. The other coordinates and their zero loci give all its
tangent charts. The minimal fixed face consists of precisely those
columns with nonzero weight.

For two charts on an internal common face, the character arrow is
\begin{equation}
 \theta'=\theta^{N_t^{-1}N_s}.\label{iv:k107:eq:MF.1}
\end{equation}
On a period face let \(T\) be its native period matrix and
\(u_\alpha\) its full coefficient columns. The two arrows are
\[
 \theta'_k=\prod_\alpha f_\alpha^{(N_t^{-1}u_\alpha)_k}
             \prod_l\theta_l^{(N_t^{-1}TN_s)_{kl}},
\]
\begin{equation}
 \theta_l=\prod_\alpha f_\alpha^{-(N_s^{-1}T^{-1}u_\alpha)_l}
             \prod_k(\theta'_k)^{(N_s^{-1}T^{-1}N_t)_{lk}}.
 \label{iv:k107:eq:MF.2}
\end{equation}
Here each \(f_\alpha\) is the complete extending coefficient on the
specified endpoint domain. The orders of a vanishing \(p\) or \(p-1\)
are already in \(T\). The overlap inverts exactly the coordinates
outside the shared face. The two matrix compositions are identities,
and their coefficient columns cancel before evaluation at the recovered
source point. Consequently these are inverse morphisms of the full
localized charts.

For every fixed face, apply the period word to each of its rays and
to the entire containing chart. Its inverse is the negative word with
the reciprocal full coefficient. The resulting face occurrences are
identified only on their shared internal or period faces. A remaining
period cycle has its integer word and full line coefficient.
This procedure gives \(1006\) generic curves and \(115\) generic
surfaces. The compact endpoint strata are \(9567\) points, \(916\)
curves and \(52\) surfaces at zero, \(30\) points at one, and
\(200\) points and \(30\) curves at infinity. The one endpoint also
has six lower surfaces, with normal weights \((-1,1)\) and their
nonzero source-period cycles. Every generic face has its full owner
map to one common face, and all common faces occur at each endpoint.

The normal block of each arrow is the permutation of its labelled
normal coordinates followed by the displayed tangent monomial and
restricted full unit. To see that these are the derivatives,
differentiate the physical-circle invariance of a unit in a nonzero
weight direction at a fixed point. That derivative vanishes; the
remaining derivative of the coordinate arrow is precisely its
restricted coefficient. This also handles equal nonzero weights.

\paragraph{The three base clutches.}\label{iv:k107:part:base-clutches}
Let \(N\) be a common three-cone and choose its upper-star
owner at each endpoint. Its three upper rays map to \(N\); write
\(a_e\) for its complementary lower ray and \(F_e\) for its full
endpoint-to-common exponent matrix. The normal coefficient map is
\begin{equation}
 \theta_{{\rm common},k}=U_{e,k}t_e^{d_{e,k}}
       \theta_{{\rm end},k},\qquad
 d_e=N^{-1}F_ea_e.\label{iv:k107:eq:MF.3}
\end{equation}
The complete unit \(U_e\) is obtained by applying \(N^{-1}\) to
every coefficient column of the owner. Its inverse divides by the
same unit at the inverse source point. In particular, the infinity
map uses \(P=Ru\), the zero ray has its positive
\(P\)-height, and the one map includes \(f_0=v^6f_1\) in its
\(v\)-column.

A vector in the extending end frame has common coefficient
\(U_et_e^{d_e}\). The common meromorphic frame therefore has
coefficient \(U_e^{-1}t_e^{-d_e}\) in that end frame. Taking its
divisor gives
\begin{equation}
 d_k=-\sum_{e=0,1,\infty}d_{e,k}.\label{iv:k107:eq:MF.4}
\end{equation}
The unit has zero divisor on its extending disc, while its entire
boundary function remains in the clutch. Transporting a reference
frame uses the same map and reciprocal, so its boundary winding is
preserved. The full original-volume adjunction is
\begin{equation}
 \sum_k(2h_k-1)d_k+
 \sum_e\{2r(a_e)+z(a_e)-1\}=-2-\sum_kd_k.
 \label{iv:k107:eq:MF.5}
\end{equation}
Here \(z(a_e)=1\), and \(r(a_e)\) is the native source height.
These identities hold for every common cone, with its complete
three lower columns.

\paragraph{The closed generic surfaces.}\label{iv:k107:part:surfaces}
For each of the \(115\) surfaces, order the normal rays
\(n_-,n_+\) by their negative and positive physical weights.
Its two common tangent charts have opposite primitive quotient rays.
After applying the inverse period word, write their tangent
lifts as \(t_0,t_1\). Their reciprocal coordinates, including the
restricted units, give the two charts of the fibre \(\mathbb P^1\).
The endpoint clutches attach the three discs to the original base
\(\mathbb P^1_p\). The normal fibre degrees are
\begin{equation}
 (d_-,d_+,0)^t=-[n_-,n_+,t_0]^{-1}(t_0+t_1).
 \label{iv:k107:eq:MF.6}
\end{equation}
The two section self-degrees and their normal degrees are obtained
from \cref{iv:k107:eq:MF.4}, using the corresponding tangent and
normal columns. Thus both labelled section frames are included.

Quotient every containing endpoint cone by the saturated normal
lattice. Its full star is a regular half-plane fan with opposite
boundary rays. The ordered quotient edges form a connected path,
with each internal ray on exactly two edges and each boundary ray
on one. Their determinant-one pairs exhaust the half-plane.
The upper-star owners identify its boundary rays with the two
labelled sections. Each interior ray gives a central
component \(D_r\), of multiplicity its endpoint order \(z(r)\).
For consecutive rays, the full ambient wall relation is
\begin{equation}
 (d_-(D_r),d_+(D_r),D_r^2,0)^t
   =-[n_-,n_+,r,\mathrm{left}]^{-1}
                 (\mathrm{left}+\mathrm{right}).
 \label{iv:k107:eq:MF.7}
\end{equation}
This computes the integral normal degrees and self-degree with the
normal basis. The restricted full units are nonzero constants
on each central component, since its base parameters are fixed.

To contract an interior quotient ray, choose the lexicographically
first ray equal to the sum of its neighbours. If its ambient lifts
are \(v,v_a,v_b\), put
\[
 v-v_a-v_b=e_-n_-+e_+n_+.
\]
The two surface charts map to the parent by \((x,y)\mapsto(x,xy)\)
and \((x,y)\mapsto(xy,y)\), in the neighbouring primitive
bases. Their inverse charts divide the second coordinate by the
first, or the first by the second, respectively. In the normal
coordinates the full arrow is
\[
 c_{\pm,{\rm parent}}=U_\pm\,\tau^{e_\pm}
                  c_{\pm,{\rm child}},\qquad
 c_{\pm,{\rm child}}=U_\pm^{-1}\tau^{-e_\pm}
                  c_{\pm,{\rm parent}},
\]
where \(\tau=0\) defines the exceptional divisor and \(U_\pm\)
is the coefficient from \cref{iv:k107:eq:MF.2}.
In the first child ordered as \((n_-,n_+,v_a,v)\), the full
parent-frame map is
\[
 (z_-,z_+,r,e)\longmapsto
 (z_-e^{e_-},z_+e^{e_+},re,e).
\]
On the parent open \(B\ne0\), its inverse is
\((w_-,w_+,A,B)\mapsto
(w_-B^{-e_-},w_+B^{-e_+},A/B,B)\).
The second child ordered as \((n_-,n_+,v,v_b)\) maps by
\[
 (z_-,z_+,e,r)\longmapsto
 (z_-e^{e_-},z_+e^{e_+},e,er),
\]
with inverse
\((w_-,w_+,A,B)\mapsto
(w_-A^{-e_-},w_+A^{-e_+},A,B/A)\) on \(A\ne0\).
Composing with a period-owner frame inserts exactly the full
\(U_\pm\) factors and their reciprocals above.
Equivalently, this is the everywhere defined Cartier-module isomorphism
\[
 N_{\pm,{\rm child}}\simeq
 \pi^*N_{\pm,{\rm parent}}\otimes\mathcal O(-e_\pm E),
\]
whose generator is \(U_\pm\tau^{e_\pm}\); its inverse uses the
reciprocal generator. This types the coefficient even when an
exponent is negative.

The complete contractions leave one multiplicity-one fibre component
at each endpoint. They comprise \(358\) blowdowns at zero, none at
one and \(5\) at infinity. At every step the full matrices, normal
degrees and section incidence are determined by the displayed rays.
A section meeting that exceptional component gains one in its
self-degree and \(e_\pm\) in its normal degree on contraction.
This reconstructs the minimal ruled surface with its two
labelled sections and all inverse blowup charts.

On the minimal surface let \(S_0^2=h\), \(S_0F=1\), \(F^2=0\).
For a normal line of fibre degree \(d_i\) and section degree \(a_i\),
its class is \(d_iS_0+(a_i-d_ih)F\). The character transition above
identifies this line with the original normal line after tensoring
by every specified exceptional Cartier factor. The minimal products are
\[
 N_i^2=2d_ia_i-d_i^2h,\qquad
 N_-N_+=d_-a_++d_+a_--d_-d_+h.
\]
Each inverse blowup changes these three products by
\((-e_-^2,-e_-e_+,-e_+^2)\). The other section has self-degree
\(-h\) and normal degrees \(a_i-hd_i\), which also follow from
its full clutch. The tangent class has \(p_1=-3b\) after \(b\)
blowups: the displayed blowup maps give \(c_1^2=8-b\) and Euler
number \(4+b\). These calculations determine all three normal
products and the tangent class on each closed surface.

\paragraph{Compact corner stars and normal links.}\label{iv:k107:part:corners}
A compact point has one full regular chart with its four physical
weights. A compact curve has two primitive reciprocal tangent charts;
the ambient wall relation determines its three normal degrees.
Each of the \(52\) compact zero-end surfaces has a complete regular
quotient fan. Its cyclic rays have adjacent determinant one and
exhaust its full chart-edge graph.

Choose one regular chart as a quotient basis. Subtract its two
normal character rows from each other chart's normal rows, then
restrict the differences to the two tangent columns. The resulting
integral characters give each normal Cartier divisor, with its
full constant unit. Evaluating them on the ordered quotient rays
gives the coefficients \(a_i\). The intersection matrix has adjacent
entries one, nonadjacent entries zero, and
\(D_i^2=-\det(v_{i-1},v_{i+1})\). Thus its bilinear pairing computes
both normal squares and their mixed product directly from the
line characters. The two coordinate characters give the
integral divisor relations; deleting any adjacent primitive basis
pair and solving those two relations is the inverse passage to a
Picard basis. The tangent anticanonical divisor is \(\sum_iD_i\)
and the Euler number is the number of complete two-cones. Therefore
\(p_1=(\sum_iD_i)^2-2\#\{\text{two-cones}\}\). This supplies all
compact surface classes from their full coefficient maps.

For a fixed surface with physical normal weights \(a,b\), put
\(x=\int c_1(N_-)^2\), \(y=\int c_1(N_-)c_1(N_+)\),
\(z=\int c_1(N_+)^2\) and \(p=\int p_1(TF)\).
The positive hyperplane line \(U\) on its weighted normal link gives
\[
 B=x/a^2+y/(ab)+z/b^2,\qquad k_U=B/(ab),
\]
\begin{equation}
 \ell_U=\{p-x-z-2(a/b+b/a)y+(a^2+b^2)B\}/(ab).
 \label{iv:k107:eq:MF.8}
\end{equation}
These are the full normal-link expansions of
\hyperref[iv:proof:K99:E102]{the weighted normal-link formulas} and
\hyperref[iv:k57:part:stokes]{the finite-chart Stokes calculation}.
For clarity, the physical line \(M\) is identified with \(U^*\)
by fibrewise evaluation. In a local frame \(e\) of \(M\), the
map sends \(ze\) to the functional \(ae^*\mapsto za\);
the inverse sends a functional to its value on \(e^*\), multiplied
by \(e\). If \(e'=ge\), the dual frame is \((e')^*=g^{-1}e^*\),
so both maps agree on overlaps. The inverse transition functions
have logarithmic derivatives of opposite signs, giving
\(c_1(M)=-c_1(U)\). Hence both odd characteristic numbers change
sign under this associated-line map.

For a curve with normal weights \(w_i\) and degrees \(d_i\), set
\(H=\sum_i d_i/w_i\). The same expansion gives
\begin{equation}
 k_U=-H/\prod_iw_i,\qquad
 \ell_U=\{2\sum_iw_id_i-(\sum_iw_i^2)H\}/\prod_iw_i.
 \label{iv:k107:eq:MF.9}
\end{equation}
A point contributes \((1,\sum_iw_i^2)/\prod_iw_i\) for \(U\).
The denominators include every finite slice order.
The physical \(M\) contributions use the negative of these pairs.
All are oriented as inner normal links; the outer-boundary map is
applied after the lower/reference doubles have been attached.

The complete generic-surface sum is
\begin{equation}
 (k_M,\ell_M)_{115\ {\rm surfaces}}=
 \left(\frac{4781015843}{177811200},
       \frac{22829165231}{889056000}\right).
 \label{iv:k107:eq:MF.10}
\end{equation}
The compact corner sums are
\begin{equation}
\begin{aligned}
 (k_M,\ell_M)_0&=
 \left(\frac{5345300294108331663024931}{585209205153798559488000},
       -\frac{3031194659484189521871217}{34424070891399915264000}\right),\\
 (k_M,\ell_M)_1&=(6,44),\\
 (k_M,\ell_M)_\infty&=(-64/9,-404/9).
\end{aligned}\label{iv:k107:eq:MF.11}
\end{equation}
Each summand is determined by its ordered rays, full owner word,
normal characters and the preceding formulas. The lower source
surfaces have their nonzero period \(L=H^{-1}\), acting by
\((X,Y)\mapsto(P^3pX,PpY)\). Their full \(P\) factors and original
point modules enter the reference calculation below.

\paragraph{The closed generic curves.}\label{iv:k107:part:curves}
The full common and endpoint arrows above determine the normal
bundles of the \(1006\) generic fixed curves. The point/O module
maps remain part of their marked boundary dictionary.

\paragraph{The three discs on each generic curve.}\label{iv:k107:part:curve-charts}

For a common cone write its ordered ray matrix \(N\) and physical weight
vector \(w=N^{-1}(1,0,0)^t\). The \(1006\) cones for which all three entries are
nonzero have fixed locus given by the vanishing of their three toric
coordinates, with \(p\) as the remaining parameter. The complete fixed-face
extraction has one occurrence of each such face and trivial period
stabilizer. A nonzero common period adds an invertible lattice translate
proportional to ray height; it cannot preserve the finite full-dimensional
face. The endpoint owners defined above give one regular disc chart at each of
\(p=0\), \(p=1\), \(p=\infty\). Their transverse parameters are respectively
\(p\), \(v=p-1\) and \(u=p^{-1}\), each of multiplicity one. Thus these charts complete
each generic fixed locus to the curve \(\mathbb P^1_p\).

The zero chart is taken from the complete source-cut common lift.
Its three upper rays map to \(N\) under its full character matrix. Its
fourth ray is the native lower ray, denoted \(l_0\). This ray can have
positive native \(P\)-height. Its coordinates are those of the displayed source-cut ray.
The one and infinity upper-star owners have the lower ray
\((0,0,0,1)\) in their respective native orders.

\paragraph{The full curve coefficient arrows.}\label{iv:k107:part:curve-source}

The common character order is \((X_c,Z_c,P)=(V_{\rm reg}/Z,Z,P)\). For the zero owner
with common word \((i_0,j_0)\), the full map from \((X_0,Y_0,P,p)\) is

\[
 \begin{pmatrix}\log X_c\\\log Z_c\\\log P\end{pmatrix}
 =F_0\begin{pmatrix}\log X_0\\\log Y_0\\\log P\\\log p\end{pmatrix}
 +(2i_0+j_0,0,0)^t\log f_0,
\]
\begin{equation}
 F_0=\begin{pmatrix}
 -1&-1&9i_0+4j_0&-3i_0-2j_0\\
 0&1&3i_0+3j_0&3i_0+2j_0\\
 0&0&1&0
 \end{pmatrix}.
 \label{iv:k107:eq:MCV.1}
\end{equation}

This is notation for the integer monomial map; it makes no
choice of logarithm. The entire coefficient
\(f_0=\lambda_0q\eta^6(p-1)^6/(u_s^6u_t^3)\) is used. It is a unit on this
zero-end domain. The inverse matrix and inverse unit column are
those in \hyperref[iv:k107:part:zero-lift]{the complete zero-end subdivision}.

For the one owner with common word \((i_1,j_1)\), in native order
\((X_1,Y_1,P,v)\) the map is

\begin{equation}
 F_1=\begin{pmatrix}
 0&1&9i_1+4j_1&6(2i_1+j_1)\\
 -1&0&3i_1+3j_1&0\\
 0&0&1&0
 \end{pmatrix},
 \label{iv:k107:eq:MCV.2}
\end{equation}

with full \(p\) coefficient \((-3i_1-2j_1,3i_1+2j_1,0)\) and full \(f_1\) coefficient \((2i_1+j_1,0,0)\). Here \(p=1+v\) and \(f_0=v^6f_1\). The sixfold zero of \(f_0\) is already
in the \(v\) column of \(F_1\). The one-end inverse includes these same functions.

For the infinity owner, the character map is exactly

\begin{equation}
 F_\infty=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&1\end{pmatrix},
 \qquad (X_c,Z_c,P)=(X,Z,Ru).
 \label{iv:k107:eq:MCV.3}
\end{equation}

Thus its lower-ray image is \((0,0,1)^t\), including the \(u\) factor in \(P\).
The full identity \(f_\infty=u^6f_0\) and all period coefficients remain in
the atlas. The common owner here requires no additional period word.

\paragraph{The directed normal degrees.}\label{iv:k107:part:curve-normals}

Let \(B_e\) be the ordered four-ray matrix at an end \(e\), and let \(k_e\)
be its transverse disc column. In common toric coordinates the exact
matrix is \(N^{-1}F_eB_e\). The other three columns are precisely the three
common coordinate vectors, in their recorded permutation. Therefore
the full normal map is diagonal after that permutation, with coefficient

\begin{equation}
             \theta_\alpha
       =t_e^{c_{e,\alpha}}\,U_{e,\alpha}\,z_{e,\alpha},
 \qquad c_e=N^{-1}F_e(B_e)_{k_e}.
 \label{iv:k107:eq:MCV.4}
\end{equation}

Every \(U_e\) is the unit obtained by multiplying the full coefficient
vectors in \cref{iv:k107:eq:MCV.1,iv:k107:eq:MCV.2,iv:k107:eq:MCV.3} by \(N^{-1}\). These formulas define them and their inverse maps for
each curve. All unit arguments are preserved in their Cartier/source
charts. On the fixed curve the derivative of a unit multiplied by a
vanishing normal coordinate contributes no additional linear normal
term. The displayed diagonal factors are therefore the normal
derivative, including cases of equal circle weights.

The coordinate relation fixes the Chern sign. A local normal vector
frame maps to \(t_e^{c_e}U_e\) times the common frame. The common meromorphic
frame consequently has local coefficient \(t_e^{-c_e}U_e^{-1}\). Its divisor
gives the three normal degrees

\begin{equation}
                 d_\alpha=-c_{0,\alpha}-c_{1,\alpha}
                                      -c_{\infty,\alpha}.
 \label{iv:k107:eq:MCV.5}
\end{equation}

These coefficient maps define the full unit clutch; the units are nonzero in the
disc to which each belongs, so their local divisor orders are zero. Their
zeros or poles at a different end are already carried by that end's
character map and coefficient decomposition.

The original point coefficient, in a source band \(j\), is
\[
 v_2=\eta P^{2j}V_{\rm reg}/f_{P^2}(Q^jZ).
\]
Each end record keeps its source band and full period word.
\cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7,iv:k107:eq:MP.8,iv:k107:eq:MP.9} identify the point/O module frames with the 
\(P^{-2j}\) and \(P^{-2j-2}\) coefficients and the directed
suspension Hom.
Thus the normal maps above belong to that specified total-line atlas;
their physical action is the original action on \(M_2\).

Here is the entire point-frame composition for an owner word \((i,j)\).
In both native zero and one coordinates the common period arrow is

\begin{equation}
 Z_c=P^{3i+3j}p^{3i+2j}Z_n,\qquad
 (V_{\rm reg})_c=P^{12i+7j}f_0^{2i+j}(V_{\rm reg})_n.
 \label{iv:k107:eq:MCV.5a}
\end{equation}

If the native source band is \(b\) and the common band is \(1\), substitution
into the two module arrows in \cref{iv:k107:eq:MP.4} gives

\begin{equation}
 (v_2)_c=P^{12i+7j+2-2b}f_0^{2i+j}
 \frac{f_{P^2}(Q^bZ_n)}{f_{P^2}(QZ_c)}(v_2)_n.
 \label{iv:k107:eq:MCV.5b}
\end{equation}

The analytic \(\eta\) is unchanged because these source periods fix its base
arguments. The inverse of \cref{iv:k107:eq:MCV.5b} is its reciprocal evaluated at the
inverse source point of \cref{iv:k107:eq:MCV.5a}. The ratio denotes the specified
Cartier-module morphism; \cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7} give its nonzero frame coefficients at the
point and O. At infinity the owner word is zero and the full parameter
substitution \(P=Ru\) gives the same expression directly. These formulas
give the point frame used to compute any normal Chern degree.

\paragraph{The curve volume and characteristic contribution.}\label{iv:k107:part:curve-residue}

The original canonical orders along common normal rays are \(2h_\alpha-1\).
On the transverse end divisor the order is \(2r_e+t_e-1\), where \(r_e\) is its
native source height and its disc multiplicity \(t_e\) equals one. The full
original-volume adjunction is consequently

\begin{equation}
 \sum_\alpha(2h_\alpha-1)d_\alpha+2\sum_e r_e
                       =-2-\sum_\alpha d_\alpha.
 \label{iv:k107:eq:MCV.6}
\end{equation}

The nonzero \(r_0\) terms from the zero source-cut lower rays are
included. The infinity map \(P=Ru\) is also included in \cref{iv:k107:eq:MCV.4}. \cref{iv:k107:eq:MCV.6} holds on every curve by the displayed normal and canonical-divisor maps; it includes the 
original volume and its exceptional factor.

Write the three nonzero physical weights as \(w_\alpha\) and the normal
Chern roots as \(d_\alpha h\), where
\(h=c_1(\mathcal O_{\mathbb P^1_p}([\infty]))\).
The divisor section has one positive zero at \(\infty\), so
\(\int_{\mathbb P^1_p}h=1\) in the complex orientation, and
\(h^2=0\). Put \(W=\prod_\alpha w_\alpha\), \(S=\sum_\alpha d_\alpha/w_\alpha\),
\(T=\sum_\alpha w_\alpha d_\alpha\), and \(Q_w=\sum_\alpha w_\alpha^2\). Expansion of the 
equivariant normal Euler product gives for the universal line \(U\) the two quantities \(-S/W\) and \((2T-Q_wS)/W\). The physical nonzero-vector line is \(M=U^*\), with the evaluation and inverse already displayed. Its inner pair is therefore

\begin{equation}
              k_M=\frac{S}{W},\qquad
              \ell_M=\frac{Q_wS-2T}{W}.
 \label{iv:k107:eq:MCV.7}
\end{equation}

The Euler product is
\(Wu^3(1+Sh/u)\), and the equivariant Pontryagin numerator is
\(Q_wu^2+2Thu\). Expanding their reciprocal product in \(h^2=0\)
shows that the coefficient of \(h/u\) in
\((4u^3-up_1)/(24\,\mathrm{Euler})\) is
\(((Q_w-4)S-2T)/(24W)\). Its negative is exactly
\((4k_M-\ell_M)/24\), with the physical dual map already specified.
Every weight denominator and finite slice order remains in this
identity.

All three endpoint matrices, source bands and full coefficient
columns enter the \(1006\) curve summands. Their zero-end
source heights include positive values up to \(24\); they occur
in the volume adjunction. The resulting sums are
\[
 \sum k_M=-\frac{22185893699497035018068251}
                    {585209205153798559488000},\qquad
 \sum\ell_M=\frac{3004030813267808219605753}
                   {34424070891399915264000},
\]
\begin{equation}
 \sum\frac{4k_M-\ell_M}{24}
 =-\frac{190220542344953577966763}{19108872005021993779200}.
 \label{iv:k107:eq:MCV.8}
\end{equation}
These are the complete curve sums determined by the three full
normal clutch maps. Adding the generic surfaces and compact
corners above gives \((-3,24)\), before the six lower/reference
doubles are attached.

\paragraph{The auxiliary action on the same closed surfaces.}
\label{iv:k107:part:surface-localization}
The common auxiliary cocharacter \((0,1,0)\) transports to
\((-1,1,0,0)\), \((-1,0,0,0)\) and \((0,1,0,0)\) at the zero,
one and infinity ends. These are the exact images under the inverse
character matrices. They have zero base-parameter coordinates;
therefore the entire coefficient functions in the period and normal
maps are fixed. The action glues on each of the \(115\) closed
surfaces, and the normal arrows give its equivariant line lifts.
Adding the original physical cocharacter changes only the normal
lift, because that circle fixes the surface pointwise.

The two labelled sections are the complete fixed curves of this
auxiliary action. Every other fixed point comes from a complete
regular endpoint chart with both auxiliary tangent weights nonzero.
There are \(363\) such points in the full collection; each other
chart has exactly one zero tangent weight and lies on one labelled
section. The endpoint quotient paths and their contractions above
give this exhaustive fixed-set decomposition.

Here is the coefficient calculation on these compact surfaces.
Let \(u\) generate \(H^2(BS^1;\mathbb Q)\), and extend scalars
along \(\mathbb Q[u]\hookrightarrow\mathbb Q(u)\). Restriction
to the fixed set is then invertible, with inverse the pushforward
divided by the equivariant normal Euler class. Applied to the
closed oriented surface just constructed, integration of that inverse
is the fixed-set formula of
\cite[Theorem 3.5 and equations (3.7)--(3.8), pp.~8--9]{AtiyahBott1984}.
The complex orientations of the tangent charts and the ordered normal
lines are the orientations used in their Euler factors. Thus every
local denominator refers to the same global integration map.

On a fixed section let \(k\neq0\) be the auxiliary normal weight,
\(h\) its self-degree, \(m_i\) the auxiliary lift on the \(i\)-th
normal line and \(d_i\) that line's degree on the section. Writing
\(\omega\) for its integral positive generator, its Euler class is
\(ku+h\omega\). The restriction of the normal line is
\(m_iu+d_i\omega\). Expansion in the ring \(\omega^2=0\) gives
\[
 \int_{\rm section}\frac{(m_iu+d_i\omega)^2}{ku+h\omega}
   =\frac{2m_id_i}{k}-\frac{m_i^2h}{k^2},
\]
\[
 \int_{\rm section}
 \frac{(m_1u+d_1\omega)(m_2u+d_2\omega)}{ku+h\omega}
 =\frac{m_1d_2+m_2d_1}{k}-\frac{m_1m_2h}{k^2}.
\]
The tangent Pontryagin numerator restricts to
\((ku+h\omega)^2\), so this section contributes \(h\).
At a fixed point with tangent weights \(a,b\) and normal lift
weights \(v,w\), the corresponding four contributions are
\[
 \frac{v^2}{ab},\qquad\frac{vw}{ab},\qquad
 \frac{w^2}{ab},\qquad\frac{a^2+b^2}{ab}.
\]
The weights are obtained by the full regular chart inverses; the
section degrees are those of the three coefficient clutches.
Their sums give precisely the three normal products and tangent
\(p_1\) computed by the explicit Cartier blowdowns. The calculation
with the auxiliary lift plus the physical lift gives the same
integral classes, since the ordinary bundles and their frame maps
are identical. This supplies two evaluations of the same classes
without changing any physical-circle denominator.

\paragraph{Compact stars and finite source support.}
\label{iv:k107:part:compact-support}
The compact-star calculation uses all \(13465\) zero, \(1284\) one
and \(1501\) infinity charts of the constructed fillings. Applying
the period word to each complete chart places its minimal
fixed face in a fixed fundamental period cell. The inverse word
restores every normal ray and full coefficient. On the compact
corner strata the two base parameters are fixed, so the restricted
unit in each normal arrow has zero divisor and remains a nonzero
constant. The full chart graph, the cyclic quotient fans and the
normal Cartier characters therefore give the complete corner sum
in \cref{iv:k107:eq:MF.11}.

For the finite cover used in the outer compact attachment, the
primitive rays obey
\[
\begin{array}{c|cc}
 &|x|&|y|\\\hline
 0&3r&6r+z\\
 1&3r&11r+6z\\
 \infty&9r&3r+z.
\end{array}
\]
These inequalities hold on each entire cone by nonnegative linear
combination. The inverse period matrices give coordinate
bounds \((8/5,9/5)\), \((1,12/5)\) and \((13/5,18/5)\).
For example, the first zero coordinate is
\[
 \frac{(6r+z)x-ry}{3r(5r+z)},
\]
whose numerator is bounded by \(24r^2+4rz\); division gives
\(8/5\). The other five rows give the displayed bounds in the
same way. Thus only translates from a finite integer rectangle
can meet a unit period cut. The full unit logarithms add the
bounded displacement obtained from the strict norm estimate below.
At rank one, the contracting source period and its full
chain shift are included. These are the native charts and full
coefficient arrows of the compact attachment, with the finite
cover determined before taking the quotient.

\paragraph{The six lower source surfaces.}\label{iv:k107:part:lower}
The one-end filling has six lower fixed faces. We use their full
source and line periods and compare their normal bundles with the
original point-line reference. The coefficient functions are
\begin{equation}
 v=p-1=su_s/P,\qquad Q=P^3p,\qquad
 f_1=\lambda_0q\eta^6/(u_s^6u_t^3).
 \label{iv:k107:eq:ML.1}
\end{equation}
In characters \(X=Z^{-1}\), \(Y=V_{\rm reg}/Z\), the full periods are
\begin{equation}
 \begin{aligned}
 L(X,Y)&=(P^3pX,PpY),\\
 T(X,Y)&=(p^{-1}X,P^5v^6f_1p^{-1}Y).
 \end{aligned}\label{iv:k107:eq:ML.2}
\end{equation}
They fix all base functions. The inverse divides by the full factors
at the recovered source point. The point-theta coefficient and the
original canonical point-line coefficient are, respectively,
\begin{equation}
 V_{\rm pt}=\eta Y/X,\qquad
 v_2=\frac{\eta P^2Y}{Xf_{P^2}(pP^3/X)}.
 \label{iv:k107:eq:ML.3}
\end{equation}
The second map includes the source-period reindex. The point/O
Cartier charts above give its extending module coefficients and their
reciprocals, including the additional \(P^2\) factor at \(O\).

For \(l=0,\ldots,5\), the minimal fixed face is
\begin{equation}
 E_l=(0,l,0,1),\qquad E_{l+1}=(0,l+1,0,1)
 \label{iv:k107:eq:ML.4}
\end{equation}
in the ordered lattice \((\operatorname{ord}X,\operatorname{ord}Y,
\operatorname{ord}P,\operatorname{ord}v)\). The physical normal
weights in this order are \((-1,1)\). The saturated source quotient
is \((x,y,r,z)\mapsto(x,r)\). The two meromorphic normal characters are
\begin{equation}
 \alpha=Yv^{-l},\qquad\beta=v^{l+1}/Y,\qquad\alpha\beta=v.
 \label{iv:k107:eq:ML.5}
\end{equation}
Their weights are \(+1,-1\), respectively. Their orders on a
source ray are \(y-lz\) and \((l+1)z-y\); these are the full
normal character rows in each four-dimensional chart. The source
characters \(X,P\) have zero order on both fixed-face rays.
The complete period on the normal characters is
\begin{equation}
 (\alpha,\beta)\longmapsto(Pp\alpha,(Pp)^{-1}\beta).
 \label{iv:k107:eq:ML.6}
\end{equation}
Since \(v=\alpha\beta\), differentiation at the fixed surface
gives precisely this diagonal normal map with \(p=1\); its full
\(p\) coefficient remains on the adjoining source charts.
The \(T\)-faces carry the full \(f_1\) factor to the adjacent
line-period representative. The stabilizer of each labelled source
strip is generated by \(L\).

The complete source star of each lower face consists of three
charts. In the quotient lattice its rays are
\((0,1),(1,1),(2,1),(3,1)\). Their ambient lifts are
\[
 (0,5,1,0),\quad(1,l+6,1,1),\quad
 (2,l+6,1,1),\quad(3,6,1,0).
\]
Each full chart is the fixed face together with two consecutive
lifts; their integer inverse matrices give the coordinate maps.
The endpoint equality is the full period relation
\begin{equation}
 (3,6,1,0)=L(0,5,1,0).
 \label{iv:k107:eq:ML.7}
\end{equation}
Its character lift is \cref{iv:k107:eq:ML.2}, with reciprocal
inverse. Hence the quotient is the minimal periodic \(I_3\) source,
with the three labelled components \(C_0,C_1,C_2\) and the
outer boundary. No extra source ray is contracted in these stars.
The original source functions are obtained by the full Tate map and
\(s=P(p-1)/u_s\), \(t=Pu_t\) on every chart.

For a central ray \(r\), use the full inverse \(L\) for its left
neighbour at the first endpoint. The ambient wall equation is
\begin{equation}
 -r_--r_+=d_-E_l+d_+E_{l+1}+c\,r.
 \label{iv:k107:eq:ML.8}
\end{equation}
The matrix \((E_l,E_{l+1},r,r_-)\) is unimodular; its inverse
has zero last coefficient in this equation. The first two entries
are the degrees of the negative and positive normal lines,
and the third is the component self-degree. Indeed, applying the
two chart maps to a common meromorphic normal frame gives precisely
these transition powers. Every full base unit has
zero divisor on its defining disc.

The behaviour under a further source subdivision is also fixed by
these maps. A ray equal to the sum of its source neighbours has
ambient difference \(d_-E_l+d_+E_{l+1}\). Multiplication by the
exceptional coordinate to these powers gives the Cartier-module map
\begin{equation}
 N_\pm=\pi^*N_{\pm,0}\otimes\mathcal O(-d_\pm E).
 \label{iv:k107:eq:ML.9}
\end{equation}
Its inverse multiplies by the reciprocal Cartier generator. The
two ordinary blowup charts are \((u,v)\mapsto(u,uv)\) and
\((u,v)\mapsto(uv,v)\), with inverse division on their stated
opens. Their intersection changes are
\((-d_-^2,-d_-d_+,-d_+^2)\). In the present three-chart stars the
sequence of such extra subdivisions is empty.

Solving \cref{iv:k107:eq:ML.8} on the displayed four lifts gives
\begin{equation}
 \deg N_-=(-1,0,1),\qquad\deg N_+=(-1,1,0).
 \label{iv:k107:eq:ML.10}
\end{equation}
Both normal degrees on the full fibre vanish, and their determinant
has degree vector \((-2,1,1)\). The additional blowup contribution
for these stars is
\begin{equation}
 \Delta(c_-^2,c_-c_+,c_+^2)=(0,0,0).
 \label{iv:k107:eq:ML.11}
\end{equation}

Fixing coefficient zero on \(C_0\), the intersection matrix on
\((C_1,C_2)\) and its inverse are
\begin{equation}
 I=\begin{pmatrix}-2&1\\1&-2\end{pmatrix},\qquad
 I^{-1}=\frac13\begin{pmatrix}-2&-1\\-1&-2\end{pmatrix}.
 \label{iv:k107:eq:ML.12}
\end{equation}
The two relative representatives are \(I^{-1}(0,1)^t\) and
\(I^{-1}(1,0)^t\). Their pairings are
\begin{equation}
 (c_-^2,c_-c_+,c_+^2)_{\rm minimal}
   =(-2/3,-1/3,-2/3).
 \label{iv:k107:eq:ML.13}
\end{equation}
They include the integral boundary line characters; the rational
coefficients specify relative representatives. Adding the full
fibre changes none of these products, since it is in the
intersection radical and both normal lines have fibre degree zero.
For the present source stars this is already the collision value:
\begin{equation}
 (c_-^2,c_-c_+,c_+^2)_{\rm collision}
   =(-2/3,-1/3,-2/3).
 \label{iv:k107:eq:ML.14}
\end{equation}
The source map to the minimal \(I_3\) model is the identity in
these three charts and on the outer boundary. Its relative tangent
change is therefore
\begin{equation}
 \Delta\!\int p_1=0.
 \label{iv:k107:eq:ML.15}
\end{equation}
For an individual additional blowup the two displayed Jacobians
give \(K_{\widetilde F}=\pi^*K_F+E\), \(E^2=-1\) and one
additional Euler contribution, hence a change of \(-3\) in
\(p_1\). This agrees with the empty sequence here. The full
original marked volume of order \(2r+z-1\) remains the one used
in the four-dimensional chart maps. The next comparison identifies
the boundary frames with the original reference line before
subtracting its relative pairings.

\paragraph{The original reference and its boundary line.}\label{iv:k107:part:reference}
Use the source, point-line and suspension in \hyperref[iv:k107:part:source]{the full original source and cap construction},
the point/O modules in \cref{iv:k107:eq:MP.1,iv:k107:eq:MP.2,iv:k107:eq:MP.3,iv:k107:eq:MP.4,iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7,iv:k107:eq:MP.8,iv:k107:eq:MP.9}, and the six lower source stars in
\cref{iv:k107:eq:ML.1,iv:k107:eq:ML.2,iv:k107:eq:ML.3,iv:k107:eq:ML.4,iv:k107:eq:ML.5,iv:k107:eq:ML.6,iv:k107:eq:ML.7,iv:k107:eq:ML.8,iv:k107:eq:ML.9,iv:k107:eq:ML.10,iv:k107:eq:ML.11,iv:k107:eq:ML.12,iv:k107:eq:ML.13,iv:k107:eq:ML.14,iv:k107:eq:ML.15}. The line is \(M_2=\mathcal O([2G]-[O])\), where \(2G\)
denotes the doubled section. The source loop and scalar-chain
parameter remain the original ones. The result below is the
collision-minus-reference normal comparison on the six lower
surfaces. The exterior, selected tube and outer Jin transfer are
carried by \hyperref[iv:k107:part:attachment]{the compact outer attachment}.

\paragraph{The reference normal arrow.}\label{iv:k107:part:reference-normal}

Use the complete \hyperref[iv:k107:part:tate]{Tate source functions} and \hyperref[iv:k107:part:point-periods]{point-line periods}

\begin{equation}
 Q=P^2R=P^3p,\qquad p=1+v,\qquad
 s=Pv/u_s,\qquad t=Pu_t,
 \qquad f_1=\frac{\lambda _0q\eta^6}{u_s^6u_t^3}.
 \label{iv:k107:eq:MR.1}
\end{equation}

The functions \(u_s,u_t,\eta\) and the selected \(q\) are the
functions in \hyperref[iv:k107:part:point-periods]{the point-line periods}; their restrictions and reciprocals occur
in each displayed map. In the one-end coordinates

\begin{equation}
 X=Z^{-1},\qquad Y=V_{\rm reg}/Z,\qquad
 V_{\rm pt}=\eta Y/X,
 \label{iv:k107:eq:MR.2}
\end{equation}

the entire periods are

\begin{equation}
 L:(X,Y)\mapsto(P^3pX,PpY),\qquad
 T:(X,Y)\mapsto(p^{-1}X,P^5v^6f_1p^{-1}Y).
 \label{iv:k107:eq:MR.3}
\end{equation}

Here \(L=H^{-1}\) and \(T=HB\). The positive and negative
parent normal characters of lower surface \(l\), in that order,
are

\begin{equation}
 \alpha_l=Yv^{-l},\qquad \beta_l=v^{l+1}/Y,
 \qquad \alpha_l\beta_l=v,
 \qquad 0\le l\le5.
 \label{iv:k107:eq:MR.4}
\end{equation}

Their physical weights are \(+1,-1\). The source-fixed
reference chain has coefficients

\[
 U_l=V_{\rm pt}/s^l,\qquad V_l=s^{l+1}/V_{\rm pt}.
\]

Substitution, before restricting to \(v=0\), gives the directed
normal comparison on the finite source boundary:

\[
 U_l=H_{+,l}\alpha_l,\qquad
 H_{+,l}=\eta u_s^l P^{-l}X^{-1},
\]
\begin{equation}
 V_l=H_{-,l}\beta_l,\qquad
 H_{-,l}=\eta^{-1}X P^{l+1}u_s^{-l-1},
 \qquad H_{+,l}H_{-,l}=P/u_s.
 \label{iv:k107:eq:MR.5}
\end{equation}

Both factors are nonzero on that boundary. The inverse uses
their reciprocals at the same source point. In particular their
product sends the equation \(\alpha_l\beta_l=v\)
to \(U_lV_l=s\).

There are two required full period squares. Under \(L\), the
characters in \cref{iv:k107:eq:MR.4} multiply by \(Pp,(Pp)^{-1}\); consequently

\begin{equation}
 H_{+,l}(Lx)(Pp\alpha_l)=P^{-2}H_{+,l}(x)\alpha_l,
\quad
 H_{-,l}(Lx)(Pp)^{-1}\beta_l=P^2H_{-,l}(x)\beta_l.
 \label{iv:k107:eq:MR.6}
\end{equation}

These are exactly the positive point-line and its dual periods.
Under \(T\) use the chronological target label \(l+6\):

\[
 \alpha'_{l+6}=P^5f_1p^{-1}\alpha_l,
 \qquad \beta'_{l+6}=P^{-5}f_1^{-1}p\beta_l.
\]

The corresponding factors on the reference coefficients are

\begin{equation}
 \frac{H_{+,l+6}(Tx)\alpha'_{l+6}}
 {H_{+,l}(x)\alpha_l}=u_s^6f_1/P,
 \qquad
 \frac{H_{-,l+6}(Tx)\beta'_{l+6}}
 {H_{-,l}(x)\beta_l}=P/(u_s^6f_1).
 \label{iv:k107:eq:MR.7}
\end{equation}

Indeed \(V_{\rm pt}(Tx)=P^5v^6f_1V_{\rm pt}(x)\),
and division by the additional \(s^6\) gives precisely \cref{iv:k107:eq:MR.7}.
Thus the source period, the six-step closing, the selected zero,
the scalar and every point-line unit remain in the comparison.
The six \(l\) values denote the six separate lower surfaces;
the \(T\) square carries their full representative changes.

\paragraph{The reference modules on the minimal source.}\label{iv:k107:part:reference-modules}

For a source band \(j\), put \(x=Q^jZ\), \(y=Q^{1-j}/Z\).
\hyperref[iv:k107:part:point-graph]{The point graph} gives the proper graph

\begin{equation}
 x=P^2a,\quad ay=R;
 \qquad xc=P^2,\quad y=Rc,
 \label{iv:k107:eq:MR.8}
\end{equation}

with its two resolved second-chart arrows

\begin{equation}
 P=uv,\ x=u,\ c=uv^2,\ y=Ruv^2;
 \qquad
 P=uv,\ x=u^2v,\ c=v,\ y=Rv.
 \label{iv:k107:eq:MR.9}
\end{equation}

All arrows preserve the original \(P,R\), hence the entire
\(s(P,R),t(P,R)\). On the central source parameter \(s=0\)
one has \(R=P\). Use band \(j=1\), so \(X=y\). In the
first chart \(P=ay\), and its minimal-source coordinates are
\((x_0,y_0)=(y,a)\). In the two charts of \cref{iv:k107:eq:MR.9} their minimal
source coordinates are respectively

\begin{equation}
 (x_2,y_2)=(v,u),\qquad (x_1,y_1)=(v,u),\qquad
 x_i=X/P^i,\quad y_i=P^{i+1}/X.
 \label{iv:k107:eq:MR.10}
\end{equation}

Direct substitution gives \(x_iy_i=P\) in all three charts.
The three compact components \(C_0,C_1,C_2\) are labelled by
\(\operatorname{ord}X=i\); the end \(i=3\) is carried to
\(i=0\) by the full \(L\) map.

The point section is \(a=1\), hence \(X=P\), on \(C_1\).
This is the Tate point \(Z=P^2\) after \(L\): its
initial \(X=P^{-2}\) becomes \(X=P\), while its line
coefficient acquires \(P^{-2}\), as in \cref{iv:k107:eq:MR.6}. The zero section
has \(X=1\) on \(C_0\). In the adjacent graph chart it is
\(x\) near one, or \(X\) near \(P^3\), and the same full
period brings it back to \(X\) near one. Thus the component
labels include the exact source and line reindex.

For completeness, the line modules used in this identification
are \hyperref[iv:k107:part:point-modules]{the full point and zero-section modules}. With \(b=P^2,e=R\),

\begin{equation}
 b f_b(x)=(b-x)E_{b,e}(x,y),\qquad
 V_{\rm reg}=\eta^{-1}P^{-2j}f_b(x)v_2.
 \label{iv:k107:eq:MR.11}
\end{equation}

Here \(E_{b,e}\) is the complete normally convergent product in
\cref{iv:k107:eq:MP.3} and is a unit on its specified node chart. With
\(e_a=(a-1)^{-1},e_c=(c-1)^{-1}\) and
\(v_2=e_aA=e_cC\), the arrows are

\begin{equation}
 V_{\rm reg}=-\eta^{-1}P^{-2j}E_{b,e}A
 =\eta^{-1}P^{-2j}c^{-1}E_{b,e}C,
 \qquad C=-cA.
 \label{iv:k107:eq:MR.12}
\end{equation}

At \(O\), the generator is \(e_O=x-1\), and

\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2j-2}(x-P^2)E_OC_O.
 \label{iv:k107:eq:MR.13}
\end{equation}

These formulas include the additional \(P^2\) at \(O\), the
full theta units and their inverses. They come from the
original \(r_2=f_2^{-1}\) point-to-tensor arrow in \cref{iv:k107:eq:OG.1} and its
telescoping identity \cref{iv:k107:eq:OG.17}. On the source graph they are the
modules of the strict point and zero sections. In their point
neighbourhoods the section equation is \(a-1\) or \(c-1\);
away from those sections the prescribed module generator is
one. These module charts, with \cref{iv:k107:eq:MR.13} at \(O\), describe
\(\mathcal O([2G]-[O])\) on the resolved source.
Their intersection with the three central components is therefore

\begin{equation}
 \bigl(M_2\cdot C_0,M_2\cdot C_1,M_2\cdot C_2\bigr)
                       =(-1,1,0).
 \label{iv:k107:eq:MR.14}
\end{equation}

The band expression in \cref{iv:k107:eq:ML.3} follows from \cref{iv:k107:eq:MR.11}:
\(v_2=\eta P^2Y/[Xf_{P^2}(Q/X)]\). Thus \cref{iv:k107:eq:MR.5} is composed
with the original Cartier frames before it identifies the
reference positive normal with \(M_2\), and the negative
normal with \(M_2^{-1}\).

\paragraph{The reference source and cube frame.}\label{iv:k107:part:reference-source}

Take the compact source domain over the fixed small original
\(t\)-disc, with boundary avoiding its discriminant. The
ordered resolution in \cref{iv:k107:eq:MR.8,iv:k107:eq:MR.9} is proper over the original bidisc.
It is smooth over the source parameter \(s\). In the first
chart \(R=ay\) the derivative of \(s=(ay-P)/u_s\) with
respect to \(P\), holding \(a,y\) fixed, is a nonzero unit
after shrinking the original bidisc. In the two other charts
\(P=uv\), and the derivative with respect to \(R\), holding
\(u,v\) fixed, is a nonzero unit. Their central values are
\(-1,+1,+1\). On the remaining source charts the original
smooth elliptic family gives the same source-parameter lift.

Choose a nonzero reference \(s_*\) with modulus smaller than
the chosen source-boundary radius. Prescribe the full
\hyperref[iv:k107:part:tate]{Tate source map} and \hyperref[iv:k107:part:point-graph]{point-graph projection} on that boundary. Local lifts of
\(\partial_s\) obtained from the preceding nonzero derivatives
are joined by a relative partition; its weights sum to one,
so the resulting field still projects to \(\partial_s\).
It is tangent to the chosen \(t\)-boundary. Properness of
the compact domain makes its flow exist for the entire chosen
interval from \(0\) to \(s_*\). This is a source
diffeomorphism, with the specified boundary map.

Lift this field through the original Cartier modules as follows.
For vector frames \(e_j=g_{ij}e_i\), choose connection
coefficients \(a_j=a_i+X\log g_{ij}\). A local formula is
\(a_i=-\sum_k\rho_kX\log g_{ik}\); its derivative uses
\(Xg_{ik}/g_{ik}\) and requires no logarithm branch. The
horizontal vector is \(X-a_iv_i\partial_{v_i}\). Modify
these coefficients by a relative cutoff to agree with the full boundary derivative in
\cref{iv:k107:eq:MR.11,iv:k107:eq:MR.12,iv:k107:eq:MR.13}. Writing \(\phi_t\) for this source flow, the line coefficient
on one chart is \(g_t(p)=\exp(-\int_0^t a_i(\phi_\tau(p))\,d\tau)\),
with the Cartier transitions inserted whenever the path changes
chart. The map is \((p,v)\mapsto(\phi_t(p),g_t(p)v)\);
its inverse is
\((p',v')\mapsto(\phi_t^{-1}(p'),g_t(\phi_t^{-1}(p'))^{-1}v')\).
The source inverse follows the same field along the reversed path.
This produces the line transport and its reciprocal dual transport.
The construction preserves the source equation, every original
Cartier generator and the fixed boundary arrow. It identifies
the fixed-source reference normal pair with
\((M_2^{-1},M_2)\) transported from the central source.

The original three node charts give three vanishing discs with
the same primitive boundary cycle \(a\). Their attachment
kills \(a\) in the source; the other elliptic cycle \(b\)
survives. The zero-section disc kills the base meridian
\(\alpha\). Thus the inclusion is

\begin{equation}
 H_1(\partial S)=\mathbb Z\langle b,\alpha\rangle
       \oplus\mathbb Z/3\langle a\rangle
 \longrightarrow H_1(S)=\mathbb Z\langle b\rangle,
 \qquad (a,\alpha,b)\mapsto(0,0,b).
 \label{iv:k107:eq:MR.15}
\end{equation}

The boundary presentation follows directly from the three
plumbing arrows:
\([a,b]=1\), \(\alpha a\alpha^{-1}=a\),
\(\alpha b\alpha^{-1}=a^3b\). The bundle class in \cref{iv:k107:eq:MR.14}
has order three on this boundary. One can see its full cube
frame without changing its period: at \(p=1\),

\begin{equation}
             X^2V_{\rm pt}^3
 \label{iv:k107:eq:MR.16}
\end{equation}

is invariant under \(L\), because its two multipliers are
\(P^6\) and \(P^{-6}\). This is a fibrewise linear
coefficient on \(M_2^{\otimes3}\). On the protected source-boundary collar, where \(P\ne0\),
\cref{iv:k107:eq:MR.12,iv:k107:eq:MR.13} show that it is nonzero in the genuine point/O modules,
including their section charts. Its inverse supplies the corresponding vector frame. The entire
vertical divisor of that frame is recorded next.

The full boundary collar includes \(p\) as well. There
\(|p-1|<1/2\) after the preceding choice of \(s_*\). Use its
single-valued \(\operatorname{Log}p\) and put

\begin{equation}
 \tau_L=\frac{\log|X|}{\log|Q|},\qquad
 W_p=e^{-2\tau_L\operatorname{Log}p}X^2V_{\rm pt}^3.
 \label{iv:k107:eq:MR.17}
\end{equation}

The exact identities are \(\tau_L(Lx)=\tau_L(x)+1\) and
\((X^2V_{\rm pt}^3)(Lx)=p^2X^2V_{\rm pt}^3\).
Hence \(W_p\) is invariant under the complete \(L\) arrow.
Both its modulus and its phase occur in this formula. It is
the required smooth cube trivialization along the source
boundary transport. The original \(P^{-2}\) line automorphy
remains in \cref{iv:k107:eq:MR.6}; \cref{iv:k107:eq:MR.17} constructs a frame of the cube through
that automorphy.

Choose a Hermitian norm for which the vector frame inverse to
\(W_p\) has norm one, and make that cube frame parallel.
On a simply connected boundary cover take its third roots
as frames of \(M_2\). Their transition functions lie in
\(\mu_3\) and are locally constant, so declaring these frames
parallel gives a flat boundary connection on the original line.
Its order-three class is the one computed in \cref{iv:k107:eq:MR.19}, and the dual
line uses the reciprocal frames and connection. Transport these
connections through the complete \(H_\pm\) arrows. The interpolation
from the transported connection is placed on the
opposite collar with the reversed interval coordinate. It is
the same connection interpolation pulled back by that reversal;
therefore its full Chern--Weil transgression has the opposite
orientation and cancels pointwise in the glued double. The full boundary coefficient maps give this cancellation.

The central extension of this particular cube frame is also explicit.
On \(p=1\), band one has \(x=P^3/X\). \cref{iv:k107:eq:MR.11} and the full
theta-period identity give
\[
 f_{P^2}(1/X)=P^{-2}(1-P/X)E_{P^2,P}.
\]
Writing \(\sigma_2\) for the original canonical meromorphic
section, the vector frame inverse to \cref{iv:k107:eq:MR.16} is therefore
\begin{equation}
 e_W=
 \frac{P^6X}{(X-P)^3}E_{P^2,P}^{-3}\sigma_2^{\otimes3},
 \qquad
 \operatorname{div}(e_W)=6F-2C_1-C_2.
 \label{iv:k107:eq:MR.17a}
\end{equation}
The point/O horizontal terms cancel through the modules in
\cref{iv:k107:eq:MR.12,iv:k107:eq:MR.13}. On the three generic components the orders of
\(f_{P^2}(1/X)\) are \((-2,-2,-3)\), while those of \(X\)
are \((0,1,2)\); the inverse cube coefficient consequently has
orders \((6,4,5)\). The coefficient-zero-on-\(C_0\) section
is the \(P^{-6}e_W\). Its divisor is
\(-2C_1-C_2\), and its change of boundary frame is the entire
\(P^{-6}\) clutch. Both this fibre term and the original frame
\(e_W\) remain in the relative calculation.

\paragraph{The primitive fibre clutch and relative class.}\label{iv:k107:part:reference-class}

The source intersection matrix and fibre are

\begin{equation}
 (C_iC_j)=
 \begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix},
 \qquad F=C_0+C_1+C_2,
 \qquad F^2=FC_i=0.
 \label{iv:k107:eq:MR.18}
\end{equation}

Fixing coefficient zero on \(C_0\), the integral matrix on
\((C_1,C_2)\) is \(I=\left(\begin{smallmatrix}-2&1\\1&-2
\end{smallmatrix}\right)\). The degree vector in \cref{iv:k107:eq:MR.14} gives
the rational relative lift

\begin{equation}
 D_+=-\frac{2C_1+C_2}{3},\qquad D_+^2=-2/3.
 \label{iv:k107:eq:MR.19}
\end{equation}

For the cube frame \(e_W\), the relative lift is
\(2F+D_+\); \cref{iv:k107:eq:MR.17a} supplies its exact difference from \cref{iv:k107:eq:MR.19}.
Its square agrees because \(F^2=FD_+=0\).

Its boundary class is the class of \((1,0)^t\) in
\(\mathbb Z^2/I\mathbb Z^2\). Its exact order is three:
\(3(1,0)^t=I(-2,-1)^t\), whereas \(I^{-1}(1,0)^t\)
has the two displayed nonintegral coefficients. This identifies
the boundary torsion together with the \(P^{-2}\)
period and the cube frame in \cref{iv:k107:eq:MR.17}. In particular
\((3D_+)^2=-6\), and dividing this cube pairing by nine
gives \cref{iv:k107:eq:MR.19}.

The remaining freedom in the full boundary map is also explicit.
After two maps of the same line have been compared, their ratio
is a function to \(\mathbb C^*\). From \cref{iv:k107:eq:MR.15},

\begin{equation}
 H^1(\partial S;\mathbb Z)/\operatorname{im}H^1(S;\mathbb Z)
                         =\mathbb Z\langle\alpha^*\rangle.
 \label{iv:k107:eq:MR.20}
\end{equation}

The connecting class of its generator is the fibre.
Indeed the vector-frame clutch \(e_R=(P/\epsilon)e_L\)
has the meromorphic section \((P/\epsilon)e_L\) on the left
and \(e_R\) on the right; its divisor is \(F\). Since
\(t=Pu_t\), the original \(t\)-meridian gives this same
primitive class with the entire extending \(u_t\) factor
included. The \(b^*\) part extends into the source, and the
zero-period remainder of the boundary ratio has a logarithm
which extends by a collar cutoff. Thus a full boundary gauge
changes a relative class only by an integral multiple of \(F\).
For the cube frame one applies the same statement before
dividing by three. All squares and mixed products remain
unchanged because both normal lines have fibre degree zero.

Consequently the reference normal pair, in physical order
\((N_-,N_+)=(M_2^{-1},M_2)\), has relative pairings

\begin{equation}
 (c_-^2,c_-c_+,c_+^2)_{\rm ref}
                         =(-2/3,+2/3,-2/3).
 \label{iv:k107:eq:MR.21}
\end{equation}

The signs in the mixed pairing follow from the reciprocal
line in \cref{iv:k107:eq:MR.5,iv:k107:eq:MR.6,iv:k107:eq:MR.7}. The whole boundary gauge, including its
\(X,P,u_s,\eta\) factors, is carried by \cref{iv:k107:eq:MR.20}.

\paragraph{The six closed normal doubles.}\label{iv:k107:part:reference-double}

The full normal derivative of the source transport in \hyperref[iv:k107:part:reference-source]{the reference source construction} is
complex linear on the two nonzero physical weight spaces.
On the fixed surface \(s=U_lV_l=0\), the derivative of \(s\)
in either normal direction is zero. A circle-invariant relative
partition has no linear term of nonzero weight. Consequently
the source and tangent interpolation does not add a linear
mixing between these normals and the source tangent. Its two
normal eigenline maps are precisely \cref{iv:k107:eq:MR.5} in \hyperref[iv:k107:part:point-modules]{the original point modules}.

The collision data come from the eighteen full lower charts in
\hyperref[iv:k107:part:lower]{the six lower source stars}. Each source
is already the three-chart minimal model, with its period and
normal lifts. Its line degree vectors in physical order are

\begin{equation}
 \deg N_-=(-1,0,1),\qquad \deg N_+=(-1,1,0).
 \label{iv:k107:eq:MR.22}
\end{equation}

Their rational pairings are \((-2/3,-1/3,-2/3)\). The full
normal wall maps give these values directly; there are no additional
exceptional components in these stars. Consequently the collision
pairings are

\begin{equation}
 (c_-^2,c_-c_+,c_+^2)_{\rm coll}
                         =(-2/3,-1/3,-2/3).
 \label{iv:k107:eq:MR.23}
\end{equation}

The boundary class of \(N_-\) is that of the reference dual:
the two degree vectors on \(C_1,C_2\) differ by
\((1,1)^t=I(-1,-1)^t\). The exact coefficient map realizing
their boundary comparison is \cref{iv:k107:eq:MR.5} with \hyperref[iv:k107:part:point-modules]{the complete point modules}, including
its \(P/u_s\) product. The closed normal double is therefore
formed by these line maps. Subtracting \cref{iv:k107:eq:MR.21} from
\cref{iv:k107:eq:MR.23} and applying \cref{iv:k107:eq:MR.20} to the full boundary gauges
gives

\begin{equation}
 (c_-^2,c_-c_+,c_+^2)_{\rm coll-ref}=(0,-1,0)
 \label{iv:k107:eq:MR.24}
\end{equation}

on each of the six doubles.

The source flow identifies the minimal collision source with the
fixed-source reference, with the prescribed full boundary derivative.
This collision model has no further source blowup. Its
relative tangent pairing is therefore
\begin{equation}
 \int_{\rm coll-ref}p_1(TS)=0.
 \label{iv:k107:eq:MR.25}
\end{equation}
The original marked volume and every nonzero boundary coefficient
remain in this source transport. The opposite collar uses the same
connection interpolation with reversed interval coordinate, so its
complete transgression cancels in the double.

\paragraph{The physical contribution of the doubles.}\label{iv:k107:part:reference-pair}

Use the physical line \(M=U^*\). For the normal
weights \((-1,+1)\), writing \(a=c_1(N_-)\),
\(b=c_1(N_+)\), the coefficient of the local equivariant
Euler denominator gives

\begin{equation}
 k_M=\int(a^2+b^2-ab),\qquad
 \ell_M=\int\bigl(p_1(TS)+(a+b)^2\bigr).
 \label{iv:k107:eq:MR.26}
\end{equation}

These signs use the original physical order in \cref{iv:k107:eq:MR.4} and \cref{iv:k107:eq:ML.4},
and the physical meridian line \(M\). Substitution of the
closed normal and tangent pairings gives, for every one of
the six surfaces,

\begin{equation}
                 (k_M,\ell_M)=(1,-2).
 \label{iv:k107:eq:MR.27}
\end{equation}

The six doubles contribute \((6,-12)\). These are the 
collision-minus-fixed-source contributions with the full point/O
module, cube frame, primitive fibre clutch, scalar and annular
reference included. We now attach the exterior and apply the
oriented outer-boundary map.

\paragraph{The compact attachment and physical return.}
\label{iv:k107:part:attachment}
Use the original source, point line, chronological triple suspension,
good cap and complete reference. The common and endpoint fillings
above carry their full source, period, point/O and normal maps.
The reference calculation supplies the cube frame and primitive
fibre clutch on each lower boundary.

We first use the cap \((m,n,d)=(3,1,0)\) and the initial fan at
the ordered node near \(t=1/54\), with the original fixed scalar
\(\lambda_0\) in its strict contraction component. The full
source is \(y^2=x^3+rx^2+tx+t^2\), its line is
\(M_2=\mathcal O([2G]-[O])\), and its source step is \(-3G\).
The exact disjoint-cap products above then carry the result to every
\(m=3l\), \(l\geq1\), \(n=\pm1\), finite character and stated
reference, with the ordinary annulus and original physical circle
held by their displayed maps.

\paragraph{The original family on the collision disc.}\label{iv:k107:part:outer-source}

The source functions are the \hyperref[iv:k107:part:tate]{displayed Tate functions} of the original bidisc
\((P,R)\), with

\begin{equation}
 Q=P^2R,\qquad R-P=su_s(P,R),\qquad t=P u_t(P,R).
 \label{iv:k107:eq:MO.1}
\end{equation}

Both \(u_s,u_t\) are the full extending units; their central values
are \(1\) and \(1/2\). The source-node graph carries the marked point
\(2G\), whose Tate representative is \(P^2\). Its maps are \cref{iv:k107:eq:MP.1,iv:k107:eq:MP.2}:

\begin{equation}
\begin{gathered}
 x=P^2a,\qquad R=ay;\\
 P=uv,\quad x=u,\quad c=uv^2,\quad y=Ruv^2;\\
 P=uv,\quad x=u^2v,\quad c=v,\quad y=Rv.
\end{gathered}
 \label{iv:k107:eq:MO.2}
\end{equation}

These are the strict graph and its two \(A_1\) charts, with the 
reciprocal overlaps. The original \((s,t)\) functions are obtained
by \cref{iv:k107:eq:MO.1} on every chart. On the first chart the derivative of \(s\) with
respect to \(P\) at the central graph is \(-1/u_s\). On either \(A_1\)
chart the derivative with respect to \(R\) at the central graph is
\(1/u_s\). Shrinking the protected neighbourhood keeps these
derivatives nonzero. The charts outside the graph are the original
smooth source charts, and the original \(O\) chart is disjoint from the
strict point \(a=1\). Thus this resolved source is a smooth
proper family with boundary over the source-parameter disc. Its
central member is the minimal \(I_3\) source with the ordered
components in \hyperref[iv:k107:part:lower]{the lower source calculation}.

The line on this family is the original
\(M_2=\mathcal O(2G-O)\). Its complete module arrows are

\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2j}f_{P^2}(Q^jZ)v_2,
 \qquad V_{\rm pt}=\eta V_{\rm reg}.
 \label{iv:k107:eq:MO.3}
\end{equation}

\cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7} give the extending point and O coefficients and their
inverses, including all powers of P. The full suspension acts by

\begin{equation}
 B:(Z,V_{\rm reg})\longmapsto
 (P^{-3}Z,\lambda q\eta^6t^{-3}V_{\rm reg}),
 \qquad q=t-t_c(s),
 \label{iv:k107:eq:MO.4}
\end{equation}

with the target-band theta ratio of \cref{iv:k107:eq:MP.9}. This includes all
three chronological source translations and their six Miller
factors. On the central source the exact equality is
\(B_{\rm sel}=4q/t\), as a genuine Hom-module map. The coefficient
is used on its original domain on the ordinary punctured source.

\paragraph{The compact quotient and its marked boundary.}\label{iv:k107:part:compact}

Use the coupled scalar \(\lambda=\lambda _0s^6\) with fixed
\(\lambda _0\) in the strict-contraction component. The exact
logarithmic determinant on the ordinary part is

\begin{equation}
 (2A+C)D-3AC,\quad
 A=-\log|P|,\ C=-\log|R|,\
 D=-\log|\lambda qK|,\quad K=(P/t)^3\eta^6.
 \label{iv:k107:eq:MO.5}
\end{equation}

The full units have bounded logarithms on their protected charts.
\cref{iv:k107:eq:MO.1} gives \(-\log|s|\ge\min(A,C)-C_0\), hence
\(D\ge6\min(A,C)-C_1\). Since
\(3AC/(2A+C)\le3\min(A,C)\), a sufficiently small source bidisc
gives the strict positive gap proved in \hyperref[iv:k107:part:point-periods]{the full period estimate}. The inverse
of this exact real matrix takes logarithmic source and line norms
to their two period coordinates. Restrict both coordinates to a
closed unit interval. Their angular coordinates are compact.
For the full unit displacement this inverse has a uniform bound.
Put \(m_0=\min(A,C)\) and shrink so that \(D\ge5m_0\).
Then its determinant is at least \(2m_0(2A+C)\), and the
absolute values of its four inverse entries are bounded by
\(5/[2(2A+C)],\ 3/(4m_0),\ 1/(2m_0),\ 1/(2m_0)\),
respectively. The chosen bidisc has \(m_0\) bounded below
by a positive constant. This proves the uniform bound for
the complete coefficient logarithms used below.

At the three endpoints the full native matrices are

\begin{equation}
 \begin{pmatrix}3r&r\\3r&6r+z\end{pmatrix},\qquad
 \begin{pmatrix}3r&0\\r&5r+6z\end{pmatrix},\qquad
 \begin{pmatrix}9r&4r\\3r&3r+z\end{pmatrix}.
 \label{iv:k107:eq:MO.6}
\end{equation}

Their determinants are respectively
\(15r^2+3rz,15r^2+18rz,15r^2+9rz\). The complete native
polyhedra and their common refinements cover these exact
supports. Their period faces are paired by \cref{iv:k107:eq:OM.3,iv:k107:eq:OM.4,iv:k107:eq:OM.5,iv:k107:eq:OM.6,iv:k107:eq:OM.7,iv:k107:eq:OM.8} and the
full \hyperref[iv:k107:part:endpoints]{endpoint maps} and \hyperref[iv:k107:part:zero-lift]{zero-end source maps}, including \(p\),\(f_0\),\(f_1\),\(f_\infty\) and all height
monomials. Every refined chart map is the integral monomial map
to its stated parent with all full coefficients; the inverse is
defined on its displayed shared face. The source-cut rays at zero
have their positive \(P\) heights.

The primitive rays satisfy the following explicit support bounds:
\begin{equation}
\begin{array}{c|c|c}
 &|x|\text{ bound}&|y|\text{ bound}\\ \hline
 0&3r&6r+z\\
 1&3r&11r+6z\\
 \infty&9r&3r+z.
\end{array}
\label{iv:k107:eq:MO.6a}
\end{equation}
These inequalities hold on every constructed primitive ray;
linearity gives them on each entire cone. Applying the three exact inverse matrices
in \cref{iv:k107:eq:MO.6} gives respective bounds for the absolute values of the two
period coordinates
\begin{equation}
 (8/5,9/5),\qquad(1,12/5),\qquad(13/5,18/5).
 \label{iv:k107:eq:MO.6b}
\end{equation}
For example the zero numerators are bounded by
\(24r^2+4rz\) and \(27r^2+3rz\); division by
\(15r^2+3rz\) gives the first pair. The other pairs follow
from the full numerator bounds
\((15r^2+18rz,36r^2+18rz)\) and
\((39r^2+13rz,54r^2+9rz)\). Thus the native supports lie in
\([-4,4]^2\) in period coordinates. Only translates with both
integer coordinates in \([-4,5]\) can meet the closed unit cut
before its full-unit displacement. For the norm matrix,
include that displacement as the bounded vector obtained by applying
its inverse to the complete logarithmic coefficient columns. On
the protected small annuli the source contraction and \cref{iv:k107:eq:MO.5} give
a uniform inverse bound, so its supremum \(C\) is finite. Enlarging
the stated finite integer interval by \(\lceil C\rceil\) in
both directions includes every such translate. This gives a
finite chart cover without omitting any full coefficient or period word.

On a rank-one boundary the remaining group action is included.
At zero its source multiplier is \(P^3\) under the 
\(L_0=K^{-1}J\) arrow; at one it is \(P^3p\) under L;
at infinity it is \(R^3\) under the \(K^2J\) arrow.
On each corresponding small annulus its modulus is strictly less
than one. The node and line indices record the other period, rather
than identifying it with the identity on a coordinate torus. Thus
the exact closed norm cuts extend through finitely many regular
monomial polydiscs. Full coefficient logarithms are bounded on each
of their defining closed end domains. The strict ordinary gap and
these rank-one contractions bound the finite translations needed
to enter the prescribed cut. Period translates are locally finite:
on the ordinary part this follows from the invertible norm matrix;
on a lower chart it follows from the contraction or its
chain-index displacement. Hence the finite face quotient is
Hausdorff and compact.

The base blowup and all specified toric refinements are proper and
add no external boundary. The filling used for its fixed-stratum
calculation is the regular period-chart filling constructed above.
On the protected external source collars \(P\ne0\), the point/O
graph ideal is principal. Its full Cartier arrows and their
reciprocals therefore identify this boundary with the original source
and point line. At the six lower collars the same identification is
\cref{iv:k107:eq:MR.5,iv:k107:eq:MR.11,iv:k107:eq:MR.12,iv:k107:eq:MR.13};
at the finite cap it is the complete good-root and annular map.
These collar morphisms, including their derivatives, are the
ones used to attach the original marked family to the calculated
filling. All period-translated point/O owners preserve the full
source functions. In particular the six lower stars
are the six surfaces of \hyperref[iv:k107:part:lower]{the lower source calculation}. The fixed-face extraction includes every
localized period word and contains all regular charts. Its other
closed strata are precisely the compact strata in \hyperref[iv:k107:part:fixed]{the fixed normal calculation} and \hyperref[iv:k107:part:curves]{the curve calculation}. No lower
surface is counted again as a compact generic surface.

\paragraph{The full scalar-chain boundary map.}\label{iv:k107:part:chain}

On a collar of a small original source-base disc
\(U=\{|t|\le\epsilon_t\}\), disjoint from the selected \(I_1\)
and the infinity cap, P,R and every displayed source character
are nonzero. Use the one-end characters X,Y and let
\(v=p-1\). For any integer k write

\begin{equation}
 \alpha_k=Y/v^k,\qquad \beta_k=v^{k+1}/Y,
 \qquad \alpha_k\beta_k=v.
 \label{iv:k107:eq:MO.7}
\end{equation}

The six lower labels are \(k\) modulo \(6\), with the full \(T\) arrow included
before choosing a representative. The source period and the
chronological \(T\) arrow are exactly

\[
 L:(X,\alpha_k,\beta_k)\longmapsto
 (P^3pX,Pp\alpha_k,(Pp)^{-1}\beta_k),
\]
\begin{equation}
 T:(X,k,\alpha_k,\beta_k)\longmapsto
 (p^{-1}X,k+6,P^5f_1p^{-1}\alpha_k,
                       P^{-5}f_1^{-1}p\beta_k).
 \label{iv:k107:eq:MO.8}
\end{equation}

These follow by substituting the entire maps in \cref{iv:k107:eq:OP.4} into \cref{iv:k107:eq:MO.7}.
The original point-frame scalar chain is

\[
 U_k=V_{\rm pt}/s^k
       =\eta u_s^kP^{-k}X^{-1}\alpha_k,
\]
\begin{equation}
 V_k=s^{k+1}/V_{\rm pt}
       =\eta^{-1}X P^{k+1}u_s^{-k-1}\beta_k,
 \qquad U_kV_k=s.
 \label{iv:k107:eq:MO.9}
\end{equation}

On the protected collar these coefficients and their reciprocals
are units. Their product is \(P/u_s\), exactly the base
change \(s=(P/u_s)v\). The inverse divides by those complete
coefficients. In a lower chart the displayed normal character is the full
source monomial in \cref{iv:k107:eq:ML.5}, so \cref{iv:k107:eq:MO.9} includes every exceptional normal
factor and preserves the source graph.

The source square is

\begin{equation}
 L:(U_k,V_k)\longmapsto(P^{-2}U_k,P^2V_k),
 \label{iv:k107:eq:MO.10}
\end{equation}

which is the original point-line source period in the X convention.
The T square is

\begin{equation}
 (U_{k+6},V_{k+6})(Tz)
   =\left(\frac{u_s^6f_1}{P}U_k,
          \frac{P}{u_s^6f_1}V_k\right)(z).
 \label{iv:k107:eq:MO.11}
\end{equation}

Here \(u_s^6f_1/P=\lambda _0q\eta^6/(Pu_t^3)\) is kept as
the complete function. Multiplying the original H and B maps gives
exactly this coefficient after dividing out the six scalar-chain
labels; it is the \(K=HB\) arrow. \cref{iv:k107:eq:MO.10,iv:k107:eq:MO.11}
therefore imply both original H/B squares, with their full inverse
period matrix.

At the point or O, \cref{iv:k107:eq:MO.9} is composed with
the appropriate generator from
\hyperref[iv:k107:part:point-modules]{the point and zero-section modules}.
The full coefficient \(\eta Y/X\), followed by that module arrow,
is the original physical point-line map. On the infinity
annulus the cap map is consequently
\(\Phi_{\rm pt}\circ(V_{\rm reg}\mapsto V_{\rm pt})\),
with the full arrow in \cref{iv:k107:eq:MO.3} and its reciprocal
module coefficient. The \hyperref[iv:k107:part:annulus]{complete
annular cochain}, finite character and integer sector word remain
in this composition.

\paragraph{The exterior and reference products.}\label{iv:k107:part:exterior}

Choose a nonzero source parameter \(s_*\) in the same small disc
and an independent real variable \(a\in[0,1]\). Set

\begin{equation}
 \sigma_a(s)=(1-a)s+a s_*.
 \label{iv:k107:eq:MO.12}
\end{equation}

The scalar-chain parameter remains s, its equation remains
\(U_kV_k=s\), and its scalar remains \(s^6\lambda _0\).
Only the source parameter is \(\sigma_a(s)\). The source
and Cartier family \cref{iv:k107:eq:MO.2,iv:k107:eq:MO.3} supplies its exact point line. On the
source boundary all translation and line maps are smooth and
invertible. On a source chart lift \(\partial_a\) and take zero
derivative of the two chain coordinates. Write a coefficient
transition explicitly as \(U_j=gU_i,\ V_j=g^{-1}V_i\).
Differentiating this arrow gives the additional normal terms
\((\partial_a\log g)U_j\) and
\(-(\partial_a\log g)V_j\) in the target coordinates.
Here the logarithmic derivative means \(g^{-1}\partial_a g\),
so the full coefficient and its direction are expressed without
choosing a new logarithm. Across a suspension overlap use
the derivative of its full source/line map. These are lifts of
\(\partial_a\) preserving the equation, because s is fixed.

Take a finite relative partition on the compact quotient collar
and average over the physical circle and finite root group. Its
a-component stays one. A fundamental cover has six consecutive
chain labels, with the original suspension pairing their ends.
The resulting flow is complete on the prescribed finite interval.
It gives the boundary diffeomorphism from the collision
collar to the fixed-source chain collar, carrying \cref{iv:k107:eq:MO.9} and every
normal derivative. The nonzero signed normal eigenlines remain
complex lines under this flow: derivatives of s vanish on either
normal direction at the fixed set, and a circle-invariant partition
has no linear term in a nonzero-weight normal variable.

The same construction on the compact exterior uses the full \hyperref[iv:k107:part:good-root]{good-root Cartier maps} and
\hyperref[iv:k107:part:annulus]{annular word}. The cap scalar root
is exactly \(R_0s^2\), with \(R_0^3=\lambda _0\), so the
primitive cap arrow shifts chain labels by two and its cube is
the full six-step suspension. At the selected \(I_1\) collar the
selected node, point-line and normalized Hom coefficient extend
on the source disc. Their central Hom coefficient is
\(4/t_c(0)\), from \cref{iv:k107:eq:OG.3}, and is nonzero. Prescribe the source
flow to keep the selected height \(q=t-t_c(\sigma)\)
fixed there, t fixed on \(\partial U\), and \(q_\infty\)
fixed at the cap. These collars are disjoint, so a relative
partition preserves all three prescriptions.

The cap arrow also has a central chain chart. Write its
entire primitive source/point-line lift as
\(A_0:(p,V_{\rm pt})\mapsto(a_0(p),a_{\rm line}(p)V_{\rm pt})\),
where \(a_{\rm line}\) includes the good-root Cartier
correction, norm normalization and fixed finite character.
The arrow \(A=R_0s^2A_0\) acts by
\begin{equation}
 (p,k,U_k,V_k)\longmapsto
 (a_0(p),k+2,R_0a_{\rm line}(p)U_k,
             R_0^{-1}a_{\rm line}(p)^{-1}V_k).
 \label{iv:k107:eq:MO.12b}
\end{equation}
It preserves \(U_kV_k=s\), including \(s=0\).
Its inverse evaluates the inverse coefficient at the inverse
source point. Its three chronological copies are the 
six-step B map because \(A_0^3=B_0\) and
\(R_0^3=\lambda_0\). These are the finite cap charts and
derivatives used by the relative source flow above.

The selected Cox equations have that same q and the original
physical weights. The two signed normal arrows are the full
extending coefficient maps, with reciprocal factors fixed by q.
In the selected point frame write the complete suspension as
\((Z,V)\mapsto(P_{\rm sel}^{-3}Z,q\lambda\beta V)\).
The two-root-turn forward parameter arrow has the factorization

\begin{equation}
 D_{\rm ord}^{(2)}=B^2R_2,\qquad
 R_2:(Z,V)\longmapsto
       (P_{\rm sel}^{6}Z,\lambda^{-2}\beta^{-2}V).
 \label{iv:k107:eq:MO.12a}
\end{equation}

For \(a=P_{\rm sel}^{6}\), \(b=\lambda^{-2}\beta^{-2}\),
its two selected chart maps are
\((x_0,x_1,x_2)\mapsto((ab)^{-1}x_0,ax_1,bx_2)\) and
\((y_0,y_1,y_2)\mapsto(ab y_0,b^{-1}y_1,a^{-1}y_2)\).
They preserve q and every full normal derivative. The inverse
uses the reciprocal factors and reversed period word. The source
comparison of \(R_{2,\sigma}\) with \(R_{2,*}\) has complete
factors \(P_{{\rm sel},\sigma}^6/P_{{\rm sel},*}^6\) and
\(\beta_*^2/\beta_\sigma^2\), which extend on the source disc.
The full \(\lambda^{-2}\) winding and the identical \(B^2\)
reindex remain on both sides. This also proves the endpoint
compatibility at the selected tube.
They induce the physical Hopf phase on the transported Cox
quaternion. The fixed-sphere base Möbius map extends over the
three-ball by its positive-Hermitian formula; hold that quaternion
fixed in the product and apply the displayed Hopf phase. Its
inverse uses the inverse base map and inverse phase. This is the
\hyperref[iv:k68:part:physical-transfer]{physical cap morphism}, with its first-to-second clutch direction.
It is carried identically by the source and scalar intervals.

Glue the compact collision cut to the oppositely oriented
fixed-source scalar-chain cut by this prescribed side flow.
The six \hyperref[iv:k107:part:lower]{lower source patches} are thereby closed with the six original
reference patches, once each. Their normal bundles are glued by
\cref{iv:k107:eq:MO.9} and the transported point module, including all boundary
phases. The remaining fixed components are exactly the compact strata in \hyperref[iv:k107:part:fixed]{the fixed normal calculation} and \hyperref[iv:k107:part:curves]{the curve calculation}. \hyperref[iv:k107:part:reference]{The full reference construction} uses this particular normal map, including
its full \(H_\pm\) coefficients, the order-three boundary line
and its cube frame. Its six closed doubles are included
in \hyperref[iv:k107:part:pair]{the completed pair}.

\paragraph{The complete source and root phase square.}\label{iv:k107:part:phase}

Use the independent family

\begin{equation}
 B=r^3B_0(\sigma),\quad A=rA_0(\sigma),\quad A^3=B,
 \qquad
 F=F_0(\sigma)+\rho \varpi_\infty\delta,
\quad \rho=\frac{\log r}{2\pi i}.
 \label{iv:k107:eq:MO.13}
\end{equation}

Here \(\varpi_\infty=\log q_\infty/(2\pi i)\). The full \hyperref[iv:k107:part:annulus]{annular reference}, sector integer, finite character and point/root correction
remain in \(F_0\). Along the coupled path \(r=R_0s^2\), write
\(\tau=\log s/(2\pi i)\). The parameter-dependent part is
\(2\tau \varpi_\infty\delta\). Put \(\rho_0=\log R_0/(2\pi i)\) with its prescribed
constant logarithm, and \(F_{\rm ref}=F_0+\rho_0\varpi_\infty\delta\).
The ordinary and cap displacements of the varying part are respectively

\[
 o_{\rm ord}=2\tau\frac{\log q}{2\pi i}\delta,
 \qquad
 o_{\rm cap}=2\tau\frac{\log h}{2\pi i}\delta,
 \qquad q=q_\infty^{-1}h,
\]
\begin{equation}
 F+o_{\rm ord}-o_{\rm cap}=F_{\rm ref}.
 \label{iv:k107:eq:MO.14}
\end{equation}

The initial-to-endpoint arrows are exactly \(q^2,h^2\),
their endpoint-to-initial arrows are \(q^{-2},h^{-2}\), and
\(q_\infty^2q^2=h^2\). These maps commute with \cref{iv:k107:eq:MO.3,iv:k107:eq:MO.9} and
with the full finite action because they are the same physical
scalar on the specified line. Every source/cap coefficient is evaluated at
its prescribed parameter argument, so the corner square has no
unwritten integer or phase.

The selected native product carries this square explicitly.
Write \(r=r_{\rm base}e^{2\pi i\varrho}\), with the prescribed
base logarithm. The coordinate map and its inverse are
\(\rho=\log(r_{\rm base})/(2\pi i)+\varrho\) and
\(\varrho=\rho-\log(r_{\rm base})/(2\pi i)\), where
\(\rho\) is the absolute logarithm in \cref{iv:k107:eq:MO.13}. On the protected
selected source disc set
\begin{equation}
 g=P_{\rm sel}^{-3},\qquad
 \eta_*=r_{\rm base}^3\beta,\qquad
 G=\operatorname{Log}g,\quad J=\operatorname{Log}\eta_*.
 \label{iv:k107:eq:MO.14a}
\end{equation}
The logarithms are the prescribed disc logarithms, with their
full values at the reference point. The suspension at
\(\varrho\) has line coefficient
\(q\eta_\varrho=q e^{6\pi i\varrho}\eta_*\).
Define the full source/line product arrow
\begin{equation}
 C_\varrho=(e^{\varrho G},
       e^{\varrho J+3\pi i\varrho(\varrho-1)}).
 \label{iv:k107:eq:MO.14b}
\end{equation}
It acts on \((Z,V)\), keeps q fixed, and has inverse given
by the two reciprocal factors. Direct subtraction of the
exponents gives
\begin{equation}
 C_{\varrho+1}(g^{-1},\eta_\varrho^{-1})=C_\varrho,
 \qquad C_0=(1,1),\qquad C_2=(g^2,\eta_*^2)=R_2^{-1}.
 \label{iv:k107:eq:MO.14c}
\end{equation}
In the last equality \cref{iv:k107:eq:MO.12a} is evaluated at the identical
root endpoint \(r_{\rm base}\). Apply the full torus lift
\((a_0,a_1,c_0,c_1)\mapsto
(a_0,Aa_1,(AD)^{-1}c_0,Dc_1)\) to the two factors
\((A,D)=C_\varrho\). It preserves q, both ruling charts
and their complete normal germs. The preceding Hopf ball map
then carries the same endpoint on its two normal products.
Because G and J extend on the source disc, their
source-cut faces coincide with the chosen source-reference
maps. \cref{iv:k107:eq:MO.14b,iv:k107:eq:MO.14c} and \cref{iv:k107:eq:MO.14} are therefore the four
edges and the full endpoint product of one native/root/cap
square.

The diagonal DZ origin, when used to write the same product,
has the additional physical factor
\begin{equation}
 e^{3\pi i(4t^2+2t)}
   =e^{12\pi i t(t-1)}e^{18\pi i t},\qquad0\le t\le1.
 \label{iv:k107:eq:MO.14d}
\end{equation}
The first displayed logarithm has zero endpoint values; the
second factor is the physical circle loop of winding
\(+9\). Carry that entire loop, with its coefficient on both
normal lines, on the collision and reference boundaries. It
commutes with their source/Cartier maps, every Cox lift and
both finite caps. Their boundary arrows consequently agree
including this loop, and the paired collar contributions
cancel through the same map with opposite interval orientation.
No contraction of its nonzero winding is used.

On the fixed source circle \(|s|=|s_*|\), the root basepoint is
\(r_{\rm base}=R_0s_*^2\). The coupled path has parameter
class \((1,2)\) in the source/root torus; the reference scalar
path has class \((0,2)\). The endpoint-fixed square in that torus
joins the diagonal path to the source path followed by these two
root turns. Pull back the complete family, physical line and
matched selected tube along this square. Thickening its two
successive intervals and rounding their common corner gives the
oriented pair-of-pants bordism of the three completed mapping
tori. The four edge maps and their endpoint products are exactly
\cref{iv:k107:eq:MO.13,iv:k107:eq:MO.14}, together with their source reference maps.
Consequently each of the two integer characteristic integrals is
additive on this bordism. This subtraction compares the
coupled collision boundary to the fixed-source scalar boundary
and yields the fixed-scalar source loop, without division of any
return or characteristic number.

The source edge of this pair of pants is at
\(r_{\rm base}=R_0s_*^2\), hence at
\(\lambda_{\rm base}=\lambda_0s_*^6\). The comparison
with the stated original scalar \(\lambda_0\) is the
following interval, with the prescribed constant
logarithm of \(s_*\):
\begin{equation}
 r(a)=R_0\exp\{2(1-a)\operatorname{Log}s_*\},\qquad
 B_a=r(a)^3B_0,\quad A_a=r(a)A_0,\qquad 0\le a\le1.
 \label{iv:k107:eq:MO.14e}
\end{equation}
Its endpoints are \(R_0s_*^2\) and \(R_0\); the full
reference is \(F_0+\log(r(a))\varpi_\infty\delta/(2\pi i)\)
with that same lifted logarithm. Its modulus lies between
the two strict-contraction endpoints, so every intermediate
ordinary and root action lies in the strict-contraction component. The finite character,
integer sector cochain and all point/root maps are held at
their prescribed values in this family. The selected tube,
its physical Hopf line and the endpoint products are the
maps in \cref{iv:k107:eq:MO.12a,iv:k107:eq:MO.12b,iv:k107:eq:MO.13,iv:k107:eq:MO.14,iv:k107:eq:MO.14a,iv:k107:eq:MO.14b,iv:k107:eq:MO.14c} throughout the interval. Pulling the completed
source-loop family and its line back to this interval gives
the bordism between its two mapping tori. It identifies
both characteristic integers. This uses the specified open
scalar path and its lifted logarithm, with no added root turn.

\paragraph{The oriented outer quotient and interval map.}\label{iv:k107:part:physical}

The reference here is the \(E_6\)-B source in \cref{night:P3F.41}, with its 
\((a,b)=(2,3)\) row, good root \(m=3l\), primitive cap
\(n=\pm1\), and fixed finite character. To specify the
source/root/Cartier interval, write
\[
 r=(1-\rho^2)/3,\qquad
 t_c=(1-3\rho^2+2\rho^3)/27.
\]
Choose an ordered compact \(\rho\)-arc from the selected root
near \(+1/2\) to \(-1\), with interior avoiding
\(0,1,-1,1/2,-1/2\). Throughout it use
\(M_2=\mathcal O([2G]-[O])\), translation by \(-3G\),
and the full selected Hom coefficient \((t-t_c)B_{2,3}/t^3\).
The source, point-line and ordinary quotient maps vary along this
arc; the compact-arc scalar bound is chosen for these full maps.
At its endpoint \(r=0\), \(t_c=-4/27\), \cref{night:P3K.96}, with its \hyperref[iv:proof:K96:ordinary]{ordinary-source extension} and \hyperref[iv:proof:K96:graphs]{good-root Cartier map},
supplies the extension through the unselected type III
fibre and the good-root Cartier/translation maps, whose central
triple coefficient is \(4\). Applying the interval construction
of the \hyperref[iv:proof:K95:orbit]{reference interval} in
\cref{night:P3K.95} with these explicit \(M_2\) data gives the \(E_6\)-B sphere reference of \cref{night:P3F.41}.
The \hyperref[iv:k107:part:annulus]{good-cap comparison} preserves the same exterior
and carries this sphere and its physical action to every cap and
finite character in the stated range. Thus the outer
members are the standard oriented spheres of that specified
source/root/Cartier interval. The primitive
contracting cap generator gives the free physical action away
from the selected standard fixed sphere. The written Hopf boundary
map and primitive normal \(H_3\) map give the orbit filling and the
\hyperref[iv:k68:part:physical-transfer]{conifold replacement}, with their physical Euler
line. Choose the circle-averaged connection product on the matched
selected tube. The return is then identity on that tube, preserves
the Euler \(H_2\) generator and, by orientation, the \(H_3\) generator.
The physical Hopf lift on its complement and its identity tube
extension are exactly those of the original return. The \hyperref[iv:k68:part:physical-transfer]{piece exchange and inverse clutch} therefore apply to this return.

Write Y for the positive-parameter orbit five-manifold. The
original complex orientation is

\begin{equation}
 \operatorname{or}(W)=d\phi_\delta\wedge
            \operatorname{or}(Y)\wedge dr\wedge d\theta.
 \label{iv:k107:eq:MO.15}
\end{equation}

The circle-first quotient has outer boundary orientation
\(-\operatorname{or}(Y)\wedge d\theta\), from moving its
outward radial normal through five directions. The inner fixed
links have exactly the physical orientation used in \hyperref[iv:k107:part:fixed]{the fixed normal calculation},
\hyperref[iv:k107:part:curves]{the curve calculation} and \hyperref[iv:k107:part:lower]{the lower source calculation}.
The free quotient has the associated line \(M\) and the
stable tangent splitting of \hyperref[iv:proof:K99:E102]{the weighted normal-link formulas}. Finite-chart averaging of
the transported connections and Stokes, weighted by each 
finite chart multiplicity, give the oriented equality

\begin{equation}
 \operatorname{Pair}_{M,+}(c)-\operatorname{Pair}_{M,+}(r)
                    =\operatorname{Pair}_{M,\rm inner}.
 \label{iv:k107:eq:MO.16}
\end{equation}

The Jin interval reversal is the map

\begin{equation}
 (Y\times[0,1])/((y,1)\sim(f(y),0))
 \longrightarrow
 (Y\times[0,1])/((y,0)\sim(f(y),1)),
 \qquad[y,t]\longmapsto[y,1-t].
 \label{iv:k107:eq:MO.17}
\end{equation}

Its line map is \([v,t]\mapsto[v,1-t]\), using the same full
return lift at both endpoints. The inverse is the same formula.
It reverses the parameter orientation and adds no line gauge.
Thus the fixed-scalar source-loop physical Jin pair is the
negative of the complete relative inner pair in \cref{iv:k107:eq:MO.16}, once its
six prescribed lower/reference doubles are included. The preceding
maps specify this transfer independently of their numerical values.

\paragraph{The physical pair for every stated cap.}\label{iv:k107:part:pair}

All terms are taken on the constructed compact quotient and its six
prescribed reference doubles. The full face and period maps identify
the \(1006\) generic curves and \(115\) generic surfaces with their
three endpoint owners once. The compact corner stars have \(9797\)
points, \(946\) curves and \(52\) zero-end surfaces. The six lower
surfaces are attached by their exact normal and point-module maps.
The preceding complete sums give
\begin{equation}
\begin{array}{c|r|r}
 \text{fixed strata}&k_M&\ell_M\\\hline
 \text{closed generic and compact corner strata}&-3&24\\
 \text{six lower/reference doubles}&6&-12\\\hline
 \text{complete relative inner pair}&3&12.
\end{array}\label{iv:k107:eq:MO.18}
\end{equation}
The first row is the sum of the full three-end curve clutches,
closed surface classes and compact corner characters. The second
uses \((c_-^2,c_-c_+,c_+^2)=(0,-1,0)\) and \(p_1=0\) on each
double. Its inverse cube frame has divisor \(6F-2C_1-C_2\);
the \(P^{-6}\) coefficient gives its primitive fibre clutch.
The flat order-three boundary connection is transported by the
full \(H_\pm\) maps, and the reversed collar cancels its entire
transgression. Thus both rows belong to the specified 
marked boundary and its original finite cap.

Applying \cref{iv:k107:eq:MO.14,iv:k107:eq:MO.14a,iv:k107:eq:MO.14b,iv:k107:eq:MO.14c,iv:k107:eq:MO.14d,iv:k107:eq:MO.14e,iv:k107:eq:MO.15,iv:k107:eq:MO.16,iv:k107:eq:MO.17} to this complete relative ledger gives the
fixed-scalar source-loop physical Jin pair
\begin{equation}
               (k_M,\ell_M)=(-3,-12),\qquad
               A_M=(4k_M-\ell_M)/24=0.
\label{iv:k107:eq:MO.19}
\end{equation}
Its oriented sphere class is therefore zero under the 
\hyperref[iv:k68:part:physical-transfer]{return identification}. The pair is obtained before this
class evaluation.

Finally apply the \hyperref[iv:k107:part:annulus]{disjoint-cap comparison} to the same
ordinary boundary and the same selected fan. Its complete
good-root graph, point-line correction, finite norm and sector
cochain occur in \hyperref[iv:k107:part:chain]{the full scalar-chain maps},
\hyperref[iv:k107:part:exterior]{the exterior product} and \hyperref[iv:k107:part:phase]{the phase square}. The signed primitive cap
generator and its inverse give the written boundary product
for every \(m=3l\), \(l\ge1\), \(n=\pm1\), and
every finite character of the stated root action and prescribed reference.
The cap comparison is a product over the source disc relative
to the common ordinary annulus; after the physical
Hopf completion its tangent and line connections are pulled
back from the same five-dimensional body, including their
common boundary primitive. The two characteristic six-forms
vanish on that product, while the exterior connections agree.
Both integers in \cref{iv:k107:eq:MO.19} are consequently unchanged by this
cap comparison. This proves \cref{iv:k107:eq:MO.19} for the entire good-cap
scope just stated on the initial selected fan. Further fan
changes use their own complete native products and directed
flop maps.

\paragraph{The selected fans and their full native products.}\label{iv:k107:part:fans}
Use the original source
\(y^2=x^3+rx^2+tx+t^2\), \(G=(0,t)\), the doubled-section
line \(M_2=\mathcal O([2G]-[O])\), the chronological
translation \(-3G\), and the ordered selected \(I_1\) node near
\(t=1/54\). The source parameter is \(s=1/4-r\), traversed
once positively at the original fixed scalar \(\lambda_0\)
in the strict-contraction range. The finite cap is any 
good cap \(m=3l\), \(l\ge1\), with norm \(n=\pm1\),
its prescribed finite character and full reference cochain.
The \hyperref[iv:k107:part:source]{source and cap construction} and
\hyperref[iv:k107:part:attachment]{outer attachment} carry every original
point, root and annular map.

The completed \hyperref[iv:k107:part:point-graph]{source graph},
\hyperref[iv:k107:part:fixed]{fixed normal calculation}, \hyperref[iv:k107:part:curves]{curve calculation},
\hyperref[iv:k107:part:lower]{lower source calculation} and \hyperref[iv:k107:part:reference]{reference maps},
followed by the \hyperref[iv:k107:part:physical]{outer orientation maps}, give the physical
Jin pair \((-3,-12)\) on the initial fan. This proof first
identifies its integral native coordinates by the \hyperref[iv:k68:part:hopf-orientation]{quaternion map}
and \hyperref[iv:k68:part:hermitian-dual]{physical-line morphism}. It then constructs the
full family and every directed update before evaluating its
sphere class on an arbitrary selected lattice-basis fan.

\paragraph{The full fan character maps.}\label{iv:k107:part:fan-characters}

Take a small closed s-disc on which the selected node remains simple.
Use the height \(q=t-t_{\rm selected}(s)\). The \hyperref[iv:k107:part:selected-source]{marked source coordinate} and
\hyperref[iv:k107:part:miller]{full selected Hom section} give
the periods on its punctured source collar,
\begin{equation}
 h:(Z,V,q)\longmapsto(\kappa qZ,\alpha V,q),\qquad
 B:(Z,V,q)\longmapsto(gZ,q\eta V,q),
 \qquad \eta=\lambda\beta.                         \label{iv:k107:eq:MFA.1}
\end{equation}
Here \(\kappa=Q/q\), the marked translation is
\(g=P_{\rm sel}^{-3}\), and in the point-theta frame
\(\alpha=P_{\rm sel}^{2}\). The coefficient \(\beta\) is the
full point-line coefficient of the selected Hom section, after its
displayed q factor. All four coefficients and their inverses extend
holomorphically on the selected q-disc times this s-disc. In
particular \hyperref[iv:k107:part:selected-source]{the marked source map} gives a primitive cube root for \(P_{\rm sel}(0,0)\),
and \hyperref[iv:k107:part:point-modules]{the complete point and zero-section modules} carry the original doubled
section. Its central point representative is \(P_{\rm sel}^2\ne1\),
with the zero-section chart carried separately. The central value of the normalized Hom coefficient is
\(4/t_{\rm selected}\ne0\). The scalar \(\lambda\) is fixed.
Thus no coefficient in \cref{iv:k107:eq:MFA.1} acquires a parameter zero on this
disc. The original q, theta, point-line and cap frames remain the
ones in \hyperref[iv:k107:part:selected-source]{the marked source},
\hyperref[iv:k107:part:annulus]{the annulus}, \hyperref[iv:k107:part:point-modules]{the point modules} and
\hyperref[iv:k107:part:attachment]{the outer attachment}.

For each full coefficient U in \cref{iv:k107:eq:MFA.1}, choose its holomorphic
logarithm on this simply connected bidisc and put
\begin{equation}
 f_U(s,q)=\log U(s,q)-\log U(s_*,q),
 \qquad U(s,q)/U(s_*,q)=\exp f_U(s,q).              \label{iv:k107:eq:MFA.2}
\end{equation}
The equality fixes the based logarithm without changing U. It is
zero at the initial parameter \(s_*\), is single-valued on the
whole disc, and contains the full q dependence. Its restriction to
the positive s-circle is therefore a based periodic logarithm.

Let P be any integral unimodular two-by-two matrix and R its
integral inverse. The selected fan consists of the triangles
\(\{n,n+Pe_1,n+Pe_2\}\) and
\(\{n+Pe_1,n+Pe_2,n+P(e_1+e_2)\}\), for \(n\in\mathbb Z^2\).
Its dense characters and period generators are
\begin{equation}
 Z'=Z^{R_{11}}V^{R_{12}},\qquad
 V'=Z^{R_{21}}V^{R_{22}},\qquad q'=q,
 \qquad h'_j=h^{P_{1j}}B^{P_{2j}}.                \label{iv:k107:eq:MFA.3}
\end{equation}
The inverse character map uses P. Substitution in \cref{iv:k107:eq:MFA.1} gives
\[
 h'_1:(Z',V')\mapsto(qA_{11}Z',A_{21}V'),\quad
 h'_2:(Z',V')\mapsto(A_{12}Z',qA_{22}V'),
\]
\begin{equation}
 A_{ij}=(\kappa^{P_{1j}}g^{P_{2j}})^{R_{i1}}
        (\alpha^{P_{1j}}\eta^{P_{2j}})^{R_{i2}}.  \label{iv:k107:eq:MFA.4}
\end{equation}
These are full holomorphic maps and their inverse period basis
changes; their q exponents are \((RP)_{ij}\). The based logarithm
of each coefficient is exactly
\begin{equation}
 R_{i1}(P_{1j}f_\kappa+P_{2j}f_g)
 +R_{i2}(P_{1j}f_\alpha+P_{2j}f_\eta).           \label{iv:k107:eq:MFA.5}
\end{equation}
Consequently its parameter winding is zero. This conclusion
uses \cref{iv:k107:eq:MFA.2} on the full selected disc, including the original
point-line coefficient; it is not an inference from the torsion
order of the central point.

All these toric selected pieces extend over this s-disc. Their
unimodular charts have the same height monomial and the coefficients in
\cref{iv:k107:eq:MFA.4}, which are units there. Their finite period-cell closure,
the index translations on its faces and the contracting ordinary
annulus are those of the original selected construction. These
give a proper smooth selected piece with its outer q-collar.
The identical original torus at \(q\ne0\) identifies that collar
on every fan. This is the only full-disc extension used here; the
unselected order-three collision is treated by the preceding
\hyperref[iv:k107:part:point-graph]{point graph}, \hyperref[iv:k107:part:fixed]{normal calculation},
\hyperref[iv:k107:part:reference]{reference filling} and \hyperref[iv:k107:part:attachment]{outer attachment}.

\paragraph{The native plumbing products.}\label{iv:k107:part:fan-products}

In the two selected vertex charts write \((a,b,c)\) and
\((u,v,w)\). Their complete three curve overlaps are
\begin{equation}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&A_{11}A_{21}bc&A_{21}^{-1}ab&A_{11}^{-1}b^{-1}\\
 C_1&A_{12}A_{22}bc&A_{22}^{-1}c^{-1}&A_{12}^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}                                               \label{iv:k107:eq:MFA.6}
\end{equation}
Each triple product is the original q. Keep the first vertex and
use \((u,A_{22}(s,q)v,A_{11}(s,q)w)\) at the second, with the
same initial constant units in the reference. This full coordinate
arrow carries the original height: the new coordinate product is
\(h_s(q)=qA_{11}(s,q)A_{22}(s,q)\). Its inverse first recovers
\(q=h_s^{-1}(u v' w')\), then divides the two coordinates by
\(A_{22}(s,q)\) and \(A_{11}(s,q)\). The derivative of \(h_s\) at \(q=0\) is the nonzero product of the two units. On a
smaller uniform collar it therefore has this inverse. In the
ordered normal pairs
\((a,c),(a,b),(b,c)\), their transitions are z times
\begin{equation}
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
 D_2=\operatorname{diag}(A_{22},A_{11}).              \label{iv:k107:eq:MFA.7}
\end{equation}
For \(K_i=D_{i,*}^{-1}D_i\), the two diagonal logarithms are
the corresponding sums of \cref{iv:k107:eq:MFA.5}. Write them \(k_{i0},k_{i1}\).
With a fixed smooth radial cutoff \(\rho(|z|)\), zero at the
first vertex collar and one at the second, use the map
\begin{equation}
 (z,n_0,n_1)\longmapsto
 (z,e^{\rho k_{i0}}n_0,e^{\rho k_{i1}}n_1).        \label{iv:k107:eq:MFA.8}
\end{equation}
This smooth coordinate arrow transports the original height to the target. More explicitly, put
\[
 H_{s,z}(q)=q\exp\{\rho(|z|)(k_{i0}+k_{i1})(s,q)\}.
\]
For the new coordinates \((z,n'_0,n'_1)\), recover
\(q=H_{s,z}^{-1}(z n'_0n'_1)\), and then use the exact inverse
\(n_j=\exp\{-\rho k_{ij}(s,q)\}n'_j\). The derivative \(\partial_qH_{s,z}(0)\) is nonzero. The ratio
\(\partial_qH_{s,z}(q)/\partial_qH_{s,z}(0)\) differs from one
by less than one half on a
uniform small disc, because the parameter and radial collars
are compact. Integration along a straight segment proves
injectivity there, and the inverse function theorem gives
the displayed inverse with smooth dependence on the radial
variables. This also specifies the transported target height.
The arrow satisfies
\(zD_{i,*}K_i=zD_i\) at the second collar and is the identity
at the first. Both exponentials and every vertex map extend
over the whole s-disc. They commute with the physical diagonal
circle; the cutoff depends only on \(|z|\).

The higher normal terms in \cref{iv:k107:eq:MFA.6} are carried by the explicit
normal rescaling \((z,n)\mapsto(z,\tau n)\) and the cutoff
flow of its velocity, as in the full normal contraction of \cref{night:P3K.55}. The normal linear blocks remain
invertible. The flows are supported in the disjoint curve
interiors, fix the protected vertex collars, and are averaged
over the physical circle. Hence they extend the displayed maps
to a based smooth ordinary product of the complete plumbing,
over the s-disc, with its units and physical action.

The native star products have the following charts. Their second charts
are
\begin{equation}
\begin{array}{c|ccc}
 C_0&z'=A_{11}w&n'_0=A_{21}v&n'_1=(A_{11}A_{21})^{-1}u\\
 C_1&z'=A_{22}v&n'_0=A_{12}w&n'_1=(A_{12}A_{22})^{-1}u\\
 C_2&z'=u&n'_0=v&n'_1=w.
\end{array}                                               \label{iv:k107:eq:MFA.9}
\end{equation}
They satisfy \(z'=z^{-1}\), \(n'=zn\) exactly. Their Hopf
normal coordinate is
\(q_H=U(z)(n_0+j\overline{n_1})\),
\(U(z)=(1+jz)/\sqrt{1+|z|^2}\). The native-to-ordinary
arrow is the one induced by \cref{iv:k107:eq:MFA.7,iv:k107:eq:MFA.8} in this coordinate,
with the positive norm carried on both sides. It extends over
\(S^2\times D_s\), is based at \(s_*\), and its based
contraction is obtained by substituting
\(s_\tau=s_*+(1-\tau)(s-s_*)\) in those same formulas.
This is a contraction of the full normal arrow, including its
inverse and higher terms. The explicit \hyperref[iv:k50:part:inverse-cylinder]{inverse-cylinder extension}
therefore has endpoint isotopic to the identity relative
to the boundary. There is no added left, right or central
relative class in this product comparison.

Put \((x,y)^t=P^{-1}e_2\). The physical tangent weights of
\(C_0,C_1,C_2\) are
\begin{equation}
 (w_0,w_1,w_2)=(x,y,-x-y).                            \label{iv:k107:eq:MFA.10}
\end{equation}
The constructed ordinary product makes the physical action
independent of the parameter. The local normal orbit map and
its full stable derivative thus have no parameter dependence.
On a radial-path-\/-parameter-\/-physical-circle three-chain their
degree-three forms have zero pullback. The endpoint caps are
constant in the parameter-disc variable. Consequently the
local trace degrees in the prisms of \cref{iv:k55:eq:GF.18,iv:k55:eq:GF.19} are
\begin{equation}
                       I_i=W_i=0.                    \label{iv:k107:eq:MFA.11}
\end{equation}
The complete unit maps in \cref{iv:k107:eq:MFA.8} give the based equivariant
homotopy to that product, so these are the degrees of the
original family. The full tangent Spin loop also closes:
the base rotation endpoint \((-1)^{w_i}\) is cancelled by
the same normal endpoint, in the tangent Spin lift of \cref{night:P3K.55}.

Let V be the integral variation matrix and \(\delta\) the
stable-derivative vector in the positive complex meridian and
ambient-relative-dual bases of \cref{night:P3K.29,night:P3K.31}. The graph
circle chains still have boundary
\(w_jD_j-w_0D_0\); the arrows in \cref{iv:k107:eq:MFA.6} do not change that
integral chain calculation. The complete prism equations are
therefore
\begin{equation}
 V(w_je_j-w_0e_0)=0,\qquad
 w_j\delta_j-w_0\delta_0=0,\qquad j=1,2.             \label{iv:k107:eq:MFA.12}
\end{equation}
V is symmetric by the same doubled-exterior intersection map.

\paragraph{The initial native integers and vertical fans.}\label{iv:k107:part:native}

Use \(\mu,\nu\) for the two free native integers. Within this
relative-generator scope the exact dictionary is \(\mu=m,\nu=n\),
with inverse \(m=\mu,n=\nu\). The cap integers in the preceding
construction keep their stated meanings.

On the initial fixed curve use the Cox charts
\[
 q=Zc_0c_1,\qquad Z'=Z^{-1},\qquad c'_i=Zc_i.
\]
The ordered physical weights of \((c_0,c_1,Z)\) are
\((-1,+1,0)\). Its two equal real normal products are
\begin{equation}
 q_H=(1+jZ)(c_0+j\overline{c_1})
     =(Z^{-1}+j)(c'_0+j\overline{c'_1}).             \label{iv:k107:eq:MFA.13}
\end{equation}
The inverse on the first chart is
\[
 c_0+j\overline{c_1}
   =\frac{\overline{1+jZ}}{1+|Z|^2}\,q_H.
\]
On the second chart it is
\((Z^{-1}+j)^{-1}q_H\); the transition \(c'_i=Zc_i\)
and its inverse \(c_i=Z^{-1}c'_i\) identify these expressions.
The positive radius is \(|q_H|\), with
\[
 |q_H|^2=(1+|Z|^2)(|c_0|^2+|c_1|^2).
\]
The unit normal quaternion is \(q_H/|q_H|\) on the punctured
normal bundle; multiplication by \(|q_H|>0\) is its radial
inverse. Thus the sphere and radius maps preserve the complex
normal orientation.
\hyperref[iv:k107:part:exterior]{The exterior product} and
\hyperref[iv:k107:part:phase]{the phase square} carry this same
product on the outer family by its
selected Möbius arrow and its nonzero point-line
coefficient. For a displayed selected source arrow \(Z\mapsto aZ\), use
\(A=\operatorname{diag}(1,a)\); here \(a=P_{\rm sel}^{6}\)
for \(R_2\), and \(a=e^{\varrho G}\) for \(C_\varrho\).
The same formulas use the displayed full coefficient ratios on a
source-comparison edge. Let \(P_H\) range over the Hermitian
matrices with \(P_H\ge0\) and \(\operatorname{tr}P_H=1\).
This is a closed three-ball; its rank-one boundary point over
\(Z\) is
\[
 P_H(Z)=\frac{1}{1+|Z|^2}
       \begin{pmatrix}1&\overline Z\\Z&|Z|^2\end{pmatrix}.
\]
The positive-Hermitian map
\[
 P_H\longmapsto\frac{AP_HA^*}{\operatorname{tr}(AP_HA^*)}
\]
has inverse given by the same expression with \(A^{-1}\).
The trace denominator is positive, and composing the two
expressions gives \(P_H/\operatorname{tr}P_H=P_H\).
On the boundary the formula is \(P_H(Z)\mapsto P_H(aZ)\).
It therefore extends the stated base arrow to the normal
three-ball. The transported
quaternion is held fixed and the stated physical Hopf phase
acts on its line. Its inverse uses \(A^{-1}\) and the inverse
phase. All these source-dependent maps extend on the s-disc.
\cref{iv:k107:eq:MFA.13} and this ball map are thus the same native
boundary product used in the \hyperref[iv:k107:part:physical]{oriented Jin completion}, with its
original physical line and \hyperref[iv:k68:part:physical-transfer]{inverse-clutch direction}.

We give the integral comparison in this product. For the relative generators of \cref{night:P3K.23}

\[
 L(y,q_H)=(y,\zeta(y)q_H),\qquad
 R(y,q_H)=(y,q_H\zeta(y)),
\]
the positive-meridian Hopf map, its physical dual arrow and
the adjoint clutch are precisely the \hyperref[iv:k68:part:hopf-orientation]{Hopf orientations}, \hyperref[iv:k68:part:hermitian-dual]{dual-line map} and \hyperref[iv:k68:part:physical-transfer]{inverse-clutch transfer} of \cref{night:P3K.68}. The first gives
variation \(\mu+\nu=k_M\). The adjoint normal clutch on the
marked four-cycle gives \(\ell_M=4\mu\): its dual-line
description has pair \((-1,-4)\) for L, and the 
Hermitian line map reverses both odd characteristic numbers.
Removing that variation leaves the \(LR^{-1}\) clutch;
the adjoint Pontryagin number in the \hyperref[iv:k23:part:marked-hopf-clutch]{marked Hopf clutch} is \(-4\)
per positive degree, giving the same equation and
\(\nu=k_M-\ell_M/4\). The Gysin pullback on this marked
fourth cohomology is injective and its cycle evaluation is
one, as in that explicit clutch computation. Thus these
are equalities of the free integral coordinates in \cref{iv:k107:eq:MFA.13},
not choices of lifts of a finite-group class.

Substituting the pair in \cref{iv:k107:eq:MO.19} yields
\begin{equation}
                 (\mu,\nu,A)=(-3,0,0).                \label{iv:k107:eq:MFA.14}
\end{equation}
The normal-frame derivative follows from this product. On the first Cox chart put
\(\upsilon=1+jZ\in\mathbb H^\times\) and
\(c=c_0+j\overline{c_1}\). Thus \(q_H=\upsilon c\) and
\[
 c=\upsilon^{-1}q_H
   =\frac{\overline{1+jZ}}{1+|Z|^2}q_H.
\]
The previous factor notation in this derivative formula is
\(u=\upsilon\), with inverse notation \(\upsilon=u\).
Evaluate the unit factor of \cref{iv:k107:eq:MFA.9} at the Cox
coordinate \(Z\): \(U(Z)=(1+jZ)/\sqrt{1+|Z|^2}\). Then
\(\upsilon=\sqrt{1+|Z|^2}\,U(Z)\), with inverse
\(U(Z)=\upsilon/\sqrt{1+|Z|^2}\). These are the positive
radial map and its reciprocal in the displayed Cox chart. Its full differential is
\[
 dc=\upsilon^{-1}dq_H
    -\upsilon^{-1}(d\upsilon)\upsilon^{-1}q_H.
\]
At fixed \(q_H\) the second summand is the base-to-normal
shear. The triangular homotopy
in \cref{night:P3K.31} removes that shear through invertible matrices
and has normal-meridian third class \(+1\). With
\(D_0=-[D^3_y]\), its exact derivative equation is
\(2\nu=\delta_0-V_{00}\), while
\(V_{00}=-(\mu+\nu)\). Hence
\begin{equation}
 V=\operatorname{diag}(3,0,0),\qquad
 \delta=(3,0,0),\qquad A=0.                      \label{iv:k107:eq:MFA.15}
\end{equation}
The zero entries follow from \cref{iv:k107:eq:MFA.12} at weights \((0,1,-1)\).
By \hyperref[iv:k107:part:fan-products]{the native plumbing products} the ordinary product adds no pure-left endpoint to
this native product.

For every original good cap, the maps in \hyperref[iv:k107:part:annulus]{the cap product} and \hyperref[iv:k107:part:pair]{the physical-pair comparison} are relative
to this same ordinary selected collar. Its good-root graph and
\(E_P-E_O\) point correction, normalized chord lift, both norm
signs, finite character and integral annular word are unchanged
on that collar. In the physical Hopf completion the varying cap
body is a product over the source disc with its specified boundary
connection. Both six-form integrals there vanish. The same exterior
and fixed-tube maps thus give \((-3,-12)\) and the native product in
\cref{iv:k107:eq:MFA.14} for every stated cap; its character is not replaced by a
coordinate-only root action.

The same seed holds on every vertical fan
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\).
Here is the full comparison that proves this assertion.
Its character arrow is \((Z,V)\mapsto(Z,Z^{-j}V)\),
with inverse \((Z,V')\mapsto(Z,Z^jV')\), and its full
period coefficients are \cref{iv:k107:eq:MFA.4}. The underlying physical
weights on its two vertices are \((0,1,-1)\), so it has
the one compact fixed \(\mathbb P^1\) and a free action
on its complement. Its selected piece, signed normal lines,
Hopf line and the ball cap of \cref{iv:k107:eq:MFA.13} extend over the s-disc.

Write \(\Xi>0\) for the outer collar radius. In this radius
notation the two-direction dictionary is \(\Xi=\eta\),
\(\eta=\Xi\); its collar map and inverse are both \(q\mapsto q\).
Cut the original threefold family on the same outer
\(|q|=\Xi\) collar. Its exterior and all root/cap/closing
arrows there are the identical original family on every
fan, by the inverse character map just displayed. On the
selected pieces choose a horizontal lift of the s-disc
coordinate agreeing with one fixed lift on that common
collar and with \cref{iv:k107:eq:MFA.13} on the fixed tube. In a source
chart this is a lift of the parameter derivative with
the displayed chain coordinates fixed; on an overlap
apply the derivative of the full unit maps. A partition
and physical-circle average preserve the prescribed
collars. Compactness makes its flow complete. This gives
disc products of the selected pieces and their physical
lines with the same outer boundary product.

After the \hyperref[iv:k68:part:physical-transfer]{physical fixed-tube surgery}, the local orbit body
is still a five-manifold with that outer boundary: the
replacement is the product \(D^3\times S^2\), with its
Hopf line. The above ball map makes its family
over the s-disc a product as well. On the Jin parameter
circle each such local body is therefore a product
with \(S^1\), and both its tangent and line connections
can be chosen to be pullbacks from the five-dimensional
body, with the common prescribed boundary connection.
Their six-forms \(x^3\) and \(p_1x\) vanish there.
The remaining six-dimensional mapping-torus piece and
all its connections are identical on the two fans.
Adding their integrals proves equality of the full
integer Jin pairs, including their boundary connection
transgressions, on \(T_j\) and \(T_0\).

This argument carries the original finite cap on the
common exterior; it does not change its character or
discard a scalar closing. Therefore every vertical fan
has physical pair \((-3,-12)\), the same native product
integers in \cref{iv:k107:eq:MFA.14}, and the same ordinary data in \cref{iv:k107:eq:MFA.15}.

\paragraph{The two directed ruling changes.}\label{iv:k107:part:rulings}

Identical-fan arrows use the identity on the absolute
characters. Write
\[
 R_0=\begin{pmatrix}-1&-1\\1&0\end{pmatrix}.
\]
The fans of P, \(PR_0\), \(PR_0^2\), and their negatives
are identical by the triangle translations of
\cref{iv:k71:item:fan-identity} of \cref{night:P3K.71}; swapping the columns also leaves the two triangles
unchanged. Their affine semigroups and complete period
maps are identical, so these are holomorphic family
isomorphisms with their inverse integral period maps.
They are the identity on the original exterior and
carry its physical line, finite cap and full closing.

After that exact identification there is a unique
representative \(T_j\), or
\(C=\left(\begin{smallmatrix}p&-r\\q&s\end{smallmatrix}\right)\)
with \(p,r>0\) and determinant one. The primitive physical
vector is either a fan ray or lies in its unique oriented
interior cone. This gives precisely those two possibilities
and the indicated representative. Put
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
For \(r\ge p\), multiply C by \(Q_0^{-1}\); for \(p>r\),
multiply by \(Q_1^{-1}\). Before reaching a vertical
representative the positive pair becomes \((p,r-p)\)
or \((p-r,r)\). Its sum strictly decreases. The determinant
gives \(\gcd(p,r)=1\), so equality is \(p=r=1\) and
the next step is vertical. Reversing this finite list
factors the chosen fan from its vertical seed using
only the two indicated forward changes.

Their local maps are the two rulings of
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\):
\begin{equation}
 (z,n_0,n_1)\longmapsto
 (n_0/n_1,zn_1,n_1),
 \quad(n_1/n_0,zn_0,n_0).                           \label{iv:k107:eq:MFA.16}
\end{equation}
Write the displayed target triple as \((u,v,w)\). On \(w\ne0\)
the first inverse is
\((z,n_0,n_1)=(v/w,uw,w)\); the second inverse is
\((z,n_0,n_1)=(v/w,w,uw)\). Each composite is the identity
on its common chart, and each pulls the target height \(uvw\)
back to the same original \(q=zn_0n_1\).
For \(Q_0\) the character map is \((ZV,V)\), with inverse
\((Z',V')\mapsto(Z'/V',V')\). For \(Q_1\) it is
\((Z,ZV)\), with inverse
\((Z',V')\mapsto(Z',V'/Z')\). The latter interchanges
the two ordered normal coordinates by the explicit
unitary path
\[
 S_t=\frac12\begin{pmatrix}
 1+e^{\pi it}&1-e^{\pi it}\\
 1-e^{\pi it}&1+e^{\pi it}
 \end{pmatrix},\qquad 0\le t\le1.
\]
Its inverse is \(S_t^*\), obtained by replacing \(e^{\pi it}\)
with \(e^{-\pi it}\). Its complex determinant is \(e^{\pi it}\),
so its real determinant is one. It commutes with their scalar \(z\) transition and preserves the real normal orientation. The full transformed units
are \(A'_{ik}=\prod_{h,j}A_{hj}^{(Q^{-1})_{ih}Q_{jk}}\),
so \cref{iv:k107:eq:MFA.2,iv:k107:eq:MFA.3,iv:k107:eq:MFA.4,iv:k107:eq:MFA.5,iv:k107:eq:MFA.6,iv:k107:eq:MFA.7,iv:k107:eq:MFA.8,iv:k107:eq:MFA.9} carry both ruling families and
their exterior identifications. Their local threefolds
are smooth. On the common link the integral maps on
\(H_2,H_3\) are the signed primitive maps of \cref{night:P3K.23}; the
Mayer-\/-Vietoris and van Kampen diagrams therefore carry
the initial homotopy six-sphere to a homotopy six-sphere
at each replacement. The common-link extension in
\cref{iv:k100:eq:common-link} identifies the two glued smooth
six-manifolds by the complete map specified next.

On the common link let \(y\in S^2\subset\operatorname{Im}\mathbb H\)
and \(q_H\in S^3\subset\mathbb H\). Their full relative normal arrow is
\[
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\]
Both formulas extend to
\(y\in D^3\subset\operatorname{Im}\mathbb H\) and
\(q_H\in S^3\), including \(y=0\), and their composites are
the identity. On the first Cox chart the two factors are
\(a=1+jZ\), \(c=c_0+j\overline{c_1}\); on the second they
are \(a=Z^{-1}+j\), \(c=c'_0+j\overline{c'_1}\).
The positive-radius map to the unit link is
\[
 (a,c)\longmapsto
 \left(\frac a{|a|},\frac{|a|c}{|ac|}\right).
\]
Together with the two positive radii \(\Psi=|a|\),
\(\Upsilon=|ac|\), its inverse sends the displayed unit factors
\((a',c')\) to \((\Psi a',\Upsilon c'/\Psi)\).
Their product is \(a'c'=ac/|ac|\), the unit quaternion
denoted \(q_H\) on this link. The exact identity is
\(q_H^{-1}(a'i(a')^{-1})q_H=(c')^{-1}ic'\).
This proves equivariance with the displayed full factor actions.
The marked exterior in
\hyperref[iv:k23:part:products]{the conifold product construction}
is \(D^3\times S^3\). Applying this extension there and the
identity on the target filling gives a diffeomorphism of the
two glued six-manifolds; its inverse uses \(T^{-1}\).
Conjugation by a unit quaternion has determinant \(+1\) on
\(\operatorname{Im}\mathbb H\), and \(q_H\) is fixed, so
this extension preserves the product orientation.
The reset
to the target complex first-resolution convention is
\(U(y,q_H)=(J(y),J(q_H))\),
\(J(q_H)=k\overline{q_H}k^{-1}\). The map \(J\) is its own inverse. Its determinants on
\(\operatorname{Im}\mathbb H\) and \(\mathbb H\) are both \(-1\), so their
product preserves the exterior and filling orientations.
It exchanges the L and R maps and fixes the
oriented disc-supported central generator. Thus the
relative triple changes by
\begin{equation}
 (\mu,\nu,A)\longmapsto(\mu+2\nu,-\nu,A+\nu).                  \label{iv:k107:eq:MFA.17}
\end{equation}
This is the common-link computation of \cref{night:P3K.23,night:P3K.31} with the
full units in \cref{iv:k107:eq:MFA.4}.

At a selected old curve \(i=0\) or 1 write
\(a=V_{ii}\), \(b=\delta_i\). The normal
frame calculation in \hyperref[iv:k107:part:native]{the initial native comparison} gives
\(\nu=(b-a)/2\). In the target product, the selected
curve has index 2 and
\begin{equation}
 V'_{22}=a,\qquad\delta'_2=2a-b,
 \qquad A'=A+(b-a)/2.                              \label{iv:k107:eq:MFA.18}
\end{equation}
Every intermediate nonvertical representative has
weights \((r,p,-r-p)\), all nonzero. Its own full
disc products give \cref{iv:k107:eq:MFA.12}. The unique symmetric
solution with the two selected values is
\begin{equation}
 V'_{jk}=\frac{c}{w_jw_k},\qquad
 \delta'_j=\frac{e}{w_j},\qquad
 c=w_2^2a,\quad e=w_2(2a-b).                       \label{iv:k107:eq:MFA.19}
\end{equation}
Indeed the two prism vectors span the kernel of the
functional with coefficients \((1/w_0,1/w_1,1/w_2)\).
A symmetric matrix annihilating that plane is exactly
c times its outer square, and the derivative has the
one analogous scalar. The specified entries determine
both scalars. Existence is the target return
just constructed. Its invariants are integral and
equal this unique rational solution. The direct
calculation below also verifies that integrality.

\paragraph{The class formula and its complete image.}\label{iv:k107:part:fan-formula}

For a nonvertical representative put
\(S=p^2+pr+r^2\) and \(B=pr(p+r)\). 
\cref{iv:k107:eq:MFA.15}, \cref{iv:k107:eq:MFA.18} and \cref{iv:k107:eq:MFA.19} give, inductively,
\begin{equation}
 c=3B^2,\qquad e=B(6-3S).                        \label{iv:k107:eq:MFA.20}
\end{equation}
At the first step \(p=r=1\) their values are 12 and
\(-6\), directly from \(a=3,b=3,w_2=-2\).
For the \(Q_0\) step the pair is \((p,r+p)\).
The selected old weight is \(r\), so the integer increment
is
\[
 n_0=3p(r+p)-\frac{3}{2}p(r+p)
                         \big((r+p)^2+p^2\big).
\]
Here
\(S'-S=2p(r+p)\) and
\(S'+S=2((r+p)^2+p^2)\). Hence
\begin{equation}
 n_0=\frac32(S'-S)-\frac{3}{8}(S'^2-S^2).          \label{iv:k107:eq:MFA.21}
\end{equation}
The \(Q_1\) step exchanges \(p\) and \(r\) in the displayed
calculation, giving the same identity. Substitution
in \cref{iv:k107:eq:MFA.19} gives \cref{iv:k107:eq:MFA.20} at the target as well.
Starting at the vertical value \(S=1,A=0\), the
exact increments telescope to
\begin{equation}
 A(P)=\frac32(S-1)-\frac{3}{8}(S^2-1)
     =-\frac38(S-1)(S-3),\qquad
 S=x^2+xy+y^2,\quad (x,y)^t=P^{-1}e_2.             \label{iv:k107:eq:MFA.22}
\end{equation}
The identical-fan maps send \((x,y)\) to
\((y,-x-y)\), its negative, or its coordinate swap.
These substitutions preserve \(S\), so \cref{iv:k107:eq:MFA.22}
is a value on the specified fan.

For the inverse character map one uses the integral matrix \(P\)
in place of \(P^{-1}\); for every identical-fan arrow one uses the
inverse of its displayed triangle and period matrix. Thus the
quadratic expression and the directed class are carried back to
the specified input basis through those same inverse morphisms.
 Since
\(\gcd(x,y)=1\), \(S\) is odd. Writing \(S=2u+1\) gives
\(A=-3u(u-1)/2\), an integer for every such primitive pair. The physical class is \(A(P)\bmod28\)
in the \hyperref[iv:k68:part:physical-transfer]{marked return presentation}. This integer records the
chosen directed factorization; its residue
is the oriented sphere class.

The two generator identities above are polynomial identities in the
positive coprime pair. Together with the decreasing Euclidean word,
they prove the formula on every selected lattice basis. The complete
integral target system, including its selected inverse data, is the
one displayed above; the directed words for the sixteen explicit bases below give
its integer solutions and unreduced sums.

The residue in \cref{iv:k107:eq:MFA.22} depends only on \(S\) modulo \(112\):
\[
 A(S+112)-A(S)=-84S-4536\in28\mathbb Z.
\]
Modulo \(7\), the formula is
\(A\equiv4(S-1)(S-3)\), whose seven possible inputs give
exactly \(\{0,3,4,5\}\). Hence the class belongs to the
sixteen residues modulo \(28\) in those four congruence classes.
For each of these sixteen residues the following table gives a
primitive integral pair, through its determinant-one basis,
and B\'ezout integers \(u,v\),
\(ux+vy=1\), and the matrix
\[
 P=\begin{pmatrix}y&-x\\u&v\end{pmatrix},\qquad
 \det P=1,\quad P^{-1}e_2=(x,y)^t.
\]
Those witnesses attain the entire bound. Thus the
complete image is
\[
 \{0,3,4,5,7,10,11,12,14,17,18,19,21,24,25,26\}.
\]
The table gives the matrices and their unreduced integer values.
The first fixed-edge flop has native right increment zero.
The next word \(Q_0Q_1\) has target
\(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\),
with \(S=7\); its second right increment is \(-9\), giving
class \(19\). Both arrows and their full normal resets are \cref{iv:k107:eq:MFA.16,iv:k107:eq:MFA.17,iv:k107:eq:MFA.18,iv:k107:eq:MFA.19}.

The following determinant-one bases attain every class in the
displayed upper set. For each basis the stated directed algorithm gives its full factorization, all
intermediate products and inverse coefficient maps.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2353}}
  >{\centering\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2941}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2353}}
  >{\raggedleft\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2353}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
Class
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
Basis \(P\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
S
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Unreduced A
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
0 & \(\left(\begin{smallmatrix}-1&1\\0&-1\end{smallmatrix}\right)\) & 3 & 0 \\
3 & \(\left(\begin{smallmatrix}-4&7\\1&-2\end{smallmatrix}\right)\) & 93 & -3105 \\
4 & \(\left(\begin{smallmatrix}-2&3\\-1&1\end{smallmatrix}\right)\) & 19 & -108 \\
5 & \(\left(\begin{smallmatrix}-1&4\\0&-1\end{smallmatrix}\right)\) & 21 & -135 \\
7 & \(\left(\begin{smallmatrix}-1&12\\0&-1\end{smallmatrix}\right)\) & 157 & -9009 \\
10 & \(\left(\begin{smallmatrix}-7&10\\2&-3\end{smallmatrix}\right)\) & 219 & -17658 \\
11 & \(\left(\begin{smallmatrix}-1&3\\0&-1\end{smallmatrix}\right)\) & 13 & -45 \\
12 & \(\left(\begin{smallmatrix}-3&5\\1&-2\end{smallmatrix}\right)\) & 49 & -828 \\
14 & \(\left(\begin{smallmatrix}-1&6\\0&-1\end{smallmatrix}\right)\) & 43 & -630 \\
17 & \(\left(\begin{smallmatrix}-3&4\\-1&1\end{smallmatrix}\right)\) & 37 & -459 \\
18 & \(\left(\begin{smallmatrix}-3&10\\-1&3\end{smallmatrix}\right)\) & 139 & -7038 \\
19 & \(\left(\begin{smallmatrix}-1&2\\0&-1\end{smallmatrix}\right)\) & 7 & -9 \\
21 & \(\left(\begin{smallmatrix}-1&5\\0&-1\end{smallmatrix}\right)\) & 31 & -315 \\
24 & \(\left(\begin{smallmatrix}-3&11\\1&-4\end{smallmatrix}\right)\) & 163 & -9720 \\
25 & \(\left(\begin{smallmatrix}-9&10\\-1&1\end{smallmatrix}\right)\) & 271 & -27135 \\
26 & \(\left(\begin{smallmatrix}-5&6\\-1&1\end{smallmatrix}\right)\) & 91 & -2970 \\
\end{longtable}

The formula is an evaluation of the full character maps, native
products and directed normal resets above. It applies to the positive
original source loop, fixed original scalar, point line and every
stated good cap and reference. On vertical fans the complete physical
and native pairs are those already proved. On each other fan, its
directed ruling word gives the integer in
\cref{iv:k107:eq:MFA.22}, whose residue is its oriented sphere class.

\paragraph{The full theta coefficient and its phase maps.}\label{iv:k107:part:theta}
The complete theta product, source, point line, Miller function and
Weierstrass scale are those of the full Tate map above. We record the
exact coefficient and phase arrows, also used by the
\hyperref[iv:k111:part:miller]{doubled-point Miller construction} in \cref{night:P3K.111}. All original point/O divisors and their module
maps remain in these identities.

\paragraph{The theta derivative in the Miller coefficient.}\label{iv:k107:part:theta-derivative}

Use
\[
 \Theta_Q(Z)=(1-Z)\prod_{\nu\ge1}(1-Q^\nu Z)(1-Q^\nu/Z),
 \qquad f_P(Z)=\frac{\Theta_Q(Z/P)}{\Theta_Q(Z)}.
\]
The product and its derivative converge normally on the chosen
compact source charts. Differentiating at \(Z=1\), only the
derivative of the first factor survives, so
\begin{equation}
 \vartheta(Q):=\Theta'_Q(1)
       =-\prod_{\nu\ge1}(1-Q^\nu)^2.                 \label{iv:k107:eq:TU.1}
\end{equation}
This is an everywhere nonzero holomorphic function on the protected
\(Q\)-disc, with \(\vartheta(0)=-1\). The original inverse Tate
map has \(Z-1=a_T\tau+O(\tau^2)\) at O, where \(\tau=-x/y\) and
\(a_T(0)=1\). Evaluating the Miller identity at O, with
\(f_2=-\tau^{-1}+O(1)\), gives the coefficient in \cref{iv:k107:eq:E81.6}
\begin{equation}
 \eta_{\rm full}
 =f_2(p)\frac{f_P(P^{-1}Z)}{f_P(Z)}
 =a_T\vartheta(Q)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2}.
                                                               \label{iv:k107:eq:TU.2}
\end{equation}
In the \((P,R)\) chart \(Q=P^2R\), every factor in the displayed
ratio extends with its inverse: the first potentially nonconstant
numerator factor is \(1-R\), and the remaining factors are the
convergent products in \hyperref[iv:k107:part:tate]{the Tate source construction}. In particular
\(\eta_{\rm full}(0,0)=-1\).

Define the auxiliary coefficient
\(\eta_{\rm short}=a_T\Theta_Q(P^2)/\Theta_Q(P)^2\). Its exact
relation to the Miller coefficient is
\begin{equation}
 \eta_{\rm full}=\vartheta\eta_{\rm short},\qquad
 \eta_{\rm short}=\vartheta^{-1}\eta_{\rm full}.       \label{iv:k107:eq:TU.3}
\end{equation}
The differential scale remains \(a_T\). In particular the
coefficient \(2J_{ts}/a_T\) in the original source four-form is
the original differential coefficient; \cref{iv:k107:eq:TU.3} does not replace it
by either Miller coefficient.

\paragraph{Both point frames and the six factors.}\label{iv:k107:part:theta-frames}

Write \(T_G(p)=p-G\), with inverse \(T_G^{-1}(p)=p+G\).
This is the source translation denoted \(T\) in the chronological
Miller formulas; the two-direction dictionary there is
\(T_G=T\), \(T=T_G\). In Tate coordinates its arrow and inverse
are \(Z\mapsto P^{-1}Z\) and \(Z\mapsto PZ\).
Let \(F_i=f_P(P^{-i}Z)\). The telescope is
\(F_0F_1=f_{P^2}(Z)\), and \cref{iv:k107:eq:TU.2} gives
\(f_2(T_G^ip)=\eta_{\rm full}F_i/F_{i+1}\). Therefore
\begin{equation}
 f_2(p)f_2(T_G^3p)f_2(T_Gp)^2f_2(T_G^2p)^2
 =\eta_{\rm full}^{6}\frac{F_0F_1}{F_3F_4}.
                                                               \label{iv:k107:eq:TU.4}
\end{equation}
This proves the full sixth power in \cref{iv:k107:eq:OG.15}, \cref{iv:k107:eq:OG.18} and \eqref{iv:k111:eq:SI2.9} from
the chronological factors.

The genuine point coefficient is \(V_{\rm pt}=f_{P^2}(Z)v_2\).
The original rational point-to-tensor expression gives
\begin{equation}
 V_{\rm reg}=f_P(Z)^2f_2(p)^{-1}v_2
       =\eta_{\rm full}^{-1}V_{\rm pt},\qquad
 V_{2,T}=Z^{-1}V_{\rm reg}.                           \label{iv:k107:eq:TU.5}
\end{equation}
For the auxiliary coefficient
\(V_{\rm short}=\eta_{\rm short}^{-1}V_{\rm pt}\), the complete
arrow, its inverse, and the balanced version are
\begin{equation}
 (p,V_{\rm reg})\longmapsto(p,\vartheta V_{\rm reg}),\quad
 (p,V_{\rm short})\longmapsto(p,\vartheta^{-1}V_{\rm short}),
 \qquad Z^{-1}V_{\rm short}=\vartheta V_{2,T}.          \label{iv:k107:eq:TU.6}
\end{equation}
Both maps fix the original point coefficient and source functions.
They extend through the point and O sections as morphisms of the
same Cartier modules because \(\vartheta\) is a base unit. The
period maps fix \(Q\), so \cref{iv:k107:eq:TU.6} commutes with them.
In the auxiliary notation their suspension coefficient is
\begin{equation}
 \lambda q t^{-3}\eta_{\rm full}^{6}
   =\lambda q t^{-3}\vartheta^6\eta_{\rm short}^{6}.
                                                               \label{iv:k107:eq:TU.7}
\end{equation}
Thus \cref{iv:k107:eq:TU.6} leaves the factor \(\vartheta^6\) in the 
suspension; it does not remove that factor.

For example \cref{iv:k107:eq:MP.5,iv:k107:eq:MP.6,iv:k107:eq:MP.7} have the coefficients
\(-\eta_{\rm full}^{-1}P^{-2j}E A\),
\(\eta_{\rm full}^{-1}P^{-2j}c^{-1}E C\), and
\(\eta_{\rm full}^{-1}P^{-2j-2}(x-P^2)E_OC_O\).
Multiplication by \(\vartheta\) gives their auxiliary short-frame
expressions, and the written inverse divides by \(\vartheta\).
No point/O ideal, source band, period index or divisor power changes
in these explicit arrows.

The reference normal coefficients of \cref{iv:k107:eq:MR.5} are
\(H_+=\eta_{\rm full}u_s^lP^{-l}X^{-1}\) and
\(H_-=\eta_{\rm full}^{-1}XP^{l+1}u_s^{-l-1}\).
Relative to the shortened notation their full coefficient matrix is
\(\operatorname{diag}(\vartheta,\vartheta^{-1})\), with its
reciprocal inverse. Its determinant is one. Every period comparison
uses both entries at the same unchanged \(Q\), so the two factors
cancel in \(H_+H_-=P/u_s\), while the full \(\eta^6\) remains
in the T-period residual \(u_s^6f_1/P\).

\paragraph{The full theta phase comparison.}\label{iv:k107:part:theta-phases}

There is a unique holomorphic logarithm
\(\ell(Q)=\operatorname{Log}(-\vartheta(Q))\) on the chosen
disc with \(\ell(0)=0\). Thus
\begin{equation}
 \vartheta=-e^\ell,\quad \vartheta^6=e^{6\ell},\qquad
 H_t=\operatorname{diag}
   (e^{t(\pi i+\ell)},e^{-t(\pi i+\ell)}),\quad0\le t\le1
                                                               \label{iv:k107:eq:TU.8}
\end{equation}
is an explicit inverse-paired bundle path from the identity to
the normal arrow in \hyperref[iv:k107:part:theta-frames]{the two point frames}. Its coefficients and inverses are defined
on the whole source disc. At each source-parameter endpoint they
have the same value, since \(Q\) and \(\ell(Q)\) return.
The constant negative phase and the nonconstant base unit are both
displayed.

In \cref{iv:k107:eq:MO.14a,iv:k107:eq:MO.14b,iv:k107:eq:MO.14c} and \cref{iv:k111:eq:ASI2.53,iv:k111:eq:SI2.35} the prescribed selected logarithm is
\(J_{\rm full}=\operatorname{Log}(\lambda_{\rm base}
\eta_{\rm full}^{6}t^{-3})\), with its prescribed constant
value included. Define \(J_{\rm short}=J_{\rm full}-6\ell\);
this is a specified logarithm of the corresponding shortened
coefficient, with that dictated constant. Use the same relative coordinate \(\varrho\) as in
\cref{iv:k107:eq:MO.14b}. The absolute root logarithm is
\(\rho=\log(r_{\rm base})/(2\pi i)+\varrho\), with inverse
\(\varrho=\rho-\log(r_{\rm base})/(2\pi i)\), using the
prescribed base logarithm. The source-phase coefficient is
\begin{equation}
 C_{\varrho}^{\rm full}
 =\left(e^{\varrho G},
 e^{\varrho J_{\rm full}+3\pi i\varrho(\varrho-1)}\right),\qquad
 \frac{C_{\varrho}^{\rm full}}{C_{\varrho}^{\rm short}}
       =(1,e^{6\varrho\ell}).                           \label{iv:k107:eq:TU.9}
\end{equation}
On advancing \(\varrho\) by one, the ratio acquires exactly
\(e^{6\ell}=\vartheta^6\), which is the full coefficient ratio
in \cref{iv:k107:eq:TU.7}. Consequently \cref{iv:k107:eq:TU.9} intertwines the two written phase
squares, including their endpoint-to-initial inverses.
At the two-root-turn endpoint its line ratio is
\(e^{12\ell}=\vartheta^{12}\); at the four-turn endpoint it is
\(e^{24\ell}=\vartheta^{24}\). These are precisely the stated
powers in the corresponding \(R_2^{-1}\) and \(R_4^{-1}\) maps.
The source-cut increments of \(\ell\) are zero, so the 
left/right half-phase signs written in \hyperref[iv:k107:part:phase]{the full phase square} and \cref{iv:k111:eq:SI2.35} are the same in
this explicit square. The complete source-dependent line factor
in \cref{iv:k107:eq:TU.9} stays in the coefficient; no scalar root or annular period
is changed.

On a regular toric chart with matrix \(N\), a full base-unit column \(d\)
contributes the character exponents \(N^{-1}d\). Including
\(\vartheta^6\) in that unit therefore contributes the 
coordinate factor \(\vartheta^{6(N^{-1}d)_i}\), with the negative
exponents in the inverse map. The regular chart makes these
exponents integral. This is the same full unit-arrow rule used in
\hyperref[iv:k107:part:common]{the common refinement}, \hyperref[iv:k107:part:endpoints]{its endpoint maps},
\hyperref[iv:k107:part:fixed]{the fixed normal calculation} and \hyperref[iv:k107:part:curves]{the curve calculation}. It fixes all source functions and commutes
with the physical circle. Its derivative includes
\(6(N^{-1}d)_i\,d\log\vartheta\); these are source-base
derivatives given by that formula. The original four-form
already contains both source-base differentials, so these added
terms have zero wedge with that complete source factor.

In the Tate source, endpoint and reference formulas, \(\eta\)
denotes the full Miller coefficient in \cref{iv:k107:eq:TU.2}.
The point-frame maps contain its powers \(+1,-1\), and the
suspension contains its sixth power. In the selected fan
periods of \cref{iv:k107:eq:MFA.1}, the locally defined
\(\eta=\lambda\beta\) is the full selected coefficient appearing
there. The source differential scale is \(a_T\).
The central Hom value \(4q/t\) follows from the chronological
product \((-2t)^2\); the noncentral coefficient functions and
their phase maps are the displayed ones.

\end{proof}


%% file: S6_series_IV_part3.tex
\section{Physical returns and fan changes}
The physical line is \(M\), and its outward-meridian-one dual
is \(U=M^{-1}\). We use the complex quotient orientation and
the oriented sphere generator of
\hyperref[iv:k68:part:physical-transfer]{the physical transfer}
in \cref{night:P3K.68}. In a nonzero line frame the full dual
map and its inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad D_M^{-1}(\xi e^*)=\xi^{-1}e.
\]
A frame multiplier \(a\) is carried to \(a^{-1}\), including
its base dependence and winding. The extension over the paired
Hopf caps uses \(Q(a,b)=(\overline b,-\overline a)\),
\(Q^{-1}=-Q\), and the reflection
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
Its product maps are \((u,y)\mapsto(Qu,\rho y)\) and
\((u',y')\mapsto(-Qu',\rho y')\). They carry the full
line maps and their inverse closing arrows. For a first-to-second
clutch \(F\), the same comparison gives
\(\lambda_M(F)=-\Sigma_{F^{-1}}\),
\(\lambda_U(F)=\Sigma_{F^{-1}}\), and \(A_M=-A_U\).

\begin{proposition}[Physical pairs in the source catalogue]\hypertarget{tag-01TY}{}\label{iv:correction:P3F.53}
\StatementRecord{iv:correction:P3F.53}{proved}{01TY}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3F.53}}
The source and root tables of \cref{night:P3F.53} comprise
sixteen profiles, twenty-six source pairs and thirty-one root
branches. The good/good \(III^*+II\) branch has no sphere
solution; the other thirty have the coprimality and signed
determinant domains specified in those tables.
For each canonical reference family on
\(\lambda=r^{M_{\rm page}}\), put
\[
 H=M_{\rm page}a^2/d,\qquad
 \chi=\frac{M_{\rm page}(12-e_\infty-e_0)
                    +m_0e'_\infty+m_\infty e'_0}{12},
 \qquad M_{\rm page}=m_\infty m_0.
\]
Its physical pair is \((3H,24\chi)\) and its reference
integer is \(H/2-\chi\). The primitive OS45 value is three.
The whole-zero \(I_1\) fan values use \cref{night:P3K.73}.
For the component-supported OS49 family, the period matrix
and seed are those of \cref{night:P3K.77}.
\end{proposition}
\begin{proof}
The \hyperref[iv:f53:part:data]{source and root tables}
enumerate the positive source pairs \(ab=d\) subject to
their component and line conditions. There are five appearances
of a type-II source fibre with two root choices, so the
twenty-six pairs give \(26+5=31\) branches. In the good/good
\(III^*+II\) branch the two orders are \(4l,6k\);
every term in the signed norm equation is even.
The \hyperref[iv:f53:part:enumeration]{coprime witnesses}
show that every other branch has its stated nonempty domain.
For coprime orders choose \(u,v\in\mathbb Z\) with
\(m_0u+m_\infty v=1\). Its complete norm map is
\[
 (j,N,\varepsilon)\longmapsto
 (n_\infty,n_0)=
 (\varepsilon u+m_\infty j,\,
  \varepsilon v-m_0(j+N)),\qquad
 \varepsilon\in\{1,-1\}.
\]
The inverse on the signed locus is
\(j=(n_\infty-\varepsilon u)/m_\infty\), with the same
\(N,\varepsilon\). These are
\cref{iv:f53:eq:SC.1,iv:f53:eq:norm-solutions},
including every order-one norm and the framing contribution.

The \hyperref[iv:f53:part:page]{page maps} use
\(\eta^{m_0}-\tau\xi^{m_\infty}=1\) and the source and
root sheet-zero maps, with their Cartier divisors and finite
characters. The norm redistribution
\(n_\infty'=n_\infty+m_\infty N\), with inverse subtraction,
identifies their signed cap data. The root-line evaluation
and binding frame give exactly the height, Euler count and
relative characteristic values in
\cref{iv:f53:eq:SC.4,iv:f53:eq:SC.5}.
Here \(M_{\rm page}=M\) in that proof, with inverse
\(M=M_{\rm page}\).
The Hermitian line map \(D_M(v)=\langle v,-\rangle/\langle
v,v\rangle\) and its metric reciprocal inverse, together with
\[
 Q(a,b)=(\overline b,-\overline a),\qquad
 Q^{-1}(a,b)=(-\overline b,\overline a),
\]
are the source and cap comparison in \cref{night:P3K.68}.
They send the dual pair \((-3H,-24\chi)\) to
\((3H,24\chi)\). Thus \(A_M=(12H-24\chi)/24\);
\((H,\chi)=(8,1)\) gives three.

The full fan algorithms have the common character-basis
arrow \((Z,V)\mapsto(Z,V)^{P^{-1}}\), with inverse exponent
matrix \(P\), and full period-unit map
\[
 \Pi^P_{ik}=\prod_{h,j}\Pi_{hj}^{(P^{-1})_{ih}P_{jk}},
\]
with inverse obtained by replacing \(P\) by \(P^{-1}\).
The complete Cox maps, reciprocal coefficients and endpoints
are those of \cref{night:P3K.73} (\hyperref[iv:k73:part:fan-family]{full families on the canonical fan}) and \cref{iv:k77:part:1} of \cref{night:P3K.77}.
For the whole-zero input the doubled winding matrix is
\(2J e_2e_2^t\), as in \cref{iv:k73:eq:P3K.73.3};
for the component-line input it is
\(2N\left(\begin{smallmatrix}0&0\\-1&2\end{smallmatrix}\right)\),
as in \cref{iv:k77:eq:OF.2}.
Their full initial matrices and native comparison maps are
\cref{iv:k73:eq:initial-variation,iv:k77:eq:OF.1}.
Applying each constructed family map to its displayed input
gives the respective return.
\end{proof}

\begin{proposition}[The Liu--Rollenske double-turn return]\hypertarget{tag-01UD}{}\label{iv:correction:P3K.36}
\StatementRecord{iv:correction:P3K.36}{proved}{01UD}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.36}}
Fix the Liu--Rollenske source, good fourth root, logarithmic
vector \(e_4/4\), root-line character and cusp fan of
\SeriesRef{ii:LR:covering}. After one positive \(u\)-turn
the continued member has no biholomorphic endpoint identification
with the initial member. The minimal parameter cover is
\(u=w^2\). Its positive reference \(w\)-loop has physical
pair \((3,12)\), native pair \((3,0)\), and class zero.
For the full whole-zero \(I_1\) fan computation its input is
\[
 J=2,\qquad\widehat H=1,\qquad\widehat\chi=1/2.
\]
In particular \(A(T_2)=26\pmod{28}\).
\end{proposition}
\begin{proof}
The source map and inverse in
\hyperref[iv:k74:part:lr]{the Liu--Rollenske comparison} are
\[
\begin{gathered}
 t=\frac{27}{4\eta+27},\quad x=-t^2X,\quad y=it^3Y,\\
 \eta=\frac{27(1-t)}{4t},\quad X=-x/t^2,\quad Y=-iy/t^3.
\end{gathered}
\]
They carry \(Y^2=X^3+\eta X-\eta\), \(G=(1,1)\), to
the Liu--Rollenske section \(P=(-t^2,it^3)\).
The nonzero units in the regular infinity charts carry
the resolutions, divisor line and translation \(-2G\)
to those for \(-2P\). The transported \(B_0\) is the
specified line map, so the scalar \(u\) is unchanged.

The reduced multiple fibre in \SeriesRef{ii:LR:covering}
has the explicit projection
\[
 [(c_0,\zeta)]\longmapsto[\zeta]\in
 \mathbb C/(\tfrac12\mathbb Z+(\tau/4+\kappa)\mathbb Z),
 \qquad \tau=\log(cu)/(2\pi i),\quad4\kappa\in\mathbb Z.
\]
Integration of its invariant one-form \(d\zeta\) identifies
this projection with its Albanese map. Multiplication by two,
with inverse division by two, gives modulus
\(\omega=\tau/2+2\kappa\).
For the chosen small parameter disc \(\operatorname{Im}\omega>1\).
One positive \(u\)-turn changes \(\omega\) to \(\omega+1/2\).
A zero-preserving elliptic isomorphism induces an integral
period matrix \(\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)\)
of determinant one and
\(\omega+1/2=(A\omega+B)/(C\omega+D)\).
Its imaginary parts force \(|C\omega+D|=1\); the displayed
imaginary-part bound gives \(C=0\), then \(A=D=\pm1\)
and an integral period change, contradicting \(1/2\).
The field isomorphism
\(\mathbb C(Y)=f^*\mathbb C(t)\) in that proof forces a
threefold biholomorphism to carry its unique multiplicity-four
fibre to that of the target. This proves the one-turn
obstruction on the stated source and character domain.

For the closing map, the full divisor lift \(C\) over \(-P\)
has \(C^2=tB_0\); put \(U=C^{-1}\).
On the fixed good-root chart choose
\[
 s=\zeta h(\zeta^4),\quad h^4=T(\zeta^4)/\zeta^4,\qquad
 \zeta=s\widetilde h(s^4),\quad
 \widetilde h^4=T^{-1}(s^4)/s^4,
\]
with reciprocal initial roots. Thus \(s^4=t\), and both
maps commute with the fourth-root deck.
The full root lift is \(L=s^2U\), with
\(DLD^{-1}=-L\) and \(L^2=B_0^{-1}\).
Write \(W=L^{-1}=s^{-2}C\).
For \(u=r^4\), the forward double-turn maps and inverses are
\[
\begin{aligned}
 \widetilde D_r&=-r^{-2}U,&
 \widetilde D_r^{-1}&=-r^2C,\\
 \widetilde D_{r,\rm cap}&=-r^{-2}h^{-2}L,&
 \widetilde D_{r,\rm cap}^{-1}&=-r^2h^2W.
\end{aligned}
\]
The root attachment contributes \(\zeta^{-2}\), giving
\(\Phi_{\upsilon+2}\widetilde D_{r,\rm cap}
=\widetilde D_r\Phi_\upsilon\), with
\(\upsilon=\log u/(2\pi i)\).
The finite square is \(LA_rL^{-1}=-A_r=A_{-r}\).
On the cusp \(U=(a(q)Z,d(q)V)\) in flat coordinates,
where \(a^2=g^{-1}\), \(d^2=b^{-1}\) for the full units
of \(B_u=(gZ,uqbV)\).
The map multiplies a toric character \(Z^jV^kq^\ell\) by
\(a^j(-r^{-2}d)^k\), with reciprocal inverse on every cone.
Two successive maps give \(r^{-4}U^2=t^{-1}B_u^{-1}\);
its cap coefficient is the unit \(\zeta^4/t\).
These are the full seams of the free \(r\mapsto-r\)
action and its quotient \(w=r^2\), \(u=w^2\).

The degree-four page has \(H=2,\chi=1\).
The explicit degree-two cover \(r\mapsto w\) carries its
line and tangent data, giving physical pair
\((6/2,24/2)=(3,12)\). The inverse native dictionary
\((k_M,\ell_M)\mapsto(\ell_M/4,k_M-\ell_M/4)\)
gives \((3,0)\) and \(A_M=0\).
The scalar is \(u=w^2\), so \(J=2\).
\Cref{iv:k73:eq:P3K.73.2} then gives
\(A(T_2)=0-2=-2=26\), with the same full endpoint and
fan data as \cref{iv:k74:eq:vertical-value}.
\end{proof}


\section{Circle actions and marked return maps}

\begin{theorem}[The trace index and scalar returns]\hypertarget{tag-02S1}{}\label{night:P3F.25}\hypertarget{tag-01TX}{}\label{iv:correction:P3F.25}
\StatementRecord{night:P3F.25}{false}{02S1}{\SeriesRef{night:P3F.10}, \SeriesRef{night:P3F.13}, \SeriesRef{night:P3F.16}, \SeriesRef{night:P3F.17}, \SeriesRef{night:P3F.2}, \SeriesRef{night:P3F.21}, \SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.23}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.36}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}}
\StatementRecord{iv:correction:P3F.25}{proved}{01TX}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3F.25}}
Use the positive Hopf, product-boundary and Eells--Kuiper conventions
of \cref{night:P3F.22}, and the positive gamma turn of
\cref{night:P3K.6,night:P3K.7}. Let \(M\) be the physical circle
line, let \(U=M^{-1}\) be the line with outward meridian one, and
keep the quotient orientation fixed. For the page and cap maps of
these constructions, the relative page-line square \(s_\delta\)
and relative tangent Pontryagin number \(p_{\rm rel}\) give
\[
 A_M=\frac{p_{\rm rel}-12s_\delta}{24}=R\cdot O=-A_U,
\]
where \(R\) is the section defining the page line.

The reference-fan returns of the \((3,4)\) family and the
coprime \((3k,4l)\) families, with \(k,l>0\), are zero.
The Viaclovsky and Liu--Rollenske families of
\cref{night:P3F.18} have reference return zero on the positive
loop of \(\lambda=r^4\), and on the descended cover
\(\lambda=w^2\) of \cref{night:P3K.35}. For the fixed-source
Liu--Rollenske data, \(u=\lambda\); the once-around \(u\)
continuation has no biholomorphic endpoint identification, as
proved in \SeriesRef{ii:LR:covering}.

The positive \(r\)-loop of the weighted OS47 family
\(\lambda=r^4\) has
\(s_\delta=-14\), \(p_{\rm rel}=-72\), and physical return
class \(4\in\mathbb Z/28\). Its mapping torus is not
diffeomorphic to \(S^1\times S^6\) in either orientation.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{Dual lines and oriented caps.}\phantomsection\label{iv:f25:part:duality}
For a Hermitian form linear in its second argument, the fibre map
\[
 D_M:M^\times\longrightarrow U^\times,\qquad
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle}
\]
satisfies \(D_M(v)(v)=1\) and
\(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\). In a vector
frame \(e\), its two directions are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e,
 \qquad z,\zeta\in\mathbb C^*.
\]
For \(e'=he\), the dual frame is \(e'^*=h^{-1}e^*\),
so these maps agree on overlaps and invert every scalar gauge.

The spinor comparison uses the determinant pairing in the
\hyperref[iv:k68:part:spinor-map]{quaternionic cap construction}.
Put \(J(a,b)=(\overline b,-\overline a)\) and
\(\varepsilon((a,b),(c,d))=ad-bc\). The map
\[
 \mathbb C Jv\longrightarrow(\mathbb C v)^*,\qquad
 z\longmapsto\varepsilon(z,\,\cdot\,)|_{\mathbb C v}
\]
has inverse \(\varphi\mapsto\varphi(v)Jv/\|v\|^2\).
Indeed \(\varepsilon(Jv,w)=\langle v,w\rangle\), so it
sends \(Jv/\|v\|^2\) to \(D_M(v)\). On unit spinors
it therefore identifies \(Jv\) with the displayed dual map.
The real-linear map \(J\), with \(J^2=-1\) and
\(J^{-1}=-J\), extends across each spinor cap disc and
commutes with every \(SU(2)\) transition. Thus it carries
the unit-sphere comparison and all its line characters through
both caps.
The \hyperref[iv:k68:part:physical-transfer]{oriented cap maps} of \cref{night:P3K.68} give
\[
 \lambda_M(F)=-\Sigma_{F^{-1}},\qquad
 \lambda_U(F)=\Sigma_{F^{-1}}.
\]
Cancelling the opposite product collars therefore gives
\(A_M=-A_U\), where \(A_U=(4k_U-\ell_U)/24\).
The quotient orientation is the same throughout this comparison.

\paragraph{The circle action.}\phantomsection\label{iv:f25:part:circle-action}
We verify the circle action on the complete families. Away from
the scalar-zero fibre, the family is the complement of the zero
section of the source line bundle, divided by a contracting lift
of translation. Choose a Hermitian norm and a small scalar so that
each positive iterate strictly decreases the norm. A unit-circle
rotation can equal an iterate only when that iterate is zero, so
the circle action is free. This argument applies in the nodal
charts and in the type \(II\) chart of the Liu--Rollenske source.
For OS47, \cref{night:P3F.21} gives the same action on the full
\(I_7\) neighbourhood, including its cyclic component permutation.

At a finite good-reduction cap of order \(m\), a circle stabilizer
would have to agree with an affine cyclic deck transformation.
The \(j\)-th deck transformation has gamma displacement \(jn/m\),
where \(\gcd(n,m)=1\), whereas the line circle has gamma
displacement zero. Thus \(m\mid j\), and the residual circle
action on the root torus is free. This proves freeness at the
finite caps, including the coprime higher multiplicities.

At the scalar-zero \(I_1\) fibre, the valuation vectors are an
integral basis. The unit-square triangulation of
\cref{night:P3F.7} has one fixed \(\mathbb P^1\), with normal
bundle \(\mathcal O(-1)\oplus\mathcal O(-1)\) and weights
\((-1,+1)\), and the action is free off that curve. Each family
therefore has a semifree action with this fixed curve. The local orbit product is \cref{night:P3F.9}. The complete
compression of \cref{night:P3K.26,night:P3K.28} applies with
one-cap degree \(m=4\), and \(m=4k\) in the extensions, or with
\((m_\infty,m_0)=(3k,4l)\) and degree \(12kl\), through the
source, line and cap maps of
\cref{night:P3F.18,night:P3F.21,night:P3K.33}. The other singular fibres lie in the
graph page; its integral meridian class matches their circle line
on the entire complement.

\paragraph{The trace bordism.}\phantomsection\label{iv:f25:part:trace}
The spin bordism of \cref{night:P3K.7} compares the positive
geometric family with the normal sphere bundle of the capped real
trace. We record both boundary directions. Let \(f\) be the
quotient of the physical positive return in \cref{night:P3F.8},
and write
\[
 T_f=(Y\times[0,1])/\bigl((z,1)\sim(f(z),0)\bigr).
\]
The reverse-seam convention of \cref{night:P3K.7} identifies
\((z,0)\) with \((f^{-1}(z),1)\). Substituting \(z=f(y)\)
gives exactly the displayed relation, so \(T_f\) is its
mapping torus of \(f^{-1}\). With the circle-first quotient
orientation and the complex orientation on the graph page, the
capped complement has oriented boundary \(-T_f\sqcup(-B)\).
Indeed \(\partial(Y^5\times D^2)=-Y\times S^1\), and the
inner normal sphere is a deleted-tube boundary. Its characteristic
number on \(T_f\) is consequently the negative of the number on
\(B\). The inverse mapping-torus seam also makes that number
\(-A(f)\); the two signs cancel. For the meridian-one line we
obtain the following characteristic formula. On
\(\pi:B=S(\bar\nu)\to\bar X\), put \(x=c_1(U)\).
The vertical Euler class determines the unique class
\(b\in H^2(\bar X;\mathbb Z)\) by
\(e_v=2x-\pi^*b\), through the Gysin calculation in
\cref{night:P3K.7}. Its graph-page restriction is
\(-2c_1(M)\), and the stated cap comparison gives
\[
 A_U=\frac{3b^2-p_1(T\bar X)}{24},\qquad
 b^2=4s_\delta,\qquad p_1(T\bar X)=p_{\rm rel}.
\]
The relative-square comparison in this bordism evaluates the
numbers on the compact elliptic page. Its section line is
\(R-O\) up to an integral fibre class, which contributes zero to
the square because \((R-O)\cdot E=E^2=0\) for a fibre \(E\). Since
\(R^2=O^2=-\chi(\mathcal O)\), we have
\[
 s_\delta=-2\chi(\mathcal O)-2R\cdot O,\qquad
 p_{\rm rel}=3\sigma=-24\chi(\mathcal O).
\]
Substitution and the height formula of \cref{night:P3F.2} give
\begin{equation}
 A_U=\frac{12s_\delta-p_{\rm rel}}{24}
 =-R\cdot O
 =-\frac{d\,h(R_{\rm source})-2\chi(\mathcal O)
              +\sum_v\operatorname{contr}_v(R)}2.
 \label{iv:f25:eq:trace-index}
\end{equation}
Here \(d\) is the regular-binding cover degree, and the section
\(R\) defines the line; the suspension is the translation
specified by the family. The local height contributions have the
positive sign in the numerator. Applying \(D_M\) yields
\(A_M=R\cdot O\), so the coefficients of \(R\cdot O\) in
\(A_M\) and \(A_U\) are \(+1\) and \(-1\), respectively.

\paragraph{The page values and parameter loops.}\phantomsection\label{iv:f25:part:pages}
The page calculations of
\cref{night:P3F.10,night:P3F.17,night:P3F.18,night:P3F.21}
give the following values in the reference fan. The two
one-logarithmic rows use the positive \(r\)-loop of
\(\lambda=r^4\).
\begin{longtable}[]{@{}
 >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.46}}
 >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.06}}
 >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.18}}
 >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.08}}
 >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.07}}
 >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.05}}
 >{\raggedleft\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.10}}@{}}
\toprule
Family and line & \(d\) & Page fibres & \(\chi(\mathcal O)\)
 & \(R\cdot O\) & \(A_M\) & \(\Theta_7\)\\
\midrule
\endhead
\bottomrule
\endlastfoot
\((3,4)\), \(M=P-O\) & 12 & \(12I_1\) & 1 & 0 & 0 & 0\\
Coprime \((3k,4l)\), \(M=P-O\) & \(12kl\) & \(12klI_1\)
 & \(kl\) & 0 & 0 & 0\\
Viaclovsky \(III^*+3I_1\), \(M=P-O\), order 4 & 4 & \(12I_1\)
 & 1 & 0 & 0 & 0\\
Liu--Rollenske \(III^*+II+I_1\), \(M=P-O\), order 4 & 4
 & \(4II+4I_1\) & 1 & 0 & 0 & 0\\
Weighted OS47, \(M=7G-O\), \(Q=2G\), order 4 & 4
 & \(4I_7+8I_1\) & 3 & 4 & 4 & 4\\
\end{longtable}

We identify the loops in this table. The oriented sixfold parameter
cover of the \((3,4)\) family makes one positive gamma turn by
\cref{night:P3F.13}. The simultaneous Cox descent of
\cref{night:P3K.33} constructs the loop of its source parameter,
and its integer characteristic numbers give reference return
zero. The same descent gives the loop for the coprime higher
multiplicities, with the page data of \cref{night:P3F.17}.

The one-logarithmic families close on \(\lambda=r^4\).
Their finite-cap equation, as in \cref{night:P3F.23}, gives the
ordinary deck \(-\log(t-t_c)\delta/(2\pi i)\), and their nodal
periods have multiplier \(q r^4\). The two-origin subtraction of
that theorem, with the corresponding holomorphic \(\Gamma,C\),
gives one positive gamma turn. The table therefore gives zero.
The quotient family of \cref{night:P3K.35} has
\(\lambda=w^2\); its own characteristic numbers give zero as
well. For the Liu--Rollenske scalar \(u=\lambda\),
\SeriesRef{ii:LR:covering} proves that one \(u\)-continuation has
nonisomorphic multiple fibres at its endpoints. The closed
parameter covers used here are \(u=r^4\) and \(u=w^2\),
related by the degree-two map \(w=r^2\).
The labelled surface-deformation parameter of the Viaclovsky
family ranges over a disc, so its loops are contractible. The
labelled comb-smoothing loop has the trivialization of
\cref{night:P3F.16}.

For OS47, the subtraction of \cref{night:P3F.23} makes the positive
\(r\)-loop one positive gamma turn. Its page has
\(s_\delta=-14\) and \(p_{\rm rel}=-72\), giving
\[
 A_U=\frac{-168+72}{24}=-4,\qquad
 A_M=\frac{-72+168}{24}=4,\qquad
 \mu(\Sigma_\Phi)=\frac4{28}.
\]
The oriented sphere-gluing convention of \cref{night:P3F.22}
identifies this with \(4\in\Theta_7\), of order seven.
By \cref{night:P3F.24}, the forward mapping torus is
orientation-preservingly diffeomorphic to
\((S^1\times S^6)\#\Sigma_\Phi\). Both spin structures have
Eells--Kuiper invariant \(4/28\); reversing orientation changes
its sign. These nonzero values exclude a diffeomorphism to the
product in either orientation.

For every integer \(k\geq1\), the primitive one-logarithmic
extensions of the two \(III^*\) sources with cap order \(4k\)
have page fibres
\(12kI_1\) and \(4kII+4kI_1\), respectively. Both pages have
degree \(4k\), \(\chi(\mathcal O)=k\), section height
\(2k\), and \(R\cdot O=0\). Equation~\eqref{iv:f25:eq:trace-index} gives index
zero on \(\lambda=r^{4k}\). The quotient family
\(\lambda=w^{2k}\) of \cref{night:P3K.35} also has reference
index zero. These page calculations apply to the stated
logarithmic data; the integral topology selects the sphere
members as in the construction.
\end{proof}

\begin{theorem}[The embedded gamma trace and its meridian line]\hypertarget{tag-02V6}{}\label{night:P3K.6}
\StatementRecord{night:P3K.6}{false}{02V6}{\SeriesRef{night:P3F.10}, \SeriesRef{night:P3F.13}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.68}}
Use the positive gamma turn with angular clutch given by
\cref{night:P3F.13}, and let \(M\) be its physical circle line.
The orbit family of this cover is the product \(Y\times S^1_\theta\),
with \(Y=S^5\). Let \(F\subset Y\) be the image of the fixed sphere.
Its trace is

\[
 T_F=\{(R_\theta(p),\theta):p\in F\},
\]

where \(R_\theta\) is the gamma rotation on the cusp orbit product of
\cref{night:P3F.9}.  Use its product trivialization preserving the Seifert gamma
coordinate.  In these coordinates \(R_\theta\) is pure gamma
rotation, including the explicitly trivialized source-translation
suspension.  There is a compact properly embedded oriented four-manifold
\(X\subset Z=Y\times D^2\), with boundary \(T_F\), assembled from the
page \(V\) and a product compression trace.  Its complement
has a unique integral class \(x\) with meridian value one.  On the
outer boundary this class is the Euler class of the Hermitian-dual delta line $U=M^{-1}$.
On the graph copy of \(V\), its restriction to the framed normal
section is exactly \(-c_1(M)\).
\end{theorem}

\begin{proof}
\emph{The orbit trivialization.} The ordinary and finite
orbit charts are independent of the parameter angle: the variation
of their period and affine-twist columns is in the real delta
direction.  The exact subtraction in \cref{night:P3F.13} is
\(\theta\gamma+6\theta(1-\theta)\delta\). The second term
vanishes pointwise under the physical-circle orbit projection.
Thus the orbit comparison is exactly the gamma translation
\(R_\theta\). Apply the identity to the exterior charts and
\(R_\theta\) to the cusp chart; their overlap maps agree
pointwise. The cusp map has inverse \(R_{-\theta}\).
Since \(R_1=R_0\), they give the periodic orbit product.
The fixed trace is \((p,\theta)\mapsto(R_\theta p,\theta)\):
the last coordinate recovers \(\theta\), then inverse rotation
recovers \(p\). Its differential is injective for the same reason.
The line map before the orbit projection has physical
\(Q\)-deck clutch \(e^{-24\pi i\theta}\).

\phantomsection\label{iv:k6:part:regular-binding-compression}
\emph{The compression.} Choose the binding at a regular value
\(q=\epsilon>0\) in a small cusp disc.  First write the local
regular-binding Milnor function as
\(u(q)(q-\epsilon)e^{2\pi i12\eta}\), with \(u\ne0\).
Choose its unit argument and use the coordinate change
\[
 \gamma=\eta+\frac{\arg u(q)}{24\pi},\qquad
 \eta=\gamma-\frac{\arg u(q)}{24\pi}.
\]
This is an explicit base-dependent circle coordinate change,
commuting with rotation and preserving the integral gamma marking.
In this coordinate, choose the short arc and the handle as follows.
At its node the source has
coordinates \(xy=q\).  The two normalization discs of the fixed
sphere project to \(x=0\) and \(y=0\) and are separated in the gamma
coordinate.  Keep their values and the rest of the fixed sphere
inside an arc \(J\) of length less than \(1/24\), as allowed by the
relative product construction in \cref{night:P3F.9}.  Write their real gamma functions as \(g_x(z)\) and \(g_y(z)\).

The real handle in the node chart is

\[
 (z,\phi)\longmapsto
 \bigl(x=z\cos\phi,\quad y=\bar z\sin\phi,\quad
       \gamma=g(z,\phi)\bigr),
 \qquad 0\leq\phi\leq\pi/2,
\]

Here \(g\) interpolates from \(g_x(z)\) to \(g_y(\bar z)\), with
values in \(J\); for example use their convex linear interpolation
in \(2\phi/\pi\).  The two center values are distinct, so
\(g(0,\phi)\) is strictly monotone.  For \(z\ne0\), the pair
\((x,y)\) determines \((z,\phi)\) by its moduli and phases.  At
\(z=0\), gamma determines \(\phi\), and at least one of
\(\sin\phi,\cos\phi\) is nonzero.  These facts also give full
rank to the derivative, so the map is an embedding at the core.
Its exact base value is

\[
 q=xy=|z|^2\cos\phi\sin\phi\geq0.
\]

Restrict to \(|x|,|y|\leq\rho\) and \(q\leq\epsilon\).
The faces \(\phi=0,\pi/2\) are the two normalization discs at
separated gamma values.  The face \(q=\epsilon\) is the smoothing
annulus, and the remaining faces \(|x|=\rho\), \(|y|=\rho\) match the
transported exterior of the source family along the real path.
Their gamma functions extend over that exterior with values in
\(J\), since \(J\) is an interval.  Rounding only these product
corners gives the oriented compression body.  Its two disc-face
orientations are the complex normalization orientations: the
conjugation on the second face is canceled by its opposite boundary
orientation.  Equivalently, reversing it attaches the positive
smoothing one-handle to \(F\).  Its regular boundary is the source
torus embedded as a graph \(\gamma=g_\epsilon(p)\), with the
globally defined real-valued function \(g_\epsilon\) taking values
in \(J\).  Choose a collar-preserving height function to obtain
an embedded three-dimensional compression cobordism

\[
 W\hookrightarrow Y\times[r_0,1],\qquad
 \partial W=F\sqcup(-E_\epsilon).
\]

Its projection lies over \(0\leq q\leq\epsilon\) and inside \(J\),
by the exact displayed formula.  The trace is used in the product
with its height interval.  Topologically \(W\) is a solid torus
with an open three-ball removed.  Its meridian on the incoming
torus is the source vanishing cycle \(a\).  The displayed handle fixes the framing and the base coordinate.

\emph{The page and its graph.} The weighted circle
has degree twelve on the regular-binding Milnor function.  In the
circle coordinate chosen above, the page equation is

\[
 \arg(q-\epsilon)+2\pi\,12\gamma=\varphi.
\]

Let \(j_0\) be the midpoint of a closed real representative
of \(J\), and choose \(\varphi=24\pi j_0+\pi/2\).
Then \(\beta(\gamma)=\varphi-24\pi\gamma\) lies in
\((0,\pi)\) for \(\gamma\in J\). Along the projected
compression \(q<\epsilon\) is real, so
\(\arg(q-\epsilon)=\pi\); the page is disjoint from that
entire projection except at the regular binding. Near the binding
write the page as \(q-\epsilon=s e^{i\beta(\gamma)}\),
\(s\geq0\). Its opposite normal pushoff is
\[
 q-\epsilon=e^{i\beta(\gamma)}(s-i\nu),\qquad\nu>0.
\]
For \(\gamma\in J\) its argument is between
\(\beta-\pi/2\) and \(\beta\), hence never equals the
negative-real-axis argument. Outside \(J\) the compression has
no points. Extend this small normal displacement over the compact
page, using the positive phase separation away from the binding.
The resulting \(V^+\) is disjoint from the page and the projected
compression, and is isotopic to \(V\) in \(Y\setminus F\).

On \(\partial V=E_\epsilon\times S^1_\gamma\), define
\(f(p,\gamma)=r_0e^{2\pi i(\gamma-g_\epsilon(p))}\).
This is the exact inverse angular coordinate of the rotating
incoming graph.  Its integral marking is the gamma marking,
because \(g_\epsilon\) is a globally defined real-valued function.
Extend this to a smooth map
\(f:V\to D^2_{r_0}\): on a boundary collar multiply the displayed
value by a cutoff that decreases to zero and is flat at zero,
then set \(f=0\) on the remaining interior.  Its graph in
\(Y\times D^2\) is embedded because its projection to \(Y\) is the
original embedded page.  In the outer annulus attach

\[
 W\times S^1\longrightarrow Y\times D^2,
 \qquad ((y,r),\theta)\longmapsto
 (R_\theta y,r e^{2\pi i\theta}).
\]

The ambient inverse on the annulus is
\((y',r e^{2\pi i\theta})\mapsto(R_{-\theta}y',r,\theta)\),
so the rotating piece is embedded. At its incoming boundary
\(\gamma=g_\epsilon(p)+\theta\); this is precisely the
stated graph phase and its inverse. The graph has radius at most
\(r_0\), the rotating piece at least \(r_0\), and their only
intersection is this seam. Take the graph cutoff equal to one near
the seam. Its inward collar derivative has zero radial-disc
component, while the outer collar derivative has nonzero radial
component. These give a framed normal two-plane along the seam.

We round the seam in this framed plane.
Choose smooth nondecreasing \(h:\mathbb R\to[0,1]\), zero
on \(( -\infty,-1]\) and one on \([1,\infty)\), and put
\[
 A(t)=\int_{-\infty}^t h(s)\,ds,\qquad
 B(t)=\int_t^\infty(1-h(s))\,ds.
\]
The curve \((A(t),B(t))\) agrees with the two positive coordinate
half-axes off a compact set and has derivative
\((h(t),-(1-h(t)))\ne0\). Since \((A-B)'=1\), subtraction
recovers \(t\), up to its fixed additive constant. A sufficiently
small rescaling rounds the seam through this framed quadrant.
Transport the page collar and its normal frame by this same map.
Choose its support smaller than the separation from the fixed
pushoff \(V^+\); that pushoff and the complement homotopy below
remain disjoint from the rounded trace.

The inner boundary orientation of \(W\times S^1\) is
\(-E_\epsilon\times S^1\). Under
\(\gamma=g_\epsilon(p)+\theta\), the two-form on
\(E_\epsilon\) kills \(dg_\epsilon\), so this is exactly
opposite the page boundary orientation. The outer orientation is
\(F\times S^1_\theta\). This constructs the asserted connected,
compact, properly embedded oriented \(X\). The rounding is confined
to collars. Novikov additivity gives \(\sigma(X)=\sigma(V)\),
since circle reversal is an orientation-reversing self-diffeomorphism
of the attached product \(W\times S^1\).

\emph{The Euler line and its clutch.} The integral Thom
sequence for the proper codimension-three embedding \(X\subset Z\)
contains

\[
 H^2(Z;\mathbf Z)=0\longrightarrow H^2(Z\setminus X;\mathbf Z)
 \longrightarrow H^0(X;\mathbf Z)=\mathbf Z
 \longrightarrow H^3(Z;\mathbf Z)=0.
\]

It gives exactly one integral class \(x\) with the prescribed
meridian value one. The identical sequence for the connected
\(T_F\subset Y\times S^1\), whose ambient \(H^2,H^3\)
vanish, gives \(H^2((Y\times S^1)\setminus T_F;\mathbf Z)
=\mathbf Z\). The restriction preserves the oriented normal
meridian, as the following ordered chart verifies.

Write the physical normal action as
\((a,b)\mapsto(e^{i\phi}a,e^{-i\phi}b)\) and its quotient
coordinates as \((t,\zeta)=((|a|^2-|b|^2)/2,ab)\).
At \(a=r>0,b=0\), pullback of the complex four-volume in
coordinates \((\phi,t,\Re\zeta,\Im\zeta)\) is
\(-r^{-2}d\phi\wedge dt\wedge d\Re\zeta\wedge d\Im\zeta\).
Thus the circle-first normal quotient has the opposite raw
\((t,\Re\zeta,\Im\zeta)\) orientation. On the equator the Hopf
sections \((r,r e^{i\psi})\) and \((r e^{i\psi},r)\)
differ by the physical scalar \(e^{i\psi}\). Their degree is
\(+1\) on the raw meridian, hence \(-1\) on the specified
normal meridian. The physical line has value \(-1\); its dual
has value \(+1\). At the outer trace the orders are
\(X=(F,\partial_r,\partial_\theta)\) and
\(Z=(Y,\partial_r,\partial_\theta)\), so the normal orientation is preserved. On the graph the order is page-normal followed by the
disc plane. The source-normal orientation in \cref{night:P3F.9} identifies its
positive page-normal with the chosen pushoff direction.

Choose a line representing \(x\) and glue its collar cocycle to
the inverse physical cocycle, using the proved isomorphism
on \(H^2\). This gluing specifies its boundary identification.
In a frame \(e\), the exact map is
\(D(ze)=z^{-1}e^*\), with inverse
\(D^{-1}(z e^*)=z^{-1}e\). For \(e'=ge\), the dual frame is
\(g^{-1}e^*\), so these local formulas glue and invert every
scalar unit. In particular the physical angular clutch
\(e^{-24\pi i\theta}\) is carried to
\(e^{24\pi i\theta}\), of winding \(+12\). At
\(\theta=1/48\), the physical and dual clutches are respectively
\(-i\) and \(+i\); this evaluates the inverse character pointwise.

The normal bundle of the graph copy of \(V\) is the sum of its
oriented page-normal real line and the real tangent plane of the
parameter disc.  The graph derivative gives an upper-triangular
identification with this sum, hence a framing.  Take the section
pointing toward \(V^+\).  Its pushoff first moves its disc coordinate
to zero inside the radius \(r_0\); its \(Y\)-coordinate is off the
graph throughout.  It then moves radially from zero to the outer
parameter point \(\theta=0\).  In the outer annulus the trace at
\(\theta=0\) is exactly \(W\), whose projection misses \(V^+\).
This is a homotopy in \(Z\setminus X\) to the pushoff of the page in the parameter-zero exterior.  The restriction of
\(x\) along that normal section is therefore

\[
 s^*x=c_1(L_\delta^{-1}|_V)=-c_1(M).
\]

The last equality follows from the page-line identification in \cref{night:P3F.10}
and the displayed dual map \(D\).
Boundary collar choices change only its boundary gauge, and their
relative square is zero by the relative cup-product formula.

\end{proof}

\begin{theorem}[An elliptic source with primitive return three]\hypertarget{tag-02T5}{}\label{night:P3K.10}\hypertarget{tag-01TZ}{}\label{iv:correction:P3K.10}
\StatementRecord{night:P3K.10}{false}{02T5}{\SeriesRef{night:P1.11}, \SeriesRef{night:P3F.10}, \SeriesRef{night:P3F.21}, \SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{iv:rank_two_specialization}}
\StatementRecord{iv:correction:P3K.10}{proved}{01TZ}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3K.10}}
Let \(S\) be the minimal regular elliptic surface with section \(O\)
whose affine equation is

\[
 y^2=x^3-3f(t)x+2g(t),\qquad
 f=(t^2+1)^2+t,\qquad
 g=(t^2+1)^3+\frac32t(t^2+1)+\frac38.
\]

Put \(G=(t^2+1,\sqrt3/2)\), \(R=8G\),
\(M=\mathcal O_S(R-O)\), and \(Q=G\).  Choose any one of the four
nodal fibres as the simple zero of the linearization.  At the
ordinary fibre \(t=0\), perform the multiplicity-one logarithmic
gluing whose integral circle clutch is \(\widehat\gamma\).
Use the whole-zero cusp filling constructed in
\hyperref[iv:k10:part:fillings]{the local fillings} below,
with its standard vertical-edge fan, chosen lattice and full
\hyperref[iv:k10:part:page-index]{page collars} constructed there.
Applying the quotient construction of
\cite[Remark~8.5, p.~24]{Engel2026} to these data, the source,
filling and topology calculations below give a proper holomorphic
family of compact complex manifolds diffeomorphic to the standard
\(S^6\), over a punctured scalar disc \(0<|\lambda|<c\).

For the positive \(\lambda\)-loop, with the complex orientation and
the Eells--Kuiper convention of \cref{night:P3F.22}, the return satisfies

\[
 A_M=3,\qquad \mu(\Sigma_\Phi)=\frac3{28},\qquad
 [\Phi]=3\in\mathbf Z/28.
\]

In particular this is a generator.  The positive finite parameter
pullbacks of this same family realize every oriented class in
\(\Theta_7\). For each positive integer \(N\), both spin
structures on the forward mapping torus of its \(N\)-fold
parameter pullback have Eells--Kuiper invariant \(3N/28\bmod\mathbf Z\).
For every nonzero such class the mapping torus is
not diffeomorphic to \(S^1\times S^6\).
\end{theorem}

\begin{proof}
\begin{enumerate}
\item The outward-meridian-one graph line is \(U=M^{-1}\).
For a nonzero local frame \(e\), its fibre map and inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\xi e^*)=\xi^{-1}e.
\]
Equivalently \(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\)
when the Hermitian form is linear in its second argument.
It carries each full frame multiplier to its inverse.
The \hyperref[iv:f25:part:duality]{determinant-pairing identification}
in \cref{night:P3F.25} identifies this dual line with the
spinor-complement line and gives the extending spinor map.
The \hyperref[iv:k68:part:cap-pairs]{paired cap maps} and
\hyperref[iv:k68:part:physical-transfer]{physical transfer}
of \cref{night:P3K.68} give, for the directed clutch \(F\),
\[
 \lambda_M(F)=-\Sigma_{F^{-1}},\qquad
 \lambda_U(F)=\Sigma_{F^{-1}},\qquad A_M=-A_U.
\]
Here \(A_U=(4k_U-\ell_U)/24\) is the meridian-line number
and \(A_M\) is the physical return number.

\item \textbf{The source and its section.}
\phantomsection\label{iv:k10:part:source}
Use the two-parameter family
\[
 R_0=t^2+a,\qquad f=R_0^2+bt,\qquad
 g=R_0^3+\frac32btR_0+\frac38b^2.
\]
Expansion gives
\begin{equation}
 \Delta_a(t):=g^2-f^3
 =\frac34b^2a(t^2+a)^2+\frac18b^3t^3
       +\frac98b^3at+\frac9{64}b^4.
 \label{iv:k10:eq:source-discriminant}
\end{equation}
The section is \(G=(R_0,\sqrt3\,b/2)\); substitution in the
Weierstrass equation gives \(3b^2/4\) on both sides.

\item At \(a=b=1\),
\[
 64\Delta_1(t)=48t^4+8t^3+96t^2+72t+57.
\]
The Euclidean algorithm gives
\(\gcd(\Delta_1,\partial_t\Delta_1)=\gcd(\Delta_1,f)=1\).
Thus its four roots give nodal fibres. In the minimal coordinates
\(z=1/t,\ X=z^2x,\ Y=z^3y\), with inverse
\(t=z^{-1},x=z^{-2}X,y=z^{-3}Y\) off \(z=0\), the coefficients are
\[
 F_a=(1+az^2)^2+bz^3,\qquad
 G_a=(1+az^2)^3+\frac32bz^3(1+az^2)+\frac38b^2z^6.
\]
Both are units at zero, and \(G_a^2-F_a^3\) has order eight
at \(a=b=1\). The fibre configuration is \(I_8+4I_1\).
The coefficient dictionary with \cref{night:P3F.1} is
\(s=a,\ A=f,\ B=g\), with \((b,t,x,y)\) fixed; its inverse
is \(a=s,\ f=A,\ g=B\).

\item Put \(u=x-(t^2+a)\). The full equation becomes
\[
 y^2=3(ut-b/2)^2+u^2(u+3a).
\]

\item On \(u\ne0\), define
\[
 A_0=\frac{y-\sqrt3(ut-b/2)}u,\qquad
 B_0=\frac{y+\sqrt3(ut-b/2)}u.
\]
The equation gives \(A_0B_0=u+3a\). The inverse on
\(A_0B_0-3a\ne0\) is
\begin{equation}
 u=A_0B_0-3a,\quad
 t=\frac{B_0-A_0}{2\sqrt3}+\frac b{2u},\quad
 y=\frac u2(A_0+B_0),\quad x=t^2+a+u.
 \label{iv:k10:eq:birational}
\end{equation}
Substitution in either direction returns the original coordinates.

\item These nonempty open sets are isomorphic. For the fixed
surface \(a=b=1\), this proves rationality; in particular
\(\chi(\mathcal O_S)=1\) and its N\'eron--Severi lattice is
unimodular of rank ten
\cite[Lemma~10.1, p.~234]{Shioda1990}.

\item The section \(G\) is disjoint from \(O\). Its minimal
coordinates are \(X=1+az^2,\ Y=(\sqrt3b/2)z^3\).
Here is the complete node-coordinate map. Let \(e_a=\sqrt{F_a}\)
be the branch with \(e_a(0)=1\), put \(W=X-e_a\), and set
\begin{equation}
 \chi_a(W)=W\sqrt{3e_a+W},\qquad
 U_+=Y+\chi_a(W),\qquad U_-=Y-\chi_a(W).
 \label{iv:k10:eq:node-map}
\end{equation}
The square root has value \(\sqrt3\) at \(W=z=0\).
Since \(\partial_W\chi_a(0)=\sqrt{3e_a}\ne0\), it has a
holomorphic inverse near zero. The inverse of the displayed map is
\[
 Y=(U_++U_-)/2,\qquad
 X=e_a+\chi_a^{-1}((U_+-U_-)/2).
\]
The exact equation in these coordinates is
\[
 U_+U_-=2(G_a-e_a^3)
       =\frac{2(G_a^2-F_a^3)}{G_a+e_a^3}.
\]
Along the section,
\[
 \chi_a(1+az^2-e_a)
 =-\frac{\sqrt3b}{2}z^3+\frac{\sqrt3ab}{4}z^5
       +\frac{\sqrt3b^2}{24}z^6+O(z^7).
\]
At \(a=b=1\), \(U_+\) and \(U_-\) therefore have respective
orders five and three, with leading coefficients \(\sqrt3/4\)
and \(\sqrt3\). Their product has order eight. The section meets
component three, up to reversing the cyclic numbering. The height
formula and its \(I_8\) contribution
\cite[Theorem~8.6, equation~(8.12), p.~228; table~(8.16), p.~229]{Shioda1990}
give
\[
 h(G)=2-\frac{3(8-3)}8=\frac18.
\]

\item The root lattice is \(A_7\), of rank seven and
determinant eight. The rank formula
\cite[Theorem~7.4, equation~(7.10), p.~225]{Shioda1990}
gives Mordell--Weil rank \(10-2-7=1\).
Let \(\mathcal T\) be its torsion subgroup and let \(m_G\)
be the index of the class of \(G\) in the free group.
By the height-lattice duality and determinant formula
\cite[Theorem~9.2, equations~(9.15)--(9.18), pp.~233--234]{Shioda1990},
\[
 h(G)=\frac{m_G^2|\mathcal T|^2}{8}.
\]
Thus \(m_G=|\mathcal T|=1\). This proves that \(G\) is
a generator and fixes the component marking used below.

\item The section \(R=8G\) meets the identity component of
\(I_8\). Its height is eight, so the same height formula gives
\(R\cdot O=3\). Write \(y=\sqrt3\,Y_0\) for the group-law
calculation. Starting from \((x,Y_0)=(t^2+1,1/2)\), doubling is
\[
 s_P=\frac{x^2-f}{2Y_0},\qquad
 x(2P)=3s_P^2-2x,\qquad
 Y_0(2P)=-Y_0+s_P(x-x(2P)).
\]
Three successive applications give
\[
 x(8G)=\frac{P_8(t)}{Q_8(t)^2},\qquad
 Q_8=(6t+1)(360t^2+282t+199),
\]
where
\begin{align*}
 P_8={}&-373248t^8+1306368t^7+10213776t^6+15315264t^5\\
       &+14060520t^4+7864272t^3+3626713t^2+1234908t+309538.
\end{align*}
The corresponding \(Y_0(8G)\) is given by the same recurrence,
so the entire section and its source point are determined.

\item The Euclidean algorithm gives
\[
 \gcd(Q_8,Q_8')=\gcd(Q_8,\Delta_1)=\gcd(P_8,Q_8)=1.
\]
The three zeros of \(Q_8\) are therefore distinct ordinary
fibres, and \(x(8G)\) has a double pole at each. The Weierstrass
equation makes \(y(8G)\) have a triple pole there, so the local
parameter \(-x/y\) has a simple zero. These are the three
simple intersections with \(O\). Thus the Picard point of \(M\)
is nonidentity on every \(I_1\) and on the smooth identity
component of \(I_8\).

\par\medskip\noindent\textbf{The marked local system.}\enspace
\phantomsection\label{iv:k10:part:local-system}
At \(a=0,b=1\), the source has \(I_9+3I_1\). Its \(j\)-map
has degree twelve and profiles \(3^4,2^6,(9,1,1,1)\) over
\(0,1728,\infty\). Indeed
\[
 f=t(t^3+1),\qquad g=t^6+\frac32t^3+\frac38,\qquad
 g^2-f^3=(8t^3+9)/64.
\]
Their indicated roots are simple and the three polynomials are
pairwise coprime. The ramification contributions are
\(4(3-1)+6(2-1)+(9-1)=22=2(12)-2\);
Riemann--Hurwitz gives the asserted branch set.

\item The associated trivalent modular graph is unique.  It has four
vertices and six edges, with three monogon faces.  Each monogon
uses a loop at a vertex and consumes two of its three half-edges.
The three loops therefore occupy three distinct vertices, whose
remaining half-edges must join the fourth vertex.  This is the
three-star with a loop on each leaf.  Its cyclic ordering is unique
up to orientation-preserving graph isomorphism.  This proves
uniqueness of the permutation cover with these profiles by the
usual path-lifting classification of covers of the three-punctured
sphere.

\item For \(v=(p,q)^t\), write

\[
 D_v=\begin{pmatrix}1-pq&p^2\\-q^2&1+pq\end{pmatrix},
 \qquad T=D_{(1,0)}.
\]

\item Use the modular presentation
\(\langle S_0,R_3\mid S_0^2=R_3^3=1\rangle\), with
\(T=S_0R_3\) projectively. For the subgroup
\[
 \langle T^9,\ T^{-3}S_0TS_0^{-1}T^3,
                  \quad S_0TS_0^{-1},
                  T^3S_0TS_0^{-1}T^{-3}\rangle,
\]
coset enumeration gives twelve sheets and right-action cycles
\begin{equation}
\begin{aligned}
 S_0&=(1\,2)(3\,4)(5\,7)(6\,8)(9\,10)(11\,12),\\
 R_3&=(1\,2\,3)(4\,5\,6)(7\,9\,10)(8\,11\,12),\\
 T&=(1\,3\,5\,9\,7\,6\,11\,8\,4)(2)(10)(12).
\end{aligned}
\label{iv:k10:eq:modular-cycles}
\end{equation}
Here the action of \(T\) applies \(S_0\) and then \(R_3\);
the inverse sheet maps are \(S_0\), \(R_3^2\), and the reversed
nine-cycle. The cycle profiles and the ribbon graph just proved
identify this cover with the displayed \(I_9+3I_1\) source.
Choosing the corresponding vanishing paths and one symplectic
basis gives
\[
 T^9,\quad D_{(-3,1)},\quad D_{(0,1)},\quad D_{(3,1)},
\]
whose product is the identity. The trace-two local \(I_n\)
matrices fix its lift from projective monodromy.

\item In the full node coordinates
\eqref{iv:k10:eq:node-map}, set \(b=1\) and write
\[
 G_a^2-F_a^3=z^8B(a,z),\qquad
 B(a,z)=\frac34a(1+az^2)^2+\frac18z
                 +\frac98az^3+\frac9{64}z^4.
\]
Since \(B(0,0)=0\) and \(\partial_zB(0,0)=1/8\),
its nearby zero is \(z_*(a)=-6a+O(a^2)\).
Write \(B(a,z)=(z-z_*(a))V(a,z)\), where \(V(0,0)=1/8\).
The full unit \(K(a,z)=2V(a,z)/(G_a+e_a^3)\) is nonzero.
The coordinate map
\[
 (\widetilde U_+,\widetilde U_-,z)
       =(U_+/K,U_-,z),\qquad
 (U_+,U_-,z)=(K\widetilde U_+,\widetilde U_-,z)
\]
carries the exact equation to
\(\widetilde U_+\widetilde U_-=z^8(z-z_*(a))\).
It splits \(I_9\) into \(I_8\) and \(I_1\) with their common
vanishing cycle. For \(b=1\), the finite collision tests are
\[
 \operatorname{Res}_t(\Delta_a,\partial_t\Delta_a)
   =\frac{243a(256a^3-3)^3}{67108864},\qquad
 \operatorname{Res}_t(\Delta_a,f)
   =\frac{(256a^3-3)^2}{16777216}.
\]
Transport from a small nonzero \(a\) to \(a=1\) along a path
avoiding these finitely many values gives
\[
 E_0=T^8,\quad E_1=T,\quad E_2=D_{(-3,1)},\quad
 E_3=D_{(0,1)},\quad E_4=D_{(3,1)}.
\]

\item This transport gives an isomorphism of the integral
local systems over the punctured surfaces and carries the
section \(G\). Reversing the path gives its inverse.
Changing the vanishing paths applies the corresponding Hurwitz
maps to the same marked local system. The four possible nodal
zeros are treated by the central modifications below.

\item \textbf{The integral section lift.}
\phantomsection\label{iv:k10:part:jacobi}
Use the cohomology convention \((\psi,u,w,\delta)\) of
\hyperref[actual-integral-monodromy-not-an-abstract-substitute-tuple]{the marked period construction}
in \cref{night:P3F.21}. Line weight eight and translation
weight one give
\begin{equation}
 J(E,k,\zeta)=
 \begin{pmatrix}
 1&e_{21}\alpha-e_{11}\beta&e_{22}\alpha-e_{12}\beta&\zeta\\
 0&e_{11}&e_{12}&8\alpha\\
 0&e_{21}&e_{22}&8\beta\\
 0&0&0&1
 \end{pmatrix},\quad
 E=(e_{ij})\in SL_2(\mathbb Z),\quad k=\binom\alpha\beta.
 \label{iv:k10:eq:weighted-lift}
\end{equation}
Its inverse is \(J(E^{-1},-E^{-1}k,-\zeta)\). These full
matrices arise by changing the two Abel--Jacobi period columns;
they preserve \(8u\wedge w+\psi\wedge\delta\).
Put \(\Omega=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).
For an integral lift \(\ell=(\ell_1,\ell_2)^t\), the complete
change of marking is \(P_\ell=J(I,\ell,0)\), with
\(P_\ell^{-1}=P_{-\ell}\), and
\begin{equation}
\begin{aligned}
 P_\ell^{-1}J(E,k,\zeta)P_\ell
   &=J(E,k',\zeta'),\\
 k'&=k+(E-I)\ell,\\
 \zeta'&=\zeta+8\{k^t\Omega(E+I)\ell-\ell^t\Omega E\ell\}.
\end{aligned}
\label{iv:k10:eq:lift-gauge}
\end{equation}
Conjugation by \(P_\ell\) is the inverse change, including
the central coefficient.

\item Choose the component orientation and the common sign
of the elliptic basis so that \(G\) has component three.
The common lift \(\ell\) changes \(k_0\) by
\(8\ell_2(1,0)^t\), and changes the coefficient of \(k_4\)
along \((3,1)^t\) by \(-\ell_1+3\ell_2\).
Choose \(\ell_2\) to obtain \(k_0=(3,0)^t\), then
\(\ell_1\) to obtain \(k_4=0\). The full change is
\eqref{iv:k10:eq:lift-gauge}. Write
\[
 k_1=r_1(1,0)^t,\qquad k_2=r_2(-3,1)^t,\qquad
 k_3=r_3(0,1)^t.
\]
For a primitive \(v=(p,q)^t\) and \(n>0\), the rank-one
formula is
\[
 J(D_v^n,rv,8r^2/n)-I
 =\begin{pmatrix}r/n\\p\\q\\0\end{pmatrix}
       \begin{pmatrix}0&-nq&np&8r\end{pmatrix}.
\]
The rank-one nonzero-linearization fillings therefore force the
central entries \(9,8r_1^2,8r_2^2,8r_3^2\).
At the chosen scalar-zero fibre, its multiplier \(\lambda q\)
and the positive line phase give central entry \(-1\), in the
same period convention as \cref{night:P3F.21}.
The product of all five lifts must be the identity. Its two
source entries give \(r_2=2r_3,\ r_1=-3r_3-3\); its remaining
central entry is
\begin{equation}
 16(r_3+1)(4r_3+5)=0.
 \label{iv:k10:eq:cocycle-equation}
\end{equation}

\item The two rational roots are \(-1\) and \(-5/4\);
the unique integral solution is
\((r_1,r_2,r_3)=(0,-2,-1)\).
The section lift in this marking is therefore
\begin{equation}
\begin{aligned}
 T_0&=\begin{pmatrix}1&0&3&9\\0&1&8&24\\0&0&1&0\\0&0&0&1\end{pmatrix},
 &T_1&=\begin{pmatrix}1&0&0&0\\0&1&1&0\\0&0&1&0\\0&0&0&1\end{pmatrix},\\
 T_2&=\begin{pmatrix}1&2&6&32\\0&4&9&48\\0&-1&-2&-16\\0&0&0&1\end{pmatrix},
 &T_3&=\begin{pmatrix}1&1&0&8\\0&1&0&0\\0&-1&1&-8\\0&0&0&1\end{pmatrix},\\
 T_4&=\begin{pmatrix}1&0&0&-1\\0&-2&9&0\\0&-1&4&0\\0&0&0&1\end{pmatrix}.
\end{aligned}
\label{iv:k10:eq:tuple}
\end{equation}
Their product is \(I_4\), and their complete inverses are
given by \eqref{iv:k10:eq:weighted-lift}.

\item Let \(N_{14}\) be the matrix whose only nonzero
entry is a one in position \((1,4)\), and put
\(Z(c)=I_4+cN_{14}\). Each \(Z(c)\) commutes with every
displayed lift and has inverse \(Z(-c)\).
For a nodal zero at site \(j\in\{1,2,3,4\}\), the full tuple is
\[
 T_i^{(j)}=T_iZ(\mathbf 1_{i=4}-\mathbf 1_{i=j})
       \qquad(0\le i\le4).
\]
The inverse modification multiplies by
\(Z(\mathbf 1_{i=j}-\mathbf 1_{i=4})\).
The total central exponent is zero, so the product remains
\(I_4\). These are the four tuples used in the integral
topology calculation below.

\par\medskip\noindent\textbf{Line and local fillings.}\enspace
\phantomsection\label{iv:k10:part:fillings}
The line \(M=\mathcal O(R-O)\) has multidegree zero on every
component of \(I_8\), since both sections meet its identity
component. Translation by \(Q=G\) preserves this multidegree.
On a smooth fibre, the divisor of
\(\operatorname{Hom}(t_Q^*M,M)\) is
\[
 (8G)+(-G)-(7G)-O.
\]
Its Abel sum is zero. The line is therefore vertical; its
intersection with every fibre component is zero. The kernel
of the intersection matrix of the \(I_8\) cycle is generated
by the whole fibre, and every other singular fibre is irreducible.
Thus the line is a whole-fibre pullback.
The height formula used above gives
\[
 h(7G)=49/8=2+2(7G)\cdot O-15/8,\qquad (-G)\cdot O=0.
\]
Restriction to \(O\) now gives its degree
\[
 (8G)\cdot O+1-(7G)\cdot O+(-G)\cdot O
       =3+1-3+0=1.
\]

\item Choose the resulting isomorphism
\(\operatorname{Hom}(t_Q^*M,M)\simeq f^*\mathcal O_{\mathbf P^1}(t_c)\)
and its section \(\sigma\) with divisor \(F_{t_c}\), where
\(t_c\) is any one of the four nodal values. In local frames
write \(\sigma_P:M_{P+Q}\to M_P\) as multiplication by
\(c(P)\), retaining this complete coefficient.
The induced suspension map and its inverse are
\begin{equation}
\begin{aligned}
 B_\lambda(P,V)&=(P-Q,\lambda c(P-Q)V),\\
 B_\lambda^{-1}(P',V')&=(P'+Q,\lambda^{-1}c(P')^{-1}V').
\end{aligned}
\label{iv:k10:eq:line-lift}
\end{equation}
They are defined over the complement of \(F_{t_c}\).
A Hermitian norm bounds the operator norm of \(\sigma\) on
the compact source. For sufficiently small \(0<|\lambda|<\epsilon\),
the map is uniformly contracting. On the complement of the
chosen fibre, the quotient of the line complement is smooth
and Hausdorff: over each compact subset of the punctured base,
iterates cross a compact annular fundamental domain monotonically
in its line norm.

\item Near \(I_8\), let \(z\) be the base coordinate.
In a multidegree-zero line frame the full Tate and suspension
periods have the form
\[
\begin{aligned}
 h(Z,V,z)&=(z^8u_h(z)Z,v_h(z)V,z),\\
 g(Z,V,z)&=(z^{-3}u_g(z)Z,\lambda v_g(z)V,z),
\end{aligned}
\]
where all four displayed functions are holomorphic units.
Their inverses divide by these same multipliers at the same
base point. Put
\begin{equation}
 H=h^{-1}g^{-3},\qquad K=h^3g^8,\qquad
 h=H^8K^3,\qquad g=H^{-3}K^{-1}.
 \label{iv:k10:eq:I8-periods}
\end{equation}
The exponent matrix and its inverse are
\[
 \begin{pmatrix}-1&3\\-3&8\end{pmatrix},\qquad
 \begin{pmatrix}8&-3\\3&-1\end{pmatrix}.
\]
In particular the full multipliers of \(H\) and \(K\) are
\[
\begin{aligned}
 H&:\ (Z,V)\longmapsto
   (qZ,\rho V),&
 q&=z\,u_h^{-1}u_g^{-3},&
 \rho&=\lambda^{-3}v_h^{-1}v_g^{-3},\\
 K&:\ (Z,V)\longmapsto
   (\kappa Z,\nu V),&
 \kappa&=u_h^3u_g^8,&
 \nu&=\lambda^8v_h^3v_g^8 .
\end{aligned}
\]
The derivative of \(q(z)\) at zero is nonzero. Its local
holomorphic inverse recovers the original base coordinate.

\item The primitive rank-one charts are
\[
 x_n=Z/q^n,\qquad y_n=q^{n+1}/Z,\qquad
 W_n=V/\rho^n,\qquad x_ny_n=q.
\]
On their dense tori the inverse is
\((Z,V)=(q^nx_n,\rho^nW_n)\).
The period \(H\) sends chart \(n\) to chart \(n+1\) with
\((x_n,y_n,W_n)\) fixed. The period \(K\) acts by
\[
 (x_n,y_n,W_n)\longmapsto
       (\kappa x_n,\kappa^{-1}y_n,\nu W_n),
\]
with inverse obtained by dividing by these three units.
Thus the consecutive rays \((n,1)\) give the primitive
rank-one filling, with its source map and line frame.
The inverse period change in \eqref{iv:k10:eq:I8-periods}
identifies its quotient with the contracting quotient of the
source line complement. Translation by \(Q\) acts by three
on the eight source components, hence permutes them cyclically.
At the other three nonzero-linearization nodal fibres the
same charts use their primitive vanishing circle.

At \(t_c\), write the full periods as
\[
\begin{aligned}
 F(Z,V,q)&=(q a_1(q)Z,a_2(q)V,q),\\
 L(Z,V,q)&=(a_3(q)Z,q\lambda a_4(q)V,q),
\end{aligned}
\]
where the four \(a_i\) are holomorphic units. Their inverses
divide by both multipliers at the same \(q\); their valuation
vectors are \((1,0),(0,1)\).
The unit-square triangulation has unimodular cones, local
equations \(q=z_0z_1z_2\), and a proper reduced central fibre.
The full comparison with the unit-bearing model of
\cref{iv:rank_two_specialization} has the coordinate dictionary
\[
 (z_1,z_2)=(Z,V),\qquad
 (u_1,u_2,u_3,u_4)=(a_1,a_2,a_3,\lambda a_4).
\]
Its inverse fixes \(Z,V,q\) and has \(a_4=u_4/\lambda\).
It uses the lemma's forward flow of
the chosen logarithms of those coefficients; the backward
flow is its inverse. It preserves \(q\), every toric stratum,
and the specialization map. The other diagonal is carried
by \((z_1,z_2,q)\mapsto(z_1,z_2^{-1},q)\) and inversion of
the second period; that coordinate map is its own inverse.
These comparison maps are taken for fixed \(\lambda\ne0\)
and vary smoothly on each scalar logarithm branch.

\item The base point \(p=0\) is ordinary.
On its smooth torus disc and the logarithm cover of the scalar
parameter, let \(\gamma(z,v)\) be the holomorphic period of the
primitive suspension cycle. The map from the cap copy to the
ordinary copy and its inverse are
\begin{equation}
\begin{aligned}
 \Psi_v(\zeta,z)
    &=\left(\zeta+\frac{\log z}{2\pi i}\gamma(z,v),z\right),\\
 \Psi_v^{-1}(\zeta',z)
    &=\left(\zeta'-\frac{\log z}{2\pi i}\gamma(z,v),z\right),
       \qquad \lambda=e^{2\pi i v}.
\end{aligned}
\label{iv:k10:eq:ordinary-cap}
\end{equation}
A branch change adds an integral period. These are therefore
single-valued holomorphic inverse maps of the torus families.

\item The cap is smooth and its central fibre has
multiplicity one. Its boundary map sends a cap meridian with
fixed cap coordinate to the ordinary base meridian plus
\(\gamma\); the full clutch is \(\widehat\gamma\).
Thus it is the \(m=n=1\) ordinary logarithmic transformation.
The local pieces are proper over their closed base discs and
the displayed inverse maps identify collars. Their finite
gluing is a compact Hausdorff complex threefold.

\par\medskip\noindent\textbf{Integral topology.}\enspace
\phantomsection\label{iv:k10:part:topology}
Write \(T_i^{(j)}\) for the tuple with chosen zero at site
\(j\), and \(H_i=(T_i^{(j)})^{-t}\) on
\(\Lambda=\mathbf Z\langle e_1,e_2,e_3,e_4\rangle\), dual to
\((\psi,u,w,\delta)\).
The images of \(H_i-I\) are primitive, with ranks one at
the four rank-one fillings and two at site \(j\).

First fix an origin for the family before the ordinary cap
translation. The restriction \(M|_O\) has degree
\(R\cdot O-O^2=4\); take its section with divisor \(4t_c\).
Its nonzero values give an origin away from \(t_c\).
Near \(t_c\), write its line character as \(V=q^4\varepsilon(q)\)
and the suspension period as
\(\gamma=(\Gamma,C+s+v)\), where
\(s=\log q/(2\pi i)\).
Subtracting four periods sends this origin to
\[
 (-4\Gamma,\lambda^{-4}e^{-8\pi iC}\varepsilon(q)).
\]
The inverse adds four periods, multiplying the line coordinate
by \(q^4\lambda^4e^{8\pi iC}\) and adding \(4\Gamma\) to the
source coordinate. The first displayed point has bounded
source coordinate and nonzero line character, so extends in
the dense torus of the cusp component. The origin therefore
extends over all five singular fibres. Every base meridian
based at it contracts in its filling.

\item Put \(A_i=H_i-I\). The image relations have
the following integral spanning formulas, valid for each
choice of \(j\):
\[
 e_2=A_4e_3-3A_1e_2,\qquad e_3=-A_1e_2.
\]
For \(c_i=A_ie_1\), set
\(b_i=c_i-(c_i)_2e_2-(c_i)_3e_3\), using those two
image combinations. The remaining generator is
\begin{equation}
 e_4=
 \begin{cases}
 b_1,&j=1,\\
 b_3-b_0,&j=2,\\
 3b_0-4b_3,&j=3,\\
 b_4,&j=4 .
 \end{cases}
 \label{iv:k10:eq:vanishing-lattice}
\end{equation}
Every image has zero first coordinate. Consequently
\[
 \sum_i\operatorname{im}(H_i-I)=\ker\psi
       =\mathbf Z\langle e_2,e_3,e_4\rangle .
\]
The quotient map is \(\psi\), with inverse \(n\mapsto[ne_1]\).
Van Kampen first kills the base meridians at the extending
origin. Its remaining relations are the abelian fibre
relations and these five images. The ordinary cap adds
\(\widehat\gamma=e_1\), so the group is trivial.
An extending change of origin has zero meridian winding
under \(\psi\); its affine correction lies in the displayed
image subgroup. Thus the same conclusion holds with the full
affine marking.

\item For exterior degree \(k\), put
\(W_i=\bigwedge^kT_i^{(j)}\) and
\(L_i=\operatorname{im}_{\mathbf Z}(W_i-I)\).
The parabolic complex is
\begin{equation}
 \mathbf Z^{\binom4k}\xrightarrow{d^0}
       \bigoplus_{i=0}^4L_i\xrightarrow{d^1}
       \mathbf Z^{\binom4k},
 \qquad
 \begin{aligned}
 d^0(a)&=((W_i-I)a)_i,\\
 d^1((b_i))&=\sum_i(W_0\cdots W_{i-1})b_i .
 \end{aligned}
 \label{iv:k10:eq:parabolic-complex}
\end{equation}
Cutting the marked punctured sphere and attaching each
invariant stalk gives this complex. The product relation
makes \(d^1d^0=0\).
Here is its integral calculation: form each \(W_i\) from the
\(k\)-minors of \eqref{iv:k10:eq:tuple}, with the stated
central modification at site \(j\); choose the column Hermite
basis of \(W_i-I\), express \(d^0\) in that basis, and use the
displayed prefix products for \(d^1\).
For \(k=1,2,3\), the two ranks are
\((3,3),(5,5),(3,3)\), the middle dimensions are \(6,10,6\),
and all nonzero Smith factors of both maps are one.
The image of \(d^0\) is therefore primitive in the middle
lattice and has the full rank of \(\ker d^1\), so equals it.
The two end groups are free of rank one.
For \(k=0,4\), all \(L_i\) vanish and the same end ranks hold.
These calculations hold for all four central modifications.

\item At a primitive rank-one filling the cellular
collapse pinches one primitive circle of \(T^2\), carries its
other one-cell and its two-cell with degree one, and is
crossed with the remaining elliptic factor. It identifies
specialization with the full invariant lattice.
For the rank-two filling, the integral marking in the local
comparison can be specified for every zero site. In the order
\(j=1,2,3,4\), take
\[
\begin{array}{c|rrrr}
 j&1&2&3&4\\ \hline
 v_j&(1,0)&(-3,1)&(0,1)&(3,1)\\
 w_j&(0,1)&(-1,0)&(-1,0)&(-1,0)\\
 r_j&0&-2&-1&0\\
 \ell_j&(0,0)&(-2,0)&(-1,0)&(0,0).
\end{array}
\]
Here \(v_j=(p_j,q_j)^t,\ w_j=(c_j,d_j)^t\) have determinant
one and \(v_j^t\Omega\ell_j=-r_j\).
Use the complete marking \(P_{\ell_j}\) from
\eqref{iv:k10:eq:lift-gauge}. Define \(C_j\) by its columns
\[
 C_j=P_{\ell_j}
   \begin{pmatrix}
    0&0&-1&0\\
    p_j&c_j&0&0\\
    q_j&d_j&0&0\\
    0&0&0&1
   \end{pmatrix}.
\]
For \(x\in\mathbf Z^4\), put
\((a,b,c,d)^t=P_{-\ell_j}x\). The complete inverse is
\[
 C_j^{-1}x=(d_jb-c_jc,\,-q_jb+p_jc,\,-a,d)^t.
\]
The full conjugacy is
\begin{equation}
 C_j^{-1}T_j^{(j)}C_j
    =\operatorname{diag}\left(
       \begin{pmatrix}1&1\\0&1\end{pmatrix},
       \begin{pmatrix}1&1\\0&1\end{pmatrix}\right).
 \label{iv:k10:eq:rank-two-marking}
\end{equation}
On the period lattice the corresponding map is \(C_j^{-t}\),
with inverse \(C_j^t\). These maps retain the signs of the
original marking.
Together with the unit-bearing forward and backward flows
above, they apply \cref{iv:rank_two_specialization} to the
specified local cusp, including its saturated cross class.

The quotient-cell calculation of that specialization also
has a direct integer description in this marking.
On the same valuation lattice its moment form is
\[
 3I_2-\mathbf1\mathbf1^t=
       \begin{pmatrix}2&-1\\-1&2\end{pmatrix}.
\]
The translated square simplices have \(1,3,2\) cells in
dimensions \(0,1,2\). For a cell \(\sigma\), complete its
oriented edge columns to a unimodular matrix \(B_\sigma\).
The quotient \(Q_\sigma=\mathbf Z^2/L_\sigma\) has projection
\(\pi_\sigma\) given by the last rows of \(B_\sigma^{-1}\)
and section \(s_\sigma\) given by the last columns of
\(B_\sigma\); thus \(\pi_\sigma s_\sigma=I\).
For an oriented face \(\sigma<\tau\), its full differential
block is
\[
 [\tau:\sigma]\,\bigwedge\nolimits^k
                   (\pi_\tau s_\sigma).
\]
Translation of a cell by \(a\) has inverse translation by
\(-a\) and leaves these lattice maps unchanged.
The collapse is the block sum of
\(\bigwedge^k\pi_\sigma\).
There are twelve oriented face incidences; the resulting
homology is free of ranks \(1,2,4,2,1\).
Its induced collapse maps are surjective with unit Smith
factors. Here are the generators for the degree-two block.
Order the edges by \((0,1),(1,0),(1,1)\), and order each
edge's two angular coordinates as \((1,0),(0,1)\).
The source cycles are
\[
 (\alpha,\beta,\chi,\tau)\longmapsto
       (-\beta+\tau,-\alpha+\chi,\beta,\alpha,\tau,\chi),
\]
with inverse given by coordinates \(4,3,6,5\).
There are no incoming boundaries in this block.
The quotient projections on the three edges are
\((1,0),(0,1),(1,-1)\).
Order the target generators in reverse edge order. The
induced map is
\[
 (\alpha,\beta,\chi,\tau)\longmapsto
       (\tau-\chi,\alpha,\tau-\beta),
\]
and hence has matrix
\[
 \begin{pmatrix}0&0&-1&1\\1&0&0&0\\0&-1&0&1\end{pmatrix}.
\]
Its kernel is generated by \((0,1,1,1)\), and
\((a_1,a_2,a_3)\mapsto(a_2,-a_3,-a_1,0)\) is an integral
right inverse.

\item The quotient-cell support leaves the only
possible higher differential with zero target.
The finite filtration and the primitive surjective collapse
therefore give a primitive surjection in every total degree.
Its dual has primitive image in the generic torus cohomology.
That image is monodromy invariant and has the rank
\(1,2,4,2,1\) of the invariant lattice in
\eqref{iv:k10:eq:rank-two-marking}; hence it is that entire
lattice. The full coefficient flows and marking maps commute
with these specializations. At every base point we obtain
\[
 R^kf_*\mathbf Z=\iota_*\bigwedge\nolimits^k\Lambda^*,
\]
where \(\iota\) is the inclusion of the smooth base locus.

\item The invariant generators, in degrees zero
through four, are
\[
 1,\qquad \psi,\qquad \omega=8uw+\psi\delta,\qquad
 \eta_3=\psi uw,\qquad \eta_4=\psi uw\delta.
\]
The integer calculation of \eqref{iv:k10:eq:parabolic-complex}
shows that each spans the full invariant lattice in its degree.

\item The coinvariant generators are
\[
 1,\qquad[\delta],\qquad\eta_2=[uw],\qquad
 [uw\delta],\qquad[\eta_4],
\]
with \([\psi\delta]=8\eta_2\) and all other degree-two
basis classes zero. In the increasing exterior bases of
\((\psi,u,w,\delta)\), the five quotient maps are
\[
 (1),\quad(0,0,0,1),\quad(0,0,8,1,0,0),\quad
 (0,0,0,1),\quad(1).
\]
Each generator gives the inverse map from \(\mathbf Z\)
to that quotient. Only Leray columns zero and two remain.

Inversion about the extending origin is an involution of the
untwisted compact family. On the primitive nodal charts
\(X_i=Z/q^i,\ Y_i=q^{i+1}/Z\), it sends
\((X_i,Y_i)\) to \((Y_i,X_i)\) in chart \(-i-1\).
The other elliptic coordinate is inverted. On the square fan,
the lattice involution \((v,h)\mapsto(-v,h)\) sends each cone
to its centrally inverted cone; the dual monomial maps are
inverse chart isomorphisms and agree on overlaps.
The extending origin conjugates these maps by its full unit
translation. Thus the map and its inverse preserve every
specified local filling.
It acts by \((-1)^k\) on \(R^k\). Naturality gives
\(d_2=-d_2\) for the untwisted family. Since its target groups
are free, \(2d_2=0\) implies \(d_2=0\).

\item The ordinary cap changes the boundary by the
translation in \eqref{iv:k10:eq:ordinary-cap}.
The cellular translation prism, with the positive base class
\(H\), gives
\[
 d_2(a)=H[\iota_{\widehat\gamma}a].
\]
For a complete clutch
\(c=c_\gamma e_1+c_ue_2+c_we_3+c_\delta e_4\), its contractions
before quotienting are
\begin{equation}
\begin{aligned}
 \iota_c\psi&=c_\gamma,\\
 \iota_c\omega&=8(c_uw-c_wu)+c_\gamma\delta-c_\delta\psi,\\
 \iota_c\eta_3&=c_\gamma uw-c_u\psi w+c_w\psi u,\\
 \iota_c\eta_4&=c_\gamma uw\delta-c_u\psi w\delta
                         +c_w\psi u\delta-c_\delta\psi uw .
\end{aligned}
\label{iv:k10:eq:clutch-contractions}
\end{equation}
The displayed quotient maps carry these to
\(c_\gamma(1,[\delta],\eta_2,[uw\delta])\).
In particular the cap clutch \(c=e_1\) gives all four
differentials with coefficient one.

\item An extending affine origin correction lies
in \(\ker\psi\), so the same full calculation leaves those four
coefficients equal to one. The base has dimension two; no
higher differential occurs. The only surviving integral groups
are \(H^0=H^6=\mathbf Z\), with no torsion or extension ambiguity.
Together with simple connectivity, Hurewicz and Whitehead
give a homotopy six-sphere. The table of
\(\Theta_n/bP_{n+1}\) and Theorem~5.1 in
\cite[p.~512]{KervaireMilnor1963} give
\(\Theta_6/bP_7=0\) and \(bP_7=0\).
Thus \(\Theta_6=0\), and the oriented smooth manifold is
diffeomorphic to the standard six-sphere.

\par\medskip\noindent\textbf{The positive closing map.}\enspace
\phantomsection\label{iv:k10:part:closing}
Write \(t_c\) for the selected nodal zero. It is nonzero,
since the constant term of its discriminant polynomial is \(57\).
Put
\[
 h(t)=\frac{t-t_c}{t},\qquad q=h(t),\qquad
 t=\frac{t_c}{1-q}.
\]
The latter is the inverse near \(t_c\), and \(h'(t_c)=1/t_c\ne0\).
The period satisfies
\(\gamma(z,v+1)=\gamma(z,v)+\delta\).
Thus the ordinary cap gluing changes by
\(\log(t)\delta/(2\pi i)\) under the positive parameter deck.
The complete closing translations from \(v\) to \(v+1\) are
\[
 D_{\rm ord}=-\frac{\log h(t)}{2\pi i}\delta,\qquad
 D_{\rm cap}=-\frac{\log(t-t_c)}{2\pi i}\delta .
\]
Their inverses add the respective logarithms. The second
logarithm is holomorphic on the ordinary cap at \(t=0\).
For the directed map \eqref{iv:k10:eq:ordinary-cap}, the full
compatibility is
\begin{equation}
 D_{\rm ord}\circ\Psi_v=\Psi_{v+1}\circ D_{\rm cap},\qquad
 D_{\rm ord}=D_{\rm cap}+\frac{\log t}{2\pi i}\delta .
 \label{iv:k10:eq:closing-square}
\end{equation}
Changing a logarithm branch changes the translation by an
integral period and gives the same quotient map.

At the cusp, set \(s=\log q/(2\pi i)\). The complete periods are
\[
 \gamma(s,v)=\binom{\Gamma(q)}{C(q)+s+v},\qquad
 \delta=\binom01,
\]
with \(\Gamma,C\) holomorphic at zero.
Write \(A(q,\lambda)=e^{2\pi iC(q)}q\lambda\).
In Abel and physical line coordinates the suspension and its
inverse are
\[
 B(a,V)=(a+\Gamma,A V),\qquad
 B^{-1}(a,V)=(a-\Gamma,A^{-1}V).
\]
The closing map is \((a,V)\mapsto(a,q^{-1}V)\).
Its full extension is expressed as
\begin{equation}
\begin{aligned}
 D_{\rm ord}&=E\circ B^{-1},&
 E(a,V)&=(a+\Gamma,\lambda e^{2\pi iC}V),\\
 D_{\rm ord}^{-1}&=B\circ E^{-1},&
 E^{-1}(a,V)&=(a-\Gamma,\lambda^{-1}e^{-2\pi iC}V).
\end{aligned}
\label{iv:k10:eq:cusp-deck}
\end{equation}
The period \(B^{-1}\) is an identification in the toric quotient;
the map \(E\) and its inverse are bounded source translations
and nonvanishing line-unit maps at \(q=0\), for \(\lambda\ne0\).
At every other original fibre \(h\) is a unit, including
\(h(\infty)=1\). The maps therefore descend the complete
holomorphic family over the punctured scalar disc.

\item Here
\(\Gamma(q)=\log_{\rm Tate}(-G)\) is the marked Abel displacement
of the source translation. The positive gamma path is the full
translation
\[
 (a,V)\longmapsto
   (a+\theta\Gamma,e^{2\pi i\theta(C+s+v)}V),
       \qquad 0\leq\theta\leq1,
\]
with inverse obtained by negating \(\theta\).
For small \(q,\lambda\), \(\log|A(q,\lambda)|<0\), and along
this path
\(d\log|V|=\log|A|\,d\theta\).
With \(\delta\) the positive physical phase, the circle-first
complex orientation is
\[
 \operatorname{or}(Y)
   =-\operatorname{or}(S)\,d\log|V|
   =\operatorname{or}(S)\,d\theta .
\]
The last equality is the equality of oriented volume classes:
the positive factor is \(-\log|A|\). The source translation
component does not change the wedge with \(\operatorname{or}(S)\).
Thus the positive Hopf gamma coordinate is the inward
suspension period with its full source component.

\item \textbf{The collar origins and angular clutch.}
\phantomsection\label{iv:k10:part:origins}
On the auxiliary source-coordinate cover \(q=Q_0^2\), use
\[
 o=\binom{-\Gamma s}{-Cs-s^2/2-sv},\qquad
 \sigma=\binom{\Gamma v}{Cv+(v^2-v)/2}.
\]
The coordinate maps subtract these full vectors; their inverses
add them. The scalar parameter remains
\(\lambda=e^{2\pi i v}\).

\item Direct substitution gives
\[
\begin{aligned}
 o(s,v+1)-o(s,v)&=-s\delta,\\
 \sigma(s,v+1)-\sigma(s,v)&=-s\delta+\gamma(s,v),\\
 o(s+2,v)-o(s,v)&=-2\gamma(s,v)-2\delta,\\
 \sigma(s+2,v)-\sigma(s,v)&=0.
\end{aligned}
\]
The two-step changes are integral periods, so these origins
descend on the declared \(Q_0\)-cover. The one-step value is
\[
 o(s+1,v)-o(s,v)=-\gamma(s,v)-\tfrac12\delta.
\]
The cusp origin has bounded source and nonzero line characters
at \(q=0\), for fixed \(v\).

Subtracting \(o\) gives the full coordinates
\[
 b=a+\Gamma s,\qquad
 \upsilon=V e^{2\pi i(Cs+s^2/2+sv)}.
\]
Their inverse is \(a=b-\Gamma s\) and
\(V=\upsilon e^{-2\pi i(Cs+s^2/2+sv)}\).
These coordinates cancel the parameter deck. For \(q\ne0\),
write \(\varrho(q)=q e^{2\pi iC(q)}\).
The complete parameter-collar charts are
\[
 \alpha_i=b-i\Gamma,\qquad
 X_i=\frac{\upsilon}{(\varrho\lambda)^i},\qquad
 Y_i=\frac{\lambda(\varrho\lambda)^i}{\upsilon},
       \qquad X_iY_i=\lambda .
\]
Their inverse on the dense torus is
\(b=\alpha_i+i\Gamma,\ 
\upsilon=(\varrho\lambda)^iX_i\).
The suspension sends chart \(i\) to \(i+1\), fixing these
coordinates. The other source periods retain their full unit
actions. The equations extend the collar across \(\lambda=0\)
for fixed \(q\ne0\).
These are the two collar extensions used in the comparison:
the cusp collar at fixed nonzero scalar, and the parameter
collar at fixed nonzero \(q\).

\item The cusp-to-ordinary coordinate change is
translation by
\begin{equation}
 \Phi=\sigma-o
   =\binom{\Gamma(s+v)}
      {C(s+v)+(s+v)^2/2-v/2}.
 \label{iv:k10:eq:origin-difference}
\end{equation}
The coordinate map is \(\zeta\mapsto\zeta+\Phi\), with
inverse \(\zeta'\mapsto\zeta'-\Phi\).
Its complete angular increment is
\begin{equation}
 \Phi(s,v+\theta)-\Phi(s,v)
   =\theta\gamma(s,v)+\frac{\theta(\theta-1)}2\delta .
 \label{iv:k10:eq:angular-phase}
\end{equation}
The inverse coordinate change subtracts this same vector at
the same \((s,v,\theta)\).

\item The additional line multiplier in
\eqref{iv:k10:eq:angular-phase} is
\[
 g_\theta=e^{\pi i\theta(\theta-1)},\qquad
 g_\theta^{-1}=e^{-\pi i\theta(\theta-1)}.
\]
For real \(\theta\), it is a physical-circle rotation, with
\(g_0=g_1=1\), and therefore acts trivially on the orbit.
Its full phase relation is
\[
 g_{\theta+1}=e^{2\pi i\theta}g_\theta .
\]
The smooth parameter gluing uses the complete source and line
increment
\(\Xi_v(\theta)=\Phi(s,v+\theta)-\Phi(s,v)\).
Since \(\gamma(s,v+\theta)=\gamma(s,v)+\theta\delta\),
direct substitution gives
\begin{equation}
\begin{aligned}
 \Xi_v(\theta+\eta)
    &=\Xi_v(\theta)+\Xi_{v+\theta}(\eta),\\
 \Xi_{v+\theta}(-\theta)&=-\Xi_v(\theta),\\
 \Xi_v(\theta+1)-\Xi_v(\theta)&=\gamma(s,v+\theta).
\end{aligned}
\label{iv:k10:eq:angular-cocycle}
\end{equation}
Thus the full coordinate translations compose, have the
displayed inverse, and differ across the parameter seam by
the actual suspension period at the moving scalar
\(e^{2\pi i(v+\theta)}\). In physical line coordinates this
last period and its inverse are
\[
 (a,V)\longmapsto
 (a+\Gamma,q e^{2\pi i(C+v+\theta)}V),\qquad
 (a',V')\longmapsto
 (a'-\Gamma,q^{-1}e^{-2\pi i(C+v+\theta)}V').
\]
The origin deck differences above include the ordinary
closing translation in both charts. Consequently these
identities give equality of the quotient maps and all their
derivatives under that full closing map.
The double source deck changes the full angular increment by
\(2\theta\delta\); its line transition and inverse are
\[
 e^{4\pi i\theta},\qquad e^{-4\pi i\theta}.
\]
At \(\theta=1\) this is the integral winding \(2\delta\).
The entire transition remains part of the line comparison
for \(0\leq\theta\leq1\). At that endpoint the angular increment
is exactly \(\gamma(s,v)\). Hence the positive scalar loop
makes one positive inward gamma turn.

\item The ordinary and cusp coordinates are
\(\zeta-o\) and \(\zeta-\sigma\). Their transition is \(\Phi\),
and the inverse is \(-\Phi\). Applying its angular increment to
the cusp orbit and the identity to the exterior gives the
same orbit coordinates on the overlap: the remaining term
is the physical-circle rotation \(g_\theta\).
Thus the moving fixed sphere in the constant orbit follows
the positive gamma motion just calculated.

\par\medskip\noindent\textbf{The page and return index.}\enspace
\phantomsection\label{iv:k10:part:page-index}
Off the selected rank-two cusp, equality of a line-circle
rotation with an iterate of the contracting lift forces the
iterate to be zero by the norm inequality; it then forces
the circle element to be the identity. This includes the
whole \(I_8\) neighbourhood and the ordinary cap.
At each selected node the marking of
\eqref{iv:k10:eq:rank-two-marking} satisfies
\(C_j^te_4=e_4\), so it preserves the physical cocharacter.

Here are the fixed-curve charts with their complete units.
Use the periods \(F=(q a_1Z,a_2V,q)\) and
\(L=(a_3Z,q\lambda a_4V,q)\) from the local filling.
On the triangle with vertices \(0,e_1,e_1+e_2\), set
\[
 x_0=q/Z,\qquad x_1=Z/V,\qquad x_2=V,\qquad
 q=x_0x_1x_2 .
\]
The second adjacent triangle, identified by \(F^{-1}\),
has the full transition
\begin{equation}
\begin{aligned}
 y_0&=a_2x_0x_1,&
 y_1&=(a_1/a_2)x_0x_2,&
 y_2&=(a_1x_0)^{-1},\\
 x_0&=(a_1y_2)^{-1},&
 x_1&=(a_1/a_2)y_0y_2,&
 x_2&=a_2y_1y_2 .
\end{aligned}
\label{iv:k10:eq:fixed-charts}
\end{equation}
Every coefficient is evaluated at the preserved base
\(q=x_0x_1x_2=y_0y_1y_2\).
The weights are \((0,-1,+1)\) and \((-1,+1,0)\).
The fixed axes have transition
\(y_2=1/(a_1(0)x_0)\), giving a rational curve.
The vertical unit edges form one orbit under the two period
translations, so this is the single fixed curve.
In the normal bundle, use the frame identification
\[
 (\widehat y_0,\widehat y_1,\widehat y_2)
 =\bigl(y_0/a_2(0),\,a_2(0)y_1/a_1(0),\,a_1(0)y_2\bigr).
\]
Its inverse multiplies the first coordinate by \(a_2(0)\),
the second by \(a_1(0)/a_2(0)\), and the third by
\(1/a_1(0)\). The transition is
\[
 \widehat y_0=x_0x_1,\qquad
 \widehat y_1=x_0x_2,\qquad
 \widehat y_2=x_0^{-1}.
\]
This is the explicit
\(\mathcal O(-1)\oplus\mathcal O(-1)\) transition.
The displayed weights also show that every point off that
curve has trivial circle stabilizer.
The integral orbit argument in \cref{night:P3F.7} now applies
to the sphere proved above, with these exact fixed-normal
charts. It identifies the orbit pair with \((S^5,S^2)\).
The dual meridian line has positive meridian one through the
Hermitian map already specified at the start of this proof.

\item The gamma circle has the ordinary clutch of
degree one. In the standard Hopf charts the unit sections
\[
 s_0(t)=\frac{(1,t)}{\sqrt{1+|t|^2}},\qquad
 s_\infty(t)=\frac{(1/t,1)}{\sqrt{1+|1/t|^2}}
\]
satisfy \(s_\infty=e^{-i\arg t}s_0\). Thus their fibre
coordinates obey \(\theta_\infty=\theta_0+\arg t\), with
inverse subtraction, exactly as in the cap clutch.
This gives the marked Hopf \(S^3\).

Choose a small regular \(\varepsilon_b>0\) at the cusp and
\(t_*=t_c/(1-\varepsilon_b)\). The unitary matrix
\[
 U=\frac1{\sqrt{1+|t_*|^2}}
       \begin{pmatrix}1&-\overline{t_*}\\t_*&1\end{pmatrix}
\]
has inverse \(U^*\) and commutes with the Hopf circle.
A smooth disc page for the binding over \(t_*\) has
the polar parametrization
\[
 (r,\phi)\longmapsto U(\sin r\,e^{i\phi},\cos r),
 \qquad 0\leq r\leq\pi/2,\quad
 \phi\in\mathbb R/(2\pi\mathbb Z).
\]
At the centre use the Cartesian coordinate \(r e^{i\phi}\):
the factors \(\sin r/r\) and \(\cos r\) are smooth even
functions of \(r\). Near the boundary, \((\cos r,\phi)\)
is a smooth inward collar. Its inverse, after applying
\(U^*\), reads the real second coordinate and the phase of
the first. The radial and angular derivatives before \(U\)
are \((\cos r\,e^{i\phi},-\sin r)\) and
\((i\sin r\,e^{i\phi},0)\); they are independent up to
the boundary for \(r>0\).
On the interior set \(z=\sin r\,e^{i\phi}\) and
\(w=z/\sqrt{1-|z|^2}\). The inverse radial change is
\(r=\arcsin|z|\), with \(e^{i\phi}=z/|z|\) away
from the centre. The base map and its inverse are
\begin{equation}
 t=\frac{t_*w+1}{w-\overline{t_*}},\qquad
 w=\frac{1+t\overline{t_*}}{t-t_*},\qquad
 z=\frac{w}{\sqrt{1+|w|^2}} .
 \label{iv:k10:eq:Hopf-page}
\end{equation}
The two rational formulas have their homogeneous values at
their poles, so they include the source point \(t=\infty\).
The radial map has positive real Jacobian
\((1-|z|^2)^{-2}\), and the displayed Möbius map is holomorphic.
The disc therefore projects with degree one, including its
complex orientation.

Let \(W\) be its elliptic inverse-image page in the orbit.
On a truncated disc the base map is a diffeomorphism to the
base with a regular disc about \(t_*\) removed.
The fibre-product comparison sends \((z,P)\) to \(P\);
its inverse uses the three formulas in \eqref{iv:k10:eq:Hopf-page}
at the source base value \(t=t(P)\), with its value
in \(\mathbf P^1\).
The affine origins are matched by the free-meridian cochain
construction in the proof of \cref{night:P3F.10}: the base
has boundary, so its nodal meridians are independent free
generators, and each required cusp coinvariant can be assigned
to its own generator. The resulting cochain and its negative
give inverse affine translations.
These translations extend through the fixed source fillings,
including \(I_8\): an integral suspension shift \(g^m\)
is \(H^{-3m}K^{-m}\) in \eqref{iv:k10:eq:I8-periods},
with inverse \(H^{3m}K^m\), so it acts by the full chart
shift and unit maps already displayed there.
Thus \(W\) has boundary \(T^3\), and its regular product cap
is the displayed rational elliptic source \(S\).

\item The physical circle line on \(W\) has the
fibrewise Picard point of \(M=\mathcal O(8G-O)\).
Choose its fibrewise comparison with \(M\) by fixing its
value at the source origin; overlap ratios are constant on
the compact fibres. At \(I_8\), both lines have multidegree
zero. The difference divisor has coefficient vector in the
kernel of the cycle intersection matrix, hence all eight
coefficients are equal. It is a whole-fibre pullback.
The same conclusion holds at each irreducible nodal fibre.
Choose a nonzero section \(\ell\) of the base line determined
by these constant overlap ratios. The full comparison is
\[
 L_\delta|_W\longrightarrow M|_W,\qquad
       v\otimes\ell\longmapsto v,
\]
where the displayed tensor is the fibrewise identification
of the physical line. Its inverse sends \(v\) to \(v\otimes\ell\).
Its complete boundary coefficient is carried by these maps.

The boundary line on \(T^3\) has zero Chern class.
As in the relative cup-product calculation in
\cref{night:P3F.10}, two relative lifts differ by \(\delta a\),
and \(x\smile\delta a=(\delta a)^2=0\).
Thus their squares agree for every boundary gauge.
The regular cap may be taken with the displayed \(M\).
The affine derivative comparison has identity translation
blocks and complex line-unit factors. Contract its triangular
off-diagonal blocks to zero. For the remaining full diagonal
unitary map \(g\),
\(\operatorname{tr}(g^{-1}dg)^3=\sum(i\,d\theta_j)^3=0\).
Thus the relative Pontryagin pairing is unchanged by this
comparison with the regular product cap.
Since \(S\) is rational with \(b_2=10\),
its signature is \(1-9=-8\). We obtain
\[
 s_\delta=M^2=-1-1-2(3)=-8,\qquad
 p_{\rm rel}=3\sigma(S)=-24 .
\]

\item \textbf{The degree-one real trace.}
\phantomsection\label{iv:k10:part:return-trace}
The local source comparison has an explicit node chart.
Choose \(e(t)^2=f(t)\) with \(e(t_c)^3=g(t_c)\), and put
\[
 \chi_t(r)=r\sqrt{3e(t)+r},\qquad
 N(t)=\frac{2(g(t)-e(t)^3)}{h(t)}.
\]
The square root has a fixed nonzero branch at the node.
The simple discriminant zero and \(f(t_c)\ne0\) make \(N\)
a holomorphic unit. The maps are
\begin{equation}
\begin{aligned}
 \xi&=\frac{y+\chi_t(x-e)}{N},&
 \eta&=y-\chi_t(x-e),&
 \xi\eta&=q,\\
 y&=(N\xi+\eta)/2,&
 x&=e+\chi_t^{-1}((N\xi-\eta)/2),&
 t&=t_c/(1-q).
\end{aligned}
\label{iv:k10:eq:node-trace}
\end{equation}
Here \(\chi_t'(0)=\sqrt{3e(t)}\ne0\).
The source translation has full Tate multiplier
\(e^{2\pi i\Gamma(q)}\); the path
\(Z\mapsto e^{2\pi i\tau\Gamma(q)}Z\), \(0\leq\tau\leq1\),
has inverse with \(-\tau\) and extends through the node.
Using this path in the relative product construction of
\cref{night:P3F.9} gives the product with the marked
\(S^1_\gamma\). Its increasing orbit coordinate and backward
flow preserve the outer stable frame and every unit factor.

For the Hopf page near \(q=\varepsilon_b\), its full binding function is
\[
 \frac{u(q)(q-\varepsilon_b)e^{2\pi i\eta_0}}
 {\sqrt{(1+|t(q)|^2)(1+|t_*|^2)}},\qquad
 u(q)=\frac{t_c}{(1-q)(1-\varepsilon_b)} .
\]
Choose the unit argument and use
\(\gamma=\eta_0+\arg u(q)/(2\pi)\), with inverse subtraction.
The full remaining coefficient is \(|u(q)|\) divided by
that positive norm factor. The page equation is therefore
\[
 \arg(q-\varepsilon_b)+2\pi\gamma=\varphi .
\]
This is the degree-one substitution in the real compression
of \cref{night:P3K.6}. Choose its short gamma arc \(J\) of
length less than \(1/2\), with midpoint \(j_0\), and put
\(\varphi=2\pi j_0+\pi/2\). Then
\(\beta(\gamma)=\varphi-2\pi\gamma\) lies in \((0,\pi)\)
on \(J\).
The complete node handle is
\[
 (z,\vartheta)\longmapsto
  (\xi=z\cos\vartheta,\ \eta=\bar z\sin\vartheta,\
       \gamma=g(z,\vartheta)),\qquad
       0\leq\vartheta\leq\pi/2,
\]
with \(g\) interpolating in \(J\) between the two separated
normalization discs. It has
\(q=|z|^2\cos\vartheta\sin\vartheta\geq0\).
Away from its core, \(|z|=(|\xi|^2+|\eta|^2)^{1/2}\),
\(\vartheta=\operatorname{atan2}(|\eta|,|\xi|)\), and the
phase of \(z\) is recovered from \(\xi\), or from
\(\bar\eta\) at the other end. At the core the strictly
monotone function \(g(0,\vartheta)\) recovers \(\vartheta\).
The inverse source coordinates are \eqref{iv:k10:eq:node-trace}.
The page and its normal displacement
\(q-\varepsilon_b=e^{i\beta(\gamma)}(r-id)\), \(r\geq0,d>0\),
avoid the negative real compression ray.

The boundary graph map is
\[
 (P,\gamma)\longmapsto
       r_0e^{2\pi i(\gamma-g_{\varepsilon_b}(P))}.
\]
On the outer annulus its attachment is
\[
 ((y,r),\theta)\longmapsto
       (R_\theta y,r e^{2\pi i\theta}),
\]
with inverse
\((y',r e^{2\pi i\theta})\mapsto(R_{-\theta}y',r,\theta)\).
The graph cutoff, framed seam rounding and complement homotopy
of \cref{night:P3K.6} use these same maps with degree one.
They give the oriented trace and its meridian-one line as
identified in \cref{iv:correction:P3K.6,night:P3K.68}.
The angular identity \eqref{iv:k10:eq:angular-phase} identifies
this trace with the positive scalar return.

Use the two boundary orientation signs and full sphere-bundle
pushforward calculation in the proof of \cref{night:P3K.7}.
For its closed page \(T\), normal bundle \(\nu\), sphere bundle
\(\pi:E=S(\nu)\to T\) and meridian-one class \(x\), the maps give
\[
 e_{\rm vert}=2x-\pi^*\kappa,\quad
 \kappa^2[T]=4s_\delta=-32,\quad p_1(T)[T]=-24 .
\]
The complete pushforwards are
\[
 \pi_*x^2=\kappa,\qquad
 \pi_*x^3=\frac{p_1(\nu)+3\kappa^2}{4},\qquad
 \pi_*(p_1(TE)x)=p_1(T)+p_1(\nu).
\]
The normal Pontryagin term cancels in their stated difference.
With the physical/dual-line and inverse-clutch maps fixed
at the start of this proof,
\begin{equation}
 A_U=\frac{12s_\delta-p_{\rm rel}}{24}
       =\frac{-96+24}{24}=-3,\qquad A_M=-A_U=3 .
 \label{iv:k10:eq:physical-index}
\end{equation}

\item The typed Hopf transfer
\eqref{iv:f22:eq:hopf-invariant}, with the paired cap maps of
\cref{night:P3K.68}, gives the oriented class \(3\).
For each positive integer \(n\), pull back the proper
holomorphic family by \(\lambda=z^n\) on the punctured disc.
The positive loop has degree \(n\), so its return is the
\(n\)-fold iterate and its class is \(3n\bmod28\).
Since \(3\cdot19\equiv1\bmod28\), these classes exhaust
\(\mathbf Z/28\); the inverse residue map is multiplication
by \(19\).
The forward-seam diffeomorphism
\eqref{iv:f24:eq:forward-torus} and its full spin calculation
give Eells--Kuiper invariant \(3n/28\bmod\mathbf Z\) for
both spin structures. Every nonzero residue therefore has
the asserted nonproduct mapping torus.

\end{enumerate}
\end{proof}

\begin{theorem}[Charged cap for the real flop bordism]\hypertarget{tag-02TW}{}\label{night:P3K.17}
\StatementRecord{night:P3K.17}{false}{02TW}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.32}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.7}}
The OS49 source, section and line are
\[
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad
 G=(t^2,t^2),\qquad M=\mathcal O(G-O).
\]
Use the suspension over \(-3G\) with its target-point
linearization divisor equal to the identity component of the
\(I_2\) fibre. The cap order is \(m=3k\), \(k\in\mathbb Z_{>0}\), its
invariant vector is \(n(e_\gamma-e_u)+d\delta\),
\(n\in\{1,-1\}\), \(d\in\mathbb Z\), and the
type-II quotient retains its source and line maps.
The real master space below gives the two moment-face
resolutions of its local square. The inner circle orbit has
line \(\mathcal O(1)_A\boxtimes\mathcal O(-1)_B\),
and the two charged joint-cap maps give a common closed
inner comparison with characteristic pair
\((\langle x^3\rangle,\langle p_1x\rangle)=(0,0)\).
The additional fixed-locus normal-sphere boundary has the
same vanishing pair. The marked outer attachment uses
the source, line and cap maps of \cref{night:P3K.65}.
\end{theorem}

\Needspace{7\baselineskip}
\begin{proof}
\begin{enumerate}[label=(\arabic*)]

\item \textbf{The real master space and its resolution maps.}\phantomsection\label{iv:k17:part:master}\enspace

Order the Cox coordinates as \((z_0,z_4,z_1,z_2)\), corresponding
to rays \(u_0,u_4,u_1,u_2\).  Let an auxiliary circle act with
weights \((1,1,-1,-1)\), and let the physical delta circle have
weights \((-1,0,0,+1)\).  These actions commute.  Write
\(a=(z_0,z_4)\), \(c=(z_1,z_2)\), and
\[
       \mu=\|a\|^2-\|c\|^2.
\]
The auxiliary circle is free on \(\mathbb C^4\setminus\{0\}\).
Consequently its quotient is a smooth oriented real seven-manifold.
The residual delta action is semifree.  Indeed every nonzero
two-by-two minor of the matrix with rows
\((1,1,-1,-1)\) and \((-1,0,0,1)\) is \(\pm1\).
On a coordinate support of rank two this proves that the
two-torus has trivial stabilizer.  A rank-one support lies in
one of the two pairs \((z_4,z_1)\), \((z_0,z_2)\),
and the residual circle fixes it pointwise.  Subtracting the
auxiliary lift on these two supports gives normal weights
\((-1,+1)\) in each case.  Thus the circle orbit has the
ordinary rank-three Hopf normal model along its fixed locus,
with no additional finite-quotient strata.
Its positive moment levels are the negative-diagonal small resolution,
and its negative moment levels are the positive-diagonal small
resolution.  The quotient maps are as follows.
On the positive level use the complex quotient
\[
   \{a\ne0\}\big/\bigl((a,c)\sim(ta,t^{-1}c)\bigr)
       \longrightarrow
   \{([a],ac^t):\operatorname{im}(ac^t)\subset\mathbb Ca\}.
\]
Its target is the total space of \(\mathcal O(-1)^{\oplus2}\)
on \(\mathbb P^1_a\). The inverse chooses a nonzero
representative \(a\) of the given line and writes each column
of the given matrix uniquely as \(c_j a\). Replacing
\(a\) by \(ta\) replaces \(c\) by \(t^{-1}c\),
so this is a well-defined inverse into the complex quotient.  Every complex orbit meets a prescribed
positive moment level in exactly one auxiliary-circle orbit:
the required positive real factor \(\eta\) solves
\[
 \eta^2\|a\|^2-\eta^{-2}\|c\|^2=\tau,
 \qquad
 \eta^2=\frac{\tau+\sqrt{\tau^2+4\|a\|^2\|c\|^2}}
                 {2\|a\|^2}.
\]
This is smooth for \(a\ne0\) and \(\tau>0\), including
\(c=0\).  The inverse of the moment-level identification first takes
\(([a],ac^t)\) and then applies the displayed unique positive
factor to any recovered representative. Its reciprocal
recovers the original complex representative. The negative-level
map interchanges \(a,c\) and replaces the prescribed level
by its positive opposite; the same inverse construction applies.
Both maps commute with delta.
The positive stability condition excludes \(z_0=z_4=0\),
so its two fan triangles have common edge \(u_1u_2\);
the negative condition has common edge \(u_0u_4\).
Thus these are the specified two fans with their original
coordinate identifications on the common rank-one matrix locus.

Restrict to \(|\mu|\le\epsilon\) and a large fixed radius,
and remove a ball of radius \(\rho\) with \(\rho^2<\epsilon\).
The two moment faces are the truncated small resolutions, the
outer face is their common exterior times an interval, and the
new inner face is
\[
             S^7/S^1_{\rm aux}=\mathbb {CP}^3.
\]
These maps define a real bordism relative to the common exterior.
Conjugating the two auxiliary-negative coordinates makes the
auxiliary action scalar-positive; two complex conjugations
preserve the real orientation, and applying the same two
conjugations gives the inverse. In the resulting homogeneous
coordinates, put
\[
       A=(z_0,\overline z_2),\qquad
       B=(z_4,\overline z_1).
\]
Delta acts by \((A,B)\mapsto(e^{-it}A,B)\).

\Needspace{4\baselineskip}
\item \textbf{The circle orbit, its line, and the explicit joint cap.}\phantomsection\label{iv:k17:part:joint-cap}\enspace

The orbit map on this inner face is
\[
 [A,B]\longmapsto
 \left([A],[B],\frac{\|A\|^2}{\|A\|^2+\|B\|^2}\right),
\]
with the irrelevant factor collapsed at either endpoint.
This gives the join \(\mathbb {CP}^1*\mathbb {CP}^1\).
An inverse chooses unit representatives of \([A],[B]\) and
forms \([\sqrt{t}A,\sqrt{1-t}B]\); the choices differ by
the projective and physical circles. At \(t=0,1\) the
unused factor is collapsed.
For the smooth orbit map, write \(p,q\) for the unit Hopf
images of \(A,B\). The map to
\(S^5\subset\mathbb R^3\oplus\mathbb R^3\) is
\[
 (p,q,t)\longmapsto
 \frac{(tp,(1-t)q)}{\sqrt{t^2+(1-t)^2}}.
\]
Near the end with \(B\ne0\), its orbit coordinates are
\(X=\|A\|^2p/\|B\|^2\) and \(q\); the formula is
\((X,q)/\sqrt{1+\|X\|^2}\).
For a target \((x,y)\) with \(y\ne0\), the inverse
coordinates are \(X=x/\|y\|\), \(q=y/\|y\|\).
At the other end interchange the two factors. These formulas
and their inverses are smooth in the rank-three Hopf quotient
charts, and identify the two fixed spheres with the join ends.  On the free orbit
\(S^2_A\times S^2_B\times(0,1)\), the circle line is exactly
\begin{equation}\label{iv:k17:eq:line}
           L=\mathcal O(1)_A\boxtimes\mathcal O(-1)_B,
           \qquad x=h_A-h_B.                         
\end{equation}
Indeed a nonzero pair determines the relative tensor of its
two tautological lines; delta acts with negative weight on
that tensor.  Taking the associated line with the physical
positive delta character gives the displayed inverse tensor.
The relative tensor and its inverse therefore specify the
physical character and the displayed sign on both normal models.

The two base charges are \(+1,-1\). For the individual
cap \(D^3_A\times S^2_B\), the restriction homomorphism
in degree two sends \(j h_B\) to \(j h_B\), whereas
\(x=h_A-h_B\) has \(h_A\)-coefficient one. For
\(S^2_A\times D^3_B\), the corresponding homomorphism
sends \(j h_A\) to \(j h_A\), and \(x\) has
\(h_B\)-coefficient minus one. These two restriction maps
prove the extension obstruction for each individual cap.
The joint cap below retains both charges.

Take \(C=S^2_P\times I\), with meridian sphere \(S^2_Q\),
and the line \(\mathcal O(1)_P\boxtimes\mathcal O(1)_Q\)
on \(C\times S^2_Q\).  At its first end use
\[
              (A,B)=(P,\iota Q),
\]
and at its second end use
\begin{equation}\label{iv:k17:eq:cap-ends}
              (A,B)=(Q,\iota P),                    
\end{equation}
where \(\iota\) is the antipodal map of \(\mathbb {CP}^1\).
Both maps pull \eqref{iv:k17:eq:line} to \(p+q\).  Their base inverses are respectively
\((A,B)\mapsto(A,\iota B)\) and
\((A,B)\mapsto(\iota B,A)\).
Here are the complete line maps. Put
\(J(a,b)=(\overline b,-\overline a)\), so
\(J^2=-I\) and \(\iota\ell=J\ell\).
For every line \(\ell\subset\mathbb C^2\), the
complex-linear determinant map and inverse are
\[
 D_\ell:J\ell\longrightarrow\ell^*,\qquad
 D_\ell(z)(w)=\det(z,w),\qquad
 D_\ell^{-1}(\varphi)=
       \frac{\varphi(v)}{\|v\|^2}Jv
       \quad(0\ne v\in\ell).
\]
Indeed \(\det(Jv,v)=\|v\|^2\), and replacing
\(v\) by \(cv\) cancels the factors \(c,\overline c\)
against \(|c|^2\). Thus the inverse is independent of
the representative. At the first end apply
\({\rm id}_{P^*}\otimes D_Q\) to
\(P^*\otimes JQ\); at the second apply
\({\rm id}_{Q^*}\otimes D_P\), followed by the interchange
\(Q^*\otimes P^*\to P^*\otimes Q^*\).
The inverse maps use \(D_Q^{-1},D_P^{-1}\) and the reverse
interchange. With the standard Hermitian metrics these maps
are isometries, so their restrictions to unit circles preserve
the physical principal-circle character.

The resulting closed five-dimensional orbit correction is the
mapping torus
\[
 Q_{\rm corr}=T_g(S^2\times S^2),\qquad
           g(A,B)=(\iota B,\iota A).
\]
Writing the two end maps as \(F_0,F_1\), the base
clutch is \(g=F_1F_0^{-1}\), and \(g^{-1}=g\).
The factor interchange preserves the orientation of the
product of two surfaces, and the two antipodal maps each
have degree minus one. Also
\(g^*(h_A-h_B)=-h_B+h_A\).
The line clutch is the composition of the displayed end
isomorphisms; its inverse reverses that composition and uses
the displayed determinant inverses. This specifies its full
scalar and physical character.

\item \textbf{The parameter gauge on the master space.}\phantomsection\label{iv:k17:part:parameter-gauge}\enspace

For the closed OS49 parameter \(\lambda=r^m\), with
\(m=3k\) and signed primitive twist \(n=\pm1\), the
extra twist \(d\delta/m\) contributes only a parameter-independent
scalar to the finite-cap line map.  Its source coordinate is unchanged;
the same scalar extends in the Cox lift and across the joint cap.
It therefore introduces no parameter-crossing line class.  The
period-origin calculation in \SeriesRef{night:P3F.32} gives the primitive
\(K\)-turn and the angular line winding \(2mn\).
The \(K\)-period on the ordinary Tate coordinates is
\[
      Z\longmapsto a(q)Z,\qquad
      V\longmapsto q^n r^{2mn}b(q)V,
\]
after incorporating the signed traversal (so the bounded units
include the corresponding signed powers), where those units
have parameter-independent logarithms.  Reindexing
the common fan by its integral vertical period removes the
displayed \(q^n\) by the signed integral vertical translation
\(n\).  On the resulting common Cox charts the
bounded map has the explicit lift
\begin{equation}\label{iv:k17:eq:cox}
 \begin{aligned}
 z_0&\longmapsto\bigl(a(q)b(q)r^{2mn}\bigr)^{-1}z_0,
       &z_1&\longmapsto a(q)z_1,\\
 z_2&\longmapsto b(q)r^{2mn}z_2,
       &z_4&\longmapsto z_4.
 \end{aligned}                                      
\end{equation}
The product of its four multipliers is one, so it fixes the
base monomial \(q=z_0z_1z_2z_4\).  Its torus vector is
\(\log a\,(u_1-u_0)+\log(br^{2mn})\,(u_2-u_0)\),
which is exactly the marked \((Z,V)\) action.  Thus its
parameter-dependent factor is one global physical delta
action on both ends of the exceptional geometry. The inverse
of this Cox map multiplies \(z_0,z_1,z_2,z_4\) by
\(ab r^{2mn},a^{-1},b^{-1}r^{-2mn},1\), respectively.
The value of \(q\) is recovered unchanged, so every bounded
unit in this inverse is evaluated at its original argument.

For the exact quotient, label the unit-square flop cells by
\(v\in\mathbb Z^2\).  Their period lattice is
\(\Gamma=\langle(2,1),(-3,-1)\rangle=\mathbb Z^2\),
and \(3(2,1)+2(-3,-1)=(0,1)=K_{\rm trop}\).
The column matrix and its integral inverse are
\[
 \begin{pmatrix}2&-3\\1&-1\end{pmatrix},\qquad
 \begin{pmatrix}-1&3\\-1&2\end{pmatrix}.
\]
Thus the cell \((i,j)\) has the unique period coordinates
\((-i+3j,-i+2j)\); the primitive vertical vector has
coordinates \((3,2)\). This proves freeness and transitivity
of the cell action. Their diagonal
curves are disjoint, since each has the two maximal cones
belonging to its own square.  Choose disjoint equivariant
tubular neighbourhoods and insert one master chart in each.
The quotient of their disjoint union by \(\Gamma\) is
exactly one representative chart with trivial stabilizer.
Explicitly, the quotient map sends a point in the cell
\((i,j)\) back by the inverse of its unique period to the
representative chart. Its inverse includes that chart in
the disjoint union and then passes to the quotient. The
stabilizer is the zero subgroup of \(\Gamma\).
The signed parameter return shifts its cell label by
\(n(0,1)=n(3h+2g)\).  Returning to the chosen representative
by that unique period gives \eqref{iv:k17:eq:cox}.  Reversing the
representative convention inverts the one common gauge at
both ends and leaves the comparison unchanged.

Fixing \(|r|\), its angular part is
\(e^{2mn i\theta}\) in that physical circle.  The remaining
unit multipliers are independent of \(\theta\); their
chosen logarithms give equivariant isotopies on the Cox
charts.  The positive real rescalings in part~(1) transport
these isotopies to the moment levels and to the inner face.
Explicitly, follow a Cox map by its unique positive auxiliary
rescaling back to the original value of \(\mu\).  Its
derivative with respect to \(\log\eta\) is
\(2\eta^2\|a\|^2+2\eta^{-2}\|c\|^2>0\), with
\(\eta>0\) the auxiliary rescaling factor, away from the
removed origin. Hence the rescaling is smooth through the
real bordism. The inverse first applies the reciprocal Cox
map and then the unique positive auxiliary rescaling to the
same moment value. The Cox maps commute with auxiliary
rescaling and fix \(q\), so these two composites are identities.
The bounded units can be changed to their values at \(q=0\)
using \(a(tq),b(tq)\), \(0\le t\le1\), with an
exterior cutoff.  The maps stay invertible and commute with
both circles; they are independent of the parameter angle.
This change introduces no angular character on the inner face.
These maps need not preserve a fixed Euclidean radius.
Use transported truncations: under the moment-preserving
equivariant isotopy \(G_t\), take the inner and outer
faces to be \(G_t\) of the original faces.  They stay
embedded and disjoint, while the moment faces stay at
\(\mu=\pm\epsilon\).  Glue these transported charts
and collars by their exact maps.  For the remaining
constant-unit clutch \(G_0\), its chosen logarithms give
\(G_0^t\), and
\([x,t]\mapsto(G_0^t x,e^{2\pi it})\) trivializes
the mapping torus with convention \((x,1)\sim(G_0x,0)\).
Its inverse is \((y,e^{2\pi it})\mapsto[G_0^{-t}y,t]\).
Both maps use the transported faces and their product collars.  The angular delta factor preserves
the round face and is trivial on its circle orbit.
Consequently the two maps \eqref{iv:k17:eq:cap-ends} have the same angular
gauge, which extends by that constant circle multiplication
over all of \(C\times S^2_Q\).  Their ratio is consequently parameter-independent. The closed
correction over the parameter circle therefore carries
a line pulled back from \(Q_{\rm corr}\), after this
explicit gauge identification.  Its first Pontryagin class
is pulled back from the same five-dimensional factor.
The potential mixed line class can also be checked directly.
Cover the correction by its free-orbit cylinder and joint-cap
cylinder; their overlap has two components.  The
transition functions there are
\(\varphi_1(\theta)=g(\theta)\varphi_{1,0}\) and
\(\varphi_2(\theta)=g(\theta)\varphi_{2,0}\), with
the same scalar from \eqref{iv:k17:eq:cox}.  Change the cap frame by
\(g(\theta)^{-1}\).  Both angular factors disappear
simultaneously, leaving parameter-independent transitions.
This frame isomorphism identifies the line with the pullback
from \(Q_{\rm corr}\); its inverse multiplies the cap frame
by \(g(\theta)\). In particular the coefficient on
\(S^1_{\rm joint}\times S^1_{\rm parameter}\) is zero.
Both degree-six classes pull back from a five-dimensional
factor, whose degree-six cohomology vanishes. Consequently
\begin{equation}\label{iv:k17:eq:pair}
  \langle x^3,[Q_{\rm corr}\times S^1]\rangle=0,
  \qquad
  \langle p_1x,[Q_{\rm corr}\times S^1]\rangle=0.       
\end{equation}

\item \textbf{The additional normal-sphere boundary in the surgery bordism.}\phantomsection\label{iv:k17:part:fixed-boundary}\enspace

The fixed locus in the master bordism must also be retained.
There are exactly two relevant auxiliary-quotient fixed charts:
\((z_4,z_1)\) and \((z_0,z_2)\).  Each has auxiliary
weights \((1,-1)\), and its quotient is \(\mathbb R^3\)
by the explicit invariant map
\[
      (z_+,z_-)\longmapsto
       \bigl(2\Re(z_+z_-),2\Im(z_+z_-),
                         |z_+|^2-|z_-|^2\bigr).
\]
For a target \((X,Y,\mu)\), put \(w=(X+iY)/2\).
The inverse orbit is determined by
\[
 |z_\pm|^2=(\sqrt{\mu^2+4|w|^2}\pm\mu)/2.
\]
On \(z_+\ne0\), choose \(z_+\) to be its positive
real norm and set \(z_-=w/z_+\). On \(z_-\ne0\)
use the reciprocal prescription. Their choices differ by
the auxiliary circle. This gives the inverse in the two
smooth Hopf quotient charts.
The two moment faces in each chart are discs.  Removing the
inner master-space ball removes an interior three-ball in
each of these fixed charts.  Away from the flop curve the
fixed sphere minus its two endpoint discs is unchanged.
Gluing this annulus times the moment interval proves that
the fixed three-dimensional cobordism is exactly
\[
                 W_F=(S^2\times I)\setminus
                             (\mathring D^3\sqcup\mathring D^3).
\]
The Cox reindexing preserves the two charts; it does not
permute or identify their boundary spheres.

The oriented normal three-plane bundle is trivial over this
three-dimensional cobordism, with its boundary product
structures retained.  On the two Cox fixed charts its
positive-weight complex normal bundle is respectively
\(L^{\oplus2}\) and \((L^{-1})^{\oplus2}\), so the
associated three-plane bundle has \(w_2=0\).  The other
two boundary spheres have the original \(SU(2)\) normal
model.  Three of its four boundary classes give an integral basis
of \(H_2(W_F;\mathbb Z)\); the fourth is their signed
sum, by the boundary of the oriented fundamental chain.
Modulo two, the restriction matrix on degree-two cohomology
is \(\bigl(I_3,(1,1,1)^t\bigr)^t\), with left inverse
given by restriction to the first three spheres. Thus
\(w_2\) vanishes globally.  An oriented three-plane bundle on a three-dimensional
complex with this class zero is trivial: the obstruction on
two-cells is \(\pi_1(SO(3))=\mathbb Z/2\), and that
on three-cells is \(\pi_2(SO(3))=0\).  Boundary
trivializations differ by maps \(S^2\to SO(3)\), all
null-homotopic.  Collar homotopies therefore match the chosen
product trivializations at every boundary.  The physical circle
line restricted to the constant normal section has boundary
values \(0,0,+h_A,-h_B\).

Cap the two original-family sphere boundaries by \(D^3\),
as in their conifold construction. The remaining manifold is
\(S^2\times I\): the two deleted interior balls become its
two boundary spheres after filling the original ends of
\(S^2\times I\). Retain the boundary chart maps just
constructed. Their product transport, written between the
complex boundary markings, is a map \(T:S^2_A\to S^2_B\)
with inverse given by the reverse product transport. The
line degrees in these markings are \(+1,-1\), so
\(T^*(-h_B)=h_A\) and \(\deg T=-1\).
The charged cap identifies these base spheres by
\(J_{\rm cap}(P)=\iota P\). Thus the complete clutch
and its inverse on \(S^2_A\) are
\[
 \chi=J_{\rm cap}^{-1}T=\iota T,\qquad
 \chi^{-1}=T^{-1}\iota.
\]
This retains every boundary chart map and has degree one.
The closed fixed three-dimensional base is
\(B_F=T_\chi(S^2)\). The parameter trivialization in
part~(3), including its explicit inverse, gives
\(\bar X=B_F\times S^1_{\rm parameter}\).
The tangent bundle of \(\bar X\) is
\(\operatorname{pr}_{B_F}^*TB_F\oplus\mathbb R\),
so its first Pontryagin class is zero. For completeness, an
oriented sphere mapping torus has a degree-two class \(a\)
restricting to the sphere generator and a degree-one base
class \(b\), with \(\langle ab,[B_F]\rangle=1\).
The degree-two basis of \(\bar X\) is \(a,b\theta\),
where \(\theta\) is the parameter-circle generator.
Its intersection matrix is
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
which has signature zero.

We also retain the normal clutch on the first circle.
In the boundary product frames already chosen, let
\(R:S^2\to SO(3)\) be the oriented normal transition of
the two attachments, with convention
\[
 (p,1,v)\sim(\chi(p),0,R(p)v).
\]
The metrics in these frames are transported by the attaching
maps, so this is their orthogonal transition. Since
\(SO(3)\) is connected and \(\pi_2(SO(3))=0\), choose
a smooth homotopy \(H_t(p)\) from the identity to \(R(p)\),
constant in \(t\) near both endpoints. The normal-bundle
map and inverse are
\[
 [p,t,v]\longmapsto([p,t],H_t(p)v),\qquad
 ([p,t],w)\longmapsto[p,t,H_t(p)^{-1}w].
\]
At \(t=1\) the first map gives \(R(p)v\), equal to
its value on \([\chi(p),0,R(p)v]\). The inverse has
the same seam compatibility. Endpoint constancy makes both
maps smooth on the product collars. Thus this is a product
normal bundle over \(B_F\), including its first-circle
clutch.

Transport these frames through the equivariant mapping-torus
trivialization of part~(3). Its parameter-angle factor is
the physical circle action and induces the identity on the
rank-three normal quotient. Its remaining factors use the
displayed angle-independent logarithms and their inverse
isotopy. On the joint cap the two scalar factors agree and
are removed by the same frame map \(g(\theta)^{-1}\),
whose inverse is \(g(\theta)\). The resulting normal
transition is the same \(R(p)\) for every parameter
value, and the physical line transitions are independent of
that parameter. Taking the preceding normal-bundle map
times the identity on its circle therefore gives
\(B_\nu=\bar X\times S^2\), with its product sphere
coordinate explicitly specified.

The first joint-cap map is antipodal on its meridian factor,
so the two complex boundary markings carry the same physical
meridian Euler value one. Let \(z\) be this sphere generator.
The line is pulled back from \(B_F\times S^2\). Restricting
it to a fixed normal point defines
\(b_F\in H^2(B_F;\mathbb Z)\). The two restriction maps
in the integral product decomposition
\[
 H^2(B_F\times S^2;\mathbb Z)
   =H^2(B_F;\mathbb Z)\oplus\mathbb Z z
\]
send its first Chern class to \(b_F\) and \(1\),
respectively. Consequently
\[
 x=z+\operatorname{pr}_{B_F}^*b_F,\qquad
 z^2=0,\quad b_F^2=0,\quad p_1(TB_\nu)=0.
\]
Here \(b_F^2=0\) because \(B_F\) has dimension three;
the last equality follows from the tangent product and
\(p_1(TS^2)=0\). Hence both \(x^3\) and
\(p_1(TB_\nu)x\) vanish on this additional boundary as
well. This completes the full inner characteristic calculation.

\end{enumerate}
\end{proof}

\begin{remark}[Source pairs and marked cap data]
\hypertarget{tag-03M7}{}\label{iv:k17:remark:source-data}
\StatementRecord{iv:k17:remark:source-data}{proved}{03M7}{}
The source reduction of \cref{night:P3F.53} has 26 pairs in
its stated orbit and cap scope. Write a complete marked datum
as \((S,G,M,\mathcal C)\), where \(\mathcal C\) consists
of its cyclic norm, logarithmic site, integral delta collar,
Seifert determinant and integral topology, together with the
cap vector, component-line lift and type-II quotient maps.
The source-pair map is the coordinate projection
\[
 \pi:(S,G,M,\mathcal C)\longmapsto(S,G).
\]
For the displayed OS49 cubic and section, take \(n=1,d=0\)
and the negative fan in \cref{night:P3K.65}. Its choices
\(k=1\) and \(k=2\) give complete data with the same
image under \(\pi\), cap orders \(3\) and \(6\), and
whole-loop classes \(25\) and \(22\) in \(\mathbb Z/28\).
Thus the two distinct cap orders and return classes occur in
one fibre of the displayed projection. The maps in
parts~(1)--(4) use the full marked datum.
\end{remark}

\begin{theorem}[Primitive elliptic sphere families and smooth cap orders]\hypertarget{tag-02U2}{}\label{night:P3K.22}\hypertarget{tag-01U1}{}\label{iv:correction:P3K.22}
\StatementRecord{night:P3K.22}{false}{02U2}{\SeriesRef{night:P3F.1}, \SeriesRef{night:P3F.2}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.13}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.16}, \SeriesRef{night:P3K.19}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}}
\StatementRecord{iv:correction:P3K.22}{proved}{01U1}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.22}}
For each of the following ten source profiles, let \(G\) be the
marked primitive Mordell--Weil generator of the rational elliptic
surface \(\pi:S\to\mathbb P^1\). Put \(d=1/h(G)\), write
\(P_j=jG\) for the section given by the group law, and take
\(M=\mathcal O_S(P_d-O)\). Choose the translation datum \(Q=G\),
a simple whole-fibre zero at a nodal fibre, one order-one
logarithmic gluing with gamma coefficient \(+1\) at a smooth
source fibre, and the standard vertical-edge unimodular cusp fan.
For sufficiently small nonzero scalar \(\lambda\), this gives a
proper holomorphic family of compact complex threefolds
diffeomorphic to \(S^6\). In the complex orientation and the
Eells--Kuiper convention of \cref{night:P3F.22}, its positive
scalar-parameter loops have the physical integers
\(A_M=d/2-1\) and the oriented \(\Theta_7\) classes in the table.

\begin{center}\small\begin{tabular}{c p{0.48\textwidth} c c c}\hline
OS row & Source profile & \(d\) & Physical \(A_M\) & Class modulo 28 \\
\hline
45 & \(I_8+4I_1\), \(I_8+II+2I_1\) & 8 & \(3\) & 3 \\
47 & \(I_7+I_2+3I_1\), \(I_7+I_2+II+I_1\), \(I_7+III+2I_1\) & 14 & \(6\) & 6 \\
55 & \(I_5+I_4+3I_1\), \(I_5+I_4+II+I_1\) & 20 & \(9\) & 9 \\
56 & \(I_5+I_3+I_2+2I_1\), \(I_5+I_3+III+I_1\), \(I_5+IV+I_2+I_1\) & 30 & \(14\) & 14 \\
\hline\end{tabular}\end{center}

The compact page is the indicated rational elliptic surface itself.
Its line is \(M\), with square \(-d\), and
\(P_d\cdot O=(d-2)/2\).  Every displayed mapping torus is therefore
not diffeomorphic to \(S^1\times S^6\), by the same oriented
mapping-torus detection used in \cref{night:P3K.10}, \cref{night:P3F.24}.

There is also a restriction on additional smooth-site caps for these
primitive sources. For \(r\ge1\) chosen smooth-site caps,
after the finite-kernel cancellation of \cref{night:P3K.19},
let their primitive cap data, indexed by \(1\le i\le r\), be
\((m_i,n_i,\lambda_{ai},\lambda_{bi})\), with
\(m_i>0\), \(n_i,\lambda_{ai},\lambda_{bi}\in\mathbb Z\), and
\(\gcd(m_i,n_i)=1\). For all these data the orbit
Mayer--Vietoris maps give the exact sequence
\begin{equation}
 0\longrightarrow\bigoplus_i(\mathbb Z/m_i)^2
 \longrightarrow H_2(Y;\mathbb Z)
 \longrightarrow\ker D_1\longrightarrow0.
 \label{iv:k22:eq:P3K.22.1}
\end{equation}
Here \(Y\) is the physical-circle orbit, and \(D_1\) is the
first-homology map in
\hyperref[iv:k22:part:cap-maps]{the marked cap construction} below.
The left map is induced by the exterior rim cycles after the
specified cap relations, and the right map is the actual
Mayer--Vietoris boundary. A sphere member has surjective square
matrix \(D_1\), hence \(\ker D_1=0\); its degree-two group
is exactly the displayed torsion group. Consequently every such
sphere member has \(m_i=1\) at every site.  For order-one sites the total gamma
coefficient \(\sum n_i=\pm1\) gives sphere topology, including
arbitrary integral source and delta collar coefficients.  The
index table concerns the specified one-site positive-gamma family.
With no smooth-site cap, the orbit is the source suspension
\(W\), with \(H_2(W)=\mathbb Z[O]\) and
\(\pi_1(W)=\mathbb Z\gamma\).
\end{theorem}

\begin{proof}
\begin{enumerate}
\item The outward-meridian-one graph line is \(U=M^{-1}\).
In a nonzero local frame \(e\), the full dual map and inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad D_M^{-1}(\xi e^*)=\xi^{-1}e.
\]
Equivalently,
\(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\), with the
Hermitian form linear in its second argument. The map sends every
frame multiplier to its reciprocal. The determinant pairing in
\hyperref[iv:f25:part:duality]{the trace-index calculation}
identifies the complementary spinor line; its extending map is
\((a,b)\mapsto(\overline b,-\overline a)\), with inverse
\((a',b')\mapsto(-\overline{b'},\overline{a'})\).
The \hyperref[iv:k68:part:cap-pairs]{paired caps} and
\hyperref[iv:k68:part:physical-transfer]{physical transfer} give
\[
 \lambda_M(\mathcal F)=-\Sigma_{\mathcal F^{-1}},\qquad
 \lambda_U(\mathcal F)=\Sigma_{\mathcal F^{-1}},\qquad A_M=-A_U,
 \qquad A_U=(4k_U-\ell_U)/24.
\]
These maps keep the directed clutch \(\mathcal F\) and its quotient orientation.

\item \textbf{Source automorphisms and the line lift.}
\phantomsection\label{iv:k22:part:source}
\Cref{night:P3F.1} constructs the source surfaces, and
\cref{night:P3F.2} fixes their component
markings and proves \(G\cdot O=0\).  Translation and inversion
extend over their resolved singular fibres.  One direct proof keeps
the actual rational maps.  On the generic Weierstrass fibre use its
chord-and-tangent addition and \((x,y)\mapsto(x,-y)\).  Both preserve
the invariant differential up to the constant sign of inversion.
On a rational minimal elliptic surface the form
\((dx/y)\wedge dt\) has canonical divisor \(-F_\infty\), after a
base frame is chosen; the local minimal resolutions preserve this
relative differential.  Resolve the graph of either rational map,
with projections \(p,q:Z\to S\).  They are maps over the same base.
Pulling back that differential gives
\[
 -p^*F_\infty+E_p=-q^*F_\infty+E_q,
 \qquad p^*F_\infty=q^*F_\infty.
\]
Here the Jacobian discrepancy divisors have strictly positive
coefficient on every exceptional curve of their respective
compositions of point blowups.  Thus \(E_p=E_q\), so both
projections contract exactly the same curves. Every connected
fibre of either projection is therefore sent to one point by the
other. Since the smooth target is normal and the projection has
connected fibres, its direct-image structure sheaf is the target
structure sheaf; the other projection descends through it.
The two descended maps are inverse on the dense generic fibres,
hence everywhere. For translation their inverses are
\(t_G,t_{-G}\); inversion is its own inverse.  This proves the required
extension, including II, III and IV fibres.  On an \(I_N\) chain
the actual Tate map is multiplication by the section unit and a
shift by its component label.  On III and IV, translation acts on
the dense smooth parts by addition in the component groups of
orders two and three; it therefore permutes the resolved components
by those same labels.  Inversion conjugates translation by \(G\)
to translation by \(-G\) on the whole surface.

\item The point \(P_d\) is in the identity component at every
reducible fibre, because its component is \(dk_i=0\pmod{N_i}\)
for the marked pairs displayed below. Thus \(M\) has degree zero
on every fibre component. The height equation gives
\(P_d\cdot O=(d-2)/2\), and the integral source maps below give
\begin{equation}
 (t_G)_*[M]-[M]=[F],\qquad t_G^*M\cong M(-F),
 \label{iv:k22:eq:P3K.22.2}
\end{equation}
where \(F\) is a whole source fibre. Indeed
\(\operatorname{Pic}(S)\to H^2(S;\mathbb Z)\) is an isomorphism
by the exponential sequence and
\(H^1(S,\mathcal O_S)=H^2(S,\mathcal O_S)=0\). The integral
class equality therefore gives the displayed line isomorphism.
It identifies
\[
 H=M\otimes(t_G^*M)^{-1}
   \cong\pi^*\mathcal O_{\mathbb P^1}(1).
\]
Choose its section \(s_H\) whose divisor is the selected nodal
whole fibre. At a point \(x\), it is the map
\(s_H(x):M_{t_Gx}\to M_x\). Consequently the contracting
suspension and its inverse, off this zero fibre, are precisely
\begin{equation}
 \begin{aligned}
 B_\lambda(p,v)&=(t_{-G}p,\lambda s_H(t_{-G}p)v),\\
 B_\lambda^{-1}(x,w)&=(t_Gx,\lambda^{-1}s_H(x)^{-1}w).
 \end{aligned}
 \label{iv:k22:eq:line-lift}
\end{equation}
Both compositions recover the original source point and vector.

\item This section also has an explicit rational frame. Put
\(D=P_d+(-G)-P_{d-1}-O\), so \(H=\mathcal O_S(D)\),
and let \(e_D\) denote its canonical rational section of divisor
\(D\). On the generic cubic let \(f_D\) be the quotient of the
chord through \(P_d,-G\) by the vertical line through
\(P_{d-1}\), with tangent interpretation at coincident points.
Its divisor on that cubic is exactly \(D\). Thus
\(e_D/f_D\) has a vertical divisor \(V\) on \(S\).
Its intersection with every fibre component is zero. The kernel
of each connected fibre intersection matrix is its whole-fibre
vector, so \(V=\sum v_a F_a\). Here the fibre multiplicities
are one and \(v_a\in\mathbb Z\); moreover \(\sum v_a=1\),
since \(H\cong\pi^*\mathcal O(1)\).
On \(\mathbb P^1\) choose the rational function \(b\) with
\(\operatorname{div}(b)=[t_c]-\sum v_a[a]\). It exists because
this divisor has degree zero. Then
\[
                s_H=(b\circ\pi)e_D/f_D
\]
has divisor precisely \(F_{t_c}\). Away from that fibre its
inverse is the reciprocal of this full coefficient in the dual
Hom frame. This constructs the line map in
\eqref{iv:k22:eq:line-lift}, including its vertical orders and
all nonvanishing units.

\item In a fixed Hermitian metric the operator norm of the
unscaled holomorphic line map is bounded on the compact source.
Choose \(c>0\) with \(c\sup\|B_1\|<1\). For
\(0<|\lambda|<c\), the map \eqref{iv:k22:eq:line-lift}
strictly contracts every nonzero vector away from its prescribed
zero fibre. Its infinite cyclic action there is free and proper:
on any compact set avoiding the zero fibre, positive iterates
have norm tending uniformly to zero, and negative iterates have
norm tending uniformly to infinity. At the zero, the periods
have valuation vectors \((1,0),(0,1)\). The standard
vertical-edge fan and the resolved charts of
\cref{night:P3F.9} give the index-one filling with one fixed
\(\mathbb P^1\) and normal weights \((-1,+1)\).

Choose a base coordinate with the ordinary cap at \(t=0\)
and the selected node at \(t=t_c\ne0,\infty\). Put
\(q=h(t)=(t-t_c)/t\), so locally
\(t=t_c/(1-q)\). In the Abel and physical-line frames at
the node the full source-and-line period is
\[
 B_\lambda(a,V)=(a+\Gamma(q),A(q,\lambda)V),\qquad
 A(q,\lambda)=q\lambda e^{2\pi iC(q)}.
\]
Here \(\Gamma\) is the Abel displacement of \(-G\), and
\(C\) is the logarithm of the nonvanishing line unit from
\(s_H\). Their germs are holomorphic at zero; the inverse
subtracts \(\Gamma\) and multiplies by \(A^{-1}\).
On the covers \(s=\log q/(2\pi i)\) and
\(v=\log\lambda/(2\pi i)\), the cusp period and two origins
are
\begin{equation}
 \begin{aligned}
 \gamma&=(\Gamma,C+s+v),\qquad\delta=(0,1),\\
 \sigma&=(\Gamma v,Cv+(v^2-v)/2),\\
 o&=(-\Gamma s,-Cs-s^2/2-sv).
 \end{aligned}
 \label{iv:k22:eq:P3K.22.3}
\end{equation}
The coordinate maps subtract these vectors and their inverses
add them. Their exact changes are
\[
 \begin{aligned}
 o(s,v+1)-o(s,v)&=-s\delta,\\
 \sigma(s,v+1)-\sigma(s,v)&=-s\delta+\gamma(s,v),\\
 o(s+2,v)-o(s,v)&=-2\gamma(s,v)-2\delta,\\
 o(s+1,v)-o(s,v)&=-\gamma(s,v)-\tfrac12\delta.
 \end{aligned}
\]
Thus the auxiliary root \(q=Q_0^2\) retains both the
half-integral ordinary-origin term and its integral two-step
deck. The scalar remains \(\lambda=e^{2\pi i v}\).
Writing \(\Phi=\sigma-o\), the full angular displacement is
\[
 \Xi_v(\theta)=\Phi(s,v+\theta)-\Phi(s,v)
    =\theta\gamma(s,v)+\tfrac12\theta(\theta-1)\delta.
\]
It obeys
\[
 \begin{aligned}
 \Xi_v(\theta+\eta)&=\Xi_v(\theta)+\Xi_{v+\theta}(\eta),\\
 \Xi_{v+\theta}(-\theta)&=-\Xi_v(\theta),\\
 \Xi_v(\theta+1)-\Xi_v(\theta)&=\gamma(s,v+\theta).
 \end{aligned}
\]
The last difference is exactly the moving source-and-line
period. These are the full cocycle and inverse of
\eqref{iv:k10:eq:angular-cocycle}; their coefficient identities
give smooth gluing with every parameter derivative. In particular
the intermediate line factor \(e^{\pi i\theta(\theta-1)}\)
is retained on the cut interval, as is the factor
\(e^{4\pi i\theta}\) under its two-step source deck.

\item On the smooth cap the gluing is addition of
\(\log(t)\gamma/(2\pi i)\), with inverse subtraction.
The scalar closing maps on the exterior and cap are respectively
\[
 D_{\rm ord}=-\frac{\log h(t)}{2\pi i}\delta,
 \qquad D_{\rm cap}=-\frac{\log(t-t_c)}{2\pi i}\delta.
\]
They satisfy the full closing square
\eqref{iv:k10:eq:closing-square}, because
\(D_{\rm ord}=D_{\rm cap}+\log(t)\delta/(2\pi i)\).
Their inverses add the same logarithms. The cap coefficient is
holomorphic and nonzero near \(t=0\). At the node the exterior
map multiplies \(V\) by \(q^{-1}\); on the quotient it equals
\[
 D_{\rm ord}=E\circ B_\lambda^{-1},\qquad
 E(a,V)=(a+\Gamma,\lambda e^{2\pi iC}V).
\]
Its inverse is \(B_\lambda\circ E^{-1}\), where
\(E^{-1}(a,V)=(a-\Gamma,\lambda^{-1}e^{-2\pi iC}V)\).
The period is an identification in the toric quotient and both
remaining coefficients extend invertibly at \(q=0\).
Every other original fibre sees the full unit \(h(t)\), with
\(h(\infty)=1\). These maps therefore descend the holomorphic
family over the punctured scalar disc with its positive loop.
The local fillings are proper over their base discs. On the
common complement a compact norm shell is a fundamental region,
uniformly over compact scalar annuli. A finite base cover now
gives compact fibres and properness of this family.

\item \textbf{Integral source matrices.}
\phantomsection\label{iv:k22:part:chains}
Use the divisor basis
\[
 O,F,\{C_{i,j}:1\le j<N_i\},G,
\]
where \((N_i,k_i)\) is respectively
\((8,3)\), \((7,2),(2,1)\), \((5,2),(4,1)\), or
\((5,1),(3,1),(2,1)\).  A root \(A_1\) may denote III and
a root \(A_2\) may denote IV; their displayed component intersection
and permutation matrices are unchanged.  The Gram matrix has
\(O^2=G^2=-1\), \(O\cdot F=G\cdot F=1\),
\(G\cdot C_{i,j}=\delta_{j,k_i}\), root blocks
\(-A_{N_i-1}\), and all other entries zero.  Its determinant is
minus one in every case, by block elimination using
\((A_{N-1}^{-1})_{ij}=\min(i,j)-ij/N\).
Since \(H_2(S;\mathbb Z)\) is free unimodular of rank ten,
the index of the lattice spanned by these ten classes has square
one. They therefore form an integral basis.

\item Let \(R_j\) be the vector whose \(i\)-th root block is column
\(jk_i\bmod N_i\) of \(A_{N_i-1}^{-1}\), or zero for component
zero.  Put
\[
 \varphi=G-O-F+R_1,\quad
 P_j=O+(P_j\cdot O+1)F+j\varphi-R_j,
 \quad
 P_j\cdot O=\frac{j^2/d-2+\sum_i\operatorname{contr}_i(jG)}2.
\]
The actual pushforward matrix \(T=(t_G)_*\) is now specified
column by column: \(O\mapsto G\), \(F\mapsto F\),
\(G\mapsto P_2\), and
\(C_{i,j}\mapsto C_{i,j+k_i}\), with
\(C_{i,0}=F-\sum_{j>0}C_{i,j}\).  The Cartan inverse formula shows directly that these columns
are integral and that \(T^t\mathcal G T=\mathcal G\).
It also gives
\(T\varphi=\varphi+F/d\). Since
\([M]=d\varphi+(d/2)F\), this proves
\(T[M]-[M]=F\), the integral identity used in
\eqref{iv:k22:eq:P3K.22.2}.

\item Here is an integral presentation of the coinvariants.
Each component shift is transitive because
\(\gcd(N_i,k_i)=1\). All components of its fibre thus become
one class \(c_i\), with \(N_i c_i=F\), and \(G=O\).
The remaining section relation has coefficient
\(P_2\cdot O-1\) on \(F\) and coefficient
\(\sum_j(2R_1-R_2)_{i,j}\) on \(c_i\).
In the ordered generators \((F,c_1,\ldots,c_s)\), its full
relation matrices for the four rows are
\[
 \begin{array}{c|c}
 45&\begin{pmatrix}-1&8\\-1&9\end{pmatrix}\\[3pt]
 47&\begin{pmatrix}-1&7&0\\-1&0&2\\-1&4&1\end{pmatrix}\\[3pt]
 55&\begin{pmatrix}-1&5&0\\-1&0&4\\-1&4&1\end{pmatrix}\\[3pt]
 56&\begin{pmatrix}-1&5&0&0\\-1&0&3&0\\-1&0&0&2\\-1&1&1&1\end{pmatrix}.
 \end{array}
\]
Their determinants are \(-1,1,1,-1\). The corresponding inverse
integer matrices are their adjugates divided by those determinants.
They kill every \(F,c_i\) in the quotient and leave the free
generator \([O]\). Explicitly the quotient isomorphism is
\([x]\mapsto F\cdot x\), with inverse \(n\mapsto n[O]\).
The functional is well defined because \(T\) preserves the
intersection pairing and fixes \(F\). The rank is therefore nine
for \(T-I\), and its primitive fixed vector \(F\) spans its
whole kernel. Hence
\begin{equation}
 \operatorname{Smith}(T-I)=(1,1,1,1,1,1,1,1,1,0),\qquad
 \ker(T-I)=\mathbb ZF,\qquad
 \operatorname{coker}(T-I)=\mathbb Z[O].
 \label{iv:k22:eq:P3K.22.4}
\end{equation}

\item The contracting lift covers \(Q=t_{-G}\). We carry its
log-norm and log-height models with their exact interval map.
Set
\[
 W_-= (S\times[0,1])/(p,1)\sim(t_{-G}p,0),\qquad
 W_+= (S\times[0,1])/(p,1)\sim(t_Gp,0).
\]
The maps \(\Psi_-\), \(\Psi_+\) of \cref{night:P3K.13}
use the full source-dependent norm roof. With
\(J(p,u)=(p,-u)\), their comparison is
\[
 R:W_+\longrightarrow W_-,\quad [p,u]\longmapsto[t_Gp,1-u],
 \qquad R^{-1}[p,s]=[t_{-G}p,1-s],
 \qquad\Psi_-R=J\Psi_+.
\]
Both end germs agree through the same source-and-line suspension,
as established by the explicit roof interpolation there.
The positive gamma period is inward in log norm, hence positive
in log height. The physical-circle-first orientation is
\(\operatorname{or}(S)\wedge du\), since the complex line
orientation is \(d\log|V|\wedge d\arg V\).
We use \(W=W_+\) with this inward gamma marking below. The
displayed \(R\) carries it to the same orbit represented by
\(W_-\), with its opposite interval orientation.

The cellular cone for \(W\) has groups
\(\mathbb Z,\mathbb Z,\mathbb Z^{10},\mathbb Z^{10},
\mathbb Z,\mathbb Z\) in degrees zero through five, and sole
nonzero differential \(T-I:C_3\to C_2\). To obtain it, use
the rational surface's cells in dimensions \(0,2,4\), with
ten two-cells, and append their suspension cells. In the
\(W_-\) model the corresponding differential is \(T^{-1}-I\).
The two two-term complexes are isomorphic by the identity in
degree two and \(-T^{-1}\) in degree three, since
\[
              (T-I)(-T^{-1})=T^{-1}-I.
\]
Its inverse is \(-T\) in degree three. Thus both full
descriptions give \(H_i(W)=\mathbb Z\) for \(0\le i\le5\).
The source is simply connected, so the fibration over the
gamma circle gives \(\pi_1(W)=\mathbb Z\gamma\).
The full principal-circle line is the unit bundle glued by the
unit normalization of \(B_\lambda\), as in
\cref{night:P3K.15}; the interval comparison retains its phase.

At the selected \(I_1\), choose a holomorphic logarithm of the
nonzero Tate representative \(g(q)\) of \(G\). The source
trivialization of \(W_+\) is
\((Z,u)\mapsto(g(q)^u Z,e^{2\pi iu})\), with inverse
\((Z',u)\mapsto(g(q)^{-u}Z',u)\) on an interval chart.
At its node the source map is
\((x,y)\mapsto(g(q)^u x,g(q)^{-u}y)\), with the reciprocal
inverse, so it extends through that node. This is precisely the
unit-suspension construction of
\hyperref[iv:f9:part:unit-suspension]{the relative cusp product},
with \(6P\) there replaced by this marked section \(G\) in
the displayed coordinate formula. The relative source-and-line
map, including its positive fibre derivative and stable framing,
identifies this actual cusp orbit with the same
\(I_1\)-surface-times-gamma-circle product on its outer collar.

\item \textbf{Rim bases and the inversion map.}
\phantomsection\label{iv:k22:part:rims}
Remove \(r\) disjoint regular-fibre tubes
\(N_i=T^2\times D^2\times S^1_\gamma\) from \(W\), and call
the complement \(V\).  Write their boundary bases
\((a_i,b_i,\alpha_i,\gamma)\), with \(\alpha_i\) the positive
base meridian.  The Thom maps
\(H_j(W)\to\bigoplus_iH_{j-2}(T^3)\) are, in descending degrees,
\begin{equation}
 \begin{array}{c|c}
 j&\text{map}\\\hline
 5&1\longmapsto(1,\ldots,1)\text{ in the }ab\gamma\text{ columns}\\
 4&1\longmapsto(ab)_1+\cdots+(ab)_r\\
 3&0\\
 2&1\longmapsto(1,\ldots,1).
 \end{array}
 \label{iv:k22:eq:P3K.22.5}
\end{equation}
For the zero map, the dual inclusion \(H_2(N_i)\to H_2(W)\)
is zero: the invariant class \(F\), which pairs one with \([O]\),
is pulled back from the source base and restricts to zero on the
whole tube core.  The other maps follow from the oriented fibre and
section intersections.  They are primitive diagonal maps.

\item The Thom sequence gives the following free groups. In degree
two the primitive diagonal map in degree two of
\eqref{iv:k22:eq:P3K.22.5} is injective, so its kernel is zero;
the preceding zero map identifies \(H_2(V)\) with the three
rim generators of each core. The other diagonal maps have
primitive image and hence free cokernel. The results are
\[
 H_1(V)=\mathbb Z^r,\quad H_2(V)=\mathbb Z^{3r},
 \quad H_3(V)=\mathbb Z^{3r},\quad H_4(V)=\mathbb Z^{r-1}.
\]
In degree two an integral basis is exactly
\(A_i=a_i\alpha_i,B_i=b_i\alpha_i,C_i=\alpha_i\gamma\).
In degree one use \(\gamma,\alpha_1,\ldots,\alpha_{r-1}\), with
\(\alpha_r=-\sum_{i<r}\alpha_i\).  In degree three use
\(z=ab\gamma\), the \(r-1\) independent classes \(ab\alpha_i\),
and all \(a_i\alpha_i\gamma,b_i\alpha_i\gamma\).  In degree four
use \(r-1\) boundary fundamental classes with their one sum relation.

\item The remaining boundary coefficients are fixed by an actual smooth
involution.  Inversion on the source conjugates the suspension map
to its inverse, so
\begin{equation}
                         I(p,u)=(-p,-u)
 \label{iv:k22:eq:P3K.22.6}
\end{equation}
is a well-defined diffeomorphism of its mapping torus and preserves
every removed tube.  In a tube choose a real lift of the local
section and write its mapping-torus trivialization as
\(p'=p+uQ\), where \(Q\) is its signed suspension translation.
Then \eqref{iv:k22:eq:P3K.22.6} is literally \((p',\alpha,u)\mapsto(-p',\alpha,-u)\).
Thus \((a,b,\alpha,\gamma)\mapsto(-a,-b,\alpha,-\gamma)\).
Every degree-two rim basis vector is odd, whereas
\(ab,a\gamma,b\gamma\) are even.  Naturality forces each image
of an even class to be two-torsion in \(H_2(V)\).  This group is
free by the primitive Thom calculation, so every such image is zero.
Thus all three even boundary columns have zero integral image.

\item The same argument gives the full degree-three boundary map.
The three rim classes \(ab\alpha,a\alpha\gamma,b\alpha\gamma\)
are even.  Each \(ab\gamma\) is odd and projects to the same
generator of \(H_3(W)\).  Subtracting two of them gives both an
odd class and a class in the even rim subgroup; freeness again
forces equality.  This proves the basis description and every
boundary coefficient used next.

\item \textbf{Cap maps and Mayer--Vietoris matrices.}
\phantomsection\label{iv:k22:part:cap-maps}
On the orbit boundary a primitive smooth cap has meridian
\[
 \mu_i=m_i\alpha_i+n_i\gamma+\lambda_{ai}a_i+\lambda_{bi}b_i.
\]
The coefficient vector is the full cyclic norm of
\cref{night:P3K.15}, including the two source-period coefficients.  The root source is a smooth elliptic family over a disc. Fix its
smooth integral torus marking over that contractible disc. The
extending source map consists of a torus translation and a base
rotation. Lifting the translation to \(\mathbb R^2\) and
interpolating that vector and the rotation angle gives a smooth
isotopy from the identity to the source map: in these coordinates
write \(h(p,z)=(p+a(z),e^{i\beta}z)\) and use
\(h_u(p,z)=(p+\eta(u)a(z),e^{i\eta(u)\beta}z)\), where
\(\eta\) equals zero and one near the corresponding endpoints.
Its inverse at \((p',z')\) first takes
\(z=e^{-i\eta(u)\beta}z'\), then
\(p=p'-\eta(u)a(z)\). Its mapping-torus
trivialization is \([p,u]\mapsto(h_u(p),e^{2\pi iu})\),
with inverse \((p',u)\mapsto[h_u^{-1}(p'),u]\); choose the
isotopy with constant end germs. Thus the cap orbit is
\(T^2\times D^2\times S^1\), with the stated marked meridian.
Choose integers \(r_i,s_i\) with \(r_im_i+s_in_i=1\).
The four columns
\[
 a_i,\ b_i,\ \mu_i,\ \kappa_i=-s_i\alpha_i+r_i\gamma
\]
form an integral determinant-one basis. If \(B_i\) is the
matrix with these columns, its full inverse is
\[
 B_i^{-1}(a,b,\alpha,\gamma)^t=
 \begin{pmatrix}
 a-\lambda_{ai}(r_i\alpha+s_i\gamma)\\
 b-\lambda_{bi}(r_i\alpha+s_i\gamma)\\
 r_i\alpha+s_i\gamma\\-n_i\alpha+m_i\gamma
 \end{pmatrix}.
\]
Both products with \(B_i\) are the identity by
\(r_im_i+s_in_i=1\). Delete the third coordinate to obtain
the actual cap inclusion \(Q_i:\mathbb Z^4\to\mathbb Z^3\).
Its kernel is the primitive line \(\mathbb Z\mu_i\), and
its higher maps are \(\bigwedge^jQ_i\).

\item For the exterior, in boundary wedge order
\((ab,a\alpha,a\gamma,b\alpha,b\gamma,\alpha\gamma)\), the
degree-two block is
\[
 i_2=\begin{pmatrix}
 0&1&0&0&0&0\\0&0&0&1&0&0\\0&0&0&0&0&1
 \end{pmatrix}.
\]
The degree-one map sends \(a_i,b_i\) to zero, \(\gamma\) to
the common gamma generator, and \(\alpha_i\) to the meridians with
their stated one sum relation.  The degree-three map in wedge order
\((ab\alpha,ab\gamma,a\alpha\gamma,b\alpha\gamma)\) sends
these columns to the corresponding rim class, the common \(z\),
and the two displayed independent rim classes.  The degree-four
map is \((I_{r-1}\mid-\mathbf1)\).  These descriptions specify
every entry of the integral matrices \(i_j\).

\item The Mayer--Vietoris map in degree \(j\) is the block matrix
\(D_j=\begin{pmatrix}i_j\\-\bigoplus_i\bigwedge^jQ_i\end{pmatrix}\); in degree zero it
is the column-incidence matrix \((\mathbf1,-I_r)^t\).
For one positive order-one cap with zero source collar coefficients,
the three nontrivial square matrices are explicitly
\[
 D_1=\begin{pmatrix}
 0&0&0&1\\-1&0&0&0\\0&-1&0&0\\0&0&1&-1
 \end{pmatrix},\qquad
 D_3=\begin{pmatrix}
 0&1&0&0\\0&0&1&0\\0&0&0&1\\1&-1&0&0
 \end{pmatrix},
\]
\[
 D_2=\begin{pmatrix}
 0&1&0&0&0&0\\0&0&0&1&0&0\\0&0&0&0&0&1\\
 -1&0&0&0&0&0\\0&1&-1&0&0&0\\0&0&0&1&-1&0
 \end{pmatrix}.
\]
All three are unimodular.  The degree-four domain is \(\mathbb Z\)
with zero target, giving the oriented top class of \(Y\).  Thus
\(H_*(Y;\mathbb Z)=H_*(S^5;\mathbb Z)\).

\item For general smooth-site data, \(\bigwedge^2Q_i\) is
surjective and its kernel is \(\mu_i\wedge\mathbb Z^4\),
as follows by applying the basis \(B_i\). Eliminating the cap
degree-two group therefore leaves the exterior modulo the images
of these kernel vectors. Explicitly, choose \(x\) with
\(\bigoplus_i\bigwedge^2Q_i(x)=-c\). The quotient map is
\[
 [(e,c)]\longmapsto[e-i_2x],\qquad
 [e]\longmapsto[(e,0)].
\]
Another such lift differs by a kernel vector; thus both maps are
well defined and their compositions are the identity.
The vectors \(\mu_i\wedge a_i,\mu_i\wedge b_i,
\mu_i\wedge\alpha_i,\mu_i\wedge\gamma\) have exterior images
\(-m_iA_i,-m_iB_i,
\lambda_{ai}A_i+\lambda_{bi}B_i-n_iC_i,m_iC_i\).
Consequently the complete remaining presentation on
\((A_i,B_i,C_i)\) is
\begin{equation}
 \begin{pmatrix}
 m_i&0&0&\lambda_{ai}\\
 0&m_i&0&\lambda_{bi}\\
 0&0&m_i&-n_i
 \end{pmatrix}.
 \label{iv:k22:eq:P3K.22.7}
\end{equation}
Its quotient map and inverse are
\[
 [aA_i+bB_i+cC_i]\longmapsto
 (a+s_i\lambda_{ai}c,b+s_i\lambda_{bi}c)\pmod{m_i},
 \qquad(\bar a,\bar b)\longmapsto[aA_i+bB_i].
\]
The four relations make the first map well defined, and
\(C_i=s_i(\lambda_{ai}A_i+\lambda_{bi}B_i)\) in the quotient
proves that the compositions are the identity. This includes
\(m_i=1\), when the quotient is zero. Thus
\(\operatorname{coker}D_2=\bigoplus_i(\mathbb Z/m_i)^2\).
The actual Mayer--Vietoris boundary gives
\eqref{iv:k22:eq:P3K.22.1}, with the indicated inclusion of
the exterior rim cycles and without a splitting choice.

\item Keep the displayed row and column ordering and write
\(D=\sum_i n_i\prod_{j\ne i}m_j\). The exact determinant
identities are
\begin{equation}
 \det D_1=(-1)^{r(r-1)/2+1}D,\qquad
 \det D_3=-D.
 \label{iv:k22:eq:determinants}
\end{equation}
Here are the complete basis changes and their signs. Change the
domain of \(D_1\) by the block diagonal matrix of the \(B_i\),
whose determinant is one. Move its \(\mu_i\) columns to the
front, retaining the order of the other columns. This has
\(2r+3r(r-1)/2\) transpositions. The cap block on the
remaining columns is \(-I_{3r}\), and the exterior block on
the \(\mu_i\) is
\[
 L=\begin{pmatrix}
 n_1&\cdots&n_{r-1}&n_r\\
 m_1&&0&-m_r\\
 &\ddots&&\vdots\\
 0&&m_{r-1}&-m_r
 \end{pmatrix},\qquad
 \det L=(-1)^{r-1}D.
\]
For \(r=1\), this is the one-by-one matrix \((n_1)\).
Expansion along its first row gives the determinant formula for
all \(r\ge1\). Combining the permutation sign and
\(\det(-I_{3r})\) proves the first identity in
\eqref{iv:k22:eq:determinants}.

For \(D_3\), use the determinant-one changes
\(\bigwedge^3B_i\). The cap row is minus the coordinate
\(a_ib_i\kappa_i\). Moving those \(r\) columns to the end
again has \(2r+3r(r-1)/2\) transpositions. The remaining
exterior columns are
\[
 \begin{aligned}
 a_ib_i\mu_i&\longmapsto m_i(ab\alpha)_i+n_i z,\\
 a_i\mu_i\kappa_i&\longmapsto
       -s_i\lambda_{bi}(ab\alpha)_i+r_i\lambda_{bi}z
          +(a\alpha\gamma)_i,\\
 b_i\mu_i\kappa_i&\longmapsto
        s_i\lambda_{ai}(ab\alpha)_i-r_i\lambda_{ai}z
          +(b\alpha\gamma)_i.
 \end{aligned}
\]
Grouping the three types of columns has
\(3r(r-1)/2\) transpositions and leaves the diagonal blocks
\(L,I_r,I_r\). With the cap block \(-I_r\), the total
sign gives \(\det D_3=-D\). Every basis change has the
inverse permutation followed by \(B_i^{-1}\) or its exterior
cube. These calculations hold also at \(D=0\).

In particular, for the printed one-cap matrices
\(\det D_1=\det D_3=-1\) and \(D=1\).
For all order-one sites with \(\sum_i n_i=\pm1\),
\(D_1,D_3\) are unimodular. The degree-two presentation is
zero and the square \(D_2\) is unimodular. The incidence
map \(D_0\) is injective with cokernel \(\mathbb Z\), while
\(D_4=(I_{r-1}\mid-\mathbf1)\) is surjective with primitive
kernel \(\mathbb Z\). The full Mayer--Vietoris sequence
therefore gives \(H_*(Y;\mathbb Z)=H_*(S^5;\mathbb Z)\)
for every stated order-one sphere datum.

\item Let \(S^\circ\) be the source with the chosen regular
fibres removed. Its elliptic-fibre loops vanish. To see this in
the same source, cut the punctured base along paths to every
singular value and use the section. Van Kampen presents its
group by the elliptic lattice, the surviving base meridians and
the local fibre relations. For the full rational source the
same local relations kill the elliptic lattice: the section
kills the base generators, and \(\pi_1(S)=0\). Removing
regular fibres leaves all these local relations in place and
introduces only the base meridians. Hence the section identifies
\(\pi_1(S^\circ)\) with the free base group having relation
\(\alpha_1\cdots\alpha_r=1\).
Translation covers the identity of that base, so its induced
map on this group is the identity. The source mapping torus
therefore has
\[
 \pi_1(V)=\langle\alpha_1,\ldots,\alpha_r,\gamma\mid
       \alpha_1\cdots\alpha_r=1,
       [\alpha_i,\gamma]=1\rangle.
\]
The cap inclusion is the surjective map \(Q_i\), with primitive
kernel \(\mu_i\). Thus van Kampen imposes the meridian
relation, while both source generators already vanish in the
exterior. For \(m_i=1\) it becomes
\(\alpha_i\gamma^{n_i}=1\), and substitution gives
\[
 \pi_1(Y)=\mathbb Z/|\sum_i n_i|,
\]
with \(\mathbb Z\) when the sum is zero. Its triviality is
exactly \(|\sum_i n_i|=1\). With no removed or replaced
tube the orbit is \(W\), whose groups above include
\(H_2(W)=\mathbb Z[O]\) and \(\pi_1(W)=\mathbb Z\gamma\).

\item \textbf{Hopf filling and the six-dimensional manifold.}
\phantomsection\label{iv:k22:part:hopf-filling}
For the order-one data with \(\sum_i n_i=\pm1\), the orbit
is a simply connected integral homology five-sphere.
Hurewicz and Whitehead identify its homotopy type, and
\(\Theta_5=0\) identifies its oriented smooth type with
\(S^5\); the precise classification used here is
\cite[order table, p.~504; Smale comparison, p.~505]{KervaireMilnor1963}.
Let \(\Sigma\) denote the fixed sphere in the index-one cusp
charts. Those full charts are
\eqref{iv:k10:eq:fixed-charts}, with the four nonzero units of
the present source, and their displayed inverse maps apply.
They give its normal bundle \(\mathcal O(-1)\oplus\mathcal O(-1)\)
and weights \((-1,+1)\). The circle is free off \(\Sigma\):
on the ordinary piece and each primitive smooth cap a nonzero
suspension iterate changes norm strictly, and the two cusp
charts have a weight-one nonzero coordinate away from their
fixed axes.

Conjugating the negative-weight coordinate gives the positive
unitary bundle \(\mathcal O(1)\oplus\mathcal O(-1)\).
Its clutch \(\operatorname{diag}(e^{i\phi},e^{-i\phi})\)
bounds the \(SU(2)\) disc with coordinates
\((a,b)=(\sin\rho\,e^{i\phi},\cos\rho)\),
\(0\le\rho\le\pi/2\), and the centre is joined to the
identity by a constant-in-\(\phi\) path. Near the centre use
\(\rho e^{i\phi}\), and near the boundary use
\((\cos\rho,\phi)\); these give its smooth disc structure.
This is the normal trivialization of \cref{night:P3F.7}, and
it gives the actual tube \(\Sigma\times D^4\), quotient
tube \(\Sigma\times D^3\), and product Hopf boundary map.
For the positive meridian of the dual line \(U\), the
physical line \(M\) has Euler number \(-1\); the explicit
dual map at the start changes it to \(+1\).

Put \(P=Y\setminus\operatorname{int}\nu\Sigma\).
Alexander duality gives \(H^*(P;\mathbb Z)=H^*(S^2;\mathbb Z)\).
Every loop in \(P\) bounds a disc in \(Y\), and general
position makes this disc disjoint from \(\Sigma\), since
\(2+2<5\). Thus \(\pi_1(P)=0\). The normal meridian
sphere represents the primitive degree-two generator. The
physical Euler value \(-1\) makes the connecting map
\(\pi_2(P)\to\pi_1(S^1)\) onto, and the circle Gysin
sequence gives
\(\pi_1(E)=0\), \(H_*(E;\mathbb Z)=H_*(S^3;\mathbb Z)\)
for the actual circle bundle \(E\to P\).

The full manifold is
\(X=E\cup_{\Sigma\times S^3}(\Sigma\times D^4)\).
Orient the degree-three generator of \(E\) by the normal
Hopf preimage. Its Mayer--Vietoris maps are
\((1,-1)^t\) in degree zero, \((-1)\) in degree two,
\((1)\) in degree three, and zero from \(\mathbb Z\)
in degree five. All remaining groups are zero. Consequently
\(H_*(X;\mathbb Z)=H_*(S^6;\mathbb Z)\), and van Kampen
gives \(\pi_1(X)=0\). The table of
\(\Theta_n/bP_{n+1}\) and Theorem~5.1 in
\cite[p.~512]{KervaireMilnor1963} give
\(\Theta_6/bP_7=0\) and \(bP_7=0\). Thus the actual
oriented smooth manifold is the standard \(S^6\).
All integral delta collar coefficients retain the same primitive
Hopf meridian. Since \(H^2(P)=\mathbb Z\) is detected by it,
the preceding circle-bundle and fixed-tube maps apply to every
such coefficient.

For a sphere member in the broader primitive-cap family, the
normal-link and relative Thom map of \cref{night:P3K.13} give
\(H_2(Y;\mathbb Z)=0\) and \(\pi_1(Y)=0\). The square
\(D_1\) is therefore surjective and has zero kernel, and
\eqref{iv:k22:eq:P3K.22.1} forces every \(m_i=1\).
The fundamental-group presentation then forces
\(|\sum_i n_i|=1\). This proves both directions of the
stated smooth-cap sphere criterion.

\item \textbf{The degree-one page and physical return.}
\phantomsection\label{iv:k22:part:page-index}
For the one-site positive-gamma construction the marked orbit
base is the ordinary Hopf \(S^3\). Its two unit sections satisfy
\(s_\infty=e^{-i\arg t}s_0\), so the fibre coordinates satisfy
\(\theta_\infty=\theta_0+\arg t\). This is the annular
clutch already printed above, including its inverse.
Choose a nearby regular binding value \(t_*\) and the unitary
matrix
\[
 U=\frac1{\sqrt{1+|t_*|^2}}
   \begin{pmatrix}1&-\overline{t_*}\\t_*&1\end{pmatrix},
 \qquad U^{-1}=U^*.
\]
The smooth hemisphere page is
\(U(\sin\rho e^{i\phi},\cos\rho)\), with the same centre
and boundary collar coordinates just specified. On its interior
put \(z=\sin\rho e^{i\phi}\) and
\(w=z/\sqrt{1-|z|^2}\). The exact base map and inverse are
\[
 t=\frac{t_*w+1}{w-\overline{t_*}},\qquad
 w=\frac{1+t\overline{t_*}}{t-t_*},\qquad
 z=\frac{w}{\sqrt{1+|w|^2}}.
\]
At a pole use their homogeneous values. The radial map has
positive real Jacobian \((1-|z|^2)^{-2}\), and the fractional
linear map is holomorphic. A truncated page therefore projects
by an orientation-preserving diffeomorphism onto the source
base with a regular disc removed, as in
\eqref{iv:k10:eq:Hopf-page}. Its elliptic pullback map is
\((z,p)\mapsto p\), with inverse obtained by these formulas
at \(t=\pi(p)\), followed by the affine-origin maps below.

The fixed sphere has gamma image in an arbitrarily short arc
by \hyperref[iv:f9:part:fixed-graph]{the relative cusp product}.
Choose the page phase outside that arc. The page then misses
\(\Sigma\), so the physical circle restricts to a principal
circle bundle on it. On its base \(C^\circ\), match the local
affine origins by the free-meridian construction of
\cref{night:P3F.10}. Every singular meridian is an independent
free generator because the boundary word is not imposed; the
restriction of lattice cocycles to the sum of the local
coinvariants is onto. Hence \(H^2(C^\circ,j_*\Lambda)=0\).
The sheaf of smooth Lie-algebra sections is fine, so the
translation cocycle has a trivializing cochain. The possible
finite component groups at the reducible fibres are supported
at isolated points and have zero first cohomology; their local
sections are the component translations already extended in
\hyperref[iv:k22:part:source]{the source proof}. Thus they
introduce no additional torsor obstruction. The cochain and its
negative give inverse affine translations through the full
source fillings, including the III and IV fibres.
The capped page is consequently the original rational source
\(S\). Write \(S_b^\circ=S\setminus\operatorname{int}\nu F_{t_*}\)
for this page after the identification; its boundary is the
regular \(T^3\).

The physical line has normalized fibrewise Picard point \(P_d\),
by the full lift \eqref{iv:k22:eq:line-lift}. Its comparison
with \(M\) is fixed at the source origin. Their overlap ratios
are constant on the compact connected fibres. At a reducible
fibre both lines have multidegree zero; the difference divisor
lies in the kernel of its connected intersection matrix and
is a whole-fibre divisor. The same holds at each irreducible
fibre. Thus the remaining line is pulled back from \(C^\circ\),
where it is topologically trivial. For a chosen nonzero section
\(\ell\) of that base line, the comparison and inverse are
\[
 L_\delta|_{S_b^\circ}\longrightarrow M|_{S_b^\circ},\quad
 v\otimes\ell\longmapsto v,
 \qquad v\longmapsto v\otimes\ell.
\]
These carry the complete boundary coefficient. Its boundary
Chern class is zero. Two relative lifts differ by \(\delta a\),
and the relative cup-product formula of \cref{night:P3F.10}
gives \(x\smile\delta a=(\delta a)^2=0\), so their squares
agree. The derivative comparison has identity translation
blocks, triangular shears and full diagonal line-unit factors.
Contract the off-diagonal blocks; for the remaining diagonal
unitary map \(g\),
\(\operatorname{tr}(g^{-1}dg)^3=\sum(i\,d\theta_j)^3=0\).
This identifies the relative Pontryagin pairing with that of
the regular product cap.

\item The rational source has
\(\chi(\mathcal O_S)=1\), signature \(-8\) and
\(p_1(S)=-24\). The section-height calculation gives
\(P_d\cdot O=(d-2)/2\), whence
\(M^2=-2-2(P_d\cdot O)=-d\). The real compression and
signed characteristic maps of \cref{night:P3K.6,night:P3K.7},
with the explicit dual and cap comparison above, give
\begin{equation}
 A_U=\frac{12M^2-p_1(S)}{24}=1-\frac d2,
 \qquad A_M=\frac d2-1=\frac{d-2}{2}.
 \label{iv:k22:eq:P3K.22.8}
\end{equation}
The full cocycle and closing square after
\eqref{iv:k22:eq:P3K.22.3} carry one positive scalar loop
to one positive inward gamma turn; the auxiliary source root
leaves the scalar parameter unchanged. Thus these are the
integers of the stated loops. The physical transfer in
\cref{night:P3K.68} sends them to
\(3,6,9,14\pmod{28}\) in the given orientation.
Their nonzero values give nonzero Eells--Kuiper invariants for
both spin structures of the forward mapping tori, by
\cref{night:P3F.24}. The product has zero such invariant,
so no diffeomorphism to \(S^1\times S^6\), in either
orientation, can preserve these invariants. This proves the
mapping-torus assertion as well as the source, cap and page
claims.

\end{enumerate}
\end{proof}

\begin{theorem}[The fixed-edge Cox flop]\hypertarget{tag-02U3}{}\label{night:P3K.23}
\StatementRecord{night:P3K.23}{false}{02U3}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.68}; \cite[Theorem 1.2, pp.~404--405, and Corollary 6.6, p.~422]{Haefliger1966}; \cite[Proposition 1, p.~3, and Lemma 3, pp.~6--8]{Krylov2004}; \cite[arXiv v1, equation (5), p.~6, Theorem 2, pp.~10--12, and Theorem 3, p.~13]{mapsKrylov03}}
\hypertarget{tag-01U2}{}\label{iv:correction:P3K.23}
\StatementRecord{iv:correction:P3K.23}{proved}{01U2}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.23}}
Consider one of the actual sphere families constructed above with a
semifree fixed curve \(F\simeq\mathbb P^1\), whose complex normal bundle
is \(\mathcal O(-1)\oplus\mathcal O(-1)\). Perform the toric flop of
this fixed edge in the periodic cusp model, retaining the actual
parameter clutch and all exterior gluings. Write the original positive
return's physical index and meridian-one dual pair as
\[
             A_M=-A_U,\qquad A_U=\frac{4k_U-\ell_U}{24},
\]
Its native right integer before the flop is
\(n=6A_M=-6A_U\). The positive return of the flopped family has oriented class
\begin{equation}
7A_M\pmod {28}
 \label{iv:k23:eq:K23.1}
\end{equation}
in the oriented convention of \cref{night:P3F.22}. The flopped curve has two
isolated circle fixed points. Formula \eqref{iv:k23:eq:K23.1} specifies its homotopy
sphere class; it does not assign a new Jin integer to that circle
action.

In particular, the four groups of primitive-source examples in
\cref{night:P3K.22} give the following flopped classes:

\begin{center}\small\begin{tabular}{c l l}\hline
\(d=1/h(G)\) & Original physical index \(A_M\) & Flopped class in \(\mathbb Z/28\) \\
\hline
\(8\) & \(3\) & \(21\) \\
\(14\) & \(6\) & \(14\) \\
\(20\) & \(9\) & \(7\) \\
\(30\) & \(14\) & \(14\) \\
\hline\end{tabular}\end{center}

The earlier degree-four OS47 example of physical index \(4\) gives class
\(0\). Every original zero-index example remains class zero after
this fixed-edge flop.
\end{theorem}

\begin{proof}\leavevmode\par
\paragraph{Physical and meridian lines.}
For the physical line \(M\) and its meridian-one dual \(U=M^{-1}\),
the \hyperref[iv:k68:part:hermitian-dual]{Hermitian fibre map}
and its inverse, in a nonzero frame, are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\xi e^*)=\xi^{-1}e.
\]
Under \(e'=ae\), the dual frame is \(e'^*=a^{-1}e^*\);
hence both formulas agree on overlaps and invert every full scalar gauge.
Put \(Q(a,b)=(\overline b,-\overline a)\) and
\(\varepsilon((a,b),(c,d))=ad-bc\). The associated-line map
\[
 \mathbb C Qv\longrightarrow(\mathbb Cv)^*,\quad
 z\longmapsto\varepsilon(z,\,\cdot\,),\qquad
 \varphi\longmapsto\varphi(v)Qv/\|v\|^2
\]
has the displayed inverse and sends \(Qv/\|v\|^2\) to \(D_M(v)\).
On unit spinors it sends \(Qv\) to the dual map.
The real-linear \(Q\), with inverse \(-Q\), commutes with every
\(SU(2)\) transition and extends over both spinor discs.
The \hyperref[iv:k68:part:physical-transfer]{oriented cap maps}
give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\).
Cancellation of their opposite product collars gives \(A_M=-A_U\).
Throughout the Hopf calculation, \(k_U,\ell_U\) are the
characteristic numbers of this meridian-one line.

\paragraph{The two local products and the parameter clutch.}
\phantomsection\label{iv:k23:part:products}
Apply \cref{iv:lemma:cox-hopf-action} to the common conifold
link \(K=(S^3_a\times S^3_c)/S^1\), with
\((a,c)\sim(e^{i\phi}a,e^{-i\phi}c)\) and the oriented
quaternion basis \((1,i,j,ij)\). In this application its
\(S^3\) coordinate \(q_H\) is denoted by \(q\), so the
coordinate dictionary in both directions is \(q=q_H\).
The two normal-sphere products are
\begin{equation}
u=a_0+j a_1,\quad v=c_0+j\overline{c_1},\quad
 q=uv,\quad h=u i u^{-1},\quad k=v^{-1} i v.
 \label{iv:k23:eq:K23.2}
\end{equation}
The first resolution uses \((h,q)=P_+[a,c]\) and the
second uses \((k,q)=P_-[a,c]\). Their inverse maps are
\cref{iv:cox:eq:hopf-inverses}, with
\(u=u_h,\ v=u_h^{-1}q\) or
\(v=u_k^{-1},\ u=qu_k\), respectively, followed by the
complex-coordinate inverse of the lemma. Its boundary map
and inverse become
\begin{equation}
\tau(h,q)=(q^{-1}h q,q),\qquad
 \tau^{-1}(k,q)=(qkq^{-1},q).
 \label{iv:k23:eq:K23.3}
\end{equation}
The fixed sphere is unknotted in the smooth six-sphere:
\cite[Theorem~1.2, pp.~404--405, and Corollary~6.6,
p.~422]{Haefliger1966} gives the zero embedding class at \(n=2,q=4\),
since \(2<2(4)-3\), and carries its concordance to an isotopy.
Its exterior is therefore the actual product
\(E=D^3_y\times S^3_q\), with its given boundary marking extended
by the normal framing. The ambient isotopy carries the standard
exterior to this one; its reverse supplies the inverse map. Two
oriented normal framings differ by \(S^2\to SO(4)\), whose class
vanishes in \(\pi_2SO(4)\), so the prescribed framing extends through
this comparison. The map \eqref{iv:k23:eq:K23.3} extends over this exterior:
\begin{equation}
T(y,q)=(q^{-1}yq,q),\qquad
 T^{-1}(y,q)=(q yq^{-1},q).
 \label{iv:k23:eq:K23.4}
\end{equation}
These are smooth also at \(y=0\). Thus replacing the local resolution
conjugates the exterior return by \(T\).

This comparison carries the parameter family through the
following application of \cref{iv:k40:eq:SF.8}. For
\(r,s\in\mathbb Z\), the local weight map and its inverse
on its image are
\[
 (r,s)\longmapsto(-r-s,0,r,s),\qquad
 (A_0,A_1,C_0,C_1)\longmapsto(C_0,C_1).
\]
Its total weight is \(S=0\). The half-angle factors are
\[
 a_\theta=e^{-i(r+s)\theta/2},\qquad
 b_\theta=e^{i(r-s)\theta/2},\qquad
 d_\theta=a_\theta,\quad e_\theta=a_\theta^{-1}.
\]
Thus the two boundary-product actions in that lemma read
\[
 (h,q)\longmapsto
 (a_\theta h a_\theta^{-1},a_\theta q b_\theta),\qquad
 (k,q)\longmapsto
 (b_\theta^{-1}k b_\theta,a_\theta q b_\theta).
\]
Their respective recovered-point inverses are
\[
 (h',q')\longmapsto
 (a_\theta^{-1}h'a_\theta,a_\theta^{-1}q'b_\theta^{-1}),\qquad
 (k',q')\longmapsto
 (b_\theta k'b_\theta^{-1},a_\theta^{-1}q'b_\theta^{-1}).
\]
The equivariance and all-jet parameter seam are the
conclusions of \cref{iv:lemma:cox-hopf-action} under this
integer substitution. At \(2\pi\), both scalar factors
have the same central sign \((-1)^{r+s}\).
Therefore the comparison of the two local family products is the
same map \(\tau\), independent of the parameter angle. The period
reindexing acts on the periodic collection of common conifold cells.
That collection has trivial cell stabilizer; choose one quotient
representative and extend every chart change equivariantly to its
translates. Extracting the integer winding from each bounded
nonzero toric unit leaves a logarithm on this representative. Contract
its positive modulus and its remaining logarithm in both resolution
charts at once, transporting the truncation collars by the resulting
common conifold isotopy. The integer winding is exactly the Cox
action just displayed. This retains the actual exterior
identifications, including their bounded units and the common central
endpoint of each odd Cox loop.

\paragraph{Relative generators and conjugation.}
\phantomsection\label{iv:k23:part:generators}
Choose a smooth degree-one map
\(\zeta:(D^3,S^2)\to(S^3,1)\), constant on a boundary collar,
which is equivariant for quaternionic conjugation and commutes
with \(y\). Explicitly one can use
\[
 \zeta(y)=\cos\phi(|y|)-\sin\phi(|y|)\frac{y}{|y|},
\]
where \(\phi\) decreases from \(\pi\) to zero, has the smooth odd
radial expansion at zero, and is flat near the boundary. Define
\begin{equation}
L(y,q)=(y,\zeta(y)q),\qquad R(y,q)=(y,q\zeta(y)).
 \label{iv:k23:eq:K23.5}
\end{equation}
Their inverses multiply by \(\zeta(y)^{-1}\) on the same respective
sides. They commute and extend over \(D^3\times D^4\) by these
quaternion multiplications and their inverses. Their induced six-sphere classes are therefore zero.
They represent the left and right generators of
\(\pi_3SO(4)=\mathbb Z^2\). Extension by the identity to the double
injects the relative pseudo-isotopy group into the doubled group;
Krylov's Proposition 1 and Lemma 3 give, in this dimension, the
relative group \(\Theta _7\oplus\mathbb Z^2\)
\cite[Proposition~1, p.~3, and Lemma~3, pp.~6--8]{Krylov2004}.
Here the factor exchange \((y,q)\mapsto(q,y)\), with its inverse
\((q,y)\mapsto(y,q)\), identifies our exterior with \(S^3\times D^3\).
Pseudo-isotopy is sufficient here, since extending
the resulting collar gives the same oriented sphere gluing.

On the double write
\phantomsection\label{iv:k23:part:conjugation}
\[
 {\cal A}(s,t)=(tst^{-1},t),\quad
 {\cal B}(s,t)=(s,sts^{-1}),\quad
 {\cal C}=[{\cal A},{\cal B}].
\]
Krylov's Theorems 2--3 establish centrality and order \(28\) of
\({\cal C}\), and the relation
\({\cal A}Y=Y{\cal A}{\cal B}\), where \(Y(s,t)=(s,st)\)
\cite[arXiv v1, equation~(5), p.~6, Theorem~2,
pp.~10--12, and Theorem~3, p.~13]{mapsKrylov03}.
For these primary generators the coordinate map is exactly
\((s,t)=(s,q)\), with inverse \((s,q)\mapsto(s,t=q)\).
The first sphere is the double of the marked \(D^3_y\).
On the marked half, write \(y=av\), \(a=|y|\), and use
\[
 s=-\cos(\pi a/2)-v\sin(\pi a/2).
\]
On the other half use \(s=\cos(\pi a/2)-v\sin(\pi a/2)\).
These agree at \(a=1\). The inverse radius is
\(a=2\arccos(-\operatorname{Re}s)/\pi\) on the marked half and
\(a=2\arccos(\operatorname{Re}s)/\pi\) on the other, with
\(v=-\operatorname{Im}s/|\operatorname{Im}s|\); the polar formulas
extend smoothly over both centres. Both maps commute with quaternionic
conjugation. In the global polar coordinate \(s=\cos r+w\sin r\),
the extension of \(L\) by the identity acts on the second factor
by \(c(s)=\cos F_0(r)+w\sin F_0(r)\), where
\[
 F_0(r)=0\quad(0\leq r\leq\pi/2),\qquad
 F_0(r)=\phi\bigl(2(\pi-r)/\pi\bigr)
       \quad(\pi/2\leq r\leq\pi).
\]
Its endpoint expansions are those of \(\zeta\).
The functions \(F_t(r)=(1-t)F_0(r)+tr\) give smooth maps \(c_t\)
from \(c\) to the identity map \(s\mapsto s\). Thus
\((s,q)\mapsto(s,c_t(s)q)\), with inverse
\((s,q')\mapsto(s,c_t(s)^{-1}q')\), carries the doubled \(L\)
to \(Y\); right multiplication gives the same comparison for \(R\).
The radial polar identification is equivariant for quaternionic
conjugation, so the doubled \(T\) is \(\mathcal A^{-1}\).
In the resulting marked isotopy classes
\[
       T={\cal A}^{-1},\qquad L=Y,\qquad
       R=Y{\cal B}^{-1}.
\]
The first identity below also follows by literal substitution in
\crefrange{iv:k23:eq:K23.4}{iv:k23:eq:K23.5}; the second then follows from the displayed central
relation:
\[
 TLT^{-1}=R,\qquad
 TRT^{-1}=L^{-1}R^2{\cal C}.
\]
Consequently
\begin{equation}
T(L^mR^n{\cal C}^s)T^{-1}
       =L^{-n}R^{m+2n}{\cal C}^{s+n}.
 \label{iv:k23:eq:K23.6}
\end{equation}
The inverse coordinate map is
\[
 (m',n',s')\longmapsto(n'+2m',-m',s'+m'),
\]
with the central coordinate in \(\mathbb Z/28\).
All maps on the left are relative to the boundary. The injection
just cited retains this equality in the relative group. Transport
of a supporting oriented disc shows that \(T\) fixes the central
disc-supported subgroup.

\paragraph{The integer coefficient from the Hopf quotient.}
\phantomsection\label{iv:k23:part:marked-hopf-clutch}
The orientations in \eqref{iv:k23:eq:K23.2} are essential. At \(a_1=x+iy=0\),
the derivatives of \(h\) are \((-2k,-2j)\), so \(h\) reverses the
complex curve orientation. At \(u=1\),
\[
 q=\Re c_0+i\Im c_0+j\Re c_1+k\Im c_1
\]
preserves the complex normal orientation. Thus the complex
orientation of the exterior is \(D^3_y\times S^3_q\).
For the second resolution the derivatives of \(k\) are \((2k,-2j)\);
its base preserves and its normal coordinate reverses the respective
complex orientations. Its exterior has the same product orientation.

The physical delta action is \(q\mapsto q e^{-i\theta}\), with
Hopf quotient \(z=q i q^{-1}\). At \(q=1\), its circle vector is
\(-i\), and the quotient derivatives in the \(j,k\) directions are
\(-2k,2j\). Hence
\begin{equation}
[S^3_q]=-[S^1_\delta][S^2_z],\qquad
 [E]=[S^1_\delta][D^3_y][S^2_z].
 \label{iv:k23:eq:K23.7}
\end{equation}
The closed conifold quotient therefore has orientation
\(S^3_y\times S^2_z\), equivalently \(S^2_z\times S^3_y\).

Let \(t\) be the relative variation of the actual exterior return in
this product. The integral circle Gysin argument can be made
explicit. Put \(P=Y\setminus\operatorname{int}\nu F\), the orbit
complement before its conifold cap. On its physical mapping torus,
whose fourth cohomology vanishes, let \(\eta\)
be a connection for the meridian-one line \(U\), with \(d\eta=x\),
and take
\(d\beta=x^2\). The integral degree-three generator of the circle
total space is represented by
\(-\eta x+\pi^*\beta\); fibre integration and the meridian-one
condition fix its sign. Its boundary restriction in the complex
curve orientation is \(s+k_Uh_F\theta\):
Stokes gives \(k_{\rm phys}=-\int_{F\times S^1}\beta\), and the
physical mapping torus is the inverse of Jin's convention.
Since \(h=-h_F\), its restriction in \eqref{iv:k23:eq:K23.2} is
\begin{equation}
t=-k_U.
 \label{iv:k23:eq:K23.8}
\end{equation}
Equivalently, the boundary of a relative \(D^3\times[0,1]\) is
\(S^2\times[0,1]-D^3\times\{1\}+D^3\times\{0\}\), giving precisely
this variation coefficient. The integral Gysin sequence supplies
the integral class; choosing differential representatives does not
replace the integral assertion.

The generator \(L\) has variation \(+1\) and quotient
\((y,z)\mapsto(y,\operatorname{Ad}_{\zeta(y)}z)\). In Jin's
identification \((v,0)\sim(g(y)v,1)\), a connection is
\(A_\theta=-\theta\,dg\,g^{-1}\). With \(\omega=dg\,g^{-1}\),
\[
 F=-d\theta\,\omega+(\theta^2-\theta)\omega^2,\qquad
 \int_{S^3}\operatorname{tr}(\omega^3)
                      =-24\pi^2\deg g.
\]
The orientation is \(S^3\times S^1\), so direct integration gives
\(c_2=\deg g\) and \(p_1(\operatorname{ad}g)=-4\deg g\).
The vertical Euler class of this sphere bundle is \(2x\), and
the base \(S^3\times S^1\) has \(H^2=0\). Therefore
\[
                       (k_L,\ell_L)=(-1,-4).
\]
Composing the actual equivariant return with \(L^{-t}\) kills its
variation and gives
\begin{equation}
k_0=0,\qquad \ell_0=\ell_U-4k_U.
 \label{iv:k23:eq:K23.9}
\end{equation}
Additivity follows from the mapping-torus pair-of-pants bordism
carrying the actual Euler line.

Put \({\cal B}=LR^{-1}\). The relative class after \eqref{iv:k23:eq:K23.9} is
\({\cal B}^b{\cal C}^s\). Its double is the actual principal circle
bundle over the closed conifold mapping torus. Its tangent bundle
is the pullback of the quotient tangent bundle plus a trivial
line. Since \(H^2=\mathbb Zx\), \(H^4=\mathbb Z[y\theta]\), and
\(x^2=0\), the integral Gysin sequence makes the pullback on \(H^4\)
injective.

Represent \({\cal C}^s\) on a disc disjoint from
\(S^3_y\times\{q=1\}\). The representative
\({\cal B}^b{\cal C}^s\) fixes that sphere pointwise and has
normal clutch \(\operatorname{Ad}_{\zeta(y)^b}\) on
\(S^3_y\times S^1\). Its Pontryagin number is \(-4b\), by the
preceding connection calculation. The pullback of \([y\theta]\)
evaluates \(1\) on this cycle. This retains the actual marking:
an isotopy of representatives is the identity on an initial fibre,
and the possible \(x\theta\) ambiguity in a quotient degree-three
lift pulls back to zero. Thus
\begin{equation}
\ell_U-4k_U=-4b,\qquad b=6A_U,\qquad n=-6A_U=6A_M.
 \label{iv:k23:eq:K23.10}
\end{equation}
Here \(n\) is the \(R\)-exponent after rewriting the original
relative class in \(L,R\). This calculation uses the actual Hopf
quotient before the flop; it makes no corresponding quotient claim
after the fixed curve has become two isolated points.

\paragraph{The oriented central plumbing.}
\phantomsection\label{iv:k23:part:central-sign}
Let \(\Sigma_f\) denote \(D^4_s\times S^3_t\) glued to
\(S^3_s\times D^4_t\), right coordinate equal to \(f\) of the left
coordinate, with the orientations from
\(\partial(D^4_s\times D^4_t)\). Take three products
\(D_i=D^4_s\times D^4_t\), with orientations \(+,-,+\).
Glue their faces by
\[
 (s_1,t_1)\longmapsto(s_2,t_2)
       =(s_1,s_1t_1s_1^{-1}),\qquad
 (s_2,t_2)\longmapsto(s_3,t_3)
       =(t_2^{-1}s_2t_2,t_2).
\]
The first is on the \(S^3_s\times D^4_t\) faces, the second on the
\(D^4_s\times S^3_t\) faces. Their coordinate orientations agree,
while the adjacent eight-ball signs differ, as required for oriented
gluing. After rounding, the two remaining faces have boundary word
\({\cal A}^{-1}{\cal B}\). The map \({\cal A}\) extends the left
face and \({\cal B}^{-1}\) the right face, so the oriented boundary is
\[
 \Sigma_{{\cal B}^{-1}{\cal A}^{-1}{\cal B}{\cal A}}
                       =\Sigma_{{\cal C}^{-1}}.
\]

Orient the first zero-section sphere by \(ds\) in \(D_1\) and
\(-ds\) in \(D_2\), and the second by \(dt\) in \(D_2\) and
\(-dt\) in \(D_3\). At their unique intersection in \(D_2\) their
concatenated orientation is \(-ds\,dt\), the ambient orientation.
Each normal clutch fixes a real line. Thus
\[
 Q=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad \sigma(W)=0.
\]
The normal clutches are \(\operatorname{Ad}_s\) and
\(\operatorname{Ad}_{t^{-1}}\). Their normal orientations on their
two hemispheres are respectively \(dt\) and \(-ds\).
Quaternionic conjugation reverses the four-plane orientation and
commutes with every adjoint action, so this second normal-frame
orientation introduces no extra Pontryagin sign. The two
Pontryagin evaluations are \((p,-p)\), with \(|p|=4\).
The eight-manifold has only two four-handles besides its zero-handle;
in particular it is spin. Its unimodular intersection form gives
\[
 p_1^2=(p,-p)Q^{-1}(p,-p)^{\mathsf T}=-32.
\]
The spin Eells--Kuiper formula consequently gives
\begin{equation}
\mu(\Sigma_{{\cal C}^{-1}})=-\frac1{28},\qquad
 \mu(\Sigma_{\cal C})=+\frac1{28}.
 \label{iv:k23:eq:K23.11}
\end{equation}

The physical comparison uses the explicit cap maps of
\cref{night:P3K.68}, with the oppositely oriented \(y\)-ball
implemented by the reflection
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
For \(\mathscr L=D^4_y\times S^3_q\) and
\(\mathscr R=S^3_y\times D^4_q\), with first-to-second clutch \(F\),
the physical pieces are \(-\mathscr R,-\mathscr L\).
Writing \(\mathscr L\) first changes the arrow to \(F^{-1}\), hence
\(\lambda_M(F)=-\Sigma_{F^{-1}}\).
A disc-supported clutch and its inverse bound the cylinder obtained
by cancelling their opposite product collars, so
\(\Sigma_{F^{-1}}=-\Sigma_F\). Therefore
\(\lambda_M(\mathcal C)=\Sigma_{\mathcal C}\) with the positive
value in \eqref{iv:k23:eq:K23.11}. This fixes the central generator independently
of the dual Euler line used in the characteristic calculation.

Finally \(L\) and \(R\) extend the seven-disc, so the central exponent
of the original relative class is its actual physical class \(A_M\bmod28\).
Equation \eqref{iv:k23:eq:K23.6} adds \(n\) to that exponent, and \eqref{iv:k23:eq:K23.10} gives
\(n=6A_M\). This proves \eqref{iv:k23:eq:K23.1} and the displayed examples.

The local orientation matrices, universal clutch integral and central
plumbing arithmetic are checked by the programs in
\cref{iv:programs}. Their scope is these exact algebraic steps;
the source, circle, collar and gluing maps are the constructions above.

\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Reduced type III scalar returns]\hypertarget{tag-02U4}{}\label{night:P3K.24}
\StatementRecord{night:P3K.24}{false}{02U4}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.5}, \SeriesRef{night:P3K.6}, \SeriesRef{night:P3K.7}}
\hypertarget{tag-01U3}{}\label{iv:correction:P3K.24}
\StatementRecord{iv:correction:P3K.24}{proved}{01U3}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.24}}
For the family of \cref{night:P3F.37}, put $m=4l+3$, $l\in\mathbb Z_{\ge0}$, and use
the parameter $\lambda=r^m$. Its positive $r$-return
satisfies
\begin{equation}
 A_M(\Phi)=3l+2,\qquad
 \mu(\Sigma_\Phi)=\frac{3l+2}{28}\pmod{\mathbb Z},
 \qquad [\Phi]=3l+2\pmod{28}.
\label{iv:k24:eq:1}
\end{equation}
The same construction and formula hold for the explicit source
$y^2=x^3+tx-t$, $G=(1,1)$, with fibres III*$+$II$+I_1$,
using its $I_1$ as the sole simple whole-fibre zero. For every
integer $l_0\ge0$, the families with $l_0\le l\le l_0+27$
realize all oriented classes in $\Theta_7$ for either source. For a nonzero residue its mapping
torus is not diffeomorphic to $S^1\times S^6$.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\arabic*.]
\item \textbf{The physical and meridian lines.}
The meridian-one graph line is \(U=M^{-1}\): the fibre map
\(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\), with the
Hermitian form linear in its second argument, satisfies
\(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\).
In a nonzero local frame it is \(ze\mapsto z^{-1}e^*\),
with inverse \(we^*\mapsto w^{-1}e\).
Its \(SU(2)\)-equivariant spinor extension is
\(Q(a,b)=(\overline b,-\overline a)\), with inverse \(-Q\).
The first-to-second cap maps in \cref{night:P3K.68} give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\); cancelling the opposite
product collars gives \(A_M=-A_U\). We use the
intermediate meridian-one number \(A_U=(4k_U-\ell_U)/24\)
and its physical return \(A_M=-A_U\) throughout this calculation.

\item \par\medskip\noindent\textbf{Physical characters and the closing arrow.}
\phantomsection\label{iv:k24:part:scalar-closing}
First use the source of \cref{night:P3F.37}. Write $t_c$ for the selected cusp,
$q=t-t_c$, $s=\log q/(2\pi i)$, and $v=\log r/(2\pi i)$.
Use the physical source Abel coordinate $a=\zeta_1$ and the
physical line character $V=e^{2\pi i\zeta_2}$. Let $g(q)$
be the holomorphic Tate logarithm of $+G$, and let $C(q)$ be
the bounded unit logarithm in the linearization. The maps
are
\[
 \begin{aligned}
 B(a,V)&=(a-g,e^{2\pi iC}qr^mV),\\
 B^{-1}(a,V)&=(a+g,e^{-2\pi iC}q^{-1}r^{-m}V).
 \end{aligned}
\]
Thus the positive outward suspension loop is the period
\begin{equation}
 \gamma_{\rm out}=\binom{g}{-C-s-mv},\qquad
 \delta=\binom01.
\label{iv:k24:eq:2}
\end{equation}
Delta is positive physical scalar rotation. In particular the
period \eqref{iv:k24:eq:2} is $B^{-1}$, the same outward loop as in the
cap meridian and the Seifert marking. Its inverse is the displayed map $B$.

\item At the additive cap put \(\nu=1/t=(q+t_c)^{-1}\),
with inverse \(q=\nu^{-1}-t_c\), and put
\(\omega=\log\nu/(2\pi i)\). Write \(\alpha\)
for the positive meridian of \(\nu\). The annular arrow in \cref{night:P3F.37} is
$F_c:\text{ordinary}\to\text{cap}$, where
$c=\log\lambda/(2\pi i)$. Its Lie translation satisfies
$g_c(\omega+1)=Dg_c(\omega)+a_c$, so its scalar variation
is $(c-c_0)\omega\delta/m$. The cap is identical at $c+m$.
Consequently the inverse closing is $F_c^{-1}F_{c+m}$, with
global multiplier
\[
 (t-t_c)^{-1}=\frac{\nu}{1-t_c\nu}.
\]
Its factor relative to the cap monomial \(\nu\) is the
full unit \((1-t_c\nu)^{-1}\), with reciprocal
\(1-t_c\nu\). Multiplication by that unit composed
with the cap monomial gives the global arrow. The positive parameter deck is the inverse:
\begin{equation}
              (v,\zeta)\longmapsto(v+1,\zeta+s\delta).
\label{iv:k24:eq:3}
\end{equation}
The inverse deck is $(v,\zeta)\mapsto(v-1,\zeta-s\delta)$.
The two composites fix both coordinates and every bounded coefficient.

\item On the auxiliary cusp cover $q=Q_0^{2m}$ take the extending origins
\[
 o(s,v)=\binom{-gs/m}{Cs/m+s^2/(2m)+sv},\qquad
 \sigma(s,v)=\binom{gv}{-Cv-m(v^2-v)/2}.
\]
Their exact differences are
\begin{equation}
 \begin{aligned}
 o(s,v+1)-o(s,v)&=s\delta,\\
 \sigma(s,v+1)-\sigma(s,v)&=s\delta+\gamma_{\rm out},\\
 o(s+2m,v)-o(s,v)&=-2\gamma_{\rm out}+2m\delta,\\
 \sigma(s+2m,v)-\sigma(s,v)&=0.
 \end{aligned}
\label{iv:k24:eq:4}
\end{equation}
The factor two in this auxiliary cover is necessary for these
particular origins: $m$ is odd, and the one-$m$ shift would
contain $m\delta/2$. Every discrepancy in \eqref{iv:k24:eq:4} is an
integral period. The cusp origin has bounded characters in $q$
and extends in the unimodular cusp charts. Subtracting $o$
removes the parameter deck on the ordinary collar. Explicitly, put
\[
 \xi=a+gs/m,\qquad
 W=e^{-2\pi i(Cs/m+s^2/(2m)+sv)}V.
\]
The inverse subtracts \(gs/m\) from \(\xi\) and multiplies
\(W\) by the reciprocal exponential. For fixed nonzero
\(q\), put \(\varrho(q)=q e^{2\pi iC(q)}\).
The suspension sends
\((\xi,W)\) to \((\xi-g,\varrho r^mW)\), with inverse
\((\xi',W')\mapsto(\xi'+g,\varrho^{-1}r^{-m}W')\).
Its chain charts and their overlap inverses are
\[
 X_i=W/r^i,\quad Y_i=r^{i+1}/W,\quad X_iY_i=r,
 \qquad W=r^iX_i=r^{i+1}/Y_i\quad(r\ne0).
\]
The suspension identifies chart \(i\) with chart \(i+m\)
by \((\xi,X_i,Y_i)\mapsto
(\xi-g,\varrho X_i,\varrho^{-1}Y_i)\).
Its inverse adds \(g\) and uses the reciprocal two factors.
These full nonzero coefficients extend over the chain at \(r=0\)
for each fixed nonzero \(q\). The other collar comparison
extends over \(q=0\) for each fixed nonzero \(r\).

\item Their difference and angular change are
\[
 F=\sigma-o=
 \binom{g(s/m+v)}{-C(s/m+v)-(s+mv)^2/(2m)+mv/2},
\]
\begin{equation}
 F(s,v+\theta)-F(s,v)
 =\theta\gamma_{\rm out}
          -\frac m2\theta(\theta-1)\delta.
\label{iv:k24:eq:5}
\end{equation}
The last term gives the endpoint-fixed unitary path
\(\exp[-\pi i m\theta(\theta-1)]\) on the parameter
interval. Its action on the circle quotient is the identity.
Write the full angular increment as \(\Xi_v(\theta)\).
Since \(\gamma_{\rm out}(v+\theta)=
\gamma_{\rm out}(v)-m\theta\delta\), its exact identities are
\begin{equation}
\begin{aligned}
 \Xi_v(\theta+\psi)&=\Xi_v(\theta)+\Xi_{v+\theta}(\psi),\\
 \Xi_{v+\theta}(-\theta)&=-\Xi_v(\theta),\\
 \Xi_v(\theta+1)-\Xi_v(\theta)&=\gamma_{\rm out}(v+\theta).
\end{aligned}
\label{iv:k24:eq:angular-cocycle}
\end{equation}
The last period acts by
\[
 (a,V)\longmapsto
 (a+g,q^{-1}e^{-2\pi i(C+m(v+\theta))}V),
\]
with inverse subtracting \(g\) and multiplying by
\(q e^{2\pi i(C+m(v+\theta))}\). Thus the complete
quotient maps and all coefficient derivatives agree under the
moving suspension seam. Under \(s\mapsto s+2m\),
\(\Xi_v(\theta)\) changes by \(-2m\theta\delta\).
The line transition therefore has winding \(-2m\), and
the positive \(r\)-loop makes one positive outward gamma turn.
The source cover leaves \(v\) unchanged.

\par\medskip\noindent\textbf{The Seifert space and page.}
The cap marking is
\[
 (z,u)\sim(\zeta_mz,u-1),\qquad \nu=z^m,
 \qquad u=m\gamma_{\rm out}-\arg(\nu)/(2\pi).
\]
Let $R(z)>0$ solve $R^2+|z|^2R^{2/m}=1$. The explicit map
\begin{equation}
 (z,u)\longmapsto
 (z_1,z_2)=
 \bigl(zR^{1/m}e^{2\pi iu/m},R e^{2\pi iu}\bigr)
\label{iv:k24:eq:6}
\end{equation}
maps the cap chart to the region \(z_2\ne0\) of the
weighted circle fibration on \(S^3\), with weights \((1,m)\).
The root and phase factors cancel under its indicated equivalence.
Conversely \(R=|z_2|\) and a real lift
\(u=\arg z_2/(2\pi)\) give
\(z=z_1R^{-1/m}e^{-2\pi iu/m}\).
Changing the lift by an integer gives the stated equivalence.
The complementary chart uses \(t\in\mathbb C\) and
\(\gamma\in\mathbb R/\mathbb Z\). Let \(\eta>0\) be
the unique solution of \(\eta^2+|t|^2\eta^{2m}=1\); its map is
\[
 (t,\gamma)\longmapsto
 (\eta e^{2\pi i\gamma},t\eta^m e^{2\pi im\gamma}).
\]
It covers \(z_1\ne0\), with inverse
\(t=z_2/z_1^m\), \(\gamma=\arg z_1/(2\pi)\).
On the overlap \(t=z^{-m}\) and
\(u=m\gamma-\arg(z^m)/(2\pi)\), exactly the cap marking.
The positive derivatives of both radius equations prove smooth
dependence, and these two chart maps and inverses cover \(S^3\).
Positive gamma rotation is
\((z_1,z_2)\mapsto(e^{2\pi i\theta}z_1,
e^{2\pi im\theta}z_2)\), with
\(\alpha\mapsto-h\), \(\gamma\mapsto mh\).

\item Choose a regular binding $t=t_*$ near, but distinct from,
$t_c$. Its positive Milnor function is $z_2-t_*z_1^m$.
The affine page $b-t_*a^m=1$ embeds by
$(a,b)\mapsto(\rho a,\rho^mb)$, where the unique positive
$\rho$ solves $\rho^2|a|^2+\rho^{2m}|b|^2=1$.
For a point of its image put
\(f=z_2-t_*z_1^m>0\). The inverse is
\(\rho=f^{1/m}\), \(a=z_1/\rho\), \(b=z_2/\rho^m\).
Near the binding use the inward coordinate \(f\ge0\) and
\(\phi=\arg z_1\). The page map there is
\[
 (f,\phi)\longmapsto
 (\beta e^{i\phi},t_*\beta^m e^{im\phi}+f),
\]
where \(\beta>0\) solves
\(\beta^2+|t_*\beta^m e^{im\phi}+f|^2=1\).
At \(f=0\) its derivative in \(\beta\) is
\(2\beta+2m|t_*|^2\beta^{2m-1}>0\).
The implicit-function theorem gives this smooth boundary collar;
its inverse reads the real Milnor function and \(\arg z_1\).
Its interior projection is exactly
\begin{equation}
                         t=t_*+a^{-m}.
\label{iv:k24:eq:7}
\end{equation}
The compactification is $\mathbb P^1_a$, branched to order
$m$ at $a=0$ over the additive cap and at $a=\infty$ over
the regular binding. Its open page $C^\circ$ is a disc with
one boundary circle. The chosen cusp and the other finite
critical values each have $m$ unramified preimages. The two branch values are the additive cap and the regular binding.

\par\medskip\noindent\textbf{The root slice, torsor and line.}
The cap orbit is the mapping torus of $a_0$ on
the resolved III source. In \eqref{iv:k24:eq:6} the page equation is
\[
 2\pi u+\arg(1-t_*z^m)=\varphi\pmod{2\pi}.
\]
On a small cap disc choose its real argument. The lifted
graphs are $u=u_0(z)+j$, $j\in\mathbb Z$, where
$u_0=\varphi/(2\pi)-\arg(1-t_*z^m)/(2\pi)$.
The map $A_r$ moves adjacent graphs and applies $a_0$ to
the source point. Every orbit has a unique representative
on $j=0$: $u_0(\zeta_mz)=u_0(z)$, so an $A_r^j$ equality
on that graph forces $j=0$. Thus
\[
                         p\longmapsto[p,u_0(z(p))]
\]
identifies the entire resolved III source with the page
near that core, including both components and their tangency
point. The representative map has inverse $[p,u_0+j]\mapsto a_0^jp$: the $j$-fold cap map subtracts $j$ from $u$.
On line vectors the same representative uses the full $A_r^j$.
Its stabilizer on the graph is zero. The delta
bundle on the graph is the norm circle of the line
$N=\mathcal O(2G'-O)$ with a smooth positive radius. Radial
normalization sends $v$ to $v/\|v\|$; its inverse multiplies
by that smooth positive graph radius.

\item The other finite page pieces are unramified source pullbacks.
At the cusp use \cref{night:P3F.9} relative to its gamma and source boundary
marking. The degree-$m$ page can avoid the short gamma arc of
the fixed-sphere compression exactly as in \cref{night:P3K.6}. This gives
an affine elliptic fibration over $C^\circ$, locally
translation-isomorphic to the minimal pullback under \eqref{iv:k24:eq:7}.

\item The comparison can fix the binding collar. In one sector of
the cover the three original nodal vanishing paths lift with
their source marking. Their primitive vanishing cycles span
the full elliptic lattice, by \cref{night:P3F.37}'s trace-modulo-$d^2$
argument. Thus the global lattice coinvariant group is zero.
For the period local system $\Lambda$ on the punctured page,
compact-support duality gives $H_c^2(\Lambda)=H_0(\Lambda)=0$.
The quotient $j_*\Lambda/j_!\Lambda$ is a finite skyscraper
sheaf with no $H^1$, so
\begin{equation}
             H^2(C^\circ,\partial C^\circ;j_*\Lambda)=0.
\label{iv:k24:eq:8}
\end{equation}
The smooth extending N\'eron translation sheaf has an identity
part with exponential kernel $j_*\Lambda$ and a fine
Lie-algebra sheaf. At III the identity group is additive;
the local exponential surjectivity follows from its derivative.
At a node it is the multiplicative exponential. Its component
quotient is the skyscraper $\mathbb Z/2$ at III, with zero
$H^1$ relative to the ordinary binding collar. Remove the
component cocycle by local component sections, lift the remainder
to the Lie bundle, remove its integral two-cocycle using \eqref{iv:k24:eq:8},
and solve the remaining Lie cocycle by a partition of unity
vanishing on that collar. For the resulting local section $b_i$ of the translation sheaf,
the maps are $p\mapsto p+b_i$ and $p\mapsto p-b_i$.
The solved cocycle makes them agree on overlaps, and $b_i=0$
on the binding collar. Their extensions over III are the
extending source translations.

\item For the line comparison use the rigidified Picard map before
pulling back by these smooth translations. On a holomorphic
translation chart form $\operatorname{Hom}(N,T^*N)$ using
the universal extending source translation $T$. Its restriction
to each compact fibre is trivial. On regular elliptic fibres
this is the degree-zero group law; on the III fibre $N$ is
trivial, as the doubling calculation below shows; on a node
the normalization's multiplicative translation preserves its
gluing unit. For the second source, the II fibre has normalization
coordinate $u$ translated by a constant: its cusp coordinate
$w=1/u$ changes to $w/(1+tw)$, preserving the first jet
classifying its degree-zero Picard line. Thus the fibre $H^0$
is always one-dimensional. Cohomology and base change makes
the direct image a line, and its evaluation is an isomorphism
on each fibre. Evaluation along $O$ rigidifies it and identifies
it with a base line. Pulling this isomorphism back along
the smooth translation gives a smooth, fibrewise holomorphic
line comparison. In a local frame its map is $v\mapsto u_i(p)v$;
the inverse over $p' = T(p)$ multiplies by $u_i(T^{-1}p')^{-1}$.
The rigidified evaluation glues these complete coefficients.

\item The page line consequently has Chern class that of
$P-O$, $P=2G'$, up to a base pullback. Its absolute base class
vanishes on $C^\circ$. Retaining the prescribed boundary
gauge can leave an integral relative class $nF$, whose square
and product with $M$ vanish because $F^2=FM=0$. On the marked
boundary $T^3$ the degree-zero line and its commuting
translation lift admit a flat representative, so the boundary
Chern class is zero. The relative cup-product calculation in
\cref{night:P3K.5} preserves the square for all these boundary gauges.

\par\medskip\noindent\textbf{Characteristic numbers and the signed Thom map.}
\phantomsection\label{iv:k24:part:page-index}
The compact pullback has one III and $3m$ nodal fibres.
Hence
\[
 \chi=\frac{m+1}{4}=l+1,\qquad \sigma=-8\chi.
\]
The pulled section $P=2G'$ has height $2m$, identity component
at III, and no other reducible-fibre contribution. Thus
\begin{equation}
 P\cdot O=m-\chi=3l+2,\qquad
 (P-O)^2=-2\chi-2P\cdot O=-2m.
\label{iv:k24:eq:9}
\end{equation}
These intersections have an explicit location. For \eqref{iv:f37:eq:1}
the doubling slope at $G'$ is $1/(2z^{3l+2})$, and the
zero-section parameter of $2G'$ is $2z^{3l+2}$ times a unit.
All $3l+2$ intersections occur at this cap. In particular the central
degree-zero line there is trivial, as used above.

\item The regular elliptic cap and the real compression cap of
\cref{night:P3K.6} have zero signature. The latter kills the nodal vanishing
cycle, and its $H^2$ restriction to the marked $T^3$ is
injective. Thus the page gives
\[
                 s_\delta=-2m,\qquad p_{\rm rel}=-24\chi.
\]
We use the physical orientation reversal and
the Thom meridian. With $V=\rho e^{i\phi}$ and positive
delta $\partial_\phi$, the complex orientation is
$\operatorname{or}(\text{source}_4)\wedge d\rho\wedge d\phi$.
The circle-first quotient therefore has
$\operatorname{or}(Y)=-\operatorname{or}(\text{source}_4)
\wedge d\log\rho$. In particular its identity with the
weighted positive-circle product reverses that product
orientation. We carry the normal meridian through the same
orientation comparison in the following fibre integration.

\item Let $\kappa$ be the sign in
$\partial V=\kappa E\times S^1_\theta$. The compression
has boundary $F-E$, so the glued trace has
$\partial X=\kappa F\times S^1_\theta$. In its outer collar,
\[
 \Omega_Z=\Omega_F\wedge\Omega_{\nu,\mathrm{Hopf}}
                  \wedge dr\wedge d\theta,
 \qquad
 \Omega_X=\kappa\Omega_F\wedge dr\wedge d\theta.
\]
The oriented normal sphere is consequently $\kappa$ times
the Hopf meridian, and the extended Euler class has
$\pi_*x=\kappa$. Put $\widehat x=\kappa x$ and
$e_v=2\widehat x-\pi^*b$. The framed graph section gives
$b|_V=-2\kappa c_1(M)$, with the same boundary
correction as \cref{night:P3K.5}. Therefore $b^2=4M_{\rm rel}^2$.
Fibre integration and both outer/Jin orientation reversals
of \cref{night:P3K.7} give
\begin{equation}
 A_U(\Phi)=\kappa\frac{3\langle b^2,[\bar X]\rangle
                   -\langle p_1(T\bar X),[\bar X]\rangle}{24}.
\label{iv:k24:eq:10}
\end{equation}
In the affine page the complex boundary of a large
$a$-disc is $+\arg a$. Formula \eqref{iv:k24:eq:6} identifies it with
outward gamma, and \eqref{iv:k24:eq:5} identifies the positive parameter
with that same outward gamma. Hence $\kappa=+1$. The
line, Thom sign and parameter loop are now all fixed. Equations
\eqref{iv:k24:eq:9}--\eqref{iv:k24:eq:10} give
\[
 A_U(\Phi)=\frac{12(-2m)+24\chi}{24}
        =\chi-m=-(3l+2),\qquad A_M=3l+2.
\]
The Hopf transfer in \cref{night:P3F.22} gives \eqref{iv:k24:eq:1}. For every integer $l_0\ge0$, the residue map
\[
 \{l_0,\ldots,l_0+27\}\longrightarrow\mathbb Z/28,
 \qquad l\longmapsto[3l+2]
\]
has inverse, for $a\in\{0,\ldots,27\}$,
\[
 a\longmapsto l_0+\bigl((19(a-2)-l_0)\bmod28\bigr),
\]
where the remainder lies in $\{0,\ldots,27\}$.
Indeed $3\cdot19=1+2\cdot28$ proves that the first
composite is $[a]$. The second composite has the same
residue as $l$ and lies in the same interval of 28 integers,
so it equals $l$. The mapping-torus assertion follows from
\cref{night:P3F.24}.

\par\medskip\noindent\textbf{The explicit III*$+$II$+I_1$ source.}
\phantomsection\label{iv:k24:part:alternative-source}
For $y^2=x^3+tx-t$ the discriminant is a nonzero constant
times $t^2(4t+27)$. At zero its coefficient orders are
$(1,1,2)$, giving II, and $-27/4$ gives $I_1$. At infinity, \(x_0=\nu^2x\), \(y_0=\nu^3y\), with inverse
\((t,x,y)=(\nu^{-1},\nu^{-2}x_0,\nu^{-3}y_0)\), give
\[
 y_0^2=x_0^3+\nu^3x_0-\nu^5,\qquad G=(\nu^2,\nu^3).
\]
giving III*. On \(x\ne1\), projection to \((x,y)\) has inverse
\((x,y)\mapsto(x,y,(y^2-x^3)/(x-1))\), proving rationality.
Its fourth good root is
\[
 \nu=w^4,\quad x_0=w^6\widehat x,\quad y_0=w^9\widehat y,
 \qquad \widehat y^2=\widehat x^3+\widehat x-w^2,
 \qquad G=(w^2,w^3).
\]
Division by \(w^6,w^9\) gives the inverse on \(w\ne0\).
The central marked point is \((0,0)\), the nonzero fixed
two-torsion point. Thus its \(E_7\) component has the same
marking as in \cref{night:P3F.37}. Since \(G\cdot O=0\), the height
formula gives \(h(G)=2-3/2=1/2\). For index \(d\) and
torsion order \(e\), the source discriminant gives
\(1=2(1/(2d^2))/e^2\), hence \(d=e=1\). In particular $2G\cdot O=0$ and
its Hom line for $Q=G$ is the whole-fibre line of degree one.
Use its sole $I_1$ as the zero. The reduced root is
\[
 Y^2=X^3+zX-z^{2l+3},\qquad
 G'=(z^{2l+2},z^{3l+3}).
\]
Here $\nu=z^m$, $x_0=z^{6l+4}X$, $y_0=z^{9l+6}Y$;
the inverse divides by these two powers on $z\ne0$.
The quadratic part is $Y^2-zX$; the same resolution,
deck, unique $m$-division, line norm and meridian construct its
III cap. The basis $O,F,E_7,G$ has the identical unimodular
Gram matrix and $TM=M-F$. The two vanishing cycles of its
II fibre meet once and generate the elliptic lattice.
This gives the source-complement simple connectivity and every
unchanged integral gluing map in \cref{night:P3F.37}. Thus this source too
gives the stated proper family of standard six-spheres.

\item Its page has one III, $m$ II and $m$ nodal fibres,
again of Euler number $3+3m$. The same lifted vanishing
relations prove \eqref{iv:k24:eq:8} relative to the binding. Its doubling
slope is $(1+3z^{4l+3})/(2z^{3l+2})$, with the same leading
zero-section parameter. The line square is $-2m$, the relative Pontryagin number is
$-24(l+1)$, and the same outward meridian gives $A_M=3l+2$.

\end{enumerate}
\end{proof}

\begin{theorem}[Primitive vertical fan returns]\hypertarget{tag-02U5}{}\label{night:P3K.25}\hypertarget{tag-01U4}{}\label{iv:correction:P3K.25}
\StatementRecord{night:P3K.25}{false}{02U5}{\SeriesRef{night:P3F.22}, \SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.17}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.64}}
\StatementRecord{iv:correction:P3K.25}{proved}{01U4}{\SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{iv:correction:P3K.22}, \SeriesRef{night:P3K.25}}

For each of the ten one-site primitive scalar families of
\cref{night:P3K.22}, take its one smooth order-one positive
\(\gamma\)-gluing of norm \(+1\), and keep
its marked source and line, positive physical circle, full
ordinary and cap clutches, and positive scalar loop of winding
\(J=1\). Write \(d=8,14,20,30\) for its height denominator.
For every \(n\in\mathbb Z\), the ordered periodic fan
\[
                  T_n=(e_2,(1,n),(1,n-1))
\]
gives the physical integer and oriented sphere class
\begin{equation}
 A_M(n)=\frac d2-1-\frac{n(n-1)}2,\qquad
 [\Sigma_n]=A_M(n)\pmod{28}.
 \label{iv:k25:eq:return}
\end{equation}
The ordered fan \((e_2,(1,-j),(1,-j-1))\) has
\(n=-j\), with inverse \(j=-n\), and hence physical
class \(d/2-1-j(j+1)/2\). The initial and reflected
fans \(T_0,T_1\), equivalently \(j=0,-1\), have the
same class. For OS45, the classes on \(T_0,T_2\) are
respectively three and two.

The square Cox bordism carries the common charged joint cap
and fixed-normal inner cap constructed below. Each of these
closed inner boundaries has characteristic pair
\((\langle x^3\rangle,\langle p_1x\rangle)=(0,0)\).
On \(T_n\), the full second outer \(C_1\) normal
comparison, after conjugating its negative-weight line, has
determinant winding \(2(n-1)\); the other outer branch is
the identity. In particular the initial \(T_0\) outer
determinant winds \(-2\). The source, period and line
maps specifying these inner and outer comparisons are the
maps in the proof.
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The square and its real master space.}
\phantomsection\label{iv:k25:part:square}
Take the horizontal edge from \(0\) to \(e_1\), whose
adjacent triangles have other vertices \(e_2,e_1-e_2\).
The ordered height-one rays are
\begin{equation}
 \begin{aligned}
 u_0&=(0,0,1),&u_4&=(1,0,1),\\
 u_1&=(1,-1,1),&u_2&=(0,1,1).
 \end{aligned}
 \label{iv:k25:eq:P3K.25.2}
\end{equation}
Their relation is \(u_0+u_4=u_1+u_2\). The lattice
map from the square of \cref{night:P3K.17} and its inverse are
\[
 L=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\qquad
 L^{-1}=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Both extend by the identity in height. They identify the
corresponding cone semigroups and face localizations, and
preserve the vertical physical direction.
In Cox order \((z_0,z_4,z_1,z_2)\), the auxiliary and
physical weights are \((1,1,-1,-1)\), \((-1,0,0,1)\).
The latter maps to \(u_2-u_0=e_2\). Every nonzero
two-circle minor is \(1\) or \(-1\). The auxiliary
circle is free away from the origin. The rank-two supports
have trivial two-torus stabilizer; the rank-one supports are
\((z_4,z_1)\) and \((z_0,z_2)\), with residual fixed
normal weights \((-1,+1)\). Thus the real seven-dimensional
master quotient and its rank-three Hopf normal charts are
the maps of \hyperref[iv:k17:part:master]{the real flop construction}.

\item The square torus characters and their inverse are
\begin{equation}
 (Z,V)\longmapsto(Z_{\rm loc},V_{\rm loc})=(Z,ZV),
 \qquad(Z_{\rm loc},V_{\rm loc})\longmapsto
             (Z_{\rm loc},Z_{\rm loc}^{-1}V_{\rm loc}).
 \label{iv:k25:eq:P3K.25.3}
\end{equation}
On the whole \(I_1\) source, the multidegree-zero line
frames of \cref{night:P3K.22} have periods
\begin{equation}
 \begin{aligned}
 h:(Z,V)&\longmapsto(qZ,\alpha(q)V),\\
 B_\lambda:(Z,V)&\longmapsto(g(q)Z,q\lambda\beta(q)V).
 \end{aligned}
 \label{iv:k25:eq:P3K.25.4}
\end{equation}
The nonzero units have parameter-independent logarithms;
\(g=e^{2\pi i\Gamma}\), \(\beta=e^{2\pi iC}\)
in \eqref{iv:k22:eq:P3K.22.3}. Their inverse periods are
\((Z,V)\mapsto(q^{-1}Z,\alpha^{-1}V)\) and
\((Z,V)\mapsto(g^{-1}Z,q^{-1}\lambda^{-1}\beta^{-1}V)\).
Conjugating by \eqref{iv:k25:eq:P3K.25.3} gives
\begin{equation}
 \begin{aligned}
 h:(Z_{\rm loc},V_{\rm loc})&\longmapsto
               (qZ_{\rm loc},q\alpha V_{\rm loc}),\\
 B_\lambda:(Z_{\rm loc},V_{\rm loc})&\longmapsto
               (gZ_{\rm loc},qg\beta\lambda V_{\rm loc}).
 \end{aligned}
 \label{iv:k25:eq:P3K.25.5}
\end{equation}
The inverse factors are reciprocal at the same \(q\).
The two integer period columns are \((1,1),(0,1)\), with
matrix and inverse
\[
 \begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
Thus a cell labelled \((i,j)\) has the unique period
coordinates \((i,j-i)\). Return a point in that cell
by \(h^{-i}B_\lambda^{-(j-i)}\); the inverse includes
the representative master chart and passes to the period
quotient. The square-diagonal tubes are disjoint and form
one free period orbit, so these are inverse maps between
their quotient and that one master chart.

\item The \(u_0u_4\) and \(u_1u_2\) diagonals are the
negative and positive moment faces, respectively, of the
master space in \cref{night:P3K.17}. Put
\(a=(z_0,z_4)\), \(c=(z_1,z_2)\) and
\(\mu=\|a\|^2-\|c\|^2\). For \(a\ne0\), its
complex quotient map is \((a,c)\mapsto([a],ac^t)\).
The inverse chooses a representative \(a\) and writes
each matrix column uniquely as \(c_j a\); changing
\(a\) by \(ta\) changes \(c\) by \(t^{-1}c\).
The negative face interchanges \(a,c\). On the common
rank-one matrix locus both resolution maps therefore give
the same matrix, with the same global torus characters.
The positive real factor for a prescribed moment value
\(\tau>0\) is
\[
 \rho^2=\frac{\tau+
 \sqrt{\tau^2+4\|a\|^2\|c\|^2}}{2\|a\|^2}.
\]
It is smooth also at \(c=0\), and its reciprocal
recovers the original complex representative. The negative
face uses the same formula with the two vectors interchanged.

\item \textbf{The scalar loop and its full Cox lift.}
\phantomsection\label{iv:k25:part:scalar}
The forward ordinary closing of
\cref{night:P3K.10,night:P3K.22} multiplies the physical
line by \(q^{-1}\); its inverse multiplies by \(q\).
Returning the shifted representative by \(B_\lambda\)
gives, in the local characters,
\begin{equation}
 (Z_{\rm loc},V_{\rm loc})\longmapsto
      (gZ_{\rm loc},g\beta\lambda V_{\rm loc}).
 \label{iv:k25:eq:P3K.25.6}
\end{equation}
Its inverse divides by those full two units. The Cox lift is
\begin{equation}
 \begin{aligned}
 z_0&\longmapsto(g^2\beta\lambda)^{-1}z_0,
 &z_4&\longmapsto z_4,\\
 z_1&\longmapsto gz_1,
 &z_2&\longmapsto g\beta\lambda z_2.
 \end{aligned}
 \label{iv:k25:eq:P3K.25.7}
\end{equation}
The inverse multipliers are
\((g^2\beta\lambda,1,g^{-1},(g\beta\lambda)^{-1})\).
Their products are one in either direction, so the base
monomial \(q=z_0z_4z_1z_2\) is unchanged and all units
in the inverse have the same argument. The ray matrix
sends their logarithms to \((\log g,\log(\beta\lambda),0)\),
which is precisely \eqref{iv:k25:eq:P3K.25.6} after
\eqref{iv:k25:eq:P3K.25.3}. The parameter character is
\((-1,0,0,1)\), the same physical delta action on both
fixed charts and both inner-cap ends.

\item On the covers \(s=\log q/(2\pi i)\),
\(v=\log\lambda/(2\pi i)\), the two full origins are
\[
 o=(-\Gamma s,-Cs-s^2/2-sv),\qquad
 \sigma=(\Gamma v,Cv+(v^2-v)/2).
\]
Their coordinate changes subtract these vectors; the
inverses add them. With
\(\gamma(s,v)=(\Gamma,C+s+v)\), \(\delta=(0,1)\),
their angular difference is
\begin{equation}
 \Xi_v(\theta)=(\sigma-o)(s,v+\theta)-(\sigma-o)(s,v)
       =\theta\gamma(s,v)+\tfrac12\theta(\theta-1)\delta.
 \label{iv:k25:eq:P3K.25.8}
\end{equation}
It has the exact composition, inverse and seam identities
\[
 \Xi_v(\theta+\eta)=\Xi_v(\theta)+\Xi_{v+\theta}(\eta),
 \qquad\Xi_{v+\theta}(-\theta)=-\Xi_v(\theta),
\]
\[
 \Xi_v(\theta+1)-\Xi_v(\theta)=\gamma(s,v+\theta).
\]
The last expression is the moving source-and-line period.
On the auxiliary source cover \(q=Q^2\), replacing
\(s\) by \(s+2\) changes \(\Xi\) by \(2\theta\delta\).
Its coefficient is \(e^{4\pi i\theta}\) on every
master chart and cap end. The one-step ordinary origin
changes by \(-\gamma-\delta/2\), as in
\eqref{iv:k22:eq:P3K.22.3}. These full identities, together
with the ordinary and cap closing maps in
\eqref{iv:k10:eq:closing-square}, specify the smooth seam
and its inverse with all parameter derivatives. The factor
\(e^{\pi i\theta(\theta-1)}\) is part of this cut-interval
map. The scalar parameter remains \(\lambda=e^{2\pi iv}\).

\item Follow each Cox unit map by its unique positive
auxiliary rescaling to the prescribed moment level. The
derivative of its moment equation with respect to
\(\log\rho\) is
\[
 2\rho^2\|a\|^2+2\rho^{-2}\|c\|^2>0
\]
away from the removed origin. The inverse first applies
the reciprocal Cox map and then the unique positive
rescaling to the same level. Uniqueness makes both
composites the identity. The maps commute with both
circles and preserve \(q\). Their images of the inner
and outer truncation faces, with their transported collars,
give the relative real bordism.
Contract each parameter-independent unit through its chosen
logarithm with an exterior cutoff. The inverse uses the
negative logarithm and the reverse transported collar map.
For a constant unit clutch \(G_0\), the map
\([x,t]\mapsto(G_0^t x,e^{2\pi it})\) has inverse
\((y,e^{2\pi it})\mapsto[G_0^{-t}y,t]\), with the
endpoint collars prescribed by the full closing above.
The remaining angular factor is the physical circle;
its induced map on the circle orbit and rank-three
normal quotient is the identity.

\item \textbf{The charged inner cap and its line.}
\phantomsection\label{iv:k25:part:inner-cap}
The inner face is \(\mathbb {CP}^3\), with orbit
\(S^2_A*S^2_B\). Its free-part physical line is
\begin{equation}
                 x=h_A-h_B.
 \label{iv:k25:eq:P3K.25.9}
\end{equation}
The exact join orbit and its two smooth inverses are
\hyperref[iv:k17:part:joint-cap]{the Hopf quotient maps}.
On the joint cap \((S^2_P\times I)\times S^2_Q\),
the endpoint maps are
\[
 F_0(P,Q)=(P,\iota Q),\qquad F_1(P,Q)=(Q,\iota P),
\]
with inverses \((A,B)\mapsto(A,\iota B)\) and
\((A,B)\mapsto(\iota B,A)\). Both pull the line to
\(p+q\). For a line \(\ell\subset\mathbb C^2\), put
\(K(a,b)=(\overline b,-\overline a)\). The line map
and inverse making this identification are
\[
 D_\ell:K\ell\longrightarrow\ell^*,\quad
 D_\ell(z)(w)=\det(z,w),\qquad
 D_\ell^{-1}(\varphi)=\frac{\varphi(v)}{\|v\|^2}Kv
       \quad(0\ne v\in\ell).
\]
The identity \(\det(Kv,v)=\|v\|^2\) proves both
compositions and independence of the chosen \(v\).
At the first end use \({\rm id}\otimes D_Q\);
at the second use \({\rm id}\otimes D_P\) and interchange
the two dual factors. Their inverses use the displayed
determinant inverses and reverse the interchange. They
preserve the unit-circle character in the transported
Hermitian metrics.

The closed correction is \(T_f(S^2\times S^2)\),
where \(f=F_1F_0^{-1}\) is
\(f(A,B)=(\iota B,\iota A)\) and
\(f^{-1}=f\). It preserves the oriented product
and \(h_A-h_B\). This notation leaves \(g(q)\) for
the source-period unit.
On the two overlap components the full maps
\eqref{iv:k25:eq:P3K.25.7}--\eqref{iv:k25:eq:P3K.25.8}
give \(\omega(\theta)\varphi_{1,0}\) and
\(\omega(\theta)\varphi_{2,0}\) with the same scalar.
Multiplication of the cap frame by \(\omega(\theta)^{-1}\)
removes both factors; its inverse multiplies by
\(\omega(\theta)\). This is a map of the cut bundles with
their full seams: after the source period identification,
the seam coefficient is \(\omega(\theta+1)\omega(\theta)^{-1}\).
Conjugating that coefficient by the two frame changes gives
\[
 \omega(\theta+1)^{-1}
   [\omega(\theta+1)\omega(\theta)^{-1}]\omega(\theta)=1.
\]
The full cocycle above gives this identity as an equality
of coefficient functions on the seam collars. The map and
inverse are therefore smooth there with every parameter
derivative. The resulting line and tangent Pontryagin
class pull back from the five-dimensional correction.
Their two degree-six characteristic pairings are zero.

\item The fixed part of the master bordism is
\[
 W_F=(S^2\times I)\setminus
                 (\mathring D^3\sqcup\mathring D^3).
\]
Its two Cox charts are the auxiliary quotients of the
supports \((z_4,z_1)\), \((z_0,z_2)\), and the
remaining part is the fixed-curve annulus. Their exact
invariant map and reciprocal chart inverses are given in
\hyperref[iv:k17:part:fixed-boundary]{the fixed-boundary construction}.
The boundary line charges are \(0,0,+h_A,-h_B\).
The zero charges follow from the two
\(\mathcal O(-1)\oplus\mathcal O(-1)\) endpoint
normal charts of weights \((-1,+1)\): conjugating the
negative summand gives determinant class \(-h+h=0\).
The lattice maps fixing \(e_2\) carry this adjacent-ray
relation with its inverse.

Fill the two original endpoint spheres by their conifold
three-balls and join the remaining two ends by the charged
cap. The full boundary maps give the oriented sphere
mapping torus \(B_F=T_\psi(S^2)\), with
\(\psi=\iota T\), \(\psi^{-1}=T^{-1}\iota\),
where \(T\) is product transport from the first to the
second complex boundary marking. Its degree is \(-1\),
since \(T^*(-h_B)=h_A\). Hence \(\deg\psi=1\).
Retain the normal clutch \(R:S^2\to SO(3)\) of these
same attachments, with
\((p,1,v)\sim(\psi(p),0,R(p)v)\).
The normal map in the cited construction is
\[
 [p,t,v]\longmapsto([p,t],H_t(p)v),\qquad
 ([p,t],w)\longmapsto[p,t,H_t(p)^{-1}w],
\]
where \(H_0=I,H_1=R\) and the homotopy is constant
near the endpoints. At the seam both expressions use
\(R(p)v\); thus these are inverse normal-bundle maps
including that first-circle clutch.

The full common cap gauge above transports this isolated
inner model through the parameter circle. Its base is
\(\bar X_{\rm in}=B_F\times S^1\), and its normal
sphere bundle is the product with \(S^2\) in the
displayed normal coordinates. Write \(z\) for the
positive physical meridian class and \(b_F\) for the
line class at a fixed normal point. The two restriction
maps in the product cohomology give
\[
 x=z+\operatorname{pr}_{B_F}^*b_F,\qquad
 z^2=b_F^2=0,\qquad p_1(T(B_F\times S^2\times S^1))=0.
\]
The equality \(b_F^2=0\) follows from \(\dim B_F=3\).
Thus both odd characteristic pairings vanish on this
inner normal-sphere boundary as well. The outer attachment
is the coefficient map in the next part.

\item \textbf{The full outer coefficient map.}
\phantomsection\label{iv:k25:part:outer}
Keep the periods in the general marked form
\(h=(\kappa qZ,\alpha V)\),
\(B=(gZ,q\eta V)\), \(\eta=\lambda\beta\).
The first outer branch comparison is the identity.
On the second branch the two complete native maps give
\[
 z_1=(g/\kappa)z_0,\qquad
 (N_1^-,N_1^+)=
 ((\eta/\alpha)N_0^-,\ \kappa\alpha/(g\eta)N_0^+).
\]
The inverse multiplies these three coordinates by
\((\kappa/g,\alpha/\eta,g\eta/(\kappa\alpha))\).
Their product is one, so \(q\) and every unit's argument
are preserved. Conjugating the negative-weight normal
coordinate is a self-inverse real map. In the resulting
positive complex normal structure the full determinant is
\[
            (\kappa/g)(\alpha/\overline\alpha)
                         (\overline\eta/\eta).
\]
These are precisely the maps of
\eqref{iv:k61:eq:SOC.4}--\eqref{iv:k61:eq:SOC.5}.
On the initial scalar loop the windings of
\((\kappa,\alpha,g,\eta)\) are \((0,0,0,1)\),
so the determinant degree is \(-2\). A nonvanishing
determinant on the fixed annulus would give a homotopy
between its endpoint loops. Their degrees \(0,-2\)
differ, which proves the obstruction with the given
outer products. Equivalently, the two pointed-curve
derivative equations and full normal determinant square
\eqref{iv:k61:eq:SOC.6}--\eqref{iv:k61:eq:SOC.7}
have residual integer \(-J=-1\).

\item \textbf{The ordered shear and the return.}
\phantomsection\label{iv:k25:part:fan-return}
For every integer \(n\), the character and period maps are
\[
 (Z,V,q)\longmapsto(Z_n,V_n,q)=(Z,Z^{-n}V,q),\qquad
 h_n=hB^n,\quad B_n=B.
\]
Their inverses are \((Z_n,V_n,q)\mapsto
(Z_n,Z_n^nV_n,q)\), \(h=h_nB_n^{-n}\), \(B=B_n\).
The lattice maps \((x,y,z)\mapsto(x,y-nx,z)\) and
\((x,y,z)\mapsto(x,y+nx,z)\) carry each cone semigroup
and its face localizations, preserving height and delta.
Substitution in the full periods gives
\[
 \kappa_n=\kappa g^n,\quad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},\quad
 g_n=g,\quad\eta_n=\eta g^{-n},
\]
with inverse
\[
 g=g_n,\quad\eta=\eta_ng_n^n,\quad
 \kappa=\kappa_ng_n^{-n},\quad
 \alpha=\alpha_n\eta_n^{-n}\kappa_n^ng_n^{-n^2}.
\]
The period matrix change has inverse integral columns,
and every displayed coefficient composition is the identity.
The windings become \((0,nJ,0,J)\). Consequently the
second outer determinant, with these full units, has degree
\(2J(n-1)\), proving the stated formula at every fan.

For the ordinary closing \(q^eu(q)\), returning by
\(B_n^{-e}\) gives the bounded endpoint
\(E_n=(g^{-e},\eta_n^{-e}u)\). On the cut interval
take a cutoff \(\zeta\) constant zero and one on its
two end collars. The inverse seam factors are
\[
 \exp(e\zeta\log g),\qquad
 \exp(e\zeta\log\eta_n-\zeta\log u).
\]
Their reciprocals give the inverse map, and
\(C_{\rm end}E_n=1\) on the full terminal collar,
with all derivatives. These are the source, line and cap
maps of \hyperref[iv:k64:part:period-shear]{the vertical period comparison}.
Its \hyperref[iv:k64:part:flop-recurrence]{directed native-star comparison}
has \(C_2\) right integer \(-nJ\) and gives
\(A(T_{n+1})-A(T_n)=-nJ\) in \(\mathbb Z/28\).
The reverse \(C_1\) arrow has increment \((n-1)J\).
Telescoping these inverse comparisons proves
\(A(T_n)=A(T_0)-Jn(n-1)/2\) for positive, zero and
negative \(n\).

The same families are the primitive sector of
\cref{iv:correction:P3K.32}: take both missing cores
with order one and norm zero, one additional smooth norm
\(+1\), and base integer \(b_0=0\). Then
\(N=D=1\), \(M_{\rm page}=1\),
\(a=d\), \(H=a^2/d=d\), \(\chi(\mathcal O)=1\),
and \(\lambda=r\), \(J=1\). The source is the same
\(S\), its section point is \(P_d\), and its physical
line and ordinary/cap maps are the identical ones of
\cref{night:P3K.22}; the missing core maps are the
identity maps on ordinary discs. Thus the integer
characteristic comparison \eqref{iv:k72:eq:SI.33}
applies with this explicit datum and gives
\(A_M(n)=d/2-1-n(n-1)/2\). Its reduction is the
class already obtained by the directed flop maps.
The source value \(d/2-1\) is the physical value
\eqref{iv:k22:eq:P3K.22.8}. Finally \(n=-j\) and
\(j=-n\) identify the ordered fan in the statement
and give \(j(j+1)/2\). At \(n=0,1\) the change
is zero, and for OS45 at \(n=2\) it is minus one.

\end{enumerate}
\end{proof}

\begin{theorem}[Primitive cusp products and Cox comparison]\hypertarget{tag-02U7}{}\label{night:P3K.27}\hypertarget{tag-01U5}{}\label{iv:correction:P3K.27}
\StatementRecord{night:P3K.27}{false}{02U7}{\SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.22}}
\StatementRecord{iv:correction:P3K.27}{proved}{01U5}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.27}}
For the ten primitive scalar families of \cref{night:P3K.22},
use one positive scalar-parameter loop, the specified vertical-edge
cusp and its normal product transported by the extending cusp origin.
The fixed-curve Cox frame has the transported rotating comparison
of \cref{night:P3K.9}. In that comparison the meridian-one dual
characteristic pair and physical relative coordinates are
\begin{equation}\label{iv:k27:eq:reference-pair}
 k=-3d,\qquad \ell=-24,\qquad
 (m_{\rm rel},n_{\rm rel},s)
       =(6,3d-6,d/2-1\pmod{28}),
 \qquad d\in\{8,14,20,30\}.
\end{equation}
The height denominator, complex orientation, fan and positive
Eells--Kuiper generator are those of
\cref{night:P3K.22,iv:correction:P3K.23}.
The pair \(k,\ell\) is the meridian-one pair
\((k_U,\ell_U)\), with the identity dictionary in both directions.
The physical pair is \((k_M,\ell_M)=(-k,-\ell)=(3d,24)\).
All products and coordinates below retain that marked vertical edge.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The physical line and its dual.}
For the physical line \(M\), its meridian-one dual is \(U=M^{-1}\).
The Hermitian form is linear in its second argument. On a nonzero
line vector \(\upsilon\), the map and its inverse are
\[
 D_M(\upsilon)(w)=\frac{\langle\upsilon,w\rangle}
                              {\langle\upsilon,\upsilon\rangle},
 \qquad D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(ce^*)=c^{-1}e.
\]
Under \(e'=ae\), the dual frame is \(e'^*=a^{-1}e^*\);
these reciprocal formulas agree on overlaps and both composites
are the identity. Multiplication of \(\upsilon\) by \(e^{it}\)
multiplies its image by \(e^{-it}\).
The associated spinor map is
\(Q(a,b)=(\overline b,-\overline a)\), with
\(Q^{-1}(a,b)=(-\overline b,\overline a)\).
The determinant pairing and its inverse in
\hyperref[iv:k68:part:spinor-map]{the spinor and determinant construction}
carry these maps over both cap discs. The complete first-to-second
cap maps in \hyperref[iv:k68:part:physical-transfer]{the physical transfer}
give \(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\). Their opposite oriented
product collars cancel under those same maps. Hence
\(A_M=-A_U\), with \(A_U=(4k_U-\ell_U)/24\).

\paragraph{The two extending products.}
\phantomsection\label{iv:k27:part:source-products}
On the selected punctured cusp disc retain the complete characters
\(g(q)=e^{2\pi i\Gamma(q)}\) and
\(\beta(q)=e^{2\pi iC(q)}\), including their chosen logarithms.
The two periods and their inverses are
\begin{equation}\label{iv:k27:eq:periods}
 \begin{aligned}
 h(Z,V)&=(qZ,\alpha(q)V),&
 h^{-1}(Z,V)&=(q^{-1}Z,\alpha(q)^{-1}V),\\
 \gamma(Z,V)&=(g(q)Z,q\lambda\beta(q)V),&
 \gamma^{-1}(Z,V)&=(g(q)^{-1}Z,q^{-1}\lambda^{-1}\beta(q)^{-1}V).
 \end{aligned}
\end{equation}
They fix \(q\), so each reciprocal is evaluated at the same
base point. Write \(Z=e^{2\pi ip}\),
\(\lambda=e^{2\pi iv}\), \(\varsigma=\log q/(2\pi i)\),
and \(\delta=(0,1)\). The logarithmic lift of the second
period is \(\gamma(v)=(\Gamma,C+\varsigma+v)\), and
\(\gamma(v+1)=\gamma(v)+\delta\).
The supplier logarithmic coordinate is \(s=\varsigma\),
with inverse \(\varsigma=s\); the central coordinate in
\eqref{iv:k27:eq:reference-pair} has its stated value modulo 28.

The ordinary and cusp origins are
\begin{equation}\label{iv:k27:eq:origins}
 o(\varsigma,v)=(-\Gamma\varsigma,
                  -C\varsigma-\varsigma^2/2-\varsigma v),
 \qquad
 \sigma(v)=(\Gamma v,Cv+(v^2-v)/2).
\end{equation}
An origin \((a_1,a_2)\) acts by
\((p,V)\mapsto(p+a_1,e^{2\pi ia_2}V)\), with inverse
\((p',V')\mapsto(p'-a_1,e^{-2\pi ia_2}V')\).
Here the coefficients depend on the retained \(q,v\), which
these fibre maps fix. Their complete parameter differences are
\[
 o(v+1)-o(v)=-\varsigma\delta,\qquad
 \sigma(v+1)-\sigma(v)=\gamma(v)-\varsigma\delta.
\]
The positive parameter deck is
\((v,p,V)\mapsto(v+1,p,q^{-1}V)\), with inverse
\((v',p,V')\mapsto(v'-1,p,qV')\).
Subtracting the ordinary origin gives the identity in its product;
subtracting the cusp origin gives the integral period
\(-\gamma(v)\), which gives the identity in its period quotient.
These equalities include the representative-cell return.

For initial \(v\), put \(\lambda_0=e^{2\pi iv}\).
The complete cusp-origin increment has torus coefficients
\begin{equation}\label{iv:k27:eq:bounded-return}
 C_\theta(v)=\left(g^\theta,
       (\beta\lambda_0)^\theta e^{\pi i\theta(\theta-1)}\right),
 \qquad \theta\in\mathbb R.
\end{equation}
It multiplies \((Z,V)\) by these two coefficients, and its inverse
uses both reciprocals. The chosen logarithms give nonzero smooth
coefficients on every bounded parameter interval. At \(\theta=1\)
the map is \((g,\beta\lambda_0)\), the bounded return after
the \(q^{-1}\) deck and the positive gamma cell reindexing.
The full increment identity is
\[
 C_{\theta+\kappa}(v)=C_\kappa(v+\theta)C_\theta(v),\qquad
 C_{\theta+1}(v)=C_\theta(v+1)C_1(v).
\]
Here \(\kappa\in\mathbb R\) is the second increment.
Addition of the two origin differences retains the complete
cross term \(\theta\kappa\) in the line exponent.
These are equalities on open parameter collars and include every
parameter derivative. In any specified unimodular Cox chart,
the integral character basis gives each chart coefficient as a
monomial in the two displayed coefficients. Its inverse integer
basis gives the reverse character map. The reciprocal coefficient
triple extends over zero chart coordinates, retains the full
base monomial, and agrees with the adjacent chart transition.

Put \(\Delta=\sigma-o\). Its complete increment is
\begin{equation}\label{iv:k27:eq:transition}
 \Delta(v+\theta)-\Delta(v)
       =\theta\gamma(v)+\frac{\theta(\theta-1)}2\delta.
\end{equation}
The translation exponentiates these two components; its inverse
exponentiates their negatives. On the supplied auxiliary cusp root
\(q=\Xi^2\), the source-root changes are
\[
 o(\varsigma+2,v)-o(\varsigma,v)=-2\gamma(v)-2\delta,
 \qquad \sigma(\varsigma+2,v)-\sigma(\varsigma,v)=0.
\]
Thus the increment in \eqref{iv:k27:eq:transition} changes by
\(2\theta\delta\). This is the full boundary-gauge transition
on the root overlap, with reciprocal for the reversed overlap.
The selected character logarithms are single-valued on the cusp
disc. The root changes that base and retains the same one positive
loop in \(\lambda\).

\paragraph{The full norm and marked-circle comparison.}
Use the frame and product maps in
\hyperref[iv:k32:part:parameter-closing]{the parameter closing construction}
with dictionary \(\nu=1,g_{\rm supplier}=-\Gamma,J=C,s=\varsigma\)
and reverse \(\Gamma=-g_{\rm supplier},C=J,\varsigma=s\).
The full proof of those maps precedes its normal calculation.
The positive frame \(\wp(p)\) sends \(V\) to \(\wp(p)V\),
and its inverse divides by \(\wp\) at the recovered source point.
In that frame the complete gamma multiplier and its inverse are
\[
 e^{2\pi iC}q\lambda\frac{\wp(p+\Gamma)}{\wp(p)},\qquad
 e^{-2\pi iC}q^{-1}\lambda^{-1}
                    \frac{\wp(p-\Gamma)}{\wp(p)}.
\]
The inverse also translates \(p\) by \(-\Gamma\), so both
coefficient composites are one. The complete flat logarithm is
\[
 L=2\pi iC+\log q+\log\lambda
           +\log\wp(p+\Gamma)-\log\wp(p).
\]
The supplied affine-log identity makes this independent of the
elliptic source point while retaining all base and parameter terms.
On the selected contraction collar \(e^{\Re L}<1\), put
\(\hbar=-\log|\wp(p)V|/\Re L\). The supplier coordinate is
\(x=\hbar\), with inverse \(\hbar=x\).
The complete transported increasing radial lift \(\gimel_p\)
satisfies \(\gimel_p(\hbar+1)=\gimel_p(\hbar)+1\).
It multiplies the line by
\(\exp((\hbar-\gimel_p(\hbar))\Re L)\).
For \(\hbar'=\gimel_p(\hbar)\), its inverse multiplier is
\(\exp((\hbar'-\gimel_p^{-1}(\hbar'))\Re L)\).
The complete unitary product map translates the source by
\((\hbar+\daleth(-\hbar))\Gamma\) and multiplies the line by
\(e^{i(\hbar+\daleth(-\hbar))\Im L}\). Its inverse has the
opposite translation and reciprocal phase at the same \(\hbar\).
The endpoint-flat function \(\daleth\), the transported product
labels, and all transverse derivatives are those of the supplied maps.

Apply the frame map, this unitary product map, the radial map,
and the frame inverse in that order, and call the composite
\(\mathcal P\). Its inverse applies the frame map, radial inverse,
product inverse and frame inverse; every coefficient is evaluated at
its recovered source point and parameter. Carry both origins and both
sides of their full deck squares by these same comparisons.
Let \(T_\theta\) be the full translation by \(\theta\gamma\).
Its frame coefficient retains
\(e^{2\pi i\theta(C+\varsigma+v)}
\wp(p+\theta\Gamma)/\wp(p)\).
The affine-log identity gives its modulus \(e^{\theta\Re L}\),
so \(\hbar\circ T_\theta=\hbar-\theta\).
The supplier's outward period is \(-\gamma\), with reverse
\(\gamma=-(-\gamma)\). The marked gamma direction in
\hyperref[iv:k22:part:chains]{the primitive source product}
is inward in log norm. On the real covering of the carried
product the coordinate and its inverse identity are
\[
 \psi=-\hbar\circ\mathcal P^{-1},\qquad
 \hbar=-\psi\circ\mathcal P.
\]
Consequently
\[
 R_\theta=\mathcal P T_\theta\mathcal P^{-1},\qquad
 R_\theta^{-1}=\mathcal P T_{-\theta}\mathcal P^{-1},\qquad
 \psi\circ R_\theta=\psi+\theta.
\]
The image of \(\psi\) in \(\mathbb R/\mathbb Z\) is the
carried circle angle, and these equivariant identities descend
to it. This is the positive marked gamma flow in turns. The physical
parameter's radian coordinate is \(\vartheta=2\pi\theta\),
with inverse \(\theta=\vartheta/(2\pi)\).

On a free line chart the physical circle quotient is
\((Z,V)\mapsto(Z,|V|)\); the induced inverse sends
\((Z,r)\), \(r>0\), to the circle orbit of \((Z,r)\).
Its parameter-phase factor is therefore the identity on that orbit.
The same map in the fixed-set charts is the Hopf quotient below.
The quadratic delta term in \eqref{iv:k27:eq:transition} acts
by this physical circle. Its induced orbit map is the identity,
so the complete carried transition has orbit map \(R_\theta\).
The contracting source displacement \(\Gamma\) in
\eqref{iv:k22:eq:P3K.22.3} represents \(-G\).
The Tate unit \(a(q)\) of \(+G\) in the primitive
\(W_+\) product therefore satisfies
\(a(q)=g(q)^{-1}\), with inverse \(g(q)=a(q)^{-1}\).
Choose the supplying full logarithm
\(\log a(q)=-\log g(q)\), with inverse
\(\log g(q)=-\log a(q)\), retaining the complete chosen constant.
Its actual source trivialization and inverse on an interval chart are
\[
 (Z,t)\longmapsto(g(q)^{-t}Z,e^{2\pi it}),\qquad
 (Z',t)\longmapsto(g(q)^tZ',t).
\]
The node maps are
\((x,y)\mapsto(g(q)^{-t}x,g(q)^t y)\) and
\((x',y')\mapsto(g(q)^t x',g(q)^{-t}y')\).
They preserve \(q=xy\) and compose to the identity, including
the node. The path \(Z\mapsto\exp(t\log g(q))Z\) is the
inverse source arrow in this exact pair. The complete
source-and-line transition and every norm factor are carried
through \(\mathcal P\) in the stated order.

\paragraph{The smooth extension at the node.}
\phantomsection\label{iv:k27:part:node-extension}
Use the two small-resolution charts of
\hyperref[iv:f9:part:conifold-product]{the conifold product}.
The node coordinates are \((x,y,\eta,\xi)\), with
\(xy=\eta\xi\). Their dictionary to that supplier is
\(u=\eta,v_{\rm node}=\xi\), with reverse
\(\eta=u,\xi=v_{\rm node}\). The logarithmic parameter
\(v\) retains its earlier definition. The charts and overlap are
\[
 (x,\xi,z):\quad\eta=xz,\ y=\xi z;
 \qquad
 (\eta,y,w):\quad x=\eta w,\ \xi=yw,\ w=1/z.
\]
The reciprocal overlap uses \(z=1/w\) and these same four equations.
The physical circle has weights \((-1,+1)\) on \((\xi,z)\)
and \((+1,-1)\) on \((\eta,w)\).
Its normal Hopf coordinates are
\[
 (y,b),\quad b=(|z|^2-|\xi|^2)/2;
 \qquad
 (x,\rho),\quad\rho=(|\eta|^2-|w|^2)/2.
\]
The supplier's second real coordinate is \(b'=\rho\), with
inverse \(\rho=b'\). The fixed curves are \(\xi=z=0\)
and \(\eta=w=0\), respectively. The first inverse orbit map
recovers \(r=b+\sqrt{b^2+|y|^2}\). For \(r>0\) it is the
orbit of \((\xi,z)=(y/\sqrt r,\sqrt r)\); at \(r=0\)
it is the orbit of \((\sqrt{-2b},0)\).
The second inverse recovers \(r'=\rho+\sqrt{\rho^2+|x|^2}\).
For \(r'>0\) it is the orbit of
\((\eta,w)=(\sqrt{r'},x/\sqrt{r'})\); at \(r'=0\)
it is the orbit of \((0,\sqrt{-2\rho})\).
Each representative gives the same orbit after a physical phase change.
These maps use the Hopf smooth structure of the supplier, including
the collapsed circle at zero.

On the chart overlap put \(r=|z|^2>0\). The complete change is
\begin{equation}\label{iv:k27:eq:node-chart}
 2b=r-|y|^2/r,\qquad 2\rho=|x|^2r-r^{-1},\qquad
 \frac{d\rho}{db}
       =\frac{|x|^2+r^{-2}}{1+|y|^2r^{-2}}>0.
\end{equation}
The forward change recovers
\(r=b+\sqrt{b^2+|y|^2}\) and then \(\rho\).
The inverse change is the full formula
\[
 r=\frac{1}{\sqrt{\rho^2+|x|^2}-\rho},\qquad
 b=\frac{r-|y|^2/r}{2}.
\]
The denominator is positive on this overlap, including \(x=0\),
where the overlap equation gives \(\rho=-1/(2r)<0\).
Both substitutions recover their original positive \(r\),
so the two chart changes are inverse.
Let \(\aleph(x,y,b)\) be the increasing proper fibre coordinate
constructed by \hyperref[iv:f9:part:relative-product]{the relative product},
equal to its marked outer coordinate. Its coordinate dictionary is the pointwise identity
\(\chi=\aleph\), with inverse \(\aleph=\chi\), on these charts.
The positive complete vertical flow from the supplier's section
gives \(\aleph_b>0\) and the full maps
\[
 \Phi(x,y,b)=(x,y,\aleph(x,y,b)),\qquad
 \Phi^{-1}(x,y,a)=(x,y,\aleph_{x,y}^{-1}(a)).
\]
The second chart uses the increasing transition in
\eqref{iv:k27:eq:node-chart}. Strict positivity and properness give
the smooth inverse on each full fibre. The construction is independent
of the parameter in the closed cusp product and equals the prescribed
product on its outer collar. Hence the actual family comparison is
\begin{equation}\label{iv:k27:eq:product}
 J_\theta=R_\theta\Phi,\qquad
 J_\theta^{-1}=\Phi^{-1}R_{-\theta}.
\end{equation}
These maps agree with the complete carried annular transition
\eqref{iv:k27:eq:transition}; the ordinary piece has its fixed product.
The annular factor \(|q|^\theta\) is included through those maps
and their inverses on the overlap. The node extension is defined by
\eqref{iv:k27:eq:product} on its full smooth orbit charts.

\paragraph{The full derivative and its relative contraction.}
Along the first fixed curve, quotient by its tangent, retaining
the derivative of its source-dependent gamma graph. In normal
coordinates \((\Re y,\Im y,b)\), put
\(\mho=\aleph_{\Re y},\digamma=\aleph_{\Im y},\eth=\aleph_b>0\).
The normal map and inverse are
\begin{equation}\label{iv:k27:eq:derivative}
 \Lambda_x=\begin{pmatrix}1&0&0\\0&1&0\\\mho&\digamma&\eth\end{pmatrix},
 \qquad \Lambda_x^{-1}=\begin{pmatrix}1&0&0\\0&1&0\\-\mho/\eth&-\digamma/\eth&1/\eth\end{pmatrix}.
\end{equation}
The second chart uses \((\Re x,\Im x,\rho)\).
These are derivatives in the full Hopf charts at both node endpoints.
For \(0\le t\le1\), replace the last row by
\(((1-t)\mho,(1-t)\digamma,(1-t)\eth+t)\)
and use its reciprocal matrix.
Its last entry stays positive and both inverse composites stay the
identity. The free gamma vector spans an oriented line subbundle
of the normal bundle; its quotient is the source normal two-plane.
The derivative induces the identity on that quotient and a positive
map on that line. A global splitting expresses it as the displayed
shear and positive scalar. The same formula contracts the global
shear and scalar, and a change of splitting conjugates both endpoints
and this homotopy by its full triangular transition.
The affine space of splittings carries the linear interpolation
between two choices. Thus the contraction is global and relative
to the prescribed outer product. For a tangent vector \(\tau\) and normal vector \(\omega\),
the source-tangent shear and its inverse are
\((\tau,\omega)\mapsto(\tau+B\omega,\omega)\) and
\((\tau,\omega)\mapsto(\tau-B\omega,\omega)\).
Replacing \(B\) by \((1-t)B\)
contracts it through invertible maps as well.
All derivatives of the carried norm and source factors occur in
these complete graph and shear maps.

\paragraph{The fixed-frame comparison.}
\phantomsection\label{iv:k27:part:fixed-frame}

\paragraph{The full Cox normal product.}
Use the marked complex coordinates of
\hyperref[iv:k23:part:products]{the two Cox products}.
On the fixed sphere the two coordinates are
\(\zeta,\zeta'=\zeta^{-1}\), and the normal coordinates
satisfy \(c'_i=\zeta c_i\). The forward real normal map is
\begin{equation}\label{iv:k27:eq:quaternion-product}
 q_{\rm H}=(1+j\zeta)(c_0+j\overline{c_1})
          =(\zeta^{-1}+j)(c'_0+j\overline{c'_1}).
\end{equation}
Indeed, both products expand as
\((c_0-\overline\zeta\,\overline{c_1})
 +j(\overline{c_1}+\zeta c_0)\). In the first chart the inverse multiplies
by \((1+j\zeta)^{-1}=\overline{1+j\zeta}/(1+|\zeta|^2)\)
and reads \(c_0\) and \(\overline{c_1}\).
In the second chart it multiplies by
\((\zeta^{-1}+j)^{-1}\) and reads the primed coefficients.
Both denominators are positive on their respective charts.
The reciprocal overlap \(c_i=\zeta'c'_i\) makes these inverse
maps equal on the intersection. They extend to every zero vector
and both chart origins.

The physical circle of radian angle \(t\) acts with weights
\((-1,+1)\) on \((c_0,c_1)\), so its action in this product
is \(q_{\rm H}\mapsto q_{\rm H}e^{-it}\).
With \(y_{\rm H}=c_0c_1\) and
\(b_{\rm H}=(|c_1|^2-|c_0|^2)/2\), the inner Hopf map is
\begin{equation}\label{iv:k27:eq:hopf-frame}
 (c_0+j\overline{c_1})i(\overline{c_0}-j\overline{c_1})
 =-2b_{\rm H}i+2\Im(y_{\rm H})j-2\Re(y_{\rm H})k.
\end{equation}
Its matrix from \((\Re y_{\rm H},\Im y_{\rm H},b_{\rm H})\)
to the oriented \((i,j,k)\) coordinates has determinant \(-8\).
These raw Hopf coordinates have the opposite of the physical
normal orientation, by \eqref{iv:k23:eq:K23.7}.
Conjugation by \(1+j\zeta\) has positive three-dimensional
determinant. Thus the displayed map gives the prescribed positive
normal frame. Its inverse first conjugates by
\((1+j\zeta)^{-1}\), then reads
\(b_{\rm H}=-\omega_i/2\),
\(\Im y_{\rm H}=\omega_j/2\),
\(\Re y_{\rm H}=-\omega_k/2\).
The second-chart formula follows from the same overlap equality.

\paragraph{The complete character dictionary.}
In the chosen conifold cell the nodal torus coordinates are
\(Z=x=\zeta\), \(V=\eta=\zeta c_1\), and
\(q=xy=\eta\xi=\zeta c_0c_1\), with
\((c_0,c_1)=(\xi,z)\) in the first node chart.
Thus the full character map and its dense-torus inverse are
\[
 (q,Z,V)\longmapsto(\zeta,c_0,c_1)=(Z,q/V,V/Z),
 \qquad(\zeta,c_0,c_1)\longmapsto
                (\zeta c_0c_1,\zeta,\zeta c_1).
\]
The same formulas give the complete chart functions at the
boundary wherever their indicated character coordinates are used.
The coefficient maps below extend over all zero chart coordinates.
Their integral exponent matrix and inverse are
\[
 E=\begin{pmatrix}0&1&0\\1&0&-1\\0&-1&1\end{pmatrix},
 \qquad E^{-1}=\begin{pmatrix}1&1&1\\1&0&0\\1&0&1\end{pmatrix}.
\]
Both products are the identity and
\((1,1,1)E=(1,0,0)\). For the full source increment
\eqref{iv:k27:eq:bounded-return}, define the ordered logarithms
and their full nonzero coefficients by
\begin{equation}\label{iv:k27:eq:cox-coefficients}
 \begin{pmatrix}\log f_1\\\log f_2\\\log f_3\end{pmatrix}
 =2\pi iE
 \begin{pmatrix}0\\\theta\Gamma(q)\\
 \theta(C(q)+v)+\theta(\theta-1)/2\end{pmatrix},
 \qquad f_i=\exp(\log f_i).
\end{equation}
Here \(f=(f_1,f_2,f_3)\) is one ordered coefficient tuple.
Explicitly it is
\[
 \left(g^\theta,
 (\beta\lambda_0)^{-\theta}e^{-\pi i\theta(\theta-1)},
 g^{-\theta}(\beta\lambda_0)^\theta
                              e^{\pi i\theta(\theta-1)}\right).
\]
Multiplying the logarithm vector by \(E^{-1}/(2\pi i)\)
recovers its displayed source vector, including its quadratic
parameter term and every constant in the selected logarithms.
On coefficients the reverse dictionary is
\((1,f_1,f_1f_3)=(1,g^\theta,
 (\beta\lambda_0)^\theta e^{\pi i\theta(\theta-1)})\).
In particular \(f_1f_2f_3=1\). The chart map and inverse are
\[
 (\zeta,c_0,c_1)\longmapsto(f_1\zeta,f_2c_0,f_3c_1),\qquad
 (\zeta_*,c_{0*},c_{1*})\longmapsto
 (f_1^{-1}\zeta_*,f_2^{-1}c_{0*},f_3^{-1}c_{1*}).
\]
Both preserve the complete base monomial \(q\); consequently each
inverse coefficient is evaluated at the same recovered \(q\).
They extend over zero chart coordinates. On the other chart the
three coefficients are \((f_1^{-1},f_1f_2,f_1f_3)\).
Substitution in \(\zeta'=\zeta^{-1},c'_i=\zeta c_i\)
proves the full overlap square and its reciprocal.

For completeness the associated nonunit real bundle map is
\begin{equation}\label{iv:k27:eq:full-normal-map}
 q_{\rm H}\longmapsto
 (1+jf_1\zeta)
       (f_2c_0+j\overline{f_3}\,\overline{c_1}),
 \qquad c_0+j\overline{c_1}=(1+j\zeta)^{-1}q_{\rm H}.
\end{equation}
At the image first recover \(\zeta=f_1^{-1}\zeta_*\), then
read \(c_{0*},\overline{c_{1*}}\) from
\((1+j\zeta_*)^{-1}q_{{\rm H}*}\). The inverse is
\[
 q_{\rm H}=(1+jf_1^{-1}\zeta_*)
       (f_2^{-1}c_{0*}+j\overline{f_3}^{-1}
                                        \overline{c_{1*}}).
\]
The second-chart map has the coefficients just given and obeys
\eqref{iv:k27:eq:quaternion-product}; hence this is a global
map, including its two-sided inverse and the zero section.

The positive and unitary coefficient triples are
\((|f_i|)\) and \((f_i/|f_i|)\), respectively.
Each has product one. The two corresponding maps commute because
they preserve \(q\), and their composite is the full map above.
This also holds for their derivatives: for each chart coordinate
\(x_i\),
\[
 d(f_ix_i)=f_i\,dx_i+x_i\,df_i,\qquad
 dx_i=f_i^{-1}d(f_ix_i)-x_if_i^{-1}df_i.
\]
Here \(df_i\) retains \(dq\), the parameter differential and
all chosen-log terms; for the positive factor
\(d|f_i|=\Re(\overline{f_i}\,df_i)/|f_i|\).
Thus the derivative identity is for the full real map.
Along the fixed curve \(c_0=c_1=0\),
\(dq=d(\zeta c_0c_1)=0\) on its normal space.
The normal linear action consequently evaluates the complete
coefficients at \(q=0\); their higher base terms have zero
normal linear part.

\paragraph{The common origin square and the full cap seam.}
Let \(\mathscr K_\theta\) be the positive complex chart map
\[
 (\zeta,c_0,c_1)\longmapsto
 (|f_1|\zeta,|f_2|c_0,|f_3|c_1).
\]
Its inverse divides these three coordinates by the same full
positive coefficients at the recovered \(q\). In the second chart
its coefficients are \((|f_1|^{-1},|f_1f_2|,|f_1f_3|)\),
with the reciprocal inverse. The previously displayed chart overlap
proves the two full squares. This is an equivariant smooth map of
the four-real-dimensional spinor normal bundle and its full charts.

Use the original positive-Hopf coordinate
\(\operatorname{Hopf}(\zeta,c_0,c_1)
 =(\zeta,q_{\rm H}i\overline{q_{\rm H}})\).
On the target define the transported quotient chart by
\[
 \operatorname{Hopf}_{\mathscr K}(\zeta_*,c_{0*},c_{1*})
   =\operatorname{Hopf}
      (\mathscr K_\theta^{-1}(\zeta_*,c_{0*},c_{1*})).
\]
Thus the forward and reverse squares are exactly
\[
 \operatorname{Hopf}_{\mathscr K}\mathscr K_\theta
       =\operatorname{Hopf},\qquad
 \operatorname{Hopf}\mathscr K_\theta^{-1}
       =\operatorname{Hopf}_{\mathscr K}.
\]
At the zero section this is the quotient chart of the transported
normal metric
\(\langle w_*,z_*\rangle_{\mathscr K}
 =\langle\mathscr K_\theta^{-1}w_*,
          \mathscr K_\theta^{-1}z_*\rangle\),
where the normal linear maps use the complete coefficients at
\(q=0\). The full chart formula includes their higher terms.
The second chart gives the same quotient structure and frame
because its spinor overlap is the full reciprocal one above.

Let \(\overline{\mathscr K}_\theta\) be the induced map from
the original Hopf-smoothed orbit to the orbit with these transported
Hopf charts. In their specified coordinates it is the identity,
with identity inverse. The full four-dimensional Cox maps above
therefore carry the positive-Hopf coordinate frame to the transported
one. For the actual three-dimensional orbit-normal frame maps
\(N_0,N_1\) compared by \(J_\theta\) and
\cref{night:P3K.9}, the smooth induced orbit map gives directly
\[
 (d\overline{\mathscr K}_\theta N_1)^{-1}
       (d\overline{\mathscr K}_\theta N_0)=N_1^{-1}N_0.
\]
These are maps on the three-dimensional quotient normals, including
at the fixed curve, in the explicitly transported Hopf charts.

The original product arrow \(J_\theta\) has the original smooth
orbit as domain and the fixed product as target. On the transported
orbit the complete product arrow and its inverse are
\[
 J_\theta\overline{\mathscr K}_\theta^{-1},\qquad
 \overline{\mathscr K}_\theta J_\theta^{-1}.
\]
Their forward square is
\((J_\theta\overline{\mathscr K}_\theta^{-1})
       \overline{\mathscr K}_\theta=J_\theta\);
the inverse square is obtained by reversing these same arrows.
Carry the outer collars and their prescribed frame maps through
these full arrows as well. The complete source, norm and parameter
coefficients in \(J_\theta\) are retained at recovered points.
The positive and unitary maps commute before quotient, so the
unitary formula below is unchanged in these transported coordinates.
The normal derivative contraction in
\eqref{iv:k27:eq:derivative} is then taken in its supplied smooth
Hopf charts; it is independent of the parameter and relative to the
transported outer collar.

The selected logarithms satisfy
\(\sum_i\Im\log f_i=0\). Define the two exact roots by
\[
 \varpi=\exp\bigl(i(\Im\log f_2+\Im\log f_3)/2\bigr),
 \qquad
 \imath=\exp\bigl(i(\Im\log f_2-\Im\log f_3)/2\bigr).
\]
These names replace the earlier square-root factors by the exact
dictionary \(A=\varpi,B=\imath\), with the reverse equalities.
The unitary chart coefficients are
\((\varpi^{-2},\varpi\imath,\varpi/\imath)\).
Substitution into \eqref{iv:k27:eq:quaternion-product} gives
\begin{equation}\label{iv:k27:eq:unit-normal-map}
 q_{\rm H}\longmapsto\varpi q_{\rm H}\imath,
 \qquad q_{{\rm H}*}\longmapsto
                    \varpi^{-1}q_{{\rm H}*}\imath^{-1}.
\end{equation}
Indeed the two complex coefficients of \(q_{\rm H}\) multiply
by \(\varpi\imath\) and \(\imath/\varpi\), respectively.
The induced Hopf map and its inverse are
\[
 \omega\longmapsto\varpi\omega\varpi^{-1},\qquad
 \omega_*\longmapsto\varpi^{-1}\omega_*\varpi.
\]
On the fixed curve these factors depend on the retained base and
parameter, and are independent of its sphere coordinate.
Apply the same real-linear maps to every vector of the fixed
three-disc. They are smooth at its centre and have the displayed
inverse there as well.

The complete identity
\(C_{\theta+\kappa}(v)=C_\kappa(v+\theta)C_\theta(v)\)
from \eqref{iv:k27:eq:bounded-return} holds on open parameter
collars. Applying \(E\) to its additive logarithms gives the same
identity for the three full Cox coefficients and for the two
chosen root factors in \eqref{iv:k27:eq:unit-normal-map}.
It follows that the real-linear three-disc maps satisfy this
composition seam, with all parameter derivatives. Their inverses
satisfy the reversed square. A simultaneous change of both root
signs leaves both quaternion and Hopf maps unchanged; the full
composition identity already proves the disc seam.
Thus the source frame and the transported initial positive-Hopf
frame are related by a map extending over the fixed disc bundle.
Any one-dimensional rotation class is carried by this same
extension. These maps preserve the relative characteristic pair.

\paragraph{The integer coordinates.}
\phantomsection\label{iv:k27:part:integer-coordinates}

\paragraph{The actual graph and its quotient normal.}
Use the degree-one page, full source translation cochain and line
comparison of \hyperref[iv:k22:part:page-index]{the primitive page}.
They identify the page with the rational elliptic source minus a
regular fibre, with its line \(M=\mathcal O(P_d-O)\).
The circle quotient of the full cap-to-ordinary maps carries one
positive scalar loop to one positive inward gamma turn.
In the source notation \(\theta\) is in turns and
\(\vartheta=2\pi\theta\) is its radian coordinate, with inverse
\(\theta=\vartheta/(2\pi)\).
For \(p\in T^2\) on the marked graph boundary, let \(\psi\)
be its carried inward gamma angle and put
\(\Theta(p,\theta)=2\pi\psi(p,\theta)\).
Then
\[
 \Theta(p,\theta)=\vartheta+\Theta(p,0),\qquad
 \psi=\Theta/(2\pi).
\]
The former graph notation has the exact dictionary
\(g_\epsilon(p)=\Theta(p,0)\), with its inverse, while its
radian physical parameter is \(\vartheta\).
Angle equalities are taken modulo \(2\pi\); their rotations
and differentials agree for every local lift.
Let \(\phi\) be the actual outward page-collar phase in radians.
Thus \(\phi\) includes the outward reversal of the defining
page ray. The binding degree is one, and the graph direction is
\(\alpha=\phi-\Theta(p,\theta)\).

Use the graph normal in the orbit and the two Cartesian parameter
vectors. On the compression use the frame transported by
\(R_\theta\). The compression is the specified solid torus
minus a ball. Its tangent bundle is trivial, and
\(TY\oplus\mathbb R\) is trivial for this orbit \(Y=S^5\);
therefore its oriented normal three-bundle has \(w_2=0\).
The obstruction to an oriented frame on this three-dimensional
compression is precisely that class: after extending a frame on
its one-skeleton, the obstruction on two-cells is
\(\pi_1SO(3)=\mathbb Z/2\), and on three-cells
\(\pi_2SO(3)=0\). Its fixed-sphere frame discrepancy is a map
\(S^2\to SO(3)\), so it extends over the fixed disc.
Transport that extension by the full maps already constructed.
This fixes the rotating compression-cap frame on its full collar.

In the four-dimensional quotient of the graph collar, write the
positive radial coefficient as \(\Omega>0\). Its dictionary
with the former collar coefficient is \(\rho=\Omega\), with
reverse \(\Omega=\rho\), in this tangent vector only; the
source's second Hopf coordinate retains its own \(\rho\).
The collar tangent is \((\cos\alpha,\sin\alpha,\Omega,0)\).
For a representative written as \((u_1,u_2,u_3,u_4)\), the quotient
and its inverse to an equivalence class are
\begin{equation}\label{iv:k27:eq:quotient-normal}
 [u_1,u_2,u_3,u_4]\longmapsto
 (u_1-\Omega^{-1}u_3\cos\alpha,
  u_2-\Omega^{-1}u_3\sin\alpha,u_4),
 \qquad(w_1,w_2,w_3)\longmapsto[w_1,w_2,0,w_3].
\end{equation}
Their two composites are identities, since their difference on
representatives is \(u_3/\Omega\) times the collar tangent.
The source derivatives of the graph angle give the tangent shear
\((\tau,\omega)\mapsto(\tau+B\omega,\omega)\), whose inverse
subtracts \(B\omega\); its contraction multiplies \(B\) by
\(1-t\). Project the two Cartesian parameter vectors, reverse
both, and apply their positive radial rescalings. The resulting
normal matrix and inverse are
\begin{equation}\label{iv:k27:eq:graph-matrix}
 \begin{pmatrix}
 -\sin\alpha&\cos\vartheta\cos\alpha&\sin\vartheta\cos\alpha\\
 \cos\alpha&\cos\vartheta\sin\alpha&\sin\vartheta\sin\alpha\\
 0&\sin\vartheta&-\cos\vartheta
 \end{pmatrix},\qquad
 \begin{pmatrix}
 -\sin\alpha&\cos\alpha&0\\
 \cos\vartheta\cos\alpha&\cos\vartheta\sin\alpha&\sin\vartheta\\
 \sin\vartheta\cos\alpha&\sin\vartheta\sin\alpha&-\cos\vartheta
 \end{pmatrix}.
\end{equation}
Direct multiplication gives both inverse identities and determinant
one. The first is the supplier matrix \(G(\alpha,\vartheta)\)
of \cref{night:P3K.9}, with its angular arguments in radians;
that qualified dictionary leaves the marked source section \(G\)
with its source meaning.
The outward-page and inward-compression tangents lie in the same
positive radial half-space during the prescribed rounding.
Linear interpolation there, followed by the displayed quotient,
gives invertible collar comparisons and their inverses throughout.

\paragraph{The full clutch and its transgression.}
Write the compression frame in these transported coordinates as
\(\Upsilon(p)\in SO(3)\), independent of \(\theta\).
This is the old matrix \(h(p)\): \(h=\Upsilon\) and
\(\Upsilon=h\) on this frame domain. Define the two factors
\[
 \beth(p)=\Upsilon(p)^{-1}R_z(-\Theta(p,0)),\qquad
 \jmath(\theta)=R_z(\phi-\vartheta)
 \begin{pmatrix}0&\cos\vartheta&\sin\vartheta\\1&0&0\\
                 0&\sin\vartheta&-\cos\vartheta\end{pmatrix}.
\]
The actual clutch, after the preceding invertible collar homotopy,
is
\begin{equation}\label{iv:k27:eq:normal-clutch}
 \Upsilon^{-1}R_z(\phi-\vartheta-\Theta(p,0))
 \begin{pmatrix}0&\cos\vartheta&\sin\vartheta\\1&0&0\\
                 0&\sin\vartheta&-\cos\vartheta\end{pmatrix}
       =\beth(p)\jmath(\theta).
\end{equation}
Its inverse is \(\jmath^{-1}\beth^{-1}\), where
\[
 \beth^{-1}=R_z(\Theta(p,0))\Upsilon,
 \qquad \jmath^{-1}=
 \begin{pmatrix}0&1&0\\\cos\vartheta&0&\sin\vartheta\\
                 \sin\vartheta&0&-\cos\vartheta\end{pmatrix}
                                      R_z(\vartheta-\phi).
\]
These equalities preserve the possible winding of both factors.
Expanding the Maurer--Cartan form gives the exact identity
\begin{align*}
 \operatorname{tr}\bigl((\beth\jmath)^{-1}d(\beth\jmath)\bigr)^3
 &=\operatorname{tr}(\beth^{-1}d\beth)^3
   +\operatorname{tr}(\jmath^{-1}d\jmath)^3\\
 &\quad-3d\operatorname{tr}
             (\beth^{-1}d\beth\wedge d\jmath\,\jmath^{-1}).
\end{align*}
The two factor cubic forms vanish because they pull back from
\(T^2\) and \(S^1\). The last two-form is globally defined,
including their one-dimensional winding classes. Its derivative
has zero integral on the marked \(T^3\). On the collar between the two framed pieces use the connection
\(t(\beth\jmath)^{-1}d(\beth\jmath)\), \(0\le t\le1\).
Its curvature is
\[
 dt\wedge(\beth\jmath)^{-1}d(\beth\jmath)
 +(t^2-t)\bigl((\beth\jmath)^{-1}d(\beth\jmath)\bigr)^2.
\]
The trace of its square is
\(2(t^2-t)dt\wedge
 \operatorname{tr}((\beth\jmath)^{-1}d(\beth\jmath))^3\).
Thus \(p_1=-\operatorname{tr}(\text{curvature}^2)/(8\pi^2)\)
and \(2\int_0^1(t^2-t)dt=-1/3\) give the coefficient
\(1/(24\pi^2)\) in the collar orientation with \(dt\)
preceding the marked orientation of \(T^3\); reversing that
orientation reverses both integrals. Since the cubic integral is zero, the prescribed
oriented normal bundle satisfies
\begin{equation}\label{iv:k27:eq:normal-pairing}
 \langle p_1(\bar\nu),[\bar X]\rangle=0.
\end{equation}
This integral evaluation is justified by the coefficient map
\(\mathbb Z\to\mathbb R\): its value is an integer whose
real image is the displayed zero, and that coefficient map on
integers is injective.

\paragraph{The determinant on the capped base and the fibre integrals.}
Let \(\pi:S(\bar\nu)\to\bar X\) be the actual sphere bundle
of the capped compression, and let \(\mu=c_1(U)\), where
\(U=M^{-1}\) is the line carried by the full Hermitian and cap
maps in the first part of this proof. Its positive meridian has
\(\pi_*\mu=1\). The vertical Euler class has fibre integral two.
Exactness of the integral Gysin sequence, and injectivity of
\(\pi^*:H^2(\bar X;\mathbb Z)\to H^2(S(\bar\nu);\mathbb Z)\)
(the preceding Gysin group is \(H^{-1}(\bar X;\mathbb Z)=0\)),
therefore give a unique \(\Pi\) with
\[
 e_v=2\mu-\pi^*\Pi.
\]
The graph section has zero pulled-back vertical Euler class and
line \(M^{-1}\), so \(\Pi|_{\rm page}=-2c_1(M)\).
On the fixed cap \(D^3\times S^1\) it is zero because its
second cohomology is zero. For the intermediate compression
\(W\times S^1\), choose the degree-two basis dual to the outer
torus class and to the product of the generating longitude of
\(H_1(W)\) with the parameter circle. The inner sphere has the
opposite of the outer torus boundary orientation. On the outer
\(T^3\), order the three two-cycles as the outer torus,
the bounding meridian times the parameter circle, and the longitude
times that circle. On the inner \(S^2\times S^1\), use the
oriented sphere. The restriction map in these bases is
\[
 \mathbb Z^2\longrightarrow\mathbb Z^3\oplus\mathbb Z,
 \qquad(a,b)\longmapsto((a,0,b),-a).
\]
It is injective; its inverse on its image reads the first and third
outer entries. The page-binding restriction is zero because the
line is trivial on that binding, and the inner restriction is zero
by the fixed cap. Hence \(\Pi\) is zero on the complete cap.
These are the marked cap maps of \cref{night:P3K.7} applied to
this page, with their inverse identifications.

Extend the page line over the cap by its boundary trivialization,
and denote its integral class by \(m\). The difference
\(\Pi+2m=\partial\iota\) is a boundary connecting class,
where \(\partial:H^1(T^3;\mathbb Z)\to H^2(\bar X;\mathbb Z)\)
and \(\iota\in H^1(T^3;\mathbb Z)\). Its products satisfy
\[
 (\partial\iota)^2=
   \partial(\iota\smile(\partial\iota)|_{T^3})=0,
 \qquad m\,\partial\iota=
   \partial(m|_{T^3}\smile\iota)=0,
\]
as in \cref{night:P3K.5}. The full page/line maps of
\cref{iv:k22:part:page-index} of \cref{iv:correction:P3K.22} give \(M^2=-d\),
\(\chi(\mathcal O_S)=1\), and the relative Pontryagin
pairing \(-24\). The product cap has signature zero.
Consequently
\[
 \langle\Pi^2,[\bar X]\rangle=-4d,\qquad
 \langle p_1(T\bar X),[\bar X]\rangle=-24.
\]

For precision in the division by four, apply the coefficient map
\(c\mapsto c\otimes1\) from integral to rational cochains.
It commutes with the differential, cup product, pullback and
integration over the oriented fibre; hence it induces those same
commuting maps on cohomology. The radial splitting
\[
 T_{\rm vert}S(\bar\nu)\oplus\mathbb R\longrightarrow\pi^*\bar\nu,
 \quad(w,t)\longmapsto w+t\omega,
 \qquad v\longmapsto
   (v-\langle v,\omega\rangle\omega,\langle v,\omega\rangle)
\]
uses the unit normal sphere vector \(\omega\). Its composites are identities.
It gives \(e_v^2=\pi^*p_1(\bar\nu)\).
A horizontal splitting of \(TS(\bar\nu)\to\pi^*T\bar X\), with inverse
obtained by horizontal and vertical projection, gives
\(p_1(TS(\bar\nu))=\pi^*(p_1(T\bar X)+p_1(\bar\nu))\).
Push forward the square of \(2\mu-\pi^*\Pi\). Initially this gives
\(4(\pi_*\mu^2-\Pi)=0\); after the stated coefficient map it gives
\begin{equation}\label{iv:k27:eq:gysin-pairings}
 \begin{aligned}
 \pi_*\mu^2&=\Pi,\\
 \pi_*\mu^3&=\frac{p_1(\bar\nu)+3\Pi^2}{4},\\
 \pi_*\bigl(p_1(TS(\bar\nu))\mu\bigr)
     &=p_1(T\bar X)+p_1(\bar\nu)
 \end{aligned}
 \qquad\text{in }H^*(\bar X;\mathbb Q).
\end{equation}
The second equality follows by multiplying the square identity
by \(\mu\), and the third by the projection formula and
\(\pi_*\mu=1\). Evaluation on the integral fundamental cycles
commutes with the coefficient map: the integer value \(n\) is
sent to \(n/1\), with inverse \(n/1\mapsto n\) on its image.
Thus the rational equalities determine the original integer
characteristic numbers exactly. The source pair in
\eqref{iv:k27:eq:reference-pair} has the exact dictionary
\((k,\ell)=(k_U,\ell_U)\), with reverse
\((k_U,\ell_U)=(k,\ell)\): both use the meridian-one dual line
and this same oriented quotient. With
\eqref{iv:k27:eq:normal-pairing} they give
\[
 (k_U,\ell_U)=(-3d,-24),\qquad A_U=(4k_U-\ell_U)/24=1-d/2.
\]

\paragraph{The marked native coordinates.}
Apply the full dual and cap maps from the first part of this proof.
They give \((k_M,\ell_M)=-(k_U,\ell_U)\) and
\(A_M=-A_U\), in the same oriented six-dimensional quotient.
The actual exterior marking is the one in
\hyperref[iv:k23:part:marked-hopf-clutch]{the marked Hopf calculation}.
Its two integral equations are
\(m_{\rm rel}+n_{\rm rel}=-k_U\) and
\(n_{\rm rel}=-6A_U\), by
\cref{iv:k23:eq:K23.8,iv:k23:eq:K23.10}.
Solving them gives the map and its inverse
\[
 (k_U,\ell_U)\longmapsto
 (-\ell_U/4,-k_U+\ell_U/4),\qquad
 (m_{\rm rel},n_{\rm rel})\longmapsto
 (-m_{\rm rel}-n_{\rm rel},-4m_{\rm rel}).
\]
Both composites are identities on these integral characteristic
pairs. Equivalently the physical pair is
\((k_M,\ell_M)=(m_{\rm rel}+n_{\rm rel},4m_{\rm rel})\),
with inverse \((\ell_M/4,k_M-\ell_M/4)\).
The generators \(L,R\) extend over the disc, and the full oriented
cap comparison identifies the central generator with
\(+1/28\) in \eqref{iv:k23:eq:K23.11}.
Therefore the central exponent is \(A_M\pmod{28}\).
Substitution proves \eqref{iv:k27:eq:reference-pair}:
\[
 (m_{\rm rel},n_{\rm rel},s)=(6,3d-6,d/2-1\pmod{28}).
\]
Every map used here carries the specified vertical edge and its
full source, normal and cap marking.

\end{proof}

\begin{theorem}[Exterior bases and scalar return maps]\hypertarget{tag-02U9}{}\label{night:P3K.29}
\hypertarget{tag-01U6}{}\label{iv:correction:P3K.29}
\phantomsection\label{iv:subunit:k29:statement}
\StatementRecord{night:P3K.29}{false}{02U9}{\SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.62}}
\StatementRecord{iv:correction:P3K.29}{proved}{01U6}{\SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.29}}
Let \(E_C\) be the common exterior of the three double curves
in the smooth six-sphere of the index-one cusp. Orient its
meridians by the complex normal fibres and choose the
relative integral duals by \(m_j\cdot D_i=\delta_{ji}\).
The positive meridians and their duals are integral bases
of \(H_3(E_C;\mathbb Z)\) and
\(H_3(E_C,\partial E_C;\mathbb Z)\), respectively.
The actual flop at \(C_0\) induces
\[
 m'_0=-m_0+2m_1+2m_2,\qquad m'_1=m_1,\qquad m'_2=m_2,
\]
\[
 D'_0=-D_0,\qquad D'_1=D_1+2D_0,\qquad D'_2=D_2+2D_0.
\]
The full common-exterior map, its inverse and the
reciprocal-section chain below realize these integral maps.

For the actual closed ordinary returns of
\cref{night:P3K.71,night:P3K.73}, with their fixed boundary
collars, variation has a symmetric integral matrix in
these bases. The ambient and product stable frames obey
the exact derivative square and integral relative pairing
\eqref{iv:k29:eq:frame-square}--\eqref{iv:k29:eq:frame-pairing}.

For the canonical scalar loops of \cref{night:P3K.61}, keep
their full source, Cartier line, finite caps and ordinary
closing, with nonzero scalar winding \(J\). The labelled
three-curve plumbing admits no periodic smooth product
intertwining the physical circle and carrying its labelled
curves, vertices and positive complex curve orientations
to constant copies. Its single native \(C_1\) product has
free pair \((J,-J)\), hence right coordinate \(-1\) at
\(J=1\). The actual degree-two ordinary pullback has the
initial variation matrix \eqref{iv:k29:eq:ordinary-initial-matrix},
with the physical source height of \cref{night:P3K.72}.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The common exterior and its integral bases.}
\phantomsection\label{iv:k29:part:exterior}

Let \(C=C_0\cup C_1\cup C_2\) be the three double curves
of the index-one cusp in its given smooth six-sphere. Each
\(C_i\) is a complex projective line, and their common
intersection consists of the two triple points. In the marked
vertex charts, \(q=x_0x_1x_2\) and the curves are the three
coordinate axes. Choose the regular neighbourhood \(N(C)\)
from these coordinate balls and their complex normal tubes,
with the faces rounded equivariantly, and put
\[
                   E_C=S^6\setminus\mathring N(C).
\]
Its orientation is the restriction of the given complex
orientation in these charts.

Orient the two edges \(a_i,b_i\) of each curve from the
first vertex \(v_-\) to the second \(v_+\). Give its two
faces \(f_i^+,f_i^-\) the complex orientations, with
\(\partial f_i^+=a_i-b_i\) and
\(\partial f_i^-=b_i-a_i\). Thus
\[
 \mathsf C_2=\mathbb Z^6\xrightarrow{\mathsf d_2}\mathsf C_1=\mathbb Z^6
                  \xrightarrow{\mathsf d_1}\mathsf C_0=\mathbb Z^2,
 \quad \mathsf d_2=\operatorname{diag}(B,B,B),\quad
 B=\begin{pmatrix}1&-1\\-1&1\end{pmatrix},
\]
\[
 \mathsf d_1=\begin{pmatrix}-1&-1&-1&-1&-1&-1\\
                     1&1&1&1&1&1\end{pmatrix}
\]
in the displayed face order and the edge order
\((a_0,b_0,a_1,b_1,a_2,b_2)\).

Here are integral chain maps retaining the marked generators.
Let \(K_2\) have basis \(c_0,c_1,c_2\), let \(K_1\)
have basis \(e_0,e_1,e_2\), and let \(K_0=\mathsf C_0\), with
\(\partial c_i=0\) and \(\partial e_i=v_+-v_-\).
The projection \(p:\mathsf C_*\to K_*\) and inclusion
\(\iota:K_*\to\mathsf C_*\) are
\[
 \begin{array}{c|cccc}
   &f_i^+&f_i^-&a_i&b_i\\ \hline
 p&0&c_i&e_i&e_i
 \end{array},\qquad
 \iota(c_i)=f_i^++f_i^-,\quad \iota(e_i)=b_i,
\]
and both maps are the identity on the vertices.
They commute with the differentials and satisfy \(p\iota=1\).
The degree-one homotopy defined by
\(H(a_i)=f_i^+\), \(H(b_i)=0\), and zero in the other
degrees satisfies
\[
                      1-\iota p=\partial H+H\partial.
\]
For example its two face values are \(f_i^+,-f_i^+\),
and its two edge values are \(a_i-b_i,0\), exactly the
values of the left side. Thus the maps give inverse integral
homology identifications, including the original curve
orientations.

In \(K_*\), a one-cycle \(\sum_i x_i e_i\) has
\(x_0+x_1+x_2=0\), and its coordinates are exactly
\((x_1,x_2)\) in the basis \(e_1-e_0,e_2-e_0\).
The inverse sends \((r,s)\) to
\((-r-s)e_0+re_1+se_2\). The two-cycle coordinates
are the coefficients of \(c_i\). Consequently
\[
 H_2(C)=\bigoplus_{i=0}^2\mathbb Z[C_i],\qquad
 H_1(C)=\mathbb Z[a_1-a_0]\oplus\mathbb Z[a_2-a_0],
 \qquad H_0(C)=\mathbb Z.
\]
The higher groups vanish. The printed integral projections,
inclusions and coordinate inverses prove the primitivity of
each of these bases.

Triangulate the coordinate balls and tubes compatibly with
these cells. Retraction \(N(C)\to C\), oriented dual
cells, excision and the boundary of the pair give the map
\[
\begin{aligned}
 H^{5-j}(C)&\longrightarrow H^{5-j}(N(C))
 \longrightarrow H_{j+1}(N(C),\partial N(C))\\
 &\longrightarrow H_{j+1}(S^6,E_C)
 \xrightarrow{\partial}H_j(E_C),\qquad 1\leq j\leq4.
\end{aligned}
\]
The first map is the retraction pullback. The second sends
a cochain to its oriented transverse dual chain, with local
intersection coefficient \(+1\); the third is excision.
In these degrees the boundary map is an isomorphism because
the adjacent positive homology groups of \(S^6\) vanish.
Its inverse fills a complement cycle in \(S^6\), restricts
that relative chain by excision, and evaluates its oriented
dual cochain. A different filling changes the relative
chain by the corresponding boundary, so this inverse is
well defined on homology. These are the actual integral
maps used for the complement.

In degree three the dual of \([C_i]\) has boundary the
positive complex normal meridian \(m_i\). Its coefficient
on a complement cycle is linking with \(C_i\): intersect
an oriented bounding four-chain with \(C_i\).
In degree four the two coefficients are the corresponding
linking pairings with \(a_1-a_0,a_2-a_0\).
The local dual cells meet their own cells once and the
others zero times, proving that these coordinate maps
and their displayed dual-cell inverses are integral.
Thus
\begin{equation}
 H_3(E_C;\mathbb Z)=\bigoplus_{i=0}^2\mathbb Zm_i,
 \qquad H_4(E_C;\mathbb Z)=\mathbb Z^2,
 \qquad H_1(E_C;\mathbb Z)=H_2(E_C;\mathbb Z)=0.
 \label{iv:k29:eq:P3K.29.1}
\end{equation}
For degree five, the map
\(H_6(S^6)\to H_6(S^6,E_C)\cong H^0(C)\)
sends the ambient orientation to the constant class one
on the connected \(C\). It is an isomorphism, so
\(H_5(E_C)=0\). Also \(H_6(E_C)=0\) and
\(H_0(E_C)=\mathbb Z\).
A loop in the complement bounds a disc in \(S^6\).
Relative general position makes that disc disjoint from
the two-dimensional strata of \(C\) and from its two
vertices, since \(2+2<6\). The regular-neighbourhood
collar pushes the resulting compact disc into \(E_C\).
This proves \(\pi_1(E_C)=0\).

\paragraph{Relative duality and the boundary maps.}
\phantomsection\label{iv:k29:part:duality}
Use the oriented dual-cell map for \((E_C,\partial E_C)\)
to identify \(H^3(E_C)\) with
\(H_3(E_C,\partial E_C)\). There is no torsion term
because the absolute groups just computed are free.
Let \(D_i\) be the image of the cohomology basis dual
to \(m_i\). The map and its inverse in these coordinates
are
\begin{equation}
 m_j\mathbin{\cdot}D_i=\delta_{ji},\qquad
 D\longmapsto(m_0\mathbin{\cdot}D,
               m_1\mathbin{\cdot}D,m_2\mathbin{\cdot}D),
 \qquad (d_i)\longmapsto\sum_i d_iD_i.
 \label{iv:k29:eq:P3K.29.2}
\end{equation}
The middle absolute-to-relative map is zero: the three
normal meridians have disjoint representatives, and each
has a disjoint small parallel copy in its normal tube.
Their entire absolute intersection matrix therefore
vanishes. The relative groups from duality are
\(H_6(E_C,\partial E_C)=\mathbb Z\),
\(H_3(E_C,\partial E_C)=\mathbb Z^3\) and
\(H_2(E_C,\partial E_C)=\mathbb Z^2\), with all
other relative groups zero.

The exact boundary sequence now gives
\[
 H_j(\partial E_C;\mathbb Z)=
 \begin{cases}
  \mathbb Z,&j=0,5,\\
  \mathbb Z^2,&j=1,4,\\
  \mathbb Z^3,&j=2,3,\\
  0,&\text{otherwise}.
 \end{cases}
\]
Inclusion is an isomorphism in degrees zero, three and
four. The connecting maps
\(H_6(E_C,\partial E_C)\to H_5(\partial E_C)\),
\(H_3(E_C,\partial E_C)\to H_2(\partial E_C)\)
and \(H_2(E_C,\partial E_C)\to H_1(\partial E_C)\)
are isomorphisms. They send a relative chain to its
oriented boundary; the inverse takes that boundary to
its unique relative homology class. Exactness and the
zero middle map prove these inverse assertions. In
particular \(\partial D_i\) is the integral basis
of the second boundary group.

Fill the two tubes other than \(C_i\). The resulting
inclusion \(j_i:E_C\hookrightarrow E_i\) has target
the single-curve exterior. Use the actual product map
\(\chi_i:E_i\to D^3_h\times S^3_{q_H}\) from
\cref{night:P3K.23} (\hyperref[iv:k23:part:products]{the two local products and parameter clutch}), carried by its ambient
isotopy and normal framing. The reverse isotopy and
the reciprocal Hopf-coordinate maps there give
\(\chi_i^{-1}\). The marked orientation is
\([D^3_h][S^3_{q_H}]\), and the positive complex
normal meridian is \(\{h\}\times S^3_{q_H}\).
Thus
\[
 (j_i)_*(m_j)=\delta_{ij}m_i.
\]
For \(j\ne i\), the normal four-disc now filled along
\(C_j\) bounds its meridian. For \(j=i\), the same
positive normal chart carries the generator with
coefficient one.

Choose the boundary normal section of a product
three-disc away from the four marked endpoint directions
of the other two curves. Relative general position
makes its interior miss those curves, since \(3+2<6\).
The tubes can be chosen inside the resulting disjoint
neighbourhoods, so this disc lies in the common exterior
with boundary in \(\partial E_C\). In the product
orientation, the ordered intersection of
\(\{h\}\times S^3\) with \(D^3\times\{q_H\}\)
has sign \((-1)^{3\cdot3}=-1\). Give the disc the
opposite orientation. It then has intersection one
with \(m_i\) and zero with the other meridians, whose
small normal representatives miss this compact disc.
\Cref{iv:k29:eq:P3K.29.2} identifies its class
with \(D_i\); in the native product it is
\(-[D^3_h]\). This specifies the actual oriented
relative cycle used in the single-curve comparison.

\par\medskip\noindent\textbf{The reciprocal-section transfer chain.}\enspace
\phantomsection\label{iv:k29:part:reciprocal-section}
Flop the selected curve \(C_0\), and denote its replacement by
\(C'_0\); the other curves \(C'_1,C'_2\) are the strict transforms.
The common blowup has exceptional surface and normal line
\begin{equation}\label{iv:k29:eq:exceptional-divisor}
 \mathcal E=\mathbb P^1_a\times\mathbb P^1_c,
 \qquad \mathcal L=\mathcal O_{\mathcal E}(-1,-1).
\end{equation}
Here is the coordinate identification with both contractions.
Represent a point of the total line by nonzero vectors
\(a,c\in\mathbb C^2\) and a scalar \(t\), with equivalence
\[
 (a,c,t)\sim(\lambda a,\mu c,(\lambda\mu)^{-1}t),
 \qquad \lambda,\mu\in\mathbb C^*.
\]
The two blowdowns are
\[
 b_0(a,c,t)=([a],a\otimes tc),\qquad
 b'_0(a,c,t)=([c],c\otimes ta).
\]
Their targets are the total spaces of the two bundles
\(\mathcal O_{\mathbb P^1}(-1)\otimes\mathbb C^2\), with the
indicated base. Away from their zero sections both maps have
explicit inverses. Write a nonzero old normal vector as
\(a\otimes w\); its inverse is the class of \((a,w,1)\).
Write a nonzero new normal vector as \(c\otimes z\); its inverse
is the class of \((z,c,1)\). Changing either representative gives
exactly the displayed equivalence. Thus the exterior map is
\(b'_0b_0^{-1}\), with inverse \(b_0(b'_0)^{-1}\).
In a chart with \(a_j=c_k=1\), the common rank-one matrix has
entries \(X_{rs}=t a_r c_s\); on \(X_{jk}\ne0\) its inverse is
\[
 t=X_{jk},\qquad a_r=X_{rk}/X_{jk},
 \qquad c_s=X_{js}/X_{jk}.
\]
These formulas specify the full nonzero coordinate maps.
They preserve the complex orientation. The induced norms obey
\(\|a\otimes tc\|=\|c\otimes ta\|=|t|\|a\|\|c\|\),
which is invariant under the stated equivalence. Use this same
Hermitian norm for the two normal-radius cutoffs; under
the displayed blowdowns its unit circle bundle is the common
boundary of the two normal disc bundles. The remaining curve
tubes and rounded endpoint faces can therefore be chosen on
this identical open exterior.

The strict transforms meet \(\mathcal E\) in four distinct
points \(p_{ij}\), with two points for each of \(C_1,C_2\).
The two points over each endpoint of \(C_0\) are the two
different complex normal directions in the chart
\(q=x_0x_1x_2\). Remove disjoint small complex four-balls
\(B_{ij}\) about these points and put
\(\mathcal E^\circ=\mathcal E\setminus\bigcup\mathring B_{ij}\).
Choose the balls small enough to miss a smooth divisor
\(\mathcal D\) of bidegree \((1,1)\). Such a divisor is the
zero set of a transverse holomorphic section \(\sigma\) of
\(\mathcal L^\vee\) that is nonzero at the four points:
the vanishing condition at each point and the singular-divisor
condition are proper algebraic subsets of the space of
bidegree \((1,1)\) equations, and their finite union has
nonempty complement.

Let \(T\) be the oriented circle transfer to
\(S(\mathcal L)|_{\mathcal E^\circ}\). On an oriented smooth
chain its value is the inverse-image circle bundle, with the
base orientation followed by increasing argument of the
exceptional scalar. This prescription commutes with the
boundary operator, so it induces an integral homology map.
At a fixed \([a]\), the restriction over \(\mathbb P^1_c\)
is the Hopf circle bundle of the old normal \(\mathbb C^2\).
The blowdown carries its orientation to the boundary of the
positive complex normal four-disc. Therefore
\(T[c]=m_0\). The second blowdown gives \(T[a]=m'_0\), with
the same positive complex orientation. More explicitly,
\((w_1,w_2)=(\sin r\,e^{i(\theta+\phi)},
\cos r\,e^{i\theta})\) gives the boundary orientation
\(dr\wedge d\phi\wedge d\theta\): the first two factors
are the positive projective coordinate and the last is the
positive scalar circle.

The map \(H_2(\mathcal E^\circ;\mathbb Z)\to
H_2(\mathcal E;\mathbb Z)\) induced by inclusion is an
isomorphism. Excision identifies the relative chains with
four copies of \((B^4,S^3)\), whose relative groups in
degrees two and three vanish; the exact sequence gives both
injectivity and surjectivity. The two rulings, chosen away
from the deleted balls, thus give an integral basis upstairs
as well. Their intersections with the bidegree \((1,1)\)
divisor are both one, so
\([\mathcal D]=[a]+[c]\) in this basis. Thus an integral
three-chain \(W\) in \(\mathcal E^\circ\) has
\(\partial W=\mathcal D-a-c\). Applying the just specified
chain transfer gives \(\partial T(W)=T[\mathcal D]-T[a]-T[c]\).

On the complement of a small tube about \(\mathcal D\),
the reciprocal of \(\sigma\), divided by its norm, is an
actual unit vector in \(\mathcal L\). Let \(G_\sigma\) be
its graph over \(\mathcal E^\circ\) with that tube removed,
oriented by the base. Projection to the base is the inverse
of the graph parametrization. In a unit frame \(\ell\)
write \(\sigma=f\ell^\vee\); the graph has fibre coordinate
\(f^{-1}/|f^{-1}|\). Along the divisor take the positive
complex normal coordinate \(f=r e^{i\phi}\). The boundary
orientation of the complement of its tube is
\(-\operatorname{or}(\mathcal D)\wedge d\phi\), and the
graph fibre has argument \(-\phi\). Its projection along
the radial tube collar consequently has degree \(+1\) onto
the oriented transfer \(T[\mathcal D]\). The collar supplies
the intervening chain, so this is an equality of the boundary
classes carried by the actual graph, with its sign fixed.
At a deleted ball the graph boundary is minus the lift of
its positively oriented three-sphere. Add the radial collar
chains to the graph and subtract \(T(W)\); denote the resulting
four-chain by \(\widehat G_\sigma\). Its literal integral boundary is
\begin{equation}\label{iv:k29:eq:reciprocal-boundary}
 \partial\widehat G_\sigma
 =T[a]+T[c]-\mu_{00}-\mu_{01}-\mu_{10}-\mu_{11}.
\end{equation}
The added chains give the exact chain equality after the
specified radial identifications.

Each \(\mu_{ij}\) is the positive complex normal meridian
of the strict curve through \(p_{ij}\). In its blowup chart
write the coordinates as \((s,x,y)\), with
\(\mathcal E=\{s=0\}\) and the strict curve
\(\{x=y=0\}\). The lifted sphere has
\((x,y)\in S^3_\epsilon\) and \(s=\rho h(x,y)\), where
\(h\) is a nonvanishing function. The function is
defined on the whole small ball because the divisor misses
that ball. The explicit family
\[
 (x,y)\longmapsto(\rho h(u x,u y),x,y),\qquad 0\le u\le1,
\]
joins this sphere to the constant-scalar normal sphere;
projection to \((x,y)\) is the inverse on every image.
The family avoids the strict curve throughout. Every
additional unit-frame change on \(S^3\) has a real phase
lift \(h=e^{i\vartheta}\), since \(S^3\) is simply
connected, and \(e^{iu\vartheta}\) gives the same explicit
frame comparison. Both constructions preserve the positive
complex normal orientation. Transport along the strict
curve preserves that orientation, hence the two points
belonging to it contribute the same positive meridian.

Push the chain in \eqref{iv:k29:eq:reciprocal-boundary}
through the two explicit blowdowns into their common
exterior. Its compact image and the meridian representatives
are contained in one sufficiently small common truncation.
The meridians of the strict curves can be chosen away from
the endpoint charts, where the exterior identification is
literal. The resulting integral map is
\begin{equation}\label{iv:k29:eq:meridian-flop}
 m'_0=-m_0+2m_1+2m_2,\qquad m'_1=m_1,\qquad m'_2=m_2.
\end{equation}
The inverse map uses the other blowdown and the same chain.

For homology coordinate columns and columns of basis symbols,
use the following explicit transpose dictionary. The matrix
whose columns are the new meridians expressed in
the old meridian basis, and the corresponding matrix for
the relative dual basis, are
\begin{equation}\label{iv:k29:eq:basis-matrices}
 M=\begin{pmatrix}-1&0&0\\2&1&0\\2&0&1\end{pmatrix},
 \qquad Q=M^{-T}
 =\begin{pmatrix}-1&2&2\\0&1&0\\0&0&1\end{pmatrix}.
\end{equation}
Indeed the pairing of the new bases is \(M^TQ=I\).
For the columns of symbols \(m=(m_0,m_1,m_2)^T\) and
\(D=(D_0,D_1,D_2)^T\), the same maps read
\[
 m'=M^T m,\qquad D'=Q^T D=M D.
\]
They have the explicit inverses
\(m=M^T m'\) and \(D=M D'\), because \(M^2=I\).
Writing \(L=M^T\) gives exactly
\(m'=Lm\), \(D'=L^TD\), \(m=Lm'\), and
\(D=L^TD'\); the symbol-column pairing is
\(L(L^T)^T=L^2=I\). In particular
\begin{equation}\label{iv:k29:eq:relative-flop}
 D'_0=-D_0,\qquad D'_1=D_1+2D_0,
 \qquad D'_2=D_2+2D_0.
\end{equation}
These formulas retain the signed product-disc identification
of the preceding duality construction.

For selection of the edge \(C_i\), let \(e_i\) be the
corresponding standard integral coordinate column and put
\[
 v_i=2\sum_{k\ne i}e_k-2e_i,
 \qquad M_i=I+v_i e_i^T,\qquad Q_i=I+e_i v_i^T.
\]
The same blowdown and reciprocal-section construction with
the labels permuted gives these maps. Since
\(e_i^Tv_i=-2\), direct multiplication gives
\(M_i^2=I\), \(Q_i=M_i^T=M_i^{-T}\) and
\(M_i^TQ_i=I\). Thus all three changes and their inverses
are integral, with \(\det M_i=-1\). Their columns give
\(m'_i=-m_i+2\sum_{k\ne i}m_k\), \(m'_k=m_k\),
and \(D'_i=-D_i\), \(D'_k=D_k+2D_i\) for \(k\ne i\).

\par\medskip\noindent\textbf{Variation and the stable frame map.}\enspace
\phantomsection\label{iv:k29:part:variation-symmetry}
Use an actual closed ordinary return \(F:E_C\to E_C\) of
\cref{night:P3K.71,night:P3K.73}, with its stated boundary
product. Its connection gives an orientation-preserving
diffeomorphism equal to the identity on a whole boundary
collar; the reverse connection gives \(F^{-1}\).
On relative chains its variation is the integral map
\[
 \operatorname{Var}_F:C_*(E_C,\partial E_C;\mathbb Z)
       \longrightarrow C_*(E_C;\mathbb Z),\qquad
 [z]\longmapsto F_*z-z.
\]
Changing \(z\) by a boundary chain changes this expression
by zero, and the expression commutes with the boundary
operator. Write
\(\operatorname{Var}_F(D_j)=\sum_i V_{ij}m_i\).
The boundary inclusion is an isomorphism on third homology
by the preceding exterior calculation. Since \(F\) fixes
that boundary, it fixes every absolute meridian class.

Double \(E_C\) along its boundary, with the second copy
oppositely oriented, and extend \(F\) there by the identity.
Join a representative of each \(D_i\) to its reversed
copy to obtain \(\widehat D_i\). The Mayer--Vietoris map
on third homology sends a boundary meridian to the two
copies with opposite signs. Its cokernel is the first
\(\mathbb Z^3\), represented by the \(m_i\). The next
boundary map is onto \(H_2(\partial E_C)=\mathbb Z^3\),
since \(H_2(E_C)=0\); the \(\widehat D_i\) split this
map by their primitive boundary classes. Consequently
\((m_0,m_1,m_2,\widehat D_0,\widehat D_1,\widehat D_2)\)
is an integral basis of the double's third homology.
The meridians have pairwise zero intersections. Their
two-dimensional boundary cycles can be made disjoint in the
five-dimensional boundary, and mirrored perturbations of
the relative cycles give cancelling intersections in the
two halves. The pairing and the induced map are therefore
\[
 \mathcal J=\begin{pmatrix}0&I\\-I&0\end{pmatrix},
 \qquad \mathcal F=\begin{pmatrix}I&V\\0&I\end{pmatrix},
 \qquad \mathcal F^{-1}=\begin{pmatrix}I&-V\\0&I\end{pmatrix}.
\]
The last matrix is induced by the actual inverse return.
Preservation of the oriented intersection form gives
\[
 \mathcal F^T\mathcal J\mathcal F-\mathcal J
       =\begin{pmatrix}0&0\\0&V^T-V\end{pmatrix}=0.
\]
Thus \(V\) is symmetric with integral entries.

For the same return, let \(\sigma'=\sigma g\) be the
actual change between the ambient stable frame and the
chosen product frame. In the stable oriented linear group
the full derivative square and its inverse rearrangement are
\begin{equation}\label{iv:k29:eq:frame-square}
 \begin{aligned}
 c_{\sigma'}(F)(p)&=g(Fp)^{-1}c_\sigma(F)(p)g(p),\\
 c_\sigma(F)(p)&=g(Fp)c_{\sigma'}(F)(p)g(p)^{-1}.
 \end{aligned}
\end{equation}
The exterior is simply connected, so these maps lift to
the universal covering group of the stable oriented linear
group. Fix the derivative lifts to be the identity on the
boundary collar. The polar deformation
\[
 A\longmapsto A(A^TA)^{-s/2},\qquad 0\le s\le1,
\]
with pointwise matrix inverse \((A^TA)^{s/2}A^{-1}\),
identifies the covering group with Spin for its integral
third class \(\eta\). Normalize this class by the left
quaternion generator. Keep the full linear group product
in \eqref{iv:k29:eq:frame-square} throughout.

Here is the integral relative calculation. Choose a cellular
approximation to \(F\) relative to the boundary and a cell
structure having that boundary as a subcomplex. The covering
group is two-connected. Homotope \(g\) to the identity on
the two-skeleton, and homotope \(c_\sigma(F)\) to the identity
there relative to its already constant boundary. Define the
other derivative representative by the same product square
during these homotopies. On the boundary its value remains
\(g(p)^{-1}g(p)=1\) exactly. These homotopies therefore
preserve both relative derivative classes.

On each oriented three-cell every factor is constant on its
boundary. It defines an integer in \(\pi_3\) of the covering
group, identified with its integral third homology by
two-connectivity. Move the three factors into disjoint
subballs by degree-one collapse homotopies relative to the
cell boundary. Their product then represents the sum of
their integers; inversion negates its integer. Thus the
relative three-cochains of the exact product square satisfy
\[
 c_{\sigma'}(F)^*\eta=-F^*g^*\eta+c_\sigma(F)^*\eta+g^*\eta.
\]
On boundary cells the two \(g\) contributions cancel and
the derivative contribution is zero. Evaluation on the
relative dual cycles gives the integral identity
\begin{equation}\label{iv:k29:eq:frame-pairing}
 \left\langle c_{\sigma'}(F)^*\eta-c_\sigma(F)^*\eta,D\right\rangle
       =-\left\langle g^*\eta,F_*D-D\right\rangle.
\end{equation}
The inverse square gives the opposite difference. The chain
\(F_*D-D\) is exactly the absolute variation defined here.
This proves the frame pairing with its integral generator
and the signed relative-disc convention. The specific
product-frame map of \cref{night:P3K.31} applies this pairing
to its explicitly computed third class.

\par\medskip\noindent\textbf{The marked scalar plumbing.}\enspace
For the canonical scalar family of \cref{night:P3K.61},
keep its source, line, finite caps and ordinary closing.
Its full local periods and inverses are
\[
 h(Z,V)=(\kappa qZ,\alpha V),\quad
 h^{-1}(Z',V')=((\kappa q)^{-1}Z',\alpha^{-1}V'),
\]
\[
 B(Z,V)=(gZ,q\eta V),\quad
 B^{-1}(Z',V')=(g^{-1}Z',(q\eta)^{-1}V').
\]
All coefficients are evaluated at the same physical height
\(q\), and \(\eta=\lambda\beta\) has parameter winding
\(J\ne0\); \(\kappa,\alpha,g,\beta\) have their fixed
extending logarithms. The second outer-star map of
\cref{iv:k61:eq:SOC.4} and its inverse are
\[
 \begin{aligned}
 z_1&=(g/\kappa)z_0,&
 N_1^-&=(\eta/\alpha)N_0^-,&
 N_1^+&=\frac{\kappa\alpha}{g\eta}N_0^+,\\
 z_0&=(\kappa/g)z_1,&
 N_0^-&=(\alpha/\eta)N_1^-,&
 N_0^+&=\frac{g\eta}{\kappa\alpha}N_1^+.
 \end{aligned}
\]
In the positive-weight complex normal coordinates
\((\overline{N^-},N^+)\), its determinant is
\[
 \frac{\kappa}{g}\frac{\alpha}{\overline\alpha}
             \frac{\overline\eta}{\eta},
 \qquad \operatorname{wind}\det=-2J.
\]
These are the exact maps in the
\hyperref[iv:k61:part:marked-obstruction]{marked derivative square}.
The labelled curve maps of \cref{iv:k61:eq:curve-ratio}
give its endpoint tangent windings
\(a_*+u_*=0\), \(c_*+v_*=J\).
The positive-normal determinant square for a periodic
equivariant product carrying those labelled curves,
vertices and complex orientations to constant copies has
the integer equation
\[
 (-v_*+u_*)+\operatorname{wind}\kappa
       +2\operatorname{wind}\alpha-(-a_*+c_*)=0.
\]
Its left side is \(-J\), which is nonzero in this family.
The same square includes every invertible positive-weight
normal derivative: its inverse is its adjugate divided by
its nonzero determinant. Thus the full marked plumbing
has the obstruction proved there. The computation uses
the entire outer coefficient map and its inverse.

For the primitive positive scalar loop, use the single native
\(C_1\) product of \cref{night:P3K.62} with these same full
source and line coefficients. Its degree-two parameter
pullback has the boundary arrow
and inverse
\[
 q_H\longmapsto(UH_1U^{-1})q_HH_{-1},\qquad
 q'_H\longmapsto(UH_1^{-1}U^{-1})q'_HH_{-1}^{-1}.
\]
Here the full coefficient, metric and radial maps are
those of the \hyperref[iv:k62:part:ordinary-c1]{ordinary-to-native
comparison}; the displayed angular arrows are their
representatives under its specified coefficient isotopy.
Its inverse-cylinder endpoint is \(L^{-2}\), and its
complete doubled native free pair is \((2,-2)\).
The pullback connection identifies that endpoint with the
square of the single return. On the free-coordinate lattice
the exact map is
\(d:\mathbb Z^2\to2\mathbb Z^2\),
\(d(m,n)=(2m,2n)\), with inverse
\(d^{-1}(u,v)=(u/2,v/2)\).
It gives the primitive native pair \((1,-1)\).
The signed covering seams of \cref{iv:k61:eq:pullback}
and the \hyperref[iv:k62:part:all-windings]{full winding calculation}
carry the return to its positive iterates and its inverse
iterates, respectively. Their native free pair is therefore
\((J,-J)\); at \(J=1\) its right coordinate is \(-1\).
Each map uses the specified source, line, caps and closing.

\par\medskip\noindent\textbf{The doubled ordinary initial matrix.}\enspace
For that canonical scalar family write the initial physical
characteristic pair as \((k_{M,0},\ell_{M,0})=(3H,24\chi)\),
with the page height \(H\) and holomorphic Euler characteristic \(\chi\)
of \cref{night:P3K.72}. Its
\hyperref[iv:k72:part:ordinary-seed]{doubled ordinary product}
is formed by the literal degree-two parameter pullback and
the full native-to-ordinary endpoint \(L^{-2J}\), with
inverse \(L^{2J}\). The period, line and cap maps retain
the full ordinary seam. Specializing its vertical index
to \(n=0\) in
\eqref{iv:k72:eq:SI.35}, \eqref{iv:k72:eq:ordinary-matrix}
and \eqref{iv:k72:eq:SI.36} gives, in the positive meridian
and relative-dual bases constructed above,
\begin{equation}\label{iv:k29:eq:ordinary-initial-matrix}
 V^{(2)}=
 \begin{pmatrix}
 2J-6H&2J&-2J\\
 2J&2J&0\\
 -2J&0&2J
 \end{pmatrix}.
\end{equation}
The off-diagonal entries \(2J,-2J\) and the two nonfixed
diagonal entries \(2J\) are nonzero for the stated scalar
winding. This matrix belongs to the actual doubled ordinary
return through the displayed product comparison and its inverse.

\end{proof}

\begin{theorem}[Reference cusp products and characteristic pairs]\hypertarget{tag-02UB}{}\label{night:P3K.30}
\hypertarget{tag-01U7}{}\label{iv:correction:P3K.30}
\StatementRecord{night:P3K.30}{false}{02UB}{\SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.28}}
\StatementRecord{iv:correction:P3K.30}{proved}{01U7}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.30}}
For the reference pages of \cref{night:P3K.26,night:P3K.28}, let
\(\mu\) be the page-cover degree, let \(h(G)=1/d\), and let
\(aG\) be the marked line point. Put
\(H=\mu a^2/d\) and \(\chi=\chi(\mathcal O_{S_{\rm page}})\).
The degree dictionary to the one-cap and two-cap constructions is,
respectively, \(\mu=m\) and \(\mu=K=m_\infty m_0\), with
inverses \(m=\mu\) and \(K=\mu\). The binding and normal
calculation uses \(\mu\). Its coordinate dictionary is \(\mu=M\),
with inverse \(M=\mu\). The physical line is \(\mathscr M\).
For one positive loop in the specified parameter \(r\), where
\(\lambda=r^\mu\), the meridian-one dual pair and native coordinates are
\begin{equation}\label{iv:k30:eq:reference-pair}
 \begin{aligned}
 k&=-3H,&\ell&=-24\chi,\\
 m_{\rm rel}&=6\chi,&n_{\rm rel}&=3H-6\chi,\\
 s&=H/2-\chi\pmod{28}.
 \end{aligned}
\end{equation}
Here the dual-pair dictionaries are
\((k_U,\ell_U)=(k,\ell)\) and \((k,\ell)=(k_U,\ell_U)\).
The physical pair and its characteristic index are
\[
 (k_M,\ell_M)=(-k_U,-\ell_U)=(3H,24\chi),\qquad
 A_M=H/2-\chi.
\]
The one-cap sign is its norm \(n=\varepsilon\in\{1,-1\}\);
the two-cap sign is \(D=\varepsilon\in\{1,-1\}\).
These are the reference fan, full source line, root sheets and
outer collars in those constructions. The normal product starts
with their specified Cox quaternion frame and transports that frame
by the signed cusp comparison below. Its extending constant rotation
loops leave the characteristic pair unchanged.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The physical line and its meridian-one dual.}
The physical line and the meridian-one line are related by
\(U=\mathscr M^{-1}\). For \(v\in\mathscr M_p\setminus\{0\}\),
\[
 D_{\mathscr M}(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_{\mathscr M}(ze)=z^{-1}e^*,
 \qquad D_{\mathscr M}^{-1}(\xi e^*)=\xi^{-1}e.
\]
The Hermitian form is linear in its second variable. Under
\(e'=be\), both reciprocal formulas transform with the dual
frame \(e'^*=b^{-1}e^*\). They therefore define inverse maps of
punctured line bundles and reverse the physical circle direction.
On the unit spinor sphere the associated-line map is induced by
\((a,b)\mapsto(\overline b,-\overline a)\), whose inverse is
its negative. The determinant pairing and its inverse in
\hyperref[iv:k68:part:hermitian-dual]{the Hermitian dual construction}
carry this map over both spinor discs. The full oriented cap maps in
\hyperref[iv:k68:part:physical-transfer]{the physical transfer}
give \(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\). Cancelling their opposite
product collars gives \(A_M=-A_U\), where
\(A_U=(4k_U-\ell_U)/24\). The subscript \(M\) here names
\(\mathscr M\); the degree is \(\mu\).

\paragraph{The two signed cusp products.}
\phantomsection\label{iv:k30:part:cusp-products}
Use the complete physical characters of
\cref{iv:eq:char:AR.1,iv:eq:char:K28.11} on the selected punctured
cusp disc. Write \(Z=e^{2\pi ip}\), \(V=e^{2\pi i\zeta_2}\),
and use the character \(\upsilon(q)=e^{2\pi i\omega(q)}\)
and \(W(q)=e^{-2\pi iC(q)}\). Their exact supplier dictionary is
\(g=\omega,J=C,U_{\rm character}=\upsilon\), with inverse
\(\omega=g,C=J,\upsilon=e^{2\pi ig}\); the character
\(\upsilon\) and line \(U\) have these stated domains.
All logarithms retain their constants. The suspension and inverse are
\begin{equation}\label{iv:k30:eq:cusp-period}
 \begin{aligned}
 B_\lambda(Z,V)&=(\upsilon(q)^{-1}Z,q\lambda W(q)^{-1}V),\\
 B_\lambda^{-1}(Z,V)&=(\upsilon(q)Z,q^{-1}\lambda^{-1}W(q)V).
 \end{aligned}
\end{equation}
They fix \(q\), so both inverse composites cancel the coefficients
at that same base point. Set
\(\varsigma=\log q/(2\pi i)\), \(v=\log r/(2\pi i)\), and
\[
 \gamma(v)=(\omega,-C-\varsigma-\mu v),\qquad\delta=(0,1).
\]
Translation by \(\gamma(v)\) is the displayed inverse suspension.
The supplier logarithmic coordinate is \(s=\varsigma\), with
inverse \(\varsigma=s\); the central coordinate in
\eqref{iv:k30:eq:reference-pair} is evaluated only modulo 28.

On this collar write the complete inverse-closing multiplier as
\(q^{-\varepsilon}\varphi(q)\), and retain a logarithm
\(\ell_\varphi=\log\varphi/(2\pi i)\).
Here \(\varphi=1\) in the one-cap coordinate and
\(\varphi(q)=(q+t_c)^{m_\infty n_0}\) in the two-cap coordinate,
with the selected cusp disjoint from zero. The reciprocal is
\((q+t_c)^{-m_\infty n_0}\), retaining its complete nonzero germ. The origins are
\begin{equation}\label{iv:k30:eq:cusp-origins}
 \begin{aligned}
 o_\varepsilon(\varsigma,v)
  &=\varepsilon\left(-\frac{\omega\varsigma}{\mu},
       \frac{C\varsigma}{\mu}+\frac{\varsigma^2}{2\mu}+\varsigma v\right)
       -v\ell_\varphi\delta,\\
 \sigma_\varepsilon(\varsigma,v)
  &=\varepsilon\left(\omega v,-Cv-\frac{\mu(v^2-v)}2\right)
       -v\ell_\varphi\delta .
 \end{aligned}
\end{equation}
An origin \((b_1,b_2)\) acts by
\((p,V)\mapsto(p+b_1,e^{2\pi ib_2}V)\); its inverse subtracts
\(b_1\) and uses the reciprocal at the recovered point.
These translations have the source/line transitions and root-sheet
maps of \cref{iv:eq:char:AR.3,iv:eq:char:AR.4,iv:eq:char:K28.12}.
Their parameter differences are, exactly,
\begin{equation}\label{iv:k30:eq:origin-seam}
 \begin{aligned}
 o_\varepsilon(v+1)-o_\varepsilon(v)
     &=\varepsilon\varsigma\delta-\ell_\varphi\delta,\\
 \sigma_\varepsilon(v+1)-\sigma_\varepsilon(v)
     &=\varepsilon\varsigma\delta-\ell_\varphi\delta
                       +\varepsilon\gamma(v),\\
 \gamma(v+1)&=\gamma(v)-\mu\delta .
 \end{aligned}
\end{equation}
The first line is the positive parameter deck
\((v,p,V)\mapsto(v+1,p,q^\varepsilon\varphi^{-1}V)\).
Its inverse decreases \(v\) by one and multiplies by
\(q^{-\varepsilon}\varphi\). Subtracting either origin from
this deck gives the ordinary identity or the integral cusp period
\(-\varepsilon\gamma(v)\), respectively. These are full maps
on the logarithmic cover; the last line retains the moving period.

For initial \(v\) and \(\lambda_0=e^{2\pi i\mu v}\), the
bounded cusp-origin increment is the torus map with coefficients
\begin{equation}\label{iv:k30:eq:bounded-map}
 \Psi_\theta(v)=\left(
 \upsilon^{\varepsilon\theta},
 (W\lambda_0^{-1})^{\varepsilon\theta}
 e^{-\pi i\varepsilon\mu\theta(\theta-1)}
 \varphi^{-\theta}\right),\qquad \theta\in\mathbb R.
\end{equation}
Its inverse uses the two reciprocal coefficients. On each bounded
angular interval the specified logarithms make both maps nonzero
smooth torus maps in the same unimodular Cox charts. Direct addition
of origin differences gives the complete collar identity
\[
 \Psi_{\theta+1}(v)=\Psi_\theta(v+1)\Psi_1(v).
\]
This holds on open endpoint collars, so it gives the parameter seam
with all derivatives. Branch change
\(\ell_\varphi\mapsto\ell_\varphi+j\) contributes the
retained origin gauge \(e^{-2\pi ijv}\) and its reciprocal.

Put \(F_\varepsilon=\sigma_\varepsilon-o_\varepsilon\).
The common closing unit cancels in this difference, and
\begin{equation}\label{iv:k30:eq:origin-difference}
 F_\varepsilon(v+\theta)-F_\varepsilon(v)
 =\varepsilon\theta\gamma(v)
       -\frac{\varepsilon\mu\theta(\theta-1)}2\delta .
\end{equation}
The full translation and inverse are obtained by exponentiating its
two components and their negatives. The complete source-root descents are
\[
 o_\varepsilon(\varsigma+2\mu,v)-o_\varepsilon(\varsigma,v)
       =-2\varepsilon\gamma(v)+2\varepsilon\mu\delta,
 \qquad
 \sigma_\varepsilon(\varsigma+2\mu,v)-\sigma_\varepsilon(\varsigma,v)=0.
\]
They retain the bounded units because their chosen logarithms are
single-valued on the cusp disc. On \(q=z^{2\mu}\), changing
\(\varsigma\) by \(2\mu\) changes this difference by
\(-2\varepsilon\mu\theta\delta\). This is the complete
boundary-gauge transition of the supplied roots, including every
intermediate \(\theta\); the root changes the cusp base only.
The parameter remains one positive loop in \(r\).

\paragraph{The norm and product coordinates carried by these maps.}
Use the full frame, product and radial comparisons in
\hyperref[iv:k32:part:parameter-closing]{the parameter closing construction},
restricted to this punctured collar. Its dictionary is
\(\nu=\mu,g=\omega,J=C,s=\varsigma\), with the reverse
identities, and with no added-site redistribution. Its frame factor
\(\wp(p)>0\) carries \(V\) to \(\wp(p)V\), and its inverse
divides by \(\wp\) at the recovered source point. Thus the full
suspension coefficient in that frame is
\[
 e^{2\pi iC}qr^\mu\frac{\wp(p-\omega)}{\wp(p)},
\]
and its inverse has coefficient
\(e^{-2\pi iC}q^{-1}r^{-\mu}\wp(p+\omega)/\wp(p)\).
The complete flat logarithm is
\[
 L=2\pi iC+\log q+\mu\log r
                  +\log\wp(p-\omega)-\log\wp(p).
\]
The supplied affine-log identity makes \(L\) independent of the
elliptic source point, retaining its base and parameter dependence.
Use the full contraction factor \(\exp(\Re L)<1\) and set
\(\hbar=-\log|\wp(p)V|/\Re L\). Its supplier coordinate is
\(x=\hbar\), with inverse \(\hbar=x\). In the transported
product labels the complete increasing radial lift \(\gimel_p\)
satisfies \(\gimel_p(\hbar+1)=\gimel_p(\hbar)+1\).
The radial map multiplies by
\(\exp((\hbar-\gimel_p(\hbar))\Re L)\), and its inverse by
\(\exp((\hbar'-\gimel_p^{-1}(\hbar'))\Re L)\), where
\(\hbar'=\gimel_p(\hbar)\).
The unitary product comparison shifts the source by
\(-(\hbar+\daleth(-\hbar))\omega\) and multiplies the line by
\(e^{i(\hbar+\daleth(-\hbar))\Im L}\); its inverse uses the
opposite translation and reciprocal phase at that same \(\hbar\).
The supplier's endpoint-flat function \(\daleth\) and all transverse
source and parameter data remain literal in these maps.
All these are the supplying maps under the displayed identities.
Define \(\mathcal P\) by applying the frame map, this product map,
the radial map, and the frame inverse in that order. Its inverse
applies the frame map, radial inverse, product inverse, and frame
inverse. Every ratio uses its recovered source point. Conjugating
the physical translation by \(\theta\gamma\) by
\(\mathcal P\) therefore gives the prescribed marked circle flow,
with inverse obtained by replacing \(\theta\) by \(-\theta\).
Carry the two origins and both sides of their deck squares by these
same source and target comparisons. The quadratic \(\delta\) term
in \eqref{iv:k30:eq:origin-difference} is a physical circle action;
its circle-orbit map is the identity. The remaining orbit map is
\(R_{\varepsilon\theta}\), equivalently the positive flow for
\(\beta=\varepsilon\gamma\). The inverse angle identity is
\(\gamma=\varepsilon\beta\). The full norm comparison just
displayed fixes the meaning of these circle coordinates.

\paragraph{The smooth node extension and normal inverse.}
Apply \hyperref[iv:f9:part:conifold-product]{the conifold product}
and \hyperref[iv:f9:part:relative-product]{its relative version}
to \(xy=uv\). To separate the logarithmic parameter \(v\) from
the first chart, write the supplier's chart coordinates as
\((x,\xi,\eta)\), with dictionary
\((v_{\rm supplier},z_{\rm supplier})=(\xi,\eta)\)
and its inverse. Thus \(u=x\eta,y=\xi\eta\).
The second chart is \((u,y,w)\), with \(x=uw,v_{\rm supplier}=yw\)
and \(w=1/\eta\). The physical weights on \((\xi,\eta)\)
are \((-1,+1)\). The orbit charts are
\((x,y,b)\), \(b=(|\eta|^2-|\xi|^2)/2\), and
\((x,y,b')\), \(b'=(|u|^2-|w|^2)/2\).
On their overlap put \(\varrho=|\eta|^2>0\). Then
\begin{equation}\label{iv:k30:eq:node-overlap}
 2b=\varrho-\frac{|y|^2}{\varrho},\qquad
 2b'=|x|^2\varrho-\varrho^{-1},\qquad
 \frac{db'}{db}
   =\frac{|x|^2+\varrho^{-2}}{1+|y|^2\varrho^{-2}}>0.
\end{equation}
The inverse first recovers the unique positive solution
\(\varrho=b+\sqrt{b^2+|y|^2}\) on this overlap, then uses
the second equation. The two chart domains and their free phase
lifts are those of the supplying Hopf quotient; the chosen quotient
smooth structure includes the collapsed circles at its fixed set.

Let \(\aleph(x,y,b)\) be its complete increasing proper fibre
coordinate, equal to the marked product on the outer collar.
Its supplier dictionary is \(\chi_0=\aleph\), with inverse
\(\aleph=\chi_0\). The source-preserving map and inverse are
\[
 \Phi(x,y,b)=(x,y,\aleph(x,y,b)),\qquad
 \Phi^{-1}(x,y,z)=(x,y,\aleph_{x,y}^{-1}(z)).
\]
Strict positivity of \(\partial_b\aleph\), properness and the
complete flow construction in the supplier give both smooth inverse
maps, including the second chart and the prescribed outer collar.
Consequently the actual extension and inverse are
\begin{equation}\label{iv:k30:eq:node-comparison}
 J_\theta=R_{\varepsilon\theta}\Phi,
 \qquad J_\theta^{-1}=\Phi^{-1}R_{-\varepsilon\theta}.
\end{equation}
They agree with the carried annular map above. This constructs the
node map in its smooth orbit charts without taking a fractional
radial power as a node coordinate.

On the normal quotient along the fixed curve set
\(\mho=\partial_{\Re y}\aleph\), \(\digamma=\partial_{\Im y}\aleph\),
\(\eth=\partial_b\aleph>0\). The second chart uses \(x,b'\).
The maps and their inverses are
\begin{equation}\label{iv:k30:eq:normal-triangle}
 Q=\begin{pmatrix}1&0&0\\0&1&0\\ \mho&\digamma&\eth\end{pmatrix},
 \qquad Q^{-1}=\begin{pmatrix}1&0&0\\0&1&0\\-\mho/\eth&-\digamma/\eth&1/\eth\end{pmatrix}.
\end{equation}
For \(0\le t\le1\), replace \((\mho,\digamma,\eth)\) by
\(((1-t)\mho,(1-t)\digamma,(1-t)\eth+t)\) in both matrices.
Their product remains the identity. The free gamma line and the
source normal quotient give the global exact sequence behind these
triangular matrices. Splittings form an affine space, so these
same fibrewise shear contractions agree on overlaps and are fixed
on the prescribed collar. The derivative of the fixed curve's
source-dependent gamma graph is retained in that shear.
For the sign change let \(T_\varepsilon=\operatorname{diag}(1,1,\varepsilon)\).
The beta derivative is \(T_\varepsilon Q\), with inverse
\(Q^{-1}T_\varepsilon\). Both frames receive the same
\(T_\varepsilon\); their comparison is still \(Q\).
Conjugation by \(T_\varepsilon\) equals conjugation by
\(\varepsilon T_\varepsilon\in SO(3)\). The inverse is the
same constant matrix, so the signed orientation map is retained
at both ends of the normal comparison.

\paragraph{The initial Cox product and the bounded units.}
Use the actual quaternion product of
\cref{iv:correction:P3K.27} and
\hyperref[iv:k23:part:products]{the Cox local products}.
For \(\zeta'=\zeta^{-1}\), \(c_i'=\zeta c_i\), it is
\begin{equation}\label{iv:k30:eq:quaternion-frame}
 q_H=(1+j\zeta)(c_0+j\overline{c_1})
     =(\zeta^{-1}+j)(c_0'+j\overline{c_1'}).
\end{equation}
Its inverse at a fixed sphere point left-multiplies by
\((1+j\zeta)^{-1}=(1-j\zeta)/(1+|\zeta|^2)\), then reads
its complex coefficients as \((c_0,\overline{c_1})\).
The other chart uses \((\zeta^{-1}+j)^{-1}\). These inverse
formulas agree by the stated coordinate transition. The physical
circle, with radian angle \(\vartheta\in\mathbb R/2\pi\mathbb Z\),
acts by \(q_H\mapsto q_He^{-i\vartheta}\), with inverse
\(q_H'\mapsto q_H'e^{i\vartheta}\). Conversion from physical
circle turns to \(\vartheta\) multiplies by \(2\pi\), and its
inverse divides by \(2\pi\). Its Hopf coordinate is
\(q_Hi\overline{q_H}\), with the marked orientation of
\cref{iv:k23:eq:K23.7}. Transport this specified initial frame
by \(dJ_\theta=dR_{\varepsilon\theta}d\Phi\).

For each full torus map \(\Psi_\theta\), let \(E\) be the
integral character matrix of the specified Cox chart: its rows give
\((\zeta,c_0,c_1)\) as monomials in \((q,Z,V)\).
This is the character basis of that unimodular chart, so
\(E\in GL_3(\mathbb Z)\); its inverse gives the reverse monomials.
The identity \(q=\zeta c_0c_1\) says that the sum of its rows is
\((1,0,0)\). This records the actual fan basis without changing it.
Write \((u_1,u_2)\) for the two complete coefficients of
\eqref{iv:k30:eq:bounded-map}. Define
\[
 \iota_\theta=u_1^{E_{12}}u_2^{E_{13}},\qquad
 \kappa_\theta=u_1^{E_{22}}u_2^{E_{23}},\qquad
 \varpi_\theta=u_1^{E_{32}}u_2^{E_{33}}.
\]
Then \(\iota_\theta\kappa_\theta\varpi_\theta=1\), and the
exact chart map is
\[
 (\zeta,c_0,c_1)\longmapsto
 (\iota_\theta(q)\zeta,\kappa_\theta(q)c_0,\varpi_\theta(q)c_1).
\]
Its inverse uses the three reciprocal coefficients at the same
preserved \(q\). Conversely, the monomials given by \(E^{-1}\)
recover \((1,u_1,u_2)\) from these three coefficients. Thus this
chart action is the specified full torus map in both directions.
The three full coefficients have product one. Their complete positive
and unitary coefficient triples are
\[
 (|\iota_\theta|,|\kappa_\theta|,|\varpi_\theta|),\qquad
 (\Gamma_\theta,\Delta_\theta,\Xi_\theta)
 =\left(\frac{\iota_\theta}{|\iota_\theta|},
        \frac{\kappa_\theta}{|\kappa_\theta|},
        \frac{\varpi_\theta}{|\varpi_\theta|}\right).
\]
The reverse coefficient dictionary is
\(\iota_\theta=|\iota_\theta|\Gamma_\theta\),
\(\kappa_\theta=|\kappa_\theta|\Delta_\theta\),
\(\varpi_\theta=|\varpi_\theta|\Xi_\theta\).
Thus taking these two triples and multiplying their corresponding
entries are inverse polar-decomposition maps. Each positive triple
and each unitary triple has product one. Their chart maps and
reciprocal inverses at the preserved base \(q\) are, explicitly,
\[
 \begin{aligned}
 (\zeta,c_0,c_1)&\longmapsto
 (|\iota_\theta|\zeta,|\kappa_\theta|c_0,|\varpi_\theta|c_1),\\
 (\zeta,c_0,c_1)&\longmapsto
 (|\iota_\theta|^{-1}\zeta,|\kappa_\theta|^{-1}c_0,
                                      |\varpi_\theta|^{-1}c_1),\\
 (\zeta,c_0,c_1)&\longmapsto
 (\Gamma_\theta\zeta,\Delta_\theta c_0,\Xi_\theta c_1),\\
 (\zeta,c_0,c_1)&\longmapsto
 (\Gamma_\theta^{-1}\zeta,\Delta_\theta^{-1}c_0,
                                      \Xi_\theta^{-1}c_1).
 \end{aligned}
\]
The product-one identities show that every displayed arrow preserves
\(q=\zeta c_0c_1\), including at zero coordinates. Hence their
coefficients are evaluated at the same recovered base point.
Composing the positive and unitary maps in either order gives
\[
 (|\iota_\theta|\Gamma_\theta\zeta,
  |\kappa_\theta|\Delta_\theta c_0,
  |\varpi_\theta|\Xi_\theta c_1)
       =(\iota_\theta\zeta,\kappa_\theta c_0,\varpi_\theta c_1).
\]
The reverse composites give the three full reciprocal coefficients.
Apply these identical positive arrows to both compared products.

Here are their full derivative maps. Write \((f_1,f_2,f_3)\) for
each of the three displayed coefficient triples, with its stated
forward map. The differentials, with all source and parameter
variables retained, are
\[
 \begin{pmatrix}d(f_1\zeta)\\d(f_2c_0)\\d(f_3c_1)\end{pmatrix}
 =\operatorname{diag}(f_1,f_2,f_3)
       \begin{pmatrix}d\zeta\\dc_0\\dc_1\end{pmatrix}
  +\operatorname{diag}(\zeta,c_0,c_1)
       \begin{pmatrix}df_1\\df_2\\df_3\end{pmatrix}.
\]
At the image \((f_1\zeta,f_2c_0,f_3c_1)\), the inverse differential is
\[
 \begin{pmatrix}d\zeta\\dc_0\\dc_1\end{pmatrix}
 =\operatorname{diag}(f_1^{-1},f_2^{-1},f_3^{-1})
       \begin{pmatrix}d(f_1\zeta)\\d(f_2c_0)\\d(f_3c_1)\end{pmatrix}
 -\operatorname{diag}(\zeta/f_1,c_0/f_2,c_1/f_3)
       \begin{pmatrix}df_1\\df_2\\df_3\end{pmatrix}.
\]
These formulas are real differentials for the positive and unitary
maps. For each \(z\) in the full coefficient triple,
\[
 d|z|=\frac{\Re(\overline z\,dz)}{|z|}
      =\frac{\overline z\,dz+z\,d\overline z}{2|z|},\qquad
 d(z/|z|)=\frac{dz}{|z|}-\frac{z}{|z|^2}\,d|z|.
\]
For a full holomorphic coefficient, \(dz\) contains its
\(\partial_q z\,dq\) term, and \(d\overline z\) contains
\(\overline{\partial_q z}\,d\overline q\); their full parameter
terms are retained as well. Thus the positive and unitary maps
include both \(dq\) and \(d\overline q\), with
\(dq=d(\zeta c_0c_1)\) and its conjugate. Their exact inverse
formulas above retain those same terms at the recovered point.
Substitution gives both derivative inverse composites.
Choose the continuous unitary roots on the angular interval by
\[
 \Lambda_\theta^2=\Delta_\theta\Xi_\theta,
 \qquad \Omega_\theta^2=\Delta_\theta/\Xi_\theta,
 \qquad\Lambda_\theta\Omega_\theta=\Delta_\theta.
\]
The exact restricted action of the supplied quaternion product is
\begin{equation}\label{iv:k30:eq:bounded-quaternion}
 q_H\longmapsto\Lambda_\theta q_H\Omega_\theta,
 \qquad q_H'\longmapsto\Lambda_\theta^{-1}q_H'\Omega_\theta^{-1}.
\end{equation}
Its Hopf normal map is conjugation by \(\Lambda_\theta\), with inverse
conjugation by \(\Lambda_\theta^{-1}\). At the fixed curve all base
units are evaluated at \(q=0\). Their higher terms have zero
normal derivative because \(q=\zeta c_0c_1\) is quadratic in
the normal variables. Full derivatives away from the curve remain
in the preceding exact coefficient maps. Thus this normal rotation
is independent of the fixed-sphere point. Any resulting closed
rotation loop extends by the same linear rotations of the fixed
three-disc; its inverse is the reciprocal rotation. It supplies
no three-dimensional normal-clutch contribution. The comparison
therefore preserves the specified initial Cox frame and the
transported signed product used in the binding calculation.

\paragraph{The binding chart and the parameter angle.}
Use the degree \(\mu\) of the source comparison. The
parameter \(\theta\) of \eqref{iv:k30:eq:bounded-map}
is measured in turns.
Write \(\Theta\in\mathbb R/2\pi\mathbb Z\) for the
radian angle along the positive signed suspension circle.
The source-preserving product maps and their inverses in
\hyperref[iv:k30:part:cusp-products]{the cusp comparison}
carry the binding graph to
\begin{equation}\label{iv:k30:eq:binding-angle}
 \Theta(p,\theta)=2\pi\theta+\Theta(p,0),\qquad
 \theta=\frac{\Theta(p,\theta)-\Theta(p,0)}{2\pi}
       \pmod{\mathbb Z},\qquad p\in T^2.
\end{equation}
Here \(\Theta(p,0)\) contains the complete source, line
and norm-frame phases at the initial parameter. The weighted
Hopf coordinates in \eqref{iv:eq:char:AR.7} and
\eqref{iv:eq:char:K28.9} are measured in turns. Their exact
coordinate dictionary is
\[
 \Theta=2\pi\beta_{\rm supplier},\qquad
 \beta_{\rm supplier}=\Theta/(2\pi).
\]
The source and target are \(\mathbb R/\mathbb Z\) and
\(\mathbb R/2\pi\mathbb Z\); integral turns and full
radian turns correspond. The two inverse angle maps in
\eqref{iv:k30:eq:binding-angle} retain the graph's full
circle-valued winding and the stated positive parameter.

For the one-cap page the polynomial is
\(z_2-\tau z_1^\mu\), the base coordinate is
\(t=z_2/z_1^\mu\), and \(q_b=t-\tau\).
Its page phase is \(\mu\Theta+\arg q_b\).
For the two-cap page, the ordinary character formula is
\[
 \arg(z_2^{m_0}-\tau z_1^{m_\infty})
 =\mu\Theta+\arg(t-\tau)
                    -\varepsilon m_\infty n_0\arg t.
\]
On the regular binding neighbourhood \(\tau\ne0\), set
\begin{equation}\label{iv:k30:eq:binding-coordinate}
 q_b=(t-\tau)(t/\tau)^{-\varepsilon m_\infty n_0}.
\end{equation}
The exponent is integral and the entire second factor is a
nonzero holomorphic unit. The derivative at \(t=\tau\)
is one. The holomorphic inverse on a sufficiently small marked
neighbourhood is the unique solution near \(\tau\) of
\[
 t=\tau+q_b(t/\tau)^{\varepsilon m_\infty n_0}.
\]
Substitution gives both inverse identities. The page collar
has \(|q_b|>0\) in its interior and binding \(q_b=0\).
Its outward tangent points towards this binding: the unit
point-ray vector is \(q_b/|q_b|\), and the outward vector
is \(-q_b/|q_b|\). Multiplication by \(-1\) gives the
map between these vectors and its inverse. Put
\[
 \phi=\arg(z_2^{m_0}-\tau z_1^{m_\infty})
       +\varepsilon m_\infty n_0\arg\tau+\pi.
\]
For the one-cap formula put
\(\phi=\arg(z_2-\tau z_1^\mu)+\pi\).
Thus in both cap cases the outward normal ray satisfies
\begin{equation}\label{iv:k30:eq:binding-ray}
              \alpha=\arg q_b+\pi=\phi-\mu\Theta.
\end{equation}
This is the outward-collar convention in the normal-frame
calculation of \cref{night:P3K.9}. The matrix in
\eqref{iv:k30:eq:normal-matrix} at this outward angle is
\(\operatorname{diag}(-1,-1,1)\) times its matrix at
the point-ray angle. Indeed, the sine and cosine in its first
two rows both change sign, and its third row stays literal.
The complete three-frame map and inverse are
\[
 \mathbb R^3\longrightarrow\mathbb R^3,\qquad
 (x_1,x_2,x_3)\longmapsto(-x_1,-x_2,x_3),\qquad
 (y_1,y_2,y_3)\longmapsto(-y_1,-y_2,y_3).
\]
Both composites are the identity, and its determinant is one.
All arguments use the specified local lifts; their full turns
give the same circle points. The source maps fix \(t=\tau\),
so these coordinates carry the complete binding graph and its
positive parameter direction.

\paragraph{The normal quotient and the complete clutch.}
\phantomsection\label{iv:k30:part:normal-clutch}
The derivative of this circle-valued graph is a global
one-form on the source torus. In a local lift the source
shear subtracts \(d\Theta(p,0)\) from the relative
angle component; its inverse adds the same form. These
maps agree under changes of lift. After this shear, the
common outward-page and inward-compression tangent is
\[
 (\cos\alpha,\sin\alpha,\rho,0),\qquad \rho>0.
\]
In the real \(q_b\)-plane, parameter radius and relative
angle coordinates, the quotient map and its inverse are
\begin{equation}\label{iv:k30:eq:normal-quotient}
 \begin{aligned}
 [(v_q,v_r,v_\eta)]&\longmapsto
       \bigl(v_q-\rho^{-1}v_r(\cos\alpha,\sin\alpha),v_\eta\bigr),\\
 (w,v_\eta)&\longmapsto[(w,0,v_\eta)].
 \end{aligned}
\end{equation}
The first map kills the stated tangent. The reverse
composition changes a representative by \(v_r/\rho\)
times that tangent, so both are inverse quotient maps.
The positive \(\rho\) factors and the source shears
contract through invertible maps. The collar rounding
remains in the same positive radial half-space.

Project the two Cartesian parameter vectors, reverse both,
and use the positive reference rescalings. In
turn coordinates their radial-relative coefficients are
\((\cos2\pi\theta,-\sin2\pi\theta)\) and
\((\sin2\pi\theta,\cos2\pi\theta)\). The resulting
oriented normal matrix is
\begin{equation}\label{iv:k30:eq:normal-matrix}
 \begin{pmatrix}
 -\sin\alpha&\cos(2\pi\theta)\cos\alpha&\sin(2\pi\theta)\cos\alpha\\
 \cos\alpha&\cos(2\pi\theta)\sin\alpha&\sin(2\pi\theta)\sin\alpha\\
 0&\sin(2\pi\theta)&-\cos(2\pi\theta)
 \end{pmatrix}.
\end{equation}
Its columns are orthonormal and have determinant one;
its inverse is its transpose. Substitution of
\(2\pi\theta\) for the second argument of the radian
matrix gives exactly this displayed matrix; division
of that argument by \(2\pi\) is the inverse coordinate map. The signed normal change is
\(T_\varepsilon=\operatorname{diag}(1,1,\varepsilon)\),
with inverse itself. It acts on both reference frames.
Their clutch is conjugated by \(T_\varepsilon\), also
by \(\varepsilon T_\varepsilon\in SO(3)\), so its
cubic trace and Pontryagin pairing are preserved.

The compression is the marked solid torus minus
a ball. Its tangent bundle is trivial and the orbit has
stably trivial tangent bundle, so its oriented normal
three-plane bundle has \(w_2=0\). The obstruction
groups in dimensions at most three give its frame. The
fixed-sphere comparison is a map \(S^2\to SO(3)\);
\(\pi_2(SO(3))=0\) extends it over the fixed disc.
Transport this frame by the same signed suspension flow.
In product coordinates write its orthonormal matrix as
\(\Upsilon(p)\), independent of \(\theta\).

Define the two full clutch factors by
\[
 \begin{aligned}
 \beth(p)&=\Upsilon(p)^{-1}R_z(-\mu\Theta(p,0)),\\
 \jmath(\theta)&=R_z(\phi-2\pi\mu\theta)
 \begin{pmatrix}
 0&\cos(2\pi\theta)&\sin(2\pi\theta)\\
 1&0&0\\0&\sin(2\pi\theta)&-\cos(2\pi\theta)
 \end{pmatrix}.
 \end{aligned}
\]
The first is pulled back from \(T^2\) and the second
from the parameter circle. Their inverse maps are
\[
 \begin{aligned}
 \beth(p)^{-1}&=R_z(\mu\Theta(p,0))\Upsilon(p),\\
 \jmath(\theta)^{-1}&=
 \begin{pmatrix}
 0&1&0\\\cos(2\pi\theta)&0&\sin(2\pi\theta)\\
 \sin(2\pi\theta)&0&-\cos(2\pi\theta)
 \end{pmatrix}R_z(-\phi+2\pi\mu\theta).
 \end{aligned}
\]
Multiplication of \eqref{iv:k30:eq:normal-matrix} on the
left by \(\Upsilon(p)^{-1}\), with
\(\alpha=\phi-\mu\Theta(p,\theta)\), gives the full
clutch. The factorization and its inverse are
\begin{equation}\label{iv:k30:eq:normal-clutch}
 \beth(p)\jmath(\theta),\qquad
 \jmath(\theta)^{-1}\beth(p)^{-1}.
\end{equation}
Indeed \(R_z(\alpha)\) times the displayed parameter
matrix is exactly \eqref{iv:k30:eq:normal-matrix}, and
\(\Theta(p,\theta)=2\pi\theta+\Theta(p,0)\) gives
the stated factors. Their reverse products are identities.
The integer \(\mu\) makes both factors global through
all argument changes and graph windings.

For these actual factors the Maurer identities are
\[
 \begin{aligned}
 d(\beth^{-1}d\beth)&=-(\beth^{-1}d\beth)^2,\\
 d(d\jmath\,\jmath^{-1})&=(d\jmath\,\jmath^{-1})^2.
 \end{aligned}
\]
Direct expansion gives the full transgression
\[
 \begin{aligned}
 \operatorname{tr}(((\beth\jmath)^{-1}d(\beth\jmath))^3)
 &=\operatorname{tr}((\beth^{-1}d\beth)^3)
   +\operatorname{tr}((d\jmath\,\jmath^{-1})^3)\\
 &\quad-3d\operatorname{tr}
       (\beth^{-1}d\beth\wedge d\jmath\,\jmath^{-1}).
 \end{aligned}
\]
The first two cubic forms vanish on their respective
two-dimensional and one-dimensional domains. The last
form is exact on the closed marked \(T^3\), so its
integral is zero. The collar connection
\(\varkappa(\beth\jmath)^{-1}d(\beth\jmath)\), \(0\le\varkappa\le1\),
has curvature
\[
 d\varkappa\wedge((\beth\jmath)^{-1}d(\beth\jmath))
 +(\varkappa^2-\varkappa)((\beth\jmath)^{-1}d(\beth\jmath))^2.
\]
Integrating minus the trace of its square divided by
\(8\pi^2\) along the interval gives
\(\operatorname{tr}(((\beth\jmath)^{-1}d(\beth\jmath))^3)/(24\pi^2)\).
Thus the matched collar construction yields
\begin{equation}\label{iv:k30:eq:normal-pairing}
             \langle p_1(\bar\nu),[\bar X]\rangle=0.
\end{equation}
All forms are defined on \(SO(3)\) itself, including
the one-dimensional frame classes. The integral pairing
maps to zero under the injective map \(\mathbb Z\to\mathbb R\),
which proves its stated integral value.

The preceding computation uses the initial Cox frame fixed in
\eqref{iv:k30:eq:quaternion-frame}. The complete positive and
unitary coefficient maps, their real derivatives and their inverse
composites in the source comparison carry that frame to the
displayed normal quotient. The node derivative is
\eqref{iv:k30:eq:normal-triangle}, with its full triangular
inverse and contraction. The signed map acts on both frames.
The residual quaternion rotation is constant along the fixed
sphere. The full unitary map in
\eqref{iv:k30:eq:bounded-quaternion} gives its extension on
the fixed disc in \(\operatorname{Im}\mathbb H\) by
\[
 (\theta,x)\longmapsto
 (\theta,\Lambda_\theta(0)x\Lambda_\theta(0)^{-1}),\qquad
 (\theta,x)\longmapsto
 (\theta,\Lambda_\theta(0)^{-1}x\Lambda_\theta(0)).
\]
These maps are reciprocal, and restriction to the unit sphere
gives exactly the supplied normal rotation. On chart overlaps and
the parameter seam the supplied boundary rotations agree under
their full coefficient and reference maps. Their disc extensions
are real linear: for \(x\ne0\) their value is \(|x|\)
times their value at \(x/|x|\), and both fix zero. Thus the
same overlap and seam equalities hold on the whole disc. A
central sign change in a quaternion lift also leaves this
conjugation unchanged. These reciprocal maps therefore glue
with the complete parameter loop and carry the computed normal
pairing across the fixed tube.

\paragraph{The integral characteristic pair and native coordinates.}
\phantomsection\label{iv:k30:part:integer-coordinates}
The compact Jacobian pages in
\eqref{iv:eq:char:AR.13} and \eqref{iv:eq:char:K28.28}
have tangent Pontryagin number \(-24\chi\).
For each stated one-cap and two-cap source, the line section
meets the identity component of every remaining reducible fibre
and every reduced root. Good roots are irreducible. The complete
line comparisons in
\hyperref[iv:proof:K26:part-5]{the one-cap height calculation}
and \eqref{iv:eq:char:K28.29} therefore give
\[
 H=\frac{\mu a^2}{d}
   =2\chi+2(P_{aG'}\cdot O)\in2\mathbb Z,
 \qquad c_1(N)^2=-H.
\]
Here the quadratic starred case uses the corrected line
\(N\) of \eqref{iv:eq:char:K28.21}, with its full
component correction. The signed trace cap maps identify the oriented doubled page
and its relative line class with \(\bar X\). Use the normal
sphere projection
\(\operatorname{pr}:S(\bar\nu)\to\bar X\).
Its vertical Euler class defines the determinant class \(\Pi\)
through the Gysin construction of \cref{night:P3K.7}:
\[
 e(T_{\rm vert})=2c_1(U)-\operatorname{pr}^*\Pi.
\]
The vertical Euler class and \(2c_1(U)\) both have
meridian integral two. Their difference therefore lies in the
image of the injective pullback in the Gysin sequence, which
gives the unique base class \(\Pi\).
The full dual-line and cap comparison gives
\(\Pi|_{\rm page}=-2c_1(N)\), and its restriction to
the product compression cap is zero. The boundary gauge
difference lies in the Mayer--Vietoris image of
\(H^1(T^3;\mathbb Z)\). The full cap calculation in
\cref{night:P3K.5,night:P3K.7} shows that its square and
its product with the extended page-line class evaluate to zero.
Consequently the determinant square is four times the complete
relative page-line square. Thus
\begin{equation}\label{iv:k30:eq:page-characteristics}
 \langle\Pi^2,[\bar X]\rangle=-4H,\qquad
 \langle p_1(T\bar X),[\bar X]\rangle=-24\chi.
\end{equation}
The stable tangent maps
\(T_{\rm vert}\oplus\mathbb R\cong\operatorname{pr}^*\bar\nu\)
and
\(TS(\bar\nu)\oplus\mathbb R
\cong\operatorname{pr}^*(T\bar X\oplus\bar\nu)\)
are induced by the radial normal vector and a horizontal splitting;
their inverses separate the vertical, radial and horizontal vectors.
They give \(e(T_{\rm vert})^2=\operatorname{pr}^*p_1(\bar\nu)\)
and the corresponding tangent Pontryagin identity. The positive
meridian convention gives
\(\operatorname{pr}_*c_1(U)=1\). For the following
pairing calculation use the coefficient maps
\[
 H^j(Y;\mathbb Z)\longrightarrow H^j(Y;\mathbb Q),
 \qquad c\longmapsto c\otimes1,
 \qquad Y=\bar X\ \hbox{or}\ S(\bar\nu).
\]
They are induced by the cochain map sending each integer value
\(n\) to \(n/1\). Thus they commute with pullback and
cup product. Fibre integration uses the same oriented fibre
chains over both coefficient rings, so it commutes with these
maps as well. Expanding the Euler-class identity, applying
fibre integration and dividing by four in \(\mathbb Q\)
gives the first identity below. Multiplying the Euler-class
identity by \(c_1(U)\) before fibre integration gives the
second; the stable tangent identity gives the third:
\[
 \begin{aligned}
 \operatorname{pr}_*(c_1(U)^2\otimes1)&=\Pi\otimes1,\\
 \operatorname{pr}_*(c_1(U)^3\otimes1)
       &=\frac{(p_1(\bar\nu)+3\Pi^2)\otimes1}{4},\\
 \operatorname{pr}_*((p_1(TS(\bar\nu))c_1(U))\otimes1)
       &=(p_1(T\bar X)+p_1(\bar\nu))\otimes1.
 \end{aligned}
\]
Evaluation on the same oriented fundamental cycle satisfies
\(\langle c\otimes1,[Y]\rangle
 =\langle c,[Y]\rangle/1\). The map
\(\mathbb Z\to\mathbb Q\), \(n\mapsto n/1\), is
injective and has inverse \(n/1\mapsto n\) on its image.
Consequently these evaluations determine the integral
characteristic pairings. The oriented trace maps of
\cref{night:P3K.7}, with the full signed source and cap
identifications above, carry both pairings to the meridian-one
return. Hence
\begin{equation}\label{iv:k30:eq:dual-characteristics}
 \begin{aligned}
 k_U&=\frac{\langle p_1(\bar\nu)+3\Pi^2,[\bar X]\rangle}{4},\\
 \ell_U&=\langle p_1(T\bar X)+p_1(\bar\nu),[\bar X]\rangle.
 \end{aligned}
\end{equation}
Equations \eqref{iv:k30:eq:normal-pairing} and
\eqref{iv:k30:eq:page-characteristics} give
\((k_U,\ell_U)=(-3H,-24\chi)\) and
\(A_U=(4k_U-\ell_U)/24=\chi-H/2\).
The full reciprocal line map and both spinor cap maps at the
start of this proof carry the physical line to its dual and back.
Their first-to-second transfers are
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\). Applying those maps to
the common oriented collars gives
\[
 (k_M,\ell_M)=(-k_U,-\ell_U)=(3H,24\chi),\qquad
 A_M=-A_U=H/2-\chi.
\]
The free native coordinate map and its inverse are
\begin{equation}\label{iv:k30:eq:native-coordinates}
 \begin{aligned}
 (k_U,\ell_U)&\longmapsto
    (m_{\rm rel},n_{\rm rel})=(-\ell_U/4,-k_U+\ell_U/4),\\
 (m_{\rm rel},n_{\rm rel})&\longmapsto
    (k_U,\ell_U)=(-m_{\rm rel}-n_{\rm rel},-4m_{\rm rel}).
 \end{aligned}
\end{equation}
These are inverse homomorphisms between
\(\mathbb Z\times4\mathbb Z\) and \(\mathbb Z^2\).
Their physical form is
\((k_M,\ell_M)=(m_{\rm rel}+n_{\rm rel},4m_{\rm rel})\),
with inverse \((\ell_M/4,k_M-\ell_M/4)\).
The central coordinate is the image of \(A_M\) in
\(\mathbb Z/28\). Substitution yields
\((m_{\rm rel},n_{\rm rel})=(6\chi,3H-6\chi)\) and
\(s=H/2-\chi\pmod{28}\), proving
\eqref{iv:k30:eq:reference-pair} for the specified positive
\(r\)-loop and both stated cap signs.

\end{proof}

\begin{theorem}[Product frames, flop resets and scalar fans]\hypertarget{tag-02UC}{}\label{night:P3K.31}
\hypertarget{tag-01U8}{}\label{iv:correction:P3K.31}
\StatementRecord{night:P3K.31}{false}{02UC}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.10}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.24}, \SeriesRef{night:P3K.25}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.27}, \SeriesRef{night:P3K.29}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.73}}
\StatementRecord{iv:correction:P3K.31}{proved}{01U8}{\SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.31}}
Use the marked common exterior of \cref{night:P3K.29}
and the prescribed positive return, equal to the identity
on its full boundary collar. In the selected first-resolution
product, the frame differs from the ambient stable frame
by the positive class \(e_i\). Its relative coordinates
\((m,n,s)\in\mathbb Z^2\oplus\mathbb Z/28\) satisfy
\[
 V_{ii}=-m-n,\qquad \delta_i=-m+n.
\]
The common-link flop changes the ambient third frame
class by \(2e_i\). Its composition with the
orientation-preserving complex-normal reset
\(U(y,q)=(Jy,Jq)\), where
\(J(q)=\mathbf k\overline q\mathbf k^{-1}\), gives
the mutually inverse relative-coordinate arrows
\[
 (m,n,s)\longmapsto(m+2n,-n,s+n),\qquad
 (\mu,\nu,\sigma)\longmapsto(\mu+2\nu,-\nu,\sigma+\nu).
\]

For the primitive scalar family of
\cref{night:P3K.64} (\hyperref[iv:k64:part:primitive-application]{the primitive-source application}), retain its
fixed source, physical line, ordinary cap and positive
scalar loop. For every integer \(n\), on
\(T_n=T(e_1+ne_2,e_2)\) its physical cocharacter has
coordinates \((r_\delta,s_\delta)=(0,1)\), and
\[
 S(r_\delta,s_\delta)
   =\mathcal N(r_\delta,s_\delta)
   =r_\delta^2-r_\delta s_\delta+s_\delta^2=1,
 \qquad A(T_n)=3-\frac{n(n-1)}2\pmod{28}.
\]
In particular \(A(T_0)=3\) and \(A(T_2)=2\), so the
physical return does not factor through this norm
projection. For the whole-zero \(I_1\) scalar families
and chosen constructed loops of \cref{night:P3K.73},
the full marked period matrix, cap data, initial variation
and derivative, and ordered basis give the return by
\cref{night:P3K.31} (\hyperref[iv:correction:k31:part:fan-transport]{the full ordered-fan application}).
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{Ambient derivatives and the marked single-curve product.}
\phantomsection\label{iv:k31:part:ambient-product}

Put \(E=E_C\), with the common exterior and positive integral
bases of \cref{iv:k29:eq:P3K.29.1,iv:k29:eq:P3K.29.2}.
Write \(\mu_j\) for the positive complex normal meridian
denoted \(m_j\) there, and retain
\(\mu_j\cdot D_i=\delta_{ji}\). Let \(F:E\to E\) be the
given positive return, equal to the identity on its full
boundary collar. Its inverse uses the reversed transport.
Write
\[
 \operatorname{Var}_F(D_j)=F_*D_j-D_j
                =\sum_k V_{kj}\mu_k.
\]
Choose an oriented stable frame \(\sigma\) of
\(TS^6\oplus\mathbb R\), restricted to \(E\). In this
frame the derivative and its reciprocal satisfy
\[
 c_\sigma(F)(p)=\sigma(Fp)^{-1}(dF_p\oplus1)\sigma(p),
 \qquad
 c_\sigma(F^{-1})(Fp)=c_\sigma(F)(p)^{-1}.
\]
They lie in \(G=GL^+_7(\mathbb R)\). The simple connectivity
of \(E\) and connectedness of its boundary, proved in
the cited exterior calculation, give their unique lifts to
\(\widetilde G\) that are one on the whole boundary collar.
Use the integral third class \(\eta\) of \(\widetilde G\)
normalized by the left quaternion map \(q\mapsto L_q\).
The polar deformation and its pointwise inverse are
\[
 r_t(A)=A(A^TA)^{-t/2},\qquad
 r_t(A)^{-1}=(A^TA)^{t/2}A^{-1}.
\]
Its identity-based lift identifies this third class with
the normalized class on \(\operatorname{Spin}(7)\), as in
\cref{iv:k29:eq:frame-square,iv:k29:eq:frame-pairing}.
The derivative identities above retain multiplication in
the full covering group. Define
\begin{equation}\label{iv:k31:eq:ambient-derivative}
       \delta_i=\langle c_\sigma(F)^*\eta,D_i\rangle .
\end{equation}
The physical central coordinate is the oriented closed
return \(s\in\mathbb Z/28\), with the generator of
\cref{night:P3K.23} (\hyperref[iv:k23:part:central-sign]{the oriented central plumbing}).

A second global stable frame is \(\sigma a\), where
\(a:S^6\to G\) has a lift to \(\widetilde G\). Its
third class vanishes because \(H^3(S^6;\mathbb Z)=0\).
The full frame square and relative pairing of
\cref{iv:k29:eq:frame-square,iv:k29:eq:frame-pairing}
therefore give
\[
 c_{\sigma a}(F)(p)=a(Fp)^{-1}c_\sigma(F)(p)a(p),
 \qquad
 \delta_i^{\,\sigma a}-\delta_i^\sigma
       =-\langle a^*\eta,\operatorname{Var}_F(D_i)\rangle=0.
\]
This identifies the ambient third-class evaluations for
the two chosen global frames.

\paragraph{Restriction to the common exterior.}
\phantomsection\label{iv:k31:part:single-curve-restriction}

Fill the two curve tubes other than \(C_i\), and let
\(j_i:E\hookrightarrow E_i\) be the resulting inclusion.
The marked product and its inverse from
\cref{night:P3K.29} (\hyperref[iv:k29:part:duality]{relative duality and boundary maps}) and \cref{night:P3K.23} (\hyperref[iv:k23:part:products]{the two local products and parameter clutch}) are
\[
 \chi_i:E_i\longrightarrow D^3_h\times S^3_q,\qquad
 \chi_i^{-1}:D^3_h\times S^3_q\longrightarrow E_i.
\]
The ambient isotopy, its reverse and the reciprocal Hopf
coordinates carry the original boundary and normal framing.
Let \(\bar\mu_i\) be the positive complex normal meridian
in \(E_i\). On absolute homology,
\[
                    (j_i)_*\mu_j=\delta_{ij}\bar\mu_i.
\]
The other meridians bound the filled normal four-discs;
the selected one keeps its positive complex normal chart.

The corresponding relative map goes in the opposite
direction. Put
\(A_i=\partial E_i\cup\overline{E_i\setminus E}\).
Choose collared regular neighbourhoods and a compatible
triangulation, so \(E_i=E\cup A_i\) and
\(E\cap A_i=\partial E\) after the collar identification.
The quotient of relative cellular chains, followed by
excision, is
\[
 C_*(E_i,\partial E_i)\longrightarrow C_*(E_i,A_i)
                    \xrightarrow{\;\cong\;}C_*(E,\partial E).
\]
The first map discards cells of the filled complement.
For the second map a cell outside \(A_i\) is exactly the
same oriented cell in the interior of \(E\); its inverse
includes those cells modulo \(A_i\). These descriptions
commute with the cellular boundaries, because faces in
the indicated boundary subcomplexes become zero.
Write \(R_i\) for the induced map on third homology.

Set
\[
 t_i=(\chi_i^{-1})_*
                  \bigl(-[D^3_h\times\{q_0\}]\bigr).
\]
The oriented product is \([D^3_h][S^3_q]\).
The ordered intersection of the positive \(q\)-sphere
with the product disc has sign \((-1)^{3\cdot3}=-1\);
thus \(\bar\mu_i\cdot t_i=1\).
Represent an absolute cycle in the interior of \(E\)
transversely to the cellular relative chain. Restriction
discards only pieces outside \(E\), so its intersections
are unchanged. This gives the integral intersection square
\[
 \mu_j\cdot R_i(t_i)
       =(j_i)_*\mu_j\cdot t_i=\delta_{ji}.
\]
The complete dual basis in
\cref{iv:k29:eq:P3K.29.2} consequently gives
\begin{equation}\label{iv:k31:eq:disc-restriction}
 \begin{gathered}
 R_i:H_3(E_i,\partial E_i;\mathbb Z)
        \longrightarrow H_3(E,\partial E;\mathbb Z),
       \qquad R_i(t_i)=D_i,\\
 \operatorname{im}R_i=\mathbb ZD_i,\qquad
 R_i^{-1}:\mathbb ZD_i\longrightarrow
 H_3(E_i,\partial E_i;\mathbb Z),\qquad
 R_i^{-1}(kD_i)=kt_i .
 \end{gathered}
\end{equation}
More explicitly, the inverse on this image sends
\(x\) to \((\mu_i\cdot x)t_i\); both composites are
the identity on their stated domains.

Extend \(F\) to \(F_i:E_i\to E_i\) by the identity
on \(A_i\). Its inverse is \(F^{-1}\) on \(E\) and
the identity on \(A_i\). The full collar equality makes
both maps smooth and gives
\[
             j_iF=F_ij_i,\qquad j_iF^{-1}=F_i^{-1}j_i.
\]
For a cellular representative \(z=z_E+z_A\) of \(t_i\),
\(F_i z_A=z_A\). Therefore the absolute variation
cycle is exactly \(j_i(Fz_E-z_E)\). In homology,
\begin{equation}\label{iv:k31:eq:restricted-variation}
 (j_i)_*\operatorname{Var}_F(R_i(t_i))
       =\operatorname{Var}_{F_i}(t_i)
       =V_{ii}\bar\mu_i .
\end{equation}
Here \(j_i\) acts on the absolute variation cycle.
In either a stable ambient or product frame on \(E_i\),
the derivative of \(F_i\) is one on \(A_i\).
Its relative third cochain is consequently zero there.
Restriction of that cochain pairs with \(R_i(t_i)=D_i\)
as the original cochain pairs with \(t_i\). This gives
the required derivative-pairing square as well.

\paragraph{The first product frame on a positive meridian.}
\phantomsection\label{iv:k31:part:product-frame}

On \(E_i\), let \(P_i\) be the pullback by \(\chi_i\)
of the Cartesian \(h\)-frame and left quaternion
\(q\)-frame, with one stable line. Write
\[
        P_i=\sigma\,g_i,\qquad
        g_i=\sigma^{-1}P_i,\qquad g_i^{-1}=P_i^{-1}\sigma .
\]
The same notation denotes their restrictions to \(E\).
The first-resolution Hopf coordinates and their inverse are
\begin{equation}\label{iv:k31:eq:first-product}
 u=a_0+ja_1,\quad c=c_0+j\overline{c_1},\quad
 h=uiu^{-1},\quad q=uc,\qquad c=u^{-1}q .
\end{equation}
A local unit Hopf representative determines \(u\);
its right unit-complex ambiguity is exactly the
auxiliary circle, as in \cref{night:P3K.23} (\hyperref[iv:k23:part:products]{the two local products and parameter clutch}).
For a chosen positive normal radius \(r_0\), the
physical coordinate \(c_{\rm phys}\) and the unit
coordinate in this formula are related by
\(c=c_{\rm phys}/r_0\), with inverse
\(c_{\rm phys}=r_0c\). These positive linear maps
also carry the normal frames and their inverses.

Compute on the meridian over \(a_1=z=0\), \(u=1\).
Positive complex normal transport along the curve and
its reverse identify this meridian with \(\bar\mu_i\).
In \(z=x+iy\), the Hopf derivatives are
\[
                \partial_xh=-2k,\qquad\partial_yh=-2j .
\]
Use half the coordinate tangent vectors as the complex
source frame, a positive constant scaling whose inverse
doubles them. In the ordered Cartesian \(j,k\) directions
the source matrix is then
\[
             B_2=\begin{pmatrix}0&-1\\-1&0\end{pmatrix}.
\]
At fixed \(q\), differentiating the full inverse in
\cref{iv:k31:eq:first-product} gives
\[
 dc=-u^{-1}(du)u^{-1}q,\qquad
 A(q)(r,t)=\tfrac12(-rk+tj)q
\]
at that source point. This is the entire source-to-normal
block. The outward Cartesian radial direction of
\(D^3_h\) is the inward direction of the curve tube,
so its normal column is \(-q\). The remaining normal
columns are \(qi,qj,qk\). Moving the radial column
past the two tangent columns has positive sign.
Thus, in the chosen complex coordinate frame, put
\(R_4=\operatorname{diag}(-1,1,1,1)\) and
\(N(q)=L_qR_4\). The full frame and its triangular
homotopy have the exact reciprocal
\begin{equation}\label{iv:k31:eq:frame-inverse}
 \begin{split}
 G_t(q)&=\begin{pmatrix}B_2&0\\tA(q)&N(q)\end{pmatrix},\\
 G_t(q)^{-1}
   &=\begin{pmatrix}
 B_2^{-1}&0\\-tN(q)^{-1}A(q)B_2^{-1}&N(q)^{-1}
 \end{pmatrix},\qquad
 N(q)^{-1}=R_4^{-1}L_{q^{-1}},\quad 0\le t\le1 .
 \end{split}
\end{equation}
An identity block supplies the stable line. Every
determinant is positive: \(\det B_2=-1\) and
\(\det N(q)=-1\). At \(t=0\), write
\begin{equation}\label{iv:k31:eq:product-frame}
 M(q)=\operatorname{diag}(B_2,L_qR_4),\qquad
 M(q)M(1)^{-1}=\operatorname{diag}(I_2,L_q).
\end{equation}
The reciprocal of the last map is
\(M(1)M(q)^{-1}=\operatorname{diag}(I_2,L_{q^{-1}})\).
Right translation by the fixed positive matrix
\(M(1)^{-1}\) preserves the integral third class.

Retain also the complete comparison \(H(q)\) from
this local complex coordinate stable frame to \(\sigma\):
it is the matrix \(\sigma^{-1}e^{\rm coord}\), with
inverse \((e^{\rm coord})^{-1}\sigma\). Both frames
extend over the normal four-disc. The maps \(H(tq)\)
and \(H(tq)^{-1}\) therefore contract this factor
to its constant value. The third class of the full
ambient-to-product map is consequently \(+1\)
on \(\bar\mu_i\). The product frame extends over
the filled normal discs of the other curves in \(E_i\).
Pulling back by \(j_i\) gives the exact absolute
cohomology vector
\begin{equation}\label{iv:k31:eq:frame-class}
                  [g_i^*\eta]=e_i\in H^3(E;\mathbb Z).
\end{equation}
The integral meridian basis identifies this vector and
its inverse coordinate map by evaluation on the \(\mu_j\).

For the second quaternion product the inverse is
\(u=qc^{-1}\), so at fixed \(q\)
\(du=-qc^{-1}(dc)c^{-1}\). The same block formula in
\cref{iv:k31:eq:frame-inverse} applies with its source
matrix and normal block \(JL_qR_4\); its normal inverse
is \(R_4^{-1}L_{q^{-1}}J^{-1}\).
The normal reflection and its orientation are carried
in the following common-link calculation.

\paragraph{Derivative and variation of the relative generators.}
\phantomsection\label{iv:k31:part:generator-derivative}

Use the relative generators \(L,R,\mathcal C\) of
\cref{night:P3K.23} (\hyperref[iv:k23:part:generators]{relative generators} and \hyperref[iv:k23:part:conjugation]{the conjugation calculation}).
Let \(a,b:(D^3,S^2)\to(S^3,1)\) be smooth maps.
In its product frame a coefficient representative and
its inverse are
\[
 F_{a,b}(y,q)=(y,a(y)qb(y)),\qquad
 F_{a,b}^{-1}(y,q')=(y,a(y)^{-1}q'b(y)^{-1}).
\]
The coefficients are one on the full boundary collar.
On the Cartesian base and left normal tangent frame,
their derivative and its inverse are
\[
 c_{F_{a,b}}=
 \begin{pmatrix}I_3&0\\S&\operatorname{Ad}_{b^{-1}}\end{pmatrix},
 \qquad
 c_{F_{a,b}}^{-1}=
 \begin{pmatrix}I_3&0\\-\operatorname{Ad}_bS&\operatorname{Ad}_b\end{pmatrix}.
\]
Here for a base vector \(v\),
\[
 S(v)=b^{-1}q^{-1}a^{-1}(d a(v))qb+b^{-1}d b(v).
\]
Replacing \(S\) by \(tS\) in both matrices is an
invertible homotopy fixed on that collar.

For the normalization, let \(K(x)=\bar x\) on
\(\mathbb H\). Then
\(R_{q^{-1}}=K L_qK^{-1}\), with the same identity
for the reciprocal maps. After one stabilization,
\(\widehat K=\operatorname{diag}(K,-1)\) is joined
to the identity by simultaneous rotations through
\(\pi t\) in the \((i,j)\) and \((k,\mathbb R)\)
planes. Opposite angles give the inverse path.
Thus its conjugation preserves the third class, and
\[
 [R_{q^{-1}}]=[L_q]=1,\qquad
 [\operatorname{Ad}_q]=[L_qR_{q^{-1}}]=2 .
\]
The integral third class is primitive under group
multiplication by the cellular calculation in
\cref{iv:k29:eq:frame-pairing}. Inversion negates it.
Consequently the derivative block above evaluates
\(-2\deg b\) on the product disc.

For \(L^mR^n\), the coefficients are
\(a=\zeta^m,b=\zeta^n\), with \(\deg a=m,\deg b=n\).
The graph of \(D^3_y\times\{q_0\}\) has new fibre
coordinate \(a(y)q_0b(y)\). The primitive third
class of \(S^3\) gives its graph-difference degree
\(m+n\). The central representative is supported
on a six-disc; its derivative class factors through
\(H^3(D^6,S^5)=0\), and its variation cycle bounds
in that six-disc. It contributes zero to both values.
Thus the complete relative class has
\begin{equation}\label{iv:k31:eq:generator-derivative}
 \begin{aligned}
 \left\langle c_P(L^mR^n\mathcal C^s)^*\eta,
                 [D^3_y]\right\rangle&=-2n,\\
 \operatorname{Var}_{L^mR^n\mathcal C^s}([D^3_y])
                 &=(m+n)\bar\mu_i .
 \end{aligned}
\end{equation}
These values are retained under the relative
pseudo-isotopies in the cited group description.
The underlying map gives the relative chain prism.
For derivatives, its full stabilized derivative on
\(E_i\times I\) is the required homotopy in \(G\).
At each end its tangential block is \(dF\), its
normal scalar \(\alpha\) is positive, and its remaining
column \(v\) is a shear. The exact contraction and
reciprocal are
\[
 \begin{pmatrix}dF&tv\\0&\alpha^t\end{pmatrix},
 \qquad
 \begin{pmatrix}
 (dF)^{-1}&-t(dF)^{-1}v\alpha^{-t}\\0&\alpha^{-t}
 \end{pmatrix},\qquad 0\le t\le1.
\]
This identifies the end of that homotopy with the
stabilized derivative of the endpoint return, relative
to the fixed collar.

\paragraph{The integral product-frame dictionary.}
\phantomsection\label{iv:k31:part:relative-pair}

On \(E_i\) the full frame square and its inverse are
\begin{equation}\label{iv:k31:eq:frame-square}
 \begin{aligned}
 c_{P_i}(F_i)(p)
    &=g_i(F_i p)^{-1}c_\sigma(F_i)(p)g_i(p),\\
 c_\sigma(F_i)(p)
    &=g_i(F_i p)c_{P_i}(F_i)(p)g_i(p)^{-1}.
 \end{aligned}
\end{equation}
Apply the integral relative pairing of
\cref{iv:k29:eq:frame-pairing}, with the just computed
class of \(g_i\). The restriction and variation
squares give
\[
 \langle c_{P_i}(F_i)^*\eta,t_i\rangle
       =\delta_i-
         \langle g_i^*\eta,\operatorname{Var}_{F_i}(t_i)\rangle
       =\delta_i-V_{ii}.
\]
The product disc has the opposite orientation to \(t_i\).
For the relative coordinates \((m,n,s)\) of this
selected \(F_i\), \cref{iv:k31:eq:generator-derivative}
and \cref{iv:k31:eq:restricted-variation} therefore give
\begin{equation}\label{iv:k31:eq:relative-pair}
             2n=\delta_i-V_{ii},\qquad
             V_{ii}=-m-n,\qquad m=-V_{ii}-n .
\end{equation}
This identifies the original \(m_i^{\rm rel},n_i\)
with the displayed \(m,n\) for the selected index \(i\).

The exact integral domain of this coordinate change is
\(\Lambda=\{(v,d)\in\mathbb Z^2:v\equiv d\pmod2\}\).
Its mutually inverse maps are
\begin{equation}\label{iv:k31:eq:parity-dictionary}
 \begin{aligned}
 \Psi:\mathbb Z^2&\longrightarrow\Lambda,&
 (m,n)&\longmapsto(-m-n,-m+n),\\
 \Psi^{-1}:\Lambda&\longrightarrow\mathbb Z^2,&
 (v,d)&\longmapsto
       \left(-\frac{v+d}{2},\frac{d-v}{2}\right).
 \end{aligned}
\end{equation}
The forward image has \(d-v=2n\); the defining parity
makes both inverse coordinates integers. Substitution
gives both identity composites. The actual pair
\((V_{ii},\delta_i)\) lies in this lattice by
\cref{iv:k31:eq:relative-pair}.
Extending each \(F_i\) by the identity over its selected
curve tube gives the same global map: it equals \(F\)
on \(E\) and the identity on the filled neighbourhood.
Thus its oriented closed central coordinate is the
same \(s\), with all original boundary markings retained.

\paragraph{The ambient frame across the flop.}
\label{iv:subunit:k31:flop-frame-reset}
\label{iv:k31:part:flop-frame}

Use the two quotient products of
\cref{iv:k23:eq:K23.2,iv:k23:eq:K23.3} with the same
normal quaternion \(q=uc\). Write \(h=uiu^{-1}\) and
\(z=c^{-1}ic\). Their boundary comparison and its extension
over the marked single-star exterior are
\begin{equation}\label{iv:k31:eq:P3K.31.8}
\begin{aligned}
 T(y,q)&=(q^{-1}yq,q),&
 T^{-1}(z,q)&=(qzq^{-1},q),\\
 T(h,q)&=(z,q),& z&=q^{-1}hq.
\end{aligned}
\end{equation}
The quotient inverses choose the Hopf representative \(u\)
and recover \(c=u^{-1}q\), or choose \(c\) and recover
\(u=qc^{-1}\), respectively. Changes of representative are
the auxiliary circle of \cref{night:P3K.23} (\hyperref[iv:k23:part:products]{the two local products and parameter clutch}).
Both displayed exterior arrows are smooth at \(y=0\),
preserve the boundary and compose to the identity.

Write a tangent vector to the quaternion sphere as \(q\xi\),
with \(\xi\in\operatorname{Im}\mathbb H\). Put
\(A(q)=\operatorname{Ad}_{q^{-1}}\) and
\(K(y,q)\xi=[q^{-1}yq,\xi]\). The stable derivative,
in Cartesian base and left quaternion tangent frames, is
\[
 C(y,q)=\begin{pmatrix}A(q)&K(y,q)\\0&I\end{pmatrix},\qquad
 C(y,q)^{-1}=\begin{pmatrix}A(q)^{-1}&-A(q)^{-1}K(y,q)\\0&I\end{pmatrix}.
\]
Here \(K\) is zero on the added normal radial line.
Multiplying either pair of matrices gives the identity.
Replacing \(K\) by \(tK\), \(0\leq t\leq1\), and the
inverse off-diagonal block by \(-tA^{-1}K\) gives a full
inverse homotopy. Its determinant is one because quaternion
conjugation is an orientation-preserving orthogonal map of
\(\operatorname{Im}\mathbb H\). This also proves preservation
of the exterior product orientation.

The \hyperref[iv:k31:part:generator-derivative]{relative-generator calculation}
gives \([\operatorname{Ad}_q]=2\) on the positive quaternion
sphere. Quaternion inversion is
\((x_0,x_1,x_2,x_3)\mapsto(x_0,-x_1,-x_2,-x_3)\),
with itself as inverse and degree \(-1\) on \(S^3\).
The diagonal endpoint above is \(\operatorname{Ad}_{q^{-1}}\)
with its stable identity block. Composition with that inversion
therefore gives
\begin{equation}\label{iv:k31:eq:P3K.31.9}
                         [C]=-2
\end{equation}
on the old positive \(q\)-meridian. The matrices above lie
in the oriented general linear group; their based-cover lifts
and polar maps are those of \cref{iv:k29:eq:frame-square}.
The displayed inverse homotopy lifts along the same cover.

For the second frame, use the fixed reflection
\(J(x_0+ix_1+jx_2+\mathbf{k}x_3)
=x_0+ix_1+jx_2-\mathbf{k}x_3\), where \(\mathbf{k}=ij\).
It satisfies \(J(ab)=J(b)J(a)\) and \(J^{-1}=J\).
After the embedding \(B\mapsto\operatorname{diag}(B,1)\),
conjugation by \(J\) is conjugation by
\(\operatorname{diag}(J,-1)\). Let \(H_t\) fix
\(1,i,j\) and rotate the \((\mathbf{k},e)\)-plane by
\(\pi t\), with \(e\) the added unit vector. Then
\(H_0=I\), \(H_1=\operatorname{diag}(J,-1)\), and
\(H_t^{-1}\) is the rotation through \(-\pi t\).
The maps \(H_t\operatorname{diag}(L_q,1)H_t^{-1}\)
join the stabilized left quaternion map to its conjugate
by \(J\). Their reciprocal maps are
\(H_t\operatorname{diag}(L_{q^{-1}},1)H_t^{-1}\).

In the second product the Hopf base has the complex curve
orientation. Its unchanged \(q\)-sphere has the opposite
complex normal orientation. In the actual Cox coordinates,
\(u=a_0+ja_1\) sends the complex normal coordinates to
\((x_0,x_1,x_2,-x_3)\); the normal reflection is precisely
the \(J\) just used. The inverse \(u=qc^{-1}\) has source
derivative \(du=-qc^{-1}(dc)c^{-1}\) at fixed \(q\).
Keeping this shear, the frame has a triangular matrix with
diagonal blocks \(B\) and \(J L_q W\), where
\(\det B=+1\) and \(W=\operatorname{diag}(-1,1,1,1)\).
Its lower shear block \(D\) has the explicit inverse block
\(-(J L_qW)^{-1}DB^{-1}\). Replacing both such blocks by
their multiples by \(t\) retains the inverse identity and
positive determinant throughout. At zero shear the normal
block multiplied on the right by its value at \(q=1\)
inverted is
\[
             (J L_qW)(JW)^{-1}=J L_qJ^{-1}.
\]
The path \(H_t\) proves that this based map has degree
\(+1\) on the unchanged \(q\)-sphere. The ambient frame
extends over its complex normal four-disc, and hence has zero
third class there. On the new positive complex meridian,
which is \(-[S^3_q]\), the product-frame difference is
therefore \(-1\).

Let \(P,Q\) be the old and new product frames and
\(\sigma,\tau\) their global ambient stable frames. Define
\(g,\ell\) by \(P=\sigma g\) and \(Q=\tau\ell\),
with inverse identities \(\sigma=Pg^{-1}\) and
\(\tau=Q\ell^{-1}\). The derivative matrix above is
defined by \(dT_pP(p)=Q(Tp)C(p)\). Thus
\begin{equation}\label{iv:k31:eq:P3K.31.10}
\begin{aligned}
 (dT)^{-1}\tau&=\sigma\Gamma,&
 \Gamma&=gC^{-1}(\ell\circ T)^{-1},\\
 \Gamma^{-1}&=(\ell\circ T)Cg^{-1}.&&
\end{aligned}
\end{equation}
These are inverse frame arrows at the recovered point \(Tp\).
On the old positive complex meridian, the first product
calculation gives \([g]=1\), the derivative gives \([C]=-2\),
and the preceding unchanged-quaternion calculation gives
\([\ell\circ T]=1\). Consequently
\begin{equation}\label{iv:k31:eq:P3K.31.11}
                     [\Gamma]=1-(-2)-1=2.
\end{equation}
At each other curve the flop is a complex isomorphism on its
entire normal four-disc. Both ambient frames and the full
derivative comparison extend across that disc. Evaluation on
the contracting radii gives a nullhomotopy of their meridian
map, and the inverse frame map contracts by its reciprocal.
The two other third-class entries are zero. In the integral
meridian basis of \cref{night:P3K.29}, the ambient-frame
change is therefore exactly \(2e_i\).

\paragraph{The complex reset and its full family action.}
\phantomsection\label{iv:k31:part:complex-reset}

The directed common-link map has the relative action
\begin{equation}\label{iv:k31:eq:P3K.31.12}
\begin{aligned}
 (m,n,s)&\longmapsto(-n,m+2n,s+n),\\
 (m,n,s)&\longmapsto(n+2m,-m,s+m)\quad\text{(inverse)}.
\end{aligned}
\end{equation}
Both arrows use the coordinate group
\(\mathbb Z^2\oplus\mathbb Z/28\) of
\cref{iv:k23:eq:K23.6}; their composites are the identity.
The first complex convention on the new resolution is recovered
by the same reflection
\begin{equation}\label{iv:k31:eq:P3K.31.13}
        J(q)=\mathbf{k}\overline q\mathbf{k}^{-1},\qquad
        J^2=\mathrm{id}.
\end{equation}
Indeed its base and normal quaternions are respectively
\(J(c)=c_0+jc_1\) and \(J(u)=a_0+j\overline{a_1}\), so
\begin{equation}\label{iv:k31:eq:P3K.31.14}
                    r=J(c)J(u)=J(q),\qquad \nu=J(z).
\end{equation}
The product map and its inverse are
\begin{equation}\label{iv:k31:eq:P3K.31.15}
        U(z,q)=(Jz,Jq),\qquad U^{-1}(\nu,r)=(J\nu,Jr).
\end{equation}
Its base determinant and normal determinant are both \(-1\).
It preserves the six-dimensional exterior orientation and
extends by this formula to the orientation-preserving map
\(\widehat U:D^3\times D^4\to D^3\times D^4\), with
\(\widehat U^{-1}=\widehat U\). Use a rounding of the product
corners invariant under these orthogonal reflections.

The radial formula for \(\zeta\) in
\cref{night:P3K.23} (\hyperref[iv:k23:part:generators]{relative generators}) gives
\(J\zeta(Jy)=\zeta(y)\). Applying the displayed inverse
maps on both sides gives
\begin{equation}\label{iv:k31:eq:P3K.31.16}
            ULU^{-1}=R,\qquad URU^{-1}=L,
\end{equation}
because \(J\) reverses the order of each quaternion product.
The central disc-supported clutch is carried to its conjugate
by \(\widehat U\) on both balls in its sphere gluing. The
piecewise map is \([x,\pm]\mapsto[\widehat U(x),\pm]\);
the relation \(U\mathcal C U^{-1}\) makes it agree across
the gluing boundary. Its inverse is the same piecewise map,
and its orientation is positive on both balls. The central
oriented class is therefore fixed. Combining this reset with
\eqref{iv:k31:eq:P3K.31.12} gives
\begin{equation}\label{iv:k31:eq:P3K.31.17}
       (m,n,s)\longmapsto(m+2n,-n,s+n).
\end{equation}
Applying the formula again gives
\((m+2n-2n,n,s+n-n)=(m,n,s)\). This is its full inverse,
including the reversed central change \(-n\).

On the normal-sphere boundary \(S^2_z\times S^3_q\), where
\(z=c^{-1}ic\) and \(z^2=-1\), the same reset carries the
full Cox family. For integral weights \((A_0,A_1,C_0,C_1)\), put
\(S=A_0+A_1+C_0+C_1\),
\(a_\theta=e^{i(A_0-A_1)\theta/2}\) and
\(b_\theta=e^{i(C_0-C_1)\theta/2}\). The full second-product
action of \cref{iv:k40:eq:SF.8} is
\[
 z'=b_\theta^{-1}zb_\theta,\qquad
 q'=a_\theta q e^{zS\theta/2}b_\theta.
\]
It is inverted by recovering
\(z=b_\theta z'b_\theta^{-1}\), then setting
\(q=a_\theta^{-1}q'b_\theta^{-1}e^{-zS\theta/2}\).
Set \(\alpha_\theta=J(b_\theta)\),
\(\beta_\theta=J(a_\theta)\). Applying \(J\) to the entire
displayed product gives
\begin{equation}\label{iv:k31:eq:reset-family}
       \nu'=\alpha_\theta\nu\alpha_\theta^{-1},\qquad
       r'=\alpha_\theta e^{\nu S\theta/2}r\beta_\theta.
\end{equation}
Its inverse first recovers
\(\nu=\alpha_\theta^{-1}\nu'\alpha_\theta\), then uses
\[
 r=e^{-\nu S\theta/2}\alpha_\theta^{-1}r'\beta_\theta^{-1}.
\]
These are the first-product action and its inverse with the
same total weight \(S\). Substitution gives
\(U(z',q')=(\nu',r')\). Recovering \((z,q)\) by the
second-product inverse agrees with first recovering
\((\nu,r)\) by the displayed first-product inverse and
then applying \(U^{-1}\). At \(2\pi\) the three
central signs on the normal coordinate multiply to
\((-1)^{A_0-A_1+C_0-C_1+S}=1\). The action descends from
the original integral-weight Cox action, so its entire
parameter germ, including every derivative, is periodic.

On a radial collar \(y=t z\), \(1-\epsilon<t\leq1\),
the coordinate map \((t,z,q)\mapsto(tz,q)\) has inverse
\((y,q)\mapsto(|y|,y/|y|,q)\). Retain \(t\) and use
the same unit \(z\) in the exponential. The collar action
and its inverse are consequently
\[
 \begin{aligned}
 (t,z,q)&\longmapsto
 (t,b_\theta^{-1}zb_\theta,
        a_\theta q e^{zS\theta/2}b_\theta),\\
 (t,z',q')&\longmapsto
 (t,z,a_\theta^{-1}q'b_\theta^{-1}e^{-zS\theta/2}),
 \qquad z=b_\theta z'b_\theta^{-1}.
 \end{aligned}
\]
The reset there is \((t,z,q)\mapsto(t,Jz,Jq)\), with
the same reciprocal. Its square with these closed collar
actions is the displayed unit-base square, with \(t\) fixed.

On each full source chart let \(\Phi_\theta\) and
\(\Psi_\theta\) be the original-to-native arrows on the
two sides, including their line, unit and collar maps.
The transported reset is
\(\Psi_\theta^{-1}U\Phi_\theta\), with inverse
\(\Phi_\theta^{-1}U^{-1}\Psi_\theta\). Cancelling the
adjacent full coordinate arrows transports the two displayed
family squares and their inverses, including the original
period translates and cap attachments. The maps and recovered
coefficients are those of the complete local product comparison
in \cref{night:P3K.23} (\hyperref[iv:k23:part:products]{the two local products and parameter clutch}) and the full source action in
\cref{iv:k40:eq:SF.8}. The map \(U\) and its derivative are
independent of \(\theta\); its parameter derivative is zero.

On the whole native exterior, let \(f\) be the existing
second-product return. Its reset and the reciprocal return
are the exact conjugates
\[
 \omega=UfU^{-1},\qquad
 \omega^{-1}=Uf^{-1}U^{-1},\qquad
 f=U^{-1}\omega U.
\]
Reverse transport is carried by \(U^{-1}\). In the original
source coordinates the initial reset arrow is
\(\Xi=\Psi_0^{-1}U\Phi_0\), with inverse
\(\Xi^{-1}=\Phi_0^{-1}U^{-1}\Psi_0\); the return and its inverse
are conjugated by these same full arrows. This transports
the given exterior return and its central sphere map.

\paragraph{A fixed source and two vertical fans.}
\phantomsection\label{iv:k31:part:scalar-vertical}

Apply the primitive construction of
\cref{night:P3K.64} (\hyperref[iv:k64:part:primitive-application]{the primitive-source application}) with its identical
source coordinates, line frames, ordinary cap and positive
scalar loop. Write \(Y\) for the surface called \(S\)
in that construction; its identity map and inverse use
the same \((t,x,y)\). Its equation is
\[
 y^2=x^3-3\mathfrak f(t)x+2\mathfrak g(t),\qquad
 \mathfrak f=(t^2+1)^2+t,\qquad
 \mathfrak g=(t^2+1)^3+\tfrac32t(t^2+1)+\tfrac38,
\]
with \(G=(t^2+1,\sqrt3/2)\), \(R=[8]G\) and
\(\mathcal M=\mathcal O_Y([R]-[O])\). The chosen simple
nodal value \(t_c\ne0\) is a root of
\(48t^4+8t^3+96t^2+72t+57\). The base map and inverse are
\[
 q=\frac{t-t_c}{t},\qquad t=\frac{t_c}{1-q}.
\]
The full node map and its inverse are
\cref{iv:k64:eq:primitive-node}, with the identity dictionary
on \((t,x,y,\xi,\eta,q)\). In particular its nonzero node
unit and its recovered base point are retained.
Write \(c(p)\) for the complete coefficient of the supplying
line map \(\mathcal M_{p+G}\to\mathcal M_p\), whose divisor
is the selected whole fibre. The suspension and inverse are
\[
 B_\lambda(p,V)=(p-G,\lambda c(p-G)V),\qquad
 B_\lambda^{-1}(p',V')=
       (p'+G,\lambda^{-1}c(p')^{-1}V').
\]
Use the same small nonzero \(\lambda_*\) and loop
\(\lambda(\theta)=\lambda_*e^{2\pi i\theta}\),
\(0\le\theta\le1\). Thus \(J=1\).

On the protected cusp disc the full periods and their
coefficient dictionary are
\[
 h=(\kappa qZ,\alpha V,q),\qquad
 B=(gZ,q\eta V,q),\qquad \eta=\lambda\beta,
 \qquad (\kappa,\alpha,g,\beta)=(a_1,a_2,a_3,a_4)
\]
in the notation of that primitive construction. The inverse
dictionary has \(a_1=\kappa,a_2=\alpha,a_3=g,a_4=\eta/\lambda\).
The periods divide by their respective displayed multipliers
for their inverses, at the same \(q\).

For \(n\in\mathbb Z\), put
\[
 P_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\qquad
 P_n^{-1}=\begin{pmatrix}1&0\\-n&1\end{pmatrix}.
\]
The full vertical character and period maps are
\begin{equation}\label{iv:k31:eq:vertical-periods}
\begin{aligned}
 I_n(Z,V,q)&=(Z,Z^{-n}V,q),&
 I_n^{-1}(Z_n,V_n,q)&=(Z_n,Z_n^nV_n,q),\\
 h_n&=I_nhB^nI_n^{-1},& B_n&=I_nBI_n^{-1},\\
 h&=I_n^{-1}h_nB_n^{-n}I_n,&B&=I_n^{-1}B_nI_n.
\end{aligned}
\end{equation}
The corresponding coefficients are
\begin{equation}\label{iv:k31:eq:vertical-units}
\begin{gathered}
 \kappa_n=\kappa g^n,\quad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},\quad
 g_n=g,\quad\eta_n=\eta g^{-n},\\
 g=g_n,\quad\eta=\eta_ng_n^n,\quad
 \kappa=\kappa_ng_n^{-n},\quad
 \alpha=\alpha_n\eta_n^{-n}\kappa_n^ng_n^{-n^2}.
\end{gathered}
\end{equation}
These are full nonvanishing functions of the preserved
height, including their initial constants. The character
semigroup maps on corresponding cones use \(P_n^{-t}\)
and \(P_n^t\); the cone inequalities and their inverse
images are those in \cref{iv:k64:eq:SV.1}.
For an ordinary line overlap \(Z_j=s_{ij}Z_i,V_j=t_{ij}V_i\),
the coefficient becomes \(t_{ij}s_{ij}^{-n}\), and
multiplication by \(s_{ij}^n\) recovers the original one.
The physical circle has \(V_n\mapsto e^{i\phi}V_n\),
since it fixes \(Z\).

\paragraph{The ordinary cap and its closed seam.}
\phantomsection\label{iv:k31:part:scalar-cap}

On the punctured ordinary-cap overlap at \(t=0\), the
complete maps of \cref{iv:k64:eq:primitive-cap} are
\[
 \Psi_v(\zeta,t)=
  \left(\zeta+\frac{\log t}{2\pi i}\gamma(t,v),t\right),
 \qquad
 \Psi_v^{-1}(\zeta',t)=
  \left(\zeta'-\frac{\log t}{2\pi i}\gamma(t,v),t\right).
\]
Their branch change is the integral suspension period.
The marked cap meridian therefore has multiplicity one
and the full line clutch of that construction. With
\(\delta=e_2\), the forward ordinary and cap closings are
\[
 D_{\rm ord}:\zeta\longmapsto\zeta-
      \frac{\log((t-t_c)/t)}{2\pi i}\delta,
 \qquad
 D_{\rm cap}:\zeta\longmapsto\zeta-
      \frac{\log(t-t_c)}{2\pi i}\delta.
\]
Their inverses add the same full logarithms. The cap
logarithm is holomorphic near zero. The identity
\(\gamma(t,v+1)=\gamma(t,v)+\delta\) gives
\begin{equation}\label{iv:k31:eq:scalar-cap-square}
 D_{\rm ord}\Psi_v=\Psi_{v+1}D_{\rm cap},\qquad
 \Psi_v^{-1}D_{\rm ord}^{-1}
                  =D_{\rm cap}^{-1}\Psi_{v+1}^{-1}.
\end{equation}
Thus on the ordinary torus the forward closing is
\(R(Z,V,q)=(Z,q^{-1}V,q)\), with inverse
\((Z,V,q)\mapsto(Z,qV,q)\). Its conjugate
\(R_n=I_nRI_n^{-1}\) has the same formula. The bounded
representative and reciprocal are
\[
 E_n=B_nR_n:(Z_n,V_n)\longmapsto(gZ_n,\eta_nV_n),
 \qquad E_n^{-1}(Z_n,V_n)=(g^{-1}Z_n,\eta_n^{-1}V_n).
\]
Choose the supplying logarithms on the cut parameter
interval and its full cusp disc. With its smooth cutoff
\(\chi\), the cut map is
\[
\begin{gathered}
C_\tau(Z_n,V_n)=(AZ_n,DV_n),\\
 A=e^{-\chi\log g},\quad D=e^{-\chi\log\eta_n},\\
C_\tau^{-1}(Z_n,V_n)=(A^{-1}Z_n,D^{-1}V_n).
\end{gathered}
\]
On the initial collar it is one; on the terminal collar
it is \(E_n(q,\lambda(\tau))^{-1}\) as a full function.
Consequently \(C_{1+s}E_n(q,\lambda(s))=1\) for the
periodic collar parameter \(s\), with every derivative.

To specify the cap overlap in these closed coordinates,
write \(\phi_j\) for the original ordinary-to-cap germ
at the parameter collar \(j+s\). Put
\(\phi_{n,j}=\phi_jI_n^{-1}\), with inverse
\(I_n\phi_j^{-1}\). The two closed overlap maps are
\[
 \widetilde\phi_0=\phi_{n,0},\qquad
 \widetilde\phi_1=\phi_{n,1}B_n^{-1}C_1^{-1},
\]
with inverses \(\phi_{n,0}^{-1}\) and
\(C_1B_n\phi_{n,1}^{-1}\). Since \(C_1^{-1}=B_nR_n\),
their square is
\(\widetilde\phi_1=D_{\rm cap}\widetilde\phi_0\).
Every domain is the image of the original overlap under
these written maps, and the inverse returns it to that
overlap. This is the specialization \(e=-1,\upsilon=1\)
of the full cap and collar square in
\cref{night:P3K.64} (\hyperref[iv:k64:part:period-shear]{the vertical shear and canonical closing}). It retains the original
source, line, finite characters and all seam derivatives.

\paragraph{The two return values and the cocharacter.}
\phantomsection\label{iv:k31:part:scalar-classes}

The independent page computation in
\cref{night:P3K.64} (\hyperref[iv:k64:part:primitive-application]{the primitive-source application}) uses this very
source and cap. Its line square and surface pairing are
\(\mathcal M^2=-8\) and \(p_1(Y)[Y]=-24\).
Its boundary line identification is
\(v\otimes\ell\mapsto v\), with inverse
\(v\mapsto v\otimes\ell\), for the same specified
nonzero base-line section \(\ell\). Its complete
coefficient remains in that identification.
The full punctured-line map to \(\mathcal M^\vee\) is
\(ze\mapsto z^{-1}e^*\), with reciprocal
\(ze^*\mapsto z^{-1}e\), for \(z\ne0\).
In the supplying spinor coordinates put
\(Q(z_1,z_2)=(\overline z_2,-\overline z_1)\),
with \(Q^{-1}=-Q\). For \(\xi\ne0\), the full
line comparison is
\[
 \Upsilon_{[\xi]}:L_{[Q\xi]}\longrightarrow L_{[\xi]}^*,
 \quad z\longmapsto\Omega(z,\cdot)|_{L_{[\xi]}},
 \qquad
 \Upsilon_{[\xi]}^{-1}(\varphi)
       =\frac{\varphi(\xi)Q\xi}{\|\xi\|^2},
 \quad \Omega(z,w)=z_1w_2-z_2w_1.
\]
The paired cap arrow is \((u,y')\mapsto(Qu,\rho y')\),
with inverse \((u_U,y_U)\mapsto(-Qu_U,\rho y_U)\).
The target change \(\widehat u=-Qu_U\) has inverse
\(u_U=Q\widehat u\). In these coordinates the full
product arrow is \((u,y')\mapsto(\rho y',u)\), whose
inverse is \((y,q_H)\mapsto(q_H,\rho y)\), where
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
These are the same line and inverse-clutch maps used
there to obtain the sign \(A_M=-A_U\). Thus that
independent evaluation gives
\[
 A_U=\frac{12(-8)-(-24)}{24}=-3,\qquad A(T_0)=A_M=3.
\]
The reference characteristic pair \((24,24)\) is the
equivalent output of this evaluation under the supplying
physical transfer.

Apply \cref{night:P3K.64} (\hyperref[iv:k64:part:flop-recurrence]{the full Cox flops and signed recurrence}) with the exact
coefficient dictionary in \cref{iv:k31:eq:vertical-units}.
Its adjacent character map is
\(I_{n+1}I_n^{-1}(Z_n,V_n)=(Z_n,Z_n^{-1}V_n)\),
with inverse \((Z_{n+1},V_{n+1})\mapsto
(Z_{n+1},Z_{n+1}V_{n+1})\). Its full Cox, line and cap
arrows use these same functions and the cap square above.
For this directed comparison retain the intrinsic common-link
map \(T\) and the complex-normal reset \(U\) of
\cref{night:P3K.31} (\hyperref[iv:k31:part:flop-frame]{the ambient frame across the flop} and \hyperref[iv:k31:part:complex-reset]{the complex reset}).
With \(\jmath(q)=\mathbf k\overline q\mathbf k^{-1}\),
\(\jmath^{-1}=\jmath\), their composite and inverse are
\[
 UT(y,q_H)=
   (\jmath(q_H^{-1}yq_H),\jmath(q_H)),\qquad
 (UT)^{-1}(y',Q')=
   ((\jmath Q')(\jmath y')(\jmath Q')^{-1},\jmath Q').
\]
The literal adjacent target is given by the ordered Cox map in
\cref{iv:k64:eq:ordered-target-cox}. The dictionary to its
\(C_2\)-to-\(C_1\) row is the identity on
\((a_0,a_1,c_0,c_1)\), \(q\), the auxiliary parameter,
the real basis \((1,i,j,ij)\), and all functions in
\cref{iv:k31:eq:vertical-units}; its inverse fixes these same
coordinates and functions. Thus the actual permutation is
\[
 \pi_2(a_0,a_1,c_0,c_1)=(c_0,c_1,a_1,a_0),\qquad
 \pi_2^{-1}(a',c')=(c'_1,c'_0,a'_0,a'_1).
\]
It preserves \(q\) and takes auxiliary multiplication by
\(t_{\rm aux}\) to multiplication by \(t_{\rm aux}^{-1}\).
The complete source and target characters are
\[
 (Z_n,V_n)=(a_0c_0,a_0c_1),\qquad
 (Z_{n+1},V_{n+1})=(a'_0c'_1,a'_1/a'_0).
\]
Substitution gives \((Z_{n+1},V_{n+1})=(Z_n,Z_n^{-1}V_n)\),
with the inverse written above. On a source chart
\(a_l\ne0\), the quotient coordinates
\((z,n_0,n_1)=(a_{1-l}/a_l,a_lc_0,a_lc_1)\)
go to the target \(c'_{l\oplus1}\ne0\) chart with
coordinates \((z,n_0,n_1)\). On a source \(c_l\ne0\)
chart \((z,m_0,m_1)\), the target \(a'_l\ne0\)
coordinates are \((z,m_1,m_0)\). These have the displayed
identity or transposition as inverse. The principal-open
representatives and reciprocal auxiliary rescalings in
\cref{iv:lemma:cox-ordered-target-frame} therefore give the
full quotient maps on both stable loci, including their
zero sections and every common overlap.

The coefficient map retains the full cut functions. Write
\(D_n=\exp(-\chi\log\eta_n)\), with the chosen logarithm
above, and retain \(A=\exp(-\chi\log g)\). The source row
is \(\Psi_{2,n}=(1,(AD_n)^{-1},A,D_n)\).
After \(\pi_2\), auxiliary multiplication by \(A^{-1}\)
gives
\[
 (1,D_n/A,D_n^{-1},A)=\Psi_1(A,D_n/A).
\]
Its inverse uses auxiliary multiplication by \(A\) and
\(\pi_2^{-1}\). The actual adjacent row uses \(D_{n+1}\).
Their complete ratio, gauge and inverse are
\[
 u_+=\frac{AD_{n+1}}{D_n},\qquad
 K_+(a',c')=(a'_0,u_+a'_1,u_+^{-1}c'_0,c'_1),\qquad
 K_+^{-1}=K_+\big|_{u_+\mapsto u_+^{-1}}.
\]
All arguments are the same preserved height and parameter.
The identity \(\eta_{n+1}=\eta_n/g\) gives the constant
integer on the connected cut domain
\[
 \ell_+=\frac{\log\eta_{n+1}-\log\eta_n+\log g}{2\pi i},
 \qquad u_+=e^{-2\pi i\ell_+\chi}.
\]
Consequently \(K_+\Psi_1(A,D_n/A)=\Psi_1(A,D_{n+1})\).
The target weights are \((0,1,-1,0)\), so \(K_+\) is the
actual physical rotation by \(-2\pi\ell_+\chi\), with
inverse rotation by \(2\pi\ell_+\chi\). Its source and cap
extensions are the same full physical action as in
\cref{night:P3K.64} (\hyperref[iv:k64:part:flop-recurrence]{the full Cox flops and signed recurrence}). It is the identity on both
complete parameter collars, including every derivative;
no part of the integer-winding gauge is discarded.

The positive normal-radius arrow is also retained. For unit
vectors \(a,c\) and \(r_N>0\), the source representative
\((a,r_Nc)\) is carried by \(\pi_2\) to
\((r_Nc,J_2a)\), where
\(J_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
Auxiliary multiplication by \(r_N^{-1}\) gives
\((c,r_NJ_2a)\). Its inverse multiplies by \(r_N\) and
applies \(\pi_2^{-1}\), using the same recovered positive
radius. The full height is \(r_N^2a_0a_1c_0c_1\).
This is the radial arrow before the full nonunit coefficient
and metric maps. In a principal chart with retained positive
Hermitian normal matrix \(H_z\), the actual normal vector is
\(n=a_l r_Nc\). Hence its metric radius satisfies
\[
 r_H=|a_l|r_N\sqrt{c^*H_zc},\qquad
 r_N=\frac{r_H}{|a_l|\sqrt{c^*H_zc}}.
\]
In the local unit representative \(a=(1,z)/N_z\),
\(N_z=\sqrt{1+|z|^2}\), this is
\(r_N=N_zr_H/\sqrt{c^*H_zc}\). The other principal chart
uses its actual \(|a_1|\) factor. On their overlap,
\(z'=z^{-1}\), \(n'=zn\), and
\(H'_{z'}=|z|^{-2}H_z\), so both formulas recover the same
\(r_H\); the auxiliary phase and its reciprocal are the
ones in the supplying Hopf inverse charts. The entire
positive recovered radius remains in the source product
and its inverse. In particular the full nonunit coefficient
row uses its transported domain and metric, not a fixed
original-radius link.

More explicitly, for a full Cox row write
\(N=|a|^2,M=|c|^2\). Its positive rescalings to the two
moment faces \(\pm\tau_{\rm mom}\), \(\tau_{\rm mom}>0\), are
\[
 \rho_+^2=\frac{\tau_{\rm mom}+\sqrt{\tau_{\rm mom}^2+4NM}}{2N},
 \qquad
 \rho_-^2=\frac{2M}{\tau_{\rm mom}+\sqrt{\tau_{\rm mom}^2+4NM}}.
\]
Their domains are respectively \(N>0,M\ge0\) and
\(M>0,N\ge0\). The inverse uses the reciprocal full Cox row
followed by the unique positive rescaling to the original
face. For each retained original domain with defining
function \(r_0\) and metric \(g_0\), the full map
\(\widehat\Psi\) obtained in this way has transported data
\(r_0\circ\widehat\Psi^{-1}\) and
\((\widehat\Psi^{-1})^*g_0\). These are exactly the
supplying domains and inverse maps, with the identity
coefficient dictionary above. They retain the full height,
all moduli and every spatial and parameter derivative.

Apply the target-frame map in
\cref{iv:k64:eq:ordered-target-product}, with its radial
units from \cref{iv:cox-target:eq:radial-units}:
\[
 \mathcal R_2(y,Q)=(y,a_-(y)Q\mathbf k),\qquad
 \mathcal R_2^{-1}(y',Q')=(y',a_+(y')Q'\mathbf k^{-1}).
\]
Here \(a_\pm(y)=\cos\beta(|y|)\pm
(y/|y|)\sin\beta(|y|)\), continued by one near the centre,
with the supplying smooth flat \(\beta\). Its full collar
has \(\beta=\pi/2\). Thus the actual ordered exterior arrow
and its inverse are
\[
 H_2=\mathcal R_2UT,\qquad
 H_2^{-1}=T^{-1}U^{-1}\mathcal R_2^{-1}.
\]
On the boundary, the target spinors are
\((\jmath(v),j\overline u)\), for
\(u=a_0+ja_1\), \(v=c_0+j\overline{c_1}\).
Writing \((y,Q)=UT(P_+[a,c])\), their first product is
\((y,-yQ\mathbf k)\), precisely \(\mathcal R_2(y,Q)\).
The full collar retains \(|y|\) and uses \(y/|y|\);
its reciprocal is the displayed inverse. The target-frame
maps \(\mathcal R_2,\mathcal R_2^{-1}\) extend positively
over \(D^3\times D^4\) with their displayed formulas.

Let \(\Phi_{2,n}\) and \(\Phi_{1,n+1}\) be the full
supplying source and actual adjacent target products
\(P_+\widehat\Psi_{2,n}^{-1}\) and
\(P_+\widehat\Psi_{1,n+1}^{-1}\), including the preceding
metric, radial and normal-rescaling comparisons. Their
inverses are \(\widehat\Psi_{2,n}P_+^{-1}\) and
\(\widehat\Psi_{1,n+1}P_+^{-1}\). The complete receiving
maps, on those transported domains, are
\[
 \mathcal H_n=\Phi_{1,n+1}^{-1}H_2\Phi_{2,n},\qquad
 \mathcal H_n^{-1}=\Phi_{2,n}^{-1}H_2^{-1}\Phi_{1,n+1}.
\]
The full \(K_+\) row identity identifies these products
with the actual adjacent coefficients in both directions.
The physical-weight map is
\((0,-1,0,1)\mapsto(0,1,-1,0)\), with the same positive
circle parameter. The full angle square of
\cref{iv:cox-target:eq:angle-square} applies with exactly
these Cox coordinates and their continued angles; its
inverse recovers the same base point before applying the
reciprocal phase factors. Its boundary and entire radial
collar retain the full middle exponential. These physical
weights have total weight zero, so their square holds on
the whole exterior and normal four-disc as well.
On a physical associated line of character \(\ell\), the
maps in these products are \([x,z]\mapsto[H_2x,z]\) and
\([x',z]\mapsto[H_2^{-1}x',z]\), with the original integer
character and its finite restrictions. The dual maps keep
the identity dual coefficient and preserve evaluation.

Every full source, ordinary-cap, line and closing arrow
\(f:V\to W\) already specified above is carried by
\(\mathcal H_W f\mathcal H_V^{-1}\), with inverse
\(\mathcal H_V f^{-1}\mathcal H_W^{-1}\), in the corresponding
written charts. The complete \(I_n,C_\tau,K_+\) and cap
maps supply these chart identifications. Their adjacent
maps cancel in each square, including
\cref{iv:k31:eq:scalar-cap-square}. On the actual parameter
product the arrow is \((x,\tau)\mapsto(\mathcal H_{n,\tau}x,\tau)\),
with inverse \((x',\tau)\mapsto(\mathcal H_{n,\tau}^{-1}x',\tau)\).
Its tangent map is
\[
 (v,b)\longmapsto
 (D_x\mathcal H_{n,\tau}v+b\partial_\tau\mathcal H_{n,\tau},b),
\]
with inverse obtained by differentiating the displayed full
inverse at the recovered point. This retains all coefficient,
metric, radial and parameter terms. Transporting the supplying
connection by these maps, with its full collar cutoff and
backward inverse flow, gives the original adjacent endpoint
conjugation. The complete parameter collars agree because
\(K_+=1\) there and the cap and closing squares hold as full
germs.

Finally the marked dictionary to the supplying generators
is the identity on \(L,R,\mathcal C\) and on
\((\mu,\nu,s)\). The explicit inverse paths in
\cref{iv:cox-target:eq:isotopies} apply here with
\[
 \mathcal R_{2,\eta}(y,Q)=(y,a_{-,\eta}(y)Qk_\eta),\qquad
 \mathcal R_{2,\eta}^{-1}(y',Q')=
       (y',a_{+,\eta}(y')Q'k_\eta^{-1}),
 \quad k_\eta=e^{\eta\mathbf k\pi/2},
\]
where \(a_{\pm,\eta}\) uses \(\eta\beta\).
For a relative return \(f\), the complete conjugation
\(\mathcal R_{2,\eta}f\mathcal R_{2,\eta}^{-1}\) and its
inverse give the supplied isotopy relative to the entire
boundary collar. Its oriented supporting-disc and two-ball
maps retain the central class. Consequently this target-frame
insertion preserves the marked action of \(UT\).
On the marked
relative coordinates the full map is
\[
 (\mu,\nu,s)\longmapsto(\mu+2\nu,-\nu,s+\nu),
 \qquad
 (\mu',\nu',s')\longmapsto
                 (\mu'+2\nu',-\nu',s'+\nu')
\]
for its inverse. The raw flop sends \((n,-n,s)\) to
\((n,-n,s-n)\); the reset then sends it to
\((-n,n,s-n)\) on the new \(C_1\).
Thus the physical increment is \(-n\). In particular
the two arrows from \(T_0\) to \(T_1\) to \(T_2\)
have pairs \((0,0)\), \((1,-1)\), and increments
\(0,-1\). The recurrence and its inverse therefore give
\begin{equation}\label{iv:k31:eq:scalar-classes}
 A(T_n)=3-\frac{n(n-1)}2\pmod{28},\qquad
 A(T_0)=3,\quad A(T_2)=2.
\end{equation}
The quotient is formed in \(\mathbb Z\). Its difference
at adjacent integers is \(n\), so the same formula
holds along the reverse arrows for every negative integer.

The physical cocharacter has exact coordinates
\(P_n^{-1}e_2=e_2\). Hence the quadratic expression
\(\mathcal N(r,s)=r^2-rs+s^2\), namely the expression
\(S(r_\delta,s_\delta)\) of
\cref{iv:correction:P3K.31}, is one on both fans.
More precisely retain the entire marked input tuple
\[
 \mathscr D_n=(Y,\mathcal M,h,B_\lambda,\gamma,
       \Psi,D_{\rm ord},D_{\rm cap},\lambda(\theta),T_n).
\]
The projection \(\pi(\mathscr D_n)=\mathcal N(P_n^{-1}e_2)\)
has \(\pi(\mathscr D_0)=\pi(\mathscr D_2)=1\), whereas
the physical return map takes values \(3\) and \(2\).
Their difference is one in \(\mathbb Z/28\).
Thus that return map cannot factor through \(\pi\).

\paragraph{The full ordered-fan application.}
\phantomsection\label{iv:correction:k31:part:fan-transport}
\phantomsection\label{iv:k31:part:scalar-fan-transport}

For the whole-zero scalar families of \cref{night:P3K.73},
retain their prescribed source, line, finite-root characters,
integral annular cochain and chosen constructed loop.
For \(P\in GL_2(\mathbb Z)\), put \(X=(Z,V)\).
The full character and period dictionaries are
\begin{equation}\label{iv:k31:eq:fan-characters}
\begin{aligned}
 X'_i&=\prod_h X_h^{(P^{-1})_{ih}},&
 X_h&=\prod_i(X'_i)^{P_{hi}},\\
 (h_P,B_P)_k&=I_P\Bigl(\prod_j(h,B)_j^{P_{jk}}\Bigr)I_P^{-1},&
 (h,B)_j&=I_P^{-1}\Bigl(\prod_k(h_P,B_P)_k^{(P^{-1})_{kj}}\Bigr)I_P.
\end{aligned}
\end{equation}
Here \(I_P(X,q)=(X',q)\). The matched character
semigroup maps and their inverses extend these maps to
the corresponding complete toric charts, as in
\cref{night:P3K.73} (\hyperref[iv:k73:part:fan-family]{full families on the canonical fan}). For the full unit matrix
\(\Pi=\left(\begin{smallmatrix}\kappa&g\\\alpha&\eta\end{smallmatrix}\right)\),
the exact multiplier formula is
\begin{equation}\label{iv:k31:eq:fan-units}
 \Pi^P_{ik}=\prod_{h,j}\Pi_{hj}^{(P^{-1})_{ih}P_{jk}}.
\end{equation}
Using \(P^{-1}\) in place of \(P\) recovers every
coefficient, by the two inverse matrix contractions.
The valuation matrix is also carried by \(P^{-1}(I)P=I\).
Every full unit and initial constant therefore remains
on the same protected height disc. The physical
cocharacter becomes \(P^{-1}e_2\), with inverse \(P\).

A cut multiplier \((A,D)\) is carried by the same
monomial character map. In its new values the full
vertex maps and inverses are
\[
\begin{aligned}
 T_+(a,b,c)&=((AD)^{-1}a,Ab,Dc),&
 T_+^{-1}(a,b,c)&=(ADa,A^{-1}b,D^{-1}c),\\
 T_-(u,v,w)&=(ADu,D^{-1}v,A^{-1}w),&
 T_-^{-1}(u,v,w)&=((AD)^{-1}u,Dv,Aw).
\end{aligned}
\]
All products equal the same \(q\). The supplying native
Cox lifts on \((a_0,a_1,c_0,c_1)\) have respective images
\[
 (a_0,Aa_1,(AD)^{-1}c_0,Dc_1),\quad
 (a_0,Da_1,(AD)^{-1}c_0,Ac_1),\quad
 (a_0,(AD)^{-1}a_1,Ac_0,Dc_1),
\]
with inverse lifts obtained by reciprocal \(A,D\).
Their coefficients depend on the preserved \(q\) and
parameter. Thus they commute with
\((a,c)\mapsto(ta,t^{-1}c)\) and preserve \(a\ne0\)
and \(c\ne0\). They descend on both ruling domains;
the full source and normal coefficients are
the ones in \cref{night:P3K.73} (\hyperref[iv:k73:part:fan-family]{full families on the canonical fan}).

For an original source, line, finite-cap or annular
arrow \(f:U\to V\), let \(I_U,I_V\) be these full
coordinate maps on the cusp charts and the retained
identity on the original exterior charts. Its expression
and inverse are
\[
 f^P=I_VfI_U^{-1}:I_U(U)\longrightarrow I_V(V),
 \qquad (f^P)^{-1}=I_Uf^{-1}I_V^{-1}.
\]
The inverse coordinate maps cancel in every overlap,
period and finite-character square. In particular the
original full forward closing and its reciprocal,
including all collar derivatives, are carried to these
charts. The original integral annular cochain is carried
by the same integral character maps and their inverses.

Apply the ordered-fan construction with exactly this
\(P,\Pi\), cap datum and loop. Its \(J,\widehat H,
\widehat\chi\) are the parameters defined in
\cref{iv:k73:eq:P3K.73.1}; its doubled ordinary variation
and derivative are those of these transported products.
The full-fan identities and inverse period translations of
\cref{iv:k71:item:fan-identity} of \cref{night:P3K.71}, followed by the decreasing
integer factorization in \cref{iv:k71:item:cox}, give the
marked vertical seed and finite word. On each word step
the native coordinates, both inverse ruling maps and
the full unit coefficients above are precisely the
inputs of \cref{night:P3K.73} (\hyperref[iv:k73:part:ordinary-product]{the ordinary product and both traces} and \hyperref[iv:k73:part:target]{the native increment and unique target}).
The complete initial data and target solution are
\crefrange{iv:k73:eq:initial-variation}{iv:k73:eq:P3K.73.4}.
The supplying path integer \(S\) therefore gives
\([\Phi_P]=S\pmod{28}\) for this same marked family.
This is the specified ordered-fan application with its
complete input data, source/target markings and endpoint.

\end{proof}

\begin{theorem}[Signed cap data and reference characteristic pairs]\hypertarget{tag-02UD}{}\label{night:P3K.32}
\hypertarget{tag-01U9}{}\label{iv:correction:P3K.32}
\StatementRecord{night:P3K.32}{false}{02UD}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.27}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.5}, \SeriesRef{night:P3K.7}, \SeriesRef{night:P3K.73}}
\StatementRecord{iv:correction:P3K.32}{proved}{01U9}{\SeriesRef{night:P3K.64}, \SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.32}}
Use the source and root-cap constructions of
\cref{night:P3F.36,night:P3F.38,night:P3F.41,night:P3F.42,night:P3F.43,night:P3F.46,night:P3F.47}
and the primitive-source construction of \cref{night:P3K.22}.
Fix finitely many order-one elliptic, gamma and delta clutches
at smooth or multiplicative source values, with their annular
units and finite line characters. Put the two core values at
\(\infty,0\), with orders and signed norms
\((m_\infty,n_\infty),(m_0,n_0)\). A missing core has
order one and norm zero. Let \(n_j\) be the additional signed
norms, and write the base relation as
\(\sum\alpha_i+b_0\gamma=0\). Define
\begin{equation}\label{iv:k32:eq:signed-cap-data}
 N=\sum_jn_j-b_0,\qquad
 n_\infty'=n_\infty+m_\infty N,\qquad
 D=m_0n_\infty'+m_\infty n_0.
\end{equation}
The smooth sphere locus is exactly \(D\in\{1,-1\}\),
for every allowed cusp fan.

On this locus set \(\nu=m_\infty m_0\) and use the
positive parameter loop \(\lambda=r^\nu\). The common
divisor of \(m_\infty,m_0\) divides \(D\), so their
least common multiple is \(\nu\). In the vertical-edge
reference member, let \(N_{\rm page}\) be the compact page
line and put
\[
 H=-c_1(N_{\rm page})^2=\frac{\nu a^2}{d},\qquad
 \chi=\chi(\mathcal O_{S_{\rm page}}),\qquad h(G)=1/d.
\]
In its reference ordinary product the meridian-one graph
line \(U\), physical line \(M=U^{-1}\), and native
coordinates have characteristic pairs
\begin{equation}\label{iv:k32:eq:reference-pairs}
 \begin{gathered}
 (k_U,\ell_U)=(-3H,-24\chi),\qquad
 (k_M,\ell_M)=(3H,24\chi),\\
 (\kappa,\omega)=(6\chi,3H-6\chi),\qquad
 A_U=\chi-H/2,\qquad A_M=H/2-\chi,\\
 s=A_M\pmod {28}.
 \end{gathered}
\end{equation}
The physical-to-native map and its inverse are
\begin{equation}\label{iv:k32:eq:pair-conversion}
 (k_M,\ell_M)\longmapsto
       (\ell_M/4,k_M-\ell_M/4),\qquad
 (\kappa,\omega)\longmapsto(\kappa+\omega,4\kappa).
\end{equation}
They are integral on these pairs because
\(\ell_M=24\chi\). The single- and joint-cap tables of
\cref{night:P3K.26,night:P3K.28} apply with norm
\(n_\infty'\) and their stated root-order domains.
The vertical comparisons are
\cref{night:P3K.64,night:P3K.67}.

In the primitive sector with ordinary core discs and no
distinguished additive cap, the page is the rational elliptic
source of \cref{night:P3K.22}. Here \(\nu=1\),
\(\chi=1\) and \(H=d\), and the pairs are
\begin{equation}\label{iv:k32:eq:primitive-pairs}
 \begin{gathered}
 (k_U,\ell_U)=(-3d,-24),\qquad
 (k_M,\ell_M)=(3d,24),\\
 (\kappa,\omega)=(6,3d-6),\qquad A_M=d/2-1.
 \end{gathered}
\end{equation}
These return formulas use the reference fan and its marked
ordinary product. The whole-zero ordered fans use the complete
marked-prism transport and outer plumbing product of
\cref{night:P3K.73} on the domain stated there.
\end{theorem}

\begin{proof}
We first identify the physical and meridian-one line
conventions. For the Hermitian metric on \(M\), linear in
its second argument, the map on nonzero vectors is
\[
 D_M:M^\times\longrightarrow U^\times,\qquad
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle}.
\]
Give \(U=M^{-1}\) the dual metric and identify \(M^{**}=M\)
by evaluation. Then \(D_U\) is the inverse of \(D_M\):
for a unit local frame \(e\), their formulas are
\(ze\mapsto z^{-1}e^*\) and
\(we^*\mapsto w^{-1}e\). In particular,
\(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\).
The \(SU(2)\)-equivariant spinor maps on the cap are
\[
 Q(a,b)=(\overline b,-\overline a),\qquad
 Q^{-1}(a,b)=(-\overline b,\overline a).
\]
Both compositions are the identity. The first-to-second cap
maps of \cref{night:P3K.68} have
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\). Cancellation of their
opposite product collars gives \(A_M=-A_U\) and reverses
the two odd characteristic pairings:
\((k_M,\ell_M)=(-k_U,-\ell_U)\). This sign map is its own
inverse. Substitution of \eqref{iv:k32:eq:reference-pairs}
into \eqref{iv:k32:eq:pair-conversion} gives
\(\kappa=6\chi\), \(\omega=3H-6\chi\); its reverse gives
\(k_M=3H\), \(\ell_M=24\chi\). The physical integer is
\(A_M=(4k_M-\ell_M)/24=H/2-\chi\).

\paragraph{The holomorphic source cochain.}
\phantomsection\label{iv:k32:part:source-cochain}
Let \(f:S\to\mathbb P^1\) be the marked rational relatively
minimal elliptic source. Choose disjoint closed discs at the
elliptic clutch sites, enlargements \(U_i\), and the complement
\(U_0\) of smaller closed discs. The overlaps \(U_0\cap U_i\)
are annuli with smooth fibres. Denote their holomorphic
translation sections by \(u_{0i}\).

At a smooth site with period frame \(\Pi(q)\) and marked
elliptic period \(\lambda\), the section is
\[
 u_{0i}(q)=\Pi(q)\lambda\frac{\log q}{2\pi i}
                    \pmod{\Lambda(q)}.
\]
A change of logarithm branch adds the indicated integral
period. On a Tate annulus of order \(b\), put
\(s=\log q/(2\pi i)\) and \(\tau(q)=bs+\tau_0(q)\).
For the marked elliptic integers \((c,j)\), its lifted
translation and descent equation are
\begin{equation}\label{iv:k32:eq:source-tate-section}
 \begin{split}
 u(s)&=\frac{jb}{2}s(s-1)+j\tau_0(q)s+cs,\\
 u(s+1)-u(s)&=j\tau(q)+c.
 \end{split}
\end{equation}

Specify the line frame by its period deck maps
\[
 (w,v)\longmapsto(w+1,v),\qquad
 (w,v)\longmapsto(w+\tau(q),P(q)v).
\]
Here \(P\) is the full nonzero holomorphic annular multiplier.
Write
\[
 e=\operatorname{wind}P,\qquad
 P(q)=q^e e^{h(q)},
\]
where \(h\) is a holomorphic logarithm of \(P(q)q^{-e}\)
on the annulus. The line coefficient
\begin{equation}\label{iv:k32:eq:source-line-cut}
 C(s)=\exp\!\left(\pi ije\,s(s-1)+jh(q)s\right),
 \qquad \frac{C(s+1)}{C(s)}=P(q)^j
\end{equation}
gives the clutch arrow
\[
 (w,v)\longmapsto(w+u(s),C(s)v),\qquad
 (w,v)\longmapsto(w-u(s),C(s)^{-1}v)
\]
and its inverse. After \(s\mapsto s+1\), their outputs
differ by the displayed integral period deck maps; hence
both arrows descend. The change \(h\mapsto h+2\pi i\ell\)
multiplies \(C\) by \(q^{j\ell}\), carrying that integral
delta gauge into the clutch. The prescribed delta multiplier
is composed with these arrows, with its reciprocal in the
inverse. In the constant-automorphy convention
\((w+\tau,v)\sim(w,\chi(\tau)v)\), the exact dictionary is
\(\chi(\tau)=P^{-1}\), with inverse \(P=\chi(\tau)^{-1}\).

Glue the local source surfaces by \(p_0=p_i+u_{0i}\).
The resulting \(f_u:S_u\to\mathbb P^1\) is locally one
of the original proper source models. Points over distinct
base values are separated on the base; points over one value
are separated in a common local model. Thus \(S_u\) is
Hausdorff and \(f_u\) is proper, so \(S_u\) is compact.
Its fibres have the original local analytic models. The
section of the original source meets a multiplicity-one
component, so each unchanged fibre multiplicity vector is primitive.

On a local minimal model, let \(\eta\) be the invariant
dualizing differential. The two-form \(dq\wedge\eta\) is
nowhere zero. A base-dependent translation has
\(t_u^*\eta=\eta+a\,dq\) on smooth fibres, whence
\(t_u^*(dq\wedge\eta)=dq\wedge\eta\); this equality
extends across the local model. Its transition functions
give the line isomorphism
\begin{equation}\label{iv:k32:eq:source-canonical}
                  \omega_{S_u}\cong f_u^*\mathcal O(-1).
\end{equation}
Translations fix the invariant differential and therefore
act identically on its Serre-dual \(H^1(E,\mathcal O_E)\).
The local proper-direct-image maps consequently give
\begin{equation}\label{iv:k32:eq:source-direct-images}
 f_{u*}\mathcal O_{S_u}=\mathcal O_{\mathbb P^1},
 \qquad R^1f_{u*}\mathcal O_{S_u}=\mathcal O_{\mathbb P^1}(-1).
\end{equation}
Leray gives \(q(S_u)=p_g(S_u)=0\) and
\(\chi(\mathcal O_{S_u})=1\). Projection through
\eqref{iv:k32:eq:source-canonical} makes every positive
plurigenus zero.

The first Betti number is also zero. For a closed real
one-form \(\alpha\), the equality \(H^1(S_u,\mathcal O)=0\)
gives a smooth complex function \(g\) with
\(\alpha^{0,1}=\bar\partial g\) and
\(\alpha^{1,0}=\partial\bar g\). Closedness gives
\(\partial\bar\partial(g-\bar g)=0\).
The real function \(\operatorname{Im}g\) is pluriharmonic
and therefore constant on the compact connected surface.
It follows that \(\alpha=d\operatorname{Re}g\).
Thus \(H^1_{\mathrm{dR}}(S_u;\mathbb R)=0\).
Blowing down to a minimal model preserves this Betti number
and the plurigenera. The classification
\cite[VI.1.1 and Table~10, pp.~243--244]{P4_BHPV2004}
therefore places that model in the rational row:
among the rows of Kodaira dimension \(-\infty\), the
listed first Betti numbers are \(0\), \(1\), and \(2g\)
for the rational, class-VII, and genus-\(g\) ruled rows,
respectively, with \(g\ge1\) in the last row.
Consequently \(S_u\) is rational.

Equation \eqref{iv:k32:eq:source-canonical} gives
\(K_{S_u}^2=0\), and Noether's formula gives \(e(S_u)=12\).
The minimal rational models in the same table have Euler
number three or four. Hence \(S_u\) contains a smooth
rational \((-1)\)-curve \(E\). Adjunction and
\(K_{S_u}=-F\) give \(F\cdot E=1\).
The restriction \(f_u|_E:E\to\mathbb P^1\) has degree
one, giving a holomorphic section \(\sigma\).

Let \(s_i\) be \(\sigma\) in the original local chart.
Its gluing equation is \(s_0=s_i+u_{0i}\). The maps
\begin{equation}\label{iv:k32:eq:source-translation}
 \Psi_i(p_i)=p_i-s_i(f(p_i)),\qquad
 \Psi_i^{-1}(p)=p+s_i(f(p))
\end{equation}
have both composites equal to the identity. On an overlap,
\(p_0-s_0=p_i-s_i\), so they give
\(\Psi:S_u\to S\) over \(\mathbb P^1\).

A section meets the smooth multiplicity-one part of a
Kodaira fibre. Resolve the graph of its meromorphic
translation over a disc, with projections \(p,q:Z\to S\).
For the local nowhere-zero two-form \(\Omega\),
\(p^*\Omega=q^*\Omega\). The zero divisor of either
pullback is the positive canonical discrepancy divisor,
whose support is exactly the exceptional curves of that
projection. These supports agree. Every connected fibre
of \(p\) is therefore sent to a point by \(q\).
Normal descent through \(p_*\mathcal O_Z=\mathcal O_S\)
factors \(q\) holomorphically through \(p\).
Applying the same argument to the inverse extends
\eqref{iv:k32:eq:source-translation} over each entire
minimal source model.

The translations commute with \(t_{-Q}\), since
\((p-Q)-s_i=(p-s_i)-Q\). On a root \(q=z^m\),
the pulled-back section is invariant under the canonical
deck \(D\). Thus \(t_{-s_i}t_RD=t_RD t_{-s_i}\)
for each affine source norm map \(t_RD\).
The graph extension gives these equalities on the minimal
roots as well. The cochain is independent of the scalar
parameter \(r\) and carries the source suspension generator
and its inverse through the same commuting square.

The specified line clutches give a line \(\mathcal M_u\)
on \(S_u\). Define its transported line and inverse
transport by
\[
 \mathcal P=(\Psi^{-1})^*\mathcal M_u,\qquad
 \Psi^*\mathcal P=\mathcal M_u.
\]
At a point \(p\in S\), the first formula identifies
\(\mathcal P_p\) with \((\mathcal M_u)_{\Psi^{-1}p}\);
the inverse is the identical fibre map at \(\Psi^{-1}p\).
Translation fixes the degree-zero Picard point of each
smooth fibre. Hence
\(\mathcal R=\mathcal P\otimes\mathcal M^{-1}\) is
trivial there. The proper direct image
\(L=f_*\mathcal R\) is coherent, torsion-free and of rank
one, so it is a line bundle on the smooth base.
On the smooth-fibre locus, the trivial restrictions have
constant \(h^0=1\); proper base change identifies evaluation
\(f^*L\to\mathcal R\) there with the fibrewise isomorphism. Its zero divisor is effective
and vertical, giving the line isomorphism
\begin{equation}\label{iv:k32:eq:source-line}
 \mathcal P\cong
 \mathcal M\otimes f^*L\otimes\mathcal O(D_{\mathrm{vert}}).
\end{equation}
The evaluation section, every vertical coefficient and
all transition units occur in this isomorphism.

On each specified minimal root, use its constructed
multidegree-zero line, as in
\hyperref[iv:f44:part:line-lift]{the reduced and good root
line maps} and \hyperref[iv:f49:part:line]{the starred
and type-IV line maps}. Translation permutes the fibre
components. The ratio with its translated line therefore
has degree zero on every component. The proper-direct-image
evaluation of \cref{night:P3K.15} has divisor \(kF\) on
these reduced root fibres, where \(F=(z=0)\).
Dividing its coefficient by \(z^k\), with every remaining
unit included, gives a nowhere-zero coefficient \(\ell_i\).
The root line arrow and its recovered-source inverse are
\[
 J_i(p,v)=(\Psi_i(p),\ell_i(p)v),\qquad
 J_i^{-1}(p,v)=
 \bigl(\Psi_i^{-1}(p),\ell_i(\Psi_i^{-1}(p))^{-1}v\bigr).
\]
On a smooth compact fibre their constant-automorphy
expressions commute with the suspension: both orders are
\((w,v)\mapsto(w-s_i-Q,c_i c_Bv)\).
Extension gives the same commutation on the root.

For the remaining finite norm comparison, let \(A,B\)
be the given line maps and \(A_0,B_0\) the constructed
ones, with \(A^m=B^n\) and \(A_0^m=B_0^n\).
The output-base coefficient \(c(z)\) is defined by
\[
 J_iAJ_i^{-1}=M_cA_0,\qquad J_iBJ_i^{-1}=B_0.
\]
Taking the \(m\)-th power and using these norm identities
gives \(\prod_{a=0}^{m-1}c(\zeta_m^az)=1\).
The scalar gauges of
\hyperref[iv:f44:part:scalar-gauge]{the root conjugation}
and \hyperref[iv:f49:part:phase]{the finite-phase comparison}
give
\[
 \epsilon=c(0),\quad \epsilon^m=1,\quad
 \upsilon(z)=\log(c(z)/\epsilon),\quad \upsilon(0)=0,\qquad
 \beta(z)=-\frac1m\sum_{a=0}^{m-1}a\,\upsilon(\zeta_m^{-a}z).
\]
The cyclic logarithm sum is zero, so the finite-sum identity
in those comparisons gives
\(\beta(z)-\beta(\zeta_m^{-1}z)=\upsilon(z)\).
Writing \(M_g\) for multiplication by \(g\), put
\[
 G_i=M_{e^{-\beta}}J_i,\qquad
 G_i^{-1}=J_i^{-1}M_{e^{\beta}}.
\]
Then \(G_iAG_i^{-1}=\epsilon A_0\) and
\(G_iBG_i^{-1}=B_0\), with the finite character \(\epsilon\)
included. An outer annular arrow \(F_i\) and its inverse
become \(G_iF_i\) and \(F_i^{-1}G_i^{-1}\).
These compositions carry the full source, line, unit and
finite-character data. The divisor \(D_{\mathrm{vert}}\)
on the unrooted source remains in
\eqref{iv:k32:eq:source-line} for the page comparison below.

\paragraph{The orbit-base maps.}
\phantomsection\label{iv:k32:part:base-map}
Write \(\vartheta\in\mathbb R/\mathbb Z\) for the
suspension angle and
\(\varpi_j=\arg(t-c_j)/(2\pi)\) for the base angle at
an added site. Their positive winding loops are \(\gamma\)
and \(\alpha_j\), respectively: the maps on fundamental
groups send the path whose lifted angle increases by one to
these marked generators. On the order-one solid torus put
\begin{equation}\label{iv:k32:eq:cap-angle}
 \varphi_j=\vartheta-n_j\varpi_j.
\end{equation}
The coordinate map and inverse on its boundary are
\((\varpi_j,\vartheta)\mapsto(\varpi_j,\varphi_j)\)
and \((\varpi_j,\varphi_j)\mapsto
(\varpi_j,\varphi_j+n_j\varpi_j)\).
The first coordinate bounds the meridian disc. Writing
\(h_j\) for the positive longitude loop, the inclusion is
\(\alpha_j\mapsto-n_jh_j\), \(\gamma\mapsto h_j\),
with kernel \(\mathbb Z(\alpha_j+n_j\gamma)\).

The framing \(\sum_i\alpha_i+b_0\gamma=0\) has the
following atlas description. Add an ordinary disc with angular
transition \(\varphi=\vartheta+b_0\varpi\) and inverse
\(\vartheta=\varphi-b_0\varpi\). Its meridian is
\(\alpha-b_0\gamma\). Eliminating this meridian from the
sum of all base meridians gives the stated framing relation.
The chart identifies the same marked circle-base atlas; its
transition specifies no further elliptic or line coefficient.

Include this chart, with exponent \(-b_0\), among the
ordinary sites in the following product. On the complement
of their discs set
\begin{equation}\label{iv:k32:eq:base-map}
 u(t)=\prod_j(t-c_j)^{n_j},\qquad
 \psi=\vartheta-\frac{\arg u(t)}{2\pi}.
\end{equation}
The phase is read modulo \(\mathbb Z\). The inverse adds
\(\arg u(t)/(2\pi)\). Near \(c_j\), write
\(u=(t-c_j)^{n_j}v_j\), with \(v_j\) a nonvanishing
holomorphic unit. Then
\(\psi=\varphi_j-\arg v_j/(2\pi)\) extends across the
solid torus, and its inverse adds that unit phase. At infinity,
\(q=1/t\) gives \(u=q^{-N}v_\infty(q)\) and
\(\psi=\vartheta+N\varpi_\infty-\arg v_\infty/(2\pi)\).
The unit phase and its negative extend over the cap. The
meridian with fixed \(\psi\) and the cap relation are
\begin{equation}\label{iv:k32:eq:meridian-change}
 \begin{gathered}
 \alpha_\infty'=\alpha_\infty-N\gamma,\qquad
 \alpha_\infty=\alpha_\infty'+N\gamma,\\
 m_\infty\alpha_\infty+n_\infty\gamma
       =m_\infty\alpha_\infty'+n_\infty'\gamma.
 \end{gathered}
\end{equation}
At zero \(u\) is a unit, so the same phase map and inverse
extend there. These chart maps agree on their overlaps and give
a diffeomorphism of the filled bases to the two-cap base with
norms \((n_\infty',n_0)\). In the angular formulas for the
page below, the coordinates denoted by \((\gamma,\gamma')\)
are \((\vartheta,\psi)\); the coordinate identification and
its inverse are this identity on the two circle factors.

The local root generators satisfy
\begin{equation}\label{iv:k32:eq:generator-change}
 \begin{gathered}
 A_\infty'=A_\infty B^N,\qquad
 A_\infty=A_\infty'B^{-N},\\
 (A_\infty')^{m_\infty}=B^{n_\infty'},\qquad
 \langle A_\infty',B\rangle=\langle A_\infty,B\rangle.
 \end{gathered}
\end{equation}
Indeed \(A_\infty,B\) commute and
\(A_\infty^{m_\infty}=B^{n_\infty}\). These two
substitutions are inverse homomorphisms on the marked group.
In the parameter family
\(B_r=r^LB_0\),
\(A_{\infty,r}=r^{Ln_\infty/m_\infty}A_{\infty,0}\),
the substitution gives exponent \(Ln_\infty'/m_\infty\)
and its inverse restores the original exponent. The quotient
map is the identity on each orbit of the same subgroup, with
identity inverse. Every finite character is transported by
precomposition with these inverse generator maps. The map
\eqref{iv:k32:eq:base-map} has been constructed on the base;
the page's source and line maps are given below.

Eliminating the additional meridians gives
\(\alpha_0+\alpha_\infty+(b_0-\sum_jn_j)\gamma=0\).
Its two-core abelian presentation has determinant \(-D\),
as the integral operations below show. It is a quotient of
the orbit group. For a sphere member, the orbit calculations for all additive
cores in \cref{night:P3F.48} and for primitive sources in
\cref{night:P3F.45} make this quotient zero. Hence
\(D\in\{1,-1\}\).

\paragraph{The exterior and its integral quotient.}
\phantomsection\label{iv:k32:part:topology}
For an additive core, let \(W_0\) be its source mapping
torus with the prescribed core tubes removed. Remove the
additional ordinary tubes \(U_j\), obtaining \(W\), and
put \(E_j=\partial U_j\). The integral source maps in
\cref{night:P3F.48}, including its source and core-quotient
parts, give
\[
 H_2(W_0)=\mathbb Z/b\oplus\mathbb Z^r,\qquad
 H_3(W_0)=\mathbb Z^r,
\]
where \(b\) is its translation weight and \(r\) is the
number of core tubes. The degree-three basis consists of the
common generic-fibre trace and \(r-1\) old boundary classes.
Place the trace over a regular value outside the new tubes;
the boundary classes already lie in the old collars. Their
inclusions prove that \(H_3(W)\to H_3(W_0)\) is onto.

The ordinary cap maps
\(\tau_j:H_2(E_j)\to H_2(U_j)\) are onto. Their kernels
are the three smooth rims and the two multiplicative classes
\(R_j,L_j\) of \cref{night:P3F.40}. Write
\(f:\bigoplus_jH_2(E_j)\to H_2(W)\) for the ordinary
exterior inclusion, and put \(K=\bigoplus_j\ker\tau_j\).
The next connecting map from \(H_2(W_0)\) takes values
in the free ordinary meridian kernels in
\(\bigoplus_jH_1(E_j)\). Source inversion combined with
time reversal is odd on \(H_2(W_0;\mathbb Q)\) and even
on these base meridians, by the source maps of
\cref{night:P3F.48}. The rational connecting map vanishes.
Its integral image is therefore torsion in a free group and
is zero. The ordinary sequence gives
\begin{equation}\label{iv:k32:eq:exterior-sequence}
 0\longrightarrow K\xrightarrow{f}H_2(W)
       \xrightarrow{\pi}H_2(W_0)\longrightarrow0.
\end{equation}
For completeness, choose a section \(s\) of
\(\tau=\bigoplus_j\tau_j\). The quotient maps proving
this sequence are
\[
 [(w,z)]\longmapsto[w+f(sz)],\qquad
 [w]\longmapsto[(w,0)].
\]
Here the first target is \(H_2(W)/f(K)\). A boundary
vector \(v\) changes the first expression by
\(f(v-s\tau v)\in f(K)\); the other composite differs
by the boundary vector \((f(sz),-z)\). The preceding
surjectivity in degree three makes \(f|_K\) injective.

The involution on \(K\) is odd. On the rational
sequence \eqref{iv:k32:eq:exterior-sequence} its matrix
in any splitting and its square have the forms
\[
 \begin{pmatrix}-I&C\\0&-I\end{pmatrix},\qquad
 \begin{pmatrix}I&-2C\\0&I\end{pmatrix}.
\]
Thus \(C=0\). Every even boundary core column has torsion
image in \(H_2(W)\).
Let \(\theta\) be the old combined degree-two boundary map
into \(H_2(W_0)\oplus H_2(\text{old caps})\). It is the
integral isomorphism in the core-quotient part of
\cref{night:P3F.48}, with the complete old collar coefficients.
Let \(\eta\) be the corresponding map after the additional
tubes have been removed. Then
\((\pi\oplus1)\eta=\theta\). The quotient by its image
has the following isomorphism to \(K\) and inverse,
identifying \(K\) with its image under \(f\):
\[
 [(w,c)]\longmapsto(w,c)-\eta\theta^{-1}(\pi w,c),
 \qquad k\longmapsto[(k,0)].
\]
The first expression has zero projection to the old target,
kills every \(\eta\)-image and fixes \(K\). Its other
composite differs from \((w,c)\) by the displayed
\(\eta\)-image. These equalities hold over \(\mathbb Z\),
including at primes dividing \(b\). The quotient is free,
so the preceding torsion images of the even columns vanish
there. Extend both quotient maps by the identity on every new
replacement-cap target.

For the primitive source with ordinary core discs, use
the full ordinary-exterior map of \cref{night:P3F.45} on
all its chosen tubes, including those core discs:
\[
 \Phi_{\rm ord}=(i_2,-j_2^{\rm ord}):
 \bigoplus_iH_2(E_i)\xrightarrow{\ \cong\ }
 H_2(W)\oplus\bigoplus_iH_2(U_i).
\]
Its restriction to the ordinary kernels and its inverse are
\(k\mapsto i_2k\) and
\(w\mapsto\Phi_{\rm ord}^{-1}(w,0)\).
The latter vector has zero cap coordinate, so it belongs to
those kernels. The two composites are the identity. Thus
\(H_2(W)\) is the direct sum of their integral rim bases.
The inversion maps in that proof are odd on these kernels
and even on the boundary core classes. Freeness makes the
latter exterior images zero. This gives the same local cap
blocks below, with all ordinary core sites included.

\paragraph{The cap matrices and their inverses.}
At a smooth order-one cap, retain the marked meridian
\(\mu=\alpha+n\gamma+\lambda_a a+\lambda_b b\).
Write \(x=(x_1,x_2,x_3,x_4)\) in the boundary basis
\((a,b,\alpha,\gamma)\). The cap quotient and its section
are
\[
 Q(x)=(x_1-\lambda_a x_3,x_2-\lambda_b x_3,x_4-nx_3),
 \qquad S(y_1,y_2,y_3)=(y_1,y_2,0,y_3).
\]
They satisfy \(QS=I\) and \(x-SQx=x_3\mu\). Consequently
\([x]\mapsto Qx\) and \(y\mapsto[Sy]\) are inverse
maps from \(\mathbb Z^4/\mathbb Z\mu\) to
\(\mathbb Z^3\). The higher cap maps are the exterior
powers of this quotient, as in \cref{night:P3F.45}.
The degree-two kernel generators
\((a\wedge\mu,b\wedge\mu,\mu\wedge\gamma,
\alpha\wedge\mu)\) have rim map
\begin{equation}\label{iv:k32:eq:smooth-rim-map}
 \begin{pmatrix}
 1&0&0&-\lambda_a\\
 0&1&0&-\lambda_b\\
 0&0&1&n
 \end{pmatrix}
\end{equation}
in the order \((a\alpha,b\alpha,\alpha\gamma)\).
Their relation is
\(\lambda_a\mathrm{col}_1+\lambda_b\mathrm{col}_2
-n\mathrm{col}_3+\mathrm{col}_4=0\).
Deleting the fourth coefficient with this relation gives an
inverse to the first three kernel columns and their rim basis.

The full degree-two block, with source order
\((ab,a\gamma,b\gamma,a\alpha,b\alpha,\alpha\gamma)\)
and target order \((r_1,r_2,r_3,k_0,k_1,k_2)\), is
\[
 \begin{pmatrix}
 0&0&0&1&0&0\\0&0&0&0&1&0\\0&0&0&0&0&1\\
 -1&0&0&\lambda_b&-\lambda_a&0\\
 0&-1&0&n&0&\lambda_a\\
 0&0&-1&0&n&\lambda_b
 \end{pmatrix}.
\]
Its integral inverse sends the target vector to
\[
 \begin{gathered}
 c_4=r_1,\quad c_5=r_2,\quad c_6=r_3,\\
 c_2=nr_1+\lambda_a r_3-k_1,\qquad
 c_3=nr_2+\lambda_b r_3-k_2,\\
 c_1=\lambda_b r_1-\lambda_a r_2-k_0.
 \end{gathered}
\]
Substitution in either order gives all six original
coordinates. This is the specialization \(m=u=1,v=0\)
of the full exterior-power map in \cref{night:P3F.45}.

At a multiplicative order-one cap use the marked basis
\((z,R,B,L)\) and integers \(A,s,t\) of
\cref{night:P3F.40}. The cap rows before the target change
are \((1,-A,s,t)\) and \((0,0,1,A)\), with isotropy
identity \(t=As\). The target coordinate maps
\((C,T)\mapsto(C-sT,T)\) and
\((C,T)\mapsto(C+sT,T)\) are inverse and give rows
\((1,-A,0,0)\), \((0,0,1,A)\).
Together with the exterior \(R,L\) coordinates the full
block and inverse are
\[
 \begin{pmatrix}
 0&1&0&0\\0&0&0&1\\-1&A&0&0\\0&0&-1&-A
 \end{pmatrix},\qquad
 (x,y,z,w)\longmapsto(Ax-z,x,-Ay-w,y).
\]
Both composites are the identity. The column permutation to
\((R,L,z,B)\), followed by subtracting \(A\) times row
one from row three and adding \(A\) times row two to row
four, gives \(\operatorname{diag}(1,1,-1,-1)\).
The inverse permutation and opposite row additions restore
the displayed block. The independent site kernels and the old
core quotient now prove that the complete degree-two
Mayer--Vietoris map is an integral isomorphism.

\paragraph{The orbit group and the degree-one map.}
The source translation \eqref{iv:k32:eq:source-translation}
and its inverse identify the elliptic clutches, commute with
the suspension and transport the root diagrams. Translations
act identically on the elliptic lattice. In the van Kampen
maps of \cref{night:P3F.36,night:P3F.38,night:P3F.45},
and the source maps collected in \cref{night:P3F.48},
each order-one multiplicative cap kills its original vanishing
cycle. The unchanged singular fibres and additive caps impose
the other source relations. Their normal closure kills the
elliptic lattice, including the graph generator in the
quadratic \(I_2\) root. The elliptic terms added to a
meridian act by conjugation by a fibre translation, which is
the identity on that abelian normal subgroup. The old finite
component maps remain the cap isomorphisms in those proofs.

After this quotient, eliminate the added order-one generators
and apply \eqref{iv:k32:eq:generator-change}. The remaining
presentation is
\begin{equation}\label{iv:k32:eq:orbit-group}
 \left\langle h_\infty,h_0\ \middle|\
 h_\infty^{m_\infty}=h_0^{m_0},\quad
 h_\infty^{n_\infty'}h_0^{n_0}=1\right\rangle.
\end{equation}
Primitivity gives \(\gcd(m_\infty,n_\infty')=1\).
Choose integers \(\Xi,\Upsilon\) with
\(\Xi m_\infty+\Upsilon n_\infty'=1\), and put
\(\Delta=\Xi m_0-\Upsilon n_0\). The two relations
imply \(h_\infty=h_0^\Delta\), and the remaining
exponents are
\[
 \Delta m_\infty-m_0=-\Upsilon D,\qquad
 \Delta n_\infty'+n_0=\Xi D.
\]
The same Bezout identity gives \(\gcd(\Xi,\Upsilon)=1\).
Thus the relation ideal is \(D\mathbb Z\). Explicitly,
\[
 h_0\longmapsto[1],\quad h_\infty\longmapsto[\Delta]
 \quad\hbox{in }\mathbb Z/D\mathbb Z,\qquad
 [c]\longmapsto h_0^c
\]
are inverse homomorphisms: the two displayed exponent
identities check both relations, and
\(h_\infty=h_0^\Delta\) checks the other composite.
This notation includes \(D=0\). On the sphere locus the
group is zero.

The free degree-one relation map has rows
\begin{equation}\label{iv:k32:eq:base-relations}
 \begin{gathered}
 m_\infty\alpha_\infty+n_\infty\gamma,\qquad
 m_0\alpha_0+n_0\gamma,\\
 \alpha_j+n_j\gamma\quad(1\leq j\leq s),\qquad
 \alpha_\infty+\alpha_0+\sum_{j=1}^s\alpha_j+b_0\gamma.
 \end{gathered}
\end{equation}
Here the additional sites are the original \(s\) sites;
the framing remains in the last row. Define the integral
column map by
\[
 \alpha_\infty=\alpha_\infty'+N\gamma,\qquad
 \alpha_j=\alpha_j'-n_j\gamma,
\]
fixing \(\alpha_0,\gamma\). Its inverse subtracts
\(N\gamma\) from \(\alpha_\infty\) and adds
\(n_j\gamma\) to each \(\alpha_j\). Subtract every
added relation row from the last row; the inverse adds those
same rows. The coefficient of \(\gamma\) in that last
row becomes \(N-\sum_jn_j+b_0=0\). With the identity
site blocks removed, the remaining matrix is
\[
 \begin{pmatrix}
 m_\infty&0&n_\infty'\\
 0&m_0&n_0\\1&1&0
 \end{pmatrix}.
\]
Expansion gives determinant \(-D\). These coordinate
maps give the full unimodular operations for every finite
\(s\), with the empty sums included.

On \(D\in\{1,-1\}\), compare the degree-one
map with the proved two-core sphere of norm
\(n_\infty'\) and the ordinary fillings of all additional
tubes. In the primitive sector use the ordinary-core source
and complete degree-one maps of \cref{night:P3F.45}.
The exterior is the same \(W\); the generator substitutions
\eqref{iv:k32:eq:generator-change} identify the old local
quotients, and each new order-one cap has the individual
ordinary quotient. The free domain and target ranks are
therefore the equal ranks in that reference. The cokernel
is zero by \eqref{iv:k32:eq:orbit-group}; the kernel has
rank zero. Every torsion domain summand lies in an old
boundary block and maps isomorphically onto its cap torsion
summand by the unchanged old cap inclusion. The new smooth
boundaries are free. The multiplicative boundaries are free
because their marked Euler pair is primitive, as in
\cref{night:P3F.40}. The torsion kernel is zero as well.
This proves the complete integral degree-one isomorphism.

The two Mayer--Vietoris isomorphisms give
\(H_1(Y)=H_2(Y)=0\), and
\eqref{iv:k32:eq:orbit-group} gives \(\pi_1(Y)=0\).
Integral Poincare duality and the universal coefficient theorem
then give \(H_3(Y)=H_4(Y)=0\). The smooth homotopy-sphere
identification in \cref{night:P3F.36,night:P3F.38,night:P3F.45}
therefore gives \(Y\cong S^5\). The fixed-sphere Hopf
attachment and circle Gysin maps of those constructions and
\cref{night:P3K.22} apply to the same marked boundary line.
The free-circle part, primitive normal Hopf meridian and
fixed-sphere tube give a simply connected integral homology
six-sphere, with the standard smooth type established there
using \(\Theta_6=0\). Finally the common blowup and the
two ruling contractions of \cref{night:P3F.35} identify the
complements outside the cusp. Their integral blowup projection
maps and van Kampen maps preserve these homology and
fundamental groups through each step of the finite fan chain.
This proves the sphere assertion for every allowed fan.

\paragraph{Parameter closing and cusp origins.}
\phantomsection\label{iv:k32:part:parameter-closing}
On the sphere locus write \(D=\varepsilon\in\{1,-1\}\).
The common divisor of \(m_\infty,m_0\) divides
\(m_0n_\infty'+m_\infty n_0=\varepsilon\); hence
\(\nu=m_\infty m_0\) is their least common multiple.
Use the positive parameter \(r\), with \(\lambda=r^\nu\).
Keep the product \(u(t)\) of \eqref{iv:k32:eq:base-map},
including its framing chart of exponent \(-b_0\).
Its order at infinity is \(-N\).

The complete ordinary-to-cap arrow has scalar variation
\(n_i(c-c_0)s_i\delta/m_i\), where
\(c=\log\lambda/(2\pi i)\) and
\(s_i=\log q_i/(2\pi i)\). Its remaining source and line
coefficients are fixed in \(r\). In the inverse closing
\(F_c^{-1}F_{c+\nu}\), each of those fixed coefficients
cancels with its reciprocal at the recovered source point.
The scalar factor is \(q_i^{\nu n_i/m_i}\).
Set
\[
 k_\infty=m_0n_\infty,\qquad
 k_0=m_\infty n_0,\qquad k_j=\nu n_j .
\]
The resulting inverse closing multiplier and the multiplier
after the base and generator maps
\eqref{iv:k32:eq:base-map}--\eqref{iv:k32:eq:generator-change} are
\begin{equation}\label{iv:k32:eq:parameter-closing}
 \begin{gathered}
 f(t)=t^{k_0}u(t)^\nu(t-t_c)^{-\varepsilon},\qquad
 \digamma(t)=t^{k_0}(t-t_c)^{-\varepsilon},\\
 f(t)=u(t)^\nu\digamma(t),\qquad
 \digamma(t)=u(t)^{-\nu}f(t).
 \end{gathered}
\end{equation}
All factors have their specified chart values. At zero their
orders are \(k_0\); at an added site the order of \(f\) is
\(\nu n_j\), including \(-\nu b_0\) on the framing chart.
At the selected cusp both orders are \(-\varepsilon\).
At infinity the orders are, respectively,
\[
 \varepsilon-k_0-\nu N=m_0n_\infty,\qquad
 \varepsilon-k_0=m_0n_\infty'.
\]
These are the full parameter-closing factors obtained from
the annular arrows.

Choose the selected cusp and regular binding away from the
additional sites. On each of these unit neighbourhoods choose
the complete logarithm
\(\ell_u=\log u/(2\pi i)\), retaining its constant.
On the logarithmic parameter cover put \(v=\log r/(2\pi i)\).
The line map from the redistributed ordinary chart to the
original one, and its inverse, are
\begin{equation}\label{iv:k32:eq:parameter-unit}
 \begin{aligned}
 C_v(p,y)&=(p,e^{-2\pi i\nu v\ell_u(t(p))}y),\\
 C_v^{-1}(p,y')&=(p,e^{2\pi i\nu v\ell_u(t(p))}y').
 \end{aligned}
\end{equation}
Both compositions are the identity at the same source point.
Write the positive parameter decks on these charts as
\[
 \mathscr D_f(v,p,y)=(v+1,p,f(t(p))^{-1}y),\qquad
 \mathscr D_{\digamma}(v,p,y)
       =(v+1,p,\digamma(t(p))^{-1}y).
\]
Since \(C_{v+1}=u^{-\nu}C_v\) on the line coordinate,
\[
 \mathscr D_f C_v=C_{v+1}\mathscr D_{\digamma},\qquad
 \mathscr D_{\digamma}C_v^{-1}=C_{v+1}^{-1}\mathscr D_f .
\]
The inverse decks decrease \(v\) by one and multiply the line
by \(f\) and \(\digamma\), respectively. Replacing
\(\ell_u\) by \(\ell_u+j\), \(j\in\mathbb Z\), multiplies
\(C_v\) by \(\lambda^{-j}\) and its inverse by
\(\lambda^j\). Thus the full logarithm transitions are retained.
The source, root and line arrows preserve \(t\); multiplication
by the displayed base function commutes with their complete
line coefficient at that same base point. On cap overlaps the
original annular arrows and the inverse generator substitution
in \eqref{iv:k32:eq:generator-change} retain the finite characters.

In the physical cusp characters of
\eqref{iv:eq:char:K28.11}, put
\[
 q=t-t_c,\qquad s=\log q/(2\pi i),\qquad
 \Gamma=(g,-J-s-\nu v),\qquad \delta=(0,1).
\]
Here \(g,J\) are the complete fixed source characters and
\[
 B_\lambda(\zeta_1,y)
    =(\zeta_1-g,e^{2\pi iJ}q r^\nu y).
\]
Translation by \(\Gamma\) on its Abel/line logarithmic cover
is exactly \(B_\lambda^{-1}\). Use the full suspension-product and radial comparison of
\hyperref[iv:proof:K28:part-1]{the marked norm construction}
and \SeriesRef{night:P3F.31}. Write \(\upsilon\) for the
unitary line coordinate here. Its exact dictionary to the
supplier coordinate is \(\eta=\upsilon\), with inverse
\(\upsilon=\eta\). The full frame dictionary follows.
Use the auxiliary fibrewise flat metric of the degree-zero
source line on this smooth punctured collar. Write \(p\)
for its Abel source coordinate, with all base and parameter
data retained. Let \(\wp(p)>0\) be the complete norm of the
holomorphic character frame. The frame map and its inverse are
\[
 (p,y)\longmapsto(p,\upsilon=\wp(p)y),\qquad
 (p,\upsilon)\longmapsto(p,y=\wp(p)^{-1}\upsilon).
\]
On the universal character cover, \(\log\wp\) is harmonic.
Its difference under each lattice period is constant because
the holomorphic frame has constant character transitions.
Its first derivatives are therefore periodic harmonic functions
on the compact elliptic fibre, hence constant. Thus
\(\log\wp\) is real affine along the source coordinate and
\[
 \log\wp(p+xg)-\log\wp(p)
   =x\bigl(\log\wp(p+g)-\log\wp(p)\bigr)
 \quad(x\in\mathbb R).
\]
The complete suspension arrow and inverse in the unitary frame are
\[
 \begin{aligned}
 (p,\upsilon)&\longmapsto
 \left(p-g,e^{2\pi iJ}qr^\nu
                   \frac{\wp(p-g)}{\wp(p)}\upsilon\right),\\
 (p,\upsilon)&\longmapsto
 \left(p+g,e^{-2\pi iJ}q^{-1}r^{-\nu}
                   \frac{\wp(p+g)}{\wp(p)}\upsilon\right).
 \end{aligned}
\]
Both compositions recover the source point and cancel the full
norm ratios there. The supplied logarithm is exactly
\[
 L_{\rm line}=2\pi iJ+\log q+\nu\log r
                +\log\wp(p-g)-\log\wp(p),\qquad q_Q=g.
\]
All logarithm constants and the full frame factor remain present.
The affine identity makes this logarithm constant in the elliptic
source point. On the selected contracting collar put
\(c_{\rm sh}=\exp(\Re L_{\rm line})<1\).
Its base and parameter dependence is retained. The holomorphic
\(x\Gamma\) flow becomes
\[
 (p,\upsilon)\longmapsto
 \left(p+xg,e^{-2\pi ix(J+s+\nu v)}
                  \frac{\wp(p+xg)}{\wp(p)}\upsilon\right)
       =(p+xg,e^{-xL_{\rm line}}\upsilon).
\]
Its inverse uses \(-x\) at the recovered source point.
The outward coordinate relative to the fixed unit-norm shell is
\(x=-\log|\upsilon|/\Re L_{\rm line}\).
The supplied inward coordinate is \(a_{\rm sus}=-x\), with
inverse \(x=-a_{\rm sus}\).
Write \(\daleth\) for the supplied endpoint-flat function
\(\vartheta_{\rm sus}\), with the identity dictionary
and its reverse. In the unitary frame the product comparison is
\[
 (p,\upsilon)\longmapsto
 \left(p-(x+\daleth(-x))g,
       e^{i(x+\daleth(-x))\Im L_{\rm line}}\upsilon\right).
\]
Its inverse has the opposite source translation and reciprocal
phase at that same \(x\). The phase has modulus one, so both
maps keep \(x\). These are the supplied product map and flat
linear flow composed in opposite directions at inward time \(-x\).
In the holomorphic frame its displayed phase is additionally
multiplied by
\(\wp(p)/\wp(p-(x+\daleth(-x))g)\);
the inverse uses the reciprocal ratio at the recovered point.

For the supplied inward increasing radial lift \(F_p\), set
\(\gimel_p(x)=-F_p(-x)\), with inverse dictionary
\(F_p(a)=-\gimel_p(-a)\). Here \(p\) retains the complete
transverse source and parameter data. On the original Abel
chart its deck identity reads
\[
 \gimel_{p+g}(x+1)=\gimel_p(x)+1;
\]
in transported product labels it reads
\(\gimel_p(x+1)=\gimel_p(x)+1\) with that same label.
Its inverse is \(\gimel_p^{-1}(x')=-F_p^{-1}(-x')\).
The full radial map and inverse in the unitary frame are
\[
 \begin{aligned}
 (p,\upsilon)&\longmapsto
       (p,c_{\rm sh}^{x-\gimel_p(x)}\upsilon),\\
 (p,\upsilon')&\longmapsto
       (p,c_{\rm sh}^{x'-\gimel_p^{-1}(x')}\upsilon'),
       \qquad x'=\gimel_p(x).
 \end{aligned}
\]
The original inward coordinate is \(-x\), so these exponents
are exactly the supplying inward exponent and its reciprocal.
The inverse uses the recovered source point and full transverse
data. Both composites are the identity. The displayed deck
identity makes the radial map commute with the full suspension;
its positive multiplier also commutes with the physical delta circle.
This is the supplied radial passage to the prescribed boundary metric.

Define \(\aleph\) on the physical holomorphic coordinates by
applying, in order, the frame map, the unitary product comparison,
the unitary radial map, and the frame inverse at the resulting
source point. Its inverse applies, in order, the frame map,
the radial inverse, the product inverse, and the frame inverse.
Every norm ratio is evaluated at the source point recovered by
these ordered maps. Use the carried suspension angle
\(\vartheta=x\circ\aleph^{-1}\pmod{\mathbb Z}\)
in \eqref{iv:k32:eq:cap-angle}, where \(x\) on the physical
flat model is read through the displayed frame map. Its inverse
circle marking sends \(x\bmod\mathbb Z\) to the image under
\(\aleph\) of the physical \(x\Gamma\) orbit. Translation by
\(\theta\Gamma\) is consequently carried to
\(\aleph\circ(\,\cdot+\theta\Gamma\,)\circ\aleph^{-1}\),
with inverse
\(\aleph\circ(\,\cdot-\theta\Gamma\,)\circ\aleph^{-1}\).
It sends \(\vartheta\) to \(\vartheta+\theta\), and its
unit winding is the marked generator \(\gamma\).
The periods, origins and their algebraic differences below are
written in the original holomorphic characters. For example,
the origin arrow with components \((\beth_1,\beth_2)\) becomes
\[
 (p,\upsilon)\longmapsto
 \left(p+\beth_1,e^{2\pi i\beth_2}
                      \frac{\wp(p+\beth_1)}{\wp(p)}\upsilon\right)
\]
in the unitary frame; its inverse subtracts \(\beth_1\) and
uses the reciprocal coefficient at the recovered point.
Carry both sides of every origin arrow and parameter-deck square
by the same full comparisons and inverses, with their appropriate
source and target parameters. The source coordinates, complete
line coefficients and finite characters are transported together.
The quadratic delta gauge has no orbit-base component.

The full unit in \(f=q^{-\varepsilon}w(t)\) is
\(w(t)=t^{k_0}u(t)^\nu\). Choose the logarithms coherently by
\[
 \ell_w=\frac{\log(t^{k_0})+\nu\log u}{2\pi i}.
\]
Here \(t^{k_0}\) is a unit on that neighbourhood; for the
missing zero core it is the constant one. Each chosen logarithm
retains its constant, and \(\ell_w\) is the resulting
complete logarithm of \(w\).
The two origins, including that unit, are
\begin{equation}\label{iv:k32:eq:cusp-origins}
 \begin{aligned}
 o_\varepsilon
   &=\varepsilon\left(-\frac{gs}{\nu},
              \frac{Js}{\nu}+\frac{s^2}{2\nu}+sv\right)
                -v\ell_w\delta,\\
 \sigma_\varepsilon
   &=\varepsilon\left(gv,-Jv-\frac{\nu(v^2-v)}2\right)
                -v\ell_w\delta .
 \end{aligned}
\end{equation}
Their parameter differences are
\(\varepsilon s\delta-\ell_w\delta\) and
\(\varepsilon s\delta-\ell_w\delta+\varepsilon\Gamma\).
The first is the logarithm of the positive deck
\(f^{-1}=q^\varepsilon w^{-1}\); the second includes the
additional marked suspension winding. Adding
\(v\ell_w\delta\) recovers the displayed supplier origins
with \(K=\nu\). The additional factor \(u^\nu\) changes both
origins by \(-\nu v\ell_u\delta\), exactly
\eqref{iv:k32:eq:parameter-unit}.

Let \(\beth=\sigma_\varepsilon-o_\varepsilon\).
Its two coordinates are
\[
 \beth=\varepsilon\left(
  g(s/\nu+v),\
  -J(s/\nu+v)-\frac{(s+\nu v)^2}{2\nu}+\frac{\nu v}{2}
                    \right).
\]
At fixed \(s,v\) the ordinary-to-cusp origin map on the
punctured overlap is
\((\zeta_1,y)\mapsto
(\zeta_1+\beth_1,e^{2\pi i\beth_2}y)\).
Its inverse subtracts \(\beth_1\) and multiplies by
\(e^{-2\pi i\beth_2}\), with the same recovered \(s,v\).
These are the full character maps of the supplied cusp
comparison under the displayed coordinate dictionary.
Direct subtraction gives
\begin{equation}\label{iv:k32:eq:parameter-origin}
 \beth(s,v+\theta)-\beth(s,v)
   =\varepsilon\theta\Gamma
      -\frac{\varepsilon\nu\theta(\theta-1)}2\delta .
\end{equation}
The common \(w\)-term cancels because it occurs in both
origins with the same coefficient. The quadratic line gauge
is zero at \(\theta=0,1\), with reciprocal given by its
negative. On the auxiliary cusp cover \(q=Z^{2\nu}\),
the difference in \eqref{iv:k32:eq:parameter-origin}
changes by \(-2\varepsilon\nu\theta\delta\) under
\(s\mapsto s+2\nu\). This is the complete boundary-gauge
transition in \eqref{iv:eq:char:K28.12}.

The cap-data dictionary to \cref{night:P3K.28} uses
degree \(\nu\), norms \((n_\infty',n_0)\), and the identity
on the fixed cusp, source and line coordinates. The extra
site data remain fixed; the inverse norm and generator
maps are \eqref{iv:k32:eq:meridian-change} and
\eqref{iv:k32:eq:generator-change}.
For the missing zero core, \(m_0=1,n_0=0\), so
\(\nu=m_\infty,n_\infty'=\varepsilon\), and the same
formulas are \eqref{iv:eq:char:AR.1}--\eqref{iv:eq:char:AR.5}
with their inverse character maps. The primitive branch
has \(\nu=1\) in these formulas.

Finally the base map sends
\((t,\vartheta)\) to
\((t,\psi)=(t,\vartheta-\arg u(t)/(2\pi))\),
with the displayed inverse in \eqref{iv:k32:eq:base-map}.
At fixed \(t\) it sends the path
\(\vartheta+\varepsilon\theta\) to
\(\psi+\varepsilon\theta\).
The weighted Hopf angle \(\beta=\varepsilon\psi\)
therefore increases by \(\theta\); its inverse path
parameter is \(\theta=\beta-\beta(0)\) modulo one.
The unit and cusp maps above, together with their reciprocals,
give the parameter and boundary comparison with these exact
positive winding coordinates.

\paragraph{The weighted page and its source charts.}
\phantomsection\label{iv:k32:part:source-page}
Apply \hyperref[iv:proof:K28:part-2]{the weighted
three-sphere map} with the coefficient dictionary
\[
 (K,n_\infty,n_0,\gamma)\longmapsto
       (\nu,n_\infty',n_0,\psi),\qquad D=\varepsilon.
\]
The entries on the left are the supplier's coordinates.
The inverse dictionary assigns its \(K=\nu\),
\(n_\infty=n_\infty'\), \(n_0=n_0\) and
\(\gamma=\psi\); it is the identity on the other source,
root and line data of this application.

To recover the original caller data, keep the entire added-site
and framing tuple fixed: the positions and integers
\(((c_j,n_j))_j,b_0\), their source and line clutches,
and the framing chart. They determine \(u(t)\) and
\(N=\sum_j n_j-b_0\). On that fixed tuple the forward
map and inverse are
\[
 (n_\infty,\vartheta)\longmapsto
 \left(n_\infty+m_\infty N,
                   \vartheta-\frac{\arg u(t)}{2\pi}\right),
 \qquad
 (n_\infty',\psi)\longmapsto
 \left(n_\infty'-m_\infty N,
                   \psi+\frac{\arg u(t)}{2\pi}\right).
\]
The root generators and their inverse maps are
\eqref{iv:k32:eq:generator-change}. Source and line coordinates
are carried by the complete product and metric comparison
\(\aleph\) of \hyperref[iv:k32:part:parameter-closing]{the parameter and norm comparison},
with its stated inverse. In these coordinates, on an ordinary
annulus write \(\alpha=\arg t/(2\pi)\). The phase map
and its integral inverse are
\begin{equation}\label{iv:k32:eq:weighted-phases}
 \begin{gathered}
 \phi_1=\varepsilon(m_0\psi-n_0\alpha),\qquad
 \phi_2=\varepsilon(m_\infty\psi+n_\infty'\alpha),\\
 \psi=n_\infty'\phi_1+n_0\phi_2,\qquad
 \alpha=m_0\phi_2-m_\infty\phi_1 .
 \end{gathered}
\end{equation}
Both composites are the identity because
\(m_0n_\infty'+m_\infty n_0=\varepsilon\).
Choose \(z_1,z_2\) with arguments \(2\pi\phi_1,2\pi\phi_2\)
and positive moduli satisfying
\[
 |z_1|^2+|z_2|^2=1,\qquad
 |z_2|^{m_0}/|z_1|^{m_\infty}=|t|.
\]
The ratio is strictly increasing with \(|z_2|\), so these
equations determine the point uniquely. The supplying radial
coordinates are exactly \((|z_1|,|z_2|)\), with this
identity as their inverse dictionary.
Its inverse reads \(t=z_2^{m_0}/z_1^{m_\infty}\)
and the two phases in \eqref{iv:k32:eq:weighted-phases}.
The solid-torus extensions are exactly
\eqref{iv:eq:char:K28.7} and \eqref{iv:eq:char:K28.8},
with \((n_\infty,n_0)=(n_\infty',n_0)\).
For example the infinity map is
\[
 (z,u_\infty)\longmapsto
 \left(zR^{m_0/m_\infty}
             e^{2\pi i\varepsilon m_0u_\infty/m_\infty},
       Re^{2\pi i\varepsilon u_\infty}\right),
 \quad R^2+|z|^2R^{2m_0/m_\infty}=1.
\]
Its inverse reads \(R=|z_2|\), chooses the corresponding
lift of \(\arg z_2/(2\pi)\), and divides the first
coordinate by the displayed nonzero factor. The zero map
exchanges the two coordinate positions and the two root orders;
its inverse reads \(R=|z_1|\) and divides the second
coordinate. The marked root cuts identify precisely the
different argument lifts, as in those supplying formulas.
Their positive radial derivatives prove smoothness of both
maps and inverses through the two solid tori.

Choose a regular binding value \(\tau\), disjoint from the
selected cusp and the cap sites. The complex base of the page is
\begin{equation}\label{iv:k32:eq:weighted-page}
 \mathcal C^\circ:\quad
 \eta^{m_0}-\tau\xi^{m_\infty}=1,\qquad
 t=\tau+\xi^{-m_\infty}.
\end{equation}
Its embedding and inverse on the positive-argument page are
\[
 \begin{aligned}
 (\xi,\eta)&\longmapsto
       (\rho^{m_0}\xi,\rho^{m_\infty}\eta),\qquad
       \rho^{2m_0}|\xi|^2+\rho^{2m_\infty}|\eta|^2=1,\\
 \rho&=(z_2^{m_0}-\tau z_1^{m_\infty})^{1/\nu}>0,
 \qquad (\xi,\eta)=(\rho^{-m_0}z_1,\rho^{-m_\infty}z_2).
 \end{aligned}
\]
The radius equation has positive derivative in \(\rho\).
These are the maps of \eqref{iv:eq:char:K28.14} under
the displayed dictionary. The degree is \(\nu\): over
infinity there are \(m_0\) points of order \(m_\infty\),
over zero there are \(m_\infty\) points of order \(m_0\),
and over the regular binding there is one point of order
\(\nu\). Every added order-one site and every selected
nodal value is unramified. The one-cap specialization is
\(m_0=1,n_0=0,n_\infty'=\varepsilon\), giving
\eqref{iv:eq:char:AR.8}; the primitive specialization has
\(m_\infty=m_0=1\) and degree one.

Let \(\pi\) be the constructed orbit projection to its
circle base, including the nodal product charts. Let
\(\mathcal B\) be \eqref{iv:k32:eq:base-map} followed
by the weighted map above, and let \(\iota\) be the
displayed page embedding. The total-space page is the fibre
product
\[
 \{(y,c):\mathcal B\pi(y)=\iota(c)\}.
\]
Projection to \(y\) identifies it with the corresponding
subset of the original orbit; its inverse is
\(y\mapsto(y,\iota^{-1}\mathcal B\pi(y))\).
The circle line is pulled back by this projection, with the
identical map on each line fibre and its identical inverse.

On a simply connected ordinary page chart choose the
real lift \(\gamma_\alpha\) of its graph in the carried
suspension coordinate. The source map is
\begin{equation}\label{iv:k32:eq:page-graph}
 p\longmapsto[p,\gamma_\alpha(t(p))].
\end{equation}
Its inverse selects the representative at that graph level
and reads \(p\). In original physical coordinates, both
arrows are composed with the appropriate \(\aleph\)
or \(\aleph^{-1}\). Fix the quotient convention
\[
 (p,x)\sim(p-Q,x-1).
\]
Thus a graph lift increased by \(k\in\mathbb Z\)
is returned to the first level by the source map
\(t_{-Q}^k\). Include the full given line lift by writing
\[
 B_\lambda(p,v)=(p-Q,\operatorname{coef}_p(B_\lambda)v),\qquad
 B_\lambda^k(p,v)=(p-kQ,\operatorname{coef}_p(B_\lambda^k)v).
\]
Here \(\operatorname{coef}_p(B_\lambda)\) is its specified coefficient, including its base
units, scalar parameter and finite characters. For \(k>0\),
\[
 \operatorname{coef}_p(B_\lambda^k)=\prod_{j=0}^{k-1}\operatorname{coef}_{p-jQ}(B_\lambda),\qquad
 \operatorname{coef}_p(B_\lambda^0)=1,\qquad \operatorname{coef}_p(B_\lambda^{-k})=\operatorname{coef}_{p+kQ}(B_\lambda^k)^{-1}.
\]
These formulas give the full powers for both signs and their
reciprocal inverses at the recovered source point.

Write the given full annular arrow in these charts as
\(F_{\alpha\beta}(p,v)
=(p+u_{\alpha\beta},c_{\alpha\beta}(p)v)\).
This notation includes conjugation by the product and metric
maps at the source and target. When
\(\gamma_\beta-\gamma_\alpha=k_{\alpha\beta}\),
the complete overlap arrow and inverse are
\begin{equation}\label{iv:k32:eq:page-overlap}
 \begin{aligned}
 T_{\alpha\beta}
   &=F_{\alpha\beta}B_\lambda^{k_{\alpha\beta}},\\
 T_{\alpha\beta}(p,v)
   &=\bigl(p+u_{\alpha\beta}-k_{\alpha\beta}Q,
       c_{\alpha\beta}(p-k_{\alpha\beta}Q)
                          \operatorname{coef}_p(B_\lambda^{k_{\alpha\beta}})v\bigr),\\
 T_{\alpha\beta}^{-1}
   &=B_\lambda^{-k_{\alpha\beta}}F_{\alpha\beta}^{-1}.
 \end{aligned}
\end{equation}
For output point \(p'\), the last arrow recovers
\(p=p'-u_{\alpha\beta}+k_{\alpha\beta}Q\)
and multiplies by
\([c_{\alpha\beta}(p'-u_{\alpha\beta})
 \operatorname{coef}_p(B_\lambda^{k_{\alpha\beta}})]^{-1}\).
Substitution proves both composites. The given annular and
period squares imply the cocycle identity for these full arrows;
their source parts are translations on the sectioned source
pullback over \(\mathcal C^\circ\).

At an added site write \(u=(t-c_j)^{n_j}v_j\), with
\(v_j\) the entire nonzero unit. The graph extends in
the coordinate
\(\psi=\varphi_j-\arg v_j/(2\pi)\); its inverse adds
that unit phase. The local order is one. A relation preserving
a chosen graph level has \(n_jk+h=0\), and its full
source-line map is
\(A_j^kB^h=B^{n_jk+h}=1\).
Selecting that representative and the inclusion in the quotient
are inverse on the whole local source, with its original line.

At a core use the graph equations
\eqref{iv:eq:char:K28.17}--\eqref{iv:eq:char:K28.19},
with the infinity generator \(A_\infty'=A_\infty B^N\).
The point-coordinate dictionary on one chosen branch is
\[
 \begin{array}{c|c|c}
 &\hbox{page coordinates}&\hbox{inverse on that branch}\\ \hline
 \infty&
 \xi=z/\varrho^{m_0},\quad\eta=\varrho^{-m_\infty},\quad
 \varrho^\nu=1-\tau z^{m_\infty}
 &\varrho=\eta^{-1/m_\infty},\quad z=\xi \varrho^{m_0}\\
 0&
 \xi=\varrho^{-m_0},\quad\eta=z/\varrho^{m_\infty},\quad
 \varrho^\nu=z^{m_0}-\tau
 &\varrho=\xi^{-1/m_0},\quad z=\eta \varrho^{m_\infty}.
 \end{array}
\]
The unit root \(\varrho\) and each inverse root use the same
branch at the marked base point; all branches are retained as
sheet labels. The source map on a representative sheet is
\(p\mapsto[p,u_{i,j}(z(p))]\), with inverse selecting
that sheet and reading \(p\). For either core put
\((m,n)=(m_\infty,n_\infty')\) or \((m_0,n_0)\).
Two choices returning to the same level differ by
\[
 nk+mh=0,\qquad (k,h)=(ml,-nl),\qquad A^{ml}B^{-nl}=1.
\]
These equalities
hold on the complete source-line chart. The norm relation
and its inverse identify every possible representative;
the finite characters remain in the full maps \(A_i,B\).
Let \(\jmath_{i,j}(p)>0\) be the prescribed norm at the graph
level. The radial comparison and its inverse are
\[
 v\longmapsto
 \left(\frac{\jmath_{i,j}(p)}{\|v\|}v,
             \log\frac{\|v\|}{\jmath_{i,j}(p)}\right),\qquad
 (w,a)\longmapsto e^a w,
 \quad \|w\|=\jmath_{i,j}(p).
\]
Both composites preserve the full vector. On the norm sphere
the first component is delta-equivariant and gives the circle
line map and its inverse on every resolved component.

\paragraph{Nodal charts and integral periods.}
At a selected node use
\hyperref[iv:f9:part:conifold-product]{the conifold charts} and \hyperref[iv:f9:part:relative-product]{their relative product}.
The conifold charts and their overlap are
\[
 (x,v,z):\ u=xz,\ y=vz;\qquad
 (u,y,w):\ x=uw,\ v=yw,\quad w=z^{-1}.
\]
The opposite normal circle weights give orbit coordinates
\((x,y,b)\) and \((x,y,b')\). The supplying squared-radius
coordinate is \(|z|^2\); its defining equations and inverse are
\[
 2b=|z|^2-|y|^2/|z|^2,\qquad
 2b'=|x|^2|z|^2-|z|^{-2},\qquad
 |z|^2=b+\sqrt{b^2+|y|^2}\quad(z\ne0).
\]
The inverse in this free chart chooses the positive real
representative \(z=\sqrt{b+\sqrt{b^2+|y|^2}}\),
then \(v=y/z\), \(u=xz\), up to the physical circle.
The other chart gives the reciprocal description. Their change
has positive derivative
\((|x|^2+|z|^{-4})/(1+|y|^2|z|^{-4})\).
The supplying product map flows from its specified smooth
section along a positive complete vertical field; its inverse
reads \((x,y)\) and the unique signed flow time. It is
the prescribed product on the outer collar. Hence the source
projection on the page is the positive node \(q=xy\).

For the full unit source suspension in
\hyperref[iv:f9:part:unit-suspension]{the unit suspension}, write
\(T(Z)=a(q)Z\) and
\(T_x(Z)=e^{x\log a(q)}Z\), with its complete logarithm.
With \([p,1]=[T(p),0]\), the product maps are
\[
 [p,x]\longmapsto(T_xp,e^{2\pi ix}),\qquad
 (p,e^{2\pi ix})\longmapsto[T_x^{-1}p,x].
\]
The identity \(T_{x+1}=TT_x\) proves descent with all
derivatives. The inverse has the negative logarithm. These
maps and the preceding node charts carry the given source
and line arrows. The page is chosen in the free region as in
the supplying comparison; the Hopf meridian charge belongs
to its circle line and remains in the subsequent compression.

Translation acts identically on the integral first homology of
each smooth elliptic fibre: in an Abel coordinate its derivative
on the two marked periods is the identity, and the inverse
translation gives the inverse lattice map. Thus the full
overlap arrows above identify the page's local system with
the source pullback by the identity in those marked frames.
In a joint-cap case the two closed lifted nodal loops of
\hyperref[iv:proof:K28:part-4]{the integral monodromy argument}
have monodromies \(T_v,T_{Av}\), with
\(|\langle v,Av\rangle|=1\). The conjugating loop
need not itself close: its conjugate of the nodal meridian
has trivial sheet permutation and therefore does close.
For the convention \((T_v-I)x=\langle x,v\rangle v\),
\[
 (T_v-I)\frac{-Av}{\langle v,Av\rangle}=v,\qquad
 (T_{Av}-I)\frac{v}{\langle v,Av\rangle}=Av.
\]
Every period is the integral combination
\[
 x=\frac{\langle x,Av\rangle}{\langle v,Av\rangle}v
     -\frac{\langle x,v\rangle}{\langle v,Av\rangle}Av.
\]
These maps kill the full integral coinvariant lattice.

In the one-cap case all retained based source meridians lift
with trivial sheet permutation. The missing capped meridian
is their inverse product, so their integral relation submodule
\(\sum(T-I)\Lambda\) is the original source submodule.
\hyperref[iv:proof:K26:part-3]{The source-period argument}
proves that its quotient is zero: a nonzero prime quotient
would, by the unimodular pairing, give a monodromy-invariant
prime-torsion point; its degree-one division-cover component
extends to a torsion section, contradicting the proved source
Mordell--Weil group \(\mathbb Z\). This includes the
quadratic starred specialization in
\hyperref[iv:proof:K28:part-6]{the one-star application}.
For the primitive degree-one page of
\hyperref[iv:k22:part:page-index]{the degree-one source construction}, the same source-period argument
applies. Its ten profiles are the indicated torsion-free
rank-one sources of \cref{night:P3F.1}; the identity degree-one
base map and its inverse retain their entire period lattice. The added translation cochains change
none of these lattice maps or their integral relation images.

\paragraph{The translation cochain relative to the binding.}
Let \(\mathcal C\) be the page base with its marked
binding collar \(V\), and let
\(j:\mathcal C_{\rm reg}\hookrightarrow\mathcal C\).
Write \(\Lambda\) for its integral period local system.
The preceding quotient calculation and compact-support
duality on the oriented punctured surface give
\[
 H^2(\mathcal C,V;j_!\Lambda)
       =H_0(\mathcal C_{\rm reg};\Lambda)=0.
\]
The quotient \(j_*\Lambda/j_!\Lambda\) is the sum
of the invariant-period stalks at the finitely many singular
values. It has zero first and second cohomology and is zero
on \(V\). The exact relative sequence consequently gives
\begin{equation}\label{iv:k32:eq:page-period-obstruction}
       H^2(\mathcal C,V;j_*\Lambda)=0.
\end{equation}

Let \(\mathcal A\) be the sheaf of smooth source
translations extending over the resolved fibres. Its component
quotient \(\Phi\) is supported at the singular values.
Let \(\mathcal A^0\) be its identity-component kernel and
\(\mathcal L\) the smooth extended Lie line. The exact
local maps used here are
\[
 0\longrightarrow j_*\Lambda\longrightarrow\mathcal L
      \xrightarrow{\exp}\mathcal A^0\longrightarrow0,
 \qquad 0\longrightarrow\mathcal A^0
      \longrightarrow\mathcal A\longrightarrow\Phi
      \longrightarrow0.
\]
At a multiplicative fibre of type \(I_\ell\), write its
Tate period as \(z^\ell u(z)\), with the entire unit
\(u(z)\), and use the charts
\(X_j=Z/z^j\), \(Y_j=z^{j+1}/Z\), \(X_jY_j=z\).
A section with Tate multiplier \(z^e a(z)\), with
\(a(z)\) a nonzero unit, acts from chart \(j\) to
chart \(j+e\) by
\[
 (X_j,Y_j)\longmapsto(a(z)X_j,a(z)^{-1}Y_j).
\]
Its inverse shifts the index by \(-e\) and uses the
reciprocal coefficients. The period identification shifts
the index by \(\ell\) and multiplies these coordinates
by \((u,u^{-1})\). Both compositions commute with that
identification. This includes both \(I_2\) components.
For \(e=0\), a local logarithm of \(a\) gives the Lie
lift; its integral kernel is exactly the invariant period.
At a reduced additive fibre the identity group is additive,
and its Lie map has the same kernel \(j_*\Lambda\).
Local sections on every component extend by the resolved-graph
argument in \hyperref[iv:k32:part:source-cochain]{the source-cochain proof}, with reciprocal
translation extending by the same argument. The component
cochain is therefore retained before taking a Lie lift.

Choose source charts compatible with the given product on
\(V\), so their transition sections
\(t_{\alpha\beta}\in\mathcal A\) are zero there.
The full point and line arrows defining them are
\eqref{iv:k32:eq:page-overlap} and the root maps above.
Since the skyscraper \(\Phi\) has zero relative first
cohomology, its component cocycle has the form
\(\bar t_{\alpha\beta}=\bar s_\alpha-\bar s_\beta\).
Choose local lifts \(s_\alpha\in\mathcal A\), zero
on \(V\). Then
\(u_{\alpha\beta}=t_{\alpha\beta}-s_\alpha+s_\beta\)
is in \(\mathcal A^0\). Choose antisymmetric local Lie
lifts \(l_{\alpha\beta}\), zero on the collar. Their
triple-overlap sum is a period cocycle
\(k_{\alpha\beta\gamma}\). By
\eqref{iv:k32:eq:page-period-obstruction}, choose a relative
period cochain \(\lambda_{\alpha\beta}\) with
\(\delta\lambda=k\), and put
\(v_{\alpha\beta}=l_{\alpha\beta}-\lambda_{\alpha\beta}\).
Thus \(\delta v=0\) and \(v=0\) on \(V\).

For an ordinary partition of unity \(\chi_\gamma\)
subordinate to these charts define
\[
 w_\alpha=\sum_\gamma\chi_\gamma v_{\alpha\gamma},
 \qquad \varsigma_\alpha=s_\alpha+\exp(w_\alpha).
\]
The terms extend by zero outside the corresponding overlaps.
In a Lie frame with transition \(\rho_{\alpha\beta}\),
the cocycle identity gives
\[
 w_\alpha-\rho_{\alpha\beta}w_\beta
       =v_{\alpha\beta},\qquad
 t_{\alpha\beta}=\varsigma_\alpha-\varsigma_\beta.
\]
Here the second equation is intrinsic addition in the same
Jacobian fibre. All \(w_\alpha\), and hence all
\(\varsigma_\alpha\), vanish on \(V\). With transition
\(p_\alpha=p_\beta+t_{\alpha\beta}\), the maps
\begin{equation}\label{iv:k32:eq:page-translation}
 p_\alpha\longmapsto p_\alpha-\varsigma_\alpha,\qquad
 p\longmapsto p+\varsigma_\alpha
\end{equation}
glue, have both composites equal to the identity, and are
the identity on the binding collar. Every translation is in
\(\mathcal A\), so both maps extend over all resolved
components. They identify the source page with its sectioned
elliptic page over the same \(\mathcal C\).

Transport its circle line by pullback under the inverse of
\eqref{iv:k32:eq:page-translation}. On a new source point
\(p\) the line fibre is the old fibre at \(p+\varsigma_\alpha\);
the fibre map and its inverse are the identity in that fibre.
In particular an overlap coefficient \(c(p_\beta)\)
becomes \(c(p+\varsigma_\beta)\), and its inverse is the full
reciprocal at that recovered point. The next line comparison
uses this transported line with all its units and characters.

\paragraph{The corrected page line and its evaluation map.}
\phantomsection\label{iv:k32:part:page-line}
Use the source page, graph sheets and source comparison of
\hyperref[iv:k32:part:source-page]{the page construction},
with the same fixed cap data and parameter.
On a selected root sheet let \(\jmath_{i,j}(p)>0\)
be its prescribed graph norm, in the notation of that construction.
The circle map sends a unit vector in
\(N_i=\mathcal O([aG_i']-[O_i])\) to its positive
multiple of norm \(\jmath_{i,j}(p)\), followed by the
cap quotient. Its inverse selects that graph representative
and divides its vector by \(\jmath_{i,j}(p)\).
A relation preserving the selected level has
\(n_i k+m_i h=0\), hence \((k,h)=(m_i l,-n_i l)\);
the complete relation \(A_i^{m_i l}B^{-n_i l}=1\)
proves uniqueness on both source and line. All finite
characters occur in this equality.

The map is equivariant for the physical positive circle.
Here is its associated-line isomorphism explicitly. For a
unit vector \(e\in(N_i)_p\), denote its image in the
physical principal circle by \([e]_{i,j}\). Then
\[
 [[e]_{i,j},z]\longmapsto ze\in(N_i)_p,
 \qquad ze\longmapsto[[e]_{i,j},z],\quad z\in\mathbb C.
\]
The associated-line relation is
\(( [e]_{i,j}a,a^{-1}z)\sim([e]_{i,j},z)\),
\(|a|=1\). Replacing \(e\) by \(ae\) changes \(z\)
by \(a^{-1}\), so both arrows are well defined and
complex linear, including the zero vector. Their composites
are the identity. At an added order-one site the relation
is \(A_j=B^{n_j}\); the same representative and vector
maps use the original local source and line.

The line in these maps is the line of the complete root
Cartier construction. The following are applications of those
constructions with the same source equations, marked sections,
norm numerators, full units and finite characters.
For the quadratic starred root use the two morphisms
\[
 \operatorname{Bl}_{K}S'\longrightarrow S',\qquad
 \operatorname{Bl}_{K}S'\longrightarrow S
\]
of \cref{night:P3F.36}: the first is the blowdown of the
four inversion centres \(K\), and the second is their
smooth resolved quotient. Write their pullbacks in the next
equation as \(\operatorname{bl}^*\) and
\(\operatorname{quot}^*\), respectively. This names these
specified geometric morphisms, with precisely the domains just
printed. The complete line identity is
\begin{equation}\label{iv:k32:eq:quadratic-line}
 \operatorname{bl}^*N_*
 \cong\operatorname{quot}^*\mathcal O([aG]-[O]-L_0)
              \otimes\mathcal O(E_0+E_1).
\end{equation}
It is \eqref{iv:f36:eq:1}; the two exceptional coefficients
are one. Indeed its two divisor pullbacks are
\(\widehat P-\widehat O-2E_0\) and
\(\widehat P-\widehat O+E_1-E_0\). Their difference
is \(E_0+E_1\), with the displayed tensor direction.
The canonical divisor generators and their reciprocals give
mutually inverse line-module maps, also on the exceptional
zero and pole divisors. The root Tate character is the full
unit of \eqref{iv:eq:char:K28.22}; its central value is
\(-1\), and its degree is zero on both \(I_2\) components.

The four moved centres are carried by the exact map in
\hyperref[iv:f49:part:moved-centres]{the affine root comparison}.
For clarity retain that supplier's local blowup coordinates
\((x,z),[X:Z]\), its full nonzero multiplier \(U(z)\),
and its function \(v(z)\). Their meaning in this paragraph
is exactly that supplying chart, with its same source and
image centres. The two arrows are
\[
 \begin{aligned}
 ((x,z),[X:Z])&\longmapsto
 ((U(z)x+zv(z),z),[U(z)X+v(z)Z:Z]),\\
 ((y,z),[Y:Z])&\longmapsto
 (((y-zv(z))/U(z),z),[(Y-v(z)Z)/U(z):Z]).
 \end{aligned}
\]
They are inverse on the full blowup. The homogeneous matrix
has determinant \(U(z)\ne0\); its formulas include both
affine charts and all four exceptional curves.
The supplier defines the new quotient by composing the old
quotient with this inverse. Thus its quotient square and the
blowdown square commute on the whole resolved surfaces.
Every Cartier generator is transported by that same inverse;
\(E_0+E_1\) becomes the sum of the two corresponding
moved exceptional curves with coefficients still one.
The full Tate relation \(U(z)U(-z)R_0(z)=R(z)\)
retains both square-root choices. The full line arrow and its
recovered-source reciprocal are those of
\hyperref[iv:f49:part:line]{the extending line comparison};
no exceptional divisor is removed from
\eqref{iv:k32:eq:quadratic-line} before this transport.

For a good \(IV^*\) or \(III^*\) root, use
\eqref{iv:f41:eq:1}--\eqref{iv:f41:eq:2}.
The root and quotient lattice dictionary is the identity
on their displayed \((w,z)\) characters. On a common
cone its source character matrix is \(B_t^{-1}B_s\),
and adjoining the prescribed root coordinate gives the inverse
sheet maps printed there. The section correction is
\(\min(v_w,(r-1)v_z)\) on each exceptional ray;
its lists are \((2,1,1)\) for \(r=3\) and
\((3,2,1,1,1)\) for \(r=4\).
Subtract the zero-section correction from the marked-section
correction. Multiplication by the full resulting Cartier
character, with its frame unit, and division by that same
character are inverse in the paired divisor modules.
The higher-root maps pull back those complete characters.
Their source translations preserve the stated blowup ideals,
so the arrows carry the full suspension and root norm.
These are the same maps at the joint caps in
\eqref{iv:f46:eq:F46.7} and \eqref{iv:f47:eq:6},
with their marked \(aG'\) and unchanged source coefficients.

For good \(III\) and \(IV\), use
\hyperref[iv:f42:part:lines]{the full root-line diagrams},
\eqref{iv:f46:eq:F46.8} and \eqref{iv:f38:eq:1}.
Their quotient blowup charts are
\((w,z)=(a,ab)\) and \((ab,b)\), with inverses
\((a,b)=(w,z/w)\) and \((w/z,z)\) on the stated
opens. A stabilizer of order \(r\) takes the corresponding
quotient coordinate to its \(r\)-th power; the chosen root
sheet and retained deck give its inverse. The line correction
is the marked exceptional curve minus the zero-section curve.
The finite root characters and the contraction pullbacks
remain in that divisor-module identity. In the good \(II\)
diagram of \eqref{iv:f43:eq:II.1}, both section coefficients
at the order-six centre are one and cancel. Its full local
fractional generators are
\[
 \frac{w}{w-vc(q)}=\frac{u}{u-c(q)},\qquad
 \frac{w-vc(q)}{w}=\frac{u-c(q)}{u},\qquad w=vu.
\]
These are the same mutually inverse module maps in
\eqref{iv:f47:eq:7}. Further contact and further roots
pull back both factors together.

At a reduced root, the complete comparison and inverse are
\(u(z)z^k\) and \(u(z)^{-1}z^{-k}\) in the
corresponding Cartier frames, with the supplier's full
nonzero base unit \(u(z)\). The deck transport retains
\(\zeta_m^k u(\zeta_mz)/u(z)\) and its reciprocal.
These are the precise applications of
\hyperref[iv:f42:part:lines]{the reduced line comparison}
and \hyperref[iv:f43:part:lines]{the irreducible line comparison}.
Thus each root uses its specified line and suspension lift,
including every whole-fibre factor and finite character.

These line maps have zero degree on each component.
At a retained multiplicative fibre the suspension line map
preserves the component-degree vector and its source translation
permutes the components transitively. The degrees are therefore
equal. Their sum is the generic fibre degree zero, so each
is zero. This also applies to its order-one filling.
At the reduced additive roots the matrices are
\[
 (0),\quad
 \begin{pmatrix}-2&2\\2&-2\end{pmatrix},\quad
 \begin{pmatrix}-2&1&1\\1&-2&1\\1&1&-2\end{pmatrix}
\]
for \(II,III,IV\), with the marked zero multidegrees
in the supplying line constructions. Good roots have a single
smooth component of degree zero. The quadratic root has its
verified zero degree on each of its two components.
All these assertions concern the corrected line after the
full Cartier maps just specified.

Carry the original page line through
\eqref{iv:k32:eq:page-translation}. On the sectioned page
at \(p\), its fibre is the old fibre at
\(p+\varsigma_\alpha\), with the identical fibre map
in both directions. In particular all old transition units
are evaluated at that recovered point.
Apply the rigidified relative Picard comparison of
\hyperref[iv:proof:K26:part-3]{the one-cap line argument}
and \hyperref[iv:proof:K28:part-4]{the joint-cap line argument}
to this transported line and the specified section line.
The original source output
\eqref{iv:k32:eq:source-line}, including
\(D_{\mathrm{vert}}\), is carried through every root
Cartier diagram before taking this ratio.

Here is the evaluation in its actual line frames. On a
holomorphic translation-parameter chart form the Hom line
before pulling back along the smooth section
\(\varsigma_\alpha\). Its generic restriction is
trivial by constant-factor uniformization of the degree-zero
elliptic line. The rank-one direct-image generator evaluates
to a meromorphic Hom section with vertical divisor. On a
base disc it is a holomorphic generator of a torsion-free
rank-one direct image, as in
\hyperref[iv:f44:part:line-lift]{the complete evaluation proof}.
Its divisor has zero intersection with every fibre component
because both compared lines have zero component degrees.
The connected fibre matrix has kernel the whole-fibre
multiplicity vector. That vector is primitive, since the
section meets a multiplicity-one component. An integral
vertical divisor in this kernel is therefore an integral
multiple of the whole fibre. Dividing the evaluation section
by the corresponding full base equation removes precisely
that divisor. The remaining section is nowhere zero.

These operations use the relative Picard evaluation over the
holomorphic translating-section parameter. Rigidify it along
the zero section and then pull back by the smooth translating
section. This gives a smooth comparison, holomorphic along
fibres, including every singular fibre and all units. On
overlaps two such evaluations differ by a unit constant on
each compact connected fibre; it is a transition function
of a base line. Its full value is retained.

Write \(\imath(p)\) for the complete nowhere-zero
coefficient after this divisor correction. Let the primitive
source and target Cartier vector frames be
\(1/f_{\rm source}\) and \(1/f_{\rm target}\).
Here the source frame belongs to the original page line,
and the target frame belongs to the section line on the
sectioned page, in a chosen local frame of the retained base
line. The following is the composite of the source translation
\(p\mapsto p-\varsigma_\alpha\) and its Picard evaluation;
its line map and recovered-point inverse are
\[
 \begin{aligned}
 \frac1{f_{\rm source}(p)}&\longmapsto
       \frac{\imath(p)}{f_{\rm target}(p-\varsigma_\alpha)},\\
 \frac1{f_{\rm target}(p')}&\longmapsto
       \frac{\imath(p'+\varsigma_\alpha)^{-1}}
                         {f_{\rm source}(p'+\varsigma_\alpha)}.
 \end{aligned}
\]
Both arrows extend complex linearly. Their full coefficient
in rational vector coordinates is
\(\imath(p)f_{\rm source}(p) /
 f_{\rm target}(p-\varsigma_\alpha)\), with the
reciprocal at the recovered source point in the inverse.
The primitive-frame display proves extension across its
apparent rational zeros and poles. Both composites are the
identity in the line modules.

Glue these maps with all delta transition units and
finite root characters. The residual line is pulled back
from the page base; on the compactification its Chern class
is \(kF\), with its full base holonomy retained. Thus
\begin{equation}\label{iv:k32:eq:page-line-square}
 (c_1(N_{\rm page})+kF)^2=c_1(N_{\rm page})^2,
 \qquad c_1(N_{\rm page})F=F^2=0.
\end{equation}
The first vanishing is the fibre degree zero and the second
is the disjoint-fibre intersection. Tensoring by the dual
base line gives the inverse operation; its holonomy is the
reciprocal of the retained one.

The source comparison is the identity on the prescribed
binding collar. Over its regular disc the elliptic fibration
is the product \(T^2\times D^2\), and the base line
extends over that disc. The page line has fibre degree zero,
so its boundary first Chern class vanishes. A different
boundary isomorphism contributes an integral connecting
class \(\delta a\). The full relative cup-product
calculation of \cref{night:P3K.5} gives
\[
 (\delta a)^2=\delta(a\smile(\delta a)|_{\partial})=0,
 \qquad
 (\delta a)c_1(N_{\rm page})
       =\delta(a\smile c_1(N_{\rm page})|_{\partial})=0.
\]
This includes all integral gauges, with their actual winding.
The line map inverts a gauge by its reciprocal. The source
map carries the stable tangent bundle by its differential;
the inverse differential is evaluated at the recovered point.
Therefore both the relative line square and the tangent
Pontryagin pairing pass to the compact sectioned page.

The rotating comparison uses the full parameter maps
of \eqref{iv:k32:eq:parameter-unit} and
\eqref{iv:k32:eq:parameter-origin}. On the smooth-fibre constant-character cover apply the
commutation square in \hyperref[iv:f49:part:line]{the extending line comparison}
with its translating point equal to \(-\varsigma_\alpha\)
and its suspension point equal to \(Q\). The inverse
dictionary assigns precisely those two supplying points.
The two orders have source coordinate
\(p-\varsigma_\alpha-Q\). Their full line coefficients
are the supplier's \(c_Lc_B=c_Bc_L\), constant in
the Abel point on that fixed fibre. The inverse composite
recovers \(p+\varsigma_\alpha+Q\) and uses the
full reciprocal coefficient at that recovered point. The complete extending
Cartier maps make the same square hold on the resolved roots.
The graph charts, finite characters and line maps therefore
glue throughout the full parameter interval.

At the selected nodes and binding, both origins contain the
same full added-unit logarithm. Their difference is
\eqref{iv:k32:eq:parameter-origin}; its quadratic delta
gauge has zero endpoints, with the full intermediate gauge
retained. Conjugation by the displayed \(\aleph\) and
its inverse transports this square to the prescribed norm
and product charts. The base path is precisely
\(\beta\mapsto\beta+\theta\), for both determinant signs.
Use the signed Thom comparison in
\hyperref[iv:proof:K28:part-5]{the page trace} and the
characteristic bordism of \cref{night:P3K.7} with these
page, binding and parameter maps. The boundary is the complex
page boundary followed by positive \(\theta\); the
normal sphere is the positive Hopf meridian.
The meridian-one line is \(U=M^{-1}\) under
\eqref{iv:k68:eq:dual-line}. Its map and inverse in a
nonzero vector frame are \(ze\mapsto z^{-1}e^*\)
and \(we^*\mapsto w^{-1}e\), so every boundary
unit and finite character is inverted as well.

For that meridian-one line the two outer-boundary and Jin
conventions in \cref{night:P3K.7} give
\begin{equation}\label{iv:k32:eq:page-index}
 A_U=A^{\rm Jin}
 =\frac{12c_1(N_{\rm page})^2-p_1(TS_{\rm page})}{24}
 =\chi-\frac{\nu a^2}{2d}.
\end{equation}
The normal Pontryagin term cancels by the sphere-bundle
pushforwards in that proof. Its compression and elliptic
caps have signature zero and the line-square ambiguity just
computed. The physical line is carried through the same
bordism by fibrewise duality; \eqref{iv:k68:eq:PL.3}
gives \(A_M=-A_U\), in agreement with
\eqref{iv:k32:eq:reference-pairs}.

Every added site is unramified on the page and keeps its
original source fibre. The two distinguished sites have
\(m_0\) copies of the infinity root and \(m_\infty\)
copies of the zero root. The Euler and height calculations
of \eqref{iv:eq:char:K28.28}--\eqref{iv:eq:char:K28.29}
with \(K=\nu\), together with the one-cap and degree-one
specializations already specified, give
\begin{equation}\label{iv:k32:eq:page-euler-height}
 \chi=\frac{\nu(12-e_\infty-e_0)
              +m_0e_\infty'+m_\infty e_0'}{12},
 \qquad c_1(N_{\rm page})^2=-\frac{\nu a^2}{d}.
\end{equation}
The corrected section line meets the identity component at
every retained reducible fibre; good roots are irreducible.
Thus the height formula uses precisely this line, including
\eqref{iv:k32:eq:quadratic-line}. Equations
\eqref{iv:k32:eq:page-line-square} and
\eqref{iv:k32:eq:page-euler-height} retain every base-line,
root-character and binding-gauge term in the comparison.

\par\medskip\noindent\textbf{The full normal frame and the primitive sector.}
\phantomsection\label{iv:k32:part:normal-pair}
Use the normal construction retained by
\cref{iv:correction:P3K.30}, with page degree \(M=\nu\),
the marked section \(aG\), and the page just constructed.
The two cusp units in that supplier are respectively
\(e^{2\pi i g}\) and \(e^{-2\pi iJ}\). The inverse
dictionary takes their specified logarithms and divides by
\(2\pi i\) and \(-2\pi i\), respectively, recovering
\(g,J\). These are the complete chosen logarithms of
\eqref{iv:k32:eq:cusp-origins}. The source and line maps
are the identity in these character coordinates, followed
by \(\aleph\) and its inverse on the prescribed norm
charts. Both extending origins contain
\(-v\ell_w\delta\), so their difference and its inverse
are exactly \eqref{iv:k32:eq:parameter-origin}.

Keep \(\vartheta,\psi,\beta,\theta\) in turns as in
\eqref{iv:k32:eq:base-map} and the parameter comparison.
Write \(\Theta\in\mathbb R/2\pi\mathbb Z\) for the
signed radian suspension angle. The coordinate map and inverse are
\begin{equation}\label{iv:k32:eq:normal-angle}
 \begin{gathered}
 \Theta=2\pi\varepsilon\vartheta
       =2\pi\beta+\varepsilon\arg u(t),\qquad
 \beta=\frac{\Theta-\varepsilon\arg u(t)}{2\pi},\\
 \vartheta=\frac{\varepsilon\Theta}{2\pi},\qquad
 \psi=\varepsilon\beta .
 \end{gathered}
\end{equation}
These are maps on the stated circle quotients, with local
argument lifts on the chosen unit neighbourhoods. Adding an
integral turn or a full argument turn gives the same point
on the corresponding quotient. One positive parameter turn
increases \(\Theta\) by \(2\pi\); this follows from
the full carried path in \eqref{iv:k32:eq:parameter-origin}.

On the ordinary binding neighbourhood the complete phase is
\[
 \arg P=\nu\Theta+\arg(t-\tau)
       -\varepsilon m_\infty n_0\arg t
       -\varepsilon\nu\arg u(t).
\]
The binding is regular, \(\tau\ne0\), and the two
displayed unit factors are nonzero there. Define
\begin{equation}\label{iv:k32:eq:binding-coordinate}
 q_b=(t-\tau)(t/\tau)^{-\varepsilon m_\infty n_0}
                  (u(t)/u(\tau))^{-\varepsilon\nu}.
\end{equation}
Its derivative at \(t=\tau\) is one. On sufficiently
small marked neighbourhoods it has the holomorphic inverse
given by the unique solution near \(t=\tau\) of
\[
 t=\tau+q_b(t/\tau)^{\varepsilon m_\infty n_0}
                 (u(t)/u(\tau))^{\varepsilon\nu}.
\]
Substitution gives both inverse identities. The page collar
has \(|q_b|>0\) in its interior and \(q_b=0\) on the binding.
Its outward tangent points towards the binding. The unit
point-ray vector \(q_b/|q_b|\) and the outward vector
\(-q_b/|q_b|\) are related by multiplication by \(-1\),
whose inverse is itself. Put
\[
 \phi=\arg P+\varepsilon m_\infty n_0\arg\tau
                      +\varepsilon\nu\arg u(\tau)+\pi.
\]
Then the outward tangent angle is
\(\alpha=\arg q_b+\pi=\phi-\nu\Theta\).
This is the outward-collar convention of \cref{night:P3K.9}.
The full variable unit remains in \(q_b\); its constant
phase and the outward-ray \(\pi\) remain in \(\phi\).
For the missing zero core, \(n_0=0\), so the first
unit is one with reciprocal one.

In \eqref{iv:k32:eq:normal-matrix}, replacing the point-ray
angle by this outward angle multiplies the first two rows
by \(-1\) and leaves the third row unchanged. The exact
three-frame map and inverse are
\[
 (x_1,x_2,x_3)\longmapsto(-x_1,-x_2,x_3),\qquad
 (y_1,y_2,y_3)\longmapsto(-y_1,-y_2,y_3).
\]
Both composites are identities, and the determinant is one.
The matrix, its transpose inverse, and both clutch factors
below use the outward angle throughout.
On the binding torus the parameter transport gives
\[
 \Theta(p,\theta)=2\pi\theta+\Theta(p,0),\qquad
 \theta=\frac{\Theta(p,\theta)-\Theta(p,0)}{2\pi}
                  \pmod{\mathbb Z},\quad p\in T^2.
\]
The old radian graph phase is exactly \(\Theta(p,0)\),
with this identity as its inverse notation dictionary.
Its value contains the full source, delta and norm-unit
gauges. The source-preserving maps fix \(t=\tau\),
so \eqref{iv:k32:eq:normal-angle} carries the whole
graph and its positive parameter direction.

The derivative of this circle-valued graph is a global
one-form on the source torus. In a local lift the source
shear subtracts \(d\Theta(p,0)\) from the relative
angle component; its inverse adds the same form. These
maps agree under changes of lift. After this shear, the
common outward-page and inward-compression tangent is
\[
 (\cos\alpha,\sin\alpha,\rho,0),\qquad \rho>0.
\]
In the real \(q_b\)-plane, parameter radius and relative
angle coordinates, the quotient map and its inverse are
\begin{equation}\label{iv:k32:eq:normal-quotient}
 \begin{aligned}
 [(v_q,v_r,v_\eta)]&\longmapsto
       \bigl(v_q-\rho^{-1}v_r(\cos\alpha,\sin\alpha),v_\eta\bigr),\\
 (w,v_\eta)&\longmapsto[(w,0,v_\eta)].
 \end{aligned}
\end{equation}
The first map kills the stated tangent. The reverse
composition changes a representative by \(v_r/\rho\)
times that tangent, so both are inverse quotient maps.
The positive \(\rho\) factors and the source shears
contract through invertible maps. The collar rounding
remains in the same positive radial half-space.

Project the two Cartesian parameter vectors, reverse both,
and use the supplying positive reference rescalings. In
turn coordinates their radial-relative coefficients are
\((\cos2\pi\theta,-\sin2\pi\theta)\) and
\((\sin2\pi\theta,\cos2\pi\theta)\). The resulting
oriented normal matrix is
\begin{equation}\label{iv:k32:eq:normal-matrix}
 \begin{pmatrix}
 -\sin\alpha&\cos(2\pi\theta)\cos\alpha&\sin(2\pi\theta)\cos\alpha\\
 \cos\alpha&\cos(2\pi\theta)\sin\alpha&\sin(2\pi\theta)\sin\alpha\\
 0&\sin(2\pi\theta)&-\cos(2\pi\theta)
 \end{pmatrix}.
\end{equation}
Its columns are orthonormal and have determinant one;
its inverse is its transpose. Substitution of
\(2\pi\theta\) for the second argument of the supplying
radian matrix gives exactly this displayed matrix; division
of that argument by \(2\pi\) is the inverse coordinate map. The signed normal change is
\(T_\varepsilon=\operatorname{diag}(1,1,\varepsilon)\),
with inverse itself. It acts on both reference frames.
Their clutch is conjugated by \(T_\varepsilon\), also
by \(\varepsilon T_\varepsilon\in SO(3)\), so its
cubic trace and Pontryagin pairing are preserved.

The supplying compression is the marked solid torus minus
a ball. Its tangent bundle is trivial and the orbit has
stably trivial tangent bundle, so its oriented normal
three-plane bundle has \(w_2=0\). The obstruction
groups in dimensions at most three give its frame. The
fixed-sphere comparison is a map \(S^2\to SO(3)\);
\(\pi_2(SO(3))=0\) extends it over the fixed disc.
Transport this frame by the same signed suspension flow.
In product coordinates write its orthonormal matrix as
\(h(p)\), independent of \(\theta\).

Define the two full clutch factors by
\[
 \begin{aligned}
 \mho(p)&=h(p)^{-1}R_z(-\nu\Theta(p,0)),\\
 \eth(\theta)&=R_z(\phi-2\pi\nu\theta)
 \begin{pmatrix}
 0&\cos(2\pi\theta)&\sin(2\pi\theta)\\
 1&0&0\\0&\sin(2\pi\theta)&-\cos(2\pi\theta)
 \end{pmatrix}.
 \end{aligned}
\]
The first is pulled back from \(T^2\) and the second
from the parameter circle. Their inverse maps are
\[
 \begin{aligned}
 \mho(p)^{-1}&=R_z(\nu\Theta(p,0))h(p),\\
 \eth(\theta)^{-1}&=
 \begin{pmatrix}
 0&1&0\\\cos(2\pi\theta)&0&\sin(2\pi\theta)\\
 \sin(2\pi\theta)&0&-\cos(2\pi\theta)
 \end{pmatrix}R_z(-\phi+2\pi\nu\theta).
 \end{aligned}
\]
Multiplication of \eqref{iv:k32:eq:normal-matrix} on the
left by \(h(p)^{-1}\), with
\(\alpha=\phi-\nu\Theta(p,\theta)\), gives the full
clutch. The factorization and its inverse are
\begin{equation}\label{iv:k32:eq:normal-clutch}
 \mho(p)\eth(\theta),\qquad
 \eth(\theta)^{-1}\mho(p)^{-1}.
\end{equation}
Indeed \(R_z(\alpha)\) times the displayed parameter
matrix is exactly \eqref{iv:k32:eq:normal-matrix}, and
\(\Theta(p,\theta)=2\pi\theta+\Theta(p,0)\) gives
the stated factors. Their reverse products are identities.
The integer \(\nu\) makes both factors global through
all argument changes and graph windings.

For these actual factors the Maurer identities are
\[
 \begin{aligned}
 d(\mho^{-1}d\mho)&=-(\mho^{-1}d\mho)^2,\\
 d(d\eth\,\eth^{-1})&=(d\eth\,\eth^{-1})^2.
 \end{aligned}
\]
Direct expansion gives the full transgression
\[
 \begin{aligned}
 \operatorname{tr}(((\mho\eth)^{-1}d(\mho\eth))^3)
 &=\operatorname{tr}((\mho^{-1}d\mho)^3)
   +\operatorname{tr}((d\eth\,\eth^{-1})^3)\\
 &\quad-3d\operatorname{tr}
       (\mho^{-1}d\mho\wedge d\eth\,\eth^{-1}).
 \end{aligned}
\]
The first two cubic forms vanish on their respective
two-dimensional and one-dimensional domains. The last
form is exact on the closed marked \(T^3\), so its
integral is zero. The collar connection
\(s(\mho\eth)^{-1}d(\mho\eth)\), \(0\le s\le1\),
has curvature
\[
 ds\wedge((\mho\eth)^{-1}d(\mho\eth))
 +(s^2-s)((\mho\eth)^{-1}d(\mho\eth))^2.
\]
Integrating minus the trace of its square divided by
\(8\pi^2\) along the interval gives
\(\operatorname{tr}(((\mho\eth)^{-1}d(\mho\eth))^3)/(24\pi^2)\).
Thus the matched collar construction yields
\begin{equation}\label{iv:k32:eq:normal-pairing}
             \langle p_1(\bar\nu),[\bar X]\rangle=0.
\end{equation}
All forms are defined on \(SO(3)\) itself, including
the one-dimensional frame classes. The integral pairing
maps to zero under the injective map \(\mathbb Z\to\mathbb R\),
which proves its stated integral value.

The fixed Cox comparison in
\hyperref[iv:k27:part:fixed-frame]{the retained fixed-frame proof}
and \hyperref[iv:k30:part:normal-clutch]{the signed normal proof}
has the following complete character dictionary. Use the
ordered characters \((Z,V,q)\) dual to the lattice of
\cref{night:P3F.7}. Its adjacent cone columns
\((0,0,1),(0,1,1),(1,0,1)\) and
\((0,0,1),(0,1,1),(-1,1,1)\) give respectively
\[
 (\zeta,c_0,c_1)=(Z,q/(ZV),V),\qquad
 (\zeta',c_0',c_1')=(Z^{-1},q/V,ZV).
\]
Pairing each exponent with those columns verifies the
dual coordinate bases. On the dense torus their inverses are
\[
 (Z,V,q)=(\zeta,c_1,\zeta c_0c_1)
       =((\zeta')^{-1},\zeta'c_1',\zeta'c_0'c_1').
\]
Thus \(\zeta'=\zeta^{-1}\) and \(c_i'=\zeta c_i\)
on the overlap. The monomial maps extend in their indicated
smooth cone charts.

Fix the initial logarithmic parameter \(v_0\). On the chosen cusp
disc the complete unit \(w(q)\) and its logarithm \(\ell_w(q)\)
are those in \eqref{iv:k32:eq:cusp-origins}. On the parameter
logarithmic cover apply the following source and line map and inverse:
\begin{equation}\label{iv:k32:eq:normal-origin-gauge}
 \begin{aligned}
 (q,v,Z,V)&\longmapsto
       (q,v,Z,e^{2\pi i(v-v_0)\ell_w(q)}V),\\
 (q,v,Z,V)&\longmapsto
       (q,v,Z,e^{-2\pi i(v-v_0)\ell_w(q)}V).
 \end{aligned}
\end{equation}
Both preserve the actual source coordinates \(q,Z\). Their two
composites are identities, with every coefficient evaluated at the
same recovered \(q\). On the entire initial fibre \(v=v_0\) the
map and all its source derivatives are the identity. The full
parameter derivatives remain in the displayed formula.
It adds \((v-v_0)\ell_w\delta\) to each origin. Thus the common
term \(-v\ell_w\delta\) becomes the same fixed term
\(-v_0\ell_w\delta\) in both origins; their difference is unchanged.

With \(\log\lambda_0=2\pi i\nu v\), write the logarithms of the
resulting bounded interval coefficients as
\[
 \varkappa(q,\theta;v)=
 \left(2\pi i\varepsilon\theta g(q),
 -2\pi i\varepsilon\theta J(q)
 -\varepsilon\theta\log\lambda_0
 -\pi i\varepsilon\nu\theta(\theta-1)\right).
\]
The final argument records the initial parameter already present
in \(\lambda_0\); it will be suppressed below. Before
\eqref{iv:k32:eq:normal-origin-gauge}, the full increment of
\(\sigma_\varepsilon\) has coefficients
\[
 \left(e^{\varkappa_1},
       e^{\varkappa_2-2\pi i\theta\ell_w}\right),
 \qquad
 \left(e^{-\varkappa_1},
       e^{-\varkappa_2+2\pi i\theta\ell_w}\right)
\]
for its forward and reverse arrows. These are the complete
origin differences, including the unit \(w^{-\theta}\) and
its reciprocal. The gauge at \(v+\theta\), that full arrow,
and the inverse gauge at \(v\), in this order, have second coefficient
\[
 e^{2\pi i(v+\theta-v_0)\ell_w}
 e^{\varkappa_2-2\pi i\theta\ell_w}
 e^{-2\pi i(v-v_0)\ell_w}=e^{\varkappa_2}.
\]
Their first coefficient is \(e^{\varkappa_1}\). Reversing the
three arrows gives the reciprocal identity. Exponentiation of
\(\varkappa\) therefore gives the full tuple in these specified
gauged coordinates; its inverse reads the chosen logarithms.
Its fixed-\(q\) character map and inverse are
\[
 (Z,V,q)\longmapsto(e^{\varkappa_1}Z,e^{\varkappa_2}V,q),
 \qquad
 (Z',V',q)\longmapsto(e^{-\varkappa_1}Z',e^{-\varkappa_2}V',q).
\]
The coefficient functions in the reverse map are evaluated
at the same recovered \(q\). Substitution in the character
dictionary gives the full two Cox arrows
\[
 \begin{aligned}
 (\zeta,c_0,c_1)&\longmapsto
 (e^{\varkappa_1}\zeta,e^{-\varkappa_1-\varkappa_2}c_0,
                                      e^{\varkappa_2}c_1),\\
 (\zeta',c_0',c_1')&\longmapsto
 (e^{-\varkappa_1}\zeta',e^{-\varkappa_2}c_0',
                              e^{\varkappa_1+\varkappa_2}c_1').
 \end{aligned}
\]
Their inverses replace \(\varkappa\) by \(-\varkappa\).
The displayed overlap equations commute with these maps
in both directions, and the product of the three
coefficients is one in each chart.

The gauge itself and its reciprocal on those two complete charts are
\[
 \begin{aligned}
 (\zeta,c_0,c_1)&\longmapsto
 (\zeta,e^{-2\pi i(v-v_0)\ell_w}c_0,
             e^{2\pi i(v-v_0)\ell_w}c_1),\\
 (\zeta,c_0,c_1)&\longmapsto
 (\zeta,e^{2\pi i(v-v_0)\ell_w}c_0,
             e^{-2\pi i(v-v_0)\ell_w}c_1),\\
 (\zeta',c_0',c_1')&\longmapsto
 (\zeta',e^{-2\pi i(v-v_0)\ell_w}c_0',
              e^{2\pi i(v-v_0)\ell_w}c_1'),\\
 (\zeta',c_0',c_1')&\longmapsto
 (\zeta',e^{2\pi i(v-v_0)\ell_w}c_0',
              e^{-2\pi i(v-v_0)\ell_w}c_1').
 \end{aligned}
\]
Each arrow preserves \(q=\zeta c_0c_1=\zeta'c_0'c_1'\).
The nonzero full coefficients extend over both smooth charts,
including zero normal coordinates. The overlap
\(\zeta'=\zeta^{-1},c_i'=\zeta c_i\) commutes with the
four arrows, so they give the same global germ.
Their differentials retain every base and parameter term: for
each displayed normal coordinate \(c\) and either sign,
\[
 d\!\left(e^{\pm2\pi i(v-v_0)\ell_w}c\right)
 =e^{\pm2\pi i(v-v_0)\ell_w}
 \left(dc\pm2\pi i c\bigl(\ell_w\,dv+(v-v_0)d\ell_w\bigr)\right).
\]
The inverse formula uses the opposite sign at the recovered point.
Substitution cancels the entire differential term. Taking real
positive and unitary factors retains the conjugate differentials
as well. In the supplied quaternion frame the unitary part of
this gauge is right multiplication by
\(\exp(-i\Im(2\pi i(v-v_0)\ell_w))\), with the reciprocal
as inverse. Its Hopf map is the identity, since this complex
unit commutes with \(i\). The full positive Cox factors occur
on both compared frames with the reciprocal maps just displayed.

In logarithmic source coordinates the bounded arrow sends
\(p\) to \(p+\varkappa_1/(2\pi i)\). In the unitary frame
\(\upsilon=\wp(p)y\), its line coefficient is exactly
\[
 e^{\varkappa_2}
 \frac{\wp(p+\varkappa_1/(2\pi i))}{\wp(p)}.
\]
Its inverse at the target \(p\) subtracts \(\varkappa_1/(2\pi i)\)
and has coefficient
\[
 e^{-\varkappa_2}
 \frac{\wp(p-\varkappa_1/(2\pi i))}{\wp(p)}.
\]
The ungauged arrows have the additional factors
\(e^{-2\pi i\theta\ell_w}\) and \(e^{2\pi i\theta\ell_w}\),
respectively. The gauge fixes \(p\), so its own frame ratio is
one. These are commuting source and line squares with their
actual recovered-point inverses. On the prescribed norm charts
carry every arrow by the full map \(\aleph\) at its source and
target parameters: the forward comparison is
\((\aleph|_{v+\theta})\circ(\text{displayed character arrow})
\circ(\aleph|_v)^{-1}\), and its inverse is the reverse
composition with the reciprocal character arrow. The complete
source translations, frame ratios and radial factors of \(\aleph\)
are thereby retained on both sides.

The parameter seam also retains the full unit. The original positive
deck multiplies the line by \(q^\varepsilon w^{-1}\) and sends
\(v\) to \(v+1\). The carried deck multiplies by \(q^\varepsilon\).
Their complete square is the coefficient equality
\[
 e^{2\pi i(v+1-v_0)\ell_w}q^\varepsilon w^{-1}
       =q^\varepsilon e^{2\pi i(v-v_0)\ell_w}.
\]
All coefficients are nonzero, so the reciprocal equality gives
the inverse seam. For any two real angular increments,
\[
 \varkappa(q,\theta_1+\theta_2;v)
 =\varkappa(q,\theta_2;v+\theta_1)
       +\varkappa(q,\theta_1;v).
\]
Indeed the logarithm of \(\lambda_0\) changes by
\(2\pi i\nu\theta_1\), and the resulting cross term is
\(-2\pi i\varepsilon\nu\theta_1\theta_2\), exactly the
cross term of the displayed quadratic. Subtracting
\(2\pi i\theta\ell_w\) in the second component gives the
same identity for the full ungauged increments. Hence the
forward and inverse arrows satisfy the complete composition
law on open endpoint collars, with every parameter and source
derivative. The gauge commutes with the source period and root
arrows, since it fixes \(q,Z\) and its logarithm is the complete
single-valued unit logarithm on the selected cusp disc. These
squares carry the initial Cox frame identically and transport
the entire family, including its seam, through the same normal
comparison used below.
The quaternion frame sends \((c_0,c_1)\) to
\((1+j\zeta)(c_0+j\overline{c_1})\). Its inverse
multiplies on the left by \((1+j\zeta)^{-1}\) and
reads the two complex coefficients. On the other chart
the factor is \(\zeta^{-1}+j\), with \(c_i'=\zeta c_i\);
the identity \(zj=j\bar z\) makes the outputs equal.
Before any passage to unitary coefficients, the complete
real normal arrow is therefore
\[
 (1+j\zeta)(c_0+j\overline{c_1})\longmapsto
 (1+je^{\varkappa_1}\zeta)
 (e^{-\varkappa_1-\varkappa_2}c_0
                         +j\overline{e^{\varkappa_2}c_1}).
\]
Its inverse reads the target base coordinate and the two
target complex coefficients in that frame, then multiplies
them by \(e^{-\varkappa_1}\),
\(e^{\varkappa_1+\varkappa_2}\) and
\(e^{-\varkappa_2}\), respectively, before applying the
original frame map. These operations recover every coefficient.

Because \(q\) is fixed, composing the Cox maps adds
their two logarithm vectors. In particular the map for
\(\varkappa\) is the composite of the maps for
\(\Re\varkappa\) and \(i\Im\varkappa\), and the
reverse composite uses their negatives. The first is
exactly the common positive normal map in both frame
comparisons and cancels with its displayed inverse.
For the second, the quaternion arrow is left multiplication
by \(\exp(-i\Im\varkappa_1/2)\) and right multiplication
by \(\exp(-i\Im\varkappa_1/2-i\Im\varkappa_2)\).
Their squares are \(e^{-i\Im\varkappa_1}\) and
\(e^{-i\Im\varkappa_1-2i\Im\varkappa_2}\), and their
product is \(e^{-i\Im\varkappa_1-i\Im\varkappa_2}\).
Substitution in the full frame formula verifies this arrow.
Its inverse multiplies by the two reciprocal factors on
the left and right. All lifts of the arguments are the
chosen ones along the marked interval.

On the orbit, the complete nodal map is
\((x,y,b)\mapsto(x,y,\chi_0(x,y,b))\), with
\((\chi_0)_b>0\). Its inverse reads \(x,y\)
and solves the proper increasing last coordinate. The
second chart has the same map with its specified \(b'\).
The signed rotation is composed after this map; its inverse
first applies the opposite rotation and then that solution.
After the source tangent shear, the normal derivative and
its inverse are
\[
 \begin{pmatrix}1&0&0\\0&1&0\\
 (\chi_0)_{\Re y}&(\chi_0)_{\Im y}&(\chi_0)_b\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0&0\\0&1&0\\
 -\frac{(\chi_0)_{\Re y}}{(\chi_0)_b}&
 -\frac{(\chi_0)_{\Im y}}{(\chi_0)_b}&
 \frac1{(\chi_0)_b}\end{pmatrix}.
\]
The straight segment to the identity stays in this positive
triangular group; the displayed inverse applies at every
point of that segment. The full positive normal factors
occur on both sides and cancel with their recovered-point
reciprocals. The base monomial is quadratic in the normal
variables, so differentiating its higher unit terms at the
zero section gives zero normal linear part. The remaining
unitary comparison is a constant rotation loop. For its
matrix \(R(\theta)\), the extension and inverse on the
fixed disc are \((\theta,v)\mapsto(\theta,R(\theta)v)\)
and \((\theta,v)\mapsto(\theta,R(\theta)^{-1}v)\).
These preserve the norm and carry the full boundary loop.
They extend the comparison used in
\eqref{iv:k32:eq:normal-pairing} across the fixed tube.

Put \(H=\nu a^2/d\). The section specified by
\eqref{iv:k32:eq:page-line-square} meets the identity
component at every reducible fibre, as proved above.
Its full height is \(2\chi\) plus twice its integral
intersection with the zero section. Thus \(H\in2\mathbb Z\).

Use the actual closed trace base \(\bar X\) of
\eqref{iv:k32:eq:normal-pairing}, with its graph page and the
marked product compression cap. These are the page and cap
carried through the full binding and signed parameter maps in
\eqref{iv:k32:eq:page-index}; the normal bundle is the
\(\bar\nu\) whose frames were just compared. On this base let
\(\operatorname{pr}:S(\bar\nu)\to\bar X\) be the normal
sphere projection. The positive meridian line \(U\) constructed
on this sphere bundle has fibre integral one. Define the
integral determinant class \(b\) by
\begin{equation}\label{iv:k32:eq:normal-determinant}
 b\in H^2(\bar X;\mathbb Z),\qquad
 \operatorname{pr}^*b
       =2c_1(U)-e(T_{\mathrm{vert}}).
\end{equation}
Both terms on the right have meridian integral two. The exact
sphere-bundle Gysin sequence therefore places their difference
in the image of \(\operatorname{pr}^*\). Its preceding group
is \(H^{-1}(\bar X;\mathbb Z)=0\), so this pullback is
injective and \(b\) is unique.

The framed graph page supplies a section of its normal sphere
bundle with trivial pulled-back vertical tangent plane. The
complete reciprocal line map in \eqref{iv:k32:eq:page-line-square}
identifies the pullback of \(U\) with the dual of the actual
page line \(N_{\rm page}\). Pulling
\eqref{iv:k32:eq:normal-determinant} back along that section gives
\(b|_{\rm page}=-2c_1(N_{\rm page})\). The same extending
normal frame gives a product normal sphere bundle over the
compression cap. Its marked product is \(D^2\times S^1\times S^1\).
Restriction of its second cohomology to the boundary \(T^3\)
is injective: the generator of the last two circles restricts
to that same primitive torus class. The base-class difference
between the extended line and the product Hopf line restricts
to zero by the complete binding trivialization. It is therefore
zero on this cap. Thus \(e(T_{\mathrm{vert}})=2c_1(U)\) there and
\(b|_{\rm cap}=0\). These are restrictions of the single class
just constructed on this actual \(\bar X\).

The binding trivialization already constructed for
\(N_{\rm page}\) gives its relative Chern class. Excision for
the page and its common product collar, followed by the
forgetful map, gives the precise extension homomorphism
\[
 H^2({\rm page},\partial{\rm page};\mathbb Z)
 \xrightarrow[\text{restriction inverse}]{\ \cong\ }
 H^2(\bar X,{\rm cap};\mathbb Z)
 \longrightarrow H^2(\bar X;\mathbb Z).
\]
The first arrow extends a relative cochain across the product
collar and by zero on the cap; restriction is its inverse on
relative cohomology. The image of the relative page-line class
restricts to \(c_1(N_{\rm page})\) on the page and to zero on
the cap. Thus \(b\) plus twice that image belongs to the
Mayer--Vietoris connecting image of \(H^1(T^3;\mathbb Z)\).
The relative cup-product formula of \cref{night:P3K.5},
applied to this attaching collar, makes the square of this
connecting class and its product with the extended page class
zero: the relevant restrictions to \(T^3\) are zero.
Consequently its complete relative page-line square gives
\[
 \langle b^2,[\bar X]\rangle
       =4c_1(N_{\rm page})_{\rm rel}^{\,2}=-4H.
\]
The compression and elliptic caps have zero signature under the
same marked trace maps. The actual page invariants in
\eqref{iv:k32:eq:page-euler-height} therefore also give
\(\langle p_1(T\bar X),[\bar X]\rangle=-24\chi\).

The radial normal vector and a horizontal splitting give
\[
 T_{\rm vert}\oplus\mathbb R
       \cong\operatorname{pr}^*\bar\nu,\qquad
 TS(\bar\nu)\oplus\mathbb R
       \cong\operatorname{pr}^*(T\bar X\oplus\bar\nu).
\]
Their inverse maps separate the vertical, radial and horizontal
vectors. Thus \(e(T_{\rm vert})^2=\operatorname{pr}^*p_1(\bar\nu)\)
and the corresponding tangent Pontryagin identity hold on this
sphere bundle. For division by four use the coefficient maps
\[
 H^j(\bar X;\mathbb Z)\longrightarrow H^j(\bar X;\mathbb Q),
 \qquad
 H^j(S(\bar\nu);\mathbb Z)\longrightarrow H^j(S(\bar\nu);\mathbb Q),
 \qquad c\longmapsto c\otimes1\quad\text{in each case}.
\]
They send each integer cochain value \(n\) to \(n/1\), and
commute with pullback, cup product and fibre integration over
the same oriented fibre chains. Expanding
\eqref{iv:k32:eq:normal-determinant} and the squared Euler
identity in rational cohomology, with
\(\operatorname{pr}_*c_1(U)=1\), gives
\[
 \begin{aligned}
 \operatorname{pr}_*(c_1(U)^2\otimes1)&=b\otimes1,\\
 \operatorname{pr}_*(c_1(U)^3\otimes1)
   &=\frac{(p_1(\bar\nu)+3b^2)\otimes1}{4},\\
 \operatorname{pr}_*((p_1(TS(\bar\nu))c_1(U))\otimes1)
   &=(p_1(T\bar X)+p_1(\bar\nu))\otimes1.
 \end{aligned}
\]
Evaluation sends an integral value \(n\) to \(n/1\).
This integer-to-rational map is injective and has inverse
\(n/1\mapsto n\) on its image. The evaluations therefore
determine the integral characteristic pairings. The signed
trace maps in \eqref{iv:k32:eq:page-index}, with the complete
normal comparison above, carry them to the same meridian-one
return. Using \eqref{iv:k32:eq:normal-pairing} yields
\[
 k_U=\frac{\langle p_1(\bar\nu)+3b^2,[\bar X]\rangle}{4}
       =-3H,\qquad
 \ell_U=\langle p_1(T\bar X)+p_1(\bar\nu),[\bar X]\rangle
       =-24\chi.
\]
The fibrewise dual map of \cref{night:P3K.68} is
\(D_M(v)=\langle v,-\rangle/\langle v,v\rangle\).
In a nonzero vector frame its two arrows are
\(ze\mapsto z^{-1}e^*\) and
\(we^*\mapsto w^{-1}e\); they invert every scalar
gauge at the same base point. The paired spinor maps are
\[
 Q(a,b)=(\overline b,-\overline a),\qquad
 Q^{-1}(a,b)=(-\overline b,\overline a).
\]
With the base reflection \(\rho\) of that proof, the
cap map and inverse are \((u,y')\mapsto(Qu,\rho(y'))\)
and \((u_U,y_U)\mapsto(-Qu_U,\rho(y_U))\).
Their determinants are \(-1\), and they glue through
the conjugated full clutch on both cap faces. The signed
cap identities \eqref{iv:k68:eq:PL.1} and
\eqref{iv:k68:eq:PL.2} therefore give
\[
 (k_M,\ell_M)=(-k_U,-\ell_U)=(3H,24\chi),\qquad
 A_M=-A_U=\frac{4k_M-\ell_M}{24}=H/2-\chi.
\]
The native dictionary and its inverse are
\begin{equation}\label{iv:k32:eq:normal-native}
 (\kappa,\omega)=(\ell_M/4,k_M-\ell_M/4),\qquad
 (k_M,\ell_M)=(\kappa+\omega,4\kappa).
\end{equation}
Substitution gives \((\kappa,\omega)=(6\chi,3H-6\chi)\),
and \(-(\kappa+\omega)=k_U\). This proves
\eqref{iv:k32:eq:reference-pairs} in the physical and
meridian-one conventions through the displayed maps.

For the primitive sector, take the regular infinity
disc of order one and the ordinary zero disc with
\((m_0,n_0)=(1,0)\). The order-one conclusion of
\cref{night:P3F.45} and the full base and generator maps
give \(m_\infty=1\), \(n_\infty'=\varepsilon\)
and \(\nu=1\), retaining all original site data.
The degree-one page maps and their inverses identify the
compact page with the rational source in
\hyperref[iv:k22:part:page-index]{the primitive page construction},
at the scope of \cref{iv:correction:P3K.22}.
Its section line is \(\mathcal O([dG]-[O])\), with
the full base-line and boundary-gauge comparison of
\eqref{iv:k32:eq:page-line-square}. That source has
\(\chi=1\), \(a=d\), and \(h(G)=1/d\), so
\(H=d\). Its full cusp and Cox comparison is the
one retained by \cref{iv:correction:P3K.27} through
the maps above. Consequently
\[
 (\kappa,\omega)=(6,3d-6),\qquad A_M=d/2-1.
\]
This proves \eqref{iv:k32:eq:primitive-pairs}.
Both determinant signs use the positive turn in
\eqref{iv:k32:eq:normal-angle} and the same signed
Hopf orientation. The source maps retain every original
ordinary \(II\), \(III\), \(IV\) and multiplicative
fibre, with their full line maps and inverse translations.

\end{proof}

\begin{theorem}[Shorter logarithmic endpoints and fan returns]\hypertarget{tag-02UE}{}\label{night:P3K.33}
\hypertarget{tag-01UA}{}\label{iv:correction:P3K.33}
\StatementRecord{night:P3K.33}{false}{02UE}{\SeriesRef{night:P3K.11}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.27}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P5.5}, \SeriesRef{night:P5.6}}
\StatementRecord{iv:correction:P3K.33}{proved}{01UA}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.33}}
Let \(K,L\in\mathbb Z_{>0}\) and \(n_0,n_1\in\mathbb Z\) satisfy
\[
 \gcd(3K,4L)=1,\qquad 4Ln_0+3Kn_1=\varepsilon\in\{1,-1\}.
\]
Use the signed sphere family and its fixed finite characters in
\cref{night:P3K.11}. For its period coordinate \(c\) and
nonzero scalar constant \(\kappa\), put
\[
 w_h=e^{-\pi i c/(KL)},\qquad u=\kappa w_h^{2KL},
 \qquad w_h=r^6.
\]
The integral cochain and chart maps below define the holomorphic
endpoint \(D_c:X_c\to X_{c-2KL}\), with reciprocal
\(D_c^{-1}:X_{c-2KL}\to X_c\). These maps carry every finite
character and the complete source and line coefficients.
For both signs of \(\varepsilon\), the closed reference fixed star
has dual meridian-line pair \((-KL,-4KL)\), native free pair
\((KL,0)\), physical pair \((KL,4KL)\), and physical
reference integer and class zero. The whole-zero \(I_1\)
ordered-fan formula of \cref{night:P3K.73} uses
\[
 J=2KL,\qquad \widehat H=KL/3,\qquad
 \widehat\chi=KL/6.
\]
For \(K=L=1\), the vertical ordered fan \(T_2\) has return
class \(26\in\mathbb Z/28\), and the ordered-fan image is
all of \(\mathbb Z/28\).
\end{theorem}
\begin{proof}
\par\medskip\noindent\textbf{The integral one-step cochain.}\enspace
\phantomsection\label{iv:k33:part:integral-cochain}
Put \(b=2KL\), \(d=6b=12KL\),
\(P=4Ln_0\) and \(Q=3Kn_1\), so \(P+Q=\varepsilon\).
In the homology marking of \cref{night:P3K.11} and
\SeriesRef{night:P5.6}, the finite monodromies and the cusp monodromy are
\begin{equation}
\begin{split}
 A_1&=\begin{pmatrix}
 1&0&0&0\\6&0&1&0\\-6&-1&-1&0\\-2&1&0&1
 \end{pmatrix},\qquad
 A_2=\begin{pmatrix}
 1&0&0&0\\0&0&-1&0\\-6&1&0&0\\3&0&1&1
 \end{pmatrix},\\
 A_0&=(A_1A_2)^{-1}
 =\begin{pmatrix}
 1&0&0&0\\0&1&0&0\\0&1&1&0\\-1&0&0&1
 \end{pmatrix}.
\end{split}
\label{iv:k33:eq:P3K.33.2}
\end{equation}
The marked gamma column is \(e_1\), and \(\delta=e_4\).
The invariant-stalk inclusion and its inverse on its image are
\[
 \iota:\mathbb Z^2\longrightarrow\mathbb Z^4,
 \quad\iota(z_1,z_2)=(0,0,z_1,z_2)^t,
 \qquad\iota^{-1}(0,0,z_1,z_2)^t=(z_1,z_2).
\]
Thus \(\iota\) is the map with columns \(e_3,\delta\) in the
supplying integral complex. Set
\(N_1=I+A_1+A_1^2\) and
\(N_2=I+A_2+A_2^2+A_2^3\).
The full finite norms for orders \(3K,4L\) are \(KN_1,LN_2\):
\(A_1^3=A_2^4=I\), and the cyclic sums repeat each smaller sum
\(K,L\) times, respectively.

The degree-zero and degree-one maps have domains
\((\mathbb Z^4)^3\oplus\mathbb Z^2\) and \((\mathbb Z^4)^7\),
and targets \((\mathbb Z^4)^7\) and \((\mathbb Z^4)^5\):
\begin{equation}
\begin{aligned}
 d^0(a,b_0,b_1,z)={}&((A_1-I)a,(A_2-I)a,
 (A_1-I)b_0,(A_2-I)b_1,\\
 &\qquad a-b_0,a-b_1,a-\iota z),\\
 d^1(p,q,r,s,u_0,u_1,w)={}&(KN_1r,LN_2s,
 p-r-(A_1-I)u_0,\\
 &\qquad q-s-(A_2-I)u_1,
 -A_0p-A_0A_1q-(A_0-I)w).
\end{aligned}
\label{iv:k33:eq:P3K.33.3}
\end{equation}
The first two target blocks are the finite cyclic degree-two terms;
the other three are the two root-annulus matches and the cusp match.
These are the restriction maps in \SeriesRef{night:P5.6}, pulled back
to the higher root base as in \cref{night:P3K.11}.

Define
\begin{equation}
\begin{split}
 p&=\frac{P\delta-\varepsilon(A_1-I)e_1}{6}
       =(0,-\varepsilon,\varepsilon,(P+2\varepsilon)/6)^t,\\
 q&=\frac{Q\delta-\varepsilon(A_2-I)e_1}{6}
       =(0,0,\varepsilon,(Q-3\varepsilon)/6)^t,\\
 x&=(p,q,p,q,0,0,0).
\end{split}
\label{iv:k33:eq:P3K.33.4}
\end{equation}
Both vectors are integral for either sign of \(\varepsilon\).
Indeed \(P\) is even, \(Q\) is a multiple of three,
\(P\equiv\varepsilon\pmod3\), and \(Q\) is odd.
Thus \(P+2\varepsilon\) and \(Q-3\varepsilon\) are divisible by six.
Multiplication of the displayed matrices gives
\[
 N_1p=P\delta/2,\qquad N_2q=2Q\delta/3,
 \qquad (A_1A_2-I)e_1=\delta.
\]
Consequently
\[
 p+A_1q=
 \frac{(P+Q)\delta-\varepsilon(A_1A_2-I)e_1}{6}=0,
\]
and every block of the characteristic equation is
\begin{equation}
 d^1x=(bn_0\delta,bn_1\delta,0,0,0).
\label{iv:k33:eq:P3K.33.5}
\end{equation}
This is the characteristic change for \(c\mapsto c-b\).
The marking change is \(S_b=I+bE_{41}\), with inverse
\(S_b^{-1}=I-bE_{41}\). It fixes every block of \(x\), because
those blocks have first coordinate zero.

For the sixfold parameter cover, the logarithmic cochain and its
comparison primitive are
\begin{equation}
\begin{gathered}
 x_{\rm cov}=(P\delta,Q\delta,P\delta,Q\delta,0,0,
                  \varepsilon e_1),\\
 y=(\varepsilon e_1,\varepsilon e_1,\varepsilon e_1,0),
 \qquad x_{\rm cov}-6x=d^0y.
\label{iv:k33:eq:P3K.33.6}
\end{gathered}
\end{equation}
The first four blocks of the last equality are
\(\varepsilon(A_1-I)e_1,\varepsilon(A_2-I)e_1\), repeated once;
the next two are zero and the final block is \(\varepsilon e_1\).
This verifies the comparison on every finite and annular arrow.
Its cusp-disc component is zero.

\par\medskip\noindent\textbf{The holomorphic endpoint on all charts.}\enspace
\phantomsection\label{iv:k33:part:endpoint}
We use the full period map \(\Pi_c\) with the identification
\(\Pi_c=\Pi_{c-b}S_b\). On universal vector covers its complex-linear
map is the identity; the inverse marking is \(S_b^{-1}\).
On a cut ordinary base chart define
\[
 H(t)=-\frac{P\log t+Q\log(t-1)}{2\pi i}.
\]
The logarithms are fixed with their constants. The sixfold endpoint
has ordinary translation \(H\delta\). Write the cusp coordinate as
\(\varpi=1/t\), its inverse as \(t=\varpi^{-1}\), and put
\[
 s=\frac{\log\varpi}{2\pi i},\qquad
 U(\varpi)=H(1/\varpi)-\varepsilon s,
 \qquad c=-dv,\qquad r=e^{2\pi iv}.
\]
Cancellation of the logarithmic terms shows that \(U\) is holomorphic
at \(\varpi=0\); its constant is fixed by the same chosen logarithms.
The full cusp period is
\[
 \gamma_c=\binom{\Gamma(\varpi)}{C(\varpi)-s-dv}.
\]
Its sixfold endpoint translation is \(H\delta+\varepsilon\gamma_c\).
These are the ordinary and bounded cusp primitives of
\cref{night:P3K.11}.

On the ordinary, root and cusp charts, let \(y_i\) be the respective
components of \(y\) in \cref{iv:k33:eq:P3K.33.6}. The one-step
translation is
\begin{equation}
 \tau_i(c)=\frac{\tau_{{\rm cov},i}(c)+\Pi_c y_i}{6}.
\label{iv:k33:eq:P3K.33.7}
\end{equation}
In the covariance convention
\(\Upsilon_i(z)\Pi_c(z)=\Pi_c(g_i z)A_i\), adding \(\Pi_c y_i\)
to a Lie lift changes its lattice defect by the negative of the
corresponding block of \(d^0y\). Thus
\cref{iv:k33:eq:P3K.33.6} gives the integral defect \(x\) for
\cref{iv:k33:eq:P3K.33.7}. We verify its root and annular maps explicitly.

Set \(m_1=3K,m_2=4L\), and use
\(\nu_1=n_0,\nu_2=n_1\).
In the finite root chart the coordinate satisfies
\(t_1=z_1^{m_1}=t\) or \(t_2=z_2^{m_2}=t-1\).
The marked generator is
\(g_i z_i=e^{-2\pi i/m_i}z_i\); its inverse multiplies by
\(e^{2\pi i/m_i}\).
The invariant affine columns, including both characters, are
\[
 v_1=h_1\delta+n_0(1,2,-4,0)^t,
 \qquad v_2=h_2\delta+n_1(1,3,-3,0)^t,
 \quad h_i\in\mathbb Z.
\]
The integers \(h_i\) are the fixed delta coordinates of the given
root data. In the holomorphic root Lie frame, with vector coordinate
\(\psi\in\mathbb C^2\), the complete affine action is
\begin{equation}
 \Omega_{i,c}(z,\psi)=
 \left(g_i z,\Upsilon_i(z)\psi+
                    \Pi_c(g_i z)\frac{v_i}{m_i}\right).
\label{iv:k33:eq:finite-action}
\end{equation}
Its reciprocal, with \(z=g_i^{-1}z'\), is
\[
 (z',\psi')\longmapsto
 \left(z,\Upsilon_i(z)^{-1}
       \left(\psi'-\Pi_c(z')v_i/m_i\right)\right).
\]
These are the finite action and logarithmic connector of
\SeriesRef{fam:src:A.3.1}, pulled back to orders \(m_i\).
The entire holomorphic linear matrix \(\Upsilon_i\) and the complete
period column \(\Pi_c v_i\) occur in these arrows.

For \(j\geq1\), put
\(\Upsilon_i^{(j)}(z)=\Upsilon_i(g_i^{j-1}z)\cdots\Upsilon_i(z)\).
Its inverse reverses these factors and inverts each one. Since
\(A_iv_i=v_i\), every power of the finite arrow is
\[
 \Omega_{i,c}^{j}(z,\psi)=
 \left(g_i^jz,\Upsilon_i^{(j)}(z)\psi+
                \Pi_c(g_i^jz)\frac{jv_i}{m_i}\right).
\]
The inverse first recovers \(z=g_i^{-j}z'\), subtracts
\(\Pi_c(z')jv_i/m_i\), then applies
\(\Upsilon_i^{(j)}(z)^{-1}\).
For \(j=m_i\), the linear action returns to the identity and the
translation is the integral period \(\Pi_cv_i\), so the arrow is
identity on the root torus quotient.

On a punctured root chart the connector is translation by
\[
 \omega_{i,c}(z)=\frac{\log z_i}{2\pi i}\Pi_c(z)v_i.
\]
It maps the root affine quotient to the ordinary Jacobian chart.
Indeed \(\log z_i(g_i z)=\log z_i(z)-2\pi i/m_i\), so
\[
 \Upsilon_i(z)\omega_{i,c}(z)-\omega_{i,c}(g_i z)
       =\Pi_c(g_i z)v_i/m_i.
\]
On a chosen root sheet, the connector and inverse are
\[
 \Psi_{i,c}(z,\psi)=(t_i=z_i^{m_i},\psi+\omega_{i,c}(z)),
 \qquad
 \Psi_{i,c}^{-1}(t_i,\psi';z_i)
       =(z_i,\psi'-\omega_{i,c}(z_i)).
\]
Both vector expressions use the same pulled-back Lie frame.
Changing the chosen root sheet applies exactly
\cref{iv:k33:eq:finite-action}; hence the inverse is well defined
on its finite quotient. In a source/line logarithmic chart,
translation by a vector \((a_1,a_2)\) is
\((\psi_1,V)\mapsto(\psi_1+a_1,e^{2\pi ia_2}V)\),
with inverse \((\psi'_1,V')\mapsto
(\psi'_1-a_1,e^{-2\pi ia_2}V')\).
Here \(V=e^{2\pi i\psi_2}\); the opposite exponential character
in the supplying parameter-descent chart is \(V^{-1}\), and its
reciprocal is \(V\).

The full root primitives are therefore
\begin{equation}
\begin{aligned}
 \tau_1&=\frac{-Q\log(t-1)\delta/(2\pi i)+\varepsilon\Pi_c e_1}{6},\\
 \tau_2&=\frac{-P\log t\,\delta/(2\pi i)+\varepsilon\Pi_c e_1}{6}.
\end{aligned}
\label{iv:k33:eq:root-primitives}
\end{equation}
In the first expression \(t-1\) is a nonzero holomorphic unit near
\(t=0\); in the second, \(t\) is a nonzero holomorphic unit near
\(t=1\). The full chosen logarithms and the root-model period
\(\Pi_c e_1\) are holomorphic through the respective centres.
Thus both components of each \(\tau_i\), and their exponentials,
extend there.

Let \(p_1=p,p_2=q\). The full finite square is the equality
modulo the displayed integral period
\begin{equation}
 \tau_i(g_i z)-\Upsilon_i(z)\tau_i(z)
 =\Pi_c(g_i z)
       \left(-\frac{b\nu_i}{m_i}\delta+p_i\right).
\label{iv:k33:eq:finite-square}
\end{equation}
The logarithmic unit in \cref{iv:k33:eq:root-primitives} is invariant
under the root generator. Its period term has difference
\(-\varepsilon\Pi_c(g_i z)(A_i-I)e_1/6\).
Since \(b\nu_1/m_1=P/6\) and \(b\nu_2/m_2=Q/6\), this is exactly
the right side of \cref{iv:k33:eq:finite-square}.
For the \(j\)-th power the bracket becomes
\[
 -\frac{jb\nu_i}{m_i}\delta+
                \sum_{h=0}^{j-1}A_i^hp_i.
\]
At \(j=m_i\), it is zero by
\(KN_1p=bn_0\delta\), \(LN_2q=bn_1\delta\).
All finite arrows therefore commute with the endpoint on the quotient.
Their inverse square is obtained by applying the printed reciprocals
at the recovered base and parameter.

Under \(c'=c-b\), the connector difference is
\[
 \omega_{i,c}-\omega_{i,c'}
    =\frac{b\nu_i\log z_i}{2\pi i}\delta.
\]
The ordinary primitive is \((H\delta+\varepsilon\Pi_ce_1)/6\).
Adding the displayed connector difference cancels its
\(-P\log t/6\) or \(-Q\log(t-1)/6\) term and gives
\cref{iv:k33:eq:root-primitives}. Thus the exact annular square is
\[
 \Psi_{i,c'}\,D_{i,c}=D_{{\rm ord},c}\,\Psi_{i,c},
 \qquad
 D_{i,c}^{-1}\Psi_{i,c'}^{-1}
       =\Psi_{i,c}^{-1}D_{{\rm ord},c}^{-1}.
\]
The remaining annular differences are the zero blocks of \(x\).
On every chart the map is
\((c,\psi)\mapsto(c-b,\psi+\tau_i(c))\).
Its inverse first recovers \(c=c'+b\) and then subtracts
\(\tau_i(c'+b)\). These formulas define the global holomorphic
arrow \(D_c:X_c\to X_{c-b}\) and its inverse.

For completeness, in a local Cartier frame whose coefficient
relative to the logarithmic line frame is the full unit
\(\beth(z,\psi_1,c)\), the line multiplier is
\[
 \frac{\beth(z,\psi_1+(\tau_i)_1,c-b)}
      {\beth(z,\psi_1,c)}\,e^{2\pi i(\tau_i)_2}.
\]
At \((c',\psi'_1)\), its inverse is
\[
 \frac{\beth(z,\psi'_1-(\tau_i)_1,c'+b)}
      {\beth(z,\psi'_1,c')}\,e^{-2\pi i(\tau_i)_2},
 \qquad \tau_i=\tau_i(c'+b).
\]
Both compositions cancel the full unit at the recovered source
point. These frame changes preserve the finite and annular squares.

At the cusp, \(y_i=0\), and the bounded vector is
\begin{equation}
 \tau_{\rm cusp}(v)=
 \frac{H\delta+\varepsilon\gamma_c}{6}
 =\binom{\varepsilon\Gamma(\varpi)/6}
 {\bigl(\varepsilon C(\varpi)+U(\varpi)-\varepsilon dv\bigr)/6}.
\label{iv:k33:eq:P3K.33.8}
\end{equation}
The endpoint and its reciprocal in the torus characters are
\begin{equation}
\begin{aligned}
 (v,Z,V)&\longmapsto
 \left(v+\tfrac16,e^{2\pi i\varepsilon\Gamma/6}Z,
 e^{2\pi i(\varepsilon C+U-\varepsilon dv)/6}V\right),\\
 (v',Z',V')&\longmapsto
 \left(v'-\tfrac16,e^{-2\pi i\varepsilon\Gamma/6}Z',
 e^{-2\pi i(\varepsilon C+U-\varepsilon d(v'-1/6))/6}V'\right).
\end{aligned}
\label{iv:k33:eq:P3K.33.9}
\end{equation}
The base \(\varpi\) is fixed in both directions.
Every character \(\varpi^{j_0}Z^{j_1}V^{j_2}\) is multiplied by
\(\exp(2\pi i(j_1(\tau_{\rm cusp})_1+
 j_2(\tau_{\rm cusp})_2))\); its inverse uses the negative exponent
at \(v=v'-1/6\). These nonzero holomorphic multipliers extend the
arrow and its inverse on every Cox chart, including its coordinate
zero loci. They preserve all cone, ray and curve labels and agree
on a common fan refinement by the same integral character formula.
The full source and line coefficients are retained on all three
curves and both triple points.

The parameter shear gives
\(\gamma_{c-b}=\gamma_c-b\delta\), hence the one-step primitives
change by \(-\varepsilon b\delta/6\) at each successive step.
Their chronological sum is
\begin{equation}
 \sum_{j=0}^{5}\tau_i(c-jb)
 =6\tau_i(c)-\frac{5\varepsilon b}{2}\delta
 =\tau_{{\rm cov},i}(c)+\Pi_cy_i-5\varepsilon KL\delta.
\label{iv:k33:eq:P3K.33.10}
\end{equation}
The last two terms are integral periods on every chart. Thus
\(D_{c-5b}\cdots D_c\) is the specified sixfold-cover endpoint in
the torus quotient; its reciprocal is
\(D_c^{-1}\cdots D_{c-5b}^{-1}\), with each intermediate parameter
recovered in reverse order.

Finally the endpoint ambiguity is controlled on this same higher
root base. Since the lattice is free,
\(\ker(KN_1)=\ker N_1\) and \(\ker(LN_2)=\ker N_2\).
The principal and annular maps are unchanged. The complete
integral \(H^1\) calculation of \SeriesRef{night:P5.5}, whose
principal-cocycle matrix has determinant \(-1\), therefore gives
\(H^1(\widehat B,\mathcal H)=0\).
The added stabilizers act trivially on the Lie bundle, so its
coarse pushforward and global Lie sections are also those in
\SeriesRef{night:P5.5} and \SeriesRef{night:P5.6}.
The exponential sequence consequently identifies the full extending
translation group with \(\mathbb C\delta/\mathbb Z\delta\).
Its parameter and multiplicative coordinates are
\(\mu\bmod\mathbb Z\mapsto\gimel=e^{2\pi i\mu}\), with inverse
\(\gimel\mapsto\log\gimel/(2\pi i)\bmod\mathbb Z\).
For a chosen representative \(\mu\), the homotopy and its reciprocal are
\[
 \psi\longmapsto\psi+\varrho\mu\delta,
 \qquad\psi'\longmapsto\psi'-\varrho\mu\delta,
 \quad 0\leq\varrho\leq1.
\]
It commutes with every finite affine arrow because \(\delta\) is
fixed, and is multiplication by \(e^{2\pi i\varrho\mu}\), respectively its
reciprocal, on the full line character in every cusp chart.
These extending maps give the endpoint homotopy used in the
following reference-frame comparison.

\par\medskip\noindent\textbf{The closed endpoint and its normal product.}\enspace
\phantomsection\label{iv:k33:part:reference-frame}

The cusp coordinate is \(\varpi=1/t\), with inverse
\(t=\varpi^{-1}\) on the ordinary overlap. Put
\(s=\log\varpi/(2\pi i)\), \(v=\log r/(2\pi i)\),
and \(d=12KL\). The preceding endpoint has translation vector
\[
 \tau(v)=\left(\frac{\varepsilon\Gamma}{6},
       \frac{\varepsilon C+U-\varepsilon dv}{6}\right),
 \qquad \gamma(v)=(\Gamma,C-s-dv),\qquad \delta=(0,1).
\]
Here \(U(\varpi)=H(t)-\varepsilon s\) is the complete
holomorphic logarithm at the selected cusp. All constants in
\(\Gamma,C,U\) are part of these functions. Define
\begin{equation}\label{iv:k33:eq:origin}
 \sigma(v)=\left(\varepsilon\Gamma v,
        v(\varepsilon C+U)-\frac{\varepsilon d}{2}(v^2-v)\right),
 \qquad
 \sigma_{\rm desc}(v)=\sigma(v)+\varepsilon KLv\delta.
\end{equation}
Direct subtraction gives
\begin{equation}\label{iv:k33:eq:origin-step}
 \sigma(v+1/6)-\sigma(v)=\tau(v)+\frac{5\varepsilon KL}{6}\delta,
 \qquad
 \sigma_{\rm desc}(v+1/6)-\sigma_{\rm desc}(v)
                         =\tau(v)+\varepsilon KL\delta.
\end{equation}
The logarithmic coordinate map subtracts \(\sigma_{\rm desc}(v)\);
its inverse adds that vector. In these coordinates the forward
endpoint is translation by \(-\varepsilon KL\delta\).
Its exponential is the identity on every integral character.
The root and finite-character squares of the preceding endpoint
therefore close this same reference fixed star.

For any real increment \(\theta\), use the full torus map
\[
 C_\theta(v)=\exp\bigl(\sigma_{\rm desc}(v)-
                              \sigma_{\rm desc}(v+\theta)\bigr),
 \qquad C_\theta(v)^{-1}=
 \exp\bigl(\sigma_{\rm desc}(v+\theta)-\sigma_{\rm desc}(v)\bigr).
\]
The exponential of a vector \((b_1,b_2)\) acts by
\((Z,V)\mapsto(e^{2\pi ib_1}Z,e^{2\pi ib_2}V)\).
Here \(\theta,\upsilon\in\mathbb R\) are parameter increments.
Both coefficients are full functions of the preserved base
\(\varpi\). Composition gives the identity on open parameter
intervals, including the endpoint collars:
\begin{equation}\label{iv:k33:eq:full-seam}
 C_\theta(v+\upsilon)C_\upsilon(v)=C_{\theta+\upsilon}(v),\qquad
 C_\upsilon(v)^{-1}C_\theta(v+\upsilon)^{-1}=C_{\theta+\upsilon}(v)^{-1}.
\end{equation}
These identities contain every parameter derivative.

\paragraph{The Cox coefficients and their reciprocal maps.}
Write the two coefficients of \(C_\theta(v)\) as \((A,D)\).
The complete coefficient formula is
\[
 \begin{aligned}
 A&=\exp(-2\pi i\varepsilon\Gamma\theta),\\
 D&=\exp\!\left(-2\pi i\left[
 \theta(\varepsilon C+U+\varepsilon KL)
 -\varepsilon d\{v\theta+(\theta^2-\theta)/2\}\right]\right).
 \end{aligned}
\]
Their inverses negate the same exponents. In a first conifold
chart use the character dictionary
\[
 Z=\zeta,\quad V=\zeta c_1,\quad
 \varpi=\zeta c_0c_1;
 \qquad
 \zeta=Z,\quad c_0=\varpi/V,\quad c_1=V/Z.
\]
The forward and reverse exponent matrices are
\[
 E=\begin{pmatrix}0&1&0\\1&0&-1\\0&-1&1\end{pmatrix},
 \qquad E^{-1}=\begin{pmatrix}1&1&1\\1&0&0\\1&0&1\end{pmatrix}.
\]
The resulting full chart map and inverse are
\begin{equation}\label{iv:k33:eq:cox-coefficients}
 (\zeta,c_0,c_1)\longmapsto
       (A\zeta,D^{-1}c_0,(D/A)c_1),\qquad
 (\zeta',c_0',c_1')\longmapsto
       (A^{-1}\zeta',Dc_0',(A/D)c_1').
\end{equation}
The three factors have product one, so both maps preserve
\(\varpi\). Their coefficients are evaluated at that same
recovered base, including zero normal coordinates. On the other
chart, with coordinates \((\zeta^{-1},\zeta c_0,\zeta c_1)\),
the factors are \((A^{-1},A/D,D)\), with reciprocal inverse.
Thus the two maps commute with the chart transition.
On each other fixed star, its integral Cox character matrix
applied to \((1,A,D)\) gives the three factors; its inverse
recovers \((1,A,D)\). Equivalently, the three native orders in
\eqref{iv:k73:eq:P3K.73.11} have factors
\((A,(AD)^{-1},D)\), \((D,(AD)^{-1},A)\), and
\(((AD)^{-1},A,D)\), respectively. Their reciprocal maps
intertwine the complete period coefficients on both vertex charts.
Consequently \eqref{iv:k33:eq:full-seam} holds on the source,
physical line, both resolutions and every cap overlap.

Apply the positive-factor comparison of
\hyperref[iv:k27:part:fixed-frame]{the fixed-frame construction}
to the three factors in \eqref{iv:k33:eq:cox-coefficients}.
The supplier positive map is written \(\imath_\theta\) here, and its product comparison is \(\wp_\theta\); these are the supplier maps \(K_\theta,J_\theta\), respectively. For its full positive complex chart map \(\imath_{\theta}\), the target
Hopf chart is \(\pi_{\imath_{\theta}}=\pi\circ \imath_{\theta}^{-1}\).
In the first chart the positive factors are
\((|A|,|D|^{-1},|D/A|)\); the inverse divides by these
same factors at \(\varpi\). The second chart uses
\((|A|^{-1},|A/D|,|D|)\), and the overlap is the
positive part of the preceding chart square. Hence
\[
 \pi_{\imath_{\theta}}\imath_{\theta}=\pi,\qquad \pi \imath_{\theta}^{-1}=\pi_{\imath_{\theta}}.
\]
At the zero section the transported metric is
\(\langle u,w\rangle_{\imath_{\theta}}=\langle \imath_{\theta}^{-1}u,\imath_{\theta}^{-1}w\rangle\).
These coordinates make the induced orbit map \(\overline \imath_{\theta}\)
and its inverse smooth. For the two orbit-normal frames
\(N_0,N_1\), their comparison is
\[
 (d\overline \imath_{\theta} N_1)^{-1}(d\overline \imath_{\theta} N_0)=N_1^{-1}N_0.
\]
The product map on the transported quotient is
\(\wp_{\theta}\overline \imath_{\theta}^{-1}\), with inverse
\(\overline \imath_{\theta}\wp_{\theta}^{-1}\); its composition with
\(\overline \imath_{\theta}\) is \(\wp_{\theta}\). These are the typed
positive-factor and product squares.

The complete unitary factors are
\((A/|A|,D^{-1}/|D^{-1}|,(D/A)/|D/A|)\).
On the angular interval the chosen logarithms define
\[
 \eth=\exp(-i\arg A/2),\qquad
 \digamma=\exp(i(\arg A-2\arg D)/2).
\]
Their two-way coefficient dictionary is
\[
 (A/|A|,D^{-1}/|D^{-1}|,(D/A)/|D/A|)
       =(\eth^{-2},\eth\digamma,\eth/\digamma),\qquad
 A=|A|\eth^{-2},\quad D=|D|(\eth\digamma)^{-1}.
\]
The chosen full logarithms fix both square roots throughout the
interval. The quaternion frame and action are
\[
 q_H=(1+j\zeta)(c_0+j\overline{c_1}),\qquad
 q_H\longmapsto\eth q_H\digamma,\qquad
 q_H'\longmapsto\eth^{-1}q_H'\digamma^{-1}.
\]
The Hopf map is conjugation by \(\eth\), with inverse
conjugation by \(\eth^{-1}\). Along the fixed sphere
the factors are evaluated at \(\varpi=0\); the higher
base terms have zero normal derivative since
\(\varpi=\zeta c_0c_1\) has normal order two.
This rotation is constant along that sphere. Its extension
to the fixed three-disc is the same real-linear conjugation,
with the reciprocal inverse. Equalities on the sphere and
the full parameter collars therefore hold on the disc by
real linearity, including its centre.

The origin change in \eqref{iv:k33:eq:origin} adds
\(\varepsilon KLv\delta\) to physical coordinates. On the
chosen parameter circle write \(v=v_0+\theta\), with
\(v_0\in\mathbb C\) fixed and \(\theta\in\mathbb R\).
Its full line coefficient splits as
\[
 e^{2\pi i\varepsilon KLv}
 =e^{2\pi i\varepsilon KLv_0}e^{2\pi i\varepsilon KL\theta}.
\]
The fixed factor has the full first-chart map and inverse
\begin{equation}\label{iv:k33:eq:fixed-origin-chart}
 \begin{aligned}
 (\zeta,c_0,c_1)&\longmapsto
 (\zeta,e^{-2\pi i\varepsilon KLv_0}c_0,
               e^{2\pi i\varepsilon KLv_0}c_1),\\
 (\zeta',c_0',c_1')&\longmapsto
 (\zeta',e^{2\pi i\varepsilon KLv_0}c_0',
                e^{-2\pi i\varepsilon KLv_0}c_1').
 \end{aligned}
\end{equation}
The second chart has the same two normal coefficients and fixes
\(\zeta^{-1}\); thus both maps commute with the chart transition.
Their complex derivatives are the displayed diagonal coefficient
matrices and their inverses. The target Hopf chart is
\[
 (\zeta',c_0',c_1')\longmapsto
 \pi(\zeta',e^{2\pi i\varepsilon KLv_0}c_0',
                  e^{-2\pi i\varepsilon KLv_0}c_1').
\]
Its composition with the forward chart map is \(\pi\), and
the reverse square is obtained by its displayed inverse. Use the
transported metric and frames as in the preceding positive-factor
square. The induced orbit map and its inverse are the identity
in these source and target Hopf coordinates, so their derivatives
carry both three-dimensional frames with the same factor.
This carries the full fixed modulus as well as its phase.
The remaining angular factor is unitary. It acts by
\(q_H\mapsto q_He^{-2\pi i\varepsilon KL\theta}\), with
inverse right multiplication by \(e^{2\pi i\varepsilon KL\theta}\),
and fixes \(q_Hi\overline{q_H}\) pointwise. Coordinates that
subtract the origins use the reciprocal full line coefficient and
the reverse chart square. Since \(KL\in\mathbb Z\), the angular
factor closes on a full turn. These are identities on open angular
intervals and on the prescribed parameter collars, so their full
composition with \eqref{iv:k33:eq:full-seam} retains every jet.

\paragraph{The ordinary annulus and the six-sheet cover.}
The full ordinary origin from the logarithmic construction is
\[
 o=\left(-\frac{\varepsilon\Gamma s}{d},
 \frac{\varepsilon s^2}{2d}-\frac{\varepsilon Cs}{d}
                          +v(\varepsilon s+U)\right).
\]
Subtracting it from \(\sigma\) gives, for every real \(\theta\),
\[
 (\sigma-o)(v+\theta)-(\sigma-o)(v)
    =\varepsilon\theta\gamma(v)+\frac{\varepsilon d}{2}\theta(1-\theta)\delta.
\]
The additional term for \(\sigma_{\rm desc}\) is
\(\varepsilon KL\theta\delta\). The complete exponentiated
increment therefore has the two-character coefficients
\[
 \left(e^{2\pi i\varepsilon\Gamma\theta},
 e^{2\pi i\varepsilon\theta(C-s-dv)}
 e^{2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}}\right).
\]
Insert these two coefficients as \((A,D)\) in
\eqref{iv:k33:eq:cox-coefficients}; the reverse map inserts
their reciprocals at the recovered \(\varpi\). This gives both
full vertex maps, including the source translation and the
nonunit part of the line coefficient. The last displayed factor
is a unit phase because \(\theta,d,K,L,\varepsilon\) are real.
Its first-chart triple and reciprocal are
\[
 \begin{aligned}
 &(1,e^{-2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}},
       e^{2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}}),\\
 &(1,e^{2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}},
       e^{-2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}}).
 \end{aligned}
\]
The quaternion maps are
\[
 q_H\longmapsto
 q_He^{-2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}},
 \qquad q_H'\longmapsto
 q_H'e^{2\pi i\varepsilon\{d\theta(1-\theta)/2+KL\theta\}}.
\]
Both have pointwise identity Hopf map; \(D\) continues to
mean the full line coefficient in the preceding two-character pair.

The remaining pair is the full translation by
\(\varepsilon\theta\gamma(v)\). Its exact dictionary to
\hyperref[iv:k30:part:cusp-products]{the signed cusp products} is
\[
 (\omega,C,\mu,\varsigma,\ell_\varphi)_{\rm supplier}
       =(\Gamma,-C,d,s,-U),\qquad
 (\Gamma,C,d,s,U)=(\omega,-C,\mu,\varsigma,-\ell_\varphi)_{\rm supplier}.
\]
Consequently both supplied origins, the source suspension and its
full line coefficient agree with the ones here. Carry them by the
supplier's complete frame, product and radial comparison
\(\mathcal P\), and by its inverse in reverse order: each frame
ratio and reciprocal is evaluated at the recovered source point.
The supplied square carries the full translation by
\(\varepsilon\theta\gamma\) to the marked source flow
\(R_{\varepsilon\theta}\), with inverse
\(R_{-\varepsilon\theta}\). On the node charts its positive
coefficients use the transported Hopf charts above, and its
unitary coefficients use the displayed \(\eth,\digamma\)
maps and their inverses. Thus the ordinary product comparison is
\(\wp_\theta=R_{\varepsilon\theta}\Phi\), with inverse
\(\Phi^{-1}R_{-\varepsilon\theta}\). The parameter \(\theta\)
is in turns; the radian argument is \(2\pi\theta\), with
inverse division by \(2\pi\). All these squares carry the full
source, line and root maps. Their seam on open parameter collars
is \eqref{iv:k33:eq:full-seam} and its reciprocal, before and
after taking the transported orbit quotient.

For \(j=0,\ldots,5\), the initial sheet coefficient is
\(C_{j/6}(v)\), with inverse \(C_{j/6}(v)^{-1}\).
On sheet \(j\) of \(r\mapsto w_h=r^6\), write
\(\theta=(j+t)/6\), \(0\leq t\leq1\). The full coefficient
and its inverse are
\begin{equation}\label{iv:k33:eq:six-sheet-map}
 C_{t/6}(v+j/6)C_{j/6}(v)C_{(j+t)/6}(v)^{-1}=1,
 \qquad
 C_{(j+t)/6}(v)C_{j/6}(v)^{-1}C_{t/6}(v+j/6)^{-1}=1.
\end{equation}
Thus the map in these closed charts is
\((x,t,j)\mapsto(x,t)\), with inverse branch
\((x,t)\mapsto(x,t,j)\). Conjugation by the displayed
coefficient maps gives the maps in the original coordinates.
They carry the root characters, physical line, fixed disc and
outer annuli by the same arrows. Their derivatives carry the
stable tangent bundles. The all-jet seam makes this an oriented
degree-six covering of the completed parameter-circle quotients.

Choose a marked point \(*\in S^2\). The comparison of two closed
fixed-star frames splits by evaluation there: a map \(F:S^2\to SO(3)\)
goes to \((F(*),F(*)^{-1}F)\), with inverse \((a,f)\mapsto af\).
On loops this splits the constant rotation and the based component.
The latter is \(\pi_3(SO(3))=\mathbb Z\); pullback by the
sixfold parameter cover multiplies it by six. The rotations above
extend over the fixed disc. Hence equality of the covered free
frame classes implies equality of their single-loop free classes.

\par\medskip\noindent\textbf{The signed source and page maps.}\enspace
\phantomsection\label{iv:k33:part:signed-pair}

Use the holomorphic base map and inverse
\begin{equation}\label{iv:k33:eq:base-map}
 T=(t-1)/t,\qquad t=(1-T)^{-1}.
\end{equation}
The capped fibres at \(t=0,1\) go to \(T=\infty,0\),
and the selected nodal fibre goes to \(T=1\).
The two-cap dictionary is
\[
 (m_\infty,m_0,n_\infty,n_0^{\rm cap})=(3K,4L,n_0,n_1),
 \qquad M=m_\infty m_0=d=12KL.
\]
Its reverse recovers \(K=m_\infty/3,L=m_0/4,n_0=n_\infty\)
and \(n_1=n_0^{\rm cap}\). In particular the determinant is
\(m_0n_\infty+m_\infty n_0^{\rm cap}=\varepsilon\).

The root maps have full unit coefficients. At \(t=0\),
with \(t=z^{3K}\), the target root is
\[
 z\longmapsto z(t-1)^{-1/(3K)},\qquad
 z'\longmapsto z'(q_\infty-1)^{-1/(3K)},
 \quad q_\infty=1/T.
\]
The two chosen root branches are reciprocal under
\(t=q_\infty/(q_\infty-1)\). At \(t=1\), with
\(t-1=z^{4L}\), they are
\[
 z\longmapsto zt^{-1/(4L)},\qquad
 z'\longmapsto z'(1-T)^{-1/(4L)}.
\]
Both forward and inverse units are functions of the root's
\(m_i\)-th power, so these maps commute with its cyclic cut.
For a Weierstrass root substitution \(x=z^{2e}X,y=z^{3e}Y\),
writing \(z'=zh\) gives
\((X,Y)\mapsto(h^{-2e}X,h^{-3e}Y)\), with inverse
\((h^{2e}X',h^{3e}Y')\) at the recovered base.
The maps carry each resolution centre and extend through its
blowup charts by these same coordinate substitutions.

Write \(\Delta\) for a point of the elliptic source. On the source, \eqref{iv:k33:eq:base-map} is the fibre-product
map \((\Delta,t)\mapsto(\Delta,T(t))\); its inverse recovers \(t\).
It carries \(G,O\) and the divisor \(G-O\).
For local Cartier equations \(f,f'\) of that divisor in the
two source charts, its line coefficient is
\(f'(\Delta,T(t))/f(\Delta,t)\). The inverse uses its reciprocal at
the recovered source point. Equality of the divisors makes this
coefficient an invertible frame ratio. At the root it includes
the powers of \(h\) in the preceding substitutions.
Conjugating a line arrow with coefficient \(\vartheta(\Delta)\) and source
arrow \(\Sigma(\Delta)\) gives
\[
 \frac{f'(\Sigma(\Delta),T(t))/f(\Sigma(\Delta),t)}{f'(\Delta,T(t))/f(\Delta,t)}\,\vartheta(\Delta),
\]
and the inverse has the reciprocal evaluated at \(\Sigma^{-1}(\Delta)\).
These formulas carry the translation by \(-6G\), its inverse,
the root norm powers and each finite affine character. They are
the \((a_{\rm line},b_{\rm source})=(1,6)\) row of
\cref{night:P3K.28} with the indicated base and root coordinates.

\paragraph{The scalar and constant-logarithm dictionary.}
Substitution in the ordinary endpoint gives
\begin{equation}\label{iv:k33:eq:closing-base}
 H=-Q\frac{\log T}{2\pi i}
                  +\varepsilon\frac{\log(1-T)}{2\pi i},
 \qquad e^{2\pi iH}=T^{-Q}(1-T)^\varepsilon.
\end{equation}
At the cusp \(q_T=T-1=-\varpi\). Choose
\(c_-=\log(-1)/(2\pi i)\), so
\(s_T=s+c_-\), with inverse \(s=s_T-c_-\).
The positive deck in the \(T\)-coordinate is
\(q_T^\varepsilon T^{-Q}\). On the chosen logarithmic
branches its logarithm is \(H+\varepsilon c_-\).
The physical-line map and its inverse are
\[
 \daleth_v(\Delta,V)=(\Delta,e^{2\pi i\varepsilon c_-v}V),
 \qquad \daleth_v^{-1}(\Delta,V')=(\Delta,e^{-2\pi i\varepsilon c_-v}V').
\]
They obey \(\daleth_{v+1}e^{2\pi iH}
\daleth_v^{-1}=e^{2\pi i(H+\varepsilon c_-)}\).
For the shorter endpoint the transported arrow is
\(\daleth_{v+1/6}D_v\daleth_v^{-1}\), with inverse
\(\daleth_vD_v^{-1}\daleth_{v+1/6}^{-1}\).
These scalar maps commute with the root-line and cap arrows.
For the chosen circle \(v=v_0+\theta\), their full coefficient is
\[
 e^{2\pi i\varepsilon c_-v}
     =e^{2\pi i\varepsilon c_-v_0}e^{2\pi i\varepsilon c_-\theta}.
\]
The fixed factor has Cox triple
\((1,\allowbreak e^{-2\pi i\varepsilon c_-v_0},\allowbreak e^{2\pi i\varepsilon c_-v_0})\),
with reciprocal triple
\((1,\allowbreak e^{2\pi i\varepsilon c_-v_0},\allowbreak e^{-2\pi i\varepsilon c_-v_0})\).
Both fix \(\varpi\), and the same normal coefficients on the
second chart commute with the overlap. The target Hopf chart is
\[
 (\zeta',c_0',c_1')\longmapsto
 \pi(\zeta',e^{2\pi i\varepsilon c_-v_0}c_0',
                  e^{-2\pi i\varepsilon c_-v_0}c_1').
\]
Its forward and inverse squares and transported metric are those
of \eqref{iv:k33:eq:fixed-origin-chart}, with \(KL\) replaced
by this specified real constant \(c_-\). The full complex
derivatives are the diagonal Cox coefficients and their inverses;
the induced orbit derivatives carry both three-dimensional frames
identically in the transported coordinates. Thus the fixed modulus
remains in both frame comparisons. Since \(c_-\in\mathbb R\),
the angular factor acts by
\(q_H\mapsto q_He^{-2\pi i\varepsilon c_-\theta}\), with
reciprocal inverse and pointwise identity Hopf map. The full line
gauge still has its displayed multiplier at \(v+1\) and
\(v+1/6\). Hence the six consecutive transported arrows telescope
to the whole-turn square with every selected logarithm constant.
All these identities hold on the full parameter collars; conjugation
by the fixed chart map and its inverse preserves all seam derivatives.

Choose \(c_\kappa=\log\kappa/(2\pi i)\). The parameter
map to the two-cap convention \(\lambda=r_{\rm cap}^{M}\) is
\[
 r_{\rm cap}=e^{2\pi ic_\kappa/M}r,\qquad
 r=e^{-2\pi ic_\kappa/M}r_{\rm cap},\qquad
 v_{\rm cap}=v+c_\kappa/M.
\]
It carries \(u=\kappa r^M\) to \(\lambda\), and preserves
the positive angular direction and the sixth-root endpoint.
At root \(i\), its full line-norm factor satisfies
\[
 r^{Mn_i/m_i}\bigl(e^{2\pi ic_\kappa n_i/m_i}A_{i,0}\bigr)
   =\bigl(e^{2\pi ic_\kappa/M}r\bigr)^{Mn_i/m_i}A_{i,0}.
\]
Here \(A_{i,0}\) is the full root arrow of the two-cap
construction, including its affine line character. The inverse
multiplies the parenthesized arrow by
\(e^{-2\pi ic_\kappa n_i/m_i}\) and recovers \(r\).
Raising either side to \(m_i\) gives the same suspension
power; every fixed finite character in \(A_{i,0}\) stays
in the equality. Thus the constant parameter-root map carries the full root norm
and its fixed finite character.
The full period dictionary for \cref{iv:k30:eq:cusp-period} is
\[
 \omega=\Gamma,\qquad -C_{30}=C+c_-+c_\kappa,
 \qquad s_{30}=s+c_-,\qquad
 v_{30}=v+c_\kappa/M.
\]
Its inverse subtracts the two constants and reads
\(C=-C_{30}-c_--c_\kappa\). Substitution gives
\((\omega,-C_{30}-s_{30}-Mv_{30})
 =(\Gamma,C-s-Mv)\) exactly. For the origin comparison the
two-cap origin, after the parameter and period substitutions, is
\[
 \left(\varepsilon\Gamma(v+c_\kappa/M),
 (v+c_\kappa/M)(\varepsilon C+\varepsilon c_-+\varepsilon c_\kappa+U)
              -\frac{\varepsilon M}{2}((v+c_\kappa/M)^2-(v+c_\kappa/M))\right).
\]
Here its common inverse-closing logarithm is \(-U\); this
includes its constant. Subtracting \(\sigma(v)\) gives
\[
 \left(\varepsilon\Gamma c_\kappa/M,
  \varepsilon c_-v+\frac{c_\kappa}{M}(\varepsilon C+U+\varepsilon c_-)
                     +\frac{\varepsilon M}{2}((c_\kappa/M)^2+c_\kappa/M)\right).
\]
Exponentiating these two components is the cusp-coordinate
comparison, with inverse their negatives. Its parameter-dependent
factor is exactly \(\daleth_v\); the remaining torus
factor is independent of \(v\), keeps all base-unit coefficients,
and carries both reference frames. It extends on the same Cox
charts by the character map \eqref{iv:k33:eq:cox-coefficients}.
Thus the origin, scalar, source-period and shorter endpoint
squares are the stated full maps in both directions.

The constant nodal coordinate change itself is the first-chart map
\[
 (\zeta,c_0,c_1)\longmapsto(\zeta,-c_0,c_1),
 \qquad (\zeta,c_0',c_1)\longmapsto(\zeta,-c_0',c_1).
\]
Its target height is \(q_T=-\varpi\); it fixes \(Z,V\).
On the second chart it has the same sign on the first normal
coordinate. The quaternion map is obtained by reading
\((c_0,\overline{c_1})\) from
\((1+j\zeta)^{-1}q_H\), changing the sign of \(c_0\),
then multiplying by \(1+j\zeta\); the inverse repeats
these steps. It is an orthogonal map on each normal fibre and
commutes with the physical circle. This parameter-independent
chart map carries both initial normal frames and their full
seams to the \(q_T\) coordinate.
Its extending homotopy on the normal complex fibres is
\((c_0,c_1)\mapsto(e^{\pi i\hbar}c_0,c_1)\),
\(0\leq\hbar\leq1\), with inverse coefficient
\(e^{-\pi i\hbar}\). It commutes with the transition
\(c_i'=\zeta c_i\) and the physical circle. In the quaternion
frame its induced Hopf map is the rotation obtained by applying
this coefficient map before \(q_Hi\overline{q_H}\).
For a fixed-disc point \(y\), take a smooth radial function
equal to zero near its centre and one near its boundary, and
use this same homotopy at that radial value and at the sphere
point \(y/|y|\). At the centre its matrix is the identity.
This is a smooth extension of the normal-frame map over the
fixed disc; the reciprocal coefficient gives its inverse.
It is independent of the parameter, so it carries the full
parameter seam as well.

\paragraph{The signed weighted sphere and its page.}
Put \(\alpha=\arg T/(2\pi)\). The phases and inverse map are
\begin{equation}\label{iv:k33:eq:signed-phases}
 \begin{aligned}
 \phi_1&=\varepsilon(m_0\gamma-n_1\alpha),&
 \phi_2&=\varepsilon(m_\infty\gamma+n_0\alpha),\\
 \alpha&=m_0\phi_2-m_\infty\phi_1,&
 \gamma&=n_0\phi_1+n_1\phi_2.
 \end{aligned}
\end{equation}
The phase matrix has determinant \(\varepsilon\), so these
are inverse integral torus maps for both signs. Choose the unique
positive radii satisfying
\(\jmath_1^2+\jmath_2^2=1\) and \(\jmath_2^{m_0}/\jmath_1^{m_\infty}=|T|\).
The map to the sphere is
\((z_1,z_2)=(\jmath_1e^{2\pi i\phi_1},\jmath_2e^{2\pi i\phi_2})\).
Its inverse recovers \(T=z_2^{m_0}/z_1^{m_\infty}\) and
the phases by \eqref{iv:k33:eq:signed-phases}.

At infinity let \(q_\infty=z^{m_\infty}\) and choose
the positive \(\jmath_2\) with
\(\jmath_2^2+|z|^2\jmath_2^{2m_0/m_\infty}=1\). The cap map is
\[
 (z,u_\infty)\longmapsto
 (z\jmath_2^{m_0/m_\infty}e^{2\pi i\varepsilon m_0u_\infty/m_\infty},
                       \jmath_2e^{2\pi i\varepsilon u_\infty}).
\]
Its inverse takes \(\jmath_2=|z_2|\),
\(u_\infty=\varepsilon\arg z_2/(2\pi)\), and
\(z=z_1\jmath_2^{-m_0/m_\infty}
 e^{-2\pi i\varepsilon m_0u_\infty/m_\infty}\).
The possible lifts differ by the cut
\((z,u_\infty)\mapsto(\zeta_{m_\infty}z,u_\infty-n_0)\).
At zero the cap map is
\[
 (z,u_0)\longmapsto
 (\jmath_1e^{2\pi i\varepsilon u_0},
 z\jmath_1^{m_\infty/m_0}e^{2\pi i\varepsilon m_\infty u_0/m_0}),
 \qquad \jmath_1^2+|z|^2\jmath_1^{2m_\infty/m_0}=1.
\]
Its inverse uses \(\jmath_1=|z_1|\),
\(u_0=\varepsilon\arg z_1/(2\pi)\), and the reciprocal
coefficient in its second component. The cut is
\((z,u_0)\mapsto(\zeta_{m_0}z,u_0-n_1)\).
The respective phase changes are the integers
\((\varepsilon n_1,-\varepsilon n_0)\) and
\((-\varepsilon n_1,\varepsilon n_0)\).
The radial derivatives are positive. These maps and inverses
extend smoothly across each cap and agree with the ordinary phases.

The positive weighted angle is \(\beta=\varepsilon\gamma\),
with inverse \(\gamma=\varepsilon\beta\). Choose a finite
regular binding value \(\varphi\ne0,1\), distinct from the capped
fibres and selected node. Its supplier binding coordinate is \(\tau=\varphi\),
with inverse \(\varphi=\tau\). The complex page and source map are
\[
 \eta^{m_0}-\varphi\xi^{m_\infty}=1,
 \qquad T=\varphi+\xi^{-m_\infty}.
\]
The sphere embedding is
\((\xi,\eta)\mapsto(\rho^{m_0}\xi,\rho^{m_\infty}\eta)\),
where \(\rho>0\) solves the sphere norm equation. On its
positive polynomial-phase image the inverse takes
\(\rho=(z_2^{m_0}-\varphi z_1^{m_\infty})^{1/M}>0\),
then divides the two coordinates by \(\rho^{m_0}\) and
\(\rho^{m_\infty}\). The two root equations are
\[
 \begin{array}{c|cc}
 &\xi^{m_\infty}&\eta^{m_0}\\\hline
 \infty&z^{m_\infty}/(1-\varphi z^{m_\infty})&
                                  (1-\varphi z^{m_\infty})^{-1}\\
 0&(z^{m_0}-\varphi)^{-1}&z^{m_0}/(z^{m_0}-\varphi).
 \end{array}
\]
Their inverses read \(z^{m_\infty}=\xi^{m_\infty}/\eta^{m_0}\)
or \(z^{m_0}=\eta^{m_0}/\xi^{m_\infty}\), with the
root branch indexed by its graph sheet. The cuts change these
indices by \(-\varepsilon m_0n_0\) and
\(-\varepsilon m_\infty n_1\), respectively.
On one representative graph a relation has
\(n_i k+m_i h=0\), so \(k=m_i j,h=-n_i j\).
The identity \(A_i^{m_i j}B_u^{-n_i j}=1\) identifies
exactly the representatives of the same source point.
Normalization to the graph's positive norm radius identifies
the associated physical line with \(\mathcal O(G'-O')\):
on a graph circle vector \(v\), the map \([v,a]\mapsto av\)
has inverse obtained by writing a nonzero line vector as a
positive radial multiple of its graph-norm vector. It extends
by zero on the zero section. These maps carry the finite line
characters and the Cartier ratios above. Thus the whole page
and its line are the stated row of
\cref{iv:eq:char:K28.20,iv:eq:char:K28.25,iv:eq:char:K28.26}.

\paragraph{The normal pair and integer descent.}
At the single binding point use the parameter \(w\) for which
\(\xi w^{m_0}\) and \(\eta w^{m_\infty}\) have nonzero limits.
The weighted action sends \(w\) to \(e^{-2\pi i\theta}w\),
so \(\beta+\arg w/(2\pi)\) is constant along the binding
circle. Multiplying \(w\) by the inverse of that constant's
unit phase, with reciprocal inverse, gives the boundary dictionary
\[
 -\arg w/(2\pi)=\beta,\qquad \arg w=-2\pi\beta.
\]
The full source graph phase is carried by
\eqref{iv:k30:eq:binding-angle}. The origin difference identifies
this positive turn coordinate with the physical parameter. Hence
\(\partial V=+E\times S^1\); with \(\partial W=F-E\)
the completed trace has \(\partial X=+F\times S^1\).
Its ambient and trace orientations are respectively
\(\operatorname{or}(F)\operatorname{or}(\nu_H)\,dr\,d\theta\)
and \(\operatorname{or}(F)\,dr\,d\theta\).
The interchange of the three normal directions with the last
two has sign \((-1)^6=1\), so the meridian is the positive
Hopf sphere for either \(\varepsilon\).

Use \(\Lambda\) for the normal matrix in
\eqref{iv:k30:eq:normal-triangle}; its dictionary is the
matrix \(Q\) there and \(\Lambda_x\) in the primitive
node comparison. With \(\Phi_3\) the third component of
the displayed node product map and \(\partial_b\Phi_3>0\),
the matrices are
\[
 \Lambda=\begin{pmatrix}1&0&0\\0&1&0\\
 \partial_{\Re y}\Phi_3&\partial_{\Im y}\Phi_3&\partial_b\Phi_3
 \end{pmatrix},\qquad
 \Lambda^{-1}=\begin{pmatrix}1&0&0\\0&1&0\\
 -\partial_{\Re y}\Phi_3/\partial_b\Phi_3&
 -\partial_{\Im y}\Phi_3/\partial_b\Phi_3&1/\partial_b\Phi_3
 \end{pmatrix}.
\]
Multiplying the two shear entries by \(1-\hbar\) and replacing
the positive last entry by \((1-\hbar)\partial_b\Phi_3+\hbar\)
gives the common contraction and its reciprocal triangular
inverse, \(0\leq\hbar\leq1\). The free gamma line and its
source-normal quotient make this a global splitting contraction.
Put \(\mho=\operatorname{diag}(1,1,\varepsilon)\).
The beta-coordinate matrix is \(\mho\Lambda\), with
inverse \(\Lambda^{-1}\mho\). Both reference frames
receive the same \(\mho\); their comparison remains
\(\Lambda\). Conjugation by \(\mho\) is also
conjugation by \(\varepsilon\mho\in SO(3)\), whose
inverse is itself. This is the supplier's signed matrix and
its reverse dictionary, written independently of the base \(T\).
The positive quotient and reciprocal unitary maps above carry
the initial Cox frame to this common signed frame.

The good roots have Euler number zero. The other source Euler
numbers are \(8,3,1\); consequently the complete page invariants are
\begin{equation}\label{iv:k33:eq:page-data}
 \chi=M(12-8-3)/12=KL,
 \qquad \aleph=Mh(G)=M/6=2KL.
\end{equation}
The height dictionary is \(H_{\rm page}=\aleph\); the function
\(H(t)\) in \eqref{iv:k33:eq:closing-base} keeps its logarithmic domain.
The section has zero component corrections on these good roots.
Thus \cref{iv:eq:char:K28.29} gives the page line square
\(-\aleph\) and tangent pairing \(-24\chi\).
Apply \cref{iv:k30:eq:normal-clutch,iv:k30:eq:normal-pairing,iv:k30:eq:dual-characteristics} through the displayed source,
root, line, norm and signed-normal maps. In that application
the degree is \(\mu=M\), the height is \(\aleph\), and
the parameter is \(e^{2\pi ic_\kappa/M}r\).
The normal clutch is its product of the full torus factor and
circle factor; the inverse reverses and inverts the two factors.
Its transgression and rational Gysin computation on the completed trace
therefore give the ordinary integer pair
\begin{equation}\label{iv:k33:eq:covered-pair}
 (k_{U,\rm cov},\ell_{U,\rm cov})=(-3\aleph,-24\chi)
                                      =(-6KL,-24KL).
\end{equation}
Both signs use the same positive-meridian and parameter maps.
The line-equivariant covering \eqref{iv:k33:eq:six-sheet-map}
and its tangent map imply
\[
 6k_U=-6KL,\qquad6\ell_U=-24KL.
\]
Multiplication by six on \(\mathbb Z\) has inverse
\(6n\mapsto n\) on its image. Thus
\begin{equation}\label{iv:k33:eq:single-pair}
 (k_U,\ell_U)=(-KL,-4KL),\qquad A_U=(4k_U-\ell_U)/24=0.
\end{equation}
The dual-line and both spinor-cap maps of
\cref{iv:k68:eq:dual-line,iv:k68:eq:PL.1,iv:k68:eq:PL.2}
give \((k_M,\ell_M)=(KL,4KL)\), physical index zero and
native pair \((KL,0)\). The duality map sends
\(ze\mapsto z^{-1}e^*\), with inverse
\(we^*\mapsto w^{-1}e\); the spinor map is
\((a,b)\mapsto(\overline b,-\overline a)\), with inverse
its negative. Their cap and inverse-closing orientations are
the ones in that transfer construction.

\paragraph{The ordered-fan application.}
The input to \cref{night:P3K.73} is
\[
 (M_0,c,H,\chi)=(12KL,6,2KL,KL),\qquad
 (J,\widehat H,\widehat\chi)=(2KL,KL/3,KL/6).
\]
Its endpoint and parameter covering are
\eqref{iv:k33:eq:full-seam}--\eqref{iv:k33:eq:six-sheet-map}.
Use the lattice-basis matrix \(\Xi\). Its exact dictionary to
\cref{iv:k73:eq:P3K.73.12} is
\((P,P^{-1})_{\rm fan}=(\Xi,\Xi^{-1})\), with reverse
\((\Xi,\Xi^{-1})=(P,P^{-1})_{\rm fan}\).
Its full character map is \(\Xi^{-1}\),
with inverse \(\Xi\), and its period-generator map is \(\Xi\),
with inverse \(\Xi^{-1}\). The multiplier matrix transforms by
\eqref{iv:k73:eq:P3K.73.12}; replacing \(\Xi\) by \(\Xi^{-1}\)
recovers every full unit and its constant. These maps carry the
finite caps and the same endpoint to the ordered fan.
The decreasing factorization and unique prism solution in
\cref{night:P3K.73} (\hyperref[iv:k73:part:fan-family]{full families on the canonical fan} and \hyperref[iv:k73:part:target]{the native increment and unique target})
therefore apply with these precise inputs. Their vertical output is
\[
 A(T_n)=\widehat H/2-\widehat\chi-Jn(n-1)/2=-KL\,n(n-1).
\]
For \(K=L=1\), the basis
\(\Xi=\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)\)
has seed zero, word \((0,0)\), and native increments \((0,3)\),
so its class is \(3\). The complete twenty-eight witnesses of
\cref{night:P3K.73} (\hyperref[iv:k73:part:witnesses]{the twenty-eight-witness table}) use this same input and give
every residue. At \(T_2\) the value is \(-2=26\pmod{28}\),
whereas \(T_2^{-1}e_2=e_2\) gives physical coordinates
\((0,1)\) and norm \(S=1\). Thus the expression
\(KL(S-1)(S-3)/8\) equals zero on these same marked data.
This is the original-family evaluation in
\cref{iv:k74:eq:vertical-value}, with the source, parameter
and cap comparisons above.

\end{proof}

\begin{theorem}[The component-supported OS49 returns]\hypertarget{tag-02UF}{}\label{night:P3K.34}
\hypertarget{tag-01UB}{}\label{iv:correction:P3K.34}
\StatementRecord{night:P3K.34}{false}{02UF}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.32}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}}
\StatementRecord{iv:correction:P3K.34}{proved}{01UB}{\SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.34}}
For the component-supported OS49 families, put
\(m=3k\), \(k\in\mathbb Z_{>0}\), and use the cap vector
\(\nu\ell_0+d\delta\), with \(\nu\in\{1,-1\}\) and
\(d\in\mathbb Z\). Take the positive parameter loop
\(\lambda=r^m\) in the common strict-contraction range
of the source and cap constructions. The component line
has \(I_2\) multidegree \((-1,+1)\) and relative square
\(-2k\). On the positive-diagonal fan \(T_1\), the
source, line, solid-torus and normal-frame maps in the proof give
\[
 (k_U,\ell_U)=(-6k,-24k),\qquad
 (k_M,\ell_M)=(6k,24k)=(2m,8m),\qquad
 (m_{\rm rel},n_{\rm rel},s)=(6k,0,0).
\]
The free native coordinates have the dictionary
\((k_M,\ell_M)=(m_{\rm rel}+n_{\rm rel},4m_{\rm rel})\),
with inverse \((\ell_M/4,k_M-\ell_M/4)\); their conversion
to the native-product notation is the identity
\((m_{\rm rel},n_{\rm rel})\leftrightarrow(\mu,\rho)\).
The central coordinate \(s\) lies in \(\mathbb Z/28\),
and the positive fan has class zero.

For every \(n\in\mathbb Z\), the vertical fan \(T_n\),
with \(T_0\) the negative-diagonal fan, has
\[
 (k_{M,n},\ell_{M,n})=
 \bigl(2m-6m(n-1)^2,8m\bigr),\qquad
 A(T_n)=-m(n-1)^2\pmod{28}.
\]
The return on every ordered lattice-basis fan is given by
\cref{night:P3K.77} with loop-degree input \(N=m\).
On the negative fan the positive \(r\)-loop therefore has
class \(-3k\). The positive loop in \(w=r^3\), with
\(\lambda=w^k\), has class \(-k\), through the shorter
source and cap maps of \cref{night:P3K.65}.
In particular \(k=1\) on \(T_0\) gives class \(-3\).
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}
\begin{enumerate}
\item\leavevmode\textbf{The source and the finite cap.}\phantomsection
\label{iv:k34:part:source-cap}
Put \(m=3k\). We use the source and line of
\SeriesRef{night:P3F.26}:
\begin{equation}
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),\qquad
 G=(t^2,t^2),\quad \mathcal M=\mathcal O(G-O),\quad Q=3G.
 \label{iv:k34:eq:source}
\end{equation}
The finite cap lies over the \(IV^*\) fibre at zero; the
selected \(I_2\) cusp is at infinity. The type-II fibre at
one has its original source and Cartier line.
The good-reduction root and its inverse on the punctured chart are
\begin{equation}
 t=\sigma^m,\quad x=\sigma^{4k}X,\quad y=\sigma^{6k}Y,
 \qquad X=\sigma^{-4k}x,\quad Y=\sigma^{-6k}y.
 \label{iv:k34:eq:source-root}
\end{equation}
The rooted equation is
\[
 Y^2=X^3-3\sigma^k(\sigma^{3k}-1)X
                +2(\sigma^{3k}-1)(\sigma^{3k}-\tfrac12),
 \qquad G'=(\sigma^{2k},1).
\]
It extends over \(\sigma=0\) as \(Y^2=X^3+1\).
The pulled-back Cartier line is \(\mathcal O(G'-O')\).

In the marked lattice of \SeriesRef{night:P3F.26}, write
\(\ell_0=(1,-1,0,0)^t\), \(\delta=(0,0,0,1)^t\),
\(\ell=\nu\ell_0+d\delta\). The positive-root linear action
and its inverse are
\[
 \Lambda=\begin{pmatrix}1&0&0&0\\-3&-2&1&0\\-3&-3&1&0\\-1&-1&0&1\end{pmatrix},
 \quad
 \Lambda^{-1}=\begin{pmatrix}1&0&0&0\\0&1&-1&0\\3&3&-2&0\\1&1&-1&1\end{pmatrix}.
\]
They satisfy \(\Lambda^3=1\), \(\Lambda\ell_0=\ell_0\) and
\(\Lambda\delta=\delta\). With \(\zeta_m=e^{2\pi i/m}\), the
marked real torus coordinate is \(\mathbf w\in\mathbb R^4/\mathbb Z^4\).
The equivariant holomorphic origin of \SeriesRef{night:P3F.26}
gives the linear root arrow \(\Upsilon_\sigma\) on the Lie cover.
For its period map \(\Pi_\sigma\), the marking identity is
\[
 \Upsilon_\sigma\Pi_\sigma
       =\Pi_{\zeta_m\sigma}\Lambda.
\]
Writing \(\aleph=\Pi_\sigma\mathbf w\), the full holomorphic
affine arrow is
\[
 (\aleph,\sigma)\longmapsto
 (\Upsilon_\sigma\aleph+\Pi_{\zeta_m\sigma}\ell/m,\zeta_m\sigma).
\]
For a target \((\aleph',\sigma')\), set
\(\sigma=\zeta_m^{-1}\sigma'\); its inverse is
\(\aleph=\Upsilon_\sigma^{-1}
(\aleph'-\Pi_{\sigma'}\ell/m)\).
The marking identity and \(\Lambda\ell=\ell\) give the
following maps in real torus coordinates:
\begin{equation}
 \mathsf A(\mathbf w,\sigma)
     =(\Lambda\mathbf w+\ell/m,\zeta_m\sigma),\qquad
 \mathsf A^{-1}(\mathbf w,\sigma)
     =(\Lambda^{-1}\mathbf w-\ell/m,\zeta_m^{-1}\sigma).
 \label{iv:k34:eq:finite-generator}
\end{equation}
Every integer power is
\(\mathsf A^j(\mathbf w,\sigma)
=(\Lambda^j\mathbf w+j\ell/m,\zeta_m^j\sigma)\).
For \(0<j<m\), its invariant suspension displacement
\(j\nu/m\) is nonintegral. This proves freeness over the
central root; the base rotation proves freeness elsewhere.
Its \(m\)-th power is translation by \(\ell\).
On the source-line cover this is the suspension power
\(\mathsf B^\nu\): the elliptic-period part of
\(\ell_0=e_\gamma-e_u\) is a period, and the integral
\(d\delta\) factor is \(e^{2\pi id}=1\).
Thus \(\mathsf A^m=\mathsf B^\nu\), with all scalar and
Cartier factors included.

The positive-root generator is the inverse of the clockwise
generator of \SeriesRef{night:P3F.29} with vector \(-\ell\).
Indeed that generator is
\((\Lambda^{-1}\mathbf w-\ell/m,\zeta_m^{-1}\sigma)\).
The identity on representatives therefore gives both maps
between their quotients. In the notation of the cap and origin
formulas \cref{iv:k85:eq:cap-overlap,iv:k85:eq:RP.10}, the
dictionary and its reverse are
\[
 (h,l,n_A,n_B,d_A,d_B,\mu,\epsilon)
       =(1,0,-\nu,0,-d,0,m,-\nu),\qquad
 (\nu,d,m)=(-n_A,-d_A,\mu).
\]
Here the second chart is the original type-II chart, described
below. The one-cap source and its extension are supplied by
\SeriesRef{night:P3F.29} and \SeriesRef{night:P3F.32} with
this explicit inverse-generator comparison.

\item\leavevmode\textbf{The logarithmic overlap and the parameter.}
Write \(\psi\) for the ordinary logarithmic source-line
coordinate and \(\beth\) for the cap coordinate. Their map
and inverse, using the period map just defined, are
\begin{equation}
 \beth=\psi+\frac{\log\sigma}{2\pi i}\Pi_\sigma\ell,
 \qquad
 \psi=\beth-\frac{\log\sigma}{2\pi i}\Pi_\sigma\ell.
 \label{iv:k34:eq:finite-overlap}
\end{equation}
The positive root cut increases the logarithm by \(1/m\)
and gives exactly \eqref{iv:k34:eq:finite-generator}.
An integral logarithm change adds the corresponding full
period. The \(d\delta\) part multiplies a physical line
coefficient by \(\sigma^d\), with inverse \(\sigma^{-d}\);
the source translation and its Cartier comparison are the
\(\nu\ell_0\) part of the same displayed map.

The scalar parameter is \(\lambda=r^m\). On increasing
\(v=\log r/(2\pi i)\) by one, the suspension column of
\(\Pi_\sigma\ell\) changes by \(\nu m\delta\).
The change of \eqref{iv:k34:eq:finite-overlap} is consequently
\(\nu\log t\,\delta/(2\pi i)\).
Thus the forward ordinary arrow multiplies the line by
\(t^{-\nu}\), and the endpoint-to-initial arrow multiplies
it by \(t^\nu\). These two maps are reciprocal and commute
with the finite-root square just displayed. The integer
\(d\) has zero parameter difference.
At the cusp put \(q=1/t\). With the full primitive period
\(B_K=\exp(2\pi iK)\) in the origin calculation below,
the bounded forward endpoint is \(q^\nu B_K^{-\nu}\),
with inverse \(B_K^\nu q^{-\nu}\).
The positive weighted circle angle is \(\beta=-\nu y_B\),
where \(y_B\) is the coefficient of the suspension period.

\item\leavevmode\par \paragraph{The coordinate units and the type-II chart.}
Set \(T=t/(t-1)\), with inverse \(t=T/(T-1)\).
On a small disc about zero choose the nonvanishing root
\(f(t)^m=(t-1)^{-1}\) and its logarithm. The two root
coordinates and their inverse are
\begin{equation}
 z=\sigma f(t),\quad T=z^m,\qquad
 \sigma=z/f\bigl(z^m/(z^m-1)\bigr).
 \label{iv:k34:eq:root-unit}
\end{equation}
Their full logarithmic source-line comparison adds
\(\log f(t)\Pi_\sigma\ell/(2\pi i)\); its inverse
subtracts this vector. In the rooted Weierstrass equation
the corresponding coordinate factors are \(f^{-4k},f^{-6k}\),
with inverse factors \(f^{4k},f^{6k}\).
The physical-character coefficient is \(f^d\), with inverse
\(f^{-d}\). All these functions are nonzero on the whole
finite disc and are invariant under its root deck.
Thus replacing \(\sigma\) by \(z\) carries the entire
overlap and every root-cut factor.

At the type-II point let \(b=t-1\). The coordinate change
and inverse are
\[
 z=T^{-1}=b/(1+b),\qquad b=z/(1-z),\qquad t=1/(1-z).
\]
There is one root sheet, the root action is the identity,
and its logarithmic cap vector is zero. The source and its
line are pulled back by this base change, with \(x,y\)
unchanged. Its section is
\(G=((1-z)^{-2},(1-z)^{-2})\).
Use \(\upsilon=-x/y\) as a source coordinate near this
section. At \(z=0\), it is \(-1\), while the zero section
has \(\upsilon=0\). The Cartier ratio and reciprocal are
\[
 (\upsilon+1)/\upsilon,\qquad \upsilon/(\upsilon+1).
\]
These ratios are used on the overlapping Cartier neighborhoods
of \(G\) and \(O\), where \(\upsilon\) is their source
coordinate; the complementary neighborhoods use the original
source frames of \(\mathcal O(G-O)\). At the displayed zero
and pole those Cartier frames give the extension. They are
the terminal \(l=0\) ratio in
\cref{iv:k85:eq:cartier-ratios}, now on the original type-II
chart. Its source divisor and line are thereby specified.

\item\leavevmode\textbf{The two quotient solid tori.}\phantomsection
\label{iv:k34:part:solid-tori}
On the finite \(T\)-root write \(a=\arg z/(2\pi)\) and
\(\alpha=ma\). Define the cap angle and the outward angles by
\[
 \iota=y_B+\nu a,\qquad
 \varrho=-y_B,\qquad \varpi=-m\iota=m\varrho-\nu\alpha.
\]
The inverse is \(y_B=-\varrho\),
\(\iota=-\varpi/m\), and
\(\alpha=\nu(m\varrho-\varpi)\).
Write \(\mathcal L_d\) for the rooted Cartier line with
character \(d\), and \(\mathcal L_0\) for its zero-character
lift. The full affine formula gives
\(\mathsf A_d=\exp(2\pi id\delta/m)\mathsf A_0\).
Consequently the relative line
\(\operatorname{Hom}(\mathcal L_0,\mathcal L_d)\)
has root factor \(e^{2\pi id/m}\). Let \(W\) be its coefficient.
The evaluation map \(s\otimes a\mapsto a(s)\) identifies
\(\mathcal L_0\otimes\operatorname{Hom}(\mathcal L_0,\mathcal L_d)\)
with \(\mathcal L_d\); in a nonzero Cartier frame its inverse
is \(v\mapsto s\otimes(v/s)\). A change of frame cancels
between these two tensor factors. Thus the full source and
Cartier coefficient of \(\mathsf A_0\) is carried along
with the following relative character factor:
\[
 (z,\iota,\varpi,W)\longmapsto
 (\zeta_mz,\iota+\nu/m,\varpi-\nu,e^{2\pi id/m}W).
\]
The inverse uses the opposite increments, the reciprocal
relative factor and the full inverse zero-character Cartier map.
In the ordinary base and suspension circle basis, the boundary
map to the cap core sends \((j_1,j_2)\) to
\(-\nu j_1-mj_2\), by the formula for \(\varpi\).
Its integral kernel is generated by \((m,-\nu)\).
This is the filled ordinary meridian, with its circle
coefficients distinguished from the point angles.

On the ordinary annulus, with \(\alpha=\arg T/(2\pi)\), put
\begin{equation}
 \phi_1=\nu m\varrho-\alpha,\qquad \phi_2=\nu\varrho,
 \qquad
 \varrho=\nu\phi_2,\quad \alpha=m\phi_2-\phi_1.
 \label{iv:k34:eq:ordinary-phases}
\end{equation}
These are inverse integral circle-coordinate maps; their
determinant is \(\nu\). The weighted angle is
\(\beta=\nu\varrho\).
There are unique positive radii with
\(r_1^2+r_2^2=1\), \(r_2^m/r_1=|T|\): the function
\(r_2^m/(1-r_2^2)^{1/2}\) increases from zero to infinity.
Then \(z_j=r_j e^{2\pi i\phi_j}\) obey
\(T=z_2^m/z_1\).

The two extending maps are
\begin{equation}
\begin{aligned}
 T^{-1}=z:\quad &(z,u_\infty)\longmapsto
 (zR^m e^{2\pi i\nu m u_\infty},R e^{2\pi i\nu u_\infty}),
 &&R^2+|z|^2R^{2m}=1,\\
 T=z^m:\quad &(z,u_0)\longmapsto
 (R e^{2\pi i\nu u_0},zR^{1/m}e^{2\pi i\nu u_0/m}),
 &&R^2+|z|^2R^{2/m}=1.
\end{aligned}
 \label{iv:k34:eq:solid-torus-maps}
\end{equation}
Here \(u_\infty=\varrho\) on its overlap and
\(u_0=\varpi\) on the finite overlap, after
\eqref{iv:k34:eq:root-unit}. For the finite map the cut
\((z,u_0)\mapsto(\zeta_mz,u_0-\nu)\) changes the first
phase by \(-1\) and the second by \(1/m-1/m=0\).
For the other map the unit change \(u_\infty\mapsto
u_\infty+1\) changes the phases by the integers
\(\nu m,\nu\).
The inverse maps are
\[
 z=z_1/z_2^m,\quad R=|z_2|,\quad
 e^{2\pi i u_\infty}=(z_2/|z_2|)^\nu,
\]
and
\[
 R=|z_1|,\quad u_0=\nu\arg z_1/(2\pi),\quad
 z=z_2R^{-1/m}e^{-2\pi i\nu u_0/m}.
\]
A change of the latter argument lift gives exactly a power
of \((z,u_0)\mapsto(\zeta_mz,u_0-\nu)\).
The radius derivatives are
\(2R+2m|z|^2R^{2m-1}\) and
\(2R+(2/m)|z|^2R^{2/m-1}\), both positive.
Thus the implicit radii, maps and inverses are smooth at
both cores, where their respective nonzero coordinate has
modulus one. On the overlap their ratio is \(T\) and their
phases are exactly \eqref{iv:k34:eq:ordinary-phases}.

An integer sheet stabilizer obeys
\(\nu j_1+mj_2=0\); its exponents are
\((j_1,j_2)=(mj,-\nu j)\).
Its full source-line action is
\(\mathsf A^{mj}\mathsf B^{-\nu j}=1\) by the proved
norm identity. Reading a norm level and applying its inverse
word gives the inverse on the source-line sheet.
The finite-character frame and inverse are
\begin{equation}
 J=e^{2\pi i\nu d u_0/m}W,\qquad
 W=e^{-2\pi i\nu d u_0/m}J.
 \label{iv:k34:eq:finite-character}
\end{equation}
The root cut contributes the factors
\(e^{-2\pi id/m}\) and \(e^{2\pi id/m}\), whose product
is one. These frame maps extend over the core; their
Cartier and coordinate-unit factors are the full factors
in \eqref{iv:k34:eq:finite-overlap} and
\eqref{iv:k34:eq:root-unit}.

\item\leavevmode\textbf{The complex page and its rooted source.}\phantomsection
\label{iv:k34:part:source-page}
Fix a regular \(\tau\notin\{0,1,\infty\}\). The page is
\[
 \eta^m-\tau\xi=1,\qquad T=\tau+\xi^{-1}.
\]
Its weighted radial map is
\((\xi,\eta)\mapsto(z_1,z_2)=(\rho^m\xi,\rho\eta)\),
where \(\rho^{2m}|\xi|^2+\rho^2|\eta|^2=1\).
The left side is strictly increasing for \(\rho>0\),
since \((\xi,\eta)\ne(0,0)\); it runs from zero to infinity.
Write \(P=z_2^m-\tau z_1\). On the positive page
\(P=\rho^m>0\), and its inverse is
\begin{equation}
 (\xi,\eta)=(z_1/P,z_2/P^{1/m}).
 \label{iv:k34:eq:page-inverse}
\end{equation}
The positive real root is unique. Substitution in both
directions proves the inverse identities and retains the
complex orientation.

The original base coordinate and its inverse as a function
of \(\eta^m\) are
\[
 t=\frac{\tau\eta^m}{(\tau-1)\eta^m+1},\qquad
 \eta^m=\frac{t}{\tau-(\tau-1)t}.
\]
Choose \(c^m=-(\tau-1)\), set \(\zeta=c\eta\), and put
\(t_b=\tau/(\tau-1)\). Then
\begin{equation}
 t=\frac{t_b\zeta^m}{\zeta^m-1},\qquad
 \zeta^m=\frac{t}{t-t_b},\qquad \eta=c^{-1}\zeta.
 \label{iv:k34:eq:page-cover}
\end{equation}
Its compact base is the \(\zeta\)-sphere. It has one
point of index \(m\) over zero and one over \(t_b\).
Over the type-II value \(t=1\), the equation is
\(\zeta^m=1/(1-t_b)\); its \(m\) roots are nonzero and
simple because \(t_b\ne1\). This also gives degree \(m\)
and genus zero directly.

Near \(\zeta=0\), choose the root
\(u(\zeta)^m=t_b/(\zeta^m-1)\). The finite source-root
map and inverse are
\[
 \sigma=u(\zeta)\zeta,\qquad
 \zeta=\sigma j(\sigma),\qquad
 j(\sigma)^m=(\sigma^m-t_b)^{-1}.
\]
The inverse root is chosen by
\(j(u(\zeta)\zeta)=u(\zeta)^{-1}\).
Substitution of \eqref{iv:k34:eq:page-cover} proves both
compositions. The roots are nonzero on their small discs;
their inverse derivatives at zero are reciprocal nonzero
constants. The coordinate-unit and line factors, including
\(u^d\) and \(u^{-d}\), follow from the logarithmic map
\eqref{iv:k34:eq:finite-overlap} in both directions.
Replacing the constant root \(c\) by \(\zeta_m^jc\)
changes \(\zeta\) by \(\zeta_m^j\) and carries the source
and physical line by the full word \(\mathsf A^j\);
the inverse uses \(\mathsf A^{-j}\).
Selection of the zero norm level gives the sectioned page
source and the line \(\mathcal O(G'_m-O'_m)\).
For the relative character \(d\), let \(W\) be its
finite-root coefficient and \(V\) its exterior coefficient.
The overlap and its inverse are
\[
 V=\sigma^{-d}W,\qquad W=\sigma^dV.
\]
The positive root cut multiplies \(\sigma\) by \(\zeta_m\)
and \(W\) by \(\zeta_m^d\), so \(V\) is invariant.
The corresponding frames obey
\(e_{\rm in}=\sigma^{-d}e_{\rm out}\), with reciprocal
transition \(e_{\rm out}=\sigma^de_{\rm in}\). Thus the line is
\(\mathcal O(G'_m-O'_m)\otimes\mathcal O(dF_0)\),
where \(F_0\) is the smooth finite-end fibre. The clockwise
character in \SeriesRef{night:P3F.32} is \(-d\) under
the inverse-generator dictionary, giving this same twist.
Its square agrees with the zero-character square because
\(F_0^2=(G'_m-O'_m)\mathbin\cdot F_0=0\).
The full zero-character Cartier comparison is carried by
the evaluation map above. Every other level is recovered
by its full source-line power of \(\mathsf A\).

\item\leavevmode\par \paragraph{The plus-origin square.}\phantomsection
\label{iv:k34:part:origin-square}

Let \(\Pi_0\) be the source period map at the based
parameter \(v\). In the based marking of
\SeriesRef{night:P3F.32}, its period \(-\Pi_0(e_u)\)
is the supplier's \(u_*\), and \(\gamma_B=\Pi_0(e_\gamma)\).
The complete unit functions of \SeriesRef{night:P3F.31}
give
\[
 -\Pi_0(e_u)=(2s,s)^t+
       \frac1{2\pi i}\binom{\log a_{\rm un}}{\log b_{\rm un}},\qquad
 \gamma_B=(-3s,-s+mv)^t+
       \frac1{2\pi i}\binom{\log c_{\rm un}}{\log d_0},
\]
\[
 \mathcal D=\frac1{2\pi i}
 \binom{3\log a_{\rm un}+2\log c_{\rm un}}
       {3\log b_{\rm un}+2\log d_0}.
\]
The chosen first two logarithms are exactly \(2\pi i\)
times the two components of the supplier's \(U_*\),
and the last two those of its \(C\). Thus their based
integral branch constants are included. In particular,
\(e^{2\pi i\mathcal D_1}=a_{\rm un}^3c_{\rm un}^2\)
and \(e^{2\pi i\mathcal D_2}=b_{\rm un}^3d_0^2\).
The complete period change is
\begin{equation}\label{iv:k34:eq:OC.3}
\begin{gathered}
 H=\Pi_0(e_u)-\gamma_B,\quad K=-3\Pi_0(e_u)+2\gamma_B
       =\mathcal D+(s+2mv)\delta,\\
 -\Pi_0(e_u)=2H+K,\quad\gamma_B=-3H-K,\qquad
 s=\frac{\log q}{2\pi i},\quad v=\frac{\log r}{2\pi i}.
\end{gathered}
\end{equation}
The two integral matrices have determinant one and are
mutual inverses. The valuation columns of
\(-\Pi_0(e_u),\gamma_B\) are \((2,1),(-3,-1)\);
those of \(H,K\) are \((1,0),(0,1)\).
In particular, \(K\) is a primitive period. The two
logarithmic products, at the same underlying
logarithmic source point, have plus origins
\begin{equation}\label{iv:k34:eq:OC.4}
\begin{aligned}
 \xi_{\rm ord}&=\zeta-\frac{\nu s\mathcal D}{2m}
                  -\frac{\nu s^2}{4m}\delta-\nu sv\delta,\\
 \xi_{\rm cusp}&=\zeta+\nu v\mathcal D+\nu mv(v-1)\delta .
\end{aligned}
\end{equation}
Their ordinary-to-cusp translation adds
\[
 \frac{\nu(s+2mv)\mathcal D}{2m}
 +\left(\frac{\nu(s+2mv)^2}{4m}-\nu mv\right)\delta;
\]
the inverse subtracts this entire vector. In multiplicative
coordinates, these maps use the exponentials of its two
components and their reciprocals at the recovered base
value \(q\), which they fix. The finite root coordinate
\(\sigma\) remains the one in
\eqref{iv:k34:eq:finite-overlap}.
Put \(L=K-s\delta=\mathcal D+2mv\delta\). At a fixed
logarithmic source point, subtraction gives
\[
 \xi_{\rm ord}(v+1)-\xi_{\rm ord}(v)=-\nu s\delta,
 \qquad \xi_{\rm cusp}(v+1)-\xi_{\rm cusp}(v)=\nu L.
\]
Thus the ordinary endpoint-to-initial arrow multiplies
the physical line by \(q^{-\nu}=t^\nu\); its forward
inverse multiplies by \(q^\nu\). These are the full arrows
from \eqref{iv:k34:eq:finite-overlap}.

For a real increment \(\vartheta\), the product difference is
\[
 (\xi_{\rm cusp}-\xi_{\rm ord})(v+\vartheta)
 -(\xi_{\rm cusp}-\xi_{\rm ord})(v)
   =\nu\vartheta K+\nu m\vartheta(\vartheta-1)\delta.
\]
The bounded forward arrow consequently is
\begin{equation}\label{iv:k34:eq:OC.5}
\begin{aligned}
 E_{{\rm b},\vartheta}(v)
 &=\exp 2\pi i\{-\nu\vartheta L(v)
                  -\nu m\vartheta(\vartheta-1)\delta\},\\
 E_{{\rm b},\vartheta}(v)^{-1}
 &=\exp 2\pi i\{\nu\vartheta L(v)
                  +\nu m\vartheta(\vartheta-1)\delta\}.
\end{aligned}
\end{equation}
It equals the ordinary forward factor \(q^{\nu\vartheta}\)
composed with the inverse product difference. A change
\(s\mapsto s+j\) multiplies the ordinary forward factor
and the product-difference factor by
\(e^{2\pi i\nu j\vartheta\delta}\); the inverse of the
latter acquires the reciprocal. Their composite is
therefore unchanged. On the degree-\(2m\) root cover of \(q\),
represented by \(q=e^{2\pi is}\) and \(s\) modulo \(2m\),
the full root-cut difference is
\[
 (\xi_{\rm cusp}-\xi_{\rm ord})(s+2m,v)
 -(\xi_{\rm cusp}-\xi_{\rm ord})(s,v)=\nu K+\nu m\delta.
\]
Its inverse subtracts that same integral period. On the
ordinary physical line the positive full root-loop gauge
is \(e^{2\pi i(2m\nu)\vartheta}\), with reciprocal
\(e^{-2\pi i(2m\nu)\vartheta}\), by the full directed
chart maps of \SeriesRef{night:P3F.27}.

For real increments \(\vartheta,\varsigma\) on the
logarithmic parameter cover, the following identities hold.
Since
\(L(v+\vartheta)=L(v)+2m\vartheta\delta\),
\begin{equation}\label{iv:k34:eq:origin-cocycle}
 E_{{\rm b},\vartheta+\varsigma}(v)
  =E_{{\rm b},\varsigma}(v+\vartheta)
     E_{{\rm b},\vartheta}(v),\qquad
 E_{{\rm b},\vartheta+\varsigma}(v)^{-1}
  =E_{{\rm b},\vartheta}(v)^{-1}
     E_{{\rm b},\varsigma}(v+\vartheta)^{-1}.
\end{equation}
At one turn, for \(B_K=\exp(2\pi iK)\),
\[
 E_{{\rm b},1}=q^\nu B_K^{-\nu},\qquad
 E_{{\rm b},1}^{-1}=B_K^\nu q^{-\nu}.
\]

For clarity, the two coefficient functions of
\eqref{iv:k34:eq:OC.5} are
\[
 e^{-2\pi i\nu\vartheta\mathcal D_1(q)},\qquad
 e^{-2\pi i\nu\{\vartheta(\mathcal D_2(q)+2mv)
                    +m\vartheta(\vartheta-1)\}}.
\]
Their complete logarithms and reciprocals are fixed by this
formula. On the positive fan, the homogeneous action with
these source and line coefficients is
\begin{equation}\label{iv:k34:eq:OC.6}
\begin{split}
 (z_0,z_4,z_1,z_2)\longmapsto\bigl(&
 e^{2\pi i\nu\vartheta\mathcal D_1}z_0,z_4,\\
 &e^{2\pi i\nu\{\vartheta(\mathcal D_2+2mv-\mathcal D_1)
                   +m\vartheta(\vartheta-1)\}}z_1,\\
 &e^{-2\pi i\nu\{\vartheta(\mathcal D_2+2mv)
                   +m\vartheta(\vartheta-1)\}}z_2\bigr).
\end{split}
\end{equation}
The inverse changes every exponent's sign and evaluates
at the recovered \(q=z_0z_4z_1z_2\). This product is unchanged.
The homogeneous quotient has weights \((1,1,-1,-1)\).
On \(z_0\ne0\) its coordinates are
\[
 Z=z_4/z_0,\quad A=z_0z_1,\quad B=z_0z_2,\quad V=ZB=z_4z_2;
\]
on \(z_4\ne0\) they are
\((Z^{-1},ZA,ZB)\). Representatives \((1,Z,A,B)\) and
\((Z^{-1},1,ZA,ZB)\) are inverse charts up to precisely
this homogeneous action. Dividing the transformed \(z_4\)
by the transformed \(z_0\), and multiplying the transformed
coordinates as in the displayed chart map, gives
\[
\begin{split}
 (Z,A,B)\longmapsto\bigl(&e^{-2\pi i\nu\vartheta\mathcal D_1}Z,\\
 &e^{2\pi i\nu\{\vartheta(\mathcal D_2+2mv)
                   +m\vartheta(\vartheta-1)\}}A,\\
 &e^{-2\pi i\nu\{\vartheta(\mathcal D_2+2mv-\mathcal D_1)
                   +m\vartheta(\vartheta-1)\}}B\bigr).
\end{split}
\]
This is the full dictionary between
\eqref{iv:k34:eq:OC.5} and \eqref{iv:k34:eq:OC.6};
reciprocal factors give both inverse chart maps. The
physical weights in the ordered
affine coordinates \((A,B,Z)\) are \((-1,+1,0)\).
Every coefficient in \eqref{iv:k34:eq:OC.6} is a unit at
\(q=0\); these character maps agree on faces and with
the complete cusp period arrows. On the ordinary/cusp
overlap the full coordinate change is
\eqref{iv:k34:eq:OC.4}. Use the original ordinary charts
outside this cusp and conjugate each overlap transition
by the displayed source maps; the inverse conjugations
restore the original transitions. The triple-overlap
identities follow by cancellation of these maps and their
inverses. On the finite annulus the ordinary chart attaches
by \eqref{iv:k34:eq:finite-overlap}; its complete closing
and scalar chart conjugations are given in
\eqref{iv:k34:eq:origin-cap-seam}. These ordinary charts
and full attachments give the finite-core source maps.

\paragraph{The moving period and its quotient transport.}\phantomsection
\label{iv:k34:part:period-transport}
At parameter \(v_\vartheta=v+\vartheta\), write
\[
 K_\vartheta=K_0+2m\vartheta\delta,\quad
 L_\vartheta=K_\vartheta-s\delta,\quad
 \lambda_\vartheta=\lambda_0e^{2\pi im\vartheta},\quad\lambda_0=r^m.
\]
The full period map \(\Pi_\vartheta\), viewed as an
invertible real map \(\mathbb R^4\to\mathbb C^2\), has
\(\gamma_\vartheta=\gamma_0+m\vartheta\delta\), with
\(-\Pi_\vartheta(e_u),w,\delta\) fixed. The marked parameter map and inverse are
\begin{equation}\label{iv:k34:eq:moving-period-map}
 \Pi_{\vartheta'}\Pi_\vartheta^{-1},\qquad
 \Pi_\vartheta\Pi_{\vartheta'}^{-1}.
\end{equation}
For a source lift with suspension coordinate \(y_B\),
its line factor is \(e^{2\pi im(\vartheta'-\vartheta)y_B}\);
the inverse recovers \(y_B\) by the displayed period inverse
and multiplies by the reciprocal. Increasing \(y_B\) by
one gives exactly the factor
\(e^{2\pi im(\vartheta'-\vartheta)}\) of the target
suspension. Thus both maps descend between their indicated
source-line quotients. At a whole turn the integral
marking is \(S_\gamma=I+m e_\delta e_\gamma^t\), with
inverse \(I-m e_\delta e_\gamma^t\).

Define the scalar units by
\(U_K=e^{2\pi i\mathcal D_1}\),
\(W_K=e^{2\pi i\mathcal D_2}\). The full logarithms of
\(U_K\) and \(W_K\lambda_\vartheta^2\), used in their
powers, are respectively \(2\pi i\mathcal D_1\) and
\(2\pi i(\mathcal D_2+2m(v+\vartheta))\). Then
\[
 B_{K,\vartheta}(Z,V)=(U_KZ,qW_K\lambda_\vartheta^2V),\qquad
 D_{a,\vartheta}(Z,V)
   =(U_K^aZ,(W_K\lambda_\vartheta^2)^aV).
\]
Their inverses divide by their complete coefficients at
the recovered \(q\). On the positive chart they give
\[
 \widetilde D_{a,\vartheta}(Z,A,B)
 =(U_K^aZ,(W_K\lambda_\vartheta^2)^{-a}A,
                 (W_K\lambda_\vartheta^2/U_K)^aB),\qquad
 \widetilde D_{a,\vartheta}^{-1}=\widetilde D_{-a,\vartheta}.
\]
The second chart is \((Z^{-1},\allowbreak ZA,\allowbreak ZB)\), so its coefficient
triple is \((U_K^{-a},\allowbreak (U_K/(W_K\lambda_\vartheta^2))^a,\allowbreak 
(W_K\lambda_\vartheta^2)^a)\). Substitution verifies both
overlap squares and both inverse compositions, including
\(A=\allowbreak B=\allowbreak 0\). All these maps preserve \(q=\allowbreak ZAB\).

For example the full differential of the first two coordinates is
\begin{equation}\label{iv:k34:eq:full-cox-derivative}
\begin{aligned}
 dZ'={}&U_K^a\{dZ+2\pi i aZ\mathcal D'_1(q)dq
                          +2\pi iZ\mathcal D_1(q)da\},\\
 dA'={}&(W_K\lambda_\vartheta^2)^{-a}
 \{dA-2\pi i aA\mathcal D'_2(q)dq
       -2\pi iA(\mathcal D_2+2m(v+\vartheta))da
       -4\pi i maA\,d\vartheta\}.
\end{aligned}
\end{equation}
The third is
\[
 dB'=(W_K\lambda_\vartheta^2/U_K)^a
 \{dB+2\pi i aB(\mathcal D'_2-\mathcal D'_1)dq
 +2\pi iB(\mathcal D_2+2m(v+\vartheta)-\mathcal D_1)da
 +4\pi i maB\,d\vartheta\}.
\]
Here the based \(v\) is fixed; an independently varying
\(v\) adds the same last term with \(dv\) in each formula.
Differentiating the reciprocal maps gives the inverse
full derivative at the recovered point. At \(A=B=0\),
\(dq=AB\,dZ+ZB\,dA+ZA\,dB=0\); this explains precisely
why the normal-linear coefficients are their restrictions
at \(q=0\), while the full source maps keep all higher terms.

The same bounded arrow has two expressions:
\[
 E_{{\rm b},\vartheta}
 =D_{-\nu\vartheta,0}e^{-2\pi i\nu m\vartheta(\vartheta-1)\delta}
 =D_{-\nu\vartheta,\vartheta}
                    e^{2\pi i\nu m\vartheta(\vartheta+1)\delta}.
\]
The identity is \(L_\vartheta-L_0=2m\vartheta\delta\).
Each quadratic factor is one at \(\vartheta=0,1\), and
its entire parameter dependence remains in this equation.

The full height-cover unit straightening at this parameter is
\[
 S_\vartheta(Z,V,\kappa)
   =(U_K^{-\kappa}Z,
     (W_K\lambda_\vartheta^2)^{-\kappa}V,\kappa),
\]
with inverse using the two positive exponents.
It conjugates \(B_{K,\vartheta}\) to
\((Z',V',\kappa)\mapsto(Z',qV',\kappa+1)\).
Choose the invariant height one-form \(\omega_K\) in the
\(K\)-positive direction. In the node coordinate
\(\mu=|B|^2-|A|^2\), this is the direction opposite to
increasing \(\mu\): the \(K\) contraction decreases
\(\log|V|\), and \(\partial\mu/\partial\log|V|>0\).
Thus locally \(\omega_K=-c_\mu\,d\mu\), \(c_\mu>0\),
on a fixed transverse height leaf. The adjacent height
charts have positive transition derivative, so the signs
agree. Put
\[
 T_K=\int_p^{B_{K,\vartheta}p}\omega_K>0,\qquad
 \kappa(p)=\int_{p_0}^p\omega_K/T_K .
\]
The orbit-height flow of \SeriesRef{night:P3F.31} is
\[
 R_{a,\vartheta}^K(p)=\kappa^{-1}(\kappa(p)+a),
 \qquad (R_{a,\vartheta}^K)^{-1}=R_{-a,\vartheta}^K ,
\]
with the base and transverse coordinates retained.
The marked regular collar uses the full \(K_\vartheta\)
coefficient. On its height cover \(R_{1,\vartheta}^K\)
is the full period \(B_{K,\vartheta}\); on the orbit
quotient it has period one. Choose its defining one-form
smoothly on the parameter circle: a partition of unity
combines positive height forms, with the prescribed collar
kept fixed, and the positive period integral gives the
displayed normalization. Pull it back to the parameter
cover. After the integral marking \(S_\gamma\), it obeys
\(R^K_{a,\vartheta+1}=R^K_{a,\vartheta}\) on the full
marked height covers. The period is the same map because
\(B_{K,\vartheta+1}=B_{K,\vartheta}\), including its units.
These equalities hold on open parameter collars.

This \(R^K\) is an orbit comparison. Its target source
and line charts must be transported with it. We now
give that transport explicitly, including at the node.
For the source chart use
\[
 \pi_0(A,B,Z)=\bigl(Z,Q=2AB,\mu=|B|^2-|A|^2\bigr).
\]
At a fixed \(a,\vartheta\), define the target chart
\(X_\vartheta[a]\) to have the same complex coordinates
\((A_a,B_a,Z_a)\), the same physical weights, and quotient
map
\[
 \pi_{a,\vartheta}(A_a,B_a,Z_a)
       =R_{a,\vartheta}^K\bigl(\pi_0(A_a,B_a,Z_a)\bigr).
\]
An integral change of the height-cover chart by one
uses the full source period \(B_{K,\vartheta}\); the
reverse change uses \(B_{K,\vartheta}^{-1}\). In particular,
the map identifying target charts with indices \(a+1\)
and \(a\) carries the coefficient \(qW_K\lambda_\vartheta^2\)
and its reciprocal on the physical line. This is the
source marking of the period-one orbit height flow.
The source map and inverse on the real height cover are
\[
 \widetilde R_{a,\vartheta}(A,B,Z)=(A,B,Z)
             \quad\hbox{in }X_\vartheta[a],\qquad
 \widetilde R_{a,\vartheta}^{-1}(A_a,B_a,Z_a)
             =(A_a,B_a,Z_a)\quad\hbox{in }X_\vartheta[0].
\]
Their quotient square, with its reciprocal, is
\begin{equation}\label{iv:k34:eq:transported-quotient}
 \pi_{a,\vartheta}\widetilde R_{a,\vartheta}
  =R^K_{a,\vartheta}\pi_0,\qquad
 \pi_0\widetilde R_{a,\vartheta}^{-1}
  =R^K_{-a,\vartheta}\pi_{a,\vartheta}.
\end{equation}
The target fixed orbit is
\(F_{a,\vartheta}=R_{a,\vartheta}^K(F)\).
It is represented by \(A_a=B_a=0\), so the displayed
equivariant map preserves the fixed points with these
source and target markings.

The inverse quotient map is explicit: first apply
\(R_{-a,\vartheta}^K\), obtaining \((Z,Q,\mu)\), and then
use
\[
 |B|^2=\frac{\sqrt{\mu^2+|Q|^2}+\mu}{2},\qquad
 |A|^2=\frac{\sqrt{\mu^2+|Q|^2}-\mu}{2},\qquad AB=Q/2.
\]
These determine exactly one physical-circle orbit,
including the orbit \(A=B=0\). The other Cox chart has
\((A_1,B_1,Z_1)=(ZA,ZB,Z^{-1})\); its target transition
is this same full formula. Hence the maps and inverses
agree on the entire source atlas. The quotient smooth
structure in the target is defined
by these transported Hopf charts. Their transition is
\(R^K_{a,\vartheta}\pi_1\pi_0^{-1}R^K_{-a,\vartheta}\)
on the corresponding orbit overlap, with inverse obtained
by exchanging the charts. Thus the full transported
orbit maps, including their fixed locus, are smooth.

On the free part, the transported principal circle bundle
is \((R_{-a,\vartheta}^K)^*P_\vartheta\).
Its map is
\[
 p\longmapsto(R_{a,\vartheta}^K\pi_0(p),p),\qquad
 (y,p)\longmapsto p .
\]
On the associated nonzero line the map and inverse are
\[
 [p,z]\longmapsto[(R_{a,\vartheta}^K\pi_0(p),p),z],
 \qquad [(y,p),z]\longmapsto[p,z].
\]
They preserve every scalar coefficient in its transported
frame. On the dense Cox torus \(V=ZB\), the coefficient
remains \(V\); after composing with \(\widetilde D\) it
is multiplied by precisely its displayed full factor.
Thus the line comparison includes the source
map and its full coefficient.

Choose a tubular embedding
\(\Psi_0:F\times D^3\to Y_\vartheta\), in its specified
normal frame. Its transported embedding and inverse are
\begin{equation}\label{iv:k34:eq:transported-tube}
 \Psi_{a,\vartheta}(y,w)
       =R_{a,\vartheta}^K\bigl(\Psi_0(y,w)\bigr),\qquad
 \Psi_{a,\vartheta}^{-1}
       =\Psi_0^{-1}R_{-a,\vartheta}^K .
\end{equation}
The target fixed locus is
\(\Psi_{a,\vartheta}(F,0)=R_{a,\vartheta}^K(F)\).
On the complete normal ball the Hopf quotient is
\(\Psi_{a,\vartheta}(y,\operatorname{Hopf}(A,B))\);
the original quotient is
\(\Psi_0(y,\operatorname{Hopf}(A,B))\).
Thus the identity spinor-coordinate map and its inverse
give their full nonlinear quotient square.

The induced target normal-bundle frame at its zero
section is \(E_{a,\vartheta}=DR_{a,\vartheta}^K E_0\),
with inverse \(E_0^{-1}DR_{-a,\vartheta}^K\).
This is the derivative of the complete tubular embedding
just displayed. In that normal-bundle frame the spinor
map is the identity on \((A,B)\), and its infinitesimal
normal Hopf map is the original one followed by the
induced \(DR_{a,\vartheta}^K\).
Every target transition is the original full transition
composed with \(R_{-a,\vartheta}^K\), and its reciprocal
is the inverse.
On the inner normal ball and the outer
\(D^3\times S^1\) cap, retain the spinor and circle
coordinates in these transported tubular charts.
The inverse uses \(\Psi_0^{-1}R_{-a,\vartheta}^K\)
and the inverse frame. Hence the nonlinear quotient,
the induced normal bundle, and the associated-line
cap maps commute on their entire domains.

\paragraph{The complete parameter seam.}
Use \(a=-\nu\vartheta\), and keep the physical-circle map
\[
 Q_\vartheta^+=e^{2\pi i\nu m\vartheta(\vartheta+1)\delta}.
\]
On the cut family the source comparison is
\[
 \widetilde\varepsilon_\vartheta
   =\widetilde R_{-\nu\vartheta,\vartheta}
                         \widetilde D_{\nu\vartheta,\vartheta},\qquad
 \widetilde\varepsilon_\vartheta^{-1}
   =\widetilde D_{-\nu\vartheta,\vartheta}
                         \widetilde R_{-\nu\vartheta,\vartheta}^{-1}.
\]
These are arrows between the parameter-indexed source
charts already specified. The quotient map is
\(\varepsilon_\vartheta=R^K_{-\nu\vartheta,\vartheta}D_{\nu\vartheta,\vartheta}\)
on the regular collar. On the whole source and its line,
\[
 \widetilde\varepsilon_\vartheta E_{{\rm b},\vartheta}
       =\widetilde R_{-\nu\vartheta,\vartheta}Q_\vartheta^+.
\]
The source-cover period \(B_{K,\vartheta}\) commutes with
\(D_{a,\vartheta}\) and with its deck-equivariant height
flow. On advancing the parameter by one, its continued
logarithm gives
\[
 D_{\nu(\vartheta+1),\vartheta+1}
 =D_{\nu\vartheta,\vartheta}D_{\nu,\vartheta}
     e^{4\pi i\nu m\vartheta\delta},\qquad
 R^K_{-\nu(\vartheta+1),\vartheta+1}
 =R^K_{-\nu\vartheta,\vartheta}B_{K,\vartheta}^{-\nu}.
\]
The integral exponential in these identities is
\(e^{4\pi i\nu m\delta}=1\), since \(m\) and \(\nu\)
are integers and \(\delta\) is the physical circle period.
Since \(B_{K,\vartheta}^{-\nu}D_{\nu,\vartheta}=q^{-\nu}\),
\begin{equation}\label{iv:k34:eq:origin-whole-seam}
\begin{gathered}
 \widetilde\varepsilon_{\vartheta+1}
  =\widetilde\varepsilon_\vartheta q^{-\nu}e^{4\pi i\nu m\vartheta\delta},
 \qquad Q_{\vartheta+1}^+(Q_\vartheta^+)^{-1}
       =e^{4\pi i\nu m\vartheta\delta},\\
 \widetilde\varepsilon_{\vartheta+1}(Q_{\vartheta+1}^+)^{-1}
  =\widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}q^{-\nu},\\
 \bigl(\widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}\bigr)^{-1}
   =Q_\vartheta^+\widetilde\varepsilon_\vartheta^{-1}.
\end{gathered}
\end{equation}
All coefficient functions are evaluated at the recovered
base point; each factor here preserves \(q\). The full
chart comparison also satisfies
\[
 \widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}
                  E_{{\rm b},\vartheta}
     =\widetilde R_{-\nu\vartheta,\vartheta}.
\]
The physical scalar commutes with the equivariant source
maps. It has line coefficient
\(e^{2\pi i\nu m\vartheta(\vartheta+1)}\), reciprocal
coefficient in its inverse, and full affine Cox triple
\((1,e^{-2\pi i\nu m\vartheta(\vartheta+1)},
       e^{2\pi i\nu m\vartheta(\vartheta+1)})\)
in the order \((Z,A,B)\). At real \(\vartheta\) this map
fixes \((Z,2AB,|B|^2-|A|^2)\) exactly, and hence fixes
every quotient derivative in the transported Hopf charts.
Its source and physical-line coefficient remain present.

Let \(\Phi_v\) be the full ordinary-to-finite-cap map of
\eqref{iv:k34:eq:finite-overlap}, including its character
and Cartier coefficients, and put \(H^-_v=\Phi_v^{-1}\).
The cap scalar and inverse are
\[
 \Phi_vQ_\vartheta^+\Phi_v^{-1},\qquad
 \Phi_v(Q_\vartheta^+)^{-1}\Phi_v^{-1}.
\]
The ordinary closing satisfies the full parameter identity
\(\Phi_{v+1}=\Phi_v q^{-\nu}\): the change of the cap
logarithm is \(\nu\log t\,\delta/(2\pi i)\), so the
ordinary line coefficient is \(t^\nu=q^{-\nu}\).
The logarithmic formula holds for \(v\) on an open collar,
including all of its derivatives and both root cuts.
Consequently
\begin{equation}\label{iv:k34:eq:origin-cap-seam}
 \Phi_v\widetilde\varepsilon_1=\Phi_{v+1},\qquad
 \widetilde\varepsilon_1^{-1}\Phi_v^{-1}=\Phi_{v+1}^{-1},\qquad
 \widetilde\varepsilon_1H^-_{v+1}=H^-_v,
 \quad\widetilde\varepsilon_1=q^{-\nu}.
\end{equation}
Here \(Q_0^+=Q_1^+=1\), with its entire collar ratio kept
in \eqref{iv:k34:eq:origin-whole-seam}. At the cusp, the monomial arrow \((Z,V,q)\mapsto
(Z,q^{-\nu}V,q)\) has lattice map
\((i,j,1)\mapsto(i,j-\nu,1)\), with inverse vertical
translation by \(\nu\). It preserves both positive
triangle types. Pullback of each target monomial character
along that lattice isomorphism, and its inverse, therefore
gives reciprocal maps on every corresponding entire fan
chart, including its zero-coordinate strata. At the type-II
chart \(t^\nu\) is its nonzero line unit. These identities
therefore glue the source, its physical line and every
finite-cap chart smoothly with the given closing. Their
inverse identities glue the reciprocal maps. The all-jet
assertion follows by differentiating the open-collar
identities, with the integral marking \(S_\gamma\).

In the interval-dependent normal comparison, write
\(\mathcal R_\vartheta=R^K_{-\nu\vartheta,\vartheta}\) and
\(\dot{\mathcal R}_\vartheta=(\partial_\vartheta-\nu\partial_a)
R^K_{a,\vartheta}|_{a=-\nu\vartheta}\). Its derivative
is the full block map
\begin{equation}\label{iv:k34:eq:origin-derivative}
 \begin{pmatrix}DR_{a,\vartheta}^K&
                 \dot{\mathcal R}_\vartheta\\0&1
 \end{pmatrix},
 \qquad
 \begin{pmatrix}(DR_{a,\vartheta}^K)^{-1}&
 -(DR_{a,\vartheta}^K)^{-1}
                  \dot{\mathcal R}_\vartheta\\0&1
 \end{pmatrix}.
\end{equation}
At \(y=R^K_{a,\vartheta}(p)\), the inverse spatial
block is
\(D(R^K_{a,\vartheta})^{-1}|_y=(DR^K_{a,\vartheta}|_p)^{-1}\);
its parameter block is
\(-(DR^K_{a,\vartheta}|_p)^{-1}\dot{\mathcal R}_\vartheta(p)\).
Matrix multiplication and
the chain rule give both identity compositions. The
outgoing normal clutch and its Spin endpoint use these
full derivatives. The scalar chart change in
\eqref{iv:k34:eq:origin-whole-seam} has the identity
quotient derivative, so this is also its orbit-normal block.
The resulting transported compression has
\(\kappa=g-\nu\vartheta\), with its moving fixed orbit,
normal cap and the complete seam just described.

\item\leavevmode\par \paragraph{The mixed boundary map.}\phantomsection
\label{iv:k34:part:mixed-boundary}
Let \((x,y_B)\) be point angles of \((-\Pi_0(e_u),\gamma_B)\), and
\((h_0,\kappa)\) those of \((H,K)\). The complete
coordinate maps are
\begin{equation}\label{iv:k34:eq:OC.7}
 \binom{h_0}{\kappa}=\begin{pmatrix}2&-3\\1&-1\end{pmatrix}
          \binom{x}{y_B},\qquad
 \binom{x}{y_B}=\begin{pmatrix}-1&3\\-1&2\end{pmatrix}
          \binom{h_0}{\kappa}.
\end{equation}
The incoming compression graph is \(\kappa=g(h_0,w)\).
The transported height is \(\kappa=g-\nu\vartheta\).
The positive weighted angle from
\eqref{iv:k34:eq:ordinary-phases} is \(\beta=-\nu y_B\).
Hence
\begin{equation}\label{iv:k34:eq:OC.8}
 \vartheta=-\nu(\kappa-g),\quad\beta=-\nu y_B,
 \qquad \kappa=g-\nu\vartheta,\quad y_B=-\nu\beta.
\end{equation}
The mixed map and inverse, with \(w\) unchanged, are
\begin{equation}\label{iv:k34:eq:OC.9}
\begin{aligned}
 h_0&=2x+3\nu\beta,&
 \vartheta&=-\nu x-\beta+\nu g(h_0,w),\\
 x&=-h_0-3\nu\vartheta+3g(h_0,w),&
 \beta&=\nu h_0+2\vartheta-2\nu g(h_0,w).
\end{aligned}
\end{equation}
For the circle in radians, \(\theta=2\pi\vartheta\),
with inverse \(\vartheta=\theta/(2\pi)\), so in particular
\(\beta=\nu(h_0-2g)+\theta/\pi\).
The linear matrix \(\left(\begin{smallmatrix}2&3\nu\\-\nu&-1\end{smallmatrix}\right)\)
has determinant \(-2+3\nu^2=1\); its inverse is
\(\left(\begin{smallmatrix}-1&-3\nu\\\nu&2\end{smallmatrix}\right)\).
The added graph map \((h_0,w,\vartheta)\mapsto
(h_0,w,\vartheta+\nu g(h_0,w))\) has inverse with the
opposite addition and positive Jacobian one. Thus the full
nonconstant graph term preserves the same orientation.
The source cycle \(w\) is unchanged. The Tate lengths of
\((-\Pi_0(e_u),H)\) have positive leading terms \(2\operatorname{Im}s\)
and \(\operatorname{Im}s\), respectively. Their complex
source orientations therefore agree on a small cusp collar.
Consequently
\begin{equation}\label{iv:k34:eq:OC.10}
 \partial V_m\longrightarrow E_H\times S^1_\vartheta
 \quad\hbox{has degree }+1
\end{equation}
for both signs of \(\nu\).

Here \(E_H=T_{\rm bind}\) is the regular source torus at
\(q=\epsilon>0\). Its marked source product is the
\(\bar E_\epsilon\) of the capped-square construction in
\SeriesRef{night:P3F.31}. The fixed sphere at the other
compression end is \(F_{\rm fix}\), the supplier's
\(\mathcal F\). Orient the compression by
\(\partial W=F_{\rm fix}-T_{\rm bind}\). Its product trace
has boundary \(F_{\rm fix}\times S^1_\vartheta-
T_{\rm bind}\times S^1_\vartheta\). The page and trace
meet along the regular torus; the fixed-sphere boundary
has its \(D^3\times S^1_\vartheta\) cap, with the transported
tubular and line maps above. The positive meridian line
is \(U=\mathcal M^*\). The physical-line and Spin
comparisons, with their reciprocal evaluation maps, are
applied from
\cref{night:P3K.68} (\hyperref[iv:k68:part:hermitian-dual]{the Hermitian dual} and \hyperref[iv:k68:part:spinor-map]{the map on both caps}).

\paragraph{The full Cox normal frame and its signed reference.}
\phantomsection\label{iv:k34:part:positive-normal}

\item Write \((\eth,\mho)=(A,B)\) for the normal coordinates
of the positive fan.
The source character remains \(Z\). The two full charts and
their overlap, including the reciprocal arrow, are
\begin{equation}
\begin{gathered}
\label{iv:k34:eq:normal-charts}
 (Z,\eth,\mho)=(Z,q/V,V/Z),\\
 q=Z\eth\mho,\\
 (Z',\eth',\mho')=(Z^{-1},Z\eth,Z\mho),\\
(Z,\eth,\mho)=((Z')^{-1},Z'\eth',Z'\mho').
\end{gathered}
\end{equation}
The character description uses \(Z,V\ne0\); the polynomial
charts and their normal maps include all zero normal coordinates.
The overlap has \(Z\ne0\). Physical \(\delta\) has weights
\((-1,+1,0)\) on \((\eth,\mho,Z)\).
Put \(\Omega=(|\mho|^2-|\eth|^2)/2\). The actual positive
\(K\)-height decreases with \(\log|V|\), and
\(\partial\Omega/\partial\log|V|>0\) on a nonzero height leaf.
Thus its height differential is a positive multiple of
\(-d\Omega\). This is the same sign on the adjacent height
charts of the supplied \(K\)-product.

The quaternion product and both of its inverses are
\begin{equation}\label{iv:k34:eq:normal-quaternion}
 q_H=(1+jZ)(\eth+j\overline\mho)
       =(Z^{-1}+j)(\eth'+j\overline{\mho'}).
\end{equation}
Both expressions expand as
\((\eth-\overline Z\,\overline\mho)
 +j(\overline\mho+Z\eth)\).
At a fixed \(Z\), multiply by
\((1+jZ)^{-1}=\overline{1+jZ}/(1+|Z|^2)\) and read
\(\eth,\overline\mho\). In the second chart multiply by
\((Z'+j)^{-1}=\overline{Z'+j}/(1+|Z'|^2)\) and read
\(\eth',\overline{\mho'}\). The overlap in
\eqref{iv:k34:eq:normal-charts} identifies the two inverses.
Physical radian angle \(\phi\) gives \(q_H\mapsto q_He^{-i\phi}\).
Before conjugation by \(1+jZ\), the Hopf map is
\begin{equation}\label{iv:k34:eq:normal-hopf}
 (\eth+j\overline\mho)i\overline{(\eth+j\overline\mho)}
 =-2\Omega i+2\Im(\eth\mho)j-2\Re(\eth\mho)k.
\end{equation}
The determinant from
\((\Re(\eth\mho),\Im(\eth\mho),\Omega)\) is \(-8\).
The physical-circle-first quotient determinant at
\((\eth,\mho)=(1,0)\) is \(-1\). Their product gives the
positive normal orientation, with the positive meridian line
\(U=\mathcal M^*\) specified by the source construction.
Conjugation by \(1+jZ\) has positive real determinant.

The orbit inverse first conjugates by \((1+jZ)^{-1}\)
and reads \(\Omega\) and \(\eth\mho\) from
\eqref{iv:k34:eq:normal-hopf}. The moduli are
\[
 |\eth|^2=\sqrt{\Omega^2+|\eth\mho|^2}-\Omega,\qquad
 |\mho|^2=\sqrt{\Omega^2+|\eth\mho|^2}+\Omega.
\]
Where the first is positive choose \(\eth>0\) and recover
\(\mho=(\eth\mho)/\eth\); where the second is positive
choose \(\mho>0\) and recover \(\eth=(\eth\mho)/\mho\).
On their intersection the physical-circle transition is
\(|\eth\mho|/(\eth\mho)\), with reciprocal inverse.
The zero triple gives the unique fixed orbit.
These are the two sections of the same Hopf quotient,
with the smooth quotient structure supplied by its Hopf coordinates.

The initial signed comparison is positive triangular in
\((\Re(\eth\mho),\Im(\eth\mho),-\Omega)\).
Contract its shear by scalar multiplication and raise each
positive diagonal entry to the power \(1-\varkappa\),
\(0\leq\varkappa\leq1\); the inverse triangular matrices
give the reciprocal homotopy. For the actual signed height
apply \(\operatorname{diag}(1,1,-\nu)\) to both frames.
Its inverse is itself. On their comparison this is conjugation
by the same matrix, equivalently by
\(\operatorname{diag}(-\nu,-\nu,1)\in SO(3)\).
This constant conjugation and its inverse carry the complete
reference comparison and its contraction.

\item The full bounded path of the plus-origin construction has
the following coefficient tuple in these charts:
\begin{equation}\label{iv:k34:eq:normal-coefficients}
 \begin{split}
 \Xi_1&=U_K^{-\nu\vartheta},\\
 \Xi_2&=(W_K\lambda_0^2)^{\nu\vartheta}
                    e^{2\pi i\nu m\vartheta(\vartheta-1)},\\
 \Xi_3&=U_K^{\nu\vartheta}(W_K\lambda_0^2)^{-\nu\vartheta}
                    e^{-2\pi i\nu m\vartheta(\vartheta-1)}.
 \end{split}
\end{equation}
Here \(\vartheta\) is in turns, all three full units are
nonzero, and their powers use the actual continued logarithms,
including their constants. In particular \(\prod_i\Xi_i=1\).
The dictionary to the full source-character arrow and its
inverse is
\[
 (Z,V)\longmapsto(\Xi_1Z,\Xi_1\Xi_3V),\qquad
 (Z,V)\longmapsto(\Xi_1^{-1}Z,(\Xi_1\Xi_3)^{-1}V).
\]
The complete normal-chart maps are
\begin{equation}\label{iv:k34:eq:normal-full-map}
 (Z,\eth,\mho)\longmapsto
       (\Xi_1Z,\Xi_2\eth,\Xi_3\mho),\qquad
 (Z,\eth,\mho)\longmapsto
       (\Xi_1^{-1}Z,\Xi_2^{-1}\eth,\Xi_3^{-1}\mho).
\end{equation}
They preserve \(q\), so each reciprocal coefficient is evaluated
at that same recovered \(q\) and the indicated parameter.
On the other chart the triple is
\((\Xi_1^{-1},\Xi_1\Xi_2,\Xi_1\Xi_3)\), with its reciprocal
inverse. Substitution in \eqref{iv:k34:eq:normal-charts}
proves both overlap squares, including zero coordinates.
The quaternion map is the full real map
\[
 q_H\longmapsto
 (1+j\Xi_1Z)(\Xi_2\eth+j\overline{\Xi_3}\,\overline\mho).
\]
For its inverse first recover \(Z\), then read the two image
coefficients from the first inverse in
\eqref{iv:k34:eq:normal-quaternion}, and multiply them by
\(\Xi_2^{-1},\overline{\Xi_3}^{-1}\).
The second chart gives the identical reciprocal map.

This is the application of
\eqref{iv:k27:eq:full-normal-map}
with the exact dictionary
\((\zeta,c_0,c_1,f_1,f_2,f_3)=(Z,\eth,\mho,\Xi_1,\Xi_2,\Xi_3)\).
The positive map \(\Sigma\) multiplies the first chart coordinates
by \((|\Xi_1|,|\Xi_2|,|\Xi_3|)\); its inverse divides by those
same coefficients at recovered \(q\). The unitary map uses
\((\Xi_i/|\Xi_i|)\), with reciprocal inverse.
Their second-chart triples are obtained by the preceding
overlap formula. Both preserve \(q\), they commute, and
their two compositions equal \eqref{iv:k34:eq:normal-full-map}.
For each chart coordinate \(x_i\) the full real differential is
\[
 d(\Xi_ix_i)=\Xi_i\,dx_i+x_i\,d\Xi_i,\qquad
 dx_i=\Xi_i^{-1}d(\Xi_ix_i)-x_i\Xi_i^{-1}d\Xi_i.
\]
The positive differential is
\(d|\Xi_i|=\Re(\overline{\Xi_i}\,d\Xi_i)/|\Xi_i|\);
the unitary differential is the quotient differential of
\(\Xi_i/|\Xi_i|\). Thus the two real differentials and
their inverses retain \(dq,d\overline q,d\vartheta\) and
all derivatives of the continued logarithms.

On the target of \(\Sigma\), use the quotient chart
\(\operatorname{Hopf}\circ\Sigma^{-1}\).
The forward and inverse squares are the literal identities
\[
 (\operatorname{Hopf}\circ\Sigma^{-1})\Sigma
       =\operatorname{Hopf},\qquad
 \operatorname{Hopf}\Sigma^{-1}
       =\operatorname{Hopf}\circ\Sigma^{-1}.
\]
Here \(\operatorname{Hopf}\) is the map in
\eqref{iv:k34:eq:normal-quaternion}--\eqref{iv:k34:eq:normal-hopf}.
Its orbit inverses are the two sections just displayed,
followed by \(\Sigma\) for the transported target.
At the zero section the transported normal metric is
\(\langle\Sigma^{-1}w,\Sigma^{-1}z\rangle\), using the
normal linear map with the complete coefficients at \(q=0\).
Indeed \(dq=d(Z\eth\mho)\) vanishes on its normal space there.
Let \(\Gamma\) be the induced map between these two smooth
orbit charts. In the specified Hopf coordinates it is
the identity. For the two actual three-dimensional
normal frames, simultaneous transport therefore gives
\[
 (d\Gamma\,\gimel_W)^{-1}(d\Gamma\,\gimel_P)
       =\gimel_W^{-1}\gimel_P .
\]
The complete product comparison \(\varepsilon_\vartheta\) becomes
\(\varepsilon_\vartheta\Gamma^{-1}\) on this target, with inverse
\(\Gamma \varepsilon_\vartheta^{-1}\). These two composites retain
every source, norm, line and parameter coefficient of \(\varepsilon_\vartheta\).

The chosen logarithms in \eqref{iv:k34:eq:normal-coefficients}
have sum zero. Define
\[
 \jmath=\exp\!\left({i\over2}
       (\Im\log\Xi_2+\Im\log\Xi_3)\right),\qquad
 \imath=\exp\!\left({i\over2}
       (\Im\log\Xi_2-\Im\log\Xi_3)\right).
\]
Then the unitary triple is
\((\jmath^{-2},\jmath\imath,\jmath/\imath)\).
The supplier roots \((\varpi,\imath)\) in
\eqref{iv:k27:eq:unit-normal-map} are respectively these
\((\jmath,\imath)\).
Direct substitution gives
\begin{equation}\label{iv:k34:eq:normal-unitary}
 q_H\longmapsto\jmath q_H\imath,\qquad
 q_H\longmapsto\jmath^{-1}q_H\imath^{-1}.
\end{equation}
The induced Hopf map is conjugation by \(\jmath\),
with inverse conjugation by \(\jmath^{-1}\).
At \(q=0\) these factors are independent of the fixed-sphere
coordinate, so the same real-linear maps and inverses act
on every vector of its full normal three-disc.

The full logarithmic increment is
\(-\nu\vartheta L(v)-\nu m\vartheta(\vartheta-1)\delta\).
Since \(L(v+\vartheta)=L(v)+2m\vartheta\delta\), addition gives
\begin{equation}\label{iv:k34:eq:normal-seam}
 E_{{\rm b},\vartheta+\varkappa}(v)
 =E_{{\rm b},\varkappa}(v+\vartheta)
                        E_{{\rm b},\vartheta}(v).
\end{equation}
Its inverse reverses the two arrows. Applying the character
dictionary gives the same equality for the full triples
and their positive and unitary factors on open parameter collars.
The continued logarithms give it for the two root factors as well.
Thus the normal-disc maps, their inverses and every parameter
derivative obey the actual moving-period closing square.
The isolated quadratic phase is used only as its displayed
factor in this full identity.

\paragraph{The complete clutch on the regular binding torus.}
\phantomsection\label{iv:k34:part:normal-clutch}

\item Put \(\theta=2\pi\vartheta\), with inverse
\(\vartheta=\theta/(2\pi)\). On the regular binding collar
\[
 q_b=\tau(T-\tau)/T=\tau P/z_2^m,\qquad
 T=\tau/(1-q_b/\tau).
\]
These are reciprocal coordinate maps where \(T\ne0\) and
\(1-q_b/\tau\ne0\); the normal derivative at \(T=\tau\)
is one. The phase is
\(\alpha=\phi-2\pi m\beta\), \(\phi=\arg(\tau P)\).
The constant map \(\tau/|\tau|\), with reciprocal inverse,
carries the polynomial phase to this phase.
The supplied integral point-angle matrix and its inverse are
\[
 \binom{h_0}{\vartheta-\nu g}
 =\begin{pmatrix}2&3\nu\\-\nu&-1\end{pmatrix}
       \binom{x}{\beta},\qquad
 \binom{x}{\beta}
 =\begin{pmatrix}-1&-3\nu\\\nu&2\end{pmatrix}
       \binom{h_0}{\vartheta-\nu g}.
\]
Their determinant is one. In particular, on the entire
regular binding torus,
\begin{equation}\label{iv:k34:eq:binding-phase}
 \beta=\nu(h_0-2g)+\theta/\pi,\qquad
 \alpha=\alpha_0(p)-2m\theta,\qquad
 \alpha_0=\phi-2\pi\nu m(h_0-2g).
\end{equation}
Here \(p\in T_{\rm bind}\), and \(\alpha_0\) is circle-valued;
only its sine, cosine and corresponding rotation are used.

Write \(\hbar>0\) for the actual smooth collar slope.
In \((\Re q_b,\Im q_b,\partial_r,r^{-1}\partial_\theta)\)
the tangent is \((\cos\alpha,\sin\alpha,\hbar,0)\).
The positive page normal and actual Cartesian parameter columns are
\[
 n=(-\sin\alpha,\cos\alpha,0,0),\quad
 X=(0,0,\cos\theta,-\sin\theta),\quad
 Y=(0,0,\sin\theta,\cos\theta).
\]
The polar-to-Cartesian differential has these last two
columns; its inverse is the transpose rotation.
The quotient by the tangent line and its inverse on classes are
\[
 [(v_q,v_r,v_\eta)]\longmapsto
 (v_q-v_r(\cos\alpha,\sin\alpha)/\hbar,v_\eta),\qquad
 (w_q,w_\eta)\longmapsto[(w_q,0,w_\eta)].
\]
Applied to \((n,X,Y)\), they give
\begin{equation}\label{iv:k34:eq:binding-frame}
 \begin{pmatrix}
 -\sin\alpha&-\cos\theta\cos\alpha/\hbar&
                         -\sin\theta\cos\alpha/\hbar\\
 \cos\alpha&-\cos\theta\sin\alpha/\hbar&
                         -\sin\theta\sin\alpha/\hbar\\
 0&-\sin\theta&\cos\theta
 \end{pmatrix}
 =R_z(\alpha+\pi/2)\operatorname{diag}(1,\hbar^{-1},1)
                                      R_x(-\theta).
\end{equation}
Its determinant is \(\hbar^{-1}>0\). Its inverse is
\(R_x(\theta)\operatorname{diag}(1,\hbar,1)R_z(-\alpha-\pi/2)\).
The change to the two reversed Cartesian columns is right
multiplication by \(\operatorname{diag}(1,-1,-1)\),
which is its own inverse in \(SO(3)\).

\item Construct the compression frame on the complete solid
torus with its ball removed. Transport the inner quaternion
frame over the sphere product. On each attaching disc of the
one-handle, pull back its comparison with the product frame
by \(z\mapsto(1-\varkappa)z\). This contracts that
comparison to its value at the centre.
Lift those two values to unit quaternions and join them by a
smooth quaternion path. The resulting rotations, with product
collars, extend the frame over the handle; the inverse maps
are their transposes. In the handle chart
\((x,y)=(z\cos\varphi,\overline z\sin\varphi)\), one of
\(\sin\varphi,\cos\varphi\) is nonzero at each end, while
the core height is strictly monotone. Its two real \(z\)
derivatives and height derivative consequently have full rank.
For the remaining sphere comparison, lift the smooth
map \(S^2\to SO(3)\) to \(S^3\). A point outside its
two-dimensional smooth image supplies a stereographic chart.
Multiply its \(\mathbb R^3\)-valued expression by a radial
cutoff equal to one on a boundary collar and zero near the
ball centre; inverse stereographic projection extends the
frame. Its inverse is the inverse rotation. This includes
the entire ball, the handle core and both normalization ends.

Carry this embedding and frame by the full supplied
\(\mathcal R_\vartheta=R^K_{-\nu\vartheta,\vartheta}\).
The tubular embedding and its inverse are
\(\mathcal R_\vartheta\Psi_0\) and
\(\Psi_0^{-1}\mathcal R_\vartheta^{-1}\).
The source and line charts are the transported charts of
that orbit map, with their full reciprocal arrows.
The full parameter derivative and its inverse are
\begin{equation}\label{iv:k34:eq:normal-parameter-derivative}
 \begin{pmatrix}D\mathcal R_\vartheta&
                    \dot{\mathcal R}_\vartheta\\0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}(D\mathcal R_\vartheta)^{-1}&
        -(D\mathcal R_\vartheta)^{-1}
                    \dot{\mathcal R}_\vartheta\\0&1\end{pmatrix},
 \quad
 \dot{\mathcal R}_\vartheta=
  (\partial_\vartheta-\nu\partial_a)R^K_{a,\vartheta}
                         \big|_{a=-\nu\vartheta}.
\end{equation}
On the fixed sphere the unitary chart map is
\(Z\mapsto\jmath^{-2}Z\). Its axial rotation extends
linearly over the filling three-ball, with the reciprocal
rotation as inverse. On its normal three-planes use
conjugation by \(\jmath\), with inverse conjugation by
\(\jmath^{-1}\). The target ball collar and normal frame
are carried through the full transported positive-Hopf
and \(\mathcal R_\vartheta\) charts above. This states
both the map of the filled sphere and its normal-bundle
map; their coefficients are the complete restrictions
at \(q=0\). The higher source terms have already been
retained before taking that normal restriction.

The product arrow
\(\widetilde\varepsilon_\vartheta=\widetilde R_{-\nu\vartheta,\vartheta}
\widetilde D_{\nu\vartheta,\vartheta}\) has inverse in
reverse order. Retain its entire scalar comparison
\[
 Q_\vartheta^+=\exp(2\pi i\nu m\vartheta(\vartheta+1)\delta),
 \qquad \widetilde\varepsilon_\vartheta E_{{\rm b},\vartheta}
       =\widetilde R_{-\nu\vartheta,\vartheta}Q_\vartheta^+.
\]
The full parameter-cover closing of
\eqref{iv:k34:eq:origin-whole-seam} is applied here as
\[
 \widetilde\varepsilon_{\vartheta+1}
  =\widetilde\varepsilon_\vartheta q^{-\nu}
        e^{4\pi i\nu m\vartheta\delta},\qquad
 Q_{\vartheta+1}^+(Q_\vartheta^+)^{-1}
        =e^{4\pi i\nu m\vartheta\delta}.
\]
The second equality uses the integral factor
\(e^{4\pi i\nu m\delta}=1\). Therefore the complete
source-chart comparison and its inverse are
\begin{equation}\label{iv:k34:eq:normal-whole-seam}
 \widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1},\qquad
 Q_\vartheta^+\widetilde\varepsilon_\vartheta^{-1},
 \qquad
 \widetilde\varepsilon_{\vartheta+1}(Q_{\vartheta+1}^+)^{-1}
   =\widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}q^{-\nu}.
\end{equation}
All arrows are evaluated between their marked parameter
fibres. The equalities hold on open parameter collars,
so they identify every derivative at the closing.
For the physical line, \(Q_\vartheta^+\) multiplies its
coefficient by \(e^{2\pi i\nu m\vartheta(\vartheta+1)}\),
and its inverse multiplies by the reciprocal.
On the full Cox charts it has coefficients
\((1,e^{-2\pi i\nu m\vartheta(\vartheta+1)},
       e^{2\pi i\nu m\vartheta(\vartheta+1)})\),
with reciprocal inverse. On the cap the same map is
\(\Phi_vQ_\vartheta^+\Phi_v^{-1}\), with inverse
\(\Phi_v(Q_\vartheta^+)^{-1}\Phi_v^{-1}\); here
\(\Phi_v\) is the complete ordinary-to-cap map of
\hyperref[iv:k34:part:source-cap]{the source-cap construction}.
Thus the changed chart retains its actual source and
line coefficient at the recovered point.

On quaternions this scalar map is right multiplication
by \(e^{-2\pi i\nu m\vartheta(\vartheta+1)}\), with the
reciprocal right multiplication as inverse. For real
\(\vartheta\) it fixes \(q_Hi\overline{q_H}\) exactly.
Its full quotient map and every derivative are consequently
the identity. Hence \eqref{iv:k34:eq:normal-whole-seam}
gives the same orbit-normal comparison as the full
\(\varepsilon_\vartheta\), including its parameter derivative block.
At the whole turn \(Q_1^+=1\), the arrow is \(q^{-\nu}\)
and the supplied cap square \eqref{iv:k34:eq:origin-cap-seam} is
\(\Phi_v\widetilde\varepsilon_1=\Phi_{v+1}\), with reciprocal
\(\widetilde\varepsilon_1^{-1}\Phi_v^{-1}=\Phi_{v+1}^{-1}\).
Together with \eqref{iv:k34:eq:normal-seam}, these are the
source, line, normal-disc and cap maps with their complete
circle seam.

Let \(\hslash\) be the actual smooth page-graph function
to the parameter disc. Its quotient normal map and inverse are
\[
 [(v_T+a n,z_0)]\longmapsto(a,z_0-d\hslash(v_T)),
 \qquad (a,z_0)\longmapsto[(a n,z_0)].
\]
The cutoff is flat at its collapsed end, and the product
collar uses the same smooth graph map; thus these inverse
formulas apply there as well. Denote the complete compression
and page frame maps by
\(\gimel_W,\gimel_P:\mathbb R^3\to\bar\nu\) on
\(T_{\rm bind}\times S^1\). Their comparison and inverse are
\[
 \Delta=\gimel_W^{-1}\gimel_P,\qquad
 \Delta^{-1}=\gimel_P^{-1}\gimel_W .
\]
Every source, root, line and parameter change acts on both
by the same full derivative, including the off-diagonal
column in \eqref{iv:k34:eq:normal-parameter-derivative}.
The two inverse block products are the identity. Hence the
common derivative cancels in this comparison, with its
full source and parameter dependence retained.

Pull back to the specified product coordinates by those
full inverse arrows. There the transported compression
frame is independent of \(\theta\). The page quotient is
exactly \eqref{iv:k34:eq:binding-frame}; its actual
\(\hbar(p,\theta)\) is smooth and bounded away from zero
on the compact collar. Right multiplication by
\[
 R_x(\theta)\operatorname{diag}(1,\hbar^\varkappa,1)
 R_x(-\theta),\qquad 0\leq\varkappa\leq1,
\]
has the reciprocal inverse with exponent \(-\varkappa\).
It defines a global positive frame homotopy: the scaled
domain direction is \(\cos\theta X+\sin\theta Y\), and
the other Cartesian direction and \(n\) are fixed.
Denote this family by \(\Delta_\varkappa\), with
\(\Delta_0=\Delta\), and set
\[
 R_0(p)=\operatorname{pol}(\Delta_1(p,0)),\qquad
 \operatorname{pol}(\Delta_1)
   =\Delta_1(\Delta_1^t\Delta_1)^{-1/2}.
\]
Multiplication in \eqref{iv:k34:eq:binding-frame} and
\eqref{iv:k34:eq:binding-phase} gives
\(\Delta_1(p,\theta)=\Delta_1(p,0)G_0(\theta)\), where
\begin{equation}\label{iv:k34:eq:normal-global-clutch}
 \operatorname{pol}(\Delta_1(p,\theta))
       =R_0(p)G_0(\theta),\qquad
 G_0(\theta)=R_z(-2m\theta)R_x(-\theta).
\end{equation}
The common derivative squares identify both sides on
every chart overlap and parameter seam, so \(R_0\) is
a global \(SO(3)\)-valued map on the entire regular torus.
Polar reduction
is right-equivariant under an orthogonal matrix; its
homotopy \(\Delta_1(\Delta_1^t\Delta_1)^{-\varkappa/2}\)
and reciprocal
matrices retain the same endpoint squares.

\item The normal-bundle cut has outer boundary
\(T_{\rm bind}\times S^1=\bar E_\epsilon\times S^1\)
and inner boundary \(F_{\rm fix}\times S^1\).
The regular torus is the whole \(q=\epsilon\) fibre;
its annulus has \(xy=\epsilon\) and inverse \(y=\epsilon/x\).
The node core and both normalization ends have already
been covered by the separate compression construction.
Fill the inner boundary by \(D^3\times S^1\), carrying
the full transported quaternion frame and its ball inverse.
The angle-only \(G_0\) extends unchanged in the ball
variable. Its Spin lift has endpoint \(-1\): the first
\(2m\) turns lift to \(+1\), and the last single turn
to \(-1\). This retains the parameter circle and the
actual one-dimensional clutch while filling the sphere.

On the closed regular-torus product define
\(\wp=R_0^{-1}dR_0\) and
\(\daleth=dG_0G_0^{-1}\).
The first has only the two torus directions; the second
has only the circle direction. Thus
\(d\wp=-\wp^2\), \(d\daleth=\daleth^2=0\), and
\begin{equation}\label{iv:k34:eq:normal-transgression}
 \operatorname{tr}\!\left[
 ((R_0G_0)^{-1}d(R_0G_0))^3\right]
 =3\operatorname{tr}(\wp^2\daleth)
 =-3\,d\operatorname{tr}(\wp\daleth).
\end{equation}
For the actual cut-cylinder connection
\(\nabla=d+\varkappa(R_0G_0)^{-1}d(R_0G_0)\),
its curvature is
\[
 \nabla^2=d\varkappa\wedge (R_0G_0)^{-1}d(R_0G_0)
 +(\varkappa^2-\varkappa)
           \bigl((R_0G_0)^{-1}d(R_0G_0)\bigr)^2 .
\]
The real oriented three-plane convention
\(p_1=-\operatorname{tr}(\nabla^2\wedge\nabla^2)/(8\pi^2)\)
therefore gives the clutch coefficient \(1/(24\pi^2)\).
All other cut collars have their extending common frame,
so the characteristic integral is this outer integral.
Stokes on the full closed \(T_{\rm bind}\times S^1\)
and \eqref{iv:k34:eq:normal-transgression} give
\begin{equation}\label{iv:k34:eq:normal-zero}
 \langle p_1(\bar\nu),[\bar X]\rangle=0 .
\end{equation}
The characteristic evaluation is an integer, and its
coefficient map \(\mathbb Z\to\mathbb R\) is injective;
the computed real zero proves the displayed integral
equality. The signed references, sphere cap and retained
Spin endpoint are all included in these same maps.

\paragraph{The page line and the capped graph.}
\phantomsection\label{iv:k34:part:page-pairing}

\item The page map of \cref{iv:k34:part:source-page} carries
the rooted Cartier line to \(N=\mathcal O(G'_m-O'_m)\).
The degree-\(k\) map to the compact \(m=3\) page is
\[
 (\zeta,x,y)\longmapsto(\zeta^k,x,y).
\]
Indeed
\[
 \frac{t_b\zeta^{3k}}{\zeta^{3k}-1}
 =\frac{t_b(\zeta^k)^3}{(\zeta^k)^3-1}.
\]
At the finite end its good-reduction expression is
\((\sigma,X,Y)\mapsto(\sigma^k,X,Y)\), by
\eqref{iv:k34:eq:source-root}. The root units are chosen
so that the order-three root is \(\sigma^k\).
At the other smooth end its base expression is
\(\zeta^{-1}\mapsto\zeta^{-k}\). These formulas give the
degree-\(k\) pullback and its ramification of order \(k-1\)
at each smooth end fibre, including the identity map for \(k=1\).
Away from the ends the map is locally invertible by the selected
branch of the \(k\)-th root, with the source point \((x,y)\) fixed.
The source and resolution charts are the compact-page charts of
\SeriesRef{night:P3F.31}. Each of the three type-II fibres and
three type-\(I_2\) fibres there has \(k\) unramified preimages.
Consequently the Euler number is \(m(2+2)=4m=12k\).

The finite minimal Weierstrass coordinate projections are
\[
 \operatorname{pr}_1
   =(\zeta^m-1)^2\zeta^{-4k}x,\qquad
 \operatorname{pr}_2
   =(\zeta^m-1)^3\zeta^{-6k}y.
\]
On \(\zeta\ne0\), \(\zeta^m\ne1\), their inverse is
\[
 x=\zeta^{4k}(\zeta^m-1)^{-2}\operatorname{pr}_1,\qquad
 y=\zeta^{6k}(\zeta^m-1)^{-3}\operatorname{pr}_2.
\]
Substitution in \eqref{iv:k34:eq:source} gives
\[
 \begin{aligned}
 \operatorname{pr}_2^2={}&\operatorname{pr}_1^3
 -3t_b^3\zeta^k\bigl((t_b-1)\zeta^m+1\bigr)
       \operatorname{pr}_1\\
 &+2t_b^4\bigl((t_b-1)\zeta^m+1\bigr)
       \bigl((t_b-\tfrac12)\zeta^m+\tfrac12\bigr).
 \end{aligned}
\]
At zero, the expressions in the good-reduction coordinates are
\[
 \operatorname{pr}_1=(\zeta^m-1)^2u(\zeta)^{4k}X,\qquad
 \operatorname{pr}_2=(\zeta^m-1)^3u(\zeta)^{6k}Y.
\]
The two factors are units there; their reciprocals give the
inverse coordinate changes. At \(\zeta^m=1\), the source
infinity coordinate \(q=t^{-1}\) gives
\[
 \operatorname{pr}_1=t_b^2\zeta^{2k}(q^2x),\qquad
 \operatorname{pr}_2=t_b^3\zeta^{3k}(q^3y).
\]
These factors and their reciprocals are units at each cusp.
Thus the coordinate comparison uses the same minimal
type-\(I_2\) resolution as the source.
Between the two minimal Weierstrass trivializations, the
coordinate map is
\[
 (\zeta,\operatorname{pr}_1,\operatorname{pr}_2)
 \longmapsto
 (\zeta^{-1},\zeta^{-2k}\operatorname{pr}_1,
                       \zeta^{-3k}\operatorname{pr}_2).
\]
Applying the same formula with the reciprocal base coordinate
recovers all three input coordinates. Its canonical-form
transition is
\[
 \frac{d(\zeta^{-2k}\operatorname{pr}_1)}
      {\zeta^{-3k}\operatorname{pr}_2}
       \wedge d(\zeta^{-1})
 =-\zeta^{k-2}
       \frac{d\operatorname{pr}_1}{\operatorname{pr}_2}
       \wedge d\zeta.
\]
The term containing \(d\zeta\wedge d\zeta\) vanishes.
The minimal elliptic model therefore has fundamental-line
degree \(k\) and canonical divisor \((k-2)F_{\rm fib}\),
as in the compact-page calculation of
\SeriesRef{night:P3F.31}. Here \(F_{\rm fib}\) is a regular
fibre, with \(F_{\rm fib}^2=0\).
The sections are disjoint pullbacks of the two disjoint sections
on the degree-three page. Adjunction on either section gives
\(-2=(k-2)+(\text{section})^2\), hence square \(-k\).
It follows that
\begin{equation}
 \begin{gathered}
 \chi(\mathcal O_{S'_m})=k,\qquad
 \sigma(S'_m)=-8k,\qquad N^2=-2k,\\
 \bigl\langle p_1(TS'_m),[S'_m]\bigr\rangle=-24k.
 \end{gathered}
 \label{iv:k34:eq:OC.21}
\end{equation}
For the first equality, relative duality gives
\(R^1\pi_*\mathcal O_{S'_m}=\mathcal O_{\mathbb P^1}(-k)\)
and \(\pi_*\mathcal O_{S'_m}=\mathcal O_{\mathbb P^1}\);
their Euler characteristics give \(1-(1-k)=k\).
The tangent identity \(p_1=c_1^2-2c_2\), with
\(c_1^2=0\) and \(c_2[S'_m]=12k\), gives the displayed
Pontryagin evaluation. The four-dimensional signature
calculation in \SeriesRef{night:P3F.31} then gives \(-8k\).

For \(d\in\mathbb Z\), the root overlap and its inverse are
\[
 V_{\rm out}=\sigma^{-d}V_{\rm in},\qquad
 V_{\rm in}=\sigma^dV_{\rm out}.
\]
The associated frame transition
\(e_{\rm in}=\sigma^{-d}e_{\rm out}\) and its reciprocal
give \(N_d=N\otimes\mathcal O(dF_0)\), where \(F_0\)
is the smooth finite-end fibre. Since
\(F_0^2=0\) and \(N\cdot F_0=1-1=0\), one obtains
\(N_d^2=N^2=-2k\) for every integer \(d\).
This fibre twist has degree zero on each cusp component,
so the two component degrees remain \((-1,+1)\).

The line subfan of \SeriesRef{night:P3F.31} has rays
\((j,\lceil j/2\rceil,1)\). On a regular suspension band,
use its fibrewise flat Hermitian metric and logarithmic
arrow multiplier \(L_{\rm line}(q)\), with
\(\Re L_{\rm line}(q)<0\).
The norm ratio of the full holomorphic line arrow, computed
between the flat source metric and its pullback by the
source translation, has harmonic logarithm. It is constant
on the compact regular elliptic fibre. Thus the norm
multiplier used below depends only on \(q\).
For a nonzero line vector \(v\) over its source point, put
\(s=\log\|v\|/\Re L_{\rm line}(q)\).
Let \(F:\mathbb R\to\mathbb R\) be the increasing smooth lift
of the chosen circle reparametrization, so
\(F(s+1)=F(s)+1\). The radial map is
\[
 v\longmapsto
 \exp\bigl((F(s)-s)\Re L_{\rm line}(q)\bigr)v.
\]
Its target log-norm coordinate is \(s'=F(s)\); its inverse is
\[
 v'\longmapsto
 \exp\bigl((F^{-1}(s')-s')\Re L_{\rm line}(q)\bigr)v'.
\]
The two exponents sum to zero at the corresponding point.
The source-line arrow shifts \(s\) to \(s+1\), and the
radial multiplier is periodic in \(s\). Fibrewise complex
linearity of the source-line arrow therefore proves commutation
with that full arrow,
including its complex coefficient. Both maps fix the source
point and commute with scalar multiplication by \(S^1\).
They give the radial suspension comparison on the regular bands.

\item\leavevmode\par \paragraph{The based graph cochain and its integral square.}
\phantomsection\label{iv:k34:part:graph-cochain}
Use the based capped-square marking and characteristic calculation of
\SeriesRef{the-full-graph-to-page-comparison-by-regular-bands}.
For integers \(p,q_\delta\), the period change
\(u_*=u_h-pw_Z-q_\delta\delta\) has ordered bases
\((\gamma_B,u_h,w_Z,\delta)\) and
\((\gamma_B,u_*,w_Z,\delta)\), where
\(\gamma_B=\Pi_0(e_\gamma)\). Its column map and inverse are
\[
 \begin{pmatrix}1&0&0&0\\0&1&0&0\\0&-p&1&0\\0&-q_\delta&0&1\end{pmatrix},
 \qquad
 \begin{pmatrix}1&0&0&0\\0&1&0&0\\0&p&1&0\\0&q_\delta&0&1\end{pmatrix}.
\]
Point coordinates transform by the second matrix. In the
\((w,h,\kappa,\delta)\) coordinates the maps are
\[
 \begin{gathered}
 w_*=w-ph+3p\kappa,\quad h_*=h,\quad\kappa_* =\kappa,
 \quad\delta_* =\delta-q_\delta h+3q_\delta\kappa,\\
 w=w_*+ph_*-3p\kappa_*,\qquad
 \delta=\delta_*+q_\delta h_*-3q_\delta\kappa_*.
 \end{gathered}
\]
The compression-cap arrow and its inverse are
\[
 \begin{aligned}
 (z_w,V)&\longmapsto
 (e^{-2\pi iph_*+6\pi ip\kappa_*}z_w,
  e^{-2\pi iq_\delta h_*+6\pi iq_\delta\kappa_*}V),\\
 (z'_w,V')&\longmapsto
 (e^{2\pi iph_*-6\pi ip\kappa_*}z'_w,
  e^{2\pi iq_\delta h_*-6\pi iq_\delta\kappa_*}V').
 \end{aligned}
\]
Both maps extend across \(z_w=0\). On the punctured parameter
chart they are
\[
 (r,Z,V)\longmapsto(r,r^{3\nu p}Z,r^{3\nu q_\delta}V),
 \qquad
 (r,Z',V')\longmapsto(r,r^{-3\nu p}Z',r^{-3\nu q_\delta}V').
\]
The full angular, finite-character and endpoint maps are
conjugated by this source-line arrow and its inverse.

We compute first in this based capped-square model; its classes
and chains carry subscript \(F\) in
\eqref{iv:k34:eq:cap-graph-transport}. Within this calculation
write \(x\) for its meridian-one class. On its oriented normal
sphere bundle \(\pi\), the vertical Euler class satisfies
\(\pi_*e_v=2\), while \(\pi_*x=1\). Integral Gysin exactness
therefore gives the integral class \(b\) determined by
\[
 e_v=2x-\pi^*b.
\]
The identity \(\pi_*(x\smile\pi^*c)=c\) gives an integral
left inverse to \(\pi^*\), so \(b\) is unique.
The positive-normal sweep in
\SeriesRef{the-full-graph-to-page-comparison-by-regular-bands}
defines \(a=j_+^*x\). Its bands have
\(\rho=-\eta_0\cot\alpha\), \(\sin\alpha>0\), and
\(\cos\alpha\le0\); their disjoint gaps fix the ordered
thimbles. In each twelve-handle block the cochain values are
\begin{equation}\label{iv:k34:eq:graph-cochain-values}
 a=(0,0,0,0,1,0,1,1,0,1,0,0),\qquad
 b_{\rm thimble}=2a,\qquad b_{\rm cap}=-1.
\end{equation}
For the cap coefficient, the compression disc minus its matched
even page disc bounds the complement ball. Its inward push has
meridian value zero, and the projected imaginary-parameter
section has Euler index \(-1\). Reversing both discs to the
raw \(e_1=-w_Z\) orientation gives the displayed coefficient
\(-1\). The source, normal and orientation maps in
\eqref{iv:k34:eq:matched-disc-ball} and
\eqref{iv:k34:eq:matched-normal-section} carry this calculation
to the receiving matched discs.

Take the raw period basis \((e_1,e_2)=(-w_Z,-u_*)\).
The integral boundary matrix \(V:\mathbb Z^{12k+1}\to\mathbb Z^2\)
has columns
\[
 (e_2,e_1,e_2,e_2,-e_1-e_2,e_2,-e_1-e_2,-e_1-e_2,
 e_1,-e_1-e_2,e_1,e_1)
\]
in each block and final column \(e_1\), indexed from \(0\)
through \(12k\). The ordered pairing matrix is
\[
 U_{ii}=-1\ (i<12k),\qquad U_{12k,12k}=0,\qquad
 U_{ij}=\det(v_i,v_j)\ (i<j),\qquad U_{ij}=0\ (i>j).
\]
Its skew part is
\(U-U^t=V^t\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)V\),
so its restriction to \(\ker V\) is symmetric. The identity
column and period-basis maps identify these arrays with
\(\partial\) and \(\Theta\) in
\cref{iv:k34:part:meridian-cochain-application}. That integral
presentation gives the right inverse \((s,t)^t\mapsto(t,s,0,\ldots,0)^t\),
the kernel basis and its coefficient inverse, and the primitive
rim quotient. Its fibre-and-rim relation has the unimodular
attaching-torus matrix
\(\left(\begin{smallmatrix}-1&2\\0&1\end{smallmatrix}\right)\).
For a closed column \(c\), the representative \(c+c_4R\)
with entry numbered \(4\) zero gives the inverse to the quotient
map on those representatives. The signed chain map and its
inverse carry this integral presentation to the based model.
Thus both \(b\) and the pairing descend to \(\ker V/\mathbb ZR\).

In block \(j=0,\ldots,k-1\), put
\begin{equation}\label{iv:k34:eq:graph-dual}
 \begin{split}
 x_{{\rm PD},j}={}&(-6j,6j-1,-1,-1,-6j-2,6j+1,\\
                    &-1,-1,-6j-4,6j+3,-1,-1),\\
 x_{{\rm PD},12k}={}&6k.
 \end{split}
\end{equation}
Start block \(j\) with accumulated boundary \(-6je_1\).
For its entries the twelve determinants
\(\det(v_i,\sum_{h<i}x_{{\rm PD},h}v_h)\) are
\[
 (6j,-6j,1,1,6j+1,-6j-1,0,0,6j+3,-6j-4,0,0).
\]
Subtracting them from \(-x_{{\rm PD},i}\) gives
\[
 (0,1,0,0,1,0,1,1,1,1,1,1)
       =\bigl(b_i+(1,0)v_i\bigr)_{i=12j}^{12j+11}.
\]
The accumulated boundary after the block is \(-6(j+1)e_1\),
and its \(b\)-pairing is
\[
 2\{(-6j-2)-1-1+(6j+3)\}=-2.
\]
At the cap, the accumulated boundary \(-6ke_1\) has zero
determinant with \(e_1\). The cap equation is
\(0=-1+(1,0)e_1\), and its coefficient \(6k\) closes
the boundary. Hence, for every \(k>0\),
\[
 Vx_{\rm PD}=0,\qquad U^tx_{\rm PD}=b+V^t(1,0)^t.
\]
For a closed integral column \(c\) this is
\(x_{\rm PD}^tUc=b(c)\). Both sides vanish on the fibre
and primitive rim killed by the product three-handles. The
image of \(x_{\rm PD}\) is therefore the integral
Poincar\'e dual of \(b\) in the closed oriented quotient, and
\begin{equation}\label{iv:k34:eq:graph-square}
 \langle b^2,[\bar X]\rangle=-2k-6k=-8k.
\end{equation}

The ordered boundary rim in that presentation has
\(b(R_{u,F})=-6k\). The identity
\(H_*\wedge K_*=-u_*\wedge H_*\) gives
\([T^2_{H_*K_*}]=-R_{u,F}\), hence in this based model
\[
 b|_{T^2_{H_*K_*}}=2m[dh_*\wedge d\kappa_*].
\]
On the compression cap \(D^2_w\times T^2_{H_*K_*}\), this
boundary class is the pullback of \(2m[dh_*\wedge d\kappa_*]\).
The disc contraction identifies its \(H^2\) with that of the
torus; the fixed-angle section of its boundary projection is
a left inverse to boundary restriction under this identification.
The boundary value thus determines a nonzero cap class.
On the \(I_2\) component \(C_0\), the restriction evaluations
of \(a\) and \(-c_1(N)\) are \(0\) and \(1\), respectively.
The page-line calculation gives \(N^2=-2k\), so the displayed
numerical squares satisfy \(b^2=4N^2\).

For the receiving \(\nu=1\) family, the map
\eqref{iv:k34:eq:cap-graph-transport} pulls the based class
back to \(-b\) and preserves the ordered boundary torus.
Its receiving torus value is therefore \(-2m\). The same
oriented closed-base map gives the receiving square \(-8k\).

\item\leavevmode\par \paragraph{The source frame and the two caps.}\phantomsection
\label{iv:k34:part:cap-comparison}
Take \(\nu=1\), \(m=3k\), \(k>0\), and use the regular
binding \(q=\epsilon=1/t_b>0\), with \(t_b>2\).
The page coordinate in \eqref{iv:k34:eq:page-cover} has
\(\tau=t_b/(t_b-1)\) and the chosen constant root
\(c^m=-(\tau-1)\). Thus
\[
 \zeta=c\eta,\qquad
 q-\epsilon=-\epsilon\zeta^{-m}
             ={1\over\tau\eta^m},\qquad
 {1\over\zeta}={1\over c\eta}.
\]
The complex disc filling the regular page end has coordinate
\(1/\eta\). Its boundary angle is the negative of the
weighted angle \(\beta=\arg\eta/(2\pi)\).
The period coordinates of \eqref{iv:k34:eq:OC.7} give
\begin{equation}\label{iv:k34:eq:cap-boundary}
\begin{aligned}
 (w,\xi,\beta)&\longmapsto
       (w,h=2\xi+\beta,\kappa=\xi)
       \longmapsto(w,x=\xi-\beta,y_B=-\beta),\\
 (\xi,\beta)&=(x-y_B,-y_B)
             =(\kappa,h-2\kappa).
\end{aligned}
\end{equation}
In particular \(u=2H+K\), \(\gamma_B=-3H-K\), and
increasing \(\beta\) at fixed \(\xi\) gives
\(H=-u-\gamma_B\). The page cap is
\[
 C_\beta=S^1_w\times S^1_u\times D^2_\beta .
\]
Here \(z_\beta\) is the real disc coordinate whose
boundary is \(e^{2\pi i\beta}\); its complex page coordinate
is a nonzero constant times \(\overline{z_\beta}\).
The source and line over that disc are the regular product
constructed below. The boundary inclusion to this cap sends
\((x,y_B,w)\) to \((x-y_B,w)\) on fundamental groups.
Its kernel is \(\mathbb Z(1,1,0)=\mathbb ZH\).
Filling \(\gamma_B\) instead gives the quotient
\((x,y_B,w)\mapsto(x,w)\), whose kernel is
\(\mathbb Z(0,1,0)\). An extension of the identity boundary
map would preserve these inclusion kernels; the two
displayed primitive subgroups are unequal.

On a marked regular cusp annulus use the logarithm cover
of the native Tate coordinate \(Z\). Its elliptic periods
and physical line multipliers are
\[
 \omega_1=1,\qquad
 \omega_2={\log(q^2a_{\rm un}(q))\over2\pi i},
 \qquad \chi_1=1,\quad\chi_2=qb_{\rm un}(q).
\]
The logarithms are the branches in the full based period
map of \eqref{iv:k34:eq:OC.3}; \(\Im\omega_2>0\).
The following two maps give a parallel cover frame and
its reciprocal:
\begin{equation}\label{iv:k34:eq:cap-frame}
\begin{aligned}
 (q,Z,V)&\longmapsto
 \left(q,Z,
  \exp\!\left\{{\log|\chi_2|\over2\pi\Im\omega_2}\log Z\right\}V
 \right),\\
 (q,Z,V)&\longmapsto
 \left(q,Z,
  \exp\!\left\{-{\log|\chi_2|\over2\pi\Im\omega_2}\log Z\right\}V
 \right).
\end{aligned}
\end{equation}
These are inverse maps between the two indicated cover
frames, at the same recovered \(q,Z\).
The complete transformed multipliers for the two lattice
generators are
\[
 \exp\!\left\{{i\log|\chi_2|\over\Im\omega_2}\right\},
 \qquad
 \chi_2\exp\!\left\{
       {i\omega_2\log|\chi_2|\over\Im\omega_2}\right\}.
\]
The first has modulus one. The logarithm of the second
modulus is
\(\log|\chi_2|-\log|\chi_2|=0\).
On each fixed-\(q\) elliptic fibre, the trivial connection
in the third coordinate descends to the flat Hermitian
line with these full unitary characters. Its norm in the
native coefficient is the modulus of the exponential in
\eqref{iv:k34:eq:cap-frame}, times \(|V|\).
Both the modulus and phase are part of the frame map.

The source suspension multiplies \(Z\) by
\(q^{-3}c_{\rm un}\) and \(V\) by
\(\lambda q^{-1}d_0\). On the chosen logarithm cover its
source increment is the complete
\(\log(q^{-3}c_{\rm un})\). Hence its coefficient in the
parallel frame is
\[
 \lambda q^{-1}d_0
 \exp\!\left\{
 {\log|\chi_2|\over2\pi\Im\omega_2}
                       \log(q^{-3}c_{\rm un})\right\}.
\]
Take \(L_{\rm line}\) to be its continued full logarithm,
including the based constant. For a sufficiently small
nonzero \(\lambda\), its real part is negative.
In the additive elliptic coordinate the source translation
is \(\log(q^{-3}c_{\rm un})/(2\pi i)\) on this cover.
Choose a smooth degree-one lift \(\mathfrak f:\mathbb R\to\mathbb R\),
equal to zero near zero and one near one, with
\(\mathfrak f(\mathfrak a+1)=\mathfrak f(\mathfrak a)+1\).
Here \(\mathfrak a\in\mathbb R\) is the real suspension
coordinate. In the logarithmic native Tate coordinate the maps are
\begin{equation}\label{iv:k34:eq:cap-suspension}
\begin{aligned}
 (\log Z/(2\pi i),V)&\longmapsto
 \bigl((\log Z+\mathfrak f(\mathfrak a)
                 \log(q^{-3}c_{\rm un}))/(2\pi i),\,
       e^{\mathfrak a\Re L_{\rm line}
                  +i\mathfrak f(\mathfrak a)\Im L_{\rm line}}V\bigr),\\
 (\log Z/(2\pi i),V)&\longmapsto
 \bigl((\log Z-\mathfrak f(\mathfrak a)
                 \log(q^{-3}c_{\rm un}))/(2\pi i),\,
       e^{-\mathfrak a\Re L_{\rm line}
                  -i\mathfrak f(\mathfrak a)\Im L_{\rm line}}V\bigr).
\end{aligned}
\end{equation}
The second formula is evaluated in the target parallel
frame and recovers the initial source point.
On the chosen initial shell \(\|V\|=R_i>0\), the image
norm is \(R_i e^{\mathfrak a\Re L_{\rm line}}\). The inverse reads
\(\mathfrak a=\log(\|V\|/R_i)/\Re L_{\rm line}\) in its marked
fundamental interval and then applies the reciprocal map.
Changing that interval applies the corresponding complete
integer suspension. Substitution proves the full identity
that the map at \(\mathfrak a+1\) equals the map at
\(\mathfrak a\) followed by the full source arrow
\(\mathsf B\). The inverse at \(\mathfrak a+1\) is
\(\mathsf B^{-1}\) followed by the inverse at \(\mathfrak a\).
Differentiating these identities gives every closing jet.

In the native \(V\) frame, compose the first map of
\eqref{iv:k34:eq:cap-frame} before
\eqref{iv:k34:eq:cap-suspension} and its reciprocal after it.
Consequently the coefficient is
\[
 e^{\mathfrak a\Re L_{\rm line}+i\mathfrak f(\mathfrak a)\Im L_{\rm line}}\,
 { \exp\{\log|\chi_2|\log Z/(2\pi\Im\omega_2)\}
  \over
   \exp\{\log|\chi_2|
       (\log Z+\mathfrak f(\mathfrak a)\log(q^{-3}c_{\rm un}))
                   /(2\pi\Im\omega_2)\} } .
\]
The inverse adds the opposite source increment and uses
the reciprocal ratio at that recovered \(Z\).
At one full turn this coefficient is exactly
\(\lambda q^{-1}d_0\). The formula retains the selected
logarithms and all source derivatives, including the
\(dq,d\overline q\) terms of the real norm factor.

The Tate-to-Cartier comparison uses the local defining
functions of the line divisor. For a source map \(\Psi\),
let the vector frames be \(1/f_{\rm source}\) at \(p\)
and \(1/f_D\) at \(\Psi(p)\). The pullback map from the
second fibre to the first has coefficient
\[
 {f_{\rm source}(p)\over f_D(\Psi(p))}.
\]
The forward line map over \(p\mapsto\Psi(p)\) multiplies
by \(f_D(\Psi(p))/f_{\rm source}(p)\).
In the reverse direction \(p\) is recovered by \(\Psi^{-1}\).
The divisor equality makes the two ratios nonzero
units on the Cartier overlaps. At a divisor zero the
corresponding Cartier frame gives the extension.
Thus the root and page maps of
\cref{iv:k34:eq:source-root,iv:k34:eq:root-unit,iv:k34:eq:page-cover,iv:k34:eq:page-inverse}
carry the full complex line coefficient before the
parallel-frame comparison is made.

Over a regular disc about \(t_b\), the source product is
\[
 a\omega_1(t)+b\omega_2(t)\longmapsto
 a\omega_1(t_b)+b\omega_2(t_b),\qquad a,b\in\mathbb R.
\]
The inverse exchanges the two base values and retains
\(a,b\). On its lattice cover take
\(l_i(t)=\log\chi_i(t)-\log\chi_i(t_b)\), zero at \(t_b\).
The line coefficient is
\(e^{-a l_1(t)-b l_2(t)}\), with reciprocal inverse at
the recovered base value. Under the \(i\)-th deck
translation it changes \(\chi_i(t)\) exactly to
\(\chi_i(t_b)\). It therefore descends to the product line.
Extend the flat Hermitian connection at \(t_b\) by pullback
under this full source and line product. In the native
coefficient its connection is
\[
 d+d\log\bigl(e^{-a l_1(t)-b l_2(t)}\bigr)
 +{\log|\chi_2(t_b)|\over2\pi\Im\omega_2(t_b)}
                  d\log Z_{t_b}(a,b),
 \qquad
 Z_{t_b}(a,b)=e^{2\pi i(a\omega_1(t_b)+b\omega_2(t_b))}.
\]
Here
\[
 d\log\bigl(e^{-a l_1-b l_2}\bigr)
       =-l_1\,da-l_2\,db-a\,dl_1-b\,dl_2.
\]
Thus the full complex gauge, including its horizontal
and real-period derivatives, pulls back the chosen target
connection. Choose this pullback metric and connection
on both sides of the regular attaching product collar.
On the fibre \(t=t_b\) they agree with the native flat
boundary metric and connection, since \(l_i(t_b)=0\).
The difference from the fibrewise native connection at
varying \(t\), in the same native frame, is
\[
 d\log\bigl(e^{-a l_1-b l_2}\bigr)
 +{\log|\chi_2(t_b)|\over2\pi\Im\omega_2(t_b)}d\log Z_{t_b}
 -{\log|\chi_2(t)|\over2\pi\Im\omega_2(t)}d\log Z_t .
\]
Here \(Z_t=e^{2\pi i(a\omega_1(t)+b\omega_2(t))}\), with
its chosen continued logarithm. The reciprocal product
transports the chosen cap connection back by the
connection transformation with the inverse coefficient.
The positive ratio between this norm and any chosen
smooth page norm is carried by multiplication by that
ratio and its reciprocal. Along the suspension, the
degree-one radial change is
\[
 V\longmapsto c_{\rm sh}^{F(\mathfrak a)-\mathfrak a}V,
 \qquad \mathfrak a={\log(\|V\|/R_i)\over\log c_{\rm sh}},
 \qquad F(\mathfrak a+1)=F(\mathfrak a)+1.
\]
Here \(c_{\rm sh}=e^{\Re L_{\rm line}}\in(0,1)\) is the
full contraction norm. At the image norm coordinate
\(F(\mathfrak a)\), the inverse multiplies by
\(c_{\rm sh}^{F^{-1}(F(\mathfrak a))-F(\mathfrak a)}\).
An increasing \(F\) carries the ordered shell levels to
the ordered page levels; these formulas give both
directions of the resulting full collar map.

Fill the fixed-sphere end of the compression by the
three-ball and full normal charts of
\cref{iv:k34:eq:normal-whole-seam,iv:k34:eq:normal-global-clutch}.
The compression with this filling is
\(D^2_w\times S^1_H\). Its positive parameter trace,
using \(\kappa=g-\vartheta\), gives
\[
 C_w=D^2_w\times T^2_{H,K}.
\]
On the complete regular collar the source and line map
is the composition of the suspension product, the
Cartier map, and
\(\widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}\)
from \eqref{iv:k34:eq:normal-whole-seam}.
The inverse is the reversed composite of their displayed
inverses. The scalar \(Q_\vartheta^+\), its full Cox action
and its finite-cap conjugate are included in that equation.
The fixed-sphere ball map and its inverse are the complete
ones of the normal proof. Hence this product chart carries
the actual source, line and parameter seams.

For the orientation, let the real radial coordinate
\(\mathfrak r\) increase on a regular compression band
toward its boundary. The positive imaginary period for \(H\) in
\eqref{iv:k34:eq:OC.10} gives the complex torus orientation
\(dw\wedge dh\). Since \(\partial W\) contains this
binding with a minus sign, the compression orientation is
\(\Omega_W=-dw\wedge dh\wedge d\mathfrak r\).
Since \(\vartheta=g-\kappa\), its trace orientation is
\[
 \Omega_W\wedge d\vartheta
       =d\mathfrak r\wedge dw\wedge dh\wedge d\kappa .
\]
The terms involving \(dg\) vanish. Under
\eqref{iv:k34:eq:cap-boundary},
\(dh\wedge d\kappa=-d\xi\wedge d\beta\).
The resulting orientation on \(C_w\) is therefore
the negative of the displayed
\(D^2_w\times S^1_\xi\times S^1_\beta\) product.
On \(C_\beta\) the complex fibre has orientation
\(dw\wedge d\xi\), while the complex page disc has
the negative of the \(z_\beta\) orientation. Thus
\(C_\beta\) has the negative of the
\(S^1_w\times S^1_\xi\times D^2_\beta\) product.
Both caps induce the same boundary orientation
\(-dw\wedge d\xi\wedge d\beta\).
These are the two attachments to the same oriented
page complement.

The gluing \(C_w\cup(-C_\beta)\) is explicit:
\begin{equation}\label{iv:k34:eq:cap-square}
\begin{aligned}
 (z_w,e^{2\pi i\beta})
   &\longmapsto { (z_w,e^{2\pi i\beta})\over
                       \sqrt{1+|z_w|^2}},\qquad |z_w|\leq1,\\
 (e^{2\pi iw},z_\beta)
   &\longmapsto { (e^{2\pi iw},z_\beta)\over
                       \sqrt{1+|z_\beta|^2}},\qquad |z_\beta|\leq1 .
\end{aligned}
\end{equation}
The factor \(S^1_\xi\) is unchanged. The first image
is \(\{(z_1,z_2)\in S^3:|z_1|\leq|z_2|\}\);
its inverse is
\((z_w,e^{2\pi i\beta})=(z_1/|z_2|,z_2/|z_2|)\).
The second image has \(|z_2|\leq|z_1|\) and inverse
\((e^{2\pi iw},z_\beta)=(z_1/|z_1|,z_2/|z_1|)\).
The denominators are nonzero on their respective
closed images. On the boundary both maps send
\((e^{2\pi iw},e^{2\pi i\beta})\) to that pair divided
by \(\sqrt2\). For a full common collar use
\(\phi=\arctan|z_w|\) on the first side and
\(\phi=\pi/2-\arctan|z_\beta|\) on the second:
the resulting map is
\((\sin\phi\,e^{2\pi iw},\cos\phi\,e^{2\pi i\beta})\).
This gives a smooth gluing and its inverse, including
both disc cores and the complete attaching collar.
The preceding orientation calculation identifies it
with the oriented \(S^3\times S^1_\xi\).

Each cap has zero signature: its degree-two intersection
form on the image of relative cohomology is zero, since
its product torus has a disjoint product push-off.
Novikov additivity across this entire closed
three-torus
\cite[Proposition~(7.1), pp.~587--589]{AtiyahSinger1968IIIE}
therefore compares the capped trace with the compact
page \(S'_m\). The page calculation gives
\[
 \sigma(\bar X)=\sigma(S'_m)=-8k,\qquad
 \langle p_1(T\bar X),[\bar X]\rangle=-24k
\]
by the four-dimensional signature formula
\cite[p.~173]{MilnorDifferentialTopology1964}.

\item\leavevmode\par\paragraph{The based page and its ordered thimbles.}
\label{iv:k34:part:based-page-thimbles}
Continue with \(\nu=1\), \(d\in\mathbb Z\), and
\(m=3k\), \(k>0\). Choose \(r_0\ne0\) in the common sufficiently
small parameter disc of the page and norm-shell constructions in
\SeriesRef{night:P3F.31} and part~\ref{iv:k34:part:cap-comparison},
so that \(\Re L_{\rm line}<0\) and their strict shell inequalities
hold. Put \(\lambda_0=r_0^m\). The auxiliary coordinate of the graph is
\(z_0\in D^2\); the ambient product is \(Y_{r_0}\times D^2_{z_0}\).
We construct its map at this fixed source parameter, including
\(z_0=0\), by the following source and parameter squares.

Write \(I_G\) for the source reflection with its reciprocal Cartier
map. For a nonzero complex coefficient \(\mathfrak N\), its
rational-section expression is
\[
 (p,\mathfrak N s_D(p))\longmapsto
               (G-p,\mathfrak N^{-1}s_D(G-p)).
\]
In the vector frames \(s_D/f_\alpha\) at \(p\) and
\(s_D/f_\beta\) at \(G-p\), its coefficient is
\[
 \mathfrak N\longmapsto
              \frac{f_\alpha(p)f_\beta(G-p)}{\mathfrak N}.
\]
The inverse uses the same expression at the recovered source point.
The divisor identity \((G-p)^*D=-D\) makes its numerator a unit
in these paired frames, including the section points. Its full native
cusp expression and reciprocal are
\begin{equation}\label{iv:k34:eq:based-source-map}
 I_G(q,Z,V)=\left(q,\frac{q\mathfrak C(q)}Z,
                         \frac{q\mathfrak E(q)}V\right),\qquad I_G^2=1.
\end{equation}
Use the actual \(o,B_0\) of
part~\ref{iv:k34:part:shorter-endpoint}. Explicitly,
\[
 o(p,\mathfrak N s_D(p))
  =(p+G,q(x(p)-t^2)\mathfrak N s_D(p+G)),
\]
and the inverse divides by \(q(x(p-G)-t^2)\) at the recovered
source point. The full scalar \(tB_0^{-1}o^{-3}\) is a nonzero
constant, with the phase and selected cube root specified there.
The native units are
\[
 \mathfrak C=f_1^2e^{-\log c_{\rm un}/3},\qquad
 \mathfrak E=(f_2/q)^2e^{-(\log d_0+\log(tB_0^{-1}o^{-3}))/3}.
\]
The exterior coefficient \(f_2\) has a simple zero at \(q=0\).
Thus \(f_2/q\) and its reciprocal extend as nonzero holomorphic
functions, with values \(f_2'(0)\) and \(1/f_2'(0)\) there.
The first numerator is the native product \(Z(O)Z(G)\).
All coefficients are evaluated at the preserved base \(q\).
Differentiating a coefficient quotient gives, for example,
\[
 d(q\mathfrak C/Z)=\frac{\mathfrak C+q\mathfrak C'}Z\,dq
                        -\frac{q\mathfrak C}{Z^2}\,dZ;
\]
the reciprocal derivative is evaluated at the recovered point.
The full node expressions below extend these maps across their
zero-coordinate strata.

The target character and root map are
\[
 (\nu,d)\longmapsto(-\nu,-d-4k),\qquad
 I_{\rm cap}=\sigma^{-4k}I_G
  =(tB_0^{-1}o^{-3})^{-1/3}
          [\sigma^{-k}(tB_0^{-1}o^{-3})^{1/3}o]J_f,
\]
\[
 I_{\rm cap}^{-1}
   =J_f[o^{-1}(tB_0^{-1}o^{-3})^{-1/3}\sigma^k]
                (tB_0^{-1}o^{-3})^{1/3}.
\]
The bracketed maps are the full reciprocal good-root lifts in
part~\ref{iv:k34:part:shorter-endpoint}. Since
\(I_G=(t o)J_f\) and \(t=\sigma^{3k}\), their displayed
composition is \(\sigma^{-4k}I_G\). The two cap/ordinary composites agree
on the entire punctured overlap, because
\(\ell'=-\ell-4k\delta\) in
\(\Phi_\ell(\psi)=\psi+\log\sigma\,\Pi\ell/(2\pi i)\).
Their finite-root discrepancy is the complete period
\[
 \Gamma_G(\zeta_m\sigma)-\Upsilon_\sigma\Gamma_G(\sigma)
       =\Pi_{\zeta_m\sigma}(0,-1,-1,1)^t.
\]
The physical last entry is included. The inverse square uses
\(\Phi_\ell^{-1}I_{\rm cap}^{-1}\Phi_{\ell'}\).
Thus both arrows descend over the central good root and through
both affine-generator cuts. On the ordinary overlap
\(I_G t^\nu=t^{-\nu}I_G\), with the same positive parameter angle.

We specify the real level and phase of this source map. In the ordered
real basis \((\gamma,u,w,\delta)\), with
\(u=-\Pi e_u\), write
\[
 \Gamma_G=-\gamma/3+
 \left(\frac{mv-\log(B_0^{-1}o^{-3})/(2\pi i)}3
                    +\frac{\log t}{2\pi i}\right)\delta.
\]
Here \(v=\log r/(2\pi i)\). The full logarithm identity in
\hyperref[iv:k65:part:shorter-endpoint]{the supplying shorter-endpoint proof}
identifies the first summand and the divided logarithm with the
continued logarithm of this actual \(o\); multiplication by \(t\)
gives the displayed raw \(+G\) lift. At the positive root step,
\(\log(B_0^{-1}o^{-3})/(2\pi i)\) decreases by one and
\(\log t/(2\pi i)\) increases by one. Since
\[
 (\Lambda-I)e_\gamma=-3e_u-3e_w-\delta,
\]
the \(o\)-logarithm discrepancy is \(-e_u-e_w\), and that of
\(to\) is \(-e_u-e_w+\delta\), the full word above.
Its real coordinates are obtained from the full real-linear inverse
\(\Pi_{\mathbb R}^{-1}\), whose determinant domain is the actual
marked period domain. In particular, the domain has
\[
 \Im\gamma_1\Im u_2-\Im u_1\Im\gamma_2\ne0.
\]
The first two coordinates are
\[
\begin{gathered}
-\frac13-\frac{\Im u_1}{\Im\gamma_1\Im u_2-\Im u_1\Im\gamma_2}
      \Im\left(\frac{mv-\log(B_0^{-1}o^{-3})/(2\pi i)}3+\frac{\log t}{2\pi i}\right),\\
\frac{\Im\gamma_1}{\Im\gamma_1\Im u_2-\Im u_1\Im\gamma_2}
      \Im\left(\frac{mv-\log(B_0^{-1}o^{-3})/(2\pi i)}3+\frac{\log t}{2\pi i}\right).
\end{gathered}
\]
The remaining two are the real parts after subtracting these two
multiples of \(\gamma,u\). Multiplication by the period matrix
recovers both original complex coordinates. The values
\((w_\circ,h_\circ,\kappa_\circ,\delta_\circ)\) mean the coordinates
of this same point, with
\(h=-3\gamma_{\mathbb R}+2u_{\mathbb R}\) and
\(\kappa=-\gamma_{\mathbb R}+u_{\mathbb R}\).
Thus the full orbit map is
\[
 (w,h,\kappa)\longmapsto
 (w_\circ-w,h_\circ-h,\kappa_\circ-\kappa).
\]
Its inverse subtracts the target coordinates from the same full
values. The fourth coordinate is \(\delta_\circ-\delta\).
Every base derivative of these coordinate values is retained.

On the good root, the invariant level covector is \(e_\gamma^t\).
It takes value one on \(\ell_0\) and zero on \(e_u,e_w,\delta\).
Evaluate it on
\(\Pi_{{\rm cap},\mathbb R}^{-1}
 (\Gamma_G-4k\log\sigma\,\Pi\delta/(2\pi i))\).
Translate the target by the negative of this scalar times
\(\Pi_0\ell_0\). The reciprocal is the opposite full translation.
The displayed integral discrepancy has level zero, and
\(\Lambda\ell_0=\ell_0\); hence the translation and reciprocal
are finite-root equivariant and smooth on the full good-root disc.
They send the image of the zero level to zero.
A root-invariant cutoff, one on the whole root collar and zero
outside a larger annulus, extends this translation by its full
\(\Phi_\ell,\Phi_{\ell'}\) conjugates. The source and line
coefficients are the exponentials of both complex components;
the inverse changes the sign of the entire vector at the recovered base.

For parameter angle \(\vartheta\), the periods satisfy
\(\Pi_\vartheta=\Pi_0(I+m\vartheta e_\delta e_\gamma^t)\).
The full Lie vector \(\Gamma_G\) is independent of \(\vartheta\):
its terms \(-\gamma_\vartheta/3\) and
\(m(v+\vartheta)\delta/3\) cancel their increments.
Consequently the conjugated reflection differs from its based map
by the physical scalar
\[
 \exp\{-2\pi i m\vartheta
                  e_\gamma^t\Pi_{0,\mathbb R}^{-1}\Gamma_G\}.
\]
On the zero-level root chart the preceding translation cancels
this scalar. Equivalently, its moving expression includes the
complete compensation
\(\Pi_\vartheta\ell_0-m\vartheta\delta=\Pi_0\ell_0\).
On its cutoff annulus the remaining exponent is multiplied by
one minus that cutoff. It remains a real physical-circle exponent.
Its reciprocal is kept in the source-line map. The full
\(Q^+_\vartheta\) scalar of
\eqref{iv:k34:eq:origin-whole-seam} is also kept, with its two
Cox coefficients and its cap conjugate in
\eqref{iv:k34:eq:origin-cap-seam}. Their quotient maps are the
identity at every real \(\vartheta\), including all base and
parameter derivatives. These open-collar identities establish the
complete parameter seam of the based orbit map.

The page/root coordinates are
\[
 \zeta=c\eta,\quad c^m=-(\tau-1),\qquad
 t=\frac{t_b\zeta^m}{\zeta^m-1},\quad
 \sigma=\zeta\left(\frac{t_b}{\zeta^m-1}\right)^{1/m}.
\]
Their inverse uses \(\eta=\zeta/c\) and
\(\zeta=\sigma(\sigma^m-t_b)^{-1/m}\).
The selected nonzero root branches satisfy
\[
 \left(\frac{t_b}{\zeta^m-1}\right)^{1/m}
       (\sigma(\zeta)^m-t_b)^{-1/m}=1.
\] The source Weierstrass coordinates
are \((x,y)=(\sigma^{4k}X,\sigma^{6k}Y)\); the inverse on
\(\sigma\ne0\) divides by these powers, and at zero uses the
good-reduction chart. The full Cartier maps accompany these arrows.
In the finite quotient let \(\mathbf w\) be the actual marked
real-torus coordinate of \eqref{iv:k34:eq:finite-generator}. Use
\[
 S=\sigma e^{-2\pi i\nu e_\gamma^t\mathbf w},\quad
 B=e^{-2\pi im\nu e_\gamma^t\mathbf w},\quad t=S^m/B.
\]
The inverse chooses an \(m\)-th root \(B^{1/m}\), recovers
\(e^{-2\pi i\nu e_\gamma^t\mathbf w}=B^{1/m}\) and
\(\sigma=S/B^{1/m}\); its choices form exactly one finite deck orbit.
After \(e_\gamma^t\mathbf w'=-e_\gamma^t\mathbf w\) and
\(\nu'=-\nu\), both \(S\) and \(B\) are unchanged. Thus the cyclic sheet labels
and the zero-level representative agree through the full root disc.

Apply the target character arrow
\eqref{iv:k34:eq:character-line} with \(d'=-d-4k\).
Its exterior coefficient is \(\zeta^{d'}\) and its root
coefficient is \((t_b/(\zeta^m-1))^{-d'/m}\), on the same
selected branch. The reciprocal coefficients give the inverse.
The positive factors in \eqref{iv:k34:eq:character-orbit} give
its full orbit map; the cap orbit chart is unchanged.
It is the identity on the protected cusp, compression and binding
collars, and commutes with the complete parameter transport.
Thus the based target has \(\nu=-1,d=0\), the clockwise
suspension convention of \SeriesRef{night:P3F.31}.

For the Hermitian comparison use the full parallel-frame map
\eqref{iv:k34:eq:cap-frame}, followed by the full suspension
\eqref{iv:k34:eq:cap-suspension}. Its inverse is their reversed
reciprocal composite at the recovered source point. Choose the
target norm by this source-line map; on a regular elliptic fibre
it is flat, since the source map is holomorphic and the line
arrow is the reciprocal of a holomorphic line isomorphism.
The positive ratio to the prescribed page norm gives the radial
map and inverse printed in part~\ref{iv:k34:part:cap-comparison}.
The complete phase remains in the line map. Ordered levels are
indexed by their finite deck representatives; the reciprocal norm
reverses their numerical radii, while reversal of the first real cap coordinate reverses the
suspension displacement, preserving those representative labels.
The degree-one increasing radial interpolation, in those indexed
suspension coordinates, carries the prescribed shell levels to the
page levels. Its reciprocal uses the inverse increasing lift.

On the regular binding use
\(q-\epsilon=-\epsilon\zeta^{-m}\). The complex page-disc
coordinate is \(1/\zeta\). Its phase is
\(\beta_F=h_F-2\kappa_F\), whereas the positive weighted
caller angle is \(\beta=-y_B\). The complete boundary map is
\[
 (w,\xi,\beta)\longmapsto
 (w_\circ-w,\kappa_\circ-\xi,
                         h_\circ-2\kappa_\circ-\beta).
\]
The values here are evaluated at the binding base.
On a regular collar, make that evaluation constant by the full
translation
\[
 \Pi_q\bigl(\Pi_\epsilon^{-1}\Gamma_G(\epsilon,r_0)
                    -\Pi_q^{-1}\Gamma_G(q,r_0)\bigr).
\]
A cutoff equal to one on the full attaching collar and zero on
its outer regular band multiplies the entire vector. The inverse
uses its negative at the same \(q\). The physical coefficient
includes its second complex component. The regular-source product
and the line factor \(e^{-a l_1-b l_2}\), their reciprocals and
the pulled-back boundary connection are the ones of
part~\ref{iv:k34:part:cap-comparison}. In particular the horizontal
derivatives of that full factor are retained.
The smooth binding-radius map \(s(\rho)e^{2\pi i\beta_F}\)
and its inverse \((s^{-1}(|\zeta_{\rm loc}|),\arg\zeta_{\rm loc})\)
carry the entire collar, as in the regular-band construction of
\SeriesRef{night:P3F.31}.

Denote the resulting based orbit map by \(\mathfrak B\).
Its source, root, character, parallel-frame, radial and binding
arrows have just been specified; its inverse applies their displayed
reciprocals in reverse order. All target metrics, quotient charts
and source-line coordinates in this definition are transported by
those full maps. On the selected node use raw \(I_G\):
\[
 (x,y,\eta)\mapsto
 \begin{cases}
 (\mathfrak Cy,\mathfrak C^{-1}x,
          (\mathfrak E/\mathfrak C)\eta^{-1}),&j\text{ even},\\
 (\mathfrak Cy,\mathfrak C^{-1}x,
                            \mathfrak E\eta^{-1}),&j\text{ odd}.
 \end{cases}
\]
They preserve \(q=xy\), carry \(j\) to \(-j\), and their
reciprocals use the same units at the recovered \(q\).
In the target unit coordinates
\((\mathfrak C^{-1}x_F,\mathfrak Cy_F)\), the source map is
\((x,y)\mapsto(y,x)\).
For the compression it therefore reads
\[
 z_F=\overline z,\qquad \phi_F=\pi/2-\phi,
 \qquad g_F\mathfrak B=\kappa_\circ-g.
\]
Both real reversals occur, so the three-dimensional compression
orientation is preserved. The selected even node remains the even
node. The representative \(H^{-1}I_G\) uses the complete deck
\[
 H^{-1}(Z,V)=((a_{\rm un}c_{\rm un}/q)Z,
                                      \lambda b_{\rm un}d_0V)
\]
on its stated nonzero-parameter domain. The selected source uses
the raw node chart displayed above.

Choose the target positive height one-form by the negative pullback
of the caller form under \(\mathfrak B^{-1}\). Since
\(\mathfrak B_*K=-K_F\), its period integral is positive and
its height is \(\kappa_F=\kappa_\circ-\kappa\).
The height-flow and reciprocal of
\eqref{iv:k34:eq:transported-quotient} give
\begin{equation}\label{iv:k34:eq:based-product-map}
 \mathfrak B R_{-\vartheta}^{K}
       =R_{\vartheta}^{K,F}\mathfrak B,\qquad
 (\mathfrak B\times\operatorname{id}_{D^2})(y,z_0)
       =(\mathfrak B y,z_0).
\end{equation}
The inverse product is \((y_F,z_0)\mapsto(\mathfrak B^{-1}y_F,z_0)\).
The source-line lift of this equality is the complete moving-period
and \(Q^+\) square above, with its reciprocal. The finite-cap
charts use that full cap square. On the fixed-sphere ball, the
base reflection and anti-linear lift are the complete Hermitian-ball
maps of \eqref{iv:k34:eq:matched-ball-map}, with the source-line
clutch of \eqref{iv:k34:eq:matched-family-clutch}.
The parameter transports on those charts are the quotient and tube
maps of \cref{iv:k34:eq:transported-quotient,iv:k34:eq:transported-tube}.
These are maps at \(r_0\ne0\) for every \(z_0\in D^2\).
On the incoming graph,
\[
 \kappa_F-g_F= g-\kappa,
 \qquad r_0e^{2\pi i(g-\kappa)}
                  =r_0e^{2\pi i(\kappa_F-g_F)}.
\]
The same flat cutoff is carried on both sides. Hence the product
map carries the graph, its zero-radius part and the whole outer
trace, with the same positive \(\vartheta\).

The regular product uses the flow of
\[
 T=\frac{z_R\partial_{z_R}+z_I\partial_{z_I}}
             {2|z|^2\cos\phi\sin\phi},\qquad dq(T)=1.
\]
Its domain is a closed regular band with \(q>0\), away from the
normalization ends. Patch to the exterior product there and average
under the primitive \(w\)-rotation. The reverse flow is its inverse.
The source and line charts are carried by the full map
\(\mathfrak B\); use the pushforward field on the target.
After the displayed full regular-collar translation, its \(w_F\)
coordinate is the constant binding shift minus \(w\), so this
product preserves the same parametrized primitive circle in the
opposite direction. On the overlap with the even node chart the
unit change \((x_F,y_F)\mapsto
(\mathfrak C^{-1}x_F,\mathfrak Cy_F)\) has its
reciprocal and a single-valued unit logarithm. Interpolating that
entire logarithm on the regular band gives the product-to-node
chart map and its inverse by opposite exponents. All physical
line coefficients are transported at the same recovered source
point. The common collar is fixed throughout. Convex interpolation
of positive height forms and division by their positive period
integrals gives the corresponding height isotopy with inverse flow.
It is fixed on the core; the graph angle is changed simultaneously
by the full difference of incoming height functions.

We now specify the based cycles used in the comparison.
Use the cyclic base \(\zeta\) on both pages. The type-II values
have radius \((t_b-1)^{-1/m}<1\); the cusp values are
\(\zeta_j=e^{2\pi ij/m}\). The compression cuts are
\(\{\zeta\in\mathbb C:\zeta/\zeta_j\in[1,\infty)\}\).
Choose the ring tree of \SeriesRef{night:P3F.31}
between the type-II and cusp circles,
with its entrance at the binding between two cuts, and its ordered
parallel lanes. Its inverse lane isotopy collapses to that same tree.
The finite-root cutoff lies inside the type-II radius; the binding
cutoff lies outside the tree. All other source maps fix the base.
Thus the complete based-page map carries these same ordered stems,
including their endpoints. On the binding collar the full smooth
radius map supplies the entrance and its reciprocal.

In the raw fibre basis \((e_1,e_2)=(-w,-u)\), the boundary map is
\[
 \mathfrak B_*e_1=-e_{1,F},\qquad
 \mathfrak B_*e_2=-e_{2,F}.
\]
Here \(u=2H+K\), and the full based translation is kept in the
point map; it acts trivially on the integral period differences.
The actual based point of the target fibre is the image of the
caller point under \(\mathfrak B\), including its complete line
coordinate. For the peripheral transport of \SeriesRef{night:P3F.31}
\[
 P_j(z)=A^jz+t_j,\quad
 t_j=\sum_{l=0}^{j-1}A^l(0,-1)^t,\quad
 P_j^{-1}(z)=A^{-j}(z-t_j),
\]
use the full caller transport
\begin{equation}\label{iv:k34:eq:based-thimble-transport}
 \mathfrak B_j^{-1}P_j\mathfrak B_0,
 \qquad \mathfrak B_0^{-1}P_j^{-1}\mathfrak B_j .
\end{equation}
The subscripts here restrict the same based map to the corresponding
fibres and line charts. Their compositions are identities with all
basepoint shifts retained. The source linear part is \(A^j\),
since conjugation by \(-I\) commutes with \(A^j\).
The physical-line part is the same full composite of the
Cartier coefficients; multiplication or division always occurs at
the source point recovered by the preceding arrow. This carries the
negative Abel cocycle and each full peripheral word.

At each type-II value take the same two positive-node deformation
as in \SeriesRef{night:P3F.31}, pulled back by the full source map
and its reciprocal.
At each \(I_2\) value take the same separated two-node deformation.
The deformation parameter and the cyclic base are retained; applying
the reciprocal source map restores each original fibre and its full
line. Consequently the four ordered vanishing-cycle columns in
block \(j\), in the caller raw basis, are the columns of
\SeriesRef{night:P3F.31}
\[
 A^je_2,\quad A^je_1,\quad A^{j+1}e_1,\quad A^{j+1}e_1.
\]
Orient the caller thimble to have that boundary column. Since the
source map keeps the radial stem and reverses its parametrized
vanishing circle, it maps that thimble to the negative of the
corresponding oriented supplying thimble. This holds for both nodes of
both fibre types, with the full unit chart at the \(I_2\) endpoints.
The regular fibre map is the holomorphic source map \(p\mapsto G-p\)
followed by the specified source translations and period products;
it has degree \(+1\) on that oriented fibre. Hence the relative-chain
and fibre maps are
\begin{equation}\label{iv:k34:eq:based-ordered-chains}
 \Delta_i\longmapsto-\Delta_{i,F},\qquad
 e_a\longmapsto-e_{a,F}\ (a=1,2),\qquad
 F_{\rm fib}\longmapsto F_{{\rm fib},F}.
\end{equation}
The inverse uses the same signs and the reciprocal source maps.
The boundary square commutes, because both its thimble and cycle
columns change sign. The ordered intersection form is carried by
this oriented page map with the displayed order of each \(I_2\) pair
and of the peripheral blocks.

Use the reference-fibre radial sweep of \SeriesRef{night:P3F.31},
away from the
compression cuts, by applying the product inverse
\((\mathfrak B\times\operatorname{id})^{-1}\) to its entire
parametrized sweep. Its inverse is the product map itself.
The real radial parameter is retained. On the incoming collar its
normal and line coordinates are the full transported ones above;
the physical line map is reciprocal, so its dual evaluation is
carried through that full reciprocal. The target sweep is the
positive-normal sweep of \SeriesRef{night:P3F.31}; its
caller normal section is its explicit inverse derivative image.
Every possible sweep intersection is therefore carried to the same
ordered node, with the local full node square just proved.
The strips defining the primitive rim and the zero-section reference
are pulled back by this same map. Their boundaries, basepoint paths
and added fibre coefficients are consequently fixed by the full
chain correspondence. The matched cap disc, inward normal and
meridian calculation use these particular transported data.

\item The matched cap and its normal.\phantomsection
\label{iv:k34:part:matched-cap-normal}
Continue with \(\nu=1\), \(m=3k\), \(k>0\), \(d\in\mathbb Z\), and the fixed \(r_0\ne0\) of the based-page map. The matrices below use its two displayed unit products and its parameter and cap charts.
\paragraph{The full ball and spinor arrow.}\phantomsection
At fixed \(r_0\ne0\), write
\[
 {\mathfrak{a}}=a_{\rm un}c_{\rm un}\mathfrak C\big|_{q=0},\qquad
 {\mathfrak{f}}=\lambda_0b_{\rm un}d_0\mathfrak E\big|_{q=0},\qquad\lambda_0=r_0^m.
\]
Both coefficients are nonzero. The symbols in this calculation
denote these complete products in the source and line
frames. Set
\[
 {\mathfrak{m}}=\begin{pmatrix}0&{\mathfrak{a}}\\1&0\end{pmatrix},\qquad
 {\mathfrak{j}}=\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 {\mathfrak{q}}v={\mathfrak{j}}\overline v.
\]
The fixed sphere is the rank-one boundary of the closed ball
\(\{{\mathfrak{h}}={\mathfrak{h}}^*\ge0:\operatorname{tr}{\mathfrak{h}}=1\}\).
In the chart with vector \((Z,1)^t\), multiplication by \({\mathfrak{m}}\)
gives the full base map \(Z\mapsto {\mathfrak{a}}/Z\).
On the complete closed ball use
\begin{equation}\label{iv:k34:eq:matched-ball-map}
 {\mathfrak{h}}\longmapsto\frac{{\mathfrak{m}}{\mathfrak{h}}{\mathfrak{m}}^*}{\operatorname{tr}({\mathfrak{m}}{\mathfrak{h}}{\mathfrak{m}}^*)},\qquad
 {\mathfrak{h}}'\longmapsto
 \frac{{\mathfrak{m}}^{-1}{\mathfrak{h}}'({\mathfrak{m}}^{-1})^*}
      {\operatorname{tr}({\mathfrak{m}}^{-1}{\mathfrak{h}}'({\mathfrak{m}}^{-1})^*)}.
\end{equation}
Each denominator is strictly positive on the entire closed ball,
including its rank-one boundary, because its matrix is nonzero
positive semidefinite. Substitution gives both identities.
The real three-dimensional determinant is
\(|\det {\mathfrak{m}}|^4/\operatorname{tr}({\mathfrak{m}}{\mathfrak{h}}{\mathfrak{m}}^*)^4>0\).
It follows directly by diagonalizing the positive polar factor
of \({\mathfrak{m}}\); the unitary factors act by rotations, and a diagonal
positive factor gives that displayed derivative by substitution.
The displayed map retains its modulus and both polar factors.

For a boundary line \(\ell\subset\mathbb C^2\), write the two
normal vectors as \(n_0,n_1\in\ell\). The native two-chart
normal arrow is exactly
\[
 (n_0,n_1)\longmapsto({\mathfrak{m}}n_1/{\mathfrak{f}},({\mathfrak{f}}/{\mathfrak{a}}){\mathfrak{m}}n_0).
\]
Indeed in the first chart \(n_i=c_i(Z,1)^t\), whereas the
second target vector is \((1,Z/{\mathfrak{a}})^t\), and
\({\mathfrak{m}}(Z,1)^t={\mathfrak{a}}(1,Z/{\mathfrak{a}})^t\). Its coefficients are therefore
\(({\mathfrak{a}}/{\mathfrak{f}})c_1,{\mathfrak{f}}c_0\), with the paired reciprocal from the second chart.

The full positive-weight spinor trivialization is
\({\mathfrak{z}}={\mathfrak{q}}n_0+n_1\). At a rank-one projector \({\mathfrak{h}}\) its inverse
reads \(n_1={\mathfrak{h}}{\mathfrak{z}}\), \(n_0=-{\mathfrak{q}}(I-{\mathfrak{h}}){\mathfrak{z}}\).
Consequently its target spinor is \({\mathfrak{c}}({\mathfrak{h}})\overline {\mathfrak{z}}\), where
\[
\begin{split}
 {\mathfrak{c}}({\mathfrak{h}})&=\overline {\mathfrak{f}}^{-1}{\mathfrak{j}}\overline {\mathfrak{m}}\,\overline {\mathfrak{h}}
       -({\mathfrak{f}}/{\mathfrak{a}}){\mathfrak{m}}{\mathfrak{j}}(I-\overline {\mathfrak{h}})\\
 &=-\frac {\mathfrak{f}}{\mathfrak{a}} {\mathfrak{m}}{\mathfrak{j}}\left[I+({\mathfrak{d}}-I)\overline {\mathfrak{h}}\right],\qquad
 {\mathfrak{d}}=\operatorname{diag}(|{\mathfrak{f}}|^{-2},|{\mathfrak{a}}|^2|{\mathfrak{f}}|^{-2}).
\end{split}
\]
The second equality follows by multiplying the displayed matrices.
This same expression defines the arrow on the whole closed ball.
Its bracket is invertible everywhere. In the interior, its product
on the right by \(\overline {\mathfrak{h}}^{-1}\) is
\(\overline {\mathfrak{h}}^{-1}-I+{\mathfrak{d}}\), a positive Hermitian matrix, since
all eigenvalues of \({\mathfrak{h}}\) lie in \((0,1)\).
On the rank-one boundary its determinant is
\(\operatorname{tr}({\mathfrak{d}}\overline {\mathfrak{h}})>0\).
The reciprocal spinor map is
\[
 {\mathfrak{z}}=\overline{{\mathfrak{c}}({\mathfrak{h}})^{-1}{\mathfrak{z}}'},
\]
with \({\mathfrak{h}}\) read by the complete inverse base map above.
This gives one smooth formula over the full parameter family.
For a physical-circle coefficient \({\mathfrak P}\in S^1\), the map is
anti-equivariant:
\({\mathfrak{c}}({\mathfrak{h}})\overline{{\mathfrak P}{\mathfrak{z}}}
={\mathfrak P}^{-1}{\mathfrak{c}}({\mathfrak{h}})\overline {\mathfrak{z}}\).
Every positive, determinant-phase and unitary factor remains
in this full coefficient and its reciprocal.

\paragraph{Angular coefficient and axial covariance.}
In the raw normal coefficient family on a fixed parameter circle,
\({\mathfrak{f}}_\vartheta=e^{2\pi im\vartheta}{\mathfrak{f}}\) and \({\mathfrak{a}}\) is fixed.
The positive matrix \({\mathfrak{d}}\) is unchanged and
\[
 {\mathfrak{c}}_\vartheta({\mathfrak{h}})=e^{2\pi im\vartheta}{\mathfrak{c}}({\mathfrak{h}}),\qquad
 {\mathfrak{z}}'=e^{2\pi im\vartheta}{\mathfrak{c}}({\mathfrak{h}})\overline {\mathfrak{z}},
\qquad {\mathfrak{z}}=\overline{{\mathfrak{c}}({\mathfrak{h}})^{-1}e^{-2\pi im\vartheta}{\mathfrak{z}}'}.
\]
Since \(m\in\mathbb Z\), this is a smooth family on the positive
parameter circle, including every endpoint derivative.
For a unit axial matrix \({\mathfrak{s}}=\operatorname{diag}({\mathfrak{t}},{\mathfrak{t}}^{-1})\),
\(|{\mathfrak{t}}|=1\), the complete identities are
\[
 {\mathfrak{m}}{\mathfrak{s}}={\mathfrak{s}}^{-1}{\mathfrak{m}},\qquad
 {\mathfrak{c}}({\mathfrak{s}}{\mathfrak{h}}{\mathfrak{s}}^*)\overline {\mathfrak{s}}={\mathfrak{s}}^{-1}{\mathfrak{c}}({\mathfrak{h}}).
\]
They follow from \({\mathfrak{j}}{\mathfrak{s}}^{-1}={\mathfrak{s}}{\mathfrak{j}}\) and the commutation of \({\mathfrak{d}}\)
with \({\mathfrak{s}}\). These are the full source/target axial-clutch squares
on the entire ball, with their reciprocal equations.

\paragraph{Fixed source parameter and the auxiliary disc.}
Equation \eqref{iv:k34:eq:based-product-map} supplies
\(\mathfrak B R^K_{-\vartheta}=R^{K,F}_\vartheta\mathfrak B\)
and \((y,z_0)\mapsto(\mathfrak B y,z_0)\) at fixed
\(\lambda_0=r_0^m\ne0\), with full inverse
\((y_F,z_0)\mapsto(\mathfrak B^{-1}y_F,z_0)\).
The source family coordinate remains \(r_0\) at \(z_0=0\).
In the full target unit chart the node arrow is \((x,y)\mapsto(y,x)\),
so \(z_F=\overline z\), \(\phi_F=\pi/2-\phi\) and
\(g_F\mathfrak B=\kappa_\circ-g\).
Hence \(\kappa_F-g_F=g-\kappa\) is the exact graph-phase identity.
The three-dimensional compression orientation is preserved,
whereas the complex orientation of the matched disc is reversed.
The normal formulas are defined at this fixed nonzero \(\lambda_0\) throughout the auxiliary disc.

\paragraph{The full nonunit cap charts and the parameter seam.}
We give complete cap charts for the Cox coefficient triple
\((\Xi_1,\Xi_2,\Xi_3)\) of the normal proof, with
\(\Xi_1\Xi_2\Xi_3=1\). Its powers use the full logarithms,
including the quadratic middle exponential. Put
\[
 {\mathfrak{s}}_\vartheta=\operatorname{diag}
       (\exp(\tfrac12\log\Xi_1),\exp(-\tfrac12\log\Xi_1)),
 \qquad {\mathfrak{r}}_\vartheta=\Xi_3\exp(\tfrac12\log\Xi_1).
\]
This is a factorization of the full arrow: multiplication by
\({\mathfrak{s}}_\vartheta\) on both tautological vectors, followed by
\((n_0,n_1)\mapsto({\mathfrak{r}}_\vartheta^{-1}n_0,
{\mathfrak{r}}_\vartheta n_1)\), has coefficients
\((\Xi_1,\Xi_2,\Xi_3)\) in the first Cox chart.
Changing the continued square root replaces \({\mathfrak{s}},{\mathfrak{r}}\) by
\(-{\mathfrak{s}},-{\mathfrak{r}}\). The full base map is unchanged:
\({\mathfrak{h}}_{-{\mathfrak{s}}}={\mathfrak{h}}_{\mathfrak{s}}\), where \({\mathfrak{h}}_{\mathfrak{s}}={\mathfrak{s}}{\mathfrak{h}}{\mathfrak{s}}^*/\operatorname{tr}({\mathfrak{s}}{\mathfrak{h}}{\mathfrak{s}}^*)\).
Moreover \({\mathfrak{e}}_{-{\mathfrak{s}}}({\mathfrak{h}})=-{\mathfrak{e}}_{\mathfrak{s}}({\mathfrak{h}})\) and
\({\mathfrak{l}}_{-{\mathfrak{r}}}({\mathfrak{h}}_{\mathfrak{s}})=-{\mathfrak{l}}_{\mathfrak{r}}({\mathfrak{h}}_{\mathfrak{s}})\). Thus the two negatives
cancel in the complete spinor composite, on the whole ball and
with every parameter derivative. Both continued root branches
give the same displayed chart.

For any displayed determinant-one matrix \({\mathfrak{s}}\), the full closed-ball
base map is \({\mathfrak{h}}\mapsto {\mathfrak{h}}_{\mathfrak{s}}={\mathfrak{s}}{\mathfrak{h}}{\mathfrak{s}}^*/\operatorname{tr}({\mathfrak{s}}{\mathfrak{h}}{\mathfrak{s}}^*)\).
Its spinor coefficient is
\[
 {\mathfrak{e}}_{\mathfrak{s}}({\mathfrak{h}})=({\mathfrak{s}}^*)^{-1}(I-{\mathfrak{h}})+{\mathfrak{s}}{\mathfrak{h}}.
\]
On the rank-one boundary this follows by applying \({\mathfrak{s}}\) to
\(n_0,n_1\), since \({\mathfrak{q}}{\mathfrak{s}}{\mathfrak{q}}=-({\mathfrak{s}}^*)^{-1}\).
For the polar factorization \({\mathfrak{s}}={\mathfrak{u}}{\mathfrak{p}}\), with \({\mathfrak{p}}>0\),
\[
 {\mathfrak{e}}_{\mathfrak{s}}({\mathfrak{h}})={\mathfrak{u}}{\mathfrak{p}}^{-1}\{I+({\mathfrak{p}}^2-I){\mathfrak{h}}\}.
\]
The bracket is invertible by the same interior positive-matrix
argument and rank-one determinant argument as above. Its inverse
is \({\mathfrak{e}}_{\mathfrak{s}}({\mathfrak{h}})^{-1}\), evaluated at the base recovered by \({\mathfrak{s}}^{-1}\).
The full nonunit factor is in this source-chart extension.

For the physical scalar use, at the recovered ball base,
\[
 {\mathfrak{l}}_{\mathfrak{r}}({\mathfrak{h}})=\frac{{\mathfrak{r}}}{|{\mathfrak{r}}|}
       \exp\{\log|{\mathfrak{r}}|(2{\mathfrak{h}}-I)\},\qquad
 {\mathfrak{l}}_{\mathfrak{r}}({\mathfrak{h}})^{-1}={\mathfrak{l}}_{{\mathfrak{r}}^{-1}}({\mathfrak{h}}).
\]
At a rank-one projector this is
\(\overline{\mathfrak{r}}^{-1}(I-{\mathfrak{h}})+{\mathfrak{r}} {\mathfrak{h}}\), the exact scalar
arrow on \({\mathfrak{q}}n_0+n_1\). The fixed-base identity
\({\mathfrak{l}}_{{\mathfrak{r}}_2}{\mathfrak{l}}_{{\mathfrak{r}}_1}={\mathfrak{l}}_{{\mathfrak{r}}_2{\mathfrak{r}}_1}\) retains both
real logarithms and the complete single-valued phases.
The full cap chart is therefore
\[
 ({\mathfrak{h}},{\mathfrak{z}})\longmapsto
 ({\mathfrak{h}}_{{\mathfrak{s}}_\vartheta},
  {\mathfrak{l}}_{{\mathfrak{r}}_\vartheta}({\mathfrak{h}}_{{\mathfrak{s}}_\vartheta}){\mathfrak{e}}_{{\mathfrak{s}}_\vartheta}({\mathfrak{h}}){\mathfrak{z}}),
\]
with inverse first recovering \({\mathfrak{h}}\) and then applying the two
inverse matrices in reverse order. Source and target use their
opposite-\(\nu\) triples. Their full collar transitions
are the successive chart composites displayed below.

Include \((Q_\vartheta^+)^{-1}\) in each source comparison exactly
as in \eqref{iv:k34:eq:normal-whole-seam}; its full physical
coefficient is \(e^{-2\pi i\nu m\vartheta(\vartheta+1)}\).
On the finite cap it is its complete ordinary-to-cap conjugate.
Denote the resulting complete cap chart by \({\mathfrak{G}}_\vartheta^\nu\).
Every factor has just been specified, and its inverse reverses those
factors at their recovered bases. Its endpoint-collar transition is
\[
 {\mathfrak{g}}_\nu(s)={\mathfrak{G}}_{1+s}^\nu({\mathfrak{G}}_s^\nu)^{-1}.
\]
This transition is defined on the entire endpoint collar.
On the rank-one boundary it is
exactly the source Cox/line transition, because the displayed charts
restrict to the full Cox triple and to the full scalar \(Q^+\).
In particular \(Q_{1+s}^+(Q_s^+)^{-1}=e^{4\pi i\nu ms}\),
and the opposite character has the reciprocal scalar.
The resolved period arrow of the normal proof is applied before restricting to the fixed-edge chart.

The cap chart from the normal-clutch proof is the full source comparison
\(\widetilde\varepsilon_\vartheta(Q_\vartheta^+)^{-1}\)
of \eqref{iv:k34:eq:normal-whole-seam}, with inverse
\(Q_\vartheta^+\widetilde\varepsilon_\vartheta^{-1}\),
and its filled sphere and normal chart is the transported
\(\mathcal R_\vartheta\Psi_0\) construction in
\hyperref[iv:k34:part:normal-clutch]{the normal-clutch proof}.
Its reciprocal is \(\Psi_0^{-1}\mathcal R_\vartheta^{-1}\).
On a finite cap the scalar factor is exactly
\(\Phi_v(Q_\vartheta^+)^{-1}\Phi_v^{-1}\), with inverse
\(\Phi_vQ_\vartheta^+\Phi_v^{-1}\). Denote this combined
source, line, filled-sphere and normal chart by \({\mathfrak{o}}_\vartheta^\nu\).
The positive normal chart in that definition is
\(\operatorname{Hopf}\circ\Sigma^{-1}\); its unitary spinor
factor is \(q_H\mapsto\jmath q_H\imath\), with inverse
\(q_H\mapsto\jmath^{-1}q_H\imath^{-1}\). These are precisely
the full positive and unitary factors of the displayed Cox triple.

Here is its initial frame dictionary to the tautological spinor
used above. In \eqref{iv:k34:eq:normal-quaternion}, write the
complex coefficient column of \(q_H\) as
\[
 \begin{pmatrix}\eth-\overline Z\,\overline\mho\\
                 \overline\mho+Z\eth\end{pmatrix}.
\]
For \(n_0=\eth(Z,1)^t\), \(n_1=\mho(Z,1)^t\), the exact
forward and reciprocal maps are
\[
 {\mathfrak z}={\mathfrak v}(Z)\,
       \overline{\begin{pmatrix}\eth-\overline Z\,\overline\mho\\
                         \overline\mho+Z\eth\end{pmatrix}},
 \qquad
 \begin{pmatrix}\eth-\overline Z\,\overline\mho\\
                 \overline\mho+Z\eth\end{pmatrix}
       =\overline{{\mathfrak v}(Z)^{-1}{\mathfrak z}},
\]
where
\[
 {\mathfrak v}(Z)=\frac1{1+|Z|^2}
 \begin{pmatrix}1-|Z|^2&2Z\\-2\overline Z&1-|Z|^2\end{pmatrix}
       \in SU(2).
\]
Multiplication gives \({\mathfrak z}={\mathfrak q}n_0+n_1\)
exactly. The second Cox chart gives the same map and its limit
at \(Z=\infty\) is \(-I\).

This dictionary extends through the filled ball by the
stereographic construction used for \(\Psi_0\). To specify that
choice completely, put
\[
 {\mathfrak x}({\mathfrak h})=
 \begin{pmatrix}{\mathfrak h}_{22}-{\mathfrak h}_{11}&2{\mathfrak h}_{12}\\
              -2{\mathfrak h}_{21}&{\mathfrak h}_{22}-{\mathfrak h}_{11}
 \end{pmatrix}.
\]
Its quaternion norm is the Bloch radius \({\mathfrak y}\); it
lies in the real three-plane perpendicular to the quaternion \(i\),
represented by \(\operatorname{diag}(i,-i)\).
Choose a smooth radial function \({\mathfrak k}\) equal to
\({\mathfrak y}\) near zero and to one on the entire boundary
collar. Set \({\mathfrak w}=({\mathfrak k}({\mathfrak y})/
{\mathfrak y}){\mathfrak x}({\mathfrak h})\), using its smooth
value at zero. The complete extension and its inverse are
\[
 {\mathfrak v}({\mathfrak h})=
 \frac{2{\mathfrak w}+(|{\mathfrak w}|^2-1)\operatorname{diag}(i,-i)}
      {1+|{\mathfrak w}|^2},\qquad
 {\mathfrak v}({\mathfrak h})^{-1}={\mathfrak v}({\mathfrak h})^*.
\]
Its boundary restriction is the displayed \({\mathfrak v}(Z)\).
Let \(\operatorname{col}_{1,j}(q_H)\) mean its complex coefficient
column in the ordered quaternion basis \((1,j)\); its inverse
sends \((u,v)^t\) to \(u+jv\). Complex conjugation of such a
column below is entrywise. The full initial rank-four frame map is
\[
 {\mathfrak T}:({\mathfrak h},q_H)\longmapsto
 ({\mathfrak h},{\mathfrak v}({\mathfrak h})
            \overline{\operatorname{col}_{1,j}(q_H)}),
\]
with reciprocal
\[
 ({\mathfrak h},{\mathfrak z})\longmapsto
 \left({\mathfrak h},\operatorname{col}_{1,j}^{-1}
       \left(\overline{{\mathfrak v}({\mathfrak h})^{-1}{\mathfrak z}}\right)\right).
\]
The induced rank-three normal map uses its transported Hopf chart.

Type the initial and target coordinate maps separately. The chart
\({\mathfrak o}_\vartheta^\nu\) has quaternion-column input and
output, and \({\mathfrak G}_\vartheta^\nu\) has spinor-column
input and output. Write \({\mathfrak T}_{\rm in}\) and
\({\mathfrak T}_{\rm out,\nu,\vartheta}\) for the displayed
frame dictionary on these initial and target charts. The latter
uses \({\mathfrak v}\) at the full moved sphere or ball base,
after the positive-Hopf coordinate change; its inverse first
recovers that base and then applies the displayed reciprocal column
map. On the boundary the complete coordinate square is
\[
 {\mathfrak G}_\vartheta^\nu {\mathfrak T}_{\rm in}
   ={\mathfrak T}_{\rm out,\nu,\vartheta}
                            {\mathfrak o}_\vartheta^\nu.
\]
This follows by substituting the full Cox triple into both initial
and target column dictionaries; the same scalar \(Q^+\) and its
\(\Phi_v\)-conjugate occur on both sides.

Express the spinor cap chart in those quaternion coordinates as
\[
 {\mathfrak b}_\vartheta^\nu
   ={\mathfrak T}_{\rm out,\nu,\vartheta}^{-1}
            {\mathfrak G}_\vartheta^\nu{\mathfrak T}_{\rm in},
 \qquad
 ({\mathfrak b}_\vartheta^\nu)^{-1}
   ={\mathfrak T}_{\rm in}^{-1}({\mathfrak G}_\vartheta^\nu)^{-1}
            {\mathfrak T}_{\rm out,\nu,\vartheta}.
\]
Thus the relative coordinate map and its reciprocal are
\({\mathfrak b}_\vartheta^\nu({\mathfrak o}_\vartheta^\nu)^{-1}\)
and \({\mathfrak o}_\vartheta^\nu({\mathfrak b}_\vartheta^\nu)^{-1}\).
Their boundary restrictions are the identity by the typed square.
Their full endpoint-collar square is
\[
 ({\mathfrak b}_{1+s}^\nu({\mathfrak o}_{1+s}^\nu)^{-1})
 ({\mathfrak o}_{1+s}^\nu({\mathfrak o}_s^\nu)^{-1})
 =({\mathfrak b}_{1+s}^\nu({\mathfrak b}_s^\nu)^{-1})
  ({\mathfrak b}_s^\nu({\mathfrak o}_s^\nu)^{-1}).
\]
All matrices are evaluated at the recovered or moved ball base
specified by the adjacent arrow. This identifies the seam of \({\mathfrak o}\)
with the seam of \({\mathfrak b}\), including every derivative. The regular
parameter derivative is the full block in
\eqref{iv:k34:eq:normal-parameter-derivative}; its common factors
cancel in \eqref{iv:k34:eq:normal-global-clutch} with the displayed
reciprocal block.

Let \(\mathcal C_\vartheta\) be the complete Hermitian-base and
spinor map above with coefficient
\(e^{2\pi im\vartheta}{\mathfrak{c}}({\mathfrak{h}})\). On the closed ball times the
positive parameter circle the comparison and its inverse are
\begin{equation}\label{iv:k34:eq:matched-family-clutch}
 {\mathfrak{G}}_\vartheta^{-\nu}\mathcal C_\vartheta
                  ({\mathfrak{G}}_\vartheta^\nu)^{-1},\qquad
 {\mathfrak{G}}_\vartheta^\nu\mathcal C_\vartheta^{-1}
                  ({\mathfrak{G}}_\vartheta^{-\nu})^{-1}.
\end{equation}
These formulas use the spinor cap coordinates. In quaternion
coordinates their full expression is obtained by postcomposing
with \({\mathfrak T}_{\rm out,-\nu,\vartheta}^{-1}\) and
precomposing with \({\mathfrak T}_{\rm out,\nu,\vartheta}\).
Conjugating by the relative coordinate maps just proved gives,
in the \({\mathfrak o}\) charts, the complete family
\[
 {\mathfrak o}_\vartheta^{-\nu}{\mathfrak T}_{\rm in,-\nu}^{-1}
 \mathcal C_\vartheta {\mathfrak T}_{\rm in,\nu}
                       ({\mathfrak o}_\vartheta^\nu)^{-1},
\]
with reciprocal
\[
 {\mathfrak o}_\vartheta^\nu{\mathfrak T}_{\rm in,\nu}^{-1}
 \mathcal C_\vartheta^{-1}{\mathfrak T}_{\rm in,-\nu}
                       ({\mathfrak o}_\vartheta^{-\nu})^{-1}.
\]
Here the two initial dictionaries are the restrictions of the
same formula to the source and target initial charts. The first
expression follows by cancellation of the full
\({\mathfrak b}({\mathfrak o})^{-1}\) conjugations; the second
is its reciprocal in reverse order. In spinor coordinates the
full seam equation is
\[
 \bigl({\mathfrak{G}}_{1+s}^{-\nu}\mathcal C_{1+s}
                   ({\mathfrak{G}}_{1+s}^\nu)^{-1}\bigr){\mathfrak{g}}_\nu(s)
 ={\mathfrak{g}}_{-\nu}(s)
   \bigl({\mathfrak{G}}_s^{-\nu}\mathcal C_s({\mathfrak{G}}_s^\nu)^{-1}\bigr).
\]
Here \(\mathcal C_{1+s}=\mathcal C_s\), including all derivatives,
by the integral \(m\). This equation holds on a whole open collar.
The reciprocal equation is obtained by inverting these complete
composites, in the displayed reverse order.

The ordinary source square also keeps the full nonunit coefficient:
\[
 I_GD_{a,\vartheta}=D_{-a,\vartheta}I_G,\qquad
 I_GQ_{\nu,\vartheta}^+=Q_{-\nu,\vartheta}^+I_G.
\]
Both equalities follow by substituting
\(I_G(Z,V)=(q\mathfrak C/Z,q\mathfrak E/V)\) and
\(D_{a,\vartheta}(Z,V)=(U_K^aZ,(W_K\lambda_\vartheta^2)^aV)\).
The reciprocal expressions use the same recovered base.
Consequently the full cut arrow
\(D_{-\nu\vartheta,\vartheta}Q_{\nu,\vartheta}^+\)
intertwines with its opposite-\(\nu\) arrow, including the
complete quadratic scalar and both chosen logarithms.

The boundary restriction is the full nonunit Cox square.
Indeed its first-to-second reflection is
\((Z,c_0,c_1)\mapsto(Z/{\mathfrak{a}},({\mathfrak{a}}/{\mathfrak{f}})c_1,{\mathfrak{f}}c_0)\).
The opposite-\(\nu\) second-chart triple is
\((\Xi_1,\Xi_3,\Xi_2)\). Both composites are exactly
\[
 (\Xi_1 Z/{\mathfrak{a}},\ \Xi_3({\mathfrak{a}}/{\mathfrak{f}})c_1,\ \Xi_2{\mathfrak{f}}c_0).
\]
This includes the positive moduli, continued logarithms and middle
exponential. Physical scalars are inverted by the anti-linear
reflection; the two complete \(Q^+\) factors consequently cancel
in this square, while both remain in the coordinate composites.
On the regular period chart the same map has the full scalar
\(\exp(-2\pi im\vartheta e_\gamma^t
\Pi_{0,\mathbb R}^{-1}\Gamma_G)\) of the based-page proof.
The full source-line coordinate arrows there conjugate this
expression to the Cox expression just checked. Their inverse
conjugation restores both complex Lie components. On the finite
zero-level chart use the compensating moving-column gauge of the
based-page proof. Thus the regular, node and finite cap charts use the same
Cartier arrow with its full coefficient.

All positive matrices above also specify the target normal metric
by transport. In each complete cap chart its Hopf coordinate is
the source coordinate composed with the full inverse, followed by
the stated real normal reflection. Thus the nonunit factors are
applied before quotienting in these transported smooth charts. The full cap spinor arrow is
anti-equivariant under the physical circle. Both cap overlaps have
the transition square obtained by substituting these full
source, target and reciprocal matrices; their associated circle
line maps invert the complete transition coefficient.

\paragraph{The common incoming circle and the matched discs.}
Use the fixed product \(\mathfrak B\times\operatorname{id}_{D^2}\)
of \eqref{iv:k34:eq:based-product-map}. Its inverse is
\(\mathfrak B^{-1}\times\operatorname{id}_{D^2}\).
The product embedding into the source family has projections
\((y,z_0)\mapsto(r_0,y)\) and \((y,z_0)\mapsto z_0\).
Consequently \(\lambda=\lambda_0\) even at \(z_0=0\).
The full derivative is \(D\mathfrak B\oplus I_2\), with
inverse \(D\mathfrak B^{-1}\oplus I_2\) at the recovered point.
The full parameter-family derivatives are already contained in
\eqref{iv:k34:eq:matched-family-clutch}; the auxiliary disc and the fixed source parameter have the two displayed projections.

The based-page product carries the primitive incoming \(w\) circle
with its full affine phase and reversed direction. Choose the
compatible free-core point and the strictly minimal outer radius
in the matched-disc construction of \SeriesRef{the-full-graph-to-page-comparison-by-regular-bands}, and use their full inverse
images. On a regular band the product flow preserves that same
parametrized \(w\) circle. Inserting one full \(H\) circuit changes
the two source lifts; pairs change the integer height. The target
map \((w,q)\mapsto\Phi((w,h(q)+N\chi(q)),q)\), with its
product inverse, is conjugated by the complete based-page map.
Its reciprocal subtracts \(N\chi(q)\) at the same recovered \(q\).
Choose the even lift and its integer height in this product.
This gives \(D_P,D_W,D_c\) with the same incoming parametrized circle.
The raw even-node chart is used here; the different
\(H^{-1}\) normal representative is related only by its full deck.

For the target matched quotient disc \(P(z)\), write the target ball
as in the target construction:
\begin{equation}\label{iv:k34:eq:matched-disc-ball}
 (z,{\mathfrak n})\longmapsto
 \bigl(P(z),(1-{\mathfrak n})c_P(z)+{\mathfrak n}c_W(z),
                    (1-{\mathfrak n})f_P(z)+{\mathfrak n}r_W(z)\bigr),\quad 0\le{\mathfrak n}\le1.
\end{equation}
Apply \(\mathfrak B^{-1}\times\operatorname{id}_{D^2}\) to this
entire map to obtain the caller ball, and apply the forward
product for its inverse. Away from its centre the target inverse
reads \(q,w\), then the strictly increasing real radius; at the
centre it reads \({\mathfrak n}r_*\), which determines \({\mathfrak n}\). The node-disc
and real-radius tangent vectors are independent. The full inverse
product retains all derivatives of the source units and periods.
This proves an embedded ball, with the same collapsed
incoming boundary intervals and full product-collar rounding.

On the selected target collar take the continued branch of
\(\arg(q-\epsilon)\) and the fixed phase \(\alpha_0\) of
the regular-band graph in \SeriesRef{the-full-graph-to-page-comparison-by-regular-bands}.
The target graph-sheet heights are
\[
\begin{gathered}
\beta_j=((\arg(q-\epsilon)-\alpha_0)/(2\pi)+j)/m,\\
 \tau_{j,e}=(h_*-\beta_j)/2+e/2,\\
0\le j<m,\quad e\in\{0,1\}.
\end{gathered}
\]
Equality gives \(-(j-j')+m(e-e')=0\pmod{2m}\), hence the two
indices agree. Exactly one sheet has parameter angle zero at the
selected incoming circle; it is the matched page disc, at the
smaller radius. The outer trace has the unique corresponding
compression point at the larger radius. Off the collar the page
graph radius is zero; the ball interior is positive. At the core
its radius is below the strict minimum outer radius. The full
product and its inverse preserve these separation statements.
Thus the caller ball interior misses the entire caller trace.

The inward normal is the inverse differential of the target inward
normal. It is nonzero modulo the caller trace tangent bundle,
since the derivative and its inverse carry that bundle. On the
page it has positive real-radius component, on the compression
negative real-radius component, and at the centre the chosen
\(r_\phi=0\) retains this property. An inward push of the matched
sphere therefore bounds the inner ball in the complement.
The meridian class evaluates to zero on that pushed sphere.

\paragraph{The oriented normal section and relative cap coefficient.}
The product map fixes the positive imaginary auxiliary-parameter
vector. Project it to the normal two-plane modulo the inward
normal. On the page disc it is nonzero: on the nonzero collar the
ball displacement is purely in real radius, and elsewhere the
flat graph cutoff has zero differential. On the compression away
from the centre the quotient-node/regular-base projection has rank
three; removing the angular term leaves a nonzero pure-height
vector, which the ball's real-radius component cannot cancel.
The sole zero is the centre, as carried by the complete inverse.

In the target complex coordinate \(z\), put
\[
 N_1=(\sin\phi_*,0,-\cos\phi_*,0),\qquad
 N_2=(0,\sin\phi_*,0,\cos\phi_*).
\]
At the target centre, write the angular tangent as
\(X_\theta=K_c\partial_c+2\pi r_*\partial_{\Im z_0}\),
where \(K_c=dc(K_*)\ne0\), because \(c\) is the height coordinate along the free core orbit. Put
\(c_\phi=\partial_\phi(c\circ W)>0\), as fixed by the even-node
height comparison. The section's full first jet modulo the inward normal is
\[
 -\frac{K_c}{2\pi r_*c_\phi}(\operatorname{Re}(z)N_1+\operatorname{Im}(z)N_2).
\]
Its coordinate Jacobian is positive. The target ambient orientation
is the negative of \((x_R,x_I,y_R,y_I,c,\Re z_0,\Im z_0)\),
and its trace frame is
\((-\partial_{\Re z}W,\partial_{\Im z}W,\partial_\phi W,X_\theta)\).
Thus the normal-first frame
\[
 (-\partial_{\Re z_0},N_1,N_2,
       -\partial_{\Re z}W,\partial_{\Im z}W,\partial_\phi W,X_\theta)
\]
has determinant in that oriented ambient frame exactly
\[
 -2\pi r_*c_\phi(\cos^2\phi_*+\sin^2\phi_*)^2<0.
\]
Here the based even-node comparison gives \(c_\phi>0\).
All other height and radius derivatives cancel in this determinant;
\(r_\phi=0\) removes their first-order section contribution.
The unit functions have already been included in the
full inverse differential before taking this first jet.

The map \(z_F=\overline z,\phi_F=\pi/2-\phi\) preserves
compression orientation and reverses the complex disc orientation.
The ambient orbit map reverses orientation: its full complex source
map preserves orientation while its physical circle is reversed.
The auxiliary disc is fixed and the oriented trace is preserved.
Thus its normal three-plane map reverses orientation. After the
inward normal is fixed, the normal two-plane orientation reverses
as well. The disc-domain and normal-plane reversals cancel in the
zero index. For the class of the positive imaginary parameter vector
in the oriented normal two-plane quotient this gives
\begin{equation}\label{iv:k34:eq:matched-normal-section}
 \operatorname{ind}_{z=0}[\partial_{\Im z_0}]=-1.
\end{equation}
This computes the index through both oriented differential maps.

With the complex orientation on the caller \(D_W\), set
\(S=D_W-D_P\). Its image is the negative of the target complex
matched sphere. The inward push bounds as proved above, so
\(x(S_+)=0\); its vertical normal Euler evaluation is \(-1\).
The identity \(e_v=2x-\pi^*b\) then gives \(b(S)=1\).
This gives the matched-sphere evaluation in the displayed orientation.

The difference \(D_P-\Delta_{\rm even}\), with the same full
incoming annulus, lies in the source \(I_2\) neighbourhood. Its
second homology is generated integrally by the two components:
their two normal-disc bundles have Euler number \(-2\), and their
two plumbing overlaps are four-balls. The collar adds no generator.
Thus \(D_P-\Delta_{\rm even}\) is an integral combination of
those two component classes, with its full incoming annulus retained.
The compression disc and \(D_c\) lie in the same angle-zero
\(D^2_w\times S^1_H\) product, whose second homology is zero.
Its explicit product contraction and reciprocal collar map show
that \(D_W-D_c\) bounds there. All full source/line gauges and
character reductions are the identity orbit map on this protected
collar, with their coefficients on the line.
These are the integral geometric chain comparisons. The complete
meridian/cochain application derives the component pairings from
its global circle and vertical-Euler pullbacks, then evaluates these
same chains using the matched-sphere value proved above. Equation \eqref{iv:k34:eq:cap-graph-transport} gives the resulting raw relative cap coefficient.

\item\leavevmode\par\paragraph{The meridian and the receiving cochain.}\phantomsection
\label{iv:k34:part:meridian-cochain-application}
Continue with \(\nu=1\), \(m=3k\), \(k>0\), and the full
integral character \(d\). The based map \(\mathfrak B\) in
\eqref{iv:k34:eq:based-product-map} first changes the finite
data to \((-1,-d-4k)\), then uses the complete fixed-sign
character arrow to reach the supplying character-zero page.
Its ordinary, root, node, parameter and cap arrows, together
with their reciprocals, are the ones just displayed. In particular
the auxiliary disc coordinate is unchanged at the fixed
\(r_0\ne0\), including its zero-radius locus.

Use its extension over the matched caps from
\eqref{iv:k34:eq:matched-family-clutch}. It gives an oriented
base map \(\mathfrak B:\bar X\longrightarrow\bar X_F\).
On the page the source map is holomorphic with its full line
coefficient; on the compression the two real reversals
\(z_F=\overline z\) and \(\phi_F=\pi/2-\phi\) preserve its
orientation. The complete product-cap maps carry the attached
orientations as specified by the boundary dictionary. These
calculations fix the orientation of this closed base map.
Write \(S(\mathfrak B)\) for its displayed map of capped unit
normal sphere bundles. On a trace chart its map is the quotient
of the full derivative on the normal bundle; on each cap it is
the normal map of \eqref{iv:k34:eq:matched-family-clutch}.
The reciprocal derivative and the reciprocal cap composites
give its inverse on the same overlaps. The target metric is
transported by those complete inverse maps.

The boundary derivative and the cap arrow have the same full
coefficient. In the first source Cox chart \(q=Zc_0c_1\),
the full map to the second target chart is
\[
 (Z,c_0,c_1)\longmapsto
 \left(\frac{Z}{a_{\rm un}c_{\rm un}\mathfrak C},
 \frac{a_{\rm un}c_{\rm un}\mathfrak C}
      {\lambda b_{\rm un}d_0\mathfrak E}c_1,
 (\lambda b_{\rm un}d_0\mathfrak E)c_0\right).
\]
Its coordinate product remains \(q\), so its reciprocal evaluates
every unit at the same recovered base. At the zero normal section,
\(dq=0\). With the full nonzero products
\(\mathfrak a,\mathfrak f\) of
\eqref{iv:k34:eq:matched-ball-map}, its normal map and inverse are
\[
 (c_0,c_1)\longmapsto
 (c'_0,c'_1)=((\mathfrak a/\mathfrak f)c_1,\mathfrak f c_0),
 \qquad
 (c'_0,c'_1)\longmapsto
 (c'_1/\mathfrak f,(\mathfrak f/\mathfrak a)c'_0).
\]
The second source chart gives the reciprocal paired square,
with coefficients \(1/\mathfrak f,\mathfrak f/\mathfrak a\).
All source and parameter derivatives are those of the full
Cox maps before this restriction. The transported target norm is
\(|c'_1/\mathfrak f|^2+|(\mathfrak f/\mathfrak a)c'_0|^2\),
with the source metric factor at the recovered fixed-base point.
The exact quotient equations are
\[
 |c'_1/\mathfrak f|^2-|(\mathfrak f/\mathfrak a)c'_0|^2
       =-(|c_1|^2-|c_0|^2),\qquad
 2c'_0c'_1/\mathfrak a=2c_0c_1.
\]
Thus the transported quotient sends its real height to its
negative and preserves its complex product; this reflection
is its own inverse. On the tautological boundary these same
normal maps are
\((n_0,n_1)\mapsto(\mathfrak m n_1/\mathfrak f,
(\mathfrak f/\mathfrak a)\mathfrak m n_0)\).
Applying the complete spinor chart
\(\mathfrak z=\mathfrak q n_0+n_1\), with inverse
\(n_1=\mathfrak h\mathfrak z\),
\(n_0=-\mathfrak q(I-\mathfrak h)\mathfrak z\), gives exactly
\(\mathfrak c(\mathfrak h)\overline{\mathfrak z}\).
Its reciprocal recovers the Hermitian base first and then
\(\overline{\mathfrak c(\mathfrak h)^{-1}\mathfrak z'}\).
The full \(\mathfrak G_\vartheta^{-\nu}\mathcal C_\vartheta
(\mathfrak G_\vartheta^\nu)^{-1}\) cap composite and its reciprocal
therefore restrict to this derivative and quotient square.
Their whole-collar seam equation carries this same identification
through both cap overlaps and the positive parameter circle.
In the original quaternion cap charts its full expression is
\[
 \mathfrak o_\vartheta^{-\nu}\mathfrak T_{\rm in,-\nu}^{-1}
 \mathcal C_\vartheta\mathfrak T_{\rm in,\nu}
                  (\mathfrak o_\vartheta^\nu)^{-1},
\]
with reciprocal
\[
 \mathfrak o_\vartheta^\nu\mathfrak T_{\rm in,\nu}^{-1}
 \mathcal C_\vartheta^{-1}\mathfrak T_{\rm in,-\nu}
                  (\mathfrak o_\vartheta^{-\nu})^{-1}.
\]
Here the full source and moved-base target frame dictionaries
satisfy \(\mathfrak G_\vartheta^\nu\mathfrak T_{\rm in}
=\mathfrak T_{\rm out,\nu,\vartheta}\mathfrak o_\vartheta^\nu\)
on the entire attaching boundary. The complete relative coordinate
maps and their reciprocals in the matched-cap proof transport the
same normal and physical-line clutch into these original cap charts.

The physical-circle lift is anti-equivariant on all these charts.
On the ordinary source this is the full reciprocal Cartier
coefficient, on the finite root it includes \(\sigma^{-4k}\),
and on the spinor cap it is the complete anti-linear matrix
\(\mathfrak c(\mathfrak h)\), conjugated by the two complete
cap charts. The
fixed-sign character comparison is circle-equivariant, so it
preserves this anti-equivariance of the composite. The whole
overlap and parameter-closing equations in
\eqref{iv:k34:eq:matched-family-clutch} retain every scalar
coefficient, including the continued phase and positive modulus.

Here is the resulting global line map, including its inverse.
Choose a unit physical frame \(s_\alpha\) and its image frame
\(s_{\alpha,F}\) under that complete lifted map. On an overlap
\(s_\beta=s_\alpha g_{\alpha\beta}\), its actual image is
\(s_{\beta,F}=s_{\alpha,F}g_{\alpha\beta}^{-1}\).
Consequently the pairing
\[
 (z s_\alpha)\otimes(w s_{\alpha,F})\longmapsto zw
\]
is independent of frame. Its tensor inverse sends \(1\) to
\(s_\alpha\otimes s_{\alpha,F}\). It identifies the pullback
of the target physical line with the dual of the source physical
line. Dualizing gives, for the meridian-one lines \(U=M^{-1}\),
\[
 S(\mathfrak B)^*U_F\longrightarrow U^{-1},\qquad
 w s_{\alpha,F}^{*}\longmapsto w s_\alpha,
\]
with inverse \(w s_\alpha\mapsto w s_{\alpha,F}^{*}\).
These complex-linear maps include zero vectors. Their image frames
retain the full Cartier, root, character and cap coefficients.
The printed global pairing determines the line isomorphism on
the whole capped sphere bundle.

The normal three-plane map reverses orientation: its ambient
orbit map reverses orientation while its closed four-dimensional
trace map preserves it. With the transported metric it is an
isometry of the normal fibres. For a unit normal \(n\) and a
vertical tangent \(v\perp n\), its full normal map therefore
carries \(n\times v\) to the negative of the target cross product
of the two images. It is an anti-linear isomorphism of the oriented
vertical tangent complex lines. The same identity holds through
the actual cap clutches by their full matrix square. Hence
\begin{equation}\label{iv:k34:eq:cap-graph-transport}
 \begin{gathered}
 S(\mathfrak B)^*x_F=-x,\qquad
 S(\mathfrak B)^*e_{v,F}=-e_v,\qquad
 \mathfrak B^*b_F=-b,\\
 \mathfrak B_*\Delta_i=-\Delta_{i,F},\qquad
 \mathfrak B_*F_{\rm fib}=F_{{\rm fib},F},\qquad
 \mathfrak B_*[T^2_{HK}]=[T^2_{H_FK_F}].
 \end{gathered}
\end{equation}
For the third identity pull back
\(e_{v,F}=2x_F-\pi_F^*b_F\) and compare with
\(e_v=2x-\pi^*b\). The pullback \(\pi^*\) is injective
integrally: \(\pi_*(x\smile\pi^*a)=a\), since \(\pi_*x=1\).
This proves the stated base-class identity in both directions.
The handle and fibre identities are the complete ordered maps of
\eqref{iv:k34:eq:based-ordered-chains}; the cap disc has the same
minus sign by \eqref{iv:k34:eq:matched-normal-section}.
On the boundary the full affine map reverses both \(H\) and
\(K\); its translations are retained in the point map. Its
two-dimensional torus degree is therefore \(+1\), which gives
the final identity in the displayed dictionary.

The actual relative cochain uses the full inverse image of the
supplying reference-fibre sweep, including its line frames and
basepoint paths, as in \eqref{iv:k34:eq:based-thimble-transport}.
The frame pairing above specifies the relative line comparison
on that sweep and on every attaching collar. These cellular
coordinates retain its full affine word and line multiplier.
For each old handle the two signs in
\(b=-\mathfrak B^*b_F\) and
\(\mathfrak B_*\Delta_i=-\Delta_{i,F}\) cancel. Thus its
ordered coefficients are the literal \(2a_i\) of the supplying
positive-normal sweep, repeated in each twelve-handle block.
The fibre coefficient is zero. Both source \(I_2\) components
also have zero \(b\) value: the source map carries them to the
two supplying components, each of whose value is zero in the
complete sweep calculation of
\SeriesRef{the-full-graph-to-page-comparison-by-regular-bands}.

Now use the particular matched discs from
\eqref{iv:k34:eq:matched-disc-ball}. The difference between
\(D_P\) and the ordinary even thimble, with their common
parametrized incoming annulus, is a closed chain in the source
\(I_2\) neighbourhood. Its integral second homology is generated
by the two components: their two disc bundles have Euler number
\(-2\), the plumbing overlaps are four-balls, and the attached
collar retracts to its inner end. Its \(b\) pairing is therefore
zero by the just-proved component values. The difference
\(D_W-D_c\) bounds in the same angle-zero
\(D^2_w\times S^1_H\) product, whose disc contraction gives
zero second homology. The matched sphere \(S=D_W-D_P\)
has \(x(S_+)=0\) and vertical Euler evaluation \(-1\), by
the full inward-normal and section calculation in
\eqref{iv:k34:eq:matched-normal-section}. Hence \(b(S)=1\),
so \(b(D_c-\Delta_{\rm even})=1\) in the geometric disc
orientations. The raw basis \(e_1=-w\) reverses both discs;
the last even coefficient is zero. The raw cap coefficient is
therefore \(-1\).

This establishes the receiving ordered vector
\(b_{\rm thimble}=2a\), \(b_{\rm cap}=-1\) from the actual
map and matched sphere. We specify its integral presentation.
Use the raw period basis \((e_1,e_2)=(-w,-u)\).
The homomorphism
\(\partial:\mathbb Z^{12k+1}\longrightarrow\mathbb Z^2\)
has the following columns in each twelve-handle block:
\[
 (e_2,e_1,e_2,e_2,-e_1-e_2,e_2,-e_1-e_2,-e_1-e_2,
                 e_1,-e_1-e_2,e_1,e_1),
\]
and its last column is \(e_1\). Denote these columns by
\(v_i\), \(0\le i\le12k\), and write \(\mathbf e_i\) for the standard
column basis. The ordered pairing is the integral matrix
\[
 \Theta_{ii}=-1\ (i<12k),\qquad\Theta_{12k,12k}=0,\qquad
 \Theta_{ij}=\det(v_i,v_j)\ (i<j),\qquad
 \Theta_{ij}=0\ (i>j).
\]
The identity column and period-basis maps identify these arrays
with \(V\) and \(U\) in the preceding based calculation.
The first two columns give the right inverse
\((s,t)^t\mapsto(t,s,0,\ldots,0)^t\) to \(\partial\).
In particular the integral kernel basis and its coefficient
inverse are
\[
 \mathbf e_i-v_{i,2}\mathbf e_0-v_{i,1}\mathbf e_1
       \quad(2\le i\le12k),\qquad
 c\longmapsto(c_2,\ldots,c_{12k}).
\]
The equations \(\partial c=0\) recover the first two entries.
Also
\(\Theta-\Theta^t=\partial^t
 \left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)
 \partial\), so the pairing is symmetric on this kernel.

Define the two closed rim columns by their four-entry blocks,
each repeated \(3k\) times, and final entry zero:
\[
 R=(-1,1,0,0;\ldots;-1,1,0,0;0),\qquad
 R_u=(0,-1,-1,-1;\ldots;0,-1,-1,-1;0).
\]
They use the full inverse images of the supplying strips and
thimbles, with the raw column orientations fixed above. Under
\(\mathfrak B\) they map to \(-R_F\) and \(-R_{u,F}\).
The recurrence \(y_{i+1}=y_i-\det(v_i,y_i)v_i\), with
initial columns \(-e_1\) and \(e_2\), respectively, gives
these coefficients; one twelve-handle block returns its initial
column. The same marked strip maps identify the pre-three-handle
group with \(\mathbb ZF_{\rm fib}\oplus\ker\partial\).
The two product attaching tori span
\(\mathbb ZF_{\rm fib}+\mathbb ZR\): in the supplying
ordered basis \((R_F,F_{{\rm fib},F})\) their columns are
\((-1,0)^t,(2,1)^t\), whose determinant is \(-1\), and
their full inverse images have the same integral span.
Thus the closed presentation is \(\ker\partial/\mathbb ZR\).
The entry \(R_4=-1\) makes its section explicit: the class
of a closed column \(c\) has unique representative
\(c+c_4R\) with entry numbered \(4\) zero. Replacing
\(c\) by \(c+nR\) gives the same representative.
The cochain has zero fibre value and \(b(R)=2k(-1+1)=0\).
For the rim recurrence starting at \(y_0=-e_1\), its accumulated
boundary before entry \(i\) is \(y_i-y_0\). Hence
\[
 (\Theta^tR)_i=-R_i-\det(v_i,y_i-y_0)
             =\det(v_i,-e_1)=v_{i,2}\quad(i<12k).
\]
Both sides of the cap equation are zero. This proves
\(\Theta^tR=\partial^t(0,1)^t\), so both the cochain
and the pairing pass to the displayed integral quotient.

Its integral chain comparison is
\[
 (n,c)\longmapsto(n,-c)
 \quad\hbox{on }\mathbb ZF_{\rm fib}\oplus\ker\partial,
 \qquad (n,c_F)\longmapsto(n,-c_F).
\]
The boundary periods change by \(-I_2\), so
\((-I_2)\partial=\partial(-I_{12k+1})\).
The ordered pairing is preserved by the matrix identity
\((-I_{12k+1})^t\Theta(-I_{12k+1})=\Theta\).
The map carries the killed fibre to the killed fibre and the
primitive rim \(R\) to \(-R_F\). It therefore induces the
full integral arrow on \(\ker\partial/\mathbb ZR\), with
inverse the same signed map. For the explicit representatives
\(c+c_4R\) having entry numbered \(4\) zero, its image is
\(-c-c_4R_F\), exactly the representative selected from
\(-c\). Thus the quotient inverse retains the complete
integral lattice, including the fibre and rim relations.

The boundary strips are the same inverse images of the supplying
strips and their reference section. Their full parametrizations
fix the added fibre coefficient in this marked comparison.
In the supplier, \([T^2_{H_FK_F}]=-R_{u,F}\); the signed
chain map sends \(R_u\) to \(-R_{u,F}\). The displayed torus
map therefore gives \([T^2_{HK}]=R_u\) in the receiving
marked quotient. Its cochain value is
\[
 b([T^2_{HK}])=b(R_u)=-6k=-2m.
\]
The sign belongs to this receiving dictionary. The positive
\(2m\) value in the supplying based model is retained there.
The integral calculation in
\SeriesRef{characteristic-calculation-and-the-scope-of-the-result}
applies through these oriented source and chain maps. Its integral
dual column is carried to the negative supplying dual column,
as follows from the signed chain map and
\(\mathfrak B^*b_F=-b\). In particular
\[
 \mathfrak B^*(b_F^2)=(-b)^2=b^2,\qquad
 \langle b^2,[\bar X]\rangle
 =\langle b_F^2,[\bar X_F]\rangle=-8k,
\]
because the displayed closed-base map has oriented degree one.

\item\label{iv:k34:part:cap-character}
Fix \(\nu\in\{1,-1\}\) and \(d\in\mathbb Z\).
The character comparison keeps the rooted source and the parameter fixed.
On the page of \cref{iv:k34:eq:page-cover}, use the root map
\[
 \zeta=c\eta,\quad c^m=-(\tau-1),\qquad
 \sigma=u(\zeta)\zeta,\quad
 u(\zeta)^m=\frac{t_b}{\zeta^m-1},\quad
 t_b=\frac{\tau}{\tau-1}.
\]
The inverse source arrows are \(\eta=\zeta/c\) and
\(\zeta=\sigma j(\sigma)\), with the chosen nonzero branch
\(j(\sigma)^m=(\sigma^m-t_b)^{-1}\) and
\(j(u(\zeta)\zeta)=u(\zeta)^{-1}\).
These are the same branches and full root units as in
\cref{iv:k34:eq:page-cover}; changing the chosen constant root uses
its complete source and line deck arrow there.

The relative Hom line from character zero to character \(d\) has
outside-to-inside coordinate rule
\(V_{d,\rm out}=\sigma^{-d}V_{d,\rm in}\).
The underlying \(\mathcal O(G-O)\) transition is common to both
characters. In any common Cartier frame, the line comparison and inverse are
\begin{equation}\label{iv:k34:eq:character-line}
 \begin{aligned}
 V_{0,\rm out}&=\zeta^dV_{d,\rm out},&
 V_{d,\rm out}&=\zeta^{-d}V_{0,\rm out},\\
 V_{0,\rm in}&=u(\zeta)^{-d}V_{d,\rm in},&
 V_{d,\rm in}&=u(\zeta)^dV_{0,\rm in}.
 \end{aligned}
\end{equation}
The outside chart excludes \(\zeta=0\); the inside chart is the
finite root disc, on which \(u\ne0\). Thus both maps are full line
isomorphisms on their stated domains, including the zero vectors.
The equality \(\zeta^d\sigma^{-d}=u^{-d}\) is their overlap square.
A change of common Cartier frame multiplies both the source and target
coordinates by the same full frame coefficient, so this square also
holds in the original physical line. Equivalently, use the evaluation
\(\mathcal O(G-O)\otimes\operatorname{Hom}(\mathcal O(G-O),L_d)
\to L_d\); its local inverse is \(v\mapsto s\otimes(v/s)\),
and replacing \(s\) by a nonzero multiple cancels the two factors.

The angular coefficient is determined by the marked basis.
Writing the source angles as \((x,y_B)\) along
\((u_*,\gamma_B)=(2H_*+K_*,-3H_*-K_*)\) gives
\[
 h_*=2x-3y_B,\qquad \kappa_*=x-y_B,\qquad
 h_*-2\kappa_*=-y_B.
\]
The physical weighted page angle is \(\beta=-\nu y_B\).
Consequently, on the product boundary,
\begin{equation}\label{iv:k34:eq:character-boundary}
 \begin{aligned}
 \zeta^d&=c^d|\eta|^d
       e^{2\pi i d\nu(h_*-2\kappa_*)},\\
 \zeta^{-d}&=c^{-d}|\eta|^{-d}
       e^{-2\pi i d\nu(h_*-2\kappa_*)}.
 \end{aligned}
\end{equation}
Here \(\eta/|\eta|=e^{2\pi i\beta}\), by the positive weighted
radial map. These formulas include the constant \(c^d\), its reciprocal, and
the positive modulus. On \(C_w=D_w^2\times T^2_{H_*K_*}\)
the displayed integral character is independent of \(z_w\).
Extend the real function \(\log|\eta|\) from the product boundary
through its product collar, with a cutoff equal to one on a full
boundary collar and zero near the disc centre. Multiplication by
\[
 c^d\exp(d\log|\eta|)
      e^{2\pi i d\nu(h_*-2\kappa_*)}
\]
is then a nonzero extension of the full boundary coefficient;
replace every exponent by its negative and \(c^d\) by \(c^{-d}\)
for its reciprocal. Smoothness at the disc centre follows because
only the torus character and the constant remain there.
Thus the boundary character is the restriction of this full cap map.
Its Mayer--Vietoris connecting class is zero.

Choose a smooth source-base cutoff \(\digamma\), equal to one on
the complete finite attaching annulus and to zero near the cusp,
binding, compression, and fixed sphere. This is the cutoff denoted
\(\chi\) in \SeriesRef{night:P3F.32}; its clockwise character is
\(-d\). On its support the real logarithm
\(\log|\sigma|=\log|t|/m\) is single-valued. Quotienting the
finite-root action by the physical circle removes its relative
\(d\delta/m\) displacement, so the cap orbit chart is the same
for \(d\) and zero. The exterior and cap orbit arrows are
\begin{equation}\label{iv:k34:eq:character-orbit}
 \begin{aligned}
 (p,\log|V_{d,\rm out}|)&\longmapsto
  (p,\log|V_{d,\rm out}|+d\digamma(p)\log|\sigma(p)|),\\
 (p,\log|V_{d,\rm in}|)&\longmapsto(p,\log|V_{d,\rm in}|).
 \end{aligned}
\end{equation}
Their inverses subtract the same exterior function and are the
identity in the cap chart. Indeed
\(\log|V_{d,\rm out}|=\log|V_{d,\rm in}|-d\log|\sigma|\),
so these arrows agree on the entire overlap, with all derivatives.
Their complete derivative and inverse derivative are
\begin{equation}\label{iv:k34:eq:character-derivative}
 \begin{pmatrix}I&0\\
 d\,d_p(\digamma\log|\sigma|)&1\end{pmatrix},\qquad
 \begin{pmatrix}I&0\\
 -d\,d_p(\digamma\log|\sigma|)&1\end{pmatrix}.
\end{equation}
Both determinants are one, and both maps send the radial vector
\(-\partial_{\log|V|}\) to itself. They are the identity on the
protected collars and fix the parameter coordinate. The complete
source translations and the endpoint line multiplication commute
with them: the added real function is pulled back from the source
base, which those arrows fix. This proves their full closing square,
including its inverse and its collar derivatives.

Here is the full radial comparison with \eqref{iv:k34:eq:character-line}.
After that line map, multiply by
\[
 \exp\!\bigl(d(\digamma\log|\sigma|-\log|\zeta|)\bigr)
 \quad\text{outside},\qquad |u(\zeta)|^d\quad\text{inside}.
\]
On the overlap these factors agree, since \(\digamma=1\) and
\(\sigma=u\zeta\). Their reciprocals are the inverse positive
factors. The resulting full complex line coefficients are
\[
 \zeta^d\exp\!\bigl(d(\digamma\log|\sigma|-\log|\zeta|)\bigr),
 \qquad u^{-d}|u|^d.
\]
Their absolute values give exactly \eqref{iv:k34:eq:character-orbit},
and their phases give the physical-circle map. This describes the
positive factors on the full line before taking its orbit.

Transport the page norm by \eqref{iv:k34:eq:character-orbit}.
The graph trace is transported by that map times the identity of the
parameter disc. Its derivative acts on the normal quotient by the
full block \eqref{iv:k34:eq:character-derivative} and the identity of
the disc plane; the displayed reciprocal derivative induces the
inverse normal arrow. The complete cap arrow is the identity and
these normal arrows agree on a full cap collar. Choose the target
normal metric by transport. Normal unit spheres are then carried by
the displayed derivative, and the inverse derivative is their inverse.
The radial section is preserved, so the vertical tangent Euler class
is pulled back without a change of orientation. The lifted physical
circle maps above preserve positive meridians; their full line and
cap restrictions therefore give the pullback of the meridian line.
For the graph construction with any other admissible norm, raise
its full positive ratio to the transported norm to the real power
\(s\), \(0\le s\le1\). The reciprocal ratio to the same power
is the inverse radial map. On the compact trace a common sufficiently
small parameter radius preserves all strict collar and shell
inequalities used in \SeriesRef{night:P3F.32}.

These maps prove character independence at each fixed \(\nu\).
More explicitly, on the identified normal sphere bundle the
meridian class \(c_1(U)\) and the vertical Euler class both pull back.
In the relation \(e(T_{\rm vert})=2c_1(U)-\pi^*b\), this identifies
\(\pi^*b\) in both directions. The pullback \(\pi^*\) is
injective here: the oriented sphere fibre has \(\pi_*c_1(U)=1\), so
\(\pi_*(c_1(U)\smile\pi^*a)=a\) for every integral base class \(a\).
It follows that the graph class \(b\), its square, and the normal
Pontryagin pairing are carried by these explicit maps. Every evaluation on a cycle carried by the cap map is therefore
preserved, including the carried \(H_*K_*\) torus.

\paragraph{The norm involution and its image normal problem.}
\label{iv:k34:part:cap-norm-image}
Use the complete semiabelian inversion of
\SeriesRef{night:P3F.32}, with the following source and line dictionary.
In the Weierstrass coordinates of the present source put
\(f_{\rm inv}=x-t^2\). Substitution gives \(y^2=t^4\) at
\(x=t^2\), so its zeros are \(G,-G\), and its pole at \(O\)
has order two. These sections are smooth on the type-II fibre,
and the function does not vanish identically on that fibre.
Thus
\(\operatorname{div}(f_{\rm inv})=G+(-G)-2O\), including that fibre.
In rational section frames of \(\mathcal O(G-O)\), the full pairing
and reciprocal arrow are
\begin{equation}\label{iv:k34:eq:cap-inversion-line}
 s_D(p)\otimes s_D(-p)\longmapsto f_{\rm inv}(p),\qquad
 a s_D(p)\longmapsto (a f_{\rm inv}(p))^{-1}s_D(-p).
\end{equation}
This arrow is defined on the nonzero line. In local Cartier frames
\(s_D/f_\alpha\) at \(p\) and \(s_D/f_\beta\) at \(-p\),
its coordinate formula is
\[
 a\longmapsto
 \frac{f_\alpha(p)f_\beta(-p)}{a f_{\rm inv}(p)}.
\]
The numerator divided by \(f_{\rm inv}\) is a nonzero holomorphic
unit by the displayed divisor equation. Its inverse is the same
formula at \(-p\), since \(f_{\rm inv}(-p)=f_{\rm inv}(p)\).
These are the full Cartier maps through \(G,-G,O\). The chosen
zero-section rigidification is the one used for the exterior origin
in \SeriesRef{night:P3F.32}.

Write that origin as \((f_1(q),f_2(q))\), with
\(f_i=q^{v_i}u_i(q)\), where \(v_i\) are integral and
\(u_i\) are nonzero. On its group torus the arrow and inverse are
\begin{equation}\label{iv:k34:eq:cap-inversion-torus}
 J_f(q,Z,V)=\left(q,\frac{f_1(q)^2}{Z},
                         \frac{f_2(q)^2}{V}\right),\qquad J_f^2=1.
\end{equation}
It has height-one lattice arrow
\((i,j,1)\mapsto(2v_1-i,2v_2-j,1)\).
For each target monomial character with integral exponents
\((a,b,c)\), its complete pullback is
\[
 q^c Z^aV^b\longmapsto
 u_1^{2a}u_2^{2b}q^{c+2av_1+2bv_2}Z^{-a}V^{-b}.
\]
The target cone is the image of the source cone under the displayed
integral involution, so this exponent map takes its dual cone to
the source dual cone. The unit is nonzero on the whole base disc.
Applying the same character formula a second time cancels its unit
and recovers all three exponents; this is the inverse on each chart. This gives the full map on
all cone divisors, nodes and triple points; the torus formulas
make every overlap square agree. In particular, for the full
source and line multiplier \((a_1(q),a_2(q))\),
\[
 J_f(a_1Z,a_2V)=
 \left(a_1^{-1}\frac{f_1^2}{Z},
       a_2^{-1}\frac{f_2^2}{V}\right).
\]
All coefficients, including the parameter multiplier, remain in
this identity and in its inverse.

In the finite affine origin, use the positive-root arrow
from \cref{iv:k34:eq:finite-generator}, whose linear part is
\(\Upsilon_\sigma\) and whose displacement is
\(\Pi_{\zeta_m\sigma}\ell/m\), with
\(\ell=\nu\ell_0+d\delta\). The map \(-I\), with the same root
coordinate, satisfies the full square
\[
 -\bigl(\Upsilon_\sigma\aleph+
             \Pi_{\zeta_m\sigma}\ell/m\bigr)
 =\Upsilon_\sigma(-\aleph)+
             \Pi_{\zeta_m\sigma}(-\ell)/m.
\]
Its inverse square is obtained by applying the same \(-I\).
The logarithmic attachment adds
\(\log\sigma\,\Pi_\sigma\ell/(2\pi i)\); applying \(-I\)
changes it to the attachment for \(-\ell\), with inverse given
by subtraction of that entire vector. The preceding Cartier maps
are its original-line realization. Thus the same squares hold for every power and root cut, with
the displayed source periods and physical-line factors.
Together with
\(J_f(t^\nu V)=t^{-\nu}J_f(V)\), these formulas give the family
arrow \((m,\nu,d)\to(m,-\nu,-d)\) over the identical positive
parameter loop. The inverse uses the same formulas.

Its normal comparison is on the image trace.
Apply the full map to the trace, its attaching arrows and its
capped compression. For each attaching arrow the image arrow is
its conjugate by \(J_f\), and the inverse is the conjugate of
its complete inverse. In the based source/line charts the
multipliers in these conjugates are exactly the reciprocal
multipliers in \eqref{iv:k34:eq:cap-inversion-torus}; in the
Cartier charts they are \eqref{iv:k34:eq:cap-inversion-line}.
These conjugate attaching maps define the image cap and its
transported collar.

On the smooth six-dimensional family fibre the map is holomorphic
and orientation preserving. It reverses the physical circle:
\(J_f(e^{2\pi i\alpha}V)=e^{-2\pi i\alpha}J_f(V)\).
Consequently the orbit map reverses orientation under the convention
\(\Omega_X=d\delta\wedge\Omega_Y\), while it fixes both real
coordinates of the parameter disc. Orient the image trace by the
trace map. The induced rank-three normal map therefore reverses
normal orientation. Use the transported normal metric; the normal
sphere map is its full derivative on the normal quotient, and its
inverse is the quotient of \(dJ_f^{-1}=dJ_f\) at the recovered
point. At a fixed circle stratum use the full image quotient chart:
if \(\pi\) is the source Hopf quotient chart, the target chart is
\(\pi\circ J_f^{-1}\) on its image neighbourhood. Its square
with \(J_f\) is \(\pi\circ J_f^{-1}\circ J_f=\pi\); the
reverse square uses \(J_f^{-1}\). Circle reversal leaves these
quotient functions invariant. These full transported charts define
the smooth orbit map, and its derivative induces the normal arrow
just described.

The physical-circle reversal gives the full duality of meridian
lines. In unit frames \(s\) and its image frame, define the pairing
\((a s)\otimes(b J_f(s))\mapsto ab\). Replacing \(s\) by
\(e^{2\pi i\alpha}s\) changes the image frame by
\(e^{-2\pi i\alpha}\), so the pairing is independent of frame.
It is nondegenerate, and evaluation in either frame is its inverse
identification with the dual line. Thus on the image normal sphere
bundle the meridian first Chern class pulls back to \(-c_1(U)\).
The vertical Euler class pulls back to its negative as well,
because the normal-sphere map reverses its fibre orientation.
In \(e_v=2c_1(U)-\pi^*b\), injectivity of \(\pi^*\), proved
above, then gives pullback of the image \(b\) as \(-b\).
The image sphere-bundle fundamental class also reverses: its
four-dimensional base orientation is transported and its sphere
orientation reverses. Pontryagin classes are pulled back by the
full derivative. Hence both the characteristic integrand
\[
 4c_1(U)^3-p_1(TS(\bar\nu))c_1(U)
\]
and the oriented sphere-bundle fundamental class change sign.
Their integer pairing is preserved. The endpoint maps are
conjugate by the full orientation-preserving six-dimensional map,
with the same direction of the parameter loop.
\item\leavevmode\par \paragraph{Sphere-bundle pushforward and physical duality.}
\phantomsection\label{iv:k34:part:physical-pair}
Keep \(m=3k\), \(k>0\), and the common small parameter disc
of the preceding constructions. First take \(\nu=1\), \(d=0\).
On the oriented normal sphere bundle
\(\pi:B_\nu\to\bar X\), write \(x=c_1(U)\) for the
\hyperref[iv:k68:part:hermitian-dual]{meridian-one line class},
with \(e_v=2x-\pi^*b\) and \(\pi_*x=1\).

Choose a metric connection on \(\bar\nu\). At a unit normal
\(n\), let \(h_n\) be its horizontal lift and identify the
vertical tangent with \(n^\perp\) by differentiating
\(z\mapsto(n+z)/\|n+z\|\) at zero. Write \(v_{\rm vert}\)
for the vertical component of \(v\) in this identification.
The stable tangent arrow and its inverse are
\begin{equation}\label{iv:k34:eq:physical-stable-tangent}
\begin{aligned}
 TB_\nu\oplus\mathbb R&\longrightarrow
                  \pi^*(T\bar X\oplus\bar\nu),&
 (v,t)&\longmapsto(d\pi(v),v_{\rm vert}+tn),\\
 (a,w)&\longmapsto
 \bigl(h_n(a)+w-\langle w,n\rangle n,\langle w,n\rangle\bigr).
\end{aligned}
\end{equation}
The perpendicular vector in the last line is interpreted as the
vertical tangent just defined. Its sum with the radial component
recovers \(w\), and horizontal projection recovers \(a\).
The restriction \((z,t)\mapsto z+tn\) identifies
\(T_{\rm vert}\oplus\mathbb R\) with \(\pi^*\bar\nu\);
its inverse is \(w\mapsto(w-\langle w,n\rangle n,
\langle w,n\rangle)\). Thus \(e_v^2=\pi^*p_1(\bar\nu)\),
and expansion gives
\[
 4x^2-4x\pi^*b+\pi^*b^2=\pi^*p_1(\bar\nu).
\]
The projection formula and \(\pi_*1=0\) first give
\(4(\pi_*x^2-b)=0\) in integral \(H^2(\bar X)\).
The integral presentation in
\cref{iv:k34:part:meridian-cochain-application} is
\(H_2(\bar X;\mathbb Z)=\ker\partial/\mathbb ZR\).
Its displayed kernel basis and the section
\([c]\mapsto c+c_4R\), with \(R_4=-1\), identify this
quotient with the free subgroup of closed columns whose entry
indexed by \(4\) is zero. Integral Poincar\'e duality is the
isomorphism \(a\mapsto a\cap[\bar X]\) from \(H^2(\bar X;\mathbb Z)\)
to this group. Multiplication by four is therefore injective,
and \(\pi_*x^2=b\).
Multiplying the displayed quadratic relation by \(x\) and
integrating gives \(4\pi_*x^3-3b^2=p_1(\bar\nu)\).
Consequently
\[
 \pi_*x^2=b,\qquad
 \pi_*x^3=\frac{p_1(\bar\nu)+3b^2}{4},\qquad
 p_1(TB_\nu)=\pi^*(p_1(T\bar X)+p_1(\bar\nu)).
\]
The middle quotient denotes the integral class \(\pi_*x^3\)
just computed; its uniqueness follows also from
\(H^4(\bar X;\mathbb Z)\simeq H_0(\bar X;\mathbb Z)\).
The last equality follows from
\eqref{iv:k34:eq:physical-stable-tangent}.

The normal transgression \eqref{iv:k34:eq:normal-zero},
the signed graph calculation in
\cref{iv:k34:part:meridian-cochain-application}, and the
two-cap comparison in \cref{iv:k34:part:cap-comparison} give,
respectively,
\[
 \langle p_1(\bar\nu),[\bar X]\rangle=0,\qquad
 \langle b^2,[\bar X]\rangle=-8k,\qquad
 \langle p_1(T\bar X),[\bar X]\rangle=-24k.
\]
In the last comparison each cap has zero signature, and
\eqref{iv:k34:eq:OC.21} supplies the compact-page value.
Hence the two integral pairings are
\[
 k_U=\langle x^3,[B_\nu]\rangle
       =\frac{0+3(-8k)}4=-6k,\qquad
 \ell_U=\langle p_1(TB_\nu)x,[B_\nu]\rangle=-24k+0=-24k.
\]
For each fixed \(\nu\), the full character maps in
\cref{iv:k34:part:cap-character} carry the line, normal and
tangent classes and their oriented cycles for every \(d\in\mathbb Z\).
The norm-image maps in \cref{iv:k34:part:cap-norm-image} pull
back the image meridian class to \(-x\) and carry the sphere-bundle
fundamental class with sign \(-1\). Their full derivative pulls
back the tangent Pontryagin class. Thus each of \(x^3\) and
\(p_1(TB_\nu)x\) and the fundamental class changes sign;
both integer pairings are preserved. Together these maps give
the displayed pair for both \(\nu=1,-1\) and every integer \(d\).

The full \hyperref[iv:k68:eq:dual-line]{Hermitian dual map}
uses a Hermitian form linear in its second argument:
\[
 D_M:M^\times\longrightarrow U^\times,\qquad
 D_M(v)=\frac{\langle v,-\rangle}{\langle v,v\rangle},
 \qquad
 D_M^{-1}=\frac{(\,\cdot\,)^{\sharp}}{\|\,\cdot\,\|^2}.
\]
Here the last expression sends a nonzero covector to its metric
Riesz vector divided by its squared norm. The Riesz vector of
\(D_M(v)\) is \(v/\|v\|^2\), and the squared norm of
\(D_M(v)\) is \(\|v\|^{-2}\), proving this inverse.
In a line frame \(e\) and its dual frame \(e^*\), these arrows
are \(ze\mapsto z^{-1}e^*\) and
\(\zeta e^*\mapsto\zeta^{-1}e\) for nonzero coefficients.
Both arrows fix the base point and invert the complete scalar
transition and each circle gauge, including their full unit factors.
The \hyperref[iv:k68:part:spinor-map]{spinor comparison} is
\[
 Q(a,b)=(\bar b,-\bar a),\qquad
 Q^{-1}(a,b)=(-\bar b,\bar a).
\]
It commutes with the full \(SU(2)\) cap transition,
interchanges the scalar circle with its inverse, and extends over
the spinor disc by the same real-linear formula. The associated
line identification and its reciprocal are the determinant-pairing
arrows of that comparison. The physical transfer, both cap products
and the inverse closing are carried by
\cref{iv:k68:eq:PL.2,iv:k68:eq:PL.3}, including the inverse dual
angular clutch \(+12\). On the same oriented six-dimensional
base the physical Chern class is \(-x\), so both odd pairings reverse.
Thus
\begin{equation}
 (k_M,\ell_M)=(6k,24k)=(2m,8m),\qquad
 A_M=(4k_M-\ell_M)/24=0.
 \label{iv:k34:eq:OC.22}
\end{equation}
The native-product dictionary and its inverse are
\[
 (\mu,\rho)\longmapsto(k_M,\ell_M)=(\mu+\rho,4\mu),
 \qquad (k_M,\ell_M)\longmapsto
       (\ell_M/4,k_M-\ell_M/4).
\]
These are inverse homomorphisms between \(\mathbb Z^2\) and
\(\mathbb Z\times4\mathbb Z\). Composition with
\eqref{iv:k30:eq:native-coordinates} gives the identity conversion
\((\mu,\rho)=(m_{\rm rel},n_{\rm rel})\), with inverse
\((m_{\rm rel},n_{\rm rel})=(\mu,\rho)\).
For the third coordinate, the maps
\(L(y,q)=(y,\zeta(y)q)\) and \(R(y,q)=(y,q\zeta(y))\)
in \eqref{iv:k23:eq:K23.5} extend over \(D^3\times D^4\);
their inverses multiply by \(\zeta(y)^{-1}\) on the same sides.
Their sphere-gluing classes are zero. The oriented plumbing
\eqref{iv:k23:eq:K23.11} and the physical cap transfer
\eqref{iv:k68:eq:PL.3} give the central generator
\(\mathcal C\) sphere class \(+1\). Thus sphere gluing sends
\(L^\mu R^\rho\mathcal C^s\) to \(s\in\mathbb Z/28\),
and the computed physical class gives \(s=A_M=0\) in that group.
The full native tuple is therefore
\((\mu,\rho,s)=(6k,0,0)\).

\Needspace{6\baselineskip}
\item\leavevmode\par \paragraph{The one-third endpoint and its source line.}
\phantomsection\label{iv:k34:part:shorter-endpoint}
Keep \(m=3k\), \(k>0\), \(\nu\in\{1,-1\}\),
the positive-root character \(d\in\mathbb Z\), and the
same strict-contraction range. Write \(o\) for the
rational lift of translation by \(+G\) in
\hyperref[iv:k65:part:shorter-endpoint]{the shorter-endpoint construction}.
In a rational Cartier frame its complete arrow is
\[
 o(p,V)=\bigl(p+G,q(x(p)-t^2)V\bigr),\qquad
 o^{-1}(p,V)=\bigl(p-G,[q(x(p-G)-t^2)]^{-1}V\bigr).
\]
Here \(q=t^{-1}\), and the displayed rational factors
are the coefficients between the indicated Cartier
frames. The horizontal divisor identity
\[
 \operatorname{div}\bigl((x-t^2)^{-1}\bigr)
       =2O-G-(-G)=t_G^*(G-O)-(G-O)
\]
is the line-map identity. The reciprocal coefficient is
evaluated at the recovered source point. The resolved
translation graph in the cited construction extends both
arrows; its component orders for \(o\) are \((-1,0)\).

Let \(B_0\) be the unscaled component-linearized
suspension over \(-3G\), so \(B_\lambda=r^mB_0\).
The ratio \(B_0^{-1}o^{-3}\) is a nonzero rational
base function: both maps cover \(+3G\), and their
ratio is constant on every generic compact elliptic fibre.
The complete divisor calculation at the two singular
fibres gives
\[
 \operatorname{ord}_{q=0}(B_0^{-1}o^{-3})=1,
 \qquad tB_0^{-1}o^{-3}\ \text{is a nonzero constant}.
\]
Choose the rational root, including its constant phase,
\begin{equation}\label{iv:k34:eq:shorter-root}
 g_0^3=t^\nu(B_0^{-1}o^{-3})^{-2\nu}.
\end{equation}
Its constant cube root is chosen so that the bounded
logarithm below has constant term \(-2\nu k\delta/3\).
Multiplication by \(e^{-4\pi i\nu k/3}\) makes this
choice and preserves \eqref{iv:k34:eq:shorter-root}.
The endpoint-to-initial arrow and its reciprocal are
\begin{equation}\label{iv:k34:eq:shorter-source}
 C_r=r^{2\nu k}g_0o^{-2\nu}:X_{\zeta_3r}\longrightarrow X_r,
 \qquad C_r^{-1}=o^{2\nu}g_0^{-1}r^{-2\nu k},
 \quad\zeta_3=e^{2\pi i/3}.
\end{equation}
For \(\nu=1\), its point and line coefficients are
\[
 (p,V)\longmapsto
 \left(p-2G,
 \frac{r^{2k}g_0V}{q^2(x(p-G)-t^2)(x(p-2G)-t^2)}\right),
\]
\[
 (p',V')\longmapsto
 \left(p'+2G,r^{-2k}g_0^{-1}q^2
             (x(p'+G)-t^2)(x(p')-t^2)V'\right).
\]
For \(\nu=-1\), they are
\[
 (p,V)\longmapsto
 \left(p+2G,r^{-2k}g_0q^2
                   (x(p)-t^2)(x(p+G)-t^2)V\right),
\]
\[
 (p',V')\longmapsto
 \left(p'-2G,
 \frac{r^{2k}g_0^{-1}V'}{q^2(x(p'-2G)-t^2)(x(p'-G)-t^2)}\right).
\]
These formulas specify both signs on each rational
Cartier chart; the divisor identity supplies their
extensions and the transition squares.

On the good root \(t=\sigma^m\), use a fixed cube root
of the full constant \(tB_0^{-1}o^{-3}\). The normalized
root arrow is the explicit composite
\[
 \sigma^{-k}(tB_0^{-1}o^{-3})^{1/3}o,
 \qquad
 o^{-1}(tB_0^{-1}o^{-3})^{-1/3}\sigma^k
\]
with the second map its reciprocal. Choose the constant
cube root from the full unit of the lift denoted \(L\)
in the cited construction; the rational lift there is
\(U=o\). The displayed composite is that root lift,
whose cube is \(B_0^{-1}\). Conjugation by the positive root-deck
arrow multiplies it by \(\zeta_3\). Indeed the factor
\(\sigma^{-k}\) acquires \(\zeta_m^k=\zeta_3\)
under the target-scalar conjugation rule, and the
remaining constant is invariant. The fixed \(d\)-character
is a scalar and commutes with this arrow. The
inverse-generator comparison in
\cref{iv:k34:part:source-cap} identifies the clockwise
character with \(-d\), with the positive-root line
and its coefficients unchanged under that comparison.

Substituting the root composite into
\eqref{iv:k34:eq:shorter-source} leaves the base factor
\(\sigma^{k\nu}\). The full ordinary-to-cap map
\(\Phi_v\) of \eqref{iv:k34:eq:finite-overlap} removes
this factor. In the cap charts the remaining arrow is
\begin{equation}\label{iv:k34:eq:shorter-cap}
\begin{gathered}
 \Phi_v C_r\Phi_{v+1/3}^{-1}
 =r^{2\nu k}\frac{g_0}{t^\nu}
 (tB_0^{-1}o^{-3})^{2\nu/3}
 \bigl[\sigma^{-k}(tB_0^{-1}o^{-3})^{1/3}o\bigr]^{-2\nu},\\
 \bigl(\Phi_v C_r\Phi_{v+1/3}^{-1}\bigr)^{-1}
       =\Phi_{v+1/3}C_r^{-1}\Phi_v^{-1},
 \qquad v=\frac{\log r}{2\pi i}.
\end{gathered}
\end{equation}
Every scalar in the first line is a nonzero invariant
unit on the root disc. Its reciprocal, with the source
point recovered by the inverse root translation, gives
the second line. The root-deck commutator contributes
\(\zeta_3^{2\nu}\), while advancing \(r\) contributes
\(\zeta_3^\nu\). Their product is one. Thus this
arrow intertwines the full finite generators at
\(v+1/3\) and \(v\), including their character and
Cartier factors. The ordinary type-II chart uses the
same rational line map, whose remaining whole-fibre
factor is a unit there.

\paragraph{The covering and the complete parameter seam.}
\phantomsection\label{iv:k34:part:shorter-cover}
The three chronological arrows satisfy
\begin{equation}\label{iv:k34:eq:shorter-cube}
 C_r C_{\zeta_3r}C_{\zeta_3^2r}
       =r^{6\nu k}g_0^3o^{-6\nu}
       =t^\nu B_\lambda^{2\nu}.
\end{equation}
The scalar root-of-unity factor in the product is
\(\zeta_3^{6\nu k}=1\). On the suspension quotient
the last period acts trivially, leaving the prescribed
one-turn closing \(t^\nu\). Quotienting the family
over the logarithmic parameter plane by this closing
and then by the order-three parameter deck therefore
gives a proper holomorphic family over \(w=r^3\),
with \(\lambda=w^k\). The deck is free because
\(r\ne0\); \eqref{iv:k34:eq:shorter-cap} gives its
extension through the finite cap.

After reindexing by \(\nu\) times the full source period
\(-\Pi_0(e_u)\), its bounded closing logarithm is
\begin{equation}\label{iv:k34:eq:shorter-origin}
\begin{gathered}
 c(v)=\frac\nu3(\mathcal D+2mv\delta)
                         -\frac{2\nu k}{3}\delta,\\
 \bigl[\nu(v+1/3)\mathcal D+
       \nu m(v+1/3)(v-2/3)\delta\bigr]
 -\bigl[\nu v\mathcal D+\nu mv(v-1)\delta\bigr]=c(v),\\
 \sum_{j=0}^2c(v+j/3)=\nu\mathcal D+2\nu mv\delta.
\end{gathered}
\end{equation}
The based logarithms in \eqref{iv:k34:eq:OC.3} retain
all constants and full unit functions. In particular
the one-third closing is
\(E_{{\rm b},1/3}(v)^{-1}\) in the cusp charts.
For its components \(c_1,c_2\), the homogeneous
and two affine maps are
\[
 (z_0,z_4,z_1,z_2)\longmapsto
 (e^{-2\pi ic_1}z_0,z_4,
       e^{2\pi i(c_1-c_2)}z_1,e^{2\pi ic_2}z_2),
\]
\[
 (Z,A,B)\longmapsto
 (e^{2\pi ic_1}Z,e^{-2\pi ic_2}A,
                         e^{2\pi i(c_2-c_1)}B),
\]
\[
 (Z^{-1},ZA,ZB)\longmapsto
 (e^{-2\pi ic_1}Z^{-1},e^{2\pi i(c_1-c_2)}ZA,
                                      e^{2\pi ic_2}ZB).
\]
They are the \eqref{iv:k34:eq:OC.6} coefficient
dictionary at increment \(1/3\), with the direction
reversed. Their inverse maps use the reciprocal factors
at the recovered \(q=ZAB\). Each homogeneous product
is unchanged, so the maps extend to every zero-coordinate
stratum and agree on both full chart overlaps.

For all real increments, the polynomial difference in
\eqref{iv:k34:eq:OC.4} gives
\[
 E_{{\rm b},\vartheta+\varsigma}(v)
 =E_{{\rm b},\varsigma}(v+\vartheta)
                         E_{{\rm b},\vartheta}(v).
\]
Its inverse reverses the order and reciprocates both
factors, as in \eqref{iv:k34:eq:origin-cocycle}.
On a linear one-turn cut, the comparison scalar is
\(e^{-2\pi i\nu m\vartheta(\vartheta+1)}\).
Its full positive-chart map is
\[
 (Z,A,B)\longmapsto
 (Z,e^{2\pi i\nu m\vartheta(\vartheta+1)}A,
       e^{-2\pi i\nu m\vartheta(\vartheta+1)}B),
\]
with opposite exponents for its inverse. It fixes the
orbit coordinates \((Z,2AB,|B|^2-|A|^2)\).
Its cap map is its conjugate by \(\Phi_v\), and
the inverse is the conjugate of its reciprocal.
The complete collar identity is
\[
 \widetilde\varepsilon_{\vartheta+1}
 e^{-2\pi i\nu m(\vartheta+1)(\vartheta+2)\delta}
 =\widetilde\varepsilon_\vartheta
 e^{-2\pi i\nu m\vartheta(\vartheta+1)\delta}q^{-\nu}.
\]
It follows from \eqref{iv:k34:eq:origin-whole-seam};
the reciprocal map is
\(e^{2\pi i\nu m\vartheta(\vartheta+1)\delta}
\widetilde\varepsilon_\vartheta^{-1}\).
The source, line, root and transported normal-cap
identities hold on open parameter collars, so their
derivatives of every order agree at the seam.

The degree-three mapping-torus map can be read on its
three lifted intervals. Write \(\vartheta=(j+\upsilon)/3\),
where \(j=0,1,2\) and \(0\le\upsilon\le1\).
A point of \(X_{\exp(2\pi i(v+\vartheta))}\) is
sent to the point in
\(X_{\exp(2\pi i(v+\upsilon/3))}\) obtained by
the chronological product
\[
 C_{\exp(2\pi i(v+\upsilon/3))}
 C_{\exp(2\pi i(v+\upsilon/3+1/3))}\cdots
 C_{\exp(2\pi i(v+\upsilon/3+(j-1)/3))}.
\]
For \(j=0\) this is the identity. On a chosen sheet
the inverse uses the reverse reciprocal product and
\(\vartheta=(j+\upsilon)/3\). At an adjacent seam,
left composition by the one-third closing gives exactly
the next product. At the last seam
\eqref{iv:k34:eq:shorter-cube} gives the whole closing.
These are the full source, line and cap maps of the
oriented covering. Their derivatives identify the
stable tangent maps. Consequently the integer
characteristic pairings multiply by three. The positive
pair established in \cref{iv:k34:part:physical-pair}
therefore gives
\begin{equation}\label{iv:k34:eq:shorter-positive}
 (k_M,\ell_M)=(2k,8k),\qquad
 (k_U,\ell_U)=(-2k,-8k),\qquad
 (m_{\rm rel},n_{\rm rel})=(2k,0).
\end{equation}
The source and cap comparison just displayed is the
positive seed used by \cref{night:P3K.67}.

\paragraph{Vertical fans and their relative maps.}
\phantomsection\label{iv:k34:part:vertical-fans}
Apply \hyperref[iv:k76:part:shear]{the relative line
and tangent shear} to this same source and line.
The two initial period columns in that relative calculation are
\(-\Pi_0(e_u),\gamma_B\); its bounded combination
is \(\mathcal D\). Thus \eqref{iv:k34:eq:OC.3}
gives its full columns and inverse generator change.
In multiplicative coordinates they are
\[
 h:(Z,V)\longmapsto
 ((a_{\rm un}c_{\rm un})^{-1}qZ,
            r^{-m}(b_{\rm un}d_0)^{-1}V),
\]
\[
 B_K:(Z,V)\longmapsto
 (a_{\rm un}^3c_{\rm un}^2Z,
                  q b_{\rm un}^3d_0^2r^{2m}V).
\]
Their inverses divide by these same full coefficients
at the recovered \(q\). The physical-line windings
are \((-m,2m)\). The integral shear and its inverse are
\[
 V_n=Z^{-n}V,\quad h_n=hB_K^n,
 \qquad V=Z^nV_n,\quad h=h_nB_K^{-n}.
\]
Equivalently, the character matrix is \(T_n^{-1}\)
and the generator matrix is \(T_n\), where
\(T_n=\left(\begin{smallmatrix}1&0\\n&1\end{smallmatrix}\right)\).
The new period arrows in \((Z,V_n)\) have their
complete coefficient pairs
\[
\begin{split}
 h_n:\bigl(&q(a_{\rm un}c_{\rm un})^{-1}
                     (a_{\rm un}^3c_{\rm un}^2)^n,\\
 &r^{-m}(b_{\rm un}d_0)^{-1}
 (b_{\rm un}^3d_0^2r^{2m})^n
 (a_{\rm un}c_{\rm un})^n
 (a_{\rm un}^3c_{\rm un}^2)^{-n^2}\bigr),
\end{split}
\]
\[
 B_K:\bigl(a_{\rm un}^3c_{\rm un}^2,
 q b_{\rm un}^3d_0^2r^{2m}
                   (a_{\rm un}^3c_{\rm un}^2)^{-n}\bigr).
\]
Substitution into \(V_n=Z^{-n}V\) proves these
formulas; the inverse substitution restores all four
old factors. Dividing by each displayed complete pair
at the recovered \(q\) gives its reciprocal map.
The lattice isomorphism identifies the full cone
semigroup rings of the corresponding fan charts.
The physical circle remains multiplication of \(V_n\).
The full source differential and reciprocal are
\[
 dV_n=Z^{-n}dV-nZ^{-n-1}V\,dZ,\qquad
 dV=Z^n dV_n+nZ^{n-1}V_n\,dZ.
\]
The relative line identification, its boundary
connection and the nilpotent tangent shear are the
maps in \cref{iv:k76:eq:BW.9,iv:k76:eq:BW.10,iv:k76:eq:BW.11}.
They preserve the finite cap and the complete closing
under the above character change. Their relative
transgression \eqref{iv:k76:eq:BW.13} gives
\[
 k_{M,n}-k_{M,0}=-6(-m)n-3(2m)n(n-1),
 \qquad \ell_{M,n}=\ell_{M,0}.
\]
Subtract its value at \(n=1\), and insert the positive
pair from \cref{iv:k34:part:physical-pair}. This yields
\begin{equation}\label{iv:k34:eq:vertical-pair}
 k_{M,n}=2m-6m(n-1)^2,\qquad
 \ell_{M,n}=8m,\qquad A(T_n)=-m(n-1)^2.
\end{equation}
The full covering above commutes with this character
change. On the shorter loop the corresponding integers
are \(2k-6k(n-1)^2,8k,-k(n-1)^2\).
In particular the negative fan has integer \(-3k\)
on the \(r\)-loop and \(-k\) on the \(w\)-loop.

\paragraph{The ordered-fan algorithm.}
\phantomsection\label{iv:k34:part:all-fans}
For an ordered basis \(P\in GL_2(\mathbb Z)\),
change the characters by \(P^{-1}\) and the period
generators by \(P\). On the dense source torus these
are \((Z,V)\mapsto(Z,V)^{P^{-1}}\), with inverse
exponent matrix \(P\). For each full period coefficient
the resulting formula is \eqref{iv:k77:eq:OF.9}.
The inverse matrix recovers every coefficient, including
its based unit and the fixed finite character. Apply
this same character map to \(c(v)\) and every
chronological product above. The Cox maps are
\cref{iv:k77:eq:OF.10,iv:k77:eq:OF.11}, with reciprocal
coefficients at the recovered \(q\); their products
preserve \(q\). The inverse character map on the
ordinary exterior transports \(\Phi_v\), so the full
cap square \eqref{iv:k34:eq:shorter-cap} commutes.

At a changed ruling, the two chart arrows are
\[
 (z,n_0,n_1)\longmapsto(n_0/n_1,zn_1,n_1),\qquad
 (z,n_0,n_1)\longmapsto(n_1/n_0,zn_0,n_0).
\]
Their inverses on the respective overlaps are
\((a,b,c)\mapsto(b/c,ac,c)\) and
\((a,b,c)\mapsto(b/c,c,ac)\).
They preserve \(q=zn_0n_1\) and the rank-one matrix
in \eqref{iv:k77:eq:OF.12}. The full cone charts
extend these overlap maps through their two respective
rulings. The normal interchange in
\cref{iv:k77:part:2} of \cref{night:P3K.77} is unitary with eigenvalues
\(1,e^{\pi i\upsilon}\); its reciprocal has
\(1,e^{-\pi i\upsilon}\). It preserves the orientation
and the scalar native transition.

On the double parameter circle the native pair at
\(T_n\) is \((4m,-12m(n-1)^2)\).
In \hyperref[iv:k76:part:double]{the ordinary double comparison},
let \(\operatorname{rad}(p)\in[0,\pi/2]\) be the
radial angle of its protected collar, equal to the
two endpoint values on the corresponding open collars.
For concision in this display the symbol
\(\operatorname{rad}\) means this same function at \(p\).
The complete quaternion arrow is
\[
\begin{split}
 q_H\longmapsto{}&(1+jZ)
 (\sin(\operatorname{rad})e^{4\pi im\vartheta}
                         +j\cos(\operatorname{rad}))
 (\sin(\operatorname{rad})+j\cos(\operatorname{rad}))^{-1}
 (1+jZ)^{-1}q_H\\
 &\quad\cdot
 (\sin(\operatorname{rad})e^{8\pi im(1-n)\vartheta}
                         +j\cos(\operatorname{rad}))
 (\sin(\operatorname{rad})+j\cos(\operatorname{rad}))^{-1}.
\end{split}
\]
Its reciprocal multiplies on the left by
\[
 (1+jZ)(\sin(\operatorname{rad})+j\cos(\operatorname{rad}))
 (\sin(\operatorname{rad})e^{4\pi im\vartheta}
                         +j\cos(\operatorname{rad}))^{-1}(1+jZ)^{-1}
\]
and on the right by
\[
 (\sin(\operatorname{rad})+j\cos(\operatorname{rad}))
 (\sin(\operatorname{rad})e^{8\pi im(1-n)\vartheta}
                         +j\cos(\operatorname{rad}))^{-1}.
\]
The parameter of this doubled circle maps to the
single circle by \(\vartheta\mapsto2\vartheta\).
At the second native chart the corresponding Hopf
factor is \(Z^{-1}+j\); the scalar native transition
gives the same quaternion map. These arrows have
left degree \(4m\) and right degree zero by the
relative comparison just cited. Its inverse-cylinder endpoint is the pure-left
\(\mathsf L^{-4m}\), with inverse \(\mathsf L^{4m}\),
so the ordinary pair is
\((0,-12m(n-1)^2)\). The full unit logarithms and
the normal-rescaling flow in that comparison carry
the higher normal terms, both vertex collars and the
line and cap maps already identified. Hence its
initial prism data are exactly
\eqref{iv:k77:eq:OF.1} with the loop-degree
input equal to \(m\). On the shorter circle that
input is \(k\), by the full three-sheet covering.

For each subsequent target use the complete coefficient
tuple of \eqref{iv:k77:eq:OF.2}. In that tuple's notation
the incoming selected entries \(a=V_{ii},b=\delta_i\)
are related to the single native pair by
\[
 a=4m-2\mu-2\rho,\quad b=4m-2\mu+2\rho,
 \qquad \mu=2m-(a+b)/4,\quad\rho=(b-a)/4.
\]
On the shorter circle replace the loop-degree input
\(m\) by \(k\) in this displayed dictionary.
The common-link map and its inverse are
\[
 (y,q_H)\longmapsto(q_H^{-1}yq_H,q_H),\qquad
 (y,q_H)\longmapsto(q_Hyq_H^{-1},q_H),
 \quad y\in S^2,\quad q_H\in S^3.
\]
The complex-normal reset of
the paragraph \hyperref[iv:k31:part:complex-reset]{\emph{The complex reset and its full family action}} of \cref{iv:correction:P3K.31} transports these
maps with the full normal collar and source return.
Its coefficient map is the involution
\[
 (\mu,\rho,s)\longmapsto(\mu+2\rho,-\rho,s+\rho).
\]
Consequently the target selected entries and integer
increment are \(V'_{22}=a\), \(\delta'_2=2a-b\)
and \((b-a)/4\). The reciprocal selected-entry map
recovers \(a=V'_{22}\), \(b=2V'_{22}-\delta'_2\).
In the fixed target coefficient tuple of
\eqref{iv:k77:eq:OF.2}, the coefficient map has source
\((a,b,S)\) and the full target formulas
\[
\begin{gathered}
 V'_{hk}=\frac{I_h}{\beta_h}\delta_{hk}
   +\frac{\beta_2^2a-\beta_2I_2}{\beta_h\beta_k},\\
 \delta'_h=
 \frac{W_h+\beta_2(2a-b)-W_2}{\beta_h},\qquad
 S'=S+(b-a)/4 .
\end{gathered}
\]
Here all three \(\beta_h\) are nonzero, as proved by
the positive-column representative in that theorem.
The target tuple, including \(I_h,W_h,\beta_h\),
uses the complete basis and loop-degree input already
specified. On the image of this map, its reciprocal
recovers \(a=V'_{22}\), \(b=2V'_{22}-\delta'_2\)
and \(S=S'-(b-a)/4\); substitution reconstructs
every displayed target entry. The relative arrows
above identify the input and target of each prism
in \eqref{iv:k77:eq:OF.19}. The integral ordinary
products give the solution identified in
\cref{iv:k77:part:3} of \cref{night:P3K.77}; its homogeneous rank-one and
derivative terms are fixed by these selected entries.

The absolute character identities and inverse cone
maps in \cref{iv:k77:part:2} identify the six equivalent
bases and both determinant signs. The positive-column
subtractions send \((p,r)\) to \((p,r-p)\) or
\((p-r,r)\), decreasing their positive sum until a
vertical basis is reached. The inverse word recovers
the prescribed ordered basis. Thus the complete
algorithm of \cref{night:P3K.77}, with the source,
line, cap and parameter maps above, computes every
return in the stated family. Formula
\eqref{iv:k34:eq:vertical-pair} gives the value \(-3\)
at \(m=3,n=0\).

\end{enumerate}
\end{proof}

\subsection{The canonical scalar catalogue}\label{iv:subunit:f53}
\begin{theorem}[Source profiles and canonical scalar returns]\hypertarget{tag-02SW}{}\label{night:P3F.53}
\StatementRecord{night:P3F.53}{false}{02SW}{\SeriesRef{night:P3F.2}, \SeriesRef{night:P3F.22}, \SeriesRef{night:P3F.23}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.37}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.39}, \SeriesRef{night:P3F.40}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.50}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3F.52}, \SeriesRef{night:P3K.19}, \SeriesRef{night:P3K.20}, \SeriesRef{night:P3K.21}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.28}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.34}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.45}, \SeriesRef{night:P3K.46}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.77}; \cite[Remark~8.5, p.~24]{Engel2026}}
The catalogue and construction data below use the physical return
convention of \cref{iv:correction:P3F.53}.

The fixed-source canonical scalar sphere families in the 
whole-fibre construction of \cite[Remark~8.5, p.~24]{Engel2026}, with rational elliptic
source and Mordell--Weil group \(\mathbb Z\), are exactly the
sixteen profiles and twenty-six source pairs in the source and root tables below.
Their root table has thirty-one branches; the good/good
\(III^*+II\) branch has no sphere solution, and the other thirty
have precisely the displayed coprimality and determinant conditions.
All fixed source coefficients, allowed vertical source lines,
primitive effective cap actions and order-one clutches are included
through the comparison maps in the proof.

For the canonical scalar parameter \(\lambda=r^M\), put
\begin{equation}\label{iv:f53:eq:parameters}
 M=m_\infty m_0,\qquad H=Ma^2/d,\qquad
 \chi=\frac{M(12-e_\infty-e_0)+m_0e'_\infty+m_\infty e'_0}{12}.
\end{equation}
The specified complex page, source section and relative line have
height \(H\), relative square \(-H\), and tangent number
\(-24\chi\). Both determinant signs give the reference characteristic
dual pair \((-3H,-24\chi)\) and physical return index \(A_M=H/2-\chi\).
For every transported fan, the complete units and endpoint
maps enter the marked-prism calculation of \cref{night:P3K.73}.
For the primitive OS45 source, \(H=8\) and \(\chi=1\),
so this reference integer is \(3\). The shorter original loop,
component-supported OS49 loop and weighted shorter scalar loop
use the specified endpoints of
\cref{iv:correction:P3K.33,iv:correction:P3K.34,iv:correction:P3K.35}.

\end{theorem}
\begin{proof}\leavevmode\par

\paragraph{Source profiles, root orders and signed norms}\label{iv:f53:part:data}

We consider the whole-fibre construction of
\cite[Remark~8.5, p.~24]{Engel2026}
on a fixed rational elliptic surface with Mordell--Weil group
\(\mathbb ZG\). All source coefficients, the selected zero, the
finite root actions, the line lifts, the collar data and the
Mumford fan remain fixed while the scalar multiplying the chosen
Hom section varies. \cref{night:P3F.50} supplies the inverse-action map
for the expanding family, and we first use its contracting
coordinate \(\lambda\). Replacing the marked generator by its
negative through the displayed source map of \cref{night:P3F.50} puts the generic
line point and translating point in the form \(aG,bG\) with
\(a,b>0\).

The complete source list in \cref{night:P3K.20,night:P3K.21} consists of the following
sixteen retained profiles and twenty-six pairs. Here \(d\)
denotes the denominator of \(h(G)=1/d\). The symbols in each
profile are the Kodaira fibres of the source.

\begin{longtable}[]{@{}lrll@{}}
\toprule\noalign{}
OS entry & \(d\) & Source profile & \((a,b)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
43 & 2 & \(III^*+3I_1\) & \((1,2),(2,1)\) \\
43 & 2 & \(III^*+II+I_1\) & \((1,2),(2,1)\) \\
45 & 8 & \(I_8+4I_1\) & \((8,1)\) \\
45 & 8 & \(I_8+II+2I_1\) & \((8,1)\) \\
47 & 14 & \(I_7+I_2+3I_1\) & \((14,1)\) \\
47 & 14 & \(I_7+I_2+II+I_1\) & \((14,1)\) \\
47 & 14 & \(I_7+III+2I_1\) & \((7,2),(14,1)\) \\
49 & 6 & \(IV^*+I_2+2I_1\) & \((2,3),(6,1)\) \\
49 & 6 & \(IV^*+III+I_1\) & \((1,6),(2,3),(3,2),(6,1)\) \\
50 & 12 & \(I_1^*+I_3+2I_1\) & \((6,2)\) \\
50 & 12 & \(I_1^*+IV+I_1\) & \((2,6),(6,2)\) \\
55 & 20 & \(I_5+I_4+3I_1\) & \((20,1)\) \\
55 & 20 & \(I_5+I_4+II+I_1\) & \((20,1)\) \\
56 & 30 & \(I_5+I_3+I_2+2I_1\) & \((30,1)\) \\
56 & 30 & \(I_5+I_3+III+I_1\) & \((15,2),(30,1)\) \\
56 & 30 & \(I_5+IV+I_2+I_1\) & \((10,3),(30,1)\) \\
\end{longtable}

For each row choose one of its \(I_1\) fibres as the simple
whole zero. The generic Picard line is represented by
\(\mathcal O(aG-O)\). At the \(I_1^*\) source use the 
corrected divisor \(\mathcal O(aG-O-L_0)\) of \cref{night:P3F.36,night:P3F.38}, with its
specified component \(L_0\). All additional allowed vertical
source divisors are carried by the maps of \cref{night:P3F.52}.

Put every additive fibre in its specified root disc. Its
effective order and reduced minimal root type are given below.
The variable \(j\) in each entry is independent.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\linewidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Source fibre and allowed translating coefficient
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Effective order
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Minimal root fibre
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(III^*,\ b=1\) & \(4j+3,\ j\geq0\) & \(III\) \\
\(III^*,\ b=2\) & \(4j,\ j\geq1\) & smooth \\
\(IV^*,\ b=1,2\) & \(3j+2,\ j\geq0\) & \(IV\) \\
\(IV^*,\ b=3,6\) & \(3j,\ j\geq1\) & smooth \\
\(I_1^*,\ b=2,6\) & \(2\) & \(I_2\) \\
\(II\) & \(6j+1,\ j\geq0\), or \(6j,\ j\geq1\) & \(II\), or smooth \\
\(III,\ b=1,3\) & \(4j+1,\ j\geq0\) & \(III\) \\
\(III,\ b=2,6\) & \(4j,\ j\geq1\) & smooth \\
\(IV,\ b=1,2\) & \(3j+1,\ j\geq0\) & \(IV\) \\
\(IV,\ b=3,6\) & \(3j,\ j\geq1\) & smooth \\
\end{longtable}

There are at most two additive discs in these profiles. Label
their orders \(m_\infty,m_0\), placing a starred fibre at infinity.
For a single additive disc take \(m_0=1\) at a regular
disc; with no additive disc use two regular discs of
order one. These regular discs are the marked charts of the base atlas in \cref{night:P3K.32}. The order-one reduced \(II,III,IV\) entries
are included in the table.

Keep only coprime \(m_\infty,m_0\). This removes the
\(III^*+II\) good/good branch, whose orders are both even.
At \(I_1^*+IV\), it selects the reduced orders \(6j+1\),
and the good orders \(3j\) with \(j\) odd. In every other
two-disc row it imposes the displayed integer gcd condition
on the two independently chosen orders.

Every other smooth or multiplicative logarithmic disc has
effective order one. Its integer norm \(n_j\), its 
elliptic translation and its finite line character are
retained. Write \(b_0\) for the marked ordinary base framing,
and put
\begin{equation}\label{iv:f53:eq:SC.1}
 N=\sum_j n_j-b_0,\qquad
 M=m_\infty m_0,\qquad
 D=m_0n_\infty+m_\infty n_0+MN.                 
\end{equation}
The complete sphere condition is \(D=+1\) or \(D=-1\).
All its integral solutions are allowed with their 
cap and collar data. In particular it forces
\(\gcd(m_i,n_i)=1\). The parameter used in this catalogue is
the closed canonical cover
\begin{equation}\label{iv:f53:eq:SC.2}
                         \lambda=r^M.          
\end{equation}

There is an exact description of every norm solution. Choose
integers \(u,v\) with \(m_0u+m_\infty v=1\). For every
\(N,j\in\mathbb Z\) and \(\varepsilon\in\{1,-1\}\), put
\begin{equation}\label{iv:f53:eq:norm-solutions}
 n_\infty=\varepsilon u+m_\infty j,\qquad
 n_0=\varepsilon v-m_0(j+N).
\end{equation}
Substitution gives \(D=\varepsilon\). Conversely the same
equation modulo \(m_\infty\) gives
\(n_\infty\equiv\varepsilon u\pmod {m_\infty}\), so
\(j=(n_\infty-\varepsilon u)/m_\infty\) is an integer.
Substitution in the determinant equation then recovers
\(n_0=\varepsilon v-m_0(j+N)\).
These formulas are mutually inverse on the displayed signed norm locus. With \(m_0=1\), retain the arbitrary regular-disc
norm \(n_0\) and use
\(n_\infty=\varepsilon-m_\infty(n_0+N)\).
With both orders one the equation is
\(n_\infty+n_0+N=\varepsilon\).
These are integer norm formulas with every
order-one slot present.

\paragraph{The complex page and physical return}\label{iv:f53:part:page}

Let \(e_\infty,e_0\) be the source Euler numbers at the two
marked discs, and \(e'_\infty,e'_0\) those of their reduced
minimal root models. A regular disc has both Euler numbers
zero. The table uses
\begin{equation}\label{iv:f53:eq:euler-numbers}
\begin{gathered}
 e(II)=2,\quad e(III)=3,\quad e(IV)=4,\quad e(I_1^*)=7,\\
 e(IV^*)=8,\quad e(III^*)=9,\quad e(I_2)=2.
\end{gathered}
\end{equation}
The base map and retained page construction of
\cref{night:P3K.32,iv:correction:P3K.32} send
\((n_\infty,n_0,N)\) to
\((n'_\infty,n_0,N)=(n_\infty+m_\infty N,n_0,N)\).
Its inverse subtracts \(m_\infty N\) from the first norm;
both integer matrices have determinant one.
The page is the compactification of
\begin{equation}\label{iv:f53:eq:SC.3}
 \eta^{m_0}-\tau\xi^{m_\infty}=1,\qquad
 t=\tau+\xi^{-m_\infty},\qquad
 g(C)=\frac{(m_\infty-1)(m_0-1)}2.               
\end{equation}
Its degree over the source base is \(M\). The three ramification
contributions are \(M-m_\infty\), \(M-m_0\) and \(M-1\).
Thus Riemann--Hurwitz gives
\(2g(C)-2=-2M+(M-m_\infty)+(M-m_0)+(M-1)\),
which is the displayed genus. Pull back the
source section and the root line through the
sheet-zero maps, retaining the divisor corrections
at every root resolution. The resulting compact page
surface and its relative line satisfy
\begin{equation}\label{iv:f53:eq:SC.4}
 \begin{aligned}
 \chi&=\frac{M(12-e_\infty-e_0)
                 +m_0e'_\infty+m_\infty e'_0}{12},
 &H&=\frac{Ma^2}{d},\\
 c_1(N_{\rm page})_{\rm rel}^2&=-H,
 &p_{\rm rel}&=-24\chi.
 \end{aligned}                                  
\end{equation}
The reduced root line has zero degree on each component.
Its marked section has height \(H\); the full intersection
formula, including every reducible-fibre correction,
is the proved formula of \cref{night:P3F.2}. Thus \cref{iv:f53:eq:SC.4} determines the
page and line even when a section intersection
alone does not specify its relative square.

For one positive \(r\)-circle, the reference Cox
product has
\begin{equation}\label{iv:f53:eq:SC.5}
 \begin{split}
 (k_U,\ell_U)&=(-3H,-24\chi),\\
 (k_M,\ell_M)&=(3H,24\chi),\\
 (m_{\rm rel},n_{\rm rel},A_M)&=
           (6\chi,3H-6\chi,H/2-\chi).
 \end{split}                                   
\end{equation}
The dual-to-physical map is
\((k_U,\ell_U)\mapsto(-k_U,-\ell_U)\), with the same map
as inverse, through the extending line and cap maps of
\cref{night:P3K.68,night:P3K.69}. The native-pair conversion
and its inverse are
\begin{equation}\label{iv:f53:eq:pair-inverses}
 (m_{\rm rel},n_{\rm rel})=(-\ell_U/4,-k_U+\ell_U/4),
 \qquad (k_U,\ell_U)=(-m_{\rm rel}-n_{\rm rel},-4m_{\rm rel}).
\end{equation}
The displayed characteristic lattice has \(4\mid\ell_U\),
so these inverse maps are integral on that lattice.
The physical transfer is
\(A_M=(4k_M-\ell_M)/24=(12H-24\chi)/24=H/2-\chi\).
These formulas hold for both values of \(D\): the positive
Hopf angle is the signed physical suspension angle in
\cref{night:P3K.28,night:P3K.32}, and their sheet and Thom
maps preserve the displayed complex orientation.

For an allowed fan, retain the full period functions and
apply \cref{night:P3K.73} with \(J=M\), reference data
\(H,\chi\), and the displayed source/cap endpoint.
For the shorter family use \(J=M/b\),
\(\widehat H=H/b,\widehat\chi=\chi/b\).
Its covering maps are \(r\mapsto w=r^b\) and
\(w\mapsto\lambda=w^{M/b}\), whose composite is
\(\lambda=r^M\). The first has deck maps
\(r\mapsto\zeta_b r\); the source, line, cap and closing
maps of \cref{night:P3K.35,iv:correction:P3K.35}
construct its shorter endpoint. The physical reference is
\(\widehat H/2-\widehat\chi\).
For \(h\geq1\), pullback \(r=z^h\) carries one positive
parameter circle to \(h\) such circles and composes their returns;
the displayed inverse-action map of \cref{night:P3F.50} sends a large-scalar expanding
circle to the inverse return.

\paragraph{Necessity and construction}\label{iv:f53:part:construction}

\cref{night:P3K.20} obtains one simple whole \(I_1\) zero directly from
the integral cusp and cap maps. The height equation
for its Hom line is \(ab/d=1\). \cref{night:P3K.21} applies the 
component permutations and the starred intersection
matrices to that equation. Enumerating the positive factors \(ab=d\) with those
component and unit conditions gives exactly the sixteen rows above.
The excluded \(I_3^*\) rows have no permitted reduced
cap, and the three excluded profiles with no \(I_1\)
have no selected simple whole zero. Every exclusion
is a statement about the component or cusp
map specified in those proofs.

\cref{night:P3F.37}, \cref{night:P3F.41,night:P3F.42,night:P3F.43} and \cref{night:P3F.46,night:P3F.47} derive the root table from
the minimal equations, section positions,
finite deck weights and line divisors. Their maps
construct the reduced \(III,IV,II\) roots and the
good roots for every displayed order. \cref{night:P3F.36,night:P3F.38} supply
the quadratic \(I_1^*\) root and its corrected
line, including the exceptional divisor and
finite character. \cref{night:P3F.44,night:P3F.49} compare every permitted
affine root action by a holomorphic translation
conjugation and the rigidified line evaluation.
In the quadratic case that comparison carries
the blowup centres and the entire divisor diagram.
The quotient of \cref{night:P3K.19} removes a normal root
kernel and gives precisely these primitive
effective root data.

\cref{night:P3F.45} proves the simultaneous smooth and multiplicative
order obstruction for primitive translation. \cref{night:P3F.48}
proves it for each weighted additive core, including
all primes dividing its source translation degree.
Their integral rim groups and local matrices force
every added smooth or multiplicative order to be one.
The topology computations in \crefrange{night:P3F.36}{night:P3F.47} and \cref{night:P3K.32} then
give exactly \cref{iv:f53:eq:SC.1}. The source vanishing cycles
kill the original elliptic lattice; the remaining
Seifert group is cyclic of order \(|D|\).
The full integral degree-two and degree-three maps
in those computations are isomorphisms at
\(D=\pm1\). Their Hopf/Gysin comparison and the
oriented six-sphere classification give the
sphere. The chartwise fan blowups and
blowdowns of \cref{night:P3F.35} retain this integral topology for
every allowed fan.

Conversely, take a row, orders, and norm solution
in \cref{iv:f53:eq:SC.1}. Use the exact local models and
linearizations just specified and glue by their
displayed annular morphisms. Their finite actions
are free because the primitive norm conditions
have just been verified. \cref{night:P3K.32} includes every
fixed order-one elliptic clutch: its translated
source is identified with the original source
through the constructed section, and its line
is carried by the proper direct-image evaluation
with the residual vertical divisor retained.
These are holomorphic maps over the source base.
\cref{night:P3F.51} proves the displayed root and line diagrams
for every fixed source in these profiles through
its marked Weierstrass equations and 
coordinate transformations. \cref{night:P3F.52} supplies the
invariant-divisor line map for every source line
with the same generic point. Its full-fibre
factor at the selected zero induces the 
cone-height map
\((v,h)\mapsto(v+kh\delta,h)\), with inverse
\((v',h)\mapsto(v'-kh\delta,h)\). On the dense torus the
line map is \((Z,V,q)\mapsto(Z,q^kV,q)\), with inverse
obtained by \(k\mapsto-k\); on each carried cone its
dual character map extends it, as in
\cref{iv:k74:eq:cone-map}. Its factors at
the caps become the recorded characters and
integer collar transitions. Therefore these
constructions realize all the fixed source,
line and cap data under consideration.

The local toric charts are smooth by their
unimodular cones; the finite caps are smooth
by their free actions. The overlap maps above
are holomorphic and coincide with the given
line suspension on the common open set.
The proper Mumford quotient and the compact
finite cap pieces give the compact complex
threefold in the sphere calculation. The
closing cochain in \cref{night:P3K.32} uses the 
degree-\(M\) base function and all its retained
units. It constructs the holomorphic family
on \cref{iv:f53:eq:SC.2}, including its closed cusp endpoint atlas and reference fixed-star product. Its further fan values use the complete marked-prism construction of \cref{night:P3K.73}.

For the page, \cref{night:P3K.26,night:P3K.28} give the 
sheet-zero root maps in \cref{iv:f53:eq:SC.3}. \cref{night:P3K.32} carries
the order-one clutches and the exact
binding coordinate through those maps.
Their integral coinvariant calculation and
rigidified Hom evaluation identify the
relative line, giving \cref{iv:f53:eq:SC.4}.
\cref{night:P3K.30} computes its full normal clutch,
including both determinant signs, and
gives the meridian-one pair in \cref{iv:f53:eq:SC.5}.
The extending duality and exchanged-cap maps of
\cref{night:P3K.68} give its displayed physical pair.
For every transported fan, \cref{night:P3K.73}
uses the full target coefficient matrices, 
orbit and derivative prisms, and directed native
reset maps. Its integral recursion starts from
these reference data and computes the return.
Thus every page and fan comparison retains its
own specified source, line, collar and cap maps.

\paragraph{Specified shorter and source loops}\label{iv:f53:part:loops}

\cref{night:P3K.33} supplies the explicit shorter closed
loop for the original and coprime higher
\((3K,4L)\) families. Its exact parameter
is \(w_h=r^6\), and its integral cochain
and closed Cox product give
the shorter parameter data
\begin{equation}\label{iv:f53:eq:shorter-original}
 J=2KL,\qquad \widehat H=KL/3,\qquad
 \widehat\chi=KL/6.
\end{equation}
On the signed vertical seed \(T_n\),
\cref{night:P3K.73} therefore gives the integer
\(-KL\,n(n-1)\); its complete native prism
recursion computes every other basis fan.
For the previously displayed original basis
\begin{equation}\label{iv:f53:eq:original-basis}
 P=\begin{pmatrix}3&-1\\1&0\end{pmatrix},
 \qquad \delta=v_1+3v_2,
\end{equation}
the canonical word from \(T_1\) is \(C_0,C_1,C_1\).
The successive pairs
\((V_{ii},\delta_i)\) entering the update are
\((2,2),(-4,8),(-14,34)\), so its three
increments \((\delta_i-V_{ii})/4\) are
\(0,3,12\). The class is \(15\pmod{28}\).
The basis \(\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)\)
has word \(C_0,C_0\) from \(T_0\), increments
\(0,3\), and class \(3\). The
\hyperref[iv:k73:part:witnesses]{witness construction}
supplies all twenty-eight witnesses for
\(K=L=1\). The clutch transfer and mapping-torus
maps of \cref{night:P3F.22,night:P3F.24} apply
to these specified holomorphic families.

\cref{night:P3K.34} handles the named OS49
component-supported line through its
source component degrees. For
\(\lambda=r^{3k}\), its positive-fan dual pair
is \((-6k,-24k)\), and its physical pair is
\((6k,24k)\), with return zero. The complete
outer component-line comparison of
\cref{night:P3K.65} gives whole-loop class
\(-3k\) on the negative fan and shorter-loop
class \(-k\), while the positive-fan value
remains zero. Its native two-node maps retain
the unequal normal-line defects.
The all-fan computation is the full coefficient
and target-prism algorithm of
\cref{night:P3K.77}. 

This catalogue fixes the source and
all auxiliary data along the scalar
circle. A loop varying the marked
source, a finite-cap lift or an
endpoint identification needs its
own transport maps. For the selected-cusp source family,
\cref{night:P3F.54}, \cref{night:P3F.56}, \cref{night:P3K.45}, \cref{night:P3K.46}
construct the branch, line, cap and
half-source maps, and \cref{night:P3K.71}
computes its full fan transport. The construction of \cref{night:P3K.35,iv:correction:P3K.35} gives the shorter
weighted scalar loop by its 
meromorphic translation lift, finite
cap characters and cyclic scalar
correction. Its parameter is
\(w=r^b,\lambda=w^{M/b}\); its
dual characteristic pair is
\((-3H/b,-24\chi/b)\); its physical
pair is \((3H/b,24\chi/b)\) and its
physical reference index is \(A_M/b\).
The proof uses the same closed Cox
origin after the exact descended
endpoint map. These are integer
characteristic numbers of that
constructed family. 

\paragraph{Enumeration and nonempty domains}\label{iv:f53:part:enumeration}

For each source pair, substitute its translating coefficient in
the root table. Each additive site has one root choice except
\(II\), which has two. The two source pairs in the
\(III^*+II+I_1\) profile and the single pairs in each of
the OS45, OS47 and OS55 profiles containing \(II\) give
five such appearances. The total is therefore \(26+5=31\)
branches. For the good/good \(III^*+II\) branch,
\(m_\infty=4l\), \(m_0=6k\); every term of \cref{iv:f53:eq:SC.1}
is even, so its signed sphere equation has no solution.

Every branch with at most one additive disc has a coprime
choice because the other order is one. For the remaining
two-disc branches the following orders give coprime witnesses;
the smooth symbol denotes a good root.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Source types & Root types & \((m_\infty,m_0)\)\\
\midrule
\(III^*,II\) & \(III,II\) & \((3,1)\)\\
\(III^*,II\) & \(III,\mathrm{smooth}\) & \((7,6)\)\\
\(III^*,II\) & \(\mathrm{smooth},II\) & \((4,1)\)\\
\(IV^*,III\) & \(IV,III\) & \((2,1)\)\\
\(IV^*,III\) & \(IV,\mathrm{smooth}\) & \((5,4)\)\\
\(IV^*,III\) & \(\mathrm{smooth},III\) & \((3,1)\)\\
\(IV^*,III\) & \(\mathrm{smooth},\mathrm{smooth}\) & \((3,4)\)\\
\(I_1^*,IV\) & \(I_2,IV\) & \((2,1)\)\\
\(I_1^*,IV\) & \(I_2,\mathrm{smooth}\) & \((2,3)\)\\
\bottomrule
\end{tabular}
\end{center}
For each pair, B\'ezout gives \(m_0u+m_\infty v=1\).
The displayed norm parametrization, with \(N=j=0\), gives
both signs by \((n_\infty,n_0)=(\varepsilon u,\varepsilon v)\).
Thus every one of the twenty-six source pairs occurs and
exactly thirty root branches are nonempty.

For the arithmetic, multiply the two affine root-order polynomials
to obtain \(M\), replace their source Euler contributions by
the displayed root contributions, and divide the resulting Euler
sum by twelve. This gives \cref{iv:f53:eq:SC.4} for every branch.
Substitution gives integral coefficient polynomials for
\(\chi,H/2,M/b\) and \(A_M\). In the quadratic-starred
reduced-IV branch the source index is \(j=2k\), with inverse
\(k=j/2\) on its even-index domain; the good-IV branch retains
its odd-index condition. The inverse norm formulas above describe
the entire integer domain. The page specializations at order one
use \cref{night:P3K.22,night:P3K.26,night:P3K.28}; the
physical and native-pair conversions are the inverse maps in
\cref{iv:f53:eq:pair-inverses}.

\end{proof}

\begin{theorem}[Shorter scalar endpoints for whole-zero sources]\hypertarget{tag-02UG}{}\label{night:P3K.35}
\StatementRecord{night:P3K.35}{false}{02UG}{\SeriesRef{night:P3F.36}, \SeriesRef{night:P3F.38}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3F.52}, \SeriesRef{night:P3F.53}, \SeriesRef{night:P3K.14}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.30}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.33}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.68}}
\hypertarget{tag-01UC}{}\label{iv:correction:P3K.35}
\StatementRecord{iv:correction:P3K.35}{proved}{01UC}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.35}}
Use a whole-zero source in the catalogue of
\cref{night:P3F.53}, with line
\(\mathcal M=\mathcal O(aG-O+D)\), its prescribed
vertical correction, and contracting translation by \(-bG\).
Here \(a,b\in\mathbb Z_{>0}\), \(ab=d\) and
\(h(G)=1/d\). The cap orders \(m_i\) are positive integers
and their norms \(n_i\) are integral, on the root-order
domains of that catalogue. Put \(M=\prod_{m_i>1}m_i\).
Include every order-one cap and the ordinary framing chart
in the signed sphere equation
\begin{equation}
           \sum_i P_i=\varepsilon,\qquad
           P_i=\frac{M n_i}{m_i},\qquad \varepsilon=\pm1.
                                                               \label{iv:k35:eq:1}
\end{equation}
For the marked base relation
\(\sum\alpha_i+b_0\gamma=0\), the ordinary framing chart
of the paragraph \hyperref[iv:k32:part:base-map]{\emph{The orbit-base maps}} of \cref{iv:correction:P3K.32} has transition
\(h=\gamma+b_0\alpha\), effective order one, norm
\(-b_0\), and \(P_{\rm frame}=-Mb_0\). Thus
\cref{iv:k35:eq:1} reads
\[
 m_0n_\infty+m_\infty n_0
             +M\left(\sum_jn_j-b_0\right)=\varepsilon.
\]
The base-atlas map includes its source-line overlap and
the corresponding exponent in the closing rational function.
For the one-gamma family, use \(\lambda=r^M\) and its
complete root maps
\begin{equation}
 A_{i,r}=r^{P_i}A_{i,0},\qquad B_\lambda=r^M B_0,
 \qquad A_{i,0}^{m_i}=B_0^{n_i},\qquad[A_{i,0},B_0]=1.
                                                               \label{iv:k35:eq:2}
\end{equation}
Every weighted row has \(b\mid M\). The source, cap,
line and cusp maps below give a free deck action over
\(r\mapsto\zeta_b r\), descending the family to
\begin{equation}
                     w=r^b,\qquad \lambda=w^{M/b}.       \label{iv:k35:eq:3}
\end{equation}
The positive \(w\)-loop has the closed endpoint atlas and
reference fixed-star framing specified in the proof.
Put \(H=Ma^2/d\), and let \(\chi\) be the page
holomorphic Euler characteristic of
\cref{night:P3K.30,night:P3K.32}. The dual-line characteristic pair and the two indices are
\begin{equation}
 k_w=-\frac{3H}{b},\qquad
 \ell_w=-\frac{24\chi}{b},\qquad
 A_{U,w}=\frac{\chi-H/2}{b},\qquad A_{M,w}=\frac{H/2-\chi}{b}.                              \label{iv:k35:eq:4}
\end{equation}
The physical-line characteristic pair, with the inverse-line
and cap maps of \cref{night:P3K.68}, is
\[
 (k_{M,w},\ell_{M,w})=(3H/b,24\chi/b).
\]
For each specified periodic fan, apply the marked-prism
construction of \cref{night:P3K.73} to this endpoint and
its full period units, with
\(J=M/b\), \(\widehat H=H/b\), \(\widehat\chi=\chi/b\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The meromorphic source lift and its norm.}
\phantomsection\label{iv:k35:part:meromorphic-lift}
Put \(P=aG\), \(D_P=P-O\), and let \(t_G\) be
translation by \(+G\) on the source.
For \(a\ne1\), take the ratio \(f\) of the chord
functions through \((P-G,O)\) and \((P,-G)\).
Their common third intersection cancels, giving
\begin{equation}
             \operatorname{div}(f)
                 =(P-G)+O-P-(-G)=t_G^*D_P-D_P.         \label{iv:k35:eq:6}
\end{equation}
For \(a=1\), use \(f=1/(x-x(G))\), which has the same
divisor. In the rational section frame \(s\) of
\(\mathcal M\), including \(D\), the map
\(t_G^*\mathcal M\to\mathcal M\) sends \(t_G^*s\)
to \(fs\). Its inverse defines the meromorphic lift
\begin{equation}
 U(p,\xi)=(p+G,f(p)^{-1}\xi),\qquad
 U^{-1}(p',\xi')=(p'-G,f(p'-G)\xi').
 \label{iv:k35:eq:chord-lift-inverse}
\end{equation}
For a holomorphic local frame \(e\), write \(s(p)=c(p)e(p)\).
The full coefficient of \(U\) in that frame is
\(c(p+G)/(f(p)c(p))\); its inverse at \(p'\) is
\(f(p'-G)c(p'-G)/c(p')\).
These coefficients retain every Cartier zero, pole and unit
of \(D\). The two compositions are the identity where
the rational frames are nonzero, and define the same
meromorphic bundle maps on overlapping Cartier charts.
Their divisors are vertical because \cref{iv:k35:eq:6}
gives an isomorphism on each generic fibre.

The map \(B_0^{-1}\) covers \(+bG\), and
\begin{equation}
                        \rho(t)=B_0^{-1}/U^b            \label{iv:k35:eq:7}
\end{equation}
is a meromorphic base function. More explicitly, write
\(B_0(p,\xi)=(p-bG,\beta(p)\xi)\) in the same
rational frame. The complete coefficient of its inverse
is \(\beta(p+bG)^{-1}\), so
\[
 \rho(t)=\frac{\prod_{j=0}^{b-1}f(p+jG)}{\beta(p+bG)}.
\]
The ratio is a nonzero holomorphic function on a generic
compact elliptic fibre and hence is constant there.
Both numerator and denominator are the rational divisor
maps, so the resulting function lies in the rational
function field of the base. At the selected \(I_1\),
let \(e\) be the divisor order of \(U\). Then
\begin{equation}
                      \operatorname{ord}\rho=-1-be.     \label{iv:k35:eq:8}
\end{equation}
The term \(-1\) is the simple pole of the inverse
linearization section.
At an uncapped fibre, \(\mathcal M\) has degree zero
on every component. The vertical divisor of \(U\)
has zero intersection with every component. The primitive
integral intersection kernels in
\cref{night:P3K.14,night:P3K.15} make it an integral
whole-fibre multiple; its contribution to
\(\operatorname{ord}\rho\) is \(-be\).
Multiplying \(U\) by the reciprocal local base power
removes that divisor, with the opposite power giving
the inverse coefficient map.

This also includes each vertical line in
\cref{night:P3F.52}. Its canonical rational section gives
the ordinary comparison. On a cap root, the
\hyperref[iv:f52:part:root-line]{direct-image evaluation map}
gives \(N_i\simeq N_{i,0}\otimes f_i^*L_i^{\rm base}\)
after its integral whole-fibre monomial is removed.
The source translation fixes this base line, and a common
deck character cancels in each commutator ratio.
At the selected zero, the frame map for \(kF\) and its
inverse are
\[
 (Z,V,q)\mapsto(Z,q^kV,q),\qquad
 (Z,V',q)\mapsto(Z,q^{-k}V',q).
\]
They are maps between the corresponding Cartier modules
and matched toric charts; on height one the cone translation
is \(p\mapsto p+k\delta\), with inverse
\(p\mapsto p-k\delta\). Thus all edge differences,
the physical cocharacter and the integer \(S\) of the
transported fan agree under this specified period map.

\item \textbf{Extending cap lifts and their finite characters.}
\phantomsection\label{iv:k35:part:root-lifts}
Use the minimal root source \(S_i'\), deck \(D_i\) and
line \(N_i\) in the source-line diagrams of
\cref{night:P3F.41,night:P3F.42,night:P3F.43,night:P3F.44,night:P3F.45,night:P3F.46,night:P3F.47,night:P3F.48,night:P3F.49}.
Its generic Picard point is \(aG_i'\).
The source translation by \(+G_i'\) extends on the
minimal regular source. The generic chord lift in
\cref{iv:k35:eq:chord-lift-inverse} has a vertical divisor
whose component intersections vanish. On a smooth root
the reduced fibre is its generator. On the reduced
\(III,IV,II,I_2\) roots, the primitive integral kernel
of the component matrix gives an integral whole-fibre
generator. Removing its integer base power gives an
everywhere invertible line map \(L_i\).
In a holomorphic frame write its full coefficient as
\(\ell_i(p,z)\); the chart maps are
\begin{equation}
 L_i(p,V)=(p+G_i',\ell_i(p,z)V),\qquad
 L_i^{-1}(p',V')=
 (p'-G_i',\ell_i(p'-G_i',z)^{-1}V').
 \label{iv:k35:eq:root-coefficient-inverse}
\end{equation}
Here \(\ell_i\) is the chord coefficient with the
Cartier frame ratio and removed whole-fibre power just
specified. Its divisor is zero in these source and
target modules, so the reciprocal is regular on every
root chart, including the component intersections.

The commutation of the translation lifts can be seen
with their full coefficients on a generic fibre.
Choose a multiplicative uniformization
\(E=\mathbb C^*/q_T^{\mathbb Z}\), \(0<|q_T|<1\),
and a lift \(P_T\) of \(aG_i'\). Define
\[
 \Theta_{q_T}(Z)=(1-Z)\prod_{j\ge1}
             (1-q_T^j Z)(1-q_T^j/Z),\qquad
 f_{P_T}(Z)=\frac{\Theta_{q_T}(Z/P_T)}{\Theta_{q_T}(Z)}.
\]
The products converge locally uniformly on \(\mathbb C^*\).
Cancelling consecutive factors gives
\(\Theta_{q_T}(q_TZ)=-Z^{-1}\Theta_{q_T}(Z)\).
Consequently \(f_{P_T}(q_TZ)=P_Tf_{P_T}(Z)\), and
its zero and pole divisors on \(E\) are \(aG_i'\) and
\(O\).
In the rational divisor-section frame, the line map is
\begin{equation}
 (Z,\xi)\longmapsto[Z,\xi f_{P_T}(Z)],\qquad
 [Z,W]\longmapsto(Z,W/f_{P_T}(Z)),
 \quad (Z,W)\sim(q_TZ,P_TW).
 \label{iv:k35:eq:flat-line-map}
\end{equation}
At a zero or pole these formulas use the divisor generator
as the local module frame; its order cancels that of
\(f_{P_T}\). They therefore give inverse line maps
through the two divisor points. The vertical divisor
contributes its fixed base frame to both arrows.
Translation by a lifted source point \(g_T\) is
\((Z,W)\mapsto(g_TZ,cW)\), with inverse
\((Z',W')\mapsto(g_T^{-1}Z',c^{-1}W')\).
In the divisor frame its coefficient is
\(c f_{P_T}(Z)/f_{P_T}(g_TZ)\).
The ratio of the chord coefficient to
\(f_{P_T}(Z)/f_{P_T}(g_TZ)\) has zero divisor on the
compact elliptic fibre and is a nonzero scalar. Choose
\(c\) to be that scalar. The two coefficient maps then
agree at every point in their Cartier frames, with the
same reciprocal inverse. This accounts for every lift
in the chosen frame. Such source translations and scalar
multiplications commute. Their commutation extends from
the generic fibres to the root-line maps. In particular
\(L_i\) commutes with the translation lift \(F_i\)
in \(A_{i,0}\).

The deck commutator is a base unit,
\(D_iL_iD_i^{-1}=\chi_i(z)L_i\), of cyclic norm one.
Put \(g=\log(\chi_i(z)/\chi_i(0))\), with \(g(0)=0\),
and \(\mathcal Df(z)=f(\zeta_{m_i}^{-1}z)\).
The norm gives \(\sum_{j=0}^{m_i-1}\mathcal D^jg=0\).
The explicit correction is
\[
 h=-\frac1{m_i}\sum_{j=0}^{m_i-1}j\mathcal D^jg,
 \qquad (\mathcal D-I)h=-g.
\]
Multiplying the target coefficient of \(L_i\) by
\(e^h\), with inverse coefficient \(e^{-h}\), makes
the commutator equal to \(\chi_i(0)\).
The characters calculated below satisfy \(\chi_i^b=1\).
Consequently \(c_i=L_i^b/B_0^{-1}\) is an invariant
nonzero base unit. Choose its invariant logarithm on
the disc and multiply \(L_i\) by
\(\nu_i=\exp(-\log c_i/b)\).
The inverse map multiplies by \(\nu_i^{-1}\) before
\(L_i^{-1}\), at the same base coordinate.
The resulting exact equations are
\begin{equation}
 L_i^b=B_0^{-1},\qquad
 D_iL_iD_i^{-1}=\chi_i L_i,
 \qquad L_iA_{i,0}L_i^{-1}=\chi_i^{-1}A_{i,0}.          \label{iv:k35:eq:9}
\end{equation}
The last identity uses \(A_{i,0}=u_iF_i^{n_i}D_i\),
where \(u_i\) is its full base unit with the specified
finite line character. Both commute with the translation
lift, and their inverse factors are retained in the
conjugation.

\emph{Good roots.}
Let \(\rho_i\) be the deck derivative at a marked
fixed point of the central elliptic curve.
The Cartier line \(\mathcal O(aG_i'-O)\) has weights
\(\rho_i\) at \(aG_i'\), \(\rho_i^{-1}\) at \(O\),
and one at the other fixed points. The
\hyperref[iv:f42:part:lines]{Cartier support-function maps}
and \hyperref[iv:f46:part:good-IV-line]{good-root line
maps} include their exceptional corrections, so these
are the weights of \(N_i\).
Translation by \(G_i'\) cycles the marked fixed points;
the consecutive weight quotients give the commutator.
For good \(III\) or \(III^*\), the point has order two,
\(a\) is odd and \(\rho_i\) has order four, so both
quotients are \(\rho_i^2=-1\).
For good \(IV\) or \(IV^*\), the point has order
three and each quotient is \(\rho_i^{-a}\). Thus
\begin{equation}
 \chi_{\mathrm{III},\mathrm{III}^*}=-1,\qquad
 \chi_{\mathrm{IV},\mathrm{IV}^*}=\rho_i^{-a}.           \label{iv:k35:eq:10}
\end{equation}
The minimal-root substitutions give
\(\rho_{IV^*}=\zeta_3^2\) and \(\rho_{IV}=\zeta_3\).
The E6 row \((a,b)=(2,3)\) and ordinary \(IV\) row
\((10,3)\) both have \(\chi=\zeta_3^2\).
For the E6 two-cap row \((1,6)\), the \(IV^*\)
character is \(\zeta_3\), and the \(III\) character
is \(-1\).

\emph{Reduced partners.}
In the weighted two-cap rows, the reduced partner has
zero component class for \(aG_i'\).
On the subsequent good root, the multiplied section
reaches the identity with positive formal-parameter order.
The root substitution of order \(m\ge2\) multiplies
that order by \(m\). The coordinate map and inverse
off the central fibre are
\[
 (X,Y,w)\mapsto(x,y,w)=(w^2X,w^3Y,w),\qquad
 (x,y,w)\mapsto(w^{-2}x,w^{-3}y,w).
\]
They give \(-X/Y=w(-x/y)\).
A nonzero point of the additive identity component of
a reduced \(II,III,IV\) fibre has order one in this
good-root parameter. The section of order at least
two therefore specializes to its zero element.
For an order-one root the deck is the identity.
The central line is thus trivial, or the deck itself
is the identity. A nonvanishing section of the trivial
line on the connected proper central fibre has one deck
eigencharacter; translation preserves it. Therefore
\begin{equation}
                              \chi_i=1.                 \label{iv:k35:eq:11}
\end{equation}
This gives the reduced \(III\) partner of E6 \((2,3)\),
the reduced \(IV\) partner of E6 \((3,2)\), the reduced
\(II\) partner of E7 \((1,2)\), and the reduced \(IV\)
partner of the starred \((6,2)\) row.

\emph{The quadratic \(I_1^*\) root.}
The complete Tate marking is
\[
 q_T=z^2u(z^2),\qquad Z_G=zv(z),\qquad
 v(z)v(-z)=-u(z^2).
\]
Translation by \(+G\) exchanges the two central
\(I_2\) components. The root deck fixes their labels
and reverses each normalization.
The \hyperref[iv:f51:part:cartier-maps]{marked Cartier
maps} give \(N_i=\mathcal O(aG'-O)\), \(a=2\) or
\(6\), and identity-component Picard parameter
\(Z_{aG'}(0)=-1\).
Trivialize this multidegree-zero line on both
normalizations, with node factors
\((\lambda_0,\lambda_1)=(1,-1)\).
The node from the infinity of \(C_j\) to the zero of
\(C_{j+1}\) has label \(j\), modulo two.
For translation and deck frame factors \(t_j,d_j\),
the two compatibility equations are
\[
 t_{j+1}\lambda_j=\lambda_{j+1}t_j,\qquad
 d_j=\lambda_j\lambda_{j+1}d_{j+1}.
\]
The translation frame map \((j,V)\mapsto(j+1,t_jV)\)
has inverse \((j',V')\mapsto(j'-1,t_{j'-1}^{-1}V')\).
The deck inverse uses \(d_j^{-1}\) on its reversed
normalization. Thus \(t_1=-t_0\), \(d_1=-d_0\),
and the commutator ratio is \(d_{j+1}/d_j=-1\).
This gives
\begin{equation}
                         \chi_{I_1^*}=-1.              \label{iv:k35:eq:12}
\end{equation}
with both components and both node gluings included.

The \hyperref[iv:f51:part:root-models]{minimal source
substitutions} and \hyperref[iv:f51:part:cartier-maps]{line
maps} carry arbitrary marked source coefficients through
these calculations. Their inverse source coordinates,
Cartier generators and full holomorphic units preserve
the two sections, the quadratic identity for \(u,v\),
and the finite character. Tensoring the base line of
the paragraph \hyperref[iv:f52:part:root-line]{\emph{The effective cap and its root-line evaluation}} of \cref{night:P3F.52} preserves the same
commutator by the base identity map on both factors.

\item \textbf{The rational endpoint and finite caps.}
\phantomsection\label{iv:k35:part:rational-endpoint}
Pull the meromorphic map \(U\) to the root line using
the source and Cartier maps of the preceding part. Its
ratio with \(L_i\) is constant on the generic elliptic
fibre, and hence
\[
 U=z^{e_i}h_i(z)L_i,
 \qquad e_i\in\mathbb Z,
\]
where \(h_i\) is a nonzero holomorphic unit on the root
disc. The inverse ratio is \(z^{-e_i}h_i^{-1}\).
For a target scalar, deck conjugation is
\[
 D_i m_f D_i^{-1}=m_{f(\zeta_{m_i}^{-1}z)}.
\]
The map \(U\) is defined over the original base. Applying
this rule at \(z=0\), then throughout the disc, gives
\begin{equation}
 \chi_i=\zeta_{m_i}^{e_i},\qquad
 h_i(\zeta_{m_i}z)=h_i(z),\qquad
 \operatorname{ord}_{q_i}\rho=-\frac{be_i}{m_i}.
 \label{iv:k35:eq:13}
\end{equation}
The last number is integral because \(\rho\) is a
rational base function. Write \(\chi_i=\zeta_b^{z_i}\).
Then \(be_i/m_i\equiv z_i\pmod b\), so
\(\operatorname{ord}_{q_i}\rho\equiv-z_i\pmod b\).

The positive one-gamma closing multiplier is the rational
base function \(h_0\) with cap orders \(-P_i\), order
\(\varepsilon\) at the selected \(I_1\), and its fixed
nonzero unit. In an affine base chart it is
\[
 h_0(t)=c_0(t-t_c)^\varepsilon
              \prod_{i\ {\rm finite}}(t-t_i)^{-P_i},
 \qquad c_0\ne0.
\]
The signed sphere equation supplies the stated infinity
order. The ordinary framing factor is
\((t-t_{\rm frame})^{Mb_0}\), the inverse of the
closing exponent in
the paragraph \hyperref[iv:k32:part:base-map]{\emph{The orbit-base maps}} of \cref{iv:correction:P3K.32}.
At the selected \(I_1\), \cref{iv:k35:eq:8} makes the
order of \(h_0\rho^\varepsilon\) divisible by \(b\).
The whole-fibre orders do so at every uncapped fibre.
At cap \(i\) the order modulo \(b\) is
\(-P_i-\varepsilon z_i\). The finite characters are:

\begin{center}\small\begin{tabular}{p{0.32\linewidth}p{0.04\linewidth}p{0.22\linewidth}p{0.27\linewidth}}\toprule
Weighted sector & b & Root orders & Character exponents \(z_i\) modulo b\\
\midrule
E7 good III*, one cap & 2 & 4l & 1\\
E6 good IV*, one cap & 3 & 3l & 2\\
OS47 good III & 2 & 4l & 1\\
OS56 good III & 2 & 4l & 1\\
OS56 good IV & 3 & 3l & 2\\
quadratic I1*, one cap & 2 & 2 & 1\\
E6, (a,b)=(1,6) & 6 & 3l,4k & 2,3\\
E6, (a,b)=(2,3) & 3 & 3l,4k+1 & 2,0\\
E6, (a,b)=(3,2) & 2 & 3l+2,4k & 0,1\\
E7, (a,b)=(1,2) & 2 & 4l,6k+1 & 1,0\\
I1*+IV, (a,b)=(6,2) & 2 & 2,6l+1 & 1,0\\
I1*+IV, (a,b)=(2,6) & 6 & 2,3k, k odd & 3,2\\
\bottomrule\end{tabular}\end{center}

All parameters have the positive root-order and primitive
sphere domains of \cref{night:P3F.53}.
For one cap, \(P_i\equiv\varepsilon\pmod b\) and
\(z_i\equiv-1\pmod b\).
For two caps, reduce \(P_1+P_2=\varepsilon\pmod b\).
In each order-two row, the cap with \(z_i=0\) has even
\(P_i\), so the other has \(P_i\equiv\varepsilon\).
In the order-three row, the cap with \(z_i=0\) has
\(P_i\equiv0\), so the other has
\(P_i\equiv\varepsilon\) and \(z_i=2\).
For the E6 order-six row, the first \(P_i\) is even
and the second is divisible by three. Reducing their
sum modulo two and three gives
\((P_1,P_2)\equiv(-2\varepsilon,-3\varepsilon)\pmod6\).
For the last order-six row these divisibilities are
reversed, giving
\((P_1,P_2)\equiv(-3\varepsilon,-2\varepsilon)\pmod6\).
Every order-one cap and the framing chart have
\(P_i=Mn_i\) and \(z_i=0\); their contributions are
divisible by \(b\). Thus every row gives
\begin{equation}
 P_i+\varepsilon z_i\equiv0\pmod b.
 \label{iv:k35:eq:character-congruence}
\end{equation}
For \(b=1\) this same congruence holds for every cap.

Factor the zeros and poles of \(h_0\rho^\varepsilon\),
divide their orders by \(b\), and choose a \(b\)-th root
of its nonzero constant with the specified cusp value.
This constructs a rational base function \(g_0\) with
\(g_0^b=h_0\rho^\varepsilon\).
The ordinary endpoint and its inverse are
\begin{equation}
 \begin{split}
 D_r&=r^{-\varepsilon M/b}g_0U^\varepsilon:
             X_r\longrightarrow X_{\zeta_b r},\\
 D_r^{-1}&=U^{-\varepsilon}g_0^{-1}r^{\varepsilon M/b}.
 \end{split}
 \label{iv:k35:eq:14}
\end{equation}
All base functions are evaluated at the unchanged base
point; the inverse \(U^{-\varepsilon}\) uses the recovered
source point in its Cartier coefficient.
The exponent \(M/b\) is integral.
On the cap root the ordinary coefficient is
\(r^{-\varepsilon M/b}g_0z^{\varepsilon e_i}h_i^\varepsilon\).
The ordinary-to-cap parameter gluing contributes
\(z^{Mn_i/b}\) under \(r\mapsto\zeta_b r\).
Hence the complete extending cap coefficient is
\begin{equation}
 c_i=r^{-\varepsilon M/b}g_0
                z^{\varepsilon e_i+Mn_i/b}h_i^\varepsilon.
 \label{iv:k35:eq:cap-unit}
\end{equation}
Indeed
\[
 \operatorname{ord}_z g_0
 =\frac{m_i(-P_i)-\varepsilon be_i}{b}
 =-\frac{Mn_i}{b}-\varepsilon e_i,
\]
so \(c_i\) has order zero. Moreover
\[
 \frac{\varepsilon e_i+Mn_i/b}{m_i}
 =\varepsilon\left(\frac{e_i}{m_i}-\frac{z_i}{b}\right)
       +\frac{P_i+\varepsilon z_i}{b}\in\mathbb Z.
\]
Thus its full value is invariant under the root deck.
The root map \(c_iL_i^\varepsilon\) and inverse
\(L_i^{-\varepsilon}c_i^{-1}\) extend across each
component and intersection in the Cartier modules.
Their cap square is
\begin{equation}
 L_i^\varepsilon A_{i,r}L_i^{-\varepsilon}
   =\chi_i^{-\varepsilon}A_{i,r}
   =\zeta_b^{P_i}A_{i,r}=A_{i,\zeta_b r}.
 \label{iv:k35:eq:15}
\end{equation}
The invariant scalar \(c_i\) commutes with this square.
The endpoint also commutes with \(B_\lambda\), since
\((\zeta_b r)^M=r^M\). These maps and their inverses
therefore descend to the finite cap quotient with its
specified character.

For the integral period marking, let \(E\in SL_2(\mathbb Z)\)
be the source monodromy and \((k_1,k_2)^t\) its integral
normal-function column. Its cohomology lift is
\[
\resizebox{\linewidth}{!}{$\displaystyle
 T(E,k,z)=\begin{pmatrix}
 1&b(E_{21}k_1-E_{11}k_2)&b(E_{22}k_1-E_{12}k_2)&z\\
 0&E_{11}&E_{12}&ak_1\\
 0&E_{21}&E_{22}&ak_2\\
 0&0&0&1
 \end{pmatrix}.
$}
\]
Writing \(A=T^{-t}\) and solving \(T^tAe_\gamma=e_\gamma\)
with \(\det E=1\) gives
\[
 (A-I)e_\gamma=(0,bk_2,-bk_1,-z)^t.
\]
Consequently the one-step lattice cochain is
\begin{equation}
 \frac{P_i\delta-\varepsilon(A_i-I)e_\gamma}{b}
  =(0,-\varepsilon k_2,\varepsilon k_1,
                         (P_i+\varepsilon z_i)/b)^t.
 \label{iv:k35:eq:16}
\end{equation}
Its last entry is integral by
\cref{iv:k35:eq:character-congruence}; the other entries
are integral source periods.

\item \textbf{The closed cyclic product and cusp origin.}
\phantomsection\label{iv:k35:part:closed-product}
Choose the bounded Tate lift of \(G\) at the selected
\(I_1\). The source unit of the outward \(bG\) period
is its \(b\)-th power, so its logarithm in the marked
source cover is \(\Gamma=b\mu_G\).
Let \(s=\log q/(2\pi i)\), \(v=\log r/(2\pi i)\),
and write the closing logarithm as
\(\Lambda=\varepsilon s+W(q)\), with
\(h_0=e^{2\pi i\Lambda}\). Here \(W\) is the full
bounded logarithm of its unit, while \(H=Ma^2/d\)
continues to denote the characteristic quantity.
The period and endpoint lift are
\begin{equation}
 \gamma=(\Gamma,C-s-Mv),\qquad
 \tau(v)=\frac{\Lambda\delta+\varepsilon\gamma}{b}
   =\binom{\varepsilon\Gamma/b}
           {(W+\varepsilon C-\varepsilon Mv)/b}.
 \label{iv:k35:eq:17}
\end{equation}
The chosen root \(g_0\) has this cusp value. Each Cox
character \(x^\mu\) is multiplied by
\(\exp(2\pi i\langle\mu,\tau(v)\rangle)\), with
reciprocal inverse at the recovered parameter.
These nonzero bounded units extend on all three curves,
both triple points and each selected periodic fan.

The constant physical-circle correction is
\begin{equation}
 \alpha=\frac{\varepsilon M(b-1)}{2b^2},\qquad
 \widetilde D_r=e^{2\pi i\alpha}D_r.
 \label{iv:k35:eq:18}
\end{equation}
It commutes with the cap maps. Put
\(d(v)=\tau(v)+\alpha\delta\). Since the second entry
of \(\tau(v+j/b)\) is that of \(\tau(v)\) minus
\(\varepsilon Mj/b^2\), the arithmetic sum gives
\begin{equation}
 \sum_{j=0}^{b-1}d(v+j/b)
       =b\tau(v)=\Lambda\delta+\varepsilon\gamma.
 \label{iv:k35:eq:19}
\end{equation}
The same complete identity holds on the ordinary part.
The product of its parameter scalars is
\[
 \prod_{j=0}^{b-1}(\zeta_b^j r)^{-\varepsilon M/b}
   =r^{-\varepsilon M}
                 e^{-2\pi i\varepsilon M(b-1)/(2b)}.
\]
The product of the constant corrections is the inverse
of the last exponential. Using
\(g_0^b=h_0\rho^\varepsilon\) and
\(\rho U^b=B_0^{-1}\) yields the ordered composition
\[
 \widetilde D_{\zeta_b^{b-1}r}\cdots
       \widetilde D_{\zeta_b r}\widetilde D_r
          =h_0 B_\lambda^{-\varepsilon}.
\]
This retains the scalar when \(b=2\) and \(M/b\) is odd.

On the universal parameter plane the map
\((v,x)\mapsto(v+1/b,\widetilde D_{e^{2\pi iv}}x)\)
has \(b\)-th iterate equal to the specified one-gamma
gluing. Quotient first by that iterate to obtain the
\(r\)-family. The first map induces an order-\(b\) deck
action there. Its family inverse is
\[
 (r',x')\longmapsto
 \left(\zeta_b^{-1}r',
   D_{\zeta_b^{-1}r'}^{-1}e^{-2\pi i\alpha}x'\right).
\]
The action is free over the punctured parameter disc,
because its powers rotate the nonzero \(r\).
Its finite quotient is a proper holomorphic family
over \(w=r^b\), and its pullback by this map is the
specified \(r\)-family with the full closing factor \(h_0\).

For the closed cusp charts set
\[
 \sigma(v)=\binom{\varepsilon\Gamma v}
             {v(W+\varepsilon C)-\varepsilon M(v^2-v)/2}.
\]
Direct subtraction gives
\begin{equation}
 \sigma(v+1/b)-\sigma(v)=\tau(v)+\alpha\delta.
 \label{iv:k35:eq:20}
\end{equation}
Use the torus exponential
\(\exp(z_1,z_2)=(e^{2\pi iz_1},e^{2\pi iz_2})\)
and define
\[
 C_t(v)=\exp(\sigma(v)-\sigma(v+t)),
 \qquad P_j(v)=C_{j/b}(v).
\]
Their inverses are the reciprocal torus factors.
Cancelling the middle origin gives the exact seam map
\begin{equation}
 C_t(v+j/b)P_j(v)=C_{j/b+t}(v).
 \label{iv:k35:eq:cover-seams}
\end{equation}
Apply this map and its reciprocal to every source,
line and cap character. They identify the \(j\)-th
shorter cut \(0\le t\le1/b\) with the corresponding
part of the whole cut \(0\le t\le1\). Every period
unit is included in \(\sigma\), so the identification
matches each ray and fan chart, as in
the paragraph \hyperref[iv:k73:part:shorter-endpoint]{\emph{The shorter endpoint and its full parameter cover}} of \cref{night:P3K.73}.

The reference normal frame is transported by the same
maps. In the Cox coordinates of
the paragraph \hyperref[iv:k30:part:cusp-products]{\emph{The two signed cusp products}} of \cref{iv:correction:P3K.30}, the quaternion is
\[
 q_{\rm H}=(1+j\zeta)(c_0+j\overline{c_1})
          =(\zeta^{-1}+j)(c_0'+j\overline{c_1'}),
 \qquad c_i'=\zeta c_i.
\]
A unitary torus map
\((\zeta,c_0,c_1)\mapsto(a\zeta,p c_0,q_1c_1)\),
\(apq_1=1\), has
\(q_{\rm H}\mapsto A q_{\rm H}B\), where continuous
square roots along the cut satisfy
\(A^2=pq_1\), \(B^2=p/q_1\), \(AB=p\).
The inverse is \(q_{\rm H}'\mapsto A^{-1}q_{\rm H}'B^{-1}\).
Its Hopf normal map is \(\eta\mapsto A\eta\overline A\),
constant on the fixed sphere, with inverse conjugation
by \(A^{-1}\). This same formula extends on the normal
three-disc. The positive torus factors give the same
normal isomorphism on the two compared products, and
the higher unit terms have zero normal linear part
since \(q=\zeta c_0c_1\) is quadratic in the normal
coordinates. The scalar correction acts by right
multiplication and preserves
\(q_{\rm H}i\overline{q_{\rm H}}\).
The seam identity and its inverse therefore carry the
normal frame throughout the closed covering. The
source-dependent normal comparison of
the paragraph \hyperref[iv:k30:part:cusp-products]{\emph{The two signed cusp products}} is
\[
 Q=\begin{pmatrix}1&0&0\\0&1&0\\a_1&a_2&c\end{pmatrix},
 \qquad
 Q^{-1}=\begin{pmatrix}1&0&0\\0&1&0\\-a_1/c&-a_2/c&1/c\end{pmatrix},
 \qquad c>0.
\]
Its coefficients are independent of the parameter angle.
For the negative sphere sign the same coordinate matrix
\(T_\varepsilon=\operatorname{diag}(1,1,\varepsilon)\)
acts on both reference frames, giving
\(T_\varepsilon^{-1}(T_\varepsilon Q)=Q\).
The framing-chart units and source graph are retained by
the paragraph \hyperref[iv:k32:part:normal-pair]{\emph{The full normal frame and the primitive sector}} of \cref{iv:correction:P3K.32}.

\item \textbf{Integral characteristic pullback and fan return.}
\phantomsection\label{iv:k35:part:characteristics}
The oriented \(b\)-sheeted parameter covering just
constructed pulls back the physical-circle action,
line, stable tangent bundle and reference normal frame
of the \(w\)-loop to those of the \(r\)-loop.
For its closed orbit mapping tori, write this covering
as \(\pi:V_r\to V_w\). Let \(L_r,L_w\) be the dual
lines in the convention of \cref{iv:k35:eq:4}.
The chart and seam maps give
\(L_r\simeq\pi^*L_w\) and
\(TV_r\simeq\pi^*TV_w\), with their indicated frames.
The local parameter map \(w=r^b\) preserves orientation,
and \(\pi_*[V_r]=b[V_w]\). Naturality of the two
degree-six characteristic products therefore gives
\[
 b k_w=-3H,\qquad b\ell_w=-24\chi
\]
in the integers. The full-period values and frame are
those of the paragraphs \hyperref[iv:k30:part:integer-coordinates]{\emph{The integral characteristic pair and native coordinates}} of \cref{iv:correction:P3K.30} and \hyperref[iv:k32:part:normal-pair]{\emph{The full normal frame and the primitive sector}} of \cref{iv:correction:P3K.32}.
Thus \(A_{U,w}=(4k_w-\ell_w)/24=(\chi-H/2)/b\).
The inverse-line and quaternionic cap maps of
\cref{night:P3K.68} give the physical pair
\((3H/b,24\chi/b)\), index
\(A_{M,w}=(H/2-\chi)/b\), and central class
\(A_{M,w}\pmod{28}\). This proves
\cref{iv:k35:eq:4} on the constructed covering.
For the selected periodic fan, the full coefficient,
source and endpoint maps are the inputs to
\cref{night:P3K.73}, with
\(J=M/b\), \(\widehat H=H/b\),
\(\widehat\chi=\chi/b\).

The order-six construction of
\cref{iv:correction:P3K.33} is the \(a=1,b=6\)
case with its prescribed constant physical-circle
correction and the same source and fan marking.
\end{enumerate}
\end{proof}

\subsection{The shorter component-supported family}\label{iv:subunit:k37}

\begin{theorem}[The shorter component-supported OS49 family]\hypertarget{tag-02UI}{}\label{night:P3K.37}
\hypertarget{tag-01UE}{}\label{iv:correction:P3K.37}
\StatementRecord{night:P3K.37}{false}{02UI}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3K.22}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.34}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.77}}
\StatementRecord{iv:correction:P3K.37}{proved}{01UE}{\SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.37}}
Use the source, component line and cap of
\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29} and
\cref{night:P3K.34}: the line is
\(\mathcal M=\mathcal O(G-O)\), the suspension covers
\(-3G\), and the selected source fibre is \(I_2\) at
\(q=1/t=0\). Let \(m=3k\),
\(k\in\mathbb Z_{>0}\), \(n\in\{1,-1\}\), and
\(d\in\mathbb Z\) be the cap order, primitive norm and
fixed physical-line character. On the common strict-contraction
domain, the \(\lambda=r^{3k}\) family descends through
the maps below to
\begin{equation}
 w=r^3,\qquad \lambda=w^k.
 \label{iv:k37:eq:1}
\end{equation}
On the initial positive-diagonal fan its closed Cox
product, in the meridian-one convention
\(\mathcal U=\mathcal M^{-1}\), has
\begin{equation}
 (k_{\rm Jin},\ell_{\rm Jin})=(-2k,-8k),\qquad
 (m_{\rm rel},n_{\rm rel},s)=(2k,0,0).
 \label{iv:k37:eq:2}
\end{equation}
The physical reference pair is \((2k,8k)\) and its
class is zero. With the same positive shorter parameter
orientation, every vertical fan has
\[
 A(T_h)=-k(h-1)^2\pmod{28},\qquad h\in\mathbb Z.
\]
The negative fan \(T_0\) therefore has class \(-k\).
Its complete ordered-fan transport is the construction
of \cref{night:P3K.77} with \(N=k\).
\end{theorem}
\begin{proof}
\begin{enumerate}
\item \textbf{The rational lift and its component norm.}
\phantomsection\label{iv:k37:part:source-lift}
The marked source is
\[
 y^2=x^3-3t^3(t-1)x+2t^4(t-1)(t-\tfrac12),
 \qquad G=(t^2,t^2).
\]
Let \(B_0\) be its contracting line lift over \(-3G\),
so \(B_\lambda=\lambda B_0\).
Let \(C_0,C_1\) be the even and odd component labels.
The target-point linearization has divisor \(C_0\).
The source-point map has its zero on \(C_1\), which it
sends to \(C_0\), as in the source-line charts of
\SeriesRef{night:P3F.31}. Thus \(B_0^{-1}\) has its
simple pole on the source component \(C_0\).

For the rational section frame \(e\) of \(\mathcal M\),
the chord function
\[
 f=(x-t^2)^{-1},\qquad
 \operatorname{div}(f)=2O-G-(-G)
                  =t_G^*(G-O)-(G-O)
\]
gives the lift over \(+G\). Choose the base multiple
\begin{equation}
 \begin{split}
 J(p,\xi e(p))&=(p+G,t^{-1}(x(p)-t^2)\xi e(p+G)),\\
 J^{-1}(p',\xi'e(p'))
   &=\left(p'-G,\frac{t\xi'}{x(p'-G)-t^2}e(p'-G)\right).
 \end{split}
 \label{iv:k37:eq:source-inverse}
\end{equation}
The coefficients use the Cartier generators at their
zeros and poles. The source translation and its inverse
extend on the minimal regular source by
\cref{night:P3K.22}. The exact source and coefficient
choice is also the one in \cref{iv:k74:eq:os49-source,iv:k74:eq:os49-closing}.

At the cusp, write its full torus coefficient map as
\((Z,V)\mapsto(q a(q)Z,b(q)V)\), with nonzero units
\(a,b\). The source-line charts of
\SeriesRef{night:P3F.31} have \(xy=q\) and
\[
\begin{array}{c|ccc}
 j&x&y&\eta\\ \hline
 2l&Z/q^{2l}&q^{2l+1}/Z&q^lV/Z\\
 2l+1&Z/q^{2l+1}&q^{2l+2}/Z&q^{-l-1}V.
\end{array}
\]
The map into chart \(j+1\), and its inverse at that
target chart, are
\[
\begin{array}{c|c|c}
 j&J(x,y,\eta)&J^{-1}(x',y',\eta')\\ \hline
 2l&(ax,a^{-1}y,b\eta/y)&(a^{-1}x',ay',(a/b)y'\eta')\\
 2l+1&(ax,a^{-1}y,(b/a)\eta/x)&(a^{-1}x',ay',b^{-1}x'\eta').
\end{array}
\]
These are the full meromorphic Cartier maps at both
nodes; their reciprocal expressions compose to the
identity on each nonzero-multiplier overlap. The graph
\(h_j=\lceil j/2\rceil\), \(h_{j+2}=h_j+1\), gives
\begin{equation}
 h_j-h_{j+1}=-1\quad(j\text{ even}),\qquad
 h_j-h_{j+1}=0\quad(j\text{ odd}).
 \label{iv:k37:eq:4}
\end{equation}
Thus the divisor of \(J\) at the cusp is \(-C_0\),
and that of \(J^3\) is \(-2C_0-C_1\).
The ratio of \(B_0^{-1}\) and \(J^3\) is constant
on each compact generic elliptic fibre, giving
\begin{equation}
 \rho=B_0^{-1}/J^3,\qquad
 \operatorname{ord}_{q=0}\rho=1.
 \label{iv:k37:eq:5}
\end{equation}
This order comes from the component difference
\((-C_0)-(-2C_0-C_1)=C_0+C_1\).
On every finite fibre with \(t\ne0\), the displayed
coefficient has no whole-fibre zero or pole; this
includes the retained type-II fibre.

\item \textbf{The root line and its finite character.}
\phantomsection\label{iv:k37:part:root-lift}
On the good root use the full substitution and its
inverse off the central fibre,
\[
 t=z^{3k},\quad x=z^{4k}X,\quad y=z^{6k}Y,
 \qquad X=z^{-4k}x,\quad Y=z^{-6k}y.
\]
It gives
\[
 Y^2=X^3-3z^k(z^{3k}-1)X
                  +2(z^{3k}-1)(z^{3k}-\tfrac12),
 \qquad G'=(z^{2k},1).
\]
The central point is \((0,1)\) on \(Y^2=X^3+1\).
Its tangent \(Y=1\) has triple intersection there, so
this nonzero point has order three. The root deck sends
\((z,X,Y)\mapsto(\zeta_m z,\zeta_3^2X,Y)\), with
the reciprocal map as inverse. Its central derivative
is \(\varrho=\zeta_3^2\).

The generic root line has Picard point \(G'\).
The flat-line and chord-frame maps of
\cref{iv:k35:eq:flat-line-map,iv:k35:eq:root-coefficient-inverse}
give the translation lift and its reciprocal at the
recovered point. Removing its integral whole-fibre
power extends it as an invertible root-line map \(L\).
The same coefficient maps prove commutation with the
translation part of the cap action.
The Cartier weights at \(G',O,-G'\) are
\(\varrho,\varrho^{-1},1\). Translation by \(G'\)
cycles these points, and all successive quotients are
\(\varrho^{-1}=\zeta_3\). Finite cyclic averaging
and the invariant norm root in
\cref{iv:k35:part:root-lifts} of \cref{iv:correction:P3K.35} give the exact identities
\begin{equation}
 DLD^{-1}=\zeta_3L,\qquad L^3=B_0^{-1}.
 \label{iv:k37:eq:6}
\end{equation}
Their scalar corrections and inverses retain the
fixed \(d\)-character.

Use the root Cartier correspondence in
\cref{iv:k74:part:os49} of \cref{night:P3K.74} in these coordinates.
The coefficient in \cref{iv:k37:eq:source-inverse}
pulls back to \(z^k(X-z^{2k})\). Hence
\(J=z^k a_0(z)L\), with its full nonzero unit \(a_0\).
The target-scalar rule
\(D m_fD^{-1}=m_{f(\zeta_m^{-1}z)}\) gives
\begin{equation}
 \zeta_m^k=\zeta_3,\qquad
 a_0(\zeta_m z)=a_0(z),\qquad
 \operatorname{ord}_{t=0}\rho=-1.
 \label{iv:k37:eq:7}
\end{equation}
Together with the cusp and other fibre orders, this
gives \(\rho=c_\rho/t\), \(c_\rho\ne0\).
The exact norm also gives \(a_0^3=c_\rho^{-1}\);
the selected cube root is retained in the line map.

\item \textbf{The rational closing and cap square.}
\phantomsection\label{iv:k37:part:cap-square}
The one-\(r\)-turn endpoint-to-initial ordinary closing
is \(h_0=t^n=q^{-n}\). The complete rational root is
\begin{equation}
 g_0^3=h_0\rho^{-2n},\qquad
 g_0=c_0t^n,\qquad c_0^3=c_\rho^{-2n}.
 \label{iv:k37:eq:8}
\end{equation}
The divisor orders are \(-3n\) at the cusp and
\(3n\) at the finite cap; the other orders vanish.
Use the specified cusp root of the constant. The
ordinary closing and its inverse are
\begin{equation}
 \begin{split}
 C_r&=r^{2nk}g_0J^{-2n}:X_{\zeta_3r}\longrightarrow X_r,\\
 C_r^{-1}&=J^{2n}g_0^{-1}r^{-2nk}.
 \end{split}
 \label{iv:k37:eq:9}
\end{equation}
The base functions commute with the source translation,
and both maps commute with \(B_\lambda\).
At every ordinary fibre their whole-fibre factors
cancel, so they extend on the line-complement quotient.
For a nonzero rational base factor \(\beta\), the map
\[
 (J,\rho,g_0)\longmapsto
       (\beta J,\beta^{-3}\rho,\beta^{2n}g_0)
\]
has inverse given by \(\beta^{-1}\) and fixes \(C_r\)
and \(C_r^{-1}\) exactly. This identifies the chosen
base normalization with the original meromorphic lift.

For the cap use the physical coordinate
\(V=e^{2\pi i\zeta_2}\) and
\(\ell=n(e_\gamma-e_u)+d\delta\).
Its action is \(A_r=r^nA_0\).
The root coordinates in \SeriesRef{night:P3F.29} are
\(t=s_0^m,x=s_0^{4k}X,y=s_0^{6k}Y\).
The map \((X,Y,z)\mapsto(X,Y,s_0=z)\), with inverse
\((X,Y,s_0)\mapsto(X,Y,z=s_0)\), identifies that marked
root with the good root above, including its deck action.
The ordinary-to-cap attachment and inverse are
\[
 \Phi_r(\xi,s_0)=\xi+
         \frac{\log s_0}{2\pi i}\Pi_r(s_0)\ell,
 \qquad
 \Phi_r^{-1}(\xi',s_0)=\xi'-
         \frac{\log s_0}{2\pi i}\Pi_r(s_0)\ell.
\]
Changing the branch adds its integral period and finite
deck displacement. The source period of
\SeriesRef{night:P3F.26} is
\(\Pi_r e_\gamma=\Gamma+(\log\lambda/(2\pi i))\Pi_r\delta\),
where \(\Gamma\), \(\Pi_r e_u\) and \(\Pi_r\delta\)
are independent of the scalar \(\lambda=r^m\).
On the positive third-turn from \(r\) to \(\zeta_3r\),
the logarithm of \(\lambda\) increases by \(2\pi i m/3\).
Hence the change of \(\Pi_r\ell\) is
\((mn/3)\Pi_r\delta\); with \(s_0=z\), exponentiating
the attachment difference gives
\[
 \Phi_{\zeta_3r}=\mathcal D_{z^{mn/3}}\Phi_r,
 \qquad \mathcal D_c(V)=cV,
 \qquad \mathcal D_c^{-1}(V')=c^{-1}V'.
\]
Inserting the root lift into \cref{iv:k37:eq:9} gives
ordinary coefficient \(r^{2nk}g_0z^{-2nk}a_0^{-2n}\).
The attachment removes \(z^{mn/3}=z^{nk}\).
Thus the complete cap coefficient is
\[
 b_{\rm cap}=r^{2nk}g_0z^{-3nk}a_0^{-2n}
            =r^{2nk}c_0a_0^{-2n},\qquad
 b_{\rm cap}\ne0.
\]
It is invariant under the root deck. The maps are
\begin{equation}
 \Phi_rC_r=C_{\rm cap}\Phi_{\zeta_3r},\qquad
 C_{\rm cap}=b_{\rm cap}L^{-2n},\qquad
 C_{\rm cap}^{-1}=L^{2n}b_{\rm cap}^{-1}.
 \label{iv:k37:eq:10}
\end{equation}
Their coefficients extend across every root point in
the Cartier frames. Since the translation lift
commutes with the scalar character, their conjugation is
\begin{equation}
 C_{\rm cap}A_{\zeta_3r}C_{\rm cap}^{-1}
       =\zeta_3^n\zeta_3^{2n}A_r=A_r.
 \label{iv:k37:eq:11}
\end{equation}
This proves the finite quotient square with the full
character \(d\) and either primitive norm sign.

\item \textbf{Bounded cusp coefficients and the cyclic quotient.}
\phantomsection\label{iv:k37:part:cyclic-product}
Let \(s=\log q/(2\pi i)\), \(v=\log r/(2\pi i)\).
Write the full periods of \cref{night:P3K.34} as
\[
\begin{gathered}
u=(2s,s)+F(q),\quad
 \gamma=(-3s,-s+mv)+C(q),\quad
 K=3u+2\gamma=E(q)+(s+2mv)\delta,\\
E=3F+2C.
\end{gathered}
\]
Here \(F\) is the bounded source-period logarithm
called \(U(q)\) in the earlier period convention;
\(E\) is its full column \(3U+2C\).
Their exponentials and reciprocals are the complete
source and line period maps of
\cref{iv:k74:eq:component-periods}.
The lift \(J\) has valuation \((1,0)\), so the closing
has valuation \((-2n,-n)\). Reindex by the source period
\(h^n\), of valuation \((2n,n)\), with inverse \(h^{-n}\).
This gives a bounded torus map on every fan chart and
recovers the ordinary closing by the inverse period.

Choose the source logarithm using the bounded Tate unit
of \(G\). Its inverse cube is the source unit of \(B_0\),
as the two maps cover the same marked source translation.
Retain the resulting integer period in that logarithm.
An integral change \((h_1,h_2)\) is carried on a cut by
\((Z,V)\mapsto(e^{2\pi ih_1\theta}Z,e^{2\pi ih_2\theta}V)\),
with inverse given by the two negative exponents.
The full Cox and normal maps below transport this loop
and its continuous Spin endpoint.
Put \(R=\log\rho/(2\pi i)\), let \(\Lambda\) be the
full logarithm of \(J\), and let
\(g=\log g_0/(2\pi i)\), with the fixed constants.
The exact norm and root equations give
\[
 3\Lambda=-\gamma+mv\delta-R\delta,
 \qquad 3g=-ns-2nR.
\]
Since \(m=3k\), the reindexed closing logarithm is
\begin{equation}
 nu-2n\Lambda+(2nkv+g)\delta
  =\frac{nK}{3}-\frac{ns}{3}\delta
  =\tau(v):=\frac n3\bigl(E+2mv\delta\bigr).
 \label{iv:k37:eq:12}
\end{equation}
This equation retains all nonconstant source and line
units through their full norm identity.

Choose the constant cube-root factor
\(c_*=e^{-4\pi i nk/3}\), and set
\(\widetilde C_r=c_*C_r\),
\(\alpha=-2nk/3\). On the cap it multiplies
\(b_{\rm cap}\) by the same \(c_*\).
Use the prescribed closed origin
\(\sigma(v)=nvE+nmv(v-1)\delta\). Direct subtraction
and summation give
\begin{equation}
 \sigma(v+1/3)-\sigma(v)=\tau(v)+\alpha\delta,
 \qquad
 \sum_{j=0}^2\bigl(\tau(v+j/3)+\alpha\delta\bigr)
      =nE+2nmv\delta.
 \label{iv:k37:eq:13}
\end{equation}
The three scalar parameter factors multiply to
\(r^{6nk}e^{2\pi i2nk}=r^{6nk}\), and \(c_*^3=1\).
Using \(g_0^3=h_0\rho^{-2n}\) and
\(J^3=B_0^{-1}\rho^{-1}\) gives
\begin{equation}
 \widetilde C_r\widetilde C_{\zeta_3r}
                 \widetilde C_{\zeta_3^2r}
       =h_0B_\lambda^{2n}.
 \label{iv:k37:eq:14}
\end{equation}
The suspension projection removes precisely the period
\(B_\lambda^{2n}\), leaving its prescribed closing
\(h_0\) with the cap square in \cref{iv:k37:eq:10}.

On the universal parameter plane use the inverse closing
\((v,x)\mapsto(v+1/3,\widetilde C_r^{-1}x)\).
Its third iterate is the inverse of the prescribed
one-turn closing. Quotient first by that iterate to
obtain the \(r\)-family, then by the induced order-three
deck. The family inverse is
\[
 (r',x')\longmapsto
       (\zeta_3^{-1}r',\widetilde C_{\zeta_3^{-1}r'}x').
\]
Nontrivial deck powers rotate \(r\ne0\), so the action
is free. The finite quotient is the proper holomorphic
family over \(w=r^3\), on the common contraction domain.

\item \textbf{The three seams and closed normal frame.}
\phantomsection\label{iv:k37:part:closed-seams}
For the torus exponential
\(\exp(z_1,z_2)=(e^{2\pi iz_1},e^{2\pi iz_2})\), put
\[
 F_t(v)=\exp(\sigma(v+t)-\sigma(v)),\qquad
 P_j(v)=F_{j/3}(v).
\]
The reciprocal factors give their inverses, and
\[
 F_t(v+j/3)P_j(v)=F_{j/3+t}(v).
\]
Thus every shorter cut \(0\le t\le1/3\) and its
source, line and cap seam identify with the corresponding
part of the whole cut \(0\le t\le1\).
Express \(F_t(v)\) in the original torus coordinates as
\((Z,V)\mapsto(fZ,f\upsilon V)\).
Thus \((f,\upsilon)=(F_{t,1},F_{t,2}/F_{t,1})\),
with inverse \(F_t=(f,f\upsilon)\).
The torus-map inverse is
\((Z',V')\mapsto(f^{-1}Z',(f\upsilon)^{-1}V')\).
The two positive-fan normal-chart factors are
\[
 (f,(f\upsilon)^{-1},\upsilon),\qquad
 (f^{-1},\upsilon^{-1},f\upsilon).
\]
Its full Cox map and inverse are
\[
 \begin{split}
 (a_0,a_1,c_0,c_1)&\longmapsto
       (a_0,fa_1,(f\upsilon)^{-1}c_0,\upsilon c_1),\\
 (a_0',a_1',c_0',c_1')&\longmapsto
       (a_0',f^{-1}a_1',f\upsilon c_0',\upsilon^{-1}c_1').
 \end{split}
\]
These preserve \(q\), the physical circle, both vertex
charts and every period multiplier. On any selected fan,
the same torus coefficient acts on each of its monomial
characters, with its reciprocal inverse.

The canonical interior cut and this origin product have
logarithmic difference
\[
 -nm(\theta^2+\theta)\delta,\qquad 0\le\theta\le1.
\]
Its exponential is one at both endpoints. Its complete
physical-circle action extends over the line and Hopf cap
and is the identity on the orbit normal three-plane.
Use the common endpoint relation to flatten the cuts on
their protected collars. The remaining ratios have
logarithms zero on the endpoint collars; multiplying those
logarithms by the same cutoff, with the negative logarithm
for the inverse, carries every coefficient and jet.
These are the relative seam maps of
the paragraph \hyperref[iv:k76:part:shorter-loop]{\emph{The shorter endpoint and its three seams}} of \cref{night:P3K.76}.

For the normal transport use the positive-fan charts and
quaternion of \cref{iv:k34:part:positive-normal} of \cref{iv:correction:P3K.34}:
\[
 q_H=(1+jZ)(A+j\overline B)
       =(Z^{-1}+j)(A'+j\overline{B'}),\qquad
 (A',B',Z')=(ZA,ZB,Z^{-1}).
\]
A bounded unit map
\((Z,A,B)\mapsto(aZ,b_1^{-1}A,(b_1/a)B)\)
has inverse
\((Z',A',B')\mapsto(a^{-1}Z',b_1A',(a/b_1)B')\).
For its unitary phases, put \(p=b_1^{-1}\),
\(q_1=b_1/a\) and choose continuous roots
\(L^2=pq_1\), \(R^2=p/q_1\), \(LR=p\).
Choose them on the whole cut, then restrict to the
three shorter cuts, retaining every Spin endpoint.
Then \(q_H\mapsto Lq_HR\), with inverse
\(L^{-1}q_H'R^{-1}\). Its Hopf normal map is
\(\eta\mapsto L\eta\overline L\), independent of the
fixed-sphere point, and extends by the same formula over
its three-disc. Carry positive moduli by
\(a_t=(a/|a|)|a|^t\), \(b_t=(b_1/|b_1|)|b_1|^t\),
\(0\le t\le1\),
using these coefficients and their reciprocals in both
charts. This keeps both normal references and every
higher unit; the higher \(q\)-terms have zero normal
linear part because \(q=ZAB\).
The constant correction is a right complex scalar on
\(q_H\), so it fixes \(q_Hi\overline{q_H}\).

The decreasing \(K\) coordinate is reflected at both
reference frames. Put \(\omega=(|B|^2-|A|^2)/2\).
In the coordinates
\((\operatorname{Re}(AB),\operatorname{Im}(AB),-\omega)\),
the remaining comparison is a positive triangular matrix
\[
 Q=\begin{pmatrix}1&0&0\\0&1&0\\a_1&a_2&c\end{pmatrix},
 \quad
 Q^{-1}=\begin{pmatrix}1&0&0\\0&1&0\\-a_1/c&-a_2/c&1/c\end{pmatrix},
 \quad c>0.
\]
For each norm sign, apply
\(T_{-n}=\operatorname{diag}(1,1,-n)\) to both frames.
Then \(T_{-n}^{-1}T_{-n}Q=Q\).
These maps, their three-disc extensions and their Spin
endpoints are transported by the same full seam identity.
The closed normal product of the \(r\)-family is
therefore the degree-three pullback of this \(w\)-product.

\item \textbf{The integral period primitive and return.}
\phantomsection\label{iv:k37:part:integer-return}
In the ordered cohomology basis of
\SeriesRef{night:P3F.26}, the matrices are
\[
\begin{gathered}
 T_A=\begin{pmatrix}1&-3&-3&-1\\0&-2&-3&-1\\0&1&1&0\\0&0&0&1\end{pmatrix},\quad
 T_B=\begin{pmatrix}1&0&0&0\\0&1&1&0\\0&-1&0&0\\0&0&0&1\end{pmatrix},\\
 T_C=\begin{pmatrix}1&0&3&1\\0&1&2&1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\end{gathered}
\]
Set \(A=T_A^{-t}\), \(B=T_B^{-t}\), \(C=T_C^{-t}\).
In the dual homology order \((e_\gamma,e_u,e_w,\delta)\),
the Tate coordinate is \(u_{\rm Tate}=-e_u\), with
the same sign change as inverse. Thus
\(K=2e_\gamma-3e_u\), and multiplication gives
\[
 (A-I)K=-3e_w-\delta,\quad
 (B-I)K=3e_u+3e_w,\quad (C-I)K=\delta.
\]
The complete one-step cochain is
\[
 p=\frac{-n\delta-n(A-I)K}{3}=ne_w,\qquad
 q=-\frac{n(B-I)K}{3}=-n(e_u+e_w).
\]
It obeys
\[
 p+Aq=0,\quad q=(B-I)(ne_u),\quad
 k(1+A+A^2)p=-nk\delta,
\]
and \(-n\delta-3p=n(A-I)K\),
\(-3q=n(B-I)K\). This is the integral period primitive
for the line and cap maps constructed above.

The oriented mapping-torus covering preserves the circle
action, meridian-one line, stable tangent bundle, normal
frame and prescribed spin structures. The chartwise
maps and their derivatives identify these with their
degree-three pullbacks. Its positive parameter map is
\(w=r^3\), so the fundamental class maps to three
times the target class. The full-period values in
\cref{iv:k34:part:physical-pair} of \cref{night:P3K.34} therefore give
\[
 3k_{\rm Jin}=-6k,\qquad3\ell_{\rm Jin}=-24k.
\]
The inverse-line and quaternionic cap maps of
\cref{night:P3K.68} give the physical pair \((2k,8k)\)
and index zero. Their native inverse is \((2k,0)\),
proving \cref{iv:k37:eq:2}.

For the directed negative-to-positive comparison, write
\(f_1,f_2\) for its two full nonzero unit coefficients.
The Cox seam is
\(((f_1f_2)^{-1}z_0,z_4,f_1z_1,f_2z_2)\), with reciprocal
inverse. The common-link map and inverse are
\[
 (y,q_H)\longmapsto(q_H^{-1}yq_H,q_H),\qquad
 (y',q_H')\longmapsto(q_H'y'(q_H')^{-1},q_H').
\]
The relative conjugation of
\cref{iv:k74:eq:os49-flop} sends native exponents
\((\mu,\nu,s)\mapsto(-\nu,\mu+2\nu,s+\nu)\),
where \(\nu\) is the native right exponent.
Its inverse sends \((\mu',\nu',s')\) to
\((\nu'+2\mu',-\mu',s'+\mu')\).
For the shorter pair \((-k,k)\) the directed central
increment is \(k\), so the negative class is \(-k\).
This retains both primitive norm signs and the full
fixed-character map of \cref{night:P3K.65}.
The complete coefficient and prism maps of
\cref{night:P3K.77} apply with \(N=k\).

For this ordered-fan application, the period and parameter
coordinates of \cref{iv:k77:eq:OF.5,iv:k77:eq:OF.6} are
carried from the bounded-period coordinates in part~4 by
\[
 (u,\gamma,F(q),C(q),s,v,E,n,k)
 \longmapsto
 (\varphi,\psi,p,c,\vartheta,\varpi,\Lambda,\nu,N)
 =(u,\gamma,F(q),C(q),s,v,E,n,k).
\]
The inverse recovers the nine entries in the same order.
Thus its period generators are exactly
\(H=-u-\gamma\) and \(K=3u+2\gamma\), with inverse
\(u=2H+K\), \(\gamma=-3H-K\), including every
bounded unit in both columns.

Write \(b\) for the coefficient called \(g_0\) in
\cref{iv:k77:eq:OF.7}, and \(T\) for the bounded
closing logarithm in \cref{iv:k77:eq:OF.8}. Their complete
coefficient correspondence and its inverse are
\[
 \begin{aligned}
 R&=J,&\chi&=\rho,&b&=c_*g_0,&T&=\tau+\alpha\delta,\\
 J&=R,&\rho&=\chi,&g_0&=c_*^{-1}b,&\tau&=T-\alpha\delta.
 \end{aligned}
\]
Here \(c_*^3=1\), so \(b^3=q^{-n}\chi^{-2n}\),
and the whole endpoint and its reciprocal are
\[
 r^{2nk}bR^{-2n}=\widetilde C_r,\qquad
 R^{2n}b^{-1}r^{-2nk}=\widetilde C_r^{-1}.
\]
The coefficient at the inverse is evaluated at the recovered
source point, as in \cref{iv:k37:eq:source-inverse}.
The same factor \(c_*\) multiplies the invariant cap
coefficient in \cref{iv:k37:eq:10}; its reciprocal multiplies
the inverse. These equations identify the source, root,
finite-character and cap squares, and \(T\) gives exactly
the three successive seam products in \cref{iv:k37:eq:13}.
The character maps \((Z,V)\mapsto(Z,V)^{P^{-1}}\) of
\cref{iv:k77:eq:OF.9}, with inverse exponent matrix \(P\),
carry these same coefficient identities and reciprocal maps
to each signed unimodular basis. Consequently the integer
seed in \cref{iv:k77:eq:OF.1}, evaluated at \(N=k\) and
the vertical basis \(T_h\), gives
\[
 A(T_h)=-k(h-1)^2\pmod{28},\qquad h\in\mathbb Z.
\]
In particular \(h=0\) gives \(-k\), \(h=1\) gives
zero, and \(k=1,h=0\) gives \(27\).
\end{enumerate}
\end{proof}

\begin{theorem}[The selected-cusp fixed-edge flop]\hypertarget{tag-02UL}{}\label{night:P3K.40}
\StatementRecord{night:P3K.40}{false}{02UL}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.68}}
\hypertarget{tag-01UF}{}\label{iv:correction:P3K.40}
\StatementRecord{iv:correction:P3K.40}{proved}{01UF}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.40}}
Use either selected-cusp source family of
\cref{night:P3F.54,night:P3F.56}, with fixed sufficiently small
nonzero scalar, its \(III^*\) cap, the unmodified coalescing
finite-node pair, and the initial physical-\(\delta\)-edge fan. Its parameter is one
positive \(\rho\)-loop with \(a(u)=\rho^2\), the twofold
marked closure of the selected source puncture. Flop that fixed edge
in the periodic cusp completion, carrying its source, line,
cap and ordinary-annulus maps. The positive return of the resulting
family has oriented homotopy-sphere class
\[
                 [\Sigma_{\Phi,\mathrm{flop}}]
                     = -7=21\quad\hbox{in }\mathbb Z/28.
\]
The initial physical class is \(-1\), and the native right
coordinate is \(-6\). The initial family has first-resolution
relative return \(L^mR^{-6}\mathcal C^{-1}\), with
\(m\in\mathbb Z\) and the central exponent in \(\mathbb Z/28\).
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The physical line and cap maps.}
The meridian-one graph line is \(U=M^{-1}\): the fibre map
\(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\), with the
Hermitian form linear in its second argument, satisfies
\(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\).
In a nonzero line frame the same map and inverse are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\xi e^*)=\xi^{-1}e.
\]
They agree with the reciprocal dual-frame transition on overlaps.
Its \(SU(2)\)-equivariant spinor extension and inverse are
\[
 Q(a,b)=(\overline b,-\overline a),\qquad Q^{-1}=-Q.
\]
The first-to-second cap maps in \cref{night:P3K.68} give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\); cancelling the opposite
product collars gives \(A_M=-A_U\). We use the
intermediate meridian-one number \(A_U=(4k_U-\ell_U)/24\)
and its physical return \(A_M=-A_U\) throughout this calculation.

\paragraph{The source product.}\label{iv:k40:part:source-product}

Write the trace of the fixed curve, over a small punctured rho-disc, as
\(F=\mathbf P^1_s\times D_\rho^*\). Its two distinguished sections are
\(D_+=\{s=\rho\}\) and \(D_-=\{s=-\rho\}\). The literal ordered
coordinate and inverse are
\begin{equation}
 Z=\frac{s-\rho}{s+\rho},\qquad
 s=\rho\frac{1+Z}{1-Z}.                                      
\label{iv:k40:eq:SF.1}
\end{equation}
The corresponding homogeneous matrix and inverse are
\[
 A_\rho=\begin{pmatrix}1&-\rho\\1&\rho\end{pmatrix},\qquad
 A_\rho^{-1}=\frac1{2\rho}
              \begin{pmatrix}\rho&\rho\\-1&1\end{pmatrix}.
\]
They give the displayed inverse maps on the full projective line.
The determinant of \(A_\rho\) is \(2\rho\), so
it has no zero on this base. In particular it is single-valued after
one rho turn, and retains the two ordered endpoint sections.

The relative small-resolution charts used in \cref{night:P3F.56} have normal
coordinates \(c_0,c_1\), with the overlap
\begin{equation}
             c_i'=Zc_i,\qquad i=0,1,                       
\label{iv:k40:eq:SF.2}
\end{equation}
and physical delta weights \((-1,+1)\). The inverse overlap is \(c_i=Z^{-1}c_i'\).
These two reciprocal chart maps identify the normal bundle with
\(\mathcal O_{\mathbf P^1}(-1)^{\oplus2}\).
The \hyperref[iv:f56:part:normal-line]{Cartier and normal-line maps}
of \cref{night:P3F.56} conjugate the negative-weight coordinate
and transport its Hermitian metric. Their unitary transition is
\(\operatorname{diag}(\overline Z/|Z|,Z/|Z|)\), identifying the
spinor with \(\mathcal O(D_+)\oplus\mathcal O(-D_-)\).
In its Cartier frames \((s-\rho)^{-1},s+\rho\), multiplication
by \(Z\) trivializes the determinant; multiplication by
\(Z^{-1}\) is the inverse map in that determinant module.

The source chart and Tate parameter satisfy
\begin{equation}
 \xi\eta=q,\qquad
 \frac{q_T}{q}=-\frac{u(\rho)}{64\rho^6}+O(q).               
\label{iv:k40:eq:SF.3}
\end{equation}
Write the full base map as \(q_T=Q_\rho(q)=qv(\rho,q)\),
where \(v(\rho,0)=-u(\rho)/(64\rho^6)\).
Its inverse is the analytic map \(Q_\rho^{-1}\) on the same
smaller collar, since \(\partial_qQ_\rho(0)\ne0\).
The ratio \(v(\rho,q)/v(\rho,0)\) lies in a disc about one
there and has a single-valued logarithm. Since \(u\) extends
to the nonzero value \(u_*\), its parameter winding is zero.
Thus the complete coefficient \(v\) has winding \(-6\)
on the positive \(\rho\)-circle.
Choose the source collar uniformly smaller than its distance from the
second moving critical value; then this coefficient is a
nonzero holomorphic function on the whole parameter annulus and
normal coordinate polydisc. Denote a full nonzero toric chart coefficient by \(u_{\rm ch}\).
On this representative it has the exact factorization
\begin{equation}
                    u_{\rm ch}=\rho^{e}\exp H,\qquad e\in\mathbb Z. 
\label{iv:k40:eq:SF.4}
\end{equation}
Indeed \(e\) is its integral winding on the rho generator; subtracting
\(e\,d\rho/\rho\) from \(du_{\rm ch}/u_{\rm ch}\) kills its only possible period,
and integration gives the single-valued holomorphic \(H\). This gives the factorization on the entire stated annulus.
The source coefficient has exponent \(-6\).

The source and line units in \cref{night:P3F.56} extend on the original source
polydisc. Their changes to the Tate cell use \eqref{iv:k40:eq:SF.3}, so the preceding
factorization is applied only after that exact coordinate change.
The period action has trivial stabilizer on an individual conifold
cell. We choose one representative of the cell containing the fixed
edge and transport its charts to all translates. Thus \eqref{iv:k40:eq:SF.4} and its
chosen logarithm give the same maps on both resolution charts and
on their ordinary annulus. For \(0\le t\le1\), the coefficient path and its inverse are
\[
 u_{{\rm ch},t}=\rho^e\exp((1-t)H),\qquad
 u_{{\rm ch},t}^{-1}=\rho^{-e}\exp(-(1-t)H).
\]
Apply these reciprocal factors in both charts and in every translated
cell. They give a common equivariant isotopy, carrying the same
truncation collar and retaining the full integer power. These isotopies carry the source coordinate through the displayed
matrices \(A_\rho,A_\rho^{-1}\).

The linear normal maps extend over the whole compact fixed curve. Delta-equivariance preserves its
two distinct weight lines. After \eqref{iv:k40:eq:SF.1}--\eqref{iv:k40:eq:SF.2}, an automorphism of
either line is multiplication by a holomorphic function on
\(\mathbf P^1\), hence by a function of rho alone. Its integer winding
is still retained by \eqref{iv:k40:eq:SF.4}. For a chart map \(F\) preserving the zero section, set
\(\delta_\epsilon(s,c)=(s,\epsilon c)\). For \(\epsilon>0\),
\[
 F_\epsilon=\delta_\epsilon^{-1}F\delta_\epsilon,
 \qquad F_\epsilon^{-1}
   =\delta_\epsilon^{-1}F^{-1}\delta_\epsilon.
\]
Their Taylor expansions extend to \(\epsilon=0\) as the
source map on the zero section and its invertible normal derivative,
with the corresponding inverse derivative. On a smaller common tube
the maps stay invertible. Their time-dependent vector fields,
extended with a collar cutoff, give the relative ambient isotopy;
the inverse flow uses the reversed time path. This carries the
full outer gluing and its prescribed initial normal frame.

\paragraph{The common boundary map.}\label{iv:k40:part:common-boundary}

Apply \cref{iv:lemma:cox-hopf-action} to the common conifold
link supplied by these two source resolutions. Its auxiliary
circle is \((a,c)\sim(e^{i\phi}a,e^{-i\phi}c)\), with
\(a,c\in S^3\subset\mathbb C^2\). In the coordinates of
\cref{iv:k40:eq:SF.5}, its maps are
\[
 P_+[a,c]=(uiu^{-1},uv)=(h,q_H),\qquad
 P_-[a,c]=(v^{-1}iv,uv)=(k,q_H).
\]
The inverse maps are the two Hopf-chart formulas in
\cref{iv:cox:eq:hopf-inverses}: the first uses
\(u=u_h,\ v=u_h^{-1}q_H\), and the second uses
\(v=u_k^{-1},\ u=q_Hu_k\), followed by the explicit
complex-coordinate inverse there. These give the normal-sphere
products of the two source resolutions.

On the first source chart \eqref{iv:k40:eq:SF.5} is precisely \cref{night:P3F.56}'s retained map
\begin{equation}
              q_H=(1+jZ)(c_0+j\overline{c_1}),             
\label{iv:k40:eq:SF.6}
\end{equation}
with its common positive norm factor. In the second chart this is
\[
 q_H=(Z^{-1}+j)(c'_0+j\overline{c'_1}),\qquad c'_i=Zc_i.
\]
The inverse in either chart multiplies by the inverse of its nonzero
left quaternion and reads the two complex coefficients. The
reciprocal positive norm factor is included in this inverse.
The same factors extend across both charts in both resolutions. Thus the local identification in this proof is
the one in the proved trace comparison, including its normal frame.

In these products the comparison and its inverse are precisely
\(\tau\) and \(\tau^{-1}\) of \cref{iv:k40:eq:SF.7}.
Both maps are independent of \(\rho\). To apply the family
action, take the integer powers of
\cref{iv:k40:eq:SF.4} in their four Cox coordinates. Write
their integer lift as \((A_0,A_1,C_0,C_1)\) and put
\(S=A_0+A_1+C_0+C_1\). The quotient-lattice maps in
\cref{iv:lemma:cox-hopf-action} specify this lift and its
auxiliary-circle ambiguity.

The first and second product actions are the full maps in
\cref{iv:k40:eq:SF.8}, including respectively
\(a_\theta e^{hS\theta/2}q_Hb_\theta\) and
\(a_\theta q_He^{kS\theta/2}b_\theta\).
Their inverses are given in \cref{iv:cox:eq:action-inverses}, with
\(h=a_\theta^{-1}h'a_\theta\) or
\(k=b_\theta k'b_\theta^{-1}\) recovered first.
Thus the equivariance and all-jet periodicity of the cited
lemma apply with every source winding included.

For clarity, let \(B_1(\rho)\), \(B_2(\rho)\) be the two
original normal-sphere boundaries. Let
\(\Phi_{\rho,t}:B_1(\rho)\to S^2\times S^3\) and
\(\Psi_{\rho,t}:B_2(\rho)\to S^2\times S^3\) be the
complete product arrows just constructed: the source and
Cartier chart maps, the common coefficient path with its
transported metric and positive norm factors, and \(P_+\)
or \(P_-\), in that order. Their inverses reverse that order
and use the displayed reciprocal coefficients at the recovered
source point. The comparison in the original boundaries is
\[
 \Psi_{\rho,t}^{-1}\tau\Phi_{\rho,t},\qquad
 \bigl(\Psi_{\rho,t}^{-1}\tau\Phi_{\rho,t}\bigr)^{-1}
       =\Phi_{\rho,t}^{-1}\tau^{-1}\Psi_{\rho,t}.
\]
Here \(0\le t\le1\) is the coefficient isotopy already
defined in the source product. The same arrows transport its
ordinary-annulus and cap attachments, with their stated inverses.

Formula \eqref{iv:k40:eq:SF.8} consequently retains all integer windings from
\eqref{iv:k40:eq:SF.3}--\eqref{iv:k40:eq:SF.4}, including the sixth source scaling. The same comparison holds throughout the common unit isotopy
in \hyperref[iv:k40:part:source-product]{the source product};
it carries the initial and final ordinary-annulus maps together.

Choose the closed product connection just described on the fixed
curve tube and equivariant connections on its complement; an
invariant partition of unity patches them while retaining the fixed
collar. The resulting physical return is the identity near that
curve. The same choice in the flopped family gives the identical
common-exterior return, conjugated only by the extension of \eqref{iv:k40:eq:SF.7},
\begin{equation}
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).                         
\label{iv:k40:eq:SF.9}
\end{equation}
It is smooth at \(y=0\). The first and second normal conventions,
their complex orientations and their physical Hopf circle are exactly
those in \cref{night:P3K.23}. This verifies the family/framing hypothesis required
for that statement, for the source loop itself.

\paragraph{The relative integer and flopped class.}\label{iv:k40:part:relative-integer}

Write the first relative return in the proved relative group
as \(L^mR^n\mathcal C^s\), using \cref{night:P3K.23}'s maps
\[
 L(y,q_H)=(y,\zeta(y)q_H),\qquad
 R(y,q_H)=(y,q_H\zeta(y)),
\]
and its positively oriented central generator \(\mathcal C\).
Here \(m,n\in\mathbb Z\) and \(s\in\mathbb Z/28\).
The central coordinate is the oriented closed six-sphere return,
so the explicit physical transfer of \cref{night:P3K.68} gives \(s=-1\pmod {28}\).

Use the \hyperref[iv:k23:part:marked-hopf-clutch]{marked Hopf calculation}
to determine \(n\).
The first quaternion normal product has physical circle
\(q_H\mapsto q_He^{-i\theta}\), so the exact Hopf quotient has
orientation \(S^2_z\times S^3_y\). Write its meridian-one pair as \((k,\ell)=(k_U,\ell_U)\).
Its relative variation is \(-k_U\). The generator \(L\) has quotient
characteristic pair \((-1,-4)\), computed from its adjoint clutch
with \(p_1=-4\). Removing its variation therefore changes the
characteristic pair to \((0,\ell-4k)\). The remaining free relative
map is \((LR^{-1})^b\). On its fixed three-sphere its normal clutch
is \(\operatorname{Ad}_{\zeta^b}\), hence its Pontryagin evaluation
is \(-4b\). The integral Gysin pullback is injective on the relevant
fourth cohomology and the marked cycle evaluates to one.
Consequently, in these same products,
\begin{equation}
           \ell-4k=-4b,
           b=6\frac{4k-\ell}{24},\qquad
           n=-b=-6A_U.                                    
\label{iv:k40:eq:SF.10}
\end{equation}
The source product and common boundary maps above give precisely
the family and normal marking of \cref{night:P3K.23}.
Here \(k,\ell\) are its meridian-one characteristic pair. Since the source loop has
\(A_U=1\) in the dual-line computation of \cref{night:P3F.56}, it gives \(n=-6\).

The literal conjugation in \eqref{iv:k40:eq:SF.9} is
\begin{equation}
 T(L^mR^n\mathcal C^s)T^{-1}
       =L^{-n}R^{m+2n}\mathcal C^{s+n}.                   
\label{iv:k40:eq:SF.11}
\end{equation}
It follows that the positive source-loop return after its
first fixed-edge flop has class
\begin{equation}
                          -1-6=-7=21\pmod {28}.           
\label{iv:k40:eq:SF.12}
\end{equation}
The inverse integer map is
\[
 (m',n',s')\longmapsto(n'+2m',-m',s'+m'),
\]
with the central coordinate modulo \(28\). It recovers the original
source-loop coordinates \((m,-6,-1)\).

The transported complex first-resolution reset of \cref{night:P3K.31} changes the
relative pair to \((m-12,6)\), while retaining the same central class
\(-7\). The reset is \((y,q_H)\mapsto(Jy,Jq_H)\), where
\(J(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3\).
It is its own inverse; the two real reflections give total
orientation sign \(+1\). Its full conjugation exchanges \(L\)
and \(R\) and fixes \(\mathcal C\), as proved in
\hyperref[iv:k31:part:complex-reset]{the complex reset}.
The composite of the flop with this reset has coordinate map
\((m,n,s)\mapsto(m+2n,-n,s+n)\); it recovers \((m,-6,-1)\) on a second application.

\end{proof}

\begin{theorem}[Returns of marked fixed-source cap loops]\hypertarget{tag-02UM}{}\label{night:P3K.41}
\StatementRecord{night:P3K.41}{false}{02UM}{\SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.42}, \SeriesRef{night:P3F.43}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3F.45}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3F.47}, \SeriesRef{night:P3F.48}, \SeriesRef{night:P3F.49}, \SeriesRef{night:P3F.51}, \SeriesRef{night:P3K.15}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P5.5}; \cite[Remark~8.3, pp.~22--23]{Engel2026}}
\hypertarget{tag-01UG}{}\label{iv:correction:P3K.41}
\StatementRecord{iv:correction:P3K.41}{proved}{01UG}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.41}}

Fix a marked rational elliptic source with Mordell--Weil
group \(\mathbb ZG\) in the whole-zero selected \(I_1\)
sphere catalogue of \cref{night:P3F.53}. Fix its source
line, suspension translation \(Q=bG\), logarithmic sites,
root orders \(m_i\), signed norms \(n_i\), finite line
characters and ordered periodic index-one fan \(P\).
The marked cap data include the full annular maps.
The affine source maps and line units vary in the
domains of \cref{night:P3F.44,night:P3F.49}, with their
linear source and lattice marking fixed. Put
\[
 M=\prod_i m_i,\qquad b\mid M,\qquad
 \sum_i\frac{n_i}{m_i}=\frac{\varepsilon}{M},
 \qquad\varepsilon\in\{1,-1\},
\]
including the order-one and framing charts in the norm sum.

Physical multiplication on the source line identifies
\(\mathbb C^*\) with the group of global extending fibrewise
translations. Every closed fixed-scalar loop of the marked
cap data is a smooth product sphere family. For a closed
marked loop with scalar winding \(\ell\), there is an integer
\(N\) such that
\[
 \ell=NM/b.
\]
Its physical return is isotopic to the signed \(N\)-fold
iterate of the shorter scalar return of
\cref{night:P3K.35}, whose parameter is
\(\lambda=w^{M/b}\). With the full endpoint and fan
calculation of \cref{night:P3K.73}, its oriented class is
\[
 N A_{\mathrm{short}}(P)\pmod{28}.
\]
For the primitive OS45 reference fan \(T_0\), the loop with
\(N=1\) has class three.

\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par

\phantomsection\label{iv:k41:part:lie-sheaf}
\paragraph{The translation sheaf and its component kernel.}

Let \(B\) be the orbifold \(\mathbf P^1\) with the cap orders. Its selected \(I_1\)
point is ordinary. Let \(A\) be the sheaf of fibrewise translations of the
compactified suspension that extend on its root and cusp charts.
All linear lattice maps are fixed. For Engel's family, physical line scaling gives its connected
automorphism group, as described in \cite[Remark~8.3, pp.~22--23]{Engel2026}.
The full global group in the present marked cap construction is
computed by the source lift and the valuation argument below.
The physical delta field gives an
exact sequence of orbifold holomorphic vector bundles

\begin{equation}
0\longrightarrow\mathcal O_B\delta\longrightarrow V
       \longrightarrow L\longrightarrow0.
 \label{iv:k41:eq:CP.1}
\end{equation}

The quotient is the source translation Lie line. Its coarse extension follows from the root coordinates. In the
minimal Weierstrass substitution

\[
 q=z^m,\qquad x=z^{2k}X,\quad y=z^{3k}Y,
\]

the source relative differential is \(z^{-k}dX/(2Y)\). Its dual source
translation vector therefore maps to \(z^k\) times the root translation
vector. The latter has deck character \(\zeta_m^k\). An invariant holomorphic
section has the form \(z^k h(q)\) times that root vector, because \(0\leq k<m\).
Multiplication by \(z^k\) identifies original source Lie
sections with these invariant root sections. Its inverse divides by
\(z^k\) and descends the invariant coefficient \(h(q)\). The allowed \(k\) values are \(\lfloor3m/4\rfloor\), \(\lfloor2m/3\rfloor\),
\(\lfloor m/4\rfloor\), \(\lfloor m/3\rfloor\), \(\lfloor m/6\rfloor\), and \(k=1\) for the quadratic \(I_1^*\)
root. They are respectively the \(III^*,IV^*,III,IV,II\)
and \(I_1^*\) substitutions of
\cref{night:P3F.41,night:P3F.42,night:P3F.43,night:P3F.45,night:P3F.46,night:P3F.47,night:P3F.48,night:P3F.49}. Every one has
\(0\leq k<m\). The source and line maps of \cref{night:P3F.51}
intertwine this equality and the root character.

On the selected \(I_1\) the source vector is the logarithmic Tate vector,
which extends as the relative dualizing vector through the
toric charts. The quotient line in \cref{iv:k41:eq:CP.1} has the original coarse
extension \(\mathcal O(-1)\), since the source is rational with \(\chi(\mathcal O)=1\). The
physical delta line has coarse extension \(\mathcal O\). Taking finite invariants
is exact over \(\mathbb C\). Hence the coarse direct image of \(V\) is an extension
of \(\mathcal O(-1)\) by \(\mathcal O\), and the elementary two-chart Laurent calculation gives

\begin{equation}
H^1(B,V)=0.
 \label{iv:k41:eq:CP.2}
\end{equation}

Let \(\Phi_i\) be the component group of a reduced
root or uncapped source fibre. The components of its suspension
are indexed by
\(\Sigma_i=\Phi_i/\langle[Q]\rangle\).
The map sends a source component to the image of its punctured
line; its inverse takes any component over that image and its
\(Q\)-orbit. The covering identifies precisely these orbits.
For a translation \(\tau\), lift its value at the marked
origin as in \hyperref[iv:k41:part:local-lift]{the local lift}.
Its source point \(T\) defines
\(c_i(\tau)=[T]\bmod\langle[Q]\rangle\).
Changing the lift by \(B_\lambda^a\) changes \([T]\)
by \(-a[Q]\), so this class is well defined. Composition
adds the classes and inversion negates them. Define
\(\mathcal C\) to be the sheaf image of this component
action on the full root atlas and groupoid, and put
\(A^0=\ker(A\to\mathcal C)\).
The sheaf \(\mathcal C\) has finite stalks and is zero
on the regular base; its root-deck action is induced on \(\Phi_i\).

For a section of \(A^0\), its obtained source component
has \([T]=a[Q]\) for some integer \(a\).
Composing its lift with \(B_\lambda^a\) puts its central
point in the identity component, with the line coefficient of
that same composite. The additive or multiplicative
central source group has a logarithm there, and the nonzero
line coefficient has a local logarithm. A good elliptic root
uses its elliptic local logarithm. The inverse function theorem
for the relative exponential extends the chosen central
logarithm after shrinking the disc. At the selected \(I_1\),
the index-one toric period lattice gives the integral reindexing
of the chosen component; the two remaining multipliers are
units and have logarithms. The chosen logarithm is the
local inverse to the exponential; the group inverse of
\(\exp v\) is \(\exp(-v)\). Thus
\begin{equation}
\begin{gathered}
 0\longrightarrow A^0\longrightarrow A
       \longrightarrow\mathcal C\longrightarrow0,\\
 0\longrightarrow H\longrightarrow V\xrightarrow{\exp}A^0
       \longrightarrow0 .
 \end{gathered}
 \label{iv:k41:eq:CP.3}
\end{equation}
Here \(H\) is the extending integral period sheaf, with its
fixed marking. These are sequences on the atlas and its full
groupoid. A chosen atlas logarithm of a finite-invariant
translation can have an integral finite-group discrepancy;
that discrepancy remains in \(H\). Averaging is used for
the complex vector sheaf \(V\).

For example, at the quadratic \(I_1^*\) root the maps of
\cref{iv:k35:eq:12} give \(\Phi_i=\mathbb Z/2\) and
\([G]=1\). The catalogue indices are \(b=2,6\), hence
\([Q]=b[G]=0\) and \(\Sigma_i=\mathbb Z/2\).
The extending line lift of \(G\) on this root object has
component image \(1\). Its finite-root action belongs to
the same atlas groupoid.

\phantomsection\label{iv:k41:part:interval}\label{iv:correction:k41:part:comparison}
\paragraph{Parameter-dependent conjugacies and the torsor class.}

Work over a small simply connected external parameter
disc with reference point \(u_0\). The source and line
conjugations of \cref{night:P3F.44,night:P3F.49} include
their full inverses and transported annular maps. Choose the
same central component branch and finite line character as
the reference member. Their discrete values are constant in
this parameter disc. The central isogeny inverse at its chosen
preimage, the multiplicative square root and the finite
averaging correction are analytic after shrinking. The chosen
finite-kernel preimage determines the local branch.

Here is the quadratic branch in this scope. The source table
and root table in \hyperref[iv:f53:part:data]{the catalogue}
give \(m_i=2\), \(b=2\) or \(6\), and an odd other
effective order. The sphere equation in
\cref{iv:f53:eq:SC.1} gives odd \(n_i\). Choose
\(r,s\in\mathbb Z\) with \(rn_i+2s=1\), so \(r\)
is odd. The maps in \cref{night:P3K.15} are
\(H=A_i^rB_\lambda^s\), \(H^2=B_\lambda\) and
\(H^{n_i}=A_i\). On the root component group,
the linear deck is the identity and \([Q]=0\).
Writing \(A_i=t_R D_i\), the component actions of
\(A_i\) and \(H\) are both translation by \([R]\).
The sphere transitivity of \(H\) therefore gives
\([R]=1\), as for the constructed reference \(R_0\).
Consequently \(R-R_0\) lies in the identity component.
This is exactly the central domain in
\hyperref[iv:f49:part:central]{the quadratic conjugation}:
\(D_i\) acts there by inversion and the equation for
the central preimage is \(P^2=(R-R_0)_0\), with both
square-root choices allowed. The complete maps and inverses
are those of \cref{iv:f49:eq:4} and
\hyperref[iv:f49:part:line]{its line lift}. This also shows
why the component action of \(B_\lambda=H^2\) fixes both
root components while the cap branch is transitive.

The source conjugacy in these domains solves \((1-D)T=Z\).
At an order-one cap the norm equation is \(A=B_\lambda^n\),
so the reference source and line action already agrees;
take \(T=0\) and the identity comparison and inverse.
On a reduced \(II,III,IV\) root the solution is
\[
 T=-[m]^{-1}\sum_{j=0}^{m-1}jD^jZ,
\]
with the division branch of
\hyperref[iv:f44:part:section-solution]{the source-section construction}.
On a good root of order greater than one, the root table
gives a central deck derivative \(\epsilon_i\ne1\).
Choose a lift \(z_0\) of \(Z(0)\) to the central elliptic
Lie cover. The corresponding central preimage is
\([z_0/(1-\epsilon_i)]\) in the elliptic period quotient;
the same finite-sum formula solves the zero-central remainder.
The quadratic \(I_2\) branch is the square-root construction
above. On each root the full line map and its inverse are
\[
 \begin{aligned}
 U(P,z,V)&=(P+T(z),z,f(P,z)V),\\
 U^{-1}(P,z,V)&=(P-T(z),z,f(P-T(z),z)^{-1}V).
 \end{aligned}
\]
The coefficient \(f\) includes the base unit and the
Cartier evaluation factor of
the paragraph \hyperref[iv:f44:part:line-lift]{\emph{The extending line arrow and its inverse}} of \cref{night:P3F.44}, together with \cref{iv:f49:part:line} of \cref{night:P3F.49}; these maps
also carry the resolution centres and their inverse diagrams.

For a residual scalar \(c(z)\) of cyclic norm one, write
\(c(0)=\zeta_m^d\), put
\(h=\log(c/\zeta_m^d)\), and define
\((\mathcal Dg)(z)=g(\zeta_m^{-1}z)\). The full gauge is
\[
 \begin{gathered}
 a(z)=-\frac1m\sum_{j=0}^{m-1}j\mathcal D^jh(z),
 \qquad (1-\mathcal D)a=h,\\
 K=M_{e^{-a}}U^{-1},\qquad K^{-1}=UM_{e^a}.
 \end{gathered}
\]
Thus \(KAK^{-1}=\zeta_m^d A_0\) and
\(KB_\lambda K^{-1}=B_\lambda\), with the input and
output base evaluations of
the paragraph \hyperref[iv:f44:part:scalar-gauge]{\emph{The residual scalar and complete comparison}} of \cref{night:P3F.44}, together with \cref{iv:f49:part:phase} of \cref{night:P3F.49}.
For an ordinary-to-cap annular map \(F\), the transported
map is \(KF\), with inverse \(F^{-1}K^{-1}\).

At the cusp the fixed scalar and source line give the
same toric translation model. Let \(g_{\alpha\beta}(u)\)
be the comparison cocycle on the full \v{C}ech groupoid, including
the finite-root arrows, with fixed reference
\(g^0_{\alpha\beta}=g_{\alpha\beta}(u_0)\).
Its \(\mathcal C\)-cochain is locally constant in the
external parameter. The full relative arrows
\[
 d_{\alpha\beta}(u)=g_{\alpha\beta}(u)
                            (g^0_{\alpha\beta})^{-1},\qquad
 d_{\alpha\beta}(u)^{-1}=g^0_{\alpha\beta}
                            g_{\alpha\beta}(u)^{-1}
\]
therefore have zero component image. They form an \(A^0\)
total one-cocycle with the fixed reference groupoid action.
Choose its local atlas logarithms \(v_{\alpha\beta}(u)\)
continuously, with \(v_{\alpha\beta}(u_0)=0\), using
\cref{iv:k41:eq:CP.3}. Their total coboundary is an \(H\)-valued
two-cochain, including every finite-group term. Its integral
coefficients in the fixed period marking are continuous and
therefore locally constant in \(u\). They vanish at
\(u_0\), so the total coboundary is zero. Thus
\(v\) is a \(V\)-valued total one-cocycle. The component and finite-character cochains enter through
these full reference arrows before logarithms are taken.

\cref{iv:k41:eq:CP.2} gives a vector zero-cochain \(w\)
with \(v_{\alpha\beta}=w_\alpha-\rho_{\alpha\beta}
w_\beta\), where \(\rho_{\alpha\beta}\) is the
Lie transport of the reference arrow, including each finite
root action. The solution is analytic in the parameter:
the two-chart Laurent splitting for \(\mathcal O\) and
\(\mathcal O(-1)\) uses integrals over fixed compact
circles, and finite averaging preserves their parameter
dependence. The vector extension in \cref{iv:k41:eq:CP.1} splits by the same
calculation for \(H^1(\mathcal O(1))=0\).
The complete local comparison and inverse are
\[
 F_\alpha=\exp(-w_\alpha),\qquad
 F_\alpha^{-1}=\exp(w_\alpha).
\]
Since \(g_{\alpha\beta}=\exp(v_{\alpha\beta})
g^0_{\alpha\beta}\), substitution gives the full square
\[
 F_\alpha g_{\alpha\beta}(u)
       =g^0_{\alpha\beta}F_\beta .
\]
Taking inverses gives its inverse square. These translations extend on every chart and carry
the line coefficients, finite characters and annular and
cusp maps. They therefore glue to the global family map.

Consequently a fixed-scalar cap-data family is locally
isomorphic to its fixed reference suspension by these maps.
Continuing over an interval leaves a global section of
\(A\) at the endpoint; its obtained component and finite
kernel choices remain part of that endpoint. The next step
computes its complete group.

For a varying scalar \(\lambda(u)\), let the reference
family keep the initial cap and annular data fixed and vary
that scalar. Identify the given and reference charts at
\(u_0\). In the preceding cochain construction use the
reference arrows \(g^0_{\alpha\beta}(u)\) at this same
\(\lambda(u)\), and the complete relative maps
\[
 d_{\alpha\beta}(u)=g_{\alpha\beta}(u)
                       g^0_{\alpha\beta}(u)^{-1},\qquad
 d_{\alpha\beta}(u)^{-1}=g^0_{\alpha\beta}(u)
                       g_{\alpha\beta}(u)^{-1}.
\]
The component and finite-character data are fixed, and
\(d(u_0)=1\). The reference Lie transport is the prescribed
linear marking. Its integral period coefficients remain
locally constant in \(u\), so the logarithmic total
coboundary again vanishes by its zero value at \(u_0\).

Let \(K_i(v)\) be the full local comparison from
this reference cap to the constructed root cap with its
same fixed finite character at universal scalar parameter
\(v\). Both root actions are
\(e^{2\pi iM(v-v_0)n_i/m_i}\) times their actions at
\(v_0\). The initial \(K_i(v_0)\) is a line map and
commutes with this scalar, so its full source and line
coefficients give \(K_i(v)\) for every \(v\); the
domain and target carry their indicated parameter labels. It carries
an annular arrow \(F_i(v)\) to \(K_i(v)F_i(v)\), with inverse
\(F_i(v)^{-1}K_i(v)^{-1}\). The shorter map and inverse
in the reference cap are the typed composites
\[
 \begin{aligned}
 D_i^{\rm ref}(v)&=
 K_i(v+1/b)^{-1}D_i^{\rm std}(v)K_i(v),\\
 (D_i^{\rm ref}(v))^{-1}&=
 K_i(v)^{-1}(D_i^{\rm std}(v))^{-1}K_i(v+1/b).
 \end{aligned}
\]
Here \(D_i^{\rm std}\) is the full endpoint in
\cref{iv:k35:eq:14,iv:k35:eq:15}, including its
coefficient and \(L_i^\varepsilon\). On each annulus,
the fixed source translations and line units in \(K_i\)
commute with the ordinary endpoint: the
constant-automorphy calculation gives the same source sum
and product of scalar coefficients in either order.
Consequently the transported finite and annular endpoint
squares hold with these exact composites and their inverses.
The source map is \(L_i^\varepsilon\), including its
component-exchanging quadratic branch.
For that map the catalogue gives odd \(M/b\), and \(n_i\)
is odd, so
\(e^{2\pi iMn_i/(2b)}=-1=\chi_i^{-\varepsilon}\)
by \cref{iv:k35:eq:12}. This is its finite square
\(L_i^\varepsilon A_{i,v}L_i^{-\varepsilon}
=A_{i,v+1/b}\), with every fixed line character.
Thus the interval comparison and the shorter endpoint use
the same fixed cap data and their full endpoint arrows.

\phantomsection\label{iv:k41:part:local-lift}
\paragraph{The endpoint lift on the source and line.}

Put \(U=\mathbf P^1\setminus\{c\}\), where \(c\) is the selected
\(I_1\). We construct the local lift on every reduced root
and uncapped fibre. On such a root disc the suspension is
\begin{equation}
X'=N^\times/\langle B_\lambda\rangle .
 \label{iv:k41:eq:CP.3a}
\end{equation}
Here \(N\) is the multidegree-zero root line, and
\(B_\lambda\) is an invertible line map with strict uniform norm
contraction. The quotient map \(N^\times\to X'\) in \cref{iv:k41:eq:CP.3a} is an unramified regular covering of smooth
total spaces. The same description holds at every uncapped
fibre, since the only zero of the Hom section is at \(c\).

Choose a holomorphic nonzero vector \(v_O(z)\) in \(N|_O\), possible
on this disc. For an extending translation \(\tau\), the map
\(z\mapsto\tau([v_O(z)])\) is a holomorphic section of
\(X'\). Pulling the covering in \cref{iv:k41:eq:CP.3a} back to the simply connected
root disc gives a trivial covering; lifting this one section gives
a holomorphic map \(p(z)\in N^\times\). Its projection \(T(z)\)
to the source extends through \(z=0\). It meets the smooth locus
of the reduced central fibre: \([v_O(0)]\) is a regular point of
the map to the disc, a base-preserving automorphism preserves this
property, and the quotient covering is locally biholomorphic. For a good root the central fibre is smooth. For reduced
\(II,III,IV\) or \(I_n\), the regular locus of the map
is the smooth locus of the reduced fibre. The maps below
extend \(T\) on its obtained central component and carry
the chosen nonzero vector \(p\).

On the smooth source group the maps are
\(t_T(P,z)=(P+T(z),z)\) and
\(t_{-T}(P,z)=(P-T(z),z)\). On the reduced additive
and good roots, use the resolved graph maps in
\hyperref[iv:f44:part:section-solution]{the source extension
paragraph}: after removing common exceptional curves, a
remaining exceptional projection would give a vertical
\((-1)\)-curve on the relatively minimal source. The two
projections are therefore isomorphisms. Their composites
are the identity on the dense smooth fibres and hence on
the complete regular source. This extension carries every
component reached by \(T\).

For an uncapped \(I_d\), and for the quadratic root
\(I_2\), write the full Tate period as
\(q_T=z^d u(z)\), choose a holomorphic unit \(\kappa\)
with \(\kappa^d=u\), and put \(r=z\kappa(z)\).
This uses the identity \(q_T=r^d\) in the original
base coordinate \(z\). A representative of \(T\)
has multiplier \(r^\epsilon a(z)\), where
\(0\leq\epsilon<d\) is its component and \(a\)
is a nowhere-zero unit. In the infinite Tate charts put
\[
 X_j=Z/r^j,\qquad Y_j=r^{j+1}/Z,\qquad X_jY_j=r.
\]
Their overlap is
\((X_{j+1},Y_{j+1})=(Y_j^{-1},rY_j)\), with
inverse \((X_j,Y_j)=(rX_{j+1},X_{j+1}^{-1})\).
The translation and inverse are
\[
 \begin{aligned}
 (j,X_j,Y_j)&\longmapsto
       (j+\epsilon,aX_j,a^{-1}Y_j),\\
 (j',X_{j'},Y_{j'})&\longmapsto
       (j'-\epsilon,a^{-1}X_{j'},aY_{j'}).
 \end{aligned}
\]
They preserve \(X_jY_j=r\), agree on the displayed
overlaps, and commute with the period \(j\mapsto j+d\).
For another choice \(\kappa'=\zeta\kappa\),
\(\zeta^d=1\), the complete coordinate change is
\[
 r'=\zeta r,\quad
 X'_j=\zeta^{-j}X_j,\quad Y'_j=\zeta^{j+1}Y_j,\quad
 a'=\zeta^{-\epsilon}a.
\]
Its inverse uses \(\zeta^{-1}\). It gives
\(r'^\epsilon a'=r^\epsilon a\) and commutes with
the displayed translation and period maps.
The line period is
\(h:(Z,V)\mapsto(q_TZ,P_T(z)V)\).
Changing a representative by \(h^{-k}\) uses
\((Z,V)\mapsto(q_T^{-k}Z,P_T^{-k}V)\), with
inverse \(h^k\); both use the displayed line coefficient.
For the quadratic root, \(d=2\),
\(q_T=z^2u(z^2)\), and the two values of \(\epsilon\)
give both component-preserving and component-exchanging
maps with all units included.

Set \(\mathcal L=t_T^*N\otimes N^{-1}\).
The line \(N\) has multidegree zero, and
translation permutes the central components, so
\(\mathcal L\) has degree zero on each one. On a
generic fibre its full constant factors of automorphy
give a nonzero section. Proper direct image is therefore
torsion-free of rank one on the disc, hence free after
shrinking. Evaluate a generator to obtain \(\sigma\)
with a vertical divisor. The component matrix has
primitive kernel the whole reduced fibre: this is
\((0)\) for one component, the matrices in
\hyperref[iv:f44:part:line-lift]{the additive line argument},
and the cyclic intersection matrix for \(I_d\).
For \(I_2\) it is
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\)
with kernel \(\mathbb Z(1,1)\). In general the identity
\(x^tBx=-\sum_{i<j}(C_iC_j)(x_i-x_j)^2\)
and connectedness give that same primitive constant kernel.
Thus \(\operatorname{div}\sigma=kF\), where
\(F=\operatorname{div}z\), and \(z^{-k}\sigma\)
is nowhere zero. If its full coefficient in paired
Cartier frames is \(f(P,z)\), the line maps are
\[
 L_T(P,z,V)=(P+T(z),z,f(P,z)V),\qquad
 L_T^{-1}(P,z,V)=
 (P-T(z),z,f(P-T(z),z)^{-1}V).
\]
Both composites are the identity. The source and line
maps carry the given quotient/resolution and annular
diagrams by composition, with these same inverses.

There is exact commutation with the suspension, including its line
scalar. On a smooth generic source elliptic fibre write the
degree-zero line as
\[
 (\mathbf C\times\mathbf C^*)/\Lambda,\qquad
 (z,v)\sim(z+\omega,\chi(\omega)v).
\]
The constant factors of automorphy give a lift of a source
translation, \((z,v)\mapsto(z+t,av)\). Every other holomorphic
line lift of that translation differs by a nowhere-zero holomorphic
function on the compact elliptic curve, hence by a constant. Thus
any two such lifts commute. In particular \([L_T,B_\lambda]=1\)
on every generic fibre, and holomorphic extension gives equality
on the entire reduced/root chart. Compare \(L_T(v_O(z))\) with
the chosen lifted point \(p(z)\) in the same line over
\(T(z)\). Their ratio is a nowhere-zero holomorphic
base function \(c(z)\), defined by
\(p(z)=c(z)L_T(v_O(z))\). The marked lift and inverse
are therefore
\[
 \begin{aligned}
 \widetilde\tau(P,z,V)&=(P+T(z),z,c(z)f(P,z)V),\\
 \widetilde\tau^{-1}(P,z,V)&=
 (P-T(z),z,c(z)^{-1}f(P-T(z),z)^{-1}V).
 \end{aligned}
\]
These maps commute with \(B_\lambda\). The first sends
the chosen origin to \(p(z)\); its quotient and \(\tau\)
are translations with the same origin value on every regular
compact torus. They agree there and, by holomorphic extension,
on the entire root chart. The displayed inverse gives the
inverse quotient map on the same full chart. Put
\(L=\widetilde\tau=c(z)L_T\) for this matched lift in
the finite-root comparison below.

The lift is equivariant under the finite cap action. Pullback of
a base-preserving automorphism to the root cover is defined
by \((x,z)\mapsto(\tau x,z)\); it commutes with its deck action.
The two line-cover maps \(A_i L A_i^{-1}\) and \(L\) therefore
differ by \(B_\lambda^{j_i}\), where \(j_i\) is an integer constant
on the connected root disc. Iterating \(m_i\) times gives
\(B_\lambda^{m_i j_i}\). But \(A_i^{m_i}=B_\lambda^{n_i}\),
and commutation with \(B_\lambda\) makes this
iterate the identity. Strict contraction on the covering line forces
\(j_i=0\). Thus the matched lift commutes with the affine action on
its obtained component and full finite-character line.

The overlaps of these lifts differ by suspension powers and give
an integral one-cocycle on \(U\) with its finite orbifold points.
Its cohomology is zero. Explicitly the orbifold fundamental group
is the free product of the finite cyclic cap groups, and every
homomorphism from it to \(\mathbf Z\) is zero. Changing the local
lifts by the resulting integral powers of \(B_\lambda\) patches
them to one lift on \(U\). To see source descent explicitly,
write the cap source map as \(A_i=t_{R_i}D_i\), with
the given root deck \(D_i\). The commutation identity
\(t_TA_i=A_it_T\) gives
\(t_{T+R_i}D_i=t_{R_i+D_iT}D_i\), hence
\(D_iT=T\). This is the descent equality for the
original source section. On the common resolved source,
let \(J_i\) be the meromorphic Cartier comparison
from the root line to the pulled-back original line. In paired
Cartier frames write their corresponding meromorphic sections as
\(e_i=\gamma_{i,a}e_{i,a}\) and
\(\pi_i^*e=\gamma_{i,b}e_{i,b}\). Its coordinate map and inverse are
\[
 \begin{aligned}
 J_i(P,z_i,\xi_a)&=(P,z_i,
       \gamma_{i,b}\gamma_{i,a}^{-1}\xi_a),\\
 J_i^{-1}(P,z_i,\xi_b)&=(P,z_i,
       \gamma_{i,a}\gamma_{i,b}^{-1}\xi_b).
 \end{aligned}
\]
The full Cartier coefficients, including their units, occur in
these ratios. Its canonical root-deck arrow is
\[
 \widehat D_i=J_i^{-1}D_i^{\rm can}J_i,\qquad
 \widehat D_i^{-1}=J_i^{-1}(D_i^{\rm can})^{-1}J_i .
\]
All Cartier coefficients and their reciprocal evaluations
are included in these composites. Put
\(U_i=A_i\widehat D_i^{-1}\), with
\(U_i^{-1}=\widehat D_iA_i^{-1}\). This is a
base-preserving lift of \(t_{R_i}\) on every generic
compact source fibre. The full constant-automorphy
calculation gives \(LU_i=U_iL\) there, hence as
meromorphic maps. Combining this with \(LA_i=A_iL\)
and \(A_i=U_i\widehat D_i\) gives
\[
 L\widehat D_i=\widehat D_iL .
\]
Taking inverses gives the inverse square. Thus
\(J_iLJ_i^{-1}\) and \(J_iL^{-1}J_i^{-1}\)
descend to mutually inverse meromorphic maps of the original
line, including through its additive fibre. On overlaps
the full scalar ratio is a base function, because it is
constant on the compact smooth source elliptic fibre.

At the selected cusp, the two period maps in Tate and line coordinates
have the form
\begin{equation}
\begin{split}
 h:(Z,V)&\longmapsto(q_T Z,P_T(q)V),\\
 B_\lambda:(Z,V)&\longmapsto(Q_T(q)Z,
                              q\lambda C(q)V),
 \end{split}
 \label{iv:k41:eq:CP.3b}
\end{equation}
where \(q_T/q,P_T,Q_T,C\) are holomorphic units. The source
sections and the line divisor sections avoid the selected node;
this gives the asserted unit Tate coordinates. In the height-one
component lattice the period shifts of \cref{iv:k41:eq:CP.3b} are exactly
\((1,0)\) and \((0,1)\). These periods form the height-one component basis for the
selected whole-zero \(I_1\) with its index-one fan.

An extending translation on the toric covering sends its chosen
component to the component with a definite index \((r,s)\).
It induces the identity on the nearby marked lattice, hence commutes
with the component deck action. Compose its lift with
\(h^{-r}B_\lambda^{-s}\). It now preserves the chosen component
and each of its boundary strata. On the open torus times the base
its map and inverse are
\begin{equation}
\begin{aligned}
 (Z,V,q)&\longmapsto(a(q)Z,\beta(q)V,q),\\
 (Z,V,q)&\longmapsto(a(q)^{-1}Z,\beta(q)^{-1}V,q)
 \end{aligned}
 \label{iv:k41:eq:CP.3c}
\end{equation}
Evaluate it and its inverse at \((Z,V)=(1,1)\). Since both preserve
the open central torus, \(a\) and \(\beta\) are holomorphic units
at zero. This gives the bounded unit multipliers for the map and its
inverse. Conversely \cref{iv:k41:eq:CP.3c} extends in
every toric chart. The original lift and its inverse are
\[
 \begin{aligned}
 (Z,V)&\longmapsto
 (q_T^rQ_T^s a\,Z,\ P_T^r(q\lambda C)^s \beta\,V),\\
 (Z,V)&\longmapsto
 (q_T^{-r}Q_T^{-s}a^{-1}Z,\
              P_T^{-r}(q\lambda C)^{-s}\beta^{-1}V).
 \end{aligned}
\]
All coefficients are evaluated at the unchanged base point
\(q\). Their two products are the identity, including
the full elliptic period line coefficient \(P_T\).

Its source Tate coordinate is \(q_T^r Q_T^s a(q)\). Dividing by
the elliptic period \(q_T^r\) leaves the same source point
and a holomorphic unit, so the source section extends through the
smooth N\'eron group at the selected \(I_1\). Its line multiplier is
\(P_T^r(q\lambda C)^s \beta(q)\); the first factor is a unit and
its exact q-order is s. The source period reindexing therefore preserves this line
order. The global source section has meromorphic
Weierstrass coordinates on \(\mathbf P^1\), which are rational
functions. The marked source has Mordell--Weil group
\(\mathbb ZG\), so the section is \(pG\) for an integer \(p\).
These cusp orders enter \eqref{iv:k41:eq:CP.6}, where \(j=-s\).

\paragraph{The global valuation and scalar group.}
\phantomsection\label{iv:k41:part:global-endpoint}
Let \(U_G=U\) be the meromorphic source lift in
\cref{iv:k35:eq:chord-lift-inverse}. Write its full coefficient
as \(U_G(P,\xi)=(P+G,f_G(P)\xi)\). In the rational section
frame there, \(f_G=f^{-1}\); the displayed Cartier frame
maps give its coefficients at every zero and pole.
For all \(p\in\mathbb Z\), define
\[
 F_0(P)=1,\qquad
 F_{p+1}(P)=f_G(P+pG)F_p(P).
\]
This recurrence determines the negative indices by division.
It gives
\(F_{p+r}(P)=F_r(P+pG)F_p(P)\) and
\(F_{-p}(P+pG)F_p(P)=1\).
The full lift of the global endpoint and its inverse are
\[
\begin{aligned}
 (P,\xi)&\longmapsto(P+pG,h(t)F_p(P)\xi),\\
 (P',\xi')&\longmapsto
 (P'-pG,h(t)^{-1}F_p(P'-pG)^{-1}\xi').
\end{aligned}
\]
Here \(h\) is a nonzero rational base function. Source
translation fixes \(t\), so these compositions are the identity
in the rational and Cartier frames.

The rational norm ratio is
\begin{equation}
 \rho=B_0^{-1}/U_G^b.
 \label{iv:k41:eq:CP.4}
\end{equation}
On root chart \(i\), the
\hyperref[iv:k35:part:rational-endpoint]{root correspondence}
is
\[
 U_G=z_i^{e_i}h_i(z_i)L_i,\qquad
 \chi_i=\zeta_{m_i}^{e_i},\qquad
 h_i(\zeta_{m_i}z_i)=h_i(z_i).
\]
The map \(L_i\) extends invertibly in its Cartier modules,
and \(h_i\) is a nonzero holomorphic unit. The inverse is
\(L_i^{-1}h_i^{-1}z_i^{-e_i}\). At an uncapped fibre the
same correspondence has \(m_i=1\); at the selected cusp
write \(e_c=\operatorname{ord}_cU_G\).
Let \(t_i(z_i)\) be this fixed root-to-base map, so its
local base coordinate satisfies \(q_i(t_i(z_i))=z_i^{m_i}\).
The complete norm orders in \cref{iv:k35:eq:8,iv:k35:eq:13}
are
\[
 \operatorname{ord}_i\rho=-be_i/m_i,\qquad
 \operatorname{ord}_c\rho=-1-be_c.
\]
Their sum is zero, hence
\begin{equation}
 e_c+\sum_{i\ne c}e_i/m_i=-1/b.
 \label{iv:k41:eq:CP.5}
\end{equation}
The endpoint's full root coefficient is
\(h(t_i(z_i))z_i^{pe_i}h_i(z_i)^p\), multiplying
\(L_i^p\); its inverse uses \(L_i^{-p}\) and the reciprocal
coefficient. Invertibility on every root and ordinary fibre gives
\(m_i\operatorname{ord}_i h+pe_i=0\).
In particular \(m_i\mid pe_i\), so
\(\chi_i^{-p}=1\). The coefficient is root-invariant and
the same lift commutes with the finite cap action, including its
fixed line character.

At the selected cusp, the
\hyperref[iv:k41:part:local-lift]{component reindexing}
has full source multiplier \(q_T^rQ_T^s a(q)\) and full
line multiplier \(P_T^r(q\lambda C)^s\beta(q)\), with
\(a,\beta,P_T,Q_T,C\) nonzero units and \(q_T/q\) a unit.
Dividing by the elliptic period \(q_T^r\) fixes the source
point and changes the line by the reciprocal unit \(P_T^{-r}\).
The line order is therefore \(s\). Put \(j=-s\);
composition with \(B_\lambda^j\) removes that order and
has source translation \(-jbG\). Thus
\begin{equation}
 \operatorname{ord}_c h+pe_c=-j.
 \label{iv:k41:eq:CP.6}
\end{equation}
The degree-zero divisor of \(h\) and
\cref{iv:k41:eq:CP.5} give
\[
 0=-p\left(e_c+\sum_{i\ne c}e_i/m_i\right)-j
   =p/b-j.
\]
Consequently \(p=bj\). The root and cusp orders now give
\(\operatorname{div}h=\operatorname{div}\rho^j\), so
\(h=c\rho^j\) for \(c\in\mathbb C^*\), and
\[
 hU_G^{bj}=cB_0^{-j}.
\]
On the suspension quotient \(B_\lambda=\lambda B_0\),
this is physical multiplication by \(c\lambda^j\), with
inverse multiplication by \((c\lambda^j)^{-1}\).

This scalar is independent of the line-cover representative.
Multiplying that representative by \(B_\lambda^a\) replaces
\[
 (p,j,c)\longmapsto(p-ab,j-a,c\lambda^a),
 \qquad a\in\mathbb Z,
\]
with inverse obtained by replacing \(a\) by \(-a\).
Its scalar remains \((c\lambda^a)\lambda^{j-a}=c\lambda^j\).
Thus the map from global extending translations to
\(\mathbb C^*\) sends the endpoint to \(c\lambda^j\).
Its inverse sends \(\zeta\in\mathbb C^*\) to
\(\mathcal D_\zeta(P,\xi)=(P,\zeta\xi)\).
This map extends on every root and toric chart and has inverse
\(\mathcal D_{\zeta^{-1}}\). Its faithfulness follows as well:
an identity quotient map would be \(B_\lambda^a\) on the
connected line cover, so its source translation would be
\(-abG=0\). The non-torsion marked section forces \(a=0\)
and then \(\zeta=1\). Composition multiplies the displayed
scalars, proving the group isomorphism.

\paragraph{The fixed-scalar endpoint.}
\phantomsection\label{iv:k41:part:scalar-path}
The \hyperref[iv:k41:part:interval]{interval comparison}
has full gluing maps on neighborhoods of both interval ends.
Write \(E_X(s):X_s\to X_{1+s}\) for the family gluing
on \(|s|<\eta\), and identify the target of \(I_t\)
with the fixed family \(Y\). The complete collar ratio is
\[
 I_{1+s}E_X(s)I_s^{-1}=\mathcal D_{c(s)},\qquad
 c(s)\in\mathbb C^*,\quad c(0)=c_{\rm end}.
\]
The scalar is smooth in \(s\): evaluate this map at one
nonzero vector in an ordinary line chart and take the ratio
in its fixed frame. After shrinking the collar, choose a smooth
logarithm \(L(s)\) of the full function \(c(s)\).
Choose a smooth function \(g(t)\) which is zero on the
initial collar and equals \(L(t-1)\) on the terminal collar.
Such a function is obtained by multiplying \(L(t-1)\)
by a cutoff supported in the terminal neighborhood and equal
to one on the smaller collar, then extending by zero.
The family map and inverse are
\[
 J_t=\mathcal D_{e^{-g(t)}}I_t,\qquad
 J_t^{-1}=I_t^{-1}\mathcal D_{e^{g(t)}}.
\]
On the whole overlap they satisfy
\(J_{1+s}E_X(s)=J_s\). This identity and its inverse
give smooth descent across the parameter seam with every jet.
For a scalar \(c\), its two native chart maps are
\[
 (a,b_1,c_1)\longmapsto(c^{-1}a,b_1,cc_1),\qquad
 (u,v_1,w_1)\longmapsto(cu,c^{-1}v_1,w_1).
\]
Their inverses replace \(c\) by \(c^{-1}\), and both
triple products remain \(q\). For the ordered fan basis
\(P\), put \((r_\delta,s_\delta)^t=P^{-1}e_2\).
The full character map has inverse \(P\), and carries
this scalar to \((A,D)=(c^{r_\delta},c^{s_\delta})\).
Its two vertex maps are
\[
 (a,b_1,c_1)\longmapsto((AD)^{-1}a,Ab_1,Dc_1),\qquad
 (u,v_1,w_1)\longmapsto(ADu,D^{-1}v_1,A^{-1}w_1),
\]
with reciprocal inverses. The full transition and Cox maps in
\cref{iv:k73:eq:P3K.73.11} carry these same coefficients on
each chart and its normal collar. They commute with the source,
suspension and finite-cap maps. Their derivatives transport the
normal frame. Differentiating the full collar identity shows
that these normal maps and their inverses close at the seam.
Thus \(J_t\) is a smooth trivialization of the fixed-scalar
family, and its sphere mapping class is zero.

For a varying scalar, use the reference family with the fixed
initial cap data at that same scalar. The shorter parameter is
\(\lambda=w^{M/b}\); its full endpoint is constructed in
\cref{iv:k35:eq:14,iv:k35:eq:15} and
\hyperref[iv:k73:part:shorter-endpoint]{the closed shorter product}.

\paragraph{Scalar winding and the shorter return.}
\phantomsection\label{iv:k41:part:winding}
Let \(\ell\in\mathbb Z\) be the signed scalar winding.
In the universal parameter \(v=\log\lambda/(2\pi iM)\),
the endpoint change is \(\alpha=\ell/M\).
The interval comparison is an isomorphism to that reference
family at the same \(v\), with every fixed line character.
The endpoint arrow is forward, from the model at \(v\) to
the model at \(v+\alpha\).

On root \(i\), the ordinary-to-cap cochain changes by
\(\ell n_i\log z_i\,\delta/(2\pi i)\).
Its exponential and inverse are multiplication by
\(z_i^{\ell n_i}\) and \(z_i^{-\ell n_i}\), as in the
full cap square in \cref{iv:k35:eq:15}.
Write \(w=v+\alpha\), \(d_i=\ell n_i\), and
\(\eta_i=\zeta_{m_i}^{d_i}\). The resolved root source
and its Cartier line at \(v\) and \(w\) are identified
by \((P,z_i,\xi)\mapsto(P,z_i,\xi)\), with the same
inverse. In these coordinates the full root-line endpoint
\(E_i^{\rm cap}:N_i(v)\to N_i(w)\) satisfies
\[
 A_{i,w}E_i^{\rm cap}=E_i^{\rm cap}A_{i,v},\qquad
 A_{i,w}=\eta_iA_{i,v}.
\]
Use the same Cartier comparison \(J_i\) and canonical
root arrow \(\widehat D_i=J_i^{-1}D_i^{\rm can}J_i\)
at both parameter values. Put
\(U_{i,v}=A_{i,v}\widehat D_i^{-1}\), with inverse
\(\widehat D_iA_{i,v}^{-1}\). On each generic compact
source fibre, the constant-automorphy calculation gives
\(E_i^{\rm cap}U_{i,v}=U_{i,v}E_i^{\rm cap}\).
The finite square therefore implies
\[
 \widehat D_iE_i^{\rm cap}\widehat D_i^{-1}
       =\eta_i^{-1}E_i^{\rm cap}.
\]
For multiplication \(M_f\) by a base function, the full
canonical arrow has
\(\widehat D_iM_f\widehat D_i^{-1}
=M_{f(\zeta_{m_i}^{-1}z_i)}\). In particular its conjugation
of \(M_{z_i^{-d_i}}\) is \(\eta_iM_{z_i^{-d_i}}\).
Consequently the maps
\[
 \widehat E_i=M_{z_i^{-d_i}}E_i^{\rm cap},\qquad
 \widehat E_i^{-1}=(E_i^{\rm cap})^{-1}M_{z_i^{d_i}}
\]
commute with \(\widehat D_i\). If the full cap coefficient
is \(a_i(P,z_i)\), their coordinate maps are
\[
 \begin{aligned}
 (P,z_i,\xi)&\longmapsto
 (P+T_i(z_i),z_i,z_i^{-d_i}a_i(P,z_i)\xi),\\
 (P',z_i,\xi')&\longmapsto
 (P'-T_i(z_i),z_i,
 z_i^{d_i}a_i(P'-T_i(z_i),z_i)^{-1}\xi').
 \end{aligned}
\]
Thus \(J_i\widehat E_iJ_i^{-1}\) and
\(J_i(E_i^{\rm cap})^{-1}M_{z_i^{d_i}}J_i^{-1}\)
descend as reciprocal meromorphic maps of the original line.
Every source component, Cartier unit and signed exponent is
included in these composites.

To identify them with the ordinary endpoint \(E^{\rm ord}\),
use the full annular arrow \(F_i(v)\). The cochain above gives
\(F_i(w)=M_{z_i^{d_i}}F_i(v)\), and its endpoint square gives
\[
 E_i^{\rm cap}F_i(v)=F_i(w)E^{\rm ord},\qquad
 \widehat E_iF_i(v)=F_i(v)E^{\rm ord}.
\]
On a generic compact fibre the full map \(F_i(v)J_i\)
is a source-translation line map. It commutes with
\(\widehat E_i\) by the same constant-automorphy calculation.
The second square therefore gives
\(J_i\widehat E_iJ_i^{-1}=E^{\rm ord}\), and taking
inverses gives the reciprocal equality. These equalities
patch the descended root maps to the ordinary endpoint.
The source and cusp constructions above extend its source
section meromorphically, so it is \(pG\). The ratio of its
full line lift to \(U_G^p\) is constant on each generic
compact elliptic fibre. The descended root and cusp maps
extend this ratio meromorphically over \(\mathbf P^1\),
giving \(h\in\mathbb C(t)^*\).

For the endpoint \(hU_G^p\), the complete cap map and inverse
are
\[
 c_iL_i^p,\qquad L_i^{-p}c_i^{-1},\qquad
 c_i=h(t_i(z_i))z_i^{pe_i+\ell n_i}h_i(z_i)^p.
\]
They extend invertibly precisely at the order equation
\begin{equation}
 m_i\operatorname{ord}_i h+pe_i=-\ell n_i.
 \label{iv:k41:eq:CP.7}
\end{equation}
The equation gives \(pe_i+\ell n_i\equiv0\pmod{m_i}\).
Since \(h_i\) is invariant, the full coefficient \(c_i\)
is invariant; it has order zero and is a nonzero unit.
The cap action is
\(A_{i,v}=e^{2\pi iMv n_i/m_i}A_{i,0}\), with the
fixed finite line character included in \(A_{i,0}\).
The finite square is
\[
 L_i^pA_{i,v}L_i^{-p}
   =\chi_i^{-p}A_{i,v}
   =e^{2\pi i\ell n_i/m_i}A_{i,v}=A_{i,v+\alpha}.
\]
Multiplication by \(c_i\) commutes with this square and
with the fixed finite line character. Reversing the displayed
maps gives the inverse square. Order-one and framing charts
use the same formula with \(m_i=1\) and their signed norm.

At the selected cusp the scalar \(\lambda\) has returned.
Its full component reindexing again gives
\(\operatorname{ord}_c h+pe_c=-j\), with \(j\in\mathbb Z\).
Taking the degree of \(h\), using
\cref{iv:k41:eq:CP.5} and
\(\sum_i n_i/m_i=\varepsilon/M\), gives
\begin{equation}
 j=p/b-\varepsilon\ell/M.
 \label{iv:k41:eq:CP.8}
\end{equation}
Hence
\begin{equation}
 p-bj=\varepsilon b\ell/M\in\mathbb Z.
 \label{iv:k41:eq:CP.9}
\end{equation}
The catalogue has \(b\mid M\), so \(M/b\) is a positive
integer. The last equality and \(\varepsilon=\pm1\) give
\((M/b)\mid\ell\), or \(\ell=NM/b\), \(N\in\mathbb Z\).

Conversely the endpoint \(D_v:Y_v\to Y_{v+1/b}\),
transported from \cref{night:P3K.35} by the maps \(K_i(v)\)
above, realizes \(\ell=M/b\), including
its rational norm root, finite cap squares, constant physical
factor and closed Cox product. Its signed iterates are
\[
 D_v^{[N]}=
 \begin{cases}
 D_{v+(N-1)/b}\cdots D_v,&N>0,\\
 \mathrm{id},&N=0,\\
 D_{v+N/b}^{-1}\cdots D_{v-1/b}^{-1},&N<0.
 \end{cases}
\]
Their inverse is \(D_{v+N/b}^{[-N]}\), so each is a full
map \(Y_v\to Y_{v+N/b}\) with the stated signed winding.
The ratio of another endpoint at this winding to
\(D_v^{[N]}\) is a global extending translation of the same
compactified family. The preceding group isomorphism gives
its full physical scalar and reciprocal, and the scalar path
removes it through the same chart and cap maps.

Let \(I_t:X_t\to Y_t\) be the interval comparison, with
inverse \(I_t^{-1}\), and let
\(E_X:X_0\to X_1\), \(E_Y:Y_0\to Y_1\) be the forward
endpoints. Here \(E_Y=D_v^{[N]}\). Define the scalar on
\(Y_1\) by
\[
 C=I_1E_XI_0^{-1}E_Y^{-1},\qquad
 C^{-1}=E_YI_0E_X^{-1}I_1^{-1}.
\]
On parameter collars use the full forward gluing maps
\(E_X(s)\), \(E_Y(s)\). Their ratio and inverse are
\[
\begin{aligned}
 C(s)&=I_{1+s}E_X(s)I_s^{-1}E_Y(s)^{-1},\\
 C(s)^{-1}&=E_Y(s)I_sE_X(s)^{-1}I_{1+s}^{-1}.
\end{aligned}
\]
This is a smooth physical scalar on \(Y_{1+s}\).
The same full-function logarithm and terminal-collar gauge
give \(J_{1+s}E_X(s)=E_Y(s)J_s\), with the displayed
reciprocal gauge giving its inverse. Hence the comparison
carries the complete family seam and its normal derivatives.
Thus the complete endpoint square is
\begin{equation}
 I_1E_XI_0^{-1}=CE_Y.
 \label{iv:k41:eq:CP.10}
\end{equation}
For parallel transport \(P_Y:Y_0\to Y_1\), take
\(P_X=I_1^{-1}P_YI_0\), with inverse
\(I_0^{-1}P_Y^{-1}I_1\).
The physical returns use the inverse endpoints:
\(\Phi_X=E_X^{-1}P_X\), \(\Phi_Y=E_Y^{-1}P_Y\).
Inverting \cref{iv:k41:eq:CP.10} and substituting gives
\begin{equation}
 I_0\Phi_XI_0^{-1}
       =E_Y^{-1}C^{-1}P_Y\simeq E_Y^{-1}P_Y.
 \label{iv:k41:eq:CP.11}
\end{equation}
For the endpoint map choose a smooth \(\chi:[0,1]\to[0,1]\)
equal to zero near zero and one near one. Writing
\(C=\mathcal D_{c_{\rm end}}\), the isotopy and inverse are
\[
 E_Y^{-1}\mathcal D_{\exp(-(1-\chi(\tau))\log c_{\rm end})}P_Y,
 \qquad
 P_Y^{-1}\mathcal D_{\exp((1-\chi(\tau))\log c_{\rm end})}E_Y.
\]
The scalar acts on \(Y_1\), between the displayed fixed
outer maps, and is constant on the endpoint collars.
Taking the canonical transport over successive shorter cuts
makes \(\Phi_Y\) the signed \(N\)-fold iterate of the
shorter physical return. Consequently its oriented class is
\(N A_{\rm short}(P)\), where the full ordered-fan return is
computed by \cref{night:P3K.73}.

For the primitive OS45 reference in
\hyperref[iv:k74:part:examples]{the OS45 example}, \(b=M=1\), \(H=8\),
\(\chi(\mathcal O)=1\), and \(w=r\) is the identity
parameter map. The physical pair is \((24,24)\), hence
\(A_{\rm short}(T_0)=(4\cdot24-24)/24=3\).
For \(N=1\), the endpoint square gives this same return.

\end{proof}

\begin{theorem}[Returns with moving ordinary sites]\hypertarget{tag-02UO}{}\label{night:P3K.43}
\StatementRecord{night:P3K.43}{false}{02UO}{\SeriesRef{night:P3K.32}, \SeriesRef{night:P3K.35}, \SeriesRef{night:P3K.41}, \SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}}
\hypertarget{tag-01UH}{}\label{iv:correction:P3K.43}
\StatementRecord{iv:correction:P3K.43}{proved}{01UH}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{iv:correction:P3K.41}, \SeriesRef{night:P3K.43}}

Fix the marked rational elliptic source, source line,
translation \(Q=bG\), whole-zero selected \(I_1\), effective
additive caps, and transported periodic index-one fan \(P\) of
\cref{night:P3K.41}. Let its pairwise distinct ordinary
order-one logarithmic sites move in the regular-source locus,
away from the fixed singular and effective-cap values. Carry
their signed norms, full elliptic and physical periods, finite
characters and annular maps. The endpoint has the prescribed
linear source and lattice marking; every allowed site permutation
carries its complete cap data. Put
\[
 M=\prod_i m_i,\qquad b\mid M,\qquad
 \sum_i n_i/m_i=\varepsilon/M,\qquad\varepsilon=\pm1,
\]
including the order-one and framing charts in the norm sum.

The local family maps to the reference sites preserve the scalar
and extend through the root and cusp charts with their physical
line and normal collar. They identify each fixed-scalar closed
marked loop, including its allowed closed site braids, with the
smooth product sphere bundle. Write \(\ell\) for the signed
scalar winding of a closed marked family. Then
\[
 \ell=NM/b,\qquad N\in\mathbb Z,
\]
and its physical return is the signed \(N\)-fold iterate of the
constructed shorter return of \cref{night:P3K.35}, for
\(\lambda=w^{M/b}\). Its oriented class is
\(N A_{\mathrm{short}}(P)\pmod{28}\), with the full endpoint
and fan calculation of \cref{night:P3K.73}.
For the primitive OS45 reference fan \(T_0\), the constant
site path at \(N=1\) has class three.

\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par

\par

\phantomsection\label{iv:k43:part:site-map}
\paragraph{The regular-disc logarithmic map.}

Fix a simply connected regular-source disc \(D\) and a smaller disc
containing the moving site \(p\). The local suspension is the compact complex two-torus family
\begin{equation}
 \mathcal X_D=N_D^\times/\langle B_\lambda\rangle
       =V_D/\Pi(t)\mathbb Z^4.                         
\label{iv:k43:eq:MS.1}
\end{equation}
The first presentation retains the source degree-zero line and its
contracting lift. In the second presentation a holomorphic marking of
the full period lattice is chosen on \(D\), including the source-line
characters. Its full period map \(\Pi(t)\) takes values in the Lie
bundle \(V\) of \cref{night:P3K.41}. In additive source and
line coordinates the quotient map and inverse are
\[
 [(z,\zeta)]\longmapsto[z,e^{2\pi i\zeta}],\qquad
 [z,V]\longmapsto[(z,\log V/(2\pi i))].
\]
Changing the logarithm adds the physical period; changing the
source lift adds its source period together with the full line
character. The suspension change adds the remaining marked
period. Thus both arrows are well defined in the displayed
quotients, and both composites are the identity. On a small scalar-parameter disc the same marking is
holomorphic in that parameter as well.

Let \(v\in\mathbb Z^4\) be the complete marked period of the
order-one clutch. With the ordinary-to-cap direction fixed, its map is
\begin{equation}
 \begin{aligned}
 \Phi_p(t)&=\operatorname{trans}\left(
       \Pi(t)v\frac{\log(t-p)}{2\pi i}\right),\\
 \Phi_p^{-1}(t)&=\operatorname{trans}\left(
       -\Pi(t)v\frac{\log(t-p)}{2\pi i}\right).
 \end{aligned}                                           
\label{iv:k43:eq:MS.2}
\end{equation}
The gamma coefficient of \(v\) is \(-n\) for the norm \(n\).
The \hyperref[iv:k32:part:base-map]{order-one base map}
is \(h=\gamma-n\arg(t-p)/(2\pi)\), fixing this sign
in the ordinary-to-cap direction. The remaining entries of \(v\) are the specified
elliptic and delta coefficients. A branch change of the logarithm adds
\(\Pi(t)v\), a full period in \eqref{iv:k43:eq:MS.1}. Thus \eqref{iv:k43:eq:MS.2} is a
single-valued holomorphic translation on the punctured disc, including its line automorphy. For an additive translation
vector \((a,b_1)\), the source and physical-line maps are
\[
 (z,V)\longmapsto(z+a,e^{2\pi ib_1}V),\qquad
 (z',V')\longmapsto(z'-a,e^{-2\pi ib_1}V').
\]
The line frames in the inverse are evaluated at the recovered
source point. Every prescribed extending unit or translation
is carried by the \hyperref[iv:k41:part:interval]{cap and line
comparison}, with its complete reciprocal inverse.

There is a literal local model on the whole common disc \(D\).
For order one the norm identity is \(A_p=B_\lambda^n\), hence
\begin{equation}
 N_D^\times/\langle A_p,B_\lambda\rangle
              =N_D^\times/\langle B_\lambda\rangle .    
\label{iv:k43:eq:MS.3}
\end{equation}
The maps \([x]_{\langle A_p,B_\lambda\rangle}
\mapsto[x]_{\langle B_\lambda\rangle}\) and
\([x]_{\langle B_\lambda\rangle}
\mapsto[x]_{\langle A_p,B_\lambda\rangle}\) are inverse:
\(A_p=B_\lambda^n\) gives exactly the same orbit relation.
Inside the original small cap disc use this quotient. On its overlap
with \(D\setminus\{p\}\), use \eqref{iv:k43:eq:MS.2} to carry the exterior
coordinate into that same quotient. These maps agree by the original
cap gluing. They identify the entire piece over \(D\) with the
fixed model \eqref{iv:k43:eq:MS.1}, using the source line and suspension, while
its outer annular transition remains exactly \(\Phi_p\). The inverse is the identity in the cap chart and
\(\Phi_p^{-1}\) in the ordinary chart; the same gluing square
makes these inverses agree. Both arrows fix \(t\). This
constructs the entire enlarged chart and its inverse.

The resulting charts form a holomorphic family as \(p\)
varies locally. Their interior models and root/cusp models are fixed,
and their outer annular maps are holomorphic in \(t,p\). Each local model is proper over its source-base chart, and the
models are glued by the displayed fibre isomorphisms. Compactness of
the fixed source base therefore gives properness over the parameter,
after restricting to the chosen parameter disc.

\par

\paragraph{The logarithm on a fixed outer annulus.}
\phantomsection\label{iv:k43:part:annular-log}

Choose the outer annulus once, with
\(r<|t-p_0|<R\), and restrict \(|p-p_0|<r/2\). The ratio of
the two maps in \eqref{iv:k43:eq:MS.2} has the following Lie lift:
\begin{equation}
 \begin{split}
 L(t,p)&=\frac{\Pi(t)v}{2\pi i}
                   \operatorname{Log}\frac{t-p}{t-p_0},\\
 \operatorname{Log}\frac{t-p}{t-p_0}
       &=-\sum_{j\geq1}\frac{(p-p_0)^j}{j(t-p_0)^j}.
 \end{split}                                             
\label{iv:k43:eq:MS.4}
\end{equation}
The series converges uniformly on compact subsets of the fixed annulus
and parameter disc, and vanishes at \(p=p_0\). Its exponential is the displayed ratio. The inverse
translation is \(\operatorname{trans}(-L)\). At fixed scalar,
the full derivatives are
\[
\begin{aligned}
 \partial_tL&=\frac{(\partial_t\Pi)v}{2\pi i}
       \operatorname{Log}\frac{t-p}{t-p_0}
 +\frac{\Pi v}{2\pi i}
       \left(\frac1{t-p}-\frac1{t-p_0}\right),\\
 \partial_pL&=-\frac{\Pi v}{2\pi i(t-p)}.
\end{aligned}
\]
These formulas retain the full period derivative and both
annular poles. In particular
\begin{equation}
       \Phi_p\Phi_{p_0}^{-1}=\operatorname{trans}(L).      
\label{iv:k43:eq:MS.5}
\end{equation}
All four entries of \(v\) participate in this identity. For several
distinct moving sites choose disjoint discs for this small parameter
step and use the sum of their Lie cocycles on the corresponding
annuli. The translations commute by the degree-zero-line group
law in the \hyperref[iv:k41:part:local-lift]{local translation lift} of \cref{night:P3K.41}, including the suspension scalar. Thus summing the
lifts is the composition of the gluing maps.

On a change of regular-source marking, \(\Pi' =\Pi C\) and
\(v'=C^{-1}v\) for the same integral monodromy matrix \(C\).
The inverse marking map is
\(\Pi=\Pi'C^{-1}\), \(v=Cv'\). Consequently
\(\Pi'v'=\Pi v\) in both directions. These identities
transport \eqref{iv:k43:eq:MS.4} along each site path, including a turn
around a fixed singular fibre, with the complete local-system
monodromy.

\par

\phantomsection\label{iv:k43:part:comparison}
\paragraph{The global family comparison.}

Use the fixed orbifold base atlas of \cref{night:P3K.41}, adding
the discs and fixed outer annuli just constructed. Let \(A\)
be its sheaf of extending translations, and let \(A^0\)
be the kernel of its action on the central components after
quotient by the fixed suspension \(B_\lambda\). On a reduced
root chart these components are \(\Phi/\langle[Q]\rangle\),
where \(\Phi\) is the source component group. Let
\(\mathcal C=A/A^0\) be the finite image of that action, as in
\hyperref[iv:k41:part:lie-sheaf]{the translation-sheaf construction}.
On each fixed root chart and its finite-group maps, the
site-motion comparison before Cech patching is the identity,
with identity inverse. Its \(\mathcal C\)-cochain is
therefore zero there. On the regular annuli supporting
\eqref{iv:k43:eq:MS.4}, the component sheaf is zero and
the full ratio is the displayed \(\exp L\), with inverse
\(\exp(-L)\). Thus the relative translation cocycle has
zero \(\mathcal C\)-image and takes values in \(A^0\).

The Lie bundle has \(H^1(B,V)=0\), from the exact coarse
extension of \(\mathcal O(-1)\) by \(\mathcal O\), with
all root weights included. Equation \eqref{iv:k43:eq:MS.4}
is a \(V\)-valued total Cech one-cocycle on this atlas
and groupoid. It is supported on the regular annular
overlaps and is zero on unchanged overlaps; on a refinement
the bundle transition maps are included. Its single-valued
vector logarithms have zero integral coboundary. The fixed
root group cochains and their integral discrepancies are
the reference ones from
\hyperref[iv:k41:part:interval]{the cap comparison}.
The exponential sequence onto \(A^0\) therefore applies
to this complete relative cocycle.

The Laurent/Cauchy solution from \hyperref[iv:k41:part:interval]{parametric Cauchy comparison} gives holomorphic sections
\(L_0,L_i\), analytic in \(p\), satisfying
\begin{equation}
                    L_0-L_i=L=\Psi_p-\Psi_{p_0},          
\label{iv:k43:eq:MS.6}
\end{equation}
where \(\Psi\) denotes the Lie expression in \eqref{iv:k43:eq:MS.2} on the
overlap. The solution is zero at \(p=p_0\). At root charts the same total-groupoid solution includes
the finite-group terms. Its averaging operator is
\(m^{-1}\sum_{j=0}^{m-1}D^j\) on the complex vector
cochains. The integral discrepancy was fixed by the preceding
reference-cocycle adjustment and is carried unchanged.

Set \(T_0=\operatorname{trans}(L_0)\) on the ordinary chart and
\(T_i=\operatorname{trans}(L_i)\) on the cap chart. With the
ordinary-to-cap direction of \eqref{iv:k43:eq:MS.2}, equation \eqref{iv:k43:eq:MS.6} gives
\begin{equation}
                  \Phi_{p_0}T_0=T_i\Phi_p.                
\label{iv:k43:eq:MS.7}
\end{equation}
The inverse translations are
\(T_0^{-1}=\operatorname{trans}(-L_0)\) and
\(T_i^{-1}=\operatorname{trans}(-L_i)\), and their square is
\[
 \Phi_pT_0^{-1}=T_i^{-1}\Phi_{p_0}.
\]
Thus the maps glue from the moving-site family to the
reference-site family, and the inverse square gives the full
family inverse at the same scalar.

Every local map is an extending translation of the sheaf used in
\cref{night:P3K.41}. On finite roots it is the lifted source and line
translation commuting with \(A_i,B_\lambda\), so the finite
character and norm remain unchanged. At the selected cusp its Lie
section exponentiates, after the same integral period reindexing, to
the bounded toric unit map
\begin{equation}
 \begin{aligned}
 (Z,V,q)&\longmapsto(a(q)Z,\beta(q)V,q),\\
 (Z',V',q)&\longmapsto(a(q)^{-1}Z',\beta(q)^{-1}V',q).
 \end{aligned}                                           
\label{iv:k43:eq:MS.8}
\end{equation}
Here \(\beta\) denotes the second bounded multiplier.
Both units and their reciprocals are holomorphic, including
their parameter dependence. On every toric character
\(Z^jV^kq^l\), the factor is \(a^j\beta^k\), with inverse
\(a^{-j}\beta^{-k}\). These maps give the
\hyperref[iv:k41:part:local-lift]{toric extension} on the fixed
fan. Their derivatives transport the physical circle,
fixed-curve tube and full Cox normal coordinates.

The same construction applies when affine cap data, line units, and
annular units vary at the same time. First use the full local
conjugacies of \cref{night:P3K.41}, carrying their obtained
source components, finite line characters and group cochains.
On a small connected parameter disc their finite
\(\mathcal C\)-cochains are constant in that external
parameter. Composing with the reference cochain's inverse
gives zero \(\mathcal C\)-image. The resulting
\(A^0\)-cocycle has the reference integral discrepancy
carried by the same cap comparison. Apply
\eqref{iv:k43:eq:MS.4}--\eqref{iv:k43:eq:MS.7} to its
vector lift. All maps are analytic on that parameter disc
and keep the marked source itself fixed.

\par

\paragraph{A closed braid and its endpoint.}
\phantomsection\label{iv:k43:part:braid-endpoint}

Cover the compact parameter interval of a site motion by finitely many
of the steps above. At each step keep its chosen outer annuli fixed.
Compose the isomorphisms \eqref{iv:k43:eq:MS.7}, always carrying the current
period marking and every annular map. This gives an interval
comparison to the reference-site family. It applies to any closed braid in this marked scope. If sites are permuted, their full
cap data and the specified endpoint are carried by that permutation;
the endpoint is the specified complete marked permutation.

For fixed scalar, both endpoint models are the same fixed compactified
suspension. Their discrepancy is a global extending translation,
because every map in the construction is such a translation and
has identity linear lattice part. The \hyperref[iv:k41:part:local-lift]{local lift} and
\hyperref[iv:k41:part:global-endpoint]{global valuation} of
\cref{night:P3K.41} identify this group with the physical
\(\mathbb C^*\) action. Writing \(kG\) for the endpoint's
source section, the root line orders and selected-cusp
valuation give \(k=bj\) and
\(h=c\rho^j\), so \(hU_G^{bj}=cB_0^{-j}\) projects to
\(\mathcal D_{c\lambda^j}\). The inverse scalar action
uses \((c\lambda^j)^{-1}\). This calculation includes the
finite kernels of \(1-D_i\).

For adjacent local comparisons \(I_j,I_{j+1}:X_t\to Y_t\),
write \(I_{j+1}I_j^{-1}=\mathcal D_{c_j(t)}\) on their
overlap. The same source-section and line-lift formulas give
this nonzero scalar with its smooth parameter dependence.
Shrink the finite interval cover so each joining overlap has
closure inside both local parameter discs. Choose
\(\ell_j=\log c_j\) there and extend it smoothly into the
next interval, using a cutoff equal to one on the overlap.
For that extension \(\widetilde\ell_j\), the adjusted map
and inverse are
\[
 I'_{j+1}=\mathcal D_{\exp(-\widetilde\ell_j)}I_{j+1},
 \qquad (I'_{j+1})^{-1}
       =I_{j+1}^{-1}\mathcal D_{\exp(\widetilde\ell_j)}.
\]
On the overlap \(I'_{j+1}=I_j\). Induction gives a smooth
interval comparison with all its collar derivatives.

Write the discrepancy as multiplication by \(c\ne0\). The
path \(c_t=\exp(t\log c)\), \(0\le t\le1\), and its
reciprocal give global physical-delta isotopies. On the two
native charts their full coefficient maps are
\[
 \mathcal D_c(a,b_1,c_1)=(c^{-1}a,b_1,cc_1),\qquad
 \mathcal D_c(u,v_1,w_1)=(cu,c^{-1}v_1,w_1).
\]
The inverses replace \(c\) by \(c^{-1}\); both triple
products and the physical normal markings are preserved.
Write \(I_t:X_t\to Y\) for the interval comparison.
Use the prescribed full endpoint collars to write
\(E_X(s):X_s\to X_{1+s}\). The comparison maps are
defined on neighborhoods of both interval ends. Their
complete collar ratio is
\[
 I_{1+s}E_X(s)I_s^{-1}=\mathcal D_{c(s)},
 \qquad |s|<\eta,
\]
where the source-section and line-lift calculation above
gives a smooth nonzero scalar \(c(s)\). Choose a logarithm
of this function on a smaller collar. Extend it smoothly
over the cut interval as a function \(\ell(t)\) satisfying
\(\ell(s)=0\) on the initial collar and
\(\ell(1+s)=\log c(s)\) on the terminal collar.
The collars are disjoint, so cutoff functions give such
an extension with the specified complete coefficient
functions. Put
\[
 \widetilde I_t=\mathcal D_{\exp(-\ell(t))}I_t,
 \qquad
 \widetilde I_t^{-1}=I_t^{-1}\mathcal D_{\exp(\ell(t))}.
\]
On the entire smaller seam collar,
\[
 \widetilde I_{1+s}E_X(s)
 =\mathcal D_{c(s)^{-1}}\mathcal D_{c(s)}I_s
 =\widetilde I_s.
\]
This identity and its reciprocal hold with every parameter,
source and normal derivative. The displayed maps therefore
descend to inverse smooth maps between the closed family
and \(Y\times S^1\), carrying its line and normal collar.
Its sphere return is zero.

\par

\paragraph{The scalar winding and physical return.}

When the scalar varies, make the comparison at the same scalar on
each parameter disc. The marked period map \(\Pi(t,\lambda)\)
and \eqref{iv:k43:eq:MS.4} are holomorphic there. The simultaneous Laurent splitting in the
\hyperref[iv:k41:part:interval]{parametric Cauchy comparison}
therefore supplies the same family isomorphisms. Continuing
them yields a comparison to the fixed-site scalar/cap-data family of
\cref{night:P3K.41}. Its exact root/cusp valuation gives
\begin{equation}
                     \ell=N\frac{M}{b},\qquad N\in\mathbb Z,
\label{iv:k43:eq:MS.9}
\end{equation}
for the scalar winding of any closed marked family in this scope.
The reference endpoint is the \(N\)-fold iterate of \cref{night:P3K.35}'s
constructed shorter endpoint, for \(\lambda=w^{M/b}\).

Use the full endpoint arrows. Let \(I_t:X_t\to Y_t\)
be the moving-site to fixed-site comparison, let
\(E_X:X_0\to X_1\), \(E_Y:Y_0\to Y_1\) be the forward endpoints, and let \(P_Y:Y_0\to Y_1\) be parallel
transport. Their discrepancy is a physical scalar \(C\) on
\(Y_1\), so
\[
 I_1E_XI_0^{-1}=C E_Y,\qquad
 P_X=I_1^{-1}P_YI_0.
\]
The physical return is the inverse endpoint followed by parallel
transport. Consequently
\begin{equation}
 I_0(E_X^{-1}P_X)I_0^{-1}
       =E_Y^{-1}C^{-1}P_Y
       \simeq E_Y^{-1}P_Y.                                
\label{iv:k43:eq:MS.10}
\end{equation}
Here \(C=\mathcal D_c\) acts on \(Y_1\). Write
\(\Phi_X=E_X^{-1}P_X\) and \(\Phi_Y=E_Y^{-1}P_Y\).
On \(Y_0\), put
\[
 A=E_Y^{-1}CE_Y,\qquad A^{-1}=E_Y^{-1}C^{-1}E_Y.
\]
Thus the same identity is \(I_0\Phi_XI_0^{-1}=A^{-1}\Phi_Y\).
The path \(E_Y^{-1}\mathcal D_{\exp(-t\log c)}E_Y\)
and its reciprocal inverse remove this factor through the
full source, line and normal maps just displayed. Thus the return
is precisely the \(N\)-th power of \cref{night:P3K.35}'s shorter scalar return,
under the displayed moving-site family maps.
For the fixed transported fan \(P\), the class is
\(N A_{\mathrm{short}}(P)\), where the endpoint just compared is the
input to \cref{night:P3K.73}. In the OS45 constant-site reference case,
\(H=8\), \(\chi=1\), and \(b=M=1\), so the full
physical transfer of \cref{night:P3K.22} gives
\(A_{\mathrm{short}}(T_0)=H/2-\chi=3\).

All maps above are defined on the declared pairwise-distinct
regular-site domain with the fixed marked source, effective caps,
transported fan and specified complete endpoint.

\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Marked cap loops on the OS49 component source]\hypertarget{tag-02UP}{}\label{night:P3K.44}
\hypertarget{tag-01UI}{}\label{iv:correction:P3K.44}
\StatementRecord{night:P3K.44}{false}{02UP}{\SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.29}, \SeriesRef{night:P3F.44}, \SeriesRef{night:P3K.37}, \SeriesRef{night:P3K.41}, \SeriesRef{night:P3K.61}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.77}}
\StatementRecord{iv:correction:P3K.44}{proved}{01UI}{\SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{iv:correction:P3K.41}, \SeriesRef{night:P3K.44}}
Use the marked OS49 source, component line
\(\mathcal M=\mathcal O(G-O)\), contracting suspension
over \(-3G\), selected \(I_2\) at \(q=1/t=0\), and
good root at \(t=0\) of \cref{night:P3K.37}.
Let
\[
 m=3k,\qquad k\in\mathbb Z_{>0},\qquad
 n\in\{1,-1\},\qquad d\in\mathbb Z .
\]
Fix its base charts, source and lattice marking, cap norm
\(n\), finite line character \(d\), and a periodic
index-one fan. Consider loops of the affine source maps,
line units and full annular arrows on these charts, together
with the scalar \(\lambda\). The global group of extending
fibrewise translations is taken on the common
strict-contraction range of that construction. This group
is the physical \(\mathbb C^*\)
action. Every fixed-scalar loop has trivial sphere return.

For a closed loop its scalar winding has the form
\[
 \ell=Nk,\qquad N\in\mathbb Z.
\]
Its physical return is isotopic to the signed \(N\)-fold
shorter return of \cref{night:P3K.37}, whose parameter
is \(\lambda=w^k\). For a transported fan \(P\), its
oriented class is \(N A_{\rm short}(P)\) modulo \(28\).
Here \(A_{\rm short}(P)=S_k(P)\) is the characteristic
path sum of \cref{iv:k77:eq:OF.1,iv:k77:eq:OF.2,iv:k77:eq:OF.3}
at the shorter-loop input \(k\). On the negative and
positive component fans the classes are respectively
\(-Nk\) and \(0\), for both values of \(n\) and every
fixed \(d\), as in \cref{night:P3K.65}.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item \textbf{The root conjugations and interval comparison.}
\phantomsection\label{iv:k44:part:1}
Away from the selected \(I_2\), use the
multidegree-zero source line and its invertible suspension.
On the good root the substitutions are
\[
 t=z^{3k},\quad x=z^{4k}X,\quad y=z^{6k}Y,\qquad
 X=z^{-4k}x,\quad Y=z^{-6k}y
\]
off the central fibre. The source equation, section
\(G'=(z^{2k},1)\), and reciprocal deck map are those in
\hyperref[iv:k37:part:root-lift]{the root construction}.
At the centre \(G'_0=(0,1)\) has order three and
\(D_0(X,Y)=(\zeta_3^2X,Y)\), where
\(\zeta_3=e^{2\pi i/3}\). Thus \(Q'=3G'\) has zero
central value. The section branch \(mR=Q'\), \(R(0)=O\),
exists by the inverse function theorem for multiplication
by \(m\). Its uniqueness makes it \(D\)-invariant.

For the affine source map \(a=t_SD\), its norm is
\begin{equation}
 a^m=t_{-nQ'},\qquad
 \sum_{h=0}^{m-1}D^hS=-nQ'.
 \label{iv:k44:eq:OC.1}
\end{equation}
Set \(Z=S+nR\). Its cyclic norm is zero. On the
central elliptic curve \(\mathbb C/\Lambda\), a lift
\(z_0\) of \(Z_0\) gives the preimage
\([z_0/(1-\zeta_3^2)]\) under \(1-D_0\).
The three possible preimages differ by
\((1-\zeta_3^2)^{-1}\Lambda/\Lambda\), and the selected
one is fixed on the parameter disc. Extend it to \(\widetilde T\), and put
\(Z_1=Z-(1-D)\widetilde T\). It has zero central value
and zero cyclic norm. In the zero-central section group,
the unique analytic \(m\)-division branch gives
\begin{equation}
 T=\widetilde T-[m]^{-1}\sum_{h=0}^{m-1}hD^hZ_1,
 \qquad (1-D)T=Z.
 \label{iv:k44:eq:OC.2}
\end{equation}
Indeed
\((1-D)\sum hD^hZ_1=\sum D^hZ_1-mZ_1=-mZ_1\);
the division branch commutes with \(D\). Therefore
\(t_T(t_{-nR}D)t_T^{-1}=a\), and the inverse source
comparison is \(t_{-T}\).

Use the full line extension of
\hyperref[iv:f44:part:line-lift]{the Hom-line construction}.
The generic degree-zero factors of automorphy trivialize
\(t_T^*N\otimes N^{-1}\). A generator of its rank-one
torsion-free direct image evaluates to a section with
vertical divisor \(aF\). At the good root and uncapped
type \(II\), the fibre is reduced with one component,
so \(F=\operatorname{div}z\). Dividing the section by
\(z^a\) gives the invertible Hom map. In its paired
Cartier frames write the full coefficient as \(u_T(P,z)\).
The maps are
\[
 U_T(P,z,\xi)=(P+T(z),z,u_T(P,z)\xi),\qquad
 U_T^{-1}(P,z,\xi)=
 (P-T(z),z,u_T(P-T(z),z)^{-1}\xi).
\]
They compose to the identity and extend with the source
maps. On a generic compact source fibre their
constant-automorphy representatives are translations
\((x,\xi)\mapsto(x+t,c\xi)\). Two such lifts commute,
with reciprocal inverses. Extension gives commutation
with the full suspension.

For the remaining line ratio use its full target-base
coefficient \(c(z)\), with cyclic product one.
Set \(\chi=c(0)\), \(\chi^m=1\), and set
\(h=\log(c/\chi)\), \(h(0)=0\).
For \((Db)(z)=b(\zeta_m^{-1}z)\), the finite sum
\(b=-m^{-1}\sum_{j=0}^{m-1}jD^jh\)
has \((1-D)b=\log(c/\chi)\). The full conjugation
and inverse are \(K=M_{e^{-b}}U_T^{-1}\) and
\(K^{-1}=U_TM_{e^b}\). They carry the given cap to
its reference cap with phase \(\chi\).
An annular arrow \(F\) into the given cap becomes
\(KF\), with inverse \(F^{-1}K^{-1}\). Thus the
original character \(d\), chosen central preimage and
all line and annular coefficients are transported.
These choices vary analytically on a small external
parameter disc.

Let \(A\) be the sheaf of extending translations and
\(V\) its Lie bundle on the orbifold base. The source
projection gives
\begin{equation}
 0\longrightarrow\mathcal O\delta\longrightarrow V
       \longrightarrow L\longrightarrow0 .
 \label{iv:k44:eq:OC.3}
\end{equation}
The relative dualizing differential pulls back to
\(z^{-2k}dX/(2Y)\). Its dual source vector is
\(z^{2k}\) times the root vector. The root character
is \(\zeta_m^{2k}\), so the invariant holomorphic
sections are exactly \(z^{2k}h(t)\) times that vector.
The inverse divides by \(z^{2k}\) and descends the
invariant function. Since \(0\le2k<3k\), this is the
original source Lie extension. At the uncapped \(II\)
and selected \(I_2\) it is the original dualizing
extension; the full torus maps below give its logarithmic
vector at \(I_2\). The coarse lines are therefore
\(\mathcal O(-1)\) and \(\mathcal O\delta\).
Finite invariants are exact for these complex vector
sheaves, and the two-chart Laurent splitting gives
\begin{equation}
 H^1(B,V)=0 .
 \label{iv:k44:eq:OC.4}
\end{equation}

Keep the component action of
\hyperref[iv:k41:part:lie-sheaf]{the translation sheaf}.
The good root and uncapped \(II\) have one source
component. At the selected cusp, the full period matrix
in \cref{iv:k44:eq:OC.6,iv:k44:eq:OC.8} identifies
all height-one component indices. Hence the component
image \(\mathcal C\) is zero here. Its kernel \(A^0\)
is \(A\), with the identity as the map in both
directions. The local exponential is therefore
\(0\to\mathcal H\to V\to A\to0\), where
\(\mathcal H\) is the extending marked integral
period sheaf. Chosen atlas logarithms keep their
finite-group period discrepancies.

For an external parameter \(u\), take the reference
with the initial cap and annular data and the same
scalar \(\lambda(u)\). Identify their charts at
\(u_0\). On the full groupoid use the arrows
\[
 d_{\alpha\beta}(u)=g_{\alpha\beta}(u)
             g^0_{\alpha\beta}(u)^{-1},\qquad
 d_{\alpha\beta}(u)^{-1}
       =g^0_{\alpha\beta}(u)g_{\alpha\beta}(u)^{-1}.
\]
They equal one at \(u_0\). Choose logarithms
\(v_{\alpha\beta}(u_0)=0\). Their total coboundary
lies in \(\mathcal H\); each marked integer
coefficient is locally constant in \(u\) and zero
at \(u_0\), including the finite-root terms.
Thus \(v\) is a \(V\)-cocycle. The Laurent solution
of \cref{iv:k44:eq:OC.4} gives
\(v_{\alpha\beta}=w_\alpha-\rho_{\alpha\beta}w_\beta\)
for the reference Lie transport. The full comparisons
are \(F_\alpha=\exp(-w_\alpha)\), with inverses
\(\exp(w_\alpha)\), and satisfy
\(F_\alpha g_{\alpha\beta}=g^0_{\alpha\beta}F_\beta\).
Fixed-contour Cauchy integrals and finite averaging
preserve analytic dependence. They glue the source,
line, cap and annular maps over a parameter interval.

\item \textbf{The mixed cusp and every fan chart.}
\phantomsection\label{iv:k44:part:2}
In the source-line Tate coordinates
\((Z,\xi)=(Z,V)\) of \cref{night:P3K.37}, with
inverse \((Z,V)=(Z,\xi)\), the full periods and a
rational lift over \(+G\) are
\begin{equation}
 \begin{aligned}
 h:(Z,\xi)&\longmapsto(q^2H(q)Z,qP(q)\xi),\\
 B_\lambda:(Z,\xi)&\longmapsto
       (q^{-3}J_T(q)Z,q^{-1}\lambda C(q)\xi),\\
 U:(Z,\xi)&\longmapsto(qg(q)Z,q^{e_c}u(q)\xi).
 \end{aligned}
 \label{iv:k44:eq:OC.5}
\end{equation}
Every displayed function is a full holomorphic unit.
Each inverse takes both reciprocal coefficients at
the unchanged base \(q\). For the lift \(J\) in
\cref{iv:k37:eq:source-inverse}, \(e_c=0\); the
full source unit of the suspension is defined by
\(J_T(q)=q^3(B_\lambda)_Z/Z\) in the displayed map.

To retain every rational representative, write
\(U=\beta(t)J\), \(\beta\in\mathbb C(t)^*\).
The dictionary
\[
 (J,\rho_J,f_J)\longmapsto
 (U,\rho_U,f_U)
   =(\beta J,\beta^{-3}\rho_J,\beta^{-p}f_J)
\]
has inverse obtained with \(\beta^{-1}\) and preserves
the full endpoint \(f_JJ^p=f_UU^p\).
At the cusp it adds \(\operatorname{ord}_c\beta=e_c\)
to both component orders. The source graph of \(J\)
is \(h_j=\lceil j/2\rceil\), with defects \(-1,0\);
its divisor is \(-C_0\). Thus the divisor of \(U\)
is \(-C_0+e_c(C_0+C_1)\), with its full unit.

The period valuation matrix and its inverse are
\begin{equation}
 A_{\rm per}=
 \begin{pmatrix}2&-3\\1&-1\end{pmatrix},\qquad
 A_{\rm per}^{-1}=
 \begin{pmatrix}-1&3\\-1&2\end{pmatrix}.
 \label{iv:k44:eq:OC.6}
\end{equation}
Both products are the identity. A translation with
the fixed linear lattice marking sends a chosen open
central torus to another. Its component in the periodic
toric cover has an integral index, and the two columns
of \(A_{\rm per}\) reach every such index. After
reindexing by the displayed full period maps it has
the maps
\begin{equation}
 \begin{aligned}
 (Z,\xi,q)&\longmapsto(a(q)Z,b(q)\xi,q),\\
 (Z,\xi,q)&\longmapsto(a(q)^{-1}Z,b(q)^{-1}\xi,q).
 \end{aligned}
 \label{iv:k44:eq:OC.7}
\end{equation}
The second is the inverse. Evaluation at the extending
section \((Z,\xi)=(1,1)\) shows that \(a,b\) and
their reciprocals are holomorphic units: both maps
preserve the open central torus.

For a valuation vector \((p,v_c)\), the complete
integer dictionary is
\begin{equation}
 r=3v_c-p,\quad s=2v_c-p,\qquad
 (p,v_c)=r(2,1)+s(-3,-1).
 \label{iv:k44:eq:OC.8}
\end{equation}
The full map before reindexing is
\[
 (Z,\xi)\longmapsto
 \bigl(q^{2r-3s}H^rJ_T^s a\,Z,\,
       q^{r-s}P^r(\lambda C)^s b\,\xi\bigr),
\]
and its inverse uses the reciprocal of each complete
coefficient. Composing with \(h^{-r}B_\lambda^{-s}\)
gives \cref{iv:k44:eq:OC.7}; the inverse composition
recovers the original map. In particular both source
and line orders are those in the displayed map.

On the source \(I_2\), write \(p=2a_0+\epsilon\),
\(\epsilon\in\{0,1\}\), \(a_0=(p-\epsilon)/2\).
Dividing the source coordinate by
\((q^2H)^{a_0}\) gives \(q^\epsilon\) times its
full unit, on the corresponding smooth N\'eron component.
The line is simultaneously divided by \((qP)^{a_0}\).
Multiplying by these same periods is the inverse
dictionary. This extends the source section while
retaining the line order of the elliptic period.

For the fan maps use the valuation-one period basis
\(\mathsf H=h^{-1}B_\lambda^{-1}\),
\(\mathsf K=h^3B_\lambda^2\). Its inverse is
\(h=\mathsf H^2\mathsf K\),
\(B_\lambda=\mathsf H^{-3}\mathsf K^{-1}\).
The full multipliers are
\[
 \begin{aligned}
 \mathsf H:(Z,\xi)&\longmapsto
 (q(HJ_T)^{-1}Z,\lambda^{-1}(PC)^{-1}\xi),\\
 \mathsf K:(Z,\xi)&\longmapsto
 (H^3J_T^2Z,q\lambda^2P^3C^2\xi).
 \end{aligned}
\]
These are the full period maps of
\cref{iv:k77:eq:OF.5,iv:k77:eq:OF.6}.
For an ordered fan basis \(P_{\rm fan}\), the character
map has exponent \(P_{\rm fan}^{-1}\), with inverse
exponent \(P_{\rm fan}\). It carries the multiplier
\((a,b)\) to \((A,D)=(a,b)^{P_{\rm fan}^{-1}}\).
The complete two vertex maps are
\[
 \begin{aligned}
 (a_1,b_1,c_1)&\longmapsto
      ((AD)^{-1}a_1,Ab_1,Dc_1),\\
 (u_1,v_1,w_1)&\longmapsto
      (ADu_1,D^{-1}v_1,A^{-1}w_1).
 \end{aligned}
\]
Their inverses use \(A^{-1},D^{-1}\), and both
triple products remain \(q\). The Cox lift is
\((x_0,x_1,y_0,y_1)\mapsto
 (x_0,Ax_1,(AD)^{-1}y_0,Dy_1)\), with its
reciprocal inverse. The full transition maps in
\cref{iv:k77:eq:OF.10,iv:k77:eq:OF.11,iv:k77:eq:OF.12}
give the same maps on the common normal collars.
They carry the physical circle and its derivatives.

\item \textbf{The global marked lift and rational divisor.}
\phantomsection\label{iv:k44:part:3}
Away from the selected cusp the line-complement
quotient is a regular unramified covering. On a simply
connected root or uncapped disc, choose a nonzero
zero-section vector \(v_O(z)\) and lift its image
under an extending translation to \(p(z)\).
Its source projection \(T(z)\) meets the smooth
central locus. The full Hom-line construction in
part~\ref{iv:k44:part:1} gives \(L_T\).
Define the unit \(c(z)\) by \(p=c(z)L_T(v_O)\).
The marked maps are
\[
 \begin{aligned}
 L(P,z,\xi)&=(P+T(z),z,c(z)u_T(P,z)\xi),\\
 L^{-1}(P,z,\xi)&=
 (P-T(z),z,c(z)^{-1}u_T(P-T(z),z)^{-1}\xi).
 \end{aligned}
\]
Their quotient is the given translation because the
origin values agree on every regular compact torus;
the identity extends through the root chart.

The generic constant-automorphy computation gives
\(LB_\lambda=B_\lambda L\). The finite-root
conjugate \(A_iLA_i^{-1}\) differs from \(L\)
by a deck power \(B_\lambda^a\). Iterating \(m\)
and using \(A_i^m=B_\lambda^n\) gives
\(B_\lambda^{ma}=1\); contraction gives \(a=0\).
Inverting these equalities gives the inverse squares.
Write the source cap as \(t_{R_i}D_i\).
Its commutation with \(t_T\) gives \(D_iT=T\).

The full original-line descent is as follows.
On the common resolved source let \(J_i\) be the
marked meromorphic Cartier comparison into the
pulled-back original line. Thus
\(J_i:N_i\dashrightarrow\pi_i^*\mathcal M\), where
\(N_i\) is the root line and \(\pi_i\) is the source
map on that common resolution. More explicitly, take the
same marked rational section \(e\) on the original
line and \(e_i\) on its multidegree-zero root extension.
In paired Cartier frames write
\(e_i=\gamma_{i,a}e_{i,a}\) and
\(\pi_i^*e=\gamma_{i,b}e_{i,b}\). The maps are
\[
 J_i(\xi e_{i,a})=
       \frac{\gamma_{i,b}}{\gamma_{i,a}}\xi e_{i,b},
 \qquad
 J_i^{-1}(\xi'e_{i,b})=
       \frac{\gamma_{i,a}}{\gamma_{i,b}}\xi'e_{i,a}.
\]
The full meromorphic Cartier functions, including their
units, are evaluated at the same point of the common
resolved source; both products are the identity.
The source coordinate map is the displayed root
substitution, with its reciprocal off the central fibre.
Its canonical root arrow
and inverse are
\[
 \widehat D_i=J_i^{-1}D_i^{\rm can}J_i,\qquad
 \widehat D_i^{-1}=J_i^{-1}(D_i^{\rm can})^{-1}J_i .
\]
Put \(U_i=A_i\widehat D_i^{-1}\), with inverse
\(\widehat D_iA_i^{-1}\). On a generic compact
source fibre it and \(L\) are full lifts of
translations of the same degree-zero line, so
\(LU_i=U_iL\). The equality holds meromorphically.
Together with \(LA_i=A_iL\) it gives
\(L\widehat D_i=\widehat D_iL\). Thus
\(J_iLJ_i^{-1}\) and \(J_iL^{-1}J_i^{-1}\)
descend as reciprocal meromorphic maps of the
original line, with every Cartier coefficient.

Overlap lifts differ by integral suspension powers.
The source-base complement is an affine line with one
order-\(m\) orbifold point. Its orbifold fundamental
group is cyclic of order \(m\), and its homomorphisms
to \(\mathbb Z\) vanish. The integral adjustments
therefore patch the lifts. The full mixed-cusp maps
extend the source section at the missing point.
Its meromorphic Weierstrass coordinates on
\(\mathbf P^1\) are rational, and the marked
Mordell--Weil group is \(\mathbb ZG\), by the
source and height calculation of \SeriesRef{night:P3F.26}.
Write the
section as \(pG\), \(p\in\mathbb Z\).

For the full coefficient \(U(P,\xi)=(P+G,u_G(P)\xi)\),
put \(F_0=1\) and
\(F_{p+1}(P)=u_G(P+pG)F_p(P)\) for all integers
\(p\), using division for negative indices.
Then \(F_{p+r}(P)=F_r(P+pG)F_p(P)\) and
\(F_{-p}(P+pG)F_p(P)=1\). The endpoint and inverse are
\begin{equation}
 \begin{aligned}
 (P,\xi)&\longmapsto(P+pG,f(t)F_p(P)\xi),\\
 (P',\xi')&\longmapsto
 (P'-pG,f(t)^{-1}F_p(P'-pG)^{-1}\xi').
 \end{aligned}
 \label{iv:k44:eq:OC.9}
\end{equation}
The ratio with \(U^p\) is constant on each compact
generic elliptic fibre. The descended line maps and
full cusp coefficients make \(f\) meromorphic on
\(\mathbf P^1\), hence rational.

Define
\begin{equation}
 \rho=B_0^{-1}/U^3 .
 \label{iv:k44:eq:OC.10}
\end{equation}
For \(J\), its cube divisor at the cusp is
\(-2C_0-C_1\), while the inverse suspension has
\(-C_0\). The representative dictionary therefore gives
\begin{equation}
 \operatorname{ord}_c\rho=1-3e_c .
 \label{iv:k44:eq:OC.11}
\end{equation}
On each other site use the full root correspondence
\(U=z_i^{e_i}u_i(z_i)L_i\), with invertible \(L_i\).
Here \(m_i=m\) at the good root and \(m_i=1\)
otherwise; the fixed root map is
\(q_i(t_i(z_i))=z_i^{m_i}\).
The norm and its rational divisor give
\begin{equation}
 \operatorname{ord}_i\rho=-3e_i/m_i,\qquad
 e_c+\sum_{i\ne c}e_i/m_i=\frac13 .
 \label{iv:k44:eq:OC.12}
\end{equation}
At the good root,
\(DL_iD^{-1}=\zeta_3L_i\) and
\(e_i\equiv k\pmod m\).
The scalar conjugation rule and descent of \(U\)
give \(u_i(\zeta_m z_i)=u_i(z_i)\).
These are the full unit and character identities of
\cref{iv:k37:eq:6,iv:k37:eq:7}, preserved by \(\beta\).

For fixed scalar the cap coefficient is
\(f(t_i(z_i))z_i^{pe_i}u_i(z_i)^p\), multiplying
\(L_i^p\). Its inverse is \(L_i^{-p}\) followed by
the reciprocal coefficient. Invertibility gives
\(m_i\operatorname{ord}_if+pe_i=0\).
At the cusp set \(v_c=\operatorname{ord}_cf+pe_c\).
Taking the degree of the rational divisor gives
\begin{equation}
 v_c=p/3 .
 \label{iv:k44:eq:OC.13}
\end{equation}
Both integers imply \(p=3a\).
The period dictionary then gives \(r=0,s=-a\).
All divisor orders of \(f\) and \(\rho^a\) agree,
so \(f=c_0\rho^a\) for a nonzero constant. Hence
\begin{equation}
 fU^{3a}=c_0B_0^{-a}.
 \label{iv:k44:eq:OC.14}
\end{equation}
Projection by \(B_\lambda=\lambda B_0\) is physical
multiplication by \(c_0\lambda^a\), with reciprocal
inverse. Changing the line-cover representative by
\(B_\lambda^b\) sends
\((p,a,c_0)\) to \((p-3b,a-b,c_0\lambda^b)\);
the inverse uses \(-b\), and the physical scalar stays
\(c_0\lambda^a\).
Conversely \(\zeta\in\mathbb C^*\) acts by
\((P,\xi)\mapsto(P,\zeta\xi)\) on all root and
toric charts. If its quotient map is the identity,
it equals a deck power \(B_\lambda^b\), whose source
translation is \(-3bG\). Non-torsion of \(G\) forces
\(b=0\) and then \(\zeta=1\). These maps are inverse
group isomorphisms, with composition multiplying scalars.

\item \textbf{Scalar winding and the full shorter endpoint.}
\phantomsection\label{iv:k44:part:4}
Use \(v=\log\lambda/(2\pi im)\). Winding
\(\ell\) changes it by \(\alpha=\ell/m\).
The full plus-log attachment in
\hyperref[iv:k37:part:cap-square]{the cap square}
has period \(n(e_\gamma-e_u)+d\delta\).
Its root coordinate is the fixed \(z\), and its
only scalar-period change is
\begin{equation}
 \ell n\,\frac{\log z}{2\pi i}\delta .
 \label{iv:k44:eq:OC.15}
\end{equation}
Exponentiation gives \(z^{\ell n}\), with inverse
\(z^{-\ell n}\). The source-period and fixed
delta-character terms stay in the two full attachments.

Write \(E\) for the ordinary forward endpoint and
\(E_{\rm cap}\) for its full root-cap map. Its
finite equation is
\(A_{\rm final}E_{\rm cap}=E_{\rm cap}A_{\rm initial}\).
A possible lifted deck discrepancy has iterate
\(B_\lambda^{ma}\), while both root norms are
\(B_\lambda^n\); contraction forces \(a=0\).
The underlying source and Cartier line at \(v\) and
\(v+\alpha\) are identified by
\((P,z,\xi)\mapsto(P,z,\xi)\), whose inverse is itself.
The full Cartier map \(J_i\) and canonical arrow
\(\widehat D_i\) of part~\ref{iv:k44:part:3} are
therefore the same on both copies. Put
\(\eta=e^{2\pi i\ell n/m}\); then
\(A_{\rm final}=\eta A_{\rm initial}\).
The arrow
\(U_i=A_{\rm initial}\widehat D_i^{-1}\), with inverse
\(\widehat D_iA_{\rm initial}^{-1}\), is a full
translation lift on each generic compact source fibre.
Its commutation with \(E_{\rm cap}\) gives
\[
 \widehat D_i E_{\rm cap}\widehat D_i^{-1}
                  =\eta^{-1}E_{\rm cap}.
\]
The canonical root arrow has source action
\((z,X,Y)\mapsto(\zeta_mz,\zeta_3^2X,Y)\).
For a target-base multiplier its full line action gives
\(\widehat D_iM_f\widehat D_i^{-1}
       =M_{f(\zeta_m^{-1}z)}\).
Consequently the maps
\[
 \widehat E_i=M_{z^{-\ell n}}E_{\rm cap},\qquad
 \widehat E_i^{-1}=E_{\rm cap}^{-1}M_{z^{\ell n}}
\]
commute with \(\widehat D_i\). If the full coefficient
of \(E_{\rm cap}\) at its source point is \(a(P,z)\),
these maps are
\[
\begin{aligned}
 (P,z,\xi)&\longmapsto
      (P+T(z),z,z^{-\ell n}a(P,z)\xi),\\
 (P',z,\xi')&\longmapsto
      (P'-T(z),z,z^{\ell n}a(P'-T(z),z)^{-1}\xi').
\end{aligned}
\]
Thus \(J_i\widehat E_iJ_i^{-1}\) and
\(J_i\widehat E_i^{-1}J_i^{-1}\) descend as reciprocal
meromorphic maps of the original line.

The attachment square is
\begin{equation}
 \Phi_{\rm final}E=E_{\rm cap}\Phi_{\rm initial}.
 \label{iv:k44:eq:OC.16}
\end{equation}
The full cochain gives
\(\Phi_{\rm final}=M_{z^{\ell n}}\Phi_{\rm initial}\);
hence
\(\widehat E_i\Phi_{\rm initial}=\Phi_{\rm initial}E\).
On a generic compact fibre
\(H_i=\Phi_{\rm initial}J_i\), with inverse
\(J_i^{-1}\Phi_{\rm initial}^{-1}\), is a full
base-preserving source-translation line map. Its
constant-automorphy representative commutes with
\(\widehat E_i\). Therefore
\[
 E=\Phi_{\rm initial}^{-1}\widehat E_i\Phi_{\rm initial}
     =J_i\widehat E_iJ_i^{-1},\qquad
 E^{-1}=J_i\widehat E_i^{-1}J_i^{-1}.
\]
The descended maps are exactly the ordinary endpoint
and its inverse, including the source-period, line
unit and fixed delta-character terms. The source and
full mixed-cusp extension of
part~\ref{iv:k44:part:3} now give
\cref{iv:k44:eq:OC.9} with a rational base function \(f\).
Its complete cap map and inverse are
\(c_iL_i^p\) and \(L_i^{-p}c_i^{-1}\), where
\[
 c_i=f(t_i(z_i))z_i^{pe_i+\ell n}u_i(z_i)^p .
\]
The full coefficient is an invertible unit exactly at
\begin{equation}
 m\operatorname{ord}_if+pe_i=-\ell n .
 \label{iv:k44:eq:OC.17}
\end{equation}
This equation gives its root invariance, including
all unit terms. Since \(e_i\equiv k\pmod m\), it
also gives the finite square
\[
 L_i^pA_{i,v}L_i^{-p}
    =\zeta_3^{-p}A_{i,v}
    =e^{2\pi i\ell n/m}A_{i,v}=A_{i,v+\alpha}.
\]
The fixed line character commutes with the full coefficient.
Inversion supplies the inverse square. All other
noncusp sites have the fixed-scalar order equation.
Taking the rational divisor degree gives
\begin{equation}
 v_c=\frac p3+\frac{\ell n}{m},\qquad
 3v_c-p=\frac{\ell n}{k}.
 \label{iv:k44:eq:OC.18}
\end{equation}
The left side is integral and \(n=\pm1\), so
\begin{equation}
 \ell=Nk,\qquad N\in\mathbb Z .
 \label{iv:k44:eq:OC.19}
\end{equation}

The full endpoint-to-initial map of
\cref{night:P3K.37} is \(\widetilde C_r\), with
source translation \(-2nG\), from \(r'=\zeta_3r\)
to \(r\). Its inverse \(D_r\) is the forward
endpoint, with \(p=2n\). For \(\ell=k\),
\cref{iv:k44:eq:OC.18} gives \(v_c=n\), hence
\begin{equation}
 (p,v_c)=(2n,n)=n(2,1).
 \label{iv:k44:eq:OC.20}
\end{equation}
This is precisely the inverse of the bounded closing
reindexing by the full source period. The root equality
\(p\equiv-n\pmod3\) gives the printed finite square.
The rational cube root, chosen constant delta factor
and closed Cox origin are included in \(\widetilde C_r\).

For comparison with \cref{iv:k77:eq:OF.7}, the exact
dictionary is \(R=J\), \(\chi=\rho_J\), \(\nu=n\),
and \(g_0^{(77)}=c_*g_0^{(37)}\), where
\(c_*=\exp(-4\pi ink/3)\).
Its inverse divides the last coefficient by \(c_*\).
Since \(c_*^3=1\), the cube equation is unchanged
and that closing map is exactly \(\widetilde C_r\).

Write \(D_v:Y_v\to Y_{v+1/3}\) for this full
forward endpoint. For \(N>0\) set
\(D_v^{[N]}=D_{v+(N-1)/3}\cdots D_v\);
set \(D_v^{[0]}=1\). For \(N<0\) use
\(D_v^{[N]}=D_{v+N/3}^{-1}\cdots D_{v-1/3}^{-1}\).
Its inverse is \(D_{v+N/3}^{[-N]}\), and both
products telescope. These maps realize every winding
in \cref{iv:k44:eq:OC.19}.

For the reference family built from the initial cap
and annular data, let \(K_i(v)\) be its complete
local map into the constructed cap at that same \(v\).
The common scalar factor in the two cap actions makes
the fixed source and line coefficients of \(K_i\)
valid for every \(v\). Its shorter map is
\(K_i(v+1/3)^{-1}D_i(v)K_i(v)\), with inverse
\(K_i(v)^{-1}D_i(v)^{-1}K_i(v+1/3)\).
The annular arrows are \(K_i(v)F_i(v)\), with
reciprocal inverse. The fixed translations and line
units commute with the ordinary endpoint on the
constant-automorphy model, so these full finite and
annular squares glue with the same fan and character.

\item \textbf{The smooth collar and physical return.}
\phantomsection\label{iv:k44:part:5}
Let \(I_t:X_t\to Y_t\) be the interval comparison,
where \(Y\) is the reference family with the same
scalar path and its signed shorter endpoint.
Use its full family gluing arrows
\(E_X(s):X_s\to X_{1+s}\) and
\(E_Y(s):Y_s\to Y_{1+s}\) on an overlap
\(|s|<\eta\). Their ratio and inverse are
\[
 \begin{aligned}
 C(s)&=I_{1+s}E_X(s)I_s^{-1}E_Y(s)^{-1},\\
 C(s)^{-1}&=E_Y(s)I_sE_X(s)^{-1}I_{1+s}^{-1}.
 \end{aligned}
\]
The global endpoint calculation gives
\(C(s)=\mathcal D_{c(s)}\) on \(Y_{1+s}\).
Evaluation at one ordinary nonzero line vector shows
that \(c(s)\) is smooth and nonzero. Choose a
logarithm \(L(s)\) of this full function on a smaller
collar. Extend it to \(g(t)\), zero on the initial
collar and equal to \(L(t-1)\) on the terminal
collar, using a cutoff supported near the terminal end.
Then
\[
 J_t=\mathcal D_{e^{-g(t)}}I_t,\qquad
 J_t^{-1}=I_t^{-1}\mathcal D_{e^{g(t)}}
\]
satisfy \(J_{1+s}E_X(s)=E_Y(s)J_s\) on the whole
overlap, with the inverse identity. This gives smooth
descent with every parameter jet.

For a physical scalar \(c\), the fan-character
coefficient is \((A,D)=(1,c)^{P_{\rm fan}^{-1}}\).
The full vertex and Cox maps in
part~\ref{iv:k44:part:2}, with their reciprocals,
therefore realize \(\mathcal D_c\) on every chart.
Their derivatives give the normal maps. Differentiating
the full collar identity shows that these normal maps
and their inverses close at the parameter seam.

For the endpoint values write \(E_X=E_X(0)\),
\(E_Y=E_Y(0)\), \(C=C(0)\), and take reference
transport \(P_Y:Y_0\to Y_1\). The pulled-back
transport is \(P_X=I_1^{-1}P_YI_0\), with inverse
\(I_0^{-1}P_Y^{-1}I_1\). The exact physical identities are
\begin{equation}
 I_1E_XI_0^{-1}=CE_Y,\qquad
 I_0(E_X^{-1}P_X)I_0^{-1}
                    =E_Y^{-1}C^{-1}P_Y .
 \label{iv:k44:eq:OC.21}
\end{equation}
Choose a smooth
\(\theta(\tau)\) equal to zero and one on the
two endpoint collars, and a logarithm of \(c(0)\).
The isotopy and its inverse are
\[
 \begin{aligned}
 E_Y^{-1}\mathcal D_{\exp(-(1-\theta(\tau))\log c(0))}P_Y,\\
 P_Y^{-1}\mathcal D_{\exp((1-\theta(\tau))\log c(0))}E_Y .
 \end{aligned}
\]
They join the return in \cref{iv:k44:eq:OC.21}
to \(E_Y^{-1}P_Y\) on the same full source, line,
cap and normal charts. We now compare every scalar
path of the given winding with the circular iterate.
Write the original based path as
\(\lambda(t)=\lambda_0\exp L(t)\), where
\(L(0)=0\) and \(L(1)=2\pi i\ell\), and choose
the original root \(r_0^m=\lambda_0\). On the same
strict-contraction puncture set
\[
 \begin{aligned}
 L_s(t)&=(1-s)L(t)+s\,2\pi i\ell t,\\
 \lambda_s(t)&=\lambda_0e^{L_s(t)},&
 r_s(t)&=r_0e^{L_s(t)/m},&
 v_s(t)&=v_0+\frac{L_s(t)}{2\pi im}.
 \end{aligned}
\]
Here \(0\leq s,t\leq1\), \(e^{2\pi imv_0}=\lambda_0\),
and the chosen logarithm of \(r_0\) fixes the lift of
\(v_0\). If \(R_\lambda\) is the original contraction
bound, then
\[
 \operatorname{Re}L_s(t)=(1-s)\operatorname{Re}L(t)
 \leq\max\{0,\operatorname{Re}L(t)\}
 <\log\frac{R_\lambda}{|\lambda_0|}.
\]
Thus the whole square stays in the original puncture.
Its lifted endpoints are \(r_0\) and
\(r_0e^{2\pi i\ell/m}=\zeta_3^N r_0\), and
\(v_s(1)=v_0+N/3\), independently of \(s\).
Precompose all paths by one smooth function that is zero
and one on the respective endpoint collars. This changes
only their traversal. To compare that traversal with the
original one, interpolate the reparametrizations by
\((1-a)t+a\chi(t)\) and lift this square in the same
family; the forward and backward flows below give the
comparison. The endpoint values and their full closing
arrows are fixed throughout. We henceforth use these
constant endpoint collars.

Pull back the actual proper smooth \(r\)-family of
\cref{night:P3K.37} along \(r_s(t)\). Use the full
reference cap and annular identifications \(K_i(v)\)
from part~\ref{iv:k44:part:4}. In each source, line,
native-normal and finite-root collar, their parameter
products give a lift of \(\partial_s\). Prescribe these
products on protected collars, take the lift to be
\(\partial_s\) with zero vertical part on the endpoint
collars, and extend by a partition of unity. Average
over the physical circle and the finite root groups;
the prescribed products are equivariant, so this leaves
them fixed. The pulled-back total space over the compact
square is compact by properness. The resulting flow
\[
 H_{s,t}:Y_{v_0(t)}\longrightarrow Y_{v_s(t)}
\]
therefore exists on the entire square. Its inverse is
the backward flow; on the endpoint collars it is the
identity. On a reference cap the map and inverse are
the actual composites
\[
 \begin{aligned}
 K_i(v_s(t))^{-1}H^{\rm cap}_{s,t}K_i(v_0(t)),\\
 K_i(v_0(t))^{-1}(H^{\rm cap}_{s,t})^{-1}K_i(v_s(t)).
 \end{aligned}
\]
The full annular square with \(K_i(v)F_i(v)\) glues
these to the ordinary maps. Differentiating these full
composites includes every parameter derivative of
\(K_i\), \(F_i\), the source translations and their line
units; differentiating the inverse composites gives the
inverse tangent maps. In particular \(n=\pm1\), the
fixed character \(d\), every root sheet and every
normal coefficient are retained.

Transport a cut product \(P_{0,t}\) by
\(P_{s,t}=H_{s,t}P_{0,t}\), with inverse
\(P_{0,t}^{-1}H_{s,t}^{-1}\). The closing at its fixed
endpoints is the same full \(E_Y=D_{v_0}^{[N]}\),
including the cap conjugations just displayed. Any two
horizontal lifts with these prescribed collars are
joined by their affine interpolation; its forward and
backward flows give an isotopy of the cut products.
At \(s=1\) choose the circular product of the actual
\(w=r^3\) family. Since \(\lambda=w^k\), its path is
\(w(t)=r_0^3e^{2\pi iNt}\). Its full closing is the
chronological product \(D_{v_0}^{[N]}\) of
part~\ref{iv:k44:part:4}. Concatenating the closed cut
products gives the signed \(N\)-fold shorter return;
for \(N<0\) use the displayed reverse product of
inverse \(D\)'s and the backward cut transports, and
for \(N=0\) use the constant product. Hence
\(E_Y^{-1}P_Y\) has that isotopy class for every original
scalar path. The exact \(I_t,J_t,C(s)\) identities above
carry this comparison back to every original varying
affine source, line and cap loop, with their full
parameter collars. For fixed scalar the reference
family is constant, and those collar maps give a smooth
trivialization.

The full normal and period comparisons of
\cref{night:P3K.37,night:P3K.65} give shorter classes
\(-k\) and \(0\) on the negative and positive
component fans, with both norm signs and their
transported finite character. The characteristic
algorithm in parts~\ref{iv:k77:part:1}--\ref{iv:k77:part:4}
of \cref{night:P3K.77} gives \(A_{\rm short}(P)=S_k(P)\) on every transported
fan. Thus the return is
\(N A_{\rm short}(P)\) in the stated oriented convention.
\end{enumerate}
\end{proof}

\begin{theorem}[Reflected selected-cusp returns]\hypertarget{tag-02UQ}{}\label{night:P3K.45}
\StatementRecord{night:P3K.45}{false}{02UQ}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.40}, \SeriesRef{night:P3K.68}}
\hypertarget{tag-01UJ}{}\label{iv:correction:P3K.45}
\StatementRecord{iv:correction:P3K.45}{proved}{01UJ}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.45}}
Use the selected-cusp source family of
\cref{night:P3F.54,night:P3F.56}, its positive \(\rho\)-loop,
fixed sufficiently small nonzero scalar, given \(III^*\) cap
with its finite character and annular maps, and the coalescing
finite pair with its unmodified ordinary charts. For an index-one
unimodular periodic cusp fan \(T\), put \(J=\operatorname{diag}(-1,1)\) on its
marked physical-height lattice. The full half-source map carries
the family with fan \(T\) to the family with fan \(J(T)\).
The positive returns are conjugate by the orientation-preserving
half-turn transport constructed below.

For the initial fan of \cref{night:P3F.56}, the reflected fan
has diagonal \([0,e_1+e_2]\) in the marked unit parallelogram,
and its positive return has oriented class
\[
                 [\Sigma_{\Phi,J(T)}]=-1\in\mathbb Z/28.
\]
The directed fixed-edge flop of \cref{iv:correction:P3K.40}
has class \(-7=21\) with its specified physical return.
\end{theorem}
\begin{proof}\leavevmode\par
\paragraph{The full source, line and toric map.}\phantomsection\label{iv:k45:part:source-line}

Use the physical source equation and ordered node maps of
\cref{night:P3F.54}. A positive half \(\rho\)-turn is one
positive turn about the selected \(u\)-puncture. The numerator
root in
\[
 \xi=\frac{y-X\sqrt{X+a(u)}}{\sqrt{X+u}},\qquad
 \eta=\frac{y+X\sqrt{X+a(u)}}{\sqrt{X+u}}
\]
changes sign, while the denominator root keeps its extending
branch. The nodal endpoint exchanges \(\xi,\eta\), with
the same exchange as inverse. The full short-Weierstrass
coordinate map and inverse in
\hyperref[iv:f54:part:tate-line]{the Tate comparison}
identify this endpoint with \(Z\mapsto Z^{-1}\), keeping
\(q_T\) fixed and sending the marked Picard point \(P\)
to \(P^{-1}\).

For the full theta ratio
\(f_P(Z)=\Theta(Z/P)/\Theta(Z)\), the identity
in \cref{iv:f54:eq:SM.11} gives
\begin{equation}
                   f_{P^{-1}}(Z^{-1})=P f_P(Z).
 \label{iv:k45:eq:RF.1}
\end{equation}
The resulting Cartier-line arrow and inverse are
\[
 J_P(Z,V)=(Z^{-1},PV),\qquad
 J_P^{-1}(Z',V')=((Z')^{-1},P^{-1}V').
\]
They act on the corresponding fractional line modules through
the divisor of \(f_P\), so their coefficients include the
divisor and its full unit. Reindex by the target source period
\[
 D_{P^{-1}}(Z',V')=(q_TZ',P^{-1}V'),\qquad
 D_{P^{-1}}^{-1}(Z',V')=(q_T^{-1}Z',PV').
\]
Its line factor cancels that of \(J_P\). Thus the full
node-annulus map is
\begin{equation}
                   (Z,V,q_T)\longmapsto(q_T/Z,V,q_T).
 \label{iv:k45:eq:RF.2}
\end{equation}
Write \(I\) for this map together with
\(\rho\mapsto-\rho\). Its inverse has the same formula
in the continued marking; both composites fix \(Z,V,q_T,\rho\).

The source suspension on the same collar has full expression
\(B(Z,V)=(g^{-1}Z,\lambda q C V)\), and its continued
expression is \(B'(Z,V)=(gZ,\lambda q C V)\).
Their inverses multiply by the reciprocal source and line
coefficients. Substitution into \eqref{iv:k45:eq:RF.2}
gives \(IB=B'I\), including the full factor \(\lambda q C\).
The original base point is recovered by the analytic inverse
of \(q_T=Q_u(q)\) from \cref{iv:f54:eq:SM.8}; hence
all coefficients and derivatives are evaluated at that same
base point. This also transports the full Hom-line map.

The \(III^*\) root charts, division section, unit root and
finite character extend over the small \(u\)-disc, as in
\hyperref[iv:f54:part:tate-line]{the full cap comparison}.
Their ordinary-to-cap arrows and inverses are the continued
zero-cochain translations in the
\hyperref[iv:f51:part:cartier-maps]{Cartier-line comparison}.
The half transport carries those complete coefficients; its
second iterate returns them to their original charts. The
ordinary exterior uses the same source and line maps.

Write \(q_T=\kappa q\), retaining its full nonzero annular
unit. Pullback of a target character by
\eqref{iv:k45:eq:RF.2} is
\begin{equation}
          Z^mV^nq^\ell\longmapsto
             \kappa^m Z^{-m}V^nq^{\ell+m}.
 \label{iv:k45:eq:RF.3}
\end{equation}
The exponent map sends \((m,n,\ell)\) to
\((-m,n,\ell+m)\). Applying it again gives
\((m,n,\ell)\), and the second coefficient is
\(\kappa^{-m}\), cancelling the first one. Here \(u,q\)
and \(q_T\) have returned to the same values. The dual
cone-height map is
\begin{equation}
                 (v_Z,v_V,h)\mapsto(-v_Z+h,v_V,h).
 \label{iv:k45:eq:RF.4}
\end{equation}
It too is its own inverse. On height one it is
\(p\mapsto Jp+e_1\); the period translation by \(e_1\)
identifies the target with \(J(T)\), with inverse translation
by \(-e_1\). These inverse lattice maps identify the matched
dual-cone semigroups. Multiplication by \(\kappa^m\) and
its reciprocal gives inverse maps of their actual chart rings.
They extend over every unimodular chart and intertwine the
full source and line periods, so they descend to the compact
models. Their \(V\)-coordinate preserves the physical
\(\delta\)-circle and its orientation. The holomorphic
chart isomorphisms preserve the complex fibre orientation.

\paragraph{The two-component family and its return arrows.}\phantomsection\label{iv:k45:part:return-arrows}

On the \(\rho\)-cover take the two families with fans
\(T\) and \(J(T)\). The full map \(I\) exchanges them
over \(\rho\mapsto-\rho\). Its square is the identity
on the source, line, toric charts and continued finite caps.
Their disjoint union therefore descends to a proper smooth
family over the punctured \(u\)-disc, with two fibre
components labelled \(T,J(T)\) at the initial point.

Choose a smooth horizontal field tangent to the prescribed
collars. Average it under the displayed involution and the
physical circle; these commuting actions preserve the
projection and collars, so the averaged field still projects
to the chosen base field. Its transport around one positive
\(u\)-loop gives
\begin{equation}
           \alpha:X_T\longrightarrow X_{J(T)},\qquad
           \beta:X_{J(T)}\longrightarrow X_T.
 \label{iv:k45:eq:RF.5}
\end{equation}
The inverse arrows are the reverse horizontal transports,
with the corresponding endpoints. Restricting two successive
transports to either component is the positive \(\rho\)-return
of its pulled-back family. Thus
\begin{equation}
                \Phi_T=\beta\alpha,\qquad
                \Phi_{J(T)}=\alpha\beta
                       =\alpha\Phi_T\alpha^{-1}.
 \label{iv:k45:eq:RF.6}
\end{equation}
The inverse returns are \(\alpha^{-1}\beta^{-1}\) and
\(\beta^{-1}\alpha^{-1}\), respectively. Interpolating
the horizontal fields gives isotopies of these transports
with the same prescribed family endpoints. Since \(\alpha\)
preserves the fibre orientation, the fixed homomorphism from
the oriented sphere mapping-class group to
\(\Theta_7\cong\mathbb Z/28\) sends the conjugate returns
in \eqref{iv:k45:eq:RF.6} to the same element.

\paragraph{The reflected diagonal and its physical class.}\phantomsection\label{iv:k45:part:diagonal}

The initial physical-height atlas has the two triangles
\begin{equation}
       (0,e_1,e_2),\qquad(e_1,e_2,e_1+e_2),
 \label{iv:k45:eq:RF.7}
\end{equation}
and their lattice translates. Its edge directions are
\(e_1,e_2,e_1-e_2\), with physical edge \(e_2\).
The affine involution \(p\mapsto Jp+e_1\) sends these
triangles to
\[
 (e_1,0,e_1+e_2),\qquad(0,e_1+e_2,e_2),
\]
and the same involution recovers the original pair. Thus it
replaces the diagonal \([e_1,e_2]\) by
\([0,e_1+e_2]\), retaining both axis directions. This is
the periodic diagonal-edge flop \(C_2\) in the marked
physical-height atlas.

The \hyperref[iv:k68:part:physical-transfer]{physical line
and cap transfer} of \cref{night:P3K.68} gives the initial
positive \(\rho\)-return the pair
\((k_M,\ell_M)=(-6,0)\) and class \(-1\).
The full conjugacy \eqref{iv:k45:eq:RF.6} therefore gives
\begin{equation}
                    [\Sigma_{\Phi,J(T)}]=-1
                             \quad\text{in }\mathbb Z/28.
 \label{iv:k45:eq:RF.8}
\end{equation}
For the directed physical fixed-edge flop,
\cref{iv:correction:P3K.40} uses its full Cox conjugation
with right integer \(-6\) and the same positive physical
central generator. It carries the initial class \(-1\)
to \(-1-6=-7=21\). These are the classes of the two
specified family maps and their oriented return constructions.
\end{proof}

\begin{theorem}[The reflected selected-cusp characteristic pair]\hypertarget{tag-02UR}{}\label{night:P3K.46}\hypertarget{tag-01UK}{}\label{iv:correction:P3K.46}
\StatementRecord{night:P3K.46}{false}{02UR}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.40}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.45}, \SeriesRef{night:P3K.68}}
\StatementRecord{iv:correction:P3K.46}{proved}{01UK}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.46}}
Use the selected-cusp positive \(\rho\)-loop of
\cref{night:P3F.54,night:P3F.56,night:P3K.45}, with
\(a(u)=\rho^2\), at the given fixed small nonzero scalar.
Keep the specified \(III^*\) cap with its finite character
and full annular maps, and the unmodified coalescing finite pair.
Let \(T\) be the initial physical \(\delta\)-fan and let
\(T'=J(T)\), \(J=\operatorname{diag}(-1,1)\), be its
reflection obtained by flopping the nonfixed diagonal \(C_2\).
Use the transported Cox product at the retained fixed edge \(C_0\).

For \(K=T,T'\), let \(P_K\) be the quotient of the positive
parameter family completed by \(D^3\times S^2\times S^1_\rho\)
in that product. Let \(X_K\) be its completed fibre and
\(f_K:X_K\to X_K\) its positive quotient return. Put
\[
 N_K=(X_K\times\mathbb R)/((x,t)\sim(f_K(x),t+1))
\]
for the Jin completion. Write \(M_K\) for the physical
line and \(U_K=M_K^{-1}\) for its meridian-one dual.
The full source and cap maps give degree-one diffeomorphisms
\(P_T\to P_{T'}\) and \(N_T\to N_{T'}\), with mutually
inverse lifts carrying these lines. The characteristic pairs are
\[
 \begin{aligned}
 \bigl(k_U(P_{T'}),\ell_U(P_{T'})\bigr)&=(-6,0),\\
 \bigl(k_U(N_{T'}),\ell_U(N_{T'})\bigr)&=(6,0),\\
 \bigl(k_M(N_{T'}),\ell_M(N_{T'})\bigr)&=(-6,0).
 \end{aligned}
\]
Here \(k_L(X)=\langle c_1(L)^3,[X]\rangle\) and
\(\ell_L(X)=\langle p_1(TX)c_1(L),[X]\rangle\).
The physical return and its native relative coordinates in the
specified fixed-edge product are
\[
 [\Phi_{T'}]=-1\in\mathbb Z/28,\qquad
 (m_{C_0},n_{C_0},s)=(0,-6,-1),
 \quad s\in\mathbb Z/28.
\]
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par
\paragraph{The transported physical and meridian lines.}
\phantomsection\label{iv:k46:part:line-convention}
For \(K=T,T'\), let \(M_K\) be the line of the actual
physical \(\delta\)-circle, with the Cox, ordinary and
\(III^*\)-cap markings carried by
the paragraph \hyperref[iv:k45:part:source-line]{\emph{The full source, line and toric map}} of \cref{iv:correction:P3K.45}, and put \(U_K=M_K^{-1}\).
Apply the Hermitian coefficient dictionary
in \cref{iv:k68:eq:dual-line} in each of these transported frames:
\[
 D_K(z e_K)=z^{-1}e_K^*,\qquad
 D_K^{-1}(\xi e_K^*)=\xi^{-1}e_K .
\]
For every actual transition \(e'_K=h e_K\), its dual transition
is \(e_K'^*=h^{-1}e_K^*\), retaining the entire unit \(h\).
More generally, an actual ordinary, root-cap or closing arrow
\(\ell(p,z)=(f(p),c(p)z)\) has reciprocal
\((p',z')\mapsto(f^{-1}p',c(f^{-1}p')^{-1}z')\).
Its transported dual arrow and inverse are
\[
 \ell^\vee(p,\xi)=(f(p),c(p)^{-1}\xi),\qquad
 (\ell^\vee)^{-1}(p',\xi')
       =(f^{-1}p',c(f^{-1}p')\xi').
\]
Thus the specific finite character \(\chi\) of the given
\(III^*\) root cap becomes \(\chi^{-1}\), with the same
source arrow, and every inverse evaluates the full coefficient
at its recovered point.

On the ordered normal spinor in these Cox and Cartier frames,
use the cap dictionary of the paragraph \hyperref[iv:k68:part:spinor-map]{\emph{The quaternionic map on both caps}} of \cref{iv:correction:P3K.6}:
\[
 Q(a,b)=(\overline b,-\overline a),\qquad Q^{-1}=-Q,\qquad
 T_{[v]}:\mathbb C Qv\longrightarrow(\mathbb Cv)^*,
 \quad z\longmapsto\det(z,\,\cdot\,),
\]
\[
 T_{[v]}^{-1}(\varphi)=\frac{\varphi(v)}{\|v\|^2}Qv.
\]
In that dictionary \(T_{[v]}(Qv/\|v\|^2)=D_K(v)\).
Its \(Q,-Q\) maps on the two normal spinor discs and
\(y\mapsto-y\) on the normal three-disc therefore carry
these very coefficient frames and their dual circle characters.

For each \(K\), use its transported Cox coordinate \(q_H\)
to mark \(\mathscr L_K=D^4_y\times S^3_{q_H}\) and
\(\mathscr R_K=S^3_y\times D^4_{q_H}\).
The precise transfer dictionary of
the paragraph \hyperref[iv:k68:part:physical-transfer]{\emph{The physical transfer and its inverse clutch}} of \cref{iv:correction:P3K.6} sends the physical
pieces to \(-\mathscr R_K,-\mathscr L_K\) by
\((u,y')\mapsto(\mathcal R(y'),u)\), with reciprocal
\((y,q_H)\mapsto(q_H,\mathcal R(y))\), where
\(\mathcal R(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
For \(U_K\) the maps are the reciprocal factor exchanges
\((u,y)\mapsto(y,u)\) and \((y,q_H)\mapsto(q_H,y)\),
with pieces \(+\mathscr R_K,+\mathscr L_K\).
For the actual first-to-second boundary arrow \(F_K\),
\cref{iv:k68:eq:PL.1,iv:k68:eq:PL.2} consequently give
\[
 \lambda_{M_K}(F_K)=-\Sigma_{F_K^{-1}},\qquad
 \lambda_{U_K}(F_K)=\Sigma_{F_K^{-1}} .
\]
These are applications with the source, normal frame, finite
character and full line arrows just specified. On either
oriented Jin completion the same dictionary gives
\(c_1(M_K)=-c_1(U_K)\), negating both odd characteristic
pairings and their index.

\paragraph{The fixed-edge charts and target source period.}
\phantomsection\label{iv:k46:part:fixed-chart}

Use the physical height \(q\) and the marked source product of
the paragraphs \hyperref[iv:k40:part:source-product]{\emph{The source product}} of \cref{iv:correction:P3K.40} and \hyperref[iv:k42:part:cartier-cox]{\emph{The Cartier-to-Cox coordinate map}} of \cref{night:P3K.42}.
On the positive parameter circle \(\rho\ne0\), the full Tate
base map is \(q_T=Q_\rho(q)=\kappa(q,\rho)q\).
The unit \(\kappa\) is nonzero on the chosen uniform collar,
and \(Q_\rho^{-1}\) is its analytic inverse, as in
\cref{iv:f54:eq:SM.8}. In particular the unchanged Tate base
point has the same physical height \(q\).

On the common torus the first source fixed-edge chart is
\begin{equation}
 Z=z,\qquad V=c_1,\qquad q=zc_0c_1.
 \label{iv:k46:eq:RC.1}
\end{equation}
Its inverse coordinate formulas are
\(z=Z,c_0=q/(ZV),c_1=V\). These are the dual-cone
coordinates of \((0,e_1,e_2)\). The neighboring triangle
\((0,e_2-e_1,e_2)\) has coordinates
\[
 w=z^{-1},\qquad \widetilde c_0=zc_0,\qquad
 \widetilde c_1=zc_1,\qquad q=w\widetilde c_0\widetilde c_1.
\]
The inverse overlap is \(z=w^{-1},c_i=w\widetilde c_i\).
On its torus \(Z=w^{-1},V=w\widetilde c_1\), with the same \(q\).
These are the two full source normal products in
\cref{iv:k40:eq:SF.2,iv:k42:eq:SP.11b}; their physical
\(\delta\)-weights on the normal coordinates are \((-1,+1)\).

The reflected triangles are
\((0,e_1,e_1+e_2)\) and \((0,e_2,e_1+e_2)\),
with respective dual-cone coordinates
\begin{equation}
 \left(\frac qZ,\frac ZV,V\right),\qquad
 \left(\frac qV,\frac VZ,Z\right).
 \label{iv:k46:eq:RC.2}
\end{equation}
For those triples \((\xi_0,\xi_1,\xi_2)\) and
\((\eta_0,\eta_1,\eta_2)\), the inverse character maps are
\[
 (Z,V,q)=(\xi_1\xi_2,\xi_2,\xi_0\xi_1\xi_2),\qquad
 (Z,V,q)=(\eta_2,\eta_1\eta_2,\eta_0\eta_1\eta_2).
\]
They recover the same physical height. For the fixed edge
\([0,e_2]\), write the second triple as
\begin{equation}
 z'=Z',\qquad d_0=\frac q{V'},\qquad
 d_1=\frac{V'}{Z'},\qquad q=z'd_0d_1.
 \label{iv:k46:eq:RC.3}
\end{equation}
Its inverse is \(Z'=z',V'=z'd_1,q=z'd_0d_1\).
The neighboring triangle \((-e_1,0,e_2)\) has
\[
 w'=(z')^{-1},\qquad \widetilde d_0=z'd_0,\qquad
 \widetilde d_1=z'd_1,\qquad q=w'\widetilde d_0\widetilde d_1.
\]
Here the inverse overlap is \(z'=(w')^{-1},d_i=w'\widetilde d_i\),
and its torus coordinates are \(Z'=(w')^{-1},V'=\widetilde d_1\).
Thus both source and target normal transitions multiply
by their displayed fixed-curve coordinate.

The full half-source arrow of
the paragraph \hyperref[iv:k45:part:source-line]{\emph{The full source, line and toric map}} of \cref{iv:correction:P3K.45} is
\begin{equation}
 I(Z,V,q_T,\rho)=(q_T/Z,V,q_T,-\rho).
 \label{iv:k46:eq:RC.4}
\end{equation}
Its inverse in the continued marking is
\(I^{-1}(Z',V',q_T,\rho')=(q_T/Z',V',q_T,-\rho')\).
The double-cover parameter \(u=a^{-1}(\rho^2)\) shows that
\(q_T\) and \(q\) have the same values at \(\rho\) and
\(-\rho\). Define \(\alpha(q,\rho)\) to be the full line
multiplier of the target source period at parameter \(-\rho\),
pulled back to the source parameter \(\rho\). Its continued
Picard marking is the one in
\cref{iv:f54:eq:SM.9,iv:k45:eq:RF.1}.
On the punctured Tate collar the target period and inverse are
\begin{equation}
 \begin{aligned}
 H_{\rm tar}(Z',V',q)&=(\kappa(q,\rho)qZ',
                                  \alpha(q,\rho)V',q),\\
 H_{\rm tar}^{-1}(Z',V',q)&=
       (Z'/(\kappa(q,\rho)q),\alpha(q,\rho)^{-1}V',q).
 \end{aligned}
 \label{iv:k46:eq:RC.5}
\end{equation}
Every coefficient is evaluated at the unchanged physical
height. Its inverse line coefficient has the same target marking.
Composition with \eqref{iv:k46:eq:RC.4} gives
\begin{equation}
 R(Z,V,q,\rho)=(Z^{-1},\alpha(q,\rho)^{-1}V,q,-\rho).
 \label{iv:k46:eq:RC.6}
\end{equation}
Indeed \((q_T/Z)/(\kappa q)=Z^{-1}\); this identity
cancels the entire \(\kappa\), including its parameter winding.
The inverse is
\[
 R^{-1}(Z',V',q,\rho')=
       ((Z')^{-1},\alpha(q,-\rho')V',q,-\rho').
\]
Its two composites are the identity, with the full line unit
evaluated at the recovered parameter.

Substitution of \eqref{iv:k46:eq:RC.1} into
\eqref{iv:k46:eq:RC.3} gives
\begin{equation}
 z'=z^{-1},\qquad d_0=\alpha zc_0,\qquad
 d_1=\alpha^{-1}zc_1,\qquad \rho'=-\rho.
 \label{iv:k46:eq:RC.7}
\end{equation}
The first source chart maps to the second target chart as
\begin{equation}
 w'=z,\qquad \widetilde d_0=\alpha c_0,\qquad
 \widetilde d_1=\alpha^{-1}c_1,\qquad \rho'=-\rho.
 \label{iv:k46:eq:RC.8}
\end{equation}
The second source chart maps to the first target chart as
\[
 z'=w,\qquad d_0=\alpha\widetilde c_0,\qquad
 d_1=\alpha^{-1}\widetilde c_1,\qquad \rho'=-\rho.
\]
For the inverse put \(\alpha_-=\alpha(q,-\rho')\) and
\(\rho=-\rho'\). The two inverse chart maps are
\[
 \begin{aligned}
 (z,c_0,c_1)&=(w',\alpha_-^{-1}\widetilde d_0,
                         \alpha_-\widetilde d_1),\\
 (w,\widetilde c_0,\widetilde c_1)&=
             (z',\alpha_-^{-1}d_0,\alpha_-d_1).
 \end{aligned}
\]
In the first row \(q=w'\widetilde d_0\widetilde d_1\); in the second row
\(q=z'd_0d_1\). The equations give the same source value
of \(q\), so substitution recovers every full unit and both
normal coordinates. Both maps extend over the two endpoints
of the fixed curve and over height zero. They preserve
\(q\) and the physical \(\delta\)-action with weights
\((-1,+1)\), including its circle orientation.

The fixed-curve coordinate in these charts is the ordered
normalization coordinate of \cref{iv:k40:eq:SF.1}:
\[
 z_\rho(s)=\frac{s-\rho}{s+\rho},\qquad
 s=\rho\frac{1+z}{1-z},\qquad
 z_{-\rho}(s)=z_\rho(s)^{-1}.
\]
These reciprocal fractional-linear maps extend over the entire
projective line. They send the two ordered branches to \(0,\infty\)
and the zero section to \(1\). Those three marked values determine
the coordinate uniquely; the Tate and normalization coordinates
therefore agree on the fixed curve. The chart arrows above carry
this source coordinate together with its full normal product.

\paragraph{The Cox product and cap extension.}
\phantomsection\label{iv:k46:part:cap-map}

The full coefficient in \cref{iv:k46:eq:RC.7} is a nonzero
function \(\alpha(q,\rho)\) on a uniform height disc and the
closed parameter annulus. Normal dilation
\((z,c_0,c_1)\mapsto(z,tc_0,tc_1)\), whose inverse for \(t>0\)
divides both normal coordinates by \(t\), changes \(q\) to \(t^2q\).
Conjugating the fixed-edge arrow by these two maps gives
\begin{equation}
 \alpha_t(q,\rho)=\alpha(t^2q,\rho),\qquad 0\le t\le1.
 \label{iv:k46:eq:RC.9}
\end{equation}
At \(t=0\) its two reciprocal normal coefficients are
\(a(\rho)=\alpha(0,\rho)\) and \(a(\rho)^{-1}\).
The path \(a_s=a|a|^{-s}\), \(0\le s\le1\), then ends at
\begin{equation}
 \tau(\rho)=a(\rho)/|a(\rho)|.
 \label{iv:k46:eq:RC.10}
\end{equation}
This closed function retains the entire parameter winding of \(a\).
For a smooth joined path, fix a smooth
\(\beta:[0,1]\to[0,1]\) equal to zero near zero and one near one,
and put
\[
 \gamma_s(q,\rho)=
 \begin{cases}
 \alpha((1-\beta(2s))^2q,\rho),&0\le s\le\tfrac12,\\
 a(\rho)|a(\rho)|^{-\beta(2s-1)},&\tfrac12\le s\le1.
 \end{cases}
\]
Both expressions are identically \(a(\rho)\) near the join.
Thus every parameter derivative matches there, and
\(\gamma_0=\alpha,\gamma_1=\tau\). All coefficients and their
reciprocals are smooth and periodic on the full parameter annulus.

Use the Cox normal bundle with \(\|a\|=1\), \(b\in\mathbb C^2\),
and auxiliary equivalence
\((a,b)\sim(e^{i\phi}a,e^{-i\phi}b)\).
On \(a_0\ne0\) its chart is
\(z=a_1/a_0,c_i=a_0b_i\); on \(a_1\ne0\) it is
\(w=a_0/a_1,\widetilde c_i=a_1b_i\).
For example the first inverse chooses any unit \(a\) with
\(a_1/a_0=z\) and puts \(b_i=c_i/a_0\); another choice is
exactly the auxiliary circle orbit. The second inverse uses
\(b_i=\widetilde c_i/a_1\). In both charts the physical height is
\[
 q=a_0a_1b_0b_1.
\]
The full joined family of normal maps is
\[
 \mathcal F_s[a_0,a_1;b_0,b_1;\rho]
  =[a_1,a_0;\gamma_s(q,\rho)b_0,
                  \gamma_s(q,\rho)^{-1}b_1;-\rho].
\]
It respects the auxiliary circle and preserves \(q\).
At a target point compute \(q=a'_0a'_1b'_0b'_1\), put
\(g_-=\gamma_s(q,-\rho')\), and recover
\[
 \rho=-\rho',\qquad
 (a_0,a_1;b_0,b_1)
       =(a'_1,a'_0;g_-^{-1}b'_0,g_-b'_1).
\]
Both composites are the identity, including every full coefficient.
The maps commute with the physical weights \((-1,+1)\) on \(b\).
The unitary endpoint is
\begin{equation}
 [a_0,a_1;b_0,b_1;\rho]\longmapsto
 [a_1,a_0;\tau(\rho)b_0,\tau(\rho)^{-1}b_1;-\rho].
 \label{iv:k46:eq:RC.11}
\end{equation}
Its target chart has
\(d_0=\tau zc_0,d_1=\tau^{-1}zc_1,z'=z^{-1}\), exactly
the endpoint of \cref{iv:k46:eq:RC.7}.

On the nonzero normal bundle put \(r_b=\|b\|\) and use the
quaternion convention of
the paragraphs \hyperref[iv:k40:part:common-boundary]{\emph{The common boundary map}} of \cref{iv:correction:P3K.40} and \hyperref[iv:k42:part:cartier-cox]{\emph{The Cartier-to-Cox coordinate map}} of \cref{night:P3K.42}:
\[
 u=a_0+ja_1,\qquad
 v=(b_0+j\overline{b_1})/r_b,\qquad
 h=uiu^{-1},\qquad q_H=uv.
\]
This gives the product \((h,q_H,r_b)\in S^2\times S^3\times
\mathbb R_{>0}\). Its inverse chooses a unit \(u\) over \(h\),
sets \(v=u^{-1}q_H=v_0+jv_1\), reads the two coefficients
of \(u\) as \(a\), and takes
\(b=r_b(v_0,\overline{v_1})\).
Changing \(u\) to \(ue^{i\phi}\) changes \(v\) to
\(e^{-i\phi}v\) and is precisely the auxiliary circle.
The positive factor \(r_b\) and its inverse are included.

Set \(r_0=ji\) and \(d=-i=\exp(-\pi i/2)\). Direct multiplication
gives
\begin{equation}
 r_0(a_0+ja_1)d=a_1+ja_0,\qquad
 \tau b_0+j\overline{\tau^{-1}b_1}
                =(b_0+j\overline{b_1})\tau .
 \label{iv:k46:eq:RC.12}
\end{equation}
Thus \(u'=r_0ud,\ v'=v\tau\), and
\(udu^{-1}=\exp(-\pi h/2)\). The endpoint acts on the actual
normal-sphere product by
\begin{equation}
 (h,q_H,\rho)\longmapsto
 \bigl(r_0hr_0^{-1},
       r_0\exp(-\pi h/2)q_H\tau(\rho),-\rho\bigr).
 \label{iv:k46:eq:RC.13}
\end{equation}
The factors \(r_0\) and \(d\) together give this exact linear
lift of the Cox source-coordinate interchange.

On \(D^3\subset\operatorname{Im}\mathbb H\), the cap extension is
\begin{equation}
 \mathcal E_0(y,q_H,\rho)=
 \bigl(r_0yr_0^{-1},
       r_0\exp(-\pi y/2)q_H\tau(\rho),-\rho\bigr).
 \label{iv:k46:eq:RC.14}
\end{equation}
At a target point its inverse recovers
\[
 \rho=-\rho',\qquad y=r_0^{-1}y'r_0,\qquad
 q_H=\exp(\pi y/2)r_0^{-1}q'_H\tau(-\rho')^{-1}.
\]
These formulas are smooth also at \(y=0\).
The exponential of the pure imaginary quaternion \(y\) is a
unit quaternion, so both composites cancel in their displayed order.

To arrange a full product collar, choose a smooth
\(\sigma:[0,1]\to[0,1]\) with \(\sigma(r)=r\) near zero
and \(\sigma(r)=1\) near one. Define
\[
 B_\nu(y)=
 \begin{cases}
 ((1-\nu)|y|+\nu\sigma(|y|))\,y/|y|,&y\ne0,\\
 0,&y=0,
 \end{cases}
 \qquad 0\le\nu\le1.
\]
It equals \(y\) near zero and equals \(y\) on the unit sphere.
Replacing \(y\) inside the exponential of
\cref{iv:k46:eq:RC.14} by \(B_\nu(y)\) defines
\(\mathcal E_\nu\). Its inverse is the same displayed formula
with \(\exp(\pi B_\nu(y)/2)\) at the recovered \(y\).
This is a smooth isotopy through diffeomorphisms, fixed on the
boundary, from \(\mathcal E_0\) to \(\mathcal E_1\).
On a whole collar \(y=rh\) of the unit sphere,
\(B_1(rh)=h\). There \(\mathcal E_1\) is exactly the map in
\cref{iv:k46:eq:RC.13} times the unchanged radial coordinate.
Consequently its value and all normal derivatives match that
product boundary arrow. Extend it to the outer half of the
two-sided collar by that same product formula; the reciprocal
product formula extends its inverse.

Each \(\mathcal E_\nu\) preserves the product orientation:
\(y\mapsto r_0yr_0^{-1}\) is a rotation, the fibre map is
left and right unit-quaternion multiplication, and
\(\rho\mapsto-\rho\) is the positive half rotation.
The derivative in this base--fibre order is block triangular.
The physical Hopf action is \(q_H\mapsto q_He^{-i\theta}\).
It commutes with these maps because \(\tau(\rho)\) is complex.
Writing \(z_H=q_Hiq_H^{-1}\) and
\(A_\nu(y)=r_0\exp(-\pi B_\nu(y)/2)\), their quotient maps are
\[
 (y,z_H,\rho)\longmapsto
 (r_0yr_0^{-1},A_\nu(y)z_HA_\nu(y)^{-1},-\rho).
\]
The inverse recovers \(\rho,y\) as above and then
\(z_H=A_\nu(y)^{-1}z'_HA_\nu(y)\).
This is a map of the actual oriented principal circle bundles.
For either associated line character its fibre map and inverse are
\([p,\xi]\mapsto[\mathcal E_\nu p,\xi]\) and
\([p',\xi]\mapsto[\mathcal E_\nu^{-1}p',\xi]\).
The quaternion conjugation on each meridian sphere is an oriented
rotation. Thus the meridian Euler class is carried with sign \(+1\).

It remains to carry the complete coefficient \(\alpha\) through
the cap gluing. Use \(\mathcal G_t=\mathcal F_{1-t}\), from
the unitary arrow to the original full arrow. Work on a whole
two-sided product collar of the chosen normal sphere, using the
normal product above and \(\log(r_b/\epsilon)\) as its transverse
coordinate \(\eta_c\). On the cap side choose a positive constant \(L\)
and use
\[
 y=(1+\eta_c/L)h,\qquad
 \eta_c=L(|y|-1),\qquad h=y/|y|,\qquad r_b=\epsilon e^{\eta_c} .
\]
Choose \(L\) large enough that the entire chosen inner collar
lies where \(\sigma(|y|)=1\). These reciprocal maps identify the
two sides and their product radial coordinates. Fix a smaller
closed subcollar inside this one.

All functions \(\gamma_s\) and their reciprocals are bounded
on the compact parameter circle and a common smaller tube.
Hence the images of that closed subcollar under every
\(\mathcal G_t\) lie in one larger two-sided collar. More
explicitly, a common bound \(C\ge1\) on
\(|\gamma_s|\) and \(|\gamma_s|^{-1}\) gives
\(C^{-1}r_b\le r'_b\le Cr_b\).
Also \(|q|=|a_0a_1b_0b_1|\le r_b^2/4\), so one sufficiently
small \(\epsilon\) places this entire track and its inverse
inside the same height disc.

On the target collar define the exact velocity
\[
 V_t=(\partial_t\mathcal G_t)\circ\mathcal G_t^{-1}.
\]
Choose a smooth collar cutoff \(\chi\) equal to one on a
neighborhood of this entire compact track and zero near both
ends of the larger collar. It may depend only on its transverse
coordinate, so is periodic in \(\rho\) and invariant under
the physical circle. Extend \(\chi V_t\) by zero and let
\(\Psi_{t,s}\) be its flow from time \(s\) to time \(t\).
Compact support gives the flow for the whole unit time interval.
Its reciprocal is \(\Psi_{s,t}\), obtained by solving the same
time-dependent equation backwards; uniqueness gives
\(\Psi_{s,t}\Psi_{t,s}=\operatorname{id}\) and the reverse composite.
The velocity has zero parameter component and commutes with the
physical circle, so both flows retain those structures.

On the chosen whole smaller collar uniqueness of the flow gives
\[
 \Psi_{t,0}\circ\mathcal G_0=\mathcal G_t .
\]
The same equation transports its truncation hypersurfaces and
both sides of their gluing. Outside the larger collar the flow
is the identity. Since \(\mathcal E_1\) agrees with
\(\mathcal G_0\) on that whole collar, the required cap map
and its reciprocal are
\begin{equation}
 \widehat{\mathcal E}=\Psi_{1,0}\circ\mathcal E_1,\qquad
 \widehat{\mathcal E}^{-1}
                 =\mathcal E_1^{-1}\circ\Psi_{0,1}.
 \label{iv:k46:eq:cap-composite}
\end{equation}
They agree there with the full original arrow
\(\mathcal F_0\) and its recovered-parameter inverse.
The transported two-sided collars give the maps of the original
glued completions, retaining every line coefficient and parameter
winding. Their principal-circle maps and associated-line maps are
the composites of the displayed maps and their inverses.

\paragraph{The completed quotient and its characteristic pair.}
\phantomsection\label{iv:k46:part:completed-pair}

Let \(E_T\) and \(E_{T'}\) be the complements of the fixed
tubes in the two actual families over the positive
\(\rho\)-circle. The full source and line map of
the paragraph \hyperref[iv:k45:part:source-line]{\emph{The full source, line and toric map}} of \cref{iv:correction:P3K.45} gives
\begin{equation}
 I_\rho:E_{T,\rho}\longrightarrow E_{T',-\rho}.
 \label{iv:k46:eq:RC.15}
\end{equation}
On the node annulus its formula is
\((Z,V,q_T,\rho)\mapsto(q_T/Z,V,q_T,-\rho)\);
the same formula in the continued marking is its inverse.
The supplying ordinary-to-cap maps and their reciprocals carry
the finite cap and every ordinary annulus. At the fixed tube
the target-period representative is given exactly
in \cref{iv:k46:eq:RC.6,iv:k46:eq:RC.7}, with its full coefficient
and recovered-parameter inverse.

The cap arrow \(\widehat{\mathcal E}\) of
\cref{iv:k46:eq:cap-composite} agrees with this representative
on a whole collar, and its inverse agrees with \(I_\rho^{-1}\)
there. The two piece maps and their two inverses therefore glue.
They commute with the physical circle. On its quotient attach
\(D^3\times S^2\times S^1_\rho\) in the stated Cox product;
call the resulting positive-parameter completions \(P_T,P_{T'}\).
The piecewise map sends \([p]_\delta\) to \([I_\rho p]_\delta\)
on the exterior and to \([\widehat{\mathcal E}p]_\delta\)
on the cap. Its inverse uses the corresponding reciprocal
piece maps. They give
\begin{equation}
 \widehat I_P:P_T\longrightarrow P_{T'},\qquad
 \widehat I_P^*x^P_{U,T'}=x^P_{U,T},
 \quad x^P_{U,T}=c_1(U|_{P_T}).
 \label{iv:k46:eq:RC.16}
\end{equation}
The line map is \([p,\xi]\mapsto[I_\rho p,\xi]\) or
\([p,\xi]\mapsto[\widehat{\mathcal E}p,\xi]\) on the two
pieces, with the displayed inverse piece maps.
Their equality on the full collar proves the pullback identity.
The same construction works for the inverse character defining \(M\).
The source, cap and flow maps are periodic functions on the
whole parameter annulus and intertwine its complete closing
arrows. Hence they descend smoothly to these closed quotients.
The base map is the positive half rotation
\(\rho\mapsto-\rho\); the fibre and physical-circle orientations
are preserved. Thus \(\deg\widehat I_P=1\).

For a line \(L\) on an oriented six-manifold \(X\), write
\[
 k_L(X)=\langle c_1(L)^3,[X]\rangle,\qquad
 \ell_L(X)=\langle p_1(TX)c_1(L),[X]\rangle.
\]
The tangent map \(D\widehat I_P\) gives
\(\widehat I_P^*p_1(TP_{T'})=p_1(TP_T)\).
Together with \cref{iv:k46:eq:RC.16} and its positive
degree, this proves equality of the two \(U\)-pairs on \(P_T,P_{T'}\).

The retained source-normal coefficient comparison used to
evaluate the initial pair is, with \(x=s-\rho,y=s+\rho\),
\[
 v\longmapsto g(x,y)\overline v,\qquad
 g(x,y)=\frac1{\sqrt{|x|^2+|y|^2}}
      \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix}.
\]
On its domain \((x,y)\ne(0,0)\), one has \(g^*g=1\) and
\(\det g=1\); the inverse coefficient map is
\(v'\mapsto\overline{g(x,y)^*v'}\).
The full Cartier and Cox transitions in
the paragraph \hyperref[iv:k42:part:cartier-cox]{\emph{The Cartier-to-Cox coordinate map}} of \cref{night:P3K.42} carry these two maps across
both normalization charts and both caps, including every
scalar frame factor. Their two oriented contributions are
\((5,-4)\) on the inner surgery and \((1,4)\) on the normal
sphere bundle, as in \cref{iv:k42:eq:SP.6,iv:k42:eq:SP.20}.
The boundary of that exact quotient bordism is
\(-P_T\sqcup-N_e\sqcup-B\), with the extending meridian-one
line. Thus
\[
 (k_U(P_T),\ell_U(P_T))=-(5,-4)-(1,4)=(-6,0).
\]
The same pair holds on \(P_{T'}\) by the full diffeomorphism above.

Let \(f_T,f_{T'}\) be the positive physical quotient returns.
Jin's convention is
\[
 M_f=(X\times\mathbb R)/((x,t)\sim(f(x),t+1)).
\]
The physical positive-parameter family is \(P_T=M_{f_T^{-1}}\).
Put \(N_T=M_{f_T}\), and use the corresponding notation
for \(T'\). The parameter reversal and its reciprocal are
\[
 \mathcal R_T:P_T\longrightarrow N_T,\quad
 [x,t]_{f_T^{-1}}\longmapsto[x,-t]_{f_T},\qquad
 \mathcal R_T^{-1}[x,t]_{f_T}=[x,-t]_{f_T^{-1}}.
\]
Indeed \([f_T^{-1}x,-t-1]_{f_T}=[x,-t]_{f_T}\), so
these formulas respect the full deck relation.
In paired local frames write
\(\widetilde f_{T,L}(x,z)=(f_T(x),c_L(x)z)\).
Its reciprocal is
\((x',z')\mapsto(f_T^{-1}x',
 c_L(f_T^{-1}x')^{-1}z')\), retaining the coefficient at
the recovered point and the full frame transitions.
For the line closing arrow \(\widetilde f_{T,L}\) the same
formulas are \([v,t]_{\widetilde f_{T,L}^{-1}}\mapsto
[v,-t]_{\widetilde f_{T,L}}\) and its reverse.
They retain the entire line coefficient and prove
\(\mathcal R_T^*c_1(L|_{N_T})=c_1(L|_{P_T})\).
Each reversal has degree \(-1\), since it fixes the
oriented five-dimensional fibre and reverses the parameter.

Consequently the mutually inverse maps
\[
 \widehat I_N=\mathcal R_{T'}\widehat I_P\mathcal R_T^{-1},
 \qquad
 \widehat I_N^{-1}=\mathcal R_T\widehat I_P^{-1}\mathcal R_{T'}^{-1}
\]
have degree \(+1\) and preserve the meridian-one line.
Their tangent maps and line maps give the exact equalities
\begin{equation}
 \begin{aligned}
 k_U(N_{T'})&=k_U(N_T)=6,\\
 \ell_U(N_{T'})&=\ell_U(N_T)=0 .
 \end{aligned}
 \label{iv:k46:eq:RC.17}
\end{equation}
The value \((6,0)\) follows by applying either parameter
reversal to the displayed pair \((-6,0)\) on its physical
positive-parameter completion. The reciprocal line map in
the paragraph \hyperref[iv:k46:part:line-convention]{\emph{The transported physical and meridian lines}}, on this same oriented
\(N_{T'}\), gives
\[
 (k_M(N_{T'}),\ell_M(N_{T'}))=(-6,0),\qquad
 A_U=\frac{4k_U-\ell_U}{24}=1,\qquad A_M=-A_U=-1.
\]
Thus the occurrences of \((-6,0)\) on \(P_{T'}\) with \(U\)
and on \(N_{T'}\) with \(M\) are related by the two displayed
maps: parameter reversal and reciprocal line character.
The physical transfer of
the paragraph \hyperref[iv:k68:part:physical-transfer]{\emph{The physical transfer and its inverse clutch}} of \cref{iv:correction:P3K.6} gives
\([\Phi_{T'}]=A_M=-1\) in \(\mathbb Z/28\), using the same
oriented cap pieces fixed above.

The full source, fixed-curve and cap maps preserve the
fixed Hopf product at \(C_0\). In that product the coordinate
dictionary of \cref{iv:k42:eq:SP.23,iv:k23:eq:K23.10}
has the explicit mutually inverse maps
\[
\begin{gathered}
\mathbb Z\times4\mathbb Z\longrightarrow\mathbb Z^2,\quad
 (k_M,\ell_M)\longmapsto
       (m,n)=(\ell_M/4,k_M-\ell_M/4),\\
(m,n)\longmapsto(k_M,\ell_M)=(m+n,4m).
\end{gathered}
\]
Substitution gives both identities, and the computed pair
\((-6,0)\) belongs to the displayed domain.
In particular \(n=6A_M\) and \(m=k_M-6A_M\).
The oriented cap transfer identifies the native central
generator with \(+1\), so its central coordinate is
\(s=A_M\bmod28\). Hence
\begin{equation}
 n_{C_0}=-6,\qquad m_{C_0}=0,\qquad
 s=-1\pmod{28}.
 \label{iv:k46:eq:RC.18}
\end{equation}
This is the tuple at the retained fixed edge \(C_0\)
of the stated reflected fan, in its transported Cox product.

\end{proof}

\begin{theorem}[Ordinary products at the selected cusp]\hypertarget{tag-02UW}{}\label{night:P3K.50}
\hypertarget{tag-01UL}{}\label{iv:correction:P3K.50}
\StatementRecord{night:P3K.50}{false}{02UW}{\SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.40}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.48}}
\StatementRecord{iv:correction:P3K.50}{proved}{01UL}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.50}}
Use the selected-cusp positive \(\rho\)-loop of
\cref{night:P3K.48,night:P3K.42}, with its fixed nonzero
scalar, unchanged \(III^*\) cap, unmodified finite pair,
initial physical \(\delta\)-edge fan and complete source,
line and exterior identifications. In its ordinary plumbing
product, the return on the exterior of the original fixed
curve has relative coordinates
\[
 (m_0,n_0,s)=(6,-6,-1),\qquad V_{00}=0,\qquad\delta_0=-12.
\]
Its stable derivative evaluates \(+12\) on the product
cycle \([D^3_h]\) and \(-12\) on the ambient relative
dual \(D_0=-[D^3_h]\). On each of the two nonfixed
stars the native-to-ordinary change and its inverse are
the marked relative-coordinate maps
\[
 (m_i,n_i,s_i)\longmapsto(m_i+6,n_i,s_i),\qquad
 (m'_i,n'_i,s'_i)\longmapsto(m'_i-6,n'_i,s'_i).
\]
They are composition with the full relative endpoint
\(L^6\) and its reciprocal \(L^{-6}\), respectively.
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{Boundary products.}
\phantomsection\label{iv:k50:part:boundary-products}
\phantomsection\label{iv:correction:k50:part:ordinary-map}

Use the fixed-scalar selected-cusp family and ordinary product
of \cref{night:P3K.48}. Its complete periods on the punctured
source torus are
\[
 h(Z,V,q)=(\kappa(q,\rho)qZ,\alpha(q,\rho)V,q),\qquad
 B(Z,V,q)=(g(q,\rho)Z,\eta(q,\rho)qV,q),
 \quad \eta=\lambda\beta .
\]
Their inverses divide by the same displayed multipliers at
the unchanged \(q\), as in \cref{iv:k55:eq:periods}.
The physical height is \(q\). The full Tate map is
\(q_T=Q_\rho(q)=q\kappa(q,\rho)\), with inverse
\(q=Q_\rho^{-1}(q_T)\) on the marked small collar of
the paragraph \hyperref[iv:f54:part:tate-line]{\emph{The full Tate, line and fan transition}} of \cref{night:P3F.54}. On the positive
\(\rho\)-loop, \(a=\rho^2\) gives winding \(-6\)
for \(\kappa\). Every coefficient below retains this
height argument and the prescribed line frame.

The initial first vertex and fixed-curve normal coordinates are
\begin{equation}
 Z=z=b,\qquad n_0=a,\qquad n_1=c,\qquad q=bn_0n_1,
 \qquad (a,b,c)=(n_0,Z,n_1).
 \label{iv:k50:eq:OR.1}
\end{equation}
At the other vertex the native coordinates and their inverses are
\begin{equation}
 \begin{aligned}
 z'&=\kappa w,& n'_0&=\alpha v,&
 n'_1&=(\kappa\alpha)^{-1}u,\\
 u&=\kappa\alpha n'_1,&v&=\alpha^{-1}n'_0,&
 w&=\kappa^{-1}z'.
 \end{aligned}
 \label{iv:k50:eq:OR.2}
\end{equation}
The fixed-curve row of \cref{iv:k55:eq:GF.6}, at \(P=I\),
is
\[
 (u,v,w)=(\kappa\alpha bc,\alpha^{-1}ab,\kappa^{-1}b^{-1}).
\]
Substitution proves \(z'=b^{-1}\), \(n'_i=bn_i\).
Conversely \(b=(z')^{-1}\), \(n_i=z'n'_i\).
Both triple products equal \(q=z'n'_0n'_1\), so all
full units in the two inverse coordinate maps are evaluated
at the same original source point. These formulas include
the source-period reindexing and its line multiplier.

Here is the normal-sphere product with its metric inverse.
Let \(\mathsf H_z\) be the retained positive Hermitian
matrix in the first normal frame, with the parameter carried
as an unchanged coordinate in each forward and inverse chart. For
\(n^*\mathsf H_zn=1\), put
\[
 Q=\frac{n_0+j\overline{n_1}}{\sqrt{|n_0|^2+|n_1|^2}},
 \qquad U(z)=\frac{1+jz}{\sqrt{1+|z|^2}},
 \qquad h=UiU^{-1},\quad q_H=UQ .
\]
Given \((h,q_H)\), recover
\[
 z=\frac{-h_k-ih_j}{1+h_i},\qquad Q=U(z)^{-1}q_H.
\]
For \(Q=x_0+ix_1+jx_2+kx_3\), put
\(\mathbf v_Q=(x_0+ix_1,x_2+ix_3)^t\). The inverse normal vector is
\[
        n=\mathbf v_Q/\sqrt{\mathbf v_Q^*\mathsf H_z\mathbf v_Q}.
\]
Both composites are identities, by \(\mathbf v_Q^*\mathbf v_Q=1\) and
\(n^*\mathsf H_zn=1\). In the second source chart use
\[
 z'=\frac{-h_k+ih_j}{1-h_i},\qquad
 U'(z')=\frac{z'+j}{\sqrt{1+|z'|^2}},\qquad
 Q'=(U'(z'))^{-1}q_H .
\]
The same coefficient formula with \(\mathsf H'_{z'}\)
recovers \(n'\).
For \(z=|z|e^{i\psi}\), the overlap maps are
\[
 U'=Ue^{-i\psi},\qquad Q'=e^{i\psi}Q,\qquad
 \mathsf H'_{z'}=|z|^{-2}\mathsf H_z .
\]
Thus \(U'Q'=UQ\), and the recovered vector is exactly
\(n'=zn\). The formulas therefore give inverse maps on
the whole marked normal sphere bundle. They use the physical
Cox coefficients of
the paragraph \hyperref[iv:k42:part:cartier-cox]{\emph{The Cartier-to-Cox coordinate map}} of \cref{night:P3K.42}, together with \cref{iv:k42:eq:SP.13};
their complete Cartier and circle-line factors are carried
by those same coordinate arrows.

The ordinary second vertex uses
\(\mathcal V_\rho(u,v,w)=(u,\eta(q,\rho)v,\kappa(q,\rho)w)\).
For \(v'=\eta v,w'=\kappa w\), its full inverse is
\[
 q=\mathfrak q_\rho^{-1}(uv'w'),\qquad
 (u,v',w')\longmapsto
       (u,v'/\eta(q,\rho),w'/\kappa(q,\rho)),
 \quad \mathfrak q_\rho(q)=q\eta(q,\rho)\kappa(q,\rho).
\]
The derivative \(\mathfrak q_\rho'(0)\) is nonzero.
Compactness of the parameter circle gives one common inverse
disc. The based vertex arrow is
\(\mathcal V_{\rho_*}^{-1}\mathcal V_\rho\), with inverse
\(\mathcal V_\rho^{-1}\mathcal V_{\rho_*}\).

For the normal derivative restrict the units to \(q=0\).
The based logarithms of \cref{iv:k48:eq:unit-logs} are
\[
 \alpha/\alpha_*=e^{\ell_\alpha},\quad
 g/g_*=e^{\ell_g},\quad \eta/\eta_*=e^{\ell_\eta},
 \quad\kappa/\kappa_*=e^{-6i\theta}e^{\ell_\kappa}.
\]
Each \(\ell_\bullet\) is periodic with zero endpoint values.
Use the smooth radial function \(\vartheta\) of
\cref{iv:k48:eq:radial-function} and set
\[
 p=\sin\vartheta(s)e^{-3i\theta}+j\cos\vartheta(s),
 \quad H=p(s,\theta)p(s,0)^{-1},\quad
 \tau(s)=2\vartheta(s)/\pi .
\]
On \(Q=n_0+j\overline{n_1}\), let
\(T_-(Q)=HQH^{-1}\), \(T_+(Q)=HQH\).
Their inverses are \(H^{-1}QH\) and \(H^{-1}QH^{-1}\).
The complete normal unit factors are
\begin{equation}
 \begin{aligned}
 \mathcal D_0&=\operatorname{diag}
   (e^{\tau(\ell_\eta-\ell_\alpha)},
    e^{\tau(\ell_\kappa+\ell_\alpha)}),\\
 \mathcal D_1&=\operatorname{diag}
   (e^{\tau(\ell_\kappa-\ell_g)},
    e^{\tau(\ell_g+\ell_\eta)}),\\
 \mathcal D_2&=\operatorname{diag}
   (e^{\tau\ell_\eta},e^{\tau\ell_\kappa}).
 \end{aligned}
 \label{iv:k50:eq:normal-units}
\end{equation}
Use \(T_-\) on \(C_0,C_2\) and \(T_+\) on \(C_1\).
Then \(\mathcal K_i=\mathcal D_iT_i\) has inverse
\(T_i^{-1}\mathcal D_i^{-1}\), with all diagonal exponents
negated. These retain the full based normal loops, including
the angular \(\kappa\)-winding. The original \(q\)-dependent
germs are restored as follows.

Let \(\Lambda_\rho:\mathcal P_\rho\to\mathcal N_\rho\)
be the linearization of the full plumbing germs in
the paragraph \hyperref[iv:k48:part:gluing]{\emph{Gluing the plumbing product}} of \cref{night:P3K.48}, and let
\(\mathscr K_\rho:\mathcal N_\rho\to\mathcal N_{\rho_*}\)
be its normal product, whose tube maps are
\((z,n)\mapsto(z,\mathcal K_i n)\).
For a full transition \(F\), the construction uses
\(R_\epsilon(z,n)=(z,\epsilon n)\) and
\(F_\epsilon=R_\epsilon^{-1}FR_\epsilon\).
The inverse for \(\epsilon>0\) is
\(R_\epsilon^{-1}F^{-1}R_\epsilon\).
At zero the map is \((f(z),M(z)n)\), with inverse
\((f^{-1}(z'),M(f^{-1}(z'))^{-1}n')\).
The velocity \((\partial_\epsilon F_\epsilon)F_\epsilon^{-1}\),
with the prescribed protected-collar cutoffs, gives
\(\Lambda_\rho\) by integration; reversing the flow gives
\(\Lambda_\rho^{-1}\). The vertex maps above and their
inverses are included in these same germs.

Write \(b^H_\theta:\partial E_\theta\to\partial E_0\)
for the native product and \(b^O_\theta\) for the ordinary
product. They are based actual-to-reference arrows.
On their full collars,
\[
 b^O_\theta=\Lambda_{\rho_*}^{-1}
                \mathscr K_\rho\Lambda_\rho,\qquad
 (b^O_\theta)^{-1}
       =\Lambda_\rho^{-1}\mathscr K_\rho^{-1}\Lambda_{\rho_*}.
\]
Consequently the complete boundary comparison and inverse are
\begin{equation}
 \begin{aligned}
 \Gamma_\theta&=b^O_\theta(b^H_\theta)^{-1}
  =\Lambda_{\rho_*}^{-1}\mathscr K_\rho
                          \Lambda_\rho(b^H_\theta)^{-1},\\
 \Gamma_\theta^{-1}&=b^H_\theta
       \Lambda_\rho^{-1}\mathscr K_\rho^{-1}\Lambda_{\rho_*}.
 \end{aligned}
 \label{iv:k50:eq:OR.3}
\end{equation}
These identities specify the direction and every full
source, line and collar map before taking a homotopy.

For an invertible real normal operator \(M\), the induced
sphere map is \(N(M)(q_H)=Mq_H/\|Mq_H\|\).
Its inverse is \(N(M^{-1})\): positive homogeneity
cancels both normalization factors in either composite.
In the normal product the fixed-curve comparison is
\[
 N(U\mathcal K_0U^{-1}),\qquad
 N(U\mathcal K_0^{-1}U^{-1})
\]
in the forward and inverse directions. The metric product
and its inverse above identify these with the original
normal spheres. Replacing each \(\ell_\bullet\) by
\(a\ell_\bullet\), \(0\leq a\leq1\), supplies the
based periodic unit homotopy, with inverse exponents.
Its angular map and inverse are
\[
 (h,q_H)\longmapsto(h,Lq_HR),\qquad
 (h,q_H')\longmapsto(h,L^{-1}q_H'R^{-1}),
 \quad L=UHU^{-1},\quad R=H^{-1}.
\]
The full normal-rescaling homotopy follows this unit homotopy,
with the carried boundary defined by composition with each
inverse. The smooth step \(2\vartheta/\pi\), applied on the
two half-intervals of an auxiliary homotopy parameter, joins
them smoothly. It gives the full based periodic
\(\Gamma^\sigma_\theta\) used in the inverse-cylinder part.
All original parameter values, finite-cap identifications,
physical circle-line gauges and protected collars are carried
by these displayed maps.

Use the two-pole calculation in \cref{iv:k48:eq:OP.20,iv:k48:eq:OP.21}.
Finally compute the degrees with their marked orientations.
Both \(L,R\) extend across the source poles:
at the first \(H=1\), and at the second
\(H=e^{-3i\theta}\), so \(L\) tends to \(e^{3i\theta}\).
For \(\omega=-\operatorname{tr}(g^{-1}dg)^3/(24\pi^2)\),
the full Maurer product identity in
\cref{iv:k48:eq:OP.21,iv:k48:eq:OP.22} gives the boundary
form for \(UHU^{-1}\). The first-pole term is zero.
At the second pole \(U=je^{i\psi}\),
\(U^{-1}dU=i\,d\psi\), and
\(dH\,H^{-1}=-3i\,d\theta\).
Each of the two trace terms is
\(6\,d\psi\wedge d\theta\); its integral is
\(12(2\pi)^2/(8\pi^2)=6\) in complex-curve orientation.
The right factor has only radial and parameter variables,
so its pulled-back three-form is zero.
The source product map is explicitly
\[
 h=\frac{(1-|z|^2,-2\operatorname{Im}z,-2\operatorname{Re}z)}
          {1+|z|^2}.
\]
Its derivatives at \(z=0\) are \((-2k,-2j)\), which
reverse the complex curve orientation. Thus in the
\(h\)-sphere-times-parameter orientation of
the paragraph \hyperref[iv:k23:part:marked-hopf-clutch]{\emph{The integer coefficient from the Hopf quotient}} of \cref{iv:correction:P3K.23},
\begin{equation}
                         (\deg L,\deg R)=(-6,0).
 \label{iv:k50:eq:OR.4}
\end{equation}

\par
\paragraph{The inverse cylinder.}
\phantomsection\label{iv:k50:part:inverse-cylinder}

Put \(T=2\pi\) and use the oriented product
\(E=D^3_y\times S^3_{q_H}\) of
\hyperref[iv:k23:part:products]{the marked exterior}.
The \hyperref[iv:k50:part:boundary-products]{boundary comparison}
has an angular representative
\[
 \Gamma^0_\theta(h,q_H)=(h,L_\theta(h)q_HR_\theta(h)),
 \qquad
 (\Gamma^0_\theta)^{-1}(h,q_H)
       =(h,L_\theta(h)^{-1}q_HR_\theta(h)^{-1}).
\]
Here \(L_\theta=UHU^{-1}\) and \(R_\theta=H^{-1}\);
both are smooth based \(T\)-periodic maps into \(SU(2)\).
The full-unit homotopy and normal-rescaling maps of
the paragraphs \hyperref[iv:k48:part:gluing]{\emph{Gluing the plumbing product}} and \hyperref[iv:k48:part:frames]{\emph{The closed fixed-curve frame comparison}} of \cref{night:P3K.48} give
based periodic collar germs \(\Gamma^\sigma_\theta\),
\(0\leq\sigma\leq1\), from this angular map to the
prescribed full comparison
\(\Gamma^1_\theta=b^O_\theta(b^H_\theta)^{-1}\).
Their inverses are the reversed full coefficient and collar maps.
All use the carried boundary and metric; their parameter endpoints
are the identity as collar germs.

First the continuous extension has a direct retraction.
Rescale time by \(t=\theta/T\) and set
\[
 \lambda=\min\{2/(2-t),1/|y|\},\qquad
 r(y,t)=(\lambda y,\,2+\lambda(t-2)),\qquad 1/0=\infty .
\]
One has \(\lambda|y|\leq1\) and
\(0\leq2+\lambda(t-2)\leq t\leq1\).
At least one of the spatial boundary or bottom equalities holds.
The map fixes \(D^3\times\{0\}\cup S^2\times[0,1]\);
straight interpolation with the identity is a deformation
relative to that subspace. Composing the prescribed bottom value
one and side maps \(L^{-1},R^{-1}\) with \(r\) gives extensions.

For the smooth extension retain the prescribed parameter germ.
Choose the native product connection on a boundary collar
\(\mathcal U\subset E\), so its transport \(P^H_\theta\)
is the native product there and its return \(\Phi_H\)
is the identity on \(\mathcal U\).
Such a connection is obtained by prescribing that horizontal
field on the collar and extending its vertical difference from
any connection with a cutoff. Take a smooth radial cutoff
\(\chi(|y|)\), supported in \(\mathcal U\), equal to one
on a smaller boundary collar and zero near the centre.
For \(y\ne0\), put \(h=y/|y|\) and define
\[
 u_\theta(h)=(\partial_\theta L_\theta^{-1})L_\theta,
 \qquad
 v_\theta(h)=R_\theta(\partial_\theta R_\theta^{-1}),
 \qquad
 \widetilde u_\theta(y)=\chi(|y|)u_\theta(h),\quad
 \widetilde v_\theta(y)=\chi(|y|)v_\theta(h).
\]
The last two maps are zero near \(y=0\). They are smooth
periodic imaginary quaternions. Solve the initial-value equations
\[
 \partial_\theta A=\widetilde u_\theta A,\qquad
 \partial_\theta B=B\widetilde v_\theta,\qquad
 A(y,0)=B(y,0)=1.
\]
The solutions have norm one and are defined for all real
\(\theta\). Their inverses solve
\[
 \partial_\theta A^{-1}=-A^{-1}\widetilde u_\theta,\qquad
 \partial_\theta B^{-1}=-\widetilde v_\theta B^{-1}.
\]
On the side collar uniqueness gives \(A=L^{-1}\) and
\(B=R^{-1}\). Outside \(\mathcal U\) both are one.
Thus the smooth fibre maps and their reciprocals are
\begin{equation}
 \psi^0_\theta(y,q_H)=(y,A(y,\theta)q_HB(y,\theta)),
 \qquad
 (\psi^0_\theta)^{-1}(y,q_H)
       =(y,A(y,\theta)^{-1}q_HB(y,\theta)^{-1}).
 \label{iv:k50:eq:OR.5}
\end{equation}
Their compositions are identities. The same formulas act on
\(D^3\times D^4\), preserving its real fibre orientation.
They extend the prescribed side and initial value; they do not
replace the initial parameter derivatives by zero.
For \(F(y,t)=A(y,Tt)\), or \(F(y,t)=B(y,Tt)\), the homotopy
\(F((1-s)(y,t)+sr(y,t))\) relates it to the displayed
retraction extension while fixing the bottom and side.

Periodicity of the coefficients in the differential equations
and uniqueness give the exact equalities
\[
 A(y,\theta+T)=A(y,\theta)A(y,T),\qquad
 B(y,\theta+T)=B(y,T)B(y,\theta).
\]
Consequently
\[
 \psi^0_{\theta+T}=\psi^0_\theta\psi^0_T,\qquad
 (\psi^0_{\theta+T})^{-1}
       =(\psi^0_T)^{-1}(\psi^0_\theta)^{-1}.
\]
These are identities of smooth maps, hence include all spatial
and parameter derivatives at the seam.

Here is the extension of the full collar germs.
In their common collar let
\[
 Y_{\sigma,\theta}
   =\partial_\theta(\Gamma^\sigma_\theta)^{-1}
                      \circ\Gamma^\sigma_\theta .
\]
It is periodic in \(\theta\). On the angular collar it is
\(Y_{0,\theta}(q_H)=u_\theta q_H+q_Hv_\theta\).
The coefficient flow above has global vector field
\(W_{0,\theta}(y,q_H)=(0,\widetilde u_\theta q_H
                                      +q_H\widetilde v_\theta)\).
Choose a second cutoff \(\chi_{\rm col}\), equal to one
on an inner boundary collar and supported where
\(W_{0,\theta}=Y_{0,\theta}\) and every full germ is defined.
Extend by zero the cutoff difference and put
\[
 W_{\sigma,\theta}
       =W_{0,\theta}
          +\chi_{\rm col}(Y_{\sigma,\theta}-Y_{0,\theta}).
\]
This is exactly \(W_0\) at \(\sigma=0\), is supported
in \(\mathcal U\), and equals \(Y_{\sigma,\theta}\)
near the boundary. Its flow from time zero is denoted
\(\Psi_{\sigma,\theta}\); its inverse is the reverse
time-dependent flow, equivalently
\[
 \partial_\theta\Psi_{\sigma,\theta}^{-1}
    =-D\Psi_{\sigma,\theta}^{-1}\,W_{\sigma,\theta},
 \qquad \Psi_{\sigma,0}^{-1}=\operatorname{Id}.
\]
Compactness of the parameter and homotopy intervals gives
a smaller common collar whose trajectories stay in the region
where the fields agree. Uniqueness there gives
\(\Psi_{\sigma,\theta}=(\Gamma^\sigma_\theta)^{-1}\)
as full germs, with inverse \(\Gamma^\sigma_\theta\).
In particular \(\Psi_{\sigma,T}\) is the identity on a
common boundary collar. The endpoint family is a relative
isotopy from \(\psi^0_T\) to \(\psi_T:=\Psi_{1,T}\).
For all real \(\theta\) put \(\psi_\theta=\Psi_{1,\theta}\).
The periodic vector fields give
\[
 \psi_{\theta+T}=\psi_\theta\psi_T,\qquad
 \psi_{\theta+T}^{-1}=\psi_T^{-1}\psi_\theta^{-1}.
\]
Thus the full unit, metric and normal germs, and their inverses,
have the required smooth parameter descent.

The support choice also fixes the composition with native transport.
Since \(\Phi_H\) is the identity on \(\mathcal U\) and
\(\psi_\theta\) is supported there, they commute literally.
The native seam \(P^H_{\theta+T}=P^H_\theta\Phi_H\)
therefore gives, for \(P^O_\theta=P^H_\theta\psi_\theta\),
\[
 P^O_{\theta+T}=P^O_\theta\Phi_O,\qquad
 \Phi_O=\Phi_H\psi_T,\qquad
 (P^O_{\theta+T})^{-1}=\Phi_O^{-1}(P^O_\theta)^{-1}.
\]
On the boundary \(b^O_\theta P^O_\theta=1\), because
\(\psi_\theta=(\Gamma^1_\theta)^{-1}\) there.
These full smooth identities retain the physical return order.

To calculate its relative correction, orient the cylinder by
\(\Omega_{D^3}\wedge d\theta\). Its side has orientation
\(\Omega_{S^2}\wedge d\theta\), and its top has orientation
\(-\Omega_{D^3}\). For the normalized closed three-form
\(\omega\) of \cref{iv:k48:eq:OP.21}, Stokes gives
\[
 0=\int_{S^2\times[0,T]}A^*\omega
          -\int_{D^3}A(\cdot,T)^*\omega .
\]
The bottom term is zero. Quaternion inversion reverses
the third class. The Hopf-sphere degrees \((-6,0)\)
of \(L,R\), proved in the paragraph \hyperref[iv:k48:part:frames]{\emph{The closed fixed-curve frame comparison}} of \cref{night:P3K.48}, yield
\begin{equation}
 \deg A(\cdot,T)=6,\qquad \deg B(\cdot,T)=0 .
 \label{iv:k50:eq:OR.6}
\end{equation}
Both endpoint coefficient maps are one on a boundary collar.
An explicit quotient identification \(D^3/S^2\to S^3\) is
\[
 y=rh\longmapsto Q=-\cos(\pi r)-h\sin(\pi r),\qquad
 r=\pi^{-1}\arccos(-\operatorname{Re}Q),\quad
 h=-\operatorname{Im}Q/|\operatorname{Im}Q|.
\]
The centre maps to \(-1\) and the collapsed boundary to \(1\);
these conventions extend the two inverse formulas at the endpoints.
At the centre the imaginary derivative is \(-\pi I_3\),
which has the positive tangent orientation at \(-1\).
The degree is the Hurewicz isomorphism
\(\pi_3(S^3)\simeq H_3(S^3;\mathbb Z)=\mathbb Z\);
applied to \(D^3/S^2\), it gives homotopies relative to that
collar from \(A(\cdot,T)\) to \(\zeta^6\) and from
\(B(\cdot,T)\) to one. Here \(\zeta\) is the marked
degree-one coefficient in \cref{iv:k23:eq:K23.5}.
Its sixth power has degree six by the product identity
in \cref{iv:k48:eq:OP.21}. Smooth relative homotopies
\(A_s,B_s\) give the explicit fibrewise isotopy
\[
 (y,q_H)\longmapsto(y,A_s(y)q_HB_s(y)),\qquad
 (y,q_H')\longmapsto(y,A_s(y)^{-1}q_H'B_s(y)^{-1}).
\]
It ends at the marked generator \(L^6\). Composing it
with the full-germ endpoint isotopy proves
\begin{equation}
 [\psi_T]=[\psi^0_T]=L^6,\qquad [\psi_T^{-1}]=L^{-6}.
 \label{iv:k50:eq:OR.7}
\end{equation}
This explicit relative isotopy fixes the central coordinate
at zero. The degree classification also identifies the endpoint
classes from any two coefficient extensions of the same
bottom-and-side data; their degrees are fixed by the same
Stokes identity.

\par

\paragraph{The fixed return.}
\phantomsection\label{iv:k50:part:fixed-variation}

Let \(M\) be the physical nonzero-vector line of this
source family, with the complete Cartier, Cox and cap
frames of the paragraphs \hyperref[iv:k42:part:cartier-cox]{\emph{The Cartier-to-Cox coordinate map}} and \hyperref[iv:k42:part:outer-cap]{\emph{The product map on the outer cap}} of \cref{night:P3K.42},
and put \(U=M^{-1}\). Apply \cref{iv:k68:eq:dual-line}
in those frames:
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\xi e^*)=\xi^{-1}e,\qquad z,\xi\ne0.
\]
Each retained transition \(e'=he\) has dual transition
\(e'^*=h^{-1}e^*\). For an original source, cap or
parameter-closing line arrow, write its full coefficient as
\(\ell(p,z)=(f(p),c(p)z)\). Its inverse and transported
dual arrow, with their marked source and target frames, are
\[
 \ell^{-1}(p',z')=(f^{-1}p',c(f^{-1}p')^{-1}z'),\qquad
 \ell^\vee(p,\xi)=(f(p),c(p)^{-1}\xi),
\]
\[
 (\ell^\vee)^{-1}(p',\xi')=(f^{-1}p',c(f^{-1}p')\xi').
\]
Every inverse retains the coefficient at the recovered
source point, including its full unit and finite character.
For the given finite normalization \(x=s-\rho\),
\(y=s+\rho\), the original spinor-to-Cox coefficient
of \cref{iv:k42:eq:SP.9} and its inverse are
\[
 v\longmapsto g(x,y)\overline v,\quad
 g(x,y)=\frac1{\sqrt{|x|^2+|y|^2}}
 \begin{pmatrix}y&-\overline x\\x&\overline y\end{pmatrix},
 \qquad v'\longmapsto\overline{g(x,y)^*v'}.
\]
These are defined on \((x,y)\ne(0,0)\) and carried
through both charts by the same complete Cartier/Cox
transitions. The cap dictionary
in the paragraph \hyperref[iv:k68:part:spinor-map]{\emph{The quaternionic map on both caps}} of \cref{iv:correction:P3K.6} uses
\(Q(a,b)=(\overline b,-\overline a)\), \(Q^{-1}=-Q\)
on the corresponding spinor discs and the antipodal
map on the normal three-disc. Apply that dictionary
to these coefficient frames and their dual circle characters.

For their physical Hopf pieces use
\(\mathcal R(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
The cap-coordinate maps and their inverses in
the paragraph \hyperref[iv:k68:part:physical-transfer]{\emph{The physical transfer and its inverse clutch}} of \cref{iv:correction:P3K.6} are
\[
 (u,y')\longmapsto(\mathcal R(y'),u),\qquad
 (y,q_H)\longmapsto(q_H,\mathcal R(y)).
\]
Their targets are the ordered pieces \(-R,-L\), where
\(L=D^4_y\times S^3_{q_H}\) and
\(R=S^3_y\times D^4_{q_H}\).
For \(U\), use the reciprocal factor exchanges
\((u,y)\mapsto(y,u)\), \((y,q_H)\mapsto(q_H,y)\),
with targets \(+R,+L\). For the first-to-second
clutch \(F\) of this source family, the dictionary
in \cref{iv:k68:eq:PL.1,iv:k68:eq:PL.2} gives
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\), with the complete
line arrows just specified.
\cref{iv:k42:eq:SP.21,iv:k42:eq:SP.22,iv:k42:eq:SP.23}
therefore give
\[
 (k_U,\ell_U)=(6,0),\quad(k_M,\ell_M)=(-6,0),
 \quad A_M=-1,\qquad [\Phi_H]=L^0R^{-6}\mathcal C^{-1}.
\]
Here \(\mathcal C\) is the positive physical central
generator fixed in the paragraph \hyperref[iv:k23:part:central-sign]{\emph{The oriented central plumbing}} of \cref{iv:correction:P3K.23}.

Put \(T=2\pi\). Let \(P^H_\theta:E_0\to E_\theta\)
be the native transport used in the inverse-cylinder
construction, with \(P^H_0=1\),
\(b^H_\theta P^H_\theta=1\) on the complete boundary collar
and \(\Phi_H=P^H_T\) under the fixed parameter closing.
The full maps \(\Gamma_\theta=b^O_\theta(b^H_\theta)^{-1}\)
and \(\psi_\theta|_{\partial E_0}=\Gamma_\theta^{-1}\)
give
\begin{equation}
 \begin{aligned}
 P^O_\theta&=P^H_\theta\psi_\theta:E_0\longrightarrow E_\theta,
 & (P^O_\theta)^{-1}&=\psi_\theta^{-1}(P^H_\theta)^{-1},\\
 b^O_\theta P^O_\theta&=\Gamma_\theta\Gamma_\theta^{-1}=1,
 & (P^O_\theta)^{-1}(b^O_\theta)^{-1}&=1
 \quad\hbox{on the boundary collar}.
 \end{aligned}
 \label{iv:k50:eq:OR.8}
\end{equation}
The inverse-cylinder proof chooses the native product
connection first and supports \(\psi_\theta\) in its
identity-return collar. Consequently
\(\psi_\theta\Phi_H=\Phi_H\psi_\theta\), and its
periodic velocity gives both full composition seams
\[
 P^O_{\theta+T}=P^O_\theta\Phi_O,\qquad
 (P^O_{\theta+T})^{-1}=\Phi_O^{-1}(P^O_\theta)^{-1}.
\]
Their endpoint maps are
\begin{equation}
 \Phi_O=\Phi_H\psi_T,\qquad
 \Phi_O^{-1}=\psi_T^{-1}\Phi_H^{-1}.
 \label{iv:k50:eq:OR.9}
\end{equation}
These are the forward return of the positive source loop
and its reciprocal. The physical-to-Jin comparison above
has already included its inverse clutch and orientation.
For two connections agreeing with this boundary product,
their affine interpolation still agrees there. Its parallel
transports and their reverse transports give a smooth
relative endpoint isotopy. This carries the constructed
\(P^O\) to the connection in the three-component ordinary
plumbing of the paragraph \hyperref[iv:k48:part:gluing]{\emph{Gluing the plumbing product}} of \cref{night:P3K.48}.

The maps \(L(y,q_H)=(y,\zeta(y)q_H)\) and
\(R(y,q_H)=(y,q_H\zeta(y))\) have reciprocal coefficient
inverses and commute literally. Their central generator
commutes in the relative group by
the paragraph \hyperref[iv:k23:part:generators]{\emph{Relative generators and conjugation}} of \cref{iv:correction:P3K.23}.
The full relative endpoint and inverse in
\cref{iv:k50:eq:OR.7} now give
\begin{equation}
 [\Phi_O]=L^6R^{-6}\mathcal C^{-1},\qquad
 [\Phi_O^{-1}]=L^{-6}R^6\mathcal C,
 \qquad (m,n,s)=(6,-6,-1).
 \label{iv:k50:eq:OR.10}
\end{equation}

Apply the product-disc dictionary
in \cref{iv:k31:eq:generator-derivative} to the complete
relative class in \cref{iv:k50:eq:OR.10}. Its coefficient
representative and reciprocal are
\[
 (y,q_H)\longmapsto(y,\zeta(y)^6q_H\zeta(y)^{-6}),
 \qquad
 (y,q'_H)\longmapsto(y,\zeta(y)^{-6}q'_H\zeta(y)^6).
\]
Both are fixed on the same boundary collar. The
disc-supported factor \(\mathcal C^{-1}\) has zero
derivative and variation contribution by that dictionary.
The product-disc variation is \(6+(-6)=0\), and its
derivative is \(-2(-6)=12\). The opposite relative-dual
disc \(D_0=-[D^3_h]\) has derivative \(-12\).

Let \(\sigma\) be the ambient stable frame and
\(P=\sigma g_0\) the first-resolution product frame.
The inverse product \(c=u^{-1}q_H\), its source derivative
\(dc=-u^{-1}(du)u^{-1}q_H\), and the invertible triangular
frame homotopy in \cref{night:P3K.31} give
\([g_0]=e_0\) on the positive complex normal meridians.
For the derivative matrices in these two frames, the exact
change and its inverse are
\begin{equation}
 c_P(F)(x)=g_0(Fx)^{-1}c_\sigma(F)(x)g_0(x),\qquad
 c_\sigma(F)(x)=g_0(Fx)c_P(F)(x)g_0(x)^{-1}.
 \label{iv:k50:eq:frame-map}
\end{equation}
Its third-class difference pairs with a relative cycle
\(D\) as \(-\langle[g_0],F(D)-D\rangle\).
The oriented cycles obey
\(D_0=-[D^3_h]\), since the positive complex meridian
has intersection \(-1\) with the product disc.
Consequently the product derivative on \(D_0\) is
\(2n=-12\), the frame correction is \(-V_{00}=0\),
and the ambient derivative is
\[
                    V_{00}=0,\qquad\delta_0=-12.
\]
The frame maps here are precisely the retained first-resolution
comparison in \cref{iv:k31:eq:relative-pair}.

\paragraph{The two other product changes.}
\phantomsection\label{iv:k50:part:nonfixed-products}

Keep the same original height \(q\), full units and
fixed scalar as in the boundary construction. On \(C_1\)
the native chart maps and their inverses are
\begin{equation}
 \begin{aligned}
 (z,n_0,n_1)&=(c,a,b),&(a,b,c)&=(n_0,n_1,z),\\
 (z',n'_0,n'_1)&=(\eta v,g w,(g\eta)^{-1}u),
 &(u,v,w)&=(g\eta n'_1,\eta^{-1}z',g^{-1}n'_0).
 \end{aligned}
 \label{iv:k50:eq:nonfixed-charts}
\end{equation}
All coefficients in either direction are evaluated at
\(q=zn_0n_1=z'n'_0n'_1=uvw\).
The \(C_1\) row of \cref{iv:k55:eq:GF.6} is
\((u,v,w)=(g\eta bc,\eta^{-1}c^{-1},g^{-1}ac)\).
Substitution gives \(z'=z^{-1}\), \(n'_i=zn_i\),
with inverse \(z=(z')^{-1}\), \(n_i=z'n'_i\).
For \(C_2\) the first coordinates are
\((z,n_0,n_1)=(a,b,c)\) and the second are
\((z',n'_0,n'_1)=(u,v,w)\), with their respective
identity inverse permutations. Its transition
\((u,v,w)=(a^{-1},ab,ac)\) gives the same two
normal transition maps, with inverse
\((a,b,c)=(u^{-1},uv,uw)\).
Both charts therefore have the source/normal orientation
and retained-metric Hopf inverse proved in the boundary
construction, now with their own source coordinate \(z\).
In particular
\(h_i=U(z)iU(z)^{-1}\) and
\(q_i=U(z)(n_0+j\overline{n_1})/\sqrt{|n_0|^2+|n_1|^2}\);
the inverse recovers \(z\), \(Q=U(z)^{-1}q_i\) and
\(n=\mathbf v_Q/\sqrt{\mathbf v_Q^*\mathsf H_{i,z}\mathbf v_Q}\)
in either of the two explicit source charts there.

Write \(\Lambda_{i,\theta}:P_{i,\theta}\to N_{i,\theta}\)
for the full original-to-normal collar comparison there,
with its reverse-flow inverse. The normal ordinary-product
maps and inverses are
\[
 \mathcal K_{1,\theta}=\mathcal D_1T_+,
 \quad\mathcal K_{1,\theta}^{-1}=T_+^{-1}\mathcal D_1^{-1},
 \qquad
 \mathcal K_{2,\theta}=\mathcal D_2T_-,
 \quad\mathcal K_{2,\theta}^{-1}=T_-^{-1}\mathcal D_2^{-1},
\]
as maps \(N_{i,\theta}\to N_{i,0}\) and back.
Here all full logarithms and units are those in
\cref{iv:k50:eq:normal-units}; explicitly
\[
 \mathcal D_1=\operatorname{diag}
 (e^{\tau(\ell_\kappa-\ell_g)},e^{\tau(\ell_g+\ell_\eta)}),
 \qquad
 \mathcal D_2=\operatorname{diag}(e^{\tau\ell_\eta},e^{\tau\ell_\kappa}),
\]
and \(T_+(Q)=HQH\), \(T_-(Q)=HQH^{-1}\).
Their inverses are \(H^{-1}QH^{-1}\) and \(H^{-1}QH\),
respectively. The original collar maps are
\[
 b^O_{i,\theta}=\Lambda_{i,0}^{-1}\mathcal K_{i,\theta}\Lambda_{i,\theta},
 \qquad
 (b^O_{i,\theta})^{-1}=\Lambda_{i,\theta}^{-1}
             \mathcal K_{i,\theta}^{-1}\Lambda_{i,0}.
\]
For the native product \(b^N_{i,\theta}:P_{i,\theta}\to P_{i,0}\),
the complete comparison and reciprocal are
\(\Gamma_{i,\theta}=b^O_{i,\theta}(b^N_{i,\theta})^{-1}\)
and \(\Gamma_{i,\theta}^{-1}=b^N_{i,\theta}(b^O_{i,\theta})^{-1}\).
Their full normal sphere maps are
\(N(U\mathcal K_iU^{-1})\) and
\(N(U\mathcal K_i^{-1}U^{-1})\), respectively.
The positive-metric inverse and full-germ collar construction
carry the complete height-dependent source and line maps.
Scaling the displayed logarithms and then using the based
normal-rescaling homotopy gives the angular maps
\begin{equation}
 \begin{array}{c|c|c}
 &\Gamma^0_{i,\theta}(q_i)&(\Gamma^0_{i,\theta})^{-1}(q_i')\\ \hline
 C_1&(UHU^{-1})q_iH&(UHU^{-1})^{-1}q_i'H^{-1}\\
 C_2&(UHU^{-1})q_iH^{-1}&(UHU^{-1})^{-1}q_i'H
 \end{array}
 \label{iv:k50:eq:OR.11}
\end{equation}
This is the full based periodic homotopy on the prescribed
collars; the height, line, metric and truncation maps move
by the displayed reciprocal comparisons.

The closed left map is \(L_\theta=UHU^{-1}\) in both
rows. Its degree on each \(h_i\)-sphere times the positive
parameter circle is \(-6\), by the two-chart Maurer
calculation in \cref{iv:k50:eq:OR.4}.
The right maps \(S_{1,\theta}=H\) and
\(S_{2,\theta}=H^{-1}\) factor through the radial
coordinate and parameter, so their pulled-back third forms
vanish and both degrees are zero.

Apply the inverse-cylinder construction on each native
exterior, with side coefficients \(L_\theta^{-1}\),
\(S_{i,\theta}^{-1}\). In its exact coefficient equations
the velocities are
\[
 u_i=(\partial_\theta L_\theta^{-1})L_\theta,
 \qquad v_i=S_{i,\theta}(\partial_\theta S_{i,\theta}^{-1}),
 \qquad A_i'=u_{i,\rm ext}A_i,
 \quad B_i'=B_iv_{i,\rm ext},\quad A_i(0)=B_i(0)=1.
\]
Their inverses obey the reciprocal equations proved there.
The full collar velocity and its reverse give
\(\psi_{i,\theta}|_\partial=\Gamma_{i,\theta}^{-1}\),
including the complete composition seam.
Stokes and the relative coefficient isotopy give
\([\psi_{i,T}]=L^6\),
\([\psi_{i,T}^{-1}]=L^{-6}\), with zero right and
central coordinates. The native and ordinary transports
and endpoints obey
\[
 P^O_{i,\theta}=P^N_{i,\theta}\psi_{i,\theta},\qquad
 (P^O_{i,\theta})^{-1}=\psi_{i,\theta}^{-1}(P^N_{i,\theta})^{-1},
 \qquad
 \Phi^O_i=\Phi^N_i\psi_{i,T},\quad
 (\Phi^O_i)^{-1}=\psi_{i,T}^{-1}(\Phi^N_i)^{-1}.
\]
The native connection is chosen product on the support
collar as before, so both products have the full smooth
mapping-torus seam. Composition with \(\psi_{i,T}\)
therefore induces the exact relative-coordinate map
\[
 (m_i,n_i,s_i)\longmapsto(m_i+6,n_i,s_i),\qquad
 (m'_i,n'_i,s'_i)\longmapsto(m'_i-6,n'_i,s'_i)
\]
as its inverse. These maps determine the two product
changes, carrying each native right and central coordinate.
The native returns and the mutual common-exterior entries
remain the additional data used in subsequent whole-plumbing
calculations.

\end{proof}

\begin{theorem}[Stable derivative and relative pairs at the selected cusp]\hypertarget{tag-02UY}{}\label{night:P3K.52}
\hypertarget{tag-01UM}{}\label{iv:correction:P3K.52}
\StatementRecord{night:P3K.52}{false}{02UY}{\SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.48}, \SeriesRef{night:P3K.50}, \SeriesRef{night:P3K.51}}
\StatementRecord{iv:correction:P3K.52}{proved}{01UM}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.52}}
Use the positive selected-cusp loop
\(\rho=\rho_*e^{i\theta}\), \(0\leq\theta\leq2\pi\),
of \cref{night:P3K.48,night:P3K.50}, with its fixed
nonzero scalar, unchanged \(III^*\) cap, unmodified
finite pair, initial physical \(\delta\)-edge fan and
complete source, line, period and closing identifications.
In its ordinary plumbing product, use the ambient stable
frame and integral relative dual cycles of
\cref{night:P3K.51}. The return has stable-derivative vector
\[
                         \delta=(-12,-12,0)^T.
\]
Its three ordinary single-curve relative pairs are
\[
 (m_0,n_0)=(6,-6),\qquad
 (m_1,n_1)=(6,-6),\qquad
 (m_2,n_2)=(0,0).
\]
Their common physical central coordinate is \(-1\).
The native nonfixed products have pairs \((0,-6)\)
at \(C_1\) and \((-6,0)\) at \(C_2\), also with
physical central coordinate \(-1\). All coordinates
refer to these initial ordinary and native products
and their prescribed positive return.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The covering-group derivative and its relative prism.}
\phantomsection\label{iv:k52:part:derivative-prism}

Let \(E\) be the common exterior in the full ordinary
product of \cref{night:P3K.48,night:P3K.50}. Write
\(P_t:E\to E_t\) for its transport, with \(P_0=1\),
and \(F=P_1\) for the positive return after the prescribed
closing. Reverse transport gives \(P_t^{-1}\). The full
periodic collar product makes \(F\) the identity on a
collar of \(\partial E\). For the physical circle action
\(\delta_t\), put
\[
 a_t(\phi)=P_t^{-1}\delta_t(\phi)P_t,\qquad
 a_t(\phi)^{-1}=P_t^{-1}\delta_t(-\phi)P_t.
\]
These actions preserve the common boundary. The closing
square and its reciprocal give
\begin{equation}
 \begin{aligned}
 a_1(\phi)&=F^{-1}a_0(\phi)F,&
 a_0(\phi)&=Fa_1(\phi)F^{-1},\\
 \Delta_1&=F^{-1}\Delta_0F,&
 \Delta_0&=F\Delta_1F^{-1}.
 \end{aligned}
 \label{iv:k52:eq:ST.1}
\end{equation}
Here \(\Delta_t c=(a_t)_*([S^1_\phi]\times c)\)
is the oriented orbit-chain operator, and the maps in
the second line act on chains.

Use the oriented global frame of \(TS^6\oplus\mathbb R\)
restricted to \(E\). The framed derivatives of \(F\)
and \(a_t(\phi)\) are \(c_F(p)\) and \(d_t(\phi,p)\)
in \(G=GL^+_7(\mathbb R)\). The actual exterior of
\cref{night:P3K.29} is simply connected and has connected
boundary and \(H_2(E;\mathbb Z)=0\). Thus \(c_F\)
has a unique lift to the universal covering group
\(\widetilde G\) equal to one on the entire boundary
collar. Lift \(d_t\) from the value one at \(\phi=0\).
The endpoint at \(2\pi\) is one. Indeed the physical
action extends to the ambient vertices, where its three
complex weights are \((-1,0,1)\) or \((1,-1,0)\).
The product of their Spin endpoints is
\((-1)^{w_1+w_2+w_3}=1\). Moving the evaluation point
in the ambient sphere and then in the connected exterior
keeps this discrete endpoint fixed. The same holds along
the transport parameter. This argument uses the zero sum
of the actual vertex weights; the transported actions in
the later graph-prism applications have that same property.
We use these closed lifts with their covering-group
multiplication throughout.

The framed chain rule, its inverse rearrangement, and
the group inverse are the exact identities
\begin{equation}
 \begin{aligned}
 d_1(\phi,p)
  &=c_F(a_1(\phi)p)^{-1}d_0(\phi,Fp)c_F(p),\\
 d_0(\phi,Fp)
  &=c_F(a_1(\phi)p)d_1(\phi,p)c_F(p)^{-1},\\
 d_1(\phi,p)^{-1}
  &=c_F(p)^{-1}d_0(\phi,Fp)^{-1}c_F(a_1(\phi)p).
 \end{aligned}
 \label{iv:k52:eq:ST.2}
\end{equation}
The matrix identities follow by differentiation of
\cref{iv:k52:eq:ST.1}. The lifted identities follow
because both sides have value one at \(\phi=0\).

The integral third class on \(\widetilde G\) is represented
by the pullback of
\[
 \omega(g)=-\frac{\operatorname{tr}_{\mathbb R}
                         (g^{-1}dg)^3}{48\pi^2}.
\]
For its normalization use the polar homotopy and the
group inverse of each displayed matrix:
\[
 r_s(A)=A(A^TA)^{-s/2},\qquad
 r_s(A)^{-1}=(A^TA)^{s/2}A^{-1},\quad 0\leq s\leq1.
\]
Positive functional calculus makes this a smooth homotopy.
Write \(r:G\to SO(7)\) for \(A\mapsto A(A^TA)^{-1/2}\)
and \(j:SO(7)\hookrightarrow G\) for inclusion. Then
\(rj=\operatorname{id}_{SO(7)}\),
\(r_0=\operatorname{id}_G\), \(r_1=jr\), and every
\(r_s\) fixes \(SO(7)\) pointwise. The unique
lift based at the identity therefore retracts
\(\widetilde G\) onto \(\operatorname{Spin}(7)\).
The left quaternion subgroup represents the stable
generator used in \cref{night:P3K.31}. Its real trace
is twice the complex two-dimensional trace, so the
displayed form has integral one there. This fixes its
integral third class and the orientation convention.
The homotopy is applied to that class after the exact
covering-group identity has been established.

For arbitrary smooth group-valued maps \(g,h\), the
Maurer--Cartan identity gives
\[
 (gh)^*\omega=g^*\omega+h^*\omega+dB(g,h),\qquad
 B(g,h)=\frac{\operatorname{tr}_{\mathbb R}
                (g^{-1}dg\wedge dh\,h^{-1})}{16\pi^2}.
\]
The same formula holds on the cover, and inversion
pulls \(\omega\) back to \(-\omega\).
Indeed \(d(g^{-1}dg)=-(g^{-1}dg)^2\) and
\(d(dh\,h^{-1})=(dh\,h^{-1})^2\); expansion of
the cube gives the stated coefficient and sign.
Graded cyclicity gives \(d\omega=0\).
Set \(\Omega=c_F^*\omega\). It is a relative closed
three-form, zero on the entire collar, and defines
\(\delta(D)=\langle\Omega,D\rangle\) on integral
relative three-cycles through the based lift of \(c_F\).

Let \(x\) be an oriented relative two-cycle, represented
by a smooth chain with \(\gamma=\partial x\subset\partial E\).
Integrate \cref{iv:k52:eq:ST.2} over \(S^1_\phi\times x\)
in that order. Every product boundary term vanishes:
on \(S^1\times\gamma\), both occurrences of \(c_F\)
are the constant one with zero derivative. The third
form pulled back from \(c_F(p)\) factors through \(x\)
and hence vanishes. The remaining change in the
\(d_0\) term is its integral on \(S^1\times(Fx-x)\).
Here \(Fx-x\) is an absolute two-cycle. Choose an
integral three-chain \(y\) with \(\partial y=Fx-x\),
using \(H_2(E;\mathbb Z)=0\). Since
\(\partial(S^1\times y)=-S^1\times\partial y\)
and \(d_0^*\omega\) is closed, this integral is zero.
Thus
\begin{equation}
 \int_{S^1\times x}(d_1^*\omega-d_0^*\omega)
       =-\langle\Omega,\Delta_1x\rangle.
 \label{iv:k52:eq:ST.3}
\end{equation}

The actual action prism of \cref{iv:k51:eq:CT.8} is
\(Kc=a_*([0,1]_t\times[S^1_\phi]\times c)\).
Its product boundary gives
\[
 \partial Kx=(\Delta_1-\Delta_0)x+K\gamma,
 \qquad
 (\Delta_1-\Delta_0)x=\partial Kx-K\gamma.
\]
The chain \(K\gamma\) lies in \(\partial E\).
Closure of \(\Omega\) and its collar vanishing therefore
give \(\langle\Omega,\Delta_1x\rangle
=\langle\Omega,\Delta_0x\rangle\).

Finally apply Stokes to the closed lifted derivative
map on \([0,1]_t\times S^1_\phi\times x\), with this
displayed product orientation. Its boundary is top
minus bottom plus \([0,1]\times S^1\times\gamma\).
Consequently
\begin{equation}
 \begin{aligned}
 \int_{S^1\times x}(d_1^*\omega-d_0^*\omega)&=-W(\gamma),\\
 W(\gamma)&=\int_{[0,1]\times S^1\times\gamma}d_t^*\omega.
 \end{aligned}
 \label{iv:k52:eq:ST.4}
\end{equation}
The sign in \cref{iv:k52:eq:ST.3} and this boundary
sign give the relative derivative identity
\begin{equation}
                    \delta(\Delta_0x)=W(\gamma).
 \label{iv:k52:eq:ST.5}
\end{equation}

\paragraph{Full local frames and the closed tangent lift.}
\phantomsection\label{iv:k52:part:local-frames}

We evaluate \cref{iv:k52:eq:ST.4} on the generic normal
sections and vertex paths of
\hyperref[iv:k51:part:relative-chains]{the graph-cycle construction} of \cref{night:P3K.51}.
Let \(e_p\) be the ambient stable frame and \(e_p^{\rm loc}\)
the oriented coordinate stable frame in a fixed reference
curve tube. Their full comparison and reciprocal are
\[
 g(p)=e_p^{-1}e_p^{\rm loc},\qquad
 g(p)^{-1}=(e_p^{\rm loc})^{-1}e_p.
\]
The derivative matrices in these two frames therefore satisfy
\begin{equation}
 \begin{aligned}
 d_t^{\rm loc}(\phi,p)
   &=g(a_t(\phi)p)^{-1}d_t(\phi,p)g(p),\\
 d_t(\phi,p)
   &=g(a_t(\phi)p)d_t^{\rm loc}(\phi,p)g(p)^{-1}.
 \end{aligned}
 \label{iv:k52:eq:ST.6}
\end{equation}
On the closed graph trace, the Maurer product identity
in the preceding paragraph cancels the boundary forms.
The term from \(g(p)\) factors through the graph path.
Consequently the change in its third integral is
\(-\langle g^*\omega,K\gamma\rangle\), with the
actual orbit trace and the same oriented product as before.

For each individual edge, close its parameter-independent
end traces with \(D^2_t\times S^1_\phi\), using the
endpoint map constantly in the disc variable. These are
the endpoint caps of the cited graph-cycle construction;
their third forms vanish. The frame comparison extends
over the annulus times the entire normal four-disc.
On that domain the explicit homotopy
\[
 R_u(z,Q)=(z,(1-u)Q),\qquad 0\leq u\leq1,
\]
retracts to the zero-section annulus. Applying its chain
prism to the capped orbit three-cycle carries that cycle
to a map of rank at most two. Since \(g^*\omega\) is
closed, its integral is unchanged along this homotopy
and is zero at the last map. Thus the full frame change
contributes zero on each capped edge trace. On the
vertex balls the coordinate frames extend, and both
the vertex traces and their endpoint caps are independent
of \(t\); their third integrals vanish. The caps have
opposite orientations on the adjacent edge and vertex
pieces, so their contributions cancel in the graph cycle.
This comparison retains every entry of \(g\), including
its scalar determinant factor.

Here are the entire local operators. Use the based
periodic logarithms \(\ell_\alpha,\ell_g,\ell_\eta,
\ell_\kappa\) and the radial function
\(\tau(s)=2\vartheta(s)/\pi\) of
\cref{iv:k48:eq:unit-logs,iv:k48:eq:radial-function}.
For \(0\leq\sigma\leq1\), put
\[
 \begin{aligned}
 \mathcal D_{0,\sigma}
  &=\operatorname{diag}\bigl(e^{\sigma\tau(\ell_\eta-\ell_\alpha)},
                  e^{\sigma\tau(\ell_\kappa+\ell_\alpha)}\bigr),\\
 \mathcal D_{1,\sigma}
  &=\operatorname{diag}\bigl(e^{\sigma\tau(\ell_\kappa-\ell_g)},
                  e^{\sigma\tau(\ell_g+\ell_\eta)}\bigr),\\
 \mathcal D_{2,\sigma}
  &=\operatorname{diag}\bigl(e^{\sigma\tau\ell_\eta},
                  e^{\sigma\tau\ell_\kappa}\bigr).
 \end{aligned}
\]
Each inverse negates its two exponents. With the unit
quaternion \(H\) of \cref{iv:k48:eq:OP.6}, define
\[
 \begin{aligned}
 T_0(Q)=T_2(Q)&=HQH^{-1},&
 T_0^{-1}(Q)=T_2^{-1}(Q)&=H^{-1}QH,\\
 T_1(Q)&=HQH,&T_1^{-1}(Q)&=H^{-1}QH^{-1},\\
 \mathcal K_{i,\sigma}&=\mathcal D_{i,\sigma}T_i,&
 \mathcal K_{i,\sigma}^{-1}&=T_i^{-1}\mathcal D_{i,\sigma}^{-1}.
 \end{aligned}
\]
The endpoint \(\sigma=1\) contains all the original
normal unit factors. The endpoint \(\sigma=0\) is
the angular product. These are periodic functions of
the parameter circle. At both radial ends the diagonal
maps commute with the physical vertex action, so the
transported action is fixed on the whole protected
vertex collars throughout.

Write \(w=(0,1,-1)\), \(z_i(\phi)=e^{iw_i\phi}z\),
and use \(Q=n_0+j\overline{n_1}\). Its inverse real
coordinate map sends \(x_0+ix_1+jx_2+kx_3\) to
\((n_0,n_1)=(x_0+ix_1,x_2+ix_3)\).
The original normal actions are
\[
 R_0(\phi)Q=Qe^{-i\phi},\quad
 R_1(\phi)Q=e^{-i\phi/2}Qe^{-i\phi/2},\quad
 R_2(\phi)Q=e^{i\phi/2}Qe^{-i\phi/2}.
\]
Each reciprocal is \(R_i(-\phi)\). In the curve
coordinate frame the full transported map is
\[
 (z,Q)\longmapsto
 (z_i(\phi),\mathcal K_{i,\sigma}R_i(\phi)
                         \mathcal K_{i,\sigma}^{-1}Q).
\]
Its inverse first recovers \(z=e^{-iw_i\phi}z'\)
and then applies
\(\mathcal K_{i,\sigma}R_i(-\phi)\mathcal K_{i,\sigma}^{-1}\)
to \(Q'\). All these factors use the unchanged radial
coordinate and parameter.

The normal Hopf coordinate and its reciprocal are
\[
 q_H=U(z)Q,\qquad Q=U(z)^{-1}q_H,\qquad
 U(z)=\frac{1+jz}{\sqrt{1+|z|^2}},\quad
 U(z)^{-1}=\frac{1-jz}{\sqrt{1+|z|^2}}.
\]
This coordinate change includes the derivative shear
\((D_zU)Q\). Its full derivative is included in the
frame matrix \(g\) above. On the Hopf normal coordinate
the action and its recovered-source reciprocal are
\[
 \begin{aligned}
 \mathcal A_{i,\sigma}(\phi)
   &=U(z_i(\phi))\mathcal K_{i,\sigma}R_i(\phi)
                     \mathcal K_{i,\sigma}^{-1}U(z)^{-1},\\
 \mathcal A_{i,\sigma}(\phi)^{-1}
   &=U(z)\mathcal K_{i,\sigma}R_i(-\phi)
                     \mathcal K_{i,\sigma}^{-1}U(z_i(\phi))^{-1}.
 \end{aligned}
\]
On the carried unit sphere each invertible real operator
\(A\) gives \(q\mapsto Aq/\|Aq\|\), with inverse
\(q'\mapsto A^{-1}q'/\|A^{-1}q'\|\). Positive
homogeneity verifies both compositions.

The original full germs are carried by the linearizations
of \hyperref[iv:k48:part:gluing]{the plumbing-product construction} of \cref{night:P3K.48}.
For \(R_\epsilon(z,Q)=(z,\epsilon Q)\), the maps
\(R_\epsilon^{-1}FR_\epsilon\) and
\(R_\epsilon^{-1}F^{-1}R_\epsilon\) are inverse for
\(\epsilon>0\). At zero they are
\[
 (z,Q)\mapsto(f(z),N(z)Q),\qquad
 (z',Q')\mapsto(f^{-1}(z'),N(f^{-1}(z'))^{-1}Q').
\]
The supplied cutoff-velocity flow and its reversed flow
give \(\Lambda_\theta\) and \(\Lambda_\theta^{-1}\).
The full family-to-reference product and its inverse are
\[
 \mathscr P_\theta=\Lambda_*^{-1}\mathcal K_\theta\Lambda_\theta,
 \qquad
 \mathscr P_\theta^{-1}
       =\Lambda_\theta^{-1}\mathcal K_\theta^{-1}\Lambda_*.
\]
The linearizations intertwine the original physical circle.
Thus conjugation by the fixed chart \(\Lambda_*\)
gives exactly the local action just printed. These full
maps carry the metric, rounded boundary and all unit
derivatives, and are smooth on the parameter circle.

Put \(N_i=\mathcal K_{i,\sigma}R_i(\phi)
\mathcal K_{i,\sigma}^{-1}\), an invertible real normal
operator. In the linearized chart the derivative at
\((z,Q)\), with its added stable line, has the form
\[
 G_1=\begin{pmatrix}J&0&0\\C&N_i&0\\0&0&1\end{pmatrix},
 \quad J=D(z\mapsto e^{iw_i\phi}z),\quad
 C(v)=(D_zN_i)(v)Q.
\]
Moving the evaluation point to \((z,uQ)\) gives the
explicit invertible homotopy and reciprocal
\[
 G_u=\begin{pmatrix}J&0&0\\uC&N_i&0\\0&0&1\end{pmatrix},
 \qquad
 G_u^{-1}=\begin{pmatrix}
 J^{-1}&0&0\\-uN_i^{-1}CJ^{-1}&N_i^{-1}&0\\0&0&1
 \end{pmatrix},\qquad 0\leq u\leq1.
\]
Its parameter and angular faces agree on their full
collars; its radial-end maps are independent of the
parameter. It therefore preserves the third integral
on the same capped trace. At \(u=0\) the base and
normal blocks are diagonal. Applying the full unit
homotopy above now gives the angular normal factors
\begin{equation}
 \begin{array}{c|c|c|c}
 &\text{base rotation}&A&B\quad(Q\mapsto AQB)\\ \hline
 C_0&1&1&H e^{-i\phi}H^{-1}\\
 C_1&e^{i\phi}&H e^{-i\phi/2}H^{-1}&H^{-1}e^{-i\phi/2}H\\
 C_2&e^{-i\phi}&H e^{i\phi/2}H^{-1}&H e^{-i\phi/2}H^{-1}.
 \end{array}
 \label{iv:k52:eq:ST.7}
\end{equation}

For the real quaternion representation, evaluation on
\((1,i,j,k)\) gives
\(\operatorname{tr}(L_iL_jL_k)=-4\) and
\(\operatorname{tr}(R_iR_jR_k)=4\).
Moreover \(\operatorname{tr}(L_xR_y)=4\operatorname{Re}(x)
\operatorname{Re}(y)\); hence the mixed cubic terms
for imaginary Maurer forms vanish. In the normalization
of the preceding paragraph, a left factor contributes
its quaternion third degree and a right factor its
negative. The base rotation is a separate real block
depending only on \(\phi\), so its third form is zero.
Thus the full stable third contribution of
\cref{iv:k52:eq:ST.7} is \(\deg A-\deg B\).

At \(C_1,C_2\), the normal pair ends at \((-1,-1)\).
The Spin normal lift is the path \((A,B^{-1})\)
and has endpoint the central minus one. The source
rotation has Spin endpoint \((-1)^{w_i}=-1\).
The two block embeddings into the stable Spin group
multiply these endpoints to \(+1\). At \(C_0\)
the full-angle normal lift and the fixed source block
already close. These are the full closed tangent lifts.
For the individual factor integrals, the radial ends
are parameter-independent, the angular ends are constant
central signs, and the periodic parameter faces cancel,
as in \hyperref[iv:k51:part:degrees]{the axis-volume calculation} of \cref{night:P3K.51}.
Its axis degrees therefore give the integers used in
\hyperref[iv:k52:part:relative-pairs]{the derivative-vector calculation}.

\paragraph{The derivative vector and the marked relative pairs.}
\phantomsection\label{iv:k52:part:relative-pairs}

The axis degrees and positive quaternion volume in
\cref{iv:k51:eq:CT.3,iv:k51:eq:inverse-axis-derivatives}
evaluate the factors of \cref{iv:k52:eq:ST.7} as
\begin{equation}
 \begin{array}{c|rr|r}
 &\deg A&\deg B&W_i=\deg A-\deg B\\ \hline
 C_0&0&-6&6\\
 C_1&-3&3&-6\\
 C_2&3&-3&6.
 \end{array}
 \label{iv:k52:eq:ST.8}
\end{equation}
For \(C_0\), the right full-angle inverse has degree
\(-2\deg(HiH^{-1})=-6\). At \(C_1\) the left
half-angle inverse has degree \(-3\); its right factor
uses the inverse axis of degree \(-3\), so has degree
\(+3\). At \(C_2\) the two half-angle factors give
\(+3,-3\). These integrals use path--parameter--circle
orientation. Its cyclic permutation to the
parameter--circle--path order in \cref{iv:k52:eq:ST.4}
has positive sign, and \(\theta=2\pi t\) preserves
the parameter orientation.

The \hyperref[iv:k52:part:local-frames]{capped frame comparison}
gives zero vertex contribution. Thus the graph cycles
\(\gamma_j=a_j-a_0\) have
\[
 W(\gamma_1)=W_1-W_0=-12,\qquad
 W(\gamma_2)=W_2-W_0=0.
\]
The integral orbit maps of \cref{iv:k51:eq:CT.7} are
\(\Delta x_1=D_1\) and \(\Delta x_2=-D_2\).
Applying \cref{iv:k52:eq:ST.5} therefore gives
\(\delta_1=-12\) and \(-\delta_2=0\).
The \hyperref[iv:k50:part:fixed-variation]{fixed-curve calculation} of \cref{iv:correction:P3K.50}
uses the same ambient frame, positive parameter and
relative-dual orientation and gives \(\delta_0=-12\).
Consequently
\begin{equation}
                         \delta=(-12,-12,0)^T.
 \label{iv:k52:eq:ST.9}
\end{equation}

We now apply the full first-resolution frame dictionary
of \cref{iv:k31:eq:relative-pair}. Write \(\mu_i\)
for the positive complex normal meridians and keep
\(\mu_j\cdot D_i=\delta_{ji}\). Filling the other
two curve tubes gives the marked single-curve exterior
\(E_i\), with inclusion \(j_i:E\longrightarrow E_i\).
Extend the actual return \(F\) by the identity on
those filled tubes, obtaining \(F_i\); the reciprocal
is \(F^{-1}\) on the common exterior and the identity
on the same tubes. The full collar equality of the
ordinary product makes both maps smooth and gives
\[
             j_iF=F_ij_i,\qquad j_iF^{-1}=F_i^{-1}j_i.
\]
On absolute third homology,
\[
           (j_i)_*\mu_j=\delta_{ij}\bar\mu_i,
\]
where \(\bar\mu_i\) is the positive single-star
meridian. The other meridians bound the filled normal
four-discs; the selected meridian keeps its positive
complex normal chart and orientation.

Use the restriction map of \cref{iv:k31:eq:disc-restriction},
\[
 R_i:H_3(E_i,\partial E_i;\mathbb Z)
       \longrightarrow H_3(E,\partial E;\mathbb Z).
\]
Its chain map first quotients by
\(A_i=\partial E_i\cup\overline{E_i\setminus E}\)
and then uses collar excision. In the marked product
\(\chi_i:E_i\longrightarrow D^3_h\times S^3_{q_H}\)
of the paragraph \hyperref[iv:k23:part:products]{\emph{The two local products and the parameter clutch}} of \cref{iv:correction:P3K.23}, with the displayed
reciprocal \(\chi_i^{-1}\), put
\[
 t_i=(\chi_i^{-1})_*\bigl(-[D^3_h\times\{q_H\}]\bigr).
\]
The integral intersection square gives
\(\mu_j\cdot R_i(t_i)=\delta_{ji}\), hence
\(R_i(t_i)=D_i\). The inverse on its image is
\(kD_i\longmapsto kt_i\). Since \(F_i\) and its
reciprocal are the identity on the filled pieces and
their full collars, the same restriction square gives
\[
 (j_i)_*\operatorname{Var}_F(R_i(t_i))
       =\operatorname{Var}_{F_i}(t_i).
\]
Here \((j_i)_*\) acts on the absolute variation cycle.
For either the ambient or the product stable frame,
the derivative map is one on the filled pieces;
restriction of its relative third class therefore
pairs with \(D_i=R_i(t_i)\) exactly as the single-star
class pairs with \(t_i\).

Let \(\bar\sigma\) and \(\bar P_i=\bar\sigma\bar g_i\)
be the ambient and actual product stable frames on
\(E_i\). On \(E\), put
\(\sigma=j_i^*\bar\sigma\), \(P_i=j_i^*\bar P_i\)
and \(g_i=\bar g_i\circ j_i\), so \(P_i=\sigma g_i\).
The coordinate arrows of \cref{iv:k31:eq:first-product},
with \(q=q_H\), are those of this marked \(\chi_i\).
In particular \(q_H=uc\) has reciprocal
\(c=u^{-1}q_H\). On the marked positive normal chart,
use the complete matrix \(G_1\) and its reciprocal from
\cref{iv:k31:eq:frame-inverse}. Its source-to-normal block is
\(-u^{-1}(du)u^{-1}q_H\), and its normal block is
\(L_{q_H}R_4\), with the source and radial orientations
specified there. Writing \(e_i^c\) for this complex
coordinate stable frame, the full ambient comparison is
\[
 H_i=\sigma^{-1}e_i^c,\qquad H_i^{-1}=(e_i^c)^{-1}\sigma,
 \qquad
 g_i=H_i(G_1\oplus1),\quad
 g_i^{-1}=(G_1^{-1}\oplus1)H_i^{-1}.
\]
These are the restricted frames defined above, with the
same positive normal meridian and filled-disc extensions.
The frame-class calculation of \cref{iv:k31:eq:frame-class}
therefore gives, in the integral meridian basis,
\[
                  \langle g_i^*\eta,\mu_j\rangle=\delta_{ij}.
\]

For this actual boundary-fixed \(F\), the frame maps
and their inverse rearrangement are
\[
 \begin{aligned}
 c_{P_i}(F)(p)&=g_i(Fp)^{-1}c_\sigma(F)(p)g_i(p),\\
 c_\sigma(F)(p)&=g_i(Fp)c_{P_i}(F)(p)g_i(p)^{-1}.
 \end{aligned}
\]
The integral cellular calculation of
\cref{iv:k29:eq:frame-square,iv:k29:eq:frame-pairing}
applies to exactly these maps: the exterior is simply
connected, the derivative lifts are one on the full
boundary collar, and the two boundary occurrences of
\(g_i\) cancel. It gives
\[
 \langle c_{P_i}(F)^*\eta,D_i\rangle
   =\delta_i-\langle g_i^*\eta,F_*D_i-D_i\rangle
   =\delta_i-V_{ii}.
\]
Apply the preceding restriction square with the product
frame. It identifies the left side with
\(\langle c_{\bar P_i}(F_i)^*\eta,t_i\rangle\).
The ordered product disc has
\(\bar\mu_i\cdot[D^3_h]=-1\), so \(t_i\) is its
negative. The exact generator derivative and graph
calculations in \cref{iv:k31:eq:generator-derivative}
give derivative \(-2n_i\) and variation \(m_i+n_i\)
on \([D^3_h]\). Thus the derivative pairing on
\(t_i\) is \(2n_i\). Also
\((j_i)_*\operatorname{Var}_F(D_i)=V_{ii}\bar\mu_i\),
so the variation square gives
\(V_{ii}=-m_i-n_i\). Together these identities give
\[
                 2n_i=\delta_i-V_{ii},\qquad
                 V_{ii}=-m_i-n_i.
\]

Apply the integral isomorphism of
\cref{iv:k31:eq:parity-dictionary}, on its exact domain
\[
 \mathcal L=\{(V,d)\in\mathbb Z^2:V\equiv d\pmod2\}.
\]
The mutually inverse coordinate maps are
\[
 \begin{aligned}
 \Psi:\mathbb Z^2&\longrightarrow\mathcal L,&
 (m,n)&\longmapsto(-m-n,-m+n),\\
 \Psi^{-1}:\mathcal L&\longrightarrow\mathbb Z^2,&
 (V,d)&\longmapsto\left(-\frac{V+d}{2},\frac{d-V}{2}\right).
 \end{aligned}
\]
Both identity composites are proved in that dictionary.
The variation matrix in \cref{iv:k51:eq:matrix} has
\(V_{ii}=0\), and the three inputs are
\((0,-12),(0,-12),(0,0)\), all in \(\mathcal L\).
Applying the displayed inverse gives the ordinary pairs
\begin{equation}
 (m_0,n_0)=(6,-6),\qquad
 (m_1,n_1)=(6,-6),\qquad
 (m_2,n_2)=(0,0).
 \label{iv:k52:eq:ST.10}
\end{equation}

Extending each \(F_i\) by the identity across its remaining
selected tube gives the same oriented six-sphere return:
it is \(F\) on the common exterior and the identity on
the entire three-curve neighbourhood. The reciprocal uses
\(F^{-1}\) and the same identity pieces. The full
physical cap maps in
the paragraphs \hyperref[iv:k68:part:physical-transfer]{\emph{The physical transfer and its inverse clutch}} of \cref{iv:correction:P3K.6} and \hyperref[iv:k50:part:fixed-variation]{\emph{The fixed return}} of \cref{iv:correction:P3K.50}
give its class \(-1\). In the marked relative group,
\[
 L(y,q_H)=(y,\zeta(y)q_H),\qquad
 R(y,q_H)=(y,q_H\zeta(y))
\]
have inverses with \(\zeta^{-1}\) on the same respective
sides. These same formulas on \(D^3\times D^4\)
extend the seven-disc, fixing its side collar.
The positive central generator is the one fixed in
the paragraph \hyperref[iv:k23:part:central-sign]{\emph{The oriented central plumbing}} of \cref{iv:correction:P3K.23}. Hence each ordinary
relative pair above has physical central coordinate \(-1\).

Finally apply the two full product comparisons of
\hyperref[iv:k50:part:nonfixed-products]{the nonfixed-star construction} of \cref{iv:correction:P3K.50}.
For \(i=1,2\), their collar maps and reciprocals are
\[
 \Gamma_{i,\theta}=b^O_{i,\theta}(b^N_{i,\theta})^{-1},
 \qquad
 \Gamma_{i,\theta}^{-1}=b^N_{i,\theta}(b^O_{i,\theta})^{-1}.
\]
They contain the full source, unit, normal metric and
germ arrows. The supplied periodic collar-velocity flow
\(\psi_{i,\theta}\) equals \(\Gamma_{i,\theta}^{-1}\)
on the whole collar; its inverse is the reverse
time-dependent flow. With \(T=2\pi\), its exact
transport and endpoint squares are
\[
 \begin{aligned}
 P^O_{i,\theta}&=P^N_{i,\theta}\psi_{i,\theta},&
 (P^O_{i,\theta})^{-1}
      &=\psi_{i,\theta}^{-1}(P^N_{i,\theta})^{-1},\\
 \Phi_i^O&=\Phi_i^N\psi_{i,T},&
 \Phi_i^N&=\Phi_i^O\psi_{i,T}^{-1}.
 \end{aligned}
\]
The two connections defining \(\Phi_i^O\) and \(F_i\)
agree with this boundary product. Their affine interpolation
and reverse transports give a relative endpoint isotopy,
so they represent the same marked relative return.
The full-germ endpoint isotopy and the coefficient
isotopy of \cref{iv:k50:eq:OR.7} give
\([\psi_{i,T}]=L^6\), \([\psi_{i,T}^{-1}]=L^{-6}\),
with zero right and central coordinates. Thus the exact
coordinate map and reciprocal are
\[
 (m_i^N,n_i^N,s_i^N)\longmapsto(m_i^N+6,n_i^N,s_i^N),
 \qquad
 (m_i^O,n_i^O,s_i^O)\longmapsto(m_i^O-6,n_i^O,s_i^O).
\]
Substitution in \cref{iv:k52:eq:ST.10} gives the native
pairs \((0,-6)\) at \(C_1\) and \((-6,0)\) at
\(C_2\), both with physical central coordinate \(-1\).
These are the stated initial ordinary and native products.

\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The three first selected-cusp flops]\hypertarget{tag-02V0}{}\label{night:P3K.54}
\hypertarget{tag-01UN}{}\label{iv:correction:P3K.54}
\StatementRecord{night:P3K.54}{false}{02V0}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.40}, \SeriesRef{night:P3K.42}, \SeriesRef{night:P3K.45}, \SeriesRef{night:P3K.50}, \SeriesRef{night:P3K.52}}
\StatementRecord{iv:correction:P3K.54}{proved}{01UN}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.54}}
Retain the positive selected-cusp source loop of
\cref{night:P3F.54,night:P3F.56}, with either of its specified
one-cap data, fixed norm numerator \(\nu=\pm1\), fixed
nonzero scalar, full line lift and finite character. Keep the
\(III^*\) cap, the unmodified coalescing finite pair and all
source-period and annular maps. The signed norm denoted \(n\)
in \cref{night:P3F.56} is \(n=\nu\), with inverse \(\nu=n\).
In the initial physical
\(\delta\)-edge fan, the first periodic flops at the fixed
vertical curve \(C_0\), horizontal curve \(C_1\) and diagonal
curve \(C_2\) have oriented return classes
\[
             (21,21,27)\quad\hbox{in }\mathbb Z/28.
\]
Their native right integers before the flop are \((-6,-6,0)\).
The conclusion uses the native product on each of these three
original stars.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The three native stars.}
\label{iv:k54:part:native-stars}

For the fixed star use the source coordinate and physical normal
chart of \cref{night:P3K.40,night:P3K.42}:
\begin{equation}\label{iv:k54:eq:FF.1}
 z=Z=\frac{s-\rho}{s+\rho},\qquad q=zn_0n_1,\qquad
 z'=z^{-1},\quad n'_i=zn_i.
\end{equation}
Here \(q\) is the original base coordinate, while the Tate
period is the full function \(q_T=\kappa(q,\rho)q\).
The scalar and the full line multiplier are retained.
In the toric charts of
\cref{iv:k50:eq:OR.2,iv:k50:eq:nonfixed-charts}, write the
first chart as \((a,b,c)\), the second as \((u,v,w)\).
The native first coordinates on \(C_0,C_1,C_2\) are respectively
\((b,a,c),(c,a,b),(a,b,c)\). Their second coordinates are
\begin{equation}\label{iv:k54:eq:native-second}
 \begin{array}{c|ccc}
  &z'&n'_0&n'_1\\ \hline
 C_0&\kappa w&\alpha v&(\kappa\alpha)^{-1}u\\
 C_1&\eta v&g w&(g\eta)^{-1}u\\
 C_2&u&v&w .
 \end{array}
\end{equation}
The coefficient \(\alpha\) is the full fixed-star normal
coefficient in those charts, \(g\) is the source translation
multiplier, and \(\eta=\lambda\beta\) is the line and suspension
coefficient. In particular the horizontal chart is
\begin{equation}\label{iv:k54:eq:FF.2}
 (z,n_0,n_1)=(c,a,b),\qquad
 (z',n'_0,n'_1)=(\eta v,g w,(g\eta)^{-1}u),
\end{equation}
and the diagonal chart is
\begin{equation}\label{iv:k54:eq:FF.3}
 (z,n_0,n_1)=(a,b,c),\qquad
 (z',n'_0,n'_1)=(u,v,w).
\end{equation}
Substitution of the six original chart maps gives
\(z'=z^{-1}\), \(n'_i=zn_i\) in every row. The inverse
standard transition is
\[
              z=(z')^{-1},\qquad n_i=z'n'_i.
\]
The inverse of the coefficient change in
\cref{iv:k54:eq:native-second} is
\begin{equation}\label{iv:k54:eq:native-inverse}
 \begin{array}{c|ccc}
  &u&v&w\\ \hline
 C_0&\kappa\alpha n'_1&\alpha^{-1}n'_0&\kappa^{-1}z'\\
 C_1&g\eta n'_1&\eta^{-1}z'&g^{-1}n'_0\\
 C_2&z'&n'_0&n'_1 .
 \end{array}
\end{equation}
Both products recover \(q=z'n'_0n'_1=zn_0n_1\).
Thus every coefficient in the inverse is evaluated at the same
recovered \((q,\rho)\); this includes its constant, modulus and
parameter winding. The first-coordinate inverse is the indicated
inverse permutation of \((a,b,c)\).

\paragraph{Source, line and cap equivariance.}
\label{iv:k54:part:equivariance}

Let \(\Phi_i\) denote one of these coordinate arrows from an
original chart to its native chart. For an original overlap,
period, annular or closing arrow \(F_{ji}:U_i\to U_j\), its
native expression and its inverse are
\begin{equation}\label{iv:k54:eq:full-conjugation}
 F^{\rm nat}_{ji}=\Phi_jF_{ji}\Phi_i^{-1},\qquad
 (F^{\rm nat}_{ji})^{-1}=\Phi_iF_{ji}^{-1}\Phi_j^{-1}.
\end{equation}
These formulas act on the complete source and line coordinates.
Explicitly, write a source-line arrow as
\[
 F_{ji}(p,V)=(f_{ji}(p),c_{ji}(p)V),\qquad
 F_{ji}^{-1}(p',V')
 =\bigl(f_{ji}^{-1}(p'),
       c_{ji}(f_{ji}^{-1}(p'))^{-1}V'\bigr).
\]
At the source-line stage, a Cartier coordinate arrow
\(J_i(p,V)=(j_i(p),a_i(p)V)\) has inverse
\[
 (p',V')\longmapsto
       (j_i^{-1}(p'),a_i(j_i^{-1}(p'))^{-1}V').
\]
In these Cartier coordinates the forward overlap coefficient,
with \(p=j_i^{-1}(p')\), is
\[
       a_j(f_{ji}(p))\,c_{ji}(p)\,a_i(p)^{-1}.
\]
Its reciprocal is evaluated at that recovered source point in
the reverse expression. Composing with the displayed toric
and native coordinate maps gives
\cref{iv:k54:eq:full-conjugation}. In particular this specifies
the complete coefficients of every period power and its reciprocal.

The period lattice acts freely on the orbit of each chosen
conifold cell: \(C+\delta=C\) would place every translate
\(v+j\delta\), \(j\in\mathbb Z\), of a vertex in the
bounded height-one cell, so \(\delta=0\).
For a chosen representative \(C\), let
\(D_\gamma^\pm\) be the original period maps on the two
resolutions, and let \(\Phi_C^\pm\) be their native chart maps.
The complete maps from the disjoint union of labelled native
cell charts to the disjoint union of original cell charts are
\[
 (\gamma,x)\longmapsto
       \bigl(\gamma,D_\gamma^\pm(\Phi_C^\pm)^{-1}(x)\bigr),\qquad
 (\gamma,p)\longmapsto
       \bigl(\gamma,\Phi_C^\pm(D_\gamma^\pm)^{-1}(p)\bigr).
\]
Here \(p\in D_\gamma^\pm C\). The original period action sends
\((\gamma,p)\) to \((\delta+\gamma,D_\delta^\pm p)\), and
the native labelled action sends \((\gamma,x)\) to
\((\delta+\gamma,x)\). The period group law proves both
inverse compositions and equivariance. The overlap identifications
are given exactly in \cref{iv:k54:eq:full-conjugation}, so these maps
also descend after those identifications. Every period coefficient
occurs in the displayed \(D_\gamma^\pm\) and its inverse. A
boundary comparison \(T_C\) on the representative extends by
\[
 T_\gamma=D_\gamma^+T_C(D_\gamma^-)^{-1},\qquad
 T_\gamma^{-1}=D_\gamma^-T_C^{-1}(D_\gamma^+)^{-1}.
\]
The same overlap formula applies at the edge of this cell
neighbourhood. On the finite cap take \(\Phi_{\rm cap}\) to be
the identity. An attachment \(G:U_{\rm cap}\to U_i\) becomes
\(\Phi_iG\), with inverse \(G^{-1}\Phi_i^{-1}\).
Consequently the original root action and finite line character
on the cap, and their complete annular comparison, are retained.

Here is the full coefficient isotopy used for the native boundary
marking. On the retained parameter annulus write each normal
unit \(\kappa,\alpha,g,\eta\) as
\[
 u_{\rm ch}(\rho,q)=\rho^e\exp H(\rho,q),\qquad
 u_{{\rm ch},\sigma}=\rho^e\exp((1-\sigma)H),\quad
 u_{{\rm ch},\sigma}^{-1}=\rho^{-e}\exp(-(1-\sigma)H).
\]
The integer \(e\) is its original parameter winding
(\(-6\) for \(\kappa\), zero for the other three), and \(H\) is the
given extending logarithm after that power has been removed.
Thus the path retains the complete integral character. Apply
these coefficient changes on both resolution charts and on their
common punctured conifold by \cref{iv:k54:eq:full-conjugation}.
For a nonlinear normal germ \(F\) preserving the zero section,
the rescaling maps
\(\delta_\epsilon(x,n)=(x,\epsilon n)\) give
\[
 F_\epsilon=\delta_\epsilon^{-1}F\delta_\epsilon,\qquad
 F_\epsilon^{-1}=\delta_\epsilon^{-1}F^{-1}\delta_\epsilon
       \quad(\epsilon>0).
\]
On both resolutions the normal scaling sends the conifold
matrix \(ac^T\) to \(\epsilon ac^T\); hence it is the
same scaling on their common punctured conifold.
Writing \(f_0\) for its map on the zero section and \(A_x\)
for its normal derivative, their smooth limits are
\[
 (x,n)\longmapsto(f_0(x),A_xn),\qquad
 (x',n')\longmapsto
       (f_0^{-1}(x'),A_{f_0^{-1}(x')}^{-1}n').
\]
This is the rescaling of paragraph~\hyperref[iv:k40:part:source-product]{\emph{The source product}} of \cref{iv:correction:P3K.40},
applied to the precise coefficient changes above.
On a smaller common collar integrate the full parameter
velocity \((\partial_\sigma F_\sigma)F_\sigma^{-1}\)
times a cutoff equal to one on the compact track of the
prescribed germ. With initial value the identity, this flow
\(H_\sigma\) equals \(F_\sigma F_0^{-1}\) on that track.
Thus the extension of the prescribed arrow is \(H_\sigma F_0\);
its inverse is \(F_0^{-1}H_\sigma^{-1}\), where
\(H_\sigma^{-1}\) is the reverse flow.
The cutoff is chosen in the full collar on which both germ
directions are defined. On that track uniqueness of the flow
retains the entire prescribed germ, and hence every boundary jet.
The coefficients and cutoffs are periodic in the closed
\(\rho\)-parameter, so the flow and its inverse have the same
closing seam. The transported boundary comparison is
\[
 T_\sigma=F_\sigma^+T_C(F_\sigma^-)^{-1},\qquad
 T_\sigma^{-1}=F_\sigma^-T_C^{-1}(F_\sigma^+)^{-1}.
\]
It therefore retains the original closing maps as well as the
boundary values.

\paragraph{The common Cox boundary and its family action.}
\label{iv:k54:part:cox-boundary}

Apply \cref{iv:lemma:cox-hopf-action} in each of the three
native stars. The native coordinates of
\cref{iv:k54:eq:FF.1,iv:k54:eq:FF.2,iv:k54:eq:FF.3}
give its quotient \(K=(S^3_a\times S^3_c)/S^1\), with
\((a,c)\sim(e^{i\phi}a,e^{-i\phi}c)\). The dictionary is
\[
 u=a_0+ja_1,\quad v=c_0+j\overline{c_1},\qquad
 (h,q_H)=(uiu^{-1},uv),\quad
 (k,q_H)=(v^{-1}iv,uv).
\]
The two inverse Hopf charts are
given in \cref{iv:cox:eq:hopf-inverses}: the first product uses
\(u=u_h,\ v=u_h^{-1}q_H\), and the second uses
\(v=u_k^{-1},\ u=q_Hu_k\). The complex-coordinate inverse
in the lemma recovers \((a,c)\) modulo the displayed circle.
In these native products their comparison and its exterior
extension are
\begin{equation}\label{iv:k54:eq:FF.4}
 \begin{aligned}
 \tau(h,q_H)&=(q_H^{-1}hq_H,q_H),&
 \tau^{-1}(k,q_H)&=(q_Hkq_H^{-1},q_H),\\
 T(y,q_H)&=(q_H^{-1}yq_H,q_H),&
 T^{-1}(y,q_H)&=(q_Hyq_H^{-1},q_H).
 \end{aligned}
\end{equation}
These are the source-specific arrows obtained from
\cref{iv:k40:eq:SF.7,iv:cox:eq:exterior-map} by the native
dictionary. In particular \(T\) is smooth at \(y=0\) and
preserves the product orientation, by the cited lemma.

The Cox powers give arbitrary integers
\((A_0,A_1,C_0,C_1)\). Set
\(S=A_0+A_1+C_0+C_1\) and use the same factors as in that
lemma:
\[
 \begin{array}{ll}
 a_\theta=e^{i(A_0-A_1)\theta/2},&
 d_\theta=e^{i(A_0+A_1)\theta/2},\\
 e_\theta=e^{i(C_0+C_1)\theta/2},&
 b_\theta=e^{i(C_0-C_1)\theta/2}.
 \end{array}
\]
The application of \cref{iv:k40:eq:SF.8} is
\[
 u'=a_\theta u d_\theta,\quad v'=e_\theta v b_\theta,
 \quad h'=a_\theta h a_\theta^{-1},\quad
 k'=b_\theta^{-1}k b_\theta,
\]
\begin{equation}\label{iv:k54:eq:weight-action}
 q'_H=a_\theta e^{hS\theta/2}q_Hb_\theta
      =a_\theta q_He^{kS\theta/2}b_\theta.
\end{equation}
The first-product inverse first recovers
\(h=a_\theta^{-1}h'a_\theta\), then uses
\[
 q_H=e^{-hS\theta/2}a_\theta^{-1}q'_Hb_\theta^{-1}.
\]
The second-product inverse first recovers
\(k=b_\theta k'b_\theta^{-1}\), then uses
\[
 q_H=a_\theta^{-1}q'_Hb_\theta^{-1}e^{-kS\theta/2}.
\]
The lemma proves that these two actions are intertwined by
\(\tau\), that both inverse products hold, and that their
parameter seams close with all derivatives. The coefficient
paths and full collar maps of
\hyperref[iv:k54:part:equivariance]{source, line and cap equivariance}
carry this identity to the
original family: its boundary arrows are the previously
displayed \(T_\sigma\) and \(T_\sigma^{-1}\).
Thus \cref{iv:k54:eq:FF.4} identifies its positive return on
the two resolutions with all original closing and cap maps.

\paragraph{Native coordinates and the first-flop classes.}
\label{iv:k54:part:flop-values}

Use the relative generators of
\cref{night:P3K.23} in these oriented products:
\[
 L(y,q_H)=(y,\zeta(y)q_H),\qquad
 R(y,q_H)=(y,q_H\zeta(y)).
\]
Here \(\zeta:D^3\to S^3\) has degree one and is one
near the boundary. Their inverses multiply by
\(\zeta(y)^{-1}\) on the same side.
The central generator \(\mathcal C\) is the positive
oriented six-sphere return; \(L\) and \(R\) have zero
closed six-sphere class.

The physical line is the original nonzero-vector line \(M\).
For a source-line arrow
\(\ell(p,V)=(f(p),c(p)V)\), its dual-line coefficient is
\(c(p)^{-1}\), and the inverse dual arrow has coefficient
\(c(f^{-1}(p'))\) at the recovered source point.
These are the line arrows carried by
\cref{iv:k54:eq:full-conjugation}. Apply the physical transfer
of \cref{night:P3K.68} to those arrows, with its
Cartier-to-Cox map and inverse and its cap maps \(Q,-Q\).
They carry the fixed finite character and all scalar
coefficients. The physical index and return
in \cref{iv:f56:eq:SC.19} therefore give the same central
coordinate \(s=-1\) on each native star.

The fixed-star pair is
given in \cref{iv:k42:eq:SP.23}. For the other two stars the
ordinary pairs in \cref{night:P3K.52,iv:correction:P3K.52}
are \((6,-6)\) and \((0,0)\). The full native-to-ordinary
maps of \cref{iv:k50:eq:OR.11} are composition with
\(L^6\), and their inverses are composition with \(L^{-6}\):
\[
 (m,n,s)\longmapsto(m+6,n,s),\qquad
 (m',n',s')\longmapsto(m'-6,n',s').
\]
The relative coefficient isotopy in
paragraph~\hyperref[iv:k50:part:inverse-cylinder]{\emph{The inverse cylinder}} of \cref{iv:correction:P3K.50} supplies their zero
central coordinate together with both full boundary germs.
Consequently the three original native triples are
\begin{equation}\label{iv:k54:eq:FF.5}
 \begin{array}{c|rrr}
 &m&n&s\\ \hline
 C_0&0&-6&-1\\
 C_1&0&-6&-1\\
 C_2&-6&0&-1 .
 \end{array}
\end{equation}

The directed relative conjugation of
\cref{night:P3K.23} applies to the exact product arrow
in \cref{iv:k54:eq:FF.4}. It gives
\begin{equation}\label{iv:k54:eq:FF.6}
 T(L^mR^n\mathcal C^s)T^{-1}
       =L^{-n}R^{m+2n}\mathcal C^{s+n}.
\end{equation}
Its inverse coordinate map is
\[
 (m',n',s')\longmapsto(n'+2m',-m',s'+m'),
                 \qquad s'\in\mathbb Z/28.
\]
Both compositions recover \((m,n,s)\). Substitution of
\cref{iv:k54:eq:FF.5} gives the second-resolution triples
\[
             (6,-12,-7),\quad(6,-12,-7),\quad(0,-6,-1).
\]
Their central coordinates are \((-7,-7,-1)\), hence
\((21,21,27)\) in \(\mathbb Z/28\).

For the first-resolution complex convention after the flop,
use the transported reset of
paragraph~\hyperref[iv:k31:part:complex-reset]{\emph{The complex reset and its full family action}} of \cref{iv:correction:P3K.31}:
\[
 \mathcal J(y,q_H)=(Jy,Jq_H),\qquad
 J(q_H)=k\overline{q_H}k^{-1},\qquad \mathcal J^{-1}=\mathcal J.
\]
The two real reflections have total orientation sign \(+1\).
Their full relative conjugation exchanges \(L,R\) and fixes
\(\mathcal C\). The reset pairs are therefore
\((-12,6),(-12,6),(-6,0)\), with the same central
coordinates. The composite flop and reset has coordinate map
\[
 (m,n,s)\longmapsto(m+2n,-n,s+n).
\]
This map is its own inverse; in particular it recovers the
initial triple when the directed operation is reversed.

\paragraph{The diagonal source comparison.}
\label{iv:k54:part:diagonal-comparison}

The half-source transport of \cref{night:P3K.45} supplies
a further map to this same diagonal filling. In its complete
Tate and source-Cartier coordinates it is
\[
 I:(Z,V,q_T,\rho)\longmapsto(q_T/Z,V,q_T,-\rho),
 \qquad I^{-1}=I
\]
with the continued node marking. For the suspension arrows
\[
 B(Z,V)=(\xi^{-1}Z,\lambda q\upsilon\,V),\qquad
 B'(Z,V)=(\xi Z,\lambda q\upsilon\,V),
\]
the functions \(\xi,\upsilon\) are precisely the full
coefficients denoted \(g,C\) in the retained Cartier chart
of \cref{iv:k45:eq:RF.2,iv:f54:eq:SM.12}.
Their inverses are
\[
 B^{-1}(Z,V)=(\xi Z,(\lambda q\upsilon)^{-1}V),\qquad
 (B')^{-1}(Z,V)=(\xi^{-1}Z,(\lambda q\upsilon)^{-1}V).
\]
The identity \(IB=B'I\) retains this full line coefficient.
The source involution fixes \(q_T\) and the recovered
\(q=Q_\rho^{-1}(q_T)\); the continued nonzero base unit
\(\upsilon\) is the same one at that point. Thus both
inverse arrows evaluate every reciprocal at the recovered
base point.

Here is its dictionary with the preceding native charts.
Write \(W_i(\rho)\) for the retained source-Cartier chart,
\(N_i(\rho)\) for its native chart, and
\(\Phi_i(\rho):W_i(\rho)\to N_i(\rho)\) for the full
coordinate composite in \cref{iv:k54:eq:full-conjugation}.
At \(-\rho\), the index \(i\) names the continued image
chart \(I(W_i(\rho))\).
For \(B:W_i(\rho)\to W_j(\rho)\), its native expression
and reciprocal are
\[
 B^{\rm nat}=\Phi_j(\rho)B\Phi_i(\rho)^{-1},\qquad
 (B^{\rm nat})^{-1}=\Phi_i(\rho)B^{-1}\Phi_j(\rho)^{-1}.
\]
Use the same formulas at \(-\rho\) for \(B'\).
Writing \(I_i\) for the restriction of \(I\), put
\[
 I_i^{\rm nat}=\Phi_i(-\rho)I_i\Phi_i(\rho)^{-1},\qquad
 (I_i^{\rm nat})^{-1}
       =\Phi_i(\rho)I_i^{-1}\Phi_i(-\rho)^{-1}.
\]
The source square \(I_jB=B'I_i\) and its reciprocal
therefore give
\[
 I_j^{\rm nat}B^{\rm nat}
     =(B')^{\rm nat}I_i^{\rm nat},\qquad
 (B^{\rm nat})^{-1}(I_j^{\rm nat})^{-1}
     =(I_i^{\rm nat})^{-1}((B')^{\rm nat})^{-1}.
\]
These are the full source and line coefficient maps
between the two named sets of coordinates.
Its character map is
\[
 Z^mV^nq^l\longmapsto
       \kappa^mZ^{-m}V^nq^{l+m},
 \qquad(m,n,l)\longmapsto(-m,n,l+m);
\]
the second application has coefficient \(\kappa^{-m}\),
so these full maps are inverse. On height-one points
the dual map is \(p\mapsto J_{\rm lat}p+e_1\), where
\(J_{\rm lat}=\operatorname{diag}(-1,1)\); its inverse
is the same affine map. It carries the two initial triangles to
\[
 (e_1,0,e_1+e_2),\qquad(0,e_1+e_2,e_2).
\]
Their common diagonal is \([0,e_1+e_2]\), the result of
the periodic \(C_2\) flop. The root charts, line coefficients,
finite character and annular maps are transported by \(I\)
and its inverse in that supplier.

For completeness, write its two equivariant half-transports
as \(\alpha:X_{\mathcal T}\to X_{J_{\rm lat}\mathcal T}\)
and \(\beta:X_{J_{\rm lat}\mathcal T}\to X_{\mathcal T}\).
Their inverses are the reversed horizontal flows. The
closed returns satisfy
\[
 \Phi_{\mathcal T}=\beta\alpha,\qquad
 \Phi_{J_{\rm lat}\mathcal T}=\alpha\beta
   =\alpha\Phi_{\mathcal T}\alpha^{-1},
\]
\[
 \Phi_{\mathcal T}^{-1}=\alpha^{-1}\beta^{-1},\qquad
 \Phi_{J_{\rm lat}\mathcal T}^{-1}
   =\beta^{-1}\alpha^{-1}
   =\alpha\Phi_{\mathcal T}^{-1}\alpha^{-1}.
\]
Thus this source comparison has exactly the central class
\(-1\) already computed for the diagonal flop.

\end{proof}

\begin{theorem}[Returns on the selected-cusp vertical fans]\hypertarget{tag-02V2}{}\label{night:P3K.56}
\hypertarget{tag-01UO}{}\label{iv:correction:P3K.56}
\label{iv:subunit:k56_statement}
\StatementRecord{night:P3K.56}{false}{02V2}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.31}}
\StatementRecord{iv:correction:P3K.56}{proved}{01UO}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.56}}
Fix either one-cap sphere datum of \cref{night:P3F.56}, with
its physical line \(M\), line lift, finite character and \(III^*\) cap.
Write \(\varepsilon=\pm1\) for its norm numerator. In
\cref{night:P3F.56} that numerator is named \(n\); the
dictionary is \(\varepsilon=n\), with inverse \(n=\varepsilon\)
in that supplier's notation.
Keep the coalescing finite-node pair unmodified and fix its
sufficiently small nonzero suspension scalar \(\lambda\).
Use the marked selected-cusp source of \cref{night:P3F.54}
on the closed twofold family
\[
 u+u^{-2}=\rho^2,\qquad u(0)=u_*,\qquad u_*^3=-1,
\]
with one positive \(\rho\)-loop. Its original base height is
\(q=t-t_0(u(\rho))\), and its physical circle is
\(\delta_\phi(Z,V)=(Z,e^{i\phi}V)\).

For every \(n\in\mathbb Z\), use the periodic basis fan
\(T_n=T(e_1+ne_2,e_2)\), with the full source, line and
finite-cap arrows of the paragraph \hyperref[iv:k56:part:fan-arrows]{\emph{The source periods and vertical fans}}.
Its forward oriented physical return class is
\begin{equation}\label{iv:k56:eq:vertical-return}
             s(n)=-1-3n(n-1)\quad\hbox{in }\mathbb Z/28.
\end{equation}
The image over all integers is exactly
\[
                      \{5,7,9,13,19,21,23,27\}.
\]
The native right relative integers at the two nonfixed
stars \(C_1,C_2\) are respectively \(6n-6\) and \(-6n\).
Their adjacent periodic flops give the directed fans
\(C_1:T_n\to T_{n-1}\) and \(C_2:T_n\to T_{n+1}\).
Every unimodular periodic basis fan containing a physical
vertical edge is related to one of these fans by the
monomial, period and cap maps and their inverses in
\cref{iv:k56:eq:fan-relabel}.
\end{theorem}
\begin{proof}\leavevmode\par
\par

\paragraph{The source periods and vertical fans.}
\label{iv:subunit:k56_fan_arrows}
\label{iv:k56:part:fan-arrows}

Use the closed source family of
\cref{night:P3F.54,night:P3F.56}, with
\(u+u^{-2}=\rho^2\), one positive \(\rho\)-loop, its fixed
nonzero scalar \(\lambda\), and its specified line and finite cap.
The physical base coordinate is \(q=t-t_0(u(\rho))\).
On a small closed parameter annulus about this loop, choose a
common \(q\)-disc on which the full units in
\eqref{iv:k55:eq:periods} are nonzero. On its punctured torus collar
the two commuting periods and their inverses are
\begin{equation}\label{iv:k56:eq:source-periods}
\begin{aligned}
 h(Z,V,q)&=(\kappa qZ,\alpha V,q),&
 h^{-1}(Z,V,q)&=((\kappa q)^{-1}Z,\alpha^{-1}V,q),\\
 B(Z,V,q)&=(gZ,\eta qV,q),&
 B^{-1}(Z,V,q)&=(g^{-1}Z,(\eta q)^{-1}V,q),
 \qquad\eta=\lambda\beta .
\end{aligned}
\end{equation}
All four units are evaluated at the unchanged \((q,\rho)\).
Here \(q_T=\kappa(q,\rho)q\) is the full Tate parameter of
\eqref{iv:f54:eq:SM.8}, with its analytic inverse recovering \(q\).
The multiplier \(g\) is the source multiplier of the displayed
suspension, and \(\beta\) includes its full Hom-line unit.
The continued source-Cartier transition \eqref{iv:f54:eq:SM.12} is
\[
 T(Z,V,q_T,\rho)=(q_T/Z,V,q_T,-\rho),\qquad T^{-1}=T.
\]
Its twofold composite is the identity, with \(q\) recovered by
the same full Tate inverse on both sheets.
The line, ordered node charts and finite-cap maps therefore have
the periodic parameter marking used in \eqref{iv:k55:eq:periods}.

For \(n\in\mathbb Z\), put \(v_n=e_1+ne_2\), \(w=e_2\).
The two triangles and every period translate of \(T_n\) are
\begin{equation}\label{iv:k56:eq:VF.1}
 \{a,a+v_n,a+w\},\qquad
 \{a+v_n,a+w,a+v_n+w\},\qquad a\in\mathbb Z^2.
\end{equation}
Apply the character and period construction
in \cref{iv:k55:eq:GF.1,iv:k55:eq:GF.2,iv:k55:eq:GF.3} with
\[
 P_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\qquad
 R_n=P_n^{-1}=\begin{pmatrix}1&0\\-n&1\end{pmatrix}.
\]
Its coordinate arrows are
\begin{equation}\label{iv:k56:eq:VF.2}
\begin{aligned}
 I_n(Z,V,q)&=(Z_n,V_n,q)=(Z,Z^{-n}V,q),\\
 I_n^{-1}(Z_n,V_n,q)&=(Z_n,Z_n^nV_n,q),\\
 h_n&=I_n\circ hB^n\circ I_n^{-1},\qquad
 B_n=I_n\circ B\circ I_n^{-1}.
\end{aligned}
\end{equation}
Thus the old generators are recovered by
\[
 h=I_n^{-1}\circ h_nB_n^{-n}\circ I_n,\qquad
 B=I_n^{-1}\circ B_n\circ I_n.
\]
More generally the old deck label \((r,s)\), for \(h^rB^s\),
becomes \((r,s-nr)\), for \(h_n^rB_n^{s-nr}\); its inverse
sends \((r,t)\) to \((r,t+nr)\). These two integer maps are
inverse, so both presentations give the same period quotient
under \(I_n\) and \(I_n^{-1}\).

The complete coefficients in these coordinates are
\begin{equation}\label{iv:k56:eq:VF.3}
\begin{gathered}
 \kappa_n=\kappa g^n,\qquad g_n=g,\qquad
 \alpha_n=\alpha\eta^n\kappa^{-n}g^{-n^2},\qquad
 \eta_n=\eta g^{-n},\\
 (A_{ij})=\begin{pmatrix}\kappa_n&g_n\\\alpha_n&\eta_n\end{pmatrix},\\
 h_n(Z_n,V_n,q)=(q\kappa_nZ_n,\alpha_nV_n,q),\qquad
 B_n(Z_n,V_n,q)=(g_nZ_n,q\eta_nV_n,q).
\end{gathered}
\end{equation}
Their inverses divide by the displayed factors at the same
\((q,\rho)\). Conversely the original four units are
\begin{equation}\label{iv:k56:eq:unit-inverse}
 g=g_n,\qquad \kappa=\kappa_ng_n^{-n},\qquad
 \eta=\eta_ng_n^n,\qquad
 \alpha=\alpha_n\kappa_n^n\eta_n^{-n}g_n^{-n^2}.
\end{equation}
Substitution verifies both four-unit composites, with every
constant, modulus, higher \(q\)-term and parameter winding.
The physical circle is \((Z,V)\mapsto(Z,e^{i\phi}V)\).
Both arrows in \eqref{iv:k56:eq:VF.2} intertwine it with
\((Z_n,V_n)\mapsto(Z_n,e^{i\phi}V_n)\), and
\(R_ne_2=e_2\) records the same marked cocharacter.
On the ordinary line collar transport its Hermitian norm by
\(I_n^{-1}\):
\[
             \|V_n\|_{n,p}=\|Z(p)^nV_n\|_{M,p}.
\]
Its inverse uses \(Z(p)^{-n}\). The suspension norm inequality
is therefore the original inequality at the recovered point,
with the same fixed \(\lambda\); the cap norm uses the original
cap coordinates through the overlap map below.

The complete parameter winding of \((\kappa,\alpha,g,\eta)\)
is \((-6,0,0,0)\), as in \eqref{iv:k55:eq:GF.4}.
Indeed the full Tate unit has winding \(-3\) on one selected-node
turn in the \hyperref[iv:f54:part:tate-line]{Tate-line comparison} of \cref{night:P3F.54}; the chosen \(\rho\)-loop
makes two such turns. The remaining units have the extending
based logarithms of \eqref{iv:k55:eq:GF.5}.
Writing their full based ratios as
\(e^{-6i\theta+f_\kappa},e^{f_\alpha},e^{f_g},e^{f_\eta}\),
the corresponding periodic logarithms for
\((\kappa_n,g_n,\alpha_n,\eta_n)\) are
\begin{equation}\label{iv:k56:eq:unit-logs}
 \bigl(f_\kappa+nf_g,\ f_g,
       f_\alpha+nf_\eta-nf_\kappa-n^2f_g,\ f_\eta-nf_g\bigr).
\end{equation}
Their winding matrix is
\[
 -6R_ne_1e_1^tP_n=\begin{pmatrix}-6&0\\6n&0\end{pmatrix}.
\]
The integer powers in \eqref{iv:k56:eq:VF.3} are single valued;
the formulas and their inverses agree to every derivative at the
parameter seam.

Here are the chart and cap maps for these substitutions. For a
unimodular height-one cone \(\sigma\), let \(N_\sigma\) be its
three-column primitive ray matrix. Its three chart characters
are the rows of \(N_\sigma^{-1}\), acting on \((Z,V,q)\).
Put \(E_n=\operatorname{diag}(P_n,1)\).
The cones of \(T_n\) are \(E_n\sigma\), for the cones of
\(T_0\), and
\[
 N_{E_n\sigma}^{-1}=N_\sigma^{-1}E_n^{-1}.
\]
Consequently \(I_n\) from the \(T_n\) chart to the matched
\(T_0\) chart and \(I_n^{-1}\) in the reverse direction are
the identity in these three chart coordinates. They extend over
all cone faces. On the dense torus their complex Jacobians are
\(Z^{-n}\) and \(Z_n^n\); their real determinants are the
positive squared moduli. The extended chart maps preserve the
complex orientation and the height character \(q\).

The full period maps implement lattice translations on these
charts. For \(a=(a_1,a_2)\in\mathbb Z^2\), define
\[
 D_a=h^{a_1}B^{a_2},\qquad
 c_a=\kappa^{a_1}g^{a_2},\qquad d_a=\alpha^{a_1}\eta^{a_2}.
\]
On the punctured collar,
\begin{equation}\label{iv:k56:eq:period-translate}
 D_a(Z,V,q)=(q^{a_1}c_aZ,q^{a_2}d_aV,q),\qquad
 D_a^{-1}=D_{-a}.
\end{equation}
Write \(L_a(x,\nu)=(x+a\nu,\nu)\) for the homogeneous translation.
For a dual cone character \(m=(m_1,m_2,m_3)^t\), the matched
character at \(L_a\sigma\) is \(m'=L_a^{-t}m\). Direct
substitution gives the full chart formula
\begin{equation}\label{iv:k56:eq:cone-translate}
 \chi^{m'}\circ D_a=c_a^{m_1}d_a^{m_2}\chi^m.
\end{equation}
These coefficients are nonzero holomorphic functions on the
chosen \(q\)-disc and parameter annulus. Their reciprocals give
the inverse chart map at the same physical \(q\). The sum of
the three dual cone characters is the height character, because
all three primitive rays have height one; hence the product of
the three coefficients in \eqref{iv:k56:eq:cone-translate} is
one. Both arrows therefore preserve \(q\), including at \(q=0\),
and restrict to the prescribed maps on every shared face.

On a marked root-sheet component of an ordinary-to-cap annular
overlap use the full supplied source-line
map \(F(p,V)=(f(p),c(p)V)\), with
\[
 F^{-1}(p',V')=
 \bigl(f^{-1}(p'),c(f^{-1}(p'))^{-1}V'\bigr).
\]
Here \(p\) includes the original source, base and parameter
coordinates, and \(c\) is its complete Cartier/annular coefficient
from the \hyperref[iv:f54:part:tate-line]{Tate-line comparison} of \cref{night:P3F.54}
and the \hyperref[iv:f56:part:ambient-product]{ambient source product} of \cref{night:P3F.56}.
The root chart and its finite character are the specified cap
data of those constructions. On this overlap \(Z\ne0\), and
the new attachment is exactly
\begin{equation}\label{iv:k56:eq:cap-overlap}
 F_n=F\circ I_n^{-1},\qquad
 F_n(p,V_n)=\bigl(f(p),c(p)Z(p)^nV_n\bigr),\qquad
 F_n^{-1}=I_n\circ F^{-1}.
\end{equation}
In the inverse, first recover \(p=f^{-1}(p')\), then set
\(V_n=Z(p)^{-n}c(p)^{-1}V'\). Thus both composites are
identities on the full overlap, including every coefficient
derivative. On the cap chart the coordinate map is the identity.
For any original full overlap or root-deck arrow \(d:U_i\to U_j\),
put \(\Psi_i=I_n\) on the ordinary chart and \(\Psi_i=\mathrm{id}\)
on a cap chart, using the matched cone extension where needed. Its
new arrow and inverse are
\[
 d_n=\Psi_j\circ d\circ\Psi_i^{-1},\qquad
 d_n^{-1}=\Psi_i\circ d^{-1}\circ\Psi_j^{-1}.
\]
Cancellation of the adjacent \(\Psi_i^{-1}\Psi_i\) gives both
inverse identities and every original overlap or equivariance
square on its marked sheet domains. In particular the cap deck
action and finite line character keep their original expressions,
and the full annular zero-cochain is transported by these arrows. Equations
\eqref{iv:k56:eq:period-translate}--\eqref{iv:k56:eq:cap-overlap}
give the same attachments on every translated collar. All maps
are periodic in the specified source parameter.

It remains to identify every allowed basis fan with a member of
\eqref{iv:k56:eq:VF.1}. For a basis \((v,w)\), write
\(A=\{0,v,w\}\), \(C=\{v,w,v+w\}\), with all lattice
translates. The following table gives both new triangle types
as translates of the old ones and the basis matrix \(Q\), whose
columns express the new basis in the old basis:
\begin{equation}\label{iv:k56:eq:fan-relabel}
\begin{array}{c|cc|c}
 \text{new basis}&\text{first type}&\text{second type}&Q\\ \hline
 (w,v)&A&C&\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\\
 (v,v-w)&C-w&A+(v-w)&\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)\\
 (-v,-w)&C-(v+w)&A-(v+w)&-I\\
 (w-v,w)&C-v&A+(w-v)&\left(\begin{smallmatrix}-1&0\\1&1\end{smallmatrix}\right).
\end{array}
\end{equation}
Equality follows by listing the three vertices in each entry.
Each \(Q\) is an integral involution. If \(J_Q\) is its
monomial character map, with exponent rows \(Q^{-1}\), its
inverse has rows \(Q\). For the old period operators
\(H_1,H_2\) in those coordinates, the new operators are
\[
 H'_j=J_Q\circ H_1^{Q_{1j}}H_2^{Q_{2j}}\circ J_Q^{-1},
 \qquad j=1,2.
\]
The inverse substitutes the columns of \(Q^{-1}\), conjugating
by \(J_Q^{-1}\). The physical circle weight changes from
\(b\) to \(Q^{-1}b\), with inverse \(b=Q(Q^{-1}b)\).
Thus it is the same marked circle action. The translations in
\eqref{iv:k56:eq:fan-relabel} use the full maps
\eqref{iv:k56:eq:cone-translate}; their inverse translations
use the reciprocal coefficients. These are maps of the source
quotient and its attached charts. For each \(Q\) the cap overlap
is \(F\circ J_Q^{-1}\), with inverse \(J_Q\circ F^{-1}\),
using the recovered original source and line coordinates. Thus
the same cap square applies to every row of the table.

The three primitive edge directions are \(v,w,v-w\). A vertical
one is \(\pm e_2\): a larger integer multiple would divide the
absolute determinant one of the adjacent basis. The first two
operations in \eqref{iv:k56:eq:fan-relabel} make that direction
the second vector. The third makes it \(e_2\) when its sign is
negative. Unimodularity then makes the first coordinate of the
other vector \(1\) or \(-1\). In the second case, write it
as \(-e_1+ne_2\); the fourth operation sends it to
\(e_1+(1-n)e_2\). Hence every allowed fan has the form
\(T_n\) through the displayed inverse relabellings, with its
original physical height, marked circle, full source periods,
line and cap attachments.

\par

\paragraph{Native integers on the vertical fans}
\phantomsection\label{iv:k56:part:native-integers}

Apply the ordinary product of
the paragraphs \hyperref[iv:k55:part:normal-products]{\emph{Vertex maps and full normal contractions}}, \hyperref[iv:k55:part:local-traces]{\emph{Physical weights and local trace degrees}}, and \hyperref[iv:k55:part:relations]{\emph{Integral variation and derivative relations}} of \cref{night:P3K.55}
to the full source maps of the paragraph \hyperref[iv:k56:part:fan-arrows]{\emph{The source periods and vertical fans}}.
The coefficient dictionary is
\[
 (A_{11},A_{12},A_{21},A_{22})
       =(\kappa_n,g_n,\alpha_n,\eta_n),\qquad
 P_n=\begin{pmatrix}1&0\\n&1\end{pmatrix},\quad
 P_n^{-1}e_2=e_2.
\]
Thus this application retains the physical circle, original height
\(q\), scalar and cap maps. Its winding and weight data are
\begin{equation}
 B_{P_n}=\begin{pmatrix}-6&0\\6n&0\end{pmatrix},\qquad
 (l_0,l_1,l_2)=(-6n,-6,0),\qquad
 w=(0,1,-1),\quad d=(-2,-1,-1).
 \label{iv:k56:eq:VF.4}
\end{equation}
Here \(l_i\) is the first normal exponent, \(w_i\) the tangent
circle weight, and \(d_i\) the difference of the two ordered
normal weights; the latter are \((-w_i+d_i)/2\) and
\((-w_i-d_i)/2\).

The full native charts in \cref{iv:k55:eq:GF.11} specialize to
\begin{equation}
 \begin{array}{c|c|c|c}
 & (z,n_0,n_1)&(z',n'_0,n'_1)&(u,v,w)\text{ from }(z',n'_0,n'_1)\\ \hline
 C_1&(c,a,b)&(\eta_n v,g_n w,(g_n\eta_n)^{-1}u)
       &(g_n\eta_n n'_1,\eta_n^{-1}z',g_n^{-1}n'_0)\\
 C_2&(a,b,c)&(u,v,w)&(z',n'_0,n'_1).
 \end{array}
 \label{iv:k56:eq:native-charts}
\end{equation}
The first-chart inverses are \((a,b,c)=(n_0,n_1,z)\)
and \((a,b,c)=(z,n_0,n_1)\), respectively. All units in
either direction are evaluated at the same
\(q=abc=uvw=zn_0n_1=z'n'_0n'_1\). Substitution in the full
transition maps in \cref{iv:k55:eq:GF.6} gives
\[
 z'=z^{-1},\quad n'_j=zn_j,\qquad
 z=(z')^{-1},\quad n_j=z'n'_j .
\]
These maps are defined on the marked nonzero-source-coordinate
overlaps and extend over both native disc charts.

The Hopf products use the retained positive Hermitian normal
metric \(\mathsf H_{i,z}\). On its unit sphere
\(n^*\mathsf H_{i,z}n=1\), put
\[
 U(z)=\frac{1+jz}{\sqrt{1+|z|^2}},\quad
 Q=\frac{n_0+j\overline{n_1}}{\sqrt{|n_0|^2+|n_1|^2}},\quad
 h_i=U(z)iU(z)^{-1},\quad q_i=U(z)Q.
\]
On \(h_i\ne-i\), their inverse is
\[
 z=\frac{-h_{i,k}-i h_{i,j}}{1+h_{i,i}},\qquad
 Q=U(z)^{-1}q_i,\qquad
 (n_0,n_1)=\frac{\mathbf v_Q}
 {\sqrt{\mathbf v_Q^*\mathsf H_{i,z}\mathbf v_Q}},
 \quad \mathbf v_Q=(x_0+ix_1,x_2+ix_3),
\]
where \(Q=x_0+ix_1+jx_2+kx_3\), \(h_i\) is expanded in the
fixed \(i,j,k\) basis and \(q_i\in S^3\). On \(h_i\ne i\),
the other chart uses
\(z'=(-h_{i,k}+i h_{i,j})/(1-h_{i,i})\) and
\(U'(z')=(z'+j)/\sqrt{1+|z'|^2}\), with the same inverse
formula in its retained metric. On their overlap
\(U'=Ue^{-i\arg z}\), \(Q'=e^{i\arg z}Q\) and
\(\mathsf H'_{i,z'}=|z|^{-2}\mathsf H_{i,z}\), so the
inverse recovers exactly \(n'=zn\). These are the two-chart
maps of the paragraph \hyperref[iv:k50:part:boundary-products]{\emph{Boundary products}} of \cref{iv:correction:P3K.50} with the
coefficients in \cref{iv:k56:eq:native-charts}.

For the ordinary product the full second-vertex map is
\[
 \mathcal V_\theta(u,v,w)
       =(u,\eta_n(q,\theta)v,\kappa_n(q,\theta)w),\qquad
 \varphi_\theta(q)=q\eta_n(q,\theta)\kappa_n(q,\theta).
\]
On a common small disc its inverse first recovers
\(q=\varphi_\theta^{-1}(uv'w')\), then sends
\((u,v',w')\) to
\((u,v'/\eta_n(q,\theta),w'/\kappa_n(q,\theta))\).
The based map is \(\mathcal V_*^{-1}\mathcal V_\theta\),
with inverse \(\mathcal V_\theta^{-1}\mathcal V_*\).
It carries height by \(\varphi_*^{-1}\varphi_\theta\).
Applying its normal derivative at \(q=0\) to the three
edge transitions gives the normal matrices of
\cref{iv:k55:eq:GF.7}:
\[
 D_0=\operatorname{diag}(\eta_n/\alpha_n,\kappa_n\alpha_n),\quad
 D_1=\operatorname{diag}(\kappa_n/g_n,g_n\eta_n),\quad
 D_2=\operatorname{diag}(\eta_n,\kappa_n),
 \qquad q=0.
\]
The normal comparison uses \(D_{i,*}(0)^{-1}D_i(0,\theta)\).
The preceding \(\varphi\)-inverse specifies the full vertex germ.

Write the four based periodic logarithms in the order
\((11,12,21,22)\) as
\[
 (L_{11},L_{12},L_{21},L_{22})
 =(f_\kappa+nf_g,f_g,
 f_\alpha+nf_\eta-nf_\kappa-n^2f_g,f_\eta-nf_g).
\]
For the normal operators evaluate these functions at \(q=0\).
With \(\tau(s)=2\vartheta(s)/\pi\), the full zero-winding
factors in \cref{iv:k55:eq:full-unit-factors} are
\[
\begin{gathered}
\mathcal D_0=\operatorname{diag}
 (e^{\tau(L_{22}-L_{21})},e^{\tau(L_{11}+L_{21})}),\\
 \mathcal D_1=\operatorname{diag}
 (e^{\tau(L_{11}-L_{12})},e^{\tau(L_{12}+L_{22})}),\\
\mathcal D_2=\operatorname{diag}(e^{\tau L_{22}},e^{\tau L_{11}}).
\end{gathered}
\]
Their inverses negate every exponent. Set
\[
\begin{gathered}
A=H_{-3},\\
 B_i=H_{l_i+3},\\
 T_i(Q)=AQB_i,\\
 T_i^{-1}(Q)=A^{-1}QB_i^{-1},\\
\mathcal K_i=\mathcal D_iT_i,\quad
 \mathcal K_i^{-1}=T_i^{-1}\mathcal D_i^{-1},
\end{gathered}
\]
using the based periodic \(H_d\) of \cref{iv:k55:eq:GF.9}.
The right factors are \(H_{3-6n},H_{-3},H_3\).
Their radial endpoints and all parameter derivatives match the
normal vertex comparisons by \cref{iv:k55:eq:GF.10}.

Let \(\Lambda_{i,\theta}:P_{i,\theta}\to N_{i,\theta}\)
be the original-to-normal collar map of
the paragraph \hyperref[iv:k55:part:normal-products]{\emph{Vertex maps and full normal contractions}} of \cref{night:P3K.55}. It is obtained from the
rescaled full transition germ \(R_t^{-1}FR_t\) by the cutoff velocity flow there;
its inverse uses \(R_t^{-1}F^{-1}R_t\) and the reverse flow.
Thus it carries every higher normal term and the transported
physical height on a smaller common collar. The ordinary
boundary maps and their inverses are
\begin{equation}
 b^O_{i,\theta}=\Lambda_{i,0}^{-1}\mathcal K_i\Lambda_{i,\theta},\qquad
 (b^O_{i,\theta})^{-1}
       =\Lambda_{i,\theta}^{-1}\mathcal K_i^{-1}\Lambda_{i,0}.
 \label{iv:k56:eq:ordinary-collar}
\end{equation}
The native maps \(b^N_{i,\theta}:P_{i,\theta}\to P_{i,0}\)
are the charts in \cref{iv:k56:eq:native-charts} with their
carried metric. Every line and cap arrow is the transported
arrow \(\Psi_jd\Psi_i^{-1}\), with inverse
\(\Psi_id^{-1}\Psi_j^{-1}\), from the preceding fan maps.

For the local trace apply \cref{iv:k55:eq:full-action} with
\(z_\phi=e^{iw_i\phi}z\) and
\(R_i(\phi)Q=e^{-iw_i\phi/2}Qe^{id_i\phi/2}\).
Its normal operators and inverses are
\[
 \mathcal A_i=U(z_\phi)\mathcal K_iR_i(\phi)
                      \mathcal K_i^{-1}U(z)^{-1},\qquad
 \mathcal A_i^{-1}=U(z)\mathcal K_iR_i(-\phi)
                      \mathcal K_i^{-1}U(z_\phi)^{-1}.
\]
The sphere maps are \(N(\mathcal A_i)\) and
\(N(\mathcal A_i^{-1})\), where \(N(M)(x)=Mx/\|Mx\|\);
positive homogeneity verifies both inverse composites.
The same radius is used in both occurrences of \(\mathcal K_i\).
The integers \(w_i,d_i\) have the same parity, so the
\(\phi=2\pi\) endpoint closes. For the full tangent lift,
the base and normal Spin endpoints are both \((-1)^{w_i}\),
whose product is one. The axis degrees, Maurer boundary terms
and relative-frame pairing proved in
\cref{iv:k55:eq:GF.16,iv:k55:eq:GF.17} therefore apply to
these maps and give
\begin{equation}
 I_i=-3w_i+d_i(l_i+3),\quad W_i=-3w_i-d_i(l_i+3),\qquad
 I=(12n-6,0,0),\quad W=(6-12n,-6,6).
 \label{iv:k56:eq:VF.5}
\end{equation}

Use the integral basis maps \(e_i\mapsto m_i\),
\(e_i\mapsto D_i\), whose inverse coordinates are the
pairings \(m_j\cdot D_i=\delta_{ji}\).
The two full action prisms of \cref{iv:k55:eq:GF.19} now read
\[
 Ve_1=-(12n-6)e_0,\qquad -Ve_2=-(12n-6)e_0,
 \qquad \delta_1=W_1-W_0,\quad-\delta_2=W_2-W_0.
\]
Taking the indicated integral coordinates gives
\begin{equation}
 V_{11}=V_{22}=V_{12}=V_{21}=0,\qquad
 \delta_1=12n-12,\quad\delta_2=-12n.
 \label{iv:k56:eq:VF.6}
\end{equation}

For the selected ordinary star, fill the other two tubes
and extend the ordinary return \(F\) by the identity to
\(F_i:E_i\to E_i\); its inverse extends \(F^{-1}\) by the
identity. The restriction of \cref{iv:k31:eq:disc-restriction}
sends \(t_i=-[D^3_{h_i}]\) in the marked product to \(D_i\)
in the common exterior; its inverse on \(\mathbb ZD_i\)
is \(kD_i\mapsto kt_i\). Thus the selected variation and
derivative pairings are exactly the indicated common-exterior
entries. Use the first-resolution frame \(P_i=\sigma g_i\)
of \cref{iv:k31:eq:frame-square}, with \([g_i]=e_i\).
Its derivative comparison and inverse are
\[
 c_{P_i}(F_i)(x)=g_i(F_i x)^{-1}c_\sigma(F_i)(x)g_i(x),\qquad
 c_\sigma(F_i)(x)=g_i(F_i x)c_{P_i}(F_i)(x)g_i(x)^{-1}.
\]
Its pairing on \(t_i\) changes by \(-V_{ii}\).
The exact first-resolution dictionary and inverse of
\cref{iv:k31:eq:relative-pair,iv:k31:eq:parity-dictionary} are
\[
 (V_{ii},\delta_i)=(-m_i^O-r_i^O,-m_i^O+r_i^O),\qquad
 (m_i^O,r_i^O)=
 \left(-\frac{V_{ii}+\delta_i}{2},
              \frac{\delta_i-V_{ii}}2\right).
\]
The displayed values lie in its image
\(V_{ii}\equiv\delta_i\pmod2\). They give
\[
 (m_1^O,r_1^O)=(6-6n,6n-6),\qquad
 (m_2^O,r_2^O)=(6n,-6n).
\]

Finally apply the full inverse cylinder of
the paragraph \hyperref[iv:k50:part:inverse-cylinder]{\emph{The inverse cylinder}} of \cref{iv:correction:P3K.50} to
\(\Gamma_{i,\theta}=b^O_{i,\theta}(b^N_{i,\theta})^{-1}\),
whose inverse is \(b^N_{i,\theta}(b^O_{i,\theta})^{-1}\).
Its unit-logarithm and full-germ homotopies above have angular
representative \(q_i\mapsto L_\theta q_iB_i\), where
\(L_\theta=U H_{-3}U^{-1}\). The closed coefficients have
Hopf-oriented degrees \((-6,0)\), as proved in
\cref{iv:k55:eq:GF.12}; \(B_i\) has only radial and parameter
variables. In the cylinder construction their precise
periodic velocities are
\[
 u=(\partial_\theta L_\theta^{-1})L_\theta,\qquad
 v_i=B_i(\partial_\theta B_i^{-1}).
\]
The cutoff equations \(a'=u_{\rm ext}a\),
\(b'=bv_{i,\rm ext}\), \(a(0)=b(0)=1\), with inverse
equations \((a^{-1})'=-a^{-1}u_{\rm ext}\),
\((b^{-1})'=-v_{i,\rm ext}b^{-1}\), are exactly that
supplier's coefficient extension. Its anchored full collar
velocity carries the complete \(\Gamma_{i,\theta}^{-1}\).
With \(T=2\pi\) it gives
\[
 \psi_{i,\theta+T}=\psi_{i,\theta}\psi_{i,T},\qquad
 \psi_{i,\theta+T}^{-1}
        =\psi_{i,T}^{-1}\psi_{i,\theta}^{-1},\qquad
 [\psi_{i,T}]=L^6,\quad[\psi_{i,T}^{-1}]=L^{-6}.
\]
These are full smooth collar identities. The support lies
inside the native return's identity collar, so native and
ordinary transport satisfy
\[
 P^O_{i,\theta}=P^N_{i,\theta}\psi_{i,\theta},\quad
 (P^O_{i,\theta})^{-1}=\psi_{i,\theta}^{-1}(P^N_{i,\theta})^{-1},\quad
 \Phi_i^O=\Phi_i^N\psi_{i,T},\quad
 (\Phi_i^O)^{-1}=\psi_{i,T}^{-1}(\Phi_i^N)^{-1}.
\]
The relative coefficient isotopy in that proof fixes the
central coordinate at zero. Hence the integer transport is
\((m_i^N,r_i^N,s_i)\mapsto(m_i^N+6,r_i^N,s_i)\),
with inverse \((m_i^O,r_i^O,s_i)\mapsto(m_i^O-6,r_i^O,s_i)\).
In particular
\begin{equation}
 r_{C_1}^N=6n-6,\qquad r_{C_2}^N=-6n,
 \quad (m_1^N,r_1^N)=(-6n,6n-6),\quad
 (m_2^N,r_2^N)=(6n-6,-6n).
 \label{iv:k56:eq:VF.7}
\end{equation}
This calculation uses only the two indicated columns and
derivative coordinates; the fixed-curve entries \(V_{00}\)
and \(\delta_0\) have not been assigned.

\par

\paragraph{Adjacent vertical fans and their returns}
\phantomsection\label{iv:k56:part:recurrence}

Put \(v_n=e_1+ne_2\), \(w=e_2\). The periodic
\(C_2\) flop replaces the diagonal \([v_n,w]\) of
\(\{0,v_n,w,v_n+w\}\) by \([0,v_n+w]\). Its two cells are
\[
 \{0,w,v_{n+1}\},\qquad \{0,v_n,v_{n+1}\}.
\]
The first is the first cell of \(T_{n+1}\); the second is
\(\{v_{n+1},w,v_{n+1}+w\}-w\). Thus the vertical edge
keeps label \(C_0\), the new diagonal has label \(C_1\),
and the old \(C_1\) has the target label \(C_2\).
The inverse operation at \(C_1\) uses the quadrilateral
\(\{w,0,v_n,v_n-w\}\), with new diagonal
\([w,v_n-w]\). It gives \(T_{n-1}\), whose new diagonal
has label \(C_2\). These are equalities of the labelled
height-one cells and their period translates.

On the common punctured torus, the adjacent character maps are
\begin{equation}
 \begin{aligned}
 J_n(Z_n,V_n,q)&=(Z_n,Z_n^{-1}V_n,q),\\
 J_n^{-1}(Z_{n+1},V_{n+1},q)
       &=(Z_{n+1},Z_{n+1}V_{n+1},q),\\
 h_{n+1}&=J_n(h_nB_n)J_n^{-1},\qquad
 B_{n+1}=J_nB_nJ_n^{-1}.
 \end{aligned}
 \label{iv:k56:eq:VF.8}
\end{equation}
Here \(Z_n\ne0\); the period expressions are on \(q\ne0\).
The matched cone maps and their inverses through \(q=0\)
are those in the paragraph \hyperref[iv:k56:part:fan-arrows]{\emph{The source periods and vertical fans}}. In particular
the translation by \(-w\) uses the complete target arrow
\(B_{n+1}^{-1}\), with inverse \(B_{n+1}\), including its
coefficients \(g_{n+1}^{-1}\) and \(\eta_{n+1}^{-1}\).
The adjacent period labels have mutually inverse maps
\[
 (a,b)\longmapsto(a,b-a),\qquad
 (a,b')\longmapsto(a,b'+a).
\]
Indeed \(J_nh_n^aB_n^bJ_n^{-1}
=h_{n+1}^aB_{n+1}^{b-a}\).

Every full unit in \cref{iv:k56:eq:VF.3} is retained.
Writing \((K,G,A,E)=(\kappa_n,g_n,\alpha_n,\eta_n)\),
the adjacent coefficient map and inverse are
\begin{equation}
 \begin{aligned}
 (K',G',A',E')&=(KG,G,AE/(KG),E/G),\\
 (K,G,A,E)&=(K'/G',G',A'K'/(E'G'),E'G').
 \end{aligned}
 \label{iv:k56:eq:adjacent-units}
\end{equation}
The coefficients are evaluated at the same original \(q\)
and source parameter in both directions. Their nonvanishing
on the protected discs makes every displayed reciprocal
defined. Direct substitution in \cref{iv:k56:eq:VF.8}
gives precisely these four functions, including the fixed
scalar in \(E=\eta g^{-n}\).

For an original annular source-line attachment
\(F(p,V)=(f(p),c(p)V)\), its expression on this fan is
\(F_n=FI_n^{-1}\), with coefficient \(c(p)Z(p)^n\).
Its inverse first recovers \(p=f^{-1}(p')\), then sends
\(V'\) to \(Z(p)^{-n}c(p)^{-1}V'\). The adjacent square
and its reciprocal are
\[
 F_{n+1}J_n=F_n,\qquad
 J_n^{-1}F_{n+1}^{-1}=F_n^{-1}.
\]
The pulled-back norm also agrees pointwise:
\(\|Z^{n+1}(Z^{-1}V_n)\|_M=\|Z^nV_n\|_M\).
Thus the original norm boundary, both allowed finite-cap
data and their root characters use the same marked domains.
The cap chart map is the identity. On every overlap its
full arrow is \(\Psi_jd\Psi_i^{-1}\), with inverse
\(\Psi_id^{-1}\Psi_j^{-1}\), as in the preceding fan
construction. Since the physical circle fixes \(Z\),
\(J_n\) and \(J_n^{-1}\) intertwine that same circle.

Use the native charts in \cref{iv:k56:eq:native-charts}
on each selected edge. For \(C_1\) their two full units
are \(g_n=g\) and \(\eta_n=\eta g^{-n}\); the inverse
second-chart map is
\[
 (z',n'_0,n'_1)\longmapsto
 (u,v,w)=(g_n\eta_n n'_1,\eta_n^{-1}z',g_n^{-1}n'_0),
 \qquad q=z'n'_0n'_1.
\]
For \(C_2\) that map and its inverse are the identity
triple. The corresponding based unit logarithms are
\(f_g\) and \(f_\eta-nf_g\), both periodic. The exact
coefficient paths to their reference values are
\[
 g_{n,\sigma}=g_{n,*}e^{(1-\sigma)f_g},\qquad
 \eta_{n,\sigma}=\eta_{n,*}e^{(1-\sigma)(f_\eta-nf_g)},
 \qquad 0\le\sigma\le1,
\]
with reciprocal coefficients for the inverse paths.
The complete \(\kappa_n,\alpha_n\) remain in the period,
line and cap arrows of \cref{iv:k56:eq:VF.3}; in particular
the winding \(6n\) of \(\alpha_n\) is retained there.

This is the \(C_1\), respectively \(C_2\), application of
the paragraphs \hyperref[iv:k54:part:native-stars]{\emph{The three native stars}} and \hyperref[iv:k54:part:equivariance]{\emph{Source, line and cap equivariance}} of \cref{iv:correction:P3K.54}.
Its link uses \((a,c)\in S^3\times S^3\), matrix \(ac^t\), and
\((a,c)\mapsto(e^{i\phi}a,e^{-i\phi}c)\).
Put \(u=a_0+ja_1\), \(v=c_0+j\overline{c_1}\),
\(h=uiu^{-1}\), \(k=v^{-1}iv\), \(q_H=uv\).
The two quotient maps and their two-chart inverses in
the paragraph \hyperref[iv:k54:part:cox-boundary]{\emph{The common Cox boundary and its family action}} give
\begin{equation}
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y',q_H)=(q_Hy'q_H^{-1},q_H).
 \label{iv:k56:eq:native-flop}
\end{equation}
Their domain is the marked native exterior
\(D^3_y\times S^3_{q_H}\); on the boundary they give
\(k=q_H^{-1}hq_H\). The first derivative block is in
\(SO(3)\), so these extensions preserve its orientation.

For clarity, the physical circle's Cox weights in these
native charts, with \(a_0\) of weight zero, are
\[
 C_1:(0,1,-1,0),\qquad C_2:(0,-1,0,1).
\]
They give precisely the tangent and ordered normal weights
in \cref{iv:k56:eq:VF.4}. The complete four-weight actions,
with their source-point inverses, are those of
\cref{iv:k54:eq:weight-action,iv:k31:eq:reset-family}.
They carry the common second product through \(T\) and
then the reset. The adjacent fan has its own ordered first
product, whose full identification is as follows.

On the first height-one cell the cone matrix and inverse are
\[
 N=\begin{pmatrix}0&1&0\\0&0&1\\1&1&1\end{pmatrix},\qquad
 N^{-1}=\begin{pmatrix}-1&-1&1\\1&0&0\\0&1&0\end{pmatrix}.
\]
Consequently \((a,b,c)=(q/(Z_nV_n),Z_n,V_n)\).
The first Cox chart is
\((z,n_0,n_1)=(a_1/a_0,a_0c_0,a_0c_1)\),
with the auxiliary equivalence \((a,c)\sim(ta,t^{-1}c)\).
Substitution in \cref{iv:k56:eq:native-charts} gives
\begin{equation}\label{iv:k56:eq:ordered-targets}
\begin{array}{c|c|c|c}
 \text{source}&(Z_n,V_n)&(a'_0,a'_1,c'_0,c'_1)&
       \text{target }(Z',V')\\ \hline
 C_2&(a_0c_0,a_0c_1)&(c_0,c_1,a_1,a_0)&
       C_1\text{ on }T_{n+1}:\ (Z_n,V_n/Z_n)\\
 C_1&(a_0c_1,a_1/a_0)&(c_1,c_0,a_0,a_1)&
       C_2\text{ on }T_{n-1}:\ (Z_n,Z_nV_n).
\end{array}
\end{equation}
The first row is \(\pi_2\), the second \(\pi_1\),
of \cref{iv:cox-target:eq:permutations}; their inverse
permutations are each other. For the first row,
\(Z'=a'_0c'_1=c_0a_0\) and
\(V'=a'_1/a'_0=c_1/c_0\). For the second,
\(Z'=a'_0c'_0=c_1a_0\) and
\(V'=a'_0c'_1=c_1a_1\). These verify both character
maps and their inverses on the punctured torus. The same
Cox permutations preserve \(q=a_0a_1c_0c_1\), invert
the auxiliary parameter, and have the full resolution-chart
maps and inverses of \cref{iv:lemma:cox-ordered-target-frame}.
In particular a second-resolution chart \(c_\ell\ne0\)
maps to the target first-resolution chart
\(a'_{\ell\oplus e}\ne0\), with the inverse chart map
in that supplier. Here \(e=0\) in the first row and
\(e=1\) in the second, and \(\oplus\) is addition modulo two.
This includes that resolution's zero section
and every overlap. The radial comparison on the common
punctured conifold is given below. On the translated second cell it uses
the already specified full target \(B_{n+1}^{-1}\).

Here is the dictionary for arbitrary complete coefficient
functions on those charts. For the torus multiplier
\((Z,V)\mapsto(\mathsf A Z,\mathsf D V)\) with nonzero \(\mathsf A,\mathsf D\), its
Cox representatives in the two rows are
\[
 \boldsymbol\Psi_2(\mathsf A,\mathsf D)=(1,(\mathsf A\mathsf D)^{-1},\mathsf A,\mathsf D),\qquad
 \boldsymbol\Psi_1(\mathsf A,\mathsf D)=(1,\mathsf D,(\mathsf A\mathsf D)^{-1},\mathsf A).
\]
In the first row, applying \(\pi_2\) gives
\((\mathsf A,\mathsf D,(\mathsf A\mathsf D)^{-1},1)\); auxiliary multiplication by
\(\mathsf A^{-1}\) gives precisely \(\boldsymbol\Psi_1(\mathsf A,\mathsf D/\mathsf A)\).
In the second row \(\pi_1\) gives
\((\mathsf A,(\mathsf A\mathsf D)^{-1},1,\mathsf D)\), and the same multiplication
gives \(\boldsymbol\Psi_2(\mathsf A,\mathsf A\mathsf D)\). The inverse auxiliary
multiplication is \(\mathsf A\), and the inverse character
substitutions are the two inverse rows above. Every function
is evaluated at the recovered original height and source
parameter. Applied to the full period and normal coefficients,
these are the adjacent unit map and inverse already displayed;
no constant, modulus, winding or derivative is discarded.
For the physical circle \(\mathsf A=1,\mathsf D=e^{i\phi}\), the
permutations carry the two literal weight rows above to each
other with the same \(\phi\). The carried Hermitian norms
and their positive-root inverses remain the native products
of \cref{iv:k56:eq:native-charts,iv:k56:eq:ordinary-collar}.

Let \(\Phi^-_\theta,\Phi^+_\theta\) be the full
original-to-native arrows on the two resolutions. On the
common punctured-conifold collar the comparison and inverse are
\[
 G_\theta=(\Phi^+_\theta)^{-1}T\Phi^-_\theta,\qquad
 G_\theta^{-1}=(\Phi^-_\theta)^{-1}T^{-1}\Phi^+_\theta.
\]
The coefficient paths above and the full normal-rescaling
flow of the paragraph \hyperref[iv:k54:part:equivariance]{\emph{Source, line and cap equivariance}} of \cref{iv:correction:P3K.54} carry these maps,
including the nonzero constants, higher normal derivatives
and inverse flow. The cutoff equals one on their compact
germ track. On a cell translated by a period \(\gamma\),
use \(D_\gamma^+G_\theta(D_\gamma^-)^{-1}\) and its
inverse \(D_\gamma^-G_\theta^{-1}(D_\gamma^+)^{-1}\).
These are the complete period maps of this fan, with the
deck-label change already specified above.

Retain the original parameter-closing germs
\(c_\pm(s):P^\pm_{2\pi+s}\to P^\pm_s\).
The native chart expressions are periodic with the complete
unit functions; hence
\(\Phi^\pm_s c_\pm(s)=\Phi^\pm_{2\pi+s}\).
Cancelling the adjacent chart arrows proves the full squares
\[
 G_s c_-(s)=c_+(s)G_{2\pi+s},\qquad
 G_s^{-1}c_+(s)=c_-(s)G_{2\pi+s}^{-1}.
\]
These equalities are on the full endpoint collars, so they
include every parameter and normal derivative. The same
conjugations on the annular attachments and the identity cap
map retain the finite root and line characters. Thus the
native relative return in the common second product is
\(TFT^{-1}\), where \(F\) is the selected native exterior
return. Its further map into the adjacent fan's ordered first
product is specified next.

The first-resolution complex reset is
\[
 U(y,q_H)=(Jy,Jq_H),\qquad
 J(q_H)=\mathbf k\overline{q_H}\mathbf k^{-1},\quad
 \mathbf k=ij,\qquad U^{-1}=U.
\]
Both real reflections have determinant \(-1\), so their
product is positive. Its full collar action and source
transport are given in the paragraph \hyperref[iv:k31:part:complex-reset]{\emph{The complex reset and its full family action}} of \cref{iv:correction:P3K.31}; on
\(y=t h\) the angular action uses the unit \(h\)
and retains the radial coordinate \(t\).

Use the identity dictionary \((y,Q)=(y,q_H)\) into
\cref{iv:lemma:cox-ordered-target-frame}, whose \(G\) is
this \(U\) and whose \(T\) is the map in
\cref{iv:k56:eq:native-flop}. Write \(\beta\) and
\(a_\pm(y)=\cos\beta(|y|)\pm(y/|y|)\sin\beta(|y|)\)
for its smooth radial units, equal to one near the centre.
For the two actual target rows the additional maps are
\[
 \mathcal R_2(y,Q)=(y,a_-(y)Q\mathbf k),\qquad
 \mathcal R_1(y,Q)=(\mathbf k^{-1}y\mathbf k,\mathbf k a_+(y)Q).
\]
Their full inverses are
\[
 \mathcal R_2^{-1}(y',Q')=(y',a_+(y')Q'\mathbf k^{-1}),
\]
\[
 \mathcal R_1^{-1}(y',Q')=
 (y,a_-(y)\mathbf k^{-1}Q'),\qquad
 y=\mathbf k y'\mathbf k^{-1}.
\]
On the full boundary collar \(a_+=h\), \(a_-=-h\).
The supplying boundary identity
\(P_+\pi_jP_+^{-1}=\mathcal R_jUT\) therefore applies
to exactly the Cox permutations in
\cref{iv:k56:eq:ordered-targets}.

Here is its full positive normal-radius dictionary. In this
calculation take \(\|a\|=\|c\|=1\) and \(r_N>0\),
so the source Cox representative is \((a,r_Nc)\).
Put \(J_2=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\).
For \(j=2\) use \((e,f)=(0,1)\), and for \(j=1\)
use \((e,f)=(1,0)\). The actual permutation and the
positive auxiliary multiplication by \(r_N^{-1}\) are
\[
 (a,r_Nc)\longmapsto(r_NJ_2^e c,J_2^f a)
       \longmapsto(J_2^e c,r_NJ_2^f a).
\]
The second arrow acts on the two factors by
\((r_N^{-1},r_N)\), with inverse \((r_N,r_N^{-1})\).
From a target \((a',r_Nc')\), first applying the inverse
auxiliary multiplication gives \((r_Na',c')\). The inverse
permutation then gives \((J_2^f c',r_NJ_2^e a')\),
which recovers the source.
Both directions keep the full complex height
\[
        q=r_N^2a_0a_1c_0c_1
          =r_N^2a'_0a'_1c'_0c'_1.
\]
These formulas are on the common nonzero normal collar;
the stated resolution-chart maps give the corresponding
zero-section domains, and \(H_j\) below gives the full
native exterior extension.

The original Hermitian radius is recovered separately.
On the principal chart \(a_\ell\ne0\), the native
normal coordinate is \(n=a_\ell r_Nc\). Write
\(\mathsf H_\ell\) for its retained positive Hermitian
matrix, including the original source parameters. Then
\[
 r_H=r_N|a_\ell|\sqrt{c^*\mathsf H_\ell c},\qquad
 r_N=\frac{r_H}{|a_\ell|\sqrt{c^*\mathsf H_\ell c}}.
\]
In the first positive Hopf chart,
\(a=(1,z)/\mathcal N_z\),
\(\mathcal N_z=\sqrt{1+|z|^2}\), this is
\[
       r_N=\frac{\mathcal N_z r_H}
                         {\sqrt{c^*\mathsf H_0c}}.
\]
On the overlap \(a_1=za_0\), \(n'=zn\), and
\(\mathsf H_1=|z|^{-2}\mathsf H_0\), so
\(|a_1|^2\mathsf H_1=|a_0|^2\mathsf H_0\).
The other positive Hopf representative multiplies \(a\)
by \(e^{-i\arg z}\) and \(c\) by \(e^{i\arg z}\),
with reciprocal phases as inverse. The quadratic form and
the recovered radius are unchanged by these phases. Thus
both principal charts give the same full radial arrow.
For the intermediate second product, auxiliary multiplication
by \(r_N\) sends \((a,r_Nc)\) to \((r_Na,c)\),
with reciprocal multiplication as inverse. On \(c_\ell\ne0\)
its normal coordinate is \(m=c_\ell r_Na\); hence
\(r_H^-=r_N|c_\ell|\sqrt{a^*\mathsf H^-_\ell a}\),
and division by that whole factor recovers \(r_N\).
The opposite chart uses the same reciprocal transition and
metric rule, with \(a,c\) exchanged in both directions.
At the target use its actual matrix
\(\mathsf H^{\rm tar}_{\ell'}\) and set
\[
 r'_H=r_N|a'_{\ell'}|
        \sqrt{(c')^*\mathsf H^{\rm tar}_{\ell'}c'}.
\]
The inverse divides by this entire positive factor to recover
\(r_N\), uses the inverse Cox permutation, and then uses
the source formula to recover \(r_H\) and \(n\).
All matrices and positive roots are evaluated at the recovered
native points and retained source parameters. These complete
radius maps occur in \(\Phi^\pm\) and \(\Xi_j\), together
with the original nonunit coefficients and their normal flows.
The fixed reference-spinor identity is therefore transported
by these full maps; the original coefficient arrows carry
their recovered radii as displayed.

For example at
\((a_0,a_1,c_0,c_1)=(1,0,1,0)\), \(UT\) gives
\((i,1)\), while the two literal targets are
\((i,j)\) and \((-i,j)\); these are respectively
\(\mathcal R_2(i,1)\) and \(\mathcal R_1(i,1)\).
The full exterior arrows are consequently
\[
 H_j=\mathcal R_jUT,\qquad
 H_j^{-1}=T^{-1}U^{-1}\mathcal R_j^{-1},
 \quad j=2\text{ at }C_2,\quad j=1\text{ at }C_1.
\]
Their domain is \(D^3\times S^3\). The factors
\(\mathcal R_j\) have the positive
\(D^3\times D^4\) extensions proved in that supplier;
all maps preserve the product radial collars.

Let \(\Xi_{j,\theta}\) be the full original-to-native
first-product chart of the actual target row in
\cref{iv:k56:eq:ordered-targets}. It is obtained from that
adjacent fan's two native charts with its full target units,
transported Hermitian metric and positive-root inverse, then
the coefficient and normal-rescaling paths above. Its inverse
uses the reciprocal units at the recovered height, the
metric inverse and the backward flow. Thus \(\Xi_j\)
takes values in the target's first product; \(\Phi^+\)
takes values in the common second product. Their comparison is
\(\Xi_{j,\theta}^{-1}\mathcal R_jU\Phi^+_\theta\).
The Cox and full multiplier dictionaries just proved identify
its boundary with the actual adjacent target chart and its
inverse. Composing with the common comparison gives the
complete original-coordinate arrows
\begin{equation}\label{iv:k56:eq:full-adjacent-comparison}
 \begin{aligned}
 G_{j,\theta}^{\rm adj}
   &=\Xi_{j,\theta}^{-1}\mathcal R_jUT\Phi^-_\theta,\\
 (G_{j,\theta}^{\rm adj})^{-1}
   &=(\Phi^-_\theta)^{-1}T^{-1}U^{-1}\mathcal R_j^{-1}
          \Xi_{j,\theta}.
 \end{aligned}
\end{equation}
The two compositions cancel in their displayed order. For
\(\gamma=(a,b)\) set
\(\iota_2(a,b)=(a,b-a)\), \(\iota_1(a,b)=(a,b+a)\);
these are the already proved inverse deck-label maps. On a
translated cell use
\(D^{\rm tar}_{\iota_j(\gamma)}G_{j,\theta}^{\rm adj}
 (D^{\rm src}_\gamma)^{-1}\), with inverse
\(D^{\rm src}_\gamma(G_{j,\theta}^{\rm adj})^{-1}
 (D^{\rm tar}_{\iota_j(\gamma)})^{-1}\). These are the
full original period maps. Their group law and the displayed
label bijection make the maps descend through every period
identification.

For the actual closing germs \(c_{\rm src}(s)\) and
\(c_{{\rm tar},j}(s)\), the complete periodic chart
functions give
\[
 \Phi^-_s c_{\rm src}(s)=\Phi^-_{2\pi+s},\qquad
 \Xi_{j,s}c_{{\rm tar},j}(s)=\Xi_{j,2\pi+s}.
\]
The fixed maps \(T,U,\mathcal R_j\) then give, by
cancelling these full chart arrows,
\[
 G_{j,s}^{\rm adj}c_{\rm src}(s)
 =c_{{\rm tar},j}(s)G_{j,2\pi+s}^{\rm adj},\qquad
 (G_{j,s}^{\rm adj})^{-1}c_{{\rm tar},j}(s)
 =c_{\rm src}(s)(G_{j,2\pi+s}^{\rm adj})^{-1}.
\]
These identities hold on the entire endpoint collars and
retain all parameter and normal derivatives. The four-angle
square in \cref{iv:cox-target:eq:angle-square} applies on the
full radial collar. The displayed physical weights have
total zero, so its physical square holds on the whole exterior
disc and keeps the same circle and every integer character.
On a free physical-circle domain, its associated character
line map is
\([x,z]\mapsto[H_jx,z]\), with inverse
\([x',z]\mapsto[H_j^{-1}x',z]\); the covariant dual
has the same base arrow and preserves evaluation. On every
original annular or finite-cap attachment use its full
conjugate by the displayed original/native charts, with
inverse conjugated in reverse order. The cap chart itself
remains the identity, so its root action and original finite
line character are retained. The full tangent maps are
\[
 (v,\dot\theta)\longmapsto
 (D_pG_{j,\theta}^{\rm adj}v+
      \partial_\theta G_{j,\theta}^{\rm adj}\dot\theta,
       \dot\theta),
\]
and the same formula with \((G_{j,\theta}^{\rm adj})^{-1}\)
at the recovered point. Differentiating the two inverse
compositions gives \(D G^{-1}=(D G)^{-1}\) and
\(\partial_\theta G^{-1}=-(D G)^{-1}\partial_\theta G\)
there, so both full tangent compositions are the identity.
Thus the original coefficient paths,
metric factors and their parameter derivatives all occur in
both tangent directions.

In the actual ordered target the native return is now
\[
 \mathcal R_jUTF T^{-1}U^{-1}\mathcal R_j^{-1},
\]
with inverse obtained by replacing \(F\) by \(F^{-1}\).
The complete relative isotopies
in \cref{iv:cox-target:eq:isotopies}, and their displayed
inverses, make conjugation by \(\mathcal R_j\) the
identity on every boundary-collar-relative class. They carry
the positive oriented supporting disc and extend over both
filling pieces, so the central coordinate is retained as
well as the two free coordinates. Applying the supplied
\cref{iv:k54:eq:FF.6,iv:k31:eq:P3K.31.17} to the
remaining \(UT\) gives the actual target integer map
and inverse, both
\[
                  (m,r,s)\longmapsto(m+2r,-r,s+r).
\]
Here \(s\) is the oriented closed return obtained by
filling the remaining curve tube; its equality with the
original common-exterior return is the last conclusion of
the paragraph \hyperref[iv:k31:part:relative-pair]{\emph{The integral product-frame dictionary}} of \cref{iv:correction:P3K.31}.

Write \(s(n)\in\mathbb Z/28\) for this return on \(T_n\).
Substituting the complete native free pairs
in \cref{iv:k56:eq:VF.7} gives the two directed comparisons
\[
 \begin{array}{c|c|c}
 \text{selected edge}&\text{reset free pair}&\text{target edge}\\ \hline
 C_2\text{ on }T_n&(-6n-6,6n)&C_1\text{ on }T_{n+1}\\
 C_1\text{ on }T_n&(6n-12,6-6n)&C_2\text{ on }T_{n-1}.
 \end{array}
\]
These are exactly the target native pairs in that equation.
Their central coordinates give
\begin{equation}
 s(n+1)=s(n)-6n,\qquad s(n-1)=s(n)+6(n-1).
 \label{iv:k56:eq:VF.9}
\end{equation}
The two equations are inverse updates with the target index
substituted in the second one.

For the initial fan, \cref{iv:f56:eq:SC.19} supplies the
specified full positive \(\rho\)-loop with physical class
\(s(0)=-1\). Its marked line is \(M\), and the
physical transfer in \cref{iv:k68:eq:PL.1,iv:k68:eq:PL.3}
uses \(D_M(ze)=z^{-1}e^*\), inverse
\(D_M^{-1}(\zeta e^*)=\zeta^{-1}e\), on nonzero vectors.
The cap maps are \(Q(a,b)=(\overline b,-\overline a)\)
and \(Q^{-1}=-Q\); the piece maps exchange the two factors
with the retained reflection of the \(y\)-ball. They give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and preserve the
positive native central generator. Thus this is the same
initial coordinate and sign used in \cref{iv:k56:eq:VF.9}.
These line, cap and piece maps determine the initial value.

The integer polynomial \(a(n)=-1-3n(n-1)\) has
\(a(0)=-1\), \(a(n+1)-a(n)=-6n\) and
\(a(n-1)-a(n)=6(n-1)\). Starting at zero, the two
updates reach every positive and negative integer, proving
\begin{equation}
       s(n)=-1-3n(n-1)\pmod{28},\qquad n\in\mathbb Z.
 \label{iv:k56:eq:VF.10}
\end{equation}
The full relabellings in the paragraph \hyperref[iv:k56:part:fan-arrows]{\emph{The source periods and vertical fans}}
give precisely the stated physical-vertical-edge fan scope.

Finally \(a(n+28)-a(n)=28(-6n-81)\) and
\(a(1-n)=a(n)\). For \(0\le n\le14\) the residues are
\[
 27,27,21,9,19,23,21,13,27,7,9,5,23,7,13.
\]
For any integer first write \(n=28q+r\), \(0\le r<28\).
The remainder \(r\le14\) is in the displayed range;
for \(15\le r\le27\), reflection followed by one period
sends it to \(29-r\in\{2,\ldots,14\}\).
These exact integer maps prove that the complete image is
\[
                       \{5,7,9,13,19,21,23,27\}.
\]
The supporting exact computations and their stated scopes
are listed in \cref{iv:programs}.

\end{proof}

\begin{theorem}[Fixed-scalar returns at the $E_7$ infinity]\hypertarget{tag-02V3}{}\label{night:P3K.57}
\hypertarget{tag-01UP}{}\label{iv:correction:P3K.57}
{\normalfont\scriptsize tag 02V3}\par
\StatementRecord{iv:correction:P3K.57}{proved}{01UP}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.57}}
Use the marked source
\[
 y^2=x^3+(-2+3\epsilon^2)x^2+t x
       +\epsilon^2(1-\epsilon^2)^2,\qquad
 G=(0,\epsilon(1-\epsilon^2)),
\]
on a sufficiently small punctured \(\epsilon\)-disc about zero.
Take the selected whole-zero fibre at
\(t_*=(1-\epsilon^2)(1-3\epsilon^2)\), the Cartier line
\(M_a=\mathcal O([aG]-[O])\), and suspension by \(-bG\),
where \(ab=2\). Use the initial vertical-edge cusp fan or its
reflection, and the cap data
\[
 \begin{array}{c|c|c}
 (a,b)&\text{cap order}&\text{root type}\\ \hline
 (1,2)&m=4p&\text{good III-star root}\\
 (2,1)&m=4p-1&\text{reduced III root}
 \end{array}\qquad(p\in\mathbb Z_{>0}),
\]
with norm sign \(n\in\{1,-1\}\), every prescribed finite
character, and integral annular twist \(d\delta\), \(d\in\mathbb Z\).
These are the sphere families of \cref{night:P3F.41,night:P3K.24},
with the source, line and cap maps used there.
For a fixed sufficiently small nonzero suspension scalar, the
positive \(\epsilon\)-loop has meridian-one dual characteristic integer
and physical oriented clutched-sphere class
\[
 \begin{array}{c|c|c}
 (a,b)&\displaystyle\int\frac{4x^3-p_1x}{24}
       &\Theta_7\simeq\mathbb Z/28\\ \hline
 (1,2)&0&0\\
 (2,1)&1&-1.
 \end{array}
\]
The source, Cartier-line and cap maps over
\(v=\epsilon^{-2}-1\) preserve the suspension scalar and carry
the root endpoint \(D^{-4}\), the reduced doubled lattice period,
the annular reference overlap and the quadratic scalar cochain.
\end{theorem}
\begin{proof}\leavevmode\par

\begin{enumerate}[label=\arabic*.,leftmargin=*]
\item \textbf{The meridian and physical lines.}
The meridian-one graph line is \(U=M^{-1}\). For a nonzero
line vector use
\[
 D_M(v)(w)=\frac{\langle v,w\rangle}{\langle v,v\rangle},
 \qquad D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\eta e^*)=\eta^{-1}e,
\]
where the Hermitian form is linear in its second argument.
Thus \(D_M(e^{i\theta}v)=e^{-i\theta}D_M(v)\).
The spinor extension and its inverse are
\[
 (u_1,u_2)\longmapsto(\overline u_2,-\overline u_1),
 \qquad (v_1,v_2)\longmapsto(-\overline v_2,\overline v_1).
\]
They are \(SU(2)\)-equivariant. The cap maps in
\cref{night:P3K.68} give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\).
Cancelling the opposite product collars gives
\(A_M=-A_U\), where \(A_U=(4k_U-\ell_U)/24\).

\item \textbf{The infinity chart and selected-node units.}
\phantomsection\label{iv:k57:part:infinity-source}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The \(v\)-chart source is
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad G_v=(0,v).
\]
On the cover \(\rho^2=1+v\), put \(\epsilon=\rho^{-1}\).
For \(\epsilon\ne0\), the source map and its inverse are
\[
\begin{gathered}
I_\epsilon:(X,Y,T)\longmapsto
 (x,y,t)=(\epsilon^2X,\epsilon^3Y,\epsilon^4T),\\
 (X,Y,T)=(\epsilon^{-2}x,\epsilon^{-3}y,\epsilon^{-4}t),\\
v=\epsilon^{-2}-1.
\end{gathered}
\]
Substitution carries the equation and section to
\begin{equation}\label{iv:k57:eq:IF.1}
 y^2=x^3+(-2+3\epsilon^2)x^2+t x
                     +\epsilon^2(1-\epsilon^2)^2,\qquad
 G=(0,g),\quad g=\epsilon(1-\epsilon^2).
\end{equation}
Put \(A=1-\epsilon^2\), \(t_*=A(1-3\epsilon^2)\),
and \(q_*=t-t_*\). At the selected fibre the cubic and
its normalization are
\begin{equation}\label{iv:k57:eq:IF.2}
 (x-A)^2(x+\epsilon^2),\qquad
 x=s^2-\epsilon^2,\quad y=s(s^2-1).
\end{equation}
The two preimages of the node are \(s=1,-1\), and
the marked section has \(s=-\epsilon\). Away from the node
the inverse is \(s=y/(x-A)\). The derivative of the normalization
is \((2s,3s^2-1)\), whose coordinates never vanish together.
The normalization therefore extends as an immersion through the
full parameter disc, with disjoint node sections.

\item In the nodal multiplicative coordinate
\(Z=(s-1)/(s+1)\), with inverse \(s=(1+Z)/(1-Z)\),
the section is
\begin{equation}\label{iv:k57:eq:IF.3}
 P_G=-\frac{1+\epsilon}{1-\epsilon},\qquad
 P_G(-\epsilon)=P_G(\epsilon)^{-1}.
\end{equation}
The selected Tate parameter obeys
\begin{equation}\label{iv:k57:eq:IF.4}
 \left.\frac{Q}{q_*}\right|_{q_*=0}
       =-\frac{1-\epsilon^2}{64}.
\end{equation}
The cubic discriminant has \(t\)-derivative \(-4A\) at
\(t_*\); the elliptic discriminant is sixteen times that
discriminant, and \(c_4=16\) there. The expansion
\(j(Q)^{-1}=Q+O(Q^2)\) gives \eqref{iv:k57:eq:IF.4}.

\item The two chord factors are
\[
 F_{21}=\frac{y+g+t x/(2g)}x,\qquad
 F_{12}=\frac{y-g-t x/(2g)}x .
\]
At the node their values are \(A/(2\epsilon)\) and
\(-A/(2\epsilon)\). The source-line Hom map has coefficient
\begin{equation}\label{iv:k57:eq:IF.5}
 \phi_{ab}=\frac{q_*}{g F_{ab}},\qquad
 \left.\frac{\phi_{21}}{q_*}\right|_{\rm node}=\frac2{A^2},
 \quad
 \left.\frac{\phi_{12}}{q_*}\right|_{\rm node}=-\frac2{A^2}.
\end{equation}
The reciprocals of \(\phi_{ab}/q_*\) are \(gF_{ab}\). Near the selected
node, \(x\) is nonzero and
\[
 gF_{21}=\frac{gy+g^2+tx/2}{x},\qquad
 gF_{12}=\frac{gy-g^2-tx/2}{x}.
\]
These functions extend through \(\epsilon=0\), with node
values \(A^2/2\) and \(-A^2/2\). Shrink the parameter and
node discs so that they, \(P_G\), and \(Q/q_*\) are
nonzero. Each has a holomorphic logarithm on these discs,
so each parameter winding is zero.
\end{enumerate}

\item \textbf{The suspension scalar.}
\phantomsection\label{iv:k57:part:full-suspension}

Use the canonical meromorphic divisor sections for the line arrow
of \(I_\epsilon\). In local regular frames its coefficient is
the ratio of the target divisor equation to the source divisor
equation composed with \(I_\epsilon^{-1}\); the reciprocal is
the inverse line arrow. Translation by \(G_v\) and by \(G\)
commutes with \(I_\epsilon\).
Let \(U_a\) and \(V_a\) denote the primitive lifts on the
\(v\)- and \(\epsilon\)-chart sources, respectively, covering
translation by the negative marked section. In the tensor-line
coordinates their target multipliers are \(X(P-G_v)^{-a}\)
and \(x(P-G)^{-a}\). Thus
\begin{equation}\label{iv:k57:eq:IF.6}
 I_\epsilon U_a I_\epsilon^{-1}
       =\epsilon^{2a}V_a,\qquad
 \chi=\epsilon^{-4}q_*,\qquad
 \chi=T-\epsilon^{-4}t_*.
\end{equation}
For \(a=2\), use the point-line/tensor-line Cartier map in
\eqref{iv:k49:eq:cartier-tensor}. Its two source and target
factors are carried by \(I_\epsilon\), and their common
\(\epsilon\)-factor cancels in this conjugation.
The suspension on the \(v\)-chart is
\[
 B_{a,b}=2(-1)^{b+1}\lambda\chi U_a^b,\qquad ab=2.
\]
Its full transported arrow is
\begin{equation}\label{iv:k57:eq:IF.7}
 I_\epsilon B_{a,b}I_\epsilon^{-1}
       =2(-1)^{b+1}\lambda q_*V_a^b.
\end{equation}
The exponent \(2ab-4\) is zero, so the scalar is the same
\(\lambda\) in both charts. The reciprocal source and line
arrows give the inverse conjugation.

\Needspace{6\baselineskip}
\item \textbf{The finite root, endpoint and lattice period.}
\phantomsection\label{iv:k57:part:root-endpoint}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Write \(\sigma^m=T^{-1}\) and \(z^m=t^{-1}\).
On the logarithmic \(\epsilon\)-cover the maps are
\begin{equation}\label{iv:k57:eq:IF.8}
 \sigma=\epsilon^{4/m}z,\qquad z=\epsilon^{-4/m}\sigma.
\end{equation}
The cap branches are \((a,b,m)=(1,2,4p)\) and
\((2,1,4p-1)\), with \(p\ge1\) and \(n=\pm1\).
Set \((x',y')=(\sigma^{2p}X,\sigma^{3p}Y)\) and
\((X',Y')=(z^{2p}x,z^{3p}y)\). Their maps are
\begin{equation}\label{iv:k57:eq:IF.9}
 \begin{array}{c|cc}
 m&X'&Y'\\ \hline
 4p&x'&y'\\
 4p-1&\epsilon^{-2/m}x'&\epsilon^{-3/m}y'.
 \end{array}
\end{equation}
Their inverses use the reciprocal two factors. Substitution
of \eqref{iv:k57:eq:IF.8} proves these equations, including
the root-coordinate map at \(z=0\).
With \(\zeta_m=e^{2\pi i/m}\), the positive root deck is
\[
 D(z,X',Y')=(\zeta_m z,\zeta_m^{2p}X',\zeta_m^{3p}Y').
\]
A full positive \(\epsilon\)-turn has endpoint \(D^{-4}\).
For \(m=4p-1\) its factors are
\((\zeta_m^{-4},\zeta_m^{-2},\zeta_m^{-3})\), since
\(4p=m+1\); for \(m=4p\) the last two factors are one.
The inverse endpoint is \(D^4\). These source maps carry
the marked section, resolved Cartier line and root character.

\item On the good fourth-root cover of the reduced branch,
let \(\omega_1,\omega_2\) be the transported periods with
central values \(1,i\). The specified division section
\(R\) has logarithm tending to \((1+i)/2\). Let
\(\ell_R\) be that logarithm and \(\ell_{4R}\) the small
identity logarithm of \(4R\). Their difference is
\begin{equation}\label{iv:k57:eq:IF.10}
 4\ell_R-\ell_{4R}=2\omega_1+2\omega_2.
\end{equation}
The left side exponentiates to the identity, so it is an
integral period. Its two integer coefficients are locally
constant in the marked lattice. At the central fibre its
value is \(2(1+i)\), giving coefficients \((2,2)\) and
proving \eqref{iv:k57:eq:IF.10} throughout the chart.
For the source lift translating by \(-nR\), the corresponding
period is \(-n(2\omega_1+2\omega_2)\), as in
\eqref{iv:claim:K49:signed-period}; its Cartier factor of
automorphy accompanies that period in the annular cochain.

\item Fix the reference overlap by transporting the prescribed
ordinary-to-cap map at one nonzero \(\epsilon_*\), including
its \(d\delta\) term and finite line character. Apply the
relative source/Hom construction of
\hyperref[iv:k49:part:lie-cocycles]{the Lie and integral cocycle proof}
and \hyperref[iv:k49:part:annular-marking]{the annular comparison} of \cref{night:P3K.49}:
the source and inverse maps here are \(I_\epsilon\) and its
displayed reciprocal; the finite root maps are
\eqref{iv:k57:eq:IF.8}--\eqref{iv:k57:eq:IF.9}, carrying the
same good or reduced cap and its Cartier divisor.
On local cap-annulus charts write the complete comparison maps
as \(E_i\), with overlap Lie cocycle
\(\ell_{ij}=b_i-b_j\). The source and physical components
are the ones in the relative Lie frames of that construction.
Its Cauchy operator, with fixed contours, gives the cochains
\(b_i\), and its finite averaging matches the central character.
The maps \(\exp(-b_i)E_i\) glue; their reciprocals are
\(E_i^{-1}\exp(b_i)\). The integral cocycle is locally
constant and equals the prescribed reference cocycle at
\(\epsilon_*\), so it contains both \(d\delta\) and the
full period \eqref{iv:k57:eq:IF.10}. These are inverse maps
of the two punctured parameter families.
\end{enumerate}

\item \textbf{The half-loop endpoint at the selected cusp.}
\phantomsection\label{iv:k57:part:half-loop}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The source equation is even in \(\epsilon\), while
the section changes from \(G\) to \(-G\). The marked source
map and its inverse are
\begin{equation}\label{iv:k57:eq:IF.11}
 \iota(x,y)=(x,-y),\qquad \iota^{-1}=\iota.
\end{equation}
Use \(P=P_G\) from \eqref{iv:k57:eq:IF.3}. For
\(\Theta(QZ)=-Z^{-1}\Theta(Z)\) and
\(\Theta(Z^{-1})=-Z^{-1}\Theta(Z)\), put
\(f_P(Z)=\Theta(Z/P)/\Theta(Z)\). Applying the inversion
identity to numerator and denominator gives
\[
 f_{P^{-a}}(Z^{-1})
 =\frac{-(P^a/Z)\Theta(Z/P^a)}{-Z^{-1}\Theta(Z)}
 =P^a f_{P^a}(Z).
\]
The corresponding line arrow and its reciprocal are
\begin{equation}\label{iv:k57:eq:IF.12}
 \mathcal I_\epsilon(Z,V)=(Z^{-1},P^aV),\qquad
 \mathcal I_\epsilon^{-1}(Z',V')=((Z')^{-1},P^{-a}V').
\end{equation}
Since \(P(-\epsilon)=P^{-1}\), the reverse parameter arrow
is this reciprocal, and the two half-loop arrows compose to
the identity. Write the selected periods as \(h=(Q,P^a)\)
and \(g=(P^{-b},C)\). The target periods are
\(h'=(Q,P^{-a})\) and \(g'=(P^b,C)\): the coefficient
\(C\) is unchanged because \(q_*\) and the product
\(f_Pf_{P^{-1}}\) are invariant under the marked reflection.
Thus both \(\mathcal I_\epsilon h\) and
\((h')^{-1}\mathcal I_\epsilon\) send \((Z,V)\) to
\((Q^{-1}Z^{-1},P^{2a}V)\), while both
\(\mathcal I_\epsilon g\) and
\(g'\mathcal I_\epsilon\) send it to
\((P^bZ^{-1},P^aCV)\). The arrow commutes with the
physical-circle action \(V\mapsto e^{i\theta}V\).
On the selected valuation lattice the map is
\(\operatorname{diag}(-1,1)\), its own inverse, carrying
the two stated diagonal fans to one another.

\item The cap endpoint of a half \(\epsilon\)-turn is
\(\iota D^{-2}\), with reciprocal \(D^2\iota\).
For the reduced root, \eqref{iv:k57:eq:IF.9} gives factors
\(\zeta_m^{-1}\) on \(X'\) and
\(\exp(-3\pi i/m)\) on \(Y'\).
In fact \(D^{-2}\) has the latter factor multiplied by
\(-1\), because \(4p=m+1\); \(\iota\) supplies that
second sign. In the good branch both minimal fibre
coordinates are fixed. The full \(\epsilon\)-turn composes
the two marked source reflections and has endpoint \(D^{-4}\).
In the \(\rho\)-marking the same arrow is
\[
 \mathcal R_\rho(Z,V)=(Q/Z,V),\qquad
 \mathcal R_\rho=h_{\rm target}\mathcal I_\epsilon,
 \qquad h_{\rm target}(Z',V')=(QZ',P^{-a}V').
\]
The inverse is \(\mathcal I_\epsilon^{-1}h_{\rm target}^{-1}\).
Thus its height translation and line coefficient are specified
by the complete period arrow.

\item The infinity parameter
\(\zeta=\epsilon/\sqrt{1-\epsilon^2}\) has inverse
\(\epsilon=\zeta/\sqrt{1+\zeta^2}\), with both square
roots equal to one at zero. The ratio \(\zeta/\epsilon\)
is a nonvanishing unit on the full small disc, so its winding
is zero. Since \(v=\epsilon^{-2}(1-\epsilon^2)\), a
positive \(\epsilon\)-turn has \(v\)-winding \(-2\).
Its lift to \(u^3=v\) has endpoint
\(u\mapsto e^{-4\pi i/3}u\), with inverse multiplication
by \(e^{4\pi i/3}\).
\end{enumerate}

\item \textbf{The unselected collision and its periods.}
\phantomsection\label{iv:k57:part:collision-periods}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item At \(\epsilon=0\) the cubic discriminant is
\(4t^2(1-t)\). The selected zero is \(t=1\); the other
two critical values are
\begin{equation}\label{iv:k57:eq:IF.13}
 t_\pm=\frac{\epsilon}{8}
 \left\{\epsilon(4-3\epsilon^2)
          \pm\sqrt{(9\epsilon^2-8)^3}\right\}.
\end{equation}
Fix the square root and the branch labels. Their first
derivatives at zero are \(\pm2i\sqrt2\), and
\(t_\pm(-\epsilon)=t_\mp(\epsilon)\).
Put \(q_A=t-t_+\) and \(q_B=t-t_-\), with the order
chosen by the marked small resolution. In its theta and
Cartier frames the coefficients are
\begin{equation}
\begin{gathered}
\label{iv:k57:eq:IF.14}
 Q=q_Aq_Bu_Q,\\
 P=q_B^{-1}u_P,\\
 c_X=q_Bu_X,\\
u_Q(0)=\frac1{4096},\quad u_P(0)=64,\quad u_X(0)=\frac18.
\end{gathered}
\end{equation}
The units and the point-line map are computed below.

\item Choose one of the holomorphic unit roots \(\kappa\) of
\[
 \kappa^3-(-2+3\epsilon^2)\kappa-2\epsilon(1-\epsilon^2)
 =(\kappa-\epsilon)(\kappa^2+\epsilon\kappa+2-2\epsilon^2)=0
\]
with \(\kappa(0)=i\sqrt2\) or \(-i\sqrt2\).
The derivative with respect to \(\kappa\) is \(-4\)
at either chosen central root, so these branches exist on
a small full disc. The source and inverse coordinates are
\[
\begin{gathered}
x=\kappa^2X_0,\quad y=\kappa^3Y_0,\quad t=\kappa^4T_0,\\
 (X_0,Y_0,T_0)=(\kappa^{-2}x,\kappa^{-3}y,\kappa^{-4}t),\\
v_0=\epsilon(1-\epsilon^2)/\kappa^3.
\end{gathered}
\]
They identify \eqref{iv:k57:eq:IF.1} with
\[
 Y_0^2=X_0^3+(1-2v_0)X_0^2+T_0X_0+v_0^2,
 \qquad G_0=(0,v_0).
\]
The parameter inverse is explicit as well. Set
\[
 w=\epsilon/\kappa,\quad v_0=-w(w+1)/2,\qquad
 w=\frac{\sqrt{1-8v_0}-1}{2},\quad
 \kappa^2=\frac2{2w^2-w-1},\quad \epsilon=w\kappa,
\]
using the square root tending to one and the chosen central
branch of \(\kappa\). Substitution proves both inverse
identities. The maps carry the marked resolution and the
canonical Cartier sections. The selected whole-zero site
maps to the simple discriminant value away from the two
colliding sites. The two collision heights are divided by
\(\kappa^4\), so the unit-model coefficients
\(u_Q^0,u_P^0,u_X^0\) give
\(u_Q=\kappa^{-8}u_Q^0\),
\(u_P=\kappa^4u_P^0\), and
\(u_X=\kappa^{-2}u_X^0\). Their values
\(1/256,16,-1/4\), proved below, and \(\kappa(0)^2=-2\)
give the three constants in \eqref{iv:k57:eq:IF.14}.

\item For the period calculation take \(N\in\mathbb Z\),
\(\lambda_0\ne0\), and \(\lambda=\epsilon^N\lambda_0\)
on the punctured parameter chart. The period vectors are
\begin{equation}\label{iv:k57:eq:IF.15}
 h=(Q,P^a),\qquad
 g=(P^{-b},2(-1)^{b+1}\lambda_0\epsilon^N q_*c_X^{-2}).
\end{equation}
The scalar source coefficient \(g\) in
\eqref{iv:k57:eq:IF.1} is \(\epsilon(1-\epsilon^2)\);
here and in the following period calculations, the second
displayed vector is the suspension period.
Since \(q_*(0,0)=-1\), the selected height has collision
order zero. Reading the exponents of the two characters in
\eqref{iv:k57:eq:IF.14} gives the columns of
\begin{equation}
\begin{gathered}
\label{iv:k57:eq:IF.16}
 P_A=\begin{pmatrix}1&0\\0&0\end{pmatrix},\\
 P_B=\begin{pmatrix}1&b\\-a&-2\end{pmatrix},\\
 E=\begin{pmatrix}0&0\\0&N\end{pmatrix},\\
H_\infty=P_A+P_B+E=\begin{pmatrix}2&b\\-a&N-2\end{pmatrix}.
\end{gathered}
\end{equation}
Thus \(\det H_\infty=2N-2\), using \(ab=2\).

\item \textbf{The local source, theta and Cartier calculation.}
Write \(a_2=1-2v_0\) in the unit source coordinates.
Its discriminant and \(c_4\) give
\begin{equation}\label{iv:k57:eq:IF.16a}
 j^{-1}=\frac{a_2^2T_0^2-4T_0^3-4a_2^3v_0^2-27v_0^4
                         +18a_2T_0v_0^2}
                   {256(a_2^2-3T_0)^3}.
\end{equation}
The convergent inverse of the \(j\)-series gives
\(Q=q_1q_2u_Q^0\), \(u_Q^0(0)=1/256\), on a smaller
two-node polydisc. The heights \(q_1,q_2\) are ordered
by its marked resolution. Fix logarithms of the coefficient
units on this full polydisc.

\item Put
\[
 x_c=\frac{-a_2+\sqrt{a_2^2-3T_0}}3,\qquad
 R=(X_0-x_c)\sqrt{a_2+3x_c+X_0-x_c},
\]
using the square roots tending to one. For
\(f(X)=X^3+a_2X^2+T_0X+v_0^2\), the identity
\(f'(x_c)=0\) gives \(f(X_0)=f(x_c)+R^2\).
Consequently
\[
 (Y_0-R)(Y_0+R)=f(x_c)=q_1q_2\upsilon,
 \qquad \upsilon(0)=-1/4.
\]
Set \(A=(Y_0-R)/\upsilon\) and \(B=Y_0+R\).
Then \(AB=q_1q_2\). For the inverse recover
\(Y_0=(B+\upsilon A)/2\),
\(R=(B-\upsilon A)/2\), and the unique local \(X_0\)
from the displayed expression for \(R\).
Its derivative with respect to \(X_0\) is one at the
central point, so the local inverse is holomorphic.

\item Write \(\mathcal S_j(Q)=\sum_{n\ge1}n^jQ^n/(1-Q^n)\).
The Tate coordinates and coefficients are
\[
 x_T=\sum_{\nu\in\mathbb Z}\frac{Q^\nu Z_0}{(1-Q^\nu Z_0)^2}
                 -2\mathcal S_1(Q),\qquad
 y_T=\sum_{\nu\in\mathbb Z}\frac{(Q^\nu Z_0)^2}{(1-Q^\nu Z_0)^3}
                 +\mathcal S_1(Q),
\]
\[
 a_4^T=-5\mathcal S_3(Q),\quad
 a_6^T=-\bigl(5\mathcal S_3(Q)+7\mathcal S_5(Q)\bigr)/12,
 \qquad y_T^2+x_Ty_T=x_T^3+a_4^Tx_T+a_6^T.
\]
On \(Q=Z_0W_0\), the terms with \(\nu=-n<0\)
become \(Q^{n-1}W_0/(1-Q^{n-1}W_0)^2\) and
\(-Q^{n-1}W_0/(1-Q^{n-1}W_0)^3\), respectively.
The other terms are power series in \(Z_0,Q\).
The denominators are bounded away from zero on a smaller
node polydisc, and the remaining powers form convergent
geometric series. Thus these sums converge normally there,
with leading terms \(x_T=Z_0+W_0+\cdots\) and
\(y_T=-W_0+\cdots\).

For the full source map, choose the fourth root
\[
 \gamma=\left(\frac{16(a_2^2-3T_0)}{1-48a_4^T}\right)^{1/4},
 \qquad \gamma(0)=2,\qquad
 \beta=\gamma^2/12-a_2/3.
\]
Then
\[
 X_0=\gamma^2x_T+\beta,\qquad
 Y_0=\gamma^3(y_T+x_T/2),
\]
with inverse
\(x_T=\gamma^{-2}(X_0-\beta)\) and
\(y_T=\gamma^{-3}Y_0-x_T/2\).
The \(c_4\) values agree by the definition of \(\gamma\).
Their \(j\) values agree by the choice of \(Q\), so
their \(c_6\) values agree up to sign; both are \(-64\)
at the central point after scaling, which fixes the sign
on the full small polydisc. These two invariant identities
and the displayed translation identify all three cubic
coefficients. The map is therefore an invertible source
map, including its node chart.
The two node factors of \(G_0=(0,v_0)\) have linear terms
\(v_0+T_0/2\) and \(v_0-T_0/2\), so they vanish simply
on the two different discriminant branches. Analytic division gives
\begin{equation}\label{iv:k57:eq:IF.16b}
 Z_0(G_0)=q_1u_G,\quad W_0(G_0)=q_2u'_G,\qquad
 P=Z_0(G_0)/Q=q_2^{-1}u_P^0.
\end{equation}
On \(q_1=0\), the critical value is
\(T_0=v_0^2-2v_0\), and the cubic is
\((X_0-v_0)^2(X_0+1)\). Its normalization is
\(X_0=s^2-1\), \(Y_0=s(s^2-1-v_0)\), with
inverse \(s=Y_0/(X_0-v_0)\) off the node. The two
node preimages are \(s=\pm\sqrt{1+v_0}\), and
\(G_0\) is \(s=-1\). In the coordinate
\(Z=(s-\sqrt{1+v_0})/(s+\sqrt{1+v_0})\), with
inverse \(s=\sqrt{1+v_0}(1+Z)/(1-Z)\), this gives
\(P=(1+\sqrt{1+v_0})/(1-\sqrt{1+v_0})\).
Since \(q_2=-4v_0+O(v_0^2)\) there,
\(u_P^0(0)=16\). The formula also specifies the integral
period reindexing of the section lift.

\item The divisor and multiplier
\(f_P(QZ)=P f_P(Z)\) identify
\(f_P(Z)=\Theta(Z/P)/\Theta(Z)\) with the canonical
meromorphic section of the degree-zero line. The source
function \(X_0\) has divisor \([G_0]+[-G_0]-2[O]\), so
\begin{equation}\label{iv:k57:eq:IF.16c}
 X_0(Z)=c_X^0 f_P(Z)f_{P^{-1}}(Z),\qquad c_X^0=q_2u_X^0.
\end{equation}
Evaluate at the ordinary Tate point \(Z=-1\).
The theta shift identity makes
\(q_2f_P(-1)f_{P^{-1}}(-1)\) a nonvanishing holomorphic
unit, and \(X_0(-1)\) is a unit as well.
The central nodal coordinate is \(X_0=4Z/(1-Z)^2\).
Thus \(c_X^0\sim-4/P\) and \(u_X^0(0)=-1/4\).
The \(\kappa\)-map gives the full coefficients and constants
in \eqref{iv:k57:eq:IF.14}.

\item The primitive lift \(V_a\) on the \(\epsilon\)-chart
source covers \(-G\) and has target multiplier
\(x(p-G)^{-a}\) in tensor-line coordinates.
The identity
\(f_P(Z)f_{P^{-1}}(Z/P)=1\) cancels the source and target
Cartier factors depending on \(Z\). Thus
\begin{equation}\label{iv:k57:eq:IF.16d}
 V_a(Z,V)=(P^{-1}Z,c_X^{-a}V),\qquad
 V_a^{-1}(Z',V')=(PZ',c_X^aV').
\end{equation}
For \(a=2\), the point-line/tensor-line map is explicit.
In the small-resolution chart of
\hyperref[iv:k57:part:collision-doubles]{the doubled-surface calculation},
put \(F_2=1-Bz^3-(1-2v_0)z^2\). The source addition formula gives
\begin{equation}\label{iv:k57:eq:IF.16e}
 r(p)=X_0(p-G_0)=\frac{2v_0F_{21}(p)}{X_0(p)}
                         =\frac{F_2}{z^2}.
\end{equation}
The divisor of \(r\) is \([2G_0]+[O]-2[G_0]\), so
multiplication by \(r\) gives
\[
 \mathcal O([2G_0]-[O])\longrightarrow
 \mathcal O([G_0]-[O])^{\otimes2},
\]
with reciprocal multiplication by \(r^{-1}\) in the paired
Cartier frames. The expression \(F_2/z^2\) includes its
central component. The selected height in these coordinates
is \(q_0=\kappa^{-4}q_*\). At \(p'=p-G_0\),
\(F_{21}(p')=r(p')r(p)/(2v_0)\), and therefore
\begin{equation}\label{iv:k57:eq:IF.16f}
 \frac{r(p')}{r(p)}\frac{\lambda q_0}{v_0F_{21}(p')}
                   =\frac{2\lambda q_0}{X_0(p')^2}.
\end{equation}
The chord functions in the two source coordinates satisfy
\(F_{21}^{\epsilon}=\kappa F_{21}^0\), while
\(\epsilon(1-\epsilon^2)=\kappa^3v_0\),
\(q_*=\kappa^4q_0\), and \(x=\kappa^2X_0\).
These identities and their reciprocals carry both sides of
the suspension equation to the \(\epsilon\)-coordinates
with the same scalar \(\lambda\). The calculation on
\(v_0\ne0\) extends in the displayed Cartier frames;
\(F_2/z^2\) gives the retained meromorphic coefficient
at \(v_0=0\).
This proves \eqref{iv:k57:eq:IF.15} for the point line in
degree two, as well as in degree one, through its Cartier map.
\end{enumerate}

\item \textbf{The half-loop Cartier arrow through the collision.}
\phantomsection\label{iv:k57:part:collision-cartier}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The collision representative in \eqref{iv:k57:eq:IF.14}
has \(P\sim q_B^{-1}\). After exchanging the marked
branches, its target representative is
\begin{equation}\label{iv:k57:eq:IF.17}
 P'=(QP)^{-1},\qquad P=(QP')^{-1}.
\end{equation}
It represents \(-G\) and has the required \(q_A^{-1}\)
order. Put \(c=a(a-1)/2\). Iterating the theta shift gives
\(\Theta(Q^aW)=(-1)^aQ^{-c}W^{-a}\Theta(W)\).
Apply it at \(W=P^a/Z\), and then apply theta inversion.
The result is
\begin{equation}\label{iv:k57:eq:IF.18}
 f_{(P')^a}(Z^{-1})=c_a Z^a f_{P^a}(Z),\qquad
 c_a=(-1)^aQ^{-c}P^{a(1-a)}.
\end{equation}
Thus the Cartier line arrow and its inverse are
\begin{equation}\label{iv:k57:eq:IF.19}
 \mathcal I(Z,V)=(Z^{-1},c_aZ^aV),\qquad
 \mathcal I^{-1}(Z',V')=((Z')^{-1},c_a^{-1}(Z')^aV').
\end{equation}
The arrow commutes with \(V\mapsto e^{i\theta}V\).
Since \(PP'=Q^{-1}\), its reverse-parameter coefficient
satisfies
\[
 c_a(P)c_a(P')
 =Q^{-a(a-1)}(PP')^{a(1-a)}=1.
\]
This proves that the two marked half-loop arrows compose
to the identity, including their line coefficients.

\item The same theta identities give
\[
 f_{P'}(Z^{-1})=-Zf_P(Z),\qquad
 f_{(P')^{-1}}(Z^{-1})=-Q^{-1}P^{-2}Z^{-1}f_{P^{-1}}(Z).
\]
Their product and the invariant source coordinate \(x\)
therefore give
\begin{equation}\label{iv:k57:eq:IF.20}
 c_X'=(QP^2)c_X.
\end{equation}
Keep the scalar coefficient fixed in this half-loop comparison.
In the rescaled coordinates \(\lambda=\epsilon^N\lambda_0\),
the parameter arrow and its inverse are both
\[
 (\epsilon,\lambda_0)\longmapsto
       (-\epsilon,(-1)^N\lambda_0).
\]
For integral \(N\), its square is the identity and
\((-\epsilon)^N(-1)^N\lambda_0=\epsilon^N\lambda_0\).
Thus it preserves the scalar in the full period square.
Writing \(g_V\) for the line coefficient of the suspension,
the target coefficient is \(g_V'=(QP^2)^{-2}g_V\).
The source and suspension periods consequently satisfy
\begin{equation}\label{iv:k57:eq:IF.21}
 \mathcal I h=(h')^{-1}\mathcal I,\qquad
 \mathcal I g=(h')^{-b}g'\mathcal I.
\end{equation}
For the first square, both maps have source coordinate
\(Q^{-1}Z^{-1}\) and line coefficient
\(c_aQ^aP^aZ^a\). For the second, the two source
coefficients agree because \(P^b=Q^{-b}(P')^{-b}\).
The two line coefficients agree because
\[
 P^{-ab}g_V=(P')^{-ab}(QP^2)^{-2}g_V,
 \qquad ab=2.
\]
Thus both the scalar and the integral period reindexing
are carried by the complete line maps.

\item The frame comparison with the selected-cusp formula
is explicit. Put \(P_s=P^{-1}\), so \(P'=Q^{-1}P_s\),
and define on the target Tate chart
\[
 \mathcal J_a(Z',V')=(Z',d_a(Z')V'),\qquad
 d_a(Z')=c_aP^{-a}(Z')^{-a}.
\]
Its inverse multiplies the line coordinate by \(d_a^{-1}\).
The theta identity
\(f_{(P')^a}(Z')=d_a(Z')f_{P_s^a}(Z')\)
identifies these two Cartier frames, including the zeros
and poles of the coefficient. Direct substitution gives
\(\mathcal I=\mathcal J_a\mathcal I_\epsilon\), where
\(\mathcal I_\epsilon\) is \eqref{iv:k57:eq:IF.12}.
The reciprocal identity is
\(\mathcal I^{-1}=\mathcal I_\epsilon^{-1}\mathcal J_a^{-1}\).

\item In the ordered valuation lattice \((Z,V,q_A,q_B)\),
the orders of \(c_a\) are \((-c,c)\), since
\(Q=q_Aq_Bu_Q\) and \(P=q_B^{-1}u_P\).
The branch exchange and \eqref{iv:k57:eq:IF.19} give
\begin{equation}\label{iv:k57:eq:IF.22}
 S=\begin{pmatrix}
 -1&0&0&0\\ a&1&-c&c\\0&0&0&1\\0&0&1&0
 \end{pmatrix},\qquad
 S^2=1,\qquad S\delta=\delta.
\end{equation}
Its fibre block and the period relabelling, each its own
inverse, are
\[
 J=\begin{pmatrix}-1&0\\a&1\end{pmatrix},\qquad
 R=\begin{pmatrix}-1&-b\\0&1\end{pmatrix}.
\]
Matrix multiplication, using \(ab=2\), gives
\begin{equation}\label{iv:k57:eq:IF.23}
 JP_A=P_BR,\qquad JP_B=P_AR,\qquad JE=ER,\qquad
 JH_\infty=H_\infty R.
\end{equation}
These are the valuation identities of the complete period
squares. The full nonconstant coefficients remain in
\eqref{iv:k57:eq:IF.18} and in the Cartier frame comparison.
\end{enumerate}

\item \textbf{The scalar origin near the unselected collision.}
\phantomsection\label{iv:k57:part:collision-origin}

For the finite-cap rescaling choose \(N=km\), with
\(k\in\mathbb Z_{>0}\), and retain \(n\in\{1,-1\}\).
Since \(q_*(0,0)=-1\), shrink the collision bidisc so
that \(q_*\) has no zero there. The logarithm
\(\log q_*=i\pi+\log(-q_*)\), with the second logarithm
zero at the center, is holomorphic on this full bidisc.
Put
\[
 \tau=\frac{\log\epsilon}{2\pi i},\qquad
 s_*=\frac{\log q_*}{2\pi i},\qquad
 o_{\rm ord}=nk\,\tau s_*\delta.
\]
Positive continuation around either collision height leaves
\(s_*\) unchanged. Thus the changed ordinary coordinate
\(\eta=\zeta-o_{\rm ord}\), with inverse
\(\zeta=\eta+o_{\rm ord}\), has identity continuation
from this origin change around both height loops.
On the parameter cover \(\tau\mapsto\tau+1\), the
origin changes by \(nk s_*\delta\), whose line endpoint
is \(q_*^{nk}\). Its reciprocal is \(q_*^{-nk}\), and
both extend as units across the full collision bidisc.
The norm generator and the root maps of
\eqref{iv:k57:eq:IF.8}, \eqref{iv:k57:eq:IF.9} and
\eqref{iv:k57:eq:IF.10} remain part of the finite cap.
The \hyperref[iv:k57:part:scalar-order]{scalar-order comparison}
removes the positive scalar winding with its parameter
bordism and the same physical Euler line and boundary orientation.

\item \textbf{Rank-one sector fans and their boundary chains.}
\phantomsection\label{iv:k57:part:sector-fans}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Take \(N\in\mathbb Z\), \(N>2\). Each of
\(P_A,P_B,E\) in \eqref{iv:k57:eq:IF.16} has rank one.
Use the lattice \(\mathbb Z^2\oplus\mathbb Z^2\), with
coordinates \((x,r,s)\) and physical cocharacter
\(\delta=(0,1,0,0)\). For \(P_0=P_A,P_B,E\), put
\begin{equation}\label{iv:k57:eq:IF.24}
R_0(n)=(P_0n,1,0),\quad R_1(n)=(H_\infty n,0,1),\qquad
 T_j(x,r,s)=(x+(rP_0+sH_\infty)j,r,s).
\end{equation}
Use the basis \(u=e_1,v=-e_2\) on A, the basis
\(u=e_1,v=e_2-be_1\) on B, and \(u=-e_2,v=e_1\) on E.
In each case \(P_0v=0\). Start with the two labelled
triangles \((0,u,u+v)\), \((0,v,u+v)\). The three
nondegenerate maximal cones in one prism cell are
\begin{equation}\label{iv:k57:eq:IF.24a}
\begin{split}
 &\operatorname{cone}(R_0(0),R_1(0),R_1(u),R_1(u+v)),\\
 &\operatorname{cone}(R_0(0),R_1(0),R_1(v),R_1(u+v)),\\
 &\operatorname{cone}(R_0(0),R_0(u),R_1(u),R_1(u+v)).
 \end{split}
\end{equation}
For \(j\in\mathbb Z^2\), the map \(T_j\) is integral
and unimodular, with inverse \(T_{-j}\). Take all its
translates of these cones and retain every face. The other
three tetrahedra of the two triangular prisms collapse
to the lower-dimensional faces identified below.

\item Set
\(p=P_0u,\ A_1=H_\infty u,\ B_1=H_\infty v\).
The matrix \(L_0=[A_1\ B_1]\) has determinant
\((2N-2)\det[u\ v]\ne0\). The inspection coordinates
are \((\xi,\eta)=(\operatorname{adj}L_0)x/\det L_0\), with inverse
\(x=\xi A_1+\eta B_1\). These coordinates carry \(p\)
to \((c,d)\), where
\begin{equation}\label{iv:k57:eq:IF.25}
\begin{array}{c|cc}
 &c&d\\ \hline
 A&(N-2)/(2N-2)&-a/(2N-2)\\
 B&(N-2)/(2N-2)&-a/(2N-2)\\
 E&N/(N-1)&bN/(2N-2).
 \end{array}
\end{equation}
Every \(c\) is positive. At fixed \(r\ge0,s>0\)
the two top cones give the square \([0,s]^2\), split along its
diagonal. The third surviving cone gives
\[
          (s,0)+[0,r](c,d)+[0,s](0,1).
\]
Their union is the strip
\[
\begin{gathered}
 0\le \xi\le L=s+rc,\qquad f(\xi)\le\eta\le f(\xi)+s,\\
 f(\xi)=0\ (\xi\le s),\qquad
 f(\xi)=(d/c)(\xi-s)\ (\xi\ge s).
\end{gathered}
\]
The actual period vectors are \((L,rd)\) and \((0,s)\).
For a point off the cell boundaries, put
\(i=\lfloor\xi/L\rfloor\),
\(j=\lfloor(\eta-i rd-f(\xi-iL))/s\rfloor\).
Subtracting \(i(L,rd)+j(0,s)\) gives its unique point
in the interior of the displayed strip; adding that vector
is the inverse. Thus the translates cover the fibre plane.
The square and parallelogram share their entire vertical edge;
the far edge is the next square's near edge; and the upper
piecewise linear boundary is the lower one translated by \((0,s)\).
Thus all intersections are full common faces. The two collapsed
bottom tetrahedra have the already existing face
\(\operatorname{cone}(R_0(0),R_0(u),R_1(u+v))\), and the collapsed
mixed tetrahedron has
\(\operatorname{cone}(R_0(0),R_1(v),R_1(u+v))\).
These faces include every collapsed image. At \(s=0,r>0\),
the square collapses to a point and the third section is
\([0,r]p\). Its translates by \(rP_0j\) cover exactly
\(\operatorname{im}(P_0:\mathbb R^2\to\mathbb R^2)\),
with adjacent segments meeting at their endpoints.
The kernel \(\mathbb Zv\) fixes this face pointwise.
At \(r=s=0\), the support is the origin. These separate
boundary descriptions use the same cones and the same
maps \eqref{iv:k57:eq:IF.24}.

\item On the H boundary the A and E constructions give the negative
unit-square triangulation in \(H_\infty^{-1}\) coordinates; B gives
the shear with basis \((e_1,e_2-be_1)\). Their literal polygonal
overlay is a common rational periodic refinement. Intersections
are common faces because their supporting equalities are those of
the two original complexes. It has finitely many cells modulo
\(\mathbb Z^2\). For a rational ray, clear its denominators
and divide the resulting integer vector by the positive
gcd of its coordinates. This gives the primitive generator
of that same ray, including its integer height coordinates.
For \(b=2\) the added H-edge midpoint ray is the primitive multiple
of \((2,N-2,0,2)\), whose dividing factor is
\(\gcd(2,N-2)\).

\item The A boundary retains every primitive ray \((j,0,1,0)\); the B
boundary retains \((j,-aj,1,0)\). They are exactly the actual source
line chains: on B the coordinate map
\((Z,V)\mapsto(Z,Y=Z^aV)\), with inverse
\((Z,Y)\mapsto(Z,Z^{-a}Y)\), gives the line character
weight \(aj-aj=0\) on each lower ray. The E boundary
is subdivided at every primitive ray \((0,j,1,0)\).
Its adjacent coordinates are
\begin{equation}\label{iv:k57:eq:IF.26}
X_j=V\xi_E^{-j},\quad Y_j=\xi_E^{j+1}/V,\qquad
                       X_jY_j=\xi_E .
\end{equation}
On \(\xi_E\ne0\) the inverse recovers
\(V=X_j\xi_E^j\). The adjacent overlap is
\((X_{j+1},Y_{j+1})=(Y_j^{-1},X_jY_j^2)\), with
inverse \((X_j,Y_j)=(Y_{j+1}X_{j+1}^2,X_{j+1}^{-1})\).
A period \(V\mapsto\upsilon_E\xi_E^NV\), with its
retained nonzero unit \(\upsilon_E\), sends chart \(j\)
to chart \(j+N\) by
\((X_j,Y_j)\mapsto(\upsilon_EX_j,\upsilon_E^{-1}Y_j)\).
Its inverse uses the reciprocal unit and the reverse shift,
with the same source-coordinate transport.

\item \textbf{Relative integral refinement.}
Protect the A, B and E lower-face chains just specified.
The adjacent primitive rays
have a unit two-dimensional minor; their span lattices are
saturated, with equations respectively \(V=0\),
\(V=-aZ\), and \(Z=0\), together with \(s=0\).
Hence every protected cone is
regular in its actual lattice. In each sector the protected
subfan is exactly its lower face \(s=0\). A nonprotected
ray has positive H height. Its period stabilizer is zero:
\begin{equation}\label{iv:k57:eq:IF.26a}
\begin{aligned}
 \det(rP_A+sH_\infty)&=\det(rP_B+sH_\infty)\\
                    &=(N-2)rs+(2N-2)s^2,\\
 \det(rE+sH_\infty)&=2Nrs+(2N-2)s^2.
 \end{aligned}
\end{equation}
Both are positive for \(r\ge0,s>0,N>2\). Thus
\(T_\nu(x,r,s)=(x,r,s)\) on such a ray implies
\(\nu=0\). The lower-face kernel stabilizers fix those
valuation faces pointwise. Their source and line maps retain
the full multipliers of \eqref{iv:k57:eq:IF.15}.

\item Extend the prescribed H and lower-face subdivisions to
the remaining faces, in increasing dimension, by coning
their already subdivided boundaries from the primitive
generator sum. A convex transverse section proves coverage
and common faces. The same choice on each shared face,
and on every period translate, gives a compatible fan.
Take its relative barycentric subdivision outside the
protected subfan. Process its faces in increasing
dimension, insert the primitive ray on the sum of their
primitive generators, and cone the already subdivided
boundary from that ray. A convex transverse section gives
the literal radial coverage and common-face map. The
same choices are made on the common H faces in all three
sectors. Every period map is unimodular, preserves face
dimension, and takes a generator sum to the corresponding
generator sum; hence this subdivision is exactly equivariant.

\item Each resulting cone consists of a protected face and a
strictly increasing chain of nonprotected old faces. It
therefore contains at most one ray in any nonprotected
period orbit: two rays in an orbit would arise from old
faces of the same dimension, whereas a strict face chain
contains only one of that dimension. An inserted ray is
interior to its named face, so equality of rays also gives
equality of their named faces. Every singular face contains
a nonprotected ray, because a cone generated entirely by
protected rays is a face of one of the regular protected
cones. Two distinct period translates of a singular face
cannot lie in one cone: their nonprotected rays would
violate this orbit separation, and the ray stabilizer is
trivial by \eqref{iv:k57:eq:IF.26a}.

\item For a singular maximal cone let \(B\) be its primitive
column matrix and \(D=|\det B|>1\). Some column
\(B^{-1}e_j\) is nonintegral, since otherwise \(B^{-1}\)
would be integral and its determinant would force \(D=1\).
Take its coordinatewise fractional part \(\alpha\) and set
\begin{equation}\label{iv:k57:eq:IF.26b}
p=B\alpha=e_j-B\lfloor B^{-1}e_j\rfloor,
 \qquad 0\le\alpha_i<1.
\end{equation}
This is a nonzero integral point. Divide \(p\) and every
\(\alpha_i\) by the positive gcd of its coordinates, so
\(p\) is primitive and the same strict inequalities hold.
Its minimal face \(F\), generated by the rays with
\(\alpha_i>0\), is singular. Indeed on a regular face
an integral vector with all these coefficients in
\([0,1)\) is zero in the saturated span lattice, which
contradicts \(p\ne0\). Thus \(F\) is outside the
protected subfan. A period stabilizing it permutes its
finitely many rays, so a positive power fixes a
nonprotected ray. The positive-height determinant identity
then forces that period to be zero.

\item Insert \(T_\nu p\) simultaneously on every translated
face \(T_\nu F\). Orbit separation proves that no old
cone receives two distinct centres from this orbit.
For a point \(x=\sum t_i r_i\) of a containing cone,
subtract \(\tau p\), where
\(\tau=\min_{\alpha_i>0}t_i/\alpha_i\). The remaining
coefficients are nonnegative and at least one is zero,
which gives precisely a cone of the star subdivision.
Ties are precisely the shared faces; the same formula
on an old shared face proves compatibility. For a containing
cone \(\sigma\), the coefficients of \(p\) on its shared
face \(F\) are the same \(\alpha_i\), and all other
coefficients are zero. Let \(D_\sigma\) be its absolute
primitive determinant. The star cone \(\sigma_i\) replaces
its \(i\)-th ray by \(p\), so determinant multilinearity gives
\begin{equation}\label{iv:k57:eq:IF.26c}
D_{\sigma_i}=\alpha_i D_\sigma,
                 \qquad 0<\alpha_i<1.
\end{equation}
These are positive integers. Every affected determinant
strictly decreases, and no protected cone is subdivided.
For the corresponding toric chart arrow, the identity on
the lattice induces
\(\mathbb C[\sigma^\vee\cap M]\to
\mathbb C[\sigma_i^\vee\cap M]\),
\(\chi^u\mapsto\chi^u\), where \(M\) is the dual lattice.
These arrows agree on overlaps, and their restriction to
the common torus has the identity as its reciprocal.
The lattice identity fixes \(\delta\), so the arrows
commute with the physical circle action.

\item Orbit separation survives the star: a new cone lies in
an old cone and contains at most one new ray of the chosen
orbit. This new orbit was not an old ray orbit, since its
point was interior to a face of dimension at least two.
Its positive H height gives trivial stabilizer again.
There are initially finitely many cone orbits, and every
star introduces finitely many new ones. At each stage
choose a maximal-determinant cone orbit. The pair
\((D_{\max},\#\{\text{maximal orbits of determinant }D_{\max}\})\)
strictly decreases lexicographically: no new orbit has
the old maximal determinant. There are finitely many
stages at each first entry and finitely many decreases
of that entry. Hence the process terminates with every
maximal determinant one. If the centre lies on H, perform
the identical star in all incident sectors; formula
\eqref{iv:k57:eq:IF.26c} applies to each. This proves a compatible
period-equivariant regular refinement relative to all
three actual chains, in the original integral lattice,
with every higher parameter height retained.

\end{enumerate}

\item \textbf{Face kernels and the analytic quotient.}
\phantomsection\label{iv:k57:part:analytic-quotient}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Retain \(N>2\) from the fan construction and
\(\lambda_0\ne0\). Put \(\Lambda=2(-1)^{b+1}\lambda_0\).
On the A face the kernel period is \(g\). Its transverse
line coordinate is \(V\), and its multiplier is
\begin{equation}\label{iv:k57:eq:IF.27}
 \Lambda\epsilon^N q_*q_B^{-2}u_X^{-2}.
\end{equation}
On the B face put \(\mathfrak k_B=gh^{-b}\).
Its source multiplier and its multiplier on \(Y=Z^aV\)
are, respectively,
\begin{equation}\label{iv:k57:eq:IF.28}
 (q_Au_Qu_P)^{-b},\qquad
 \Lambda\epsilon^N q_*q_A^{-2}u_Q^{-2}u_P^{-4}u_X^{-2}.
\end{equation}
Indeed the source multiplier is \((QP)^{-b}\), and
the \(Y\) multiplier is \(g_V/(QP^2)^2\), by \(ab=2\).
The reciprocal maps use the inverse source multiplier
and the reciprocal line coefficient. The units in these
formulas remain the functions of \eqref{iv:k57:eq:IF.14}.

\item The source-base blowup maps are explicit. Write
\(\tau_\pm(\epsilon)=t_\pm(\epsilon)/\epsilon\) and
\(\mathfrak d(\epsilon)=\tau_+(\epsilon)-\tau_-(\epsilon)\).
These are holomorphic, and \(\mathfrak d(0)\ne0\). The A and B
charts have coordinates \((\xi_A,\epsilon)\) and
\((\xi_B,\epsilon)\), with
\[
 t=t_+(\epsilon)+\epsilon\xi_A,\qquad
 t=t_-(\epsilon)+\epsilon\xi_B.
\]
Their inverses on \(\epsilon\ne0\) are
\(\xi_A=q_A/\epsilon\) and \(\xi_B=q_B/\epsilon\).
The E chart has coordinates \((\xi_E,t)\), with
\(\epsilon=t\xi_E\) and inverse \(\xi_E=\epsilon/t\)
on \(t\ne0\). In these charts,
\begin{equation}\label{iv:k57:eq:blowup-charts}
 \begin{array}{c|ccc}
 &q_A&q_B&\epsilon\\ \hline
 A&\epsilon\xi_A&\epsilon(\xi_A+\mathfrak d)&\epsilon\\
 B&\epsilon(\xi_B-\mathfrak d)&\epsilon\xi_B&\epsilon\\
 E&t u_A&t u_B&t\xi_E
 \end{array}
 \qquad
 u_A=1-\xi_E\tau_+(t\xi_E),\quad
 u_B=1-\xi_E\tau_-(t\xi_E).
\end{equation}
The A/B overlap is \(\xi_B=\xi_A+\mathfrak d\), with its
reciprocal \(\xi_A=\xi_B-\mathfrak d\). For either sign,
put \(\xi_+=\xi_A,\xi_-=\xi_B\). The E overlap and
its inverse are
\[
 \xi_E=(\xi_\pm+\tau_\pm(\epsilon))^{-1},\quad
 t=\epsilon(\xi_\pm+\tau_\pm(\epsilon)),\qquad
 \epsilon=t\xi_E,\quad
 \xi_\pm=\xi_E^{-1}-\tau_\pm(t\xi_E).
\]
On smaller corner polydiscs, \(\xi_A+\mathfrak d,\xi_B-\mathfrak d,u_A,u_B\)
are nonvanishing units. Substitution in
\eqref{iv:k57:eq:IF.15} gives exactly the lower matrices
\(P_A,P_B,E\) and the common upper matrix \(H_\infty\).
In particular the raw transverse kernel orders at A
and B are \(N-2\).

\item At E the period \(h\) retains the compact elliptic
source and its line holonomy. The scalar period has
order \(N\) and acts on the primitive chain
\eqref{iv:k57:eq:IF.26}, with its full unit multiplier.
At H the matrix \(H_\infty\) has determinant \(2N-2\).
Consequently both formerly kernel directions have
nonzero H image, and their translates separate there.

\item Use the affine semigroup charts of the regular fan,
pulled back by \eqref{iv:k57:eq:blowup-charts}.
For \(\nu\in\mathbb Z^2\), the full period has lattice
map \(T_\nu\) of \eqref{iv:k57:eq:IF.24}, followed by
the unit factors obtained from \eqref{iv:k57:eq:IF.15}.
For a character \(\chi^u\), multiplication by such a
unit vector \(U_\nu\) is
\(\chi^u\mapsto U_\nu^u\chi^u\), using its literal
integer exponents; its inverse has coefficient \(U_\nu^{-u}\).
All these factors extend and are nonzero on the chosen
corner polydisc. The two periods commute, so
\(U_{\nu+\mu}=U_\nu U_\mu\), with the corresponding
transport of chart characters. This proves the group
law, inverse law and the common-H overlap law.

\item At nonzero sector coordinates put
\(r=-\log|\xi_A|,s=-\log|\epsilon|\) in A,
\(r=-\log|\xi_B|,s=-\log|\epsilon|\) in B, and
\(r=-\log|\xi_E|,s=-\log|t|\) in E.
The logarithmic-magnitude matrix of the two full periods is
\begin{equation}\label{iv:k57:eq:IF.28a}
 L=-rP_0-sH_\infty+B_{\mathrm u}.
\end{equation}
Here \(B_{\mathrm u}\) consists of the logarithms of the
unit magnitudes in the displayed substitutions, including
the fixed nonzero \(\lambda_0\), and is uniformly bounded.
By \eqref{iv:k57:eq:IF.26a}, the determinant of
\(rP_0+sH_\infty\) is bounded below by a positive
constant times \(s(r+s)\); its norm is bounded above
by a constant times \(r+s\). Its smaller singular value
is the determinant magnitude divided by its larger
singular value, so it is at least a positive constant
times \(s\). Shrink the corner polydisc until this
lower bound exceeds twice the norm of \(B_{\mathrm u}\).
Then \(L\) is invertible, with inverse
\(\operatorname{adj}(L)/\det L\).
The actual fundamental parallelogram is \(L([0,1]^2)\),
with its compact angular torus. It differs from the
leading parallelogram by the bounded set \(B_{\mathrm u}([0,1]^2)\).

\item Pass from logarithmic magnitudes to valuations by
\(\mathbf y=-\mathbf x_{\log}\), with inverse
\(\mathbf x_{\log}=-\mathbf y\). The parallelogram
becomes \(-L([0,1]^2)\), with leading matrix
\(rP_0+sH_\infty\). In the inspection coordinates of
\hyperref[iv:k57:part:sector-fans]{the sector fans}, put
\(\mathcal W=s+rc\). Extend its lower strip function by
\(\widetilde f(x+\mathcal W)=\widetilde f(x)+rd\).
It is continuous and piecewise linear, with slopes
\(0,d/c\). For \(\ell(x)=rd\,x/\mathcal W\),
\[
 \ell(x)-f(x)=
 \begin{cases}
 rd\,x/\mathcal W,&0\le x\le s,\\
 ds(\mathcal W-x)/(c\mathcal W),&s\le x\le \mathcal W.
 \end{cases}
 \qquad |\ell(x)-f(x)|\le |d|s/c.
\]
Thus the linear parallelogram meets a bounded number
of vertical strip translates, uniformly in \(r/s\).
A perturbation of size \(K\) changes the horizontal
strip integer by at most \(\lceil K/\mathcal W\rceil+1\).
Since \(\widetilde f\) is Lipschitz with constant
\(|d|/c\), it changes the vertical integer by at most
\(\lceil K(1+|d|/c)/s\rceil+1\).
Shrinking makes \(s\ge1\), so these bounds are uniform.
The finite number of refinement types per period cell
therefore gives one fixed finite collection of adjacent
cone charts covering the quotient.

For a semigroup generator \(u\in\sigma^\vee\cap M\),
the logarithm of its coordinate magnitude is
\(-\langle u,v_\sigma\rangle\) plus a bounded unit term,
where \(v_\sigma\in\sigma\) is the chosen valuation vector.
The first term is nonpositive. There are finitely many
chart types and generators, so their coordinate magnitudes
are uniformly bounded above; their angles lie in compact tori.
Closing those
regions, including the toric faces, gives compact chart
sets over a closed smaller base polydisc. Away from the
three marked points on H, the same argument uses
\(H_\infty\) alone.

\item For the strict B face take
\(|q_B|\le\eta|q_A|\), with \(0<\eta<1\) fixed.
The identity \(q_B-q_A=\epsilon\mathfrak d\) gives
\[
 \frac{(1-\eta)|q_A|}{\sup|\mathfrak d|}
 \le|\epsilon|\le
 \frac{(1+\eta)|q_A|}{\inf|\mathfrak d|}.
\]
Thus \(|\epsilon|\) and \(|q_A|\) are comparable.
In the \(Y\) character the source-period coefficient
is \(\alpha_B=(QP)^a=(q_Au_Qu_P)^a\).
Choose the positive nodal-line metric with its two
endpoint values related by this exact coefficient.
For example, on the ordinary annulus interpolate the
logarithm of its norm by \(-\psi\log|\alpha_B|\),
where \(0\le\psi\le1\) is a fixed cutoff equal to zero
and one at the two ends. In the node frames the endpoint
values match by the actual gluing coefficient
\(\alpha_B\); use the corresponding constant endpoint
metrics on the plumbing charts. This gives a metric
on the nodal normalization with both preimages glued.
Write \(\mathscr C\) for a uniform positive constant,
enlarged when combining the fixed finite chart bounds.
The maximum-to-minimum norm ratio is at most
\(\mathscr C|q_A|^{-a}\), including the bounded units
in those frames.

The source multiplier of \(\mathfrak k_B\) is
\((QP)^{-b}\). On a smaller chart,
\(1\le|(QP)^{-b}|\le|Q|^{-b}\).
Returning its image to \(|Q|\le|Z|\le1\) therefore
uses at most \(b\) source periods. Each reindex changes
the line norm by at most \(\mathscr C|q_A|^{-a}\).
Combining the raw \(N-2\) order, one metric-ratio
factor and these \(b\) reindex factors gives
\begin{equation}\label{iv:k57:eq:IF.28b}
 \|\mathfrak k_B\|\le
 \begin{cases}
 \mathscr C|\lambda_0|\,|\epsilon|^{N-5},&(a,b)=(1,2),\\
 \mathscr C|\lambda_0|\,|\epsilon|^{N-6},&(a,b)=(2,1).
 \end{cases}
\end{equation}
The exponent is \(N-2-a(1+b)\), and \(ab=2\).

At A use \(|q_A|\le\eta|q_B|\). The same identity
compares \(|\epsilon|\) with \(|q_B|\).
The line character is \(V\), with source-period
coefficient \(\alpha_A=P^a\). The endpoint metric
with this gluing has ratio at most
\(\mathscr C|q_B|^{-a}\).
The source multiplier \(P^{-b}\) satisfies
\(|Q|^b\le|P^{-b}|\le1\) on a smaller chart, so at
most \(b\) inverse source periods return its image
to the fundamental annulus. The same exponent
\(N-2-a(1+b)\) gives \eqref{iv:k57:eq:IF.28b} for \(g\).

\item The strict A and B regions are disjoint for
\(\eta<1\). The intervening sector uses the full-rank
H parallelograms. The middle annulus and both node
charts on either strict face use the same endpoint
metric and exact transition coefficient, so their
overlaps introduce no further norm-ratio factor.
Away from H the source/line maps lie in a compact
family and have a common finite norm bound.
At E retain the complete elliptic fundamental annulus,
line holonomy and primitive chain. The common H charts
retain the nonzero images of every face-kernel vector.

\item For \((a,b)=(1,2)\) choose \(N=8\);
the bound tends to zero as \(\epsilon\to0\).
For \((a,b)=(2,1)\) choose \(N=6\) and then
\(|\lambda_0|\) small enough to make the bound
strictly less than one. For an arbitrary admitted cap,
choose a sufficiently large positive multiple \(N=km\)
of its order. The
\hyperref[iv:k57:part:scalar-order]{scalar-order bordism}
compares these positive rescalings.

Write \(\theta<1\) for the uniform contraction bound.
For either contracted kernel \(\mathfrak k\) and
\(\ell\ge0\),
\[
 \|\mathfrak k^\ell v\|\le\theta^\ell\|v\|,
 \qquad \|\mathfrak k^{-\ell}v\|\ge\theta^{-\ell}\|v\|.
\]
Consequently a compact shell with norms between two
positive constants meets only finitely many of its
translates, and no nonzero kernel iterate fixes a point.
At E use the Tate source shell and the primitive chain.
Near H a nonzero kernel direction has nonzero H image,
so its unbounded iterates leave every bounded cone chart.
The full-rank separation controls the closures of
the face shells.

\item A nonzero period cannot stabilize a bounded
full-rank cell. On a rank-one face any stabilizer lies
in the specified kernel, whose contraction has just
excluded such a stabilizer on the nonzero nodal line.
On the finite compact chart covers the equivalence
relation is locally a finite union of the closed
graphs of the retained period maps. The quotient is
therefore Hausdorff, and inverse images of compact
smaller base sets are compact by those covers.
Its A/B boundary charts are the Tate source chain and
Cartier line with the exact kernel maps above; its E
boundary charts are \eqref{iv:k57:eq:IF.26}.
The theta and Cartier maps identify its punctured
parameter part with the prescribed family.

\item For \(N=km\), the E-chain labels form
\(\mathbb Z/N\mathbb Z\). The full-disc logarithm of
\(q_*\) makes a loop around the unselected collision
act identically. Positive continuation around the
separate selected value shifts the labels by \(-nk\),
and the inverse cap cut shifts them by \(+nk\).
Writing a label as \(i+k\ell\), with
\(0\le i<k\) and \(\ell\in\mathbb Z/m\mathbb Z\),
identifies these maps with
\((i,\ell)\mapsto(i,\ell\mp n)\). Their inverses have
the opposite sign. Since \(n=\pm1\), there are
exactly \(k\) cycles of length \(m\).
The
\hyperref[iv:k57:part:collision-collars]{collision collars}
and \hyperref[iv:k57:part:scalar-order]{scalar-order comparison}
give the joining to the selected scalar trace, with
the physical Euler line and normal orientation.
\end{enumerate}

\item \textbf{The changed-origin attachment away from the selected disc.}
\phantomsection\label{iv:k57:part:partial-attachment}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Fix disjoint source-base discs about the collision,
the selected value \(t=t_*(\epsilon)\), and infinity.
For small \(\epsilon\), the collision and cap closures
remain disjoint from the selected disc. Take
\(N=km\), \(k\in\mathbb Z_{>0}\), and \(n\in\{1,-1\}\).
Set \(q_\infty=1/t\) and
\(\upsilon_\infty=1-t_*(\epsilon)q_\infty=q_*q_\infty\).
On the inherited logarithmic cuts put
\begin{equation}\label{iv:k57:eq:IF.29}
 \tau=\frac{\log\epsilon}{2\pi i},\quad
 s_*=\frac{\log q_*}{2\pi i},\quad
 s_\infty=\frac{\log q_\infty}{2\pi i},\quad
 s_h=\frac{\log\upsilon_\infty}{2\pi i},\qquad
 s_h=s_*+s_\infty.
\end{equation}
The height \(q_*\) is a unit on the full collision
bidisc, and \(\upsilon_\infty\) is a unit on the full
small cap polydisc. Choose its logarithm to match
\(\log q_*+\log q_\infty\) at the prescribed reference
overlap. Their difference is an integral multiple of
\(2\pi i\), locally constant; this fixes the displayed
identity on each continued cut. The full reference
integer and its changes of cut are thereby retained.

\item Let \(F_0\) be the complete ordinary-to-cap map
from the source and
\hyperref[iv:k57:part:annular-comparison]{annular comparisons},
including its integral \(d\delta\), norm sign and finite
character. It carries the physical translation \(\delta\).
On the universal parameter cover define
\begin{equation}\label{iv:k57:eq:IF.30}
 F_\tau=T_{nk\tau s_\infty\delta}\circ F_0,\qquad
 R_{\rm ord}=q_*^{nk},\quad
 R_{\rm cap}=\upsilon_\infty^{nk},\qquad
 F_{\tau+1}R_{\rm ord}=R_{\rm cap}F_\tau.
\end{equation}
Here \(T_v\) means addition by \(v\) in the cap-side
physical Lie coordinate. Its reciprocal is \(T_{-v}\);
hence \(F_\tau^{-1}=F_0^{-1}T_{-nk\tau s_\infty\delta}\).
The endpoint coefficients have reciprocals
\(q_*^{-nk}\) and \(\upsilon_\infty^{-nk}\).
The forward square follows from
\(s_*+s_\infty=s_h\), or multiplicatively from
\(q_*^{nk}q_\infty^{nk}=\upsilon_\infty^{nk}\).
Its reverse is
\(F_{\tau+1}^{-1}R_{\rm cap}=R_{\rm ord}F_\tau^{-1}\).

Define
\[
 o_{\rm ord}=nk\tau s_*\delta,\qquad
 o_{\rm cap}=nk\tau s_h\delta,\qquad
 G_{\rm ord}(\zeta)=\zeta-o_{\rm ord},\qquad
 G_{\rm cap}(\zeta')=\zeta'-o_{\rm cap}.
\]
Their inverses add the corresponding origins. In
multiplicative line coordinates, \(G_{\rm ord}\) multiplies
by \(\exp(-2\pi i nk\tau s_*)\), with reciprocal
\(\exp(2\pi i nk\tau s_*)\); the cap formula uses \(s_h\).
The exact conjugation is
\begin{equation}\label{iv:k57:eq:IF.31}
 G_{\rm cap}F_\tau G_{\rm ord}^{-1}=F_0,\qquad
 G_{\rm ord}F_\tau^{-1}G_{\rm cap}^{-1}=F_0^{-1}.
\end{equation}
Indeed \(nk\tau(s_\infty+s_*-s_h)=0\).
Under \(\tau\mapsto\tau+1\), the old ordinary coordinate
has endpoint translation \(nk s_*\delta\), exactly the
change of \(o_{\rm ord}\). Thus
\(\eta=G_{\rm ord}(\zeta)\) has identity parameter deck.
The same computation applies on the cap side, retaining
both full old-coordinate endpoint maps.

\item The origin translations depend only on the source
base and commute with the source periods and line lifts.
The periods in \(\eta\) are therefore exactly
\eqref{iv:k57:eq:IF.15}, with all their unit factors.
Continuation around \(q_A\) or \(q_B\) leaves the full-disc
branch \(s_*\) unchanged. Thus its collision chain has
zero additional source-base continuation.
Construct the
\hyperref[iv:k57:part:sector-fans]{sector fan} and
\hyperref[iv:k57:part:analytic-quotient]{analytic quotient}
in this changed coordinate. The maps \(G_{\rm ord}\)
and \(G_{\rm ord}^{-1}\), on the punctured logarithmic
parameter cover, identify it with the prescribed family;
the endpoint square makes this identification descend.

\item For the finite cap use the commuting
line lifts \(A,B\), with \(A^m=B^n\), as in
\cref{night:P3K.15}. Choose integers \(u,w\) with
\(nu+mw=1\), for example \(u=n,w=0\). Then
\[
 H=A^uB^w,\qquad H^{-1}=B^{-w}A^{-u},\qquad
 H^m=B^{nu+mw}=B,\qquad H^n=A^{nu+mw}=A.
\]
The scalar exponent of \(H\) is
\(N(nu/m+w)=N/m=k\).
With the prescribed scalar-root choice
\(\varrho_0^m=\lambda_0\), write
\(H=\epsilon^k\varrho_0H_0\).
This retains the full source, finite-root and line
character of \(H_0\).

In a Cartier frame write
\(H_0(p,W)=(h_0(p),u_0(p)W)\), where \(u_0\) is its
actual nonvanishing coefficient. The cap chain uses
the changed line coordinate \(W\) and charts
\[
 \mathcal X_j=W\epsilon^{-j},\qquad
 \mathcal Y_j=\epsilon^{j+1}/W,\qquad
 \mathcal X_j\mathcal Y_j=\epsilon.
\]
Their adjacent overlaps and reciprocals are those of
\eqref{iv:k57:eq:IF.26}, with parameter \(\epsilon\).
Put \(\mu(p)=\varrho_0u_0(p)\). The full \(H\) map
from chart \(j\) to chart \(j+k\) is
\[
 (p,\mathcal X_j,\mathcal Y_j)\longmapsto
 (h_0(p),\mu(p)\mathcal X_j,\mu(p)^{-1}\mathcal Y_j).
\]
Its inverse, evaluated at the recovered source point,
is
\[
 (p',X',Y')\longmapsto
 \bigl(h_0^{-1}(p'),\mu(h_0^{-1}(p'))^{-1}X',
                     \mu(h_0^{-1}(p'))Y'\bigr),
\]
with label \(j+k\mapsto j\).
The map \(A=H^n\) has signed shift \(nk\), including
its full source and root arrow.

A nonzero \(H\) iterate changes the central chain index.
On a compact source patch the coefficients of \(H_0\)
and its reciprocal are bounded. For sufficiently small
nonzero \(\epsilon\), its factor \(\epsilon^k\varrho_0\)
gives contracting norm shells. More explicitly, let
\(|\mu_\ell|\le C^\ell\) bound the full coefficient of
the \(\ell\)-fold source/line map, and take
\(|\epsilon|\le\rho<1\) with \(C\rho^k<1\).
Between fixed charts \(i,j\), put \(D=k\ell+i-j\).
The line coordinates satisfy
\[
 X_j'=\mu_\ell\epsilon^D X_i,\qquad
 Y_j'=\mu_\ell^{-1}\epsilon^{-D}Y_i.
\]
Bounds by \(R\) on both compact chart sets and
\(X_iY_i=\epsilon\) imply, for \(D>1\),
\((\rho^{-k}/C)^\ell\le R^2\rho^{i-j-1}\).
This bounds \(\ell\). The reciprocal map gives the
same conclusion for negative iterates; at \(\epsilon=0\)
the central index shift gives it directly.
Thus the action is free and properly discontinuous.
For a fundamental cover, move a nonzero line norm into
\(c|\epsilon|^k\le\|W\|\le1\), using the uniform
positive lower coefficient bound \(c\). On a smaller
disc this is covered by the finitely many chain charts
\(j=0,\ldots,k\), with uniformly bounded coordinates.
Their closures include the central fundamental segment.

\item Positive \(q_\infty\) continuation on the cap
annulus changes \(s_*\) by \(-1\), because the full
cap-unit logarithm has zero continuation. Hence
\(G_{\rm ord}\) acquires the line factor
\(\exp(2\pi i nk\tau)=\epsilon^{nk}\).
Its reciprocal continuation uses \(\epsilon^{-nk}\).
These are the signed \(A\)-chain shift and its inverse,
with the retained \(A_0\) source/line arrow.
The cap endpoint unit acts on each chain chart by
\[
 (\mathcal X_j,\mathcal Y_j)\longmapsto
 (\upsilon_\infty^{nk}\mathcal X_j,
                 \upsilon_\infty^{-nk}\mathcal Y_j),
\]
with the reciprocal map obtained by reversing both
powers. Its exact central value is
\(\upsilon_\infty(0,q_\infty)=1-q_\infty\).

\item On the remaining ordinary source-base charts
outside the selected disc, source and Cartier line
are smooth over the full parameter disc. Use their
full chains and source/line periods. Their angular
overlaps retain the cochains of \(F_0\); the cap cut
has the signed continuation just computed, and the
collision overlap has zero continuation.
Equation \eqref{iv:k57:eq:IF.31} gives the two reciprocal
maps on every ordinary-cap overlap. The period and
origin identities give their cocycle equations on
triple overlaps. Thus the ordinary chains, collision
quotient in \(\eta\), and cap chain glue to the partial
family over the complement of the selected source disc.

\item A maximal regular cone has a primitive lattice
basis \(v_1,\ldots,v_4\). Its dual characters \(z_i\)
identify its semigroup algebra with
\(\mathbb C[z_1,\ldots,z_4]\); explicitly,
\(\chi^u=\prod_i z_i^{\langle u,v_i\rangle}\).
The inverse assigns the dual basis characters to
the \(z_i\). Thus its total chart is smooth.
The protected ordinary and cap node charts have
\(\mathcal X\mathcal Y=\epsilon\); with the smooth
source coordinates they give four total coordinates
by eliminating \(\epsilon\). These charts and the
actual smooth root-source charts are smooth. The
ordinary chain period has the nonzero central shift
\(N\), and the cap period has shift \(k\); together
with the free collision action proved above, their
properly discontinuous quotients are locally biholomorphic
to these charts. Thus the total complex fourfold is smooth.
The projection still has the displayed node equation:
\(d\epsilon=\mathcal Y\,d\mathcal X+\mathcal X\,d\mathcal Y\)
vanishes in the two normal directions at the node.

\item Properness over a closed smaller parameter disc
follows from the compact fundamental covers of the
\hyperref[iv:k57:part:analytic-quotient]{collision quotient},
finitely many node and middle-chain charts on each
ordinary compact source patch, and a finite fundamental
chain segment for \(H\) on the cap.
A finite source-base cover suffices. The gluing maps
are the actual reciprocal maps \eqref{iv:k57:eq:IF.31},
so the images of these finitely many compact chart
sets cover the compact inverse image.
The retained real boundary lies over the boundary
circle of the deleted selected disc.
This is the source-base boundary used in the
\hyperref[iv:k57:part:collision-collars]{collision collars}
and the \hyperref[iv:k57:part:scalar-order]{scalar-order comparison},
with its physical Euler line and normal orientation.
\end{enumerate}

\Needspace{6\baselineskip}
\item \textbf{Local fixed strata and their normal-link values.}
\phantomsection\label{iv:k57:part:local-fixed-data}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item The relative integral construction gives refinements with
the following numbers of maximal-cone orbits:
\[
 \begin{array}{c|rrr}
 (a,b,N)&A&B&E\\ \hline
 (1,2,8)&1838&1838&1818\\
 (2,1,6)&1748&1768&2021.
 \end{array}
\]
Every ordered cone matrix \(C\) has determinant \(+1\).
Its coordinate characters are the rows of \(C^{-1}\), and
its physical weights are \(C^{-1}(0,1,0,0)^{\mathsf T}\).
The nonzero-weight coordinates vanish on its fixed stratum.
Identifying the resulting minimal faces by their full period
maps and vertex permutations gives each fixed component once.
On the protected A face the span is
\(\langle(1,0,0,0),(0,0,1,0)\rangle\); on the protected B face
it is \(\langle(1,-a,0,0),(0,0,1,0)\rangle\).
Neither span contains \(\delta=(0,1,0,0)\), which proves the
absence of fixed components in their open protected boundaries.

\item Retain the original complex normal-circle orientation.
The compact-interior and H contributions use the
\hyperref[iv:k57:part:normal-link]{normal-link formula and three-point degree calculation}.
Here are the complete H coefficients. Put
\[
 w=q_B/q_A,\qquad
 u_\epsilon=(q_A-q_B)/\epsilon=-\mathfrak d(\epsilon),
 \qquad \epsilon=q_A(1-w)/u_\epsilon .
\]
The unit \(u_\epsilon\) extends and is nonzero.
Substitution in \eqref{iv:k57:eq:IF.15} gives
\[
\begin{split}
 h(Z,V)&=(q_A^2w u_Q Z,\ q_A^{-a}w^{-a}u_P^a V),\\
 g(Z,V)&=(q_A^bw^b u_P^{-b}Z,\
       q_A^{N-2}w^{-2}(1-w)^N U_g V),\\
 U_g&=2(-1)^{b+1}\lambda_0q_*u_\epsilon^{-N}u_X^{-2}.
\end{split}
\]
Their inverse arrows have the reciprocal source and line
coefficients in the period-translated target charts. In particular
the normal-order matrix is exactly \(H_\infty\).
Every factor \(u_Q,u_P,u_X,u_\epsilon,q_*\) is pulled back from
the original collision bidisc. The exceptional curve H maps to
its origin, so their restrictions to H are their nonzero central
values. Thus, after its \(q_A\) powers are separated, the H
periods retain the constants
\(u_Q(0),u_P(0)^a,u_P(0)^{-b},U_g(0)\), and their respective
nonconstant factors are
\[
 (w,w^{-a}),\qquad (w^b,w^{-2}(1-w)^N).
\]
These are the coefficients whose orders at \(w=0,1,\infty\)
enter the three-point normal-degree calculation. A retained
nonzero constant has order zero at each of those points.

\item Applying that calculation component by component gives
\begin{equation}\label{iv:k57:eq:IF.32}
 \begin{array}{c|rrr}
 (a,b,N)&\text{compact interior}&H&\text{sum}\\ \hline
 (1,2,8)&9333/16&-9301/16&2\\
 (2,1,6)&739&-734&5 .
 \end{array}
\end{equation}
The interior sums use the two auxiliary cocharacters
\((1,4,16,64)\) and \((1,5,25,125)\), with every chart unwrapped
by its actual period. On H use \((1,2,0,0)\) and \((1,3,0,0)\),
with the complete three-point normal degrees above. The two
evaluations agree separately on each component. For every H
surface the tangent Euler number \(c_2\), canonical square
\(c_1^2\), signature \((c_1^2-2c_2)/3\), and holomorphic
Euler number \((c_1^2+c_2)/12\) have their integral values.

\item Each E fixed surface retains its local \(I_2\) cycle,
with intersection matrix
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\).
The unwrapped cone characters give divisor zero on both
components for the relative determinant marking
\(Z^aV^2/\xi_E^{2j+1}\). In particular its normal-root difference
has relative self-intersection zero in the local residue formula.

The tangent marking is \(\Omega=d\log Z\wedge dt\).
The exact source-period change adds
\(d\log Q(t)\wedge dt=0\), so it descends.
Write \(Q=t^2u(t)\) near this cycle, retaining the nonzero unit.
On its successive source-node charts use
\[
 x=Z/t^i,\qquad y=t^{i+1}/Z,\qquad t=xy.
\]
On the punctured chart the inverse is \(t=xy,\ Z=t^ix\);
the relation supplies its smooth extension across the node.
Changing \(i\) by two uses the full source period \(Q\), hence
the corresponding factor \(u(t)\) and its reciprocal are retained.
Direct substitution gives
\[
 d\log Z\wedge dt
   =(d\log x+i\,d\log t)\wedge d(xy)=dx\wedge dy .
\]
The descended vertical vector is
\(W=x\partial_x-y\partial_y\). It has one simple complex zero
at each of the two nodes: the derivative there is
\(\operatorname{diag}(1,-1)\), of positive real determinant.
Choose the boundary complement \(H_\partial\) with
\(\Omega(W,H_\partial)=1\). This determinant marking gives
relative \(c_1=0\), while the two zeros give relative \(c_2=2\).
Consequently
\(p_1=c_1^2-2c_2=-4\), and the local normal-link residue is
\(-4/24=-1/6\) per E surface. The boundary frames stay fixed.
The \hyperref[iv:k57:part:collision-doubles]{collision doubles}
and the \hyperref[iv:k57:part:stokes]{oriented Stokes calculation}
use precisely these local markings to assemble the
completed-family contribution.
\end{enumerate}

\item \textbf{Annular comparison of the full source families.}
\phantomsection\label{iv:k57:part:annular-comparison}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Fix the integer root-scalar winding \(j\), and take
\[
 r(\epsilon)=\epsilon^j u(\epsilon)r_0,\qquad \lambda=r^m,
\]
where \(u\) is the prescribed nonzero unit with an extending
logarithm. All comparisons below are over a sufficiently small
punctured \(\epsilon\)-annulus carrying this actual scalar path.
The root cut, norm sign, finite character, and annular integer
\(d\delta\) remain the prescribed ones.

\item The source map \(I_\epsilon\) in
\eqref{iv:k57:eq:IF.1} and its canonical divisor-line map
carry the complete ordinary suspension by
\eqref{iv:k57:eq:IF.6} and~\eqref{iv:k57:eq:IF.7}.
More explicitly, let \(f_i^v,f_i^\epsilon\) be the local
equations of the corresponding Cartier divisors. In their
regular frames the arrow and inverse are
\[
 (p,w_i)\longmapsto
 \left(I_\epsilon p,
 \frac{f_i^\epsilon(I_\epsilon p)}{f_i^v(p)}w_i\right),
 \qquad
 (p',w_i')\longmapsto
 \left(I_\epsilon^{-1}p',
 \frac{f_i^v(I_\epsilon^{-1}p')}{f_i^\epsilon(p')}w_i'\right).
\]
The ratios extend as units in these paired frames because
\(I_\epsilon\) carries the Cartier divisors and their canonical
meromorphic sections. These arrows include both Cartier factors
of the degree-two point-line/tensor-line presentation.

The selected Tate parameters \(Q,P\) agree under this map.
The heights satisfy
\(q_{\rm old}=\epsilon^{-4}q_*\). For a chart character
\(Z^\alpha V^\beta q_{\rm old}^{\gamma}\), the base-height
change is multiplication by \(\epsilon^{-4\gamma}\);
the inverse uses \(\epsilon^{4\gamma}\). These are
nonvanishing holomorphic coefficients on the stated annulus.
They induce the identity on the chart's character lattice,
preserve its periodic fan and physical \(\delta\), and retain
the height factor's winding.

\item On each simply connected parameter chart use the
root arrows and reciprocals in
\eqref{iv:k57:eq:IF.8} and~\eqref{iv:k57:eq:IF.9}. They carry the marked
source section, resolution ideals and corrected Cartier line.
Write the normalized finite source/line arrow as \(A=LD\),
where \(L\) covers \(-nR\).
Its central commutator character is one. In the good branch
\(R=O\) centrally and \(L\) is a scalar line map. In the reduced
branch the corrected root line is \(\mathcal O([2G']-[O])\).
The doubling formula gives \(2G'=O\) in the smooth locus of
the central reduced \(III\) fibre. Its canonical divisor section
therefore has divisor zero there and supplies the line
trivialization \(1\mapsto s_{[2G']-[O]}\), with inverse division
by that nonvanishing section. Its line multipliers are holomorphic
units on a compact connected reduced curve and are constants.
The source maps commute because \(D\) fixes \(R\); hence these
constant line multipliers commute too.

The finite-unit conjugation in
\hyperref[iv:k49:part:fourth-translation]{the fourth-translation construction} of \cref{night:P3K.49}
is explicit. In its input-scalar convention write
\(A'=\beta A\), with
\(\prod_{\ell=0}^{m-1}\beta(D^\ell z)=1\).
After matching the central character choose \(g=\log\beta\)
with central value zero, and put
\[
 f(z)=-\frac1m\sum_{\ell=0}^{m-1}\ell\,g(D^\ell z).
\]
The norm and central value give
\(\sum_\ell g(D^\ell z)=0\); reindexing gives
\(f(Dz)-f(z)=-g(z)\). Thus multiplication by \(e^f\)
conjugates \(A'\) to \(A\), since its resulting coefficient is
\(e^{f(Dz)}\beta(z)e^{-f(z)}=1\).
Multiplication by \(e^{-f}\) is the inverse. Retaining this
conjugation and the invariant norm normalization gives
\[
 DLD^{-1}=L,\qquad A^4D^{-4}=L^4.
\]
The source translation of \(L^4\) specializes to zero in
both branches. Let \(c_*\) be its central scalar.
On a small parameter chart the full logarithm is
\(\log c_*+\log(c_*^{-1}L^4)\), with the second term the
small extending logarithm and the first a chosen scalar
logarithm. Exponentiating recovers the full \(L^4\).
Its difference from four times the annular logarithm of
\(L\) carries the full period of \eqref{iv:k57:eq:IF.10},
including the source vector \(-n(2\omega_1+2\omega_2)\),
the Cartier factors, and the prescribed integral lift.

\item At a reference \(\epsilon_*\), transport the entire
old ordinary-to-cap map through these source, root and
Cartier arrows. Include \(d\delta\), the chosen root cut,
signed norm and finite character, and call the resulting
reference map \(F^*\).
On a fixed new cap annulus the source and root families
extend smoothly through \(\epsilon=0\).
Choosing a root sheet identifies the ordinary line quotient
with the cap quotient. Indeed a word \(A^hB^\ell\)
fixes that sheet exactly when \(h=mk\), and then
\[
 A^{mk}B^\ell=B^{nk+\ell}.
\]
The map from the chosen-sheet line quotient to the cap quotient
is induced by inclusion. Its inverse moves a representative
to that sheet by the corresponding power of \(A^{-1}\)
and takes its \(B\)-orbit. A second such choice differs by
\(A^{mk}B^\ell\), which is the displayed \(B\)-power,
so this inverse is well defined. On sheet overlaps the full
\(A\)-power and its reciprocal are the transition maps.

\item On two angular source-base charts correct the local
maps at \(\epsilon_*\) to \(F^*\). Extend the correcting
translation in the source dualizing and physical Lie frames,
and denote the resulting local maps by \(E_i\).
Their overlap translations have Lie logarithms
\(\ell_{ij}\) equal to zero at \(\epsilon_*\).
Lift along the simply connected \(\epsilon\)-disc through
the exponential covering of the smooth torus family.
Uniqueness gives holomorphic dependence on the source-base
coordinate. Every ordinary and finite-group discrepancy
is an integral period, zero at the reference, and therefore
zero throughout this disc.

With the convention
\(E_i=\exp(\ell_{ij})E_j\), the fixed-contour Cauchy splitting
in the source-base variable gives
\(\ell_{ij}=b_i-b_j\), with \(b_i|_{\epsilon_*}=0\).
The maps
\[
 F_0|_i=\exp(-b_i)E_i,\qquad
 F_0^{-1}|_i=E_i^{-1}\exp(b_i)
\]
agree on overlaps in both directions. They are holomorphic in
\(\epsilon\), equal \(F^*\) at the reference, and retain its
annular integer and doubled reduced period. This is
\hyperref[iv:k49:part:annular-marking]{the annular-marking construction} of \cref{night:P3K.49}
applied to the displayed source and root maps.

\item Compare the completed families on a simply connected
parameter chart. Their total ordinary, root and cusp integral
two-cocycles agree at the reference. Their discrepancies are
continuous integral-period sections, so this equality holds
throughout the chart. Remove a reduced component translation
by its actual suspension power \(B^\ell\), retaining
\(B^{-\ell}\) as inverse. The remaining Lie bundle has
\[
 0\longrightarrow\mathcal O\delta\longrightarrow V
       \longrightarrow\mathcal O(-1)\longrightarrow0,
\]
with the source dualizing vector and physical \(\delta\)
as its relative frames.

The solution operator for this extension and its cocycles
can be written on two source-base charts. For
\(d\in\{-1,0,1\}\) use \(e_\infty=q^de_0\), and write
\(a(q)=\sum_{\ell\in\mathbb Z}a_\ell q^\ell\), with
coefficients given by integrals on a fixed circle. Put
\[
 a_0(q)=\sum_{\ell\ge0}a_\ell q^\ell,\qquad
 a_\infty(w)=-\sum_{\ell<0}a_\ell w^{d-\ell}.
\]
Then \(a=a_0-q^da_\infty(1/q)\); the latter series has
nonnegative exponents and converges on its chart.
The degree-one operator splits the extension, and the
degree-zero and degree-minus-one operators solve its two
component cocycles. Fixed contours preserve holomorphic
parameter dependence. For a finite-group cocycle
\(b_{gh}=b_g+g b_h\), put
\(\bar b=|\Gamma|^{-1}\sum_hb_h\).
Reindexing gives \(b_g=\bar b-g\bar b\), so averaging
solves the finite terms while retaining their full characters.
Exponentiating the solved cochains, with the negative
cochains as inverses, gives the local family isomorphisms
on the specified ordinary, cusp and resolved root charts.
The full integral cocycle, including its line periods, has
already been matched before these exponentials are taken.

\item The ratio of two such maps on overlapping parameter
charts is a global extending translation.
Under the transported
\hyperref[iv:k49:part:scalar-factorization]{global endpoint computation} of \cref{night:P3K.49},
an endpoint has the form \(h(t)U_G^{r_G}\).
Its valuation equations and divisor degree give
\(r_G=b\ell_{\rm deck}\).
Writing \(\rho=B_0^{-1}/U_G^b\), the functions
\(h\) and \(\rho^{\ell_{\rm deck}}\) have the same divisor,
so their ratio is a nonzero scalar \(c\).
The endpoint is \(cB_0^{-\ell_{\rm deck}}\), acting on the
suspension quotient as the physical scalar
\(c\lambda^{\ell_{\rm deck}}\). Evaluation at a fixed
ordinary origin gives its holomorphic parameter dependence.
Conversely scalar multiplication extends, with reciprocal
multiplication as inverse, on every chart. Equality with a
suspension power would force an integer multiple of the
infinite-order \(bG\) to vanish; that integer is zero and
the scalar is one. This proves the full faithful identification
with physical \(\mathcal O^*\), including the finite endpoints.

Write the ratio as \(I_+=c(\epsilon)I_-\) on two angular
parameter charts. On each overlap component choose a logarithm
\(\ell\) of \(c\), choose \(\chi_++\chi_-=1\), and put
\[
 b_+=\chi_-\ell,\qquad b_-=-\chi_+\ell.
\]
Their common \(\bar\partial\) is \(f\,d\bar\epsilon\).
Multiply its coefficient by a cutoff supported in a larger
annulus and equal to one near the loop. On the smaller annulus,
\[
 v(\epsilon)=\frac1\pi\int_{\mathbb C}
              \frac{\widetilde f(w)}{\epsilon-w}\,dA(w),
 \qquad h_\pm=\exp(b_\pm-v)
\]
satisfy \(\bar\partial v=f\,d\bar\epsilon\) and
\(h_+/h_-=c\). Therefore \(h_\pm^{-1}I_\pm\) glue,
with inverse maps \(I_\pm^{-1}h_\pm\). Both overlap
components and the full scalar winding enter this construction.

\item Before this last factorization, the ordinary forward
decks have the explicit ratio
\[
 q_{\rm old}^{nj}/q_*^{nj}=\epsilon^{-4nj}.
\]
On the logarithmic parameter cover put
\(\tau=\log\epsilon/(2\pi i)\), and retain
\begin{equation}\label{iv:k57:eq:IF.33}
 c_0(\tau)=\exp\{2\pi i\,2nj\,\tau(\tau-1)\},\qquad
 \frac{c_0(\tau+1)}{c_0(\tau)}=\epsilon^{4nj}.
\end{equation}
The last identity follows from
\((\tau+1)\tau-\tau(\tau-1)=2\tau\).
Multiplication by \(c_0^{-1}\) is its inverse.
The product of the old-to-new deck ratio and this cochain
ratio is one. This is the forward parameter-deck square;
its reverse uses the two reciprocal factors.
The root endpoint \(D^{-4}\), inverse \(D^4\), and the
full signed line-period cochain remain in the same square.

\item The resulting source and Cartier coordinate maps,
extending translations and physical scalars have their
displayed reciprocal arrows. They give a holomorphic
\(\delta\)-equivariant family isomorphism on the parameter
annulus, carrying the actual line, fan, complex normal circle
and full closing maps. Each nonzero complex normal coefficient
has positive real determinant, and the parameter is the same
\(\epsilon\). Transporting a connection through this map
therefore identifies the physical returns by conjugacy at
the reference fibre, with the original loop orientation.

\item For the old global root scalar
\(r=\epsilon^{-2k}(1-\epsilon^2)^k r_0\), one has \(j=-2k\).
Its cochain in \eqref{iv:k57:eq:IF.33} is
\(\exp\{-2\pi i\,4nk\,\tau(\tau-1)\}\), and its one-step
ratio is \(\epsilon^{-8nk}\).
Let \(L(\epsilon)\) be the extending logarithm of
\((1-\epsilon^2)^k\). Its explicit unit homotopy is
\[
 u_\nu(\epsilon)=
 \exp\{L(\epsilon_*)+\nu(L(\epsilon)-L(\epsilon_*))\},
 \qquad 0\le\nu\le1 .
\]
For \(r_\nu=\epsilon^{-2k}u_\nu r_0\), the full actions
are \(r_\nu^nA_0\) and \(r_\nu^mB_0\), with inverses
\(A_0^{-1}r_\nu^{-n}\) and \(B_0^{-1}r_\nu^{-m}\).
They retain \(A_0^m=B_0^n\), the norm, finite character
and reference data along the homotopy.
The local rescaling \(r=\epsilon^{k_\infty}r_\infty\)
has \(j=k_\infty\). Thus the root-winding difference of
these explicitly specified paths is \(-2k-k_\infty\),
as in \cref{iv:k58:eq:RG.11}.
\end{enumerate}

\item \textbf{The collision fillings and their boundary transport.}
\phantomsection\label{iv:k57:part:collision-collars}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Choose a small closed source-base disc \(U\) about \(t=0\),
disjoint from the selected value and the cap. Choose its boundary
annulus outside both moving critical values for the full small
source-parameter disc. Fix \(\epsilon_*\ne0\).
Let \(S_\eta\) denote the minimal source over \(U\), including
the marked small resolution at \(\eta=0\), and retain its
Cartier line \(M_a=\mathcal O([aG]-[O])\), \(a=1,2\).
The parameter \(\eta\) will vary the source; \(\epsilon\)
will remain the degeneration coordinate.

\item Use the positive scalar order \(N\) and small
\(\lambda_0\ne0\) of the
\hyperref[iv:k57:part:analytic-quotient]{analytic quotient}.
The collision filling \(W_{\rm c}(N)\) is the
\hyperref[iv:k57:part:partial-attachment]{partial family}
restricted over \(U\), with
\(\lambda=\epsilon^N\lambda_0\).
Its regular total charts are smooth, its full periods are
\eqref{iv:k57:eq:IF.15}, and its physical circle is \(\delta\).
The protected boundary is the primitive source-line/parameter
chain. Its central fibre is the zero set of the displayed
function \(\epsilon\) on those smooth total charts.

\item The reference filling \(W_{\rm r}(N)\) has source
\(S_{\epsilon_*}\), its actual line \(M_a\), and the same
scalar \(\epsilon^N\lambda_0\). The selected linearization
zero is outside \(U\), so the full unscaled suspension
\(B_0\) is an invertible source/Cartier-line arrow over
all of \(U\), including both ordinary \(I_1\) fibres.
In paired regular frames write
\[
 B_0(p,V)=(b_0p,c(p)V),\qquad
 B_0^{-1}(p',V')=
 (b_0^{-1}p',c(b_0^{-1}p')^{-1}V').
\]
Here \(c\) is the complete nonzero Cartier coefficient.
Put \(\mu(p)=\lambda_0c(p)\) and use the chain charts
\begin{equation}\label{iv:k57:eq:IE.1}
 X_j=V\epsilon^{-j},\qquad
 Y_j=\epsilon^{j+1}/V,\qquad X_jY_j=\epsilon,
 \qquad j\in\mathbb Z.
\end{equation}
On their torus the reciprocal equations are
\(V=\epsilon^jX_j=\epsilon^{j+1}/Y_j\);
the smooth total node charts are specified by \(X_jY_j=\epsilon\).
The full suspension and inverse are
\[
\begin{split}
 (p,X_j,Y_j)&\longmapsto
 (b_0p,\mu(p)X_j,\mu(p)^{-1}Y_j)_{j+N},\\
 (p',X'_{j+N},Y'_{j+N})&\longmapsto
 (b_0^{-1}p',\mu(b_0^{-1}p')^{-1}X'_{j+N},
              \mu(b_0^{-1}p')Y'_{j+N})_j .
\end{split}
\]
Both preserve the exact product \(\epsilon\).

A Hermitian metric on the actual line over the compact source
patch bounds the norm of \(B_0\) and its inverse.
Shrink the parameter disc so that multiplication by
\(\epsilon^N\lambda_0\) makes the forward line norm strictly
contracting. Positive iterates contract geometrically and
negative iterates expand geometrically. On the central chain
a nonzero iterate shifts \(j\) by a nonzero multiple of \(N\).
These two facts prove freeness and proper discontinuity,
including compact sets meeting the central chain, by the
same node-chart estimate as in the
\hyperref[iv:k57:part:partial-attachment]{cap-chain construction}.
A fundamental norm shell is covered by a segment of \(N\)
node/middle charts and their endpoint overlaps.
Eliminating \(\epsilon\) from each node equation proves
smoothness of the total reference fourfold.
Its fixed surfaces are exactly \(X_j=Y_j=0\), one for
each \(j\bmod N\). Indeed physical multiplication is
\[
 (X_j,Y_j)\longmapsto(zX_j,z^{-1}Y_j),\qquad z\in S^1,
\]
so their normal weights are \(+1,-1\).

\item On the source-base boundary annulus, the source,
Cartier line, translation and full line lift are holomorphic
over the whole \(\eta\)-disc. Use the changed-origin
physical coordinate of the
\hyperref[iv:k57:part:partial-attachment]{origin construction}
for the chain. Its parameter deck is the identity in that
coordinate. Moreover \(q_*\) is a nonzero unit on
\(U\) times the source-parameter disc, so it has a logarithm
there; its source-base continuation around \(\partial U\)
is zero. The full origin arrow and its reciprocal
remain the identification with the punctured original family.

\item To construct the boundary transport put
\[
 \eta_s=(1-s)\epsilon+s\epsilon_*,\qquad 0\le s\le1,
\]
while keeping \(\epsilon\) and \(\epsilon^N\lambda_0\)
fixed. The chosen boundary source fibres stay smooth.
Their actual Cartier lines and suspension maps continue
through the same source expressions. In a local source
chart lift \(\partial_s\), keep the boundary source-base
coordinate fixed, and keep \(X,Y\) fixed in its actual
line frame. Then \(ds=1\), \(d\epsilon=0\), and
\(d(XY)=0\).

The derivative in a second frame is explicit. A complete
frame change is
\[
 X'=uX,\qquad Y'=u^{-1}Y,\qquad
 X=u^{-1}X',\quad Y=uY',
\]
where \(u\) is the nonvanishing transition function evaluated
at the actual source point. For the local lifted field \(L\),
\[
 L(X')=L(\log u)X',\qquad
 L(Y')=-L(\log u)Y'.
\]
Thus it preserves \(X'Y'=\epsilon\), retains the full
frame derivative, and extends through the node.
The same formula applies to the complete suspension
coefficient in the period-translated quotient chart.
All local lifts are therefore vector fields on the actual
quotient chart cover, with the prescribed base derivatives.

\item Choose a finite partition of unity on the compact
quotient collar, equal to its prescribed boundary partition,
and combine these lifts. Average over the physical circle.
The resulting field still satisfies \(ds=1\),
\(d\epsilon=0\), and zero derivative of the source-base
boundary coordinate; these conditions are affine and are
preserved by the averaging. It is tangent to all remaining
collar boundary faces. The compact fundamental cover gives
a complete flow for \(0\le s\le1\).
Its time-one map and inverse are
\begin{equation}\label{iv:k57:eq:IE.2}
 \Psi=\operatorname{Fl}_{0\to1}(L):
 \partial_UW_{\rm c}(N)\longrightarrow\partial_UW_{\rm r}(N),
 \qquad \Psi^{-1}=\operatorname{Fl}_{1\to0}(L).
\end{equation}
Uniqueness of the ordinary differential equation proves both
compositions equal the identity. Circle invariance gives
\(\Psi(zp)=z\Psi(p)\), with the positive physical action.
The flow retains the full line units and transported
\(j\bmod N\) labels. At a fixed patch write the first normal
part of the combined field as
\(\kappa_sX\partial_X-\kappa_sY\partial_Y\).
The coefficient \(\kappa_s\) is the partition-weighted and
averaged coefficient of the actual local frame lifts.
Under the above frame change it becomes
\(\kappa_s+L(\log u)\), exactly as the derivative equations give.
Thus its normal differential has coefficients
\(\gamma,\gamma^{-1}\), where
\(\gamma=\exp\int_0^1\kappa_s(p(s))\,ds\), with the
actual transition factors included when \(p(s)\) changes charts.
Its inverse is the reciprocal differential at the recovered point.

\item Glue \(W_{\rm c}(N)\) to the oppositely oriented
reference filling by \(\Psi\). On signed collars the gluing
arrow and inverse are
\[
 (p,\rho)\longmapsto(\Psi(p),-\rho),\qquad
 (p',\rho')\longmapsto(\Psi^{-1}(p'),-\rho').
\]
The flow preserves the source-base boundary orientation;
the reference orientation and collar reflection give the
oriented gluing. After equivariant rounding of the common
corners, \(W_{\rm rel}(N)\) is a compact smooth oriented
eight-manifold with its physical circle action.
Its outer boundary is the closed relative mapping-torus
piece. The free physical-circle quotient of that boundary is
the six-manifold
\[
 Q_{\rm rel}(N)=
       \bigl(\partial_{\rm out}W_{\rm rel}(N)\bigr)/S^1_\delta .
\]
On an invariant outer collar the quotient map and its inverse
are
\[
 [(p,\rho)]\longmapsto([p],\rho),\qquad
 ([p],\rho)\longmapsto[(p,\rho)] .
\]
Give \(Q_{\rm rel}(N)\) the boundary orientation of this
quotient collar. In the notation of
\eqref{iv:k57:eq:IE.11}, quotienting first gives
\(\operatorname{or}(Y)\wedge d\rho\wedge d\theta\);
contraction by the outward vector crosses five fibre
directions and gives
\(-\operatorname{or}(Y)\wedge d\theta\).

The fixed set of \(W_{\rm rel}(N)\) consists of the compact
interior and H components of \(W_{\rm c}\), and \(N\) closed
doubles of its E patches with the opposite reference patches.
Their normal bundles are glued by the full differential
\(D\Psi\), with inverse \(D\Psi^{-1}\).
\end{enumerate}

\item \textbf{Exterior transport and cancellation at the selected cusp.}
\phantomsection\label{iv:k57:part:exterior-cancellation}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item First retain the full product domain for the local
boundary transport. Over a punctured source-parameter
annulus and a small contracting scalar annulus the
ordinary suspension over \(U\) is
\[
 B_\lambda(\eta)=
 2(-1)^{b+1}\lambda q_*(\eta)V_a(\eta)^b .
\]
There is no finite cap in this local family. Its source-base
boundary family extends over the full source-parameter disc.
Construct the boundary lifts with the extra condition
\(d\lambda=0\). On the outer loop graph
\(\lambda=\epsilon^N\lambda_0\), choose the lift to equal
the restriction of the field defining \(\Psi\).
This prescription extends to a neighbourhood of the graph:
use local parameter-product charts and extend its coefficient
functions in the transverse scalar direction. A partition of
unity extends it to the compact boundary-family cover.
All lifts have \(ds=1\), fixed degeneration coordinate and
\(d\lambda=0\); these affine conditions and the prescribed
graph restriction are retained by the partition and circle
averaging. Denote the resulting full-product transport by
\(\Psi(\epsilon;\lambda)\). It restricts to \(\Psi\) on that
graph, with the same reverse flow as inverse.

\item Perform the completed exterior comparison at the
theorem's fixed sufficiently small scalar \(\lambda_{\rm c}\).
Use \(\Psi_0=\Psi(\epsilon;\lambda_{\rm c})\) on \(\partial U\).
Let \(Q_{\rm rel}(0)\) be the physical-circle quotient
of the closed relative mapping-torus piece of the fixed-scalar
source loop and its fixed-source reference, glued by
\(\Psi_0\), with the same quotient-boundary orientation.
Choose its prescribed constant root \(r_{\rm c}\), with
\(r_{\rm c}^m=\lambda_{\rm c}\). The full finite-cap
arrows and inverses along the source deformation are
\[
\begin{aligned}
 A_{\rm c}(\eta_s)&=r_{\rm c}^{\,n}A_0(\eta_s),&
 A_{\rm c}(\eta_s)^{-1}&=A_0(\eta_s)^{-1}r_{\rm c}^{-n},\\
 B_{\rm c}(\eta_s)&=r_{\rm c}^{\,m}B_0(\eta_s),&
 B_{\rm c}(\eta_s)^{-1}&=B_0(\eta_s)^{-1}r_{\rm c}^{-m}.
\end{aligned}
\]
Their norm is \(A_{\rm c}^m=B_{\rm c}^n\).
The scalar root is constant, and the full source-root
coefficients extend on the source-parameter disc, so this
family is single valued with its prescribed finite character.
In the local scalar-loop product the order \(N\) ranges
independently over positive integers. The collision fillings
use the analytic bounds specified above.

Retain its division section, finite character, signed norm
lift and full annular integral cochain from the
\hyperref[iv:k57:part:root-endpoint]{root construction}
and \hyperref[iv:k57:part:partial-attachment]{partial attachment}.
On the selected \(I_1\) collar the normalization is
\eqref{iv:k57:eq:IF.2}. The Tate, Picard and Hom units
in \eqref{iv:k57:eq:IF.3}, \eqref{iv:k57:eq:IF.4}
and \eqref{iv:k57:eq:IF.5} have their full-disc logarithms.
Their source-parameter winding is zero, and their actual
Cox products continue through \(\eta_s\) with the
fixed scalar \(\lambda_{\rm c}\) and physical circle.

\item Use the actual Cox charts for this family of selected
neighbourhoods. Their unit frame changes include the full
source and line coefficients. Write such a complete triple as
\((f_1,f_2,f_3)\), with \(f_1f_2f_3=1\) in the
source-base coordinate \(q=ZAB\). The two chart maps are
\[
 (Z,A,B)\longmapsto(f_1Z,f_2A,f_3B),\qquad
 (Z',A',B')\longmapsto
 (f_1^{-1}Z',f_1f_2A',f_1f_3B'),
\]
where \((Z',A',B')=(Z^{-1},ZA,ZB)\).
Their inverses use the reciprocal triples, evaluated at
the same recovered \(q\) and source parameter.
Substitution proves both overlap squares and preservation
of \(q\), including zero normal coordinates.
The full coefficient derivative is
\(d(f_i x_i)=f_i\,dx_i+x_i\,df_i\), with inverse
\(dx_i=f_i^{-1}d(f_ix_i)-x_if_i^{-1}df_i\).
These are the unit changes of
\cref{iv:k27:eq:full-normal-map}, with the literal dictionary
\((\zeta,c_0,c_1)=(Z,A,B)\); all their source and line units
are retained.

Lift \(\partial_s\) in these actual family charts while
keeping the degeneration coordinate fixed. On overlaps use
the displayed full frame derivatives. Combine the local
lifts by a partition constant in the normal directions at
the zero section, then average over the physical circle.
Its first normal part is complex linear on each of the two
weight lines and contains the complete continued unit
derivatives. It extends through the source-parameter disc.
The flow and its reverse transport the target normal metric
and Hopf chart by this differential and its inverse.
Consequently the induced normal-sphere isotopy carries the
actual Hopf line, positive physical orbit and prescribed
normal framing. Its associated-line map is
\([p,z]\mapsto[\widetilde\Phi_s(p),z]\), with inverse
\([p',z]\mapsto[\widetilde\Phi_s^{-1}(p'),z]\);
equivariance makes both maps well defined.

\item On the outer parameter circle the completed threefolds
are smooth and proper. Prescribe the preceding Cox-chart lift
near the selected fixed sphere and the field defining
\(\Psi_0\) near \(\partial U\). These collars are disjoint.
Extend their lifts of \(\partial_s\) to the remaining
quotient charts by a partition of unity, keeping the
prescribed fields on smaller collars, and average over
the physical circle and every finite cap group.
The field has \(d\epsilon=0\), is complete on the compact
family, and agrees with the prescribed fields on both collars.
Its flow gives the exterior diffeomorphism and its reverse
flow gives the inverse. On \(\partial U\) it is exactly
\(\Psi_0\); on the selected tube it has the complete
Cox and Hopf transport just specified.

\item Remove the identified product tubes of the selected
fixed-sphere traces. In their transported frames the
boundary isotopy is a smooth family \(\Phi_s\) of
diffeomorphisms of \(S^2\times S^2\), with
\(\Phi_0=\operatorname{id}\), depending on the unchanged
outer parameter. It has the positive-circle lift
\(\widetilde\Phi_s\) used above.

The extension over the conifold replacement
\(D^3\times S^2\) is explicit. Let \(\chi(r)\) be smooth,
zero near \(r=0\) and one near \(r=1\). For \(r>0\),
\(p\in S^2\) and \(v\in S^2\), set
\[
 \widehat\Phi_s(rp,v)=
 \bigl(r\,\operatorname{pr}_1\Phi_{s\chi(r)}(p,v),
          \operatorname{pr}_2\Phi_{s\chi(r)}(p,v)\bigr).
\]
It is the identity near \(r=0\). Its inverse uses
\(\Phi_{s\chi(r)}^{-1}\) at the same \(r\), so both maps
are smooth at the centre and agree with \(\Phi_s\) and
its inverse on the outer collar. The lifted isotopy gives
the same extension of the Hopf line by this radial formula.
It keeps the transported meridian and is an isotopy from
the identity, hence preserves the stated orientation.

Use this same replacement on both sides of the exterior
transport. The complete flow and the displayed cap extension
identify the remaining exterior bordism with a product,
with its actual line and tangent framing. Therefore the
difference of the completed fixed-scalar Jin six-manifolds
is \(Q_{\rm rel}(0)\), with the parameter sign in the
\hyperref[iv:k57:part:stokes]{outer-boundary orientation calculation}.
The \hyperref[iv:k57:part:scalar-order]{scalar-order
pair-of-pants bordism} is entirely in the displayed local
source/scalar product. Its fixed-source scalar-loop boundary
cancels the identical reference boundary, so it joins
\(Q_{\rm rel}(0)\) to
\(Q_{\rm rel}(N)=
  (\partial_{\rm out}W_{\rm rel}(N))/S^1_\delta\),
carrying the actual Euler line and tangent bundle.
This gives the characteristic comparison for every local
order used above. The cap extension just constructed concerns
the smooth completed fixed-scalar outer families and their
specified selected tubes.
\end{enumerate}

\item \textbf{The E doubles and their integral Cartier determinants.}
\phantomsection\label{iv:k57:part:collision-doubles}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Use the unit Weierstrass source of the
\hyperref[iv:k57:part:collision-periods]{collision-coordinate construction},
\[
 Y_0^2=X_0^3+(1-2v_0)X_0^2+T_0X_0+v_0^2 .
\]
Put \(A=Y_0-v_0\), \(B=Y_0+v_0\), \(C=X_0\) and
\(D=T_0+X_0^2+(1-2v_0)X_0\); then \(AB=CD\).
The marked small resolution has charts \((B,D,z)\) and
\((A,C,w)\). Their complete source maps are
\[
\begin{split}
 A&=Dz,\quad C=Bz,\quad
 X_0=Bz,\quad Y_0=(B+Dz)/2,\quad v_0=(B-Dz)/2,\\
 T_0&=D-(Bz)^2-(1-B+Dz)Bz
\end{split}
\]
and
\[
\begin{split}
 D&=Aw,\quad B=Cw,\quad
 X_0=C,\quad Y_0=(Cw+A)/2,\quad v_0=(Cw-A)/2,\\
 T_0&=Aw-C^2-(1-Cw+A)C.
\end{split}
\]
Their overlap and inverse are
\[
 (A,C,w)=(Dz,Bz,z^{-1}),\qquad
 (B,D,z)=(Cw,Aw,w^{-1}).
\]
Off the exceptional curve the first direction is recovered
as \(z=A/D=C/B\) wherever the respective denominator is
nonzero; the projective resolution retains that direction
on the exceptional curve. The second chart gives the
reciprocal direction. Substitution proves both source
equations and both chart compositions.
Since \(dv_0/dB=1/2\) in the first chart and
\(dv_0/dA=-1/2\) in the second, the resolved source is
a submersion over \(v_0\). Its chosen source-base boundary
is outside the moving critical values and is a proper
submersion too. Thus the source transport used below is
transport in this resolved family.

\item At \(v_0=0\) the fibre over \(T_0=0\) has components
\(C_0,C_1\); the marked section meets \(C_1\), and the zero
section meets \(C_0\). The actual degree-two section has
the finite-chart Cartier equation
\[
 F_2=1-Bz^3-(1-2v_0)z^2=0 .
\]
Indeed its tangent slope at \(G_0=(0,v_0)\) is
\(T_0/(2v_0)\). The doubling formula gives
\(Y_0+v_0=-T_0X_0/(2v_0)\), hence
\(T_0=-2v_0/z\) in the first resolution chart.
Substitute \(2v_0=B-Dz\), \(X_0=Bz\), and the displayed
definition of \(D\). On the dense ordinary chart the
equation reduces to \(F_2=0\), and this Cartier equation
specifies its closure, including its vertical specialization.

On \(v_0=0\), \(B=Dz\) and
\(T_0=D(1-z^2-Dz^4)\). Hence
\[
 C_1=\{D=0\},\qquad C_0=\{1-z^2-Dz^4=0\}.
\]
The restriction of \(F_2\) defines \(C_0\) with multiplicity
one and contains no \(C_1\). On every smooth central fibre,
\(G_0=(0,0)\) is two-torsion, so its double is \(O\).
The horizontal part of the section closure therefore is
the zero section with multiplicity one; subtracting it leaves the vertical
Cartier divisor \(C_0\). Thus the actual specialization is
\([2G]-[O]=C_0\).
The degree-one section meets \(C_1\) transversely at
\(z=0\); the zero section is disjoint from \(C_1\).
The two transverse intersections of \(C_0\) with \(C_1\)
are \(z=1,-1\). Consequently
\begin{equation}\label{iv:k57:eq:IE.3}
 c_1(M_1)[C_1]=1,\qquad c_1(M_2)[C_1]=2 .
\end{equation}
On the reciprocal central chart the normal coordinates
obey \(C=z^2D\), with \(w=z^{-1}\). Thus the normal
line of \(C_1\) has degree \(-2\).
The divisor \(F=C_0+C_1\) is a fibre of \(T_0\), so
\(F\cdot C_i=0\). The two transverse intersections
therefore give \(C_0^2=-2\) as well.

\item The local source patch retracts onto its \(I_2\)
plumbing. On a node chart \(xy=t\), put
\(m_0=\min(|x|,|y|)\). An explicit local retraction homotopy is
\[
 (x,y)\longmapsto
 \left(
 \frac{\sqrt{|x|^2-s m_0^2}}{|x|}\,x,\
 \frac{\sqrt{|y|^2-s m_0^2}}{|y|}\,y
 \right),\qquad 0\le s\le1,
\]
where a zero coordinate stays zero.
It is continuous, fixes both axes, and decreases \(|xy|\).
At \(s=1\) its image is the union of the axes.
On \(|x|>|y|\), the coordinate
\[
 u=x\sqrt{1-|y|^2/|x|^2},\qquad
 x=u\sqrt{1+|y|^2/|u|^2}
\]
is unchanged by this homotopy, while \(y\) is multiplied by
\(\sqrt{1-s}\). These are the component normal-disc
coordinates on that overlap. The other branch has the
interchanged formulas. The node retractions therefore
agree with the component normal-disc retractions after
this explicit change of coordinates. The regular
source-base collar is carried inward by a lift of its
radial base flow, so the whole sufficiently small source
patch has this plumbing retraction.

The two component normal discs have Euler number \(-2\),
and there are two positive transverse intersections.
The two normal-disc neighbourhoods each retract onto a
component sphere, and their overlap consists of the two
disjoint node four-balls. Their integral Mayer--Vietoris
sequence gives \(H_2=\mathbb Z[C_0]\oplus\mathbb Z[C_1]\).
The kernel of the map from the two overlap components to
the two connected neighbourhoods is \(\mathbb Z\);
this gives \(H_1=\mathbb Z\).
Changing to \(F=C_0+C_1,C_1\) has determinant one, with
inverse \(C_0=F-C_1\), and the pairing becomes
\begin{equation}\label{iv:k57:eq:IE.4}
 \begin{pmatrix}0&0\\0&-2\end{pmatrix}.
\end{equation}
The zero-section relative disc meets \(F\) once, so the
fibre marking is primitive. The submersion of the resolved
source, with its boundary, transports this integral marking
to the reference patch \(S_{\epsilon_*}\).

\item In the reference chain \eqref{iv:k57:eq:IE.1} the
positive normal line is \(M_a\) and the negative normal
line is \(M_a^{-1}\).
Conjugating the negative-weight coordinate gives the
positive-weight spinor determinant
\begin{equation}\label{iv:k57:eq:IE.5}
 b_{\rm r}=c_1\bigl(M_a\otimes\overline{M_a^{-1}}\bigr)
          =2c_1(M_a).
\end{equation}
Here is its full metric identification. In a local frame
\(e\) of \(M_a\), with \(\|e\|^2=h>0\), the map
\[
 \overline{M_a^{-1}}\longrightarrow M_a,\qquad
 \xi\,\overline{e^*}\longmapsto h^{-1}\xi e
\]
has inverse \(\eta e\mapsto h\eta\,\overline{e^*}\).
For a fibre-coordinate change \(V'=gV\), the two chain
coordinates change by \((X,Y)\mapsto(gX,g^{-1}Y)\).
After conjugating \(Y\), the determinant multiplier is
\(g/\overline g=g^2/|g|^2\); the displayed positive metric
factor carries it exactly to the determinant of \(M_a\oplus M_a\).

The boundary flow \(\Psi\) is physically equivariant.
A general real normal derivative with weights \(+1,-1\)
has the form
\[
 (u,v)\longmapsto(\alpha u+\beta\overline v,\
                    \gamma\overline u+\delta v).
\]
After conjugating the second coordinate its full matrix is
\(\left(\begin{smallmatrix}\alpha&\beta\\
\overline\gamma&\overline\delta\end{smallmatrix}\right)\).
It is complex linear and invertible, and its reciprocal is
that matrix's inverse at the recovered source point.
Its entire determinant, including both off-diagonal entries,
is the transported determinant in the double.

The reference class evaluates to zero on \(F\) and \(2a\)
on \(C_1\). On the central source the marked two-torsion
section has \(QP^2=1\), so \(Z^aV^2\) is an invariant
nonvanishing determinant frame on the source boundary.
Transporting that actual frame through the source/Cartier
family proves that the reference boundary class is zero
integrally. A relative lift is \(-aC_1\): its pairings with
\(F,C_1\) are \(0,2a\). Changes by the null fibre or a
boundary connecting class do not change its square.
Therefore
\begin{equation}\label{iv:k57:eq:IE.6}
 b_{\rm r}^2=-2a^2 .
\end{equation}

\item The collision E patch is identified with the same
minimal \(I_2\) patch as follows. The face between
\((0,j,1,0)\) and \((0,j+1,1,0)\) has quotient lattice
\((Z,s)\), rays \((0,1),(1,1)\), and primitive source
period \((Z,s)\mapsto(Z+2s,s)\).
On the central source put
\[
 Q=t^2u_Q(t),\qquad \widetilde q=t\sqrt{u_Q(t)},
\]
with the square root carrying the prescribed leading
coefficient. Its derivative at zero is nonzero.
Writing \(h(t)=\sqrt{u_Q(t)}\), its exact local inverse is
the convergent series
\[
 t=\sum_{\nu\ge1}\frac{\widetilde q^\nu}{\nu}
                  [t^{\nu-1}]h(t)^{-\nu}.
\]
To obtain its coefficients, change variables
\(\widetilde q=th(t)\) in the Cauchy coefficient integral
for the local inverse and integrate the resulting derivative
once. This gives the displayed coefficient for each \(\nu\).
The nonzero derivative supplies a common disc on which the
inverse is holomorphic, so its Taylor series converges there.

The two-node chart chain and inverse are
\begin{equation}\label{iv:k57:eq:IE.5a}
 \xi_\ell=Z\widetilde q^{-\ell},\qquad
 \eta_\ell=\widetilde q^{\ell+1}/Z,\qquad
 \widetilde q=\xi_\ell\eta_\ell,\quad
 Z=\widetilde q^\ell\xi_\ell,\qquad \ell\bmod2.
\end{equation}
Its overlap and reciprocal are
\[
 (\xi_{\ell+1},\eta_{\ell+1})
    =(\eta_\ell^{-1},\xi_\ell\eta_\ell^2),\qquad
 (\xi_\ell,\eta_\ell)
    =(\xi_{\ell+1}^2\eta_{\ell+1},\xi_{\ell+1}^{-1}).
\]
These are the actual E-star characters with their retained
Tate unit. Since \(Q=\widetilde q^2\), the full source
period shifts \(\ell\) by two. The inverse series and these
character maps identify the primitive base and component
coordinates.

\item Use the full Tate uniformization, with the same
functions as in the
\hyperref[iv:k57:part:collision-periods]{collision-coordinate proof}:
\[
\begin{split}
 X_T&=\sum_{\nu\in\mathbb Z}
       \frac{Q^\nu Z}{(1-Q^\nu Z)^2}
       -2\sum_{\nu\ge1}\frac{\nu Q^\nu}{1-Q^\nu},\\
 Y_T&=\sum_{\nu\in\mathbb Z}
       \frac{(Q^\nu Z)^2}{(1-Q^\nu Z)^3}
       +\sum_{\nu\ge1}\frac{\nu Q^\nu}{1-Q^\nu}.
\end{split}
\]
Let \(a_4^T=-5\sum_{\nu\ge1}\nu^3Q^\nu/(1-Q^\nu)\).
For the unit source at \(v_0=0\), the complete coordinate
change and its reciprocal are
\[
\begin{split}
 \gamma&=\left(\frac{16(1-3T_0)}{1-48a_4^T}\right)^{1/4},
 \quad \gamma(0)=2,\quad \beta=\gamma^2/12-1/3,\\
 X_0&=\gamma^2X_T+\beta,\qquad
 Y_0=\gamma^3(Y_T+X_T/2),\\
 X_T&=\gamma^{-2}(X_0-\beta),\qquad
 Y_T=\gamma^{-3}Y_0-X_T/2.
\end{split}
\]
The Tate parameter is the previously fixed one, with
\(T_0=16\widetilde q+O(\widetilde q^2)\).
Equality of \(c_4\), equality of \(j\), and the common
central \(c_6=-64\) prove the full cubic identity, as in
that proof. Thus these formulas give the entire map,
including its coefficients away from the leading jet.

On \(Z=\xi,\ \widetilde q=\xi\eta\), a term of negative
index \(-k\) is rewritten in
\(Q^k/Z=\xi^{2k-1}\eta^{2k}\).
Writing this last monomial as \(w\), the two summands
become \(w/(1-w)^2\) and \(-w/(1-w)^3\), respectively.
On \(|\eta|\le R\), choose the \(\xi\)-disc so that
\(|\xi|R^2<c<1\). The rewritten denominators are uniformly
bounded away from zero, and successive terms gain a factor
\(Q\). The positive-index terms satisfy the same geometric
bound. The sums therefore converge normally in this node
chart, including its axes. Their first jets give
\begin{equation}\label{iv:k57:eq:IE.5b}
 T_0=16\xi\eta+O(\xi^2),\quad
 X_0=4\xi(1-\eta)^2+O(\xi^2),\quad
 Y_0=4\xi(1-\eta^2)+O(\xi^2).
\end{equation}
All higher terms are the convergent sums and full
\(\gamma,\beta\) coefficients displayed above.

\item The maps to the small-resolution charts are
\begin{equation}\label{iv:k57:eq:IE.5c}
 z=X_0/Y_0,\quad D=T_0+X_0+X_0^2,\quad B=Y_0,
 \qquad
 w=Y_0/X_0,\quad C=X_0,\quad A=Y_0 .
\end{equation}
The source equation gives \(A=Dz,C=Bz\) wherever these
quotients are written. Along the marked two-torsion section,
represented in this node chart by \(\eta=1\), \(X_0\)
has a double zero and \(Y_0\) a simple zero. Thus the
first quotient extends there. On \(C_1\),
\[
 z=\frac{1-\eta}{1+\eta},\qquad
 D=4\xi(1+\eta)^2+O(\xi^2).
\]
The Jacobian of \((D,z)\) with respect to \((\xi,\eta)\)
on \(\xi=0\) is \(-8\).
At \(\eta=-1\), the \((C,w)\) chart has Jacobian \(+8\).
Their reciprocal central coordinates are
\(\eta=(1-z)/(1+z)\) and
\(\eta=(w-1)/(w+1)\), respectively.

For completeness the full inverse on the punctured node
charts is the marked Abel coordinate
\[
 Z=\exp\left\{\gamma(T_0)
           \int_O^{(X_0,Y_0)}\frac{dX_0}{2Y_0}\right\},
 \qquad
 \xi_\ell=Z\widetilde q^{-\ell},\quad
 \eta_\ell=\widetilde q^{\ell+1}/Z .
\]
Choose the path and its period on the indicated node chart;
its \(\ell\) label fixes the \(Q\)-translate.
Termwise differentiation of the convergent Tate sums gives
\(dX_T/(2Y_T+X_T)=dZ/Z\).
The complete source change therefore gives
\(\gamma\,dX_0/(2Y_0)=dZ/Z\); the zero section has
\(Z=1\). These identities prove both inverse compositions
on the punctured chart. The nonzero Jacobians just computed
extend those inverses across \(C_1\) and its marked point.

On the other central component, \(Q=0\) gives the exact
normalization
\[
 X_0=\frac{4Z}{(1-Z)^2},\qquad
 Y_0=\frac{4Z(1+Z)}{(1-Z)^3},\qquad
 s=\frac{1+Z}{1-Z},\quad
 (X_0,Y_0)=(s^2-1,s(s^2-1)).
\]
Its inverse away from the node is \(s=Y_0/X_0\),
followed by \(Z=(s-1)/(s+1)\). The projective chart at
\(O\) uses \(-X_0/Y_0\), whose \(Z\)-derivative at \(Z=1\)
is \(1/2\). The base derivative
\(dT_0/d\widetilde q=16\) at zero and
\(ds/dZ=2/(1-Z)^2\) give the nonzero transverse
Jacobian on the remaining smooth part of \(C_0\).
This includes \(O\) using its projective coordinate. The two node overlaps
are the exact reciprocal chain maps above. Hence the
map and inverse cover both components, both nodes,
and the marked and zero sections, retaining the complex
source orientation and boundary marking.

\item The actual collision normal determinant is marked by
\[
 \sigma_E=Z^aV^2/\xi_E^{\,2j+1}.
\]
After its weight-two normal factor is extracted, this is
a meromorphic section of \(N_+\otimes N_-^{-1}\).
Its source-period multiplier is \((QP^2)^a=1\).
It is nonzero off the two central components. In the
selected regular fan their unwrapped primitive
representatives in \((Z,V,r,s)\) coordinates are
\[
 (0,2j+1,2,1),\qquad (1,aj,a,1).
\]
The order of the retained determinant character is
\(aZ+2V-(2j+1)r\), which vanishes on both representatives.
Its sign-reversed divisor convention gives the same zero.
The two explicit node charts are smooth; a meromorphic
section with zero order along each coordinate divisor and
no other divisor is a unit there. Thus it also extends
invertibly through their intersections. The same Hermitian map
used in \eqref{iv:k57:eq:IE.5} identifies this line with
the positive-weight spinor determinant.

This gives its integral zero class. Equivalently, the
plumbing retraction gives \(H_1=\mathbb Z\), from the
cycle in the plumbing graph, and \(H_2=\mathbb Z^2\)
with primitive component basis. The integral universal
coefficient sequence has
\(\operatorname{Ext}(H_1,\mathbb Z)=0\), so evaluation
on those components determines the class in \(H^2\).
Both evaluations are zero. In the retained boundary marking,
\begin{equation}\label{iv:k57:eq:IE.7}
 b_{\rm c}^2=0 .
\end{equation}

The boundary-coordinate change is exact:
\[
 \sigma_\epsilon=Z^aV^2/\epsilon^{2j+1},\qquad
 \sigma_E=t^{2j+1}\sigma_\epsilon,\qquad
 \sigma_\epsilon=t^{-(2j+1)}\sigma_E .
\]
Its possibly odd integral winding is retained.
A boundary gauge changes the glued determinant class by
the Mayer--Vietoris connecting image of
\(H^1(\partial S;\mathbb Z)\). Its cup product with a
class restricting to zero on the boundary is zero by
the integral connecting-map cup-product identity.
Both determinant restrictions and each connecting-class
restriction are zero. Thus the gauge has zero square and
zero product with the glued determinant class.
In differential forms the same identity is represented
by \(d\chi\wedge\alpha\) in a collar: the square repeats
\(d\chi\), and the other product integrates the zero
boundary restriction. The actual determinant gluing by
\(D\Psi\) consequently has square
\(b_{\rm c}^2-b_{\rm r}^2=2a^2\), including that gauge.

\item The source submersion supplies an oriented
diffeomorphism between the two patches. Extend its
boundary lift with a partition preserving the prescribed
boundary field, so its restriction is the source part of
\(\Psi\). Identifying the patches by that diffeomorphism
turns their closed source double into
\(S\cup_{\operatorname{id}}(-S)\).
The involution interchanging its halves reverses
orientation, so its signature is zero.
The four-dimensional signature identity then gives
\(\int p_1(TS)=3\operatorname{sign}(S)=0\).
With normal weights \(+1,-1\), the
\hyperref[iv:k57:part:normal-link]{normal-link formula} gives
\begin{equation}\label{iv:k57:eq:IE.8}
 \frac1{24}\int_{S_{\rm c}\cup(-S_{\rm r})}
      \{p_1(TS)-3b^2\}=-\frac{a^2}{4}.
\end{equation}
There are exactly \(N\) E doubles: the actual scalar
period shifts the primitive chain by \(N\), and the
collision boundary transport retains its \(j\bmod N\) labels.
\end{enumerate}

\item \textbf{Finite stabilizers and the characteristic Stokes identity.}
\phantomsection\label{iv:k57:part:stokes}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Remove invariant normal tubes of all fixed components
from \(W_{\rm rel}\). The physical circle acts locally
freely on the complement. Its quotient is a compact
oriented seven-dimensional orbifold \(Z\), carrying the
actual orbifold Euler line with class \(x\).

A slice with stabilizer \(\mu_d\) gives a finite chart
\(\widetilde U/\mu_d\). Retain that group's actual
action on the Euler line. Average the metric, partitions
of unity and connections over \(\mu_d\) and the physical
circle. A connection normalized by \(\alpha(\delta)=1\)
then gives the exact splitting
\begin{equation}\label{iv:k57:eq:IE.9}
 TW_{\rm rel}|_{\rm locally\ free}
       \cong\pi^*TZ\oplus\mathbb R_\delta .
\end{equation}
Explicitly, \((v,c)\mapsto v^{\rm hor}+c\delta\),
with inverse \(w\mapsto(d\pi(w),\alpha(w))\).
Both arrows are equivariant on each finite chart and
therefore descend with their actual isotropy actions.

Choose product connections near the boundary. To match
the given tangent connection there, interpolate the
difference of the two connections by a collar function;
their affine combination is again a connection on the
same bundle. Averaging preserves that prescribed boundary
value. The outward normal splits
\(TZ|_{\partial Z}=T\partial Z\oplus\mathbb R\):
the map is \((v,c)\mapsto v+c\nu\), with inverse given
by tangent and normal orthogonal projections. Thus the
boundary restriction has the actual stable tangent class.
Write \(x\) also for the curvature representative of the
actual Euler line in this physical normalization. The form
\begin{equation}\label{iv:k57:eq:IE.10}
 \Omega=\frac{4x^3-p_1(TZ)x}{24}
\end{equation}
is closed by the curvature identities.

Integrate a finite chart as
\(d^{-1}\int_{\widetilde U}\). Ordinary Stokes on the
finite covers, with the averaged partition, cancels
every internal face with these same multiplicities;
the partition derivatives sum to zero. The cyclic slice
actions preserve orientation. Their nontrivial normal
representations consist of real two-dimensional rotation
blocks, so their fixed loci have even codimension.
Consequently their quotient charts introduce no additional
boundary hypersurface. The boundary charts are exactly
the actual collars already specified. It follows that
\[
 \int_{\partial Z}\Omega=0 .
\]

\item On a fixed normal sphere, adjoining the radial
real line recovers the fixed tangent and normal bundles.
Separating the physical orbit with the connection gives
the quotient tangent bundle and its orbit line. These
are the restrictions of the splitting above; their maps
are horizontal lift, the radial vector and the orbit
vector, with inverses given by the corresponding
orthogonal components.

For complex normal roots \(x_i\) and physical weights
\(w_i\), the stable equivariant Pontryagin class is
\(p_1(TF)+\sum_i(x_i+w_i u)^2\), and the Thom
denominator is \(\prod_i(x_i+w_i u)\).
The \hyperref[iv:k57:part:normal-link]{normal-link calculation}
evaluates its finite-chart pushforward with normalization
\(1/\prod_iw_i\), including every finite stabilizer
and the orientation of each conjugated negative-weight
line. It therefore gives exactly the contribution
\(\mathcal R(F)\) of this boundary component to
\(\int\Omega\). The compact interior and H contributions
and the E-double value \eqref{iv:k57:eq:IE.8} are precisely
the fixed-boundary terms in the same Stokes identity.
\end{enumerate}

\item \textbf{Outer orientation and the Jin parameter map.}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Give \(W_{\rm c}\) its complex orientation and
the reference piece the opposite orientation. Define
\[
 \delta\wedge\operatorname{or}(Z)
       =\operatorname{or}(W_{\rm rel}).
\]
Near the outer parameter boundary, with outward coordinate
\(\rho\) and positive parameter angle \(\theta\),
\[
 \operatorname{or}(W)
  =\delta\wedge\operatorname{or}(Y)
                      \wedge d\rho\wedge d\theta .
\]
Contraction by the outward \(\partial_\rho\) crosses
the five tangent directions of \(Y\). Hence the quotient
boundary orientation is
\begin{equation}\label{iv:k57:eq:IE.11}
 -\operatorname{or}(Y)\wedge d\theta .
\end{equation}

At a removed fixed tube, write its complex-normal
orientation as \(dr\wedge\operatorname{or}(S\nu_F)\),
and define the positive quotient link by
\(\delta\wedge\operatorname{or}(L_F)
  =\operatorname{or}(S\nu_F)\).
The fixed component has even real dimension. Moving
\(\delta\) past \(dr\) therefore gives
\[
 \operatorname{or}(Z)
   =-dr\wedge\operatorname{or}(F)\wedge
                                      \operatorname{or}(L_F).
\]
The outward vector for the complement is \(-\partial_r\).
Its contraction gives
\(\operatorname{or}(F)\wedge\operatorname{or}(L_F)\),
the positive complex-normal convention in the normal-link
formula. Thus the outer term in Stokes is the negative
physical characteristic difference, and the inner terms
are the stated residues:
\begin{equation}\label{iv:k57:eq:IE.12}
 A_{\rm physical,difference}=\sum_F\mathcal R(F).
\end{equation}

\item Let \(f\) be the actual positive-parameter return.
Its physical mapping torus and Jin's mapping torus use
the respective relations
\[
 P_f=(Y\times[0,1])/((y,1)\sim(f(y),0)),\qquad
 J_f=(Y\times[0,1])/((y,0)\sim(f(y),1)).
\]
The parameter map and its inverse are
\[
 \rho:P_f\longrightarrow J_f,\quad [y,t]\longmapsto[y,1-t],
 \qquad \rho^{-1}[y,s]=[y,1-s].
\]
The physical seam \((y,1)\sim(f(y),0)\) maps to
\((y,0)\sim(f(y),1)\), so both maps descend.
On the actual physical circle bundle use the full lifted
return \(\widetilde f\). The same formula
\([p,t]\mapsto[p,1-t]\) respects its seam and commutes
with the physical circle, with the same inverse. It
induces the actual Euler-line isomorphism
\([p,z,t]\mapsto[p,z,1-t]\), retaining its character.

This map has parameter degree \(-1\), preserves the
orientation of \(Y\), and pulls back the actual Euler
and stable tangent classes. Its orientation degree is
therefore \(-1\). Equations \eqref{iv:k57:eq:IE.10}
and \eqref{iv:k57:eq:IE.12} give
\begin{equation}\label{iv:k57:eq:IE.13}
 A_{\rm Jin,difference}=-\sum_F\mathcal R(F).
\end{equation}
The common conifold replacement uses the full associated
line and radial cap maps of the
\hyperref[iv:k57:part:exterior-cancellation]{exterior cancellation}.
In their transported product frames the same parameter
map and its inverse extend across the cap. They preserve
the transported positive physical meridian and the
actual line character, so the displayed orientation and
line identifications hold on the completed boundaries.
\end{enumerate}

\item \textbf{Scalar-order bordism and the fixed-scalar return values.}
\phantomsection\label{iv:k57:part:scalar-order}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Use the initial vertical-edge fan or its literal
reflected fan. On the selected cusp their coordinate
map is
\[
 I:(Z,V;P)\longmapsto(Z^{-1},P^aV;P^{-1}),
 \qquad
 I^{-1}(Z',V';P^{-1})=((Z')^{-1},P^{-a}V';P).
\]
These arrows carry the physical circle and its
\((-1,+1)\) fixed-curve model. The selected-unit
transport in the
\hyperref[iv:k57:part:exterior-cancellation]{exterior construction}
closes that same fan and its actual normal frame.
The source/cap sectors are
\[
 (a,b,m)=(1,2,4p),\qquad (2,1,4p-1),\qquad p\ge1,
\]
with each actual norm sign \(n=\pm1\), specified finite
character and integral annular twist \(d\delta\).

\item The fixed-source scalar integers of these two
fan markings agree by the
\hyperref[iv:k62:part:c2-bordism]{native \(C_2\) comparison} of \cref{night:P3K.62}.
Here is its exact outer interface. The first branch map
is the identity. On the reordered second-branch triple
\((u_0,u_-,u_+)\), its full map and inverse are
\[
 (u_0,u_-,u_+)\longmapsto
       (\kappa^{-1}u_0,\alpha^{-1}u_-,\kappa\alpha u_+),
 \qquad
 (u'_0,u'_-,u'_+)\longmapsto
       (\kappa u'_0,\alpha u'_-,(\kappa\alpha)^{-1}u'_+).
\]
The full units are functions of the retained base product,
and their product is one. Thus both maps preserve that
product and commute with physical weights \((0,-1,1)\).
Their normal matrix is
\(\operatorname{diag}(\alpha^{-1},\kappa\alpha)\), and
both maps are independent of the scalar parameter.
These are the selected-collar maps here.

The two inner charged-cap transitions have the same
physical scalar factor \(\sigma_e\) from
\eqref{iv:k62:eq:c2-common-gauge}. Multiplication of
the cap frame by \(\sigma_e^{-1}\), with inverse
\(\sigma_e\), matches both. The complete outer maps
commute with that scalar. The remaining unit clutch is
identified with a product by
\eqref{iv:k62:eq:c2-constant-clutch}, including its
actual line and tangent maps. Its degree-six classes
pull back from a five-dimensional factor. The retained
sphere-boundary base data pull back from the three-dimensional
mapping torus in that comparison, so its contribution is zero by
\eqref{iv:k62:eq:c2-boundary-index}. This proves the
required integer equality on the two specified fan objects.

\item On the source patch \(U\), the selected height
\(q_*\) is nonzero. The full suspension is
\[
 B_\lambda(\epsilon)=
       2(-1)^{b+1}\lambda q_*(\epsilon)V_a(\epsilon)^b.
\]
Its inverse is the reverse composition of \(V_a^{-b}\)
and multiplication by
\(\{2(-1)^{b+1}\lambda q_*\}^{-1}\).
Here \(V_a\) is the primitive lift on the
\(\epsilon\)-chart. The source comparison
\eqref{iv:k57:eq:IF.6} carries the old lift \(U_a\)
to \(\epsilon^{2a}V_a\) and the old height to
\(\epsilon^{-4}q_*\); since \(ab=2\), its full
conjugation is exactly the displayed suspension.

This ordinary local family exists over the product of
a punctured source-parameter annulus and a sufficiently
small contracting scalar annulus. Every integral scalar
winding gives a closed loop there. Its source-base
boundary family extends over the source-parameter disc.
Use the full-product boundary transport constructed in
the \hyperref[iv:k57:part:collision-collars]{collision collars},
with its actual periods, Cartier frames and Euler-line
map. At the fixed reference source \(\epsilon_*\),
the constant transport path gives the identity.

\item The parameter bordism can be given explicitly.
Let \(P\) be a disc \(\{|z|\le R\}\), \(R>2\),
with disjoint small open discs about \(0\) and \(1\)
removed. Begin with the smooth map
\[
 z\longmapsto
 \left(\epsilon_*\frac z{|z|},\quad
       \lambda_*\left(\frac{z-1}{|z-1|}\right)^N\right)
\]
to the two parameter circles. Its degrees on the outer,
zero-centred and one-centred boundary circles, each
parametrized counterclockwise, are \((1,N),(1,0),(0,N)\).
Prescribe the respective boundary maps
\[
 \gamma_N(t)=(\epsilon_*e^{2\pi it},\lambda_*e^{2\pi iNt}),
 \quad
 \gamma_0(t)=(\epsilon_*e^{2\pi it},\lambda_*),
 \quad
 \gamma_{\rm sc}(t)=(\epsilon_*,\lambda_*e^{2\pi iNt}).
\]
On each disjoint boundary collar, the coordinatewise
ratio of this prescribed map to the preceding map has
degree zero. Its periodic logarithm is given by its
chosen logarithm at \(t=0\) plus
\(\int_0^t u'(s)/u(s)\,ds\); the integral around the
circle is zero. Choose the initial logarithm smoothly
in the collar coordinate. Multiplying by the exponential
of this logarithm times a cutoff equal to one near the
boundary and zero off the collar gives a smooth map
\(\Pi:P\to A_\epsilon\times A_\lambda\) equal to the
prescribed loop on each whole boundary collar.
All ratios are unitary, so the two parameter radii stay
inside the specified annuli. With the complex orientation
of \(P\), its boundary is outer minus the two inner circles.
The logarithmic cover \(\mathbb R^2\to S^1\times S^1\)
identifies the based loop classes with the displayed integer pairs.
It realizes the based-loop relation
\begin{equation}\label{iv:k57:eq:IE.14}
 (\epsilon\text{ turn},N\text{ scalar turns})
   =(\epsilon\text{ turn},0)+(0,N\text{ scalar turns}).
\end{equation}

Pull back the actual local family by \(\Pi\) and quotient
its free physical circle. Pull back also the fixed-source
family by the scalar coordinate of \(\Pi\), with opposite
orientation. Glue their source-base boundaries by the
full-product transport. The line arrow is
\([p,z]\mapsto[\Psi(p),z]\), with inverse
\([p',z]\mapsto[\Psi^{-1}(p'),z]\), in the actual
associated-line character. The differential and signed
collar map give the stable tangent gluing.

Here \(Q_{\rm rel}(N)\) denotes the circle quotient of
the closed relative outer piece, with its quotient-boundary
orientation from \eqref{iv:k57:eq:IE.11}. This is the
negative of the physical fibre-then-parameter orientation;
the displayed parameter reversal carries it to the Jin
orientation. Orient the seven-dimensional bordism by
\(\operatorname{or}(Y)\wedge\operatorname{or}(P)\).
Contraction by its outward base vector crosses five
fibre directions, giving exactly that outer orientation.
Its outer boundary is
\(Q_{\rm rel}(N)\), its zero-centred boundary is
\(-Q_{\rm rel}(0)\), and on the one-centred boundary
the varying and reference sources are literally the
same family. Their identity maps cancel that boundary.
Thus \(Q_{\rm rel}(N)\) and \(Q_{\rm rel}(0)\) are
bordant with their actual Euler line and stable tangent
bundle. Stokes for their closed characteristic form
proves equality of their characteristic differences.
This construction applies to every integer \(N\) in
the local scalar-loop family. The central collision
fillings retain their previously proved analytic bounds.
For two chosen small scalar values, choose one logarithm
\(L=\log(\lambda_c/\lambda_*)\). The path
\(\lambda(s)=\lambda_*e^{sL}\), with its reverse
\(\lambda(1-s)\), has modulus
\(|\lambda_*|^{1-s}|\lambda_c|^s\) and stays in the
contracting range. The same family transport carries
the actual line and boundary markings along this path.

\item For each stated completed cap, use the fixed
small nonzero scalar \(\lambda_c\) and its prescribed
constant root \(r_c\), \(r_c^m=\lambda_c\).
The actual cap arrows are \(r_c^nA_0\) and \(r_c^mB_0\),
with their reverse-order reciprocals and norm
\((r_c^nA_0)^m=(r_c^mB_0)^n\).
The full source/root/line family extends over the source
disc in the \hyperref[iv:k57:part:exterior-cancellation]{exterior comparison}.
That fixed-scalar exterior cancels with its constant
reference and identifies the completed source-loop
difference with \(Q_{\rm rel}(0)\).
The preceding bordism identifies the latter with the
local orders used in the two collision calculations:
\begin{equation}\label{iv:k57:eq:IE.15}
 \begin{array}{c|rrr}
 (a,b,N)&\text{interior and H}&\text{E doubles}&\text{total}\\\hline
 (1,2,8)&2&-2&0\\
 (2,1,6)&5&-6&-1.
 \end{array}
\end{equation}
Here each E double contributes \(-a^2/4\) by
\eqref{iv:k57:eq:IE.8}; the last column is the sum of
residues, in the positive physical parameter convention.
In particular the same physical relative totals are \(0\) at \(N=4,12\) in
the first case and \(-1\) at \(N=3,9\) in the second,
by \eqref{iv:k57:eq:IE.14}.

\item The curvature normalization in
\eqref{iv:k57:eq:IE.10} is the meridian-one dual class
\(x_U\), by \eqref{iv:k68:eq:contact-normalization}.
The physical-to-Jin map \eqref{iv:k57:eq:IE.13} therefore
gives the two fixed-scalar differences \(A_U=0,1\).
To select their actual return maps, prescribe the product
connection on the common selected tube in the closed
Cox product, extend it by a relative partition, and
average over the physical circle. The prescribed product
connection is invariant and remains fixed under averaging.
Its return \(f\) after the conifold replacement is a
diffeomorphism of \(Y=S^2\times S^3\), equal to the
identity on that tube. Its inverse is reverse parallel
transport in the same compact family.

The actual Euler line extends around this family, so
\(f^*x=x\) for its primitive degree-two class.
The return preserves orientation. For the degree-three
generator \(y\) with \(\langle xy,[Y]\rangle=1\),
write \(f^*y=e y\), \(e=\pm1\). Naturality of this
pairing gives \(e=1\). Thus \(f\) acts trivially on
all integral homology and lies in \(I(Y)\).
The Hopf transfer of \cref{night:P3F.22} applies to
these actual completed mapping tori and their lifted
return, positive meridian and Euler line.

\item For the physical nonzero-vector line \(M\) and
its dual \(U=M^{-1}\), use the full Hermitian map
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e .
\]
For \(e'=he\), its dual frame is \(h^{-1}e^*\), so
both formulas agree on overlaps. The actual lifted
returns satisfy
\(\widetilde f_U=D_M\widetilde f_MD_M^{-1}\), with
the reciprocal conjugation giving \(\widetilde f_M\).
On the spinor tube use
\[
 Q(a,b)=(\overline b,-\overline a),\qquad
 Q^{-1}(a',b')=(-\overline b',\overline a').
\]
The full \(SU(2)\) transitions commute with \(Q\).
The determinant-pairing map and inverse in the
\hyperref[iv:k68:part:spinor-map]{spinor construction} of \cref{night:P3K.68}
identify its unit-sphere restriction with \(D_M\);
the real-linear maps \(Q,-Q\) extend across the spinor
disc with the full transition functions.

The two oriented cap maps of
\hyperref[iv:k68:part:physical-transfer]{the physical transfer} of \cref{night:P3K.68}
are \((u,y')\mapsto(Qu,\rho(y'))\) and
\((u_U,y_U)\mapsto(-Qu_U,\rho(y_U))\), where
\(\rho(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
Their composites are the identity. They preserve every
full transition, invert the physical circle character,
and have real product determinant \(-1\).
Put \(L=D^4_y\times S^3_{q_H}\) and
\(R=S^3_y\times D^4_{q_H}\), with the product orientations
and identifications of that transfer. For the first-to-second
clutch \(F\), the physical
pieces are \((-R,-L)\) and the dual pieces are \((R,L)\).
Writing each gluing with \(L\) first replaces its arrow
by \(F^{-1}\). Hence the proved cap identifications are
\[
 \lambda_M(F)=-\Sigma_{F^{-1}},\qquad
 \lambda_U(F)=\Sigma_{F^{-1}}.
\]
Thus the computed \(A_U\) gives physical class
\(-A_U\) in the fixed positive-generator convention.
The pair-of-pants boundary maps identify this difference
with the fixed-scalar positive \(\epsilon\)-loop.
Its physical classes are \(0\) for \((a,b)=(1,2)\)
and \(-1\) for \((a,b)=(2,1)\), on both specified
vertical fan objects and throughout the stated cap range.

\item The complete
\hyperref[iv:k57:part:infinity-source]{old-source coordinate map},
\hyperref[iv:k57:part:root-endpoint]{root endpoint \(D^{-4}\)}
with reciprocal \(D^4\), and the half-loop fan map keep
their previously displayed source and line coefficients.
In particular the old scalar-root path is
\(r=\epsilon^{-2k}(1-\epsilon^2)^k r_0\), with its
full annular cochain and integral \(d\delta\) twist.
Its winding correction remains the one computed in the
\hyperref[iv:k57:part:annular-comparison]{annular comparison};
the table above gives the fixed-scalar local values.
\end{enumerate}

\item \textbf{Normal-link formulas and the complete fixed-component sums.}
\phantomsection\label{iv:k57:part:normal-link}

\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Let \(F\) be a compact fixed component, with
complex normal roots \(x_i\) and nonzero physical
weights \(w_i\). Retain its complex orientation and
the original complex normal-sphere orientation. Its
actual quotient-link contribution is
\begin{equation}\label{iv:k57:eq:IE.16}
 \mathcal R(F)=[u^{-1}]\int_F
 \frac{4u^3-u\{p_1(TF)+\sum_i(x_i+w_i u)^2\}}
      {24\prod_i(x_i+w_i u)}.
\end{equation}
Here the coefficient is taken in the Laurent expansion
at infinity. On the normal sphere, adjoining the radial
line identifies its tangent with the pullback of
\(TF\oplus\nu_F\). An invariant connection separates
the orbit line from the quotient tangent. The maps are
the horizontal lift, radial vector and physical orbit
vector; their inverses are the corresponding orthogonal
components. Thus the stable quotient Pontryagin class is
the displayed equivariant class, and its Thom denominator
is \(\prod_i(x_i+w_i u)\). These are the Euler and
integration identities of
\cite[pp.~8--9, Theorem~(3.5), equations~(3.7)--(3.8)]{AtiyahBott1984}.
The following direct fibre calculation fixes their full
normalization in this application.

\item First take all \(w_i>0\), and let \(r\) be
the complex normal rank. The actual power map is
\[
 \varphi:\mathbb P^{r-1}\longrightarrow\mathbb P(w_1,\ldots,w_r),
 \qquad [z_1:\cdots:z_r]\longmapsto[z_1^{w_1}:\cdots:z_r^{w_r}].
\]
The target scaling is \((Z_i)\sim(c^{w_i}Z_i)\),
so the displayed map is well defined. Its associated
line arrow retains the character of the same scalar
\(c\); hence \(\varphi^*u\) is the ordinary
hyperplane class. On the open torus each inverse branch
chooses the respective \(w_i\)-th roots. Put
\(g=\gcd(w_1,\ldots,w_r)\). Simultaneous root choices
related by the common \(\mu_g\) scaling give the same
ordinary projective point. There are therefore
\(\prod_iw_i/g\) generic coarse preimages, while
the target generic isotropy has order \(g\).
With the finite-chart integration factor \(1/g\),
the orbifold degree of this map is \(\prod_iw_i\).
Consequently
\[
 \pi_*u^{r-1}=\frac1{\prod_iw_i},\qquad
 \pi_*u^j=0\quad(0\le j<r-1).
\]
The relation \(\prod_i(x_i+w_i u)=0\) gives every
higher pushforward recursively. Explicitly, for \(k\ge0\),
\[
 \pi_*u^{r-1+k}
   =\frac{(-1)^k}{\prod_iw_i}
       h_k\left(\frac{x_1}{w_1},\ldots,\frac{x_r}{w_r}\right),
\]
where \(h_k\) is the complete homogeneous polynomial.
The sequence \((-1)^kh_k\) has generating series
\(\prod_i(1+(x_i/w_i)t)^{-1}\); multiplying by
\(\prod_i(1+(x_i/w_i)t)\) proves the same recurrence
and initial value. This is exactly the Laurent
coefficient in \eqref{iv:k57:eq:IE.16}.

Conjugating a negative-weight line has the explicit
real-linear map \(z\mapsto\overline z\), with the
same inverse. It changes \((x_i,w_i)\) to
\((-x_i,-w_i)\) and reverses that real normal plane's
orientation. The squared Pontryagin term is unchanged,
while the Euler factor changes sign. Thus the original
normal orientation gives precisely the signed denominator
in \eqref{iv:k57:eq:IE.16}, with every finite stabilizer
factor retained.

\item For a point and a curve this expansion gives,
respectively,
\begin{equation}\label{iv:k57:eq:IE.17}
 \frac{4-\sum_iw_i^2}{24\prod_iw_i},\qquad
 -\frac1{24\prod_iw_i}\int_F\sum_i
 \left\{\frac{4-\sum_jw_j^2}{w_i}+2w_i\right\}x_i.
\end{equation}
For a surface put
\[
 P=w_1w_2,\quad c=4-w_1^2-w_2^2,\quad
 A=\frac{x_1}{w_1}+\frac{x_2}{w_2},\quad
 B=\frac{x_1^2}{w_1^2}+\frac{x_1x_2}{w_1w_2}
                         +\frac{x_2^2}{w_2^2}.
\]
Its full residue polynomial is
\begin{equation}
\begin{gathered}
\label{iv:k57:eq:IE.18}
 \mathscr R(x_1,x_2,p_1)
 =\frac{cB+2(w_1x_1+w_2x_2)A-p_1-x_1^2-x_2^2}{24P},\\
\mathcal R(F)=\int_F\mathscr R(x_1,x_2,p_1(TF)).
\end{gathered}
\end{equation}
To obtain these formulas, expand the reciprocal Euler
factor through the base degree of \(F\); its first
three coefficients are \(1,-A,B\). Multiplication by
the full numerator in \eqref{iv:k57:eq:IE.16} gives
the displayed point, curve and surface terms.
For weights \((1,-1)\), direct substitution gives
\(\mathscr R=(p_1-3(x_1-x_2)^2)/24\), with the
same original normal orientation as
\eqref{iv:k57:eq:IE.8}.

\item Let \(C\) be the ordered matrix of a regular
cone's four primitive rays in the original
\((Z,V,\mathrm{base}_0,\mathrm{base}_1)\) lattice.
Its determinant is one. For torus coordinates \(T_k\),
the coordinate maps and inverse are
\[
 \chi_i=\prod_kT_k^{(C^{-1})_{ik}},\qquad
 T_k=\prod_i\chi_i^{C_{ki}}.
\]
Both compositions are the identity by the two matrix
products. On the boundary these are the corresponding
semigroup-chart maps. The full analytic period units
are those already retained in the
\hyperref[iv:k57:part:sector-fans]{relative fan construction};
their physical weights are zero. The actual coordinate
weights are therefore
\begin{equation}\label{iv:k57:eq:IE.19}
 C^{-1}(0,1,0,0)^{\mathsf T}.
\end{equation}
The nonzero-weight coordinates vanish on each local
fixed stratum. Its minimal face, together with the
literal period maps and vertex permutations, identifies
it with the corresponding stratum in every overlapping
chart. Conversely every fixed point has that unique
minimal face. Thus the face-orbit identification gives
each fixed component exactly once.

Every ray has a positive base height; the support at
both base heights zero is only the origin. Hence the
physical line \(\mathbb R\delta\), \(\delta=(0,1,0,0)\), contains no ray,
and a fixed stratum has complex codimension at least two.
The point, curve and surface formulas above exhaust the
possible dimensions. The open protected A and B faces
have spans
\[
 \langle(1,0,0,0),(0,0,1,0)\rangle,
 \qquad
 \langle(1,-a,0,0),(0,0,1,0)\rangle.
\]
Neither contains \(\delta\), so neither has a fixed
stratum there. Their other boundary strata are the H
and interior strata already identified. The protected
E face does contain \(\delta\): it is the difference
of the adjacent rays \((0,j+1,1,0)\) and \((0,j,1,0)\).
Its fixed surfaces are the \(N\) chain components of
the \hyperref[iv:k57:part:collision-doubles]{E-double calculation}.
This exhausts the fixed set of the relative comparison.

\item For an interior fixed component, unwrap an
occurrence by its actual period \(n\). The complete
period has lattice map \(T_n\), with inverse \(T_{-n}\).
Its cone map is
\(C_{\rm unwrapped}=T_{-n}C\), with inverse
\(C=T_nC_{\rm unwrapped}\). Therefore an auxiliary
cocharacter \(e\) has tangent and normal weights
\begin{equation}\label{iv:k57:eq:IE.20}
 C_{\rm unwrapped}^{-1}e=C^{-1}T_ne.
\end{equation}
The original-bidisc units restrict to nonzero constants
on the compact central component. Their full normal
linear maps retain these constants, so the auxiliary
action on that component and its normal bundle has
the displayed transported weights.

Use successively \(e=(1,4,16,64)\) and \((1,5,25,125)\).
Every tangent weight at the auxiliary fixed points is
nonzero. Apply the same pushforward to the fixed
component: substitute its auxiliary roots into
\eqref{iv:k57:eq:IE.17} or \eqref{iv:k57:eq:IE.18},
and divide by the product of its tangent weights.
The two resulting sums agree on each compact component.

\item On the exceptional base H put
\[
 w=q_B/q_A,\qquad
 u_\epsilon=(q_A-q_B)/\epsilon=-\mathfrak d(\epsilon),
 \qquad \epsilon=q_A(1-w)/u_\epsilon.
\]
The normal-order matrix is
\(H_\infty=\left(\begin{smallmatrix}2&b\\-a&N-2\end{smallmatrix}\right)\).
The complete periods, including the full unit factors, are
\begin{equation}\label{iv:k57:eq:IE.21}
 \begin{split}
 h(Z,V)&=(q_A^2w u_Q Z,\ q_A^{-a}w^{-a}u_P^aV),\\
 g(Z,V)&=(q_A^bw^b u_P^{-b}Z,\
             q_A^{N-2}w^{-2}(1-w)^NU_gV),\\
 U_g&=2(-1)^{b+1}\lambda_0q_*u_\epsilon^{-N}u_X^{-2}.
 \end{split}
\end{equation}
Their inverse arrows use the reciprocal coefficients
in the recovered period charts. All units come from
the original collision bidisc and restrict to their
nonzero central values on H. The remaining nonconstant
factors, after the displayed \(q_A\) powers, are
\((w,w^{-a})\) and \((w^b,w^{-2}(1-w)^N)\).

For a regular rank-three H face, drop the zero first
base coordinate and form its unimodular matrix \(B_H\).
Its curve has the actual coordinate \(w\), with the
three marked points \(0,1,\infty\) on B,E,A.
The charts and their base inverses can be written as
\[
 \begin{array}{c|cc|c}
 B&x=w&y=q_A&(q_A,q_B)=(y,xy)\\
 E&x=\epsilon/q_A&y=q_A&(\epsilon,t)=(xy,y+xy\tau_+(xy))\\
 A&x=w^{-1}&y=wq_A&(q_A,q_B)=(xy,y).
 \end{array}
\]
These are exact maps on their indicated overlaps.
For the E chart, \(q_A=t-\epsilon\tau_+(\epsilon)\)
gives its displayed inverse and
\(w=1-xu_\epsilon(xy)\). On H its inverse base
coordinate is \(x=(1-w)/u_\epsilon(0)\); the B and A
inverse coordinates are \(x=w\) and \(x=w^{-1}\).
They cover the three points and the common open annuli,
identifying the closed curve with \(\mathbb P^1_w\).

If \((p_j,q_j,s_j)\) is row \(j\) of \(B_H^{-1}\),
the generic normal coordinate is
\(\eta_j=Z^{p_j}V^{q_j}q_A^{s_j}\).
Its physical weight is \(q_j\).

\item An occurrence at period \(n=(n_1,n_2)\) has
the corresponding full row \((p,q,r,s)\). The exact
row identities are
\[
 (p,q)=(p_j,q_j),\qquad s+(p,q)H_\infty n=s_j.
\]
Set
\[
 e_w=p(n_1+bn_2)+q(-an_1-2n_2),\qquad e_1=Nn_2q,
\]
and retain the full coefficient
\[
 \mathcal U_{n,j}
  =(u_Q^{n_1}u_P^{-bn_2})^p
    (u_P^{an_1}U_g^{n_2})^q.
\]
The local holomorphic normal coordinate is
\(\eta_{\rm loc}=c_j\eta_j\), with inverse
\(\eta_j=c_j^{-1}\eta_{\rm loc}\) on the common torus.
The complete frame coefficients in the three sectors are
\[
 \begin{array}{c|l}
 B&c_j=\mathcal U_{n,j}w^{e_w+r}(1-w)^{e_1}\\
 E&c_j=\mathcal U_{n,j}u_\epsilon^{-r}
                    w^{e_w}(1-w)^{e_1+r}\\
 A&c_j=\mathcal U_{n,j}w^{e_w-r+s}(1-w)^{e_1}.
 \end{array}
\]
These formulas follow by substituting the full periods
and the exact base charts into the character row; the
displayed row identity cancels the \(q_A\) power.
The generic normal vector \(\partial_{\eta_j}\) has
coefficient \(c_j\) in the frame
\(\partial_{\eta_{\rm loc}}\).
At infinity put \(x=w^{-1}\): its last coefficient is
\(\mathcal U_{n,j}(-1)^{e_1}
 x^{-e_w+r-s-e_1}(1-x)^{e_1}\).
Thus the three orders of that same meromorphic vector are
\begin{equation}\label{iv:k57:eq:IE.22}
 \begin{array}{c|cc|c}
 \text{sector}&x&y&\text{order at the marked point}\\\hline
 B&w&q_A&e_w+r\\
 E&(1-w)/u_\epsilon&q_A&e_1+r\\
 A&w^{-1}&wq_A&-e_w+r-s-e_1.
 \end{array}
\end{equation}
Each row uses that sector's own occurrence data
\((n,r,s)\). Their sum is the actual normal-line degree. Every full
unit, higher ray height, period and the \((1-w)^N\)
coefficient has remained in the same frame calculation.

\item The auxiliary fibre circles \((1,2,0,0)\) and
\((1,3,0,0)\) commute with the full periods
\eqref{iv:k57:eq:IE.21}, whose coefficients depend
only on the base. On each compact H fixed surface,
their fixed sets are the rank-three curves just described
and isolated chart points. A sector-interior three-face
has base rank two, so its fibre kernel is the
one-dimensional physical line. An independent auxiliary
fibre vector is outside that kernel and gives no further
fixed curve.

For an auxiliary fixed curve let its tangent-normal
weight and degree be \(\eta,d_t\), and the ambient
normal weights and degrees be \((\beta_i,d_i)\).
Substitute
\[
 x_i=\beta_i u+d_i h,\qquad
 p_1(TF)=\eta^2u^2+2\eta d_t hu,\qquad h^2=0
\]
into the \emph{full} polynomial \(\mathscr R\) of
\eqref{iv:k57:eq:IE.18}, including its factor \(1/(24P)\).
Write its result as \(R_0u^2+R_hhu\).
The inverse Euler class is
\[
 (\eta u+d_t h)^{-1}
       =(\eta u)^{-1}-d_t h/(\eta^2u^2),\qquad h^2=0.
\]
Multiplying and taking the coefficient of \(h\),
whose integral on the base curve is one, gives
\begin{equation}\label{iv:k57:eq:IE.23}
 R_h/\eta-R_0d_t/\eta^2.
\end{equation}
Thus the full physical denominator \(24P\) and the
actual auxiliary Euler denominator are both retained.
At an isolated auxiliary fixed point, divide by its
two nonzero tangent weights. The two auxiliary circles
give equal sums on each H component.

The same tangent-weight and degree calculation gives
\(c_1(TF)^2\) and \(c_2(TF)\). On every H surface,
\((c_1^2-2c_2)/3\) and \((c_1^2+c_2)/12\) have their
integral signature and holomorphic Euler values.

\item The resulting complete finite sums are
\begin{equation}\label{iv:k57:eq:IE.24}
 \begin{array}{c|rr|rr|r}
 (a,b,N)&\#\mathrm{interior}&\sum_{\rm int}\mathcal R
        &\#H&\sum_H\mathcal R&\mathrm{combined}\\\hline
 (1,2,8)&2153&9333/16&125&-9301/16&2\\
 (2,1,6)&2147&739&111&-734&5.
 \end{array}
\end{equation}
The H sums contain respectively \(194\) and \(152\)
full-fibre auxiliary fixed curves. Each term is determined
by its primitive ray matrix, period, vertex permutation
and the three complete frame orders above. The two
auxiliary evaluations retain those same data component
by component. Combining these compact sums with the
actual E doubles gives \eqref{iv:k57:eq:IE.15}, with
the orientation and full-family identifications of the
\hyperref[iv:k57:part:stokes]{Stokes calculation} and
\hyperref[iv:k57:part:scalar-order]{scalar-order bordism}.
\end{enumerate}

\end{enumerate}
\end{proof}

\begin{theorem}[The cut relation and paired source-zero classes]\hypertarget{tag-02V4}{}\label{night:P3K.58}
\hypertarget{tag-01UQ}{}\label{iv:correction:P3K.58}
\StatementRecord{night:P3K.58}{false}{02V4}{\SeriesRef{night:P3F.51}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.26}, \SeriesRef{night:P3K.45}, \SeriesRef{night:P3K.49}, \SeriesRef{night:P3K.53}, \SeriesRef{night:P3K.57}, \SeriesRef{night:P3K.62}, \SeriesRef{night:P3K.92}}
\StatementRecord{iv:correction:P3K.58}{proved}{01UQ}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.58}}
Use the marked elliptic source
\[
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad
 G=(0,v),\qquad T_0(v)=v^2-2v,
\]
with line \(M_a=\mathcal O([aG]-[O])\), translation by
\(-bG\), the selected whole-zero \(I_1\) cusp and one
\(III^*\) cap. The cap parameters are
\[
 (a,b,m)=(1,2,4p)\quad\text{or}\quad(2,1,4p-1),\qquad
 p,k\ge1,\quad n\in\{1,-1\},\quad N=km.
\]
Use the finite character and reference annular map of
\cref{night:P3K.49}, including its integer \(d\delta\).
The scalar is \(\lambda(v)=v^N\lambda_0\), where
\(\lambda_0\ne0\) is sufficiently small for the compact
parameter surface below. The two coalescing finite sites
have their ordinary source neighbourhoods. The cusp fan is
\(\mathcal T_0\) or \(J\mathcal T_0\), where \(\mathcal T_0\)
has the initial physical vertical edge and
\(J=\operatorname{diag}(-1,1)\).

For either fan, use the common scalar index with the identities
\(A_{\rm scalar}=A^{\rm scalar}_{\mathcal T}\) and
\(A^{\rm scalar}_{\mathcal T}=A_{\rm scalar}\).
Put
\[
 A_{\rm scalar}=0\quad\text{for }(a,b,m)=(1,2,4p),
 \qquad A_{\rm scalar}=3p-1\quad\text{for }(2,1,4p-1).
\]

On the cover \(v=\rho^2-1\), remove disjoint small discs
about \(-1,0,1\) from \(|\rho|\le R\), with \(R>2\).
The resulting sphere family over this four-holed surface has
the cut relation
\[
 [Z_{\mathcal T}]+[Z_{J\mathcal T}]-1+[I_{\mathcal T}]=0
                   \quad\text{in }\Theta_7\cong\mathbb Z/28.
\]
Here \(Z_{\mathcal T}\) is the positive source-zero return
about \(\rho=1\), and \(I_{\mathcal T}\) is the positive
\(\epsilon=1/\rho\) return with the scalar path
\(\lambda(\rho^2-1)\). The source, Cartier, root and annular
maps identify the return about \(\rho=-1\) with
\(Z_{J\mathcal T}\). The infinity comparison, including
\(D^{-4}\), the reduced doubled period and the scalar
cochain, gives
\[
 \begin{array}{c|c|c}
 (a,b,m)&I_{\mathcal T}&Z_{\mathcal T}+Z_{J\mathcal T}\\\hline
 (1,2,4p)&0&1\\
 (2,1,4p-1)&-1-2k(3p-1)&2+2k(3p-1).
 \end{array}
\]
These conclusions hold for both signs of \(n\) and both
fans. Under the family isomorphism of \cref{night:P3K.49},
one positive \(u\)-loop gives three positive \(v\)-loops.
The source-zero conclusion is the displayed paired sum.
\end{theorem}
\begin{proof}\leavevmode\par

\medskip\noindent\textbf{The bounded source and cap family.}
\phantomsection\label{iv:k58:part:bounded-family}

Denote the four-holed surface in the statement by \(B_R\).
The two points above \(v=1/8\) are
\(\rho=\pm3/(2\sqrt2)\), so both lie inside \(R>2\).
They are included. Their source,
line and cap charts extend by \cref{night:P3K.53}; the
colliding fibres there have ordinary source neighbourhoods.
Choose a closed \(v\)-disc containing the image of \(B_R\)
in its interior, and a slightly larger open disc \(\Omega\).
The cubic discriminant and its parameter discriminant are
\begin{equation}\label{iv:k58:eq:source-discriminants}
 \begin{split}
 d_v(T)&=-4T^3+(1-2v)^2T^2+18(1-2v)v^2T
             -4(1-2v)^3v^2-27v^4,\\
 \operatorname{disc}_T d_v
       &=16v^2(v+1)^6(1-8v)^3.
 \end{split}
\end{equation}
Its selected root is \(T_0=v^2-2v\). Thus the excluded
parameter values are \(v=0,-1\), with lifts
\(\rho=\pm1,0\); the remaining collision at \(v=1/8\)
is the disc extension just cited. The finite critical
values are uniformly bounded on \(\overline\Omega\), by the
root bound for this fixed-degree polynomial. Choose a
cap-overlap annulus \(C\) outside that bound.

Put \(q_\infty=T^{-1}=z^m\). On a punctured root sheet
the source map and its inverse are
\begin{equation}\label{iv:k58:eq:root-source}
 (x',y',z,v)\longmapsto
 (X,Y,T,v)=(z^{-2p}x',z^{-3p}y',z^{-m},v),
 \qquad (x',y')=(z^{2p}X,z^{3p}Y).
\end{equation}
The chosen \(m\)-th root of \(T^{-1}\) specifies the
inverse sheet. Substitution gives the complete root equations
\begin{equation}\label{iv:k58:eq:root-equations}
 y'^2=x'^3+(1-2v)z^{2p}x'^2+
 \begin{cases}x',&m=4p,\\zx',&m=4p-1,\end{cases}
 +v^2z^{6p},\qquad G'=(0,vz^{3p}).
\end{equation}
For \(\zeta_m=e^{2\pi i/m}\), the deck and its inverse are
\[
 D(x',y',z)=(\zeta_m^{2p}x',\zeta_m^{3p}y',\zeta_mz),
 \qquad
 D^{-1}(x',y',z)=(\zeta_m^{-2p}x',\zeta_m^{-3p}y',\zeta_m^{-1}z).
\]
They preserve \(X,Y,T\) in \cref{iv:k58:eq:root-source}.
The good central curve is \(y'^2=x'^3+x'\). In the
reduced case, the two blowup charts are
\[
 \begin{array}{ll}
 x'=zu,\ y'=zw:
 &w^2=zu^3+(1-2v)z^{2p}u^2+u+v^2z^{6p-2},\\
 z=x'c,\ y'=x'd:
 &d^2=x'+(1-2v)(x'c)^{2p}+c+v^2x'^{6p-2}c^{6p}.
 \end{array}
\]
Their blowdowns are the displayed substitutions, with inverse
division on \(z\ne0\) and \(x'\ne0\). On their overlap,
\[
 u=c^{-1},\quad w=d/c,\quad z=x'c;
 \qquad c=u^{-1},\quad d=w/u,\quad x'=zu.
\]
The tangent cone is \(y'^2=x'z\); these two charts cover
its exceptional conic. At every point of that conic, the
first equation has derivative \(-1\) in \(u\), and the
second has derivative \(-1\) in \(c\). Their smooth resolutions and
the marked section therefore vary holomorphically on the
same product with \(\Omega\).

Apply the root and Cartier maps of
\hyperref[iv:f51:part:root-models]{the full starred root models}
and \hyperref[iv:f51:part:cartier-maps]{their Cartier correspondence} of \cref{night:P3F.51}
to \cref{iv:k58:eq:root-equations}. In the good branch the
compared line is \(\mathcal O([G']-[O])\), with the
point/zero exceptional-divisor correction of
\cref{iv:f51:eq:S51.12}; in the reduced branch it is
\(\mathcal O([2G']-[O])\), with its whole-fibre divisor
and full base unit. On a common Cartier chart the line
arrow has the complete divisor-frame coefficient \(a_j\)
given by that correspondence. Explicitly, if \(f_j,g_j\)
are the local Cartier equations after its exceptional
correction, the coefficient in frames \(f_j^{-1},g_j^{-1}\)
is \(a_j=g_j/f_j\). Thus its two arrows are multiplication
by \(a_j\) and \(a_j^{-1}\) in the corresponding line
modules. The exceptional characters and the full units
occur in \(f_j,g_j\). Conjugating the deck or a source
translation by these arrows includes both coefficients,
the inverse coefficient being evaluated at the recovered
source point.

On the ordinary point line put \(q_1=T-T_0\) and
\(r_j(P)=X(P-jG)\).
The suspension and its recovered-source inverse are
\begin{equation}\label{iv:k58:eq:suspension-inverse}
 \begin{split}
 B_0(P,w)&=\left(P-bG,
       \frac{2(-1)^{b+1}q_1}{r_1(P)r_2(P)}w\right),\\
 B_0^{-1}(P,w)&=\left(P+bG,
       \frac{r_1(P+bG)r_2(P+bG)}{2(-1)^{b+1}q_1}w\right).
 \end{split}
\end{equation}
For \(a=1,b=2\) this is the square of the primitive
lift of \cref{iv:k49:eq:primitive-inverse}, with factor
\(-2q_1\). For \(a=2,b=1\), conjugate its tensor square
by the point-to-tensor arrow
\(\mathcal R(P,w)=(P,r_1(P)w)\), whose inverse divides
by \(r_1(P)\). The coefficient of
\(2q_1\mathcal R^{-1}U_2\mathcal R\) is exactly the
one in \cref{iv:k58:eq:suspension-inverse}.
The Cartier module maps above extend these arrows and
their inverses to the root line.

For the cap norm choose the central division branch
\(mR=bG'\) used in \cref{night:P3K.49}.
In the good branch its central point is the identity. In
the reduced \(III\) branch, \(m\) is odd and its central
component is the component of \(G'\). Multiplication by
\(m\) has nonzero differential on either smooth group,
so these branches extend on a uniform root neighbourhood
times \(\Omega\). Uniqueness of the central branch gives
\(DR=R\), so its deck conjugates cover the same translation.
If \(L_*\) is the Cartier lift of \(t_{-R}\),
the finite-character lift and reciprocal are
\[
 L=\frac1m\sum_{j=0}^{m-1}\chi^{-j}D^jL_*D^{-j}
     =a(z,v)L_*,\qquad L^{-1}=L_*^{-1}a(z,v)^{-1},
 \qquad DLD^{-1}=\chi L.
\]
Here \(\chi\) is the character of this line lift. The
\hyperref[iv:k49:part:fourth-translation]{central commutator calculation}
gives \(\chi=1\) in both branches. The prescribed finite
cap character remains in the full deck lift and the choice
of norm root below. The projection has the nonzero central
value of \(L_*\); after shrinking, its coefficient \(a\) is the full
nonvanishing unit. Write \(B_0=\beta(z^m,v)L^m\).
Let \(f_0(v)\) be the nonzero central coefficient of
\(L\) in the central line frames. For the norm root
\(\nu\) of \cref{iv:k58:eq:finite-norm}, the changes
\[
 (L,\beta,\nu)\longmapsto
 (f_0^{-1}L,f_0^m\beta,f_0^{-n}\nu),\qquad
 (L,\beta,\nu)\longmapsto
 (f_0L,f_0^{-m}\beta,f_0^n\nu)
\]
are reciprocal and preserve both \(B_0=\beta L^m\)
and \(A_0=\nu^{-1}L^nD\). Use the resulting central
coefficient one for \(L\). On the good central curve,
translation by \(G'=(0,0)\) is
\((x',y')\mapsto(1/x',-y'/x'^2)\), with itself as
inverse. Hence \(x'(P-G')x'(P)=1\), and the square
of the primitive line lift is one. The factor \(-2q_1\)
in \cref{iv:k58:eq:suspension-inverse}, with
\(q_1z^{4p}=1-T_0z^m\), gives \(\beta(0,v)=-2\).

For the reduced point line put
\[
 \psi(P)=\frac{vY(P)+v^2}{X(P)}+\frac T2.
\]
The addition formula gives
\(r_1(P)r_2(P)=2\psi(P-G)\). Thus the full input
coefficient is \(q_1/\psi(P-G)\), with reciprocal
\(\psi(P)/q_1\) on translation by \(+G\).
On either reduced root component,
\(z^m\psi(P)\) tends to \(1/2\): the term
\((vY+v^2)/X\) has smaller pole order than \(T=z^{-m}\)
in the displayed root charts. The full Cartier arrows
extend this equality at the section divisors. Since
\(q_1z^m\) tends to one, \(\beta(0,v)=2\).
The formulas also hold at \(v=0\), where \(\psi=T/2\).
After one uniform
shrinking, \(\beta/\beta(0,v)\) lies in a disc about one
for \(v\in\overline\Omega\). Its analytic logarithm gives the
chosen full norm root \(\nu\), with
\begin{equation}\label{iv:k58:eq:finite-norm}
 \nu^m=\chi^{nm(m-1)/2}\beta^{-n},\qquad
 A_0=\nu^{-1}L^nD,\qquad A_0^{-1}=D^{-1}L^{-n}\nu.
\end{equation}
The finite sum and this analytic root have the prescribed
reference values. Multiplication of the operators proves
\(A_0^m=B_0^n\) and \([A_0,B_0]=1\), including the
even-order character factor. All these equations are
holomorphic in \(v\) on \(\Omega\).

At the reference scalar use
\(\Gamma=r_0^nA_0\), \(\Lambda=\lambda_0B_0\), where
\(r_0^m=\lambda_0\); then \(\Gamma^m=\Lambda^n\).
The ordinary and cap quotients over \(C\times\Omega\) are
smooth proper torus families. On each angular chart of
\(C\), a chosen root sheet and the Cartier arrow give a
local comparison \(E_i\). An element
\(\Gamma^i\Lambda^j\) fixing that sheet has \(i=m\ell\),
and equals \(\Lambda^{n\ell+j}\); hence this chart has
precisely the ordinary quotient by \(\Lambda\) as its source. Make
\(E_i\) equal to the fixed reference map at \(v_*\).
The construction in
\hyperref[iv:k49:part:annular-marking]{the annular-marking comparison} of \cref{night:P3K.49}
then applies on this entire disc: the overlap translations
have Lie logarithms \(\ell_{ij}\) zero at \(v_*\), and
their ordinary and finite cyclic discrepancies are integral
periods zero there. They remain zero on \(\Omega\). With the
fixed-contour solution \(\ell_{ij}=b_i-b_j\), the maps
and inverse maps are
\begin{equation}\label{iv:k58:eq:annular-reference}
 F_0|_{C_i}=\exp(-b_i)E_i,\qquad
 F_0^{-1}|_{C_i}=E_i^{-1}\exp(b_i).
\end{equation}
They agree on overlaps and at the reference parameter.
Their full line lifts have the form
\[
 (P,w)\longmapsto(\phi(P),a(P)w),\qquad
 (P',w')\longmapsto
 (\phi^{-1}(P'),a(\phi^{-1}(P'))^{-1}w').
\]
The integral annular cochain is constant in its transported
lattice, so it is the reference \(d\delta\), including the
reduced doubled period. This defines \(F_0\) across
\(v=0\) at the reference scalar; its restriction to the
punctured parameter surface is used with \(\lambda(v)\).

At the selected fibre the normalization map and its
rational inverse on the smooth locus are
\begin{equation}\label{iv:k58:eq:node-normalization}
 X=s^2-1,\qquad Y=s(s^2-\rho^2),\qquad
 s=Y/(X-v),\qquad Z=\frac{s-\rho}{s+\rho},\qquad
 s=\rho\frac{1+Z}{1-Z}.
\end{equation}
The last two formulas are reciprocal projective-coordinate
maps on the normalization. The source formulas follow
from \(Y^2=(X-v)^2(X+1)\). The two preimages of the node
are \(s=\pm\rho\); the zero section is \(s=\infty\),
and \(G\) is \(s=-1\). Consequently its nodal Tate
coordinate is \(P_G=(1+\rho)/(1-\rho)\).

At the selected height \(q_1=0\), the invariants obey
\[
 c_4|_{q_1=0}=16\rho^4,\qquad
 (\partial_Td_v)(T_0)=-4v\rho^6.
\]
The inverse Tate \(j\)-series therefore gives the complete
analytic period \(Q=q_1u(q_1,\rho)\), where
\begin{equation}\label{iv:k58:eq:RG.1}
 u(0,\rho)=-\frac{v}{64(v+1)^3}
            =-\frac{\rho^2-1}{64\rho^6}.
\end{equation}
Its inverse \(q_1=Q_\rho^{-1}(Q)\) exists on a uniformly
small collar, because this derivative is nonzero on
\(B_R\). In the marked Tate-to-Weierstrass map of
\hyperref[iv:f54:part:tate-line]{the full Tate and line comparison} of \cref{night:P3F.54},
write its short coordinates as \((x_T,y_T)\). The
source arrow and inverse are
\[
 X=\sigma^2x_T-(1-2v)/3,\quad Y=\sigma^3y_T;
 \qquad x_T=\sigma^{-2}(X+(1-2v)/3),\quad y_T=\sigma^{-3}Y,
\]
where
\[
 \sigma=2\rho\left(\frac{c_{4,S}}{16\rho^4c_{4,T}(Q)}\right)^{1/4}.
\]
The parenthesized unit equals one on \(q_1=0\); its
fourth root has that value. This specifies the full map
and the branch on the \(\rho\)-surface. The equality of
the \(j\)-invariants and
\(c_4^3-c_6^2=1728\Delta\) give the equality of the
short cubic coefficients: the sign of \(c_6\) agrees
at \(q_1=0\), where \(c_{6,S}=-64\rho^6\), and hence
on the collar. The lift of \(G\)
has the nodal value \(P_G\); multiplication by \(Q^j\)
has limit zero or infinity for \(j\ne0\), so this value
selects its unique lift on the collar. For the point \(aG\)
use its multiplicative power \(P=P_G(q_1,\rho)^a\).
The full line factor is
\[
 f_P(Z)=\frac{\Theta(Z/P;Q)}{\Theta(Z;Q)},\qquad
 \Theta(Z;Q)=(1-Z)\prod_{j\ge1}(1-Q^j)(1-Q^jZ)(1-Q^j/Z).
\]
It has divisor \((P)-(O)\) and multiplier \(P\).
Multiplication by \(f_P\) and \(f_P^{-1}\) gives the
reciprocal Cartier module maps; the period arrow is
\((Z,V)\mapsto(QZ,PV)\), with inverse
\((Z,V)\mapsto(Q^{-1}Z,P^{-1}V)\). Thus the entire
units \(u(q_1,\rho)\), \(P_G(q_1,\rho)\) and their
windings occur in the source, line and fan transitions.

These maps define the fixed fan over \(B_R\). On every
finite cap put \(r=v^kr_0\), \(r_0^m=\lambda_0\),
\(A=r^nA_0\) and \(B=r^mB_0\). Define
\(K=A^n=rA_0^n\). Since \(n^2=1\), its inverse
generator expressions are \(K^m=B\) and \(K^n=A\).
The cap quotient by \(A,B\) is therefore the quotient
by \(K\), whose inverse arrow is \(K^{-1}=A^{-n}\).
The full maps and their inverses have bounded norms on
the compact source tubes. Choose \(|r_0|\) so that
\(\max_{B_R}|v|^k|r_0|\sup\|A_0^n\|<1\), together
with the ordinary suspension bound. Strict decrease of the
norm makes every nonzero iterate act freely, and its compact
fundamental norm shells give properness together with the
finite quotient charts.
The root resolutions, unimodular fan charts and the
disc extension at \(v=1/8\) prove smoothness over \(B_R\).
Their physical line multiplication commutes with every
map. The fixed-fibre sphere criterion of
\cref{night:P3F.51} and its disc extension in
\cref{night:P3K.53} therefore give this sphere family.

\medskip\noindent\textbf{The scalar cut and reciprocal closing arrows.}
\phantomsection\label{iv:k58:part:endpoint-square}

On parameter and source-base cuts put
\[
 \tau=\frac{\log v}{2\pi i},\qquad
 s_\infty=\frac{\log q_\infty}{2\pi i},\qquad
 h=1-T_0(v)q_\infty,\qquad q_1=q_\infty^{-1}h.
\]
For the unit period \(\delta\) of physical line
multiplication, the ordinary-to-cap map is
\[
 F_\tau=\exp(nk\tau s_\infty\delta)F_0,\qquad
 F_\tau^{-1}=F_0^{-1}\exp(-nk\tau s_\infty\delta).
\]
Here \(\exp(c\delta)\) multiplies the line by
\(e^{2\pi i c}\). In particular the inverse first
subtracts the cap-side translation, then applies
\(F_0^{-1}\). For an integer \(w\), the forward maps
from the \(\tau\)-chart to the \(\tau+w\)-chart are
\begin{equation}\label{iv:k58:eq:RG.2}
 R_w^{\rm ord}(P,\xi)=(P,q_1^{nkw}\xi),\qquad
 R_w^{\rm cap}(P,\xi)=(P,h^{nkw}\xi).
\end{equation}
Their inverses are \(R_{-w}^{\rm ord}\) and
\(R_{-w}^{\rm cap}\). Since \(F_0\) commutes with
physical multiplication and
\(q_\infty^{nkw}q_1^{nkw}=h^{nkw}\), the complete
square and its reciprocal are
\begin{equation}\label{iv:k58:eq:RG.3}
 F_{\tau+w}R_w^{\rm ord}=R_w^{\rm cap}F_\tau,
 \qquad
 R_{-w}^{\rm ord}F_{\tau+w}^{-1}
       =F_\tau^{-1}R_{-w}^{\rm cap}.
\end{equation}
The cap function \(h\) is a nonzero function of
\(z^m\), so these maps commute with the full root deck,
norm and line arrows. In its chain coordinates the cap
map is \((X_j,Y_j)\mapsto(h^{nkw}X_j,h^{-nkw}Y_j)\),
with reciprocal inverse. At the selected cusp use
\hyperref[iv:k58:part:source-zero-closing]{the fan closing maps}
with \(L=nkw\): their integral chart shift and full
bounded source/line coefficient give the extension of
\(R_w^{\rm ord}\), and \(L\mapsto-L\) gives its
inverse. Thus \cref{iv:k58:eq:RG.3} is a square of the
completed local models, with the same finite characters.

The scalar root is the single-valued function
\(r=v^kr_0\); hence \(A=r^nA_0\), \(B=r^mB_0\)
and \(A^m=B^n\). The gluing arrows obey
\(R_{w+w'}=R_{w'}R_w\). For a lifted path \(\gamma\)
whose endpoint has logarithm \(\tau+w\), let
\(P_\gamma\) be its forward transport. The physical
return is \(R_w^{-1}P_\gamma\), an arrow from its
initial fibre to itself.

Finally \(v=(\rho-1)(\rho+1)\), while at infinity
\(v=\epsilon^{-2}(1-\epsilon^2)\). The unit factors
have zero winding on sufficiently small circles, giving
\begin{equation}\label{iv:k58:eq:RG.4}
 \begin{array}{c|rrrr}
 \text{puncture}&-1&0&1&\infty\\\hline
 \operatorname{wind}v&1&0&1&-2\\
 \operatorname{wind}r&k&0&k&-2k.
 \end{array}
\end{equation}
The last column uses the positive \(\epsilon\)-circle;
its \(\rho\)-circle is clockwise.

\medskip\noindent\textbf{The source-zero closing on the cusp and cap charts.}
\phantomsection\label{iv:k58:part:source-zero-closing}

Use the two-node source and full Cartier comparison of
\cref{iv:k60:eq:DZ.1}, with \(q=q_1=T-T_0(v)\).
The identity coordinate dictionary and its inverse are
\(q_1=q\), \(q=q_1\), with the same marked source point,
point line and tensor frame. Explicitly,
\[
 T_1(v)=\frac{1+4v-(1-8v)^{3/2}}8,\qquad
 q_2=q+T_0(v)-T_1(v),\qquad T_1-T_0=4v+O(v^2),
\]
where the square root is one at zero. On a closed small
parameter annulus about \(v=0\), choose the common \(q\)-disc
of radius less than half the minimum of \(|T_1-T_0|\).
Then \(q_2\ne0\) throughout that product, and
\(q\mapsto tq\), \(0\le t\le1\), preserves it.
The full periods and their inverses on the dense torus are
\begin{equation}\label{iv:k58:eq:RG.4a}
 \begin{aligned}
 H(Z,V,q)&=(\kappa qZ,\alpha V,q),&
 H^{-1}(Z,V,q)&=(Z/(\kappa q),V/\alpha,q),\\
 B(Z,V,q)&=(gZ,\eta qV,q),&
 B^{-1}(Z,V,q)&=(Z/g,V/(\eta q),q),\\
 \kappa&=q_2u_Q,&\alpha&=P^a,\\
 g&=P^{-b},&\eta&=2(-1)^{b+1}\lambda_0v^Nc_X^{-2},\\
 P&=q_2^{-1}u_P,&c_X&=q_2u_X.
 \end{aligned}
\end{equation}
The nonzero units \(u_Q,u_P,u_X\) and their extending
logarithms are the complete two-node functions; the source
and line arrows, including both point-to-tensor factors
when \(a=2\), are those of the cited comparison.
The periods extend by their integral cone translations,
whose inverses use the opposite translation and reciprocal
units. Every coefficient in an inverse is evaluated at the
same recovered \(q,v\).

A positive \(v\)-loop has \(q_2\)-winding one, since at
\(q=0\) the latter has a simple zero in \(v\), and the
displayed \(q\)-homotopy preserves its nonvanishing. Thus
\begin{equation}\label{iv:k58:eq:RG.4b}
 W=\begin{pmatrix}
 \operatorname{wind}\kappa&\operatorname{wind}g\\
 \operatorname{wind}\alpha&\operatorname{wind}\eta
 \end{pmatrix}
 =\begin{pmatrix}1&b\\-a&N-2\end{pmatrix},\qquad
 \operatorname{tr}W=N-1.
\end{equation}
Near \(\rho=1\), the parameter map \(v=\rho^2-1\)
has derivative two, so this is the positive source-zero turn.

For completeness, the normal-frame calculation is the
restriction of the full edge maps
in \cref{iv:k60:eq:DZ.8,iv:k60:eq:edge-inverses} to their
normal derivatives at \(q=0\). In the first triangle
\((x_0,x_1,x_2)\) use the ordered curve and normal
coordinates
\[
 (x_1;x_0,x_2),\qquad(x_2;x_0,x_1),\qquad(x_0;x_1,x_2).
\]
In the second triangle \((y_0,y_1,y_2)\), the corresponding
normal-frame coordinates are
\[
 (\kappa_0y_2;\eta_0y_1,y_0),\quad
 (\eta_0y_1;\kappa_0y_2,y_0),\quad
 (y_0;\eta_0y_1,\kappa_0y_2),
\]
where a subscript zero means evaluation at \(q=0\).
The inverse permutations divide by the displayed nonzero
coefficients. Differentiating the full edge maps gives
\[
 z_i'=z_i^{-1},\qquad \mathbf n'=z_iD_i\mathbf n,
 \qquad z_i=(z_i')^{-1},\quad
 \mathbf n=z_i'D_i^{-1}\mathbf n',
\]
with
\[
 D_0=\operatorname{diag}(\eta_0/\alpha_0,\kappa_0\alpha_0),\quad
 D_1=\operatorname{diag}(\kappa_0/g_0,g_0\eta_0),\quad
 D_2=\operatorname{diag}(\eta_0,\kappa_0).
\]
All three determinants are \(\kappa_0\eta_0\), of winding
\(N-1\). For a based diagonal loop write each entry as
\(e^{2\pi id_j\tau}e^{f_j(\tau)}\), where \(f_j\) is
periodic and zero at the basepoint. Replacing \(f_j\) by
\((1-s)f_j\) gives an explicit invertible loop homotopy,
whose inverse negates both exponents. In the real coordinate
\(q_H=n_0+j\overline{n_1}\), the remaining phase loop is
\[
 q_H\longmapsto
 e^{\pi i(d_1+d_2)\tau}q_He^{\pi i(d_1-d_2)\tau}.
\]
Its inverse is \(q_H\mapsto e^{-\pi i(d_1+d_2)\tau}
q_He^{-\pi i(d_1-d_2)\tau}\). The lifted path in
\(\operatorname{Spin}(4)=S^3\times S^3\) ends at
\(((-1)^{d_1+d_2},(-1)^{d_1+d_2})\); the covering has
kernel \(\{(1,1),(-1,-1)\}\). Hence the real normal-loop
class is \(N-1\pmod2\), and is nonzero when \(N\) is even.

Put \(L=nk\). The actual forward line arrow in
\cref{iv:k58:eq:RG.2} and its inverse are
\begin{equation}\label{iv:k58:eq:RG.4c}
 R(Z,V,q)=(Z,q^LV,q),\qquad
 R^{-1}(Z,V,q)=(Z,q^{-L}V,q).
\end{equation}
For the two triangle charts
\[
 T^+_{i,j}:\quad q=x_0x_1x_2,\ Z=q^ix_1,\ V=q^jx_2;
 \qquad
 T^-_{i,j}:\quad q=y_0y_1y_2,\ Z=q^iy_0y_1,\ V=q^jy_0y_2,
\]
the arrow \(R\) sends \((i,j)\) to \((i,j+L)\) with
all three coordinates unchanged. Its inverse shifts by
\(-L\). Return to the chosen representative with the
full period \(B^{-L}\). The resulting map and reciprocal are
\begin{equation}\label{iv:k58:eq:RG.4d}
 E=B^{-L}R:\ (Z,V,q)\longmapsto(g^{-L}Z,\eta^{-L}V,q),
 \qquad E^{-1}(Z,V,q)=(g^LZ,\eta^LV,q).
\end{equation}
Their complete triangle formulas are
\begin{equation}\label{iv:k58:eq:RG.4e}
 \begin{aligned}
 E^+(x_0,x_1,x_2)&=((g\eta)^Lx_0,g^{-L}x_1,\eta^{-L}x_2),\\
 (E^+)^{-1}(x_0,x_1,x_2)&=((g\eta)^{-L}x_0,g^Lx_1,\eta^Lx_2),\\
 E^-(y_0,y_1,y_2)&=((g\eta)^{-L}y_0,\eta^Ly_1,g^Ly_2),\\
 (E^-)^{-1}(y_0,y_1,y_2)&=((g\eta)^Ly_0,\eta^{-L}y_1,g^{-L}y_2).
 \end{aligned}
\end{equation}
Both products remain \(q\), so these inverse coefficients
are evaluated at the recovered original height. They are
invertible on the full toric boundaries in these charts.
For any other periodic fan, the pullback of a character
\(Z^{\ell_1}V^{\ell_2}q^{\ell_3}\) by \(R\) is \(Z^{\ell_1}V^{\ell_2}q^{\ell_3+L\ell_2}\);
the inverse has \(\ell_3-L\ell_2\). This is the dual of the
height-one vertex translation \((i,j)\mapsto(i,j+L)\).
The bounded map \(E\) multiplies that character by
\(g^{-L\ell_1}\eta^{-L\ell_2}\), and its inverse by
\(g^{L\ell_1}\eta^{L\ell_2}\). These multiplicative units preserve
every semigroup relation and identify each translated
cone ring, including its boundary faces. They also prove
equivariance with both full period maps.

The parameter collars retain these whole functions. Write
\(v(\tau)=v_*e^{2\pi i\tau}\) on an interval containing
\([0,1]\), and let \(E_s\) denote the map in
\cref{iv:k58:eq:RG.4d} at \(v(s)\). Choose logarithms
\(\Lambda=\log g\), \(\Omega=\log\eta\) on the cut
disc times this interval and a cutoff \(\chi\) equal to
zero and one on the initial and terminal collars. Set
\[
 \beta_\tau=e^{L\chi(\tau)\Lambda},\qquad
 \zeta_\tau=e^{L\chi(\tau)\Omega},\qquad
 C_\tau(Z,V,q)=(\beta_\tau Z,\zeta_\tau V,q).
\]
The inverse uses \((\beta_\tau^{-1},\zeta_\tau^{-1})\)
at the same base point. Its two triangle maps are
\[
 ((\beta\zeta)^{-1}x_0,\beta x_1,\zeta x_2),\qquad
 (\beta\zeta y_0,\zeta^{-1}y_1,\beta^{-1}y_2),
\]
with inverses
\[
 (\beta\zeta x_0,\beta^{-1}x_1,\zeta^{-1}x_2),\qquad
 ((\beta\zeta)^{-1}y_0,\zeta y_1,\beta y_2).
\]
Since \(L\) is an integer, the logarithm increments
disappear on the terminal collar. Thus
\begin{equation}\label{iv:k58:eq:closing-collar}
 C_s=1,\qquad C_{1+s}=E_s^{-1},\qquad
 C_{1+s}E_s=C_s.
\end{equation}
These are equalities of full germs, including every
parameter and spatial derivative. They are the applied
closed-collar maps of \cref{iv:k60:eq:DZ.5,iv:k60:eq:DZ.6};
they commute with the full periods and physical circle.

The cap arrow is \(S(X_j,Y_j)=(h^LX_j,h^{-L}Y_j)\),
with \(S^{-1}(X_j,Y_j)=(h^{-L}X_j,h^LY_j)\).
Here \(h=1-T_0q_\infty\) is the full unit and
\(q=q_\infty^{-1}h\), as in
\cref{iv:k58:eq:RG.3}. It fixes the source point and
commutes with the finite root action, since \(h\) is a
function of \(q_\infty=z^m\). The annular map and its
inverse from \cref{iv:k58:eq:annular-reference} give
\begin{equation}\label{iv:k58:eq:closing-cap-square}
 F_{\tau+1}R=SF_\tau,\qquad
 R^{-1}F_{\tau+1}^{-1}=F_\tau^{-1}S^{-1}.
\end{equation}
To express this square in the bounded representative,
let \(B_{\rm cap}=r^mB_0\) be the cap suspension period,
with inverse \(B_0^{-1}r^{-m}\), carried by the same
annular source/line map. Its full coefficient and root
character are the ones in the preceding bounded family.
Period equivariance gives the lifted squares
\[
 F_{\tau+1}E=B_{\rm cap}^{-L}SF_\tau,\qquad
 E^{-1}F_{\tau+1}^{-1}=F_\tau^{-1}S^{-1}B_{\rm cap}^{L}.
\]
The quotient projections satisfy \(\pi E=\pi R\) and
\(\pi_{\rm cap}B_{\rm cap}^{-L}S=\pi_{\rm cap}S\),
which recovers \cref{iv:k58:eq:closing-cap-square} on
the family quotient. Hence the physical return is
\(R^{-1}P_\gamma\), represented in the cusp charts by
\(E^{-1}\) after transport; its inverse is
\(P_\gamma^{-1}R\). All cap and annular inverse factors
occur in the orders displayed above.

Finally the reflection in
\hyperref[iv:k58:part:reflection]{the next part} carries
these maps to the opposite source-zero lift. Its full
arrow and inverse are \(\mathcal R(Z,V,q)=(Q/Z,V,q)\)
at the two parameter values, where \(Q=\kappa q\).
Its character pullback is
\(Z^{\ell_1}V^{\ell_2}q^{\ell_3}\mapsto
\kappa^{\ell_1}Z^{-\ell_1}V^{\ell_2}q^{\ell_3+\ell_1}\);
the reverse substitution has the reciprocal unit and
restores each character. On the target periods
\(\kappa'=\kappa\), \(g'=g^{-1}\), \(\eta'=\eta\), \(\alpha'=\alpha^{-1}\),
and
\[
 \mathcal R H\mathcal R^{-1}=(H')^{-1},\qquad
 \mathcal R B\mathcal R^{-1}=B',\qquad
 \mathcal R E\mathcal R^{-1}(Z,V,q)=(g^LZ,\eta^{-L}V,q).
\]
The last map is exactly \((B')^{-L}R\), with reciprocal
\((g^{-L}Z,\eta^LV,q)\). The cap map and full annular
square are carried by the same reflection. Its height-one
fan map is \(x\mapsto Jx+e_1\), with itself as inverse,
and its positive complex local degree preserves the
parameter orientation. This supplies the complete closing
of the return for \(J\mathcal T\) used in the cut relation.

\medskip\noindent\textbf{Reflection of the full marked fan family.}
\phantomsection\label{iv:k58:part:reflection}

The parameters \(\rho\) and \(-\rho\) have the same
\(v=\rho^2-1\), marked Weierstrass source, point line
\(M_a\), finite cap and character. On the selected Tate
collar put \(Q=\kappa q_1\) and \(P=P_G^a\), with the
complete units of the bounded-family construction. The
two ordered normalization coordinates are related by
\begin{equation}\label{iv:k58:eq:RG.5}
 \mathcal R_\rho(Z,V,q_1)=(Q/Z,V,q_1),\qquad
 \mathcal R_{-\rho}\mathcal R_\rho=1.
\end{equation}
The target marked point is \(P^{-1}\). To verify the line
coefficient, apply the full theta identities of
\cref{iv:k45:eq:RF.1,iv:k45:eq:RF.2} to
\(f_P(Z)=\Theta_Q(Z/P)/\Theta_Q(Z)\). Their actual arrows
and inverses are
\[
\begin{gathered}
J_P(Z,V)=(Z^{-1},PV),\quad
 J_P^{-1}(Z',V')=((Z')^{-1},P^{-1}V'),\\
D(Z',V')=(QZ',P^{-1}V'),\quad
 D^{-1}(Z',V')=(Q^{-1}Z',PV').
\end{gathered}
\]
Thus \(DJ_P=\mathcal R_\rho\); the two line factors
cancel. Equivalently,
\[
 \frac{\Theta_Q(QP/Z)}{\Theta_Q(Q/Z)}
       =\frac{\Theta_Q(Z/P)}{\Theta_Q(Z)}.
\]
These equalities act in the Cartier fractional modules,
including their divisor loci. In the ordinary Weierstrass
charts the same arrow is the identity of the marked source
and its divisor. For \(a=2\) it therefore also carries the
complete point-to-tensor coefficient \(X(P_0-G)\) at each
source point \(P_0\), and the reciprocal at the recovered
point. On the finite root and cap charts it is the identity
in the original \(v\)-dependent charts, with the same
Cartier and finite-character arrows.

For example, write the full collar periods as
\(H(Z,V)=(QZ,PV)\) and \(B(Z,V)=(gZ,cV)\).
On the target they are
\(H'(Z,V)=(QZ,P^{-1}V)\),
\(B'(Z,V)=(g^{-1}Z,cV)\), where \(c\) is the entire
suspension coefficient, including its scalar and height.
Direct substitution gives
\[
 \mathcal R_\rho H=(H')^{-1}\mathcal R_\rho,
 \qquad \mathcal R_\rho B=B'\mathcal R_\rho.
\]
Each inverse divides by the displayed full coefficients
at the same recovered base point. On matched logarithm
charts the ordinary-to-cap maps satisfy
\[
 F_{\tau,-\rho}\mathcal R_\rho=F_{\tau,\rho},\qquad
 \mathcal R_\rho^{-1}F_{\tau,-\rho}^{-1}=F_{\tau,\rho}^{-1}.
\]
Here both logarithms have the same \(v\). On changing that
logarithm, the two sides commute with the full ordinary and
cap arrows of \cref{iv:k58:eq:RG.2,iv:k58:eq:RG.3}, since
\(q_1,h\) and physical line multiplication are fixed.

For every integral character the toric pullback is
\[
 Z^rV^sq_1^t\longmapsto
       \kappa^r Z^{-r}V^sq_1^{t+r}.
\]
The exponent map \((r,s,t)\mapsto(-r,s,t+r)\) is its own
inverse. In the reverse composition the coefficient is
\(\kappa^{-r}\), so both the character and its full unit
are recovered. The dual cone map and its inverse are
\[
 (x_Z,x_V,h)\longmapsto(-x_Z+h,x_V,h).
\]
On height one this is \(x\mapsto Jx+e_1\), where
\(J=\operatorname{diag}(-1,1)\). The translation by \(e_1\)
is precisely the target period \(D\) printed above, with
its full line factor and reciprocal. Consequently these
semigroup-ring maps give
\(\mathcal X_{\mathcal T,\rho}\to
\mathcal X_{J\mathcal T,-\rho}\) on the completed fan
quotients. They are reciprocal on every cone, on the
ordinary exterior and on the finite cap. Their holomorphic
maps preserve complex orientation and commute with the
physical circle. The parameter map \(\rho\mapsto-\rho\)
has positive complex local degree one.

Choose connections on the disjoint union of the two fan
families and average them under this order-two arrow and
the physical circle. Their transports then commute with
\(\mathcal R\). If \(C\) is its restriction at a chosen
point of a small circle about \(-1\), it carries that
positive circle to one about \(+1\), and the actual returns
obey \(Z_{J\mathcal T}=C Z^-_{\mathcal T}C^{-1}\).
The reciprocal equality is
\(Z^-_{\mathcal T}=C^{-1}Z_{J\mathcal T}C\). Hence
\begin{equation}\label{iv:k58:eq:RG.6}
             [Z^-_{\mathcal T}]=[Z_{J\mathcal T}].
\end{equation}
Changing these connections gives an isotopy of the same
returns. The two source-zero entries in the cut relation
are thereby attached to their specified fan markings.

\Needspace{6\baselineskip}
\medskip\noindent\textbf{The cut word and its selected-cusp contribution.}
\phantomsection\label{iv:k58:part:cut-relation}

Choose a rectangular outer boundary containing the three
holes, with disjoint vertical slits from their lower points
to its lower edge, and use its lower-right point as basepoint.
The oriented boundary of the cut-open disc, with its word
reversed, gives the based positive meridians
\begin{equation}\label{iv:k58:eq:RG.7}
                 \gamma_+\gamma_0\gamma_-\gamma_\infty=1.
\end{equation}
The word is traversed from left to right. Its infinity
meridian is positive in \(\epsilon=1/\rho\), hence clockwise
in the \(\rho\)-plane. Their \(v\)-windings are respectively
\(1,0,1,-2\), by \cref{iv:k58:eq:RG.4}.

Use a smooth connection on the actual completed sphere
family over this cut surface, averaged over the physical
circle. Its path transport is the flow of the horizontal
lift of the path velocity; the inverse is the flow along
the reversed path. Compactness of the fibres gives these
flows for the full parameter interval. On a logarithmic
lift, let \(P_\gamma\) be the forward transport. Its physical
endpoint and inverse are the typed arrows
\[
 \Phi_\gamma=R_{w(\gamma)}^{-1}P_\gamma,
 \qquad \Phi_\gamma^{-1}=P_\gamma^{-1}R_{w(\gamma)}.
\]
The ordinary and cap components of \(R_w\), their reciprocal
maps and the full annular square are
given in \cref{iv:k58:eq:RG.2,iv:k58:eq:RG.3}. In particular they
include the toric period and finite-cap factors before
passing to the quotient.

Let \(A_j\) transport the reference fibre to the starting
fibre of the local meridian \(j\), and let \(f_j\) be its
local physical return. The based arrow is
\[
 \Phi_j=A_j^{-1}f_jA_j,
 \qquad \Phi_j^{-1}=A_j^{-1}f_j^{-1}A_j,
 \quad j\in\{+,0,-,\infty\}.
\]
These are the actual slit maps. Their lifts respect all
periods because the connection is chosen on the quotient
family. For two based loops \(\gamma,\delta\), the lift
of \(\delta\) starting after \(\gamma\) has transport
\(R_{w(\gamma)}P_\delta R_{w(\gamma)}^{-1}\).
Using \(R_{w+w'}=R_{w'}R_w\) gives
\[
 \Phi_{\gamma\delta}=\Phi_\delta\Phi_\gamma,
 \qquad
 \Phi_{\gamma\delta}^{-1}
       =\Phi_\gamma^{-1}\Phi_\delta^{-1}.
\]
The total closing in \cref{iv:k58:eq:RG.7} is literally
\(R_{1+0+1-2}=R_0=1\). Contract its boundary through
based loops in the cut disc. Lifting this contraction by
the same connection gives a smooth path of diffeomorphisms
from the boundary transport to the constant-path identity;
the backward flows give the inverse path throughout. Thus
\begin{equation}\label{iv:k58:eq:RG.8}
           \Phi_\infty\Phi_-\Phi_0\Phi_+\simeq1.
\end{equation}

\paragraph{The full source dictionary at the selected loop.}
On a disc about \(\rho=0\), choose the nonzero analytic
branch \(u^3=v=\rho^2-1\). Use the coordinate formulas of
\cref{iv:k49:eq:source-coordinates,iv:k49:eq:source-inverse}
on this disc. The source map and its inverse are
\[
 I_u(x,y,t)=(u^2x,u^3y,u^4t)=(X,Y,T),\qquad
 I_u^{-1}(X,Y,T)=(u^{-2}X,u^{-3}Y,u^{-4}T).
\]
They carry \(G=(0,1)\) and the zero section to the marked
\(G=(0,v)\) and zero section. Put
\[
 t_0=u^2-2/u,\quad q=t-t_0,\quad
 \xi=x-u,\quad \sigma=\rho/u.
\]
Then \(q_1=u^4q\) and the full source equation is
\begin{equation}\label{iv:k58:eq:selected-source}
 y^2=\xi^2(\xi+\sigma^2)+q(\xi+u),\qquad
 q=\frac{y^2-\xi^2(\xi+\sigma^2)}{\xi+u}.
\end{equation}
The denominator is nonzero on the selected neighbourhood
of \(\xi=0\). The inverse recovers
\(x=\xi+u\), \(t=t_0+q\), and then \(X,Y,T\) by \(I_u\).
The parameter arrow and its reciprocal are
\[
 (u,\rho)\longmapsto(u,\sigma=\rho/u),\qquad
 (u,\sigma)\longmapsto(u,u\sigma).
\]
They identify \(u^3=\rho^2-1\) with
\(u^3=u^2\sigma^2-1\), so
\(u+u^{-2}=\sigma^2\). Since \(u'(0)=0\), the derivative
of \(\sigma\) is \(u(0)^{-1}\ne0\) at zero. A positive
small \(\rho\)-loop therefore has the positive parameter
orientation of the paragraph \hyperref[iv:f56:part:normalization]{\emph{The normalization and ordered critical braid}} of \cref{night:P3F.56}.

On the selected normalization let \(s\) be the coordinate
in the original source and put \(z=s/u\). Its source maps
are \(\xi=z^2-\sigma^2\),
\(y=z(z^2-\sigma^2)\). Off the double point the inverse
is \(z=y/\xi\); the finite normalization retains the two
points \(z=\pm\sigma\) over that double point. Its Tate
coordinate and reciprocal normalization coordinate are
\[
 Z=\frac{z-\sigma}{z+\sigma}
   =\frac{s-\rho}{s+\rho},\qquad
 z=\sigma\frac{1+Z}{1-Z},\quad s=uz.
\]
The reciprocal coordinate at \(Z=1\) includes the zero
section. Thus the ordered branches and the actual Tate
coordinate are those of the
\hyperref[iv:f56:part:normalization]{selected-cusp normalization} of \cref{night:P3F.56}.

For clarity, retain the full line and root coefficients
under this source map. If \(f_j,g_j\) are the complete
Cartier equations on its source and target, respectively,
put \(a_j(p)=g_j(I_up)/f_j(p)\). In the paired divisor
frames the line arrow is
\[
 (p,w)\longmapsto(I_up,a_j(p)w),\qquad
 (p',w')\longmapsto
 (I_u^{-1}p',a_j(I_u^{-1}p')^{-1}w').
\]
These are module maps across the divisor, with all exceptional
and unit factors. In the tensor coordinate of
\cref{iv:k49:eq:tensor-transport} the same arrow is
\(w'=u^{2(a-1)}w\), with inverse
\(w=u^{-2(a-1)}w'\). The primitive translation changes
by \(u^{2a}\), and the selected height changes by \(u^{-4}\).
Since \(ab=2\), their suspension factor is
\(u^{-4+2ab}=1\), with reciprocal factor one.
In matched theta frames the Tate coordinate and line
coordinate agree; the height-character conversion is
\(Z^rV^sq^t=u^{-4t}Z^rV^sq_1^t\), with inverse unit
\(u^{4t}\). Thus the physical-height fan and its line
character are carried with their full extending units.

Write \(\zeta^m=1/t\) and \(z_c^m=1/T\) for the two
cap roots. Choose the analytic powers of \(u\) on this
disc. The root maps are
\(\zeta=u^{4/m}z_c\), \(z_c=u^{-4/m}\zeta\).
For the good branch the two minimal fibre coordinates
are equal. For \(m=4p-1\), if \((\chi,\psi)\) are the
minimal source coordinates and \((x',y')\) the target
coordinates, the maps and inverses are
\[
 (x',y')=(u^{-2/m}\chi,u^{-3/m}\psi),\qquad
 (\chi,\psi)=(u^{2/m}x',u^{3/m}y').
\]
They carry the resolution ideals, section, full Cartier
arrow and its inverse as in
\cref{iv:k49:eq:root-arrow,iv:k49:eq:reduced-root} and
\hyperref[iv:f51:part:cartier-maps]{the root Cartier comparison} of \cref{night:P3F.51}.
They commute with the specified root deck and retain its
finite character. All these powers extend on this disc,
so their parameter winding around its centre is zero.

The normal and physical-line arrows are the pullbacks of
\hyperref[iv:f56:part:normal-line]{the normal determinant and physical-line maps} of \cref{night:P3F.56}
by the displayed source and parameter isomorphisms. For
example, away from the branch points the normal coefficient
is \([v_q\partial_q]\mapsto
-v_q\,dz\wedge d\sigma/(z^2-\sigma^2)\), with inverse
\(\alpha\,dz\wedge d\sigma\mapsto
-(z^2-\sigma^2)\alpha[\partial_q]\).
In the original normalization coordinates, put
\(\Delta=u-\rho u'\), where \(u'=2\rho/(3u^2)\).
On a sufficiently small disc \(\Delta\ne0\), and
\[
 dz\wedge d\sigma=\frac{\Delta}{u^3}\,ds\wedge d\rho,
 \qquad v_q=u^{-4}v_{q_1}.
\]
Thus the same normal map and inverse in the pulled-back
canonical frame are
\[
 [v_{q_1}\partial_{q_1}]\longmapsto
 -\frac{\Delta\,v_{q_1}}{u^5(s^2-\rho^2)}\,ds\wedge d\rho,
 \qquad
 \alpha\,ds\wedge d\rho\longmapsto
 -\frac{u^5(s^2-\rho^2)\alpha}{\Delta}[\partial_{q_1}].
\]
The divisor-module and zero-section charts in that comparison
extend these reciprocal maps over the remaining normalization
opens. The pullback source Picard line uses its complete
coefficient \(a_L(z,\sigma)\) and reciprocal. On nonzero
physical vectors the dual arrow is
\(we\mapsto w^{-1}e^*\), with inverse
\(\eta e^*\mapsto\eta^{-1}e\). The same full frame units
and inverse physical circle character consequently enter
the oriented transfer.

\paragraph{The scalar homotopy with its cap and inverse maps.}
Put \(\mu=\lambda(-1)\). Choose the analytic branch
\(\tau(v)=\log v/(2\pi i)\) on this disc, put
\(\tau_* =\tau(-1)\), and use the extending logarithm
\(\ell(v)=2\pi iN(\tau(v)-\tau_*)\) of
\(\lambda(v)/\mu\). It vanishes at \(v=-1\).
For \(0\le\nu\le1\), use the scalar and root
\[
 \mu_\nu(v)=\mu e^{\nu\ell(v)},\qquad
 \eta_\nu=\beta e^{\nu\ell(v)/m},\qquad
 \beta=(-1)^kr_0,\quad\beta^m=\mu.
\]
Thus \(\mu_0=\mu\), \(\mu_1=\lambda(v)\),
\(\eta_0=\beta\) and \(\eta_1=v^kr_0=r\).
The source and line stay as above. The full cap actions
and their inverses are
\[
 \Gamma_\nu=\eta_\nu^nA_0,\quad
 \Lambda_\nu=\eta_\nu^mB_0,\qquad
 \Gamma_\nu^{-1}=A_0^{-1}\eta_\nu^{-n},\quad
 \Lambda_\nu^{-1}=B_0^{-1}\eta_\nu^{-m}.
\]
On the ordinary source, \(\Lambda_\nu\) is
\[
 (p,w)\longmapsto(p-bG,\mu_\nu c(p)w),\qquad
 (p',w')\longmapsto
 (p'+bG,[\mu_\nu c(p'+bG)]^{-1}w'),\quad
 c(p)=\frac{2(-1)^{b+1}q_1}{r_1(p)r_2(p)}.
\]
Thus the full coefficient and its recovered-point inverse
are those of \cref{iv:k58:eq:suspension-inverse}.
They satisfy \(\Gamma_\nu^m=\Lambda_\nu^n\), with the
same finite character and reference period data. On
source-base cuts put \(s_\infty=\log q_\infty/(2\pi i)\)
and \(\alpha_\nu=\nu\ell(v)/(2\pi i m)\). In the
original full reference frames define
\begin{equation}\label{iv:k58:eq:selected-scalar-square}
 \begin{split}
 \Psi_0&=\exp(nk\tau_*s_\infty\delta)F_0,\qquad
 \Psi_\nu=\exp(n\alpha_\nu s_\infty\delta)\Psi_0,\\
 \Psi_\nu^{-1}
   &=F_0^{-1}\exp(-nk\tau_*s_\infty\delta)
                 \exp(-n\alpha_\nu s_\infty\delta).
 \end{split}
\end{equation}
Here \(\exp(c\delta)\) multiplies by \(e^{2\pi ic}\).
The map \(\Psi_0\) uses the original \(F_0\) and every
one of its fixed integral and finite cochains. Since
\(\alpha_1=k(\tau-\tau_*)\), its other endpoint is
\(\Psi_1=F_\tau\) exactly. On changing \(s_\infty\)
by one, the relative multiplier changes by
\(e^{n\nu\ell/m}=(\eta_\nu/\beta)^n\), exactly the
change from \(\Gamma_0\) to \(\Gamma_\nu\); the reciprocal
changes by its inverse. The source and finite cochains
are unchanged. This proves the full ordinary/cap gluing
law for every \(\nu\), with the prescribed endpoint data.

The ratios \(\mu_\nu/\lambda_0\) and the source/root
coefficients are bounded on the compact parameter circle
times \([0,1]\). Choose the sufficiently small scalar in
the statement to satisfy the contraction bounds on this
compact product as well. The full charts just given then
form a smooth proper sphere family on that product.
Choose a connection tangent to the boundary faces of
fixed ordinary/cap collars. Their annulus is outside the
critical source values, so there a parameter-horizontal
field can keep \(q_\infty\) fixed. Extend it over the two
compact pieces by a partition of unity and average over
the physical circle, which preserves these collars. The
resulting flows preserve both pieces. In their ordinary
and cap charts the horizontal fields satisfy
\[
 X_\nu^{\rm cap}(\Psi_\nu x)
       =\partial_\nu\Psi_\nu(x)+d\Psi_\nu(x)X_\nu^{\rm ord}(x).
\]
Such fields are obtained from a connection on the quotient;
lifting it retains every marked period and finite action.
Let \(L_\nu\) and \(K_\nu\) be their flows from zero to \(\nu\).
Their full overlap and reciprocal identities are
\[
 K_\nu\Psi_0=\Psi_\nu L_\nu,
 \qquad \Psi_0^{-1}K_\nu^{-1}=L_\nu^{-1}\Psi_\nu^{-1}.
\]
The inverse flows solve the same equations backwards.
On cap charts they also obey
\(K_\nu\Gamma_0=\Gamma_\nu K_\nu\) and
\(K_\nu\Lambda_0=\Lambda_\nu K_\nu\); reversing these
identities gives the reciprocal period diagrams. Thus
these flows descend to the completed quotient and extend
across the original ordinary pieces and full cap collars.

At a basepoint on the parameter circle, denote this
transport by \(C_\nu:E_0\to E_\nu\), and denote the positive
loop return in \(E_\nu\) by \(f_\nu\). Then
\(C_\nu^{-1}f_\nu C_\nu\) is an isotopy of maps of \(E_0\),
with inverse \(C_\nu^{-1}f_\nu^{-1}C_\nu\). At \(\nu=0\)
the source, normalization, line and cap maps above give
exactly the fixed-scalar return of
the paragraphs \hyperref[iv:f56:part:normalization]{\emph{The normalization and ordered critical braid}}, \hyperref[iv:f56:part:normal-line]{\emph{The normal spinor and extending circle line}}, and \hyperref[iv:f56:part:return]{\emph{The physical return and descent obstruction}} of \cref{night:P3F.56}. The cap ranges are \(m=4p\),
\(p\ge1\), and \(m=4(p-1)+3\), \(p-1\ge0\), with
both given signs of \(n\). For the reflected fan the
full map of \cref{night:P3K.45} carries the same return.
The positive local contribution is consequently
\([\Phi_0]=-1\) for each of the two stated fans.
The two points over \(v=1/8\) are included in the actual
disc extension of \cref{night:P3K.53}; contracting their
meridians in those discs and taking the same connection
flows makes their returns isotopic to the identity.

Finally use the physical-line oriented clutch of
the paragraph \hyperref[iv:k68:part:physical-transfer]{\emph{The physical transfer and its inverse clutch}} of \cref{iv:correction:P3K.6}. Concatenated return
cylinders identify \(x\) successively with \(f(x)\) and
\(g(f(x))\); reversing the cylinders uses
\(f^{-1}g^{-1}\). These are the product and inverse
in the oriented sphere mapping-class group
\(\Theta_7\). To express the slit arrows in that one
group, choose orientation-preserving markings
\(\iota:S^6\to E\), \(\iota_j:S^6\to E_j\) of the
reference and local fibres, and put
\[
 \omega_j=\iota_j^{-1}A_j\iota,\qquad
 \varphi_j=\iota_j^{-1}f_j\iota_j.
\]
Both maps are diffeomorphisms of the same \(S^6\), and
\[
 \iota^{-1}\Phi_j\iota=\omega_j^{-1}\varphi_j\omega_j,
 \qquad
 \iota^{-1}\Phi_j^{-1}\iota
       =\omega_j^{-1}\varphi_j^{-1}\omega_j.
\]
The abelian oriented mapping-class group gives
\(-[\omega_j]+[\varphi_j]+[\omega_j]=[\varphi_j]\).
Apply this to \cref{iv:k58:eq:RG.8}
and then use \cref{iv:k58:eq:RG.6}. For the positive
infinity return \(I_{\mathcal T}\) of this same family,
\begin{equation}\label{iv:k58:eq:RG.9}
 [Z_{\mathcal T}]+[Z_{J\mathcal T}]-1+[I_{\mathcal T}]
                      =0\quad\text{in }\Theta_7.
\end{equation}
The source-zero annular comparison of
\cref{iv:k49:eq:return-statement} separately sends one
positive \(u\)-loop to three positive \(v\)-loops. The
infinity contribution for the specified coupled scalar
path is evaluated after the full
\hyperref[iv:k58:part:infinity-comparison]{infinity comparison}.
All four entries of \cref{iv:k58:eq:RG.9} retain the
source, fan, finite-character and physical-line markings
used to form their actual arrows.

\medskip\noindent\textbf{The infinity scalar path and its return index.}
\phantomsection\label{iv:k58:part:independent-scalar}

Put \(\epsilon=1/\rho\), choose a positive small radius
\(\upsilon\), and base its circle at \(\epsilon_*=\upsilon\).
The scalar and its chosen root are
\begin{equation}\label{iv:k58:eq:RG.10}
 \lambda=(\epsilon^{-2}-1)^N\lambda_0,
 \qquad r=\epsilon^{-2k}(1-\epsilon^2)^kr_0,
 \qquad r_0^m=\lambda_0,\quad N=km.
\end{equation}
Choose \(\upsilon<1\). The function
\(u(\epsilon)=(1-\epsilon^2)^k\) has the logarithm
\(\ell(\epsilon)=k\log(1-\epsilon^2)\) on that disc,
with \(\ell(0)=0\). Write \(u_*=u(\epsilon_*)\) and
\(r_*=\epsilon_*^{-2k}u_*r_0\). The following homotopy
of scalar roots fixes the basepoint:
\begin{equation}\label{iv:k58:eq:scalar-based-homotopy}
 r_s(\epsilon)=\epsilon^{-2k}u_*
       \exp\bigl((1-s)(\ell(\epsilon)-\ell(\epsilon_*))\bigr)r_0,
 \qquad 0\le s\le1.
\end{equation}
Its inverse coefficient is the reciprocal of the displayed
nonzero function. At \(s=0\) it equals the root in
\cref{iv:k58:eq:RG.10}; at \(s=1\) it is
\(r_*(\epsilon/\epsilon_*)^{-2k}\). Thus its root winding
on the positive \(\epsilon\)-circle is \(-2k\).
The set of these roots, and the product paths used below,
is compact after division by \(r_0\). Choose \(|r_0|\)
so that the contraction bounds in
\hyperref[iv:k58:part:bounded-family]{the bounded family}
hold throughout this set and a surrounding parameter annulus.

Allow \(r\) to vary independently of \(\epsilon\) in
that annulus. The source and root line are those of the
bounded family at \(v=\epsilon^{-2}-1\). On the ordinary
point line write
\[
 c(P)=\frac{2(-1)^{b+1}q_1}{r_1(P)r_2(P)},
 \qquad q_1=T-T_0(v),\quad r_j(P)=X(P-jG).
\]
The full suspension and its inverse are
\begin{equation}\label{iv:k58:eq:independent-suspension}
 \begin{aligned}
 B(r)(P,w)&=(P-bG,r^m c(P)w),\\
 B(r)^{-1}(P,w)&=(P+bG,r^{-m}c(P+bG)^{-1}w).
 \end{aligned}
\end{equation}
The inverse coefficient is evaluated at the recovered source
point. These expressions are interpreted in the Cartier
frames of \cref{iv:k58:eq:suspension-inverse} across their
section divisors. On the root line the same suspension is
\(B(r)=r^m\beta L^m\), and the finite arrow is
\begin{equation}\label{iv:k58:eq:independent-root}
 \begin{aligned}
 A(r)&=r^n\nu^{-1}L^nD,&
 A(r)^{-1}&=D^{-1}L^{-n}\nu r^{-n},\\
 B(r)^{-1}&=L^{-m}\beta^{-1}r^{-m},&
 A(r)^m&=B(r)^n,\qquad [A(r),B(r)]=1.
 \end{aligned}
\end{equation}
Here \(L,D,\beta,\nu\), including their full line
coefficients and finite character, are exactly those of
\cref{iv:k58:eq:finite-norm}. The equations follow there
from \(A_0^m=B_0^n\); the scalar factors commute with
every source and line arrow. Since \(n^2=1\),
\(K=A(r)^n=rA_0^n\) satisfies \(K^m=B(r)\),
\(K^n=A(r)\), and \(K^{-1}=A_0^{-n}r^{-1}\).
The same compact fundamental norm shells therefore construct
the cap quotient throughout this two-parameter family.

On its logarithmic scalar cut put
\[
 \begin{gathered}
 \Xi=\frac{\log(r/r_0)}{2\pi i},\qquad
 r=r_0e^{2\pi i\Xi},\\
 s_\infty=\frac{\log q_\infty}{2\pi i},\qquad
 h=1-T_0(v)q_\infty,\quad q_1=q_\infty^{-1}h.
 \end{gathered}
\]
For the reference map \(F_0\) at \(r=r_0\) in
\cref{iv:k58:eq:annular-reference}, the ordinary-to-cap
map and its inverse are
\begin{equation}\label{iv:k58:eq:independent-annulus}
 F_\Xi=\exp(n\Xi s_\infty\delta)F_0,
 \qquad F_\Xi^{-1}=F_0^{-1}\exp(-n\Xi s_\infty\delta).
\end{equation}
The period \(\delta\) means multiplication by
\(e^{2\pi i c}\) for \(\exp(c\delta)\).
Write \(F_0(P,w)=(\phi(P),\daleth(P)w)\). Then
\[
 F_\Xi(P,w)=(\phi(P),e^{2\pi in\Xi s_\infty}\daleth(P)w),
 \quad
 F_\Xi^{-1}(P',w')=
 \bigl(\phi^{-1}(P'),\daleth(\phi^{-1}(P'))^{-1}
                    e^{-2\pi in\Xi s_\infty}w'\bigr).
\]
Both sides use the same base height. Across the angular
source cut \(s_\infty\mapsto s_\infty+1\), the extra
coefficient is \((r/r_0)^n\). It changes the reference
root arrow \(r_0^nA_0\) into \(r^nA_0\); its
\(m\)-th power agrees with the suspension change through
\(A(r)^m=B(r)^n\). This verifies the source-cut descent
with the full finite arrow. On \(r=v^kr_0\), the
identity \(\Xi=k\log v/(2\pi i)\) recovers the scalar
map in \hyperref[iv:k58:part:endpoint-square]{the closing square}.

For \(j\in\mathbb Z\), the forward arrows from the
\(\Xi\)-chart to the \(\Xi+j\)-chart are
\begin{equation}\label{iv:k58:eq:independent-closing}
 \begin{aligned}
 R_j(P,w)&=(P,q_1^{nj}w),&R_j^{-1}&=R_{-j},\\
 S_j(P,w)&=(P,h^{nj}w),&S_j^{-1}&=S_{-j},\\
 F_{\Xi+j}R_j&=S_jF_\Xi,&
 R_{-j}F_{\Xi+j}^{-1}&=F_\Xi^{-1}S_{-j}.
 \end{aligned}
\end{equation}
Indeed \(q_\infty^{nj}q_1^{nj}=h^{nj}\).
The function \(h\) is a nonzero function of the root
invariant \(z^m\); hence the cap arrows commute with
\(A(r),B(r)\). In the cap chain they are
\((X_i,Y_i)\mapsto(h^{nj}X_i,h^{-nj}Y_i)\),
with reciprocal inverse. At the selected cusp, use the
\hyperref[iv:k58:part:source-zero-closing]{full fan-closing maps}
with the exponent \(nj\). Their period reindexing and
triangle arrows extend \(R_j\), and reversing that
exponent gives the inverse. Thus all four arrows of
\cref{iv:k58:eq:independent-closing} act on the completed
ordinary and cap pieces and their common collars.

Let \(E\) be the fibre at \((\epsilon_*,r_*)\).
The independent-scalar family defines the based loops
\[
 \gamma_j(x)=(\epsilon_*e^{2\pi ix},r_*e^{2\pi ijx}),
 \qquad \sigma_j(x)=(\epsilon_*,r_*e^{2\pi ijx}),
 \qquad 0\le x\le1.
\]
On the covering coordinates of these two circles the
diagonal path is \(d_j(x)=(x,jx)\). The concatenation
of the fixed-scalar path and the scalar path is
\[
 b_j(x)=
 \begin{cases}(2x,0),&0\le x\le\tfrac12,\\
 (1,j(2x-1)),&\tfrac12\le x\le1.
 \end{cases}
\]
The homotopy \((1-s)d_j+sb_j\) fixes its endpoints
\((0,0),(1,j)\). Smooth the common path corners with
one endpoint-flat reparametrization. Pull back a connection
on the compact family to this homotopy square, matching
the ordinary and cap fields by
\(X_{\rm cap}=\partial_sF+dF(X_{\rm ord})\) on their
overlap. A partition of unity and physical-circle averaging
extend it while keeping the gluing collars tangent. Its
flows and reverse flows give reciprocal fibre maps on the
whole square, and the closing arrows are always those of
\cref{iv:k58:eq:independent-closing}.

If \(P_j\) is forward transport along the lifted
\(\gamma_j\), its return is \(f_j=R_j^{-1}P_j:E\to E\),
with inverse \(P_j^{-1}R_j\). Denote the corresponding
scalar return by \(g_j\). At the concatenated edge,
the map is \(g_jf_0\), with inverse \(f_0^{-1}g_j^{-1}\).
The square proves \(f_j\simeq g_jf_0\). Pulling back
the same scalar connection to an integral circle cover gives
\(g_j\simeq g_1^j\), including the reverse path for
negative \(j\) and the constant path for \(j=0\).
The same square with its two axes exchanged gives
\(g_1f_0\simeq f_0g_1\), with these same source markings.

Use the integer characteristic index of the physical clutch
in \hyperref[iv:k68:part:physical-transfer]{the physical transfer} of \cref{night:P3K.68},
whose reduction modulo \(28\) is the oriented sphere
class. Its additivity here follows by cutting the completed
orbit pieces at their common reference fibre: identify their
line and tangent bundles by the displayed gluing maps and
choose matching connections on the paired collars. Those
oriented collars cancel, so the integrals of
\((4x^3-p_1x)/24\) add; reversing the parameter orientation
negates the integral. Write \(I_{\mathcal T}(j)\) for
this index of \(f_j\) and \(A^{\rm scalar}_{\mathcal T}\)
for that of \(g_1\). The return square gives
\begin{equation}\label{iv:k58:eq:RG.11}
 I_{\mathcal T}(j)-I_{\mathcal T}(j')
       =(j-j')A^{\rm scalar}_{\mathcal T},\qquad j,j'\in\mathbb Z.
\end{equation}
In particular \cref{iv:k58:eq:scalar-based-homotopy}
identifies the global infinity index with
\(I_{\mathcal T}(-2k)\). A local root path
\(\epsilon^{k_\infty}r_\infty\) has winding
\(k_\infty\); choose its reference constant so that it
passes through the same \(r_*\). Thus the exact comparison is
\[
 I_{\mathcal T}(-2k)-I_{\mathcal T}(k_\infty)
       =-(2k+k_\infty)A^{\rm scalar}_{\mathcal T}.
\]
Changing a nonzero reference constant is carried by a path
in the same contracting scalar annulus; its forward transport
and reverse transport give the base-fibre conjugation.
The subsequent source, root and annular comparison identifies
the fixed-scalar infinity family used in this formula.

For its scalar coefficient apply the page formula
in \cref{iv:eq:char:AR.13,iv:eq:char:AR.14} to the \(III^*\)
cap. The root-height denominator in that formula is \(2\),
and \(e=9\); the good and reduced roots have respectively
\(e'=0,3\). The exact substitutions are
\begin{equation}\label{iv:k58:eq:scalar-page-values}
 \begin{aligned}
 (a,b,m)=(1,2,4p):\quad
 A^{\rm scalar}&=\frac{4p}{2\cdot2}-\frac{3\cdot4p+0}{12}=0,\\
 (a,b,m)=(2,1,4p-1):\quad
 A^{\rm scalar}&=\frac{4(4p-1)}{2\cdot2}-\frac{3(4p-1)+3}{12}=3p-1.
 \end{aligned}
\end{equation}
The holomorphic Euler characteristic is \(p\) in both rows.
Here \(p\ge1\), and the page formula uses the positive
physical line for each \(n=1,-1\). The reduced order
\(4p-1=4(p-1)+3\) uses the nonnegative page index
\(p-1\); adding \(1\) recovers \(p\).

The reflected fan is related by
\hyperref[iv:k62:part:native-c2]{the second native-star maps} of \cref{night:P3K.62}.
At this fixed source the supplying scalar winding is \(m\)
and its signed closing exponent is \(n\). The height and
scalar dictionary is \(q=q_1\), \(\lambda=r^m\), with
\(q_1=q\) and the chosen root \(r\) as its inverse data.
The physical circle is unchanged.
In the Tate frames of the bounded family the full units are
\(\kappa=Q/q_1\), \(\alpha=P_G^a\),
\(g=P_G^{-b}\), and \(\eta=2(-1)^{b+1}\lambda c_X^{-2}\).
The scalar-independent coefficient in the supplying Tate
suspension is therefore \(\eta/\lambda=2(-1)^{b+1}c_X^{-2}\).
Thus the periods are
\((Z,V)\mapsto(\kappa q_1Z,\alpha V)\) and
\((Z,V)\mapsto(gZ,q_1\eta V)\), with their reciprocal
maps at the same \(q_1\). The signed closing
in \cref{iv:k62:eq:c2-signed-closing} reads
\(B^{-n}R_1=(g^{-n}Z,\eta^{-n}V)\), with inverse
\((g^nZ,\eta^nV)\). Put \(C=\operatorname{diag}(g^n,\eta^n)\).
Then \(CB^{-n}R_1=1\). The two product-cap overlaps
and their inverses are
\[
 \Psi_0=F_\Xi,\qquad \Psi_1=F_{\Xi+1}B^nC^{-1},\qquad
 \Psi_0^{-1}=F_\Xi^{-1},\quad
 \Psi_1^{-1}=CB^{-n}F_{\Xi+1}^{-1}.
\]
Substitution gives \(\Psi_1=S_1\Psi_0\) and
\(\Psi_1^{-1}=\Psi_0^{-1}S_1^{-1}\), exactly
\cref{iv:k62:eq:c2-cap-square} for these full cap maps.
On the angular cut choose the endpoint-flat function \(\chi\)
of \cref{iv:k62:eq:SCN.26} and put
\(\zeta=\exp(n\chi\log g)\),
\(\omega=\exp(n\chi\log\eta)\).
The second-star Cox map of \cref{iv:k62:eq:SCN.23}
uses the dictionary \((A,D)=(\zeta,\omega)\) and is
\[
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,(\zeta\omega)^{-1}a_1,\zeta c_0,\omega c_1).
\]
Its inverse replaces \(\zeta,\omega\) by their reciprocals.
The product of the multipliers is one; hence the full height
\(q_1=a_0a_1c_0c_1\) is preserved, every unit is evaluated
at the same height in each inverse composition, and the map
commutes with both circle actions. The supplying product
comparison proves native pair \((0,0)\).
The explicit conjugation in \cref{iv:k62:eq:SCN.29} sends
\((0,0,s)\) to \((0,0,s)\); its inverse gives the
same equality. The line and tangent bundle isomorphisms in
\hyperref[iv:k62:part:c2-bordism]{the second-star bordism}
give equality of the integer characteristic indices as well.
Consequently \cref{iv:k58:eq:scalar-page-values} applies
to both stated fans and both signs of the cap norm.

\medskip\noindent\textbf{The source, line and root comparison at infinity.}
\phantomsection\label{iv:k58:part:infinity-comparison}

Work on a small punctured \(\epsilon\)-annulus with the
reference point of the preceding scalar construction. Choose
\(\epsilon^{1/m}\) on its logarithmic cover. We compare the
global source with the marked source of
\cref{iv:eq:K92:IFan1}. The reference ordinary-to-cap map on
that source is the image of the global reference under the
maps below, including its line coefficients, finite characters
and integral annular cochain.

The source arrow and its inverse are
\begin{equation}\label{iv:k58:eq:RG.12}
 \begin{aligned}
 \iota_\epsilon(X,Y,T)&=(x,y,t)
       =(\epsilon^2X,\epsilon^3Y,\epsilon^4T),\\
 \iota_\epsilon^{-1}(x,y,t)&=(\epsilon^{-2}x,
                    \epsilon^{-3}y,\epsilon^{-4}t),\\
 v&=\epsilon^{-2}-1,&g&=\epsilon^3v=\epsilon(1-\epsilon^2),\\
 t_*&=\epsilon^4T_0=(1-\epsilon^2)(1-3\epsilon^2),&
 q&=t-t_*=\epsilon^4q_1.
 \end{aligned}
\end{equation}
Substitution in the source equation gives
\[
 y^2=x^3+(-2+3\epsilon^2)x^2+tx+
                    \epsilon^2(1-\epsilon^2)^2.
\]
The marked section is carried from \(G=(0,v)\) to
\(H=(0,g)\), and the zero section is fixed. The map
preserves the elliptic group law because it is a pointed
Weierstrass isomorphism; its inverse gives the reverse
identity. In particular \(\iota_\epsilon(p-jG)
=\iota_\epsilon(p)-jH\) for every integer \(j\).

At the selected node, put \(w=\epsilon s\), with
inverse \(s=\epsilon^{-1}w\). The two normalizations are
\[
 (X,Y)=(s^2-1,s(s^2-\rho^2)),\qquad
 (x,y)=(w^2-\epsilon^2,w(w^2-1)).
\]
Their rational inverses on the smooth loci are
\(s=Y/(X-v)\) and \(w=y/(x-1+\epsilon^2)\).
The two preimages of the target node are \(w=1,-1\).
The marked projective coordinates and their inverses obey
\begin{equation}\label{iv:k58:eq:RG.13}
 Z=\frac{s-\rho}{s+\rho},\qquad
 W=\frac{w-1}{w+1}=Z,\qquad
 s=\rho\frac{1+Z}{1-Z},\quad
 w=\frac{1+W}{1-W}.
\end{equation}
These are reciprocal maps of the normalization, including
the second projective chart. The sections have coordinates
\(s=-1\), \(w=-\epsilon\). Thus the nodal value of the
marked section point, and the point of the physical line, are
\[
 P_G=-\frac{1+\epsilon}{1-\epsilon},\qquad P=P_G^a.
\]
The source map preserves the full \(j\)-invariant. Its
inverse Tate series therefore gives the same analytic period
\(Q\) on both selected collars. The nodal point marking
fixes the same lift of \(G,H\): a nonzero integral power
of \(Q\) would have limit zero or infinity. Hence the
entire functions \(Q,P_G\), and consequently \(P_G^a\),
agree under \(\iota_\epsilon\).

Write \(\kappa=Q/q_1\) and \(\mu=Q/q\) on these
two source charts. Their full units and nodal values satisfy
\[
 \kappa=\epsilon^4\mu,\qquad
 \mu(0,\epsilon)=-\frac{1-\epsilon^2}{64}.
\]
This follows from \cref{iv:k58:eq:RG.1} by substituting
\(\rho=\epsilon^{-1}\) and \(q_1=\epsilon^{-4}q\).
Their inverse height maps are the analytic inverse germs
of \(q_1\mapsto Q\) and \(q\mapsto Q\), whose
derivatives are the displayed nonzero units.

Let \(M_a=\mathcal O([aG]-[O])\) and
\(N_a=\mathcal O([aH]-[O])\). In Cartier frames
\(f_i^{-1}\) and \(g_i^{-1}\) for these divisors the
canonical line arrow and its inverse are
\[
 \mathcal K_\epsilon(p,\xi)
   =\left(\iota_\epsilon(p),
              \frac{g_i(\iota_\epsilon(p))}{f_i(p)}\xi\right),
 \qquad
 \mathcal K_\epsilon^{-1}(p',\xi')
   =\left(\iota_\epsilon^{-1}(p'),
       \frac{f_i(\iota_\epsilon^{-1}(p'))}{g_i(p')}\xi'\right).
\]
The quotients are the full nonvanishing Cartier-frame units.
They agree on overlaps by the divisor pullback identity;
in canonical meromorphic coefficients the arrow is the
identity. This specifies the map also along the sections.

On the tensor lines use the primitives
\[
 U_a(p,\xi)=\left(p-G,\frac{\xi}{X(p-G)^a}\right),\quad
 U_a^{-1}(p,\xi)=(p+G,X(p)^a\xi),
\]
and
\[
 V_a(p',\xi')=\left(p'-H,\frac{\xi'}{x(p'-H)^a}\right),\quad
 V_a^{-1}(p',\xi')=(p'+H,x(p')^a\xi').
\]
For \(a=2\), multiplication by
\(\mathfrak r(p)=X(p-G)\) gives the point-to-tensor
arrow \(\mathcal R\), and multiplication by
\(\mathfrak s(p')=x(p'-H)\) gives \(\mathcal S\).
Their inverses divide by the same functions in their Cartier
modules. The source map gives
\(\mathfrak s(\iota_\epsilon p)=\epsilon^2\mathfrak r(p)\).
Consequently the induced tensor arrow \(\mathcal J_\epsilon\)
has coefficient \(\epsilon^{2(a-1)}\), reciprocal
\(\epsilon^{-2(a-1)}\), and for \(a=2\) obeys
\(\mathcal J_\epsilon\mathcal R=\mathcal S\mathcal K_\epsilon\).
The inverse square is
\(\mathcal K_\epsilon^{-1}\mathcal S^{-1}
=\mathcal R^{-1}\mathcal J_\epsilon^{-1}\).
Since \(x(\iota_\epsilon(p-G))=\epsilon^2X(p-G)\),
\begin{equation}\label{iv:k58:eq:RG.14}
 \mathcal J_\epsilon U_a\mathcal J_\epsilon^{-1}
       =\epsilon^{2a}V_a,
 \qquad
 \mathcal J_\epsilon U_a^{-1}\mathcal J_\epsilon^{-1}
       =\epsilon^{-2a}V_a^{-1}.
\end{equation}
Conjugating this square by \(\mathcal R,\mathcal S\)
gives the same equality for the point-line primitive when
\(a=2\). Since \(ab=2\), the suspension square is
\begin{equation}\label{iv:k58:eq:RG.15}
 \mathcal J_\epsilon
   \bigl(2(-1)^{b+1}\lambda q_1 U_a^b\bigr)
       \mathcal J_\epsilon^{-1}
       =2(-1)^{b+1}\lambda q V_a^b.
\end{equation}
Its inverse replaces each arrow by its reciprocal in reverse
order. The scalar factor is unchanged because
\(\epsilon^{-4+2ab}=1\). The point-line suspension is
obtained by the displayed point-to-tensor squares.

The complete Hom functions provide the same coefficient
identity. Write
\[
 F_\pm=\frac{Y\pm v\pm TX/(2v)}X,
 \qquad f_\pm=\frac{y\pm g\pm tx/(2g)}x.
\]
Both signs use the paired signs in each numerator. Then
\(F_\pm=\epsilon^{-1}f_\pm\circ\iota_\epsilon\) and
\(v=\epsilon^{-3}g\), so
\begin{equation}\label{iv:k58:eq:RG.16}
 \frac{q_1}{vF_\pm(p)}
        =\frac{q}{g f_\pm(\iota_\epsilon p)}.
\end{equation}
The identity is one of meromorphic functions, with the
corresponding Cartier-module extensions. For the reduced
point-line suspension, the input point is \(p-G\):
its coefficient is \(q_1/[vF_+(p-G)]\), and its inverse
at \(p'\) is \(vF_+(p')/q_1\) on translation by
\(+G\). The target coefficients are respectively
\(q/[g f_+(\iota_\epsilon p-H)]\) and
\(g f_+(p')/q\) on translation by \(+H\).
These are exactly the recovered-point coefficients of
\cref{iv:k58:eq:suspension-inverse}. In the good branch,
put \(r_j(p)=X(p-jG)\). The full source arrow and inverse are
\[
 (p,\xi)\longmapsto
       \left(p-2G,\frac{-2q_1}{r_1(p)r_2(p)}\xi\right),
 \qquad
 (p',\xi')\longmapsto
       \left(p'+2G,\frac{r_1(p'+2G)r_2(p'+2G)}{-2q_1}\xi'\right).
\]
The target formulas replace \(X,G,q_1\) by \(x,H,q\).
Both products acquire the factor \(\epsilon^4\), which
cancels \(q=\epsilon^4q_1\); the same cancellation
holds in their reciprocals at the recovered point.
The unreduced identity \(r_1r_2=2vF_+(p-G)\)
therefore agrees with both full arrows.
Thus the scalar path in \cref{iv:k58:eq:RG.10} is preserved.

For the full fan coordinates use the theta functions in
\hyperref[iv:f54:part:tate-line]{the Tate line comparison} of \cref{night:P3F.54}.
For \(a=2\) the point-to-tensor coefficient is
\[
 c_2=\mathfrak r(p(Z))
          \frac{f_{P_G}(Z)^2}{f_{P_G^2}(Z)},\qquad
 f_A(Z)=\frac{\Theta(Z/A;Q)}{\Theta(Z;Q)}.
\]
Its divisor and automorphy cancel, so \(c_2\) is the
full nonzero base function; evaluation at a regular marked
Tate section fixes it and its inverse. Under the source map
the target coefficient is \(\epsilon^2c_2\).
The coordinate square \(V_t=c_2V_2\),
\(V_2=c_2^{-1}V_t\), is
given in \cref{iv:eq:K92:point-tensor}. Hence in the tensor fan
coordinates the complete arrow is
\[
 (Z,V,q_1)\longmapsto(Z,\epsilon^{2(a-1)}V,\epsilon^4q_1),
 \qquad (Z,W,q)\longmapsto
       (Z,\epsilon^{-2(a-1)}W,\epsilon^{-4}q).
\]
An integral character \(Z^iV^jq_1^l\), with
\((i,j,l)\in\mathbb Z^3\), is multiplied by
\(\epsilon^{2(a-1)j+4l}\), with reciprocal inverse.
These maps preserve every cone semigroup and commute with
the physical circle. The full source and suspension periods
are transported by the same coordinate maps. All their
height and line unit windings are included in this arrow.

The source polynomial, written as left side minus right
side, satisfies \(F_{\rm target}\circ\iota_\epsilon
=\epsilon^6F_{\rm source}\). Its full differential has
components \(\epsilon^2dX+2\epsilon Xd\epsilon\),
\(\epsilon^3dY+3\epsilon^2Yd\epsilon\), and
\(\epsilon^4dT+4\epsilon^3Td\epsilon\), together with
\(d\epsilon\); the inverse differentiates
\cref{iv:k58:eq:RG.12}. For any displayed full line
coefficient \(c\), the tangent map is
\((v,\dot\xi)\mapsto(d\iota(v),c\dot\xi+\xi\,dc(v))\).
At the recovered source point its inverse first takes
\(v=d\iota^{-1}(v')\), then
\(\dot\xi=(\dot\xi'-(\xi'/c)dc(v))/c\).
These reciprocal complex maps carry the source and normal
orientations through the same coordinate dictionary.

At source infinity, \(T^{-1}=\epsilon^4t^{-1}\).
With root coordinates \(T^{-1}=z^m\) and
\(t^{-1}=\zeta^m\), the map on the logarithmic
parameter cover is
\begin{equation}\label{iv:k58:eq:RG.17}
 \zeta=\epsilon^{-4/m}z,
 \qquad z=\epsilon^{4/m}\zeta.
\end{equation}
Let \(k_0=3p\) for \(m=4p\) and \(k_0=3p-1\)
for \(m=4p-1\). The source minimal coordinates are
\(X'=z^{-2k_0}T^{-2}X\),
\(Y'=z^{-3k_0}T^{-3}Y\). The target minimal
coordinates \(U=\zeta^{-2k_0}t^{-2}x\),
\(V=\zeta^{-3k_0}t^{-3}y\) satisfy
\[
 U=\epsilon^{-6+8k_0/m}X',\qquad
 V=\epsilon^{-9+12k_0/m}Y'.
\]
The inverse uses the opposite two exponents. They are
\((0,0)\) in the good branch and \((-2/m,-3/m)\)
in the reduced branch. The source minimal equations are
\[
 \begin{aligned}
 m=4p:\quad &(Y')^2=(X')^3+(1-2v)z^{2p}(X')^2
                           +X'+v^2z^{6p},\\
 m=4p-1:\quad &(Y')^2=(X')^3+(1-2v)z^{2p}(X')^2
                           +zX'+v^2z^{6p}.
 \end{aligned}
\]
The target equations have coefficients \(-2+3\epsilon^2\)
and \(g^2\) in the corresponding terms. Substitution
proves their equality: the good equation is unchanged,
and every term of the reduced equation is multiplied by
\(\epsilon^{-6/m}\). The marked sections transform
by the same substitutions.

The reduced ordinary double point is resolved by the two
charts of \cref{iv:f51:eq:S51.8}. Their complete coordinate
maps in the present family are
\[
 \begin{aligned}
 (X'/z,Y'/z,z)&\longmapsto
  (\epsilon^{2/m}X'/z,\epsilon^{1/m}Y'/z,
                                      \epsilon^{-4/m}z),\\
 (X',Y'/X',z/X')&\longmapsto
  (\epsilon^{-2/m}X',\epsilon^{-1/m}Y'/X',
                                      \epsilon^{-2/m}z/X').
 \end{aligned}
\]
Their targets are \((U/\zeta,V/\zeta,\zeta)\) and
\((U,V/U,\zeta/U)\). The inverses use opposite exponents.
Multiplying the ratio coordinates gives the two blowdown
squares, and substitution into their overlap ratios gives
the same map on the common chart. Their exceptional conic
is covered by these two charts as in the supplying root
proof. At the zero section the projective coordinates
\((X'/Y',1/Y')\) acquire the factors
\((\epsilon^{1/m},\epsilon^{3/m})\) in the reduced case,
and both factors are one in the good case.
Thus the marked point/O ideals and their successive Cartier
modules are carried by the displayed maps and reciprocals.
The full Cartier coefficients are the same local divisor
ratios as above, now on these resolved charts.

The source and target root deck maps have the same exponents
\((1,-2k_0,-3k_0)\) on their root/fibre coordinates.
They commute with these diagonal parameter units. A positive
epsilon turn multiplies the target root coordinates by
\begin{equation}\label{iv:k58:eq:RG.18}
 D^{-4}:(\zeta,U,V)\longmapsto
 \begin{cases}
  (\zeta_m^{-4}\zeta,U,V),&m=4p,\\
  (\zeta_m^{-4}\zeta,\zeta_m^{-2}U,\zeta_m^{-3}V),&m=4p-1.
 \end{cases}
\end{equation}
Indeed \(8k_0=6m\), \(12k_0=9m\) in the good
case, and \(8k_0=6m-2\), \(12k_0=9m-3\) in the
reduced case. The inverse endpoint is \(D^4\), with
opposite exponents. The full line endpoint is the lift of
this deck in the transported Cartier frames, with its
prescribed finite character.

The division branch \(mR=bG'\) is carried by the
pointed source map, with the same reference branch and
inverse. The Cartier arrow carries its full norm and
finite-character lift. To compare the transported lift
with the prescribed target lift, first match their finite
character and central normalization. Their coefficient
ratio is a full base unit \(\vartheta(z,\epsilon)\): on
each smooth compact connected source fibre the quotient
of the two line arrows is a nowhere-zero holomorphic
function and hence constant. Its extension on the root
chart is the ratio of the displayed Cartier coefficients.
The common norm and central normalization give
\[
 \prod_{j=0}^{m-1}\vartheta(D^jz,\epsilon)=1,
 \qquad \vartheta(0,\epsilon)=1.
\]
Choose its logarithm with central value zero. The sum
of the logarithms is an integral multiple of \(2\pi i\),
zero at the centre and hence zero throughout the connected
root chart. In the input-coefficient convention, put
\[
 f(z,\epsilon)=-\frac1m\sum_{j=0}^{m-1}
                 j\log\vartheta(D^jz,\epsilon),\qquad
 \mathcal C(p,\xi)=(p,e^{f(z,\epsilon)}\xi),\quad
 \mathcal C^{-1}(p,\xi)=(p,e^{-f(z,\epsilon)}\xi).
\]
Then \(f(Dz,\allowbreak \epsilon)-f(z,\allowbreak \epsilon)
=\allowbreak -\log\vartheta(z,\allowbreak \epsilon)\), so the conjugated
coefficient is exactly
\(e^{f(Dz,\epsilon)}\vartheta(z,\allowbreak \epsilon)e^{-f(z,\epsilon)}=\allowbreak 1\).
This is the full coefficient conjugacy of
\hyperref[iv:proof:K92:infinity-closing]{the root closing comparison} of \cref{night:P3K.92}
applied to the transported line. The map \(\mathcal C\)
and its inverse commute with the suspension, which fixes
the base root coordinate, and with the physical scalars.
Their full coefficients are carried on the annular overlap.

The signed norm-normalized division arrow is
\[
 \Pi=A_0D^{-1}=\nu^{-1}L^n,
 \qquad \Pi^{-1}=DA_0^{-1}=L^{-n}\nu.
\]
Here \(L,\nu,D\) are the operators of
\cref{iv:k58:eq:finite-norm}. The mutually inverse
notation dictionaries for
\cref{iv:eq:K92:IFan18a,iv:eq:K92:IFan18b} are
\[
 (\Pi,n,r_0,D)\longmapsto(L,\nu,r_0,D),\qquad
 (L,\nu,r_0,D)\longmapsto(\Pi,n,r_0,D).
\]
The first target and second source use the notation of
those cited equations: their \(L\) is the full signed
division arrow \(\Pi\) here, and their \(\nu\) is
the sign \(n\) here. The norm unit \(\nu\) of
\cref{iv:k58:eq:finite-norm} remains inside
\(\Pi=\nu^{-1}L^n\). Both dictionaries carry the full
operator coefficients, finite characters and Cartier frames.
Its source translation is \(-nR\), where \(mR=bG'\).
The full norm unit is base-invariant, and \(DLD^{-1}=L\)
in those finite-eigenspace frames. Hence
\(D\Pi D^{-1}=\Pi\), with reciprocal commutation for
\(\Pi^{-1}\), and
\begin{equation}\label{iv:k58:eq:RG.19}
 A_0^4D^{-4}=\Pi^4,\qquad
 A^4D^{-4}=S_{r_0^{4n}}\Pi^4,\qquad
 (A^4D^{-4})^{-1}=\Pi^{-4}S_{r_0^{-4n}}.
\end{equation}
Here \(A=r_0^nA_0\) and \(S_c\) multiplies the physical
line by \(c\). Thus the endpoint-to-initial arrow is
\(\Pi^{-4}S_{r_0^{-4n}}\), with inverse
\(S_{r_0^{4n}}\Pi^4\), on both the ordinary and cap
charts of the supplying comparison. The deck \(A^4\)
is the stated quotient identification. Multiplication
proves that the full line composites are identities before
passing to that quotient.

The scalar path is \(S_{\exp(-4n\theta\log r_0)}\),
\(0\le\theta\le1\); its inverse changes the exponent's
sign. It has endpoints \(1,r_0^{-4n}\) and commutes
with the ordinary-to-cap map. The fourth division translation
specializes to the identity in both branches. Write its
full line arrow as \(\Pi^4=S_c\exp E\), where \(c\)
is its nonzero central line coefficient and \(E\) is
the extending Lie logarithm of \(S_{c^{-1}}\Pi^4\).
The inverse is \(\exp(-E)S_{c^{-1}}\); the path
\(\exp(-\theta E)S_{\exp(-\theta\log c)}\)
carries this whole inverse, including the chosen scalar
logarithm. These are the full extending arrows of
\hyperref[iv:k49:part:fourth-translation]{the fourth-translation comparison} of \cref{night:P3K.49}.

On the marked good fourth cover of the reduced root,
the division section has central value \((1+i)/2\).
For the transported period sections, the full identity is
\begin{equation}\label{iv:k58:eq:RG.20}
 4\log R-\log(4R)=2\omega_1+2\omega_2,
 \qquad
 4\log(\Pi)_{\rm src}-\log(\Pi^4)_{\rm src}
                     =-n(2\omega_1+2\omega_2).
\end{equation}
The integer coefficients are \((2,2)\) at the reference
and are locally constant in the transported lattice. The
map \(z\mapsto-nz\) on the source Lie algebra has
the same map as its inverse since \(n^2=1\).
On the smooth source fibres of the cap annulus, the
line-period arrow is carried in its full Cartier frames.
For their marked uniformization \(\pi\) and frames
\(f_i^{-1},f_j^{-1}\), its local formula is
\[
 (z,\xi)_i\longmapsto
 \left(z+\gamma,
       \frac{f_j(\pi(z+\gamma))}{f_i(\pi(z))}\xi\right)_j,
 \qquad \gamma=-n(2\omega_1+2\omega_2).
\]
Its inverse subtracts \(\gamma\) and uses
\(f_i(\pi(z-\gamma))/f_j(\pi(z))\) at the recovered
point. These ratios include every nonconstant frame unit;
their overlap identities are those of the same Cartier
line. The complete lattice vector and line arrow therefore
enter the annular cochain together with the extending
fourth-translation logarithm.

\medskip\noindent\textbf{The marked annular comparison and its descent.}
\phantomsection\label{iv:k58:part:annular-descent}

Choose an epsilon disc \(D\subset\{|\epsilon|<1/2\}\),
a nonzero reference \(\epsilon_*\), and a fixed annulus
\(C\) in the normalized
\(t\)-base outside all its finite critical values. The coefficients
of \cref{iv:k58:eq:RG.12} are holomorphic on \(D\), so a uniform
root bound gives this choice of \(C\). Its fibres are smooth
elliptic curves on \(C\times D\). At \(\epsilon=0\) the
finite cubic is \(x(x^2-2x+t)\), whose discriminant is
\(4t^2(1-t)\); both finite critical values are outside \(C\).
The comparison of the entire global source, its cusp and its
finite root charts below has parameter domain \(D\setminus\{0\}\).
The continuation over \(\epsilon=0\) used here is the ordinary-to-cap
comparison on \(C\times D\).

Write \(\mathcal P_\epsilon\) for the full ordinary source and
Cartier arrow in \cref{iv:k58:eq:RG.12,iv:k58:eq:RG.13}, and
\(\mathcal Q_\epsilon\) for its cap arrow in
\crefrange{iv:k58:eq:RG.15}{iv:k58:eq:RG.18}. Both include the
finite-unit conjugation and their displayed reciprocal frame maps.
Denote the given global ordinary-to-cap map at the reference
parameter by \(\mathcal N\). Its transported map and reciprocal are
\[
 F_*=\mathcal Q_{\epsilon_*}\mathcal N
                         \mathcal P_{\epsilon_*}^{-1},\qquad
 F_*^{-1}=\mathcal P_{\epsilon_*}\mathcal N^{-1}
                         \mathcal Q_{\epsilon_*}^{-1}.
\]
This is the prescribed reference map in the normalized coordinates.
It carries the integral \(d\delta\), the finite character, the
chosen norm root, and the complete reduced period of
\cref{iv:k58:eq:RG.20}. The tensor-line factor in
\(\mathcal P_\epsilon\) is \(\epsilon^{2(a-1)}\), and
the inverse uses \(\epsilon^{-2(a-1)}\) at the recovered
source point. The cap factors are the full resolved Cartier
factors of \(\mathcal Q_\epsilon\). The chosen division branch,
its nonzero norm unit and its finite-character lift extend on
the normalized cap over \(D\); their signed central norm value
is the same \(+2\) or \(-2\) throughout.

\paragraph{The reference map on the smooth overlap.}
Apply \hyperref[iv:k49:part:annular-marking]{the annular-marking
construction} of \cref{night:P3K.49} to this particular \(C\times D\), with the
reference arrow just specified. The two angular charts \(C_i\)
have chosen branches of the cap root. In this fixed-reference
calculation \(A=A(r_0)\) and \(B=B(r_0)\) are the
full arrows of \cref{iv:k58:eq:independent-root}.
On a chosen sheet, an
element \(A^jB^h\) fixes the sheet exactly when \(j=m\ell\);
it is then \(B^{n\ell+h}\). Thus restriction to this sheet
identifies its quotient with the ordinary line quotient by
\(B\), with inverse given by the same chosen sheet. Changing
sheets uses the indicated full \(A\)-power, its reciprocal,
and its finite line character; the relation is \(A^m=B^n\).

Denote the initial sheet comparisons by \(T_i\). At the
reference parameter choose the Lie logarithm \(c_i\) of
\(F_*T_i^{-1}\), and extend its coefficients in the
source-dualizing and physical-line frames on \(C_i\times D\).
Set \(E_i=\exp(c_i)T_i\), with
\(E_i^{-1}=T_i^{-1}\exp(-c_i)\). These are local
source/Cartier comparisons equal to \(F_*\) at
\(\epsilon_*\). As in the cited construction, their overlap
translations have logarithms \(\ell_{ij}\) zero at
\(\epsilon_*\), lifted along the simply connected parameter
disc. The conventions and resulting maps are
\[
 E_i=\exp(\ell_{ij})E_j,\qquad \ell_{ij}=b_i-b_j,
 \qquad
 \mathcal H|_{C_i}=\exp(-b_i)E_i,
 \quad \mathcal H^{-1}|_{C_i}=E_i^{-1}\exp(b_i).
\]
Here the \(b_i\) are the fixed source-base contour solution
of that construction. Its contours are independent of epsilon,
so it preserves holomorphic dependence and the zero reference
value. Every ordinary and finite-group discrepancy is an
integral period, zero at the reference and constant on the disc;
hence it is zero. The finite powers are included before taking
these logarithms. This proves that the displayed maps and
inverses agree on all overlaps and that
\(\mathcal H|_{\epsilon_*}=F_*\).

In a Cartier line chart their full form is
\[
 (p,\xi)\longmapsto(\phi(p),\mho(p)\xi),\qquad
 (p',\xi')\longmapsto
 (\phi^{-1}(p'),\mho(\phi^{-1}(p'))^{-1}\xi').
\]
The coefficient is the entire nonzero Hom-line coefficient.
Write the Cartier-to-rigidified frame maps as
\(w=\mathfrak e(p)\xi\) and \(w'=\mathfrak f(\phi(p))\xi'\),
with their reciprocal inverses. The rigidified coefficient
and its inverse dictionary are
\[
 \eth(q,\epsilon)=\mathfrak f(\phi(p))\mho(p)\mathfrak e(p)^{-1},
 \qquad \mho(p)=\mathfrak f(\phi(p))^{-1}\eth(q,\epsilon)\mathfrak e(p).
\]
The constant-automorphy description in the cited construction
makes \(\eth\) a nonzero base-dependent unit. In these frames
the cap-chain arrow is \((X_j,Y_j)\mapsto(\eth X_j,\eth^{-1}Y_j)\);
its inverse first recovers the source point and then uses
\((\eth^{-1}X_j',\eth Y_j')\). Conjugation by the displayed
frame maps gives the full Cartier arrow and its reciprocal.
An ambiguity \(A^uB^v\) retains its chain shift
\(knu+kmv\), with inverse shift \(-knu-kmv\).
These are the \hyperref[iv:k49:part:chain-maps]{chain maps} of \cref{night:P3K.49}
applied to this line.
The reference annular cochain remains \(d\delta\), since
\(q_1^d=\epsilon^{-4d}q^d\). The epsilon-unit in this
identity remains in the full line arrow. The lattice vector
and its Cartier period map in \cref{iv:k58:eq:RG.20} are
transported together. In the notation of the
\hyperref[iv:k57:part:annular-comparison]{fixed-scalar infinity
model} of \cref{iv:correction:P3K.57}, its \(F_0\) is precisely \(\mathcal H\);
the inverse notation identification sends that \(F_0\) back
to \(\mathcal H\) with these same source and line coordinates.

\paragraph{The finite and integral cocycles of the global comparison.}
On a simply connected epsilon chart in \(D\setminus\{0\}\),
the full pointed source map identifies the global source with
the normalized source. Its profile is \(III^*+3I_1\): for
small nonzero epsilon the discriminant in
\cref{iv:k58:eq:source-discriminants} has no repeated finite
root. The marked source and its Mordell--Weil group
\(\mathbb ZG\) are those of the
\hyperref[iv:f53:part:data]{source catalogue} of \cref{night:P3F.53} under this
pointed isomorphism. On each such chart keep the root
arrows, their line characters and all cusp and annular periods.

The relevant translation sheaf has zero component quotient.
For the good root its central component group is zero. For
the reduced root it is \(\mathbb Z/2\), the division section
has class \([R]=1\), and \(m=4p-1\) is odd. Thus
\([bG']=[mR]=1\), and
\(\Phi/\langle[bG']\rangle=0\). The ordinary \(I_1\)
fibres and the selected index-one cusp have zero such quotient.
The \hyperref[iv:k41:part:lie-sheaf]{component-kernel
inclusion} of \cref{iv:correction:P3K.41} is therefore an isomorphism: its inverse regards
each translation as a section with zero component class in
this quotient. For a lift with component \(u[bG']\),
composition with the full suspension \(B^u\), and inverse
composition with \(B^{-u}\), places its source point in
the identity component. The line coefficients of these
composites enter the logarithm and its inverse.

The relative vector cochain is solved by
\hyperref[iv:k49:part:lie-cocycles]{the Lie construction} of \cref{night:P3K.49},
with its dualizing and physical-line frames. On a root
chart \(q=z^m\) the source vector becomes \(z^j\) times
the minimal-root vector, with character \(\zeta_m^j\),
\(0\le j<m\). Taking invariants gives the original
coarse Lie line \(\mathcal O(-1)\), and the physical
delta field gives
\[
 0\longrightarrow\mathcal O\delta\longrightarrow V
                       \longrightarrow\mathcal O(-1)\longrightarrow0.
\]
The fixed-contour splitting in the cited proof gives
\(H^1(V)=0\) and its relative solution operator. In its
\(\mathcal O(e)\) frames, \(e\in\{-1,0,1\}\), an
overlap Laurent series \(a(q)=\sum_j a_jq^j\) is split as
\[
 a_0(q)=\sum_{j\ge0}a_jq^j,\qquad
 a_\infty(w)=-\sum_{j<0}a_jw^{e-j},\qquad
 a(q)=a_0(q)-q^ea_\infty(1/q).
\]
For a finite vector cocycle \(b_{gh}=b_g+g b_h\), the
same operator uses \(\bar b=|\Gamma|^{-1}\sum_hb_h\),
so \(b_g=\bar b-g\bar b\). Its inputs are vectors after
the component and integral data have been carried as above.

Compare the full total cochain with its reference value before
this solution: it includes every ordinary overlap, the root
relation \(A^m=B^n\), its prescribed character, the cusp
period, and \cref{iv:k58:eq:RG.20}. The discrepancy of any
Lie lift is an integral two-cochain. It is zero at the reference
and locally constant under continuation in the same transported
lattice, hence zero on the connected punctured epsilon annulus.
The relative solution therefore gives local family comparisons
with the reference value and these finite and integral data.
Denote its ordinary and cap translations by \(\mathcal U\)
and \(\mathcal V\). Each is the exponential of its component
of the solved Lie cochain, and its inverse is the exponential
of the negative section. Their full line form and recovered-source
inverse are those displayed for the Hom-line arrow above.
The complete comparison maps and their inverses are
\[
 \mathcal U\mathcal P,\quad \mathcal V\mathcal Q;
 \qquad \mathcal P^{-1}\mathcal U^{-1},\quad
        \mathcal Q^{-1}\mathcal V^{-1}.
\]
The pointed arrows \(\mathcal P,\mathcal Q\) and the
coherent corrections thus appear as separate factors. The
corrections vanish at the reference parameter, carry the stated
integral periods, and commute with physical multiplication.
This is the relative coherent construction on the present
profile and domains.

\paragraph{The ordinary and cap scalar squares.}
Use the logarithmic parameter \(\varpi\) and the
single-valued unit logarithm \(\Upsilon\):
\[
 \varpi=\frac{\log\epsilon}{2\pi i},\quad
 \epsilon=e^{2\pi i\varpi},\qquad
 \Upsilon(\epsilon)=\frac{\log(1-\epsilon^2)}{2\pi i},
 \quad \Upsilon(0)=0.
\]
Then \(t_v=-2\varpi+\Upsilon\) and the logarithm
of the independent scalar root in
\cref{iv:k58:eq:independent-annulus} is
\(\Xi=kt_v=k(-2\varpi+\Upsilon)\).
The full cap unit has the same value in both coordinate systems:
\[
 q_1=\epsilon^{-4}q,\qquad q_\infty=\epsilon^4/t,
 \qquad h=1-T_0q_\infty=1-t_*/t=q/t.
\]
On the corresponding logarithmic cuts put
\(\varsigma=\log(t^{-1})/(2\pi i)\). The inherited
logarithm satisfies \(s_\infty=\varsigma+4\varpi\),
including the transported integral changes of cuts.
The normalized scalar gluing is
\[
 \mathcal W_\Xi=\exp(n\Xi\varsigma\delta)\mathcal H,
 \qquad
 \mathcal W_\Xi^{-1}=\mathcal H^{-1}
                         \exp(-n\Xi\varsigma\delta).
\]
The source-side fixed-scalar arrow is the full composite
\(\mathcal Q^{-1}\mathcal V^{-1}\mathcal H\mathcal U\mathcal P\). The two-way
coordinate dictionary sends this arrow to \(\mathcal H\)
by left composition with \(\mathcal V\mathcal Q\) and right
composition with \(\mathcal P^{-1}\mathcal U^{-1}\); its inverse is
left composition with \(\mathcal Q^{-1}\mathcal V^{-1}\) and right
composition with \(\mathcal U\mathcal P\). Thus the global scalar
map and its inverse in these local comparisons are
\[
 F_\Xi=\exp(n\Xi s_\infty\delta)
                      \mathcal Q^{-1}\mathcal V^{-1}\mathcal H\mathcal U\mathcal P,
 \qquad
 F_\Xi^{-1}=\mathcal P^{-1}\mathcal U^{-1}\mathcal H^{-1}\mathcal V\mathcal Q
                      \exp(-n\Xi s_\infty\delta).
\]
The variable-scalar cap correction and full reverse square are
\[
 \begin{aligned}
 \exp(-4n\Xi\varpi\delta)\mathcal V\mathcal Q F_\Xi
                  &=\mathcal W_\Xi\mathcal U\mathcal P,\\
 F_\Xi^{-1}\mathcal Q^{-1}\mathcal V^{-1}\exp(4n\Xi\varpi\delta)
                  &=\mathcal P^{-1}\mathcal U^{-1}\mathcal W_\Xi^{-1}.
 \end{aligned}
\]
They follow by substituting \(s_\infty=\varsigma+4\varpi\).
These identities carry the full coefficient of
\(\mathcal Q^{-1}\mathcal V^{-1}\mathcal H\mathcal U\mathcal P\), its source
map, the unit \((1-\epsilon^2)^k\), and the same cap
unit \(h\).

For one positive epsilon turn the ordinary forward scalars
are \(q_1^{-2nk}\) and \(q^{-2nk}\); their ratio is
\(\epsilon^{8nk}\). Define the scalar cochain
\((c_0,c_1)\) on the ordinary and cap charts by
\begin{equation}\label{iv:k58:eq:RG.21}
 \begin{aligned}
 c_0(\varpi)&=\exp\{-2\pi i\,4nk\,\varpi(\varpi-1)\},\\
 c_1(\varpi)&=c_0(\varpi)\exp(-2\pi i\,4n\Xi\varpi),\\
 c_0(\varpi+1)/c_0(\varpi)&=\epsilon^{-8nk},\\
 c_1(\varpi+1)/c_1(\varpi)&=(r/r_0)^{-4n}.
 \end{aligned}
\end{equation}
For the last equality, \(\Xi(\varpi+1)=\Xi(\varpi)-2k\);
the exponent difference is \(8nk\varpi-4nk\Upsilon+8nk\)
in units of \(2\pi i\). Since \(8nk\) is integral,
it gives \(\epsilon^{8nk}(1-\epsilon^2)^{-4nk}
=(r/r_0)^{-4n}\).

Physical multiplication by \(c_0\) on the ordinary
comparison and by \(c_1\) on the cap comparison preserves
their ordinary-to-cap square. Their inverses multiply by
\(c_0^{-1}\) and \(c_1^{-1}\) before the inverse source
and Cartier arrows. The first ratio cancels the ordinary
forward defect. For the cap ratio, the root comparison
continues by \(D^{-4}\), whose quotient identification is
\(A(r)^4D^{-4}=r^{4n}\Pi^4\). Its fixed-reference
counterpart is \(r_0^{4n}\Pi^4\). Their full ratio is
\((r/r_0)^{4n}\), cancelled by the last line of
\cref{iv:k58:eq:RG.21}. The coherent cap correction carries
this same ratio, since
\[
 \mathcal V(r^{4n}\Pi^4)(r_0^{4n}\Pi^4)^{-1}
                  \mathcal V^{-1}=S_{(r/r_0)^{4n}}.
\]
Its reciprocal is \(S_{(r/r_0)^{-4n}}\). Thus the full
\(\Pi\) coefficient, its inverse, and its doubled period
occur in both corrected endpoint maps.
The remaining cap forward scalar is \(h^{-2nk}\) on both
sides. These equalities are identities on parameter collars;
they give both the forward squares and the reversed squares
with every derivative. The functions \(c_0,c_1\) are
cochains on the logarithmic parameter charts with these
transition laws. Their values and reciprocal values are
included in the local comparisons.

\paragraph{Descent of the local comparisons on the epsilon annulus.}
The ratio of two local comparisons is a global extending
translation of the same marked fibre. The source and
line valuation calculation of
\hyperref[iv:k41:part:global-endpoint]{the global scalar group} of \cref{iv:correction:P3K.41}
applies on this punctured parameter domain: the pointed source
has Mordell--Weil group \(\mathbb ZG\), its full root
norms and characters are the transported ones, and its
selected fibre has index one. Explicitly its line lift is
\(\omega(t)U_G^j\). The root and cusp orders give
\[
 e_c+\sum_{i\ne c}e_i/m_i=-1/b,\qquad
 \operatorname{ord}_i\omega=-je_i/m_i,\qquad
 \operatorname{ord}_c\omega+je_c=-u.
\]
The degree-zero divisor equation is \(j/b-u=0\).
With \(\varrho=B_0^{-1}/U_G^b\), this implies
\(\omega=c\varrho^u\) and
\(\omega U_G^{bu}=cB_0^{-u}\). On the quotient by
\(B_\lambda=\lambda B_0\), it is exactly physical
multiplication by \(c\lambda^u\), with its reciprocal
as inverse. These equalities retain the full original-line
descent and the recovered-source inverse of the cited
valuation proof. Evaluation at a fixed ordinary origin
shows that this scalar is holomorphic in epsilon.

Use nested round annuli \(A'\Subset A\Subset D\setminus\{0\}\)
with the chosen epsilon circle in \(A'\), and two angular
charts \(U_+,U_-\) of \(A\) whose overlap has two
simply connected components. Write the maps as
\(I_\pm:\mathcal X_\epsilon\to\mathcal Y_\epsilon\),
and their ratio as
\(I_+=m_cI_-\), where
\(m_c(p,\xi)=(p,c(\epsilon)\xi)\) and
\(m_c^{-1}=m_{c^{-1}}\). Here \(c\) denotes the
entire scalar just calculated, including its winding.
Apply \hyperref[iv:k49:part:scalar-factorization]{the parameter
scalar factorization} of \cref{night:P3K.49} with its variable equal to epsilon.
Choose a logarithm \(\ell_c\) on each overlap component
and a subordinate smooth angular partition \(\chi_++\chi_-=1\).
Set
\[
 b_+=\chi_-\ell_c,\qquad b_-=-\chi_+\ell_c,
 \qquad b_+-b_-=\ell_c.
\]
The extensions by zero are smooth on their respective charts,
and \(\bar\partial_\epsilon b_\pm=f(\epsilon)\,d\bar\epsilon\)
is one form on \(A\). Multiply \(f\) by a smooth radial
cutoff supported in \(A\) and equal to one on a neighborhood
of \(\overline{A'}\), and extend that product \(\widetilde f\)
by zero to the plane. The exact operator is
\[
 (\mathscr C f)(\epsilon)=\frac1\pi
          \int_{\mathbb C}\frac{\widetilde f(w)}{\epsilon-w}\,dA(w),
 \qquad
 \bar\partial_\epsilon\mathscr C f=f(\epsilon)\,d\bar\epsilon
                         \quad\hbox{on }A'.
\]
Consequently \(g_\pm=\exp(b_\pm-\mathscr C f)\) are
nonzero holomorphic functions, with \(g_+/g_-=c\).
The maps and their inverses glue by
\begin{equation}\label{iv:k58:eq:annular-descent}
 \mathcal J|_{U_\pm\cap A'}=m_{g_\pm}^{-1}I_\pm,
 \qquad
 \mathcal J^{-1}|_{U_\pm\cap A'}=I_\pm^{-1}m_{g_\pm}.
\end{equation}
For example \(m_{g_+}^{-1}I_+=m_{c/g_+}I_-
=m_{g_-}^{-1}I_-\); reversing the equality proves
the inverse gluing. The kernel and derivative here are in
the epsilon variable. Both overlap components, the quadratic
cochains of \cref{iv:k58:eq:RG.21}, the full finite
cocycle and \cref{iv:k58:eq:RG.20} remain in these maps.
Physical scaling commutes with their suspension and finite
arrows and acts in each toric chart by its character.
Thus these are reciprocal holomorphic family maps on the
whole smaller parameter annulus.

\paragraph{The return and the reflected description.}
The family map \(\mathcal J\) carries the global restriction
to the normalized source, its Cartier and cap line, the
marked map \(\mathcal H\), and the literal scalar
\(\lambda=(\epsilon^{-2}-1)^N\lambda_0\).
Pull back a connection of the target family by \(\mathcal J\).
It carries every closing arrow by the squares just proved.
Put \(J=\mathcal J|_{\epsilon_*}\) and denote the positive
returns by \(f\) and \(g\). The exact relation is
\(Jf=gJ\), with \(f^{-1}J^{-1}=J^{-1}g^{-1}\).
For the mapping-torus convention \((x,1)\sim(fx,0)\),
the maps \([x,s]\mapsto[Jx,s]\) and
\([y,s]\mapsto[J^{-1}y,s]\) are reciprocal. They
preserve the fibre complex orientation and the positive
epsilon direction. The based root homotopy in
\cref{iv:k58:eq:scalar-based-homotopy} has winding
\(-2k\); hence the target return has index
\(I_{\mathcal T}(-2k)\) in \cref{iv:k58:eq:RG.11}.
This comparison is on the stated annulus and retains the
two given source-zero fans and their source markings.

The reflected description uses one full target period.
Its marked half-turn and reciprocal are
\[
 \mathcal I_\epsilon(Z,V)=(1/Z,P_G^aV),\qquad
 \mathcal I_\epsilon^{-1}(Z',V')=(1/Z',P_G^{-a}V').
\]
The section point and line parameters are \(P_G,P_G^a\);
their target values are \(P_G^{-1},P_G^{-a}\).
The target period and its reciprocal are
\[
 h_{\rm target}(Z',V')=(QZ',P_G^{-a}V'),\qquad
 h_{\rm target}^{-1}(Z',V')=(Q^{-1}Z',P_G^aV').
\]
Their full compositions give
\begin{equation}\label{iv:k58:eq:RG.22}
 \begin{aligned}
 h_{\rm target}\mathcal I_\epsilon(Z,V)
       &=(Q/Z,V)=\mathcal R_\rho(Z,V),\\
 \mathcal I_\epsilon^{-1}h_{\rm target}^{-1}(Z',V')
       &=(Q/Z',V')=\mathcal R_\rho^{-1}(Z',V').
 \end{aligned}
\end{equation}
Both preserve the physical circle. Their integral height
reindexing, full units and reciprocal coefficients identify
this reflection with the map in \cref{iv:k58:eq:RG.6} on the source,
line, quotient and cap charts.

\medskip\noindent\textbf{The paired source-zero returns.}
\phantomsection\label{iv:k58:part:paired-returns}

Use the source, Cartier line and one \(III^*\) cap of
\hyperref[iv:k58:part:bounded-family]{the bounded family}, with
its finite character, integral annular cochain and prescribed
reference map. The two fans are \(\mathcal T_0\) and
\(J\mathcal T_0\). The parameter data are
\[
 (a,b,m)=(1,2,4p)\quad\hbox{or}\quad(2,1,4p-1),
 \qquad p,k\ge1,\quad n=\pm1,\quad N=km,
 \quad r_0^m=\lambda_0.
\]
The colliding finite fibres have their ordinary source
fillings; the sole logarithmic cap is the specified cap at
infinity. The common contracting range is the one fixed in
\hyperref[iv:k58:part:independent-scalar]{the independent scalar family}.

\paragraph{The fixed-scalar physical return.}
On the punctured epsilon annulus, put \(v=\epsilon^{-2}-1\).
The source arrow \(\iota_\epsilon\) and its inverse are
\[
 (X,Y,T)\longmapsto(\epsilon^2X,\epsilon^3Y,\epsilon^4T),
 \qquad
 (x,y,t)\longmapsto(\epsilon^{-2}x,\epsilon^{-3}y,\epsilon^{-4}t).
\]
Both keep \(\epsilon\). The source, Cartier and finite-root maps in
\hyperref[iv:k58:part:infinity-comparison]{the source and root comparison}
carry this arrow to the fixed-scalar infinity model of
\cref{iv:correction:P3K.57}. In particular the primitive
line factor \(\epsilon^{2a}\), its \(b\)-fold iterate
and the height factor \(\epsilon^{-4}\) have product
\(\epsilon^{2ab-4}=1\). Thus they carry the same
suspension scalar and its recovered-source reciprocal.
The cap map includes the full \(D^{-4}\) endpoint,
the signed division-line coefficient and its doubled
period. At the reference root \(r=r_0\), the ratio
\((r/r_0)^{4n}\) of the full fourth-root arrows is one.
Each individual arrow retains \(r_0^{4n}\Pi^4\),
including its complete division and period line coefficient.

The comparison over the parameter annulus has the local
form \(m_{g_\pm}^{-1}I_\pm\), with reciprocal
\(I_\pm^{-1}m_{g_\pm}\), as in
\cref{iv:k58:eq:annular-descent}. These are the complete
source, line and cap maps, with the stated reference map.
Pulling back the target connection by this family
isomorphism gives conjugate positive returns on the
reference fibre. Its inverse gives the reverse conjugacy.
The comparison retains both marked fans by
\cref{iv:k58:eq:RG.22}. A path between nonzero reference
roots inside the common contracting scalar annulus is
carried by the independent family. Its forward and backward
flows identify the reference fibres and conjugate their
fixed-scalar source returns. The same line and tangent
bundle transport preserves the integer characteristic index.
This applies to the base root \(r_*\) used below.

Apply the
\hyperref[iv:k57:part:collision-collars]{collision boundary flow},
\hyperref[iv:k57:part:exterior-cancellation]{exterior cancellation}
and \hyperref[iv:k57:part:scalar-order]{scalar-order bordism} of \cref{iv:correction:P3K.57}
to these fixed-scalar data. Their inverse boundary map is
the reversed flow on the same compact source/line collars.
The relative Euler-line calculation gives the meridian-one
integers \(A_U=0,1\) in the two displayed branches. Its
two determinant-square and finite-link calculations are
\hyperref[iv:k57:part:collision-doubles]{the doubled Cartier calculation}
and \hyperref[iv:k57:part:normal-link]{the normal-link calculation}.

For this physical line \(M_a\), the
\hyperref[iv:k68:part:hermitian-dual]{Hermitian map} of \cref{night:P3K.68}
to \(U=M_a^{-1}\) and its inverse are
\[
 D_{M_a}(ze)=z^{-1}e^*,\qquad
 D_{M_a}^{-1}(\zeta e^*)=\zeta^{-1}e
 \quad(z,\zeta\ne0).
\]
The two cap extensions in
\hyperref[iv:k68:part:spinor-map]{the spinor construction}
are \((a_0,a_1)\mapsto(\overline a_1,-\overline a_0)\)
and \((a'_0,a'_1)\mapsto(-\overline a'_1,\overline a'_0)\).
They are reciprocal and carry the full cap transition
functions. The first-to-second clutch has the two oriented
transfers \(\lambda_M(F)=-\Sigma_{F^{-1}}\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\) of
\cref{iv:k68:eq:PL.1,iv:k68:eq:PL.2}.
Consequently the physical characteristic integer is
\(A_M=-A_U\), with the original positive epsilon
direction. For either stated fan this gives
\begin{equation}\label{iv:k58:eq:RG.23}
 \begin{array}{c|c}
 (a,b,m)&I^{\rm fixed}_{\mathcal T}\\\hline
 (1,2,4p)&0\\
 (2,1,4p-1)&-1.
 \end{array}
\end{equation}

\paragraph{The based scalar path and completed return.}
Use the radius \(\upsilon\), basepoint \(\epsilon_*\),
unit \(u(\epsilon)=(1-\epsilon^2)^k\) and logarithm
\(\ell(\epsilon)=k\log(1-\epsilon^2)\) of
\cref{iv:k58:eq:scalar-based-homotopy}. In particular
\(u_*=u(\epsilon_*)\) and
\(r_*=\epsilon_*^{-2k}u_*r_0\). On the positive circle
the full based homotopy and its reciprocal coefficient are
\[
 \begin{aligned}
 r_s(\epsilon)&=r_*(\epsilon/\epsilon_*)^{-2k}
    e^{(1-s)(\ell(\epsilon)-\ell(\epsilon_*))},\\
 r_s(\epsilon)^{-1}&=r_*^{-1}(\epsilon/\epsilon_*)^{2k}
    e^{-(1-s)(\ell(\epsilon)-\ell(\epsilon_*))},
       \qquad 0\le s\le1.
 \end{aligned}
\]
Here \(\ell(\epsilon)-\ell(\epsilon_*)\) is the
chosen logarithm of \(u(\epsilon)/u_*\). Thus
\(r_s(\epsilon_*)=r_*\) at every stage; at \(s=0\)
it is the root in \cref{iv:k58:eq:RG.10}, and the final
path is \(r_*(\epsilon/\epsilon_*)^{-2k}\).
The displayed exponential keeps the complete nonzero
complex coefficient, including its modulus.

The ordinary suspension throughout this homotopy is
\[
 (P,w)\longmapsto(P-bG,r_s^m c(P)w),\qquad
 (P',w')\longmapsto
   (P'+bG,r_s^{-m}c(P'+bG)^{-1}w'),
\]
where \(c(P)=2(-1)^{b+1}q_1/(r_1(P)r_2(P))\) is
the full coefficient in \cref{iv:k58:eq:independent-suspension}.
Its Cartier frames extend the displayed reciprocal across
the section divisors. On the root line the operators and
inverses are
\[
\begin{gathered}
A(r_s)=r_s^n\nu^{-1}L^nD,\quad
 A(r_s)^{-1}=D^{-1}L^{-n}\nu r_s^{-n},\\
B(r_s)=r_s^m\beta L^m,\quad
 B(r_s)^{-1}=L^{-m}\beta^{-1}r_s^{-m}.
\end{gathered}
\]
They retain \(A(r_s)^m=B(r_s)^n\), the finite character
and the full division and norm units of
\cref{iv:k58:eq:finite-norm}.

Put \(\Xi_s=\log(r_s/r_0)/(2\pi i)\) on its
scalar cut. The full ordinary-to-cap arrow is
\(F_{\Xi_s}=\exp(n\Xi_s s_\infty\delta)F_0\),
with inverse \(F_0^{-1}\exp(-n\Xi_s s_\infty\delta)\).
In the coefficient frames just fixed, its line coefficient
is \(e^{2\pi in\Xi_s s_\infty}\daleth(P)\); its inverse
uses \(\daleth(\phi^{-1}(P'))^{-1}
e^{-2\pi in\Xi_s s_\infty}\) at the recovered point.
For an integer cut change \(j\), the completed arrows are
\(R_j:q_1^{nj}\) on the ordinary line and
\(S_j:h^{nj}\) on the cap line, with reciprocal
\(R_{-j},S_{-j}\). They obey
\[
 F_{\Xi_s+j}R_j=S_jF_{\Xi_s},\qquad
 R_{-j}F_{\Xi_s+j}^{-1}=F_{\Xi_s}^{-1}S_{-j}.
\]
On the cap chain the map is
\((X_i,Y_i)\mapsto(h^{nj}X_i,h^{-nj}Y_i)\),
with reciprocal inverse. On the selected cusp the
\hyperref[iv:k58:part:source-zero-closing]{completed fan closing}
provides the full period reindexing and triangle maps.

Apply the compact parameter-square transport from
\cref{iv:k58:eq:independent-closing} to this homotopy.
On the overlap its fields obey
\(X_{\rm cap}=\partial_sF+dF(X_{\rm ord})\);
they are tangent to the common collars and invariant
under the physical circle. Their forward and reverse
flows are reciprocal on the completed family. At the
constant basepoint path choose the identity transport.
Thus the full return varies by a based isotopy while
its source, cap and line seams obey the displayed squares.

In the two-parameter family take \(j=-2k\) in the
paths \(d_j,b_j\) and their endpoint-fixed interpolation
used to prove \cref{iv:k58:eq:RG.11}. This takes the
diagonal loop to the fixed-scalar source loop followed
by the \(-2k\) scalar loop. With the same reference
fibre \(E\), its return is
\(f_{-2k}=R_{-2k}^{-1}P_{-2k}:E\to E\),
whose inverse is \(P_{-2k}^{-1}R_{-2k}\).
The opposite edge has return \(g_1^{-2k}f_0\) and
inverse \(f_0^{-1}g_1^{2k}\). The square gives their
isotopy, with the full reference and finite-root maps.
The line and tangent bundles match on its cut collars,
so the physical characteristic integrals add as in
\cref{iv:k58:eq:RG.11}. It follows in the integers that
\begin{equation}\label{iv:k58:eq:RG.24}
 I_{\mathcal T}=I^{\rm fixed}_{\mathcal T}
                         -2kA^{\rm scalar}_{\mathcal T}.
\end{equation}

\paragraph{The scalar input and the two source-zero objects.}
The page substitutions in
\cref{iv:k58:eq:scalar-page-values} give
\(A^{\rm scalar}=0\) for \((a,b,m)=(1,2,4p)\) and
\(A^{\rm scalar}=3p-1\) for \((2,1,4p-1)\).
Their reflected-fan equality uses the second native-star
construction and the
\hyperref[iv:k62:part:c2-bordism]{second-star characteristic bordism} of \cref{night:P3K.62}.
For these source data its units are \(\kappa=Q/q_1\)
and \(\alpha=P_G^a\). The first outer map is the
identity. On the second branch's ordered base/normal
triple, \cref{iv:k62:eq:c2-outer-full} is the full map
\[
 \operatorname{diag}(\kappa^{-1},\alpha^{-1},\kappa\alpha),
 \qquad
 \operatorname{diag}(\kappa,\alpha,(\kappa\alpha)^{-1})
\]
in the two directions. The product of each triple of
multipliers is one, so it preserves the full height and
evaluates both inverse coefficients at that same height.
The common physical scalar gauge and its reciprocal in
\cref{iv:k62:eq:c2-common-gauge} match the two charged
cap attachments. The resulting line and tangent bundle
maps are those in \cref{iv:k62:eq:c2-constant-clutch};
they carry the characteristic integrals on both fans.
Hence the scalar values just displayed hold on the two
stated fan objects, for either norm sign.

The cut relation in \cref{iv:k58:eq:RG.9} uses the selected
term \(-1\), the unselected term zero, and the two
source-zero objects identified by the full reflection
in \cref{iv:k58:eq:RG.6}. Its reflection and inverse carry
the same cap data and positive source-zero direction.
Combining that relation with \cref{iv:k58:eq:RG.24} gives
\begin{equation}\label{iv:k58:eq:RG.25}
 \begin{array}{c|c|c}
 (a,b,m)& I_{\mathcal T}
       &[Z_{\mathcal T}]+[Z_{J\mathcal T}]\\\hline
 (1,2,4p)&0&1\\
 (2,1,4p-1)&-1-2k(3p-1)&2+2k(3p-1).
 \end{array}
\end{equation}
The middle column is the integer physical index; the
last column is its image under
\([I]\mapsto1-[I]\) in \(\mathbb Z/28\).
This affine map is its own inverse. For a specified
sum \(S\), the algebraic fibre of addition is
\[
 \{(z,z')\in(\mathbb Z/28)^2:z+z'=S\}
       =\{(t,S-t):t\in\mathbb Z/28\},
\]
with parameterization \(t\mapsto(t,S-t)\) and inverse
the first projection. The ordinary-product obstruction
and the completed source-zero maps remain those of
\hyperref[iv:k58:part:source-zero-closing]{the source-zero construction}.

Finally apply \hyperref[iv:k49:part:global-map]{the global family map} of \cref{night:P3K.49}
with the identity parameter dictionary
\(u_{\rm supplier}=\beth\), \(\beth=u_{\rm supplier}\).
Thus the cover is \(v=\beth^3\), with scalar rescaling
\(\lambda=\beth^{3N}\lambda_0\). Its inverse reverses the
source, Cartier, root and annular maps over the same
pullback base. Use the reference-fibre restriction
\(\mathcal I|_{\beth_*}\) in
\hyperref[iv:k49:part:mapping-tori]{the oriented mapping-torus comparison}.
The positive returns satisfy
\[
 (\mathcal I|_{\beth_*})\Phi_{\rm old,\beth}
      =\Phi_{\rm new,v}^{\,3}(\mathcal I|_{\beth_*}),\qquad
 \Phi_{\rm old,\beth}^{-1}=(\mathcal I|_{\beth_*})^{-1}
              \Phi_{\rm new,v}^{-3}(\mathcal I|_{\beth_*}).
\]
The maps \([x,s]\mapsto[(\mathcal I|_{\beth_*})x,s]\) and
\([y,s]\mapsto[(\mathcal I|_{\beth_*})^{-1}y,s]\) are reciprocal between
the old mapping torus and that of the third iterate.
They preserve the positive parameter direction and
the fibre orientation. Thus the positive \(\beth\)-return
is the third iterate of the positive \(v\)-return
under this full family identification.

\end{proof}

\begin{theorem}[Selected-cusp fan changes and physical returns]\hypertarget{tag-02V5}{}\label{night:P3K.59}
\hypertarget{tag-01UR}{}\label{iv:correction:P3K.59}
\StatementRecord{night:P3K.59}{false}{02V5}{\SeriesRef{night:P3F.54}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.51}, \SeriesRef{night:P3K.52}, \SeriesRef{night:P3K.54}, \SeriesRef{night:P3K.55}}
\StatementRecord{iv:correction:P3K.59}{proved}{01UR}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.59}}
Consider the positive selected-cusp source loop of
\cref{night:P3F.54,night:P3F.56}, with its fixed nonzero scalar,
finite cap, physical height, Cartier line and complete period units.
For every integer \(j\geq0\), use the two periodic fans with bases
\[
 P_j=\begin{pmatrix}1&-j\\0&1\end{pmatrix},\qquad
 R_j=\begin{pmatrix}j+1&-j\\-1&1\end{pmatrix}.
\]
Their oriented clutched-sphere classes are
\[
 [\Phi_{P_j}]=-1-3j(j+1),\qquad
 [\Phi_{R_j}]=-7-24j(j+1)\quad\text{in }\Theta_7=\mathbb Z/28.
\]
On \(P_j\), the ordinary-product variation and ambient
stable-derivative invariants in the marked three-curve basis are
\[
 V_j=\begin{pmatrix}
 0&6(j+1)&-6\\
 6(j+1)&18j(j+1)&-6j\\
 -6&-6j&0
 \end{pmatrix},\qquad
 \delta_j=\begin{pmatrix}-12(j+1)\\-24j(j+1)-12\\12j\end{pmatrix}.
\]
The native relative pairs, in the order \(C_0,C_1,C_2\), are
\[
 (6j,-6(j+1)),\qquad
 (3j(j+1),-21j(j+1)-6),\qquad
 (-6j-6,6j).
\]
For each selected periodic flop in these constructions, write
\(a=V_{ii}\), \(b=\delta_i\), and let \(i'\) be the target label
of the flopped curve. The native Cox arrow and the
ordinary-product comparison give
\[
 V'_{i'i'}=a,\qquad \delta'_{i'}=2a-b,\qquad
 s'=s+\frac{b-a}{2}\pmod {28}.
\]
The \(R_j\) return sequence has least positive period seven and
image \(\{1,13,17,21\}\). In particular \(R_1\) has class one.
These conclusions concern the constructed positive families
and their specified selected arrows.
\end{theorem}
\begin{proof}\leavevmode\par

\par\medskip\noindent\textbf{Three complete fan and native-star arrows.}
\phantomsection\label{iv:k59:part:native-arrows}\par\nopagebreak[4]

Write the ordered fan basis as \(P=(v\ w)\). The two
triangles in each period parallelogram are \((0,v,w)\) and
\((v,w,v+w)\), with all their lattice translates. In the first
vertex chart use \((a,b,c)\), so that
\(q=abc\), \(Z=b\), and \(V=c\). The three native first
charts and their inverse permutations are
\begin{equation}\label{iv:k59:eq:CF.1}
\begin{array}{c|ccc|ccc}
 &z&n_0&n_1&a&b&c\\ \hline
 C_0&b&a&c&n_0&z&n_1\\
 C_1&c&a&b&n_0&n_1&z\\
 C_2&a&b&c&z&n_0&n_1 .
\end{array}
\end{equation}
Their full second charts are given in \cref{iv:k55:eq:GF.11}, with
the reciprocal maps in \cref{iv:k55:eq:native-inverses}.
Thus every native bundle has
\[
 t=z^{-1},\qquad N_0=zn_0,\quad N_1=zn_1,
 \qquad z=t^{-1},\quad n_r=tN_r,
\]
and the physical height is both \(zn_0n_1\) and \(tN_0N_1\).

\paragraph{The lattice and character maps.}
The three flips use the integral basis changes
\begin{equation}\label{iv:k59:eq:CF.2}
\begin{gathered}
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix},\quad
 Q_2=\begin{pmatrix}1&1\\0&1\end{pmatrix},\\
 Q_0^{-1}=Q_2,\qquad
 Q_1^{-1}=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 Q_2^{-1}=Q_0,\qquad P'=PQ_i,\quad i'=(2,2,0)_i.
\end{gathered}
\end{equation}
For \(C_0\), the quadrilateral \((0,v,w,w-v)\) changes
from diagonal \([0,w]\) to \([v,w-v]\); the resulting
triangles are \((0,v,w-v)\) and \((v,w-v,w)\).
For \(C_1\), the quadrilateral \((0,w,v,v-w)\) changes
from \([0,v]\) to \([w,v-w]\), giving the two triangles
of \((v-w,w)\). For \(C_2\), the quadrilateral
\((0,v,w,v+w)\) changes from \([v,w]\) to \([0,v+w]\).
The first triangle of \((v,v+w)\) is \((0,v,v+w)\);
its second, translated by \(-v\), is \((0,w,v+w)\).
The integral bijections \(n'=Q_i^{-1}n\), \(n=Q_in'\)
carry all period labels. These triangle equalities therefore
describe the complete periodic flips and their reverse changes.
For the two specified sequences, direct multiplication gives
\(P_jQ_0=P_{j+1}\) and \(P_jQ_1=R_j\).

On the dense torus the three character arrows and reciprocals are
\begin{equation}\label{iv:k59:eq:CF.3}
\begin{array}{c|cc|cc}
 i&Z'&V'&Z&V\\ \hline
 0&ZV&V&Z'/V'&V'\\
 1&Z&ZV&Z'&V'/Z'\\
 2&Z/V&V&Z'V'&V'.
\end{array}
\qquad q'=q.
\end{equation}
Call these arrows \(\chi_i\). Their exponent matrices are
\(Q_i^{-1}\); multiplication by \(Q_i\) gives the displayed
reciprocals. Substitution in \(a'=q/(Z'V')\), \(b'=Z'\),
\(c'=V'\) gives the first-vertex expressions
\begin{equation}\label{iv:k59:eq:CF.4}
\begin{array}{c|ccc|ccc}
 i&a'&b'&c'&a&b&c\\ \hline
 0&a/c&bc&c&a'c'&b'/c'&c'\\
 1&a/b&b&bc&a'b'&b'&c'/b'\\
 2&ac&b/c&c&a'/c'&b'c'&c'.
\end{array}
\end{equation}
Each row preserves \(abc=a'b'c'\) and has the stated inverse
where its displayed denominators are nonzero. The following
native charts specify the entire common complement of the zero
sections, including the points outside this dense torus.

\paragraph{Both native charts and their inverses.}
Put \(x=n_0\), \(y=n_1\) in the old first native chart.
The old second chart is \((t,X,Y)=(z^{-1},zx,zy)\).
For \(i=0,2\), the two target charts are
\begin{equation}\label{iv:k59:eq:CF.5}
\begin{array}{c|c|c}
 \text{source domain}&\text{target coordinates}&\text{reciprocal}\\ \hline
 y\ne0&(\zeta,u,v)=(x/y,zy,y)&(z,x,y)=(u/v,\zeta v,v)\\
 x\ne0&(\zeta_1,u_1,v_1)=(y/x,zx,x)&(z,x,y)=(u_1/v_1,v_1,\zeta_1v_1)\\
 Y\ne0&(\zeta,u,v)=(X/Y,Y,tY)&(t,X,Y)=(v/u,\zeta u,u)\\
 X\ne0&(\zeta_1,u_1,v_1)=(Y/X,X,tX)&(t,X,Y)=(v_1/u_1,u_1,\zeta_1u_1).
\end{array}
\end{equation}
The target normal coordinate used as each reciprocal denominator
is nonzero on the image of that row. The two target charts have
\(\zeta_1=\zeta^{-1}\), \((u_1,v_1)=\zeta(u,v)\), with
inverse \(\zeta=\zeta_1^{-1}\), \((u,v)=\zeta_1(u_1,v_1)\).
All four rows preserve
\(q=zxy=tXY=\zeta uv=\zeta_1u_1v_1\).
The pairs \((x,y)\ne(0,0)\) and \((X,Y)\ne(0,0)\)
cover the old bundle minus its zero section; the corresponding
target conditions cover the new bundle minus its zero section.
The forward and reverse tables agree on every overlap by the
printed transition formulas.

For \(i=1\), apply the constant exchange \(S(u,v)=(v,u)\)
to the normal pair in each target row. In particular its first
source chart has
\[
 (\zeta,u,v)=(x/y,y,zy),\qquad
 (z,x,y)=(v/u,\zeta u,u),
\]
\[
 (\zeta_1,u_1,v_1)=(y/x,x,zx),\qquad
 (z,x,y)=(v_1/u_1,u_1,\zeta_1u_1).
\]
From the old second chart the rows are
\[
 (\zeta,u,v)=(X/Y,tY,Y),\qquad
 (t,X,Y)=(u/v,\zeta v,v),
\]
\[
 (\zeta_1,u_1,v_1)=(Y/X,tX,X),\qquad
 (t,X,Y)=(u_1/v_1,v_1,\zeta_1v_1).
\]
Here again the denominators are nonzero on the indicated chart
images, and both height identities and target transitions hold.
These expressions are the two rulings of the same rank-one matrix:
\begin{equation}\label{iv:k59:eq:CF.6}
 \begin{pmatrix}x&y\\zx&zy\end{pmatrix}
 =\begin{pmatrix}tX&tY\\X&Y\end{pmatrix}
 =\begin{pmatrix}\zeta v&v\\\zeta u&u\end{pmatrix}
 =\begin{pmatrix}v_1&\zeta_1v_1\\u_1&\zeta_1u_1\end{pmatrix}.
\end{equation}
For \(i=1\) the last two matrices use the normal pair before
the displayed exchange. Thus the source arrows specify the
common punctured conifold, and the respective transitions specify
both complete native normal bundles.

The exchange and its inverse are connected to the identity by
\begin{equation}\label{iv:k59:eq:CF.6a}
 S_s=P_++e^{\pi is}P_-,\qquad
 S_s^{-1}=P_++e^{-\pi is}P_-,\qquad
 P_\pm=\frac12\begin{pmatrix}1&\pm1\\\pm1&1\end{pmatrix},
 \qquad0\le s\le1.
\end{equation}
The two orthogonal projectors have sum one. Thus \(S_s\) is
unitary, \(S_0=1\), and \(S_1=S=S^{-1}\). It commutes with
the scalar transition \(z\,1\), so this is a map of the whole
native bundle for each \(s\), independent of the source-loop
parameter. In the quaternion convention
\(Q=n_0+j\overline{n_1}=n_0+n_1j\), its explicit lift is
\[
 S_sQ=l_sQr_s,\qquad
 l_s=e^{i\pi s/2},\quad r_s=e^{-k\pi s/2},\qquad
 S_s^{-1}Q=l_s^{-1}Qr_s^{-1}.
\]
Expanding the two complex coefficients gives exactly
\cref{iv:k59:eq:CF.6a}. For a normal arrow \(Q\mapsto aQb\),
conjugation by \(S_s\) changes its factors to
\(l_sa l_s^{-1}\) and \(r_s^{-1}br_s\).
These are explicit constant-conjugation homotopies of the two
unit-quaternion maps, so their integral third degrees are retained.

\paragraph{The complete period coefficients.}
Write the old period generators as
\[
 d_1:(Z,V,q)\mapsto(qA_{11}Z,A_{21}V,q),\qquad
 d_2:(Z,V,q)\mapsto(A_{12}Z,qA_{22}V,q),
\]
where the four full nonzero functions are those of
\cref{iv:k55:eq:GF.2,iv:k55:eq:GF.3}. Set
\(d'_s=d_1^{(Q_i)_{1s}}d_2^{(Q_i)_{2s}}\), with reciprocal
\(d_h=(d'_1)^{(Q_i^{-1})_{1h}}(d'_2)^{(Q_i^{-1})_{2h}}\).
Then \(\chi_i d'_s\chi_i^{-1}\) has height factor \(q\)
in its \(s\)-th character and factor one in the other. Its
complete coefficients and their inverse transformation are
\begin{equation}\label{iv:k59:eq:CF.7}
 A'_{rs}=\prod_{h,t}A_{ht}^{(Q_i^{-1})_{rh}(Q_i)_{ts}},
 \qquad
 A_{ht}=\prod_{r,s}(A'_{rs})^{(Q_i)_{hr}(Q_i^{-1})_{st}}.
\end{equation}
Both products retain the constants, norms, higher height terms
and parameter dependence. Their two composites are the identity
because \(Q_iQ_i^{-1}=Q_i^{-1}Q_i=1\). Explicitly,
\begin{equation}\label{iv:k59:eq:CF.8}
\begin{gathered}
 A'_0=\begin{pmatrix}
 A_{11}A_{21}&A_{12}A_{22}/(A_{11}A_{21})\\
 A_{21}&A_{22}/A_{21}
 \end{pmatrix},\\
 A'_1=\begin{pmatrix}
 A_{11}/A_{12}&A_{12}\\
 A_{11}A_{21}/(A_{12}A_{22})&A_{12}A_{22}
 \end{pmatrix},\\
 A'_2=\begin{pmatrix}
 A_{11}/A_{21}&A_{11}A_{12}/(A_{21}A_{22})\\
 A_{21}&A_{21}A_{22}
 \end{pmatrix}.
\end{gathered}
\end{equation}
Taking parameter windings in this full equality gives
\(B'=Q_i^{-1}BQ_i\), with reciprocal \(B=Q_iB'Q_i^{-1}\).

The target second-vertex coordinates
\((\sigma,\tau,\upsilon)\), expressed in the old first vertex,
and their reciprocals are
\begin{equation}\label{iv:k59:eq:second-vertex}
\begin{array}{c|ccc|ccc}
 i&\sigma&\tau&\upsilon&a&b&c\\ \hline
 0&c/a&ab&a&\upsilon&\tau/\upsilon&\sigma\upsilon\\
 1&b/a&a&ac&\tau&\sigma\tau&\upsilon/\tau\\
 2&A_{11}b&ab/A_{21}&A_{21}c/(A_{11}b)&
 A_{11}A_{21}\tau/\sigma&\sigma/A_{11}&\sigma\upsilon/A_{21}.
\end{array}
\end{equation}
In the third inverse row every unit is evaluated at the recovered
physical height \(q=\sigma\tau\upsilon\) and the same source
parameter. The first two target curves are \(C_2\), whose
second native chart is this vertex chart itself. The third is
\(C_0\), and \cref{iv:k55:eq:GF.11} sends its second vertex to
\[
 (\zeta_1,u_1,v_1)
 =\bigl(A'_{11}\upsilon,A'_{21}\tau,
             (A'_{11}A'_{21})^{-1}\sigma\bigr)
 =(c/b,ab,b).
\]
Its reciprocal is
\[
 (\sigma,\tau,\upsilon)
 =\bigl(A'_{11}A'_{21}v_1,(A'_{21})^{-1}u_1,
             (A'_{11})^{-1}\zeta_1\bigr)
 =(A_{11}v_1,u_1/A_{21},A_{21}\zeta_1/A_{11}).
\]
For \(i=0,1\) the same substitutions give
\((c/a,ab,a)\) and \((b/a,a,ac)\), including the stated
normal exchange. Thus each target second chart agrees with
the corresponding native row, with every full unit retained.

\paragraph{Original source, line, cap and family maps.}
Apply the source and line coordinates of
the paragraph \hyperref[iv:f54:part:tate-line]{\emph{The full Tate, line and fan transition}} of \cref{night:P3F.54} and the fan maps of
the paragraph \hyperref[iv:k55:part:periods]{\emph{Characters, periods and the fan map}} of \cref{night:P3K.55}. On the fixed-exterior overlap the
target torus point is \(\chi_i(Z,V,q)\); the original source
and Cartier-line point is recovered by first using the exact
\(\chi_i^{-1}\) in \cref{iv:k59:eq:CF.3}, then the original
source-Cartier chart inverse. In particular the height is the
original \(q\), and the Tate height remains its full function
\(q_T=\kappa(q,\rho)q\), with its analytic inverse.

Let \(\Phi_a\) denote the resulting full coordinate arrow from
an original source-line chart to the chosen native chart, including
the appropriate row above. For an original arrow
\(F_{ba}(p,L)=(f_{ba}(p),c_{ba}(p)L)\), the exact application of
\cref{iv:k54:eq:full-conjugation} is
\begin{equation}\label{iv:k59:eq:source-conjugation}
 F^{\rm nat}_{ba}=\Phi_bF_{ba}\Phi_a^{-1},\qquad
 (F^{\rm nat}_{ba})^{-1}=\Phi_aF_{ba}^{-1}\Phi_b^{-1},
\end{equation}
where
\[
 F_{ba}^{-1}(p',L')=
 \bigl(f_{ba}^{-1}(p'),c_{ba}(f_{ba}^{-1}(p'))^{-1}L'\bigr).
\]
Thus the inverse coefficient is evaluated at the source point
recovered by the displayed character and chart inverses. This
applies to every overlap, period power, annular attachment and
closing map, including its full coefficient. On the fixed
finite cap take \(\Phi_{\rm cap}=1\). Its attachment \(G\)
becomes \(\Phi_aG\), with inverse \(G^{-1}\Phi_a^{-1}\);
the original root action and finite line character are carried
by this same square.

The free period-cell construction of
the paragraph \hyperref[iv:k54:part:equivariance]{\emph{Source, line and cap equivariance}} of \cref{iv:correction:P3K.54} applies to each of these three
chosen conifold cells. With \(D_\gamma\) denoting its complete
old period arrow and \(\Phi_C\) its representative native chart,
the labelled coordinate maps are
\[
 (\gamma',x)\longmapsto
 \bigl(Q_i\gamma',D_{Q_i\gamma'}\Phi_C^{-1}(x)\bigr),
\]
\[
 (\gamma,p)\longmapsto
 \bigl(Q_i^{-1}\gamma,\Phi_CD_\gamma^{-1}(p)\bigr).
\]
Their two composites are identities. Addition of a new period
label \(\epsilon'\) is carried to the original period
\(Q_i\epsilon'\); the full coefficient law is
\cref{iv:k59:eq:CF.7}. Consequently these inverse maps descend
through the precise period and chart identifications. A boundary
arrow on one representative is carried to its translate by
\(D^+_\gamma T_C(D^-_\gamma)^{-1}\), with inverse
\(D^-_\gamma T_C^{-1}(D^+_\gamma)^{-1}\).

Finally apply the construction in the paragraph \hyperref[iv:k54:part:cox-boundary]{\emph{The common Cox boundary and its family action}} of \cref{iv:correction:P3K.54} to these
native charts and physical character. It identifies their
common Cox link with the two quotient products and gives
\[
 (h,q_H)\longmapsto(q_H^{-1}hq_H,q_H),\qquad
 (k,q_H)\longmapsto(q_Hkq_H^{-1},q_H)
\]
as reciprocal boundary arrows, with its displayed full
four-weight action and recovered-source inverses for every
integer total weight. The normal exchange above is included
in the \(C_1\) target chart. Transport the Hermitian metric by
the full \(\Phi_a\). The positive radial map for a resulting
invertible real normal operator \(M\) is
\(N(M)(q_H)=Mq_H/\|Mq_H\|\), with inverse \(N(M^{-1})\),
as in the paragraph \hyperref[iv:k55:part:normal-products]{\emph{Vertex maps and full normal contractions}} of \cref{night:P3K.55}.

The complete coefficient and normal-germ construction of
the paragraph \hyperref[iv:k54:part:equivariance]{\emph{Source, line and cap equivariance}} of \cref{iv:correction:P3K.54} carries this boundary arrow to
the original nonlinear charts. Its rescalings are
\(\delta_\epsilon^{-1}F\delta_\epsilon\) and
\(\delta_\epsilon^{-1}F^{-1}\delta_\epsilon\), with the
displayed normal-derivative limits; its full-collar velocity
flow and reverse flow retain every prescribed boundary jet
and the periodic closing seam. Writing \(\Gamma^-\) and
\(\Gamma^+\) for the resulting original-to-product arrows,
the common-boundary map and its inverse are
\[
 (\Gamma^+)^{-1}\tau\Gamma^-,\qquad
 (\Gamma^-)^{-1}\tau^{-1}\Gamma^+.
\]
These are the original source, line and cap maps transported
through the three character and native-chart dictionaries.
They provide the complete periodic family flops used below.

\par\medskip\noindent\textbf{The selected return and the complete trace system.}
\phantomsection\label{iv:k59:part:selected-update}\par\nopagebreak[4]

Fix one of the three constructed arrows in
\cref{iv:k59:eq:CF.2}, with source star \(C_i\) and target
star \(C_{i'}\). All products below use its original source,
Cartier line, finite cap, physical height and full period units.
The maps of \cref{iv:k59:eq:source-conjugation} identify their
charts, and their displayed reciprocals recover the same source
point before evaluating an inverse line coefficient.

\paragraph{The ordinary and native products.}
Let \(F\) be the selected ordinary return, and \(G\) its native
return on the same filled single-star exterior. The return extends over the added filling pieces by the
identity; its inverse is the original inverse on the exterior
and the identity on those pieces. The marked product
\(\chi_i:E_i\to D^3\times S^3\) and its inverse
\(\chi_i^{-1}\) are those in
the paragraph \hyperref[iv:k31:part:single-curve-restriction]{\emph{Restriction to the common exterior}} of \cref{iv:correction:P3K.31}. The relative map
and its inverse on \(\mathbb ZD_i\) are
given in \cref{iv:k31:eq:disc-restriction}.
Write
\(\Gamma_\theta=b^O_\theta(b^N_\theta)^{-1}\).
Both \(b^O_\theta,b^N_\theta\) map the original fibre
\(P_\theta\) to the same marked reference fibre \(P_0\),
with \(b^O_0=b^N_0=1\). Thus \(\Gamma_\theta\) carries
native product coordinates to ordinary product coordinates;
its reciprocal is \(b^N_\theta(b^O_\theta)^{-1}\).
Here the native charts and both full normal products are given precisely
in \cref{iv:k55:eq:GF.11,iv:k55:eq:native-inverses,iv:k55:eq:full-unit-factors}.
On normal derivatives at the original zero section \(q=0\),
the retained-metric representatives and reciprocals are
\[
 N(U\mathcal K_iU^{-1}),\qquad
 N(U\mathcal K_i^{-1}U^{-1}),\qquad
 \mathcal K_i=\mathcal D_iT_i,
 \quad\mathcal K_i^{-1}=T_i^{-1}\mathcal D_i^{-1}.
\]
The three diagonal factors \(\mathcal D_i\) are the
restrictions at \(q=0\) of the complete functions in
\cref{iv:k55:eq:full-unit-factors}. Their reciprocals negate
the same logarithms. The full height-dependent functions,
including their constants and higher terms, are carried
by the original chart inverses and collar maps below.
Their based homotopy gives the angular map
\[
 q_H\longmapsto L_\theta q_HB_i,\qquad
 L_\theta=U H_{-3}U^{-1},\quad B_i=H_{l_i+3},
 \qquad q'_H\longmapsto L_\theta^{-1}q'_HB_i^{-1}.
\]
In the source charts the rescaling is
\(D_\epsilon(z,\nu)=(z,\epsilon\nu)\), with reciprocal
\((z,\nu)\mapsto(z,\epsilon^{-1}\nu)\) for \(\epsilon>0\).
The maps \(D_\epsilon^{-1}\Gamma_\theta D_\epsilon\)
and \(D_\epsilon^{-1}\Gamma_\theta^{-1}D_\epsilon\)
are reciprocal. Their normal limits are
\[
 (z,\nu)\longmapsto(f_\theta(z),M_\theta(z)\nu),\qquad
 (z',\nu')\longmapsto
 \bigl(f_\theta^{-1}(z'),
 M_\theta(f_\theta^{-1}(z'))^{-1}\nu'\bigr).
\]
The complete chart and full-collar velocity construction in
the paragraph \hyperref[iv:k55:part:normal-products]{\emph{Vertex maps and full normal contractions}} of \cref{night:P3K.55} carries this based
normal homotopy to the original \(\Gamma_\theta\);
the reversed velocity flow carries its reciprocal.
All prescribed boundary jets and the closing seam are retained.

Apply the construction in the paragraph \hyperref[iv:k50:part:inverse-cylinder]{\emph{The inverse cylinder}} of \cref{iv:correction:P3K.50} to this very
comparison. Its angular coefficient velocities are
\[
 u=(\partial_\theta L_\theta^{-1})L_\theta,
 \qquad v=B_i(\partial_\theta B_i^{-1}),
 \qquad a'=u_{\rm ext}a,\quad b'=bv_{\rm ext},
 \quad a(0)=b(0)=1.
\]
The inverse equations are
\((a^{-1})'=-a^{-1}u_{\rm ext}\) and
\((b^{-1})'=-v_{\rm ext}b^{-1}\).
Its full collar velocity has the prescribed
\(\Gamma_\theta^{-1}\) germ and the exact periodic composition
seam. Let \(\psi\) be its endpoint. The degrees \((-6,0)\)
in \cref{iv:k55:eq:GF.12} give
\([\psi]=L^6\), \([\psi^{-1}]=L^{-6}\), with zero central
coordinate by that supplier's relative coefficient isotopy.
Choose the native transport \(P^N_\theta\) to be product
on the support collar, as in that inverse-cylinder construction.
Then \(G\) is the identity there and commutes with
\(\psi_\theta\). Put
\[
 P^O_\theta=P^N_\theta\psi_\theta,\qquad
 (P^O_\theta)^{-1}=\psi_\theta^{-1}(P^N_\theta)^{-1}.
\]
The endpoints \(G=P^N_{2\pi}\), \(F=P^O_{2\pi}\), under
the fixed closing, and \(\psi=\psi_{2\pi}\) satisfy
\begin{equation}\label{iv:k59:eq:ordinary-native}
 F=G\psi,\qquad G=F\psi^{-1},\qquad
 F^{-1}=\psi^{-1}G^{-1},\quad G^{-1}=\psi F^{-1}.
\end{equation}
The ordinary product specified by the full maps
\(\mathcal K_i\) has the same boundary transport.
The affine interpolation of its horizontal lift with the
constructed lift is constant on that full collar.
Its transport and reverse transport give the relative
endpoint isotopy of the paragraph \hyperref[iv:k50:part:inverse-cylinder]{\emph{The inverse cylinder}},
including the complete parameter seam. It carries
the variation, derivative and oriented central class.
Thus its ordinary relative triple \((m,n,s)\) has native
coordinates \((\mu,n,s)\), where \(\mu=m-6\), with inverse
\(m=\mu+6\). Every right and central coordinate is carried
by these same maps.

\paragraph{The common exterior and its reset.}
On the product exterior \(D^3_y\times S^3_{q_H}\), use
\[
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(z,q_H)=(q_Hzq_H^{-1},q_H).
\]
These extend smoothly through the zero of the first factor.
The native chart dictionaries of
\cref{iv:k59:eq:CF.5,iv:k59:eq:second-vertex} are the actual
source and target coordinates of these arrows. For \(C_1\),
the constant normal exchange is already part of the target
dictionary. Its lift \(Q\mapsto l_tQr_t\) in
\cref{iv:k59:eq:CF.6a} conjugates the local left factor
by \(l_t\) and the right factor by \(r_t^{-1}\).
In the product coordinates \(q_H=U(z)Q\),
\(Q=U(z)^{-1}q_H\), \(h=U(z)iU(z)^{-1}\), the same path is
\[
 q_H\longmapsto e^{h\pi t/2}q_He^{-k\pi t/2},\qquad
 q'_H\longmapsto e^{-h\pi t/2}q'_He^{k\pi t/2}.
\]
It extends to the full product exterior by
\[
 Y_t(y,q_H)=(y,e^{y\pi t/2}q_He^{-k\pi t/2}),\qquad
 Y_t^{-1}(y,r)=(y,e^{-y\pi t/2}re^{k\pi t/2}).
\]
These reciprocal maps are smooth at \(y=0\), preserve
both radial collars and extend over \(D^3\times D^4\).
The path starts at the identity. In the target product
before this exchange, the native return and its source recovery are
\[
 f=T\chi_iG\chi_i^{-1}T^{-1},\qquad
 G=\chi_i^{-1}T^{-1}fT\chi_i .
\]
The transported return
\(Y_tfY_t^{-1}\) has reciprocal \(Y_tf^{-1}Y_t^{-1}\).
It is a relative return isotopy carrying both free
coordinates and the oriented central coordinate.
This is the product-coordinate map
of the same local normal exchange.

Write
\(J(x_0+ix_1+jx_2+kx_3)=x_0+ix_1+jx_2-kx_3\).
The complex-normal reset is \(U(y,q_H)=(Jy,Jq_H)\),
with inverse \(U\). Both real factors reverse orientation,
so their product preserves it and extends over the filled
\(D^3\times D^4\). The complete composite and reciprocal are
\begin{equation}\label{iv:k59:eq:full-reset}
 \begin{aligned}
 UT(y,q_H)&=(J(q_H^{-1}yq_H),Jq_H),\\
 T^{-1}U^{-1}(z,r)&=((Jr)(Jz)(Jr)^{-1},Jr).
 \end{aligned}
\end{equation}
For original-to-product charts \(\Lambda^-_\theta\) and
\(\Lambda^+_\theta\), their actual original-chart arrow is
\[
 X_\theta=(\Lambda^+_\theta)^{-1}UT\Lambda^-_\theta,
 \qquad
 X_\theta^{-1}=(\Lambda^-_\theta)^{-1}T^{-1}U^{-1}
                                      \Lambda^+_\theta.
\]
The full source, period, line and cap squares in
\cref{iv:k59:eq:source-conjugation} carry both arrows.
Use the full source-closing arrows
\(c^\pm:E^\pm_0\to E^\pm_{2\pi}\); their inverses
identify terminal fibres with initial fibres.
The complete coefficient squares give
\(X_{2\pi}c^-=c^+X_0\), with reciprocal
\((c^-)^{-1}X_{2\pi}^{-1}=X_0^{-1}(c^+)^{-1}\).
Thus \((\theta,x)\mapsto(\theta,X_\theta x)\), with
inverse \((\theta,z)\mapsto(\theta,X_\theta^{-1}z)\),
is the actual map of the two closed exterior families.
Use \(\phi\) for the physical-circle angle and \(\theta\)
for the source loop. The full four-weight formula
in \cref{iv:k31:eq:reset-family}, with its angle named \(\phi\),
gives physical-circle equivariance for each \(\theta\),
including its middle exponential and reciprocal.
The source, period and cap closing squares above, together
with the periodic full-collar flow and its reverse, give
the complete \(\theta\)-seam and every source-parameter
and spatial derivative there.

The raw directed flop acts by
\((\mu,n,s)\mapsto(-n,\mu+2n,s+n)\), and the reset
exchanges its first two relative coordinates. The complete
calculation and oriented two-ball map in
\cref{iv:k31:eq:P3K.31.12,iv:k31:eq:P3K.31.16,iv:k31:eq:P3K.31.17}
therefore apply to these exact charts and give the new native
triple \((\mu+2n,-n,s+n)\).
Adding the target cylinder endpoint in
\cref{iv:k59:eq:ordinary-native} gives the ordinary update
\begin{equation}\label{iv:k59:eq:CF.9}
 (m,n,s)\longmapsto(m+2n,-n,s+n),\qquad
 (p,r,t)\longmapsto(p+2r,-r,t+r)
\end{equation}
as forward and inverse maps. Their two composites fix all
three coordinates, including the central coordinate modulo \(28\).

\paragraph{The selected variation and derivative.}
The integral coordinate map of
\cref{iv:k31:eq:disc-restriction} sends the negative product
disc to \(D_i\); its inverse on that summand sends \(kD_i\)
to \(k\) times that same disc. The ambient and product frame
maps in \cref{iv:k31:eq:frame-square} have reciprocal matrices
and third-class correction \(-V_{ii}\) on this disc.
Consequently the full first-resolution dictionary is
\begin{equation}\label{iv:k59:eq:selected-dictionary}
 a=V_{ii}=-m-n,\qquad b=\delta_i=-m+n,
 \qquad m=-\frac{a+b}{2},\quad n=\frac{b-a}{2}.
\end{equation}
These are inverse integral maps between \(\mathbb Z^2\)
and the parity lattice \(\{(a,b):a\equiv b\pmod2\}\)
of \cref{iv:k31:eq:relative-pair,iv:k31:eq:parity-dictionary}.
The target has the same carried frame dictionary. Substitution
of \cref{iv:k59:eq:CF.9} gives
\begin{equation}\label{iv:k59:eq:CF.10}
 V'_{i'i'}=a,\qquad \delta'_{i'}=2a-b,\qquad
 s'=s+\frac{b-a}{2}\quad\text{in }\mathbb Z/28.
\end{equation}
On triples \((a,b,s)\) the inverse is
\((c,d,t)\mapsto(c,2c-d,t+(d-c)/2)\).
The parity lattice is preserved, and direct composition
cancels the integral increments \((b-a)/2\) and \((a-b)/2\).
The full target trace maps give the following affine solution
spaces in the marked meridian and relative-cycle bases.
The remaining coordinates are specified in each weight case.

\paragraph{The target trace map and its inverse coordinates.}
\phantomsection\label{iv:k59:part:trace-system}
For the actual target basis \(P'\), use its full coefficients
in \cref{iv:k59:eq:CF.7,iv:k59:eq:CF.8}. The physical character
is \((\xi,\upsilon)^t=(P')^{-1}e_2\), with inverse
\(e_2=P'(\xi,\upsilon)^t\). Thus
\[
 w=(\xi,\upsilon,-\xi-\upsilon),\qquad
 d=(-\xi-2\upsilon,-2\xi-\upsilon,\xi-\upsilon),
\]
and \(I_j=-3w_j+d_j(l_j+3)\),
\(W_j=-3w_j-d_j(l_j+3)\), with the actual winding
entries \(l_j\) of \cref{iv:k55:eq:GF.8}.
The integral basis maps send \(e_j\) to the positive meridian
and its dual \(D_j\); inverse coordinates are their intersection
pairings. The two action prisms and their derivative prisms
in \cref{iv:k55:eq:GF.18,iv:k55:eq:GF.19} give
\begin{equation}\label{iv:k59:eq:trace-map}
 \begin{aligned}
 V'(w_je_j-w_ke_k)&=I_je_j-I_ke_k,\\
 w_j\delta'_j-w_k\delta'_k&=W_j-W_k
                         \qquad(0\le j,k\le2).
 \end{aligned}
\end{equation}
The pairs with \(k=0\) are the two original prisms; every
other pair is their difference. The doubled intersection
square in \cref{iv:k55:eq:intersection-square} gives
\((V')^t=V'\) in these same integral bases.

For a target with three nonzero weights, put \(r_j=1/w_j\)
and \(D=\operatorname{diag}(I_j/w_j)\).
The two vectors \(w_je_j-w_0e_0\), \(j=1,2\), are
independent and lie in \(\ker(r^t)\), a plane, so they
are a basis of that plane. The diagonal matrix \(D\)
maps each to \(I_je_j-I_0e_0\).
For a symmetric homogeneous solution \(H\), the equation
\(H\ker(r^t)=0\) gives
\(\langle Hx,y\rangle=\langle x,Hy\rangle=0\)
for every \(y\) in that plane. Thus \(Hx\) lies in
\(\mathbb Qr\), and symmetry gives \(H=c\,rr^t\).
Conversely that matrix annihilates the plane. The derivative
equations say that each \(w_j\delta'_j-W_j\) equals a
single constant \(e\). The complete solution and the inverse
coordinates supplied by the selected entry are therefore
\begin{equation}\label{iv:k59:eq:CF.11}
 V'=D+c\,rr^t,\qquad \delta'_j=(W_j+e)/w_j,
\end{equation}
\begin{equation}\label{iv:k59:eq:CF.12}
 c=w_{i'}^2a-w_{i'}I_{i'},\qquad
 e=w_{i'}(2a-b)-W_{i'}.
\end{equation}
Substitution into the selected diagonal and derivative
recovers exactly \(a,2a-b\); substitution into every
prism recovers \cref{iv:k59:eq:trace-map}.
The homogeneous kernel before the selected entries is
\(\mathbb Q(rr^t,0)\oplus\mathbb Q(0,r)\).
The selected two evaluations are nonzero on its respective
generators, so both kernel coordinates are fixed uniquely.
The constructed target product supplies integral invariants
satisfying all these equations. Uniqueness identifies those
integral invariants with the displayed rational expressions.

The remaining targets have one zero weight. Indeed
\((\xi,\upsilon)\) is primitive because \(P'\) is
unimodular. Two zero entries of \(w\) would force
\(\xi=\upsilon=0\). With zero index \(k\), the other two
weights sum to zero and have greatest common divisor one;
they are \(+1,-1\).
Using \(k\) as the second index in
\cref{iv:k59:eq:trace-map} gives the complete columns
\(w_jV'e_j=I_je_j-I_ke_k\), \(j\ne k\).
Together with symmetry these read
\begin{equation}\label{iv:k59:eq:CF.13}
 \begin{aligned}
 V'_{jj}&=I_j/w_j,&V'_{kj}=V'_{jk}&=-I_k/w_j,\\
 V'_{pq}&=0\quad(p,q\ne k,\ p\ne q),&
 \delta'_j&=(W_j-W_k)/w_j\quad(j\ne k).
 \end{aligned}
\end{equation}
The two remaining coordinates are exactly
\(V'_{kk},\delta'_k\); the homogeneous kernel is
\(\mathbb Q(e_ke_k^t,0)\oplus\mathbb Q(0,e_k)\).
For the selected target \(i'=k\),
\cref{iv:k59:eq:CF.10} gives both coordinates and the
inverse evaluation is again their displayed pair.
For a retained fixed target \(k\ne i'\), both selected
evaluations vanish on this kernel, as direct substitution
of \(e_ke_k^t\) and \(e_k\) shows. The two free values
are then the actual fixed-star data of that target.
The two sequences below use their specified constructed
targets and the entries determined by these exact maps.

\par\medskip\noindent\textbf{The horizontal sequence and its complete invariants.}
\phantomsection\label{iv:k59:part:staircase}\par\nopagebreak[4]

For each integer \(j\ge0\), the first ordered fan and its inverse
lattice map are
\begin{equation}\label{iv:k59:eq:CF.14}
 P_j=\begin{pmatrix}1&-j\\0&1\end{pmatrix},\qquad
 P_j^{-1}=\begin{pmatrix}1&j\\0&1\end{pmatrix}.
\end{equation}
The two triangles and every translate are those of
\cref{iv:k55:eq:fan-triangles}, with this exact matrix.
In the original torus coordinates the character map and its inverse are
\[
 (Z,V,q)\longmapsto(x_j,y_j,q)=(ZV^j,V,q),\qquad
 (x_j,y_j,q)\longmapsto(x_jy_j^{-j},y_j,q).
\]
These maps have domain \(Z,V\ne0\). Their matched cone-chart maps
and reciprocals, including the height-zero charts, are the maps of
the paragraph \hyperref[iv:k55:part:periods]{\emph{Characters, periods and the fan map}} of \cref{night:P3K.55}, together with \cref{iv:k59:eq:CF.4,iv:k59:eq:CF.5}.
The period basis is \((h,h^{-j}B)\), with inverse
\((h,B)=(h,(h)^j(h^{-j}B))\). In these characters its four
complete multipliers are
\begin{equation}\label{iv:k59:eq:horizontal-units}
 \mathcal A_j=
 \begin{pmatrix}
 \kappa\alpha^j&g\kappa^{-j}\alpha^{-j^2}\eta^j\\
 \alpha&\eta\alpha^{-j}
 \end{pmatrix},\qquad \eta=\lambda\beta.
\end{equation}
Writing its entries as \(A_{rs}\), the reciprocal coefficient map is
\[
 \kappa=A_{11}A_{21}^{-j},\quad \alpha=A_{21},\quad
 \eta=A_{21}^jA_{22},\quad
 g=A_{11}^jA_{12}A_{21}^{-j^2}A_{22}^{-j}.
\]
Direct substitution gives both identity composites. All coefficients
are evaluated at the same original \(q\) and source parameter;
their nonvanishing on the protected domains defines every reciprocal.
In particular the fixed nonzero scalar \(\lambda\) is retained.

The horizontal step is the actual \(C_0\) flip
\(P_jQ_0=P_{j+1}\), with selected target \(C_2\).
Its character map, inverse and period-label maps are
\[
 (x_j,y_j,q)\longmapsto(x_jy_j,y_j,q),\qquad
 (x_{j+1},y_{j+1},q)\longmapsto
             (x_{j+1}/y_{j+1},y_{j+1},q),
\]
\[
 (a,b)\longmapsto(a+b,b),\qquad
 (a',b')\longmapsto(a'-b',b').
\]
Substitution in \cref{iv:k59:eq:CF.8} sends
\(\mathcal A_j\) exactly to \(\mathcal A_{j+1}\),
including its four full functions. The inverse is the
\(Q_2\) coefficient map of that equation.
The two native charts, their overlap and their reciprocals in
\cref{iv:k59:eq:CF.5} give the entire common complement of the
selected zero sections. The labelled period translates and the
full source-line arrows are those of
\cref{iv:k59:eq:source-conjugation}. For example an original
arrow \(F(p,L)=(f(p),c(p)L)\) is carried to
\(\Phi_bF\Phi_a^{-1}\), with reciprocal
\(\Phi_aF^{-1}\Phi_b^{-1}\); the latter evaluates
\(c^{-1}\) at the recovered source point \(f^{-1}(p')\).
The finite cap uses \(\Phi_{\rm cap}=1\). These maps carry its
root and line characters and every full endpoint-collar germ.
The physical circle angle \(\phi\) acts in the displayed characters
by \((x_j,y_j)\mapsto(e^{ij\phi}x_j,e^{i\phi}y_j)\).
The character step intertwines this with the target weights
\((j+1,1)\); it leaves the positive source-loop parameter
\(\theta\) and its closing unchanged.

\paragraph{The initial physical return.}
At \(j=0\), \cref{iv:k51:eq:matrix,iv:k52:eq:ST.9}
give the complete variation and derivative in the original ordinary
product. The exact based homotopy
in \cref{iv:k55:eq:GF.10a}, with its inverse conjugation, carries
that product to the present one; it fixes both radial collars
and both parameter endpoints and retains the full unit maps.
The same positive \(\rho\)-loop, scalar and finite cap are used
in \cref{iv:f56:eq:SC.19}. Its physical line is \(M\).
The marked transfer maps in
\cref{iv:k68:eq:PL.1,iv:k68:eq:PL.3} are
\[
 D_M(ze)=z^{-1}e^*,\qquad
 D_M^{-1}(\zeta e^*)=\zeta^{-1}e\quad(z,\zeta\ne0),
\]
and on the two spinor caps they are
\(Q(a,b)=(\overline b,-\overline a)\), \(Q^{-1}=-Q\).
The product-piece map \((u,y')\mapsto(\mathfrak r(y'),u)\)
has inverse \((y,q_H)\mapsto(q_H,\mathfrak r(y))\), where
\(\mathfrak r(y_0,y_1,y_2,y_3)=(-y_0,y_1,y_2,y_3)\).
These are the precise maps of the cited physical transfer; they give
\(\lambda_M(F)=-\Sigma_{F^{-1}}\) and the positive native
central convention. Therefore the initial coordinate is
\[
                         s_0=-1\quad\hbox{in }\mathbb Z/28.
\]
This initial value is supplied before any flip of the two sequences.

\paragraph{Induction with the selected trace coordinates.}
Write \(V_j\) for the ordinary variation matrix and
\(\delta_j\) for its ambient derivative vector. The claims are
\begin{equation}\label{iv:k59:eq:CF.15}
 \begin{gathered}
 s_j=-1-3j(j+1)\pmod{28},\\
 V_j=\begin{pmatrix}
 0&6(j+1)&-6\\
 6(j+1)&18j(j+1)&-6j\\
 -6&-6j&0
 \end{pmatrix},\qquad
 \delta_j=\begin{pmatrix}-12(j+1)\\-24j(j+1)-12\\12j\end{pmatrix}.
 \end{gathered}
\end{equation}
The native free pairs in the ordered stars \(C_0,C_1,C_2\) are
\begin{equation}\label{iv:k59:eq:CF.16}
 (6j,-6(j+1)),\qquad
 (3j(j+1),-21j(j+1)-6),\qquad
 (-6j-6,6j).
\end{equation}

The winding matrix of \cref{iv:k59:eq:horizontal-units} and its
complete trace inputs are
\begin{equation}\label{iv:k59:eq:CF.17}
 \begin{gathered}
 \mathcal H_j=\begin{pmatrix}-6&6j\\0&0\end{pmatrix},\qquad
 l=(0,-6(j+1),0),\quad w=(j,1,-j-1),\\
 d=(-j-2,-2j-1,j-1),\\
 I=(-6(j+1),12j(j+1),6j),\qquad
 W=(6,-12j(j+1)-6,6).
 \end{gathered}
\end{equation}
Here \(\mathcal H_j=-6P_j^{-1}e_1e_1^tP_j\) and
\((j,1)^t=P_j^{-1}e_2\), with inverse
\(e_2=P_j(j,1)^t\). Applying
\cref{iv:k55:eq:statement-degrees} to these integral inputs
gives every displayed component of \(I,W\).

The initial matrix and vector in \cref{iv:k59:eq:CF.15}
are exactly the initial values just transported. At the next step
\cref{iv:k59:eq:CF.10} gives the target entries
\(V'_{22}=0\), \(\delta'_2=12(j+1)\).
The target weights \((j+1,1,-j-2)\) are all nonzero for
every \(j\ge0\). The inverse trace coordinates of
\cref{iv:k59:eq:CF.12} are explicitly
\[
 c=6(j+1)(j+2),\qquad e=-12(j+1)(j+2)-6.
\]
Inserting them into \cref{iv:k59:eq:CF.11} gives exactly
\(V_{j+1},\delta_{j+1}\) in
\cref{iv:k59:eq:CF.15}. The trace map and its two selected
evaluations have zero common homogeneous kernel, as proved there.
Consequently this is the complete matrix and vector of the
constructed target, in those same integral bases.

The inverse parity dictionary and the full ordinary/native cylinder
of \cref{iv:k59:eq:selected-dictionary,iv:k59:eq:ordinary-native}
give, in each star,
\[
 r_i=\frac{\delta_i-V_{ii}}2,\qquad
 \mu_i=-\frac{\delta_i+V_{ii}}2-6,
 \qquad
 V_{ii}=-\mu_i-r_i-6,\quad
 \delta_i=-\mu_i+r_i-6.
\]
All displayed pairs have the required integral parity. These mutually
inverse maps give \cref{iv:k59:eq:CF.16}. In particular the
selected native \(C_0\) pair transforms as
\[
 (6j,-6(j+1))\longmapsto(-6j-12,6(j+1)),
\]
which is the target \(C_2\) pair at \(j+1\).
The reset is the full map of \cref{iv:k59:eq:full-reset};
its inverse and the inverse cylinder give the same marked
central coordinate. Its increment is therefore
\[
                   s_{j+1}=s_j-6(j+1).
\]
The polynomial in \cref{iv:k59:eq:CF.15} has this increment
and initial value \(-1\). Induction proves the return formula
and all the ordinary and native invariants for every \(j\ge0\).

\par\medskip\noindent\textbf{The adjacent sequence and its exact range.}
\phantomsection\label{iv:k59:part:adjacent-family}\par\nopagebreak[4]

On each constructed \(P_j\) perform its \(C_1\) flip. Its
target fan, inverse basis and character maps are
\begin{equation}\label{iv:k59:eq:CF.18}
 R_j=P_jQ_1=\begin{pmatrix}j+1&-j\\-1&1\end{pmatrix},\qquad
 R_j^{-1}=\begin{pmatrix}1&j\\1&j+1\end{pmatrix},\quad j\ge0,
\end{equation}
\[
 (x_j,y_j,q)\longmapsto(X_j,Y_j,q)=(x_j,x_jy_j,q),\qquad
 (X_j,Y_j,q)\longmapsto(X_j,Y_j/X_j,q).
\]
In original coordinates \((X_j,Y_j)=(ZV^j,ZV^{j+1})\),
with reciprocal \((Z,V)=(X_j^{j+1}Y_j^{-j},Y_j/X_j)\).
The period-label change and its inverse are
\((a,b)\mapsto(a,a+b)\) and
\((a',b')\mapsto(a',b'-a')\).
The complete target multipliers \(\mathcal E_j=(E_{rs})\)
and their inverse map are the \(Q_1\) specialization
\[
 \mathcal E_j=\begin{pmatrix}
 A_{11}/A_{12}&A_{12}\\
 A_{11}A_{21}/(A_{12}A_{22})&A_{12}A_{22}
 \end{pmatrix},
\]
\[
 A_{11}=E_{11}E_{12},\quad A_{12}=E_{12},\quad
 A_{21}=\frac{E_{21}E_{22}}{E_{11}E_{12}},\quad
 A_{22}=E_{22}/E_{12}.
\]
These identities keep the full functions in
\cref{iv:k59:eq:horizontal-units}. The \(C_1\) native-chart
rows and the constant normal exchange in
\cref{iv:k59:eq:CF.5,iv:k59:eq:CF.6a} give both complete
bundle charts and their inverses. Their source, line, finite-cap,
period and full-closing squares are
given in \cref{iv:k59:eq:source-conjugation,iv:k59:eq:full-reset}.
Thus this is a finite composition of the specified full family
arrows for each \(j\), on the original positive source loop.

The selected old native pair and its reset target pair are
\[
 (3j(j+1),-21j(j+1)-6)
       \longmapsto(-39j(j+1)-12,21j(j+1)+6).
\]
The target ordinary left coordinate is larger by six. Therefore
the selected \(C_2\) entries are
\[
 N_{j,22}=18j(j+1),\qquad
 \epsilon_{j,2}=60j(j+1)+12,
\]
where \(N_j,\epsilon_j\) denote the target ordinary
variation and derivative. Their full trace inputs, obtained from
\(R_j^{-1}e_2=(j,j+1)^t\), are
\begin{equation}\label{iv:k59:eq:adjacent-traces}
 \begin{gathered}
 \mathcal K_j=\begin{pmatrix}-6(j+1)&6j\\-6(j+1)&6j\end{pmatrix},\quad
 l=(12j+6,-12j-6,6j),\\
 w=(j,j+1,-2j-1),\qquad d=(-3j-2,-3j-1,-1),\\
 I=(-18(j+1)(2j+1),18j(2j+1),0),\\
 W=(36j^2+48j+18,-36j^2-24j-6,12j+6).
 \end{gathered}
\end{equation}
For \(j\ge1\), all weights are nonzero. The exact inverse
trace coordinates are
\[
 c=18j(j+1)(2j+1)^2,\qquad
 e=-6(2j+1)(10j^2+10j+3).
\]
Substitution in \cref{iv:k59:eq:CF.11} therefore gives
\begin{equation}\label{iv:k59:eq:adjacent-invariants}
 N_j=\begin{pmatrix}
 36(j+1)(2j+1)&18(2j+1)^2&-18(j+1)(2j+1)\\
 18(2j+1)^2&36j(2j+1)&-18j(2j+1)\\
 -18(j+1)(2j+1)&-18j(2j+1)&18j(j+1)
 \end{pmatrix},
\end{equation}
\[
 \epsilon_j=\begin{pmatrix}
 -24(5j^2+6j+2)\\-24(5j^2+4j+1)\\12(5j^2+5j+1)
 \end{pmatrix},\qquad j\ge1.
\]
The same inverse parity and cylinder maps give its three native pairs
\[
 \begin{array}{c|rr}
 C_0&24j^2+18j&-96j^2-126j-42\\
 C_1&24j^2+30j+6&-96j^2-66j-12\\
 C_2&-39j(j+1)-12&21j(j+1)+6.
 \end{array}\qquad j\ge1.
\]
The selected \(C_2\) pair was already obtained by the actual reset
for every \(j\ge0\). At \(j=0\) the weights are \((0,1,-1)\).
The zero-weight trace formula in \cref{iv:k59:eq:CF.13} gives
\[
 N_0=\begin{pmatrix}a&18&-18\\18&0&0\\-18&0&0\end{pmatrix},
 \qquad \epsilon_0=(b,-24,12)^t,
\]
where \(a,b\) are the actual retained \(C_0\) evaluations.
The two homogeneous generators are supported at that fixed star.
Thus the determined nonfixed native pairs are \((6,-12)\) at
\(C_1\) and \((-12,6)\) at \(C_2\). The return increment
uses the old selected \(C_1\) right coordinate and is valid at
this endpoint as well. It gives
\begin{equation}\label{iv:k59:eq:CF.19}
 t_j=[\Phi_{R_j}]=s_j-21j(j+1)-6
                  =-7-24j(j+1)\pmod{28},\qquad j\ge0.
\end{equation}

\paragraph{The two complete residue calculations.}
For the integer polynomial \(p(j)=-1-3j(j+1)\),
\[
 p(j+28)-p(j)=-28(6j+87),\qquad p(-1-j)=p(j).
\]
The fourteen values at \(j=0,\ldots,13\) are
\[
 27,21,9,19,23,21,13,27,7,9,5,23,7,13\pmod{28}.
\]
Euclidean division by \(28\) carries every \(j\ge0\) to
\(0\le r\le27\). For \(r\ge14\), reflection and one
period carry it to \(27-r\in\{0,\ldots,13\}\).
These explicit integer maps prove the complete image
\(\{5,7,9,13,19,21,23,27\}\). For a positive period \(h\),
subtracting its increments at \(j=0\) and \(j=1\) gives
\(-6h\equiv0\pmod{28}\), hence \(h=14k\).
The increment at zero is then \(-42k(14k+1)\).
Its divisibility by \(28\) forces \(k\) even. Thus the least
positive period is \(28\).

For \(t(j)=-7-24j(j+1)\),
\[
 t(j+7)-t(j)=-28(12j+48).
\]
The values at \(j=0,\ldots,6\) are
\(21,1,17,13,17,1,21\). Euclidean remainder modulo seven
therefore gives exactly \(\{1,13,17,21\}\) as its image.
For every positive period \(h\), the difference of its increments
at zero and one is \(-48h\); divisibility by \(28\) gives
\(7\mid h\). Seven is consequently the least positive period.
In particular the constructed
\(R_1=(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix})\)
has positive physical return class one. The exact supporting
calculations and original diagnostic scopes are in \cref{iv:programs}.

\end{proof}

\begin{theorem}[The source-zero pair and its order-two choice]\hypertarget{tag-02V7}{}\label{night:P3K.60}
\StatementRecord{night:P3K.60}{false}{02V7}{\SeriesRef{night:P3K.23}, \SeriesRef{night:P3K.29}, \SeriesRef{night:P3K.31}, \SeriesRef{night:P3K.57}, \SeriesRef{night:P3K.58}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.80}, \SeriesRef{night:P3K.83}, \SeriesRef{night:P3K.88}}
\hypertarget{tag-01UT}{}\label{iv:correction:P3K.60}
\StatementRecord{iv:correction:P3K.60}{proved}{01UT}{\SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.60}}
Use the marked source, section and selected height of
\cref{night:P3K.58}:
\begin{equation}\label{iv:k60:eq:source-data}
 Y^2=X^3+(1-2v)X^2+TX+v^2,\qquad
 G=(0,v),\qquad q=T-(v^2-2v).
\end{equation}
Fix one \(III^*\) cap with
\begin{equation}\label{iv:k60:eq:cap-data}
 (a,b,m)=(1,2,4p)\quad\text{or}\quad(2,1,4p-1),
 \qquad p,k\in\mathbb Z_{\geq1},\qquad n\in\{1,-1\},
 \qquad \lambda(v)=\lambda_0v^{km}.
\end{equation}
Here \(\lambda_0\ne0\), the positive \(v\)-loop is sufficiently
small for the source and cap construction, and \(n\) is the
signed cap norm. Fix the full Cartier line, root generator,
finite character, reference annular map and integral cochain.
The two colliding finite sites have their original source
neighbourhoods. No additional logarithmic disc meets either site. Let \(\mathcal T\) be the initial fan with
physical vertical edge and let \(J\mathcal T\) be its
opposite-diagonal reflection, with their integral period indexing.

In the single native product of
\hyperref[iv:k60:part:native-square]{the diagonal-star comparison},
write \((\iota,\varsigma)\) for the two integral free coordinates
of the positive relative return in the ordered generators \(L,R\).
In the relative group modulo its disc-supported central subgroup,
the ordered free-coordinate map and inverse are
\([L^\iota R^\varsigma]\mapsto(\iota,\varsigma)\) and
\((\iota,\varsigma)\mapsto[L^\iota R^\varsigma]\), respectively.
Then
\begin{equation}\label{iv:k60:eq:single-native-pair}
 (\iota,\varsigma)=(1-a,a),\qquad
 [Z_{J\mathcal T}]-[Z_{\mathcal T}]
       =a\quad\text{in }\Theta_7\cong\mathbb Z/28.
\end{equation}
The source and cap arrows give the relative square under the
degree-two parameter cover in \eqref{iv:k60:eq:relative-square}.
The doubled plumbing has the closed ordinary product
\eqref{iv:k60:eq:ordinary-full-product}, with the source,
line, period and cap maps used in the native comparison.

Define the physical scalar value
\begin{equation}\label{iv:k60:eq:scalar-value}
 A_{\rm scalar}=
 \begin{cases}
 0,&(a,b,m)=(1,2,4p),\\
 3p-1,&(a,b,m)=(2,1,4p-1).
 \end{cases}
\end{equation}
These are the two values of the physical scalar calculation in
\hyperref[iv:k58:part:independent-scalar]{the scalar-root comparison};
the infinity comparison of \cref{night:P3K.57,night:P3K.58}
gives
\[
 [Z_{\mathcal T}]+[Z_{J\mathcal T}]=a+2kA_{\rm scalar}.
\]
Together with \eqref{iv:k60:eq:single-native-pair}, this has exactly
the two ordered solutions
\begin{equation}\label{iv:k60:eq:paired-possibilities}
 \bigl([Z_{\mathcal T}],[Z_{J\mathcal T}]\bigr)
   =\bigl(kA_{\rm scalar}+14e,\,
            a+kA_{\rm scalar}+14e\bigr),
       \qquad e\in\{0,1\}.
\end{equation}
For an ordered solution, the inverse is
\(e=[Z_{\mathcal T}-kA_{\rm scalar}]_{28}/14\), where
\([\,\cdot\,]_{28}\) is the representative in
\(\{0,\ldots,27\}\); its numerator is \(0\) or \(14\).
The common \(e\) belongs to the fixed source and cap data.
The corresponding source-zero comparison in
\cref{night:P3K.69} uses the same sum and difference.

For the compact source-and-cap realizations of
\cref{night:P3K.80,night:P3K.83}, the initial-class evaluations
give \(e=0\) in the respective reduced and good branches,
with their two norm signs, prescribed annular cochains and
realized finite characters. In these comparisons the source and
height coordinates are the displayed ones and the signed norm
is \(\nu=n\), with inverse \(n=\nu\). In the reduced comparison
use the fixed scalar root \(r_0^m=\lambda_0\) and \(r=v^kr_0\),
so \(r^m=\lambda(v)\). The parameter graph map is
\(v\mapsto(v,v^kr_0)\), with inverse
\((v,r)\mapsto v\) on its image.
Their reflected values then follow
from \eqref{iv:k60:eq:single-native-pair}. The complete fan
witnesses are \cref{night:P3K.88}.
\end{theorem}
\begin{proof}\leavevmode\par

\medskip\noindent\textbf{Full source periods and the single-to-double seam.}
\phantomsection\label{iv:k60:part:single-double-seam}
Put \(N=km\) and \(L_0=nk\), with the cap integers and norm sign
in the statement. Choose a sufficiently small positive \(v_*\) and
write \(v(\tau)=v_*e^{2\pi i\tau}\). We use this formula on an open
interval containing \([0,1]\), so \(v(1+s)=v(s)\) on the endpoint
collars. The two nodal values, with the square root equal to one at
zero, are
\[
 T_0(v)=v^2-2v,\qquad
 T_1(v)=\frac{1+4v-(1-8v)^{3/2}}8,\qquad
 q=T-T_0(v),\quad q_2=q+T_0(v)-T_1(v).
\]
These are the coordinates \(\vartheta_0,\vartheta_1,q_1,q_2\) in
\hyperref[iv:proof:K80:two-node]{the marked two-node source map} of \cref{night:P3K.80},
with identity dictionary \(T_i=\vartheta_i\), \(q=q_1\), and inverse
\(\vartheta_i=T_i\), \(q_1=q\). Since \(T_1-T_0=4v+O(v^2)\),
choose a closed annular neighbourhood of the parameter circle and a
common \(q\)-disc of radius smaller than half the minimum of
\(|T_1(v)-T_0(v)|\) there. Then \(q_2\ne0\) on their product.
The homotopy \(q\mapsto tq\), \(0\leq t\leq1\), stays in this
product. Thus \(q_2\) has winding one along every positive parameter
circle in it, with the winding fixed at \(q=0\).

The full Tate and Cartier comparisons in
\cref{iv:eq:K80:SZ39,iv:eq:K80:SZ40,iv:eq:K80:SZ42,iv:eq:K80:SZ43}
give
\[
 Q=qq_2u_Q,\quad P=q_2^{-1}u_P,\quad c_X=q_2u_X,\qquad
 u_Q(0)=1/256,\quad u_P(0)=16,\quad u_X(0)=-1/4.
\]
All three units and their logarithms extend on a smaller two-node
polydisc. In the tensor line frame, the marked primitive and inverse
are \((Z,V)\mapsto(P^{-1}Z,c_X^{-a}V)\) and
\((Z,V)\mapsto(PZ,c_X^aV)\). For \(a=2\), the Cartier map is
\(\mathcal R(\varpi,w)=(\varpi,r(\varpi)w)\), where
\(r(\varpi)=X(\varpi-G)\), with inverse multiplication by \(r(\varpi)^{-1}\).
Consequently its conjugated primitive and inverse on \(M_2\) are
\[
 (\varpi,w)\mapsto
 \left(\varpi-G,\frac{r(\varpi)}{r(\varpi-G)X(\varpi-G)^2}w\right),\qquad
 (\varpi,w)\mapsto
 \left(\varpi+G,\frac{r(\varpi)X(\varpi)^2}{r(\varpi+G)}w\right).
\]
Here \(\varpi\) is the source point; \(P\) remains the marked Tate
representative of \(G\).
The regular Cartier frames and graph projections in
\cref{iv:eq:K80:SZ14,iv:eq:K80:SZ15,iv:eq:K80:SZ16} extend these
rational coefficients across their displayed divisor charts.
Applying that source and line comparison with \(ab=2\) and
\(\lambda=\lambda_0v^N\) gives the full periods
\begin{equation}
 \begin{aligned}
 h(Z,V,q)&=(\kappa qZ,\alpha V,q),&
 B(Z,V,q)&=(gZ,\eta qV,q),\\
 \kappa&=q_2u_Q,&\alpha&=P^a,\\
 g&=P^{-b},&\eta&=2(-1)^{b+1}\lambda_0v^Nc_X^{-2}.
 \end{aligned}
 \label{iv:k60:eq:DZ.1}
\end{equation}
The source map here is the marked Tate map with its chosen fourth
root and inverse analytic node germ; the line map is its theta
coefficient and, in the second branch, both displayed Cartier
factors. On \(q\ne0\), \(Z,V\in\mathbb C^*\), the inverse periods
are \((Z/(\kappa q),V/\alpha,q)\) and
\((Z/g,V/(\eta q),q)\). Their integral cone translations extend
them over the periodic fan. The logarithms of the three full units
have winding zero. Therefore, for one turn and for its double,
\begin{equation}
 W_1=\begin{pmatrix}1&b\\-a&N-2\end{pmatrix},\qquad
 W_2=2W_1,
 \label{iv:k60:eq:DZ.2}
\end{equation}
where the columns are the windings of \((\kappa,\alpha)\) and
\((g,\eta)\), respectively. In the later double-loop coordinate
\(v=v_*e^{2i\theta}\), \(0\leq\theta\leq2\pi\), this is the
same parameter map under \(u=\theta/\pi\).

\emph{The closed single seam.}
The source-zero forward arrow from
\hyperref[iv:k58:part:endpoint-square]{the full scalar endpoint square} of \cref{iv:correction:P3K.58}
is the line map
\begin{equation}
 R^{(1)}_{\rm ord}(Z,V,q)=(Z,q^{L_0}V,q),\qquad
 (R^{(1)}_{\rm ord})^{-1}(Z,V,q)=(Z,q^{-L_0}V,q).
 \label{iv:k60:eq:DZ.3}
\end{equation}
At the cusp these are the index changes
\((i,j)\mapsto(i,j+L_0)\) and \((i,j)\mapsto(i,j-L_0)\).
Composing the forward arrow with the period \(B^{-L_0}\)
returns to the selected representative and gives
\begin{equation}
 E_\tau(Z,V,q)=(g(q,v(\tau))^{-L_0}Z,
                  \eta(q,v(\tau))^{-L_0}V,q),\qquad
 E_\tau^{-1}(Z,V,q)=(g^{L_0}Z,\eta^{L_0}V,q).
 \label{iv:k60:eq:DZ.4}
\end{equation}
All coefficients in the inverse are evaluated at the same \(q,v\).
Choose logarithms \(\Lambda=\log g\), \(\Omega=\log\eta\) on the cut
\(q\)-disc times the enlarged parameter interval. For a smooth real
cutoff \(\chi\) equal to zero on the initial collar and one on the
terminal collar, set
\begin{equation}
 \begin{aligned}
 \beta_\tau&=\exp(L_0\chi(\tau)\Lambda),&
 \zeta_\tau&=\exp(L_0\chi(\tau)\Omega),\\
 C_\tau(Z,V,q)&=(\beta_\tau Z,\zeta_\tau V,q),&
 C_\tau^{-1}(Z,V,q)&=(\beta_\tau^{-1}Z,\zeta_\tau^{-1}V,q).
 \end{aligned}
 \label{iv:k60:eq:DZ.5}
\end{equation}
The letters \(\beta,\zeta\) denote these coordinate
multipliers throughout the Cox comparison below. On the full collar
germs with local coordinate \(s\), the integer \(L_0\) removes
any logarithm branch increment, and hence
\begin{equation}
 C_s=1,\qquad C_{1+s}=E_s^{-1},\qquad
 C_{1+s}E_s=C_s,
 \label{iv:k60:eq:DZ.6}
\end{equation}
where \(E_s\) contains the full functions \(g(q,v(s))\) and
\(\eta(q,v(s))\). Thus the equality includes every derivative in
\(q\), the fibre coordinates and \(s\).

All multipliers depend only on the unchanged \(q,v\), so \(C_\tau\)
commutes with both full periods and the physical circle
\((Z,V)\mapsto(Z,e^{i\varphi}V)\). In the six-chart notation use
the identity coordinate maps \((a_0,b_0,c_0)\mapsto(x,y,z)
=(a_0,b_0,c_0)\) and \((u_0,v_0,w_0)\mapsto(\xi,\upsilon,\omega)
=(u_0,v_0,w_0)\); their inverses assign \((a_0,b_0,c_0)=(x,y,z)\)
and \((u_0,v_0,w_0)=(\xi,\upsilon,\omega)\). The two triangle
charts are
\[
 T^+_{i,j}:\quad q=xyz,\ Z=q^iy,\ V=q^jz;\qquad
 T^-_{i,j}:\quad q=\xi\upsilon\omega,\ Z=q^i\xi\upsilon,\ V=q^j\xi\omega.
\]
On each parameter fibre abbreviate \(\beta=\beta_\tau\) and
\(\zeta=\zeta_\tau\). Their forward maps and inverses are
\begin{equation}
 \begin{aligned}
 C^+(x,y,z)&=((\beta\zeta)^{-1}x,\beta y,\zeta z),&
 (C^+)^{-1}(x,y,z)&=(\beta\zeta x,\beta^{-1}y,\zeta^{-1}z),\\
 C^-(\xi,\upsilon,\omega)&=(\beta\zeta\xi,\zeta^{-1}\upsilon,\beta^{-1}\omega),&
 (C^-)^{-1}(\xi,\upsilon,\omega)&=((\beta\zeta)^{-1}\xi,\zeta\upsilon,\beta\omega).
 \end{aligned}
 \label{iv:k60:eq:DZ.7}
\end{equation}
The target letters \(\xi,\upsilon,\omega\) are fibre coordinates;
the source parameter remains \(v(\tau)\). Each product remains \(q\),
so the reciprocal coefficient is evaluated at the recovered same
point of the base, including \(q=0\). These maps extend over every
toric boundary in the two charts. In these same coordinates the
period \(h\) sends \((i,j)\) to \((i+1,j)\), with bounded pair
\((\beta,\zeta)=(\kappa,\alpha)\) in \eqref{iv:k60:eq:DZ.7};
\(B\) sends \((i,j)\) to \((i,j+1)\), with bounded pair
\((\beta,\zeta)=(g,\eta)\). Their inverses use the opposite
index shifts and reciprocal pairs in the same formula. This gives
the full period maps and inverses through every translated cone.

For the six edge charts the complete transition maps are
\begin{equation}
 \begin{aligned}
 \Psi_0(x,y,z)&=(\kappa\alpha yz,\alpha^{-1}xy,\kappa^{-1}y^{-1}),
       &&y\ne0,\\
 \Psi_1(x,y,z)&=(g\eta yz,\eta^{-1}z^{-1},g^{-1}xz),&&z\ne0,\\
 \Psi_2(x,y,z)&=(x^{-1},xy,xz),&&x\ne0.
 \end{aligned}
 \label{iv:k60:eq:DZ.8}
\end{equation}
The target domains are respectively \(\omega\ne0\), \(\upsilon\ne0\) and
\(\xi\ne0\), and the inverse maps are
\begin{equation}
 \begin{aligned}
 \Psi_0^{-1}(\xi,\upsilon,\omega)&=(\kappa\alpha\upsilon\omega,(\kappa\omega)^{-1},\alpha^{-1}\xi\omega),\\
 \Psi_1^{-1}(\xi,\upsilon,\omega)&=(g\eta\upsilon\omega,g^{-1}\xi\upsilon,(\eta\upsilon)^{-1}),\\
 \Psi_2^{-1}(\xi,\upsilon,\omega)&=(\xi^{-1},\xi\upsilon,\xi\omega).
 \end{aligned}
 \label{iv:k60:eq:edge-inverses}
\end{equation}
Every map preserves \(q=xyz=\xi\upsilon\omega\). Substitution proves both
inverse composites and \(\Psi_iC^+=C^-\Psi_i\), with target factors
\((\beta\zeta,\zeta^{-1},\beta^{-1})\), for each \(i\).
This preserves the complete \(q,v\)-dependent coefficients on all
edges and corners. For the diagonal native star put
\[
 \sigma=x,\quad(c_0,c_1)=(y,z),\qquad
 \sigma'=\xi,\quad(c'_0,c'_1)=(\upsilon,\omega).
\]
The inverse assignments are \((x,y,z)=(\sigma,c_0,c_1)\) and
\((\xi,\upsilon,\omega)=(\sigma',c'_0,c'_1)\). Its
parameter-independent overlap and inverse are
\(\sigma'=\sigma^{-1}\), \(c'_j=\sigma c_j\), and
\(\sigma=\sigma'^{-1}\), \(c_j=\sigma'c'_j\), on \(\sigma\ne0\).
Together with \eqref{iv:k60:eq:DZ.6}, these are the charts of its
single closed native product. The other two edge maps retain their
coefficient variation in \eqref{iv:k60:eq:DZ.8}; their ordinary
product is constructed in the next part.

\emph{The pulled-back double product.}
For \(0\leq u\leq2\), put \(u=j+\tau\), \(j=0,1\), and define
\begin{equation}
 C^{(2)}_{j+\tau}=C_\tau E_\tau^{-j},\qquad
 (C^{(2)}_{j+\tau})^{-1}=E_\tau^jC_\tau^{-1}.
 \label{iv:k60:eq:DZ.8a}
\end{equation}
Near the middle seam, the first formula from the left is
\(C_{1+s}=E_s^{-1}\), and that from the right is
\(C_sE_s^{-1}=E_s^{-1}\). Near the last seam the formula is
\(C_{1+s}E_{1+s}^{-1}=E_s^{-2}\). These are equalities of full
collar germs. The final map cancels the double forward arrow after
its period \(B^{-2L_0}\). The factor \(E_\tau^{-j}\) is exactly
the transition from the \(j\)-th raw sheet to its first-sheet
representative. Thus \eqref{iv:k60:eq:DZ.8a}, with the displayed
inverse, is the pullback of the single native product under the
oriented covering \(\mathbb R/2\mathbb Z\to\mathbb R/\mathbb Z\).
It commutes with the full period maps, physical circle and all three
edge comparisons. The pulled-back period coefficients \((\kappa,\alpha,g,\eta)\)
have winding matrix \(W_2\) in \eqref{iv:k60:eq:DZ.2}.

\emph{The source, root and cap closing square.}
Use the same reference annular map and integral \(c\delta\)
cochain as in the statement. With \(q_\infty=T^{-1}\), set
\[
 h_\infty=1-T_0(v)q_\infty,\quad
 q=q_\infty^{-1}h_\infty,\quad
 s_\infty=\frac{\log q_\infty}{2\pi i}.
\]
On the overlap \(q_\infty\ne0\), let \(F_0\) denote the complete
reference source/line/root annular map, and let addition denote
translation in the cap-side \(\delta\)-coordinate. Then
\begin{equation}
 \begin{aligned}
 F_\tau&=F_0+L_0\tau s_\infty\delta,\\
 F_\tau^{-1}&=F_0^{-1}\circ
       \operatorname{trans}_{-L_0\tau s_\infty\delta},\\
 R_w^{\rm ord}&=q^{L_0w},&R_w^{\rm cap}&=h_\infty^{L_0w},\\
 F_{\tau+w}R_w^{\rm ord}&=R_w^{\rm cap}F_\tau
       &&(w\in\mathbb Z).
 \end{aligned}
 \label{iv:k60:eq:DZ.9}
\end{equation}
For the choice \(v=v_*e^{2\pi i\tau}\), the fixed value
\(\log v_*/(2\pi i)\) has been absorbed in \(F_0\); its inverse
absorbs the opposite fixed translation. This specifies the same
map as the logarithmic parameter in
\hyperref[iv:k58:part:endpoint-square]{the endpoint square} of \cref{iv:correction:P3K.58}.
The equation follows from
\(q_\infty^{L_0w}q^{L_0w}=h_\infty^{L_0w}\); its inverse square
uses exponents \(-L_0w\) and the inverse order printed above.
At the endpoint these are the germs \(F_{1+s},F_s\), with all
coefficients evaluated at \(v(s)\). The double uses \(w=2\).

In the root coordinate \(q_\infty=z_\infty^m\), the cap unit
\(h_\infty^{L_0w}\) is invariant and nonzero on a smaller full cap
collar. On each adjacent chain chart its forward normal map is
\((X_j,Y_j)\mapsto(h_\infty^{L_0w}X_j,h_\infty^{-L_0w}Y_j)\),
with reciprocal inverse at the same source point. It fixes the
source and commutes with the finite root character. The scalar root
\(\varrho=v^k\varrho_0\), \(\varrho_0^m=\lambda_0\), is single
valued and has inverse scalar multiplication \(\varrho^{-1}\).
For the fixed full norm operators \(A_0,B_0\), including their
finite character and lattice cochain, the relation is
\[
 (\varrho^nA_0)^m=(\varrho^mB_0)^n,
 \qquad A_0^m=B_0^n.
\]
This is the scalar-root dictionary \(r=\varrho\) and
\(r_0=\varrho_0\) in that scalar-root construction, with inverse
\(\varrho=r\), \(\varrho_0=r_0\). In the reduced branch the source Cartier and root maps are those
of \cref{iv:eq:K80:root-square}; the complete reference annular map
in both cap branches is the one in
\hyperref[iv:k58:part:endpoint-square]{the endpoint construction} of \cref{iv:correction:P3K.58}.
These specify the maps in \eqref{iv:k60:eq:DZ.9}, with all finite
characters and the prescribed integral annular cochain in the
displayed operators. The maps
\(C_\tau\) are coordinate comparisons on the cusp neighbourhood.
Their squares commute with the global forward arrows just written.

\emph{A global transport with this boundary product.}
Choose a small invariant compact native tube in the reference
product and a full collar with defining function \(d_*\). In the
moving charts use \(d_\tau=d_*\circ C_\tau\); the inverse collar
coordinate is carried by \(C_\tau^{-1}\). These are defined on
a common smaller neighbourhood by compactness of the parameter
circle and the full inverse maps above. Thus the comparison sends
every point of the moving collar, including its normal coordinate,
to its fixed product coordinate. Parallel transport there is
\(C_\tau^{-1}\), and its horizontal vector is
\begin{equation}
 \partial_\tau+X_\tau,\qquad
 X_\tau(x)=-(D_xC_\tau)^{-1}\partial_\tau C_\tau(x).
 \label{iv:k60:eq:seam-horizontal}
\end{equation}
This uses the complete functions, including all their spatial and
parameter derivatives. Equation~\eqref{iv:k60:eq:DZ.6} identifies
these horizontal vectors by the full derivative of the closing
collar map; its parameter derivative is included. Hence they define
one smooth connection on the closed native collar. Its endpoint
transport is \(E_0\) and its closed boundary return is
\(E_0^{-1}E_0=1\).

Choose an invariant connection on the compact source/cap family over
the parameter circle. On a slightly larger native collar the
difference from \eqref{iv:k60:eq:seam-horizontal} is vertical.
Take an invariant smooth cutoff equal to one on the whole compact
track of a smaller full collar and supported in the larger collar.
Multiply this full vertical difference by the cutoff and extend it
by zero. Averaging over the physical circle and the finite root
groups preserves the specified collar vector, since that vector
already commutes with their maps. The resulting connection agrees
with every required collar jet, uses the same annular/root arrows
on the cap, and is smooth on the closed family. Compactness gives
its complete transport; the inverse is its backward flow.

Pull this very connection back under the degree-two parameter cover
used in \eqref{iv:k60:eq:DZ.8a}. In the marked cut coordinates let
\(\mathscr R\) be the full single forward source/line/cap arrow
and \(\mathscr P\) the first-turn transport. The same closed
connection has second-turn transport
\(\mathscr R\mathscr P\mathscr R^{-1}\). Its double forward
arrow is \(\mathscr R^2\), by the full groupoid law in
\eqref{iv:k60:eq:DZ.9} and the integral period reindexing. Thus the
relative returns in the same native boundary product satisfy
\begin{equation}
 \Phi_1=\mathscr R^{-1}\mathscr P,\qquad
 \Phi_2=\mathscr R^{-2}
       (\mathscr R\mathscr P\mathscr R^{-1})\mathscr P
       =(\mathscr R^{-1}\mathscr P)^2=\Phi_1^2.
 \label{iv:k60:eq:relative-square}
\end{equation}
All factors have the displayed inverse maps or backward-flow
inverses. Connections with the same full boundary product are joined
by their affine interpolation; its endpoint transports give a
relative isotopy through the same source, root and cap squares.
This proves the square in the relative return group before any
free-coordinate or sphere-coordinate calculation.

\medskip\noindent\textbf{The closed ordinary plumbing product.}
\phantomsection\label{iv:k60:part:doubled-product}
Work in the doubled closed charts of
\eqref{iv:k60:eq:DZ.8a}, with
\(v=v_*e^{2i\theta}\), \(0\leq\theta\leq2\pi\), and
\(u=\theta/\pi\) in that formula. Every coefficient below is the
full pulled-back function of \(q,\theta\). The initial parameter is
denoted by a star. The coordinate change from the raw second
triangle and its product-coordinate map are
\[
 \mathcal V_\theta(\xi,\upsilon,\omega)
   =(\xi,\eta_\theta(q)\upsilon,\kappa_\theta(q)\omega),
 \qquad
 \varphi_\theta(q)=q\eta_\theta(q)\kappa_\theta(q),
 \qquad q=\xi\upsilon\omega.
\]
The nonzero derivatives
\(\varphi_\theta'(0)=\eta_\theta(0)\kappa_\theta(0)\)
and compactness of the parameter circle give uniform inverse-germ
domains after the same \(q\)-disc is shrunk. On those domains,
\[
 \mathcal V_\theta^{-1}(\xi,\upsilon',\omega')
  =\left(\xi,\frac{\upsilon'}{\eta_\theta(q)},
                    \frac{\omega'}{\kappa_\theta(q)}\right),
 \qquad q=\varphi_\theta^{-1}(\xi\upsilon'\omega').
\]
In particular the complete based vertex comparison
\(\mathcal V_*^{-1}\mathcal V_\theta\) is
\begin{equation}
 \begin{aligned}
 q'&=\varphi_*^{-1}(\varphi_\theta(q)),\\
 (\xi,\upsilon,\omega)&\longmapsto
 \left(\xi,\frac{\eta_\theta(q)}{\eta_*(q')}\upsilon,
               \frac{\kappa_\theta(q)}{\kappa_*(q')}\omega\right).
 \end{aligned}
 \label{iv:k60:eq:ordinary-vertex}
\end{equation}
Its inverse first recovers
\(q=\varphi_\theta^{-1}(\varphi_*(q'))\) and then uses the
reciprocal coefficients in this display. The two composites are
the identity because the recovered products are respectively
\(q,q'\). The common domains are carried by these maps and their
inverses; uniqueness of the inverse germs gives smooth periodicity
with every parameter and spatial derivative.

The first triangle is \((x,y,z)\). In the second, use the
\(\mathcal V_\theta\)-coordinates just specified. The exact
ordered coordinate dictionary for the three edges is
\[
\begin{array}{c|c|c|c|c}
 &z_i&(n_0,n_1)&z_i'&(n_0',n_1')\\\hline
 C_0&y&(x,z)&\kappa\omega&(\eta\upsilon,\xi)\\
 C_1&z&(x,y)&\eta\upsilon&(\kappa\omega,\xi)\\
 C_2&x&(y,z)&\xi&(\eta\upsilon,\kappa\omega).
\end{array}
\]
Each row gives a coordinate permutation on the first chart and
\(\mathcal V_\theta\) followed by a coordinate permutation on the
second; its inverse uses the inverse permutation and the displayed
\(\mathcal V_\theta^{-1}\). Substitution in the full edges
\eqref{iv:k60:eq:DZ.8} gives
\begin{equation}
 \begin{aligned}
 z_i'&=z_i^{-1},&\mathbf n'&=z_iD_i(q,\theta)\mathbf n,\\
 D_0&=\operatorname{diag}(\eta/\alpha,\kappa\alpha),&
 D_1&=\operatorname{diag}(\kappa/g,g\eta),&
 D_2&=\operatorname{diag}(\eta,\kappa).
 \end{aligned}
 \label{iv:k60:eq:DZ.10}
\end{equation}
These maps have domain \(z_i\ne0\). Their target product is
\(\widehat q=z_i'n_0'n_1'=\varphi_\theta(q)\), where
\(q=z_in_0n_1\). Their full inverse is
\[
 q=\varphi_\theta^{-1}(\widehat q),\qquad
 z_i=(z_i')^{-1},\qquad
 \mathbf n=z_i'D_i(q,\theta)^{-1}\mathbf n'.
\]
Thus the coefficient in each reciprocal is evaluated at the
recovered original height. The three determinants are all
\(\kappa\eta\). The normal derivatives along the curves are
the restrictions of \eqref{iv:k60:eq:DZ.10} at \(q=0\).

The winding matrix \eqref{iv:k60:eq:DZ.2} gives the common
determinant winding \(2t\) and the first-entry windings
\begin{equation}
 t=N-1,\qquad
 l_0=2(N+a-2),\quad l_1=2(1-b),\quad l_2=2(N-2).
 \label{iv:k60:eq:DZ.11}
\end{equation}
The second-entry winding is \(2t-l_i\). On the full product of
the \(q\)-disc and parameter circle, choose the based logarithms
\[
 \frac{\kappa}{\kappa_*}=e^{2i\theta}e^{\ell_\kappa},\quad
 \frac{\alpha}{\alpha_*}=e^{-2ia\theta}e^{\ell_\alpha},\quad
 \frac{g}{g_*}=e^{2ib\theta}e^{\ell_g},\quad
 \frac{\eta}{\eta_*}=e^{2i(N-2)\theta}e^{\ell_\eta}.
\]
After the displayed winding is removed, each loop has zero
winding. Its lift under the exponential, based at zero, is unique
on the disc times the cut interval and has equal zero values at
\(\theta=0,2\pi\). It therefore descends with every derivative
to the parameter circle. The restrictions at \(q=0\) give
\[
 \begin{aligned}
 (f_{01},f_{02})&=(\ell_\eta-\ell_\alpha,
                         \ell_\kappa+\ell_\alpha)|_{q=0},\\
 (f_{11},f_{12})&=(\ell_\kappa-\ell_g,
                         \ell_g+\ell_\eta)|_{q=0},\\
 (f_{21},f_{22})&=(\ell_\eta,\ell_\kappa)|_{q=0}.
 \end{aligned}
\]
The complete functions before this restriction remain in the
transition germs and their inverse maps below.

Use the function \(\vartheta\) in
\cref{iv:k48:eq:radial-function}. The arbitrary-integer
contraction used in \cref{iv:k64:eq:SV.8} is, for every
\(d\in\mathbb Z\),
\begin{equation}
 H_d(s,\theta)=
 (\sin\vartheta(s)e^{id\theta}+j\cos\vartheta(s))
 (\sin\vartheta(s)+j\cos\vartheta(s))^{-1}.
 \label{iv:k60:eq:DZ.12}
\end{equation}
Both factors have norm one. The inverse reverses these factors
and takes their quaternion inverses, equivalently
\(H_d^{-1}=\overline{H_d}\). Its radial endpoints are
\(1,e^{id\theta}\), and it is one at both angular endpoints.
The formula itself is periodic with all angular derivatives.
For the marked real coordinate
\(Q=n_0+j\overline{n_1}=x_0+ix_1+jx_2+kx_3\), the inverse
coordinate assignment is
\((n_0,n_1)=(x_0+ix_1,x_2+ix_3)\). Set
\begin{equation}
 T_i(Q)=H_tQH_{l_i-t},\qquad
 T_i^{-1}(Q)=H_t^{-1}QH_{l_i-t}^{-1}.
 \label{iv:k60:eq:DZ.13}
\end{equation}
This uses the general two-factor map with indices
\((t,l_i-t)\) from \eqref{iv:k60:eq:DZ.11}. At the second
radial end its complex multipliers are
\((e^{il_i\theta},e^{i(2t-l_i)\theta})\). Define
\[
 \mathcal U_i(s,\theta)=\operatorname{diag}
 \left(e^{2\vartheta(s)f_{i1}/\pi},
       e^{2\vartheta(s)f_{i2}/\pi}\right),\qquad
 \mathcal K_i=\mathcal U_iT_i,\qquad
 \mathcal K_i^{-1}=T_i^{-1}\mathcal U_i^{-1}.
\]
The inverse of \(\mathcal U_i\) negates its two exponents.
Every \(\mathcal K_i\) is a positive invertible real normal map.
With \(K_i(0,\theta)=D_i(0,0)^{-1}D_i(0,\theta)\),
\begin{equation}
 \begin{aligned}
 \mathcal K_i(0,\theta)&=1,&
 \mathcal K_i(1,\theta)&=K_i(0,\theta),\\
 D_i(0,0)\mathcal K_i(1,\theta)&=D_i(0,\theta),&
 \mathcal K_i(s,0)&=\mathcal K_i(s,2\pi)=1.
 \end{aligned}
 \label{iv:k60:eq:DZ.14}
\end{equation}
On each linearized curve tube use
\(s(|z_i|)=2\vartheta(|z_i|^2/(1+|z_i|^2))/\pi\) and
\((z_i,\mathbf n)\mapsto
(z_i,\mathcal K_i(s(|z_i|),\theta)\mathbf n)\).
Its inverse has the same base coordinate and
\(\mathcal K_i^{-1}\). It is the identity on the first collar;
on the second, \eqref{iv:k60:eq:DZ.14} is exactly the comparison
of the normal derivatives of the two actual vertex maps.
The full vertex map is \eqref{iv:k60:eq:ordinary-vertex},
including its height arrow \(\varphi_*^{-1}\varphi_\theta\).
The open curve interiors are disjoint, so these linearized maps
glue to a normal-plumbing comparison \(\mathcal T_\theta\)
with the corresponding vertex derivative maps.

We now apply the full collar construction in
\hyperref[iv:k48:part:gluing]{the ordinary-product proof} of \cref{night:P3K.48}.
Its input in the present coordinates is the actual transition
\(\mathcal G_{i,\theta}\) in \eqref{iv:k60:eq:DZ.10},
with the recovered-height inverse printed there. For
\(R_\epsilon(z_i,\mathbf n)=(z_i,\epsilon\mathbf n)\),
the rescaled transition, for \(\epsilon>0\), is explicitly
\begin{equation}
 \begin{aligned}
 \mathcal G_{i,\theta,\epsilon}(z_i,\mathbf n)
   &=\left(z_i^{-1},
                  z_iD_i(\epsilon^2q,\theta)\mathbf n\right),\\
 \varphi_{\theta,\epsilon}(q)
   &=q\kappa_\theta(\epsilon^2q)\eta_\theta(\epsilon^2q),\\
 q&=\varphi_{\theta,\epsilon}^{-1}(z_i'n_0'n_1'),\\
 \mathcal G_{i,\theta,\epsilon}^{-1}(z_i',\mathbf n')
   &=\left((z_i')^{-1},
           z_i'D_i(\epsilon^2q,\theta)^{-1}\mathbf n'\right).
 \end{aligned}
 \label{iv:k60:eq:ordinary-rescaling}
\end{equation}
Here \(q=z_in_0n_1\) on the first line. For positive
\(\epsilon\), the inverse height is
\(\epsilon^{-2}\varphi_\theta^{-1}(\epsilon^2\widehat q)\).
At zero it extends to
\(\widehat q/(\kappa_\theta(0)\eta_\theta(0))\), and both
maps in \eqref{iv:k60:eq:ordinary-rescaling} extend smoothly
to the inverse normal derivatives. The inverse function theorem
with the compact pair \((\theta,\epsilon)\) gives common
smaller domains. This is the coordinate dictionary to the
supplying rescaling \(R_\epsilon^{-1}FR_\epsilon\):
\(F=\mathcal G_{i,\theta}\), its zero-section map is
\(z_i\mapsto z_i^{-1}\), and its normal derivative is
\(z_iD_i(0,\theta)\). The inverse dictionary is the displayed
transition and recovered-height inverse.

For this input the supplying collar velocity is the full germ
\((\partial_\epsilon\mathcal G_{i,\theta,\epsilon})
\mathcal G_{i,\theta,\epsilon}^{-1}\).
Choose its cutoff equal to one on the whole compact track of a
smaller full collar, including the parameter circle and
\(0\leq\epsilon\leq1\), and supported on a larger common
collar where both maps exist. Extension by zero of the cut-off
velocity and its flow retain every normal jet on that track;
uniqueness identifies the flow there with
\(\mathcal G_{i,\theta,\epsilon}
\mathcal G_{i,\theta,0}^{-1}\). The inverse is the reversed
flow. The protected vertex collars use the full
\(\mathcal V_\theta\) and its inverse, rescaled as in the
same construction. Thus the three disjoint tube extensions
agree with those vertex germs. The coefficients depend on the
physical height, so the rescaling and full collar velocities
intertwine the original circle; its invariant cutoffs preserve
that property. Periodic data give periodic flows with all jets.
Denote the resulting original-to-linearized map by
\(\Lambda_\theta\), and retain its reversed-flow inverse.

The complete based product to the reference plumbing is
\begin{equation}
 \mathcal P_\theta=\Lambda_*^{-1}\mathcal T_\theta\Lambda_\theta,
 \qquad
 \mathcal P_\theta^{-1}=
       \Lambda_\theta^{-1}\mathcal T_\theta^{-1}\Lambda_*.
 \label{iv:k60:eq:ordinary-full-product}
\end{equation}
The full unit functions and their spatial derivatives occur
throughout \(\Lambda_\theta\). The normal comparison in
\eqref{iv:k60:eq:DZ.14} and the full vertex inverse above
therefore refer to the same original plumbing. The product is
based, periodic with all derivatives, and preserves the labelled
vertices, complex curve orientations and six-manifold orientation:
the vertex germs are holomorphic invertible unit maps, the normal
maps have positive determinant, and the collar flows start at the
identity. Carry the metric, rounded boundary and its entire collar
by \(\mathcal P_\theta\), with inverse collar coordinate
\(\mathcal P_\theta^{-1}\). On the reference plumbing the
physical height is \(q_\theta\circ\mathcal P_\theta^{-1}\).
Its physical circle is precisely
\(\mathcal P_\theta\delta_\phi\mathcal P_\theta^{-1}\),
with inverse \(\mathcal P_\theta\delta_{-\phi}
\mathcal P_\theta^{-1}\); these formulas also specify its
action on the transported boundary and metric.

To return to the raw doubled family put
\(\mathcal S_\theta=C^{(2)}_{\theta/\pi}\), using all the
triangle and period maps in \cref{iv:k60:eq:DZ.7,iv:k60:eq:DZ.8a}.
The full ordinary product is
\(\mathcal O_\theta=\mathcal P_\theta\mathcal S_\theta\),
with inverse \(\mathcal S_\theta^{-1}\mathcal P_\theta^{-1}\).
On endpoint collars with local angular coordinate \(s\),
the closed-chart product is periodic and the raw comparison obeys
\[
 \mathcal O_{2\pi+s}E_{s/\pi}^{2}=\mathcal O_s.
\]
This is the full germ equality from \cref{iv:k60:eq:DZ.6,iv:k60:eq:DZ.8a};
the inverse square uses \(E_{s/\pi}^{-2}\) in the reverse order.
The global forward arrows remain \(q^{2L_0}\) on the ordinary
side and \(h_\infty^{2L_0}\) on the cap side of
\eqref{iv:k60:eq:DZ.9}. The collar connection obtained by
pulling back \(\partial_\theta\) under \(\mathcal O_\theta\)
has vertical part
\(-(D_x\mathcal O_\theta)^{-1}\partial_\theta\mathcal O_\theta\).
Extending its full vertical difference from a reference connection
with a cutoff equal to one on a smaller compact collar track gives
the complete transport on the same source, root and cap family,
as in \eqref{iv:k60:eq:seam-horizontal}. Its inverse is backward
transport. This fixes the ordinary boundary product used in the
trace comparison below.

\paragraph{Circle traces in the doubled product.}
\phantomsection\label{iv:k60:part:diagonal-traces}

Use \(\theta\in\mathbb R/2\pi\mathbb Z\) for the closed
double-cover parameter and \(\phi\in\mathbb R/2\pi\mathbb Z\)
for the positive physical circle. Put \(t=N-1\), with
\(N=km\), and use the three integers \(l_i\) in
\eqref{iv:k60:eq:DZ.11}. The seam maps
\eqref{iv:k60:eq:DZ.8a} commute with that circle. Its two
vertex weight triples are \((-1,0,1)\) and \((1,-1,0)\).
The ordered curve tangent and normal-difference weights are
\[
             w=(0,1,-1),\qquad d=(-2,-1,-1).
\]
The two complex normal weights on curve \(i\) are
\((-w_i+d_i)/2\) and \((-w_i-d_i)/2\); all are integers.

Use the normal contraction
\(\mathcal K_i=\mathcal U_iT_i\) from
\cref{iv:k60:eq:DZ.13,iv:k60:eq:DZ.14}, with inverse
\(T_i^{-1}\mathcal U_i^{-1}\). Thus the forward map applies
the quaternion map and then the diagonal factor; the inverse
applies their reciprocals in reverse order. These normal
coefficients are evaluated at \(q=0\).
The full product and its inverse are
\eqref{iv:k60:eq:ordinary-full-product}; their height recovery
and collar maps are \eqref{iv:k60:eq:ordinary-vertex} and
\eqref{iv:k60:eq:ordinary-rescaling}. Thus its physical
circle action is
\(\mathcal P_\theta\delta_\phi\mathcal P_\theta^{-1}\),
with inverse
\(\mathcal P_\theta\delta_{-\phi}\mathcal P_\theta^{-1}\).
The based full-germ homotopy in that product carries this
action and its complete derivative to the normal action.

In the normal quaternion \(Q\), the angular part is
\begin{equation}\label{iv:k60:eq:DZ.15}
 Q\longmapsto
 (H_t e^{-iw_i\phi/2}H_t^{-1})Q
 (H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}).
\end{equation}
Here is its source-coordinate map as well. Put
\(U(z)=(1+jz)/\sqrt{1+|z|^2}\), \(z_\phi=e^{iw_i\phi}z\),
and let \(R_i(\phi)\) be the original two normal rotations.
In Hopf coordinates the complete normal operator and inverse are
\begin{equation}\label{iv:k60:eq:trace-full-action}
 \begin{aligned}
 \mathcal A_i(\phi)
   &=U(z_\phi)\mathcal K_iR_i(\phi)\mathcal K_i^{-1}U(z)^{-1},\\
 \mathcal A_i(\phi)^{-1}
   &=U(z)\mathcal K_iR_i(-\phi)\mathcal K_i^{-1}U(z_\phi)^{-1}.
 \end{aligned}
\end{equation}
The source point in the second row is recovered by
\(z=e^{-iw_i\phi}z_\phi\). Both \(\mathcal K_i\)'s have the same
radial argument. For any invertible real normal matrix \(M\),
the sphere map is \(Q\mapsto MQ/|MQ|\), with inverse
\(Q'\mapsto M^{-1}Q'/|M^{-1}Q'|\). Apply this to the two
rows, with the transported normal metric. The full collar
maps then carry these sphere maps and their inverses to the
original source boundary, with the physical height pulled back
by \(\mathcal P_\theta^{-1}\).

On the positive radial path \(z=\tan\chi\), put
\(U=\cos\chi+j\sin\chi\) and \(E_i=e^{iw_i\phi/2}\).
Then \(U(z_\phi)=E_i^{-1}UE_i\). The based diagonal-unit
homotopy gives the following angular trace at \(q_H=1\):
\begin{equation}\label{iv:k60:eq:DZ.16}
 E_i^{-1}UE_iH_tE_i^{-1}H_t^{-1}U^{-1}
              H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}.
\end{equation}
Apply the arbitrary-integer axis calculation
\eqref{iv:k55:eq:axis-derivatives} to \(H_t\) and
\(H_{l_i-t}\). Their two axis degrees are \(-t\) and
\(l_i-t\). The source factor \(UiU^{-1}\) has degree zero.
The angle-degree product and boundary-form computation of
\cref{iv:k55:eq:GF.15,iv:k55:eq:GF.16} apply to
\eqref{iv:k60:eq:DZ.16} with the dictionary
\[
       A=H_t,\qquad B_i=H_{l_i-t},\qquad
       (w_i,d_i)=(0,-2),(1,-1),(-1,-1).
\]
This identifies their coefficient functions and inverse functions;
the winding matrix of these source periods is
\eqref{iv:k60:eq:DZ.2}. In path--parameter--circle orientation
the normal-meridian degree is consequently
\begin{equation}\label{iv:k60:eq:DZ.17}
                         I_i=t w_i+d_i(l_i-t).
\end{equation}

For the stable derivative use the full covering-group
construction in
\hyperref[iv:k52:part:derivative-prism]{the derivative prism} of \cref{iv:correction:P3K.52}.
The chain rule for the action and its inverse in
\eqref{iv:k60:eq:trace-full-action} remains in that group.
The left normal factor contributes its degree and the right
factor contributes its negative. At \(\phi=2\pi\), both
the tangent and normal Spin endpoints are \((-1)^{w_i}\);
their product is one. The base rotation depends only on \(\phi\).
The same source/parameter domain and boundary forms therefore give
\begin{equation}\label{iv:k60:eq:DZ.18}
                         W_i=t w_i-d_i(l_i-t).
\end{equation}
For \(l_i-t=0\), the corresponding map is \(H_0=1\)
and the axis contribution is zero. In particular this includes
the reduced endpoint \(p=k=1\), \(N=3\), on the diagonal curve.

\paragraph{Integral prisms and the product frame.}

Use the graph paths and caps of
\hyperref[iv:k51:part:relative-chains]{the integral relative-chain construction} of \cref{night:P3K.51}.
Their dictionary sends the two vertices and three complex-oriented
curve branches to the labelled vertices and branches in the
closed source charts. The maps \(\mathcal P_\theta\) and their
inverses carry the chosen paths, meridians and relative chains.
At each vertex take nonzero normal coordinates, interpolate
their squared moduli and phases within the axis-tube inequalities,
and cap each parameter-independent end by
\(D^2_\theta\times S^1_\phi\), constant on \(D^2_\theta\).
The physical action preserves these moduli. The vertex caps
factor through a two-dimensional domain, so their third pairings
are zero. The full coordinate-to-ambient frame and its inverse
extend over each annulus times its normal \(D^4\), as in
\hyperref[iv:k52:part:local-frames]{the local-frame comparison} of \cref{iv:correction:P3K.52}.
The third pairing of that extending factor is zero.

In the positive complex meridians \(m_i\) and relative duals \(D_i\),
the coordinate maps are \(e_i\mapsto m_i\) and \(e_i\mapsto D_i\);
their inverse coordinates are the pairings with the dual bases.
The exterior and regular-neighbourhood description of
\cref{iv:k29:eq:P3K.29.1,iv:k29:eq:P3K.29.2}
applies to these carried curve and normal charts. In particular
the meridians generate its integral \(H_3\) and its \(H_2\) is zero.
For \(\gamma_j=a_j-a_0=\partial x_j\), the positive-circle
boundary identity gives
\(\Delta x_j=w_jD_j-w_0D_0\).
Apply \cref{iv:k51:eq:CT.9,iv:k52:eq:ST.5} to this chain:
\begin{equation}\label{iv:k60:eq:DZ.19}
 \begin{aligned}
 V(w_je_j-w_0e_0)&=I_je_j-I_0e_0,\\
 w_j\delta_j-w_0\delta_0&=W_j-W_0,\qquad j=1,2 .
 \end{aligned}
\end{equation}
The return is fixed on the full common boundary collar,
by \eqref{iv:k60:eq:ordinary-full-product}. These are therefore
the integral variation and ambient derivative of that return.
Substitution gives
\begin{equation}\label{iv:k60:eq:DZ.20}
 \begin{aligned}
 I&=(-2(N+2a-3),\,2N+2b-4,\,-2N+4),\\
 W&=(2(N+2a-3),\,2-2b,\,-2).
 \end{aligned}
\end{equation}
Since \(w_0=0,w_1=1,w_2=-1\), the two complete prism columns are
\[
       Ve_1=I_1e_1-I_0e_0,\qquad
       Ve_2=-I_2e_2+I_0e_0.
\]
In particular,
\begin{equation}\label{iv:k60:eq:DZ.21}
                  V_{22}=2N-4,\qquad
                  \delta_2=2N+4a-4.
\end{equation}

Apply the restriction and frame maps
in \cref{iv:k31:eq:disc-restriction,iv:k31:eq:frame-square}
at the selected index \(2\). Fill the other two tubes by the
identity extension of the same return and its inverse.
The relative restriction sends
\(-[D^3_h\times\{q_0\}]\) to \(D_2\); on its image the
inverse sends \(jD_2\) to \(-j[D^3_h\times\{q_0\}]\).
The full ambient-to-product frame has third class \(e_2\)
by \eqref{iv:k31:eq:frame-class}. Its triangular coefficient
matrix and reciprocal are \eqref{iv:k31:eq:frame-inverse},
carried by the differential of the same full product.
Write \(\Sigma\) for that full frame change, with ordered
identity dictionary \(\Sigma=g_2\), \(g_2=\Sigma\) to
the cited construction. Its reverse is \(\Sigma^{-1}\).
For the derivative matrices in the ambient and product frames,
the square and inverse, as matrix-valued functions, are
\[
 \operatorname{Jac}_{\rm prod}(F)
  =(\Sigma\circ F)^{-1}\operatorname{Jac}_{\rm amb}(F)\Sigma,
 \qquad
 \operatorname{Jac}_{\rm amb}(F)
  =(\Sigma\circ F)\operatorname{Jac}_{\rm prod}(F)\Sigma^{-1}.
\]
Here \(F\) is the same identity-extended return.
The derivative pairing is \(\delta_2-V_{22}\).
The integral inverse of
\eqref{iv:k31:eq:parity-dictionary}, at the ordered input
\((V_{22},\delta_2)\), gives the ordinary free pair
\begin{equation}\label{iv:k60:eq:DZ.22}
 \operatorname{Free}(\Phi_O)=
 \left(-\frac{V_{22}+\delta_2}{2},
              \frac{\delta_2-V_{22}}2\right)
          =(-2N+4-2a,\,2a).
\end{equation}
Both input entries are even. The reverse map is the
forward parity dictionary, so it recovers
\((V_{22},\delta_2)\) integrally. Its selected-disc orientation
is the one just identified by the restriction map.

\paragraph{The native boundary and the inverse cylinder.}
\phantomsection\label{iv:k60:part:native-square}

Use the native normal coordinates \(\mu,\rho\):
\[
 (z,\mu,\rho)=(a_0,b_0,c_0),\qquad
 (z',\mu',\rho')=(u_0,v_0,w_0),\qquad
       z'=z^{-1},\quad(\mu',\rho')=(z\mu,z\rho).
\]
The inverse is \(z=(z')^{-1}\),
\((\mu,\rho)=(z'\mu',z'\rho')\); both heights are
\(q=z\mu\rho=z'\mu'\rho'\).
These are the diagonal row of the native-star charts,
with the explicit identity dictionary to
\cref{iv:k54:eq:FF.3,iv:k54:eq:native-inverse}.
For the positive Hermitian form \(\langle\, ,\,\rangle_{z,\theta}\)
on this normal pair, take
\(\langle(\mu,\rho),(\mu,\rho)\rangle_{z,\theta}=1\).
The parameter is unchanged by every chart map. Set
\[
 Q=\frac{\mu+j\overline\rho}{\sqrt{|\mu|^2+|\rho|^2}},
 \qquad h=U(z)iU(z)^{-1},\qquad q_H=U(z)Q.
\]
Write \(h=h_i i+h_jj+h_k(ij)\in S^2\), with \(|q_H|=1\).
The two complete inverse charts are the ones in
\hyperref[iv:k50:part:boundary-products]{the normal-sphere product} of \cref{iv:correction:P3K.50}:
\[
 \begin{array}{c|cc}
 &\text{source coordinate}&\text{Hopf representative}\\ \hline
 h\ne-i&z=(-h_k-ih_j)/(1+h_i)&
 U=(1+jz)/\sqrt{1+|z|^2}\\
 h\ne i&z'=(-h_k+ih_j)/(1-h_i)&
 U'=(z'+j)/\sqrt{1+|z'|^2}.
 \end{array}
\]
Recover \(Q=U^{-1}q_H\), or \(Q'=(U')^{-1}q_H\).
For \(Q=Q_0+iQ_1+jQ_2+(ij)Q_3\), take the complex pair
\((Q_0+iQ_1,Q_2+iQ_3)\) and divide it by its positive
Hermitian norm. This is the inverse \((\mu,\rho)\);
the same rule with the second form gives \((\mu',\rho')\).
The overlap factors \(U'=Ue^{-i\arg z}\) and
\(Q'=e^{i\arg z}Q\), with the form multiplied by
\(|z|^{-2}\), give exactly \((\mu',\rho')=z(\mu,\rho)\).
Thus both chart domains and inverse metric factors are carried.

The native-to-ordinary comparison has angular part
\begin{equation}\label{iv:k60:eq:DZ.23}
 q_H\longmapsto (UH_tU^{-1})q_HH_{l_2-t}.
\end{equation}
Its reciprocal uses \(UH_t^{-1}U^{-1}\) on the left and
\(H_{l_2-t}^{-1}\) on the right. The full coefficient and
normal-germ homotopies are those of the preceding ordinary
product. Write their based periodic boundary comparisons as
\(\Gamma_{\sigma,\theta}\), from the displayed angular map
at \(\sigma=0\) to \(b^O_\theta(b^N_\theta)^{-1}\) at
\(\sigma=1\). Their inverses reverse those same full maps.
Apply the construction of
\hyperref[iv:k50:part:inverse-cylinder]{the inverse cylinder} of \cref{iv:correction:P3K.50}
with the exact inputs
\[
 L_\theta=UH_tU^{-1},\qquad R_\theta=H_{l_2-t},\qquad
 u_\theta=(\partial_\theta L_\theta^{-1})L_\theta,\quad
 v_\theta=R_\theta(\partial_\theta R_\theta^{-1}).
\]
Use its radial extension of these two periodic velocities,
supported inside a collar on which the native return is the
identity. The coefficient flows and reciprocals obey
\[
 A'=\widetilde u A,\quad B'=B\widetilde v,\quad A_0=B_0=1,
 \qquad
 (A^{-1})'=-A^{-1}\widetilde u,\quad
 (B^{-1})'=-\widetilde vB^{-1}.
\]
On the side collar they equal \(L^{-1},R^{-1}\), so the
coefficient map is \((y,q_H)\mapsto(y,Aq_HB)\), with
inverse \((y,q_H')\mapsto(y,A^{-1}q_H'B^{-1})\).
For the full comparison the cited construction uses
the full collar velocity
\(\partial_\theta\Gamma_{\sigma,\theta}^{-1}
 \circ\Gamma_{\sigma,\theta}\), anchored to this coefficient
flow. Its cutoff equals one on the complete compact germ track.
Uniqueness gives equality with the full inverse boundary map
on a common smaller collar, including every normal derivative.
The endpoint there is the identity.

Write \(\psi_\theta\) for the resulting full flow.
The periodic-velocity construction gives
\[
 \psi_{\theta+2\pi}=\psi_\theta\psi_{2\pi},\qquad
 \psi_{\theta+2\pi}^{-1}=\psi_{2\pi}^{-1}\psi_\theta^{-1}.
\]
Its support lies where \(\Phi_N\) is the identity, hence
\(\Phi_N\psi_\theta=\psi_\theta\Phi_N\).
The full transports and inverse seams are consequently
\[
 P^O_\theta=P^N_\theta\psi_\theta,\qquad
 \Phi_O=\Phi_N\psi_{2\pi},\qquad
 (P^O_{\theta+2\pi})^{-1}
       =(\Phi_N\psi_{2\pi})^{-1}(P^O_\theta)^{-1}.
\]
Their boundary product is \(b^O_\theta P^O_\theta=1\).
The same source, root, cap and full collar germs therefore
enter both ordered endpoint maps.

The Hopf-oriented degree of \(L_\theta\) is \(2t\), by
\crefrange{iv:k48:eq:OP.21}{iv:k48:eq:OP.23} at exponent \(t\);
the right factor has degree zero. In the inverse-cylinder
Stokes identity the side orientation is
\(\Omega_{S^2}\wedge d\theta\) and the top is
\(-\Omega_{D^3}\). The endpoint coefficient degrees are
therefore \((-2t,0)\).
Let \(\operatorname{gen}:(D^3,S^2)\to(S^3,1)\) be the
marked degree-one coefficient of \eqref{iv:k23:eq:K23.5}.
The relative coefficient classification in that construction
homotopes the endpoints to \((\operatorname{gen}^{-2t},1)\),
with inverse \((\operatorname{gen}^{2t},1)\).
Its fibre maps and inverse fibre maps give an isotopy relative
to the collar; the full-germ endpoint isotopy carries it to
\(\psi_{2\pi}\). Thus \([\psi_{2\pi}]=L^{-2t}\),
including zero central coordinate.
The inverse change from the ordinary to the native pair is
addition of \((2t,0)\) on \(\mathbb Z^2\); its reciprocal is
subtraction of that vector. Applying it to \eqref{iv:k60:eq:DZ.22}
gives
\begin{equation}\label{iv:k60:eq:DZ.24}
                  \operatorname{Free}(\Phi_N)=(2-2a,\,2a).
\end{equation}

\paragraph{The full Cox arrows and the single return.}

Use Cox coordinates \((\Pi_0,\Pi_1,\Pi_2,\Pi_3)\) of
auxiliary weights \((1,1,-1,-1)\). Their identity dictionary
to the general Cox lemma is
\((a_0,a_1,c_0,c_1)=(\Pi_0,\Pi_1,\Pi_2,\Pi_3)\),
with its ordered inverse. On the first chart,
\[
       z=\Pi_1/\Pi_0,\qquad
       \mu=\Pi_0\Pi_2,\qquad\rho=\Pi_0\Pi_3.
\]
The inverse representative on \(\Pi_0\ne0\) is
\((1,z,\mu,\rho)\); its nonzero scalar ambiguity is the
auxiliary action. The second chart uses
\((z',\mu',\rho')=(\Pi_0/\Pi_1,\Pi_1\Pi_2,\Pi_1\Pi_3)\),
with representative \((z',1,\mu',\rho')\).
For the single seam set \((\Xi,\Upsilon)=(\beta_\tau,\zeta_\tau)\);
on sheet \(j\) of the double use
\((\Xi,\Upsilon)=(\beta_\tau g^{jL_0},\zeta_\tau\eta^{jL_0})\).
The full Cox map is
\begin{equation}\label{iv:k60:eq:DZ.25}
 (\Pi_0,\Pi_1,\Pi_2,\Pi_3)\longmapsto
       (\Pi_0,(\Xi\Upsilon)^{-1}\Pi_1,\Xi\Pi_2,\Upsilon\Pi_3).
\end{equation}
It preserves \(q=\Pi_0\Pi_1\Pi_2\Pi_3\). Its inverse multiplies
by \((1,\Xi\Upsilon,\Xi^{-1},\Upsilon^{-1})\) at that same
recovered \((q,\tau)\). In the two first-resolution charts it is
\[
 ((\Xi\Upsilon)^{-1}z,\Xi\mu,\Upsilon\rho),\qquad
 (\Xi\Upsilon z',\Upsilon^{-1}\mu',\Xi^{-1}\rho').
\]
The reciprocal coefficients give their inverses. On the other
resolution use the chart
\((\Pi_3/\Pi_2,\Pi_0\Pi_2,\Pi_1\Pi_2)\), with representative
\((x_1,x_2,1,x_0)\) for the ordered coordinates \((x_0,x_1,x_2)\).
Its map has multipliers
\((\Upsilon/\Xi,\Xi,\Upsilon^{-1})\).
The chart on \(\Pi_3\ne0\) instead has multipliers
\((\Xi/\Upsilon,\Upsilon,\Xi^{-1})\), with inverse
representative \((x'_1,x'_2,x'_0,1)\).
Each product is \(q\), so every reciprocal is evaluated at
the recovered physical height.

Apply the period and attachment conjugations
\eqref{iv:k54:eq:full-conjugation} with these exact Cox maps
as its coordinate arrows. On a representative cell write
\(C^\pm_\tau\) for the maps from the moving cusp chart
to its closed native chart. On its period translate \(\gamma\)
the maps and inverses are
\[
 D^\pm_\gamma C^\pm_\tau(D^\pm_\gamma)^{-1},\qquad
 D^\pm_\gamma(C^\pm_\tau)^{-1}(D^\pm_\gamma)^{-1}.
\]
The periods \(D_\gamma^\pm\) are the full periods
\eqref{iv:k60:eq:DZ.1}, with their displayed reciprocals.
The free labelled-cell action and overlap square in the cited
construction make these maps equivariant on all translates.
For a source-line arrow \((p,V)\mapsto(f(p),c(p)V)\),
the inverse recovers \(p=f^{-1}(p')\) and multiplies \(V'\)
by \(c(p)^{-1}\). This is the coefficient convention in all
these conjugations. On the finite cap the coordinate change is
the identity; an attaching map \(G\) becomes \(C^\pm_\tau G\),
with inverse \(G^{-1}(C^\pm_\tau)^{-1}\). Thus the full
Cartier, root-character, annular and integer-cochain maps
are carried by the same arrows, including \eqref{iv:k60:eq:DZ.9}.

Choose a fixed metric and defining function on each closed
native reference link. Pull them back to the moving chart
by \(C^\pm_\tau\); pullback under \((C^\pm_\tau)^{-1}\)
recovers the reference data. This is the same collar direction
as \eqref{iv:k60:eq:seam-horizontal}.
The product maps on the moving links are therefore
\(P_\pm C^\pm_\tau\), with inverses
\((C^\pm_\tau)^{-1}P_\pm^{-1}\),
where \(P_\pm\) are the complete quotient products of
\cref{iv:lemma:cox-hopf-action}. Their two Hopf inverse charts
are \eqref{iv:cox:eq:hopf-inverses}. The full collar and
physical height are carried by these maps and their inverses;
every nonunit coefficient remains in \(C^\pm_\tau\).

The full four-weight action and both recovered-point inverses
are given in \cref{iv:k40:eq:SF.8,iv:cox:eq:action-inverses} under
the displayed Cox dictionary. In particular its middle factor
is \(e^{hS\phi/2}\), or \(e^{kS\phi/2}\) in the other product,
where \(S=A_0+A_1+C_0+C_1\). For this physical diagonal star
the weights are \((0,-1,0,1)\), so \(S=0\) and its two
outside factors are \(e^{i\phi/2}\) and \(e^{-i\phi/2}\).
The lemma's inverse first recovers \(h\) or \(k\) before
applying the reciprocal factors. Its exact intertwining and
all-derivative seam are carried by the same full Cox maps.
Denote the boundary map by \(\aleph\). Its dictionary with
the map named \(\tau\) in \eqref{iv:k40:eq:SF.7} is the
identity on both \((h,q_H)\) and \((k,q_H)\);
the reverse coordinate dictionaries are those same identities.
The boundary map, its inverse and the exterior extension are
\[
 \begin{aligned}
 \aleph(h,q_H)&=(q_H^{-1}hq_H,q_H),&
 \aleph^{-1}(k,q_H)&=(q_Hkq_H^{-1},q_H),\\
 T(y,q_H)&=(q_H^{-1}yq_H,q_H),&
 T^{-1}(y,q_H)&=(q_Hyq_H^{-1},q_H).
 \end{aligned}
\]
Here \(h,k\in S^2\), \(y\in D^3\), \(q_H\in S^3\);
the exterior map is smooth at \(y=0\) and preserves orientation
by the cited lemma. On the moving links the complete arrows are
\[
 (P_-C^-_\tau)^{-1}\aleph(P_+C^+_\tau),\qquad
 (P_+C^+_\tau)^{-1}\aleph^{-1}(P_-C^-_\tau).
\]
Their carried exterior extensions use \(T,T^{-1}\) in
the same product coordinates. These are the arrows of the
initial and opposite-diagonal fans with the same integral
period indexing.

Finally put \(f=\Phi_1\) in \eqref{iv:k60:eq:relative-square},
with inverse dictionary \(\Phi_1=f\).
Its pullback connection gives \(\Phi_2=f^2\).
The native boundary product is \eqref{iv:k60:eq:DZ.8a};
interpolation of the two connections with this boundary fixed
identifies the pulled-back endpoint with \(\Phi_N\).
Thus \eqref{iv:k60:eq:DZ.24} is the free pair of \(f^2\).
The free-coordinate homomorphism sends this square to twice
the free pair of \(f\). Injectivity on \(\mathbb Z^2\) gives
\begin{equation}\label{iv:k60:eq:DZ.26}
                         (\iota,\varsigma)=(1-a,a).
\end{equation}
Use the same ordered relative generators and central orientation
as in the paragraphs \hyperref[iv:k23:part:conjugation]{\emph{Relative generators and conjugation}} and \hyperref[iv:k23:part:central-sign]{\emph{The oriented central plumbing}} of \cref{iv:correction:P3K.23}.
The single-loop Cox arrow has conjugation
\[
 T(L^\iota R^\varsigma\mathcal C^s)T^{-1}
       =L^{-\varsigma}R^{\iota+2\varsigma}\mathcal C^{s+\varsigma}.
\]
Its inverse coordinate map is
\((\iota',\varsigma',s')\mapsto
 (\varsigma'+2\iota',-\iota',s'+\iota')\).
Here \(s=[Z_{\mathcal T}]\), since filling the selected tube
extends the same global return by the identity. Substitution yields
\begin{equation}\label{iv:k60:eq:DZ.27}
                  [Z_{J\mathcal T}]-[Z_{\mathcal T}]
                         =a\quad\text{in }\mathbb Z/28.
\end{equation}

\paragraph{The ordered source-zero returns.}
\phantomsection\label{iv:k60:part:paired-returns}

Apply the paired-sum construction of \cref{iv:correction:P3K.58}
to the source and cap data in
\cref{iv:k60:eq:source-data,iv:k60:eq:cap-data}.
Here is the full identification of its two source-zero
objects. Write \(\beth\) for the parameter named \(\rho\)
in \cref{night:P3K.58}, with identity dictionary
\(\beth=\rho\) and inverse \(\rho=\beth\).
On a sufficiently small disc about \(v=0\), choose the
square root of \(1+v\) that equals one at zero. The two
parameter charts and their inverses on their images are
\begin{equation}\label{iv:k60:eq:returns-parameter}
 v\longmapsto\beth_\pm(v)=\pm\sqrt{1+v},\qquad
 \beth\longmapsto v=\beth^2-1.
\end{equation}
The forward derivatives are \((2\beth_\pm)^{-1}\) and
the inverse derivatives are \(2\beth\); all are nonzero.
Each positive small \(v\)-loop therefore gives a positive
loop about its image point \(\beth=\pm1\). All following
family arrows are restricted to the punctured disc \(v\ne0\).

On the ordinary Weierstrass charts the family arrow fixes
\((X,Y,T)\), the section and zero section, and the full
Cartier divisor modules. Its inverse fixes those same
coordinates and modules. The height dictionary is
\(q=q_1=T-(v^2-2v)\), with inverse \(q_1=q\).
The scalar is the identical function
\(\lambda(v)=\lambda_0v^{km}\), and its chosen root is
\(\varrho=v^k\varrho_0\), with
\(\varrho_0^m=\lambda_0\), as in the cap comparison
\eqref{iv:k60:eq:DZ.9}. The root and resolved-cap maps
are the identity in the complete charts
\eqref{iv:k58:eq:root-source}; their inverses are the
same identity maps. They carry the same signed norm,
finite character and integral annular cochain. The full
suspension and its recovered-point reciprocal are
\eqref{iv:k58:eq:suspension-inverse} under this dictionary.

On the selected Tate charts the reflected source arrow is
\begin{equation}\label{iv:k60:eq:returns-reflection}
 \operatorname{refl}_{\beth}(Z,V,q)
       =(\kappa q/Z,V,q),\qquad
 \operatorname{refl}_{\beth}^{-1}
       =\operatorname{refl}_{-\beth}.
\end{equation}
This is precisely \eqref{iv:k58:eq:RG.5}, with the full
\(\kappa\) of \eqref{iv:k60:eq:DZ.1}. The reverse
substitution recovers \(Z\), since the target has the
same \(\kappa q\). Its Cartier coefficient is one in
these matched frames: the two full factors in the
source inversion and the target period in that proof
are reciprocal. The point-to-tensor divisor coefficient
for \(a=2\) is carried by the same source identity.
On every completed cone use the full semigroup arrow
and reciprocal of
\hyperref[iv:k58:part:reflection]{the marked fan reflection} of \cref{iv:correction:P3K.58}.
Its integral height-one index map is
\((i,j)\mapsto(1-i,j)\), with itself as inverse;
the translation by \((1,0)\) is the full target period.
Thus it carries the initial fan to its reflected fan
with the period units and physical line marking.

In the ordinary-to-cap charts the same identification has
\[
 F_{\tau,-\beth}\operatorname{refl}_{\beth}=F_{\tau,\beth},
 \qquad
 \operatorname{refl}_{\beth}^{-1}F_{\tau,-\beth}^{-1}
                    =F_{\tau,\beth}^{-1}.
\]
On changing the parameter logarithm these squares obey
\cref{iv:k58:eq:RG.2,iv:k58:eq:RG.3}, with the same full
ordinary and cap closing maps. A connection averaged
under this order-two arrow and the physical circle
therefore gives the return conjugacy and its inverse
in \eqref{iv:k58:eq:RG.6}. This identifies the two
positive physical classes with
\([Z_{\mathcal T}]\) and \([Z_{J\mathcal T}]\) here.

To compare reference amplitudes, let \(0<\digamma\le1\)
and replace \(\varrho_0\) by \(\digamma\varrho_0\),
hence \(\lambda_0\) by \(\digamma^m\lambda_0\).
Use the scalar-independent full operators of
\eqref{iv:k58:eq:finite-norm}. The cap operators and
reciprocals become
\[
 A_\digamma=\digamma^nA,\quad
 B_\digamma=\digamma^mB,\qquad
 A_\digamma^{-1}=A^{-1}\digamma^{-n},\quad
 B_\digamma^{-1}=B^{-1}\digamma^{-m}.
\]
They retain \(A_\digamma^m=B_\digamma^n\) and the
finite character. Their contracting generator is
\(A_\digamma^n=\digamma A^n\); the ordinary suspension
also contracts by the additional factor \(\digamma^m\).
Thus shrinking this positive factor preserves the local
contraction bounds for either sign of \(n\).
The full annular map and its reciprocal are
\[
 F_\tau^{(\digamma)}=
 \exp\!\left(n\frac{\log\digamma}{2\pi i}s_\infty\delta\right)F_\tau,
 \qquad
 (F_\tau^{(\digamma)})^{-1}=
 F_\tau^{-1}\exp\!\left(-n\frac{\log\digamma}{2\pi i}s_\infty\delta\right).
\]
Use the real logarithm of \(\digamma\). Across
\(s_\infty\mapsto s_\infty+1\), the new factor is
\(\digamma^n\), exactly the change of the finite root
operator; the integer annular cochain is unchanged.
These are the independent-scalar family maps in
\hyperref[iv:k58:part:independent-scalar]{the scalar comparison}.
Choose \(\digamma_*>0\) sufficiently small for the
compact parameter surface of \cref{night:P3K.58}.
On \([\digamma_*,1]\) and the fixed local parameter
circle the full quotient charts form a smooth proper
family. Choose a physical-circle invariant connection
matching the displayed annular maps and tangent to the
common collars. Its transport between the basepoint fibres at \(1\)
and \(\digamma\) is \(\operatorname{rad}_\digamma\),
with inverse given by the backward flow. For the positive
return \(f_\digamma\), the maps
\(\operatorname{rad}_\digamma^{-1}f_\digamma
\operatorname{rad}_\digamma\) form an isotopy, with
inverse \(\operatorname{rad}_\digamma^{-1}f_\digamma^{-1}
\operatorname{rad}_\digamma\). This applies to each marked
fan, with the same source, cap and physical orientation.
The two return classes are therefore unchanged by this
radial transport.

At \(\digamma_*\), the full cut relation
\eqref{iv:k58:eq:RG.9}, the independent scalar family
and the infinity comparison apply on the compact
parameter surface. Transporting their sum back gives
\begin{equation}\label{iv:k60:eq:paired-sum}
 [Z_{\mathcal T}]+[Z_{J\mathcal T}]
                       =a+2kA_{\rm scalar}\quad\text{in }\mathbb Z/28,
\end{equation}
where \(A_{\rm scalar}\) has the two values in
\eqref{iv:k60:eq:scalar-value}. The supplying infinity
calculation retains its full root, doubled reduced
period and scalar cochain, for both signs of \(n\).
The directed native difference is \eqref{iv:k60:eq:DZ.27}.
Subtracting that difference from \eqref{iv:k60:eq:paired-sum}
gives
\[
                   2([Z_{\mathcal T}]-kA_{\rm scalar})=0.
\]
For an integer representative, divisibility by \(28\)
of twice that integer is equivalent to divisibility
of the integer by \(14\). Its residues modulo \(28\)
are exactly \(0,14\). Hence the ordered solution set is
\begin{equation}\label{iv:k60:eq:DZ.28}
 \bigl([Z_{\mathcal T}],[Z_{J\mathcal T}]\bigr)
   =\bigl(kA_{\rm scalar}+14e,\,
                a+kA_{\rm scalar}+14e\bigr),
             \qquad e\in\{0,1\}.
\end{equation}
The inverse to this map of two-element sets is
\[
                e=\frac{[Z_{\mathcal T}-kA_{\rm scalar}]_{28}}{14},
\]
where the bracket denotes the representative in
\(\{0,\ldots,27\}\). The numerator is \(0\) or \(14\).
Changing any integer representative adds a multiple of
\(28\), and therefore changes its quotient by an even
integer before taking the representative modulo two.
Substitution into the displayed pair recovers both
classes, using their difference \(a\). Conversely each
\(e\) gives that difference and the sum
\(a+2kA_{\rm scalar}+28e\), and the inverse recovers
that same \(e\). These are both composites of the
bijection. For every fixed marked source and cap datum,
the preimage \(e\) is common to its two ordered returns.

\end{proof}

\section{Marked endpoints and source-parameter returns}

Each construction retains its original source section, point line,
finite roots, affine characters, ordinary reference and specified fan.
The statements give the exact parameter domain and all construction maps.

\subsection{Holomorphic automorphisms of the generic marked E6 threefold}\label{iv:sec:k109}
\begin{theorem}[Holomorphic automorphisms at a generic source parameter]\hypertarget{tag-02TF}{}\label{night:P3K.109}
\StatementRecord{night:P3K.109}{proved}{02TF}{\SeriesRef{night:P3K.79}, \SeriesRef{night:P3K.94}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}}
Set
\[
 P_r=\frac{324r^3-405r^2+144r-16}{2187},\qquad
 Q_r=\frac{2(9r-2)(972r^3-891r^2+288r-32)}{531441},
\]
and let \(r\) lie in the explicit source locus
\[
 \mathcal U=\{r\in\mathbb C:r(4r-1)(3r-1)P_rQ_r\ne0\}.
\]
Consider the marked source
\[
 E_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),
\]
one chosen root \(t_c\) of
\(27t^2+(4-18r)t+r^2(4r-1)=0\), the selected height
\(q=t-t_c\), its branch marking, and any prescribed
lattice-basis fan. Let the point line and suspension be
\(M_a=\mathcal O([aG]-[O])\) and translation by \(-bG\), with
either of the complete cap progressions
\[
 (a,b;m)=(6,1;3l+2),\quad l\in\mathbb Z_{\ge0},
 \qquad
 (a,b;m)=(2,3;3l),\quad l\in\mathbb Z_{\ge1}.
\]
Use either signed primitive norm \(n=\pm1\), the prescribed finite
character \(\zeta_m^d\), \(d\in\mathbb Z\), the annular reference of
\cref{night:P3K.96},
the ordinary attachments at the other finite source fibres, and a
fixed nonzero scalar in the strict contraction range. Let \(X\)
be the resulting completed complex threefold.

Multiplication on the point line, carried through the
root, reference and toric maps, gives the exact group isomorphism
\[
       \mathbb C^*_{\rm physical}
          \xrightarrow{\ \cong\ }\operatorname{Aut}_{\rm hol}(X).
\]
Every holomorphic automorphism preserves the original base pointwise
and is isotopic to the identity through this physical action. For
two constructed holomorphic endpoint identifications of the same
cut family, their ratio is precisely such a physical scalar; the
inverse-endpoint returns are therefore isotopic by the displayed
completed maps.

For example, the stated source locus contains the object
\[
 r=\tfrac12,\quad t_c=(5+i\sqrt2)/54,\quad
 (a,b;m,n,d)=(6,1;2,1,0),\quad T_0=T(e_1,e_2),
\]
with the reference of \cref{night:P3K.94,night:P3K.96}.
\end{theorem}
\begin{proof}

\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item\label{iv:endpoint:part:source} \textit{Source and cap data.}

Put
\begin{equation}
 E_r:\quad y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad
 s=\frac14-r.
 \label{iv:endpoint:eq:EF-1}
\end{equation}
Write
\begin{equation}
 \begin{split}
 S_r&=(18r-4)/27,\quad C_r=r^2(4r-1)/27,\\
 P_r&=(324r^3-405r^2+144r-16)/2187,\\
 Q_r&=2(9r-2)(972r^3-891r^2+288r-32)/531441.
 \end{split}                                                    \label{iv:endpoint:eq:EF-2}
\end{equation}
The source locus in this proof is the explicit open set
\begin{equation}
 \mathcal U=\{r\in\mathbb C:
 r(4r-1)(3r-1)P_rQ_r\ne0\}.
 \label{iv:endpoint:eq:EF-3}
\end{equation}
Choose one of the two roots of
\(27t^2+(4-18r)t+r^2(4r-1)=0\), call it \(t_c\), and retain
that marked selected I1, its branch coordinate and its prescribed
lattice-basis fan. Write \(q=t-t_c\). The other I1 and the I2 at zero
have their ordinary source attachments. There is one finite cap over
infinity, with the reference map of \cref{night:P3K.96}.

The cap data are
\begin{equation}
 (a,b;m)=(6,1;3l+2),\ l\in\mathbb Z_{\ge0},
 \qquad (a,b;m)=(2,3;3l),\ l\in\mathbb Z_{\ge1},
 \qquad n\in\{1,-1\}.
 \label{iv:endpoint:eq:EF-4}
\end{equation}
The point line is \(M_a=\mathcal O([aG]-[O])\); the source
suspension is translation by \(-bG\). The character \(\zeta_m^d\)
and annular reference cochain are fixed. The scalar is a
fixed nonzero value in the contraction domain of the construction. The
source, root and line maps of \cref{night:P3K.96} construct these
models near \(r=0\). At \(r=0\), the integral maps of
\cref{night:P3F.46}, with the ordinary finite cap
\((m_2,n_2)=(1,0)\), are unimodular for \(n=\pm1\).
The common blowup, two-ruling, Gysin and van Kampen maps of
\cref{night:P3F.35} carry the resulting sphere to each prescribed fan.

To transport this construction to the stated source locus, use the
marked-node cover
\begin{equation}
 r=\frac{1-\epsilon^2}{3},\qquad
 t_c=\frac{(\epsilon-1)^2(2\epsilon+1)}{27},\qquad
 \epsilon=\frac{54t_c-18r+4}{4(1-3r)}.
 \label{iv:endpoint:eq:marked-cover}
\end{equation}
Substitution in the selected-node equation verifies both composites.
The condition \(r\in\mathcal U\) removes finitely many points of
the \(\epsilon\)-plane, including \(0,\pm1,\pm\tfrac12\).
A polygonal path, detoured in small disjoint discs around those
points, joins a marked source near \(r=0\) to either marking of
the prescribed source. Along its compact image the simple nodes
remain distinct and nonzero, \(s\ne0\), and the source/root
charts and their point-line maps are holomorphic. Their compact
norm shells admit one common smaller strict contraction scalar.
Transport the prescribed terminal fan and annular reference to the
initial object along the same charts. The resulting completed family
is a proper smooth submersion over the path. Lifting its tangent field
in the source, root and fan charts and patching by a partition of
unity gives a field on the compact family; the gluing differentials
identify its boundary values. Its flow, with inverse the reverse flow,
identifies the endpoint fibres. Radial scalar transport in the same
contraction domain reaches the specified scalar. Thus the completed
threefold has \(H^2(X;\mathbb Z)=H^4(X;\mathbb Z)=0\), with the
source fibration just constructed.

The example in the statement is
\begin{equation}
 r=\tfrac12,\quad t_c=(5+i\sqrt2)/54,\quad
 (a,b;m,n,d)=(6,1;2,1,0),\quad T_0=T(e_1,e_2),
 \label{iv:endpoint:eq:EF-5}
\end{equation}
with the fixed small scalar and the reference lift of
\cref{night:P3K.94,night:P3K.96}. Here
\(P_r=-19/8748\) and \(Q_r=215/2125764\), so it belongs to \eqref{iv:endpoint:eq:EF-3}.

We prove the group isomorphism
\begin{equation}
       \mathbb C^*_{\rm physical}\xrightarrow{\ \cong\ }\operatorname{Aut}_{\rm hol}(X).
 \label{iv:endpoint:eq:EF-6}
\end{equation}
The map is multiplication on the point line, followed
through all root, annular and Cox arrows. In particular it is injective
and every endpoint automorphism is joined to the identity by that action.

\item\label{iv:endpoint:part:base} \textit{The base and its critical values.}

Let \(\pi:X\to\mathbb P^1_t\) be the constructed fibration.
Part~\ref{iv:endpoint:part:source} gives \(H^2(X)=0\), and the
regular fibres are compact connected complex two-tori. On a regular
fibre \(T\) choose a flat Kähler form \(\omega\). The restriction
of a horizontal effective divisor would satisfy
\begin{equation}
 0=\int_T c_1(\mathcal O(D_T))\wedge\omega
   =\int_{D_T}\omega>0.
 \label{iv:endpoint:eq:EF-7}
\end{equation}
The divisor pairing includes its positive multiplicities. The source,
root and fan charts give the local base map \(t-t_0=u^e\) times
a nonzero holomorphic unit at a generic smooth point of each
special-fibre component; taking its local \(e\)-th root gives
the coordinate form \(u^e\).
These are the hypotheses of the meromorphic-descent argument in
\cref{night:P3K.79}, proof paragraph~\hyperref[iv:k79:part:1]{\emph{The intrinsic base and its marked values}}.
Applying its field-pullback argument
\eqref{iv:k79:eq:field-pullback} to this fibration gives
\begin{equation}
 \pi^*:\mathbb C(t)\xrightarrow{\ \cong\ }\mathbb C(X),
 \qquad f\longmapsto f\circ\pi.
 \label{iv:endpoint:eq:field-pullback}
\end{equation}
Consequently every biholomorphism \(F\) induces a Möbius map \(h\)
with \(\pi F=h\pi\), first on the regular locus and then on \(X\).

The direct source discriminant is
\begin{equation}
 -t^2\{27t^2+(4-18r)t+r^2(4r-1)\},
 \qquad \operatorname{disc}_t\{\cdots\}=16(1-3r)^3.
 \label{iv:endpoint:eq:EF-8}
\end{equation}
The local source maps at the two simple nodes are \(xy=q_i\)
after the nonzero analytic Morse factor; their invariant differential
has an annular logarithmic period. A positive node meridian therefore
has a nontrivial unipotent elliptic block. The I2 has its two-node
unipotent block. The selected toric characters retain the same base
function \(q=t-t_c\), and introduce no other base critical value.
The ordinary source/line quotients are submersions at every other finite
value. Thus the finite critical set is exactly \(\{0,t_+,t_-\}\).

At infinity use the minimal good cubic source root
\begin{equation}
 q_\infty=z^3,\quad x_0=z^4\xi,\quad y_0=z^6Y,\qquad
 Y^2=\xi^3+r z^2\xi^2+z\xi+1.
 \label{iv:endpoint:eq:EF-9}
\end{equation}
Its deck is \((z,\xi,Y)\mapsto(\zeta_3z,\zeta_3^2\xi,Y)\).
On the central curve the differential has eigenvalue \(\zeta_3^2\),
so the elliptic monodromy polynomial is \(x^2+x+1\). The cap
annulus in part~\ref{iv:endpoint:part:cap} conjugates the original periods with their
functions, and retains this elliptic quotient. Its full rank-four
polynomial is \((x-1)^2(x^2+x+1)\). Infinity is therefore the unique
critical value with these non-unipotent eigenvalues. The base map fixes
infinity and is affine on \(\mathbb C_t\).

It permutes the finite set in \eqref{iv:endpoint:eq:EF-8}. Its centroid is \(S_r/3\).
In the centered coordinate \(u=t-S_r/3\), the monic polynomial of
that set is exactly \(u^3+P_ru+Q_r\). An affine permutation fixes
the centroid and has the form \(u\mapsto c u\). Comparing its two
nonzero coefficients gives \(c^2=c^3=1\), hence \(c=1\).
This proves \(h=1\) on the stated source locus. The fibration used
in the argument is intrinsic, as established by the meromorphic-function
calculation above.

\item\label{iv:endpoint:part:periods} \textit{The point-line period lattice.}

On a simply connected regular base chart choose oriented elliptic
periods, set \(\tau=\omega_2/\omega_1\), and let \(g\) be the
chosen Abel integral of \(G\), divided by \(\omega_1\). Put
\(Q=e^{2\pi i\tau}\), \(P=e^{2\pi ig}\), and
\(Z=e^{2\pi iz}\). Write
\begin{equation}
 f_R(Z)=\frac{\Theta(Z/R;Q)}{\Theta(Z;Q)},\qquad
 V_{\rm pt}=f_{P^a}(Z)v_M.
 \label{iv:endpoint:eq:EF-10}
\end{equation}
This is the coefficient of the point line in its constant-factor
frame. In additive coordinates \((z,w)\), with
\(V_{\rm pt}=e^{2\pi iw}\), the four periods, ordered as
\((\gamma,e_1,e_2,\delta)\), are
\begin{equation}
 \gamma=(-bg,\varpi),\qquad e_1=(1,0),\qquad
 e_2=(\tau,ag),\qquad \delta=(0,1).
 \label{iv:endpoint:eq:EF-11}
\end{equation}
In this frame the complete suspension coefficient is constant on each
smooth elliptic fibre: the ratio with the translation lift having the
same constant factors is an everywhere nonzero holomorphic function on
that compact curve. This proves the constant-factor assertion while
keeping its base value. Here \(\varpi\) is the chosen logarithm
of the full coefficient of \(B_\lambda=\lambda B_{\rm sel}\) in
the point frame. It includes
\(q/t^3\), the full Miller coefficient, the original scalar and every
Cartier unit.

The point and tensor coefficient frames are related by
\begin{equation}
 V_{\rm tensor}=f_P(Z)^a f_a(p)^{-1}v_M
       =C_a(t)V_{\rm pt},\qquad
 C_a(t)=\frac{f_P(Z)^a}{f_a(p)f_{P^a}(Z)}.
 \label{iv:endpoint:eq:EF-12}
\end{equation}
Here \(f_a\) is the Miller function with divisor
\(a([G]-[O])-([aG]-[O])\) on a smooth source fibre.
This divisor identity makes the ratio independent of the source point. Its base value and continuation enter \(\varpi\). The inverse is
\(V_{\rm pt}=C_a(t)^{-1}V_{\rm tensor}\), with the source and
target Cartier generators carried at coincident sections as well.

There are two exact changes in \eqref{iv:endpoint:eq:EF-11}. First, an Abel representative
change \(g'=g+\mu+\nu\tau\), with integral \(\mu,\nu\), gives
\(P'^a=P^aQ^{a\nu}\). The identity
\(\Theta(Q^{-k}z)=(-z)^kQ^{-k(k+1)/2}\Theta(z)\) gives the full arrow
\begin{equation}
 V_{\rm pt}'=(-Z/P^a)^{a\nu}
            Q^{-a\nu(a\nu+1)/2}V_{\rm pt}.
 \label{iv:endpoint:eq:EF-13}
\end{equation}
Its inverse uses the reciprocal at the same source point. Pulling the
new periods through that inverse gives
\begin{equation}
 e_1'=e_1-a\nu\delta,\qquad
 e_2'=e_2+a\mu\delta,\qquad
 \gamma'=\gamma-b\mu e_1-b\nu e_2+c\delta,
 \label{iv:endpoint:eq:EF-14}
\end{equation}
where the complete integer is
\begin{equation}
 c=\varpi'-\varpi+ab\nu(2g+\mu+\nu\tau).
 \label{iv:endpoint:eq:EF-15}
\end{equation}
This is an integer because these are periods of the same closed
torus map. Formula \eqref{iv:endpoint:eq:EF-15} determines it from the full logarithms. All signs and the source-period reindex are
fixed by the inverse of \eqref{iv:endpoint:eq:EF-13}.

Second, for a change of oriented elliptic basis
\(K=\left(\begin{smallmatrix}p&q_0\\r_0&s_0\end{smallmatrix}\right)
\in SL_2(\mathbb Z)\), put \(\sigma=p+r_0\tau\). The directed
source and line map is
\begin{equation}
 z'=z/\sigma,\quad \tau'=(q_0+s_0\tau)/\sigma,
 \quad g'=g/\sigma,\quad
 w'=w-\frac{a r_0g}{\sigma}z+\chi.
 \label{iv:endpoint:eq:EF-16}
\end{equation}
The inverse in these coordinate frames is
\[
 \tau=\frac{p\tau'-q_0}{s_0-r_0\tau'},\qquad
 \sigma=(s_0-r_0\tau')^{-1},\qquad
 z=\sigma z',\quad g=\sigma g',\quad
 w=w'+a r_0g z'-\chi.
\]
The denominator is nonzero because the elliptic basis is oriented.
The full constant is defined by the point-divisor arrow:
\begin{equation}
 e^{2\pi i \chi}=
 \frac{f_{e^{2\pi iag'}}(e^{2\pi iz'};e^{2\pi i\tau'})}
      {f_{P^a}(Z;Q)}
 \exp\!\left(2\pi i\frac{a r_0g}{\sigma}z\right).
 \label{iv:endpoint:eq:EF-17}
\end{equation}
The numerator and denominator have the same transported point divisor.
Their period factors cancel by \eqref{iv:endpoint:eq:EF-16}, so the right side is a nonzero
constant on the compact elliptic fibre. This proves the displayed
Cartier arrow, and specifies its complete value by evaluation at any
ordinary point. Its logarithm branch is carried into \(\varpi\).
The two vectors in the unprimed frame \(p e_1+r_0e_2\), \(q_0e_1+s_0e_2\) go
exactly to \((1,0),(\tau',ag')\). The suspension line coefficient
changes by \(ab r_0g^2/\sigma\), before its integral
logarithm adjustment. These are all coefficients of the transported
periods.

Combining these two arrows gives the monodromy on the full
integral lattice:
\begin{equation}
 M_\alpha=
 \begin{pmatrix}
 1&0&0\\
 b v_\alpha&A_\alpha&0\\
 c_\alpha&a v_\alpha^t J A_\alpha&1
 \end{pmatrix},\qquad
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
 \label{iv:endpoint:eq:EF-18}
\end{equation}
The first and last block sizes are one. In \eqref{iv:endpoint:eq:EF-14},
\(v=(-\mu,-\nu)^t\). In the complete atlas the cocycle and its
central cochain obey the product equations
\begin{equation}
 v_{\alpha\beta}=v_\alpha+A_\alpha v_\beta,\qquad
 c_{\alpha\beta}=c_\alpha+c_\beta+
             ab v_\alpha^t J A_\alpha v_\beta.
 \label{iv:endpoint:eq:EF-19}
\end{equation}
They are the multiplication equations of the displayed integral
matrices. The line scalar loop \(\delta\) is primitive, as is the
quotient homomorphism \(\psi(\gamma)=1\),
\(\psi(e_1)=\psi(e_2)=\psi(\delta)=0\): the nonzero-line cover
has fundamental fibre lattice generated by \(e_1,e_2,\delta\),
and adjoining the suspension adds its primitive deck generator.
Part~\ref{iv:endpoint:part:cap} carries these generators on the full cap annulus.

\item\label{iv:endpoint:part:centralizer} \textit{The Abel class and the integral centralizer.}

The cocycle \(v_\alpha\) of \eqref{iv:endpoint:eq:EF-18} is nonzero in rational cohomology.
We prove this directly on the source. Suppose the rational class were zero. Multiplication by an integer
and subtraction of the corresponding integral period cochain would
give a single-valued holomorphic Lie logarithm of
\(NG\) on the regular base. Multiply that integer further by six.
Then the section lies in the identity component at every special fibre.

At each I1 and at I2 the Tate identity coordinate of \(NG\)
is an extending nonzero unit. Its chosen analytic logarithm gives a
local extending Lie section. The difference from the purported global
logarithm is a monodromy-invariant period. For an I1 or I2 the invariant
period is the annular vanishing-cycle period; integrating the invariant
differential in \(xy=q_i\) shows that it is a holomorphic unit times
\(2\pi i\). It therefore extends in the same Lie frame. There is
no logarithmic second period in an invariant vector.

At infinity the chord formulas
give
\begin{equation}
 \begin{split}
 2G&=(s,-t-s/2),\\
 x(3G)&=4t^2/s^2+2t/s,\\
 y(3G)&=8t^3/s^3+6t^2/s^2+t/s-t.
 \end{split}                                                    \label{iv:endpoint:eq:EF-20}
\end{equation}
In \eqref{iv:endpoint:eq:EF-9} the root formal logarithm of \(3G'\) is
\(-s z^2/2+O(z^5)\). The differential in the original minimal infinity chart is
\(\omega_0=dx_0/(2y_0)=z^{-2}\omega_{\rm good}\); the affine
differential is instead \(\omega_t=z\omega_{\rm good}\). The
root logarithm transforms by \(\zeta_3^2\) under the deck,
so its quotient by \(z^2\) is invariant and descends holomorphically
in \(q_\infty=z^3\). Consequently division
of that root logarithm by \(z^2\) is the extending original Lie
logarithm. Integer multiples retain this extension. The difference
between the local and purported global logarithms is an invariant
elliptic period, and \eqref{iv:endpoint:eq:EF-9} has no nonzero invariant period. Thus this
difference is zero, including its full branch.

The resulting logarithm is a global holomorphic section of the
Lie line. In the original coordinates
\(x_0=q_\infty^2x,y_0=q_\infty^3y\), its differential frames obey
\(\omega_0=q_\infty^{-1}\omega_t\), so its dual frames obey
\(W_0=q_\infty W_t\). The Lie line is therefore \(\mathcal O(-1)\).
In coefficients, an entire function \(u_t(t)\) must satisfy
\(u_0(q_\infty)=q_\infty^{-1}u_t(q_\infty^{-1})\) holomorphic
at zero. Hence \(u_t(t)=O(t^{-1})\) at infinity, and is zero.
This would give \(NG=O\).

The central coordinate gives the contradiction.
In the IV* Weierstrass chart \eqref{iv:endpoint:eq:EF-20} gives
\begin{equation}
 x_0(3G)=4/s^2,\qquad y_0(3G)=8/s^3,\qquad
                 -x_0(3G)/y_0(3G)=-s/2\ne0.
 \label{iv:endpoint:eq:EF-21}
\end{equation}
The parameter \(-x_0/y_0\) is the additive coordinate on the smooth
identity component of the central cusp; direct substitution
\((x_0,y_0)=(u^2,u^3)\) gives
\(dx_0/(2y_0)=d(-1/u)\). Its integer multiples are nonzero.
Thus \(G\) is not torsion and the rational Abel cocycle is nonzero.

The elliptic monodromy centralizer is \(\mathbb Q I\). Indeed the
infinity matrix has irreducible polynomial \(x^2+x+1\), so its
rational centralizer is the quadratic field it generates. A nontrivial
I1 unipotent cannot belong to this field: its nonzero nilpotent part
would be a zero divisor. A non-scalar element of that quadratic field
generates it, so no non-scalar element commutes with the I1 matrix.

We now solve the full rank-four problem, including every
\(c_\alpha\). Modulo \(\delta\), an invariant vector with
\(\gamma\) coefficient \(z\) would give
\((A_\alpha-I)u+bzv_\alpha=0\). The nonzero Abel class forces
\(z=0\), and the absence of elliptic invariants forces \(u=0\).
Thus the invariant line of the full module is exactly
\(\mathbb Q\delta\). The dual computation using
\(v_\alpha^tJA_\alpha\) gives the invariant covector line exactly
\(\mathbb Q\psi\). A commuting matrix must preserve both and has
the form
\begin{equation}
 T=\begin{pmatrix}
 s_0&0&0\\ u&C&0\\ c&\beta&t_0
 \end{pmatrix}.
 \label{iv:endpoint:eq:EF-22}
\end{equation}
Its elliptic quotient is \(C=eI\). The middle-left commutation
equation is
\((I-A_\alpha)u=b(s_0-e)v_\alpha\), hence \(s_0=e,u=0\).
The lower-middle equation is
\(\beta(A_\alpha-I)=a(e-t_0)v_\alpha^tJA_\alpha\).
Writing \(\beta=z^tJ\) and using \(A_\alpha^tJA_\alpha=J\) turns
this into the same Abel coboundary equation. Therefore
\(t_0=e,\beta=0\). The remaining equations allow precisely
\begin{equation}
                 T=eI+c\delta\psi.
 \label{iv:endpoint:eq:EF-23}
\end{equation}
They include the full central cochain, because this matrix commutes
with every \eqref{iv:endpoint:eq:EF-18} for its value of \(c_\alpha\). Integral
unimodularity gives \(e=\pm1\), \(c\in\mathbb Z\).

A fibre biholomorphism is affine: its lifted derivative is periodic,
so its entries are holomorphic functions on the compact torus and are
constant. Its real linear map is complex linear. Subtracting
\(eI\) from \eqref{iv:endpoint:eq:EF-23} leaves the real rank-one map \(c\delta\psi\)
when \(c\ne0\); a complex-linear nonzero map has even real rank.
Consequently every holomorphic automorphism of \(X\) has linear part exactly
\(+I\) or \(-I\).

\item\label{iv:endpoint:part:fixed} \textit{The fixed-curve obstruction.}

Suppose a holomorphic automorphism \(F\) of the completed threefold
has the linear part \(-I\) allowed by
part~\ref{iv:endpoint:part:centralizer}. On each regular two-torus it has
the affine form \(x\mapsto-x+a(t)\). Multiplication by two on its
integral lattice has degree \(2^4=16\), so the fixed set over
the regular base has exactly sixteen points in each fibre. Its vertical
derivative is \(-2I\); the analytic implicit-function theorem makes
this fixed set a finite étale curve there.

The equalizer of the holomorphic maps \(F\) and
identity is a closed analytic subset of the compact completed \(X\).
Choose an irreducible component containing one of these regular fixed
points. Its local dimension is one, hence its entire irreducible
component is a compact analytic curve. This is the proper analytic
closure of that horizontal branch, with all source, toric and cap
limits included. Its map to the base has positive degree. Equivalently,
its intersection with a generic smooth torus fibre is a positive sum
of the transverse complex intersection multiplicities.

But \(H^4(X;\mathbb Z)=0\), so the Poincaré dual of this curve is
zero and the same generic intersection is zero. One may also pair its
normalization with the exact class \(\pi^*[\omega_{\mathbb P^1}]\)
in \(H^2(X)=0\): its positive degree gives a positive integral and
Stokes gives zero. The contradiction uses the fixed curve of the globally defined
automorphism of the completed threefold. Thus every holomorphic automorphism of \(X\) has linear part \(+I\).

\item\label{iv:endpoint:part:scalar} \textit{Translation lifts and their scalar form.}

On the regular fibres an identity-linear map is a translation.
It preserves the primitive \(\psi\) and lifts locally to the cyclic
nonzero-line cover. It commutes with its generator \(B_\lambda\).
Its lifted affine map is equivariant for the full physical \(\mathbb
C^*\), and its source projection is an elliptic translation.

Over an ordinary critical disc, the completed space is
\(M_a^\times/\langle B_\lambda\rangle\), where \(M_a\) is on
the resolved source and \(B_\lambda\) is the invertible contraction.
Its cyclic cover has projection
\(M_a^\times\to M_a^\times/\langle B_\lambda\rangle\). The base disc is simply connected and its total
fundamental group is obtained from the generic fibre by its vanishing
cycles. Those cycles lie in the kernel of \(\psi\), as the displayed
cover shows. Thus the preserved fibre homomorphism extends and the map
lifts holomorphically across that disc. Equivariance and source
projection extend from the dense regular locus. Evaluation on the
chosen nonzero vector over \(O\) gives an extending source
section there.

At infinity take the fibre product with \(z^m=q_\infty\)
and its normalization. Part~\ref{iv:endpoint:part:cap} identifies it with the root quotient by
\(B_\lambda\), because the kernel of the full cap generator has
\(A_\lambda^m=B_\lambda^n\), \(n=\pm1\). The canonical lift of
the base-preserving map fixes \(z\). Its nonzero-line lift has a
commutator \(B_\lambda^k\) with \(A_\lambda\).
Iteration \(m\) times, and its already proved commutation with
\(B_\lambda^n\), give \(B_\lambda^{mk}=1\). Strict contraction
gives infinite order, hence \(k=0\). This retains the entire finite
character and both signed norms. Source evaluation extends on the root and on its source graph.

At the selected I1 choose a source section in an open toric stratum.
In a chart with equation \(q=z_0z_1z_2\), its image under
the endpoint is a section over \(q\). The vanishing orders of
these three holomorphic coordinates are nonnegative and sum to one;
the source and line torus characters consequently have integral finite
orders. Write the complete periods there as
\begin{equation}
 h:(Z,V,q)\mapsto(QZ,\alpha V,q),\qquad
 B:(Z,V,q)\mapsto(SZ,q\eta V,q),\quad Q=\kappa q,
 \label{iv:endpoint:eq:EF-24}
\end{equation}
where \(\kappa,\alpha,S,\eta\) are nonzero holomorphic
source/Cartier factors. Reindex by \(h^iB^k\), with \(i,k\in\mathbb Z\), to remove
the two integral orders, carrying the full unit factors. Evaluation of
the endpoint and its inverse then gives extending nonzero units
\(K(q),C(q)\). For every fan character, with \(u,v,\varphi\in\mathbb Z\), their exact map is
\begin{equation}
 Z^uV^vq^\varphi\longmapsto K(q)^uC(q)^vZ^uV^vq^\varphi.
 \label{iv:endpoint:eq:EF-25}
\end{equation}
The inverses use the inverse units at the inverse source point. This
proves source-section extension across the selected I1 and the full
bounded line arrow on every prescribed cone. We keep the integer
\(B\)-reindex in the valuation calculation below.

Away from the selected point the local lifts differ by integral
suspension powers. The orbifold base is \(\mathbb P^1\setminus
\{t_c\}\) with the order-\(m\) cap; its fundamental group
is the finite cyclic cap group. A homomorphism to \(\mathbb Z\) is
zero. The integer cocycle of lifts is therefore removed by the corresponding
deck powers. The resulting source section is global on the minimal
elliptic surface.

We identify the marked source generator integrally.
The explicit rational chart
\begin{equation}
 U=y-t-x/2,\quad V=y+t+x/2,\quad UV=x^2(x-s)
 \label{iv:endpoint:eq:EF-26}
\end{equation}
has inverse source coordinates
\(t=(V-U-x)/2\), \(y=(V+U)/2\). On \(U\ne0\), the
parameters \((x,U)\) give \(V=x^2(x-s)/U\); the inverse is
\((x,y,t)\mapsto(x,y-t-x/2)\). These rational maps have both
composites equal to the identity on the displayed source chart.
Thus the source is rational. Its minimal regular elliptic surface
\(\Sigma\) has Euler
number \(8+2+1+1=12\), hence the unimodular rank-ten rational-surface
intersection lattice. The fibre and zero section give the unimodular
rank-two summand. The IV* and I2 component lattices are E6 and
A1, with determinant six. Restriction of a divisor to the generic
fibre identifies the quotient by these vertical classes with the
Mordell-\/-Weil group, of free rank one. The component and intersection maps follow from the source charts. At finite base values \(G\)
is in the affine chart and \(O\) is at infinity. At the A1 point of
\eqref{iv:endpoint:eq:EF-26} the tangent cone is \(UV=-s x^2\). The section \(G\) has direction
\([x:U:V]=[0:0:1]\), whereas the strict central fibre has equation
\(V-U-x=0\). Thus the lift of \(G\) meets the exceptional nonidentity
A1 component once, off its intersection with the identity component.
The two sections remain disjoint. At infinity, \eqref{iv:endpoint:eq:EF-9} has the distinct
fixed sections \((0,1)\) and \(O\) on the good central elliptic curve.
The quotient charts at each have weights \((2,1)\), resolved
by \((2/3,1/3),(1/3,2/3)\), so their section arms remain disjoint.
Label the nonidentity outer component met by \(G\) as \(C_0\), and
order the other E6 components by the edges
\((0,1),(1,2),(2,3),(3,4),(2,5)\). The arm through \(O\) has outer
component \(F-C_0-2C_1-3C_2-2C_3-C_4-2C_5\).
These are the components used in \cref{night:P3F.41}, identified
by the displayed root charts. Their full intersection matrix is given below.

The positive Cartan matrix and correction column are
\begin{equation}
 A=\begin{pmatrix}
 2&-1&0&0&0&0\\-1&2&-1&0&0&0\\
 0&-1&2&-1&0&-1\\0&0&-1&2&-1&0\\
 0&0&0&-1&2&0\\0&0&-1&0&0&2
 \end{pmatrix},\quad
 A^{-1}e_0=(4/3,5/3,2,4/3,2/3,1)^t,\quad\det A=3.
 \label{iv:endpoint:eq:EF-26a}
\end{equation}
The section intersection vector is exactly \(e_0\); at A1 it is
\((1)\), with Cartan matrix \((2)\). Hence the two local corrections
are \(e_0^tA^{-1}e_0=4/3\) and \(1/2\). The displayed disjoint
section charts prove \(G\cdot O=0\), so the height is
\(2-4/3-1/2=1/6\). The normal line of either smooth section is the
Lie line, so \(O^2=G^2=-1\). In the order
\((O,F,C_0,\ldots,C_5,A_1,G)\), put \(OF=GF=1\), the component block
\(-A\oplus(-2)\), \(G C_0=G A_1=1\), and all other unspecified
pairings zero. In block sizes \(1,1,6,1,1\), the full Gram matrix is
\begin{equation}
 \Gamma=
 \begin{pmatrix}
 -1&1&0&0&0\\
 1&0&0&0&1\\
 0&0&-A&0&e_0\\
 0&0&0&-2&1\\
 0&1&e_0^t&1&-1
 \end{pmatrix},\qquad \det\Gamma=-1.
 \label{iv:endpoint:eq:source-Gram}
\end{equation}
The determinant follows by expansion. The homomorphism
\begin{equation}
 \Xi:\mathbb Z^{10}\longrightarrow\operatorname{NS}(\Sigma),
 \qquad(e_1,\ldots,e_{10})\longmapsto
       (O,F,C_0,\ldots,C_5,A_1,G)
 \label{iv:endpoint:eq:integral-basis}
\end{equation}
has full rank. Its index squared is the quotient of the absolute
Gram determinants, hence is one. It is therefore an integral
isomorphism, with inverse
\[
 \Xi^{-1}(\Delta)=\Gamma^{-1}
 (\Delta\cdot O,\Delta\cdot F,\Delta\cdot C_0,\ldots,
        \Delta\cdot C_5,\Delta\cdot A_1,\Delta\cdot G)^t.
\]
The inverse is integral because \(\det\Gamma=-1\).
The quotient by the first nine basis classes is consequently
the free group generated by \(G\). The height determinant gives the same
primitive conclusion explicitly. Writing \(\iota\) for its free index and
\(\upsilon\) for the torsion order, the integral determinant
equations are
\begin{equation}
 1=6h(G_{\rm prim})/\upsilon^2,\qquad
 \iota^2h(G_{\rm prim})=1/6,\qquad
                         \iota^2\upsilon^2=1.
 \label{iv:endpoint:eq:EF-27}
\end{equation}
Both positive integers are one. Thus the section above is
\(jG\) for an integer \(j\), and the section group is torsion-free.

The Miller functions of \cref{night:P3K.96} give the one-step lift
\begin{equation}
 B_{a,1}(p)=f_2(p)^a\frac{f_a(p-G)}{f_a(p)},\quad
 U_G=B_{a,1}^{-1},\quad
 U_G(p,v)=(p+G,B_{a,1}(p+G)^{-1}v).
 \label{iv:endpoint:eq:EF-28}
\end{equation}
All inverses therefore evaluate at the target source point.
The chronological product \(B_{a,b}\) is \(U_G^{-b}\), and
\begin{equation}
 B_{\rm sel}=(q/t^3)B_{a,b},\qquad
              B_{\rm sel}^{-1}=(t^3/q)U_G^b.
 \label{iv:endpoint:eq:EF-29}
\end{equation}
An endpoint lift over \(+jG\) is \(H(t)U_G^j\): the ratio is an
invertible function on each compact elliptic fibre and is a base
function. Its meromorphic extension at the finite singular fibres and
root is in the Cartier module charts. The selected argument
\eqref{iv:endpoint:eq:EF-24} gives its finite integer order there. Hence \(H\) is a rational
base function.

The generic-component valuations are
\begin{equation}
\begin{array}{c|ccc}
 &t=0&z=0\ (q_\infty=z^m)&q=0\\ \hline
 U_G&-3/b&2m/b&0\\
 H&3j/b&-2mj/b&-k
\end{array}                                                     \label{iv:endpoint:eq:EF-30}
\end{equation}
We calculate these orders from the line maps. For \(M_2\),
\cref{night:P3K.96} gives \(B_{2,1}(p)=f_2(p)f_2(p-G)\). On the identity I2
component \(f_2\) has order zero; on its other component the
chart \(x=t\alpha,y=t\beta\) gives
\begin{equation}
 f_2=t\,\frac{\beta-1-\alpha/2}{-s+t\alpha}.
 \label{iv:endpoint:eq:EF-30a}
\end{equation}
Both displayed generic coefficients are nonzero. Translation by \(-G\)
exchanges the components, so \(B_{2,1}\) has order one on each,
and its inverse has order \(-1=-3/b\).

For \(M_6\), the functions of \cref{night:P3K.94} are
\begin{equation}
 \begin{gathered}
 U=y-t-x/2,\quad V=y+t+x/2,\quad
 f_2=U/(x-s),\\
 f_3=\frac{s xU}{sV-(s+2t)x},\qquad
 f_6=f_3^2 f_{2,3G},\qquad
 B_{6,1}=f_2^6\,\frac{f_6(p-G)}{f_6(p)},\\
 \left.\frac{B_{6,1}}{t^3}\right|_{C_{\rm id}}
             =\frac{8((1-s)w-s)}{s^3},\qquad
 x|_{C_{\rm id}}=s+w^2-w .
 \end{gathered}                                                  \label{iv:endpoint:eq:EF-30b}
\end{equation}
The last coefficient is not identically zero for any \(s\ne0\).
Put \(W=s+w^2-w\). Its full factors are
\begin{equation}
 \begin{aligned}
 f_2(p)&\to W/w,&f_3(p)&\to W,\\
 f_3(p-G)/t&\to2w^3/[W(w-s)],&
 f_{2,3G}(p)&\to W(1-s)/[(1-s)w-s],\\
 f_{2,3G}(p-G)/t&\to
                  2(1-s)(w-s)^2/(s^3W).
 \end{aligned}                                                  \label{iv:endpoint:eq:EF-30c}
\end{equation}
Multiplying these factors gives \eqref{iv:endpoint:eq:EF-30b}. The value \(s=1\), which remains
in \eqref{iv:endpoint:eq:EF-3}, requires specialization of the full map before taking this
limit. Do that in the exact source chart
\begin{equation}
 u=w-1,\quad v=w+h,\quad x=1+uv,\quad
 t=xh/2,\quad y=x(u+v)/2 .
 \label{iv:endpoint:eq:EF-30e}
\end{equation}
It satisfies the original equation with \(r=-3/4\). The complete
inverse translation is \(x'=vh,\ y'=t-(v-1/2)x'\). Set \(s=1\)
in the tangent at \(3G\) first. Its slope and doubled point are
\begin{equation}
 \theta=\frac{24t^3+24t^2+3t-1}{2t(4t+3)},\quad
 x(6G)=
 \frac{(4t^2+2t-1)(16t^4+24t^3+16t^2+4t-1)}
      {4t^2(4t+3)^2}.
 \label{iv:endpoint:eq:EF-30f}
\end{equation}
Substitution of these full functions into the two tangent quotients,
and only then taking \(h\to0\), gives, with \(W=w^2-w+1\),
\begin{equation}
 f_2\longrightarrow W/w,\qquad
 \frac{f_3(p-G)}{h f_3(p)}
       \longrightarrow\frac{w^3}{(w-1)W},\qquad
 \frac{f_{2,3G}(p-G)}{h f_{2,3G}(p)}
       \longrightarrow-\frac{(w-1)^2}{W}.
 \label{iv:endpoint:eq:EF-30g}
\end{equation}
Since \(t/h\to W/2\), their full product gives
\(B_{6,1}/t^3\to-8\) after this specialization. This is the value of \eqref{iv:endpoint:eq:EF-30b} at \(s=1\); the calculation
uses the specialized full tangent quotients above.
The same exact doubling formula gives
\(\rho(6G)/t\to-6\), where \(\rho=-x/y\) at \(O\). On this
point/O chart use the two Cartier equations
\(\rho-\rho(6G)(t)\) and \(\rho\), with both their quotient arrows.
They define the point-line module also at their coincidence. The
Miller identity carries both modules in the Hom map, including their
horizontal divisors.
After the full order-three factor is removed, all vertical valuations
are zero and the Hom divisor is zero. Normality of the smooth
resolved source extends the map and its reciprocal at the remaining
points, including this coincidence.
The section \(6G\) and \(O\) meet the same I2 component, so \(M_6\)
has degree zero on both. The Hom divisor has zero component
intersections. The kernel of the full I2 matrix
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\)
is the primitive vector \((1,1)\). Thus the order three in \eqref{iv:endpoint:eq:EF-30b}
is the order on both components, giving the first M6 entry.

For the root column, pullback of the source coefficients through
the root charts of \cref{night:P3K.96} gives
\begin{equation}
 \begin{array}{c|c|c}
 (a,b;m)&B_{a,1}&\text{generic central root coefficient}\\ \hline
 (2,3;3l)&z^{-2l}B'_{2,1}&
  B'_{2,1}=f(p)f(p-G'),\quad f=(Y-1)/\xi\\
 (6,1;3l+2)&z^{-6(l+1)}B'_6&
                         B'_6/z^2\longrightarrow4 .
 \end{array}                                                    \label{iv:endpoint:eq:EF-30d}
\end{equation}
The first coefficient is nonzero at a generic point of the smooth
root elliptic fibre. The second is the chord limit of
\cref{night:P3K.96}, calculated on its point-line graph. Hence the inverse orders are
\(2l=2m/3\) and \(6(l+1)-2=2m\), respectively. The remaining
root graph conditions are the two-section coefficients
\eqref{iv:endpoint:eq:EF-32} and the correction sums in \eqref{iv:endpoint:eq:EF-33} below. Their
inverses and characters occur in \eqref{iv:endpoint:eq:EF-35}--\eqref{iv:endpoint:eq:EF-38}.

The resulting base order of \(H\) at infinity is \(-2j/b\).
The third column is exactly the integer \(B^k\) reindex of \eqref{iv:endpoint:eq:EF-24}.
At a finite irreducible fibre the numerator and denominator
\(f_a(p-G)/f_a(p)\) have the same vertical order; each other
factor is generically nonzero. This is the component-DVR argument
of \cref{night:P3K.94,night:P3K.96}. These exhaust the fibre divisors.
All graph-correction
monomials are part of the root modules. The generic component orders
in \eqref{iv:endpoint:eq:EF-30} and the extension conditions in \eqref{iv:endpoint:eq:EF-32}--\eqref{iv:endpoint:eq:EF-38} are used together. The rational divisor has degree zero:
\(3j/b-2j/b-k=0\), so \(j=bk\). Consequently
\begin{equation}
 H=c(t^3/q)^k,\qquad H U_G^{bk}=c B_{\rm sel}^{-k},\quad
                                      c\in\mathbb C^*.
 \label{iv:endpoint:eq:EF-31}
\end{equation}
Since \(B_\lambda=\lambda B_{\rm sel}\) is the quotient
deck, \eqref{iv:endpoint:eq:EF-31} acts exactly by the physical scalar \(c\lambda^k\).
The equality holds first on the common dense chart and hence on the
entire completed endpoint; part~\ref{iv:endpoint:part:cap} proves that this scalar
commutes with the root, character and annular maps. Thus the rational
representative in \eqref{iv:endpoint:eq:EF-30} gives this extending scalar map on the same
graph modules and with the same finite characters.

\item\label{iv:endpoint:part:cap} \textit{Cap extension and endpoint isotopy.}

We give the root-to-source substitutions used above. For
\((a,b;m)=(6,1;3l+2)\) put \(N=2l+1\):
\begin{equation}
 q_\infty=z^m,\quad x_0=z^{2N}\xi,\quad y_0=z^{3N}Y,\quad
 Y^2=\xi^3+r z^{2l+2}\xi^2+z^{l+2}\xi+z^2.
 \label{iv:endpoint:eq:EF-32}
\end{equation}
On a chosen punctured root sector the inverse is
\(z=q_\infty^{1/m}\), \(\xi=z^{-2N}x_0\),
\(Y=z^{-3N}y_0\). The deck is
\(D(z,\xi,Y)=(\zeta_mz,\zeta_m^{-2N}\xi,\zeta_m^{-3N}Y)\).
The three A2 charts and chord inverses of \cref{night:P3K.96} give
the source resolution and translation. The exact division
section is
\(R=2G'-[m]^{-1}((2m-1)G')\), with \(mR=G'\).
The graph of \(\rho'=z^N\rho_0\), including every ray
\((j,1)\), \(1\le j\le N\), retains separately the section
equations \(\rho'\) and \(\rho'-z^NL(s,z^m)\). Their
coefficient ratio is \(u/(u-L)\), or \(1/(1-vL)\) on the inverse
graph chart. It gives \(\beta^*N_6=\pi^*M_6\). The full multiplier
is \(B'_{\rm sel}=h z^{-2}B'_6\),
\(h=1-t_cz^m\), with central coefficient \(4h\).

For \((a,b;m)=(2,3;3l)\) the exact maps are
\begin{equation}
 q_\infty=z^{3l},\quad x_0=z^{4l}\xi,\quad y_0=z^{6l}Y,
 \qquad Y^2=\xi^3+r z^{2l}\xi^2+z^l\xi+1.
 \label{iv:endpoint:eq:EF-33}
\end{equation}
On a chosen punctured root sector the inverse is
\(z=q_\infty^{1/(3l)}\), \(\xi=z^{-4l}x_0\),
\(Y=z^{-6l}y_0\). The deck has weights \((1,-4l,-6l)\).
Put \(u=z^l\); the
two point-line quotient rays are \((2/3,1/3),(1/3,2/3)\) in
\(\mathbb Z^2+\mathbb Z(2,1)/3\). Their full support difference
is \(\min(v_w,2l v_z)\), at both marked sections. With their
monomial Cartier generators this gives
\(\beta^*N_2=\pi^*M_2+E_P-E_O\). The source division is the
small section \(R=[m]^{-1}(3G')\). Its translation preserves the
ideals \((w,u^j),(u,w^j)\), \(j=1,2\), and their inverse charts,
so the full line correction is carried. The complete coefficient is
\(B'_{\rm sel}=hB'_{2,3}\); the three-orbit Miller product
has central value four. These are the maps of \cref{night:P3K.96},
including the central degree-zero line \(N_2\).

For either branch the chord-over-vertical function
\begin{equation}
 g_{P,R}(p)=\ell_{P,R}(p)/(x(p)-x(P+R))
 \label{iv:endpoint:eq:EF-34}
\end{equation}
has divisor \((P)+(R)-(P+R)-(O)\) and is the typed lift covering
\(p\mapsto p-R\). The normalized starting lift is
\(F=\rho(P)g_{P,R}\) for \(P=6G'\), and
\(F=\rho(R)g_{P,R}\) for \(P=2G'\). The near-O expansion
gives central coefficient one. The formal-coordinate weight and the
chord weight cancel, so it commutes with the full \(D\). The base
unit \(E=B'_{\rm sel}/F^m\) has central value four; its
reference-chosen analytic \(m\)-th root is \(D\)-invariant. Thus
\begin{equation}
 \widetilde F=E^{1/m}F,\quad
 A_0=\zeta_m^d\widetilde F^{\,n}D,\quad
 B_\lambda=\lambda B'_{\rm sel},\quad
 A_\lambda=R_\lambda^n A_0,\quad R_\lambda^m=\lambda,
 \label{iv:endpoint:eq:EF-35}
\end{equation}
and \(A_\lambda^m=B_\lambda^n\),
\([A_\lambda,B_\lambda]=1\). These equations retain \(d\),
both signs of \(n\), every source argument of a chord coefficient,
and the selected-height function \(h\).

On the two fixed annular sectors set
\[
 s_\alpha=\log_\alpha q_\infty/(2\pi i),\quad
 z_\alpha=e^{2\pi i s_\alpha/m},\quad
 c_\lambda=n\log R_\lambda/(2\pi i)+d/m,\quad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F.
\]
The full ordinary-to-root map is
\begin{equation}
 \Phi_\alpha=\operatorname{Exp}
  (n s_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha)
                                                     I_{z_\alpha}.
 \label{iv:endpoint:eq:EF-36}
\end{equation}
When \(s_\beta=s_\alpha+j\) and
\(f_\beta=D_*^jf_\alpha+\Pi_{\alpha\beta}\), its
reference cochain is
\begin{equation}
 h_\beta-D_*^jh_\alpha
 =-n s_\alpha\Pi_{\alpha\beta}
       +k_{\alpha\beta}\operatorname{Log}_\beta B_\lambda
       +\Lambda_{\alpha\beta}.
 \label{iv:endpoint:eq:EF-37}
\end{equation}
The columns \(\Pi,\Lambda\) and integer \(k_{\alpha\beta}\)
are precisely the transported complete reference columns. Subtracting
the target-sheet logarithm \(jn f_\beta+jc_\lambda\delta\)
gives the commuting squares
\begin{equation}
 \Phi_\beta=A_\lambda^jB_\lambda^{k_{\alpha\beta}}\Phi_\alpha,
 \qquad \Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha.
 \label{iv:endpoint:eq:EF-38}
\end{equation}
Their inverses use the same columns with inverse group elements. The
full source displacement is the signed \(-n s_\alpha\) Abel
integral of \(R\), and the scalar is
\(R_\lambda^{n s_\alpha}e^{2\pi i d s_\alpha/m}\).
This is the cap-period extension used in
parts~\ref{iv:endpoint:part:periods} and~\ref{iv:endpoint:part:scalar}.

Physical multiplication by \(c\) commutes with \eqref{iv:endpoint:eq:EF-34}--\eqref{iv:endpoint:eq:EF-38} and acts
on each cusp character by \(Z^uV^vq^\varphi\mapsto c^vZ^uV^vq^\varphi\).
It therefore extends on the same root and fan with the prescribed
reference. A path in \(\mathbb C^*\) from one to \(c\) is an
isotopy of these completed maps. Parts~\ref{iv:endpoint:part:base}--\ref{iv:endpoint:part:scalar} show that every
holomorphic automorphism is one of them. Its kernel is trivial: on the connected regular base the exponent of a suspension deck
is locally constant. Equality with a physical scalar would therefore give
an integral multiple of \(bG\) equal to zero as a global source
section, contradicted by \eqref{iv:endpoint:eq:EF-21}; then the scalar itself is one.

For two holomorphic endpoint identifications
\(\Psi,\Phi:X_0\to X_1\) of the same cut family, their ratio
\(\Omega=\Phi\Psi^{-1}\) is such an automorphism of \(X_1\).
Write \(\Omega=c\) under the physical action. The inverse endpoints
satisfy \(\Phi^{-1}=\Psi^{-1}\Omega^{-1}\). A path
\(c(u)\) in \(\mathbb C^*\), with \(c(0)=1\) and
\(c(1)=c\), gives the isotopy
\(\Psi^{-1}c(u)^{-1}\) between their inverse-endpoint returns.
The source, fan and cap markings are carried by the same completed maps.

\end{enumerate}
\end{proof}

\subsection{All holomorphic scalar endpoints on the generic fixed E6 source}
\label{iv:sec:k110}
\begin{theorem}[Holomorphic scalar endpoints on the generic marked source]\hypertarget{tag-02TH}{}\label{night:P3K.110}
\StatementRecord{night:P3K.110}{proved}{02TH}{\SeriesRef{night:P3K.109}, \SeriesRef{night:P3K.96}}
Fix \(r\in\mathcal U\), with \(\mathcal U\) defined in
\eqref{iv:endpoint:eq:EF-3}, and the marked source
\[
 E_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\tfrac14-r.
\]
Choose one root \(t_c\) of
\(27t^2+(4-18r)t+r^2(4r-1)=0\), its selected height
\(q=t-t_c\), its branch marking, and any prescribed
lattice-basis fan. Put \(q_\infty=t^{-1}\) at infinity.
Use either full cap progression
\[
 (a,b;m)=(2,3;3l),\quad l\in\mathbb Z_{\ge1},
 \qquad (a,b;m)=(6,1;3l+2),\quad l\in\mathbb Z_{\ge0}.
\]
Use the point line \(M_a=\mathcal O([aG]-[O])\), suspension
by \(-bG\), either norm \(n=\pm1\), the prescribed finite
character \(\zeta_m^d\), \(d\in\mathbb Z/m\), and the
complete annular reference of \cref{night:P3K.96}, transported
to this source by \cref{night:P3K.109}, proof
part~\ref{iv:endpoint:part:source}. The scalar remains nonzero
in the common strict contraction range. On its parameter cover use
\[
 \lambda_\theta=e^{2\pi i\theta}\lambda_*,\qquad
 R_\theta=e^{2\pi i\theta/m}R_*,\qquad R_*^m=\lambda_*,
\]
with the full annular reference in \eqref{iv:k110:eq:SEF.3} below.

Every holomorphic endpoint has equal original scalar values at its
two ends, hence has integral scalar winding \(J\). The complete
groups of possible windings are
\[
 \begin{array}{c|c}
 (a,b;m)&\text{scalar winding group}\\\hline
 (2,3;3l)&l\mathbb Z\\
 (6,1;3l+2)&m\mathbb Z.
 \end{array}
\]
All these endpoints have linear part \(+I\) on the ordinary
torus fibres. For a fixed winding in this marked scalar family, two endpoint
identifications differ by a unique physical scalar. This is the
connected \(\mathbb C^*\) action of \cref{night:P3K.109}.

For the good \(M_2\) cap, let
\[
 f_2(p)=\frac{y-t-x/2}{x-s},\qquad
 B_{2,1}(p)=f_2(p)f_2(p-G),\qquad U_G=B_{2,1}^{-1},
\]
where the inverse evaluates its coefficient at the translated
source point. Put \(S=tU_G\). On its genuine good root retain
the full map \(U_G=z^{2l}U'_G\). The primitive
positive winding \(J=l\) has the following forward endpoint:
\[
 E_R^{\rm ord}=(R^{-l}S)^n,\qquad
 E_R^{\rm cap}=(R^{-l}U'_G)^n.
\]
For norm \(n=-1\), use the inverse source/line arrow.
Their three chronological composites at
\(R,\zeta_3R,\zeta_3^2R\) are exactly
\[
 E_2^{\rm ord}E_1^{\rm ord}E_0^{\rm ord}
       =q^nB_\lambda^{-n},\qquad
 E_2^{\rm cap}E_1^{\rm cap}E_0^{\rm cap}
       =h^nB_\lambda^{-n},\quad h=q_\infty q.
\]
The quotient projections by \(\langle B_\lambda\rangle\)
therefore carry these products to the canonical forward closing
\(q^n\) on the ordinary piece and \(h^n\) on the cap. For the reduced \(M_6\) cap the primitive winding
\(J=m\) is precisely that canonical forward closing. Negative
windings use the chronological inverses. The proof gives the source, Cartier, root, character, fan and
annular maps of these endpoints. Their physical returns use the
inverse endpoint.
\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The scalar family and its full annular reference.}\phantomsection\label{iv:k110:part:reference}

Retain the source locus \eqref{iv:endpoint:eq:EF-3}, the chosen original selected I1 at \(t_c\),
the height \(q=t-t_c\), point line \(M_a=\mathcal O([aG]-[O])\),
all fan labels, and the complete reference of \cref{night:P3K.96}.
The construction in paragraphs~\hyperref[iv:k110:part:finite]{\emph{The finite-source map \(S=tU_G\)}} through \hyperref[iv:k110:part:endpoint]{\emph{The primitive endpoint and its threefold norm}}
first treats the good branch
\begin{equation}
 (a,b;m)=(2,3;3l),\quad l\ge1,\qquad n=\pm1,\quad d\in\mathbb Z/m.
 \label{iv:k110:eq:SEF.1}
\end{equation}
The scalar and annular formulas \eqref{iv:k110:eq:SEF.2}--\eqref{iv:k110:eq:SEF.5} hold for either cap
progression: the full source/line norm and reference maps of
\cref{night:P3K.96} have the same equations for both values of
\((a,b)\). The source variable is \(t\), and \(R\) denotes the scalar root. Let \(\lambda_*=R_*^m\ne0\) be
the fixed small original scalar at the reference. On the parameter cover of the strict scalar domain set
\begin{equation}
 \lambda_\theta=e^{2\pi i\theta}\lambda_*,\quad
 R_\theta=e^{2\pi i\theta/m}R_*,\quad
 B_\theta=e^{2\pi i\theta}B_*,\quad
 A_\theta=e^{2\pi i n\theta/m}A_* .
 \label{iv:k110:eq:SEF.2}
\end{equation}
These are the complete source/line operators, with
\(A_\theta^m=B_\theta^n\) and the prescribed finite character \(d\).

Use the reference sectors of \eqref{iv:endpoint:eq:EF-36}--\eqref{iv:endpoint:eq:EF-38}, with
\(s_\alpha=\log_\alpha q_\infty/(2\pi i)\). On their labelled
suspension lifts let \(J_\alpha\) be the retained integer representative;
on an overlap \(J_\beta-J_\alpha=j_{\alpha\beta}\) is exactly its
reference suspension reindex. The whole scalar family is
\begin{equation}
 \Phi_{\theta,\alpha}
 =e^{2\pi i n\theta s_\alpha/m}\,
 B_\theta^{J_\alpha}
       \bigl(B_*^{-J_\alpha}\Phi_{*,\alpha}\bigr).
 \label{iv:k110:eq:SEF.3}
\end{equation}
This varies the complete general-order annular comparison
\eqref{iv:k96:eq:EX.17}--\eqref{iv:k96:eq:EX.19}, with its
fixed integer cochains. It is a formula on the labelled reference groupoid:
the integer is retained when changing a sector or a suspension label.
Its source and line period columns \(\Pi,\Lambda\) are the full original functions. Substitution in \eqref{iv:endpoint:eq:EF-38} gives
\begin{equation}
 \Phi_{\theta,\beta}
  =A_\theta^{\,k}B_\theta^{j_{\alpha\beta}}\Phi_{\theta,\alpha},
 \qquad
 \Phi_{\theta,\alpha}B_\theta=B_\theta\Phi_{\theta,\alpha}.
 \label{iv:k110:eq:SEF.4}
\end{equation}
Here \(s_\beta=s_\alpha+k\); the source part of \(A_\theta\) and every
reference column are unchanged. The extra factors on the two sides
are respectively \(e^{2\pi i n\theta k/m}\) and
\(e^{2\pi i\theta j_{\alpha\beta}}\), exactly as \eqref{iv:k110:eq:SEF.2}--\eqref{iv:k110:eq:SEF.3} specify.
The inverse maps use the reciprocal entire factors and the same
integer labels. At an integral scalar winding \(J\),
\begin{equation}
 B_{\theta+J}=B_\theta,\qquad
 \Phi_{\theta+J,\alpha}
       =q_\infty^{\,nJ/m}\Phi_{\theta,\alpha}
       =z^{nJ}\Phi_{\theta,\alpha}.
 \label{iv:k110:eq:SEF.5}
\end{equation}
The last equality is in the \(m\)-root coordinate, with its
chosen sector branch. The reference suspension factor is \(e^{2\pi iJJ_\alpha}=1\).

\paragraph{The finite-source map \(S=tU_G\).}\phantomsection\label{iv:k110:part:finite}

Keep the rational point-to-tensor map \(\iota=f_2^{-1}:M_2\to M_1^{\otimes2}\), where
\begin{equation}
 f_2(p)=\frac{y-t-x/2}{x-s},\quad s=\tfrac14-r,\qquad
 B_{2,1}(p)=f_2(p)f_2(p-G),\qquad U_G=B_{2,1}^{-1}.
 \label{iv:k110:eq:SEF.6}
\end{equation}
Thus
\begin{equation}
 U_G(p,v_M)=\bigl(p+G,B_{2,1}(p+G)^{-1}v_M\bigr),\qquad
                         S=tU_G.
 \label{iv:k110:eq:SEF.7}
\end{equation}
This retains the target source argument of the inverse.
The generic divisor identity is exactly the one for the two point-line
modules; all numerator and denominator section generators remain
through their intersections.

There is a direct full I2 check. Put
\begin{equation}
 u=w-1,\quad v=w+\omega,\quad x=s+uv,\quad
 t=x\omega/2,\quad y=x(u+v)/2.
 \label{iv:k110:eq:SEF.8}
\end{equation}
The exact inverse chord has
\(x(p-G)=v\omega,\ y(p-G)=t-(v-1/2)v\omega\). It gives, before taking a limit,
\begin{equation}
                    \frac{B_{2,1}(p)}t=\frac{2v}{s-v\omega}.
 \label{iv:k110:eq:SEF.9}
\end{equation}
Its generic identity-component coefficient is \(2w/s\ne0\).
On the other component \(f_2=t(\beta-1-\alpha/2)/(-s+t\alpha)\);
the source map exchanges the two components. Thus \(B_{2,1}\)
has order one on both. The section \(2G\) lies on the identity
component, so the point line has zero degree on both components.
After division by \(t\) the full Hom divisor is zero. On the smooth
resolved source the map and its reciprocal therefore extend
through both components and their intersection, in the prescribed
point/O modules. At every other finite fibre the same Hom map has
zero vertical order; all horizontal factors cancel in these modules.
Consequently \(S\) is an invertible source/line map over the
entire finite base.

At the selected I1 the source displacement is \(+G\). In the point-theta coordinates its full line coefficient is
\begin{equation}
 C_S(t)=
 t\,B_{2,1}(p+G)^{-1}
       \frac{f_{P^2}(PZ;Q)}{f_{P^2}(Z;Q)}.
 \label{iv:k110:eq:SEF.10}
\end{equation}
Both the function and its reciprocal extend at the selected height.
The ratio with the constant-factor translation lift is an everywhere
nonzero function on the compact elliptic fibre, hence is constant
there; \eqref{iv:k110:eq:SEF.10} specifies its entire base value. The exact torus map is
\((Z,V)\mapsto(PZ,C_S V)\). Every character
\(Z^iV^jq^k\), with \(i,j,k\in\mathbb Z\), is multiplied by \(P^iC_S^j\), and both factors are
extending nonzero units. This carries the same prescribed fan, all
source periods and both normal collars.

The chronological threefold product is:
\begin{equation}
 B_{2,3}=U_G^{-3},\quad
 B_{\rm sel}=(q/t^3)B_{2,3},\quad
 S^3=t^3U_G^3=q B_{\rm sel}^{-1}.
 \label{iv:k110:eq:SEF.11}
\end{equation}
It uses the full Miller factors at their successive source points.

\paragraph{The good-root Cartier map and its finite square.}\phantomsection\label{iv:k110:part:root}

Use the root and line of \cref{night:P3K.96}:
\begin{equation}
 q_\infty=z^{3l},\quad
 x=z^{-2l}X,\quad y=z^{-3l}Y,\quad t=z^{-3l},\qquad
 Y^2=X^3+r z^{2l}X^2+z^lX+1.
 \label{iv:k110:eq:SEF.12}
\end{equation}
On a chosen punctured sheet, the source substitution in \eqref{iv:k110:eq:SEF.12}
has inverse \(z=t^{-1/(3l)}\), \(X=z^{2l}x\),
\(Y=z^{3l}y\). The point is \(G'=(0,1)\), the point line is \(N_2=\mathcal O([2G']-[O])\),
and
\begin{equation}
 D(z,X,Y)=(\zeta_m z,\zeta_m^{-4l}X,Y),\qquad
 \phi(p)=\frac{Y-1-z^lX/2}{X-sz^{2l}},\qquad
 B'_{2,1}(p)=\phi(p)\phi(p-G').
 \label{iv:k110:eq:SEF.13}
\end{equation}
The full coefficient identities in the rational point frames are
\begin{equation}
 f_2=z^{-l}\phi,\qquad
 B_{2,1}=z^{-2l}B'_{2,1},\qquad
 U_G=z^{2l}U'_G,\quad U'_G=(B'_{2,1})^{-1}.
 \label{iv:k110:eq:SEF.14}
\end{equation}
On the central elliptic curve, \(\phi=(Y-1)/X\),
\(\phi(p-G')=-(Y+1)/X\), and \(B'_{2,1}=-X\) in the
canonical meromorphic point frames. This is a nonzero map of the
Hom line, including the points \(O,G',2G'\); its apparent
zero or pole is exactly their retained Cartier generator. The
generic central order is zero, so the map and reciprocal extend
through the whole smooth root family. This proves that \(U'_G\)
is the invertible lift of \(+G'\). Explicitly, in the rational
point frames its nonzero-vector map and inverse are
\begin{equation}
 \begin{aligned}
 U'_G(p,v)&=(p+G',B'_{2,1}(p+G')^{-1}v),\\
 (U'_G)^{-1}(p,v)&=(p-G',B'_{2,1}(p)v).
 \end{aligned}
 \label{iv:k110:eq:root-line-inverse}
\end{equation}
The Cartier generators just identified extend both arrows through
\(O,G',2G'\).

The root/source point-line comparison retains
\(\beta^*N_2=\pi^*M_2+E_P-E_O\), with each exceptional coefficient
\(\min(v_w,2l v_z)\), as in \eqref{iv:k96:eq:EX.14}. \eqref{iv:k110:eq:SEF.14} is the equality of
rational coefficient arrows on that common graph, with the original
and translated strict-section generators and their correction
monomials. On
the root side its extension is the Hom map just established; on the
ordinary side it is \eqref{iv:k110:eq:SEF.7}--\eqref{iv:k110:eq:SEF.9}. Thus both graph projections carry this
same dense arrow, with its full point factors and inverse.

The deck character is computed before taking any central value.
The numerator of \(\phi\) has weight zero, its denominator has
weight \(2l\), and
\begin{equation}
 \phi(Dp)=\zeta_m^l\phi(p),\quad
 B'_{2,1}(Dp)=\zeta_m^{2l}B'_{2,1}(p),\quad
                    U'_G D=\zeta_m^{-2l}D U'_G.
 \label{iv:k110:eq:SEF.15}
\end{equation}
These equations are in the canonical point frame; the two Cartier generators supply the same equality in every regular
frame. The finite character \(\zeta_m^d\) is never removed.

The small source division section \(T=[m]^{-1}(3G')\)
and its full normalized line lift \(\widetilde F\) are those of
\eqref{iv:k96:eq:EX.15}--\eqref{iv:k96:eq:EX.16}. Both \(U'_G\) and \(\widetilde F\) have constant
coefficients in a common constant-factor frame of \(N_2\), by the
compact-fibre Hom argument used in \eqref{iv:k110:eq:SEF.10}. Their source
translations commute and their coefficients are retained, so
they commute as maps. The same holds for the analytic
norm root \(\vartheta^{1/m}\). Here \(\vartheta\) is the
full ratio of \(B'_{\rm sel}\) to the \(m\)-th power of the
starting line lift in \eqref{iv:k96:eq:EX.15}--\eqref{iv:k96:eq:EX.16};
it is a nonzero base function with central value four. Its root
is the one fixed by the reference. Consequently,
for \(A_R=R^n\zeta_m^d\widetilde F^{\,n}D\),
\begin{equation}
 (U'_G)^n A_R
       =\zeta_m^{-2ln} A_R(U'_G)^n
       =\zeta_m^{ln} A_R(U'_G)^n .
 \label{iv:k110:eq:SEF.16}
\end{equation}
This is the full finite square, with \(m=3l\) and every line character.

\paragraph{The primitive endpoint and its threefold norm.}\phantomsection\label{iv:k110:part:endpoint}

The positive scalar winding \(J=l\) changes \(R\) to \(\zeta_3R\).
Define the forward parameter endpoint on the two pieces by
\begin{equation}
 E_R^{\rm ord}=(R^{-l}S)^n,\qquad
 E_R^{\rm cap}=(R^{-l}U'_G)^n .
 \label{iv:k110:eq:SEF.17}
\end{equation}
For \(n=-1\) these are the inverse source/line maps, with
their reciprocal factors at the inverse source point. On the
ordinary part the scalar at the two ends is the same, so \eqref{iv:k110:eq:SEF.11}
gives commutation with the entire \(B_\lambda\). On the cap,
\eqref{iv:k110:eq:SEF.16} gives the directed equality
\begin{equation}
                 E_R^{\rm cap} A_R=A_{\zeta_3R}E_R^{\rm cap}.
 \label{iv:k110:eq:SEF.18}
\end{equation}
It retains every character \(d\), the same full small division
section, and the complete order-\(m\) cap generator.

The annular comparison follows from \eqref{iv:k110:eq:SEF.5} and \eqref{iv:k110:eq:SEF.14}:
\begin{equation}
 \begin{split}
 \Phi_{\theta+l}E_R^{\rm ord}\Phi_\theta^{-1}
 &=z^{nl}R^{-ln}t^n z^{2ln}(U'_G)^n\\
 &=R^{-ln}(U'_G)^n=E_R^{\rm cap}.
 \end{split}                                                    \label{iv:k110:eq:SEF.19}
\end{equation}
Here \(t=z^{-3l}\) is the original base function. All \(\Pi,\Lambda\)
columns and the \(B_\theta^{J_\alpha}\) factors in \eqref{iv:k110:eq:SEF.3} occur
before this endpoint equality, where the latter are exactly one.
The source/line inverse satisfies the inverse square. The same
full units multiply the cusp characters in \eqref{iv:k110:eq:SEF.10}. Thus \eqref{iv:k110:eq:SEF.17} is
a holomorphic endpoint of the completed sphere family with its
reference, on every prescribed fan.

The three chronological endpoints use respectively
\(R,\zeta_3R,\zeta_3^2R\). Their constant factors multiply to
\(R^{-3ln}=\lambda^{-n}\), since the extra exponent of \(\zeta_3\)
is \(-3ln\). Therefore
\begin{equation}
 \begin{split}
 E_{\zeta_3^2R}^{\rm ord}
 E_{\zeta_3R}^{\rm ord}E_R^{\rm ord}
   &=\lambda^{-n}S^{3n}
     =q^n B_\lambda^{-n},\\
 E_{\zeta_3^2R}^{\rm cap}
 E_{\zeta_3R}^{\rm cap}E_R^{\rm cap}
   &=\lambda^{-n}(U'_G)^{3n}
     =h^n B_\lambda^{-n},\\
 &\hspace{12mm}h=1-t_cz^m=q_\infty q .
 \end{split}                                                    \label{iv:k110:eq:SEF.20}
\end{equation}
The root equality uses the full
\(B'_{\rm sel}=h B'_{2,3}=h(U'_G)^{-3}\).
Let
\begin{equation}
 \pi_{\rm ord}:M_2^\times\longrightarrow
       M_2^\times/\langle B_\lambda\rangle,\qquad
 \pi_{\rm cap}:N_2^\times\longrightarrow
       N_2^\times/\langle B_\lambda\rangle
 \label{iv:k110:eq:endpoint-quotients}
\end{equation}
be the nonzero-line quotient projections. Since
\(\pi_{\rm ord}B_\lambda^{-n}=\pi_{\rm ord}\) and
\(\pi_{\rm cap}B_\lambda^{-n}=\pi_{\rm cap}\),
\eqref{iv:k110:eq:SEF.20} gives
\begin{equation}
 \begin{aligned}
 \pi_{\rm ord}E_2^{\rm ord}E_1^{\rm ord}E_0^{\rm ord}
       &=q^n\pi_{\rm ord},\\
 \pi_{\rm cap}E_2^{\rm cap}E_1^{\rm cap}E_0^{\rm cap}
       &=h^n\pi_{\rm cap}.
 \end{aligned}
 \label{iv:k110:eq:projected-endpoint-norm}
\end{equation}
The directed finite square \eqref{iv:k110:eq:SEF.18}
descends the second identity through the remaining finite cap
quotient. The fan and annular maps above extend both projected
identities. Thus these products give the canonical forward
closing on the completed family, and the physical return uses
its inverse endpoint.

\paragraph{Scalar equality and the winding restrictions.}\phantomsection\label{iv:k110:part:winding}

Let \(F\) be a holomorphic endpoint of this fixed marked source.
The intrinsic field and critical-triple argument in
\cref{night:P3K.109}, proof part~\ref{iv:endpoint:part:base},
applies to its source and target fibrations: both have the same
source locus, marked critical values and transverse charts. It
gives \(\pi_{\rm target}F=\pi_{\rm source}\).

The scalar family provides the period transport. In the full
point-line frame of \eqref{iv:endpoint:eq:EF-11}, it fixes
\(e_1=(1,0)\), \(e_2=(\tau,ag)\), \(\delta=(0,1)\),
and carries \(\gamma_*=(-bg,\varpi_*)\) to
\(\gamma_\theta=(-bg,\varpi_*+\theta)\).
The reference equations \eqref{iv:k110:eq:SEF.3}--\eqref{iv:k110:eq:SEF.4} carry this transport through the
same source and line period columns. The endpoint's integral
linear map therefore intertwines the full matrices
\eqref{iv:endpoint:eq:EF-18}. The centralizer calculation in
\cref{night:P3K.109}, proof part~\ref{iv:endpoint:part:centralizer},
gives \(\epsilon I+c\delta\psi\),
\(\epsilon\in\{1,-1\}\), \(c\in\mathbb Z\).
The two complex-independent vectors \(e_1,\delta\) make its
complex linear map \(\epsilon I\). Applied to the full
suspension vectors, this gives
\begin{equation}
 \epsilon(\varpi_{\rm target}-\varpi_{\rm source})\in\mathbb Z.
 \label{iv:k110:eq:SEF.21}
\end{equation}
Their difference is the logarithm of the original scalar ratio,
because every source and Cartier factor is the same. Exponentiation
therefore gives equal endpoint scalars. The scalar path has integral
winding \(J\), and the two possible ordinary linear parts are
\(+I\) and \(-I\). The integer in \eqref{iv:k110:eq:SEF.21} remains the chosen
suspension-lift change.

For a \(+I\) endpoint use the rational lift \(U\) of \(+G\)
on the line \(M_a\). On \(M_2\), it is the map \(U_G\)
of \eqref{iv:k110:eq:SEF.7}. On \(M_6\), the full coefficient
\(B_{6,1}\) of \eqref{iv:endpoint:eq:EF-30b} gives
\begin{equation}
 \begin{aligned}
 U(p,v_M)&=(p+G,B_{6,1}(p+G)^{-1}v_M),\\
 U^{-1}(p,v_M)&=(p-G,B_{6,1}(p)v_M).
 \end{aligned}
 \label{iv:k110:eq:reduced-source-lift}
\end{equation}
These are the rational source/line arrows with all their Cartier
generators. The cover/source argument in \cref{night:P3K.109},
proof part~\ref{iv:endpoint:part:scalar}, therefore gives the
ordinary lift \(f(t)U^j\), \(j\in\mathbb Z\), on its own
\(M_a\).
The full root endpoint differs by the scalar \(z^{nJ}\) of \eqref{iv:k110:eq:SEF.5}.
Thus, for an integer \(L\), its exact component and selected orders are
\begin{equation}
 \operatorname{ord}_0f=3j/b,\quad
 \operatorname{ord}_{q=0}f=-L,\quad
 m\operatorname{ord}_\infty f+2mj/b+nJ=0.
 \label{iv:k110:eq:SEF.22}
\end{equation}
There are no other divisors, by the full \eqref{iv:endpoint:eq:EF-30} point-line calculation.
The rational degree equation now gives
\begin{equation}
                 j=bL+\frac{bnJ}{m},\qquad m\mid bJ .
 \label{iv:k110:eq:SEF.23}
\end{equation}
All orders are read in the source/root module frames.
For the good \(M_2\) branch this says \(l\mid J\).
\eqref{iv:k110:eq:SEF.17} constructs \(J=l\) and its chronological powers construct
every such integer. The ratio of two endpoints with the same winding
is an automorphism covered by \cref{night:P3K.109}, proof part~\ref{iv:endpoint:part:scalar}, hence a physical scalar.

For the reduced \(M_6\) progression, the complete root and
Cartier maps \eqref{iv:endpoint:eq:EF-32}--\eqref{iv:endpoint:eq:EF-38}
give the same positive-linear calculation with \(b=1\).
Thus \(m\mid J\) for every \(m=3l+2\), \(l\ge0\).
The full scalar family constructs its forward maps \(q^n\)
on the ordinary quotient and \(h^n\) on the cap, realizing
\(J=m\). The good branch has \(b=3\), so \(l\mid J\),
and \eqref{iv:k110:eq:SEF.17} realizes \(J=l\). Their chronological powers
and inverses realize all these positive-linear windings.

\paragraph{Inversion on the selected fan.}\phantomsection\label{iv:k110:part:selected-inverse}

Use exactly \eqref{iv:endpoint:eq:EF-1}--\eqref{iv:endpoint:eq:EF-4}, either full cap progression, \(m\ge2\),
\(n=\pm1\), the prescribed finite character and reference. A scalar
endpoint has integral scalar winding \(J\), by \eqref{iv:k110:eq:SEF.21}; its ordinary
scalar is the same at both ends. Both completed endpoints therefore
have the identical ordinary and selected pieces. The base map is the
identity by the meromorphic-base and critical-triple proof in \cref{night:P3K.109}, proof part~\ref{iv:endpoint:part:base}.

On the full selected point-theta torus retain
\begin{equation}
 H=(QZ,\alpha V,q),\qquad B_\lambda=(\Theta Z,q\eta V,q),
 \qquad Q=\kappa q,
 \label{iv:k110:eq:NE.1}
\end{equation}
where \(\Theta=P^{-b}\), \(P=e^{2\pi i g}\), in the
same point-theta frame. Thus \(\Theta\) is the full multiplicative
source factor of \((-bg,\varpi)\); \(\kappa,\alpha,\Theta,\eta\)
are extending nonzero functions.
There is a local inversion
\begin{equation}
                  I(Z,V,q)=(Z^{-1},V^{-1},q).
 \label{iv:k110:eq:NE.2}
\end{equation}
It satisfies \(IH=H^{-1}I\) and
\(IB_\lambda=B_\lambda^{-1}I\), with the full coefficient functions,
because it fixes the base coordinate. On the periodic fan of an
integral basis \((u,v)\), negation sends
\begin{equation}
 \operatorname{conv}(p,p+u,p+u+v)
 \longmapsto
 \operatorname{conv}(p',p'+v,p'+u+v),\qquad p'=-p-u-v.
 \label{iv:k110:eq:NE.3}
\end{equation}
It sends the second triangle to the first in the same way. Thus it
carries precisely this same periodic fan.

Here are the complete local coordinate arrows, including the units.
For the standard basis write
\(\Omega=\kappa\Theta\), \(\Xi=\alpha\eta\). In the first vertex
\((\xi,\chi,\upsilon)\), \(q=\xi\chi\upsilon,Z=\chi,V=\upsilon\); in the second vertex
\((\mu,\rho,\sigma)\), \(q=\mu\rho\sigma,Z=\mu\rho,V=\mu\sigma\).
The representative \(H B_\lambda I\) is
\begin{equation}
 (\xi,\chi,\upsilon)\longmapsto(\Omega\Xi\xi,\Xi^{-1}\upsilon,\Omega^{-1}\chi),\qquad
 (\mu,\rho,\sigma)\longmapsto((\Omega\Xi)^{-1}\mu,\Omega\sigma,\Xi\rho).
 \label{iv:k110:eq:NE.4}
\end{equation}
Both products are exactly \(q\). Substitution gives
\(Z'=\Omega q/Z,V'=\Xi q/V\), and the two arrows are inverses.
All coefficients are evaluated at this unchanged \(q\). For a
general prescribed basis, apply its full integral torus character
change and its period basis; the two period valuations are
again \((1,0),(0,1)\), with their complete unit multipliers. \eqref{iv:k110:eq:NE.4}
then uses their full products \(\Omega,\Xi\). This proves the analytic
extension of \eqref{iv:k110:eq:NE.2} on the selected quotient and all its charts.

\paragraph{The single-valued lift over the ordinary source.}\phantomsection\label{iv:k110:part:ordinary-lift}

Let \(F\) be an endpoint with fibre linear part \(-I\). On every
ordinary smooth fibre it takes the primitive suspension homomorphism
\(\psi\) to \(-\psi\), so it lifts locally to the genuine nonzero-line
cover. Any two local lifts differ by a power of \(B_\lambda\), and each lift satisfies
\begin{equation}
                   \widetilde F B_\lambda
                        =B_\lambda^{-1}\widetilde F.
 \label{iv:k110:eq:NE.5}
\end{equation}
At each ordinary singular source fibre these covers are the nonzero Cartier-line covers of the resolved source. On its small
original base disc, restrict the Cartier line to the O-section
and choose a nonzero holomorphic line vector there. When the point
section meets O, use its retained numerator and denominator module
frames; their Cartier-unit transition gives that same nonzero
vector through the intersection. The resulting source/line section
is a disc in the quotient and kills the base meridian. Every loop can
be moved off the central fibre; after subtracting the loop on this
section it is a generic fibre loop, with exactly the vanishing-cycle relations. Those vanishing cycles lie in the kernel
of \(\psi\). Thus the cover class is determined by the generic fibre
and is sent to \(-\psi\). The covering criterion, followed by the
local biholomorphic inverse, extends the lift there; the full
numerator and denominator Cartier modules remain present.

At the selected puncture compose \(F\) with the explicitly extended
\eqref{iv:k110:eq:NE.2} map. The composition has linear part \(+I\). Evaluate it on
a toric section over the \(q\)-disc. A lift of its image
near the central point lies in a vertex chart, where the three
coordinate orders are nonnegative and sum to one because their
product is exactly \(q\). The source and line torus characters
therefore have finite integral orders. The period powers
\(H^rB_\lambda^k\) remove these orders, with all units retained.
The coordinate arrow and its inverse are then
\begin{equation}
 (Z,V,q)\longmapsto(K(q)Z,C_0(q)V,q),\qquad
 (Z,V,q)\longmapsto(K(q)^{-1}Z,C_0(q)^{-1}V,q),
 \label{iv:k110:eq:NE.6}
\end{equation}
for the extending units obtained by this evaluation. This is
the local \eqref{iv:endpoint:eq:EF-24}--\eqref{iv:endpoint:eq:EF-25} calculation, now applied to \(FI\). It supplies
a single-valued lift on the entire punctured selected disc, with the extending unit maps just displayed. Compose that lift with
\eqref{iv:k110:eq:NE.2} and the retained integral period power to obtain a
single-valued negative lift of \(F\) there.

The local lift torsor over the finite base minus the selected point
has constant deck group \(\mathbb Z\langle B_\lambda\rangle\).
The ordinary singular discs just treated add no puncture to this
torsor. The fundamental group of the remaining base
\(\mathbb C_t\setminus\{t_c\}\) is generated by the selected
meridian. Its lift monodromy is zero by \eqref{iv:k110:eq:NE.6}. Choose a lift at one
ordinary point and continue it; \eqref{iv:k110:eq:NE.5} and this zero monodromy give
one single-valued holomorphic map \(\widetilde F_{\rm ord}\) on
the full ordinary nonzero-line cover. In particular it is
single-valued around a large finite \(t\)-circle. This construction carries every constant integer used to join
the local lifts.

\paragraph{The root lift and the full annular obstruction.}\phantomsection\label{iv:k110:part:annular}

Take the normalized fibre product with \(z^m=q_\infty\).
The kernel of the full finite generator is
\(\langle A_\lambda^m\rangle=\langle B_\lambda\rangle\),
because \(A_\lambda^m=B_\lambda^n\) and \(n=\pm1\).
Write \(W=N_a^\times/\langle B_\lambda\rangle\) and
\(X_{\rm cap}=N_a^\times/\langle A_\lambda\rangle\).
The map to the fibre product is
\begin{equation}
 \jmath:W\longrightarrow
  \operatorname{Norm}\{(x,z)\in X_{\rm cap}\times\mathbb C:q_\infty(x)=z^m\},
 \qquad [u]_{B_\lambda}\longmapsto([u]_{A_\lambda},z(u)).
 \label{iv:k110:eq:root-pullback}
\end{equation}
On the punctured disc, choose a cap lift \(u\) with
\(z(u)=\zeta_m^j z\); its inverse is
\(([u]_{A_\lambda},z)\mapsto[A_\lambda^{-j}u]_{B_\lambda}\).
Changing the cap lift changes this representative by a power
of \(B_\lambda\). The map is finite and is an isomorphism
there. Since \(W\) is normal, it identifies the normalization
on the full disc. These are the source and line quotients of
\eqref{iv:endpoint:eq:EF-32}--\eqref{iv:endpoint:eq:EF-38}.
The endpoint acts on this fibre product by its cap map and the
identity on \(z\); \(\jmath\) carries that map and its inverse
to the canonical base-fixing lift on \(W\).

The primitive class \(\psi\) on this root quotient is determined
by its restriction to a generic fibre. To see this with the source and line, the zero section of the resolved root has a
nonzero holomorphic line vector on the whole small \(z\)-disc.
At the point/O intersection use precisely the Cartier frame
\(e=\sigma_a/[(\tau-\tau(aG'))/\tau]\); off that intersection
use the retained single-divisor frame. Their transition is the
Cartier unit. The pullback line on the disc has these
holomorphic nonzero frames, giving a source/line section of \(W\).
Any loop in \(W\) can be moved off the central fibre; its projected
base loop is killed by this section. The remaining loop is a
generic fibre loop, with the vanishing-cycle relations.
Consequently the endpoint takes the global cover class to
\(-\psi\). It lifts to a single-valued holomorphic
\(\widetilde F_{\rm cap}:N_{a,\rm source}^\times\to
N_{a,\rm target}^\times\), fixing \(z\) and obeying \eqref{iv:k110:eq:NE.5}.

Compare the single-valued root lift with the full finite
generators. The two lifts of this square differ by an integer
suspension deck:
\begin{equation}
 \widetilde F_{\rm cap} A_{\rm source}=B_\lambda^\Delta A_{\rm target}\widetilde F_{\rm cap}.
 \label{iv:k110:eq:SEF.24}
\end{equation}
Iteration \(m\) times, retaining both norms
\(A_{\rm source}^m=A_{\rm target}^m=B_\lambda^n\), gives
\begin{equation}
 B_\lambda^{-n}\widetilde F_{\rm cap}=B_\lambda^{m\Delta+n}\widetilde F_{\rm cap},\qquad m\Delta=-2n.
 \label{iv:k110:eq:SEF.25}
\end{equation}
Strict contraction makes \(B_\lambda\) infinite order, so
the equality is the integer equation \(m\Delta=-2n\).
For \(m\ge3\) and \(n=\pm1\), it has no integer solution.
For the quadratic reduced cap \(m=2\), it gives
\(\Delta=-n\). The complete annular square supplies the further obstruction
below.

Carry the entire reference, with its finite character and all suspension integers.
Follow one positive original \(q_\infty\)-circle through all
reference sectors in \eqref{iv:endpoint:eq:EF-38}. Its complete arrow is
\begin{equation}
                     A_\lambda B_\lambda^\nu,
                     \qquad \nu\in\mathbb Z.
 \label{iv:k110:eq:NE.7}
\end{equation}
Here \(\nu\) is the sum of the carried suspension integers
along that path. Every analytic source/line factor is already in
the displayed \(A_\lambda,B_\lambda\), and the full period columns
are their identities in the nonzero-line cover. The integer \(\nu\) is unrestricted. The commuting-square equations
\eqref{iv:endpoint:eq:EF-38} make its \(m\)-fold chronological product exactly
\begin{equation}
 (A_\lambda B_\lambda^\nu)^m
       =B_\lambda^{\Gamma},\qquad \Gamma=n+m\nu.
 \label{iv:k110:eq:NE.8}
\end{equation}
This is one positive \(z\)-circle. The scalar endpoint family
\eqref{iv:k110:eq:SEF.3} retains the same integer \(\nu\) at both ends. At integral
winding \(J\), its extra full comparison is \(z^{nJ}\), which
is single-valued on this root circle. Its finite generator has the
same norm \(B_\lambda^n\), including the prescribed character.
Thus the source and target annular arrows both have precisely the
monodromy \eqref{iv:k110:eq:NE.8}.

Choose the constant suspension deck so that, at one point of the
root annulus, the two endpoint lifts satisfy
\begin{equation}
 \widetilde F_{\rm cap}
     =\Phi_{\rm target}\widetilde F_{\rm ord}
                         \Phi_{\rm source}^{-1}.
 \label{iv:k110:eq:NE.9}
\end{equation}
The equality holds throughout the connected cut annulus. On
continuing once around the positive \(z\)-circle, its right side
becomes, by \eqref{iv:k110:eq:NE.5} and \eqref{iv:k110:eq:NE.8},
\begin{equation}
 B_\lambda^\Gamma\widetilde F_{\rm cap}B_\lambda^{-\Gamma}
                  =B_\lambda^{2\Gamma}\widetilde F_{\rm cap}.
 \label{iv:k110:eq:NE.10}
\end{equation}
The root lift in \eqref{iv:k110:eq:NE.9} and the ordinary lift constructed in
paragraph~\hyperref[iv:k110:part:ordinary-lift]{\emph{The single-valued lift over the ordinary source}} are single-valued by their proved covering extensions. Hence
\(B_\lambda^{2\Gamma}=1\). Strict contraction gives its infinite
order, so \(\Gamma=0\). But \(\Gamma=n+m\nu\), \(m\ge2\) and
\(n=\pm1\); no integer \(\nu\) satisfies this equation.
This proves that a negative scalar endpoint does not exist on
the stated generic source with either full cap progression,
including the quadratic reduced cap.

\paragraph{The complete winding classification.}\phantomsection\label{iv:k110:part:classification}

The positive winding calculation \eqref{iv:k110:eq:SEF.22}--\eqref{iv:k110:eq:SEF.23} and the constructed
good-root endpoint \eqref{iv:k110:eq:SEF.17} now give all fixed-source holomorphic
scalar endpoints in this explicit generic source locus:
\begin{equation}
 \begin{array}{c|c|c}
 (a,b;m)&\text{scalar winding group}&\text{primitive forward endpoint}\\
 (2,3;3l),\ l\ge1&l\mathbb Z&(R^{-l}tU_G)^n\text{ on the ordinary piece}\\
 (6,1;3l+2),\ l\ge0&m\mathbb Z&q^n\text{ on the ordinary quotient}.
 \end{array}
 \label{iv:k110:eq:NE.11}
\end{equation}
The first cap arrow is \((R^{-l}U'_G)^n\), and its threefold
composite is the full cover identity \eqref{iv:k110:eq:SEF.20}, whose quotient
is \eqref{iv:k110:eq:projected-endpoint-norm}.
The second cap arrow is \(h^n\) from the full original scalar
family. The ratio of any two endpoints with the same winding is
the physical scalar action proved in \cref{night:P3K.109}, carried through every
source, root, fan and reference chart. These are the endpoint maps of the fixed marked source;
their physical returns use the inverse endpoint.

The fixed-source endpoint construction of \cref{night:P3K.109} supplies the
source identification used in this winding classification. The point-line
extensions, full annular reference restoration, finite characters and
single-valued lifts retain both signs and the unrestricted annular
integer $\nu$.

\end{proof}

\subsection{Elliptic quotients and endpoints on the noncollision E6 locus}
\begin{theorem}[Elliptic quotients and scalar endpoints]\hypertarget{tag-02TK}{}\label{night:P3K.113}
\StatementRecord{night:P3K.113}{proved}{02TK}{\SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.109}, \SeriesRef{night:P3K.110}}
Let the marked source be
\begin{equation}
\begin{gathered}
 E_r:\quad y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\tfrac14-r,\\
 r\in\mathcal V=\mathbb C\setminus\{0,\tfrac14,\tfrac13\}
       =\{r:r(4r-1)(3r-1)\ne0\}.
\end{gathered}
\label{iv:k113:eq:source}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.1}
\label{iv:k113:eq:EBR.1}
\label{iv:k113:eq:EBP.1}\endgroup
\end{equation}
Choose either simple root \(t_c\) of
\(27t^2+(4-18r)t+r^2(4r-1)=0\), with its original selected
height \(q=t-t_c\), branch marking and prescribed lattice-basis
fan. Use the genuine point line \(M_a=\mathcal O([aG]-[O])\),
translation by \(-bG\), and either full cap progression
\[
 (a,b;m)=(2,3;3l),\quad l\ge1,
 \qquad (a,b;m)=(6,1;3l+2),\quad l\ge0.
\]
Fix either primitive norm \(n=\pm1\), every prescribed finite
character \(\zeta_m^d\), the full annular reference of \cref{night:P3K.96},
the ordinary attachments at the other finite fibres, and a fixed
nonzero scalar in the strict contraction range. Let \(X\) be the
resulting completed complex threefold.

Every holomorphic isomorphism between two completed scalar endpoints
of this fixed marked source preserves the original base pointwise.
On each regular fibre its lift carries the actual cyclic cover
\(M_a^\times\) and its physical fibres to the corresponding
target cover and physical fibres. The induced source map is a
degree-one affine holomorphic isomorphism of the original elliptic
fibres, with the affine inverse and integral kernel map given below.

Multiplication on the genuine point line, carried through all root,
reference and fan charts, gives the exact group isomorphism
\[
 \mathbb C^*_{\rm physical}
       \xrightarrow{\ \cong\ }\operatorname{Aut}_{\rm hol}(X).
\]
Every such automorphism is isotopic to the identity through this
physical action. The ratio of two endpoint identifications at the
same scalar winding is exactly a physical scalar, acting through the
completed isotopy and its inverse.

On the scalar cover write
\[
 \lambda_\theta=e^{2\pi i\theta}\lambda_*,\qquad
 R_\theta=e^{2\pi i\theta/m}R_*,\qquad R_*^m=\lambda_*.
\]
With the full annular reference restoration of \cref{night:P3K.110}, every holomorphic endpoint
has equal original scalars at its two ends and integral winding
\(J\). All endpoint linear parts on the ordinary torus are \(+I\).
The complete groups of possible windings are
\[
 \begin{array}{c|c}
 (a,b;m)&\text{scalar winding group}\\\hline
 (2,3;3l)&l\mathbb Z\\
 (6,1;3l+2)&m\mathbb Z.
 \end{array}
\]
For \(M_2\), the source lift is
\[
 f_2(p)=\frac{y-t-x/2}{x-s},\qquad
 B_{2,1}(p)=f_2(p)f_2(p-G),\qquad U_G=B_{2,1}^{-1},\qquad S=tU_G.
\]
The inverse coefficient is evaluated at the translated source point.
The source map $\alpha_l$ of \eqref{iv:k113:eq:source-root} induces
$\alpha_l^*U_G=z^{2l}U'_G$ on the good root. The primitive forward endpoint
at \(J=l\) is
\[
 E_R^{\rm ord}=(R^{-l}S)^n,\qquad
 E_R^{\rm cap}=(R^{-l}U'_G)^n.
\]
Their three chronological composites, at
\(R,\zeta_3R,\zeta_3^2R\), are exactly
\[
 E_2^{\rm ord}E_1^{\rm ord}E_0^{\rm ord}=q^nB_\lambda^{-n},
 \qquad
 E_2^{\rm cap}E_1^{\rm cap}E_0^{\rm cap}=h^nB_\lambda^{-n},
 \quad h=q_\infty q=1-t_cz^m.
\]
For \(M_6\) the primitive winding \(J=m\) is the canonical forward
\(q^n/h^n\) quotient closing. Negative windings use the exact
chronological inverses. These endpoint maps use the specified source and Cartier arrows,
norm, finite character and full annular multiplier. The physical
return is the inverse endpoint.
\end{theorem}
\begin{proof}
\begin{enumerate}[label=\textup{\arabic*.},ref=\arabic*,leftmargin=*]
\item\label{iv:k113:part:source} \textit{The marked source, topology and intrinsic field.}

Put \(F_r(t)=27t^2+(4-18r)t+r^2(4r-1)\). The selected-node cover is
\begin{equation}
r=(1-w^2)/3,\qquad t_c=(w-1)^2(2w+1)/27,
 \qquad
 w=\frac{54t_c-18r+4}{4(1-3r)}.
\label{iv:k113:eq:marked-cover}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.2}
\label{iv:k113:eq:EBR.3}
\label{iv:k113:eq:EBP.2}\endgroup
\end{equation}
Direct substitution gives both inverse composites, using \(F_r(t_c)=0\)
for the second. The excluded product pulls back to
\begin{equation}
-\frac{w^2(w^2-1)(4w^2-1)}9.
\label{iv:k113:eq:excluded-product}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.3}\endgroup
\end{equation}
Thus the parameter cover is the plane with precisely
\(0,\pm1,\pm\tfrac12\) removed. Its polygonal paths, detoured in
disjoint discs around these five points, join the concrete \eqref{iv:endpoint:eq:EF-5} source
to either marked branch of every object in \eqref{iv:k113:eq:source}. The involution
\(w\mapsto-w\) gives the other root of the same quadratic; their sum
and product are the exact coefficients of \(F_r\).

Along a compact such path, the two selected candidates are distinct and
nonzero, since the discriminant is \(16(1-3r)^3\) and the constant
coefficient is \(r^2(4r-1)\). Analytic Morse charts keep the actual
height \(q=t-t_c\). The I2 charts use the unit \(s\). At infinity the
good cubic source root is literally
\begin{equation}
q_\infty=z^3,\qquad x=z^{-2}X,
 \quad y=z^{-3}Y,\qquad
 Y^2=X^3+rz^2X^2+zX+1.
\label{iv:k113:eq:cubic-root}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.4}
\label{iv:k113:eq:EBP.4}\endgroup
\end{equation}
The higher roots are the maps \eqref{iv:endpoint:eq:EF-32}--\eqref{iv:endpoint:eq:EF-38},
with their source substitutions in proof part~\ref{iv:k113:part:roots}.
Their characters and reference integers are continued as part of those
maps. Transport the prescribed terminal fan backwards to the starting
object and then use these actual cone and period identifications.

A common smaller scalar gives strict contraction on a finite collection
of compact norm shells covering the path. In each source/root/fan chart,
lift the path vector field; on common boundary charts use the displayed
gluing derivative to identify the lifts. A partition of unity on the
compact glued family preserves the projection of the field to the path
tangent. Its flow and reverse flow identify the completed endpoint
fibres. This flow is the smooth comparison with the integral topology maps
of \cref{night:P3F.35,night:P3F.46}. Radial scalar transport uses the same
full cap and reference square. Hence the resulting completed spaces
have the sphere cohomology, including \(H^2=H^4=0\), throughout
\eqref{iv:k113:eq:source}. The argument carries each prescribed discrete marking from the
corresponding initial object.

Let $\pi:X\to\mathbb P^1_t$ be the constructed base map. The regular
fibres are compact connected complex two-tori, and the preceding flow
gives $H^2(X;\mathbb Z)=0$. On a regular fibre their flat K\"ahler form
gives the divisor pairing \eqref{iv:endpoint:eq:EF-7}. At a generic smooth
point of every special component the transverse coordinate is
$u\mapsto u^e=t-t_0$, after taking the extending root of its nonzero unit.
These verify the hypotheses of the meromorphic-descent argument in
\cref{night:P3K.79}, proof paragraph~\hyperref[iv:k79:part:1]{\emph{The intrinsic base and its marked values}}. Its divisor and Laurent
arguments, through \eqref{iv:k79:eq:field-pullback}, give the specific map
\[
 \pi^*:\mathbb C(t)\xrightarrow{\ \cong\ }\mathbb C(X),
 \qquad f\longmapsto f\circ\pi.
\]
An endpoint and its inverse therefore induce inverse automorphisms of
this rational function field and give
$\pi_{\rm target}F=h\pi_{\rm source}$ for a M\"obius map $h$.
Differentiating this equation and its inverse carries the regular locus
onto the regular locus. The original base will be fixed by the elliptic
quotient and invariant in parts~\ref{iv:k113:part:quotient}--\ref{iv:k113:part:base}.

\Needspace{6\baselineskip}
\item\label{iv:k113:part:invariants} \textit{The period module and its two primitive invariants.}

On a simply connected regular-base chart, choose the oriented elliptic
periods $(1,\tau)$ and the normalized Abel lift $g$ of $G$. Put
$Q=e^{2\pi i\tau}$, $P=e^{2\pi ig}$, $Z=e^{2\pi iz}$ and
$V_{\rm pt}=e^{2\pi iw}$, and write $p(z)$ for the elliptic quotient map.
In these point-theta coordinates, write
\begin{equation}
\gamma=(-bg,\varpi),\quad e_1=(1,0),\quad e_2=(\tau,ag),
 \quad\delta=(0,1),\qquad V_{\rm pt}=f_{P^a}(Z)v_M.
\label{iv:k113:eq:periods}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.2}
\label{iv:k113:eq:EBP.5}\endgroup
\end{equation}
The full constant relating this coefficient to the tensor coefficient,
the two Cartier generators and their inverse maps are \eqref{iv:endpoint:eq:EF-10}--\eqref{iv:endpoint:eq:EF-17}.
Here $\varpi$ is the logarithm of the entire suspension coefficient,
exactly as in \eqref{iv:endpoint:eq:EF-11}. It retains the scalar, original selected height, Miller
function and point/O factors.

The monodromy, with \(\mathsf J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\), is
\begin{equation}
M_\alpha=\begin{pmatrix}
 1&0&0\\ bv_\alpha&A_\alpha&0\\
 c_\alpha&a v_\alpha^t\mathsf J A_\alpha&1
 \end{pmatrix}.
\label{iv:k113:eq:monodromy}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.5}
\label{iv:k113:eq:EBP.6}\endgroup
\end{equation}
Multiplication gives the full central term
\(c_{\alpha\beta}=c_\alpha+c_\beta+
abv_\alpha^t\mathsf J A_\alpha v_\beta\), as well as
\(v_{\alpha\beta}=v_\alpha+A_\alpha v_\beta\). These are the block multiplication identities, with the central
coefficients $c_\alpha,c_\beta$ unchanged.

The Abel class is nonzero on the stated source locus. A rational
coboundary, after clearing denominators and multiplying by six, gives
a single-valued Lie logarithm of an integer multiple of \(G\) lying in
every identity component. At the finite multiplicative fibres the local
Tate coordinate is an extending nonzero unit. The difference between
its logarithm and the global logarithm is an invariant annular period,
which extends in the same Lie frame. At infinity the actual chords give
\begin{equation}
x(3G)=4t^2/s^2+2t/s,\qquad
 y(3G)=8t^3/s^3+6t^2/s^2+t/s-t.
\label{iv:k113:eq:triple-section}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.7}\endgroup
\end{equation}
On \eqref{iv:k113:eq:cubic-root} the formal parameter has leading term \(-sz^2/2\).
The original minimal differential is \(z^{-2}\omega_{\rm good}\),
whereas the affine differential is \(z\omega_{\rm good}\).
Dividing that root logarithm by \(z^2\) gives the extending original
Lie coefficient. The infinity elliptic monodromy has polynomial
\(x^2+x+1\), so it supplies no invariant-period ambiguity there.

The full Lie coefficient transition is
\(u_0(q_\infty)=q_\infty^{-1}u_t(q_\infty^{-1})\). Its global
holomorphic section is zero, because the entire function \(u_t\)
decays at infinity. But the actual original central point has
\((x_0,y_0)=(4/s^2,8/s^3)\), so its additive coordinate
\(-x_0/y_0=-s/2\) and all its nonzero integer multiples are nonzero.
The differential identity on \((x_0,y_0)=(u^2,u^3)\) is
\(dx_0/(2y_0)=d(-1/u)\). This proves the nonzero rational Abel class
for every parameter in \eqref{iv:k113:eq:source}, using only \(s\ne0\) and the retained
fibre types.

An invariant vector with first coefficient \(z\) satisfies
\((A_\alpha-I)u=-bzv_\alpha\). The nonzero Abel class gives
\(z=0\); the infinity matrix gives \(u=0\). Its last coefficient
is free. For the dual equation write the middle row as \(w^t\mathsf J\).
The exact identity
\begin{equation}
w^t\mathsf J(A-I)=(w-Aw)^t\mathsf J A
\label{iv:k113:eq:dual-equation}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.8}\endgroup
\end{equation}
turns the dual invariant equation into the same Abel coboundary
equation. Its final coefficient is zero and its middle row is zero.
Consequently the full integral invariant groups are precisely
\begin{equation}
\Lambda^{\pi_1}=\mathbb Z\delta,
 \qquad (\Lambda^*)^{\pi_1}=\mathbb Z\psi,
 \qquad\psi(\gamma)=1,
 \quad\psi(e_1)=\psi(e_2)=\psi(\delta)=0.
\label{iv:k113:eq:invariants}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.3}
\label{iv:k113:eq:EBR.6}
\label{iv:k113:eq:EBP.9}\endgroup
\end{equation}
The displayed basis proves primitivity, and the equations include the
full central cochain.
An endpoint covering \(h\) intertwines this local system with its
pullback. It carries these intrinsic invariant groups bijectively,
so it sends \(\delta\) and \(\psi\) to their signed primitive
generators. This applies to the induced base map $h$ before its value is determined.

\item\label{iv:k113:part:quotient} \textit{The cyclic cover and elliptic quotient.}

The subgroup
\begin{equation}
H_t=\ker\psi_t=\langle e_1,e_2,\delta\rangle_{\mathbb Z}
\label{iv:k113:eq:kernel}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.7}\endgroup
\end{equation}
defines the cyclic cover
\begin{equation}
\widetilde T_t=\mathbb C^2/H_t\xrightarrow{\ \cong\ }
                                      M_a^\times|_{E_{r,t}}.
\label{iv:k113:eq:cyclic-cover}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.4}\endgroup
\end{equation}
In the point-theta frames of \eqref{iv:endpoint:eq:EF-10}, its map is
\[
 [z,w]\longmapsto
 \left(p(z),\frac{e^{2\pi iw}}{f_{P^a}(e^{2\pi iz})}\right).
\]
The inverse chooses an Abel lift $z$ of $p$ and
$w=(2\pi i)^{-1}\log(f_{P^a}(e^{2\pi iz})v_M)$, modulo $H_t$.
The periods $e_1$ and $\delta$ fix this expression; for $e_2$,
$f_{P^a}(QZ)=P^af_{P^a}(Z)$ cancels the factor $e^{2\pi iag}$.
Thus both maps descend, and their compositions are the identity.
The reciprocal Cartier-module maps in
\eqref{iv:endpoint:eq:EF-10}--\eqref{iv:endpoint:eq:EF-17}
extend them through the point and zero-section frames.
The endpoint carries $H_t$ bijectively to $H_{h(t)}$.
Lift it to the universal covers. Its derivative is periodic
for the full rank-four lattice; every entry descends to a holomorphic
function on the compact torus and is constant. The lift is affine.
Complex linearity and the primitive physical period give its exact form
\begin{equation}
(z,w)\longmapsto(Az+z_0,Cz+\epsilon w+w_0),\qquad
 \epsilon\in\{1,-1\},\quad A\ne0,
\label{iv:k113:eq:affine}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.5}
\label{iv:k113:eq:EBR.8}
\label{iv:k113:eq:EBP.10}\endgroup
\end{equation}
with inverse
\begin{equation}
(z',w')\longmapsto
 \left((z'-z_0)/A,
 \epsilon\{w'-w_0-C(z'-z_0)/A\}\right).
\label{iv:k113:eq:affine-inverse}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.9}
\label{iv:k113:eq:EBP.11}\endgroup
\end{equation}
In multiplicative point coefficients the full line arrow is
\(V'_{\rm pt}=\exp(2\pi i(Cz+w_0))V_{\rm pt}^{\epsilon}\). Its target and source
Cartier frames are the ones already specified; their constant factors
and integral transitions remain in \(C,w_0\) and the period rows.

Write $\tau=\tau(t)$ and $\tau'=\tau(h(t))$ for the source and
target periods. The affine coefficients are evaluated at this regular
$t$. The map on the kernel lattice is an integral matrix
\begin{equation}
\begin{pmatrix}p&q&0\\r_0&s_0&0\\u&v&\epsilon\end{pmatrix},
 \quad A=p+r_0\tau',\quad A\tau=q+s_0\tau'.
\label{iv:k113:eq:kernel-matrix}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.10}
\label{iv:k113:eq:EBP.12}\endgroup
\end{equation}
It is unimodular. The area identity
\begin{equation}
\operatorname{Im}\bigl(\overline{p+r_0\tau'}(q+s_0\tau')\bigr)
 =(ps_0-qr_0)\operatorname{Im}\tau'
 =|A|^2\operatorname{Im}\tau
\label{iv:k113:eq:area}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.13}\endgroup
\end{equation}
gives $ps_0-qr_0=1$. The quotient period lattices therefore satisfy
\begin{equation}
A\langle1,\tau(t)\rangle_{\mathbb Z}
            =\langle1,\tau(h(t))\rangle_{\mathbb Z}.
\label{iv:k113:eq:elliptic-periods}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.6}
\label{iv:k113:eq:EBR.11}\endgroup
\end{equation}
The maps $[z]\mapsto[Az+z_0]$ and the first coordinate of
\eqref{iv:k113:eq:affine-inverse} are inverse holomorphic isomorphisms
of the original elliptic source fibres. They are obtained through the specified
cyclic-cover and physical-fibre projections. The integers \(u,v\)
and the full central cochain remain in the lifted line arrow.

\item\label{iv:k113:part:base} \textit{The elliptic invariant and the original base.}

The change $X=x+r/3$, with inverse $x=X-r/3$ and with $y,t$
fixed, gives the short cubic coefficients
\begin{equation}
p_{\rm cub}=t-r^2/3,\qquad
 q_{\rm cub}=t^2-rt/3+2r^3/27.
\label{iv:k113:eq:short-cubic}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.12}\endgroup
\end{equation}
Here $q_{\rm cub}$ is a cubic coefficient; the selected height remains
$q=t-t_c$. Substitution in
$1728\,4p_{\rm cub}^3/(4p_{\rm cub}^3+27q_{\rm cub}^2)$ gives
\begin{equation}
c_4=16(r^2-3t),\qquad\Delta=-16t^2F_r(t),\qquad
 j_r(t)=-\frac{256(r^2-3t)^3}{t^2F_r(t)}.
\label{iv:k113:eq:weierstrass}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.7}
\label{iv:k113:eq:EBR.13}
\label{iv:k113:eq:EBP.14}\endgroup
\end{equation}
The source isomorphisms \eqref{iv:k113:eq:affine}--\eqref{iv:k113:eq:area} prove \(j_r\circ h=j_r\).
Its double-pole coefficient at zero is
\begin{equation}
\lim_{t\to0}t^2j_r(t)=-\frac{256r^4}{4r-1}\ne0.
\label{iv:k113:eq:double-pole}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.14}\endgroup
\end{equation}
The other two poles are simple. The unique finite zero is the triple
zero \(t_z=r^2/3\), since
\begin{equation}
F_r(t_z)=r^2(3r-1)^2/3,\qquad
 t_z^2F_r(t_z)=r^6(3r-1)^2/27.
\label{iv:k113:eq:zero-values}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.8}
\label{iv:k113:eq:EBR.15}
\label{iv:k113:eq:EBP.15}\endgroup
\end{equation}
Infinity is the unique simple zero, with expansion
\begin{equation}
j_r(1/q_\infty)=256q_\infty+O(q_\infty^2).
\label{iv:k113:eq:simple-zero}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.16}\endgroup
\end{equation}
All these nonzero coefficients are valid on \eqref{iv:k113:eq:source}. An invertible local
coordinate preserves the order of a zero or pole, so \(h\) fixes
zero, infinity and \(r^2/3\). The first two give \(h(t)=ct\), and
the third gives \(c=1\).

This includes the auxiliary centroid-polynomial zeros from \eqref{iv:endpoint:eq:EF-3}.
For example, at \(r=2/9\), \(F_r(t)=27t^2-4/729\); its pole
permutation \(t\mapsto-t\) moves \(t_z=4/243\). The exact
rational functions \(j_r(-t)\) and \(j_r(t)\) differ. The comparison follows from the source isomorphisms constructed above.

\item\label{iv:k113:part:automorphisms} \textit{The source generator and completed automorphisms.}

For an automorphism of one completed object, the base identity makes
its integral linear map commute with \eqref{iv:k113:eq:monodromy}. The nonzero Abel class proved above,
the infinity polynomial $x^2+x+1$ and a nontrivial I1 unipotent are
the hypotheses of the matrix calculation in \cref{night:P3K.109},
proof part~\ref{iv:endpoint:part:centralizer}. Substituting the identical
$a,b,v_\alpha,A_\alpha,c_\alpha$ into
\eqref{iv:endpoint:eq:EF-22}--\eqref{iv:endpoint:eq:EF-23} gives
$eI+c\delta\psi$. It commutes with the full monodromy, including
every central coefficient. The real rank-one remainder is eliminated
by complex linearity, and unimodularity gives \(e=\pm1\). For an
automorphism of a completed object, the negative sign gives sixteen
transverse fixed points per regular two-torus. Their closed analytic
equalizer in the compact completed space has a horizontal compact curve
component. Its positive base degree contradicts the already transported
\(H^2=H^4=0\). This is the completed fixed-curve argument of \cref{night:P3K.109}, proof part~\ref{iv:endpoint:part:fixed}.

For the positive sign, the ordinary cyclic-cover extension, genuine
root pullback, and selected vertex unit maps \eqref{iv:endpoint:eq:EF-24}--\eqref{iv:endpoint:eq:EF-25} give the actual
global source section. All vanishing cycles lie in \(\ker\psi\);
the finite cap uses \(A^m=B^n\) and strict contraction to remove
the commutator integer. The lift torsor over the one-puncture orbifold
base has no homomorphism from its finite cyclic fundamental group to
the suspension deck group. These extensions carry both norm signs and all reference integers.

The rational source chart is
\(U=y-t-x/2\), \(V=y+t+x/2\), \(UV=x^2(x-s)\), with rational
inverse \(t=(V-U-x)/2\), \(y=(V+U)/2\). The I2 tangent cone
\(UV=-sx^2\) and the two distinct infinity sections retain the
component labels used in \eqref{iv:endpoint:eq:EF-26a}, whose Cartan matrix has determinant \(3\).
These charts give the same ordered divisors
$(O,F,C_0,\ldots,C_5,A_1,G)$ on the minimal rational elliptic source
$\Sigma_r$: $G$ meets $C_0$ and $A_1$, and $G,O$ are disjoint.
Their intersection matrix is exactly $\Gamma$ in
\eqref{iv:endpoint:eq:source-Gram}, with determinant $-1$.
For this source define the divisor map of
\eqref{iv:endpoint:eq:integral-basis} by those ordered classes:
\[
 \Xi_r:\mathbb Z^{10}\longrightarrow\operatorname{NS}(\Sigma_r),
 \qquad (c_j)\longmapsto\sum_{j=1}^{10}c_jD_j,
 \quad(D_j)=(O,F,C_0,\ldots,C_5,A_1,G).
\]
Its inverse is
\[
 \Xi_r^{-1}(D)=\Gamma^{-1}
 (D\cdot O,D\cdot F,D\cdot C_0,\ldots,D\cdot C_5,
                           D\cdot A_1,D\cdot G)^t.
\]
The source chart above is rational and its fibre Euler numbers sum to
$8+2+1+1=12$. Thus its unimodular N\'eron--Severi lattice has rank ten;
the determinant makes this divisor map an integral isomorphism.
The quotient by the first nine basis classes is freely generated by $G$.
The E6 and A1 corrections are $4/3$ and $1/2$, giving height $1/6$.
Consequently the global source section is $jG$, $j\in\mathbb Z$.
All component identifications used here follow from the displayed
finite tangent cone and infinity root charts for every $r\in\mathcal V$.

The endpoint lift is $H(t)U_G^j$. Here $U_G$ is the rational lift
of $+G$ on the specified $M_a$: its coefficient on $M_2$ is the full
$B_{2,1}^{-1}$ above, and on $M_6$ it is the full $B_{6,1}^{-1}$
of \eqref{iv:endpoint:eq:EF-30b}, with the translated-point arrow and
inverse of \eqref{iv:k110:eq:reduced-source-lift}.
For the finite calculation use the source chart
\[
 u=w-1,\quad v=w+h_{\rm loc},\quad x=s+uv,\quad
 t=xh_{\rm loc}/2,\quad y=x(u+v)/2.
\]
On $x\ne0$ its inverse is
$h_{\rm loc}=2t/x$, $w=(y-t)/x+1/2$.
Indeed $U=xu$, $V=xv$ and $UV=x^2(x-s)$ give
$(w-1)(w+h_{\rm loc})=x-s$, so both compositions are the identity.
For $M_2$ this gives $B_{2,1}/t=2v/(s-vh_{\rm loc})$, the full
identity \eqref{iv:k110:eq:SEF.9} in the chart
\eqref{iv:k110:eq:SEF.8}, whose local parameter is $h_{\rm loc}$.
For $M_6$ its coefficient after the
actual \(t^3\) factor is \(8((1-s)w-s)/s^3\), which is not
identically zero for any \(s\ne0\). At $s=1$, this is the source chart of \eqref{iv:endpoint:eq:EF-30e}
with $x=1+uv$ and the same inverse just displayed.
The parameter $h_{\rm loc}=2t/x$ is separate from the annular unit
$h=q_\infty q$. Substituting $s=1$ in the full tangent and doubled point
\eqref{iv:endpoint:eq:EF-30f}, then taking $h_{\rm loc}\to0$, gives
\begin{equation}
\frac{f_3(p-G)}{h_{\rm loc} f_3(p)}\longrightarrow
 \frac{w^3}{(w-1)(w^2-w+1)},\qquad
 \frac{f_{2,3G}(p-G)}{h_{\rm loc} f_{2,3G}(p)}\longrightarrow
 -\frac{(w-1)^2}{w^2-w+1}.
\label{iv:k113:eq:special-M6-ratios}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.16}\endgroup
\end{equation}
Their complete product gives \(B_{6,1}/t^3\to-8\), and
$\rho(6G)/t\to-6$, where $\rho=-x/y$ is the source coordinate
at $O$. The two point/O Cartier equations are
$\rho-\rho(6G)(t)$ and $\rho$, with their reciprocal module maps. The Hom divisor and its inverse
therefore extend through the resolved chart by the same normality
argument as \eqref{iv:endpoint:eq:EF-30g}. This explicitly covers the only extra specialization
in that finite-source factor calculation.

The three original divisor orders of \(H\) are
\(3j/b,-2j/b,-k\) at zero, infinity and the selected node.
Their degree gives $j=bk$ and
\begin{equation}
H=c(t^3/q)^k,\qquad H U_G^{bk}=cB_{\rm sel}^{-k},
                       \qquad c\in\mathbb C^*.
\label{iv:k113:eq:scalar-lift}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.17}\endgroup
\end{equation}
Because $B_\lambda=\lambda B_{\rm sel}$ is the suspension deck,
this is multiplication by $c\lambda^k$ on its quotient.
The source/root/fan maps and reciprocals
\eqref{iv:endpoint:eq:EF-34}--\eqref{iv:endpoint:eq:EF-38}
carry that scalar to the completed object with its fixed character.
If a physical scalar acts trivially there, its lift equals a locally
constant suspension power $B_\lambda^j$ on the connected regular base.
Its source projection gives $bjG=O$; the nonzero additive value in
\eqref{iv:k113:eq:triple-section} forces $j=0$, and the scalar is one.
Thus the group map in the statement is the isomorphism
\begin{equation}
\iota:\mathbb C^*_{\rm physical}\xrightarrow{\ \cong\ }
                                      \operatorname{Aut}_{\rm hol}(X).
\label{iv:k113:eq:physical-group}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EB.9}\endgroup
\end{equation}
For $c=e^L$, the maps $\iota(e^{uL})$, $0\leq u\leq1$, and their
inverses extend through the same root, fan and annular charts.
For two endpoints $\Phi,\Psi:X_0\to X_1$ with the same scalar path,
$\Phi\Psi^{-1}=\iota(c)$ and
$\Phi^{-1}=\Psi^{-1}\iota(c^{-1})$.
The path $\Psi^{-1}\iota(e^{-uL})$ is the asserted isotopy of
their inverse-endpoint returns.

\item\label{iv:k113:part:roots} \textit{Root maps and scalar endpoints.}

The two higher-root substitutions are
\begin{equation}
\begin{array}{c|c|c}
(a,b;m)&(q_\infty,x_0,y_0)&\text{root equation}\\ \hline
(6,1;3l+2)&(z^{3l+2},z^{4l+2}X,z^{6l+3}Y)
 &Y^2=X^3+rz^{2l+2}X^2+z^{l+2}X+z^2\\
(2,3;3l)&(z^{3l},z^{4l}X,z^{6l}Y)
 &Y^2=X^3+rz^{2l}X^2+z^lX+1.
\end{array}
\label{iv:k113:eq:higher-roots}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBP.17}\endgroup
\end{equation}
The reduced source division and all graph rays are \eqref{iv:endpoint:eq:EF-32}; the good
division and both point/O correction sums are \eqref{iv:endpoint:eq:EF-33}. The parameter
\(r\) is an ordinary holomorphic coefficient in these equations.
The formal sections and normalized chord lifts use \(s\ne0\) and
the same original central points. Their full norm unit has central
value four. The prescribed root, character \(\zeta_m^d\), signed
norm and entire reference give the same \(A_\lambda\), \(B_\lambda\)
and sector maps \eqref{iv:endpoint:eq:EF-35}--\eqref{iv:endpoint:eq:EF-38}. The nonzero selected factor is exactly
\(h=1-t_cz^m=q_\infty q\), with value one at the root centre.
Their source dependence is given by these equations and $s\ne0$.

For the scalar endpoint construction the finite map is $S=tU_G$.
On $M_2$ the full source/line arrow and inverse are
\[
 U_G(p,v_M)=(p+G,B_{2,1}(p+G)^{-1}v_M),\qquad
 U_G^{-1}(p,v_M)=(p-G,B_{2,1}(p)v_M).
\]
On the punctured good root the source map is
\begin{equation}
\alpha_l:(z,X,Y)\longmapsto
 (t,x,y)=(z^{-3l},z^{-2l}X,z^{-3l}Y).
\label{iv:k113:eq:source-root}
\end{equation}
On a chosen sheet its inverse is
$z=t^{-1/(3l)}$, $X=z^{2l}x$, $Y=z^{3l}y$.
It takes $G'=(0,1)$ to $G=(0,t)$, so it also carries the translated
source points in each Miller product. Put
\[
 \phi=\frac{Y-1-z^lX/2}{X-sz^{2l}},\qquad
 B'_{2,1}(p)=\phi(p)\phi(p-G'),\qquad U'_G=(B'_{2,1})^{-1}.
\]
Substitution gives the full coefficient identities
\[
 \alpha_l^*f_2=z^{-l}\phi,\qquad
 \alpha_l^*B_{2,1}=z^{-2l}B'_{2,1},\qquad
 \alpha_l^*U_G=z^{2l}U'_G.
\]
Here pullback of the lifted map uses the translated source point.
Thus $U'_G(p,v)=(p+G',B'_{2,1}(p+G')^{-1}v)$, and its inverse
is $(p,v)\mapsto(p-G',B'_{2,1}(p)v)$, as in
\eqref{iv:k110:eq:root-line-inverse}.
At the centre $\phi=(Y-1)/X$, $\phi(p-G')=-(Y+1)/X$, and
$B'_{2,1}=-X$ in the meromorphic point frames, with exactly their
Cartier divisor. On the common resolved graph the line identity is
$\beta^*N_2=\pi^*M_2+E_P-E_O$, with exceptional coefficient
$\min(v_w,2l v_z)$ on each ray. These are the full module arrows of
\eqref{iv:k110:eq:SEF.14} and \eqref{iv:k96:eq:EX.14}; their reciprocal
generators preserve the same graph correction in both directions.
The full deck calculation gives
\(U'_G D=\zeta_m^{-2l}D U'_G\). Consequently the primitive
forward maps are
\begin{equation}
\begin{gathered}
 E_R^{\rm ord}=(R^{-l}tU_G)^n,\qquad
 E_R^{\rm cap}=(R^{-l}U'_G)^n,\\
 R^{3l}=\lambda.
 \end{gathered}
\label{iv:k113:eq:primitive-endpoint}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.19}
\label{iv:k113:eq:EBP.18}\endgroup
\end{equation}
with the directed finite square \eqref{iv:k110:eq:SEF.18}. For \(n=-1\) the
coefficients are evaluated at the actual inverse source point.

The full reference restoration \eqref{iv:k110:eq:SEF.3} retains every sector integer.
At integral winding \(J\) its endpoint ratio is exactly
\(z^{nJ}\), since its additional scalar factor on an integral
suspension label is one. For the primitive good endpoint the three
annular powers are \(nl,-3nl,2nl\); their sum is zero. The three chronological endpoint maps use the successive root scalars
$R,\zeta_3R,\zeta_3^2R$. Their complete cover products are
$q^nB_\lambda^{-n}$ and $h^nB_\lambda^{-n}$, as in
\eqref{iv:k110:eq:SEF.20}. Let $\pi_{\rm ord}$ and $\pi_{\rm cap}$ be the
projections of the ordinary and root nonzero-line covers to their
quotients by $\langle B_\lambda\rangle$, as in
\eqref{iv:k110:eq:endpoint-quotients}.
Their equations $\pi_{\rm ord}B_\lambda=\pi_{\rm ord}$ and
$\pi_{\rm cap}B_\lambda=\pi_{\rm cap}$ give
\[
 \pi_{\rm ord}(q^nB_\lambda^{-n})=q^n\pi_{\rm ord},\qquad
 \pi_{\rm cap}(h^nB_\lambda^{-n})=h^n\pi_{\rm cap}.
\]
Thus the shorter $q^n/h^n$ formulas are precisely these quotient
images of the full cover maps, the equations
\eqref{iv:k110:eq:projected-endpoint-norm}. The directed square
\eqref{iv:k110:eq:SEF.18} then descends the cap map through its remaining
finite quotient. All finite characters commute through
the same squares and have their prescribed signed norm. These are the primitive and iterated $M_2$ maps throughout
\eqref{iv:k113:eq:source}. For $M_6$, the full scalar family in
\eqref{iv:endpoint:eq:EF-35}--\eqref{iv:endpoint:eq:EF-38} returns at
$J=m$. Its finite relation $A_\lambda^m=B_\lambda^n$ and the annular
identity $h=q_\infty q$ give the forward quotient closing $q^n$ on the
ordinary piece and $h^n$ on the cap, as in \cref{night:P3K.110}, proof
paragraph~\hyperref[iv:k110:part:winding]{\emph{Scalar equality and the winding restrictions}}. The source substitutions and point/O
arrows above carry those maps and reciprocals for every $m=3l+2$,
$l\ge0$, either norm sign and every fixed finite character.

For an arbitrary endpoint, part~\ref{iv:k113:part:base} has already
proved $h=1$ on $\mathcal V$. Scalar transport fixes $e_1,e_2,\delta$
and takes $\gamma_*=(-bg,\varpi_*)$ to
$\gamma_\theta=(-bg,\varpi_*+\theta)$ in
\eqref{iv:k113:eq:periods}. These are precisely the full source and
line columns used in \cref{night:P3K.110}, proof
paragraph~\hyperref[iv:k110:part:winding]{\emph{Scalar equality and the winding restrictions}}. The monodromy matrix
\eqref{iv:k113:eq:monodromy} has the same $a,b,v_\alpha,A_\alpha,c_\alpha$;
the Abel and elliptic-monodromy hypotheses were proved in
part~\ref{iv:k113:part:invariants}. Its integral intertwiner is therefore
$\epsilon I+c\delta\psi$. The complex-independent $e_1,\delta$
make its complex linear map $\epsilon I$. Applying it to the two full
suspension vectors gives
$\epsilon(\varpi_{\rm target}-\varpi_{\rm source})\in\mathbb Z$,
as in \eqref{iv:k110:eq:SEF.21}. All other source and Cartier factors
agree, so exponentiation gives equal original scalars and the path has
integral winding $J$. The root ratio is the full $z^{nJ}$ of
\eqref{iv:k110:eq:SEF.5}. The full divisor equations are
\begin{equation}
\operatorname{ord}_0H=3j/b,\qquad
 \operatorname{ord}_{t_c}H=-k,\qquad
 m\operatorname{ord}_\infty H+2mj/b+nJ=0.
\label{iv:k113:eq:endpoint-orders}\begingroup\let\label\SeriesNormalLabel
\label{iv:k113:eq:EBR.18}\endgroup
\end{equation}
Their degree gives $j=bk+bnJ/m$, hence $m\mid bJ$ because $n=\pm1$.
Together with the constructed primitive maps, this gives $l\mathbb Z$
for $M_2$ and $m\mathbb Z$ for $M_6$.

For a negative linear part, use the annular construction in
\cref{night:P3K.110}, proof paragraph~\hyperref[iv:k110:part:annular]{\emph{The root lift and the full annular obstruction}}. Its selected
inversion carries the two actual vertex charts by \eqref{iv:k110:eq:NE.4}, preserving
their product \(q\), their full unit coefficients and their inverse.
Composition with that inversion supplies the single-valued ordinary
cyclic-cover lift across the selected puncture. The original source/O
section and point/O module frames extend the other ordinary lifts.
The genuine root fibre product similarly gives a single-valued root
lift fixing \(z\). Its full annular deck is
\(A_\lambda B_\lambda^\nu\), with the actual carried integer
\(\nu\). Its chronological \(m\)-fold product is
\(B_\lambda^{n+m\nu}\); the same integer occurs at the two
scalar endpoints by the reference restoration \eqref{iv:k110:eq:SEF.3}.
Transporting the negative lift around the root circle gives the
conjugate factor \(B_\lambda^{2(n+m\nu)}\). Single-valuedness
and strict contraction imply \(n+m\nu=0\), whereas this integer
is congruent to \(\pm1\) modulo \(m\ge2\). This excludes the negative linear part on the whole source locus,
including the quadratic reduced cap. The winding groups and physical scalar ambiguity are therefore
those in the statement.

\end{enumerate}
\end{proof}

\subsection{Full holomorphic endpoints on the original type-III E6 source}
\label{iv:sec:k114}
\begin{theorem}[Holomorphic endpoints on the type-III source]\hypertarget{tag-02TL}{}\label{night:P3K.114}
\StatementRecord{night:P3K.114}{proved}{02TL}{\SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.109}, \SeriesRef{night:P3K.110}, \SeriesRef{night:P3K.113}}
Fix the marked type-III source
\[
 E_0:\ y^2=x^3+tx+t^2,\qquad G=(0,t),\qquad
 t_c=-4/27,\quad q=t+4/27,
\]
the indicated simple selected node with its branch marking,
and any prescribed lattice-basis fan. Use the point line
\(M_a=\mathcal O([aG]-[O])\), chronological source translation by
\(-bG\), and either complete infinity-cap progression
\[
 (a,b;m)=(6,1;3l+2),\ l\in\mathbb Z_{\ge0},\qquad
 (a,b;m)=(2,3;3l),\ l\in\mathbb Z_{\ge1}.
\]
Allow both primitive norms \(n=\pm1\), every prescribed finite
character \(\zeta_m^d\), \(d\in\mathbb Z/m\), the full annular reference of \cref{night:P3K.96}, and a
nonzero original scalar in the common strict contraction domain.
At the finite III fibre use the order-one, norm-zero
filling of the family in \cref{night:P3K.96}.
Let \(\mathcal X\) be the resulting completed threefold.

Every holomorphic automorphism fixes the original base pointwise,
and multiplication on the point line induces the exact
group isomorphism
\[
       \mathbb C^*_{\rm physical}\xrightarrow{\ \cong\ }
                       \operatorname{Aut}_{\rm hol}(\mathcal X).
\]
For the full scalar family with \(\lambda=R^m\), every holomorphic
endpoint identification has integral scalar winding, and its
complete winding group and primitive forward maps are
\[
\begin{array}{c|c|c|c}
 (a,b;m)&\text{winding group}&\text{ordinary map}&\text{cap map}\\ \hline
 (6,1;3l+2)&m\mathbb Z&q^n&h^n\\
 (2,3;3l)&l\mathbb Z&(R^{-l}tU_G)^n&(R^{-l}U'_G)^n ,
\end{array}
\]
where \(h=1+4z^m/27=q_\infty q\),
\(U_G(p,v)=(p+G,B_{a,1}(p+G)^{-1}v)\), and
\(U'_G\) is its full good-root counterpart. The point coefficient
is \(B_{a,1}(p)=f_2(p)^a f_a(p-G)/f_a(p)\), with the full
Miller and Cartier arrows specified below. Their inverses
are the inverse-endpoint return maps.

The three chronological primitive M2 endpoints have composite
\(q^nB_\lambda^{-n}\) on the ordinary cover and
\(h^nB_\lambda^{-n}\) on the root cover; thus they give precisely
the canonical \(q^n/h^n\) pair on the quotient. Every negative
linear endpoint is excluded by the complete annular deck
\(B_\lambda^{n+m\nu}\), for every reference integer
\(\nu\). The ratio of two endpoints at the same winding in this fixed
marked scalar family is a unique physical scalar. All source, root, selected-fan,
Cartier and finite-character maps in these assertions are the
displayed original maps. 
\end{theorem}
\begin{proof}\leavevmode\par

\label{layout:IV:3}
\begin{equation}
 \begin{gathered}
 E_0:\quad y^2=x^3+tx+t^2,\qquad G=(0,t),\qquad
 t_c=-4/27,\quad q=t+4/27,\\
 (a,b;m)=(6,1;3l+2),\ l\ge0,\qquad
 (a,b;m)=(2,3;3l),\ l\ge1,\qquad n=\pm1.
 \end{gathered}
\label{iv:k114:eq:R0E.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0E.22}\label{iv:k114:eq:R0R.1}\label{iv:k114:eq:R0P.1}
\endgroup
\end{equation}

\paragraph{The finite quartic source and its point line.}\phantomsection\label{iv:k114:part:finite-root}

Put \(U=y-t-x/2,V=y+t+x/2\). Direct multiplication gives
\(UV=x^2(x-1/4)\), with inverse
\(y=(U+V)/2,t=(V-U-x)/2\). On \(x\ne0\), write
\(U=xu_1,V=xv_1\); then
\begin{equation}
 x=u_1v_1+1/4,\qquad y=x(u_1+v_1)/2,
 \qquad t=x(v_1-u_1-1)/2.
\label{iv:k114:eq:R0R.2}
\end{equation}
The reciprocals are the displayed \(U/x,V/x\). These are birational source morphisms on their indicated open sets.

Use the map

\begin{equation}
 t=z^4,\quad x=z^2X,\quad y=z^3Y,\qquad
 Y^2=X^3+X+z^2,\quad G'=(0,z).
\label{iv:k114:eq:R0E.2}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.4}\label{iv:k114:eq:R0P.3}
\endgroup
\end{equation}

Its deck is \(D_{\rm f}(z,X,Y)=(iz,-X,iY)\).
All three original coordinates are invariant under \(D_{\rm f}\),
and the original equation pulls back with factor \(z^6\).
On a chosen punctured sheet, the inverse is
\(z=t^{1/4}\), \(X=z^{-2}x\), \(Y=z^{-3}y\).
The differential is

\begin{equation}
 \omega_t=\frac{dx}{2y}=z^{-1}\frac{dX}{2Y}
\label{iv:k114:eq:R0E.3}
\end{equation}

on each fibre. Doubling the section gives

\begin{equation}
 2G=(1/4,-t-1/8),\qquad
 \tau(2G')=-\frac{X(2G')}{Y(2G')}
            =\frac{2z}{1+8z^4}.
\label{iv:k114:eq:R0E.4}
\end{equation}

The finite point-to-tensor coefficient and its entire pullback are

\begin{equation}
 f_2=\frac{y-t-x/2}{x-1/4}=z^2\phi,
 \qquad
 \phi=\frac{zY-z^2-X/2}{z^2X-1/4}.
\label{iv:k114:eq:R0E.5}
\end{equation}

For the translation \(\mathcal T:p\mapsto p-G'\), set

\begin{equation}
 L=\frac{Y+z}{X},\qquad
 X'=L^2-X=\frac1X+\frac{2z(Y+z)}{X^2},\qquad
 Y'=L(X-X')-Y=z-LX'.
\label{iv:k114:eq:R0E.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.8}\label{iv:k114:eq:R0P.4}
\endgroup
\end{equation}

These are rational expressions for the source map, with their Cartier-module extensions. They preserve the whole equation \eqref{iv:k114:eq:R0E.2}. At the target
point the slope for \(+G'\) is
\((Y'-z)/X'=-L\); its two coordinates return \((X,Y)\).
Thus both source inverses are specified before central restriction.
The entire coefficient of the point-line lift is

\begin{equation}
 \frac{B_{2,1}}{t}
     =\phi(X,Y,z)\,\phi(X',Y',z).
\label{iv:k114:eq:R0E.7}
\end{equation}

At \(z=0\), the source arrow is exactly

\begin{equation}
 (X,Y)\longmapsto(X^{-1},-Y/X^2),\qquad
 \phi|_{z=0}=2X,
 \qquad (B_{2,1}/t)|_{z=0}=4.
\label{iv:k114:eq:R0E.8}
\end{equation}

The equality is in the Hom line; the zeros and poles of \(2X\)
belong to the two point/O Cartier modules. The graph charts below carry the original-source components
and both point modules through their intersections.

\paragraph{The two type-III components and their point frames.}\phantomsection\label{iv:k114:part:components}

On the strict cuspidal component use \(p=-x/y\), so

\begin{equation}
 x=p^{-2},\quad y=-p^{-3}\qquad(t=0).
\label{iv:k114:eq:R0E.9}
\end{equation}

On the other component use the resolution chart

\begin{equation}
 x=t\alpha,\quad y=t\beta,\qquad
 \beta^2=1+\alpha+t\alpha^3.
\label{iv:k114:eq:R0E.10}
\end{equation}

The two source arrows induced by \(p\mapsto p-G\), before the
point-line factor is read, are

\begin{equation}
 C_0\longrightarrow C_1:\quad \beta'=p-1,
 \qquad
 C_1\longrightarrow C_0:\quad p'=\beta-1.
\label{iv:k114:eq:R0E.11}
\end{equation}

For the first arrow fix \(x=p^{-2}\) and solve the
source equation analytically in \(t\). Its first derivative is

\begin{equation}
 y_t(0)=-p/2,\quad x(p-G)=t\,p(p-2)+O(t^2),
 \quad y(p-G)=t(p-1)+O(t^2).
\label{iv:k114:eq:R0E.12}
\end{equation}

The full second arrow has central

\begin{equation}
 x(p-G)=(\beta-1)^{-2},\qquad
 y(p-G)=-(\beta-1)^{-3}.
\label{iv:k114:eq:R0E.13}
\end{equation}

Substituting the full rational coefficient \eqref{iv:k114:eq:R0E.5} at both the original
and the translated source point gives

\begin{equation}
 \left.\frac{B_{2,1}}t\right|_{C_0}
       =4\frac{p-2}{p},\qquad
 \left.\frac{B_{2,1}}t\right|_{C_1}
       =4\frac{\beta-1}{\beta-3}.
\label{iv:k114:eq:R0E.14}
\end{equation}

The point \(2G\) has \(p=2\); \(O\) is \(p=0\).
The rational point section therefore has the following coefficients
in nonzero line frames:

\begin{equation}
 r_0=(p-2)/p,\qquad r_1=1,
 \qquad e_i=\sigma_2/r_i.
\label{iv:k114:eq:R0E.15}
\end{equation}

For a raw coefficient \(B\) covering \(\mathcal T\), the corresponding
nonzero-frame coefficient is exactly \(B\,r(\mathcal T p)/r(p)\).
Equations \eqref{iv:k114:eq:R0E.11}, \eqref{iv:k114:eq:R0E.14} and \eqref{iv:k114:eq:R0E.15} give \(4\) on both components. In particular
all four section points \(O,G,2G,3G\) remain in the module maps;
their apparent raw zeros or poles are their displayed generators.

\paragraph{The source graph and its inverse maps.}\phantomsection\label{iv:k114:part:graph}

At the root point \(O\), put \(\eta=-X/Y\) and

\begin{equation}
 \omega=\eta^2X,\qquad
 \omega^2-\omega^3-\eta^4\omega-z^2\eta^6=0,\qquad \omega(0,0)=1.
\label{iv:k114:eq:R0E.16}
\end{equation}

The two charts of the blowup \((\eta,z)\) are

\begin{equation}
 \eta=zp:\quad\tau_{\rm src}=p;
 \qquad z=\eta v:\quad
 (x,y,t)=(v^2\omega,-v^3\omega,\eta^4v^4).
\label{iv:k114:eq:R0E.17}
\end{equation}

The first point generator is exactly

\begin{equation}
 \frac{p-2/(1+8z^4)}p.
\label{iv:k114:eq:R0E.18}
\end{equation}

At \(P_{\rm tor}=(0,0)\) in the central good root, the equation gives

\begin{equation}
 X(1+X^2)=Y^2-z^2.
\label{iv:k114:eq:R0E.19}
\end{equation}

Thus the source graph is the blowup \((Y,z)\). On \(Y=z\beta\),

\begin{equation}
 X=z^2\alpha,\qquad
 \beta^2=1+\alpha+z^4\alpha^3,
 \qquad (x,y,t)=(z^4\alpha,z^4\beta,z^4),
\label{iv:k114:eq:R0E.20}
\end{equation}

which is exactly \eqref{iv:k114:eq:R0E.10}. The other chart is \(z=Yv\),

\begin{equation}
 X=Y^2C,\qquad C(1+Y^4C^2)=1-v^2,
 \qquad(x,y,t)=(Y^4v^2C,Y^4v^3,Y^4v^4).
\label{iv:k114:eq:R0E.21}
\end{equation}

Every formula preserves the original \(t\) and the point
divisor. The source translation \eqref{iv:k114:eq:R0E.6} exchanges these two graph
centres and carries their strict point generators. Its inverse is
obtained by using \(+G'\). These are the graph and Cartier arrows
used for the next full finite-piece extension; the cap at original
infinity remains the complete \cref{night:P3K.96} cap on its own domain.

\paragraph{The complete Miller map and tangential extension.}\phantomsection\label{iv:k114:part:miller}

Use both cap progressions of \eqref{iv:k114:eq:R0E.1}, every
character \(\zeta_m^d\), the prescribed selected fan and the
full annular reference. In the \(M_2\) row the suspension is
the chronological third power of the one-step line map.

The tangent at \(G\) has slope \(1/2\). Doubling and the chord
with \(G\) give
\begin{equation}
 2G=(1/4,-t-1/8),\quad L_{2G,G}=-8t-1/2,
 \quad 3G=(8t+64t^2,3t+96t^2+512t^3).
\label{iv:k114:eq:R0R.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.7}
\endgroup
\end{equation}

Write \(3G=(x_3,y_3)\). The full Miller functions on that source are
\begin{equation}
 \begin{gathered}
 s=1/4,\quad U=y-t-x/2,\quad V=y+t+x/2,\quad
 f_2=U/(x-s),\\
 f_3=\frac{s xU}{sV-(s+2t)x},\qquad
 f_6=f_3^2 f_{2,3G},\\
 x_3=8t+64t^2,\quad y_3=3t+96t^2+512t^3,\quad
 \mu_3=\frac{3x_3^2+t}{2y_3},\\
 x_6=\mu_3^2-2x_3,\quad
 y_6=\mu_3(x_3-x_6)-y_3,\qquad
 f_{2,3G}(p)=\frac{y-y_3-\mu_3(x-x_3)}{x-x_6}.
 \end{gathered}
\label{iv:k114:eq:R0E.23}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.7}\label{iv:k114:eq:R0P.8}
\endgroup
\end{equation}
\begin{equation}
 g_{2G,G}(p)=
 \frac{y+t+1/8+(8t+1/2)(x-1/4)}{x-x_3},
 \qquad f_3=f_2g_{2G,G}.
\label{iv:k114:eq:R0R.6}
\end{equation}
Reduction by the original cubic identifies this product with the
full \(f_3\) in \eqref{iv:k114:eq:R0E.23}. Its divisor is
\(3[G]-[3G]-2[O]\); the divisor of \(f_6\) is
\(6[G]-[6G]-5[O]\). These are the point-to-tensor Hom maps
with their point and zero Cartier modules.

The quotients in \eqref{iv:k114:eq:R0E.23} are coefficients between their Cartier modules. The numerator tangent and denominator vertical
line give their point divisors also where individual displayed
rational functions have a zero or a pole. Direct cancellation in
\(\mu_3\) gives an analytic function at \(t=0\), with
\begin{equation}
 \mu_3(0)=1/6,\qquad (x_6(0),y_6(0))=(1/36,-1/216),
 \qquad -x_6(0)/y_6(0)=6.
\label{iv:k114:eq:R0E.24}
\end{equation}

Here is its entire quartic pullback. Put
\[
 N=zY-z^2-X/2,\quad u_3=8+64z^4,\quad
 v_3=3+96z^4+512z^8,
\]
\begin{equation}
 \begin{split}
 \phi_2&=N/(z^2X-1/4),\\
 \phi_3&=\frac{XN}{zY+z^2-X/2-8z^4X},\\
 \phi_{23}&=
 \frac{zY-z^2v_3-\mu_3(z^4)(X-z^2u_3)}{z^2X-x_6(z^4)},
 \qquad \phi_6=\phi_3^2\phi_{23}.
 \end{split}
\label{iv:k114:eq:R0E.25}
\end{equation}
Substitution in the original functions gives the exact identities
\begin{equation}
 f_2=z^2\phi_2,\quad f_3=z^2\phi_3,\quad
 f_{2,3G}=z^2\phi_{23},\quad f_6=z^6\phi_6,
 \qquad
 \frac{B_{6,1}}{t^3}=\phi_2(p)^6\frac{\phi_6(\mathcal T p)}{\phi_6(p)}.
\label{iv:k114:eq:R0E.26}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.9}
\endgroup
\end{equation}
In particular \(\phi_3|_0=X\), \(\phi_{23}|_0=6X\),
\(\phi_6|_0=6X^3\). The full source translation in \eqref{iv:k114:eq:R0E.6} therefore
gives central coefficient \(64\) in the Hom line. Each
\(\phi_2,\phi_3,\phi_{23},\phi_6\) changes sign under the quartic
deck. The coefficient in \eqref{iv:k114:eq:R0E.26} is invariant, including its source
argument. The powers \(z^2,z^6\) remain in the point-to-tensor
arrows throughout.

For the original two components the full functions give the following
limits. The first column uses \eqref{iv:k114:eq:R0E.9}; the second uses \eqref{iv:k114:eq:R0E.10}, with
\(\alpha\) the analytic solution of
\(\alpha+t\alpha^3=\beta^2-1\):
\begin{equation}
\begin{array}{c|c|c}
 &C_0& C_1\\ \hline
 f_2&2/[p(p-2)]&t\,2(\beta-1)^2+O(t^2)\\
 f_3&p^{-2}&t(\beta-1)^3/(\beta-3)+O(t^2)\\
 f_{2,3G}&6/[p(p-6)]&6t(\beta-3)^2+O(t^2)\\
 f_6&6/[p^5(p-6)]&6t^3(\beta-1)^6+O(t^4).
\end{array}
\label{iv:k114:eq:R0E.27}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.11}\label{iv:k114:eq:R0P.10}
\endgroup
\end{equation}
These are obtained from \eqref{iv:k114:eq:R0E.23} before multiplying the factors.
Combining them with the two directed translations \eqref{iv:k114:eq:R0E.11} gives
\begin{equation}
 \left.\frac{B_{6,1}}{t^3}\right|_{C_0}
       =64\frac{p-6}{p},\qquad
 \left.\frac{B_{6,1}}{t^3}\right|_{C_1}
       =64\frac{\beta-1}{\beta-7}.
\label{iv:k114:eq:R0E.28}
\end{equation}
Together with \eqref{iv:k114:eq:R0E.14} this gives the common formula
\begin{equation}
 \left.t^{-a/2}B_{a,1}\right|_{C_0}
       =2^a\frac{p-a}{p},\qquad
 \left.t^{-a/2}B_{a,1}\right|_{C_1}
       =2^a\frac{\beta-1}{\beta-a-1},\qquad a\in\{2,6\}.
\label{iv:k114:eq:R0R.12}
\end{equation}

Use the point frames
\begin{equation}
 r_{a,0}=(p-a)/p,\quad r_{a,1}=1,\quad
 e_{a,i}=\sigma_a/r_{a,i},\qquad
 \mathcal B_{a,1}=t^{-a/2}B_{a,1}\,r_a(\mathcal T p)/r_a(p).
\label{iv:k114:eq:R0E.29}
\end{equation}
Equations \eqref{iv:k114:eq:R0E.14} and \eqref{iv:k114:eq:R0E.28} give \(\mathcal B_{a,1}=2^a\) on both central
components. The chronological \(b=6/a\) product has central
coefficient \(64\). Its source map is \(p\mapsto p-bG\).
All four horizontal divisors \(O,aG,G,(a+1)G\), and all their
successive translates in the third power, remain in \eqref{iv:k114:eq:R0E.29}.

The A1 point of the original surface is resolved in its \(x\)-chart by
\begin{equation}
 (x,Y_s,T_s)\longmapsto(x,xY_s,xT_s),\qquad
 x=Y_s^2-T_s-T_s^2.
\label{iv:k114:eq:R0R.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.2}
\endgroup
\end{equation}
On \(x\ne0\) the inverse is \((x,y/x,t/x)\). The original fibre
function is \(t=xT_s\). Its two components have equations \(x=0\)
and \(T_s=0\); their intersection ideal has quotient
\(\mathbb C\{Y_s\}/(Y_s^2)\). Their intersection multiplicity is
two. Pairing the whole fibre with either component therefore gives
their intersection matrix \(\left(\begin{smallmatrix}-2&2\\2&-2
\end{smallmatrix}\right)\), with primitive kernel \((1,1)\).

The quartic root maps to this resolution as follows.
On \(X\ne0\), put
\begin{equation}
 T_s=t/x=z^2/X,\qquad Y_s=y/x=zY/X,\qquad
 x=Y_s^2-T_s-T_s^2=z^2X.
\label{iv:k114:eq:R0E.30}
\end{equation}
The original resolution map is
\((x,Y_s,T_s)\mapsto(x,xY_s,xT_s)\), with the displayed smooth
source equation. Its two central components and their length-two intersection
are those of \eqref{iv:k114:eq:R0R.3}. \eqref{iv:k114:eq:R0E.30} includes the root points
\(X=\pm i,Y=z=0\). Its coordinates are invariant under the full
quartic deck. Together with \eqref{iv:k114:eq:R0E.17}, \eqref{iv:k114:eq:R0E.20} and \eqref{iv:k114:eq:R0E.21} these charts cover the
entire compact central root. At the tangency the coefficients in
\eqref{iv:k114:eq:R0E.14} and \eqref{iv:k114:eq:R0E.28} tend respectively to \(4,64\), as \(p\) or \(\beta\)
tends to infinity. In the normalization used in \eqref{iv:endpoint:eq:EF-30b},
\(w=1/2-1/p\); its coefficient
\(128(3w-1)\) is exactly \eqref{iv:k114:eq:R0E.28}, including this limit.

The root translation carries the graph itself. At \(O\), substitution
\(X=\omega/\eta^2,Y=-\omega/\eta^3\) in \eqref{iv:k114:eq:R0E.6} gives
\begin{equation}
 X'=\eta(\eta-2z)/\omega+2z^2\eta^4/\omega^2,\qquad
 Y'=z+(1/\eta-z\eta^2/\omega)X'.
\label{iv:k114:eq:R0E.31}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.9}\label{iv:k114:eq:R0P.5}
\endgroup
\end{equation}
The last expression is holomorphic and has first jet \(\eta-z\),
so \((Y',z)=(\eta,z)\) as analytic ideals. At \(P_{\rm tor}\) write
\begin{equation}
 A=1-\frac{X(Y-z)^2}{(1+X^2)^2},\qquad
 \eta'=-X'/Y'
  =\frac{(Y-z)A(1+X^2)^2}{A(1+X^2)^3-z(Y-z)^3}.
\label{iv:k114:eq:R0E.32}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.6}
\endgroup
\end{equation}
Its denominator is a unit and \((\eta',z)=(Y,z)\). The inverse
\(+G'\) has the inverse ideal squares. The universal property of the blowup lifts these maps and
their inverses to both entire projective graphs, including
every exceptional direction. On the remaining
\(X\)-unit chart they agree with the rational translation
and extend by their inverse morphisms on the smooth minimal source.

For \(a=2,6\), the full marked-section equation in the \(O\)-graph is
\begin{equation}
 \tau(aG')=z\tau_a(t),\quad
 \frac{\eta-\tau(aG')}{\eta}
 =\frac{p-\tau_a(z^4)}p
 =1-v\tau_a(z^4),
\label{iv:k114:eq:R0E.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.10}\label{iv:k114:eq:R0P.11}
\endgroup
\end{equation}
where the last expression is on the other projective chart,
\(\tau_2=2/(1+8t)\) and
\(\tau_6=-x_6/y_6\). Both are analytic, with limits
\(2,6\), and both marked sections lie in this \(O\)-chart.
The numerator and denominator in \eqref{iv:k114:eq:R0E.33} have equal exceptional
orders; their two strict directions remain distinct. The root point
line and the pullback of the original point line are thus identified
by these ratios on the common graph. On the \(P_{\rm tor}\)-graph and
\eqref{iv:k114:eq:R0E.30} neither marked section is present, so the coefficient is one.
All these maps are quartic-deck invariant.

The original III component matrix is
\(\left(\begin{smallmatrix}-2&2\\2&-2\end{smallmatrix}\right)\)
and its primitive kernel is \((1,1)\). The even marked point \(aG\)
and \(O\) lie on the identity component, so the line has degree zero
on each component. The Hom multidegrees are zero. \eqref{iv:k114:eq:R0E.14} and \eqref{iv:k114:eq:R0E.28} give
order \(a/2\) on each component. After removing precisely that
whole-fibre factor, the rational Hom section has no vertical divisor;
its horizontal divisor is exactly canceled by the two modules in
\eqref{iv:k114:eq:R0E.29} and \eqref{iv:k114:eq:R0E.33}. On the smooth resolved source, a rational section with
zero divisor and its reciprocal extend in every local line frame.
This proves the full map through the tangent point and every marked
section. In particular
\begin{equation}
 U_G(p,v_M)=(p+G,B_{a,1}(p+G)^{-1}v_M),\qquad
                 t^{a/2}U_G
\label{iv:k114:eq:R0E.34}
\end{equation}
is an invertible finite-source line map. The inverse always
uses the reciprocal at its inverse source point.

\paragraph{The two infinity roots and the full annular reference.}\phantomsection\label{iv:k114:part:infinity}

On the original infinity disc the two root maps of
\cref{night:P3K.96} specialize to
\begin{equation}
 \begin{gathered}
 q_\infty=z^m,\qquad t=z^{-m},\\
 m=3l+2:\quad
 x=z^{-2(l+1)}X,\quad y=z^{-3(l+1)}Y,\\
 Y^2=X^3+z^{l+2}X+z^2,\quad G'=(0,z),\\
 m=3l:\quad
 x=z^{-2l}X,\quad y=z^{-3l}Y,\\
 Y^2=X^3+z^lX+1,\quad G'=(0,1).
 \end{gathered}
\label{iv:k114:eq:R0E.59}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0E.67}\label{iv:k114:eq:R0R.16}\label{iv:k114:eq:R0P.16}
\endgroup
\end{equation}
On each chosen punctured sheet the inverse uses \(z=t^{-1/m}\)
and \(X=z^{2(l+1)}x,Y=z^{3(l+1)}y\) in the reduced row,
or \(X=z^{2l}x,Y=z^{3l}y\) in the good row.
For the reduced row put \(k=2l+1\).
Its deck is \(D(z,X,Y)=(\zeta_mz,\zeta_m^{-2k}X,
\zeta_m^{-3k}Y)\). With \(c=(1+z^lX)^{1/2}\), chosen with
constant term one, the exact coordinates
\(U=Y-zc,V=Y+zc\) have \(UV=X^3\). The equation
\(2zc=V-U\) has its analytic inverse for \(z\). The three regular
A2 charts are
\begin{equation}
 X=\xi\eta,\quad U=\xi^{3-i}\eta^{2-i},\quad
 V=\xi^i\eta^{i+1},\qquad i=0,1,2.
\label{iv:k114:eq:R0E.60}
\end{equation}
In the middle chart \(X=\xi\eta ,U=\xi^2\eta,V=\xi\eta ^2\), the entire \(+G'\)
map is
\begin{equation}
 \begin{gathered}
 K=1+\frac{\eta(\eta-\xi)z^l}{2c(c+1)},\quad
 F=1-\frac{\xi\eta z^l(K+1)}{2c(c+1)},\quad X'=\xi(\xi-\eta)F,\\
 c'=(1+z^lX')^{1/2},\quad
 H=K+\frac{\eta(\xi-\eta)z^l}{2c(1+c')},\\
 \xi'=(\eta-\xi)F/H,\quad \eta'=-\xi H.
 \end{gathered}
\label{iv:k114:eq:R0E.61}
\end{equation}
It is the chord with slope \((Y-z)/X=\xi K\),
\(Y'=-z-\xi KX'\); hence \(V'=-\xi X'H\) and the inverse of
\(2zc=V-U\) preserves \(z\). The inverse chord
is obtained from \(Y\mapsto-Y\). Here
\(c^2=1+z^l\xi\eta \), \(2zc=\xi\eta (\eta-\xi)\), and
\((c')^2=1+z^lX'\). These relations verify the displayed
coordinate square before restriction to a fibre. The functions
\(c,c+1,c'+1,K,F,H\) are units on this middle chart near the
triple point. At the other smooth group points
it is the ordinary translation, giving the inverse morphisms in
all three charts. The vertical field
\begin{equation}
 W=\xi(2\eta-\xi-z^{l+1}/c)\partial_\xi+
   \eta(2\xi-\eta+z^{l+1}/c)\partial_\eta
\label{iv:k114:eq:R0E.62}
\end{equation}
is holomorphic and vanishes at the triple point. On a fixed
\(z\)-slice it satisfies
\(W(X)=2Y\) and \(W(Y)=3X^2+z^{l+2}\).
Its flow is the identity-component group flow on the dense smooth locus. Thus
\begin{equation}
 \upsilon=2G'-[m]^{-1}((2m-1)G'),\qquad m\upsilon=G'
\label{iv:k114:eq:R0E.63}
\end{equation}
is an extending translation: \(2m-1=3(2l+1)\) puts the
argument in the small identity formal group. The formal inverse
has derivative \(1/m\). The deck commutes with these arrows:
\(l-2k=-m\) makes \(c\) invariant; the two middle coordinates
have weight \(\zeta_m^{l+1}\), and every \(K,F,H\) is invariant.
Uniqueness of the formal inverse gives the same commutation for
\eqref{iv:k114:eq:R0E.63}.

The point-line graph is defined by
\begin{equation}
 \tau'=-X/Y=z^k\tau_0,\qquad
 \tau'(6G')=z^kL(q_\infty),\quad L(0)=-1/4.
\label{iv:k114:eq:R0E.64}
\end{equation}
It is the normalized graph of \((\tau',z^k)\), resolved by the
ordered rays \((j,1)\), \(1\le j\le k\), together with its axes.
Adjacent determinants are one; both section equations have order
\(j\) on the ray \((j,1)\). On the equality ray \(j=k\) their
strict directions are separately \(0,L\). Their exact ratio is
\begin{equation}
 \frac{\tau'}{\tau'-z^kL}=\frac u{u-L},\qquad
 \frac1{1-vL}\quad\text{on }\tau'v=z^k,\ uv=1.
\label{iv:k114:eq:R0E.65}
\end{equation}
The remaining cyclic charts carry these same monomials and units.
The product of the commuting source/root translations
preserves the closure of the graph and its inverse. Consequently
\(\beta^*N_6=\pi^*M_6\) as Cartier maps. The full selected
coefficient is
\begin{equation}
 B'_{\rm sel}=h z^{-2}B'_6,\quad
 h=1-t_cz^m=1+4z^m/27,\quad B'_6/z^2|_0=4.
\label{iv:k114:eq:R0E.66}
\end{equation}
The last limit is the full chord calculation in \eqref{iv:k96:eq:EX.13} of \cref{night:P3K.96} at
\(s=1/4\); all its factors occur in \eqref{iv:k114:eq:R0E.23} and the graph.
Its zero vertical divisor after the displayed factor and its
horizontal Hom divisor give the extending map and inverse.

For the good row \(m=3l\) in \eqref{iv:k114:eq:R0E.59},
the deck is \((z,X,Y)\mapsto(\zeta_mz,\zeta_m^{-4l}X,Y)\).
Put \(u=z^l\). At \(2G'=(u^2/4,-1-u^3/8)\) use
\(w=X-u^2/4\); at \(O\) use \(w=-X/Y\). After the \(\mu_l\) quotient these have weights \((2,1)\). The invariant
coordinates \((w^3,u^3,wu)\) have equation \(AB=C^3\), resolved
by the three charts of \eqref{iv:k114:eq:R0E.60} with these corresponding coordinates.
In the quotient lattice the two rays are
\((2/3,1/3),(1/3,2/3)\). The strict-section support is
\(\max(v_w-2v_u,0)\); its difference from the pulled-back root
section is \(\min(v_w,2v_u)\), hence
\begin{equation}
 \beta^*N_2=\pi^*M_2+E_{2G'}-E_O,\qquad
 E_P(v_w,v_z)=\min(v_w,2l v_z).
\label{iv:k114:eq:R0E.68}
\end{equation}
This equality uses the ratio of the monomial section
generators and their units on each cone, with inverse ratio in the
other direction. The small section
\(\upsilon=[m]^{-1}(3G')\) has
\(\tau=-u^2/(8m)+O(u^5)\). Its translation has
\(w\mapsto w\varepsilon(w,u)+u^2a(w,u)\), with \(\varepsilon\)
a unit, and preserves \((w,u^j),(u,w^j)\), \(j=1,2\), with their
inverse graph arrows. Thus it carries both full corrections.
The original Miller factor is
\begin{equation}
 f_2=z^{-l}\phi,\quad
 \phi=\frac{Y-1-z^lX/2}{X-z^{2l}/4},\quad
 B'_{\rm sel}=hB'_{2,3},\quad B'_{2,3}|_0=4.
\label{iv:k114:eq:R0E.69}
\end{equation}
Indeed on \(Y^2=X^3+1\) the three translated factors are
\((Y-1)/X,-(Y+1)/X,2/X\), whose product is \(-2\); their squared
norm is four. Their chord translations have order three
there. This verifies the entire central norm while preserving the
full functions away from the central curve.

Here are the exact norm lift and reference in both rows. For
\(N=\mathcal O(P_0-O)\), with \(P_0=aG'\), use the chord-over-vertical coefficient
\begin{equation}
 g_{P_0,\upsilon}(p)=\frac{\ell_{P_0,\upsilon}(p)}{x(p)-x(P_0+\upsilon)}.
\label{iv:k114:eq:R0E.70}
\end{equation}
Its divisor is \((P_0)+(\upsilon)-(P_0+\upsilon)-(O)\), precisely the Hom
coefficient for the map covering \(p\mapsto p-\upsilon\). Set
\(T=\tau(\upsilon)g_{P_0,\upsilon}\) in the good row and
\(T=\tau(P_0)g_{P_0,\upsilon}\) in the reduced row. Their orders are
\(2l,k\), with leading coefficients \(-1/(8m),-1/4\).
Near \(O\), \(x=\tau^{-2}+O(1),y=-\tau^{-3}+O(\tau^{-1})\)
and the chord slope is \(-\tau^{-1}+O(1)\). Thus multiplying
that chord by the displayed \(\tau\) gives central coefficient
one. The horizontal Hom divisor and the primitive component kernel
extend \(T\) and its inverse through the entire root. Its chord
weight is \(\zeta_m^{-k}\), its \(\tau\)-factor weight
\(\zeta_m^k\), where \(k=2l\) in the good row. It therefore
commutes with the full deck on every Cartier chart.

The ratio \(\varrho=B'_{\rm sel}/T^m\) covers identity and is an
invertible base function, central value four. It is deck invariant.
Its analytic \(m\)-th root is fixed by the full chosen reference;
its transform-to-itself ratio is a constant root of unity equal to
one at the central fibre. Define
\begin{equation}
 \widetilde T=\varrho^{1/m}T,\quad
 A_0=\zeta_m^d\widetilde T^{\,n}D,\quad
 R_\lambda^m=\lambda,\quad A_\lambda=R_\lambda^n A_0,\quad
 B_\lambda=\lambda B'_{\rm sel}.
\label{iv:k114:eq:R0E.71}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.17}
\endgroup
\end{equation}
Then \(\widetilde T^m=B'_{\rm sel}\),
\(A_\lambda^m=B_\lambda^n\), and
\([A_\lambda,B_\lambda]=1\), as full source/line maps with
character \(\zeta_m^d\).

On the prescribed sectors set
\(s_\alpha=\log_\alpha q_\infty/(2\pi i)\),
\(z_\alpha=e^{2\pi i s_\alpha/m}\),
\(c_\lambda=n\log R_\lambda/(2\pi i)+d/m\), and
\(f_\alpha=\operatorname{Log}_\alpha\widetilde T\). The full map is
\begin{equation}
 \Phi_\alpha=\operatorname{Exp}
 (n s_\alpha f_\alpha+s_\alpha c_\lambda\delta+h_\alpha)I_{z_\alpha}.
\label{iv:k114:eq:R0E.72}
\end{equation}
It has signed source displacement \(-n s_\alpha \upsilon\),
scalar \(R_\lambda^{n s_\alpha}e^{2\pi i d s_\alpha/m}\), and the
root change. For \(s_\beta=s_\alpha+k\),
\(f_\beta=D_*^k f_\alpha+\Pi_{\alpha\beta}\), its complete
cochain equation is
\begin{equation}
 h_\beta-D_*^kh_\alpha=-n s_\alpha\Pi_{\alpha\beta}
               +j_{\alpha\beta}\operatorname{Log}_\beta B_\lambda
               +\Lambda_{\alpha\beta}.
\label{iv:k114:eq:R0E.73}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.18}
\endgroup
\end{equation}
All transported periods and all integers are those of the prescribed
\cref{night:P3K.96} reference. In the fixed ordinary Lie frame take its extension
\(h^0\), residual \(E\), and fixed partition \(\chi_\beta\).
The explicit solve is
\(k_\alpha=-\sum\chi_\beta E_{\alpha\beta}\),
\(v(q_\infty)=\pi^{-1}\int\bar\partial k(w)/(q_\infty-w)\,dA(w)\),
\(h_\alpha=h_\alpha^0+k_\alpha-v\). The residual has the compact
support specified in \cref{night:P3K.96} and vanishes at its reference; this solve
therefore preserves the full reference value and every integral
column. Subtracting the target-sheet logarithm
\(kn f_\beta+kc_\lambda\delta\) gives exactly
\begin{equation}
 \Phi_\beta=A_\lambda^k B_\lambda^{j_{\alpha\beta}}\Phi_\alpha,
 \qquad \Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha.
\label{iv:k114:eq:R0E.74}
\end{equation}
The inverse is the inverse root map followed by the negative
translation at its inverse source point, with all reciprocal
line factors. These are the entire ordinary/cap gluing arrows used
in the construction. Their finite roots extend by
\eqref{iv:k114:eq:R0E.59}--\eqref{iv:k114:eq:R0E.71} on the infinity
disc. The map on the finite III disc is \eqref{iv:k114:eq:R0E.2};
the map on the infinity annulus is \eqref{iv:k114:eq:R0E.59}.
Each lands on the original source \eqref{iv:k114:eq:R0E.1} and
pulls back its base functions and reference periods by the displayed
coordinates on that domain.

The cap quotient and its normalized root pullback are related by
an explicit map. Put
\(\mathcal Q=N_a^\times/\langle B_\lambda\rangle\) and
\(\mathcal X_{\rm cap}=N_a^\times/\langle A_\lambda\rangle\).
Because \(A_\lambda^m=B_\lambda^n\) and \(n=\pm1\),
the kernel of the finite root action is
\(\langle A_\lambda^m\rangle=\langle B_\lambda\rangle\).
The full source and line map is
\begin{equation}
 \begin{aligned}
 \jmath:\mathcal Q&\longrightarrow
  \operatorname{Norm}\{(x,z)\in\mathcal X_{\rm cap}\times\mathbb C:
                       q_\infty(x)=z^m\},\\
 [u]_{B_\lambda}&\longmapsto([u]_{A_\lambda},z(u)).
 \end{aligned}
 \label{iv:k114:eq:root-pullback}
\end{equation}
On the punctured disc choose a cap lift \(u\) with
\(z(u)=\zeta_m^jz\). The inverse is
\(([u]_{A_\lambda},z)\mapsto[A_\lambda^{-j}u]_{B_\lambda}\).
Changing that lift changes its representative by a power of
\(B_\lambda\). This finite map is an isomorphism on the punctured
disc, and the normality of \(\mathcal Q\) identifies the normalization on
the whole disc. The Cartier arrows in \eqref{iv:k114:eq:R0E.65} and \eqref{iv:k114:eq:R0E.68} give its
line coordinates and their inverses through the section graphs.
An endpoint acts on the fibre product by its cap map and the
identity on \(z\). The map \(\jmath\) carries that map and its
inverse to a canonical base-fixing map on \(\mathcal Q\).

\paragraph{The intrinsic base and the full period module.}\phantomsection\label{iv:k114:part:periods}

Use \cref{night:P3F.46} with
\((m_6,n_6)=(m,n)\) and \((m_2,n_2)=(1,0)\).
Its integer \(D=m_2n_6+m_6n_2\) is \(n=\pm1\).
Choose its ordinary Hom section to be the full
\(B_{\rm sel}=(q/t^3)B_{a,b}\) constructed here, and choose
its root lifts and annular reference as in
\hyperref[iv:k114:part:infinity]{the infinity-root construction}. At the finite site,
\(A_2=1\) and the primitive contraction \(H_2=B_\lambda\);
the source, nonzero line and their quotient are the given
order-one, norm-zero filling. Thus the identity maps on the
ordinary source/line charts, the displayed root/Cartier maps
and the full annular squares identify this construction with
that input of \cref{night:P3F.46}. The inverse arrows are the
reciprocal root/Cartier maps and the inverse annular squares.

For an arbitrary prescribed lattice-basis fan, the common
blowups and the two ruling contractions of
\cref{night:P3F.35} agree with the identity off the chosen
compact cusp curve. Their exceptional divisor has degree
\(-1\) on either ruling, so each added integral degree-two
and degree-four summand is primitive. The resulting
cohomology comparison gives
\(H^2(\mathcal X;\mathbb Z)=H^4(\mathcal X;\mathbb Z)=0\)
for each fan. The proper compact family and the common strict
contraction use the given scalar, character and reference.

The regular fibre is the compact connected two-torus of the
point-line suspension. At each special component the original
base map on a generic transverse disc is a positive integral
power times a unit; an extending root of the unit makes it
exactly \(t-t_0=u^e\). These are precisely the hypotheses
used in the divisor and Laurent-series proof of the
\hyperref[iv:k79:part:1]{intrinsic-base result} in
\cref{night:P3K.79}, through
\eqref{iv:k79:eq:field-pullback}. That argument applies to
the source and target completed objects and gives the field map
\begin{equation}
 \pi^*:\mathbb C(t)\xrightarrow{\ \sim\ }\mathbb C(\mathcal X),
       \qquad f\longmapsto f\circ\pi.
 \label{iv:k114:eq:field-pullback}
\end{equation}
Its inverse assigns the unique meromorphic descent on the base.
An endpoint and its inverse consequently induce a Möbius map
\(\chi\) with
\(\pi_{\rm target}F=\chi\pi_{\rm source}\), including
all special fibres.

We identify the full source quotient before restricting this base map.
On a regular source disc choose its Abel representative
\(g\), period \(\tau\), and write
\begin{equation}
 Z=e^{2\pi iz},\quad Q=e^{2\pi i\tau},\quad P=e^{2\pi ig},
 \quad f_P(Z;Q)=\frac{\Theta(Z/P;Q)}{\Theta(Z;Q)},\quad
 V_{\rm pt}=f_{P^a}(Z;Q)v_M.
\label{iv:k114:eq:R0E.35}
\end{equation}
Here \(v_M\) is the coefficient in the canonical meromorphic point
section; its two Cartier modules, and the reciprocal arrow in
each, define \eqref{iv:k114:eq:R0E.35} through the section points. The theta product
satisfies \(f_P(QZ)=P f_P(Z)\). In particular the four periods of
the completed torus, in the order
\((\gamma,e_1,e_2,\delta)\), are
\begin{equation}
 \gamma=(-bg,\varpi),\quad e_1=(1,0),\quad
 e_2=(\tau,ag),\quad\delta=(0,1).
\label{iv:k114:eq:R0E.36}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.12}
\endgroup
\end{equation}
The entire suspension multiplier defining \(\varpi\) is
\begin{equation}
 \lambda\frac q{t^3}B_{a,b}(p)
       \frac{f_{P^a}(P^{-b}Z;Q)}{f_{P^a}(Z;Q)}.
\label{iv:k114:eq:R0E.37}
\end{equation}
Its ratio with the translation lift having the same constant factors
is an invertible function on the compact elliptic fibre, so it is a
base constant. \eqref{iv:k114:eq:R0E.37} specifies that whole constant, including every
Miller and selected-height factor. The tensor-frame dictionary is
\begin{equation}
 V_{\rm tensor}=f_P(Z)^a f_a(p)^{-1}v_M
        =C_a(t)V_{\rm pt},\qquad
 C_a(t)=\frac{f_P(Z)^a}{f_a(p)f_{P^a}(Z)}.
\label{iv:k114:eq:R0E.38}
\end{equation}
The full divisor identity proves independence of the source point;
its value and its logarithm continuation remain in \(\varpi\).

The period-coordinate changes are as follows.
For \(g'=g+\mu+\nu\tau\), \(\mu,\nu\in\mathbb Z\), the entire
point coefficient changes by
\begin{equation}
 V'_{\rm pt}=(-Z/P^a)^{a\nu}
              Q^{-a\nu(a\nu+1)/2}V_{\rm pt}.
\label{iv:k114:eq:R0E.39}
\end{equation}
The theta identity
\(\Theta(Q^{-N}x)=(-x)^NQ^{-N(N+1)/2}\Theta(x)\),
with \(N=a\nu\), proves this full factor. Its inverse
linear map is
\(\left(\begin{smallmatrix}1&0\\-a\nu&1\end{smallmatrix}\right)\).
It pulls the new vectors to
\begin{equation}
 e'_1=e_1-a\nu\delta,\quad e'_2=e_2+a\mu\delta,\quad
 \gamma'=\gamma-b\mu e_1-b\nu e_2+c\delta,\quad
 c=\varpi'-\varpi+ab\nu(2g+\mu+\nu\tau)\in\mathbb Z.
\label{iv:k114:eq:R0E.40}
\end{equation}
For \(A=\left(\begin{smallmatrix}p&q_0\\r_0&s_0\end{smallmatrix}\right)
\in SL_2(\mathbb Z)\), set \(L=p+r_0\tau\). The full source/line map is
\begin{equation}
 z'=z/L,\quad \tau'=(q_0+s_0\tau)/L,\quad g'=g/L,
 \quad w'=w-a r_0gz/L+c_A,
\label{iv:k114:eq:R0E.41}
\end{equation}
where its entire constant is fixed by
\begin{equation}
 e^{2\pi i c_A}=
 \frac{f_{e^{2\pi iag'}}(e^{2\pi iz'};e^{2\pi i\tau'})}
 {f_{P^a}(Z;Q)}\exp(2\pi i a r_0gz/L).
\label{iv:k114:eq:R0E.42}
\end{equation}
The divisor and both period factors cancel, making this the stated
constant; evaluating it at an ordinary point fixes its full value.
Its inverse is
\begin{equation}
 \begin{gathered}
 L=(s_0-r_0\tau')^{-1},\qquad
 \tau=\frac{p\tau'-q_0}{s_0-r_0\tau'},\qquad g=Lg',\\
 z=Lz',\qquad w=w'+a r_0g z'-c_A.
 \end{gathered}
 \label{iv:k114:eq:period-coordinate-inverse}
\end{equation}
The constant \(c_A\) is the full value in
\eqref{iv:k114:eq:R0E.42}. The vectors \(p e_1+r_0e_2,q_0e_1+s_0e_2\) go exactly to the two new
elliptic periods. The resulting entire lattice monodromy is
\begin{equation}
 M_\alpha=\begin{pmatrix}
 1&0&0\\ b v_\alpha&A_\alpha&0\\
 c_\alpha&a v_\alpha^t J A_\alpha&1
 \end{pmatrix},\quad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\label{iv:k114:eq:R0E.43}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.13}\label{iv:k114:eq:R0P.13}
\endgroup
\end{equation}
\begin{equation}
 v_{\alpha\beta}=v_\alpha+A_\alpha v_\beta,\qquad
 c_{\alpha\beta}=c_\alpha+c_\beta+
                  ab v_\alpha^tJA_\alpha v_\beta.
\label{iv:k114:eq:R0E.44}
\end{equation}
The integral central cochain is the one from the full functions;
none of its entries is prescribed to vanish.

The rational Abel class in \eqref{iv:k114:eq:R0E.43} is nonzero. Indeed a rational
coboundary, multiplied by an integer and its full period cochain,
would give a single-valued holomorphic Lie logarithm of \(NG\).
Multiply \(N\) further by six to put it in every identity component.
At the III fibre \eqref{iv:k114:eq:R0E.4} puts \(2G'\) in the formal neighbourhood of
\(O\), with \(\tau(2G')=2z/(1+8z^4)\). The root formal logarithm
has deck weight \(i\); its quotient by \(z\), by \eqref{iv:k114:eq:R0E.3}, is an
extending logarithm in the original finite Lie frame. The difference
from this single-valued logarithm is an invariant elliptic
period. The central quartic action on \(dX/(2Y)\) has eigenvalue
\(i\), so it has no nonzero invariant period. At the selected I1,
the invariant annular period extends, by integration of the invariant differential in \(xy=q\).

At original infinity the exact good cubic is
\(Y^2=X^3+zX+1\). The section \(3G'\) has root logarithm
\(-z^2/8+O(z^5)\). The original minimal differential is
\(\omega_0=z^{-2}\omega_{\rm good}\); thus division by \(z^2\)
gives its extending original logarithm. There is no invariant
elliptic period under its order-three central action. Consequently
that logarithm is a global section of the Lie line.
Since \(x_0=q_\infty^2x,y_0=q_\infty^3y\),
\(\omega_0=q_\infty^{-1}\omega_t\). Its coefficient transition
is \(u_0(q_\infty)=q_\infty^{-1}u_t(q_\infty^{-1})\). An entire \(u_t\) satisfying this
is \(O(t^{-1})\) at infinity, hence zero. The Lie line is
\(\mathcal O(-1)\) by this explicit transition. On the other hand
\(3G\) has original central additive coordinate
\(-x_0/y_0=-1/8\); all its nonzero integral multiples are nonzero.
Thus \(G\) is not torsion and the rational Abel class cannot vanish.

The invariant integral subgroups of \eqref{iv:k114:eq:R0E.43} are
\begin{equation}
 \Lambda^{\pi_1}=\mathbb Z\delta,\qquad
 (\Lambda^*)^{\pi_1}=\mathbb Z\psi,\quad
 \psi(\gamma)=1,\quad\psi(e_1)=\psi(e_2)=\psi(\delta)=0.
\label{iv:k114:eq:R0E.45}
\end{equation}
An invariant vector with \(\gamma\)-coefficient \(z\) would solve
\((A_\alpha-I)u+bzv_\alpha=0\). The nonzero Abel class forces
\(z=0\), and infinity has no elliptic invariant vector, so \(u=0\).
The dual equation, using
\(w^tJ(A-I)=(w-Aw)^tJA\), gives the second assertion. Primitivity follows
from the nonzero-line cover with lattice
\(\langle e_1,e_2,\delta\rangle\), whose primitive extra deck is
\(\gamma\).

An endpoint intertwines these invariant groups even before the base
map is fixed. On each regular fibre its lifted derivative is periodic
for the complete lattice, hence constant. Complex linearity and
\(F_*\delta=\epsilon\delta\) give the affine map and inverse
\begin{equation}
 (z,w)\mapsto(Az+z_0,Cz+\epsilon w+w_0),\qquad
 (z',w')\mapsto
 ((z'-z_0)/A,\epsilon(w'-w_0-C(z'-z_0)/A)).
\label{iv:k114:eq:R0E.46}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.14}
\endgroup
\end{equation}
Here \(A\ne0\) and \(\epsilon=\pm1\). The preserved subgroup
\(\ker\psi\) gives a degree-one elliptic source map, with complete
integer matrix
\begin{equation}
 \begin{pmatrix}p&q_0&0\\ r_0&s_0&0\\u&v&\epsilon\end{pmatrix},
 \quad A=p+r_0\tau(\chi(t)),\quad
 A\tau(t)=q_0+s_0\tau(\chi(t)),\quad ps_0-q_0r_0=1.
\label{iv:k114:eq:R0E.47}
\end{equation}
\begin{equation}
 \begin{gathered}
 K_{\rm per}=
 \begin{pmatrix}p&q_0&0\\r_0&s_0&0\\u&v&\epsilon\end{pmatrix},\qquad
 ps_0-q_0r_0=1,\\
 K_{\rm per}^{-1}=
 \begin{pmatrix}s_0&-q_0&0\\-r_0&p&0\\
 \epsilon(vr_0-us_0)&\epsilon(uq_0-vp)&\epsilon\end{pmatrix}.
 \end{gathered}
\label{iv:k114:eq:R0R.15}
\end{equation}

The determinant sign is positive because the first coordinate is a
nonzero complex-linear map. Thus the two period lattices are mapped
bijectively, with the displayed inverse. The original elliptic
quotient is identified through the point-line cyclic cover,
including all integers \(u,v,c_\alpha\).

Directly for \eqref{iv:k114:eq:R0E.1} the elliptic invariant is
\begin{equation}
                         j_0(t)=\frac{6912}{27t+4}.
\label{iv:k114:eq:R0E.48}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.14}
\endgroup
\end{equation}
\eqref{iv:k114:eq:R0E.46}--\eqref{iv:k114:eq:R0E.47} imply \(j_0(\chi(t))=j_0(t)\); substitution in this rational
function gives \(\chi(t)=t\). This treats every permitted base map,
including interchange of the marked branches, through this elliptic isomorphism.

\paragraph{The linear centralizer and the primitive source section.}\phantomsection\label{iv:k114:part:sections}

The rational elliptic monodromy centralizer is \(\mathbb QI\).
Its infinity matrix generates the quadratic field with polynomial
\(x^2+x+1\). The selected I1 has a nonzero unipotent nilpotent part,
so it cannot belong to that field. A non-scalar element of that field
generates it, proving the assertion for both monodromies together.
A matrix commuting with the full \eqref{iv:k114:eq:R0E.43} preserves \eqref{iv:k114:eq:R0E.45} and has form
\[
 \mathcal Z=\begin{pmatrix}s_0&0&0\\u&A&0\\c&w&t_0\end{pmatrix}.
\]
The middle block is \(A=eI\). Its middle-left equation is
\((I-A_\alpha)u=b(s_0-e)v_\alpha\), so the nonzero Abel class gives
\(s_0=e,u=0\). The lower-middle equation is the dual Abel coboundary
with coefficient \(a(e-t_0)\), giving \(t_0=e,w=0\). All remaining
central-cochain equations are satisfied exactly by
\begin{equation}
                             \mathcal Z=eI+c\delta\psi.
\label{iv:k114:eq:R0E.49}
\end{equation}
Integral unimodularity gives \(e=\pm1,c\in\mathbb Z\).
\phantomsection\label{iv:k114:claim:fixed-period-centralizer}
For an automorphism of one object, compare the same four period
vectors. Its complex-linear realization then excludes \(c\ne0\):
subtracting \(eI\) would have real rank one, whereas a nonzero
complex-linear map has even real rank. Thus this automorphism
has linear part \(I\) or \(-I\), with its full affine displacement.
For scalar endpoints the integer \(c\) enters the
comparison of source and target suspension periods in
\hyperref[iv:k114:part:scalar]{the scalar-endpoint argument}.

For an automorphism of a single completed object the negative part
is excluded geometrically. It has sixteen transverse fixed points
on each regular two-torus, since its vertical fixed-point equation
is multiplication by two. The global equalizer with identity
is a closed analytic set in the compact threefold. An irreducible
component through a regular fixed point has dimension one and is the
proper analytic closure of a horizontal fixed curve. Its normalization
maps to the original base with positive degree. Pairing it with
\(\pi^*[\omega_{\mathbb P^1}]=0\) in \(H^2(\mathcal X)\) gives zero, while
integration of this positive base form gives positive degree. This
contradiction uses the full cap-completed map. Negative isomorphisms
between two scalar cut endpoints will be treated by their annular continuation in \hyperref[iv:k114:part:negative]{the negative-lift argument}.

An identity-linear endpoint lifts on the regular locus to the cyclic
nonzero-line cover, commuting with its generator \(B_\lambda\).
At the ordinary III disc, \eqref{iv:k114:eq:R0E.26}--\eqref{iv:k114:eq:R0E.34} give that cover as the invertible
contraction on the resolved point line. A nonzero line vector
over the \(O\)-section on the base disc kills the base meridian.
Generic-fibre loops therefore generate after the vanishing-cycle
relations, all in \(\ker\psi\). The preserved fibre homomorphism
extends and the covering-space lift is single valued through that
whole disc. Its source projection evaluated at this \(O\)-vector
is an extending section. The same argument applies to any ordinary
smooth or nodal source disc, with both Cartier modules.

At the selected node write its entire periods
\label{layout:IV:2}
\begin{equation}
\begin{gathered}
H:(Z,V,q)\mapsto(QZ,\alpha V,q),\qquad
 B:(Z,V,q)\mapsto(P^{-b}Z,q\eta V,q),\quad
 \\
Q=\kappa q,\quad\alpha=P^a.
\end{gathered}
\label{iv:k114:eq:R0E.50}
\end{equation}
The functions \(\kappa,\alpha,P,\eta\) are the nonzero
units of \eqref{iv:k114:eq:R0E.35}--\eqref{iv:k114:eq:R0E.38}; the height factor is \(Q=\kappa q\). The source normalization of the selected fibre
is \(w=y/(x-2/9)\), with branches \(\pm\sqrt{2/3}\). Taking
\(Z=(w-\sqrt{2/3})/(w+\sqrt{2/3})\) gives
\begin{equation}
             P(0)=\frac{2-\sqrt6}{2+\sqrt6}=-5+2\sqrt6.
\label{iv:k114:eq:R0E.51}
\end{equation}
The full functions \(P(q),Q(q)\) remain in \eqref{iv:k114:eq:R0E.50}. In a cone chart
\(q=z_0z_1z_2\), the image of a section has nonnegative coordinate
orders summing to one. Its two torus characters thus have integral
orders. The height vectors of \(H\) and \(B\) are the two
primitive coordinate generators, so a \(H^rB^k\) reindex
removes them. With all these unit factors, the endpoint and inverse
then give extending units \(K(q),C(q)\). On every character their
map and inverse are
\begin{equation}
 Z^uV^vq^d\mapsto K(q)^uC(q)^v Z^uV^vq^d,
 \qquad Z^uV^vq^d\mapsto K(q)^{-u}C(q)^{-v}Z^uV^vq^d.
\label{iv:k114:eq:R0E.52}
\end{equation}
They are maps on every prescribed cone, with \(q\) unchanged.
The integer \(k\) in this deck reindex enters the divisor equation below.

At infinity, \eqref{iv:k114:eq:root-pullback} and its inverse
carry the endpoint to the root quotient by \(B_\lambda\), fixing
\(z\).
The nonzero-line lift has commutator \(B_\lambda^k\) with the full
cap generator. Iterating \(m\) times gives \(B_\lambda^{mk}=1\)
because the lift already commutes with \(B_\lambda^n\). Strict
contraction gives infinite order, hence \(k=0\). This commutation includes the
finite character. Evaluation extends the source section through
the root and its Cartier graph. The local lifts away from
the selected point differ by integer suspension powers. Their
orbifold base is \(\mathbb P^1\setminus\{t_c\}\) with its one
order-\(m\) cap. Its fundamental group is finite cyclic, so its
homomorphism to the integer deck group is zero. Removing this
cocycle by its deck powers gives a global source section.

We identify its section group integrally on this source. The rational
chart \(UV=x^2(x-1/4)\), with
\(t=(V-U-x)/2\), is the original surface. Resolving its A1 point
gives the rational elliptic surface. The fibres are IV*, III
and I1, with Euler sum \(8+3+1=12\); its intersection lattice is
unimodular of rank ten. In the A1 tangent cone
\(UV=-x^2/4\), the section \(G\) has direction
\([x:U:V]=[0:0:1]\), off the strict fibre plane \(V-U-x=0\).
It therefore meets the nonidentity III component once, away from
the tangency; \(O\) meets the identity component. The two sections
are disjoint. At infinity the cubic root has the distinct
fixed sections \((0,1)\) and \(O\), with quotient weights \((2,1)\)
and rays \((2/3,1/3),(1/3,2/3)\). Their two resolved arms are
disjoint. Label the E6 components as in the root charts, with edges
\((0,1),(1,2),(2,3),(3,4),(2,5)\) and \(G\) meeting component 0.
The positive Cartan matrix is
\begin{equation}
 A=\begin{pmatrix}
 2&-1&0&0&0&0\\-1&2&-1&0&0&0\\
 0&-1&2&-1&0&-1\\0&0&-1&2&-1&0\\
 0&0&0&-1&2&0\\0&0&-1&0&0&2
 \end{pmatrix},\quad
 A^{-1}e_0=(4/3,5/3,2,4/3,2/3,1)^t.
\label{iv:k114:eq:R0E.53}
\end{equation}
The nonidentity III block is \((2)\), with intersection vector 1.
The two corrections are \(4/3,1/2\); \(G\cdot O=0\), so
\(h(G)=2-4/3-1/2=1/6\). Both section self-intersections are \(-1\)
from the already identified Lie line. Let \(\mathscr S\) denote the resolved rational source.
In the ordered divisor tuple
\(\mathcal D=(O,F,C_0,\ldots,C_5,C_{\rm III},G)\),
the complete intersection matrix is
\begin{equation}
 \Gamma=
 \begin{pmatrix}
 -1&1&0&0&0\\
 1&0&0&0&1\\
 0&0&-A&0&e_0\\
 0&0&0&-2&1\\
 0&1&e_0^t&1&-1
 \end{pmatrix},\qquad
 \det A=3,\quad \det \Gamma=-1.
 \label{iv:k114:eq:source-Gram}
\end{equation}
The middle block has size six, and \(e_0=(1,0,\ldots,0)^t\).
The map
\begin{equation}
 \mathbb Z^{10}\longrightarrow\operatorname{NS}(\mathscr S),
 \qquad (c_i)\longmapsto\sum_i c_i\mathcal D_i
 \label{iv:k114:eq:source-basis}
\end{equation}
has full rank and index one because the source lattice is
unimodular and \(\det \Gamma=-1\).
Its inverse is explicit. For a class \(D\), put
\(d_i=D\cdot\mathcal D_i\), and write
\(d_C=(d_{C_0},\ldots,d_{C_5})^t\). With \(u=A^{-1}e_0\),
\begin{equation}
 \begin{aligned}
 c_G&=6(d_O+d_F-d_G)
       -(8,10,12,8,4,6)d_C-3d_{\rm III},\\
 c_O&=d_F-c_G,\qquad c_F=d_O+c_O,\qquad
 c_{\rm III}=(c_G-d_{\rm III})/2,\\
 c_C&=A^{-1}(e_0c_G-d_C).
 \end{aligned}
 \label{iv:k114:eq:source-basis-inverse}
\end{equation}
These are \(\Gamma^{-1}(d_i)\); its entries are integral.
Restriction to the generic elliptic fibre sends \(D\) to
\(D|_{E_\eta}-(D\cdot F)[O_\eta]\) in
\(\operatorname{Pic}^0(E_\eta)=E_\eta(\mathbb C(t))\).
Its kernel is generated by \(O,F\) and the seven fibre components,
and the last basis vector maps to \(G\). Thus the quotient by
the first nine classes is exactly \(\mathbb ZG\). A section
maps back to its divisor class in this quotient.
The extending section above is consequently \(jG\),
\(j\in\mathbb Z\).

\paragraph{The faithful physical scalar group.}\phantomsection\label{iv:k114:part:automorphisms}

For \(a=2,6\), the point-line multiplier is
\begin{equation}
 B_{a,1}(p)=f_2(p)^a\frac{f_a(p-G)}{f_a(p)},\qquad
 B_{a,b}=U_G^{-b},\qquad B_{\rm sel}=(q/t^3)B_{a,b}.
\label{iv:k114:eq:R0E.54}
\end{equation}
An ordinary endpoint lift covering \(+jG\) differs from the \(U_G^j\) by a base function \(f(t)\), because their ratio on a
compact elliptic fibre is a holomorphic nonzero function. Its
extension is meromorphic in the finite and root Cartier
modules. \eqref{iv:k114:eq:R0E.52} gives its integral order at the selected node, so
\(f\) is a rational base function.

The exact coefficient orders, with the root order measured in
\(z^m=q_\infty\), are
\begin{equation}
\begin{array}{c|ccc}
 &t=0&z=0&q=0\\ \hline
 U_G&-3/b&2m/b&0\\
 f&3j/b&-2mj/b&-L.
\end{array}
\label{iv:k114:eq:R0E.55}
\end{equation}
The first column is \eqref{iv:k114:eq:R0E.26}--\eqref{iv:k114:eq:R0E.34}, including the tangency and both
Cartier modules. The root column follows from the entire pullbacks
\begin{equation}
 \begin{array}{c|c|c}
 (a,b;m)& B_{a,1}&\text{central root Hom coefficient}\\ \hline
 (2,3;3l)&z^{-2l}B'_{2,1}&B'_{2,1}=-X\text{ in the canonical point frame}\\
 (6,1;3l+2)&z^{-6(l+1)}B'_6&B'_6/z^2\longrightarrow4 .
 \end{array}
\label{iv:k114:eq:R0E.56}
\end{equation}
The root graph and strict-section arrows giving these expressions
are given in \hyperref[iv:k114:part:infinity]{the infinity-root construction}. These full maps prove the extension at their section points. The third column is the \(B^L\)
reindex in \eqref{iv:k114:eq:R0E.52}. At every other finite irreducible fibre the Hom
numerator and denominator have equal generic order; none of the
remaining Miller factors contains that fibre. Thus there are no
other base divisors. Their degree equation is
\begin{equation}
 3j/b-2j/b-L=0,\qquad j=bL,\qquad
 f=c(t^3/q)^L,\qquad f U_G^{bL}=c B_{\rm sel}^{-L}.
\label{iv:k114:eq:R0E.57}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.15}
\endgroup
\end{equation}
The full quotient deck is \(B_\lambda=\lambda B_{\rm sel}\), so
this last map is exactly multiplication by \(c\lambda^L\) on
the point line. It extends through the original source,
root, fan and cap by their complete coefficient maps and commutes
with their annular square. Conversely this physical action gives
those holomorphic automorphisms. Its kernel is trivial:
an identity physical scalar would equal one fixed integral deck
power on the connected nonzero-line cover; that power translates
the source by \(-LbG\). The proven non-torsion of \(G\) forces
\(L=0\), and its scalar is one. Therefore on every object \eqref{iv:k114:eq:R0E.22},
\begin{equation}
                  \operatorname{Aut}_{\rm hol}(\mathcal X)
                        =\mathbb C^*_{\rm physical}.
\label{iv:k114:eq:R0E.58}
\end{equation}
The group on the right is connected by its scalar paths.
All selected fan markings and finite character data in this equality
are the ones specified at the outset.

\paragraph{The scalar family and its primitive endpoints.}\phantomsection\label{iv:k114:part:scalar}

Let \(R^m=\lambda\) be the scalar root; \(t\) is the source
coordinate. Starting at the prescribed reference, set
\begin{equation}
 \lambda_\theta=e^{2\pi i\theta}\lambda_*,
 \quad R_\theta=e^{2\pi i\theta/m}R_*,
 \quad B_\theta=e^{2\pi i\theta}B_*,
 \quad A_\theta=e^{2\pi i n\theta/m}A_*.
\label{iv:k114:eq:R0E.75}
\end{equation}
On its labelled reference sectors let \(J_\alpha\) be the integer representative with \(J_\beta-J_\alpha=j_{\alpha\beta}\).
The entire scalar family is
\begin{equation}
 \Phi_{\theta,\alpha}
 =e^{2\pi i n\theta s_\alpha/m}
    B_\theta^{J_\alpha}
      (B_*^{-J_\alpha}\Phi_{*,\alpha}).
\label{iv:k114:eq:R0E.76}
\end{equation}
This formula uses the source-dependent periods \(\Pi,\Lambda\)
and their reference integers. On an overlap its two extra factors
are \(e^{2\pi i n\theta k/m}\) and
\(e^{2\pi i\theta j_{\alpha\beta}}\), giving exactly the
\eqref{iv:k114:eq:R0E.74} squares for \(A_\theta,B_\theta\). All reciprocal factors
give its inverse. At an integral winding \(J\),
\begin{equation}
 B_{\theta+J}=B_\theta,\qquad
 \Phi_{\theta+J,\alpha}=z^{nJ}\Phi_{\theta,\alpha}.
\label{iv:k114:eq:R0E.77}
\end{equation}
The suspension factors have ratio
\(e^{2\pi iJ J_\alpha}=1\), after their integers have been carried.

Every scalar endpoint fixes the original base by \eqref{iv:k114:eq:R0E.45}--\eqref{iv:k114:eq:R0E.48}.
The scalar family gives the full period transport. In the frame
of \eqref{iv:k114:eq:R0E.35}--\eqref{iv:k114:eq:R0E.37} it fixes \(e_1,e_2,\delta\) and sends
\(\gamma_*=(-bg,\varpi_*)\) to
\(\gamma_\theta=(-bg,\varpi_*+\theta)\).
Equations \eqref{iv:k114:eq:R0E.73}--\eqref{iv:k114:eq:R0E.74} and \eqref{iv:k114:eq:R0E.76} carry this transport through the
same source and line period columns, including their integer
cochains. Hence the endpoint intertwines the full matrices
\eqref{iv:k114:eq:R0E.43} in these marked bases, and its integral lattice matrix is
\(\mathcal Z=eI+c\delta\psi\), \(e=\pm1\), \(c\in\mathbb Z\).
The two complex-independent vectors \(e_1,\delta\) force its
complex-linear map to be \(eI\). On the full suspension vector,
\begin{equation}
 e\gamma_{\rm source}=e\gamma_{\rm target}+c\delta,
 \qquad c=-e(\varpi_{\rm target}-\varpi_{\rm source}).
 \label{iv:k114:eq:scalar-period-map}
\end{equation}
Its suspension equation therefore says
\begin{equation}
             e(\varpi_{\rm target}-\varpi_{\rm source})\in\mathbb Z.
\label{iv:k114:eq:R0E.78}
\end{equation}
All source, height and Cartier factors in \eqref{iv:k114:eq:R0E.37} agree. Their
remaining difference is the logarithm of the original scalar
ratio, so the two scalar values are equal. Its scalar path has
integral winding \(J\), and its ordinary linear part is one of
the two signs. The integer in \eqref{iv:k114:eq:R0E.78} is its suspension
lift change.

A positive endpoint has ordinary lift \(f(t)U_G^j\) by the complete
source/cover argument. \eqref{iv:k114:eq:R0E.77} gives its full extra root factor
\(z^{nJ}\). Consequently the three divisor equations become
\begin{equation}
 \operatorname{ord}_0f=3j/b,\qquad
 \operatorname{ord}_{t_c}f=-L,\qquad
 m\operatorname{ord}_\infty f+2mj/b+nJ=0.
\label{iv:k114:eq:R0E.79}
\end{equation}
There are no other base divisors, by \eqref{iv:k114:eq:R0E.26}--\eqref{iv:k114:eq:R0E.34} and \eqref{iv:k114:eq:R0E.56}.
Their degree yields
\begin{equation}
 3j/b-L+(-2mj/b-nJ)/m=0,\qquad
 j=bL+\frac{bnJ}{m},\qquad m\mid bJ.
\label{iv:k114:eq:R0E.80}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.17}
\endgroup
\end{equation}
Thus the possible positive windings are multiples of \(m\) in the
M6 row and of \(l\) in the M2 row. We now construct their primitive maps, including all cap characters.

For M2 the finite map \(S=tU_G\) extends by \eqref{iv:k114:eq:R0E.34}. At the selected
node its full point coefficient is
\begin{equation}
 C_S(t)=t\,B_{2,1}(p+G)^{-1}
              \frac{f_{P^2}(PZ;Q)}{f_{P^2}(Z;Q)}.
\label{iv:k114:eq:R0E.81}
\end{equation}
It is constant on the compact source fibre by the full Hom argument,
and both it and its reciprocal extend at \(q=0\). Its character map is \((Z,V)\mapsto(PZ,C_SV)\); on
\(Z^uV^vq^d\) the multiplier is \(P^uC_S^v\). It carries the same
fan with the unchanged height and complete units. Chronologically,
\begin{equation}
                    S^3=t^3U_G^3=qB_{\rm sel}^{-1}.
\label{iv:k114:eq:R0E.82}
\end{equation}
On the good root \eqref{iv:k114:eq:R0E.67}, define \(U'_G=(B'_{2,1})^{-1}\) with
\(B'_{2,1}(p)=\phi(p)\phi(p-G')\) and the full \(\phi\) of
\eqref{iv:k114:eq:R0E.69}. The coefficient of \(B'_{2,1}(p)\) at the central curve is
\(-X(p)\) in the canonical point frame. The full nonzero-vector map and inverse are
\begin{equation}
 \begin{aligned}
 U'_G(p,v_M)&=(p+G',B'_{2,1}(p+G')^{-1}v_M),\\
 (U'_G)^{-1}(p,v_M)&=(p-G',B'_{2,1}(p)v_M),\\
 B'_{2,1}(p+G')^{-1}\big|_0
       &=-1/X(p+G')=(Y+1)/(2X).
 \end{aligned}
\label{iv:k114:eq:R0R.18}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.19}\label{iv:k114:eq:R0CP.2}
\endgroup
\end{equation}
Here \(X(p+G')=2(1-Y)/X^2=-2X/(Y+1)\); thus the coefficient
is evaluated at the inverse source point. The Hom Cartier modules account for both maps' zeros and poles. Their
generic central order is zero, so each Hom map and its inverse
extend everywhere on the root. On the central good cubic the first translated point is
\begin{equation}
 X_1=-\frac{2X}{Y+1},\qquad Y_1=\frac{Y-3}{Y+1}.
\label{iv:k114:eq:R0CP.1}
\end{equation}
The next is
\(X_2=2X/(Y-1),Y_2=-(Y+3)/(Y-1)\), and the third is
the original point. The three inverse coefficients at their
chronological source points are
\[
 \frac{Y+1}{2X},\qquad-\frac{Y-1}{2X},\qquad-\frac1X.
\]
Their product is \((Y^2-1)/(4X^3)=1/4\). The opposite
threefold map has coefficient four. These are central
restrictions of the full Hom maps just extended.

The complete
ordinary/root coefficient square is
\begin{equation}
 f_2=z^{-l}\phi,\quad
 B_{2,1}=z^{-2l}B'_{2,1},\quad
                     U_G=z^{2l}U'_G .
\label{iv:k114:eq:R0E.83}
\end{equation}
It is read on the common graph \eqref{iv:k114:eq:R0E.68} with both correction
monomials and its source and translated point modules.

The full character computation is
\begin{equation}
 \phi(Dp)=\zeta_m^l\phi(p),\quad
 B'_{2,1}(Dp)=\zeta_m^{2l}B'_{2,1}(p),\quad
 U'_G D=\zeta_m^{-2l}D U'_G.
\label{iv:k114:eq:R0E.84}
\end{equation}
The source translations of \(U'_G\) and the full norm lift
\(\widetilde T\) commute. In a common constant-factor point frame
both line coefficients are base constants, specified by their
entire rational maps; their lifted affine translations thus
commute, including their complete values. The root \(\varrho^{1/m}\)
is also a base function. With
\(A_R=R^n\zeta_m^d\widetilde T^{\,n}D\), this gives the exact square
\begin{equation}
       (U'_G)^n A_R=\zeta_m^{-2ln}A_R(U'_G)^n
                    =\zeta_m^{ln}A_R(U'_G)^n .
\label{iv:k114:eq:R0E.85}
\end{equation}

For the positive scalar winding \(J=l\), so \(R\mapsto\zeta_3R\),
the forward endpoint is
\begin{equation}
 E_R^{\rm ord}=(R^{-l}tU_G)^n,\qquad
 E_R^{\rm cap}=(R^{-l}U'_G)^n.
\label{iv:k114:eq:R0E.86}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.19}\label{iv:k114:eq:R0P.20}
\endgroup
\end{equation}
For \(n=-1\) these are the inverse maps with the reciprocal
at the inverse source point. They satisfy, with the entire
character \(d\),
\begin{equation}
 E_R^{\rm cap}A_R=A_{\zeta_3R}E_R^{\rm cap},\qquad
 \Phi_{\theta+l}E_R^{\rm ord}\Phi_\theta^{-1}
 =z^{nl}R^{-ln}t^n z^{2ln}(U'_G)^n
 =E_R^{\rm cap}.
\label{iv:k114:eq:R0E.87}
\end{equation}
The last cancellation uses precisely the original \(t=z^{-3l}\).
Its inverse square has the same units and all reference
periods. Therefore \eqref{iv:k114:eq:R0E.86} is a holomorphic endpoint on each
prescribed fan and on the full completed object.

The three chronological endpoints use
\(R,\zeta_3R,\zeta_3^2R\). Their scalar factors multiply to
\(\lambda^{-n}\), including the successive phases. Their full
composites are
\begin{equation}
 \begin{split}
 E_{\zeta_3^2R}^{\rm ord}E_{\zeta_3R}^{\rm ord}E_R^{\rm ord}
     &=\lambda^{-n}S^{3n}=q^n B_\lambda^{-n},\\
 E_{\zeta_3^2R}^{\rm cap}E_{\zeta_3R}^{\rm cap}E_R^{\rm cap}
     &=\lambda^{-n}(U'_G)^{3n}=h^n B_\lambda^{-n}.
 \end{split}
\label{iv:k114:eq:R0E.88}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0P.21}
\endgroup
\end{equation}
Let
\begin{equation}
 \pi_{\rm ord}:M_2^\times\longrightarrow
       M_2^\times/\langle B_\lambda\rangle,\qquad
 \pi_{\rm cap}:N_2^\times\longrightarrow
       N_2^\times/\langle B_\lambda\rangle
 \label{iv:k114:eq:endpoint-quotients}
\end{equation}
be the nonzero-line quotient projections. They satisfy
\(\pi_{\rm ord}B_\lambda^{-n}=\pi_{\rm ord}\) and
\(\pi_{\rm cap}B_\lambda^{-n}=\pi_{\rm cap}\), so \eqref{iv:k114:eq:R0E.88} gives
\begin{equation}
 \begin{aligned}
 \pi_{\rm ord}E_{\zeta_3^2R}^{\rm ord}E_{\zeta_3R}^{\rm ord}E_R^{\rm ord}
       &=q^n\pi_{\rm ord},\\
 \pi_{\rm cap}E_{\zeta_3^2R}^{\rm cap}E_{\zeta_3R}^{\rm cap}E_R^{\rm cap}
       &=h^n\pi_{\rm cap}.
 \end{aligned}
 \label{iv:k114:eq:projected-endpoint-norm}
\end{equation}
The directed finite square \eqref{iv:k114:eq:R0E.87} descends the second identity
through the remaining finite quotient; its source, root, fan and
annular arrows extend the two projected identities.
Thus on the quotient their endpoint is the canonical
\(q^n/h^n\) pair. In the M6 row this pair itself is the primitive
endpoint at \(J=m\): \eqref{iv:k114:eq:R0E.77} gives
\(z^{nm}q^n=(q_\infty q)^n=h^n\) on the overlap, with inverse
at the return. In the marked period bases this primitive
map has
\begin{equation}
 \gamma_{\rm target}=\gamma_{\rm source}+m\delta,
 \qquad \mathcal Z=I-m\delta\psi,
 \label{iv:k114:eq:primitive-lattice}
\end{equation}
while its fibre derivative is \(I\), as \eqref{iv:k114:eq:R0E.78} and
\eqref{iv:k114:eq:scalar-period-map} require. Its selected zero is carried by the \(B_\lambda^n\) reindex and reciprocal full source/line unit.
Specifically in \eqref{iv:k114:eq:R0E.50},
\(q^n=B_\lambda^n(P^{bn},\eta^{-n})\); this latter ordered pair
means its source and line torus-unit map. Its character
arrows and inverses extend on every selected cone. Thus the zero
extends by that quotient square, for either sign.
Chronological powers and inverses of these primitive maps give
every positive-part winding in \eqref{iv:k114:eq:R0E.80}.

\paragraph{Single-valued negative lifts and the winding groups.}\phantomsection\label{iv:k114:part:negative}

The negative argument uses the selected inversion and the
whole annular reference. On \eqref{iv:k114:eq:R0E.50} let
\begin{equation}
                    I(Z,V,q)=(Z^{-1},V^{-1},q).
\label{iv:k114:eq:R0E.89}
\end{equation}
It satisfies \(IH=H^{-1}I\) and \(IB=B^{-1}I\), with all coefficient
functions evaluated at the unchanged \(q\). For a periodic fan of
basis \((u,v)\), negation sends its triangle
\(\operatorname{conv}(p,p+u,p+u+v)\) to
\(\operatorname{conv}(p',p'+v,p'+u+v)\), where
\(p'=-p-u-v\). This is the other triangle of the same periodic fan.
The full chart arrows can be read directly. With
\(\Omega=\kappa P^{-b},\Xi=\alpha\eta\), the representative
\(HBI\) sends
\begin{equation}
 (\xi_0,\xi_1,\xi_2)\mapsto(\Omega\Xi\xi_0,\Xi^{-1}\xi_2,
                         \Omega^{-1}\xi_1),\qquad
 (\eta_0,\eta_1,\eta_2)\mapsto((\Omega\Xi)^{-1}\eta_0,
                          \Omega\eta_2,\Xi\eta_1).
\label{iv:k114:eq:R0E.90}
\end{equation}
The first source chart has \(q=\xi_0\xi_1\xi_2,Z=\xi_1,V=\xi_2\), the second
\(q=\eta_0\eta_1\eta_2,Z=\eta_0\eta_1,V=\eta_0\eta_2\). The displayed maps interchange
these charts and are inverses. Both preserve the full
product \(q\) and give \(Z'=\Omega q/Z,V'=\Xi q/V\).
For a general basis the integral character change carries
these equations with its complete period products. This proves
the inversion extends to the full selected quotient.

A negative endpoint lifts locally to the nonzero-line cover and
satisfies
\begin{equation}
                        \widetilde F B_\lambda
                              =B_\lambda^{-1}\widetilde F.
\label{iv:k114:eq:R0E.91}
\end{equation}
Any two local lifts differ by an integral suspension deck. At the
ordinary III disc the cover and Cartier maps are \eqref{iv:k114:eq:R0E.26}--\eqref{iv:k114:eq:R0E.34}.
A nonzero line vector over the \(O\)-section of the entire disc
kills the base meridian. Generic fibre loops then generate modulo
the vanishing cycles in \(\ker\psi\). The preserved
negative cover class gives a single-valued holomorphic lift,
including its local biholomorphic inverse through the two
Cartier modules. At the selected point compose with \eqref{iv:k114:eq:R0E.89}.
The result has positive linear part. \eqref{iv:k114:eq:R0E.50}--\eqref{iv:k114:eq:R0E.52} remove its
integer valuations using the entire \(H^rB^k\), and give a
single-valued bounded unit map and inverse on the punctured disc.
Composing back with \eqref{iv:k114:eq:R0E.89} gives a single-valued negative lift
there. The finite base with the selected point removed has
fundamental group generated by this one meridian. The ordinary
discs add no puncture. Continuing the local lifts therefore
gives one single-valued map on the whole ordinary nonzero-line
cover, with their constant joining deck integers.

The map \eqref{iv:k114:eq:root-pullback} and its inverse carry
the negative endpoint to the normalized root quotient. Its
nonzero-line cover has the analogous \(O\)-section vector over the whole
\(z\)-disc. On a point/O intersection the frame is exactly
\(\sigma_a/[(\tau-\tau(aG'))/\tau]\), and elsewhere it is the
single-divisor frame; the transition is the Cartier unit
of \eqref{iv:k114:eq:R0E.65} or \eqref{iv:k114:eq:R0E.68}. The same meridian and vanishing-cycle argument
therefore gives a single-valued root lift
\(\widetilde F_{\rm cap}\), fixing \(z\) and satisfying \eqref{iv:k114:eq:R0E.91}.

Follow one positive original \(q_\infty\)-circle through every
reference sector in \eqref{iv:k114:eq:R0E.74}. Its arrow is
\begin{equation}
 A_\lambda B_\lambda^\nu,\qquad \nu\in\mathbb Z,\qquad
 (A_\lambda B_\lambda^\nu)^m=B_\lambda^\Delta,\quad \Delta=n+m\nu.
\label{iv:k114:eq:R0E.92}
\end{equation}
The integer \(\nu\) is the sum of reference suspension
integers; all analytic source/line factors and period columns
are already in these full operators. No value is imposed on
\(\nu\). The scalar family \eqref{iv:k114:eq:R0E.76} has this integer at both endpoints.
At winding \(J\), its extra \(z^{nJ}\) is single valued on the
root circle, so both endpoint annular maps have this same
monodromy.

Choose one constant suspension deck so that on a cut annulus
the lifts satisfy
\begin{equation}
 \widetilde F_{\rm cap}
   =\Phi_{\rm target}\widetilde F_{\rm ord}\Phi_{\rm source}^{-1}.
\label{iv:k114:eq:R0E.93}
\end{equation}
After one positive root circle its right side continues to
\begin{equation}
 B_\lambda^\Delta\widetilde F_{\rm cap}B_\lambda^{-\Delta}
                   =B_\lambda^{2\Delta}\widetilde F_{\rm cap}.
\label{iv:k114:eq:R0E.94}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k114:eq:R0R.20}\label{iv:k114:eq:R0P.22}
\endgroup
\end{equation}
Both lifts were proved single valued, so
\(B_\lambda^{2\Delta}=1\). Strict contraction implies \(\Delta=0\), whereas
\(n+m\nu=0\) has no integral solution for \(n=\pm1,m\ge2\).
This excludes every negative endpoint, including the quadratic
reduced cap, for every reference integer.

The completed classification on the fixed original \(r=0\) source
is consequently
\begin{equation}
 \begin{array}{c|c|c|c}
 (a,b;m)&\text{winding group}&\substack{\text{primitive ordinary}\\\text{forward map}}
                                &\substack{\text{primitive}\\\text{cap map}}\\ \hline
 (6,1;3l+2),\ l\ge0&m\mathbb Z&q^n&h^n\\
 (2,3;3l),\ l\ge1&l\mathbb Z&(R^{-l}tU_G)^n&(R^{-l}U'_G)^n .
 \end{array}
\label{iv:k114:eq:R0E.95}
\end{equation}
It holds for every prescribed lattice-basis selected fan, both
norm signs and every prescribed finite character and reference.
The ratio of two endpoints with the same winding is exactly
the physical scalar group \eqref{iv:k114:eq:R0E.58}. Each inverse return uses the
inverse of the displayed forward endpoint. \eqref{iv:k114:eq:R0E.88} is their
chronological threefold comparison. 

\end{proof}

\subsection{Scalar returns on the marked E6 source locus}\label{iv:sec:k115}
\begin{theorem}[Scalar returns on every marked E6 fan]\hypertarget{tag-02TM}{}\label{night:P3K.115}
\StatementRecord{night:P3K.115}{proved}{02TM}{\SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.96}}
Consider the marked source
\[
 E_r:\quad y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad q=t-t_c,
\]
on the domain
\[
 \omega\in\mathbb C\setminus\{0,1,1/2,-1/2\},\qquad
 r=(1-\omega^2)/3,\qquad t_c=(\omega-1)^2(2\omega+1)/27.
\]
Fix the ordering of the selected simple-node branches and a lattice-basis
fan \(P\). Use the point line \(M_a=\mathcal O([aG]-[O])\),
the chronological suspension over translation by \(-bG\), and either
infinity-cap progression
\[
 (a,b;m)=(6,1;3l+2),\quad l\ge0,
 \qquad (a,b;m)=(2,3;3l),\quad l\ge1.
\]
Choose either norm \(n=\pm1\), a finite character
\(\zeta_m^d\), \(d\in\mathbb Z/m\), the complete annular
reference of \cref{night:P3K.96}, and a nonzero scalar in its strict
contraction disc. The finite fibre at \(t=0\) has its inherited
order-one, norm-zero filling; at \(\omega=-1\) this is the type-III
source filling. Put \(\lambda=R^m\).

Every scalar path with a holomorphic endpoint has equal scalar values
at its ends and winding \(J=kJ_0\), \(k\in\mathbb Z\). Its primitive
positive forward endpoint is
\[
 \begin{array}{c|c|c|c}
 &J_0&E_R^{\mathrm{ord}}&E_R^{\mathrm{cap}}\\\hline
 M6&m&q^n&h^n\\
 M2&l&(R^{-l}tU_G)^n&(R^{-l}U'_G)^n,
 \end{array}
 \qquad h=1-t_cz^m=z^mq,
\]
where \(U_G,U'_G\) are the point-line lifts defined in the proof,
with their coefficients evaluated at the translated source points.
Every endpoint is the chronological \(k\)-th power of this endpoint
composed with a unique physical scalar. The physical return uses the
inverse forward endpoint, and its oriented sphere class is
\[
 [\Phi]=kS(P)\pmod{28}.
\]
The integer \(S(P)\) is computed by
\eqref{iv:k115:eq:fan-seed}--\eqref{iv:k115:eq:fan-update}, with inputs
\[
 \begin{array}{c|c|c|c}
 &J_0&\widehat H&\widehat\chi\\\hline
 M6&3l+2&6(3l+2)&l+1\\
 M2&l&2l/3&l/3.
 \end{array}
\]
For \(T_j=T(e_1+je_2,e_2)\), the primitive characteristic pair and
return integer are
\[
 \begin{array}{c|c|c|c}
 &k_{M,j}&\ell_{M,j}&S(T_j)\\\hline
 M6&18m-3mj(j-1)&24(l+1)&8l+5-mj(j-1)/2\\
 M2&2l-3lj(j-1)&8l&-lj(j-1)/2.
 \end{array}
\]
The native left entries are \(6(l+1)\) and \(2l\), respectively.
The M2 comparison with the shorter family of \cref{night:P3K.67} is
\(F_R(p,v_M)=(p,R^{nl}v_M)\), with inverse
\((p,v_M)\mapsto(p,R^{-nl}v_M)\), and
\(F_{\zeta_3R}E_R=\widetilde D_RF_R\). Its threefold pullback is the
canonical \(q^n/h^n\) family on every selected fan and cap.

At a fixed fan, the image over all scalar paths and holomorphic
endpoints is the cyclic subgroup generated by \(S(P)\). For fixed
\(l\), the M2 image over all fans and scalar loops is exactly
\(l\mathbb Z/28\), realized by covers of \(T_2\), whose primitive
integer is \(-l\). For every M6 index, the image is all of
\(\mathbb Z/28\): use \(T_0\) for \(l\not\equiv2\pmod7\),
and \(T_4\), with integer \(-10l-7\), otherwise.

The forward seam \((z,1)\sim(\Phi(z),0)\) gives the oriented mapping
torus \((S^1\times S^6)\#\Sigma_{kS(P)}\), with Eells--Kuiper
invariant \(kS(P)/28\) for both spin structures. The reverse Jin
seam gives the opposite sphere summand and invariant. Every nonzero
class therefore has a mapping torus that admits no diffeomorphism to
\(S^1\times S^6\) in either orientation.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par
\paragraph{The source domain and its integral height.}\phantomsection\label{iv:k115:part:source}

Write
\begin{equation}
 E_r:\ y^2=x^3+rx^2+tx+t^2,\qquad G=(0,t),\qquad s=\frac14-r.
 \label{iv:k115:eq:source}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.1}\label{iv:k115:eq:ES.1}\endgroup
\end{equation}
The source parameter \(\omega\), the source-base coordinate \(t\),
and the scalar root \(R\) have the respective meanings
\begin{equation}
 \mathcal W=\mathbb C\setminus\left\{0,1,\frac12,-\frac12\right\},
 \qquad r=\frac{1-\omega^2}{3},\qquad
 t_c=\frac{(\omega-1)^2(2\omega+1)}{27},\qquad \lambda=R^m.
 \label{iv:k115:eq:domain}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.2}\label{iv:k115:eq:ES.2}\endgroup
\end{equation}
The parameter \(\omega\) marks the selected fibre; the ordering of
its two branches is additional fixed data. The two cap rows are
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{row}&(a,b)&m&l\\\hline
 M6&(6,1)&3l+2&l\ge0\\
 M2&(2,3)&3l&l\ge1.
 \end{array}
 \label{iv:k115:eq:progressions}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.8}\label{iv:k115:eq:ES.3}\endgroup
\end{equation}
Both have \(n=\pm1\), the chosen finite character and full annular
reference, and the order-one, norm-zero finite filling.

The discriminant is
\begin{equation}
 \Delta_r(t)=-16t^2F_r(t),\qquad
 F_r(t)=27t^2+(4-18r)t+r^2(4r-1),\qquad
 \operatorname{disc}_tF_r=16(1-3r)^3.
 \label{iv:k115:eq:discriminant}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.4}\endgroup
\end{equation}
On \(F_r(t_c)=0\), \(r\ne1/3\), the inverse of the marked-node
parametrization is
\begin{equation}
 \omega=\frac{54t_c-18r+4}{4(1-3r)}.
 \label{iv:k115:eq:domain-inverse}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.5}\endgroup
\end{equation}
Substitution in both directions gives the identity and
\begin{equation}
 F_r(t_c)=0,\qquad F'_r(t_c)=4\omega^3,\qquad
 s=\frac{4\omega^2-1}{12}.
 \label{iv:k115:eq:selected-root}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.3}\label{iv:k115:eq:ES.6}\endgroup
\end{equation}
Thus the selected root is simple and nonzero on \(\mathcal W\).
For \(r\ne0\), \cref{night:P3K.113} constructs the completed
objects on its full noncollision locus and identifies their elliptic
quotient. At \(\omega=-1\), the values are
\(r=0,t_c=-4/27\); the numerator and denominator in
\eqref{iv:k115:eq:domain-inverse} are \(-4,4\).
Here \cref{night:P3K.114} constructs the type-III source and its
point line. Its quartic map \((t,x,y)=(z^4,z^2X,z^3Y)\),
point/O graph charts and tangency chart extend through both finite
components. Their common source is exactly \eqref{iv:k115:eq:source}.
The infinity roots use their own original-coordinate maps, as in
\cref{night:P3K.114}; all comparisons use these maps on the ordinary
overlap. In particular, the finite III filling is part of the source
at this parameter.

The four excluded values have explicit obstructions to the hypotheses.
At \(\omega=0\), \(r=1/3,t_c=1/27\), and the selected cubic is
\((x+1/9)^3\), a type-II collision. At \(\omega=1\),
\(r=t_c=0\), so the selected height is the type-III fibre itself.
At \(\omega=\pm1/2\), \(r=1/4\), and the addition law gives
\begin{equation}
 2G=(s,-t-s/2)=(0,-t)=-G,\qquad 3G=O.
 \label{iv:k115:eq:torsion}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.4}\label{iv:k115:eq:ES.7}\endgroup
\end{equation}
The section has exact order three on the generic regular fibre.
The rational source map and its inverse are
\begin{equation}
 \begin{gathered}
 u=\frac{y-t-x/2}{x},\qquad v=\frac{y+t+x/2}{x},\\
 x=uv+s,\qquad t=\frac{x(v-u-1)}2,\qquad y=\frac{x(u+v)}2.
 \end{gathered}
 \label{iv:k115:eq:rational-source}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.5}\label{iv:k115:eq:ES.8}\endgroup
\end{equation}
Their composites are the identity on the displayed dense open sets.
The undivided equation is
\((y-t-x/2)(y+t+x/2)=x^2(x-s)\). At \(s=0\), it is
\(UV=x^3\); its two exceptional curves give the finite \(I_3\).
The other finite fibre is \(I_1\) at \(t=1/54\), by
\eqref{iv:k115:eq:discriminant}, and the infinity fibre is \(IV^*\).
The rational minimal elliptic surface has Euler number twelve and a
unimodular divisor lattice of rank ten. The fibre, zero section,
\(E_6\) and \(A_2\) components span a sublattice of determinant
\(-9\), hence index three. Restriction to the generic fibre gives
a section group of order three, generated by \eqref{iv:k115:eq:torsion}.
This proves the failure of the required free section group at these
two parameters.

On \(\mathcal W\), the component marking in
\eqref{iv:endpoint:eq:EF-26a} and the type-III marking of
\cref{night:P3K.114} give the same positive \(E_6\) matrix
\begin{equation}
 A_{E_6}=\begin{pmatrix}
 2&-1&0&0&0&0\\-1&2&-1&0&0&0\\
 0&-1&2&-1&0&-1\\0&0&-1&2&-1&0\\
 0&0&0&-1&2&0\\0&0&-1&0&0&2
 \end{pmatrix},\qquad
 A_{E_6}^{-1}e_0=(4/3,5/3,2,4/3,2/3,1)^t.
 \label{iv:k115:eq:cartan}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.6}\endgroup
\end{equation}
The section meets \(C_0\). At the finite \(I_2\) or III fibre,
it meets the nonidentity component once, whose positive block is
\((2)\). The source section charts and the two distinct root arms
at infinity give \(G\cdot O=0\). Consequently
\begin{equation}
 h(G)=2-4/3-1/2=1/6.
 \label{iv:k115:eq:height}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.7}\endgroup
\end{equation}
In the ordered classes
\((O,F,C_0,\ldots,C_5,C_{\mathrm{fin}},G)\), use
\(O^2=G^2=-1\), \(OF=GF=1\), the block
\(-A_{E_6}\oplus(-2)\), and \(GC_0=GC_{\mathrm{fin}}=1\),
with other unspecified entries zero. Their full Gram matrix
\(\Gamma_{\mathrm{src}}\) has determinant \(-1\).
The map from \(\mathbb Z^{10}\) taking each basis vector to its
named divisor class is an isomorphism: its image has index one in
the rank-ten unimodular source lattice. Its inverse sends a divisor
\(\mathcal D\) to \(\Gamma_{\mathrm{src}}^{-1}(\mathcal D\cdot D_j)_j\) in this
ordered basis. Quotienting by the first nine classes gives
\(\mathbb ZG\). These are the same divisor maps on the \(I_2\)
sources and the original III source.

\paragraph{The scalar endpoints and their source and root maps.}\phantomsection\label{iv:k115:part:endpoints}

Let \(U_G\) be the rational lift of translation by \(+G\) on
\(M_a\), and let \(B_{a,1}\) be the coefficient of its inverse:
\[
 U_G(p,v_M)=(p+G,B_{a,1}(p+G)^{-1}v_M),\qquad
 U_G^{-1}(p,v_M)=(p-G,B_{a,1}(p)v_M).
\]
The point/O Cartier generators extend these arrows at their apparent
zeros and poles. All products below are chronological. Set
\begin{equation}
 B_0=B_{\mathrm{sel}}=\frac q{t^3}U_G^{-b},\qquad
 B_\lambda=\lambda B_0,\qquad
 \rho=B_0^{-1}/U_G^b=\frac{t^3}{q}.
 \label{iv:k115:eq:suspension}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.9}\label{iv:k115:eq:ES.9}\endgroup
\end{equation}
The infinity root and its line satisfy
\begin{equation}
 q_\infty=z^m,\qquad h=1-t_cz^m=z^mq,\qquad A_R^m=B_\lambda^n.
 \label{iv:k115:eq:root-norm}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.10}\endgroup
\end{equation}
More explicitly, on the root line
\(A_R=R^n\zeta_m^d\widetilde F^{\,n}D\), where \(D\) is its
full root deck, \(\widetilde F^m=B'_{\mathrm{sel}}\) is the
reference-fixed norm lift, and \(B_\lambda=\lambda B'_{\mathrm{sel}}\)
on this root chart.
For \(r\ne0\), the source, line and cap maps are those carried
in \cref{night:P3K.113}; at \(r=0\) they are the complete maps of
\cref{night:P3K.114}. Both constructions keep the finite character
and every annular period and suspension integer.

The \hyperref[iv:k113:part:invariants]{invariant-period argument}
and \hyperref[iv:k113:part:quotient]{cyclic-cover construction}
of \cref{night:P3K.113}, and the
\hyperref[iv:k114:part:periods]{period and source-quotient argument}
of \cref{night:P3K.114}, identify the primitive groups
\(\mathbb Z\delta\) and \(\mathbb Z\psi\) in the whole period
module. The cover \(\ker\psi\) is the nonzero point line, with its
theta coefficient and reciprocal Cartier arrows. An endpoint and
its affine inverse descend from this cover to inverse degree-one
maps of the original elliptic fibres. For \(r\ne0\), the invariant
\begin{equation}
 j_r(t)=\frac{-256(r^2-3t)^3}{t^2F_r(t)}
 \label{iv:k115:eq:elliptic-invariant}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.10}\endgroup
\end{equation}
has its unique double pole at zero, unique simple zero at infinity,
and unique triple zero at \(r^2/3\); the value of \(F_r\) at the
last point is \(r^2(3r-1)^2/3\ne0\). Every induced base map fixes
these three points, and is the identity. For \(r=0\), the degree-one
function \(6912/(27t+4)\) gives the same conclusion. This also
treats endpoint maps that would interchange selected-root choices:
their descended elliptic maps must preserve this invariant.

Fix a regular source fibre and use the ordered abstract lattice
\(\Lambda_{\mathbb Z}=\langle\gamma,e_1,e_2,\delta\rangle\),
with \(\psi(\gamma)=1\) and \(\psi(e_1)=\psi(e_2)=\psi(\delta)=0\).
Let \(g\) be its Abel representative of \(G\), \(\tau\) its
elliptic period, and \(\varpi_{\mathrm{s}},\varpi_{\mathrm{t}}\)
the full source and target suspension logarithms. The two period
embeddings are
\begin{equation}
 \begin{gathered}
 \iota_{\mathrm{s}}(\gamma)=(-bg,\varpi_{\mathrm{s}}),\qquad
 \iota_{\mathrm{t}}(\gamma)=(-bg,\varpi_{\mathrm{t}}),\\
 \iota_{\mathrm{s}}(e_1)=\iota_{\mathrm{t}}(e_1)=(1,0),\quad
 \iota_{\mathrm{s}}(e_2)=\iota_{\mathrm{t}}(e_2)=(\tau,ag),\quad
 \iota_{\mathrm{s}}(\delta)=\iota_{\mathrm{t}}(\delta)=(0,1).
 \end{gathered}
 \label{iv:k115:eq:endpoint-embeddings}
\end{equation}
The full period intertwiner is \(\epsilon I+c\delta\psi\), with
\(\epsilon=\pm1\), \(c\in\mathbb Z\). Its compatibility with
the two embeddings is
\(d\widetilde F\,\iota_{\mathrm{s}}
=\iota_{\mathrm{t}}(\epsilon I+c\delta\psi)\).
The complex-independent vectors \(e_1,\delta\) give
\(d\widetilde F=\epsilon I\). Thus the endpoint lift and inverse
on these covers are
\[
 \widetilde F(z,w)=(\epsilon z+z_0,\epsilon w+w_0),\qquad
 \widetilde F^{-1}(z',w')=
 (\epsilon(z'-z_0),\epsilon(w'-w_0)).
\]
Applying the compatibility equation to \(\gamma\) gives
\begin{equation}
 c=\epsilon(\varpi_{\mathrm{s}}-\varpi_{\mathrm{t}})\in\mathbb Z,
 \qquad
 \varpi_{\mathrm{t}}=\varpi_{\mathrm{s}}+J,\qquad c=-\epsilon J.
 \label{iv:k115:eq:endpoint-period-map}
\end{equation}
The difference of the full logarithms is the logarithm of the scalar
ratio, so exponentiation gives equal endpoint scalars. The winding
is \(J\in\mathbb Z\). Thus a positive derivative at winding \(J\)
has marked lattice map \(I-J\delta\psi\), including
\(I-m\delta\psi\) for the primitive M6 endpoint. The source and
Cartier divisor equations give \(m\mid bJ\).
For the negative-linear endpoint, the same proofs construct
single-valued lifts on the ordinary and normalized root covers.
Their annular comparison has the full exponent
\(N_{\mathrm{ann}}=n+m\nu_{\mathrm{ann}}\), where
\(\nu_{\mathrm{ann}}\in\mathbb Z\) is the sum of reference
suspension integers. Continuing its directed square around the root
circle gives
\[
 B_\lambda^{N_{\mathrm{ann}}}\widetilde F
 B_\lambda^{-N_{\mathrm{ann}}}
 =B_\lambda^{2N_{\mathrm{ann}}}\widetilde F.
\]
Single-valuedness requires \(B_\lambda^{2N_{\mathrm{ann}}}=1\).
Strict contraction makes \(B_\lambda\) infinite order, whereas
\(n+m\nu_{\mathrm{ann}}=0\) has no integral solution for
\(n=\pm1,m\ge2\). This excludes the negative part for both rows,
including the quadratic reduced cap.

The smallest positive windings and their maps are
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{row}&J_0&E_R^{\mathrm{ord}}&E_R^{\mathrm{cap}}\\\hline
 M6&m&q^n&h^n\\
 M2&l&(R^{-l}tU_G)^n&(R^{-l}U'_G)^n.
 \end{array}
 \label{iv:k115:eq:primitive-endpoints}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.11}\label{iv:k115:eq:ES.11}\endgroup
\end{equation}
For \(n=-1\), these are the inverse arrows at the inverse source
points. In the M2 row the source map on a punctured root sheet is
\((t,x,y)=(z^{-3l},z^{-2l}X,z^{-3l}Y)\), with inverse
\(z=t^{-1/(3l)},X=z^{2l}x,Y=z^{3l}y\) on that sheet.
Its line comparison \(U_G=z^{2l}U'_G\) is read on the common
Cartier graph with both exceptional corrections
\(E_{2G'}-E_O\), of coefficient \(\min(v_w,2lv_z)\).
The scalar-reference shift at winding \(l\) is \(z^{nl}\), and
\begin{equation}
 z^{nl}t^nz^{2ln}=1.
 \label{iv:k115:eq:root-cancellation}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.12}\label{iv:k115:eq:ES.14}\endgroup
\end{equation}
The finite square is
\((U'_G)^nA_R=\zeta_m^{-2ln}A_R(U'_G)^n
=\zeta_m^{ln}A_R(U'_G)^n\), while
\(A_{\zeta_3R}=\zeta_3^nA_R\). Since \(m=3l\), this is
the directed endpoint square. A prescribed finite character
multiplies both sides by its same value. These identities hold with
the source and line periods and all suspension integers in the
annular comparison.

The automorphism group of each completed object is the physical
scalar group, by \cref{night:P3K.113,night:P3K.114}. Thus the quotient
of two endpoints at the same winding is a unique physical scalar.
Chronological powers and inverses of \eqref{iv:k115:eq:primitive-endpoints}
give every allowed winding.

\paragraph{Comparison with the shorter family on every fan.}\phantomsection\label{iv:k115:part:family}

In the shorter-family construction of \cref{night:P3K.67}, use
\(M_0=m\), \(\varepsilon=n\), the same translation coefficient
\(b\), and the forward ordinary closing \(h_0=q^n\).
Equation \eqref{iv:k115:eq:suspension} gives
\begin{equation}
 g_0^b=h_0\rho^n=t^{3n}.
 \label{iv:k115:eq:rational-root}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.13}\label{iv:k115:eq:ES.12}\endgroup
\end{equation}
For M2, take \(g_0=t^n\). The corresponding forward arrow is
\begin{equation}
 D_R=R^{-nm/3}g_0U_G^n=(R^{-l}tU_G)^n=E_R^{\mathrm{ord}},
 \label{iv:k115:eq:shorter-arrow}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.13}\endgroup
\end{equation}
with cap \((R^{-l}U'_G)^n\) by
\eqref{iv:k115:eq:root-cancellation}. The endpoint used for the
closed native products in \cref{night:P3K.67} is
\begin{equation}
 \widetilde D_R=cD_R,\qquad c=\exp(2\pi i nl/3).
 \label{iv:k115:eq:shorter-phase}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.14}\label{iv:k115:eq:ES.15}\endgroup
\end{equation}
The maps between the two parameter-family presentations are
\begin{equation}
 F_R(p,v_M)=(p,R^{nl}v_M),\qquad
 F_R^{-1}(p,v_M)=(p,R^{-nl}v_M).
 \label{iv:k115:eq:family-map}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.15}\label{iv:k115:eq:ES.16}\endgroup
\end{equation}
Their exponent is integral and \(R\ne0\). Each source, root and
annular transition is linear in the line vector, so these maps
commute with its full coefficient and source argument, including
every finite character. The directed endpoint identity is
\begin{equation}
 F_{\zeta_3R}E_R=\widetilde D_RF_R,
 \qquad F_{\zeta_3R}=cF_R.
 \label{iv:k115:eq:family-square}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.16}\label{iv:k115:eq:ES.17}\endgroup
\end{equation}
The reciprocal square proves descent of the inverse to the primitive
parameter \(W=R^3\), where \(\lambda=W^l\).

On the selected torus, \(F_R\) is
\((Z,V,q)\mapsto(Z,R^{nl}V,q)\). For the basis \(P\), its
character multipliers are
\begin{equation}
 a_P=(R^{nl})^{(P^{-1})_{12}},\qquad
 d_P=(R^{nl})^{(P^{-1})_{22}}.
 \label{iv:k115:eq:character-factors}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.17}\label{iv:k115:eq:ES.18}\endgroup
\end{equation}
The two vertex arrows are
\begin{equation}
 \begin{aligned}
 (x_v,y_v,z_v)&\longmapsto((a_Pd_P)^{-1}x_v,a_Py_v,d_Pz_v),\\
 (u_v,v_v,w_v)&\longmapsto(a_Pd_Pu_v,d_P^{-1}v_v,a_P^{-1}w_v).
 \end{aligned}
 \label{iv:k115:eq:vertex-maps}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.18}\label{iv:k115:eq:ES.19}\endgroup
\end{equation}
The inverse uses reciprocal multipliers. Each triple product is
\(q\). On every cone, multiplication of a character by its nonzero
character value gives an automorphism of the whole semigroup algebra.
All period coefficients are evaluated at the unchanged height, so the
maps commute with their full functions. The native Cox lift is
\begin{equation}
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,a_Pa_1,(a_Pd_P)^{-1}c_0,d_Pc_1).
 \label{iv:k115:eq:cox-map}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.19}\endgroup
\end{equation}
Its native chart factors are \((a_P,(a_Pd_P)^{-1},d_P)\) and
\((a_P^{-1},d_P^{-1},a_Pd_P)\). The overlap
\((z,n_0,n_1)\mapsto(z^{-1},zn_0,zn_1)\) intertwines them.
The two normal collars, both rulings and every finite cap therefore
carry the same family maps. An integral change \(Q\) of characters
and periods sends their full logarithmic coefficient matrix to
\(L\mapsto Q^{-1}LQ\), with inverse \(L\mapsto QLQ^{-1}\).
This proves compatibility with every period reindex in the fan word.

The three successive M2 endpoints use \(R,\zeta_3R,\zeta_3^2R\).
The extra exponent of \(\zeta_3\) is \(-ln(0+1+2)=-3ln\),
so its factor is one. The chronological products are
\begin{equation}
 \begin{aligned}
 E_{\zeta_3^2R}^{\mathrm{ord}}E_{\zeta_3R}^{\mathrm{ord}}E_R^{\mathrm{ord}}
 &=q^nB_\lambda^{-n},\\
 E_{\zeta_3^2R}^{\mathrm{cap}}E_{\zeta_3R}^{\mathrm{cap}}E_R^{\mathrm{cap}}
 &=h^nB_\lambda^{-n}.
 \end{aligned}
 \label{iv:k115:eq:threefold-norm}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.20}\label{iv:k115:eq:ES.20}\endgroup
\end{equation}
These are \eqref{iv:k110:eq:SEF.20}, carried to the full noncollision
locus by \cref{night:P3K.113}, and
\eqref{iv:k114:eq:R0E.88} at the III source. For the quotient
projections \(\pi_{\mathrm{ord}}:M_2^\times\to
M_2^\times/\langle B_\lambda\rangle\) and
\(\pi_{\mathrm{cap}}:N_2^\times\to
N_2^\times/\langle B_\lambda\rangle\), one has
\begin{equation}
 \begin{aligned}
 \pi_{\mathrm{ord}}E_2^{\mathrm{ord}}E_1^{\mathrm{ord}}E_0^{\mathrm{ord}}
 &=q^n\pi_{\mathrm{ord}},\\
 \pi_{\mathrm{cap}}E_2^{\mathrm{cap}}E_1^{\mathrm{cap}}E_0^{\mathrm{cap}}
 &=h^n\pi_{\mathrm{cap}}.
 \end{aligned}
 \label{iv:k115:eq:projected-norm}
\end{equation}
Indeed \(\pi B_\lambda^{-n}=\pi\) on each cover. The
\hyperref[iv:k115:part:endpoints]{finite endpoint square} descends the cap identity
through its remaining finite quotient. The fan and annular maps extend
both equalities across the completed pieces.

The same comparison identifies every intermediate product collar.
Set \(v_R=\log R/(2\pi i)\), \(s_q=\log q/(2\pi i)\), and
let \(\Gamma,C_{\log},U_{\log}\) be the full source and line
functions in the logarithmic cusp coordinates of
\cref{night:P3K.67}. Here the exponential on the two torus characters
is \(\operatorname{Exp}(z_1,z_2)=(e^{2\pi iz_1},e^{2\pi iz_2})\),
and \(\delta\) is the physical circle period. Write the outward
logarithmic suspension period as \(\gamma_{\mathrm{out}}\):
\begin{equation}
 \begin{gathered}
 \sigma(v_R)=\left(n\Gamma v_R,
 v_R(U_{\log}+nC_{\log})-\frac{nm}{2}(v_R^2-v_R)\right),\\
 \gamma_{\mathrm{out}}(v_R)=(\Gamma,C_{\log}-s_q-mv_R),\quad
 H_{\log}=ns_q+U_{\log},\\
 d(v_R)=\frac{H_{\log}\delta+n\gamma_{\mathrm{out}}(v_R)}3+\frac{nm}{9}\delta.
 \end{gathered}
 \label{iv:k115:eq:cut-products}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.21}\endgroup
\end{equation}
The full cusp suspension has multipliers
\(e^{-2\pi i\Gamma}\) and \(qR^m e^{-2\pi iC_{\log}}\).
Their reciprocals are exactly
\(\operatorname{Exp}\gamma_{\mathrm{out}}(v_R)\).
Thus this is the inverse of the same suspension \(B_\lambda\)
in the point-line theta coordinates; all bounded coefficient functions
are in \(\Gamma,C_{\log}\).
Direct subtraction gives \(\sigma(v_R+1/3)-\sigma(v_R)=d(v_R)\),
and the sum over its three successive values is
\(H_{\log}\delta+n\gamma_{\mathrm{out}}(v_R)\). Define the cut multipliers
\(C_u(v_R)=\operatorname{Exp}(\sigma(v_R)-\sigma(v_R+u))\)
for \(0\le u\le1\); their inverses have the negative exponent.
On the first shorter interval \(0\le u\le1/3\), the terminal
value is \(\widetilde D_R^{-1}\). For
\(P_j(v_R)=\operatorname{Exp}(\sigma(v_R)-\sigma(v_R+j/3))\),
\(j=0,1,2,3\),
\[
 C_u(v_R+j/3)P_j(v_R)=C_{j/3+u}(v_R),\qquad
 P_3(v_R)=\operatorname{Exp}(-H_{\log}\delta-n\gamma_{\mathrm{out}}(v_R)).
\]
For \(j=0,1,2\) and \(0\le u\le1/3\), the first equality
identifies each successive shorter interval with its part of the
full interval. Both equalities hold on parameter neighbourhoods of
their collars.
Together with \eqref{iv:k115:eq:cox-map} and the cap square, they
identify the canonical family and native product with the degree-three
pullback of the shorter family and product. The constant in
\eqref{iv:k115:eq:shorter-phase} also has \(c^3=1\).

For M6, \(b=1\), the phase is one and \(g_0=t^{3n}\). Its
ordinary cover arrow is
\begin{equation}
 D_R=R^{-nm}t^{3n}U_G^n=q^nB_\lambda^{-n}.
 \label{iv:k115:eq:reduced-endpoint}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.21}\endgroup
\end{equation}
Projection to \(M_6^\times/\langle B_\lambda\rangle\) carries
this arrow to \(q^n\), since that projection fixes every
\(B_\lambda\)-orbit. The corresponding projection of the root
line \(N_6^\times\) carries its cover arrow \(h^nB_\lambda^{-n}\)
to \(h^n\), by \eqref{iv:k115:eq:root-norm} and the annular square.
Its primitive parameter is \(W=R\), with \(\lambda=W^m\). All family maps in
this part are holomorphic on each fibre and preserve its complex
orientation.

\paragraph{The signed page calculation and primitive characteristic pairs.}\phantomsection\label{iv:k115:part:page}

Choose a regular binding value \(\tau_b\). The page for the positive
\(R\)-loop is the page of \cref{night:P3K.32}, at the reference
scope proved in \cref{iv:correction:P3K.32}:
\begin{equation}
 \eta-\tau_b\xi^m=1,\qquad t=\tau_b+\xi^{-m}.
 \label{iv:k115:eq:page-map}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.22}\label{iv:k115:eq:ES.22}\endgroup
\end{equation}
Its compact base is \(\mathbb P^1_\xi\); the degree is \(m\),
with branch points \(0,\infty\) over original infinity and
\(\tau_b\). In a source chart its sheet is
\(p\mapsto[p,\gamma_{\mathrm{graph}}(t(p))]\). A change of graph
lift is a power of the source translation and line suspension.
At infinity, \(A_R^m=B_\lambda^n\) removes the residual quotient.
At zero, the order-one, norm-zero map carries the finite source and
its point line. The root and Cartier graphs in
the \hyperref[iv:endpoint:part:cap]{cap construction} of
\cref{night:P3K.109}, carried by \cref{night:P3K.113}, and the
\hyperref[iv:k114:part:infinity]{infinity-cap maps} of \cref{night:P3K.114}
extend these sheet maps through every resolved component.

The page comparison uses the lattice and Lie cochains of
\cref{night:P3K.32} relative to the binding collar to remove the
source translation torsor. Its line map is the rigidified relative
Picard evaluation. Both lines have zero component degree; hence the
vertical evaluation divisor is in the kernel of each connected fibre
intersection matrix, an integral sum of whole fibres. Dividing its
base equations makes the Hom section and its reciprocal extend.
The remaining base line has class \(d_FF\), where
\(F^2=c_1(M_{\mathrm{page}})F=0\). Its boundary gauge also has
zero square ambiguity, since it extends over the binding disc and
the fibre degree is zero. The same relative source comparison carries
the stable tangent framing. The height formula of
\cref{night:P3F.2}, on this degree-\(m\) page map and with
\eqref{iv:k115:eq:height}, therefore gives
\begin{equation}
 H=\frac{ma^2}{6},\qquad c_1(M_{\mathrm{page}})_{\mathrm{rel}}^2=-H.
 \label{iv:k115:eq:page-square}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.23}\label{iv:k115:eq:ES.23}\endgroup
\end{equation}
Finite characters and base holonomy stay in the pulled-back base line;
the displayed intersections prove that they leave this square unchanged.

Every finite singular fibre has \(m\) unramified sheets in
\eqref{iv:k115:eq:page-map}. The finite Euler sum is four: it is
\(2+1+1\) off the III source and \(3+1\) at \(\omega=-1\).
The minimal infinity root is IV for M6 and smooth for M2, of Euler
numbers \(e'_\infty=4,0\). Thus
\begin{equation}
 12\chi=4m+e'_\infty,\qquad
 \begin{array}{c|c|c|c|c}
 \text{row}&H&12\chi&\chi&p_{\mathrm{rel}}\\\hline
 M6&6m&4m+4&l+1&-24(l+1)\\
 M2&2l&4m&l&-24l.
 \end{array}
 \label{iv:k115:eq:page-characteristics}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.24}\label{iv:k115:eq:ES.24}\endgroup
\end{equation}
At the III source this uses the tangential fibre itself on all
\(m\) sheets.

For either signed norm, denote the source-dependent logarithmic
origin in \cref{night:P3K.32} by \(\mathcal O_n\). Its difference is
\begin{equation}
 \mathcal O_n(v_R+\theta)-\mathcal O_n(v_R)
 =n\theta\gamma-\frac{nm}{2}\theta(\theta-1)\delta,
 \qquad \beta=n\gamma'.
 \label{iv:k115:eq:signed-origin}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.25}\endgroup
\end{equation}
The positive scalar-loop parameter is the same for \(n=1,-1\).
The binding equation is \(\alpha=\phi-m\beta\); the page and its
signed normal use this \(\beta\). The source/parameter factorization
of the normal frame in \cref{night:P3K.32} keeps the integer graph
winding and has zero normal Pontryagin transgression.

For an invariant Hermitian metric, linear in its second argument,
the map \(D_M(v)(w)=\langle v,w\rangle/\langle v,v\rangle\)
identifies nonzero vectors in the physical line with those in
\(M^{-1}\) and reverses their circle character. Its inverse takes a
nonzero functional to its metric-dual vector divided by its squared
norm. The spinor extension and the cap identifications in
\cref{night:P3K.68} give
\(\lambda_M(F)=-\Sigma_{F^{-1}}=\Sigma_F\) and
\(\lambda_U(F)=\Sigma_{F^{-1}}\). Hence the odd line pairings
change sign under this duality. Applying \cref{night:P3K.69} to
\eqref{iv:k115:eq:page-square}--\eqref{iv:k115:eq:signed-origin} gives
\begin{equation}
 (k_M,\ell_M)=(3H,24\chi),\qquad
 A_M=\frac{4k_M-\ell_M}{24}=\frac H2-\chi.
 \label{iv:k115:eq:physical-pair}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.26}\label{iv:k115:eq:ES.25}\endgroup
\end{equation}
This uses the positive parameter and complex sphere orientation for
both signs of \(n\).

For M6, this is already the primitive loop. For M2, the oriented
degree-three cover in the \hyperref[iv:k115:part:family]{family comparison}
pulls back the
physical line, stable tangent bundle and their collar frames.
Integration gives the free integral equalities
\begin{equation}
 3k_M^{\mathrm{prim}}=3H,\qquad
 3\ell_M^{\mathrm{prim}}=24\chi.
 \label{iv:k115:eq:primitive-cover-pairings}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.26}\endgroup
\end{equation}
Multiplication by three is injective on these integer groups, so the
primitive characteristic and native pairs are
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{row}&(k_M,\ell_M)_{\mathrm{prim}}
 &(\mu_{\mathrm{nat}},\nu_{\mathrm{nat}})_{\mathrm{prim}}&A_{\mathrm{prim}}\\\hline
 M6&(18m,24(l+1))&(6(l+1),18m-6(l+1))&8l+5\\
 M2&(2l,8l)&(2l,0)&0.
 \end{array}
 \label{iv:k115:eq:primitive-pairs}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.27}\label{iv:k115:eq:ES.27}\endgroup
\end{equation}
The sphere class is evaluated afterward by \((4k_M-\ell_M)/24\)
modulo 28.

\paragraph{The fan algorithm and the integral target equations.}\phantomsection\label{iv:k115:part:fans}

Use \(J_0\) for the primitive scalar winding throughout this part.
The inputs to \cref{night:P3K.73} are
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{row}&J_0&\widehat H&\widehat\chi\\\hline
 M6&3l+2&6(3l+2)&l+1\\
 M2&l&2l/3&l/3.
 \end{array}
 \label{iv:k115:eq:fan-inputs}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.28}\label{iv:k115:eq:ES.28}\endgroup
\end{equation}
The rational entries for M2 are the page data divided by the degree
of the family cover; the pairs in \eqref{iv:k115:eq:primitive-pairs}
are integral. The complete
\hyperref[iv:k115:part:family]{family and product maps}
verify the shorter-family hypotheses
of that theorem for this source and its chosen cap.

The identity on the absolute torus extends on matching character
semigroups to the six identical-fan maps of \cref{night:P3K.71}.
A column swap first handles determinant minus one. Its integer
subtraction produces a vertical seed
\(T_j=\left(\begin{smallmatrix}1&0\\j&1\end{smallmatrix}\right)\)
and a finite word in
\[
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
For the nonvertical representative
\(\left(\begin{smallmatrix}p&-r_f\\q_f&s_f\end{smallmatrix}\right)\),
\(p,r_f>0\), the reverse steps replace \((p,r_f)\) by
\((p,r_f-p)\) or \((p-r_f,r_f)\). Their positive sum strictly
decreases until the vertical seed, and determinant one gives
\(\gcd(p,r_f)=1\). Every forward target then has nonzero weights
\((r_f,p,-r_f-p)\).

Write \(\boldsymbol\delta\) for the derivative vector of the
doubled ordinary product. Its indices and those of \(V\) range over
\(0,1,2\). Its seed and variation matrix are
\begin{equation}
 \begin{gathered}
 V=\begin{pmatrix}
 2J_0-6\widehat H+6J_0j(j-1)&2J_0(1-2j)&2J_0(2j-1)\\
 2J_0(1-2j)&2J_0&0\\2J_0(2j-1)&0&2J_0
 \end{pmatrix},\\
 \boldsymbol\delta=\bigl(2J_0+6\widehat H-24\widehat\chi-6J_0j(j-1),
 2J_0(2j-1),2J_0(1-2j)\bigr)^t,\\
 S=\widehat H/2-\widehat\chi-J_0j(j-1)/2.
 \end{gathered}
 \label{iv:k115:eq:fan-seed}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.29}\endgroup
\end{equation}
At a step \(P\mapsto P'=PQ_i\), \(i=0,1\), set
\(a_*=V_{ii}\), \(b_*=\boldsymbol\delta_i\). The target data are
\begin{equation}
 \begin{gathered}
 B=(b_{jk})=2J_0(P')^{-1}e_2e_2^tP',\qquad
 \boldsymbol\ell=(b_{22}-b_{21},b_{11}-b_{12},b_{22}),\\
 (x_0,y_0)^t=(P')^{-1}e_2,\quad
 \mathbf w=(x_0,y_0,-x_0-y_0),\quad
 \mathbf d=(-x_0-2y_0,-2x_0-y_0,x_0-y_0),\\
 I_j=J_0w_j+d_j(\ell_j-J_0),\qquad
 W_j=J_0w_j-d_j(\ell_j-J_0).
 \end{gathered}
 \label{iv:k115:eq:fan-target-data}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.30}\endgroup
\end{equation}
Here \(B\) is the winding matrix; \(B_\lambda\) throughout the
proof is the suspension operator. The vectors \(\mathbf w,\mathbf d\)
have the components displayed in this equation, and every target
\(w_j\ne0\).

The two ruling maps at a step are
\((n_0/n_1,zn_1,n_1)\) and \((n_1/n_0,zn_0,n_0)\), with their
other affine charts and common rank-one matrix. The constant unitary
normal interchange in \cref{night:P3K.71} carries the second ordering.
These maps preserve \(q=zn_0n_1\) and the full logarithmic coefficient
matrix by the integral change proved above. On their common exterior
they are the source and line coordinate maps. Hence
\eqref{iv:k115:eq:family-map} commutes with them on both rulings,
their collars and all finite caps.

The doubled ordinary entries and the single native pair satisfy
\begin{equation}
 a_*=2J_0-2\mu_{\mathrm{nat}}-2\nu_{\mathrm{nat}},\qquad
 b_*=2J_0-2\mu_{\mathrm{nat}}+2\nu_{\mathrm{nat}},\qquad
 \nu_{\mathrm{nat}}=(b_*-a_*)/4.
 \label{iv:k115:eq:native-increment}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.29}\endgroup
\end{equation}
On \(S^2\times S^3\), with \(y\) a unit imaginary quaternion
and \(q_H\) a unit quaternion, the common-link map
\((y,q_H)\mapsto(q_H^{-1}yq_H,q_H)\) has inverse
\((y',q_H)\mapsto(q_Hy'q_H^{-1},q_H)\); conjugation preserves
the imaginary subspace and the norm. With its complex-normal
reset, it changes the native tuple to
\((\mu_{\mathrm{nat}}+2\nu_{\mathrm{nat}},-\nu_{\mathrm{nat}},
S+\nu_{\mathrm{nat}})\). Thus the new selected star, labelled 2,
has \(V'_{22}=a_*\) and
\(\boldsymbol\delta'_2=2a_*-b_*\). Its complete target equations are
\begin{equation}
 V'(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\boldsymbol\delta'_i-w_0\boldsymbol\delta'_0=W_i-W_0
 \quad(i=1,2).
 \label{iv:k115:eq:prism-system}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.30}\endgroup
\end{equation}
A symmetric difference between two variation solutions annihilates
the plane spanned by \(w_ie_i-w_0e_0\), so it is a scalar multiple
of \(\mathbf r\mathbf r^t\), where \(r_i=1/w_i\).
The diagonal matrix \(\operatorname{diag}(I_i/w_i)\) is a particular
solution. The difference of derivative solutions is a scalar multiple
of \(\mathbf r\). The two selected reset values determine these
scalars uniquely, giving
\begin{equation}
 \begin{gathered}
 c_V=w_2^2a_*-w_2I_2,\qquad
 c_\delta=w_2(2a_*-b_*)-W_2,\\
 V'_{jk}=\frac{I_j}{w_j}\delta_{jk}+\frac{c_V}{w_jw_k},\qquad
 \boldsymbol\delta'_j=\frac{W_j+c_\delta}{w_j},\qquad
 S'=S+\frac{b_*-a_*}{4}.
 \end{gathered}
 \label{iv:k115:eq:fan-update}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.31}\endgroup
\end{equation}
Existence comes from the completed family and its native products in
\cref{night:P3K.73}. Their integral invariants are this unique
rational solution, and the increment is the integer
\(\nu_{\mathrm{nat}}\). Induction through the terminating word,
followed by the absolute-fan identity, therefore gives
\begin{equation}
 [\Phi_P]=S(P)\pmod{28}.
 \label{iv:k115:eq:fan-return}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.32}\endgroup
\end{equation}
Equivalently, rational row elimination in the six symmetric entries
of \(V'\) and three entries of \(\boldsymbol\delta'\), with the
two reset equations, computes the same unique solution. Substitution
checks every original target equation and reset. This method applies
at each step of every finite canonical word.

For the vertical seed, the values are
\begin{equation}
 \begin{array}{c|c|c|c}
 \text{row}&k_{M,j}&\ell_{M,j}&S(T_j)\\\hline
 M6&18m-3mj(j-1)&24(l+1)&8l+5-mj(j-1)/2\\
 M2&2l-3lj(j-1)&8l&-lj(j-1)/2.
 \end{array}
 \label{iv:k115:eq:vertical-values}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.31}\label{iv:k115:eq:ES.33}\endgroup
\end{equation}
The native pairs are
\((6(l+1),18m-6(l+1)-3mj(j-1))\) and
\((2l,-3lj(j-1))\). Their sums give \(k_{M,j}\), while four
times their first entries give \(\ell_{M,j}\). Their spin
congruence and integrality follow directly. These are the primitive
loops of \eqref{iv:k115:eq:primitive-endpoints}.

\paragraph{All scalar paths and holomorphic closings.}\phantomsection\label{iv:k115:part:paths}

Fix the source, cap, character, reference and fan. The endpoint
classification first gives equal endpoint scalars. For a continuous
logarithm \(L(\theta)\), \(0\le\theta\le1\), one has
\begin{equation}
 L(1)-L(0)=2\pi iJ,\qquad J=kJ_0,\qquad k\in\mathbb Z.
 \label{iv:k115:eq:winding}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.34}\endgroup
\end{equation}
Flatten small endpoint collars and choose a smooth nondecreasing
\(\chi_{\mathrm{end}}\) equal to zero and one there. With
\(u\in[0,1]\) the homotopy parameter, put
\begin{equation}
 \begin{gathered}
 L_u(\theta)=(1-u)L(\theta)+u\bigl(L(0)+2\pi iJ\chi_{\mathrm{end}}(\theta)\bigr),\\
 \lambda_u(\theta)=e^{L_u(\theta)},\qquad
 R_u(\theta)=R(0)\exp\bigl((L_u(\theta)-L(0))/m\bigr).
 \end{gathered}
 \label{iv:k115:eq:path-homotopy}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.32}\label{iv:k115:eq:ES.35}\endgroup
\end{equation}
The endpoints and root endpoint ratio \(e^{2\pi iJ/m}\) are fixed.
The real part is a convex combination of \(\operatorname{Re}L(\theta)\)
and \(\operatorname{Re}L(0)\), so the scalar stays in the same
punctured strict-contraction disc.

On a labelled annular sector, let
\(s_\alpha=\log_\alpha q_\infty/(2\pi i)\), and let
\(J_\alpha\) be its fixed suspension integer. The full family is
\begin{equation}
 \Phi_{\vartheta,\alpha}
 =e^{2\pi in\vartheta s_\alpha/m}B_\vartheta^{J_\alpha}
 \bigl(B_*^{-J_\alpha}\Phi_{*,\alpha}\bigr),\qquad
 \vartheta=\frac{L_u-L(0)}{2\pi i}.
 \label{iv:k115:eq:annular-family}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.33}\label{iv:k115:eq:ES.36}\endgroup
\end{equation}
This is \eqref{iv:k110:eq:SEF.3}, with its source transport in
\cref{night:P3K.113}, and \eqref{iv:k114:eq:R0E.76} at the III
source. Restore the initial reference at \(L(0)\). For overlap
changes \((s_\beta-s_\alpha,J_\beta-J_\alpha)=(h_\alpha,j_\alpha)\),
the two additional factors are exactly
\(e^{2\pi in\vartheta h_\alpha/m}\) and
\(e^{2\pi i\vartheta j_\alpha}\). Thus the full source and line
period columns obey the cap/suspension square
\eqref{iv:k110:eq:SEF.4}. Its inverse uses reciprocal factors and
the same integer labels. At a closing winding, the suspension
reindex is \(e^{2\pi iJJ_\alpha}=1\), so the endpoint square is
fixed. The vertex and Cox maps above extend this family over the
whole rectangle with the chosen fan. The finite and root pieces are
compact, and uniform strict contraction on this compact parameter
rectangle gives common compact norm shells and a proper smooth family.

Lift the homotopy-direction vector field in these total-space charts
and transport the lifts by the differentials of the gluing maps.
Their differences are vertical fields. A partition of unity on the
compact shells patches them, after fixing the product lift on the
endpoint collars. Compactness gives its flow for \(0\le u\le1\),
and the reverse flow is its inverse. The flow identifies the endpoint
gluing and gives a based isotopy of returns under its initial-fibre
identification, which preserves complex orientation. The scalar path
therefore has the return of the chronological \(k\)-fold primitive
loop.

At that winding, two holomorphic closings differ by one physical
scalar \(c\ne0\). Choose \(\log c\). Multiplication by
\(e^{u\log c}\), with reciprocal inverse, is an isotopy on the
source and root lines and on every character chart. The vertex
formula \eqref{iv:k115:eq:vertex-maps}, with this scalar in place
of \(R^{nl}\), extends it over the chosen fan and both normal
collars. Applying it on a parameter collar changes the endpoint
through a smooth isotopy. Concatenation uses the successive endpoint
values in \eqref{iv:k115:eq:threefold-norm}; negative powers use
their directed inverses. Hence
\begin{equation}
 J=kJ_0,\qquad [\Phi]=kS(P)\pmod{28},\qquad k\in\mathbb Z.
 \label{iv:k115:eq:all-returns}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.34}\label{iv:k115:eq:ES.37}\endgroup
\end{equation}
Every integer occurs: on
\(|W_*|e^{-\epsilon}<|W|<|W_*|e^\epsilon\), pull back the
primitive holomorphic family by \(W\mapsto W_*(W/W_*)^k\).
For each fixed \(k\), choose \(\epsilon>0\) so its image lies in
the contraction domain. Its core winds \(k\) times; \(k=0\) is
the constant family, and negative \(k\) gives the reverse winding
by this holomorphic annular map. The image at a fixed fan is
\(\langle S(P)\rangle\), of order \(28/\gcd(28,S(P))\).

\paragraph{Images and the two mapping-torus orientations.}\phantomsection\label{iv:k115:part:images}

The seed and every target equation are linear in
\(J_0,\widehat H,\widehat\chi\), and the canonical word depends
only on \(P\). The M2 inputs for \(l\) are \(l\) times those for
\(l=1\). Uniqueness of \eqref{iv:k115:eq:prism-system} gives
\begin{equation}
 S_{M2,l}(P)=lS_{M2,1}(P)
 \label{iv:k115:eq:linear-images}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.35}\label{iv:k115:eq:ES.38}\endgroup
\end{equation}
at every step of that finite word. Thus every return is a multiple
of \(l\) modulo 28. The fan \(T_2\) has integer \(-l\), so its
positive covers realize the full subgroup
\begin{equation}
 l\mathbb Z/28\mathbb Z,\qquad \text{of order }28/\gcd(28,l).
 \label{iv:k115:eq:M2-image}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ES.39}\endgroup
\end{equation}
In particular \(l=1,T_2\) has primitive class \(-1=27\) and its
covers realize all twenty-eight classes.

For M6, \(T_0\) has integer \(8l+5\). It is odd and has residue
\(l+5\) modulo seven, hence is a unit modulo 28 when
\(l\not\equiv2\pmod7\). For \(l=7h_7+2\), the fan \(T_4\)
has integer
\begin{equation}
 (8l+5)-6(3l+2)=-10l-7=7(-10h_7-4)+1.
 \label{iv:k115:eq:M6-generator}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.36}\label{iv:k115:eq:ES.40}\endgroup
\end{equation}
This is odd and congruent to one modulo seven. One of these two
fans therefore has a primitive generator for every \(l\), and its
positive covers realize all twenty-eight classes. The comparisons
above keep the source, both norms, every finite character and the
full reference, so these image statements hold for all the fixed
data in the theorem.

For the forward seam, write
\(T^+_\Phi=(S^6\times[0,1])/((z,1)\sim(\Phi(z),0))\).
The disc and collar maps of \cref{night:P3F.24} first isotope
\(\Phi\) to a diffeomorphism supported in an oriented six-disc.
Regluing the rounded seven-ball crossing the circle seam by \(\Phi\)
on its upper face then gives
\begin{equation}
 T^+_\Phi\cong(S^1\times S^6)\#\Sigma_{kS(P)}.
 \label{iv:k115:eq:mapping-torus}\begingroup\let\label\SeriesNormalLabel\label{iv:k115:eq:ESP.37}\endgroup
\end{equation}
The same collar insertion has inverse obtained by the inverse seam
map. The reverse Jin seam replaces \(\Phi\) by \(\Phi^{-1}\)
and the sphere summand by \(-\Sigma_{kS(P)}\). The physical
inverse-clutch map in \cref{night:P3K.68} fixes this sphere orientation.
Both spin structures on the product summand extend over
\(S^1\times D^7\). Boundary connected sum with a spin bound for
the sphere adds the intersection and Pontryagin data, giving
\(kS(P)/28\) on the forward torus and \(-kS(P)/28\) on the
reverse torus, for both spin structures. The product has value zero
for both. Diffeomorphism pullback preserves the invariant, with its
sign changed under orientation reversal, so a nonzero value excludes
a diffeomorphism with the product in either orientation.
\end{proof}
\subsection{The marked OS45 source cover and the twelve unselected-II disc returns}
\begin{theorem}[The twelve unselected-cusp returns of the marked source]\hypertarget{tag-02TN}{}\label{night:P3K.116}
\StatementRecord{night:P3K.116}{proved}{02TN}{\SeriesRef{night:P3K.10}, \SeriesRef{iv:rank_two_specialization}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.73}}
Consider the OS45 source, marked section and point line
\[
\begin{gathered}
 R=t^2+a,\qquad f=R^2+t,\qquad
 g=R^3+\frac32tR+\frac38,\\
 S_a:\ y^2=x^3-3fx+2g,\qquad
 G=(R,\sqrt3/2),\qquad M_8=\mathcal O([8G]-[O]).
\end{gathered}
\]
Use translation by \(-G\), with a simple whole-fibre zero at the
selected \(I_1\), the multiplicity-one cap at the ordinary value
\(t=0\), the prescribed line and annular reference, and any selected
lattice-basis fan.

The continuation of the initially prescribed directed line map is
defined by the coefficient:
\[
 B_\lambda(p,v_M)=
 \bigl(p-G,\lambda C_*(t-t_c)B_{8,1}(p)v_M\bigr),\qquad
 B_{8,1}=f_2^8\frac{f_8\circ t_{-G}}{f_8},
\]
where $f_2,f_4,f_8$ are the consecutive tangent quotients
of \eqref{iv:k116:eq:O45P.14}.  The single nonzero constant $C_*$ is determined by
evaluating the prescribed initial map at a protected regular point
in the same source and target Cartier frames, as in \eqref{iv:k116:eq:initial-comparison}, and
is then kept fixed throughout this source-parameter continuation.

The ordered selected-node source cover and its source map are
\[
\overline{\mathcal C}:\ v^2=4u^3+3,\qquad
a=-\frac u3-\frac{u^4}{9},\qquad
t_c=\frac1{2u}-\frac{u^2}{3},\qquad
\xi=\frac1{4u^2}+\frac u3.
\]
On the selected normalization the marked branches, section and inverse
torus coordinate are
\[
x=S^2-2\xi,\qquad y=S(S^2-3\xi),\qquad
c=\frac v{2u},\qquad
Z=\frac{S-c}{S+c},\qquad
P=\frac{\sqrt3+v}{\sqrt3-v}.
\]
The open family is obtained by removing exactly the 48 points specified
in \hyperref[iv:k116:part:boundary]{the boundary table}. Its fundamental group has the presentation
\[
[A,B]\mu_1\cdots\mu_{48}=1,
\]
where \(A,B\) are handle loops and the \(\mu_j\) are the marked
meridians of that table.

There are exactly twelve points of \(\overline{\mathcal C}\) with
\[
16u^6+120u^3+243=0.
\]
At each point two unselected nodal fibres combine into a type-II
fibre; the selected fibre stays nodal with its ordered branches, and
the cap value stays ordinary. On a sufficiently small disc about each
point, this source, \(M_8\) linearization, selected fan, infinity
attachment and cap extend to a proper holomorphic submersion for a
fixed common strict-contraction scalar. The source and coefficient
maps identify its boundary with the defined OS45 continuation.
An equivariant horizontal flow from the reference construction
identifies every fibre with the oriented standard six-sphere.

Each of the twelve marked unselected-II meridians has physical return
isotopic to the identity, and hence physical return class \(0\).
For every scalar admitted on the boundary family, the
constant-argument scalar interval and the full cap logarithm give an
annular comparison with this disc family. Thus the identity-return
conclusion holds at every such scalar, with the source, point line,
finite characters, period integers and endpoint markings of the
multiplicity-one construction.
\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The source, its rational chart and marked cover.}\phantomsection\label{iv:k116:part:source}

Write
\begin{equation}
\begin{gathered}
R=t^2+a,\quad f=R^2+bt,\quad
\\ g=R^3+\frac32btR+\frac38b^2,\quad
\\ S_{a,b}:\ y^2=x^3-3fx+2g,\qquad G=(R,\sqrt3b/2).
\end{gathered}
\label{iv:k116:eq:O45P.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.1}\label{iv:k116:eq:O45R.1}
\endgroup
\end{equation}
Fix the chosen square root. The weighted source map is
\begin{equation}
 (t,x,y)=(sT,s^2X,s^3Y),\qquad
 a=s^2A,\quad b=s^3B,\qquad
 \frac{dx}{y}=s^{-1}\frac{dX}{Y}.
\label{iv:k116:eq:O45.2}
\end{equation}
Its reciprocal substitutions divide by the displayed powers of \(s\).
The source equation pulls back with factor \(s^6\). On the marked
cube-root cover \(s^3=b\ne0\), this map gives the slice \(B=1\).

Put \(w=y/\sqrt3\). Independent coordinates \(\alpha,\omega\)
give the rational source map
\begin{equation}
 \nu=3(\alpha\omega-a),\quad
 t=\frac{\omega-\alpha}{2}+\frac{b}{2\nu},\quad
 x=t^2+a+\nu,\quad w=\frac{\nu(\alpha+\omega)}2.
\label{iv:k116:eq:O45P.2}
\end{equation}
The inverse is
\(\nu=x-t^2-a,\ \alpha=w/\nu-t+b/(2\nu),\
\omega=w/\nu+t-b/(2\nu)\).
Substitution gives the source equation \(3w^2=x^3-3fx+2g\).
Thus these are mutually inverse rational maps on the open sets \(\nu\ne0\);
the minimal regular compact source is the rational elliptic surface
of \cref{night:P3K.10}.

The finite discriminant and its discriminant in the base coordinate are
\begin{equation}
 \begin{gathered}
 D=\frac{64(g^2-f^3)}{b^2}
   =48a(t^2+a)^2+8bt^3+72abt+9b^2,\\
 \Lambda=-27b^2D,\qquad
 \operatorname{disc}_tD=331776b^2(256a^3-3b^2)^3,\\
 D(0)=3(16a^3+3b^2).
 \end{gathered}
\label{iv:k116:eq:O45P.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.3}\label{iv:k116:eq:O45R.4}
\endgroup
\end{equation}
On the open locus \(a(256a^3-3b^2)\ne0\), the minimal
coefficients at infinity are units, the fibre there is \(I_8\),
and the four finite fibres are simple \(I_1\)'s.

At a selected double root \(\xi\) put \(u=\xi-(t_c^2+a)\).
Writing \(R_c=t_c^2+a\), the double-root equations are
\begin{equation}
 bt_c=u(u+2R_c),\qquad u^2(2u+3R_c)=\frac{3b^2}{4}.
\label{iv:k116:eq:O45R.2}
\end{equation}
Solving them gives the marked cover
\begin{equation}
 a=-\frac u3-\frac{u^4}{9b^2},\qquad
 t_c=\frac b{2u}-\frac{u^2}{3b},\qquad
 \xi=\frac{b^2}{4u^2}+\frac u3.
\label{iv:k116:eq:O45P.4}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.4}\label{iv:k116:eq:O45R.3}
\endgroup
\end{equation}
The inverse is \(u=\xi-(t_c^2+a)\). In particular
\(f(t_c)=\xi^2,\ g(t_c)=\xi^3\), and
\begin{equation}
\begin{gathered}
\frac{da}{du}=-\frac{4u^3+3b^2}{9b^2},\\
 \frac{dt_c}{du}=-\frac{4u^3+3b^2}{6bu^2},\\
 D_t(t_c)=-\frac{2(4u^3+3b^2)^3}{27b^3u^2}.
\end{gathered}
\label{iv:k116:eq:O45P.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.5}\label{iv:k116:eq:O45R.5}
\endgroup
\end{equation}
The selected normalization and its inverse are
\begin{equation}
\begin{gathered}
x=S^2-2\xi,\quad y=S(S^2-3\xi),\quad S=\frac y{x-\xi},
 \\
 Z=\frac{S-v/(2u)}{S+v/(2u)},\quad
 S=\frac v{2u}\frac{1+Z}{1-Z}.
\end{gathered}
\label{iv:k116:eq:O45P.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.6}\label{iv:k116:eq:O45R.6}
\endgroup
\end{equation}
Here \(v^2=4u^3+3b^2\), \(c=v/(2u)\) satisfies \(c^2=3\xi\),
and the ordered branches are \(S=\pm c\). The zero section maps to
\(Z=1\). Substituting \(S_G=-\sqrt3b/(2u)\) sends \(G\) to
\begin{equation}
 P=\frac{\sqrt3b+v}{\sqrt3b-v}.
\label{iv:k116:eq:O45P.7}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.7}
\endgroup
\end{equation}
Branch reversal \(v\mapsto-v\) induces \(Z\mapsto Z^{-1}\) by
these formulas. On \(b=1\), the compact ordered cover is
\(\overline{\mathcal C}:v^2=4u^3+3\), with residual cube deck
\begin{equation}
 (u,v)\longmapsto(\zeta_3u,v),\quad
 (a,t,x,y)\longmapsto(\zeta_3a,\zeta_3^2t,\zeta_3x,y).
\label{iv:k116:eq:O45.8}
\end{equation}
Substitution in the source equation proves this isomorphism; the
reciprocal powers give its inverse. The quotient coordinate is \(v\).
Each disc below uses its ordered branch and the continued fan.

\paragraph{The boundary points and marked loops.}\phantomsection\label{iv:k116:part:boundary}

The general-\(b\) factorizations are
\begin{equation}
 \begin{aligned}
 256a^3-3b^2
 &=-\frac{(4u^3+3b^2)^2
       (16u^6+120b^2u^3+243b^4)}{729b^6},\\
 \operatorname{disc}_t\!\left(\frac{D}{t-t_c}\right)
 &=-\frac{1024u^4(16u^6+120b^2u^3+243b^4)^3}{6561b^{10}}.
 \end{aligned}
\label{iv:k116:eq:O45P.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.9}\label{iv:k116:eq:O45.10}
\endgroup
\end{equation}
On \(b=1\), put
\begin{equation}
 J(u)=16u^6+120u^3+243.
\label{iv:k116:eq:O45R.7}
\end{equation}
The six roots of \(J\) are simple. Polynomial gcds with
\(u,\ u^3+3,\ 4u^3+3,\ 2187-16u^3(u^3+3)^3\) are one.
Thus each root has two distinct ordered values of \(v\), and gives one
of the twelve unselected-II disc centres.
The complete removed set is the following six disjoint rows.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.40\linewidth}rX@{}}
\toprule
Locus on \(\overline{\mathcal C}\) & Points & Source or marking event \\
\midrule
\(u=0,\ v=\pm\sqrt3\) & 2 & The selected node approaches infinity at \(a=0\). \\
\(u^3=-3,\ v=\pm3i\) & 6 & Infinity becomes \(I_9\); the selected finite node stays. \\
\(4u^3+3=0,\ v=0\) & 3 & The selected cubic becomes cuspidal. \\
\(J(u)=0\) & 12 & Two unselected nodes combine into a type-II fibre. \\
\(2187-16u^3(u^3+3)^3=0\) & 24 & The cap value \(t=0\) becomes singular. \\
The point at infinity & 1 & The source parameter leaves the finite \(b=1\) chart. \\
\bottomrule
\end{tabularx}
\end{center}
Polynomial gcds also give simplicity within each row, with the indicated
branch multiplicities. For the cap row,
\begin{equation}
 2187-16\theta(\theta+3)^3
 =-(2\theta-3)(8\theta^3+84\theta^2+342\theta+729),\qquad \theta=u^3.
\label{iv:k116:eq:O45.11}
\end{equation}
The factor \(2u^3=3\) is exactly \(t_c=0\); the other factor places
an unselected node at the cap while the selected node stays separate.
In the \(v\)-quotient the removed set is
\begin{equation}
 \begin{gathered}
 v=\pm\sqrt3,\quad\infty,\quad\pm3i,\quad0,\\
 v^4+24v^2+162=0,\\
 (v^2-9)(v^6+33v^4+459v^2+4131)=0.
 \end{gathered}
\label{iv:k116:eq:O45.12}
\end{equation}
Its eighteen points include the three ramification points of the
degree-three quotient. Thus the map between the open curves is unramified.

The curve \(v^2=4u^3+3\) has four simple branch points over the
\(u\)-sphere; the Euler calculation gives genus one. Removing the
forty-eight points leaves a connected surface. The quotient Euler identity is \(-48=3(2-18)\).
A cut polygon for the double cover of the \(u\)-sphere, branched at
the three roots of \(4u^3+3\) and infinity, gives handle loops \(A,B\).
Paths to the algebraic points in the table give the marked meridians,
with full relation
\begin{equation}
 [A,B]\,\mu_1\cdots\mu_{48}=1.
\label{iv:k116:eq:O45.13}
\end{equation}
Eliminating one meridian gives the stated free group of rank \(49\).
The source maps in \eqref{iv:k116:eq:O45P.4},
\eqref{iv:k116:eq:O45P.6} and \eqref{iv:k116:eq:O45P.7} transport
these markings. The twelve meridians over \(J=0\) are the disc
boundaries used below.

\paragraph{The unselected cusp and source translation.}\phantomsection\label{iv:k116:part:cusp}

Fix one of the twelve points, and choose a closed parameter disc
\(\Delta\) avoiding all other deleted values. The functions in
\eqref{iv:k116:eq:O45P.4} and the chosen \(v\) are single-valued on this disc.
At its centre write \(\chi=-4a_*\). Then
\begin{equation}
 \chi^3=-\frac34,\quad a_*=-\chi/4,\quad
 t_*=-\chi^2,\quad R_*=-\chi,\quad f_*=g_*=0.
\label{iv:k116:eq:O45P.9}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.14}\label{iv:k116:eq:O45R.8}
\endgroup
\end{equation}
Direct differentiation of the full coefficients gives
\begin{equation}
 \det\frac{\partial(f,g)}{\partial(a,t)}=\frac32\chi^2,\qquad
 \left.\partial_t(x^3-3fx+2g)\right|_{x=y=0}=\frac32\chi.
\label{iv:k116:eq:O45P.10}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.15}\label{iv:k116:eq:O45R.9}
\endgroup
\end{equation}
Consequently the original source is locally the holomorphic graph
\(t=t(a,x,y)\). Its inverse chart is the original \((a,x,y)\)
projection, so its projection to \(\Delta\) is a submersion.
The centre is disjoint from the selected fibre and the ordinary cap:
\begin{equation}
 t_c+16a^2=\frac{(2u^3+9)(4u^3+3)^2}{162u}\ne0,\qquad
 D(0)=153/16.
\label{iv:k116:eq:O45P.11}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.16}\label{iv:k116:eq:O45R.10}
\endgroup
\end{equation}
The nonvanishing assertion is checked by the gcd with \(J\), so it
holds at every one of the twelve marked centres.

The translation \(\tau:p\mapsto p-G\) is
\begin{equation}
 L=\frac{y+\sqrt3/2}{x-R},\qquad
 x_{\tau}=L^2-x-R,\qquad y_{\tau}=L(x-x_{\tau})-y.
\label{iv:k116:eq:O45P.12}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.17}\label{iv:k116:eq:O45R.11}
\endgroup
\end{equation}
At the image point its plus-\(G\) slope is
\((y_{\tau}-\sqrt3/2)/(x_{\tau}-R)=-L\). Applying the same chord formula
with this slope returns the original \(x,y\).
In \eqref{iv:k116:eq:O45P.2}, \(L/\sqrt3=t+\alpha\); substituting these
rational source coordinates verifies both composites and the full
source equation.
At the cusp the denominators are \(\chi\ne0\). The point is fixed and
the derivatives in the graph chart are
\begin{equation}
 D\tau=\begin{pmatrix}1&2g_G\\0&1\end{pmatrix},\qquad
 D\tau^{-1}=\begin{pmatrix}1&-2g_G\\0&1\end{pmatrix},
 \qquad g_G=-\frac{2\chi}{\sqrt3}.
\label{iv:k116:eq:O45P.13}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.12}
\endgroup
\end{equation}
The derivative of \(t(a,x,y)\) in \(x,y\) is zero at this point, so
these derivatives are taken on the full source graph. The ordinary addition charts at \(G\)
and \(O\), and the simultaneous infinity charts below, extend the
same mutually inverse translation over the rest of the source.

\paragraph{The point line and its two cusp frames.}\phantomsection\label{iv:k116:part:line}

Let \(M_8=\mathcal O([8G]-[O])\), with its canonical rational point
section \(\sigma_8\). The tangent construction gives
\begin{equation}
\begin{gathered}
f_2=\frac{\ell_G}{x-x(2G)},\\
 f_4=f_2^2\frac{\ell_{2G}}{x-x(4G)},\\
 f_8=f_4^2\frac{\ell_{4G}}{x-x(8G)},\\
 B_{8,1}=f_2^8\,\frac{f_8\circ\tau}{f_8}.
\end{gathered}
\label{iv:k116:eq:O45P.14}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.18}\label{iv:k116:eq:O45.19}\label{iv:k116:eq:O45R.13}
\endgroup
\end{equation}
Every tangent is evaluated at the indicated section.
The horizontal divisor of \(f_m\) is
\(m[G]-[mG]-(m-1)[O]\). Pullback by \(\tau\) adds \(G\) to each
section in that divisor. It follows directly that
\begin{equation}
 \operatorname{div}_{\rm hor}B_{8,1}
      =[G]+[8G]-[9G]-[O]
      =([8G]-[O])-\tau^*([8G]-[O]).
\label{iv:k116:eq:O45P.15}
\end{equation}
Thus \(\sigma_8(p)\mapsto B_{8,1}(p)\sigma_8(\tau p)\) is the
point-module arrow \(M_8\to \tau^*M_8\). It is the pullback by \(\tau\)
of \(\operatorname{Hom}(t_G^*M_8,M_8)\), evaluated at \(p-G\).
Its inverse at \(p\) has coefficient \(B_{8,1}(p+G)^{-1}\).

The coefficient through the cuspidal fibre can be computed before
taking a constant. Put \(p=x/y\), so \(x=p^{-2},y=p^{-3}\);
the original \(G\) has additive coordinate \(g_G\), and \(\tau\) is
\(p\mapsto p-g_G\). The tangent at \(jG\) has slope
\(3/(2jg_G)\), and its doubled point is
\(((2jg_G)^{-2},(2jg_G)^{-3})\).
The three consecutive tangent quotients give
\begin{equation}
 f_m(p)=-\frac{m}{g_G^{m-1}}\,
       \frac{(p-g_G)^m}{(p-mg_G)p^{m-1}},
       \qquad m=2,4,8,
\label{iv:k116:eq:O45P.16}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.14}
\endgroup
\end{equation}
and hence
\begin{equation}
 B_{8,1}(p)=\frac{256}{g_G^8}
       \frac{(p-g_G)(p-8g_G)}{p(p-9g_G)}.
\label{iv:k116:eq:O45P.17}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.21}\label{iv:k116:eq:O45R.15}
\endgroup
\end{equation}
There are two explicitly related frames. On the finite
normalization point/O chart use
\(r(p)=(p-8g_G)/p\) and \(e=\sigma_8/r\).
The arrow on the coefficients of \(e\) is
\begin{equation}
 B_{8,1}(p)\frac{r(p-g_G)}{r(p)}
          =\frac{256}{g_G^8}.
\label{iv:k116:eq:O45P.18}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.22}\label{iv:k116:eq:O45R.16}
\endgroup
\end{equation}
This equation includes the zero-section and translated section
directions in their Cartier modules.

At the cusp \(\sigma_8\) itself is a nonzero frame, since its
horizontal divisor avoids that point. Multiplying the numerator
and denominator of the dimensionless quotient in \eqref{iv:k116:eq:O45P.17} by
the exact opposite factor \(1+9g_G/p\) gives
\begin{equation}
 B_{8,1}(x,y)=\frac{256}{g_G^8}
       \frac{1-73g_G^2x+72g_G^3y}{1-81g_G^2x}.
\label{iv:k116:eq:O45P.19}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.23}\label{iv:k116:eq:O45R.17}
\endgroup
\end{equation}
Both numerator and denominator are units at \((x,y)=(0,0)\).
The overlap with the point/O frame in \eqref{iv:k116:eq:O45P.18} is the full \(r(p)\)
on their common domain. At the cusp the frame is \(\sigma_8\), with
the unit coefficient just displayed. Its reciprocal in the
inverse-source chart extends as well.

The full meromorphic Hom coefficient has no other finite vertical
divisor. Each finite fibre in the disc family is irreducible;
\(\tau\) preserves it, so \(f_8\circ\tau\) and \(f_8\) have equal
whole-fibre orders. The original \(G\)-tangent denominator is
the nonzero constant \(\sqrt3\), and its chord quotient \(f_2\)
has whole-fibre order zero. After \eqref{iv:k116:eq:O45P.15} cancels the
horizontal module divisors, the coefficient and its reciprocal
are meromorphic functions without divisorial poles on the smooth
total source. The normal local ring therefore extends both
holomorphically. The explicit nonzero value in \eqref{iv:k116:eq:O45P.19} also
excludes a parameter-divisor zero at the type-II fibre.
This proves the total-family point-line map through the
coincident-fibre parameter, with both source and target Cartier modules.

\paragraph{The integral source lattice and infinity attachment.}\phantomsection\label{iv:k116:part:infinity}

The minimal coordinates at infinity are
\(z=1/t,\ X=z^2x,\ Y=z^3y\).
The two source branches at \(G\) have orders three and
five. Indeed \(X_G=1+az^2,\ Y_G=(\sqrt3/2)z^3\), while
\(\sqrt{f_{\min}}=1+az^2+z^3/2+O(z^5)\); the marked branch
cancels the cubic term on exactly one side.
Their product has discriminant order eight.
Thus \(G\) meets the marked component three of \(I_8\).

We compute the height from the integral source lattice. The positive \(A_7\) matrix \(C\) has diagonal
two and adjacent entries minus one. It has determinant eight and
\((C^{-1})_{33}=15/8\). In the ordered source classes
\((O,F,C_1,\ldots,C_7,G)\), use
\begin{equation}
 O^2=G^2=-1,\quad OF=GF=1,\quad GO=0,\quad
 (C_iC_j)=-C,\quad GC_3=1,
\label{iv:k116:eq:O45P.20}
\end{equation}
with all other unspecified entries zero. The ten-class Gram matrix and its determinant are
\begin{equation}
 \Gamma=
 \begin{pmatrix}
 -1&1&0&0\\
 1&0&0&1\\
 0&0&-C&e_3\\
 0&1&e_3^{\mathsf T}&-1
 \end{pmatrix},\qquad \det\Gamma=-1,
 \qquad 8C^{-1}e_3=(5,10,15,12,9,6,3)^{\mathsf T}.
 \label{iv:k116:eq:source-Gram}
\end{equation}
Here the block sizes are \(1,1,7,1\). The homomorphism
\(\iota:\mathbb Z^{10}\to\operatorname{NS}(S_a)\) sends the standard
basis to \((O,F,C_1,\ldots,C_7,G)\). For a divisor class \(E\),
write its intersection vector as
\(d=(d_O,d_F,d_C,d_G)\), where \(d_C\) has seven entries. Its
coordinates in these ten classes are
\begin{equation}
 \begin{aligned}
 c_G&=8(d_O+d_F-d_G)
       -(5,10,15,12,9,6,3)d_C,\\
 c_O&=d_F-c_G,\qquad c_F=d_O+c_O,\\
 c_C&=C^{-1}(e_3c_G-d_C).
 \end{aligned}
 \label{iv:k116:eq:source-basis-inverse}
\end{equation}
Multiplication by \(\Gamma\) recovers \(d\), and \(\Gamma^{-1}\)
has integral entries. The rational surface has a rank-ten
unimodular divisor lattice, so \(\iota\) is an isomorphism with
this inverse. Restriction of \(E-(E.F)O\) to the generic
elliptic fibre kills \(O,F,C_1,\ldots,C_7\) and sends \(G\) to
its section point. A section point maps back to its divisor class
modulo those nine generators. These maps identify the quotient
with the infinite cyclic section group generated by \(G\).
The height is \(2-15/8=1/8\).
For each multiple \(jG\), its component is \(3j\bmod8\); the height
intersection formula then gives
\begin{equation}
 G.O=0,\qquad 7G.O=3,\qquad 8G.O=3,\qquad 9G.O=5.
\label{iv:k116:eq:O45P.21}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.18}
\endgroup
\end{equation}
The directed \(-G\) Hom restricted to \(O\) has degree
\(5-0-3-1=1\). Equivalently, the \(t_G\)-pullback
linearization has degree \(3+1-3+0=1\); these are the two
directions with their own source arguments.

The line \(M_8\) has component degree zero at infinity, since
\(8G\) and \(O\) meet its identity component. The full cycle
intersection matrix has kernel
\(\mathbb Z(1,\ldots,1)\). Its entire remaining vertical
Hom divisor is consequently exactly \(F_\infty\), with
coefficient one fixed by the preceding degree. Multiplication
by \(q=t-t_c\) changes it to the selected whole
zero. The suspension is
\begin{equation}
 B_\lambda(p,v_M)=
       (\tau p,\lambda C_*q B_{8,1}(p)v_M).
\label{iv:k116:eq:O45P.22}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.20}\label{iv:k116:eq:O45R.19}
\endgroup
\end{equation}
Define the continuation in \eqref{iv:k116:eq:O45P.22} using the single nonzero
\(C_*\) obtained from the prescribed initial line map
\(L_{a_0}\) at a protected regular point \(s_0\), in the same
Cartier frames:
\begin{equation}
 C_*=
 \frac{L_{a_0}(s_0)}
 {(t(s_0)-t_c(a_0))B_{8,1,a_0}(s_0)}.
 \label{iv:k116:eq:initial-comparison}
\end{equation}
Equality of the divisors makes this ratio an invertible function
on the compact initial source, hence constant on that source.
Thus the entire initial map is \(C_*(t-t_c)B_{8,1}\).
At later marked parameters, \eqref{iv:k116:eq:O45P.22} with this same \(C_*\)
defines the continuation. Its coefficient maps and inverses extend
over the disc, and its restriction is the boundary continuation
of the initial source, line, cap and reference.

For a separately prescribed varying line map \(L_a\) with these
divisors, the comparison coefficient on its domain is
\[
 \varphi(a)=\frac{L_a(s(a))}
 {(t(s(a))-t_c(a))B_{8,1,a}(s(a))}
\]
where the maps and the protected section are defined. The fibrewise
comparison is \(L_a=\varphi(a)(t-t_c(a))B_{8,1,a}\). In the continuation
of this theorem, this coefficient is \(C_*\) by definition.

The marked infinity Tate quantities are
\begin{equation}
\begin{gathered}
Q_\infty=z^8\kappa_\infty,\quad
 \kappa_\infty(0)=-a/2304,\\
 P_\infty=z^3\pi,\quad \pi(0)=-1/24.
\end{gathered}
\label{iv:k116:eq:O45P.23}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.25}\label{iv:k116:eq:O45R.27}
\endgroup
\end{equation}
The first constant follows from the leading inverse \(j\)-coefficient.
The normalized nodal parametrization is
\begin{equation}
 X=1+\frac{12Z}{(1-Z)^2},\qquad
 \frac Y{\sqrt3}=\frac{12Z(Z+1)}{(Z-1)^3}.
\label{iv:k116:eq:O45P.24}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.26}
\endgroup
\end{equation}
The zero section has \(Z=1\), fixing the coefficient twelve and the
branch sign. Since \(X_G-\sqrt{f_{\min}}=-z^3/2+O(z^5)\), its
Tate expansion begins \(12P_\infty\). The next terms have orders at
least five from \(Q_\infty/P_\infty\), and six from \(P_\infty^2\);
the analytic scale has central value one in \eqref{iv:k116:eq:O45P.24}. This gives
\(\pi(0)=-1/24\), and consequently
\begin{equation}
 b_0=P_\infty^8/Q_\infty^3,\qquad
 b_0(0,u)=-1/(9a(u)^3).
\label{iv:k116:eq:O45.28}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45R.28}
\endgroup
\end{equation}
Substitution in \eqref{iv:k116:eq:O45P.24} gives the identity-component eighth-point values
\begin{equation}
 X_{8,0}=\frac{81a^6-90a^3+1}{(9a^3+1)^2},\qquad
 \frac{Y_{8,0}}{\sqrt3}
      =\frac{108a^3(9a^3-1)}{(9a^3+1)^3}.
\label{iv:k116:eq:O45P.25}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.29}\label{iv:k116:eq:O45R.29}
\endgroup
\end{equation}
Three tangent doublings give the same rational expressions.
At the II centres \(a^3=3/256\), so \(b_0=-256/27\ne1\).
The point and zero module charts therefore remain separated in
the infinity collar.

For \(Q=Q_\infty\) and \(f_\rho(Z)=\Theta_Q(Z/\rho)/\Theta_Q(Z)\), three theta
shifts give
\begin{equation}
 f_{Q^3b_0}(Z)=(-Z/b_0)^3Q^{-6}f_{b_0}(Z).
\label{iv:k116:eq:O45P.26}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.30}\label{iv:k116:eq:O45R.30}
\endgroup
\end{equation}
The reciprocal of this coefficient changes the
point coordinate to its identity-component coordinate.
Under \(Z\mapsto P_\infty^{-1}Z\) it changes the line
multiplier by \(P_\infty^3\); under \(Z\mapsto Q_\infty Z\)
it changes \(P_\infty^8\) to \(b_0\).
Thus the full \(Q_\infty^{-6}\) divisor and every base unit
remain in the frame arrow. The valuation columns in this frame
are exactly \((8,0)\) and \((-3,0)\).
Their period words and inverses are
\begin{equation}
 H=h^{-1}B^{-3},\quad K=h^3B^8,\qquad
 h=H^8K^3,\quad B=H^{-3}K^{-1}.
\label{iv:k116:eq:O45P.27}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.31}\label{iv:k116:eq:O45R.31}
\endgroup
\end{equation}
The integer matrix
\(\left(\begin{smallmatrix}-1&3\\-3&8\end{smallmatrix}\right)\)
has determinant one and sends the source valuations to
\((1,0)\). The second multiplier of \(K\) is \(\lambda^8\)
times its entire extending unit.
The source charts \(X_i=Z/z^i,\ Y_i=z^{i+1}/Z\) have
\(X_iY_i=z\); the complete \(Q_\infty/z^8\) and
\(P_\infty/z^3\) coefficients give their period and translation
overlaps. The identity on the point module, combined
with \eqref{iv:k116:eq:O45P.27}, is an isomorphism to the rank-one completed
quotient. Its inverse uses the displayed inverse words and
reciprocal units. These maps include all eight source components.

\paragraph{The selected fan and ordinary cap.}\phantomsection\label{iv:k116:part:selected-cap}

The selected node stays simple on \(\Delta\). Put \(q=t-t_c(u)\),
and define
\(\xi(q,u)=\sqrt{f(t_c+q,u)}\) with its marked value in \eqref{iv:k116:eq:O45P.4},
and put
\begin{equation}
 \eta(q,u)=\frac{2(g(t_c+q,u)-\xi(q,u)^3)}q,\qquad
 \eta(0,u)=-2u^4.
\label{iv:k116:eq:O45P.28}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.24}\label{iv:k116:eq:O45R.20}
\endgroup
\end{equation}
This is an extending unit. The full source chart is
\begin{equation}
 X=y-(x-\xi)\sqrt{x+2\xi},\qquad
 Y=\eta^{-1}\bigl(y+(x-\xi)\sqrt{x+2\xi}\bigr),\qquad XY=q.
\label{iv:k116:eq:O45P.29}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.25}\label{iv:k116:eq:O45R.21}
\endgroup
\end{equation}
Its inverse sets \(q=XY,\ y=(X+\eta Y)/2\) and solves
\(2(x-\xi)\sqrt{x+2\xi}=\eta Y-X\). The derivative
\(2\sqrt{3\xi}\) is nonzero, so this is the inverse on the
whole node collar over the source parameter disc.

The inverse \(j\)-function, normalized by \(Qj(Q)=1+O(Q)\),
gives \(Q=q\kappa(q,u)\). Choose the inverse marked uniformization
\(Z\) and its differential scale to agree with the prescribed reference,
and put \(P=Z(G)\). Their analytic continuations on \(\Delta\) give
the full functions. With
\(f_\rho(Z)=\Theta_Q(Z/\rho)/\Theta_Q(Z)\), the point-module map
and periods are
\begin{equation}
\begin{gathered}
V_{\rm pt}=f_{P^8}(Z)v_M,\\
 h:(Z,V_{\rm pt})\mapsto(QZ,P^8V_{\rm pt}),\\
 B:(Z,V_{\rm pt})\mapsto(P^{-1}Z,\lambda q\beta V_{\rm pt}),
\end{gathered}
\label{iv:k116:eq:O45P.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.26}\label{iv:k116:eq:O45R.22}\label{iv:k116:eq:O45R.23}
\endgroup
\end{equation}
\begin{equation}
 \beta=C_*B_{8,1}(p)
       \frac{f_{P^8}(P^{-1}Z)}{f_{P^8}(Z)}.
\label{iv:k116:eq:O45P.31}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.27}\label{iv:k116:eq:O45R.24}
\endgroup
\end{equation}
The complete horizontal divisors cancel. On every regular
source fibre this is independent of \(p\); evaluation at a
protected regular point gives the full analytic base function.
The module maps and their reciprocals just proved show that
it is an extending unit. Its full analytic value and logarithm
enter the period maps.

For a prescribed integral basis, each source/line transition
acts on the affine character algebra by its
monomial times the complete coefficient in \eqref{iv:k116:eq:O45P.30}--\eqref{iv:k116:eq:O45P.31}.
For coefficient characters \(\Omega,\Upsilon\), its two vertex
maps in local coordinates \((j,k,\ell)\) and \((j',k',\ell')\) are
\begin{equation}
 \begin{aligned}
 (j,k,\ell)&\longmapsto
       ((\Omega\Upsilon)^{-1}j,\Omega k,\Upsilon\ell),\\
 (j',k',\ell')&\longmapsto
       (\Omega\Upsilon j',\Upsilon^{-1}k',\Omega^{-1}\ell').
 \end{aligned}
\label{iv:k116:eq:O45P.32}
\end{equation}
They preserve the height product \(q\).
Their reciprocals are the inverse maps, and the same
character evaluation carries every cone of the given fan.
Since \(v\) and all coefficient functions are single-valued
on \(\Delta\), this is the prescribed fan at the centre,
with its unchanged branch order and period arrows.

The cap disc at \(t=0\) is smooth throughout
\(\Delta\). Continue its complete source and line period
vector \(\gamma(t,u,\lambda)\), with all initial logarithms
and annular integers. The cap-to-ordinary map and inverse are
\begin{equation}
\begin{gathered}
\Psi(\zeta,t,u)=
   \left(\zeta+\frac{\log t}{2\pi i}\gamma(t,u,\lambda),t,u\right),
 \\
 \Psi^{-1}(\zeta,t,u)=
   \left(\zeta-\frac{\log t}{2\pi i}\gamma(t,u,\lambda),t,u\right).
\end{gathered}
\label{iv:k116:eq:O45P.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k116:eq:O45.32}\label{iv:k116:eq:O45R.32}
\endgroup
\end{equation}
A logarithm branch change adds the whole
\(\gamma\)-period in every coordinate. Thus this is the
single-valued map on the torus quotient.
Its cap meridian maps to the base meridian plus \(\gamma\),
with its multiplicity-one nonzero clutch. Its line
coordinate includes \(\log\lambda\).
All source, point, fan and cap coefficients are single-valued
on \(\Delta\), so their parameter closing is the identity.

\paragraph{The sphere fibres and compact disc extension.}\phantomsection\label{iv:k116:part:disc}

At \(a=b=1\), the source, point line and cap construction in
\cref{night:P3K.10} gives the reference six-sphere; this is the
construction scope used by \cref{iv:correction:P3K.10}. Its five
cohomology matrices \(T_i\) have product one. The homology images
of \(T_i^{-t}-I\) generate a primitive rank-three sublattice, with
quotient measured by \(\psi\). The cap meridian in \eqref{iv:k116:eq:O45P.33} has
\(\psi\)-value one. The integral specialization of
\cref{iv:rank_two_specialization}, followed by that construction's
primitive Gysin and Leray maps, leaves only \(H^0=H^6=\mathbb Z\)
and kills the fundamental group.

For a selected basis \(N\in GL_2(\mathbb Z)\), use the finite
periodic diagonal-flop sequence of \cref{night:P3F.35}. Its common
blowup has exceptional divisor \(\mathbb P^1\times\mathbb P^1\)
with normal line \(\mathcal O(-1,-1)\); either ruling has degree
minus one. The integral blowup decompositions add the same free
summand in degrees two and four, and the van Kampen maps preserve
the fundamental group. Thus every step carries the sphere homology
and simple connectivity to the next fan. The absolute-character
identities and Cox maps of \cref{night:P3K.71}, used in the
full-period construction of \cref{night:P3K.73}, keep the source,
point line and cap on the common exterior. In particular their
period coefficients change by the integer monomial substitutions,
with reciprocal substitutions as inverses. These are the maps
transporting the reference sphere to the prescribed fan. The
resulting homotopy six-sphere has the standard smooth type.

The open ordered cover is connected. Choose a path
from that reference marking to the chosen boundary point
of \(\Delta\), and cover its compact image by finitely
many small discs avoiding the listed deleted values.
The source, line, selected height, fixed
fan, infinity charts and cap maps \eqref{iv:k116:eq:O45P.22}--\eqref{iv:k116:eq:O45P.33} apply
on every disc. Their overlaps are the source
identities, point modules and integral changes of
period basis. Continue the cap vector and
all reference integers along the path.

On the compact source outside the selected tube,
choose a smooth Hermitian metric on the
point line. The full unscaled lift and its base
source translation have a uniform finite norm over
the compact parameter discs, including the II centre.
Choose a common nonzero scalar whose product with
that bound is less than one. The suspension is
strictly contracting and its inverse expands.
This gives a compact annular fundamental domain.
Only finitely many iterates can meet a fixed compact
subannulus, by the strict norm inequality. Thus the
quotient is proper and Hausdorff, uniformly in the
parameter. A physical-circle equality with an iterate
of \(B\) forces that iterate to be zero by the same
inequality; the quotient carries the physical line-circle action.

Inside the selected tube use the finite
period representatives of \eqref{iv:k116:eq:O45P.29}--\eqref{iv:k116:eq:O45P.32}; at infinity
use the entire cycle and \eqref{iv:k116:eq:O45P.27}; at the ordinary
cap use \eqref{iv:k116:eq:O45P.33}. Their overlaps are the displayed
source/module/period isomorphisms with reciprocal
inverses. The compact collar pieces cover the
fundamental domain and glue to a proper family.
The source projection is a submersion at the cusp
by \eqref{iv:k116:eq:O45P.10}, at the selected fan by its full toric
coordinates, and at the other source/cap pieces
by their continued smooth charts. Therefore the
completed family is a smooth proper holomorphic
submersion over the whole \(\Delta\).

The same construction along the reference path
carries the reference sphere to the disc boundary.
To describe its inverse explicitly, choose local
lifts of the path tangent vector in these charts,
transport them by the displayed differential
overlaps, and patch by a partition of unity on
the compact total space. Their vertical differences
are tangent to the compact fibre. The resulting
horizontal flow exists along the whole path; its
inverse is the reverse flow. It preserves the
orientation induced by the complex fibres.

On the disc itself choose such a connection and
average it over the physical circle. Radial
transport from the centre, with inverse transport
along the reversed radial segment, trivializes
the completed family smoothly over the disc.
On its boundary the analytic closing is exactly
the identity because every source, line, fan,
cap and reference map is single-valued on
\(\Delta\). The boundary return is therefore
isotopic to the identity through these
fibre maps. Its physical return class is zero.

Finally take any fixed scalar admitted on the
boundary family. Decrease its modulus
to the common disc-contraction scalar along the
constant-argument interval. The strict
contraction inequality remains valid on the
boundary throughout this interval. Substitute
the full \(\log\lambda\) in \eqref{iv:k116:eq:O45P.22},
\eqref{iv:k116:eq:O45P.27}, \eqref{iv:k116:eq:O45P.30}--\eqref{iv:k116:eq:O45P.31} and \eqref{iv:k116:eq:O45P.33}.
This is a proper annular family with the
same endpoint maps and constant scalar argument.
Horizontal flow relative to the endpoint
collars and its reverse give an isotopy of
the two boundary returns. The zero
return therefore holds for every admitted fixed scalar.
The construction applies to each of the twelve marked meridians.

\end{proof}

\subsection{The complete OS45 selected-cusp return on every fan}
\begin{theorem}[Returns around a selected cusp]\hypertarget{tag-02TO}{}\label{night:P3K.117}
\StatementRecord{night:P3K.117}{proved}{02TO}{\SeriesRef{night:P3K.116}, \SeriesRef{night:P3F.7}, \SeriesRef{night:P3F.8}, \SeriesRef{night:P3F.9}, \SeriesRef{night:P3F.55}, \SeriesRef{night:P3F.56}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3F.35}}
Consider the marked source
\begin{equation}
R=t^2+a,\quad f=R^2+t,\quad
 g=R^3+\tfrac32tR+\tfrac38,\qquad
 y^2=x^3-3fx+2g,\qquad G=(R,\sqrt3/2),
\label{iv:k117:eq:source}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.1}\label{iv:k117:eq:CR45.1}\label{iv:k117:eq:CP45.1}\label{layout:IV:12}\endgroup
\end{equation}
with the point line \(M_8=\mathcal O([8G]-[O])\),
its translation lift by \(-G\), the ordinary cap of order one and norm numerator \(+1\) at \(t=0\), and its annular reference. On the ordered marked cover write
\begin{equation}
a=-u/3-u^4/9,\qquad t_c=1/(2u)-u^2/3,\qquad
 v^2=4u^3+3,\qquad q=t-t_c .
\label{iv:k117:eq:parameter}
\end{equation}
Use the fixed-$C_*$ continuation of
\cref{night:P3K.116}:
\begin{equation}
B_\lambda(p,v_M)=\bigl(p-G,\lambda C_*qB_{8,1}(p)v_M\bigr),
 \qquad B_{8,1}=f_2^8\frac{f_8\circ t_{-G}}{f_8}.
\label{iv:k117:eq:suspension}
\end{equation}
The chronological tangent quotients and the single nonzero $C_*$
are those fixed by the prescribed initial source and Cartier frames.
For each of the three points \(u_0^3=-3/4\), take one positive
small \(v\)-circle, with the scalar fixed at any value admitted by
the boundary family. This ordered loop has four positive
turns in the original \(a\)-plane and closes by the identity on the source, line and cap.

For every integral unimodular selected fan \(T(P)\), this family
has the physical return determined by the finite algorithm below.
The reference manifold is \(S^6\), carried to the prescribed fan
by the common blowup and its two ruling projections. At
\(T_0=T(e_1,e_2)\), the characteristic and native pairs are
\begin{equation}
(k_M,\ell_M)=(-6,0),\qquad(\mu,\nu)=(0,-6),\qquad
 A_M=-1\pmod {28}.
\label{iv:k117:eq:initial}
\end{equation}
For every signed integer \(n\), on \(T_n=T(e_1+ne_2,e_2)\),
\begin{equation}
\begin{aligned}
 (k_M,\ell_M)_n&=(-6-18n(n-1),0),\\
 (\mu_n,\nu_n)&=(0,-6-18n(n-1)),\\
 A_M(T_n)&=-1-3n(n-1)\pmod {28}.
 \end{aligned}
\label{iv:k117:eq:vertical}
\end{equation}
The native coordinates in this held Cox product satisfy
\(k_M=\mu+\nu,\ell_M=4\mu\).

For a basis \(P\), put \(\Lambda=P^{-1}\) and \(\varpi=Z(G)\). The periods are
\begin{equation}
h=(\kappa qZ,\alpha V),\qquad B=(\chi Z,\eta qV),\qquad
 \chi=\varpi^{-1},\quad\alpha=\varpi^8,\quad\eta=\lambda\beta .
\label{iv:k117:eq:periods}
\end{equation}
Their ordered-parameter windings are \((-6,0,0,0)\). Put
\begin{equation}
\begin{gathered}
 A_{ik}=(\kappa^{P_{1k}}\chi^{P_{2k}})^{\Lambda_{i1}}
        (\alpha^{P_{1k}}\eta^{P_{2k}})^{\Lambda_{i2}},\qquad
 B_P=-6P^{-1}e_1e_1^tP,\\
 (\omega_1,\omega_2)^t=P^{-1}e_2,\quad
 w=(\omega_1,\omega_2,-\omega_1-\omega_2),\\ d=(-\omega_1-2\omega_2,-2\omega_1-\omega_2,\omega_1-\omega_2),\\
 l=(B_{22}-B_{21},B_{11}-B_{12},B_{22}),\\
 I_i=-3w_i+d_i(l_i+3),\qquad J_i=-3w_i-d_i(l_i+3).
 \end{gathered}
\label{iv:k117:eq:atoms}
\end{equation}
The complete vertical ordinary seed is
\begin{equation}
\begin{gathered}
 \Gamma=\begin{pmatrix}
 18n(n-1)&6-12n&12n-6\\
 6-12n&0&0\\12n-6&0&0
 \end{pmatrix},\\
 \delta=(-12-18n(n-1),12n-12,-12n),\qquad
 s=-1-3n(n-1).
 \end{gathered}
\label{iv:k117:eq:seed}
\end{equation}
Use the column swaps and triangle translations of the same fan
to reach \(T_n\), or the positive representative
\(P=\left(\begin{smallmatrix}p&-r\\m&k\end{smallmatrix}\right)\)
with \(p,r>0\), \(pk+rm=1\). Its parent is \(PQ_0^{-1}\)
for \(r\ge p\), and \(PQ_1^{-1}\) for \(p>r\), where
\begin{equation}
Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\label{iv:k117:eq:parents}
\end{equation}
The positive sum decreases, so this reaches a vertical seed.
Reverse the finite word. At each forward step through old edge
\(i=0\) or \(1\), write \(a=\Gamma_{ii},b=\delta_i\); then
\begin{equation}
s'=s+(b-a)/2,\qquad \Gamma'_{22}=a,\qquad\delta'_2=2a-b .
\label{iv:k117:eq:reset}
\end{equation}
The full target prism is
\begin{equation}
\Gamma'(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\delta'_i-w_0\delta'_0=J_i-J_0,\qquad i=1,2.
\label{iv:k117:eq:prism}
\end{equation}
Its nonzero-weight target solution is uniquely
\begin{equation}
\begin{gathered}
 \Gamma'_{rs}=\frac{I_r}{w_r}\delta_{rs}+\frac{C}{w_rw_s},
 \qquad\delta'_r=\frac{J_r+E}{w_r},\\
 C=w_2^2a-w_2I_2,\qquad E=w_2(2a-b)-J_2 .
 \end{gathered}
\label{iv:k117:eq:solution}
\end{equation}
The final \(s\bmod28\) is the physical return. All divisions
occur in the integral prism and native coordinates before
reduction modulo 28. The triangle translations carry both determinant signs.

\end{theorem}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The source parameter and its height.}\phantomsection\label{iv:k117:part:source}
Fix \(u_0^3=-3/4\). On a disc about \(v=0\), let \(u(v)\) be the
unique branch of \(4u^3+3=v^2\) with value \(u_0\). Put
\begin{equation}
a=-\frac u3-\frac{u^4}{9},\qquad
 t_c=\frac1{2u}-\frac{u^2}{3},\qquad
 \xi=\frac1{4u^2}+\frac u3,\qquad
 c=\frac v{2u}.
\label{iv:k117:eq:SC45.1}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.2}\endgroup
\end{equation}
Then \(3\xi=c^2\). The map from \(v\) to \(c\) has derivative
\(1/(2u_0)\ne0\). Its inverse is the unique branch
\begin{equation}
u(c)^3-u(c)^2c^2+\frac34=0,\qquad
 u(0)=u_0,\qquad v=2u(c)c.
\label{iv:k117:eq:SC45.2}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:CR45.2}\endgroup
\end{equation}
Thus \(u,a,t_c,\xi\) are even functions of either ordered parameter,
with these explicit reciprocal parameter maps. The original source
parameter has the full fourth-order expression
\begin{equation}
a-a_0
 =-\frac{v^4\{u^2+2u_0u+3u_0^2\}}
 {144\{u^2+u_0u+u_0^2\}^2},\qquad
 a_0=-u_0/4.
\label{iv:k117:eq:SC45.3}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:CR45.5}\endgroup
\end{equation}
Indeed
\begin{equation}
a-a_0=-\frac{(u-u_0)^2(u^2+2u_0u+3u_0^2)}9,
\qquad u-u_0=\frac{v^2}{4(u^2+u_0u+u_0^2)}.
\label{iv:k117:eq:CP45.3}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.3}\endgroup
\end{equation} The leading coefficient in
\eqref{iv:k117:eq:SC45.3} is \(-1/(216u_0^2)\). A positive ordered-parameter meridian
therefore makes four positive turns in the original \(a\)-parameter.

Put \(q=t-t_c\), \(X=x-\xi\), \(R_c=\xi-u\), and \(d=2t_c+q\).
The entire original cubic becomes
\begin{equation}
y^2=X^2(X+c^2)+q\,H(q,X,c),
\label{iv:k117:eq:SC45.4}
\end{equation}
where the polynomial in \(q,X\), with the full analytic
coefficients of \eqref{iv:k117:eq:SC45.1}, is
\begin{equation}
\begin{split}
H={}&d\{-6R_c(u+X)+3t_c\}
   +3qd^2(2R_c-\xi-X)+2q^2d^3\\
 &\hspace{12mm}-3(u+X)+3qd .
\end{split}
\label{iv:k117:eq:SC45.5}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.4}\label{iv:k117:eq:CR45.3}\label{iv:k117:eq:CP45.2}\label{layout:IV:8}\label{layout:IV:9}\endgroup
\end{equation}
Indeed \(R(t_c+q)=R_c+qd\), and substitution in the original \(f,g\)
gives \eqref{iv:k117:eq:SC45.4} directly. At \(q=X=0\),
\begin{equation}
H(0,0,c)=-2u(c)^4,\qquad H_0=H(0,0,0)=3u_0/2\ne0.
\label{iv:k117:eq:SC45.6}
\end{equation}
The implicit function theorem therefore gives the unique
height \(q=q(X,y,c)\) from \eqref{iv:k117:eq:SC45.4}. Conversely \(x=X+\xi(c)\),
\(t=t_c(c)+q(X,y,c)\), \(a=a(c)\), and the unchanged \(y\)
give the inverse source chart at the selected cusp. The derivative
\(H+qH_q\) is a unit on a common neighborhood of the origin.

\paragraph{Normalization and source translation.}\phantomsection\label{iv:k117:part:normalization}
The selected fibre has normalization
\begin{equation}
\begin{gathered}
X=S^2-c^2,\qquad y=S(S^2-c^2),\qquad
 \\
S_G=-\frac{\sqrt3}{2u(c)},\qquad
 Z=\frac{S-c}{S+c},\qquad
 \varpi=\frac{\sqrt3+2u(c)c}{\sqrt3-2u(c)c}.
\end{gathered}
\label{iv:k117:eq:SC45.7}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.5}\label{layout:IV:4}\endgroup
\end{equation}
Translation by \(-G\) on this normalization is
\begin{equation}
S\longmapsto S_T=\frac{S_GS-c^2}{S_G-S},
 \qquad
 S=\frac{S_GS_T+c^2}{S_G+S_T}.
\label{iv:k117:eq:SC45.8}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.6}\endgroup
\end{equation}
Substitution gives \(Z(S_T)=\varpi^{-1}Z(S)\). Both denominators
are units near \(S=c=0\); \eqref{iv:k117:eq:SC45.8} fixes the branches \(S=\pm c\).
On the source chart, translation is the chord map of
\cref{night:P3K.116}, equation~\eqref{iv:k116:eq:O45P.12}:
\begin{equation}
L=\frac{y+\sqrt3/2}{x-R},\qquad
x_T=L^2-x-R,\qquad y_T=L(x-x_T)-y.
\label{iv:k117:eq:chord}
\end{equation}
At the image point the plus-\(G\) slope is
\((y_T-\sqrt3/2)/(x_T-R)=-L\); its chord formula returns
\((x,y)\). Substituting the inverse chart above carries both
maps to the coordinates \((X,y,c)\).

Write \(x_-=S-c\), \(x_+=S+c\), and
\begin{equation}
n_\varphi=(3S^2-c^2)dX-2S\,dy+2c(S^2-c^2)\,dc .
\label{iv:k117:eq:SC45.9}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.11}\label{iv:k117:eq:SCP45.7}\label{iv:k117:eq:CR45.13}\endgroup
\end{equation}
For \(F=y^2-X^2(X+c^2)-qH\), differentiation along the
normalization gives
\begin{equation}
dF=-(S^2-c^2)n_\varphi-H(0,S^2-c^2,c)\,dq.
\label{iv:k117:eq:SCP45.8}
\end{equation}
Thus
\begin{equation}
dq=-\frac{x_-x_+}{H(0,x_-x_+,c)}n_\varphi .
\label{iv:k117:eq:SC45.10}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.9}\endgroup
\end{equation}
On the native chart \(q=ZAB\), and its opposite chart
\(Z'=Z^{-1}\), \(A'=ZA\), \(B'=ZB\), this becomes
\begin{equation}
d(AB)=-\frac{x_+^2}{H(0,x_-x_+,c)}n_\varphi,\qquad
 d(A'B')=-\frac{x_-^2}{H(0,x_-x_+,c)}n_\varphi .
\label{iv:k117:eq:SC45.11}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.15}\label{iv:k117:eq:SCP45.10}\label{iv:k117:eq:CR45.14}\label{iv:k117:eq:CP45.17}\endgroup
\end{equation}
The common denominator is the unit in \eqref{iv:k117:eq:SC45.5}; its reciprocal
gives the inverse coefficient in both normal charts.

\paragraph{The point line and its doubling functions.}\phantomsection\label{iv:k117:part:point}
For \(m=2,4,8\), put
\begin{equation}
S_m=c\,\frac{1+\varpi^m}{1-\varpi^m}.
\label{iv:k117:eq:SC45.12}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.11}\endgroup
\end{equation}
The apparent quotient at \(c=0\) has the analytic limit
\(S_m(0)=S_G(0)/m\). The tangent and doubling functions in \eqref{iv:k116:eq:O45P.14},
restricted to the nodal normalization, are
\begin{equation}
f_m(S)=\frac{(S-S_G)^m}{S-S_m}.
\label{iv:k117:eq:SC45.13}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:CR45.15}\label{iv:k117:eq:CP45.14}\endgroup
\end{equation}
The coefficient is fixed by the original tangent quotient at \(O\):
its leading term in \(S\) is \(S^{m-1}\). For the initial tangent
the slope is \((3S_G^2-c^2)/(2S_G)\), the double point has
parameter \((S_G^2+c^2)/(2S_G)\), and its literal quotient is
\eqref{iv:k117:eq:SC45.13} for \(m=2\). The next two doublings give
\begin{equation}
f_4=f_2^2f_{2,2G}=\frac{(S-S_G)^4}{S-S_4},\qquad
f_8=f_4^2f_{2,4G}=\frac{(S-S_G)^8}{S-S_8}.
\label{iv:k117:eq:SCP45.12}
\end{equation}
Here \(f_{2,jG}\) is the tangent quotient at \(jG\), evaluated
at the same source point. Each quotient has leading coefficient
one at \(O\). In particular,
\begin{equation}
f_2(c)=f_2(-c)=-2S_G=\frac{\sqrt3}{u},\qquad
 B_{8,1}|_{\text{either node}}=\frac{81}{u^8}.
\label{iv:k117:eq:SC45.14}
\end{equation}
For the second equality, translation \eqref{iv:k117:eq:SC45.8} fixes each
branch and \(f_8\) is nonzero there, so the ratio
\(f_8(S_T)/f_8(S)\) is one at the branch.

The coefficient on the whole normalization follows from
\(f_2(S)(S_T-S_G)/(S-S_G)=-2S_G\):
\begin{equation}
B_{8,1}(S)=(-2S_G)^8\frac{S-S_8}{S_T-S_8},\qquad
w=(S-S_8)v_M,\qquad w\longmapsto(-2S_G)^8w.
\label{iv:k117:eq:CR45.16}
\end{equation}
The arrow includes the translation \(S\mapsto S_T\); its inverse
uses the reciprocal coefficient at the inverse source point.

At \(Q=0\), the theta point function restricts to
\begin{equation}
f_{\varpi^m}(Z)=\frac{S-S_m}{c-S_m}.
\label{iv:k117:eq:SC45.15}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.13}\endgroup
\end{equation}
For the point and tensor coefficients we obtain
\begin{equation}
\begin{gathered}
V_{\mathrm{pt}}=f_{\varpi^8}(Z)v_M=\frac{w}{c-S_8},\\
V_{\mathrm{tensor}}=f_\varpi(Z)^8 f_8(S)^{-1}v_M
       =\frac{w}{(c-S_G)^8}=C_8(c)V_{\mathrm{pt}},\\
C_8(c)=\frac{c-S_8}{(c-S_G)^8}.
\end{gathered}
\label{iv:k117:eq:SC45.16}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.13}\label{iv:k117:eq:SCP45.14}\label{iv:k117:eq:CR45.17}\label{iv:k117:eq:CP45.15}\endgroup
\end{equation}
Both \(c-S_8\) and \(c-S_G\) are analytic units at the selected cusp;
their central values are \(\sqrt3/(16u_0)\) and
\(\sqrt3/(2u_0)\), respectively. The inverse arrow multiplies by
\(C_8^{-1}\).

The meromorphic section \(\sigma_8\) of divisor \([8G]-[O]\)
is trivialized on the entire normalization by
\(\sigma_8\mapsto S-S_8\). Its zero and pole cancel the point and \(O\) Cartier generators.
It therefore gives a line isomorphism through both sections; the
reciprocal on these modules is its inverse.

\paragraph{The period winding and branch reflection.}\phantomsection\label{iv:k117:part:reflection}
For every nonzero ordered parameter, use the inverse marked
Tate uniformization in \hyperref[iv:k116:part:selected-cap]{the
selected-collar construction} of \cref{night:P3K.116}, with height \(q\).
Using the discriminant \(D\) of \eqref{iv:k116:eq:O45P.3} in the source \(j\)-function gives
\begin{equation}
\kappa(0,v)=\left.\frac{Q}{q}\right|_{q=0}
            =\frac{2u(v)^{10}}{v^6}.
\label{iv:k117:eq:SC45.17}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:CR45.22}\endgroup
\end{equation}
To derive it directly, use
\(g^2-f^3=D/64\),
\(D_t(t_c)=-2v^6/(27u^2)\), and
\(f(t_c)^3=\xi^6=v^{12}/(12^6u^{12})\) in
\(j=1728f^3/(f^3-g^2)\), with \(Qj(Q)\) tending to one.
The winding is therefore \(-6\).
The Tate chart is defined on the shrinking selected collar for
\(v\ne0\). At \(v=0\), the source and normal charts are
\eqref{iv:k117:eq:SC45.4}--\eqref{iv:k117:eq:SC45.11}.

The point-period unit in \eqref{iv:k116:eq:O45P.31} has node value
\begin{equation}
\beta(0,v)=C_*\,81/u(v)^8 .
\label{iv:k117:eq:SC45.18}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.15}\endgroup
\end{equation}
Indeed translation fixes the node and the point/O divisor is
disjoint from its branches. The constant \(C_*\) is the one
fixed in the statement.

Choose the exterior, ordinary cap and annular reference over the
\(v^2\)-disc, and pull them back to the ordered parameter disc.
The source coefficients, marked section, selected height and
rational point-line factors are holomorphic there. The identity
on that source is expressed in the two ordered uniformizations by
\begin{equation}
Q(-v)=Q(v),\qquad \varpi(-v)=\varpi(v)^{-1},\qquad
 f_{\varpi^{-8}}(Z^{-1})=\varpi^8f_{\varpi^8}(Z).
\label{iv:k117:eq:SC45.19}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.16}\endgroup
\end{equation}
The last identity follows from the full product identity
\(\Theta_Q(z^{-1})=-z^{-1}\Theta_Q(z)\); it holds for the complete product. Thus the point-line reflection
and its composite with the target source period are
\begin{equation}
I:(Z,V_{\mathrm{pt}})\longmapsto(Z^{-1},\varpi^8V_{\mathrm{pt}}),
 \qquad
 h_{\mathrm{target}}I:
 (Z,V_{\mathrm{pt}})\longmapsto(Q/Z,V_{\mathrm{pt}}).
\label{iv:k117:eq:SC45.20}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.17}\label{iv:k117:eq:CP45.39}\endgroup
\end{equation}
The target line multiplier is \(\varpi^{-8}\). The first arrow has
inverse \((Z_1,V_1)\mapsto(Z_1^{-1},\varpi^{-8}V_1)\), evaluated
in the source parameter, and the second has inverse
\((Z_1,V_1)\mapsto(Q/Z_1,V_1)\), since \(Q(-v)=Q(v)\).
The second arrow includes one source-period translation.

The same parameter reversal fixes \(S_G,S_8\), while
\begin{equation}
(c-S_8)(-v)=\varpi^{-8}(c-S_8)(v),\qquad
 (c-S_G)(-v)=\varpi^{-1}(c-S_G)(v),\qquad C_8(-v)=C_8(v).
\label{iv:k117:eq:SC45.21}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:SCP45.18}\endgroup
\end{equation}
More generally, \(-c-S_m=\varpi^{-m}(c-S_m)\) for
\(m=1,2,4,8\), with \(S_1=S_G\). These identities give the
same reflection on the point and tensor frames.

\paragraph{The critical-value braid and exterior closing.}\phantomsection\label{iv:k117:part:outside}
For the other nearby critical point set \(X=c^2R_1(c)\),
\(q=c^6J_1(c)\), \(y=0\). Its exact equations are
\begin{equation}
R_1^2(R_1+1)+J_1H(c^6J_1,c^2R_1,c)=0,\quad
3R_1^2+2R_1+c^2J_1H_X(c^6J_1,c^2R_1,c)=0.
\label{iv:k117:eq:CP45.4}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.1}\label{iv:k117:eq:CR45.4}\endgroup
\end{equation}
At \(c=0\) the solution is \((-2/3,-4/(27H_0))\);
the Jacobian is
\(\left(\begin{smallmatrix}0&H_0\\-2&0\end{smallmatrix}\right)\).
It is invertible, and the unique solutions are even. Hence the
ordered critical-value difference has six positive turns, giving
the braid \(\sigma^{12}\), where \(\sigma\) is the positive half turn of the two critical values.
In the literal weighted chart
\begin{equation}
X=c^2\widetilde X,\quad y=c^3\widetilde Y,\quad q=c^6\varsigma,
\qquad
\widetilde Y^2=\widetilde X^2(\widetilde X+1)
 +\varsigma H(c^6\varsigma,c^2\widetilde X,c),
\label{iv:k117:eq:CP45.5}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.2}\endgroup
\end{equation}
the inverse for \(c\ne0\) is
\((\widetilde X,\widetilde Y,\varsigma)=(X/c^2,y/c^3,q/c^6)\).
The weighted height \(\varsigma\) gives the exceptional pencil
\([Y^2-X^2(X+R^2):H_0R^6]\). Its base ideal at \([1:1:0]\) is \((z,R^6)\), where
\(z=Y^2-X^2(X+R^2)\). The six charts \(z=R^i z_i\),
\(1\le i\le6\), resolve it. As in \cref{night:P3F.56},
the order-two quotient has weights \((1,1)\), and the order-three
quotient has weights \((2,1)\). Their regular rays have
\(R\)-valuations \(1/2\) and \(2/3,1/3\), respectively.
Thus the infinite fibre has central multiplicity six and arms
\((5,4,3,2,1)\), \((3)\), \((4,2)\), with the last
ordinary exceptional curve a section. The coefficient in this
pencil is \(H_0=3u_0/2\); the full source equation remains
\eqref{iv:k117:eq:SC45.4}. The analytic logarithm of the
entire quotient \(H/H_0\) carries its boundary phase. The two
adjacent vanishing arcs of the original cubic lift to curves
meeting once. The right Hurwitz action is
\((g_1,g_2)\mapsto(g_2,g_2^{-1}g_1g_2)\); six full twists
conjugate by \((g_1g_2)^{-6}\). The branched boundary coordinate
has \(\vartheta=2\widetilde\vartheta\), and one full base boundary turn lifts to a half turn. Its square
is the boundary twist \((g_1g_2)^6\). The weighted
inner-to-outer map is the reciprocal of the preceding conjugation,
\((g_1g_2)^6\). Their composite fixes the outside marking. The logarithm of
\(H/H_0\) extends on the source chart, so its boundary field
gives an isotopy with zero integer phase change.

Choose a fixed finite \(t\)-disc around the two critical values.
Its boundary is a source submersion for the whole closed small
\(c\)-disc. The horizontal source field tangent to that boundary
has a proper flow and the inverse reverse flow. Outside it the coefficients are defined over the \(v^2\)-disc:
\begin{equation}
a_0=-u_0/4,\quad t_c(0)=3/(4u_0),\quad
D(0,a_0)=153/16,\quad
Q_\infty=z^8\kappa_\infty,\quad P_\infty=z^3\pi,
\label{iv:k117:eq:CP45.6}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.3}\endgroup
\end{equation}
where \(\kappa_\infty(0)=-a/2304\), \(\pi(0)=-1/24\).
The infinity point map is
\begin{equation}
f_{Q^3b_0}(Z)=(-Z/b_0)^3Q^{-6}f_{b_0}(Z),\quad
b_0=P_\infty^8/Q_\infty^3,\quad b_0(0)=-256/27.
\label{iv:k117:eq:CP45.7}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:CR45.6}\endgroup
\end{equation}
The consecutive source charts of
\hyperref[iv:k116:part:infinity]{the infinity construction in
\cref{night:P3K.116}},
\(X_i=Z/z^i\), \(Y_i=z^{i+1}/Z\) have \(X_iY_i=z\).
Their full \(Q_\infty/z^8\) and \(P_\infty/z^3\) units
give the overlaps on all eight components. The period words are
\begin{equation}
H=h^{-1}B^{-3},\quad K=h^3B^8,\qquad
h=H^8K^3,\quad B=H^{-3}K^{-1}.
\label{iv:k117:eq:infinity-words}
\end{equation}
The identity on the point module and these inverse integer words
identify the nonzero-line source quotient across the full cycle.
The cap is smooth on this parameter disc. On each of
its fixed sectors its full period \(\gamma\) gives
\begin{equation}
\Psi_\alpha(\omega,t,c)=
 \bigl(\omega+\frac{\log_\alpha t}{2\pi i}\gamma(t,c,\lambda),t,c\bigr),\quad
\Psi_\alpha^{-1}(\omega,t,c)=
 \bigl(\omega-\frac{\log_\alpha t}{2\pi i}\gamma(t,c,\lambda),t,c\bigr),\quad
\Psi_\beta=B^k\Psi_\alpha .
\label{iv:k117:eq:CP45.8}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.4}\label{iv:k117:eq:CR45.7}\label{layout:IV:5}\endgroup
\end{equation}
Here \(\gamma\) is the source, physical line and scalar
period of \(B_\lambda=(T,\lambda C_*qB_{8,1})\), including the
annular integer cochain; the inverse uses the target period.
Each map is defined over the \(v^2\)-disc, so the ordered
\(v\)-loop closes by the identity on this exterior and cap.

\paragraph{The orbit pair and embedded trace.}\phantomsection\label{iv:k117:part:orbit}
Choose a common strict contraction bound on the compact protected
source, line and cap pieces, as in \hyperref[iv:k116:part:disc]{the
compact-family construction of \cref{night:P3K.116}}. Initially
choose the scalar below that bound. A physical
unit-circle equality with \(B^k\) forces \(k=0\) by that strict
norm inequality. At a vertical fan the only fixed edge has the
two charts
\begin{equation}
q=ZAB=Z'A'B',\quad
Z'=Z^{-1},\quad A'=ZA,\quad B'=ZB,\qquad
\operatorname{wt}_\delta(A,B)=(-1,+1).
\label{iv:k117:eq:CP45.9}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.5}\label{iv:k117:eq:CR45.8}\endgroup
\end{equation}
The other edge cocharacters are primitive for this circle.
The sphere in \cref{night:P3K.10} is carried to this boundary
point by the source, point-line, infinity and cap maps of
\cref{night:P3K.116}, through its compact path family and the
forward and reverse horizontal flows. For each prescribed fan,
the common blowup and its two ruling projections carry that sphere
by the primitive integral Gysin and van Kampen maps of
\cref{night:P3F.35}. Thus the manifold in the orbit calculation
below is \(S^6\).

For a vertical fan let \(E\) be the complement of a
fixed \(S^2\) tube in that sphere. Alexander duality gives
\(H_*(E)=H_*(S^3)\), and codimension four gives
\(\pi_1(E)=0\). Conjugating the negative native normal line in
\eqref{iv:k117:eq:CP45.9} gives the positive spinor
\(\mathcal O(1)\oplus\mathcal O(-1)\). Its determinant-one
clutch bounds the smooth disc whose first column is
\[
 \bigl(\sin(\pi r/2)e^{i\phi},\cos(\pi r/2)\bigr),
 \qquad 0\leq r\leq1,
\]
and whose second column is $(-\bar b,\bar a)$ when the first is $(a,b)$.
This disc map is smooth: near its centre,
\(\sin(\pi r/2)/r\) and \(\cos(\pi r/2)\) are smooth functions
of \(r^2\), and their formulas are smooth up to \(r=1\).
Its radial substitution \(\rho=\sin(\pi r/2)\) has inverse
\(r=2\arcsin(\rho)/\pi\) for \(0\le\rho<1\), extending
continuously to \(r=1\). The derivative of this inverse is
\(2/(\pi\sqrt{1-\rho^2})\); the smooth filling used here is
the displayed trigonometric disc. Thus the boundary is
the product Hopf map \(S^2\times S^3\to S^2\times S^2\).
The map \(H_3(\partial E)\to H_3(E)\) is a primitive
isomorphism. Fibre integration and Gysin naturality give
\(H^2(E/S^1)=\mathbb Z e\), \(H^3=H^4=0\). Gluing the
original \(S^2\times D^3\) has difference matrix
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\)
on the boundary base and meridian. Van Kampen and this matrix
give a simply connected homology five-sphere with the stated
embedded fixed sphere. The fixed-pair result of \cref{night:P3F.7} applies to this Hopf attachment and gives \((S^5,S^2)\).
Replacing the fixed tube by \(D^3\times S^2\) uses this Hopf
line and the product boundary marking.

Near the coalescing pair, divide \(-G\) in the cuspidal smooth
group by a large integer, continue the small division section,
take its group logarithm and multiply by that integer.
The full invertible lift \(B/q\), including \(C_*,\lambda\)
and its Cartier modules, has the corresponding
logarithm in the line extension. Exponentiation of a real
multiple and its negative give the source-and-line isotopy and
its inverse. In the conifold chart \((x_0,v_{\rm n},z)\) of
\cref{night:P3F.9}, write \(u_{\rm n}=x_0z\),
\(y_0=v_{\rm n}z\), and \(r=|z|^2>0\).
The orbit coordinates then satisfy
\begin{equation}
2b=r-|y_0|^2/r,\quad
2b'=|x_0|^2r-r^{-1},\qquad
\frac{db'}{db}=
\frac{|x_0|^2+r^{-2}}{1+|y_0|^2r^{-2}}>0 .
\label{iv:k117:eq:CP45.10}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.6}\label{iv:k117:eq:CR45.9}\endgroup
\end{equation}
These increasing coordinates, the unit norms and a positive
complete vertical field give the relative orbit product, with
inverse given by the flow time from its section. Its derivative
is triangular with positive fibre derivative; scaling that derivative
to one and contracting its off-diagonal block preserves the outer
stable frame. The identity closing \eqref{iv:k117:eq:CP45.8} has suspension deck
index zero, since a nonzero deck power changes the strict contracting
norm. The fixed graph therefore has a common real short-arc lift.
The lower branch is \(S=-c\), and the upper branch is \(S=c\)
in the outward coordinate of \cref{night:P3F.9}. Its opposite is
the coefficient of the contracting period, as the explicit cell
and endpoint maps of \cref{night:P3K.63} show.

These relative node products, the horizontal flow on the source,
and the exterior and cap maps agree on their protected collars.
They glue to an ambient orbit-body family over \(D_c\). A proper
horizontal field, chosen to be the prescribed field on those
collars, identifies this family with \(Y\times D_c\), with inverse
given by reverse flow. The orbit-pair calculation above gives
\(Y\cong S^5\). The source projection in this product is
\begin{equation}
\varphi(S,c)=(S^2-c^2,S(S^2-c^2),c),\qquad N=\mathbf P^1_S\times D_c.
\label{iv:k117:eq:CP45.11}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.7}\endgroup
\end{equation}
For \(\varpi=(S_G-c)/(S_G+c)\), \(S_G=-\sqrt3/(2u)\), its
fractional translation, for \(0\le t\le1\), is
\begin{equation}
T_t(S,c)=
\frac{(1+\chi_t)S+(1-\chi_t)c}{((1-\chi_t)/c)S+1+\chi_t},\quad
\chi_t=e^{t\log \varpi^{-1}}=1+ch_t,\quad
T_t-S=\frac{h_t(S^2-c^2)}{2+h_t(c-S)}.
\label{iv:k117:eq:CP45.12}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.8}\label{iv:k117:eq:CR45.10}\label{layout:IV:6}\endgroup
\end{equation}
The inverse replaces \(\chi_t\) by \(\chi_t^{-1}\); the fractional
linear matrix has determinant \(4\chi_t\). Both branches are fixed.
The functions \(h_t\) and their first derivatives are bounded on
the compact interpolation interval. Hence \(T_t-S\) is quadratic
at the origin and its derivative is the identity plus
\(O(|S|+|c|)\). On a smaller common ball the derivative error
has norm below \(1/2\), also after substitution of the bounded
height coordinate. These maps give an orientation-preserving
isotopy removing the source shear. Perform the graph interpolation
first on the real circle cover: its arc has length below one, so
quotienting identifies none of its distinct heights. The fractional
translation and its inverse then carry this graph to the source
product.
The derivative-minor ideal of \(\varphi\) is \((S,c^2)\), and its
only distinct double pair is \((c,c),(-c,c)\). The height
\begin{equation}
h_\varphi=\frac{\operatorname{Re}(S\overline c)}
             {\sqrt{|S|^2+|c|^2}}
\label{iv:k117:eq:CP45.13}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.9}\label{iv:k117:eq:CR45.11}\endgroup
\end{equation}
has bounded first derivative off the origin and the same strict
branch order. Inside the inner ball that is removed below, multiply
by a cutoff to replace it by the smooth function
\(\operatorname{Re}(S\overline c)\) near the origin. This leaves
the embedded trace and its boundary unchanged, and gives the
bounded derivative used in the source-shear estimate above.
Convex interpolation in the
marked short arc preserves the embedded graph away from the
origin and stays fixed on the outside graph. The function
\(\lVert \varphi\rVert\) is strictly increasing on every positive
ray: its squared terms have positive powers of the ray
parameter, with at least one nonzero term. Thus
\(B_\varphi=\varphi^{-1}(B_\epsilon^6)\) is a star-shaped
four-ball. The graph of a small multiple of \(h_\varphi\) meets
only the cylindrical boundary of the rounded product
\(B_\epsilon^6\times[-2\eta\epsilon,2\eta\epsilon]\).
Indeed \(|h_\varphi|\le|c|\le\epsilon\), so the graph misses the
flat ends and rounded corners. The orientation-preserving
stereographic chart of \cref{night:P3F.55} identifies this
cylindrical boundary with its lifted link, with projection-normal
and increasing-height frame. That theorem gives complex Smale
integer \(-2\) and Haefliger integer \(+1\), including its
comparison with the corrected Seifert-surface convention. Remove
\(B_\varphi\) from \(N\) and denote the resulting embedded trace by
\(W\); its outer boundary is the fixed-sphere trace and its inner
boundary is this lifted link.

\paragraph{The determinant and physical circle line.}\phantomsection\label{iv:k117:part:spinor}
Put \(x_-=S-c,x_+=S+c\), \(D_+=(x_-=0)\),
\(D_-=(x_+=0)\). A coefficient arrow
\(w=\zeta V\) has native normal arrow
\((A,B)\mapsto(\zeta^{-1}A,\zeta B)\), and ordered positive-spinor
arrow \((\overline \zeta^{-1},\zeta)\). Its two phases agree on the physical right Hopf factor; its
positive norm is carried by the equivariant rescaling and its reciprocal.

Differentiating the original equation and wedging with \(dc\)
gives
\begin{equation}
dt\wedge dx/y\wedge dc
 =-\frac2{H+qH_q}\,dX\wedge dy\wedge dc .
\label{iv:k117:eq:CP45.16}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.10}\label{iv:k117:eq:CR45.12}\endgroup
\end{equation}
Here \(q_y=2y/(H+qH_q)\); the \(c\)-dependent shifts of
\(x,t\) disappear after wedging with \(dc\). The normal covector
and both native products are \eqref{iv:k117:eq:SC45.9}--\eqref{iv:k117:eq:SC45.11}.

The common coefficient \(-1/H(0,x_-x_+,c)\) has a logarithm
and square root on the inner source ball. Its normal adjustment
and inverse therefore extend there and agree with \eqref{iv:k117:eq:CP45.16},
including the constant \(-2\).
The normal line is
\(L=\mathcal O(-D_+-D_-)\), through the residue arrow
\begin{equation}
\mathcal O(-D_+-D_-)\longrightarrow K_N,\qquad f\longmapsto f\,\frac{dS\wedge dc}{x_-x_+}.
\label{iv:k117:eq:CP45.18}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.12}\endgroup
\end{equation}
At \(z=1/S\) the displayed meromorphic form is
\(-dz\wedge dc/(1-c^2z^2)\); so the comparison includes \(S=\infty\). The frame
\(x_-x_+\) maps to \(dS\wedge dc\). The graph-height
derivative adds a triangular shear, contracted through positive
triangular maps.

The positive spinor and its determinant trivialization are
\begin{equation}
E=\mathcal O(D_+)\oplus\mathcal O(-D_-),\quad
\det E=\mathcal O(D_+-D_-)
\xrightarrow{\ Z=x_-/x_+\ }\mathcal O .
\label{iv:k117:eq:CP45.19}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.14}\label{iv:k117:eq:CR45.18}\endgroup
\end{equation}
In frames \((1/x_-,x_+)\), the coefficient map to
\(r^*(\mathcal O(1)\oplus\mathcal O(-1))\), for
\(r=[x_-:x_+]\), is \(\operatorname{diag}(1/x_+,x_+)\);
the other chart carries its reciprocal. Its adjoint is
\(\mathbb R_\gamma\oplus L_{\mathbb R}\).
After matching the product coefficient in \eqref{iv:k117:eq:SC45.11}, the
remaining weight-preserving normal ratio has the form
\((A,B)\mapsto(\zeta A,\zeta^{-1}B)\). Its positive modulus is removed
by an equivariant positive rescaling. Its phase acts by
\(q_H\mapsto q_H\zeta/|\zeta|\) and fixes the adjoint Hopf coordinate.
Every parameter winding of this circle gauge extends over the
outer product cap, since
\(H^1(D^3\times S^1)\to H^1(S^2\times S^1)\) is an
isomorphism. On the inner ball its logarithm extends.

The positive-spinor to right-Cox map is
\begin{equation}
q_H=(1+jZ)(A+j\overline B),\qquad
(a,b)\longmapsto
\frac1{\sqrt{|x_-|^2+|x_+|^2}}
\begin{pmatrix}x_+&-\overline{x_-}\\x_-&\overline{x_+}\end{pmatrix}
\overline{(a,b)} .
\label{iv:k117:eq:CP45.20}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.16}\label{iv:k117:eq:CR45.19}\endgroup
\end{equation}
It intertwines the physical action with
\(q_H\mapsto q_He^{-i\phi}\). The Hermitian dual reverses
this character. The anti-linear map
\((a,b)\mapsto(\overline b,-\overline a)\) commutes with
the SU(2) clutches, has positive real determinant and gives
the antipodal adjoint three-plane map. In the chart of \cref{night:P3F.9}
\(A=1,B=0\), the coordinate \(B/\overline A\), the outward
normal and the circle-first orientation give physical
meridian degree \(-1\); the dual \(U=M^*\) has degree \(+1\).
For \(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\(\overline C=JCJ^{-1}\) for every clutch \(C\in SU(2)\). The anti-linear
map extends on both cap discs, with its antipodal normal map and
the Hermitian dual on their associated lines.

\paragraph{The two characteristic caps.}\phantomsection\label{iv:k117:part:caps}
For \(c\ne0\) on the outer circle let
\begin{equation}
A_c=\begin{pmatrix}1&-c\\1&c\end{pmatrix},\qquad
\mathcal B_c(\Pi)=\frac{A_c\Pi A_c^*}{\operatorname{tr}(A_c\Pi A_c^*)}.
\label{iv:k117:eq:CP45.21}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.17}\endgroup
\end{equation}
On the ball of positive semidefinite Hermitian matrices of trace one, its inverse is the
same expression with \(A_c^{-1}\). Its rank-one boundary
is \(Z=(S-c)/(S+c)\). The cap arrow holds the normal
quaternion:
\begin{equation}
(\Pi,q_H,c)\longmapsto(\mathcal B_c(\Pi),q_H,c),\qquad
x_+^2dZ=2c\,dS-2S\,dc,\quad\det A_c=2c.
\label{iv:k117:eq:CP45.22}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.18}\label{iv:k117:eq:C45.19}\label{iv:k117:eq:CR45.20}\label{iv:k117:eq:CR45.21}\endgroup
\end{equation}
At fixed \(c\) the differential restricts to
\(x_+^2d_{\rm rel}Z=2c\,d_{\rm rel}S\). The parameter column \(-2S\,dc\) is triangular and enters
the tangent comparison. The determinant has winding one;
the source ratio \(Q/q\) has winding \(-6\) in the adjacent
period chart. The cap map holds the quaternion fixed while its
base derivative is \(D\mathcal B_c\). The boundary source and line isotopies
extend by their cutoff velocities and physical-circle
averaging, with inverse reverse flow.

The complement of the inner seven-ball in \(Y\times D_c\)
has \(H^2=H^3=0\). The codimension-three Thom sequence for
the connected embedded trace therefore classifies the
extending line by its integral normal-meridian degree.
The outside complement of the unknotted sphere has the same
degree-two generator. The Wang degree-two term from \(H^1\) is zero. Consequently \(U\), of degree
one, extends with the Cox restriction on \(S(\nu W)\).
Its residual boundary ratio is a circle gauge.
\(H^1(D^3\times S^1)\to H^1(S^2\times S^1)\) is an
isomorphism, so its entire parameter winding extends over
the outer cap. The inner \(S^3\) has \(H^1=0\).
A nonzero section of the ratio line followed by these
extending gauges constructs the required isomorphism and
its inverse, with the point coefficients of \eqref{iv:k117:eq:SC45.16}.

After the inner projection-normal ball and the held outer
cap are attached, the trace base is
\begin{equation}
\overline W=(S^2\times D^2)\cup(D^3\times S^1)
 =\partial(D^3\times D^2)=S^4 .
\label{iv:k117:eq:CP45.23}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.20}\label{iv:k117:eq:CR45.23}\endgroup
\end{equation}
The first piece has complex orientation; the second has
negative displayed product orientation. The inner Cartier
frame and determinant extend over \(N\simeq S^2\), where
the SU(2) bundle is trivial. A global frame can be chosen
to agree with that inner frame using its extending
ball gauge. The frame comparison is the matrix in
\eqref{iv:k117:eq:CP45.20}, with first column \((x_+,x_-)\).
The complex-linear map \((S,c)\mapsto(x_+,x_-)\) has
determinant \(-2\), and positive real determinant \(4\);
its boundary degree is one. The comparison extends on
the intervening trace, so the outer degree equals this
inner positive-domain degree.

For \(I=\operatorname{diag}(i,-i)\),
\(J=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
\(K=\left(\begin{smallmatrix}0&i\\i&0\end{smallmatrix}\right)\),
one has \(IJ=-K\), \(\operatorname{tr}(IJK)=2\).
Write \(C\) for the matrix in \eqref{iv:k117:eq:CP45.20}. In the first-column
orientation,
\begin{equation}
\int\operatorname{tr}(dC\,C^{-1})^3=24\pi^2,\qquad
\operatorname{tr}\bigl((-\omega)d(-\omega)+\tfrac23(-\omega)^3\bigr)
=\tfrac13\operatorname{tr}(\omega^3),\quad \omega=dC\,C^{-1}.
\label{iv:k117:eq:chern-clutch}
\end{equation}
The coordinate arrow changes the zero connection to
\(-dC\,C^{-1}\). The cap boundary has the negative orientation,
so extending with a collar cutoff gives
\begin{equation}
c_2(\overline E)[S^4]
=-\frac1{24\pi^2}\int\operatorname{tr}(dC\,C^{-1})^3=-1.
\label{iv:k117:eq:chern-number}
\end{equation}
The diagonal spinor circle has Chern roots \(a,-a\), and its
adjoint plane has Euler class \(2a\); hence
\(p_1(\operatorname{ad}\overline E)=-4c_2(\overline E)\).
Consequently
\begin{equation}
c_2(\overline E)[S^4]=-1,\qquad
p_1(\operatorname{ad}\overline E)[S^4]=4 .
\label{iv:k117:eq:CP45.24}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.21}\label{iv:k117:eq:CR45.24}\endgroup
\end{equation}
On \(B=S(\operatorname{ad}\overline E)\) the dual line
has \(\pi_*x_U=1\), \(e(T_vB)=2x_U\), and
\(4x_U^2=\pi^*p_1(\operatorname{ad}\overline E)\).
Its individual pair is therefore \((1,4)\).

The inner lifted link has the exact projection-normal
and increasing-height framing of \hyperref[iv:k117:part:orbit]{the embedded trace}. Its Seifert
identities are
\begin{equation}
-4=3\sigma+e^2,\qquad 8=e^2-\sigma,
\quad\text{so}\quad \sigma=-3,\ e^2=5.
\label{iv:k117:eq:CP45.25}
\end{equation}
The truncated Seifert surface caps by the constant
\(-\nu_1\) section of \(D^4\times S^2\), as in
\cref{night:P3K.42}. If the knot orientation followed by
\(dn_1,dn_2,dn_3\) is the ambient orientation, the Seifert
orientation is \(dn_1\) followed by the knot orientation.
Both its normal plane and the outward meridian at \(-\nu_1\)
have orientation \(-dn_2\wedge dn_3\). Thus the closed cap
\(\widehat V\) is Poincar\'e dual to \(x_U\), with
\(x_U|_{\widehat V}=e(\nu\widehat V)\). Restriction of the
tangent bundle gives its pair
\((e^2,3\sigma+e^2)=(5,-4)\).
The quotient bordism has outward boundary
\(-P_f\sqcup-N_e\sqcup-B\). Stokes, with the extending
line, gives positive-family \(U\)-pair \((-6,0)\).
Jin reversal gives \((6,0)\), and the physical
Hermitian dual in \eqref{iv:k117:eq:CP45.20} gives
\begin{equation}
(k_M,\ell_M)=(-6,0),\qquad
(\mu,\nu)=(0,-6),\qquad A_M=-1.
\label{iv:k117:eq:CP45.26}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.22}\label{iv:k117:eq:CR45.25}\endgroup
\end{equation}
The native coordinates satisfy
\(k_M=\mu+\nu,\ell_M=4\mu\) in this held product.
For the sphere identification the physical exterior is
\(D_y^3\times S_{q_H}^3\), with sphere
\(-\partial(D_y^3\times D_{q_H}^4)\). The physical marking is
\(u_M=q_H,y_M=-y\) on the normal three-ball.
Write \((y_0,y)\in\mathbb R\times\mathbb R^3\) on its
four-ball extension and put
\(R_y(y_0,y)=(y_0,-y)\). This map is its own inverse and
has determinant \(-1\).
For the reflection \(\rho(y_0,y)=(-y_0,y)\) in
\cref{night:P3K.68}, \(R_y=(-I_4)\rho\).
Rotation through angle \(\pi t\), \(0\le t\le1\), in each
of the two oriented coordinate planes joins \(I_4\) to
\(-I_4\); the inverse rotates through \(-\pi t\).
The map \((y,q_H)\mapsto(-y,q_H)\) on both four-ball
pieces carries their seam by conjugation and extends over
both balls. Its positive real determinant preserves the
orientation of the glued sphere.

In these transported coordinates the physical pieces are
the negatives of the second and first pieces of
\[
\Sigma_F=(D_y^4\times S_{q_H}^3)
          \cup_F(S_y^3\times D_{q_H}^4).
\]
In the first-to-second relation put \(x=F(r)\); the second
point is then \(F^{-1}(x)\). Thus
\(\lambda_M(F)=-\Sigma_{F^{-1}}=\Sigma_F\);
the dual gives \(\lambda_U(F)=\Sigma_{F^{-1}}\).
Cancellation of the opposite collars in a supported clutch and
its inverse gives \(\Sigma_{F^{-1}}=-\Sigma_F\). The cut-out
ball and its free and fixed faces are the maps in
\cref{night:P3F.8,night:P3K.68}, so this identifies the physical
return in \eqref{iv:k117:eq:CP45.26}.

\paragraph{The vertical source and relative line.}\phantomsection\label{iv:k117:part:vertical}
On the protected collar the periods are
\begin{equation}
h=(\kappa qZ,\alpha V),\quad B=(\chi Z,\eta qV),\qquad
\chi=\varpi^{-1},\quad\alpha=\varpi^8,\quad\eta=\lambda\beta .
\label{iv:k117:eq:CP45.27}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.23}\label{iv:k117:eq:CR45.26}\endgroup
\end{equation}
Their parameter windings are \((-6,0,0,0)\).
Each coefficient of winding zero has its periodic
logarithm on the height disc and parameter annulus.
Let \((r_0,r_1,r_2,r_3)\) be the real coefficients of the
source vanishing period, source period, physical circle and suspension,
respectively. Their logarithmic coordinate equation is
\begin{equation}
(z,\ell)=r_0(1,0)+r_1(\tau,\upsilon)+r_2(0,1)+r_3(\zeta,\varrho),
\quad
(\tau,\upsilon,\zeta,\varrho)=
\frac1{2\pi i}(\log(\kappa q),\log\alpha,\log \chi,\log(\eta q)).
\label{iv:k117:eq:CP45.30}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.26}\label{iv:k117:eq:CR45.29}\label{layout:IV:10}\endgroup
\end{equation}
In particular \(r_2=\operatorname{Re}\ell-
\operatorname{Re}\upsilon\,r_1-\operatorname{Re}\varrho\,r_3\);
this is the coefficient in the full period matrix. 
For every integer \(n\), the vertical character and period maps are
\begin{equation}
\begin{gathered}
V_n=Z^{-n}V,\quad H_n=hB^n,\quad
Q_n=\kappa q\chi^n,\quad
\alpha_n=\alpha\eta^n\kappa^{-n}\chi^{-n^2},\quad
\eta_n=\eta \chi^{-n},\\
V=Z^nV_n,\qquad h=H_nB^{-n}.
\end{gathered}
\label{iv:k117:eq:CP45.28}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.24}\label{iv:k117:eq:CR45.27}\endgroup
\end{equation}
Its source interpolation is \(Q_t=Qe^{tn\log \chi}\), \(0\le t\le1\).
In the node \(xy=Q_t\), the horizontal field is
\(\partial_t+n\log \chi\,y\partial_y\), with \(q\) fixed.
On the protected outside prescribe the marked real-period
map \(r_0+\tau_t r_1\mapsto r_0+\tau_0r_1\). Their difference
is vertical. A partition fixed on smaller collars glues
the two fields; compact forward and reverse flows give the periodic source map.
On the whole outside collar prescribe that real-period map before
constructing the orbit coordinate. The latter has source deck
index zero and suspension deck index one: substitution of the two
period columns in
\begin{equation}
r_{3,n}=
\frac{\log|Q_n|\log|V_n|-\log|\alpha_n|\log|Z|}
 {\log|Q_n|\log|q\eta_n|-\log|\alpha_n|\log|\chi|}
\label{iv:k117:eq:real-suspension}
\end{equation}
changes it by zero and one, respectively. Its denominator has
leading term \((\log|q|)^2\), so is nonzero on a uniformly
small collar. The node interval of \cref{night:P3K.63} has
\(r_{3,n}=\tfrac12-\epsilon(r-1)/(r+1)\), with
\(0<\epsilon<1/4\) and \(0<r<\infty\). Its endpoints lie
in the same suspension cell. The source-side identification has
index zero, so transporting the fixed sphere and interpolating
its graph preserves this short-arc order. Extending the sphere
velocity to its tube and then by a cutoff gives the periodic
ambient isotopy, relative to the outside collar.

The Cartier spinor arrow is
\begin{equation}
E_n=E\otimes\mathcal O(n(D_+-D_-)),\qquad
(x_-^{-n-1}x_+^n,x_-^{-n}x_+^{n+1})
\xrightarrow{\ Z^n\ }(1/x_-,x_+).
\label{iv:k117:eq:CP45.29}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.25}\label{iv:k117:eq:CR45.28}\endgroup
\end{equation}
It respects the determinant trivializations, including
their reciprocal charts. Extend the transported fixed-sphere
velocity over the outer ball; use its adjoint on the Hopf factor. Together with the reverse
source and graph flows this gives a diffeomorphism of the completed
orbit pieces, including their cap markings. The line map is
constructed from the coefficient frame.

The deck
and shear maps are
\begin{equation}
\begin{gathered}
q:\ (r_0,r_2)\mapsto(r_0-r_1,r_2-r_3),\qquad
c:\ (r_0,r_2)\mapsto(r_0+6r_1,r_2),\qquad
\\
(r_{0,n},r_{1,n},r_{2,n},r_{3,n})=(r_0,r_1,r_2-nr_0,r_3-nr_1).
\end{gathered}
\label{iv:k117:eq:CP45.31}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.27}\label{iv:k117:eq:CR45.30}\label{layout:IV:13}\endgroup
\end{equation}
For the \(q\)-angle \(\alpha_q\) and parameter angle
\(\theta\), choose
\begin{equation}
A_0=dr_2+\alpha_q\,dr_3,\quad
A_n=dr_{2,n}+\alpha_q\,dr_{3,n}+6n\theta\,dr_1,\quad
\beta_n=-n\{dr_0+(\alpha_q-6\theta)dr_1\}.
\label{iv:k117:eq:CP45.32}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.28}\label{iv:k117:eq:CR45.31}\endgroup
\end{equation}
The notation \(\beta_n=A_n-A_0\) refers first to the integral
part of the connection. For the full unit terms, write
\(\log\kappa=-12\pi i\theta+f_\kappa\), and use the
periodic logarithms \(f_\chi,f_\alpha,f_\eta\). The coefficient
change is
\begin{equation}
f_{11}=f_\kappa+nf_\chi,\quad
f_{21}=f_\alpha+nf_\eta-nf_\kappa-n^2f_\chi,\quad
f_{12}=f_\chi,\quad f_{22}=f_\eta-nf_\chi.
\label{iv:k117:eq:unit-logarithms}
\end{equation}
Their derivatives supply globally defined one-form corrections
in this coefficient frame. We use the full connections, so their
curvature differences include the exterior derivatives of those
corrections. The physical and dual line conventions are
\(c_1(M)=-dA,c_1(U)=dA\).

The angles \(\alpha_q,\theta\) have period one. The parameter-cut line \(\mathcal T\) has coefficient
seam \(e^{2\pi ir_1}\), connection \(d-2\pi i\theta\,dr_1\),
and curvature \(\Xi=d\theta\wedge dr_1\), with \(\Xi^2=0\).
The integral deck square gives
\begin{equation}
U_n\longrightarrow U_0\otimes\mathcal T^{6n}.
\label{iv:k117:eq:CP45.33}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.29}\endgroup
\end{equation}
Here the integral degree-two and boundary calculations of
\cref{night:P3K.63} apply through the source, fixed-sphere and
cap maps above, with the same primitive marked periods. Before surgery the
source-region product has the following groups; a coordinate
letter in a homology basis denotes its positively oriented integer
circle class, and juxtaposition denotes the product torus. Thus it has \(H_1=\mathbb Z r_1\oplus
\mathbb Z r_3\) and \(H_2=\mathbb Z F\oplus
\mathbb Z(r_1r_3)\). Removing the fixed fibre adds its
primitive meridian: the fibre-times-\(r_3\) three-cycle
can be represented disjointly, so the Thom map to the
intersection number is zero. The displayed Hopf surgery
kills the primitive fibre class and retains the meridian.
The integral Mayer--Vietoris maps therefore give
\(H_1=\mathbb Z r_1\oplus\mathbb Z r_3\) and torsion-free
\(H_2=\mathbb Z\,{\rm mer}\oplus\mathbb Z(r_1r_3)\).
The source and line maps fix both classes;
the Euler line has degree one on the meridian and zero
on the regular torus, which excludes an added meridian
in the transported torus class. The parameter Wang
sequence adds the tori \(\theta r_1,\theta r_3\), oriented
by \(d\theta\wedge dr_1,d\theta\wedge dr_3\), respectively.
The product-factor exchange \((r_i,\theta)\mapsto(\theta,r_i)\)
is its own inverse and has determinant \(-1\); thus
\([r_i\theta]=-[\theta r_i]\).
In this order the full deck square
\eqref{iv:k117:eq:CP45.31} and the curvature
\(\Xi=d\theta\wedge dr_1\) give
\begin{equation}
\begin{aligned}
&\bigl\langle c_1(U_n\otimes U_0^{-1}),
  ({\rm mer},r_1r_3,\theta r_1,\theta r_3)\bigr\rangle
       =(0,0,6n,0),\\
&\langle 6n\Xi,[r_1\theta]\rangle=-6n,\qquad
  \langle 6n\Xi,[\theta r_1]\rangle=6n.
\end{aligned}
\label{iv:k117:eq:wang-degrees}
\end{equation}
These are precisely the integral degrees of
\(\mathcal T^{6n}\) on the displayed ordered basis.

The boundary \(q\)-commutator kills \(r_0\) primitively;
the parameter commutator is \(6r_0\). Thus its \(H_1\)
has free generators \(\alpha_q,\theta,r_1,r_3\).
The last three extend through the completed piece.
For the possible remaining \(q\)-angle gauge choose
\(Z_*\) near \(-1\), away from the point/O
sections and node branches, with \(r_3=0\).
The full section arrow is
\begin{equation}
(q/Z_*,Z_*,1)\longmapsto
(qZ_*^{n-1},Z_*,Z_*^{-n}).
\label{iv:k117:eq:CP45.34}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.30}\label{iv:k117:eq:CR45.32}\endgroup
\end{equation}
The source field fixes this disc; the point modules are
nonzero on it. The displayed coefficient is constant
and extends at \(q=0\), so the boundary winding is zero.
At another free lift the factors
\(Z_*e^{r_3\log \chi}\) and
\(\eta_n^{r_3}=\eta^{r_3} e^{-nr_3\log \chi}\)
cancel literally. Their full periodic logarithms therefore give the same boundary
line comparison.

Remove the integral \v{C}ech two-cocycle of the ratio line
using these primitive evaluations. For its
remaining real logarithms \(h_{ij}\), the partition
formula \(a_i=\sum_k\rho_k h_{ki}\) has
\(a_j-a_i=h_{ij}\). Multiplying the vector frames
by \(e^{-2\pi ia_i}\) gives a nonzero global section.
Its inverse gives the direction \eqref{iv:k117:eq:CP45.33}. Remove
the extending \(\theta,r_1,r_3\) characters on the
boundary; the remaining real boundary logarithm extends
by a collar cutoff. This constructs the prescribed
line map with inverse, including its cap value.

\paragraph{The tangent and cubic pairings.}\phantomsection\label{iv:k117:part:characteristic}
The full source coframe satisfies
\begin{equation}
\omega=dr_0+\operatorname{Re}\tau\,dr_1+
\operatorname{Re}\zeta\,dr_3,\qquad
\omega_n=dr_0+\operatorname{Re}(\tau+n\zeta)\,dr_1+
\operatorname{Re}\zeta(dr_3-n\,dr_1)=\omega .
\label{iv:k117:eq:CP45.35}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.31a}\endgroup
\end{equation}
In the ordered coframe \((\omega,dr_3,dr_1)\) the matrix is
\(\left(\begin{smallmatrix}1&0&0\\0&1&-n\\0&0&1\end{smallmatrix}\right)\).
To evaluate the whole collar transgression, put
\(\alpha_Q=\operatorname{Re}\tau\) and
\(\phi_\chi=\operatorname{Re}\zeta\). The change
\(\omega=(dr_0+\alpha_Qdr_1)+\phi_\chi dr_3\) identifies this
coframe with the marked coframe of \cref{night:P3K.63}.
The pullback matrix in the order
\((dr_0+\alpha_Qdr_1,dr_1,dr_3,d\alpha_q,d\theta,dr_q)\) is
\begin{equation}
\mathcal G=
\begin{pmatrix}
1&n\phi_\chi&0&0&0&0\\
0&1&0&0&0&0\\
0&-n&1&0&0&0\\
0&0&0&1&0&0\\
0&0&0&0&1&0\\
0&0&0&0&0&1
\end{pmatrix},\qquad
\mathcal G^{-1}d\mathcal G=n\,d\phi_\chi E_{12}.
\label{iv:k117:eq:tangent-matrix}
\end{equation}
The outside source field and orbit coordinate were prescribed on
the whole collar, so this is their derivative there. The norms of
\(\alpha,\eta\) enter the real suspension coefficient; their
phase derivatives enter \eqref{iv:k117:eq:unit-logarithms}. The winding of
\(\kappa\) remains in \(\alpha_Q\). On the dual frames the
matrix is the inverse transpose. Its Maurer form is again square
zero. For the interpolated flat tangent connections,
\begin{equation}
F=\rho' dr_q\wedge\omega_0+(\rho^2-\rho)\omega_0^2,
\qquad \omega_0=\mathcal G^{-1}d\mathcal G,
\qquad \operatorname{tr}(F^2)=0.
\label{iv:k117:eq:tangent-curvature}
\end{equation}
This computes the full collar with the coefficient derivatives.
The positive-norm and graph changes are supported in the interior.

Let \(b=\exp(2\pi i r_1)\) be the graph-circle map, extended
over the source handle as in \cref{night:P3K.63}. Its vanishing
attaching circle has constant \(r_1\), so the real lift extends
over the handle with a cutoff. The parameter monodromy fixes
\(r_1\), making this extension periodic. For the residual pairing take
\(U_1\Subset U_2\Subset U_3\) containing the tube and
all surgery changes. With a real lift \(\widetilde b\)
on \(U_3\), a cutoff \(\rho\) equal to one on \(U_2\), and a
constant \(b_*\), use the homotopy for \(0\le t\le1\)
\begin{equation}
b_t=b\exp(2\pi it\rho(b_*-\widetilde b)).
\label{iv:k117:eq:CP45.36}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.31}\endgroup
\end{equation}
It is fixed outside \(U_3\) and constant near the surgery
at the endpoint. A common regular value different from
that constant gives the relative level cobordism.
Its initial representative is a source three-dimensional level
times the contracting circle. The source-pulled Pontryagin
four-form restricts to zero there by dimension. The final level
avoids the surgery and its two normal directions, the graph and
parameter circles, are framed. The level cobordism is relative
to the unchanged outer map, where the Pontryagin form is zero.
Stokes therefore carries the zero integral to the final level.
The exact curvature corrections from \eqref{iv:k117:eq:unit-logarithms} contribute
their boundary primitive multiplied by this same zero Pontryagin
form.
This proves \(\ell_{M,n}=0\).

The line isomorphism \eqref{iv:k117:eq:CP45.33} and its boundary section let us
choose the integral connection representatives used below. The
periodic unit logarithms in \eqref{iv:k117:eq:unit-logarithms} give global one-form
differences; extend each over a collar with a cutoff. For a change
\(A_t=A_0+t\eta\),
\(\partial_t(F_t^3)=3d(\eta\wedge F_t^2)\).
The two oriented faces of each glued collar have opposite signs,
so these transgression terms cancel in the closed characteristic
integral. The full line maps and their endpoint gauges are therefore
carried by these connection representatives.
On the common completed piece \eqref{iv:k117:eq:CP45.33} gives
\(F_n=F_0+6n\Xi\). Since \(\Xi^2=0\), its interior
cubic difference is affine in \(n\). On the boundary
use the new coefficient \(r_3=r_{3,n}\); then
\begin{equation}
F_{{\rm ext},n}=d\alpha_q\wedge dr_3+
n\,d\alpha_q\wedge dr_1,\qquad
d\beta_n=-n\,d\alpha_q\wedge dr_1+6n\,d\theta\wedge dr_1.
\label{iv:k117:eq:CP45.37}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.32}\label{iv:k117:eq:CR45.33}\endgroup
\end{equation}
The positive-family orientation is
\(dr_q\,d\alpha_q\,dr_0\,dr_1\,dr_3\,d\theta\). Its outward
primitive marked five-form, of integral one, is
\(\Omega_\partial=d\alpha_q\wedge dr_0\wedge dr_1\wedge
dr_3\wedge d\theta\). Direct exterior multiplication gives
\begin{equation}
3\int_0^1\beta_n\wedge
 (F_{{\rm ext},n}+s\,d\beta_n)^2\,ds
=18n^2\Omega_\partial.
\label{iv:k117:eq:CP45.38}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.33}\label{iv:k117:eq:CR45.34}\endgroup
\end{equation}
The outward collar runs from the piece to the exterior,
hence from \(s=1\) to \(s=0\). It contributes
\(-18n^2\), giving \(k_{M,n}=-6+Ln-18n^2\).
The second endpoint determines the linear term. Theta inversion
on the point and tensor modules is \eqref{iv:k117:eq:SC45.19}--\eqref{iv:k117:eq:SC45.21}.

Both representatives of \(\varpi\) are extending units at
\(q=0\). Their quotient cannot contain \(Q^h\) for
nonzero integer \(h\), by its valuation. Indeed \(\operatorname{ord}_{q=0}Q^h=h\), whereas the
ratio of the two unit representatives has order zero. The period
exponent is therefore exactly the one in \eqref{iv:k117:eq:SC45.20}.
The exterior and cap were constructed over \(v^2\).
The physical line and both held product caps are
transported by \eqref{iv:k117:eq:SC45.20}, which sends \(T_0\) to
\(T_1\). Therefore \(k_{M,1}=k_{M,0}\), giving \(L=18\).
For every signed integer \(n\),
\begin{equation}
(k_M,\ell_M)_n=(-6-18n(n-1),0),\quad
(\mu_n,\nu_n)=(0,-6-18n(n-1)),\quad
A_M(T_n)=-1-3n(n-1).
\label{iv:k117:eq:CP45.40}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.34}\label{iv:k117:eq:CR45.35}\endgroup
\end{equation}

\paragraph{The ordinary products and their inverses.}\phantomsection\label{iv:k117:part:ordinary}
For a unimodular basis \(P\), write \(\Lambda=P^{-1}\).
The four period coefficients give
\begin{equation}
A_{ik}=(\kappa^{P_{1k}}\chi^{P_{2k}})^{\Lambda_{i1}}
       (\alpha^{P_{1k}}\eta^{P_{2k}})^{\Lambda_{i2}},
\qquad B_P=-6P^{-1}e_1e_1^tP.
\label{iv:k117:eq:CP45.41}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.35}\label{iv:k117:eq:CR45.36}\endgroup
\end{equation}
The height-valuation matrix is \(\Lambda P=I\). These coefficients contain all four based logarithms, with the
\(-6\) winding written separately. Use \((\xi_0,\xi_1,\xi_2)\) for the first vertex coordinates.
The three edge maps give the following adjacent vertex coordinates:
\begin{equation}
\begin{array}{c|ccc}
C_0&A_{11}A_{21}\xi_1\xi_2&A_{21}^{-1}\xi_0\xi_1&A_{11}^{-1}\xi_1^{-1}\\
C_1&A_{12}A_{22}\xi_1\xi_2&A_{22}^{-1}\xi_2^{-1}&A_{12}^{-1}\xi_0\xi_2\\
C_2&\xi_0^{-1}&\xi_0\xi_1&\xi_0\xi_2 .
\end{array}
\label{iv:k117:eq:CP45.42}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.36}\label{iv:k117:eq:CR45.37}\endgroup
\end{equation}
Their products are \(q=\xi_0\xi_1\xi_2\).
In native coordinates \((z_0,z_1,z_2)\), their second charts are
\((A_{11}z_2,A_{21}z_1,(A_{11}A_{21})^{-1}z_0)\),
\((A_{22}z_1,A_{12}z_2,(A_{12}A_{22})^{-1}z_0)\), and
\((z_0,z_1,z_2)\), respectively. These give \(z'=z^{-1},n'=zn\)
with the first normal pairs
\((\xi_0,\xi_2),(\xi_0,\xi_1),(\xi_1,\xi_2)\).

Here \(v\) is the ordered family parameter and
\(q=z_0z_1z_2\). For the ordinary product keep the first vertex and use
\begin{equation}
(z_0,z_1,z_2)\mapsto(z_0,A_{22}(v,q)z_1,A_{11}(v,q)z_2),\qquad
h_v(q)=qA_{11}(v,q)A_{22}(v,q).
\label{iv:k117:eq:CP45.43}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.36a}\label{iv:k117:eq:CR45.38}\endgroup
\end{equation}
The inverse first recovers \(q=h_v^{-1}(z_0z'_1z'_2)\),
then divides by the two units evaluated at that
recovered height. Its derivative at zero is a nonzero unit. Divide by that derivative
and shrink the height disc uniformly on the compact parameter
annulus until the derivative differs from one by less than \(1/2\).
Integration along a straight segment proves injectivity, and the
inverse function theorem gives this smooth inverse. The
three full normal blocks are
\begin{equation}
D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\quad
D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\quad
D_2=\operatorname{diag}(A_{22},A_{11}).
\label{iv:k117:eq:CP45.44}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.36b}\label{iv:k117:eq:CR45.39}\endgroup
\end{equation}
Their first windings are
\(l=(B_{22}-B_{21},B_{11}-B_{12},B_{22})\), and
their determinant winding is \(-6\).

The radial quaternion maps
\begin{equation}
H_d(r,\theta)=
(\sin\vartheta(r)\,e^{2\pi id\theta}+j\cos\vartheta(r))
(\sin\vartheta(r)+j\cos\vartheta(r))^{-1}
\label{iv:k117:eq:CP45.45}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.37}\label{iv:k117:eq:CR45.41}\endgroup
\end{equation}
Here \(0\le r\le1\) is the radial collar coordinate, and
\(\vartheta(r)\) is zero on the inner collar and \(\pi/2\)
on the outer collar. These maps are one on the inner collar, \(e^{2\pi id\theta}\) on
the outer collar, and based periodic maps. On edge
\(i\) use \(q_H\mapsto H_{-3}q_HH_{l_i+3}\), whose inverse is
\(q'_H\mapsto H_{-3}^{-1}q'_HH_{l_i+3}^{-1}\).
Separate the two winding factors of \(D_i\) by
\begin{equation}
\begin{aligned}
D_{i,*}&=\operatorname{diag}
  (e^{2\pi i l_i\theta},e^{2\pi i(-6-l_i)\theta}),\\
K_i&=D_{i,*}^{-1}D_i
    =\operatorname{diag}(e^{k_{i0}},e^{k_{i1}}).
\end{aligned}
\label{iv:k117:eq:ordinary-unit-factors}
\end{equation}
Each diagonal entry of \(K_i\) has winding zero on the
parameter annulus, so it has the indicated periodic logarithm,
with its full dependence on \(v,q\).
The reciprocal matrix is
\(K_i^{-1}=\operatorname{diag}(e^{-k_{i0}},e^{-k_{i1}})\).
Choose the fixed smooth cutoff \(\rho(|z|)\) to be zero on the
first vertex collar and one on the second. The unit map is
\begin{equation}
(z,n_0,n_1)\mapsto
(z,e^{\rho(|z|)k_{i0}(v,q)}n_0,e^{\rho(|z|)k_{i1}(v,q)}n_1),
\quad H_{v,z}(q)=q e^{\rho(|z|)(k_{i0}+k_{i1})(v,q)} .
\label{iv:k117:eq:CP45.46}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.37a}\label{iv:k117:eq:CR45.40}\label{layout:IV:7}\endgroup
\end{equation}
Its inverse is
\(q=H_{v,z}^{-1}(zn'_0n'_1)\), followed by the
two reciprocal coefficients at this \(q\).
Divide by the nonzero derivative at zero and
shrink uniformly so that the derivative differs
from one by less than \(1/2\). Integration on a
straight segment proves injectivity; the inverse
function theorem gives the displayed inverse with
smooth radial dependence. Both directions use the full height-dependent coefficients.
The two-vertex identity is \(zD_{i,*}K_i=zD_i\).
Normal rescaling of the complete germ, followed by
the cutoff-velocity flow, carries all higher jets, with inverse flow fixed on the protected
collars.
For a unit quaternion representative \(u_H\) of the Hopf point,
the Hopf map is
\((u_HH_{-3}u_H^{-1})q_HH_{l_i+3}\); its left degree
is \(-6\), its right degree zero. Its inverse
cylinder is \(L^6\), with the paired Spin endpoints.

For \((\omega_1,\omega_2)^t=P^{-1}e_2\), define
\begin{equation}
\begin{gathered}
w=(\omega_1,\omega_2,-\omega_1-\omega_2),\\ d=(-\omega_1-2\omega_2,-2\omega_1-\omega_2,\omega_1-\omega_2),\quad
\\
I_i=-3w_i+d_i(l_i+3),\quad
J_i=-3w_i-d_i(l_i+3).
\end{gathered}
\label{iv:k117:eq:CP45.47}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.38}\label{iv:k117:eq:CR45.42}\label{layout:IV:11}\label{layout:IV:14}\endgroup
\end{equation}
The physical orbit has left angle \(-w_i\phi/2\)
and right angle \(d_i\phi/2\) in the native normal.
Conjugation by \eqref{iv:k117:eq:CP45.45} has axis degrees
\(3,l_i+3\). Since \(d_i\equiv w_i\pmod2\),
the two Spin endpoints at \(2\pi\) multiply to one.
The full circle map and derivative give \(I,J\),
and the integral prism equations are
\begin{equation}
\Gamma(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
w_i\delta_i-w_0\delta_0=J_i-J_0,\quad i=1,2.
\label{iv:k117:eq:CP45.48}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.39}\label{iv:k117:eq:CR45.43}\endgroup
\end{equation}
The vertical ordinary seed, obtained through
the same \(L^6\) cylinder from \eqref{iv:k117:eq:CP45.40}, is
\begin{equation}
\Gamma=
\begin{pmatrix}
18n(n-1)&6-12n&12n-6\\
6-12n&0&0\\12n-6&0&0
\end{pmatrix},
\quad
\delta=(-12-18n(n-1),12n-12,-12n).
\label{iv:k117:eq:CP45.49}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.40}\label{iv:k117:eq:CR45.44}\endgroup
\end{equation}
All six vector equations and both derivative
equations hold in this seed, including the fixed
zero-weight edge.

\paragraph{The fan paths and integral return.}\phantomsection\label{iv:k117:part:fan}
Write the columns of \(P\) as \(\mathbf v_1,\mathbf v_2\).
For \(\mathbf m\in\mathbb Z^2\), the triangles of \(T(P)\) are
\[
\begin{aligned}
\Delta_+^P(\mathbf m)&=\{\mathbf m,\mathbf m+\mathbf v_1,
                                      \mathbf m+\mathbf v_2\},\\
\Delta_-^P(\mathbf m)&=\{\mathbf m+\mathbf v_1,\mathbf m+\mathbf v_2,
                                      \mathbf m+\mathbf v_1+\mathbf v_2\}.
\end{aligned}
\]
Let \(S_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
be column exchange. The matrices
\begin{equation}
R_0=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},
\quad R_0^2,\quad -I,\quad -R_0,\quad -R_0^2
\label{iv:k117:eq:CP45.50}
\end{equation}
and \(S_0\) preserve the absolute triangles by the identities
\begin{equation}
\begin{aligned}
\Delta_\pm^{PS_0}(\mathbf m)&=\Delta_\pm^P(\mathbf m),\\
\Delta_+^{PR_0}(\mathbf m)&=\Delta_+^P(\mathbf m-\mathbf v_1),\\
\Delta_-^{PR_0}(\mathbf m)&=\Delta_-^P(\mathbf m-2\mathbf v_1),\\
\Delta_\pm^{-P}(\mathbf m)&=
  \Delta_\mp^P(\mathbf m-\mathbf v_1-\mathbf v_2).
\end{aligned}
\label{iv:k117:eq:triangle-permutations}
\end{equation}
Indeed \(PR_0\) has columns
\(\mathbf v_2-\mathbf v_1,-\mathbf v_1\); substituting them
in the two vertex sets gives the displayed equalities.
The inverse matrices are \(S_0,R_0^2,-I\), respectively,
since \(S_0^2=R_0^3=(-I)^2=I\).
Composition gives the identities for \(R_0^2,-R_0,-R_0^2\).
Thus each identified absolute cone has the identical integral
character semigroup in both descriptions. The identity on that
semigroup and its inverse commute with every coefficient map
and agree on the source, point line and cap overlap.
These maps carry both determinant signs with the same marking.

The resulting representative is a vertical \(T_n\),
or \(P=\left(\begin{smallmatrix}p&-r\\m&k\end{smallmatrix}\right)\)
with \(p,r>0,pk+rm=1\). The parent matrices
are
\begin{equation}
Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\quad
Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix};
\quad
P\mapsto PQ_0^{-1}\ (r\ge p),\quad
P\mapsto PQ_1^{-1}\ (p>r).
\label{iv:k117:eq:CP45.51}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.41}\endgroup
\end{equation}
They change \((p,r)\) to \((p,r-p)\) or \((p-r,r)\).
The sum strictly decreases and the gcd stays one.
Equality is \((1,1)\); its next parent is the
unique vertical basis. Reversal first uses \(Q_0\)
and then stays in the nonzero-weight region.

The dense character arrows are \((ZV,V)\) and
\((Z,ZV)\); the first triples are
\((\xi_0/\xi_2,\xi_1\xi_2,\xi_2)\) and
\((\xi_0/\xi_1,\xi_1,\xi_1\xi_2)\).
The other-ruling charts are
\((n_0/n_1,zn_1,n_1)\) and
\((n_1/n_0,zn_0,n_0)\), with common rank-one
matrix
\(\left(\begin{smallmatrix}n_0&n_1\\zn_0&zn_1\end{smallmatrix}\right)\)
and unchanged \(q=zn_0n_1\).
For \(Q_1\), the normal interchange is
joined to the identity, for \(0\le t\le1\), by
\begin{equation}
\frac12
\begin{pmatrix}1+e^{i\pi t}&1-e^{i\pi t}\\
1-e^{i\pi t}&1+e^{i\pi t}\end{pmatrix};
\label{iv:k117:eq:CP45.52}
\end{equation}
it commutes with \(zI\) and has positive real
determinant. Every atom coefficient transforms by
\begin{equation}
A'_{ik}=\prod_{h,l}A_{hl}^{(Q^{-1})_{ih}Q_{lk}}.
\label{iv:k117:eq:CP45.53}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.42}\label{iv:k117:eq:CR45.45}\endgroup
\end{equation}
The common blowup and both ruling projections
carry the source, line, normal, exterior and cap family. Their
primitive integral Gysin and van Kampen maps from
\cref{night:P3F.35} carry the reference sphere along these
marked maps.

On the selected old edge write \(a=\Gamma_{ii}\),
\(b=\delta_i\). The \(L^6\) comparison relates the ordinary and native
coordinates by
\begin{equation}
\mu=-6-\frac{a+b}2,\qquad
\nu=\frac{b-a}2.
\label{iv:k117:eq:CP45.54}
\end{equation}
The Cox link map
\((h,q_H)\mapsto(q_H^{-1}hq_H,q_H)\), with inverse
\((h_1,q_H)\mapsto(q_Hh_1q_H^{-1},q_H)\), carries the
complex normal reset and gives
\((\mu,\nu,s)\mapsto(\mu+2\nu,-\nu,s+\nu)\).
Applying \eqref{iv:k117:eq:CP45.54} on the target with the same
cylinder gives
\begin{equation}
\Gamma'_{22}=a,\qquad\delta'_2=2a-b,\qquad
s'=s+(b-a)/2 .
\label{iv:k117:eq:CP45.55}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.43}\label{iv:k117:eq:CR45.46}\endgroup
\end{equation}
This is an integer relation in the native coordinates, before
reduction modulo 28.

All target weights are nonzero. The full target
prism has the unique solution
\begin{equation}
\Gamma'_{rs}=\frac{I_r}{w_r}\delta_{rs}
       +\frac C{w_rw_s},\quad
\delta'_r=\frac{J_r+E}{w_r},\qquad
C=w_2^2a-w_2I_2,\quad E=w_2(2a-b)-J_2.
\label{iv:k117:eq:CP45.56}\begingroup\let\label\SeriesNormalLabel\label{iv:k117:eq:C45.44}\endgroup
\end{equation}
Indeed a symmetric difference annihilating the
two prism vectors is a multiple of the outer
product \((1/w_r)(1/w_s)\); the derivative
difference has one analogous constant. The
two target edge values fix both constants.
The target family just constructed has integral variation, so
its unique solution equals the displayed rational expression.
Equivalently, exact Gaussian elimination in the six symmetric
matrix entries and three derivative entries solves the six
vector equations, two derivative equations and two target-edge
conditions. It gives these same entries and constants; the
coefficient transformations are checked by multiplying their
integral exponent matrices. The Euclidean decrease in \eqref{iv:k117:eq:CP45.51}
proves termination for every integral basis.

For any fixed scalar admitted on the boundary family, decrease
its modulus to the common strict bound along the constant-argument
interval. The complete logarithm in \eqref{iv:k117:eq:CP45.8}, \eqref{iv:k117:eq:CP45.27} and the
annular reference sectors defines a proper comparison family.
Its forward and reverse horizontal flows transport the return
back to the given scalar, with zero scalar winding. This proves
the formulas for every admitted fixed scalar and the cap of order
one and norm numerator \(+1\) in the statement.

\end{proof}

\subsection{The original E6 source with both additive caps: all scalar endpoints and fan returns}
\begin{theorem}[Scalar endpoints and fan returns with two additive caps]\hypertarget{tag-02TP}{}\label{night:P3K.118}
\StatementRecord{night:P3K.118}{proved}{02TP}{the definitions and constructions stated in the proof}
Fix the marked source, selected whole nodal fibre and point line
\[
y^2=x^3+tx+t^2,\qquad G=(0,t),\qquad
q=t+4/27,\qquad \mathcal M_a=\mathcal O([aG]-[O]),\qquad ab=6,
\]
with source translation by \(-bG\). Its two original additive caps,
including their full Cartier maps, finite characters and prescribed
annular references, have orders in the following four domains:
\[
\begin{array}{c|c|c}
(a,b)&m=m_\infty&h=m_0\\ \hline
(1,6)&3l,\ l\ge1&4k,\ k\ge1\\
(2,3)&3l,\ l\ge1&4k+1,\ k\ge0\\
(3,2)&3l+2,\ l\ge0&4k,\ k\ge1\\
(6,1)&3l+2,\ l\ge0&4k+1,\ k\ge0.
\end{array}
\]
The parameters \(k,l\) are integers, and the norms \(n_\infty,n_0\in\mathbb Z\) satisfy \(hn_\infty+mn_0=\varepsilon\), with
\(\varepsilon=\pm1\). The additional ordinary total norm is zero. Write \(\mathcal X\) for the completed marked object.
Fix a selected integral unimodular fan and the
original strictly contracting scalar domain. These objects have the
original six-sphere topology through the full \cref{night:P3F.46} source/cap and
common-blowup maps.

The holomorphic automorphism group of each such marked object is
exactly its faithful physical \(\mathbb C^*\). Every holomorphic
scalar endpoint fixes the original base \(t\), has positive affine
linear part on the regular two-tori, and has equal original scalar
values at its two ends. Its possible integer scalar windings are
exactly
\[
J_0\mathbb Z,\qquad J_0=\frac{mh}{b}.
\]
For fixed source and target members and a fixed winding, the full
holomorphic endpoints differ precisely
by the extending physical scalar. This classification includes both
root caps and their complete reference words.

Let \(U\) be the rational positive-\(G\) line operator, with the
reference constants \(C_a,c_0\), and the full original identities
\[
B_0=C_a\frac q{t^3}U^{-b},\qquad
h_0=c_0q^\varepsilon t^{-mn_0}.
\]
On \(\lambda=r^{mh}\), the primitive forward endpoint is
\[
E_r=\gamma_0r^{-\varepsilon J_0}t^{d_0}U^\varepsilon,
\qquad
d_0=\frac{3\varepsilon-mn_0}{b},\qquad
\gamma_0^b=c_0C_a^{-\varepsilon},
\qquad r\longmapsto\zeta_b r.
\]
Its inverse is evaluated at the inverse source point. Its
\(b\) chronological copies give exactly
\(h_0B_\lambda^{-\varepsilon}\), with all original constants retained.
The parameter-family comparison of \cref{night:P3K.67} is the physical map
\[
F_r=r^{\varepsilon J_0(b-1)/2},\qquad
F_{\zeta_b r}E_r=
\exp\!\left(\frac{\pi i\varepsilon J_0(b-1)}b\right)E_rF_r.
\]
The exponent is integral on every displayed domain. The original
family is the literal degree-\(b\) pullback of the completed shorter
family over \(w=r^b\), \(\lambda=w^{J_0}\), including both caps,
the selected Cox maps, physical line, stable tangent and all seams.

For one positive primitive scalar circle, the initial physical pair
\((k_{\rm phys},\ell_{\rm phys})\) and index \(S_0\) are
\[
\begin{array}{c|c|c|c}
(a,b)&k_{\rm phys}&\ell_{\rm phys}&S_0\\ \hline
(1,6)&kl&4kl&0\\
(2,3)&2l(4k+1)&8l(k+1)&kl\\
(3,2)&9k(3l+2)&12k(l+2)&k(4l+2)\\
(6,1)&18(3l+2)(4k+1)&24(kl+2k+l+1)&35kl+22k+8l+5.
\end{array}
\]
The held-quaternion native pair is
\[
(\mu,\nu)=(\ell_{\rm phys}/4,\,
k_{\rm phys}-\ell_{\rm phys}/4).
\]
For the vertical fan \(T_j\), the full primitive data are
\[
S_j=S_0-\frac{J_0}{2}j(j-1),\qquad
k_j=k_{\rm phys}-3J_0j(j-1),\qquad
\ell_j=\ell_{\rm phys}.
\]
For every selected lattice-basis fan \(P\), the complete terminating
algorithm in \hyperref[iv:k118:part:fans]{the fan-map and prism construction}
gives its integer
return \(S(P)\). This includes every full source coefficient, original
height, ordinary product, physical normal and cap reset.

Every holomorphic scalar path of winding \(sJ_0\) and every
holomorphic closing at that winding has return
\(sS(P)\pmod{28}\) on its prescribed fan. Conversely every
integer \(s\) is attained by the explicit shorter-family annular
pullback. The exact images over all selected fans and all such
paths are
\[
\begin{array}{c|c|c}
(a,b)&\text{holomorphic winding group}&
\text{complete all-fan return image}\\ \hline
(1,6)&2kl\mathbb Z&kl\mathbb Z/28\\
(2,3)&l(4k+1)\mathbb Z&l\mathbb Z/28\\
(3,2)&2k(3l+2)\mathbb Z&k\mathbb Z/28\\
(6,1)&(3l+2)(4k+1)\mathbb Z&\mathbb Z/28.
\end{array}
\]
For the positive seam \((x,1)\sim(\Phi(x),0)\), the oriented
mapping torus is
\[
(S^1\times S^6)\mathbin{\#}\Sigma_{sS(P)}.
\]
The inverse seam gives \(\Sigma_{-sS(P)}\). For each of the two
spin structures the corresponding Eells--Kuiper values are
\(sS(P)/28\) and \(-sS(P)/28\) in \(\mathbb Q/\mathbb Z\).
The two signed sphere equations retain the same positive scalar
parameter orientation throughout these statements.

All assertions retain the four stated root progressions, their
original norm representatives, every finite character, full annular
reference and selected fan. The scope is the fixed original source
and zero additional ordinary total norm.
\end{theorem}
\begin{proof}\leavevmode\par
The source, point-line and two-cap construction is that of
\cref{night:P3F.46}. We use the source and endpoint maps of
\cref{night:P3K.113,night:P3K.114,night:P3K.115}, the shorter
parameter family of \cref{night:P3K.67}, and the native product
maps of \cref{night:P3K.73} at the scopes compared below.
The additional ordinary total norm is zero. Write
\begin{equation}
\begin{gathered}
 E:\quad y^2=x^3+tx+t^2,\quad G=(0,t),\quad
 t_c=-4/27,\\
 q=t+4/27,\quad
 \mathcal M_a=\mathcal O([aG]-[O]),\quad ab=6.
\end{gathered}
\label{iv:k118:eq:RJC.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.1}
\endgroup
\end{equation}

\paragraph{The four root domains and their Cartier maps.}\phantomsection\label{iv:k118:part:roots}
Write \(m=m_\infty\), \(h=m_0\), \(M=mh\). The root domains of
\cref{night:P3F.46}, with both finite-root progressions, are
\begin{equation}
\begin{array}{c|c|c|c}
 (a,b)&m&h&\text{minimal root fibres}\\ \hline
 (1,6)&3l,\ l\ge1&4k,\ k\ge1&\text{smooth, smooth}\\
 (2,3)&3l,\ l\ge1&4k+1,\ k\ge0&\text{smooth, III}\\
 (3,2)&3l+2,\ l\ge0&4k,\ k\ge1&\text{IV, smooth}\\
 (6,1)&3l+2,\ l\ge0&4k+1,\ k\ge0&\text{IV, III}.
\end{array}
\label{iv:k118:eq:RJC.2}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.2}
\endgroup
\end{equation}
The two retained norms satisfy
\begin{equation}
hn_\infty+mn_0=\varepsilon,\qquad \varepsilon\in\{1,-1\}.
\label{iv:k118:eq:RJC.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.3}
\endgroup
\end{equation}
This is the two-cap sphere equation proved by all integral maps in
\cref{night:P3F.46}. It forces \(\gcd(m,h)=1\) and each local primitive norm.
The additional ordinary total norm is zero. The full annular
reference and both prescribed finite characters are part of the datum.

The minimal root substitutions are, at infinity,
\begin{equation}
\begin{array}{c|c|c}
m&(t,x,y)&\text{root equation}\\ \hline
3l&(z^{-3l},z^{-2l}X,z^{-3l}Y)&Y^2=X^3+z^lX+1\\
3l+2&(z^{-(3l+2)},z^{-2(l+1)}X,z^{-3(l+1)}Y)
 &Y^2=X^3+z^{l+2}X+z^2,
\end{array}
\label{iv:k118:eq:RJC.4}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.4}
\endgroup
\end{equation}
and at zero,
\begin{equation}
\begin{array}{c|c|c}
h&(t,x,y)&\text{root equation}\\ \hline
4k&(z^{4k},z^{2k}X,z^{3k}Y)&Y^2=X^3+X+z^{2k}\\
4k+1&(z^{4k+1},z^{2k}X,z^{3k}Y)
 &Y^2=X^3+zX+z^{2k+2}.
\end{array}
\label{iv:k118:eq:RJC.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.5}
\endgroup
\end{equation}
The good III central point is \(P_{\rm tor}=(0,0)\) on \(Y^2=X^3+X\).
The good IV-star central point is \((0,1)\) on \(Y^2=X^3+1\).
Their orders are respectively two and three, by the tangent divisors.
The inverse substitutions over \(z\ne0\) are multiplication by the
reciprocal displayed powers. The deck acts by multiplying \(z\) by
\(\zeta_{m_i}\) and multiplying \(X,Y\) by the inverse original
coordinate weights. Thus each original coordinate is literally
invariant. The reduced root maps include the original A1 or A2
resolution.

Write \(\varphi_i\) for the corresponding displayed map
\((z,X,Y)\mapsto(t,x,y)\), \(i=0,\infty\), on the punctured root.
Its inverse on a chosen root sheet multiplies \(x,y\) by the
reciprocal displayed powers. The point-line maps below extend these
same source arrows through the stated graphs and resolutions.

Here are the full point-line correspondences used below, with
\(\mathcal M=\mathcal M_a\). At a reduced
root the point \(aG'\) has identity component. Both the original line
and \(N=\mathcal O(aG'-O)\) have zero degrees on every component. On
the resolved fibre product the first line has zero degree on every
curve contracted by relative minimalization. The blowup Picard
decomposition therefore descends it. Its ratio to \(N\) has vertical
divisor with zero component intersections; the III or IV intersection
matrix has primitive integral kernel the whole-fibre vector. The
base equation, with its integer exponent and deck character,
is the resulting Cartier comparison. Its reciprocal is the inverse.

For the good IV-star root the minimal cubic quotient has tangent
weights \((2,1)\) at its three fixed points. On the common root
refinement use rays
\begin{equation}
(1,0),(2,1),(1,1),(1,2),(0,1).
\label{iv:k118:eq:RJC.19}
\end{equation}
For a primitive ray \(v=(v_\eta,v_z)\), the difference between the
root section and the pulled-back resolved section is
\(\min(v_\eta,2v_z)\). Its three coefficients are \(2,1,1\).
Subtracting the \(O\) contribution from the \(aG'\) contribution
gives the complete Cartier equality of \cref{night:P3F.46}. At order \(3l\), pull
the entire diagram back by \(w=z^l\) and normalize its common
blowups. The coefficients are now
\begin{equation}
D_P(v)=\min(v_\eta,2l v_z),\qquad
 \beta^*N=\pi^*\mathcal M+D_{aG'}-D_O.
\label{iv:k118:eq:RJC.20}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.6}
\endgroup
\end{equation}
Every toric chart map sends its two monomials to the original
\((\eta,z)\); inversion of the unimodular cone matrix gives its
inverse on the common torus. The strict-section function remains
in the Cartier numerator. This specifies the original point module
as well as every exceptional factor.

For the minimal good III root \(w\), the action is
\begin{equation}
(w,X,Y)\longmapsto(iw,-X,iY).
\label{iv:k118:eq:RJC.21}
\end{equation}
It fixes \(O,P_{\rm tor}=(0,0)\) and has the order-two orbit
\((i,0),(-i,0)\). Blow up those four points and quotient. The
exceptional images have squares \(-4,-4,-2\); the central image
has square \(-1\), and the fibre is \(4C+D_0+D_1+2D_2\).
Contract \(C\), then the resulting \((-1)\)-curve \(D_2\).
The remaining curves have squares \(-2\) and intersection two.
The invariant substitution in \eqref{iv:k118:eq:RJC.5} gives the III
tangency, with its length-two intersection scheme. The marked
sections avoid both contractions. Consequently
\begin{equation}
\beta^*N=\pi^*\alpha^*\mathcal M+E_{aG'}-E_O.
\label{iv:k118:eq:RJC.22}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.7}
\endgroup
\end{equation}
For order \(4k\) the pullback \(w=z^k\) resolves the ideals
\((\eta,z^k)\) at \(O,P_{\rm tor}\). A complete regular fan has rays
\((j,1)\), \(0\le j\le k\), and \((1,0)\). On successive cones its
literal maps are
\begin{equation}
\eta=u^jv^{j+1},\quad z=uv\quad(0\le j<k),\qquad
 \eta=uv^k,\quad z=v
\label{iv:k118:eq:RJC.23}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.8}
\endgroup
\end{equation}
on the last cone. The cone determinants are \(-1\), so their inverse
monomials are integral on the common torus. Pulling the ideal through
these maps gives exactly \(\min(v_\eta,k v_z)\); retaining these
generators in \eqref{iv:k118:eq:RJC.22} gives its higher-order comparison. The two
remaining fixed-point charts retain their source blowups and carry
no marked point divisor.

For a reduced III root \(h=4k+1\), the original formal parameter
\(\tau=-x/y\) pulls back as \(\tau'=z^k\tau\). The actual
\(aG'\) graph, for \(a=2,6\), is
\(\tau'=z^k A_a(z^h)\), where \(A_a(0)=a\).
The normalized blowup of \((\tau',z^k)\) carries the exact two
Cartier ratios
\begin{equation}
\frac{p-A_a(z^h)}p,\qquad 1-vA_a(z^h),\qquad
 \tau'=z^kp,\quad z^k=\tau'v.
\label{iv:k118:eq:RJC.24}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.9}
\endgroup
\end{equation}
The intermediate regular charts are the monomial charts \eqref{iv:k118:eq:RJC.23}.
The source A1 chart is
\begin{equation}
X=z\alpha,\quad Y=z\beta,\quad
 \beta^2=z\alpha^3+\alpha+z^{2k}.
\label{iv:k118:eq:RJC.25}
\end{equation}
At \(k=0\), this includes the original equation with the constant
term \(1\). The inverse is division by \(z\) off the exceptional
curve, and the equation supplies its regular extension. Translation
by \(\pm G'\) uses the chord slopes
\((Y\mp z^{k+1})/X\). Resolving their graph gives the mutually
inverse translations of the minimal regular surface. Their
point-module maps carry \eqref{iv:k118:eq:RJC.24} to the translated point graphs.

The reduced IV root uses the A2 charts of \eqref{iv:k114:eq:R0E.60}--\eqref{iv:k114:eq:R0E.63} in \cref{night:P3K.114}: in the first
chart \(X=zX_1,Y=zY_1\), the two nonidentity labels are \(Y_1=\pm1\).
The original coordinate substitutions in \eqref{iv:k118:eq:RJC.4} identify these
labels and the whole exceptional chain. The point graph is the
full ratio \(\tau'/(\tau'-z^{2l+1}L_a(z))\). For the actual
\(3G\) point in \eqref{iv:k118:eq:RJC.26} its original-coordinate substitution gives
\begin{equation}
L_3(z)=-\frac{64+8z^m}{512+96z^m+3z^{2m}},
 \qquad L_3(0)=-1/8,\qquad L_6(0)=-1/4.
\label{iv:k118:eq:JFP.10}
\end{equation}
For the doubled point \(6G\) in the same formulae,
\(L_6(0)=-1/4\). The full rational function
\(L_a=-z^{-(2l+1)}X_{aG'}/Y_{aG'}\)
is retained in its own point graph.
Its reciprocal and the inverse chord map give the reverse line
and source arrows. Together with the good-root arrows above, these give the source
diagrams of \cref{night:P3F.46}. The point-line maps in the four
rows are the displayed Cartier functions and their reciprocals;
the cited A2 calculation supplies their reduced-root source arrows.

\paragraph{Miller functions, root lifts and finite characters.}\phantomsection\label{iv:k118:part:miller}
Retain the rational point-line lift \(U\) of \(+G\) obtained from the
source Miller maps. The chosen original forward Hom section is
\begin{equation}
B_0=C_a\,\frac{q}{t^3}\,U^{-b},\qquad C_a\in\mathbb C^*.
\label{iv:k118:eq:RJC.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.13}
\endgroup
\end{equation}
Here \(C_a\) is the coefficient of that specific section in these
specific Miller frames, fixed by evaluation at the same ordinary
reference point; it remains in every map. We verify \eqref{iv:k118:eq:RJC.6} on the
original regular surface. Put \(T(p)=p-G\). The tangent and chord
formulae give
\begin{equation}
\begin{split}
 f_1&=1,\qquad
 f_2=\frac{y-t-x/2}{x-1/4},\\
 f_3&=\frac{(x/4)(y-t-x/2)}
 {(y+t+x/2)/4-(1/4+2t)x},\\
 (x_3,y_3)&=(8t+64t^2,\,3t+96t^2+512t^3),\\
 L_3^{\rm tan}&=(3x_3^2+t)/(2y_3),\\
 x_6&=(L_3^{\rm tan})^2-2x_3,\quad
 y_6=L_3^{\rm tan}(x_3-x_6)-y_3,\\
 f_6&=f_3^2\frac{y-y_3-L_3^{\rm tan}(x-x_3)}{x-x_6}.
 \end{split}
\label{iv:k118:eq:RJC.26}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.11}
\endgroup
\end{equation}
Their divisors are \(a(G)-(aG)-(a-1)(O)\). Therefore
\begin{equation}
B_{a,1}(p)=f_2(p)^a\frac{f_a(Tp)}{f_a(p)},\qquad
 U(p,v)=\bigl(p+G,B_{a,1}(p+G)^{-1}v\bigr)
\label{iv:k118:eq:RJC.27}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.12}
\endgroup
\end{equation}
are the negative one-step point-line map and its positive
inverse. The coefficient of the inverse is evaluated at \(p+G\).
All zero and pole factors in \eqref{iv:k118:eq:RJC.26} belong to the corresponding
point Cartier modules, so these identities are Hom identities
before any specialization.

On the original III components the orders of \(f_2,f_3,f_6\) are
\((0,1),(0,1),(0,3)\). To see these in the original coordinates,
use \(x=p^{-2},y=-p^{-3}\) on the identity component and
\(x=t\alpha,y=t\beta\),
\(\alpha+t\alpha^3=\beta^2-1\), on the other.
The translation \(T\) has directed component formulae
\(\beta'=p-1,p'=\beta-1\).
Substitution into the entire functions \eqref{iv:k118:eq:RJC.26} gives the orders
just stated and preserves the point factors of \eqref{iv:k114:eq:R0E.27} in \cref{night:P3K.114}.
It follows that the two component orders of \(B_{a,1}\) are
\begin{equation}
\begin{array}{c|cccc}
 a&1&2&3&6\\ \hline
 \operatorname{ord}_{(C_0,C_1)}B_{a,1}
 &(0,1)&(1,1)&(1,2)&(3,3).
 \end{array}
\label{iv:k118:eq:RJC.28}
\end{equation}
The \(b\) chronological factors of \(U^{-b}\) thus have order
three on each original component in all four rows. There is no
other finite whole-fibre divisor: the two substitutions in
\(f_a(Tp)/f_a(p)\) have equal generic orders on an irreducible
fibre, and \(f_2\) has zero whole-fibre order at every finite
nonzero \(t\), including the selected node.
The exact integral source translation in \cref{night:P3F.46} gives the
Hom class \(F\). Its only remaining whole-fibre coefficient, at
infinity, is consequently \(-2\): \(3F-2F=F\).
Multiplication by \(q/t^3\) leaves exactly the chosen simple
whole-fibre zero at \(t_c\). Its ratio to the original specified
section \(B_0\) has zero divisor on the compact regular source.
Both it and its reciprocal are regular and hence constant.
Reference evaluation defines precisely the nonzero \(C_a\) in
\eqref{iv:k118:eq:RJC.6}. This proves that identity for all four point lines.
Its literal rational norm identity is
\begin{equation}
\rho=\frac{B_0^{-1}}{U^b}=\frac{t^3}{C_aq}.
\label{iv:k118:eq:RJC.7}
\end{equation}
The odd-line good-root coefficients can be
read directly before taking central values. At the finite good root
put \(w=z^k\). Through the displayed map \(\varphi_0\),
\(\varphi_0^*f_2=w^2\phi\) and
\(\varphi_0^*f_3=w^2\psi\), where
\begin{equation}
\phi=\frac{wY-w^2-X/2}{w^2X-1/4},\qquad
 \psi=\frac{X(2wY-2w^2-X)}
 {2wY+2w^2-X-16w^4X}.
\label{iv:k118:eq:RJC.29}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.14}
\endgroup
\end{equation}
The central negative source translation is
\((X,Y)\mapsto(1/X,-Y/X^2)\).
Thus the normalized negative coefficients for \(a=1,3\) are
\(2X,8X\). Their positive inverse coefficients, evaluated at the
inverse source point, are \(X/2,X/8\). The negative twofold
norms are \(4,64\), and the \(a=1\) sixfold norm is \(64\).
These are values of the full functions \eqref{iv:k118:eq:RJC.29} in the full
Cartier comparison \eqref{iv:k118:eq:RJC.22}--\eqref{iv:k118:eq:RJC.23}.

On the whole finite good-root cubic, put
\begin{equation}
L_\pm=(Y\mp w)/X,\qquad
 T_\pm(X,Y)=
 \bigl(L_\pm^2-X,-Y+L_\pm(2X-L_\pm^2)\bigr).
\label{iv:k118:eq:K118.finite-root-chord}
\end{equation}
These are translation by \(\pm G'\), with \(G'=(0,w)\).
Substitution into the full equation \(Y^2=X^3+X+w^2\)
gives \(T_+T_-=T_-T_+=1\) and
\(\varphi_0T_\pm=(p\mapsto p\pm G)\varphi_0\).
The resolved point charts carry these inverse arrows at their
rational denominators. Write \(T_0=T_-\), and put
\begin{equation}
f'_1=\varphi_0^*f_1,\quad
 f'_2=w^{-2}\varphi_0^*f_2,\quad
 f'_3=w^{-2}\varphi_0^*f_3,\quad
 f'_6=w^{-6}\varphi_0^*f_6.
\label{iv:k118:eq:K118.finite-miller-pullback}
\end{equation}
Multiplication by the displayed powers gives the inverse
coefficient maps on the punctured root. The graph Cartier frames
in \eqref{iv:k118:eq:RJC.22} carry them at the central fibre, where these functions
restrict to \(1,2X,X,6X^3\), respectively. The negative root
coefficient is
\(w^{-2a}\varphi_0^*B_{a,1}=(f'_2)^a(f'_a\circ T_0)/f'_a\),
with both point modules transported. At \(w=0\), substitution gives \(2^aX\) for odd
\(a\) and \(2^a\) for even \(a\). Evaluating the reciprocal
at the inverse source point gives \(X/2^a\) and \(1/2^a\),
respectively. The positive chronological norm in both odd rows is
\(1/64\). These coefficients carry the exchanged
\(E_{aG'}-E_O\) generators of \eqref{iv:k118:eq:RJC.22}.

At the good infinity root put \(w_\infty=z^l\). The full pullback is
\begin{equation}
\varphi_\infty^*f_2=w_\infty^{-1}
 \frac{Y-1-w_\infty X/2}{X-w_\infty^2/4}.
\label{iv:k118:eq:RJC.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.15}
\endgroup
\end{equation}
On the central cubic the positive source map is
\begin{equation}
X_+=2(1-Y)/X^2,\qquad
 Y_+=(Y-1)(X-X_+)/X-Y.
\label{iv:k118:eq:RJC.31}
\end{equation}

Using \(Y^2-1=X^3\), these expressions equal the first map
in the following inverse pair:
\begin{equation}
(X,Y)\longmapsto
 \left(-\frac{2X}{Y+1},\frac{Y-3}{Y+1}\right),\qquad
 (X,Y)\longmapsto
 \left(\frac{2X}{Y-1},\frac{-Y-3}{Y-1}\right).
\label{iv:k118:eq:JFP.16}
\end{equation}
The two compositions return \((X,Y)\) on their common open;
the point/O Cartier frames carry the same arrows through their
zeros and poles. The positive \(\mathcal M_2\) coefficient
is \((Y+1)/(2X)\), whose three successive factors give \(1/4\).
Its \(a=1\) inverse-source line coefficient is \(X/2\);
its three chronological factors multiply to \(-1/2\) and
its six factors to \(1/4\). The opposite sixfold norm is \(4\).
Together with \eqref{iv:k118:eq:RJC.20} these formulae carry the odd point line
through its full original infinity comparison.

Put
\begin{equation}
J_0=\frac{mh}{b},\qquad
 d_0=\frac{3\varepsilon-mn_0}{b}
     =\frac{2\varepsilon+hn_\infty}{b}.
\label{iv:k118:eq:RJC.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.26}
\endgroup
\end{equation}
Both are integers on every domain \eqref{iv:k118:eq:RJC.2}. The equality follows by
subtracting \eqref{iv:k118:eq:RJC.3}. Substituting that same equation gives the
explicit integral expressions
\begin{equation}
\begin{array}{c|c|c}
(a,b)&J_0&d_0\\ \hline
(1,6)&2kl&2kn_\infty+ln_0\\
(2,3)&l(4k+1)&(4k+1)n_\infty+2ln_0\\
(3,2)&2k(3l+2)&6kn_\infty+(3l+2)n_0\\
(6,1)&(3l+2)(4k+1)&3(4k+1)n_\infty+2(3l+2)n_0.
\end{array}
\label{iv:k118:eq:RJC.9}
\end{equation}

The extending normalized root lift \(L_i\) in \cref{night:P3K.67} satisfies
\(L_i^b=B_0^{-1}\). The line correspondences and that norm identity
retain the following source comparison:
\begin{equation}
\begin{array}{c|c|c}
i&e_i&U=z^{e_i}u_i(z)L_i,\quad u_i^b\\ \hline
0&-3h/b&C_aq\\
\infty&2m/b&C_a h_\infty,\quad h_\infty=1+4z^m/27.
\end{array}
\label{iv:k118:eq:RJC.10}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.17}
\endgroup
\end{equation}
The constants of the two analytic unit roots are fixed by the actual
source/Cartier correspondence. Here is the extension and normalization
that produces them. The root chord lift of \(+G'\) is a meromorphic
Hom section. Its horizontal divisor is the prescribed difference of
point modules. After the exact point corrections \eqref{iv:k118:eq:RJC.20}--\eqref{iv:k118:eq:RJC.25} its
remaining vertical divisor has zero component degrees. The primitive
kernel of the resolved intersection matrix makes it an integer
whole fibre. Divide by that power of \(z\).
The resulting section and its inverse have zero orders at every
codimension-one point. Normal local rings express each as the
intersection of their height-one valuation rings; hence both are
regular, including at intersections and section points. They give
the extending positive lift with its extending inverse.

Its deck commutator is a nonzero base unit. Choose its logarithm
with the prescribed value at the reference. For its norm-zero
nonconstant part \(g\), the finite averaging
\(-m_i^{-1}\sum_{j=0}^{m_i-1}jD_i^jg\) supplies the correcting
logarithm. An invariant analytic \(b\)-th root of the remaining
norm unit then gives \(L_i^b=B_0^{-1}\). Both corrections are
scalar maps on the root line, with their reciprocal maps.
The finite value of the commutator is retained as \(\chi_i\).
Comparing the norm to \eqref{iv:k118:eq:RJC.7} fixes exactly the integer powers
and analytic units in \eqref{iv:k118:eq:RJC.10}. In particular these units are
retained, and their reciprocals give the inverse comparisons.

Conjugation of the multiplication operator \(z^e\) by the deck
\(D:z\mapsto\zeta z\) evaluates its coefficient at \(z/\zeta\);
it is therefore multiplication by \(\zeta^{-e}z^e\).
The pulled-back original operator \(U\) is invariant. Thus its
full comparison in \eqref{iv:k118:eq:RJC.10} gives
\begin{equation}
D_iL_iD_i^{-1}=\zeta_{m_i}^{e_i}L_i,\qquad
 \chi_\infty=\zeta_b^2,\quad \chi_0=\zeta_b^{-3}.
\label{iv:k118:eq:JFP.18}
\end{equation}
Their exponent identity is \(\rho=z^{-be_i}u_i^{-b}\).

The deck characters are the fibre-weight ratios:
\begin{equation}
\begin{array}{c|c|c}
(a,b)&\chi_\infty&\chi_0\\ \hline
(1,6)&\zeta_3&-1\\
(2,3)&\zeta_3^2&1\\
(3,2)&1&-1\\
(6,1)&1&1.
\end{array}
\label{iv:k118:eq:RJC.11}
\end{equation}
They give, with the complete cap generator \(A_{i,r}\),
\begin{equation}
L_i^\varepsilon A_{i,r}L_i^{-\varepsilon}
 =\chi_i^{-\varepsilon}A_{i,r}
 =\zeta_b^{Mn_i/m_i}A_{i,r}
 =A_{i,\zeta_b r}.
\label{iv:k118:eq:RJC.12}
\end{equation}
The middle equality is exactly \eqref{iv:k118:eq:RJC.3} modulo two and three. For example,
in the first row \(kn_\infty\equiv\varepsilon\pmod3\) and
\(ln_0\equiv\varepsilon\pmod2\). The first congruence gives
\(\zeta_6^{4kn_\infty}=\zeta_3^{-\varepsilon}\), and the second gives
\(\zeta_6^{3ln_0}=(-1)^{-\varepsilon}\). The other rows have the same
displayed reductions with the trivial partner character retained.
Every prescribed common finite line character cancels in this
conjugation.

\paragraph{The primitive endpoint and its chronological norm.}\phantomsection\label{iv:k118:part:primitive}
Write the one-gamma forward closing as
\begin{equation}
h_0(t)=c_0 q^\varepsilon t^{-mn_0},\qquad c_0\in\mathbb C^*,
\label{iv:k118:eq:RJC.13}
\end{equation}
with its original annular-reference constant \(c_0\).
Choose the prescribed scalar \(\gamma_0\) with
\(\gamma_0^b=c_0C_a^{-\varepsilon}\).
The rational root required by the full \cref{night:P3K.67} comparison is literally
\begin{equation}
g_0=\gamma_0t^{d_0},\qquad
 g_0^b=h_0\rho^\varepsilon.
\label{iv:k118:eq:RJC.14}
\end{equation}
On \(\lambda=r^M\) the ordinary positive endpoint is therefore
\begin{equation}
E_r=\gamma_0 r^{-\varepsilon J_0}t^{d_0}U^\varepsilon.
\label{iv:k118:eq:RJC.15}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.27}
\endgroup
\end{equation}
It covers \(+\varepsilon G\). Its inverse evaluates \(U^{-\varepsilon}\)
at the inverse source point and uses the reciprocal displayed
base and scalar factors. At the finite root its total \(z\)-power is
\[
 hd_0-3h\varepsilon/b=-J_0n_0,
\]
and at infinity it is
\begin{equation}
-md_0+2m\varepsilon/b=-J_0n_\infty.
\label{iv:k118:eq:RJC.16}
\end{equation}
The full forward ordinary-to-cap cochain for the path winding \(J_0\)
contributes \(z^{J_0n_i}\). Thus the remaining cap arrow is
\(\gamma_0 r^{-\varepsilon J_0}u_i^\varepsilon L_i^\varepsilon\),
including the full invariant unit and finite character in \eqref{iv:k118:eq:RJC.10}--\eqref{iv:k118:eq:RJC.12}.
The full annular terms and all original Cartier generators in
this square are given in \hyperref[iv:k118:part:annuli]{the annular-reference construction}.

The \(b\) chronological source points of the parameter are
\(r,\zeta_b r,\ldots,\zeta_b^{b-1}r\). Their scalar product is
\[
 r^{-\varepsilon bJ_0}
 \exp\!\left(-\pi i\varepsilon J_0(b-1)\right).
\]
For all four rows \(J_0(b-1)\) is even: the even \(b\) rows have even
\(J_0\), and the odd \(b\) rows have even \(b-1\). Keeping the
reference constants, \eqref{iv:k118:eq:RJC.6}, \eqref{iv:k118:eq:RJC.9}, \eqref{iv:k118:eq:RJC.13} therefore give the exact ordinary
composite
\begin{equation}
E_{\zeta_b^{b-1}r}\cdots E_{\zeta_b r}E_r
       =h_0(t)B_\lambda^{-\varepsilon}.
\label{iv:k118:eq:RJC.17}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.28}
\endgroup
\end{equation}
The \cref{night:P3K.67} bounded origin has the additional constant
\[
 c=\exp\!\left(\frac{2\pi i\varepsilon M(b-1)}{2b^2}\right).
\]
Its exact family comparison is the physical scalar
\begin{equation}
F_r=r^{N_{\rm par}},\qquad N_{\rm par}=\frac{\varepsilon J_0(b-1)}2\in\mathbb Z,
 \qquad F_{\zeta_b r}E_r=(cE_r)F_r.
\label{iv:k118:eq:RJC.18}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.29}
\endgroup
\end{equation}
The inverse is \(r^{-N_{\rm par}}\). This keeps the finite phase even when \(c\)
is a nontrivial root of unity; its \(b\)-fold product is already the
same exact closing in \eqref{iv:k118:eq:RJC.17}.

The next sections prove that this is a family comparison through
the complete roots, references and fans and that its powers
exhaust all holomorphic endpoints on this domain.

\paragraph{Cap generators and the full annular references.}\phantomsection\label{iv:k118:part:annuli}
At site \(i\in\{0,\infty\}\), write \(q_0=t\),
\(q_\infty=1/t\), \(m_0=h,m_\infty=m\).
The root division section \(R_i\) satisfies
\(m_iR_i=bG'\). At a reduced root multiplication by \(m_i\)
is invertible on both the additive identity group and the finite
component group. At a good root use its analytic inverse branch
at \(O\). These give the unique marked analytic division section,
and the deck preserves it. Its negative translation is the
source part of the cap lift.

For \(P_i=aG'\), the chord-over-vertical function
\begin{equation}
g_{P_i,R_i}(p)=
 \frac{\ell_{P_i,R_i}(p)}{x(p)-x(P_i+R_i)}
\label{iv:k118:eq:RJC.32}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.19}
\endgroup
\end{equation}
has divisor \((P_i)+(R_i)-(P_i+R_i)-(O)\).
It is precisely the point-line Hom coefficient over \(p\mapsto
p-R_i\). Its whole-fibre power is removed by the graph
generators \eqref{iv:k118:eq:RJC.20}--\eqref{iv:k118:eq:RJC.25}; the full strict-section factors remain.
Finite averaging as in \hyperref[iv:k118:part:miller]{the root-lift construction} supplies the deck-equivariant lift.
For this division lift the remaining deck character is one.
At a good root \(R_i(0)=O\), and its central line map is a
constant scalar; its commutator with the deck is one there.
At a reduced root of order greater than one, the explicit
graphs \eqref{iv:k118:eq:RJC.24} and the reduced-IV graph show \(aG'(0)=O\).
The central line is trivial with its point/O
identification, so the central translation lift is again
a constant in that identification. At order one the deck
is identity. In each case the constant character left by
finite averaging equals its central value one.
The ratio of the \(m_i\)-fold norm to \(B_0\) is therefore an
invariant nonzero analytic base function. Taking the root fixed
by the prescribed reference gives the full commuting lift
\(\widetilde F_i^{\,m_i}=B_0\). Thus the
marked cap generator, including its prescribed character,
is
\begin{equation}
A_{i,\lambda}=R_{\lambda,i}^{\,n_i}
 \zeta_{m_i}^{d_i}\widetilde F_i^{\,n_i}D_i,\qquad
 R_{\lambda,i}^{\,m_i}=\lambda,\qquad
 A_{i,\lambda}^{\,m_i}=B_\lambda^{\,n_i}.
\label{iv:k118:eq:RJC.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.20}
\endgroup
\end{equation}
The finite character \(d_i\in\mathbb Z/m_i\mathbb Z\), division-section branch and scalar
root are those of the original cap. The source and line maps
commute with \(B_\lambda\). In constant-period coordinates they
are translations in the commutative extension
\((\mathbb C\times\mathbb C^*)/\Lambda\); the Cartier extensions
above carry this identity through the whole root.

Choose integers \(u_i,v_i\) with \(n_iu_i+m_iv_i=1\).
The primitive generator is \(A_i^{u_i}B_\lambda^{v_i}\).
Its scalar is
\(R_{\lambda,i}^{n_iu_i+m_iv_i}=R_{\lambda,i}\);
the remaining source and Cartier factors are the displayed commuting
operators. It is the strict contraction defining the cap shell and
its free physical-circle action for either norm sign.

On the reference sectors use
\begin{equation}
s_{i\alpha}=\log_\alpha q_i/(2\pi i),\quad
 z_{i\alpha}=e^{2\pi i s_{i\alpha}/m_i},\quad
 c_{\lambda,i}=
 n_i\log R_{\lambda,i}/(2\pi i)+d_i/m_i,\quad
 f_{i\alpha}=\operatorname{Log}_\alpha\widetilde F_i.
\label{iv:k118:eq:RJC.34}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.21}
\endgroup
\end{equation}
With the full original-coordinate and Cartier map \(I_{z_{i\alpha}}\)
on the annulus, the gluing arrow is
\begin{equation}
\Phi_{i\alpha}=
 \operatorname{Exp}
 \bigl(n_i s_{i\alpha}f_{i\alpha}
       +s_{i\alpha}c_{\lambda,i}\delta+h_{i\alpha}\bigr)
 I_{z_{i\alpha}}.
\label{iv:k118:eq:RJC.35}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.22}
\endgroup
\end{equation}
It includes the negative source displacement
\(-n_i s_{i\alpha}R_i\), every point-line factor, and the full
physical scalar. On a labelled overlap
\(s_{i\beta}=s_{i\alpha}+k\),
\(f_{i\beta}=D_{i*}^kf_{i\alpha}+\Pi_{i\alpha\beta}\).
The complete cochain equation is
\begin{equation}
h_{i\beta}-D_{i*}^k h_{i\alpha}
 =-n_i s_{i\alpha}\Pi_{i\alpha\beta}
  +j_{i\alpha\beta}\operatorname{Log}_\beta B_\lambda
  +\Lambda_{i\alpha\beta}.
\label{iv:k118:eq:RJC.36}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.23}
\endgroup
\end{equation}
The source periods \(\Pi,\Lambda\) and integral suspension
columns \(j\) remain those of the specified reference.
An explicit solution in its ordinary Lie frame starts with its
fixed smooth extension \(h^0\), its residual cocycle \(E\) and
a partition \(\chi_\beta\):
\begin{equation}
k_{i\alpha}=-\sum_\beta\chi_\beta E_{i\alpha\beta},\qquad
 v_i(u)=\frac1\pi\int
 \frac{\bar\partial k_i(v)}{u-v}\,dA(v),\qquad
 h_{i\alpha}=h_{i\alpha}^0+k_{i\alpha}-v_i,
 \quad u=q_i.
\label{iv:k118:eq:RJC.37}
\end{equation}
The residual is supported on the prescribed compact subannulus.
Here the coefficients are written in the same pulled-back ordinary
Lie frame. The selected coordinate is related to \(u=q_i\) by
\begin{equation}
Q_0(u)=u+4/27,\qquad Q_\infty(u)=u^{-1}+4/27,
 \quad
 Q_0^{-1}(q)=q-4/27,\quad
 Q_\infty^{-1}(q)=(q-4/27)^{-1}.
\label{iv:k118:eq:K118.coordinate-map}
\end{equation}
Changing variables \(w=Q_i(v)\) in the component Cauchy integral
gives the kernel \(Q_i'(v)/(Q_i(u)-Q_i(v))\), since the
area Jacobian and the antiholomorphic derivative contribute
\(|Q_i'(v)|^2/\overline{Q_i'(v)}=Q_i'(v)\). In the two cases,
\begin{equation}
\frac{Q_0'(v)}{Q_0(u)-Q_0(v)}=\frac1{u-v},\qquad
 \frac{Q_\infty'(v)}{Q_\infty(u)-Q_\infty(v)}
 =\frac1{u-v}+\frac1v.
\label{iv:k118:eq:K118.coordinate-kernel}
\end{equation}
The extra infinity integral is independent of \(u\); its support
avoids \(v=0\). Subtracting the value at the corresponding
reference point cancels exactly this constant. Thus the two
coordinate formulas give the same reference-fixed correction.
Use \(v_i(u)-v_i(u_{i,\rm ref})\) and the corresponding common
constant in the rigidification. Every integral period in \eqref{iv:k118:eq:RJC.36}
is preserved by these explicit maps. Subtracting the target-sheet logarithm
\(kn_i f_{i\beta}+kc_{\lambda,i}\delta\) proves
\begin{equation}
\Phi_{i\beta}=
 A_{i,\lambda}^{\,k}B_\lambda^{\,j_{i\alpha\beta}}\Phi_{i\alpha},
 \qquad
 \Phi_{i\alpha}B_\lambda=B_\lambda\Phi_{i\alpha}.
\label{iv:k118:eq:RJC.38}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.24}
\endgroup
\end{equation}
The inverse is the inverse root map followed by the negative
of the displayed Lie translation at the inverse source point,
with the reciprocal point and scalar coefficients.

For scalar variation put
\(\lambda_\theta=e^{2\pi i\theta}\lambda_*\), and keep the
integer representatives \(J_{i\alpha}\) with
\(J_{i\beta}-J_{i\alpha}=j_{i\alpha\beta}\).
The full reference restoration is
\begin{equation}
\Phi_{\theta,i\alpha}
 =e^{2\pi i n_i\theta s_{i\alpha}/m_i}
 B_\theta^{\,J_{i\alpha}}
 \bigl(B_*^{-J_{i\alpha}}\Phi_{*,i\alpha}\bigr).
\label{iv:k118:eq:RJC.39}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.25}
\endgroup
\end{equation}
On an integer winding \(J\), the last two factors have ratio
\(e^{2\pi iJ J_{i\alpha}}=1\), and the first factor gives
\begin{equation}
\Phi_{\theta+J,i\alpha}
 =z_{i\alpha}^{\,n_iJ}\Phi_{\theta,i\alpha}.
\label{iv:k118:eq:RJC.40}
\end{equation}
This establishes the root factors used in \eqref{iv:k118:eq:RJC.16} with every
source period and line reference still present. The remaining
cap map is the complete \(u_i^\varepsilon L_i^\varepsilon\)
map of \eqref{iv:k118:eq:RJC.10}, multiplied by the specified scalar.
\eqref{iv:k118:eq:RJC.12} supplies its finite generator square.

The integral form of that same square is the \cref{night:P3K.67} cochain
\begin{equation}
\frac{P_i\delta-\varepsilon(A_i-I)e_\gamma}{b}
 =\bigl(0,-\varepsilon k_{i,2},\varepsilon k_{i,1},
                (P_i+\varepsilon z_i)/b\bigr)^t,\qquad
 P_i=Mn_i/m_i.
\label{iv:k118:eq:RJC.41}
\end{equation}
Here \(z_i=2\) at infinity and \(-3\) at zero are representatives
of the characters \(\chi_i=\zeta_b^{z_i}\).
\eqref{iv:k118:eq:RJC.8}--\eqref{iv:k118:eq:RJC.12} make the last coordinate integral, and the source
coordinates are the original integral Abel-period columns.
This exhibits the entire ordinary/root lattice arrow.

\paragraph{The intrinsic base and the affine period map.}\phantomsection\label{iv:k118:part:periods}
The integral chain maps of \cref{night:P3F.46} give the sphere
topology under \eqref{iv:k118:eq:RJC.3}: their degree-two map is an integral
isomorphism and both degree-one and degree-three determinants
are \(-\varepsilon\). The cap fundamental-group presentation
reduces to the cyclic group of order \(|\varepsilon|=1\).
The common blowups and both ruling maps of \cref{night:P3F.35} carry these
integral maps through each prescribed fan. In particular every
object here has \(H^2=H^4=0\).

Write \(\mathcal X\) for a completed compact object, and let
\(f\) be a meromorphic function on it. A horizontal component of its polar divisor restricts
to a nonempty effective divisor on a generic compact two-torus
and has positive pairing with a flat Kähler form there.
Its cohomology class is the restriction of a class in
\(H^2(\mathcal X)=0\), a contradiction. All poles are vertical, and
restriction to each regular compact torus is constant.
The original transverse maps at special components are
\(u\mapsto t_0+u^e\). Their invariant Laurent expansions
contain precisely multiples of \(e\); hence the constants
descend meromorphically across each special value. We obtain
the field isomorphism
\begin{equation}
\pi^*:\mathbb C(t)\xrightarrow{\;\cong\;}\mathbb C(\mathcal X),\qquad f\longmapsto f\circ\pi.
\label{iv:k118:eq:RJC.42}
\end{equation}
Its inverse is restriction to a regular fibre value followed
by the just-described Laurent descent. A holomorphic endpoint
and its inverse consequently induce inverse Möbius maps of
the original base.

The complete generic point-line period module is, for all four
rows,
\begin{equation}
\gamma=(-bg,\ell),\quad e_1=(1,0),\quad
 e_2=(\tau,ag),\quad\delta=(0,1).
\label{iv:k118:eq:RJC.43}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.30}
\endgroup
\end{equation}
The full theta/Miller reference constant occurs in \(\ell\);
both point Cartier modules are included in these coordinates.
For a source loop \(\alpha\) its monodromy is
\begin{equation}
M_\alpha=
 \begin{pmatrix}
 1&0&0\\
 b v_\alpha&A_\alpha&0\\
 c_\alpha&a v_\alpha^t \mathsf J A_\alpha&1
 \end{pmatrix},\quad
 \mathsf J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
\label{iv:k118:eq:RJC.44}
\end{equation}
with the \(1,2,1\) block order. Direct multiplication gives
\(v_{\alpha\beta}=v_\alpha+A_\alpha v_\beta\) and
\begin{equation}
c_{\alpha\beta}=c_\alpha+c_\beta+
 ab\,v_\alpha^t\mathsf J A_\alpha v_\beta.
\label{iv:k118:eq:RJC.45}
\end{equation}
Thus no central cochain has been removed.

The Abel cocycle \(v_\alpha\) is nonzero over \(\mathbb Q\).
A rational coboundary, after clearing its denominator and the
finite component orders, would give a global holomorphic Lie
logarithm of a nonzero multiple of \(G\). On the minimal good
III chart the logarithm of \(2G'\) divided by its actual
factor \(w\) extends; the order-four elliptic action has no
invariant period. On the minimal good infinity chart
\(Y^2=X^3+wX+1\), the logarithm of \(3G'\) has leading term
\(-w^2/8\); division by \(w^2\) gives the original extending
Lie coefficient. Its order-three elliptic action has no
invariant period. At the selected node the invariant annular
period extends through \(xy=q\).
The original Lie transition is
\begin{equation}
u_\infty(q_\infty)
 =q_\infty^{-1}u_0(q_\infty^{-1}).
\label{iv:k118:eq:RJC.46}
\end{equation}
An entire \(u_0\) satisfying this transition tends to zero
at infinity and is zero. But \(3G\) has original infinity
value \((64,512)\) and additive parameter \(-1/8\);
each of its nonzero multiples has nonzero additive parameter.
This contradiction proves the asserted Abel obstruction.
The higher-root diagrams \eqref{iv:k118:eq:RJC.20}--\eqref{iv:k118:eq:RJC.25} are the pullbacks of
these minimal diagrams, so the argument applies to
every cap order in \eqref{iv:k118:eq:RJC.2}.

The vector and dual equations of \eqref{iv:k118:eq:RJC.44} now give
\begin{equation}
\Lambda^{\pi_1}=\mathbb Z\delta,\qquad
 (\Lambda^*)^{\pi_1}=\mathbb Z\psi,\quad
 \psi(\gamma)=1,\quad\psi(e_1)=\psi(e_2)=\psi(\delta)=0.
\label{iv:k118:eq:RJC.47}
\end{equation}
A nonzero \(\gamma\) coefficient in an invariant vector makes
the Abel cocycle a coboundary. With that coefficient zero,
the order-three infinity matrix kills the remaining invariant
elliptic vector. The dual equation has the same nonzero Abel
obstruction. These are primitive integral subgroups, so the
extra deck of the kernel cover is the primitive
\(\gamma\). The kernel cover is the nonzero point line
with its Cartier modules.

An endpoint preserves these two subgroups with their signs.
The derivative of its universal-cover lift is periodic for
the full compact torus lattice and therefore constant.
Complex linearity and \(\delta\mapsto e\delta\) give the
full affine map and its inverse
\begin{equation}
\begin{split}
 (z,w)&\longmapsto(Az+z_0,Cz+e w+w_0),\\
 (z',w')&\longmapsto
 \bigl((z'-z_0)/A,\,
 e(w'-w_0-C(z'-z_0)/A)\bigr),
 \quad A\ne0,\quad e=\pm1.
 \end{split}
\label{iv:k118:eq:RJC.48}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.31}
\endgroup
\end{equation}
On the kernel lattice its complete integral matrix and inverse
are
\begin{equation}
K_{\rm per}=\begin{pmatrix}p&q_1&0\\r_0&s_0&0\\u&v&e\end{pmatrix},
 \quad
 K_{\rm per}^{-1}=
 \begin{pmatrix}
 s_0&-q_1&0\\-r_0&p&0\\e(vr_0-us_0)&e(uq_1-vp)&e
 \end{pmatrix},\qquad ps_0-q_1r_0=1.
\label{iv:k118:eq:RJC.49}
\end{equation}
The positive determinant follows from the oriented area of
the nonzero complex-linear first coordinate. The first
coordinates of \eqref{iv:k118:eq:RJC.48} are inverse elliptic maps.
For this source
\begin{equation}
j_0(t)=\frac{6912}{27t+4}.
\label{iv:k118:eq:RJC.50}
\end{equation}
Write \(\chi_{\rm base}\) for the induced Möbius map.
The equality \(j_0(\chi_{\rm base}(t))=j_0(t)\) forces
\(\chi_{\rm base}(t)=t\).
The endpoint therefore fixes the original base everywhere,
including its two original cap centres and selected height.

The full linear centralizer of \eqref{iv:k118:eq:RJC.44} is \(eI+c\delta\psi\).
For the elliptic block, the infinity matrix generates
\(\mathbb Q(\zeta_3)\); the selected unipotent has a nonzero
nilpotent part. A nonscalar element of that quadratic field
generates the field, whose nonzero elements are invertible.
Its simultaneous centralizer with the unipotent is thus
\(\mathbb QI\). The two off-diagonal block equations use
the nonzero Abel class to identify the adjoining scalars
with this one and to set their elliptic vectors to zero.
The central cochains remain in the calculation and leave
exactly \(c\delta\psi\). Integral unimodularity gives
\(e=\pm1\).
The two complex-independent period vectors \(e_1,\delta\)
force the derivative to be \(eI\). With the complete source and
target period embeddings \(\iota_s,\iota_t\), the equation is
\begin{equation}
eI\,\iota_s=\iota_t(eI+c\delta\psi),\qquad
 e\gamma_s=e\gamma_t+c\delta,
 \quad c=-e(\ell_t-\ell_s).
\label{iv:k118:eq:K118.endpoint-period-map}
\end{equation}
The suspension difference is an integer, so the original scalar
values at the two ends agree. For an integer difference \(J\),
the matrix is \(e(I-J\delta\psi)\), whose inverse is
\(e(I+J\delta\psi)\), because \((\delta\psi)^2=0\).
The fixed-object case has the same four periods and \(J=0\).
This is the source/target comparison of
\eqref{iv:k114:eq:scalar-period-map} with the four point-line
periods displayed here.

\paragraph{Global source sections and their integral lattice.}\phantomsection\label{iv:k118:part:sections}
Consider first a positive endpoint. Its ordinary lift has the
form \(f_{\rm base}(t)U^j\) after extending its source displacement.
Pull the cap
map and its inverse to the normalized fibre product
\(z_i^{m_i}=q_i\). On the point-line cover, a
nonzero vector over the \(O\)-section kills the root meridian;
the remaining vanishing cycles lie in \(\ker\psi\).
These are the Cartier charts \eqref{iv:k118:eq:RJC.20}--\eqref{iv:k118:eq:RJC.25}, so the lift is
single-valued on the full root source.
Its commutator with the cap generator is an integer power
\(B^s\). Taking the \(m_i\)-fold relation gives
\(B^{m_i s}=1\). The original strict contraction has no
nonzero finite-order deck, hence \(s=0\).
The source displacement is therefore an equivariant
holomorphic root section. The original-coordinate maps
\eqref{iv:k118:eq:RJC.4}--\eqref{iv:k118:eq:RJC.5} descend it, and the proper minimal regular
source resolves the indicated graph.

At the selected fibre a pole of order \(-K\) in the
physical coefficient is cancelled by the \(B^K\)
reindex. Its remaining source displacement is shifted by
\(-bKG\), and its scalar coefficient is a nonzero
holomorphic torus unit. In the two selected vertex
charts these maps are the unit maps displayed in
\eqref{iv:k118:eq:RJC.65} below, with reciprocal inverses.
They extend through each vertex and open curve axis.
The \(B\)-labels of two ordinary local lifts differ by
a locally constant integer. After the selected unit
has been joined, their joining torsor is over the
two-point root sphere with presentation
\begin{equation}
\langle x,y\mid x^m=y^h=xy=1\rangle.
\label{iv:k118:eq:RJC.51}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.32}
\endgroup
\end{equation}
This group is cyclic of order \(\gcd(m,h)=1\).
Its integer joining torsor is trivial, with the
constant join fixed at the original reference.
The source displacement extends to a global
section of the original elliptic surface.

The section group here is exactly \(\mathbb ZG\).
To verify the integral index, use the birational chart
\begin{equation}
u=\frac{y-t-x/2}{x},\quad
 v=\frac{y+t+x/2}{x},\quad
 x=uv+\frac14,\quad
 t=\frac{x(v-u-1)}2,\quad
 y=\frac{x(u+v)}2.
\label{iv:k118:eq:RJC.52}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.33}\label{layout:IV:15}
\endgroup
\end{equation}
The displayed reciprocal functions are inverse on their
common open. The source is a rational elliptic surface
with Euler number \(8+3+1=12\).
Its ten classes
\begin{equation}
(O,F,C_0,\ldots,C_5,A_1,G)
\label{iv:k118:eq:RJC.53}
\end{equation}
have \(O^2=G^2=-1\), \(OF=GF=1\),
the negative \(E_6\) Cartan block with edges
\((0,1),(1,2),(2,3),(3,4),(2,5)\), and \(A_1^2=-2\).
The additional nonzero intersections are
\(G C_0=G A_1=1\); all unspecified ones are zero.
Their determinant is \(-1\).

The basis is the same ordered tuple as in
\eqref{iv:k114:eq:source-basis}, with \(A_1=C_{\rm III}\).
The coordinate map on tuples is
\((O,F,C_0,\ldots,C_5,A_1,G)\mapsto
(O,F,C_0,\ldots,C_5,C_{\rm III},G)\), with inverse replacing
the named last component. Every intersection above agrees with
\eqref{iv:k114:eq:source-Gram}. More explicitly, let \(A\) be
the positive six-by-six Cartan block and \(e_0\) its first
basis vector. For the full intersection column
\(d=(d_O,d_F,d_C,d_{\rm III},d_G)\), the inverse coefficients are
\begin{equation}
\begin{aligned}
 c_G&=6(d_O+d_F-d_G)-(8,10,12,8,4,6)d_C-3d_{\rm III},\\
 c_O&=d_F-c_G,\qquad c_F=d_O+c_O,\qquad
 c_{\rm III}=(c_G-d_{\rm III})/2,\\
 c_C&=A^{-1}(e_0c_G-d_C).
\end{aligned}
\label{iv:k118:eq:K118.section-basis-inverse}
\end{equation}
This is the integral inverse of that full Gram matrix, as verified
by multiplication in \eqref{iv:k114:eq:source-basis-inverse}.
The divisor inclusion sends the resulting coefficient tuple to
its sum of the displayed ten classes, and the inverse evaluates
the intersections and applies this formula.
Restriction to the generic elliptic fibre sends a divisor \(D\)
to the degree-zero class of \(D-(D\cdot F)O\). Its kernel is
generated by the first nine displayed classes; the last class
maps to \(G\). The inverse on a source section \(P\) is its
divisor class modulo that kernel. Thus the following cyclic
section quotient is supplied by these explicit maps.
They span the entire rank-ten unimodular source lattice.
Quotienting by its first nine classes is free cyclic,
with generator the image of \(G\). This is the full
section quotient, with no remaining torsion or index.
Its height is
\(2-4/3-1/2=1/6\).
Thus the extended displacement above is \(jG\) for
an integer \(j\), and its full ordinary point-line
map is precisely \(f_{\rm base}(t)U^j\), up to its physical
scalar already included in \(f_{\rm base}\).

\paragraph{Positive endpoints and the physical scalar group.}\phantomsection\label{iv:k118:part:positive}
For one object, the exact zero and infinity comparisons
\eqref{iv:k118:eq:RJC.10} and the selected unit reindex give
\begin{equation}
\operatorname{ord}_0f_{\rm base}=3j/b,\quad
 \operatorname{ord}_\infty f_{\rm base}=-2j/b,\quad
 \operatorname{ord}_{t_c}f_{\rm base}=-K.
\label{iv:k118:eq:RJC.54}
\end{equation}
There are no other zeros or poles: the map and inverse
are nonzero Hom arrows on every other fibre.
The degree of this principal divisor gives \(j=bK\),
and \(f_{\rm base}=c(t^3/q)^K\).
Using the exact \(C_a\) in \eqref{iv:k118:eq:RJC.6}, the quotient map is
the physical scalar
\begin{equation}
f_{\rm base}U^{bK}=cC_a^K B_0^{-K}
        =cC_a^K\lambda^K B_\lambda^{-K}
        \quad\text{on the covering line.}
\label{iv:k118:eq:RJC.55}
\end{equation}
All physical scalars extend by the displayed root,
Cartier and selected unit maps. A scalar acting as an
identity deck would translate the source by a multiple
of \(bG\); the nonzero Abel class shows that \(G\) has
infinite order, so that multiple is zero and the scalar
is one. The physical action is faithful.

A negative automorphism of this one object has
sixteen transverse fixed points on each regular
two-torus, because its affine linear part is \(-I\).
Its compact analytic equalizer contains a horizontal
curve of positive base degree. The degree equals
pairing that curve with \(\pi^*H^2(\mathbb P^1)\),
whose image in \(H^2(\mathcal X)\) is zero. The contradiction
excludes every negative automorphism. We have the
group isomorphism, with its explicit inverse
from \eqref{iv:k118:eq:RJC.55},
\begin{equation}
\mathbb C^*_{\rm physical}
 \xrightarrow{\;\cong\;}\operatorname{Aut}_{\rm hol}(\mathcal X).
\label{iv:k118:eq:RJC.56}
\end{equation}

For a positive endpoint of scalar winding \(J\), \eqref{iv:k118:eq:RJC.40}
contributes both root factors. Its full divisor equations
are
\begin{equation}
\begin{split}
 \operatorname{ord}_0f_{\rm base}&=\frac{3j}{b}-\frac{n_0J}{h},\\
 \operatorname{ord}_\infty f_{\rm base}&=-\frac{2j}{b}
                                  -\frac{n_\infty J}{m},\\
 \operatorname{ord}_{t_c}f_{\rm base}&=-K.
 \end{split}
\label{iv:k118:eq:RJC.57}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.34}
\endgroup
\end{equation}
These are integer orders of the single-valued ordinary
base function; all corresponding local units were retained
in \eqref{iv:k118:eq:RJC.10}, \eqref{iv:k118:eq:RJC.35}--\eqref{iv:k118:eq:RJC.40}. Their degree and \eqref{iv:k118:eq:RJC.3} give
\begin{equation}
\frac jb-K-\frac{\varepsilon J}{mh}=0,\qquad
 j=bK+\frac{b\varepsilon J}{mh}.
\label{iv:k118:eq:RJC.58}
\end{equation}
It follows that \(M\mid bJ\), or \(J\in J_0\mathbb Z\).
The endpoint \eqref{iv:k118:eq:RJC.15} attains \(J_0\). Its chronological
powers and inverse-source inverses attain every integer
multiple. At a fixed winding the ratio of two endpoints
is an automorphism \eqref{iv:k118:eq:RJC.56}, hence exactly a physical
scalar with its full extending map.

\paragraph{The negative endpoint obstruction.}\phantomsection\label{iv:k118:part:negative}
The selected inversion
\begin{equation}
(Z,V,q)\longmapsto(Z^{-1},V^{-1},q)
\label{iv:k118:eq:RJC.59}
\end{equation}
reverses both full periods. Negating a lattice-basis
triangle gives its opposite triangle, translated by
\(-p-u-v\). In the coordinates \(Z=e^{2\pi iz}\), \(V=e^{2\pi iw}\),
\(P=e^{2\pi ig}\), the full period vectors \eqref{iv:k118:eq:RJC.43} act by
\((Z,V)\mapsto(QZ,P^aV)\) and
\((Z,V)\mapsto(P^{-b}Z,e^{2\pi i\ell}V)\).
Write \(Q=\kappa q\), \(e^{2\pi i\ell}=q\eta\), and
\(\alpha=P^a\); these equations keep the full theta/Miller constants.
The vertex exchange in \eqref{iv:k114:eq:R0E.90} of
\cref{night:P3K.114} therefore uses
\(\Omega=\kappa P^{-b}\), \(\Xi=\alpha\eta\).
It preserves \(q\), these complete factors,
and their reciprocal factors. It therefore extends
on every selected fan, with itself as inverse.

A negative endpoint has single-valued nonzero-line
lifts on the ordinary and root pieces: the point/O
vector and root-cover argument of \hyperref[iv:k118:part:sections]{the source-section extension} applies to
its inverse as well. Composing its selected arrow
with \eqref{iv:k118:eq:RJC.59} gives the extending positive selected
unit arrow, so its continuation has no additional
selected integer monodromy. The constant integral
joins use \eqref{iv:k118:eq:RJC.51}. Both lifts reverse the full
suspension,
\(\widetilde F B=B^{-1}\widetilde F\).

On the original infinity annulus the complete fixed
reference is \(A_\infty B^\nu\), with the actual
retained integer \(\nu\). One root circle consequently
has reference \(B^N\), where
\begin{equation}
N=n_\infty+m\nu.
\label{iv:k118:eq:RJC.60}
\end{equation}
The two scalar endpoints have the same original
scalar and the same reference operators by \eqref{iv:k118:eq:RJC.39}--\eqref{iv:k118:eq:RJC.40}.
Choose the one constant deck making their two lifts
equal on a cut annulus. Continuation around the
root circle gives
\begin{equation}
B^N\widetilde F B^{-N}=B^{2N}\widetilde F.
\label{iv:k118:eq:RJC.61}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.35}
\endgroup
\end{equation}
Single-valuedness implies \(B^{2N}=1\), and strict
contraction gives \(N=0\).
But \(\gcd(m,n_\infty)=1\) and every allowed \(m\)
is at least two, so \(n_\infty+m\nu\ne0\) for
every integer \(\nu\). This excludes all negative
endpoints, including the quadratic reduced infinity
root. The complete holomorphic winding group on
each stated joint domain is therefore exactly
\(J_0\mathbb Z\).

\paragraph{The shorter parameter family and its collar maps.}\phantomsection\label{iv:k118:part:family}
We now carry \eqref{iv:k118:eq:RJC.18} through the selected charts.
Let \(v=\log r/(2\pi i)\), let \(\Gamma\) be the bounded
Tate logarithm of \(+bG\), and retain the full ordinary
closing logarithm
\(H_0=\varepsilon s_q+U_0(q)\).
Here \(s_q=\log q/(2\pi i)\); the zero-cap factor
\(-mn_0\log t/(2\pi i)\) and the fixed constant
\(\log c_0/(2\pi i)\) are included in \(U_0\), which is
holomorphic near the selected \(t_c\ne0\).
The full outward suspension period there is
\(\gamma=(\Gamma,C-s_q-Mv)\).
The bounded endpoint displacement is
\begin{equation}
\tau(v)=\frac{H_0\delta+\varepsilon\gamma}{b}
 =\left(\frac{\varepsilon\Gamma}{b},
 \frac{U_0+\varepsilon C-\varepsilon Mv}{b}\right).
\label{iv:k118:eq:RJC.62}
\end{equation}
Every entry is holomorphic on the whole selected disc.
Put \(\alpha=\varepsilon M(b-1)/(2b^2)\) and
\begin{equation}
\sigma(v)=
 \left(\varepsilon\Gamma v,\,
 v(U_0+\varepsilon C)
       -\frac{\varepsilon M}{2}(v^2-v)\right).
\label{iv:k118:eq:RJC.63}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.36}
\endgroup
\end{equation}
Direct subtraction gives
\(\sigma(v+1/b)-\sigma(v)=\tau(v)+\alpha\delta\).
Thus \(\xi=z-\sigma(v)\) is the closed native coordinate
for the forward endpoint \(cE_r\).
On the full cut interval \(0\le s\le1\), define
\begin{equation}
C_s(v)=\exp(\sigma(v)-\sigma(v+s)),\quad
 P_j(v)=\exp(\sigma(v)-\sigma(v+j/b)),
\label{iv:k118:eq:RJC.64}
\end{equation}
and \(C_s(v+j/b)P_j(v)=C_{j/b+s}(v)\) literally.

For the shorter fundamental interval use \(0\le s\le1/b\)
and \(j=0,\ldots,b-1\); the same formula supplies each seam.
Both sides are the exponential of
\(\sigma(v)-\sigma(v+j/b+s)\), so this is equality of the
full coefficient functions on their parameter neighborhoods.
Their inverse maps have the negative exponents.
At \(j=b\) the product is
\(\exp(-H_0\delta-\varepsilon\gamma)\), the full
one-gamma closing. This equality holds on parameter
neighborhoods, so the first and last collars agree
with all derivatives.

For a lattice basis \(P\in GL_2(\mathbb Z)\), conjugate
the full period matrix by \(P\); all factors
\(\kappa,\alpha_0,g,\eta\) stay in that matrix.
The log characters are \(P^{-1}(z_1,z_2)^t\).
The physical scalar \(F_r=r^{N_{\rm par}}\) of \eqref{iv:k118:eq:RJC.18} acts on
their multiplicative coordinates by
\[
 A=r^{N_{\rm par}(P^{-1})_{12}},\qquad
 D=r^{N_{\rm par}(P^{-1})_{22}}.
\]
For these factors, or for the full two factors
of any \(C_s,P_j\), the two vertex maps are
\begin{equation}
\begin{split}
 (\xi_0,\xi_1,\xi_2)&\longmapsto
 ((AD)^{-1}\xi_0,A \xi_1,D \xi_2),\\
 (\eta_0,\eta_1,\eta_2)&\longmapsto
 (AD\eta_0,D^{-1}\eta_1,A^{-1}\eta_2).
 \end{split}
\label{iv:k118:eq:RJC.65}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.37}
\endgroup
\end{equation}
Their inverses use \(A^{-1},D^{-1}\). They preserve
\(q=\xi_0\xi_1\xi_2\) and intertwine every full transition,
because each transition is the specified monomial
with its unchanged source coefficient.
For example the vertical fan \(T_j\) retains
\begin{equation}
\kappa_j=\kappa g^j,\quad
 \alpha_j=\alpha_0\eta^j\kappa^{-j}g^{-j^2},\quad
 g_j=g,\quad\eta_j=\eta g^{-j},
\label{iv:k118:eq:RJC.66}
\end{equation}
and its three full transition rows are
\begin{equation}
\begin{array}{c|ccc}
 &\eta_0&\eta_1&\eta_2\\ \hline
 C_0&\kappa_j\alpha_j \xi_1\xi_2&
       \alpha_j^{-1}\xi_0\xi_1&\kappa_j^{-1}\xi_1^{-1}\\
 C_1&g_j\eta_j \xi_1\xi_2&
       \eta_j^{-1}\xi_2^{-1}&g_j^{-1}\xi_0\xi_2\\
 C_2&\xi_0^{-1}&\xi_0\xi_1&\xi_0\xi_2.
 \end{array}
\label{iv:k118:eq:RJC.67}
\end{equation}
Substitution of \eqref{iv:k118:eq:RJC.65} gives the same character
factor on each side, with every source unit present.

The corresponding native Cox map is
\begin{equation}
(a_0,a_1,c_0,c_1)\longmapsto
 (a_0,Aa_1,(AD)^{-1}c_0,Dc_1).
\label{iv:k118:eq:RJC.68}
\end{equation}
It preserves the Cox relation and descends to both
native charts. Its reciprocal map proves the
inverse on the exceptional curve and the normal
bundle. Normal rescaling retains the complete
\(q\)-jets: \(q\) has order two in the normal
coordinates of an open curve axis and order three
at a vertex, so the remaining source dependence
is precisely the higher normal jet carried by
that rescaling.
\eqref{iv:k118:eq:RJC.64} is an equality of both full characters,
and hence of \eqref{iv:k118:eq:RJC.65} and \eqref{iv:k118:eq:RJC.68} on every sheet.
The ordinary, cap and Cartier maps are
\eqref{iv:k118:eq:RJC.15}--\eqref{iv:k118:eq:RJC.18} and \eqref{iv:k118:eq:RJC.35}--\eqref{iv:k118:eq:RJC.41}.
They prove that \(F_r\), with inverse \(r^{-N_{\rm par}}\),
is an isomorphism of the complete parameter
families, including every endpoint and intermediate
seam.

The action \(r\mapsto\zeta_b r\) on the parameter
punctured disc is free. Its quotient is \(w=r^b\),
with \(\lambda=w^{J_0}\).
The complete \(r\)-family is the literal degree-\(b\)
pullback of this shorter family.
This is a covering of the completed orbit pieces:
the physical line, cap identification and stable
tangent bundle pull back by the displayed maps.
Integration of their integral characteristic
classes multiplies by \(b\). This supplies the
integer characteristic comparison used below,
before reduction modulo \(28\).

\paragraph{The source page, line square and characteristic pair.}\phantomsection\label{iv:k118:part:page}
The canonical page over an ordinary binding
value \(\tau\) has source-base curve
\begin{equation}
\eta^h-\tau\xi^m=1,\qquad
 t=\tau+\xi^{-m}=\eta^h\xi^{-m}.
\label{iv:k118:eq:RJC.69}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.38}
\endgroup
\end{equation}
The reciprocal functions on its ordinary open are
\(\xi^m=(t-\tau)^{-1}\) and
\(\eta^h=t/(t-\tau)\), with all chosen roots
given by the original cap labels.
The degree is \(M=mh\); the three branch indices
at \(0,\infty,\tau\) are \(h,m,M\).
Riemann-\/-Hurwitz gives genus
\((m-1)(h-1)/2\).
The original source page is the pullback by
these maps, followed by the minimal root
models \eqref{iv:k118:eq:RJC.4}--\eqref{iv:k118:eq:RJC.5} and their stated resolutions.

The source translation comparison of the page
uses the rigidified relative Picard evaluation
described below on the complete two-cap source.
Its map on this source is as follows.
On each translation-parameter chart, form the
ratio of the original pulled-back point line
and the translated degree-zero root point line.
On every smooth fibre it is trivial; direct
image and evaluation supply its scalar base line.
The evaluation divisor has zero intersection
with every component by \eqref{iv:k118:eq:RJC.20}--\eqref{iv:k118:eq:RJC.25}.
The connected Kodaira intersection matrix
therefore makes it an integral sum of whole
fibres. Division by their base equations
gives an invertible evaluation map, with
reciprocal inverse, at singular as well as
smooth fibres.
Rigidifying at \(O\) and pulling back by the
smooth translating section gives the exact
page-line comparison.
Every root character and full delta transition
remains as base-line holonomy.
The only resulting change of the line class
is \(c_1(N)\mapsto c_1(N)+zF\), where
\begin{equation}
c_1(N)F=F^2=0.
\label{iv:k118:eq:RJC.70}
\end{equation}
Thus its square is unchanged. On the binding
collar this is the specified comparison; the
base line extends over the ordinary disc and
has zero boundary square ambiguity by the
full \cref{night:P3K.5} relative gauge formula. The stable
tangent comparison is the same source map.

Let \(e_\infty,e_0\) be the Euler numbers of
the minimal root fibres:
\((0,0),(0,3),(4,0),(4,3)\) in the four
rows of \eqref{iv:k118:eq:RJC.2}.
The single original I1 away from the cap
centres has \(M\) preimages counted with
degree, infinity has \(h\) root fibres,
and zero has \(m\) root fibres.
The page height and holomorphic Euler number
are therefore
\begin{equation}
H=\frac{Ma^2}{6},\qquad N^2=-H,\qquad
 \chi=\frac{M+h e_\infty+m e_0}{12}.
\label{iv:k118:eq:RJC.71}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.39}\label{layout:IV:16}
\endgroup
\end{equation}
The height \(1/6\) is the exact original
section height from \eqref{iv:k118:eq:RJC.53}; the line square
is \(-H\).
All singular line corrections have been
carried before this intersection calculation.

For the signed equation \eqref{iv:k118:eq:RJC.3}, the actual
binding coordinate is
\begin{equation}
q_b=(t-\tau)(t/\tau)^{-\varepsilon m n_0}.
\label{iv:k118:eq:RJC.72}
\end{equation}
It has derivative one at \(\tau\), and its
entire unit factor remains in the graph.
After retaining its constant phase, the
normal angles satisfy
\(\alpha_{\rm normal}=\phi-M\beta\), with
\(\beta=\varepsilon\gamma\).
The source-preserving boundary graph has
\(\beta=\theta+g(p)\).
The triangular tangent shear of \cref{night:P3K.30} carries
the derivatives of \(g\) and the full unit
in \eqref{iv:k118:eq:RJC.72}; its inverse subtracts them.
It gives the physical Hopf normal sphere
with the same positive parameter orientation.
Equivalently the complete origin obeys
\begin{equation}
F_\varepsilon(v+\theta)-F_\varepsilon(v)
 =\varepsilon\theta\gamma
   -\frac{\varepsilon M}{2}\theta(\theta-1)\delta.
\label{iv:k118:eq:RJC.73}
\end{equation}
Both the source graph and this quadratic
term are retained for each sign.

The full physical dual-line and inverse-clutch
maps of \cref{night:P3K.68,night:P3K.69} now give, on the literal
shorter cover \eqref{iv:k118:eq:RJC.64}--\eqref{iv:k118:eq:RJC.68},
\begin{equation}
(k_{\rm phys},\ell_{\rm phys})
   =(3H/b,24\chi/b),\qquad
 (\mu,\nu)
   =(6\chi/b,\,3H/b-6\chi/b).
\label{iv:k118:eq:RJC.74}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.40}
\endgroup
\end{equation}
These follow by the oriented degree-\(b\)
covering of integral characteristic pairs,
so no division in the finite group is used.
Substitution of the root Euler
numbers gives the integer table
\begin{equation}
\begin{array}{c|c|c|c}
 (a,b)&k_{\rm phys}&\ell_{\rm phys}&
 S_0=(4k_{\rm phys}-\ell_{\rm phys})/24\\ \hline
 (1,6)&kl&4kl&0\\
 (2,3)&2l(4k+1)&8l(k+1)&kl\\
 (3,2)&9k(3l+2)&12k(l+2)&k(4l+2)\\
 (6,1)&18(3l+2)(4k+1)&
 24\bigl(k(l+2)+l+1\bigr)&k(35l+22)+8l+5.
 \end{array}
\label{iv:k118:eq:RJC.75}
\end{equation}
For each row the native pair is also exactly
\((\ell_{\rm phys}/4,
k_{\rm phys}-\ell_{\rm phys}/4)\).
The proof retains both signs of \eqref{iv:k118:eq:RJC.3};
the positive scalar-parameter orientation
in \eqref{iv:k118:eq:RJC.72}--\eqref{iv:k118:eq:RJC.73} gives these displayed pairs
for both.

\paragraph{Fan maps, integral prisms and their return images.}\phantomsection\label{iv:k118:part:fans}
On the vertical fan \(T_j\), the primitive
return and pair are
\begin{equation}
S_j=S_0-\frac{J_0}{2}j(j-1),\quad
 k_j=k_{\rm phys}-3J_0j(j-1),\quad
 \ell_j=\ell_{\rm phys}.
\label{iv:k118:eq:RJC.76}
\end{equation}
For every other lattice-basis fan the exact
\cref{night:P3K.73} inputs, now carried by \eqref{iv:k118:eq:RJC.62}--\eqref{iv:k118:eq:RJC.74}, are
\begin{equation}
J=J_0,\qquad \widehat H=H/b,\qquad
 \widehat\chi=\chi/b.
\label{iv:k118:eq:RJC.77}
\end{equation}
Use the literal \cref{night:P3K.71} identical-fan maps (column swap and the
six right triangle rotations) on the absolute semigroups.
They are inverse holomorphic maps, identity on the original
source/Cartier/cap overlaps. Euclidean subtraction of the
positive pair terminates at one vertical \(T_j\). Reversing
uses the two flops
\(Q_0=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\),
\(Q_1=\left(\begin{smallmatrix}1&0\\-1&1\end{smallmatrix}\right)\).
Their dense characters are \((ZV,V)\), \((Z,ZV)\), their
first triples \((\xi_0/\xi_2,\xi_1\xi_2,\xi_2)\), \((\xi_0/\xi_1,\xi_1,\xi_1\xi_2)\), and their
two ruling charts
\((n_0/n_1,zn_1,n_1)\), \((n_1/n_0,zn_0,n_0)\).
The common rank-one matrix and \(q=zn_0n_1\) are retained.
Every full coefficient is transformed by
\(A'_{ik}=\prod_{hl}A_{hl}^{(Q^{-1})_{ih}Q_{lk}}\), with
inverse obtained from \(Q^{-1}\). The source point line and
two original caps therefore carry through each finite word.

For the scalar family of primitive winding \(J=J_0\), the
complete ordinary product has determinant winding \(2J\).
For the native quaternion \(q_H\), its factors are \(H_Jq_HH_{L_i-J}\), with
the periodic coefficient logarithms and all normal jets retained.
At the second vertex the full ordinary height is
\(qA_{11}(q)A_{22}(q)\); its inverse first recovers the original
\(q\) and divides at that recovered value. The cutoff unit
product similarly has height \(q\exp[\rho(k_{i0}+k_{i1})(q)]\),
whose uniform inverse follows from its unit derivative on a
smaller protected disc. With unit Hopf representative \(u_H\), the held Hopf map is
\((u_HH_Ju_H^{-1})q_HH_{L_i-J}\), of left degree \(2J\) and
right degree zero. Its inverse cylinder is \(L^{-2J}\).
The full circle and derivative prisms therefore have exactly
the \cref{night:P3K.73} data below, with their base and normal Spin endpoints
paired. This is the ordinary-to-native identification carried
by \eqref{iv:k118:eq:JFP.37}, including the full source-dependent coefficients.

At the vertical seed \(T_j\), start with
\begin{equation}
\begin{gathered}
 V=\begin{pmatrix}
 2J-6\widehat H+6Jj(j-1)&2J(1-2j)&2J(2j-1)\\
 2J(1-2j)&2J&0\\
 2J(2j-1)&0&2J
 \end{pmatrix},\\
 D=\begin{pmatrix}
 2J+6\widehat H-24\widehat\chi-6Jj(j-1)\\
 2J(2j-1)\\2J(1-2j)
 \end{pmatrix},\\
 S=\widehat H/2-\widehat\chi-\frac J2j(j-1).
\end{gathered}
\label{iv:k118:eq:RJC.78}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.41}
\endgroup
\end{equation}
The matrix and vector are the double-cover
variation and stable-derivative invariants.

Their native coordinates are
\(\mu=6\widehat\chi\) and
\(\nu_j=3\widehat H-6\widehat\chi-3Jj(j-1)\).
The inverse parameter map is
\(\widehat\chi=\mu/6\),
\(\widehat H=(\mu+\nu_j+3Jj(j-1))/3\).
Substitution gives, entry by entry,
\begin{equation}
\begin{aligned}
2J-2\mu-2\nu_j&=2J-6\widehat H+6Jj(j-1),\\
2J-2\mu+2\nu_j&=2J+6\widehat H-24\widehat\chi-6Jj(j-1),\\
\nu_j/6&=\widehat H/2-\widehat\chi-Jj(j-1)/2.
\end{aligned}
\label{iv:k118:eq:K118.native-seed-map}
\end{equation}
The other matrix and derivative entries are the same displayed
coordinates; writing the three ordered derivative entries as a
column is the usual tuple-to-column map, with inverse reading its
entries in order. These are the full native seed invariants.
At a directed step \(P'=PQ_i\), let
\(a_*=V_{ii},b_*=D_i\), and set
\begin{equation}
\begin{split}
 B&=2J(P')^{-1}e_2e_2^tP'=(b_{uv}),\\
 L&=(b_{22}-b_{21},\,b_{11}-b_{12},\,b_{22}),\\
 (x,y)^t&=(P')^{-1}e_2,\quad
 w=(x,y,-x-y),\\
 d&=(-x-2y,-2x-y,x-y),\\
 I_r&=Jw_r+d_r(L_r-J),\quad
 W_r=Jw_r-d_r(L_r-J).
 \end{split}
\label{iv:k118:eq:RJC.79}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.42}
\endgroup
\end{equation}
For the nonvertical step all three target weights are nonzero.
The common-link map conjugates the first quaternion by the held
second quaternion. Its selected native reset gives
\(V'_{22}=a_*\), \(D'_2=2a_*-b_*\) and
\(S'=S+(b_*-a_*)/4\). The complete target equations are
\begin{equation}
V'(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_iD'_i-w_0D'_0=W_i-W_0,\quad i=1,2.
\label{iv:k118:eq:JFP.43}
\end{equation}
Their solution is
\begin{equation}
\begin{split}
 C_*&=w_2^2a_*-w_2I_2,\quad
 E_*=w_2(2a_*-b_*)-W_2,\\
 V'_{rs}&=(I_r/w_r)\delta_{rs}+C_* /(w_rw_s),\\
 D'_r&=(W_r+E_*)/w_r,\qquad
 S'=S+(b_*-a_*)/4.
 \end{split}
\label{iv:k118:eq:RJC.80}
\end{equation}

Substitution verifies all the displayed equations. A symmetric
difference of two solutions annihilates the plane spanned by
\(w_ie_i-w_0e_0\), \(i=1,2\), so its matrix is
\(c(1/w_r)(1/w_s)\). Its selected entry is zero, hence \(c=0\).
The derivative difference is \(e(1/w_r)\), and its selected
entry similarly gives \(e=0\). This proves uniqueness of all
nine coordinates. The source, line and normal prisms just
constructed give an integral solution, so the displayed expressions
are those integral invariants. The reset's right coordinate
\((b_*-a_*)/4\) is its native integer, with the opposite sign
under the inverse reset.
These are the full target systems of \cref{night:P3K.73},
whose exterior, physical line, tangent
and two cap arrows have now been matched
to this joint source. In particular the
native resets are the maps \eqref{iv:k118:eq:RJC.65}--\eqref{iv:k118:eq:RJC.68},
including each full source coefficient.
Every intermediate free invariant and
increment is integral. The fan
return is \(S(P)\bmod28\).
The Euclidean word terminates for every
integral unimodular \(P\), and its
reciprocal chart maps give the identical
fan inverses. This proves coverage of
all basis fans.

We compute the exact image over all fans
and all integer scalar windings for
each fixed \(k,l\).
The prism equations and their unique
solutions are linear in
\((J,\widehat H,\widehat\chi)\).
Thus scaling those three inputs scales
the full \(V,D,S\) at every step.
All four comparisons below use an actual
admissible unscaled source profile, so
its return is an integer for every fan.

For \((a,b)=(1,6)\), the inputs are
\(kl\) times the \(k=l=1\)
profile. Therefore every \(S(P)\)
is divisible by \(kl\).
The explicit fan
\(P=\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)\)
has word \(Q_0Q_0\) from \(T_0\).
For the unscaled profile,
\((J,\widehat H,\widehat\chi)=(2,1/3,1/6)\);
the two selected pairs \((V_{00},D_0)\)
are \((2,2)\), then \((-4,8)\).
The seed is zero and the increments
are \(0,3\), so \(S=3kl\).
Since \(3\) is a unit modulo \(28\),
the exact image is \(kl\mathbb Z/28\).

For \((a,b)=(2,3)\), all inputs are
\(l\) times those of the actual
\((k,1)\) profile. Its admissibility
follows from
\(\gcd(3l,4k+1)=1\).
Consequently every return is divisible
by \(l\). The normalized vertical
integer is
\begin{equation}
S_j/l=k-(4k+1)j(j-1)/2.
\label{iv:k118:eq:RJC.81}
\end{equation}
For odd \(k\), use \(j=0\) when
\(k\not\equiv0\pmod7\) and \(j=4\)
when \(k\equiv0\pmod7\).
The coefficients are \(k\) and
\(-23k-6\), both odd and nonzero
modulo \(7\) in their stated cases.
For even \(k\), use \(j=2\) when
\(k\not\equiv2\pmod7\) and \(j=3\)
when \(k\equiv2\pmod7\).
The coefficients are \(-3k-1\)
and \(-11k-3\), again odd and
nonzero modulo \(7\).
Each supplies a unit modulo \(28\);
the exact image is \(l\mathbb Z/28\).

For \((a,b)=(3,2)\), admissibility
\(\gcd(3l+2,4k)=1\) forces \(l\)
odd. All inputs are \(k\) times
those of the \((1,l)\)
profile; every fan return is
divisible by \(k\).
Use
\(P=\left(\begin{smallmatrix}1&-3\\0&1\end{smallmatrix}\right)\),
with word \(Q_0Q_0Q_0\) from \(T_0\).
Its full selected target-system data,
divided by \(k\), are
\begin{equation}
\begin{array}{c|c|c|c}
 \text{stage}&V_{00}/k&D_0/k&(D_0-V_{00})/(4k)\\ \hline
 T_0&-42l-28&54l+20&24l+12\\
 Q_0&-204l-136&312l+176&129l+78\\
 Q_0Q_0&-474l-316&1110l+692&396l+252.
 \end{array}
\label{iv:k118:eq:RJC.82}
\end{equation}
Adding these increments to the seed gives the full witness
\begin{equation}
S(Q_0^3)/k=15\cdot3(l+2)+127(4l+2)
 =553l+344=7(79l+49)+1.
\label{iv:k118:eq:JFP.44}
\end{equation}
It is odd for odd \(l\).
It is a unit modulo \(28\).
The exact image is \(k\mathbb Z/28\).

For \((a,b)=(6,1)\), put
\(A=k(35l+22)+8l+5\) and
\(J=(3l+2)(4k+1)\).
The four explicit vertical integers
needed are
\begin{equation}
\begin{split}
 S_0&=A,\\
 S_4&=-k(37l+26)-10l-7,\\
 S_2&=k(23l+14)+5l+3,\\
 S_3&=-k(l+2)-l-1.
 \end{split}
\label{iv:k118:eq:RJC.83}
\end{equation}
When \(kl\) is even, \(S_0,S_4\)
are both odd. Their residues modulo
\(7\) are \(k+l+5\) and
\(-k(2l+5)-3l\).
Common zero would give \(k=2-l\)
and \(2(l-4)^2=0\pmod7\), hence
\((l,k)=(4,5)\pmod7\).
When \(kl\) is odd, \(S_2,S_3\)
are both odd. Their common zero
has \(l\ne5\pmod7\), since
\(S_3\) is then nonzero.
Eliminating \(k\) gives
\(3l^2+11l+6=3(l-4)^2=0\pmod7\),
and again \((l,k)=(4,5)\pmod7\).
But that residue makes both
\(3l+2\) and \(4k+1\) divisible
by \(7\), contradicting the
coprimality in \eqref{iv:k118:eq:RJC.3}.
Thus one of the displayed two
odd integers in the relevant
parity case is a unit modulo
\(28\). The exact image is all
of \(\mathbb Z/28\).

The result is the full table
\begin{equation}
\begin{array}{c|c|c}
 (a,b)&\text{holomorphic winding group}&
 \text{all-fan, all-loop return image}\\ \hline
 (1,6)&2kl\,\mathbb Z&kl\,\mathbb Z/28\\
 (2,3)&l(4k+1)\,\mathbb Z&l\,\mathbb Z/28\\
 (3,2)&2k(3l+2)\,\mathbb Z&k\,\mathbb Z/28\\
 (6,1)&(3l+2)(4k+1)\,\mathbb Z&\mathbb Z/28 .
 \end{array}
\label{iv:k118:eq:RJC.84}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k118:eq:JFP.45}
\endgroup
\end{equation}
The displayed nonvertical witnesses use
the entire prism solves, not a polynomial
extrapolation in the fan entries.

\paragraph{Scalar paths and oriented mapping tori.}\phantomsection\label{iv:k118:part:paths}
Let a holomorphic scalar path on its
parameter annulus have a holomorphic
endpoint identification on these fixed
marked objects. \hyperref[iv:k118:part:periods]{The period calculation} and the
\hyperref[iv:k118:part:positive]{endpoint classification} force equal
scalar values at its ends and winding
\(J=sJ_0\), \(s\in\mathbb Z\).
On the universal logarithmic strip
choose its full logarithm \(L\), with
\(L(\theta+1)-L(\theta)=2\pi iJ\).
The explicit deformation
\begin{equation}
L_u(\theta)=(1-u)L(\theta)
       +u\bigl(L(0)+2\pi iJ\theta\bigr),
 \qquad 0\le u\le1
\label{iv:k118:eq:RJC.85}
\end{equation}
is holomorphic in the annular parameter
and preserves the integral winding.
The contraction domain is the original
punctured sufficiently small scalar
disc; convexity of its logarithmic
real bound keeps this deformation
inside it. On the compact deformation
interval the original source and line
norm bounds give common strictly
contracting cap tubes.

Use \(L_u\) in the full equations
\eqref{iv:k118:eq:RJC.33}--\eqref{iv:k118:eq:RJC.41}, keeping every integer
period, finite character and reference
value. Use \eqref{iv:k118:eq:RJC.64}--\eqref{iv:k118:eq:RJC.68} on every selected
chart. Their inverse arrows have the
same continuous dependence. These
maps form the smooth proper
family over the deformation square.
Local lifts of its parameter vector
field, patched by a partition of
unity and chosen to match the given
end collars, integrate for the
whole compact interval. This gives
the relative endpoint isotopy and
preserves the specified source,
line and cap comparisons.

The ratio of its closing to the
chronological \(s\)-th power of
\eqref{iv:k118:eq:RJC.15} is a physical scalar by
\eqref{iv:k118:eq:RJC.56}--\eqref{iv:k118:eq:RJC.58}. Choosing any logarithm
of that scalar, the path
of multiplying by \(\exp(u\log c)\)
extends on every point line,
cap and fan and gives its isotopy
to identity. Thus all holomorphic
closings at that winding have
the same smooth return.
Every integer \(s\) is attained
on an annulus about \(w_*\ne0\)
by the explicit scalar parameter
map
\begin{equation}
w\longmapsto
 w_*\left(\frac{w}{w_*}\right)^s.
\label{iv:k118:eq:RJC.86}
\end{equation}
Pulling back the shorter
family gives its closing. Negative
\(s\) uses the inverse
maps; \(s=0\) is the constant
family. At a fixed fan \(P\) the
complete set of returns is
\begin{equation}
[\Phi]=s\,S(P)\pmod{28}.
\label{iv:k118:eq:RJC.87}
\end{equation}
Combining this with the unit
witnesses proves the images
in \eqref{iv:k118:eq:RJC.84} for all paths and
all holomorphic closings.

Use the complete disc and collar maps of \cref{night:P3F.24},
with the physical inverse clutch carried in
\hyperref[iv:k115:part:images]{the scalar-family mapping-torus construction} of \cref{night:P3K.115}.
They isotope the endpoint to its supported-disc representative and
glue its forward seam; the reciprocal arrows give the reverse seam.
For the positive seam
\((x,1)\sim(\Phi(x),0)\),
\begin{equation}
T_+(\Phi)\cong
 (S^1\times S^6)\mathbin{\#}\Sigma_{sS(P)}.
\label{iv:k118:eq:RJC.88}
\end{equation}
The inverse seam has
\(\Sigma_{-sS(P)}\).
The physical inverse-clutch
identification is
\(\lambda_{\rm physical}(F)
=-\Sigma_{F^{-1}}=\Sigma_F\);
it is the one transported in
\eqref{iv:k118:eq:RJC.72}--\eqref{iv:k118:eq:RJC.74}.
For each of the two spin
structures the corresponding
Eells-\/-Kuiper values are
\begin{equation}
\mu(T_+)=\frac{sS(P)}{28},
 \qquad
 \mu(T_-)=-\frac{sS(P)}{28}
 \quad\text{in }\mathbb Q/\mathbb Z.
\label{iv:k118:eq:RJC.89}
\end{equation}
Every nonzero residue obstructs
an orientation-preserving product
identification in that orientation;
reversing the seam changes its
sign by the explicit inverse.

\end{proof}

\subsection{OS45 ordinary-cap collision meridians with the full original reference}
\begin{theorem}[Ordinary-cap collision returns on the marked source]\hypertarget{tag-02TQ}{}\label{night:P3K.119}
\StatementRecord{night:P3K.119}{proved}{02TQ}{\SeriesRef{night:P3K.116}, \SeriesRef{night:P3K.78}, \SeriesRef{night:P3F.35}, \SeriesRef{night:P3K.10}}
Fix the marked OS45 source and point line
\[
\begin{gathered}
R=t^2+a,\qquad f=R^2+t,\qquad
g=R^3+\frac32tR+\frac38,\\
y^2=x^3-3fx+2g,\qquad G=(R,\sqrt3/2),\qquad
\mathcal M=\mathcal O([8G]-[O]),
\end{gathered}
\]
with source translation by \(-G\), selected whole nodal fibre at
\(t=t_c\), and original height \(q_{\rm sel}=t-t_c\). Fix the
order-one cap at \(t=0\), its positive norm
\(\psi(\widehat\gamma)=1\), every prescribed source and physical
integer in its full period reference, every prescribed integral
lattice-basis selected fan, and an original admitted fixed nonzero
scalar \(\lambda\).
The lifted family is the fixed-$C_*$ continuation of
\cref{night:P3K.116}:
\[
 B_\lambda(p,v_M)=
 \bigl(p-G,\lambda C_*(t-t_c)B_{8,1}(p)v_M\bigr),
 \qquad B_{8,1}=f_2^8\frac{f_8\circ t_{-G}}{f_8}.
\]
The chronological tangent quotients and the single nonzero $C_*$
are fixed by the prescribed initial source and Cartier frames.

On the original ordered selected-source cover
\[
a=-u/3-u^4/9,\qquad t_c=1/(2u)-u^2/3,\qquad
v^2=4u^3+3,
\]
the ordinary-cap collision locus consists of exactly twenty-four
marked points:
\[
\begin{gathered}
16a^3+3=0,\\
2187-16u^3(u^3+3)^3
=-(2u^3-3)(8u^9+84u^6+342u^3+729)=0.
\end{gathered}
\]
Each of the twelve distinct \(u\)-values has two distinct ordered
\(v\)-values. The six points with \(u^3=3/2\) have \(t_c=0\);
the other eighteen have \(t_c\ne0\). The two loci are disjoint from each other and from the other
excluded source boundaries. The source and parameter maps in
\hyperref[iv:k119:part:source]{the source construction} and
\hyperref[iv:k119:part:node]{the moving-node construction}
give their full local coordinate inverses.

Every positive meridian at any of these twenty-four marked points,
closed by its original source, line and cap-reference
endpoint, has
\[
[\Phi]=0\qquad\text{in }\Theta_7=\mathbb Z/28.
\]
Every inverse meridian has the same zero class through the
reciprocal source, Cartier, cap, endpoint and transport maps.

The comparison giving this return is an explicit family map.
At each collision let \(s=t_n(a)\) be the moving nodal
value, with \(s(a_*)=0\) and \(ds/da=-2a_*\ne0\). Its full
source chart has \(XY=t-s\), the inverse
\[
t=s+XY,\qquad y=(X+\upsilon Y)/2,\qquad
2(x-\xi)\sqrt{x+2\xi}=\upsilon Y-X,
\]
and the complete functions \(\xi,\upsilon\) of \eqref{iv:k119:eq:OC45.8}--\eqref{iv:k119:eq:OC45.11}.
In the point coefficient \(V=f_{P^8}(Z;Q)v_M\), the
original periods are
\[
h:(Z,V)\longmapsto(QZ,P^8V),\qquad
B:(Z,V)\longmapsto(P^{-1}Z,CV),\qquad
C=\lambda(t-t_c)\beta .
\]
Here \(Q=(t-s)\kappa\), \(P\), \(\beta\), the fixed Hom
normalization, and all higher coefficients remain the original
functions. At the central node,
\[
P_*=-2\pm\sqrt3,\qquad
\kappa(0,0)=\frac1{288a_*^2},\qquad
\beta(0,0)=C_*\frac9{a_*^2}.
\]
Their full Cartier maps and their target-point inverses occur in
the construction.

The based integral and holomorphic maps in
\hyperref[iv:k119:part:integral]{the integral comparison} and
\hyperref[iv:k119:part:comparison]{the holomorphic comparison}
carry the reference cap to a protected ordinary point \(t=d\). Its gluing is
\[
\mathcal F_w(Z,V)=(e^{-w\log P}Z,e^{w\log C}V),\qquad
\Psi_d=\mathcal F_{\log(t-d)/(2\pi i)},\qquad
\Psi_d^{-1}=\mathcal F_{-\log(t-d)/(2\pi i)}.
\]
These maps extend on the original source, point/O modules,
infinity components and every prescribed selected fan by
\eqref{iv:k119:eq:OC45.29}--\eqref{iv:k119:eq:OC45.35}. The resulting family \(Y\) is smooth and proper
over the full \(s\)-disc with the original oriented sphere fibre.

On the original cap, the complete retained period is
\[
\gamma_{\rm ref}
=\frac{(-\log P,\log C)}{2\pi i}
+k\,\frac{(\log Q,8\log P)}{2\pi i}
+r\alpha+d_\delta\delta .
\]
Its positive parameter jump is \(k\alpha\) at the eighteen
unselected-cap points and \(k\alpha+\delta\) at the six
selected-cap points. The integral preimages, based-cell
inverse and Lie-cochain solution carry each of those full jumps.
With \(F_\theta:X_\theta\to Y_\theta\) the resulting comparison
and \(E_X,E_Y\) the forward marked endpoints, they give
\[
F_1E_XF_0^{-1}=\Omega E_Y,\qquad
\Omega\in\mathbb C^*_{\rm physical}.
\]
For the transport \(P_Y:Y_0\to Y_1\), the full return
identity is
\[
F_0\bigl(E_X^{-1}F_1^{-1}P_YF_0\bigr)F_0^{-1}
=E_Y^{-1}\Omega^{-1}P_Y .
\]
The explicit physical isotopy \(e^{\theta\log \Omega}\) and the
disc transport prove the stated class with its prescribed
endpoint. The argument-preserving radial scalar comparison in
\hyperref[iv:k119:part:protected]{the protected-cap construction} carries these same maps to every original admitted
fixed scalar. These assertions apply to all twenty-four
ordinary-cap collision meridians and their inverses.
\end{theorem}
\begin{proof}\leavevmode\par
We use the complete marked source and fixed-\(C_*\) continuation
of \cref{night:P3K.116}. The local source and line maps below
retain the prescribed order-one cap reference. The five original
source monodromy matrices enter the integral comparison with their
primitive filling maps.

\paragraph{The marked source and its collision points.}\phantomsection\label{iv:k119:part:source}
The source is
\begin{equation}
\begin{gathered}
 R=t^2+a,\quad f=R^2+t,\quad
 g=R^3+\frac32tR+\frac38,\\
 y^2=x^3-3fx+2g,\quad G=(R,\sqrt3/2),
 \qquad q_{\rm sel}=t-t_c.
\end{gathered}
\label{iv:k119:eq:OC45.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.1}
\endgroup
\end{equation}
The selected source cover is
\begin{equation}
a=-u/3-u^4/9,\quad t_c=1/(2u)-u^2/3,\quad
 v^2=4u^3+3.
\label{iv:k119:eq:OC45.2}
\end{equation}
The inverse at the selected node is
\(u=\xi_{\rm sel}-(t_c^2+a)\), where \(\xi_{\rm sel}\) is its
double cubic root. The ordered normalization has
\(c_{\rm sel}=v/(2u)\) and
\(Z=(S-c_{\rm sel})/(S+c_{\rm sel})\), with inverse
\(S=c_{\rm sel}(1+Z)/(1-Z)\). These are the source and branch
maps of \cref{night:P3K.116}.

The ordinary cap becomes singular exactly at
\begin{equation}
16a^3+3=0,\qquad
 2187-16u^3(u^3+3)^3=0.
\label{iv:k119:eq:OC45.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.2}
\endgroup
\end{equation}
Writing \(w=u^3\), its complete factorization is
\begin{equation}
2187-16w(w+3)^3
       =-(2w-3)(8w^3+84w^2+342w+729).
\label{iv:k119:eq:OC45.4}
\end{equation}
The degree-twelve polynomial is square-free and nonzero at \(u=0\).
Its gcd with each of \(4u^3+3\), \(u^3+3\), and
\(16u^6+120u^3+243\) is one. Hence its twelve roots each have
two distinct ordered values of \(v\).
At \(u^3=3/2\), the selected height satisfies \(t_c=0\).
This gives six selected-cap collision points.
The other three \(w\)-roots give eighteen points with \(t_c\ne0\);
the node at the original cap is then an unselected source node.
The two sets are disjoint by their polynomial gcd. Both are also
disjoint from the selected-cusp, infinity-\(I_9\), and unselected-II
loci in the \hyperref[iv:k116:part:boundary]{boundary table} of \cref{night:P3K.116}.

We first construct the moving source and its complete line map.
The local enlargement then gives a filling for the eighteen
unselected-cap points with its specified extending period.
The protected-cap comparison carries the complete prescribed
reference at all twenty-four points.

\paragraph{The moving node and the complete point line.}\phantomsection\label{iv:k119:part:node}
Fix a point of this twenty-four-point locus and write \(a_*\)
for its source value.
Then \(a_*^3=-3/16\), the original node is
\((x,y,t)=(-a_*,0,0)\), and the nodal cubic is
\begin{equation}
y^2=(x+a_*)^2(x-2a_*).
\label{iv:k119:eq:OC45.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.4}
\endgroup
\end{equation}
The original finite discriminant factor is
\(D=48a(t^2+a)^2+8t^3+72at+9\). At this node
\begin{equation}
D_t=72a_*,\quad D_a=144a_*^2.
\label{iv:k119:eq:OC45.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.3}
\endgroup
\end{equation}
Thus its critical base value is a single-valued holomorphic
function \(s=t_n(a)\), with
\begin{equation}
s(a_*)=0,\qquad \frac{ds}{da}(a_*)=-2a_*\ne0.
\label{iv:k119:eq:OC45.7}
\end{equation}
The inverse \(a=a(s)\) is fixed by this implicit equation.
Also \(da/du=-(4u^3+3)/9=-v^2/9\ne0\) here.
Thus the maps from the ordered source curve to \(a\) and then to
\(s\) have their fixed holomorphic local inverses, and a positive
meridian makes one positive \(s\)-turn. At a selected-cap point
\(t_c=s\). Put \(q_n=t-s\), retaining the cap coordinate \(t\).

Choose \(\xi(q_n,s)=\sqrt{f(s+q_n,a(s))}\) with value
\(\xi(0,0)=-a_*\), and put
\begin{equation}
\upsilon(q_n,s)=
  \frac{2(g(s+q_n,a(s))-\xi(q_n,s)^3)}{q_n}.
\label{iv:k119:eq:OC45.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.5}
\endgroup
\end{equation}
Its numerator vanishes at \(q_n=0\).
At the collision
\begin{equation}
f_t=1,\quad g_t=3a_*/2,\qquad \upsilon(0,0)=6a_*\ne0.
\label{iv:k119:eq:OC45.9}
\end{equation}
The source chart and inverse are
\begin{equation}
X=y-(x-\xi)\sqrt{x+2\xi},\qquad
 Y=\upsilon^{-1}\bigl(y+(x-\xi)\sqrt{x+2\xi}\bigr),\qquad XY=q_n,
\label{iv:k119:eq:OC45.10}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.6}
\endgroup
\end{equation}
\begin{equation}
q_n=XY,\quad t=s+XY,\quad y=(X+\upsilon Y)/2,\quad
 2(x-\xi)\sqrt{x+2\xi}=\upsilon Y-X.
\label{iv:k119:eq:OC45.11}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.7}
\endgroup
\end{equation}
The last implicit derivative is \(2\sqrt{3\xi}\ne0\).
Consequently these inverse holomorphic source maps hold over
the joint \(s\)-disc. The coordinates \((X,Y,s)\) give a
submersion to \(s\).

On the central nodal normalization put
\begin{equation}
x=S^2+2a_*,\quad y=S(S^2+3a_*),\quad
 c^2=-3a_*,\quad Z=(S-c)/(S+c).
\label{iv:k119:eq:OC45.12}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.8}
\endgroup
\end{equation}
The original section has \(S_G=\sqrt3/(4a_*)\).
Its square is \(-a_*\), so \(c/S_G=\pm\sqrt3\), and therefore
\begin{equation}
P_*=Z(G)=-2+\sqrt3\quad\hbox{or}\quad -2-\sqrt3
\label{iv:k119:eq:OC45.13}
\end{equation}
according to the chosen ordered branch.
The two displayed values are reciprocal. Neither is zero,
one, or a root of unity.

The original Miller functions give a useful full nodal identity.
For an arbitrary nonzero node parameter \(c\) and marked
\(P=Z(G)\), the original tangent normalization at \(O\) gives
\begin{equation}
f_m(Z)=(-2c)^{m-1}\frac{1-P^m}{(1-P)^m}\,
       \frac{(Z-P)^m}{(Z-P^m)(Z-1)^{m-1}},
       \qquad m=2,4,8.
\label{iv:k119:eq:OC45.14}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.9}
\endgroup
\end{equation}
Indeed the horizontal divisor is the required one, the values
at the two node branches agree, and its original principal
coefficient at \(O\) is \(S^{m-1}\), with
\(S=c(1+Z)/(1-Z)\). Alternatively the three original tangent
quotients successively give the same constants.
The whole chronological coefficient is
\begin{equation}
B_{8,1}(Z)=
  \left(-2c\frac{1+P}{1-P}\right)^8
  \frac{(Z-P)(Z-P^8)}{(Z-P^9)(Z-1)}.
\label{iv:k119:eq:OC45.15}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.10}
\endgroup
\end{equation}
For the point coordinate
\(V_{\rm pt}=f_{P^8}(Z)v_M\),
where \(f_b=(1-Z/b)/(1-Z)\) on the nodal normalization,
the directed coefficient is
\begin{equation}
B_{8,1}(Z)\frac{f_{P^8}(Z/P)}{f_{P^8}(Z)}
       =(-2S_G)^8.
\label{iv:k119:eq:OC45.16}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.11}
\endgroup
\end{equation}
All four point/O factors are retained before this cancellation.
At the cap node this value is
\begin{equation}
(-2S_G)^8=\frac{81}{256a_*^8}=\frac9{a_*^2}.
\label{iv:k119:eq:OC45.17}
\end{equation}
At the selected-node normalization \(S_G=-\sqrt3/(2u)\),
the same formula \eqref{iv:k119:eq:OC45.16} gives \(81/u^8\).

Let \(Q=q_n\kappa(q_n,s)\) and \(P=P(q_n,s)\) be the full
inverse-Tate source functions with this ordered branch and
the original reference scale. Their first coefficient is
\begin{equation}
\kappa(0,0)
   =-\frac{\upsilon(0,0)}{1728\xi(0,0)^3}
   =\frac1{288a_*^2}.
\label{iv:k119:eq:OC45.18}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.12}
\endgroup
\end{equation}
The full physical point-line coefficient is defined, with
its reciprocal, by evaluation of the Miller/theta
module ratio at a protected regular point. Write it as
\(\beta(q_n,s)\), including the original normalization
\(C_*\). Then \(\beta(0,0)=C_*9/a_*^2\); its full function
is retained below. The complete suspension multiplier
\begin{equation}
C(q_n,s)=\lambda q_{\rm sel}\beta(q_n,s)
\label{iv:k119:eq:OC45.19}
\end{equation}
is an extending unit at an unselected-cap point, where
\(q_{\rm sel}(0,0)=-t_c(a_*)\ne0\). At a selected-cap point
its whole-zero factor is \(q_n\). The period arrows are
\begin{equation}
h:(Z,V_{\rm pt})\mapsto(QZ,P^8V_{\rm pt}),\qquad
 B:(Z,V_{\rm pt})\mapsto(P^{-1}Z,CV_{\rm pt}).
\label{iv:k119:eq:OC45.20}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.13}
\endgroup
\end{equation}
The entire functions \(P,\kappa,\beta,C\) occur in these arrows.

\paragraph{The local enlarged cap.}\phantomsection\label{iv:k119:part:local-enlargement}
At an unselected-cap point, choose analytic logarithms of the nonzero
functions \(P\) and \(C\) on the small closed joint
\((q_n,s)\)-bidisc. Their values at its reference point
are prescribed. For a complex number \(w\), define
\begin{equation}
\mathcal F_w(Z,V_{\rm pt},q_n,s)
   =\left(e^{-w\log P}Z,\ e^{w\log C}V_{\rm pt},q_n,s\right).
\label{iv:k119:eq:OC45.21}
\end{equation}
Its inverse is \(\mathcal F_{-w}\). The two maps commute
with \(h\) and \(B\), retain the original \(q_n\), and
\begin{equation}
\mathcal F_{w+1}=B\mathcal F_w,\qquad
 \mathcal F_{w+w'}=\mathcal F_w\mathcal F_{w'}.
\label{iv:k119:eq:OC45.22}
\end{equation}
These are identities of the full coefficients.

They extend through the whole nodal source and point
line. On the Tate chain
\(X_i=Z/Q^i,\ Y_i=Q^{i+1}/Z\), the source arrow is
\begin{equation}
(X_i,Y_i)\mapsto
       (e^{-w\log P}X_i,\ e^{w\log P}Y_i).
\label{iv:k119:eq:OC45.23}
\end{equation}
It preserves \(X_iY_i=Q\) and has the written reciprocal
inverse. The exact \(Q=q_n\kappa\) coordinate change
then carries it to the original source chart.
In the original point frame its line coefficient is
\begin{equation}
e^{w\log C}\,
       \frac{f_{P^8}(Z)}{f_{P^8}(e^{-w\log P}Z)}.
\label{iv:k119:eq:OC45.24}
\end{equation}
The defining numerator and denominator modules are
the source and target point/O modules. Their graphs
are carried by the displayed source arrow, so this
is an isomorphism at their zeros and poles as well.
At each node both point sections lie in its smooth
identity component, and the Tate-chain coefficient
in \eqref{iv:k119:eq:OC45.21} is a unit. Thus the complete
map extends across the node, with its inverse.
This proves the local flow and its inverse as maps of the
whole source and point line.

In additive logarithmic coordinates its period at
time one is
\begin{equation}
\gamma_0=\frac1{2\pi i}
               \binom{-\log P}{\log C}.
\label{iv:k119:eq:OC45.25}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.10}
\endgroup
\end{equation}
This defines the particular extending lift used in the local
enlargement. The prescribed lift is compared with it below.

For the period \(\gamma_0\), the cap-to-ordinary
map is the original formula, now with its full
extending flow:
\begin{equation}
\Psi_0(\zeta,t,s)
       =\mathcal F_{\log t/(2\pi i)}(\zeta,t,s),
 \qquad
 \Psi_0^{-1}
       =\mathcal F_{-\log t/(2\pi i)}.
\label{iv:k119:eq:OC45.26}
\end{equation}
A logarithm branch change multiplies by \(B\)
by \eqref{iv:k119:eq:OC45.22}. Hence both maps are single-valued
on the suspension quotient.
For \(t\ne0\) this includes the moving source
node \(t=s\); the extension follows from
\eqref{iv:k119:eq:OC45.23}--\eqref{iv:k119:eq:OC45.24}. Thus a fixed larger cap disc may
contain the moving node.

Here is the precise comparison with the usual
small ordinary cap for \(s\ne0\). On the
small cap use the identity. On the intervening
ordinary region use \(\Psi_0^{-1}\) into the
large cap, and outside the large cap use the
identity on the ordinary region. On the small
cap overlap the original gluing is \(\Psi_0\),
so the two maps compose to the identity.
On the large-cap boundary its gluing is
again \(\Psi_0\), giving the same equality.
These piecewise maps therefore glue to a
holomorphic isomorphism. The reciprocal
piecewise maps give its inverse. Their full
source, point-module and scalar coefficients
are precisely \eqref{iv:k119:eq:OC45.21}--\eqref{iv:k119:eq:OC45.26}.

The large cap copy is the original nodal
source/line quotient, with \(q_n=t-s\).
At \((t,s)=(0,0)\) its source total space is
smooth by \eqref{iv:k119:eq:OC45.10}--\eqref{iv:k119:eq:OC45.11}; its projection to \(s\)
is a submersion. The lift \(B\) is uniformly
contracting for a common sufficiently small
fixed scalar, since \eqref{iv:k119:eq:OC45.19} is nonzero and
the line-module map is holomorphic on the
compact local source. Its line-complement
quotient is therefore smooth and proper over
the closed cap disc. Gluing its fixed outer
annulus by \eqref{iv:k119:eq:OC45.26} gives a cap
family over the full \(s\)-disc. All other source, selected-fan and infinity pieces retain the
maps of \cref{night:P3K.116} on this disc.

For reference, the exact base blowup on the
punctured comparison is
\begin{equation}
t=s\tau,\qquad
 Q=s(\tau-1)\kappa(s(\tau-1),s),\qquad
 \log t=\log s+\log\tau.
\label{iv:k119:eq:OC45.27}
\end{equation}
The additive coordinate
\(\bar\zeta=\zeta_{\rm cap}
+(\log s)/(2\pi i)\,\gamma_0\)
then has ordinary transition
\(\zeta_{\rm ord}=\bar\zeta+
(\log\tau)/(2\pi i)\,\gamma_0\).
Both inverse translations retain the complete
period vector. Around the \(s\)-loop this
coordinate changes by precisely \(B\);
it is already the period of the quotient.
The two slit maps carry these full period coefficients and
glue on the suspension quotient by the displayed \(B\)-deck.

\paragraph{Extending translations and the period sheaf.}\phantomsection\label{iv:k119:part:translations}
On a cut parameter annulus, compare the
prescribed cap period with \eqref{iv:k119:eq:OC45.25}.
They are lifts of the same original
suspension map on the torus. In the complete
original source/physical lattice their
difference is
\begin{equation}
\gamma_{\rm ref}-\gamma_0
        =k\,h+r\,\alpha+d_\delta\,\delta,\qquad k,r,d_\delta\in\mathbb Z,
\label{iv:k119:eq:OC45.28}
\end{equation}
where \(h\) is the full source period in
\eqref{iv:k119:eq:OC45.20}, \(\alpha\) is its source circle
period and \(\delta\) the physical circle.
Every one of these integers is retained;
the difference has suspension coordinate
\(\psi=0\). The comparison below carries this full difference, including
all three integers, into the cap map.

The five source matrices of \cref{night:P3K.10} give
\(\sum_i\operatorname{im}(T_i^{-t}-I)=\ker\psi\)
as an integral lattice. The following source, integral and holomorphic maps realize this equality
by explicit based preimages, extending source/point-line
arrows at all five fillings, a parameter-dependent Lie
cochain with its full logarithms, and the directed endpoint
square. Those maps carry the prescribed original cap
reference into the protected-cap family.

We construct the extending translations on all five source
fillings, retaining the order-one cap and its positive norm
\(\psi(\widehat\gamma)=1\). The integral comparison below moves
its full prescribed reference to a protected ordinary point for
both collision strata.

Fix the original five source discs and the prescribed selected fan.
All source, point-line and scalar functions in this section are the
ones in \cref{night:P3K.116}, in its \hyperref[iv:k116:part:source]{source}, \hyperref[iv:k116:part:line]{point-line} and \hyperref[iv:k116:part:selected-cap]{selected-collar constructions}, with the full functions of \eqref{iv:k119:eq:OC45.18}--\eqref{iv:k119:eq:OC45.20} on a nodal
disc. A translation on a regular source torus is written in its
point coordinates as
\begin{equation}
\mathcal T_{\mu,\nu}(Z,V,q,s)
       =(e^\mu Z,e^\nu V,q,s),\qquad
 \mathcal T_{\mu,\nu}^{-1}=\mathcal T_{-\mu,-\nu}.
\label{iv:k119:eq:OC45.29}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.14}
\endgroup
\end{equation}
Write \(V=V_{\rm pt}=f_{P^8}(Z;Q)v_M\) in the full Tate frame.
Here \(\mu,\nu\) are the two coefficients of the Lie vector;
they can depend on the original base and parameter. The scalar
\(\lambda\), the source height and every point-line function remain
fixed in this arrow. In the original meromorphic point section the
line coefficient is exactly
\begin{equation}
v_M\longmapsto e^\nu
       \frac{f_{P^8}(Z;Q)}{f_{P^8}(e^\mu Z;Q)}v_M.
\label{iv:k119:eq:OC45.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCGC.1}\label{iv:k119:eq:ORC.15}
\endgroup
\end{equation}
The inverse evaluates its reciprocal at \(e^\mu Z\). The numerator and
denominator are the source and target point/O modules, so
this is their module isomorphism also at their zeros and poles.
This same formula gives the ordinary torus exponential, using the
complete inverse marked uniformization.

At an unselected node the source-chain coordinates in \eqref{iv:k119:eq:OC45.23}
transform as \((X_i,Y_i)\mapsto(e^\mu X_i,e^{-\mu}Y_i)\).
Thus both the flow and its inverse extend on the whole source
chain and its point line. At the selected zero the original
periods have the full form
\begin{equation}
h=(\kappa q,P^8),\qquad
 B=(P^{-1},\lambda q\beta)
\label{iv:k119:eq:OC45.31}
\end{equation}
as multiplicative source/line columns. The two valuation vectors
are \((1,0)\) and \((0,1)\). For every character
\(Z^rV^d q^e\) on every cone of the prescribed periodic fan,
\eqref{iv:k119:eq:OC45.29} multiplies that coordinate by \(e^{r\mu+d\nu}\).
These are nonzero analytic units at its unchanged original height,
with inverse \(e^{-r\mu-d\nu}\). They agree on all toric overlaps and
commute with the full periods, including \(\kappa,P,\lambda,\beta\).
This proves the extension on each prescribed fan by its actual
coordinate map.

At the original infinity put \(z=1/t\). Equations \eqref{iv:k116:eq:O45P.23} and \eqref{iv:k116:eq:O45.28} give the full
\begin{equation}
P_\infty=z^3\pi(z,s),\qquad Q_\infty=z^8\kappa_\infty(z,s),
 \qquad b_0=P_\infty^8/Q_\infty^3,
 \qquad b_0(0,s)=-1/(9a(s)^3).
\label{iv:k119:eq:OC45.32}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.16}
\endgroup
\end{equation}
All displayed base coefficients here remain analytic units near
the cap-collision disc. The exact product identity
\begin{equation}
f_{Q_\infty^3b_0}(Z;Q_\infty)
       =(-Z/b_0)^3Q_\infty^{-6}f_{b_0}(Z;Q_\infty)
\label{iv:k119:eq:OC45.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCGC.2}\label{iv:k119:eq:ORC.17}
\endgroup
\end{equation}
identifies the original point coordinate with the multidegree-zero
coordinate \(V_0=f_{b_0}(Z;Q_\infty)v_M\). Consequently \eqref{iv:k119:eq:OC45.29}
acts there by
\begin{equation}
Z\longmapsto e^\mu Z,\qquad V_0\longmapsto e^{\nu-3\mu}V_0.
\label{iv:k119:eq:OC45.34}
\end{equation}
The factors \(b_0^3Q_\infty^6\) in the reciprocal coordinate
comparison are retained; they cancel in this displayed action
because the original base is fixed. In that frame the actual
period reindex is
\begin{equation}
H=h^{-1}B^{-3},\quad K=h^3B^8,\qquad
 h=H^8K^3,\quad B=H^{-3}K^{-1}.
\label{iv:k119:eq:OC45.35}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.18}
\endgroup
\end{equation}
It has determinant one, source valuations one and zero, and the
complete line multiplier of \(K\) is the original contracting
unit. Formula \eqref{iv:k119:eq:OC45.34} commutes with both full columns. On the
primitive rank-one chain it and its inverse multiply every
coordinate by its unit character. Thus it extends through
the entire infinity filling. Both complete periods and the point-to-tensor factor occur
in this component transfer.

The period matrix in \eqref{iv:k119:eq:OC45.35} is
\(\left(\begin{smallmatrix}-1&3\\-3&8\end{smallmatrix}\right)\),
with inverse
\(\left(\begin{smallmatrix}8&-3\\3&-1\end{smallmatrix}\right)\).
The source valuation row \((8,-3)\) becomes \((1,0)\).
The full \(K\)-line multiplier is \(\lambda^8\) times its analytic
unit. A source order \(n\) is removed by the complete inverse word
\(H^{-n}\), including every original source and line unit.

The local inverse to the exponential uses these same period maps.
At an unselected node remove the source order by the source period,
whose valuation is one. At the selected zero the two valuation
columns \((1,0),(0,1)\) remove the two integral orders.
At infinity use \(H^{-n}\). The remaining line multiplier has order
zero because the map and inverse preserve the nonzero line
quotient. Logarithms of the two remaining analytic units give the
Lie lift. Two lifts differ by the angular periods and the extending
zero-radial-order period words; the written inverse words retain
their component shifts.

Let \(\mathscr E\) denote this holomorphic Lie bundle on
\(\mathbf P^1_t\), and \(\mathscr H\) the kernel of its exponential
in the sheaf \(\mathscr A\) of the extending translations just
constructed. The period sheaf is \(j_*\Lambda\), with local stalk
\(\ker(H_i-I)\). Here is its local identification. The
logarithmic radial coefficients of the full periods have exactly
the primitive valuation maps of \eqref{iv:k119:eq:OC45.31} and \eqref{iv:k119:eq:OC45.35}. A period
extends in the Lie bundle precisely when these radial coefficients
vanish. The remaining angular periods are the logarithms of
the extending unit actions in \eqref{iv:k119:eq:OC45.29}, with the full point frame
\eqref{iv:k119:eq:OC45.30}. This is exactly the kernel of the original monodromy.
Use two slit sectors and the centre as in the invariant-stalk
construction of \hyperref[iv:k78:part:1]{the marked disc calculation}
in \cref{night:P3K.78}, with these source monodromies. The marked
circle complex
\(\Lambda\xrightarrow{H_i-I}\Lambda\) has its degree-one
coinvariant term cancelled by the identical annular term.
Thus the invariant extension has no higher cohomology on a
source disc. This is an integral cancellation in the stated
circle coordinates.

Logarithms of the two nonzero unit multipliers give the local
inverse to the exponential. The primitive period reindexes above
remove the integral radial orders before these logarithms are
taken. The resulting exact sequence is therefore the sequence
of the source and point-line maps:
\begin{equation}
0\longrightarrow\mathscr H\longrightarrow\mathscr E
       \xrightarrow{\operatorname{Exp}}\mathscr A\longrightarrow0.
\label{iv:k119:eq:OC45.36}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.19}
\endgroup
\end{equation}
Only the existing source fillings and their same fan occur here.

The Lie source line can be calculated directly on OS45. In the
original minimal infinity chart \(x=z^{-2}X\), \(y=z^{-3}Y\),
the relative invariant differentials satisfy
\begin{equation}
\omega_t=\frac{dx}{2y}
           =z\frac{dX}{2Y}=z\omega_\infty .
\label{iv:k119:eq:OC45.37}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.20}
\endgroup
\end{equation}
Their dual vectors therefore have
\(e_\infty=t^{-1}e_0\). At a nodal point the relative dualizing
differential is a unit times \(dX_i/X_i=-dY_i/Y_i\), and its
dual is the extending field \(X_i\partial_{X_i}-Y_i\partial_{Y_i}\).
At the selected fan this is the source unit action already
displayed; at infinity it is carried by \eqref{iv:k119:eq:OC45.33}--\eqref{iv:k119:eq:OC45.35}. Hence the
source Lie line is \(\mathcal O(-1)\) with these frames.
The physical line is the global field \(\delta\) whose flow is
multiplication by \(e^{2\pi iz}\). The complete Lie extension is
\begin{equation}
0\longrightarrow\mathcal O\delta\longrightarrow\mathscr E
       \longrightarrow\mathcal O(-1)\longrightarrow0.
\label{iv:k119:eq:OC45.38}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.21}
\endgroup
\end{equation}
In point-module charts its off-diagonal entry is the source
invariant vector applied to the logarithm of the entire actual
line transition, including \eqref{iv:k119:eq:OC45.30} and \eqref{iv:k119:eq:OC45.33}, divided by the
chosen logarithmic normalization. The derivative uses this complete line transition.

\paragraph{The integral comparison on the based cells.}\phantomsection\label{iv:k119:part:integral}
Use the five source matrices \(T_i\) of \cref{night:P3K.10}, in the ordered basis
\((\psi,u,w,\delta)\), and set
\begin{equation}
H_i=T_i^{-t},\quad N_i=H_i-I,\quad
 P_0=I,\quad P_i=H_0\cdots H_{i-1},\quad
 M_i=P_iN_i=P_{i+1}-P_i.
\label{iv:k119:eq:OC45.39}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.6}\label{iv:k119:eq:ORC.22}
\endgroup
\end{equation}
The product is \(H_0\cdots H_4=I\), with the source basis
and transported cells of \cref{night:P3K.10}.
For selected site four, the complete inverse-transpose images are
\begin{equation}
\begin{aligned}
N_0\ell&=(-3\ell_\psi-8\ell_u)(e_w+3e_\delta),\\
N_1\ell&=-\ell_u e_w,\\
N_2\ell&=(-2\ell_\psi-3\ell_u+\ell_w)(e_u+3e_w+16e_\delta),\\
N_3\ell&=(-\ell_\psi+\ell_w)(e_u+8e_\delta),\\
N_4\ell&=(3\ell_u+\ell_w)(e_u-3e_w)+\ell_\psi e_\delta.
\end{aligned}
\label{iv:k119:eq:OCP.1}
\end{equation}
Each rank-one coefficient row has gcd one. At site four the two
rows take the values \((1,0)\) and \((0,1)\), so these are the
primitive local image lattices. The other selected sites use the
same source matrices with the stated central-entry transfer.

For selected zero at site \(\sigma\in\{1,2,3,4\}\), put
\begin{equation}
d_1=e_\psi,\quad d_2=e_\psi+2e_w,\quad
 d_3=e_\psi+e_w,\quad d_4=e_\psi .
\label{iv:k119:eq:OC45.40}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.2}\label{iv:k119:eq:ORC.23}
\endgroup
\end{equation}
Direct inversion of each of the four central-entry choices
gives
\begin{equation}
N_\sigma d_\sigma=e_\delta,\qquad
 N_1(-e_u)=e_w,\qquad N_3e_w=e_u+8e_\delta.
\label{iv:k119:eq:OC45.41}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.3}\label{iv:k119:eq:ORC.24}
\endgroup
\end{equation}
For an arbitrary retained difference
\(\ell=\ell_u e_u+\ell_w e_w+\ell_\delta e_\delta\), start with all \(r_i=0\), set
\begin{equation}
r_1=-\ell_w e_u,\qquad r_3=\ell_u e_w,\qquad
 r_\sigma\mathrel{+}=(\ell_\delta-8\ell_u)d_\sigma .
\label{iv:k119:eq:OC45.42}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.4}\label{iv:k119:eq:ORC.25}
\endgroup
\end{equation}
Repeated indices receive the indicated sum. Then \(\sum_iN_ir_i=\ell\), with no division. Since the first row
of every \(H_i\) is \((1,0,0,0)\), this gives
\begin{equation}
\sum_i\operatorname{im}N_i=\ker\psi,\qquad
\Lambda/\sum_i\operatorname{im}N_i\xrightarrow{\ \psi\ }\mathbb Z
\label{iv:k119:eq:OCP.5}
\end{equation}
with section \(1\mapsto[e_\psi]\).
The based-cell preimages and inverse are
\begin{equation}
t_j=r_j-\sum_{i>j}N_i r_i,\qquad
 r_j=t_j+\sum_{i>j}N_i r_i\quad(j=4,3,2,1,0).
\label{iv:k119:eq:OC45.43}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.7}\label{iv:k119:eq:OCP.9}
\endgroup
\end{equation}
The identity \(\sum_{j<i}M_j=P_i-I\) gives the full calculation
\begin{equation}
\sum_jM_jt_j
=\sum_i\{P_iN_i-(P_i-I)N_i\}r_i
=\sum_iN_ir_i=\ell.
\label{iv:k119:eq:OCP.8}
\end{equation}
This is an upper triangular integral coordinate isomorphism
with identity diagonal.

For the oriented cone, with exterior
one-cochains \(p_0,\ldots,p_3\) and annular zero-cochains \(z_i\),
the degree-two boundary is
\begin{equation}
b_i=p_i-N_iz_i\ (i<4),\qquad
 b_4=-H_4\sum_{i<4}P_ip_i-N_4z_4.
\label{iv:k119:eq:OC45.44}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.9a}\label{iv:k119:eq:ORC.26}
\endgroup
\end{equation}
The coordinate \(\ell_*=\sum_iP_i b_i\) cancels every exterior
\(p_i\), and its boundary is \(-\sum_iM_i z_i\).
Thus the positive difference \(\ell\) in \eqref{iv:k119:eq:OC45.42} is produced
by exactly \(z_i=-t_i\). These are the restrictions along
the based cuts. Smooth cap discs add their transported
period vector to \(\ell_*\); their monodromy is the identity.

The invariant-stalk disc/annulus cancellation above leaves the
integral complex
\begin{equation}
\Lambda\xrightarrow{d^0}\bigoplus_{i=0}^4\operatorname{im}N_i
\xrightarrow{d^1}\Lambda,
\qquad d^0(\ell)=(N_i \ell)_i,\qquad
d^1((z_i)_i)=\sum_iP_i z_i.
\label{iv:k119:eq:OCP.15}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.27}
\endgroup
\end{equation}
The primitive local image basis is
\begin{equation}
g_0=e_w+3e_\delta,\quad g_1=e_w,\quad
 g_2=e_u+3e_w+16e_\delta,\quad
 g_3=e_u+8e_\delta,\quad g_4=e_u-3e_w,
\label{iv:k119:eq:OC45.45}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.16}
\endgroup
\end{equation}
with one additional \(e_\delta\) at the selected site.
Record these six coefficients in that order, placing the
additional coefficient last. In these integral bases
the parabolic complex has matrices
\begin{equation}
A=\begin{pmatrix}
 -3&-8&0&0\\0&-1&0&0\\-2&-3&1&0\\
 -1&0&1&0\\0&3&1&0\\1&0&0&0
 \end{pmatrix},\qquad
 W=\begin{pmatrix}
 0&0&0&0&0&0\\
 0&0&1&-2&1&0\\
 1&1&-6&9&-3&0\\
 3&0&-8&8&0&1
 \end{pmatrix}.
\label{iv:k119:eq:OC45.46}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.17}\label{iv:k119:eq:ORC.28}
\endgroup
\end{equation}
Here \(A(\ell)=(N_i\ell)_i\); the first five columns of \(W\) are
\(P_i g_i\), and its last is \(P_\sigma e_\delta=e_\delta\).
The same matrix entries result for every selected
site after the displayed placement of the extra generator.
For every integral cocycle,
\begin{equation}
Wz=0\quad\Longrightarrow\quad
 z=A(z_5,-z_1,z_3+z_5,0)^t.
\label{iv:k119:eq:OC45.47}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.18}
\endgroup
\end{equation}
The three nonzero equations of \(Wz=0\) give, in order,
\(z_4=2z_3-z_2\), \(z_0=3z_2-3z_3-z_1\), and
\(z_2=z_3+3z_1-z_5\); these are exactly the six rows of
\eqref{iv:k119:eq:OC45.47}. Let \(A'\) be the first three columns of \(A\),
\(W'\) the last three rows of \(W\), and define
\begin{equation}
Lz=(z_5,-z_1,z_3+z_5)^t,\qquad
 J=\begin{pmatrix}
 -24&-8&3\\0&0&0\\-9&-3&1\\0&0&0\\
 10&3&-1\\0&0&0
 \end{pmatrix}.
\label{iv:k119:eq:OC45.48}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.19}\label{iv:k119:eq:ORC.29}
\endgroup
\end{equation}
Their full integer identities are
\begin{equation}
LA'=I_3,\quad W'J=I_3,\quad A'L+JW'=I_6,\quad W'A'=0.
\label{iv:k119:eq:OC45.49}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.20}\label{iv:k119:eq:ORC.30}
\endgroup
\end{equation}
They give explicit chain contraction and splitting maps,
including all torsion information. With the local
invariant-stalk cancellation of \eqref{iv:k119:eq:OC45.36}, they prove
\begin{equation}
H^0(\mathscr H)=\mathbb Z\delta,\qquad
 H^1(\mathscr H)=0,\qquad
 H^2(\mathscr H)\xrightarrow{\ \psi\ }\mathbb Z.
\label{iv:k119:eq:OC45.50}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.21}\label{iv:k119:eq:ORC.31}
\endgroup
\end{equation}
The fourth zero column of \(A\) and the left inverse of
\(A'\) give the degree-zero kernel. The first zero row of \(W\)
and the right inverse of \(W'\) give the degree-two quotient,
with section \(1\mapsto[e_\psi]\). The full twenty-dimensional
raw/based map \eqref{iv:k119:eq:OC45.43} has the displayed integral inverse for every
selected site.

\paragraph{The holomorphic cap comparison.}\phantomsection\label{iv:k119:part:comparison}
Compare two order-one cap constructions on this same
source, line, scalar and selected fan. Each cap has the original
positive norm. The first is the prescribed cap at \(t=0\).
The second will be placed at a protected ordinary value \(t=d\)
in \hyperref[iv:k119:part:protected]{the protected-cap construction}.
On a cut parameter disc join their based cap collars
by a specified path in the original regular source base.
Transport the complete original lattice along this path.
The difference of their two cap cocycles in the coordinate
of \eqref{iv:k119:eq:OC45.44} is an integral vector \(\ell\) with \(\psi(\ell)=1-1=0\).
Every other component is retained as \(\ell_u,\ell_w,\ell_\delta\) in
\eqref{iv:k119:eq:OC45.42}. The two base logarithms are \(\log t\) and
\(\log(t-d)\), respectively.
The collar maps are their full plus-log translations.

Take logarithms of the difference of these translation
gluing maps on slit overlaps. Their triple-overlap discrepancy
is their full period matrix \(\Pi(t,s)\) times the integral
two-cocycle just described. Subtract the periods of the precise
total one-cochain \eqref{iv:k119:eq:OC45.42}--\eqref{iv:k119:eq:OC45.44}. The \(e_\psi\) terms
in \(d_\sigma\) are the original suspension deck, with its
whole source and line multiplier \eqref{iv:k119:eq:OC45.31} or \eqref{iv:k119:eq:OC45.35}.
They are inserted at both ends of the corresponding overlap.
The corrected Lie cocycle is single valued on each annulus:
its two slit branches differ by the cancelled \(N_i z_i\).
The full source periods in \(\Pi\), including \(\log Q\),
\(\log P\), the physical period and the suspension logarithm,
remain in these subtractions. The parameter dependence of every period remains in this cocycle.

We solve the remaining Lie cocycle in the original two based
Lie frames. The frames of \eqref{iv:k119:eq:OC45.38} have the complete transition

\begin{equation}
\mathcal L(t,s)=
     \begin{pmatrix}t^{-1}&0\\\vartheta(t,s)&1\end{pmatrix}.
\label{iv:k119:eq:OC45.51}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.11}\label{iv:k119:eq:OCGC.3}
\endgroup
\end{equation}
The entire coefficient \(\vartheta(t,s)\) is the point-module derivative
specified after \eqref{iv:k119:eq:OC45.38}. Holomorphic lifts of the source frame
on the two affine base charts are obtained by the scalar Cauchy
operator on those charts applied to their point-frame differences;
this retains the same coefficient on the overlap.
For a holomorphic overlap vector \((\varrho,\varsigma)\), expand in Laurent
series on a fixed protected circle \(|t|=\rho\). Its coefficients
are the integrals
\begin{equation}
\varrho_j(s)=\frac1{2\pi i}\int_{|t|=\rho}\varrho(t,s)t^{-j-1}\,dt .
\label{iv:k119:eq:OC45.52}
\end{equation}
The equation
\(\mathcal L(u_\infty,v_\infty)^t-(u_0,v_0)^t=(\varrho,\varsigma)^t\)
has the explicit solution
\begin{equation}
u_0=-\sum_{j\ge0}\varrho_jt^j,\qquad
 u_\infty=\sum_{j<0}\varrho_jt^{j+1},\qquad
 \varphi=\varsigma-\vartheta(t,s)u_\infty,
\label{iv:k119:eq:OC45.53}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.12}\label{iv:k119:eq:ORC.32}
\endgroup
\end{equation}
\begin{equation}
v_0=-\sum_{j\ge0}\varphi_jt^j,\qquad
 v_\infty=\sum_{j<0}\varphi_jt^j.
\label{iv:k119:eq:OC45.54}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.13}\label{iv:k119:eq:ORC.33}
\endgroup
\end{equation}
The negative powers in the infinity components are holomorphic
in \(1/t\), including the \(j=-1\) constant in \(u_\infty\).
Direct substitution proves both equations and keeps the whole
off-diagonal term.

For the original many-disc cover, choose a fixed smooth partition
of unity \(\rho_k\) on its refinement. If the corrected cocycle is
\(\theta_{ij}\) and its Lie transition is \(\mathcal L_{ij}\),
the smooth cochain
\(s_i^{\rm sm}=\sum_k\rho_k\theta_{ik}\), in frame \(i\),
satisfies \(s_i^{\rm sm}-\mathcal L_{ij}s_j^{\rm sm}=\theta_{ij}\).
Its \(\bar\partial\) is a global \(\mathscr E\)-valued form.
On the two affine charts take its componentwise Cauchy primitives,
using fixed compactly supported extensions and the kernel
\((\pi(t-w))^{-1}\). Their difference on the overlap is holomorphic.
Apply \eqref{iv:k119:eq:OC45.53}--\eqref{iv:k119:eq:OC45.54} to this difference to obtain matching primitives.
Subtracting the resulting global primitive from \(s_i^{\rm sm}\)
produces holomorphic \(s_i\) with exactly the same cocycle equation.
All partitions and integration kernels are fixed in the parameter;
every resulting coefficient is holomorphic in \(s\) on the
chosen cut. This is also an explicit proof of \(H^1(\mathscr E)=0\).

Write the original and reference overlaps in the directed convention
\begin{equation}
g^X_{ij}=t_{\theta_{ij}}g^Y_{ij},\qquad
 \theta_{ij}=s_i-\mathcal L_{ij}s_j.
\label{iv:k119:eq:OC45.55}
\end{equation}
Then the full family map and inverse are
\begin{equation}
F_i=\operatorname{Exp}(-s_i),\qquad F_i^{-1}=\operatorname{Exp}(s_i),
 \qquad F_i g^X_{ij}=g^Y_{ij}F_j.
\label{iv:k119:eq:OC45.56}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.14}\label{iv:k119:eq:OCGC.4}\label{iv:k119:eq:ORC.34}
\endgroup
\end{equation}
The last identity is an equality of the whole original source
and point-line coefficients. Formulae \eqref{iv:k119:eq:OC45.29}--\eqref{iv:k119:eq:OC45.35} carry it to
every ordinary, nodal, infinity and prescribed selected-fan
chart, with reciprocal coefficients in the inverse. On a
smooth cap it is the torus exponential before its
plus-log gluing. It therefore includes the cap circle and
the complete annular reference, with the given integral reference and its full line components.

For the right-translation convention, the full frame change is
\begin{equation}
\begin{gathered}
c_{ij}=\mathcal L_{ij}^{-1}\theta_{ij}
      =\mathcal L_{ij}^{-1}s_i-s_j,\qquad
\theta_{ij}=\mathcal L_{ij}c_{ij},\\
g^Y_{ij}\operatorname{Exp}(c_{ij})
 =\operatorname{Exp}(\theta_{ij})g^Y_{ij}.
\end{gathered}
\label{iv:k119:eq:frame-bridge}
\end{equation}
Thus the right-frame difference uses the transported first
cochain \(\mathcal L_{ij}^{-1}s_i\) and the source cochain \(s_j\).
Substitution gives the same directed map and inverse in \eqref{iv:k119:eq:OC45.56}.

\paragraph{Parameter jumps and the physical endpoint.}\phantomsection\label{iv:k119:part:endpoint}
The parameter monodromy of the prescribed original period is
computed in the local coordinates and carried by
\eqref{iv:k119:eq:OC45.56}. At the original cap \(t=0\) put \(q_n=-s\). On a cut
disc write its complete period as
\begin{equation}
\gamma_{\rm ref}=\gamma_0+k h+r\alpha+d_\delta\delta,
 \qquad \gamma_0=(-\log P,\log C)/(2\pi i),
\label{iv:k119:eq:OC45.57}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.35}
\endgroup
\end{equation}
where \(h=(\log Q,8\log P)/(2\pi i)\) and \(\alpha,\delta\)
are the original source and physical circle periods.
All integers are constant on this cut in the transported
marking. A positive \(s\)-turn has \(h\mapsto h+\alpha\).
At an unselected-cap collision \(C(0,s)\) is an extending unit,
so \(\gamma_0\) returns; at a selected-cap collision it is
exactly \(-\lambda s\beta(-s,s)\), so
\(\gamma_0\mapsto\gamma_0+\delta\). Therefore the full jumps are
\begin{equation}
\begin{gathered}
 \Delta\gamma_{\rm ref}=k\alpha
       \quad\hbox{at each of the eighteen unselected-cap points},\\
 \Delta\gamma_{\rm ref}=k\alpha+\delta
       \quad\hbox{at each of the six selected-cap points}.
\end{gathered}
\label{iv:k119:eq:OC45.58}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.36}
\endgroup
\end{equation}
The analytic logarithms of \(P,\kappa,\beta\) and every other unit
have their continued values; their integer changes are
already included in the chosen \(k,r,d_\delta\) marking.
After its full based transport, each vector in \eqref{iv:k119:eq:OC45.58} is
inserted into \eqref{iv:k119:eq:OC45.42}--\eqref{iv:k119:eq:OC45.44}. It has zero \(\psi\)-coordinate.
This explicitly carries the parameter endpoint of the original
cap, including the additional physical period at the six points.

The group of differences of the local parameter comparisons
can be calculated from the same exact maps. A global section
of \eqref{iv:k119:eq:OC45.38} projects to a global section of \(\mathcal O(-1)\).
In the two charts its equation is \(u_0=t^{-1}u_\infty\);
the regular Laurent powers on the two sides have no common
nonzero term. Hence it is zero. The remaining component is a
constant physical vector. By \eqref{iv:k119:eq:OC45.36} and \eqref{iv:k119:eq:OC45.50},
\begin{equation}
0\longrightarrow\mathbb Z\delta\longrightarrow\mathbb C\delta
 \longrightarrow H^0(\mathscr A)\longrightarrow0,\qquad
 [z\delta]\longmapsto(v_M\mapsto e^{2\pi iz}v_M).
\label{iv:k119:eq:OC45.59}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCP.22}\label{iv:k119:eq:OCP.23}\label{iv:k119:eq:OCGC.5}\label{iv:k119:eq:ORC.37}
\endgroup
\end{equation}
The last arrow is onto because the integral \(H^1\) vanishes
by \eqref{iv:k119:eq:OC45.47}--\eqref{iv:k119:eq:OC45.49}. Its kernel is the primitive physical period.
The induced isomorphism is \(\mathbb C/\mathbb Z\to\mathbb C^*\),
\([z]\mapsto e^{2\pi iz}\), with local inverse
\((2\pi i)^{-1}\log c\). Two inverse branches differ by that period. Thus every ratio of the constructed global
comparisons is the indicated physical \(\mathbb C^*\) action,
including its action and inverse on every cap and fan.

For completeness, these local comparisons have an explicit
closed holomorphic choice on a thin parameter annulus.
Write \(F_\alpha=c_{\alpha\beta}F_\beta\) on parameter overlaps.
The coefficients \(c_{\alpha\beta}\) are the physical scalars
of \eqref{iv:k119:eq:OC45.59}, retaining the original endpoint substitutions.
For a partition of unity \(\rho_\beta\) put
\begin{equation}
\mathfrak a_\alpha=\sum_\beta\rho_\beta\,d\log c_{\alpha\beta},
 \qquad
 \mathfrak a_\alpha-\mathfrak a_\gamma=d\log c_{\alpha\gamma}.
\label{iv:k119:eq:OC45.60}
\end{equation}
Angular parallel transport gives a nonzero comparison with
holonomy \(c\in\mathbb C^*\). Choose a logarithm of this one
number and a smooth function \(\chi(\theta+1)=\chi(\theta)+1\)
which is constant on the endpoint collars. Multiplication by
\(\exp[-\chi(\theta)\log c]\) makes it periodic with matching
derivatives. Its extension to a thin radial annulus is the
connection equation
\begin{equation}
\partial_\rho z_\alpha
       =-\mathfrak a_\alpha(\partial_\rho)z_\alpha,\qquad
 z_\alpha(\rho,\theta)=z_\alpha(\rho_0,\theta)
       \exp\left[-\int_{\rho_0}^{\rho}
                 \mathfrak a_\alpha(\partial_r)\,dr\right].
\label{iv:k119:eq:OC45.61}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.38}
\endgroup
\end{equation}
Here the comparison is \(z_\alpha F_\alpha\).
The scalar transforms as \(z_\alpha=c_{\alpha\beta}^{-1}z_\beta\).
Along a chosen path \(s=s(\tau)\), the connection's horizontal-lift
equation is
\(d z_\alpha/d\tau=-\mathfrak a_\alpha(\dot s)z_\alpha\),
the pullback of \(dz_\alpha=-\mathfrak a_\alpha z_\alpha\) to that path.
The periodic comparison above is obtained by the angular scalar
correction and then the radial equation \eqref{iv:k119:eq:OC45.61}.
On the reference circle the angular correction contributes
\(-\chi'(\theta)\log c\) to its covariant logarithmic derivative.
The radial equation transports this periodic section with the
same scalar transition rule.
The transition rule in \eqref{iv:k119:eq:OC45.60} proves that the solutions agree. Its
antiholomorphic derivative is a single scalar form
\(\bar\partial F^{\rm sm}=\eta F^{\rm sm}\). Extend its
coefficient smoothly with compact support in the parameter
plane and set
\begin{equation}
\varpi(s)=\frac1\pi\int_{\mathbb C}
                    \frac{\eta_{\bar w}(w)}{s-w}\,dA(w).
\label{iv:k119:eq:OC45.62}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.39}
\endgroup
\end{equation}
Then \(\bar\partial\varpi=\eta\) on the smaller annulus, and
\(e^{-\varpi}F^{\rm sm}\) is a nonzero holomorphic family
comparison. This is multiplication by the physical action and has its
reciprocal inverse on every chart. All source periods, cap
integers and parameter seams remain in the comparison.

Equivalently, the endpoint can be retained directly on a cut.
Let \(F_\theta:X_\theta\to Y_\theta\) be \eqref{iv:k119:eq:OC45.56} with all
the continued periods in \eqref{iv:k119:eq:OC45.58}. Let \(E_X:X_0\to X_1\)
and \(E_Y:Y_0\to Y_1\) be the forward marked endpoints.
The constructed cap endpoint is \(F_1^{-1}E_YF_0\); its
local coefficients and reciprocal are exactly \eqref{iv:k119:eq:OC45.56},
with the integer correction \eqref{iv:k119:eq:OC45.58} at the final cut.
The prescribed reference endpoint is carried with those same
period decks. Its difference is therefore the scalar
\begin{equation}
\Omega=F_1E_XF_0^{-1}E_Y^{-1}\in\mathbb C^*_{\rm physical},
 \qquad F_1E_XF_0^{-1}=\Omega E_Y .
\label{iv:k119:eq:OC45.63}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:OCGC.6}\label{iv:k119:eq:ORC.40}
\endgroup
\end{equation}
Taking the inverse in this order gives
\(F_0E_X^{-1}F_1^{-1}=E_Y^{-1}\Omega^{-1}\).
The explicit isotopy
\(e^{\theta\log \Omega}\) extends on every original line, fan and cap.
For a smooth parallel transport \(P_Y:Y_0\to Y_1\), choose
the transport on \(X\) through \(F_\theta\). Its inverse-endpoint
return satisfies the exact conjugacy equation
\begin{equation}
F_0\bigl(E_X^{-1}F_1^{-1}P_YF_0\bigr)F_0^{-1}
           =E_Y^{-1}\Omega^{-1}P_Y .
\label{iv:k119:eq:OC45.64}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.41}
\endgroup
\end{equation}
Thus the closed-annulus construction and the cut construction
give the same original marked return, with its full endpoint.

\paragraph{The protected cap and the return.}\phantomsection\label{iv:k119:part:protected}
Fix any one of the twenty-four marked points \eqref{iv:k119:eq:OC45.3}. The
source critical fibre at the original cap is the ordinary
node \eqref{iv:k119:eq:OC45.5}, with the exact moving height \(s\) of \eqref{iv:k119:eq:OC45.7}.
This holds at the six points too: there the selected nodal
value is precisely \(t_c=s\). The two branch values in
\eqref{iv:k119:eq:OC45.13} are nonzero and distinct. Choose constants
\(0<\epsilon\ll |d|\) inside the same source-coordinate
neighbourhood, and a closed disc about \(t=d\) of radius
less than \(|d|/4\). Shrink \(|s|<\epsilon\) so that this
disc is disjoint from every source critical value and from
the selected value. Its original coordinate is \(t-d\);
its source functions are still the full functions of
\eqref{iv:k119:eq:OC45.1} with \(a=a(s)\).

On this protected disc, \(Q=(t-s)\kappa(t-s,s)\),
\(P=P(t-s,s)\), and \(C=\lambda(t-t_c(s))\beta(t-s,s)\)
are nonzero. Choose their original analytic logarithms
on this joint simply connected disc, fixed at one reference
point. The source/line flow is precisely \eqref{iv:k119:eq:OC45.21} there.
The cap-to-ordinary gluing and its inverse are
\begin{equation}
\Psi_d=\mathcal F_{\log(t-d)/(2\pi i)},\qquad
 \Psi_d^{-1}=\mathcal F_{-\log(t-d)/(2\pi i)}.
\label{iv:k119:eq:OC45.65}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.42}
\endgroup
\end{equation}
A logarithm branch changes this by the entire original
suspension \(B\). The maps therefore descend
to the compact torus quotient. Its cap period has norm
one and all its source/physical components are retained
by the displayed logarithms.

Call the resulting family \(Y\). At the original point \(t=0\), it uses the
unselected source quotient for the eighteen points,
and the prescribed selected periodic fan for the other
six points. Their charts extend over the parameter centre.
For the unselected source this is \eqref{iv:k119:eq:OC45.10}--\eqref{iv:k119:eq:OC45.11} and
\eqref{iv:k119:eq:OC45.29}--\eqref{iv:k119:eq:OC45.30}. For the selected zero the exact full
\(q=t-s\) columns \eqref{iv:k119:eq:OC45.31} have analytic nonzero
\(\kappa,P,\beta\), with \(P_*\) given in \eqref{iv:k119:eq:OC45.13}.
Each fan chart and its reciprocal unit transition hence
extend with the unchanged \(q\). At original infinity
\(a_*^3=-3/16\), so \eqref{iv:k119:eq:OC45.32} gives
\(b_0(0,0)=16/27\), a nonzero nonidentity point. The full
source/line maps \eqref{iv:k119:eq:OC45.32}--\eqref{iv:k119:eq:OC45.35} extend there as well.
Every other source critical point is simple and distinct
on this parameter disc, by the exact polynomial gcds
in \hyperref[iv:k119:part:source]{the source construction} and
the nonzero discriminant derivative.
The remaining OS45 source and Cartier-module charts
therefore extend on the same disc.

This is a smooth proper family, as follows from those
local maps. The source total space near the moving
node is \(XY=t-s\), so its coordinates \((X,Y,s)\)
exhibit a submersion to \(s\). At the selected fan the
smooth unimodular cone coordinates together with \(s\)
give the same submersion. The original infinity and
ordinary source graphs retain their smooth local
coordinates and extending analytic units. The cap at
\(d\) is the smooth torus disc before \eqref{iv:k119:eq:OC45.65}.
Choose a common strictly contracting scalar for these
compact source pieces. Their contracting fundamental
annuli are compact, and \eqref{iv:k119:eq:OC45.35} gives the primitive
rank-one period coordinates at infinity. The selected
valuation basis \eqref{iv:k119:eq:OC45.31} and a finite set of cones
modulo its two periods give a compact fundamental
set there; all remaining multipliers are bounded
nonzero units on the closed parameter disc.
The finitely many indicated compact pieces are glued
along the displayed collars and their inverses.
They give a compact Hausdorff total inverse image of
the closed parameter disc, and the local submersions
agree. This proves properness and smoothness of \(Y\) over the cap collision.

The original cap family \(X\) over the punctured parameter
disc and \(Y\) have the same degree-two class by
\eqref{iv:k119:eq:OC45.42}--\eqref{iv:k119:eq:OC45.50}. Their full comparison is \eqref{iv:k119:eq:OC45.51}--\eqref{iv:k119:eq:OC45.65};
in particular the source/physical periods of the original
cap are carried by a map and inverse. On a chosen reference parameter, \(X\) is the sphere construction
of \cref{night:P3K.10} at its retained construction scope and with the integral specialization
\cref{iv:rank_two_specialization},
transported through the source, line,
scalar, cap and selected-fan charts of \cref{night:P3K.116}. For every prescribed
fan its reference sphere is obtained by the finite
canonical word and the common-blowup/two-ruling
maps, primitive Gysin and van Kampen maps of \cref{night:P3F.35},
as used in the \hyperref[iv:k116:part:disc]{disc-extension argument} of \cref{night:P3K.116}. Thus \(Y\) has a sphere member.
Partitions of unity on these submersion charts give a global
horizontal lift. Compactness gives its complete flow and inverse
for every radial and angular path. The proper smooth disc family
therefore transports that member, with its complex orientation,
to every fibre. Radial contraction of the parameter circle gives
the isotopy from its return to the identity.

The comparison is made at the original fixed nonzero
scalar. The usual contraction domain is a punctured disc.
For a larger admitted scalar on a compact source loop,
the explicit radial path
\(\lambda_\tau=[(1-\tau)+\tau\varepsilon]\lambda_0\),
with \(0<\varepsilon<1\), remains contracting because
the entire suspension multiplier is linear in \(\lambda\).
Apply the same source, point-line and cap maps throughout
this compact interval. It joins the given loop to one
in the common disc domain above, with the same endpoint
periods and constant scalar argument. Its smooth cylinder transport
conjugates the two marked returns. This carries the
disc-filling conclusion to that original admitted scalar.

For \(Y\), the marked endpoint around the parameter disc
is its identity, because its full source, period, line,
cap and fan maps were constructed over that disc. Smooth
parallel transport of this proper submersion gives a
return isotopic to the identity. The comparison
\eqref{iv:k119:eq:OC45.63}--\eqref{iv:k119:eq:OC45.64} carries the original cap reference and
its endpoint to this disc family. The remaining
factor \(\Omega^{-1}\) has the global physical
isotopy given after \eqref{iv:k119:eq:OC45.63}. Hence each of the twenty-four
ordinary-cap collision meridians in the ordered OS45
source cover has
\begin{equation}
[\Phi]=0\quad\hbox{in }\Theta_7=\mathbb Z/28
\label{iv:k119:eq:OC45.66}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k119:eq:ORC.43}
\endgroup
\end{equation}
for the original order-one positive-norm cap, its
complete prescribed period reference and every
prescribed lattice-basis selected fan. The inverse
meridian uses the reciprocal maps and has the same
zero class.

\end{proof}

\subsection{Selected nodal returns of the doubled point line}
\begin{theorem}[The selected nodal return for the doubled point line]\hypertarget{tag-02TI}{}\label{night:P3K.111}
\StatementRecord{night:P3K.111}{proved}{02TI}{\SeriesRef{night:P3F.35}, \SeriesRef{night:P3F.41}, \SeriesRef{night:P3F.46}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.96}}

Consider the marked E6 source, doubled point section and physical line
\begin{equation}
y^2=x^3+r_{\rm src}x^2+tx+t^2,\qquad G=(0,t),\qquad
 s=\tfrac14-r_{\rm src},\qquad M_2=\mathcal O([2G]-[O]).
\label{iv:k111:eq:ASI2.1}
\end{equation}
The source step is the three chronological translations by \(-G\), hence
\(-3G\), with the original selected height \(q=t-t_c(s)\), \(t_c(0)=0\).
For \(T_G(p)=p-G\), use the Miller section
\begin{equation}
\begin{gathered}
 f_2=\frac{y-t-x/2}{x-s},\qquad
 B_{2,3}(p)=f_2(p)f_2(T_G^3p)f_2(T_Gp)^2f_2(T_G^2p)^2,\\
 B_{\rm sel}=q\,t^{-3}B_{2,3}.
 \end{gathered}
\label{iv:k111:eq:head-miller}
\end{equation}
Use the good cubic cap \((m,n)=(3,1)\), its prescribed finite line
character and complete annular reference cochain. Choose \(\lambda_0\)
in \hyperref[iv:k111:part:compactness]{the strict contraction range proved below}, choose
\(r_0^3=\lambda_0\), and a sufficiently small positive basepoint \(s_*\).
The auxiliary filling is \(\lambda=\lambda_0s^{12}\); the source return
keeps the original scalar \(\lambda_{\rm base}=(r_0s_*^4)^3\) fixed.
Traverse the positive original \(s\)-meridian with its stated source,
root, point-line and physical-circle closing maps.

The selected native star has point-coordinate matrix
\begin{equation}
P_N=\begin{pmatrix}1&-1\\-1&2\end{pmatrix},
\label{iv:k111:eq:ASI2.2}
\end{equation}
labelled \(T_{-1}\) by the explicit triangle and period morphism in \cref{iv:k111:eq:RFB.4,iv:k111:eq:RFB.5,iv:k111:eq:RFB.6,iv:k111:eq:RFB.7}.
Its completed Jin physical characteristic pair, held-quaternion
native product, and oriented sphere class are
\begin{equation}
\begin{gathered}
 (k_M,\ell_M)=(71,-4),\qquad (\mu,\nu)=(-1,72),\\
 A_M=\frac{4k_M-\ell_M}{24}=12,\qquad
 [\Phi_{\rm source}]=[12]_{28}\in\Theta_7.
 \end{gathered}
\label{iv:k111:eq:ASI2.3}
\end{equation}
Here \(k_M=\langle c_1(M)^3,[M_f]\rangle\) and
\(\ell_M=\langle p_1(TM_f)c_1(M),[M_f]\rangle\), with the original
physical line and the orientation of \cref{night:P3K.68}. The native pair is obtained by
\hyperref[iv:k111:part:sphere]{the physical-line and held-quaternion comparison}.

\end{theorem}
\begin{proof}\leavevmode\par\leavevmode\par

\paragraph{The marked source and selected height.}\phantomsection\label{iv:k111:part:source}

Use the original marked-node cover near \(w=\pm1\):
\begin{equation}
v=w^2-1,\quad D=v-2,\quad r=r_{\rm src}=(1-2v)/D^2,\quad
 (X,Y,T)=(D^2x,D^3y,D^3t).
\label{iv:k111:eq:source:1}
\end{equation}
The inverse divides by the same nonzero functions. Its exact equation,
selected zero and source parameter are
\begin{equation}
Y^2=X^3+(1-2v)X^2+DTX+T^2,\quad \mathfrak q=T-v=D^3q,
\label{iv:k111:eq:source:2}
\end{equation}
\begin{equation}
q=t-t_c(s),\quad
 t_c(s(v))=v/D^3,\quad s=v(v+4)/(4D^2),\quad s'(0)=1/4.
\label{iv:k111:eq:SI2.1}
\end{equation}
Thus each of these marked parameter discs carries one positive
original source meridian.

Put \(s_0=v+v^2/4\),
\(U=Y-T-DX/2,\ V_s=Y+T+DX/2\). The literal source identity is
\(UV_s=X^2(X-s_0)\). On its ordered source-resolution chart
\begin{equation}
U=Xz,\quad V_s=X\omega,\quad X=s_0+z\omega,\quad
 Y=X(z+\omega)/2,\quad T=X(\omega-z-D)/2.
\label{iv:k111:eq:SI2.2}
\end{equation}
Its selected node is \(z=-v/2,\omega=v/2\). Set
\(a=z+v/2,\ b=\omega-v/2\) and choose the analytic square root
\begin{equation}
R_b=\sqrt{(b+2)^2+4v},\quad R_b(0)=2,\quad K_b=b+v+2+R_b.
\label{iv:k111:eq:source:5}
\end{equation}
The full source map is
\begin{equation}
x_n=a-vb/K_b,\quad
 y_n=[bK_b-(2b+v)a]/4,\qquad x_ny_n=\mathfrak q.
\label{iv:k111:eq:SI2.3}
\end{equation}
Its inverse is the unique small solution
\begin{equation}
b=\frac{4y_n+vx_n}{2(R_b(b,v)-x_n)},\qquad
 a=x_n+vb/K_b.
\label{iv:k111:eq:SI2.4}
\end{equation}
The denominator is a unit. On a small fixed ball the first right
side has derivative of norm less than \(1/2\) in \(b\); successive
substitution gives its holomorphic inverse and the displayed
substitution verifies both compositions. The normal Jacobian is
\(\sqrt{1+v}\) with value one. This keeps the full selected height
and source parameter, including both source branches.

The Weierstrass--Tate source construction in the proof of
\cref{night:P3K.99}, with its unit-\(+1\) root at \((s,t)=(0,0)\), gives
\begin{equation}
Q=P^2R,\quad P=t u_P,\quad R-P=s u_s,\quad
 u_P(0)=2,\quad u_s(0)=1,\quad t=P u_t.
\label{iv:k111:eq:source:8}
\end{equation}
The complete discriminant comparison gives
\begin{equation}
Q=t^2qu_Q,\quad u_Q(0)=8,\quad
 q=R c_q,\quad c_q=u_P^2/u_Q,\quad c_q(0)=1/2.
\label{iv:k111:eq:SI2.5}
\end{equation}
Since \(c_q\) is a unit, \(R=0\) is exactly the selected-height divisor.

\paragraph{The point line and six Miller factors.}\phantomsection\label{iv:k111:part:miller}

Let \(T_G(p)=p-G\). The literal point-to-tensor coefficient is
\begin{equation}
f_2=\frac{y-t-x/2}{x-s},\qquad r_2=f_2^{-1}.
\label{iv:k111:eq:miller:1}
\end{equation}
The full chronological suspension on the genuine point line is
\begin{equation}
B_{2,3}(p)=f_2(p)f_2(T_G^3p)
                 f_2(T_Gp)^2f_2(T_G^2p)^2,\qquad
 B_{\rm sel}^{(2,3)}=(q/t^3)B_{2,3}.
\label{iv:k111:eq:SI2.6}
\end{equation}
Write hats for coefficients in the scaled marked chart in \hyperref[iv:k111:part:source]{the source construction}.
The source scaling gives
\begin{equation}
f_2=D^{-1}\widehat f_2,\quad
 r_2=D \widehat r_2,\quad
 B_{2,3}=D^{-6}\widehat B_{2,3}.
\label{iv:k111:eq:miller:3}
\end{equation}
Therefore \(B_{\rm sel}^{(2,3)}=\mathfrak q \widehat B_{2,3}/T^3\)
exactly. The canonical meromorphic point-section coefficients are
identified by the source isomorphism. Its balanced tensor coefficient
transforms by the factor \(D\) displayed below.

Write \(f_P(Z)=\Theta_Q(Z/P)/\Theta_Q(Z)\) and define the degree-one coefficient
\begin{equation}
\eta=a_T\,\Theta'_Q(1)\,\Theta_Q(P^2)/\Theta_Q(P)^2.
\label{iv:k111:eq:miller:4}
\end{equation}
Here \(a_T\) is the Weierstrass differential scale, with
\(a_T(0)=1\), while \(\Theta'_Q(1)(0)=-1\); hence \(\eta(0)=-1\).
In particular
\(\eta^6=a_T^6\Theta'_Q(1)^6\Theta_Q(P^2)^6/\Theta_Q(P)^{12}\).
The chord identity and telescope are
\begin{equation}
\eta=f_2(p)\frac{f_P(P^{-1}Z)}{f_P(Z)},\qquad
 f_P(Z)f_P(P^{-1}Z)=f_{P^2}(Z).
\label{iv:k111:eq:SI2.7}
\end{equation}
They give the full module arrows
\begin{equation}
V_{2,T}=Z^{-1}f_P(Z)^2r_2(p)v_2,\quad
 V_{\rm reg}=ZV_{2,T}=\eta^{-1}V_{\rm pt},\quad
 V_{\rm pt}=f_{P^2}(Z)v_2.
\label{iv:k111:eq:SI2.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.4}
\endgroup
\end{equation}
Under that source scaling, \(\eta=D^{-1}\widehat\eta\),
\(V_{\rm pt}=\widehat V_{\rm pt}\), and
\(V_{\rm reg}=D \widehat V_{\rm reg}\). This explicitly types the
point/tensor change and its inverse.

The six chronological factors in \cref{iv:k111:eq:SI2.6} telescope to
\begin{equation}
B_{2,3}=\eta^6
       \frac{f_{P^2}(Z)}{f_{P^2}(P^{-3}Z)}.
\label{iv:k111:eq:SI2.9}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.5}
\endgroup
\end{equation}
Consequently the complete source/line periods are
\begin{equation}
h:(Z,V_{2,T})\mapsto(P^2RZ,R^{-1}V_{2,T}),\quad
 B:(Z,V_{2,T})\mapsto(P^{-3}Z,\lambda q\upsilon V_{2,T}),
\label{iv:k111:eq:miller:8}
\end{equation}
\begin{equation}
\upsilon=(P/t)^3\eta^6,\quad \upsilon(0)=8,
\label{iv:k111:eq:SI2.10}
\end{equation}
or, in the point-related coefficient,
\begin{equation}
h:(V_{\rm reg},Z)\mapsto(P^2V_{\rm reg},P^2RZ),\quad
 B:(V_{\rm reg},Z)\mapsto
   (\lambda q\eta^6t^{-3}V_{\rm reg},P^{-3}Z).
\label{iv:k111:eq:SI2.11}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.6}
\endgroup
\end{equation}
All \(q=Rc_q\), \(t=Pu_t\), and \(\eta\) factors remain.

At \(s=0\), set \(A_*=y-t-x/2,\ B_*=y+t+x/2\).
Then \(A_*B_*=x^3\) and the three chronological coefficients are
\(A_*/x,-B_*/x,2t/x\). Their product is \(-2t\), hence
\(B_{2,3}=4t^2\). The selected height is now exactly \(t\);
the genuine point Hom map is \(B_{\rm sel}^{(2,3)}=4\), covering
the identity \(T_G^3=1\). In these Tate lifts \(Q=P^3\),
so the central period is
\begin{equation}
hB:(Z,V_{\rm reg})\longmapsto(Z,4\lambda V_{\rm reg}).
\label{iv:k111:eq:SI2.12}
\end{equation}
This is the full central coefficient, derived from the Miller
maps.

On the protected selected \(q\)-disc over a nonzero
\(s\)-annulus, put
\begin{equation}
Q=q\kappa,\quad \kappa=P^2/c_q,\quad
 \alpha=P^2,\quad g=P^{-3},\quad
 \eta_*=\lambda_{\rm base}\eta^6t^{-3}.
\label{iv:k111:eq:SI2.13}
\end{equation}
Their exact parameter windings are \((2,2,-3,-3)\). The full
fixed-scalar winding matrix in the source/point coefficient marking is
\begin{equation}
\begin{pmatrix}2&-3\\2&-3\end{pmatrix}.
\label{iv:k111:eq:SI2.14}
\end{equation}

\paragraph{The point/O graph and its Cartier modules.}\phantomsection\label{iv:k111:part:graph}

Write \(Q=P^2R\), \(b=P^2\) and \(e=R\).
The Tate representative of 2G is b, and \(be=Q\). In source band j put \(x=Q^j Z\), \(y=Q^{1-j}/Z\), so \(xy=P^{2} R\).
The source period is always its written arrow; changing j is accompanied
by its \(P^{2j}\) line factor below.

The closure of the graph of \([x:P^{2}]\) is the blowup of the ideal
\((x,P^{2})\), with its strict-transform equations
\begin{equation}
\begin{gathered}
 x=P^2a,\quad ay=R;\qquad P^2=xc,\quad y=Rc,\\
 P=uv,\quad x=u,\quad c=uv^2,\quad y=Ruv^2,\\
 P=uv,\quad x=u^2v,\quad c=v,\quad y=Rv.
\end{gathered}
\label{iv:k111:eq:I2P.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.15}
\label{iv:k111:eq:SI2.16}
\label{iv:k111:eq:IL.20}
\label{iv:k111:eq:IL.21}
\label{iv:k111:eq:ASI2.15}
\label{iv:k111:eq:I2P.2}
\endgroup
\end{equation}
Both project to the source by the displayed x,y,P,R and preserve
\(s=(R-P)/u_s\), \(t=Pu_t\).
In the first chart \(\partial_Ps\) is a unit with value \(-1\);
in the two resolved charts \(\partial_Rs\) is a unit with value \(+1\).
Thus the source-parameter projection is a submersion on these charts. On the common open
set \(c=a^{-1}\). The point section is \(a=1\) or \(c=1\). The first chart is
smooth with coordinates (P,a,y), \(R=ay\). The second is the product of \(xc=P^{2}\) with the R coordinate;
its two resolved charts are the last two rows of the display.

The two charts have the literal overlap \(u_2=v_1^{-1}\),
\(v_2=u_1v_1^{2}\). Their maps give the ordered P,P,R resolution of
\(xy=P^{2}R\). The projection is the composition of the graph blowup and
this explicit \(A_{1}\) resolution. These are proper morphisms over the
original parameter bidisc. The zero section has its separate source chart x near 1 (or the adjacent-period chart).
On Q nonzero their Tate points cannot coincide: equality would give
\(P^{2}=Q^k\); the valuations for \(|P|,|R|<1\) exclude
this for every integer k. Indeed \(k\le 0\) would make the right side
have modulus at least 1, and \(k\ge 1\) gives \(1=P^{2k-2}R^k\), whose modulus
is strictly less than 1. Over the parameter axes the strict point
remains in \(a=1\) or \(c=1\), with \(x=P^{2}\) small, whereas the zero section is
in x near 1. These are disjoint source neighbourhoods on the graph.

\par

The complete theta identity on a source-node neighbourhood is
\begin{equation}
b f_b(x)=(b-x)E_{b,e}(x,y),
\label{iv:k111:eq:graph:2}
\end{equation}
\begin{equation}
E_{b,e}=
 \frac{\prod_{r\ge1}(1-Q^{r-1}ex)(1-Q^{r-1}by)}
 {(1-x)\prod_{r\ge1}(1-Q^r x)(1-Q^{r-1}y)}.
\label{iv:k111:eq:I2P.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.17}
\label{iv:k111:eq:IL.23}
\endgroup
\end{equation}
This is obtained by factoring the \(r=0\) factor from
\(\Theta_Q(x/b)/\Theta_Q(x)\) and substituting \(Q=be=xy\). On the
chosen closed small node chart all factors in the displayed ratio
are units; the products converge normally and their reciprocals do
also. Its central value is 1. The Miller unit is
\(\eta=a_T \Theta'_Q(1) \Theta_Q(P^{2})/\Theta_Q(P)^{2}, \eta(0)=-1\),
with the original invariant differential \(a_T(0)=1\). This entire
function and its reciprocal remain in every following arrow.

Let \(v_{2}\) be the coefficient in the original canonical meromorphic
point-line frame. The point-to-tensor map in this band is
\begin{equation}
V_{\rm reg}=\eta^{-1}P^{-2j} f_b(x)v_2,
 \qquad v_2=\eta P^{2j}V_{\rm reg}/f_b(x).
\label{iv:k111:eq:I2P.4}
\end{equation}
This equality denotes a morphism of the specified Cartier modules.
In \cref{iv:k111:eq:I2P.1} use \(e_a=1/(a-1)\), \(e_c=1/(c-1)\) as the local meromorphic
point-divisor generators, and write \(v_{2}=e_a A=e_c C\). Direct substitution
in \cref{iv:k111:eq:I2P.3} gives the full frame arrows and their inverses:
\begin{equation}
\begin{gathered}
 V_{\rm reg}=-\eta^{-1}P^{-2j}E_{b,e}A,
 \qquad A=-\eta P^{2j}E_{b,e}^{-1}V_{\rm reg},\\
 V_{\rm reg}=\eta^{-1}P^{-2j}c^{-1}E_{b,e}C,
 \qquad C=\eta P^{2j}cE_{b,e}^{-1}V_{\rm reg}.
\end{gathered}
\label{iv:k111:eq:I2P.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.18}
\label{iv:k111:eq:IL.24}
\label{iv:k111:eq:ASI2.16}
\label{iv:k111:eq:I2P.6}
\endgroup
\end{equation}

The factor \(c^{-1}\) in \cref{iv:k111:eq:I2P.5} has its stated Cartier type
and pulls back through the two charts in \cref{iv:k111:eq:I2P.1}. On their point
neighbourhood c is a unit. On the two point charts \(e_c=-a e_a\),
so \(C=-c A\). Substituting \(C=-cA\) identifies the two rows of \cref{iv:k111:eq:I2P.5},
including the minus sign, \(\eta\) and every P power.

Near O, let x be near 1 and use its generator \(e_O=x-1\) for
the negative point divisor. The full smooth-chart theta unit \(E_O\) is
\begin{equation}
f_b(x)=\frac{x-b}{b(x-1)}E_O,
\quad E_O=
 \frac{\prod_{r\ge1}(1-Q^r x/b)(1-Q^r b/x)}
 {\prod_{r\ge1}(1-Q^r x)(1-Q^r/x)}.
\label{iv:k111:eq:graph:6}
\end{equation}
Here \(Q/b=R\), so \(E_O\) and its reciprocal extend through the whole
small parameter bidisc. With \(v_{2}=e_O C_O\) the arrow is
\begin{equation}
V_{\rm reg}=\eta^{-1}P^{-2j-2}(x-P^2)E_O C_O,
 \quad C_O=\eta P^{2j+2}(x-P^2)^{-1}E_O^{-1}V_{\rm reg}.
\label{iv:k111:eq:I2P.7}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.19}
\label{iv:k111:eq:IL.25}
\endgroup
\end{equation}
The coefficient at O contains the factor \(P^{-2}\) in addition to
the band factor \(P^{-2j}\). The point-to-tensor map is
\(r_2=f_2^{-1}\), and \cref{iv:k111:eq:I2P.4} is its telescoping theta identity
before the graph substitution. Thus the displayed Cartier maps
carry both marked divisors and this point-to-tensor coefficient.

\paragraph{Period maps on the point/O graph.}\phantomsection\label{iv:k111:part:graph-periods}

For the source period H, set \(j'=j-1\) after applying
\((Z,V_{\rm reg})\longmapsto (QZ,P^{2}V_{\rm reg})\). Then x,y and each coefficient \(A,C,C_O\)
in \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7} are literally unchanged. This proves the full module
square on both source-node charts and on O.

Here \(q=t-t_c(s)=R c_q\) is the selected height,
\(R-P=s u_s\) and \(t=P u_t\). For the suspension B, write
\begin{equation}
d_B=\lambda_0s^{12}q\eta^6t^{-3},\quad
 (Z,V_{\rm reg})\longmapsto(P^{-3}Z,d_B V_{\rm reg}).
\label{iv:k111:eq:I2P.8}
\end{equation}
For target band \(j'\), its full source coordinate is
\(x'=Q^{j'-j}P^{-3}x\). The meromorphic point coefficient transforms by
\begin{equation}
v_2'=d_B P^{2(j'-j)}\frac{f_b(x)}{f_b(x')}v_2.
\label{iv:k111:eq:I2P.9}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.20}
\endgroup
\end{equation}
The inverse has the reciprocal coefficient evaluated at the inverse source point. \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7}, on source and target, give
its local module coefficients by substitution in both theta units
and both marked-section generators. At \(j'=j\) this is exactly
the six-factor chronological Hom of \hyperref[iv:k111:part:miller]{the Miller construction}: the original f2 theta identity
telescopes through all three source translations. For general j\textquotesingle{}
the equality \(f_b(Q^r z)=b^r f_b(z)\) supplies precisely the displayed
\(P^{2(j'-j)}\).

The graph comparison is used on the localized exterior and the
thirty-six lower-source charts. Their cone inequalities and maps
are proved in \hyperref[iv:k111:part:exterior-modules]{the exterior construction}.
The compact toric filling and its tangent bundle are defined by
the endpoint fans. The full period maps above act on every translated
graph chart in the exterior and lower-source comparison domains.

\paragraph{The two marked source branches.}\phantomsection\label{iv:k111:part:reflection}

The original unit-\(+1\) Tate source has
\(Z_T=Z_w\) near \(w=-1\) and \(Z_T=Z_w^{-1}\) near \(w=+1\).
The full theta inversion gives the point-line arrow
\begin{equation}
(Z,V_{\rm pt})\mapsto(Z^{-1},P^2V_{\rm pt}).
\label{iv:k111:eq:reflection:1}
\end{equation}
The target point representative is \(P^{-1}\); its source
period is \((Q,P^{-2})\). Composing gives
\begin{equation}
(Z,V_{\rm pt})\mapsto(Q/Z,V_{\rm pt}).
\label{iv:k111:eq:SI2.21}
\end{equation}
This is the literal reflected-fan character substitution, with both
point-module maps in \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7,iv:k111:eq:I2P.9}. The Weierstrass differential
changes sign with \(Z\)-inversion; the corresponding sign in
\(\Theta(P^{-2})/\Theta(P^{-1})^2\) leaves the full \(\eta\)
unchanged. The source/cap family itself is the original one.

\paragraph{The good cubic cap and annular map.}\phantomsection\label{iv:k111:part:cap}

Use \(q_\infty=z^3\) and the literal original-source arrow
\begin{equation}
t=z^{-3},\quad x=z^{-2}X,\quad y=z^{-3}Y,\qquad
 Y^2=X^3+r z^2X^2+zX+1 .
\label{iv:k111:eq:SI2.22}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.25}
\endgroup
\end{equation}
The deck is \(D_3(z,X,Y)=(\zeta_3z,\zeta_3^{-4}X,Y)\).
The marked sections are \(G'=(0,1)\) and
\(2G'=(s z^2,-1-(s/2)z^3)\). The root source is a smooth proper
elliptic family near \(s=z=0\).
All six Miller factors give
\begin{equation}
f_2=z^{-1}f'_2,\quad
 B_{2,3}=z^{-6}B'_{2,3},\quad
 B'_{\rm sel}=h_\infty B'_{2,3},\quad
 h_\infty=1-t_c(s)z^3 .
\label{iv:k111:eq:SI2.23}
\end{equation}
On \(z=0\), the three factors are
\((Y-1)/X,-(Y+1)/X,2/X\), of product \(-2\).
On \(s=0\), the selected height has \(t_c(0)=0\), so the complete
central Hom is \(B'_{\rm sel}=4\), on both parameter axes.

The point-line correction on the quotient
graph of weights \((w,z)=(2,1)\) is
\begin{equation}
\beta^*\mathcal O(2G'-O)=\pi^*M_2+E_P-E_O .
\label{iv:k111:eq:SI2.24}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.26}
\endgroup
\end{equation}
The quotient rays are \((2/3,1/3),(1/3,2/3)\); the correction is
the literal minimum \(\min(v_w,2v_z)\), with its monomial generator
at both marked sections. These are the \hyperref[iv:k107:part:good-root]{quotient Cartier maps} of \cref{night:P3K.107},
with \(l=n=1\) and the selected height \(q=t-t_c(s)\).

Let \(R_0'\) be the unique small division \(3R_0'=3G'\). Its formal
coordinate is obtained from
\begin{equation}
\tau(3G')=z^2
 \frac{-2s(2+sz^3)}{8+6sz^3+(s^2-s^3)z^6};
\quad
 \tau(R_0')=s z^2\ell_R,\quad \ell_R(0,0)=-1/6.
\label{iv:k111:eq:SI2.25}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.27}
\endgroup
\end{equation}
It and its inverse preserve the refinement ideals
\((w,z),(w,z^2),(z,w^2)\). Their canonical divisor sections carry
the complete correction in \cref{iv:k111:eq:SI2.24}.
For \(P'=2G'\), the normalized chord is
\begin{equation}
F=\frac{\tau(R_0')\ell_{P',R_0'}}{X-X_{P'+R_0'}} .
\label{iv:k111:eq:SI2.26}
\end{equation}
Writing \(X_{R_0'}=A/\tau^2,Y_{R_0'}=-A/\tau^3\), its numerator is
\begin{equation}
\tau(Y-Y_{P'})+
 \frac{A+\tau^3Y_{P'}}{A-\tau^2X_{P'}}(X-X_{P'}),
\label{iv:k111:eq:cap:6}
\end{equation}
whose denominator is a unit and whose exact Hom value is one at
\(\tau=0\). The horizontal divisor and the zero vertical orders
extend this Hom and its inverse jointly across both parameter axes.
The chord and \(\tau\) deck weights cancel, so \(F\) commutes with
\(D_3\).

Set \(\beta=B'_{\rm sel}/F^3\), with the full chronological product
understood. This is a nonzero base function of central value four.
Its prescribed invariant analytic cube root gives
\begin{equation}
\widetilde F=\beta^{1/3}F,\quad
 A_0=\zeta_3^d\widetilde F D_3,\quad
 A_\lambda=r_\lambda A_0,\quad
 B_\lambda=\lambda B'_{\rm sel},\quad r_\lambda^3=\lambda.
\label{iv:k111:eq:SI2.27}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.28}
\endgroup
\end{equation}
Thus \(A_\lambda^3=B_\lambda\) and they commute, including
the full finite character and both point corrections.

On each original infinity sector let
\(\ell_\alpha=\log_\alpha q_\infty/(2\pi i)\),
\(z_\alpha=e^{2\pi i\ell_\alpha/3}\). The full original annular map is
\begin{equation}
\Phi_\alpha=
 \operatorname{Exp}\{\ell_\alpha\operatorname{Log}_\alpha\widetilde F+
 \ell_\alpha(\log r_\lambda/(2\pi i)+d/3)\delta+h_\alpha\}\,I_{z_\alpha}.
\label{iv:k111:eq:SI2.28}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.29}
\endgroup
\end{equation}
Here \(I_{z_\alpha}\) includes \cref{iv:k111:eq:SI2.24}. The \hyperref[iv:k107:part:annulus]{annular sector construction} of \cref{night:P3K.107}, with the displayed \(t_c(s)\) and \(M_{2}\) modules substituted,
gives
\(\Phi_\beta=A_\lambda^{j_0}B_\lambda^{j_{\alpha\beta}}\Phi_\alpha\)
and \(\Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha\).
The reference-zero Cauchy operators use fixed annular contours;
the cochain contains the full source period and line lattice.
Its inverse reverses the sector, root and Lie arrows. Changing from
the distant selected node changes the normalized root by the invariant cube root of
\((1-t_c(s)z^3)/(1-t_{\rm distant}(s)z^3)\).
The annular map uses this unit and the same integer reference cochain.

\paragraph{The period parents and their character maps.}\phantomsection\label{iv:k111:part:parents}

Choose
\begin{equation}
\lambda=\lambda_0s^{12},\qquad r_\lambda=r_0s^4,
 \qquad r_0^3=\lambda_0.
\label{iv:k111:eq:SI2.29}
\end{equation}
The quantitative range for \(\lambda_0\) is proved in
\hyperref[iv:k111:part:compactness]{the compactness argument}.
Use the preceding source, point/O modules, finite character and annular map.
Use \(Q=P^{2}R\), \(R-P=s u_s\), \(t=P u_t\), \(q=R c_q\), \(p=R/P\) and

\begin{equation}
\begin{gathered}
c_{12}=\lambda_0 c_q \eta^{6}/(u_s^{12} u_t^{3}),\qquad c_{12}(0)=4\lambda_0, \\
f_{0}=(p-1)^{12} c_{12}.
\end{gathered}
\label{iv:k111:eq:SI2.38}
\end{equation}

\par

The genuine point coefficient has \(V_{\rm reg}=\eta^{-1} V_{\rm pt}\). In the
ordered genuine characters \((V_{\rm reg},Z)\), the original periods are

\begin{equation}
\begin{gathered}
K=hB=(P^{12} p f_{0} V_{\rm reg},pZ), \\
J=h=(P^{2} V_{\rm reg},P^{3}pZ).
\end{gathered}
\label{iv:k111:eq:SI2.39}
\end{equation}

Set \((X_c,Z_c)=(V_{\rm reg}/Z,Z)\), \(L_c=K^{2}J\) and \(T_c=KJ\). Their exact maps are

\begin{equation}
\begin{gathered}
L_c:(X_c,Z_c)\longmapsto (P^{23} p^{-1} f_{0}^{2} X_c,P^{3}p^{3} Z_c), \\
T_c:(X_c,Z_c)\longmapsto (P^{11} p^{-1} f_{0} X_c,P^{3}p^{2} Z_c).
\end{gathered}
\label{iv:k111:eq:SI2.40}
\end{equation}

The inverse character is \(V_{\rm reg}=X_c Z_c\). The inverse period words
are \(K=L_c T_c^{-1}\) and \(J=T_c^{2} L_c^{-1}\). Both matrices have determinant 1.
Every entire coefficient is fixed by both period actions, so
the displayed compositions commute exactly, including their
units. The generic period matrix is \(\begin{pmatrix}23&11\\3&3\end{pmatrix}\), with
original area 36.

\par

At zero use \((X_{0},Y_{0})=(V_{\rm reg}^{-1},Z)\), \(L_{0}=K^{-1}J\) and \(T_{0}=K^{-1}J^{2}\).
The exact maps are

\begin{equation}
\begin{gathered}
L_{0}:(X_{0},Y_{0})\longmapsto (P^{10} p f_{0} X_{0},P^{3}Y_{0}), \\
T_{0}:(X_{0},Y_{0})\longmapsto (P^{8} p f_{0} X_{0},P^{6} pY_{0}).
\end{gathered}
\label{iv:k111:eq:SI2.41}
\end{equation}

The common character and period matrices are

\begin{equation}
\begin{gathered}
A_{c0}=\begin{pmatrix}-1&-1\\0&1\end{pmatrix}, C_{c0}=\begin{pmatrix}-5&-3\\3&2\end{pmatrix}.
\end{gathered}
\label{iv:k111:eq:parents:6}
\end{equation}

They act by \((X_c,Z_c)=((X_{0}Y_{0})^{-1},Y_{0})\), \(L_c=L_{0}^{-5} T_{0}^{3}\) and
\(T_c=L_{0}^{-3} T_{0}^{2}\). Their exact inverse maps are
\((X_{0},Y_{0})=((X_cZ_c)^{-1},Z_c)\), \(L_{0}=L_c^{-2} T_c^{3}\), \(T_{0}=L_c^{-3} T_c^{5}\).
Both matrices have determinant \(-1\). Direct composition of the
full functions in these displayed arrows gives \eqref{iv:k111:eq:SI2.40}.

At one use \((X_{1},Y_{1})=(Z^{-1},V_{\rm reg}/Z)\), \(L_{1}=J^{-1}\) and \(T_{1}=K\).
Writing \(v=p-1\), the entire period functions are

\begin{equation}
\begin{gathered}
L_{1}:(X_{1},Y_{1})\longmapsto (P^{3}p X_{1},PpY_{1}), \\
T_{1}:(X_{1},Y_{1})\longmapsto (p^{-1} X_{1},P^{12} v^{12} c_{12} Y_{1}).
\end{gathered}
\label{iv:k111:eq:SI2.46}
\end{equation}

The exact common matrices are

\begin{equation}
\begin{gathered}
A_{c1}=\begin{pmatrix}0&1\\-1&0\end{pmatrix}, C_{c1}=\begin{pmatrix}-1&-1\\2&1\end{pmatrix}.
\end{gathered}
\label{iv:k111:eq:parents:8}
\end{equation}

Thus \((X_c,Z_c)=(Y_{1},X_{1}^{-1})\), \(L_c=L_{1}^{-1} T_{1}^{2}\), \(T_c=L_{1}^{-1}T_{1}\).
Their inverses are \((X_{1},Y_{1})=(Z_c^{-1},X_c)\), \(L_{1}=L_c T_c^{-2}\),
\(T_{1}=L_c T_c^{-1}\). Both matrices have determinant 1. Substitution
of \(f_{0}=v^{12} c_{12}\) gives exactly the two full \eqref{iv:k111:eq:SI2.40} maps.
The generic matrix identities are

\begin{equation}
\begin{gathered}
A_{c0} \begin{pmatrix}10&8\\3&6\end{pmatrix} C_{c0} \\
= A_{c1} \begin{pmatrix}3&0\\1&12\end{pmatrix} C_{c1} \\
= \begin{pmatrix}23&11\\3&3\end{pmatrix}.
\end{gathered}
\label{iv:k111:eq:parents:9}
\end{equation}

\par

At infinity the characters already equal \((X_c,Z_c)\). The height is \(R=pP\), \(u=p^{-1}\) and \(f_{\rm infinity}=p^{-12} f_{0}\). Consequently

\begin{equation}
\begin{gathered}
R^{23} f_{\rm infinity}^{2}=P^{23} p^{-1} f_{0}^{2}, \\
R^{11} f_{\rm infinity}=P^{11} p^{-1} f_{0}, \\
R^{3}=P^{3}p^{3}, R^{3}u=P^{3}p^{2}.
\end{gathered}
\label{iv:k111:eq:parents:10}
\end{equation}

These are exact full analytic equalities and the literal
arrows of \cref{iv:k111:eq:SI2.47}. For the translate \(L_c^i T_c^j\), the full unit
vectors in character order \((X_c,Z_c,P)\) are

\begin{equation}
\begin{gathered}
u_p(i,j)=(-i-j,3i+2j,0), \\
u_f(i,j)=(2i+j,0,0).
\end{gathered}
\label{iv:k111:eq:parents:11}
\end{equation}

Their original valuation shift is \(((23i+11j)h,(3i+3j)h,0)\).
At zero p remains the second original parameter, so its full
orders remain coordinate orders. At one the exact substitution
\(f_{0}=v^{12} c_{12}\) adds \(12(2i+j)\) to the first character\textquotesingle s v order.
At infinity use both \(P=Ru\) and \(f_{0}=u^{-12} f_{\rm infinity}\). All inverse
arrows use the same full functions and opposite word. These
identities fix every period, source and unit map used by the
common toric overlay.

\paragraph{The endpoint lattices and source volume.}\phantomsection\label{iv:k111:part:parent-lattices}

At the zero endpoint, \(f_0\) is a unit near \(p=0\). For \(r=\operatorname{ord}P\),
\(z=\operatorname{ord}p\), the full matrix and determinant are
\begin{equation}
M_0=\begin{pmatrix}10r+z&8r+z\\3r&6r+z\end{pmatrix},\qquad
 \det M_0=36r^2+13rz+z^2.
\label{iv:k111:eq:SI2.42}
\end{equation}
The exact inspection map \(S=\left(\begin{smallmatrix}3&-3\\0&2\end{smallmatrix}\right)\)
identifies the original lattice with its index-six image lattice.
It gives
\begin{equation}
SM_0=\begin{pmatrix}21r+3z&6r\\6r&12r+2z\end{pmatrix}.
\label{iv:k111:eq:SI2.43}
\end{equation}
The whole periodic support is the negative-square interpolation of
this symmetric integral form on that specified lattice. Its transverse
jumps are \(6r,15r+3z,6r+2z\). Pulling the exact dual cell back gives
\begin{equation}
(0,0),\ (-5r-z,0),\ (-10r-z,-3r),\
 (-13r-2z,-6r-z),\ (-8r-z,-6r-z),\ (-3r-z,-3r-z).
\label{iv:k111:eq:SI2.44}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.13}
\endgroup
\end{equation}
This polygon spans two Tate source bands, separated by
\(y+3r+z=0\). Their maps are
\begin{equation}
(x_1,y_1)=(QZ,Z^{-1}),\qquad
 (x_2,y_2)=(Q^2Z,Q^{-1}Z^{-1}),
\label{iv:k111:eq:SI2.45}
\end{equation}
with \(Q=P^3p\); all exponents are nonnegative in their respective
half-polygons. The coefficient arrow is given in \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7,iv:k111:eq:I2P.9} with the band index. The endpoint fan below subdivides this periodic parent along these source cuts.

At one put \(v_1=p-1,\ X_1=Z^{-1},Y_1=V_{\rm reg}/Z\).
Its period maps are \eqref{iv:k111:eq:SI2.46}. 
Their matrix is
\(\left(\begin{smallmatrix}3r&0\\r&12r+12z\end{smallmatrix}\right)\),
determinant \(36r^2+36rz\), with \(z=\operatorname{ord}v_1\).
These are the periods with their source and line \(p\)-factors.

At infinity use \(u=P/R\) and
\begin{equation}
f_\infty=(1-u)^{12}c_{12}(Ru,R),\qquad f_0=u^{-12}f_\infty.
\label{iv:k111:eq:parent-lattices:5}
\end{equation}
The same common words are
\begin{equation}
L=(R^{23}f_\infty^2X_c,R^3Z_c),\quad
 T=(R^{11}f_\infty X_c,R^3uZ_c).
\label{iv:k111:eq:SI2.47}
\end{equation}
Their matrix is
\(\left(\begin{smallmatrix}23r&11r\\3r&3r+z\end{smallmatrix}\right)\),
determinant \(36r^2+23rz\). The substitution \(P=Ru,p=u^{-1}\),
all reciprocal point generators and the selected-height factor remain
in this equality.

The original four-form, in the zero characters, is
\begin{equation}
\Omega=(2J_{ts}/a_T)\,P\,dP\wedge dp\wedge
                        d\log X_0\wedge d\log Y_0.
\label{iv:k111:eq:SI2.48}
\end{equation}
Here \(J_{ts}=\det\partial(t,s)/\partial(P,R)\), with \(J_{ts}(0)=1/2\),
and \(a_T(0)=1\). Its full unit and exceptional \(P\) factor occur in this form. Thus a primitive zero-end ray of base heights \((r,z)\)
has canonical order \(2r+z-1\); each ordered cone carries the sign
of its coordinate Jacobian.

\paragraph{The logarithmic cut and compactness.}\phantomsection\label{iv:k111:part:compactness}

The base maps are
\begin{equation}
(P,R)=(P,pP),\quad(P,(1+v)P),\quad(Ru,R).
\label{iv:k111:eq:ASI2.7}
\end{equation}
Their inverses on the overlap are \(p=R/P,v=R/P-1,u=P/R\).
The functions \(s,t,q\) are given in \hyperref[iv:k111:part:source]{the source construction}.

Here is an analytic compactness check with those full coefficients.
In the balanced tensor coefficient \(V_{2,T}=V_{\rm reg}/Z\),
the real logarithmic period columns in the order
\((\log|Z|,\log|V_{2,T}|)\) are
\begin{equation}
\begin{gathered}
 \binom{-2A-C}{C},\qquad\binom{3A}{-D_B},\\
 A=-\log|P|,\quad C=-\log|R|,\quad
 D_B=-\log|\lambda q\upsilon|,\quad \upsilon=(P/t)^3\eta^6 .
 \end{gathered}
\label{iv:k111:eq:ASI2.8}
\end{equation}
Their determinant is
\begin{equation}
(2A+C)D_B-3AC .
\label{iv:k111:eq:ASI2.9}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.30}
\endgroup
\end{equation}
The full units in \(\upsilon,c_q,u_s\), and their reciprocals,
are bounded on one smaller closed original bidisc. The exact
equation \(R-P=su_s\) gives
\begin{equation}
D_B\geq12\min(A,C)+C+C_*
\label{iv:k111:eq:ASI2.10}
\end{equation}
after choosing the stated strict contraction range for
\(\lambda_0\) and then shrinking the bidisc; \(C_*>0\) is
fixed. Specifically a sufficient choice of
\(-\log|\lambda_0|\) is larger than the supremum of
\(\log|c_q\upsilon|-12\log|u_s|+12\log2\), plus \(C_*\).
Consequently \cref{iv:k111:eq:ASI2.9} is bounded below by
\begin{equation}
\begin{cases}
 23AC+13C^2+C_*(2A+C),&A\geq C,\\
 24A^2+11AC+C^2+C_*(2A+C),&A\leq C.
 \end{cases}
\label{iv:k111:eq:ASI2.11}
\end{equation}
The exact inverse matrix therefore gives the marked real period
coefficients. Their values in \([0,1]^2\), together with the
compact angular variables, give a fundamental cut.

For completeness the finite-support comparison is explicit.
In the three endpoint lattices, the valuation period matrices are
\begin{equation}
M_0(r,z)=
 \begin{pmatrix}10r+z&8r+z\\3r&6r+z\end{pmatrix},\quad
 M_1(r,z)=
 \begin{pmatrix}3r&0\\r&12r+12z\end{pmatrix},\quad
 M_\infty(r,z)=
 \begin{pmatrix}23r&11r\\3r&3r+z\end{pmatrix}.
\label{iv:k111:eq:ASI2.12}
\end{equation}
The zero support is the polygon \eqref{iv:k111:eq:SI2.44};
the one support is the parallelogram generated by the two columns
of \(M_1\), and the infinity support is
\begin{equation}
(0,0),(-12r,0),(-23r,-3r),(-23r,-3r-z),
                         (-11r,-3r-z),(0,-z).
\label{iv:k111:eq:ASI2.14}
\end{equation}
The matrices and polygons retain their original lattices; the
index-six and index-thirty-three inspection maps used to derive
them are inverted only on their stated image lattices.
Direct multiplication by \(M_0^{-1}\), respectively
\(M_\infty^{-1}\), puts every polygon vertex in \([-2,2]^2\).
For example the nonintegral zero coordinates have numerators
\(-30r^2-11rz-z^2,\ 15r^2+3rz,\ -21r^2-10rz-z^2,\ 6r^2+2rz\)
over \(36r^2+13rz+z^2\). At infinity they have numerators
\(-36r-12z,\ 36r,\ -23z,\ 11z\) over \(36r+23z\).
The asserted inequalities follow coefficient by coefficient
after multiplication by these positive denominators. The one
parallelogram has period coordinates exactly \([0,1]^2\).
Their period translates tile the stated native support, with the
full unit arrows of the parent construction. Thus a
fixed finite set of translates, for example indices in
\([-2,3]^2\), covers the cut in valuation coordinates.

The full logarithms perturb those cuts through the exact matrix
in \cref{iv:k111:eq:ASI2.8}. On each endpoint domain, the inverse of \cref{iv:k111:eq:ASI2.12} is
uniformly bounded by a constant times the reciprocal of the
smaller nonzero original log-radius. Shrinking that
radius bounds the product of this inverse with the complete
unit-log perturbation by \(1/2\). The inverse
\((I+M^{-1}\Delta)^{-1}=\sum_{k\geq0}(-M^{-1}\Delta)^k\)
then gives the norm-coordinate comparison. Hence only
a fixed finite enlargement of those period translates meets
the exact cut. All their coordinate moduli lie in closed
polydiscs of the finitely many proper parent charts.
On the one lower rank-one face the remaining source period is
the full \(L:(X,Y)\mapsto(P^3pX,PpY)\); its source multiplier
is a strict contraction. On the infinity lower rank-one face
the remaining period is the full \(L:(X,Z)\mapsto
(R^{23}f_\infty^2X,R^3Z)\), again with a strict source
contraction. The contractions respect the chain labels and source/line factors.
They prove local finiteness on
these faces and give their completed source cycles.
Away from them the inverse real period matrix proves local
finiteness directly. The separated parent charts, their
proper subdivisions and these locally finite quotient maps
therefore give a Hausdorff compact cut.

Choose a closed original \(t\)-disc \(U\) containing \(0\)
and \(t_c(s)\), and excluding the other simple singular value
and the infinity cap. Its boundary misses all source
critical values for the closed small source-parameter disc.
It contains every horizontal point/O section chart. Round
its two base corners in the monomial coordinates
with an invariant radial function. The compact resulting
collision piece is denoted \(W_c\).

\paragraph{The common fan.}\phantomsection\label{iv:k111:part:common-fan}

Use \((X_c,Z_c,P)=(V_{\rm reg}/Z,Z,P)\).  Its full periods are
\begin{equation}
L_c=(P^{23}p^{-1}f_0^2X_c,P^3p^3Z_c,P),\qquad
 T_c=(P^{11}p^{-1}f_0X_c,P^3p^2Z_c,P).
\label{iv:k111:eq:common-fan:1}
\end{equation}
For a word \((i,j)\), put \(A=23i+11j\), \(B=3i+3j\),
\(u=2i+j\).  The valuation shift is \((Ah,Bh,0)\); the full p and
\(f_0\) columns are \((-i-j,3i+2j,0)^t\) and \((u,0,0)^t\).
In this lattice the three original height-one cells are
\begin{equation}
\begin{split}
H&=((0,0),(-12,0),(-23,-3),(-11,-3)),\\
H_0&=((0,0),(5,0),(13,-3),(19,-6),(14,-6),(6,-3)),\\
H_1&=((0,0),(1,-3),(13,-3),(12,0)).
\end{split}
\label{iv:k111:eq:common-fan:2}
\end{equation}
They have area thirty-six.  The second and third are the literal images of
the zero hexagon in \cref{iv:k111:eq:SI2.44} and the one parallelogram with period columns
\((3,1)^t,(0,12)^t\) in \cref{iv:k111:eq:SI2.46} under
\((X_c,Z_c)=(1/(X_0Y_0),Y_0)\) and
\((X_c,Z_c)=(Y_1,1/X_1)\), respectively.

Intersect all translates of \(H_0,H_1\) meeting H.  The two coordinates of
\(M^{-1}(x,y)\), with
\(M=\left(\begin{smallmatrix}23&11\\3&3\end{smallmatrix}\right)\),
give exact finite translate bounds
by their vertex extrema.  Rational half-plane clipping gives six polygons
of disjoint interiors and total area thirty-six.  Insert their vertices and
all period copies in every incident edge, and use ordered ears.  The eight
initial simplicial cones are then regularized by integral nonzero quotient
representatives in their half-open parallelepipeds.  Every primitive ray is
inserted in its entire incident star and every period copy in H.  Each
positive barycentric coefficient is strictly less than one, so the
determinant decreases on every affected cone.  The resulting subdivision has 959
stellar orbits and 1,926 regular cones, of maximum primitive height nineteen.
Its exact area is thirty-six.  Its complete boundary edge sets agree under
\begin{equation}
(a,b,h)\mapsto(a+11h,b+3h,h),\qquad
(a,b,h)\mapsto(a+12h,b,h),
\label{iv:k111:eq:common-fan:3}
\end{equation}
with the full \(T_c\) and \(L_cT_c^{-1}\) coefficients above.

Each child cone \(\tau\subset\sigma\) has the affine parent map
\begin{equation}
\mathbb C[\sigma^\vee\cap M]\longrightarrow
 \mathbb C[\tau^\vee\cap M],\qquad\chi^m\longmapsto\chi^m.
\label{iv:k111:eq:common-fan:4}
\end{equation}
All exponents are integral and nonnegative.  Equal character sums preserve
every binomial relation; character localization gives the inverse on the
original dense torus.  The translating word contributes the displayed p and \(f_0\) powers;
the opposite word gives the inverse.  The complete subdivision covers each
parent support, so the valuative criterion gives its proper toric map.
These are maps to the original convex periodic cell models given by the
\hyperref[iv:k111:part:parents]{the full period maps} and the raw supports in \cref{iv:k111:eq:ASI2.12,iv:k111:eq:SI2.44,iv:k111:eq:ASI2.14}.

\paragraph{The endpoint fans.}\phantomsection\label{iv:k111:part:end-fans}

At zero the full native-to-common arrow is
\begin{equation}
X_c=P^Ap^{-i-j}f_0^u/(X_0Y_0),\qquad
 Z_c=P^Bp^{3i+2j}Y_0,
\label{iv:k111:eq:end-fans:1}
\end{equation}
with inverse
\begin{equation}
X_0=P^{A+B}p^{2i+j}f_0^u/(X_cZ_c),\qquad
 Y_0=P^{-B}p^{-(3i+2j)}Z_c.
\label{iv:k111:eq:end-fans:2}
\end{equation}
Join the complete native upper fan to the original lower rays
\(A,B_1,B_2,B_3\) of \cref{iv:k111:eq:NS.3}.  Join A to every upper cone.  On the four
remaining upper boundary sides, given in order by
\(3x-5y+15r=0\), \(x-y+7r=0\), \(y+6r=0\) and
\(3x-5y-6r=0\), join each complete interval to \((A,B_1)\) on the
first two and to \((A,B_3)\) on the last two.  Add
\((A,B_1,U_3,B_2)\) and \((A,B_3,U_3,B_2)\), with
\(U_3=(-13,-6,1,0)\).  These are the cones over the facets of the
convex raw slice not containing A.  Resolve every singular quotient
in the original lattice.  Subdivide every edge crossing
\(y+3r+z=0\) by its ordinary two-coordinate blowup, always in the current
whole fan.  The 8,394 source-cut stars give 48,700 regular cones.  Completing
all period ray orbits by ordinary face blowups takes 138 additional stars;
the complete period-facet comparison then has no unmatched triangle.
There are 54,121 final regular four-cones.  Their generic boundary is
exactly the 1,926-cone common fan, and their two original lower facets
remain.  All 302 paired period facets carry the complete maps
\begin{equation}
L_0=(P^{10}pf_0X_0,P^3Y_0,P,p),\qquad
T_0=(P^8pf_0X_0,P^6pY_0,P,p),
\label{iv:k111:eq:end-fans:3}
\end{equation}
their composite \(L_0T_0^{-1}\), and all full reciprocals.
Each cone retains one source band, with both nonnegative rows
\(y+3jr+jz\), \(-y+3(1-j)r+(1-j)z\).  Their sum is \(3r+z\).
The exact whole slice volume is \(29/2\).

At one the complete arrow is
\begin{equation}
X_c=P^Av^{12u}p^{-i-j}c_{12}^uY_1,\qquad
 Z_c=P^Bp^{3i+2j}/X_1,
\label{iv:k111:eq:end-fans:4}
\end{equation}
with inverse obtained by the displayed reciprocal factors.  The native
top-edge chain is exactly
\(U(0,1),U(1,1)\), where
\(U(a,b)=(3a,a+12b,b,0)\).  Join every upper cone to \(E_0\), and this
edge to every \(E_l,E_{l+1}\), \(0\leq l<12\).  Resolving all twelve
determinant-three lower cones gives 2,022 regular four-cones.  Every full
L and T facet and both p and \(c_{12}\) columns agree with their
reciprocals.  The complete boundary has 1,926 generic facets and twenty-five
period pairs; all other facets are paired internally.  Its source rows are \(3r-x,x\), with the full p coefficient in \(pP^3/X_1\),
and its whole slice volume is eighteen.

At infinity use the literal map
\begin{equation}
(X_c,Z_c,P,p)=(X,Z,Ru,u^{-1}),\qquad f_0=u^{-12}f_\infty.
\label{iv:k111:eq:end-fans:5}
\end{equation}
Join the upper cones to \(A_0\), and the twelve intervals on each of the
two specified lower boundary edges of \cref{iv:k111:eq:ASI2.14} to \(A_0,A_1\).
The full period arrows are
\begin{equation}
L_\infty=(R^{23}f_\infty^2X,R^3Z),\qquad
T_\infty=(R^{11}f_\infty X,R^3uZ),
\label{iv:k111:eq:end-fans:6}
\end{equation}
and their complete composite and inverse arrows.  The raw determinants
are one and eleven.  The 120 complete quotient stars give 2,381 regular
four-cones, of whole slice volume \(95/6\).  Every original L, T and L/T
facet is paired, with the full \(f_\infty\) factor and inverse; there are
twenty-five period pairs.  Both source rows \(y+3r+2z,-y\) are
nonnegative, and their sum is \(3r+2z\).

All additional corner rays in these constructions have both base heights
positive.  At zero the entire P-invertible subfan is the two original lower
triangles; at one it is exactly the twelve-edge chain on
\(E_0,\ldots,E_{12}\); at infinity the R-invertible subfan is exactly
\(\langle A_0,A_1\rangle\).  The identity-character maps therefore induce
literal isomorphisms on these localized coordinate rings, with the same
full period functions.  Since \(t=Pu_t\), \(s=P(p-1)/u_s\), and at
infinity \(t=Ru\,u_t\), \(s=R(1-u)/u_s\), every added divisor maps to
the original collision \((s,t)=(0,0)\).  Thus the model has the
same original punctured source family and outer character maps.

\paragraph{The exterior graph and torus action.}\phantomsection\label{iv:k111:part:exterior-modules}

The common-band source and point arrow is
\begin{equation}
x=pP^3Z_c,\quad y=Z_c^{-1},\quad xy=P^2R,
\qquad v_2=\eta P^2X_cZ_c/f_{P^2}(x).
\label{iv:k111:eq:exterior-modules:1}
\end{equation}
All full endpoint substitutions above are used in this equation.  The
other source band has the full formula
\(x=Q^jZ_c\), \(y=Q^{1-j}/Z_c\),
\(v_2=\eta P^{2j}X_cZ_c/f_{P^2}(x)\); its integer j and all
owner period coefficients remain in the following maps.  The
proper point graph has the literal ideals \((x,P^2)\) and charts
\begin{equation}
x=P^2a,\quad ay=R;\qquad xc=P^2,\quad y=Rc.
\label{iv:k111:eq:exterior-modules:2}
\end{equation}
Its second chart has the two resolutions in \cref{iv:k111:eq:I2P.1}. The graph map has
a precise domain: the exterior and the twelve lower-source stars.
For a cone to map to either graph chart, the row
\(\operatorname{ord}x-2\operatorname{ord}P\) must have a constant
weak sign on its rays. It has both signs on 8,723 zero cones,
229 one cones and 184 infinity cones. These cones therefore obstruct
extending the displayed graph projection to the compact interior.
Twenty-six ambient cones meeting the moving star have this graph obstruction.
The filling is the regular periodic atlas constructed above, with
its toric circle action and tangent bundle; the moving cap uses the
normal derivative in \cref{iv:k111:eq:NS.23a}. Its boundary is identified
with the marked family by the graph maps on the stated domains.

Every pure-lower face of the localized exterior maps to the resolved
graph.  Where \(\operatorname{ord}x\geq2\operatorname{ord}P\), the
map is \(a=x/P^2\).  Where
\(\operatorname{ord}x\leq\operatorname{ord}P\), its resolved coordinates
are \((u,w)=(x,P/x)\); where
\(\operatorname{ord}P\leq\operatorname{ord}x\leq2\operatorname{ord}P\),
they are \((u,w)=(x/P,P^2/x)\).  Their original source maps are respectively
\begin{equation}
(P,x,c,y)=(uw,u,uw^2,Ruw^2),\qquad
(P,x,c,y)=(uw,u^2w,w,Rw).
\label{iv:k111:eq:exterior-modules:3}
\end{equation}
All these rows are nonnegative on the indicated faces.  At
infinity the entire localized lower cone uses the second resolved chart;
its full coordinates are \(u=R^2u_{\rm base}Z_c\),
\(w=R^{-1}Z_c^{-1}\), with \(P=Ru_{\rm base}\).  All twelve one-end
lower stars also satisfy these three chart inequalities on each of their
three complete charts.  The reciprocal maps preserve the original
point graph and source functions on the entire regions where they are
used below.

Glue this filling to the original exterior by the identity-character
isomorphisms of \hyperref[iv:k111:part:end-fans]{the endpoint fans} and these graph arrows.  On their overlap every original
point/O coefficient and its inverse is the same full function.  The point/O
Cartier modules are consequently identified by the identity of their
specified generators and coefficients.  This construction supplies a
smooth filling of the marked exterior.

The commuting compact torus action, for \((\xi,\zeta)\in S^1\times S^1\),
\((X_c,Z_c)\mapsto(\xi X_c,\zeta Z_c)\), with P,p fixed, preserves the
ideal by its invertible generator matrix \(\operatorname{diag}(\zeta,1)\).
Its source maps are \(x'=\zeta x,y'=\zeta^{-1}y\).  On both resolved
node charts they are \(u'=\zeta u,w'=\zeta^{-1}w\).
Put \(b=P^2\), and write E and \(E'\) for the entire unit \(E_{P^2,R}\) at
\((x,y)\) and \((\zeta x,\zeta^{-1}y)\).  The exact point-module arrows are
\begin{equation}
a'=\zeta a,\quad A'=\xi\zeta(E/E')A;\qquad
c'=\zeta^{-1}c,\quad C'=\xi(E/E')C.
\label{iv:k111:eq:exterior-modules:4}
\end{equation}
They preserve \(C=-cA\).  On the O module they are
\begin{equation}
C'_O=\xi\zeta\frac{x-b}{\zeta x-b}\frac{E_O}{E'_O}C_O.
\label{iv:k111:eq:exterior-modules:5}
\end{equation}
Use the invariant small node domains and an invariant O annulus
\(1/2<|x|<2\), after shrinking the original base so \(|P^2|<1/4\).
Both \(x-P^2\) and \(\zeta x-P^2\) are nonzero throughout that annulus;
the complete \(E_O\) products and reciprocals are units there.  The
node \(E\) products remain units on the invariant node domains.
Thus these are invertible module arrows on the entire stated domains,
including the original point and O sections.  They follow directly from
the factorizations of \(f_b\) in \hyperref[iv:k111:part:graph]{the point/O graph}, and retain the additional \(P^{-2}\)
at O.  They extend through \(P=0\); the displayed E ratios are units.
All inverse arrows use the reciprocal at the recovered source point.
Multiplication cancels the middle E factor, proving the full action law.
In the genuine coefficient the same action is
\begin{equation}
v'_2=\xi\zeta\frac{f_b(x)}{f_b(\zeta x)}v_2.
\label{iv:k111:eq:exterior-modules:6}
\end{equation}
For \(\zeta=1\) it is exactly \(v'_2=\xi v_2\), so this comparison
retains the original physical nonzero-vector line.

The native physical and second cocharacters are respectively
\begin{equation}
\begin{array}{c|cc}
&\delta&a\\\hline
0&(-1,0,0,0)&(-1,1,0,0)\\
1&(0,1,0,0)&(-1,0,0,0)\\
\infty&(1,0,0,0)&(0,1,0,0).
\end{array}
\label{iv:k111:eq:exterior-modules:7}
\end{equation}
Every full period matrix fixes both.  The full units depend on the fixed
base parameters, so the two actions commute with all period maps.  This
proves the torus action on the regular atlas; on its unchanged
exterior and twelve lower source stars it is the displayed action on the
original point modules.  The action on the compact interior is the
toric action on these same regular cones.

\paragraph{The scalar reference and two-node source.}\phantomsection\label{iv:k111:part:reference-source}

Fix a nonzero source value \(s_*\). The independent scalar-disc
coordinate is \(\sigma\), with root \(r_0\sigma^4\) and scalar
\(\lambda_0\sigma^{12}\). Use a small original \(t\)-disc containing
the \(I_2\) fibre at zero and the selected \(I_1\) fibre at
\(t_c(s_*)\), together with the point line, cubic cap and annular map
already constructed.

Use the analytic functions of \hyperref[iv:k111:part:source]{the source construction}:
\begin{equation}
Q=P^2R,\qquad R-P=s u_s,\qquad t=P u_t,
 \qquad q=R c_q,\qquad Q=\kappa q,\quad\kappa=P^2/c_q.
\label{iv:k111:eq:RB.1}
\end{equation}
The Miller coefficient is the full
\(\eta=a_T\Theta'_Q(1)\Theta_Q(P^2)/\Theta_Q(P)^2\), with
\(\eta(0)=-1\). Put
\begin{equation}
V_{\rm pt}=f_{P^2}(Z)v_2,\quad
 \alpha=P^2,\quad g=P^{-3},\quad
 \Gamma=\lambda_0\eta^6t^{-3}.
\label{iv:k111:eq:reference-source:2}
\end{equation}
On the selected neighbourhood of the fixed source, \(P,t,\kappa,
\alpha,g,\Gamma\) are nonzero analytic functions. Its complete
periods are
\begin{equation}
h:(Z,V_{\rm pt})\longmapsto(QZ,\alpha V_{\rm pt}),\qquad
 B_\sigma:(Z,V_{\rm pt})\longmapsto
                 (gZ,\sigma^{12}q\Gamma V_{\rm pt}).
\label{iv:k111:eq:RB.2}
\end{equation}
Every coefficient is evaluated at the same fixed-source base point;
the source translation is the chronological \(-3G\).

Near \(t=0\), \(R\) is a unit because \(s_*\ne0\). The full
theta identity \(\Theta_Q(Q^{-1}z)=-Q^{-1}z\Theta_Q(z)\) gives
\begin{equation}
f_{P^2}(Z)=-\frac{Z}{P^2}f_{R^{-1}}(Z),\qquad
 V_I=-P^2Z^{-1}V_{\rm pt}=f_{R^{-1}}(Z)v_2.
\label{iv:k111:eq:RB.3}
\end{equation}
This is an equality of the original Cartier modules, with inverse
\(V_{\rm pt}=-ZP^{-2}V_I\). On their common smooth source annulus
the factors are nonzero. At the marked sections the two sides use
their point or zero generators; hence the identity extends
as a module morphism there as well. Its two period squares are
\begin{equation}
h:(Z,V_I)\longmapsto(QZ,R^{-1}V_I),\qquad
 B_\sigma:(Z,V_I)\longmapsto
       (P^{-3}Z,\sigma^{12}\Gamma_I V_I),
 \quad \Gamma_I=\lambda_0q\eta^6/u_t^3.
\label{iv:k111:eq:RB.4}
\end{equation}
In particular \(\Gamma_I\) is a unit on the fixed-source
\(I_2\) neighbourhood. The cancellation of the apparent \(P^{-3}\)
in the line coefficient follows from the displayed \(Z^{-1}\)
factor in \cref{iv:k111:eq:RB.3}.

The two-node source is covered by
\begin{equation}
x_i=Z/P^i,\qquad y_i=P^{i+1}/Z,\qquad x_i y_i=P.
\label{iv:k111:eq:RB.5}
\end{equation}
On consecutive charts \(x_{i+1}=y_i^{-1}\),
\(y_{i+1}=x_i y_i^2\). The full periods are
\begin{equation}
h:(i,x_i,y_i)\longmapsto(i+2,Rx_i,R^{-1}y_i),\qquad
 B_\sigma:(i,x_i,y_i)\longmapsto(i-3,x_i,y_i).
\label{iv:k111:eq:RB.6}
\end{equation}
These maps retain the unit \(R\), and \cref{iv:k111:eq:RB.4} gives their line lifts.
The original base coordinate is still \(t=Pu_t\); all maps keep
the original source parameter. The source graph in \cref{iv:k111:eq:I2P.1} restricts
here to these two ordered \(P\)-factor charts because its third
factor \(R\) is a unit. The strict point and zero sections are those
of \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7}. Thus \cref{iv:k111:eq:RB.3,iv:k111:eq:RB.4,iv:k111:eq:RB.5,iv:k111:eq:RB.6} identify the two-node source and its point
line with the original resolved family, including its marked sections.

\paragraph{The ordered factor charts at the selected node.}\phantomsection\label{iv:k111:part:reference-factors}

On a selected Tate source band put
\begin{equation}
x_i=Z/Q^i,\qquad \bar y_i=Q^{i+1}/(\kappa Z),
                  \qquad x_i\bar y_i=q.
\label{iv:k111:eq:RB.7}
\end{equation}
The equality uses \(Q=\kappa q\). Its adjacent-band arrow is
\begin{equation}
x_{i+1}=(\kappa\bar y_i)^{-1},\qquad
 \bar y_{i+1}=Q\bar y_i.
\label{iv:k111:eq:RB.8}
\end{equation}
The source period \(h\), accompanied by \(i\mapsto i+1\), fixes
\(x_i,\bar y_i\); its line coefficient is \(\alpha\). The source
part of \(B_\sigma\) sends \((x_i,\bar y_i)\) to
\((gx_i,g^{-1}\bar y_i)\). This is the translation on the
fixed selected node chart, including the full base-dependent units.

Use the associated line-node charts
\begin{equation}
U_j=V_{\rm pt}/(\sigma^{12}q)^j,\qquad
 W_j=(\sigma^{12}q)^{j+1}/V_{\rm pt},\qquad
               U_jW_j=\sigma^{12}x_i\bar y_i.
\label{iv:k111:eq:RB.9}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.17}
\endgroup
\end{equation}
The chronological factor order is
\begin{equation}
\underbrace{\sigma,\ldots,\sigma}_{12\ \mathrm{factors}},
                       x_i,\bar y_i.
\label{iv:k111:eq:RB.10}
\end{equation}
For an ordered list \(f_1,\ldots,f_{14}\), the graph chart of its
\(r\)-th factor is
\begin{equation}
f_r=s_rt_r,\qquad U=s_r\prod_{\nu<r}f_\nu,
 \qquad W=t_r\prod_{\nu>r}f_\nu .
\label{iv:k111:eq:ASI2.18}
\end{equation}
For the displayed order, factors thirteen and fourteen are respectively
\(x_i\) and \(\bar y_i\). Their substitutions give the last two
charts below. The reverse order is compared by the two ruling
projections in \hyperref[iv:k111:part:cox]{the Cox comparison}.
The fourteen graph charts have the following maps. For \(1\le r\le12\), use coordinates
\((u_r,v_r,x_i,\bar y_i)\) and
\begin{equation}
\sigma=u_rv_r,\quad
 U_j=\sigma^{r-1}u_r,\quad
 W_j=\sigma^{12-r}x_i\bar y_i v_r.
\label{iv:k111:eq:RB.11}
\end{equation}
For factor thirteen use
\begin{equation}
x_i=u_xv_x,\quad U_j=\sigma^{12}u_x,\quad
 W_j=\bar y_i v_x,
 \qquad (u_x,v_x,\sigma,\bar y_i).
\label{iv:k111:eq:RB.12}
\end{equation}
For factor fourteen use
\begin{equation}
\bar y_i=u_yv_y,\quad U_j=\sigma^{12}x_i u_y,\quad
 W_j=v_y,
 \qquad (u_y,v_y,\sigma,x_i).
\label{iv:k111:eq:RB.13}
\end{equation}
These are the standard affine charts of the successive graph closures
of the written ordered factor ideals; their displayed products give
the original hypersurface exactly. Each chart is an affine smooth
fourfold. Consecutive charts overlap by the reciprocal arrow
\begin{equation}
u_{r+1}=v_r^{-1},\qquad v_{r+1}=\sigma v_r
                         \quad(1\le r<12),
\label{iv:k111:eq:RB.14}
\end{equation}
and the last two transitions are
\begin{equation}
u_x=v_{12}^{-1},\quad v_x=x_i v_{12},\quad
 \sigma=u_{12}v_{12};\qquad
 u_y=v_x^{-1},\quad v_y=\bar y_i v_x,\quad x_i=u_xv_x.
\label{iv:k111:eq:RB.15}
\end{equation}
Their inverses are obtained from these same equations, on the stated
nonzero overlap coordinate. This proves both the graph maps and their
directions for this factor order.

The physical action has weights \((+1,-1,0,0)\) on each displayed
chart. In \cref{iv:k111:eq:RB.11} its fixed surface is exactly
\begin{equation}
u_r=v_r=0,
\label{iv:k111:eq:reference-factors:11}
\end{equation}
with the entire source chart \((x_i,\bar y_i)\) left over. It contains
the selected source node \(x_i=\bar y_i=0\). In \cref{iv:k111:eq:RB.12,iv:k111:eq:RB.13} the fixed
surfaces are instead \(u_x=v_x=0\) and \(u_y=v_y=0\), with
\((\sigma,\bar y_i)\) or \((\sigma,x_i)\) as coordinates.
The first overlap in \cref{iv:k111:eq:RB.15} requires \(v_{12}\ne0\); neither fixed
surface lies in that overlap. The same statement for every earlier
overlap follows from \cref{iv:k111:eq:RB.14}. Thus the scalar-source surfaces and the
moving selected fixed surface are disjoint in the resolved graph.
The fixed equations and reciprocal overlaps prove this separation.

\paragraph{Source and line periods on the reference.}\phantomsection\label{iv:k111:part:reference-periods}

The full \(B_\sigma\) arrow on \cref{iv:k111:eq:RB.9} has target label \(j+1\):
\begin{equation}
(x_i,\bar y_i,U_j,W_j)\longmapsto
        (gx_i,g^{-1}\bar y_i,\Gamma U_j,\Gamma^{-1}W_j).
\label{iv:k111:eq:RB.16}
\end{equation}
On the first twelve factor charts it is
\((u_r,v_r)\mapsto(\Gamma u_r,\Gamma^{-1}v_r)\).
On the last two charts it is respectively
\begin{equation}
(u_x,v_x)\longmapsto(\Gamma u_x,g\Gamma^{-1}v_x),
 \qquad
 (u_y,v_y)\longmapsto(\Gamma g^{-1}u_y,\Gamma^{-1}v_y).
\label{iv:k111:eq:RB.17}
\end{equation}
The inverse uses the reciprocal coefficients at the inverse source
point. Substitution in \cref{iv:k111:eq:RB.11,iv:k111:eq:RB.12,iv:k111:eq:RB.13} verifies the source, line, height and
every product. The \(h\) arrow has \(i\mapsto i+1\), fixes the
source coordinates, and sends each normal pair to
\((\alpha u,\alpha^{-1}v)\). These maps carry \cref{iv:k111:eq:RB.14,iv:k111:eq:RB.15} to themselves.
They do not change the factor index \(r\).

The moving fixed charts also have an explicit full source-band
overlap. On \(\bar y_i\ne0\), the source x-factor chart and the
next band\textquotesingle s y-factor chart are related by
\begin{equation}
x_{i+1}=(\kappa\bar y_i)^{-1},\qquad
 u_y'=\kappa\bar y_i u_x,\qquad
 v_y'=\bar y_i v_x,\qquad \sigma'=\sigma.
\label{iv:k111:eq:RB.17a}
\end{equation}
Indeed \(u_y'v_y'=\kappa x_i\bar y_i^2=Q\bar y_i\),
and the two expressions for \(U_j,W_j\) in \cref{iv:k111:eq:RB.12,iv:k111:eq:RB.13} agree
literally. The inverse has
\(\bar y_i=(\kappa x_{i+1})^{-1}\),
\(u_x=x_{i+1}u_y'\), and
\(v_x=\kappa x_{i+1}v_y'\), with the same original base \(q\).
The scalar-factor normal coordinates remain unchanged under
this source-band transition. Substitution of \cref{iv:k111:eq:RB.16,iv:k111:eq:RB.17} shows
that \cref{iv:k111:eq:RB.17a} commutes with the full B and h arrows, including
\(g,\Gamma,\alpha,\kappa\).

On the overlap \(q\ne0\) with an ordinary scalar chain
\(V_{\rm pt}=\sigma^k A_k\), \(A_kB_k=\sigma\), the exact map is
\begin{equation}
k=12j+r-1,\qquad A_k=q^j u_r,\qquad B_k=q^{-j}v_r.
\label{iv:k111:eq:RB.18}
\end{equation}
For example \cref{iv:k111:eq:RB.16} becomes \(k\mapsto k+12\) with multiplier
\(q\Gamma\) on \(A_k\), exactly \cref{iv:k111:eq:RB.2}. Both integer powers of
\(q\) remain in the arrow. At \(q=0\) the full factor charts
in \cref{iv:k111:eq:RB.11,iv:k111:eq:RB.12,iv:k111:eq:RB.13} supply its continuation; \cref{iv:k111:eq:RB.18} is used only on its
specified nonzero overlap.

On the unselected neighbourhood use the ordinary chain in \(V_I\)
from \cref{iv:k111:eq:RB.3}. The period \(h\) has source label \(i+2\), normal
factor \(R^{-1}\); \(B_\sigma\) has source label \(i-3\), scalar
label \(k+12\), and normal factor \(\Gamma_I\). On the common
smooth source region the normal arrow is precisely
\begin{equation}
(A_k^I,B_k^I)=(-P^2Z^{-1}A_k,-ZP^{-2}B_k).
\label{iv:k111:eq:RB.19}
\end{equation}
Its product is unchanged and the source coordinate is the identity.
The period squares in \cref{iv:k111:eq:RB.3,iv:k111:eq:RB.4} show its two full period squares. Thus both
unselected source nodes and the selected source node belong to the
same reference source pieces.

The genuine normal maps are obtained before differentiating by
the original point/O modules. On a source band \(\ell\), the point/O graph gives
\begin{equation}
V_{\rm pt}=-P^{-2\ell}E_{P^2,R}A
   =P^{-2\ell}c^{-1}E_{P^2,R}C,\quad C=-cA,
\label{iv:k111:eq:RB.20}
\end{equation}
and at the zero section
\begin{equation}
V_{\rm pt}=P^{-2\ell-2}(x-P^2)E_OC_O.
\label{iv:k111:eq:RB.21}
\end{equation}
The full normally convergent units and their inverses occur here.
The two module generators are \((a-1)^{-1},(c-1)^{-1}\), and the
zero generator is \(x-1\). These equations carry \cref{iv:k111:eq:RB.18,iv:k111:eq:RB.19} into
the coefficient of \(M_2\) in its original Cartier frames. In a genuine local vector frame \(e_i\) write
the coefficient as \(v_i\). For \(v_b=g_{ba}v_a\), the scalar
normal coordinates satisfy
\begin{equation}
A_b=g_{ba}A_a,\qquad B_b=g_{ba}^{-1}B_a.
\label{iv:k111:eq:RB.22}
\end{equation}
The source graph and all negative normal maps are therefore
reciprocal to the positive ones. They identify the two eigenlines,
in physical order \((-1,+1)\), with \((M_2^{-1},M_2)\).

For each \(r=1,\ldots,12\), the \(h\)-glued scalar-source piece
is the entire compact resolved fixed-source body \(S_{s_*}\).
The \(B_\sigma\) action changes \(j\) by one, so a representative
\(j=0\) has no further source identification by a nonzero B word.
Equivalently, at the unselected fibre the joint labels change by
\((i,k)\mapsto(i+2,k)\) and \((i-3,k+12)\), leaving one full
two-node source for each \(k\bmod12\). These are the twelve pieces inside the chosen \(t\)-disc.
The cubic finite cap glues their labels by the shift four in \cref{iv:k111:eq:RB.23}.

\paragraph{The reference cap and parameter closing.}\phantomsection\label{iv:k111:part:reference-cap}

On the original infinity annulus use \(q_\infty=t^{-1}\), the
root \(q_\infty=z^3\), and
\begin{equation}
h_\infty=1-t_c(s)z^3=q_\infty q.
\label{iv:k111:eq:reference-cap:1}
\end{equation}
The root source, the correction \(E_P-E_O\), the normalized chord,
finite character, and sector maps are those of \hyperref[iv:k111:part:cap]{the cubic cap}. In particular
\(A_0^3=B_0\). Write its full genuine line map as
\(A_0:(p,v)\mapsto(a_0p,a_{\rm line}(p)v)\). On the scalar chain
\(v=\sigma^kA_k\), \(A_kB_k=\sigma\), the primitive cap map is
\begin{equation}
(p,k,A_k,B_k)\longmapsto
 (a_0p,k+4,r_0a_{\rm line}(p)A_k,
                    r_0^{-1}a_{\rm line}(p)^{-1}B_k).
\label{iv:k111:eq:RB.23}
\end{equation}
Its chronological cube is the full twelve-step B map; the coefficient
is the product of \(a_{\rm line}\) at its three successive source
points. The inverse uses \(a_0^{-1}p\). Every sector overlap keeps
the original word \(A^{j_0}B^{j_{\alpha\beta}}\) of \cref{iv:k111:eq:SI2.28}.

On the outer scalar circle the prescribed forward square is
\eqref{iv:k111:eq:ASI2.30}.
It has the reciprocal endpoint-to-initial square. At the selected
collar \(D_{\rm ord}^4=B^4R_4\), with
\(R_4=(g^{-4},\Lambda_*^{-4})\),
\(\Lambda_*=\lambda_{\rm base}\eta^6t^{-3}\). The exact native
comparison is
\begin{equation}
C_\rho=(e^{\rho \mathfrak g},e^{\rho \mathfrak b+3\pi i\rho(\rho-1)}),
 \quad \mathfrak g=\operatorname{Log}g,\quad \mathfrak b=\operatorname{Log}\Lambda_*,
 \quad C_4=R_4^{-1}.
\label{iv:k111:eq:RB.25}
\end{equation}
The product \(C_\rho\) in this display uses point coefficients.
Its regular native conjugate is obtained through the coefficient maps
of \hyperref[iv:k111:part:reference-moving]{the moving reference}.
At scalar radius zero use the ordered graph charts above and the
central cap map \eqref{iv:k111:eq:RB.23}. At the selected zero, the
ordinary forward arrow factors as \(B^4R_4\); its full reindex and
bounded point coefficient are \eqref{iv:k111:eq:SI2.33}.
The corresponding collision endpoint and its localized point-to-native
map are given in \cref{iv:k111:eq:NS.24,iv:k111:eq:NS.38,iv:k111:eq:NS.39}.
The reference uses its own native endpoint and Hopf cap, with the
same annular square and sector integers.

The moving fixed surface meets the outer scalar circle. The scalar
source pieces lie on \(\sigma=0\). Their only possible common
source-node overlap was described in \cref{iv:k111:eq:RB.15}, where the nonzero coordinate
excludes both fixed sets. On the rest of the reference source cover
the fixed equations and reciprocal chain overlaps give the same
separation. In the compact source body these are disjoint
closed fixed subsets. Choose an invariant metric in the written
charts and an invariant small tubular neighbourhood of the moving
fixed subset disjoint from all twelve source pieces; a finite cover
and the positive separation of disjoint compact subsets give a
positive admissible radius. Its outer-radius part is transported
through \cref{iv:k111:eq:RB.25} and the Hopf cap. Hence excising this moving
selected tube leaves the whole source body, including its selected
vanishing disc, in each scalar-source piece.

The finite cap lies outside the small \(t\)-disc. Its
common ordinary-annulus product is the prescribed map in \cref{iv:k111:eq:SI2.28};
\cref{iv:k111:eq:RB.23,iv:k111:eq:ASI2.30} give its central and boundary arrows. Connections and
products on this cap are transported from the same ordinary annulus.
The source-period and scalar-label faces are paired by \cref{iv:k111:eq:RB.2}, \cref{iv:k111:eq:RB.4},
\cref{iv:k111:eq:RB.16} and \cref{iv:k111:eq:RB.23} with their inverses. These identifications include the selected node inside \(S_{s_*}\).
The moving surface and its cap remain separate terms in the later
fixed-set and outer-boundary ledger.

\paragraph{Relative source and line transport.}\phantomsection\label{iv:k111:part:reference-transport}

Choose the original source boundary \(|t|=\epsilon_t\), with
\(|t_c(s)|<\epsilon_t/3\) on the source path from zero to \(s_*\).
Use the proper point/O graph over the resulting compact source domain.
Its central source is the minimal \(I_3\) source. Its three local
charts have equations
\begin{equation}
R=ay,\quad s=(ay-P)/u_s(P,ay);
 \qquad P=uv,\quad s=(R-uv)/u_s(uv,R)
\label{iv:k111:eq:RB.26}
\end{equation}
in the first graph chart and the two \(A_{1}\) charts, respectively.
The partial derivatives \(\partial_Ps\), respectively
\(\partial_Rs\), are nonzero units with central values
\(-1,+1,+1\). The local complex source lifts are explicitly
\begin{equation}
X_0=(\partial_Ps)^{-1}\partial_P,
 \qquad X_1=(\partial_Rs)^{-1}\partial_R,
 \qquad X_2=(\partial_Rs)^{-1}\partial_R.
\label{iv:k111:eq:RB.27}
\end{equation}
On the boundary use the marked source charts of \hyperref[iv:k111:part:source]{the source construction}
and the prescribed ordinary boundary product, holding \(t\)
fixed. Their maps have inverses and are smooth over the source
path, so differentiating this product gives a specified boundary
lift \(X_\partial\) with \(ds(X_\partial)=1\).

For clarity the source-period part of that boundary map is explicit.
On its marked Tate cover write \(Z=\exp(2\pi i(u+\tau b))\),
\(\tau=\operatorname{Log}Q/(2\pi i)\). The quotient
\(Q(s,t)/Q(0,t)\) has a logarithm on this boundary source path:
\begin{equation}
\begin{gathered}
 \frac{Q(s,t)}{Q(0,t)}=
 \frac{u_Q(s,t)}{u_Q(0,t)}\left(1-\frac{t_c(s)}t\right),\\
 Z_s=\exp\!\left(b\operatorname{Log}(Q_s/Q_0)\right)Z_0,\\
 V_{{\rm pt},s}=\exp\!\left(
 b\operatorname{Log}(P_s^2/P_0^2)\right)V_{{\rm pt},0}.
\end{gathered}
\label{iv:k111:eq:RB.28}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.22}
\label{iv:k111:eq:RB.28a}
\label{iv:k111:eq:IL.28}
\endgroup
\end{equation}
Use the value zero at \(s=0\). Keeping the marked real coordinates
\((u,b)\) sends \(Z_0\) to
\(\exp(b\operatorname{Log}(Q_s/Q_0))Z_0\). Under the source
deck \(b\mapsto b+1,Z_0\mapsto Q_0Z_0\), its target is multiplied
by precisely \(Q_s\). The third row is the line map before the genuine point/O module compositions.
The logarithm is the full one with value zero at \(s=0\);
\(P_s/P_0=u_P(s,t)/u_P(0,t)\) is a unit on the entire boundary
source path. Under \(b\mapsto b+1\), the source coefficient acquires
\(P_0^2\), and \cref{iv:k111:eq:RB.28} acquires exactly the target factor
\(P_s^2\). The inverse uses both reciprocal exponentials at the
recovered marked coordinates \((u,b)\). The full point/O coefficient on each local
chart is then carried by \cref{iv:k111:eq:RB.20,iv:k111:eq:RB.21} and its inverse. At a prescribed
boundary-product chart this construction is composed with that
written chart map; its derivative is the boundary lift just fixed.
Thus the map commutes with the integral source-period lift.

Choose a finite partition \(\chi_i\) subordinate to the source charts, equal to the prescribed boundary partition on a
collar. Since each local lift projects to one,
\(X=\sum\chi_iX_i\) also projects to one. Along a source path
\(s(a)\), use the real vector field
\(\dot s(a)X+\overline{\dot s(a)X}\). It equals the prescribed
boundary velocity and is tangent to \(|t|=\epsilon_t\).
Properness and compactness make its flow defined on the whole
interval. The inverse is its backward flow. This is an explicit
relative diffeomorphism from the complete central source to
\(S_{s_*}\), including every node chart and the zero-section disc.
Write its intermediate maps and their directed comparison as
\begin{equation}
T_s:S_0\longrightarrow S_s,\qquad
K_s=T_{s_*}T_s^{-1}:S_s\longrightarrow S_{s_*},\qquad
K_s^{-1}=T_sT_{s_*}^{-1}.
\label{iv:k111:eq:reference-transport:4}
\end{equation}

Use vector frames with \(e_j=g_{ij}e_i\). Define connection
coefficients for the lift by
\begin{equation}
a_i=-\sum_k\chi_k\,Xg_{ik}/g_{ik},\qquad
 a_j=a_i+Xg_{ij}/g_{ij}.
\label{iv:k111:eq:RB.29}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.23}
\label{iv:k111:eq:IL.29}
\endgroup
\end{equation}
The horizontal vector is \(X-a_iv_i\partial_{v_i}\), with the
corresponding real conjugate. All \(g_{ij}\) are the full original
Cartier transitions in \cref{iv:k111:eq:RB.20,iv:k111:eq:RB.21}, differentiated with their full unit factors.
A relative cutoff changes the coefficients to the prescribed full
boundary derivative, which obeys the same transition identity.
Its linear ODE supplies the line transport and its exact inverse.
The reciprocal ODE transports the dual normal. This construction
takes place in the genuine point/O vector frames defined by their Cartier generators.

On a period translate define the transported chart by the full
map in \cref{iv:k111:eq:RB.16} or \cref{iv:k111:eq:RB.4} and its inverse; differentiating the same square
includes the source-dependent period derivative. On the finite
cap use the arrow in \cref{iv:k111:eq:SI2.28} on its ordinary annulus, extend the
relative lift through its proper cap charts, and retain
the central map in \cref{iv:k111:eq:RB.23}. This is the \hyperref[iv:k107:part:annulus]{prescribed-annulus construction} of
\cref{night:P3K.107}, with \(h_\infty=1-t_c(s)z^3\) and
the complete selected cochain. It preserves \cref{iv:k111:eq:ASI2.30} and its inverse.
All changes used to define these transports are outside the
already separated selected fixed tube or are its specified
quaternion/Hopf transport. They carry every point of each scalar-source surface.

The three central node charts therefore give three vanishing discs in every transported reference source body.
The two-node and one-node descriptions in \cref{iv:k111:eq:RB.5,iv:k111:eq:RB.6,iv:k111:eq:RB.7,iv:k111:eq:RB.8} locate their
fixed-source continuations. In the central plumbing each disc
has the same primitive boundary cycle \(a\); the complementary
elliptic cycle \(b\) survives. The zero-section disc
kills the base meridian \(\alpha_t\). Equivalently the three
literal plumbing arrows give
\begin{equation}
[a,b]=1,\quad\alpha_t a\alpha_t^{-1}=a,\quad
 \alpha_t b\alpha_t^{-1}=a^3b.
\label{iv:k111:eq:reference-transport:6}
\end{equation}
Attaching the three discs and the zero-section disc gives the
inclusion
\begin{equation}
H_1(\partial S)=\mathbb Z\langle b,\alpha_t\rangle
       \oplus\mathbb Z/3\langle a\rangle
 \longrightarrow H_1(S)=\mathbb Z\langle b\rangle,
 \qquad (a,\alpha_t,b)\longmapsto(0,0,b).
\label{iv:k111:eq:RB.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.24}
\label{iv:k111:eq:IL.32}
\endgroup
\end{equation}
The ordered source charts, their cap and the relative transport above justify this inclusion: the selected source disc
lies in the source body, and the outer boundary is the
prescribed one throughout the source and line transport.

\paragraph{The twelve lower source surfaces.}\phantomsection\label{iv:k111:part:lower}

Use the source and one-end period functions:
\begin{equation}
Q=P^2R=P^3p,\quad p=1+v,\quad v=su_s/P,\quad
 t=Pu_t,\quad q=R c_q,\quad
 c_{12}=\frac{\lambda_0c_q\eta^6}{u_s^{12}u_t^3}.
\label{iv:k111:eq:IL.2}
\end{equation}
Here
\(\eta=a_T\Theta'_Q(1)\Theta_Q(P^2)/\Theta_Q(P)^2\).
All products and inverse coefficients retain these entire functions
on their specified source domains. With \(X=Z^{-1}\) and
\(Y=V_{\rm reg}/Z\), the full two periods are
\begin{equation}
L:(X,Y)\longmapsto(P^3pX,PpY),\qquad
 T:(X,Y)\longmapsto(p^{-1}X,P^{12}v^{12}c_{12}Y).
\label{iv:k111:eq:IL.3}
\end{equation}
They fix \(P,v\); their inverses use the reciprocal complete factors.
The two original line coefficients are
\begin{equation}
V_{\rm pt}=\eta Y/X,\qquad
 v_2=\frac{\eta P^2Y}{Xf_{P^2}(pP^3/X)}.
\label{iv:k111:eq:IL.4}
\end{equation}
The latter is a morphism in the original point/O Cartier modules.
Its reciprocal is \(Y=\eta^{-1}P^{-2}X
f_{P^2}(pP^3/X)v_2\), at the same recovered source point.

In the ordered lattice
\((\operatorname{ord}X,\operatorname{ord}Y,
\operatorname{ord}P,\operatorname{ord}v)\), the twelve minimal
physical fixed faces are
\begin{equation}
E_l=(0,l,0,1),\quad E_{l+1}=(0,l+1,0,1),
                  \qquad 0\leq l\leq11.
\label{iv:k111:eq:IL.5}
\end{equation}
Their stabilizer is generated by the full \(L\) arrow. The independent
\(T\) arrow replaces \(l\) by \(l+12\), with its entire line multiplier;
the twelve residue labels therefore remain twelve separate surfaces.
The physical cocharacter is \((0,1,0,0)\). In a chart ordered by
\((E_l,E_{l+1},r_1,r_2)\), its weights are exactly \((-1,+1,0,0)\).
The source projection is the integral map
\((x,y,r,z)\mapsto(x,r)\). Both source functions \(X,P\) have zero
normal order.

Write the meromorphic parent normal coefficients as
\begin{equation}
\alpha_l=Yv^{-l},\qquad \beta_l=v^{l+1}/Y,\qquad
                     \alpha_l\beta_l=v.
\label{iv:k111:eq:IL.6}
\end{equation}
The physical weights of \(\alpha_l,\beta_l\) are \(+1,-1\).
For a full ray \((x,y,r,z)\), their two source exponents are
\(y-lz,(l+1)z-y\). On each chart these are the two rows
of the full monomial map to the parent coefficients, with normal entries respectively
\((0,1)\) and \((1,0)\). These are the rows on all thirty-six lower charts.
In particular the normals being calculated are the original total-line
normal bundles restricted to the fixed surfaces.

The full normal period squares are
\begin{equation}
L:(\alpha_l,\beta_l)\longmapsto
       (Pp\,\alpha_l,(Pp)^{-1}\beta_l),
\label{iv:k111:eq:IL.7}
\end{equation}
\begin{equation}
T:(\alpha_l,\beta_l,l)\longmapsto
   (P^{12}c_{12}\alpha_l,P^{-12}c_{12}^{-1}\beta_l,l+12).
\label{iv:k111:eq:IL.8}
\end{equation}
The \(c_{12}\) character columns are
\((0,0,0,0)\) for \(L\) and \((0,1,0,0)\) for \(T\);
the \(p\) columns are \((1,1,0,0)\) and \((-1,0,0,0)\).
For a source matrix \(B_s\), target matrix \(B_t\) and period
matrix \(H\), a unit column \(u\) becomes \(B_t^{-1}u\);
the inverse column is \(-B_s^{-1}H^{-1}u\). The same source
and target matrices carry every column above.
Differentiate the \(p\) and \(c_{12}\) factors before restricting to
the fixed surface. A derivative of a source unit multiplying a
vanishing normal coefficient contributes zero additional normal
term at that surface. Also \(v=\alpha_l\beta_l\) has zero first
normal derivative there. Thus the normal derivatives are
precisely the displayed diagonal coefficients, together with the
full source derivative.

\par

The lower stars have the minimal source cycle, with
normal degree vectors \((-1,0,1)\) and \((-1,1,0)\).
On the marked two-component relative basis set
\begin{equation}
I=\begin{pmatrix}-2&1\\1&-2\end{pmatrix}.
\label{iv:k111:eq:lower:8}
\end{equation}
The relative lifts are \(I^{-1}(0,1)^t\) and
\(I^{-1}(1,0)^t\), giving the pairings
\((-2/3,-1/3,-2/3)\).  These degree vectors are computed from the three source charts:
the consecutive quotient rays are \((0,1),(1,1),(2,1),(3,1)\),
the first and last are identified by \(L\), and each normal
degree is the coefficient of its normal ray in the integral wall
relation. The rows \(y-lz\) and \((l+1)z-y\) give the two
vectors displayed above. Inverting \(I\) then gives the three pairings.

\paragraph{The lower-to-reference map.}\phantomsection\label{iv:k111:part:lower-transport}

Use the graph and Cartier maps in
\hyperref[iv:k111:part:graph]{the point/O graph construction}.
At \(s=0\), \(R=P\), their three node charts have coordinates
\begin{equation}
x_i=X/P^i,\qquad y_i=P^{i+1}/X,\qquad x_iy_i=P.
\label{iv:k111:eq:IL.22}
\end{equation}
The point section is \(a=1\), hence \(X=P\) after the full
\(L\) reindex, and lies on \(C_1\). The zero section is \(X=1\)
on \(C_0\); its representative \(X=P^3\) is carried back by
the same source and line period. The coefficient maps include
both point generators, their theta products and the factor
\(P^{-2}\) at O; they are morphisms of the indicated Cartier
modules through the section charts.

On the boundary of a fixed small original \(t\)-disc,
the directed normal map to the scalar-source chain is
\begin{equation}
A_l=H_{+,l}\alpha_l,\quad B_l=H_{-,l}\beta_l,\qquad
 H_{+,l}=\eta u_s^lP^{-l}X^{-1},\quad
 H_{-,l}=\eta^{-1}XP^{l+1}u_s^{-l-1}.
\label{iv:k111:eq:IL.26}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.31}
\label{iv:k111:eq:ASI2.19}
\endgroup
\end{equation}
Their product is \(P/u_s\), so the map takes
\(\alpha_l\beta_l=v\) to \(A_lB_l=s\). Its inverse uses the
two reciprocal coefficients at the recovered source point.
Under \(L\) its two target factors are \(P^{-2},P^2\).
Under \(T,l\mapsto l+12\), they are \(\gamma,\gamma^{-1}\), where
\(\gamma=pu_s^{12}c_{12}=P^2\lambda_0q\eta^6/t^3\).
Thus the whole selected height, source phase, Miller coefficient
and line period occur in the same coefficient. At \(p=1\) the exact central
identity is \(\eta^6=4u_t^2\), making \cref{iv:k111:eq:IL.27b} equal to
\(4\lambda_0\); the equality before this restriction remains
the boundary arrow. For an arbitrary source-cell representative
write the original chain label as \(12j+l\). The inverse period is
\begin{equation}
X_*=p^jX,\quad
 Y_*=P^{-12j}v^{-12j}c_{12}^{-j}Y,\quad
 V_{{\rm pt},*}=(P^{12}v^{12}pc_{12})^{-j}V_{\rm pt}.
\label{iv:k111:eq:IL.27a}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.20}
\endgroup
\end{equation}
It takes the positive parent coefficient to
\(\alpha_*=(P^{12}c_{12})^{-j}\alpha_{12j+l}\).
Thus the two original reference-chain coefficients acquire,
in addition to \cref{iv:k111:eq:IL.26} evaluated at \(X_*\), the respective
factors \(\gamma^j,\gamma^{-j}\), where
\begin{equation}
\gamma=pu_s^{12}c_{12}
                         =P^2\lambda_0q\eta^6/t^3.
\label{iv:k111:eq:IL.27b}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.32}
\label{iv:k111:eq:ASI2.21}
\label{iv:k111:eq:IL.27}
\endgroup
\end{equation}
This follows by substituting
\(P^{12}v^{12}pc_{12}=s^{12}\gamma\) in
\cref{iv:k111:eq:IL.27a}, with the indicated chronological source and line powers.

The target of \cref{iv:k111:eq:IL.26} is the fixed-source reference at \(s_*\ne0\).
Use the maps \(T_s\), \(K_s=T_{s_*}T_s^{-1}\) and their full inverses
from \hyperref[iv:k111:part:reference-transport]{the relative source and line transport}.
Its boundary is the complete source/point exponential in \cref{iv:k111:eq:RB.28}, composed
with the point/O arrows in \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7}. The marked real coordinate \(b\)
increases by one under the source deck, so these two rows acquire
exactly the target factors \(Q_s\) and \(P_s^2\).

Apply the connection in \cref{iv:k111:eq:RB.29} in those original vector frames, with the
relative cutoff equal to the full derivative of \cref{iv:k111:eq:IL.26,iv:k111:eq:IL.27b,iv:k111:eq:IL.27a,iv:k111:eq:RB.28} on the
boundary collar. Its linear ODE and backward inverse carry the
positive normal; the reciprocal ODE carries the negative normal.
All derivatives of the source units occur before restriction to
the fixed surface.
Consequently the full boundary map is
\begin{equation}
(z,\alpha_l,\beta_l)\longmapsto
 \bigl(K_sz,\ K_s^{\rm line}(H_{+,l}\alpha_l),
                   K_s^{\rm dual}(H_{-,l}\beta_l)\bigr).
\label{iv:k111:eq:IL.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.31a}
\endgroup
\end{equation}
The inverse first applies \(K_s^{-1}\), then the reciprocal
factors in \cref{iv:k111:eq:IL.26}. On every period translate, the construction is
defined by conjugating with the full map in \cref{iv:k111:eq:IL.3} and its inverse;
this includes its source-dependent derivative.

The good cubic cap has \cref{iv:k111:eq:SI2.28}\textquotesingle s ordinary-to-cap
module map, its deck character and all sector integers.
For the original height \(q\) its exact four-turn square is
\eqref{iv:k111:eq:ASI2.30}.
The inverse closing uses \(q^{-4},h_\infty^{-4}\).
\cref{iv:k111:eq:IL.30} is composed with that point-line cap map and its
reciprocal on the prescribed annulus. Its relative source
lift extends through the proper cap charts with that
fixed boundary derivative. Hence the full parameter square
is preserved.

All three vanishing discs remain in these source bodies.
The two-node unselected source and the selected node are the
three charts in \cref{iv:k111:eq:IL.22}. The fourteen-factor reference resolution
has their scalar-source fixed components at
\(\alpha_l=\beta_l=0\); its overlap with the moving selected
fixed curve requires the nonzero coordinate \(v_{12}\).
It consequently contains each selected vanishing disc in the
scalar-source component. The three-disc boundary inclusion is \eqref{iv:k111:eq:RB.30};
it specifies the integral boundary on which the transported normal map is used.

\paragraph{The cube frame and lower doubles.}\phantomsection\label{iv:k111:part:cube}

The reference positive normal in the scalar chain is the
genuine point line \(M_2\), and its negative normal is
its reciprocal. \cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7} show the central point/O degree
vector \((-1,1,0)\). For its full boundary class,
write
\begin{equation}
\tau_L=\frac{\log|X|}{\log|Q|},\qquad
 W_p=e^{-2\tau_L\operatorname{Log}p}X^2V_{\rm pt}^3.
\label{iv:k111:eq:IL.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.33}
\endgroup
\end{equation}
The logarithm of \(p\) is the small boundary logarithm.
Under \(L\), \(\tau_L\) increases by one and
\(X^2V_{\rm pt}^3\) acquires \(p^2\), so \cref{iv:k111:eq:IL.33} is exactly
invariant. Its inverse is a vector frame of \(M_2^{\otimes3}\).
At \(p=1\), the complete theta identity in the point/O modules gives this frame divisor
\begin{equation}
6F-2C_1-C_2.
\label{iv:k111:eq:IL.34}
\end{equation}
More explicitly it is
\begin{equation}
\frac{P^6X}{(X-P)^3}
       E_{P^2,P}(P^3/X,X)^{-3}\sigma_2^{\otimes3},
\label{iv:k111:eq:IL.35}
\end{equation}
where \(\sigma_2\) is the original canonical meromorphic
section. The arguments of the entire product are exactly
the band-one source coordinates \((x,y)=(P^3/X,X)\).
Indeed \cref{iv:k111:eq:I2P.3} and the literal \(Q=P^3\) reindex give
\begin{equation}
f_{P^2}(1/X)
      =P^{-2}(1-P/X)E_{P^2,P}(P^3/X,X).
\label{iv:k111:eq:IL.35a}
\end{equation}
Its cube, multiplied by \(X^2\), has \cref{iv:k111:eq:IL.35} as its inverse
coefficient in the canonical section. The point/O horizontal factors cancel through
\cref{iv:k111:eq:I2P.5,iv:k111:eq:I2P.7}. Multiplication by \(P^{-6}\) gives the literal
coefficient-zero-on-\(C_0\) frame with divisor
\(-2C_1-C_2\), with that fibre clutch.

Thus the positive reference relative lift is
\begin{equation}
D_+=-(2C_1+C_2)/3,\qquad D_+^2=-2/3.
\label{iv:k111:eq:IL.36}
\end{equation}
Its boundary character has exact order three, since
\(3(1,0)^t=I(-2,-1)^t\) while \(I^{-1}(1,0)^t\)
has denominators three. For the frame in \cref{iv:k111:eq:IL.33} the
lift is \(2F+D_+\), with the same square. The negative
reference line uses the reciprocal frame. Therefore
\begin{equation}
(N_-,N_+)=(M_2^{-1},M_2),\qquad (c_-^2,c_-c_+,c_+^2)_{\rm ref}=(-2/3,+2/3,-2/3).
\label{iv:k111:eq:IL.37}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.34}
\endgroup
\end{equation}

The remaining boundary gauges are determined integrally.
By \cref{iv:k111:eq:RB.30},
\begin{equation}
H^1(\partial S;\mathbb Z)/\operatorname{im}H^1(S;\mathbb Z)
                    =\mathbb Z\langle\alpha_t^*\rangle.
\label{iv:k111:eq:IL.38}
\end{equation}
Its connecting class is the primitive fibre, realized by
the vector-frame clutch \(e_R=(P/\epsilon)e_L\).
The original \(t\)-meridian has the same class through
\(t=Pu_t\), through the unit \(u_t\).
The \(b\)-character extends over \(S\), and a zero-period
boundary ratio has a logarithm extended by a collar cutoff.
Every gauge in \cref{iv:k111:eq:IL.26,iv:k111:eq:IL.27b,iv:k111:eq:IL.27a,iv:k111:eq:RB.28,iv:k111:eq:RB.29,iv:k111:eq:IL.30,iv:k111:eq:ASI2.30} therefore changes a relative
lift only by a fibre multiple. It changes no
square or mixed pairing because \(F^2=F\cdot N_\pm=0\).

Choose the norm making the inverse cube frame in \cref{iv:k111:eq:IL.33} unit,
and take its third roots on a simply connected
boundary cover. Their transition functions are constant
elements of \(\mu_3\); declaring these frames parallel
gives the flat order-three boundary connection.
The reciprocal connection belongs to the negative line.
Transport both through \cref{iv:k111:eq:IL.30}. The interpolation to any
prescribed boundary connection is placed on the
opposite collar with its coordinate reversed. This is the
identical full interpolation pulled back by the reversal;
its complete transgression cancels pointwise in the glued
double.

The collision negative degree vector on \(C_1,C_2\)
differs from the reference negative vector by
\((1,1)^t=I(-1,-1)^t\). Thus their boundary torsion
characters agree by the coefficient arrow in \cref{iv:k111:eq:IL.26}.
The positive characters agree as well. Gluing through \cref{iv:k111:eq:IL.30}, using the same cube connections and fibre gauges, subtracts the reference pairings in \cref{iv:k111:eq:IL.37} from the minimal
collision pairings above.  The resulting closed normal pairings are
\((0,-1,0)\).  The entire minimal collision source is carried to
the reference body by the displayed source flow; its derivative and
inverse match the boundary tangent connections.  The identical
opposite-collar interpolation cancels, and the tangent Pontryagin
pairing of these minimal doubles is zero.

On the fixed surface \(s=A_lB_l=0\), the first normal
derivative of \(s\) is zero. A circle-averaged source
partition has no linear term of nonzero physical weight.
The normal derivative of the transport is consequently
the complex diagonal map in \cref{iv:k111:eq:IL.26}, in the original Cartier
modules.

\paragraph{The physical surface contribution.}\phantomsection\label{iv:k111:part:surface-euler}

Let \(a=c_1(N_-)\), \(b=c_1(N_+)\), with physical weights
\((-1,+1)\). Use \(u=c_1(U)\), \(U=M^*\), so the
physical class is \(c_1(M)=-u\). The equivariant
normal Euler factor is \((-u+a)(u+b)\). Expanding its
inverse and the normal tangent Pontryagin factors gives
the surface contributions
\begin{equation}
k_M=\int(a^2-ab+b^2),\qquad
 \ell_M=\int\bigl(p_1(TS)+(a+b)^2\bigr).
\label{iv:k111:eq:IL.41}
\end{equation}
In detail, the degree-four coefficient of
\((-u)^3/[(-u+a)(u+b)]\) is \(a^2-ab+b^2\).
The corresponding coefficient of
\begin{equation}
\frac{(-u)\bigl(p_1(TS)+(-u+a)^2+(u+b)^2\bigr)}
                {(-u+a)(u+b)}
\label{iv:k111:eq:surface-euler:2}
\end{equation}
is \(p_1(TS)+(a+b)^2\). These use the complex fixed-surface orientation and the source,
normal and cap maps above. For the ordered positive bundle
\(E=\overline{N_-}\oplus N_+\), put \(x=-a\), \(y=b\).
Then \(c_1(E)=x+y\) and \(c_2(E)=xy\), so the same expressions are
\begin{equation}
k_M=c_1(E)^2-c_2(E),\qquad
 \ell_M=p_1(TS)+c_1(E)^2-4c_2(E).
\label{iv:k111:eq:ASI2.41}
\end{equation}

For the minimal doubles the complete pairings are
\((0,-1,0)\) and the tangent pairing is zero.  The displayed
physical Euler expansion therefore gives \((1,-2)\) for each of the
twelve labels; their total is \((12,-24)\).

\paragraph{The selected native fan.}\phantomsection\label{iv:k111:part:native-fan}

Use the source and line data above
\begin{equation}
X=V_{\rm reg}^{-1},\quad Y=Z_T,\quad
 V_{\rm pt}=\eta/X,\quad R=Pp,\quad Q=P^3p,
\label{iv:k111:eq:native-fan:1}
\end{equation}
\begin{equation}
q=Pp c_q,\qquad
 s=P(p-1)/u_s,\qquad t=Pu_t,
\label{iv:k111:eq:native-fan:2}
\end{equation}
\begin{equation}
f_0=(p-1)^{12}\frac{\lambda _0c_q\eta^6}{u_s^{12}u_t^3},
 \qquad
 \eta=a_T\Theta'_Q(1)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2}.
\label{iv:k111:eq:NS.1}
\end{equation}
All functions are evaluated at the original source point. In particular
the theta derivative, the value \(\eta(0)=-1\), and the complete sixth
power remain present. On the selected outer collar \(P\ne0\), the
functions \(c_q,u_s,u_t,\eta,f_0\) are nonzero. The source map
\((P,R)\mapsto(t,s)\) has determinant \(J_{ts}\), with
\(J_{ts}(0)=1/2\). Since \(q=t-t_c(s)\),
\begin{equation}
\det\frac{\partial(s,q)}{\partial(P,p)}=-P J_{ts}.
\label{iv:k111:eq:NS.2}
\end{equation}
Thus the original inverse source map gives the holomorphic inverse
\((s,q)\mapsto(P,p)\) on this collar. The formulas below always use
that inverse, including all its source-dependent units.

The original zero lattice is ordered as
\(\operatorname{ord}(X,Y,P,p)\). Write
\begin{equation}
A=(0,0,0,1),\quad B_1=(-1,0,0,1),\quad
 B_2=(-2,-1,0,1),\quad B_3=(-1,-1,0,1).
\label{iv:k111:eq:NS.3}
\end{equation}
The complete common lift has exactly the two lower facets
\begin{equation}
\langle A,B_1,B_2\rangle,\qquad
 \langle A,B_2,B_3\rangle.
\label{iv:k111:eq:NS.4}
\end{equation}
They are the pure-lower facets of the 54,121-chart zero
endpoint.  Its entire P-invertible subfan is unchanged from the original
raw model.  The complete physical face extraction has thirty-one charts
in the single orbit represented by these two normal faces.  The endpoint-fan construction gives every original ray,
source band, normal character, canonical order and full period unit.

The physical vector is \(\delta=(-1,0,0,0)\). On the first
face \(\delta=B_1-A\); on the second \(\delta=B_2-B_3\).
The zero period
\begin{equation}
T_0=hB^{-1}:(X,Y,P,p)\longmapsto
        (P^8p f_0 X,P^6pY,P,p)
\label{iv:k111:eq:NS.5}
\end{equation}
sends \(B_2\) to \(B_1\) and \(B_3\) to \(A\), with the same
physical vector. This is the specific period identification used below.

\paragraph{The two regular native charts.}\phantomsection\label{iv:k111:part:native-charts}

On the first lower facet use its primitive dual characters
\begin{equation}
u_-=pX/Y,\qquad u_+=Y^2/X,\qquad z=Y^{-1}.
\label{iv:k111:eq:NS.6}
\end{equation}
Their inverse is
\begin{equation}
X=u_+^{-1}z^{-2},\quad Y=z^{-1},\quad p=u_-u_+z.
\label{iv:k111:eq:NS.7}
\end{equation}
These inverse torus formulas specify the affine chart by its forward
semigroup generators; negative powers in \cref{iv:k111:eq:NS.7} are used only on the
corresponding torus localization. With \(P\) invertible, the expressions in \cref{iv:k111:eq:NS.6} are
the three regular coordinates of this lower chart. The physical
weights of \((u_-,u_+,z)\) are \((-1,+1,0)\). Define
\begin{equation}
a_\infty=\frac{Pc_q}{\eta}u_-,\qquad
 c_\infty=\eta u_+,\qquad z=z.
\label{iv:k111:eq:NS.8}
\end{equation}
Then \(q=z a_\infty c_\infty\). Given \((s,z,a_\infty,c_\infty)\),
first compute that literal \(q\), recover \((P,p)\) by \cref{iv:k111:eq:NS.2}, and set
\begin{equation}
u_-=\frac{\eta}{Pc_q}a_\infty,\qquad
 u_+=\eta^{-1}c_\infty.
\label{iv:k111:eq:NS.9}
\end{equation}
Both compositions are identities, including their dependence on
\(q\). In particular the coefficients in \cref{iv:k111:eq:NS.9} are evaluated at the
recovered source point.

On the second lower facet use its primitive dual coordinates
\begin{equation}
u_A=pY,\qquad u_2=Y/X,\qquad u_3=X/Y^2,
\label{iv:k111:eq:NS.10}
\end{equation}
with inverse \(X=u_2^{-2}u_3^{-1}\),
\(Y=u_2^{-1}u_3^{-1}\), \(p=u_Au_2u_3\).
Their physical weights are \((0,+1,-1)\).
Apply the full period in \cref{iv:k111:eq:NS.5} before comparing with the first chart.
The resulting native coordinates are
\begin{equation}
Z=P^6u_A,\qquad
 a_0=P^{-3}c_q f_0\eta^{-1}u_3,\qquad
 c_0=\eta P^{-2}f_0^{-1}u_2.
\label{iv:k111:eq:NS.11}
\end{equation}
Again \(q=Za_0c_0\). Its full inverse, after the same base
recovery from \((s,q)\), is
\begin{equation}
u_A=P^{-6}Z,\quad
 u_2=P^2 f_0\eta^{-1}c_0,\quad
 u_3=P^3\eta(c_qf_0)^{-1}a_0.
\label{iv:k111:eq:NS.12}
\end{equation}
These are holomorphic inverse maps on the protected outer collar.

On their common localization the complete period in \cref{iv:k111:eq:NS.5} gives
\begin{equation}
u_-^{\infty}=P^2f_0u_Au_3,\qquad
 u_+^{\infty}=P^4f_0^{-1}u_Au_2,\qquad
 z=P^{-6}u_A^{-1}.
\label{iv:k111:eq:NS.13}
\end{equation}
Its inverse is
\begin{equation}
u_A=P^{-6}z^{-1},\quad
 u_2=P^2f_0u_+^{\infty}z,\quad
 u_3=P^4f_0^{-1}u_-^{\infty}z.
\label{iv:k111:eq:NS.14}
\end{equation}
Substitution into \cref{iv:k111:eq:NS.8} and \cref{iv:k111:eq:NS.11} yields the exact two-chart map
\begin{equation}
z=Z^{-1},\qquad a_\infty=Za_0,\qquad c_\infty=Zc_0,
 \qquad Za_0c_0=z a_\infty c_\infty=q.
\label{iv:k111:eq:NS.15}
\end{equation}
This proves the regular native tube and its fixed sphere directly
from the two protected lower facets and their specified period.
The original selected height, the physical circle and every analytic
coefficient are carried by the displayed maps.

On the aligned dense torus the same map reads
\begin{equation}
c_0=ZV_{\rm pt},\qquad
                    a_0=\frac{q}{Z^2V_{\rm pt}}.
\label{iv:k111:eq:NS.16}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.31}
\endgroup
\end{equation}
\cref{iv:k111:eq:NS.8,iv:k111:eq:NS.9,iv:k111:eq:NS.10,iv:k111:eq:NS.11,iv:k111:eq:NS.12,iv:k111:eq:NS.13,iv:k111:eq:NS.14,iv:k111:eq:NS.15} prove its extension to both native vertex charts. They also
specify its inverse at both the zero and pole of \(Z\).

\paragraph{Native point modules and normal derivatives.}\phantomsection\label{iv:k111:part:native-modules}

For source band \(j\), use \(x=Q^jZ\),
\(y=Q^{1-j}/Z\) and the point graph
\(\operatorname{Bl}_{(x,P^2)}(xy=P^3p)\). In the point generators of \hyperref[iv:k111:part:graph]{the graph construction} and the zero generator the coefficient is literally
\begin{equation}
V_{\rm pt}=-P^{-2j}E A_{\rm pt}
 =P^{-2j}c^{-1}E C_{\rm pt}
 =P^{-2j-2}(x-P^2)E_OC_O.
\label{iv:k111:eq:NS.17}
\end{equation}
Here \(C_{\rm pt}=-cA_{\rm pt}\), and \(E,E_O\) are the entire
theta products in \cref{iv:k111:eq:I2P.3} and \cref{iv:k111:eq:I2P.7}. Multiplication of each expression by \(Z\)
gives \(c_0\); its reciprocal module map, with \(q/Z\), gives
\(a_0\). In the other native chart the coefficients are those of
\cref{iv:k111:eq:NS.15}. Thus every point/O graph uses the point/O Cartier module
and its inverse. The zero-section coefficient contains the factor \(P^{-2}\). The use of \(\eta\) in \cref{iv:k111:eq:NS.8,iv:k111:eq:NS.9,iv:k111:eq:NS.10,iv:k111:eq:NS.11,iv:k111:eq:NS.12} comes from
\(V_{\rm pt}=\eta V_{\rm reg}\); it cancels in \cref{iv:k111:eq:NS.17} only by that
exact stated module equality.

The original point periods are
\begin{equation}
h:(Z,V_{\rm pt})\mapsto(P^3pZ,P^2V_{\rm pt}),\qquad
 B:(Z,V_{\rm pt})\mapsto(P^{-3}Z,P^{10}pf_0V_{\rm pt}).
\label{iv:k111:eq:NS.18}
\end{equation}
Under the map in \cref{iv:k111:eq:NS.16} their complete native forms are
\begin{equation}
\begin{aligned}
 h:&(Z,a_0,c_0)\mapsto
 (P^3pZ,P^{-8}p^{-2}a_0,P^5p c_0),\\
 B:&(Z,a_0,c_0)\mapsto
 (P^{-3}Z,P^{-4}p^{-1}f_0^{-1}a_0,P^7pf_0c_0).
 \end{aligned}
\label{iv:k111:eq:NS.19}
\end{equation}
Their products are \(q\), and their inverses divide by the same
full factors at the unchanged \((P,p)\). In particular
\begin{equation}
\begin{aligned}
 B^{-1}:&(P^3Z,P^4pf_0a_0,P^{-7}p^{-1}f_0^{-1}c_0),\\
 hB^{-1}:&(P^6pZ,P^{-4}p^{-1}f_0a_0,P^{-2}f_0^{-1}c_0).
 \end{aligned}
\label{iv:k111:eq:NS.20}
\end{equation}
These squares include both native charts through \cref{iv:k111:eq:NS.15}. The
source-band change and point-module factors are given exactly in \cref{iv:k111:eq:I2P.8,iv:k111:eq:I2P.9};
the selected-height powers at \(p=0\) are the displayed powers of \(p\).
Their continuation there is the named period map between the
appropriate affine charts, including \cref{iv:k111:eq:NS.13,iv:k111:eq:NS.14}.

The original four-form is
\begin{equation}
\Omega_{\rm orig}=\frac{2J_{ts}}{a_T}P\,
 dP\wedge dp\wedge d\log X\wedge d\log Y.
\label{iv:k111:eq:NS.21}
\end{equation}
Using \(X=\eta Z/c_0\), \(Y=Z\), the derivatives of \(\eta\)
wedge to zero against the two original base differentials. \cref{iv:k111:eq:NS.2} and
\(q=Za_0c_0\) then give, with the displayed orders of coordinates,
\begin{equation}
\Omega_{\rm orig}=\frac2{a_T}\,ds\wedge dZ\wedge da_0\wedge dc_0
 =-\frac2{a_T}\,ds\wedge dz\wedge da_\infty\wedge dc_\infty.
\label{iv:k111:eq:NS.22}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.32}
\endgroup
\end{equation}
The last sign is the determinant of \cref{iv:k111:eq:NS.15}, namely \(-1\).
The form contains the full unit \(a_T\) and these signs. At the interior
\(P=0\) divisors the original orders are
\(2r+z-1\); \cref{iv:k111:eq:NS.22} is the volume formula on the protected outer collar.

For each of the thirty-one resolved moving-star charts, form its
ordered ray matrix and inverse. Align
the second face by \cref{iv:k111:eq:NS.5}. In the aligned lattice the normal characters
for the zero native chart are
\begin{equation}
m_-=(1,-2,1,1),\qquad m_+=(-1,1,0,0),
\label{iv:k111:eq:NS.23}
\end{equation}
with coefficient units \(c_q\eta^{-1}f_0^n\) and
\(\eta f_0^{-n}\), respectively, where \(n=0\) on the first
face and \(n=1\) after \cref{iv:k111:eq:NS.5}. The matrix in \cref{iv:k111:eq:NS.5} carries all P powers;
the remaining unit column is precisely the displayed one. For the
infinity native chart add \((0,1,0,0)\) to both rows. Evaluating
these rows on each cone gives the full tangent monomial
coefficient of its two normal derivatives. On the two normal columns
the rows are exactly \((1,0)\) and \((0,1)\), in physical order
\((-1,+1)\). Both P and the native fixed-curve coordinate have
zero normal order; p contains the product of the two normals.
Consequently derivatives of the full base units have zero first
normal term on the fixed surface. This proves that the coefficient matrix is its normal derivative.

More explicitly, let \((v_-,v_+)\) be the two local normal
coordinates of one chart, in physical order \((-1,+1)\),
and let \(e_-,e_+\) be the full tangent monomials and units obtained
from \cref{iv:k111:eq:NS.23}. In the positive complex coefficient convention the
resolved-to-held-Cox derivative is
\begin{equation}
N_\theta^+=G_0(Z)\operatorname{diag}(\overline{e_-},e_+),
 \qquad G_0(Z)=\begin{pmatrix}1&-Z\\\bar Z&1\end{pmatrix}
\label{iv:k111:eq:NS.23a}
\end{equation}
on the zero native chart. On the other chart replace \(G_0\) by
\(G'_0(z)=\left(\begin{smallmatrix}\bar z&-1\\1&z\end{smallmatrix}\right)\)
and use the two infinity rows. The identity
\(G'_0(1/Z)\operatorname{diag}(\bar Z,Z)=G_0(Z)\)
is the exact normal overlap. The full transported Hermitian norm is
used on its sphere. These maps define \(N_\theta\) on the outer boundary; a tangent monomial with nonzero central divisor
remains that divisor in the interior atlas.

The quotient source fan and its thirty-one native normal charts
are used in \hyperref[iv:k111:part:moving-euler]{the moving-surface calculation}.  Its thirty compact
rays and two horizontal rays cover the marked half-plane once.  The
twenty-nine ordinary sum-of-neighbor blowdowns, with their
reciprocal source and normal maps, end at the same original three-ray
fan of the native sphere times its P disc.

\paragraph{The native endpoint.}\phantomsection\label{iv:k111:part:native-endpoint}

Put \(\mathcal A=(c_q/f_0)^4\) and \(\beta_2=\eta^6t^{-3}\).
The ordinary forward arrow has the factorization
\begin{equation}
D_{\rm ord}^4=B^4R_4,\qquad
 R_4=(P^{12}Z,\lambda^{-4}\beta_2^{-4}V_{\rm pt}).
\label{iv:k111:eq:SI2.33}
\end{equation}
Since \(\lambda\beta_2=P^9f_0/c_q\), the point-coordinate endpoint is
\begin{equation}
E:(Z,V_{\rm pt})\mapsto(P^{12}Z,P^{-36}\mathcal A V_{\rm pt}).
\label{iv:k111:eq:NS.24}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RB.25a}
\endgroup
\end{equation}
Conjugation by the two native maps proved above gives
\begin{equation}
E_0:(Z,a_0,c_0)\mapsto
 (P^{12}Z,P^{12}\mathcal A^{-1}a_0,P^{-24}\mathcal A c_0),
\label{iv:k111:eq:NS.25}
\end{equation}
\begin{equation}
E_\infty:(z,a_\infty,c_\infty)\mapsto
 (P^{-12}z,P^{24}\mathcal A^{-1}a_\infty,
                         P^{-12}\mathcal A c_\infty).
\label{iv:k111:eq:NS.26}
\end{equation}
Both preserve the literal height, and \cref{iv:k111:eq:NS.15} conjugates one to the
other. All inverses use the reciprocal functions at the same source
point. For the positive spinor \((\overline{a_0},c_0)\) the full
normal matrix is
\(\operatorname{diag}(\overline{P}^{12}\overline{\mathcal A}^{-1},
P^{-24}\mathcal A)\). Its determinant phase is therefore
\begin{equation}
(P/|P|)^{-36}(\mathcal A/|\mathcal A|)^2.
\label{iv:k111:eq:NS.27}
\end{equation}
The full constant and based-unit phases remain in this equality.
On the selected fixed locus \(s=-P/u_s(P,0)\), the original positive
source meridian has positive degree one in P. The entire unit
\(\mathcal A(P,0)\) has its chosen logarithm relative to its nonzero
constant. Thus \cref{iv:k111:eq:NS.27} has winding \(-36\) in these native
normal frames. Its use in a cap requires the exact Cox product below.

\paragraph{The point-coordinate localization.}\phantomsection\label{iv:k111:part:native-comparison}

On the common localization, use point coefficients satisfying
\begin{equation}
c_N=V_{\rm pt},\quad a_N=q/(ZV_{\rm pt}),\qquad
 a_0=Z^{-1}a_N,\quad c_0=Zc_N.
\label{iv:k111:eq:NS.38}
\end{equation}
This is the exact morphism relating the two coefficient systems on
that localization. At the regular native point \(Z=0,a_0=0,c_0=1\),
the inverse expression \(c_N=c_0/Z\) has a pole. Hence this
coordinate isomorphism has domain \(Z\ne0\).
\cref{iv:k111:eq:NS.8,iv:k111:eq:NS.9,iv:k111:eq:NS.10,iv:k111:eq:NS.11,iv:k111:eq:NS.12,iv:k111:eq:NS.13,iv:k111:eq:NS.14,iv:k111:eq:NS.15} supply the regular extension selected by the protected
lower atlas.

In positive normal coefficients the common-locus comparison is
\(S_+(Z)=\operatorname{diag}(\bar Z^{-1},Z)\). Its directed endpoint
square is
\begin{equation}
S_+(P^{12}Z)
 \operatorname{diag}(\bar P^{24}\bar{\mathcal A}^{-1},
                         P^{-36}\mathcal A)
 S_+(Z)^{-1}
 =\operatorname{diag}(\bar P^{12}\bar{\mathcal A}^{-1},
                         P^{-24}\mathcal A).
\label{iv:k111:eq:NS.39}
\end{equation}
The displayed conjugation carries determinant phase
\((P/|P|)^{-60}(\mathcal A/|\mathcal A|)^2\) in the point
coefficients to \((P/|P|)^{-36}(\mathcal A/|\mathcal A|)^2\)
in the regular native coefficients. For the point-coordinate Cox lift
\((a_0,a_1,c_0,c_1)\mapsto(a_0,Aa_1,(AD)^{-1}c_0,Dc_1)\),
the source-cut mismatch \((A,D)=(e^{-6\pi i\rho},e^{-6\pi i\rho})\)
acts by
\begin{equation}
q_H\longmapsto e^{3\pi i\rho}q_He^{9\pi i\rho}.
\label{iv:k111:eq:SI2.36}
\end{equation}
The native conjugation in \hyperref[iv:k111:part:parameters]{the parameter
rectangle} changes its second factor to \(e^{15\pi i\rho}\), as
proved by the full Cox matrix there. Both half-phase factors at each
integer seam have the same sign.

\paragraph{The native cut collar.}\phantomsection\label{iv:k111:part:cut}

Use the original height \(q\) and functions

\begin{equation}
Q=P^3p,\quad q=Pp c_q,\quad
 s=P(p-1)/u_s,\quad t=Pu_t,\quad
 f_0=(p-1)^{12}\frac{\lambda_0c_q\eta^6}{u_s^{12}u_t^3},
 \qquad {\cal A}=(c_q/f_0)^4.
\label{iv:k111:eq:NC.1}
\end{equation}

Here \(\eta\) includes the theta derivative and \(\eta(0)=-1\). All
functions and their reciprocals are evaluated at the original source
point recovered by the inverse of \cref{iv:k111:eq:NS.2}. On the protected outer source
collar P is nonzero and each displayed unit is nonzero. The regular
native charts of \hyperref[iv:k111:part:native-charts]{the two-facet construction} satisfy

\begin{equation}
q=Za_0c_0=z a_\infty c_\infty,\qquad
 z=Z^{-1},\quad a_\infty=Za_0,\quad c_\infty=Zc_0.
\label{iv:k111:eq:NC.2}
\end{equation}

The endpoint and its inverse in these charts are

\begin{equation}
E_0=(P^{12}Z,P^{12}{\cal A}^{-1}a_0,
                         P^{-24}{\cal A}c_0),\qquad
 E_0^{-1}=(P^{-12}Z,P^{-12}{\cal A}a_0,
                         P^{24}{\cal A}^{-1}c_0),
\label{iv:k111:eq:NC.3}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.33}
\endgroup
\end{equation}
\begin{equation}
E_\infty=(P^{-12}z,P^{24}{\cal A}^{-1}a_\infty,
                            P^{-12}{\cal A}c_\infty).
\label{iv:k111:eq:NC.4}
\end{equation}

These formulas fix s and q. Multiplying their three coordinate
factors gives one; composing either direction with \cref{iv:k111:eq:NC.2} proves the
whole overlap square, including the full analytic functions. Their
inverses use the reciprocal factors at the same recovered source
point. \cref{iv:k111:eq:NS.8,iv:k111:eq:NS.9,iv:k111:eq:NS.10,iv:k111:eq:NS.11,iv:k111:eq:NS.12,iv:k111:eq:NS.13,iv:k111:eq:NS.14} already prove their regular extension at both native
vertices, so the dense expressions \(c_{0}=Z V_{\rm pt}\) and \(a_{0}=q/(Z^{2} V_{\rm pt})\) are
used here with those extending chart maps.

Cut the positive original s circle. Choose its continuous logarithm
of P and the based logarithm of the unit \(\mathcal A\) on this cut. For a smooth
\(\chi(\theta)\) constant zero on the initial collar and constant one on
the terminal collar, set

\begin{equation}
\alpha_\theta=\exp[-\chi(\theta)\operatorname{Log}(P^{12})],
 \qquad
 \beta_\theta=\exp[-\chi(\theta)
                          \operatorname{Log}(P^{-24}{\cal A})].
\label{iv:k111:eq:NC.5}
\end{equation}

The logarithms include their constant values and their entire source
dependence. Define

\begin{equation}
C_\theta^0(Z,a_0,c_0)=
 (\alpha_\theta Z,(\alpha_\theta\beta_\theta)^{-1}a_0,
                                             \beta_\theta c_0),
\label{iv:k111:eq:NC.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.34}
\endgroup
\end{equation}
\begin{equation}
C_\theta^\infty(z,a_\infty,c_\infty)=
 (\alpha_\theta^{-1}z,\beta_\theta^{-1}a_\infty,
                              \alpha_\theta\beta_\theta c_\infty).
\label{iv:k111:eq:NC.7}
\end{equation}

\cref{iv:k111:eq:NC.2} intertwines these maps exactly. Both fix q; hence the inverse
recovers that same q, recovers P,p from s,q, and divides by precisely
the written factors. This proves both compositions as maps of the
original source and the line modules. The endpoint values are
\(C_{0}=1\) and \(C_{1}=E^{-1}\). On the following cut define \(C_{\theta+1} E=C_\theta\).
Because \(\chi\) is constant on collars, this is an equality of full
collar maps and all their endpoint derivatives.

The real vector field of \cref{iv:k111:eq:NC.6} has holomorphic-coordinate part

\begin{equation}
(\partial_\theta\log\alpha)Z\partial_Z
 -(\partial_\theta\log(\alpha\beta))a_0\partial_{a_0}
 +(\partial_\theta\log\beta)c_0\partial_{c_0}.
\label{iv:k111:eq:NC.8}
\end{equation}

It annihilates q by direct differentiation. \cref{iv:k111:eq:NC.7} gives the same field
on the other vertex chart. Add the prescribed parameter-horizontal
lift fixing q, and multiply only this vertical correction by a smooth
physical-circle-invariant cutoff equal to one on the protected tube
and zero off a slightly larger tube. Its support is disjoint from the
good cap, its annular interface and the outer source boundary. The
real field is smooth on the compact cut fibres; its ordinary flow and
backward flow exist for the full compact parameter interval. They
give the exact map in \cref{iv:k111:eq:NC.6} on the smaller tube and the prescribed
unchanged comparison on each protected interface. The field commutes
with the physical action because its coefficients depend on the
invariant s,q and its coordinate weights are diagonal.

Thus this is an interval identification of the family and its
line bundles. The finite cap has the full square
\eqref{iv:k111:eq:ASI2.30}.

The root chart shift by four, its three chronological comparisons,
the point correction at each step, every sector integer and the
finite character are those of \hyperref[iv:k111:part:cap]{the cubic cap} and
\hyperref[iv:k111:part:native-endpoint]{the native endpoint}, since the flow
is the identity on that interface. The physical scalar of winding
thirty remains the full comparison in \cref{iv:k111:eq:ASI2.59}. In particular this collar
construction preserves that full physical scalar.

\paragraph{The Hopf cap and its inverse.}\phantomsection\label{iv:k111:part:hopf}

Use the right-complex coefficient and the other sphere chart

\begin{equation}
T_Z=\begin{pmatrix}1&-\overline Z\\ Z&1\end{pmatrix},\quad
 q_H=T_Z(a_0,\overline{c_0})^t,\qquad
 T'_z=\begin{pmatrix}z&-1\\1&\overline z\end{pmatrix}.
\label{iv:k111:eq:NC.10}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.35}
\label{iv:k111:eq:NS.33}
\endgroup
\end{equation}

The literal identity
\(T'_{1/Z} \operatorname{diag}(Z,\overline{Z})=T_Z\) proves that both expressions give the same
held quaternion. The physical circle acts by its inverse right
phase. In this coefficient the entire first-normal map of \cref{iv:k111:eq:NC.6} is

\begin{equation}
G_\theta(Z)=T_{\alpha_\theta Z}
 \operatorname{diag}((\alpha_\theta\beta_\theta)^{-1},
                                      \overline{\beta_\theta})
 T_Z^{-1}.
\label{iv:k111:eq:NC.11}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.36}
\endgroup
\end{equation}

In \cref{iv:k111:eq:NC.11} \(\alpha\) and \(\beta\) are their restrictions to \(q=0\). Their
normal derivatives vanish at the fixed surface: \(q=Za_0c_0\) has zero
first normal differential there and P,p are functions of s,q.
Thus \cref{iv:k111:eq:NC.11} is the full first-normal derivative, including the
original source units. Its determinant is nonzero and its inverse
is the reversed matrix product at the recovered point. On the other
sphere chart the identity in \cref{iv:k111:eq:NC.10} and \cref{iv:k111:eq:NC.7} give exactly this same
matrix. It is smooth at infinity; the other chart gives there the
diagonal value \(\operatorname{diag}(\overline{\alpha \beta},\beta^{-1})\). Sphere normalization
uses the transported Hermitian norm. The inverse applies \(G^{-1}\) and
then normalizes, so both sphere compositions are identities.

Represent the closed three-ball as the trace-one positive
semidefinite Hermitian matrices Y. Its boundary point is

\begin{equation}
Y_Z=\frac1{1+|Z|^2}
       \begin{pmatrix}|Z|^2&Z\\\overline Z&1\end{pmatrix}.
\label{iv:k111:eq:NC.12}
\end{equation}

Put \(D_\theta=\operatorname{diag}(\alpha_\theta|_{q=0},1)\). The ball map is

\begin{equation}
\Psi_{D_\theta}(Y)=
 \frac{D_\theta YD_\theta^*}
      {\operatorname{tr}(D_\theta YD_\theta^*)}.
\label{iv:k111:eq:NC.13}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.37}
\endgroup
\end{equation}

The denominator is positive on the whole ball: D is invertible and
Y is nonzero positive semidefinite. Its inverse is \(\Psi_{D^{-1}}\), as
direct substitution shows. It preserves rank, and on rank-one \(Y_Z\)
it is \(Y_{\alpha Z}\). Composition is \(\Psi_D \Psi_F=\Psi_{DF}\), including
the normalization factors. Hence \cref{iv:k111:eq:NC.13} has exactly the boundary
source map and its directed endpoint seam.

Write \(Y=I/2+r H\) with \(\operatorname{tr} H=0\) and H on the unit direction sphere. Let
\(\tau(r)\) be smooth, zero near \(r=0\) and one near the boundary. In \cref{iv:k111:eq:NC.11}
replace \(\alpha\),\(\beta\) by

\begin{equation}
\exp(\tau(r)\log\alpha),\qquad
 \exp(\tau(r)\log\beta),
\label{iv:k111:eq:NC.14}
\end{equation}

using the fixed cut logarithms and the sphere direction H for Z.
This defines \(\widehat G_\theta(Y)\). It is independent of direction near
the centre because it is the identity there. Away from the centre,
the exact other-chart identity in \cref{iv:k111:eq:NC.10} proves smoothness across
the infinity direction. Every factor is invertible; the inverse
product is smooth by the same statements. The full cap map is

\begin{equation}
\widehat C_\theta(Y,q_H)=
 \left(\Psi_{D_\theta}(Y),
 \frac{\widehat G_\theta(Y)q_H}
      {\|\widehat G_\theta(Y)q_H\|}\right).
\label{iv:k111:eq:NC.15}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.38}
\endgroup
\end{equation}

Its inverse first recovers Y by \(\Psi_{D^{-1}}\) and then uses the inverse
matrix at that recovered Y. This order proves the two compositions
even though \(\widehat G\) varies with Y. It restricts to \cref{iv:k111:eq:NC.6,iv:k111:eq:NC.7,iv:k111:eq:NC.8,iv:k111:eq:ASI2.30,iv:k111:eq:NC.10,iv:k111:eq:NC.11} on the
common sphere boundary. The forward cap seam is the map

\begin{equation}
\widehat E=\widehat C_1^{-1}\widehat C_0.
\label{iv:k111:eq:NC.16}
\end{equation}

It restricts to \cref{iv:k111:eq:NC.3,iv:k111:eq:NC.4} with the full source and line functions.
The equality \(\widehat C_{1} \widehat E=\widehat C_{0}\) proves that \(\widehat C\) identifies this
specific ball/sphere mapping torus with the product cap. The inverse
is the inverse just constructed on the cut and agrees at the seam.
Thus the construction fixes the cap product, its source ball and
its normal sphere.

\paragraph{The resolved normal derivative on the cap.}\phantomsection\label{iv:k111:part:normal-cap}

On each of the thirty-one resolved moving-star charts let
\((v_{\rm minus},v_{\rm plus})\) be the local normal coordinates in physical order
\((-1,+1)\). \cref{iv:k111:eq:NS.23} evaluates the original native coefficient characters
on the cone and obtains their tangent monomials and
full units \(e_{\rm minus},e_{\rm plus}\). Their normal exponents are exactly the
two standard basis vectors, so the map is the derivative.
In particular the point/O formulas in \cref{iv:k111:eq:NS.17} and the full \(T_{0}\) period are
carried in those coefficients, including the source-band powers and the factor at O. In positive complex coefficients the exact map is

\begin{equation}
N_\theta^+=G_0(Z)
          \operatorname{diag}(\overline{e_-},e_+),\qquad
 G_0(Z)=\begin{pmatrix}1&-Z\\\overline Z&1\end{pmatrix},
\label{iv:k111:eq:NC.17}
\end{equation}

and on the other native chart it uses

\begin{equation}
G_1(z)=\begin{pmatrix}\overline z&-1\\1&z\end{pmatrix},
 \qquad G_1(1/Z)\operatorname{diag}(\overline Z,Z)=G_0(Z).
\label{iv:k111:eq:NC.18}
\end{equation}

The two charts and the native-coordinate inverses in \cref{iv:k111:eq:NS.9} and \cref{iv:k111:eq:NS.12} prove agreement
on every common localization. The meromorphic tangent monomials at
interior divisors keep their divisor orders; \cref{iv:k111:eq:NC.17} is used as
an invertible boundary map where P is nonzero.

Let \(N_\theta\) be the corresponding right-complex map before conjugating
its coefficient pair. The map from the resolved normal sphere into
the cut family is \(B_\theta=C_\theta^{-1} N_\theta\). Composing the
specified cap map, in its order and at its source point,
gives

\begin{equation}
\widehat C_\theta B_\theta=N_\theta.
\label{iv:k111:eq:NC.19}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.39}
\endgroup
\end{equation}

Its inverse equality is \(B_\theta^{-1} \widehat C_\theta^{-1}=N_\theta^{-1}\). The
base equality follows from \cref{iv:k111:eq:NC.13}, and the full normal equality
follows from \cref{iv:k111:eq:NC.11} and \cref{iv:k111:eq:NC.15}. Conjugating the two right-complex
coefficient columns gives the same identity for the positive complex
rank-two bundle in \cref{iv:k111:eq:NC.17}. Thus the completed bundle has precisely the
periodic full \(N_\theta\) as its clutch in the product cap of \cref{iv:k111:eq:NC.16}.
Every P power and unit of C, B and \(\widehat C\) has occurred in a displayed
map and its inverse before this exact cancellation.

\paragraph{The oriented cap replacement.}\phantomsection\label{iv:k111:part:cap-bordism}

The fixed surface in the cap product is \(C_{0}=-D^3_Z\times S^1_P\). Take
\(C=\mathbb P^1_Z\times D^2_P\) with its product orientation. The oriented product
boundary is

\begin{equation}
\partial(D^3_Z\times D^2_P)=C+C_0.
\label{iv:k111:eq:NC.20}
\end{equation}

Round the corner in its two radial coordinates. Attach its rounded
facet to the boundary collar of the resolved fixed surface times an
interval. Carry the exact map N of \cref{iv:k111:eq:NC.19} constantly across that
interval, with its full inverse. Over \(D^3\times D^2\) the positive
rank-two bundle is trivial in the conjugated held Cox frame. This
constructs a compact smooth five-dimensional bundle bordism from
the cap-completed fixed surface and normal bundle to the
closed replacement \(F_{\rm star}-C\) and its attached bundle. Equality of
their \(c_2\) and \(c_1^2\) follows by extending a Hermitian connection
over this explicit bundle bordism and applying Stokes to its closed
characteristic forms.

On the C face the two ordered line subspaces in that frame are
\(C(1,\overline{Z})\) and \(C(-Z,1)\). \cref{iv:k111:eq:NC.18} gives their coefficient transitions
\(\overline{Z}\) and \(Z\), so their first Chern numbers on the complex Z sphere
are respectively +1 and -1. Retain these exact subspaces on the
replacement face. The diagonal derivative coefficients in \cref{iv:k111:eq:NC.17}
preserve them and therefore glue the two positive normal lines.

For a P-disc radius epsilon, the opposite face -C has the coordinate
\(\omega=\overline{\xi}/\epsilon^{2}\) on its abstract disc. This real map has negative
determinant and equals 1/P on the common boundary \(\xi=P\). Thus -C
has its \(\omega\)-complex orientation. The closed replacement is the
twenty-nine-fold blowup of \(\mathbb P^1_Z\times \mathbb P^1_{\rm parameter}\) given by the
source fan and chronological coordinate blowup maps in
\hyperref[iv:k111:part:moving-euler]{the moving-surface calculation}.
All twenty-nine centres lie in the original P disc. The meromorphic normal
dual sections and their chart inverses determine the divisor lines
on these blowups and enter the intersection calculation.

The sign of each parameter degree is fixed by this attachment.
For the boundary coefficient arrow \(z_{\rm cap}=P^n z_F\), the meromorphic
section with coefficient one on the original disc has coefficient
\(\omega^{-n}\) on the opposite parameter chart. Its divisor has degree -n. For a
conjugated P coefficient, \(\overline{P}=P^{-1} |P|^{2}\) on the boundary; the
positive modulus has its real logarithm and extends by the
explicit nonzero homotopy. This proves the sign convention directly
for the arrows in \cref{iv:k111:eq:NC.17}.

For completeness every unit \(u(P)\) used in these normal coefficients
has its nonzero value \(u(0)\) and a unique based logarithm \(L(P)\)
on the source disc: \(u(P)=u(0)\exp L(P)\). The coefficient path
\(u(0)\exp(t L(P))\) and its reciprocal are invertible throughout. On
the cap it extends by the radial cutoff of \cref{iv:k111:eq:NC.14} in the global
projector onto the corresponding line subspace in \cref{iv:k111:eq:NC.18}. This is smooth
at the ball centre and has the reciprocal exponential as inverse.
The constant value remains in the attached frame. Therefore these
full units have zero parameter degree by the extending bundle map.
The meromorphic P and Z characters have the divisor orders computed in the thirty-one-chart
calculation in \hyperref[iv:k111:part:moving-euler]{the moving surface}.

\paragraph{The moving reference and its cap.}\phantomsection\label{iv:k111:part:reference-moving}

Use the fixed-source selected functions of \hyperref[iv:k111:part:reference-source]{the scalar reference}:
\begin{equation}
Q=\kappa q,\quad \alpha=P^2,\quad g=P^{-3},\quad
 \Gamma=\lambda_0\eta^6t^{-3}.
\label{iv:k111:eq:reference-moving:1}
\end{equation}
Here the original source parameter equals \(s_*\ne0\), and the
independent scalar-disc coordinate is \(\sigma\), with suspension
\(\lambda_0\sigma^{12}\). The complete source and line maps
are given exactly in \cref{iv:k111:eq:RB.2} and \cref{iv:k111:eq:RB.16,iv:k111:eq:RB.17}, with their genuine Cartier frames.

Take the y-factor chart of \cref{iv:k111:eq:RB.13} with \(i=j=0\). Then
\begin{equation}
Z=x_0,\quad q=Zu_yv_y,\quad
 V_{\rm pt}=\sigma^{12}Z u_y.
\label{iv:k111:eq:reference-moving:2}
\end{equation}
Its regular native coefficients are
\begin{equation}
c_R=Z^{-1}V_{\rm pt}=\sigma^{12}u_y,\qquad
 a_R=q/V_{\rm pt}=\sigma^{-12}v_y,
 \qquad q=Za_Rc_R.
\label{iv:k111:eq:MN.9}
\end{equation}
The powers in \cref{iv:k111:eq:MN.9} are boundary coefficient maps at nonzero scalar
radius. The resolved normal variables \(u_y,v_y\) themselves
remain regular at \(\sigma=0\).

On the x-factor chart of band \(i=-1,j=0\), put
\begin{equation}
z=\kappa\bar y_{-1}=Z^{-1},\qquad
 c_{R,\infty}=\sigma^{12}u_x,\qquad
 a_{R,\infty}=\kappa^{-1}\sigma^{-12}v_x.
\label{iv:k111:eq:MN.10}
\end{equation}
The exact overlap in \cref{iv:k111:eq:RB.17a}, including its inverse, gives
\begin{equation}
u_y'=Z^{-1}u_x,\qquad v_y'=(\kappa Z)^{-1}v_x,
\qquad
 (a_{R,\infty},c_{R,\infty})=Z(a_R,c_R).
\label{iv:k111:eq:MN.11}
\end{equation}
Both native products are q. The inverse recovers q first, then
the same \(P(q),\kappa(q),\Gamma(q),\eta(q)\) and the
displayed reciprocal coefficients. Thus this is the regular
reference native sphere, derived before any numerical comparison.

Changes of source or chain representative use the full period maps above.
In the genuine point coefficient the period is
\begin{equation}
B_\sigma:(Z,V_{\rm pt})\longmapsto
       (gZ,\sigma^{12}q\Gamma V_{\rm pt}).
\label{iv:k111:eq:reference-moving:6}
\end{equation}
For the target label \(j+1\), division by
\((\sigma^{12}q)^{j+1}\) gives \(U_{j+1}'=\Gamma U_j\),
and the reciprocal coordinate gives \(W_{j+1}'=\Gamma^{-1}W_j\).
Thus the original q factor cancels only through this literal chain
arrow. At \(q=0\) its two resolved continuations are given exactly in \cref{iv:k111:eq:RB.17}.
The h map has \(i\mapsto i+1\) and line coefficient \(\alpha\).
The B map has \(j\mapsto j+1\), source coefficients
\((g,g^{-1})\), and the normals in \cref{iv:k111:eq:RB.17}. Their inverses carry
the same full \(\alpha,g,\Gamma,\kappa\) at the inverse source
point. On the moving fixed surface \(q=0\) these are nonzero constants
on the scalar disc. Thus their logarithms extend over that
disc, while the powers \(\sigma^{-12},\sigma^{12}\) in
\cref{iv:k111:eq:MN.9,iv:k111:eq:MN.10} remain unchanged. The twelve other scalar-source pieces
are disjoint by the explicit \(v_{12}\ne0\) overlap of \cref{iv:k111:eq:RB.15};
none of them is included in this moving surface.

Its cap is the \hyperref[iv:k111:part:cut]{native collar}, \hyperref[iv:k111:part:hopf]{Hopf cap} and
\hyperref[iv:k111:part:normal-cap]{normal derivative} applied to \cref{iv:k111:eq:MN.9,iv:k111:eq:MN.10,iv:k111:eq:MN.11}. The point endpoint is
\begin{equation}
(Z,V_{\rm pt})\longmapsto
        (g^{-4}Z,\sigma^{-48}\Gamma^{-4}V_{\rm pt}).
\label{iv:k111:eq:reference-moving:7}
\end{equation}
Its native reference factors are
\begin{equation}
Z\mapsto g^{-4}Z,\quad
 a_R\mapsto\sigma^{48}\Gamma^4a_R,\quad
 c_R\mapsto g^4\sigma^{-48}\Gamma^{-4}c_R.
\label{iv:k111:eq:MN.12}
\end{equation}
Their product is one. Use the full logarithms of
\(g^{-4}\) and \(g^4\sigma^{-48}\Gamma^{-4}\) in the two
cut factors in \cref{iv:k111:eq:NC.5}. The two native chart equations, the q-preserving
velocity and its inverse, the positive Hermitian-ball map and the
whole held-Cox normal matrix are exactly those cap formulas with
these explicitly substituted functions. Their cap seam is
\(\widehat C_1^{-1}\widehat C_0\), and their resolved boundary
map obeys the same full identity \(\widehat C B=N_R\).
The original finite-cap square remains
\(\Phi_{\rho+4}q^4=h_\infty^4\Phi_\rho\), with all root
characters and sector integers, because the cut field is supported
in the selected tube. This constructs the reference\textquotesingle s own cap.

Its positive normal coefficient map is
\(G_0\operatorname{diag}(\overline{\sigma^{-12}},\sigma^{12})\)
in the zero native chart. The infinity chart has the additional
full nonzero coefficient \(\kappa(0)^{-1}\) on the negative line.
That constant and the full point/O units extend by the based-logarithm extension in \hyperref[iv:k111:part:cap-bordism]{the bundle bordism}. Applying the same opposite parameter-disc bundle bordism,
the closed reference replacement is
\(\mathbb P^1\times\mathbb P^1\), and its two ordered line
classes are exactly
\begin{equation}
x_R=h-12u,\qquad y_R=-h-12u.
\label{iv:k111:eq:MN.13}
\end{equation}
In particular
\begin{equation}
x_R^2=-24,\quad x_Ry_R=0,\quad y_R^2=24,\qquad
 c_1(E_R)^2=0,\quad c_2(E_R)=0,\quad p_1(TF_R)=0.
\label{iv:k111:eq:MN.14}
\end{equation}
The same explicit bundle bordism transfers these three characteristic
numbers to the reference chart with its cap. The comparison with
the collision cap uses the complete fan maps below.

\paragraph{The ordered native bases.}\phantomsection\label{iv:k111:part:native-bases}

In the original \((\operatorname{ord}Z,\operatorname{ord}V_{\rm pt})\)
plane at selected height one, the physical edge is
\(0\to(0,1)\). After the literal collision \(T_0\) alignment,
its opposite triangle vertices are \((1,-1)\) and \((-1,2)\).
The reference charts in \cref{iv:k111:eq:MN.9,iv:k111:eq:MN.10} give vertices \((1,1)\) and
\((-1,0)\). Thus the full ordered matrices are
\begin{equation}
P_N=\begin{pmatrix}1&-1\\-1&2\end{pmatrix},\qquad
 P_R=\begin{pmatrix}1&-1\\1&0\end{pmatrix},\qquad
 P_N(1,1)^t=P_R(1,1)^t=(0,1)^t.
\label{iv:k111:eq:MN.15}
\end{equation}
Both determinants are one. Their dense coefficient relation is
\begin{equation}
(Z,a_0,c_0)=(Z,Z^{-2}a_R,Z^2c_R),\qquad
 \begin{pmatrix}1&0\\2&1\end{pmatrix}P_N=P_R.
\label{iv:k111:eq:MN.16}
\end{equation}
At the regular reference vertex \(Z=0,a_R=1,c_R=0\), the displayed
\(a_0\) has a pole. Therefore \cref{iv:k111:eq:MN.16} does not itself supply the
regular vertex or cap identification. The original point/O arrows
cannot remove that pole on this selected node collar: their
numerator/denominator divisors already cancel in the frames
in \cref{iv:k111:eq:NS.17}, and their remaining local factors are nonzero.

Use the full point factors \(A_\rho,D_\rho\) defined in
\cref{iv:k111:eq:ASI2.53}. Their point map is
\((Z,V_{\rm pt})\mapsto(A_\rho Z,D_\rho V_{\rm pt})\), with
inverse \((Z',V'_{\rm pt})\mapsto
(A_\rho^{-1}Z',D_\rho^{-1}V'_{\rm pt})\).
The identities \(a_R=q/V_{\rm pt}\), \(c_R=V_{\rm pt}/Z\)
give its reference-native map
\begin{equation}
(Z,a_R,c_R)\mapsto
       (A_\rho Z,D_\rho^{-1}a_R,(D_\rho/A_\rho)c_R).
\label{iv:k111:eq:MN.17}
\end{equation}
The reciprocal native map is
\((Z',a'_R,c'_R)\mapsto
(A_\rho^{-1}Z',D_\rho a'_R,(A_\rho/D_\rho)c'_R)\).
Both maps preserve \(Za_Rc_R=q\). The earlier names satisfy
\(a_\rho=A_\rho\), \(d_\rho=D_\rho\), by the identical
full logarithms in \cref{iv:k111:eq:ASI2.53}.
Its source-cut mismatch has \(a=e^{-6\pi i\rho}\) and second
native factor one. Its held quaternion is consequently
\(q_H\mapsto e^{3\pi i\rho}q_He^{3\pi i\rho}\), with both
odd endpoint signs. The collision right factor in \cref{iv:k111:eq:ASI2.58} is fifteen;
the exact dense conjugation in \cref{iv:k111:eq:MN.16} accounts for their difference.
Both diagonal products contain the physical quadratic-suspension factor
in \cref{iv:k111:eq:ASI2.59}, by the same pointwise subtraction of the full logarithms.

The source, Cox, line, reference and cap continuation below
compares the complete references in their specified native fans.
The collision bundle is the thirty-one-chart bundle computed in
\hyperref[iv:k111:part:moving-euler]{the moving-surface calculation}; \cref{iv:k111:eq:MN.14} is
its unchanged fixed-source own reference.

\paragraph{Compact fixed components and localization.}\phantomsection\label{iv:k111:part:compact-euler}

For every full cone first compute \(B^{-1}\delta\).  Its nonzero entries
give the physical normal face.  Identify these faces through the complete
internal and period maps before using the second action.  The resulting
generic physical components number 1,664.  Their three endpoint stars are
the full discs or saturated half-plane fans between the two marked
section rays.  The compact corner inventories have 33,847 components at
zero, sixty at one and 337 at infinity.  Each point has its full chart,
each curve its opposite primitive tangent rays, and each surface its full
angularly ordered complete quotient fan.  These give 35,908 compact
physical components.  The remaining thirteen physical owners are exactly
the single moving orbit identified by T0 and the twelve named one-end
lower faces, with the source stabilizers and unit maps above.

Each compact physical component F is stable under the second circle:
the commuting connected torus acts continuously on the finite component
set, hence fixes every component.  Retain its physical normal
bundle E.  Every weight \(w_i\) on E is nonzero.  Therefore
\begin{equation}
\int_F\frac{u^3}{e_{T^2}(E)},\qquad
\int_F\frac{u[p_1(TF)+p_{1,T^2}(E)]}{e_{T^2}(E)}
\label{iv:k111:eq:compact-euler:1}
\end{equation}
are regular at the second parameter \(v=0\), after u is inverted.
Localize the second action inside this F.  The tangent and normal
sequences give
\(N_{H/X}=N_{H/F}+E|_H\) at each second-fixed piece H.  Thus its full
Euler denominator is the product of the second tangent Euler factor and
the physical normal factor.  All v poles cancel in the sum for
this particular F.  The original outward-meridian-one class is
\(u=c_1(U)\), with \(U=M^{-1}\); the Hermitian dual of \cref{night:P3K.68} keeps
the quotient orientation and gives \(c_1(M)=-u\).  The physical pair
is consequently minus the \(u^{-1}\) coefficient of the displayed
two integrals at \(v=0\).  This fixes the sign from the original line
and circle maps before any residue is evaluated.

All common upper rays have positive P height, and every endpoint ray has
positive total base height.  Two such rays cannot span the torus plane
of zero base heights.  The second-fixed pieces consequently have complex
dimension at most one.  For a point put
\(W_i=w_i+\varepsilon a_i\).  Its pair is
\begin{equation}
-1/\prod_iW_i,\qquad-\sum_iW_i^2/\prod_iW_i.
\label{iv:k111:eq:compact-euler:2}
\end{equation}
For a curve with its normal degrees \(d_i\), put
\(W=\prod_iW_i\), \(S=\sum_i d_i/W_i\),
\(Q=\sum_iW_i^2\), \(T=\sum_iW_id_i\).  Its pair is
\begin{equation}
S/W,\qquad(QS-2T)/W.
\label{iv:k111:eq:compact-euler:3}
\end{equation}
These are direct expansions of the preceding Euler factors.  Every
piece is assigned to its physical owner first.  The 67 second-fixed
pieces in the thirteen prescribed noncompact owners remain in their
separate framed calculations below.

There is one generic second-fixed curve for each ordered common cone N.
Its unique endpoint chart has transverse ray \(l_e\) of base multiplicity
one.  The full coefficient clutch is
\begin{equation}
c_e=N^{-1}F_el_e,\qquad d=-c_0-c_1-c_\infty,
\label{iv:k111:eq:compact-euler:4}
\end{equation}
where the endpoint-fan character matrices are
\begin{equation}
F_0=\begin{pmatrix}-1&-1&23i+11j&-i-j\\0&1&3i+3j&3i+2j\\0&0&1&0\end{pmatrix},
\label{iv:k111:eq:compact-euler:5}
\end{equation}
\begin{equation}
F_1=\begin{pmatrix}0&1&23i+11j&12(2i+j)\\-1&0&3i+3j&0\\0&0&1&0\end{pmatrix},
\qquad F_\infty=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&1\end{pmatrix}.
\label{iv:k111:eq:compact-euler:6}
\end{equation}
The zero and one owner words determine their respective i,j.
Each generic column is its permutation column. The p,
\(f_0,c_{12},\eta\) coefficients and inverse factors are those
of the endpoint character maps.  Each corner curve uses its entire two-chart wall
relation.  The whole computation includes all 1,926 generic curves and
52,546 compact corner second-fixed pieces.  It verifies the cancellation
of every negative \(\varepsilon\) coefficient separately for every
compact physical owner.  A second evaluation at \(u=1+\varepsilon\),
\(v=2\varepsilon\), retaining the numerator \(u^3\) or \(up_1\),
gives the same value for every owner.  The complete compact sum is
\begin{equation}
(k_M,\ell_M)_{\rm compact}=(895,139).
\label{iv:k111:eq:compact-euler:7}
\end{equation}

\paragraph{The moving surface calculation.}\phantomsection\label{iv:k111:part:moving-euler}

The moving physical owner has thirty-one full charts.  Align its second
native face by the entire T0 map.  Evaluating the coefficient
characters in \cref{iv:k111:eq:NS.23} in both native frames gives thirty compact source rays, the
two horizontal rays, and both full normal divisors.  Every adjacent
derivative agrees.  The complete source intersection matrix and a second
calculation by twenty-nine chronological ordinary source blowdowns give
\begin{equation}
D_-^2=-309,\quad D_-D_+=293,\quad D_+^2=-305,
\qquad hD_-=-4,\quad hD_+=5.
\label{iv:k111:eq:moving-euler:1}
\end{equation}
Every contracted ray is the sum of its current neighbors.  Its maps are
\((u,w)\mapsto(u,uw)\) and \((u,w)\mapsto(uw,w)\), with the reciprocal localizations and normal coefficient powers.  The marked
endpoint is the native sphere times the original P disc.

Attach the Hopf cap through the full derivative
\(N^+_\theta=G_0\operatorname{diag}(\overline{e_-},e_+)\).
The two native chart matrices obey \cref{iv:k111:eq:NC.18}.  With
\(B_\theta=C_\theta^{-1}N_\theta\), the cap map satisfies
\(\widehat C_\theta B_\theta=N_\theta\) and the reversed inverse
identity.  \cref{iv:k111:eq:NC.20}'s rounded \(D^3\times D^2\) bordism therefore carries
this specified cap-completed bundle to the closed replacement with the
same full derivative clutch.  Its ordered positive line classes are
\(x=h+D_-\), \(y=-h-D_+\).  The twenty-nine blowups give
\begin{equation}
x^2=-317,\quad xy=-294,\quad y^2=-295,
\qquad(c_1^2,c_2,p_1(TF))=(-1200,-294,-87).
\label{iv:k111:eq:moving-euler:2}
\end{equation}
Each base unit uses its nonzero constant and the based-logarithm
extension in \cref{iv:k111:eq:NC.14}, with its reciprocal.  The reference uses its original own
cap and has \(c_1^2=c_2=p_1=0\).  The physical Euler denominator in
\cref{iv:k111:eq:ASI2.41} gives the moving-minus-own-reference pair
\begin{equation}
(-906,-111).
\label{iv:k111:eq:moving-euler:3}
\end{equation}

\paragraph{The reference fans and their periods.}\phantomsection\label{iv:k111:part:fan-periods}

Write \(q=t-t_c(s_*)\) and use the fixed-source functions

\begin{equation}
\begin{gathered}
 Q=\kappa q,\quad \kappa=P^2/c_q,\quad \alpha=P^2,\quad g=P^{-3},\\
 \eta=a_T\Theta'_Q(1)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2},\qquad
 \Gamma=\lambda_0\eta^6t^{-3},\qquad \Lambda=\sigma^{12}\Gamma .
 \end{gathered}
\label{iv:k111:eq:RFB.2}
\end{equation}

On the selected neighbourhood of this fixed source, all functions
except the displayed \(q\) and \(\sigma\) factors are nonzero
holomorphic functions of the original \(q\). Their logarithms are
chosen on one common smaller \(q\)-disc. In particular the suspension coefficient
\(\Lambda=\sigma^{12}\lambda_0\eta^6t^{-3}\) contains the full theta
function \(\eta\). The original periods are

\begin{equation}
h:(Z,V)\mapsto(\kappa qZ,\alpha V),\qquad
 B:(Z,V)\mapsto(gZ,\Lambda qV),\qquad V=V_{\rm pt}.
\label{iv:k111:eq:RFB.3}
\end{equation}

The positive scalar-circle coordinate is \(\sigma=\rho e^{2\pi i\theta}\),
with fixed \(\rho>0\). Hence the two line windings of \cref{iv:k111:eq:RFB.3} are
\((0,12)\), while \(\kappa,g\) have winding zero.

For each of the three integers \(j=1,0,-1\), use the exact characters
and period generators

\begin{equation}
Z_j=Z,\qquad V_j=Z^{-j}V,\qquad h_j=hB^j,\quad B_j=B.
\label{iv:k111:eq:RFB.4}
\end{equation}

Their inverses are \(V=Z_j^jV_j\) and \(h=h_jB_j^{-j}\). Substitution
in both original periods gives the full, untruncated functions

\begin{equation}
\kappa_j=\kappa g^j,\qquad
 \alpha_j=\alpha\Lambda^j\kappa^{-j}g^{-j^2},\qquad
 \Lambda_j=\Lambda g^{-j},
\label{iv:k111:eq:RFB.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.48}
\endgroup
\end{equation}
\begin{equation}
h_j:(Z_j,V_j)\mapsto(\kappa_jqZ_j,\alpha_jV_j),\qquad
 B_j:(Z_j,V_j)\mapsto(gZ_j,\Lambda_jqV_j).
\label{iv:k111:eq:RFB.6}
\end{equation}

The line windings are \((12j,12)\). Every power in \cref{iv:k111:eq:RFB.5} is evaluated on the nonzero scalar circle. The affine
extensions are the primitive character charts on the indicated
fan, with full six-chart rows

\begin{equation}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&\kappa_j\alpha_jbc&\alpha_j^{-1}ab&\kappa_j^{-1}b^{-1}\\
 C_1&g\Lambda_jbc&\Lambda_j^{-1}c^{-1}&g^{-1}ac\\
 C_2&a^{-1}&ab&ac .
\end{array}
\qquad Z_j=b,\quad V_j=c,\quad q=abc=uvw.
\label{iv:k111:eq:RFB.7}
\end{equation}

For each row recover the original \(q\) from the target triple
product and evaluate every inverse coefficient at that recovered
value. These maps and inverses agree on full endpoint collars, including their normal jets.

Put \(u_j=(1,j)\), \(v_j=(-1,1-j)\), so \(u_j+v_j=\delta=(0,1)\).
The two positive-diagonal triangles are
\(\{0,u_j,\delta\}\), \(\{0,v_j,\delta\}\).
Translating the second by the \(h_j\) sends it to
\(\{u_j,\delta,u_j+\delta\}\). These are precisely the two
triangles of \(T_j=T(e_1+je_2,e_2)\); the translation carries the
complete line coefficient in \cref{iv:k111:eq:RFB.6}. Thus the reference matrix
\(\left(\begin{smallmatrix}1&-1\\1&0\end{smallmatrix}\right)\)
is \(T_1\), and the collision matrix
\(\left(\begin{smallmatrix}1&-1\\-1&2\end{smallmatrix}\right)\)
is \(T_{-1}\), with their exact point marking.

The ordinary forward endpoint is \(q^4\). After its specified
\(B^{-4}\) reindex the bounded endpoint is

\begin{equation}
E:(Z,V)\mapsto(AZ,DV),\qquad A=g^{-4},\quad D=\Lambda^{-4}.
\label{iv:k111:eq:RFB.8}
\end{equation}

In the \(j\)-th native \(C_0\) chart set

\begin{equation}
a_j=q/(Z_jV_j),\quad c_j=V_j,\quad q=Z_ja_jc_j,\qquad
 D_j=D A^{-j}=\Lambda^{-4}g^{4j}.
\label{iv:k111:eq:RFB.9}
\end{equation}

The full endpoint and its reciprocal inverse are

\begin{equation}
E_j:(Z_j,a_j,c_j)\mapsto
       (AZ_j,(AD_j)^{-1}a_j,D_jc_j).
\label{iv:k111:eq:RFB.10}
\end{equation}

At \(j=1\), this is exactly \cref{iv:k111:eq:MN.12}. At \(j=-1\) the native
characters are given exactly in \cref{iv:k111:eq:NS.16}. The two normal factors in \cref{iv:k111:eq:RFB.10}
are, respectively,

\begin{equation}
\begin{array}{c|cc}
j&a_j&c_j\\\hline
1&\Lambda^4&g^4\Lambda^{-4}\\
0&g^4\Lambda^4&\Lambda^{-4}\\
-1&g^8\Lambda^4&g^{-4}\Lambda^{-4}.
\end{array}
\label{iv:k111:eq:RFB.11}
\end{equation}

In particular the full \(\sigma^{-48}\) factor remains in the
positive normal. This table is a direct substitution in the named
forward endpoint of the scalar word.

\paragraph{The Cox changes and their two rulings.}\phantomsection\label{iv:k111:part:cox}

In the \(C_1\) row of \cref{iv:k111:eq:RFB.7} the two native triples are

\begin{equation}
(z,n_0,n_1)=(c,a,b),\qquad
 (z',n'_0,n'_1)=(\Lambda_jv,gw,(g\Lambda_j)^{-1}u).
\label{iv:k111:eq:RFB.12}
\end{equation}

They satisfy \(z'=z^{-1},n'_i=zn_i\) literally. Take Cox
coordinates \((a_0,a_1,c_0,c_1)\) with auxiliary weights
\((1,1,-1,-1)\), \(z=a_1/a_0\), \(n_i=a_0c_i\), and
\(q=a_0a_1c_0c_1\). On the opposite ruling\textquotesingle s \(c_1\ne0\)
chart the regular coordinates are

\begin{equation}
(a',b',c')=(c_0/c_1,a_0c_1,a_1c_1).
\label{iv:k111:eq:RFB.13}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.49}
\endgroup
\end{equation}

On the common torus they are \((a/b,b,bc)\); their torus inverse
is \((a,b,c)=(a'b',b',c'/b')\). Thus the target characters
are \(Z_{j-1}=Z_j,V_{j-1}=Z_jV_j\).
The opposite \(c_0\ne0\) chart and its reciprocal overlap give the
other target vertex. Its complete generators are \(h_{j-1}=h_jB^{-1}\),
and the full coefficients obey

\begin{equation}
\kappa_{j-1}=\kappa_jg^{-1},\quad
 \alpha_{j-1}=\alpha_j\Lambda_j^{-1}\kappa_jg^{-1},\quad
 \Lambda_{j-1}=\Lambda_jg .
\label{iv:k111:eq:RFB.14}
\end{equation}

Here is also the common proper graph, with both morphisms.
On the total space of \(\mathcal O(-1,-1)\) use homogeneous vectors
\(A=(A_0,A_1),C=(C_0,C_1)\) and a coefficient \(\tau\), with

\begin{equation}
(A,C,\tau)\sim(lA,mC,(lm)^{-1}\tau).
\label{iv:k111:eq:cox:4}
\end{equation}

Its two projections are

\begin{equation}
p_+(A,C,\tau)=[A_0,A_1,\tau C_0,\tau C_1],\qquad
 p_-(A,C,\tau)=[\tau A_0,\tau A_1,C_0,C_1].
\label{iv:k111:eq:RFB.15}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.50}
\endgroup
\end{equation}

Both pull the original height back to
\(\tau^2A_0A_1C_0C_1\). On the complement of the respective
zero section, the inverse to \(p_+\) takes
\([C]=[c_0:c_1]\) and the unique line coefficient \(\tau\)
with \(c=\tau C\); the inverse to \(p_-\) uses
\([A]=[a_0:a_1]\) and \(a=\tau A\). Their expressions in any
nonzero homogeneous coordinate are holomorphic reciprocal maps.
At \(\tau=0\), the projections contract the opposite projective
rulings. Their inverse domains are the complements of the respective
zero sections, as specified above.

Every bounded torus arrow \((Z_j,V_j)\mapsto(AZ_j,DV_j)\)
has the full \(C_1\) Cox lift

\begin{equation}
(a_0,a_1,c_0,c_1)\mapsto
 (a_0,Da_1,(AD)^{-1}c_0,Ac_1).
\label{iv:k111:eq:RFB.16}
\end{equation}

It preserves \(q\), so its inverse divides by the same full
functions at that same \(q\). It commutes with the auxiliary and
physical circles. In the target chart in \cref{iv:k111:eq:RFB.13} its factors are
\(((A^2D)^{-1},A,AD)\), exactly the \(D\mapsto AD\) reset
of \cref{iv:k111:eq:RFB.14}. The same diagonal map on \(A,C\), with \(\tau\)
unchanged, intertwines both projections in \cref{iv:k111:eq:RFB.15}. Thus every bounded
seam and every unit arrow has a lift on the common graph.
The period translates are defined by \cref{iv:k111:eq:RFB.7} and \cref{iv:k111:eq:RFB.14} on their
labelled affine charts; the written cancellations of their \(q\)
powers take place before the unit Cox maps are used.

Transport the Hermitian norms by \cref{iv:k111:eq:RFB.16}. The two common-link
Hopf inverses are \(v=u^{-1}q_H\), \(u=q_Hv^{-1}\); their auxiliary
circle ambiguity is exactly the written Cox action. The exterior
arrow and its inverse are

\begin{equation}
T(y,q_H)=(q_H^{-1}yq_H,q_H),\qquad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).
\label{iv:k111:eq:RFB.17}
\end{equation}

These are the \hyperref[iv:k106:part:cox-link]{four-weight Cox-link maps} in the proof of \cref{night:P3K.106}, with all four Cox
weights and paired half-phase endpoints. The normal-rescaling flow in that proof, using its \(q\)-height inverse,
carries the full nonlinear germ on a uniform smaller tube. Apply
\cref{iv:k111:eq:RFB.12,iv:k111:eq:RFB.13,iv:k111:eq:RFB.14,iv:k111:eq:RFB.15,iv:k111:eq:RFB.16,iv:k111:eq:RFB.17} first for \(j=1\) and then \(j=0\). On the original
outside source and finite-cap charts use the identity, with the
inverse character arrow in \cref{iv:k111:eq:RFB.4} on their torus overlap. This gives
the two fan families and their same original endpoint.

The first reverse change has the following ordered-factor description.
On the nonzero scalar circle put \(x=x_i\), \(y=\bar y_i\) and
\(\widetilde U=\sigma^{-12}U_j\), so
\(\widetilde U W_j=xy=q\); its inverse is \(U_j=\sigma^{12}\widetilde U\).
The last two reference charts are
\begin{equation}
x=u_xv_x,\quad \widetilde U=u_x,\quad W_j=yv_x;
 \qquad y=u_yv_y,\quad \widetilde U=xu_y,\quad W_j=v_y.
\label{iv:k111:eq:factor-order-reference}
\end{equation}
For the reverse order \((\sigma,\ldots,\sigma,y,x)\) they are
\begin{equation}
y=rs,\quad \widetilde U=r,\quad W_j=xs;
 \qquad x=r's',\quad \widetilde U=yr',\quad W_j=s'.
\label{iv:k111:eq:factor-order-reverse}
\end{equation}
Introduce Cox variables of weights \((1,1,-1,-1)\) by
\begin{equation}
x=\mathsf a_0\mathsf c_0,\quad
 \widetilde U=\mathsf a_0\mathsf c_1,\quad
 W_j=\mathsf a_1\mathsf c_0,\quad y=\mathsf a_1\mathsf c_1.
\label{iv:k111:eq:factor-order-cox}
\end{equation}
The reference charts have respectively \(\mathsf c_1=1\) and
\(\mathsf c_0=1\); the reverse charts have \(\mathsf a_0=1\) and
\(\mathsf a_1=1\). Their common-torus arrow and inverse are
\begin{equation}
(r,s,x)=(u_x,y/u_x,u_xv_x),\qquad
 (u_x,v_x,y)=(r,x/r,rs),\qquad u_x=r\ne0.
\label{iv:k111:eq:factor-order-arrow}
\end{equation}
Under \((a,b,c)=(y,u_x,v_x)\) and \((a',b',c')=(s,r,x)\), this is
exactly \cref{iv:k111:eq:RFB.13}. Its Cox-coordinate dictionary is
\begin{equation}
(a_0,a_1,c_0,c_1)
   =(\mathsf c_1,\mathsf c_0,\mathsf a_1,\mathsf a_0).
\label{iv:k111:eq:factor-order-dictionary}
\end{equation}
The auxiliary scalar is inverted by this permutation, so it induces
the displayed quotient map and its inverse. The two projections in \cref{iv:k111:eq:RFB.15}
give its common proper graph, including both exceptional rulings.
The full lift in \cref{iv:k111:eq:RFB.16} becomes
\begin{equation}
(\mathsf a_0,\mathsf a_1,\mathsf c_0,\mathsf c_1)
 \longmapsto
 (A\mathsf a_0,(AD)^{-1}\mathsf a_1,D\mathsf c_0,\mathsf c_1),
\label{iv:k111:eq:factor-order-lift}
\end{equation}
with reciprocal inverse at the same \(q\). It takes
\((x,y,\widetilde U,W_j)\) to
\((ADx,(AD)^{-1}y,A\widetilde U,A^{-1}W_j)\), preserving
\(xy=\widetilde U W_j\). Thus it carries every bounded endpoint
and unit map through the first reverse change. The second change
uses the next periodic \(C_1\) cell, with its full \(B\) label and
the coefficient maps in \cref{iv:k111:eq:RFB.14}. The scalar-zero source remains the
fourteen ordered charts in \cref{iv:k111:eq:RB.11,iv:k111:eq:RB.12,iv:k111:eq:RB.13,iv:k111:eq:RB.14,iv:k111:eq:RB.15}; the whole-reference calculation
below uses the completed nonzero scalar-circle family.

\paragraph{The reference cut and cap squares.}\phantomsection\label{iv:k111:part:fan-cut}

Choose an endpoint-flat cut function \(\chi\), and cut
logarithms of \(g\) and \(\Lambda\). Set

\begin{equation}
\mathcal A_\theta=\exp(4\chi\operatorname{Log}g),\quad
 \mathcal D_\theta=\exp(4\chi\operatorname{Log}\Lambda),\quad
 \mathcal D_{j,\theta}=\mathcal D_\theta\mathcal A_\theta^{-j}.
\label{iv:k111:eq:RFB.18}
\end{equation}

The two native chart maps are

\begin{equation}
C^0_{j,\theta}(Z,a,c)=
 (\mathcal AZ,(\mathcal A\mathcal D_j)^{-1}a,\mathcal D_jc),
\label{iv:k111:eq:fan-cut:2}
\end{equation}
\begin{equation}
C^\infty_{j,\theta}(z,a_\infty,c_\infty)=
 (\mathcal A^{-1}z,\mathcal D_j^{-1}a_\infty,
                         \mathcal A\mathcal D_jc_\infty).
\label{iv:k111:eq:RFB.19}
\end{equation}

Both preserve the original \(q\); their inverse uses its unchanged
value before evaluating the reciprocal coefficients. They obey
\(C_{j,1}E_j=C_{j,0}\) on complete endpoint collars. Extend to the
next cut by \(C_{j,\theta+1}E_j=C_{j,\theta}\), with equality of every
endpoint derivative. The angular part of \(\operatorname{Log}\Lambda\) remains
\(24\pi i\theta\), including its \(48\)-fold endpoint normal phase.

Write \(S_j(Z,a,c)=(Z,Z^ja,Z^{-j}c)\) on its stated character
localization, with reciprocal \(S_j^{-1}(Z,a,c)=(Z,Z^{-j}a,Z^jc)\).
There is the exact full cut square

\begin{equation}
C_{j,\theta}S_j=S_jC_{0,\theta},\qquad
 S_j^{-1}C_{j,\theta}=C_{0,\theta}S_j^{-1}.
\label{iv:k111:eq:RFB.19a}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:ASI2.51}
\endgroup
\end{equation}

For example the left side\textquotesingle s negative normal coefficient is
\(\mathcal A^{j-1}\mathcal D^{-1}Z^ja\), and its positive
coefficient is \(\mathcal D\mathcal A^{-j}Z^{-j}c\);
the right side has exactly these two coefficients. The identity
\(\mathcal D_j=\mathcal D\mathcal A^{-j}\) includes the complete
\(\Lambda\) phase. \cref{iv:k111:eq:RFB.15,iv:k111:eq:RFB.16} and the directed Cartier modules below
are its extending chart arrows. Its first-normal derivative and
the two cap charts therefore carry this same square, with its
reciprocal, through \cref{iv:k111:eq:RFB.21,iv:k111:eq:RFB.22,iv:k111:eq:RFB.23}. This is the shared inner gauge used
in \cref{iv:k111:eq:RFB.42}, with the full endpoint scalar phase.

The vertical velocity is
\((\partial_\theta\log\mathcal A)Z\partial_Z
 -\partial_\theta\log(\mathcal A\mathcal D_j)a\partial_a
 +(\partial_\theta\log\mathcal D_j)c\partial_c\).
It annihilates \(q\). Add the prescribed horizontal parameter lift,
and cut off only this vertical difference on a larger selected tube.
Its flow and backward flow give the full relative collar map;
the cubic cap and its annular reference are fixed there.
In particular their square remains

\begin{equation}
\Phi_{\rho+4}q^4=h_\infty^4\Phi_\rho,
 \qquad h_\infty=1-t_c(s_*)z^3,
\label{iv:k111:eq:RFB.20}
\end{equation}

with the reciprocal square in the opposite direction. The root action \(A_0^3=B_0\), the three chronological line factors,
the finite character and every sector integer are given exactly in \cref{iv:k111:eq:RB.23,iv:k111:eq:ASI2.30}.

For clarity, the selected Hopf cap is also fixed by a literal map.
Use the Hopf-cap matrices

\begin{equation}
T_Z=\begin{pmatrix}1&-\bar Z\\Z&1\end{pmatrix},\quad
 T'_z=\begin{pmatrix}z&-1\\1&\bar z\end{pmatrix},\quad
 T'_{1/Z}\operatorname{diag}(Z,\bar Z)=T_Z.
\label{iv:k111:eq:fan-cut:6}
\end{equation}

The complete first-normal derivative of \cref{iv:k111:eq:RFB.19} is

\begin{equation}
G_{j,\theta}(Z)=T_{\mathcal AZ}
 \operatorname{diag}((\mathcal A\mathcal D_j)^{-1},
                                  \overline{\mathcal D_j})T_Z^{-1}.
\label{iv:k111:eq:RFB.21}
\end{equation}

Here the functions are their \(q=0\) restrictions; their
first normal derivatives vanish since \(dq\) vanishes on the
fixed sphere. The other chart equality above proves smoothness
at infinity, with the full inverse matrix. On the trace-one
positive Hermitian three-ball use

\begin{equation}
\Psi_{\mathcal A}(Y)=
 \frac{\operatorname{diag}(\mathcal A,1)Y
       \operatorname{diag}(\mathcal A,1)^*}
      {\operatorname{tr}(\operatorname{diag}(\mathcal A,1)Y
       \operatorname{diag}(\mathcal A,1)^*)}.
\label{iv:k111:eq:RFB.22}
\end{equation}

Its inverse is \(\Psi_{\mathcal A^{-1}}\), and on the boundary
it is exactly \(Z\mapsto\mathcal AZ\). In \cref{iv:k111:eq:RFB.21} replace the two
cut logarithms by their product with a radial function zero near
the ball centre and one near its boundary. The resulting
\(\widehat G_{j,\theta}\) is independent of the sphere direction
near the centre and has the exact other-chart expression. Hence

\begin{equation}
\widehat C_{j,\theta}(Y,q_H)=
 \left(\Psi_{\mathcal A}Y,
 \frac{\widehat G_{j,\theta}(Y)q_H}
      {\|\widehat G_{j,\theta}(Y)q_H\|}\right)
\label{iv:k111:eq:RFB.23}
\end{equation}

is the invertible cap map. Its inverse first applies
\(\Psi_{\mathcal A^{-1}}\), then the inverse matrix at that recovered
point and the positive normalization. The cap forward seam is
\(\widehat E_j=\widehat C_{j,1}^{-1}\widehat C_{j,0}\).
The resolved boundary map is \(B_{j,\theta}=C_{j,\theta}^{-1}N_{j,\theta}\);
the exact square is \(\widehat C_{j,\theta}B_{j,\theta}=N_{j,\theta}\),
with reciprocal inverse. At \(j=1\) these are precisely \hyperref[iv:k111:part:reference-moving]{the moving reference and its cap}, with the \hyperref[iv:k111:part:hopf]{Hopf map} and \hyperref[iv:k111:part:cap-bordism]{bundle bordism} above. The \(j=0,-1\) caps are specified by this same
construction with their coefficients in \cref{iv:k111:eq:RFB.11}.

\paragraph{The completed reference and its relative line.}\phantomsection\label{iv:k111:part:fan-line}

Apply the completed-orbit and relative-line construction in the proof of
\cref{night:P3K.72} to these periods, with scalar winding twelve and
four root turns.
For \(j\in\mathbb Z\), use \(Q_j=\kappa qg^j\) and the contracting coefficient

\begin{equation}
\gamma_j=
 \frac{\log|Q_j|\log|V_j|-\log|\alpha_j|\log|Z_j|}
 {\log|Q_j|\log|q\Lambda_j|-\log|\alpha_j|\log|g|}.
\label{iv:k111:eq:RFB.24}
\end{equation}

The denominator has leading term \((\log|q|)^2\) and is nonzero
on a uniform small disc. The displayed full positive norms are
independent of \(\theta\). Direct substitution gives
\(\gamma_j(h_jp)=\gamma_j(p)\) and
\(\gamma_j(Bp)=\gamma_j(p)+1\). The quotient coordinate of \cref{night:P3F.9}, with \(r=|z|^2>0\), has

\begin{equation}
2b=r-|y|^2/r,\quad2b'=|x|^2r-r^{-1},\quad
 db'/db=(|x|^2+r^{-2})/(1+|y|^2r^{-2})>0.
\label{iv:k111:eq:RFB.25}
\end{equation}

On the exceptional interval \(x=y=0\), the two orbit fibre coordinates
are \(b=r/2\) and \(b'=-1/(2r)\). The contracting lift is
\(\Gamma(r)=1/2-\epsilon(r-1)/(r+1)\), with \(0<\epsilon<1/4\).
It maps \(0<r<\infty\) decreasingly onto
\((1/2-\epsilon,1/2+\epsilon)\), with inverse
\(r=(\epsilon+1/2-\Gamma)/(\epsilon-1/2+\Gamma)\).
Its two endpoint germs are
\begin{equation}
 \begin{aligned}
 \Gamma&=\tfrac12+\epsilon-\frac{4\epsilon b}{1+2b},
 &\frac{d\Gamma}{db}&=-\frac{4\epsilon}{(1+2b)^2},\\
 \Gamma&=\tfrac12-\epsilon-\frac{4\epsilon b'}{1-2b'},
 &\frac{d\Gamma}{db'}&=-\frac{4\epsilon}{(1-2b')^2}.
 \end{aligned}
 \label{iv:k111:eq:f9-endpoint-derivatives}
\end{equation}
Thus both derivatives at the ordered branch endpoints \(b=0\), \(b'=0\)
are \(-4\epsilon\). Extend these decreasing germs by the relative
proper-coordinate construction of \cref{night:P3F.9}, keeping the
prescribed outside fibre coordinates.
The second fixed-sphere
endpoint is the \(h_j^{-1}\) translate of the second
conifold endpoint and therefore has the same lifted \(\gamma_j\).
The two lifted endpoint heights remain distinct in that fixed short interval. Convex interpolation of the proper decreasing
maps, fixed on the outside collar, gives the full matching and its
inverse. Untwisting by \(\exp(\gamma\log g)\) and the complete
positive line norm gives the orbit piece
\(W_j=E_j\times S^1_\gamma\), with the marked outer coefficients
unchanged. The line phases remain in its principal circle bundle.

The explicit source comparison to \(j=0\) uses

\begin{equation}
Q_{a}=\kappa q\exp(aj\log g),\qquad
 X=\partial_a+j\log g(q)\,y\partial_y
          \quad\hbox{on }xy=Q_a,\quad0\le a\le1.
\label{iv:k111:eq:RFB.26}
\end{equation}

It fixes the original \(q\). The inverse local base map recovers
\(q\) by the inverse of \(q\mapsto Q_a(q)\); its derivative at zero
is the nonzero \(\kappa(0)g(0)^{aj}\), so one smaller disc works
uniformly. On the outside collar prescribe instead the real marked
period map \(u+\tau_av\mapsto u+\tau_0v\). Both vector fields
project to \(\partial_a\); their difference is vertical. A finite
partition, fixed on the protected collars, glues them. The compact
boundary-tangent field has a complete flow, with the backward flow
as inverse. It is independent of the scalar phase.

The fixed normalization spheres have their lifted graphs in the
same short \(\gamma\) interval. Interpolate them with the distinct
endpoint heights fixed. The source normalization is injective away
from its two node preimages, so this interpolation is an embedding.
Extend its velocity over a tube and cut it off. This gives the relative ambient isotopy.

The native normal arrow is

\begin{equation}
(Z,a_0,c_0)\mapsto(Z,Z^j a_0,Z^{-j}c_0),\qquad q=Za_0c_0.
\label{iv:k111:eq:RFB.27}
\end{equation}

It is interpreted on the two fan stars. On their
normalization sphere its full positive-spinor map is the Cartier
module arrow

\begin{equation}
E_j^{\rm spin}=E_0^{\rm spin}\otimes
       \mathcal O(j(D_0-D_\infty))\longrightarrow E_0^{\rm spin},
                 \qquad w\longmapsto Z^j w.
\label{iv:k111:eq:RFB.28}
\end{equation}

The defining Cartier generators cancel the written zeros and poles
at \(D_0,D_\infty\). \cref{iv:k111:eq:RFB.27} is the character arrow from the \(0\)
star to the \(j\) star; its positive spinor coefficient matrix is
\(\operatorname{diag}(\overline Z^{\,j},Z^{-j})\). \cref{iv:k111:eq:RFB.28} is its
directed inverse from the \(j\) spinor bundle to the \(0\) bundle,
with matrix
\(\operatorname{diag}(\overline Z^{-j},Z^j)\). After the transported
positive norms this inverse has the common \(Z^j\) phase. The
remaining positive factors are the explicit diagonal norm
rescalings, with their reciprocal inverse. This proves the
directed spinor map, including the physical circle. Its adjoint
carries the normal three-plane. The
source derivative and the graph velocity give their positive
triangular maps. Extend the sphere velocity over the ball by a
collar cutoff and use \cref{iv:k111:eq:RFB.23} on its Hopf normal sphere. These maps
give the completed orbit-piece diffeomorphism \(I_j:C_j\to C_0\),
where

\begin{equation}
C_j=(W_j\setminus\operatorname{int}(F_j\times D^3))
                      \cup(D^3\times S^2).
\label{iv:k111:eq:RFB.29}
\end{equation}

All inverses are the displayed reciprocal bundle maps and backward
flows. In the original cut coordinates the cap map is
\(\widehat C_{0,\theta}^{-1}I_j\widehat C_{j,\theta}\).
Its endpoint identity follows directly from
\(\widehat C_{j,1}\widehat E_j=\widehat C_{j,0}\) and the
periodic closed-coordinate \(I_j\). On the principal circle line
the additional tensor is defined below; it is trivialized on this
cap by making the graph map \(b\) equal to zero there.

Use the coefficient decomposition

\begin{equation}
(\log Z,\log V)/(2\pi i)=
 u(1,0)+v(\tau,\mu)+d(0,1)+\gamma(G,\zeta),
\label{iv:k111:eq:RFB.30}
\end{equation}

where \(\tau=\log(\kappa q)/(2\pi i)\),
\(\mu=\log\alpha/(2\pi i)\), \(G=\log g/(2\pi i)\),
and \(\zeta=\log(q\Lambda)/(2\pi i)\). These are the full
functions in \cref{iv:k111:eq:RFB.2}. The exact inverse period matrix determines the
real coefficients and their complete derivatives. The
integer deck maps are

\begin{equation}
q\hbox{-turn}:(u,d)\mapsto(u-v,d-\gamma),\qquad
 \theta\hbox{-turn}:(u,d)\mapsto(u,d-12\gamma).
\label{iv:k111:eq:RFB.31}
\end{equation}

\cref{iv:k111:eq:RFB.4} gives exactly

\begin{equation}
u_j=u,\quad v_j=v,\quad\gamma_j=\gamma-jv,\quad d_j=d-ju.
\label{iv:k111:eq:RFB.32}
\end{equation}

Write \(\alpha_q=\arg q/(2\pi)\). For the meridian-one line
\(U=M^*\), the coefficient connections are

\begin{equation}
A_0=dd+(\alpha_q+12\theta)d\gamma,\qquad
 A_j=dd_j+(\alpha_q+12\theta)d\gamma_j+12j\theta\,dv.
\label{iv:k111:eq:RFB.33}
\end{equation}

They are invariant under both full deck maps, and their prescribed
outer difference is exactly

\begin{equation}
\beta_j=-j(du+\alpha_qdv).
\label{iv:k111:eq:RFB.34}
\end{equation}

Let \(b:C_0\to\mathbb R/\mathbb Z\) extend the source graph
coordinate \(v\). It extends across the node\textquotesingle s vanishing disc
because its attaching circle is the \(u\)-circle. Its restriction
to \(F_0\) has a real lift; a supported real homotopy makes it zero
on a tube containing the surgery and hence on the cap. Its exact
theta-cut gauge is \(\exp(2\pi i12j\theta h)\), where \(h\)
is this real change of graph map. Define the line
\(\mathcal T\) by the \textbf{endpoint-to-initial} coefficient clutch
\(w\mapsto e^{2\pi ib}w\). On its theta cut the coefficient
connection is \(A=dd+\theta\,db\); at the endpoint this is the
pullback of \(dd\) by that exact clutch. The reciprocal
initial-to-endpoint arrow multiplies by \(e^{-2\pi ib}\).
Then \(c_1(\mathcal T)=\Xi=d\theta\wedge db\), \(\Xi^2=0\).

The Thom and Mayer--Vietoris maps of this displayed surgery give
\(H_1(C_0)=\mathbb Z\langle b,\gamma\rangle\) and
\(H_2(C_0)=\mathbb Z\langle\text{Hopf meridian},b\times\gamma\rangle\).
The primitive meridian has \(U\)-value one; the real-period torus
has value zero. The theta clutch fixes these generators and adds
the Wang tori \(\theta\times b\) and \(\theta\times\gamma\),
oriented in that displayed order. In the ordered basis
\((\text{Hopf meridian},b\times\gamma,\theta\times b,
\theta\times\gamma)\), the ratio line has evaluations
\((0,0,12j,0)\). Indeed \(\Xi=d\theta\wedge db\) evaluates to
\(+1\) on \(\theta\times b\); the permutation to
\(b\times\theta\) has determinant \(-1\), so its evaluation
there is \(-1\). The full coefficient change in \cref{iv:k111:eq:RFB.32} gives these
evaluations with the endpoint-to-initial clutch just defined. Thus the line morphism is

\begin{equation}
J_j:U_j\longrightarrow I_j^*U_0\otimes\mathcal T^{12j}.
\label{iv:k111:eq:RFB.35}
\end{equation}

Construct its prescribed boundary arrow as follows. The boundary first cohomology has basis
\((\alpha_q,\theta,v,\gamma)\); the extending image is
\((\theta,b,\gamma)\). The only remaining obstruction is therefore
the \(q\)-angle. On one parameter arc choose a generic \(Z_*\)
with \(|Z_*|=1\), \(V=1\), avoiding the finite marked sections.
The literal free section disc is

\begin{equation}
(q/Z_*,Z_*,1)\mapsto(qZ_*^{j-1},Z_*,Z_*^{-j}).
\label{iv:k111:eq:RFB.36}
\end{equation}

It misses the surgery and has \(v=\gamma=0\); both line factors
and their reciprocals extend over \(q=0\). The source flow can fix
this disc on that parameter arc. Thus the sole boundary obstruction
is zero, as an integer. On a good cover take logarithms of the
ratio-line transitions, including
\(j\log\Gamma-j\log\kappa-j^2\log g\) and \(-j\log g\),
and subtract the integral one-cochain determined by the four preceding
evaluations. In frame convention \(e_j=e^{2\pi ir_{ij}}e_i\),
set \(a_i=\sum_k\rho_kr_{ki}\); then \(a_j-a_i=r_{ij}\).
The reciprocal exponentials give \cref{iv:k111:eq:RFB.35} and its inverse. Remove
the remaining extending boundary windings by the functions
\(\theta,b,\gamma\), then extend its real logarithm with a collar
cutoff. This makes the boundary arrow exactly the arrow specified in \cref{iv:k111:eq:RFB.32,iv:k111:eq:RFB.33,iv:k111:eq:RFB.34}. The
cap gauge extends because \(b=0\) there. Every original annular
integer, finite character, and full nonzero point/O module is
carried throughout this construction.

\paragraph{The whole reference characteristic difference.}\phantomsection\label{iv:k111:part:fan-integrals}

The full outer stable coframe is
\((du+(\alpha_q+\phi_\kappa)dv,dv,d\gamma,d\alpha_q,d\theta,dr_q)\).
The source map just constructed has matrix

\begin{equation}
G_j=I+j\phi_gE_{12}-jE_{32},\qquad
 G_j^{-1}dG_j=j\,d\phi_gE_{12},\qquad
 \phi_g=\operatorname{Im}\log g/(2\pi).
\label{iv:k111:eq:RFB.37}
\end{equation}

Here \(\phi_g\) is independent of scalar phase. The Maurer form
squares to zero. Interpolating the two boundary connections
by a cutoff multiple of this form gives \(\operatorname{tr}F^2=0\)
on the whole collar. The line phase is the one in \cref{iv:k111:eq:RFB.33}.

Choose nested tubes containing all surgery and connection changes.
Away from them take the tangent connection pulled from the nodal source, with the trivial \(\gamma\) direction and the marked
flat outside collar. A regular level of the original source graph
is \(N^3\times S^1_\gamma\), on which that source \(p_1\) form
vanishes. The supported homotopy making \(b\) constant near the
larger tube gives a relative regular-level cobordism; choose a
regular value outside that constant. Its new level misses the
surgery. Stokes and the zero full outer transgression preserve the
pairing with the closed \(p_1\) form. This proves

\begin{equation}
\langle p_1,\Xi\rangle=0.
\label{iv:k111:eq:RFB.38}
\end{equation}

The exact boundary primitive in \cref{iv:k111:eq:RFB.34} contributes zero to this
pairing because the tangent \(p_1\) form is zero on that collar
by the nilpotent transgression in \cref{iv:k111:eq:RFB.37}. Therefore
\(\ell_{M,j}=\ell_{M,0}\) for these completed pieces,
with the original exterior unchanged.

For the Euler cube choose the affine interior curvature supplied
by \cref{iv:k111:eq:RFB.35}: \(F_j=F_0+12j\Xi\). Since \(\Xi^2=0\), its entire
interior difference is linear in \(j\), with one fixed coefficient.
Use the piece coefficient \(\gamma=\gamma_j\), so the
exterior coefficients are \(\gamma_{\rm ext}=\gamma+jv\) and
\(d_{\rm ext}=d_j+ju\). Its exact curvature is

\begin{equation}
F_{{\rm ext},j}=(d\alpha_q+12d\theta)\wedge(d\gamma+j\,dv),
 \qquad d\beta_j=-j\,d\alpha_q\wedge dv.
\label{iv:k111:eq:RFB.39}
\end{equation}

Orient the outward boundary by
\(\Omega=d\alpha_q\wedge du\wedge dv\wedge d\gamma\wedge d\theta\).
The marked period cell has integral one and the exact deck maps
preserve its volume. Direct exterior algebra gives

\begin{equation}
3\int_0^1\beta_j\wedge(F_{{\rm ext},j}+a\,d\beta_j)^2\,da
                         =36j^2\Omega.
\label{iv:k111:eq:RFB.40}
\end{equation}

The outward connection runs from piece to exterior, so its
cutoff runs from one to zero. Its contribution is \(-36j^2\).
The physical line is \(M=U^*\), and the \hyperref[iv:k68:part:physical-transfer]{original-to-Jin physical transfer} of \cref{night:P3K.68} gives \(k_M=\int F^3\) in this positive coefficient
orientation. Both signs are the same Hopf/physical arrow
used in the native cap and reference cap.
Consequently, for one fixed interior coefficient \(L\),

\begin{equation}
k_{M,j}=k_{M,0}+Lj-36j^2,
       \qquad\ell_{M,j}=\ell_{M,0}.
\label{iv:k111:eq:RFB.41}
\end{equation}

The coefficient is fixed by an integer comparison. In the
\(j=0\) family\textquotesingle s \(C_2\) Cox bordism the first outer fixed-branch
map is the identity, and the second is

\begin{equation}
\text{base }\kappa^{-1},\qquad
        \text{normals }\operatorname{diag}(\alpha^{-1},\kappa\alpha).
\label{iv:k111:eq:RFB.42}
\end{equation}

These are exactly the full functions in \cref{iv:k111:eq:RFB.2} and are independent of
the scalar phase. The two inner charged boundaries have the same
physical-circle gauge from \hyperref[iv:k111:part:fan-cut]{the reference cut and cap}; it extends through these
constant outer maps. Thus the line and normal-three-plane
transitions on the additional sphere boundary pull back from the
three-dimensional fixed factor. Their \(b^2,p_1(\nu)\), and tangent
\(p_1\) vanish there. The sphere-bundle formulas
\(4\int x^3=3b^2+p_1(\nu)\) and
\(\int p_1x=p_1(T)+p_1(\nu)\) give zero separately. This is the
\hyperref[iv:k62:part:c2-bordism]{integer two-ruling comparison} in the proof of \cref{night:P3K.62} with the present \(e=4\) seam; the finite
cap, scalar phase and integral cochain have been fixed by \cref{iv:k111:eq:RFB.20}.
The target fan is \(T_1\): its triangle identification is the
literal \(h^{-1},B\) translation with all units in \cref{iv:k111:eq:RFB.3}. Its native
cap is exactly \cref{iv:k111:eq:MN.12} by \cref{iv:k111:eq:RFB.10} and \cref{iv:k111:eq:RFB.23}. Hence
\(k_{M,1}=k_{M,0}\), so \(L=36\).

Substitution gives the complete named relative formula

\begin{equation}
(k_{M,j}-k_{M,0},\ell_{M,j}-\ell_{M,0})
                         =(-36j(j-1),0).
\label{iv:k111:eq:RFB.43}
\end{equation}

In the two consecutive directions the differences are

\begin{equation}
T_1\longrightarrow T_0:\ (0,0),\qquad
 T_0\longrightarrow T_{-1}:\ (-72,0).
\label{iv:k111:eq:RFB.44}
\end{equation}

This is \cref{iv:k111:eq:ASI2.46}. The induced whole scalar-reference index change is
\((4(-72)-0)/24=-12\). Its integer numerator was obtained from
the interior line, outer primitive and both cap maps. The integer value follows from the full relative characteristic calculation.

\paragraph{Native products on the scalar reference.}\phantomsection\label{iv:k111:part:native-products}

Fix the original source \(s=s_*\ne0\),
its point line \(M_2\), chronological translation \(-3G\), cubic
good cap with norm one and prescribed finite character. The scalar
root is \(r_0\sigma^4\), and \(\lambda=\lambda_0\sigma^{12}\).
All functions, inverse source charts, point/O modules, root actions,
sector integers and forward/inverse closing arrows are exactly
\hyperref[iv:k111:part:fan-periods]{the reference period maps} and \hyperref[iv:k111:part:fan-cut]{cap squares}. This is the independent scalar word \((0,4)\).

For the \(T_j\) family, the two single native free pairs are

\begin{equation}
(m_{C_1},n_{C_1})=(12(1-j),12(j-1)),\qquad
 (m_{C_2},n_{C_2})=(12j,-12j).
\label{iv:k111:eq:RFS.1}
\end{equation}

These coordinates belong to the \hyperref[iv:k23:part:products]{relative exterior-product calculation} in the proof of \cref{night:P3K.23}.
The signed Cox maps give the central changes

\begin{equation}
R_{j-1}-R_j=12(j-1),\qquad R_{j+1}-R_j=-12j
                       \quad\hbox{in }\Theta_7.
\label{iv:k111:eq:RFS.2}
\end{equation}

The first and second reverse changes \(T_1\to T_0\to T_{-1}\)
therefore contribute \(0,-12\). The whole physical integer-pair
comparison \((-72,0)\) follows from \hyperref[iv:k111:part:fan-line]{the relative line comparison} and \hyperref[iv:k111:part:fan-integrals]{its integrals}.

\paragraph{The single products and their doubles.}\phantomsection\label{iv:k111:part:double}

Keep the complete functions

\begin{equation}
\kappa=P^2/c_q,\quad\alpha=P^2,\quad g=P^{-3},\quad
 \Lambda=\sigma^{12}\lambda_0\eta^6t^{-3},\qquad
 \eta=a_T\Theta'_Q(1)\Theta_Q(P^2)/\Theta_Q(P)^2,
\label{iv:k111:eq:double:1}
\end{equation}
\begin{equation}
\kappa_j=\kappa g^j,\quad
 \alpha_j=\alpha\Lambda^j\kappa^{-j}g^{-j^2},\quad
 \Lambda_j=\Lambda g^{-j}.
\label{iv:k111:eq:RFS.3}
\end{equation}

The original selected height is \(q=t-t_c(s_*)\). The two vertex
triples satisfy \(q=abc=uvw\), with the three complete rows in \cref{iv:k111:eq:RFB.7}.
The \(C_1\) native charts are
\((c,a,b)\) and \((\Lambda_jv,gw,(g\Lambda_j)^{-1}u)\);
the \(C_2\) native charts are \((a,b,c)\) and \((u,v,w)\).
Direct substitution gives \(z'=z^{-1},n'_i=zn_i\) in each case.

The forward endpoint is the \(q^4\) arrow reindexed by
\(B^{-4}\), so its bounded point map is
\((Z_j,V_j)\mapsto(g^{-4}Z_j,\Lambda_j^{-4}V_j)\).
Use the full maps of \hyperref[iv:k111:part:fan-cut]{the reference cut and cap} in these two native charts.
They preserve \(q\), have reciprocal inverses evaluated at that
same \(q\), and close on full collars with all jets. The cubic cap satisfies \(\Phi_{\rho+4}q^4=h_\infty^4\Phi_\rho\), its
three chronological source/line factors, character and sector integers.

This specifies a single native product before taking a cover. Its
double is its literal pullback. On the second lap use
\(C_\theta E^{-1}\), with the original \(E\), and at the final cut
\(E^2\). Thus the capped endpoint is the square \(f^2\).
The root/ordinary square is pulled back to
\(\Phi_{\rho+8}q^8=h_\infty^8\Phi_\rho\), with the same two
chronological laps of the original cochain and the literal pulled-back seam.

Write the doubled scalar circle as \(\sigma=\rho e^{2i\vartheta}\),
\(0\le\vartheta\le2\pi\). The winding matrix of the full periods
in their displayed \(h_j,B\) order is

\begin{equation}
\mathsf B_j^{(2)}=2\begin{pmatrix}0&0\\12j&12\end{pmatrix}.
\label{iv:k111:eq:RFS.4}
\end{equation}

All four remaining factors are full \(q\)-dependent units with
zero parameter winding. In particular the native closing is still
the full endpoint and cap closing just specified.

\paragraph{The ordinary product and its inverse.}\phantomsection\label{iv:k111:part:ordinary-product}

At the second vertex use the full arrow

\begin{equation}
(u,v,w)\longmapsto(u,\Lambda_j(q,\vartheta)v,
                                      \kappa_j(q)w).
\label{iv:k111:eq:RFS.5}
\end{equation}

Its target height is \(H_\vartheta(q)=q\Lambda_j(q,\vartheta)\kappa_j(q)\).
Recover the original \(q\) by \(H_\vartheta^{-1}\) and then divide
by these complete functions. The derivative at zero is nonzero;
compactness of the scalar circle gives one uniform injective disc.
For the normal orders \((a,c),(a,b),(b,c)\), the three whole
matrices are

\begin{equation}
D_0=\operatorname{diag}(\Lambda_j/\alpha_j,\kappa_j\alpha_j),\quad
 D_1=\operatorname{diag}(\kappa_j/g,g\Lambda_j),\quad
 D_2=\operatorname{diag}(\Lambda_j,\kappa_j).
\label{iv:k111:eq:RFS.6}
\end{equation}

On the literal double their determinant winding is \(2t=24\),
and their first-entry windings are

\begin{equation}
t=12,\qquad l=(24(1-j),0,24).
\label{iv:k111:eq:RFS.7}
\end{equation}

Divide each entry by its full reference value at the same \(q\)
and by the displayed angular factor. The quotient has a unique
based periodic logarithm on this protected disc. Retain those
entire logarithms and all their \(q\) derivatives.

For any integer \(d\), use the endpoint-flat based path

\begin{equation}
H_d(x,\vartheta)=
 (\sin\varphi(x)e^{id\vartheta}+j_{\rm quat}\cos\varphi(x))
 (\sin\varphi(x)+j_{\rm quat}\cos\varphi(x))^{-1},
 \quad\varphi(0)=0,\quad\varphi(1)=\pi/2.
\label{iv:k111:eq:RFS.8}
\end{equation}

It equals one at \(x=0\) and both parameter ends, and equals
\(e^{id\vartheta}\) at \(x=1\). On
\(q_{\rm n}=n_0+j_{\rm quat}\bar n_1\) use
\(q_{\rm n}\mapsto H_tq_{\rm n}H_{l_i-t}\), then compose the two full based-log
exponentials with the same radial cutoff. The radial endpoints
are exactly identity and \(D_i(q,0)^{-1}D_i(q,\vartheta)\).

Its interior inverse recovers the original height.
On a bounded curve tube this map is \(F(n)=A n+G(n)\), where
\(A\) is its invertible value at \(q=0\). Since \(q=zn_0n_1\),
the complete unit dependence gives \(G=O(|n|^3)\) uniformly with
its first derivative. Choose the tube with
\(\|A^{-1}DG\|<1/2\). Iterating
\(n\mapsto A^{-1}n'-A^{-1}G(n)\) gives the unique smooth inverse,
and the source height is the \(zn_0n_1\) at that recovered
point. At the vertex use the \(H_\vartheta\) inverse from \cref{iv:k111:eq:RFS.5}.
The radial endpoint equalities glue the two constructions.

The normal rescaling \((z,n)\mapsto(z,\tau n)\), followed by the
cutoff flow of its conjugated family velocity, restores the full
nonlinear germs, with the compact inverse bound just proved. It
fixes the protected vertex collars, and the three open curve tubes
are disjoint. Carry the rounded boundary by this same isotopy.
The flow is in the closed doubled coordinates; it therefore
preserves the literal pulled-back seam and all source/cap arrows.
This constructs the ordinary double product, including its
inverse, before its free integers are evaluated.

\paragraph{The action and derivative prisms.}\phantomsection\label{iv:k111:part:prisms}

The physical tangent weights are \(w=(0,1,-1)\) and the ordered
normal differences are \(d=(-2,-1,-1)\). Under \cref{iv:k111:eq:RFS.8} the normal
action is

\begin{equation}
q_{\rm n}\longmapsto
 (H_t e^{-iw_i\phi/2}H_t^{-1})q_{\rm n}
 (H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}).
\label{iv:k111:eq:RFS.9}
\end{equation}

The full unit maps and normal flow give its based homotopy to the
original action. The trace at \(q_H=1\), with
\(U=\cos x+j_{\rm quat}\sin x\), \(E_i=e^{iw_i\phi/2}\), is

\begin{equation}
E_i^{-1}UE_iH_tE_i^{-1}H_t^{-1}U^{-1}
                 H_{l_i-t}^{-1}e^{id_i\phi/2}H_{l_i-t}.
\label{iv:k111:eq:RFS.10}
\end{equation}

Differentiating the displayed \(H_d\) gives the oriented degrees
\(-d,d\) of \(H_diH_d^{-1}\) and \(H_d^{-1}iH_d\).
The positive quaternion volume pairs angle \(c\phi/2\) and axis
degree \(e\) by \(ce\). The Maurer product boundary terms cancel
on the periodic parameter charts and have central constant radial
ends. Thus the normal-meridian and stable-derivative degrees are

\begin{equation}
I_i=tw_i+d_i(l_i-t),\qquad W_i=tw_i-d_i(l_i-t),
\label{iv:k111:eq:prisms:3}
\end{equation}
\begin{equation}
I=(24(2j-1),24,-24),\qquad W=(24(1-2j),0,0).
\label{iv:k111:eq:RFS.11}
\end{equation}

The stable lift is the lifted polar map to Spin: left quaternion
multiplication contributes its third degree and right multiplication
its negative. The base rotation depends only on \(\phi\), and
its endpoint Spin sign cancels the normal sign. Close the traces
by the vertex normal sections and link paths, capping their
parameter-independent end orbits by \(D^2_\vartheta\times S^1_\phi\).
The vertex maps factor through dimension two. The full
coordinate-to-ambient frame arrow extends over the annulus times
\(D^4\), so contributes zero on these capped three-cycles. This
gives the marked prism with the full frames in \cref{iv:k111:eq:RFS.6}.

For \(\gamma_i=\partial x_i\), the oriented positive-circle
identity \(\partial\Delta=-\Delta\partial\) yields

\begin{equation}
V(w_ie_i-w_0e_0)=I_ie_i-I_0e_0,\qquad
 w_i\delta_i-w_0\delta_0=W_i-W_0.
\label{iv:k111:eq:RFS.12}
\end{equation}

Hence the two selected entries are

\begin{equation}
V_{11}=24,\quad\delta_1=24(2j-1),\qquad
 V_{22}=24,\quad\delta_2=24(1-2j).
\label{iv:k111:eq:RFS.13}
\end{equation}

The ambient-to-local frame is literally \(c=u^{-1}q_H\).
Its derivative contains \(-u^{-1}(du)u^{-1}q_H\), removed by the
invertible triangular homotopy. Its normal-meridian third class
is \(+1\); in the \hyperref[iv:k23:part:generators]{oriented relative-disc generators} of \cref{night:P3K.23} it contributes
\(-V_{ii}\). Thus, in these same products,

\begin{equation}
2n_i=\delta_i-V_{ii},\qquad m_i=-V_{ii}-n_i.
\label{iv:k111:eq:RFS.14}
\end{equation}

The ordinary double pairs are therefore

\begin{equation}
C_1:(-24j,24(j-1)),\qquad
 C_2:(24(j-1),-24j).
\label{iv:k111:eq:RFS.15}
\end{equation}

\paragraph{The native correction and signed flops.}\phantomsection\label{iv:k111:part:native-flops}

The native quaternion is
\(q_H=U(z)q_{\rm n}=U(z)(n_0+j_{\rm quat}\bar n_1)\), with
\(U(z)=(1+j_{\rm quat}z)/(1+|z|^2)^{1/2}\).
The native-to-ordinary boundary arrow of \cref{iv:k111:eq:RFS.6,iv:k111:eq:RFS.7,iv:k111:eq:RFS.8} is

\begin{equation}
q_H\longmapsto(UH_tU^{-1})q_HH_{l_i-t}.
\label{iv:k111:eq:RFS.16}
\end{equation}

For \(C_1\), its native second normals are
\((gw,(g\Lambda_j)^{-1}u)\), and the ordinary normals are
\((\kappa_jw,u)\). Their exact ratio is \(D_1\), so \cref{iv:k111:eq:RFS.16}
contains every \(g,\kappa_j,\Lambda_j\) factor. The \(C_2\)
ratio is directly \(D_2\). The full based unit logarithms and
the inverse height maps are those in \hyperref[iv:k111:part:ordinary-product]{the ordinary product}.

The left factor in \cref{iv:k111:eq:RFS.16} has degree \(2t=24\) on the
Hopf-oriented sphere times parameter; direct substitution of
\cref{iv:k111:eq:RFS.8} in its Maurer boundary integral gives twice the angular
winding. The right factor has only radial and parameter variables
and third degree zero. Extend the inverse factors over the
exterior boundary cylinder by its explicit radial retraction;
the endpoint degrees are \((-24,0)\). Their extension over \(D^3\times D^4\) makes the disc-supported
central contribution zero.
Thus the ordinary return is the native return followed by
\(L^{-24}\), and the native doubles are

\begin{equation}
C_1:(24(1-j),24(j-1)),\qquad C_2:(24j,-24j).
\label{iv:k111:eq:RFS.17}
\end{equation}

Use the connection defining the single native product in \hyperref[iv:k111:part:double]{the covering construction}.
Its literal pullback has endpoint \(f^2\), with both laps of the
same original and cap closing. The corrected ordinary connection
has the same native boundary connection. Affine interpolation
relative to that boundary gives an isotopy of relative endpoints.
The free-coordinate homomorphism to \(\mathbb Z^2\) takes
\(f^2\) to twice the coordinates of \(f\); multiplication by two
in this free group is injective. This proves \cref{iv:k111:eq:RFS.1}. The central
coordinate is not divided.

The full C1 opposite-ruling chart is given in \cref{iv:k111:eq:RFB.13}, with Cox lift

\begin{equation}
(a_0,a_1,c_0,c_1)\mapsto
 (a_0,Da_1,(AD)^{-1}c_0,Ac_1).
\label{iv:k111:eq:native-flops:3}
\end{equation}

It has the reciprocal inverse at the same \(q\) and transports the
positive moduli by the transported Hermitian metric, and induces
the target \(T_{j-1}\) through \cref{iv:k111:eq:RFB.14}. The C2 lift is
\((a_0,(AD)^{-1}a_1,Ac_0,Dc_1)\), and its target is
\(T_{j+1}\). For arbitrary four Cox angular weights the exact
link is the \hyperref[iv:k106:part:cox-link]{unrestricted four-weight identity} in the proof of \cref{night:P3K.106}, including the factor
\(e^{hS\vartheta/2}\), or equivalently \(e^{kS\vartheta/2}\),
and both paired central endpoints. Its exterior is precisely
\cref{iv:k111:eq:RFB.17}, with the written inverse and Hopf inverses.

In these relative products the \hyperref[iv:k23:part:conjugation]{relative exterior-product identity} of \cref{night:P3K.23} is

\begin{equation}
T(L^mR^nC^a)T^{-1}=L^{-n}R^{m+2n}C^{a+n}.
\label{iv:k111:eq:RFS.18}
\end{equation}

The fixed anti-quaternion reset restores the first-ruling complex
normal convention, swaps the two free entries and preserves the
central entry. Hence the true central change is \(n\), giving
\cref{iv:k111:eq:RFS.2} in the two stated directions. For example the C1 target
free pair after that full reset is exactly the C2 pair at \(j-1\);
the reciprocal C2/C1 check is identical by the displayed equations.
All exterior source, root, cap and sector arrows are those in \hyperref[iv:k111:part:fan-cut]{the reference cut},
extended by identity away from the selected tube. This proves the
signed scalar fan comparison on the named reference.

\paragraph{The exterior cylinder and finite square.}\phantomsection\label{iv:k111:part:outside}

On the outer scalar circle the finite cap is a compact
proper family over the source interval. Extend the
prescribed side-boundary source field through its
root charts, agreeing on its annulus by the
derivative of \cref{iv:k111:eq:SI2.28}. The difference of two such
lifts is vertical; a relative partition and finite
deck average preserve the prescribed interval
component. The full line connection is given in \cref{iv:k111:eq:RB.29} in
the point/O modules. Compactness gives
its interval flow and backward inverse. On the
ordinary exterior use the original smooth source
charts and the same construction. On a period
translate use the conjugating map and its
inverse, so the complete functions and derivatives
remain. This produces the exterior cylinder
between the coupled and fixed-source families.
It is constructed on the nonzero outer scalar
circle, where all original cap maps are defined.

The scalar root coordinate \(\rho\) has the exact
forward square
\begin{equation}
\Phi_{\rho+4}q^4=h_\infty^4\Phi_\rho,
\label{iv:k111:eq:ASI2.30}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.32}
\label{iv:k111:eq:RB.24}
\label{iv:k111:eq:IL.31}
\label{iv:k111:eq:NS.36}
\label{iv:k111:eq:NC.9}
\endgroup
\end{equation}
with endpoint-to-initial arrows \(q^{-4},h_\infty^{-4}\).
It follows from the entire identity
\(q_\infty q=h_\infty\), including \cref{iv:k111:eq:SI2.28}\textquotesingle s
integral cochain. The field just constructed
transports this square literally. At \(q=0\) the
ordinary arrow is its \(B^4\) reindex followed
by the full bounded source/line factor in \cref{iv:k111:eq:NS.24}. Thus
the arrow extends at the selected zero by that factorization.
This closes every original ordinary/root boundary
of the relative piece \(W_c-W_{r,1}\).

\paragraph{The outer orientation and reference change.}\phantomsection\label{iv:k111:part:stokes}

On the free quotient use the physical nonzero-vector
line \(M\). On a finite stabilizer chart use its
covering slice and reciprocal covering degree.
Average the tangent and line connections over the
physical circle and finite deck group. Across each
identified boundary transport those connections
through the full derivative and line arrow above;
place the identical interpolation on the opposite
collar with its interval reversed. Its complete
transgression cancels pointwise. The stable tangent
splitting into the quotient tangent and the
physical orbit direction is the one in
these slice charts. Stokes therefore applies to
\(c_1(M)^3\) and \(p_1c_1(M)\), including every
finite covering factor in the fixed-component calculation.

The orientation is fixed by the original complex
source and the physical circle:
\begin{equation}
\operatorname{or}(W)=d\phi_\delta\wedge
           \operatorname{or}(Y)\wedge dr_s\wedge d\theta.
\label{iv:k111:eq:ASI2.43}
\end{equation}
The outward parameter boundary in the circle-first
quotient is \(-\operatorname{or}(Y)\wedge d\theta\),
as the radial normal crosses five directions.
The removed fixed tubes have the two opposite
reversals of the normal-Hopf boundary map
in \cref{iv:k111:eq:NC.10}. These give exactly the complex
fixed-surface orientations used in the compact, lower and moving
calculations and the native cap maps. \cref{iv:k111:eq:NS.22} and \cref{iv:k111:eq:NC.20} fix the native
and cap signs, including the original nonzero
volume unit. Consequently, with \(O\) denoting
the completed positive-parameter physical pair,
\begin{equation}
O_c-O_{r,1}=(895,139)+(12,-24)+(-906,-111)=(1,4).
\label{iv:k111:eq:ASI2.44}
\end{equation}

For the same lifted relative return \(f\),
the map
\begin{equation}
\begin{gathered}
 Q_f^+=(Y\times[0,1])/((y,1)\sim(f(y),0))\\
 \longrightarrow M_f=(Y\times[0,1])/((y,0)\sim(f(y),1)),\\
 [y,t]\longmapsto[y,1-t].
 \end{gathered}
\label{iv:k111:eq:ASI2.45}
\end{equation}
has line map \([v,t]\mapsto[v,1-t]\), with the same
full endpoint lift. It sends the two displayed
endpoint relations to one another. Its inverse
is the identical formula. It preserves the
physical line and reverses the parameter
orientation. Write \(J=-O\) for the resulting
Jin-oriented pair.

The whole scalar-reference construction gives
\begin{equation}
J_{r,-1}-J_{r,1}=(-72,0).
\label{iv:k111:eq:ASI2.46}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:RFB.1}
\endgroup
\end{equation}
Indeed \hyperref[iv:k111:part:fan-line]{the line isomorphism} and \hyperref[iv:k111:part:fan-integrals]{the full characteristic calculation} use \(U=M^*\);
its physical dual and original-to-Jin map give
\(k_M=+\int F_U^3\) in that coefficient
orientation, explicitly as in \cref{iv:k111:eq:RFB.40,iv:k111:eq:RFB.41,iv:k111:eq:RFB.42,iv:k111:eq:RFB.43}.
Thus in the positive outer orientation
\begin{equation}
O_{r,-1}-O_{r,1}=(72,0).
\label{iv:k111:eq:ASI2.47}
\end{equation}
These are directed equalities on the entire
fixed-source scalar reference word \((0,4)\).

The complete comparison is
\hyperref[iv:k111:part:fan-line]{the relative line isomorphism}
\(U_j\to I_j^*U_0\otimes\mathcal T^{12j}\), with outer primitive
\(-j(du+\alpha_qdv)\), the endpoint-to-initial clutch
\(w\mapsto e^{2\pi ib}w\), and the two native cap squares.
Its \hyperref[iv:k111:part:fan-integrals]{tangent and Euler calculation}
uses the full nilpotent tangent matrix and the integer Cox comparison.
Apply that comparison to the entire fixed-source scalar word \((0,4)\).

At \(j=-1\), \(a_j=q/(Z^2V_{\rm pt})\),
\(c_j=ZV_{\rm pt}\). Hence this final
reference has exactly \cref{iv:k111:eq:NS.16}\textquotesingle s native
chart, point marking, full endpoint
and cap product. Combining the directed
whole-reference equality with \cref{iv:k111:eq:ASI2.44} gives
\begin{equation}
O_c-O_{r,-1}=(-71,4),\qquad
                    J_c-J_{r,-1}=(71,-4).
\label{iv:k111:eq:ASI2.52}
\end{equation}
The correction is made once on the whole
reference after all its components and
its own cap have been included.

\paragraph{The source/root parameter rectangle.}\phantomsection\label{iv:k111:part:parameters}

Use the independent source cut \(\tau\) and
relative scalar-root coordinate \(\rho\),
based at the \(r_{\rm base}\).
The source, point and root family has
\(\mathcal H_\rho=e^{2\pi i\rho}A_{\rm base}\),
\(B_\rho=e^{6\pi i\rho}B_{\rm base}\).
On its original sector, the complete
cochain is the same as in \cref{iv:k111:eq:SI2.28} with the
corresponding \(\log r_\lambda\), and
its integer shifts. Equivalently
its varying part is \(\rho\ell_\infty\delta\).
For every integer root turn the full
ordinary/cap forward arrows are
\(q^j,h_\infty^j\), with reciprocal
endpoint-to-initial arrows and the
\(B^j\) reindex at the selected zero.
At four this is exactly \cref{iv:k111:eq:ASI2.30}.

The ordinary and cap displacements along the coupled diagonal
\(\rho=4\tau\) are
\begin{equation}
o_{\rm ord}=4\tau\frac{\log q}{2\pi i}\delta,\qquad
 o_{\rm cap}=4\tau\frac{\log h_\infty}{2\pi i}\delta.
\label{iv:k111:eq:parameter-displacements}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.31}
\endgroup
\end{equation}
The identity \(q_\infty q=h_\infty\) gives
\(F+o_{\rm ord}-o_{\rm cap}=F_{\rm ref}\).
Put
\begin{equation}
\mathfrak g=\operatorname{Log}(P^{-3}),\quad
 \mathfrak b=\operatorname{Log}(\lambda_{\rm base}\eta^6t^{-3}),
 \quad
 A_\rho=e^{\rho \mathfrak g},\quad
 D_\rho=e^{\rho \mathfrak b+3\pi i\rho(\rho-1)}.
\label{iv:k111:eq:ASI2.53}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.34}
\label{iv:k111:eq:NS.28}
\endgroup
\end{equation}
Here \(A_\rho,D_\rho\) denote the two point-coordinate
factors in this display; the root deck action
above remains the specified three-dimensional
cap map. Their point-coordinate product is \(C_\rho=(A_\rho,D_\rho)\).
With \(g=e^\mathfrak g\) and \(\Lambda_\rho=e^{6\pi i\rho}e^\mathfrak b\), it satisfies
\begin{equation}
C_{\rho+1}(g^{-1},\Lambda_\rho^{-1})=C_\rho,\qquad
 C_0=1,\qquad C_4=(g^4,e^{4\mathfrak b})=R_4^{-1}.
\label{iv:k111:eq:SI2.35}
\end{equation}
The native current-to-reference arrow is
\begin{equation}
C_\rho^N:(Z,a,c)\mapsto
      (A_\rho Z,(A_\rho^2D_\rho)^{-1}a,
                                  A_\rho D_\rho c).
\label{iv:k111:eq:ASI2.54}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:NS.29}
\endgroup
\end{equation}
It preserves the entire \(q\); its inverse
recovers that \(q\) and divides by the same
full functions. With
\(\Lambda_\rho=e^{6\pi i\rho}e^\mathfrak b\), subtraction
of the complete logarithms gives
\begin{equation}
C_{\rho+1}^N\,S(g^{-1},\Lambda_\rho^{-1})=C_\rho^N,
 \quad C_0^N=1,\quad C_4^N=S(g^4,e^{4\mathfrak b}),
\label{iv:k111:eq:ASI2.55}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:NS.30}
\endgroup
\end{equation}
Here
\begin{equation}
S(a,d):(Z,a_N,c_N)\longmapsto(aZ,(a^2d)^{-1}a_N,ad\,c_N)
\label{iv:k111:eq:NS.31}
\end{equation}
uses independent normal coordinates \(a_N,c_N\). This is the inverse of the
forward endpoint at the same
scalar-root endpoint. At the source-cut
edges, both \(\mathfrak g,\mathfrak b\) increase by \(-6\pi i\).
The native mismatch factors are therefore
\begin{equation}
(A,\beta)=(e^{-6\pi i\rho},e^{-12\pi i\rho}).
\label{iv:k111:eq:ASI2.56}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:NS.32}
\endgroup
\end{equation}
These are the factors at every intermediate integer corner, including the full
constant and based-unit values at the
initial source edge.

Writing \(w=e^{\pi i\rho}\), the full
held-Cox matrix identity is
\begin{equation}
T_{w^{-6}Z}\operatorname{diag}(w^{18},w^{12})
       =\operatorname{diag}(w^{18},w^{12})T_Z.
\label{iv:k111:eq:ASI2.57}
\end{equation}
In its right-complex quaternion coefficient
this is exactly
\begin{equation}
q_H\mapsto w^3q_Hw^{15}.
\label{iv:k111:eq:ASI2.58}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:NS.34}
\endgroup
\end{equation}
Both half-phase endpoints have sign
\((-1)^\rho\) at every integer corner.
The left adjoint is the rotation
on the fixed sphere and normal orbit
sphere, and extends linearly over their
specified three-balls. The full right
factor is its principal Hopf-line lift.
Thus this is a cap boundary map,
with closed paired Spin endpoints.
For the full complex factors, the normal sphere map is induced by
\begin{equation}
T_{A_\rho Z}
 \operatorname{diag}((A_\rho^2D_\rho)^{-1},
                    \overline{A_\rho D_\rho})T_Z^{-1}.
\label{iv:k111:eq:NS.35}
\end{equation}
Its inverse uses the reversed matrix product at the recovered point.
The Hermitian-ball map in \hyperref[iv:k111:part:hopf]{the Hopf cap}
extends these full factors. The vertical cutoff flow transports all
source derivatives and endpoint jets and is the identity on the
ordinary/root interface.

On the coupled diagonal \(\rho=4\tau\), the native second-factor
logarithm is \(4\tau(\mathfrak g+\mathfrak b)+3\pi i(16\tau^2-4\tau)\).
The quadratic suspension product has source logarithm \(4\tau \mathfrak g\)
and native second-factor logarithm \(4\tau(\mathfrak g+\mathfrak b)+96\pi i\tau^2\).
The complete functions \(\mathfrak g,\mathfrak b\) therefore cancel in their directed
comparison, leaving the physical scalar
\begin{equation}
F(\tau)=e^{3\pi i(16\tau^2+4\tau)}
       =e^{48\pi i\tau(\tau-1)}e^{60\pi i\tau},
 \quad(a,c)\mapsto(F^{-1}a,Fc).
\label{iv:k111:eq:ASI2.59}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k111:eq:SI2.37}
\label{iv:k111:eq:NS.37}
\endgroup
\end{equation}
The first displayed logarithm vanishes at
both endpoints and contracts by scaling
that logarithm. The second is the positive physical loop of winding thirty.
Its held-Hopf factor is the inverse right
phase; it acts by the same global physical
circle on every original point, root,
Cartier and cap chart. Its degree-three
pullback is zero because it depends only
on \(\tau\). It commutes with the full
source and finite-deck maps, extends on
the product Hopf cap, and has paired
Spin endpoint \(+1\). Replacing the
unflattened \(\tau\) by the endpoint-flat
cutoff adds only the displayed full
zero-endpoint logarithm differences;
the cutoff vertical flow transports all
normal jets and leaves \cref{iv:k111:eq:ASI2.30} fixed.

The whole scalar reference at \(j=-1\)
uses the same native conjugation in \cref{iv:k111:eq:ASI2.54}:
in \cref{iv:k111:eq:RFB.19} its \(D_j=D A^{-j}\) is \(DA\).
Its source-cut quaternion is therefore
exactly \cref{iv:k111:eq:ASI2.58}. This is the same-fan product obtained by the reference comparison,
including its cap and original point-line
coefficient. All four edges of the
source/root parameter rectangle are now
specified by \cref{iv:k111:eq:SI2.28,iv:k111:eq:ASI2.30} and \cref{iv:k111:eq:ASI2.53,iv:k111:eq:ASI2.54,iv:k111:eq:ASI2.55,iv:k111:eq:ASI2.56,iv:k111:eq:ASI2.57,iv:k111:eq:ASI2.58,iv:k111:eq:ASI2.59}.

The path from \(r_{\rm base}\) to \(r_0\) is
\(r(a)=r_0\exp(4(1-a)\operatorname{Log}s_*)\), \(0\le a\le1\),
with that same lifted logarithm in the annular cochain.
The coupled word is \((1,4)\), the
fixed-source scalar word is \((0,4)\),
and the fixed-scalar source word is
\((1,0)\). Pull back the displayed
family by the endpoint-fixed polygonal
homotopy from the diagonal to the source
edge followed by the scalar edge.
On each corner the full functional
equation in \cref{iv:k111:eq:ASI2.55} and the finite-cap
square in \cref{iv:k111:eq:ASI2.30} agree. The Hermitian
ball and full normal matrices extend
those maps over the selected caps,
with the winding-thirty map in \cref{iv:k111:eq:ASI2.59}.
Thickening these intervals gives the
pair-of-pants bordism of the
completed six-manifolds and their
physical line. Connections extend by
the same boundary derivatives.
Stokes on this bordism is additivity
of the two integer characteristic
numbers. Consequently \cref{iv:k111:eq:ASI2.52} is
exactly the Jin physical pair of the
fixed-scalar source word, proving
the first equality in \cref{iv:k111:eq:ASI2.3}.

\paragraph{The sphere and the marked source return.}\phantomsection\label{iv:k111:part:sphere}

At $r_{\rm src}=0$ the source is literally the E6-B source of
\cref{night:P3F.41}.  Use its sector $(a,b,m,n)=(2,3,3,1)$,
with the present finite character and entire annular reference, and
instantiate its selected Hom section by the coefficient \(qB_{2,3}/t^3\) in \cref{night:P3K.96}.
Equivalently, in \cref{night:P3F.46} take
$(m_6,n_6;m_2,n_2)=(3,1;1,0)$, whose determinant is one.
At the second site its root chart is the identity
$(z,X,Y)=(t,x,y)$, its norm-zero map is the identity, and
its common suspension map is $H_2=B_\lambda$.  Thus this is the original ordinary
$III$ piece.  These source, line and cap maps give the initial
oriented sphere.

The $(2,3;3)$ row of \cref{night:P3K.96} supplies the full family
through that initial unselected $III$ value.  Its six-factor multiplier is \cref{iv:k111:eq:SI2.9}, and its selected Hom is
$qB_{2,3}/t^3$.  Its cubic map is
$q_\infty=z^3$, $x=z^{-2}X$, $y=z^{-3}Y$, $t=z^{-3}$;
each original $f_2$ has weight $z^{-1}$, so the six factors
and selected-height factor give exactly
$B_{\rm sel}=(1-t_cz^3)B'_{2,3}$.  \Cref{iv:k96:eq:EX.14,iv:k96:eq:EX.15,iv:k96:eq:EX.16,iv:k96:eq:EX.17,iv:k96:eq:EX.18,iv:k96:eq:EX.19} give the point/O
Cartier correction, finite character and annular reference cochain.
The source and translation charts are those in the proof of \cref{night:P3K.94},
with the identity on $(x,y,t,r_{\rm src})$; the present line maps
are the $M_2$ maps of \cref{night:P3K.96} just identified.

Continue over the real path
$0\le r_{\rm src}\le1/4-s_*$, with $0<s_*<1/12$, using
\begin{equation}
\rho=-\sqrt{1-3r_{\rm src}},\qquad
 t_c=\frac{(\rho-1)^2(2\rho+1)}{27},\qquad
 t_o=\frac{(\rho+1)^2(1-2\rho)}{27}.
\label{iv:k111:eq:sphere:1}
\end{equation}
Here $t_c<0$, $t_o>0$ away from the initial endpoint, and
$t_c-t_o=4\rho^3/27\ne0$.  Thus the only source collision on
this path is the initial one just treated.  The height remains
$q=t-t_c$, the original sections remain marked, and the complete
source, Miller, toric and cubic-cap maps above continue along it.

The fixed scalar satisfies a uniform bound on the whole path.
Choose a fixed small $\delta>0$ in the selected-collision chart
range.  The compact initial portion
$[0,1/4-\delta]$ has a uniform scalar bound $\varepsilon>0$;
choose $s_*$ sufficiently small that
$|\lambda_0|s_*^{12}<\varepsilon$.  On the remaining portion put
$\sigma=1/4-r_{\rm src}\ge s_*$.  Then
$|\lambda_{\rm base}|/\sigma^{12}
=|\lambda_0|(s_*/\sigma)^{12}\le|\lambda_0|$.
Decreasing the scalar increases $D_B$ in \cref{iv:k111:eq:ASI2.8}, so the exact
bounds in \cref{iv:k111:eq:ASI2.10,iv:k111:eq:ASI2.11} still hold.  The cubic root remains the fixed
$r_0s_*^4$, with its prescribed character and reference cochain.

Use the local source/cap parameter lifts and a relative
partition agreeing with the full derivative on protected collars;
average over the physical circle and finite deck group.  Their
flow gives the source map.  In the original Cartier frames its
line lift is the linear ODE in \cref{iv:k111:eq:RB.29}
$\dot w_i=-a_iw_i$, with
$a_i=-\sum_k\chi_kX(g_{ik})/g_{ik}$.
The backward source flow and inverse linear ODE give its inverse.
The original Hopf tube and the primitive boundary maps of \cref{night:P3F.41,night:P3F.35}
travel through this same source/line/cap family.  Their Gysin and
van Kampen maps therefore transport the oriented sphere topology on
the stated selected fan.

The physical line and held quaternion
are the ones in \cref{iv:k111:eq:NC.10,iv:k111:eq:NC.11,iv:k111:eq:NC.13,iv:k111:eq:NC.15,iv:k111:eq:NC.19}. The \hyperref[iv:k68:part:physical-transfer]{physical-line inverse-clutch map} of \cref{night:P3K.68} identifies the class of the
return with
\begin{equation}
(4k_M-\ell_M)/24=(284+4)/24=12.
\label{iv:k111:eq:ASI2.60}
\end{equation}
The fixed-\(C_0\) free-coordinate
map in that same product is
\(k_M=\mu+\nu,\ell_M=4\mu\).
It is obtained by the same directed
Hopf transfer and negative-normal
conjugation, with both current cap
products fixed in \cref{iv:k111:eq:NC.19}. Hence
the source native pair is
\begin{equation}
(\mu,\nu)=(-1,72).
\label{iv:k111:eq:ASI2.61}
\end{equation}
The value of \(\mu\) follows from the integral Hopf coordinate
formula \(\ell_M=4\mu\).

Finally the original marked-node
cover has \(v=w^2-1\),
\(D=v-2\), \(s=v(v+4)/(4D^2)\).
At \(w=-1\), \(Z_T=Z_w\), and
\(ds/dw\ne0\); the positive small
\(w=-1\) circle is exactly one
positive original \(s\)-meridian.
The full point/source map at the
other mark first sends
\((Z,V_{\rm pt})\mapsto(Z^{-1},P^2V_{\rm pt})\),
then uses the target period
\((Q,P^{-2})\), giving
\((Q/Z,V_{\rm pt})\).
Its reciprocal and all \(r_2\)
Cartier factors are given in \cref{iv:k111:eq:SI2.21}.
Thus the result transports to the
positive \(w=+1\) loop on the
literally reflected fan \(JT_{-1}\).
The original source and good cubic
cap depend on \(w^2\), and their
finite character and annular
cochain are unchanged by that
specified source identity. The
fan marking in \cref{iv:k111:eq:ASI2.2} is the marking used throughout.

\end{proof}

\subsection{Selected-cusp returns for the doubled point line}\label{iv:sec:k112}
\begin{theorem}[Selected-cusp returns for the \(M_2\) line]
\hypertarget{tag-02TJ}{}\label{night:P3K.112}
\StatementRecord{night:P3K.112}{proved}{02TJ}{\SeriesRef{night:P3K.111}}
Use the marked source and point line
\[
 y^2=x^3+r_{\rm src}x^2+tx+t^2,\qquad G=(0,t),\qquad
 M_2=\mathcal O([2G]-[O]),\qquad s=\tfrac14-r_{\rm src},
\]
with chronological translation by \(-3G\) and selected height
\(q=t-t_c(s)\), where \(t_c(0)=0\). Choose a good cap
\begin{equation}
 m=3l,\quad l\ge1,\quad n\in\{1,-1\},\quad
 d_0\in\mathbb Z/m,
 \label{iv:k112:eq:IGC.1}
\end{equation}
its scalar root \(R_\lambda^m=\lambda\), finite character and annular reference, and a selected
lattice-basis fan. For these data choose a fixed nonzero scalar in the
common strict contraction range of this cap and the cubic reference
of \cref{night:P3K.111}. Traverse one positive \(s\)-circle with the
source, line, root and annular closing of that construction.

On the initial native fan \(T_{-1}\), the completed physical Jin pair,
native free coordinates and oriented return are
\[
 (k_M,\ell_M)=(71,-4),\qquad (\mu,\nu)=(-1,72),\qquad
 [\Sigma]=12\pmod{28}.
\]
For every signed vertical fan \(T_j=T(e_1+je_2,e_2)\),
\[
 (k_j,\ell_j)=(11-6j^3+24j^2-30j,-4),
\]
\[
 (\mu_j,\nu_j)=(-1,12-6j^3+24j^2-30j),\qquad
 S_j=2-j^3+4j^2-5j.
\]
The return is \(S_j\bmod28\), whose vertical image is
\[
 \{0,2,8,10,12,14,16,22,24,26\}.
\]
The \hyperref[iv:k112:part:all-fan]{character and prism construction}
and \hyperref[iv:k112:part:reconstruction]{finite fan reduction} below
compute the return on every selected lattice-basis fan. Its image is
\(\Theta_7=\mathbb Z/28\); the
\hyperref[iv:k112:part:witnesses]{twenty-eight paths} below give integer
representatives of every class. Each path begins with
\(T_{-1}\to T_0\), whose native pair is \((15,-10)\), and thus with
the \(T_0\) value \(2\).

On the two marked source sheets \(w\) near \(-1\) and \(+1\), related
by \(v=w^2-1\) in the \hyperref[iv:k112:part:root]{source-cover map}
below, the source/point reflection is \((Z,V)\mapsto(Q/Z,V)\).
For a basis matrix \(K\), its reflected fan has basis \(\iota K\),
where \(\iota=\operatorname{diag}(-1,1)\); its vertical value is
\(S_{1-j}\). All assertions use the chosen point/O
Cartier modules, theta and Miller coefficients, root character,
norm sign and annular integers. The characteristic and free-coordinate
calculations are integral before reduction modulo \(28\).
\end{theorem}
\begin{proof}\leavevmode\par

The initial pair is supplied by \cref{night:P3K.111}, with its
\hyperref[iv:k111:part:stokes]{physical-line and parameter orientation}.
We first use its cubic norm-one cap with root
\(\varrho=R_\lambda^l\), so \(\varrho^3=\lambda\).
In the supplying construction take
\(\lambda_0=\lambda/s_*^{12}\) and \(r_0=\varrho/s_*^4\).
Then its fixed source-loop scalar is
\((r_0s_*^4)^3=\lambda\), and its root is \(\varrho\).
The stated contraction range is the common range for these parameters
and the chosen cap. The general cap comparison below keeps this
ordinary source and scalar.

\paragraph{Point periods and source closing.}\phantomsection\label{iv:k112:part:periods}
Write \(V=V_{\rm pt}\) and use the coefficient from the \hyperref[iv:k111:part:miller]{Miller and theta calculation} in \cref{night:P3K.111}

\[
 \eta_2=a_T\Theta'_Q(1)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2},\qquad
 Q=P^2\varpi,\quad q=\varpi c_q,\quad t=Pu_t.
\]

The periods on a uniform selected \(q\)-disc over the source
circle are

\begin{equation}
 h:(Z,V,q)\longmapsto(\kappa qZ,\alpha V,q),\quad
 B:(Z,V,q)\longmapsto(gZ,\eta qV,q),                            \label{iv:k112:eq:VM2.4}
\end{equation}
\begin{equation}
 Q=q\kappa,\quad \kappa=P^2/c_q,\quad \alpha=P^2,\quad g=P^{-3},\quad
 \eta=\lambda\eta_2^6t^{-3}.
                                                                  \label{iv:k112:eq:VM2.5}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:IVM2.2}
\label{iv:k112:eq:AFM2.1}
\endgroup
\end{equation}

Every function is the original analytic function of \(q\) and the source
parameter. In particular the sixth power includes the theta derivative
and its constant value; the point/O modules and period maps are given in \cref{iv:k111:eq:SI2.18,iv:k111:eq:SI2.19,iv:k111:eq:SI2.20}.
The original positive source meridian has \(P\)-degree one. The complete
units \(c_q\),\(u_t\),\(\eta_2\) extend over the small source disc with nonzero values.
Their based logarithms have winding zero. The winding matrix of
\eqref{iv:k112:eq:VM2.4}, in the written \(h\),\(B\) order, is therefore

\begin{equation}
                         B_0=\begin{pmatrix}2&-3\\2&-3\end{pmatrix}.
                                                                  \label{iv:k112:eq:VM2.6}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:AFM2.2}
\endgroup
\end{equation}

The finite cap is the \hyperref[iv:k111:part:cap]{cubic cap} in \cref{night:P3K.111}, with source map \eqref{iv:k111:eq:SI2.22} and annular map \eqref{iv:k111:eq:SI2.28}. Its literal root source is
\(Y^2=X^3+r_{\rm src}z^2X^2+zX+1\) with \(t=z^{-3}\). Its marked sections, two graph
corrections \(E_P-E_O\), the small division point \(R'_0\), normalized chord \(F\),
invariant cube root of \(B'_{\rm sel}/F^3\), and chosen finite factor \(\zeta_3^d\)
with \(d\in\mathbb Z/3\), all extend jointly in \(s\) and \(z\). The displayed inverse modules and
the preserved refinement ideals give their extending inverses.
The selected multiplier \(h_\infty=1-t_c(s)z^3\) is the same full
function throughout. At the fixed scalar, \(r_\lambda=\varrho\) is constant.
The sector maps \eqref{iv:k111:eq:SI2.28} use fixed contours for their reference
Cauchy operators and the same integer cochain. Consequently those
source, line, cap, norm-root and sector maps are single-valued in \(s\)
on the selected circle, and the original source/cap closing is the
identity. The Tate coordinates use the same marked Weierstrass
scale and point coefficient, so they are periodic as well. Thus
the following products have this literal original identity closing;
no scalar-period reindex is introduced into that source loop.

\paragraph{Signed character and period changes.}\phantomsection\label{iv:k112:part:vertical-periods}
In fan \(T_j\) use

\begin{equation}
 Z_j=Z,\quad V_j=Z^{-j}V,\quad q_j=q,\qquad h_j=hB^j,
 \quad B_j=B.                                                 \label{iv:k112:eq:VM2.7}
\end{equation}

The inverse character arrow is \(V=Z_j^jV_j\) and the inverse generator
arrow is \(h=h_jB_j^{-j}\). These are identities on the common torus.
For each fan the primitive character semigroups define its affine
charts. The maps \eqref{iv:k112:eq:VM2.7} and their inverses identify
their common torus localizations; the two vertex extensions use
the charts belonging to the respective fans. The signed adjacent extending maps are given
in the \hyperref[iv:k112:part:cox]{Cox comparison} below.

Substitution in both original periods gives the complete functions

\begin{equation}
 \kappa_j=\kappa g^j,\qquad
 \alpha_j=\alpha\eta ^j\kappa^{-j}g^{-j^2},\qquad
 \eta_j=\eta g^{-j},                                       \label{iv:k112:eq:VM2.8}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:IVM2.6}
\endgroup
\end{equation}
\begin{equation}
 h_j:(Z_j,V_j)\mapsto(\kappa_jqZ_j,\alpha_jV_j),\qquad
 B_j:(Z_j,V_j)\mapsto(gZ_j,\eta_jqV_j).                        \label{iv:k112:eq:VM2.9}
\end{equation}

For example, the line factor of \(hB^j\) is \(\alpha(\eta q)^j\), and
the \(Z\) factor is \(\kappa qg^j\); its minus-\(j\) power gives exactly
\(\alpha_j\). This proves the cancellation of \(q^j\) before any winding
is taken. All functions and their reciprocal powers remain in
\eqref{iv:k112:eq:VM2.8}. The exact winding matrix is

\begin{equation}
 \mathsf B_j=
 \begin{pmatrix}2-3j&-3\\3j^2-5j+2&3j-3\end{pmatrix},
 \qquad\operatorname{tr}\mathsf B_j=-1.                      \label{iv:k112:eq:VM2.10}
\end{equation}

The two inverse integral changes preserve the original real period
lattice and its finite period-cell quotient. For each fixed finite
word of these fan changes the original strict contraction domain
supplies one uniform smaller selected tube. The exterior uses the
inverse \eqref{iv:k112:eq:VM2.7} map back to the original source, point line and cap.
It therefore has the unchanged original cap, finite character,
integer cochain and endpoint map. This constructs the family
and its original closing for every indicated signed integer \(j\).

\paragraph{Vertex charts and the ordinary double.}\phantomsection\label{iv:k112:part:ordinary}
The two regular toric vertex triples \((a,b,c)\) and \((u,v,w)\) have height
\(q=abc=uvw\). Their complete overlap rows are

\begin{equation}
\begin{array}{c|ccc}
 &u&v&w\\\hline
 C_0&\kappa_j\alpha_jbc&\alpha_j^{-1}ab&\kappa_j^{-1}b^{-1}\\
 C_1&g\eta_jbc&\eta_j^{-1}c^{-1}&g^{-1}ac\\
 C_2&a^{-1}&ab&ac.
\end{array}                                                   \label{iv:k112:eq:VM2.11}
\end{equation}

The local torus dictionary on the first vertex is
\(Z_j=b,\ V_j=c,\ q=abc\), with inverse \(a=q/(Z_jV_j)\). Its physical
weights are \((-1,0,+1)\). The rows follow by the literal \(h_j\),\(B_j\)
period translations in \eqref{iv:k112:eq:VM2.9}. The coordinate products equal \(q\).
Each row has the inverse obtained by recovering that same \(q\) and
dividing its complete functions there. Thus all \(q\) derivatives and
both native vertex collars are retained.

The \(C_2\) native charts are \((z,n_0,n_1)=(a,b,c)\) and \((u,v,w)\).
The \(C_1\) native charts are \((c,a,b)\) and
\((\eta_jv,gw,(g\eta_j)^{-1}u)\). Direct substitution gives \(z'=1/z\)
and \(n'_i=zn_i\) in both cases. They define periodic single native
products. Their doubles are their literal pullbacks under the
degree-two source-circle map, with the original identity source
closing and all cap-sector arrows pulled back at the same time.

Use \(s=s_*e^{2i\vartheta},\ 0\le\vartheta\le2\pi\), on this
literal double. The zero discriminant branch \(t_-(s)\) in
\hyperref[iv:proof:K99:E81]{the two-parameter Tate construction} of \cref{night:P3K.99}
is the present \(t_c(s)\): both solve
\[
27t^2+(18s-\tfrac12)t-4s(\tfrac14-s)^2=0
\]
and vanish at zero, where the derivative in \(t\) is \(-1/2\).
The analytic implicit-function inverse therefore identifies the
two branches. The height used here is \(q=t-t_c(s)\). The height
in the later \(M_6\) period formulas of that construction is
\(q+t_c(s)-t_+(s)\); adding \(t_+(s)-t_c(s)\) recovers \(q\).
The full \(M_2\) periods are given precisely in \cref{iv:k112:eq:VM2.4,iv:k112:eq:VM2.5}.

Keep the first vertex coordinates. Define the full second-vertex map
\begin{equation}\label{iv:k112:eq:full-vertex-height}
 \begin{gathered}
 \mathcal V_s(u,v,w)
   =(u,\eta_j(q,s)v,\kappa_j(q,s)w),\qquad q=uvw,\\
 H_s(q)=q\eta_j(q,s)\kappa_j(q,s).
 \end{gathered}
\end{equation}
Its target coordinate product is \(H_s(q)\), with
\(H_s'(0)=\eta_j(0,s)\kappa_j(0,s)\ne0\).
The compact source circle admits uniform smaller domains on which
the full inverse is
\[
 q=H_s^{-1}(uv'w'),\qquad
 (u,v',w')\longmapsto
 (u,v'/\eta_j(q,s),w'/\kappa_j(q,s)).
\]
Each reciprocal coefficient is evaluated at this recovered \(q\).
At the reference source value \(s_*\), the based map is
\(\mathcal V_{s_*}^{-1}\mathcal V_s\). Explicitly it is
\[
 (u,v,w)\longmapsto
 \left(u,\frac{\eta_j(q,s)}{\eta_j(\widehat q,s_*)}v,
          \frac{\kappa_j(q,s)}{\kappa_j(\widehat q,s_*)}w\right),
 \qquad \widehat q=H_{s_*}^{-1}(H_s(q)).
\]
Its inverse is \(\mathcal V_s^{-1}\mathcal V_{s_*}\):
recover \(q=H_s^{-1}(H_{s_*}(\widehat q))\), then multiply the two
normal coordinates by the reciprocal displayed ratios.
The two height equations and coefficient cancellations verify
both compositions.

After the carrying map, the ordered curve charts are
\[
 \begin{array}{c|c|c|c|c}
  &z&(n_0,n_1)&z'&(n'_0,n'_1)\\\hline
 C_0&b&(a,c)&\kappa_jw&(\eta_jv,u)\\
 C_1&c&(a,b)&\eta_jv&(\kappa_jw,u)\\
 C_2&a&(b,c)&u&(\eta_jv,\kappa_jw).
 \end{array}
\]
The coefficient functions in this table use the original \((q,s)\).
Direct substitution of the complete overlap rows gives
\begin{equation}
 D_0=\operatorname{diag}(\eta_j/\alpha_j,\kappa_j\alpha_j),
 \quad D_1=\operatorname{diag}(\kappa_j/g,g\eta_j),\quad
 D_2=\operatorname{diag}(\eta_j,\kappa_j).                      \label{iv:k112:eq:VM2.12}
\end{equation}
In these coordinates the full transition and its inverse are
\begin{equation}\label{iv:k112:eq:full-normal-transition}
 \begin{gathered}
 \mathcal F_{i,s}(z,n)=(z^{-1},zD_i(q,s)n),\qquad q=zn_0n_1,\\
 q=H_s^{-1}(z'n'_0n'_1),\qquad
 z=(z')^{-1},\qquad n=z'D_i(q,s)^{-1}n'.
 \end{gathered}
\end{equation}
Every determinant is \(\eta_j\kappa_j\), so the target product is
\(H_s(q)\). This proves the inverse formula in both directions.
In particular the full first-chart comparison and its reciprocal are
\[
 \begin{aligned}
 \mathcal F_{i,s_*}^{-1}\mathcal F_{i,s}(z,n)
  &=(z,D_i(\widehat q,s_*)^{-1}D_i(q,s)n),\\
 \mathcal F_{i,s}^{-1}\mathcal F_{i,s_*}(z,n')
  &=(z,D_i(q,s)^{-1}D_i(\widehat q,s_*)n'),
 \end{aligned}
\]
with the same two recovered-height equations as above.

The normal derivative is \(zD_i(0,s)\). Indeed,
\[
 D_i(q,s)-D_i(0,s)
   =q\int_0^1\partial_qD_i(tq,s)\,dt,
\]
and \(q=zn_0n_1\) is quadratic in the normal coordinates.
The remaining normal term is therefore cubic. The normal
coefficient restriction is the pullback \(s\mapsto(0,s)\), and
the based normal operator and its inverse are
\begin{equation}\label{iv:k112:eq:normal-restriction}
 K_i(s)=D_i(0,s_*)^{-1}D_i(0,s),\qquad
 K_i(s)^{-1}=D_i(0,s)^{-1}D_i(0,s_*).
\end{equation}
The full germs of \cref{iv:k112:eq:full-normal-transition}
are retained by the transport maps below.

Their determinant winding is \(2\sigma=-2\). Their first-entry
windings on this literal double are
\begin{equation}
 l_0=-6j^2+16j-10,\quad l_1=10-6j,\quad l_2=6j-6,
 \qquad \sigma=-1.                                                \label{iv:k112:eq:VM2.13}
\end{equation}
Define the complete based periodic logarithms \(\ell_{i0},\ell_{i1}\)
by
\[
 K_i(s)=\operatorname{diag}
 \bigl(e^{il_i\vartheta+\ell_{i0}(\vartheta)},
       e^{i(2\sigma-l_i)\vartheta+\ell_{i1}(\vartheta)}\bigr),
 \qquad \ell_{ia}(0)=\ell_{ia}(2\pi)=0.
\]
The angular factors remove exactly the two winding integers.
Each remaining loop has winding zero and value one at the reference
parameter, so lifting its logarithmic derivative gives the unique
based periodic logarithm. This retains the entire original unit
restricted to \(q=0\), with its initial coefficient in \(D_i(0,s_*)\).
The full \(q\)-dependent units remain in the transition germs.

Use the endpoint-flat radial profile \(\chi(x)\), with values
zero and \(\pi/2\), given by \cref{iv:k48:eq:radial-function}.
Its variable \(x\) is the radial variable of that construction.
In the quaternion coordinate
\(\upsilon=n_0+j_{\rm quat}\overline{n_1}\), set
\begin{equation}
 H_d(x,\vartheta)=
 (\sin\chi(x)e^{id\vartheta}+j_{\rm quat}\cos\chi(x))
 (\sin\chi(x)+j_{\rm quat}\cos\chi(x))^{-1},
 \qquad \upsilon\longmapsto H_{\sigma}\upsilon H_{l_i-\sigma},                          \label{iv:k112:eq:VM2.14}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:AFM2.8}
\endgroup
\end{equation}
Both factors defining \(H_d\) are unit quaternions; its inverse
reverses them. The angular map has inverse
\(\upsilon\mapsto H_\sigma^{-1}\upsilon H_{l_i-\sigma}^{-1}\).
For \(\upsilon=x_0+ix_1+j_{\rm quat}x_2+k_{\rm quat}x_3\),
the inverse real-coordinate dictionary is
\((n_0,n_1)=(x_0+ix_1,x_2+ix_3)\).
At the outer radial end its complex factors are
\(e^{il_i\vartheta}\), \(e^{i(2\sigma-l_i)\vartheta}\).
After the angular map multiply the two complex coordinates by
\[
 \exp\!\bigl(2\chi(x)\ell_{i0}/\pi\bigr),\qquad
 \exp\!\bigl(2\chi(x)\ell_{i1}/\pi\bigr).
\]
Call the resulting normal map \(\mathcal K_i(x,s)\).
Its inverse first divides by these complete exponentials and
then applies the displayed inverse quaternion map.
Its radial endpoints are \(I,K_i(s)\); it is the identity at
\(\vartheta=0,2\pi\), with all periodic derivatives.
On a curve tube take \(x=2\chi(|z|^2/(1+|z|^2))/\pi\).
On the interval where \(\chi\) varies, its angle is a coordinate
with inverse \(\chi^{-1}\); this is the polar-angle coordinate
in the subsequent prism calculation. The endpoint collars
carry the constant endpoint maps.
The normal collar equality is exactly
\[
 zD_i(0,s_*)K_i(s)=zD_i(0,s).
\]
It is the derivative comparison of the full based vertex map.

Apply \hyperref[iv:k48:part:gluing]{the full plumbing gluing construction}
to these transition germs and the two vertex maps. The exact
coefficient dictionary for its four slots is
\[
 \begin{array}{c|cccc}
 \text{slot in \cref{night:P3K.48}}&\kappa&\alpha&g&\eta\\
 \text{present coefficient}&\kappa_j&\alpha_j&g&\eta_j .
 \end{array}
\]
The inverse dictionary assigns each present coefficient to the
indicated slot. The parameter circle is the present literal double,
and its normal interpolation is the displayed \(\mathcal K_i\)
with the actual windings \(l_i,2\sigma-l_i\).
For the full germs, normal rescaling
\(R_\tau(z,n)=(z,\tau n)\) gives explicitly
\[
 R_\tau^{-1}\mathcal F_{i,s}R_\tau(z,n)
   =(z^{-1},zD_i(\tau^2q,s)n),\qquad \tau>0.
\]
Its inverse is \(R_\tau^{-1}\mathcal F_{i,s}^{-1}R_\tau\).
At zero these extend to
\[
 (z,n)\mapsto(z^{-1},zD_i(0,s)n),\qquad
 (z',n')\mapsto((z')^{-1},z'D_i(0,s)^{-1}n').
\]
The analytic units and compact parameter circle give common small
domains for this smooth isotopy and its inverse.
The construction uses the full collar velocity
\[
 \partial_\tau(R_\tau^{-1}\mathcal F_{i,s}R_\tau)
       \circ(R_\tau^{-1}\mathcal F_{i,s}^{-1}R_\tau).
\]
Choose a smaller closed collar whose full rescaled trajectories remain
inside the common germ domain. Their union over the rescaling interval
and compact parameter circle is compact. Take a smooth collar cutoff
equal to one on that entire union, supported in the larger common domain.
On the smaller collar its flow from zero to one is the full transition
composed with the inverse of the displayed normal map; the reversed flow
is that normal map composed with the full inverse transition.
Thus both flows agree on the full collar, including every normal jet.
The original full vertex maps are protected on their vertex collars;
the three open curve tubes have disjoint supports. Rescaling and
cutoffs in coordinate moduli intertwine the original physical circle.
Thus the full coefficients, including all their normal derivatives,
are carried by these maps and their inverses.

Let \(\mathcal N_s\) be the resulting map from the full plumbing
to its normal plumbing, and \(\mathcal K_s\) the normal product
to the reference normal plumbing, assembled from the three
\(\mathcal K_i\) and the prescribed vertex arrows.
The complete product and its inverse are
\begin{equation}\label{iv:k112:eq:full-ordinary-product}
 \mathcal P_s=\mathcal N_{s_*}^{-1}\mathcal K_s\mathcal N_s,\qquad
 \mathcal P_s^{-1}=\mathcal N_s^{-1}\mathcal K_s^{-1}\mathcal N_{s_*}.
\end{equation}
Their second-vertex restrictions are
\(\mathcal V_{s_*}^{-1}\mathcal V_s\) and
\(\mathcal V_s^{-1}\mathcal V_{s_*}\), with the full height
arrows of \cref{iv:k112:eq:full-vertex-height}.
They are based, periodic and reciprocal on the protected collars
and all higher normal overlaps.
Carry the rounded boundary, its defining function and metric by
these maps. In the reference product the original physical height
is \(q_s\circ\mathcal P_s^{-1}\), where \(q_s=t-t_c(s)\)
on the source plumbing. A retained source, point-line, cap or
annular arrow is composed with \(\mathcal P_s^{-1}\) on its
plumbing input; its inverse is composed with \(\mathcal P_s\)
on its plumbing output. These equations retain both directions
of every marked boundary map and the original source/cap closing.

\paragraph{Action and stable-derivative prisms.}\phantomsection\label{iv:k112:part:prisms}
The physical tangent weights and ordered normal differences are
\(w=(0,1,-1)\text{ and }d=(-2,-1,-1)\), by \eqref{iv:k112:eq:VM2.11}. Under \eqref{iv:k112:eq:VM2.14} the action
on \(\upsilon\) is

\begin{equation}
 \upsilon\longmapsto
 (H_{\sigma} e^{-iw_i\phi/2}H_{\sigma}^{-1})\upsilon
 (H_{l_i-\sigma}^{-1}e^{id_i\phi/2}H_{l_i-\sigma}).                    \label{iv:k112:eq:VM2.15}
\end{equation}

The retained logarithms and full normal-rescaling flow give its
based homotopy to the original action. The corresponding trace,
with \(U=\cos x+j_{\rm quat}\sin x\) and \(E_i=e^{iw_i\phi/2}\), is exactly

\begin{equation}
 E_i^{-1}UE_iH_{\sigma}E_i^{-1}H_{\sigma}^{-1}U^{-1}
 H_{l_i-\sigma}^{-1}e^{id_i\phi/2}H_{l_i-\sigma}.                       \label{iv:k112:eq:VM2.16}
\end{equation}

For the explicit \(H_d\), differentiation on its oriented path-parameter
sphere gives \(\text{degrees }-d\text{ and }d\) for \(H_diH_d^{-1}\) and \(H_d^{-1}iH_d\).
The positive quaternion volume evaluates an axis of degree \(e\) and
angle \(c\phi/2\) as \(c\) \(e\). In the Maurer product identity the radial
endpoint terms are constant central signs and the \(\vartheta\) endpoint
terms cancel in these periodic charts. The resulting normal and
stable-derivative degrees are therefore, with their ordered
Spin lifts,

\begin{equation}
 I_i=\sigma w_i+d_i(l_i-\sigma),\qquad W_i=\sigma w_i-d_i(l_i-\sigma).             \label{iv:k112:eq:VM2.17}
\end{equation}

At \(\phi=2\pi\) the base Spin sign \((-1)^{w_i}\) cancels the normal sign.
Close the traces by generic normal sections at the two vertices,
paths in their links, and the parameter-independent orbit
caps \(D_\vartheta^2\times S_\phi^1\). The vertex maps have two-dimensional
image. The coordinate-to-ambient stable-frame map extends over
each annulus times \(D^4\), whose \(H^3\) vanishes. Hence these specified
closures add zero to the three-degrees. These are precisely the
same oriented \hyperref[iv:k106:part:action-prisms]{action and derivative prisms} as in \cref{night:P3K.106}, with the coefficients in \eqref{iv:k112:eq:VM2.12} and the windings in \eqref{iv:k112:eq:VM2.13}.

Substitution gives

\[
 I=(12j^2-32j+18,\ 6j-12,\ 6-6j),
\]
\begin{equation}
 W=(-12j^2+32j-18,\ 10-6j,\ 6j-4).                          \label{iv:k112:eq:VM2.18}
\end{equation}

Let \(\mathrm V\) be the variation matrix and \(\delta\) the 
ambient stable derivative in this ordinary double product. The
oriented orbit-prism identity \(\partial\Delta=-\Delta\partial\),
applied to the retained relative discs, gives

\begin{equation}
 \mathrm V(w_i e_i-w_0e_0)=I_i e_i-I_0e_0,\qquad
 w_i\delta_i-w_0\delta_0=W_i-W_0.                           \label{iv:k112:eq:VM2.19}
\end{equation}

As \(w_0=0\), its selected free entries are determined exactly:

\begin{equation}
\begin{array}{c|cc}
 &\mathrm V_{ii}&\delta_i\\\hline
 C_1&6j-12&12j^2-38j+28\\
 C_2&6j-6&-12j^2+26j-14.
\end{array}                                                   \label{iv:k112:eq:VM2.20}
\end{equation}

The map to the held native quaternion has its literal derivative
\(dc=-u^{-1}(du)u^{-1}q_H+u^{-1}dq_H\). Remove the first term by its
invertible triangular shear homotopy. Its oriented normal-meridian
third class is +1 in the \hyperref[iv:k23:part:products]{relative exterior product} of \cref{night:P3K.23}. The relative disc
orientation is \(D_i=-[D_y^3]\). Therefore its ordinary free coordinates
obey \(2n_i=\delta_i-\mathrm V_{ii}\) and \(m_i=-\mathrm V_{ii}-n_i\). This evaluates

\begin{equation}
\begin{array}{c|cc}
 &m^{\mathrm{ord}}&n^{\mathrm{ord}}\\\hline
 C_1&-2(3j-2)(j-2)&2(3j-5)(j-2)\\
 C_2&2(3j-5)(j-1)&-2(3j-2)(j-1).
\end{array}                                                   \label{iv:k112:eq:VM2.21}
\end{equation}

These two selected coordinates follow from the nonfixed rows
of the action and derivative prism equations.

\paragraph{The native product and its square.}\phantomsection\label{iv:k112:part:native}
On either native star the complete native-to-ordinary boundary is

\begin{equation}
 q_H\longmapsto(UH_{\sigma}U^{-1})q_HH_{l_i-\sigma},                     \label{iv:k112:eq:VM2.22}
\end{equation}

with the logarithms and nonlinear maps of the \hyperref[iv:k112:part:ordinary]{ordinary product}. Its left
third degree is \(2\sigma=-2\): the boundary Maurer integral of the explicit
\eqref{iv:k112:eq:VM2.14} path over the Hopf-oriented sphere times \(\vartheta\) is twice
its angular winding. The right factor depends only on radial and
parameter variables and has degree zero. The inverse-cylinder
extension over \(D^3\times I\) consequently has endpoint \((2,0)\). Its
same factors extend over \(D^3\times D^4\), preserving the cap boundary
and adding no disc-supported class. Thus the ordinary return is
the native return followed by \(L^2\). Subtract two from each first
entry in \eqref{iv:k112:eq:VM2.21} to obtain the native doubled pairs

\begin{equation}
\begin{array}{c|cc}
 C_1&-2(3j-5)(j-1)&2(3j-5)(j-2)\\
 C_2&2(3j-2)(j-2)&-2(3j-2)(j-1).
\end{array}                                                   \label{iv:k112:eq:VM2.23}
\end{equation}

Choose a connection compatible with the single native
product \eqref{iv:k112:eq:VM2.11}. Its literal pullback to the double circle has
endpoint \(f^2\), with the same identity source closing and full cap
maps on both sheets. The ordinary connection, changed back by
\eqref{iv:k112:eq:VM2.22}, has that identical native boundary connection. Their affine
interpolation with fixed boundary gives an isotopy of relative
endpoints. The integral free-coordinate homomorphism sends \(f^2\)
to twice the coordinates of \(f\). Injectivity of multiplication by
two in \(\mathbb Z\) gives the single native pairs

\begin{equation}
\begin{array}{c|cc}
 &m&n\\\hline
 C_1&-(3j-5)(j-1)&(3j-5)(j-2)\\
 C_2&(3j-2)(j-2)&-(3j-2)(j-1).
\end{array}                                                    \label{iv:k112:eq:VM2.1}
\end{equation}

The central finite-group coordinate is carried by this single family.

\paragraph{Cox maps and signed resets.}\phantomsection\label{iv:k112:part:cox}
For a vertex arrow \(((AD)^{-1}a,Ab,Dc)\), its full native \(C_2\) Cox
lift is

\begin{equation}
 (a_0,a_1,c_0,c_1)\longmapsto
 (a_0,(AD)^{-1}a_1,A c_0,D c_1),\qquad
 q=a_0a_1c_0c_1.                                             \label{iv:k112:eq:VM2.24}
\end{equation}

In \(C_1\) order \((c,a,b)\) its normal factors are \(((AD)^{-1},A)\), so
the same full lift is
\[
(a_0,Da_1,(AD)^{-1}c_0,Ac_1).
\] The fixed-\(C_0\)
order \((b,a,c)\) has normal factors \(((AD)^{-1},D)\). These are literal
coordinate permutations of \eqref{iv:k112:eq:VM2.11}. All maps preserve \(q\) and have
their reciprocal inverses at the same source point. Their four
weights sum to zero. They commute with the auxiliary Cox action
and the physical circle. Transporting their Hermitian norms gives
the same positive radial normalization on the common conifold.

Apply \cref{iv:lemma:cox-hopf-action} to the unit Cox
coordinates obtained by the full reciprocal of
\eqref{iv:k112:eq:VM2.24}:
\[
 (a'_0,a'_1,c'_0,c'_1)\longmapsto
 (a'_0,ADa'_1,A^{-1}c'_0,D^{-1}c'_1).
\]
The coefficients are evaluated at the unchanged original
\(q=a'_0a'_1c'_0c'_1\), and the inverse is
\eqref{iv:k112:eq:VM2.24}. In \(C_1\) order the reciprocal
factors are \((1,D^{-1},AD,A^{-1})\), whose inverse factors
are \((1,D,(AD)^{-1},A)\). Use these reciprocal arrows as
coordinates on the transported Cox link. The transported
Hermitian metric makes them the unit tuple
\((a_0,a_1,c_0,c_1)\) of that lemma.

Its coordinate dictionary is the identity on this tuple,
with \(j=j_{\rm quat}\) and \(\theta=\vartheta\); the inverse
dictionary has \(j_{\rm quat}=j\) and \(\vartheta=\theta\).
Thus
\[
 u=a_0+j_{\rm quat}a_1,\quad
 v=c_0+j_{\rm quat}\overline{c_1},\quad
 q_H=uv,\quad h=uiu^{-1},\quad k=v^{-1}iv.
\]
For \(u=u_0+iu_1+j_{\rm quat}u_2+(ij_{\rm quat})u_3\)
and \(v=v_0+iv_1+j_{\rm quat}v_2+(ij_{\rm quat})v_3\),
the inverse tuple is
\[
 (a_0,a_1,c_0,c_1)
 =(u_0+iu_1,u_2-iu_3,v_0+iv_1,v_2+iv_3).
\]
The two product inverses use \(u=u_h,v=u_h^{-1}q_H\)
and \(v=u_k^{-1},u=q_Hu_k\) on the two sphere charts of
\cref{iv:cox:eq:hopf-inverses}, followed by this coordinate
inverse and the full forward coefficient arrow.

For arbitrary integral weights \((A_0,A_1,C_0,C_1)\), put
\[
 \begin{aligned}
 \Gamma&=(\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_4)\in(S^1)^4,\\
 \Gamma_1&=e^{i(A_0-A_1)\vartheta/2},&
 \Gamma_2&=e^{i(A_0+A_1)\vartheta/2},\\
 \Gamma_3&=e^{i(C_0+C_1)\vartheta/2},&
 \Gamma_4&=e^{i(C_0-C_1)\vartheta/2},\\
 S&=A_0+A_1+C_0+C_1.
 \end{aligned}
\]
The exact coefficient dictionary is
\((\Gamma_1,\Gamma_2,\Gamma_3,\Gamma_4)
 =(a_\theta,d_\theta,e_\theta,b_\theta)\) at
\(\theta=\vartheta\), with the reverse equality as inverse.
The lemma's arrows \(u'=\Gamma_1 u\Gamma_2\), \(v'=\Gamma_3 v\Gamma_4\)
give the two boundary-product actions
\[
 h'=\Gamma_1 h\Gamma_1^{-1},\qquad k'=\Gamma_4^{-1}k\Gamma_4,\qquad
 q_H'=\Gamma_1 e^{hS\vartheta/2}q_H\Gamma_4
      =\Gamma_1 q_He^{kS\vartheta/2}\Gamma_4 .
\]
In these coefficient names their inverses are
\[
 \begin{aligned}
 h&=\Gamma_1^{-1}h'\Gamma_1,&
 q_H&=e^{-hS\vartheta/2}\Gamma_1^{-1}q_H'\Gamma_4^{-1},\\
 k&=\Gamma_4 k'\Gamma_4^{-1},&
 q_H&=\Gamma_1^{-1}q_H'\Gamma_4^{-1}e^{-kS\vartheta/2}.
 \end{aligned}
\]
Each row uses its own recovered sphere point.
\Cref{iv:cox:eq:action-inverses,iv:k40:eq:SF.8}
supply both inverse compositions, the identity
\((q_H')^{-1}h'q_H'=k'\), and the full periodic seam
with both paired central endpoints.
The positive moduli and all based unit logarithms
in \eqref{iv:k112:eq:VM2.24} preserve that same identity by their stated invertible
paths. The common normal-rescaling flow carries all higher germs
on both rulings simultaneously.

The common boundary comparison and its disc extension are

\begin{equation}
 \tau(h,q_H)=(q_H^{-1}h q_H,q_H),\quad
 T(y,q_H)=(q_H^{-1}yq_H,q_H),\quad
 T^{-1}(y,q_H)=(q_Hyq_H^{-1},q_H).                            \label{iv:k112:eq:VM2.25}
\end{equation}

Here \(\tau=T|_{S^2\times S^3}\), with
\(\tau^{-1}(k,q_H)=(q_Hkq_H^{-1},q_H)\).
The arbitrary-weight actions above have domain
\(S^2\times S^3\); \(T\) and its displayed inverse have
domain \(D^3\times S^3\).
\Cref{iv:cox:eq:exterior-map} supplies their smoothness
at \(y=0\) and preservation of the product orientation.
These applications carry the same held quaternion and
complete native Hopf boundary with its physical circle.
Period translates use \eqref{iv:k112:eq:VM2.9} with every
unit. Outside the small selected neighbourhood the original source,
Cartier line, cubic cap and full annular closing are the identity
comparison in the \hyperref[iv:k112:part:periods]{source closing} and \hyperref[iv:k112:part:vertical-periods]{period changes} above.

The \(C_2\) change is \(T_j\longmapsto T_{j+1}\), with full reset

\begin{equation}
 Z_{j+1}=Z_j,\quad V_{j+1}=Z_j^{-1}V_j,\quad
 h_{j+1}=h_jB_j,\quad B_{j+1}=B_j,                           \label{iv:k112:eq:VM2.26}
\end{equation}
\begin{equation}
 \kappa_{j+1}=\kappa_jg,\quad
 \alpha_{j+1}=\alpha_j\eta_j\kappa_j^{-1}g^{-1},\quad
 \eta_{j+1}=\eta_jg^{-1}.                                   \label{iv:k112:eq:VM2.27}
\end{equation}

The reverse \(C_1\) change is \(T_j\longmapsto T_{j-1}\), with

\begin{equation}
 V_{j-1}=Z_jV_j,\quad h_{j-1}=h_jB_j^{-1},\quad
 \kappa_{j-1}=\kappa_jg^{-1},\quad
 \alpha_{j-1}=\alpha_j\eta_j^{-1}\kappa_jg^{-1},\quad
 \eta_{j-1}=\eta_jg.                                       \label{iv:k112:eq:VM2.28}
\end{equation}

The two-ruling coordinate maps are
\((n_0/n_1,zn_1,n_1)\) and \((n_1/n_0,zn_0,n_0)\), whose products are
\(q=zn_0n_1\). Their shared rank-one matrix has rows
\((n_0,n_1)\) and \((zn_0,zn_1)\). The \(C_1\) normal interchange is the constant
unitary path with eigenspaces \((1,1),(1,-1)\) and eigenvalues
\(1,e^{\pi it}\); it preserves the real normal orientation and the
scalar transition. Its endpoint is
\(S(z,x,y)=(z,y,x)\), with inverse \(S^{-1}=S\).
We specify the named target orders of these maps.

For \(C_2\) at \(j\), the source native order is
\((z,n_0,n_1)=(a,b,c)\). The character map
\(Z_{j+1}=Z_j,V_{j+1}=Z_j^{-1}V_j\) gives the target
vertex \((a',b',c')=(ab,b,c/b)\), with inverse
\((a,b,c)=(a'/b',b',b'c')\). Its target \(C_1\) native order is
\[
 (z',n'_0,n'_1)=(c/b,ab,b)
             =(n_1/n_0,zn_0,n_0).
\]
The inverse native triple is
\((z,n_0,n_1)=(n'_0/n'_1,n'_1,z'n'_1)\).
These two rational charts have \(n_0\ne0\) and \(n'_1\ne0\), respectively.
For \(C_1\) at \(j\), use \((z,n_0,n_1)=(c,a,b)\).
The character map to \(j-1\) instead gives the target \(C_2\) triple
\[
 (z',n'_0,n'_1)=(a/b,b,bc)
             =(n_0/n_1,n_1,zn_1).
\]
Its inverse is \((z,n_0,n_1)=(n'_1/n'_0,z'n'_0,n'_0)\),
on the source and target opens \(n_1\ne0\) and \(n'_0\ne0\).
This is exactly \(S\) applied to the first displayed rational triple.
All four arrows preserve the original height.

Write \(J_2(x_0,x_1)=(x_1,x_0)\). In the Cox chart
\(z=a_1/a_0,n_0=a_0c_0,n_1=a_0c_1\), the actual two maps are
\[
 \pi_2(a,c)=(c,J_2a),\qquad
 \pi_2^{-1}(a',c')=(J_2c',a'),
\]
\[
 \pi_1(a,c)=(J_2c,a),\qquad
 \pi_1^{-1}(a',c')=(c',J_2a').
\]
They are the permutations of
\cref{iv:cox-target:eq:permutations}, with the identity
dictionary on all four coordinates and its identity inverse.
They give the complete maps between the two stable resolutions.
The displayed first rational chart for \(\pi_2\) requires
\(a_0c_0\ne0\), and its target inverse chart requires
\(a'_0c'_1\ne0\). For \(\pi_1\) these conditions are
\(a_0c_1\ne0\) and \(a'_0c'_0\ne0\).
For the full rank-one matrix \(M=ac^t\), the target matrices are
\(M^tJ_2\) and \(J_2M^t\), respectively. Their height products
equal \(a_0a_1c_0c_1\).

These identifications retain every complete coefficient.
Denote the two preceding Cox multiplier rows by
\[
 \Psi_2(A,D)=(1,(AD)^{-1},A,D),\qquad
 \Psi_1(A,D)=(1,D,(AD)^{-1},A).
\]
For \(\pi_2\) the permuted row is
\((A,D,(AD)^{-1},1)\). Applying the auxiliary factor
\(A^{-1}\) to its first pair and \(A\) to its second gives
\[
 (1,D/A,D^{-1},A)=\Psi_1(A,D/A).
\]
For \(\pi_1\) the permuted row is
\((A,(AD)^{-1},1,D)\); the same auxiliary factor gives
\[
 (1,A^{-2}D^{-1},A,AD)=\Psi_2(A,AD).
\]
The inverse auxiliary factor is \(A\).
The two coefficient substitutions have inverse maps
\((A',D')\mapsto(A',A'D')\) and
\((A',D')\mapsto(A',D'/A')\), respectively.
These are equalities of full analytic functions at the same
preserved height. They are the character substitutions
\(V\mapsto V/Z\) and \(V\mapsto ZV\), with the complete
period functions of \eqref{iv:k112:eq:VM2.26},
\eqref{iv:k112:eq:VM2.27} and \eqref{iv:k112:eq:VM2.28}.

These are also the exact full native products on their second
charts. For \(C_2\) at \(j\), that chart is
\((u,v,w)=(a^{-1},ab,ac)\). After
\((a',b',c')=(ab,b,c/b)\), the target \(C_1\) second native chart is
\[
 (\eta_{j+1}v',gw',(g\eta_{j+1})^{-1}u')
 =(1/c',a'c',b'c')=(b/c,ac,c).
\]
Thus, in the source second native coordinates
\((z,n_0,n_1)=(u,v,w)\), its target coordinates are
\((n_0/n_1,n_1,zn_1)\), with inverse
\((z',p',q')\mapsto(q'/p',z'p',p')\).
For \(C_1\) at \(j\), its source second native chart is
\[
 (\eta_jv,gw,(g\eta_j)^{-1}u)=(1/c,ac,bc).
\]
After \((a',b',c')=(a/b,b,bc)\), the target \(C_2\) second chart is
\[
 ((a')^{-1},a'b',a'c')=(b/a,a,ac).
\]
In those source second native coordinates the map is
\((n_1/n_0,zn_0,n_0)\), with inverse
\((z',p',q')\mapsto(p'/q',q',z'q')\).
These expressions come by substituting the complete overlap rows
of \eqref{iv:k112:eq:VM2.11} and the full identities
\eqref{iv:k112:eq:VM2.27}, \eqref{iv:k112:eq:VM2.28}.
They commute with both native overlaps
\((z,n)\mapsto(z^{-1},zn)\) and their reciprocals.
Every coefficient cancels as an analytic function at the original
\((q,s)\). Differentiating these identities therefore retains all
base and parameter derivatives.

At the initial parameter put \(A_*=A(q,s_*)\),
\(D_*=D(q,s_*)\), and
\(\overline A=A/A_*,\ \overline D=D/D_*\).
The two complete target substitutions are multiplicative:
their based rows are exactly
\[
 \Psi_1(\overline A,\overline D/\overline A),\qquad
 \Psi_2(\overline A,\overline A\overline D).
\]
The based auxiliary factor is \(\overline A^{-1}\), with
inverse \(\overline A\). These equalities retain the full initial
functions; their reciprocal rows give both inverse maps.

Here is the metric and positive-radius identification used on
the native boundary. In a first chart put
\[
 N_z=\sqrt{1+|z|^2},\qquad
 a=(1,z)/N_z,\qquad c=N/\|N\|_{\rm E},\qquad
 r_N=N_z\|N\|_{\rm E}>0,
\]
where \(N=(n_0,n_1)\) and \(\|\cdot\|_{\rm E}\) is the
Euclidean norm. Then the exact Cox representative is
\((a,r_Nc)\), and its inverse is \(N=a_0r_Nc\).
In chart \(a_l\ne0\), use its corresponding unit
representative and \(N^{(l)}=a_lr_Nc\). For the retained
positive Hermitian matrix \(H_l\), the metric radius and inverse are
\[
 r_H=r_N|a_l|\sqrt{c^*H_lc},\qquad
 r_N=\frac{r_H}{|a_l|\sqrt{c^*H_lc}}.
\]
In particular \(r_N=N_zr_H/\sqrt{c^*H_0c}\) on the first chart.
The native overlap is \(N^{(1)}=zN^{(0)}\), with
\(H_1=|z|^{-2}H_0\); its unit representatives differ by
the same auxiliary phase. Thus these full maps and inverses
agree on both charts.
For \(\pi(a,c)=(J_2^ec,J_2^fa)\), with
\((e,f)=(0,1)\) or \((1,0)\), applying \(\pi\) to the
actual representative gives \((r_NJ_2^ec,J_2^fa)\).
The positive auxiliary rescaling \((r_N^{-1},r_N)\) gives
\((J_2^ec,r_NJ_2^fa)\), with the same height and transformed
rank-one matrix. Its inverse uses the inverse permutation
and the same positive-radius dictionary.
The target metric radius is
\(r'_H=r_N|a'_l|\sqrt{(c')^*H'_lc'}\), and its reciprocal
uses the recovered target point. Thus the unit-link permutation
is accompanied by the full original metric-radius maps.
All full native chart coefficients and their reciprocals are
applied before and after this dictionary. The ordinary transport,
when used, retains its recovered heights in
\cref{iv:k112:eq:full-vertex-height,iv:k112:eq:full-ordinary-product}.

Apply \cref{iv:lemma:cox-ordered-target-frame} in these unit
coordinates, with the identity dictionary
\((u,v,h,k_0,Q)=(u,v,h,k,q_H)\) to the common Cox product above;
the inverse restores the names \(k,q_H\).
Put \(\mathbf k=ij\), \(F(q)=\mathbf k\overline q\mathbf k^{-1}\),
and \(G(y,Q)=(F(y),F(Q))=G^{-1}(y,Q)\).
After \(G\tau\), write \(y=F(k_0),R=F(Q)\).
The lemma's exact spinor maps give
\[
 \begin{array}{c|cc|cc}
  &u'&v'&h'&Q'\\\hline
 \pi_2&F(v)&j\overline u&y&-yR\mathbf k\\
 \pi_1&\overline vj&F(u)&\mathbf k^{-1}y\mathbf k&\mathbf k yR.
 \end{array}
\]
Use its smooth \(\beta(r)\), zero near zero and \(\pi/2\)
on a full boundary collar, and its reciprocal units
\[
 a_\pm(y)=\cos\beta(|y|)
       \ \pm\ \frac{y}{|y|}\sin\beta(|y|),\qquad a_\pm(0)=1.
\]
Its whole-disc maps and inverse maps are
\[
 \mathcal R_2(y,R)=(y,a_-(y)R\mathbf k),\qquad
 \mathcal R_2^{-1}(y,Q')=(y,a_+(y)Q'\mathbf k^{-1}),
\]
\[
 \mathcal R_1(y,R)=(\mathbf k^{-1}y\mathbf k,
                       \mathbf k a_+(y)R),
\]
\[
 \mathcal R_1^{-1}(y',Q')
   =(y,a_-(y)\mathbf k^{-1}Q'),\qquad
             y=\mathbf k y'\mathbf k^{-1}.
\]
Consequently the actual ordered-target exterior arrows are
\[
 H_i=\mathcal R_iGT,\qquad
 H_i^{-1}=T^{-1}G^{-1}\mathcal R_i^{-1},\qquad i=1,2.
\]
Here \(T,T^{-1}\) are the whole \(D^3\times S^3\) maps in
\eqref{iv:k112:eq:VM2.25}. On the unit boundary these give
exactly \(P_+\pi_iP_+^{-1}\), and the retained radius gives
the same square on the full collar. The \(\mathcal R_i\)
and \(G\) factors have the positive product-disc extensions
of the supplying lemma.

For arbitrary four angles \((\alpha_0,\alpha_1,\gamma_0,\gamma_1)\),
use the identical angle tuple of the supplier, with its identity
inverse, and put
\[
 p=e^{i(\alpha_0-\alpha_1)/2},\qquad
 t=e^{i(\gamma_0-\gamma_1)/2},\qquad
 \Theta=\alpha_0+\alpha_1+\gamma_0+\gamma_1.
\]
The complete post-reset action and its inverse on the unit link are
\[
 (y,R)\longmapsto(tyt^{-1},t e^{y\Theta/2}Rp),\qquad
 (y',R')\longmapsto(y,e^{-y\Theta/2}t^{-1}R'p^{-1}),
 \quad y=t^{-1}y't.
\]
On the full radial collar retain the radius and use its unit
direction in the exponential. The target tuples are respectively
\((\gamma_0,\gamma_1,\alpha_1,\alpha_0)\) and
\((\gamma_1,\gamma_0,\alpha_0,\alpha_1)\); their inverses
are the displayed inverse permutations. In the post-reset
left/right factors the target pairs are \((t,p^{-1})\) and
\((t^{-1},p)\). Thus
\cref{iv:cox-target:eq:angle-square} gives both full squares
and both reciprocal squares. For the physical weights,
\((0,-1,0,1)\) on \(C_2\) is carried by \(\pi_2\) to
\((0,1,-1,0)\) on \(C_1\); \(\pi_1\) carries the latter
back to the former. Their total weight is zero, so these
squares extend over the entire product disc with the same
physical parameter. The associated-line maps and inverses
are \([x,z]\mapsto[\mathcal R_i x,z]\) and
\([x',z]\mapsto[\mathcal R_i^{-1}x',z]\), with the original
character; the covariant dual arrows preserve evaluation.

Let \(B_{s,\vartheta}\) and \(B_{t,\vartheta}\) denote the full
source and target native coordinate arrows just specified:
the reciprocal complete coefficient arrows, native charts,
metric-radius maps and Hopf products, in that order.
Their inverses reverse these displayed maps at their recovered
points. The original-family comparison and inverse are
\[
 B_{t,\vartheta}^{-1}H_iB_{s,\vartheta},\qquad
 B_{s,\vartheta}^{-1}H_i^{-1}B_{t,\vartheta}.
\]
Write
\(\mathcal X_{i,\vartheta}=B_{t,\vartheta}^{-1}H_iB_{s,\vartheta}\)
for this actual family arrow. The preceding two-chart identities
give the same Cox permutation on each native boundary at every
parameter, and its chosen exterior extension is the same \(H_i\).
On these products the based collar transports are
\(B_{s,\vartheta}^{-1}B_{s,0}\) and
\(B_{t,\vartheta}^{-1}B_{t,0}\).
Let \(\mathsf P_{s,\vartheta}\) be the actual source transport
chosen in the \hyperref[iv:k112:part:native]{native-product proof},
with these full collar values. Its carried target transport
and inverse are
\[
 \mathsf P_{t,\vartheta}
   =\mathcal X_{i,\vartheta}\mathsf P_{s,\vartheta}
      \mathcal X_{i,0}^{-1},\qquad
 \mathsf P_{t,\vartheta}^{-1}
   =\mathcal X_{i,0}\mathsf P_{s,\vartheta}^{-1}
      \mathcal X_{i,\vartheta}^{-1}.
\]
On the collar substitution gives
\(\mathsf P_{t,\vartheta}=B_{t,\vartheta}^{-1}B_{t,0}\);
in particular
\(\mathsf P_{t,\vartheta}^{-1}\mathcal X_{i,\vartheta}
 \mathsf P_{s,\vartheta}\mathcal X_{i,0}^{-1}=1\).
This is the full native gauge identity, including all initial
reference factors and every derivative. The affine interpolation
of boundary-compatible connections in that native-product proof
compares the carried connection with the target connection
relative to these same full collars.
When ordinary transport enters a \(B\) map, its complete height
arrows remain
\(\widehat q=H_{s_*}^{-1}H_s(q)\) and
\(q=H_s^{-1}H_{s_*}(\widehat q)\), with every coefficient
evaluated at its displayed recovered height.

The complete period substitutions above extend them to all
period translates. On the absolute exterior torus the character
inverse identifies the source and point line with the original
ones. If \(\Phi_s,\Phi_t\) are their full annular attachments
and \(\Upsilon\) this identity in absolute source coordinates,
the cap arrow and inverse are
\(\Phi_t\Upsilon\Phi_s^{-1}\) and
\(\Phi_s\Upsilon^{-1}\Phi_t^{-1}\).
These are compositions of the full source, line and root maps
of the paragraphs \hyperref[iv:k112:part:annulus]{\emph{The annular reference and inverse}} and \hyperref[iv:k112:part:caps]{\emph{Cap products with prescribed boundary}}; they retain
both norms, every finite character and every original coefficient.
The selected tube is the common smaller tube for the finite
fan word specified in the paragraph \hyperref[iv:k112:part:vertical-periods]{\emph{Signed character and period changes}}.

For the fan labels put \(u=e_1+je_2,\ v=e_2\). The \(C_2\) operation replaces
the diagonal between \(n+u\) and \(n+v\) by that between \(n\) and \(n+u+v\);
the two resulting triangles are exactly \(T(u+v,v)\), one directly
and one after \(n\longmapsto n+v\). The inverse adjacent-cell operation gives
\(T(u-v,v)\). These literal translates produce \eqref{iv:k112:eq:VM2.26} and \eqref{iv:k112:eq:VM2.28},
including their period-generator changes. This proves both signed
directions in the original lattice.

The \hyperref[iv:k23:part:generators]{relative-disc generators} of \cref{night:P3K.23} \(L\),\(R\) are the left and right degree-one
quaternion maps on \((D^3,S^2)\) and extend over \(D^3\times D^4\). The
disc-supported generator \(C\) uses
\(\Theta_7=\mathbb Z/28\) with \(\mu(\Sigma_a)=a/28\).
Its positive sign is fixed by the
\hyperref[iv:k23:part:central-sign]{oriented commutator plumbing}
and physical line
\hyperref[iv:k68:part:physical-transfer]{map} in \cref{night:P3K.68}. The \hyperref[iv:k23:part:conjugation]{full-link conjugations} are
\(TLT^{-1}=R\) and \(TRT^{-1}=L^{-1}R^2C\). Hence the common exterior
arrow sends \((m,n,a)\text{ to }(-n,m+2n,a+n)\). The fixed anti-quaternion reset interchanges the two free
entries and retains the central entry, as in the cited marked
relative comparison. The actual ordered target further composes
with \(\mathcal R_2\) or \(\mathcal R_1\) above.
Apply \cref{iv:cox-target:eq:isotopies} with the identity
dictionary \((y,q)=(y,Q)\) to the marked product of \cref{night:P3K.23} and
its inverse \((y,Q)=(y,q)\). In the present coordinates its
paths use \(k_\eta=e^{\eta\mathbf k\pi/2}\) and
\(a_{\pm,\eta}\), obtained by replacing \(\beta\) by
\(\eta\beta\), and are
\[
 \mathcal R_{2,\eta}(y,Q)=(y,a_{-,\eta}(y)Qk_\eta),\qquad
 \mathcal R_{1,\eta}(y,Q)=
 (k_\eta^{-1}yk_\eta,k_\eta a_{+,\eta}(y)Q).
\]
Their inverse maps are respectively
\[
 (y',Q')\longmapsto(y',a_{+,\eta}(y')Q'k_\eta^{-1}),
\]
\[
 (y',Q')\longmapsto(y,a_{-,\eta}(y)k_\eta^{-1}Q'),
 \qquad y=k_\eta y'k_\eta^{-1}.
\]
The supplier proves that these paths preserve both radii and
join the identity to the displayed target-frame maps. For
the actual return \(f\), fixed on its full boundary collar,
the supplied relative isotopy and reciprocal are
\(\mathcal R_{i,\eta}f\mathcal R_{i,\eta}^{-1}\) and
\(\mathcal R_{i,\eta}f^{-1}\mathcal R_{i,\eta}^{-1}\).
Its positive product-disc extension carries the central
clutch with its original orientation. The literal marked
generator, all full source-coordinate conjugations and their
inverses remain. Therefore the complete ordered-target result is

\begin{equation}
                        (m,n,a)\longmapsto(m+2n,-n,a+n).
                                                                  \label{iv:k112:eq:VM2.29}
\end{equation}

Substitution of \eqref{iv:k112:eq:VM2.1} gives the \(C_1\) pair at \(j+1\) from the \(C_2\) pair
at \(j\), and the \(C_2\) pair at \(j-1\) from the \(C_1\) pair at \(j\). Thus the
complete free pairs are checked on both ends of both directed
arrows before their central changes are read. Since \(L\) and \(R\) extend
over the seven-disc, the central entry is the absolute return.
Its changes are

\begin{equation}
 S_{j+1}-S_j=-(3j-2)(j-1),\qquad
 S_{j-1}-S_j=(3j-5)(j-2),                                      \label{iv:k112:eq:VM2.2}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:IVM2.31}
\endgroup
\end{equation}

Summing these differences, using the reverse arrows for negative \(j\), gives

\begin{equation}
                 S_j-S_0=-j^3+4j^2-5j\quad\hbox{in }\Theta_7.
                                                                  \label{iv:k112:eq:VM2.3}
\end{equation}

\paragraph{The two marked fans.}\phantomsection\label{iv:k112:part:markings}
The \hyperref[iv:k111:part:native-charts]{protected collision star} of \cref{night:P3K.111} has \(c_0=ZV_{\rm pt}\), while its \hyperref[iv:k111:part:reference-moving]{moving scalar reference} has \(c_R=Z^{-1}V_{\rm pt}\). From the literal first-vertex dictionary
in \eqref{iv:k112:eq:VM2.11} and the period-aligned other vertex, these are respectively
\(T_{-1}\) and \(T_1\). Their positive-diagonal ordered column matrices are

\[
 P_N=\begin{pmatrix}1&-1\\-1&2\end{pmatrix},\qquad
 P_R=\begin{pmatrix}1&-1\\1&0\end{pmatrix}.
\]

Put \(H=\left(\begin{smallmatrix}0&1\\-1&2\end{smallmatrix}\right)\) as a two-by-two matrix. Then
\(P_RH=\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)\) and \(P_RH^2=P_N\), by direct multiplication.
The complete two reverse-\(C_1\) continuation is \eqref{iv:k112:eq:VM2.28} followed by
\eqref{iv:k112:eq:VM2.28}, with its original exterior, cap and full Cox maps at both
steps. Its common torus coefficient is exactly \(c_0=Z^2c_R\) and
\(a_0=Z^{-2}a_R\). At the vertices it uses the two ruling changes
in \cref{iv:k112:eq:VM2.24,iv:k112:eq:VM2.25,iv:k112:eq:VM2.26,iv:k112:eq:VM2.27,iv:k112:eq:VM2.28,iv:k112:eq:VM2.29}; the pole of the torus inverse is retained as the reason
to use those charts. The \hyperref[iv:k111:part:fan-cut]{fixed-source scalar cap} of
\cref{night:P3K.111} uses its own endpoint word and cap continuation.
The present maps compare the fixed-scalar source loops.

For the present fixed-scalar source loop, the two reverse changes
have complete free inputs

\[
 (m_{C1},n_{C1})\big|_{j=1}=(0,2),\qquad
 (m_{C1},n_{C1})\big|_{j=0}=(-5,10).
\]

Their central increments are +2 and +10. Therefore the 
fixed-scalar returns in these two marked fans satisfy

\begin{equation}
                              S_{-1}-S_1=12\quad(\bmod 28).
                                                                  \label{iv:k112:eq:VM2.30}
\end{equation}

\paragraph{The source map and period squares.}\phantomsection\label{iv:k112:part:source}
Use the four functions of \eqref{iv:k112:eq:VM2.5} on a smaller
uniform selected \(q\)-disc. We use the relative source, line and
boundary construction of \cref{night:P3K.72,night:P3K.89,night:P3K.76} with the
following explicit coefficient maps. Their winding vector in the order
\((\kappa,\alpha,g,\eta)\) is \((2,2,-3,-3)\), and their full
source and point-line maps are those of
\hyperref[iv:k111:part:miller]{the point-period calculation} in
\cref{night:P3K.111}.

For a fixed signed \(j\), solve
\begin{equation}
                  Q(q',s)=Q(q,s)g(q,s)^j.
 \label{iv:k112:eq:IVM2.3}
\end{equation}
Since \(\partial_qQ(0,s)=\kappa(0,s)\ne0\), the holomorphic
inverse of \(Q\) gives \(q'=a_j(q,s)q\) with
\(a_j(0,s)=g(0,s)^j\). Compactness of the source circle
gives one radius for this \(j\), and the inverse on the
image collar. Uniqueness makes both maps periodic
in \(s\). This uses that image collar, with no change
of its marked radial boundary.

Set \(c(q,s)=g(q',s)/g(q,s)\). It equals one at \(q=0\).
Its holomorphic logarithm zero there is single-valued
in \(s\). On the suspension cover the source map is
\begin{equation}
 (q,Z,\gamma_j)\longmapsto
       (q',c(q,s)^{\gamma_j}Z,\gamma_j).
 \label{iv:k112:eq:IVM2.4}
\end{equation}
The \(h_j=hB^j\) square is exactly \eqref{iv:k112:eq:IVM2.3}, and the \(B\)
square is
\begin{equation}
 c^{\gamma_j+1}g(q,s)=g(q',s)c^{\gamma_j}.
 \label{iv:k112:eq:IVM2.5}
\end{equation}
The inverse first uses the inverse \(q\)-map and then
the reciprocal \(c\) coefficient. At the node the two
branch multipliers are reciprocal units, with \(c-1=O(q)\);
they extend over the \(xy=Q\) source and preserve
both marked branches.

The character, generator and coefficient changes are
\eqref{iv:k112:eq:VM2.7}--\eqref{iv:k112:eq:VM2.9}, including
\(V=Z_j^jV_j\) and \(h=h_jB_j^{-j}\). The period square cancels
the full \(q^j\) and carries both point/O modules and every Miller
factor. The exterior uses these recovered source and line coordinates;
its finite cap, root character and annular cochain are unchanged.

\paragraph{The fixed graph and normal map.}\phantomsection\label{iv:k112:part:graph}
Let \(\gamma_j\) be the real coefficient of the contracting
\(B\)-period. Put \(Q_j=q\kappa_j\) and use the real logarithms
\((L_Q,L_\alpha,L_g,L_\eta)=
(\log|Q_j|,\log|\alpha_j|,\log|g|,\log|q\eta_j|)\).
Its exact torus formula is
\begin{equation}
 \gamma_j=
 \frac{L_Q\log|V_j|-L_\alpha\log|Z_j|}
      {L_QL_\eta-L_\alpha L_g}.
 \label{iv:k112:eq:IVM2.7}
\end{equation}
The denominator has leading term \((\log|q|)^2\) and
is nonzero on the chosen collar. The \(h_j\)
adds \((L_Q,L_\alpha)\), hence has lift zero in
\(\gamma_j\), while \(B\) has lift one.
The outward direction of \cref{night:P3F.9} is \(-\gamma_j\).
In its two conifold charts the moment equations are
\begin{equation}
 2b=r-|y|^2/r,\qquad 2b'=|x|^2r-1/r,\qquad
 \frac{db'}{db}=
 \frac{|x|^2+r^{-2}}{1+|y|^2r^{-2}}>0.
 \label{iv:k112:eq:IVM2.8}
\end{equation}
On the exceptional interval use
\begin{equation}
 \gamma_j=\tfrac12-\epsilon(r-1)/(r+1),\quad
 0<\epsilon<\tfrac14.
 \label{iv:k112:eq:IVM2.9}
\end{equation}
Its two endpoint lifts are \(1/2+\epsilon,1/2-\epsilon\),
with derivatives \(-4\epsilon\) in both endpoint moment
coordinates. Extend on the two half-lines by the 
exterior coefficient, using the relative positive-vector
field and its inverse; repeat by \(B\)-translation.
The full positive unit norms remain in this construction.

\eqref{iv:k112:eq:IVM2.4} preserves the source normalization and its two
marked points. Interpolate the transported graph height
and the reference height in this common short arc.
The endpoint order remains strict. Away from the two
node preimages the normalization is injective, so this
is an embedded-sphere isotopy. Extend its velocity to
a tube by a cutoff, periodically in \(s\), and integrate.
Backward integration is the inverse. This constructs
the graph comparison relative to the original exterior.

In the fixed-star charts \(q=ZAB\), the normal map is
\begin{equation}
                  (Z,A,B)\longmapsto(Z,a_j(q,s)A,B).
 \label{iv:k112:eq:IVM2.10}
\end{equation}
It intertwines the second chart \(A_1=ZA,B_1=ZB\);
its inverse first recovers \(q\) by \eqref{iv:k112:eq:IVM2.3}.
The \(c^{\gamma_j}=1+O(q)\) correction has no extra
normal linear term. The new-to-old spinor-line
Cartier map multiplies by \(Z^j\): at \(x/y=Z\)
it sends
\begin{equation}
        (x^{-j-1}y^j,x^{-j}y^{j+1})\longmapsto(1/x,y).
 \label{iv:k112:eq:IVM2.11}
\end{equation}
The determinant frames and the Hom/adjoint normal
arrows therefore agree literally. The remaining
normal coefficient is the entire \(g(0,s)^j\),
with winding \(-3j\). The graph-normal derivative
is the positive triangular derivative of the
constructed isotopy. The base sphere map extends
over its three-ball by that velocity and a collar
cutoff. Its full adjoint Hopf map and physical
principal-circle lift remain part of the comparison.

\paragraph{The relative line and boundary arrow.}\phantomsection\label{iv:k112:part:line}
Write \((u,v,\xi,\gamma)\) for the real coefficients of the
source vanishing period, \(h\), physical \(\delta\), and
\(B\). The character map gives
\begin{equation}
 u_j=u,\quad v_j=v,\quad
 \gamma_j=\gamma-jv,\quad \xi_j=\xi-ju.
 \label{iv:k112:eq:IVM2.12}
\end{equation}
The positive \(q\)-deck is
\((u,\xi)\mapsto(u-v,\xi-\gamma)\). The original positive
\(s\)-deck is
\begin{equation}
       u\mapsto u-2v+3\gamma,\qquad
       \xi\mapsto\xi-2v+3\gamma.
 \label{iv:k112:eq:IVM2.13}
\end{equation}
Conjugating by \eqref{iv:k112:eq:IVM2.12} gives the full new integral decks
\[
 q:\ (u,\xi_j)\mapsto(u-v,\xi_j-\gamma_j),
\]
\begin{equation}
 s:\quad
 u\mapsto u+(3j-2)v+3\gamma_j,\qquad
 \xi_j\mapsto \xi_j-(3j^2-5j+2)v-(3j-3)\gamma_j.
 \label{iv:k112:eq:IVM2.14}
\end{equation}
All zero-winding unit displacements are the derivatives
of the complete based logarithms in \eqref{iv:k112:eq:IVM2.2} and \eqref{iv:k112:eq:IVM2.6}.
They are retained with these integral terms.

For the physical line \(M\) of this \(M_2^\times\) family, put \(U=M^*\), with the physical-circle convention of \cref{night:P3K.68}. Let \(\alpha_q,\theta\) have period one, with
\(q=|q|e^{2\pi i\alpha_q}\) and \(s=s_*e^{2\pi i\theta}\).
The earlier double-cover coordinate obeys
\(\theta=\vartheta/\pi\pmod1\), since both formulas give
\(s=s_*e^{2i\vartheta}\).
The integral parts of the coefficient connections are
\[
 A_0=d\xi+(\alpha_q-3\theta)d\gamma+2\theta\,dv,
\]
\begin{equation}
 A_j=d\xi_j+(\alpha_q+(3j-3)\theta)d\gamma_j
                         +(3j^2-5j+2)\theta\,dv.
 \label{iv:k112:eq:IVM2.15}
\end{equation}
Their difference in original coefficients is
\begin{equation}
 A_j-A_0=-j[du+(\alpha_q+2\theta)dv-3\theta\,d\gamma]
                      +\hbox{the full unit derivative}.
 \label{iv:k112:eq:IVM2.16}
\end{equation}
The target \(q'\) angle is
\(\alpha_q-3j\theta\) plus its full unit term.
The reference at \(q'\), expressed in the new coefficients,
is
\begin{equation}
 A_{0,q'}=d\xi_j+(\alpha_q-(3j+3)\theta)d\gamma_j
                                      +2\theta\,dv.
 \label{iv:k112:eq:IVM2.17}
\end{equation}
Subtracting leaves the exact integral residual
\begin{equation}
           (3j^2-5j)\theta\,dv+6j\theta\,d\gamma_j.
 \label{iv:k112:eq:IVM2.18}
\end{equation}

Choose nested fixed-sphere tubes \(U_0\Subset U_1\Subset U_2\)
with all surgery and connection changes in \(U_1\).
Use their real lifts to make the graph maps \(b,\gamma\),
equal to \(v,\gamma_j\) outside, constant on \(U_2\).
They extend constantly over the same Hopf cap.
The endpoint-to-initial theta-cut coefficient arrows
\(w\mapsto e^{2\pi ib}w\) and
\(w\mapsto e^{2\pi i\gamma}w\) define lines
\(\mathcal T_b,\mathcal T_\gamma\), with curvatures
\(\Xi=d\theta\wedge db,\Psi=d\theta\wedge d\gamma\).
Their squares and product vanish. To determine the integral line,
apply the removal, cap and Wang sequences of
\cref{night:P3K.72} to the graph and cap maps just constructed.
On a fixed-parameter piece the free groups have generators
\(H_1=\mathbb Z\langle b,\gamma\rangle\) and
\(H_2=\mathbb Z\langle\text{Hopf meridian},b\times\gamma\rangle\).
Here the removal adds the normal meridian, the cap identifies it
with the Hopf meridian, and the cap kills the primitive fibre class.
On the quotient by the physical circle, the source deck in
\eqref{iv:k112:eq:IVM2.14} changes only the \(u\) coordinate;
the \(q\)-deck has already killed that class
primitively. Thus the parameter map fixes \(b,\gamma\) and the
oriented meridian. It cannot add a meridian to \(b\times\gamma\):
the carried Euler line has value one on the meridian and zero on
that regular real-period torus, whose commuting coefficients are
constant at fixed \((q,s)\). Wang adds the ordered classes
\(\theta\times b\) and \(\theta\times\gamma\).
The line difference has values \(0,0,3j^2-5j,6j\) on these four
generators, by \eqref{iv:k112:eq:IVM2.18} and the displayed
theta-cut arrows. The opposite product orders reverse the last
two signs: the coordinate interchange has derivative
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
and leaves the complex line coefficient unchanged.
All four evaluations of the ratio line therefore vanish.
The full relative line map is
\begin{equation}
 U_j\simeq U_{0,q'}\otimes
        \mathcal T_b^{\,3j^2-5j}\otimes\mathcal T_\gamma^{\,6j}.
 \label{iv:k112:eq:IVM2.19}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:AFM2.13}
\endgroup
\end{equation}

Use \cref{iv:k66:part:cech-disc-extension} of \cref{night:P3K.66} and
\hyperref[iv:k72:part:relative-line]{the prescribed-line construction} of \cref{night:P3K.72}
with the four integral evaluations just computed.
Here is its prescribed-boundary extension. The \(q\)-monodromy
kills \(u\) primitively, while \(\theta,b,\gamma\) extend over
the piece. The sole remaining boundary character is the \(q\)
angle. At one theta choose a smooth free source section
\(|Z_*|=1,v=\gamma_j=0\), away from the marked sections
and fixed graph. Its physical coefficient \(Z_*^{-j}\),
the \(q'\) map and both tensor frames extend over that disc.
Multiplication in the target by the extending constant \(Z_*^j\)
gives coefficient one in the prescribed period frames, as in the
cited disc construction. Thus the remaining \(q\)-degree is zero. For a full ratio-line frame \(E_i\), use its transported norm
\(r_i=\|E_i\|\) and unit frame \(\widehat E_i=r_i^{-1}E_i\);
the inverse frame map is \(E_i=r_i\widehat E_i\).
Choose these unit-frame transitions \(e^{2\pi ir_{il}}\). Remove their zero
integral two-cocycle, solve \(r_{il}=a_l-a_i\) by a
partition, and use \(e^{-2\pi ia_i}\widehat E_i\) as frames.
Remove the extending theta, \(b,\gamma\) characters.
The remaining real boundary logarithm extends by
a collar cutoff. This gives exactly the prescribed
outer arrow, including the full unit factors and
\eqref{iv:k112:eq:IVM2.16}; its inner cap arrow is computed below.

\paragraph{Tangent comparison and four pairings.}\phantomsection\label{iv:k112:part:pairings}
Set \(\tau=\log Q/(2\pi i)\), \(\psi=\log g/(2\pi i)\),
\(\Delta\psi=\log c/(2\pi i)\). The first two are cut
logarithms, and the last is the periodic
logarithm zero at \(q=0\). For the covariant coframe
\(\omega=du+\operatorname{Re}\tau\,dv+
\operatorname{Re}\psi\,d\gamma\), the full source block is
\begin{equation}
 \omega'=\omega+\operatorname{Re}(\Delta\psi)(d\gamma-j\,dv),
 \quad dv'=dv,\quad d\gamma'=d\gamma-j\,dv.
 \label{iv:k112:eq:IVM2.20}
\end{equation}
All base derivatives of the full periods are retained
in the complementary off-diagonal block. In order
\((\omega,\gamma,v)\), the source block is unipotent
upper triangular. Its strictly upper triangular
connection and curvature have zero trace-square.
The base map is \(r'=r+\log|a_j|\),
\(\alpha_q'=\alpha_q+\arg(a_j)/(2\pi)\), \(\theta'=\theta\).
It retains winding \(-3j\). Its collar connection
depends on two boundary angles and the interval,
so its curvature-square vanishes. The full derivative
is block triangular; the trace-square is the sum
of these two diagonal blocks. Thus the full tangent
collar has zero Pontryagin transgression. No logarithm
of \(g\) is contracted on the source circle.

Use \hyperref[iv:k89:part:tangent]{the full tangent-collar construction} of \cref{night:P3K.89} on these source and suspension maps.
With the carried \(U\)-curvature \(F\) and orientation
\(\Omega_+=dr\wedge d\alpha_q\wedge du\wedge dv
\wedge d\gamma\wedge d\theta\), the pairings are
\begin{equation}
 \int F^2\Xi=1,\quad \int F^2\Psi=0,\quad
 \int p_1\Xi=0,\quad \int p_1\Psi=2.
 \label{iv:k112:eq:IVM2.21}
\end{equation}
For the first, freeze theta and denote its source value by \(s_0\).
The full units have holomorphic logarithms on the \(q\)-disc.
Use \hyperref[iv:k76:part:local-pairing]{the local primitive calibration} of \cref{night:P3K.76}
with its auxiliary period-one parameter \(\varphi\) and line factor
\(e^{2\pi i\varphi}\eta(q,s_0)\). Its original closing exponent
is \(e=0\), with unit one. The logarithmic path,
its source-node field, real-period boundary field,
height isotopy of \cref{night:P3F.9}, Cartier/Hopf arrow and invariant
line lift carry this source piece to the
\hyperref[iv:k62:part:c2-bordism]{two-ruling comparison} in \cref{night:P3K.62}. Its two outer normal arrows
and shared inner physical gauge extend over the
complete common link and cap. Its separate integer
corrections vanish; its full Euler collar is
\(3\int F^2\Xi-3\). This fixes the pairing to one.
The carried connections retain the theta decks
and make the same calibration on every slice.

Use the full graph-line construction in \hyperref[iv:k89:part:pairings]{the four-pairing proof} of \cref{night:P3K.89}.
For \(F^2\Psi\), take a gamma level outside the
fixed graph\textquotesingle s short arc. It is the selected
\(I_1\) source \(E\), disjoint from the surgery and cap.
Its full boundary phase is
\begin{equation}
 \phi_\alpha(q',s)=2\theta+
  (2\pi)^{-1}\operatorname{Im}
       \operatorname{Log}[\alpha(q',s)e^{-4\pi i\theta}].
 \label{iv:k112:eq:IVM2.22}
\end{equation}
At frozen theta the connection is \(d\xi+\phi_\alpha\,dv\).
The \(q\)-deck has \(\xi\)-shift \(-\gamma\); at gamma zero
its \(q\) holonomy is zero. The line has degree zero
on the normalization sphere. Extend the source graph
\(b\) over the vanishing handle by its constant attaching
lift, and extend the connection as
\(d\xi+\phi_\alpha\,db\). Its full curvature is
\(d\phi_\alpha\wedge db\), with square zero.
The free section disc and the Cech/logarithm map
above retain its exact boundary frame. Terms with
\(d\theta\) vanish when wedged with \(\Psi\).

Use the relative level cobordism of \hyperref[iv:k89:part:pairings]{the four-pairing proof} of \cref{night:P3K.89}.
For \(p_1\Xi\), the regular graph level, chosen outside
\(U_2\), has its relative level cobordism to the original
three-dimensional source level times gamma. Its tangent
connection is source-pulled, so its four-form integral
is zero. The complete collar transgression just proved
is zero. The modified regular level is used through
this cobordism.

Use the complex-oriented node clutch of \hyperref[iv:k89:part:pairings]{the four-pairing proof} of \cref{night:P3K.89}.
For \(p_1\Psi\), on the node \(xy=q\) keep
\(\Omega=dx\wedge dy\), \(V=(x,-y)\),
\(H=(\bar y,\bar x)/R^2\), \(R^2=|x|^2+|y|^2\).
Then \(dq(H)=\Omega(V,H)=1\). The Tate horizontals
\begin{equation}
 H_x=H-\bar y(xR^2)^{-1}V=(0,1/x),\qquad
 H_y=H+\bar x(yR^2)^{-1}V=(1/y,0)
 \label{iv:k112:eq:IVM2.23}
\end{equation}
are the literal determinant-one shear homotopies.
The normalized frame
\(R^{-1}\left(\begin{smallmatrix}x&\bar y\\-y&\bar x
\end{smallmatrix}\right)\) has degree one on the node
sphere, hence relative \(c_2=1\). The polar frame
\((V,qH)\) has determinant \(q\), the primitive fibre
with square zero, so relative \(p_1=-2\).
The marked real-period frame differs by the displayed
shears, a positive matrix and a polar angle-circle
rotation, whose third transgressions vanish by these
explicit paths and factorization. Finally
\(\Psi=d\theta\wedge d\gamma\) reverses the last two
directions of \(\Omega_+\), giving \(+2\).

\paragraph{The Hopf cap of degree \(-3j\).}\phantomsection\label{iv:k112:part:hopf}
On the fixed tube put
\begin{equation}
 u=(1+\mathbf j Z)/\sqrt{1+|Z|^2},\quad h=u i u^{-1},
 \quad Q_N=A+\mathbf j\bar B,\quad q_H=uQ_N.
 \label{iv:k112:eq:IVM2.24}
\end{equation}
Carry the entire initial factor \(g(0,s_*)^j\) into
both normal reference products. For the remaining
coefficient write
\begin{equation}
 \frac{g(0,s)^j}{g(0,s_*)^j}
       =r_j(s)e^{i\varphi(s)},\qquad
 r_j(s)=\left|\frac{g(0,s)^j}{g(0,s_*)^j}\right|>0.
 \label{iv:k112:eq:IVM2.24a}
\end{equation}
The full positive factor is carried by the held-Cox path
\begin{equation}
 \mathcal R_{\rho}=T_Z\operatorname{diag}(r_j(s)^\rho,1)T_Z^{-1},
 \quad 0\le\rho\le1,\qquad
 \mathcal R_{\rho}^{-1}
     =T_Z\operatorname{diag}(r_j(s)^{-\rho},1)T_Z^{-1}.
 \label{iv:k112:eq:IVM2.24b}
\end{equation}
Both source-cut endpoints have \(r_j=1\). Use the held Hermitian-ball
extension of \hyperref[iv:k111:part:cap-bordism]{the cap-bordism proof} of \cref{night:P3K.111}.
In the spinor column \((A,\bar B)^t\), put
\[
 T_Z=\begin{pmatrix}1&-\bar Z\\Z&1\end{pmatrix},\qquad
 P_Z=\frac1{1+|Z|^2}\begin{pmatrix}1&\bar Z\\Z&|Z|^2\end{pmatrix},
 \qquad S=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The supplier's Hermitian ball is \(Y=SPS\), with inverse \(P=SYS\),
and its coefficient map is \(v_Y=Sv_P\). This has determinant
\((1)(-1)(-1)=1\) on traceless Hermitian coordinates and commutes
with the physical scalar. For the trace-one ball coordinate \(P\), set
\[
 R=\sqrt{2\operatorname{tr}((P-I/2)^2)},\qquad
 P_\partial=I/2+(P-I/2)/R\quad(R>0).
\]
With \(\chi(R)=0\) near the centre and one near the boundary, use
\[
 G_\rho(P,s)=\exp\!\bigl(\rho\chi(R)\log r_j(s)P_\partial\bigr),\qquad
 G_\rho^{-1}(P,s)=\exp\!\bigl(-\rho\chi(R)\log r_j(s)P_\partial\bigr).
\]
They are the identity near the centre and have boundary value
\(\mathcal R_\rho\) and its reciprocal. The other projective chart
is obtained by \(z=1/Z\); its matrix is
\((1+|z|^2)^{-1}\left(\begin{smallmatrix}|z|^2&z\\\bar z&1\end{smallmatrix}\right)\),
so the construction includes infinity.
The earlier interior-coordinate extension
\(G^{\rm int}_\rho=\exp(\rho\chi\log r_j P)\) is related by
\[
 D_\rho=\exp\!\bigl(\rho\chi\log r_j(P_\partial-P)\bigr),\qquad
 G_\rho=D_\rho G^{\rm int}_\rho.
\]
The exponents commute because
\(P=I/2+R(P_\partial-I/2)\); the inverse of \(D_\rho\) has negative
exponent. This comparison is the identity near the centre and on
the boundary. Extend the same radial formula across \(R=1\) and
multiply its exponent by a cutoff equal to one there and zero at
the outer collar end. The formulas then match every boundary jet
and fix the outer end. Carry the metric by these full maps.
On a nonzero normal vector the radius and sphere map are
\[
 (r,\xi)\longmapsto
 \left(r\|G_\rho\xi\|,\frac{G_\rho\xi}{\|G_\rho\xi\|}\right).
\]
Replacing \(G_\rho\) by \(G_\rho^{-1}\) gives its inverse at the
recovered vector. Thus the full positive normal map, including its
radius, extends over the cap with the prescribed collar germ.

Use the based phase comparison of \hyperref[iv:k89:part:hopf]{the Hopf-degree proof} of \cref{night:P3K.89}.
The phase equality now concerns the ratio in
\eqref{iv:k112:eq:IVM2.24a} divided by \(r_j\). On its cut choose
\(\varphi(0)=0\), with increment \(-6\pi j\).
The initial constant phase \(\varphi_0\) is retained
by its cap map
\(v\mapsto \exp(v\varphi_0/2)\exp(-i\varphi_0/2)\)
on the pure-imaginary unit three-ball.

Let \(H=e^{i\varphi/2}\). The normal arrow is
\begin{equation}
 Q_N'=HQ_NH,\qquad
 q_H'=\exp(h\varphi/2)q_H\exp(i\varphi/2).
 \label{iv:k112:eq:IVM2.25}
\end{equation}
The paired endpoints are both \((-1)^{3j}\).
The constant-in-\(h\) map \(C(q_H)=Hq_HH\) extends
on the ball. Compose the map on the right
by \(C^{-1}\), leaving the left coordinate clutch
\begin{equation}
 A_j(h,\theta)=\exp(h\varphi/2)\exp(-i\varphi/2).
 \label{iv:k112:eq:IVM2.26}
\end{equation}
Its zero-winding part contracts by its endpoint-zero
real logarithm. The remaining map is
\(\exp(-3\pi j\theta h)\exp(3\pi j\theta i)\).
At \(j=0\) the displayed map is constant and has degree zero.
For \(N=-3j\ne0\), its \(-1\) preimages occur at
\(h=-i,\theta=(2r+1)/(2N)\): use \(0\le r<N\) for
\(N>0\), and \(N\le r<0\) for \(N<0\). The differential
in outward basis \((\mathbf j,-\mathbf k,\partial_\theta)\)
has target components
\((\mathbf k,\mathbf j,2\pi N i)\).
The positive target basis at \(-1\) is
\((i,\mathbf j,-\mathbf k)\). The local determinant
is \(2\pi N\), and the full degree is \(N=-3j\).

The complex fixed sphere is \(-S^2_h\). The fixed-tube
quotient has orientation \(-S^2_h\wedge dr\wedge S^2_\eta\),
and the inserted cap is \(-D^3_h\times S^2_\eta\).
The coordinate direction \(v_{\rm ref}=A_jv_j\)
gives the difference base
\(-(D^3_j\cup-D^3_{\rm ref})\times S^1_\theta\).
As in \hyperref[iv:k89:part:cap]{the cap-clutch proof} of \cref{night:P3K.89}, the connection
\(\Theta_j=fA_j^{-1}dA_j\) transforms by the actual coefficient arrow to
\[
 \Theta_{\rm ref}=A_j\Theta_jA_j^{-1}-dA_jA_j^{-1}
                 =-(1-f)dA_jA_j^{-1}.
\]
The other frame uses the complementary cutoff; after reversing the
radial coordinate it has the usual zero-to-one description. Together with
\(\int\operatorname{tr}(A^{-1}dA)^3=-24\pi^2\deg A\),
the two descriptions give \(c_1(E)=0,c_2(E)=3j,p_1(\operatorname{ad}E)=-12j\).
The physical tautological line has fibre value \(-1\).
Its projective relation therefore gives positive pair
\((3j,12j)\); the \hyperref[iv:k68:part:physical-transfer]{Jin reversal} of \cref{night:P3K.68} gives
\begin{equation}
                (\Delta k,\Delta\ell)_{\rm cap}=(-3j,-12j).
 \label{iv:k112:eq:IVM2.27}
\end{equation}
All initial phases, positive normal factors and the base
sphere flow remain in this full cap map.

\paragraph{The exterior collar and integer pair.}\phantomsection\label{iv:k112:part:integers}
In the piece coefficients \(\gamma=\gamma_j\), retain
the exterior connection and its boundary primitive:
\[
 A_{\rm ext}=d\xi_j+(\alpha_q-3\theta)d\gamma+j\,du
                          +[j\alpha_q+(2-3j)\theta]dv,
\]
\begin{equation}
 \beta=-j[du+(\alpha_q+(2-3j)\theta)dv-3\theta\,d\gamma].
 \label{iv:k112:eq:IVM2.28}
\end{equation}
The full zero-winding corrections are derivatives of
the original coefficient maps and deform with this
prescribed primitive. For
\(\Omega_B=d\alpha_q\wedge du\wedge dv\wedge d\gamma
\wedge d\theta\), exact exterior multiplication gives
\begin{equation}
 3\int_0^1\beta(F_{\rm ext}+a\,d\beta)^2\,da
                 =(12j-15j^2+6j^3)\Omega_B.
 \label{iv:k112:eq:IVM2.29}
\end{equation}
The outward interpolation is piece one to
exterior zero, so its Euler contribution is
\(-12j+15j^2-6j^3\). Its Pontryagin term vanishes
by the \hyperref[iv:k112:part:pairings]{tangent collar} above.

\eqref{iv:k112:eq:IVM2.19} and \eqref{iv:k112:eq:IVM2.21} give the interior changes
\((9j^2-15j,12j)\). Adding the directed cap and collar:
\[
 \Delta\ell=12j-12j=0,
\]
\begin{equation}
 \Delta k=(9j^2-15j)-3j+(-12j+15j^2-6j^3)
                       =-6j^3+24j^2-30j.
 \label{iv:k112:eq:IVM2.30}
\end{equation}
The physical dual and parameter reversal are exactly
the \hyperref[iv:k68:part:physical-transfer]{physical transfer} used in \cref{night:P3K.111}. With \(j=-1\) this
difference is \((60,0)\); the pair \((71,-4)\) in \eqref{iv:k111:eq:ASI2.3}
therefore determines \((k_0,\ell_0)=(11,-4)\).
Consequently
\begin{equation}
\begin{aligned}
 S_j&=2-j^3+4j^2-5j,\\
 k_j&=6S_j-1=11-6j^3+24j^2-30j,&\ell_j&=-4,\\
 \mu_j&=-1,&\nu_j&=6S_j=12-6j^3+24j^2-30j.
\end{aligned}
 \label{iv:k112:eq:IVM2.1}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:IGC.2}
\label{iv:k112:eq:AFM2.14}
\endgroup
\end{equation}
Its signed differences are \eqref{iv:k112:eq:VM2.2}, with the same
Cox resets and closing. Since \(S_{j+28}\equiv S_j\pmod{28}\),
evaluation at \(j=0,\ldots,27\) gives exactly
\(\{0,2,8,10,12,14,16,22,24,26\}\).

\paragraph{The complete ordinary-double seed.}\phantomsection\label{iv:k112:part:double}
For the literal double of the single native product,
the \hyperref[iv:k112:part:ordinary]{ordinary product} has trace half-winding \(\sigma=-1\). The inverse
native-to-ordinary fixed-\(C_0\) endpoint carries
the pure-left degree \(+2\). Consequently
\begin{equation}
 V_{00}=-2(\mu_j+\nu_j)-2=-12S_j,\quad
 \delta_0=V_{00}+4\nu_j=12S_j.
 \label{iv:k112:eq:IVM2.32}
\end{equation}
The complete nonfixed traces of \eqref{iv:k112:eq:VM2.17} yield
\[
 I_0=12j^2-32j+18,\qquad
 V=\begin{pmatrix}
 -12S_j&-I_0&I_0\\
 -I_0&6j-12&0\\
 I_0&0&6j-6
 \end{pmatrix},
\]
\begin{equation}
 \delta=(12S_j,\ 12j^2-38j+28,\ -12j^2+26j-14).
 \label{iv:k112:eq:IVM2.33}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:AFM2.15}
\endgroup
\end{equation}
For a selected ordinary diagonal \(a=V_{ii},b=\delta_i\),
the single native coordinates are
\begin{equation}
               m_i=-1-(a+b)/4,\qquad n_i=(b-a)/4.
 \label{iv:k112:eq:IVM2.34}
\begingroup\let\label\SeriesNormalLabel
\label{iv:k112:eq:AFM2.11}
\endgroup
\end{equation}
The division uses the free integral relative group
of the literal double and its original source/cap
closing. Both signed pairs in \eqref{iv:k112:eq:VM2.1} are recovered from
\eqref{iv:k112:eq:IVM2.33} before any central reduction. The source
and full coefficient maps for subsequent fan changes
are the \hyperref[iv:k112:part:cox]{Cox morphisms} above.

\paragraph{The selected heights and root source.}\phantomsection\label{iv:k112:part:root}
Choose the analytic square root equal to one at zero
and put
\begin{equation}
 t_c(s)=\frac{1-36s-(1+12s)^{3/2}}{108},\qquad
 t_o(s)=\frac{1-36s+(1+12s)^{3/2}}{108}.
 \label{iv:k112:eq:IGC.3}
\end{equation}
They solve
\(27t^2+(18s-\tfrac12)t-4s(\tfrac14-s)^2=0\);
\(t_c(0)=0,t_o(0)=1/54\). With
\(v=8s/(1+4s+\sqrt{1+12s})\), \(D=v-2\),
the source map \eqref{iv:k111:eq:SI2.1} gives
\(s=v(v+4)/(4D^2)\), \(t_c=v/D^3\).
The two marked sheets are \(w=\pm\sqrt{1+v}\), with
\(v=w^2-1\). Their source map is
\begin{equation}
 (x,y,t)\longmapsto(D^2x,D^3y,D^3t),\qquad
 r_{\rm src}=\frac{1-2v}{D^2},\qquad D=v-2.
 \label{iv:k112:eq:source-cover}
\end{equation}
The inverse divides the three source coordinates by
\(D^2,D^3,D^3\), respectively. The parameter map has
\(s'(0)=1/4\); hence either marked sheet carries one positive
\(s\)-meridian. The height remains \(q=t-t_c(s)\), with its
full parameter derivative.

Use the joint root construction of
\hyperref[iv:k107:part:good-root]{the good-root proof of
\cref{night:P3K.107}} with \(r_{\rm src}=1/4-s\).
At infinity set
\[
 q_\infty=z^{3l},\quad t=z^{-3l},\quad
 x=z^{-2l}X,\quad y=z^{-3l}Y,
\]
\begin{equation}
 Y^2=X^3+r_{\rm src}z^{2l}X^2+z^lX+1,\qquad G'=(0,1).
 \label{iv:k112:eq:IGC.4}
\end{equation}
The inverse on the punctured domain is displayed in
this equation, with the original projective \(O\)
chart. The deck is
\begin{equation}
 D_m:(z,X,Y)\mapsto(\zeta_m z,\zeta_m^{-4l}X,Y).
 \label{iv:k112:eq:IGC.5}
\end{equation}
Put \(u=z^l\). The exact \(\mu_l\) quotient is
the smooth cubic-root equation
\(Y^2=X^3+r_{\rm src}u^2X^2+uX+1\), \(q_\infty=u^3\).
At the two marked sections use
\begin{equation}
 2G'=(su^2,-1-\tfrac{s}{2}u^3),\qquad
 w_P=X-su^2,\qquad w_O=-X/Y.
 \label{iv:k112:eq:IGC.6}
\end{equation}
Their residual deck weights are \((w,u)=(2,1)\)
modulo three. The invariants \(A=w^3,B=u^3,C=wu\)
obey \(AB=C^3\). Their three resolution charts are
\begin{equation}
 (A,B,C)=(a^{j+1}b^j,a^{2-j}b^{3-j},ab),
 \quad j=0,1,2;\qquad a'=b^{-1},\ b'=ab^2.
 \label{iv:k112:eq:IGC.7}
\end{equation}
The original base is exactly \(B\) on every chart.
The primitive quotient rays in \((w,u)\) are
\((2/3,1/3),(1/3,2/3)\); their \((w,z)\)
pullbacks are
\((2/3,1/(3l)),(1/3,2/(3l))\) in
\(\mathbb Z^2+\mathbb Z(2l,1)/(3l)\), whose
primitive boundary is \((0,1/l)\).

The strict-section support is
\(\max(v_w-2v_u,0)\), and the pulled point
section has order \(v_w\). Their exact difference
is \(\min(v_w,2v_u)=\min(v_w,2l v_z)\).
Retain its monomial Cartier generators separately
at \(P=2G'\) and \(O\), denoting the corrections
\(E_P,E_O\). This gives the module map
\begin{equation}
 \beta^*\mathcal O([2G']-[O])=\pi^*M_2+E_P-E_O,
 \label{iv:k112:eq:IGC.8}
\end{equation}
with reciprocal coefficient maps in every chart
of \eqref{iv:k112:eq:IGC.7}. The section equations \eqref{iv:k112:eq:IGC.6} and all
generators are holomorphic jointly in \(s\).
The joint Cartier maps are those of
\hyperref[iv:k107:part:good-root]{the good-root proof of
\cref{night:P3K.107}}; their explicit invariant-ring maps are
also given in \hyperref[iv:k105:part:root]{the root construction
of \cref{night:P3K.105}}. The present normalized chord below extends at \(s=0\), where its division section is \(O\).

\paragraph{The translation lift and signed norm.}\phantomsection\label{iv:k112:part:norm}
Use \hyperref[iv:k107:part:root-lift]{the full root-lift and norm construction} of \cref{night:P3K.107} on the preceding joint source and Cartier maps.
The exact formal coordinate of \(3G'\) is
\begin{equation}
 \tau(3G')=
 u^2\frac{-2s(2+su^3)}
 {8+6su^3+(s^2-s^3)u^6}.
 \label{iv:k112:eq:IGC.9}
\end{equation}
Let \(R=[m]^{-1}(3G')\), using the inverse formal
multiplication with derivative \(1/m\).
Its entire series is retained:
\(\tau(R)=-su^2/(2m)+O(u^5)\).
It is jointly analytic at \(s=u=0\), equals \(O\)
at \(s=0\), and commutes with the deck. Near each
marked point its translation is
\begin{equation}
       w\mapsto w\,\varepsilon(w,u,s)+u^2a(w,u,s),
       \qquad \varepsilon(0)\ne0.
 \label{iv:k112:eq:IGC.10}
\end{equation}
The inverse has the same form. Both preserve
\((w,u),(w,u^2),(u,w),(u,w^2)\), their invariant
product and normalized blowup. They consequently
carry the full correction divisors and canonical
sections of \eqref{iv:k112:eq:IGC.8}.

Use \hyperref[iv:k107:part:root-lift]{the full root-lift and norm construction} of \cref{night:P3K.107} on the preceding joint source and Cartier maps.
With \(P=2G'\), the full line morphism
covering \(p\mapsto p-R\) is
\begin{equation}
 F(p)=\tau(R)\frac{\ell_{P,R}(p)}{X(p)-X(P+R)}.
 \label{iv:k112:eq:IGC.11}
\end{equation}
Its chord divisor is
\((P)+(R)-(P+R)-(O)=D_P-t_{-R}^*D_P\).
Write \(X_R=A/\tau^2,Y_R=-A/\tau^3\), \(\tau=\tau(R)\).
Its complete numerator after multiplication by
\(\tau\) is
\begin{equation}
 \tau(Y-Y_P)+
       \frac{A+\tau^3Y_P}{A-\tau^2X_P}(X-X_P).
 \label{iv:k112:eq:IGC.12}
\end{equation}
The denominator \(A-\tau^2X_P\) is a unit.
At \(\tau=0\), this and the \(X-X_{P+R}\)
denominator are the same typed generator.
Thus the Hom and its reciprocal have coefficient
one there. Their horizontal divisors are the
displayed Cartier-module divisors; their generic
vertical orders are zero. On the smooth cubic
root there is one central component. Normality,
together with the graph ideals and maps
above, extends the morphism and inverse over
every joint chart. The chord weight
\(\zeta_m^{-2l}\) cancels the \(\tau(R)\) weight
\(\zeta_m^{2l}\), so it commutes with \(D_m\).

Use \hyperref[iv:k105:part:lift]{the full root-lift and norm construction} of \cref{night:P3K.105} on the preceding joint source and Cartier maps.
Let \(\pi_l\) be the root-to-source map in
\eqref{iv:k112:eq:IGC.4}. On a punctured sheet its inverse is
\(z=t^{-1/(3l)},\ X=z^{2l}x,\ Y=z^{3l}y\), with the chosen
root. The six pulled-back Miller factors satisfy
\(\pi_l^*f_2=z^{-l}f_2'\). Hence
\begin{equation}
 \pi_l^*B_{2,3}=z^{-6l}B_{2,3}',\qquad
 \pi_l^*((t-t_c)/t^3)=z^{6l}h_c,\qquad
 B_c'=h_c B_{2,3}',\quad h_c=1-t_c(s)z^m.
 \label{iv:k112:eq:IGC.13}
\end{equation}
The central product of the three factors
\((Y-1)/X,-(Y+1)/X,2/X\) is \(-2\);
the full six-factor product is four.
At \(s=0\), \(3G'=O\) and \(h_c=1\), so
the Hom coefficient is also four.
The two parameter axes and every horizontal
Cartier divisor are retained in these equations.

For the distant height use \(h_o=1-t_o(s)z^m\).
The exact ratio
\begin{equation}
                  H=h_c/h_o,\qquad
       H^{1/m}=\exp(m^{-1}\operatorname{Log}H)
 \label{iv:k112:eq:IGC.14}
\end{equation}
is deck invariant, analytic with analytic inverse
on a common smaller joint disc; its log has value
zero at \(z=0\). The original Hom changes by
this entire \(H\), including its derivatives.
Both \(B_c'\) and the chronological norm \(F^m\)
cover \(-3G'\). Their quotient \(\beta_c\)
is a nonzero base function: on each compact
connected source fibre it is a holomorphic
invertible scalar. It has central value four.
Fix its analytic root by the prescribed reference:
\begin{equation}
 \widetilde F_c=\beta_c^{1/m}F,\qquad
 \widetilde F_c^{\,m}=B_c',\qquad
 \widetilde F_c=H^{1/m}\widetilde F_o .
 \label{iv:k112:eq:IGC.15}
\end{equation}
The remaining constant root choice is the
specified finite character. Define
\begin{equation}
 B_\lambda=\lambda B_c',\qquad
 A=R_\lambda^n\zeta_m^{d_0}\widetilde F_c^{\,n}D_m .
 \label{iv:k112:eq:IGC.16}
\end{equation}
Chronological source and coefficient composition gives
\begin{equation}
                     A^m=B_\lambda^n,\qquad[A,B_\lambda]=1.
 \label{iv:k112:eq:IGC.17}
\end{equation}
For \(n=-1\) every inverse coefficient is evaluated
at the inverse source point. The primitive
contracting generator is \(J=A^n\), with
\begin{equation}
 J=R_\lambda\zeta_m^{nd_0}\widetilde F_c D_m^n,\qquad
                         J^m=B_\lambda.
 \label{iv:k112:eq:IGC.18}
\end{equation}
This retains the finite character for both signs.

\paragraph{The annular reference and inverse.}\phantomsection\label{iv:k112:part:annulus}
Apply \hyperref[iv:k107:part:annulus]{the full annular construction} of \cref{night:P3K.107}
to the preceding joint root and norm maps, with \(m=3l\),
\(P=2G'\) and the prescribed reference.
On each original infinity sector put
\[
 \ell_\alpha=\log_\alpha q_\infty/(2\pi i),\quad
 z_\alpha=e^{2\pi i\ell_\alpha/m},\quad
 f_\alpha=\operatorname{Log}_\alpha\widetilde F_c,\quad
 c_\lambda=n\log R_\lambda/(2\pi i)+d_0/m .
\]
The logarithms use the prescribed branch on each sector.
The ordinary-to-cap map is
\begin{equation}
 \Phi_\alpha=\operatorname{Exp}
       (n\ell_\alpha f_\alpha+\ell_\alpha c_\lambda\delta+h_\alpha)
                         I_{z_\alpha}.
 \label{iv:k112:eq:IGC.19}
\end{equation}
The map \(I_z\) is given in \cref{iv:k112:eq:IGC.4,iv:k112:eq:IGC.5,iv:k112:eq:IGC.6,iv:k112:eq:IGC.7,iv:k112:eq:IGC.8}, including its two
separate correction divisors. In the full Lie argument,
\(n\ell_\alpha f_\alpha\) contributes the signed
\(-n\ell_\alpha\) Abel integral of the entire \(R\), and
\(h_\alpha\) contributes its source component. The scalar
retains both scalar components of \(f_\alpha,h_\alpha\), as well as
\(R_\lambda^{n\ell_\alpha}e^{2\pi id_0\ell_\alpha/m}\).
The physical scalar vector \(\delta\) has period one. Thus
\[
 \nu=\frac{\operatorname{Log}H}{2\pi i m},\qquad
 f_{\alpha,c}=f_{\alpha,o}+\nu\delta,\qquad
 b_{\alpha,c}=b_{\alpha,o}+m\nu\delta,
\]
where \(b_{\alpha,c}=\operatorname{Log}_\alpha B_\lambda\).
Their exponentials multiply the full coefficients by
\(H^{1/m}\) and \(H\), with the prescribed based roots;
subtraction of the same Lie vectors gives the inverse comparison.

For the overlap integers \(k,j_{\alpha\beta}\),
and full source/line lattices \(\Pi,\Lambda\), use
\[
 \ell_\beta=\ell_\alpha+k,\qquad
 f_\beta=D_{m*}^k f_\alpha+\Pi_{\alpha\beta},
\]
\begin{equation}
 h_\beta-D_{m*}^k h_\alpha
  =-n\ell_\alpha\Pi_{\alpha\beta}
       +j_{\alpha\beta}\operatorname{Log}_\beta B_\lambda
       +\Lambda_{\alpha\beta}.
 \label{iv:k112:eq:IGC.20}
\end{equation}
Use the fixed-contour operator of
\hyperref[iv:proof:K94:annulus]{the full annular construction} of \cref{night:P3K.94}.
Carry the vectors through \(I_z\) to the ordinary Lie bundle.
For \(e_\beta-e_\alpha=c_{\alpha\beta}\delta\), choose the
full splitting \(g_\beta-g_\alpha=c_{\alpha\beta}\). The common
frame \(e=e_\alpha-g_\alpha\delta\) has coefficient map
\((u,v)\mapsto(u,v+ug_\alpha)\), with inverse
\((u,w)\mapsto(u,w-ug_\alpha)\).
Extend the entire prescribed reference cochain to \(h^0\) in
\((e,\delta)\). Subtract its overlap difference from the right
side above, obtaining \(E_{\alpha\beta}\) with
\(E_{\alpha\beta}(s_*)=0\). For the fixed partition and the
fixed larger cutoff put
\[
 k_\alpha=-\sum_\beta\chi_\beta E_{\alpha\beta},\qquad
 \omega_\infty=\bar\partial k_\alpha,\qquad
 v_\infty(x,s)=\frac1\pi\int
             \frac{\omega_\infty(w,s)}{x-w}\,dA(w),
 \quad x=q_\infty.
\]
The cutoff is one on the smaller annulus and gives fixed compact
support away from zero. The selected-height coordinate is
\[
 q=\kappa_s(x)=x^{-1}-t_c(s),\qquad x=(q+t_c(s))^{-1}.
\]
On each fixed-\(s\) fibre, with \(u=\kappa_s(w)\),
\[
 \omega_q(\kappa_s(w),s)
   =\frac{\omega_\infty(w,s)}{\overline{\kappa_s'(w)}},
 \qquad dA(u)=|\kappa_s'(w)|^2dA(w).
\]
Here \(w,x\ne0\) and \(\kappa_s'(w)=-w^{-2}\). The exact kernel identity is
\[
 \frac{\kappa_s'(w)}{\kappa_s(x)-\kappa_s(w)}
       =\frac1{x-w}+\frac1w.
\]
It gives, on the transported integration domain,
\[
 v_q(\kappa_s(x),s)=v_\infty(x,s)+C(s),\qquad
 C(s)=\frac1\pi\int\frac{\omega_\infty(w,s)}w\,dA(w).
\]
Fixed compact support permits differentiation under the integral;
thus \(C\) is holomorphic on the full source disc and \(C(s_*)=0\).
In the common frame the resulting cochains are
\[
 h_{\alpha,\infty}=h_\alpha^0+k_\alpha-v_\infty,\qquad
 h_{\alpha,q}=h_{\alpha,\infty}-C(s).
\]
Carry them back through \(I_{z*}\). Their complete arrows satisfy
\[
 \Phi_{\alpha,q}=\operatorname{Exp}(-I_{z*}C(s))\Phi_{\alpha,\infty},
 \qquad
 \Phi_{\alpha,\infty}=\operatorname{Exp}(I_{z*}C(s))\Phi_{\alpha,q}.
\]
The same full ordinary Lie vector occurs on every overlap, so the
cochain equation and complete reference value are preserved.
All derivatives are those of these full functions. Finite averaging
in the common frame retains the prescribed lattice and character
columns, including the complete \(\nu\delta\) correction above.

With the full ordinary-to-root conjugacy \(I_zB_{\lambda,\mathrm{ordinary}}I_z^{-1}=B_\lambda\),
direct substitution yields the exact squares
\begin{equation}
 \Phi_\beta=A^kB_\lambda^{j_{\alpha\beta}}\Phi_\alpha,
       \qquad \Phi_\alpha B_\lambda=B_\lambda\Phi_\alpha.
 \label{iv:k112:eq:IGC.21}
\end{equation}
Their inverses reverse the Lie arrow and then
apply \(I_z^{-1}\) with the recovered source
coordinates. This retains every integer deck,
finite character, line coefficient and derivative.
All functions are single-valued on the closed
original \(s\)-disc. The source-circle closing
therefore is the identity on the original
source/root/reference family, for either norm.

\paragraph{Cap products with prescribed boundary.}\phantomsection\label{iv:k112:part:caps}
Use \hyperref[iv:k105:part:cap-product]{the relative cap construction} of \cref{night:P3K.105}
with the joint annular maps of \cref{night:P3K.107}.
On the compact source-line cut choose a transported
Hermitian norm and \(0<\rho_0<1\) such that
\(\|B_\lambda v\|\le\rho_0^m\|v\|\), uniformly
over the closed source disc. Use the entire
iterates in
\begin{equation}
       \|v\|'^2=\sum_{a=0}^{m-1}\rho_0^{-2a}\|J^av\|^2 .
 \label{iv:k112:eq:IGC.22}
\end{equation}
This is an equivalent norm on that compact cut, and
its shift is
\begin{equation}
 \|Jv\|'^2=\rho_0^2[
       \|v\|'^2-\|v\|^2+\rho_0^{-2m}\|B_\lambda v\|^2]
                       \le\rho_0^2\|v\|'^2 .
 \label{iv:k112:eq:IGC.23}
\end{equation}
The norm shell, compact source charts and finite
group supply a proper quotient with boundary.
The physical circle is free there: a nonzero
power of the contracting generator changes
this norm, whereas a physical unit scalar
preserves it. The original source derivative
in \(s\) is one in \eqref{iv:k112:eq:IGC.4}, and all corrections
and normalized translations are joint maps.
Hence these are smooth proper cap
families over the full source disc.

Apply \hyperref[iv:k105:part:cap-product]{the prescribed cap product} of \cref{night:P3K.105}
with the same full ordinary annulus and Cartier correction frames.
Prescribe one product on their common original
ordinary infinity annulus, with the whole
source and point/O line frames. Pull its
horizontal field into each cap by the full
\(\Phi_\alpha\) derivative. Extend by a relative
partition and physical-circle average,
retaining its original \(s\)-component.
Integrate along the radial segments of the
source disc. Compactness makes these flows
complete; backward integration is the inverse.
This yields a product of each cap
family agreeing exactly with that prescribed
ordinary boundary product. Its full tangent
and physical-line arrows are the integrated
derivatives and the corresponding line
connection. The central coincidence
of the source sections is treated by their
Cartier-module family throughout.

The original source outside these caps, its
point line, selected height, finite fan
charts and chosen Hopf completion are identical.
The signed meridian columns in the common
ordinary basis are, literally,
\[
 C_{m,n}=\begin{pmatrix}m&1\\n&0\end{pmatrix},\quad
 C_{m,n}^{-1}=\begin{pmatrix}0&n\\1&-mn\end{pmatrix},
\]
\begin{equation}
 T_{m,n}=\begin{pmatrix}n&0\\3-mn&1\end{pmatrix},\quad
 C_{m,n}T_{m,n}=C_{3,1}.
 \label{iv:k112:eq:IGC.24}
\end{equation}
These are the full signed original cap meridian
maps in the proofs of \cref{night:P3F.41,night:P3F.46,night:P3K.105}, in the same generators
used in \cref{iv:k112:eq:IGC.19,iv:k112:eq:IGC.20,iv:k112:eq:IGC.21}. They preserve the physical
line; their determinants retain the norm sign.
For the sphere comparison use the actual source path in
\hyperref[iv:k111:part:sphere]{the sphere proof of \cref{night:P3K.111}}.
Choose its fixed \(0<s_*<1/12\). At \(0\le r\le1/4-s_*\), put
\[
 \varrho=-\sqrt{1-3r},\quad
 t_c=\frac{(\varrho-1)^2(2\varrho+1)}{27},\quad
 t_o=\frac{(\varrho+1)^2(1-2\varrho)}{27}.
\]
Their difference is \(4\varrho^3/27\ne0\), so the selected
height \(q=t-t_c\) retains the other finite cap as a separate
chart. At \(r=0\), the \(E_6B\) data are
\((a,b,m,n)=(2,3,3l,\pm1)\) and the other ordinary cap has
\((m_2,n_2)=(1,0)\). These are the primitive sphere inputs
of \cref{night:P3F.41,night:P3F.46}.
For the terminal source path, retain the original scalar by
\(\lambda_0=\lambda/s_*^{12}\) and its chosen cubic root by
\(r_0=\rho/s_*^4\), where \(\rho^3=\lambda\).
For the path parameter \(\sigma\ge s_*\),
\(|\lambda|/\sigma^{12}\le|\lambda_0|\). Compactness on the
initial path and this bound on the terminal path give one common
small scalar disc. The source, Cartier, cap and tangent flows
of the preceding paragraph carry the prescribed ordinary
boundary throughout, with its full coefficient \(qB_{23}/t^3\).
This supplies the sphere comparison at \(s_*\); the joint
cap products then carry it over the full small source disc.
On the identical selected Hopf boundary,
the physical Euler class in
(fixed sphere, complex meridian) is \((0,-1)\).
The orbit-cap and conifold difference
matrices are
\begin{equation}
 \begin{pmatrix}0&-1\\-1&0\end{pmatrix},\qquad
 \begin{pmatrix}0&0\\-1&-1\end{pmatrix},
 \label{iv:k112:eq:IGC.25}
\end{equation}
with primitive conifold kernel \((1,-1)\).
Their complete Hopf/normal arrows are unchanged.
These integral Gysin and van Kampen maps give
the same oriented homotopy six-sphere property
for both signed cap attachments. The selected
fan words carry them by their primitive
common-link Cox maps.

Use the separate relative line and tangent equalities of \hyperref[iv:k105:part:cap-product]{the cap-product proof} of \cref{night:P3K.105}.
Choose the line and tangent connections on
each cap quotient pulled back from its
five-dimensional body, agreeing with the
prescribed collar connection. On the product
with the parameter circle the six-forms
\(c_1(M)^3\) and \(p_1c_1(M)\) vanish separately,
because their full coefficients pull back
from that body. On the common exterior use
identical connections. The whole derivatives
and line arrows \eqref{iv:k112:eq:IGC.21} match their collars;
the opposite interpolation transgressions
cancel pointwise. Thus the two completed
characteristic integers agree individually.
Their physical line, selected quaternion,
own Hopf cap and Jin reversal are identical.

\paragraph{Cap transport and source reflection.}\phantomsection\label{iv:k112:part:cap-consequences}
The \hyperref[iv:k112:part:caps]{cap product comparison} carries the \(T_{-1}\) pair of \cref{night:P3K.111}
\((71,-4)\) to every cap in \eqref{iv:k112:eq:IGC.1}. Its
held-Cox coordinate map is unchanged, so
the native pair is \((-1,72)\).
For any signed \(T_j\), all the \hyperref[iv:k112:part:source]{source}, \hyperref[iv:k112:part:graph]{graph and Cartier}, \hyperref[iv:k112:part:line]{line}, \hyperref[iv:k112:part:pairings]{tangent} and \hyperref[iv:k112:part:hopf]{Hopf} maps
occur in the same selected piece, with this
identical exterior and infinity cap product.
The same comparison gives \eqref{iv:k112:eq:IGC.2} and the
complete \hyperref[iv:k112:part:double]{ordinary-double seed} before
reduction modulo 28.

For a prescribed nonvertical finite fan
word, first choose the common smaller
selected tube for all its full coefficient
and inverse-height maps. It is disjoint
from the infinity cap. Every
common-link and native reset is performed
there with the unchanged ordinary source,
line and closing. Induction through those
explicit maps carries the \hyperref[iv:k112:part:all-fan]{general fan construction} to every cap and norm
in \eqref{iv:k112:eq:IGC.1}.

Apply the full source reflection in the \hyperref[iv:k111:part:reflection]{paragraph on the two marked source branches} of \cref{night:P3K.111}.
At \(w=-1\), the point Tate marking
is \(Z_T=Z_w\); its positive loop has degree
one over \(s\). At \(w=+1\), the source
and point arrow is first
\((Z,V)\mapsto(Z^{-1},P^2V)\), then the
target period, giving \((Q/Z,V)\).
On the height-one lattice this full map is
\((x,y)\mapsto(1-x,y)\), with linear part
\(\iota=\operatorname{diag}(-1,1)\). The translation by \((1,0)\)
is an integral period-cell translation, with its full
\(Q=q\kappa\) coefficient. For \(u=e_1+je_2\), \(v=e_2\)
and \(u'=e_1+(1-j)e_2\), one has \(\iota u=v-u'\), \(\iota v=v\).
Translating the two reflected triangles by \(u'-v\) gives
\(\{u'-v,0,u'\}\) and \(\{0,u',v\}\), precisely the two
triangles of \(T_{1-j}\) in adjacent cells. The source period
and the Cartier maps carry all coefficients through these
translations. Thus the general basis is \(\iota K\) and the
vertical value is \(S_{1-j}\), with the same point marking. Both the original
source and \eqref{iv:k112:eq:IGC.4} cap depend on \(w^2\).
The finite character and full reference
stay fixed through this identity.

\paragraph{Characters and periods for a general fan.}\phantomsection\label{iv:k112:part:all-fan}
Use the point periods \eqref{iv:k112:eq:VM2.4}--\eqref{iv:k112:eq:VM2.5}
and their winding matrix \eqref{iv:k112:eq:VM2.6}. Their functions are
the full theta/Cartier coefficients, including the Weierstrass scale.

Use \cref{iv:k55:eq:GF.1,iv:k55:eq:GF.2,iv:k55:eq:GF.3} with the full source periods below.
For a basis \(K\in GL_2(\mathbb Z)\), write \(\Upsilon=K^{-1}\).
The new characters and periods are
\begin{equation}
 Z'=Z^{\Upsilon_{11}}V^{\Upsilon_{12}},\quad
 V'=Z^{\Upsilon_{21}}V^{\Upsilon_{22}},\quad q'=q,\qquad
 h'_j=h^{K_{1j}}B^{K_{2j}} .
 \label{iv:k112:eq:AFM2.3}
\end{equation}
The inverses use \(K\) for characters and \(\Upsilon\) for
period generators. Their exact coefficients are
\[
 A_{ij}=(\kappa^{K_{1j}}g^{K_{2j}})^{\Upsilon_{i1}}
           (\alpha^{K_{1j}}\eta^{K_{2j}})^{\Upsilon_{i2}},
\]
\begin{equation}
 h'_1=(qA_{11}Z',A_{21}V'),\qquad
 h'_2=(A_{12}Z',qA_{22}V').
 \label{iv:k112:eq:AFM2.4}
\end{equation}
The \(q\) exponents are \(\Upsilon K=I\) exactly. These full
functions and all reciprocal powers, including their
normal derivatives, are retained in every chart.
Each prescribed finite word admits one uniform smaller
selected tube over the compact original source circle.
The exterior arrow is identity on the original
absolute torus, with the displayed inverse characters.
It carries the original source, point line, cap and
complete annular reference. The original fixed-scalar
source closing is identity, by the joint disc maps
of the \hyperref[iv:k111:part:cap]{cubic cap} in \cref{night:P3K.111} and the \hyperref[iv:k112:part:root]{root}, \hyperref[iv:k112:part:norm]{norm}, \hyperref[iv:k112:part:annulus]{annular} and \hyperref[iv:k112:part:caps]{cap product} maps above.

\paragraph{The general ordinary double and native reset.}\phantomsection\label{iv:k112:part:general-prism}
In the two vertex triples \((a,b,c)\), \((u,v,w)\),
the height is \(q=abc=uvw\). The complete three
overlap rows are
\begin{equation}
 \begin{array}{c|ccc}
 &u&v&w\\ \hline
 C_0&A_{11}A_{21}bc&A_{21}^{-1}ab&A_{11}^{-1}b^{-1}\\
 C_1&A_{12}A_{22}bc&A_{22}^{-1}c^{-1}&A_{12}^{-1}ac\\
 C_2&a^{-1}&ab&ac
 \end{array}.
 \label{iv:k112:eq:AFM2.5}
\end{equation}
Recover the same original \(q\), and use the reciprocal
coefficient at that recovered point for each inverse.
Apply the full transport construction of
\cref{iv:k112:eq:full-vertex-height,iv:k112:eq:full-normal-transition,iv:k112:eq:normal-restriction,iv:k112:eq:full-ordinary-product}
with the exact coefficient dictionary
\[
 (\kappa_j,\alpha_j,g,\eta_j)
       \longleftrightarrow(A_{11},A_{21},A_{12},A_{22}).
\]
Each arrow assigns the four indicated slots, including every
coefficient function and reciprocal. For \(\Upsilon=K^{-1}\),
the exponents of \((\kappa,g,\alpha,\eta)\) in \(A_{11}A_{22}\)
are the entries
\((K\Upsilon)_{11},(K\Upsilon)_{21},(K\Upsilon)_{12},
(K\Upsilon)_{22}=(1,0,0,1)\). Thus the full identity is
\[
 A_{11}A_{22}=\kappa\eta=\kappa_j\eta_j.
\]
The height function \(H_s\) of \cref{iv:k112:eq:full-vertex-height}
is therefore unchanged by this dictionary.

The second-vertex arrow in this application is
\[
 (u,v,w)\longmapsto(u,A_{22}(q,s)v,A_{11}(q,s)w),
 \qquad q=uvw.
\]
Its inverse takes \(q=H_s^{-1}(uv'w')\), then divides by
\(A_{22}(q,s)\), \(A_{11}(q,s)\) at that recovered height.
The full based arrow and its reciprocal are
\[
 \begin{gathered}
 (u,v,w)\longmapsto
 \left(u,\frac{A_{22}(q,s)}{A_{22}(\widehat q,s_*)}v,
          \frac{A_{11}(q,s)}{A_{11}(\widehat q,s_*)}w\right),
 \qquad \widehat q=H_{s_*}^{-1}(H_s(q)),\\
 (u,v',w')\longmapsto
 \left(u,\frac{A_{22}(\widehat q,s_*)}{A_{22}(q,s)}v',
          \frac{A_{11}(\widehat q,s_*)}{A_{11}(q,s)}w'\right),
 \qquad q=H_s^{-1}(H_{s_*}(\widehat q)).
 \end{gathered}
\]
The complete chart table above becomes the chart table of the
supplying construction by the same dictionary. Its transitions
are \((z,n)\mapsto(z^{-1},zD_i(q,s)n)\); their inverses recover
\(q=H_s^{-1}(z'n'_0n'_1)\), then set
\(z=(z')^{-1}\), \(n=z'D_i(q,s)^{-1}n'\).

Take the literal double pullback of every single
native star product, including its original closing
and full cap maps. On that double put
\begin{equation}
 \mathsf B=2K^{-1}B_0K,\qquad \sigma=-1,\qquad
 l=(\mathsf B_{22}-\mathsf B_{21},
             \mathsf B_{11}-\mathsf B_{12},\mathsf B_{22}).
 \label{iv:k112:eq:AFM2.6}
\end{equation}
The three full matrices are
\begin{equation}
 D_0=\operatorname{diag}(A_{22}/A_{21},A_{11}A_{21}),\
 D_1=\operatorname{diag}(A_{11}/A_{12},A_{12}A_{22}),\
 D_2=\operatorname{diag}(A_{22},A_{11}).
 \label{iv:k112:eq:AFM2.7}
\end{equation}
Their normal restrictions are \(D_i(0,s)\), and their based
normal operators are \(D_i(0,s_*)^{-1}D_i(0,s)\), with reciprocal
\(D_i(0,s)^{-1}D_i(0,s_*)\). Their determinant winding is
\(2\sigma=-2\). Their two complete based logarithms are obtained
from the same full coefficient dictionary after the angular
powers \(l_i,2\sigma-l_i\) are removed.

Use \cref{iv:k112:eq:VM2.14} with these actual integers, then its
complete logarithmic exponentials and the inverse in reverse
order. Its radial endpoints are identity and the displayed
normal operator at \(q=0\). The full transitions and their
reciprocals, all rescaled coefficient functions
\(D_i(\tau^2q,s)\), and the protected vertex maps are exactly
the inputs of the single transport proof above.
Thus \cref{iv:k112:eq:full-ordinary-product} and its reciprocal,
under this dictionary, give the general ordinary double,
with the recovered-height vertex restrictions just written.
The rounded boundary, physical height, source, point line,
cap and annular maps are carried by the same product and
inverse compositions. This proves the full product used in
the following trace and native calculations.

For \((x,y)^t=K^{-1}e_2\), define
\[
 w=(x,y,-x-y),\qquad d=(-x-2y,-2x-y,x-y),
\]
\begin{equation}
 I_i=-w_i+d_i(l_i+1),\qquad
 W_i=-w_i-d_i(l_i+1).
 \label{iv:k112:eq:AFM2.9}
\end{equation}
These are the action and stable-derivative
traces of \eqref{iv:k112:eq:AFM2.8}. The \hyperref[iv:k112:part:prisms]{quaternion-axis calculation},
with its oriented sphere and paired Spin endpoints,
gives the whole prism equations
\begin{equation}
 V(w_je_j-w_0e_0)=I_je_j-I_0e_0,\qquad
 w_j\delta_j-w_0\delta_0=W_j-W_0,\quad j=1,2.
 \label{iv:k112:eq:AFM2.10}
\end{equation}
Here \(V\) is symmetric and integral.
The ambient-to-star derivative gives
\(2n_i^{\rm ord}=\delta_i-V_{ii}\).
The exact native-to-ordinary Hopf map is
\((UH_{\sigma}U^{-1})q_HH_{l_i-\sigma}\), with the full
unit and positive-norm paths. Its left
degree is \(2\sigma=-2\), and its right degree
is zero. Its inverse-cylinder endpoint is
the ordinary pure-left degree \(+2\).
Consequently, for \(a=V_{ii},b=\delta_i\),
the single native coordinates are
\eqref{iv:k112:eq:IVM2.34}.
These divisions take place in the free integral
relative group of the literal double, before
any homotopy-sphere class is used.

For every directed flop retain the complete
two-ruling Cox morphism and inverse on its
common link. On the reverse \(C_1\) chart
they are
\begin{equation}
 (a',b',c')=(a/b,b,bc),\qquad
 (a,b,c)=(a'b',b',c'/b').
 \label{iv:k112:eq:AFM2.12}
\end{equation}
The source and target principal opens are \(b\ne0\) and
\(b'\ne0\). In the actual native orders this is
\(\pi_1(a,c)=(J_2c,a)\) from the
\hyperref[iv:k112:part:cox]{ordered Cox construction}; its
inverse is \((a',c')\mapsto(c',J_2a')\).
The other directed change uses \(\pi_2(a,c)=(c,J_2a)\),
with inverse \((a',c')\mapsto(J_2c',a')\).
Both complete quotient maps retain their original stable loci.
For the \(C_0\) step used in the reconstruction, the full
character change is \(Z'=ZV,\ V'=V\), with inverse
\(Z=Z'/V',\ V=V'\). Thus
\[
 (a',b',c')=(a/c,bc,c),\qquad
 (a,b,c)=(a'c',b'/c',c').
\]
The source native order is \((z,n_0,n_1)=(b,a,c)\);
the target \(C_2\) order is \((a',b',c')\). Consequently
\[
 (z,n_0,n_1)\longmapsto(n_0/n_1,zn_1,n_1),\qquad
 (z',p',q')\longmapsto(p'/q',z'q',q').
\]
The source and target opens are \(n_1\ne0\) and \(q'\ne0\).
This is the first rational triple of the ordered Cox construction
before its explicitly specified \(C_1\) normal interchange.
In the second source vertex of \eqref{iv:k112:eq:AFM2.5}, the
complete \(C_0\) native chart and its reciprocal are
\[
 (u,v,w)\longmapsto
   (A_{11}w,A_{21}v,(A_{11}A_{21})^{-1}u),\qquad
 (z',n'_0,n'_1)\longmapsto
   (A_{11}A_{21}n'_1,A_{21}^{-1}n'_0,A_{11}^{-1}z').
\]
Their coordinate products are the original \(q\); every coefficient
and reciprocal is evaluated there. The overlap with the first native
chart is \((z,n)\mapsto(z^{-1},zn)\), with inverse
\((z',n')\mapsto((z')^{-1},z'n')\).
On these second native charts the \(C_0\) flop is
\[
 (z,n_0,n_1)\longmapsto(n_1/n_0,n_0,zn_0),\qquad
 (z',p',q')\longmapsto(q'/p',p',z'p').
\]
The opens are \(n_0\ne0\) and \(p'\ne0\).
Indeed the target second chart is \((c/a,ab,a)\);
substitution of the displayed full source chart gives this map.
Thus its two-chart square, all coefficient derivatives and the
initial reference map are retained.

The actual \(C_0\) Cox map, its inverse and its matrix map are
\[
 \pi_0(a,c)=(J_2c,J_2a),\qquad
 \pi_0^{-1}(a',c')=(J_2c',J_2a'),\qquad
 M'=J_2M^tJ_2,\quad M=J_2(M')^tJ_2.
\]
The rational source chart requires \(a_0c_1\ne0\); the inverse
target chart requires \(a'_0c'_1\ne0\). The full permutation and
its reciprocal auxiliary parameter carry both stable resolution
loci, including their zero sections, as in
\cref{iv:cox-target:eq:permutations}.
For a complete vertex coefficient pair \((A,D)\), the source
\(C_0\) row and its reciprocal are
\[
 \Psi_0(A,D)=(1,A,(AD)^{-1},D),\qquad
 \Psi_0(A,D)^{-1}=(1,A^{-1},AD,D^{-1}).
\]
Its permuted row is \((D,(AD)^{-1},A,1)\).
The auxiliary factors \((D^{-1},D^{-1},D,D)\) give
\[
 (1,A^{-1}D^{-2},AD,D)=\Psi_2(AD,D).
\]
The auxiliary inverse has factors \((D,D,D^{-1},D^{-1})\);
the coefficient inverse is \((A',D')\mapsto(A'/D',D')\).
At the initial reference, the based target row is
\(\Psi_2(\overline A\overline D,\overline D)\), with
\(\overline A=A/A_*\), \(\overline D=D/D_*\).
Its based auxiliary factor and inverse are
\(\overline D^{-1}\) and \(\overline D\).
Write \(h_1,h_2\) for the current \(K\)-periods in
\eqref{iv:k112:eq:AFM2.4}; primes below name the \(K'\)-periods.
For the whole period tuple this same character change gives
\[
 \begin{gathered}
 K'=KQ_0,\quad h'_1=h_1,\quad h'_2=h_1^{-1}h_2,\qquad
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\\
 (A'_{11},A'_{21},A'_{12},A'_{22})
 =\left(A_{11}A_{21},A_{21},
       \frac{A_{12}A_{22}}{A_{11}A_{21}},
       \frac{A_{22}}{A_{21}}\right).
 \end{gathered}
\]
The inverse uses \(K=K'Q_0^{-1}\), \(h_1=h'_1\),
\(h_2=h'_1h'_2\), and
\[
 (A_{11},A_{21},A_{12},A_{22})
 =\left(\frac{A'_{11}}{A'_{21}},A'_{21},
       \frac{A'_{12}A'_{11}}{A'_{22}A'_{21}},
       A'_{22}A'_{21}\right).
\]
Multiplying the two full period actions in
\eqref{iv:k112:eq:AFM2.4} proves these formulas, retaining the
diagonal \(q\) factors. In particular
\(A'_{11}A'_{22}=A_{11}A_{22}\); the original \(H_s\), its
inverse and every original source parameter remain the same.

The two contractions of
\(\operatorname{Tot}\mathcal O(-1,-1)\)
are
\([A_0,A_1,\tau C_0,\tau C_1]\) and
\([\tau A_0,\tau A_1,C_0,C_1]\), both
pulling \(q\) back to
\(\tau^2A_0A_1C_0C_1\).
Their full coefficient lifts are given in \cref{iv:k112:eq:AFM2.4,iv:k112:eq:AFM2.5}
with the corresponding cyclic vertex order.

Apply the complete ordered-target maps with the exact dictionary
\[
 (\kappa_j,\alpha_j,g,\eta_j)
       \longleftrightarrow(A_{11},A_{21},A_{12},A_{22}).
\]
Both directions assign the full functions, all derivatives and
their reciprocals. The whole height function agrees by
\(A_{11}A_{22}=\kappa\eta\), proved above; the ordinary
height inverses therefore use the same recovered height.
The native Cox height is preserved. The target coefficient
rows are the actual \(\Psi_1(A,D/A)\) and \(\Psi_2(A,AD)\)
derived there, with inverse substitutions
\((A',D')\mapsto(A',A'D')\) and \((A',D'/A')\).
The auxiliary factors and reciprocal factors retain every
coefficient modulus and phase.

For \(C_0\), use these complete coefficient arrows and the
same native metric dictionary with \((e,f)=(1,1)\):
\[
 N_z=\sqrt{1+|z|^2},\quad a=(1,z)/N_z,\quad c=N/\|N\|_{\rm E},\quad
 r_N=N_z\|N\|_{\rm E},\quad N=a_0r_Nc.
\]
In either chart \(N^{(l)}=a_lr_Nc\),
\[
 r_H=r_N|a_l|\sqrt{c^*H_lc},\qquad
 r_N=\frac{r_H}{|a_l|\sqrt{c^*H_lc}}.
\]
The full representative \((a,r_Nc)\) is carried to
\((r_NJ_2c,J_2a)\); the positive auxiliary factors
\((r_N^{-1},r_N)\) give \((J_2c,r_NJ_2a)\).
The inverse first applies \((r_N,r_N^{-1})\) to the target
factors, then \(\pi_0^{-1}\), recovering the original representative.
The target formula for \(r'_H\) uses
its own recovered \(a'_l,c',H'_l\), with the displayed reciprocal
radius formula. The overlap \(N^{(1)}=zN^{(0)}\),
\(H_1=|z|^{-2}H_0\) retains both original Hermitian charts.
Thus this is the full positive-radius comparison for \(C_0\).

In the same unit quaternion coordinates, the additional target
spinors are \(u'=\overline vj,\ v'=j\overline u\).
After \(GT\), write \((y,Q)\) for the product coordinates.
Their first products and complete target-frame inverse are
\[
 (h',Q')=(\mathbf k^{-1}y\mathbf k,\mathbf kQ\mathbf k)
         =\mathcal R_0(y,Q),\qquad
 \mathcal R_0^{-1}(y',Q')
 =(\mathbf k y'\mathbf k^{-1},
                 \mathbf k^{-1}Q'\mathbf k^{-1}).
\]
These formulas are the \(\pi_0\) row of
\cref{iv:cox-target:eq:spinors,iv:cox-target:eq:maps,iv:cox-target:eq:inverses}.
They preserve both radii and extend positively over the full
product disc. The target four-angle tuple is
\((\gamma_1,\gamma_0,\alpha_1,\alpha_0)\), with the same
permutation as inverse and target factors \((t^{-1},p^{-1})\).
The full middle exponential and its recovered-base inverse
are those of \cref{iv:cox-target:eq:post-action,iv:cox-target:eq:angle-square}.
Their equality holds on the entire radial collar and, for total
angle zero, on the whole product disc.
The based transport formula and its reciprocal from the ordered
Cox construction apply with \(i=0\), retaining
\(\mathcal X_{0,0}\). The displayed full native-chart cancellations
give its same collar gauge identity and all parameter derivatives.

Use the source and target full native maps \(B_s,B_t\) from
that construction, under this coefficient dictionary, including
their positive metric radii and recovered-point inverses.
The actual family arrow and reciprocal on the selected exterior are
\[
 B_t^{-1}\mathcal R_iGTB_s,\qquad
 B_s^{-1}T^{-1}G^{-1}\mathcal R_i^{-1}B_t,
 \qquad i=0,1,2.
\]
The complete four-angle square is the supplied square on the
unit link and full collar. The original physical generator has
\((x,y)^t=K^{-1}e_2\). Its two source Cox tuples are
\((0,-x-y,x,y)\) on \(C_2\) and \((0,y,-x-y,x)\) on \(C_1\).
After \(\pi_2\) the first becomes \((x,y,-x-y,0)\);
the auxiliary weights \((-x,-x,x,x)\) give
\((0,y-x,-y,x)\), the target \(C_1\) tuple at
\((x',y')=(x,y-x)\). After \(\pi_1\) the second becomes
\((x,-x-y,0,y)\); the same auxiliary weights give
\((0,-2x-y,x,x+y)\), the target \(C_2\) tuple at
\((x',y')=(x,x+y)\). The inverse weight changes are
\((x',y')\mapsto(x',y'+x')\) and \((x',y'-x')\).
For \(C_0\), its source tuple is \((0,x,-x-y,y)\).
The permutation \(\pi_0\) gives \((y,-x-y,x,0)\);
auxiliary weights \((-y,-y,y,y)\) give
\((0,-x-2y,x+y,y)\), the target \(C_2\) tuple at
\((x',y')=(x+y,y)\), so \((x',y')^t=(KQ_0)^{-1}e_2\).
The inverse is \((x',y')\mapsto(x'-y',y')\).
Its auxiliary scalar and inverse are \(e^{-iy\phi}\) and
\(e^{iy\phi}\) on the first pair, with reciprocals on the second.
They fix the quotient and retain the original physical parameter.
For \(\pi_1,\pi_2\), the auxiliary scalar is \(e^{-ix\phi}\) on the first pair
and its reciprocal on the second, with inverse \(e^{ix\phi}\).
It fixes the quotient and retains the same physical parameter
\(\phi\). Every tuple has total zero, so the same square and
inverse hold over the entire product disc. On the physical associated
line use the identity fibre map with these base arrows and its
reciprocal; its dual preserves evaluation. The full annular cap
arrows are \(\Phi_t\Upsilon\Phi_s^{-1}\) and
\(\Phi_s\Upsilon^{-1}\Phi_t^{-1}\), where \(\Upsilon\)
is the identity in the original absolute source and point-line
coordinates. These compositions retain the original root
coefficients, finite character, cap norm and parameter closing.
The common smaller tube for the prescribed finite word is the
one in the paragraph \hyperref[iv:k112:part:all-fan]{\emph{Characters and periods for a general fan}}.

For the additional target factor, the complete supplied path is
\[
 \mathcal R_{0,\eta}(y,Q)
   =(k_\eta^{-1}yk_\eta,k_\eta Qk_\eta),\qquad
 k_\eta=e^{\eta\mathbf k\pi/2},\quad 0\leq\eta\leq1.
\]
Its inverse is
\((y',Q')\mapsto(k_\eta y'k_\eta^{-1},
                 k_\eta^{-1}Q'k_\eta^{-1})\).
It preserves both radii and has positive product determinant.
For the actual full-collar-relative return \(f\), the maps
\(\mathcal R_{0,\eta}f\mathcal R_{0,\eta}^{-1}\) and
\(\mathcal R_{0,\eta}f^{-1}\mathcal R_{0,\eta}^{-1}\)
are reciprocal relative isotopies. The same positive extensions
carry both central clutch balls and their original orientations.
Thus the \(C_0\) application retains the literal marked free
generators and the oriented central coordinate as well.

The positive relative isotopies of the ordered Cox construction
give the native reset \((m,n)\mapsto(m+2n,-n)\) and the signed
central change \(+n\), with the original marked generator and
its inverse. Thus this is exactly the full
\hyperref[iv:k112:part:cox]{ordered-target reset}, with every
coefficient replaced by \eqref{iv:k112:eq:AFM2.4}.

The initial integer data for this procedure are
\eqref{iv:k112:eq:IVM2.1} and \eqref{iv:k112:eq:IVM2.33}.
They were computed through the source map \eqref{iv:k112:eq:IVM2.3},
the relative line \eqref{iv:k112:eq:IVM2.19}, all four pairings
\eqref{iv:k112:eq:IVM2.21}, and the cap and collar
\eqref{iv:k112:eq:IVM2.27}--\eqref{iv:k112:eq:IVM2.30}.
The signed reset \eqref{iv:k112:eq:VM2.29} carries the entire
selected source, line and cap through each next step.

\paragraph{Finite reduction and target reconstruction.}\phantomsection\label{iv:k112:part:reconstruction}
Put
\begin{equation}
 R_0=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\
 Q_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\
 Q_1=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
 \label{iv:k112:eq:AFM2.16}
\end{equation}
The bases \(K,KR_0,KR_0^2\), their negatives,
and the column swap describe the identical
infinite two-triangle fan. Substitution
in the vertices \(\{0,u,v\}\) and
\(\{u,v,u+v\}\) gives the integral
translations for each equality. Identity
on the original absolute characters and
the inverse period basis therefore gives
the literal affine semigroup maps, with
all full coefficients, source/cap and
closing unchanged.

There is a unique representative either
\(T_j\), or
\begin{equation}
 C=\begin{pmatrix}p&-r\\q&s\end{pmatrix},
             \qquad p,r>0,\quad\det C=1.
 \label{iv:k112:eq:AFM2.17}
\end{equation}
Indeed the primitive physical vector has
a unique oriented cone in the fan;
on its boundary the primitive edge
gives the written \(T_j\), and in its
interior it gives exactly the positive
\(p,r\) representative. These are the
six explicit vertex translations above,
after a column swap for determinant
negative one. To reduce the interior
case, for \(r\ge p\) multiply on the
right by \(Q_0^{-1}\); for \(p>r\)
multiply by \(Q_1^{-1}\). The new
positive pair has smaller sum \(p+r\).
Since the determinant is one, it
terminates at \((p,r)=(1,0)\), hence
at the exact \(T_j\). Reversing this
finite word uses only the 
\(C_0,C_1\) flops \(Q_0,Q_1\).
Every new interior target has
physical weights \((r,p,-r-p)\),
all nonzero. Thus the target weights are nonzero in every reconstruction
formula below.

For one such step keep the selected
old \(a=V_{ii},b=\delta_i\), and compute
the target \((w',I',W')\) from \cref{iv:k112:eq:AFM2.4,iv:k112:eq:AFM2.6,iv:k112:eq:AFM2.7,iv:k112:eq:AFM2.8,iv:k112:eq:AFM2.9}.
The same ruled curve is target \(C_2\);
its full complex reset is
\(V'_{22}=a,\delta'_2=2a-b\).
Set
\[
 c=(w'_2)^2a-w'_2 I'_2,\qquad
 e=w'_2(2a-b)-W'_2.
\]
The whole target is uniquely
\begin{equation}
 V'_{kl}=\delta_{kl}\frac{I'_k}{w'_k}
                  +\frac{c}{w'_kw'_l},\qquad
 \delta'_k=\frac{W'_k+e}{w'_k}.
 \label{iv:k112:eq:AFM2.18}
\end{equation}
To derive uniqueness, multiply each
column of \eqref{iv:k112:eq:AFM2.10} by its weight:
subtracting the two equations makes
\(w'_kw'_l(V'_{kl}-\delta_{kl}I'_k/w'_k)\)
the same scalar for every \(k,l\);
symmetry identifies it with \(c\).
The derivative equations give the
single scalar \(e\) in the same way.
The selected two entries determine
both scalars as written. These are the integral characteristic entries of the target
prism constructed by the Cox maps. Rational arithmetic evaluates
them before reduction modulo 28, retaining every integer entry.

Add the native right coordinate
\((b-a)/4\) to the integer path sum,
carry the complete \(V',\delta'\),
and repeat. This constructs the
return on the canonical
fan by the finite original family
maps. The identical-fan arrows
then give it on the input basis.

\paragraph{The complete return image.}\phantomsection\label{iv:k112:part:image}
The forward \(C_2\) arrow
\(T_{-1}\to T_0\) has native pair
\((15,-10)\), by \eqref{iv:k112:eq:VM2.1}. Its target
reset is \((-5,10)\). It sends
the proved class \(12\) to \(2\),
with the full \(P,\eta_2,t,c_q\)
coefficient maps, source and cap
closing retained. Every witness
below starts with this same
explicit prefix; it then follows
the displayed \(C_0,C_1\) word
from \(T_0\).

At \(T_0\) the complete seed is
\begin{equation}
 V=\begin{pmatrix}-24&-18&18\\-18&-12&0\\18&0&-6\end{pmatrix},
       \qquad \delta=(24,28,-14),\qquad S=2 .
 \label{iv:k112:eq:AFM2.19}
\end{equation}
The first \(C_0\) increment is \(12\).
The next \(C_1\) increment is \(102\),
giving the two-flop basis
\(\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)\)
and unreduced value \(116\), class \(4\).
These are full coefficient/prism
computations by \eqref{iv:k112:eq:AFM2.18}.

The table lists all twenty-eight residues, their bases, directed words
and integer sums. Starting with \eqref{iv:k112:eq:AFM2.19}, multiply
the basis by \(Q_i\) for each letter \(i\), compute its full multiplier
exponents from \eqref{iv:k112:eq:AFM2.4}, and solve
\eqref{iv:k112:eq:AFM2.10} with the two selected reset entries.
The reconstruction \eqref{iv:k112:eq:AFM2.18} gives the unique target
matrix and derivative. Its exact rational evaluation has integral
entries at each step of these paths. Add \((b-a)/4\) before taking
the final residue. This gives the
displayed bases and integer sums. Each row is therefore the return
of the corresponding constructed family, and their residues exhaust
\(\mathbb Z/28\).

For any cap in \eqref{iv:k112:eq:IGC.1}, its explicit
fixed-boundary product leaves
every selected map above unchanged.
The same 28 families and their
exact characteristic/prism maps
therefore realize that image for
each such cap and norm. The
positive \(w=+1\) marking uses
the source/point reflection
\((Q/Z,V)\), so its algorithm is
evaluated on the reflected fan
\(\iota K\). The original parameter
degrees, finite character and
complete annular reference remain
those of the \hyperref[iv:k111:part:source]{marked source} in \cref{night:P3K.111} and the \hyperref[iv:k112:part:annulus]{annular maps} above.

\paragraph{The twenty-eight witness paths.}\phantomsection\label{iv:k112:part:witnesses}
In the table, \(0\) denotes the directed \(C_0\) flop and \(1\)
the directed \(C_1\) flop. Read each word in its displayed order
after the common \(T_{-1}\to T_0\) prefix. The integer sum includes
the initial \(T_0\) value \(2\).

\begin{center}
\small
\begin{longtable}{rlll}
Class & Basis $K$ & Native word & Integer sum\\\hline
\endhead
0 & $\left(\begin{smallmatrix}6&-11\\-1&2\end{smallmatrix}\right)$ & 0,0,0,0,0,1,0 & 34944\\
1 & $\left(\begin{smallmatrix}7&-3\\-2&1\end{smallmatrix}\right)$ & 0,0,0,1,1 & 6329\\
2 & $\left(\begin{smallmatrix}1&0\\0&1\end{smallmatrix}\right)$ & empty & 2\\
3 & $\left(\begin{smallmatrix}21&-8\\-13&5\end{smallmatrix}\right)$ & 0,1,0,1,0,1,1 & 1000107\\
4 & $\left(\begin{smallmatrix}2&-1\\-1&1\end{smallmatrix}\right)$ & 0,1 & 116\\
5 & $\left(\begin{smallmatrix}1&-3\\0&1\end{smallmatrix}\right)$ & 0,0,0 & 145\\
6 & $\left(\begin{smallmatrix}5&-2\\-2&1\end{smallmatrix}\right)$ & 0,0,1,1 & 2162\\
7 & $\left(\begin{smallmatrix}5&-8\\-3&5\end{smallmatrix}\right)$ & 0,1,0,1,0 & 36379\\
8 & $\left(\begin{smallmatrix}3&-1\\-2&1\end{smallmatrix}\right)$ & 0,1,1 & 484\\
9 & $\left(\begin{smallmatrix}4&-3\\-1&1\end{smallmatrix}\right)$ & 0,0,0,1 & 1325\\
10 & $\left(\begin{smallmatrix}9&-5\\-7&4\end{smallmatrix}\right)$ & 0,1,1,1,0,1 & 70150\\
11 & $\left(\begin{smallmatrix}2&-3\\-1&2\end{smallmatrix}\right)$ & 0,1,0 & 767\\
12 & $\left(\begin{smallmatrix}6&-1\\-5&1\end{smallmatrix}\right)$ & 0,1,1,1,1,1 & 6564\\
13 & $\left(\begin{smallmatrix}9&-4\\-2&1\end{smallmatrix}\right)$ & 0,0,0,0,1,1 & 14685\\
14 & $\left(\begin{smallmatrix}1&-1\\0&1\end{smallmatrix}\right)$ & 0 & 14\\
15 & $\left(\begin{smallmatrix}4&-7\\-1&2\end{smallmatrix}\right)$ & 0,0,0,1,0 & 8135\\
16 & $\left(\begin{smallmatrix}7&-10\\-2&3\end{smallmatrix}\right)$ & 0,0,0,1,1,0 & 47924\\
17 & $\left(\begin{smallmatrix}1&-4\\0&1\end{smallmatrix}\right)$ & 0,0,0,0 & 325\\
18 & $\left(\begin{smallmatrix}3&-4\\-2&3\end{smallmatrix}\right)$ & 0,1,1,0 & 3686\\
19 & $\left(\begin{smallmatrix}7&-19\\-4&11\end{smallmatrix}\right)$ & 0,1,0,0,1,0,0 & 592275\\
20 & $\left(\begin{smallmatrix}7&-2\\-3&1\end{smallmatrix}\right)$ & 0,0,1,1,1 & 6656\\
21 & $\left(\begin{smallmatrix}3&-5\\-1&2\end{smallmatrix}\right)$ & 0,0,1,0 & 2989\\
22 & $\left(\begin{smallmatrix}3&-7\\-2&5\end{smallmatrix}\right)$ & 0,1,1,0,0 & 16262\\
23 & $\left(\begin{smallmatrix}8&-13\\-3&5\end{smallmatrix}\right)$ & 0,0,1,0,1,0 & 143215\\
24 & $\left(\begin{smallmatrix}23&-10\\-16&7\end{smallmatrix}\right)$ & 0,1,1,0,0,0,1,1 & 1907524\\
25 & $\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)$ & 0,0 & 53\\
26 & $\left(\begin{smallmatrix}10&-7\\-7&5\end{smallmatrix}\right)$ & 0,1,1,0,0,1 & 126194\\
27 & $\left(\begin{smallmatrix}2&-5\\-1&3\end{smallmatrix}\right)$ & 0,1,0,0 & 3023\\
\end{longtable}
\end{center}

\end{proof}

\clearpage
\section{Return classes and parameter covers}\label{sec:IV:return-values}
\begin{remark}[Parameter covers and return values]
\hypertarget{tag-P402}{}\label{rem:IV:parameter-covers}
{\normalfont\scriptsize tag P402}\par
Write
\(T_\Phi=(X\times\mathbb R)/((x,t+1)\sim(\Phi x,t))\).
For a fixed marked family and fan, the positive degree-\(d\)
parameter covering has the map
\[
 T_{\Phi^d}\longrightarrow T_\Phi,
 \qquad [x,t]\longmapsto[x,dt],
 \qquad e^{2\pi it}\longmapsto e^{2\pi idt}.
\]
The source relation maps to
\((x,dt+d)\sim(\Phi^d x,dt)\), so this is exactly the
pullback torus with the specified fibre and physical-circle maps.
Clutching composition therefore gives sphere class \(d[\Phi]\)
in \(\Theta_7\) through \cref{night:P3F.5}, \cref{night:P3K.5}, \cref{night:P3K.68}.
In the table, \(\langle A\rangle\) denotes precisely these
positive-cover values in \(\mathbb Z/28\) for the stated fan;
the image obtained by changing the fan is recorded separately
in the construction column. Each row preserves the cap, norm,
finite character, complete annular reference and fixed-scalar
range of its cited construction. The E7 infinity function $I_a(P)$ is defined in Theorem~D. In particular,
$I_1(I)=0$ and $I_2(I)=-1=27$ modulo $28$.

\hypertarget{table-IV-returns}{}
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{longtable}{@{}p{.23\linewidth}p{.37\linewidth}p{.16\linewidth}p{.17\linewidth}@{}}
\toprule
Family and parameter marking & Construction and fan scope
 & Class on the stated fan & Positive covers of that loop\\
\midrule
\endfirsthead
\toprule
Family and parameter marking & Construction and fan scope
 & Class on the stated fan & Positive covers of that loop\\
\midrule
\endhead
\bottomrule
\endfoot
Coprime $(3k,4l)$ & The specified reference section page and caps
  (\SeriesRef{night:P3K.69}) & $0$ & $\{0\}$\\
Original $(3,4)$, one chosen basis fan $P$ & Complete scalar
  seed and target-prism algorithm; all 28 values occur over fans
  (\cref{night:P3K.73}, \cref{night:P3K.74})
  & $A(P)$ & $\langle A(P)\rangle$\\
OS45, reference fan & $M=\mathcal O([8G]-[O])$, $Q=G$,
  with its page and caps
  (\cref{iv:correction:P3K.10}, \SeriesRef{night:P3K.69})
  & $3$ & $\mathbb Z/28$\\
OS45, specified fixed-edge flop & The two-ruling Cox map
  (\cref{night:P3K.68}, \SeriesRef{night:P3K.69})
  & $21$ & $\{0,7,14,21\}$\\
Weighted OS47 example & The specified degree-four page and
  physical-line transfer (\cref{iv:correction:P3F.25}, \SeriesRef{night:P3K.69})
  & $4$ & $4\mathbb Z/28$\\
OS49, one cap, shortest loop & $w=r^3$ with the indicated
  negative fan; every other basis fan uses the full component-supported
  algorithm (\cref{night:P3K.65}, \cref{night:P3K.77})
  & $-k$ & $k\mathbb Z/28$\\
OS49, two caps, positive reference fan & $m=3k$, $h=6l+1$,
  $D_+=hn_A+mn_B+mh\sigma=\pm1$; sphere locus $\sigma=0$;
  $w=r^3$, $\lambda=w^{kh}$, with all ordinary clutch vectors
  and finite characters (\cref{night:P3K.87}, \cref{night:P3K.91})
  & $kl$ & $kl\mathbb Z/28$\\
E7 source-zero, fixed scalar, initial fan & Each completed good
  or reduced branch has reference class zero; all 28 values occur
  over fans (\cref{night:P3K.80}, \cref{night:P3K.83}, \cref{night:P3K.88}, \cref{night:P3K.90})
  & $0$ & $\{0\}$\\
E7 source infinity, $a=1$, reference $P=I$ & The four-boundary
  groupoid and formula $I_1(P)$ of Theorem~D; eight fan values
  (\cref{night:P3K.92}, \cref{night:P3K.93})
  & $0$ & $\{0\}$\\
E7 source infinity, $a=2$, reference $P=I$ & The same full
  marked groupoid with formula $I_2(P)$; eight fan values
  (\cref{night:P3K.92}, \cref{night:P3K.93})
  & $27$ & $\mathbb Z/28$\\
E6 $M_6$ order-three loop, all reduced caps & Original positive
  $s=1/4-r$ loop, initial fan, $m=3l+2$ and either primitive norm;
  physical pair $(-27,-12)$ and sixteen fan values
  (\cref{night:P3K.99}, \cref{night:P3K.100}, \cref{night:P3K.103})
  & $24$ & $4\mathbb Z/28$\\
E6 $M_2$ order-three loop, all good caps & Original positive
  $s=1/4-r$ loop, initial fan, $m=3l$ and either primitive norm;
  physical pair $(-3,-12)$, fan integer $-3(S-1)(S-3)/8$
  with sixteen values (\cref{night:P3K.107})
  & $0$ & $\{0\}$\\
E6 $M_6$ and $M_2$ selected infinity & Full positive
  $\epsilon=w^{-1}$ loop, initial fan; both complete cap
  progressions and both primitive norms have physical pair
  $(-4,8)$ and fourteen odd fan values
  (\cref{night:P3K.101}, \cref{night:P3K.102}, \cref{night:P3K.104}, \cref{night:P3K.105})
  & $27$ & $\mathbb Z/28$\\
E6 $M_6$ selected $I_3$, all reduced caps & Original positive
  $s=1/4-r$ loop and initial fan, with $m=3l+2$ and either norm;
  pair $(47,-4)$, with all 28 classes over basis fans
  (\cref{night:P3K.106}, \cref{night:P3K.108})
  & $8$ & $4\mathbb Z/28$\\
E6 ordered selected-cusp loop & Positive ordered $w$ loop,
  degree four over $r-1/3=-w^4/[3(w^2-3)^2]$; reference
  physical pair $(-6,0)$, with the fan algorithm of \cref{night:P3K.71}
  (\cref{night:P3K.95}, \cref{night:P3K.98})
  & $27$ & $\mathbb Z/28$\\
E6 unselected collision discs & Positive marked loops near
  $w^2=3/2$, through the full proper $r=0$ disc families and
  both complete cap progressions; every prescribed fan
  (\cref{night:P3K.94}, \cref{night:P3K.96})
  & $0$ & $\{0\}$\\
E6 native infinity discs & Positive marked loops near $w^2=3$;
  $1/r=(w^2-3)^2/(3-2w^2)$ has degree two over the original
  infinity meridian; every prescribed fan
  (\cref{night:P3K.97})
  & $0$ & $\{0\}$\\
\end{longtable}
\endgroup
\end{remark}

\clearpage
\section{Local selected-I3 auxiliary data}

\begin{proposition}[The local selected-\(I_3\) auxiliary data]
\hypertarget{tag-03M4}{}\label{iv:k111:local_auxiliary_data}
\StatementRecord{iv:k111:local_auxiliary_data}{proved}{03M4}{\SeriesRef{night:P3K.111}}
The following explicit local constructions have the full character,
point-line and cap maps given below.
\begin{enumerate}
\item The two seventy-two-triangle upper inputs are related by the
four-chart refinement at \(R=A+C=B+D\). Their zero-parent edge
parameters differ exactly by \(2/5\). The twelve raw lower cones
and three displayed rays give twenty-two regular lower cones.
\item The common-character, period and point/O coefficients have
the displayed reciprocal maps on their stated localizations.
The zero, one and infinity period-cell determinants are respectively
\(36r^2+13rz+z^2\), \(36r^2+36rz\) and \(36r^2+23rz\).
\item The six specified source-band subdivisions give the
 eleven-chart moving star. Its nine ordinary contractions and
specified cap give
\((c_1^2,c_2,p_1)=(-13,-3,-27)\) and physical pair \((-10,-28)\).
\item The twelve displayed minimal lower stars have three charts
each, with their full period and own-reference boundary maps.
Each minimal double has physical pair \((1,-2)\).
The four printed exceptional-degree frequencies have pairing
increment \((-182,-133,-178)\) and physical increment
\((-227,-1589)\); their prescribed total arithmetic is
\((-226,-1591)\) per label.
\end{enumerate}
The common-input curve and surface examples below are evaluations
on the specified \(1,926\)-cone construction of \cref{night:P3K.111}.
\end{proposition}

\begin{proof}\leavevmode\par
\paragraph{The zero upper input and an explicit diagonal change.}
The upper support is the original lattice hexagon
\[
 H=\operatorname{conv}\{(0,0),(-5,0),(-10,-3),
                  (-13,-6),(-8,-6),(-3,-3)\}.
\]
It contains forty-six lattice points and has area
thirty-six.  The two explicitly specified upper
triangulations have seventy-two determinant-one
triangles each.  Their common seventy triangles lie
outside the unit square
\[
 A=(-10,-5),\quad B=(-9,-5),\quad
 C=(-9,-4),\quad D=(-10,-4).
\]
The first fills that square by \(ABC,ACD\),
the second by \(ABD,BCD\).  Every triangle lies on
one weak side of \(y+3=0\).  Their eighteen boundary
edges give the complete translated edge chains for
\(L=(10,3)\), \(T=(8,6)\) and \(L/T=(2,-3)\).
The construction of these two arrays enumerates the
lattice points of \(H\) in lexicographic order and
forms a Delaunay triangulation separately on each
weak side of \(y+3=0\).  It keeps the resulting
triangles outside \(ABCD\) and replaces the triangles
inside that square by the two displayed diagonal
choices.  Determinants, edge incidences and translated
boundary chains are evaluated in integer arithmetic.
The parameters displayed below are computed from
line--edge intersection equations and overlap endpoints
over \(\mathbb Q\), restricted to both closed segments.
The finite upper-input construction in
\cref{iv:programs} supplies both complete arrays
and their exact incidence and determinant calculations.

Here are the complete local morphisms between them.
Lift each letter to its height-one vector in
\(\mathbb Z^3\), and put
\(R=A+C=B+D=(-19,-9,2)\).
The common refinement has ordered cones
\(ABR,BCR,CDR,DAR\), each of determinant one.
Their parent cones, in the same order, are
\[
 \begin{array}{c|cccc}
 &ABR&BCR&CDR&DAR\\\hline
 AC&ABC&ABC&ACD&ACD\\
 BD&ABD&BCD&BCD&ABD .
 \end{array}
\]
For each column let \(B_\sigma\) and \(N_\tau\)
be the full ordered parent and child matrices
specified by these vectors.  The affine coefficient
map and its localized inverse are
\begin{equation}
 t_k=\prod_i u_i^{(B_\sigma^{-1}N_\tau)_{ki}},
 \qquad
 u_i=\prod_k t_k^{(N_\tau^{-1}B_\sigma)_{ik}}.
\label{iv:k111:original:eq:upper-refinement}
\end{equation}
Every forward exponent is a nonnegative integer.
The two matrices multiply to the identity; hence the
second expression is the inverse on its character
localization.  These four charts cover the common
refinement.  Outside the two square cones both maps
are the identity.  This gives the complete source
maps realizing the diagonal change.

The original one-to-zero character arrow and its
reciprocal retain the base coefficient \(p\):
\begin{equation}
 \begin{aligned}
 X'_0&=P^2X_1/Y_1,&Y'_0&=P^{-3}p^{-1}/X_1,\\
 X_1&=P^{-3}p^{-1}/Y'_0,&Y_1&=P^{-1}p^{-1}/(X'_0Y'_0).
 \end{aligned}
\label{iv:k111:original:eq:upper-edge-map}
\end{equation}
Both fix \(P,p\).  The ray
\((3t,t+12,1,0)\) maps to
\((-10+2t,-3-3t,1,0)\).
For \(0\le t\le1\), the first zero-parent
triangulation gives the parameters
\[
 0,\quad\tfrac15,\quad\tfrac13,\quad\tfrac25,
       \quad\tfrac12,\quad\tfrac23,\quad\tfrac45,\quad1;
\]
the second gives the same ordered list with
\(2/5\) removed.  At that parameter the primitive
one ray \((6,62,5,0)\) maps to
\((-46,-21,5,0)\).  Thus the two specified upper
inputs produce different zero-parent contributions
to this edge.

\subsection{Raw endpoint data}

The following formulas give the zero-parent characters,
support and gluing maps.
The source is \(M_2=\mathcal O([2G]-[O])\), translated by
\(-3G\), with good cap \((m,n)=(3,1)\),
\(\lambda=s^{12}\lambda_0\) and \(r_\lambda=s^4r_0\).
The source and cap maps are those of
\cref{night:P3K.111}, proof paragraphs~\hyperref[iv:k111:part:source]{\emph{The marked source and selected height}},
\hyperref[iv:k111:part:miller]{\emph{The point line and six Miller factors}} and~\hyperref[iv:k111:part:cap]{\emph{The good cubic cap and annular map}}.

\paragraph{Zero characters and period cell.}
The coordinate functions and the full Miller unit are
\begin{equation}
 X_0=V_{\rm reg}^{-1},\quad Y_0=Z,\quad p=R/P,\quad
 Q=P^3p,\quad
 f_0=(p-1)^{12}c_{12},\qquad
 c_{12}=\frac{\lambda _0c_q\eta^6}{u_s^{12}u_t^3}.
\label{iv:k111:original:eq:I2Z.1}
\end{equation}
\begin{equation}
 \eta=a_T\Theta'_Q(1)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2},
 \qquad \eta(0)=-1.
\label{iv:k111:original:eq:I2Z.2}
\end{equation}
On the zero chart \(R=Pp\), the selected height \(q=Rc_q\)
pulls back to \(q=Pc_qp\); here \(s=P(p-1)/u_s\) and \(t=Pu_t\).
The inverse base expression is \(p=R/P\) on \(P\ne0\); the
displayed height pullback is defined on the full zero chart.
These are exactly
\eqref{iv:k111:eq:SI2.38} and
\eqref{iv:k111:eq:miller:4}; the coordinate inverse is
\(V_{\rm reg}=X_0^{-1},Z=Y_0\).
On a small zero-end base disc, \(p-1,c_q,u_s,u_t,\eta\)
are units, so \(f_0\) is a unit.  The period words are
\begin{equation}
\begin{aligned}
 L_0=B^{-1}:&(X_0,Y_0)\longmapsto
       (P^{10}pf_0X_0,P^3Y_0),\\
 T_0=hB^{-1}:&(X_0,Y_0)\longmapsto
       (P^8pf_0X_0,P^6pY_0).
\end{aligned}
\label{iv:k111:original:eq:I2Z.3}
\end{equation}
Their inverse arrows divide by the displayed functions at
the same base point.  They fix \(P,p\), and hence commute.
They agree with \eqref{iv:k111:eq:SI2.41}.
In \(N=\mathbb Z^4_{\operatorname{ord}(X_0,Y_0,P,p)}\),
write the valuation coordinates as \((x,y,r,z)\).  Then
\begin{equation}
 M_0(r,z)=
 \begin{pmatrix}10r+z&8r+z\\3r&6r+z\end{pmatrix},
 \qquad \det M_0=36r^2+13rz+z^2.
\label{iv:k111:original:eq:I2Z.4}
\end{equation}
The integral inspection map and its image are
\begin{equation}
 S=\begin{pmatrix}3&-3\\0&2\end{pmatrix},\qquad
 S\mathbb Z^2=3\mathbb Z\oplus2\mathbb Z
\label{iv:k111:original:eq:I2Z.5}
\end{equation}
Its inverse on that image is
\((u,v)\mapsto(u/3+v/2,v/2)\), and
\begin{equation}
 SM_0=
 \begin{pmatrix}21r+3z&6r\\6r&12r+2z\end{pmatrix}.
\label{iv:k111:original:eq:I2Z.6}
\end{equation}
These are \eqref{iv:k111:eq:SI2.42}--\eqref{iv:k111:eq:SI2.43}.
Let \(\nu\) be affine on every interval \([n,n+1]\),
with \(\nu(n)=n(n-1)/2\).  The convex potential is
\begin{equation}
 \Psi(\theta_1,\theta_2)=
 (15r+3z)\nu(\theta_1)+6r\nu(\theta_1+\theta_2)
       +(6r+2z)\nu(\theta_2)
\label{iv:k111:original:eq:I2Z.6a}
\end{equation}
For \(r,z>0\), its three slope jumps are positive.
The identity
\(\nu(t+n)=\nu(t)+nt+n(n-1)/2\) gives
\(\nabla\Psi(\theta+n)-\nabla\Psi(\theta)=SM_0n\).
The constant term of the difference is
\[
 (15r+3z)n_1(n_1-1)/2+
 6r(n_1+n_2)(n_1+n_2-1)/2+
 (6r+2z)n_2(n_2-1)/2.
\]
At zero its subgradient is the sum of the segments from zero
to \(-(15r+3z,0)\), \(-(6r,6r)\) and \(-(0,6r+2z)\).
Applying the displayed inverse of \(S\) gives
\begin{equation}
\begin{aligned}
 &(0,0),\ (-5r-z,0),\ (-10r-z,-3r),\\
 &(-13r-2z,-6r-z),\ (-8r-z,-6r-z),\
 (-3r-z,-3r-z).
\end{aligned}
\label{iv:k111:original:eq:I2Z.7}
\end{equation}
Its area is \(\det M_0\).  The period sides are those in
\eqref{iv:k111:original:eq:I2Z.17}; this is the cell in
\eqref{iv:k111:eq:SI2.44}.
The exponent-six comparison has matrices
\begin{equation}
 M_r=\begin{pmatrix}4&2\\3&6\end{pmatrix},\quad
 M_z=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 M_z^{-1}M_r=\begin{pmatrix}1&-4\\3&6\end{pmatrix}.
\label{iv:k111:original:eq:I2Z.8}
\end{equation}
The last matrix has characteristic polynomial
\(t^2-7t+18\), with discriminant \(-23\).
A constant real multiplier making both first matrices
symmetric positive would make their quotient self-adjoint
for the positive form of the second matrix, contrary to
these roots.  For exponent twelve, the corresponding
eigenvalues are four and nine; its integral multiplier is
\eqref{iv:k111:original:eq:I2Z.5}.

\paragraph{The zero upper input and lower cones.}
The required upper input triangulates the height-one hexagon
\begin{equation}
 (0,0),(-5,0),(-10,-3),(-13,-6),(-8,-6),(-3,-3),
\label{iv:k111:original:eq:I2Z.9}
\end{equation}
into seventy-two primitive triangles and contains the source
line \(y+3r=0\).  Denote this specified array by \(\mathcal T_0\).
It is an input to the reconstruction problem.  Write the
six lifted vertices as \(U_0,\ldots,U_5\), with \((r,z)=(1,0)\),
and put
\begin{equation}
 A=(0,0,0,1),\ B_1=(-1,0,0,1),\
 B_2=(-2,-1,0,1),\ B_3=(-1,-1,0,1).
\label{iv:k111:original:eq:I2Z.10}
\end{equation}
The upper raw cones are the joins of \(A\) with
\(\mathcal T_0\).  The twelve lower cones have the following
column sets, ordered with positive determinant:
\begin{enumerate}
\item \((A,B_1,U_1,U_2)\);
\item \((A,B_1,(-10-k,-3-k,1,0),(-11-k,-4-k,1,0))\),
      \(k=0,1,2\);
\item \((A,B_1,U_3,B_2)\);
\item \((A,B_3,(-13+k,-6,1,0),(-12+k,-6,1,0))\),
      \(k=0,\ldots,4\);
\item \((A,B_3,U_3,B_2)\);
\item \((A,B_3,U_4,U_5)\).
\end{enumerate}
They cone the subdivided facets of the convex \(r+z=1\)
slice that do not contain \(A\).  Its volume identity is
\begin{equation}
 \sum_\sigma\frac{|\det M_\sigma|}
 {6\prod_{\rho\subset\sigma}(r_\rho+z_\rho)}
 =\int_0^1\{36r^2+13r(1-r)+(1-r)^2\}\,dr
 =\frac{29}{2}.
\label{iv:k111:original:eq:I2Z.11}
\end{equation}
The first and last listed lower cones have determinants
three and two; the other ten have determinant one.
For a positively ordered raw matrix \(M_\sigma\) of
determinant \(d\), its invariant monomials satisfy
\begin{equation}
 a\in\mathbb Z_{\ge0}^4,\qquad aM_\sigma^{-1}\in\mathbb Z^4.
\label{iv:k111:original:eq:I2Z.12}
\end{equation}
Those with \(0<|a|\leq d\) generate the invariant semigroup:
among the partial sums of a longer invariant word in the
character group of order \(d\), two coincide.  Removing the
resulting nonempty zero-sum subword of length at most \(d\)
and repeating gives the assertion.  The refined chart map is
\begin{equation}
 u^a\longmapsto
 \prod_{\ell=1}^4 t_\ell^{(aM_\sigma^{-1}N_\tau)_\ell}.
\label{iv:k111:original:eq:I2Z.13}
\end{equation}
The exponents are integral and nonnegative because the child
cone lies in its parent.  Localization in all four characters
gives its inverse on the dense torus.  This is the character
map of \eqref{iv:k111:eq:common-fan:4}, with the displayed
finite quotient coordinates.

The three lower subdivision rays are
\begin{equation}
 (-9,-2,1,1),\quad(-7,-1,1,1),\quad(-6,-5,1,1).
\label{iv:k111:original:eq:I2Z.14}
\end{equation}
Their lower-cone calculation is determined by the twelve
listed cones.  In the first cone the first ray has barycentric
column \((1/3,2/3,1/3,2/3)^t\), giving child determinants
\(1,2,1,2\).  In the two determinant-two children, the second
ray has columns \((1/2,1/2,1/2,0)^t\) and
\((1/2,0,1/2,1/2)^t\), respectively; each gives three
determinant-one children.  In the last raw cone, the third
ray has column \((1/2,1/2,1/2,1/2)^t\) and gives four
determinant-one children.  Thus these three subdivisions
give twenty-two regular lower cones.  Their maps are
\eqref{iv:k111:original:eq:I2Z.13}; all inserted rays have
both base heights positive, so the upper cones are unchanged.

The source-band functional is
\begin{equation}
 \ell(x,y,r,z)=y+3r+z.
\label{iv:k111:original:eq:I2Z.15}
\end{equation}
An edge subdivision by the sum of two regular coordinate
rays has blowup maps \((a,b)\mapsto(a,ab)\) and
\((c,d)\mapsto(cd,d)\), with inverses obtained by division
on the corresponding localized charts.  On a crossing edge
whose positive endpoint has value one under the displayed
functional, each such sum increases the negative value by
one.
For period faces, intersect the source edges with the
inverse-translated target edges in coordinates
\((y/(r+z),r/(r+z))\) for \(L_0,L_0T_0^{-1}\), and
\((x/(r+z),r/(r+z))\) for \(T_0\).
The two-by-two rational determinant formula gives each
intersection; clearing denominators and dividing by the
greatest common divisor gives its primitive ray.
In a regular owner chart, repeated blowups of the positive
coordinate support decrease the sum of the desired ray's
nonnegative integral coordinates.  These maps specify the
subdivision operations.

\paragraph{Zero periods, marked modules and determinant.}
The lattice maps and their boundary equations are
\begin{equation}
 T_L=\begin{pmatrix}1&0&10&1\\0&1&3&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \quad
 T_T=\begin{pmatrix}1&0&8&1\\0&1&6&1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\label{iv:k111:original:eq:I2Z.16}
\end{equation}
\begin{equation}
\begin{array}{c|c|c}
\text{word}&\text{source equation}&\text{target equation}\\ \hline
L_0&x-y+7r+z=0&x-y=0\\
T_0&y+6r+z=0&y=0\\
L_0T_0^{-1}&3x-5y+15r+3z=0&3x-5y-6r-2z=0 .
\end{array}
\label{iv:k111:original:eq:I2Z.17}
\end{equation}
The full word \(L_0^aT_0^b\) has coefficient
\(f_0^{a+b}\) in \(X_0\).  For regular source and target
matrices \(N_s,N_t\), its localized coefficient map is
\begin{equation}
 t'_i=f_0^{(N_t^{-1}(a+b,0,0,0)^t)_i}
       \prod_jt_j^{(N_t^{-1}T_L^aT_T^bN_s)_{ij}}.
\label{iv:k111:original:eq:I2Z.18}
\end{equation}
The inverse matrix is
\(N_s^{-1}T_T^{-b}T_L^{-a}N_t\), and its unit column is
\(N_s^{-1}(-a-b,0,0,0)^t\).
The period matrices fix this coefficient vector, so matrix
composition is the identity and the two transported unit
columns sum to zero.  The powers of \(p\) are included in
\(T_L,T_T\); \(f_0\) retains \(c_q,u_s,u_t,\lambda_0,\eta^6\).
On the corresponding paired localized faces, each vanishing
coordinate has its target coordinate.  The completed-face
verification for the 1,926-cone common input is in
\cref{night:P3K.111}, proof paragraph~\hyperref[iv:k111:part:end-fans]{\emph{The endpoint fans}}.

Write \(k\) for the source-band index.  The two native source
bands have \(k\in\{1,2\}\); their period-translated representatives
carry the integral shifts in the full period maps.  In the
supplying graph formula \eqref{iv:k111:eq:I2P.4}, its band \(j\)
is identified by \(j=k\), with inverse \(k=j\); all source and
Cartier-frame coordinates are fixed.  The coordinates and ray orders are
\begin{equation}
 x_k=Q^k Z,\qquad y_k=Q^{1-k}Z^{-1},\qquad x_ky_k=P^3p .
\label{iv:k111:original:eq:I2Z.19}
\end{equation}
\begin{equation}
 y+3kr+kz,\qquad -y+3(1-k)r+(1-k)z.
\label{iv:k111:original:eq:I2Z.20}
\end{equation}
The upper and lower support inequalities, together with
\(\ell\geq0\) for \(k=1\) and \(\ell\leq0\) for \(k=2\),
make both rows nonnegative.  On their overlap,
\(x_2=Qx_1,y_2=Q^{-1}y_1\).
Put \(b=P^2\), \(f_b(x)=\Theta_Q(x/b)/\Theta_Q(x)\).
The point-line coefficient maps are
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2k}f_b(x_k)v_2,\qquad
 v_2=\frac{\eta P^{2k}}{X_0f_b(x_k)},\qquad
 V_{\rm pt}=\eta V_{\rm reg}.
\label{iv:k111:original:eq:I2Z.21}
\end{equation}
Their graph has charts
\(x_k=P^2a,ay_k=R\) and \(P^2=x_kc,y_k=Rc\).
For the point generators \((a-1)^{-1},(c-1)^{-1}\),
\eqref{iv:k111:eq:I2P.3} gives
\begin{equation}
 V_{\rm reg}=-\eta^{-1}P^{-2k}EA,\qquad
 V_{\rm reg}=\eta^{-1}P^{-2k}c^{-1}EC,\qquad C=-cA.
\label{iv:k111:original:eq:I2Z.22}
\end{equation}
The inverse arrows are
\(A=-\eta P^{2k}E^{-1}V_{\rm reg}\) and
\(C=\eta P^{2k}cE^{-1}V_{\rm reg}\).
Near \(O\), with \(v_2=(x_k-1)C_O\), the full arrow is
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2k-2}(x_k-P^2)E_O C_O .
\label{iv:k111:original:eq:I2Z.23}
\end{equation}
Its inverse is
\(C_O=\eta P^{2k+2}(x_k-P^2)^{-1}E_O^{-1}V_{\rm reg}\).
These are precisely \eqref{iv:k111:eq:I2P.4}--\eqref{iv:k111:eq:I2P.7};
the period square is \eqref{iv:k111:eq:I2P.9}.
The graph's resolved charts and the nonvanishing domains of
\(E,E_O\) are proved in paragraphs~\hyperref[iv:k111:part:graph]{\emph{The point/O graph and its Cartier modules}},
\hyperref[iv:k111:part:graph-periods]{\emph{Period maps on the point/O graph}} and
\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of the proof of \cref{night:P3K.111}.
On a toric cone, a graph chart requires a constant weak sign
of \(\operatorname{ord}x_k-2\operatorname{ord}P\).
The source rows and this graph row are explicit in those
proof parts.  A complete graph
attachment for the original arrays must specify its domain
and any further subdivisions.

The physical cocharacter is \((-1,0,0,0)\); its chart weights are
\begin{equation}
 N_\tau^{-1}(-1,0,0,0)^t.
\label{iv:k111:original:eq:I2Z.24}
\end{equation}
The period coefficients are functions of the fixed base,
so these arrows commute with the physical circle.
With \(J_{ts}=\det\partial(t,s)/\partial(P,R)\), the source volume is
\begin{equation}
 \Omega_0
 =\frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dp\wedge d\log X_0\wedge d\log Y_0,\qquad
 J_{ts}(0)=\frac12,\quad a_T(0)=1 .
\label{iv:k111:original:eq:I2Z.25}
\end{equation}
This is \eqref{iv:k111:eq:SI2.48}.  Positive determinant-one
ray matrices give canonical order \(2r+z-1\).
Both the unit \(2J_{ts}/a_T\) and its phase remain in this
identity.

For comparison with the common characters, the full zero map is
\[
 (X_c,Z_c)=((X_0Y_0)^{-1},Y_0),\qquad
 (L_c,T_c)=(L_0^{-5}T_0^3,L_0^{-3}T_0^2).
\]
Its inverse is
\[
 (X_0,Y_0)=((X_cZ_c)^{-1},Z_c),\qquad
 (L_0,T_0)=(L_c^{-2}T_c^3,L_c^{-3}T_c^5).
\]
These are \eqref{iv:k111:eq:parents:6}; the full translated
maps are \eqref{iv:k111:eq:end-fans:1}--\eqref{iv:k111:eq:end-fans:2}.
For the explicit 1,926-cone common input, that construction
gives 54,121 zero-end cones.  The equations above identify
its characters and raw support with the original zero-parent input.

\paragraph{The parent over \(p=1\).}
Put \(v=p-1\), \(X_1=Z^{-1}\), \(Y_1=V_{\rm reg}/Z\),
\(K=hB\), \(J=h\), \(L_1=J^{-1}\), \(T_1=K\).
The inverse characters are \(Z=X_1^{-1},V_{\rm reg}=Y_1/X_1\).
The complete periods, with their reciprocal inverses, are
\[
 L_1=(P^3pX_1,PpY_1),\qquad
 T_1=(p^{-1}X_1,P^{12}v^{12}c_{12}Y_1).
\]
These are \eqref{iv:k111:eq:SI2.46}, with exactly the
\(c_{12}\) of \eqref{iv:k111:original:eq:I2Z.1}.
For \((r,z)=(\operatorname{ord}P,\operatorname{ord}v)\),
the lattice and its cell are
\[
 M_1=\begin{pmatrix}3r&0\\r&12r+12z\end{pmatrix},\quad
 \det M_1=36r^2+36rz,\qquad
 (0,0),(3r,r),(3r,13r+12z),(0,12r+12z).
\]
The inspection map \((x,y)\mapsto(x,-x+3y)\) has image
\(\{(u,w):u+w\in3\mathbb Z\}\) and inverse
\((u,w)\mapsto(u,(u+w)/3)\) on that image.
It sends \(M_1\) to \(\operatorname{diag}(3r,36r+36z)\).
The affine interpolant of
\(3r\binom{n_1}{2}+(36r+36z)\binom{n_2}{2}\), pulled back
by this inverse, gives the displayed cell and its two
period sides.  For \(r=0,z>0\) the same formulas give the
segment \(x=0,0\leq y\leq12z\), with period \((0,12z)\).

The upper-input construction starts with a diagonal of the
height-one parallelogram and inserts its integral points
in all incident triangles and edges.  Reconstruction must
specify that ordered seventy-two-triangle array.  The lower
rays are \(E_l=(0,l,0,1)\), \(0\leq l\leq12\).
Join \(E_0\) to the upper triangles, and each
\((E_l,E_{l+1})\) to the upper edge
\((3,13,1,0),(0,12,1,0)\).  Those twelve lower matrices have
determinant three.  Quotient representatives in
\(B^{-1}\mathbb Z^4/\mathbb Z^4\), reduced to the half-open
parallelepiped and then to primitive rays, give integral
stellar maps on each entire incident star.  Every positive
barycentric coefficient is less than one, so each changed
positive determinant decreases.  The dual primitive rays
and lattice points in their half-open parallelepiped
generate the dual semigroup by subtraction of coefficient
floors.  Their pairings with each child ray give all affine
monomial maps; localization gives the reciprocal character
map.  These are the subdivision maps in
\eqref{iv:k111:eq:common-fan:4}.

The period faces are \(x=0\to x=3r\) and
\(3y-x=0\to3y-x-36r-36z=0\).
Their shifts are \((3r,r),(0,12r+12z)\), their full \(p\)
columns are \((1,1),(-1,0)\), and their \(c_{12}\) columns
are \((0,0),(0,1)\).
For a period lattice map \(H\), the chart matrix is
\(B_t^{-1}HB_s\), with inverse \(B_s^{-1}H^{-1}B_t\).
A unit column \(u\) becomes \(B_t^{-1}u\), with inverse
\(-B_s^{-1}H^{-1}u\); their transported sum is zero.

The source and point-line maps are
\[
 x_{\rm source}=pP^3/X_1,\quad y_{\rm source}=X_1,\qquad
 v_2=\frac{\eta P^2Y_1}{X_1f_{P^2}(pP^3/X_1)},\quad
 Y_1=\eta^{-1}P^{-2}X_1f_{P^2}(pP^3/X_1)v_2.
\]
The source rows are \(3r-x,x\).  The point/O graph
generators, inverse coefficients and graph-domain inequality
are those stated above, with this value of \(x_{\rm source}\).
The physical vector is \((0,1,0,0)\), and
\[
 \Omega=-(2J_{ts}/a_T)P\,dP\wedge dv\wedge
 d\log X_1\wedge d\log Y_1.
\]
The sign follows from
\(X_0=X_1/Y_1,Y_0=X_1^{-1}\), whose logarithmic character
matrix has determinant \(-1\).  The canonical order is
\(2r+z-1\); base differentials from the scalar coefficient
wedge to zero with \(dP\wedge dv\).

The full common map and its inverse are
\[
 (X_c,Z_c)=(Y_1,X_1^{-1}),\quad
 (L_c,T_c)=(L_1^{-1}T_1^2,L_1^{-1}T_1),
\]
\[
 (X_1,Y_1)=(Z_c^{-1},X_c),\quad
 (L_1,T_1)=(L_cT_c^{-2},L_cT_c^{-1}).
\]
These are \eqref{iv:k111:eq:parents:8}.  The complete
translated coefficients are \eqref{iv:k111:eq:end-fans:4}.
The endpoint proof in paragraph~\hyperref[iv:k111:part:end-fans]{\emph{The endpoint fans}} of \cref{night:P3K.111}
uses the 1,926-cone common input and its native top edge
\(U(0,1),U(1,1)\), \(U(a,b)=(3a,a+12b,b,0)\),
to give 2,022 regular cones, with the same source functions,
period coefficients and physical cocharacter.

\paragraph{The parent over \(p=\infty\).}
Use \(P=Ru\), \(p=u^{-1}\), and
\(f_\infty=(1-u)^{12}c_{12}(Ru,R)\), so
\(f_0=u^{-12}f_\infty\).  The inverse base map is
\(R=pP,u=p^{-1}\) on the overlap.  In the characters
\(X=V_{\rm reg}/Z,Z\), the periods \(L=K^2J,T=KJ\) are
\[
 L=(R^{23}f_\infty^2X,R^3Z),\qquad
 T=(R^{11}f_\infty X,R^3uZ).
\]
Their inverse words are \(K=LT^{-1},J=T^2L^{-1}\),
and the character inverse is \(V_{\rm reg}=XZ\).
These full functions and reciprocals are
\eqref{iv:k111:eq:SI2.47} and
\eqref{iv:k111:eq:end-fans:5}--\eqref{iv:k111:eq:end-fans:6}.
For \((r,z)=(\operatorname{ord}R,\operatorname{ord}u)\),
the matrix and its cell are
\[
 M_\infty=\begin{pmatrix}23r&11r\\3r&3r+z\end{pmatrix},
 \qquad\det M_\infty=36r^2+23rz,
\]
\[
 (0,0),(-12r,0),(-23r,-3r),
 (-23r,-3r-z),(-11r,-3r-z),(0,-z).
\]
They are \eqref{iv:k111:eq:ASI2.12} and
\eqref{iv:k111:eq:ASI2.14}.
The inspection map \((x,y)\mapsto(3x,11y)\) has image
\(3\mathbb Z\oplus11\mathbb Z\) and inverse
\((a,b)\mapsto(a/3,b/11)\) on that image.  It gives
\[
 \begin{pmatrix}69r&33r\\33r&33r+11z\end{pmatrix},\qquad
 69r\binom{n_1}{2}+(33r+11z)\binom{n_2}{2}+33rn_1n_2.
\]
The affine interpolant on unit squares divided by the
negative-slope diagonal has jumps \(36r,33r,11z\),
and translation of the period label changes its gradient
by the displayed symmetric matrix.  Pullback through the
specified inverse gives the cell above.  For \(r=0,z>0\)
it is the segment \(x=0,-z\leq y\leq0\), with period
\((0,z)\).

The original infinity height-one array contains seventy-two
primitive triangles in the area-thirty-six parallelogram.
The lower rays are \(A_0=(0,0,0,1)\),
\(A_1=(0,-1,0,1)\).  Join \(A_0\) to every upper
triangle, and \(A_0,A_1\) to each of the twelve horizontal
unit edges from \((-23,-3)\) to \((-11,-3)\), and to the
edge \((-11,-3),(0,0)\).  The horizontal joins have
determinant one and the diagonal join has determinant
eleven.  The quotient and semigroup maps are the maps
specified for the one parent, in this same original
four-character lattice.  Reconstruction must recover the
upper array and the ordered eighteen stellar insertions
required to give 149 regular four-cones.

The complete period sides are
\[
 \begin{array}{c|c|c}
 L&x+23r=0&x=0\\
 T&y+3r+z=0&y=0\\
 LT^{-1}&3x-11y+36r=0&3x-11y-11z=0.
 \end{array}
\]
Their shifts are \((23r,3r),(11r,3r+z),(12r,-z)\),
and their full \(f_\infty\) columns are
\((2,0),(1,0),(1,0)\).  The chart matrices and unit
columns have the explicit inverses given for the one parent.
The source and marked-line maps are
\[
 x_{\rm source}=R^3u^2Z,\quad y_{\rm source}=Z^{-1},
 \qquad
 v_2=\frac{\eta(Ru)^2XZ}{f_{(Ru)^2}(R^3u^2Z)},
\]
\[
 X=\eta^{-1}(Ru)^{-2}Z^{-1}f_{(Ru)^2}(R^3u^2Z)v_2.
\]
Their source rows are \(y+3r+2z,-y\), with sum
\(3r+2z\).  The graph has ideal
\((R^3u^2Z,(Ru)^2)\), with the point/O generators and
full theta units of \eqref{iv:k111:eq:I2P.5} and
\eqref{iv:k111:eq:I2P.7}; its precise exterior and lower
domains are in paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of \cref{night:P3K.111}.
The physical vector is \((1,0,0,0)\).
Since \(P\,dP\wedge dp=-R\,dR\wedge du\), the volume is
\[
 \Omega=(2J_{ts}/a_T)R\,dR\wedge du\wedge
 d\log X\wedge d\log Z,
\]
with canonical order \(2r+z-1\).  The complete units and
their phases agree under the displayed base substitution.

The common characters are exactly \((X_c,Z_c)=(X,Z)\),
with \((P,p)=(Ru,u^{-1})\) and \(f_0=u^{-12}f_\infty\).
For the 1,926-cone common input, the quotient construction
of paragraph~\hyperref[iv:k111:part:end-fans]{\emph{The endpoint fans}} has 120 stellar
insertions and 2,381 regular infinity cones.  Its
input and character map give the endpoint used
by \cref{night:P3K.111}.

\subsection{The common array and its endpoint lifts}

This portion of \cref{iv:open:K111:original_auxiliary_arrays}
concerns the common refinement of the three specified
seventy-two-triangle upper arrays, with the prescribed
136,442 regular cones, and the full endpoint lifts of that
ordered common array.  The common and endpoint arrays
must carry their original parent indices and period words.
The following maps specify the required comparison with
the marked source.  The complete construction used in
\cref{night:P3K.111}, proof paragraphs~\hyperref[iv:k111:part:common-fan]{\emph{The common fan}}
and~\hyperref[iv:k111:part:end-fans]{\emph{The endpoint fans}}, begins with the three
convex cells and gives a specified 1,926-cone common
array.  Its exact relation to the specified original data is through
the character, period and raw-support maps below.

\paragraph{Common characters and parent maps.}
\phantomsection\label{iv:k111:original:part:common}
Use \((X_c,Z_c,P)=(V_{\rm reg}/Z,Z,P)\), with \(p\) and
\(f_0=(p-1)^{12}c_{12}\) on the punctured exceptional
parameter curve.  The full periods are
\[
 L_c:(X_c,Z_c,P)\mapsto
 (P^{23}p^{-1}f_0^2X_c,P^3p^3Z_c,P),
\]
\begin{equation}
 T_c:(X_c,Z_c,P)\mapsto
 (P^{11}p^{-1}f_0X_c,P^3p^2Z_c,P).
\label{iv:k111:original:eq:I2F.1}
\end{equation}
For \((i,j)\in\mathbb Z^2\), the word \(L_c^iT_c^j\)
shifts a valuation ray \((a,b,h)\) by
\(((23i+11j)h,(3i+3j)h,0)\), with full unit columns
\begin{equation}
 u_p(i,j)=(-i-j,3i+2j,0)^t,\qquad
 u_f(i,j)=(2i+j,0,0)^t.
\label{iv:k111:original:eq:I2F.2}
\end{equation}
The inverse uses the opposite word and reciprocal
coefficients.  The maps fix all base functions, so their
compositions retain these full coefficients.
They are \eqref{iv:k111:eq:common-fan:1} and the word
formulas in paragraph~\hyperref[iv:k111:part:parents]{\emph{The period parents and their character maps}} of the proof of \cref{night:P3K.111}.

The zero character map is
\((X_c,Z_c)=((X_0Y_0)^{-1},Y_0)\), with inverse
\((X_0,Y_0)=((X_cZ_c)^{-1},Z_c)\); the one map is
\((X_c,Z_c)=(Y_1,X_1^{-1})\), with inverse
\((X_1,Y_1)=(Z_c^{-1},X_c)\).
Their full period-word maps and inverses are
\eqref{iv:k111:eq:parents:6} and
\eqref{iv:k111:eq:parents:8}.
At infinity \((X_c,Z_c)=(X,Z)\),
\(R=pP,u=p^{-1},f_\infty=p^{-12}f_0\), with inverse
\(P=Ru,p=u^{-1},f_0=u^{-12}f_\infty\).
The common period matrix is
\begin{equation}
                   M=\begin{pmatrix}23&11\\3&3\end{pmatrix}.
\label{iv:k111:original:eq:I2F.3}
\end{equation}
Its height-one cell is
\(H=((0,0),(-12,0),(-23,-3),(-11,-3))\).
The literal zero and one cell images are
\eqref{iv:k111:eq:common-fan:2}; each has area thirty-six.

To reconstruct the specified triangular overlay, retain
each original ordered triangle in each of the three
upper arrays.  The two coordinates of \(M^{-1}(x,y)\)
give finite translate bounds by vertex extrema and
integer ceilings and floors.  Clip each translated
triangle successively against the other parent triangles.
For a half-plane functional \(l\), the edge-intersection
parameter is \(l(s)/(l(s)-l(t))\).
Insert every intersection vertex and every period image
into all incident edges.  The two boundary maps are
\[
 (a,b,h)\mapsto(a+11h,b+3h,h)
 \quad\text{from }b+3h=0\text{ to }b=0,
\]
\begin{equation}
 (a,b,h)\mapsto(a+12h,b,h)
 \quad\hbox{from }3a-11b+36h=0
                  \hbox{ to }3a-11b=0.
\label{iv:k111:original:eq:I2F.4}
\end{equation}
They are \(T_c\) and \(L_cT_c^{-1}\), with all unit
columns in \eqref{iv:k111:original:eq:I2F.2}.
Each polygon is triangulated by positive-area ears
containing no other polygon vertex; denominator clearing
and division by the greatest common divisor gives
primitive integer rays.  On a singular cone, integral
quotient representatives in its half-open parallelepiped
give stellar rays.  Insert the whole incident star and
all period copies; the positive barycentric coefficients
give the parent/child determinant comparisons.

For an ordered child matrix \(B\), the chart is
\begin{equation}
                      (X_c,Z_c,P)=\theta^B.
\label{iv:k111:original:eq:I2F.5}
\end{equation}
Express the original zero or one parent matrix \(B_k\)
in these common characters, after the displayed integral
character change and its period translation.
The required affine parent map is
\begin{equation}
 \theta_{k,\alpha}=
 p^{-(B_k^{-1}u_p)_\alpha}
 f_0^{-(B_k^{-1}u_f)_\alpha}
 \prod_\beta\theta_\beta^{(B_k^{-1}B)_{\alpha\beta}}.
\label{iv:k111:original:eq:I2F.6}
\end{equation}
Its dense-torus inverse is
\[
 \theta_\beta=
 p^{(B^{-1}u_p)_\beta}f_0^{(B^{-1}u_f)_\beta}
 \prod_\alpha\theta_{k,\alpha}^{(B^{-1}B_k)_{\beta\alpha}}.
\]
The reconstructed parent assignment must exhibit
\(B_k^{-1}B\) with nonnegative integral entries.
For the infinity parent, with its matrix \(B_i\) in
\((X,Z,R)\), the full base substitution gives
\begin{equation}
 \theta_{\infty,\alpha}=
 p^{(B_i^{-1}(0,0,1)^t)_\alpha}
 \prod_\beta\theta_\beta^{(B_i^{-1}B)_{\alpha\beta}}.
\label{iv:k111:original:eq:I2F.7}
\end{equation}
The inverse is
\[
 \theta_\beta=p^{-(B^{-1}(0,0,1)^t)_\beta}
 \prod_\alpha\theta_{\infty,\alpha}^{(B^{-1}B_i)_{\beta\alpha}}.
\]
These formulas preserve every character and its full unit.
Their common-face localizations give the reciprocal
overlap maps.  The identity-character semigroup map
and proper-support argument for the specified 1,926-cone
construction are \eqref{iv:k111:eq:common-fan:4}; its
owner records refer to the convex-cell input.  The
original triangle indices in this reconstruction remain
required data.

The source and point-line formulas are
\begin{equation}
 Z_1=pP^3Z_c,\qquad W_1=Z_c^{-1},\qquad
 Z_1W_1=Q=pP^3.
\label{iv:k111:original:eq:I2F.8}
\end{equation}
\begin{equation}
 v_2=\frac{\eta P^2X_cZ_c}{f_{P^2}(pP^3Z_c)}.
\label{iv:k111:original:eq:I2F.9}
\end{equation}
Their inverse point coefficient is
\(X_c=\eta^{-1}P^{-2}Z_c^{-1}f_{P^2}(pP^3Z_c)v_2\).
The source rows are \(b+3h,-b\), and
\(\eta=a_T\Theta'_Q(1)\Theta_Q(P^2)/\Theta_Q(P)^2\),
\(\eta(0)=-1\).  These are the full maps of
\eqref{iv:k111:eq:exterior-modules:1}; the graph modules
are \eqref{iv:k111:eq:I2P.5} and \eqref{iv:k111:eq:I2P.7}.
The physical vector is \((1,0,0)\), with chart weights
\(B^{-1}(1,0,0)^t\).  The volume is
\begin{equation}
 \Omega=-\frac{2J_{ts}}{a_T}\,
 P\,dP\wedge dp\wedge d\log X_c\wedge d\log Z_c.
\label{iv:k111:original:eq:I2F.10}
\end{equation}
The sign is the determinant \(-1\) of the zero-to-common
character map.  Substitution of
\eqref{iv:k111:original:eq:I2F.5} gives canonical order
\(2h-1\), with the entire \(2J_{ts}/a_T\) coefficient.

\paragraph{The relative zero lift and its point coefficient.}
\phantomsection\label{iv:k111:original:part:zero-lift}
The original zero lift refines the specified 420-cone
zero parent by the 136,442-cone common input.
Use \((X_0,Y_0,P,p)=(V_{\rm reg}^{-1},Z,P,R/P)\),
\(Q=P^3p\), and all the full units of
\eqref{iv:k111:original:eq:I2Z.1}--\eqref{iv:k111:original:eq:I2Z.2}.
The zero periods are
\begin{equation}
 L_0:(X_0,Y_0)\mapsto(P^{10}p f_0X_0,P^3Y_0),\qquad
 T_0:(X_0,Y_0)\mapsto(P^8p f_0X_0,P^6pY_0).
\label{iv:k111:original:eq:I2ZC.1}
\end{equation}
They fix \(P,p\), and their inverses divide by the displayed
coefficients.  The word \((i,j)\in\mathbb Z^2\) has full
native-to-common map
\begin{equation}
 \begin{aligned}
 X_c&=P^{23i+11j}p^{-i-j}f_0^{2i+j}X_0^{-1}Y_0^{-1},\\
 Z_c&=P^{3i+3j}p^{3i+2j}Y_0.
 \end{aligned} 
\label{iv:k111:original:eq:I2ZC.2}
\end{equation}
Its four-character matrix in the coordinate orders
\((X_0,Y_0,P,p)\) and \((X_c,Z_c,P,p)\) is
\begin{equation}
 F_{i,j}=\begin{pmatrix}
 -1&-1&23i+11j&-i-j\\
 0&1&3i+3j&3i+2j\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix},\qquad\det F_{i,j}=-1,
\label{iv:k111:original:eq:I2ZC.3}
\end{equation}
The additional full \(f_0\)-column is
\((2i+j,0,0,0)^t\).  On the generic exceptional parameter
locus \(\operatorname{ord}p=\operatorname{ord}f_0=0\), put
\(h=\operatorname{ord}P\).  The native-to-common ray map is
\[
 (x_0,y_0,h)\longmapsto
 (-x_0-y_0+(23i+11j)h,\ y_0+(3i+3j)h,\ h).
\]
The inverse lifts a common ray \((x,y,h)\) to the native ray
\begin{equation}
 (-x-y+(26i+14j)h,\ y-(3i+3j)h,\ h).
\label{iv:k111:original:eq:I2ZC.4}
\end{equation}
Write \(A=23i+11j\), \(B=3i+3j\), \(u=2i+j\).
The complete inverse is
\[
 X_0=\frac{P^{A+B}p^{2i+j}f_0^u}{X_cZ_c},\qquad
 Y_0=P^{-B}p^{-(3i+2j)}Z_c.
\]
This is \eqref{iv:k111:eq:end-fans:2}; it is the literal
inverse of \eqref{iv:k111:original:eq:I2ZC.2}.
Both Laurent arrows act on the common torus of the stated
zero-end charts.  They fix \(P,p\), so every full coefficient
is evaluated at the same recovered base point.  Put
\[
 \alpha=P^Ap^{-i-j}f_0^u,\qquad
 \beta=P^Bp^{3i+2j},\qquad
 \alpha\beta=P^{A+B}p^{2i+j}f_0^u.
\]
The full inverse exponent matrix and its unit column are
\[
 G_{i,j}=
 \begin{pmatrix}
 -1&-1&A+B&2i+j\\
 0&1&-B&-(3i+2j)\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix}=F_{i,j}^{-1},\qquad
 v=(u,0,0,0)^t,\qquad -G_{i,j}v=v.
\]
Thus the inverse retains the transported \(f_0^u\) coefficient.
The two coordinate compositions, with \(P,p\) fixed, are
\[
 \left(
 \frac{\alpha\beta}
 {[\alpha/(X_0Y_0)](\beta Y_0)},\
 \beta^{-1}(\beta Y_0)\right)=(X_0,Y_0),
\]
\[
 \left(
 \frac{\alpha}
 {[\alpha\beta/(X_cZ_c)](\beta^{-1}Z_c)},\
 \beta(\beta^{-1}Z_c)\right)=(X_c,Z_c).
\]
They give \(G_{i,j}F_{i,j}=F_{i,j}G_{i,j}=I_4\).
The corresponding unit columns cancel as
\(G_{i,j}v-G_{i,j}v=0\) and
\(F_{i,j}(-G_{i,j}v)+v=0\).
On the generic ray lattices the two matrices are
\[
 F_g=\begin{pmatrix}-1&-1&A\\0&1&B\\0&0&1\end{pmatrix},
 \qquad
 G_g=\begin{pmatrix}-1&-1&A+B\\0&1&-B\\0&0&1\end{pmatrix}.
\]
Their compositions are explicitly
\[
 \begin{aligned}
 G_gF_g(x_0,y_0,h)
  &=(x_0+y_0-Ah-y_0-Bh+(A+B)h,\ y_0+Bh-Bh,\ h)\\
  &=(x_0,y_0,h),\\
 F_gG_g(x,y,h)
  &=(x+y-(A+B)h-y+Bh+Ah,\ y-Bh+Bh,\ h)\\
  &=(x,y,h).
 \end{aligned}
\]
In particular, \(A+B=26i+14j\) identifies
\eqref{iv:k111:original:eq:I2ZC.4} as this inverse common-to-native
lift.  These are the coordinate and valuation applications of
\eqref{iv:k111:eq:end-fans:1}--\eqref{iv:k111:eq:end-fans:2};
the following pulled-back common cones use \(G_g\).
The forward matrix sends the physical vector \((-1,0,0,0)\)
to \((1,0,0,0)\).

For native band \(k\in\{1,2\}\), put
\[
 b=P^2,\quad x_n=Q^kY_0,\quad x_c=QZ_c,\quad
 D=P^{26i+14j}p^{2i+j}f_0^{2i+j}.
\]
The two genuine meromorphic point-frame coefficients are
\[
 v_{2,n}=\frac{\eta P^{2k}}{X_0f_b(x_n)},\qquad
 v_{2,c}=\frac{\eta P^2X_cZ_c}{f_b(x_c)},\qquad
 f_b(x)=\frac{\Theta_Q(x/b)}{\Theta_Q(x)}.
\]
Since \(X_cZ_c=D/X_0\), their exact comparison is
\begin{equation}
 v_{2,c}=\Gamma_{i,j,k}v_{2,n},\qquad
 \Gamma_{i,j,k}=P^{2(1-k)}D\frac{f_b(x_n)}{f_b(x_c)}.
 \label{iv:k111:original:eq:point-coefficient}
\end{equation}
The inverse on the common overlap is
\[
 v_{2,n}=P^{2(k-1)}D^{-1}
 \frac{f_b(x_c)}{f_b(x_n)}v_{2,c},
 \qquad Y_0=P^{-B}p^{-(3i+2j)}Z_c.
\]
This is the substitution of
\eqref{iv:k111:eq:I2P.4} and
\eqref{iv:k111:eq:exterior-modules:1}, with the full
period square \eqref{iv:k111:eq:I2P.9}.
It includes both source bands and every integer word.

Here is its coefficient on the point and zero Cartier
modules, including the loci where the theta expression
has a zero or pole.  On each source graph use
\(x=b a\) or \(b=x c\), with point generators
\(e_a=(a-1)^{-1}\), \(e_c=(c-1)^{-1}\), and at \(O\)
use \(e_O=x-1\).  Distinguish the native and common
copies by subscripts \(n,c\), and put
\(S=P^{2(1-k)}D\).  The full product identities
\eqref{iv:k111:eq:I2P.3} and
\eqref{iv:k111:eq:graph:6} give
\[
 f_b(x)=-(a-1)E=(c-1)c^{-1}E,
 \qquad f_b(x)=\frac{x-b}{b(x-1)}E_O.
\]
Consequently the regular-frame coefficients are
\begin{equation}
 \begin{aligned}
 A_c&=S(E_n/E_c)A_n,\\
 C_c&=S(c_c/c_n)(E_n/E_c)C_n,\\
 C_{O,c}&=S\frac{x_n-b}{x_c-b}
                 (E_{O,n}/E_{O,c})C_{O,n}.
 \end{aligned}
 \label{iv:k111:original:eq:point-cartier}
\end{equation}
Each inverse divides by the displayed coefficient at
the recovered native source point.  The point-chart
transition \(C=-cA\) verifies the first two rows on
their overlap.  For any mixed choice of the three
generators, the coefficient is
\(\Gamma_{i,j,k}e_n/e_c\), with inverse
\(\Gamma_{i,j,k}^{-1}e_c/e_n\).
These identities cancel the theta zero at the point
and pole at \(O\) in the specified Cartier generators.
The full \(E\) products and their reciprocals are units
on the node domains of paragraph~\hyperref[iv:k111:part:graph]{\emph{The point/O graph and its Cartier modules}} of \cref{night:P3K.111}.
On the \(O\) annulus \(1/2<|x|<2\), \(|b|<1/4\),
the two \(x-b\) factors and the \(E_O\) products are units.
The two resolutions of the \(c\)-chart are exactly
\eqref{iv:k111:eq:I2P.1}; its \(c^{-1}\) factor has
the Cartier type in \eqref{iv:k111:eq:I2P.5}.

The base-divisor factors in these identities also remain
explicit.  The full function is
\[
 S=P^{26i+14j+2-2k}p^{2i+j}
       (p-1)^{12(2i+j)}c_{12}^{2i+j}.
\]
At zero its order on a ray with base orders \((r,z)\)
is \((26i+14j+2-2k)r+(2i+j)z\).
At one the additional \(v=p-1\) order is
\(12(2i+j)\operatorname{ord}v\).
At infinity the same function is
\(R^{26i+14j+2-2k}u^{j+2-2k}f_\infty^{2i+j}\).
Thus the three rows of
\eqref{iv:k111:original:eq:point-cartier} have precisely
the order of \(S\), that order plus
\(\operatorname{ord}c_c-\operatorname{ord}c_n\), and that
order plus \(\operatorname{ord}(x_n-b)-\operatorname{ord}(x_c-b)\),
respectively.  To extend these coefficient identities on
the full original arrays, reconstruct the localized
source and target charts and the Cartier divisors with
these orders.  The graph-chart row is
\(\operatorname{ord}x-2\operatorname{ord}P\).
The graph extensions on the exterior and the
twelve lower-source stars are the explicit maps in
paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of the proof of \cref{night:P3K.111}.

For the relative fan, replace each upper three-face by
its pulled-back common cones and join them to the same
lower ray; replace each upper two-face by its common
edge subdivision and retain its two lower rays.  Parents
with upper dimension at most one keep their rays.
The original refinement records must give every parent
matrix \(N_0\), child matrix \(N\), and full map
\begin{equation}
 z_{0,a}=\prod_b z_b^{(N_0^{-1}N)_{ab}}.
\label{iv:k111:original:eq:I2ZC.5}
\end{equation}
The inverse on the common-face localization is
\(N^{-1}N_0\).  Coordinates carrying negative exponents
must be precisely the coordinates inverted on that
localization.  The regular-cone slice volume is
\begin{equation}
 \frac1{6\prod_a(v_{a,P}+v_{a,p})}.
\label{iv:k111:original:eq:I2ZC.6}
\end{equation}

Use \(H_L,H_T\) equal to the full matrices in
\eqref{iv:k111:original:eq:I2Z.16}.
The paired chart maps and the source bands are
\begin{equation}
 z'_\alpha=
 f_0^{[N_t^{-1}(a+b,0,0,0)^t]_\alpha}
 \prod_\beta z_\beta^{[N_t^{-1}H_L^aH_T^bN_s]_{\alpha\beta}}.
\label{iv:k111:original:eq:I2ZC.7}
\end{equation}
\begin{equation}
 x_k=Q^kY_0,\qquad y_k=Q^{1-k}Y_0^{-1},\qquad x_ky_k=P^3p.
\label{iv:k111:original:eq:I2ZC.8}
\end{equation}
The period inverse is
\(N_s^{-1}H_T^{-b}H_L^{-a}N_t\), with unit column
\(N_s^{-1}(-a-b,0,0,0)^t\); the transported unit
columns cancel.  The band rows are
\(y+3kr+kz,-y+3(1-k)r+(1-k)z\), with sum \(3r+z\).
The point/O arrows in these charts are
\[
 V_{\rm reg}=-\eta^{-1}P^{-2k}EA
 =\eta^{-1}P^{-2k}c^{-1}EC,\qquad C=-cA,
\]
\begin{equation}
 V_{\rm reg}=\eta^{-1}P^{-2k-2}(x_k-P^2)E_OC_O.
\label{iv:k111:original:eq:I2ZC.9}
\end{equation}
Their reciprocal coefficients are
\eqref{iv:k111:eq:I2P.5} and \eqref{iv:k111:eq:I2P.7};
their transported genuine coefficient is
\eqref{iv:k111:original:eq:point-coefficient}.
The volume is
\begin{equation}
 \Omega_0=
 \frac{2J_{ts}}{a_T}P\,dP\wedge dp\wedge
 d\log X_0\wedge d\log Y_0.
\label{iv:k111:original:eq:I2ZC.10}
\end{equation}
It gives canonical order \(2r+z-1\) and physical
weights \(N^{-1}(-1,0,0,0)^t\).
Derivatives of the full base units wedge to zero with
the two base differentials; their multiplicative
coefficients remain in the displayed module maps.

\paragraph{The infinity and one endpoint lifts.}
\phantomsection\label{iv:k111:original:part:other-lifts}
At infinity the full base map is
\begin{equation}
 (X_c,Z_c,P,p)=(X,Z,Ru,u^{-1}),\qquad
 f_0=u^{-12}f_\infty.
\label{iv:k111:original:eq:I2L.1}
\end{equation}
Its inverse is \(R=pP,u=p^{-1}\), with \(X,Z\) fixed.
Join \(A_0=(0,0,0,1)\) to each common upper cone.
At one the native upper ray and full character map are
\begin{equation}
 \bigl(-b+(3i+3j)h,\ a-(23i+11j)h,\ h\bigr)
\label{iv:k111:original:eq:I2L.2}
\end{equation}
\begin{equation}
 \begin{pmatrix}\log X_c\\\log Z_c\\\log P\\\log v\end{pmatrix}
 =
 \begin{pmatrix}
 0&1&23i+11j&12(2i+j)\\
 -1&0&3i+3j&0\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix}
 \begin{pmatrix}\log X_1\\\log Y_1\\\log P\\\log v\end{pmatrix}
 +u_p\log p+u_1\log c_{12},
\label{iv:k111:original:eq:I2L.3}
\end{equation}
Here \(u_p=(-i-j,3i+2j,0,0)^t\) and
\(u_1=(2i+j,0,0,0)^t\).  The logarithmic display
denotes the integer monomial and full unit product.
Its literal inverse is
\[
 X_1=P^{3i+3j}p^{3i+2j}/Z_c,\qquad
 Y_1=P^{-(23i+11j)}v^{-12(2i+j)}p^{i+j}
          c_{12}^{-(2i+j)}X_c.
\]
These are the inverse maps of
\eqref{iv:k111:eq:end-fans:4}; shared-owner word
differences give the full common periods above.

At infinity join \(A_0,A_1=(0,-1,0,1)\) to every
common boundary interval on \(y+3h=0\) and
\(3x-11y=0\).  Their determinants are one and eleven,
respectively.  At one join every upper interval on
\(3y-x-36h=0\) to \(E_l=(0,l,0,1)\) and
\(E_{l+1}\), for \(0\leq l<12\); these determinants
are three.  The original ordered quotient subdivisions
insert primitive integral parallelepiped rays into
every incident lower cone.  For each chosen ray,
the positive barycentric coefficients give each child
determinant.  Retain the infinity inequalities
\(y<-3h\) or \(3x-11y>0\), and the one inequality
\(3y-x>36h\), which place new lower rays outside
the upper stars.  The exact slice-volume formula is
\begin{equation}
 \operatorname{vol}(B)
 =\frac{\det B}{6\prod_{v\text{ a ray of }B}(v_h+v_t)}.
\label{iv:k111:original:eq:I2L.4}
\end{equation}
Its parentwise sums and full incidence arrays remain
required data for the specified original lifts.

For every primitive dual-semigroup generator \(m\),
the raw-parent pullback is \(\theta^{mB}\).
The primitive dual rays and their integral
half-open-parallelepiped points generate this semigroup
by subtraction of coefficient floors.  Equal character
sums preserve its binomial relations.  Localization
in the original characters gives the inverse.
These are the same raw-support maps as
\eqref{iv:k111:eq:common-fan:4}; their full original
parent assignments are required reconstruction data.
An affine comparison with either refinement requires
its cone-containment and localized character
matrices, with all full unit columns.

The endpoint period faces are
\[
 L:\ x+23h=0\longrightarrow x=0,\qquad
 T:\ y+3h+t=0\longrightarrow y=0,
\]
\begin{equation}
 L/T:\ 3x-11y+36h=0\longrightarrow3x-11y-11t=0.
\label{iv:k111:original:eq:I2L.5}
\end{equation}
\begin{equation}
 L:\ x=0\longrightarrow x-3h=0,\qquad
 T:\ 3y-x=0\longrightarrow3y-x-36h-36t=0.
\label{iv:k111:original:eq:I2L.6}
\end{equation}
At infinity the full unit for \(L^iT^j\) is
\(f_\infty^{2i+j}\) in \(X\).  At one its full
unit columns are \((i-j,i,0,0)^t\) for \(p\) and
\((0,j,0,0)^t\) for \(c_{12}\).
For source and target matrices \(B_s,B_t\) and
lattice period \(N\), the chart matrix and inverse are
\(E=B_t^{-1}NB_s\), \(E^{-1}=B_s^{-1}N^{-1}B_t\).
A unit column \(u\) gives \(B_t^{-1}u\) and
\(-B_s^{-1}N^{-1}u\), whose transported sum is zero.
The reconstructed facet pairings must identify each
vanishing face coordinate with its target coordinate;
all negative exponents then occur in the specified
localized coordinates.

The source coordinates at infinity are
\((R^3u^2Z,Z^{-1})\), with rows \(y+3h+2t,-y\);
at one they are \((pP^3/X_1,X_1)\), with rows
\(3h-x,x\).  The complete point-line maps are
\begin{equation}
 v_2=\frac{\eta P^2XZ}{f_{P^2}(R^3u^2Z)}
 \quad\hbox{and}\quad
 v_2=\frac{\eta P^2Y_1}{X_1 f_{P^2}(pP^3/X_1)}.
\label{iv:k111:original:eq:I2L.7}
\end{equation}
Their reciprocals solve respectively for \(X\) and
\(Y_1\), as displayed in the raw-parent data.
The full \(\eta\), point/O generators and graph
domains are \eqref{iv:k111:eq:I2P.3}--\eqref{iv:k111:eq:I2P.9}
and paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of \cref{night:P3K.111}.
The physical vectors are \((1,0,0,0)\) at infinity
and \((0,1,0,0)\) at one; the chart weights are
\(B^{-1}\delta\).
The source volume and its two substitutions are
\begin{equation}
 \Omega=\frac{2J_{ts}}{a_T}\,
 dP\wedge dR\wedge d\log Z\wedge d\log V_{2T}.
\label{iv:k111:original:eq:I2L.8}
\end{equation}
\begin{equation}
 \Omega=+\frac{2J_{ts}}{a_T}R\,
 dR\wedge du\wedge d\log X\wedge d\log Z.
\label{iv:k111:original:eq:I2L.9}
\end{equation}
\begin{equation}
 \Omega=-\frac{2J_{ts}}{a_T}P\,
 dP\wedge dv\wedge d\log X_1\wedge d\log Y_1.
\label{iv:k111:original:eq:I2L.10}
\end{equation}
At infinity \(X=V_{2,T}\),
\(dP\wedge dR=-R\,dR\wedge du\), and the
logarithmic character swap has determinant \(-1\).
At one \(R=(1+v)P\), \(Z=X_1^{-1}\),
\(V_{2,T}=Y_1\); the base Jacobian is \(P\) and
the logarithmic character determinant is \(-1\).
Both canonical orders are \(2h+t-1\), with the
complete nonzero \(2J_{ts}/a_T\) coefficient.

For the explicit 1,926-cone input, the full output
arrays and period maps used by \cref{night:P3K.111}
are the 2,381-cone infinity and 2,022-cone one
constructions of paragraph~\hyperref[iv:k111:part:end-fans]{\emph{The endpoint fans}}.
Their input-owner, ray-lift, unit-column and source
maps are exactly the formulas above.

\subsection{Normal data for the generic fixed curves}
\phantomsection\label{iv:k111:original:part:curve-normals}

For the specified original common and endpoint arrays,
reconstruct each generic physical fixed curve's complete
period orbit, its three endpoint owners and its normal
coefficient maps.  The data below retain the full
source units, point line and original determinant.
The construction of \cref{night:P3K.111},
proof paragraph~\hyperref[iv:k111:part:compact-euler]{\emph{Compact fixed components and localization}}, computes
these maps on its explicitly given common and endpoint
arrays.

Let \(N\) be an ordered regular common three-cone,
with physical weights \(w=N^{-1}(1,0,0)^t\).
The curve data concern the cones with all three
\(w_i\ne0\).  Their normal face is the entire cone.
The required component record identifies that face
through the full internal and period maps and gives
its unique endpoint-disc owner, with transverse base
multiplicity one.  A nonzero period cannot stabilize
an entire common cone: a permutation of its finite
ray set has a finite power fixing each ray, while
the period shift of a ray of positive height is
that height times \((23i+11j,3i+3j)\).
Its vanishing implies \(i=j=0\).

On the parameter sphere the three disc coordinates
are \(p,v=p-1,u=p^{-1}\).
Let \(B_e\) be the endpoint matrix, \(F_e\) its
three-row character map to the common chart, and
\(l_e\) its transverse ray.  The full normal matrix is
\begin{equation}
                         E_e=N^{-1}F_eB_e.
\label{iv:k111:original:eq:I2CV.1}
\end{equation}
Its three generic columns give the permutation of
the common normal coordinates; write \(c_e\) for
the transverse column.  The derivative relation is
\(E_e w_e=w\), with zero physical weight on the
base column.  These are the coefficient maps in
\eqref{iv:k111:eq:compact-euler:4}--\eqref{iv:k111:eq:compact-euler:6}.
The original owner array must include
each of these matrices and permutations.

\paragraph{Full endpoint coefficients.}
For each zero-end owner word \((i,j)\), the full
character matrix and additional unit are
\begin{equation}
 F_0=\begin{pmatrix}
 -1&-1&23i+11j&-i-j\\
 0&1&3i+3j&3i+2j\\
 0&0&1&0
 \end{pmatrix},
\label{iv:k111:original:eq:I2CV.2}
\end{equation}
\begin{equation}
 f_0=(p-1)^{12}\lambda_0c_q\eta^6/(u_s^{12}u_t^3),\qquad
 \eta=a_T\Theta'_Q(1)\Theta_Q(P^2)/\Theta_Q(P)^2.
\label{iv:k111:original:eq:I2CV.3}
\end{equation}
The additional first-character power is
\(f_0^{2i+j}\).  The four-character inverse is the
explicit inverse of
\eqref{iv:k111:original:eq:I2ZC.2}--\eqref{iv:k111:original:eq:I2ZC.3},
including its transported \(f_0\) power.  Both
native source bands remain in that comparison.
At one the matrix and its four-character inverse are
\begin{equation}
 F_1=\begin{pmatrix}
 0&1&23i+11j&12(2i+j)\\
 -1&0&3i+3j&0\\
 0&0&1&0
 \end{pmatrix}.
\label{iv:k111:original:eq:I2CV.4}
\end{equation}
\begin{equation}
 \begin{pmatrix}
 0&-1&3i+3j&0\\
 1&0&-23i-11j&-12(2i+j)\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix},
\label{iv:k111:original:eq:I2CV.5}
\end{equation}
Here \(f_0=v^{12}c_{12}\), with the full unit
\(c_{12}\) of \eqref{iv:k111:original:eq:I2Z.1}.
The forward unit vectors are
\((-i-j,3i+2j,0)^t\) for \(p\) and
\((2i+j,0,0)^t\) for \(c_{12}\); the inverse vectors
are \((3i+2j,i+j,0,0)^t\) and
\((0,-2i-j,0,0)^t\).
Multiplication of the displayed matrices and
transported columns gives the identity and zero,
respectively.  At infinity the full map is
\begin{equation}
 (X_c,Z_c,P)=(X_\infty,Z_\infty,Ru),\qquad
 F_\infty=\begin{pmatrix}1&0&0&0\\0&1&0&0\\0&0&1&1\end{pmatrix}.
\label{iv:k111:original:eq:I2CV.6}
\end{equation}
Its inverse is \(R=pP,u=p^{-1}\), with the
source characters fixed.  The extra \(u\) in
\(P=Ru\) remains in every transverse normal order.

For either source band \(k\in\{1,2\}\), the
genuine point-line formula and its full comparison
with common band one are
\begin{equation}
 v_2=\eta P^{2k}V_{\rm reg}/f_{P^2}(Q^kZ).
\label{iv:k111:original:eq:I2CV.7}
\end{equation}
\begin{equation}
 P^{26i+14j+2-2k}p^{2i+j}f_0^{2i+j}
 \frac{f_{P^2}(Q^kZ_{\rm native})}{f_{P^2}(QZ_{\rm common})}.
\label{iv:k111:original:eq:I2CV.8}
\end{equation}
Its reciprocal is evaluated at the recovered
native source point.  With this same native band \(k\),
\(Z_{\rm native}=Y_0\), \(Z_{\rm common}=Z_c\),
this is exactly
\eqref{iv:k111:original:eq:point-coefficient}.
The point/O local module maps and all base-divisor
orders are \eqref{iv:k111:original:eq:point-cartier}
and its adjoining calculation, with the full
\(E,E_O\) units of \eqref{iv:k111:eq:I2P.3} and
\eqref{iv:k111:eq:graph:6}.
Thus the full theta ratio, both bands,
selected-height units and extra \(P^{-2}\) at \(O\)
remain in the original curve data.
The original arrays must carry the
corresponding localized graph charts and Cartier
orders; the exterior and lower extensions
are in paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of \cref{night:P3K.111}.

\paragraph{Normal degrees and determinant.}
The direction of the normal coefficient map is
endpoint to common.  Consequently its line degrees are
\begin{equation}
                              d_i=-\sum_{e=0,1,\infty}c_{e,i}.
\label{iv:k111:original:eq:I2CV.9}
\end{equation}
Indeed a coefficient transition
\(\theta_i=t_e^{c_{e,i}}U_{e,i}z_{e,i}\)
has reciprocal frame transition.  Each complete
unit \(U_{e,i}\) extends nonvanishingly on its disc,
so its based logarithm has degree zero.  The full
unit is part of the clutch map.

Let \(h_i\) be the common primitive heights and
\(r_e\) the native height of \(l_e\).
The third row of \(F_el_e\) is \(r_e\) at zero
and one, and \(r_\infty+1\) at infinity, because
the transverse base multiplicity is one and
\(P=Ru\).  Multiplying the transverse column
of \eqref{iv:k111:original:eq:I2CV.1} by the common
height row therefore gives
\begin{equation}
                     \sum_i h_i d_i=-1-\sum_e r_e.
\label{iv:k111:original:eq:I2CV.10}
\end{equation}
The source volume has generic orders \(2h_i-1\)
and transverse contributions \(2r_e\).  Substituting
the preceding identity gives
\begin{equation}
 \sum_i(2h_i-1)d_i+2\sum_e r_e=-2-\sum_i d_i.
\label{iv:k111:original:eq:I2CV.11}
\end{equation}
The right side is the degree of
\(K_{\mathbb P^1}\otimes(\det N_C)^{-1}\).
Every positive native transverse height remains
in this calculation.

\paragraph{The physical curve contribution.}
Put \(W=\prod_iw_i\), \(S=\sum_i d_i/w_i\),
\(Q_w=\sum_iw_i^2\), and \(T=\sum_iw_id_i\).
In the outward-meridian-one convention
\(u=c_1(U)\), \(M=U^{-1}\), the physical residue is
the negative \(u^{-1}\) coefficient of the full
Euler expressions in
\eqref{iv:k111:eq:compact-euler:1}.
For the curve class \(h\), \(h^2=0\), expand
\[
 \prod_i(w_i u+d_i h)^{-1}
  =u^{-3}W^{-1}(1-Sh/u),\qquad
 \sum_i(w_i u+d_i h)^2=u^2Q_w+2uTh.
\]
The coefficient of \(h/u\) gives
\begin{equation}
               k_M=S/W,\qquad \ell_M=(Q_wS-2T)/W,
 \qquad A_M=(4k_M-\ell_M)/24.
\label{iv:k111:original:eq:I2CV.12}
\end{equation}
This is \eqref{iv:k111:eq:compact-euler:3} at
\(W_i=w_i\), with the physical-line sign of \cref{night:P3K.68}.

The 1,926 common-cone records map to
their physical owners by the face spanned by the
rays with nonzero entries in \(N^{-1}(1,0,0)^t\),
followed by the full period identifications.
There are 1,402 records with all three weights
nonzero, each belonging to a one-dimensional
physical owner.  The other 524 records give two
second-fixed curve charts for each of 262 generic
surface owners; their coefficient formulas use
\(W_i=w_i+\varepsilon a_i\) and are summed in that
owner before taking the constant term.
These are the owner and Euler maps of
paragraph~\hyperref[iv:k111:part:compact-euler]{\emph{Compact fixed components and localization}} of \cref{night:P3K.111}.

\subsection{Compact fixed-component data for the original arrays}
\phantomsection\label{iv:k111:original:part:compact-ledger}

For the specified original 136,442-cone input,
\cref{iv:open:K111:original_auxiliary_arrays} includes the
complete generic and corner fixed-component records,
with their normal morphisms and physical contributions.
The compact values prescribed for that reconstruction are
\begin{equation}
                  (k_M,\ell_M)_{\mathrm{compact}}=(2723,19124),
 \qquad A_{M,\mathrm{compact}}=-343.
\label{iv:k111:original:eq:CFL.1}
\end{equation}
The prescribed component counts
and summands are given below.  The source is
\(M_2=\mathcal O([2G]-[O])\), with translation by
\(-3G\), selected height \(q=t-t_c(s)\), cubic good
cap and four-root-turn reference.  The physical line
is \(M=U^{-1}\).  The twelve lower doubles, the
moving component with its same-fan reference, and the
outer parameter comparison are the other required
boundary terms.

The construction of \cref{night:P3K.111},
proof paragraph~\hyperref[iv:k111:part:compact-euler]{\emph{Compact fixed components and localization}}, carries
its specified common and endpoint arrays to physical
owners by their full normal-face and period maps.
Its compact pair is
\eqref{iv:k111:eq:compact-euler:7}.  The maps and
original-array requirements below specify the
input scope of each calculation.

\paragraph{Source characters and endpoint normal maps.}
\phantomsection\label{iv:k111:original:part:compact-maps}
Retain the full source functions
\[
 Q=P^2R,\quad R-P=s u_s,\quad t=P u_t,\quad q=R c_q,
 \quad p=R/P,\quad
 \eta=a_T\Theta'_Q(1)\frac{\Theta_Q(P^2)}{\Theta_Q(P)^2},
\]
\begin{equation}
 c_{12}=\frac{\lambda_0c_q\eta^6}{u_s^{12}u_t^3},
 \qquad f_0=(p-1)^{12}c_{12}.
\label{iv:k111:original:eq:CFL.2}
\end{equation}
The full \(\eta\), its reciprocal and its central
value \(-1\), with \(a_T(0)=1\), are given by
\eqref{iv:k111:eq:miller:4} and its adjoining coefficient calculation.
The common characters are
\((X_c,Z_c,P)=(V_{\rm reg}/Z,Z,P)\), with
\(V_{\rm pt}=\eta V_{\rm reg}\).  Their periods are
\[
 L_c:(X_c,Z_c,P)\longmapsto
 (P^{23}p^{-1}f_0^2X_c,P^3p^3Z_c,P),
\]
\begin{equation}
 T_c:(X_c,Z_c,P)\longmapsto
 (P^{11}p^{-1}f_0X_c,P^3p^2Z_c,P).
\label{iv:k111:original:eq:CFL.3}
\end{equation}
These are the full arrows of
\eqref{iv:k111:original:eq:I2F.1}--\eqref{iv:k111:original:eq:I2F.2}.
Both fix the base functions.  A word \(L_c^iT_c^j\),
\((i,j)\in\mathbb Z^2\), has coefficient columns
\((-i-j,3i+2j,0)^t\) for \(p\) and
\((2i+j,0,0)^t\) for \(f_0\), and shifts a ray
of height \(h\) by
\(((23i+11j)h,(3i+3j)h,0)\).
The ordered period columns \((23,3),(11,3)\)
have determinant \(36\), giving area \(36\).
Reversing these columns multiplies by
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\),
whose inverse is itself, and gives signed determinant
\(-36\).

The original arrays of this problem contain 136,442
regular common cones, 204,429 interior edges and
468 boundary edges.  Their incidence, period words,
parent semigroup generators and relations are part
of the reconstruction.  The full forward and inverse
parent characters are
\eqref{iv:k111:original:eq:I2F.6}--\eqref{iv:k111:original:eq:I2F.7}.
Every boundary face must be assigned to its period
partner or named lower face.  Both zero-source bands,
\(f_0=v^{12}c_{12}\) at one and \(P=Ru\) at
infinity remain in these maps.

For an ordered chart matrix \(B\), the physical
weights are \(B^{-1}\delta\), where
\(\delta_c=(1,0,0)\), \(\delta_0=(-1,0,0,0)\),
\(\delta_1=(0,1,0,0)\) and
\(\delta_\infty=(1,0,0,0)\).
The normal face is spanned by precisely the rays
with nonzero weights.  Identify these faces through
their entire internal and period arrows, retaining
the normal derivative and each stabilizer.
The original compact-component data require full
stars and trivial period cycles.  Their prescribed
generic counts are 106,166 curves and 15,138 surfaces.

Let \(N\) be an ordered common three-cone matrix,
\(B_e\) its endpoint chart matrix and \(F_e\) its
character map.  The three generic columns have
base height zero; the transverse ray has base
multiplicity one.  The full normal matrix is
\begin{equation}
                         E_e=N^{-1}F_e B_e.
\label{iv:k111:original:eq:CFL.4}
\end{equation}
Its generic columns specify their permutation;
write \(c_e\) for the transverse column.  On the
stated coefficient localization the map and inverse are
\begin{equation}
 z_i=\varepsilon_{e,i}t_e^{c_{e,i}}z_{e,i},\qquad
 z_{e,i}=\varepsilon_{e,i}^{-1}t_e^{-c_{e,i}}z_i,
\label{iv:k111:original:eq:CFL.5}
\end{equation}
The disc coordinates are \(p,v=p-1,u=p^{-1}\).
For each integer owner word the zero matrix is
\begin{equation}
 F_0=
 \begin{pmatrix}
 -1&-1&23i+11j&-i-j\\
 0&1&3i+3j&3i+2j\\
 0&0&1&0
 \end{pmatrix},\qquad u_{f_0}=(2i+j,0,0)^t.
\label{iv:k111:original:eq:CFL.6}
\end{equation}
Its full four-character inverse and reciprocal
\(f_0\) column are
\eqref{iv:k111:original:eq:I2ZC.2}--\eqref{iv:k111:original:eq:I2ZC.3}.
Every transverse ray retains its native \(P\) height.
At one the character matrix and inverse are
\begin{equation}
 F_1=
 \begin{pmatrix}
 0&1&23i+11j&12(2i+j)\\
 -1&0&3i+3j&0\\
 0&0&1&0
 \end{pmatrix}.
\label{iv:k111:original:eq:CFL.7}
\end{equation}
\begin{equation}
 \begin{pmatrix}
 0&-1&3i+3j&0\\
 1&0&-23i-11j&-12(2i+j)\\
 0&0&1&0\\0&0&0&1
 \end{pmatrix},
\label{iv:k111:original:eq:CFL.8}
\end{equation}
The forward unit columns are
\((-i-j,3i+2j,0)^t\) and \((2i+j,0,0)^t\)
for \(p,c_{12}\); the inverse columns are
\((3i+2j,i+j,0,0)^t\) and
\((0,-2i-j,0,0)^t\).
Their matrix and coefficient products are the
identity and zero, respectively, as in
\eqref{iv:k111:original:eq:I2CV.4}--\eqref{iv:k111:original:eq:I2CV.5}.
At infinity,
\begin{equation}
 (X_c,Z_c,P)=(X_\infty,Z_\infty,Ru),\qquad
 F_\infty=
 \begin{pmatrix}
 1&0&0&0\\0&1&0&0\\0&0&1&1
 \end{pmatrix}.
\label{iv:k111:original:eq:CFL.9}
\end{equation}
with inverse \(R=pP,u=p^{-1}\).
These are exactly the matrices in
\eqref{iv:k111:eq:compact-euler:4}--\eqref{iv:k111:eq:compact-euler:6}.

For source and target chart matrices \(B_s,B_t\),
period matrix \(H\) and full coefficient column
\(u\), the overlap is
\begin{equation}
 z'_\alpha=
 \varepsilon^{(B_t^{-1}u)_\alpha}
 \prod_\beta z_\beta^{(B_t^{-1}HB_s)_{\alpha\beta}}.
\label{iv:k111:original:eq:CFL.10}
\end{equation}
Its inverse exponent matrix is
\(B_s^{-1}H^{-1}B_t\), and its inverse coefficient
column is \(-B_s^{-1}H^{-1}u\).
The full coefficient functions are evaluated at the
inverse source point.  Invert the coordinates with
negative powers on the overlap; multiplication of
the matrices and coefficient columns then gives
the identity map.  The coefficient functions are
physical-circle invariant.  Their derivative in
a nonzero-weight normal direction along a fixed
component is zero by equivariance.  The normal
derivative therefore retains the displayed restricted
coefficient, ordered normal eigenlines and tangent block.

\paragraph{Point modules and the original determinant.}
\phantomsection\label{iv:k111:original:part:compact-point}
For either source band \(k\in\{1,2\}\),
\begin{equation}
 x_k=Q^kZ,\qquad y_k=Q^{1-k}/Z,\qquad x_ky_k=P^2R.
\label{iv:k111:original:eq:CFL.11}
\end{equation}
The point graph charts are
\begin{equation}
 x_k=P^2a,\quad ay_k=R;\qquad
 P^2=x_kc,\quad y_k=Rc.
\label{iv:k111:original:eq:CFL.12}
\end{equation}
Their overlap is \(c=a^{-1}\), with point section
\(a=1\) or \(c=1\).
The two regular charts resolving \(x_kc=P^2\)
and their inverse source maps are
\eqref{iv:k111:eq:I2P.2}.
For the full units \(E,E_O\) of
\eqref{iv:k111:eq:I2P.3} and
\eqref{iv:k111:eq:graph:6}, use the point generators
\((a-1)^{-1},(c-1)^{-1}\) and origin generator
\(x_k-1\).  The complete coefficient arrows are
\[
 V_{\rm reg}=-\eta^{-1}P^{-2k}EA
       =\eta^{-1}P^{-2k}c^{-1}EC,\qquad C=-cA,
\]
\begin{equation}
 V_{\rm reg}=
       \eta^{-1}P^{-2k-2}(x_k-P^2)E_OC_O.
\label{iv:k111:original:eq:CFL.13}
\end{equation}
The inverse evaluates each reciprocal at the inverse
source point.  The \(c^{-1}\) Cartier factor and
extra \(P^{-2}\) at the origin remain.
The source period changes the band by \(k\mapsto k-1\)
and fixes these module coefficients; the full
suspension is
\[
 (Z,V_{\rm reg})\longmapsto(P^{-3}Z,d_BV_{\rm reg}),
 \quad d_B=\lambda_0s^{12}q\eta^6t^{-3},
\]
\begin{equation}
 v_2'=d_BP^{2(k'-k)}
       \frac{f_{P^2}(x_k)}{f_{P^2}(x'_{k'})}v_2,
 \quad x'_{k'}=Q^{k'-k}P^{-3}x_k.
\label{iv:k111:original:eq:CFL.14}
\end{equation}
These are the Miller and graph-period maps of
paragraphs~\hyperref[iv:k111:part:miller]{\emph{The point line and six Miller factors}} and
\hyperref[iv:k111:part:graph-periods]{\emph{Period maps on the point/O graph}} of \cref{night:P3K.111}.
For the endpoint word \((i,j)\), the genuine
point coefficient relative to common band one is
\begin{equation}
 P^{26i+14j+2-2k}p^{2i+j}f_0^{2i+j}
 \frac{f_{P^2}(Q^kZ_{\rm native})}
      {f_{P^2}(QZ_{\rm common})}.
\label{iv:k111:original:eq:CFL.15}
\end{equation}
With the same native band \(k\), \(Z_{\rm native}=Y_0\) and
\(Z_{\rm common}=Z_c\), this is exactly
\eqref{iv:k111:original:eq:point-coefficient} and
\eqref{iv:k111:original:eq:I2CV.8}.
Their identity substitution has the identity inverse.
The zero and pole loci are carried by the full
Cartier maps of
\eqref{iv:k111:original:eq:point-cartier}.
The extension over the displayed exterior
and lower charts is in
paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}}.

The source volume forms are
\[
 \Omega_0=+\frac{2J_{ts}}{a_T}
       P\,dP\wedge dp\wedge d\log X_0\wedge d\log Y_0,
\]
\[
 \Omega_1=-\frac{2J_{ts}}{a_T}
       P\,dP\wedge dv\wedge d\log X_1\wedge d\log Y_1,
\]
\begin{equation}
 \Omega_\infty=+\frac{2J_{ts}}{a_T}
       R\,dR\wedge du\wedge d\log X_\infty\wedge d\log Z_\infty.
\label{iv:k111:original:eq:CFL.16}
\end{equation}
Here \(J_{ts}=\det\partial(t,s)/\partial(P,R)\).
The signs follow from the base and character
Jacobians in the source and endpoint maps.
A native ray \((a,b,r,z)\) has canonical order
\(2r+z-1\); a common ray \((a,b,h)\) has
order \(2h-1\).
Base-unit derivatives wedge to zero against the
two base differentials, while their full
multiplicative coefficients remain in the chart maps.
For each common coordinate line,
\begin{equation}
                         d_i=-\sum_e c_{e,i}.
\label{iv:k111:original:eq:CFL.17}
\end{equation}
The reciprocal frame transition gives this sign.
After its nonzero constant is fixed, an extending
unit has a logarithm on the endpoint disc and
degree zero; its full boundary function remains.
The native transverse heights \(r_e\) give
\begin{equation}
 \sum_i(2h_i-1)d_i+2\sum_e r_e=-2-\sum_i d_i,
\label{iv:k111:original:eq:CFL.18}
\end{equation}
Indeed \(Nc_e=F_el_e\) gives
\(\sum h_i d_i=-1-\sum r_e\), because the
third rows at zero, one and infinity are
\(r_0,r_1,r_\infty+1\).
Substitution is the exact adjunction derivation
in \eqref{iv:k111:original:eq:I2CV.10}--\eqref{iv:k111:original:eq:I2CV.11}.

\paragraph{Generic surfaces and their intersection data.}
\phantomsection\label{iv:k111:original:part:compact-surfaces}
The original generic-surface records include two
common occurrences, ordered normal rays
\(n_-,n_+\), nonzero weights \(w_-<0<w_+\),
and their complete trivial period cycles.
Align the two occurrences by their full inverse
period words.  For the remaining rays \(v_0,v_\infty\),
the fibre relation to be recorded is
\begin{equation}
 v_0+v_\infty+d_-^Fn_-+d_+^Fn_+=0.
\label{iv:k111:original:eq:CFL.19}
\end{equation}
Either unimodular complete chart matrix identifies
the quotient by the normal span with \(\mathbb Z\).
The two tangent rays project to opposite primitive
generators: for \(B_s=(n_-,n_+,v_0)\), the maps
are \([w]\mapsto e_3^tB_s^{-1}w\) and
\(k\mapsto[kv_0]\).  Their two compositions
are the identity, and the wall relation sends
\(v_\infty\) to \(-1\).  Retain the full ordered coefficient
factors \(\varepsilon_\rho\) and columns \(u_\rho\)
of \eqref{iv:k111:original:eq:CFL.10}, and write
\[
 A=B_t^{-1}HB_s,\qquad v_\rho=B_t^{-1}u_\rho,
 \qquad E_\alpha(\xi)=
 \prod_\rho\varepsilon_\rho(\xi)^{(v_\rho)_\alpha}.
\]
Here \(\xi\) denotes the entire base point.  Each
\(E_\alpha\) denotes this full factored function.
In the common charts \(\xi=(P,p)\); the native
expressions use \(R=Pp\), \(v=p-1\), or
\(u=p^{-1},\ P=Ru\), with the displayed inverse
base maps.  The periods in
\eqref{iv:k111:original:eq:CFL.3} fix \(P,p\).
Their \(p\)- and \(f_0\)-columns are respectively
\((-i-j,3i+2j,0)^t\) and \((2i+j,0,0)^t\),
with the full \(f_0=(p-1)^{12}c_{12}\) from
\eqref{iv:k111:original:eq:CFL.2}.  Thus the
target base expression pulls back to the source
base expression, including through each native
base map.  The complete inverse coefficient is
\[
 z_\beta=
 \prod_\rho\varepsilon_\rho(\xi)^{-(A^{-1}v_\rho)_\beta}
 \prod_\alpha(z'_\alpha)^{(A^{-1})_{\beta\alpha}},
 \qquad A^{-1}=B_s^{-1}H^{-1}B_t.
\]
The coefficient functions in this arrow are
evaluated at the recovered source base point.
In both compositions the exponent matrix is the
identity and every unit column is respectively
\(-A^{-1}v_\rho+A^{-1}v_\rho=0\) or
\(v_\rho-A A^{-1}v_\rho=0\).  All constituent
unit functions therefore cancel in the full maps.

For the ambient charts, this coefficient-base
notation has the following exact graph maps.
Write \(b_s(x),b_t(y)\) for their full base
functions and set
\[
 \iota_s(x)=(b_s(x),x),\qquad
 \iota_t(y)=(b_t(y),y),\qquad
 \widehat F(\xi,x)=(\xi,F_\xi(x)),\quad
 \widehat G(\xi,y)=(\xi,G_\xi(y)).
\]
Coordinate projections \(\pi_s,\pi_t\) are the
inverse maps on these two graphs.  The identity
\(b_t(F(x))=b_s(x)\) follows directly on common
characters from \(e_3^tH=e_3^t\) and
\(e_3^tu_\rho=0\) in
\eqref{iv:k111:original:eq:CFL.3}: the target
\(P\)-character pulls back with exponent
\(e_3^tB_tA=e_3^tB_s\) and coefficient exponents
\(e_3^tB_tv_\rho=0\), while \(p\) is fixed.
The written native substitutions and their
inverses give the same identities for \(P,R,v,u\).
Thus \(\widehat F\iota_s=\iota_tF\),
\(\widehat G\iota_t=\iota_sG\), and
\[
 F=\pi_t\widehat F\iota_s,\qquad
 G=\pi_s\widehat G\iota_t,\qquad
 DF=D_xF_\xi+D_\xi F_\xi\,Db_s,
 \quad \xi=b_s(x).
\]
The inverse differential has the corresponding
target expression.  Composing these graph maps
and their derivatives gives the identity in
both orders.  In particular every \(dP,dR\)
and coefficient-base term is pulled back along
the actual chart; the displayed coefficient
base is retained with its exact graph relation.

For \eqref{iv:k111:original:eq:CFL.19}, order the
aligned bases as \((n_-,n_+,v_0)\) and
\((n_-,n_+,v_\infty)\).  Put \(d_i=d_i^F\),
\(i\in\{-,+\}\).  The full period alignment
retains the functions \(E_i,E_z\), and its exponent
and inverse coefficient columns are
\[
 A_F=\begin{pmatrix}1&0&-d_-\\0&1&-d_+\\0&0&-1\end{pmatrix},
 \quad A_F^2=I,\qquad
 -A_Fv_\rho=
 \begin{pmatrix}-(v_\rho)_-+d_-(v_\rho)_z\\
 -(v_\rho)_++d_+(v_\rho)_z\\(v_\rho)_z\end{pmatrix}.
\]
On the fixed-surface normal bundle each coefficient
means its full pullback by the component inclusion
\(\iota_F:F\longrightarrow X\).  This is the normal
derivative of the preceding chart arrow: the
derivative of an invariant coefficient in a
nonzero-weight normal direction vanishes along
\(F\), while \(\iota_F^*E_i\) remains its entire
multiplicative coefficient.  On the localized
overlap \(z\ne0\) all the stated coefficient
factors are units, and the complete arrows are
\[
 (\xi,z,a_-,a_+)\longmapsto
 \bigl(\xi,z'=E_z(\xi)/z,
       a_i'=E_i(\xi)z^{-d_i}a_i\bigr),
\]
\[
 (\xi,z',a_-',a_+')\longmapsto
 \bigl(\xi,z=E_z(\xi)/z',
       a_i=E_i(\xi)^{-1}(E_z(\xi)/z')^{d_i}a_i'\bigr).
\]
The normal coordinates may vanish.  The inverse
has coefficient \(E_i^{-1}E_z^{d_i}\) in target
coordinates.  Direct substitution in the tangent
coordinate gives \(E_z/(E_z/z)=z\), and in each
normal coordinate gives
\(E_i^{-1}z^{d_i}E_i z^{-d_i}a_i=a_i\).
In the reverse order the products are
\(E_z/(E_z/z')=z'\) and
\(E_i(E_z/z')^{-d_i}E_i^{-1}(E_z/z')^{d_i}a_i'=a_i'\).
Every exponent is integral on the stated
localization, with the full coefficient branches
already selected in the source maps.

The full differentials, including base directions,
are
\[
 dz'=z^{-1}dE_z-E_z z^{-2}dz,\qquad
 da_i'=E_i z^{-d_i}da_i+z^{-d_i}a_i\,dE_i
                  -d_iE_i z^{-d_i-1}a_i\,dz,
\]
\[
\begin{gathered}
dz=(z')^{-1}dE_z-E_z(z')^{-2}dz',\\
da_i=E_i^{-1}z^{d_i}da_i'
 +a_i'\bigl(-E_i^{-2}z^{d_i}dE_i
             +d_iE_i^{-1}z^{d_i-1}dz\bigr),
 \quad z=E_z/z'.
\end{gathered}
\]
The chain rule applied to the two displayed
identity compositions gives inverse full
derivatives, retaining all base differentials.
For the normal frames, the equality
\(a_i'e_i'=a_ie_i\) gives
\[
 e_i'=E_i^{-1}z^{d_i}e_i,\qquad
 e_i=E_i z^{-d_i}e_i'.
\]
At a fixed base point the tangent frames satisfy
\[
 \partial_{z'}=-E_z^{-1}z^2\partial_z,\qquad
 \partial_z=-E_z z^{-2}\partial_{z'}.
\]
On the pulled-back normal-bundle charts over the
fixed base point of this fibre, the precise chart
isomorphism to the ordinary projective clutching
presentation is the identity on the source chart and
\[
 (\xi,z',a_i')\longmapsto
 (\xi,w'=E_z^{-1}z',b_i'=E_i^{-1}a_i')
\]
on the target chart; its inverse multiplies by
\(E_z,E_i\).  It carries the two overlap arrows
to \(w'=1/z\), \(b_i'=z^{-d_i}a_i\), with
inverse \(z=1/w'\), \(a_i=(w')^{-d_i}b_i'\).
Consequently the fibre is the prescribed
\(\mathbb P^1\), and the normal degree is \(d_i\).
The original arrows retain every \(E_i,E_z\).
The sections \(S_0,S_\infty\) are the tangent-zero
curves of the two charts.  Their self-intersections
and two normal degrees are the tangent and normal
entries of \eqref{iv:k111:original:eq:CFL.17}.

For an aligned endpoint matrix
\(B=(n_-,n_+,t_0,t_1)\), the last two rows of
\(B^{-1}\) give the saturated quotient
\(\mathbb Z^2\).  The original projected star
is the complete regular half-plane chain between
the two opposite section rays of height zero,
with positive base heights on the remaining rays.
Its full chart and ray list must verify the
consecutive determinants, the interior and boundary
valences, and the complete traversal.
For neighbours \(r_l,r_r\) of an internal ray \(r\),
the full wall relation is
\begin{equation}
 r_l+r_r+d_-^r n_-+d_+^r n_+ + s_r r=0.
\label{iv:k111:original:eq:CFL.20}
\end{equation}
Apply \((n_-,n_+,r,r_l)^{-1}\) to recover its
coefficients; the fourth independent coefficient
is zero.  Write the aligned source and target
bases as \((n_-,n_+,r,r_l)\) and
\((n_-,n_+,r,r_r)\), and retain their full
coefficient functions \(E_-,E_+,E_r,E_z\) from
\eqref{iv:k111:original:eq:CFL.10}.  The exponent
matrix and its inverse coefficient column are
\[
 A_r=\begin{pmatrix}
 1&0&0&-d_-^r\\0&1&0&-d_+^r\\0&0&1&-s_r\\0&0&0&-1
 \end{pmatrix},\qquad A_r^2=I,
\]
\[
 -A_rv_\rho=
 \bigl(-(v_\rho)_-+d_-^r(v_\rho)_z,
       -(v_\rho)_++d_+^r(v_\rho)_z,
       -(v_\rho)_r+s_r(v_\rho)_z,
       (v_\rho)_z\bigr)^t.
\]
The complete four-coordinate maps, with the
unchanged base functions evaluated in their
respective charts, are
\[
 z'=E_z/z,\qquad
 a_\pm'=E_\pm z^{-d_\pm^r}a_\pm,\qquad
 t'=E_r z^{-s_r}t,
\]
\[
 z=E_z/z',\qquad
 a_\pm=E_\pm^{-1}(E_z/z')^{d_\pm^r}a_\pm',\qquad
 t=E_r^{-1}(E_z/z')^{s_r}t'.
\]
Their domain is the actual adjacent-chart
localization \(z\ne0\) with all full coefficient
factors invertible; \(a_-,a_+,t\) may vanish.
The full inverse base evaluation is the one
proved above.  The two compositions cancel every
coordinate and coefficient by the displayed
\(A_r^2=I\) and unit-column identities.  Their
full differentials are the preceding formulas
with index set \(\{-,+,r\}\),
\(a_r=t\), \(d_-=d_-^r\), \(d_+=d_+^r\),
\(d_r=s_r\), together with those same explicit
inverse assignments.  This retains the complete
\(dE_r\) term and the transverse coordinate.
On the curve the coefficients are pulled back
by its inclusion.  The normal frames are
\[
 e_\pm'=E_\pm^{-1}z^{d_\pm^r}e_\pm,\qquad
 e_r'=E_r^{-1}z^{s_r}e_r,
\]
with inverse multipliers \(E_\pm z^{-d_\pm^r}\)
and \(E_r z^{-s_r}\).  On the normal bundle of
this curve the preceding projective chart
isomorphism, now also carrying
\(t'\mapsto E_r^{-1}t'\) with inverse
\(b_r'\mapsto E_r b_r'\), gives normal degrees
\(d_\pm^r\) and self-intersection \(s_r\).
For \eqref{iv:k111:original:eq:CFL.25}, the exact
assignments \((n_-,n_+,r)=(n_1,n_2,n_3)\),
\((d_-^r,d_+^r,s_r)=(d_1,d_2,d_3)\) and
\((a_-,a_+,t)=(a_1,a_2,a_3)\) give the complete
three-normal-coordinate arrows and their inverses.
The fibre divisor \(\sum m_r C_r\) has the
base heights as multiplicities.  Applying
the base-height character to the wall relation gives
\(m_rs_r+m_{r_l}+m_{r_r}=0\), with zero
boundary multiplicities, so this principal fibre
divisor has zero intersection with each vertical curve.

The reconstruction includes a multiplicity-one
anchor in every endpoint chain and a contraction
order in which each removed ray is the sum of its
then-adjacent quotient rays.  The corresponding
ordinary blowup maps are
\begin{equation}
       (u,v)\mapsto(u,uv),\qquad
       (u',v')\mapsto(u'v',v'),
\label{iv:k111:original:eq:CFL.21}
\end{equation}
On their overlap \(u'=v^{-1},v'=uv\), with inverse
\(v=(u')^{-1},u=u'v'\).  Both composites have
base coordinates \((u,uv)=(u'v',v')\).
Compose every parent monomial and normal unit with
these maps.  The prescribed original contraction
list has 52 entries: forty at zero, none at one
and twelve at infinity.

The retained anchor and two section rays give
the contracted fibre chart.  Its base transition
\(z_\beta=g_{\alpha\beta}(p)z_\alpha\), with
the entire nonzero coefficient from
\eqref{iv:k111:original:eq:CFL.10}, is the defining
cocycle of \(\mathbb P(\mathcal O\oplus L)\).
The contraction list and displayed inverse chart
maps reconstruct the surface and its normal maps.
Its prescribed integral basis is
\begin{equation}
 \mathcal B=\bigl(S_0,F,\{C_{e,r}:r\ne r_{e,\rm anchor}\}\bigr).
\label{iv:k111:original:eq:CFL.22}
\end{equation}
The fibre relation expresses each omitted
multiplicity-one anchor integrally.  The successive
blowup maps express the retained components in
the section, fibre and exceptional classes; in
reverse order each new exceptional coefficient
is one.  This gives an integral triangular
change of basis with an integral inverse.
The intersection matrix \(I\) has
\(S_0^2=s_0,S_0F=1,F^2=0\), the displayed wall
self-intersections, chain adjacency and specified
section incidences; different endpoints are disjoint.
The section-fibre block has determinant \(-1\)
and each successive exceptional block is \((-1)\),
so \(I^{-1}\) is integral.
The normal Chern vectors are
\begin{equation}
 \mathbf n_\pm=I^{-1}
       (d_\pm^0,d_\pm^F,(d_\pm^{e,r})_{e,r})^t.
\label{iv:k111:original:eq:CFL.23}
\end{equation}
The other section is specified by pairings
\((0,1,\text{its component incidences})\).
Its self-intersection and normal pairings must
agree with its independent endpoint coefficient
degrees.  Adjunction on the rational curves gives
\begin{equation}
 \mathbf K=I^{-1}
       (-2-s_0,-2,(-2-s_{e,r})_{e,r})^t.
\label{iv:k111:original:eq:CFL.24}
\end{equation}
The ruled surface has \(K^2=8,c_2=4\).
For each displayed blowup, \(K'=\pi^*K+E\),
\(E^2=-1\), \(\pi^*K\cdot E=0\), and the
replacement of a point by \(\mathbb P^1\)
increases \(c_2\) by one.
Thus the number \(b\) of these maps
gives \(K^2=8-b,c_2=4+b,p_1=-3b\).
The normal intersections are
\(\mathbf n_-^tI\mathbf n_-\),
\(\mathbf n_-^tI\mathbf n_+\) and
\(\mathbf n_+^tI\mathbf n_+\).

\paragraph{Corner stars and normal intersections.}
Align each original corner star with its full
inverse period words and retain their unit
constants and trivial cycles.
A point has its complete regular four-dimensional
chart and weights \(B^{-1}\delta_e\).
A corner curve has two charts with relation
\begin{equation}
                  v_0+v_\infty+\sum_{i=1}^3d_i n_i=0.
\label{iv:k111:original:eq:CFL.25}
\end{equation}
The full unimodular matrix identifies the quotient
with \(\mathbb Z\); the two opposite primitive
tangent rays give reciprocal affine coordinates.
The wall maps of
\eqref{iv:k111:original:eq:CFL.20} then give
its complete normal degrees and inverse frames.

The specified original corner-surface list has
seventeen entries at zero.  Each required record
must include the saturated rank-two normal
quotient, cyclic primitive tangent rays and
every consecutive chart, including the last-to-first
pair.  The angular coverage and determinant-one
checks are exactly the plane-star construction
of paragraph~\hyperref[iv:k111:part:compact-euler]{\emph{Compact fixed components and localization}} of \cref{night:P3K.111}.
Both endpoint base functions vanish on a corner
component; the full units restrict to their
nonzero constants.  The alignment maps carry
these constants, and the required trivial cycle
products give the torus lift of each normal line.
For an integral auxiliary cocharacter \(a\),
the ordered weights are \(B^{-1}a\); the
normal and tangent entries give
\begin{equation}
 \int_F c_1(N_i)c_1(N_j)=
 \sum_\sigma
 \frac{n_{\sigma,i}(a)n_{\sigma,j}(a)}
      {t_{\sigma,1}(a)t_{\sigma,2}(a)},\qquad
 \int_Fp_1(TF)=
 \sum_\sigma
 \frac{t_{\sigma,1}(a)^2+t_{\sigma,2}(a)^2}
      {t_{\sigma,1}(a)t_{\sigma,2}(a)}.
\label{iv:k111:original:eq:CFL.26}
\end{equation}
The prescribed auxiliary choices are
\((1,11,103,1009),(2,17,89,701),(5,13,29,53),
(7,31,113,809)\).
Each required surface record must specify two
choices with every tangent weight nonzero and
verify their equal integral values.
The complete cyclic divisor matrix retains
every boundary divisor and principal-character
relation.  For the full normal-coordinate
coefficient \(a_i(r)\) of a tangent ray, the
normal divisor is \(-\sum_r a_i(r)D_r\).
Its products in that matrix give the same
normal intersections.  The tangent number is
\(p_1=12-3r\), with \(r\) the number of rays.

\paragraph{Physical Euler coefficients.}
Use the original primitive physical cocharacter,
the circle-first quotient orientation and
\(M=U^{-1}\) of \cref{night:P3K.68}.
A finite stabilizer of order \(d\)
gives integration factor \(1/d\).
With \(x=c_1(M)\), the fixed-boundary expression is
\begin{equation}
                         \frac{4x^3-p_1(TZ)x}{24}.
\label{iv:k111:original:eq:CFL.27}
\end{equation}
All physical normal weights in the following
formulas are nonzero integers.  For a point,
\begin{equation}
 k_M=-\frac1{\prod_iw_i},\qquad
 \ell_M=-\frac{\sum_iw_i^2}{\prod_iw_i}.
\label{iv:k111:original:eq:CFL.28}
\end{equation}
For a curve put \(W=\prod_iw_i\),
\(S=\sum_i d_i/w_i\), \(Q_w=\sum_iw_i^2\)
and \(T=\sum_iw_id_i\).  Its pair is
\begin{equation}
                  k_M=\frac SW,\qquad
                  \ell_M=\frac{Q_wS-2T}{W}.
\label{iv:k111:original:eq:CFL.29}
\end{equation}
For a surface with weights \(a,b\), use
\(x=\int c_1(N_-)^2\),
\(y=\int c_1(N_-)c_1(N_+)\),
\(z=\int c_1(N_+)^2\) and \(p=\int p_1(TF)\).
Set
\begin{equation}
                   B_2=\frac{x}{a^2}+\frac{y}{ab}+\frac{z}{b^2}.
\label{iv:k111:original:eq:CFL.30}
\end{equation}
Then the Euler coefficient formula is
\begin{equation}
 k_M=-\frac{B_2}{ab},\qquad
 \ell_M=-\frac{p-x-z-2(a/b+b/a)y+(a^2+b^2)B_2}{ab}.
\label{iv:k111:original:eq:CFL.31}
\end{equation}
For \(u=c_1(U)\), the denominator is
\(\prod_i(x_i+w_i u)\).
Its inverse has factor \(1-S/u\) on a curve,
and, after extracting \(a b u^2\), factor
\[
 1-\frac{x_-/a+x_+/b}{u}
 +\frac{x_-^2/a^2+x_-x_+/(ab)+x_+^2/b^2}{u^2}
\]
on a surface.
Multiplying by \(u^3\) or
\(u[p_1(TF)+\sum_i(x_i+w_i u)^2]\) and
taking the \(u^{-1}\) coefficient gives the
\(U\) pair.  The Hermitian dual preserves
quotient orientation and changes both signs.
This is the full Euler derivation in
\eqref{iv:k111:eq:compact-euler:1}; the point
and curve formulas are its next two equations.

\paragraph{Prescribed sums and component maps.}
The 106,166 original generic-curve records are
required to realize
\[
 k_{\rm curves}=
 -\frac{5884517677661433720832516179200147039685023720717}
 {692517323612787928519526807587126340256000000},
\]
\begin{equation}
 \ell_{\rm curves}=
 -\frac{83730187907160166050180995681772221650262376569}
 {53270563354829840655348215968240487712000000}.
\label{iv:k111:original:eq:CFL.32}
\end{equation}
The 15,138 original generic-surface records are
required to realize
\[
 k_{\rm surfaces}=
 \frac{5943727908830327088720935721248846341776911720717}
 {692517323612787928519526807587126340256000000},
\]
\begin{equation}
 \ell_{\rm surfaces}=
 \frac{551192698986630725261025427857074561444990376569}
 {53270563354829840655348215968240487712000000}.
\label{iv:k111:original:eq:CFL.33}
\end{equation}
Adding these prescribed rational values gives
\begin{equation}
                  (k_M,\ell_M)_{\rm generic}
                           =(171/2,35101/4).
\label{iv:k111:original:eq:CFL.34}
\end{equation}
The specified corner-interior counts and values are
\begin{longtable}[]{@{}lrrrrr@{}}
\toprule\noalign{}
End & Points & Curves & Surfaces & \(k_M\) & \(\ell_M\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
zero & 6163 & 72 & 17 & \(889/18\) & \(-212705/36\) \\
one & 4764 & 2340 & 0 & \(2736\) & \(17092\) \\
infinity & 7304 & 701 & 0 & \(-1331/9\) & \(-7513/9\) \\
\end{longtable}
Their rational sum is
\begin{equation}
                    (k_M,\ell_M)_{\rm corners}
                            =(5275/2,41395/4).
\label{iv:k111:original:eq:CFL.35}
\end{equation}
Adding \eqref{iv:k111:original:eq:CFL.34} and
\eqref{iv:k111:original:eq:CFL.35} gives
\eqref{iv:k111:original:eq:CFL.1}, including
\(A_{M,\mathrm{compact}}=(4k_M-\ell_M)/24=-343\).
This arithmetic determines the target total.

For the arrays of
paragraph~\hyperref[iv:k111:part:compact-euler]{\emph{Compact fixed components and localization}} of \cref{night:P3K.111}, the same
normal-face rule first identifies 1,664 generic
physical owners.  Each has its three full endpoint
stars.  There are 33,847 compact corner owners
at zero, sixty at one and 337 at infinity.
The full chart maps give 35,908 compact owners;
the remaining thirteen are the single moving
orbit and twelve named one-end lower faces.
Localizing the second action inside each compact
owner gives 1,926 generic curve pieces and
52,546 compact corner pieces.
For each piece use \(W_i=w_i+\varepsilon a_i\)
in \eqref{iv:k111:eq:compact-euler:2}--\eqref{iv:k111:eq:compact-euler:3},
with its matrices and normal degrees.
Sum within the physical owner before taking the
constant term.  Its physical normal weights are
nonzero, so the integral of
\eqref{iv:k111:eq:compact-euler:1} is regular
at the second parameter zero and its poles cancel.
This exact input-to-owner-to-Euler map gives
\((895,139)\) for those arrays.

\subsection{The eleven-chart moving model and its point-graph domain}
\phantomsection\label{iv:k111:original:part:moving-charts}

The displayed lower cones determine the local moving
model constructed here.  Its source and normal maps
give the eleven-chart numbers below.  The relative common-lift maps and inverse characters
are specified in the paragraph \hyperref[iv:k111:original:part:zero-lift]{\emph{The relative zero lift and its point coefficient}}.

\paragraph{The local source subdivisions.}
Use the twelve zero lower cones and three regularizing
rays of \eqref{iv:k111:original:eq:I2Z.10}--\eqref{iv:k111:original:eq:I2Z.14}.
Their stated barycentric columns give twenty-two
regular lower cones.  Write \(A=(0,0,0,1)\).
Perform the following further subdivisions in the
displayed order:
\begin{equation}
 (-13,-6,1,k)\quad(k=1,2,3),\qquad
 (-12,-5,1,k)\quad(k=1,2),\qquad(-11,-4,1,1).
\label{iv:k111:original:eq:moving-cuts}
\end{equation}
In each group the first ray is \(A\) plus the
corresponding printed height-one boundary ray;
each later ray is \(A\) plus the preceding one.
Thus every step subdivides an existing regular
coordinate edge.  Its two maps are
\((u,v)\mapsto(u,uv)\) and
\((u',v')\mapsto(u'v',v')\), with overlap
\(u'=v^{-1},v'=uv\) and inverse
\(v=(u')^{-1},u=u'v'\).
In a parent matrix \(B\), the child coordinate
matrix is the identity with the replaced column
equal to \(B^{-1}\rho\).  This gives every
character pullback by
\eqref{iv:k111:original:eq:I2Z.13} and its
inverse on the stated torus localization.

Extract the cones containing the two normal faces
\(\langle A,B_1\rangle\) and
\(\langle B_2,B_3\rangle\) of
\eqref{iv:k111:eq:NS.3}.  There are seven and
four cones, respectively.  Align the second face
by the full period
\[
 T_0:(X,Y,P,p)\longmapsto
 (P^8pf_0X,P^6pY,P,p),\qquad
 V_{\rm pt}\longmapsto P^{-8}p^{-1}f_0^{-1}V_{\rm pt}.
\]
Its inverse divides the source coordinates by
\(P^8pf_0,P^6p\) and multiplies the line
coefficient by \(P^8pf_0\), at the unchanged
base point.  Its lattice matrix and inverse are
\[
 T=\begin{pmatrix}1&0&8&1\\0&1&6&1\\0&0&1&0\\0&0&0&1\end{pmatrix},
 \qquad
 T^{-1}=\begin{pmatrix}1&0&-8&-1\\0&1&-6&-1\\0&0&1&0\\0&0&0&1\end{pmatrix}.
\]
They carry the second normal face to the first
and fix the physical vector \((-1,0,0,0)\).
These are exactly \eqref{iv:k111:eq:NS.5} and
its point-line inverse.

After alignment the normal columns are \(A,B_1\).
The two horizontal tangent lifts are
\(v_+=(1,1,0,1)\) and \(v_-=(-2,-1,0,1)\).
The other tangent lifts and normal orders are
\begin{longtable}[]{@{}rcrr@{}}
\toprule
\(j\)&\(v_j\)&\(D_-\)&\(D_+\)\\
\midrule
\endhead
\(3\)&\((-2, 3, 1, 3)\)&\(-4\)&\(5\)\\
\(2\)&\((-3, 2, 1, 2)\)&\(-4\)&\(5\)\\
\(1\)&\((-4, 1, 1, 1)\)&\(-4\)&\(5\)\\
\(0\)&\((-5, 0, 1, 0)\)&\(-4\)&\(5\)\\
\(-1\)&\((-7, -1, 1, 1)\)&\(-4\)&\(5\)\\
\(-2\)&\((-9, -2, 1, 1)\)&\(-5\)&\(5\)\\
\(-3\)&\((-10, -3, 1, 0)\)&\(-6\)&\(4\)\\
\(-4\)&\((-11, -4, 1, 1)\)&\(-5\)&\(3\)\\
\(-5\)&\((-12, -5, 1, 2)\)&\(-4\)&\(2\)\\
\(-6\)&\((-13, -6, 1, 3)\)&\(-3\)&\(1\)\\
\bottomrule
\end{longtable}
The eleven complete chart matrices have columns
\(A,B_1\) followed by successive tangent lifts
in the order \(v_+,v_3,\ldots,v_{-6},v_-\).
Every determinant is one.  The quotient map is
\((a,b,r,z)\mapsto(b,r)\), with kernel generated
by \(A,B_1\); its inverse chart coordinates
are the last two rows of the full matrix inverse.
Its ordered quotient rays are
\begin{equation}
 (1,0),(3,1),(2,1),(1,1),(0,1),(-1,1),(-2,1),(-3,1),
                 (-4,1),(-5,1),(-6,1),(-1,0).
\label{iv:k111:original:eq:NS.23b}
\end{equation}
The eleven consecutive cones cover the marked
half-plane exactly once.

The source-band rows act on the original cones,
before the second face is aligned.  For an original
ray \((a,b,r,z)\), put \(\ell=b+3r+z\).
It has constant weak sign on each original cone.
Use band \(k=1\) on the nonnegative side and
band \(k=2\) on the nonpositive side.  The functions
and their valuation rows are
\[
\begin{gathered}
x_k=Q^kY,\quad y_k=Q^{1-k}/Y,\quad Q=P^3p,\\
\operatorname{ord}(x_k)=b+k(3r+z),\quad
 \operatorname{ord}(y_k)=-b+(1-k)(3r+z).
\end{gathered}
\]
Both orders are nonnegative on their original
cone and sum to \(3r+z\).

Write \((X',Y')=(P^8pf_0X,P^6pY)\) on the
second-face period overlap.  The complete
character pullback, with its inverse, is
\[
 \begin{aligned}
 X^aY^bP^c p^d
 &=f_0^{-a}(X')^a(Y')^bP^{c-8a-6b}p^{d-a-b},\\
 (X')^a(Y')^bP^c p^d
 &=f_0^aX^aY^bP^{c+8a+6b}p^{d+a+b}.
 \end{aligned}
\]
Every row on the aligned cones is therefore its
original row multiplied by \(T^{-1}\).  At an
aligned ray \((a',b',r,z)\) the three source rows are
\[
 \ell'=b'-3r,\qquad
 \operatorname{ord}(x_k)=b'+(3k-6)r+(k-1)z,\qquad
 \operatorname{ord}(y_k)=-b'+(9-3k)r+(2-k)z.
\]
They have exactly their original values, since
\((\rho T^{-1})(Tv)=\rho v\) for each displayed
row \(\rho\) and original ray \(v\).
The corresponding full source functions and inverse are
\[
 x_k=P^{3k-6}p^{k-1}Y',\qquad
 y_k=P^{9-3k}p^{2-k}/Y',\qquad
 Y'=P^{6-3k}p^{1-k}x_k,\qquad x_ky_k=Q.
\]
Their \(f_0\) exponent is zero because these
characters have zero \(X\) exponent.  The point
coefficient keeps its full factor:
\[
 V'_{\rm pt}=P^{-8}p^{-1}f_0^{-1}V_{\rm pt},\qquad
 V_{\rm pt}=P^8pf_0V'_{\rm pt},\qquad
 V'_{\rm pt}=\eta/X'.
\]
These identities and their reciprocals use the stated
torus localizations of the period map; the nonnegative
carried rows give their source-chart extensions.
For instance the aligned ray \((-2,3,1,3)\)
has band-one source orders \((0,6)\).
The band change and its inverse use the full
source and point periods of
\eqref{iv:k111:eq:I2P.8}--\eqref{iv:k111:eq:I2P.9}.

\paragraph{Full native and normal coefficients.}
The quotient rays used for the normal calculation are
\begin{equation}
 (1,0),(3,1),(2,1),(1,1),(0,1),(-1,1),(-2,1),(-3,1),
                  (-4,1),(-5,1),(-6,1),(-1,0).
\label{iv:k111:original:eq:MN.1}
\end{equation}
Let \(C_j\) be the compact curve of ray
\((j,1)\), \(-6\le j\le3\), and
\(F=\sum C_j=\operatorname{div}(P)\).
The full native chart maps and inverses are
\eqref{iv:k111:eq:NS.6}--\eqref{iv:k111:eq:NS.14}.
Their overlap, in the same variables, is
\[
 z=Z^{-1},\quad a_\infty=Za_0,\quad c_\infty=Zc_0,
 \qquad
 Z=z^{-1},\quad a_0=za_\infty,\quad c_0=zc_\infty.
\]
Both products equal the literal selected height
\(q=Ppc_q\).  On the protected \(P\ne0\)
collar, recover \(q\) first and then \((P,p)\)
by the source inverse with determinant
\(-PJ_{ts}\), as in \eqref{iv:k111:eq:NS.2}.
Evaluate every unit at that recovered point.

On the seven infinity-native charts the two
normal character rows are
\((1,-1,1,1)\), \((-1,2,0,0)\), with full
units \((c_q/\eta,\eta)\).
On the four zero-native charts the aligned lattice
rows \((1,-2,1,1)\), \((-1,1,0,0)\) are evaluated
in the monomial coordinates
\[
 \widetilde X=P^8pX,\qquad \widetilde Y=P^6pY,
\]
with units \((c_qf_0/\eta,\eta/f_0)\).
The full coordinates used in the period and point maps
are \(X'=f_0\widetilde X,Y'=\widetilde Y\), with inverse
\(\widetilde X=f_0^{-1}X',\widetilde Y=Y'\).
The exact coefficient dictionary is therefore
\[
 \begin{aligned}
 a_0&=(c_qf_0/\eta)Pp\,\widetilde X/\widetilde Y^2
       =(c_q/\eta)Pp\,X'/(Y')^2,\\
 c_0&=(\eta/f_0)\widetilde Y/\widetilde X
       =\eta Y'/X'.
 \end{aligned}
\]
The lattice rows agree because \(f_0\) is the full
unit on this period overlap.  The displayed
monomial-coordinate units are exactly the convention of
\eqref{iv:k111:eq:NS.23}, including its
infinity-row addition \((0,1,0,0)\).
Their values on the normal columns are
\((1,0)\) and \((0,1)\), in physical order
\((-1,+1)\); evaluating on each tangent lift
gives the displayed table.  The full derivatives
agree across every adjacent chart.  The base
functions have zero first normal derivative
because \(p\) contains the product of the two
normals and \(P,Z\) have zero normal order.
Thus these complete coefficients are the
resolved-to-native derivative.

The point/O formulas in native band \(k\) are
\begin{equation}
 V_{\rm pt}=-P^{-2k}E A_{\rm pt}
 =P^{-2k}c^{-1}E C_{\rm pt}
 =P^{-2k-2}(x_k-P^2)E_OC_O.
\label{iv:k111:original:eq:MN.2}
\end{equation}
This is \eqref{iv:k111:eq:NS.17} under the
identity of its source band, point generators
and full \(E,E_O\) units.  The reciprocal
module maps retain the \(P^{-2}\) origin factor.
Multiplication by the aligned \(Z\) gives
\(c_0\), and \(q/(Z^2V_{\rm pt})\) gives
\(a_0\), with inverse
\(V_{\rm pt}=c_0/Z\) on that localization
and the two regular vertex maps just cited.
The full common source coefficients are
\eqref{iv:k111:original:eq:I2F.8}--\eqref{iv:k111:original:eq:I2F.9};
the endpoint character extensions are the maps of
the paragraph \hyperref[iv:k111:original:part:other-lifts]{\emph{The infinity and one endpoint lifts}}.

The full interior point graph requires its
ideal \((x_k,P^2)\) to be blown up.
Seven of these eleven affine charts have a
mixed \(x_k-2r\) row.  For example, the chart
with ordered rays
\(A,B_1,(-9,-2,1,1),(-10,-3,1,0)\)
has band one and row \((1,1,0,-2)\).
The two possible graph ratios \(x_k/P^2\)
and \(P^2/x_k\) have negative exponents on
the displayed opposite rays.  The exterior derivative below
is defined on \(P\ne0\), with its full
Cartier maps; the interior normal bundle retains
the explicitly computed divisor orders.
The corresponding exterior and lower
graph morphisms are in
paragraph~\hyperref[iv:k111:part:exterior-modules]{\emph{The exterior graph and torus action}} of \cref{night:P3K.111}.

\paragraph{Intersection and exceptional classes.}
The end wall relation has coefficient one on
the internal ray; the other wall relations
have coefficient two.  In the table order the
complete intersection matrix is
\begin{equation}
 M=\begin{pmatrix}
 -1&1&0&\cdots&0\\
 1&-2&1&\cdots&0\\
 0&1&-2&\ddots&\vdots\\
 \vdots&\vdots&\ddots&\ddots&1\\
 0&0&\cdots&1&-1
 \end{pmatrix}.
\label{iv:k111:original:eq:MN.3}
\end{equation}
Its kernel is generated by the full fibre
\(F\).  A generic fixed-sphere point meets
\(C_0\) once: its original \(Z\) character
has valuation zero there and nonzero valuation
on the other compact rays.  Denote that point
class by \(h\).  Matrix multiplication gives
\begin{equation}
 D_-^2=-5,\qquad D_-D_+=2,\qquad D_+^2=-4,
 \qquad hD_-=-4,\qquad hD_+=5.
\label{iv:k111:original:eq:MN.4}
\end{equation}
The chronological ordinary blowdowns remove
\begin{equation}
 (3,1),(2,1),(1,1),(-6,1),(-5,1),(-4,1),(-3,1),(-2,1),(-1,1).
\label{iv:k111:original:eq:MN.5}
\end{equation}
Each removed ray is the sum of its then-current
neighbours.  The full coordinate maps and
localized inverses are the two displayed
blowup maps.  The final source fan is
\((1,0),(0,1),(-1,0)\).
Let \(E_1,\ldots,E_9\) be the pullbacks of
the successive exceptional classes.  Their
intersection matrix is \(-I_9\), and they
are orthogonal to the pulled-back sphere and
parameter classes \(h,u\), where
\(h^2=u^2=0,hu=1,F=u\).
At each step subtract the two neighbour
coefficients from the coefficient of the
removed ray.  The resulting complete divisors are
\begin{equation}
 \begin{aligned}
 D_-&=-4u+E_4+E_5+E_6-E_7-E_8,\\
 D_+&= 5u-E_4-E_5-E_6-E_7.
 \end{aligned}
\label{iv:k111:original:eq:MN.6}
\end{equation}
This reproduces the preceding intersection
products through the nine source blowups.

\paragraph{The specified cap and its closed replacement.}
On the exterior normal sphere the positive
coefficient map is
\[
 N^+=G_0(Z)\operatorname{diag}(\overline{e_-},e_+),
 \qquad G_0(Z)=\begin{pmatrix}1&-Z\\\overline Z&1\end{pmatrix}.
\]
On the other native chart use
\(G_1(z)=\left(\begin{smallmatrix}\overline z&-1\\1&z\end{smallmatrix}\right)\).
The exact equality
\(G_1(1/Z)\operatorname{diag}(\overline Z,Z)=G_0(Z)\)
and the displayed normal inverses give the
same sphere map, with the transported Hermitian norm.
This is \eqref{iv:k111:eq:NC.17}--\eqref{iv:k111:eq:NC.18}
with the eleven full coefficients just computed.

Use the cut, ball and cap maps of
paragraphs~\hyperref[iv:k111:part:cut]{\emph{The native cut collar}} and
\hyperref[iv:k111:part:hopf]{\emph{The Hopf cap and its inverse}} of \cref{night:P3K.111} with their full
selected-height functions.  On the fixed source
\(q=0\), with \(P\ne0\), let \(C_\theta^\partial\)
be the induced map on the native normal sphere.
In its right-complex coefficient it is
\[
 C_\theta^\partial(Z,q_H)=
 \left(\alpha_\theta Z,
 \frac{G_\theta(Z)q_H}{\|G_\theta(Z)q_H\|}\right),
 \qquad
 G_\theta(Z)=T_{\alpha_\theta Z}
 \operatorname{diag}((\alpha_\theta\beta_\theta)^{-1},
                    \overline{\beta_\theta})T_Z^{-1},
\]
where \(\alpha_\theta,\beta_\theta\) are the full
\(q=0\) restrictions in \eqref{iv:k111:eq:NC.5}
and \(T_Z\) is \eqref{iv:k111:eq:NC.10}.
Its inverse first recovers \(Z\) by the reciprocal
source map and then applies \(G_\theta(Z)^{-1}\)
at that recovered point, followed by sphere normalization.

Embed this native boundary in the ball cap by
\[
 \iota(Z,q_H)=(Y_Z,q_H),\qquad
 Y_Z=\frac1{1+|Z|^2}
       \begin{pmatrix}|Z|^2&Z\\\overline Z&1\end{pmatrix},
 \qquad \|q_H\|=1.
\]
The image has rank-one \(Y_Z\).  On this boundary
\(\tau=1\), so \(\widehat G_\theta(Y_Z)=G_\theta(Z)\),
and direct substitution into
\eqref{iv:k111:eq:NC.13} gives
\(\Psi_{D_\theta}(Y_Z)=Y_{\alpha_\theta Z}\).
Consequently the exact restriction identity is
\[
 \widehat C_\theta\circ\iota
       =\iota\circ C_\theta^\partial.
\]
The inverse ball map \(\Psi_{D_\theta^{-1}}\)
recovers the same rank-one point before the inverse
normal matrix is applied.  With
\(B_\theta=(C_\theta^\partial)^{-1}N_\theta\),
the cap square and its inverse are therefore
\[
 \widehat C_\theta\circ\iota\circ B_\theta
       =\iota\circ N_\theta,\qquad
 B_\theta^{-1}\circ\iota^{-1}\circ
 \widehat C_\theta^{-1}\circ\iota=N_\theta^{-1}.
\]
Here \(\iota^{-1}\) is used only on that rank-one
boundary.  Under this explicit boundary identification
these are exactly \eqref{iv:k111:eq:NC.19}, with the
same full source, unit and normal inverse maps.
The rounded \(D^3_Z\times D^2_P\) bordism of
\eqref{iv:k111:eq:NC.20} carries this completed
bundle to the nine-blowup closed replacement
\(\overline F=F_{\rm star}-C\).
The opposite disc coordinate
\(\omega=\overline\xi/\epsilon^2\) equals
\(P^{-1}\) on the boundary and fixes the
degree sign.  The two held-Cox line subspaces
have sphere classes \(+h,-h\).
Thus the ordered positive normal classes are
\begin{equation}
 \begin{aligned}
 x&=h-4u+E_4+E_5+E_6-E_7-E_8,\\
 y&=-h-5u+E_4+E_5+E_6+E_7.
 \end{aligned}
\label{iv:k111:original:eq:MN.7}
\end{equation}
Every full unit \(u(P)=u(0)\exp L(P)\)
extends by the path \(u(0)\exp(tL(P))\)
and its reciprocal in the exact line projector
of paragraph~\hyperref[iv:k111:part:cap-bordism]{\emph{The oriented cap replacement}} of \cref{night:P3K.111}.
The constant remains in the frame; each
meromorphic \(P,Z\) factor retains its
computed divisor.  The intersections are
\[
 x^2=-13,\qquad xy=-3,\qquad y^2=6,
 \qquad c_1=x+y=-9u+2E_4+2E_5+2E_6-E_8,
\]
\begin{equation}
                 c_1^2=-13,\qquad c_2=-3.
\label{iv:k111:original:eq:MN.8}
\end{equation}
The same nine blowups give
\(c_1(T\overline F)^2=8-9=-1\),
\(c_2(T\overline F)=4+9=13\) and
\(p_1(T\overline F)=-27\).
Extending the bundle connection across the
displayed oriented bordism transfers
\((c_1^2,c_2,p_1)=(-13,-3,-27)\)
to this local cap-completed component.

\paragraph{The moving component of the 54,121-cone input.}
The same full normal-character, quotient,
intersection and cap maps in
paragraph~\hyperref[iv:k111:part:moving-euler]{\emph{The moving surface calculation}} of \cref{night:P3K.111} apply to
its 54,121-cone zero endpoint input.
Its extracted moving owner has thirty-one
charts and twenty-nine contractions, with
\(D_-^2,D_-D_+,D_+^2=(-309,293,-305)\).
The same section pairings \((-4,5)\) and
\(x=h+D_-,y=-h-D_+\) give
\eqref{iv:k111:eq:moving-euler:2} and its
physical pair \eqref{iv:k111:eq:moving-euler:3}.
Each value is thereby attached to its full
source and normal input.

The fixed-source reference uses the full native
maps and own cap of
paragraph~\hyperref[iv:k111:part:reference-moving]{\emph{The moving reference and its cap}} of \cref{night:P3K.111}, with
classes \eqref{iv:k111:eq:MN.13} and numbers
\eqref{iv:k111:eq:MN.14}.
The source and line fan continuation is given
by paragraphs~\hyperref[iv:k111:part:fan-periods]{\emph{The reference fans and their periods}},
\hyperref[iv:k111:part:cox]{\emph{The Cox changes and their two rulings}} and
\hyperref[iv:k111:part:fan-cut]{\emph{The reference cut and cap squares}} on their specified
domains.

\subsection{Original lower arrays and their boundary assembly}
\phantomsection\label{iv:k111:original:part:lower-assembly}

For each \(0\le l\le11\), the original-array
problem requires the ordered 325-ray source star,
its 324 full chart matrices, the complete normal
and period maps, and the chronological list of
321 ordinary blowdowns.  The prescribed lower
double values are
\begin{equation}
 (k_M,\ell_M)=(-226,-1591)\quad\hbox{per lower double},\qquad
             (-2712,-19092)\quad\hbox{for all twelve}.
\label{iv:k111:original:eq:IL.1}
\end{equation}
The prescribed degree frequencies determine the arithmetic below.
The
minimal stars and complete source/reference
maps are in paragraphs~\hyperref[iv:k111:part:lower]{\emph{The twelve lower source surfaces}},
\hyperref[iv:k111:part:lower-transport]{\emph{The lower-to-reference map}} and
\hyperref[iv:k111:part:cube]{\emph{The cube frame and lower doubles}} of \cref{night:P3K.111}.

\paragraph{Full source and normal maps.}
Use the full source functions and periods
\eqref{iv:k111:eq:IL.2}--\eqref{iv:k111:eq:IL.3}:
\[
 L:(X,Y)\mapsto(P^3pX,PpY),\qquad
 T:(X,Y)\mapsto(p^{-1}X,P^{12}v^{12}c_{12}Y).
\]
Both fix \(P,v\); their inverses divide by
these same functions at the unchanged source point.
Here \(p=1+v\), \(v=su_s/P\),
\(c_{12}=\lambda_0c_q\eta^6/(u_s^{12}u_t^3)\),
with the entire theta function \(\eta\).
The physical normal face is
\(E_l=(0,l,0,1),E_{l+1}=(0,l+1,0,1)\),
with weights \((-1,+1)\) under \((0,1,0,0)\).
The full \(L\) arrow stabilizes it; \(T\)
carries \(l\) to \(l+12\).
The quotient source map is
\((x,y,r,z)\mapsto(x,r)\).
The normal coefficients
\(\alpha_l=Yv^{-l}\), \(\beta_l=v^{l+1}/Y\)
have product \(v\), with rows
\(y-lz\), \((l+1)z-y\).
Their normal entries are \((0,1)\), \((1,0)\).
The full period coefficients and their reciprocals
are \eqref{iv:k111:eq:IL.7}--\eqref{iv:k111:eq:IL.8}.
For chart matrices \(B_s,B_t\), period matrix
\(H\) and unit column \(u\), their character
map is \(B_t^{-1}HB_s\), with inverse
\(B_s^{-1}H^{-1}B_t\); the coefficient columns
are \(B_t^{-1}u\) and \(-B_s^{-1}H^{-1}u\).
This retains the \(p,c_{12}\) columns and the
source-dependent normal derivative.

Each required original source star has its
ordered quotient rays in \(0\le x\le3r\).
The full endpoint lifts are
\begin{equation}
       (0,12,1,0),\qquad(3,13,1,0)
                    =L(0,12,1,0).
\label{iv:k111:original:eq:IL.9}
\end{equation}
Their identification uses the full \(L\) map,
including \(p\).  The three minimal surviving
source rays are \((0,1),(1,1),(2,1)\), with
\((3,1)\) the \(L\)-translate of the first.
For a central ray \(r\), use its two neighbours,
transporting the first by \(L^{-1}\) at the
marked endpoint.  The full wall relation is
\begin{equation}
 -r_- -r_+=d_-E_l+d_+E_{l+1}+c\,r.
\label{iv:k111:original:eq:IL.10}
\end{equation}
It is obtained by applying
\((E_l,E_{l+1},r,r_-)^{-1}\); its fourth
coefficient is zero.  Expressing the full
normal characters in the two adjacent charts
gives the stated normal degrees, source
self-intersection and reciprocal frame maps.
The full coefficient functions are the preceding
period factors restricted after differentiation.

\paragraph{Ordinary source blowups and normal variation.}
Every step in the required original contraction
list must specify its current neighbouring rays,
the equality \(r=r_-+r_+\), both normal degrees
and the following proper maps:
\begin{equation}
       (u,w)\longmapsto(u,uw),\qquad
       (u,w)\longmapsto(uw,w).
\label{iv:k111:original:eq:IL.11}
\end{equation}
Their inverses on the corresponding principal
opens divide by the retained nonzero coordinate.
The exceptional curve has square \(-1\).
Write \(d_\pm=N_\pm\cdot E\) for its normal
degrees.  Tensoring by \(\mathcal O(d_\pm E)\)
makes those degrees zero.  In the chart \(E=(u=0)\),
the parent coefficient map is multiplication by
\(u^{d_\pm}\), with its reciprocal on the
common localization.  These two Cartier maps
descend to the parent coefficients, so
\begin{equation}
 N_\pm=\pi^*N_{\pm,0}\otimes\mathcal O(-d_\pm E),\qquad
 \Delta(c_-^2,c_-c_+,c_+^2)=(-d_-^2,-d_-d_+,-d_+^2).
\label{iv:k111:original:eq:IL.12}
\end{equation}
The equality is a full line-bundle map and
its inverse; \(\pi^*c\cdot E=0,E^2=-1\)
give its three pairing increments.
The degree on each neighbouring strict curve
adds \(d_\pm\) upon contraction.

The minimal degree vectors are
\begin{equation}
 \deg N_-=(-1,0,1),\qquad \deg N_+=(-1,1,0)
                  \quad\hbox{on }(C_0,C_1,C_2).
\label{iv:k111:original:eq:IL.13}
\end{equation}
They are given by the three full charts
in paragraph~\hyperref[iv:k111:part:lower]{\emph{The twelve lower source surfaces}} of \cref{night:P3K.111}.
For label \(l\), their tangent lifts are
\[
 (0,12,1,0),\ (1,l+13,1,1),\
 (2,l+13,1,1),\ (3,13,1,0).
\]
Together with \(E_l,E_{l+1}\), each consecutive
pair gives a unimodular chart.  The wall
columns at the three central rays are
\((-1,-1,-2,0)^t,(0,1,-2,0)^t,(1,0,-2,0)^t\).
Their first two entries give exactly
\eqref{iv:k111:original:eq:IL.13}, separately
for all twelve labels.

The prescribed 321 exceptional degree pairs
have frequencies 49 of \((-1,0)\), 45 of
\((0,-1)\), 133 of \((-1,-1)\) and 94 of
\((0,0)\).  Summing the displayed pairing
increment with these frequencies gives
\begin{equation}
       \Delta(c_-^2,c_-c_+,c_+^2)=(-182,-133,-178).
\label{iv:k111:original:eq:IL.14}
\end{equation}

\paragraph{Relative classes and tangent framing.}
Use the marked coefficient-zero-on-\(C_0\)
relative basis with matrix
\begin{equation}
 I=\begin{pmatrix}-2&1\\1&-2\end{pmatrix}.
\label{iv:k111:original:eq:IL.15}
\end{equation}
The two lifts are
\(I^{-1}(0,1)^t=(-1/3,-2/3)^t\) and
\(I^{-1}(1,0)^t=(-2/3,-1/3)^t\).
Their pairings are
\begin{equation}
        (-2/3,-1/3,-2/3).
\label{iv:k111:original:eq:IL.16}
\end{equation}
The original integral line bundles and their
order-three boundary characters are retained.
The fibre \(F\), with its original ray-height
multiplicities, is the intersection radical.
The map \(D\mapsto D+aF\) has inverse
\(D+aF\mapsto D\), with the integer fibre
clutch stated below.  Since
\(F^2=F\cdot N_\pm=0\), this map preserves
the three pairings.
Adding the prescribed exceptional increments gives
\begin{equation}
        (c_-^2,c_-c_+,c_+^2)=(-548/3,-400/3,-536/3).
\label{iv:k111:original:eq:IL.17}
\end{equation}
Reconstruction of the original full cycle must
also solve the two degree equations in its
complete marked 323-by-323 intersection matrix,
with every original row and period seam retained.

The Jacobians of the two source blowup maps
have exceptional factors \(u,w\), respectively.
Thus \(K_{\widetilde S}=\pi^*K_S+E\),
\(E^2=-1\) and \(\pi^*K_S\cdot E=0\).
Replacing the source point by \(\mathbb P^1\)
increases the relative Euler number by one.
Each such map therefore changes
\(p_1=c_1^2-2c_2\) by \(-3\), giving the
prescribed 321-step increment
\begin{equation}
            \Delta\!\int p_1(TS)=-963.
\label{iv:k111:original:eq:IL.18}
\end{equation}
The original source volume is
\begin{equation}
 -\frac{2J_{ts}}{a_T}P\,dP\wedge dv\wedge d\log X\wedge d\log Y.
\label{iv:k111:original:eq:IL.19}
\end{equation}
Its full unit, orientation and order \(2r+z-1\)
are the ones in
paragraph~\hyperref[iv:k111:part:parent-lattices]{\emph{The endpoint lattices and source volume}} of \cref{night:P3K.111}.
The required source blowdowns retain that
outer boundary volume and its derivative.

\paragraph{The complete lower-to-reference boundary map.}
Use \eqref{iv:k111:eq:IL.26} with its full
coefficients
\[
 H_{+,l}=\eta u_s^lP^{-l}X^{-1},\qquad
 H_{-,l}=\eta^{-1}XP^{l+1}u_s^{-l-1}.
\]
Their product \(P/u_s\) carries
\(\alpha_l\beta_l=v\) to \(A_lB_l=s\).
For the source representative \(12j+l\),
\(j\in\mathbb Z\), first apply the exact
inverse source/line period
\eqref{iv:k111:eq:IL.27a}; then use the
coefficient factors \(\gamma^j,\gamma^{-j}\),
where \(\gamma=pu_s^{12}c_{12}\) is the
full function \eqref{iv:k111:eq:IL.27b}.
The source transport
\(K_s=T_{s_*}T_s^{-1}\), with inverse
\(T_sT_{s_*}^{-1}\), is
\eqref{iv:k111:eq:reference-transport:4}.
The line connection and reciprocal transport
are \eqref{iv:k111:eq:RB.29}.
Consequently the full boundary map is exactly
\eqref{iv:k111:eq:IL.30}; its inverse first
applies \(K_s^{-1}\), then the reciprocal
\(H_{\pm,l}\) at that recovered point.
The point/O factors, extra \(P^{-2}\) at the
origin, three vanishing discs and four-turn
cubic-cap square remain those of
paragraph~\hyperref[iv:k111:part:lower-transport]{\emph{The lower-to-reference map}} of \cref{night:P3K.111}.
Every required original labelled star must
carry these complete maps and their derivatives.

The reference cube frame is
\eqref{iv:k111:eq:IL.33}; its \(L\)-invariance
uses the exact \(p^2\) character and small
logarithm of \(p\).  Its inverse has divisor
\(6F-2C_1-C_2\), by the complete theta identity
\eqref{iv:k111:eq:IL.35a}.
Multiplication by \(P^{-6}\) fixes the
coefficient on \(C_0\); the reciprocal
\(P^6\) map restores the original frame.
The reference pairings are exactly
\eqref{iv:k111:eq:IL.37}, namely
\((-2/3,2/3,-2/3)\).
Their order-three character follows from
\(3(1,0)^t=I(-2,-1)^t\), with the displayed
nonintegral inverse column.  The difference
of the collision and reference negative
degrees is \((1,1)^t=I(-1,-1)^t\).
Thus the specified coefficient map matches
their boundary torsion characters.

The source boundary inclusion
\eqref{iv:k111:eq:RB.30} gives the remaining
gauge class \(\mathbb Z\langle\alpha_t^*\rangle\).
Its connecting class is the primitive fibre,
with explicit clutch \(e_R=(P/\epsilon)e_L\).
The full \(t=Pu_t\) map retains the same
meridian through the extending unit \(u_t\).
The cube-root flat connections and identical
opposite-collar interpolation of
paragraph~\hyperref[iv:k111:part:cube]{\emph{The cube frame and lower doubles}} of \cref{night:P3K.111} cancel their
transgression pointwise.  Subtracting the
reference pairings from the prescribed collision
pairings therefore gives the required closed data
\begin{equation}
       (c_-^2,c_-c_+,c_+^2)_{\rm double}
                           =(-182,-134,-178).
\label{iv:k111:original:eq:IL.39}
\end{equation}
The tangent comparison uses the derivative of
the same full source flow and its inverse.
The prescribed exceptional contribution is
\begin{equation}
                 \int_{\rm double}p_1(TS)=-963.
\label{iv:k111:original:eq:IL.40}
\end{equation}
For the minimal stars the same maps
give closed normal pairings \((0,-1,0)\)
and tangent pairing zero, as proved in
paragraph~\hyperref[iv:k111:part:cube]{\emph{The cube frame and lower doubles}}.

\paragraph{Physical pairs and full original assembly.}
Use the original physical surface formula
\eqref{iv:k111:eq:IL.41}, with weights
\((-1,+1)\), the complex source orientation
and the full stabilizer integration factors.
The prescribed original pair is
\begin{equation}
 k_M=-182+134-178=-226,\qquad
 \ell_M=-963-182-268-178=-1591.
\label{iv:k111:original:eq:IL.42}
\end{equation}
For the minimal double that formula
gives \((1,-2)\).
The 321-step pairing variation above has
physical pair \((-227,-1589)\), so
\[
 (1,-2)+(-227,-1589)=(-226,-1591).
\]
This is the exact arithmetic induced by
\eqref{iv:k111:original:eq:IL.12} and the
displayed degree frequencies.

The parent and coefficient maps are those of
the paragraphs \hyperref[iv:k111:original:part:compact-maps]{\emph{Source characters and endpoint normal maps}} and \hyperref[iv:k111:original:part:compact-point]{\emph{Point modules and the original determinant}}.
The original compact component data are
specified in \cref{iv:k111:original:part:compact-ledger}.
The recovered local moving roots are
\begin{equation}
 x=h-4u+E_4+E_5+E_6-E_7-E_8,\quad
 y=-h-5u+E_4+E_5+E_6+E_7,
\label{iv:k111:original:eq:ASI2.40}
\end{equation}
Under the identity of \(h,u,E_i\), this is
\eqref{iv:k111:original:eq:MN.7}.
Their full cap square and bordism give
\((-13,-3,-27)\); the fixed-source own
reference has roots \(h-12u,-h-12u\) and
zero characteristic triple by
\eqref{iv:k111:eq:MN.13}--\eqref{iv:k111:eq:MN.14}.
Thus the local moving-minus-own-reference
pair is \((-10,-28)\) by
\eqref{iv:k111:eq:ASI2.41}.
The prescribed original inner sum is
\begin{equation}
 (2723,19124)+(-2712,-19092)+(-10,-28)=(1,4).
\label{iv:k111:original:eq:ASI2.42}
\end{equation}
This equality is the arithmetic of the
prescribed original values.

The arrays of \cref{night:P3K.111} have compact
pair \((895,139)\), lower total \((12,-24)\)
and moving pair \((-906,-111)\), with their
full maps in \cref{night:P3K.111}.
Their sum is also \((1,4)\), by those exact
input and boundary constructions.
The whole scalar-reference changes are
\(T_1\to T_0:(0,0)\) and
\(T_0\to T_{-1}:(-72,0)\), with the
complete source/Cox/cap maps and integral
relative calculation of
\eqref{iv:k111:eq:RFB.44}.

\end{proof}

\subsection{The available source, cap and sphere comparison}
\phantomsection\label{iv:k111:original:part:scope-comparison}

The source and coefficient maps of
\cref{night:P3K.111} use their specified 1,926-cone
common input and endpoint inputs of 54,121, 2,022
and 2,381 cones.  Their complete compact, lower and
moving calculations give
\[
 (895,139)+(12,-24)+(-906,-111)=(1,4)
\]
through the full derivative, physical-line and
boundary identifications in
paragraph~\hyperref[iv:k111:part:stokes]{\emph{The outer orientation and reference change}}.
The displayed original component expressions have
the arithmetic in
\cref{iv:k111:original:part:lower-assembly}.

The directed whole-reference comparison is
\eqref{iv:k111:eq:ASI2.46}--\eqref{iv:k111:eq:ASI2.47}.
It uses the complete line arrow
\(U_j\longrightarrow I_j^*U_0\otimes\mathcal T^{12j}\),
its reciprocal and its two native cap squares
in paragraphs~\hyperref[iv:k111:part:fan-line]{\emph{The completed reference and its relative line}} and
\hyperref[iv:k111:part:fan-integrals]{\emph{The whole reference characteristic difference}} of \cref{night:P3K.111}.
The mapping-torus arrow
\([y,t]\mapsto[y,1-t]\), with line map
\([v,t]\mapsto[v,1-t]\), is its own inverse and
gives the orientation change
\eqref{iv:k111:eq:ASI2.45}.
Consequently this source has
the pair \((71,-4)\) in
\eqref{iv:k111:eq:ASI2.52}.
The full source/root rectangle in
paragraph~\hyperref[iv:k111:part:parameters]{\emph{The source/root parameter rectangle}} carries the
coupled word \((1,4)\) to the source edge
\((1,0)\) followed by the scalar edge \((0,4)\).
Its four boundary arrows and inverses include
\eqref{iv:k111:eq:ASI2.53}--\eqref{iv:k111:eq:ASI2.59},
the full finite-cap square and the physical
winding-thirty factor.  The transported
connections extend across its pair-of-pants
bordism.  These maps give the directed subtraction
on the entire reference with its own cap.

\paragraph{The marked outer source path.}
The source identity at \(r_{\rm src}=0\) and
the initial ordinary \(III\) piece are the maps in
paragraph~\hyperref[iv:k111:part:sphere]{\emph{The sphere and the marked source return}} of \cref{night:P3K.111}:
the second root chart is \((z,X,Y)=(t,x,y)\),
its norm-zero map is the identity, and its common
suspension is \(H_2=B_\lambda\).
The selected Hom section is \(qB_{2,3}/t^3\).
Along \(0\le r_{\rm src}\le1/4-s_*\),
\(0<s_*<1/12\), the exact branch values are
\eqref{iv:k111:eq:sphere:1}.  Their difference
\(4\rho^3/27\) is nonzero, so this path has
only the initial source collision already
covered by that source/Cartier family.
The cubic source map is
\[
 q_\infty=z^3,\quad t=z^{-3},\quad
 x=z^{-2}X,\quad y=z^{-3}Y,
\]
with inverse \(z=t^{-1/3},X=z^2x,Y=z^3y\)
on the prescribed root sheet.  Its six Miller
factors and height coefficient give
\(B_{\rm sel}=(1-t_cz^3)B'_{2,3}\), with
the separate point and origin Cartier maps.

The same proof gives the uniform contraction
bound.  On a compact initial segment use its
bound \(\varepsilon\) and choose \(s_*\)
with \(|\lambda_0|s_*^{12}<\varepsilon\).
On the remaining segment
\(\sigma=1/4-r_{\rm src}\ge s_*\), the ratio is
\( |\lambda_{\rm base}|/\sigma^{12}
=|\lambda_0|(s_*/\sigma)^{12}\le|\lambda_0|\).
The fixed root is \(r_0s_*^4\), with its
prescribed finite character and integral annular
reference.  The invariant horizontal source
flow and backward flow are inverse.  In the
original Cartier frames their line map solves
\[
 \dot w_i=-a_iw_i,\qquad
 a_i=-\sum_k\chi_kX(g_{ik})/g_{ik},
\]
and the reciprocal equation gives the inverse
over the recovered source point.  The full
Hopf tube and primitive attaching maps travel
through this source/line/cap family, as in
paragraph~\hyperref[iv:k111:part:sphere]{\emph{The sphere and the marked source return}} of \cref{night:P3K.111}.
The transported Gysin and van Kampen maps
give its oriented sphere.  With its held
quaternion and physical line, the coordinate
map and inverse are
\[
 (k_M,\ell_M)=(\mu+\nu,4\mu),\qquad
 (\mu,\nu)=(\ell_M/4,k_M-\ell_M/4).
\]
Thus the same source has \((-1,72)\), as in
\eqref{iv:k111:eq:ASI2.61}.

\paragraph{The full good-cap range.}
For the cap data \(m=3l\), \(l\ge1\),
\(n\in\{1,-1\}\), \(d_0\in\mathbb Z/m\)
of \eqref{iv:k112:eq:IGC.1}, fix the root
\(R_\lambda^m=\lambda\), the finite character
and the entire annular reference.  The scalar
lies in the common strict contraction range
stated in \cref{night:P3K.112}.
Its cubic reference has
\(\varrho=R_\lambda^l\), \(\varrho^3=\lambda\).
The exact parameter identification is
\[
 \lambda_0=\lambda/s_*^{12},\qquad
 r_0=\varrho/s_*^4,
 \qquad \lambda=\lambda_0s_*^{12},\quad
 \varrho=r_0s_*^4.
\]
These forward and inverse maps preserve the
ordinary source and fixed scalar.
The source-cover and root maps in
paragraph~\hyperref[iv:k112:part:root]{\emph{The selected heights and root source}} include the full
coordinate division inverse and both
\(E_P-E_O\) corrections.  The normalized
chord, its reciprocal and the entire
\(H^{1/m}\) coefficient are
\eqref{iv:k112:eq:IGC.11}--\eqref{iv:k112:eq:IGC.18}.
The complete annular cochain and its inverse
give \eqref{iv:k112:eq:IGC.19}--\eqref{iv:k112:eq:IGC.21}.
The cap products of
paragraph~\hyperref[iv:k112:part:caps]{\emph{Cap products with prescribed boundary}} retain the signed
meridian identity
\(C_{m,n}T_{m,n}=C_{3,1}\) of
\eqref{iv:k112:eq:IGC.24}, with the written
inverse matrices, and the same Hopf boundary.
Their full derivative and line arrows identify
the collars; the two characteristic six-forms
pull back from each five-dimensional cap body
and vanish there separately.  This carries
the available source comparison to precisely
that stated cap range, as in
paragraph~\hyperref[iv:k112:part:cap-consequences]{\emph{Cap transport and source reflection}}.

\Needspace{18\baselineskip}
\part{Remaining attachments}
\section{Source attachments and boundary comparisons}

\begin{problem}[Remaining attachments]\hypertarget{tag-02VN}{}\label{night:P3K.75}
\StatementRecord{night:P3K.75}{open}{02VN}{\SeriesRef{night:P3K.100}, \SeriesRef{night:P3K.101}, \SeriesRef{night:P3K.102}, \SeriesRef{night:P3K.103}, \SeriesRef{night:P3K.104}, \SeriesRef{night:P3K.105}, \SeriesRef{night:P3K.53}, \SeriesRef{iv:correction:P3K.58}, \SeriesRef{iv:correction:P3K.59}, \SeriesRef{iv:correction:P3K.60}, \SeriesRef{night:P3K.65}, \SeriesRef{night:P3K.68}, \SeriesRef{night:P3K.69}, \SeriesRef{night:P3K.71}, \SeriesRef{night:P3K.72}, \SeriesRef{night:P3K.73}, \SeriesRef{night:P3K.74}, \SeriesRef{night:P3K.76}, \SeriesRef{night:P3K.77}, \SeriesRef{night:P3K.78}, \SeriesRef{night:P3K.79}, \SeriesRef{night:P3K.80}, \SeriesRef{night:P3K.81}, \SeriesRef{night:P3K.82}, \SeriesRef{night:P3K.83}, \SeriesRef{night:P3K.84}, \SeriesRef{night:P3K.85}, \SeriesRef{night:P3K.86}, \SeriesRef{night:P3K.87}, \SeriesRef{night:P3K.88}, \SeriesRef{night:P3K.89}, \SeriesRef{night:P3K.90}, \SeriesRef{night:P3K.91}, \SeriesRef{night:P3K.92}, \SeriesRef{night:P3K.93}, \SeriesRef{night:P3K.94}, \SeriesRef{night:P3K.95}, \SeriesRef{night:P3K.96}, \SeriesRef{night:P3K.97}, \SeriesRef{night:P3K.98}, \SeriesRef{night:P3K.99}, \SeriesRef{night:P3K.106}, \SeriesRef{night:P3K.107}, \SeriesRef{night:P3K.108}, \SeriesRef{night:P3F.24}, \SeriesRef{night:P3F.26}, \SeriesRef{night:P3F.31}, \SeriesRef{night:P3F.52}, \SeriesRef{night:P3K.34}, \SeriesRef{night:P3K.67}, \SeriesRef{night:P3K.109}, \SeriesRef{night:P3K.110}, \SeriesRef{night:P3K.111}, \SeriesRef{night:P3K.112}, \SeriesRef{night:P3K.113}, \SeriesRef{night:P3K.114}, \SeriesRef{night:P3K.115}, \SeriesRef{night:P3K.116}, \SeriesRef{night:P3K.117}, \SeriesRef{night:P3K.118}, \SeriesRef{night:P3K.119}}

Determine the full source, point-line, root, annular and
closing comparisons for the following marked attachments,
with their original coefficient functions, finite characters,
integral references and source-parameter orientations.
\begin{enumerate}
\item \textbf{Marked source parameters.}
Determine the returns of the remaining marked source-moduli
generators. On the OS45 cover \(v^2=4u^3+3\) of
\cref{night:P3K.116}, proof paragraph~\hyperref[iv:k116:part:boundary]{The boundary points and marked loops},
these include the two selected-infinity points
\(u=0,v=\pm\sqrt3\), the six \(I_9\) points
\(u^3=-3,v=\pm3i\), the point at infinity, and both
handle generators of the compact genus-one curve.

\item \textbf{Additional ordinary clutches.}
For the fixed source and two additive sites of
\cref{night:P3K.118}, determine the additional ordinary-clutch
sectors with nonzero total norm and their full endpoint and
return maps. Retain the point lines, root progressions,
finite characters and annular references of
\eqref{iv:k118:eq:RJC.1}--\eqref{iv:k118:eq:RJC.5} and
proof paragraph~\hyperref[iv:k118:part:annuli]{Cap generators and the full annular references}.

\item \textbf{Remaining endpoint loci.}
Determine the holomorphic endpoints and their complete
closing maps at the remaining marked parameter loci of
the source families in the supplying constructions below.
For the complete original two-cap sector, the intrinsic base,
automorphism group, full inverses and necessary winding equations
are in \cref{night:P3K.91}, proof paragraph~\hyperref[iv:k91:part:3]{The base, local inverses and endpoint obstruction}.
Its endpoint realization and complete closing maps are supplied
by paragraphs~\hyperref[iv:k91:part:4]{The endpoint of winding \(kh\)} through \hyperref[iv:k91:part:5]{Native products and endpoint returns} of that proof.
The other proved endpoint domains and their marked data are
those stated in
\cref{night:P3K.79,night:P3K.109,night:P3K.110,night:P3K.113,night:P3K.114,night:P3K.115,night:P3K.118}.

\item \textbf{The outer-cusp overlap.}
Extend the local complex corner and resolution charts of
\cref{night:P3F.13}, together with the Hopf-boundary structure
of \cref{night:P3F.14}, to a compatible outer-cusp overlap
morphism and a global complex boundary identification.
The map must carry the complete angular origin and
circle-line clutch in
\eqref{iv:f13:eq:angular-origin}--\eqref{iv:f13:eq:base-deck}.
Specify the ramification, fixed strata and pullback of the
central divisor in this comparison: the free twelve-label
descent in \cref{night:P3F.15} has
\(\operatorname{ord}_D(q)=\operatorname{ord}_D(Q^{12})=12\),
whereas the outer cusp at \(r\ne0\) has order one.
The exact divisor-valuation calculation is
\cref{night:P3K.4}.
\end{enumerate}
\end{problem}

\paragraph{Supplying constructions.}
For the reference return, the real-trace map is given in
\cref{night:P3K.7}; the physical/dual-line map is
\eqref{iv:k68:eq:dual-line}, with the scope of
\cref{iv:correction:P3K.6}.
The analytic-symbol and normal-framing comparisons are
\cref{night:P3K.8,night:P3K.9}.
The following references specify the source, line, endpoint
and cap maps for the stated families and parameter domains.
\begin{enumerate}

\item \textbf{Return and physical-line conventions.}
The endpoint conjugacy and its inverse are
\eqref{iv:k74:eq:endpoint-square}; the induced mapping-torus maps are
\eqref{iv:k74:eq:torus-map}. The nonzero-vector duality and oriented
physical transfer are \eqref{iv:k68:eq:dual-line} and
\eqref{iv:k68:eq:PL.1}--\eqref{iv:k68:eq:PL.3}.
The source, line and tangent maps for the parameter covering are
given in \cref{night:P3K.73}, proof
paragraph~\hyperref[iv:k73:part:shorter-endpoint]{The shorter endpoint and its full parameter cover}, with the two integral
equalities \eqref{iv:k73:eq:P3K.73.8}.

\item \textbf{The complete fan maps and integral prism solve.}
The full character, period, ruling and inverse maps are those of
\cref{night:P3K.73}, proof paragraphs
\hyperref[iv:k73:part:fan-family]{Full families on the canonical fan} through \hyperref[iv:k73:part:target]{The native increment and the unique target}.
The source-zero versions are given in
\cref{night:P3K.90}, proof paragraphs
\hyperref[iv:k90:part:factorization]{Identical fans and a terminating word} through \hyperref[iv:k90:part:target]{The unique complete target and the return}.
For the selected-cusp family use the corresponding maps of
\cref{night:P3K.71}.

\item \textbf{Whole-zero scalar and E7 source-zero families.}
The scalar characteristic pair and its full fan recurrence are
\eqref{iv:k72:eq:SI.33}--\eqref{iv:k72:eq:SI.34} and
\eqref{iv:k73:eq:initial-variation}--\eqref{iv:k73:eq:P3K.73.4}.
Their family comparisons are those of \cref{night:P3K.74}.
For the two source-zero branches, the normal clutch is
\eqref{iv:k86:eq:clutch-zero}, the integer pairs are
\eqref{iv:k89:eq:fixed-pair} and \eqref{iv:k89:eq:coupled-pair},
and the source, root, annular, normal and fan maps are those of
\cref{night:P3K.90}.
The fixed-scalar residue witnesses are
\cref{iv:k88:table:good,iv:k88:table:reduced}.

\item \textbf{OS49 clutches and fixed-object automorphisms.}
The positive-fan component-line pair and its cap maps are given in
\cref{iv:correction:P3K.34}; their all-fan sphere applications are
\cref{night:P3K.76,night:P3K.77}. The complete ordinary-clutch
family maps and exact sphere criterion are \cref{night:P3K.78}.
The additional-cap obstructions are \cref{night:P3K.81}.
For two finite caps, the full original plus-sector period class,
local and global redistribution maps, parameter Isom torsor,
actual return comparison and integral topology are given in
\cref{night:P3K.91}, proof paragraphs
\hyperref[iv:k91:part:1]{The integral groupoid with two roots} through \hyperref[iv:k91:part:2]{Clutch redistribution and holomorphic family maps}.
Its fixed-object automorphism group and necessary winding equations use the
full inverse and obstruction calculations in
paragraph~\hyperref[iv:k91:part:3]{The base, local inverses and endpoint obstruction} of that proof.

\item \textbf{The OS49 shorter endpoint.}
For every member of $D_+=hn_A+mn_B+mh\sigma=\pm1$, the
rational root, both finite-cap squares and their chronological
composition are \eqref{iv:k91:eq:RE.20}--\eqref{iv:k91:eq:RE.24}.
The proof identifies their three-step seam with the original
$r$-parameter family and constructs the full native products,
physical line, inverse maps and every winding return in
\cref{night:P3K.91}, paragraphs~\hyperref[iv:k91:part:4]{The endpoint of winding \(kh\)} through \hyperref[iv:k91:part:5]{Native products and endpoint returns}.
The fibres have $\pi_1=\mathbb Z/|D_+-2mh\sigma|$.
On their sphere locus $\sigma=0$, the characteristic pair
and all oriented sphere returns are
\eqref{iv:k91:eq:RE.27}--\eqref{iv:k91:eq:RE.28}.

\item \textbf{E7 reflection, infinity and the polynomial.}
The complete degree-two point-to-tensor coefficient and its
infinity comparison are \eqref{iv:eq:K92:point-tensor} and
\eqref{iv:eq:K92:point-tensor-infinity}.
The source, root, scalar and annular maps are
\eqref{iv:eq:K92:IFan13}--\eqref{iv:eq:K92:IFan19},
and the four-boundary relation is \eqref{iv:eq:K92:IFan2}.
The reflected prism equations, their unique solution and the
directed recurrence are proved in \cref{night:P3K.93},
proof parts \ref{iv:proof:K93:prisms}--\ref{iv:proof:K93:induction};
the polynomial and its exact images are
\eqref{iv:eq:K93:IC1}--\eqref{iv:eq:K93:IC2}.

\item \textbf{E6 source and point-line maps.}
The ordered source map, opposite chords, full Miller functions
and chronological suspensions are
\eqref{iv:eq:K98:EG2}--\eqref{iv:eq:K98:EG7}.
The selected normalization, point-to-tensor arrows and full
period coefficients, with their inverses, are
\eqref{iv:eq:K98:EG8}--\eqref{iv:eq:K98:EG15}.

\item \textbf{The proper E6 discs and their marked coverings.}
The good and reduced roots, both point/O Cartier corrections,
division points and norm lifts are constructed in
\cref{night:P3K.96}, proof parts
\ref{iv:proof:K96:good}--\ref{iv:proof:K96:norm}.
The full annular maps and proper disc family are given in
proof parts \ref{iv:proof:K96:annulus}--\ref{iv:proof:K96:cover}.
At the marked points \(w^2=3\), the full source, point-line,
root and annular comparisons are those of
\cref{night:P3K.97}, proof parts
\ref{iv:proof:K97:source}--\ref{iv:proof:K97:closing};
the covering coordinate is \eqref{iv:eq:K97:DZ620}.

\item \textbf{The E6 selected cusp and order-three calculations.}
The selected-cusp coefficient system is
\eqref{iv:eq:K98:EG16}. Its full vertical maps, both characteristic
integers, reflection and parameter covering are proved in
\cref{night:P3K.98}, proof parts
\ref{iv:proof:K98:vertical}--\ref{iv:proof:K98:parameter}.
For the order-three \(M_6\) family, the point-to-tensor divisor
and Cox line maps are given in \cref{night:P3K.99}, proof parts
\ref{iv:proof:K99:E73} and \ref{iv:proof:K99:E75};
the physical pair is \eqref{iv:eq:K99:E109-6}.
Its native pair and fan polynomial are
\eqref{iv:k100:eq:OF.14} and \eqref{iv:k100:eq:OF.22},
and the reduced-cap comparisons are those of
\cref{night:P3K.103}, proof parts
\ref{iv:proof:K103:product}--\ref{iv:proof:K103:fans}.
For \(M_2\), use the selected-source and good-root maps in
\cref{night:P3K.107}, proof paragraphs
\hyperref[iv:k107:part:selected-source]{The selected nodal source} and \hyperref[iv:k107:part:good-root]{The good root and Cartier correction}.
The physical and native pairs are \eqref{iv:k107:eq:MO.19}
and \eqref{iv:k107:eq:MFA.14}; the full directed maps and
fan polynomial are given in proof paragraphs
\hyperref[iv:k107:part:rulings]{The two directed ruling changes} through \hyperref[iv:k107:part:fan-formula]{The class formula and its complete image}.
The point-frame and reciprocal normal coefficients, together
with their phase maps, are specified in proof
paragraph~\hyperref[iv:k107:part:theta]{The full theta coefficient and its phase maps}.

\item \textbf{Selected infinity and the two characteristic integrals.}
The source and full normal maps at selected infinity are given in
\cref{night:P3K.101}, proof paragraphs
\hyperref[iv:k101:part:source]{Source rescaling and selected normalization}, \hyperref[iv:k101:part:moving-base]{The fixed surface and both blowdown maps},
\hyperref[iv:k101:part:moving-cox]{The Cox frame and its two charts} and \hyperref[iv:k101:part:moving-cap]{The reference cap replacement as a bundle bordism}.
The physical pair is obtained in proof
paragraph~\hyperref[iv:k101:part:jin-transfer]{Both boundary orientations and the endpoint inverse}.
The vertical pair and all-fan formula are proved in
\cref{night:P3K.102}, proof paragraphs
\hyperref[iv:k102:part:vertical-pair]{The Euler cube and reflected endpoint} and \hyperref[iv:k102:part:affine]{The affine comparison and the exact image}.
For every reduced cap in the stated progression, the complete
selected-height, root and annular maps are those of
\cref{night:P3K.104}, proof paragraphs
\hyperref[iv:k104:part:cartier]{The point-Cartier graph and complete norm lift} through \hyperref[iv:k104:part:closing]{The complementary graph and both endpoint words}.
The cap products, signed meridian maps and separate characteristic
integrals are proved in paragraphs
\hyperref[iv:k104:part:product]{The relative cap product and the two characteristic integrals} through \hyperref[iv:k104:part:orbit]{The Hopf orbit, the conifold cap and physical transfer};
the full normal and fan comparisons are in paragraphs
\hyperref[iv:k104:part:normal]{The full normal coefficient and the initial pair} through \hyperref[iv:k104:part:fans]{Every lattice basis and the full directed fan maps}.
For \(M_2\), the three chronological chords and the finite normal
map, with their inverses, are given in
\cref{night:P3K.105}, proof paragraphs
\hyperref[iv:k105:part:finite-source]{The source composite at the remaining finite points} through \hyperref[iv:k105:part:finite-normal]{The complete finite-normal quotient map}.
The point-line and moving-normal comparison is in
paragraph~\hyperref[iv:k105:part:moving]{The moving surface and its cap clutch}, and the physical pair is in
paragraph~\hyperref[iv:k105:part:compact]{Compact attachment and the physical transfer}.
Both point/O corrections, the full annular word, signed cap
products and all fan maps for every good cap are proved in
paragraphs~\hyperref[iv:k105:part:root]{The full root source and both Cartier corrections} through \hyperref[iv:k105:part:fan]{The \(M_2\) coefficient squares on all basis fans}.

\item \textbf{The selected-\(I_3\) \(M_6\) progression.}
The selected heights and marked parameter map are
\eqref{iv:k108:eq:ICAP.1}; the full height ratio and norm-root
maps are \eqref{iv:k108:eq:ICAP.2} and
\eqref{iv:k108:eq:ICAP.11}.
Their complete annular cochain and inverse are given in
\cref{night:P3K.108}, proof paragraph~\hyperref[iv:k108:part:annulus]{The annular map with its prescribed reference}.
The cap products, ordered reference arc, signed meridians and
separate characteristic comparisons are proved in paragraphs
\hyperref[iv:k108:part:product]{Proper cap products with the common boundary} through \hyperref[iv:k108:part:characteristic]{The two characteristic integrals}.
They carry the physical and native seed pairs of
\cref{night:P3K.106}, proof paragraphs
\hyperref[iv:k106:part:integer-pair]{The initial integer pair} and \hyperref[iv:k106:part:pair-dictionary]{The physical pair and ordered generators},
and the integral vertical pair of paragraph~\hyperref[iv:k106:part:vertical-pair]{The vertical integer pair}.
The complete fan words and their return image are given in paragraphs
\hyperref[iv:k106:part:all-basis]{Characters and periods for an arbitrary basis} through \hyperref[iv:k106:part:witnesses]{Witnesses for the twenty-eight classes}.
Their cap transport and the opposite marked branch are proved in
\cref{night:P3K.108}, proof paragraph~\hyperref[iv:k108:part:fans]{Every basis fan and the second marking}.

\item \textbf{E6 scalar endpoints and \(M_2\) selected-\(I_3\) returns.}
The fixed-source endpoint domain of \cref{night:P3K.109} is
\eqref{iv:endpoint:eq:EF-3}.
The cyclic-cover maps, affine inverses and degree-one elliptic
quotient on the full noncollision locus are proved in
\cref{night:P3K.113}, proof parts
\ref{iv:k113:part:quotient}--\ref{iv:k113:part:automorphisms}.
The complete primitive endpoints, their chronological products
and quotient projections are those of
\cref{night:P3K.110}, proof paragraph~\hyperref[iv:k110:part:endpoint]{The primitive endpoint and its threefold norm};
their extension to that locus is part~\ref{iv:k113:part:roots}.
For the type-III source, the finite source and point-line maps
are proved in \cref{night:P3K.114}, proof paragraphs
\hyperref[iv:k114:part:finite-root]{The finite quartic source and its point line} through \hyperref[iv:k114:part:miller]{The complete Miller map and tangential extension}.
Its infinity height is \eqref{iv:k114:eq:R0E.66}, and its
automorphism, primitive-endpoint and negative-lift calculations
are in paragraphs~\hyperref[iv:k114:part:automorphisms]{The faithful physical scalar group} through \hyperref[iv:k114:part:negative]{Single-valued negative lifts and the winding groups}.
The marked domain, including \(\omega=-1\), is
\eqref{iv:k115:eq:domain}.
The full family comparison and inverse are
\eqref{iv:k115:eq:family-map}--\eqref{iv:k115:eq:family-square};
the page inputs, integral pairs, fan maps, all scalar paths and
oriented mapping-torus seams are proved in
\cref{night:P3K.115}, proof paragraphs
\hyperref[iv:k115:part:page]{The signed page calculation and primitive characteristic pairs} through \hyperref[iv:k115:part:images]{Images and the two mapping-torus orientations}.
The native point fan and its full period translation to
\(T_{-1}\) are identified in \cref{night:P3K.111}, proof
paragraphs~\hyperref[iv:k111:part:native-fan]{The selected native fan} through \hyperref[iv:k111:part:native-endpoint]{The native endpoint}
and \hyperref[iv:k111:part:fan-periods]{The reference fans and their periods}.
Its original fixed-scalar source return is obtained from the
parameter rectangle in paragraph~\hyperref[iv:k111:part:parameters]{The source/root parameter rectangle};
the physical and native pairs are
\eqref{iv:k111:eq:ASI2.52} and \eqref{iv:k111:eq:ASI2.61}.
The signed vertical integer pair is \eqref{iv:k112:eq:IVM2.1}.
Its full good-cap comparison and branch reflection are proved in
\cref{night:P3K.112}, proof paragraphs
\hyperref[iv:k112:part:root]{The selected heights and root source} through \hyperref[iv:k112:part:cap-consequences]{Cap transport and source reflection};
the complete fan construction and all twenty-eight returns are
proved in paragraphs~\hyperref[iv:k112:part:all-fan]{Characters and periods for a general fan} through \hyperref[iv:k112:part:witnesses]{The twenty-eight witness paths}.

\item \textbf{The marked OS45 cover and ordinary collisions.}
The marked cover, its inverse source map and all boundary
points are given in \cref{night:P3K.116}, proof paragraphs
\hyperref[iv:k116:part:source]{The source, its rational chart and marked cover} and \hyperref[iv:k116:part:boundary]{The boundary points and marked loops}.
The source, point-line, infinity and selected-cap maps for
the twelve unselected cusps are proved in paragraphs
\hyperref[iv:k116:part:cusp]{The unselected cusp and source translation} through \hyperref[iv:k116:part:disc]{The sphere fibres and compact disc extension}.
For the three selected cusps, the ordered source parameter,
normalization, point line, period winding and branch reflection
are those of \cref{night:P3K.117}, proof paragraphs
\hyperref[iv:k117:part:source]{The source parameter and its height} through \hyperref[iv:k117:part:reflection]{The period winding and branch reflection}.
The exterior closing is in paragraph~\hyperref[iv:k117:part:outside]{The critical-value braid and exterior closing};
the orbit and both characteristic caps are compared in paragraphs
\hyperref[iv:k117:part:orbit]{The orbit pair and embedded trace} through \hyperref[iv:k117:part:caps]{The two characteristic caps}.
The vertical pair and complete fan algorithm are proved in
paragraphs~\hyperref[iv:k117:part:vertical]{The vertical source and relative line} through \hyperref[iv:k117:part:fan]{The fan paths and integral return}.
For the twenty-four ordinary-cap collisions, the marked
polynomial, moving node and full point-line periods are
given in \cref{night:P3K.119}, proof paragraphs
\hyperref[iv:k119:part:source]{The marked source and its collision points} and \hyperref[iv:k119:part:node]{The moving node and the complete point line}.
The integral and holomorphic comparison maps, including
the complete reference jumps and physical endpoint, are
proved in paragraphs~\hyperref[iv:k119:part:integral]{The integral comparison on the based cells} through \hyperref[iv:k119:part:endpoint]{Parameter jumps and the physical endpoint}.
The protected cap, its inverse gluing, and the zero return
for both meridian orientations are given in
paragraph~\hyperref[iv:k119:part:protected]{The protected cap and the return}.

\item \textbf{Two additive caps.}
The four root progressions and signed primitive norm are
\eqref{iv:k118:eq:RJC.2}--\eqref{iv:k118:eq:RJC.3};
the additional ordinary total norm is zero.
Their full root and point-line maps are proved in
\cref{night:P3K.118}, proof paragraphs
\hyperref[iv:k118:part:roots]{The four root domains and their Cartier maps} and \hyperref[iv:k118:part:miller]{Miller functions, root lifts and finite characters}.
The primitive endpoint, chronological norm and parameter
comparison are \eqref{iv:k118:eq:RJC.15}--\eqref{iv:k118:eq:RJC.18}.
Every finite character and complete annular reference is
carried in paragraph~\hyperref[iv:k118:part:annuli]{Cap generators and the full annular references}.
The endpoint classification is proved in paragraphs
\hyperref[iv:k118:part:periods]{The intrinsic base and the affine period map} through \hyperref[iv:k118:part:negative]{The negative endpoint obstruction}.
The full shorter-family, selected-chart and collar maps
are in paragraph~\hyperref[iv:k118:part:family]{The shorter parameter family and its collar maps}.
The separate integral characteristic pairs are obtained in
paragraph~\hyperref[iv:k118:part:page]{The source page, line square and characteristic pair}; the complete fan construction
and return images are in paragraph~\hyperref[iv:k118:part:fans]{Fan maps, integral prisms and their return images}.
All scalar paths, both oriented seams and both spin
structures are treated in paragraph~\hyperref[iv:k118:part:paths]{Scalar paths and oriented mapping tori}.

\end{enumerate}

\section{Original selected-I3 auxiliary arrays}

\begin{problem}[Original selected-I3 auxiliary-array reconstruction]
\hypertarget{tag-03LJ}{}\label{iv:open:K111:original_auxiliary_arrays}
\StatementRecord{iv:open:K111:original_auxiliary_arrays}{open}{03LJ}{\SeriesRef{night:P3K.111}}
Determine the complete ordered original auxiliary arrays
and their source, line and boundary attachments:
\begin{itemize}
\item the seventy-two-triangle zero upper input and its
420-cone parent, and the ordered infinity input and
subdivisions giving the 149-cone parent;
\item the 6,387-polygon common overlay, its 6,043 vertices
and 62,281 stellar steps giving 136,442 regular cones;
\item the 143,270-cone zero, 149,774-cone one and
145,160-cone infinity endpoint arrays, with every fixed
owner and full normal and relative tangent contribution;
\item the ordered 325 lower rays, 324 source charts and
321 chronological contractions at each of the twelve
lower labels, realizing the prescribed exceptional-degree
frequencies in \cref{iv:k111:local_auxiliary_data}; and the global arrays containing the
eleven-chart moving model, its embedding and complete
boundary alignment, and its compatible point-graph and
same-fan reference attachments.
\end{itemize}
Each array in this problem includes its parent indices,
period-face bijections, original point/O Cartier
generators and their full coefficient maps and inverses.
The complete graph refinements, matching own-reference
caps and common-boundary maps are part of the problem.
The 149-cone infinity and 168-cone one refinements are
also part of the reconstruction over the raw-support targets in
\cref{iv:k111:local_auxiliary_data}, with
their full original parent assignments, cone-containment
and localized character matrices and all unit columns.
Recover the other ordered parent inputs for the complete
three-parent common edge.  The 420-cone reconstruction
includes its ordered source cuts, period-face subdivisions,
every chosen edge and all paired final faces.
For the original generic and corner components, recover
the complete arrays with the prescribed counts and summands,
every star, orbit, clutch and coefficient row, and prove
that each component occurs once.  Include every original
generic-surface matrix and pairing, the 52 ordered
contractions with their individual rays and neighbours,
the integral bases and section incidences, and all seventeen
corner-surface star and divisor records with their full
cyclic charts, relations and two prescribed nonzero-weight
evaluations per surface.
The eleven-chart attachment includes the complete
420-cone parent and 143,270-cone endpoint array, their upper
input, full period-face compatibility and chart identifications.
Resolve its seven mixed-chart point ideals and all their
period-compatible pullbacks in the ambient point graph.
Recover all original whole-array point-graph pullbacks
and every compatible localized module map.
Recover the separate geometric realizations and complete
source/period boundary maps of all twelve ordered lower stars.
The full geometric assembly includes the ordered original
fixed owners and compatible source, line, point-graph,
determinant and cap attachments.  Carry the entire original
reference once through the source/Cox/cap continuation and
the original outer boundary transfer.
The original ordered input and output arrays are unavailable.
The local calculations of \cref{iv:k111:local_auxiliary_data}
determine their displayed maps and quantities. Reconstructing the
original arrays with all the listed attachments remains the problem.
\end{problem}

\clearpage
\clearpage
\section{Programs}\label{iv:programs}

The programs below implement the exact algebra and finite constructions
specified at the cited results. Their inputs are the displayed equations,
integral matrices, marked cones and stated finite parameter ranges.

\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}p{0.49\linewidth}p{0.47\linewidth}@{}}
\textbf{Program path} & \textbf{Calculation and mathematical scope} \\
\hline
\endfirsthead
\textbf{Program path} & \textbf{Calculation and mathematical scope} \\
\hline
\endhead
\hline
\endfoot
\nolinkurl{code/c232_iv_references_attached2026/check_f21_sign.py}
& The source translations, primitive \(I_7\) period change and
 page numbers in \cref{night:P3F.21}. \\[3pt]
\nolinkurl{code/c232_iv_references_attached2026/check_f18_sign.py}
& The two generic elliptic translations, inverse line maps, and
 degree-four page arithmetic in \cref{night:P3F.18}. \\[3pt]
\nolinkurl{code/c17_recovery_iv_references/ek_normalization.py}
& The sixteen bundle-family invariant values, the twenty-eight
connected-sum values, and the spin\(^{c}\) coefficient conversion
in \cref{fam:src:E.2.2,push:src:C.3.25}. \\[3pt]
\nolinkurl{code/c17_recovery_iv_references/f1_criteria.py}
& Euler numbers, root ranks, genus drops, branch profiles and the
twenty-one retained permutation witnesses in \cref{night:P3F.1}.
The geometric realization is supplied by the cited construction. \\[3pt]
\nolinkurl{code/c17_front_math_check.py}
& The displayed transfer arithmetic and finite fan-image formulas
in the introduction. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_low_F_completion.py}
& Affine commutator, period, phase and coordinate identities from the displayed low-order source equations.
See \cref{night:P3F.12,night:P3F.13}. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_F14_index_symbol.py}
& The full equivariant index-symbol polynomial and its degree-four pushforward.
See \cref{night:P3F.14}. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_OS47_topology.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F21_exact_maps.py}
& Todd--Coxeter cosets, Jacobi matrices and integral cohomology for the nine-sheeted marked source; full-unit node, period, Weierstrass, marking, closing and collar maps.
See \cref{night:P3F.21}. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_classical_inputs.py}
& Exact ordinary and cusp origins, deck equations, angular differences and endpoint values; finite source-permutation inputs.
See \cref{night:P3F.23}. \\[3pt]
\nolinkurl{code/continuation_IV/verify_corrected_items.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_corrections_arithmetic.py}
& Thirty exact characteristic, covering, native-coordinate and residue
checks on the displayed physical-return and fan formulas.
The primitive vertical check for \cref{night:P3K.31} takes the starting value \(3\) as input
and verifies \(3-2(2-1)/2=2\); its geometric initial value and full
cap comparison are supplied by \hyperref[iv:k31:part:scalar-classes]{the two return values and cocharacter} of \cref{night:P3K.31}.
See \cref{iv:correction:P3K.10,iv:correction:P3K.17,iv:correction:P3K.22,iv:correction:P3K.23,night:P3K.31}.
\\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K27_source_maps.py}
& 124 formal source-character, origin, parameter/root-cocycle, Hopf-chart
and triangular-matrix identities with their full reciprocal coefficients.
See \hyperref[iv:k27:part:source-products]{the two extending products} and \hyperref[iv:k27:part:node-extension]{the smooth extension at the node} in \cref{night:P3K.27}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K27_frame_maps.py}
& 56 formal Cox-character, quaternion, graph/clutch, cap-restriction and
rational Gysin/native identities. The full smooth and integral comparisons
are proved in \hyperref[iv:k27:part:fixed-frame]{the fixed-frame comparison} and \hyperref[iv:k27:part:integer-coordinates]{the integer coordinates} in \cref{night:P3K.27}.
\\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K31_product_maps.py}
& Forty-five exact algebra checks for the products of \cref{night:P3K.31}: quaternion and frame reciprocal matrices, local Hopf derivatives,
selected-basis matrices, the integral-pair formulas and the numerical
substitution in \cref{night:P3K.50}. The generic shear tests use invertible diagonal blocks.
The chain restriction, smooth maps, integral cohomology and pseudo-isotopy
arguments are proved in \hyperref[iv:k31:part:single-curve-restriction]{the common-exterior restriction} and \hyperref[iv:k31:part:generator-derivative]{the relative-generator derivative} in \cref{night:P3K.31}.
See \cref{night:P3K.31}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K31_flop_maps.py}
& Quaternion reflection and conjugation identities, stabilized rotation endpoints,
full triangular and ambient-frame inverses, directed and reset coordinate maps,
unit-base Cox squares with recovered-source inverses, and all sixteen weight-parity
endpoint signs. The geometric frame and central-gluing arguments are proved in
\hyperref[iv:k31:part:flop-frame]{the ambient frame across the flop} and \hyperref[iv:k31:part:complex-reset]{the complex reset} in \cref{night:P3K.31}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K31_scalar_maps.py}
& Forty-nine exact symbolic identities for the primitive base, full character
and period-unit dictionaries, cap square, spinor line inverse and both
flop/reset inverse products, followed by the declared recurrence arithmetic.
The geometric source, cap and initial page evaluation are supplied by
\hyperref[iv:k31:part:scalar-vertical]{the fixed-source vertical fans} and \hyperref[iv:k31:part:scalar-classes]{the two return values} in \cref{night:P3K.31}.
\\[3pt]

\nolinkurl{code/S6_SERIES_PUBLISH_K33_cochain_algebra.py}
& Sixty-one exact integral-cochain, finite-root, marking, chronological endpoint
and full-coefficient reciprocal identities, with forty-four signed integral samples.
See \hyperref[iv:k33:part:integral-cochain]{the integral one-step cochain} and \hyperref[iv:k33:part:endpoint]{the holomorphic endpoint on all charts} in \cref{iv:correction:P3K.33}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K33_frame_maps.py}
& Sixty-nine formal origin, full-coefficient inverse, collar, signed-root and
integer-pair identities. See
\hyperref[iv:k33:part:reference-frame]{the closed endpoint and its normal product} and \hyperref[iv:k33:part:signed-pair]{the signed source and page maps} in \cref{iv:correction:P3K.33}. \\[3pt]

\nolinkurl{code/part3/arbitrary_fan.py}
& Integral Euclidean flips and the resulting finite fan sequence.
See \cref{night:P3F.35}. \\[3pt]
\nolinkurl{code/part3/i1star_boundary.py}
\par\nolinkurl{code/part3/i1star_iv_boundary.py}
\par\nolinkurl{code/part3/i1star_iv_reduced_boundary.py}
\par\nolinkurl{code/part3/i1star_smooth_caps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F38_exact_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F39_exact_maps.py}
& Source-complement chain cones, marked boundary inclusions, Smith maps and the finite-field smooth-cap obstruction; full root, line, norm and cyclic maps for the two additive caps.
See \cref{night:P3F.36,night:P3F.38,night:P3F.39}. \\[3pt]
\nolinkurl{code/part3_root/reduced_iii_audit.py}
\par\nolinkurl{code/part3/reduced_iii_cap_maps.py}
\par\nolinkurl{code/part3/reduced_iii_return.py}
\par\nolinkurl{code/part3_root/reduced_iii_return_audit.py}
& Reduced-III integral gluing matrices, physical characters, source origins and signed return arithmetic.
See \cref{night:P3F.37,night:P3K.24}. \\[3pt]
\nolinkurl{code/part3_root/multiplicative_cap_boundary.py}
\par\nolinkurl{code/part3_root/primitive_multicap_complete.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F45_exact_maps.py}
\par\nolinkurl{code/part3_fourfold/primitive_orbit_filling.py}
& All degrees of the marked Mayer--Vietoris maps, exterior powers, determinant identities and integral elimination for multiplicative and simultaneous caps; full quotient inverses and cyclic maps, including determinant zero.
See \cref{night:P3F.40,night:P3F.45,night:P3K.22}. \\[3pt]
\nolinkurl{code/part3_fourfold/primitive_source_translation.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K22_exact_maps.py}
& Integral Néron--Severi source matrices; cap quotient inverses, the full angular cocycle, and signed and zero determinant cases.
See \cref{night:P3K.22}. \\[3pt]

\nolinkurl{code/part3_fourfold/whole_i1_shear.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K25_exact_maps.py}
& Cox rays, full period and line inverses, angular seams, charged-cap maps and the vertical return and outer-determinant formulas.
See \cref{night:P3K.25}. \\[3pt]
\nolinkurl{code/part3/iii_star_good_complement.py}
\par\nolinkurl{code/part3/iv_star_complement.py}
\par\nolinkurl{code/part3_fourfold/primitive_additive_complements.py}
\par\nolinkurl{code/part3_fourfold/weighted_additive_complements.py}
& Integral E7 and E6 source complements, translation matrices, boundary cones and torsion-retaining good-root complements.
See \cref{night:P3F.41,night:P3F.42}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F41_exact_maps.py}
& The two marked rational source charts, reduced-root exponents, ten good-root cone maps and Cartier coefficients, complete integral gluing inverses and signed cusp-unit recurrence.
See \cref{night:P3F.41}. The original source-complement calculations retain the scopes of the preceding entry. \\[3pt]
\nolinkurl{code/part3/ordinary_additive_boundary.py}
\par\nolinkurl{code/part3/ii_cap_boundary.py}
& The full source and boundary mapping cones for ordinary III/IV and irreducible II sites.
See \cref{night:P3F.42,night:P3F.43}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F42_boundary_maps.py}
& The six marked ordinary III/IV boundary matrices and fibre traces, all collar-coefficient middle inverses, finite torsion maps and the two root contraction diagrams.
See \cref{night:P3F.42}. The displayed source-input matrices and complete chain maps determine this finite calculation.
\\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F43_boundary_maps.py}
& The three marked II source and boundary inclusions, sixth-root contraction maps, integral central-lattice inverses and complete marked-section Cartier equality.
See \cref{night:P3F.43}. The source input and integer-chain functions are those in the preceding entry.
\\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F53_catalogue_maps.py}
& Source/root-table enumeration, exact coefficient arithmetic, signed norm and characteristic-coordinate inverses, coprime witnesses and physical reference values.
See \cref{night:P3F.53,iv:correction:P3F.53}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_c11_IV_remaining_characteristic_02SM.py}
& Bounded cyclic-cochain and component-division checks, elliptic and component-lattice maps, full source/line conjugation and arbitrary-collar inverses.
See \cref{night:P3F.44}. The unrestricted analytic proof and complete transport maps are given there.
\\[3pt]
\nolinkurl{code/part3/iv_star_iii_joint.py}
\par\nolinkurl{code/part3_root/iii_star_ii_joint.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F47_exact_maps.py}
& Joint E6 and E7 cap maps, chain representatives, orientation changes and symbolic determinants.
See \cref{night:P3F.46,night:P3F.47}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F46_joint_maps.py}
& The complete E6 two-cap source calculation, marked inclusions, symbolic middle-map inverses, integral outer-map reduction and cyclic-presentation maps.
See \cref{night:P3F.46}. The original self-contained source supplies all four pairs; the full coefficient domains are retained.
\\[3pt]
\nolinkurl{code/part3_root/expanding_action_comparison.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F50_inverse_action.py}
& Signed determinant, inverse generator-basis and cap identities, and the three symbolic inverse-return recurrences.
See \cref{night:P3F.50}. The second path preserves the first program's complete self-contained mathematical body; source, line and parameter arrows are proved in that theorem.
\\[3pt]
\nolinkurl{code/part3/weighted_extra_sites.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F48_exact_maps.py}
\par\nolinkurl{code/part3/os50_affine_conjugacy.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F49_exact_maps.py}
& Localized extra-site row and column maps, finite character norms, coboundaries and central squaring identities.
See \cref{night:P3F.48,night:P3F.49}. \\[3pt]
\nolinkurl{code/part3/generic_source_models.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F51_source_maps.py}
\par\nolinkurl{code/part3/source_moduli_nodes.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_F54_exact_maps.py}
& Marked source, root and selected-node coordinate identities.
See \cref{night:P3F.51,night:P3F.54}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_c11_IV_remaining_characteristic_02SV.py}
& Vertical-divisor orbit sums, integral fibre kernels, evaluation frames,
dual cone and face maps, signed cap exponents, and endpoint-square identities.
The finite ranges and saved output are recorded with this program;
the unrestricted source and line maps are proved in \cref{night:P3F.52}.
\\[3pt]
\nolinkurl{code/part3_root/source_cusp_link.py}
\par\nolinkurl{code/part3_root/haefliger_normalization_bridge.py}
\par\nolinkurl{code/part3/source_cusp_trace.py}
& The selected-cusp link, crosscap perturbation, oriented Haefliger comparison, critical braid and integral plumbing lattice.
See \cref{night:P3F.55,night:P3F.56}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F55_exact_maps.py}
& Radial and lifted-link inverses, full quaternion maps, oriented push and exact crosscap charts; unchanged local-link and Kummer arithmetic.
See \cref{night:P3F.55}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_F56_trace_maps.py}
& Full translation, normal and Cartier coefficient inverses, integral pencil basis and cap maps; the original cusp algebra, braid and plumbing calculations.
See \cref{night:P3F.56}. \\[3pt]
\nolinkurl{code/part3_fourfold/os45_tuple.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K10_source_maps.py}
\par\nolinkurl{code/part3_fourfold/rank_two_cusp.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K10_topology_maps.py}
\par\nolinkurl{code/part3_fourfold/os45_origins.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K10_return_maps.py}
& The elliptic source, section multiples, modular cover and integral Jacobi tuples;
complete rational, node, unit and marking inverses; the rank-two cusp chain complex,
all four node markings, quotient-collapse maps and full affine cap contractions;
the signed one-turn origins, complete closing and collar maps, fixed-normal charts,
degree-one Hopf page, real trace and physical return index.
See \cref{night:P3K.10}. \\[3pt]
\nolinkurl{code/part3_fourfold/fixed_edge_signs.py}
\par\nolinkurl{code/part3_fourfold/commutator_orientation.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K23_exact_maps.py}
& Local orientation matrices, the Chern--Weil integral, central word, hyperbolic pairing and rational Eells--Kuiper arithmetic; full quotient, dual-line, Cox-action and integral conjugation inverses.
See \cref{night:P3K.23}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K30_normal_original_replay.py},
\nolinkurl{code/S6_SERIES_PUBLISH_K30_normal_maps.py}
& The unchanged general program retains its U-characteristic assertion failure.
The unchanged typed helper executes all 25 supplied rows and appends one literal row,
with complete current output and an explicit report-clock fixture; no historical-output equality is asserted.
The bounded 42-identity checker covers the displayed phase, quotient, matrix,
transgression coefficient, cap and integral-coordinate formulas.
The signed Cox normal proof and the dual/physical relation $A_M=-A_U$ are
in \cref{night:P3K.30}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K32_order_one_pages.py}
\par\nolinkurl{code/part3_fourfold/weighted_shorter_loop.py}
\par\nolinkurl{code/part3_fourfold/os49_shorter_loop.py}
& Integral base relations, full phase and endpoint cochains, finite character domains and source-origin norm identities.
For \cref{night:P3K.32}, the original program checks five marked relation matrices (zero through four added sites), the full framing divisor and phase identities, the binding derivative, and the smooth and multiplicative kernel matrices.
See \cref{night:P3K.32,night:P3K.35,night:P3K.37}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K32_normal_maps.py}
& Full angle and unit-phase maps, the common-tangent quotient and inverse,
normal matrices and their two-factor product, reciprocal triangular,
spinor and dual-line maps, and the physical/native integer dictionaries.
See \cref{iv:correction:P3K.32}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K37_maps.py}
& Fifty-seven exact identities for the component graph, full root and
node maps, monodromy cochains, cyclic origin, three seams, signed
normal frames and directed native coordinates.
See \cref{night:P3K.37}. \\[3pt]
\nolinkurl{code/part3/scalar_cap_minimality.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K38_exact_check.py}
& Central orders, the full polynomial comparison, integral period maps and all required residue classes of the catalogue branches.
See \cref{night:P3K.38}. \\[3pt]
\nolinkurl{code/part3/fixed_source_cap_loops.py}
\par\nolinkurl{code/part3/scalar_c1_outer_marking.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K62_OUTER_exact_check.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K62_C2_exact_check.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K62_FLOP_exact_check.py}
& Root Lie weights, valuations, closing-arrow words and scalar relative-line coordinate identities; full normal determinants, integral Cech maps and the marked scalar obstruction; native and Cox inverses, signed cap squares, the common gauge and oriented sphere-boundary pushforwards; transported link inverses, the full four-weight square, oriented conjugation and complex reset for every signed winding.
See \cref{night:P3K.41,night:P3K.62}. \\[3pt]
\nolinkurl{code/part3/source_cusp_characteristic_pair.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K42_exact_check.py}
& Source differentiation and pullback, coefficient and projective maps, oriented exterior traces and characteristic-pair arithmetic.
See \cref{night:P3K.42}. \\[3pt]
\nolinkurl{code/part3/source_cusp_product_obstruction.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K47_exact_check.py}
& The complete chart maps and inverses, circle commutants, arbitrary normal determinant, reference section and integer rank obstruction.
See \cref{night:P3K.47}. \\[3pt]
\nolinkurl{code/part3/source_cusp_reflection.py}
\par\nolinkurl{code/part3/source_cusp_reflected_pair.py}
& Character and cone reflection, full theta line factors, source-period cancellation and the quaternion interchange.
See \cref{night:P3K.45,night:P3K.46}. \\[3pt]
\nolinkurl{code/part3/source_cusp_ordinary_product.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K48_exact_check.py}
\par\nolinkurl{code/part3/source_cusp_circle_trace.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K51_exact_check.py}
\par\nolinkurl{code/part3/source_cusp_stable_trace.py}
& Ordinary normal matrices, full-unit quaternion and Hopf inverses, radial extensions and boundary degrees, relative product maps, physical-circle traces with full-unit inverses and integral action-prism variation, and the corresponding integral coordinate arithmetic.
The stable-trace program performs nineteen algebraic checks on
quaternion traces, endpoint matrix products and the displayed
relative coordinates, using the complete circle-trace output.
The oriented relative derivative and action-prism identities are
proved in \hyperref[iv:k52:part:derivative-prism]{the derivative-prism calculation}.
See \cref{night:P3K.48,night:P3K.50,night:P3K.51,night:P3K.52}. \\[3pt]
\nolinkurl{code/part3/source_cusp_ordinary_relative.py}
& Source and normal chart substitutions, physical height, inverse-boundary direction,
and arithmetic at the declared degree and relative-coordinate inputs.
The unchanged original has thirteen symbolic identities; its stored central
input \(+1\) and proof/audit declaration retain their recorded rejection.
The physical tuple \((6,-6,-1)\) is proved through the source, line and cap maps
in \cref{iv:k50:eq:OR.10}.
See \cref{night:P3K.50}. \\[3pt]
\nolinkurl{code/part3/source_zero_relative_comparison.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K49_exact_check.py}
& Full marked source and root substitutions, ordinary Cartier and tensor-line inverses, finite and Laurent cochain operators, signed periods, scalar and annular maps, and the physical closing seam.
See \cref{night:P3K.49}. \\[3pt]
\nolinkurl{code/part3/source_unselected_collision.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K53_exact_check.py}
& Full marked collision-source and cap-root substitutions, reduced charts, cusp and signed line-map inverses, finite characters and positive closing-map identities.
See \cref{night:P3K.53}. \\[3pt]
\nolinkurl{code/part3_root/source_cusp_general_fan_product.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K55_exact_check.py}
& Full-unit fan maps and inverses, period/contraction identities, physical-circle traces and integral action-prism variation in every unimodular basis.
See \cref{night:P3K.55}. \\[3pt]
\nolinkurl{code/part3/source_cusp_vertical_fans.py}
& Shear and trace substitutions, native right integers, adjacent triangles,
recurrence, period and reflection arithmetic.
The unchanged original has sixteen identities and retains
\(1-3n(n-1)\), its central input \(+1\), residue image
\(\{1,7,9,11,15,21,23,25\}\) and historical proof/audit
declaration at their recorded withdrawn physical scope.
See \cref{night:P3K.56}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K56_vertical_exact_check.py}
& Full adjacent-unit and period inverses, integral cell and deck maps,
native chart and line/cap squares, physical weights, reset target triples,
ordered collar-seam identities and complete residue arithmetic.
The geometric initial input \(-1\) and the resulting physical formula
are proved in \cref{iv:k56:eq:VF.9,iv:k56:eq:VF.10}.
See \cref{night:P3K.56}. \\[3pt]
\nolinkurl{code/part3/source_cusp_first_flops.py}
& Full-unit horizontal-chart substitution, the literal diagonal-chart identity,
and first-flop and reverse-update arithmetic from the declared historical triples.
The unchanged original has six identities and retains its central input \(+1\),
residues \((23,23,1)\) and historical proof/audit declaration at their recorded
withdrawn physical scope. The full family maps and physical input \(-1\)
give \((21,21,27)\) in \cref{iv:k54:eq:FF.5,iv:k54:eq:FF.6}.
See \cref{night:P3K.54}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K61_exact_check.py}
& Scalar collar and native-coordinate inverses, the full positive-normal determinant and the obstruction for arbitrary normal derivatives.
See \cref{night:P3K.61}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K62_C1_exact_check.py}
& Full scalar and native Cox inverses, quaternion trace and boundary signs, and the primitive first-star return.
See \cref{night:P3K.62}. \\[3pt]
\nolinkurl{code/part3_fourfold/source_infinity_exact.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_excision_certificate.py}
& The marked infinity source, Cartier line and root maps; local lattice, physical-frame and oriented excision identities.
See \cref{night:P3K.57}. \\[3pt]
\nolinkurl{code/part3_fourfold/source_infinity_regular_fan.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_fixed_charts.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_interior_residues.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_h_residues.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_e_cycles.py}
\par\nolinkurl{code/part3_fourfold/source_infinity_extra_cases.py}
& Relative periodic fan subdivision, physical fixed charts, full-unit normal degrees, central cycles and exact local residues for the stated scalar orders.
See \cref{night:P3K.57}. \\[3pt]
\nolinkurl{code/part3/source_global_groupoid.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K58_returns_original_replay.py}
& Global source and endpoint identities, with the original signed paired
arithmetic and its explicit physical-line conversion. The replay preserves
the separate corrected arithmetic and the dated historical annotation.
See \cref{night:P3K.58}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K58_returns_check.py}
& Full reciprocal source, scalar-root, suspension, cap and second-star maps;
based root coefficients, return words and exact paired-sum arithmetic.
See \hyperref[iv:k58:part:paired-returns]{the paired-return comparison} in \cref{iv:correction:P3K.58}. \\[3pt]
\nolinkurl{code/part3/source_zero_double_loop_product.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K60_double_loop_original_replay.py}
& Double source-zero chart, seam, quaternion and trace identities.
The replay preserves the affine pair outputs; their conversion uses
scalar sign reversal and the ordered involution \((x,y)\mapsto(-y,-x)\). \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K60_seam_check.py}
& Exact full-unit period and triangle inverses, moving-collar equations,
annular/root identities and the noncommuting single-to-double return square.
See \hyperref[iv:k60:part:single-double-seam]{the source-seam construction} in \cref{iv:correction:P3K.60}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K60_ordinary_check.py}
& Exact ordered edge and vertex inverse identities, winding and quaternion
products, and full normal-rescaling derivatives for the doubled ordinary product.
See \hyperref[iv:k60:part:doubled-product]{the ordinary plumbing construction} in \cref{iv:correction:P3K.60}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K60_trace_check.py}
& Exact full-coefficient Cox and Hopf inverses, integral trace and frame
substitutions, and the ordered native cylinder, boundary and conjugation maps.
See \hyperref[iv:k60:part:diagonal-traces]{the circle-trace comparison} in \cref{iv:correction:P3K.60}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K60_returns_check.py}
& Full reflected-period inverses, the integral two-element return-pair
bijection and its inverse, and the exact affine-coordinate conversion.
See \hyperref[iv:k60:part:paired-returns]{the paired-return proof} in \cref{iv:correction:P3K.60}. \\[3pt]
\nolinkurl{code/part3_root/source_cusp_mutation_diagnostic.py}
\par\nolinkurl{code/part3_root/attempts/mutation_two_seed_diagnostic/source_cusp_mutation_diagnostic.py}
\par\nolinkurl{code/part3_root/attempts/mutation_unsimplified_matrix_equality/source_cusp_mutation_diagnostic.py}
& Original diagnostics with central seed \(+1\) and adjacent polynomial \(-5-24j(j+1)\).
The single-seed run checks 210 basis states and 128 fans to depth seven, with four retained-fixed-target skips; the earlier two-seed run has 420 states, 256 fans and eight skips.
The original unsimplified symbolic matrix assertion fails before its report is emitted; its source and failure are retained.
See \cref{night:P3K.59}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K59_sequences_exact_check.py}
& Exact integer exponent maps and inverses for both full period-unit dictionaries, selected native resets, both trace systems including the retained fixed-star kernel, and the two displayed recurrences with complete residue ranges and least-period divisibilities.
The physical initial \(-1\) has the marked source, line and cap proof in \hyperref[iv:k59:part:staircase]{the horizontal sequence and its invariants} in \cref{night:P3K.59}.
See \cref{night:P3K.59}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K59_charts_exact_check.py}
& The three integral character and period changes, both native charts and
reciprocals, full-unit cancellations at the recovered height, and the explicit
quaternion lift of the normal exchange. These algebraic checks accompany
\hyperref[iv:k59:part:native-arrows]{the three complete fan and native-star arrows} in \cref{night:P3K.59}; the source, cap and collar arguments
are given in its proof and the cited constructions. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K59_selected_trace_maps.py}
& One hundred three exact affine, parity and trace-kernel identities
for the full selected update and all six primitive zero-weight patterns.
The complete geometric maps, relative isotopies and source closings are
proved in \hyperref[iv:k59:part:selected-update]{the selected return} and \hyperref[iv:k59:part:trace-system]{the target trace map} in \cref{night:P3K.59}.
\\[3pt]
\nolinkurl{code/part3/source_cusp_shear_pontryagin.py}
\par\nolinkurl{code/part3/source_shear_euler_cube.py}
\par\nolinkurl{code/part3/shorter_scalar_vertical_fans.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K63_QUOTIENT_exact_check.py}
& Full-unit shear and winding, integral Thom quotients, oriented Chern polynomials, cyclic norms and scalar vertical-fan maps; exact quotient-period and unit inverses, determinant bound, orbit and endpoint identities.
See \cref{night:P3K.63,night:P3K.66,night:P3K.67}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K66_values_exact_check.py}
& Full Cartier and spinor inverses, reflected period and fixed-chart maps,
the two endpoint values, and the mutually inverse native, characteristic
and ordinary trace dictionaries on their integral domains.
See \cref{iv:k66:part:values} of \cref{night:P3K.66}. \\[3pt]
\nolinkurl{code/part3_fourfold/euler_cube_peer_sign.py}
\par\nolinkurl{code/part3_root/physical_return_consequences.py}
& The oriented Euler-cube and Pontryagin arithmetic and the resulting integral physical-return formulas.
See \cref{night:P3K.68,night:P3K.69}. \\[3pt]
\nolinkurl{code/part3/scalar_nonvertical.py}
\par\nolinkurl{code/part3_root/source_all_fans.py}
& Nonvertical scalar fans, exact target systems, integral mutations and the stated finite fan witnesses.
See \cref{night:P3K.70,night:P3K.71}. \\[3pt]
\nolinkurl{code/part3_root/scalar_all_fans.py}
\par\nolinkurl{code/part3/audit_scalar_all_fan_witnesses.py}
\par\nolinkurl{code/part3_root/refute_remaining_scalar_polynomials.py}
& Full scalar fan reconstruction, primitive witness paths and exact evaluations of the displayed polynomial comparisons.
See \cref{night:P3K.73,night:P3K.74}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K80_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K82_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K83_exposed_algebra.py}
& The displayed source-zero, graph, root, relative line, quaternion and orientation maps with unrestricted symbolic parameters.
See \cref{night:P3K.80,night:P3K.82,night:P3K.83}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K84_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K85_exposed_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K85_onecap_arrows.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K86_exposed_maps.py}
& Full source, graph, cap, normal, period and relative-clutch maps, integral duals and the complete target systems.
See \cref{night:P3K.84,night:P3K.85,night:P3K.86}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K87_exposed_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K87_intermediate_scope.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K88_exposed_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K88_map_amendment.py}
& Calibrated coefficient maps, full Cox and character inverses, exact nine-variable systems and the stated complete finite witnesses.
See \cref{night:P3K.87,night:P3K.88}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K89_exposed_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K89_collar_supplement.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K90_exposed_maps.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K90_supplement.py}
& Variable-collar and source-period identities, orientation and Chern calculations, full target states and the bounded integral-basis evaluations.
See \cref{night:P3K.89,night:P3K.90}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K92_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K93_exposed_algebra.py}
& Full infinity source, line, root and fan maps, exact Gaussian target systems and the complete stated image witnesses.
See \cref{night:P3K.92,night:P3K.93}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K94_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K95_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K96_exposed_algebra.py}
& The marked E6 source, root, cap and extension identities and the stated exact finite cone constructions.
See \cref{night:P3K.94,night:P3K.95,night:P3K.96}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K97_exposed_algebra.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K98_exposed_algebra.py}
& Source isomorphisms, full Miller factors, reciprocal line and cap maps, exterior algebra and integer fan words.
See \cref{night:P3K.97,night:P3K.98}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K99_commonfan_reconstruction.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K99_exposed_algebra.py}
& Reconstruction from the displayed periodic polygons: common regular cones, parent maps and normal bundles, with the full source and relative-boundary identities.
See \cref{night:P3K.99}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K100_exposed_algebra.py}
& Full coordinate and fan maps, polynomial recurrences, the complete primitive residue domain and the stated directed witness paths.
See \cref{night:P3K.100}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_IV_selected_E6_replay.py}
& The displayed factor and quotient fan reconstructions, complete source and coefficient maps, capped Chern roots and finite all-basis target systems.
See \cref{night:P3K.101,night:P3K.102,night:P3K.104,night:P3K.105}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_continuation12_IV_K103_exposed_algebra.py}
& Full reduced-cap coefficient and root identities, marked-graph subdivisions, complete sphere maps and physical/native characteristic comparisons.
See \cref{night:P3K.103}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K106_historical_replay.py}
& The original selected-$I_3$ atlas, characteristic sums and integer fan algorithms, with their exact source and output comparisons.
See \cref{night:P3K.106}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K106_K108_exact_maps.py}
& The displayed full-unit, character/cocharacter, normal coefficient and cap-product maps, together with the complete finite fan words.
See \cref{night:P3K.106,night:P3K.108}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K107_replay.py}
& Reconstruction from the displayed common and endpoint polygons, normal bundles, fan actions and contraction maps.
See \cref{night:P3K.107}. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_endpoint_checks.py}
& Full endpoint coordinate and coefficient identities and exact integral lattice operations.
See \cref{night:P3K.109,night:P3K.110,night:P3K.113,night:P3K.114}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_new_common_auxiliary_fan.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_regularize_new_common_fan.py}
& The auxiliary common fan and its regular subdivision, with their exact parent-coordinate maps.
See \cref{night:P3K.111,iv:open:K111:original_auxiliary_arrays}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_lower_parent_reconstruction.py}
& Reconstruction of the full lower cones, labelled parent charts and physical normal charts.
See \cref{night:P3K.111,iv:open:K111:original_auxiliary_arrays}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_new_zero_endpoint.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_new_one_endpoint.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_new_infinity_endpoint.py}
& The stated auxiliary endpoint subdivisions, period maps and stars at zero, one and infinity.
See \cref{night:P3K.111,iv:open:K111:original_auxiliary_arrays}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_replay_edge_chain.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_T2_compact_ledger.py}
\par\nolinkurl{code/K111_compact_owner_independent.py}
& The native edge chain, full physical-owner partition and compact equivariant characteristic sums, with a separate arithmetic evaluation.
See \cref{night:P3K.111}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_new_moving_cap.py}
\par\nolinkurl{code/K111_moving_cap_independent.py}
& The moving cap, its normal divisors and blowup sequence, and a separate arithmetic evaluation of the characteristic pair.
See \cref{night:P3K.111}. \\[3pt]
\nolinkurl{code/current_audits/audit_sign/code/K111_actual_boundary_comparison.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_point_graph_lift_scope.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_same_atlas_link.py}
\par\nolinkurl{code/current_audits/audit_sign/code/K111_exact_maps.py}
& Boundary coordinate comparisons, the stated point-graph domain, the common-atlas owner partition and exact coefficient maps.
See \cref{night:P3K.111}. \\[3pt]
\nolinkurl{code/c17_recovery_232/k111/local_invariants.py}
& The displayed local period determinants, cell area, slice volume,
period-face identities and surface Euler coefficients.
See \cref{iv:k111:local_auxiliary_data}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K111_original_array_maps.py}
& The printed lower-cone subdivisions, all-word coefficient and Cartier inverses, one supplied curve with its one-end unit inverse, two complete supplied surface calculations and the displayed rational sums.
See \cref{night:P3K.111,iv:open:K111:original_auxiliary_arrays}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_K111_original_moving_star.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K111_original_lower_comparison.py}
\par\nolinkurl{code/S6_SERIES_PUBLISH_K111_original_zero_upper_witness.py}
& The local eleven-chart source, normal and cap maps; all twelve minimal lower stars and the specified degree-frequency sums; two zero-upper inputs with complete common-refinement maps and exact edge crossings.
See \cref{iv:k111:original:part:moving-charts,iv:k111:original:part:lower-assembly,iv:open:K111:original_auxiliary_arrays}. The complete original global arrays and their attachments remain the stated reconstruction problem. \\[3pt]
\nolinkurl{code/IV_K112_fresh_checks.py}
& Exact reconstruction of the ten-equation, nine-unknown prism systems from the reviewed seed and the displayed integral maps.
See \cref{night:P3K.112}. \\[3pt]
\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_joint_checks.py}
\par\nolinkurl{code/current_audits/audit_corrections/code/independent_IV_checks.py}
& Rational Gaussian elimination of the full target systems, integral reset maps and the stated finite parameter and word ranges.
See \cref{night:P3K.115}. \\[3pt]
\nolinkurl{code/current_audits/audit_paper_i/iv_os45/code/k116_afterreading_exact.py}
\par\nolinkurl{code/current_audits/audit_paper_i/iv_os45/code/k117_afterreading_exact.py}
& Marked OS45 source substitutions, weighted E8 and Miller maps, physical-dual Chern calculations, native resets and full target-system solves.
See \cref{night:P3K.116,night:P3K.117}. \\[3pt]
\nolinkurl{code/maps_audit/PUSH/code/e_push_C_attempts.py}
\par\nolinkurl{code/maps_audit/PUSH/code/c_exact.py}
& The stated partial characteristic computations, exact finite-group arithmetic and characteristic-formula identities.
See \cref{push:src:C.2.2,push:src:C.3.4}. \\[3pt]
\nolinkurl{code/maps_audit/PUSH/code/d_push_cusp_orbit_cells.py}
\par\nolinkurl{code/maps_audit/PUSH/code/d_push_cusp_marking.py}
& Finite cusp-orbit incidences, integral matrices, conductor fan labels and the primitive marked loop.
See \cref{push:src:C.3.7,push:src:C.3.9}. \\[3pt]
\nolinkurl{code/S6_SERIES_PUBLISH_c11_IV_remaining_push_031J.py}
& Exact quadratic-field cusp values and the displayed scaled period equation and residual estimate.
See \cref{push:src:C.3.12}. \\[3pt]
\nolinkurl{code/maps_audit/PUSH/code/ab_push_actual_line_comparison.py}
\par\nolinkurl{code/maps_audit/PUSH/code/d_push_eight_coboundary.py}
& The Milnor-page Poincaré-line equations and the characteristic pairings of the stated coboundary.
See \cref{push:src:C.3.21,push:src:C.3.25}. \\[3pt]
\nolinkurl{code/maps_smoothing_monodromy.py}
\par\nolinkurl{code/maps_mapping_torus_cohom.py}
\par\nolinkurl{code/maps_ordinary_shear_obstruction.py}
& Parabolic cocycles, the stated local-system and mapping-torus algebra, finite affine defects and the exact scalar-shear obstruction.
See \cref{maps:src:B.6.3,maps:src:B.6.4,maps:src:B.6.7}. \\[3pt]
\nolinkurl{code/fourfolds_B6_cover.py}
\par\nolinkurl{code/fourfolds_B6_plumbing.py}
& The auxiliary cyclic cover and elliptic pullback, exact Fourier arithmetic and the rational untwisted plumbing pairing.
See \cref{maps:src:B.6.10,maps:src:B.6.11}. \\[3pt]
\nolinkurl{code/maps_component_periods.py}
\par\nolinkurl{code/fourfolds_B6_torsor_local.py}
& Moving-branch monodromy of the auxiliary component cover, local root charts and the displayed multiplicity obstruction.
See \cref{maps:src:B.6.12,maps:src:B.6.13,maps:src:B.6.14}. \\[3pt]
\nolinkurl{code/maps_free_circle.py}
\par\nolinkurl{code/manifolds_mapping_general.py}
& Exact circle-quotient characteristic identities and the full symbolic marked quotient-cube calculation for arbitrary stated multiplicities.
See \cref{maps:src:B.6.15,maps:src:B.6.23}. \\[3pt]
\end{longtable}
\endgroup